\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{iftex}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{pdflscape}
\usepackage{adjustbox}
\usepackage{diagbox}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}\usetikzlibrary{decorations.pathreplacing}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false,pageanchor=false]{hyperref}
\usepackage{lightlinks}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\newunicodechar{—}{---}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\newunicodechar{„}{\quotedblbase{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Heinrich Weber, Lehrbuch der Algebra, 1895–1908. Original text with an AI translation into English},
pdfsubject={Textbook of algebra in three volumes, German with English translation. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Heinrich Weber},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\PanelTarget}[1]{\pdfdest name {#1} fit\relax\zref@labelbyprops{#1}{abspage}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\makeatletter
\newcounter{PrintedNote}
\newcommand{\RecordNote}{\stepcounter{PrintedNote}\begingroup
 \edef\NoteKey{\Here-note-\number\inputlineno-\arabic{PrintedNote}}%
 \zref@labelbyprops{\NoteKey}{abspage}\endgroup}
\newcounter{PrintedMark}
\newcommand{\RecordCall}{\stepcounter{PrintedMark}\begingroup
 \edef\CallKey{\Here-call-\number\inputlineno-\arabic{PrintedMark}}%
 \zref@labelbyprops{\CallKey}{abspage}\endgroup}
\AtBeginDocument{%
}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\newcommand{\Language}[6]{\csdef{L@#1@name}{#2}\csdef{L@#1@code}{#3}\csdef{L@#1@pattern}{#4}\csdef{L@#1@setup}{#5}\csdef{L@#1@words}{#6}}
\newcommand{\Words}[5]{\def\WContents{#1}\def\WGlossary{#2}\def\WNotation{#3}\def\WPaper{#4}\def\WOriginal{#5}}
\newcommand{\WContents}{Contents}\newcommand{\WGlossary}{Glossary}\newcommand{\WNotation}{Notation}\newcommand{\WPaper}{PAPER}\newcommand{\WOriginal}{German}
\newcommand{\ListKey}{list-1}\newcommand{\GlossaryKey}{glossary}\newcommand{\SymbolsKey}{symbols}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\EnterLanguage}[1]{\renewcommand{\Here}{#1}\renewcommand{\Other}{de}%
 \edef\HereName{\noexpand\csname L@#1@name\noexpand\endcsname}\expandafter\let\expandafter\HereCode\csname L@#1@code\endcsname
 \renewcommand{\ListKey}{#1-list}\renewcommand{\GlossaryKey}{#1-glossary}\renewcommand{\SymbolsKey}{#1-symbols}%
 \csname L@#1@setup\endcsname\csname L@#1@words\endcsname\renewcommand{\OtherName}{\WOriginal}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Heinrich Weber}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\Current%
 \hfil\Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Heinrich Weber}\quad
 \ifnum\pdfstrcmp{\Here}{zh}=0 \HereName\else Editorial appendix\fi\hfil
 \Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\ifnum\pdfstrcmp{\Here}{zh}=0 \Go{zh-names}{\WPersons}\quad\fi\Go{\SymbolsKey}{\WNotation}%
 \ifnum\pdfstrcmp{\Here}{zh}=0 \else\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\fi}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-17mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=14mm\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{de-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\small\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vfil\Rule}
\makeatother
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\LRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{\Here-#1}{\strut#3}\par\vskip 1pt\Go{de-#1}{\itshape\strut#4}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{\Here-#1}{\PageFor{\Here-#1}}}\makebox[.109\linewidth][r]{\sffamily\Go{de-#1}{\PageFor{de-#1}}}}\par\vfil\Rule}

\newcommand{\ZhSymbol}[4]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\small\raggedright
 {\normalsize\color{Ink}#3}\hfill{\sffamily\footnotesize \WPaper\ #1\quad\Go{de-f-#1-#2}{DE\ #2}\quad\Go{\Here-f-#1-#2}{\csname L@\Here @code\endcsname\ #2}}\par\vskip 2pt #4\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#1. #3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \WPaper\enspace #1\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\PlacePrint}[5]{\csgappto{StzSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname StzSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother

\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\large\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{8pt plus 1pt}
\titleformat{\subsection}{\normalfont\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{Ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{10pt plus 2pt}{.7em}

\Language{de}{German}{DE}{ngerman}{}{\Words{Contents}{Glossary}{Notation}{}{English}}
\Language{en}{English}{EN}{english}{}{\Words{Contents}{Glossary}{Notation}{}{German}}
\usepackage{multicol}
\usetikzlibrary{arrows.meta}
\allowdisplaybreaks
\let\Gamma\varGamma \let\Delta\varDelta \let\Theta\varTheta \let\Lambda\varLambda \let\Xi\varXi \let\Pi\varPi \let\Sigma\varSigma \let\Upsilon\varUpsilon
\let\Phi\varPhi \let\Psi\varPsi \let\Omega\varOmega \let\rho\varrho \let\kappa\varkappa 
\newcommand{\sn}{\operatorname{sn}}\newcommand{\cn}{\operatorname{cn}}\newcommand{\dn}{\operatorname{dn}}\newcommand{\ns}{\operatorname{ns}}\newcommand{\am}{\operatorname{am}}
\newcommand{\sinam}{\operatorname{sin\,am}}\newcommand{\cosam}{\operatorname{cos\,am}}\newcommand{\ind}{\operatorname{ind}}
\newcommand{\tg}{\operatorname{tg}}\newcommand{\tang}{\operatorname{tang}}\newcommand{\cotg}{\operatorname{cotg}}\newcommand{\Lim}{\operatorname*{Lim}}
\newcommand{\weberthreeup}{\mathord{\tikz[baseline=-0.2ex,x=0.23em,y=0.23em,line width=0.45pt]{\draw (0,0)--(-1,1) (0,0)--(0,1.08) (0,0)--(1,1);}}}
\newcommand{\weberfourup}{\mathord{\tikz[baseline=-0.2ex,x=0.23em,y=0.23em,line width=0.45pt]{\draw (0,0)--(-1.05,1) (0,0)--(-0.35,1.08) (0,0)--(0.35,1.08) (0,0)--(1.05,1);}}}
\newcommand{\webersevenstar}{\mathord{\tikz[baseline=-0.35ex,x=0.21em,y=0.21em,line width=0.45pt]{\draw (0,0)--(90:1) (0,0)--(38.57:1) (0,0)--(-12.86:1) (0,0)--(-64.29:1) (0,0)--(-115.71:1) (0,0)--(-167.14:1) (0,0)--(141.43:1);}}}
\newcommand{\dito}{\leavevmode\hbox to 2.1em{\hss\quotedblbase\hss}}
\newcommand{\Wide}[1]{\textls[90]{#1}}
\tikzset{wbf/.style={line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\footnotesize},>={Stealth[length=5pt,width=4pt]}},
 strong/.style={line width=1pt},broken/.style={dash pattern=on 3pt off 2.2pt,line cap=butt},dotty/.style={dash pattern=on .9pt off 1.7pt,line cap=butt},hatch/.style={line width=.22pt,line cap=butt},dotdash/.style={dash pattern=on 4pt off 1.6pt on .9pt off 1.6pt,line cap=butt}}

\makeatletter
\newcommand{\Dest}[1]{\smash{\raise11pt\hbox{\pdfdest name{#1} xyz\relax}}}
\renewcommand{\PlacePrint}[6]{\csgappto{StzSide@#5}{\put(192mm,\dimexpr#6sp-\paperheight\relax){\makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#4}}}}}
\newcommand{\SideMark}[3]{\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{#3}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\renewcommand{\NFolio}[2]{\leavevmode\Dest{\Here-f-#1-#2}\SideMark{#1}{#2}{#2}}
\newcommand{\Folio}[2]{\hbox to 0pt{\NFolio{#1}{#2}\hss}}
\newcommand{\FolioSpan}[3]{\leavevmode\SideMark{#1}{#2}{#2--#3}}
\newcommand{\FolioTarget}[2]{\Dest{\Here-f-#1-#2}}
\let\PendingFolio\@empty
\newcommand{\NextFolio}[2]{\gappto\PendingFolio{\NFolio{#1}{#2}}}
\newcommand{\FolioOut}{\PendingFolio\global\let\PendingFolio\@empty}
\newcommand{\EqTo}[1]{\if\relax\detokenize{#1}\relax\else\hbox to 0pt{\smash{\raise24pt\hbox{\pdfdest name{\Here-#1} xyz\relax}}\hss}\fi}
\newcommand{\Weq}[3]{$$#3\eqno\hbox{\EqTo{#1}\normalfont(#2)}$$}

\newcommand{\Tight}{\abovedisplayskip=1pt plus 2pt\abovedisplayshortskip=1pt plus 2pt\relax}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newmarks\VolMarks\newmarks\SecMarks\newmarks\KeyMarks
\newif\ifAfterTitle
\renewcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\firstmarks\KeyMarks}\edef\CurU{\firstmarks\PaperMarks}\edef\CurS{\firstmarks\SecMarks}\edef\CurV{\firstmarks\VolMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Heinrich Weber}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\CurU\@empty\else\UName{\CurU}\fi\ifx\CurS\@empty\else, \S~\CurS\fi
 \hfil\Go{list-\CurV}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\UnitStart}[4]{\clearpage
 \marks\VolMarks{#2}\marks\PaperMarks{#1}\marks\SecMarks{}\marks\KeyMarks{#1}\setcounter{footnote}{0}%
 \noindent\AtKey{\Here-#1}\bookmark[dest=\Here-#1,level=2]{#3}%
 \hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries #4\hfil\normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\vskip 15pt\nobreak\global\AfterTitletrue}
\newcommand{\BookHead}[2]{{\centering\normalfont\color{Ink}\FolioOut\small\textls[110]{#1}\par\nobreak\vskip 5pt\large\textls[60]{#2}\par}\nobreak\vskip 9pt\nobreak{\centering\color{Hairline}\rule{16mm}{.5pt}\par}\nobreak\vskip 12pt\nobreak}
\newcommand{\ChapterHead}[2]{{\centering\normalfont\large\color{Ink}\FolioOut #1\par\nobreak\vskip 7pt\LARGE\interlinepenalty=10000 #2\par}\nobreak\vskip 5pt\nobreak\global\AfterTitletrue}
\newcommand{\PlainHead}[1]{{\centering\normalfont\LARGE\color{Ink}\FolioOut #1\par}\nobreak\vskip 13pt\nobreak\global\AfterTitlefalse\@afterindentfalse\@afterheading}
\newcommand{\SupHead}[2]{\par{\centering\normalfont\large\color{Ink}\FolioOut #1\par\nobreak\vskip 5pt\Large\interlinepenalty=10000 #2\par}\nobreak\vskip 11pt\nobreak\global\AfterTitlefalse\@afterindentfalse\@afterheading}
\newcommand{\WSec}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 13pt\nobreak\else\addvspace{18pt plus 4pt minus 2pt}\needspace{5\baselineskip}\fi
 \marks\SecMarks{#2}\marks\KeyMarks{s-#1-#2}\nobreak
 {\centering\normalfont\large\bfseries\boldmath\color{Ink}\interlinepenalty=10000\leavevmode\Dest{\Here-s-#1-#2}\FolioOut\bookmark[dest=\Here-s-#1-#2,level=3]{\S\ #2. #4}\S~#2.\enspace #3\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TableHead}[3]{\par\ifAfterTitle\global\AfterTitlefalse\else\addvspace{20pt plus 4pt minus 2pt}\needspace{7\baselineskip}\fi
 {\centering\normalfont\large\color{Ink}\leavevmode\AtKey{\Here-u-3-tab#1}\FolioOut #2\par\nobreak\vskip 3pt\bfseries\boldmath #3\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\InvRow}[4]{\par\noindent\hbox to\linewidth{#1\makebox[.25\linewidth][r]{$\displaystyle #2$}$\displaystyle{}=#3$\hfil\makebox[.13\linewidth][l]{$#4$}}\par\nobreak\vskip 2pt}
\newcommand{\InvCont}[3]{\par\noindent\hbox to\linewidth{#1\hspace*{.31\linewidth}$\displaystyle #2$\hfil\makebox[.13\linewidth][l]{$#3$}}\par\vskip 2pt}
\newcommand{\Br}{\penalty100 }
\newcommand{\Strich}{\par\addvspace{9pt}{\centering\color{Hairline}\rule{16mm}{.5pt}\par}\addvspace{9pt}}
\newcommand{\TitleLeaf}[2]{\par\ifnum\pdfstrcmp{#1}{page}=0 \vspace*{12mm}#2\clearpage\else\vspace{8mm}#2\vspace{8mm}\fi}
\newcommand{\PrefaceHead}[1]{\par\addvspace{12mm}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\Signed}[1]{\par{\raggedleft #1\hspace*{2em}\par}}
\newcommand{\TocHead}[1]{{\centering\normalfont\large\color{Ink}#1\par}\vskip 8pt}
\newcommand{\TocBook}[2]{\par\addvspace{11pt}\needspace{10\baselineskip}{\centering\normalfont\color{Ink}\if\relax\detokenize{#1}\relax\else#1\par\nobreak\fi\large #2\par}\nobreak\vskip 3pt\nobreak}
\newcommand{\TocChap}[3]{\par\addvspace{8pt}\needspace{4\baselineskip}{\centering\normalfont\Go{\Here-#3}{#1\enspace\bfseries\boldmath #2}\par}\nobreak\vskip 2pt\nobreak}
\newcommand{\TocSec}[4]{\par{\small\noindent\hangindent=3.2em\hangafter=1\rightskip=3em plus 1fil\parfillskip=-\rightskip\relax\makebox[3.2em][l]{\Go{\Here-s-#1-#2}{\S~#2.}}#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[2.4em][r]{\Go{\Here-f-#1-#4}{#4}}\par}}
\newcommand{\TocLine}[3]{\par{\small\noindent\hangindent=3.2em\hangafter=1\rightskip=3em plus 1fil\parfillskip=-\rightskip\relax #2\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[2.4em][r]{\Go{\Here-f-#1-#3}{#3}}\par}}
\newenvironment{IndexColumns}{\setlength{\columnsep}{9mm}\begin{multicols}{2}\microtypesetup{protrusion=false}\small\raggedright\setlength{\parindent}{0pt}}{\end{multicols}}
\newcommand{\IndexLetter}[1]{\par\addvspace{7pt plus 2pt}\needspace{3\baselineskip}{\normalfont\sffamily\bfseries\color{Ochre}#1}\par\nobreak\vskip 1pt\nobreak}
\newcommand{\IndexLine}[2]{\par\noindent\hangindent=2.4em\hangafter=1 #2\par}
\newcommand{\IndexNote}[1]{{\centering\small #1\par}\vskip 6pt}
\newcommand{\IndexPages}[1]{\noindent{\small #1\par}\vskip 6pt}
\newcommand{\Corrections}{\small\raggedright\setlength{\parindent}{0pt}}
\newcommand{\Errat}[1]{\par\noindent\hangindent=1.6em\hangafter=1 #1\par}    
\newcommand{\weberhead}[1]{\par\addvspace{12pt plus 3pt minus 2pt}\needspace{4\baselineskip}{\centering\normalfont\color{Ink}\FolioOut #1\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}    
\newcommand{\CorrHead}[1]{\par\addvspace{14pt}\needspace{4\baselineskip}{\centering\normalfont\large\color{Ink}\FolioOut #1\par}\nobreak\vskip 7pt\nobreak}
\newcommand{\DefFig}[3]{\@namedef{FigN@#1}{#2}\@namedef{Fig@#1}{#3}}
\newcommand{\Fig}[1]{\begin{tabular}[b]{@{}c@{}}\@nameuse{Fig@#1}\\[6pt]{\small Fig.\,\@nameuse{FigN@#1}.}\end{tabular}}
\newcommand{\FigLine}[1]{\par\addvspace{8pt}\noindent\hbox to\linewidth{\hfil#1\hfil}\par\addvspace{8pt}}
\newcommand{\CHead}[1]{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ochre}#1\hfil\color{Ink}\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 5pt\Rule}
\newcommand{\BRow}[2]{\par\penalty-50\vskip 7pt plus 3pt\noindent{\small\color{Ink}#1\enspace\textcolor{Hairline}{/}\enspace\itshape #2\par}\nobreak\vskip 3pt\Rule\nobreak}
\newcommand{\CRow}[5]{\par\vskip 3.2pt plus 2pt
\noindent\hbox to\linewidth{\makebox[8mm][l]{\sffamily\small\color{Ochre}\bfseries #2}\makebox[21mm][l]{\sffamily\footnotesize\color{Ink}#3}%
\parbox[t]{\dimexpr\linewidth-29mm-2\PageCol-2mm\relax}{\raggedright\small\boldmath\unboldmath\Go{de-#1}{\strut#4}\enspace\textcolor{Hairline}{/}\enspace\Go{en-#1}{\itshape#5\strut}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\small\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vskip 2.2pt plus 1pt\Rule}
\newcommand{\VolNo}[1]{\ifcase#1\or I\or II\or III\fi}
\newcommand{\UseSymbol}[4]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #3}\hfill{\sffamily\footnotesize\VolNo{#1}, p.~#2\quad\Go{de-f-#1-#2}{German}\quad\Go{en-f-#1-#2}{English}}\par\smallskip{\small #4\par}\vskip 6pt\Rule\end{minipage}\par}
\newcommand{\Pg}[2]{\Go{en-f-#1-#2}{Vol.~\VolNo{#1}, p.~#2}}
\newcommand{\pg}[2]{\Go{en-f-#1-#2}{p.~#2}}
\newcommand{\SicMark}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Sic}[1]{\ifmmode\hbox{\SicMark{#1}}\else\SicMark{#1}\fi}
\newcommand{\Mis}[6]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\footnotesize\Dest{sic-#1}\parbox[t]{.095\linewidth}{\sffamily\Go{de-f-#2-#3}{\VolNo{#2}, \strut #3}}\parbox[t]{.285\linewidth}{\raggedright\strut #4\strut}\hspace{.01\linewidth}\parbox[t]{.285\linewidth}{\raggedright\strut #5\strut}\hfill\parbox[t]{.31\linewidth}{\raggedright\strut #6\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\renewcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Heinrich Weber}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{editions}{Second editions}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\quad\Go{translation}{Translation}}\kern4pt\Rule}}
\newcommand{\ContentsLine}{\hbox to\textwidth{\normalfont\sffamily\small\color{Ink}\Go{cover}{Title}\hfill\Go{list-1}{Volume I}\quad\Go{list-2}{Volume II}\quad\Go{list-3}{Volume III}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\quad\Go{translation}{Translation}\hfill\thepage}}
\def\ps@contents{\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\renewcommand{\ContentsFoot}{}
\makeatother
\newsavebox{\webercutbox}
\newcommand{\webercut}[1]{\sbox{\webercutbox}{$\displaystyle#1$}\vcenter{\hbox{\begin{tikzpicture}[x=\wd\webercutbox,y=\dimexpr\ht\webercutbox+\dp\webercutbox\relax,line width=.5pt,dash pattern=on .5pt off 1.4pt]
\node[inner sep=0pt,anchor=south west] at (0,0) {\usebox{\webercutbox}};
\draw (.03,.815)--(.175,.815)--(.175,.99) (.03,.61)--(.402,.61)--(.402,.99) (.03,.405)--(.61,.405)--(.61,.99);
\end{tikzpicture}}}}

\UnitName{de}{u-1-front}{Band I, Titel und Vorwort}
\UnitName{de}{u-1-toc}{Band I, Inhalt}
\UnitName{de}{u-1-intro}{Band I, Einleitung}
\UnitName{de}{c-1-1}{Band I, Abschnitt 1}
\UnitName{de}{c-1-2}{Band I, Abschnitt 2}
\UnitName{de}{c-1-3}{Band I, Abschnitt 3}
\UnitName{de}{c-1-4}{Band I, Abschnitt 4}
\UnitName{de}{c-1-5}{Band I, Abschnitt 5}
\UnitName{de}{c-1-6}{Band I, Abschnitt 6}
\UnitName{de}{c-1-7}{Band I, Abschnitt 7}
\UnitName{de}{c-1-8}{Band I, Abschnitt 8}
\UnitName{de}{c-1-9}{Band I, Abschnitt 9}
\UnitName{de}{c-1-10}{Band I, Abschnitt 10}
\UnitName{de}{c-1-11}{Band I, Abschnitt 11}
\UnitName{de}{c-1-12}{Band I, Abschnitt 12}
\UnitName{de}{c-1-13}{Band I, Abschnitt 13}
\UnitName{de}{c-1-14}{Band I, Abschnitt 14}
\UnitName{de}{c-1-15}{Band I, Abschnitt 15}
\UnitName{de}{c-1-16}{Band I, Abschnitt 16}
\UnitName{de}{c-1-17}{Band I, Abschnitt 17}
\UnitName{de}{c-1-18}{Band I, Abschnitt 18}
\UnitName{de}{u-1-corr}{Band I, Berichtigungen}
\UnitName{de}{u-2-front}{Band II, Titel und Vorwort}
\UnitName{de}{u-2-toc}{Band II, Inhalt}
\UnitName{de}{c-2-1}{Band II, Abschnitt 1}
\UnitName{de}{c-2-2}{Band II, Abschnitt 2}
\UnitName{de}{c-2-3}{Band II, Abschnitt 3}
\UnitName{de}{c-2-4}{Band II, Abschnitt 4}
\UnitName{de}{c-2-5}{Band II, Abschnitt 5}
\UnitName{de}{c-2-6}{Band II, Abschnitt 6}
\UnitName{de}{c-2-7}{Band II, Abschnitt 7}
\UnitName{de}{c-2-8}{Band II, Abschnitt 8}
\UnitName{de}{c-2-9}{Band II, Abschnitt 9}
\UnitName{de}{c-2-10}{Band II, Abschnitt 10}
\UnitName{de}{c-2-11}{Band II, Abschnitt 11}
\UnitName{de}{c-2-12}{Band II, Abschnitt 12}
\UnitName{de}{c-2-13}{Band II, Abschnitt 13}
\UnitName{de}{c-2-14}{Band II, Abschnitt 14}
\UnitName{de}{c-2-15}{Band II, Abschnitt 15}
\UnitName{de}{c-2-16}{Band II, Abschnitt 16}
\UnitName{de}{c-2-17}{Band II, Abschnitt 17}
\UnitName{de}{c-2-18}{Band II, Abschnitt 18}
\UnitName{de}{c-2-19}{Band II, Abschnitt 19}
\UnitName{de}{c-2-20}{Band II, Abschnitt 20}
\UnitName{de}{c-2-21}{Band II, Abschnitt 21}
\UnitName{de}{c-2-22}{Band II, Abschnitt 22}
\UnitName{de}{c-2-23}{Band II, Abschnitt 23}
\UnitName{de}{c-2-24}{Band II, Abschnitt 24}
\UnitName{de}{c-2-25}{Band II, Abschnitt 25}
\UnitName{de}{u-2-sup1}{Band II, Nachträge I}
\UnitName{de}{u-2-sup2}{Band II, Nachträge II}
\UnitName{de}{u-2-index}{Band II, Register}
\UnitName{de}{u-2-corr}{Band II, Berichtigungen}
\UnitName{de}{u-3-front}{Band III, Titel und Vorwort}
\UnitName{de}{u-3-toc}{Band III, Inhalt}
\UnitName{de}{c-3-1}{Band III, Abschnitt 1}
\UnitName{de}{c-3-2}{Band III, Abschnitt 2}
\UnitName{de}{c-3-3}{Band III, Abschnitt 3}
\UnitName{de}{c-3-4}{Band III, Abschnitt 4}
\UnitName{de}{c-3-5}{Band III, Abschnitt 5}
\UnitName{de}{c-3-6}{Band III, Abschnitt 6}
\UnitName{de}{c-3-7}{Band III, Abschnitt 7}
\UnitName{de}{c-3-8}{Band III, Abschnitt 8}
\UnitName{de}{c-3-9}{Band III, Abschnitt 9}
\UnitName{de}{c-3-10}{Band III, Abschnitt 10}
\UnitName{de}{c-3-11}{Band III, Abschnitt 11}
\UnitName{de}{c-3-12}{Band III, Abschnitt 12}
\UnitName{de}{c-3-13}{Band III, Abschnitt 13}
\UnitName{de}{c-3-14}{Band III, Abschnitt 14}
\UnitName{de}{c-3-15}{Band III, Abschnitt 15}
\UnitName{de}{c-3-16}{Band III, Abschnitt 16}
\UnitName{de}{c-3-17}{Band III, Abschnitt 17}
\UnitName{de}{c-3-18}{Band III, Abschnitt 18}
\UnitName{de}{c-3-19}{Band III, Abschnitt 19}
\UnitName{de}{c-3-20}{Band III, Abschnitt 20}
\UnitName{de}{c-3-21}{Band III, Abschnitt 21}
\UnitName{de}{c-3-22}{Band III, Abschnitt 22}
\UnitName{de}{c-3-23}{Band III, Abschnitt 23}
\UnitName{de}{c-3-24}{Band III, Abschnitt 24}
\UnitName{de}{c-3-25}{Band III, Abschnitt 25}
\UnitName{de}{c-3-26}{Band III, Abschnitt 26}
\UnitName{de}{c-3-27}{Band III, Abschnitt 27}
\UnitName{de}{u-3-tab}{Band III, Tabellen}
\UnitName{de}{u-3-index}{Band III, Register}
\UnitName{de}{u-3-corr}{Band III, Berichtigungen}
\UnitName{en}{u-1-front}{Volume I, Title and preface}
\UnitName{en}{u-1-toc}{Volume I, Contents}
\UnitName{en}{u-1-intro}{Volume I, Introduction}
\UnitName{en}{c-1-1}{Volume I, Chapter 1}
\UnitName{en}{c-1-2}{Volume I, Chapter 2}
\UnitName{en}{c-1-3}{Volume I, Chapter 3}
\UnitName{en}{c-1-4}{Volume I, Chapter 4}
\UnitName{en}{c-1-5}{Volume I, Chapter 5}
\UnitName{en}{c-1-6}{Volume I, Chapter 6}
\UnitName{en}{c-1-7}{Volume I, Chapter 7}
\UnitName{en}{c-1-8}{Volume I, Chapter 8}
\UnitName{en}{c-1-9}{Volume I, Chapter 9}
\UnitName{en}{c-1-10}{Volume I, Chapter 10}
\UnitName{en}{c-1-11}{Volume I, Chapter 11}
\UnitName{en}{c-1-12}{Volume I, Chapter 12}
\UnitName{en}{c-1-13}{Volume I, Chapter 13}
\UnitName{en}{c-1-14}{Volume I, Chapter 14}
\UnitName{en}{c-1-15}{Volume I, Chapter 15}
\UnitName{en}{c-1-16}{Volume I, Chapter 16}
\UnitName{en}{c-1-17}{Volume I, Chapter 17}
\UnitName{en}{c-1-18}{Volume I, Chapter 18}
\UnitName{en}{u-1-corr}{Volume I, Corrections}
\UnitName{en}{u-2-front}{Volume II, Title and preface}
\UnitName{en}{u-2-toc}{Volume II, Contents}
\UnitName{en}{c-2-1}{Volume II, Chapter 1}
\UnitName{en}{c-2-2}{Volume II, Chapter 2}
\UnitName{en}{c-2-3}{Volume II, Chapter 3}
\UnitName{en}{c-2-4}{Volume II, Chapter 4}
\UnitName{en}{c-2-5}{Volume II, Chapter 5}
\UnitName{en}{c-2-6}{Volume II, Chapter 6}
\UnitName{en}{c-2-7}{Volume II, Chapter 7}
\UnitName{en}{c-2-8}{Volume II, Chapter 8}
\UnitName{en}{c-2-9}{Volume II, Chapter 9}
\UnitName{en}{c-2-10}{Volume II, Chapter 10}
\UnitName{en}{c-2-11}{Volume II, Chapter 11}
\UnitName{en}{c-2-12}{Volume II, Chapter 12}
\UnitName{en}{c-2-13}{Volume II, Chapter 13}
\UnitName{en}{c-2-14}{Volume II, Chapter 14}
\UnitName{en}{c-2-15}{Volume II, Chapter 15}
\UnitName{en}{c-2-16}{Volume II, Chapter 16}
\UnitName{en}{c-2-17}{Volume II, Chapter 17}
\UnitName{en}{c-2-18}{Volume II, Chapter 18}
\UnitName{en}{c-2-19}{Volume II, Chapter 19}
\UnitName{en}{c-2-20}{Volume II, Chapter 20}
\UnitName{en}{c-2-21}{Volume II, Chapter 21}
\UnitName{en}{c-2-22}{Volume II, Chapter 22}
\UnitName{en}{c-2-23}{Volume II, Chapter 23}
\UnitName{en}{c-2-24}{Volume II, Chapter 24}
\UnitName{en}{c-2-25}{Volume II, Chapter 25}
\UnitName{en}{u-2-sup1}{Volume II, Supplements I}
\UnitName{en}{u-2-sup2}{Volume II, Supplements II}
\UnitName{en}{u-2-index}{Volume II, Index}
\UnitName{en}{u-2-corr}{Volume II, Corrections}
\UnitName{en}{u-3-front}{Volume III, Title and preface}
\UnitName{en}{u-3-toc}{Volume III, Contents}
\UnitName{en}{c-3-1}{Volume III, Chapter 1}
\UnitName{en}{c-3-2}{Volume III, Chapter 2}
\UnitName{en}{c-3-3}{Volume III, Chapter 3}
\UnitName{en}{c-3-4}{Volume III, Chapter 4}
\UnitName{en}{c-3-5}{Volume III, Chapter 5}
\UnitName{en}{c-3-6}{Volume III, Chapter 6}
\UnitName{en}{c-3-7}{Volume III, Chapter 7}
\UnitName{en}{c-3-8}{Volume III, Chapter 8}
\UnitName{en}{c-3-9}{Volume III, Chapter 9}
\UnitName{en}{c-3-10}{Volume III, Chapter 10}
\UnitName{en}{c-3-11}{Volume III, Chapter 11}
\UnitName{en}{c-3-12}{Volume III, Chapter 12}
\UnitName{en}{c-3-13}{Volume III, Chapter 13}
\UnitName{en}{c-3-14}{Volume III, Chapter 14}
\UnitName{en}{c-3-15}{Volume III, Chapter 15}
\UnitName{en}{c-3-16}{Volume III, Chapter 16}
\UnitName{en}{c-3-17}{Volume III, Chapter 17}
\UnitName{en}{c-3-18}{Volume III, Chapter 18}
\UnitName{en}{c-3-19}{Volume III, Chapter 19}
\UnitName{en}{c-3-20}{Volume III, Chapter 20}
\UnitName{en}{c-3-21}{Volume III, Chapter 21}
\UnitName{en}{c-3-22}{Volume III, Chapter 22}
\UnitName{en}{c-3-23}{Volume III, Chapter 23}
\UnitName{en}{c-3-24}{Volume III, Chapter 24}
\UnitName{en}{c-3-25}{Volume III, Chapter 25}
\UnitName{en}{c-3-26}{Volume III, Chapter 26}
\UnitName{en}{c-3-27}{Volume III, Chapter 27}
\UnitName{en}{u-3-tab}{Volume III, Tables}
\UnitName{en}{u-3-index}{Volume III, Index}
\UnitName{en}{u-3-corr}{Volume III, Corrections}

\input{figures}

\usepackage{onepass}
\begin{document}
\Drop{cover}{0}{Heinrich Weber}
\noindent\Series{READING EDITION IN GERMAN AND ENGLISH}\hfill{\sffamily\small\color{Sea}1895\enspace–\enspace1908}\par
\vspace*{9mm}
\noindent{\LARGE\color{Ink}Heinrich Weber}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Lehrbuch der Algebra\par}
\vskip 5mm
\noindent{\Large\color{Ink}Textbook of Algebra}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Three volumes: equations, determinants, roots and Galois theory; groups, invariants and algebraic numbers; elliptic functions, complex multiplication and algebraic functions. With 30 figures.\par}
\vskip 8mm
\begingroup
\newcommand{\VolumeChoice}[4]{\par\vskip 9pt\noindent\hbox to\linewidth{\vbox{\hsize=.62\linewidth\raggedright\noindent{\fontsize{17}{21}\selectfont\color{Ink}Volume #1}\enspace{\sffamily\small\color{Sea}#2}\par\vskip 3pt\noindent{\color{Ink}#3}\par}%
\hfil\raisebox{3pt}{\large\sffamily\Go{de-u-#4-front}{German\enspace\PageFor{de-u-#4-front}}\qquad\Go{en-u-#4-front}{English\enspace\PageFor{en-u-#4-front}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\hfill{\sffamily\small\color{Ink}pages of this PDF}\par\vskip 7pt\Rule
\VolumeChoice{I}{1895}{Foundations, roots of equations, algebraic quantities}{1}
\VolumeChoice{II}{1896}{Groups, linear groups, applications of group theory, algebraic numbers}{2}
\VolumeChoice{III}{1908}{Elliptic functions, quadratic fields, complex multiplication, class fields, algebraic functions}{3}
\endgroup
\vskip 8mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Volume I, chapter by chapter}\par\smallskip
\Go{list-2}{Volume II, chapter by chapter}\par\smallskip
\Go{list-3}{Volume III, chapter by chapter}\par\smallskip
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{editions}{Sections of the second editions}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par\smallskip
\Go{translation}{How the English was made}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The German text was transcribed by AI from scans of the print. The English is an AI translation of the whole work, made anew in December 2026. The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Tables of contents of Volume III contributed by Maxim Leyenson}\par\vskip 3pt
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}
\Drop{list-1}{0}{Contents of Volume I}
\Banner{CONTENTS}{Volume I\enspace{\Large 1895}}
\CHead{Chapter}
\CRow{u-1-front}{}{III–VII}{Titel und Vorwort}{Title page and preface}
\CRow{u-1-toc}{}{IX–XV}{Inhaltsverzeichnis des Buches}{Weber's table of contents}
\CRow{u-1-intro}{}{1–20}{Einleitung}{Introduction}
\BRow{Erstes Buch. Die Grundlagen}{First Book. The foundations}
\CRow{c-1-1}{1}{§§ 1–17}{Rationale Functionen}{Rational functions}
\CRow{c-1-2}{2}{§§ 18–29}{Determinanten}{Determinants}
\CRow{c-1-3}{3}{§§ 30–40}{Die Wurzeln algebraischer Gleichungen}{The roots of algebraic equations}
\CRow{c-1-4}{4}{§§ 41–54}{Symmetrische Functionen}{Symmetric functions}
\CRow{c-1-5}{5}{§§ 55–67}{Lineare Transformation}{Linear transformation}
\CRow{c-1-6}{6}{§§ 68–75}{Tschirnhausen-Transformation}{Tschirnhausen transformation}
\BRow{Zweites Buch. Die Wurzeln}{Second Book. The roots}
\CRow{c-1-7}{7}{§§ 76–84}{Realität der Wurzeln}{Reality of the roots}
\CRow{c-1-8}{8}{§§ 85–98}{Der Sturm'sche Lehrsatz}{Sturm's theorem}
\CRow{c-1-9}{9}{§§ 99–107}{Abschätzung der Wurzeln}{Estimation of the roots}
\CRow{c-1-10}{10}{§§ 108–114}{Genäherte Berechnung der Wurzeln}{Approximate calculation of the roots}
\CRow{c-1-11}{11}{§§ 115–130}{Kettenbrüche}{Continued fractions}
\CRow{c-1-12}{12}{§§ 131–138}{Theorie der Einheitswurzeln}{The theory of roots of unity}
\BRow{Drittes Buch. Algebraische Grössen}{Third Book. Algebraic quantities}
\CRow{c-1-13}{13}{§§ 139–151}{Die Galois'sche Theorie}{Galois theory}
\CRow{c-1-14}{14}{§§ 152–158}{Anwendung der Permutationsgruppen auf Gleichungen}{Application of permutation groups to equations}
\CRow{c-1-15}{15}{§§ 159–166}{Cyklische Gleichungen}{Cyclic equations}
\CRow{c-1-16}{16}{§§ 167–174}{Kreistheilung}{Cyclotomy}
\CRow{c-1-17}{17}{§§ 175–182}{Algebraische Auflösung von Gleichungen}{Algebraic solution of equations}
\CRow{c-1-18}{18}{§§ 183–188}{Wurzeln metacyklischer Gleichungen}{Roots of metacyclic equations}
\CRow{u-1-corr}{}{654}{Berichtigungen}{Corrections}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents of Volume II}
\Banner{CONTENTS}{Volume II\enspace{\Large 1896}}
\CHead{Chapter}
\CRow{u-2-front}{}{III–V}{Titel und Vorwort}{Title page and preface}
\CRow{u-2-toc}{}{VII–XIV}{Inhaltsverzeichnis des Buches}{Weber's table of contents}
\BRow{Erstes Buch. Gruppen}{First Book. Groups}
\CRow{c-2-1}{1}{§§ 1–8}{Allgemeine Gruppentheorie}{General group theory}
\CRow{c-2-2}{2}{§§ 9–16}{Abel'sche Gruppen}{Abelian groups}
\CRow{c-2-3}{3}{§§ 17–22}{Die Gruppe der Kreistheilungskörper}{The group of cyclotomic fields}
\CRow{c-2-4}{4}{§§ 23–26}{Cubische und biquadratische Abel'sche Körper}{Cubic and biquadratic Abelian fields}
\CRow{c-2-5}{5}{§§ 27–36}{Constitution der allgemeinen Gruppen}{Constitution of general groups}
\BRow{Zweites Buch. Lineare Gruppen}{Second Book. Linear groups}
\CRow{c-2-6}{6}{§§ 37–47}{Gruppen linearer Substitutionen}{Groups of linear substitutions}
\CRow{c-2-7}{7}{§§ 48–54}{Gruppen binärer linearer Substitutionen}{Groups of binary linear substitutions}
\CRow{c-2-8}{8}{§§ 55–62}{Die Polyëdergruppen}{The polyhedral groups}
\CRow{c-2-9}{9}{§§ 63–72}{Congruenzgruppen}{Congruence groups}
\BRow{Drittes Buch. Anwendungen der Gruppentheorie}{Third Book. Applications of group theory}
\CRow{c-2-10}{10}{§§ 73–84}{Allgemeine Theorie der metacyklischen Gleichungen}{General theory of metacyclic equations}
\CRow{c-2-11}{11}{§§ 85–94}{Die Wendepunkte einer Curve dritter Ordnung}{The points of inflection of a curve of the third order}
\CRow{c-2-12}{12}{§§ 95–105}{Die Doppeltangenten einer Curve vierter Ordnung}{The double tangents of a curve of the fourth order}
\CRow{c-2-13}{13}{§§ 106–114}{Allgemeine Theorie der Gleichung fünften Grades}{General theory of the equation of the fifth degree}
\CRow{c-2-14}{14}{§§ 115–124}{Gruppen linearer ternärer Substitutionen}{Groups of linear ternary substitutions}
\CRow{c-2-15}{15}{§§ 125–131}{Das Formenproblem der Gruppe $G_{168}$ und die Theorie der Gleichungen siebenten Grades}{The form problem of the group $G_{168}$ and the theory of equations of the seventh degree}
\BRow{Viertes Buch. Algebraische Zahlen}{Fourth Book. Algebraic numbers}
\CRow{c-2-16}{16}{§§ 132–143}{Zahlen und Functionale eines algebraischen Körpers}{Numbers and functionals of an algebraic field}
\CRow{c-2-17}{17}{§§ 144–154}{Theorie der algebraischen Körper}{Theory of algebraic fields}
\CRow{c-2-18}{18}{§§ 155–158}{Discriminanten}{Discriminants}
\CRow{c-2-19}{19}{§§ 159–163}{Beziehungen eines Körpers auf seine Theiler}{Relations of a field to its divisors}
\CRow{c-2-20}{20}{§§ 164–168}{Quadratische Körper}{Quadratic fields}
\CRow{c-2-21}{21}{§§ 169–178}{Kreistheilungskörper}{Cyclotomic fields}
\CRow{c-2-22}{22}{§§ 179–184}{Abel'sche Körper und Kreistheilungskörper}{Abelian fields and cyclotomic fields}
\CRow{c-2-23}{23}{§§ 185–192}{Classenzahl}{Class number}
\CRow{c-2-24}{24}{§§ 193–202}{Classenzahl der Kreistheilungskörper}{Class number of the cyclotomic fields}
\CRow{c-2-25}{25}{§§ 203–207}{Transcendente Zahlen}{Transcendental numbers}
\CRow{u-2-sup1}{}{768–776}{Nachtrag I. Irreducibilität der Kreistheilungsgleichung}{Supplement I. Irreducibility of the cyclotomic equation}
\CRow{u-2-sup2}{}{777–784}{Nachtrag II. Die Irreducibilität der Kreistheilungsgleichung und der Satz über die in einer Linearform enthaltenen Primzahlen}{Supplement II. The irreducibility of the cyclotomic equation and the theorem on the primes contained in a linear form}
\CRow{u-2-index}{}{785–794}{Register}{Index}
\CRow{u-2-corr}{}{795–796}{Berichtigungen}{Corrections}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Contents of Volume III}
\Banner{CONTENTS}{Volume III\enspace{\Large 1908}}
\CHead{Chapter}
\CRow{u-3-front}{}{II–VIII}{Titel und Vorwort}{Title page and preface}
\CRow{u-3-toc}{}{IX–XVI}{Inhaltsverzeichnis des Buches}{Weber's table of contents}
\BRow{Erstes Buch. Analytischer Teil}{First Book. Analytic part}
\CRow{c-3-1}{1}{§§ 1–14}{Die elliptischen Integrale}{The elliptic integrals}
\CRow{c-3-2}{2}{§§ 15–26}{Theta-Funktionen}{Theta functions}
\CRow{c-3-3}{3}{§§ 27–40}{Transformation der Theta-Funktionen}{Transformation of the theta functions}
\CRow{c-3-4}{4}{§§ 41–50}{Die elliptischen Funktionen}{The elliptic functions}
\CRow{c-3-5}{5}{§§ 51–56}{Die Modulfunktionen}{The modular functions}
\CRow{c-3-6}{6}{§§ 57–65}{Multiplikation und Teilung der elliptischen Funktionen}{Multiplication and division of the elliptic functions}
\CRow{c-3-7}{7}{§§ 66–77}{Theorie der Transformationsgleichungen}{Theory of the transformation equations}
\CRow{c-3-8}{8}{§§ 78–83}{Die Gruppe der Transformationsgleichungen und die Gleichung 5ten Grades}{The group of the transformation equations and the equation of degree 5}
\BRow{Zweites Buch. Quadratische Körper}{Second Book. Quadratic fields}
\CRow{c-3-9}{9}{§§ 84–86}{Diskriminante}{Discriminant}
\CRow{c-3-10}{10}{§§ 87–89}{Algebraische Zahlen und Formen}{Algebraic numbers and forms}
\CRow{c-3-11}{11}{§§ 90–95}{Ideale in quadratischen Körpern}{Ideals in quadratic fields}
\CRow{c-3-12}{12}{§§ 96–97}{Ordnungen im quadratischen Körper}{Orders in the quadratic field}
\CRow{c-3-13}{13}{§§ 98–100}{Äquivalenz nach Zahlgruppen}{Equivalence with respect to number groups}
\CRow{c-3-14}{14}{§§ 101–102}{Komposition der Formen und Ideale}{Composition of forms and ideals}
\CRow{c-3-15}{15}{§§ 103–109}{Geschlechter der quadratischen Formen}{Genera of the quadratic forms}
\CRow{c-3-16}{16}{§§ 110–113}{Klassenzahl in quadratischen Körpern}{Class number in quadratic fields}
\BRow{Drittes Buch. Komplexe Multiplikation}{Third Book. Complex multiplication}
\CRow{c-3-17}{17}{§§ 114–119}{Elliptische Funktionen und quadratische Formen}{Elliptic functions and quadratic forms}
\CRow{c-3-18}{18}{§§ 120–124}{Galoissche Gruppe der Klassengleichung}{Galois group of the class equation}
\CRow{c-3-19}{19}{§§ 125–133}{Berechnung der Klasseninvarianten}{Calculation of the class invariants}
\CRow{c-3-20}{20}{§§ 134–139}{Die Multiplikatorgleichung in der komplexen Multiplikation}{The multiplier equation in complex multiplication}
\CRow{c-3-21}{21}{§§ 140–144}{Die Normen der Klasseninvarianten $f(\omega)$}{The norms of the class invariants $f(\omega)$}
\CRow{c-3-22}{22}{§§ 145–149}{Cayleys Entwickelung der Modulfunktionen}{Cayley's expansion of the modular functions}
\BRow{Viertes Buch. Klassenkörper}{Fourth Book. Class fields}
\CRow{c-3-23}{23}{§§ 150–169}{Der Teilungskörper}{The division field}
\BRow{Fünftes Buch. Algebraische Funktionen}{Fifth Book. Algebraic functions}
\CRow{c-3-24}{24}{§§ 170–176}{Algebraische Funktionen einer Variablen}{Algebraic functions of one variable}
\CRow{c-3-25}{25}{§§ 177–186}{Funktionale}{Functionals}
\CRow{c-3-26}{26}{§§ 187–196}{Zahlenwerte der algebraischen Funktionen}{Numerical values of the algebraic functions}
\CRow{c-3-27}{27}{§§ 197–201}{Algebraische und Abelsche Differentiale}{Algebraic and Abelian differentials}
\CRow{u-3-tab}{}{709–726}{Tabellen I bis VI}{Tables I to VI}
\CRow{u-3-index}{}{727–731}{Register}{Index}
\CRow{u-3-corr}{}{732–733}{Berichtigungen}{Corrections}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\csname L@de@words\endcsname\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=de-u-1-front,level=0]{German text, AI-transcribed}
\selectlanguage{ngerman}
\bookmark[dest=de-u-1-front,level=1]{Band I (1895)}%
\UnitStart{u-1-front}{1}{Titel und Vorwort}{Band I, Titel und Vorwort}
\TitleLeaf{page}{\begin{center}\NFolio{1}{III}{\LARGE \Wide{LEHRBUCH}}\\[10pt]
{\small DER}\\[10pt]
{\Huge \Wide{ALGEBRA.}}\\[17pt]
{\small VON}\\[10pt]
{\LARGE HEINRICH WEBER,}\\[3pt]
{\footnotesize PROFESSOR DER MATHEMATIK AN DER UNIVERSITÄT GÖTTINGEN.}\\[14pt]
\rule{3cm}{0.4pt}\\[20pt]
{\large \Wide{IN ZWEI BÄNDEN.}}\\[14pt]
{\large \textbf{ERSTER BAND.}}\\[14pt]
\rule{2.5cm}{0.4pt}\\[17pt]
{\small \Wide{MIT 28 EINGEDRUCKTEN ABBILDUNGEN.}}\\[20pt]
\rule{.62\linewidth}{.6pt}\\[10pt]
{\large BRAUNSCHWEIG,}\\[3pt]
{\small DRUCK UND VERLAG VON FRIEDRICH VIEWEG UND SOHN.}\\[3pt]
{\large \Wide{1895.}}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{1}{IV}\rule{.36\linewidth}{0.4pt}\\[4pt]
\Wide{Alle Rechte vorbehalten}.\\[1pt]
\rule{.36\linewidth}{0.4pt}
\end{center}}
\PrefaceHead{VORWORT.}
\NFolio{1}{V}Bei der Entwickelung, welche die Algebra in den letzten Jahrzehnten genommen hat, dürfte eine zusammenfassende Darstellung und Verknüpfung der verschiedenen theoretischen Betrachtungen und mannigfachen Anwendungen auch nach dem für seine Zeit trefflichen Lehrbuch von Serret nützlich sein.

Seit Jahren hege ich den Plan eines solchen Unternehmens, das ja gross und weitaussehend erschien, und mancherlei Vorarbeiten erforderte. Erst nachdem ich in Universitätsvorlesungen mehrmals das Gebiet im Ganzen durchwandert und einzelne Theile specieller behandelt hatte, entschloss ich mich, an die Ausführung des Werkes zu gehen, von dem jetzt der erste Band vollendet vorliegt.

Es war meine Absicht, ein Lehrbuch zu geben, das, ohne viel Vorkenntnisse vorauszusetzen, den Leser in die moderne Algebra einführen und auch zu den höheren und schwierigeren Partien hinführen sollte, in denen das Interesse an dem Gegenstande erst recht lebendig wird. Dabei sollten die erforderlichen Hülfsmittel, die elementaren sowohl als die höheren, aus dem Gange der Entwickelung selbst abgeleitet werden, um die Darstellung von anderen Lehrbüchern möglichst unabhängig zu machen.

Zwei Dinge sind es, die für die neueste Entwickelung der Algebra ganz besonders von Bedeutung geworden sind; das ist auf der einen Seite die immer mehr zur Herrschaft gelangende Gruppentheorie, deren ordnender und klärender Einfluss überall zu spüren ist, und sodann das Eingreifen der Zahlentheorie.
\NFolio{1}{VI}Wenn auch die Algebra zum Theil über die Zahlentheorie hinausgeht, und in andere Gebiete, z.~B. die Functionentheorie oder in ihren Anwendungen auch in die Geometrie hinüber greift, so ist doch die Zahlenlehre immer das vorzüglichste Beispiel für alle algebraischen Betrachtungen, und die Fragen der Zahlentheorie, die heute im Vordergrund des Interesses stehen, sind vorwiegend algebraischer Natur. Hierdurch war der Weg bezeichnet, den ich in meiner Arbeit zu gehen hatte.

Der grosse Stoff ist in zwei Bände vertheilt. Der erste Band enthält den elementaren Theil der Algebra, den man mit einem hergebrachten Ausdruck als \emph{Buchstabenrechnung} bezeichnen kann, sodann die Vorschriften über die numerische Berechnung der Gleichungswurzeln und die Anfänge der Galois'schen Theorie.

Der zweite Band, der dem ersten hoffentlich in kurzer Zeit folgen wird, soll die allgemeine Theorie der endlichen Gruppen, die Theorie der linearen Substitutionsgruppen und Anwendungen auf verschiedene einzelne Probleme bringen, und soll abschliessen mit der Theorie der algebraischen Zahlen, wo der Versuch gemacht ist, die verschiedenen Gesichtspunkte, unter denen diese Theorie bisher betrachtet worden ist, zu vereinigen.

Endlich soll der zweite Band ein alphabetisches Register über beide Bände bringen.

Wie es bei einer Disciplin, die in rascher Entwickelung begriffen ist, und an der von den verschiedensten Seiten gearbeitet wird, nicht anders sein kann, ist auch in der Algebra der Sprachgebrauch und die Bezeichnungsweise sehr mannigfaltig und häufig nicht übereinstimmend. Dadurch wird eine einheitliche Darstellung und das Eindringen in die verschiedenen Arbeiten sehr erschwert.

Ich habe mich daher bemüht, eine möglichst zweckmässige Ausdrucksweise einheitlich beizubehalten, und habe mich dabei vielfach mit Fachgenossen berathen. Ich darf die Hoffnung aussprechen, dadurch zur Befestigung einer einheitlichen Terminologie beigetragen zu haben.

Die Literaturnachweisungen und historischen Notizen, die in dem Buche gegeben sind, machen in keiner Weise den Anspruch auf Vollständigkeit, wenn ich auch bemüht gewesen bin,
\NFolio{1}{VII}nach Möglichkeit die wichtigsten Quellen und literarischen Hülfsmittel an geeigneter Stelle zu erwähnen.

Es ist mir eine angenehme Pflicht, so manchem Freunde und Collegen, der an dem Fortschreiten meiner Arbeit regen und thatkräftigen Antheil genommen hat, hier meinen Dank auszusprechen. Zuerst gilt dieser Dank meinem Freunde Dedekind für seine treue Hülfe bei der Correctur, und wenn er auch auf den Plan und die Ausführung meines Werkes keinen Einfluss ausgeübt hat, so möchte ich doch nicht unerwähnt lassen, dass ich schon vor vielen Jahren durch ein Heft einer Vorlesung, die er im Winter 1857/58 in Göttingen über höhere Algebra, insbesondere über die Theorie von Galois gehalten hat, ein noch lebhafteres Interesse für diese Theorie gewonnen habe, die vordem auf unseren Hochschulen in solcher Vollständigkeit wohl noch nicht vorgetragen war.

Auch der mannigfachen Anregung und Belehrung habe ich hier zu gedenken, die ich meinem Freund und Collegen F.~Klein verdanke, der das Fortschreiten der Arbeit mit regstem Interesse begleitet hat und dessen sachkundiger, stets bereitwilligst gegebener Rath in manchen Theilen des Buches von grossem Einfluss gewesen ist.

Ich kann hier nicht alle Fachgenossen und Freunde namhaft machen, die mich durch ihren Rath unterstützt haben, wie der Leser an den betreffenden Stellen finden wird. Aber der Herren E.~Hess in Marburg, Fr.~Meyer in Clausthal, R.~Fricke in Braunschweig, die durch kundige und sorgfältige Ausführung der mühevollen Correctur der Druckbogen Genauigkeit und Richtigkeit des Textes gefördert haben, muss ich hier noch gedenken.

Endlich gilt mein Dank der Verlagsbuchhandlung, die durch bereitwilliges Eingehen auf meine Wünsche, durch Sorgfalt in Druck und Ausstattung wesentlich zum Gelingen des Ganzen beigetragen hat.

\smallskip

Göttingen, im November 1894.

\smallskip

\Signed{Der Verfasser.}

\UnitStart{u-1-toc}{1}{Inhaltsverzeichnis des Buches}{Band I, Inhalt}
\TocHead{\NFolio{1}{IX}Inhalt des ersten Bandes.}
\TocLine{1}{Einleitung}{1}
\TocBook{Erstes Buch.}{Die Grundlagen.}
\TocChap{Erster Abschnitt.}{Rationale Functionen.}{c-1-1}
\TocSec{1}{1}{Ganze Functionen}{23}
\TocSec{1}{2}{Ein Satz von Gauss}{25}
\TocSec{1}{3}{Division}{27}
\TocSec{1}{4}{Theilung durch eine lineare Function}{30}
\TocSec{1}{5}{Gebrochene Functionen; Theilbarkeit}{32}
\TocSec{1}{6}{Grösster gemeinschaftlicher Theiler}{34}
\TocSec{1}{7}{Producte linearer Factoren}{39}
\TocSec{1}{8}{Der binomische Lehrsatz}{42}
\TocSec{1}{9}{Interpolation}{44}
\TocSec{1}{10}{Lösung des Interpolationsproblems durch die Differenzen}{46}
\TocSec{1}{11}{Arithmetische Reihen höherer Ordnung}{47}
\TocSec{1}{12}{Der polynomische Lehrsatz}{50}
\TocSec{1}{13}{Derivirte Functionen}{51}
\TocSec{1}{14}{Derivirte eines Productes}{54}
\TocSec{1}{15}{Ganze Functionen mehrerer Veränderlicher: Formen}{56}
\TocSec{1}{16}{Die Derivirten von Functionen mehrerer Variablen}{59}
\TocSec{1}{17}{Das Euler'sche Theorem über homogene Functionen}{62}
\TocChap{Zweiter Abschnitt.}{Determinanten.}{c-1-2}
\TocSec{1}{18}{Permutationen von $n$ Elementen}{64}
\TocSec{1}{19}{Permutationen erster und zweiter Art}{65}
\TocSec{1}{20}{Determinanten}{68}
\TocSec{1}{21}{Hauptsätze über Determinanten}{70}
\TocSec{1}{22}{\NFolio{1}{X}Unterdeterminanten}{72}
\TocSec{1}{23}{Die Unterdeterminanten im weiteren Sinne}{77}
\TocSec{1}{24}{Lineare homogene Gleichungen}{81}
\TocSec{1}{25}{Elimination aus linearen Gleichungen}{87}
\TocSec{1}{26}{Unhomogene lineare Gleichungen}{89}
\TocSec{1}{27}{Multiplikation von Determinanten}{92}
\TocSec{1}{28}{Determinanten der Unterdeterminanten}{95}
\TocSec{1}{29}{Interpolation}{98}
\TocChap{Dritter Abschnitt.}{Die Wurzeln algebraischer Gleichungen.}{c-1-3}
\TocSec{1}{30}{Begriff der Wurzeln. Mehrfache Wurzeln}{101}
\TocSec{1}{31}{Stetigkeit ganzer Functionen}{103}
\TocSec{1}{32}{Vorzeichenwechsel von $f(x)$. Wurzeln von Gleichungen ungeraden Grades und von reinen Gleichungen}{107}
\TocSec{1}{33}{Lösung reiner Gleichungen durch trigonometrische Functionen}{111}
\TocSec{1}{34}{Befreiung einer Gleichung vom zweiten Gliede}{114}
\TocSec{1}{35}{Cubische Gleichungen. Cardanische Formel}{116}
\TocSec{1}{36}{Der Cayley'sche Ausdruck der Cardanischen Formel}{118}
\TocSec{1}{37}{Die biquadratischen Gleichungen}{119}
\TocSec{1}{38}{Beweis des Fundamentalsatzes der Algebra}{121}
\TocSec{1}{39}{Algorithmus zur Berechnung der Wurzeln}{127}
\TocSec{1}{40}{Stetigkeit der Wurzeln}{132}
\TocChap{Vierter Abschnitt.}{Symmetrische Functionen.}{c-1-4}
\TocSec{1}{41}{Begriff der symmetrischen Functionen. Symmetrische Grundfunctionen}{138}
\TocSec{1}{42}{Die Potenzsummen}{140}
\TocSec{1}{43}{Beweis des Hauptsatzes für zwei Variable}{143}
\TocSec{1}{44}{Allgemeiner Beweis des Hauptsatzes}{144}
\TocSec{1}{45}{Zweiter Beweis des Satzes von den symmetrischen Functionen}{147}
\TocSec{1}{46}{Discriminanten}{150}
\TocSec{1}{47}{Discriminanten der Formen dritter und vierter Ordnung}{153}
\TocSec{1}{48}{Resultanten}{156}
\TocSec{1}{49}{Elimination. Theorem von Bezout}{159}
\TocSec{1}{50}{Elimination aus mehreren Gleichungen}{161}
\TocSec{1}{51}{Zerlegbare und unzerlegbare Functionen}{164}
\TocSec{1}{52}{Tschirnhausen-Transformation}{170}
\TocSec{1}{53}{Anwendung auf die cubischen und biquadratischen Gleichungen}{173}
\TocSec{1}{54}{Die Tschirnhausen-Transformation der Gleichung 5\textsuperscript{ten} Grades}{175}
\TocChap{Fünfter Abschnitt.}{Lineare Transformation. Invarianten.}{c-1-5}
\TocSec{1}{55}{Lineare Tansformation}{178}
\TocSec{1}{56}{Quadratische Formen}{179}
\TocSec{1}{57}{\NFolio{1}{XI}Transformation der quadratischen Formen in eine Summe von Quadraten}{181}
\TocSec{1}{58}{Trägheitsgesetz der quadratischen Formen}{183}
\TocSec{1}{59}{Transformation von Formen $n^{\text{ten}}$ Grades}{185}
\TocSec{1}{60}{Invarianten und Covarianten}{186}
\TocSec{1}{61}{Lineare Transformation der binären Formen}{189}
\TocSec{1}{62}{Binäre cubische Formen}{192}
\TocSec{1}{63}{Das volle Formensystem der binären cubischen Form}{196}
\TocSec{1}{64}{Biquadratische Formen}{199}
\TocSec{1}{65}{Auflösung der biquadratischen Gleichung}{201}
\TocSec{1}{66}{Die Covarianten}{203}
\TocSec{1}{67}{Das volle Invariantensystem der binären biquadratischen Form}{206}
\TocChap{Sechster Abschnitt.}{Tschirnhausen-Transformation.}{c-1-6}
\TocSec{1}{68}{Die Hermite'sche Form der Tschirnhausen-Transformation}{210}
\TocSec{1}{69}{Invarianteneigenschaft der Tschirnhausen-Transformation}{212}
\TocSec{1}{70}{Ausführungen über den Hermite'schen Satz}{215}
\TocSec{1}{71}{Transformation der cubischen Gleichung}{219}
\TocSec{1}{72}{Allgemeine Ausführung der Transformation}{223}
\TocSec{1}{73}{Die Bezoutiante}{225}
\TocSec{1}{74}{Transformation der Gleichung fünften Grades}{230}
\TocSec{1}{75}{Normalform der Gleichung fünften Grades}{233}
\TocBook{Zweites Buch.}{Die Wurzeln.}
\TocChap{Siebenter Abschnitt.}{Realität der Wurzeln.}{c-1-7}
\TocSec{1}{76}{Allgemeines über Realität von Gleichungswurzeln und über Discriminanten}{241}
\TocSec{1}{77}{Discussion der quadratischen und cubischen Gleichung}{243}
\TocSec{1}{78}{Discussion der biquadratischen Gleichung}{246}
\TocSec{1}{79}{Die Bezoutiante und ihre Bedeutung für die Wurzelrealität}{252}
\TocSec{1}{80}{Die Trägheit der Formen zweiten Grades}{255}
\TocSec{1}{81}{Quadratische Formen mit verschwindender Determinante}{257}
\TocSec{1}{82}{Quadratische Formen mit nicht verschwindender Determinante}{260}
\TocSec{1}{83}{Anzahl der positiven und negativen Quadrate}{261}
\TocSec{1}{84}{Anwendung auf die Bezoutiante}{265}
\TocChap{Achter Abschnitt.}{Der Sturm'sche Lehrsatz.}{c-1-8}
\TocSec{1}{85}{Das Sturm'sche Problem}{270}
\TocSec{1}{86}{Die Sturm'schen Ketten}{271}
\TocSec{1}{87}{\NFolio{1}{XII}Erstes Beispiel: Kugelfunctionen}{273}
\TocSec{1}{88}{Zweites Beispiel}{276}
\TocSec{1}{89}{Die Sturm'schen Functionen}{279}
\TocSec{1}{90}{Hermite's Lösung des Sturm'schen Problems}{280}
\TocSec{1}{91}{Bestimmung der Hermite'schen Form $H$}{282}
\TocSec{1}{92}{Die Determinante der Hermite'schen Form}{283}
\TocSec{1}{93}{Grundzüge der Charakteristikentheorie}{285}
\TocSec{1}{94}{Charakteristik eines Systems von drei Functionen}{287}
\TocSec{1}{95}{Beziehung der Charakteristiken zu den Schnittpunkten}{290}
\TocSec{1}{96}{Anwendung der Charakteristiken auf die Eingrenzung der complexen Wurzeln einer Gleichung}{292}
\TocSec{1}{97}{Bestimmung der Charakteristik}{294}
\TocSec{1}{98}{Gauss' erster Beweis des Fundamentalsatzes der Algebra}{295}
\TocChap{Neunter Abschnitt.}{Abschätzung der Wurzeln.}{c-1-9}
\TocSec{1}{99}{Das Budan-Fourier'sche Theorem}{299}
\TocSec{1}{100}{Die Newton'sche Regel}{304}
\TocSec{1}{101}{Der Cartesi'sche Lehrsatz}{308}
\TocSec{1}{102}{Das Jacobi'sche Kriterium}{311}
\TocSec{1}{103}{Klein's geometrische Vergleichung der verschiedenen Kriterien}{312}
\TocSec{1}{104}{Bestimmung einer oberen Grenze für die Wurzeln}{316}
\TocSec{1}{105}{Abschätzung der imaginären Wurzeln}{318}
\TocSec{1}{106}{Das Theorem von Rolle}{319}
\TocSec{1}{107}{Die Sätze von Laguerre für Gleichungen mit nur reellen Wurzeln}{322}
\TocChap{Zehnter Abschnitt.}{Genäherte Berechnung der Wurzeln.}{c-1-10}
\TocSec{1}{108}{Interpolation. Regula falsi}{331}
\TocSec{1}{109}{Die Newton'sche Näherungsmethode}{335}
\TocSec{1}{110}{Die Näherungsmethode von Daniel Bernoulli und verwandte Methoden}{341}
\TocSec{1}{111}{Die Näherungsmethode von Gräffe}{344}
\TocSec{1}{112}{Trigonometrische Auflösung cubischer Gleichungen}{349}
\TocSec{1}{113}{Die Gauss'sche Methode der Auflösung trinomischer Gleichungen}{352}
\TocSec{1}{114}{Berechnung der imaginären Wurzeln einer trinomischen Gleichung}{355}
\TocChap{Elfter Abschnitt.}{Kettenbrüche.}{c-1-11}
\TocSec{1}{115}{Verwandlung rationaler Brüche in Kettenbrüche}{358}
\TocSec{1}{116}{Kettenbruchentwickelung irrationaler Zahlen}{361}
\TocSec{1}{117}{Die Näherungsbrüche}{362}
\TocSec{1}{118}{Lösung unbestimmter Gleichungen aus zwei Unbekannten}{365}
\TocSec{1}{119}{\NFolio{1}{XIII}Convergenz der Näherungsbrüche}{369}
\TocSec{1}{120}{Aequivalente Zahlen}{371}
\TocSec{1}{121}{Entwickelung äquivalenter Zahlen in Kettenbrüche}{374}
\TocSec{1}{122}{Quadratische Irrationalzahlen}{377}
\TocSec{1}{123}{Reducirte Zahlen mit negativer Discriminante}{379}
\TocSec{1}{124}{Reducirte Zahlen mit positiver Discriminante}{383}
\TocSec{1}{125}{Entwickelung reeller quadratischer Irrationalzahlen in Kettenbrüche}{386}
\TocSec{1}{126}{Beispiele}{392}
\TocSec{1}{127}{Die Pell'sche Gleichung}{395}
\TocSec{1}{128}{Ableitung aller Lösungen der Pell'schen Gleichung aus der kleinsten positiven}{399}
\TocSec{1}{129}{Genäherte Berechnung der reellen Wurzeln einer numerischen Gleichung durch Kettenbrüche}{401}
\TocSec{1}{130}{Rationale Wurzeln ganzzahliger Gleichungen. Reducible Gleichungen}{403}
\TocChap{Zwölfter Abschnitt.}{Theorie der Einheitswurzeln.}{c-1-12}
\TocSec{1}{131}{Die Einheitswurzeln}{408}
\TocSec{1}{132}{Primitive Einheitswurzeln}{411}
\TocSec{1}{133}{Gleichungen für die primitiven Einheitswurzeln $n^{\text{ten}}$ Grades}{414}
\TocSec{1}{134}{Irreducibilität}{417}
\TocSec{1}{135}{Die Discriminante der Kreistheilungsgleichung}{421}
\TocSec{1}{136}{Primitive Congruenzwurzeln}{425}
\TocSec{1}{137}{Multiplikation und Theilung der trigonometrischen Functionen}{432}
\TocSec{1}{138}{Vorzeichenbestimmung. Quadratische Reste}{439}
\TocBook{Drittes Buch.}{Algebraische Grössen.}
\TocChap{Dreizehnter Abschnitt.}{Die Galois'sche Theorie.}{c-1-13}
\TocSec{1}{139}{Der Körperbegriff}{449}
\TocSec{1}{140}{Adjunction}{451}
\TocSec{1}{141}{Functionen in einem Körper}{452}
\TocSec{1}{142}{Algebraische Körper}{455}
\TocSec{1}{143}{Gleichzeitige Adjunction mehrerer algebraischer Grössen}{457}
\TocSec{1}{144}{Primitive und imprimitive Körper}{460}
\TocSec{1}{145}{Normalkörper. Galois'sche Resolvente}{464}
\TocSec{1}{146}{Die Substitutionen eines Normalkörpers}{467}
\TocSec{1}{147}{Zusammensetzung von Substitutionen}{470}
\TocSec{1}{148}{Permutationsgruppen}{472}
\TocSec{1}{149}{Galois'sche Gruppe}{476}
\TocSec{1}{150}{\NFolio{1}{XIV}Transitive und intransitive Gruppen}{481}
\TocSec{1}{151}{Primitive und imprimitive Gruppen}{483}
\TocChap{Vierzehnter Abschnitt.}{Anwendung der Permutationsgruppen auf Gleichungen.}{c-1-14}
\TocSec{1}{152}{Wirkung der Permutationsgruppen auf Functionen von unabhängigen Veränderlichen}{488}
\TocSec{1}{153}{Zerlegung von Permutationen in Transposition und Cyklen}{492}
\TocSec{1}{154}{Divisoren der Gruppe, Nebengruppen und conjugirte Gruppen}{501}
\TocSec{1}{155}{Reduction der Galois'schen Resolvente durch Adjunction. Normaltheiler einer Gruppe}{507}
\TocSec{1}{156}{Die Gruppe der Resolventen}{511}
\TocSec{1}{157}{Reduction der Galois'schen Gruppe durch Adjunction beliebiger Irrationalitäten}{513}
\TocSec{1}{158}{Imprimitive Gruppen}{516}
\TocChap{Fünfzehnter Abschnitt.}{Cyklische Gleichungen.}{c-1-15}
\TocSec{1}{159}{Cubische Gleichungen}{522}
\TocSec{1}{160}{Permutationsgruppen von vier Elementen}{524}
\TocSec{1}{161}{Auflösung der biquadratischen Gleichungen}{528}
\TocSec{1}{162}{Abel'sche Gleichungen}{533}
\TocSec{1}{163}{Reduction der Abel'schen Gleichungen auf cyklische}{537}
\TocSec{1}{164}{Resolventen von Lagrange}{542}
\TocSec{1}{165}{Auflösung der cyklischen Gleichungen}{546}
\TocSec{1}{166}{Theilung des Winkels}{551}
\TocChap{Sechzehnter Abschnitt.}{Kreistheilung.}{c-1-16}
\TocSec{1}{167}{Die Kreistheilungsperioden und die Periodengleichungen}{554}
\TocSec{1}{168}{Gauss'sche Methode zur Berechnung der Resolventen}{560}
\TocSec{1}{169}{Zurückführung der Kreistheilungsgleichung auf reine Gleichungen. Siebzehn-Theilung}{564}
\TocSec{1}{170}{Eigenschaften der Zahlen $\psi$}{570}
\TocSec{1}{171}{Die Gauss'schen Summen}{574}
\TocSec{1}{172}{Die Perioden von ${}^{1}\!/_{3}\,(n-1)$ und ${}^{1}\!/_{4}\,(n-1)$ Gliedern}{579}
\TocSec{1}{173}{Die complexen Zahlen von Gauss}{585}
\TocSec{1}{174}{Der Körper der dritten Einheitswurzeln}{592}
\TocChap{Siebzehnter Abschnitt.}{Algebraische Auflösung von Gleichungen.}{c-1-17}
\TocSec{1}{175}{Reduction der Gruppen durch reine Gleichungen}{595}
\TocSec{1}{176}{Metacyklische Gleichungen}{597}
\TocSec{1}{177}{\NFolio{1}{XV}Einfachheit der alternirenden Gruppe}{600}
\TocSec{1}{178}{Nichtmetacyklische Gleichungen im Körper der rationalen Zahlen}{603}
\TocSec{1}{179}{Auflösung durch reelle Radicale}{606}
\TocSec{1}{180}{Metacyklische Gleichungen von Primzahlgrad}{609}
\TocSec{1}{181}{Anwendung auf die metacyklischen Gleichungen 5\textsuperscript{ten} Grades}{621}
\TocSec{1}{182}{Die Gruppe der Resolvente}{627}
\TocChap{Achtzehnter Abschnitt.}{Wurzeln metacyklischer Gleichungen.}{c-1-18}
\TocSec{1}{183}{Stellung der Aufgabe. Hülfssatz}{630}
\TocSec{1}{184}{Sätze über die Resolventen}{633}
\TocSec{1}{185}{Wurzeln metacyklischer Gleichungen}{638}
\TocSec{1}{186}{Befreiung von den beschränkenden Voraussetzungen}{641}
\TocSec{1}{187}{Realitätsverhältnisse}{647}
\TocSec{1}{188}{Metacyklische Gleichungen 5\textsuperscript{ten} Grades}{648}

\UnitStart{u-1-intro}{1}{Einleitung}{Band I, Einleitung}
\NextFolio{1}{1}\PlainHead{Einleitung}
Wir setzen bei unseren Betrachtungen die \emph{natürlichen
Zahlen} $1,2,3\ldots$ und die Regeln, nach denen mit diesen
Zahlen gerechnet wird, als bekannt und gegeben voraus. Die
fundamentalen Rechenarten, die sogenannten \emph{vier Species},
sind die \emph{Addition}, die \emph{Multiplication}, zu der als
Wiederholung das Potenziren gehört, die \emph{Subtraction}
und die \emph{Division}. Die beiden ersten heissen die directen
Rechenoperationen; sie sind dadurch ausgezeichnet, dass sie im
Reiche der natürlichen Zahlen unbegrenzt ausgeführt werden können.
Die erste der indirecten oder inversen Operationen, die Subtraction,
lässt sich nur dann ausführen, wenn der Minuend grösser ist als der
Subtrahend.

Die Aufgabe der Division kann man auf zwei Arten auffassen. Bei der
ersten elementaren Auffassung wird gefragt, wie oft der Divisor im
Dividenden \emph{enthalten} ist. Eine Zahl ist nicht in einer kleineren
enthalten. Ist aber der Dividend gleich oder grösser als der Divisor,
so giebt die Beantwortung der Frage einen \emph{Quotienten} und in
den meisten Fällen einen \emph{Rest}, der kleiner als der Divisor ist. Wenn
kein Rest bleibt, so sagt man, \emph{die Division geht auf}, oder der
\emph{Dividend ist durch den Divisor theilbar}, oder der
\emph{Divisor ist ein Factor oder Theiler der Zahl}, die
den \emph{Dividenden} bildet.

Diese Aufgabe, die sich schon auf den ersten Stufen der Rechenkunst
einstellt, führt zu einer tiefer liegenden Unterscheidung der Zahlen,
die das Fundament aller Zahlentheorie ist.

Da ein Factor nie grösser sein kann als die Zahl, deren Factor sie
ist, so hat jede Zahl nur eine endliche Anzahl von Factoren. Jede Zahl
ist durch $1$ und durch sich selbst theilbar, und eine Zahl, die sonst
keinen Theiler hat, heisst eine \emph{Primzahl}.
\NFolio{1}{2}Die Zahl $1$ selbst pflegt man aus
Zweckmässigkeitsgründen nicht als Primzahl zu bezeichnen. Sind zwei
Zahlen durch eine dritte theilbar, so ist auch die Summe und die
Differenz der beiden ersten durch die dritte theilbar; und ist eine
Zahl durch eine zweite, diese durch eine dritte theilbar, so ist auch
die erste durch die dritte theilbar.

Zwei Zahlen haben immer den gemeinsamen Theiler $1$. Wenn sie keinen
anderen gemeinsamen Theiler haben, wie z.\,B. die Zahlenpaare $5$ und
$7$ oder $21$ und $38$, so heissen die beiden Zahlen \emph{relative
Primzahlen} oder auch \emph{theilerfremde Zahlen}.

Unter den gemeinsamen Theilern von irgend zwei gegebenen Zahlen wird
einer der grösste sein und es ist eine sehr wichtige Aufgabe, diesen
grössten gemeinschaftlichen Theiler zu finden. Dazu führt ein Verfahren,
das unter dem Namen Algorithmus des grössten gemeinschaftlichen
Theilers bekannt ist und sich schon bei Euklid\footnote{Elemente, Buch VII, II, Bd.~II der Heiberg'schen Ausgabe.} findet.

Sind $a,a_1$ die beiden Zahlen, so nehme man die grössere von ihnen,
die $a$ sei, als Dividenden, die kleinere $a_1$ als Divisor, und
bestimme den Quotienten $q_1$; und wenn die Division nicht aufgeht,
den Rest $a_2$, also $a=q_1a_1+a_2$, so dass $a_2<a_1$ ist. Jeder gemeinschaftliche Theiler von $a$ und
$a_1$ ist dann auch gemeinschaftlicher Theiler von $a_1$ und $a_2$
und umgekehrt. Verfährt man mit $a_1,a_2$ ebenso wie mit $a$ und $a_1$
und setzt, wenn die Division nicht aufgeht, $a_1=q_2a_2+a_3$, so ist wieder $a_3<a_2$, und jeder gemeinschaftliche Theiler von $a_1$
und $a_2$ ist auch gemeinschaftlicher Theiler von $a_2$ und $a_3$ und
umgekehrt. Fährt man auf diese Weise fort zu dividiren, so muss, da die
Zahlen $a,a_1,a_2,a_3\ldots$ immer abnehmen, nothwendiger Weise die
Division nach einer endlichen Anzahl von Schritten aufgehen, und es
muss also zuletzt ein Paar von Gleichungen $a_{\nu-2}=q_{\nu-1}a_{\nu-1}+a_\nu$, $a_{\nu-1}=q_\nu a_\nu$ auftreten. Dann ist $a_\nu$ ein gemeinschaftlicher Theiler aller
vorausgehenden $a$, also auch von $a$ und $a_1$, und jeder
gemeinschaftliche Theiler von $a$ und $a_1$ ist Theiler von $a_\nu$.
Also ist $a_\nu$ der \emph{grösste gemeinschaftliche Theiler} von $a$ und
$a_1$, und wir sind zugleich zu dem Satze gelangt, dass jeder
gemeinschaftliche Theiler zweier Zahlen in ihrem \emph{grössten}
gemeinschaftlichen Theiler aufgehen muss.

\NFolio{1}{3}Sind $a$ und $a_1$ relative Primzahlen, so ist der letzte Divisor
$a_\nu=1$. Multiplicirt man unter dieser Voraussetzung die vorstehenden
Gleichungen mit irgend einer Zahl $b$, so folgt, dass $b$ der grösste
gemeinschaftliche Theiler von $ab$ und $a_1b$ ist, und dass also jeder
gemeinschaftliche Theiler von $ab$ und $a_1$ oder von $a$ und $a_1b$
Theiler von $b$ sein muss. Ist also $a_1$ relativ prim zu $a$ und zu
$b$, so ist es auch relativ prim zu $ab$, und aus der speciellen
Annahme, dass $a_1$ eine Primzahl sei, ergiebt sich, dass ein Product
nur dann durch eine Primzahl theilbar sein kann, wenn wenigstens einer
der Factoren durch sie theilbar ist.

Ist also das Product $ab$ durch $a_1$ theilbar und ist $a_1$ relativ
prim zu $a$, so muss $b$ durch $a_1$ theilbar sein.

Sind $a,b$ irgend zwei Zahlen mit dem grössten gemeinschaftlichen
Theiler $d$ und ist $a=da'$, $b=db'$, so sind $a'$ und $b'$ relativ
prim zu einander. Jede Zahl $m$, die zugleich ein Vielfaches von $a$
und von $b$ ist, hat die Form $m=am'=da'm'$ und darin muss $a'm'$ ein
Vielfaches von $b'$ sein, also muss auch $m'$ ein Vielfaches von $b'$
sein, d.\,h. jede Zahl, die zugleich ein Vielfaches von $a$ und von $b$
ist, ist durch $a'b'd$ theilbar. Diese Zahl $a'b'd$, die selbst ein
gemeinschaftliches Vielfaches von $a$ und $b$ ist, heisst daher \emph{das
kleinste gemeinschaftliche Vielfache von $a$ und} $b$.

Wenn eine Zahl durch zwei relative Primzahlen theilbar ist, so ist sie
auch durch ihr Product theilbar, und wenn also eine Zahl $m$ durch
mehrere Zahlen theilbar ist, von denen je zwei zu einander relativ prim
sind, so ist sie auch durch das Product aller dieser Zahlen theilbar.

Hierauf gründet sich der Beweis des wichtigen Satzes, dass eine Zahl
$m$ immer und nur auf eine einzige Weise als ein Product von Primzahlen
dargestellt werden kann. Denn da der Theiler nicht grösser sein kann
als der Dividend, so kann $m$ sicher nur durch eine endliche Anzahl von
Primzahlen theilbar sein. Ist $a$ eine von diesen Primzahlen und
$a^\alpha$ die höchste Potenz von $a$, die in $m$ aufgeht, so ist auch
$\alpha$ eine bestimmte Zahl. Es seien nun ebenso
$b^\beta,c^\gamma\ldots$ die höchsten Potenzen der übrigen in $m$
aufgehenden Primzahlen $b,c\ldots$, durch die sich $m$ theilen lässt,
dann muss, da je zwei der Zahlen
$a^\alpha,b^\beta,c^\gamma\ldots$ relativ prim sind, $m$ auch durch
das Product $a^\alpha b^\beta c^\gamma\ldots$ theilbar sein, und es
muss $m$ diesem Producte gleich sein, da sonst noch eine andere
\NFolio{1}{4}Primzahl oder eine höhere Potenz einer der Primzahlen $a,b,c\ldots$
in $m$ aufgehen müsste.

\Strich

Wir geben nun einen Ueberblick über die in der Mathematik nothwendigen
und allmählich eingeführten Erweiterungen des Zahlenbegriffes.

Wir verstehen unter einer \Example{93}\emph{Mannigfaltigkeit} oder \emph{Menge}, oder
dem abkürzenden Zeichen $\mathfrak M$, ein System von Objecten oder
Elementen irgend welcher Art, das so in sich abgegrenzt und vollendet
ist, dass von jedem beliebigen Object vollkommen bestimmt ist, ob es
zu dem System gehört oder nicht, gleichviel, ob wir im Stande sind, in
jedem besonderen Falle die Entscheidung wirklich zu treffen oder nicht.

Eine Menge heisst \emph{geordnet}, wenn von irgend zwei
unterschiedenen ihrer Elemente immer ein in sich vollkommen bestimmtes
als das grössere gilt, und zwar so, dass aus $a>b$, $b>c$ stets $a>c$
folgt. Ist $a>b$ und $b>c$ oder $a>b>c$, so sagen wir, dass $b$ zwischen
$a$ und $c$ liegt.

Die natürlichen Zahlen bilden eine geordnete Menge; zwischen zwei auf
einander folgenden ihrer Elemente liegt kein weiteres Element. Eine
solche Mannigfaltigkeit heisst eine \emph{discrete}. Eine geordnete
Menge von der Eigenschaft, dass zwischen je zwei Elementen immer noch
andere Elemente gefunden werden, heisst \Example{27}\emph{dicht}. Eine dichte
Menge kann man bilden, wenn man die natürlichen Zahlen in Paaren
zusammenfasst, und diese Paare als Elemente einer Menge auffasst. Diese
Paare sollen Brüche genannt und mit $m:n$ oder $\frac{m}{n}$
bezeichnet werden, und zwei solche Brüche $m:n$ und $m':n'$ werden
einander gleich gesetzt, wenn $mn'=nm'$ ist. Fasst man alle unter
einander gleichen Brüche zu einem Element zusammen, so erhält man eine
Mannigfaltigkeit, die geordnet ist, wenn man noch festsetzt, dass $m:n$
grösser als $m':n'$ ist, wenn $mn'>nm'$ ist. Dass diese Mannigfaltigkeit
dicht ist, sieht man so ein: sind $\mu=m:n$, $\mu'=m':n'$ zwei Brüche
und $\mu>\mu'$, so kann man, wenn $h$ eine willkürliche Zahl ist,
\[\mu=\frac{hmn'}{hnn'},
\qquad
\mu'=\frac{hm'n}{hnn'}\]
\NFolio{1}{5}setzen, und darin ist $hmn'>hm'n$. Man kann $h$ immer so
annehmen, dass zwischen $hmn'$ und $hm'n$ noch Zahlen liegen,
und wenn $p$ eine solche Zahl ist, so liegt $p:hnn'$ zwischen
$\mu$ und $\mu'$.

Die Punkte einer geraden Linie kann man auch als eine geordnete
Menge auffassen, wenn man unter grösser und kleiner irgend eine
Ortsbezeichnung, z.\,B. weiter rechts und weiter links oder höher
und tiefer versteht.

\Strich

Eine Eintheilung einer geordneten Menge $\mathfrak M$ in zwei Theile
$A,B$ der Art, dass jedes Element $a$ von $A$ kleiner ist als jedes
Element $b$ von $B$, wird ein \Example{143}\emph{Schnitt} in $\mathfrak M$
genannt und wird passend durch $(A,B)$ bezeichnet. Ein solcher
Schnitt entsteht, wenn man irgend ein Element $\mu$ von $\mathfrak M$
herausgreift, alle kleineren Elemente zu $A$, alle grösseren zu $B$
und $\mu$ selbst nach Belieben zu $A$ oder zu $B$ rechnet. Es
entstehen, genau gesagt, je nachdem man das eine oder das andere
thut, zwei Schnitte, die wir aber immer als gleich betrachten wollen.
Wenn in einem Schnitt $(A,B)$ entweder $A$ ein grösstes oder $B$ ein
kleinstes Element $\mu$ enthält, so sagen wir, dass $\mu$ den Schnitt
$(A,B)$ erzeugt. Es kann aber auch der Fall vorkommen, dass weder $A$
ein grösstes noch $B$ ein kleinstes Element besitzt.

\emph{Wenn jeder Schnitt in einer dichten Menge durch ein bestimmtes
Element $\mu$ erzeugt wird, so heisst die \Example{148}Menge stetig}.

Stetigkeit sowohl als Dichtigkeit sind Eigenschaften, die der Natur
der Sache nach unserer Sinneswahrnehmung unzugänglich sind; sie lassen
sich daher auch an Dingen der Aussenwelt, an Raumgrössen, Zeiträumen,
Massen, niemals mit Strenge nachweisen, wie sehr sie uns auch im Wesen
unserer Anschauung zu liegen scheinen. Es lassen sich aber sehr wohl
reine Begriffssysteme construiren, denen die Dichtigkeit ohne die
Stetigkeit oder auch Dichtigkeit und Stetigkeit zukommen\footnote{Dies ist von Dedekind nachgewiesen, dem wir
überhaupt die oben gegebene Definition der Stetigkeit verdanken. Vgl.
die Schriften von Dedekind, „Stetigkeit und irrationale
Zahlen“, Braunschweig 1872, 1892. „Was sind und was sollen die
Zahlen?“, Braunschweig 1888, 1893. Andere Mannigfaltigkeiten, denen die Stetigkeit zukommt, sind von
Weierstrass und G.\ Cantor gebildet.

Die Definition der Stetigkeit, wie wir sie hier nach
Dedekind zu Grunde legen, ist insofern erschöpfend, als
eine in diesem Sinne stetige Menge, wenn ihr noch die gleich zu
erörternde Eigenschaft der Messbarkeit zukommt, nicht Theil einer
reicheren stetigen Menge sein kann. Ich weiss nicht, ob diese
Eigenschaft schon irgendwo nachgewiesen ist, und hoffe, bei einer
anderen Gelegenheit darauf zurückzukommen. Ich bemerke aber, dass eine
solche Eigenschaft nur bei messbaren Mengen nachweisbar ist. Eine nur
geordnete Menge kann man immer, wie dicht sie auch sein mag, als Theil
einer noch dichteren auffassen.}.

Ein Beispiel einer dichten Menge bieten die rationalen
Brüche. Diese Mannigfaltigkeit, die wir mit $\mathfrak R$ bezeichnen
\NFolio{1}{6}wollen, ist keine stetige. Denn nehmen wir irgend einen rationalen
Bruch $\mu=m:n$, worin $m$ und $n$ keinen gemeinschaftlichen Theiler
haben und nicht beide Quadratzahlen sind, so ist $\mu$ nicht das
Quadrat eines rationalen Bruches. Denn wäre $\mu=p^2:q^2$, so würde
$mq^2=np^2$ folgen, und daraus $m=p^2$, $n=q^2$, was durch die
Voraussetzung ausgeschlossen ist. Wenn wir also einen Schnitt $(A,B)$
in der Mannigfaltigkeit $\mathfrak R$ bilden, indem wir jedes Element
$a$ von $\mathfrak R$ zu $A$ rechnen, dessen Quadrat kleiner als
$\mu$ ist, und jedes Element $b$ zu $B$, dessen Quadrat grösser als
$\mu$ ist, so ist weder in $A$ ein grösstes noch in $B$ ein kleinstes
Element enthalten, und der Schnitt $(A,B)$ wird nicht durch ein
Element in $\mathfrak R$ erzeugt.

Denn angenommen, es sei $a=p:q$ irgend ein Element in $A$, also
$p^2:q^2<m:n$ oder $np^2<mq^2$; dann nehmen wir eine natürliche Zahl
$y$ beliebig und wählen eine andere natürliche Zahl $x$ so, dass
$x>y$ und $x(mq^2-np^2)>ny(2p+1)$, woraus folgt:
\[x^2(mq^2-np^2)>nxy(2p+1)>n(2pxy+y^2),\]
also auch
\[mq^2x^2>n(px+y)^2.\]
Setzen wir also $a'=(px+y):qx$, so ist $a'>a$ und $a'^2<\mu$,
also $a'$ auch in $A$ enthalten; und ebenso kann man zeigen, dass es
in $B$ kein kleinstes Element giebt.

Die Mannigfaltigkeit $\mathfrak R$ kann uns aber als Ausgangspunkt
dienen, um eine stetige Menge zu construiren. Die Gesammtheit aller
Schnitte in $\mathfrak R$ ist gewiss eine Mannigfaltigkeit, die mit
$\mathfrak S$ bezeichnet sein mag. Betrachten wir zwei verschiedene
ihrer Elemente $\alpha=(A,B)$, $\alpha'=(A',B')$, so wird entweder
$A$ ein Theil von $A'$ oder $A'$ ein Theil von $A$ sein. Denn wenn
irgend
\NFolio{1}{7}ein Element $a$ zu $A$ gehört, so gehört auch jedes kleinere Element
von $\mathfrak R$ zu $A$. Ist $A$ ein Theil von $A'$, so wollen wir
$\alpha$ kleiner als $\alpha'$ nennen, und dadurch ist die Menge
$\mathfrak S$ zu einer \emph{geordneten} geworden.

Sehen wir die durch die rationalen Brüche erzeugten Schnitte als
gleichwerthig mit diesen rationalen Brüchen selbst an und nennen sie
kurz rationale Schnitte, so enthält die Menge $\mathfrak S$
die Menge $\mathfrak R$, und $\mathfrak S$ ist also jedenfalls eine
dichte Menge. Die Menge $\mathfrak S$ ist aber auch
\emph{stetig}; denn bezeichnen wir die Schnitte durch die grossen
deutschen Buchstaben $\mathfrak A,\mathfrak B\ldots$ und betrachten
irgend einen Schnitt in der Mannigfaltigkeit der Schnitte,
$(\mathfrak A,\mathfrak B)$, so können wir ein Element in
$\mathfrak S$ bestimmen, $\alpha=(A,B)$, indem wir in $A$ jeden
rationalen Bruch aufnehmen, der einen der Schnitte von $\mathfrak A$
erzeugt, und alle anderen rationalen Brüche, die also die rationalen
Schnitte in $\mathfrak B$ erzeugen, nach $B$ werfen. Dieser Schnitt
$\alpha$ in $\mathfrak R$ \emph{erzeugt} den Schnitt
$(\mathfrak A,\mathfrak B)$ in $\mathfrak S$. Dies wird nachgewiesen
sein, wenn gezeigt ist, dass jedes Element $\alpha'$ in $\mathfrak S$,
was kleiner ist als $\alpha$, zu $\mathfrak A$ gehört, und jedes
Element $\beta'$ in $\mathfrak S$, was grösser ist als $\alpha$, zu
$\mathfrak B$.

Sei also $\alpha'=(A',B')$ und $\alpha'<\alpha$, dann giebt es
rationale Brüche in $A$, die nicht in $A'$ enthalten sind; es giebt
also ein rationales $\mu$, so dass $\alpha'<\mu<\alpha$, und dieses
$\mu$ erzeugt einen Schnitt, der in $\mathfrak A$ enthalten ist,
gehört also selbst zu $\mathfrak A$; da $\alpha'<\mu$ ist, so gehört
auch $\alpha'$ zu $\mathfrak A$. Ganz ebenso zeigt man, dass jedes
$\beta'$, das grösser als $\alpha$ ist, zu $\mathfrak B$ gehört, und
damit ist die Stetigkeit von $\mathfrak S$ nachgewiesen.

Diese sehr abstracte Betrachtungsweise giebt uns die Sicherheit, dass
die Annahme einer stetigen Menge keinen Widerspruch enthält, dass
solche Mengen wenigstens im Reiche der Gedanken existiren. Die
Geometrie wie die Analysis, die immer gern an die geometrische
Anschauung anknüpft, hat lange stillschweigend die Existenz
stetiger Mengen, z.\,B. bei den Punkten einer geraden Linie oder irgend
eines anderen zusammenhängenden Linienzuges, als eine Art von Axiom
angenommen. Auch der Unterschied zwischen dichter und
stetiger Menge, der der Unterscheidung commensurabler und
incommensurabler Strecken zu Grunde liegt, ist den Alten nicht
entgangen.\footnote{Euklid, Elemente, Buch X.}

\NFolio{1}{8}Auch wir wollen in der Folge nicht auf das Hülfsmittel der
geometrischen Anschauung verzichten, und z.\,B. die Punkte einer
geraden Linie unbedenklich als eine stetige Menge betrachten.

\Strich

Eine geordnete Menge $\mathfrak M$ heisst \Example{94}\emph{messbar} unter
folgenden Voraussetzungen: Addition und Vervielfältigung sind in
$\mathfrak M$ allgemein ausführbar, ebenso Subtraction eines kleineren
von einem grösseren Element, d.\,h. aus irgend zwei Elementen $a,b$
(die auch identisch sein können) kann nach einer bestimmten Vorschrift
ein neues Element $a+b$ von $\mathfrak M$ abgeleitet werden, so dass
$a+b$ grösser als $a$ und als $b$ ist, und dass die bekannten, in den
Formeln
$a+b=b+a$, $(a+b)+c=a+(b+c)$
ausgedrückten Regeln der Addition gelten; und zu zwei Elementen $a,c$,
von denen das zweite grösser ist, kann ein drittes Element $b$
gefunden werden, so dass $a+b=c$ ist, was auch durch das Zeichen der
Subtraction $b=c-a$ ausgedrückt wird. Zwei ungleiche Elemente von
$\mathfrak M$ haben also immer eine bestimmte \emph{Differenz}. Aus diesen
Voraussetzungen folgt, dass eine Summe grösser wird, wenn einer der
Summanden sich vergrössert. Die wiederholte, etwa $m$-malige Addition
desselben Elementes $a$ heisst Vervielfältigung und ihr Ergebniss wird
mit $ma$ bezeichnet.

Es kommt endlich noch eine Voraussetzung hinzu, nämlich die, dass bei
jedem gegebenen $a$ ein hinlänglich hohes Vielfaches $ma$ grösser ist
als ein beliebig gegebenes anderes Element $b$. Unter den Elementen
einer messbaren Menge giebt es also kein grösstes.

In einer dichten messbaren Menge giebt es auch kein kleinstes Element;
denn wäre $a$ das kleinste und $b$ ein beliebiges Element, so könnten
zwischen $b$ und $b+a$ keine Elemente liegen, weil, wenn $b<c<b+a$
wäre, aus der Definition der Messbarkeit folgen würde, dass $a'=c-b$
kleiner als $a$ wäre. Es folgt auch umgekehrt, dass eine messbare
Menge, in der kein kleinstes Element vorkommt, dicht ist. Denn sind
$a$ und $a+b$ irgend zwei Elemente, so braucht man ja zu $a$ nur ein
Element zu addiren, was kleiner als $b$ ist, um ein Element zwischen
$a$ und $a+b$ zu erhalten.

Ist eine Menge stetig, so lassen sich die Voraussetzungen für die
Messbarkeit noch vereinfachen, weil dann die Subtraction eine Folge
der Addition ist. Sind nämlich $a$ und $c$ zwei Elemente
\NFolio{1}{9}einer stetigen geordneten Menge $\mathfrak M$, in der die
Addition besteht, und ist $c>a$, so erhält man einen Schnitt $(A,B)$
in $\mathfrak M$, wenn man alle Elemente $x$, für die $a+x\leqq c$ ist,
nach $A$, und für die $a+x>c$ ist, nach $B$ verweist. Dieser Schnitt
wird durch ein Element $b$ erzeugt, für das $a+b=c$ sein muss.

Die natürlichen Zahlen bilden nach unserer Definition eine messbare
Menge, in der ein kleinstes Element, nämlich $1$, vorkommt. Die
Mannigfaltigkeit der rationalen Brüche wird ebenfalls messbar, wenn
man Addition und Subtraction nach den bekannten Regeln der
Bruchrechnung erklärt. Besonders wichtig und gleichsam typisch für die
messbaren Mengen ist die Mannigfaltigkeit der geradlinigen Strecken
oder Längen einer Linie, die einfach durch Aneinanderlegen addirt
werden. Auch Stoffmengen, durch die Wage verglichen, und Zeiträume,
mit der Uhr gemessen, liefern Beispiele messbarer Mengen. Die Art des
Messens liegt nicht in der Natur der Mannigfaltigkeit selbst, sondern
wird durch den denkenden Beobachter hineingelegt; so würde es z.\,B.
ebenso gut zulässig sein, unter der Summe $a+b$ zweier Strecken $a$ und $b$, die Hypotenuse eines rechtwinkligen Dreiecks mit den Katheten
$a,b$ zu verstehen, statt, wie es gewöhnlich angenommen wird, die aus
$a$ und $b$ durch Aneinanderlegen zusammengesetzte Strecke.

Um die stetige Menge $\mathfrak S$ der Schnitte in der
Mannigfaltigkeit der rationalen Brüche $\mathfrak R$ zu einer
messbaren zu machen, beachte man zunächst Folgendes.

Ist $\alpha=(A,B)$ ein Element in $\mathfrak S$ und $\mu$ ein beliebig
gegebener rationaler Bruch, so kann man immer ein Element $a'$ in $A$
so bestimmen, dass $a'+\mu=b'$ in $B$ enthalten ist. Denn wählt man
zwei beliebige Elemente $a,b$, so kann man die natürliche Zahl $m$ so
bestimmen, dass $m\mu>b-a$ ist, so dass $a+m\mu$ in $B$ enthalten ist.
Ist dann $h$ die kleinste ganze Zahl, für die $a+h\mu$ in $\mathfrak B$\Sic{1x1}
enthalten ist, so ist $a+(h-1)\mu=a'$ in $A$ und also
$a'+\mu=b'$ in $B$ enthalten.

Wir verstehen nun unter der Summe
$(A,B)+(A',B')=(A'',B'')$ oder $\alpha+\alpha'=\alpha''$ den Schnitt
in $\mathfrak R$, den man erhält, wenn man einen rationalen Bruch
$a''$ nur dann nach $A''$ verweist, wenn ein $a$ in $A$ und ein $a'$
in $A'$ existirt von der Beschaffenheit, dass $a''\leqq a+a'$ ist. In
der That ist $(A'',B'')$ ein Schnitt; denn ist $a''$ in $A''$
enthalten, so gilt dasselbe von jedem kleineren Bruch, und es giebt
Brüche, die in $A''$, und Brüche, die nicht in
\NFolio{1}{10}$A''$ enthalten sind, nämlich die Brüche von der Form $a+a'$ und
$b+b'$. Es ist ferner $\alpha''$ grösser als $\alpha$ und $\alpha'$.
Denn $A''$ enthält zunächst alle $A$, und wenn $a'$ ein beliebiger
Bruch in $A'$ ist, so kann man $a$ in $A$ so wählen, dass das Element
$a+a'$ von $A''$ in $B$ enthalten ist; also ist $A''$ umfassender als
$A$. Die durch rationale Brüche $\mu,\mu'$ erzeugten Schnitte ergeben
durch Addition den durch $\mu+\mu'$ erzeugten Schnitt.

\Strich

Wir gehen nun über zu der Definition der \emph{Verhältnisse}, die
von Alters her als Grundlage der Zahlenlehre betrachtet werden, und
folgen dabei zunächst Euklid.\footnote{Elemente, Buch V.}

Wenn man die Elemente einer messbaren Menge $\mathfrak M$ zu Paaren
verbindet, und diese Paare an sich als Elemente betrachtet, so
entsteht eine neue Mannigfaltigkeit; wir bezeichnen ein solches Paar
mit $a:b$, oder auch mit $\frac{a}{b}$, unterscheiden aber, wenn $a$ und $b$
verschiedene Elemente sind, $a:b$ von $b:a$, und nennen $a$ den
Zähler und $b$ den Nenner von $a:b$. Diese
Paare wollen wir Verhältnisse nennen und wollen diese neue Menge nun
ordnen und messbar machen.

Nehmen wir zunächst an, dass zwei ganze Zahlen $m,n$ existiren, so
dass $na=mb$ wird, wie es z.\,B. immer der Fall ist, wenn $\mathfrak M$
das System der natürlichen Zahlen ist, oder wenn $a,b$ zwei
commensurable Strecken sind; dann ist, wenn $p,q$ zwei andere ganze
Zahlen sind, dann und nur dann $qa=pb$, wenn $mq=np$ ist. Das
Zahlenpaar $p,q$ ist durch diese Forderung vollständig bestimmt, wenn
noch die Bedingung hinzukommt, dass $p,q$ relative Primzahlen sein
sollen. Dann kann, wenn $h$ eine beliebige ganze Zahl ist, $m=hp$,
$n=hq$ sein. In diesem Falle nennen wir das Verhältniss $a:b$ ein
\emph{rationales} und setzen es gleich dem rationalen Bruch $m:n$
oder $p:q$. Diese rationalen Brüche können hiernach als Verhältnisse
ganzer Zahlen aufgefasst werden.

Alle unter einander gleichen rationalen Verhältnisse bilden eine
\emph{rationale Zahl}, und die rationalen Zahlen bilden, wie die
rationalen Brüche, eine geordnete, dichte und messbare Mannigfaltigkeit.

\Strich

\NFolio{1}{11}In die Mannigfaltigkeit der rationalen Zahlen ordnen sich die
natürlichen Zahlen selbst mit ein, wenn man unter einer natürlichen
Zahl $m$ das Verhältniss $m:1$ versteht.

Wir kehren jetzt zu irgend einer messbaren Mannigfaltigkeit
$\mathfrak M$ zurück und nehmen aus ihr irgend zwei Elemente $a$ und
$b$. Wählt man, was immer möglich ist, zwei natürliche Zahlen $m,n$,
so dass $na>mb$, so heisst das Verhältniss $a:b$ grösser als das
rationale Verhältniss $m:n$ oder
\[\frac{a}{b}>\frac{m}{n},\]
und wenn $m:n>p:q$, so ist auch $a:b>p:q$.

Ebenso folgt, wenn
$n'a<m'b$ ist,
\[\frac{a}{b}<\frac{m'}{n'}.\]

Ist $a:b>m:n$, so kann man eine und folglich auch beliebig viele
rationale Zahlen $m_1:n_1$ finden, so dass
\[\frac{a}{b}>\frac{m_1}{n_1}>\frac{m}{n}\]
ist, d.\,h. man kann \emph{zwischen} $a:b$ und $m:n$ beliebig viele
rationale Verhältnisse einschalten. Um dies zu zeigen, wähle man eine
beliebige ganze Zahl $k$ und bestimme die ganze Zahl $h$ so, dass
$h(na-mb)>kb$ wird, was immer möglich ist; dann ist
\[\frac{a}{b}>\frac{hm+k}{hn}>\frac{m}{n}.\]

Und ebenso folgt, wenn $n'a<m'b$, $h'(m'b-n'a)>k'a$ ist,
\[\frac{a}{b}<\frac{h'm'}{h'n'+k'}<\frac{m'}{n'}.\]

Wenn nun $a:b$ und $\alpha:\beta$ irgend zwei Verhältnisse sind, die
wir der Kürze wegen auch mit $e,\varepsilon$ bezeichnen wollen, deren
Elemente derselben oder auch verschiedenen Mannigfaltigkeiten
angehören, so sind zwei Fälle möglich: 1) Es liegt kein rationales
Verhältniss $\mu$ zwischen $e$ und $\varepsilon$ oder 2) es liegt ein
rationales Verhältniss zwischen $e$ und $\varepsilon$.

Im Falle 1) heissen die beiden Verhältnisse $e$ und $\varepsilon$
\emph{einander gleich}, und man sieht, dass zwei Verhältnisse, die
einem dritten gleich sind, auch unter einander gleich sind; denn ist
$e<\mu<\varepsilon$, so ist jedes andere Verhältniss $e'$ entweder kleiner
\NFolio{1}{12}oder gleich oder grösser als $\mu$. Ist $e'$ gleich $\mu$, so liegen
sowohl zwischen $e$ und $e'$ als zwischen $e'$ und $\varepsilon$ rationale
Verhältnisse. Ist aber $e'$ kleiner als $\mu$, so liegt $\mu$ zwischen
$e'$ und $\varepsilon$, und ist $e'$ grösser als $\mu$, so liegt $\mu$
zwischen $e$ und $e'$; also kann $e'$ nicht zugleich gleich $e$ und
gleich $\varepsilon$ sein.

Im Falle 2) heissen die Verhältnisse $e,\varepsilon$ \emph{ungleich}.
Es kann also entweder $\alpha)$ $e<\mu<\varepsilon$ oder $\beta)$
$e>\mu'>\varepsilon$ sein, und diese beiden Fälle schliessen sich aus,
weil aus $e<\mu<\varepsilon$, $\varepsilon<\mu'$ folgt, dass $\mu<\mu'$,
und folglich $e<\mu'$ sich ergiebt.

Die Grössenbeziehung $2\alpha)$ oder $2\beta)$ bleibt auch bestehen,
wenn $e$ oder $\varepsilon$ durch ein ihm gleiches Element ersetzt wird.
Denn ist $\mu<\varepsilon$ und $\mu\geqq\varepsilon'$, so liegt zwischen
$\varepsilon$ und $\varepsilon'$ ein rationales Verhältniss und
$\varepsilon,\varepsilon'$ sind nicht gleich.

Im Falle $2\alpha)$ heisst $e$ \emph{kleiner als} $\varepsilon$, im
Falle $2\beta)$ heisst $e$ \emph{grösser als} $\varepsilon$.

Zwischen zwei ungleichen Verhältnissen kann man eine beliebige Anzahl
rationaler Verhältnisse einschieben.

Wenn wir nun alle unter einander gleichen Verhältnisse zusammenfassen,
so erhalten wir einen Gattungsbegriff, den wir als \emph{Zahl} im
allgemeinen Sinne des Wortes bezeichnen. Die Zahl ist also ein Name
oder Zeichen für eine gewisse Mannigfaltigkeit, deren Elemente eben
die mit einem unter ihnen gleichen Verhältnisse sind.\footnote{Auf den
Gattungsbegriff lassen sich auch die natürlichen Zahlen in einfacher
und folgerichtiger Weise zurückführen.} Unter diesem Zahlbegriff sind
die rationalen Verhältnisse und folglich auch die natürlichen Zahlen
als die Verhältnisse $m:1$ mit enthalten und bilden die
\emph{rationalen Zahlen}.

Zahlen, die nicht aus rationalen Verhältnissen entspringen, heissen
\emph{irrationale Zahlen}.

Nach dem, was bis jetzt ausgeführt ist, bilden die Zahlen eine
\emph{geordnete Menge}, und man kann ihre Ordnung feststellen,
wenn für jede Zahl irgend eines der darunter enthaltenen Verhältnisse
als Repräsentant gewählt wird.

\Strich

Von zwei Verhältnissen mit demselben Nenner und ungleichen Zählern ist
das das grössere, dessen Zähler grösser ist, und
\NFolio{1}{13}von zwei Verhältnissen mit demselben Zähler und ungleichen Nennern ist
das das kleinere, dessen Nenner grösser ist.

Sind nämlich $a,a',b$ beliebige Elemente einer messbaren Menge und
$a'>a$, so wähle man zunächst eine ganze Zahl $n$ so, dass $na>b$ und
$n(a'-a)>b$. Hierauf nehme man die \emph{kleinste} ganze Zahl $m$,
die der Bedingung $mb>na$ genügt; dann ist $na<mb$, aber $mb<na'$.
Denn wäre $mb\geqq na'\geqq na+n(a'-a)$, so wäre $mb>na+b$; also wäre gegen
die Voraussetzung schon $(m-1)b>na$. Dann ist
\[\frac{a}{b}<\frac{m}{n}<\frac{a'}{b},\]
also $a:b<a':b$; und ganz ebenso kann man beweisen, dass, wenn $b'>b$
ist, $a:b>a:b'$ wird.

Man drückt diesen Satz auch so aus, dass ein Verhältniss zugleich mit
dem Zähler wächst und mit wachsendem Nenner abnimmt.

Hieraus ergiebt sich auch leicht der folgende Satz: Sind $a,b,c,d$
Elemente derselben messbaren Menge und ist $a:b=c:d$, so ist auch
$a:c=b:d$.

Denn angenommen, es wäre $a:c<b:d$, so müsste es zwei ganze Zahlen
$m,n$ geben, so dass
\[\begin{aligned} na&<mc\\ nb&>md. \end{aligned}\]
Dann aber wäre nach dem eben bewiesenen Satze $na:nb<mc:md$, also auch
$a:b<c:d$, entgegen der Voraussetzung.

Hieran schliesst sich nun folgender \emph{Hauptsatz.
Wenn von den vier Grössen $a,b,c,d$ irgend drei aus
einer stetigen messbaren Menge beliebig gegeben sind, so lässt sich das
vierte in derselben Menge so bestimmen, dass} $a:b=c:d$ ist.

Der Satz ist eine unmittelbare Folge der vorausgesetzten Stetigkeit.
Denn wenn man z.\,B. ein Element $x$ von $\mathfrak M$ in $A$ oder in
$B$ aufnimmt, je nachdem $x:b$ kleiner oder grösser als $c:d$ ist, so
erhält man einen Schnitt, der durch ein Element $a$ erzeugt wird, das
der Bedingung $a:b=c:d$ genügt. Es gilt aber dieser Satz auch in
gewissen nicht stetigen Mengen, z.\,B. für die rationalen Brüche.

Hieraus folgt, dass man als Repräsentanten zweier Zahlen immer zwei
Verhältnisse wählen kann, deren Elemente derselben
\NFolio{1}{14}Mannigfaltigkeit angehören, und die denselben beliebig zu wählenden
Nenner haben. Die Addition wird dann so erklärt, dass
\[\frac{a}{c}+\frac{b}{c}=\frac{a+b}{c}\]
ist. Diese Regel umfasst als speciellen Fall die Addition der
rationalen Brüche, und um sie allgemein zu rechtfertigen, braucht dann
nur noch gezeigt zu werden, dass, wenn $a:c=a':c'$ und $b:c=b':c'$,
auch $(a+b):c=(a'+b'):c'$ sein muss. Wir beweisen dies, indem wir
zeigen, dass, wenn $a:c=a':c'$ und $(a+b):c>(a'+b'):c'$ ist, auch
$b:c>b':c'$ sein muss. Es sei also, wenn $m$ und $n$ zwei ganze Zahlen
sind,
\[\frac{a+b}{c}>\frac{m}{n}>\frac{a'+b'}{c'},\]
dann ist $n(a+b)>mc$ und also
\[\frac{b}{c}>\frac{mc-na}{nc},
\qquad \frac{mc'-na'}{nc'}>\frac{b'}{c'}.\]

Andererseits folgt aber leicht aus der Voraussetzung $a:c=a':c'$, dass
auch
\[\frac{mc-na}{nc}=\frac{mc'-na'}{nc'}\]
ist, also $b:c>b':c'$, w.~z.~b.~w.

Hiermit ist also nachgewiesen, dass auch die Zahlen, wie wir sie
definirt haben, eine messbare Menge bilden. Sind $a$ und $c$ einer
stetigen Mannigfaltigkeit entnommen, so bilden auch bei feststehendem
$c$ die Verhältnisse $a:c$ eine stetige Menge und es folgt also, da
es überhaupt stetige Mengen giebt, dass auch die Zahlen eine stetige
Menge bilden.

Sind $\alpha,\beta,\gamma,\delta$ jetzt Zahlen, so kann man aus der
Proportion $\alpha:\beta=\gamma:\delta$ eine beliebige der vier Zahlen
durch die drei anderen gegebenen bestimmen. Setzt man $\delta=1$ und
sucht $\alpha$, so erhält man die \emph{Multiplication}
$\alpha=\beta\gamma$, und die Vertauschbarkeit der Factoren ist eine
Folge des Satzes, dass $\alpha:\gamma=\beta:\delta$ aus
$\alpha:\beta=\gamma:\delta$ folgt. Sucht man $\gamma$, so erhält man
die Division; und aus der oben gegebenen Definition der Addition folgt
die Grundformel $\alpha(\beta+\gamma)=\alpha\beta+\alpha\gamma$. Die vier
Grundrechnungsarten sind also in dem Gebiete der Zahlen ausführbar mit
der einzigen Beschränkung, dass bei der Subtraction der Subtrahend
kleiner sein muss als der Minuend.

\Strich

\NFolio{1}{15}Die Construction eines Schnittes in der Reihe der Zahlen liefert
stets den Beweis für die Existenz einer Zahl, die bestimmten
Anforderungen genügt. So erhält man einen Schnitt $(A,B)$, wenn man
alle und nur die Zahlen, deren Quadrat kleiner als eine bestimmte Zahl
$\alpha$ ist, in $A$ aufnimmt; diesem Schnitt entspricht eine bestimmte
Zahl, deren Quadrat gleich $\alpha$ ist und die mit $\sqrt\alpha$
bezeichnet wird, und dadurch wird die Existenz der Quadratwurzeln
nachgewiesen.

Auf die Schnitte lassen sich auch die von G.\ Cantor zur
Definition der Irrationalzahlen eingeführten Zahlenreihen zurückführen.\footnote{
Cantor, Ueber die Ausdehnung eines Satzes aus der Theorie der
trigonometrischen Reihen. Mathematische Annalen, Bd.~5 (1872); vergl.
auch Heine, Elemente der Functionenlehre. Journal für
Mathematik, Bd.~74 (1872).}

Nach Cantor ist unter einer Zahlenreihe irgend ein
unbegrenztes, in bestimmter Weise geordnetes System von Zahlen zu
verstehen:
\[S=x_1,x_2,x_3,x_4\ldots\]
von der Beschaffenheit, dass es eine bestimmte Zahl $g$ giebt, unter
die keine der Zahlen $S$ heruntersinkt, und dass, wenn $\delta$ eine
beliebig gewählte Zahl ist, und $x_n,x_m$ verschiedene Elemente aus
$S$ sind, $x_n-x_m$ oder $x_m-x_n$ immer kleiner bleibt als $\delta$,
wenn $m$ und $n$ eine hinlänglich grosse Zahl überschritten haben.

Es giebt immer Zahlen, die von den Zahlen einer solchen Reihe nicht
überschritten werden; denn hat man $\delta$ gewählt und $n$ passend
bestimmt, so überschreitet $x_m$, welchen Werth auch $m$ haben mag,
niemals die grösste der Zahlen $x_1,x_2\ldots x_n,x_n+\delta$. Man
erhält nun einen Schnitt $(A,B)$, wenn man die Zahlen nach $B$ wirft,
die, wenn $n$ einen hinlänglich hohen Werth hat, von keinem $x_n$ mehr
überschritten werden, und alle anderen Zahlen (die also von unendlich
vielen $x_n$ überschritten werden) nach $A$. Wird dieser Schnitt durch
die Zahl $\alpha$ erzeugt, so giebt es, wie klein auch $\varepsilon$
sei, immer unendlich viele Zahlen $x_n$ zwischen
$\alpha-\varepsilon$ und $\alpha$\Sic{1x2}, und man kann sagen, dass diese durch
$S$ vollkommen bestimmte Zahl $\alpha$ durch die Zahlenreihe $S$
erzeugt wird. Nach Cantor ist die Zahlenreihe $S$ geradezu
die Definition der Zahl $\alpha$. Selbstverständlich kann eine und dieselbe
\NFolio{1}{16}Zahl $\alpha$ durch sehr verschiedene Zahlenreihen erzeugt werden.
Diese Zahlenreihen sind aber alle als unter einander gleich zu
betrachten. Man kann unter Anderem die Zahlen von $S$ alle als
rationale Brüche annehmen. Es lässt sich auch umgekehrt leicht
nachweisen, dass man zu jeder gegebenen Zahl $\alpha$ immer
Zahlenreihen $S$ angeben kann, durch die $\alpha$ erzeugt wird, so dass
also die Gesammtheit der Zahlenreihen $S$ gleichfalls eine stetige
Menge bildet.

\Strich

Bei der Erklärung der Grundrechnungsarten hat sich bei der Subtraction
eine unbequeme Beschränkung ergeben, von der wir uns freimachen durch
Einführung der \emph{Null} und der \emph{negativen Zahlen}.

Es möge $x$ jedes Element des bisher definirten Zahlensystems
bedeuten, das wir jetzt als das System der \emph{positiven Zahlen}
bezeichnen wollen. Wir nehmen dies Zahlensystem ein zweites Mal und
bezeichnen zum Unterschied in diesem zweiten System, das als das
System der \emph{negativen Zahlen} bezeichnet werden soll, jedes
Element mit $-x$. Das zweite System ordnen wir nun dem ersten gerade
entgegengesetzt, so dass überall, wo in dem System $x$ „grösser“
steht, in dem System $-x$ „kleiner“ gesetzt wird, und umgekehrt.
Addition und Subtraction werden in $-x$ ebenso erklärt wie in $x$, so
dass $(-x)+(-y)=-(x+y)$; $(-x)-(-y)=-(x-y)$ sein soll.

Wir wollen aber diese beiden Zahlensysteme in der Weise zusammenordnen,
dass jedes $-x$ kleiner sein soll als jedes $x$. Wir erhalten so eine
geordnete Menge, in der kein grösstes und kein kleinstes Element
vorhanden ist. Dieses System ist auch im Allgemeinen stetig, nur der
einzige Schnitt $(-x,x)$ wird durch kein Element erzeugt, und hier, wo
beide Systeme zusammenstossen, ist also noch eine Verletzung der
Stetigkeit vorhanden. Um die Stetigkeit herzustellen, müssen wir also
dem Schnitt $(-x,x)$ entsprechend noch eine Zahl \emph{Null oder} 0
hinzufügen, die eben durch diesen Schnitt definirt ist. Dann haben wir
eine geordnete stetige, beiderseits unbegrenzte Menge, die vollständige
Reihe der \emph{reellen} Zahlen.

In dem so erweiterten Zahlenbereiche erklären wir nun die Addition
allgemein, indem wir definitionsweise setzen:
\NFolio{1}{17}\[x+(-x)=0,
\qquad x+0=x,\]
\[\Tight x+(-y)=x-y,\quad \text{wenn }x>y,
\quad =-(y-x),\quad \text{wenn }y>x.\]

Bei dieser Erklärung der Addition gelten, wenn $z_1,z_2,z_3$ irgend
drei Zahlen des ganzen Zahlenbereiches sind, die Gesetze:
\[z_1+z_2=z_2+z_1,
\qquad (z_1+z_2)+z_3=z_1+(z_2+z_3),\]
die man das commutative und das associative Gesetz nennt. Man bildet
die Summe aus einer beliebigen Anzahl von Summanden, indem man nach
Belieben der Reihe nach je zwei Summanden zu einer Summe vereinigt. Die
Subtraction braucht nicht mehr besonders berücksichtigt zu werden,
wenn man $z_1-z_2$ durch $z_1+(-z_2)$ erklärt und $-(-z)=z$ setzt.

Man stellt die Zahlenreihe anschaulich durch Punkte dar, indem man von
einem festen mit $0$ bezeichneten Punkte einer geraden Linie die
positiven Zahlen als Strecken nach der einen, etwa der rechten, die
negativen Zahlen nach der anderen (linken) Seite aufträgt. Das Bild der
Summe zweier Strecken $z_1+z_2$ erhält man, wenn man von dem Punkte
$z_1$ aus die Strecke von der Länge $\pm z_2$ nach der rechten oder
nach der linken Seite abträgt, je nachdem $z_2$ positiv oder negativ
ist.

Die Multiplication und Division wird in den erweiterten Zahlenbereich
durch die Gleichungen
\[x(-y)=(-x)y=-xy\]
\[\Tight (-x)(-y)=xy,
\qquad 0x=0\]
erklärt. Die Division als die Umkehrung der Multiplication ist immer
möglich, ausser wenn der Divisor Null ist.

\Strich

Eine fernere Erweiterung des Zahlbegriffes besteht in der Einführung
der \emph{complexen Grössen}. Wir combiniren je zwei Zahlen der
gesammten Zahlenreihe zu Paaren $(x,y)$, und betrachten zwei solche
Paare $(x,y)$ und $(a,b)$ nur dann als gleich, wenn $x=a$, $y=b$ ist.
Diese Zahlenpaare bilden eine Mannigfaltigkeit, deren Elemente zwar
nicht geordnet werden, mit denen aber die Rechenoperationen der
Addition, Subtraction, Multiplication und Division vorgenommen werden
sollen, nach folgenden Regeln. Es sei
\[(x,y)+(a,b)=(x+a,y+b),\]
\[\Tight (x,y)(a,b)=(xa-yb,xb+ya),\]
\NFolio{1}{18}und wir setzen ausserdem fest, dass $(x,0)=x$ sei, was diesen
Gleichungen nicht widerspricht. Es ist $(x,y)$ nur dann $=0$, wenn $x$
und $y$ beide gleich Null sind. Ferner bezeichnen wir zur Abkürzung
$(0,1)$ mit $i$. Dann ergeben obige Gleichungen die Folgerungen:
\[(x,0)(0,1)=(0,x)\quad\text{oder}\quad =ix,\]
\[\Tight (x,0)+(0,y)=(x,y)=x+yi,\]
\[\Tight x+yi+a+bi=(x+a)+(y+b)i\]
und die Umkehrung der Addition:
\[x+yi-(a+bi)=(x-a)+i(y-b),\]
ferner die Multiplication:
\[(x+yi)(a+bi)=xa-yb+i(xb+ya),
\qquad i^2=-1,\]
\[\Tight (x+yi)(x-yi)=x^2+y^2,\]
\[\Tight x+yi=(a+bi)\frac{(a-bi)(x+yi)}{(a^2+b^2)}\]
oder
\[\frac{x+yi}{a+bi}=\frac{ax+by+i(ay-bx)}{a^2+b^2},\]
wodurch die Division erklärt ist, ausser wenn $a+bi=0$ ist. Zahlen von der Form $ix$ heissen \emph{rein imaginäre Zahlen} und
$i$ die imaginäre Einheit. Die Zahlen $a+bi$ heissen
\emph{imaginär} oder \emph{complex}. Das System der
\emph{reellen} und der \emph{rein imaginären} Zahlen sind
darunter als Specialfälle enthalten.

Es sind also in dem Gebiete der \emph{complexen Zahlen} $x+yi$ die
Grundrechnungsarten unbegrenzt auszuführen (mit Ausnahme der Division
durch Null), und die Rechnung mit den reellen Zahlen ist ein
Specialfall davon.

Man stellt die complexen Zahlen $z=x+yi$ nach Gauss
geometrisch durch die Punkte einer Ebene dar, indem man ein
rechtwinkliges Coordinatensystem zu Grunde legt und den Punkt mit den
Coordinaten $x,y$ als Bild des Zahlwerthes $z$ betrachtet. Die Punkte
der $x$-Axe stellen in der oben besprochenen Weise die reellen Zahlen
$x$ dar. Die Punkte der $y$-Axe sind die Bilder der rein imaginären
Zahlen $yi$. Der Coordinatenanfangspunkt ist das Bild der Zahl $0$.
Der Radiusvector vom Nullpunkte nach dem Punkte $z$ hat den Zahlwerth
$\varrho=\sqrt{x^2+y^2}$, der der \emph{absolute Werth} oder der
Betrag oder, nach älterer Ausdrucksweise, der Modulus der complexen
Zahl $z$ genannt wird.

\NFolio{1}{19}Die einzige Zahl $0$ hat den absoluten Werth $0$. Jede positive Zahl
kommt bei unendlich vielen complexen Zahlen als absoluter Werth vor und
die Bildpunkte aller Zahlen mit demselben absoluten Werthe liegen auf
einem Kreise, dessen Mittelpunkt im Coordinatenanfangspunkte liegt.

Zwei imaginäre Zahlen, die sich nur durch das Vorzeichen von $i$
unterscheiden, also $x+yi$ und $x-yi$, heissen conjugirt imaginär. Ihr
Product ist das Quadrat des absoluten Werthes von jeder von ihnen.

Wenn von zwei conjugirten imaginären Zahlen die eine gleich Null ist,
so ist auch die andere gleich Null, und man kann also in jeder
richtigen Zahlengleichung $i$ durch $-i$ ersetzen, ohne dass die
Richtigkeit gestört wird.

Wir wollen noch den oft angewandten Satz anführen, dass der absolute
Werth einer Summe zweier von Null verschiedener complexer Zahlen
niemals grösser ist, als die Summe der absoluten Werthe der Summanden,
und nur dann gleich, wenn das Verhältniss (der Quotient) beider
Summanden reell und positiv ist. Sei nämlich
\[z=x+yi,
\qquad c=a+bi,
\qquad Z=(x+a)+(y+b)i,\]
\[\Tight \varrho^2=x^2+y^2,
\qquad r^2=a^2+b^2,
\qquad R^2=(x+a)^2+(y+b)^2,\]
dann ist
\[(r+\varrho-R)(r+\varrho+R)
   =(r+\varrho)^2-R^2=2(r\varrho-ax-by);\]
das ist sicher positiv, wenn $ax+by\leqq 0$ ist. Wenn aber $ax+by>0$
ist, so folgt aus
\[r^2\varrho^2-(ax+by)^2=(ay-bx)^2,\]
dass $r\varrho\geqq ax+by$ ist, und nur dann gleich, wenn $ay-bx=0$.
Daraus also ergiebt sich, dass $r+\varrho>R$ ist und nur in dem
besonderen Falle $r+\varrho=R$, wenn $ay-bx=0$, $ax+by>0$, woraus das
Gesagte folgt.

Bei der geometrischen Darstellung ist dieser Satz ein Ausdruck dafür,
dass in einem Dreieck eine Seite kleiner ist, als die Summe der beiden
anderen. Der Satz hat noch die andere Folge, dass der absolute Werth
einer Summe nicht kleiner sein kann, als die Differenz der absoluten
Werthe der Summanden. Denn wenden wir den vorigen Satz auf die Summe
$c=Z-z$ an, so folgt $r\leqq R+\varrho$ oder
\[R\geqq r-\varrho.\]

\NFolio{1}{20}Die Gleichheit findet hier nur dann statt, wenn der Quotient $z:c$
reell und negativ ist.

\Strich

Es ist noch ein Wort über das wichtigste Hülfsmittel der Algebra, die
Buchstabenrechnung, zu sagen. Die Anwendung dieses Hülfsmittels ist so
allgemein, dass man bisweilen das Wort Buchstabenrechnung geradezu
synonym mit Algebra gebraucht. Die Regeln, wie mit solchen
Buchstabenausdrücken gerechnet wird, setzen wir als bekannt voraus.
Gleichungen zwischen Buchstabenausdrücken können von zweierlei Art
sein; entweder es sind sogenannte Identitäten, d.\,h. die zwei einander
gleich gesetzten Ausdrücke können durch Anwendung der Rechenregeln so
umgeformt werden, dass beide Ausdrücke genau übereinstimmen. Man erhält
dann aus solchen Buchstabengleichungen richtige Zahlengleichungen, wenn
die Buchstaben durch irgend welche, sei es reelle, sei es complexe
Zahlen ersetzt werden, vorausgesetzt, dass dabei nicht die Forderung
der Division durch Null auftritt. Die Buchstaben in solchen Gleichungen
werden oft auch als Variable bezeichnet, weil man sich vorstellen
kann, ohne je zu einem Widerspruch zu gelangen, dass für die Buchstaben
nach und nach andere und andere Zahlwerthe gesetzt werden.

Eine andere Art von Gleichungen zwischen Buchstabenausdrücken haben
nicht diesen Charakter der Identität. Sie enthalten vielmehr eine
Forderung, die an die Zahlen gestellt werden\Sic{1x3}, die man ohne einen Fehler
zu begehen für die Buchstaben einsetzen darf. Die Algebra hat die
Aufgabe, Zahlwerthe zu ermitteln, die einer solchen Forderung genügen,
\emph{die Gleichung zu lösen}. In diesen Gleichungen werden die Buchstaben
auch als „\emph{Unbekannte}“ bezeichnet. Es kommen sehr häufig in
ein und derselben Gleichung Buchstaben von zwei Arten vor, solche, für
die beliebige Zahlwerthe gesetzt werden sollen, und andere, deren
Zahlwerth erst ermittelt werden soll.

\UnitStart{c-1-1}{1}{Abschnitt 1. Rationale Functionen.}{Band I, Abschnitt 1}
\NextFolio{1}{21}\BookHead{Erstes Buch.}{Die Grundlagen.}
\NextFolio{1}{23}\ChapterHead{Erster Abschnitt.}{Rationale Functionen.}
\WSec{1}{1}{Ganze Functionen.}{Ganze Functionen.}
Nächster Gegenstand der Betrachtung sind \emph{ganze rationale}
oder auch kurz \Example{51}\emph{ganze Functionen einer Veränderlichen}. Wir verstehen darunter Ausdrücke von folgender Form:
\Weq{e-1-1-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n,}
worin $n$ ein ganzzahliger Exponent, der \emph{Grad} der Function $f(x)$ ist.
Der Grad ist eine \emph{natürliche} Zahl. Bisweilen ist aber auch
nützlich, von ganzen rationalen Functionen
0ten Grades zu sprechen, worunter eine Constante
verstanden wird. $x$ heisst die \emph{Veränderliche}, $a_0,a_1,a_2\ldots a_{n-1},a_n$ die \emph{Coëfficienten}. Sowohl
$x$ als $a_0,a_1\ldots a_n$ sind Symbole für unbestimmte Grössen, mit
denen nach den Regeln der Buchstabenrechnung verfahren wird, für die
auch unter Umständen bestimmte Zahlwerthe gesetzt werden können (vgl.
die Einleitung).

Wenn die Function $f(x)$ in der Weise wie in \Go{\Here-e-1-1-1}{(1)} geschrieben ist, so
nennen wir sie nach \emph{absteigenden Potenzen von $x$ geordnet}.
Die Summanden können in jeder beliebigen anderen Reihenfolge
angeordnet, also z.\,B. auch nach aufsteigenden Potenzen von $x$
geordnet sein:
\[f(x)=a_n+a_{n-1}x+\cdots+a_1x^{n-1}+a_0x^n.\]

Durch Addition (Subtraction) und Multiplication ganzer rationaler
Functionen entstehen wieder ganze rationale Functionen. Die
Vorschriften der Buchstabenrechnung geben unmittelbar die
Bildungsgesetze dieser neuen Functionen.

Bei der Addition ist der Coëfficient irgend einer Potenz $x^\nu$ in
der Summe gleich der Summe der Coëfficienten von $x^\nu$ in den
einzelnen Summanden. Der Grad der entstandenen Function ist
\NFolio{1}{24}gleich dem höchsten der Grade der Summanden und kann sich nur in dem
besonderen Falle erniedrigen, wenn der höchste Grad in mehreren
Summanden vorkommt und die Summe der Coëfficienten der höchsten
Potenzen gleich Null ist.

Bei der Multiplication zweier oder mehrerer ganzer rationaler
Functionen entsteht eine Function, deren Grad gleich der Summe der
Grade der Factoren ist.

Um für das Product das Bildungsgesetz der Coëfficienten zu übersehen,
setzen wir
\Weq{}{2}{\begin{aligned}
A(x)&=a_0x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots,\\
B(x)&=b_0x^n+b_1x^{n-1}+b_2x^{n-2}+\cdots,
\end{aligned}}
\Weq{}{3}{\Tight A(x)B(x)=C(x)=c_0x^{m+n}+c_1x^{m+n-1}+c_2x^{m+n-2}+\cdots}
und erhalten
\[\begin{aligned}
c_0&=a_0b_0,\\
c_1&=a_0b_1+a_1b_0,\\
c_2&=a_0b_2+a_1b_1+a_2b_0,\\
 &\cdots,
\end{aligned}\]
oder in allgemeinen Zeichen, wenn $\nu$ eine der Zahlen
$0,1,2\ldots m+n$ bedeutet:
\Weq{e-1-1-4}{4}{c_\nu=a_0b_\nu+a_1b_{\nu-1}+a_2b_{\nu-2}+\cdots a_{\nu-1}b_1+a_\nu b_0,}
worin alle $a$, deren Index grösser als $m$, und alle $b$, deren Index
grösser als $n$ ist, gleich Null zu setzen sind. Denn $c_\nu$ ist der
Coëfficient von $x^{m+n-\nu}$, und es entsteht also
$c_\nu x^{m+n-\nu}$ durch Multiplication aller Glieder von der Form
$a_\mu x^{m-\mu}$ mit allen Gliedern der Form
$b_{\nu-\mu}x^{n-\nu+\mu}$ und darauf folgende Addition. Sind $a_0$
und $b_0=1$, so ist auch $c_0=1$.

\emph{Hat in allen Factoren eines solchen Products die höchste
Potenz von $x$ den Coëfficienten $1$, so ist auch im Product der
Coëfficient der höchsten Potenz $=1$.}

Aus diesen Vorschriften für die Rechnung mit ganzen Functionen folgt,
dass die Regeln des Rechnens, die sich in Formeln wie $ab=ba$,
$(ab)c=a(bc)$, $(a+b)c=ac+bc$ und ähnlichen aussprechen, auch wenn
$a,b,c$ ganze Functionen von $x$ sind, gelten, und zwar in dem Sinne,
dass ganze Functionen nur dann als gleich gelten, wenn gleich hohe
Potenzen gleiche Coëfficienten haben.

Unter ganzen Functionen mehrerer Veränderlichen verstehen wir Summen
von Producten von ganzen, positiven Potenzen der Veränderlichen
$x,y,z\ldots$ mit irgend welchen Coëfficienten, die als constant
gelten. Man kann sich diese Functionen entstanden
\NFolio{1}{25}denken aus den Functionen einer Veränderlichen $x$, wenn man darin die
Coëfficienten $a_0,a_1\ldots a_n$ selbst wieder als ganze rationale
Functionen von anderen Veränderlichen $y,z\ldots$ auffasst. So
entstehen Functionen von $m$ Veränderlichen aus Functionen von $m-1$
Veränderlichen. Alle Glieder einer solchen Function sind von der Form
$x^r y^s z^t\ldots$, multiplicirt mit einem Coëfficienten, und wenn die
Function gehörig zusammengefasst ist, so kommt jede Combination der
Exponenten $r,s,t\ldots$ nur einmal vor. Zwei so geordnete ganze
Functionen gelten nur dann als einander gleich, wenn sie dieselben
Producte $x^r y^s z^t\ldots$ mit denselben Coëfficienten enthalten.

\WSec{1}{2}{Ein Satz von Gauss.}{Ein Satz von Gauss.}
Wir wollen sogleich eine Anwendung der Multiplicationsregel zweier
ganzer rationaler Functionen machen zum Beweise eines Satzes von
Gauss, der uns später noch nützlich sein wird, hier aber zur Einführung
in die Rechnungsweise und als Beispiel dienen soll.\footnote{Gauss,
\emph{Disquisitiones arithmeticae}, Art.~42.}

Wir betrachten hier den Fall, dass die Coëfficienten in den Functionen
$A(x),B(x)$ \emph{ganze Zahlen} sind, so dass nach \Go{\Here-e-1-1-4}{(4)} auch die Coëfficienten
von $C(x)=A(x)B(x)$ ganze Zahlen sind.

Wenn die sämmtlichen ganzzahligen Coëfficienten $a_0,a_1,\ldots a_m$ einer Function $A(x)$ keinen gemeinschaftlichen
Theiler haben, so heisst die Function $A(x)$ eine
\Example{169}\emph{ursprüngliche} oder \emph{primitive} Function und der Satz, den wir
beweisen wollen, lautet:

\emph{Wenn $A(x)$ und $B(x)$ ursprüngliche Functionen sind, so ist
auch ihr Product $C(x)$ eine ursprüngliche Function.}

Der Beweis ergiebt sich fast unmittelbar aus dem Anblick der Formel
\Go{\Here-e-1-1-4}{(4)}.

Wenn nämlich die sämmtlichen Coëfficienten
$c_0,c_1,c_2\ldots c_{m+n}$, wie sie in \Go{\Here-e-1-1-4}{(4)} angegeben sind, einen
gemeinschaftlichen Theiler haben, der grösser als $1$ ist, so muss es
auch wenigstens eine Primzahl geben, die in allen diesen Coëfficienten
aufgeht. Es sei $p$ eine solche Primzahl; diese kann nach der
Voraussetzung, dass $A(x),B(x)$ ursprünglich seien, weder in allen
$a_0,a_1\ldots a_m$, noch in allen $b_0,b_1\ldots b_n$ aufgehen.

\NFolio{1}{26}Es möge nun $p$ aufgehen in:
\[a_0,a_1\ldots a_{r-1},\quad \text{aber nicht in }a_r,\]
in
\[b_0,b_1\ldots b_{s-1},\quad \text{aber nicht in }b_s,\]
dann ist nach Voraussetzung $r\leqq m$ und kann auch gleich Null sein,
wenn $p$ schon in $a_0$ nicht aufgeht. Ebenso ist $s\leqq n$.

Bilden wir nun nach \Go{\Here-e-1-1-4}{(4)} $c_{r+s}$ und ordnen es in folgender Weise:
\Weq{e-1-2-1}{1}{\begin{aligned}
c_{r+s}={}&a_rb_s+a_{r-1}b_{s+1}+a_{r-2}b_{s+2}+\cdots\\
            &+a_{r+1}b_{s-1}+a_{r+2}b_{s-2}+\cdots
\end{aligned}}
so sieht man unmittelbar, dass $c_{r+s}$ nicht durch $p$ theilbar sein
kann, wie doch angenommen war; denn das erste Glied $a_rb_s$ ist durch
$p$ nicht theilbar, während alle anderen Glieder, da sie mit einem der
Coëfficienten $a_0,\Br a_1\ldots\Br  a_{r-1},\Br b_0,\Br b_1\ldots\Br  b_{s-1}$
multiplicirt sind, durch $p$ theilbar sind. Die Annahme also, dass
$C(x)$ nicht ursprünglich sei, während es $A(x)$ und $B(x)$ sind,
führt zu einem Widerspruch.

Dieser Satz lässt sich übertragen auf Functionen von mehreren
Veränderlichen. Wir nennen eine ganze rationale Function von $m$
Veränderlichen mit ganzzahligen Coëfficienten \emph{ursprünglich}
oder \emph{primitiv}, wenn die Coëfficienten keinen gemeinsamen Theiler
haben, und wir sprechen den Satz aus, dass \emph{das Product von
zwei ursprünglichen Functionen wieder eine ursprüngliche Function
ist}.

Um seine Wahrheit einzusehen, brauchen wir nur in der oben
durchgeführten Betrachtung die Coëfficienten $a_0,a_1,a_2\ldots$ $b_0,b_1,b_2\ldots$ nicht als ganze Zahlen, sondern als ganze rationale
Functionen von $m-1$ Veränderlichen $y,z\ldots$ anzunehmen und eine
solche Function durch eine Primzahl $p$ theilbar zu nennen, wenn alle
ihre Coëfficienten durch $p$ theilbar sind. Setzen wir dann voraus, der
zu beweisende Satz sei bereits für Functionen von $m-1$ Variablen
bewiesen, dann ergiebt die Formel \Go{\Here-e-1-2-1}{(1)} seine Richtigkeit für Functionen
von $m$ Variablen, also seine allgemeine Gültigkeit durch den Schluss
der vollständigen Induction oder den Schluss von $m-1$ auf $m$.

Eine imprimitive Function ist eine solche, deren ganzzahlige
Coëfficienten alle einen gemeinsamen Theiler haben. Diesen Theiler
nennen wir den \emph{Theiler der Function}. Dann können wir den
bewiesenen Satz auch so aussprechen:

\NFolio{1}{27}\emph{Der Theiler eines Productes zweier ganzer Functionen ist
gleich dem Product der Theiler beider Functionen.}

Denn sind $PA$ und $QB$ zwei ganze Functionen mit den Theilern $P$ und
$Q$, so sind $A$ und $B$ ursprüngliche Functionen. Also ist auch
$AB=C$ eine ursprüngliche Function und $PQ$ ist der Theiler der
Function $PA\cdot QB=PQC$.

Wir können dem Satze, insofern er sich auf Functionen einer
Veränderlichen bezieht, ohne seinen Inhalt wesentlich zu ändern,
folgende Fassung geben, in der er besonders nützlich ist.

\emph{Sind}
\[\begin{aligned}
\varphi(x)&=x^m+\alpha_1x^{m-1}+\alpha_2x^{m-2}+\cdots+\alpha_m\\
\psi(x)&=x^n+\beta_1x^{n-1}+\beta_2x^{n-2}+\cdots+\beta_n
\end{aligned}\]
\emph{zwei ganze rationale Functionen, in denen die höchsten
Potenzen von $x$ den Coëfficienten $1$ haben, während die übrigen
Coëfficienten rationale Zahlen sind, so können in dem Product}
\[\varphi(x)\psi(x)=x^{m+n}+\gamma_1x^{m+n-1}
 +\gamma_2x^{m+n-2}+\cdots+\gamma_{m+n}\]
\emph{die Coëfficienten $\gamma$ nicht alle ganze Zahlen sein,
wenn die Coëfficienten $\alpha,\beta$ in $\varphi(x)$ und $\psi(x)$
nicht alle ganze Zahlen sind}.

Denn bezeichnen wir den kleinsten Hauptnenner der Coëfficienten
$\alpha$ von $\varphi$ mit $a_0$, der Coëfficienten $\beta$ von $\psi$
mit $b_0$, so sind $a_0\varphi(x)=A(x)$,
$b_0\psi(x)=B(x)$ primitive Functionen von $x$. Ihr Product
$a_0b_0\varphi(x)\psi(x)$ hätte, wenn die Coëfficienten $\gamma$ ganze
Zahlen wären, den Theiler $a_0b_0$ und wäre also, wenn $a_0$ und $b_0$
nicht beide gleich $1$ wären, nicht primitiv; dies aber wäre ein
Widerspruch mit dem oben bewiesenen Satze.

\WSec{1}{3}{Division.}{Division.}
Es seien, wie bisher
\Weq{}{1}{\begin{aligned}
A&=A(x)=a_0x^m+a_1x^{m-1}+\cdots\\
B&=B(x)=b_0x^n+b_1x^{n-1}+\cdots
\end{aligned}}
zwei ganze rationale Functionen von $x$; es soll aber jetzt vorausgesetzt
\NFolio{1}{28}werden, dass $m\geqq n$ sei und dass $a_0$ und $b_0$ von Null
verschieden sind. Dann ist die Differenz
\Weq{e-1-3-2}{2}{A-\frac{a_0}{b_0}x^{m-n}B}
auch eine ganze rationale Function von $x$, deren Grad aber
\emph{kleiner} ist als $m$, da die höchste Potenz in beiden Gliedern
der Differenz denselben Coëfficienten hat und also herausfällt.

Wir setzen diese Differenz:
\Weq{}{3}{A'=A'(x)=a'_0x^{m'}+a'_1x^{m'-1}+\cdots,
\qquad m'<m.}

Ist nun $m'$ noch $\geqq n$, so können wir in \Go{\Here-e-1-3-2}{(2)} $A'$ an Stelle von
$A$ setzen und dieselbe Schlussweise wiederholen.

So ergiebt sich eine Kette von Gleichungen:
\Weq{e-1-3-4}{4}{\begin{aligned}
A-\frac{a_0}{b_0}x^{m-n}B&=A',\\
A'-\frac{a'_0}{b_0}x^{m'-n}B&=A'',\\
A''-\frac{a''_0}{b_0}x^{m''-n}B&=A''',\\
 &\cdots,
\end{aligned}}
und diese Kette lässt sich so lange fortsetzen, bis der Grad der
entstandenen Function kleiner als $n$ geworden ist. Da nun in der
Reihe der Functionen $A,A',A''\ldots$ der Grad jeder folgenden
\emph{mindestens} um eine Einheit erniedrigt ist, so besteht die
Kette der Gleichungen \Go{\Here-e-1-3-4}{(4)} \emph{höchstens} aus $m-n+1$ Gliedern;
sie kann aber auch weniger Glieder enthalten, wenn sich gleichzeitig
\emph{mehrere} Potenzen herausheben. Addiren wir die sämmtlichen
Gleichungen \Go{\Here-e-1-3-4}{(4)}, bezeichnen die letzte der Functionen $A,A'\ldots$ mit
$C$ und setzen zur Abkürzung
\Weq{}{5}{Q=\frac{a_0}{b_0}x^{m-n}+\frac{a'_0}{b_0}x^{m'-n}+\cdots,}
so dass auch $Q$ eine ganze rationale Function von $x$ ist, so folgt
\Weq{}{6}{A=QB+C.}

Die hier geschilderte Operation, durch die aus $A,B$ die Functionen
$Q,C$ gefunden werden, heisst \emph{Division}. $A$ ist der
\emph{Dividendus}, $B$ der \emph{Divisor}, $C$ der
\emph{Rest} und $Q$ der \emph{Quotient}. \emph{Der Grad des
Restes ist immer niedriger als der Grad des Divisors.}

\NFolio{1}{29}Die Coëfficienten der Functionen $Q$ und $C$ sind aus den
Coëfficienten $a$ und $b$ durch Addition, Subtraction, Multiplication
und Theilung zusammengesetzt. Im Nenner kommen aber nur Potenzen von
$b_0$ vor, und wenn also $b_0=1$ ist, so sind die Coëfficienten von
$Q$ und $C$ ganze Functionen der $a$ und $b$. Die höchste Potenz von
$b_0$, die im Nenner auftreten kann, ist die
$(m-n+1)^{\text{te}}$, da in der Kette \Go{\Here-e-1-3-4}{(4)} in jeder folgenden
Gleichung im Nenner einmal der Factor $b_0$ hinzukommt. Es kann aber
in besonderen Fällen die höchste Potenz von $b_0$ in allen Nennern
eine niedrigere sein.

Nehmen wir z.\,B. für $A$ eine Function dritten Grades
\Weq{}{7}{f(x)=a_0x^3+a_1x^2+a_2x+a_3}
und für $B$ die sogenannte erste Derivirte von $f(x)$, die vom zweiten Grade ist
\Weq{}{8}{f'(x)=3a_0x^2+2a_1x+a_2,}
so erhält man:
\Weq{}{9}{Q=\frac{1}{3}x+\frac{a_1}{9a_0},}
\Weq{}{10}{\Tight C=\frac{6a_0a_2-2a_1^2}{9a_0}x
   +\frac{9a_0a_3-a_1a_2}{9a_0}.}

Wie man die in den Gleichungen \Go{\Here-e-1-3-4}{(4)} vorgeschriebene Rechnung
zweckmässig anordnet, darf hier aus den Elementen als bekannt
vorausgesetzt werden. Wir machen auf die Analogie aufmerksam, die
zwischen dieser Rechnung und der Division im dekadischen Zahlsystem
besteht. Eine Function $f(x)$ stellt eine dekadisch geschriebene Zahl
dar, wenn die Coëfficienten $a_0,a_1\ldots$ ganze Zahlen zwischen Null
(einschliesslich) und $10$ (ausschliesslich) sind, und $x=10$ gesetzt
wird. Lässt man in den Coëfficienten auch Zahlen zu, die grösser als
$10$ sind, so kann man eine Zahl auf verschiedene Arten durch $f(x)$
darstellen. Man wendet dies bei dem Divisionsverfahren an, um auf die
einfachste Weise in den Resultaten gebrochene und negative
Coëfficienten zu vermeiden.

\NextFolio{1}{30}\WSec{1}{4}{Theilung durch eine lineare Function.}{Theilung durch eine lineare Function.}
Wir wollen die allgemeine Vorschrift für die Division noch auf einen
besonderen Fall anwenden. Es sei der Dividend
\Weq{e-1-4-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
beliebig, dagegen der Divisor vom \emph{ersten Grade} oder, wie man auch sagt,
\emph{linear}. Wir wollen auch den Coëfficienten der ersten Potenz von $x$ im
Divisor $=1$ voraussetzen und also den Divisor in der einfachen Form
$(x-\alpha)$ annehmen, worin $\alpha$ beliebig bleibt. Der Quotient
$Q$ ist in diesem Falle vom $(n-1)^{\text{ten}}$ Grade und der
Rest $C$ vom 0ten Grade, d.\,h. von $x$ unabhängig.
Setzen wir also
\Weq{e-1-4-2}{2}{f(x)=(x-\alpha)Q+C,}
so enthält $C$ das $x$ nicht mehr, und wenn wir
\Weq{}{3}{Q=q_0x^{n-1}+q_1x^{n-2}+\cdots+q_{n-2}x+q_{n-1}}
setzen, so folgt aus \Go{\Here-e-1-4-2}{(2)}:
\Weq{}{4}{\begin{aligned}
f(x)={}&q_0x^n+q_1x^{n-1}+\cdots+q_{n-2}x^2+q_{n-1}x+C\\
 &-\alpha q_0x^{n-1}-\cdots-\alpha q_{n-3}x^2
   -\alpha q_{n-2}x-\alpha q_{n-1},
\end{aligned}}
und aus der Vergleichung mit \Go{\Here-e-1-4-1}{(1)}:
\Weq{}{5}{\begin{aligned}
q_0&=a_0\\
q_1-\alpha q_0&=a_1\\
q_2-\alpha q_1&=a_2\\
 &\cdots\\
q_{n-1}-\alpha q_{n-2}&=a_{n-1}\\
C-\alpha q_{n-1}&=a_n.
\end{aligned}}

Daraus erhält man
\Weq{e-1-4-6}{6}{\begin{aligned}
q_0&=a_0\\
q_1&=a_0\alpha+a_1\\
q_2&=a_0\alpha^2+a_1\alpha+a_2\\
 &\cdots\\
q_{n-1}&=a_0\alpha^{n-1}+a_1\alpha^{n-2}+\cdots a_{n-1}\\
C&=a_0\alpha^n+a_1\alpha^{n-1}+\cdots a_{n-1}\alpha+a_n=f(\alpha).
\end{aligned}}
$C$ entsteht aus $f(x)$, wenn man $x=\alpha$ setzt, und kann also auch
mit $f(\alpha)$ bezeichnet werden.

\NFolio{1}{31}Demnach haben wir auch die Formel
\Weq{}{7}{\frac{f(x)-f(\alpha)}{x-\alpha}=Q(x),}
worin $Q(x)$ eine ganze Function vom Grade $n-1$ ist.

Wenn wir in den Ausdrücken \Go{\Here-e-1-4-6}{(6)} an Stelle der unbestimmten Grösse
$\alpha$ das Zeichen $x$ setzen, so entsteht daraus eine Reihe von
ganzen rationalen Functionen von $x$, die wir, wenn wir der Einfachheit
halber $a_0=1$ setzen, so schreiben:
\Weq{e-1-4-8}{8}{\begin{aligned}
f_0&=1,\\
f_1&=x+a_1,\\
f_2&=x^2+a_1x+a_2,\\
 &\cdots\\
f_{n-1}&=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots a_{n-1}.
\end{aligned}}

Diese Functionen $f_0,f_1\ldots f_{n-1}$ werden uns später noch gute
Dienste leisten. Für jetzt fügen wir noch folgende Bemerkungen bei.

Man kann nach \Go{\Here-e-1-4-8}{(8)} die Potenzen $1,x,x^2\ldots x^{n-1}$ von $x$
linear ausdrücken durch die Functionen $f_0,f_1\ldots f_{n-1}$ und zwar so, dass in den Coëfficienten nur ganze rationale Verbindungen der
$a$ vorkommen, z.\,B.
\[\begin{aligned}
 1&=f_0,\\
x&=f_1-a_1f_0,\\
x^2&=f_2-a_1f_1+(a_1^2-a_2)f_0,\\
 &\cdots,
\end{aligned}\]
und daraus folgt, dass man jede ganze rationale Function von $x$,
deren Grad nicht grösser als $n-1$ ist, gleichfalls linear durch $f_0,f_1,\ldots,f_{n-1}$ ausdrücken kann in der Form
\Weq{}{9}{y_0f_0+y_1f_1+\cdots+y_{n-1}f_{n-1},}
worin die Coëfficienten $y_0,y_1\ldots y_{n-1}$ von $x$ unabhängig
sind.

Ist also $F(x)$ eine beliebige ganze rationale Function von $x$, so
kann man nach \Go{\Here-s-1-3}{\S.\,3}, indem man $f(x)$ als Divisor betrachtet,
\Weq{}{10}{F(x)=Qf(x)+y_0f_0+y_1f_1+\cdots+y_{n-1}f_{n-1}}
setzen, worin auch $Q$ eine ganze rationale Function von $x$ ist.

Zur recurrenten Berechnung der Functionen $f_\nu(x)$ ergiebt sich aus
\Go{\Here-e-1-4-8}{(8)} die Relation:
\Weq{}{11}{f_\nu(x)-xf_{\nu-1}(x)=a_\nu.}

\NextFolio{1}{32}\WSec{1}{5}{Gebrochene Functionen; Theilbarkeit.}{Gebrochene Functionen; Theilbarkeit.}
Wenn $F(x)$ und $f(x)$ zwei ganze rationale Functionen von $x$ sind,
so heisst der Bruch:
\Weq{}{1}{\frac{F(x)}{f(x)}}
eine \emph{gebrochene rationale oder auch kurz
gebrochene oder rationale Function von} $x$.

Ist der Grad des Zählers niedriger als der Grad des Nenners, so heisst
die Function \emph{echt gebrochen}, im entgegengesetzten Falle
unecht gebrochen.

Nach \Go{\Here-s-1-3}{\S.\,3} lassen sich die ganzen rationalen Functionen $Q$ und
$\varphi(x)$ so bestimmen, dass
\Weq{}{2}{F(x)=Qf(x)+\varphi(x),}
und der Grad von $\varphi(x)$ kleiner als der Grad von $f(x)$ ist;
demnach ist
\Weq{}{3}{\frac{F(x)}{f(x)}=Q+\frac{\varphi(x)}{f(x)}}
und daraus der Satz:

\emph{Jede gebrochene Function kann in die Summe aus einer ganzen
und einer echt gebrochenen Function zerlegt werden.}

Ist $n$ der Grad von $f(x)$, so ist der Grad von $\varphi(x)$ höchstens
$n-1$, er kann aber auch niedriger sein; insbesondere kann auch der
Fall eintreten, dass $\varphi(x)$ \emph{identisch verschwindet}.

\emph{In diesem Falle heisst die Function $F(x)$ durch $f(x)$
theilbar}. Die Function
\[\frac{F(x)}{f(x)}\]
ist in diesem Falle nur scheinbar gebrochen, in Wirklichkeit der \emph{ganzen}
Function $Q$ gleich.

Die Formel
\[\frac{x^m-1}{x-1}=x^{m-1}+x^{m-2}+x^{m-3}+\cdots+1\]
giebt hierfür ein einfaches Beispiel.

\NFolio{1}{33}Für die Theilbarkeit von Functionen gelten dieselben Gesetze, wie für die Theilbarkeit der Zahlen, insbesondere die folgenden:

1. \emph{Wenn die Function $F(x)$ durch die Function $f(x)$, $f(x)$ durch eine dritte Function $\varphi(x)$ theilbar ist, so ist auch $F(x)$ durch $\varphi(x)$ theilbar.}

Denn ist
\[F=Qf,
\qquad
f=q\varphi,\]
worin $Q$ und $q$ ganze rationale Functionen sind, so ist
\[F=Qq\varphi,\]
und da $Qq$ eine ganze rationale Function ist, $F$ durch $\varphi$ theilbar.

2. \emph{Ist $F(x)$ durch $f(x)$ theilbar und $Q$ eine beliebige ganze rationale Function, so ist auch $QF(x)$ durch $f(x)$ theilbar.}

3. \emph{Ist $F(x)$ und $f(x)$ durch $\varphi(x)$ theilbar, so ist auch $F(x)\pm f(x)$ durch $\varphi(x)$ theilbar, oder allgemeiner:}

4. \emph{Sind $F_1,F_2\ldots$ durch $f(x)$ theilbar und $Q_1,Q_2\ldots$ beliebige ganze rationale Functionen, so ist auch $Q_1F_1+Q_2F_2+\cdots$ durch $f(x)$ theilbar.}

Der letzte Satz umfasst die beiden vorhergehenden und wird einfach so bewiesen.

Sind $F_1,F_2\ldots$ durch $f$ theilbar, so kann man die ganzen rationalen Functionen $\Phi_1,\Phi_2\ldots$ so bestimmen, dass
\[F_1=\Phi_1f,\qquad F_2=\Phi_2f\ldots\]
und folglich
\[Q_1F_1+Q_2F_2+\cdots=(Q_1\Phi_1+Q_2\Phi_2+\cdots)f.\]

Da nun $Q_1\Phi_1+Q_2\Phi_2+\cdots$ eine ganze rationale Function ist, so ist der Satz bewiesen.

5. \emph{Jede Function ist durch sich selbst theilbar.}

In Bezug auf die Theilbarkeit oder Untheilbarkeit von Functionen wird nichts geändert, wenn die Functionen mit beliebigen, von $x$ unabhängigen Factoren multiplicirt werden.

Eine von $x$ unabhängige, von Null verschiedene Grösse kann als Function nullten Grades aufgefasst werden. Nennen wir eine solche Grösse eine \emph{Constante}, so können wir sagen:

6. \emph{Jede Function ist durch jede Constante theilbar.}

\NFolio{1}{34}Wenn eine Function durch eine andere theilbar ist, so ist der Grad des Quotienten gleich der Differenz des Grades des Dividenden und des Grades des Divisors. Ersterer kann also nicht kleiner sein als letzterer. Sind die Grade gleich, so ist der Quotient eine Constante, und daraus folgt:

7. \emph{Wenn von zwei ganzen rationalen Functionen gleichen Grades die eine durch die andere theilbar ist, so unterscheiden sie sich nur durch einen constanten Factor von einander, und es ist auch die zweite durch die erste theilbar.}

8. \emph{Nach \Go{\Here-s-1-4}{\S.\,4} ist die nothwendige und hinreichende Bedingung dafür, dass die Function $f(x)$ durch die lineare Function $x-\alpha$ theilbar ist, die dass $f(\alpha)=0$ sei.}

\WSec{1}{6}{Grösster gemeinschaftlicher Theiler.}{Grösster gemeinschaftlicher Theiler.}
Es ist eine Aufgabe von fundamentaler Bedeutung, zu entscheiden, ob zwei ganze rationale Functionen ausser den Constanten noch einen anderen gemeinschaftlichen Theiler haben. Man findet die Lösung durch den \emph{Algorithmus des grössten gemeinschaftlichen Theilers} ganz in derselben Weise, wie die entsprechende Frage in Bezug auf die Theilbarkeit ganzer Zahlen beantwortet wird. (S. die Einleitung.)

Es seien
\Weq{}{1}{f(x)=A,\qquad \varphi(x)=A'}
zwei gegebene Functionen; der Grad von $\varphi(x)$ möge niedriger oder wenigstens nicht höher als der von $f(x)$ sein.

Wir dividiren $A$ durch $A'$ und bezeichnen den Rest, dessen Grad niedriger ist als der Grad von $A'$, mit $A''$, also:
\[A=Q'A'+A'';\]
nun dividiren wir $A'$ durch $A''$ und bezeichnen den Rest mit $A'''$, und fahren so fort in der Bildung der Functionenreihe:
\Weq{}{2}{A,A',A'',A'''\ldots,}
deren Grade $n,n',n'',n'''\ldots$ immer abnehmen und folglich nach einer endlichen Anzahl von Divisionen auf Null heruntergehen. Der letzte Rest vom Grade Null, der also eine Constante ist, sei $A^{(\nu)}$. Dann haben wir die Kette der Gleichungen:
\Weq{e-1-6-3}{3}{\Folio{1}{35}\begin{aligned}
A&=Q'A'+A''\\
A'&=Q''A''+A'''\\
&\cdots\\
A^{(\nu-3)}&=Q^{(\nu-2)}A^{(\nu-2)}+A^{(\nu-1)}\\
A^{(\nu-2)}&=Q^{(\nu-1)}A^{(\nu-1)}+A^{(\nu)},
\end{aligned}}
worin $A^{(\nu)}$ eine Constante ist.

Wenn nun $A,A'$ irgend einen gemeinsamen Theiler haben, so ist dieser nach den Sätzen des vorigen Paragraphen, wie der Anblick der Gleichungen \Go{\Here-e-1-6-3}{(3)} lehrt, auch Theiler von $A'',A''',A''''$ u.\,s.\,f. bis $A^{(\nu)}$. Ist $A^{(\nu)}$ eine von Null verschiedene Constante, so kann also kein von $x$ abhängiger Theiler von $f(x)$ und $\varphi(x)$ existiren. Solche Functionen heissen \Example{158}\emph{theilerfremd} oder \emph{relativ prim}. Man sagt auch, indem man nur die von $x$ abhängigen Theiler berücksichtigt, \emph{die Functionen haben keinen gemeinsamen Theiler}.

Die Bedingung, dass die beiden Functionen einen gemeinsamen Theiler haben, ist also:
\Weq{}{4}{A^{(\nu)}=0.}
In diesem Falle ist $A^{(\nu-1)}$ Theiler von $A^{(\nu-2)}$, wie die letzte Gleichung \Go{\Here-e-1-6-3}{(3)} zeigt, und nach der vorletzten dieser Gleichungen Theiler von $A^{(\nu-3)}$ u.\,s.\,f., also auch Theiler von $A$ und $A'$, d.\,h. von $f$ und $\varphi$. Und da umgekehrt jeder gemeinsame Theiler von $A,A'$ auch Theiler von $A^{(\nu-1)}$ ist, so heisst $A^{(\nu-1)}$ der \emph{grösste gemeinsame Theiler} von $f$ und $\varphi$. Der Algorithmus \Go{\Here-e-1-6-3}{(3)} zeigt, dass man $A^{(\nu)}$ oder $A^{(\nu-1)}$ aus den Coëfficienten von $f$ und $\varphi$ durch die \emph{rationalen Rechenoperationen} ableiten kann, und zwar so, dass immer nur durch die Coëfficienten der höchsten Potenzen von $x$ in den Functionen $A,A',A''\ldots$, die von Null verschieden sind, dividirt wird.

Wir wollen diese Betrachtungen auf zwei Beispiele anwenden.

Es seien zunächst:
\Weq{}{5}{\begin{aligned}
A&=a_0x^2+a_1x+a_2\\
B&=b_0x^2+b_1x+b_2
\end{aligned}}
zwei Functionen zweiten Grades, also $a_0,b_0$ von Null verschieden.

\NFolio{1}{36}Der erste Schritt ist die Bildung der Gleichung
\Weq{}{6}{A=\frac{a_0}{b_0}B+C,}
worin
\Weq{}{7}{C=c_0x+c_1}
und
\Weq{e-1-6-8}{8}{c_0=\frac{a_1b_0-b_1a_0}{b_0},\qquad
c_1=\frac{a_2b_0-b_2a_0}{b_0}.}
Ist $c_0=0$, also $C$ constant, so haben $A,B$ nur dann einen gemeinsamen Factor, wenn auch $c_1=0$ ist, und dann ist $A$ durch $B$ theilbar, d.\,h. $A$ und $B$ unterscheiden sich nur durch einen constanten Factor. Ist aber $c_0$ von Null verschieden, so setzen wir die Rechnung fort, indem wir
\[B=QC+D\]
setzen, worin (nach \Go{\Here-s-1-4}{\S.\,4}, wenn dort $\alpha=-c_1:c_0$ gesetzt wird)
\Weq{e-1-6-9}{9}{D=\frac{b_0c_1^2-b_1c_0c_1+b_2c_0^2}{c_0^2}.}

Ist $D$ von Null verschieden, so sind $A,B$ ohne gemeinschaftlichen Theiler. Ist aber $D=0$, so ist $C$ der grösste gemeinschaftliche Factor von $A$ und $B$.

Setzt man die Werthe $c_0,c_1$ aus \Go{\Here-e-1-6-8}{(8)} in \Go{\Here-e-1-6-9}{(9)} ein, so erhält man mit Weglassung des Nenners $b_0c_0^2$ die Bedingung für die Existenz eines gemeinsamen Theilers $C$ von $A$ und $B$ in der Form
\Weq{e-1-6-10}{10}{\begin{aligned}
&a_0^2b_2^2+a_2^2b_0^2-2a_0a_2b_0b_2-a_1a_2b_0b_1-a_0a_1b_1b_2\\
&\qquad{}+a_0a_2b_1^2+a_1^2b_0b_2=0
\end{aligned}}
oder
\Weq{e-1-6-11}{11}{(a_0b_2-b_0a_2)^2+(a_0b_1-a_1b_0)(a_2b_1-a_1b_2)=0.}

Diese Bedingung ist auch erfüllt, wenn $c_0$ und $c_1$ gleich Null sind, und ist also die nothwendige und hinreichende Bedingung dafür, dass $A,B$ einen gemeinsamen Theiler haben.

Die linke Seite von \Go{\Here-e-1-6-10}{(10)} oder \Go{\Here-e-1-6-11}{(11)} heisst die \Example{140}\emph{Resultante der Functionen $A$ und $B$}.

Als zweites Beispiel nehmen wir das schon im \Go{\Here-s-1-3}{\S.\,3} gewählte.

Setzen wir
\Weq{}{12}{\begin{aligned}
f(x)&=a_0x^3+a_1x^2+a_2x+a_3=A\\
f'(x)&=3a_0x^2+2a_1x+a_2=B,
\end{aligned}}
und setzen $a_0$ von Null verschieden voraus, so haben wir nach \Go{\Here-s-1-3}{\S.\,3}:
\Weq{}{13}{\Folio{1}{37}A=QB+C,}
\Weq{}{14}{\Tight C=c_0x+c_1,}
worin
\Weq{e-1-6-15}{15}{c_0=\frac{6a_0a_2-2a_1^2}{9a_0},\qquad
c_1=\frac{9a_0a_3-a_1a_2}{9a_0}.}

Wenn $c_0$ gleich Null ist, so ist hiermit der Algorithmus schon geschlossen; wenn $c_1$ von Null verschieden ist, dann haben $A$ und $B$ keinen gemeinsamen Theiler; ist aber $c_1$ auch gleich Null, so ist $B$ selbst der grösste gemeinsame Theiler von $A$ und $B$, d.\,h. $A$ ist durch $B$ theilbar. Die Bedingungen hierfür sind also:
\Weq{e-1-6-16}{16}{3a_0a_2-a_1^2=0,
\qquad
 9a_0a_3-a_1a_2=0.}

Ist $c_0$ nicht gleich Null, so gehen wir einen Schritt weiter und setzen:
\Weq{}{17}{B=PC+D,}
worin $D$ constant wird und den Ausdruck erhält:
\Weq{e-1-6-18}{18}{D=\frac{a_2c_0^2-2a_1c_0c_1+3a_0c_1^2}{c_0^2}.}

Ist dieser Ausdruck von Null verschieden, so sind $A$ und $B$ theilerfremd, ist er gleich Null, so haben $A$ und $B$ den grössten gemeinschaftlichen Theiler $C$. Setzen wir für $c_0,c_1$ die Werthe \Go{\Here-e-1-6-15}{(15)} ein, lassen den Nenner weg, heben noch den von Null verschiedenen Factor $9a_0$ heraus und kehren das Vorzeichen um, so erhält diese Bedingung nach einfacher Rechnung die Gestalt:
\Weq{e-1-6-19}{19}{a_1^2a_2^2+18a_0a_1a_2a_3-4a_0a_2^3-4a_1^3a_3-27a_0^2a_3^2=0.}
Sie ist, wie man leicht durch Rechnung oder auch aus \Go{\Here-e-1-6-18}{(18)} sieht, auch dann erfüllt, wenn die Bedingungen \Go{\Here-e-1-6-16}{(16)} bestehen, und ist also die nothwendige und hinreichende Bedingung dafür, dass $f(x)$ und $f'(x)$ einen gemeinsamen Theiler haben. Die linke Seite von \Go{\Here-e-1-6-19}{(19)}, die eine ganze rationale und homogene Function der Coëfficienten von $f(x)$ ist, heisst die \Example{30}\emph{Discriminante} der Function $f(x)$.

Wir leiten noch einen Satz aus dem Algorithmus \Go{\Here-e-1-6-3}{(3)} her, der oft angewandt wird.

Aus der ersten dieser Gleichungen folgt:
\Weq{e-1-6-20}{20}{A''=A-Q'A',}
und wenn man diesen Werth von $A''$ in die folgende Gleichung einsetzt:
\[A'''=(1+Q'Q'')A'-Q''A,\]
\NFolio{1}{38}also, wenn mit $p,p'$ ganze rationale Functionen bezeichnet werden:
\Weq{e-1-6-21}{21}{A'''=pA+p'A'.}

Setzt man die Ausdrücke \Go{\Here-e-1-6-20}{(20)}, \Go{\Here-e-1-6-21}{(21)} in die dritte Gleichung \Go{\Here-e-1-6-3}{(3)} ein, so ergiebt sich für $A''''$ wieder ein Ausdruck von der Form \Go{\Here-e-1-6-21}{(21)} und so kann man fortfahren, und erhält schliesslich:
\Weq{e-1-6-22}{22}{A^{(\nu)}=PA+P'A',}
worin $P,P'$ ganze rationale Functionen sind, deren Coëfficienten durch rationale Rechenoperationen aus den Coëfficienten von $A$ und $A'$ zusammengesetzt sind.

In der Formel \Go{\Here-e-1-6-22}{(22)} ist $A^{(\nu)}$ eine Constante. Besonders wichtig ist dieser Satz in dem Falle, wo $A^{(\nu)}$ von Null verschieden, also $A,A'$ relativ prim sind. Setzen wir in diesem Falle
\[P=A^{(\nu)}F(x),\qquad P'=A^{(\nu)}\Phi(x),\]
so können wir nach Weglassung des Factors $A^{(\nu)}$ dem Satz folgenden Ausdruck geben:

I. \emph{Sind $f(x)$ und $\psi(x)$ zwei ganze Functionen ohne gemeinsamen Theiler, so kann man zwei andere ganze Functionen $F(x)$ und $\Phi(x)$ bestimmen, die der Gleichung}
\Weq{e-1-6-23}{23}{F(x)f(x)+\Phi(x)\psi(x)=1}
\emph{identisch genügen}.

Der Satz lässt sich noch verallgemeinern. Multipliciren wir die Gleichung \Go{\Here-e-1-6-23}{(23)} mit einer beliebigen ganzen Function $\chi(x)$ so folgt:
\Weq{e-1-6-24}{24}{F(x)\chi(x)f(x)+\Phi(x)\chi(x)\psi(x)=\chi(x),}
und nach \Go{\Here-s-1-3}{\S.\,3} können wir
\Weq{}{25}{\Phi(x)\chi(x)=Q(x)f(x)+\varphi(x)}
setzen, so dass $Q(x),\varphi(x)$ ganze rationale Functionen von $x$ sind und der Grad von $\varphi(x)$ kleiner ist als der von $f(x)$. Setzen wir dies in \Go{\Here-e-1-6-24}{(24)} ein und setzen an Stelle von $F(x)\chi(x)+Q(x)\psi(x)$ wieder $F(x)$, so erhalten wir:
\[F(x)f(x)+\varphi(x)\psi(x)=\chi(x).\]
Wir können daher den vorigen Satz so verallgemeinern:

II. \emph{Sind $f(x),\psi(x),\chi(x)$ gegebene ganze rationale Functionen, und $f(x)$ und $\psi(x)$ ohne gemeinsamen Theiler, so lassen sich die ganzen}
\NFolio{1}{39}\emph{rationalen Functionen $F(x),\varphi(x)$ und zwar $\varphi(x)$ von niedrigerem Grade als $f(x)$ so bestimmen, dass die Gleichung}
\Weq{}{26}{F(x)f(x)+\varphi(x)\psi(x)=\chi(x)}
\emph{identisch befriedigt ist.}

\WSec{1}{7}{Producte linearer Factoren.}{Producte linearer Factoren.}
Nach \Go{\Here-s-1-1}{\S.\,1} erhalten wir durch Multiplication ganzer Functionen ebensolche Functionen von höherem Grade, und zwar bestimmt sich der Grad des Productes durch die Summe der Grade der einzelnen Factoren.

Wenn wir also $n$ \emph{lineare Factoren} mit einander multipliciren, so entsteht eine Function $n$ten Grades, deren Bildungsweise wir etwas genauer untersuchen müssen.

Wir wollen die linearen Factoren in der einfachen Form $x-\alpha_1$, $x-\alpha_2$, $\ldots$ $x-\alpha_n$ annehmen, und setzen, da der Coëfficient der höchsten Potenz (nach \Go{\Here-s-1-1}{\S.\,1}) $=1$ ist,
\Weq{e-1-7-1}{1}{\begin{aligned}
f(x)&=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n)\\
 &=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots a_n.
\end{aligned}}

Eine leichte Ueberlegung lässt folgendes Bildungsgesetz der Coëfficienten $a_1,a_2\ldots a_n$ erkennen:

Es ist $-a_1$ gleich der Summe der $\alpha$, $a_2$ gleich der Summe der Producte von je zweien der $\alpha$, $-a_3$ die Summe der Producte von je dreien der $\alpha$, allgemein $(-1)^\nu a_\nu$ die Summe der Producte von je $\nu$ der Grössen $\alpha$, oder in Formeln ausgedrückt:
\Weq{e-1-7-2}{2}{\begin{aligned}
-a_1&=\sum \alpha_1\\
+a_2&=\sum \alpha_1\alpha_2\\
&\cdots\\
(-1)^\nu a_\nu&=\sum \alpha_1\alpha_2\ldots\alpha_\nu\\
&\cdots\\
(-1)^n a_n&=\alpha_1\alpha_2\ldots\alpha_n.
\end{aligned}}

Um aber noch deutlicher die Richtigkeit dieses Bildungsgesetzes einzusehen, bedient man sich der \emph{vollständigen Induction}.

Man bestätigt die Richtigkeit zunächst in den ersten Fällen durch wirkliche Ausführung der Multiplication
\[\Folio{1}{40}(x-\alpha_1)(x-\alpha_2)=x^2-(\alpha_1+\alpha_2)x+\alpha_1\alpha_2,\]
\[\Tight \begin{aligned}
 (x-\alpha_1)(x-\alpha_2)(x-\alpha_3)&=x^3-(\alpha_1+\alpha_2+\alpha_3)x^2\\
&\quad +(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_3)x-\alpha_1\alpha_2\alpha_3.
\end{aligned}\]

Nehmen wir die Richtigkeit unseres Bildungsgesetzes bei $n-1$ Factoren als bewiesen an und setzen:
\[(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{n-1})=x^{n-1}+a'_1x^{n-2}+\cdots a'_{n-1},\]
so findet man durch Multiplication mit $x-\alpha_n$:
\Weq{e-1-7-3}{3}{\begin{aligned}
a_1&=a'_1-\alpha_n\\
a_2&=a'_2-\alpha_n a'_1\\
a_3&=a'_3-\alpha_n a'_2\\
&\cdots\\
a_\nu&=a'_\nu-\alpha_n a'_{\nu-1}\\
&\cdots\\
a_n&=-\alpha_n a'_{n-1},
\end{aligned}}
und daraus ist die Richtigkeit der Formeln \Go{\Here-e-1-7-2}{(2)} unmittelbar ersichtlich.

Es ist von Wichtigkeit, die Anzahl der Glieder zu bestimmen, die in jeder der Summen \Go{\Here-e-1-7-2}{(2)} vorkommen. Wir bezeichnen die Anzahl der Terme, die in der Summe $(-1)^\nu a_\nu$ vorkommen, mit $B_\nu^{(n)}$; es ist die Anzahl der Combinationen ohne Wiederholung von $n$ Elementen zur $\nu^{\text{ten}}$ Classe (d.\,h. von je $\nu$ verschiedenen der $n$ Elemente). Um sie zu bestimmen, denke man sich zunächst die $B_{\nu-1}^{(n)}$ Combinationen zur $(\nu-1)^{\text{ten}}$ Classe gebildet. Aus jeder dieser Combinationen kann man durch Hinzufügung je eines der fehlenden $n-\nu+1$ Elemente $n-\nu+1$ Combinationen zur $\nu^{\text{ten}}$ Classe ableiten. Auf diese Art aber wird jede Combination $\nu$mal, nämlich durch Hinzufügung jedes ihrer Elemente gebildet, so dass man die Relation
\Weq{e-1-7-4}{4}{B_\nu^{(n)}=B_{\nu-1}^{(n)}\frac{n-\nu+1}{\nu}}
erhält, während $B_1^{(n)}$ offenbar den Werth $n$ hat. Wenn man also die aus \Go{\Here-e-1-7-4}{(4)} folgenden Gleichungen
\Weq{}{5}{\begin{aligned}
B_1^{(n)}&=n\\
B_2^{(n)}&=B_1^{(n)}\frac{n-1}{2}\\
&\cdots\\
B_\nu^{(n)}&=B_{\nu-1}^{(n)}\frac{n-\nu+1}{\nu}
\end{aligned}}
multiplicirt, so folgt:
\Weq{e-1-7-6}{6}{\Folio{1}{41}B_\nu^{(n)}=\frac{n\cdot(n-1)(n-2)\ldots(n-\nu+1)}{1\cdot 2\cdot 3\ldots \nu}.}

Wir werden in der Folge oft, wenn $m$ eine beliebige positive ganze Zahl ist, das Zeichen
\Weq{}{7}{\Pi(m)=1\cdot 2\cdot 3\ldots m,
\qquad
\Pi(0)=1}
benutzen, so dass
\Weq{e-1-7-8}{8}{\Pi(m)=m\Pi(m-1).}

Mit Hülfe dieses Zeichens lässt sich der Ausdruck für $B_\nu^{(n)}$ übersichtlicher so darstellen:
\Weq{e-1-7-9}{9}{B_\nu^{(n)}=B_{n-\nu}^{(n)}=\frac{\Pi(n)}{\Pi(\nu)\Pi(n-\nu)},}
der, wenn $B_0^{(n)}=1$ gesetzt wird, auch noch für $\nu=0$ und $\nu=n$ gilt, und die Unveränderlichkeit von $B_\nu^{(n)}$ bei der Vertauschung von $\nu$ mit $n-\nu$ erkennen lässt.

Die Ableitung der Formel \Go{\Here-e-1-7-4}{(4)}, die wir soeben nach den Vorschriften der Combinationslehre gegeben haben, ist zwar vollkommen richtig und einleuchtend, erfordert aber zur genauen Begründung einige Ueberlegung, die sich nicht gut in kurze Worte fassen lässt. Wir wollen daher nachträglich noch durch das Mittel der vollständigen Induction die Richtigkeit beweisen.

Die Formeln \Go{\Here-e-1-7-3}{(3)} geben nämlich die folgenden Recursionsformeln:
\Weq{e-1-7-10}{10}{\begin{aligned}
B_1^{(n)}&=B_1^{(n-1)}+1\\
B_2^{(n)}&=B_2^{(n-1)}+B_1^{(n-1)}\\
&\cdots\\
B_\nu^{(n)}&=B_\nu^{(n-1)}+B_{\nu-1}^{(n-1)}\\
&\cdots\\
B_n^{(n)}&=B_{n-1}^{(n-1)}
\end{aligned}}

Nun lässt sich die Formel \Go{\Here-e-1-7-6}{(6)} für die ersten Werthe von $n$ sehr leicht durch Abzählen bestätigen. Nimmt man sie für $n-1$ als richtig an, so ergiebt \Go{\Here-e-1-7-10}{(10)}:
\[B_\nu^{(n)}=\frac{\Pi(n-1)}{\Pi(\nu)\Pi(n-\nu-1)}+\frac{\Pi(n-1)}{\Pi(\nu-1)\Pi(n-\nu)},\]
woraus nach \Go{\Here-e-1-7-8}{(8)}
\[B_\nu^{(n)}=\frac{\Pi(n)}{\Pi(\nu)\Pi(n-\nu)},\]
und hierdurch ist die Allgemeingültigkeit der Formel \Go{\Here-e-1-7-9}{(9)} bewiesen.

\NFolio{1}{42}Aus der Bedeutung von $B_\nu^{(n)}$ ergiebt sich, und wird auch aus den Formeln \Go{\Here-e-1-7-10}{(10)} durch vollständige Induction bewiesen, dass es die\Sic{1x4} $B_\nu^{(n)}$ \emph{positive ganze Zahlen} sind.

\WSec{1}{8}{Der binomische Lehrsatz.}{Der binomische Lehrsatz.}
Wenn wir in der Formel \Go{\Here-e-1-7-1}{(1) des vorigen Paragraphen} die bisher willkürlichen Grössen $\alpha_1,\alpha_2\ldots \alpha_n$ einander gleich setzen, so erhalten wir den \emph{binomischen Lehrsatz}, der in nichts Anderem besteht, als in der Ordnung der $n$ten Potenz eines Binomiums $x+y$ nach Potenzen von $x$. Wenn wir nämlich
\[\alpha_1=\alpha_2=\cdots=\alpha_n=-y\]
setzen, so ergiebt die Formel \Go{\Here-e-1-7-2}{(2)}:
\[a_\nu=(-1)^\nu \sum \alpha_1\alpha_2\ldots\alpha_\nu=y^\nu B_\nu^{(n)},\]
worin nach der Definition \Go{\Here-s-1-7}{des vorigen Paragraphen} $B_\nu^{(n)}$ die Anzahl der Terme der Summe bedeutet, die alle einander gleich und gleich $(-1)^\nu y^\nu$ werden.

Demnach ergiebt sich:
\Weq{e-1-8-1}{1}{(x+y)^n=x^n+B_1^{(n)}x^{n-1}y+B_2^{(n)}x^{n-2}y^2+\cdots+B_n^{(n)}y^n,}
oder entwickelt geschrieben:
\[\begin{aligned}
(x+y)^n
&=x^n+nx^{n-1}y+\frac{n(n-1)}{1\cdot2}x^{n-2}y^2+\cdots+y^n\\
&=\Pi(n)\sum\limits_{0,\,n}^{\nu} \frac{x^{n-\nu}y^\nu}{\Pi(n-\nu)\Pi(\nu)}
 =\Pi(n)\sum \frac{x^\alpha y^\beta}{\Pi(\alpha)\Pi(\beta)},
\end{aligned}\]
die letzte Summe über alle nicht negativen ganzzahligen Werthe $\alpha,\beta$ erstreckt, die der Bedingung $\alpha+\beta=n$ genügen.

Hiernach heissen die Coëfficienten $B_\nu^{(n)}$ die \emph{Binomialcoëfficienten}.

Wir setzen der Uebersicht wegen eine kleine Tabelle der ersten Werthe der Binomialcoëfficienten hierher:
\[\begin{array}{c@{\qquad}c}
n=1&1,\quad 1\\
n=2&1,\quad 2,\quad 1\\
n=3&1,\quad 3,\quad 3,\quad 1\\
n=4&1,\quad 4,\quad 6,\quad 4,\quad 1\\
n=5&1,\quad 5,\quad 10,\quad 10,\quad 5,\quad 1\\
n=6&1,\quad 6,\quad 15,\quad 20,\quad 15,\quad 6,\quad 1\\
n=7&1,\quad 7,\quad 21,\quad 35,\quad 35,\quad 21,\quad 7,\quad 1.
\end{array}\]

\Strich

\NFolio{1}{43}Wir wollen unter den verschiedenen Eigenschaften der Binomialcoëfficienten zwei ableiten, von denen wir nachher eine interessante Anwendung machen werden.

Aus \Go{\Here-e-1-8-1}{(1)} ergeben sich, wenn man $x,y$ durch $1,x$ ersetzt, und $n=0,1,2,3\ldots$ nimmt, die Formeln
\Weq{e-1-8-2}{2}{\begin{aligned}
1&=B_0^{(0)}\\
1+x&=B_0^{(1)}+B_1^{(1)}x\\
(1+x)^2&=B_0^{(2)}+B_1^{(2)}x+B_2^{(2)}x^2\\
&\cdots\\
(1+x)^n&=B_0^{(n)}+B_1^{(n)}x+B_2^{(n)}x^2+\cdots+B_n^{(n)}x^n.
\end{aligned}}

Wir machen nun von der bekannten Summenformel der geometrischen Reihe Gebrauch:
\[1+(1+x)+(1+x)^2+\cdots+(1+x)^n=\frac{(1+x)^{n+1}-1}{x}\]
worin wenn man $(1+x)^{n+1}$ wieder nach der Binomialformel entwickelt, indem man in der letzten Formel \Go{\Here-e-1-8-2}{(2)} $n$ in $n+1$ verwandelt und $B_0^{(n+1)}=1$ setzt:
\Weq{}{3}{\frac{(1+x)^{n+1}-1}{x}=B_1^{(n+1)}+B_2^{(n+1)}x+\cdots+B_{n+1}^{(n+1)}x^n.}

Vergleicht man dies mit der Summe der rechten Seiten von \Go{\Here-e-1-8-2}{(2)} und setzt den Vorschriften des \Go{\Here-s-1-1}{\S.\,1} gemäss die Coëfficienten entsprechender Potenzen von $x$ einander gleich, so folgt:
\Weq{}{4}{\begin{aligned}
B_0^{(0)}+B_0^{(1)}+B_0^{(2)}+\cdots+B_0^{(n)}&=B_1^{(n+1)}\\
B_1^{(1)}+B_1^{(2)}+\cdots+B_1^{(n)}&=B_2^{(n+1)}\\
&\cdots\\
B_n^{(n)}&=B_{n+1}^{(n+1)}
\end{aligned}}
oder allgemein
\Weq{}{5}{B_\nu^{(\nu)}+B_\nu^{(\nu+1)}+\cdots+B_\nu^{(n)}=B_{\nu+1}^{(n+1)}.}

Wenn man aber die Gleichungen \Go{\Here-e-1-8-2}{(2)} der Reihe nach mit
\[B_0^{(n)},\quad -B_1^{(n)},\quad +B_2^{(n)},\cdots\pm B_n^{(n)},\]
multiplicirt (wo das obere Zeichen bei geradem, das untere bei ungeradem $n$ gilt), so ergiebt die Summe der linken Seiten:
\[\begin{gathered}
B_0^{(n)}-B_1^{(n)}(1+x)+B_2^{(n)}(1+x)^2-\cdots\pm B_n^{(n)}(1+x)^n\\
 =[1-(1+x)]^n=(-x)^n
\end{gathered}\]
und die Gleichsetzung der Coëfficienten gleich hoher Potenzen auf der rechten und linken Seite liefert das Formelsystem
\Weq{}{6}{\Folio{1}{44}\begin{aligned}
0&=B_0^{(0)}B_0^{(n)}-B_0^{(1)}B_1^{(n)}+B_0^{(2)}B_2^{(n)}-\cdots\pm B_0^{(n)}B_n^{(n)}\\
0&=-B_1^{(1)}B_1^{(n)}+B_1^{(2)}B_2^{(n)}-\cdots\pm B_1^{(n)}B_n^{(n)}\\
&\cdots\\
\pm 1&=\pm B_n^{(n)}B_n^{(n)},
\end{aligned}}
und dies Formelsystem lässt sich in umgekehrter Reihenfolge mit Benutzung der Relation $B_\nu^{(n)}=B_{n-\nu}^{(n)}$ auch so darstellen:
\Weq{}{7}{\begin{aligned}
1&=B_0^{(n)}B_0^{(n)}\\
0&=B_1^{(n)}B_0^{(n)}-B_0^{(n-1)}B_1^{(n)}\\
0&=B_2^{(n)}B_0^{(n)}-B_1^{(n-1)}B_1^{(n)}+B_0^{(n-2)}B_2^{(n)}\\
&\cdots\\
0&=B_n^{(n)}B_0^{(n)}-B_{n-1}^{(n-1)}B_1^{(n)}+B_{n-2}^{(n-2)}B_2^{(n)}-\cdots\pm B_0^{(0)}B_n^{(n)},
\end{aligned}}
oder auch in zusammenfassender Bezeichnung:
\Weq{e-1-8-8}{8}{\begin{aligned}
\sum\limits_{0,\,\mu}^{\nu}(-1)^\nu B_{\mu-\nu}^{(n-\nu)}B_\nu^{(n)}
 &=1\qquad \mu=0\\
 &=0\qquad \mu=1,2\ldots n.
\end{aligned}}

\WSec{1}{9}{Interpolation.}{Interpolation.}
Wir wollen von den zuletzt gewonnenen Formeln eine Anwendung machen auf eine Aufgabe aus der Theorie der Interpolation.

\emph{Es soll eine ganze rationale Function $n$ten Grades bestimmt werden, die für $n+1$ gegebene Werthe der Veränderlichen $x$ vorgeschriebene Werthe hat.}

Es handelt sich also um die Bestimmung der $n+1$ Coëfficienten $a_0,a_1,\ldots a_n$ in
\Weq{}{1}{f(x)=a_0x^n+a_1x^{n-1}+\cdots a_{n-1}x+a_n}
aus den $n+1$ Gleichungen
\Weq{e-1-9-2}{2}{f(\alpha_0)=A_0,\quad f(\alpha_1)=A_1\ldots\quad f(\alpha_n)=A_n,}
wenn $\alpha_0,\alpha_1\ldots\alpha_n$ die gegebenen Werthe von $x$, und $A_0,A_1\ldots A_n$ die entsprechenden Werthe von $f(x)$ sind. Die Gleichungen \Go{\Here-e-1-9-2}{(2)} sind ein System von Gleichungen ersten Grades für die Unbekannten $a_0,a_1\ldots a_n$, die sich im Allgemeinen durch Determinanten auflösen lassen, wie wir im nächsten Abschnitt sehen werden. Wir kommen später auf diese Aufgabe zurück, behandeln
\NFolio{1}{45}sie aber jetzt unter der besonderen Voraussetzung, dass die gegebenen Werthe von $x$ die $n+1$ ersten ganzen Zahlen $0,1,2,\ldots n$ seien.

Die Binomialcoëfficienten $B_\nu^{(n)}$, wie sie durch \Go{\Here-e-1-7-6}{\S.\,7 (6)} definirt sind, behalten ihren guten Sinn, auch wenn $n$ keine ganze Zahl ist, wie bisher vorausgesetzt war, sondern eine beliebige veränderliche Grösse. Es ist dann
\Weq{e-1-9-3}{3}{B_\nu^{(x)}=\frac{x(x-1)\ldots(x-\nu+1)}{1\cdot2\cdot3\ldots\nu}}
eine ganze rationale Function $\nu$ten Grades von $x$\footnote{Die Bedeutung dieser verallgemeinerten Binominalcoëfficienten\Sic{1x5} für die Entwickelung der Potenzen des Binoms gehört nicht hierher, sondern in die Analysis.}.
Der Coëfficient von $x^\nu$ ist von Null verschieden und daher kann auch $x^\nu$ ausgedrückt werden durch $B_\nu^{(x)}$ und durch niedrigere Potenzen von $x$. Es lässt sich also auch jede ganze Function $n$ten Grades $f(x)$ von $x$ linear ausdrücken durch $B_0^{(x)},B_1^{(x)}\ldots B_n^{(x)}$ in der Form:
\Weq{e-1-9-4}{4}{f(x)=M_0B_0^{(x)}+M_1B_1^{(x)}+\cdots+M_nB_n^{(x)},}
worin $M_0,M_1\ldots M_n$ Constanten sind, und die Function $f(x)$ ist bestimmt, wenn diese Constanten bestimmt sind.

Es sei nun nach unserer Voraussetzung $f(0),f(1),f(2)\ldots f(n)$ gegeben; da nach \Go{\Here-e-1-9-3}{(3)} $B_\nu^{(x)}$ immer verschwindet, wenn $x$ einen der Werthe $0,1,2,\ldots\nu-1$ hat, so ergeben sich aus \Go{\Here-e-1-9-4}{(4)} die folgenden linearen Gleichungen für die Unbekannten $M$:
\Weq{e-1-9-5}{5}{\begin{aligned}
f(0)&=M_0B_0^{(0)}\\
f(1)&=M_0B_0^{(1)}+M_1B_1^{(1)}\\
f(2)&=M_0B_0^{(2)}+M_1B_1^{(2)}+M_2B_2^{(2)}\\
 &\quad\cdots\\
f(n)&=M_0B_0^{(n)}+M_1B_1^{(n)}+M_2B_2^{(n)}+\cdots+M_nB_n^{(n)}.
\end{aligned}}

Diese Gleichungen sind nun in Bezug auf $M_0,M_1\ldots M_n$ aufzulösen, was sehr leicht mit Hülfe der Schlussgleichungen \Go{\Here-e-1-8-8}{(8) des vorigen Paragraphen} geschieht. Die erste Gleichung \Go{\Here-e-1-9-5}{(5)} ergiebt nämlich direct
\Weq{e-1-9-6}{6}{M_0=f(0).}

\NFolio{1}{46}Multiplicirt man die erste Gleichung \Go{\Here-e-1-9-5}{(5)} mit $B_0^{(1)}$, die zweite mit $-B_1^{(1)}$ und addirt, so erhält man nach dem erwähnten Formelsystem (auf $n=1$ angewandt):
\[-M_1=B_0^{(1)}f(0)-B_1^{(1)}f(1)\]
und so allgemein, indem man die $\nu$ ersten Gleichungen\Sic{1x7} \Go{\Here-e-1-9-5}{(5)} der Reihe nach mit
$B_0^{(\nu)}$, $-B_1^{(\nu)}$, $+B_2^{(\nu)}\cdots\pm B_\nu^{(\nu)}$
multiplicirt und addirt
\Weq{}{7}{\pm M_\nu=B_0^{(\nu)}f(0)-B_1^{(\nu)}f(1)+B_2^{(\nu)}f(2)\cdots\pm B_\nu^{(\nu)}f(\nu),}
wodurch nach \Go{\Here-e-1-9-4}{(4)} die Function $F(x)$ bestimmt\Sic{1x6} und die Aufgabe gelöst ist. Es ist klar, dass, so lange wir über die Werthe $f(0),f(1)\ldots f(n)$ keine besondere Voraussetzung machen, in dieser Form jede beliebige ganze rationale Function von $x$ dargestellt werden kann.

\WSec{1}{10}{Lösung des Interpolationsproblems durch die Differenzen.}{Lösung des Interpolationsproblems durch die Differenzen.}
Die Definition der ganzen rationalen Function $B_\nu^{(x)}$
\Weq{}{1}{B_\nu^{(x)}=\frac{x\cdot(x-1)\ldots(x-\nu+1)}{1\cdot2\cdot3\ldots\nu}}
giebt die früher schon für den speciellen Fall eines ganzen positiven $x$ bewiesene Relation
\Weq{e-1-10-2}{2}{B_\nu^{(x+1)}=B_\nu^{(x)}+B_{\nu-1}^{(x)},\qquad B_0^{(x+1)}=B_0^{(x)}=1.}
Daraus erhalten wir für die Coëfficienten $M_0,M_1\ldots M_n$ eine Bestimmungsweise, die für die praktische Rechnung viel bequemer ist, als die Anwendung der Formeln des vorigen Paragraphen.

Es ist nämlich nach den Formeln \Go{\Here-e-1-9-4}{(4)} und \Go{\Here-e-1-9-6}{(6), \S.\,9}:
\Weq{e-1-10-3}{3}{f(x)=f(0)+M_1B_1^{(x)}+M_2B_2^{(x)}+\cdots+M_nB_n^{(x)};}
und wenn wir darin $x$ durch $x+1$ ersetzen und die Differenz
\Weq{}{4}{\Delta_x=f(x+1)-f(x)}
bilden, mit Rücksicht auf \Go{\Here-e-1-10-2}{(2)}
\Weq{e-1-10-5}{5}{\Delta_x=M_1+M_2B_1^{(x)}+M_3B_2^{(x)}+\cdots+M_nB_{n-1}^{(x)},}
woraus sich ergiebt (da \Go{\Here-e-1-10-5}{(5)} eine Gleichung von derselben Art wie \Go{\Here-e-1-10-3}{(3)} ist, nur dass $n-1$ an Stelle von $n$ getreten ist):
\NFolio{1}{47}\[M_1=\Delta_0=f(1)-f(0).\]

Setzen wir
\Weq{}{6}{\begin{aligned}
\Delta_{x+1}-\Delta_x&=\Delta_x' \\
\Delta_{x+1}'-\Delta_x'&=\Delta_x'' \\
 &\cdots \\
\Delta_{x+1}^{(n-2)}-\Delta_x^{(n-2)}&=\Delta_x^{(n-1)},
\end{aligned}}
so wird also hiernach
\[M_0=f(0),\quad M_1=\Delta_0,\quad M_2=\Delta_0'\ldots M_n=\Delta_0^{(n-1)},\]
und die Formel \Go{\Here-e-1-10-3}{(3)} ergiebt
\Weq{e-1-10-7}{7}{f(x)=f(0)+\Delta_0B_1^{(x)}+\Delta_0'B_2^{(x)}+\cdots+\Delta_0^{(n-1)}B_n^{(x)},}
und ebenso kann man die Functionen $\Delta_x,\Delta_x',\Delta_x''\ldots$ ausdrücken
\Weq{}{8}{\begin{aligned}
\Delta_x&=\Delta_0+\Delta_0'B_1^{(x)}+\cdots+\Delta_0^{(n-1)}B_{n-1}^{(x)} \\
\Delta_x'&=\Delta_0'+\Delta_0''B_1^{(x)}+\cdots+\Delta_0^{(n-1)}B_{n-2}^{(x)} \\
 &\cdots
\end{aligned}}

Die $\Delta_x,\Br \Delta_x',\Br \Delta_x''\ldots\Delta_x^{(n-1)}$ sind ganze rationale Functionen der Grade $n-1,n-2,\ldots 0$, die letzte von ihnen also constant. Um sie alle darzustellen, braucht man nur die Werthe
$f(0),\Br \Delta_0,\Br \Delta_0',\Br \Delta_0''\ldots\Delta_0^{(n-1)}$,
die man am leichtesten berechnet, wenn man eine Tabelle anlegt, die für den Fall $n=3$ z.\,B. folgende Form haben würde:
\[\begin{array}{c|c|c|c}
f(0)&\Delta_0&\Delta_0'&\Delta_0''\\
f(1)&\Delta_1&\Delta_1'&\\
f(2)&\Delta_2&&\\
f(3)&&&
\end{array}\]
und, wenn die $f(0),f(1),\ldots$ gegeben sind, durch einfache Subtractionen berechnet wird.

\WSec{1}{11}{Arithmetische Reihen höherer Ordnung.}{Arithmetische Reihen höherer Ordnung.}
Das Vorhergehende ist die Grundlage für die Theorie der arithmetischen Reihen höherer Ordnung.

Wir bezeichnen mit
\Weq{e-1-11-1}{1}{u_0,u_1,u_2,u_3\ldots}
irgend eine unendliche Reihe von Grössen und mit
\Weq{}{2}{\Folio{1}{48}\Delta_0=u_1-u_0,\quad
\Delta_1=u_2-u_1,\quad
\Delta_2=u_3-u_2\ldots}
die Reihe ihrer Differenzen, mit
\Weq{}{3}{\Delta'_0=\Delta_1-\Delta_0,\quad
\Delta'_1=\Delta_2-\Delta_1\ldots}
die Reihe ihrer zweiten Differenzen u.\ s.\ f.

Es ist klar, dass die Reihe \Go{\Here-e-1-11-1}{(1)} \emph{vollständig bestimmt ist}, wenn ihr erstes Glied und die Reihe ihrer ersten Differenzen gegeben ist; denn es ist:
\[\begin{gathered}
u_1=u_0+\Delta_0,\quad u_2=u_0+\Delta_0+\Delta_1\ldots, \\
u_m=u_0+\Delta_0+\Delta_1+\cdots+\Delta_{m-1}.
\end{gathered}\]

Ebenso ist die Reihe \Go{\Here-e-1-11-1}{(1)} völlig bestimmt, wenn die beiden ersten Glieder und die Reihe ihrer zweiten Differenzen gegeben ist u.\ s.\ f. Die Reihe \Go{\Here-e-1-11-1}{(1)} wird eine \emph{arithmetische Reihe $n$ter Ordnung genannt, wenn die Reihe ihrer $n$ten Differenzen constant ist}, also die Reihe der $(n+1)$ten Differenzen aus lauter Nullen besteht.

Man erhält eine arithmetische Reihe $n$ter Ordnung, wenn man in einer ganzen Function $n$ten Grades $f(x)$ für $x$ die Zahlen $0,1,2,3\ldots$ einsetzt.

Denn setzt man:
\[\begin{aligned}
\Delta_x&=f(x+1)-f(x) \\
\Delta'_x&=\Delta_{(x+1)}-\Delta_x \\
 &\cdots \\
\Delta_x^{(n-1)}&=\Delta_{(x+1)}^{(n-2)}-\Delta_x^{(n-2)},
\end{aligned}\]
so ist $\Delta_x$ vom $(n-1)$ten, $\Delta'_x$ vom $(n-2)$ten Grade in Bezug auf $x$ und also $\Delta_x^{(n-1)}$ constant.

Ist nun
\[u_0,u_1,u_2\ldots\]
eine arithmetische Reihe $n$ter Ordnung, so ist die ganze Reihe vollständig bestimmt, wenn die $n$ Werthe $u_0,u_1,u_2\ldots u_{n-1}$ und ausserdem die constante $n$te Differenz gegeben sind. Diese letztere ist aber bestimmt, wenn auch noch das $(n+1)$te Glied $u_n$ gegeben ist. Wir können also den Satz aussprechen:

\emph{Eine arithmetische Reihe $n$ter Ordnung ist vollständig bestimmt, wenn ihre $n+1$ ersten Glieder gegeben sind.}

Da nun eine Function $f(x)$ vom $n$ten Grade gleichfalls durch die willkürlich gegebenen Werthe
\[f(0),f(1),f(2)\ldots f(n)\]
\NFolio{1}{49}völlig bestimmt ist, so folgt, \emph{dass aus den ganzen rationalen Functionen $n$ten Grades $f(x)$ alle arithmetischen Reihen $n$ter Ordnung erzeugt werden, wenn man darin für $x$ die Reihe der natürlichen Zahlen setzt}.

Der Ausdruck des allgemeinen Gliedes ist dann durch die Formel \Go{\Here-e-1-10-7}{(7) des vorigen Paragraphen} gegeben.

Die Summen der $m+1$ ersten Glieder einer arithmetischen Reihe $n$ter Ordnung
\[s_m=u_0+u_1+\cdots+u_m\]
bilden eine arithmetische Reihe $(n+1)$ter Ordnung, da ihre ersten Differenzen
\[s_{m+1}-s_m=u_{m+1}\]
eine arithmetische Reihe $n$ter Ordnung bilden.

Es lässt sich also mit Hülfe der Formel \Go{\Here-e-1-10-7}{(7) des \S.\,10} die Summe $s_m$ allgemein bestimmen, wenn man $s_0,s_1\ldots s_{n+1}$ als bekannt annimmt.

Um die erzeugende Function $F(x)$ von $s_m$ zu finden, wenn $f(x)$ die erzeugende Function von $u_m$ ist, setzt man
\[\begin{aligned}
F(0)&=f(0) \\
F(1)&=f(0)+f(1) \\
F(2)&=f(0)+f(1)+f(2) \\
 &\cdots
\end{aligned}\]
und hat dann in der Formel \Go{\Here-e-1-10-7}{(7), \S.\,10}:
\[F(x)=F(0)+D_0B_1^{(x)}+D'_0B_2^{(x)}+\cdots\]
zu setzen:
\[\begin{aligned}
D_0&=F(1)-F(0)=f(1),&
D'_0&=f(2)-f(1)=\Delta_1,\\
D_1&=F(2)-F(1)=f(2),&
D'_1&=f(3)-f(2)=\Delta_2,\\
D_2&=F(3)-F(2)=f(3),&
D''_0&=\Delta_2-\Delta_1=\Delta'_1\\
 &\cdots&&\cdots
\end{aligned}\]
So erhält man
\Weq{}{4}{F(x)=f(0)+f(1)B_1^{(x)}+\Delta_1B_2^{(x)}+\Delta'_1B_3^{(x)}+\cdots}

Nehmen wir z.\,B. $f(x)=x^2$, so giebt uns $F(m)$ die Summe der $m$ ersten Quadratzahlen. Es ist
\[\Delta_x=2x+1,\qquad \Delta'_x=2,\]
also
\[\Folio{1}{50}\begin{aligned}
F(x)&=x+3\frac{x(x-1)}{1\cdot2}+2\frac{x(x-1)(x-2)}{1\cdot2\cdot3} \\
 &=\frac{x(x+1)(2x+1)}{6}.
\end{aligned}\]

Für $f(x)=x^3$ ergiebt dieselbe Rechnung:
\[F(x)=\left(\frac{x(x+1)}{2}\right)^2.\]

Die Summe der $m$ ersten Cuben ist also gleich dem Quadrat der $m$ten Trigonalzahl.

\WSec{1}{12}{Der polynomische Lehrsatz.}{Der polynomische Lehrsatz.}
Im \Go{\Here-s-1-8}{\S.\,8} ist für den binomischen Lehrsatz die Form abgeleitet:
\Weq{e-1-12-1}{1}{(x+y)^n=\Pi(n)\sum\limits^{\alpha,\beta}\frac{x^\alpha y^\beta}{\Pi(\alpha)\Pi(\beta)},}
in der sich die Summe auf alle Combinationen zweier Zahlen $\alpha,\beta$ erstreckt, deren keine negativ ist und die der Bedingung
\Weq{}{2}{\alpha+\beta=n}
genügen.

Diese Form gestattet, zunächst durch Induction, eine Verallgemeinerung auf die $n$te Potenz eines Polynoms:
\Weq{e-1-12-3}{3}{(x+y+z+\cdots)^n=\Pi(n)\sum\limits^{\alpha,\beta,\gamma\ldots}
\frac{x^\alpha y^\beta z^\gamma\ldots}{\Pi(\alpha)\Pi(\beta)\Pi(\gamma)\ldots}}
mit der Bestimmung, dass $\alpha,\beta,\gamma\ldots$ alle positiven oder verschwindenden ganzzahligen Werthe durchlaufen, die der Bedingung
\Weq{e-1-12-4}{4}{\alpha+\beta+\gamma+\cdots=n}
genügen. Um aber die Richtigkeit dieser Formel allgemein zu beweisen, nehmen wir an, sie sei bewiesen, wenn das Polynom ein Glied weniger enthält, wie sie es in der That ist, wenn das Polynom nur zwei Glieder enthält.

Wir setzen dann:
\Weq{}{5}{u=y+z+\cdots}
und wenden auf $(x+u)$ die Formel \Go{\Here-e-1-12-1}{(1)} an, aus der sich ergiebt:
\Weq{e-1-12-6}{6}{\Folio{1}{51}(x+y+z+\cdots)^n=\Pi(n)\sum\limits^{\alpha,\nu}\frac{x^\alpha u^\nu}{\Pi(\alpha)\Pi(\nu)}}
mit der Beschränkung
\Weq{e-1-12-7}{7}{\alpha+\nu=n.}

Nun ist aber nach der Annahme schon bewiesen:
\Weq{}{8}{u^\nu=\Pi(\nu)\sum\limits^{\beta,\gamma\ldots}
\frac{y^\beta z^\gamma\ldots}{\Pi(\beta)\Pi(\gamma)\ldots}}
\Weq{}{9}{\Tight \beta+\gamma+\cdots=\nu,}
und wenn dies in \Go{\Here-e-1-12-6}{(6)} eingesetzt wird, so ergiebt sich unmittelbar die Formel \Go{\Here-e-1-12-3}{(3)}, und \Go{\Here-e-1-12-7}{(7)} geht in \Go{\Here-e-1-12-4}{(4)} über.

Die Coëfficienten
\Weq{}{10}{P_{\alpha,\beta,\gamma\ldots}^{(n)}=\frac{\Pi(n)}{\Pi(\alpha)\Pi(\beta)\Pi(\gamma)\ldots},}
die ihrer Bedeutung nach ganze Zahlen sind, heissen die \emph{Polynomialcoëfficienten}.

Beispielsweise erhält man für die dritte Potenz des Trinoms:
\Weq{}{11}{\begin{aligned}
 (x+y+z)^3={}&x^3+y^3+z^3+3x^2y+3xy^2 \\
 &+3x^2z+3xz^2+3y^2z+3yz^2+6xyz.
\end{aligned}}

\WSec{1}{13}{Derivirte Functionen.}{Derivirte Functionen.}
Es sei
\Weq{e-1-13-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
eine ganze rationale Function $n$ter Ordnung.

Wenn wir darin $x$ durch ein Binom $x+y$ ersetzen, so können wir auf jedes einzelne Glied den binomischen Lehrsatz anwenden, und können das Ergebniss nach fallenden oder nach steigenden Potenzen von $x$ oder von $y$ ordnen. Wir wollen die Ordnung nach steigenden Potenzen von $y$ ausführen. Die höchste Potenz von $y$, die vorkommt, ist die $n$te, und der Coëfficient der nullten Potenz von $y$ ist die Function $f(x)$ selbst, wie man erkennt, wenn man $y=0$ setzt. Wir setzen also, indem wir die anderen Coëfficienten mit
\[f'(x),\qquad \frac{f''(x)}{\Pi(2)},\qquad \frac{f'''(x)}{\Pi(3)}\ldots\]
bezeichnen:
\Weq{e-1-13-2}{2}{\Folio{1}{52}\begin{aligned}
f(x+y)&=f(x)+yf'(x)+\frac{y^2}{1\cdot2}f''(x)+\cdots \\
 &=\sum\limits_{0,\,n}^{\nu}\frac{y^\nu}{\Pi(\nu)}\,f^{(\nu)}(x).
\end{aligned}}

Die Functionen $f'(x),f''(x),f'''(x)\ldots$ heissen die \emph{erste, zweite, dritte, \ldots{} Derivirte oder Abgeleitete von $f(x)$}. Es sind ganze Functionen von $x$ und $f^{(\nu)}(x)$ kann den Grad $n-\nu$ nicht übersteigen, da die Summe der Exponenten von $x$ und $y$ in keinem Gliede den Grad $n$ übersteigt.

Die erste Derivirte, die also \emph{der Coëfficient der ersten Potenz von $y$ in der Entwickelung von $f(x+y)$ nach steigenden Potenzen von} $y$ ist, erhält man durch Anwendung des binomischen Lehrsatzes auf \Go{\Here-e-1-13-1}{(1)}:
\Weq{e-1-13-3}{3}{f'(x)=na_0x^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots}

Der Hauptsatz über die derivirten Functionen ergiebt sich aus \Go{\Here-e-1-13-2}{(2)}, wenn wir $x$ in $x+z$ oder $y$ in $y+z$ verwandeln:
\Weq{e-1-13-4}{4}{f(x+y+z)=\sum\limits_{0,\,n}^{\nu}\frac{y^\nu}{\Pi(\nu)}f^{(\nu)}(x+z)
 =\sum\limits_{0,\,n}^{\nu}\frac{(y+z)^\nu}{\Pi(\nu)}f^{(\nu)}(x).}

Bezeichnen wir mit $f^{(\nu,\mu)}(x)$ die $\mu$te Derivirte von $f^{(\nu)}(x)$, so ist nach \Go{\Here-e-1-13-2}{(2)}:
\Weq{}{5}{f^{(\nu)}(x+z)=\sum\limits_{0,\,n-\nu}^{\mu}\frac{z^\mu}{\Pi(\mu)}f^{(\nu,\mu)}(x)}
und nach dem binomischen Satz:
\Weq{}{6}{\frac{(y+z)^\nu}{\Pi(\nu)}
 =\sum\limits^{\beta,\gamma}\frac{y^\beta z^\gamma}{\Pi(\beta)\Pi(\gamma)},
\qquad \beta+\gamma=\nu.}

Setzen wir dies in \Go{\Here-e-1-13-4}{(4)} ein, so folgt:
\Weq{}{7}{\sum\limits_{0,\,n}^{\nu}\sum\limits_{0,\,n-\nu}^{\mu}
\frac{y^\nu z^\mu}{\Pi(\nu)\Pi(\mu)}f^{(\nu,\mu)}(x)
 =
\sum\limits^{\beta,\gamma}
\frac{y^\beta z^\gamma}{\Pi(\beta)\Pi(\gamma)}f^{(\beta+\gamma)}(x).}

Die letzte Summe ist über alle nicht negativen Zahlen $\beta,\gamma$ zu erstrecken, deren Summe den Grad $n$ von $f(x)$ nicht übersteigt. Dieselben Zahlencombinationen durchlaufen aber auch die Exponenten $\nu,\mu$ auf der linken Seite, und die Vergleichung der Coëfficienten gleicher Potenzen und Producte ergiebt (nach \Go{\Here-s-1-1}{\S.\,1}):
\Weq{e-1-13-8}{8}{f^{(\nu,\mu)}(x)=f^{(\nu+\mu)}(x),}
also den Satz:

\NFolio{1}{53}\emph{Die $\mu$te Derivirte von der $\nu$ten Derivirten ist die $(\nu+\mu)$te Derivirte der ursprünglichen Function.}

Man erhält also die sämmtlichen höheren Derivirten, indem man nach der Regel \Go{\Here-e-1-13-3}{(3)} aus jeder vorangehenden die erste Derivirte bildet:
\Weq{e-1-13-9}{9}{\begin{aligned}
f(x)&=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+a_3x^{n-3}+\cdots\\
f'(x)&=na_0x^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots\\
f''(x)&=n(n-1)a_0x^{n-2}+(n-1)(n-2)a_1x^{n-3}+\cdots\\
 &\cdots
\end{aligned}}

Eine etwas einfachere Form nehmen diese Derivirten an, wenn man sich einer anderen Bezeichnungsweise bedient, die häufig im Gebrauch und für gewisse Zwecke fast unentbehrlich ist, die wir im Anschluss hieran besprechen wollen.

Es liegt wegen der Unbestimmtheit der Coëfficienten $a_0,a_1\ldots a_n$ offenbar keine Beschränkung darin, wenn wir eine ganze rationale Function $n$ten Grades so darstellen:
\Weq{}{10}{f(x)=a_0x^n+B_1^{(n)}a_1x^{n-1}+B_2^{(n)}a_2x^{n-2}+\cdots+a_n,}
oder ausführlich:
\Weq{}{11}{f(x)=a_0x^n+na_1x^{n-1}+\frac{n(n-1)}{1\cdot2}a_2x^{n-2}+\cdots}
Wenn eine Function $f(x)$ so dargestellt ist, werden wir sagen, sie sei „\emph{mit den Binomialcoëfficienten geschrieben}“.

Grössere Uebereinstimmung zeigen hierdurch bereits die Formeln \Go{\Here-e-1-13-9}{(9)}, die dann so lauten:
\Weq{}{12}{\begin{gathered}
f(x)=a_0x^n+na_1x^{n-1}+\frac{n(n-1)}{1\cdot2}a_2x^{n-2}+\cdots \\
\frac{1}{n}f'(x) \\
 =a_0x^{n-1}+(n-1)a_1x^{n-2}+\frac{(n-1)(n-2)}{1\cdot2}a_2x^{n-3}+\cdots \\
\frac{1}{n(n-1)}f''(x) \\
 =a_0x^{n-2}+(n-2)a_1x^{n-3}+\frac{(n-2)(n-3)}{1\cdot2}a_2x^{n-4}+\cdots \\
\cdots\cdots\cdots\cdots\cdots,
\end{gathered}}
worin die rechten Seiten alle auch mit den Binomialcoëfficienten geschrieben erscheinen. Wir werden später den Nutzen dieser Bezeichnungsweise noch weiter kennen lernen, müssen aber schon hier hervorheben, dass die Wahl der einen oder anderen Darstellungsweise
\NFolio{1}{54}doch nicht ganz gleichgültig ist, die erste oft auch den Vorzug verdient. Besonders in den Fällen, wo die Coëfficienten Zahlen sind und es auf das zahlentheoretische Verhalten dieser Coëfficienten ankommt, darf man nicht ausser Acht lassen, dass durch die Binomialcoëfficienten ein der Sache fremdes numerisches Element eingeführt wird. Dass Gauss in der Theorie der quadratischen Formen (in den Disq. ar.) die Schreibweise mit den Binomialcoëfficienten anwendet, wenn er die quadratischen Formen durch $ax^2+2bxy+cy^2$ darstellt, und dass diese Bezeichnung allgemein Eingang gefunden hat, hat in der Zahlentheorie zu einer unnöthigen und sehr bedauerlichen Complication geführt.

\WSec{1}{14}{Derivirte eines Productes.}{Derivirte eines Productes.}
Die derivirten Functionen, die wir hier betrachtet haben, sind keine anderen als die aus der Differentialrechnung bekannten Differentialquotienten; wir haben den Begriff aber hier, wo es sich um ganze rationale Functionen handelt, ohne Anwendung der Infinitesimalrechnung gewonnen aus den Entwickelungscoëfficienten der Potenzen von $y$ in der Function $f(x+y)$. Bezeichnen wir die $\nu$te Ableitung von $f(x)$ mit $D_\nu f$, so ist nach \Go{\Here-e-1-13-2}{(2), \S.\,13}:
\Weq{e-1-14-1}{1}{f(x+y)=f(x)+yD_1f+\frac{y^2}{1\cdot2}D_2f+\frac{y^3}{1\cdot2\cdot3}D_3f+\cdots,}
und daraus ergeben sich sofort die beiden Grundsätze, die sich in den Formeln
\Weq{e-1-14-2}{2}{D_\nu(Cf)=C D_\nu f;}
\Weq{}{3}{\Tight D_\nu(f+\varphi)=D_\nu f+D_\nu\varphi}
ausdrücken, worin $C$ eine Constante, $\varphi$ eine zweite ganze rationale Function von $x$ ist.

Eine Verallgemeinerung der Formel \Go{\Here-e-1-14-2}{(2)} giebt die Darstellung der Derivirten des Productes $f\varphi$. Setzt man nämlich nach \Go{\Here-e-1-14-1}{(1)} abkürzend:
\Weq{e-1-14-4}{4}{\begin{aligned}
f(x+y)&=u_0+yu_1+y^2u_2+\cdots y^nu_n \\
\varphi(x+y)&=v_0+yv_1+y^2v_2+\cdots y^mv_m,
\end{aligned}}
also
\Weq{}{5}{u_\nu=\frac{D_\nu f}{\Pi(\nu)},\qquad
v_\nu=\frac{D_\nu\varphi}{\Pi(\nu)},}
\NFolio{1}{55}so ergiebt die Ausführung der Multiplication der beiden Formeln \Go{\Here-e-1-14-4}{(4)}, wenn man in dem Product den Coëfficienten von $y^\nu$ aufsucht:
\Weq{}{6}{\frac{D_\nu(f\varphi)}{\Pi(\nu)}
 =u_\nu v_0+u_{\nu-1}v_1+u_{\nu-2}v_2+\cdots u_0v_\nu,}
oder
\Weq{e-1-14-7}{7}{D_\nu(f\varphi)=\varphi D_\nu f+B_1^{(\nu)}D_{\nu-1}fD_1\varphi
 +B_2^{(\nu)}D_{\nu-2}fD_2\varphi+\cdots,}
worin $B_1^{(\nu)},B_2^{(\nu)}\ldots$ die Binomialcoëfficienten sind. In ähnlicher Weise kann man unter Anwendung der Polynomialcoëfficienten die Derivirten eines Productes von mehr als zwei Factoren bilden.

Wir wollen die \emph{erste Derivirte}, die wir jetzt mit $D$ statt mit $D_1$ bezeichnen, für ein Product von $n$ Factoren danach bilden.

Für zwei Factoren erhalten wir nach \Go{\Here-e-1-14-7}{(7)}:
\[\begin{aligned}
D(f\varphi)&=\varphi Df+fD\varphi \\
 &=\varphi f'(x)+f\varphi'(x)
\end{aligned}\]
und allgemein, wenn wir die Factoren mit $u_1,u_2\ldots u_n$, die Derivirten mit $u'_1,u'_2\ldots u'_n$ bezeichnen:
\Weq{}{8}{\begin{gathered}
D(u_1u_2\ldots u_n) \\
 =u'_1u_2\ldots u_n+u_1u'_2\ldots u_n+\cdots+u_1u_2\ldots u'_n.
\end{gathered}}
oder kürzer:
\[\frac{D(u_1u_2\ldots u_n)}{u_1u_2\ldots u_n}
 =\sum \frac{D u_\nu}{u_\nu}.\]

Wenn wir also ein Product aus linearen Factoren
\Weq{}{9}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n)}
betrachten, so erhalten wir, da die ersten Derivirten von $x-\alpha_1$, $x-\alpha_2,\ldots x-\alpha_n$ sämmtlich gleich $1$ sind,
\Weq{}{10}{\begin{aligned}
f'(x)&=(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_n) \\
 &\quad +(x-\alpha_1)(x-\alpha_3)\ldots(x-\alpha_n) \\
 &\quad\cdots \\
 &\quad +(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{n-1}),
\end{aligned}}
wofür man auch setzen kann:
\Weq{e-1-14-11}{11}{f'(x)=\frac{f(x)}{x-\alpha_1}+\frac{f(x)}{x-\alpha_2}+\cdots+\frac{f(x)}{x-\alpha_n}.}

Ein sehr wichtiges Resultat ergiebt sich hieraus, wenn $x$ gleich einem der Werthe $\alpha_1,\alpha_2\ldots\alpha_n$ gesetzt wird, nämlich
\Weq{}{12}{\Folio{1}{56}\begin{aligned}
f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n) \\
f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n) \\
 &\cdots \\
f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1}).
\end{aligned}}

\WSec{1}{15}{Ganze Functionen mehrerer Veränderlichen: Formen.}{Ganze Functionen mehrerer Veränderlichen: Formen.}
Wir haben bisher vorzugsweise die ganzen rationalen Functionen von einer Veränderlichen betrachtet; wir können uns aber nicht immer darauf beschränken und haben ja auch schon oben Functionen mehrerer Veränderlichen benutzt. Unter einer ganzen rationalen Function $n$ten Grades mehrerer Veränderlichen $F(x,y,z,\ldots)$ verstehen wir eine Summe von Gliedern:
\[\sum A_{\alpha,\beta,\gamma\ldots}x^\alpha y^\beta z^\gamma\ldots,\]
worin $\alpha,\beta,\gamma\ldots$ ganzzahlige nicht negative Exponenten sind, deren Summe $\alpha+\beta+\gamma+\cdots$ den Werth $n$ nicht übersteigt, und wenigstens in einem Gliede auch wirklich erreicht. Der Grad wird also bestimmt durch den grössten Werth, den die Summe $\alpha+\beta+\gamma+\cdots$ annimmt.

Wenn die Summe der Exponenten $\alpha+\beta+\gamma+\cdots$ in allen Gliedern \emph{denselben} Werth hat, so heisst die Function \emph{homogen}.

Eine fundamentale Eigenschaft der \emph{homogenen Functionen $n$ten Grades ist die, dass, wenn alle Variablen mit demselben Factor vervielfältigt werden, der Erfolg derselbe ist, wie wenn die Function mit der $n$ten Potenz vervielfältigt wird}; in Zeichen, wenn $t$ eine beliebige Veränderliche bedeutet:
\Weq{e-1-15-1}{1}{F(tx,ty,tz\ldots)=t^nF(x,y,z\ldots);}
denn ersetzt man in dem Product $x^\alpha y^\beta z^\gamma\ldots$ die Variablen durch $tx,ty,tz,\ldots$, so erhält es den Factor
\[t^{\alpha+\beta+\gamma+\cdots};\]
hat nun $\alpha+\beta+\gamma+\cdots$ in allen Gliedern denselben Werth $n$, so kann der Factor $t^n$ vor die Summe herausgenommen werden. Hat aber die Summe $\alpha+\beta+\gamma+\cdots$ in den einzelnen Gliedern verschiedene Werthe, so kann ein solcher gemeinschaftlicher Factor nicht herausgenommen werden, wenigstens
\NFolio{1}{57}nicht, ohne dass noch \emph{verschiedene} Potenzen von $t$ in den einzelnen Gliedern bleiben.

Durch Vermehrung der Veränderlichen kann man jede nicht homogene Function in eine homogene von gleichem Grade verwandeln. Ist nämlich $m-1$ die Anzahl der Variablen in einer nicht homogenen Function $n^{\text{ten}}$ Grades, so setzen wir
\[x=\frac{x_1}{x_m},\qquad y=\frac{x_2}{x_m},\qquad z=\frac{x_3}{x_m}\cdots,\]
und erhalten in
\[x_m^n F\!\left(\frac{x_1}{x_m},\ \frac{x_2}{x_m}\ \frac{x_3}{x_m}\cdots\right)\]
eine ganze homogene Function $n$ten Grades der Variablen $x_1,x_2\ldots x_m$, die wir mit
\[\Phi(x_1,x_2\ldots x_m)\]
bezeichnen.

Es empfiehlt sich bisweilen, die homogenen Functionen mehrerer Variablen \emph{mit den Polynomialcoëfficienten} zu schreiben.

Wir setzen daher
\Weq{e-1-15-2}{2}{\begin{aligned}
 &\Phi(x_1,x_2\ldots x_m) \\
 &\quad=\sum\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
A_{\alpha_1,\alpha_2\ldots\alpha_m}
x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m},
\end{aligned}}
wo sich die Summe auf alle nicht negativen, der Bedingung
\Weq{e-1-15-3}{3}{\alpha_1+\alpha_2+\cdots+\alpha_m=n}
genügenden Zahlen erstreckt. Diese Bezeichnungsweise, ohne die Beschränkung \Go{\Here-e-1-15-3}{(3)}, ist auch auf nicht homogene Functionen anwendbar.

Man kann aber die homogene Function auch so darstellen:
\Weq{e-1-15-4}{4}{\Phi(x_1,x_2\ldots x_m)=
\sum A_{\nu_1,\nu_2\ldots\nu_n}x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n},}
worin jeder der Indices $\nu_1,\nu_2\ldots\nu_n$ von den übrigen unabhängig die Werthreihe $1,2\ldots m$ zu durchlaufen hat. Die Summe \Go{\Here-e-1-15-4}{(4)} besteht also aus $m^n$ Gliedern, die aber nicht alle von einander verschieden sind. Das Product $x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n}$ bleibt nämlich ungeändert, wenn die Indices $\nu_1,\nu_2\ldots\nu_n$ beliebig unter einander permutirt werden. Die Anzahl der Permutationen von $n$ Elementen beträgt aber $\Pi(n)$. Sind unter diesen Elementen je $\alpha_1,\alpha_2\ldots$ einander gleich, so reducirt sich die Zahl der Permutationen auf
\[\Folio{1}{58}\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots},\]
woraus sich ergiebt, dass in \Go{\Here-e-1-15-4}{(4)} irgend ein Product $x_1^{\alpha_1}x_2^{\alpha_2}\ldots$ genau
\[\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots}\]
mal vorkommt. Setzt man also noch fest, dass $A_{\nu_1,\nu_2\ldots\nu_n}$ sich nicht ändern soll, wenn die Indices beliebig permutirt werden, so erweisen sich die Bezeichnungsweisen \Go{\Here-e-1-15-2}{(2)} und \Go{\Here-e-1-15-4}{(4)} als identisch, wenn durch Zusammenfassen gleicher Factoren
\[x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n}=x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m}\]
und
\[A_{\nu_1,\nu_2\ldots\nu_n}=A_{\alpha_1,\alpha_2\ldots\alpha_m}\]
gesetzt wird.

Bezeichnen wir die Anzahl der Glieder, die in der Function $\Phi$ [nach \Go{\Here-e-1-15-2}{(2)}] auftreten, mit $(m,n)$, so findet man, indem man zunächst die Glieder zählt, die den Factor $x_1$ haben und dann die übrigen, die eine homogene Function $n$ter Ordnung von den übrigen $m-1$ Variablen bilden, die Recursionsformel:
\Weq{}{5}{(m,n)=(m,n-1)+(m-1,n),}
mit deren Hülfe man durch vollständige Induction den Ausdruck
\Weq{}{6}{(m,n)=\frac{m(m+1)\ldots(m+n-1)}{1\cdot2\ldots n}
 =\frac{\Pi(m+n-1)}{\Pi(n)\Pi(m-1)}}
als richtig erweist.

Die ganzen homogenen Functionen werden auch \emph{Formen} genannt. Man unterscheidet nach der Anzahl der Variablen \emph{unäre} (einfache Potenzen), \Example{13}\emph{binäre, ternäre, quaternäre Formen}. Die binären Formen sind es, die uns hier besonders interessiren, deren Theorie im Wesentlichen identisch ist mit der Theorie der ganzen rationalen Functionen einer Veränderlichen. Man gelangt von den binären Formen zu diesen Functionen zurück, wenn man eine der homogenen Variablen als constant ansieht, z.\,B. ihr den Werth $1$ giebt.

\NextFolio{1}{59}\WSec{1}{16}{Die Derivirten von Functionen mehrerer Variablen.}{Die Derivirten von Functionen mehrerer Variablen.}
Wir haben im \Go{\Here-s-1-13}{\S.\,13} die derivirten Functionen einer ganzen rationalen Function \emph{einer} Veränderlichen definirt. Der Begriff lässt sich unmittelbar übertragen auf Functionen mehrerer Variablen, indem man die Ableitungen in Bezug auf jede Variable für sich, als ob sie die einzige wäre, bildet. So erhält man, wenn man etwa wie in \Go{\Here-s-1-15}{\S.\,15}
\Weq{}{1}{F(x,y,z\ldots)=\sum A_{\alpha,\beta,\gamma\ldots}x^\alpha y^\beta z^\gamma\ldots}
setzt, die erste Derivirte nach $x$:
\Weq{}{2}{F'(x)=\sum \alpha A_{\alpha,\beta,\gamma\ldots}x^{\alpha-1}y^\beta z^\gamma\ldots,}
oder nach $y$:
\Weq{}{3}{F'(y)=\sum \beta A_{\alpha,\beta,\gamma\ldots}x^\alpha y^{\beta-1}z^\gamma\ldots}
u.\,s.\,f. Aus diesen Functionen kann man nach denselben Regeln wieder die Ableitungen nach den verschiedenen Variablen bilden und erhält so die höheren Ableitungen.

Um die Resultate übersichtlicher darzustellen, sei $\Phi(x_1,x_2\ldots x_m)$ eine ganze rationale Function $n$ter Ordnung der $m$ Veränderlichen $x_1,x_2\ldots x_m$. Wir ersetzen diese Veränderlichen durch Binome:
\[x_1+\xi_1,\quad x_2+\xi_2,\ldots,\quad x_m+\xi_m\]
und entwickeln in jedem Gliede der Function
\[\Phi(x_1+\xi_1,x_2+\xi_2,\ldots x_m+\xi_m)=\Phi(x+\xi)\]
durch Ausführung der Multiplication
\[(x_1+\xi_1)^{\mu_1}(x_2+\xi_2)^{\mu_2}\ldots(x_m+\xi_m)^{\mu_m}\]
nach Potenzen von $\xi_1,\xi_2\ldots\xi_m$. Fassen wir gleiche Potenzen und Producte der Variablen $\xi$ je in ein Glied zusammen, so ergiebt sich in der Bezeichnung \Go{\Here-e-1-15-2}{(2) \S.\,15} für $\Phi(x+\xi)$ eine Darstellung, die in der Differentialrechnung die Taylor'sche Entwickelung heisst:
\Weq{e-1-16-4}{4}{\Phi(x+\xi)=\sum
\frac{\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi .}

Die Coëfficienten, die wir mit
\[D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi\]
bezeichnen, sind Functionen der Variablen $x$ und heissen, wenn
\NFolio{1}{60}$\alpha_1+\alpha_2+\ldots+\alpha_m=\nu$
ist, die \emph{Derivirten $\nu$ter Ordnung der Function $\Phi$}.

Man stellt sie auch nach der in der Differentialrechnung gebräuchlichen Bezeichnungsweise so dar:
\Weq{}{5}{D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi
 =
\frac{\partial^\nu\Phi}{\partial x_1^{\alpha_1}\partial x_2^{\alpha_2}\ldots\partial x_m^{\alpha_m}}.}

Das Bildungsgesetz der Derivirten lässt sich in folgende Sätze zusammenfassen, wobei wir der Kürze wegen die Indices bei dem Zeichen $D$ weglassen.

I. \emph{Ist $C$ eine Constante, so ist}
\[D(C\Phi)=CD\Phi.\]

II. \emph{Sind $\Phi$ und $\Psi$ irgend zwei Functionen, so ist}
\[D(\Phi+\Psi)=D\Phi+D\Psi.\]
Beides folgt unmittelbar aus \Go{\Here-e-1-16-4}{(4)}.

Wir können also leicht die derivirten Functionen allgemein bilden, wenn wir sie für den speciellen Fall kennen, in dem $\Phi$ ein Product von Potenzen ist, also wenn wir
\[D_{\alpha_1,\alpha_2\ldots\alpha_m}(x_1^{\mu_1}x_2^{\mu_2}\ldots x_m^{\mu_m})\]
kennen, worin die $\mu$ beliebige, nicht negative Exponenten sind.

Nun ist aber
\[(x_1+\xi_1)^{\mu_1}
 =\sum\limits^{\alpha_1}\frac{\Pi(\mu_1)}{\Pi(\alpha_1)\Pi(\mu_1-\alpha_1)}
\xi_1^{\alpha_1}x_1^{\mu_1-\alpha_1}\]
und folglich:
\Weq{e-1-16-6}{6}{\begin{aligned}
&(x_1+\xi_1)^{\mu_1}\ldots(x_m+\xi_m)^{\mu_m}\\
&=\sum\limits^{\alpha_1\ldots\alpha_m}
\frac{\Pi(\mu_1)\ldots\Pi(\mu_m)x_1^{\mu_1-\alpha_1}\ldots x_m^{\mu_m-\alpha_m}}{\Pi(\mu_1-\alpha_1)\ldots\Pi(\mu_m-\alpha_m)\Pi(\alpha_1)\ldots\Pi(\alpha_m)}  \xi_1^{\alpha_1}\ldots\xi_m^{\alpha_m},
\end{aligned}}
und es ergiebt also die Vergleichung mit \Go{\Here-e-1-16-4}{(4)} und \Go{\Here-e-1-16-6}{(6)}
\Weq{e-1-16-7}{7}{\begin{aligned}
&D_{\alpha_1\ldots\alpha_m}(x_1^{\mu_1}\ldots x_m^{\mu_m})\\
&\quad =
\frac{\Pi(\mu_1)\ldots\Pi(\mu_m)}{\Pi(\mu_1-\alpha_1)\ldots\Pi(\mu_m-\alpha_m)}
x_1^{\mu_1-\alpha_1}\ldots x_m^{\mu_m-\alpha_m}
\end{aligned}}
so lange $\alpha_1\leqq\mu_1\ldots\Br \alpha_m\leqq\mu_m$. Dagegen ist
\Weq{e-1-16-8}{8}{D_{\alpha_1\ldots\alpha_m}(x_1^{\mu_1}\ldots x_m^{\mu_m})=0,}
sobald einer der Indices $\alpha$ grösser ist als der entsprechende Exponent $\mu$.

\NFolio{1}{61}Bezeichnen wir nun mit $\beta_1,\beta_2\ldots\beta_m$ ein zweites System von Indices, und bilden von der Function \Go{\Here-e-1-16-7}{(7)} die Ableitung $D_{\beta_1,\beta_2\ldots\beta_m}$, so ergiebt sich durch nochmalige Anwendung derselben Formeln \Go{\Here-e-1-16-7}{(7)} und \Go{\Here-e-1-16-8}{(8)}:
\Weq{}{9}{D_{\beta_1\ldots\beta_m}D_{\alpha_1\ldots\alpha_m}  (x_1^{\mu_1}\ldots x_m^{\mu_m})  =  D_{\beta_1+\alpha_1\ldots\beta_m+\alpha_m}  (x_1^{\mu_1}\ldots x_m^{\mu_m}).}
und daraus folgt nach II. die allgemeine Gültigkeit des Satzes
\[\text{III.}\qquad D_{\beta_1,\ldots\beta_m}D_{\alpha_1,\ldots\alpha_m}\Phi=D_{\beta_1+\alpha_1,\ldots\beta_m+\alpha_m}\Phi,\]
was eine Verallgemeinerung des Satzes \Go{\Here-e-1-13-8}{(8), \S.\,13} ist, und man kann also die höheren Derivirten durch fortgesetzte Ableitung der niederen bilden.

Für die ersten Derivirten einer Function $\Phi$
\[D_{1,0\ldots0}\Phi,\quad D_{0,1\ldots0}\Phi,\ldots D_{0,0\ldots1}\Phi\]
brauchen wir auch die kürzeren Zeichen
\[\Phi'(x_1),\quad \Phi'(x_2)\ldots\Phi'(x_m),\]
ebenso für die zweiten
\[D_{2,0\ldots0},\qquad D_{1,1\ldots0},\ldots\]
die Zeichen
\[\Phi''(x_1,x_1),\quad \Phi''(x_1,x_2)=\Phi''(x_2,x_1),\ldots\]

Auch diese Bezeichnung lässt sich verallgemeinern und würde zu einem der Formel \Go{\Here-e-1-15-4}{(4), \S.\,15} entsprechenden Ausdruck führen.

Wir erwähnen des häufigen Gebrauches wegen die Formeln für die quadratischen Formen besonders. Setzen wir
\Weq{}{10}{\Phi(x)=\sum a_{i,k}x_i x_k,}
worin $i,k$ von einander unabhängig die Reihe der Zahlen $1,2\ldots m$ durchlaufen und $a_{i,k}=a_{k,i}$ ist, so ist:
\Weq{}{11}{\begin{aligned}
\frac{1}{2}\Phi'(x_1)&=a_{1,1}x_1+a_{1,2}x_2+\cdots+a_{1,m}x_m\\
\frac{1}{2}\Phi'(x_2)&=a_{2,1}x_1+a_{2,2}x_2+\cdots+a_{2,m}x_m\\
 &\quad\cdots\\
\frac{1}{2}\Phi'(x_m)&=a_{m,1}x_1+a_{m,2}x_2+\cdots+a_{m,m}x_m,
\end{aligned}}
und wir setzen noch
\Weq{e-1-16-12}{12}{\Phi(x,\xi)=\Phi(\xi,x)=\sum \xi_i\Phi'(x_i)=\sum x_i\Phi'(\xi_i).}

Dann ist
\Weq{}{13}{\Phi(x+\xi)=\Phi(x)+\Phi(x,\xi)+\Phi(\xi).}

\NFolio{1}{62}Die Function $\Phi(x,\xi)$ wird die \emph{Polare} von $\Phi$ genannt. Sie ist linear und homogen sowohl in Beziehung auf die $x$, wie in Beziehung auf die $\xi$.

Sie kann ausgedrückt werden durch
\Weq{}{14}{\Phi(x,\xi)=2\sum a_{ik}\xi_i x_k}
und genügt der Bedingung
\Weq{e-1-16-15}{15}{\Phi(x,x)=2\Phi(x).}

\WSec{1}{17}{Das Euler'sche Theorem über homogene Functionen.}{Das Euler’sche Theorem über homogene Functionen.}
Aus den vorstehenden Entwickelungen lässt sich mit Leichtigkeit ein Fundamentalsatz über \emph{homogene Functionen} herleiten, der von Euler entdeckt und nach ihm benannt ist.

Wir erhalten ihn am einfachsten aus der Formel \Go{\Here-e-1-16-4}{(4) des vorigen Paragraphen}, wenn wir mit $t$ eine beliebige Veränderliche bezeichnen,
\Weq{}{1}{\xi_1=tx_1,\quad \xi_2=tx_2\ldots,\quad \xi_m=tx_m}
setzen und dann die Fundamentalformel \Go{\Here-e-1-15-1}{\S.\,15 (1)} für die homogenen Functionen anwenden.

Wir erhalten so zunächst:
\Weq{e-1-17-2}{2}{(1+t)^n\Phi(x)
 =
\sum \frac{(tx_1)^{\alpha_1}(tx_2)^{\alpha_2}\ldots(tx_m)^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi.}

Wendet man auf der linken Seite von \Go{\Here-e-1-17-2}{(2)} den binomischen Satz an, und setzt dann die Coëfficienten gleich hoher Potenzen von $t$ beiderseits einander gleich, so ergiebt sich für jedes $\nu=1,2\ldots n$:
\Weq{e-1-17-3}{3}{\begin{aligned}
 &\frac{\Pi(n)}{\Pi(n-\nu)}\Phi(x_1,x_2\ldots x_m) \\
 &\quad=\sum\limits^{\alpha}\frac{\Pi(\nu)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m}D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi,
\end{aligned}}
worin sich die Summe auf alle der Bedingung
\Weq{e-1-17-4}{4}{\alpha_1+\alpha_2+\cdots+\alpha_m=\nu}
genügenden Werthsysteme der $\alpha$ erstreckt.

In dieser Form ist das zu erweisende Theorem in seiner Allgemeinheit enthalten. Für den besonderen Fall $\nu=1$ erhalten wir die Formel
\Weq{e-1-17-5}{5}{\Folio{1}{63}n\Phi(x_1,x_2\ldots x_m)
 =x_1\Phi'(x_1)+x_2\Phi'(x_2)+\cdots x_m\Phi'(x_m),}
wovon die Formel \Go{\Here-e-1-16-15}{(15) des vorigen Paragraphen} ein specieller Fall ist, und für $\nu=2$:
\Weq{e-1-17-6}{6}{n(n-1)\Phi(x_1,x_2\ldots x_m)
 =
\sum\limits^{i,k}x_i x_k\Phi''(x_i,x_k),}
worin die Summe von $i=1$ bis $i=m$ und von $k=1$ bis $k=m$ zu erstrecken ist, so dass jedes Glied mit ungleichen $i,k$ zweimal in der Summe auftritt.

Setzen wir, wenn die $\alpha$ der Bedingung \Go{\Here-e-1-17-4}{(4)} unterworfen sind
\Weq{}{7}{\Phi_\nu(\xi,x)=
\sum \frac{\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi,\Sic{1x9}}
so ist nach \Go{\Here-e-1-16-4}{(4) des \S.\,16}:
\Weq{}{8}{\Phi(x+\xi)=\Phi(x)+\Phi_1(x,\xi)+\Phi_2(x,\xi)+\cdots+\Phi_n(x,\xi),}
und da die linke Seite ungeändert bleibt, wenn $x$ mit $\xi$ vertauscht wird, so ergiebt sich die Relation:
\Weq{}{9}{\Phi_{n-\nu}(x,\xi)=\Phi_\nu(\xi,x),}
also insbesondere
\Weq{}{10}{\Phi_n(x,\xi)=\Phi(\xi).}

Die Function $\Phi_\nu(x,\xi)$ wird, als Function von $x$ betrachtet, die $\nu$te Polare der Function $\Phi$ für das Werthsystem $\xi$ genannt.

Wir wollen die Formel \Go{\Here-e-1-17-3}{(3)} noch für den Fall einer binären Form ($m=2$) specialisiren.

Wir bezeichnen die Variablen mit $x,y$ und setzen zur Abkürzung:
\[\Phi(x,y)=u,\qquad D_{h,\nu-h}\Phi=u_h\]
und erhalten aus \Go{\Here-e-1-17-4}{(4)}\Sic{1x8}:
\Weq{}{9}{\frac{\Pi(n)}{\Pi(n-\nu)}u
 =
\sum\limits_{0,\,\nu}^{h}\frac{\Pi(\nu)}{\Pi(h)\Pi(\nu-h)}
u_h x^h y^{\nu-h},}
worin $\nu$ jeden beliebigen Werth, der nicht grösser als $n$ ist, annehmen kann.

\UnitStart{c-1-2}{1}{Abschnitt 2. Determinanten.}{Band I, Abschnitt 2}
\NextFolio{1}{64}\ChapterHead{Zweiter Abschnitt.}{Determinanten.}
\WSec{1}{18}{Permutationen von $n$ Elementen.}{Permutationen von n Elementen.}
Wir betrachten ein System von $n$ unterschiedenen Elementen irgend welcher Art, z.\,B. die $n$ Ziffern
\[1,2,3\ldots n,\]
deren Complex in dieser bestimmten Anordnung wir mit $\mathfrak A$ bezeichnen wollen. Die Elemente von $\mathfrak A$ lassen sich auf verschiedene Arten anordnen, z.\,B.:
\[2,1,3\ldots n.\]

Der Uebergang von einer Anordnung zu einer anderen heisst eine \emph{Permutation}.

Bezeichnen wir die Anzahl der verschiedenen Anordnungen, die nur von der Anzahl $n$ der Elemente abhängen kann, mit $\Pi(n)$, so ergiebt sich zunächst
$\Pi(1)=1$, $\Pi(2)=2$,
und um die Zahl allgemein zu bestimmen, denken wir uns zu $n-1$ Elementen ein $n$tes hinzugefügt. In jeder Anordnung der $n-1$ Elemente kann nun das $n$te Element an $n$ verschiedene Stellen gesetzt werden, nämlich vor das erste, zwischen das erste und zweite, zwischen das zweite und dritte u.~s.~f., endlich nach dem $(n-1)$ten, und alle die so entstandenen Anordnungen sind von einander verschieden. Daraus folgt:
\Weq{}{1}{\Pi(n)=n\Pi(n-1),}
woraus sich durch vollständige Induction
\Weq{}{2}{\Pi(n)=1\cdot2\cdot3\ldots n}
\NFolio{1}{65}ergiebt, so dass das Zeichen $\Pi(n)$ hier dieselbe Bedeutung hat, wie im ersten Abschnitt (\Go{\Here-s-1-7}{\S.\,7}).

Irgend eine Anordnung des Systems $\mathfrak A$ bezeichnen wir mit $\mathfrak A'$, oder ausführlicher, wenn $\alpha_1,\alpha_2\ldots\alpha_n$ die \Example{178}Ziffern $1,2\ldots n$ in irgend einer Reihenfolge bedeuten, mit
\Weq{}{3}{\mathfrak A'=\alpha_1,\alpha_2\ldots\alpha_n.}

Man kann auf sehr verschiedene Arten aus einer Anordnung eine beliebige andere ableiten, d.\,h. eine Permutation ausführen. Unter den verschiedenen Möglichkeiten sind für uns die durch sogenannte \Example{166}\emph{Transpositionen}, d.\,h. durch successive Vertauschung von nur zwei Elementen ausgeführten, von besonderem Interesse. Durch mehrere, nach einander ausgeführte Transpositionen lässt sich aus jeder Anordnung, z.\,B. aus $\mathfrak A$ jede andere $\mathfrak A'$ herleiten. Man kann zu diesem Zweck etwa so verfahren, dass man in $\mathfrak A$ zunächst das Element $1$ mit dem, was in $\mathfrak A'$ an erster Stelle steht, also mit $\alpha_1$, vertauscht (falls nicht $\alpha_1=1$ ist), dann, wenn $\alpha_2$ nicht schon $=2$ ist, $2$ mit $\alpha_2$ u.~s.~f.

Um z.\,B. von $(1,2,3,4)$ zu $(4,3,2,1)$ zu gelangen, bildet man die Anordnungen
\[(1,2,3,4),\qquad (4,2,3,1),\qquad (4,3,2,1).\]

Bezeichnen wir eine Transposition kurz durch die beiden vertauschten Ziffern, also die Vertauschung von $1$ mit $2$ durch $(1,2)$, so haben wir hier nach einander die Transpositionen
$(1,4)$, $(2,3)$
ausgeführt.

Es ist zu bemerken, dass der Uebergang von einer Anordnung zu einer bestimmten anderen auf unendlich viele verschiedene Arten durch auf einander folgende Transpositionen erreicht werden kann. So geht die Anordnung $(1,2,3,4)$ auch durch die Transpositionen
$(1,2)$, $(1,3)$, $(2,4)$, $(1,2)$
in $(4,3,2,1)$ über.

\WSec{1}{19}{Permutationen erster und zweiter Art.}{Permutationen erster und zweiter Art.}
Die $\Pi(n)$ Anordnungen von $n$ Elementen lassen sich nach folgendem Gesichtspunkte in zwei Arten zerlegen.

Aus den $n$ Elementen unseres Systems lassen sich
$\frac{n(n-1)}{2}$
und nicht mehr Paare bilden. Wir wollen nun den $n$ Elementen
\NFolio{1}{66}$1,2,\ldots n$ in bestimmter Weise $n$ reelle Zahlwerthe $a_1,a_2,\ldots a_n$ zuordnen, und aus diesen Zahlwerthen die $\frac{n(n-1)}2$ Differenzen
$a_1-a_2$, $a_1-a_3\ldots$
bilden, wobei der niedrigere Index dem Minuenden angehören soll. Das Differenzenproduct
\Weq{}{1}{\begin{aligned}
P=(a_1-a_2)(a_1-a_3)\ldots(a_1-a_n)& \\
 (a_2-a_3)\ldots(a_2-a_n)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_{n-1}-a_n)&
\end{aligned}}
wird, wenn die $a_1,a_2\ldots a_n$ von einander verschiedene Zahlwerthe sind, einen von Null verschiedenen Werth haben, z.\,B. einen positiven, wenn $a_1>a_2>a_3\ldots>a_n$ angenommen war.

Wenn wir nun die Indices $1,2,3\ldots n$ irgendwie unter einander vertauschen, also etwa von $\mathfrak A$ zu $\mathfrak A'$ übergehen, so geht $P$ in
\Weq{}{2}{\begin{aligned}
P'=(a_{\alpha_1}-a_{\alpha_2})(a_{\alpha_1}-a_{\alpha_3})\ldots(a_{\alpha_1}-a_{\alpha_n})& \\
 (a_{\alpha_2}-a_{\alpha_3})\ldots(a_{\alpha_2}-a_{\alpha_n})& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_{\alpha_{n-1}}-a_{\alpha_n})&
\end{aligned}}
über, und dies Product besteht, abgesehen vom Vorzeichen, aus denselben Factoren wie $P$, d.\,h. es ist $P'$ entweder gleich $P$ oder entgegengesetzt zu $P$.

I. \emph{Wir rechnen nun die Anordnung $\mathfrak A'$ und also auch die Permutation, die $\mathfrak A$ in $\mathfrak A'$ verwandelt, zur ersten oder zur zweiten Art, je nachdem $P$ mit $P'$ gleich oder entgegengesetzt ist, so dass $\mathfrak A$ selbst zur ersten Art gehört.}

II. \emph{Durch eine einfache Transposition $(h,k)$, worin $h,k$ irgend zwei der Ziffern $1,2\ldots n$ bezeichnen, ändert sowohl $P$ als $P'$ sein Vorzeichen.}

Denn die Factoren, die $h$ und $k$ gar nicht enthalten, werden durch diese Transposition nicht berührt; dann haben wir in $P$ und $P'$ den Factor $\pm(a_h-a_k)$ und die Factorenpaare
$\pm(a_h-a_\nu)(a_k-a_\nu)$,
wo $\nu$ die Reihe der Zahlen $1,2\ldots n$, mit Ausnahme von $h,k$, durchläuft. Der erstere Factor ändert aber sein Zeichen, während das Factorenpaar ungeändert bleibt bei der Transposition $(h,k)$. Daraus folgt:

\NFolio{1}{67}III. \emph{Die Permutationen der ersten Art sind aus einer geraden Anzahl von Transpositionen zusammengesetzt, und die der zweiten Art aus einer ungeraden Anzahl}.

Zu der ersten Art ist dann auch die sogenannte identische Permutation zu rechnen, die $\mathfrak A$ ungeändert lässt.

Daraus ergiebt sich noch die Folgerung: Auf wie verschiedenen Wegen man auch $\mathfrak A'$ aus $\mathfrak A$ durch Transpositionen ableiten mag, die Anzahl dieser Transpositionen ist bei allen diesen Arten übereinstimmend gerade oder ungerade (je nachdem $\mathfrak A'$ zur ersten oder zur zweiten Art gehört).

Wenn wir in den sämmtlichen Anordnungen
\[\mathfrak A,\mathfrak A',\mathfrak A''\ldots\]
der $n$ Elemente eine Transposition, etwa $(1,2)$, vornehmen, so geht jede dieser Anordnungen in eine bestimmte andere über, etwa $\mathfrak A$ in $\mathfrak B$, $\mathfrak A'$ in $\mathfrak B'$, $\mathfrak A''$ in $\mathfrak B''$ \ldots, und wenn wir dieselbe Transposition noch einmal wiederholen, so geht $\mathfrak B$ wieder in $\mathfrak A$, $\mathfrak B'$ wieder in $\mathfrak A'$ \ldots\ über. Daraus folgt, dass die Anordnungen $\mathfrak B,\Br \mathfrak B',\Br \mathfrak B''\ldots$ alle von einander verschieden sind und folglich in ihrer Gesammtheit mit der Gesammtheit der $\mathfrak A$ übereinstimmen. Da nun, wie wir oben gesehen haben, die sämmtlichen Differenzenproducte
\[P,P',P'',\ldots\]
die aus $P$ mit den verschiedenen Anordnungen $\mathfrak A,\Br \mathfrak A',\Br \mathfrak A''\ldots$ gebildet sind, durch eine Transposition das Zeichen ändern, so folgt, dass jedem $\mathfrak A$ der ersten Art ein $\mathfrak B$ der zweiten Art entspricht und jedem $\mathfrak A$ der zweiten Art ein $\mathfrak B$ der ersten Art.

IV. \emph{Hiernach ist die Anzahl der Anordnungen der ersten Art ebenso gross, wie die Anzahl der Anordnungen der zweiten Art, nämlich} $\frac{1}{2}\Pi(n)$\footnote{Diese Sätze sind hier aus der Betrachtung des Productes $P$, also einer Zahlgrösse, gewonnen. Wie man ohne Benutzung einer solchen Function zu denselben Ergebnissen gelangen kann, werden wir im XIV. Abschnitt sehen.}.

Für $n=3$ haben wir die folgenden sechs Anordnungen, von denen die erste Horizontalreihe die erste Art bildet:
\Weq{e-1-19-3}{3}{\begin{array}{ccc}
(1,2,3),&(2,3,1),&(3,1,2)\\
(3,2,1),&(2,1,3),&(1,3,2)
\end{array}}

\NextFolio{1}{68}\WSec{1}{20}{Determinanten.}{Determinanten.}
Wir betrachten jetzt ein System von $n^2$ beliebigen Grössen, mit denen die rationalen Rechenoperationen ausgeführt werden können. Zu einer einfachen Bezeichnung dieser Grössen wählen wir einen Buchstaben mit einem doppelten Index $a_i^{(k)}$, worin $i$ sowohl als $k$ die Reihe der Ziffern $1,2,3\ldots n$ durchlaufen soll. Zur besseren Uebersicht ordnen wir diese Grössen in ein Quadrat, so dass alle $a$ mit demselben oberen Index in einer Horizontalreihe, alle $a$ mit demselben unteren Index in einer Verticalreihe stehen, und bezeichnen dies Quadrat mit $\Delta$, also:
\Weq{e-1-20-1}{1}{\Delta=
\begin{vmatrix}
a_1^{(1)},&a_2^{(1)},&a_3^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)},&a_3^{(2)}&\ldots&a_n^{(2)}\\
a_1^{(3)},&a_2^{(3)},&a_3^{(3)}&\ldots&a_n^{(3)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)},&a_3^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}}

Der Kürze halber nennt man die Horizontalreihen \emph{Zeilen}, die Verticalreihen \emph{Colonnen}.

Wir wollen aber unter dem zwischen verticalen Strichen eingeschlossenen Quadrat nicht nur den Complex der Grössen $a$ verstehen, sondern eine bestimmte arithmetische Verbindung dieser Grössen, die sich ausrechnen lässt, sobald die $a$ numerisch gegeben sind, und die wir jetzt beschreiben wollen.

Man bilde das Product der in der von links oben nach rechts unten gehenden Diagonale stehenden Glieder:
\Weq{}{2}{M=a_1^{(1)}a_2^{(2)}a_3^{(3)}\ldots a_n^{(n)},}
leite daraus $\Pi(n)$ Producte $M,M',M''\ldots$ her, indem man die unteren Indices permutirt, und gebe jedem so entstandenen Product \emph{das positive oder negative Zeichen, je nachdem die angewandte Permutation zur ersten oder zur zweiten Art gehört}, also nach der Bezeichnung des vorigen Paragraphen:
\Weq{e-1-20-3}{3}{M'=\pm a_{\alpha_1}^{(1)}a_{\alpha_2}^{(2)}\ldots a_{\alpha_n}^{(n)}.}

\emph{Die Summe aus diesen Producten}
\[M+M'+M''+\cdots=\sum M\]
\NFolio{1}{69}\emph{soll $\Delta$ sein}. $\Delta$ wird die \emph{Determinante} der $n^2$ Elemente $a_i^{(k)}$ genannt, und zwar, wenn die Unterscheidung nothwendig ist, eine $n$-\emph{reihige Determinante} (auch Determinante $n$ten Grades oder $n$ter Ordnung). Das Glied $M$ dieser Summe, d.\,h. also das Product aller in der Diagonale des Quadrats stehenden Elemente, wird das \emph{Hauptglied} genannt.

Nehmen wir z.\,B. $n=2$, so erhalten wir
\Weq{}{4}{\Delta=a_1^{(1)}a_2^{(2)}-a_2^{(1)}a_1^{(2)},}
und für $n=3$ [nach \Go{\Here-e-1-19-3}{(3) des vorigen Paragraphen}]:
\Weq{}{5}{\begin{aligned}
\Delta={}&a_1^{(1)}a_2^{(2)}a_3^{(3)}
+a_2^{(1)}a_3^{(2)}a_1^{(3)}
+a_3^{(1)}a_1^{(2)}a_2^{(3)}\\
&-a_3^{(1)}a_2^{(2)}a_1^{(3)}
 -a_2^{(1)}a_1^{(2)}a_3^{(3)}
 -a_1^{(1)}a_3^{(2)}a_2^{(3)},
\end{aligned}}
oder in anderer Bezeichnung:
\Weq{}{6}{\begin{vmatrix}
a,&b\\
c,&d
\end{vmatrix}
 =ad-bc.}
\Weq{}{7}{\Tight \begin{aligned}
\begin{vmatrix}
a,&b,&c\\
a',&b',&c'\\
a'',&b'',&c''
\end{vmatrix}&=ab'c''+bc'a''+ca'b''\\
 &\quad-ac'b''-ba'c''-cb'a''.
\end{aligned}}

Es ist dem Leser zu empfehlen, die Berechnung solcher Determinanten an Zahlenbeispielen einzuüben.

Die Bezeichnung \Go{\Here-e-1-20-1}{(1)} ist in vielen Fällen zu umständlich; es sind daher noch andere, kürzere Zeichen im Gebrauch. So setzt Jacobi, indem er nur das Hauptglied der entwickelten Determinante ausführlich schreibt:
\Weq{}{8}{\Delta=\sum \pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)},}
und Kronecker noch kürzer:
\Weq{}{9}{\Delta=\left|a_i^{(k)}\right|.}

Beide Bezeichnungen sind aber nur dann ganz deutlich, wenn die Elemente in der hier vorausgesetzten Weise durch zwei Indices bezeichnet sind, und durchaus unanwendbar, wenn die Elemente z.\,B. numerisch gegeben sind.

Es kommen bisweilen Determinanten vor, bei denen
\[a_i^{(k)}=a_k^{(i)}\]
ist, bei denen also in \Go{\Here-e-1-20-1}{(1)} die symmetrisch zur Diagonale des Quadrats stehenden Elemente einander gleich sind. Wir werden in diesen Fällen gewöhnlich beide Indices (um ihre Gleichwerthigkeit anzudeuten) unten hinsetzen, also
\[a_{i,k}=a_{k,i}\]
setzen. Solche Determinanten heissen \emph{symmetrisch}.

\NextFolio{1}{70}\WSec{1}{21}{Hauptsätze über Determinanten.}{Hauptsätze über Determinanten.}
Aus dem Begriff der Determinante ergeben sich leicht die ersten Sätze, die für die Anwendung geeignet sind.

Wenn wir in dem Product [\Go{\Here-e-1-20-3}{\S.\,20, (3)}]
\Weq{}{1}{M'=\pm a_{\alpha_1}^{(1)}a_{\alpha_2}^{(2)}\ldots a_{\alpha_n}^{(n)}}
die Factoren umstellen, so ändert sich sein Werth nicht. Wir können also die Factoren auch so anordnen, dass die unteren Indices in ihrer natürlichen Reihenfolge $1,2\ldots n$ erscheinen. Dabei werden dann die oberen Indices in einer gewissen Weise permutirt erscheinen, also $M'$ die Form erhalten:
\Weq{}{2}{\pm a_1^{(\beta_1)}a_2^{(\beta_2)}\ldots a_n^{(\beta_n)},}
worin
\[(\beta_1,\beta_2\ldots\beta_n)=\mathfrak B,\]
ebenso wie
\[(\alpha_1,\alpha_2\ldots\alpha_n)=\mathfrak A\]
eine Anordnung der Ziffern $1,2\ldots n$ bedeutet. Man kann die Anordnung $\mathfrak B$ dadurch erhalten, dass man in den Factoren von $M'$ die Transpositionen, die zu $\mathfrak A$ geführt haben, von der letzten anfangend, rückgängig macht, um in der Reihe der unteren Indices wieder die ursprüngliche Anordnung zu erhalten. Die dabei sich ergebende Reihenfolge der oberen Indices ist dann die Anordnung $\mathfrak B$. Es folgt daraus, dass $\mathfrak B$ zur ersten oder zur zweiten Art gehört, je nachdem $\mathfrak A$ zur ersten oder zur zweiten Art gehört, da beide durch die gleiche Anzahl von Transpositionen entstehen. Die Gesammtheit der $\mathfrak B$ stellt ebenso wie die Gesammtheit der $\mathfrak A$ alle Permutationen der $n$ Elemente dar, da zwei verschiedene $\mathfrak A$ niemals zu demselben $\mathfrak B$ führen können. Damit ist bewiesen:

I. \emph{Die Determinante $\Delta$ kann auch dadurch gebildet werden, dass man in dem Hauptglied $a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)}$ die oberen Indices auf alle möglichen Arten permutirt, jedem der so gebildeten Producte das positive oder negative Zeichen giebt, je nachdem die angewandte Permutation zur ersten oder zweiten Art gehört, und dann die Summe aller dieser Producte nimmt.}

\NFolio{1}{71}In der Darstellung \Go{\Here-e-1-20-1}{\S.\,20, (1)} von $\Delta$ werden durch die oberen Indices die Zeilen, durch die unteren Indices die Colonnen gekennzeichnet, und demnach können wir diesem Satze auch den folgenden Ausdruck geben:

II. \emph{Eine Determinante ändert sich nicht, wenn die Zeilen zu Colonnen und die Colonnen zu Zeilen gemacht werden}.

Wenn wir in den sämmtlichen Anordnungen $\mathfrak A,\Br \mathfrak A',\Br \mathfrak A''\ldots$ der $n$ Elemente irgend zwei Elemente mit einander vertauschen, so bleibt die Gesammtheit dieser Anordnungen ungeändert, aber es geht jede Anordnung erster Art in eine Anordnung zweiter Art über und umgekehrt. Wenn wir also in den Gliedern $M,M',M''\ldots$, aus denen $\Delta$ zusammengesetzt ist, irgend zwei untere Indices vertauschen, so geht jedes Glied mit positivem Zeichen in ein anderes über, das in $\Delta$ mit dem negativen Zeichen behaftet war und umgekehrt, also es ändert $\Delta$ sein Vorzeichen. Daraus folgt mit Hülfe von II. der Satz:

III. \emph{Wenn man in $\Delta$ zwei untere oder zwei obere Indices mit einander vertauscht, so ändert die Determinante nur ihr Vorzeichen}.

Etwas anders ausgedrückt:

\emph{Wenn man zwei Zeilen oder zwei Colonnen mit einander vertauscht, so ändert die Determinante nur ihr Vorzeichen}

\noindent und daraus allgemeiner:

IV. \emph{Wenn in einer Determinante die Zeilen oder die Colonnen permutirt werden, so ändert sich der absolute Werth nicht, und das Vorzeichen ändert sich nicht oder geht in das entgegengesetzte über, je nachdem die angewandte Permutation zur ersten oder zweiten Art gehört}.

Aus III erhält man den folgenden Fundamentalsatz:

V. \emph{Wenn in zwei Zeilen oder in zwei Colonnen die an gleicher Stelle stehenden Glieder einander gleich sind (kürzer ausgedrückt: wenn zwei Reihen einander gleich sind), so hat die Determinante den Werth Null.}

Denn die Vertauschung der zwei Reihen ändert nach III. das Zeichen, kann aber andererseits, da beide Reihen identisch
\NFolio{1}{72}sind, nichts ändern, so dass für $\Delta$ nur der Werth Null übrig bleibt.

Man drückt den Satz V nur anders aus, wenn man sagt:

VI. \emph{Man erhält eine verschwindende Determinante, wenn man die Elemente einer Reihe durch die entsprechenden Elemente einer anderen Reihe, oder, kurz gesagt, wenn man einen unteren oder oberen Index durch einen anderen ersetzt}.

\WSec{1}{22}{Unterdeterminanten.}{Unterdeterminanten.}
In jedem Gliede der entwickelten Determinante
\[\sum \pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)},\]
deren Werth wir jetzt mit $A$ bezeichnen wollen, kommt jede der Zahlen $1,2\ldots n$ ein und \emph{nur einmal} als unterer Index vor. Es wird also ein gewisser Complex von Gliedern den Factor $a_1^{(1)}$ enthalten, ein anderer Complex den Factor $a_1^{(2)}$ u.~s.~f., endlich ein Complex den Factor $a_1^{(n)}$; jedes Glied der Determinante kommt in einem und nur in einem dieser Complexe vor.

Bezeichnen wir also den ersten dieser Complexe mit $a_1^{(1)}A_1^{(1)}$, den zweiten mit $a_1^{(2)}A_1^{(2)}$, den letzten mit $a_1^{(n)}A_1^{(n)}$, so können wir die Determinante folgendermaassen darstellen:
\Weq{}{1}{A=a_1^{(1)}A_1^{(1)}+a_1^{(2)}A_1^{(2)}+\cdots+a_1^{(n)}A_1^{(n)}.}

An Stelle des unteren Index $1$ hätten wir ebenso gut jeden anderen, $\nu$, herausgreifen und daher
\Weq{e-1-22-2}{2}{A=a_\nu^{(1)}A_\nu^{(1)}+a_\nu^{(2)}A_\nu^{(2)}+\cdots+a_\nu^{(n)}A_\nu^{(n)}}
setzen können. \emph{Darin bedeutet das Product $a_\nu^{(\mu)}A_\nu^{(\mu)}$ den Complex aller Glieder der Determinante, die den Factor $a_\nu^{(\mu)}$ enthalten}.

Da dieselben Regeln wie für die unteren so auch für die oberen Indices gelten, so kann man die Determinante auch noch in der folgenden Weise schreiben:
\Weq{e-1-22-3}{3}{A=a_1^{(\mu)}A_1^{(\mu)}+a_2^{(\mu)}A_2^{(\mu)}+\cdots+a_n^{(\mu)}A_n^{(\mu)},}
worin $\mu$ gleichfalls jeden der Indices $1,2\ldots n$ bedeuten kann.

\NFolio{1}{73}Die hierdurch vollständig definirten Grössen $A_\nu^{(\mu)}$ heissen die \Example{168}\emph{Unterdeterminanten} der Determinante $A$. Um ihre Bildungsweise genau kennen zu lernen, betrachten wir zunächst den Complex $a_1^{(1)}A_1^{(1)}$. Man erhält ihn, wenn man in dem Product
\[a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)}\]
den unteren Index $1$ ungeändert lässt und nur die übrigen Indices $2,3\ldots n$ auf alle Arten permutirt und die Summe der entstandenen Glieder mit Rücksicht auf die Zeichenregel bildet, d.\,h. es ist $A_1^{(1)}$ die $(n-1)$reihige Determinante:
\Weq{}{4}{A_1^{(1)}=
\begin{vmatrix}
a_2^{(2)},&a_3^{(2)}&\ldots&a_n^{(2)}\\
a_2^{(3)},&a_3^{(3)}&\ldots&a_n^{(3)}\\
\cdot&\cdot&\cdot&\cdot\\
a_2^{(n)},&a_3^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},}
oder die Determinante, die man aus $A$ erhält, wenn man in dem $A$ darstellenden Quadrat [\Go{\Here-e-1-20-1}{\S.\,20, (1)}] die erste Zeile und die erste Colonne weglässt.

Daraus ergiebt sich leicht die Bedeutung von $A_\nu^{(\mu)}$; man kann, indem man $\nu-1$ Zeilenvertauschungen vornimmt, die $\nu$te Zeile zur ersten machen, und wenn man noch $\mu-1$ Vertauschungen der Colonnen hinzunimmt, die $\mu$te Colonne zur ersten\Sic{1x10}; im Uebrigen bleiben die Reihen in ihrer Aufeinanderfolge ungeändert. Die Determinante selbst hat den Factor $(-1)^{\mu+\nu}$ angenommen und ist dem absoluten Werthe nach ungeändert geblieben (\Go{\Here-s-1-21}{\S.\,21}, IV). In der so umgeänderten Reihenfolge ist aber das Element $a_\nu^{(\mu)}$ an die Stelle des Elementes $a_1^{(1)}$ getreten, und daraus schliesst man auf folgendes Bildungsgesetz:

\emph{Man erhält die Unterdeterminante $A_\nu^{(\mu)}$ dadurch, dass man in dem die Determinante darstellenden Quadrat die beiden Reihen weglässt, die sich in $a_\nu^{(\mu)}$ kreuzen, und den Factor $(-1)^{\nu+\mu}$ hinzufügt.}

So erhält man z.\,B. für die dreireihige Determinante die folgende Darstellung:
\Weq{e-1-22-5}{5}{\begin{aligned}
\begin{vmatrix}
a,&b,&c\\
a',&b',&c'\\
a'',&b'',&c''
\end{vmatrix}
&=a\begin{vmatrix}b',&c'\\b'',&c''\end{vmatrix}
-b\begin{vmatrix}a',&c'\\a''&c''\end{vmatrix}
+c\begin{vmatrix}a',&b'\\a'',&b''\end{vmatrix}\\
&=a(b'c''-c'b'')+b(c'a''-a'c'')+c(a'b''-b'a'').
\end{aligned}}

\NFolio{1}{74}Da der untere Index $\nu$ in $A_\nu^{(\mu)}$ gar nicht vorkommt, so ändert sich $A_\nu^{(\mu)}$ nicht, wenn der untere Index $\nu$ durch einen anderen ersetzt wird. Dann aber verschwindet nach \Go{\Here-s-1-21}{\S.\,21}, VI. die Determinante. Wir erhalten demnach aus \Go{\Here-e-1-22-2}{(2)} die folgende wichtige Relation, in der $\mu,\nu$ irgend zwei \emph{von einander verschiedene} Ziffern $1,2\ldots n$ sein können:
\Weq{e-1-22-6}{6}{0=a_\mu^{(1)}A_\nu^{(1)}+a_\mu^{(2)}A_\nu^{(2)}+\cdots+a_\mu^{(n)}A_\nu^{(n)},}
und ebenso bekommt man aus \Go{\Here-e-1-22-3}{(3)}:
\Weq{e-1-22-7}{7}{0=a_1^{(\mu)}A_1^{(\nu)}+a_2^{(\mu)}A_2^{(\nu)}+\cdots+a_n^{(\mu)}A_n^{(\nu)}.}

Beispielsweise ergiebt sich aus \Go{\Here-e-1-22-5}{(5)}, wenn $a,b,c$ durch $a',b',c'$ ersetzt werden:
\Weq{}{8}{a'(b'c''-c'b'')+b'(c'a''-a'c'')+c'(a'b''-b'a'')=0,}
eine Formel, von deren Richtigkeit man sich durch die einfachste Rechnung überzeugt.

Wenn wir die Relation \Go{\Here-e-1-22-6}{(6)} mit einem beliebigen Factor $\lambda$ multipliciren und zu \Go{\Here-e-1-22-2}{(2)} addiren, so erhalten wir die Formel:
\Weq{}{9}{\begin{aligned}
A={}&(a_\nu^{(1)}+\lambda a_\mu^{(1)})A_\nu^{(1)}
+(a_\nu^{(2)}+\lambda a_\mu^{(2)})A_\nu^{(2)}\\
&+\cdots+(a_\nu^{(n)}+\lambda a_\mu^{(n)})A_\nu^{(n)},
\end{aligned}}
die uns den folgenden Satz ausdrückt:

VII. \emph{Die Determinante ändert ihren Werth nicht, wenn man zu den Elementen einer Zeile, die mit einem beliebigen gemeinschaftlichen Factor multiplicirten entsprechenden Elemente einer anderen Zeile addirt}.

Derselbe Satz gilt auch von den Colonnen. Er wird zur Vereinfachung und numerischen Berechnung von Determinanten oft mit Nutzen verwendet. Wir fügen noch folgende Sätze bei, die sich aus den Darstellungen \Go{\Here-e-1-22-2}{(2)}, \Go{\Here-e-1-22-3}{(3)} sofort ablesen lassen.

VIII. \emph{Wenn alle Elemente einer Zeile oder einer Colonne einen gemeinschaftlichen Factor haben, so kann dieser weggelassen und als Factor vor die Determinante gesetzt werden}.

Denn es ist nach \Go{\Here-e-1-22-2}{(2)}:
\[p a_\nu^{(1)}A_\nu^{(1)}+p a_\nu^{(2)}A_\nu^{(2)}+\cdots+p a_\nu^{(n)}A_\nu^{(n)}=pA.\]

IX. \emph{Wenn in einer Zeile oder in einer Colonne alle Elemente bis auf eines verschwinden, so reducirt}
\NFolio{1}{75}\emph{sich die Determinante auf das Product dieses einen Elementes mit der entsprechenden Unterdeterminante.}

Denn wenn $a_\nu^{(1)},\Br a_\nu^{(2)}\ldots\Br  a_\nu^{(n)}$ mit Ausnahme von $a_\nu^{(\mu)}$ verschwinden, so ist nach \Go{\Here-e-1-22-2}{(2)}:
\[A=a_\nu^{(\mu)}A_\nu^{(\mu)};\]
der Werth von $A$ ist dann von den $a_1^{(\mu)},\Br a_2^{(\mu)}\ldots\Br  a_n^{(\mu)}$ (mit Ausnahme von $a_\nu^{(\mu)}$) ganz unabhängig.

Um von diesen Sätzen eine Anwendung zu machen, wollen wir den Werth der Determinante
\[\Delta=
\begin{vmatrix}
 1,&a,&a^2\\
 1,&b,&b^2\\
 1,&c,&c^2
\end{vmatrix}\]
bestimmen, worin $a,b,c$ beliebige Grössen seien.

Multipliciren wir die zweite Colonne mit $a$ und subtrahiren sie von der dritten, darauf die erste mit $a$ und subtrahiren sie von der zweiten, so folgt nach VII:
\[\Delta=
\begin{vmatrix}
 1,&0,&0\\
 1,&b-a,&b(b-a)\\
 1,&c-a,&c(c-a)
\end{vmatrix},\]
und nach IX:
\[\Delta=
\begin{vmatrix}
b-a,&b(b-a)\\
c-a,&c(c-a)
\end{vmatrix},\]
und endlich nach VIII:
\Weq{}{10}{\Delta=(b-a)(c-a)
\begin{vmatrix}
 1,&b\\
 1,&c
\end{vmatrix}
 =(b-a)(c-a)(c-b).}

Auf die gleiche Weise kann man auch die $n$reihige Determinante
\[\begin{vmatrix}
 1,&a_1,&a_1^2&\ldots&a_1^{n-1}\\
 1,&a_2,&a_2^2&\ldots&a_2^{n-1}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
 1,&a_n,&a_n^2&\ldots&a_n^{n-1}
\end{vmatrix}\]
behandeln und findet ihren Werth gleich
\Weq{e-1-22-11}{11}{\begin{aligned}
 (a_2-a_1)(a_3-a_1)\ldots(a_n-a_1)& \\
 (a_3-a_2)\ldots(a_n-a_2)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_n-a_{n-1})&.
\end{aligned}}

\NFolio{1}{76}Ordnet man die Colonnen in umgekehrter Reihenfolge, so sind dazu, je nachdem $n$ gerade oder ungerade ist,
\[\frac{n}{2}\quad \text{oder}\quad \frac{n-1}{2}\]
Vertauschungen erforderlich, so dass sich die so geordnete Determinante von $\Delta$ durch den Factor
\[(-1)^{\frac{n(n-1)}{2}}\]
unterscheidet. Es kommt auf dasselbe hinaus, wenn man den
$\frac{n(n-1)}{2}$
Factoren des Productes \Go{\Here-e-1-22-11}{(11)} das entgegengesetzte Vorzeichen giebt.

Es besteht also zugleich mit \Go{\Here-e-1-22-11}{(11)} die Gleichung:
\Weq{e-1-22-12}{12}{\begin{vmatrix}
a_1^{n-1},&a_1^{n-2}&\ldots&a_1,&1\\
a_2^{n-1},&a_2^{n-2}&\ldots&a_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_n^{n-1},&a_n^{n-2}&\ldots&a_n,&1
\end{vmatrix}
 =
\begin{aligned}
 (a_1-a_2)(a_1-a_3)\ldots(a_1-a_n)&\\
 (a_2-a_3)\ldots(a_2-a_n)&\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot&\\
 (a_{n-1}-a_n)&.
\end{aligned}}

Wir wollen hier noch eine Bezeichnungsweise der Unterdeterminanten erwähnen, die der Differentialrechnung entnommen ist und oft mit Nutzen verwendet wird, besonders wenn es sich um die Bildung von Derivirten handelt.

Wenn die Grössen $a_i^{(k)}$ als unabhängige Variable betrachtet werden, so ist die Determinante $A$ in Bezug auf jede von ihnen nur vom ersten Grade. Die nach $a_i^{(k)}$ genommene Ableitung oder der Differentialquotient ist also gleich dem Coëfficienten von $a_i^{(k)}$, also:
\[\frac{\partial A}{\partial a_i^{(k)}}=A_i^{(k)}.\]

Wenn demnach z.\,B. die $a_i^{(k)}$ Functionen einer Variablen $t$ sind, so ist auch $A$ eine Function von $t$, und man erhält nach den ersten Regeln der Differentialrechnung die Ableitung von $A$ in Bezug auf $t$ in der Form
\[A'(t)=\sum A_i^{(k)}\frac{\partial a_i^{(k)}}{\partial t},\]
wenn $\frac{\partial a_i^{(k)}}{\partial t}$ die Ableitung von $a_i^{(k)}$ nach $t$ bedeutet.

\NextFolio{1}{77}\WSec{1}{23}{Die Unterdeterminanten im weiteren Sinne.}{Die Unterdeterminanten im weiteren Sinne.}
Wir können nun die Betrachtungen des vorigen Paragraphen in folgender Weise verallgemeinern.

Wie wir vorhin von der Aufgabe ausgegangen sind, alle Glieder in der entwickelten Determinante $A$ aufzusuchen, die den Factor $a_1^{(1)}$ enthalten, so wollen wir jetzt alle die Glieder aufsuchen, die den Factor
\[a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)}\]
enthalten, worin $\nu$ eine beliebige Zahl unter $n$ sein kann.

Diese Glieder erhalten wir aus dem Hauptgliede
\[a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)}a_{\nu+1}^{(\nu+1)}\ldots a_n^{(n)},\]
wenn wir bei der Permutation der unteren Indices $1,2\ldots\nu$ ungeändert lassen und nur $\nu+1,\ldots n$ auf alle Arten permutiren unter Berücksichtigung der Vorzeichenregel.

Demnach ist der Inbegriff der gesuchten Glieder
\Weq{e-1-23-1}{1}{a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)}
\begin{vmatrix}
a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot\\
a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}.}

I. \emph{Die hier als Factor auftretende Determinante von $n-\nu$ Reihen, die wir mit $A_{1,2\ldots\nu}^{1,2\ldots\nu}$ bezeichnen, entsteht aus $A$ durch Weglassen der $\nu$ ersten Zeilen und Colonnen.}

Dieses Resultat wollen wir nun auf folgende Art verallgemeinern:

Wir wählen irgend $\nu$ Elemente
\[a_{\alpha_1}^{(\beta_1)},
        a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}\]
aus, jedoch so, dass nicht zwei Elemente in derselben Zeile oder in derselben Colonne vorkommen, d.\,h. so, dass nicht zweimal derselbe untere oder derselbe obere Index vorkommt, und bezeichnen den Inbegriff der Glieder der Determinante, die das Product dieser Elemente als Factor enthalten, mit
\Weq{e-1-23-2}{2}{\Folio{1}{78}a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}\,         A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

Man kann durch Umstellen von Zeilen und Colonnen, wodurch höchstens das Zeichen der Determinante geändert wird, immer erreichen, dass die Elemente
\Weq{e-1-23-3}{3}{a_{\alpha_1}^{(\beta_1)},
        a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}}
an die Stelle der Elemente.
\[a_1^{(1)},a_2^{(2)}\ldots a_\nu^{(\nu)}\]
gelangen; dann aber lässt sich die Regel I. auf die Bestimmung von $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ anwenden und es ergiebt sich:

II. \emph{Man erhält (vom Vorzeichen abgesehen) $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ als $(n-\nu)$reihige Determinante, wenn man in $A$ alle Zeilen und Colonnen weglässt, die sich in einem der Elemente \Go{\Here-e-1-23-3}{(3)} schneiden, und die übrig bleibenden Zeilen und Colonnen in ihrer Reihenfolge stehen lässt.}

Für die Zeichenbestimmung aber ergiebt sich folgende Vorschrift.

Man ordne die unteren und die oberen Indices $1,2\ldots n$ in der Weise:
\Weq{e-1-23-4}{4}{\alpha_1,\alpha_2\ldots\alpha_\nu,\alpha_{\nu+1}\ldots\alpha_n}
\Weq{e-1-23-5}{5}{\Tight \beta_1,\beta_2\ldots\beta_\nu,\beta_{\nu+1}\ldots\beta_n,}
indem man $\alpha_{\nu+1}\ldots\alpha_n$ und ebenso $\beta_{\nu+1}\ldots\beta_n$ der \emph{Grösse nach auf einander folgend} annimmt.

III. \emph{Die in II. beschriebene $(n-\nu)$-reihige Determinante erhält das positive oder negative Zeichen, je nachdem die beiden Anordnungen \Go{\Here-e-1-23-4}{(4)} und \Go{\Here-e-1-23-5}{(5)} der Ziffern $1,2\ldots n$ beide zu derselben oder zu verschiedenen Arten gehören}.

Denn die Determinante ändert ihr Zeichen durch jede Vertauschung zweier unterer oder zweier oberer Indices. Um den allgemeinen Fall \Go{\Here-e-1-23-2}{(2)} auf den besonderen Fall \Go{\Here-e-1-23-1}{(1)} zurückzuführen, hat man so viele Transpositionen oberer und unterer Indices vorzunehmen, dass die Permutationen \Go{\Here-e-1-23-4}{(4)} und \Go{\Here-e-1-23-5}{(5)} beide in die ursprüngliche Anordnung $1,2,3\ldots n$ übergehen, und ebenso viele Zeichenwechsel haben stattgefunden.

\NFolio{1}{79}Die so definirten Grössen
\[A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}\]
heissen \emph{die $\nu$ten Unterdeterminanten oder Unterdeterminanten $\nu$ter Ordnung}. Sie sind dargestellt durch $(n-\nu)$reihige Determinanten.

Aus III. folgt in Bezug auf diese Unterdeterminanten der Satz:

IV. \emph{Die Unterdeterminante $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ ändert nur ihr Vorzeichen, wenn zwei ihrer unteren oder zwei ihrer oberen Indices vertauscht werden, oder allgemeiner: sie bleibt dem absoluten Werthe nach ungeändert, wenn die Anordnung der Indices $\alpha_1,\alpha_2\ldots\alpha_\nu$ durch irgend eine andere Anordnung ersetzt wird und ändert das Zeichen oder nicht, je nachdem diese Permutation zur zweiten oder zur ersten Art gehört}.

Bezeichnen wir aber mit $\alpha_1',\Br \alpha_2'\ldots\Br \alpha_\nu'$ irgend eine Anordnung der $\alpha_1,\alpha_2\ldots\alpha_\nu$, so enthält die Determinante $A$ auch den Complex der Glieder
\[\pm a_{\alpha_1'}^{(\beta_1)}a_{\alpha_2'}^{(\beta_2)}\ldots
        a_{\alpha_\nu'}^{(\beta_\nu)}         A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu},\]
und wenn wir also alle diese Glieder sammeln, so erhalten wir den Complex:
\Weq{e-1-23-6}{6}{A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}         \;\sum\pm a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}.}

Die hier auftretende $\nu$-reihige Determinante
\[\sum\pm a_{\alpha_1}^{(\beta_1)},a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}=
\begin{vmatrix}
a_{\alpha_1}^{(\beta_1)},&a_{\alpha_2}^{(\beta_1)}&\ldots&a_{\alpha_\nu}^{(\beta_1)}\\
a_{\alpha_1}^{(\beta_2)},&a_{\alpha_2}^{(\beta_2)}&\ldots&a_{\alpha_\nu}^{(\beta_2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_{\alpha_1}^{(\beta_\nu)},&a_{\alpha_2}^{(\beta_\nu)}&\ldots&a_{\alpha_\nu}^{(\beta_\nu)}
\end{vmatrix}
\Sic{1x11}\]
wollen wir die zu $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ \emph{complementäre Unterdeterminante} nennen und mit $B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ bezeichnen. Sie enthält genau die Zeilen und Colonnen, die in $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ fehlen und
\NFolio{1}{80}stimmt, abgesehen vom Vorzeichen, mit der Unterdeterminante $(n-\nu)$ter Ordnung
\[A_{\alpha_{\nu+1}\ldots\alpha_n}^{\beta_{\nu+1}\ldots\beta_n}\]
überein. Der Complex der Glieder \Go{\Here-e-1-23-6}{(6)} wird also bezeichnet mit
\Weq{e-1-23-7}{7}{A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}         B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

Wählen wir nun für $\alpha_1,\alpha_2\ldots\alpha_\nu$ jede Combination von $\nu$ der Ziffern $1,2\ldots n$, deren Anzahl (nach \Go{\Here-s-1-7}{\S.\,7}) $B_\nu^{(n)}$ ist, so erhalten wir, indem wir $\beta_1,\beta_2\ldots\beta_\nu$ festhalten, ebenso viele Complexe der Form \Go{\Here-e-1-23-7}{(7)}, und jedes Glied der Determinante $A$ kommt in einem und nur in einem dieser Complexe vor.

V. \emph{Demnach erhalten wir, wenn wir alle Ausdrücke \Go{\Here-e-1-23-7}{(7)} summiren, die Determinante $A$:}
\Weq{}{8}{A=\sum\limits^{\alpha}
        A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}
        B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

Selbstverständlich kann man auch die Combination der $\alpha$ festhalten und in Bezug auf die $\beta$ summiren.

Dies ist der \emph{Satz von Laplace}.

Noch eine andere Darstellung der Determinante $A$ durch die ersten und zweiten Unterdeterminanten erhält man auf folgende Weise.

Man wähle in $A$ irgend zwei Reihen aus, die sich in einem Element, etwa in $a_\nu^{(\mu)}$, schneiden. In jedem Gliede von $A$ kommt \emph{ein} Element mit dem unteren Index $\nu$ und \emph{ein} Element mit dem oberen Index $\mu$ vor. Wir haben also zunächst in $A$ den Complex $a_\nu^{(\mu)}A_\nu^{(\mu)}$ und ferner die verschiedenen Complexe $a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{i,\mu}$, worin $i$ jeden von $\mu$ verschiedenen und $k$ jeden von $\nu$ verschiedenen Index bedeuten kann.

VI. \emph{Wir können daher setzen:}
\Weq{}{9}{A=a_\nu^{(\mu)}A_\nu^{(\mu)}+
        \sum\limits^{i,k} a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{i,\mu},}
oder nach IV.
\Weq{e-1-23-10}{10}{A=a_\nu^{(\mu)}A_\nu^{(\mu)}-
        \sum\limits^{i,k} a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{\mu,i}.}

Wir bemerken zu diesem Satze noch, dass $A_{\nu,k}^{\mu,i}$ die dem Elemente $a_k^{(i)}$ entsprechende \emph{erste Unterdeterminante} der $(n-1)$reihigen Determinante $A_\nu^{(\mu)}$ ist; denn $A_{\nu,k}^{\mu,i}$ ist der Coëfficient
\NFolio{1}{81}von $a_\nu^{(\mu)}a_k^{(i)}$ in der Entwickelung von $A$ und $A_\nu^{(\mu)}$ der Coëfficient von $a_\nu^{(\mu)}$, folglich $A_{\nu,k}^{\mu,i}$ der Coëfficient von $a_k^{(i)}$ in der Determinante $A_\nu^{(\mu)}$.

Man kann nach diesem Satze die sogenannte geränderte Determinante
\Weq{}{11}{U=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)},&u_1\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)},&u_2\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)},&u_n\\
v_1,&v_2&\ldots&v_n,&q
\end{vmatrix}}
nach den Elementen der letzten Zeile und Colonne entwickeln und erhält:
\Weq{e-1-23-12}{12}{U=qA-\sum\limits^{i}\sum\limits^{k} u_i v_k A_k^{(i)}.}

Man erhält diese Gleichung aus \Go{\Here-e-1-23-10}{(10)}, wenn man $n$ in $n+1$ verwandelt, und die Elemente der letzten Zeile und Colonne durch eine andere Bezeichnung auszeichnet.

Auch bei den höheren Unterdeterminanten ist bisweilen die Bezeichnung durch Differentialquotienten zweckmässig, so dass z.\,B.
\Weq{}{13}{A_{\nu,k}^{i,\mu}=
        \frac{\partial^2 A}{\partial a_\nu^{(i)}\,\partial a_k^{(\mu)}}}
gesetzt wird.

\WSec{1}{24}{Lineare homogene Gleichungen.}{Lineare homogene Gleichungen.}
Die hauptsächlichste Anwendung der Determinanten, der die ganze Theorie ihren Ursprung verdankt, ist die Auflösung linearer Gleichungen.

Wir wollen hier die Aufgabe gleich in allgemeinster Weise in Angriff nehmen, da die specielle Form kaum eine Vereinfachung ist und sich nachher leicht aus dem allgemeinen Resultate ableiten lässt.

Wir betrachten ein System von $m$ Gleichungen ersten Grades, in denen $n$ Unbekannte $x_1,x_2\ldots x_n$ \emph{homogen} vorkommen:
\Weq{e-1-24-1}{1}{\Folio{1}{82}\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(m)}x_1+a_2^{(m)}x_2+\cdots+a_n^{(m)}x_n&=0,
\end{aligned}}
worin die Coëfficienten $a_i^{(k)}$ als gegebene Grössen betrachtet werden. Ueber die Zahlen $m,n$ wollen wir vorläufig noch gar keine Voraussetzung machen, sondern uns allgemein die Aufgabe stellen, \emph{alle} Werthsysteme der $x_1,x_2\ldots x_n$ zu ermitteln, die den Gleichungen \Go{\Here-e-1-24-1}{(1)} genügen.

Eine Lösung der Gleichungen \Go{\Here-e-1-24-1}{(1)} können wir sofort angeben: sie sind nämlich, was auch die Coëfficienten $a_i^{(k)}$ sein mögen, erfüllt, wenn
\Weq{e-1-24-2}{2}{x_1=0,\ x_2=0,\ldots x_n=0.}

Einen anderen extremen Fall können wir noch erwähnen; wenn nämlich die Coëfficienten $a_i^{(k)}$ sämmtlich den Werth Null haben, dann sind die Gleichungen \Go{\Here-e-1-24-1}{(1)} für \emph{beliebige Werthe} von $x_1,x_2\ldots x_n$ befriedigt.

Der allgemeinen Beantwortung der Frage schicken wir folgende Bemerkungen voraus.

Wir schreiben das System der Coëfficienten von \Go{\Here-e-1-24-1}{(1)} in Form eines Rechtecks
\Weq{e-1-24-3}{3}{\begin{array}{cccc}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(m)},&a_2^{(m)}&\ldots&a_n^{(m)}.
\end{array}}

Ein solches Schema, das für sich noch keine numerische Bedeutung hat, heisst eine \emph{Matrix}, insofern es als Quelle einer grösseren Anzahl von Determinanten betrachtet wird.

\emph{Die der Matrix entstammenden Determinanten erhält man, wenn man beliebige Zeilen und Colonnen weglässt, in beliebiger, nur insoweit bestimmter Anzahl, dass die übrig bleibenden Elemente ein Quadrat bilden, und dieses Quadrat als Determinante auffasst.}

So erhält man aus der Matrix einreihige, zweireihige u.\,s.\,f. Determinanten. Die höchsten Determinanten sind $n$- oder $m$-reihig, je nachdem $n$ oder $m$ die kleinere Zahl ist (oder $n$-reihig, wenn $n=m$ ist).

\NFolio{1}{83}Wir machen nun die Annahme, dass unter den $\nu$-reihigen Determinanten der Matrix \emph{wenigstens eine} von Null verschieden sei, während die $(\nu+1)$reihigen und folglich auch die höheren Determinanten, falls solche vorhanden sind, alle verschwinden sollen. $\nu$ kann jede Zahl sein, die nicht grösser als die kleinere der beiden Zahlen $n$ oder $m$ ist (oder falls $n=m$ ist, diesen gemeinschaftlichen Werth nicht übertrifft).

Eine solche Zahl $\nu$ wird sich immer finden lassen, wenn wir den schon erledigten, ganz interesselosen Fall ausschliessen, dass alle Coëfficienten $a_i^{(k)}$ verschwinden.

Wir können, ohne die Allgemeinheit zu beschränken, zur Vereinfachung der Bezeichnung annehmen, die nicht verschwindende $\nu$-reihige Determinante sei
\Weq{e-1-24-4}{4}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix}.}
Denn offenbar steht es uns frei, das Gleichungssystem \Go{\Here-e-1-24-1}{(1)} in beliebiger Weise anzuordnen, und ferner können wir die Bezeichnung der Unbekannten $x$ so wählen, dass irgend $\nu$ von ihnen die $\nu$ ersten sind.

Die Unterdeterminanten von $A$ bezeichnen wir wie früher mit $A_i^{(k)}$, worin $i,k$ von $1$ bis $\nu$ gehen.

I. \emph{Wenn nun zunächst $\nu=n$ ist, was voraussetzt, dass $m$ nicht kleiner als $n$ ist, so haben die Gleichungen \Go{\Here-e-1-24-1}{(1)} keine andere Lösung, als die in den Gleichungen \Go{\Here-e-1-24-2}{(2)} enthaltene.}

Denn greifen wir die $n$ ersten der Gleichungen \Go{\Here-e-1-24-1}{(1)} heraus:
\Weq{}{5}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n)}x_1+a_2^{(n)}x_2+\cdots+a_n^{(n)}x_n&=0,
\end{aligned}}
multipliciren diese der Reihe nach mit $A_\mu^{(1)},\Br A_\mu^{(2)}\ldots\Br  A_\mu^{(n)}$, worin $\mu$ jeder der Indices $1,2\ldots n$ sein kann, und addiren sie, so folgt, weil nach \Go{\Here-e-1-22-2}{\S.\,22 (2)} und \Go{\Here-e-1-22-6}{(6)}
\[\sum\limits_{1,\,\nu}^{i} A_\mu^{(i)} a_\lambda^{(i)}=0 \quad\text{oder}\quad =A\]
\NFolio{1}{84}ist, je nachdem $\lambda$ von $\mu$ verschieden ist oder nicht,
\[A x_\mu=0,\]
und da nach unserer Voraussetzung $A$ von Null verschieden ist,
\[x_\mu=0.\]

Wir heben den am meisten angewendeten besonderen Fall $m=n$ hervor und geben dem Satze für diesen Fall den folgenden Ausdruck:

II. \emph{Wenn ein System von $n$ linearen homogenen Gleichungen mit $n$ Unbekannten eine von Null verschiedene Determinante hat, so haben sämmtliche Unbekannte den Werth Null}, oder:

\emph{Wenn ein System von $n$ linearen Gleichungen mit ebenso vielen homogen vorkommenden Unbekannten eine Lösung hat, bei der nicht alle Unbekannten verschwinden, so verschwindet die Determinante des Systems.}

Unter der \emph{Determinante eines Systems von $n$ linearen homogenen Gleichungen} mit $n$ Unbekannten ist hier die Determinante aus den $n^2$ Coëfficienten dieser Gleichungen verstanden.

Wir betrachten ferner den Fall, dass $\nu$ kleiner als $n$ ist. Da $m$ gleich oder grösser als $\nu$ sein muss, so wählen wir die $\nu$ ersten Gleichungen des Systems \Go{\Here-e-1-24-1}{(1)}, und schreiben sie so:
\Weq{e-1-24-6}{6}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_\nu^{(1)}x_\nu&=-a_{\nu+1}^{(1)}x_{\nu+1}-\cdots-a_n^{(1)}x_n \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_\nu^{(2)}x_\nu&=-a_{\nu+1}^{(2)}x_{\nu+1}-\cdots-a_n^{(2)}x_n \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
a_1^{(\nu)}x_1+a_2^{(\nu)}x_2+\cdots+a_\nu^{(\nu)}x_\nu&=-a_{\nu+1}^{(\nu)}x_{\nu+1}-\cdots-a_n^{(\nu)}x_n.
\end{aligned}}

Wir bezeichnen wieder mit $\mu$ einen der Indices $1,2\ldots\nu$, multipliciren die Gleichungen \Go{\Here-e-1-24-6}{(6)} der Reihe nach mit $A_\mu^{(1)},\Br A_\mu^{(2)}\ldots\Br  A_\mu^{(\nu)}$ und addiren sie. Daraus folgt, wie vorhin, mit Benutzung von \Go{\Here-e-1-22-2}{\S.\,22, (2)}, \Go{\Here-e-1-22-6}{(6)}:
\Weq{e-1-24-7}{7}{A x_\mu=-C_{\nu+1,\mu}x_{\nu+1}-\cdots-C_{n,\mu}x_n,}
wenn zur Abkürzung gesetzt ist:
\Weq{}{8}{C_{\lambda,\mu}=\sum\limits_{1,\,\nu}^{i}a_\lambda^{(i)}A_\mu^{(i)},
\qquad \lambda=\nu+1,\nu+2,\ldots n.}

Nach \Go{\Here-e-1-22-2}{\S.\,22, (2)} ist $C_{\lambda,\mu}$ die Determinante, die aus der durch \Go{\Here-e-1-24-4}{(4)} definirten Determinante dadurch hervorgeht, dass man die
\NFolio{1}{85}Elemente der $\mu$ten Colonne $a_\mu^{(1)},\Br a_\mu^{(2)}\ldots\Br  a_\mu^{(\nu)}$ durch $a_\lambda^{(1)},\Br a_\lambda^{(2)}\ldots\Br  a_\lambda^{(\nu)}$ ersetzt.

Durch \Go{\Here-e-1-24-7}{(7)} sind nun, da $A$ von Null verschieden ist, die $x_1,x_2\ldots x_\nu$ linear ausgedrückt durch $x_{\nu+1},\ldots x_n$ und durch die bekannten Grössen.

Es ist nun noch zu zeigen

III. \emph{dass durch die Ausdrücke \Go{\Here-e-1-24-7}{(7)} die Gleichungen \Go{\Here-e-1-24-1}{(1)} befriedigt sind, welche Werthe auch $x_{\nu+1},\ldots x_n$ haben mögen, dass also $n-\nu$ von den Unbekannten willkürlich bleiben, von denen die übrigen $\nu$ nach \Go{\Here-e-1-24-7}{(7)} abhängig sind}.

Um die Wahrheit dieses Satzes einzusehen, haben wir nur die Ausdrücke \Go{\Here-e-1-24-7}{(7)} in die Gleichungen \Go{\Here-e-1-24-1}{(1)} einzusetzen. Man vereinfacht die Rechnung sehr durch Anwendung eines Summenzeichens $\sum$, bei dem wir, wie schon oben, die Summationsbuchstaben oben, die Grenzen unten anhängen. Zunächst können wir dann die Gleichungen \Go{\Here-e-1-24-7}{(7)} so schreiben:
\Weq{e-1-24-9}{9}{Ax_\mu=-\sum\limits_{\nu+1,\,n}^{h}\sum\limits_{1,\,\nu}^{i}a_h^{(i)}A_\mu^{(i)}x_h,
\qquad \mu=1,2\ldots\nu.}

Wir multipliciren, wenn $k$ irgend eine der Ziffern $1,2\ldots m$ bedeutet, mit $a_\mu^{(k)}$ und summiren in Bezug auf $\mu$:
\Weq{}{10}{A\sum\limits_{1,\,\nu}^{\mu}a_\mu^{(k)}x_\mu
 =-\sum\limits_{\nu+1,\,n}^{h}x_h\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}
a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)},
\qquad k=1,2\ldots m.}
Dazu addiren wir beiderseits die Summe
\[A\sum\limits_{\nu+1,\,n}^{h}a_h^{(k)}x_h\]
und erhalten
\Weq{e-1-24-11}{11}{A\sum\limits_{1,\,n}^{\mu}a_\mu^{(k)}x_\mu
 =\sum\limits_{\nu+1,\,n}^{h}x_h\left(Aa_h^{(k)}-
\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)}\right).}

Der Factor von $x_h$ in der Summe auf der rechten Seite ist nach \Go{\Here-e-1-23-12}{\S.\,23, (12)} die Determinante
\Weq{e-1-24-12}{12}{\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)},&a_h^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)},&a_h^{(2)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)},&a_h^{(\nu)}\\
a_1^{(k)},&a_2^{(k)}&\ldots&a_\nu^{(k)},&a_h^{(k)}
\end{vmatrix}}
und verschwindet daher, wenn $k\leqq\nu$ ist, nach \Go{\Here-s-1-21}{\S.\,21}, V., weil
\NFolio{1}{86}zwei Zeilen übereinstimmen, wenn aber $k>\nu$ ist, nach der Voraussetzung, weil dann \Go{\Here-e-1-24-12}{(12)} eine $\nu+1$reihige Determinante der Matrix \Go{\Here-e-1-24-3}{(3)} ist. Wir bekommen also aus \Go{\Here-e-1-24-11}{(11)}, da $A$ von Null verschieden ist,
\Weq{}{13}{\sum\limits_{1,\,n}^{\mu}a_\mu^{(k)}x_\mu=0,\qquad k=1,2\ldots m,}
d.\,h. das System der Gleichungen \Go{\Here-e-1-24-1}{(1)} ist durch \Go{\Here-e-1-24-7}{(7)} befriedigt.

Wir wollen von dem so bewiesenen Satze noch den besonderen Fall hervorheben, dass $m=n-1$ und $\nu=n-1$ ist. In diesem Falle bleibt nur \emph{eine} der Unbekannten beliebig und die \emph{Verhältnisse} der Unbekannten sind völlig bestimmt. Wir können diesem Resultate folgenden Ausdruck geben:

Bezeichnen wir die $(n-1)$reihigen Determinanten der Matrix
\Weq{}{14}{\begin{array}{cccc}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n-1)},&a_2^{(n-1)}&\ldots&a_n^{(n-1)},
\end{array}}
mit abwechselndem Vorzeichen genommen durch
\[A_1,A_2\ldots A_n\]
und nehmen an, dass wenigstens eine von diesen Grössen von Null verschieden sei, so ist die Lösung des Systems:
\Weq{}{15}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n-1)}x_1+a_2^{(n-1)}x_2+\cdots+a_n^{(n-1)}x_n&=0,
\end{aligned}}
gegeben durch die Verhältnisse
\Weq{}{16}{x_1:x_2:\cdots:x_n=A_1:A_2:\cdots:A_n.}
So erhalten wir für $n=3$ die Lösung des in der Geometrie oft vorkommenden Gleichungssystems
\Weq{}{17}{\begin{aligned}
ax+by+cz&=0 \\
a'x+b'y+c'z&=0
\end{aligned}}
in der Form
\Weq{}{18}{x:y:z=bc'-cb':ca'-ac':ab'-ba'.}

\NextFolio{1}{87}\WSec{1}{25}{Elimination aus linearen Gleichungen.}{Elimination aus linearen Gleichungen.}
Es kommt bisweilen vor, dass es sich bei einem gegebenen System linearer Gleichungen nicht sowohl um die wirkliche Ermittelung der Unbekannten handelt, als um die Beurtheilung der Möglichkeit ihrer Lösung, also um die Aufstellung der Bedingungsgleichungen, die zwischen den \emph{Coëfficienten} bestehen müssen, wenn Lösungen oder Lösungen von bestimmter Art überhaupt vorhanden sein sollen. Die Aufstellung dieser Bedingungsgleichungen heisst \emph{Elimination}. Implicite ist die Lösung dieser Aufgabe schon im Vorhergehenden enthalten; wir wollen aber noch ausdrücklich auf einige hierher gehörige Fragen zurückkommen.

Wir betrachten, wie im vorigen Paragraphen, ein System von $m$ linearen Gleichungen mit $n$ \emph{homogen} vorkommenden Unbekannten, und fragen: wann hat dies System eine Lösung, bei der nicht alle Unbekannten verschwinden? Wir haben schon gesehen, dass dies immer der Fall ist, wenn $n>m$ ist.

Ist aber $n\leqq m$, so ist die \emph{nothwendige} und \emph{hinreichende} Bedingung für eine solche Lösung die, dass alle $n$-reihigen Determinanten der Matrix verschwinden. Denn wenn eine von diesen nicht verschwindet, so sind nach \Go{\Here-s-1-24}{\S.\,24}, II. die Werthe der Unbekannten nothwendig Null, während, wenn sie alle verschwinden, eine Zahl $\nu<n$ gefunden werden kann, so dass alle $(\nu+1)$reihigen Determinanten der Matrix Null sind, während von den $\nu$-reihigen wenigstens eine nicht verschwindet, so dass also nach \Go{\Here-s-1-24}{\S.\,24}, III eine Lösung von der verlangten Art vorhanden ist.

Nun lassen sich, wenn $n\leqq m$ ist, aus der Matrix \Go{\Here-e-1-24-3}{\S.\,24, (3)}
\[\frac{m(m-1)\ldots(m-n+1)}{1\cdot2\ldots n}\]
$n$reihige Determinanten bilden, und so gross wäre also die Anzahl der Bedingungen. Ist $n=m$, so ist diese Zahl $=1$ und wir erhalten den Fall \Go{\Here-s-1-24}{\S.\,24}, II. und wie zu erwarten war, \emph{eine} Bedingung. Im Allgemeinen ist aber diese Anzahl der Bedingungen, obwohl sie alle erfüllt sein müssen, grösser als nöthig ist, weil einige von ihnen nothwendige Folgen der übrigen sind.

\NFolio{1}{88}Um ein System von nothwendigen, hinreichenden und von einander unabhängigen Bedingungen zu erhalten, fassen wir die Fragestellung etwas präciser und fragen nach den Bedingungen:

\emph{dass aus einem System von $m$ linearen, homogenen Gleichungen mit $n$ Unbekannten $\nu$ von den Unbekannten durch $n-\nu$ willkürlich bleibende vollkommen bestimmt werden können.}

Auch diese Frage ist in \Go{\Here-s-1-24}{\S.\,24} eigentlich schon beantwortet. Es muss unter den $\nu$-reihigen Determinanten eine von Null verschieden sein, während die $(\nu+1)$reihigen alle verschwinden. Es genügt aber schon, wenn es von einer kleineren Anzahl der $(\nu+1)$reihigen Determinanten feststeht, dass sie verschwinden.

Nehmen wir an, die Unbekannten $x_{\nu+1},x_{\nu+2}\ldots x_n$ sollen willkürlich bleiben, $x_1,x_2\ldots x_\nu$ durch sie bestimmt sein, und nehmen die Determinante:
\Weq{}{1}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix}}
als von Null verschieden an.

Wir berechnen die Unbekannten $x_1,x_2\ldots x_\nu$ nach \Go{\Here-e-1-24-9}{\S.\,24, (9)} und bilden die Summen \Go{\Here-e-1-24-11}{(11)}, deren Verschwinden besagt, dass das gegebene Gleichungssystem wirklich befriedigt ist. Die Bedingungen dafür werden also:
\Weq{e-1-25-2}{2}{\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)},&a_h^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)},&a_h^{(2)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)},&a_h^{(\nu)}\\
a_1^{(k)},&a_2^{(k)}&\ldots&a_\nu^{(k)},&a_h^{(k)}
\end{vmatrix}=0,}
oder anders geschrieben:
\Weq{e-1-25-3}{3}{Aa_h^{(k)}-\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}
a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)}=0,}
und diese Bedingungen genügen auch. Die Gleichung \Go{\Here-e-1-25-2}{(2)} oder \Go{\Here-e-1-25-3}{(3)} ist aber identisch befriedigt, wenn $h=1,2\ldots\nu$ oder $k=1,2\ldots\nu$ ist, und giebt also für diese Werthe keine Bedingung für die Coëfficienten. Solche Bedingungen ergeben sich nur für
\Weq{e-1-25-4}{4}{\Folio{1}{89}\begin{aligned}
h&=\nu+1,\quad \nu+2\ldots n \\
k&=\nu+1,\quad \nu+2\ldots m,
\end{aligned}}
also
\Weq{}{5}{(n-\nu)(m-\nu),}
der Zahl nach.

Diese Bedingungen sind aber wirklich von einander unabhängig, d.\,h. es folgt keine aus den übrigen; denn die linken Seiten von \Go{\Here-e-1-25-3}{(3)} können durch geeignete Annahmen über die Coëfficienten $a$ für jede Indexcombination aus der Reihe \Go{\Here-e-1-25-4}{(4)} einen ganz beliebigen Werth erhalten, wie man erkennt, wenn man sämmtliche $a_h^{(i)},a_\mu^{(k)}$ mit Ausnahme von $a_h^{(k)}$ gleich Null setzt.

\WSec{1}{26}{Unhomogene lineare Gleichungen.}{Unhomogene lineare Gleichungen.}
Wir haben die Aufgabe der Auflösung linearer Gleichungen in den bisherigen Betrachtungen dadurch nicht unwesentlich vereinfacht und auf allgemeinere Gesetze zurückgeführt, dass wir die Gleichungen in Bezug auf die Unbekannten homogen vorausgesetzt haben. In den Anwendungen kommen aber häufig die Unbekannten nicht homogen vor, und wenn auch principiell der eine Fall von dem anderen nicht wesentlich verschieden ist, so wollen wir doch den Fall der nicht homogenen Gleichungen noch besonders betrachten. Wir können ihn aus dem Fall der homogenen Gleichungen dadurch ableiten, dass wir die Forderung hinzufügen, \emph{eine bestimmte} der Unbekannten soll den Werth $1$ haben. Wenn diese Unbekannte unter denen vorkommt, die das Problem willkürlich lässt, so entspringt daraus gar keine Schwierigkeit, weil wir sie ja nur $=1$ zu setzen brauchen. Gehört sie aber zu denen, die durch die übrigen bestimmt sind, so müssen noch gewisse Bedingungen erfüllt sein, die besagen, dass der Werth $1$ für diese Unbekannte zulässig ist.

Wir wollen hier die Frage selbständig und in etwas geänderter Bezeichnung behandeln, beschränken uns aber der Einfachheit halber auf den wichtigsten Fall, wo die Anzahl der Unbekannten mit der Anzahl der Gleichungen übereinstimmt.

Es sei folgendes System von Gleichungen in Bezug auf die Unbekannten $x_1,x_2\ldots x_n$ aufzulösen:
\Weq{e-1-26-1}{1}{\Folio{1}{90}\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=y_1 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=y_2 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n)}x_1+a_2^{(n)}x_2+\cdots+a_n^{(n)}x_n&=y_n,
\end{aligned}}
worin die Coëfficienten $a_i^{(k)}$ und die unabhängigen Glieder $y_1,y_2\ldots y_n$ als gegeben betrachtet werden. Wir bezeichnen mit
\Weq{}{2}{A=\sum\pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)}}
die \emph{Determinante des Systems} und wie früher mit $A_i^{(k)}$ die ersten Unterdeterminanten von $A$. Ist $k$ einer der Indices $1,2\ldots n$ und multipliciren wir die Gleichungen \Go{\Here-e-1-26-1}{(1)} der Reihe nach mit $A_k^{(1)},A_k^{(2)}\ldots A_k^{(n)}$ und addiren sie dann, so erhalten wir
\Weq{}{3}{x_1\sum\limits^{i}a_1^{(i)}A_k^{(i)}+
x_2\sum\limits^{i}a_2^{(i)}A_k^{(i)}+\cdots+x_n\sum\limits^{i}a_n^{(i)}A_k^{(i)}
 =\sum\limits^{i}y_iA_k^{(i)}.}

Nach \Go{\Here-e-1-22-2}{\S.\,22, (2)} und \Go{\Here-e-1-22-6}{(6)} verschwinden hier die Coëfficienten der $x_1,x_2\ldots x_n$ mit Ausnahme des einen Coëfficienten von $x_k$, der den Werth $A$ erhält, und sonach ergiebt sich:
\Weq{e-1-26-4}{4}{A x_k=\sum\limits^{i}y_iA_k^{(i)},}
\emph{und für den Fall, dass $A$ von Null verschieden ist, können hieraus die Werthe der Unbekannten eindeutig so berechnet werden, dass dadurch die Gleichungen \Go{\Here-e-1-26-1}{(1)} wirklich befriedigt sind} [\Go{\Here-e-1-23-3}{\S.\,23, (3)}, \Go{\Here-e-1-23-7}{(7)}].

Setzen wir $A_k^{(i)}=A\alpha_k^{(i)}$, so können wir die Lösung in der Form schreiben:
\Weq{e-1-26-5}{5}{\begin{aligned}
x_1&=\alpha_1^{(1)}y_1+\alpha_1^{(2)}y_2+\cdots+\alpha_1^{(n)}y_n \\
x_2&=\alpha_2^{(1)}y_1+\alpha_2^{(2)}y_2+\cdots+\alpha_2^{(n)}y_n \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
x_n&=\alpha_n^{(1)}y_1+\alpha_n^{(2)}y_2+\cdots+\alpha_n^{(n)}y_n,
\end{aligned}}
deren Analogie mit dem System \Go{\Here-e-1-26-1}{(1)} in die Augen fällt.

Wenn aber $A=0$ ist, so lehren die Gleichungen \Go{\Here-e-1-26-4}{(4)} nichts über die Werthe der $x$, sondern sie geben nur ein System von Bedingungen an, denen die $y$ sicher genügen müssen, wenn die Gleichungen \Go{\Here-e-1-26-1}{(1)} überhaupt lösbar sein sollen. Um zu einem allgemein gültigen Resultat zu kommen, verfahren wir ganz ähnlich wie bei den homogenen Gleichungen. Wir nehmen an, dass ausser der Determinante $A$ auch noch alle Unterdeterminanten bis zu einer gewissen Ordnung Null sind. Wir bezeichnen eine nicht verschwindende $\nu$-reihige Unterdeterminante mit
\Weq{}{6}{\Folio{1}{91}B=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix},}
ihre Unterdeterminanten mit $B_k^{(h)}$, worin $h,k$ nur die Werthe von $1$ bis $\nu$ durchlaufen, und setzen nun voraus, \emph{alle $(\nu+1)$reihigen Unterdeterminanten von $A$ verschwinden}.

Wenn wir die ersten $\nu$ Gleichungen des Systems \Go{\Here-e-1-26-1}{(1)} mit $B_k^{(1)},\Br B_k^{(2)}\ldots\Br  B_k^{(\nu)}$ multipliciren und addiren, so folgt [\Go{\Here-e-1-22-2}{\S.\,22, (2)}, \Go{\Here-e-1-22-6}{(6)}]:
\Weq{e-1-26-7}{7}{Bx_k=\sum\limits_{1,\,\nu}^{i}B_k^{(i)}y_i-
\sum\limits_{\nu+1,\,n}^{s}x_s\sum\limits_{1,\,\nu}^{i}B_k^{(i)}a_s^{(i)}.}

Hierdurch sind $\nu$ der Unbekannten $x$ durch die übrigen bestimmt, und wir setzen, um zu sehen, inwieweit hierdurch die Gleichungen \Go{\Here-e-1-26-1}{(1)} befriedigt sind, die Ausdrücke in \Go{\Here-e-1-26-1}{(1)} ein. Wir multipliciren hierzu \Go{\Here-e-1-26-7}{(7)} mit $a_k^{(\lambda)}$, wo $\lambda$ die Werthe $1,2\ldots n$ durchläuft, und summiren in Bezug auf $k$. So folgt:
\Weq{}{8}{B\sum\limits_{1,\,\nu}^{k}a_k^{(\lambda)}x_k
 =\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i
 -\sum\limits_{\nu+1,\,n}^{s}x_s\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_s^{(i)}a_k^{(\lambda)},}
und wenn wir beiderseits
\[B\sum\limits_{\nu+1,\,n}^{k}a_k^{(\lambda)}x_k\]
addiren:
\Weq{}{9}{B\sum\limits_{1,\,n}^{k}a_k^{(\lambda)}x_k
 =\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i
 +\sum\limits_{\nu+1,\,n}^{s}x_s\left(Ba_s^{(\lambda)}-
\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_s^{(i)}a_k^{(\lambda)}\right).}

Nun ist nach \Go{\Here-e-1-23-12}{\S.\,23, (12)} der Coëfficient von $x_s$ auf der rechten Seite eine $(\nu+1)$reihige Unterdeterminante von $A$ und also nach der Voraussetzung gleich Null. Nach \Go{\Here-e-1-26-1}{(1)} soll
\[\sum\limits_{1,\,n}^{k}a_k^{(\lambda)}x_k=y_\lambda\]
sein, und folglich genügen die Ausdrücke \Go{\Here-e-1-26-7}{(7)} dann und nur dann den Gleichungen \Go{\Here-e-1-26-1}{(1)}, wenn
\Weq{e-1-26-10}{10}{By_\lambda=\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i}
ist. Diese Gleichung ist, wenn $\lambda\leqq\nu$ ist, wegen \Go{\Here-e-1-22-2}{\S.\,22, (2)}, \Go{\Here-e-1-22-6}{(6)} immer befriedigt. Ist aber $\lambda=\nu+1,\nu+2\ldots n$, so sind $n-\nu$ Bedingungen für die $y$ in \Go{\Here-e-1-26-10}{(10)} enthalten, die, da jede
\NFolio{1}{92}Bedingung eine neue der Grössen $y$ enthält, von einander unabhängig sind. \emph{Ist eine dieser Bedingungen nicht erfüllt, so hat das gegebene Gleichungssystem keine Lösung.}

Wenn wir in dem Gleichungssystem \Go{\Here-e-1-26-1}{(1)} die $x$ nicht als Unbekannte, sondern als Veränderliche betrachten, so werden auch die $y$ veränderliche Grössen sein. Bei dieser Auffassung nennen wir das System \Go{\Here-e-1-26-1}{(1)} eine \emph{lineare Substitution}, insofern dadurch der Uebergang von einem System von Variablen zum anderen vermittelt wird. Nur wenn die Determinante $A$, die wir jetzt die \emph{Substitutions-Determinante} nennen, von Null verschieden ist, werden die $y$ als unabhängige Variable angesehen werden können. Ist dies der Fall, so ergiebt das System \Go{\Here-e-1-26-5}{(5)} die Darstellung der Variablen $x$ durch die $y$ oder die zu \Go{\Here-e-1-26-1}{(1)} \emph{inverse Substitution}.

\WSec{1}{27}{Multiplication von Determinanten.}{Multiplication von Determinanten.}
Der Satz, den wir jetzt noch beweisen wollen, lehrt, wie man das Product zweier Determinanten von gleich viel Reihen durch eine einzige Determinante von ebenso viel Reihen darstellen kann. Man wird am einfachsten darauf geführt, wenn man die Auflösung von zwei Systemen linearer Gleichungen betrachtet.

Es seien jetzt die Coëfficienten $a_i^{(k)}, b_i^{(k)}$, wenn $i,k$ die Reihe der Zahlen $1,2\ldots n$ durchlaufen, beliebige \emph{veränderliche} Grössen, ebenso die Grössen $x_i,y_i,z_i$, die nur an die Relationen gebunden sind:
\Weq{e-1-27-1}{1}{\sum\limits^{i} a_i^{(k)}x_i=y_k}
\Weq{e-1-27-2}{2}{\Tight \sum\limits^{k} b_h^{(k)}y_k=z_h.}

Wenn nun die Aufgabe gestellt wird, die Variablen $x$ durch die Variablen $z$ zu bestimmen, so kann diese Aufgabe auf doppelte Art gelöst werden. Man kann nach \Go{\Here-e-1-26-4}{\S.\,26, (4)} die Gleichungen \Go{\Here-e-1-27-1}{(1)} in Bezug auf $x$, die Gleichungen \Go{\Here-e-1-27-2}{(2)} in Bezug auf $y$ auflösen, und die letzteren Ausdrücke in die ersteren einsetzen. Bezeichnen wir mit $A,B$ die Determinanten der beiden Gleichungssysteme, also:
\NFolio{1}{93}\[A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},\qquad
B=\begin{vmatrix}
b_1^{(1)},&b_2^{(1)}&\ldots&b_n^{(1)}\\
b_1^{(2)},&b_2^{(2)}&\ldots&b_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
b_1^{(n)},&b_2^{(n)}&\ldots&b_n^{(n)}
\end{vmatrix},\]
und mit $A_i^{(k)},B_i^{(k)}$ die ersten Unterdeterminanten, so erhält man
\Weq{e-1-27-3}{3}{A x_k=\sum\limits^{i} A_k^{(i)}y_i,}
\Weq{e-1-27-4}{4}{\Tight B y_i=\sum\limits^{h} B_h^{(i)}z_h,}
und durch Substitution von \Go{\Here-e-1-27-4}{(4)} in \Go{\Here-e-1-27-3}{(3)}:
\Weq{e-1-27-5}{5}{ABx_k=\sum\limits^{h} z_h\sum\limits^{i} A_k^{(i)}B_h^{(i)}.}

Man kann aber auch so verfahren, dass man aus \Go{\Here-e-1-27-1}{(1)} die Ausdrücke für $y$ in \Go{\Here-e-1-27-2}{(2)} einsetzt, wodurch man, wenn
\Weq{e-1-27-6}{6}{c_i^{(h)}=\sum\limits^{s} a_i^{(s)}b_h^{(s)}}
gesetzt wird, erhält:
\Weq{e-1-27-7}{7}{\sum\limits^{i} c_i^{(h)}x_i=z_h.}

Wenn man nun
\Weq{}{8}{C=\begin{vmatrix}
c_1^{(1)},&c_2^{(1)}&\ldots&c_n^{(1)}\\
c_1^{(2)},&c_2^{(2)}&\ldots&c_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
c_1^{(n)},&c_2^{(n)}&\ldots&c_n^{(n)}
\end{vmatrix}}
setzt, und mit $C_i^{(k)}$ die Unterdeterminanten von $C$ bezeichnet, so ergiebt die Auflösung von \Go{\Here-e-1-27-7}{(7)}:
\Weq{e-1-27-9}{9}{Cx_k=\sum\limits^{h} z_h C_k^{(h)},}
und die Vergleichung von \Go{\Here-e-1-27-5}{(5)} mit \Go{\Here-e-1-27-9}{(9)} ergiebt:
\Weq{e-1-27-10}{10}{AB=C,}
und für die Unterdeterminanten:
\Weq{e-1-27-11}{11}{C_k^{(h)}=\sum\limits^{i} A_k^{(i)}B^{(i)}.\Sic{1x12}}

In dieser Schlussweise ist aber noch eine Lücke, bedingt durch den Zweifel, ob sich \Go{\Here-e-1-27-5}{(5)} von \Go{\Here-e-1-27-9}{(9)} nicht durch einen beiden Seiten gemeinschaftlichen Factor unterscheiden könnte. Um diesem Zweifel zu begegnen, wollen wir die Gleichung \Go{\Here-e-1-27-10}{(10)} direct beweisen, woraus dann die Richtigkeit von \Go{\Here-e-1-27-11}{(11)} folgt.

\NFolio{1}{94}Wir wollen das Hauptglied der Determinante $C$ nach \Go{\Here-e-1-27-6}{(6)} bilden, indem wir mit $s_1,s_2\ldots s_n$ von einander unabhängige Summationsbuchstaben bezeichnen, die von $1$ bis $n$ laufen:
\Weq{}{12}{\begin{aligned}
c_1^{(1)}c_2^{(2)}\ldots c_n^{(n)}&=\sum\limits^{s_1}a_1^{(s_1)}b_1^{(s_1)}
\sum\limits^{s_2}a_2^{(s_2)}b_2^{(s_2)}\ldots
\sum\limits^{s_n}a_n^{(s_n)}b_n^{(s_n)} \\
 &=\sum\limits^{s_1,s_2\ldots s_n}a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}
b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)}.
\end{aligned}}

Die Permutation der unteren Indices der $c$ entspricht der Permutation der unteren Indices der $a$, und wenn man also mit Rücksicht auf die Vorzeichenregel die Determinante $C$ bildet, so erhält man
\Weq{e-1-27-13}{13}{\begin{aligned}
 &\sum \pm c_1^{(1)}c_2^{(2)}\ldots c_n^{(n)} \\
 &\quad=\sum\limits^{s_1,s_2\ldots s_n} b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)}
\sum\pm a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}.
\end{aligned}}

Nun ist
\[\sum\pm a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}\]
nach \Go{\Here-s-1-21}{\S.\,21}, VI. immer dann gleich Null, wenn unter den $s_1,s_2\ldots s_n$ zweimal dieselbe Ziffer vorkommt; es behalten also nur die Glieder in \Go{\Here-e-1-27-13}{(13)} einen von Null verschiedenen Werth, in denen $s_1,s_2\ldots s_n$ eine Anordnung der Indices $1,2\ldots n$ ist, und zwar ist dieser Werth $+A$ oder $-A$, je nachdem diese Anordnung zur ersten oder zur zweiten Art gehört (\Go{\Here-s-1-21}{\S.\,21}, IV).

Demnach wird die rechte Seite von \Go{\Here-e-1-27-13}{(13)}:
\[A\sum\limits^{s_1,s_2\ldots s_n}\pm b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)},\]
die Summe erstreckt über alle Permutationen $s_1,s_2\ldots s_n$. Diese Summe ist aber gerade die Determinante $B$ und daher die Formel
\[C=AB\]
bewiesen.

Das in der Formel \Go{\Here-e-1-27-6}{(6)} enthaltene Bildungsgesetz der Elemente $c_i^{(h)}$ können wir in Worten so ausdrücken:

\emph{Um die Elemente der Determinante $C$, die das Product der beiden Determinanten $A,B$ ist, zu erhalten, multiplicirt man die Elemente je einer Colonne von $A$ mit den entsprechenden Elementen einer Colonne von $B$ und addirt die Producte.}

Nach den Sätzen über die Determinanten kann man die Form von $C$ in mannigfacher Weise abändern. Wir wollen darüber Folgendes bemerken.

\NFolio{1}{95}Wenn man zwei Colonnen in $A$ oder in $B$ vertauscht, so ändern sich die Elemente $c_i^{(h)}$ nicht, sondern vertauschen sich nur unter einander.

Wenn man aber zwei Zeilen in $A$ oder in $B$ vertauscht, so ändern sich die $c_i^{(h)}$, indem die Factoren in den einzelnen Producten der Summe anders zusammengefasst werden; wenn man aber \emph{entsprechende} Vertauschungen in den Zeilen von $A$ und von $B$ gleichzeitig vornimmt, so bleiben die $c_i^{(h)}$ ungeändert, weil dadurch nur die einzelnen Glieder der Summe vertauscht werden.

Indem man in $A$ oder in $B$ oder in beiden zugleich die Zeilen zu Colonnen macht, erhält man noch drei verschiedene Arten für die Bildung des Products zweier Determinanten in Determinantenform. Letzteres kann man auch so ausdrücken:

\emph{Um das Product zweier Determinanten zu bilden, kann man die Elemente der einzelnen Zeilen oder Colonnen des einen Factors mit den entsprechenden Elementen der Zeilen oder der Colonnen des anderen Factors multipliciren und die Producte addiren, und diese Productsummen als Elemente einer neuen Determinante auffassen.}

Auf ein Product zweier Determinanten mit verschiedener Elementenzahl lässt sich die Multiplicationsregel dadurch anwenden, dass man die Determinante mit geringerer Reihenzahl durch den Satz \Go{\Here-s-1-22}{\S.\,22}, IX. in eine andere mit mehr Reihen verwandelt.

\WSec{1}{28}{Determinanten der Unterdeterminanten.}{Determinanten der Unterdeterminanten.}
Wir machen hier gleich eine Anwendung von dem Multiplicationsgesetz der Determinanten.

Es sei wie bisher:
\Weq{}{1}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}}
und
\Weq{e-1-28-2}{2}{\Folio{1}{96}\begin{matrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_n^{(1)}\\
A_1^{(2)},&A_2^{(2)}&\ldots&A_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
A_1^{(n)},&A_2^{(n)}&\ldots&A_n^{(n)}
\end{matrix}}
das System der Unterdeterminanten. Bilden wir aus \Go{\Here-e-1-28-2}{(2)} die Determinante, die wir mit $\Delta$ bezeichnen wollen, so können wir auf das Product $A\Delta$ die Multiplicationsregel anwenden. Dies giebt aber nach \Go{\Here-e-1-22-3}{\S.\,22, (3)} und \Go{\Here-e-1-22-7}{(7)}:
\[A\Delta=\begin{vmatrix}
A,&0&\ldots&0\\
 0,&A&\ldots&0\\
\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&A
\end{vmatrix}=A^n,\]
und daraus durch Division mit $A$:
\Weq{e-1-28-3}{3}{\Delta=A^{n-1}.}

Es ist also $\Delta$ die $(n-1)^{\text{te}}$ Potenz von $A$. Bei dieser Ableitung ist allerdings zunächst vorausgesetzt, dass $A$ von Null verschieden sei. Da aber \Go{\Here-e-1-28-3}{(3)} in Bezug auf die Elemente $a_i^{(h)}$ eine Identität ist, d.\,h. auch dann gilt, wenn diese Grössen unabhängige Variable sind, so folgt, dass auch noch in diesem Ausnahmefall die Formel \Go{\Here-e-1-28-3}{(3)} gilt, d.\,h. dass, wenn $A$ verschwindet, auch $\Delta$ verschwindet.

Dies Ergebniss ist ein specieller Fall eines allgemeineren Satzes, nach dem jede beliebige Determinante der Matrix \Go{\Here-e-1-28-2}{(2)} gebildet werden kann. Betrachten wir die $\nu$-reihige Unterdeterminante
\Weq{}{4}{\Delta_\nu=\begin{vmatrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_\nu^{(1)}\\
A_1^{(2)},&A_2^{(2)}&\ldots&A_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
A_1^{(\nu)},&A_2^{(\nu)}&\ldots&A_\nu^{(\nu)}
\end{vmatrix},}
aus der man durch Permutation der oberen und unteren Indices alle anderen $\nu$-reihigen Unterdeterminanten ableiten kann, so kann man die Multiplicationsregel anwenden, indem man $\Delta_\nu$ nach der Schlussbemerkung des letzten Paragraphen in eine $n$-reihige Determinante verwandelt.
\Weq{}{5}{\Folio{1}{97}\Delta_\nu=\begin{vmatrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_\nu^{(1)},&A_{\nu+1}^{(1)}&\ldots&A_n^{(1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
A_1^{(\nu)},&A_2^{(\nu)}&\ldots&A_\nu^{(\nu)},&A_{\nu+1}^{(\nu)}&\ldots&A_n^{(\nu)}\\
 0,&0&\ldots&0,&1&\ldots&0\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&0,&0&\ldots&1
\end{vmatrix},}
wobei $n-\nu$ Zeilen und Colonnen beigefügt sind, von denen die ersteren ausser in den Diagonalgliedern lauter Nullen haben.

Bildet man jetzt das Product $A\Delta_\nu$, so folgt
\Weq{}{6}{A\Delta_\nu=
\begin{vmatrix}
A,&0&\ldots&0,&a_{\nu+1}^{(1)}&\ldots&a_n^{(1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&A,&a_{\nu+1}^{(\nu)}&\ldots&a_n^{(\nu)}\\
 0,&0&\ldots&0,&a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&0,&a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},}
und dies ist nach dem Satz IX., \Go{\Here-s-1-22}{\S.\,22}
\[=A^\nu
\begin{vmatrix}
a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot\\
a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}.\]

Dividirt man hier durch $A$ und wendet die Bezeichnung des \Go{\Here-s-1-23}{\S.\,23} an, so folgt
\Weq{}{7}{\Delta_\nu=A^{\nu-1}A_{1,2\ldots\nu}^{1,2\ldots\nu}.}

Für $\nu=2$ ergiebt sich das specielle Resultat
\Weq{e-1-28-8}{8}{A_1^{(1)}A_2^{(2)}-A_1^{(2)}A_2^{(1)}=A A_{1,2}^{1,2}.}

Die Formel \Go{\Here-e-1-28-8}{(8)} werden wir später öfter benutzen. In der Bezeichnung durch die Differentialquotienten lässt sie sich so darstellen
\Weq{e-1-28-9}{9}{A\frac{\partial^2A}{\partial a_1^{(1)}\partial a_2^{(2)}}
 =\frac{\partial A}{\partial a_1^{(1)}}\frac{\partial A}{\partial a_2^{(2)}}
 -\frac{\partial A}{\partial a_1^{(2)}}\frac{\partial A}{\partial a_2^{(1)}}.}

Besonders wichtig ist sie in dem Fall, wo $A$ eine \emph{symmetrische Determinante} ist, wo also $a_i^{(k)}=a_k^{(i)}$ ist, dann ist auch
\[\frac{\partial A}{\partial a_1^{(2)}}=\frac{\partial A}{\partial a_2^{(1)}},\]
\NFolio{1}{98}worin bei der Differentiation \emph{nicht} Rücksicht genommen ist auf die Abhängigkeit $a_i^{(k)}=a_k^{(i)}$; dann wird die Formel \Go{\Here-e-1-28-9}{(9)}
\Weq{}{10}{A\frac{\partial^2A}{\partial a_1^{(1)}\partial a_2^{(2)}}
 =\frac{\partial A}{\partial a_1^{(1)}}\frac{\partial A}{\partial a_2^{(2)}}
 -\left(\frac{\partial A}{\partial a_1^{(2)}}\right)^2}

\WSec{1}{29}{Interpolation.}{Interpolation.}
Wir haben schon in \Go{\Here-s-1-9}{\S.\,9} unter einer besonderen Voraussetzung die Aufgabe gelöst, eine ganze rationale Function zu bestimmen, die für eine genügende Anzahl vorgeschriebener Werthe des Arguments gegebene Werthe annimmt. Wir wollen nun durch Anwendung der Determinanten diese Aufgabe allgemein lösen. Wir wollen aber folgende Bemerkungen vorausschicken.

Im \Go{\Here-e-1-22-12}{\S.\,22, (12)} ist der Werth der Determinante
\[\begin{vmatrix}
\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
\alpha_n^{n-1},&\alpha_n^{n-2}&\ldots&\alpha_n,&1
\end{vmatrix}\]
gleich dem Differenzenproduct
\Weq{e-1-29-1}{1}{\begin{aligned}
 (\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n)& \\
 (\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (\alpha_{n-1}-\alpha_n)&
\end{aligned}}
gefunden, und wir wollen jetzt zur Abkürzung dieses Differenzenproduct mit
\Weq{e-1-29-2}{2}{[\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n]}
bezeichnen, so dass die Grösse $[\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n]$ ihr Vorzeichen ändert, wenn zwei der Elemente $\alpha_1,\alpha_2\ldots\alpha_n$ vertauscht werden.

Wir definiren ferner eine ganze rationale Function $n^{\text{ten}}$ Grades $f(x)$ der Veränderlichen $x$ durch die Gleichung
\Weq{}{3}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n),}
so dass nach \Go{\Here-s-1-13}{\S.\,13}
\Weq{e-1-29-4}{4}{\begin{aligned}
f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n), \\
f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n), \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1})
\end{aligned}}
\NFolio{1}{99}folgt. In dem Product aller dieser Ausdrücke kommt jeder Factor des Productes \Go{\Here-e-1-29-1}{(1)} zweimal mit entgegengesetztem Zeichen vor, so dass wir, da die Anzahl der Factoren von \Go{\Here-e-1-29-1}{(1)} gleich $\frac{n(n-1)}{2}$ ist, die Gleichung erhalten
\Weq{}{5}{f'(\alpha_1)f'(\alpha_2)\ldots f'(\alpha_n)=(-1)^{\frac{n(n-1)}2}[\alpha_1,\alpha_2\ldots\alpha_n]^2.}

Wir können unser Product \Go{\Here-e-1-29-1}{(1)} aber auch mit Hülfe der Relationen \Go{\Here-e-1-29-4}{(4)} folgendermaassen darstellen:
\Weq{e-1-29-6}{6}{\begin{aligned}
 [\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n]&=f'(\alpha_1)[\alpha_2,\alpha_3\ldots\alpha_n] \\
 &=-f'(\alpha_2)[\alpha_1,\alpha_3\ldots\alpha_n] \\
 &=+f'(\alpha_3)[\alpha_1,\alpha_2\ldots\alpha_n] \\
 &\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
 &=(-1)^{n-1}f'(\alpha_n)[\alpha_1,\alpha_2\ldots\alpha_{n-1}],
\end{aligned}\Sic{1x13}}
wo auf der rechten Seite jeder der Klammerausdrücke ein Element weniger enthält als der Klammerausdruck auf der linken Seite.

Es soll also jetzt die Aufgabe gestellt sein, eine ganze rationale Function $(n-1)^{\text{ten}}$ Grades $\varphi(x)$ zu bestimmen, die für die Argumentwerthe $x=\alpha_1,\alpha_2\ldots\alpha_n$ der Reihe nach die vorgeschriebenen Werthe $\varphi(\alpha_1),\Br \varphi(\alpha_2)\ldots\Br \varphi(\alpha_n)$ annimmt.

Setzt man
\Weq{e-1-29-7}{7}{\varphi(x)=a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n,}
so sind die $n$ unbekannten Coëfficienten $a_1,a_2\ldots a_n$ aus den linearen Gleichungen
\Weq{e-1-29-8}{8}{\begin{aligned}
\varphi(\alpha_1)&=a_1\alpha_1^{n-1}+a_2\alpha_1^{n-2}+\cdots+a_{n-1}\alpha_1+a_n, \\
\varphi(\alpha_2)&=a_1\alpha_2^{n-1}+a_2\alpha_2^{n-2}+\cdots+a_{n-1}\alpha_2+a_n, \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\varphi(\alpha_n)&=a_1\alpha_n^{n-1}+a_2\alpha_n^{n-2}+\cdots+a_{n-1}\alpha_n+a_n
\end{aligned}}
zu bestimmen. Die Determinante dieses Systems ist aber genau die Grösse \Go{\Here-e-1-29-2}{(2)}
\[[\alpha_1,\alpha_2\ldots\alpha_n],\]
und die Aufgabe ist also nach \Go{\Here-s-1-26}{\S.\,26} immer lösbar, wenn diese Grösse von Null verschieden ist, d.\,h. wenn von den $n$ Grössen $\alpha_1,\alpha_2\ldots\alpha_n$ keine zwei einander gleich sind.

Statt aber die Gleichungen \Go{\Here-e-1-29-8}{(8)} nach \Go{\Here-s-1-26}{\S.\,26} aufzulösen und die gefundenen Ausdrücke in \Go{\Here-e-1-29-7}{(7)} einzusetzen, ist es vorzuziehen, nach \Go{\Here-s-1-24}{\S.\,24} II. die homogenen Grössen
\[1,a_1,a_2\ldots a_n\]
\NFolio{1}{100}aus den $n+1$ Gleichungen \Go{\Here-e-1-29-7}{(7)} und \Go{\Here-e-1-29-8}{(8)} zu eliminiren, wodurch man die Determinantengleichung erhält
\Weq{}{9}{\begin{vmatrix}
\varphi(x),&x^{n-1},&x^{n-2}&\ldots&x,&1\\
\varphi(\alpha_1),&\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\varphi(\alpha_2),&\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
\varphi(\alpha_n),&\alpha_n^{n-1},&\alpha_n^{n-1}&\ldots&\alpha_n,&1
\end{vmatrix}=0.\Sic{1x14}}

Diese Determinante entwickeln wir nun nach den Elementen der ersten Colonne. Für die dabei auftretenden Unterdeterminanten können wir dann die Bezeichnung \Go{\Here-e-1-29-2}{(2)} anwenden und erhalten so
\Weq{e-1-29-10}{10}{\begin{aligned}
 &\varphi(x)[\alpha_1,\alpha_2\ldots\alpha_n]
 -\varphi(\alpha_1)[x,\alpha_2,\alpha_3\ldots\alpha_n] \\
 &\quad+\varphi(\alpha_2)[x,\alpha_1,\alpha_3\ldots\alpha_n]
 +\cdots(-1)^n\varphi(\alpha_n)[x,\alpha_1,\alpha_2\ldots\alpha_{n-1}]=0.
\end{aligned}}

Nun ist nach \Go{\Here-e-1-29-1}{(1)}
\[[x,\alpha_2,\alpha_3  \ldots\alpha_n]=(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_n)[\alpha_2,\alpha_3  \ldots\alpha_n],\]
wofür wir auch setzen können
\[[x,\alpha_2,\alpha_3\ldots\alpha_n]=\frac{f(x)}{x-\alpha_1}[\alpha_2,\alpha_3\ldots\alpha_n],\]
und ebenso
\[[x,\alpha_1,\alpha_3\ldots\alpha_n]=\frac{f(x)}{x-\alpha_2}[\alpha_1,\alpha_3\ldots\alpha_n],\] \[\Tight \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\] \[\Tight [x,\alpha_1,\alpha_2\ldots\alpha_{n-1}]=\frac{f(x)}{x-\alpha_n}[\alpha_1,\alpha_2\ldots\alpha_{n-1}],\]
und wenn man also \Go{\Here-e-1-29-10}{(10)} durch $[\alpha_1,\alpha_2\ldots\alpha_n]$ dividirt, und die verschiedenen Ausdrücke \Go{\Here-e-1-29-6}{(6)} dabei berücksichtigt, so erhält man schliesslich
\Weq{e-1-29-11}{11}{\begin{aligned}
\varphi(x)=f(x)\biggl(&\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)} \\
 &\quad+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)}\biggr),
\end{aligned}}
wodurch die Function $\varphi(x)$ völlig bestimmt ist. Dieser Ausdruck für $\varphi(x)$ heisst die \Example{74}\emph{Interpolationsformel von Lagrange}. Dass sie die gestellten Forderungen erfüllt, lässt sich nachträglich sehr leicht verificiren, wenn man $x_1=\alpha_1,\Br \alpha_2 \ldots\Br \alpha_n$\Sic{1x15} setzt. Die Nenner $x-\alpha_1,\Br x-\alpha_2\ldots\Br  x-\alpha_n$ sind nur scheinbar darin enthalten.

\UnitStart{c-1-3}{1}{Abschnitt 3. Die Wurzeln algebraischer Gleichungen.}{Band I, Abschnitt 3}
\NextFolio{1}{101}\ChapterHead{Dritter Abschnitt.}{Die Wurzeln algebraischer Gleichungen.}
\WSec{1}{30}{Begriff der Wurzeln. Mehrfache Wurzeln.}{Begriff der Wurzeln. Mehrfache Wurzeln.}
Nachdem in den beiden ersten Abschnitten die algebraischen Grössen mehr von der formalen Seite betrachtet waren, wobei es sich um identische Umformungen von Buchstabenausdrücken handelte, in denen die Buchstaben durchweg als Symbole für variable Grössen aufgefasst werden konnten, treten nun die \emph{Zahlengrössen} mehr in den Vordergrund.

Wir verstehen hier unter Zahlen, gemäss dem in der Einleitung Festgesetzten, reelle oder imaginäre Grössen von der Form $a+bi$, und stellen die reellen Grössen zur Veranschaulichung durch die Punkte einer geraden Linie, die imaginären durch die Punkte einer Ebene dar. Unter dem \emph{absoluten Werth} einer imaginären Grösse $a+bi$ verstehen wir $\sqrt{a^2+b^2}$ und bezeichnen ihn nach Weierstrass mit
\[|a+bi|.\]

Es sei nun
\Weq{}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
eine ganze Function von $x$, worin die Coëfficienten irgend welche reelle oder imaginäre Zahlen sind, und der erste, $a_0$, von Null verschieden vorausgesetzt wird. Wenn $\alpha$ eine Zahl ist, die für $x$ gesetzt die Function $f(x)$ zu Null macht, die also der Bedingung $f(\alpha)=0$ genügt, so heisst $\alpha$ eine \emph{Wurzel} der Gleichung
\[f(x)=0.\]

\NFolio{1}{102}Wir sagen auch kurz, $\alpha$ \emph{ist eine Wurzel von} $f(x)$. Nach \Go{\Here-s-1-4}{\S.\,4} lässt sich dann $f(x)$ durch $x-\alpha$ ohne Rest theilen, so dass man
\Weq{e-1-30-2}{2}{f(x)=(x-\alpha)f_1(x)}
setzen kann, worin $f_1(x)$ nur vom $(n-1)^{\text{ten}}$ Grad ist, und denselben ersten Coëfficienten $a_0$ hat, wie $f(x)$, also
\[f_1(x)=a_0x^{n-1}+a'_1x^{n-2}+\cdots\]
Die Coëfficienten von $f_1(x)$ sind in \Go{\Here-e-1-4-6}{\S.\,4 (6)} angegeben.

Jede Wurzel von $f_1(x)$ ist also zugleich Wurzel von $f(x)$ und umgekehrt ist jede Wurzel von $f(x)$ entweder $=\alpha$ oder eine Wurzel von $f_1(x)$. Wenn eine Wurzel $\alpha$ von $f(x)$ bekannt ist, so ist die Aufgabe, die übrigen zu finden, auf die Lösung einer Gleichung $(n-1)^{\text{ten}}$ Grades zurückgeführt.

Das Ziel der Betrachtungen dieses Abschnittes besteht in dem Nachweis, dass jede Function $f(x)$ vom $n^{\text{ten}}$ Grad wenigstens eine Wurzel hat. Dieser Satz heisst der \emph{Fundamentalsatz der Algebra}. Zunächst ziehen wir aus \Go{\Here-e-1-30-2}{(2)} die wichtige Folgerung

I. \emph{Eine Gleichung $n^{\text{ten}}$ Grades kann nicht mehr als $n$ Wurzeln haben.}

Denn hätte $f(x)$ mehr als $n$ Wurzeln, so hätte $f_1(x)$, was nur vom $(n-1)^{\text{ten}}$ Grade ist, mehr als $n-1$ Wurzeln. Eine Gleichung ersten Grades hat aber nicht mehr als eine Wurzel, woraus die Richtigkeit unseres Satzes durch vollständige Induction folgt. Man giebt ihm bisweilen auch den Ausdruck

II. \emph{Wenn eine Function $n^{\text{ten}}$ Grades $f(x)$ mehr als $n$ Wurzeln hat, so müssen alle ihre Coëfficienten Null sein.}

Ist $\beta$ eine Wurzel von $f_1(x)$, so lässt sich ebenso setzen
\[f_1(x)=(x-\beta)f_2(x),\quad f(x)=(x-\alpha)(x-\beta)f_2(x),\]
worin $f_2(x)=a_0x^{n-2}+\cdots$ nur vom $(n-2)^{\text{ten}}$ Grade ist. Nimmt man also an, dass jede der Functionen, die man durch diese Division erhält, $f_1(x), f_2(x)\ldots$ wenigstens eine Wurzel habe, so erhält man schliesslich
\Weq{}{3}{f(x)=a_0(x-\alpha)(x-\beta)\ldots(x-\nu),}
und wir können also den Satz, den wir vorhin als das Ziel unserer Betrachtungen bezeichnet haben, auch so aussprechen: Es soll bewiesen werden:

\noindent \NFolio{1}{103}Eine Function $n^{\text{ten}}$ Grades lässt sich in $n$ lineare Factoren zerlegen.

Die Grössen $\alpha,\beta\ldots\nu$ sind dann alle Wurzeln von $f(x)$ und ihre Zahl ist also $n$. Es ist aber nicht ausgeschlossen, dass unter den $\alpha,\beta\ldots\nu$ dieselbe Zahl mehrmals vorkommt. Dann würde $f(x)$ weniger als $n$ Wurzeln haben, während doch der Satz bestehen bleibt, dass $f(x)$ in $n$ lineare Factoren zerlegbar ist. Um die Uebereinstimmung herzustellen, ist man übereingekommen, wenn $x-\alpha$ mehrmals in $f(x)$ aufgeht, $\alpha$ unter den Wurzeln mehrfach zu zählen und also von einfachen, zweifachen, dreifachen etc. Wurzeln zu sprechen.

Nach dem Begriff der derivirten Functionen [\Go{\Here-e-1-13-2}{\S.\,13 (2)}] ist, wenn $\alpha$ eine beliebige Grösse ist,
\Weq{e-1-30-4}{4}{\begin{aligned}
f(x)&=f(\alpha)+(x-\alpha)f'(\alpha)+\frac{(x-\alpha)^2}{1\cdot2}f''(\alpha) \\
 &\quad+\frac{(x-\alpha)^3}{1\cdot2\cdot3}f'''(\alpha)+\cdots
\end{aligned}}

Wird also nun wieder angenommen, dass $f(\alpha)$ verschwindet, so ergiebt sich
\[f_1(x)=f'(\alpha)+\frac{x-\alpha}{1\cdot2}f''(\alpha)+\frac{(x-\alpha)^2}{1\cdot2\cdot3}f'''(\alpha)+\cdots,\]
also
\[f_1(\alpha)=f'(\alpha).\]

Es ist also $\alpha$ eine Doppelwurzel von $f(x)$, wenn mit $f(\alpha)$ gleichzeitig $f'(\alpha)$ verschwindet. Auch die Formel \Go{\Here-e-1-30-4}{(4)} zeigt, dass nur unter dieser Voraussetzung $f(x)$ durch $(x-\alpha)^2$ theilbar ist. Diese Schlussweise lässt sich weiter ausdehnen und führt zu dem Satze

III. \emph{Die nothwendige und hinreichende Bedingung dafür, dass $\alpha$ eine $m$-fache Wurzel von $f(x)$ ist, ist die, dass $f(\alpha),\Br f'(\alpha),\Br f''(\alpha),\Br \ldots\Br  f^{(m-1)}(\alpha)$ verschwinden, $f^{(m)}(\alpha)$ nicht verschwindet.}

\WSec{1}{31}{Stetigkeit ganzer Functionen.}{Stetigkeit ganzer Functionen.}
Wenn, wie bisher
\[f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n\]
eine ganze Function von $x$ ist, so beweisen wir zunächst folgenden Satz:

\NFolio{1}{104}IV. \emph{$f(x)$ wird zugleich mit $x$ unendlich gross.}

Das will sagen, wenn $C$ eine beliebig gegebene positive Zahl ist, so kann man die positive Zahl $R$ so wählen, dass
\[|f(x)|>C\]
wird, sobald der absolute Werth von $x$ grösser als $R$ wird; oder geometrisch ausgedrückt: man kann in der $x$-Ebene einen Kreis um den Nullpunkt so beschreiben, dass ausserhalb dieses Kreises der absolute Werth von $f(x)$ nicht mehr unter $C$ herabsinkt, wie gross auch $C$ angenommen ist. Der Satz ist einleuchtend für den Fall einer einfachen Potenz $x^n$; denn ist $r$ der absolute Werth von $x$, so ist $r^n$ der absolute Werth von $x^n$, und $r^n$ ist, sobald $r$ grösser als $1$ geworden ist, grösser als $r$ und wächst also mit $r$ ins Unendliche.

Um den Satz allgemein zu beweisen, bezeichnen wir die absoluten Werthe von $x,a_0,a_1,a_2\ldots a_n$ mit $r,c_0,c_1,c_2\ldots c_n$. Dann ist
\Weq{e-1-31-2}{2}{|f(x)|=r^n\left|a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right|}
und, weil nach den in der Einleitung bewiesenen Sätzen der absolute Werth einer Summe nicht kleiner als die Differenz und nicht grösser als die Summe der absoluten Werthe der Summanden sein kann,
\[\begin{aligned}
\left|a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\right|
 &\geqq c_0-\left|\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right| \\
 &\geqq c_0-\frac{c_1}{r}-\frac{c_2}{r^2}-\cdots\frac{c_n}{r^n}.
\end{aligned}\]

Da die $c_0,c_1\ldots c_n$ fest gegebene Constanten sind, so kann man $R$ so gross wählen, dass, sobald $r>R$ ist,
\[\frac{c_1}{r}+\frac{c_2}{r^2}+\cdots\frac{c_n}{r^n}\]
beliebig klein, z.\,B. kleiner als $\tfrac12c_0$ wird; dann ist
\[\left|a_0+\frac{a_1}{x}+\frac{a_2}{x}+\cdots+\frac{a_n}{x^n}\right|>\tfrac12c_0,
\Sic{1x16}\]
und also nach \Go{\Here-e-1-31-2}{(2)}
\[|f(x)|>\tfrac12c_0R^n,\]
also, wenn man
\[R^n>\frac{2C}{c_0}\]
annimmt,
\Weq{}{3}{\Folio{1}{105}|f(x)|>C.}
Hieran schliesst sich der Satz

V. \emph{$f(x)$ ist eine stetige Function von $x$.}

Damit soll folgendes gesagt sein: Ist der absolute Werth von $x$ kleiner als eine beliebige endliche Grösse $R$, so kann man, wie klein auch die positive Grösse $\omega$ angenommen wird, eine positive Grösse $\varepsilon$ derart finden, dass
\Weq{e-1-31-4}{4}{|f(x+h)-f(x)|<\omega}
wird, so lange der absolute Werth $\varrho$ von $h$ kleiner als $\varepsilon$ bleibt, und zwar so, dass $\varepsilon$ nur von der Wahl von $\omega$, nicht aber von $x$ abhängig ist.

Nach \Go{\Here-e-1-13-2}{\S.\,13, (2)} ist
\Weq{e-1-31-5}{5}{\begin{aligned}
f(x+h)-f(x)&=h f'(x)+\frac{h^2}{1\cdot2}f''(x)+\cdots\frac{h^n}{\Pi(n)}f^{(n)}(x)\\
 &=h\left\{f'(x)+\frac{h}{2}f''(x)+\cdots+a_0 h^{n-1}\right\}.
\end{aligned}}

Nehmen wir nun den absoluten Werth von $h$ kleiner als $1$ an, so ist der absolute Werth der in der Klammer stehenden Grösse
\Weq{e-1-31-6}{6}{f'(x)+\frac{h}{2}f''(x)+\cdots+a_0 h^{n-1}}
kleiner als eine bestimmte von Null verschiedene Zahl $k$, die man erhält, wenn man in \Go{\Here-e-1-31-6}{(6)} $h$ durch $1$, die Coëfficienten $a_0,a_1\ldots a_{n-1}$ durch ihre absoluten Werthe und $x$ durch $R$ ersetzt, weil dadurch jedes einzelne Glied der Summe \Go{\Here-e-1-31-6}{(6)} durch seinen absoluten Werth oder durch eine grössere Zahl ersetzt wird. Wählt man $\varepsilon$ so klein, dass
\[\varepsilon k<\omega\]
ist, so ist wegen \Go{\Here-e-1-31-5}{(5)} die Forderung \Go{\Here-e-1-31-4}{(4)} erfüllt, so lange
\[\varrho<\varepsilon\]
bleibt.

Wir können dem Satze von der Stetigkeit der Function $f(x)$ noch einen etwas anderen Ausdruck geben, der uns für die Folge wichtig ist. Nach dem Satze, dass der absolute Werth einer Summe von zwei Gliedern der Grösse nach zwischen der Summe und der Differenz der absoluten Werthe der Glieder liegt (vgl. Einleitung, \Go{\Here-f-1-19}{S.~19}), erhalten wir aus \Go{\Here-e-1-31-5}{(5)}, wenn wir
\[\Folio{1}{106}\varphi(h)=h f'(x)+\frac{h^2}{1\cdot2}f''(x)+\cdots+h^n a_0\]
setzen,
\[|f(x)|-|\varphi(h)|<|f(x+h)|<|f(x)|+|\varphi(h)|,\]
oder
\[-|\varphi(h)|<|f(x+h)|-|f(x)|<|\varphi(h)|.\]

Nun ist, wenn $\varrho<\varepsilon$ ist, $|\varphi(h)|<\omega$, und wir können also auch sagen

VI. \emph{Der absolute Werth der Differenz}
\[|f(x+h)|-|f(x)|\]
\emph{ist kleiner als eine beliebig gegebene Grösse $\omega$, sobald der absolute Werth von $h$ kleiner als ein genügend kleines $\varepsilon$ ist.}

Daraus können wir noch schliessen, wenn wir $x=y+iz$ setzen, und $h$ entweder reell oder rein imaginär annehmen, dass $|f(y+zi)|$ bei feststehendem $z$ eine stetige Function von $y$ und bei feststehendem $y$ eine stetige Function von $z$ ist.

VII. \emph{Sind die Coëfficienten $a_0,a_1\ldots a_n$ und die Variable $x$ reell, so kann man $x$ dem absoluten Werthe nach so gross wählen, dass das Vorzeichen von $f(x)$ mit dem Vorzeichen des ersten Gliedes $a_0x^n$ übereinstimmt, also bei positivem $a_0$ und geradem $n$ positiv, bei ungeradem $n$ für negative $x$ negativ und für positive $x$ positiv wird.}

Denn man kann in
\[f(x)=x^n\left(a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right)\]
$x$ dem absoluten Werthe nach so gross wählen, dass der absolute Werth von
\[\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\]
unter den von $a_0$ heruntersinkt und also der Klammerausdruck
\[a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\]
das Vorzeichen von $a_0$ hat, was es dann für jedes absolut grössere $x$ beibehält.

\NextFolio{1}{107}\WSec{1}{32}{Vorzeichenwechsel von $f(x)$. Wurzeln von Gleichungen ungeraden Grades und von reinen Gleichungen.}{Vorzeichenwechsel von f(x). Wurzeln von Gleichungen ungeraden Grades und von reinen Gleichungen.}
Auf Grund der Sätze des vorigen Paragraphen können wir das folgende wichtige Theorem beweisen.

VIII. \emph{Sind die Coëfficienten von $f(x)$ reell und existiren zwei reelle Werthe $a,b$ von $x$, so dass $f(a)$ und $f(b)$ entgegengesetzte Vorzeichen haben, so giebt es zwischen $a$ und $b$ wenigstens eine Wurzel $\xi$ der Gleichung $f(x)=0$.}

Wir wollen annehmen, es sei $a<b$ und $f(a)$ negativ, $f(b)$ positiv. Wir theilen die Zahlen zwischen $a$ und $b$ so in zwei Theile $\mathfrak A$ und $\mathfrak B$, dass eine Zahl $\alpha$ zu $\mathfrak A$ gehört, wenn zwischen $\alpha$ und $a$, die Grenzen eingerechnet, \emph{kein $x$ liegt, wofür $f(x)$ positiv} wird, und eine Zahl $\beta$ zu $\mathfrak B$, wenn zwischen $\beta$ und $a$ wenigstens \emph{ein Werth von $x$ liegt, für den $f(x)$ positiv wird}. Ein drittes ist offenbar nicht möglich und jede Zahl zwischen $a$ und $b$ ist also in $\mathfrak A$ oder in $\mathfrak B$ untergebracht. Wir rechnen noch die Zahlen, die kleiner als $a$ sind zu $\mathfrak A$, und die grösser als $b$ sind zu $\mathfrak B$.

Gehört $\alpha$ zu $\mathfrak A$, so gehört auch jedes $x$, was kleiner ist als $\alpha$ zu $\mathfrak A$, und gehört $\beta$ zu $\mathfrak B$, so gehört jedes grössere $x$ zu $\mathfrak B$.

\emph{Es ist also jedes $\beta$ grösser als jedes} $\alpha$ und die beiden Zahlengebiete $\mathfrak A$, $\mathfrak B$ bilden einen \emph{Schnitt} (Einleitung, \Go{\Here-f-1-5}{S.~5}) der durch eine Zahl $\xi$ erzeugt wird, so dass \emph{jede Zahl} $\alpha$, die kleiner als $\xi$ ist, zu $\mathfrak A$ gehört, \emph{jede Zahl} $\beta$, die grösser als $\xi$ ist, zu $\mathfrak B$.

Ist nun für irgend eine Zahl $x_0$ der Werth von $f(x_0)$ negativ oder positiv, so lässt sich nach V. des vorigen Paragraphen eine positive Grösse $\varepsilon$ so bestimmen, dass für jedes $x$ zwischen $x_0-\varepsilon$ und $x_0+\varepsilon$ die Werthe von $f(x)$ immer negativ oder immer positiv sind. Daraus ergiebt sich, dass $f(\xi)$ weder negativ noch positiv sein kann und also Null sein muss. Denn wäre $f(\xi)$ negativ, so wäre auch $f(x)$ zwischen $\xi$ und $\xi+\varepsilon$ negativ; diese Werthe würden also zu $\mathfrak A$ gehören, während sie doch grösser als $\xi$ sind; und wäre $f(\xi)$ positiv, so wäre $f(x)$ positiv, so lange $x$ zwischen $\xi-\varepsilon$ und $\xi$ liegt; diese Werthe würden also, obwohl sie kleiner als $\xi$ sind, zu $\mathfrak B$ gehören und beides ist nach der Definition von
\NFolio{1}{108}$\xi$ unmöglich. Ganz ähnlich kann geschlossen werden, wenn $f(a)$ positiv und $f(b)$ negativ ist und unser Satz ist also erwiesen.

Hieraus ziehen wir zwei wichtige Folgerungen: Wenn $f(\xi)$ verschwindet, so lässt sich ein Intervall
\[\xi-\varepsilon<x<\xi+\varepsilon\]
so bestimmen, dass $f(x)$ ausser für $x=\xi$ in diesem Intervall nicht verschwindet. Es sind dann vier Fälle in Bezug auf die Vorzeichen von $f(x)$ in den beiden Intervallen $\xi-\varepsilon<x<\xi$ und $\xi<x<\xi+\varepsilon$ möglich, die im folgenden Schema zusammengestellt sind:
\[\begin{array}{lcc}
&\multicolumn{2}{c}{\xi-\varepsilon<\xi<\xi+\varepsilon}\\
1.\ f(x)&+&-\\
2.\ f(x)&-&+\\
3.\ f(x)&+&+\\
4.\ f(x)&-&-.
\end{array}\]

Ist $f^{(\nu)}(x)$ die erste unter den Derivirten von $f(x)$, die für $x=\xi$ von Null verschieden ist, so zeigt die Formel [\Go{\Here-e-1-13-2}{\S.\,13, (2)}]
\[f(\xi+h)=\frac{h^\nu}{\Pi(\nu)}f^{(\nu)}(\xi)+\cdots,\]
dass diese vier Fälle durch folgende Kennzeichen unterschieden sind:
\[\begin{array}{lll}
1.&\nu\text{ ungerade}& f^{(\nu)}(\xi)<0\\
2.&\nu\text{ ungerade}& f^{(\nu)}(\xi)>0\\
3.&\nu\text{ gerade}& f^{(\nu)}(\xi)>0\\
4.&\nu\text{ gerade}& f^{(\nu)}(\xi)<0
\end{array}\]

Wir sagen, dass im ersten Falle $f(x)$ \emph{abnehmend}, im zweiten \emph{wachsend} durch Null geht. Im Falle 3. ist $f(\xi)=0$ ein \emph{Minimum}, im Falle 4. ein \emph{Maximum}.

Wenn insbesondere $f'(\xi)$ von Null verschieden, $\xi$ also eine einfache Wurzel ist, so ist das positive oder negative Vorzeichen von $f'(\xi)$ das Kennzeichen für das Wachsen oder Abnehmen der Function $f(x)$ beim \emph{Durchgang von $x$ durch} $\xi$.

Wir beweisen mit diesen Hülfsmitteln noch zwei weitere wichtige Sätze.

IX. \emph{Die Gleichung}
\[x^n-a=0\]
\emph{hat, wenn $a$ eine positive Zahl ist, eine und nur eine positive Wurzel.}

\NFolio{1}{109}Denn setzen wir
\Weq{e-1-32-1}{1}{f(x)=x^n-a,}
so ist $f(x)$ nach \Go{\Here-s-1-31}{\S.\,31}, VII. für ein hinlänglich grosses positives $x$ positiv, und für $x=0$ negativ; also giebt es einen positiven Werth von $x$, den man mit $\sqrt[n]{a}$ bezeichnet, für den $f(x)$ verschwindet.

Dass es aber nur einen solchen Werth geben kann, folgt daraus, dass $x^n$, so lange $x$ positiv bleibt, mit $x$ fortwährend wächst.

Ist $n$ ungerade, so existirt auch für negative $a$ eine und nur eine negative Wurzel von \Go{\Here-e-1-32-1}{(1)}, was ebenso bewiesen wird.

X. \emph{Eine Gleichung ungeraden Grades mit reellen Coëfficienten hat immer wenigstens eine reelle Wurzel.}

Denn nach Satz VII. kann $f(x)$, wenn der Grad ungerade ist, sowohl positiv als negativ werden und $f(x)=0$ hat also nach VIII. eine Wurzel. Wir beweisen endlich noch

XI. \Example{136}\emph{Eine reine Gleichung hat immer eine Wurzel.}

Unter einer reinen Gleichung verstehen wir eine Gleichung von der Form
\Weq{}{2}{x^n-a=0,}
wo $a$ eine beliebige complexe Grösse ist.

Dass diese Gleichung für ein reelles positives $a$ immer eine Wurzel hat, ist oben schon bewiesen, und für $a=0$ wird sie offenbar durch $x=0$ befriedigt.

Der allgemeine Beweis kann in zwei Theile zerlegt werden; es genügt nämlich, wenn wir zunächst $n=2$, dann $n$ ungerade voraussetzen. Denn existirt die Grösse $\sqrt[n]{a}$ und $\sqrt[2]{a}$ oder $\sqrt{a}$ für jedes $a$, so ist auch die Existenz von
\[\sqrt[2n]{a}=\sqrt[2]{\sqrt[n]{a}},\qquad \sqrt[4n]{a}=\sqrt[2]{\sqrt[2n]{a}}\ldots,\]
also von $\sqrt[n]{a}$ für jedes beliebige $n$ sichergestellt. Es würde sogar genügen, die Existenz von $\sqrt[n]{a}$ für den Fall zu beweisen, dass $n$ eine Primzahl ist. Daraus ist aber zunächst kein besonderer Vortheil zu ziehen.

Wir bezeichnen die complexe Grösse $a$ mit $b+ci$ und setzen, da $x$ im Allgemeinen auch complex sein wird,
\[x=y+iz.\]

\NFolio{1}{110}Dann haben wir zunächst zu zeigen, dass
\Weq{e-1-32-3}{3}{(y+iz)^2=b+ic,}
welche reellen Werthe auch $b,c$ haben mögen, durch reelle $y,z$ befriedigt werden kann. Die Gleichung \Go{\Here-e-1-32-3}{(3)} ist aber erfüllt, wenn
\Weq{e-1-32-4}{4}{y^2-z^2=b,\qquad 2yz=c,}
also
\[(y^2+z^2)^2=b^2+c^2\]
und folglich
\Weq{e-1-32-5}{5}{y^2+z^2=\sqrt{b^2+c^2}.}
Nach IX. existirt immer \emph{eine} positive Quadratwurzel $\sqrt{b^2+c^2}$.

Aus \Go{\Here-e-1-32-4}{(4)} und \Go{\Here-e-1-32-5}{(5)} folgt nun
\[y^2=\frac{b+\sqrt{b^2+c^2}}{2},\qquad
z^2=\frac{-b+\sqrt{b^2+c^2}}{2},\]
und die beiden Grössen $\pm b+\sqrt{b^2+c^2}$ sind offenbar positiv, da $b^2+c^2>b^2$\Sic{1x17}, also auch $\sqrt{b^2+c^2}>\sqrt{b^2}$\Sic{1x18}.
\ Wir erhalten daraus
\[\begin{aligned}
y&=\pm\sqrt{\frac{b+\sqrt{b^2+c^2}}{2}} \\
z&=\pm\sqrt{\frac{-b+\sqrt{b^2+c^2}}{2}},
\end{aligned}\]
worin aber das eine Vorzeichen durch das andere bestimmt ist durch die Bedingung
\[2yz=c;\]
eines der beiden Vorzeichen aber bleibt willkürlich, so dass wir nicht nur eine, sondern zwei (entgegengesetzte) Lösungen von \Go{\Here-e-1-32-3}{(3)} erhalten.

Es sei ferner $n$ ungerade; wir nehmen die zu lösende Gleichung in der Form an
\Weq{e-1-32-6}{6}{(y+iz)^n=b+ci.}

Ist $c=0$, also $a$ reell, so können wir $z=0$ setzen und erhalten nach IX. einen reellen Werth von $x$. Nehmen wir aber $c$ von Null verschieden an, so folgt aus \Go{\Here-e-1-32-6}{(6)} (Einleitung, \Go{\Here-f-1-19}{S.~19})
\Weq{e-1-32-7}{7}{(y-iz)^n=b-ci.}

Multipliciren wir die beiden Gleichungen \Go{\Here-e-1-32-6}{(6)}, \Go{\Here-e-1-32-7}{(7)} mit einander, so folgt
\[(y^2+z^2)^n=b^2+c^2,\]
und daraus (nach IX.)
\Weq{e-1-32-8}{8}{\Folio{1}{111}y^2+z^2=\sqrt[n]{b^2+c^2},}
wodurch der absolute Werth von $x$ bestimmt ist. Es ergiebt sich ferner aus \Go{\Here-e-1-32-6}{(6)} und \Go{\Here-e-1-32-7}{(7)}
\Weq{e-1-32-9}{9}{\varphi(y,z)=\frac{(y-iz)^n(b+ic)-(y+iz)^n(b-ic)}{2i}=0.}

Nun ist $\varphi(y,z)$ eine \emph{ganze homogene} Function $n^{\text{ten}}$ Grades der beiden Veränderlichen $y,z$, und zwar mit \emph{reellen Coëfficienten} (da die Vertauschung von $i$ mit $-i$ in $\varphi(y,z)$ nichts ändert), und wenn wir nach absteigenden Potenzen von $y$ ordnen, so ist das erste Glied $cy^n$, also nach Voraussetzung von Null verschieden. Setzen wir nun
\[y=\lambda z,\]
so erhalten wir aus \Go{\Here-e-1-32-9}{(9)}
\Weq{}{10}{\varphi(\lambda,1)=0,}
also eine Gleichung $n^{\text{ten}}$ Grades für $\lambda$, die nach X. gewiss eine Wurzel hat. Ist $\lambda$ bestimmt, so folgt aus \Go{\Here-e-1-32-8}{(8)}
\Weq{e-1-32-11}{11}{z=\sqrt{\frac{\sqrt[n]{b^2+c^2}}{1+\lambda^2}},\qquad
y=\lambda\sqrt{\frac{\sqrt[n]{b^2+c^2}}{1+\lambda^2}}.}

Hierdurch sind die Gleichungen \Go{\Here-e-1-32-8}{(8)}, \Go{\Here-e-1-32-9}{(9)} thatsächlich befriedigt; aus \Go{\Here-e-1-32-9}{(9)} aber folgt
\[\frac{(y+iz)^n}{b+ic}=\frac{(y-iz)^n}{b-ic},\]
und aus \Go{\Here-e-1-32-8}{(8)}, dass der gemeinsame Werth dieser beiden Brüche $\pm 1$ ist. Wir haben daher
\[(y+iz)^n=\pm(b+ci),\qquad (y-iz)^n=\pm(b-ci),\]
und es kann also das Vorzeichen der Quadratwurzel in \Go{\Here-e-1-32-11}{(11)} so bestimmt werden, dass die Gleichungen \Go{\Here-e-1-32-6}{(6)} und \Go{\Here-e-1-32-7}{(7)} erfüllt sind.

\WSec{1}{33}{Lösung reiner Gleichungen durch trigonometrische Functionen.}{Lösung reiner Gleichungen durch trigonometrische Functionen.}
Weit vollständiger und einfacher kann die Auflösbarkeit einer reinen Gleichung dargethan werden, wenn man die trigonometrischen Functionen und ihre einfachsten Eigenschaften als bekannt voraussetzt. Freilich sind diese Functionen der
\NFolio{1}{112}eigentlichen Algebra fremd und darum ist es befriedigender, die \emph{principiellen} Fragen, so wie es im Vorhergehenden geschehen ist und auch noch später geschehen soll, ohne ihre Hülfe zu beantworten. Für die Anwendung und eine bequemere Anschauung wollen wir aber dieses Hülfsmittel doch nicht entbehren.

Setzen wir, wenn $b,c$ reelle Zahlen sind:
\Weq{}{1}{b=r\cos\varphi,\qquad c=r\sin\varphi,}
so ist, wenn wir $r$ positiv annehmen, der Winkel $\varphi$ hierdurch bis auf ein Vielfaches von $2\pi$ bestimmt. Er wird völlig bestimmt sein, wenn wir ein Intervall von der Grösse $2\pi$ festsetzen, in dem er liegen soll, z.\,B.:
\[-\pi<\varphi\leqq \pi.\]

In geometrischer Auffassung sind $r,\varphi$ die Polarcoordinaten des Punktes, dessen rechtwinklige Coordinaten $b,c$ sind.

$r$ ist der absolute Werth der complexen Grösse $a=b+ci$ und $\varphi$ wollen wir die \emph{Phase} dieser complexen Grösse nennen.

Das Product zweier complexen Grössen
\Weq{}{2}{\begin{aligned}
a&=r(\cos\varphi+i\sin\varphi)\\
a'&=r'(\cos\varphi'+i\sin\varphi'),
\end{aligned}}
ergiebt sich in der Form
\Weq{e-1-33-3}{3}{aa'=rr'[\cos(\varphi+\varphi')+i\sin(\varphi+\varphi')],}
und daraus erhält man, wenn $n$ eine beliebige ganze positive (oder selbst negative) Zahl ist, den nach Moivre benannten Lehrsatz:
\Weq{e-1-33-4}{4}{(\cos\varphi+i\sin\varphi)^n=\cos n\varphi+i\sin n\varphi,}
der dazu geführt hat, die Grösse $\cos\varphi+i\sin\varphi$ als Exponentialfunction mit imaginärem Exponenten zu betrachten, und demnach
\[\cos\varphi+i\sin\varphi=e^{i\varphi}\]
zu setzen. Dadurch erhalten die Formeln \Go{\Here-e-1-33-3}{(3)} und \Go{\Here-e-1-33-4}{(4)} die Gestalt
\Weq{}{5}{e^{i\varphi}e^{i\varphi'}=e^{i(\varphi+\varphi')},\qquad (e^{i\varphi})^n=e^{in\varphi}.}

Wenn wir demnach
\Weq{}{6}{a=r(\cos\varphi+i\sin\varphi)}
setzen und unter $\sqrt[n]{r}$ den nach \Go{\Here-s-1-32}{\S.\,32}, IX. existirenden und völlig bestimmten positiven Werth verstehen, dessen $n^{\text{te}}$ Potenz $=r$ ist, so ist
\Weq{}{7}{\Folio{1}{113}x=\sqrt[n]{r}\left(\cos\frac{\varphi}{n}+i\sin\frac{\varphi}{n}\right)}
eine Grösse, deren $n^{\text{te}}$ Potenz $=a$ ist, also eine Wurzel der Gleichung
\Weq{e-1-33-8}{8}{x^n=a,}
wenn unter $n$ eine beliebige positive ganze Zahl verstanden wird. Derselben Forderung genügt aber auch jeder der Werthe
\Weq{e-1-33-9}{9}{x_k=\sqrt[n]{r}\left[\cos\left(\frac{\varphi+2k\pi}{n}\right)+i\sin\left(\frac{\varphi+2k\pi}{n}\right)\right],}
wenn $k$ eine beliebige ganze Zahl ist. In \Go{\Here-e-1-33-9}{(9)} sind aber $n$ und nicht mehr verschiedene Werthe enthalten, die man erhält, wenn man
\Weq{e-1-33-10}{10}{k=0,1,2,\ldots n-1}
setzt; denn vermehrt man $k$ um ein Vielfaches von $n$, so ändert \Go{\Here-e-1-33-9}{(9)} seinen Werth nicht, während die $n$ Werthe \Go{\Here-e-1-33-10}{(10)} lauter verschiedene Werthe von $x$ ergeben, weil sie verschiedene Phasen haben.

\emph{Die Gleichung \Go{\Here-e-1-33-8}{(8)} hat demnach nicht nur eine, sondern $n$ verschiedene Wurzeln}.

Die geometrischen Bilder der Werthe $x_k$ liegen alle auf einem Kreise mit dem Radius $\sqrt[n]{r}$, und zwar um den Winkel $2\pi:n$ von einander entfernt. Man erhält den ersten dieser Punkte dadurch, dass man den gegebenen Winkel $\varphi$ in $n$ gleiche Theile theilt. Der Radius $\sqrt[n]{r}$ ist grösser oder kleiner als $r$, je nachdem $r$ kleiner oder grösser als $1$ ist. Die beistehende Fig.~1 zeigt diese Verhältnisse für $n=3$ unter der Voraussetzung, dass $r>1$ ist.

\FigLine{\Fig{1}}

Man kann die verschiedenen Werthe von $x_k$ dadurch erhalten, dass man den ersten von ihnen
\[x_0=\sqrt[n]{r}\left(\cos\frac{\varphi}{n}+i\sin\frac{\varphi}{n}\right)\]
mit den verschiedenen Werthen von
\Weq{}{11}{\Folio{1}{114}\varepsilon_k=\cos\frac{2k\pi}{n}+i\sin\frac{2k\pi}{n}}
multiplicirt. Die Grössen $\varepsilon_k$ sind Wurzeln der Gleichung
\Weq{}{12}{x^n=1,}
und heissen die $n^{\text{ten}}$ \Example{37}\emph{Einheitswurzeln}. Es sind $n$ und nur $n$ verschiedene Werthe, von denen bei ungeradem $n$ nur einer (für $k=0$), bei geradem $n$ zwei (für $k=0$ und $k=\frac n2$) reell sind.

Die geometrischen Bilder der $n^{\text{ten}}$ Einheitswurzeln sind die Eckpunkte eines dem Kreise mit dem Radius $1$ einbeschriebenen regelmässigen $n$-Ecks. Ihre algebraische Bestimmung ist Gegenstand der \emph{Kreistheilungslehre}. Bezeichnen wir den Werth von $\varepsilon_k$ für $k=1$ mit $\varepsilon$, setzen also
\[\varepsilon=\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n},\]
so ist nach dem Moivre'schen Satze
\[\varepsilon_k=\varepsilon^k,\]
so dass alle $n^{\text{ten}}$ Einheitswurzeln als Potenzen von einer unter ihnen dargestellt sind.

\WSec{1}{34}{Befreiung einer Gleichung vom zweiten Gliede.}{Befreiung einer Gleichung vom zweiten Gliede.}
Die Gewissheit der Existenz der Wurzeln reiner Gleichungen setzt uns in den Stand, die Wurzelexistenz bei den Gleichungen zweiten, dritten und vierten Grades oder, wie man auch sagt, bei den quadratischen, cubischen und biquadratischen Gleichungen, nachzuweisen, indem wir die Bestimmung ihrer Wurzeln auf die Lösung \emph{reiner Gleichungen} zurückführen. Wir werden auf diese Frage später von verschiedenen allgemeineren Standpunkten zurückkommen, besprechen aber hier in der Kürze die älteren Methoden der Auflösung, die, wenn sie auch wenig Einblick in den allgemeinen Zusammenhang dieser Fragen gewähren, doch in der Anwendung sehr einfach sind. Sie erwecken den Schein, als ob es sich um eine der Verallgemeinerung auf höhere Gleichungen fähige Methode handle, was aber nicht der Fall ist. Zunächst folgende allgemeine Bemerkung. Nehmen wir der Einfachheit halber in der Function
\Weq{}{1}{\Folio{1}{115}f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
den Coëfficienten von $x^n$ gleich $1$ an, was man im Allgemeinen durch Division mit dem Coëfficienten von $x^n$ erreicht, so können wir durch eine einfache Substitution
\Weq{e-1-34-2}{2}{x=y-\frac{a_1}{n},}
$f(x)$ in eine andere Function $n^{\text{ten}}$ Grades $\varphi(y)$ transformiren, in der das zweite Glied $y^{n-1}$ nicht vorkommt; denn es ist nach dem binomischen Lehrsatz
\[\begin{aligned}
x^n&=y^n-a_1y^{n-1}+\frac{n-1}{2n}a_1^2y^{n-2}+\cdots \\
x^{n-1}&=y^{n-1}-\frac{n-1}{n}a_1y^{n-2}+\cdots \\
x^{n-2}&=y^{n-2}-\cdots,
\end{aligned}\]
also
\[f(x)=y^n+\left(a_2-\frac{n-1}{2n}a_1^2\right)y^{n-2}+\cdots\]

Wenn wir die Transformation für die Fälle $n=2,3,4$ wirklich ausführen, so erhalten wir
\Weq{}{3}{\begin{array}{rcl}
n=2 & \varphi(y)&=y^2+a\\[0.25em]
n=3 & \varphi(y)&=y^3+ay+b\\[0.25em]
n=4 & \varphi(y)&=y^4+ay^2+by+c,
\end{array}}
wenn wir setzen
\Weq{e-1-34-4}{4}{\begin{array}{rcll}
\text{für }n=2:&& a&=-\dfrac{a_1^2}{4}+a_2,\\[0.75em]
\text{für }n=3:&& a&=-\dfrac{a_1^2}{3}+a_2\\[0.75em]
&& b&=\dfrac{2a_1^3}{27}-\dfrac{a_1a_2}{3}+a_3,\\[0.75em]
\text{für }n=4:&& a&=-\dfrac{3a_1^2}{8}+a_2\\[0.75em]
&& b&=\dfrac{a_1^3}{8}-\dfrac{a_1a_2}{2}+a_3\\[0.75em]
&& c&=-\dfrac{3a_1^4}{256}+\dfrac{a_1^2a_2}{16}-\dfrac{a_1a_3}{4}+a_4,
\end{array}}
und die Lösung der Gleichung $f(x)=0$ ist durch \Go{\Here-e-1-34-2}{(2)} auf die Lösung von $\varphi(y)=0$ zurückgeführt. Diese ergiebt zunächst für $n=2$
\NFolio{1}{116}\[y=\pm\sqrt{-a},\]
und folglich
\[x=-\frac{a_1}{2}\pm\sqrt{\frac{a_1^2}{4}-a_2}
   =\frac{-a_1\pm\sqrt{a_1^2-4a_2}}{2}.\]

Wir haben also zwei Wurzeln
\Weq{}{5}{\begin{aligned}
\alpha&=\frac{-a_1+\sqrt{a_1^2-4a_2}}{2} \\
\beta&=\frac{-a_1-\sqrt{a_1^2-4a_2}}{2}.
\end{aligned}}

\WSec{1}{35}{Cubische Gleichungen. Cardanische Formel.}{Cubische Gleichungen. Cardanische Formel.}
Die \emph{Gleichung dritten Grades} nehmen wir in der reducirten Form an
\Weq{e-1-35-1}{1}{y^3+ay+b=0}
und führen zwei neue Unbekannte $u,v$ ein, indem wir
\Weq{}{2}{y=u+v}
setzen. Dies in \Go{\Here-e-1-35-1}{(1)} eingesetzt, ergiebt
\Weq{e-1-35-3}{3}{u^3+v^3+(3uv+a)(u+v)+b=0.}

Wir bestimmen eine der beiden Grössen $u,v$ durch die andere nach der Gleichung
\Weq{e-1-35-4}{4}{3uv=-a,}
und erhalten aus \Go{\Here-e-1-35-3}{(3)}
\Weq{e-1-35-5}{5}{u^3+v^3=-b.}

Aus \Go{\Here-e-1-35-4}{(4)} und \Go{\Here-e-1-35-5}{(5)} aber lassen sich $u^3$ und $v^3$ durch eine Quadratwurzel bestimmen. Man erhält nämlich
\Weq{e-1-35-6}{6}{\begin{aligned}
 (u^3-v^3)^2&=(u^3+v^3)^2-4u^3v^3 \\
 &=b^2+\frac{4a^3}{27}.
\end{aligned}}

Setzen wir zur Abkürzung
\Weq{}{7}{R=\frac{b^2}{4}+\frac{a^3}{27},}
so findet sich
\[u^3-v^3=2\sqrt R.\]

\NFolio{1}{117}Wir geben der $\sqrt R$ eines der beiden Zeichen und erhalten nach \Go{\Here-e-1-35-5}{(5)}
\Weq{e-1-35-8}{8}{\begin{array}{rclcrcl}
u^3&=&-\dfrac b2+\sqrt R,&& v^3&=&-\dfrac b2-\sqrt R,\\[0.75em]
u&=&\sqrt[3]{\dfrac{-b}{2}+\sqrt R},&& v&=&\sqrt[3]{\dfrac{-b}{2}-\sqrt R},
\end{array}}
und also
\Weq{e-1-35-9}{9}{y=\sqrt[3]{\frac{-b}{2}+\sqrt R}+\sqrt[3]{\frac{-b}{2}-\sqrt R}.}

Die Multiplication der beiden Ausdrücke \Go{\Here-e-1-35-8}{(8)} ergiebt
\[u^3v^3=-\frac{a^3}{27}\]
und zeigt, dass, wenn für $u$ ein bestimmter unter den drei Werthen der Cubikwurzel genommen wird,
\Weq{}{10}{v=\frac{-a}{3u}=\frac{-a}{3\sqrt{\dfrac{-b}{2}+\sqrt R}}\Sic{1x19}}
jedenfalls einer der drei Werthe von $\sqrt[3]{\dfrac{-b}{2}-\sqrt R}$ ist. Aus \Go{\Here-e-1-35-4}{(4)} folgt aber, \emph{dass, nur wenn wir diesen Werth für $v$ nehmen}, die Gleichung \Go{\Here-e-1-35-1}{(1)} durch $y=u+v$ befriedigt ist. Wir erhalten so, den drei Werthen von $u$ entsprechend, \emph{drei Wurzeln} der Gleichung \Go{\Here-e-1-35-1}{(1)}. Aus der Existenz \emph{einer} Wurzel der cubischen Gleichung ergiebt sich aber auch daraus schon die Existenz von dreien, dass bereits nachgewiesen ist, dass die quadratische Gleichung zwei Wurzeln hat.

Um aus der einen Wurzel \Go{\Here-e-1-35-9}{(9)} die beiden anderen abzuleiten, setzen wir
\[\alpha=u+v\]
und dividiren $y^3+ay+b$ durch $y-\alpha$. Der Quotient, dessen Wurzeln die beiden anderen Wurzeln $\beta,\gamma$ der cubischen Gleichung \Go{\Here-e-1-35-1}{(1)} sind, ist
\[y^2+\alpha y+\alpha^2+a=0,\]
woraus man nach \Go{\Here-e-1-34-4}{(4) des vorigen Paragraphen}
\[y=\frac{-\alpha\pm\sqrt{-3\alpha^2-4a}}{2}\]
findet. Setzt man hierin $\alpha=u+v$, und nach \Go{\Here-e-1-35-4}{(4)} $a=-3uv$, so folgt
\[\Folio{1}{118}\begin{aligned}
y&=\frac{-(u+v)\pm\sqrt{-3(u+v)^2+12uv}}{2} \\
 &=\frac{-(u+v)\pm\sqrt{-3}\,(u-v)}{2}.
\end{aligned}\]

Setzen wir also
\Weq{}{11}{\varepsilon=\frac{-1+\sqrt{-3}}{2},}
woraus
\Weq{}{12}{\begin{aligned}
\varepsilon^3&=1 \\
\varepsilon^2+\varepsilon+1&=0 \\
\varepsilon^2&=\frac{-1-\sqrt{-3}}{2}
\end{aligned}}
folgt, so erhält man die drei Wurzeln der cubischen Gleichung \Go{\Here-e-1-35-6}{(6)}\Sic{1x20}
\Weq{}{13}{\begin{array}{rcl}
\alpha&=&u+v\\
\beta&=&\varepsilon u+\varepsilon^2v\\
\gamma&=&\varepsilon^2u+\varepsilon v.
\end{array}}

Darin ist $\varepsilon$ eine von $1$ verschiedene dritte Einheitswurzel, die hier ohne die trigonometrischen Functionen algebraisch ausgedrückt ist. Setzt man $\varepsilon u$ oder $\varepsilon^2u$ für $u$, also $\varepsilon^2v$, $\varepsilon v$ für $v$, so vertauschen sich die drei Grössen $\alpha,\beta,\gamma$ unter einander.

Der Ausdruck \Go{\Here-e-1-35-9}{(9)} für die Wurzel einer cubischen Gleichung wird die \Example{15}\emph{Cardanische Formel} genannt.

\WSec{1}{36}{Der Cayley'sche Ausdruck der Cardanischen Formel.}{Der Cayley’sche Ausdruck der Cardanischen Formel.}
Jede Cubikwurzel hat, wie wir gesehen haben, drei verschiedene Werthe, die man aus einem von ihnen erhält durch Multiplication mit $1,\varepsilon,\varepsilon^2$. So hat also auch jede der beiden Grössen $u,v$, wie sie durch \Go{\Here-e-1-35-8}{(8), \S.\,35} definirt sind, drei Werthe und die Summe $u+v$ hat also, wenn man nur die Bedingungen \Go{\Here-e-1-35-8}{(8)} berücksichtigt, \emph{neun verschiedene} Werthe; von diesen geben aber nur drei Lösungen der cubischen Gleichung, und erst durch Zuziehung der Relation \Go{\Here-e-1-35-4}{(4), \S.\,35}
\Weq{e-1-36-1}{1}{3uv=-a}
werden unter den neun Werthen die brauchbaren ausgesondert.
\NFolio{1}{119}Dies ist ein Mangel der Cardanischen Formel, die hiernach \emph{für sich} noch nicht genügt, um die Wurzeln der cubischen Gleichung eindeutig zu geben. Diesem Mangel hat Cayley durch die folgende Darstellung abgeholfen. Man definire zwei neue Grössen $\xi,\eta$ durch die Gleichungen
\Weq{e-1-36-2}{2}{u=\xi^2\eta,
\qquad
v=\xi\eta^2,}
woraus sich durch Multiplication mit Benutzung von \Go{\Here-e-1-36-1}{(1)}
\Weq{}{3}{\xi\eta=\sqrt[3]{\frac{-a}{3}}}
ergiebt; folglich ist, wenn dieser Werth in \Go{\Here-e-1-36-2}{(2)} eingesetzt und für $u,v$ ihre Ausdrücke \Go{\Here-e-1-35-8}{\S.\,35, (8)} substituirt werden,
\Weq{}{4}{\xi=\sqrt[3]{\frac{3b}{2a}+\sqrt{\frac{9b^2}{4a^2}+\frac a3}},\qquad
\eta=\sqrt[3]{\frac{3b}{2a}-\sqrt{\frac{9b^2}{4a^2}+\frac a3}},}
und wenn man also jetzt die Wurzel $y$ der cubischen Gleichung in die Form
\Weq{}{5}{y=\xi\eta(\xi+\eta)}
setzt, so erhält man einen Ausdruck, der, wenn man, von einander unabhängig, $\xi$ durch $\xi,\varepsilon\xi,\varepsilon^2\xi$, und $\eta$ durch $\eta,\Br \varepsilon\eta,\Br \varepsilon^2\eta$ ersetzt, nicht neun sondern \emph{nur die drei Werthe}
\[\begin{array}{c}
\xi^2\eta+\xi\eta^2\\
\varepsilon\xi^2\eta+\varepsilon^2\xi\eta^2\\
\varepsilon^2\xi^2\eta+\varepsilon\xi\eta^2
\end{array}\]
annimmt\footnote{Cayley, Phil. Mag. vol.~XXI, 1861. Collectet\Sic{1x21} mathematical papers vol.~V, Nr.~310.}.

\WSec{1}{37}{Die \Example{14}biquadratische Gleichung.}{Die biquadratische Gleichung.}
Ein ähnlicher Weg, wie bei der Lösung der cubischen Gleichung durch die Cardanische Formel, lässt sich zur Lösung der Gleichung vierten Grades
\Weq{e-1-37-1}{1}{y^4+ay^2+by+c=0}
einschlagen.

Wir setzen
\NFolio{1}{120}\[2y=u+v+w\]
und erhalten, wenn wir zur Abkürzung
\Weq{e-1-37-2}{2}{s=u^2+v^2+w^2,\qquad
t=v^2w^2+w^2u^2+u^2v^2}
setzen,
\[\begin{aligned}
 4y^2&=s+2(vw+wu+uv) \\
 16y^4&=s^2+4s(vw+wu+uv)+4t \\
 &\quad+8uvw(u+v+w).
\end{aligned}\]
Wenn man dies in \Go{\Here-e-1-37-1}{(1)} einsetzt, so findet sich
\[\begin{aligned}
s^2+4t+4as+16c+8(uvw+b)(u+v+w)& \\
 {}+4(s+2a)(vw+wu+uv)&=0.
\end{aligned}\]

Diese Gleichung wird aber durch die Annahme befriedigt
\[s+2a=0,\qquad uvw+b=0,\qquad s^2+4t+4as+16c=0\]

Mit Hülfe der ersten dieser drei Gleichungen wird die dritte
\[t=a^2-4c,\]
und, wenn man für $s,t$ die Werthe \Go{\Here-e-1-37-2}{(2)} zurücksetzt,
\Weq{e-1-37-3}{3}{\begin{array}{rcl}
u^2+v^2+w^2&=&-2a\\
v^2w^2+w^2u^2+u^2v^2&=&a^2-4c\\
uvw&=&-b.
\end{array}}

Nach \Go{\Here-s-1-7}{\S.\,7} sind diese Gleichungen dann und nur dann befriedigt, wenn $u^2,v^2,w^2$ die Wurzeln der cubischen Gleichung
\Weq{e-1-37-4}{4}{z^3+2az^2+(a^2-4c)z-b^2=0}
sind, und wenn die Vorzeichen von $u,v,w$ so bestimmt werden, dass die letzte der Gleichungen \Go{\Here-e-1-37-3}{(3)} befriedigt ist. Diese letztere Bedingung lässt noch vier verschiedene Vorzeichenbestimmungen zu, so dass man die vier Wurzeln der biquadratischen Gleichung in folgender Weise erhält:
\Weq{e-1-37-5}{5}{\begin{array}{rcl}
2\alpha&=&u+v+w\\
2\beta&=&u-v-w\\
2\gamma&=&-u+v-w\\
2\delta&=&-u-v+w.
\end{array}}

Die Lösung der biquadratischen Gleichung ist damit auf die der cubischen Gleichung \Go{\Here-e-1-37-4}{(4)} zurückgeführt.

Diese Gleichung heisst eine \Example{24}\emph{cubische Resolvente} der biquadratischen Gleichung.

\NextFolio{1}{121}\WSec{1}{38}{Beweis des Fundamentalsatzes.}{Beweis des Fundamentalsatzes.}
Wir gehen nun an den Beweis des \emph{Fundamentalsatzes der Algebra}, dass jede Gleichung $f(x)=0$ wenigstens eine Wurzel hat. Wir schicken einige allgemeine Sätze voraus:

1. \emph{Wenn $S$ ein beliebiges System reeller Zahlen bedeutet, die alle grösser sind als eine bestimmte positive oder negative Zahl $C$ (d.\,h. ein System, das keine unendlichen negativen Zahlen enthält), so existirt eine untere Grenze für die Zahlen $S$.}

Unter einer \emph{unteren Grenze} $g$ ist eine solche Zahl zu verstehen, die von keiner Zahl des Systems $S$ unterschritten wird, aber so beschaffen, dass, wenn $\delta$ eine beliebig gegebene positive Grösse ist, zwischen $g$ und $g+\delta$ (mit Einschluss der Grenzen) immer noch wenigstens eine Zahl des Systems $S$ liegt, wie klein auch $\delta$ sein mag.

Der Beweis ergiebt sich unmittelbar aus der Möglichkeit eines Schnittes $(\mathfrak A,\mathfrak B)$, den man so construirt, dass man eine Zahl $\alpha$ nach $\mathfrak A$ wirft, wenn sie von keiner Zahl des Systems $S$ \emph{unterschritten} wird, und eine Zahl $\beta$ nach $\mathfrak B$, wenn sie wenigstens von einer Zahl in $S$ unterschritten wird. Die durch diesen Schnitt bestimmte Zahl $g$ wird von keiner Zahl in $S$ unterschritten, denn sonst gäbe es auch Zahlen, die kleiner als $g$ sind, und also zu $\mathfrak A$ gehören, und die doch von Zahlen in $S$ unterschritten werden, während andererseits jede noch so wenig über $g$ liegende Zahl $\beta$ zu $\mathfrak B$ gehört und also von einer Zahl in $S$ unterschritten wird. Das sind aber die charakteristischen Merkmale der unteren Grenze.

2. \emph{Ist $S'$ ein Theil von $S$, so haben auch die Zahlen $S'$ eine untere Grenze $g'$, und diese ist entweder gleich $g$ oder grösser als $g$.}

Denn kleiner als $g$ kann sie nicht sein, da sonst Zahlen in $S'$ und folglich auch in $S$ vorkämen, die \emph{unter} $g$ liegen.

Es sei nun $f(x)$ eine \emph{reelle Function} von $x$, die in dem Intervall
\Weq{e-1-38-1}{1}{a\leqq x\leqq b}
\NFolio{1}{122}nur endliche Werthe hat, und die ausserdem in diesem Intervall \emph{stetig} ist; das will, in Uebereinstimmung mit \Go{\Here-s-1-31}{\S.\,31}, V und VI, besagen, dass
\Weq{e-1-38-2}{2}{f(x\pm h)-f(x)}
dem absoluten Werthe nach in dem ganzen Intervall unter einer beliebig gegebenen Zahl $\eta$ liegt, wenn das positive $h$ kleiner als eine gewisse Zahl $\varepsilon$ ist. (Für $x=a$ nehmen wir in \Go{\Here-e-1-38-2}{(2)} nur das obere, für $x=b$ nur das untere Zeichen, um mit $x\pm h$ nicht aus dem Intervall herauszukommen.)

Für die Werthe einer solchen Function in dem Intervall giebt es nach 1. eine untere Grenze $g$, und wir beweisen nun den Satz:

3. \emph{dass die Function $f(x)$ den Werth $g$ für irgend einen Werth $\xi$ des Intervalles annimmt, wonach die untere Grenze zu einem Minimum der Function $f(x)$ in dem Intervall wird}.

Der Beweis ist folgender. Die untere Grenze der Functionswerthe in einem Theil des Intervalles \Go{\Here-e-1-38-1}{(1)} ist nach 2. entweder gleich oder grösser als $g$.

Wenn nun $f(a)=g$ ist, so ist das zu Beweisende richtig; ist aber $f(a)>g$, so kann man wegen der Stetigkeit von $f(x)$ ein Intervall $a\leqq x\leqq a+h$ angeben, in dem $f(x)>g$ bleibt und also die untere Grenze von $f(x)$ grösser als $g$ ist.

Wir construiren nun in dem Intervall \Go{\Here-e-1-38-1}{(1)} einen Schnitt $(\mathfrak A,\mathfrak B)$ der Art, dass wir einen Werth $\alpha$ des Intervalles \Go{\Here-e-1-38-1}{(1)} zu $\mathfrak A$ rechnen, wenn die untere Grenze von $f(x)$ in dem Intervall $a\leqq x\leqq \alpha$ grösser als $g$ ist, und einen Werth $\beta$ zu $\mathfrak B$, wenn die untere Grenze im Intervall $a\leqq x\leqq \beta$ gleich $g$ ist.

$\mathfrak B$ kann möglicherweise aus dem einzigen Werthe $b$ bestehen; dann aber muss $f(b)=g$ sein, und unsere Behauptung ist für $x=b$ erfüllt; denn wäre $f(b)>g$, so könnte man eine Grösse $g'$ zwischen $f(b)$ und $g$ und wegen der Stetigkeit ein Intervall $b-h\leqq x\leqq b$ so annehmen, dass in diesem Intervall alle Functionswerthe $f(x)$ grösser als $g'$, ihre untere Grenze also gleich oder grösser als $g'$ und daher sicher grösser als $g$ wäre. Da aber $b-h$ zu $\mathfrak A$ gehört, so ist auch in dem Intervall $a\leqq x\leqq b-h$ und folglich in dem ganzen Intervall \Go{\Here-e-1-38-1}{(1)} die untere Grenze grösser als $g$, gegen die Annahme.

\NFolio{1}{123}Ist also $f(b)>g$, so definirt der Schnitt $(\mathfrak A,\mathfrak B)$ eine Zahl $\xi$ im Inneren des Intervalles \Go{\Here-e-1-38-1}{(1)}, von der wir nun zeigen können, dass
\Weq{}{3}{f(\xi)=g}
sein muss.

Ist $f(\xi)>g$ und $f(\xi)>g'>g$, so können wir wegen der Stetigkeit von $f(x)$ ein Intervall
\[\xi-h\leqq x\leqq \xi+h\]
bestimmen, in dem alle Functionswerthe $f(x)$ grösser als $g'$ und also ihre untere Grenze grösser als $g$ ist. Da aber $\xi-h$ zu $\mathfrak A$ gehört, so ist auch in dem ganzen Intervall:
\[a\leqq x\leqq \xi+h\]
die untere Grenze von $f(x)$ grösser als $g$, während doch $\xi+h$ zu $\mathfrak B$ gehört, worin der Widerspruch liegt.

Es sei jetzt $f(x)$ eine ganze rationale Function mit beliebigen complexen oder reellen Coëfficienten, und die Variable $x$ soll gleichfalls complexe Werthe haben können.

Nach \Go{\Here-s-1-31}{\S.\,31}, IV kann, wenn $C$ ein beliebiger positiver Werth ist, die positive Grösse $R$ so angenommen werden, dass
\Weq{}{4}{|f(x)|>C}
ist, sobald
\Weq{}{5}{|x|\geqq R}
wird. Zur Veranschaulichung stellen wir das durch die Ungleichung
\[|x|<R\]
begrenzte Gebiet $(R)$ für die Variable $x$ durch eine Kreisfläche vom Radius $R$ in der Ebene der Variablen $x=y+iz$ dar.

Wenn wir $C$ grösser annehmen, als irgend einen Werth von $|f(x)|$ im Inneren des Gebietes $(R)$, zum Beispiel grösser als $|f(0)|$, so wird $|f(x)|$ gewiss im Inneren des Gebietes $(R)$ kleiner werden als an der Begrenzung. Da nun im ganzen Inneren von $(R)$ die Function $|f(x)|$, die wir zur Abkürzung jetzt mit $X$ bezeichnen wollen, nicht negativ wird, so giebt es für die Werthe von $X$ eine untere Grenze $g$ und wir haben den Satz zu beweisen:

4. \emph{Es existirt ein Werth $\xi$ von $x$ im Inneren des Gebietes $(R)$, so dass}
\Weq{}{6}{|f(\xi)|=g}
\NFolio{1}{124}\emph{wird, dass also die untere Grenze auch hier ein Minimum ist.}

Die untere Grenze von $X$ in irgend einem Theile des Bereiches ist entweder gleich $g$ oder grösser als $g$.

Ein Grössengebiet, das durch die Ungleichheitsbedingungen
\Weq{}{7}{|x|\leqq R,\qquad -R\leqq y\leqq \alpha}
bestimmt ist, wird in unserer Fig.~2 durch das Segment $(PQ\alpha Q')$, das wir das Segment $(P,\alpha)$ nennen wollen, dargestellt. Wir bestimmen nun zunächst einen Werth $\eta$ von $y$ durch einen Schnitt $(\mathfrak A,\mathfrak B)$ folgendermaassen:

\FigLine{\Fig{2}}

Eine Zahl $\alpha$ zwischen $-R$ und $+R$ wird in $\mathfrak A$ aufgenommen, wenn die untere Grenze von $X$ in dem Segment $(P,\alpha)$ grösser als $g$ ist, und ein Werth $\beta$ wird in $\mathfrak B$ aufgenommen, wenn die untere Grenze von $X$ in dem Segment $(P,\beta)$ gleich $g$ ist. Dieser Schnitt $(\mathfrak A,\mathfrak B)$ definirt eine Zahl $\eta$ von der Eigenschaft, dass die untere Grenze von $X$ in dem Bereich $(P,y)$, wenn $y<\eta$ ist, grösser als $g$, und wenn $y>\eta$ ist, gleich $g$ ist.

Nun ist nach \Go{\Here-s-1-31}{\S.\,31}, VI
\[|f(\eta+iz)|\]
eine stetige Function von $z$ in dem Intervall
\Weq{}{8}{-\sqrt{R^2-\eta^2}\leqq z\leqq \sqrt{R^2-\eta^2},}
was in der Fig.~2 durch $M,M'$ bezeichnet ist.

Diese Function erhält also nach 3. für irgend einen Werth $\zeta$ von $z$ in diesem Intervall einen Minimumwerth $\gamma$, so dass, wenn
\[\xi=\eta+i\zeta\]
gesetzt wird,
\Weq{}{9}{|f(\xi)|=\gamma}
wird.

\NFolio{1}{125}Es ist nun ferner leicht einzusehen, dass $\gamma=g$ sein muss, denn da $g$ die untere Grenze aller Werthe von $X$ innerhalb $(R)$ ist, so kan $\gamma$\Sic{1x22} zunächst nicht kleiner als $g$ sein.

Es kann aber $\gamma$ auch nicht grösser als $g$ sein; denn alle Werthe, die $X$ auf der Strecke $MM'$ annimmt, sind $\geqq\gamma$; ist aber $\gamma>g$, so kann man eine Grösse $g'$ so annehmen, dass $\gamma>g'>g$ ist, und wegen der in \Go{\Here-s-1-31}{\S.\,31}, VI bewiesenen Stetigkeit von $X$ lassen sich die Zahlen $\alpha,\beta$ so bestimmen, dass
\[\alpha<\eta<\beta\]
und dass in dem ganzen Bereich $(P,\beta)-(P,\alpha)=(\alpha,\beta)$ ($QNN'Q'$ in der Fig.~2) $X$ grösser als $g'$ bleibt. Folglich ist die untere Grenze von $X$ in $(\alpha,\beta)$ grösser als $g$. Da nun die untere Grenze von $X$ in $(P,\alpha)$ grösser als $g$ ist, so ist sie auch in $(P,\beta)$, was aus $(P,\alpha)$ und $(\alpha,\beta)$ zusammengesetzt ist, grösser als $g$; $\beta$ gehört aber zu $\mathfrak B$, woraus ein Widerspruch mit der Definition von $\mathfrak B$ folgen würde.

Es bleibt also nur übrig, dass $\gamma=g$ ist, und der Satz 4. ist damit nachgewiesen, nämlich, dass es einen Werth $\xi$ im Inneren von $(R)$ giebt, für den
\[|f(\xi)|=g\]
ist, dass also $|f(x)|$ einen Minimumwerth erreicht. Wir beweisen nun:

5. \emph{Wenn $\alpha$ irgend ein Werth von $x$ ist, für den $f(\alpha)$ von Null verschieden ist, so lässt sich $h$ so annehmen, dass}
\Weq{}{10}{|f(\alpha+h)|<|f(\alpha)|}
\emph{ausfällt.}

Daraus folgt dann, dass, wenn $f(\xi)$ von Null verschieden wäre, $g$ nicht das Minimum der Function $|f(x)|$ sein könnte; da dies aber bewiesen ist, so muss
\Weq{}{11}{f(\xi)=0}
sein, und $\xi$ ist eine Wurzel der Gleichung $f(x)=0$. \emph{Der Fundamentalsatz wird also dann bewiesen sein}.

Beim Beweise von 5. machen wir Gebrauch von dem schon bewiesenen Satz (\Go{\Here-s-1-32}{\S.\,32}), dass eine reine Gleichung immer eine Wurzel hat.

Von den derivirten Functionen $f'(\alpha),f''(\alpha)\ldots$ können einige verschwinden; die letzte $f^{(n)}(\alpha)$, die gleich $\Pi(n)a_0$ ist, ist aber
\NFolio{1}{126}von Null verschieden; es mögen also $f'(\alpha),\Br f''(\alpha)\ldots\Br  f^{(m-1)}(\alpha)$ verschwinden, $f^{(m)}(\alpha)$ \emph{nicht} verschwinden. Wir haben dann nach \Go{\Here-s-1-13}{\S.\,13}
\Weq{e-1-38-12}{12}{f(\alpha+h)=f(\alpha)+\frac{h^m}{\Pi(m)}f^{(m)}(\alpha)
 +\frac{h^{m+1}}{\Pi(m+1)}f^{(m+1)}(\alpha)+\cdots}

Wir wählen, was nach \Go{\Here-s-1-31}{\S.\,31}, V stets möglich ist, eine positive Zahl $\varepsilon$ so, dass
\Weq{e-1-38-13}{13}{\left|\frac{h}{m+1}\frac{f^{(m+1)}(\alpha)}{f^{(m)}(\alpha)}
+\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}+\cdots\right|<1}
ist, sobald
\Weq{}{14}{|h|<\varepsilon,}
und einen positiven echten Bruch $\delta$ so, dass
\Weq{e-1-38-15}{15}{\delta |f(\alpha)|<\left|\frac{\varepsilon^m f^{(m)}(\alpha)}{\Pi(m)}\right|,}
was, wenn $f(\alpha)$ nicht verschwindet, gleichfalls möglich ist. Dann bestimmen wir (auf Grund von \Go{\Here-s-1-32}{\S.\,32}) $h$ aus der Gleichung
\Weq{e-1-38-16}{16}{\frac{h^m f^{(m)}(\alpha)}{\Pi(m)}=-\delta f(\alpha),}
woraus nach \Go{\Here-e-1-38-15}{(15)}
\[|h|<\varepsilon\]
folgt. Aus \Go{\Here-e-1-38-12}{(12)} ergiebt sich jetzt, wenn man für $h^m$ den Werth aus \Go{\Here-e-1-38-16}{(16)} setzt,
\[\begin{aligned}
 &f(\alpha+h)=(1-\delta)f(\alpha) \\
 &\quad-\delta f(\alpha)\left(\frac{h}{m+1}\frac{f^{(m+1)}(\alpha)}{f^{(m)}(\alpha)}
 +\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}\cdots\right)
\end{aligned}\]
also
\Weq{}{17}{\begin{aligned}
 &|f(\alpha+h)|\leqq|f(\alpha)|(1-\delta) \\
 &\quad+\delta\biggl|f(\alpha)\biggr|\frac{hf^{(m+1)}(\alpha)}{(m+1)f^{(m)}(\alpha)}
 +\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}\cdots\biggr|,
\end{aligned}\Sic{1x23}}
und wegen \Go{\Here-e-1-38-13}{(13)}
\Weq{}{18}{|f(\alpha+h)|<|f(\alpha)| \qquad \text{w.\,z.\,b.\,w.}}
Damit ist also der Beweis des Fundamentalsatzes beendigt.

\NextFolio{1}{127}\WSec{1}{39}{Algorithmus zur Berechnung der Wurzeln.}{Algorithmus zur Berechnung der Wurzeln.}
Der im vorigen Paragraphen gegebene Beweis für die Existenz einer Wurzel einer algebraischen Gleichung lässt zwar an Bündigkeit nichts zu wünschen übrig, er hat aber noch den Mangel, dass er nicht die Schritte erkennen lässt, wie man eine Wurzel durch ein convergentes Rechnungsverfahren berechnen kann. Wir fügen also noch die folgenden Betrachtungen hinzu, die diesem Mangel, wenn auch nur theoretisch, abzuhelfen bestimmt sind. Sie geben noch einen zweiten Beweis des Fundamentalsatzes, der in der Hauptsache von Lipschitz herrührt (Lehrbuch der Analysis, Bd.~I, \Go{\Here-s-1-61}{\S.\,61} ff.; eine Vereinfachung verdanke ich einer Mittheilung von Dedekind).

Wenn die beiden ganzen rationalen Functionen $f(x)$ und $f'(x)$ einen gemeinsamen Theiler haben, so kann dieser nach \Go{\Here-s-1-6}{\S.\,6} durch rationale Operationen gefunden und beseitigt werden. Wir dürfen also voraussetzen, dass $f(x)$ und $f'(x)$ keinen gemeinsamen Theiler haben, dass sie also für keinen Werth von $x$ beide zugleich verschwinden.

Wir setzen nun voraus, dass die Wurzelberechnung für eine Function $(n-1)^{\text{ten}}$ Grades schon gelungen sei, und nehmen demnach $f'(x)$ in lineare Factoren zerlegt an. Demnach sei, wenn
\Weq{}{1}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots,}
ist,
\Weq{e-1-39-2}{2}{\begin{aligned}
f'(x)&=nx^{n-1}+(n-1)a_1x^{n-2}\ldots \\
 &=n(x-\beta_1)(x-\beta_2)\cdots(x-\beta_{n-1}),
\end{aligned}}
worin die $\beta_1,\beta_2 \ldots\beta_{n-1}$ als bekannte Zahlen angesehen werden, die auch theilweise identisch sein können. Nach unserer Voraussetzung werden die absoluten Werthe
\Weq{}{3}{|f(\beta_1)|,\ |f(\beta_2)|,\ldots |f(\beta_{n-1})|,}
die wir mit
\Weq{}{4}{b_1,b_2\ldots b_{n-1}}
bezeichnen, alle von Null verschieden sein; wir wollen die Bezeichnung so gewählt annehmen, dass $b_1$ der kleinste unter ihnen
\NFolio{1}{128}sei, oder wenigstens keinen der anderen an Grösse übertrifft. Nach dem Satz 5., \Go{\Here-s-1-38}{\S.\,38} lässt sich dann ein Werth $\alpha$ von $x$ so bestimmen, dass der absolute Werth $a$ von $f(\alpha)$ kleiner als $b_1$ wird, also:
\Weq{}{5}{a<b_1\leqq b_2\leqq b_3\ldots\leqq b_{n-1}.}

Wir begrenzen nun ein Gebiet $G$ für die Variable $x$ derart, dass \emph{ausserhalb} dieses Gebietes der absolute Werth von $f(x)$ immer \emph{grösser} als $a$ ist, so dass $G$ alle Punkte $x$ enthält, in denen $|f(x)|<a$ ist (aber auch noch andere Punkte). Dies ist nach \Go{\Here-s-1-31}{\S.\,31}, IV dadurch möglich, dass wir vom Nullpunkt als Mittelpunkt einen die Punkte $\alpha,\Br \beta_1,\Br \beta_2 \ldots\Br \beta_{n-1}$ einschliessenden Kreis $(R)$ von hinlänglich grossem Radius $R$ legen und die Punkte $\beta_1,\beta_2 \ldots\beta_{n-1}$, in denen $|f(x)|$ ja grösser als $a$ ist, durch kreisförmige Hüllen von so kleinen aber nicht verschwindenden Radien $\varrho_1,\Br \varrho_2 \ldots\Br \varrho_{n-1}$ von diesem Kreise ausscheiden, dass im Inneren aller dieser Kreise $(\varrho_1),\Br (\varrho_2)\ldots\Br  (\varrho_{n-1})$ der absolute Werth $|f(x)|$ grösser als $a$ bleibt (\Go{\Here-s-1-31}{\S.\,31}, V). Dann umschliesst keiner dieser Kreise den Punkt $\alpha$, in dem $|f(x)|=a$ ist. Das von den Kreisen $(R),\Br (\varrho_1)\ldots\Br  (\varrho_{n-1})$ begrenzte zusammenhängende Flächenstück ist das Gebiet $G$.

\FigLine{\Fig{3}}

Wir bestimmen nun eine Zahlenreihe
\[\alpha,\alpha',\alpha'',\alpha'''\ldots\]
derart, dass die absoluten Werthe von $f(\alpha),\Br f(\alpha'),\Br f(\alpha'')\ldots$, die wir mit
\[a,a',a'',a'''\ldots\]
bezeichnen, immer \emph{abnehmen}. Die so bestimmten Punkte $\alpha,\alpha',\alpha''$ bleiben alle im \emph{Inneren des Gebietes} $G$, weil ja in ihnen $|f(x)|<a$ ist.

Wir bedienen uns dazu eines Verfahrens, ganz ähnlich dem zum Beweis des Satzes 5., \Go{\Here-s-1-38}{\S.\,38} angewandten, nur dadurch vereinfacht, dass $f'(\alpha)$ schon von Null verschieden ist. Wir setzen, indem wir unter $\delta$ einen noch näher zu bestimmenden, positiven, echten Bruch verstehen, in der Entwickelung
\Weq{}{6}{\Folio{1}{129}f(\alpha+h)=f(\alpha)+h f'(\alpha)+\frac{h^2}{1\cdot2}f''(\alpha)+\cdots}
\Weq{}{7}{\Tight h=-\delta\frac{f(\alpha)}{f'(\alpha)},}
und erhalten
\Weq{e-1-39-8}{8}{\begin{aligned}
 &f(\alpha+h)=(1-\delta)f(\alpha) \\
 &\quad+\delta^2\left\{\frac{f(\alpha)^2f''(\alpha)}{1\cdot2\cdot f'(\alpha)^2}
 -\frac{\delta}{1\cdot2\cdot3}\,\frac{f(\alpha)^3f'''(\alpha)}{f'(\alpha)^3}+\cdots\right\}.
\end{aligned}}

Nun ist nach \Go{\Here-e-1-39-2}{(2)}
\[f'(\alpha)=n(\alpha-\beta_1)(\alpha-\beta_2)\ldots(\alpha-\beta_{n-1}),\]
also, wenn wir die absoluten Werthe von $(\alpha-\beta_1),\Br (\alpha-\beta_2)\ldots\Br  (\alpha-\beta_{n-1})$ durch $r_1,r_2 \ldots r_{n-1}$ bezeichnen,
\[|f'(\alpha)|=nr_1r_2\ldots r_{n-1}.\]
Da nun $\alpha$ ausserhalb des um $\beta_1$ beschriebenen Kreises $\varrho_1$ liegt, so ist $r_1>\varrho_1,r_2>\varrho_2\ldots$ und folglich
\[|f'(\alpha)|>n\varrho_1\varrho_2\ldots\varrho_{n-1},\]
also $|f'(\alpha)|$ grösser als eine von der Lage von $\alpha$ innerhalb $G$ unabhängige positive Zahl $k$. Daraus ergiebt sich, dass man eine hinlänglich grosse positive Zahl $Q$, die gleichfalls von der Lage von $\alpha$ und von dem echten Bruch $\delta$ unabhängig ist, so wählen kann, dass
\Weq{e-1-39-9}{9}{\left|\frac{f(\alpha)^2f''(\alpha)}{1\cdot2\cdot f'(\alpha)^2}
 -\frac{\delta}{1\cdot2\cdot3}\,\frac{f(\alpha)^3f'''(\alpha)}{f'(\alpha)^3}+\cdots\right|<Q}
ist.

Man kann $Q$ erhalten, wenn man auf der linken Seite von \Go{\Here-e-1-39-9}{(9)} in den Nennern $f'(\alpha)$ durch $k$, $\delta$ durch $1$ und sonst alle Glieder durch ihre absoluten Werthe und endlich den absoluten Werth von $\alpha$ durch den grösseren Werth $R$ ersetzt, und die so gewonnene Zahl noch beliebig grösser macht. Dann ergiebt sich aber aus \Go{\Here-e-1-39-8}{(8)}
\Weq{e-1-39-10}{10}{|f(\alpha+h)|<(1-\delta)|f(\alpha)|+\delta^2Q.}

Nehmen wir nun $Q$ so gewählt an, dass für jedes $\alpha$ innerhalb $G$
\[2Q>|f(\alpha)|=a\]
ist, was mit der obigen Bestimmung offenbar verträglich ist, so können wir
\[\delta=\frac{a}{2Q},\qquad
h=-\frac{a f(\alpha)}{2Q f'(\alpha)}\]
\NFolio{1}{130}setzen und erhalten, wenn wir $\alpha+h$ mit $\alpha'$ bezeichnen,
\Weq{e-1-39-11}{11}{\alpha'=\alpha-\frac{a f(\alpha)}{2Q f'(\alpha)},}
und wenn wir $|f(\alpha')|$ mit $a'$ bezeichnen, nach \Go{\Here-e-1-39-10}{(10)}
\Weq{}{12}{a'<a\left(1-\frac{a}{4Q}\right).}

Wir leiten nun durch dasselbe Verfahren aus $\alpha',a'$ ein zweites Grössensystem $\alpha'',a''$ ab, dann aus $\alpha'',a''$ ein drittes $\alpha''',a'''$ u.\,s.\,f., und erhalten so für die Reihe abnehmender positiver Zahlen $a,a',a''\ldots$ die Ungleichungen
\Weq{e-1-39-13}{13}{\begin{aligned}
a'&<a\left(1-\frac{a}{4Q}\right) \\
a''&<a'\left(1-\frac{a'}{4Q}\right) \\
a'''&<a''\left(1-\frac{a''}{4Q}\right) \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}}
und beweisen nun, dass diese Zahlenreihe sich der Grenze Null nähert. Wäre dies nicht der Fall, so würde sich eine positive Zahl $\omega$ so angeben lassen, dass alle $a^{(\nu)}$ über $\omega$ bleiben; dann wären die Differenzen
\[\left(1-\frac{a}{4Q}\right),\quad
\left(1-\frac{a'}{4Q}\right),\quad
\left(1-\frac{a''}{4Q}\right)\cdots\]
alle kleiner, als der positive echte Bruch
\[\Theta=1-\frac{\omega}{4Q},\]
und aus \Go{\Here-e-1-39-13}{(13)} würde folgen
\[\begin{aligned}
a'&<a\Theta \\
a''&<a'\Theta \\
a'''&<a''\Theta \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot \\
a^{(\nu)}&<a^{(\nu-1)}\Theta,
\end{aligned}\]
woraus durch Multiplication
\Weq{}{14}{a^{(\nu)}<a\Theta^\nu.}
Darin aber liegt ein Widerspruch, da $\Theta^\nu$ mit unendlich wachsendem $\nu$ unendlich klein wird. Das so gewonnene Resultat drücken wir in der Gleichung aus
\Weq{}{15}{\Lim a^{(\nu)}=0.}

\NFolio{1}{131}Wenn wir die Ungleichungen \Go{\Here-e-1-39-13}{(13)} so schreiben
\[\begin{aligned}
a-a'&>\frac{a^2}{4Q} \\
a'-a''&>\frac{a'^2}{4Q} \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot \\
a^{(\nu-1)}-a^{(\nu)}&>\frac{a^{(\nu-1)2}}{4Q},
\end{aligned}\]
und sie dann von der $(\mu+1)^{\text{ten}}$ bis zur $(\nu+1)^{\text{ten}}$ addiren, so folgt
\[a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}
 <4Q\bigl(a^{(\mu)}-a^{(\nu+1)}\bigr),\]
also, wenn $\mu$ und $\nu$ zwei ins Unendliche wachsende Zahlen bedeuten,
\Weq{e-1-39-16}{16}{\Lim\bigl(a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}\bigr)=0.}

Für die Reihe der Zahlen $\alpha,\alpha',\alpha''\ldots$ ergiebt sich aus \Go{\Here-e-1-39-11}{(11)} das Bildungsgesetz
\Weq{}{17}{\begin{aligned}
\alpha-\alpha'&=\frac{a f(\alpha)}{2Q f'(\alpha)}, \\
\alpha'-\alpha''&=\frac{a' f(\alpha')}{2Q f'(\alpha')}, \\
\cdot\ \cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\alpha^{(\nu-1)}-\alpha^{(\nu)}&=
\frac{a^{(\nu-1)} f(\alpha^{(\nu-1)})}{2Q f'(\alpha^{(\nu-1)})}.
\end{aligned}}

Wenn man eine beliebige Anzahl dieser Gleichungen [von der $(\mu+1)^{\text{ten}}$ bis zur $(\nu+1)^{\text{ten}}$] addirt, so folgt
\Weq{}{18}{\alpha^{(\mu)}-\alpha^{(\nu+1)}=
\frac{a^{(\mu)}f(\alpha^{(\mu)})}{2Q f'(\alpha^{(\mu)})}+\cdots+
\frac{a^{(\nu)}f(\alpha^{(\nu)})}{2Q f'(\alpha^{(\nu)})}.}

Daraus ergiebt sich, da die sämmtlichen
\[|f'(\alpha)|>k\]
sind, für den absoluten Werth dieser Differenz
\Weq{}{19}{|\alpha^{(\mu)}-\alpha^{(\nu+1)}|<
\frac{a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}}{2Qk},}
also mit Hülfe von \Go{\Here-e-1-39-16}{(16)}
\Weq{}{20}{\Lim|\alpha^{(\mu)}-\alpha^{(\nu+1)}|=0.}

Damit ist ausgedrückt (nach dem in der Einleitung erklärten Begriff der Zahlenreihe, \Go{\Here-f-1-15}{S.~15}), dass sich die Zahlen $\alpha,\alpha',\alpha''\ldots$ einer bestimmten Grenze nähern, die wir mit $\xi$ bezeichnen wollen.
\NFolio{1}{132}Aus der Stetigkeit der Function $f(x)$ folgt aber dann leicht, dass $f(\xi)=0$ sein muss; denn wäre $|f(\xi)|>0$, so könnten, da die $\alpha^{(\nu)}$ dem Werthe $\xi$ beliebig nahe kommen, die absoluten Werthe $a^{(\nu)}$ von $f(\alpha^{(\nu)})$ nicht unter jeden positiven Werth heruntersinken, was wir doch von ihnen nachgewiesen haben.

\WSec{1}{40}{Stetigkeit der Wurzeln.}{Stetigkeit der Wurzeln.}
Wir beschliessen diesen Abschnitt mit dem Beweis des Satzes:

\emph{Die Wurzeln einer algebraischen Gleichung sind stetige Functionen der Coëfficienten.}

Wir haben zunächst die Bedeutung dieses Satzes zu erklären.

Es sei
\Weq{}{1}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots}
eine ganze rationale Function von $x$ vom $n^{\text{ten}}$ Grade. Nach dem, was in den vorangegangenen Paragraphen bewiesen ist, lässt sich $f(x)$ in $n$ lineare Factoren zerlegen, die zum Theil einander gleich sein können. Wir setzen, indem wir gleiche Factoren zusammenfassen und die Wurzeln mit $\alpha,\beta,\gamma \ldots$ bezeichnen,
\Weq{e-1-40-2}{2}{f(x)=(x-\alpha)^a(x-\beta)^b(x-\gamma)^c\ldots,}
worin $a,b,c \ldots$ ganze positive Zahlen sind, deren Summe gleich $n$ ist.

Die Wurzeln $\alpha,\beta,\gamma \ldots$ werden sich mit den Coëfficienten $a_1,a_2,a_3 \ldots$ ändern, auch der Grad ihrer Vielfachheit kann ein anderer werden.

Wir bezeichnen die Aenderungen von $a_1,a_2 \ldots$ mit $\varepsilon_1,\varepsilon_2 \ldots$ und setzen
\Weq{}{3}{\varphi(x)=\varepsilon_1x^{n-1}+\varepsilon_2x^{n-2}+\cdots}
\Weq{e-1-40-4}{4}{\Tight f(x)+\varphi(x)=f_1(x).}

Wir umgeben die Punkte $\alpha,\beta,\gamma \ldots$ mit Gebieten von beliebiger Kleinheit, jedoch so, dass diese Gebiete sich gegenseitig ausschliessen, etwa dadurch, dass wir die Punkte $\alpha,\beta,\gamma \ldots$ durch Kreisperipherien mit den Radien $\varrho,\varrho',\varrho'' \ldots$ einschliessen, und bezeichnen diese Gebiete durch $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$

\NFolio{1}{133}Wenn die absoluten Werthe von $\varepsilon_1,\varepsilon_2 \ldots$ \emph{unter} hinlänglich kleinen Werthen liegen, so können wir von der Function $f_1(x)$ zunächst beweisen,
\begin{center}
\emph{dass sie keine Wurzeln ausserhalb der Gebiete $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$ hat},
\end{center}
und zweitens,
\begin{center}
\emph{dass die Anzahl der Wurzeln von $f_1(x)$ innerhalb $(\varrho)$ genau $a$, innerhalb $(\varrho')$ genau $b$, innerhalb $(\varrho'')$ genau $c$ u.\,s.\,f. beträgt}.
\end{center}

Bei dem letzten Theil des Satzes ist aber zu beachten, dass, wenn $f_1(x)$ mehrfache Wurzeln hat, diese nach ihrer Vielfachheit gezählt werden müssen.

Wir construiren nach \Go{\Here-s-1-31}{\S.\,31}, IV in der Ebene $x$ einen Kreis mit dem Radius $R$ und dem Nullpunkt als Mittelpunkt, der die Gebiete $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$ einschliesst, so dass ausserhalb dieses Kreises keine Wurzeln von $f_1(x)$ mehr liegen, und bezeichnen das innerhalb dieses Kreises, aber ausserhalb $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$ liegende Gebiet mit $G$. Es ist dazu noch zu bemerken, dass $R$ von den $\varepsilon_1,\varepsilon_2 \ldots$ unabhängig angenommen werden kann, so lange für die absoluten Werthe dieser Grössen eine bestimmte obere Grenze festgesetzt wird.

\FigLine{\Fig{4}}

Ist nun $x$ ein Punkt des Gebietes $G$, so ist der absolute Werth von $x-\alpha$ grösser als $\varrho$, und mithin nach \Go{\Here-e-1-40-2}{(2)}
\Weq{}{5}{|f(x)|>\varrho^a\varrho'^b\varrho''^c\ldots}

Ist nun $\alpha_1$ eine Wurzel von $f_1(x)$, so folgt aus \Go{\Here-e-1-40-4}{(4)}
\Weq{}{6}{f(\alpha_1)=-\varphi(\alpha_1),}
und $\alpha_1$ kann daher nicht in dem Gebiete $G$ liegen, wenn man dafür sorgt, dass innerhalb $G$ überall
\Weq{e-1-40-7}{7}{|\varphi(x)|<\varrho^a\varrho'^b\varrho''^c\ldots,}
was durch genügende Verkleinerung der oberen Grenze von $\varepsilon_1,\varepsilon_2 \ldots$ immer möglich ist. Hiermit ist der erste Theil unserer Behauptung erwiesen, dass, wenn die Ungleichung \Go{\Here-e-1-40-7}{(7)} befriedigt ist, keine Wurzeln von $f_1(x)$ ausserhalb der Gebiete $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$ liegen.

\NFolio{1}{134}Um den zweiten Theil zu beweisen, setzen wir
\Weq{e-1-40-8}{8}{f(x)=\psi(x)(x-\alpha)^a,}
\Weq{}{9}{\Tight \psi(x)=(x-\beta)^b(x-\gamma)^c\ldots}

Wir wählen nun eine positive Zahl $A$, die aber von $\varrho$ unabhängig sein soll, so dass, so lange $x$ im Inneren oder an der Peripherie des Gebietes $(\varrho)$ liegt,
\Weq{e-1-40-10}{10}{|\psi(x)|>A,\qquad (\text{für } |x-\alpha|\leqq \varrho)}
bleibt. Eine solche Zahl erhalten wir z.\,B., wenn wir $l$ gleich der Hälfte des kleinsten unter den Abständen $(\alpha,\beta),\Br (\alpha,\gamma)\ldots$ annehmen und
\[A=l^{b+c+\cdots}\]
setzen; dann ist die in \Go{\Here-e-1-40-10}{(10)} ausgedrückte Forderung wenigstens so lange erfüllt, als $\varrho$ kleiner als $l$ ist. Ist nur ein einziger Punkt $\alpha$ vorhanden, so ist $\psi(x)=1$ zu setzen, und für $A$ kann jeder beliebige echte Bruch gesetzt werden.

Es seien nun $\alpha_1,\alpha_2 \ldots$ die Wurzeln von $f_1(x)$ innerhalb $(\varrho)$, und $a_1,a_2 \ldots$ die Grade ihrer Vielfachheit, und $\beta_1,\beta_2 \ldots$, $b_1,b_2 \ldots$, $\gamma_1,\gamma_2 \ldots$, $c_1,c_2 \ldots$ sollen dieselbe Bedeutung für die Gebiete $(\varrho'),(\varrho'')\ldots$ haben; es ist dann
\Weq{}{11}{n=a_1+a_2+
\cdots+b_1+b_2+\cdots+c_1+c_2+\cdots,}
da die Gesammtzahl aller Wurzeln gleich $n$ sein muss. Die Function $f_1(x)$ lässt sich dann so darstellen:
\Weq{e-1-40-12}{12}{f_1(x)=\psi_1(x)(x-\alpha_1)^{a_1}(x-\alpha_2)^{a_2}\ldots,}
worin
\Weq{}{13}{\begin{aligned}
\psi_1(x)=(x-\beta_1)^{b_1}(x-\beta_2)^{b_2}\ldots& \\
 (x-\gamma_1)^{c_1}(x-\gamma_2)^{c_2}\ldots&
\end{aligned}}

Nun können wir eine von $\varrho,\varrho',\varrho''$ unabhängige positive Zahl $B$ bestimmen, so dass, so lange $x$ innerhalb oder an der Grenze von $(\varrho)$ bleibt
\Weq{}{14}{|\psi_1(x)|<B \qquad (\text{für } |x-\alpha|\leqq \varrho).}

Wir können z.\,B. eine Grösse $L$ wählen, die grösser ist als die doppelte Entfernung des Punktes $\alpha$ von einem der Punkte $\beta,\gamma \ldots$ und jedenfalls grösser als $1$ und dann
\[B>L^n\]
annehmen.

Nun folgt aus \Go{\Here-e-1-40-4}{(4)}
\Weq{}{15}{|f(x)|<|f_1(x)|+|\varphi(x)|,\Sic{1x24}}
\NFolio{1}{135}also nach \Go{\Here-e-1-40-8}{(8)} und \Go{\Here-e-1-40-12}{(12)}
\Weq{e-1-40-16}{16}{|\psi(x)|\cdot|x-\alpha|^a<|\psi_1(x)|\cdot|x-\alpha_1|^{a_1}\cdot|x-\alpha_2|^{a_2}\cdots+|\varphi(x)|,}
und wenn wir nun $x$ \emph{auf} der Peripherie von $\varrho$ annehmen, also
\[|x-\alpha|=\varrho\]
setzen, so ist
\[|x-\alpha_1|<2\varrho,
\qquad |x-\alpha_2|<2\varrho  \ldots\]
folglich nach \Go{\Here-e-1-40-10}{(10)} und \Go{\Here-e-1-40-16}{(16)}
\Weq{e-1-40-17}{17}{\varrho^a A <(2\varrho)^{a_1+a_2+\cdots}B+|\varphi(x)|.}

Wir wollen nun die oberen Grenzen für die Coëfficienten $\varepsilon_1,\varepsilon_2 \ldots$ von $\varphi$ so klein annehmen, dass
\[|\varphi(x)|<\varrho^aA'\]
wird, worin $A'$ eine Zahl bedeutet, die kleiner als $A$ ist; dann folgt aus \Go{\Here-e-1-40-17}{(17)}
\Weq{}{18}{A-A'<2^a\varrho^{-a+a_1+a_2+\cdots}B.\Sic{1x25}}

Dies aber würde für ein hinreichend kleines $\varrho$ nicht mehr möglich sein, wenn $a$ grösser als die Summe\Sic{1x26} $a_1+a_2+\cdots$ wäre. Es folgt also
\Weq{}{19}{a\leqq a_1+a_2+\cdots\Sic{1x27}}

Ebenso lässt sich beweisen, dass
\Weq{}{20}{\begin{aligned}
b&\leqq b_1+b_2+\cdots \\
c&\leqq c_1+c_2+\cdots \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}}
sein muss. Da aber die Summen der linken Seiten sowohl als der rechten in den Ungleichungen (20), (21)\Sic{1x28} gleich $n$ sein müssen,
so können nur die Gleichheitszeichen bestehen, also:
\[\begin{aligned}
a&=a_1+a_2+\cdots \\
b&=b_1+b_2+\cdots \\
c&=c_1+c_2+\cdots \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}\]
wodurch auch der zweite Theil unseres Satzes bewiesen ist.

Wir wollen dem bewiesenen Satze noch folgende, auf den Fall mehrfacher Wurzeln bezügliche Bemerkung beifügen.

Die nothwendige und hinreichende Bedingung dafür, dass $f(x)=0$ überhaupt mehrfache Wurzeln habe, ist die, dass $f(x)$ und $f'(x)$ einen gemeinsamen Factor haben. Wenn man also nach den im ersten Abschnitt entwickelten Principien den Algorithmus
\NFolio{1}{136}des grössten gemeinsamen Theilers auf diese beiden Functionen anwendet, so erhält man die Bedingung gemeinsamer Factoren daraus, dass man den letzten constanten Rest gleich Null setzt in Gestalt einer Gleichung zwischen den Coëfficienten:
\[F(a_1,a_2\ldots a_n)=0,\]
worin $F$ eine ganze rationale Function der Argumente $a_1,a_2 \ldots a_n$ ist, die die \emph{Discriminante} von $f$ heisst, deren Eigenschaften und Bildungsweise im nächsten Abschnitt noch eingehender behandelt werden soll; jedenfalls kann, da es überhaupt Gleichungen $n^{\text{ten}}$ Grades ohne mehrfache Wurzeln giebt, $F$ nicht identisch verschwinden.

Betrachten wir also jetzt
\[F(a_1+\varepsilon_1,a_2+\varepsilon_2 \ldots a_n+\varepsilon_n),\]
so wird auch diese Function, wenn die $a_1,a_2 \ldots a_n$ bestimmte, die $\varepsilon_1,\Br \varepsilon_2 \ldots\Br \varepsilon_n$ aber unbestimmte Zahlen sind, nicht identisch verschwinden, und man kann über die $\varepsilon$ so verfügen, dass ihr Werth von Null verschieden ausfällt, auch dann noch, wenn für die absoluten Werthe der $\varepsilon$ eine beliebige \Example{110}obere Grenze festgesetzt ist\footnote{Dies wird erst später streng begründet werden. Wir setzen es bei diesen vorläufigen Bemerkungen, auf die weiter keine Schlüsse gegründet werden, einstweilen voraus.}.

Man sieht also aus diesen Betrachtungen, wie eine $a$-fache Wurzel $\alpha$ von $f(x)$ bei stetiger Veränderung der Coëfficienten in $a$ einfache Wurzeln auseinander strahlt, so dass man auch von diesem Gesichtspunkte berechtigt ist, die $a$-fache Wurzel als durch das Zusammenfallen von $a$ einfachen Wurzeln entstanden zu betrachten.

Nehmen wir den Coëfficienten der höchsten Potenz von $x$ nicht gleich $1$ an, untersuchen also die Gleichung in der Form
\Weq{e-1-40-21}{21}{a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n=0,}
so sind, wenn $a_n=0$ ist, eine oder mehrere der Wurzeln gleich Null, und die Gleichung \Go{\Here-e-1-40-21}{(21)} lässt sich durch $x$ oder eine höhere Potenz von $x$ dividiren, wodurch eine Gleichung von entsprechend niedrigerem Grade entsteht, in der das letzte Glied von Null verschieden ist. Wir wollen also von vornherein $a_n$ von Null verschieden annehmen und nun in \Go{\Here-e-1-40-21}{(21)}
\Weq{}{22}{x=\frac1y}
\NFolio{1}{137}setzen. Durch Multiplication mit $y^n$ und Division mit $a_n$ geht dann \Go{\Here-e-1-40-21}{(21)} über in
\Weq{e-1-40-23}{23}{y^n+\frac{a_{n-1}}{a_n}y^{n-1}+\cdots+\frac{a_1}{a_n}y+\frac{a_0}{a_n}=0,}
und wir können auf die Wurzeln dieser Gleichung den vorhin ausgesprochenen Satz anwenden, indem wir $a_0=0$ annehmen, so dass eine der Wurzeln von \Go{\Here-e-1-40-23}{(23)} verschwindet. Wir erlangen so den Satz:

Man kann in der Gleichung \Go{\Here-e-1-40-21}{(21)} $a_0$ so klein annehmen, dass eine ihrer Wurzeln über alle Grenzen gross wird, während die anderen sich beliebig wenig von den Wurzeln der Gleichung $(n-1)^{\text{ten}}$ Grades
\[a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n=0\]
unterscheiden.

Man drückt \emph{das auch so aus, dass mit verschwindendem $a_0$ eine der Wurzeln von \Go{\Here-e-1-40-21}{(21)} unendlich wird}.

Wenn auch noch $a_1$ oder $a_1$ und $a_2$ u.\,s.\,f. verschwinden, so werden zwei oder drei Wurzeln unendlich.

Es rechtfertigt sich hierdurch der bisweilen gebrauchte Ausdruck, dass eine Gleichung $n^{\text{ten}}$ Grades durch Unendlichwerden einer Wurzel in eine Gleichung $(n-1)^{\text{ten}}$ Grades übergehe.

\UnitStart{c-1-4}{1}{Abschnitt 4. Symmetrische Functionen.}{Band I, Abschnitt 4}
\NextFolio{1}{138}\ChapterHead{Vierter Abschnitt.}{Symmetrische Functionen.}
\WSec{1}{41}{Begriff der symmetrischen Functionen. Symmetrische Grundfunctionen.}{Begriff der symmetrischen Functionen. Symmetrische Grundfunctionen.}
Wir betrachten in diesem Abschnitt \emph{ganze Functionen} beliebigen Grades von einer beliebigen Anzahl, $n$, von Veränderlichen
\[\alpha_1,\alpha_2\ldots\alpha_n.\]

Eine solche Function heisst \emph{symmetrisch}, \emph{wenn sie ungeändert bleibt, wenn die Variablen $\alpha_1,\alpha_2\ldots\alpha_n$ einer beliebigen Permutation unterworfen werden,} und solche symmetrische Functionen sind es, deren Eigenschaften und Bildungsgesetze wir jetzt genauer kennen lernen müssen.

Damit eine Function $\Phi(\alpha_1,\alpha_2\ldots\alpha_n)$ symmetrisch sei, ist es genügend, dass sie sich bei der Vertauschung von je zweien der Argumente $\alpha_1,\alpha_2\ldots\alpha_n$ nicht ändere, weil nach \Go{\Here-s-1-18}{\S.\,18} alle Permutationen durch eine Reihe von Transpositionen gebildet werden können.

Die Function $\Phi$ wird im Allgemeinen nicht homogen sein, sondern Glieder verschiedener Dimension enthalten; wenn man aber alle Glieder gleicher Dimension zusammenfasst, so lässt sich jedes $\Phi$ durch eine Summe \emph{homogener} Functionen verschiedener Grade darstellen, und wenn $\Phi$ symmetrisch sein soll, so muss jeder homogene Bestandtheil eines bestimmten Grades für sich symmetrisch sein, da durch die Permutationen der Variablen die Dimensionen der Glieder nicht geändert werden.

\NFolio{1}{139}Wir können uns hiernach auf die Betrachtung \emph{homogener, symmetrischer Functionen} beschränken, aus denen alle anderen sich zusammensetzen lassen.

Hiernach ist es leicht, die allgemeine Form einer symmetrischen Function anzugeben. Wir erhalten sie, wenn wir in einem Gliede einer solchen Function
\[\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n}\]
(ähnlich wie bei der Bildung der Determinanten) die unteren Indices auf alle mögliche Art permutiren und die Summe aller so gebildeten Glieder nehmen. Eine solche Function können wir einen \emph{Elementarbestandtheil} einer symmetrischen Function nennen. Nehmen wir mehrere solche Elementarbestandtheile, multipliciren sie mit beliebigen, von den $\alpha$ unabhängigen Factoren und addiren sie, so erhalten wir die allgemeinste symmetrische Function. Die Anzahl der Glieder eines dieser Elementarbestandtheile ist, wenn die Exponenten $\nu_1,\nu_2\ldots\nu_n$ alle von einander verschieden sind, $\Pi(n)$; wenn aber ein und derselbe Exponent $\nu$ mehrmals vorkommt, so hat man die Permutationen, die keine verschiedenen Glieder geben, wegzulassen. Es ist z.\,B. bei drei Veränderlichen, wenn $\nu_1,\nu_2,\nu_3$ verschieden sind, ein Elementarbestandtheil:
\[\begin{aligned}
 &\alpha_1^{\nu_1}\alpha_2^{\nu_2}\alpha_3^{\nu_3}
+\alpha_1^{\nu_1}\alpha_3^{\nu_2}\alpha_2^{\nu_3}
+\alpha_2^{\nu_1}\alpha_1^{\nu_2}\alpha_3^{\nu_3}
+\alpha_2^{\nu_1}\alpha_3^{\nu_2}\alpha_1^{\nu_3}\\
 &\qquad+\alpha_3^{\nu_1}\alpha_1^{\nu_2}\alpha_2^{\nu_3}
+\alpha_3^{\nu_1}\alpha_2^{\nu_2}\alpha_1^{\nu_3},
\end{aligned}\]
wenn aber $\nu_3=\nu_2$ ist
\[\alpha_1^{\nu_1}\alpha_2^{\nu_2}\alpha_3^{\nu_2}
+\alpha_2^{\nu_1}\alpha_1^{\nu_2}\alpha_3^{\nu_2}
+\alpha_3^{\nu_1}\alpha_1^{\nu_2}\alpha_2^{\nu_2}.\]

Das einfachste Beispiel einer symmetrischen Function ist die Summe der Variablen
\[\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n.\]
Ebenso gehört das Product $\alpha_1\alpha_2\ldots\alpha_n$ dazu.

Diese beiden sind die extremen Fälle einer Reihe von symmetrischen Functionen, die wir die \Example{151}\emph{symmetrischen Grundfunctionen} nennen und folgendermaassen erhalten.

Das Product
\Weq{}{1}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n)}
ist, was auch $x$ sein mag, wenn nur $x$ von den $\alpha$ unabhängig ist, eine symmetrische Function von $\alpha_1,\alpha_2\ldots\alpha_n$. Wenn wir also die Multiplication der einzelnen Factoren ausführen und
\NFolio{1}{140}nach Potenzen von $x$ ordnen, so sind die Coëfficienten der einzelnen Potenzen von $x$ gleichfalls symmetrische Functionen. Denn sie ändern sich bei der Vertauschung der $\alpha$ ebenso wenig wie die Function $f(x)$, (\Go{\Here-s-1-1}{\S.\,1}.) Wir setzen
\Weq{}{2}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n.}

Die Functionen $a_1,a_2\ldots a_n$ sind die Coëfficienten der algebraischen Gleichung, deren Wurzeln $\alpha_1,\alpha_2\ldots\alpha_n$ sind. Sie werden die \emph{symmetrischen Grundfunctionen} genannt. Diese symmetrischen Grundfunctionen haben wir schon im \Go{\Here-s-1-7}{\S.\,7} gebildet; es ist, wie wir uns erinnern, $a_1$ die mit negativem Zeichen genommene Summe der $\alpha$, $a_2$ die Summe der Producte zu zweien, $a_3$ die mit negativem Zeichen genommene Summe der Producte zu dreien u.\,s.\,f., endlich $a_n$ das Product sämmtlicher $\alpha$, mit positivem oder negativem Zeichen, je nachdem $x$ gerade\Sic{1x29} oder ungerade ist.
Wir setzen abkürzend
\Weq{}{3}{\begin{aligned}
a_1&=-\sum\alpha_1 \\
a_2&=+\sum\alpha_1\alpha_2 \\
a_3&=-\sum\alpha_1\alpha_2\alpha_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
a_n&=\pm\alpha_1\alpha_2\ldots\alpha_n.
\end{aligned}}

Das Ziel unserer Betrachtungen ist der Beweis des Hauptsatzes, \emph{dass alle symmetrischen Functionen der $\alpha$ sich rational durch die Grundfunctionen ausdrücken lassen.}

\WSec{1}{42}{\Example{123}Die Potenzsummen.}{Die Potenzsummen.}
Wir beschäftigen uns zunächst mit einer anderen speciellen Art symmetrischer Functionen, den \emph{Potenzsummen}. Bedeutet nämlich $\nu$ irgend einen ganzzahligen positiven Exponenten, so gehört
\Weq{e-1-42-1}{1}{s_\nu=\alpha_1^\nu+\alpha_2^\nu+\cdots+\alpha_n^\nu}
offenbar zu den symmetrischen Functionen, und $s_\nu$ wird die $\nu^{\text{te}}$ Potenzsumme genannt. Wir wollen Formeln ableiten, nach denen die Potenzsummen durch die Grundfunctionen ausdrückbar sind.

Wir bezeichnen in der Folge immer, wenn $\varphi(x)$ irgend eine Function von $x$ ist, mit
\[S[\varphi(\alpha)]\]
\NFolio{1}{141}die Summe, die wir erhalten, wenn $x$ in $\varphi(x)$ durch jede der Variablen $\alpha_1,\alpha_2\ldots\alpha_n$ ersetzt und die so gebildeten Functionen addirt werden, also
\[S[\varphi(\alpha)]=\varphi(\alpha_1)+\varphi(\alpha_2)+\cdots+\varphi(\alpha_n).\]
Hiernach ist z.\,B.
\[S(\alpha^\nu)=s_\nu\]
die $\nu^{\text{te}}$ Potenzsumme.

Wir dividiren nun $f(x)$ nach \Go{\Here-s-1-4}{\S.\,4} durch eine beliebige lineare Function $x-\alpha$ und erhalten
\Weq{e-1-42-2}{2}{\begin{aligned}
\frac{f(x)}{x-\alpha}=x^{n-1}+f_1(\alpha)x^{n-2}+f_2(\alpha)x^{n-3}+\cdots+f_{n-1}(\alpha)& \\
 {}+\frac{f(\alpha)}{x-\alpha},&
\end{aligned}}
worin [\Go{\Here-e-1-4-8}{\S.\,4, (8)}]:
\Weq{e-1-42-3}{3}{\begin{aligned}
f_1(\alpha)&=\alpha+a_1 \\
f_2(\alpha)&=\alpha^2+a_1\alpha+a_2 \\
f_3(\alpha)&=\alpha^3+a_1\alpha^2+a_2\alpha+a_3 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
f_{n-1}(\alpha)&=\alpha^{n-1}+a_1\alpha^{n-2}+a_2\alpha^{n-3}+\cdots+a_{n-1}.
\end{aligned}}

Wir setzen in \Go{\Here-e-1-42-2}{(2)} für $\alpha$ jede der Grössen $\alpha_1,\alpha_2\ldots\alpha_n$, wodurch $f(\alpha)=0$ wird und bilden die Summe $S$.

Die linke Seite ergiebt dann nach \Go{\Here-e-1-14-11}{\S.\,14, (11)}
\Weq{e-1-42-4}{4}{\begin{aligned}
S\left(\frac{f(x)}{x-\alpha}\right)&=f'(x) \\
 &=nx^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots+a_{n-1}
\end{aligned}}
während die rechte Seite
\Weq{e-1-42-5}{5}{n x^{n-1}+x^{n-2}S[f_1(\alpha)]+x^{n-3}S[f_2(\alpha)]+\cdots+S[f_{n-1}(\alpha)]}
wird, und die Vergleichung der Coëfficienten gleicher Potenzen von $x$ in \Go{\Here-e-1-42-4}{(4)} und \Go{\Here-e-1-42-5}{(5)} ergiebt
\Weq{e-1-42-6}{6}{\begin{aligned}
S[f_1(\alpha)]&=(n-1)a_1 \\
S[f_2(\alpha)]&=(n-2)a_2 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot \\
S[f_{n-1}(\alpha)]&=a_{n-1}.
\end{aligned}}
Es ist aber nach \Go{\Here-e-1-42-1}{(1)} und \Go{\Here-e-1-42-3}{(3)}
\[\begin{aligned}
S[f_1(\alpha)]&=s_1+na_1 \\
S[f_2(\alpha)]&=s_2+a_1s_1+na_2 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
S[f_{n-1}(\alpha)]&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+na_{n-1},
\end{aligned}\]
\NFolio{1}{142}und demnach erhält man aus \Go{\Here-e-1-42-6}{(6)} das folgende von Newton herrührende Formelsystem\footnote{Newton, Arithmetica universalis, edit. 's Gravesande, p.~592.}:
\Weq{e-1-42-7}{7}{\begin{aligned}
 0&=s_1+a_1 \\
 0&=s_2+a_1s_1+2a_2 \\
 0&=s_3+a_1s_2+a_2s_1+3a_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
 0&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+(n-1)a_{n-1}.
\end{aligned}}

Dies Formelsystem lässt sich aber noch weiter fortsetzen; denn da
\[S[f(\alpha)]=0,\qquad S[\alpha f(\alpha)]=0,\qquad S[\alpha^2 f(\alpha)]=0\ldots\]
ist, so folgt
\Weq{e-1-42-8}{8}{\begin{aligned}
 0&=s_n+a_1s_{n-1}+a_2s_{n-2}+\cdots+na_n \\
 0&=s_{n+1}+a_1s_n+a_2s_{n-1}+\cdots+a_ns_1 \\
 0&=s_{n+2}+a_1s_{n+1}+a_2s_n+\cdots+a_ns_2 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}}

Durch die Formeln \Go{\Here-e-1-42-7}{(7)}, \Go{\Here-e-1-42-8}{(8)} ist nun die Aufgabe gelöst, der Reihe nach die Functionen $s_1,s_2,s_3\ldots$ bis zu beliebiger Höhe als ganze rationale Functionen der symmetrischen Grundfunctionen darzustellen, z.\,B.:
\Weq{}{9}{\begin{aligned}
s_1&=-a_1 \\
s_2&=+a_1^2-2a_2 \\
s_3&=-a_1^3+3a_1a_2-3a_3 \\
s_4&=+a_1^4-4a_1^2a_2+4a_1a_3+2a_2^2-4a_4 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}}
und die Bildungsweise dieser Ausdrücke zeigt, dass die Coëfficienten in diesen Darstellungen \emph{ganze Zahlen} sind.

Man kann auch umgekehrt mittelst der Formeln \Go{\Here-e-1-42-7}{(7)} und \Go{\Here-e-1-42-8}{(8)} die symmetrischen Grundfunctionen $a_1,a_2,a_3\ldots$ rational durch die Potenzsummen $s_1,s_2,s_3\ldots$ ausdrücken. Diese Darstellung ist aber insofern weit weniger einfach, als die Coëfficienten nicht ganze, sondern gebrochene Zahlen sind, z.\,B.
\Weq{}{10}{\begin{aligned}
a_1&=-s_1 \\
 2a_2&=+s_1^2-s_2 \\
 6a_3&=-s_1^3+3s_1s_2-2s_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}}

\NFolio{1}{143}Man kann das Formelsystem \Go{\Here-e-1-42-8}{(8)} auch nach der entgegengesetzten Richtung fortsetzen, wenn man die Gleichungen
\[S[\alpha^{-1}f(\alpha)]=0,\qquad
S[\alpha^{-2}f(\alpha)]=0\ldots\]
bildet. Man erhält dadurch ein Mittel, um die Potenzsummen $s_\nu$ auch für negative Exponenten $\nu$ durch die Grundfunctionen auszudrücken. Diese Summen der negativen Potenzen gehören gleichfalls zu den symmetrischen Functionen, wenn auch nicht mehr zu den \emph{ganzen}, sondern zu den \emph{gebrochenen}. Sie gehen erst durch Multiplication mit Potenzen des Productes $\alpha_1\alpha_2\ldots\alpha_n$ in ganze Functionen über. Der Vollständigkeit wegen setzen wir die zwei ersten dieser Formeln hierher:
\Weq{}{11}{\begin{aligned}
 0&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+na_{n-1}+a_ns_{-1} \\
 0&=s_{n-2}+a_1s_{n-3}+a_2s_{n-4}+\cdots+a_{n-1}s_{-1}+a_ns_{-2},
\end{aligned}}
die sich nach \Go{\Here-e-1-42-7}{(7)} auch so darstellen lassen:
\[a_{n-1}+a_ns_{-1}=0,\qquad 2a_{n-2}+a_{n-1}s_{-1}+a_ns_{-2}=0.\]

\WSec{1}{43}{Beweis des Hauptsatzes für zwei Variable.}{Beweis des Hauptsatzes für zwei Variable.}
Wir gehen nunmehr zum Beweis des Fundamentalsatzes der Theorie der symmetrischen Functionen über, dass sie alle rational durch die symmetrischen Grundfunctionen ausdrückbar sind. Da wir die vollständige Induction als Beweismittel anwenden, so leiten wir den Satz zunächst unter der Voraussetzung ab, dass nur zwei unabhängige Veränderliche $\alpha,\beta$ gegeben seien, aber auf einem Wege, der zugleich für den allgemeinen Beweis den leitenden Gedanken hervortreten lassen wird.

Wir bezeichnen die symmetrischen Grundfunctionen mit
\Weq{e-1-43-1}{1}{a=-(\alpha+\beta),\qquad b=\alpha\beta}
und setzen demgemäss
\Weq{}{2}{f(x)=(x-\alpha)(x-\beta)=x^2+ax+b.}

Es sei nun $S(\alpha,\beta)$ irgend eine ganze rationale und symmetrische Function von $\alpha$ und $\beta$. Wir können für $\beta$ aus \Go{\Here-e-1-43-1}{(1)} den Werth $-(a+\alpha)$ einsetzen und erhalten, wenn wir nach Potenzen von $\alpha$ ordnen,
\Weq{e-1-43-3}{3}{\begin{aligned}
S(\alpha,\beta)=S(\alpha,-a-\alpha)=A_0\alpha^m+A_1\alpha^{m-1}& \\
 {}+\cdots+A_{m-1}\alpha+A_m,&
\end{aligned}}
\NFolio{1}{144}worin die Coëfficienten $A_0,A_1\ldots A_m$ nur von $a$ und von den in $S$ etwa noch vorkommenden Coëfficienten abhängen. Wir bemerken aber ausdrücklich, dass, wenn in $S(\alpha,\beta)$ keine gebrochenen Zahlencoëfficienten vorkommen, auch in den Coëfficienten $A_0,A_1\ldots A_m$ keine Brüche auftreten.

Wir setzen nun
\Weq{}{4}{\Phi(x)=A_0x^m+A_1x^{m-1}+\cdots+A_{m-1}x+A_m,}
dividiren $\Phi(x)$ durch $f(x)$ (nach \Go{\Here-s-1-3}{\S.\,3}) und erhalten einen Quotienten $Q$ und einen Rest, der in Bezug auf $x$ höchstens vom ersten Grade ist, also:
\Weq{e-1-43-5}{5}{\Phi(x)=Qf(x)+A+Bx;}
hierin sind nun $A$ und $B$ ganze Functionen von $a$ und $b$, und auch sie enthalten keinerlei gebrochene Zahlencoëfficienten, wenn in $S$ keine solche vorkommen. Wenn wir nun $x=\alpha$ setzen, so ergiebt sich aus \Go{\Here-e-1-43-5}{(5)} und \Go{\Here-e-1-43-3}{(3)}, da $f(\alpha)$ verschwindet,
\Weq{}{6}{S(\alpha,\beta)=A+B\alpha.}
Da aber $S(\alpha,\beta)$ und ebenso $A,B$ symmetrisch sind, so folgt durch Vertauschung von $\alpha$ und $\beta$
\Weq{}{7}{S(\alpha,\beta)=A+B\beta.}

Hieraus schliesst man, da $\alpha$ und $\beta$ von einander unabhängige Variable sind, dass $B=0$ und folglich
\Weq{}{8}{S(\alpha,\beta)=A}
sein muss, womit der Fundamentalsatz für diesen Fall bewiesen ist.

\WSec{1}{44}{Allgemeiner Beweis des Hauptsatzes.}{Allgemeiner Beweis des Hauptsatzes.}
Wir setzen nun voraus, der Fundamentalsatz sei bewiesen für symmetrische Functionen von $n-1$ Veränderlichen und leiten ihn durch ein Verfahren, was dem in \Go{\Here-s-1-43}{\S.\,43} angewandten ganz analog ist, für $n$ Variable her.

Es sei wieder
\Weq{}{1}{S=S(\alpha_1,\alpha_2\ldots\alpha_n)}
eine ganze symmetrische Function der $n$ Veränderlichen $\alpha_1,\alpha_2\ldots\alpha_n$. Wenn wir sie nach Potenzen von $\alpha_1$ ordnen und demgemäss setzen
\Weq{e-1-44-2}{2}{S=S_0\alpha_1^\mu+S_1\alpha_1^{\mu-1}+\cdots+S_{\mu-1}\alpha_1+S_\mu,}
\NFolio{1}{145}so sind die Coëfficienten $S_0,S_1\ldots S_\mu$ ganze \emph{symmetrische} Functionen der $n-1$ Veränderlichen $\alpha_2,\ldots\alpha_n$.

Bezeichnen wir die symmetrischen Grundfunctionen dieser letzteren Variablen mit $a'_1,a'_2\ldots a'_{n-1}$, so können wir die Coëfficienten $S_0,S_1\ldots S_\mu$ nach unserer Voraussetzung rational durch diese ausdrücken. Es ist aber nach \Go{\Here-e-1-42-2}{\S.\,42, (2)} und \Go{\Here-e-1-42-3}{(3)}
\[\begin{array}{l}
a'_1=f_1(\alpha_1)=\alpha_1+a_1\\
a'_2=f_2(\alpha_1)=\alpha_1^2+a_1\alpha_1+a_2\\
a'_3=f_3(\alpha_1)=\alpha_1^3+a_1\alpha_1^2+a_2\alpha_1+a_3\\
\makebox[23em][l]{\dotfill},
\end{array}\]
d.\,h. die Coëfficienten $S_0,S_1\ldots S_\mu$ können ganz und rational durch $\alpha_1,a_1,a_2\ldots a_n$ ausgedrückt werden. Wenn wir also, nachdem diese Ausdrücke eingeführt sind, in \Go{\Here-e-1-44-2}{(2)} aufs Neue nach Potenzen von $\alpha_1$ ordnen, so erhalten wir
\Weq{}{3}{S=A_0\alpha_1^m+A_1\alpha_1^{m-1}+\cdots+A_{m-1}\alpha_1+A_m,}
worin im Allgemeinen $m$ ein von $\mu$ verschiedener Exponent sein wird, und die Coëfficienten $A_0,A_1\ldots A_m$ ganz und rational von $a_1,a_2\ldots a_n$ abhängen. Wir setzen wieder
\Weq{}{4}{\Phi(x)=A_0x^m+A_1x^{m-1}+\cdots+A_{m-1}x+A_m}
und dividiren $\Phi(x)$ durch
\[\begin{aligned}
f(x)&=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\\
     &=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n).
\end{aligned}\]

Es ergiebt sich ein Quotient und ein Rest, der in Bezug auf $x$ höchstens vom Grade $n-1$ ist. Wir setzen also
\Weq{e-1-44-5}{5}{\Phi(x)=Qf(x)+\psi(x),}
\Weq{}{6}{\Tight \psi(x)=C_0x^{n-1}+C_1x^{n-2}+\cdots+C_{n-2}x+C_{n-1},}
und hierin sind $C_0,C_1\ldots C_{n-1}$ ganze rationale Functionen von $a_1,a_2\ldots a_n$, in denen, wenn $S$ in seiner ursprünglichen Form keine gebrochenen Coëfficienten enthält, auch keine Brüche vorkommen.

Nun ist aber, da $f(\alpha_1)$ verschwindet, und $S=\Phi(\alpha_1)$ ist, nach \Go{\Here-e-1-44-5}{(5)}
\Weq{}{7}{S=\psi(\alpha_1)}
und hierin kann, da $S$ symmetrisch ist, $\alpha_1$ durch $\alpha_2,\alpha_3\ldots\alpha_n$ ersetzt werden. Hieraus ergeben sich die folgenden $n$ Gleichungen:
\Weq{}{8}{\Folio{1}{146}\begin{gathered}
C_0\alpha_1^{n-1}+C_1\alpha_1^{n-2}+\cdots+C_{n-2}\alpha_1+(C_{n-1}-S)=0\\
C_0\alpha_2^{n-1}+C_1\alpha_2^{n-2}+\cdots+C_{n-2}\alpha_2+(C_{n-1}-S)=0\\
\makebox[30em]{\dotfill}\\
C_0\alpha_n^{n-1}+C_1\alpha_n^{n-2}+\cdots+C_{n-2}\alpha_n+(C_{n-1}-S)=0.
\end{gathered}}

Betrachten wir dies System als ein System homogener linearer Gleichungen mit den $n$ Unbekannten
\[C_0,C_1\ldots C_{n-2},C_{n-1}-S,\]
so ist seine Determinante
\[\begin{vmatrix}
\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\multicolumn{5}{c}{\makebox[12em]{\dotfill}}\\
\alpha_n^{n-1},&\alpha_n^{n-2}&\ldots&\alpha_n,&1
\end{vmatrix},\]
die nach \Go{\Here-e-1-22-12}{\S.\,22, Formel (12)} gleich dem Product aller Differenzen $\alpha_1-\alpha_2,\Br \alpha_1-\alpha_3\ldots$ ist, von Null verschieden, und folglich ist nach dem Satz II in \Go{\Here-s-1-24}{\S.\,24}:
\[C_0=0,\quad C_1=0\ldots\quad C_{n-2}=0\]
und
\Weq{}{9}{S=C_{n-1},}
worin der zu beweisende Fundamentalsatz enthalten ist.

Zu demselben Resultat gelangt man auch durch den Satz II, \Go{\Here-s-1-30}{\S.\,30}; denn da die Function $(n-1)^{\text{ten}}$ Grades von $x$
\[C_0x^{n-1}+C_1x^{n-2}+\cdots+C_{n-2}x+C_{n-1}-S\]
für $x=\alpha_1,\alpha_2\ldots\alpha_n$, also für mehr als $n-1$ Werthe verschwindet, so müssen ihre Coëfficienten alle Null sein.

Der Beweis, den wir hier für das Fundamentaltheorem im Anschluss an Cauchy\footnote{Cauchy, Exercices de mathématiques, $4^{\text{ème}}$ année.} gegeben haben, bietet zugleich ein Mittel, in besonderen Fällen den Ausdruck einer symmetrischen Function durch die Grundfunctionen wirklich zu berechnen. Dieselbe Möglichkeit bieten auch die anderen Beweise, die für das Theorem bekannt sind. Wir wollen noch einen zweiten Beweis hier mittheilen, der zu einer oft einfacheren Berechnungsart führt\footnote{Waring, Meditationes algebraicae. Gauss, Demonstratio nova altera theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse. Werke, Bd.~III, S.~36.}.

\NextFolio{1}{147}\WSec{1}{45}{Zweiter Beweis des Satzes von den symmetrischen Functionen.}{Zweiter Beweis des Satzes von den symmetrischen Functionen.}
Es sei $S$ eine ganze symmetrische Function der Variablen $\alpha_1,\alpha_2\ldots\alpha_n$. Die einzelnen Glieder dieser Function sind alle von der Form
\[M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n},\]
worin $M$ ein von den $\alpha$ unabhängiger Coëfficient ist. Diese Glieder sollen nun in bestimmter Weise angeordnet werden. Es soll, nachdem die Reihenfolge der Variablen $\alpha_1,\alpha_2\ldots\alpha_n$ festgesetzt ist, von zwei Gliedern
\[A=M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n},\qquad
A'=M'\alpha_1^{\nu'_1}\alpha_2^{\nu'_2}\ldots\alpha_n^{\nu'_n}\]
$A$ das \emph{höhere} genannt werden, wenn die erste der Differenzen
\[\nu_1-\nu'_1,\nu_2-\nu'_2\ldots\nu_n-\nu'_n,\]
die von Null verschieden ist, einen \emph{positiven} Werth hat, wenn also entweder $\nu_1>\nu'_1$ oder $\nu_1=\nu'_1,\nu_2>\nu'_2$ oder $\nu_1=\nu'_1,\Br \nu_2=\nu'_2,\Br \nu_3>\nu'_3$ etc.

Da wir alle Glieder, in denen sämmtliche Exponenten $\nu_1,\nu_2\ldots\nu_n$ übereinstimmen, in ein Glied vereinigt voraussetzen, so ist hiernach von je zwei Gliedern entschieden, welches das höhere ist, und wenn $A$ höher als $A'$, $A'$ höher als $A''$ ist, so ist auch $A$ höher als $A''$.

Ist nun nach dieser Anordnung
\[A=M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n}\]
das höchste Glied unserer Function $S$, so folgt, dass
\[\nu_1\geqq\nu_2\]
sein muss; denn wäre $\nu_1<\nu_2$, so würde das Glied
\[M\alpha_1^{\nu_2}\alpha_2^{\nu_1}\ldots\alpha_n^{\nu_n},\]
das wegen der Symmetrie auch in $S$ vorkommen muss, in der Ordnung höher stehen als $A$, gegen die Voraussetzung. Ebenso folgt, dass $\nu_2\geqq\nu_3$ sein muss, denn wäre $\nu_2<\nu_3$, so würde
\[M\alpha_1^{\nu_1}\alpha_2^{\nu_3}\alpha_3^{\nu_2}\ldots\alpha_n^{\nu_n}\]
höher stehen als $A$ u.\ s.\ f. Wir schliessen also, dass die Exponenten in $A$
\[\Folio{1}{148}\nu_1,\nu_2,\nu_3\ldots\nu_n\]
\emph{eine abnehmende oder wenigstens niemals wachsende Zahlenreihe bilden}, oder dass die Differenzen
\[\nu_1-\nu_2,\nu_2-\nu_3,\ldots\nu_{n-1}-\nu_n\]
alle positiv oder wenigstens nicht negativ sind.

Wir schliessen zweitens, dass in keinem Gliede der Function $S$ ein höherer Exponent als $\nu_1$ vorkommen kann; denn sonst würde auch ein Glied vorkommen, in dem $\alpha_1$ diesen höheren Exponenten hätte, und dies wäre gegen die Voraussetzung von höherer Ordnung als $A$. Es sind also die Glieder, die in einer symmetrischen Function überhaupt vorkommen können, von den Coëfficienten abgesehen, durch das höchste Glied vollkommen bestimmt, und die Anzahl der möglichen Glieder ist bei gegebenem höchsten Glied nur eine endliche.

Wir können die \emph{Ordnung} der symmetrischen Function durch die Exponentenreihe ihres höchsten Gliedes
\[(\nu_1,\nu_2\ldots\nu_n)\]
bezeichnen.

Von dem Fall abgesehen, in dem alle Exponenten Null sind, also die Function eine Constante ist, ist die möglichst niedrige Ordnung
\[(1,0,0\ldots0),\]
der die einzige symmetrische Function
\[M(\alpha_1+\alpha_2+\cdots+\alpha_n)=-Ma_1\]
entspricht. Die nächst höhere Ordnung ist
\[(1,1,0\ldots0),\]
der die symmetrische Function
\[Ma_1+M'a_2\]
entspricht, und so erhalten wir in den $n$ ersten Ordnungen die Grundfunctionen selbst und ihre linearen Verbindungen, und keine anderen.

Die nächstfolgende Ordnung ist charakterisirt durch
\[(2,0,0\ldots0)\]
und enthält die linearen Verbindungen der Grundfunctionen mit der Summe der Quadrate.

In allen diesen Fällen ist die Darstellbarkeit der symmetrischen Functionen bereits bewiesen, und wir werden also jetzt den allgemeinen Beweis dadurch führen, dass wir die Darstellung
\NFolio{1}{149}der Function $S$ von der Ordnung $(\nu_1,\ \nu_2 \ldots \nu_n)$ durch die
Grundfunctionen unter der Voraussetzung ableiten, dass sie für die
Functionen niedrigerer Ordnung schon bekannt sei, also durch das
Schlussverfahren der vollständigen Induction.

Wir bemerken hierzu, dass durch die Multiplication zweier
symmetrischer Functionen $S$ und $S'$, deren höchste Glieder
\[A = M\,\alpha_1^{\nu_1}\,\alpha_2^{\nu_2} \ldots \alpha_n^{\nu_n},\qquad
A' = M'\,\alpha_1^{\nu'_1}\alpha_2^{\nu'_2} \ldots \alpha_n^{\nu'_n}\]
sind, eine symmetrische Function entsteht, deren höchstes Glied
das Product
\[A\,A' = M\,M'\,\alpha_1^{\nu_1+\nu'_1}\,\alpha_2^{\nu_2+\nu'_2} \ldots \alpha_n^{\nu_n+\nu'_n}\]
ist. Denn nehmen wir an, es gebe in $S\,S'$ ein höheres Glied
als $A\,A'$, das aus der Multiplication der beiden Glieder
\[B = N\,\alpha_1^{\mu_1}\,\alpha_2^{\mu_2} \ldots \alpha_n^{\mu_n},\qquad
B' = N'\,\alpha_1^{\mu'_1}\alpha_2^{\mu'_2} \ldots \alpha_n^{\mu'_n}\]
entsteht, also
\[B\,B' = N\,N'\,\alpha_1^{\mu_1+\mu'_1}\,\alpha_2^{\mu_2+\mu'_2} \ldots \alpha_n^{\mu_n+\mu'_n},\]
und es sei nicht gleichzeitig $B = A$ und $B' = A'$, so wäre die
erste der Differenzen
\[\mu_1 - \nu_1 + \mu'_1 - \nu'_1,\quad \mu_2 - \nu_2 + \mu'_2 - \nu'_2, \ldots \mu_n - \nu_n + \mu'_n - \nu'_n,\]
die von Null verschieden ist, positiv, was unmöglich ist, da die
erste nicht verschwindende unter den Differenzen
\[\mu_1 - \nu_1,\quad \mu_2 - \nu_2 \ldots \mu_n - \nu_n\]
und unter den Differenzen
\[\mu'_1 - \nu'_1,\quad \mu'_2 - \nu'_2 \ldots \mu'_n - \nu'_n\]
nach der Voraussetzung negativ ist. Durch Wiederholung dieses
Schlusses ergiebt sich der allgemeinere Satz, dass man das
höchste Glied eines Productes aus mehreren Factoren erhält,
wenn man die höchsten Glieder der einzelnen Factoren multiplicirt.

Die höchsten Glieder der symmetrischen Grundfunctionen
\[a_1,\ a_2,\ a_3 \ldots a_n\]
sind nun, abgesehen vom Vorzeichen,
\[\alpha_1,\quad \alpha_1\,\alpha_2,\quad \alpha_1\,\alpha_2\,\alpha_3, \ldots, \alpha_1\,\alpha_2\,\alpha_3 \ldots \alpha_n,\]
und wenn wir also das Product bilden
\[P = \pm\,M\,a_1^{\nu_1-\nu_2}\,a_2^{\nu_2-\nu_3} \ldots a_{n-1}^{\nu_{n-1}-\nu_n}\,a_n^{\nu_n},\]
so erhalten wir eine symmetrische Function, deren höchstes
Glied gleichfalls $A$ ist, wie in $S$.

\NFolio{1}{150}Die Differenz
\[S - P = S'\]
ist also wieder eine symmetrische Function, deren höchstes Glied
niedriger ist als das von $S$, und die wir nach der Voraussetzung
rational durch die Grundfunctionen darstellen können.
Da $P$ ebenso dargestellt ist, so ist das Ziel erreicht. Es erhellt
auch hier wieder, dass durch die Darstellung mittelst der Grundfunctionen
keine Brüche eingeführt werden, wenn ursprünglich
in $S$ keine enthalten sind.

Diese Methode der Berechnung symmetrischer Functionen
giebt uns zugleich Aufschluss über den Grad der ganzen rationalen
Function von $a_1,\ a_2 \ldots a_n$, durch die eine bestimmte
symmetrische Function der $\alpha_1,\ \alpha_2 \ldots \alpha_n$ ausgedrückt wird.
Wenn nämlich $(\nu_1,\ \nu_2 \ldots \nu_n)$ die Ordnung der symmetrischen
Function ist (bemessen nach der Exponentenreihe des ersten
Gliedes), so ist $\nu_1$ der Grad von $P$ in Bezug auf sämmtliche
$a_1, a_2 \ldots a_n$, und in dem entwickelten Ausdruck für $S$ kann kein
Glied höheren Grades vorkommen; auch kann das Glied $P$ durch
keines der folgenden Glieder zerstört werden, da $P$ durch die
Ordnung von $S$ völlig bestimmt ist, und die Ordnung von $S'$
und aller folgenden symmetrischen Functionen niedriger ist, als
die Ordnung von $S$.

Setzen wir also an Stelle von $a_1, a_2 \ldots a_n$:
\[\frac{a_1}{a_0},\quad \frac{a_2}{a_0} \ldots \frac{a_n}{a_0},\]
so ist $a_0^{\nu_1}\,S$ eine \emph{ganze homogene Function}
$\nu_1^{\text{ten}}$ \emph{Grades von} $a_0,\ a_1 \ldots a_n$, und man kann $S$ nicht durch Multiplication
mit einer niedrigeren Potenz von $a_0$ in eine ganze Function der
$a$ verwandeln.

\WSec{1}{46}{Discriminanten.}{Discriminanten.}
Die im Vorhergehenden gewonnenen Sätze lehren, symmetrische
Functionen der Wurzeln einer Gleichung rational durch
die Coëfficienten der Gleichung auszudrücken; die Resultate sind
zunächst abgeleitet unter der Voraussetzung, dass die Wurzeln,
oder, was nach dem dritten Abschnitt damit gleichbedeutend ist,
\NFolio{1}{151}die Coëfficienten unabhängige Variable waren; sie können aber
nicht falsch werden, wenn dafür bestimmte numerische Werthe
gesetzt werden, da wenigstens bei den ganzen symmetrischen
Functionen keine Nenner vorkommen, die verschwinden können.

Wir machen zunächst einige Anwendungen auf besondere
symmetrische Functionen, die für die Folge wichtig sind. Schon
im \Go{\Here-s-1-19}{\S.\,19} ist bemerkt worden, dass das Differenzenproduct
\Weq{e-1-46-1}{1}{\begin{aligned}
P = {}&(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots(\alpha_1 - \alpha_n)\\
&\phantom{(\alpha_1 - \alpha_2)\,}(\alpha_2 - \alpha_3)\ldots(\alpha_2 - \alpha_n)\\
&\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
&\phantom{(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots}(\alpha_{n-1} - \alpha_n)
\end{aligned}}
durch Umstellung zweier Elemente nur das Vorzeichen ändert.
Das Quadrat dieses Productes wird also bei allen Vertauschungen
zweier der Variablen $\alpha$ und demnach auch bei allen Permutationen
ungeändert bleiben, d.\,h. eine symmetrische Function
der Variablen sein. Die Ordnung dieser symmetrischen Function
ist, wie man aus \Go{\Here-e-1-46-1}{(1)} sieht, gleich
\[(2\,n - 2,\ \ 2\,n - 4 \ldots 2,\, 0).\]

Wenn wir also die Function $f(x)$, deren Wurzeln die $\alpha_1, \alpha_2 \ldots \alpha_n$
sind, in der Form annehmen
\[f(x) = a_0\,x^n + a_1\,x^{n-1} + a_2\,x^{n-2} + \cdots + a_{n-1}\,x + a_n,\]
so dass die höchste Potenz von $x$ nicht gerade den Coëfficienten
1 hat, so ist $P^2$ eine ganze rationale Function von
\Weq{e-1-46-2}{2}{\frac{a_1}{a_0},\ \ \frac{a_2}{a_0} \ldots \frac{a_n}{a_0},}
die durch Multiplication mit $a_0^{2n-2}$ in eine \emph{homogene} Function
von $a_0, a_1, \ldots a_n$ übergeht. Wir nennen diese homogene Function,
die also durch
\Weq{e-1-46-3}{3}{a_0^{2\,n-2}\,P^2 = D}
definirt ist, die \emph{Discriminante der Function} $f(x)$. Setzen
wir $a_0 = 1$, so erhalten wir die \emph{unhomogene Form der
Discriminante}\footnote{Die Discriminante ist, vom Factor $(-\,1)^{\frac{n\,(n-1)}{2}}\ a_0^{2\,n-2}$ abgesehen,
dasselbe, was Gauss die Determinante der Function nennt (l. c., art.~6).}.

\NFolio{1}{152}\emph{Das Verschwinden der Discriminante ist die nothwendige
und hinreichende Bedingung dafür, dass zwei der Werthe}
$\alpha_1,\ \alpha_2 \ldots \alpha_n$ \emph{einander gleich werden.}

Wir können für die Discriminante noch einen zweiten Ausdruck
aufstellen.

Es ist nach \Go{\Here-e-1-29-4}{\S.\,29, (4)}
\[\begin{aligned}
f'(\alpha_1) &= a_0\,(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots(\alpha_1 - \alpha_n)\\
f'(\alpha_2) &= a_0\,(\alpha_2 - \alpha_1)\,(\alpha_2 - \alpha_3)\ldots(\alpha_2 - \alpha_n)\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot &\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
f'(\alpha_n) &= a_0\,(\alpha_n - \alpha_1)\,(\alpha_n - \alpha_2)\ldots(\alpha_n - \alpha_{n-1}),
\end{aligned}\]
folglich, da hier jeder Factor $(\alpha_h - \alpha_k)$ zweimal mit entgegengesetzten
Zeichen vorkommt,
\Weq{}{5}{D = (-\,1)^{\frac{n\,(n-1)}{2}}\ a_0^{n-2}\,f'(\alpha_1)\,f'(\alpha_2) \ldots f'(\alpha_n).}

Um die Discriminante wirklich darzustellen, haben wir, zunächst ein allgemeines Mittel.
Es war nach \Go{\Here-s-1-22}{\S.\,22}
\Weq{}{6}{(-\,1)^{\frac{n\,(n-1)}{2}}\ P = \left|\,
\begin{array}{l}
1,\ \alpha_1,\ \alpha_1^2 \ldots \alpha_1^{n-1}\\
1,\ \alpha_2,\ \alpha_2^2 \ldots \alpha_2^{n-1}\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
1,\ \alpha_n,\ \alpha_n^2 \ldots \alpha_n^{n-1}
\end{array}
\,\right|,}
und wenn wir nach \Go{\Here-s-1-27}{\S.\,27} das Quadrat dieser Determinante durch
Multiplication nach Verticalreihen als eine neue Determinante
darstellen und
\[s_m = \alpha_1^m + \alpha_2^m + \cdots \alpha_n^m\]
setzen
\Weq{}{7}{D = a_0^{2\,n-2}\left|\,
\begin{array}{l}
s_0,\ \ \ s_1,\ s_2\ \ \ldots s_{n-1}\\
s_1,\ \ \ s_2,\ s_3\ \ \ldots s_n\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
s_{n-1},\ s_n,\ s_{n+1} \ldots s_{2\,n-2}
\end{array}
\,\right|.}

Die Grössen $s_m$ sind aber die Potenzsummen, die wir schon
im \Go{\Here-s-1-42}{\S.\,42} durch die Coëfficienten ausgedrückt haben; nur sind an
Stelle der $a_1,\ a_2 \ldots a_n$ die Quotienten \Go{\Here-e-1-46-2}{(2)} zu setzen.

So finden wir z.\,B. für $n = 2$
\Weq{}{8}{D = a_0^2\,(s_0\,s_2 - s_1^2) = a_1^2 - 4\,a_0\,a_2}
und für $n = 3$
\Weq{e-1-46-9}{9}{D = a_0^4\,(s_0\,s_2\,s_4 - s_0\,s_3^2 + 2\,s_1\,s_2\,s_3 - s_1^2\,s_4 - s_2^3).}

\NFolio{1}{153}Hierin ist nach \Go{\Here-s-1-42}{\S.\,42} zu setzen
\[\begin{aligned}
s_0 &= 3, \quad a_0 s_1 = -a_1\\
a_0^2 s_2 &= a_1^2 - 2 a_0 a_2\\
a_0^3 s_3 &= -a_1^3 + 3 a_0 a_1 a_2 - 3 a_0^2 a_3\\
a_0^4 s_4 &= a_1^4 - 4 a_0 a_1^2 a_2 + 4 a_0^2 a_1 a_3 + 2 a_0^2 a_2^2,
\end{aligned}\]
wodurch man erhält
\Weq{e-1-46-10}{10}{D = a_1^2 a_2^2 + 18 a_0 a_1 a_2 a_3 - 4 a_0 a_2^3 - 4 a_1^3 a_3 - 27 a_0^2 a_3^2.}

\WSec{1}{47}{Discriminanten der Formen dritter und vierter Ordnung.}{Discriminanten der Formen dritter und vierter Ordnung.}
Bei den Functionen dritter und vierter Ordnung haben wir zur Berechnung der Discriminanten in den Auflösungen der Gleichungen dieser beiden Grade (\Go{\Here-s-1-35}{\S.\,35}, 37) ein einfaches Mittel.

Was zunächst die Gleichung dritter Ordnung betrifft, so waren die drei Wurzeln von
\Weq{e-1-47-1}{1}{x^3 + a x + b = 0}
in der Form dargestellt:
\Weq{e-1-47-2}{2}{\begin{aligned}
\alpha &= u + v\\
\beta &= \varepsilon u + \varepsilon^2 v\\
\gamma &= \varepsilon^2 u + \varepsilon v,
\end{aligned}}
worin
\Weq{e-1-47-3}{3}{\varepsilon = \frac{-1 + \sqrt{-3}}{2}, \quad \varepsilon^2 = \frac{-1 - \sqrt{-3}}{2}}
die complexen dritten Einheitswurzeln sind und $u$, $v$ durch \Go{\Here-e-1-35-8}{\S.\,35, (8)} bestimmt sind.

Aus \Go{\Here-e-1-47-3}{(3)} folgt
\Weq{}{4}{\varepsilon - \varepsilon^2 = \sqrt{-3}, \quad 1 - \varepsilon = \varepsilon^2 \sqrt{-3}, \quad 1 - \varepsilon^2 = -\varepsilon \sqrt{-3}}
und aus \Go{\Here-e-1-47-2}{(2)}
\[\begin{aligned}
\alpha - \beta &= \sqrt{-3}\,(\varepsilon^2 u - \varepsilon v)\\
\alpha - \gamma &= -\sqrt{-3}\,(\varepsilon u - \varepsilon^2 v)\\
\beta - \gamma &= \sqrt{-3}\,(u - v).
\end{aligned}\]

Hieraus durch Multiplication
\Weq{}{5}{(\alpha - \beta)(\alpha - \gamma)(\beta - \gamma) = 3 \sqrt{-3}\,(u^3 - v^3).}

\NFolio{1}{154}Erhebt man ins Quadrat, so erhält man für die Discriminante der cubischen Gleichung \Go{\Here-e-1-47-1}{(1)} nach \Go{\Here-e-1-35-6}{\S.\,35, (6)}
\Weq{}{6}{D = -(27 b^2 + 4 a^3).}

Hieraus erhält man die Discriminante der allgemeinen Function
\Weq{}{7}{a_0 x^3 + a_1 x^2 + a_2 x + a_3,}
wenn man für $a$ und $b$ die Ausdrücke \Go{\Here-e-1-34-4}{\S.\,34, (4)} einsetzt, in denen man $a_1$, $a_2$, $a_3$ durch
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0}, \quad \frac{a_3}{a_0}\]
ersetzt und [\Go{\Here-e-1-46-3}{\S.\,46, (3)}] mit $a_0^4$ multiplicirt. Man erhält so
\[\begin{aligned}
a &= \frac{3 a_0 a_2 - a_1^2}{3 a_0^2},\\
b &= \frac{2 a_1^3 - 9 a_0 a_1 a_2 + 27 a_0^2 a_3}{27 a_0^3},
\end{aligned}\]
und folglich
\Weq{e-1-47-8}{8}{D = -\frac{1}{27 a_0^2}\left\{(2 a_1^3 - 9 a_0 a_1 a_2 + 27 a_0^2 a_3)^2 + 4(3 a_0 a_2 - a_1^2)^3\right\}.}

Wenn man das Quadrat und den Cubus ausrechnet, so kommt man zu der Formel \Go{\Here-e-1-46-10}{(10) des vorigen Paragraphen} zurück; es ist aber bemerkenswerth, dass die Formel \Go{\Here-e-1-47-8}{(8)} scheinbar den Nenner $27 a_0^2$ enthält, der sich beim Ausrechnen forthebt.

Ebenso können wir bei den biquadratischen Gleichungen verfahren. Wir erhalten, wenn $\alpha$, $\beta$, $\gamma$, $\delta$ die Wurzeln der biquadratischen Gleichung
\Weq{e-1-47-9}{9}{x^4 + a x^2 + b x + c = 0}
sind, nach \Go{\Here-e-1-37-5}{\S.\,37, (5)}
\Weq{e-1-47-10}{10}{\begin{aligned}
\alpha - \beta &= v + w, & \gamma - \delta &= v - w,\\
\alpha - \gamma &= w + u, & \delta - \beta &= w - u,\\
\alpha - \delta &= u + v, & \beta - \gamma &= u - v.
\end{aligned}}
Danach wird die Discriminante der Gleichung \Go{\Here-e-1-47-9}{(9)}
\[D = (v^2 - w^2)^2 (w^2 - u^2)^2 (u^2 - v^2)^2,\]
d.\,h. es ist $D$ gleich der Discriminante der cubischen Resolvente \Go{\Here-e-1-37-4}{\S.\,37, (4)}
\Weq{e-1-47-11}{11}{z^3 + 2 a z^2 + (a^2 - 4c) z - b^2 = 0,}
deren Wurzeln $u^2$, $v^2$, $w^2$ sind.

Wenn man diese Discriminante aber nach der Formel \Go{\Here-e-1-46-10}{(10), \S.\,46} bildet, indem man
\NFolio{1}{155}\[a_0 = 1, \quad a_1 = 2\,a, \quad a_2 = a^2 - 4\,c, \quad a_3 = -\,b^2\]
setzt, so folgt
\Weq{}{12}{\begin{aligned}
D ={}& -\,4\,a^3 b^2 + 144\,a c b^2 + 16\,a^4 c \\
& - 128\,a^2 c^2 + 256\,c^3 - 27\,b^4.
\end{aligned}}

Wenn man dagegen zur Bildung der Discriminante der cubischen Gleichung \Go{\Here-e-1-47-11}{(11)} die Formel \Go{\Here-e-1-47-8}{(8)} anwendet, so erhält man
\Weq{e-1-47-13}{13}{27\,D = 4\,(a^2 + 12\,c)^3 - (2\,a^3 - 72\,a c + 27\,b^2)^2.}

Man leitet hieraus die Discriminante der allgemeinen Function vierten Grades
\Weq{}{14}{f(x) = a_0\,x^4 + a_1\,x^3 + a_2\,x^2 + a_3\,x + a_4}
ab, indem man nach \Go{\Here-e-1-34-4}{\S.\,34, (4)} $a$, $b$, $c$ durch
\[\frac{-\,3\,a_1^2}{8} + a_2\]
\[\Tight \frac{a_1^3}{8} - \frac{a_1 a_2}{2} + a_3\]
\[\Tight \frac{-\,3\,a_1^4}{256} + \frac{a_1^2 a_2}{16} - \frac{a_1 a_3}{4} + a_4\]
ausdrückt, dann $a_1$, $a_2$, $a_3$, $a_4$ durch
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0}, \quad \frac{a_3}{a_0}, \quad \frac{a_4}{a_0}\]
ersetzt und mit $a_0^6$ multiplicirt.

Setzt man nach Ausführung dieser einfachen Rechnung zur Abkürzung
\Weq{e-1-47-15}{15}{A = a_2^2 - 3\,a_1 a_3 + 12\,a_0 a_4,}
\Weq{e-1-47-16}{16}{\Tight B = 27\,a_1^2 a_4 + 27\,a_0 a_3^2 + 2\,a_2^3 - 72\,a_0 a_2 a_4 - 9\,a_1 a_2 a_3,}
so erhält man aus \Go{\Here-e-1-47-13}{(13)}
\Weq{e-1-47-17}{17}{27\,D = 4\,A^3 - B^2.}

Die Grössen $A$ und $B$, die uns im nächsten Abschnitt noch beschäftigen werden, heissen die \emph{erste} und \emph{zweite Invariante} der biquadratischen Function $f$. Man kann also nach \Go{\Here-e-1-47-17}{(17)} die Discriminante rational durch diese Grössen ausdrücken, jedoch nicht so, dass die Coëfficienten ganzzahlig werden; führt man die in \Go{\Here-e-1-47-17}{(17)} vorgeschriebene Rechnung aus, um $D$ durch die Coëfficienten $a_0, a_1, a_2, a_3$\Sic{1x30} selbst darzustellen,
so muss sich der Factor 27 noch fortheben lassen. Wir wollen den langen Ausdruck, dessen Berechnung keinerlei Schwierigkeit bietet, nicht hierher setzen,

\NextFolio{1}{156}\WSec{1}{48}{Resultanten.}{Resultanten.}
Eine andere Anwendung der Theorie der symmetrischen Functionen, die übrigens die Discriminantenbildung als speciellen Fall enthält, ist die Bildung der Resultanten.

Es seien
\Weq{}{1}{f(x) = a_0\,x^n + a_1\,x^{n-1} + a_2\,x^{n-2} + \cdots + a_n,}
\Weq{}{2}{\Tight \varphi(x) = b_0\,x^m + b_1\,x^{m-1} + b_2\,x^{m-2} + \cdots + b_m}
zwei ganze rationale Functionen vom $n^{\text{ten}}$ und $m^{\text{ten}}$ Grade und $\alpha_1, \alpha_2 \ldots \alpha_n$ seien die Wurzeln der ersten, so dass auch
\Weq{}{3}{f(x) = a_0\,(x - \alpha_1)\,(x - \alpha_2) \ldots (x - \alpha_n)}
gesetzt werden kann.

Nun ist das Product
\[\varphi(\alpha_1)\,\varphi(\alpha_2) \ldots \varphi(\alpha_n)\]
eine symmetrische Function der Wurzeln von $f(x)$ und kann also ganz und rational durch
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0} \ldots \frac{a_n}{a_0}\]
ausgedrückt werden. Die Ordnung dieser symmetrischen Function ist $(m, m \ldots m)$ (\Go{\Here-s-1-45}{\S.\,45}) und daher ist
\Weq{e-1-48-4}{4}{R = a_0^m\,\varphi(\alpha_1)\,\varphi(\alpha_2) \ldots \varphi(\alpha_n)}
eine ganze rationale und homogene Function $m^{\text{ter}}$ Ordnung von $a_0, a_1 \ldots a_n$. Sie ist auch, wie ihr Ausdruck zeigt, eine ganze homogene Function $n^{\text{ter}}$ Ordnung von $b_0, b_1 \ldots b_m$. Sie wird die \emph{Resultante} der beiden Functionen $f(x)$ und $\varphi(x)$ genannt. Diese Bezeichnung rechtfertigt sich durch eine zweite Darstellung.

Bezeichnen wir die Wurzeln von $\varphi(x)$ mit $\beta_1, \beta_2 \ldots \beta_m$, setzen also
\Weq{}{5}{\varphi(x) = b_0\,(x - \beta_1)\,(x - \beta_2) \ldots (x - \beta_m),}
so wird nach \Go{\Here-e-1-48-4}{(4)}
\Weq{e-1-48-6}{6}{R = a_0^m\,b_0^n \prod\limits^{i,\,k}(\alpha_i - \beta_k),}
worin das Productzeichen $\prod$ sich auf alle Indices $i = 1, 2 \ldots n$, $k = 1, 2 \ldots m$ bezieht,

\NFolio{1}{157}Dieser Ausdruck zeigt nun, dass $R$, abgesehen von dem
Factor $(-1)^{mn}$, in der gleichen Weise von $\varphi(x)$ abhängt, wie
von $f(x)$, und dass wir also auch setzen können
\Weq{}{7}{(-1)^{mn}\, R = b_0^n\, f(\beta_1)\, f(\beta_2)\, \ldots\, f(\beta_m).}

Die Discriminanten sind hiernach ein specieller Fall der
Resultanten, den man erhält, wenn man für $\varphi(x)$ die Derivirte
$f'(x)$ nimmt.

\emph{Das Verschwinden der Resultante von $f(x)$ und
$\varphi(x)$ ist die nothwendige und hinreichende Bedingung
dafür, dass die beiden Gleichungen}
\[f(x) = 0 \quad \text{und} \quad \varphi(x) = 0\]
\emph{eine gemeinsame Wurzel haben.}

Die Gleichung, die durch Nullsetzen der Resultante entsteht,
wird auch die \Example{41}\emph{Endgleichung} aus $f(x) = 0$ und $\varphi(x) = 0$
genannt und die Aufstellung der Endgleichung die \emph{Elimination}
von $x$.

Zur Berechnung der Resultanten kann man den Algorithmus
des grössten gemeinsamen Theilers anwenden (\Go{\Here-s-1-6}{\S.\,6}). Ist nämlich
$m \leqq n$, so kann man eine ganze Function $Q$ und eine ebensolche
Function $\psi(x)$, deren Grad \emph{kleiner} ist als $m$, so bestimmen,
dass
\[f(x) = Q\varphi(x) + \psi(x),\]
also, wenn man für $x$ eine der Wurzeln $\beta_i$ setzt,
\[f(\beta_i) = \psi(\beta_i),\]
also
\Weq{}{8}{b_0^n \prod\limits^{i} f(\beta_i) = b_0^n \prod\limits^{i} \psi(\beta_i);}
ist $m'$ der Grad von $\psi(x)$, so ist
\Weq{}{9}{b_0^{m'} \prod\limits^{i} \psi(\beta_i) = R'}
die Resultante von $\varphi(x)$ und $\psi(x)$ und daher
\Weq{}{10}{R = b_0^{n-m'}\, R'.}

Die Bildung der Resultante $R$ ist hierdurch auf die Bildung
von $R'$ zurückgeführt. Man kann nun $\varphi(x)$ wieder durch $\psi(x)$
theilen, und führt so die Bildung von $R'$ auf die Bildung einer
Resultante von Functionen immer niedrigeren Grades zurück, bis
man schliesslich auf eine Constante, d.\,h. eine Function der
Coëfficienten $a$, $b$ kommt, die mit der gesuchten Resultante identisch
sein muss.

\NFolio{1}{158}Die Berechnung der Resultanten ist meist sehr weitläufig. Wir wollen nur das einfachste Beispiel der Resultante zweier quadratischer Functionen anführen:
\[f(x) = a_0 x^2 + a_1 x + a_2\]
\[\Tight \varphi(x) = b_0 x^2 + b_1 x + b_2.\]

Man kann hier direct das Product
\[R = a_0^2 (b_0 \alpha_1^2 + b_1 \alpha_1 + b_2) (b_0 \alpha_2^2 + b_1 \alpha_2 + b_2)\]
berechnen, und erhält, wenn man
\[- a_0 (\alpha_1 + \alpha_2) = a_1, \qquad a_0 \alpha_1 \alpha_2 = a_2\]
setzt,
\Weq{}{11}{R = a_0^2 b_2^2 + a_2^2 b_0^2 - b_0 b_1 a_1 a_2 - a_0 a_1 b_1 b_2
+ b_0 b_2 a_1^2 + a_0 a_2 b_1^2 - 2 a_0 b_0 a_2 b_2,}
oder was damit identisch ist
\Weq{}{12}{R = (a_0 b_2 - a_2 b_0)^2 - (a_0 b_1 - a_1 b_0) (a_1 b_2 - a_2 b_1).}

Die einzelnen Glieder der Resultante der zwei Functionen $f(x)$ und $\varphi(x)$ vom $n^{\text{ten}}$ und $m^{\text{ten}}$ Grade haben, von einem numerischen (ganzzahligen) Factor abgesehen, die Gestalt
\Weq{}{13}{a_0^{\nu_0} a_1^{\nu_1} \ldots a_n^{\nu_n} b_0^{\mu_0} b_1^{\mu_1} \ldots b_m^{\mu_m},}
worin, wie aus den oben bestimmten Graden hervorgeht,
\Weq{}{14}{\begin{aligned}
\nu_0 + \nu_1 + \cdots + \nu_n &= n \\
\mu_0 + \mu_1 + \cdots + \mu_m &= m.
\end{aligned}
\Sic{1x31}}

Wir können aber noch eine andere Relation zwischen diesen Exponenten angeben.

Da nämlich [nach \Go{\Here-e-1-48-6}{(6)}] $R$ eine homogene Function $n\,m^{\text{ten}}$ Grades von den $n+m$ Variablen $\alpha, \beta$ ist, da ferner $a_0$ vom nullten, $a_1$ vom ersten, $a_2$ vom zweiten etc. Grade in den $\alpha$, allgemein $a_k$ und $b_k$ vom $k^{\text{ten}}$ Grade in diesen Variablen sind, so folgt
\Weq{e-1-48-15}{15}{\begin{aligned}
\nu_1 + 2 \nu_2 + 3 \nu_3 + \cdots + n \nu_n \\
{}+ \mu_1 + 2 \mu_2 + 3 \mu_3 + \cdots + m \mu_m &= n m,
\end{aligned}}
eine Relation, aus der sich ein wichtiger Schluss ziehen lässt, den wir im folgenden Paragraphen etwas ausführlicher besprechen wollen.

\NextFolio{1}{159}\WSec{1}{49}{Elimination. Theorem von Bezout.}{Elimination. Theorem von Bezout.}
Wenn in den beiden Functionen
\Weq{e-1-49-1}{1}{\begin{aligned}
f(x) &= a_0 x^n + a_1 x^{n-1} + \cdots + a_n \\
\varphi(x) &= b_0 x^m + b_1 x^{m-1} + \cdots + b_m
\end{aligned}}
die Coëfficienten $a$, $b$ selbst wieder ganze rationale Functionen
einer Grösse $y$ sind, so wird auch die Resultante eine ganze
rationale Function von $y$ werden, die wir mit $F(y)$ bezeichnen
wollen. Die Bildung dieser Gleichung ist die \emph{Elimination} von
$x$ aus den beiden Gleichungen \Go{\Here-e-1-49-1}{(1)}.

Die Gleichung
\Weq{e-1-49-2}{2}{F(y) = 0}
hat alle die Werthe von $y$ zu Wurzeln, wofür die beiden
Gleichungen
\Weq{e-1-49-3}{3}{f(x) = 0, \qquad \varphi(x) = 0}
eine gemeinsame Wurzel haben. Ist die Bedingung \Go{\Here-e-1-49-2}{(2)} befriedigt,
so findet man die Werthe von $x$, die den zwei Gleichungen
\Go{\Here-e-1-49-3}{(3)} genügen, indem man den grössten gemeinschaftlichen Theiler
von $f(x)$ und $\varphi(x)$ aufsucht. Dieser gemeinschaftliche Theiler
ist vom \emph{ersten Grade} und bestimmt also $x$ rational, wenn
nur \emph{eine} solche gemeinschaftliche Wurzel vorhanden ist; im anderen
Falle wird er von entsprechend höherem Grade, und die
Bestimmung von $x$ erfordert noch die Lösung einer Gleichung
höheren Grades.

Gehört zu jeder Wurzel der Resultante nur eine gemeinschaftliche
Wurzel $x$, so ist die Zahl der Werthepaare $x$, $y$, die
den Gleichungen \Go{\Here-e-1-49-3}{(3)} genügen, gleich dem Grade der Resultante
in Bezug auf $y$. Sind also die Coëfficienten $a$ vom Grade $\nu$, $b$
vom Grade $\mu$ in Bezug auf $y$, so ist nach der Gradbestimmung
\Go{\Here-s-1-48}{des vorigen Paragraphen} der Grad der Resultante
\Weq{e-1-49-5}{5}{n\nu + m\mu;\Sic{1x32}}
so gross ist also die Anzahl der gemeinsamen Wurzelpaare.
Diese Zahl kann aber noch dadurch modificirt werden, dass
möglicherweise die Coëfficienten so beschaffen sein können, dass
\NFolio{1}{160}die höchste Potenz von $y$ aus der Endgleichung wegfällt. Man
würde dann die Uebereinstimmung der Zahl mit \Go{\Here-e-1-49-5}{(5)} nur durch
die willkürliche Hinzufügung unendlicher Wurzeln retten können.
Auch mehrfache Wurzeln geben zu Bedenken Anlass. Man begegnet diesen Uebelständen theilweise dadurch, dass man die
\emph{homogene} Form der Gleichungen zu Grunde legt, eine Form,
in der sich das Eliminationsproblem besonders in der Geometrie
einstellt.

Wenn nämlich die Function $f(x)$ aus einer homogenen
Function $n^{\text{ter}}$ Ordnung der drei Variablen $x, y, z$ (einer ternären
Form) durch Ordnen nach Potenzen von $x$ hervorgegangen ist,
so sind die Coëfficienten $a_0, a_1, a_2 \ldots a_n$ homogene Formen der
beiden Variablen $y, z$ von dem Grade, den der Index angiebt,
also $a_0$ eine Constante, $a_1$ eine lineare, $a_2$ eine quadratische
Form u.\,s.\,f., und Entsprechendes gilt von den Coëfficienten
$b_0, b_1 \ldots b_m$ der Function $\varphi(x)$.

Bedeuten $x, y, z$ Dreieckscoordinaten in der Ebene, so sind
$f(x) = 0$, $\varphi(x) = 0$ die Gleichungen einer Curve $n^{\text{ter}}$ und
$m^{\text{ter}}$ Ordnung, und die gemeinsamen Wurzeln dieser beiden
Gleichungen (die Verhältnisse $x:y:z$) bedeuten die Schnittpunkte
der beiden Curven. Die Endgleichung, die man durch Elimination von $x$ erhält, ist eine homogene Gleichung, deren Grad
sich aus \Go{\Here-e-1-48-15}{(15), \S.\,48} gleich $nm$ ergiebt.

Eine Verminderung des Grades kann hier nicht stattfinden;
immer ist die Endgleichung eine homogene Gleichung des $nm^{\text{ten}}$
Grades für die beiden Unbekannten $y, z$. Die einzige Ausnahme,
auf die hier zu achten ist, ist die, dass die Resultante identisch
(für alle $y, z$) verschwindet, dass also unendlich viele gemeinsame Wurzeln vorhanden sind. Dieser Fall hat in der Geometrie
die Bedeutung, dass die beiden Curven einen Curventheil und
nicht bloss einzelne Punkte gemein haben.

Wenn die Gleichungen $f = 0$, $\varphi = 0$ nur eine endliche
Anzahl gemeinsamer Wurzeln haben, so können wir in den
Ausdrücken
\[y_1 = y + \beta x, \qquad z_1 = z + \gamma x\]
die Constanten $\beta, \gamma$ so einrichten, dass, wenn einem Werth des
Verhältnisses $y : z$ mehrere verschiedene der Gleichungen \Go{\Here-e-1-49-1}{(1)}
genügende Werthe von $x$ entsprechen, die zugehörigen Werthe
von $y_1 : z_1$ von einander verschieden ausfallen.

\NFolio{1}{161}Wir können dann $f$ und $\varphi$ auch als homogene Functionen
vom Grade $m$ und $n$\Sic{1x33} der Veränderlichen $x, y_1, z_1$ ansehen, und
die Resultante wird dann eine homogene Function $mn^{\text{ten}}$ Grades
$R(y_1, z_1)$ von $y_1$ und $z_1$. Setzen wir darin
\[y_1 = b' + b\lambda, \qquad z_1 = c' + c\lambda,\]
so erhalten wir eine Gleichung $mn^{\text{ten}}$ Grades in $\lambda$, und wir
können, wenn $R(y_1, z_1)$ nicht identisch verschwindet, die Constanten
$b, b', c, c'$ so annehmen, dass der Coëfficient der höchsten
Potenz von $\lambda$, nämlich $R(b, c)$, von Null verschieden ist. Dann
entspricht jeder Wurzel der Resultante nur ein Werthsystem
des Verhältnisses $x:y:z$, und die Anzahl der gemeinschaftlichen
Wurzeln von $f$ und $\varphi$ ist also höchstens gleich $mn$. Um den Satz
aussprechen zu können, dass die Zahl der gemeinsamen Wurzeln
immer gleich $mn$ ist, muss man noch ein Uebereinkommen treffen,
wonach gewisse dieser Werthpaare mehrfach zu zählen sind.

Der Satz, der, in geometrischem Gewande, besagt, dass sich
zwei Curven $m^{\text{ter}}$ und $n^{\text{ter}}$ Ordnung in $mn$ Punkten schneiden,
wird das \emph{Bezout'sche Theorem} genannt.

\WSec{1}{50}{Elimination aus mehreren Gleichungen.}{Elimination aus mehreren Gleichungen.}
Die Principien der Elimination, die wir im Vorhergehenden
auf zwei Gleichungen angewandt haben, lassen sich ohne
Schwierigkeit auf mehrere Gleichungen mit einer entsprechenden
Anzahl von Unbekannten ausdehnen.

Nehmen wir zunächst die Gleichungen
\Weq{e-1-50-1}{1}{f(x) = 0, \quad \varphi(x) = 0, \quad \psi(x) = 0,}
der Grade $m, n, p$, deren Coëfficienten $a_i, b_i, c_i$ zunächst als
unabhängige Veränderliche betrachtet werden sollen.

Wir wenden auf zwei von ihnen, etwa auf $f(x), \varphi(x)$, den
Algorithmus des grössten gemeinschaftlichen Theilers an und
erhalten einen letzten Rest, der eine rationale Function der $a$
und $b$ ist und der, von Nennern befreit, mit der Resultante $R$
von $f(x)$ und $\varphi(x)$ übereinstimmt, und einen vorletzten, der eine
\emph{lineare Function} von $x$ ist. Die Bedingung für das Vorhandensein
einer gemeinsamen Wurzel von $f = 0$ und $\varphi = 0$
ist das Verschwinden der Resultante, und der vorletzte Rest
\NFolio{1}{162}giebt unter dieser Voraussetzung für die gemeinsame Wurzel
einen rationalen Ausdruck durch die Coëfficienten.

Setzt man diesen Ausdruck in $\psi(x)$ ein, so erhält man,
wenn man alle Nenner fortschafft, eine ganze rationale Function
der Coëfficienten $a$, $b$, $c$, die wir mit $S$ bezeichnen wollen, und
deren \emph{Verschwinden in Verbindung mit $R = 0$ die nothwendige und
hinreichende Bedingung dafür enthält, dass die drei Gleichungen \Go{\Here-e-1-50-1}{(1)} eine gemeinsame Wurzel
haben}.

Ersetzen wir nun die Coëfficienten $a$, $b$, $c$ der Functionen
\Go{\Here-e-1-50-1}{(1)} durch ganze rationale Functionen einer zweiten Unbekannten
$y$, deren Coëfficienten mit $\alpha$, $\beta$, $\gamma$ bezeichnet und vorläufig als
unabhängige Veränderliche betrachtet werden mögen.

$R$ und $S$ werden dann ganze rationale Functionen von
$\alpha$, $\beta$, $\gamma$ und $y$ und wenn wir also die Gleichungen
\Weq{}{2}{R = 0, \qquad S = 0}
als Gleichungen für $y$ betrachten, so können wir nach den
Regeln \Go{\Here-s-1-49}{des vorigen Paragraphen} ihre Resultante $T$ bilden, die,
wenn sie nicht identisch verschwindet, eine ganze rationale
Function der Coëfficienten $\alpha$, $\beta$, $\gamma$ sein wird, und die Gleichung
\Weq{e-1-50-3}{3}{T = 0}
ist die nothwendige und hinreichende Bedingung dafür, dass das
Gleichungssystem \Go{\Here-e-1-50-1}{(1)} durch ein oder mehrere Werthepaare $x$, $y$
befriedigt werden kann. $T$ heisst die \emph{Resultante des Systems
\Go{\Here-e-1-50-1}{(1)}.}
Man kann also aus den drei Gleichungen \Go{\Here-e-1-50-1}{(1)} durch \emph{Elimination der Unbekannten $x$ und $y$ eine Endgleichung für
$x$\Sic{1x34} bilden.}

Ersetzt man nun die $\alpha$, $\beta$, $\gamma$ wieder durch ganze rationale
Functionen einer dritten Unbekannten $z$, so geht $T$ in eine
Gleichung für $z$ über. Die Functionen $f$, $\varphi$, $\psi$ werden Functionen
der drei Unbekannten $x$, $y$, $z$. Der Grad der Gleichung \Go{\Here-e-1-50-3}{(3)} giebt
die Anzahl der Werthsysteme $x$, $y$, $z$, für die die drei Gleichungen
\Go{\Here-e-1-50-1}{(1)} zugleich befriedigt sind.

Sind aber die Coëfficienten so beschaffen, dass $T$ identisch
(für alle Werthe von $z$) verschwindet, so giebt es unendlich viele
Werthsysteme $x$, $y$, $z$, die den Gleichungen \Go{\Here-e-1-50-1}{(1)} zugleich genügen.

Betrachtet man $x$, $y$, $z$ als Cartesische Coordinaten, so
stellen die Gleichungen \Go{\Here-e-1-50-1}{(1)}, jede für sich, eine Oberfläche dar.
Der Grad der Endgleichung $T = 0$ in Bezug auf $z$ giebt die
\NFolio{1}{163}Anzahl der Schnittpunkte dieser drei Oberflächen an. Ist aber $T$
identisch Null, so haben die drei Flächen entweder einen Flächentheil
oder eine Curve gemeinschaftlich.

Den Grad der Endgleichung können wir auf folgendem Wege bestimmen,
der gar keine weitläufigen Betrachtungen über die Grade der
Functionen $R$, $S$, $T$ erfordert. Wir führen, um uns von
Ausnahmefällen unabhängig zu machen, homogene Variable ein, indem
wir eine vierte, $u$, hinzufügen, und also drei homogene quaternäre
Gleichungen
\Weq{e-1-50-4}{4}{F(x, y, z, u) = 0, \quad \Phi(x, y, z, u) = 0, \quad \Psi(x, y, z, u) = 0}
von den Ordnungen $m$, $n$, $p$ betrachten.

Nehmen wir den besonderen Fall an, dass jede dieser drei Functionen
in lauter lineare Factoren zerfällt, so ist klar, dass, wenn die
Anzahl der gemeinsamen Lösungen nicht unendlich ist.
ihre Anzahl
gleich dem Product $mnp$ sein muss; denn wir können je einen
linearen Factor von $F$, $\Phi$, $\Psi$ gleichzeitig Null setzen und
erhalten so $mnp$ Systeme von je drei linearen Gleichungen, die,
wenn sie von einander unabhängig sind, ebenso viele Werthsysteme für
die Verhältnisse $x : y : z : u$ ergeben.

Der Schluss, dass im allgemeinen Fall der Grad der Endgleichung von
\Go{\Here-e-1-50-4}{(4)} ebenso gross ist, ist auf den ersten Blick bedenklich. Das
Bedenken kann aber nach einer Bemerkung von F. Klein
durch folgende einfache Ueberlegung vollständig beseitigt werden.

Denken wir uns die Endgleichung aus den Gleichungen \Go{\Here-e-1-50-4}{(4)} zunächst
unter der Voraussetzung gebildet, dass die Coëfficienten in den
Gleichungen \Go{\Here-e-1-50-4}{(4)} von einander unabhängige Variable sind, so wird die
Resultante, die sich nach Elimination von $x$, $y$ ergiebt, gewiss
nicht identisch Null, da sie schon für specielle
Coëfficientensysteme, z.\,B. wenn $F$, $\Phi$, $\Psi$ in lineare
Factoren zerfallen, nicht identisch verschwindet, und wir erhalten
eine homogene Endgleichung für die zwei Unbekannten $z$, $u$ von
einem gewissen Grade, der zu ermitteln ist.

Specialisirt man die Coëfficienten irgend wie, so kann zwar
möglicherweise die Endgleichung identisch befriedigt werden; wenn
aber dieser Fall nicht eintritt, so kann ihre Ordnung nicht geändert
werden (da ja alle Glieder von derselben Ordnung sind). Da nun durch
die oben angenommene Specialisirung, die sich in dem Zerfallen der
Functionen $F$, $\Phi$, $\Psi$ ausspricht, das
\NFolio{1}{164}identische Verschwinden nicht stattfindet, sondern eine Endgleichung von der Ordnung $mnp$ auftritt, so muss dies auch der
Grad der Endgleichung im allgemeinen Falle sein.

Hiermit ist das Bezout'sche Theorem für den Fall von
drei homogenen quaternären Gleichungen bewiesen.

Dass wir uns hier auf drei Gleichungen beschränkt haben,
ist lediglich im Interesse der Einfachheit geschehen. Die Erweiterung, die für den Fall von $n$ Gleichungen mit $n + 1$ homogenen Unbekannten erforderlich ist, ergiebt sich von selbst, und
kann dem Leser überlassen bleiben.

Für unsere allgemeine Aufgabe wollen wir nur noch bemerken, dass sich aus diesen Betrachtungen ergiebt, dass das
Problem der Algebra, sofern es sich auf die Lösung irgend
welcher algebraischer Gleichungen bezieht, damit zurückgeführt
ist auf die Behandlung \emph{einer Kette von Gleichungen mit je
einer Unbekannten}.

\WSec{1}{51}{Zerlegbare und unzerlegbare Functionen.}{Zerlegbare und unzerlegbare Functionen.}
Unter den ganzen rationalen Functionen mehrerer Veränderlichen müssen \emph{zerlegbare} und \emph{unzerlegbare} unterschieden
werden.

Eine ganze rationale Function von irgend welchen Veränderlichen heisst \emph{zerlegbar}, wenn sie als Product von wenigstens
zwei ganzen rationalen Functionen derselben Veränderlichen darstellbar ist; ist sie nicht als ein solches Product darstellbar, so
heisst sie \emph{unzerlegbar}.

Wenn eine Function zerlegbar ist, so ist der Grad jedes
der Factoren niedriger als der Grad der Function selbst. Eine
\emph{lineare} Function ist also immer unzerlegbar, und \emph{jede ganze
rationale Function lässt sich in eine endliche Anzahl
unzerlegbarer Functionen zerlegen.}

Wir nennen eine ganze Function $W$ durch eine andere $w$
theilbar, wenn eine dritte ganze Function $w'$ existirt, so dass
\[W = w\,w'\]
ist. Daraus folgt dann, dass, wenn $U$ eine durch $w$ theilbare
und $V$ eine beliebige ganze Function ist, auch das Product $UV$
\NFolio{1}{165}durch $w$ theilbar ist, und dass, wenn $U$, $U'$, $U''\ldots$ durch $w$
theilbare, $V$, $V'$, $V''\ldots$ beliebige ganze rationale Functionen sind,
auch $UV + U'V' + U''V''\ldots$ durch $w$ theilbar ist.

Ist $W$ durch $w$ theilbar, so sagt man auch, $w$ \emph{geht in $W$ auf}.

Zwei ganze rationale Functionen $U$, $V$, die nicht durch eine und dieselbe
ganze rationale Function theilbar sind, heissen \emph{relativ prim
oder theilerfremd}.

Wir beweisen den Satz:

I. \emph{Sind $U$, $V$, $v$ ganze rationale Functionen irgend welcher
Veränderlichen, sind $U$ und $v$ relativ prim und $UV$ durch $v$ theilbar,
so ist $V$ durch $v$ theilbar.}

Dieser Satz entspricht genau einem bekannten Fundamentalsatz aus der Lehre
von den ganzen Zahlen, dass nämlich, wenn ein Product von zwei ganzen
Zahlen durch eine dritte ganze Zahl theilbar ist, die zu dem einen Factor
theilerfremd ist, der andere Factor durch diese Zahl theilbar sein muss.

Wir beweisen ihn durch vollständige Induction. Sind $U$, $V$, $v$ nur von
\emph{einer} Veränderlichen $x$ abhängig, so ist der Satz richtig; denn
nach \Go{\Here-s-1-6}{\S.\,6} (Satz I) kann man in diesem Falle, wenn $U$ und $v$ relativ
prim sind, zwei andere ganze Functionen $P$ und $p$ von $x$ so bestimmen,
dass
\[PU + pv = 1,\]
woraus durch Multiplication mit $V$
\[PUV + pVv = V\]
folgt, und daraus ersieht man, dass, wenn $UV$ durch $v$ theilbar ist,
auch $V$ durch $v$ theilbar sein muss.

Wir nehmen also an, der Satz, den wir beweisen wollen, sei für Functionen
von $n$ und weniger Veränderlichen bewiesen, und wir leiten daraus seine
Richtigkeit für Functionen von $n + 1$ Veränderlichen ab.

Dazu ist erforderlich, dass wir aus dem als richtig vorausgesetzten
Theorem I einige Folgerungen ziehen, als deren Schluss sich dann die
Gültigkeit des Theorems für die nächst höhere Variablenzahl ergiebt.

Ist $v$ eine unzerlegbare Function, so ist eine andere Function $U$
derselben Veränderlichen entweder relativ prim zu $v$ oder durch $v$
theilbar. Daraus folgt nach I., dass ein Product von
\NFolio{1}{166}zwei Functionen $UV$ nur dann durch $v$ theilbar sein kann, wenn
einer der beiden Factoren durch $v$ theilbar ist. Dasselbe gilt
für ein Product von mehreren Functionen, und so folgt aus I.
das Theorem:

II. \emph{Ein Product aus mehreren ganzen rationalen Functionen ist nur dann durch eine unzerlegbare Function $v$ theilbar, wenn wenigstens einer der Factoren des Productes durch $v$ theilbar ist.}

Wenn eine ganze rationale Function $U$ auf zwei Arten in
unzerlegbare Factoren zerlegt ist,
\[U = v\,v'\,v''\dots = w\,w'\,w''\dots,\]
so muss nach II. wenigstens einer der Factoren $v, v', v''\dots$
durch $w$ theilbar sein, also etwa $v$. Dann aber kann, da auch
$v$ unzerlegbar ist, $v$ von $w$ nur durch einen constanten Factor
verschieden sein.

Demnach ist, wenn $c$ dieser constante Factor ist,
\[c\,v'\,v''\cdots = w'\,w''\dots,\]
woraus folgt, dass eine der Functionen $v', v''\dots$, etwa $v'$, durch
$w'$ theilbar ist, und sich also von $w'$ nur durch einen constanten
Factor unterscheidet.

Wir erhalten also als zweite Folgerung aus dem Theorem I:

III. \emph{Eine ganze rationale Function kann, von constanten Factoren abgesehen, nur auf eine Art in unzerlegbare Factoren zerlegt werden}.

Hieraus ergiebt sich der Begriff des \emph{grössten gemeinschaftlichen
Theilers} von zwei oder mehr ganzen rationalen Functionen
$U, V\dots$ Man versteht darunter das Product aller
unzerlegbaren Factoren, die in den Zerlegungen jeder der Functionen
$U, V\dots$ vorkommen, oder die Function möglichst hohen
Grades, die in allen Functionen $U, V\dots$ aufgeht. Nach III. ist
diese Function, von einem constanten Factor abgesehen, für jedes
Functionensystem $U, V\dots$ vollständig bestimmt.

Mehrere Functionen $U, V, W\dots$ heissen relativ prim, wenn
keine zwei von ihnen einen gemeinsamen Theiler haben.

Alle diese Definitionen und Sätze sind genau analog mit
sehr bekannten Sätzen der elementaren Zahlenlehre, die dort als
Folgerungen des Algorithmus des grössten gemeinschaftlichen
\NFolio{1}{167}Theilers auftreten, nur dass hier die unzerlegbaren Functionen
die Rolle der Primzahlen übernehmen.

Wir führen noch einen solchen Satz an:

IV. \emph{Sind $u$, $v$ relativ prim und $Uu$, $Uv$ durch $w$
theilbar, so ist $U$ durch $w$ theilbar}.

Denn zerlegt man die ganzen rationalen Functionen $U, u, v, w$
in ihre unzerlegbaren Factoren, so muss irgend ein Factor von
$w$, da er nicht in $u$ und $v$ zugleich vorkommen kann, in $U$ aufgehen. Hebt man ihn aus $U$ und $w$ weg, so kann man ebenso
für einen nächsten Factor von $w$ schliessen u.\,s.\,f.

Wir betrachten nun ganze rationale Functionen einer Veränderlichen $t$
\[f(t) = u_0 t^m + u_1 t^{m-1} + \cdots + u_{m-1} t + u_m,\]
deren Coëfficienten ganze rationale Functionen von $n$ Veränderlichen $x$ sind, von denen $t$ unabhängig ist.

Sind die Coëfficienten $u_0, u_1 \ldots u_m$ ohne gemeinsamen
Theiler, so heisst $f(t)$ \emph{primitiv}, im anderen Falle wird der
grösste gemeinschaftliche Theiler der Coëfficienten $u_0, u_1 \ldots u_m$
der \emph{Theiler der Function} $f(t)$ genannt (vgl. \Go{\Here-s-1-2}{\S.\,2}).

Wir schliessen, immer unter Voraussetzung der Gültigkeit
von I:

V. \emph{Das Product von zwei primitiven Functionen $f(t)$
und $\varphi(t)$ ist wieder eine primitive Function und
der Theiler eines Productes zweier imprimitiver
Functionen ist gleich dem Product der Theiler
beider Factoren.}

Der Beweis ist ganz so wie für den entsprechenden Satz
in \Go{\Here-s-1-2}{\S.\,2}.

Es seien
\Weq{}{1}{\begin{aligned}
f(t) &= u_0 t^m + u_1 t^{m-1} + \cdots + u_m \\
\varphi(t) &= v_0 t^\mu + v_1 t^{\mu-1} + \cdots + v_\mu
\end{aligned}}
zwei primitive Functionen und
\Weq{}{2}{F(t) = U_0 t^{m+\mu} + U_1 t^{m+\mu-1} + \cdots + U_{m+\mu}}
ihr Product. Es ist dann, wenn $r$ und $s$ irgend zwei Ziffern aus
den Reihen $0, 1 \ldots m$, und $0, 1, 2 \ldots \mu$ bedeuten (\Go{\Here-s-1-2}{\S.\,2})
\Weq{e-1-51-3}{3}{\begin{aligned}
U_{r+s} &= u_r v_s + u_{r-1} v_{s+1} + \cdots \\
&\qquad + u_{r+1} v_{s-1} + \cdots
\end{aligned}}

\NFolio{1}{168}Wenn nun $w$ irgend eine unzerlegbare Function ist, die
weder in allen $u_r$ noch in allen $v_s$ aufgeht, so wählen wir in \Go{\Here-e-1-51-3}{(3)}
$r$ und $s$ so, dass $u_r$ das erste nicht durch $w$ theilbare $u$ ist, also
$u_{r-1}, u_{r-2}\dots$ durch $w$ theilbar sind, und dass ebenso $v_s$ das
erste, nicht durch $w$ theilbare $v$ wird. Dann kann auch $U_{r+s}$
nicht durch $w$ theilbar sein, weil alle Glieder, mit Ausnahme
des ersten, durch $w$ theilbar sind, d.\,h. $F(t)$ ist primitiv.

Daraus folgt unmittelbar, wenn $p$ und $q$ irgend welche ganze
rationale Functionen der $x$ sind, dass $pq$ der Theiler des Productes
der beiden imprimitiven Functionen $pf(t)$, $q\varphi(t)$ ist, also
der zweite Theil des Satzes V. Daraus folgt weiter:

VI. \emph{Wenn eine ganze rationale Function $F(t)$ der $n+1$ Variablen $x$ und $t$ in zwei Factoren zerlegbar ist, die in Bezug auf $t$ ganz, in Bezug auf die $x$ wenigstens rational sind, so ist sie auch in zwei Functionen zerlegbar, die in $x$ und $t$ ganz und rational sind}.

Denn nach der Voraussetzung giebt es eine ganze rationale
Function $w$ der $x$ allein und zwei ganze rationale Functionen
der $x$ und $t$, $f_1(t)$, $\varphi_1(t)$, so dass
\[w\,F(t) = f_1(t)\,\varphi_1(t),\]
und nach (V) muss $w$ in dem Product der Theiler von $f_1(t)$ und
$\varphi_1(t)$ aufgehen, so dass wir auch
\[F(t) = f(t)\,\varphi(t)\]
erhalten, worin $f(t)$, $\varphi(t)$ gleichfalls ganze rationale Functionen
von $x$ und $t$, und zwar in Bezug auf $t$ von demselben Grade wie
$f_1(t)$ und $\varphi_1(t)$ sind, w.\,z.\,b.\,w. --- Hieraus schliessen wir weiter,
dass zwei Functionen $F(t)$, $f(t)$, die als ganze rationale Functionen
der $n+1$ Veränderlichen $x$ und $t$ betrachtet, in dem oben definirten
Sinne relativ prim sind, sich auch, als Functionen von $t$
allein betrachtet, und nach dem Algorithmus des grössten gemeinschaftlichen
Theilers behandelt (\Go{\Here-s-1-6}{\S.\,6}), als relativ prim erweisen
müssen. Denn wenn sie einen gemeinsamen Theiler hätten, der in
Bezug auf $t$ ganz, in Bezug auf die $x$ gebrochen wäre, so liesse
sich eine ganze Function $T$ von $x$ und $t$ und eine ganze Function
$P$ der $x$ allein so bestimmen, dass
\[P\,F(t) = T\,F_1(t), \qquad P\,f(t) = T\,f_1(t)\]
wäre, worin $F_1, f_1$ ganze Functionen ohne gemeinsamen Theiler
\NFolio{1}{169}sind. Nach IV müsste also $P$ im Theiler von $T$ aufgehen, und
es könnten $F(t)$ und $f(t)$ nicht relativ prim sein. Es lassen
sich also nach \Go{\Here-s-1-6}{\S.\,6} zwei ganze rationale Functionen $Q$, $q$ von $x$
und $t$ und eine ganze rationale Function $X$ von den $x$ allein so
bestimmen, dass die Identität
\Weq{e-1-51-4}{4}{QF(t) + qf(t) = X}
besteht.

Ist nun $\Phi(t)$ eine weitere ganze rationale Function von $x$
und $t$, so folgt aus \Go{\Here-e-1-51-4}{(4)} durch Multiplication mit $\Phi(t)$
\[Q\Phi(t)F(t) + q\Phi(t)f(t) = X\Phi(t),\]
und wenn also $\Phi(t)F(t)$ durch $f(t)$ theilbar ist, so ist hiernach
auch $X\Phi(t)$ durch $f(t)$ theilbar.

Demnach können wir, wenn $\varphi(t)$ und $\psi(t)$ wieder zwei ganze
Functionen von $x$ und $t$ bedeuten, setzen
\Weq{e-1-51-5}{5}{\begin{aligned} X\Phi(t) &= \varphi(t)f(t) \\ F(t)\Phi(t) &= \psi(t)f(t). \end{aligned}}

Multiplicirt man die zweite dieser Gleichungen mit $X$ und
setzt aus der ersten für $X\Phi(t)$ den Ausdruck $\varphi(t)f(t)$ ein, so
lässt sich $f(t)$ wegheben und es folgt
\[\varphi(t)F(t) = X\psi(t).\]

Nach IV. muss also $X$ sowohl im Theiler von $\varphi(t)f(t)$ als
im Theiler von $\varphi(t)F(t)$ aufgehen, und da die Functionen $f(t)$
und $F(t)$ und mithin auch ihre Theiler relativ prim sind, so muss
$X$ im Theiler von $\varphi(t)$ aufgehen. Setzen wir also demnach
\[\varphi(t) = X\varphi_1(t),\]
so folgt aus \Go{\Here-e-1-51-5}{(5)}
\[\Phi(t) = \varphi_1(t)f(t),\]
d.\,h. $\Phi(t)$ ist durch $f(t)$ theilbar, also:

VII. \emph{Sind $F(t)$ und $f(t)$ relativ prim und $\Phi(t)F(t)$
durch $f(t)$ theilbar, so ist $\Phi(t)$ durch $f(t)$
theilbar}.

Dies aber ist nichts Anderes als das Theorem I für Functionen
von $n + 1$ Variablen, und I. ist somit allgemein bewiesen.

\NextFolio{1}{170}\WSec{1}{52}{\Example{167}Tschirnhausen-Transformation.}{Tschirnhausen-Transformation.}
Wir machen von der Theorie der symmetrischen Functionen und der Resultantenbildung noch eine wichtige Anwendung auf die von Tschirnhausen\footnote{Acta eruditorum, Leipzig 1683.} herrührende Transformation algebraischer Gleichungen.

Es sei
\Weq{e-1-52-1}{1}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n}
irgend eine Function $n^{\text{ten}}$ Grades, und
\Weq{}{2}{y = \frac{\chi(x)}{\psi(x)}}
irgend eine (ganze oder gebrochene) rationale Function von $x$, bei der wir nur die eine Voraussetzung machen, dass $f(x)$ und $\psi(x)$ \emph{keinen gemeinsamen Theiler} haben sollen. Nach dem Schlusssatz von \Go{\Here-s-1-6}{\S.\,6} können wir dann die Functionen $F(x)$ und $\varphi(x)$, letztere höchstens vom Grade $n-1$, so bestimmen, dass
\Weq{}{3}{\chi(x) = F(x) f(x) + \varphi(x) \psi(x)}
wird, so dass, sobald für $x$ eine Wurzel der Gleichung
\Weq{e-1-52-4}{4}{f(x) = 0}
gesetzt wird,
\[\frac{\chi(x)}{\psi(x)} = \varphi(x)\]
wird. Da wir nun die Werthe von $y$ \emph{nur für solche Werthe von $x$, die Wurzeln von \Go{\Here-e-1-52-4}{(4)} sind}, betrachten werden, so verlieren wir nichts an Allgemeinheit, wenn wir von vornherein
\[y = \varphi(x),\]
also gleich einer ganzen Function $(n-1)^{\text{ten}}$ Grades setzen. Es sei also
\Weq{e-1-52-5}{5}{y = \varphi(x) = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_{n-1} x^{n-1},}
worin die Coëfficienten $\alpha$ vorläufig noch ganz unbestimmt bleiben.

Bezeichnen wir mit
\Weq{e-1-52-6}{6}{x_1, x_2 \ldots x_n}
\NFolio{1}{171}die Wurzeln der Gleichung \Go{\Here-e-1-52-4}{(4)}, so ergeben sich aus \Go{\Here-e-1-52-5}{(5)} die entsprechenden Werthe von $y$:
\Weq{e-1-52-7}{7}{y_1 = \varphi(x_1), \quad y_2 = \varphi(x_2) \ldots y_n = \varphi(x_n),}
und das Product
\Weq{}{8}{\Phi(y) = (y - y_1)(y - y_2) \ldots (y - y_n)}
ist eine \emph{symmetrische Function} der Grössen \Go{\Here-e-1-52-6}{(6)}, die sich also \emph{rational durch die Coëfficienten von $f(x)$ ausdrücken lässt}.

In dieser Weise dargestellt, möge $\Phi(y)$ den Ausdruck haben
\Weq{}{9}{\Phi(y) = y^n + b_1 y^{n-1} + b_2 y^{n-2} + \cdots + b_{n-1} y + b_n.}

Die Coëfficienten $b_\nu$ werden nach \Go{\Here-s-1-7}{\S.\,7} durch die $y_i$ bestimmt mittelst der Formeln
\[b_1 = -\sum y_1, \quad b_2 = \sum y_1 y_2, \quad b_3 = -\sum y_1 y_2 y_3 \ldots,\]
woraus sich ergiebt, \emph{dass $b_\nu$ eine ganze rationale und homogene Function $\nu^{\text{ten}}$ Grades von den Variablen $\alpha_0,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$ ist}.

$\Phi(y)$ ist nichts Anderes als die Resultante der beiden Gleichungen
\Weq{e-1-52-10}{10}{f(x) = 0, \quad \varphi(x) - y = 0,}
und nach \Go{\Here-s-1-49}{\S.\,49} kann man auch umgekehrt die gemeinsame Wurzel dieser beiden Gleichungen \Go{\Here-e-1-52-10}{(10)}, wenn $y$ einem der Werthe $y_1, y_2 \ldots y_n$ gleich wird, rational durch die Coëfficienten von \Go{\Here-e-1-52-10}{(10)}, d.\,h. rational durch $a_i$, $\alpha_i$, $y$ ausdrücken, vorausgesetzt, dass \emph{nur eine solche gemeinsame Wurzel vorhanden ist.}

Dies wird dann eintreten, wenn die $n$ Werthe $y_1, y_2 \ldots y_n$ von einander verschieden sind. Dann erhält man einen Ausdruck
\[x = \beta_0 + \beta_1 y + \beta_2 y^2 + \cdots + \beta_{n-1} y^{n-1},\]
der gültig ist, wenn für $x$ einer der Werthe \Go{\Here-e-1-52-6}{(6)} und für $y$ der zugehörige Werth \Go{\Here-e-1-52-7}{(7)} gesetzt wird. Die Grössen $\beta_i$ sind aus den $a_i$ und $\alpha_i$ rational zusammengesetzt.

Kommen aber unter den Werthen $y_1, y_2 \ldots y_n$ mehrere gleiche vor, so erfordert die Bestimmung der zugehörigen Werthe der $x$ noch die Auflösung einer Gleichung des entsprechenden Grades. \emph{Dieser Grad ist aber immer kleiner als $n$}, da die Function $\varphi(x)$ höchstens für $n-1$ Werthe von $x$ denselben Werth $y$ erhalten kann. Wenn also die Gleichung
\Weq{e-1-52-11}{11}{\Phi(y) = 0}
\NFolio{1}{172}vollständig gelöst ist, so ist damit auch die Gleichung \Go{\Here-e-1-52-1}{(1)} vollständig gelöst [wenn \Go{\Here-e-1-52-11}{(11)} $n$ verschiedene Wurzeln hat] oder wenigstens auf die Lösung einer Gleichung niederen Grades zurückgeführt [wenn \Go{\Here-e-1-52-11}{(11)} gleiche Wurzeln hat].

Demnach betrachten wir \Go{\Here-e-1-52-11}{(11)} als eine Umformung der Gleichung \Go{\Here-e-1-52-1}{(1)}, und die Bildung von \Go{\Here-e-1-52-11}{(11)} aus \Go{\Here-e-1-52-1}{(1)} heisst die \emph{Tschirnhausen-Transformation} der Gleichung \Go{\Here-e-1-52-1}{(1)}.

Der Zweck einer solchen Transformation ist, die Coëfficienten $\alpha_i$ so zu bestimmen, dass $\Phi(y)$ eine einfachere Gestalt erhält als $f(x)$.

Man kann die Coëfficienten $b_\nu$ bilden, wenn man die Potenzsummen der $y_i$ kennt (\Go{\Here-s-1-42}{\S.\,42}).

Bezeichnen wir die Summen der $m^{\text{ten}}$ Potenzen der $x_i$ mit $s_m$, der $y_i$ mit $\sigma_m$, also
\[s_m = S x_i^m, \qquad \sigma_m = S y_i^m,\]
so können wir $\sigma_m$ durch die $s_m$ auf folgende Art bilden.

Wir entwickeln zunächst $y^m$ nach dem polynomischen Lehrsatz (\Go{\Here-s-1-12}{\S.\,12}), setzen also
\Weq{e-1-52-12}{12}{y^m = \sum\limits^{\nu} \frac{\Pi(m)}{\Pi(\nu_0)\,\Pi(\nu_1)\,\dots\,\Pi(\nu_{n-1})}\, \alpha_0^{\nu_0}\alpha_1^{\nu_1}\dots\alpha_{n-1}^{\nu_{n-1}}\, x^{\nu_1+2\nu_2\cdots+(n-1)\nu_{n-1}},
\Sic{1x35}}
worin die Summe sich auf alle \emph{nicht negativen} ganzzahligen Werthe von $\nu_0, \nu_1 \dots \nu_{n-1}$ erstreckt, die der Bedingung
\Weq{}{13}{\nu_0 + \nu_1 + \cdots + \nu_{n-1} = m}
genügen. Setzen wir dann in \Go{\Here-e-1-52-12}{(12)} $x_1, x_2 \dots x_n$ für $x$ und bilden die Summe der so erhaltenen Werthe von $y_1^m, y_2^m \dots y_n^m$, so folgt
\Weq{}{14}{\sigma_m = \sum\limits^{\nu} \frac{\Pi(m)}{\Pi(\nu_0)\,\Pi(\nu_1)\,\dots\,\Pi(\nu_{n-1})}\, s_{\nu_1+2\nu_2+\cdots+(n+1)\nu_{n-1}}\, \alpha_0^{\nu_0}\alpha_1^{\nu_1}\dots\alpha_{n-1}^{\nu_{n-1}}.
\Sic{1x36}}

Hierdurch ist $\sigma_m$ als ganze homogene Function $m^{\text{ter}}$ Ordnung der $\alpha_0,\Br  \alpha_1 \dots\Br  \alpha_{n-1}$ dargestellt. Eine etwas vereinfachte Schreibweise erhält man nach der zweiten Darstellung von Formen (\Go{\Here-s-1-15}{\S.\,15}). Lassen wir $\mu_1, \mu_2 \dots \mu_m$ unabhängig von einander die Reihe der Zahlen $0, 1 \dots n-1$ durchlaufen, so wird, wenn in einer Combination $\nu_0$ mal der Index 0, $\nu_1$ mal der Index 1, $\nu_2$ mal der Index 2, \dots{} $\nu_{n-1}$ mal der Index $n-1$ vorkommt,
\[\nu_0 + \nu_1 + \nu_2 + \cdots + \nu_{n-1} = m\]
und
\[\Folio{1}{173}\mu_1 + \mu_2 + \cdots + \mu_m = \nu_1 + 2\nu_2 + \cdots + (n-1)\nu_{n-1},\]
und danach kann der Ausdruck für $\sigma_m$ so dargestellt werden:
\Weq{}{15}{\sigma_m = \sum\limits^{\mu} s_{\mu_1+\mu_2+\ldots+\mu_m}\, \alpha_{\mu_1}\alpha_{\mu_2}\ldots\alpha_{\mu_m}.}

Beispielsweise wird
\Weq{e-1-52-16}{16}{\begin{aligned}
\sigma_1 &= \alpha_0 s_0 + \alpha_1 s_1 + \cdots + \alpha_{n-1} s_{n-1} \\
\sigma_2 &= \sum\limits^{i,k} s_{i+k}\, \alpha_i \alpha_k \\
\sigma_3 &= \sum\limits^{h,i,k} s_{h+i+k}\, \alpha_h \alpha_i \alpha_k,
\end{aligned}}
worin $h$, $i$, $k$ die Reihe der Zahlen $0, 1, 2 \ldots n-1$ durchlaufen.

\WSec{1}{53}{Anwendung auf die cubischen und biquadratischen Gleichungen.}{Anwendung auf die cubischen und biquadratischen Gleichungen.}
Das Ziel, das schon Tschirnhausen bei dieser Transformation im Auge gehabt hat, bestand darin, durch Bestimmung der Substitutionscoëfficienten $\alpha_0,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$ in der umgeformten Gleichung $\Phi(y) = 0$ so viele Glieder zum Verschwinden zu bringen, dass die Gleichung lösbar wird. Es gelingt dies leicht bei den Gleichungen dritten und vierten Grades, wenn es auch nicht einfach ist, und nicht ohne weitläufige Rechnungen möglich scheint, die sonst bekannten Formeln auf diesem Wege abzuleiten.

Nehmen wir zunächst die cubische Gleichung
\Weq{e-1-53-1}{1}{x^3 + a x^2 + b x + c = 0,}
die wir durch die Substitution
\Weq{}{2}{y = \alpha + \beta x + \gamma x^2}
umformen. Um die Gleichung für $y$
\Weq{e-1-53-3}{3}{y^3 + A y^2 + B y + C = 0}
auf eine reine cubische Gleichung zurückzuführen, haben wir die Verhältnisse $\alpha:\beta:\gamma$ aus den beiden Gleichungen
\Weq{e-1-53-4}{4}{A = 0, \quad B = 0}
zu bestimmen, von denen die erste linear, die zweite quadratisch ist.

Die Gleichungen \Go{\Here-e-1-53-4}{(4)} sind gleichbedeutend mit
\Weq{}{5}{\sigma_1 = 0, \quad \sigma_2 = 0}
\NFolio{1}{174}und ergeben also nach \Go{\Here-e-1-52-16}{(16) des vorigen Paragraphen}
\[\alpha s_0 + \beta s_1 + \gamma s_2 = 0,\]
\[\Tight \alpha^2 s_0 + 2\alpha\beta s_1 + 2\alpha\gamma s_2 + \beta^2 s_2 + 2\beta\gamma s_3 + \gamma^2 s_4 = 0,\]
worin $s_0 = 3$ ist. Multiplicirt man die letztere Gleichung mit $s_0$ und zieht das Quadrat der ersten davon ab, so folgt
\Weq{e-1-53-6}{6}{\beta^2(s_0 s_2 - s_1^2) + 2\beta\gamma(s_0 s_3 - s_1 s_2) + \gamma^2(s_0 s_4 - s_2^2) = 0.}

Die Discriminante dieser quadratischen Gleichung
\[(s_0 s_3 - s_1 s_2)^2 - (s_0 s_2 - s_1^2)(s_0 s_4 - s_2^2)\]
giebt entwickelt
\[-s_0(s_0 s_2 s_4 - s_0 s_3^2 - s_1^2 s_4 - s_2^3 + 2 s_1 s_2 s_3),\]
ist also, wenn $D$ die Discriminante der cubischen Gleichung \Go{\Here-e-1-53-1}{(1)} bedeutet [\Go{\Here-e-1-46-9}{\S.\,46, (9)}], gleich $-3D$, und die Auflösung von \Go{\Here-e-1-53-6}{(6)} giebt also
\Weq{e-1-53-7}{7}{\frac{\beta}{\gamma} = \frac{-(s_0 s_3 - s_1 s_2) + \sqrt{-3D}}{s_0 s_2 - s_1^2}.}

Damit ist die Gleichung \Go{\Here-e-1-53-3}{(3)} auf eine reine Gleichung zurückgeführt, die zu ihrer Lösung nur noch das Ziehen einer Cubikwurzel erfordert. Welches Vorzeichen wir der in \Go{\Here-e-1-53-7}{(7)} vorkommenden Quadratwurzel geben wollen, steht in unserem Belieben.

Um die Tschirnhausen-Transformation für die biquadratische Gleichung zu benutzen, kann man etwa so verfahren, dass man in der umgeformten Gleichung
\Weq{e-1-53-8}{8}{y^4 + b_1 y^3 + b_2 y^2 + b_3 y + b_4 = 0}
die $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3$ so bestimmt, dass
\Weq{e-1-53-9}{9}{b_1 = 0, \quad b_3 = 0}
wird, wodurch \Go{\Here-e-1-53-8}{(8)} in eine quadratische Gleichung für $y^2$ übergeht, aus deren Wurzeln noch die Quadratwurzeln gezogen werden müssen, so dass, nachdem die Gleichungen \Go{\Here-e-1-53-9}{(9)} gelöst sind, noch zweimal eine Quadratwurzel gezogen werden muss.

Wenn man mittelst der ersten Gleichung \Go{\Here-e-1-53-9}{(9)} aus der zweiten $\alpha_0$ eliminirt, so entsteht eine homogene cubische Gleichung zwischen $\alpha_1, \alpha_2, \alpha_3$. Man kann daher eines von den beiden Verhältnissen $\alpha_1:\alpha_2:\alpha_3$ beliebig annehmen, z.\,B. $\alpha_3 = 0$ setzen, und erhält zur Bestimmung des anderen eine \emph{cubische Gleichung}. Dadurch ist dann die Lösung der biquadratischen Gleichung auf die einer cubischen und auf Quadratwurzeln zurückgeführt.

\NextFolio{1}{175}\WSec{1}{54}{Die Tschirnhausen-Transformation der Gleichung fünften Grades.}{Die Tschirnhausen-Transformation der Gleichung fünften Grades.}
Will man auf die Gleichung fünften Grades
\Weq{}{1}{x^5 + a_1 x^4 + a_2 x^3 + a_3 x^2 + a_4 x + a_5 = 0}
die Tschirnhausen-Transformation anwenden, so hat man
\Weq{}{2}{y = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \alpha_3 x^3 + \alpha_4 x^4}
zu setzen, und erhält die Transformirte
\Weq{e-1-54-3}{3}{y^5 + b_1 y^4 + b_2 y^3 + b_3 y^2 + b_4 y + b_5 = 0.}

Der nächstliegende Gedanke wäre nun, die Verhältnisse der
fünf Unbekannten $\alpha$ so zu bestimmen, dass
\Weq{e-1-54-4}{4}{b_1 = 0, \quad b_2 = 0, \quad b_3 = 0, \quad b_4 = 0}
würde, wodurch \Go{\Here-e-1-54-3}{(3)} auf eine reine Gleichung zurück käme, und
dies war wohl auch das Ziel, das Tschirnhausen im Auge
hatte. Aber von den vier Gleichungen \Go{\Here-e-1-54-4}{(4)} ist die erste linear,
die zweite quadratisch, die dritte vom dritten und die vierte vom
vierten Grade. Die Endgleichung, die man daraus ableiten kann,
wird daher (nach \Go{\Here-s-1-50}{\S.\,50}) vom Grade $2\cdot 3\cdot 4 = 24$, und daher
kann daraus für die Lösung der Gleichung fünften Grades kein
Nutzen gezogen werden. Man sucht daher zunächst nur den
beiden Gleichungen zu genügen
\Weq{e-1-54-5}{5}{b_1 = 0, \quad b_2 = 0,}
wodurch die Gleichung \Go{\Here-e-1-54-3}{(3)} in eine Form übergeht, die nach
F. Klein (Vorlesungen über das Ikosaëder) eine \Example{63}\emph{Hauptgleichung} fünften Grades genannt wird.

Zur Befriedigung der beiden Gleichungen \Go{\Here-e-1-54-5}{(5)} haben wir die
Verfügung über die vier Verhältnisse $\alpha_0 : \alpha_1 : \alpha_2 : \alpha_3 : \alpha_4$, und wir
können diese Grössen noch auf mannigfaltige Art zur Vereinfachung der Gleichung fünften Grades benutzen.

Wir kommen in einem späteren Abschnitt ausführlicher auf
diesen Gegenstand zurück und beschränken uns hier darauf, die
Ziele im Allgemeinen zu bezeichnen. Der Anschaulichkeit wegen
bedienen wir uns einer geometrischen Einkleidung, die übrigens
zum Verständniss der algebraischen Theorie, wie sie später
gegeben werden soll, durchaus nicht wesentlich ist.

\NFolio{1}{176}Wenn wir mit Hülfe der linearen Gleichung $b_1 = 0$ von
den fünf Grössen $\alpha$ die eine, etwa $\alpha_0$, durch die übrigen ausdrücken, so können wir die vier übrigen $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4$ als homogene Coordinaten eines Raumpunktes betrachten. Die Gleichung
$b_2 = 0$ stellt dann eine Fläche zweiter Ordnung dar, $b_3 = 0$
eine Fläche dritter Ordnung, $b_4 = 0$ eine Fläche vierter Ordnung, $b_5 = 0$ eine Fläche fünfter Ordnung.

Wollte man also $b_2$, $b_3$, $b_4$ zugleich zu Null machen und
dadurch die gegebene Gleichung auf eine reine reduciren, so
müsste man einen der 24 Schnittpunkte von drei Flächen
zweiter, dritter, vierter Ordnung bestimmen, der von einer Gleichung $24^{\text{ten}}$ Grades abhängt.

Statt nun so zu verfahren, sucht man auf der Fläche
$b_2 = 0$ eine gerade Linie zu bestimmen. Solcher gerader Linien
giebt es auf jeder Fläche zweiter Ordnung eine oder zwei
Schaaren (reell oder imaginär), und man kann eine dieser Geraden
\emph{durch Quadratwurzeln} bestimmen, wie weiter unten ausgeführt werden soll. Die Ermittelung eines Schnittpunktes einer
dieser geraden Linien mit der Fläche $b_3 = 0$ führt dann auf
eine Gleichung dritten Grades, und wenn man noch durch Bestimmung eines gemeinsamen Factors der $\alpha$ den Coëfficienten
$b_4 = 1$ macht, so erhält die Gleichung für $y$ die Gestalt
\Weq{}{6}{y^5 + y + b = 0,}
wodurch $y$ als Function \emph{einer} Variabeln $b$ bestimmt ist.

Diese Gleichungsform wird gewöhnlich nach dem englischen
Mathematiker Jerrard genannt, der sie im Jahre 1834 bekannt
machte. Sie ist aber schon viel früher (1786) von E. J. Bring
in Lund publicirt worden\footnote{Vgl. F. Klein, Vorlesungen über das Ikosaëder, S.~143.}. Wir nennen sie daher die Bring-Jerrard'sche Form.

Ebensogut könnte man durch eine Gleichung vierten Grades
$b_4 = 0$ machen, und würde eine zweite Normalform der Gleichung
fünften Grades erhalten:
\Weq{}{7}{y^5 + y^2 + b = 0,}
die die gleiche Berechtigung hat, wie die Bring-Jerrard'sche
Form.

Für die Lösung der Gleichung fünften Grades freilich wird
durch diese Betrachtungen nichts gewonnen. Ihr Nutzen besteht
\NFolio{1}{177}darin, dass die Gleichung fünften Grades auf eine Normalform zurückgeführt wird, die nur von einem veränderlichen Coëfficienten abhängt. Dies kann auf unendlich viele verschiedene Arten erreicht werden und gelingt am einfachsten, nämlich ohne Lösung einer Gleichung dritten oder vierten Grades, wenn man die Gleichung fünften Grades $b_5 = 0$ selbst als eine Umformung der gegebenen Gleichung fünften Grades betrachtet. Hat man nämlich die Gleichung $b_5 = 0$ gelöst, so wird einer der fünf Werthe von $y$ gleich 0, und die gegebene Gleichung fünften Grades ist damit zugleich gelöst.

\UnitStart{c-1-5}{1}{Abschnitt 5. Lineare Transformation.}{Band I, Abschnitt 5}
\NextFolio{1}{178}\ChapterHead{Fünfter Abschnitt.}{Lineare Transformation.}
\WSec{1}{55}{Einführung der linearen Transformation.}{Einführung der linearen Transformation.}
Wenn wir in irgend welchen Functionen, die von den $m$ Veränderlichen $x_1, x_2 \ldots x_m$ abhängen, für diese Veränderlichen lineare Ausdrücke einsetzen, die von $m$ neuen Veränderlichen $x_1', x_2' \ldots x_m'$ abhängen
\Weq{e-1-55-1}{1}{\begin{aligned}
x_1 &= \alpha_1^{(1)} x_1' + \alpha_1^{(2)} x_2' + \cdots + \alpha_1^{(m)} x_m', \\
x_2 &= \alpha_2^{(1)} x_1' + \alpha_2^{(2)} x_2' + \cdots + \alpha_2^{(m)} x_m', \\
& \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x_m &= \alpha_m^{(1)} x_1' + \alpha_m^{(2)} x_2' + \cdots + \alpha_m^{(m)} x_m',
\end{aligned}}
so nennen wir dies eine \emph{lineare Substitution}, und das Ergebniss eine \emph{lineare Transformation}.

Die Grösse
\Weq{}{2}{r = \begin{vmatrix}
\alpha_1^{(1)}, & \alpha_1^{(2)} & \ldots & \alpha_1^{(m)} \\
\alpha_2^{(1)}, & \alpha_2^{(2)} & \ldots & \alpha_2^{(m)} \\
\multicolumn{4}{c}{\cdot\ \cdot\ \cdot\ \cdot\ \cdot} \\
\alpha_m^{(1)}, & \alpha_m^{(2)} & \ldots & \alpha_m^{(m)}
\end{vmatrix}}
heisst die \emph{Substitutionsdeterminante}. Sie muss immer von Null verschieden sein, da sonst durch \Go{\Here-e-1-55-1}{(1)} eine Abhängigkeit zwischen den Variablen $x_1, x_2 \ldots x_m$ ausgedrückt wäre.

Durch eine lineare Substitution geht jede homogene Function der Variablen $x$ in eine homogene Function desselben Grades der Variablen $x'$ über.

\NFolio{1}{179}So geht beispielsweise jede \emph{lineare Function}
\[y = \sum\limits^{i} a_i x_i\]
in eine ebensolche Function
\[y = \sum\limits^{i} a_i' x_i'\]
über, worin
\Weq{e-1-55-3}{3}{a_k' = \sum\limits^{i} a_i \alpha_i^{(k)}.}

Betrachten wir $m$ solcher linearer Functionen
\[y_\nu = \sum\limits^{i} a_{i,\nu} x_i \qquad \nu = 1, 2 \ldots m,\]
so erhalten wir $m$ transformirte Functionen
\[y_\nu = \sum\limits^{i} a_{i,\nu}' x_i' \qquad \nu = 1, 2 \ldots m.\]

Die Determinanten der Systeme $y_\nu, y_\nu'$
\[\Delta = \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m}, \qquad \Delta' = \sum \pm a_{1,1}' a_{2,2}' \ldots a_{m,m}'\]
stehen nach dem Multiplicationsgesetz der Determinanten in der Abhängigkeit
\Weq{e-1-55-4}{4}{\Delta' = r \Delta,}
so dass die eine nicht ohne die andere verschwindet.

\WSec{1}{56}{Quadratische Formen.}{Quadratische Formen.}
Von besonderer Wichtigkeit ist die Transformation der homogenen Functionen zweiten Grades oder der quadratischen Formen. Wir bezeichnen sie, wie schon im ersten Abschnitt, so:
\Weq{}{1}{\varphi(x_1, x_2 \ldots x_m) = \sum\limits^{i,k} a_{i,k} x_i x_k, \qquad a_{i,k} = a_{k,i}.}

Durch die Substitution \Go{\Here-e-1-55-1}{\S.\,55, (1)} geht $\varphi$ über in
\Weq{}{2}{\Phi(x_1', x_2' \ldots x_m') = \sum\limits^{i,k} a_{i,k}' x_i' x_k'.}

Setzen wir $x + \xi$ für $x$ und ebenso $x' + \xi'$ für $x'$, so dass die $\xi'$ mit den $\xi$ in derselben Abhängigkeit stehen, wie die $x'$ mit den $x$, so erhalten wir, wenn wir zur Abkürzung
\[\tfrac{1}{2}\varphi'(x_i) = u_i, \qquad \tfrac{1}{2}\Phi'(x_i') = u_i'\]
setzen, durch Vergleichung der Glieder der ersten Dimension (\Go{\Here-s-1-16}{\S.\,16}):
\Weq{}{3}{\Folio{1}{180}\sum \xi_\nu u_\nu = \sum \xi'_\nu u'_\nu,}
also, wie in \Go{\Here-e-1-55-3}{\S.\,55, (3)}
\Weq{e-1-56-4}{4}{u'_k = \sum\limits^{i} \alpha_i^{(k)} u_i.}

Nun ist
\Weq{e-1-56-5}{5}{u_k = \sum\limits^{i} a_{k,i} x_i, \qquad u'_k = \sum\limits^{i} a'_{k,i} x'_i,}
und demnach giebt uns \Go{\Here-e-1-56-4}{(4)} die Transformation von $m$ linearen
Functionen. Die Coëfficienten des gegebenen Systems sind $a'_{k,h}$
und des transformirten, die man durch Einsetzen des ersten
Systems \Go{\Here-e-1-56-5}{(5)} in \Go{\Here-e-1-56-4}{(4)} erhält,
\Weq{e-1-56-6}{6}{b_{k,h} = \sum\limits^{i} \alpha_i^{(k)} a_{i,h}.}

Die Determinante des ersteren Systems
\[H' = \sum \pm a'_{1,1} a'_{2,2} \ldots a'_{m,m}\]
ist nach \Go{\Here-e-1-55-4}{\S.\,55, (4)}
\[= r \sum \pm b_{1,1} b_{2,2} \ldots b_{m,m},\]
und nach \Go{\Here-e-1-56-6}{(6)} ist die Determinante der $b_{k,h}$
\[= r \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m}.\]

Wenn wir also
\Weq{}{7}{H = \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m}}
setzen, so haben wir den wichtigen Satz
\Weq{e-1-56-8}{8}{H' = r^2 H.}

Die Determinante $H$ wird die \emph{Determinante der Form}
$\varphi(x)$ genannt.

Sie ändert sich also bei der linearen Transformation der
Function $\varphi$ nur um den Factor $r^2$, und sie kann bei der
transformirten Form nicht verschwinden, wenn sie es bei der
ursprünglichen nicht thut.

\emph{Das Verschwinden der Determinante $H$ hat die Bedeutung,
dass die Function $\varphi(x)$ sich auffassen lässt als
eine Function von weniger als $m$ Veränderlichen, die
lineare Functionen der $x$ sind.}

Denn wenn erstens durch eine lineare Transformation $\varphi(x)$
in die Function $\Phi(x')$ übergeht, die von einer der Veränderlichen,
etwa von $x'_1$, unabhängig ist, so verschwindet $H'$, da die Elemente
in einer der Zeilen (und Colonnen) alle verschwinden, und also
ist wegen \Go{\Here-e-1-56-8}{(8)} auch $H = 0$.

Zweitens aber ist $H$ die Determinante des Systems linearer
Gleichungen
\Weq{e-1-56-9}{9}{\Folio{1}{181}\varphi'(x_i) = 0 \qquad i = 1, 2, \ldots m,}
und wenn diese Determinante verschwindet, so giebt es (\Go{\Here-s-1-24}{\S.\,24}, III) ein Grössensystem
\Weq{}{10}{x_1^{(0)}, x_2^{(0)} \ldots x_m^{(0)},}
dessen Elemente nicht alle verschwinden, und die, für die $x$ eingesetzt, den Gleichungen \Go{\Here-e-1-56-9}{(9)} genügen.

Nun hat man aber, wenn $x_i$, $x_i'$ irgend zwei Grössensysteme sind, und $\lambda$ ebenfalls eine willkürliche Grösse bedeutet, die identischen Gleichungen
\Weq{e-1-56-11}{11}{\begin{aligned}
\varphi(x + \lambda x') &= \varphi(x) + \lambda \sum\limits^{i} x_i \varphi'(x_i') + \lambda^2 \varphi(x')\\
\varphi(x') &= \tfrac{1}{2}\sum x_i' \varphi'(x_i'),
\end{aligned}}
[\Go{\Here-e-1-16-12}{\S.\,16, (12)} bis \Go{\Here-e-1-16-15}{(15)}], so dass, wenn für $x_i'$ die Werthe $x_i^{(0)}$ gesetzt werden
\Weq{}{12}{\varphi(x_i + \lambda x_i^{(0)}) = \varphi(x),}
ganz unabhängig von $\lambda$ wird. Wenn wir nun annehmen, es sei $x_1^{(0)}$ von Null verschieden und wir setzen
\[\lambda = -\frac{x_1}{x_1^{(0)}},\]
ferner:
\Weq{}{13}{\begin{aligned}
y_2 &= x_2 x_1^{(0)} - x_1 x_2^{(0)}\\
y_3 &= x_3 x_1^{(0)} - x_1 x_3^{(0)}\\
&\cdots\cdots\cdots\cdots\\
y_m &= x_m x_1^{(0)} - x_1 x_m^{(0)},
\end{aligned}}
so folgt
\Weq{}{14}{x_1^{(0)\,2} \varphi(x) = \varphi(0, y_2, y_3 \ldots y_m),}
wodurch $\varphi(x)$ durch die $m - 1$ Veränderlichen $y_2, y_3 \ldots y_m$ ausgedrückt ist.

\WSec{1}{57}{Transformation der quadratischen Formen in eine Summe von Quadraten.}{Transformation der quadratischen Formen in eine Summe von Quadraten.}
Wir machen von dem zuletzt bewiesenen Satze sogleich eine wichtige Anwendung auf die Discriminante der Function \Go{\Here-e-1-56-11}{(11)} (als Function zweiten Grades von $\lambda$ betrachtet), wobei nicht
\NFolio{1}{182}mehr vorausgesetzt wird, dass die Determinante der Function $\varphi$
verschwindet. Diese Discriminante ist
\Weq{e-1-57-1}{1}{\psi(x) = [\sum x_i \varphi'(x'_i)]^2 - 4\varphi(x)\varphi(x').}

Setzen wir in ihr $x_i + \lambda x'_i$ an Stelle von $x_i$, so ergiebt sich,
wenn man für $\varphi(x + \lambda x')$ den Ausdruck \Go{\Here-e-1-56-11}{\S.\,56, (11)} substituirt
und $\sum x'_i \varphi'(x'_i) = 2\varphi(x')$ setzt,
\[\psi(x + \lambda x') = \psi(x),\]
woraus hervorgeht, dass $\psi(x)$ nur von $m - 1$ linearen Verbindungen
der $m$ Veränderlichen abhängt. Setzt man für $x'_1, x'_2 \ldots x'_m$
beliebige specielle Werthe, für die $\varphi(x')$ nicht verschwindet, und
nimmt $x'_1$ von Null verschieden an, so wird
\[x_1'^2 \psi(x_1, x_2, \ldots x_n) = \psi(0, x_2 x'_1 - x_1 x'_2, \ldots x_m x'_1 - x_1 x'_m),
\Sic{1x37}\]
also eine Function der $m - 1$ Veränderlichen
\[y_2 = x_2 x'_1 - x_1 x'_2, \ldots y_m = x_m x'_1 - x_1 x'_m.\]

Man kann dies auch dadurch bestätigen, dass
\[\psi'(x_1), \ \psi'(x_2) \ldots \psi'(x_m)\]
für $x_1,\Br  x_2 \ldots\Br  x_m = x'_1,\Br  x'_2 \ldots\Br  x'_m$ alle zugleich verschwinden,
dass also die Determinante der Function $\psi$ verschwinden muss.

Die Formel \Go{\Here-e-1-57-1}{(1)} enthält nun ein sehr wichtiges Resultat, das
sich am besten übersehen lässt, wenn wir dieser Formel folgende
Gestalt geben.

Wir setzen
\Weq{e-1-57-2}{2}{\begin{aligned}
\psi(x) &= -4\varphi(x')\chi(y_2, \ldots y_m) \\
\sum x_i \varphi'(x'_i) &= 2\sqrt{\varphi(x')}\, Y_1,
\end{aligned}}
und erhalten
\Weq{e-1-57-3}{3}{\varphi(x) = Y_1^2 + \chi(y_2, y_3 \ldots y_m),}
wodurch $\varphi(x)$ dargestellt ist als Summe aus einem Quadrat einer
linearen Function $y_1$\Sic{1x38} und einer Function $\chi$ von $m - 1$ Variablen.

Daraus aber folgt der wichtige Satz

\emph{Eine quadratische Form von $m$ Veränderlichen lässt
sich immer darstellen als eine Summe von Quadraten
von $m$ oder weniger linearen Functionen.}

Dieser Satz ist offenbar richtig für eine Function von einer
Variablen, die ja selbst ein Quadrat ist. Aus \Go{\Here-e-1-57-3}{(3)} folgt aber die
Richtigkeit des Satzes für eine Function von $m$ Veränderlichen,
wenn seine Richtigkeit für eine Function von $m - 1$ Veränderlichen
vorausgesetzt wird.

\NFolio{1}{183}Die Darstellung ist, wie \Go{\Here-e-1-57-2}{(2)} zeigt, auf unendlich viele verschiedene Arten möglich, da die ganz willkürlichen Grössen $x'$ noch in dieser Formel vorkommen.

Eine Darstellung durch weniger als $m$ Quadrate ist nur dann möglich, wenn die Determinante der Function $\varphi$ verschwindet.

Da in dem Ausdruck \Go{\Here-e-1-57-2}{(2)} für $Y_1$ eine Quadratwurzel vorkommt, so kann $Y_1$ reell oder imaginär sein, selbst wenn die Coëfficienten von $\varphi$ und die $x$ und $x'$ reell vorausgesetzt werden.

Setzen wir aber in dem Falle, wo $Y_1$ imaginär ist, $iY_1$ an Stelle von $Y_1$, so können wir unseren Satz auch so aussprechen:

\emph{Eine reelle quadratische Form von $m$ Veränderlichen lässt sich als Summe von höchstens $m$ positiven oder negativen Quadraten reeller linearer Functionen der $x$ darstellen}\footnote{Für die allgemeine Theorie der linearen Transformation der Formen zweiten Grades sind ausser den Untersuchungen von Jacobi und Hesse (Hesse, „Vorlesungen über analytische Geometrie des Raumes“, dritte Auflage, besorgt von Gundelfinger, Leipzig 1876) besonders die Arbeiten von Weierstrass und Kronecker (Monatsberichte der Berliner Akademie 1868, 1874) von Bedeutung. Eingehende historische Darlegung der Entwickelung der Frage in dem „Bericht über den gegenwärtigen Stand der Invariantentheorie“ von Franz Meyer (erster Jahresbericht der deutschen Mathematiker-Vereinigung, Berlin 1892).}.

\WSec{1}{58}{\Example{162}Trägheitsgesetz der quadratischen Formen.}{Trägheitsgesetz der quadratischen Formen.}
Für die Zerlegung einer quadratischen Form in Quadrate gilt nun der folgende Satz, der von Sylvester den Namen des Gesetzes der Trägheit der quadratischen Formen erhalten hat (Philos. Mag. 1852).

\emph{Wie man auch eine reelle quadratische Form $\varphi(x)$ in die Summe von positiven und negativen Quadraten linearer Functionen zerlegen mag, die Anzahl der positiven und negativen dieser Quadrate, und also auch ihre Gesammtzahl, ist immer dieselbe, vorausgesetzt, dass zwischen diesen linearen Functionen keine lineare Abhängigkeit besteht.}

Der Beweis dieses wichtigen Satzes ist sehr einfach.

Es seien
\Weq{e-1-58-1}{1}{\Folio{1}{184}\begin{aligned}
\varphi(x) &= Y_1^2 + Y_2^2 + \cdots Y_\nu^2 - Y_1'^2 - Y_2'^2 - \cdots - Y_{\nu'}'^2\\
&= Z_1^2 + Z_2^2 + \cdots Z_\mu^2 - Z_1'^2 - Z_2'^2 - \cdots - Z_{\mu'}'^2
\end{aligned}}
zwei Zerlegungen von $\varphi(x)$ in Quadrate. Es seien also $Y_1,\Br  Y_2 \ldots\Br  Y_\nu,\Br  Y_1',\Br  Y_2' \ldots\Br  Y_{\nu'}'$ homogene lineare Functionen von $x$, zwischen denen keine lineare Relation mit constanten Coëfficienten besteht und also $\nu + \nu' \leqq m$; dieselben Voraussetzungen werden über die Functionen $Z_1,\Br  Z_2 \ldots\Br  Z_\mu,\Br  Z_1',\Br  Z_2' \ldots\Br  Z_{\mu'}'$ gemacht, so dass auch $\mu + \mu' \leqq m$ ist.

Angenommen, es sei
\[\nu < \mu,\]
dann können wir die Variablen $x$ den linearen Gleichungen
\Weq{e-1-58-2}{2}{\begin{aligned}
Y_1 &= 0, \quad Y_2 = 0 \ldots Y_\nu = 0\\
Z_1' &= 0, \quad Z_2' = 0 \ldots Z_{\mu'}' = 0
\end{aligned}}
unterwerfen, deren Anzahl $\nu + \mu'$ kleiner als $m$ ist.

Wenn nun die sämmtlichen Functionen $Z_1, Z_2 \ldots Z_\mu$ linear abhängig wären von den Functionen $Y_1,\Br  Y_2 \ldots\Br  Y_\nu,\Br  Z_1',\Br  Z_2' \ldots\Br  Z_{\mu'}'$, so könnte man aus diesen $\mu$ Gleichungen durch Elimination der $\nu$ Variablen $Y_1, Y_2 \ldots Y_\nu$ eine lineare Gleichung zwischen den $Z_1,\Br  Z_2 \ldots\Br  Z_\mu,\Br  Z_1' \ldots\Br  Z_{\mu'}'$ herleiten, die nach Voraussetzung \emph{nicht} bestehen soll. Es ist also das Verschwinden sämmtlicher $Z_1, Z_2 \ldots Z_\mu$ nicht eine nothwendige Folge der Gleichungen \Go{\Here-e-1-58-2}{(2)}, und wir können zu den Gleichungen \Go{\Here-e-1-58-2}{(2)} noch eine nicht homogene hinzufügen, etwa
\[Z_1 = 1,\]
dann haben wir für die $m$ Unbekannten $x$ ein System von $m$ oder weniger Gleichungen, die von einander unabhängig sind, sich also nicht widersprechen.

Dann ergiebt aber die zweite Darstellung \Go{\Here-e-1-58-1}{(1)} für $\varphi(x)$ einen positiven Werth, während die erste einen negativen oder verschwindenden Werth giebt, worin ein Widerspruch liegt. Es folgt also
\[\nu \geqq \mu,\]
und da man ebenso schliesst
\[\mu \geqq \nu,\]
so bleibt nur $\nu = \mu$ übrig. In gleicher Weise kann man beweisen, dass $\nu' = \mu'$ ist, wodurch unser Satz vollständig bewiesen ist.

\NextFolio{1}{185}\WSec{1}{59}{Transformation von Formen $n^{\text{ten}}$ Grades.}{Transformation von Formen n ten Grades.}
Wenn eine Form $n^{\text{ten}}$ Grades von $m$ Veränderlichen, $F(x)$, durch eine lineare Substitution [\Go{\Here-e-1-55-1}{\S.\,55, (1)}] transformirt wird in $\Phi(x')$, so wird gleichzeitig die lineare Function der Veränderlichen $\xi_1, \xi_2 \ldots \xi_m$
\Weq{}{1}{\sum\limits^{i}\, \xi_i F'(x_i)}
durch dieselbe auf $\xi_i$ angewandte Substitution in
\Weq{}{2}{\sum\limits^{i}\, \xi_i' \Phi(x_i')\Sic{1x39}}
transformirt, weil beide Ausdrücke den Coëfficienten der ersten Potenz von $t$ in der Entwickelung von
\[F(x_i + t\xi_i) = \Phi(x_i' + t\xi_i')\]
nach Potenzen von $t$ darstellen (\Go{\Here-s-1-16}{\S.\,16}). Desgleichen wird die quadratische Function
\Weq{e-1-59-3}{3}{\Sigma\, \xi_i \xi_k F''(x_i x_k)\Sic{1x40}}
in
\Weq{e-1-59-4}{4}{\Sigma\, \xi_i' \xi_k' \Phi''(x_i', x_k')}
transformirt.

Wenden wir das erste Resultat auf ein System von $m$ Functionen $F_1(x), F_2(x) \ldots F_m(x)$ von beliebigen Graden an und bezeichnen mit $\Delta$ die Determinante
\[\begin{vmatrix}
F_1'(x_1),\ F_1'(x_2) \ldots F_1'(x_m) \\
F_2'(x_1),\ F_2'(x_2) \ldots F_2'(x_m) \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
F_m'(x_1),\ F_m'(x_2) \ldots F_m'(x_m)
\end{vmatrix}\! ,\]
während wir mit $\Delta'$ die entsprechende, aus den Functionen $\Phi_1, \Phi_2 \ldots \Phi_m$ gebildete Determinante bezeichnen, so erhalten wir nach \Go{\Here-e-1-55-4}{\S.\,55, (4)}, wenn wir wieder mit $r$ die Substitutionsdeterminante bezeichnen,
\Weq{e-1-59-5}{5}{\Delta' = r\Delta.}

Die Function $\Delta$ heisst die \Example{47}\emph{Functional-Determinante} der $m$ Functionen $F_1, F_2 \ldots F_m$.

Desgleichen erhalten wir aus der Transformation \Go{\Here-e-1-59-3}{(3)}, \Go{\Here-e-1-59-4}{(4)}, wenn wir mit $H$ die Determinante
\[\Folio{1}{186}\left|
\begin{array}{l}
F''(x_1, x_1),\ F''(x_1, x_2)\ldots F''(x_1, x_m) \\
F''(x_2, x_1),\ F''(x_2, x_2)\ldots F''(x_2, x_m) \\
\cdots\cdots\cdots\cdots\cdots\cdots \\
F''(x_m, x_1),\ F''(x_m, x_2)\ldots F''(x_m, x_m)
\end{array}
\right|\]
und mit $H'$ die entsprechende Determinante für die transformirte
Function $\Phi$ bezeichnen, nach \Go{\Here-e-1-56-8}{\S.\,56, (8)}
\Weq{e-1-59-6}{6}{H' = r^2 H.}

$H$ heisst die \Example{68}\emph{Hesse'sche Determinante}\footnote{Genannt nach Hesse, der in geometrischen Untersuchungen, namentlich in der Theorie der Curven dritter Ordnung und in Eliminationsproblemen diese Determinante vielfach anwandte und ihre Bedeutung erkannte.} der Function
$F$. In beiden Formeln \Go{\Here-e-1-59-5}{(5)} und \Go{\Here-e-1-59-6}{(6)} bedeutet $r$ die Substitutionsdeterminante.

\WSec{1}{60}{Invarianten und Covarianten.}{Invarianten und Covarianten.}
Bei der linearen Transformation der homogenen Functionen
treten immer gewisse Functionen der Coëfficienten auf, die, wenn
man die Coëfficienten der gegebenen Form durch die Coëfficienten
der transformirten Form ersetzt, sich nicht anders ändern, als
dass sie einen Factor annehmen, der eine Potenz der Substitutionsdeterminante
ist. Auch bei gleichzeitiger (simultaner) Transformation
eines Systems von mehreren Formen kommen solche
Functionen vor, die von den Coëfficienten aller Formen des
Systems abhängen. Solche Functionen sind z.\,B. bei einem
System von $n$ linearen Formen die \emph{Determinante des Systems},
und bei einer quadratischen Form die \emph{Determinante dieser Form}.

Man nennt diese Functionen \emph{Invarianten} der Form, oder
wenn sie von mehreren Formen abhängen, \emph{simultane Invarianten} des Systems.

Wenn also $I(a)$ eine Function der Coëfficienten $a$ einer
Form $F(x)$ ist und wenn $a'$ die Coëfficienten der transformirten
Form $\Phi(x')$ sind, so heisst $I(a)$ eine Invariante, wenn die identische Relation
\Weq{e-1-60-1}{1}{\Folio{1}{187}I(a') = r^{\lambda} I(a)}
besteht. Den Exponenten $\lambda$ wollen wir das \emph{Gewicht der
Invariante} nennen. Ist dieser Exponent Null, so heisst $I$ eine
\emph{absolute Invariante}.

Man betrachtet meist nur \emph{ganze rationale} Invarianten,
d.\,h. solche Functionen $I$, die von den Coëfficienten $a$ rational
abhängen und überdies \emph{ganze homogene Functionen} von
ihnen sind. Die simultanen Invarianten sollen in Bezug auf die
Coëfficienten einer jeden der Formen, von denen sie abhängen,
homogen sein.

Ausser den Invarianten giebt es auch Functionen, die neben
den Coëfficienten die Variablen selbst noch enthalten, im Uebrigen
aber dieselben Eigenschaften wie die Invarianten \Go{\Here-e-1-60-1}{(1)}, „\emph{die Invarianteneigenschaft}“ haben; also, wenn $C(x, a)$ eine solche
Function ist
\Weq{e-1-60-2}{2}{C(x', a') = r^{\lambda} C(x, a).}

Solche Functionen heissen \Example{23}\emph{Covarianten} der Form $F(x)$
Die Functionaldeterminante ist eine simultane Covariante eines
Systems von $m$ Functionen und die Hesse'sche Determinante
einer Function von höherem als dem zweiten Grade, ist eine
Covariante einer einzelnen Form. Auch unter den Covarianten
betrachtet man vorzugsweise ganze rationale und homogene
Functionen von $x$.

Ist $m$ die Anzahl der Variablen $x$, $n$ der Grad der Function
$F(x)$, $\nu$ und $\mu$ die Grade von $C(x, a)$ in Bezug auf die $x$ und
$a$, so besteht zwischen den Zahlen $\lambda, \mu, \nu, m, n$ die Relation
\Weq{e-1-60-3}{3}{n\mu = m\lambda + \nu,}
die man dadurch beweist, dass man den Grad der rechten und
linken Seite von \Go{\Here-e-1-60-2}{(2)} in Bezug auf die Substitutionscoëfficienten
vergleicht. Die $a'$ sind nämlich in den Substitutionscoëfficienten
vom $n^{\text{ten}}$ Grade, $r$ vom $m^{\text{ten}}$ Grade, $x$ vom ersten Grade, woraus
sich \Go{\Here-e-1-60-3}{(3)} ergiebt. Die entsprechende Formel für die Invarianten
erhält man, wenn man $\nu = 0$ setzt, wie denn überhaupt die
Invarianten als specieller Fall der Covarianten betrachtet werden
können.

Ein allgemeines Gesetz zur Bildung von Invarianten und
Covarianten, das wir in den besonderen Fällen des \Go{\Here-s-1-59}{\S.\,59} schon
gebraucht haben, wollen wir kurz besprechen.

\NFolio{1}{188}Wenn wir nach den \Go{\Here-e-1-16-4}{\S.\,16, (4)} die Function
\[F(x_1 + t\xi_1, x_2 + t\xi_2 \ldots x_m + t\xi_m)\]
nach Potenzen von $t$ ordnen, so erhalten wir für den Coëfficienten von $t^\nu$
\Weq{}{4}{F_\nu(x,\xi) = \frac{1}{\Pi(\nu)}\sum\limits^{\alpha}\frac{\Pi(\nu)}{\Pi(\alpha_1) \ldots \Pi(\alpha_m)}\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}D_{\alpha_1,\alpha_2\ldots\alpha_m}(F),}
\[\Tight \alpha_1 + \alpha_2 + \cdots + \alpha_m = \nu.\]

Wenn wir auf die Variablen $\xi$ und $x$ gleichzeitig die lineare
Transformation \Go{\Here-e-1-55-1}{(1), \S.\,55} anwenden, so geht $F_\nu(x,\xi)$ in $\Phi_\nu(x',\xi')$
über, was man aus $F_\nu$ erhält, wenn man gleichzeitig alle Buchstaben
$x, \xi, a$ durch $x', \xi', a'$ und $F$ durch $\Phi$ ersetzt.

Daraus folgt:

I. \emph{Betrachtet man $F_\nu(x,\xi)$ als Form $\nu^{\text{ten}}$ Grades
von $\xi$ und bildet eine Invariante dieser Form, deren Coëfficienten also
noch von den $x$ abhängen, so erhält man eine Covariante der Form $F$.}

Und da die Variablen $x$ und $\xi$ derselben Transformation
unterliegen, so ergiebt sich ebenso:

II. \emph{Bildet man eine Covariante der Function $F_\nu(x,\xi)$ als
Function von $\xi$ betrachtet, und ersetzt darin die $\xi$ durch die $x$,
so erhält man eine Covariante der ursprünglichen Function $F(x)$.}

Die gleichen Sätze gelten auch für simultane Invarianten
und Covarianten.

Von den Functionen $F_\nu(x,\xi)$ gilt der Satz
\Weq{}{5}{F_\nu(x,\xi) = F_{n-\nu}(\xi,x),}
der sich durch die Vergleichung entsprechender Potenzen von $t$
auf beiden Seiten der Identität
\[F(x_1+t\xi_1\ldots x_m+t\xi_m) = t^n F(t^{-1}x_1+\xi_1\ldots t^{-1}x_m+\xi_m)\]
ergiebt.

Die Functionen
\[P_\nu(x,\xi) = \frac{\Pi(\nu)\;\Pi(n-\nu)}{\Pi(n)}F_\nu(x,\xi)\]
werden die \emph{Polaren der Function $F(x)$} genannt, und zwar
heisst $P_\nu(x,\xi)$ die $\nu^{\text{te}}$ Polare. Auch von ihnen gilt der Satz
\[P_\nu(x,\xi) = P_{n-\nu}(\xi,x).\]

\NFolio{1}{189}Der constante Factor $\Pi(\nu)\Pi(n-\nu):\Pi(n)$ ist zugesetzt,
damit, wenn die Form $F(x)$ mit den Polynomialcoëfficienten
geschrieben ist, die Functionen $P_\nu$ möglichst einfache Coëfficienten
erhalten.

Für die binäre Form $f(x,y)$, auf die wir im Folgenden
diese Definitionen hauptsächlich anwenden werden, ergeben sich
für die Polaren folgende Ausdrücke:
\[P_1(x,\xi) = \frac{1}{n}\left[\xi f'(x) + \eta f'(y)\right]\]
\[\Tight P_2(x,\xi) = \frac{1}{n(n-1)}\left\{\xi^2 f''(x,x) + 2\,\xi\,\eta\, f''(x,y) + \eta^2 f''(y,y)\right\},\]
und allgemein
\[n(n-1)\ldots(n-\nu+1)\,P_\nu(x,\xi) =\]
\[\Tight \xi^\nu\frac{\partial^\nu f}{\partial x^\nu} + \nu\,\xi^{\nu-1}\eta\,\frac{\partial^\nu f}{\partial x^{\nu-1}\partial y} + \cdots + \eta^\nu\frac{\partial^\nu f}{\partial y^\nu}.\]

\WSec{1}{61}{Lineare Transformation binärer Formen.}{Lineare Transformation binärer Formen.}
Eine ganze rationale Function $n^{\text{ten}}$ Grades von $x$
\Weq{e-1-61-1}{1}{f(x) = a_0x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a_{n-1}x + a_n}
wird in eine binäre Form verwandelt, wenn man $x$ durch $x:y$
ersetzt und mit $y^n$ multiplicirt:
\Weq{e-1-61-2}{2}{f(x,y) = a_0x^n + a_1x^{n-1}y + a_2x^{n-2}y^2 + \cdots + a_ny^n.}

Wenn man die Wurzeln von $f(x)$ kennt, so kann man $f(x)$
in $n$ lineare Factoren zerlegen:
\Weq{}{3}{f(x) = a_0(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n),}
und daraus ergiebt sich
\Weq{}{4}{f(x,y) = a_0(x-\alpha_1y)(x-\alpha_2y)\ldots(x-\alpha_ny).}

Ersetzt man aber auch $\alpha_1, \alpha_2\ldots\alpha_n$ durch
Verhältnisse $\alpha_1:\beta_1,\Br  \alpha_2:\beta_2,\Br  \ldots\Br  \alpha_n:\beta_n$, so
erhält man
\Weq{}{5}{f(x,y) = A(x\beta_1 - y\alpha_1)(x\beta_2 - y\alpha_2)\ldots(x\beta_n - y\alpha_n),}
wenn
\[a_0 = A\beta_1\beta_2\ldots\beta_n\]
gesetzt wird.

\NFolio{1}{190}Für die Factoren von $f(x, y)$, die uns jetzt öfter begegnen, führen wir als Abkürzung das Zeichen ein
\Weq{}{6}{x\beta_1 - y\alpha_1 = (x\beta_1).}

Ebenso werden wir setzen
\Weq{}{7}{x_1 y_2 - x_2 y_1 = (x_1 y_2),}
worin $x_1, y_1$ und $x_2, y_2$ zwei beliebige Variablenpaare sind. Wenn wir die inhomogene Darstellung anwenden, so setzen wir noch kürzer
\Weq{}{8}{\begin{aligned}
x - \alpha_1 &= (0, 1),\ x - \alpha_2 = (0, 2) \ldots x - \alpha_n = (0, n) \\
\alpha_1 - \alpha_2 &= (1, 2) \ldots \alpha_i - \alpha_k = (i, k).
\end{aligned}}

Machen wir in der Form \Go{\Here-e-1-61-2}{(2)} eine lineare Substitution
\Weq{e-1-61-9}{9}{\begin{aligned}
x &= \alpha x' + \beta y' \\
y &= \gamma x' + \delta y'
\end{aligned}}
mit der von Null verschiedenen Determinante
\Weq{}{10}{r = \alpha\delta - \beta\gamma,}
so geht die Form $f(x, y)$ in eine Form $n^{\text{ten}}$ Grades $F(x', y')$ über, und es ist
\Weq{}{11}{F(x', y') = a'_0 x'^n + a'_1 x'^{n-1} y' + a'_2 x'^{n-2} y'^2 + \cdots a'_n y'^n.}

Die Coëfficienten $a'_0, a'_1 \ldots a'_n$ der transformirten Form erhält man als lineare und homogene Ausdrücke in den Coëfficienten $a_0, a_1 \ldots a_n$ und als homogene Ausdrücke $n^{\text{ten}}$ Grades in den Substitutionscoëfficienten $\alpha, \beta, \gamma, \delta$. Man erhält so, wenn man $x' = 1, y' = 0$ oder $x' = 0, y' = 1$ setzt,
\Weq{}{12}{a'_0 = f(\alpha, \gamma), \qquad a'_n = f(\beta, \delta).}

Die übrigen Coëfficienten $a'$ kann man durch die Derivirten der Function $f(x, y)$ ausdrücken, z.\,B.
\[(n - 1) a'_1 = \beta f'(\alpha) + \delta f'(\gamma),
\Sic{1x41}\]
was wir nicht weiter ausführen.

Wenn wir auf die beiden Variablenpaare $x, y$ und $\alpha_k, \beta_k$ gleichzeitig die Transformation \Go{\Here-e-1-61-9}{(9)} anwenden, so erhalten wir die linearen Factoren von $f(x, y)$ transformirt, nämlich
\Weq{}{13}{(x'\beta'_k) = r(x\beta_k),\Sic{1x42}}
wie man aus der Multiplicationsregel der Determinanten oder auch durch directes Ausrechnen findet. Diese Factoren $(x\beta_k)$ sind also auch \emph{Covarianten} von $f(x, y)$, freilich aber irrationale, da sie nicht rational von den Coëfficienten von $f(x)$ abhängen. Ebenso ergiebt sich
\Weq{}{14}{\Folio{1}{191}(\alpha'_h\beta'_k) = r(\alpha_h\beta_k),\Sic{1x44}}
wonach die Determinanten $(\alpha_h\beta_k)$ als irrationale \emph{Invarianten} zu betrachten sind. Wir wollen nun darlegen, wie man daraus rationale Invarianten und Covarianten bilden kann.

Wir betrachten zu diesem Zweck am besten die lineare Transformation in der nicht homogenen Gestalt
\Weq{e-1-61-15}{15}{x = \frac{\alpha x' + \beta}{\gamma x' + \delta}}
und wenden diese auf die Function $f(x)$ in \Go{\Here-e-1-61-1}{(1)} an. Es folgt dann, wenn
\[F(x') = a'_0 x'^n + a'_1 x'^{n-1} + a'_2 x'^{n-2} + \cdots + a'_n\]
gesetzt wird
\Weq{}{16}{F(x') = (\gamma x' + \delta)^n f(x).}

Diese Gleichung schreiben wir auch so
\[F(x') = (\alpha x' + \beta)^n \left(a_0 + a_1 \frac{1}{x} + a_2 \frac{1}{x^2} \cdots\right),
\Sic{1x43}\]
woraus, wenn man $x' = -\delta : \gamma$, also $x = \infty$ setzt,
\[a_0 r^n = (-\gamma)^n F\left(-\frac{\delta}{\gamma}\right),\]
oder, wenn $\alpha'_1,\Br  \alpha'_2,\Br  \ldots\Br  \alpha'_n$ ebenso von $\alpha_1, \alpha_2, \ldots \alpha_n$ abhängen, wie $x'$ von $x$, also
\[F(x') = a'_0 (x' - \alpha'_1)(x' - \alpha'_2) \ldots (x' - \alpha'_n)\]
gesetzt wird,
\Weq{e-1-61-17}{17}{r^n a_0 = a'_0(\gamma\alpha'_1 + \delta)(\gamma\alpha'_2 + \delta) \ldots (\gamma\alpha'_n + \delta)}
folgt.

Nun ist nach der Transformation \Go{\Here-e-1-61-15}{(15)}
\Weq{e-1-61-18}{18}{\begin{aligned}
x - \alpha_i &= \frac{r(x' - \alpha'_i)}{(\gamma x' + \delta)(\gamma\alpha'_i + \delta)} \\
\alpha_i - \alpha_k &= \frac{r(\alpha'_i - \alpha'_k)}{(\gamma\alpha'_i + \delta)(\gamma\alpha'_k + \delta)}.
\end{aligned}}

Wir bilden nun ein Product $P$ aus irgend welchen der Factoren
\[\begin{aligned}
&(0, 1), (0, 2) \ldots (0, n) \\
&(1, 2), (1, 3) \ldots (n - 1, n),
\end{aligned}\]
jedoch so, dass darin jede der Ziffern $1, 2 \ldots n$ im Ganzen gleich oft, etwa $\mu$ mal vorkommt. Der Index $0$, d.\,h. die Variable $x$, möge $\nu$ mal vorkommen, und die Gesammtanzahl der
\NFolio{1}{192}Factoren soll $q$ betragen. Es ist dann, da jeder Factor zwei
Indices enthält,
\Weq{e-1-61-19}{19}{\nu + n\mu = 2q.}

Dann ergiebt sich aus \Go{\Here-e-1-61-17}{(17)} und \Go{\Here-e-1-61-18}{(18)}, wenn $P'$ aus $P$ durch
Vertauschung von $x, \alpha_i$ mit $x', \alpha_i'$ hervorgeht
\Weq{e-1-61-20}{20}{{a_0'}^{\mu} P' = a_0^{\mu} r^{n\mu-q} (\gamma x' + \delta)^{\nu} P.}

Wir bilden nun
\Weq{}{21}{C(x, y, a) = a_0^{\mu} y^{\nu} \sum P\left(\frac{x}{y}\right),}
die Summe genommen über alle Werthe, die man aus $P$ erhält,
wenn man die Indices $1, 2, 3 \ldots n$ auf alle mögliche Arten
mit einander vertauscht. Diese Summe ist dann eine symmetrische Function der Wurzeln von \Go{\Here-e-1-61-1}{(1)} und lässt sich also als
\emph{ganze rationale Function} der Verhältnisse $a_1 : a_0,\Br  a_2 : a_0 \ldots\Br  a_n : a_0$
ausdrücken, so dass kein Glied die $\mu^{\text{te}}$ Ordnung übersteigt. Die
Function $C(x, y, a)$ ist also eine ganze homogene Function von
$a_0, a_1 \ldots a_n$ von der $\mu^{\text{ten}}$ Ordnung und eine ganze homogene
Function von $x, y$ von der $\nu^{\text{ten}}$ Ordnung. Da sie nach \Go{\Here-e-1-61-19}{(19)}, \Go{\Here-e-1-61-20}{(20)}
der Bedingung
\Weq{}{22}{C(x', y' a') = r^{\lambda} C(x, y, a),\Sic{1x45}}
\Weq{}{23}{\Tight \lambda = n\mu - q, \quad 2\lambda = n\mu - \nu}
genügt, so ist sie eine \emph{Covariante} und in dem besonderen
Falle, wo $\nu = 0$ ist, eine \emph{Invariante}.

Das Gewicht $\lambda$ ist, wie der zweite Ausdruck zeigt, immer
positiv oder Null, da $n\mu$ mindestens gleich $\nu$. Der äusserste
Werth $n\mu = \nu$ oder $\lambda = 0$ kommt nur dann vor, wenn in $P$
jeder der Indices $1, 2, 3 \ldots n$ nur mit 0 verbunden vorkommt,
also $P$ eine Potenz von $f(x)$ selbst ist.

\WSec{1}{62}{Binäre cubische Formen.}{Binäre cubische Formen.}
Eine binäre quadratische Form giebt keine anderen invarianten
Bildungen als die Discriminante. Mit diesen befassen
wir uns daher nicht und gehen gleich zur Betrachtung der
cubischen Formen
\Weq{e-1-62-1}{1}{f(x, y) = a_0 x^3 + a_1 x^2 y + a_2 x y^2 + a_3 y^3}
\NFolio{1}{193}über. Hier bilden wir als erste \emph{quadratische} Covariante die Hesse'sche Determinante. Wir wollen hier immer die Regel befolgen, dass wir die Formen mit ganzzahligen Zahlencoëfficienten ohne gemeinsamen Factor schreiben. Dann müssen wir in der aus den zweiten Ableitungen von \Go{\Here-e-1-62-1}{(1)} gebildeten Determinante den Factor 4 abwerfen und erhalten als erste Covariante
\[H = \left|\begin{array}{cc} 3\,a_0\,x + a_1\,y, & a_1\,x + a_2\,y \\ a_1\,x + a_2\,y, & a_2\,x + 3\,a_3\,y \end{array}\right|.\]
oder
\Weq{e-1-62-2}{2}{H = A_0\,x^2 + A_1\,x\,y + A_2\,y^2,}
wenn zur Abkürzung
\Weq{e-1-62-3}{3}{\begin{aligned}
A_0 &= 3\,a_0\,a_2 - a_1^2 \\
A_1 &= 9\,a_0\,a_3 - a_1\,a_2 \\
A_2 &= 3\,a_1\,a_3 - a_2^2
\end{aligned}}
gesetzt ist.

Die Discriminante dieser quadratischen Form ist eine Invariante der gegebenen cubischen Form. Sie enthält aber den Factor 3 in allen numerischen Coëfficienten, und demnach setzen wir
\Weq{e-1-62-4}{4}{3\,D = 4\,A_0\,A_2 - A_1^2,}
und dann stimmt $D$ mit der \emph{Discriminante der cubischen Form} [\Go{\Here-e-1-46-10}{\S.\,46, (10)}] überein:
\Weq{}{5}{D = a_1^2\,a_2^2 + 18\,a_0\,a_1\,a_2\,a_3 - 4\,a_0\,a_2^3 - 4\,a_1^3\,a_3 - 27\,a_0^2\,a_3^2.}

Eine weitere cubische Covariante erhalten wir, wenn wir die Functionaldeterminante von $f(x,y)$ und $H(x,y)$ bilden:
\Weq{}{6}{Q(x,y) = f'(x)\,H'(y) - f'(y)\,H'(x)}
oder
\Weq{e-1-62-7}{7}{Q = \left|\begin{array}{cc} 3\,a_0\,x^2 + 2\,a_1\,x\,y + a_2\,y^2, & 2\,A_0\,x + A_1\,y \\ a_1\,x^2 + 2\,a_2\,x\,y + 3\,a_3\,y^2, & A_1\,x + 2\,A_2\,y \end{array}\right|,}
in der sich kein numerischer Factor wegheben lässt. Wir setzen die ausgerechneten Coëfficienten von $x^3$, $x^2y$, $xy^2$, $y^3$, deren Bildung keine Schwierigkeit macht, der Reihe nach hierher:
\[\begin{aligned}
&27\,a_0^2\,a_3 - 9\,a_0\,a_1\,a_2 + 2\,a_1^3,\\
&27\,a_0\,a_1\,a_3 - 18\,a_0\,a_2^2 + 3\,a_1^2\,a_2,\\
-\,&27\,a_0\,a_2\,a_3 + 18\,a_1^2\,a_3 - 3\,a_1\,a_2^2,\\
-\,&27\,a_0\,a_3^2 + 9\,a_1\,a_2\,a_3 - 2\,a_2^3.
\end{aligned}\]

\NFolio{1}{194}Das Verhalten von $H$, $D$, $Q$ bei linearer Transformation ergiebt sich aus \Go{\Here-e-1-60-2}{\S.\,60, (2)}, \Go{\Here-e-1-60-3}{(3)}; sind $H'$, $D'$, $Q'$ die entsprechenden Bildungen für eine transformirte Form, so hat man
\Weq{e-1-62-8}{8}{H' = r^2\,H,\quad D' = r^6\,D,\quad Q' = r^3\,Q.}

Die Covarianten können wir benutzen, um die cubische Form auf eine Normalform zu transformiren, die zugleich die Lösung der cubischen Gleichung giebt.

Wir wählen die Normalform
\Weq{e-1-62-9}{9}{f(x,y) = F(\xi,\eta) = \xi^3 + \eta^3,}
worin $\xi$, $\eta$ lineare Functionen von $x$, $y$ sind; eine Form, die, wie sich gleich ergeben wird, immer hergestellt werden kann, wenn $D$ nicht verschwindet, also die Gleichung $f = 0$ nicht zwei gleiche Wurzeln hat. Die Lösungen von $f = 0$ ergeben sich dann aus den linearen Gleichungen
\[\xi + \eta = 0,\quad \xi + \varepsilon\,\eta = 0,\quad \xi + \varepsilon^2\,\eta = 0,\]
worin $\varepsilon$ eine dritte Einheitswurzel ist.

Um für die Normalform \Go{\Here-e-1-62-9}{(9)} die Formen $H'$, $D'$, $Q'$ zu bilden, haben wir $a_0' = a_3' = 1$, $a_1' = a_2' = 0$ zu setzen und erhalten
\[H' = 9\,\xi\,\eta,\quad D' = -\,27,\quad Q' = 27\,(\xi^3 - \eta^3).\]

Wenn die Normalform \Go{\Here-e-1-62-9}{(9)} durch lineare Transformation aus der allgemeinen Form $f(x,y)$ abgeleitet ist, so ergiebt sich nach \Go{\Here-e-1-62-8}{(8)}
\Weq{e-1-62-10}{10}{\begin{aligned}
9\,\xi\,\eta &= r^2\,H \\
-\,27 &= r^6\,D \\
27\,(\xi^3 - \eta^3) &= r^3\,Q \\
\xi^3 + \eta^3 &= f.
\end{aligned}}
Daraus folgt
\[r^6 = \frac{-\,27}{D},\quad 2\,\xi^3 = \frac{r^3\,Q}{27} + f,\quad 2\,\eta^3 = -\,\frac{r^3\,Q}{27} + f,\]
also, wenn für $r^3$ aus der ersten Gleichung der Werth $-\,9 : \sqrt{-3\,D}$\Sic{1x46} gesetzt wird,
\Weq{e-1-62-11}{11}{\begin{aligned}
6\,\xi^3\,\sqrt{-3\,D} &= +\,Q + 3\,\sqrt{-3\,D}\,f \\
6\,\eta^3\,\sqrt{-3\,D} &= -\,Q + 3\,\sqrt{-3\,D}\,f,
\end{aligned}}
woraus $\xi$ und $\eta$ durch zwei Cubikwurzeln bestimmt sind, von denen nach der ersten Gleichung \Go{\Here-e-1-62-10}{(10)} die eine durch die andere bestimmt ist.

\NFolio{1}{195}Darin liegt auch der Beweis, dass, wenn $D$ von Null verschieden ist, die Normalform durch lineare Transformation hergestellt werden kann. Denn unter dieser Voraussetzung zerfällt $H$ in zwei von einander verschiedene lineare Factoren, und wenn man diese, von constanten Factoren abgesehen, für die neuen Variablen $\xi$, $\eta$ einer linearen Transformation wählt, so wird $A_0' = 0$, $A_2' = 0$; es folgt aber aus den identischen Relationen
\[3\,a_3\,A_0 + a_1\,A_2 = a_2\,A_1,\quad a_2\,A_0 + 3\,a_0\,A_2 = a_1\,A_1,\]
wenn nicht zugleich $A_1' = 0$, was durch das nicht verschwindende $D$ ausgeschlossen ist, $a_1' = 0$, $a_2' = 0$, d.\,h. die transformirte Form von $f$ enthält nur die Cuben von $\xi$ und $\eta$.

Erhebt man die erste Gleichung \Go{\Here-e-1-62-10}{(10)} in den Cubus, und eliminirt $\xi^3$, $\eta^3$, $r^6$ mittelst \Go{\Here-e-1-62-11}{(11)} und der zweiten Gleichung \Go{\Here-e-1-62-10}{(10)}, so erhält man zwischen den Covarianten folgende identische Relation
\Weq{e-1-62-12}{12}{4\,H^3 + Q^2 + 27\,D\,f^2 = 0.}

Um die Transformation in die Normalform auszuführen, d.\,h. die Functionen $\xi$, $\eta$ wirklich zu finden, zerlegt man die Function $H$ in ihre linearen Factoren
\[4\,A_0\,H = \bigl(2\,A_0\,x + A_1\,y + \sqrt{-3\,D}\,y\bigr)\,\bigl(2\,A_0\,x + A_2\,y - \sqrt{-3\,D}\,y\bigr).
\Sic{1x47}\]
Dann unterscheiden sich $\xi$, $\eta$ von diesen beiden Factoren von $H$ nur um je einen constanten Factor. Wir setzen also, wenn wir zwei constante Factoren mit $h$, $k$ bezeichnen,
\Weq{e-1-62-13}{13}{\begin{aligned}
2\,\xi &= h\,\bigl(2\,A_0\,x + A_1\,y - \sqrt{-3\,D}\,y\bigr) \\
2\,\eta &= k\,\bigl(2\,A_0\,x + A_1\,y + \sqrt{-3\,D}\,y\bigr),
\end{aligned}}
woraus sich durch Multiplication mit Rücksicht auf die beiden ersten Gleichungen \Go{\Here-e-1-62-10}{(10)} ergiebt
\Weq{e-1-62-14}{14}{3\,h\,k\,A_0\,\sqrt[3]{-D} = 1,}
und die Gleichungen \Go{\Here-e-1-62-11}{(11)} geben durch Vergleichung der Coëfficienten von $x^3$
\Weq{e-1-62-15}{15}{\begin{aligned}
6\,h^3\,A_0^3\,\sqrt{-3\,D} &= +\,q_0 + 3\,\sqrt{-3\,D}\,a_0 \\
6\,k^3\,A_0^3\,\sqrt{-3\,D} &= -\,q_0 + 3\,\sqrt{-3\,D}\,a_0,
\end{aligned}}
wo $q_0$ der Coëfficient von $x^3$ in $Q$, also
\Weq{}{16}{q_0 = 27\,a_0^2\,a_3 - 9\,a_0\,a_1\,a_2 + 2\,a_1^3}
ist.

\NFolio{1}{196}Dass die Vorzeichen von $\sqrt{-3\,D}$ mit Rücksicht auf die Vorzeichen in \Go{\Here-e-1-62-11}{(11)} so zu nehmen sind, wie es in den Formeln \Go{\Here-e-1-62-13}{(13)} geschehen ist, ergiebt sich am einfachsten, wenn man die Rechnung für den besonderen Fall $a_0 = 0$, $a_3 = 0$ durchführt.

\WSec{1}{63}{Das volle Formensystem der binären cubischen Form.}{Das volle Formensystem der binären cubischen Form.}
Wir wollen noch nachweisen, dass die Invarianten und Covarianten der cubischen Form durch die Functionen $D, f, H, Q$ erschöpft sind, d.\,h. dass alle Invarianten und Covarianten einer cubischen Form sich rational durch diese vier Formen ausdrücken lassen.

Sei also
\[C = C(x,y,a)\]
eine Covariante vom Grade $\nu$ in den Variablen und vom Grade $\mu$ in den Coëfficienten, von der wir voraussetzen wollen, dass sie nur ganzzahlige numerische Coëfficienten hat.

Es ist dann für irgend eine transformirte Form
\Weq{e-1-63-1}{1}{C' = C(\xi,\eta,a') = r^{\lambda}\,C(x,y,a),}
\Weq{e-1-63-2}{2}{\Tight \lambda = \frac{3\,\mu - \nu}{2}.}

Wir verstehen jetzt unter $\xi$, $\eta$ die Variablen unserer oben betrachteten Normalform. Bezeichnet dann $\varepsilon$ eine dritte Einheitswurzel, so ist
\[\xi = \varepsilon\,\xi',\quad \eta = \varepsilon^2\,\eta'\]
eine lineare Substitution mit der Determinante 1, durch die die Normalform \Go{\Here-e-1-62-9}{\S.\,62, (9)} in sich selbst übergeht. Es folgt also, dass $C'$ sich nicht ändern kann, wenn $\xi$, $\eta$ durch $\varepsilon\,\xi$, $\varepsilon^2\,\eta$ ersetzt werden; es kann also $C'$ nur von $\xi\,\eta$, $\xi^3$, $\eta^3$ rational abhängen.

Die Vertauschung von $\xi$ mit $\eta$ entspricht einer Substitution mit der Determinante $-1$; dadurch bleibt also $C'$ ungeändert oder ändert sein Zeichen, je nachdem $\lambda$ gerade oder ungerade ist. Es besteht daher $C'$ aus einer Summe von Gliedern der Form
\[M\,(\xi\,\eta)^h\,(\xi^{3k} \pm \eta^{3k}),\]
worin $M$ ein ganzzahliger Factor ist (da wir die numerischen Coëfficienten in $C$ und also auch in $C'$ als ganze Zahlen vorausgesetzt
\NFolio{1}{197}haben) und das obere oder untere Zeichen gilt, je nachdem
$\lambda$ gerade oder ungerade ist. Im letzteren Falle ist dieser
Ausdruck durch $\xi^3 - \eta^3$ theilbar und der Quotient ist durch
$\xi^3 + \eta^3$ und $\xi\eta$ rational und ganzzahlig ausdrückbar (weil eine
symmetrische Function von zwei Grössen so durch die Summe
und das Product dargestellt werden kann). Setzen wir also $\tau = 0$
oder $= 1$, je nachdem $\lambda$ gerade oder ungerade ist, so ergiebt
sich für $C'$ ein Ausdruck von der Form
\[C'(\xi, \eta) = (\xi^3 - \eta^3)^\tau \; \sum \, M (\xi\eta)^\alpha (\xi^3 + \eta^3)^\beta,\]
worin die $M$ ganzzahlige Coëfficienten sind und $\alpha$, $\beta$ eine Reihe
positiver ganzer Zahlen\Sic{1x48} durchlaufen, die der Bedingung
\Weq{e-1-63-3}{3}{3\tau + 3\beta + 2\alpha = \nu}
genügen. Aus \Go{\Here-e-1-63-1}{(1)} ergiebt sich also, wenn wir mit einer hinlänglich hohen Potenz von 3 multipliciren und $\xi\eta$, $\xi^3+\eta^3$, $\xi^3-\eta^3$
nach \Go{\Here-e-1-62-10}{\S.\,62, (10)} durch $H$, $f$, $Q$ und $r$ durch $D^{-\frac{1}{6}}$ ausdrücken,
\Weq{e-1-63-4}{4}{3^\sigma C = Q^\tau \, \sum \, M D^\gamma H^\alpha f^\beta,}
worin
\Weq{e-1-63-5}{5}{6\gamma = \lambda - 3\tau - 2\alpha,}
und worin die $M$ gleichfalls ganzzahlige Factoren sind.

Zu jedem Werth von $\gamma$ gehört nach \Go{\Here-e-1-63-5}{(5)} ein bestimmter
Werth von $\alpha$ und nach \Go{\Here-e-1-63-3}{(3)} ein bestimmter Werth von $\beta$; ebenso
sind durch einen Werth von $\alpha$ oder von $\beta$ jedesmal die beiden
übrigen Zahlen bestimmt, so dass in \Go{\Here-e-1-63-4}{(4)} jeder Exponent von
$D$, $H$ oder $f$ nur einmal vorkommt.

Dass $\gamma$ eine \emph{ganze Zahl} ist, folgt leicht aus \Go{\Here-e-1-63-2}{(2)}, \Go{\Here-e-1-63-3}{(3)}, \Go{\Here-e-1-63-5}{(5)};
denn da nach der Definition $\lambda - 3\tau$ eine gerade Zahl ist, so
ist zunächst $3\gamma$ eine ganze Zahl, und da ferner nach \Go{\Here-e-1-63-3}{(3)}
\[\lambda - 2\alpha = \frac{3}{2}(\mu - \nu + 2\beta + 2\tau),\]
so ist $6\gamma$ und mithin $3\gamma$ durch 3 theilbar. Hieraus folgt, dass
auch $\sigma$ eine ganze Zahl\Sic{1x49} ist.

Dass aber $\gamma$ auch \emph{positiv} sein muss, sehen wir so ein:

Angenommen, auf der rechten Seite von \Go{\Here-e-1-63-4}{(4)} kommen auch
negative Potenzen von $D$ vor, so multipliciren wir diese Gleichung
beiderseits mit einer so hohen Potenz von $D$, dass rechts keine
negativen Potenzen von $D$ mehr auftreten, dass aber auch die
rechte Seite nicht den Factor $D$ erhält. Setzen wir in der so
gewonnenen Gleichung
\Weq{e-1-63-6}{6}{\Folio{1}{198}a_0 = 0, \quad a_1 = 1, \quad a_2 = 0, \quad a_3 = 0,}
so wird
\Weq{e-1-63-7}{7}{D = 0, \quad H = -x^2, \quad f = x^2 y, \quad Q = 2 x^3.}
Es würde also die linke Seite verschwinden, während die rechte
Seite nicht verschwindet, worin ein Widerspruch liegt.

Wir können aber endlich auch noch beweisen, dass auf der
linken Seite von \Go{\Here-e-1-63-4}{(4)} keine Potenz von 3 auftreten kann, die
nicht in allen Factoren $M$ enthalten ist, und sich also fortheben
lässt.

Wir haben im \Go{\Here-s-1-2}{\S.\,2} den Satz bewiesen, dass das Product
zweier \emph{primitiver} ganzer rationaler Functionen von beliebigen
Variablen wieder eine \emph{primitive} Function ist. Dabei ist unter
einer primitiven Function eine solche verstanden, deren Coëfficienten
ganze Zahlen ohne gemeinsamen Theiler sind. Es handelt
sich nun hier darum, nachzuweisen, dass eine Summe der Form
\[Q^\tau \, \sum \, M D^\gamma H^\alpha f^\beta,\]
worin die $M$ ganze Zahlen ohne gemeinsamen Theiler sind, nicht
imprimitiv werden, und speciell den Factor 3 erhalten kann,
wenn für $Q$, $D$, $H$, $f$ ihre Ausdrücke in den $a$, $x$, $y$ gesetzt
werden. Nach dem erwähnten Satze genügt es, da $Q$ eine primitive Function ist, dies nachzuweisen für die Form
\Weq{e-1-63-8}{8}{\sum \, M D^\gamma H^\alpha f^\beta.}

Hierin können wir überdies alle Glieder weglassen, deren $M$
den Factor 3 schon hat, und endlich können wir wieder nach
dem erwähnten Satze annehmen, dass der Ausdruck nicht durch
$D$ theilbar sei, dass er also ein Glied mit $\gamma = 0$ enthält.
Nehmen wir also an, es habe unter diesen Voraussetzungen der
entwickelte Ausdruck \Go{\Here-e-1-63-8}{(8)} den Theiler 3, und substituiren nun die
besonderen Werthe \Go{\Here-e-1-63-6}{(6)}, \Go{\Here-e-1-63-7}{(7)}, d.\,h. setzen wir $D = 0$, $H = -x^2$,
$f = x^2 y$, so reducirt sich der Ausdruck auf das einzige Glied,
in dem $\gamma = 0$, $2\alpha = \lambda$ ist,
\[(-1)^\alpha M x^{2(\alpha + \beta)} y^\beta\]
und es würde also folgen, dass dies $M$ den Theiler 3 haben
müsste, was gegen die Voraussetzung ist. Damit ist also bewiesen:

\emph{Jede ganzzahlige Covariante der cubischen Form
kann ganz und rational und mit ganzzahligen Coëfficienten}
\NFolio{1}{199}\emph{$M$ dargestellt werden durch einen der beiden
Ausdrücke}
\[\sum \, M D^\gamma H^\alpha f^\beta, \quad Q \, \sum \, M D^\gamma H^\alpha f^\beta.\]

Die Invarianten sind als Specialfall unter den Covarianten
enthalten und sind sämmtlich Potenzen von $D$.

\WSec{1}{64}{Biquadratische Formen.}{Biquadratische Formen.}
Wir gehen nun zur Betrachtung der biquadratischen Form
\Weq{}{1}{f(x, y) = a_0 x^4 + a_1 x^3 y + a_2 x^2 y^2 + a_3 x y^3 + a_4 y^4}
über.

Wir haben zunächst die Hesse'sche Determinante als Covariante vierter Ordnung, die wir, um sie von einem Zahlenfactor
zu befreien, durch 3 theilen:
\Weq{e-1-64-2}{2}{H = \frac{1}{3}
\begin{vmatrix}
12 a_0 x^2 + 6 a_1 x y + 2 a_2 y^2, & 3 a_1 x^2 + 4 a_2 x y + 3 a_3 y^2 \\
3 a_1 x^2 + 4 a_2 x y + 3 a_3 y^2, & 2 a_2 x^2 + 6 a_3 x y + 12 a_4 y^2
\end{vmatrix},}
oder
\[H = A_0 x^4 + A_1 x^3 y + A_2 x^2 y^2 + A_3 x y^3 + A_4 y^4,\]
worin
\[\begin{aligned}
A_0 &= 8 a_0 a_2 - 3 a_1^2, & A_4 &= 8 a_2 a_4 - 3 a_3^2, \\
A_1 &= 24 a_0 a_3 - 4 a_1 a_2, & A_3 &= 24 a_1 a_4 - 4 a_2 a_3, \\
A_2 &= 48 a_0 a_4 + 6 a_1 a_3 - 4 a_2^2, & &
\end{aligned}\]
und eine Covariante sechsten Grades
\Weq{}{3}{T = \frac{1}{12}
\begin{vmatrix}
f'(x), & f'(y) \\
H'(x), & H'(y)
\end{vmatrix}.}

Die Invarianten der biquadratischen Form bilden wir am
einfachsten nach \Go{\Here-s-1-61}{\S.\,61} aus den Wurzeldifferenzen.

Wir erhalten so eine Invariante von der zweiten und eine
von der dritten Ordnung in den Coëfficienten:
\Weq{}{4}{A = \tfrac{1}{2} a_0^2 [(12)^2(34)^2 + (13)^2(24)^2 + (14)^2(23)^2],}
\Weq{}{5}{\Tight B = a_0^3 \, \sum \, (12)^2(34)^2(13)(42),}
Ausdrücke, die sich übersichtlicher schreiben lassen, wenn man
\Weq{}{6}{U = (12)(34), \quad V = (13)(42), \quad W = (14)(23)}
setzt, nämlich
\Weq{}{7}{\Folio{1}{200}\begin{aligned}
& A = \tfrac{1}{2} a_0^2 (U^2 + V^2 + W^2) \\
& B = a_0^3 \bigl[U^2(V - W) + V^2(W - U) + W^2(U - V)\bigr] \\
& \phantom{B} = a_0^3 (W - V)(U - W)(V - U).
\end{aligned}}

Zur Berechnung dieser Grössen sind die nöthigen Formeln
schon in \Go{\Here-s-1-47}{\S.\,47} entwickelt. Nach den dortigen Formeln \Go{\Here-e-1-47-10}{(10)} ergiebt sich
\[U = v^2 - w^2, \quad V = w^2 - u^2, \quad W = u^2 - v^2,\]
wenn $u^2$, $v^2$, $w^2$ die Wurzeln der cubischen Resolvente
\[z^3 + 2 a z^2 + (a^2 - 4 c) z - b^2 = 0\]
sind, und es folgt daraus
\[\begin{aligned}
A &= a_0^2 \bigl[(u^2 + v^2 + w^2)^2 - 3 (v^2 w^2 + w^2 u^2 + u^2 v^2)\bigr] \\
&= a_0^2 (a^2 + 12 c) \\
B &= a_0^3 (2 u^2 - v^2 - w^2)(2 v^2 - w^2 - u^2)(2 w^2 - u^2 - v^2) \\
&= a_0^3 (3 u^2 + 2 a)(3 v^2 + 2 a)(3 w^2 + 2 a) \\
&= a_0^3 (2 a^3 - 72 a c + 27 b^2),
\end{aligned}\]
so dass $A$, $B$ dieselbe Bedeutung haben, wie in \Go{\Here-s-1-47}{\S.\,47} und durch
die Coëfficienten $a_0, a_1, a_2, a_3, a_4$ ausgedrückt, so dargestellt sind:
\Weq{e-1-64-8}{8}{A = a_2^2 - 3 a_1 a_3 + 12 a_0 a_4}
\Weq{e-1-64-9}{9}{\Tight B = 27 a_1^2 a_4 + 27 a_0 a_3^2 + 2 a_2^3 - 72 a_0 a_2 a_4 - 9 a_1 a_2 a_3.}

Auch die Discriminante der biquadratischen Gleichung als
eine dritte, aber von $A$ und $B$ abhängige Invariante
\Weq{}{10}{D = a_0^6 \, U^2 V^2 W^2}
haben wir an der erwähnten Stelle schon gebildet und gefunden
\Weq{e-1-64-11}{11}{27 D = 4 A^3 - B^2.}

Nach der Formel des \Go{\Here-s-1-67}{\S.\,67}\Sic{1x50}, $2\lambda = n\mu - \nu$, erhalten wir für die
bis jetzt gefundenen invarianten Bildungen, die wir für eine
transformirte Form mit Accenten bezeichnen, folgende Relationen
\Weq{e-1-64-12}{12}{\begin{aligned}
& H' = r^2 H, \quad T' = r^3 T, \\
& A' = r^4 A, \quad B' = r^6 B, \quad D' = r^{12} D.
\end{aligned}}

\NextFolio{1}{201}\WSec{1}{65}{Auflösung der biquadratischen Gleichung.}{Auflösung der biquadratischen Gleichung.}
Wir wollen eine Normalform durch eine lineare Substitution
mit der Determinante 1 herstellen, zu deren Ableitung wir die
gegebene biquadratische Form in lineare Factoren zerlegt annehmen:
\Weq{}{1}{f(x,\,y) = a_0\,(x - \alpha y)\,(x - \beta y)\,(x - \gamma y)\,(x - \delta y).}

Wir setzen
\Weq{}{2}{\begin{gathered}
x\,\sqrt{\alpha - \beta} = \beta\,\xi - \alpha\,\eta, \quad r = 1,\\
y\,\sqrt{\alpha - \beta} = \xi - \eta,
\end{gathered}}
also
\Weq{e-1-65-3}{3}{\begin{gathered}
x - \alpha y = -\sqrt{\alpha - \beta}\,\xi\\
x - \beta y = -\sqrt{\alpha - \beta}\,\eta\\
(x - \gamma y)\,\sqrt{\alpha - \beta} = (\beta - \gamma)\,\xi - (\alpha - \gamma)\,\eta\\
(x - \delta y)\,\sqrt{\alpha - \beta} = (\beta - \delta)\,\xi - (\alpha - \delta)\,\eta,
\end{gathered}}
und dadurch geht $f(x,\,y)$ über in
\Weq{e-1-65-4}{4}{F(\xi,\,\eta) = a_1'\,\xi^3\eta + a_2'\,\xi^2\eta^2 + a_3'\,\xi\eta^3.}
Die Coëfficienten $a_1', a_2', a_3'$ sind nach \Go{\Here-e-1-65-3}{(3)} leicht durch die
$\alpha, \beta, \gamma, \delta$ auszudrücken:
\Weq{e-1-65-5}{5}{\begin{gathered}
a_1' = \phantom{-{}} a_0\,(\beta - \gamma)\,(\beta - \delta)\\
a_3' = \phantom{-{}} a_0\,(\alpha - \gamma)\,(\alpha - \delta)\\
a_2' = -a_0\,[(\alpha - \gamma)\,(\beta - \delta) + (\alpha - \delta)\,(\beta - \gamma)]
\end{gathered}}

Durch Vertauschung der Wurzeln können wir die Normalform
 \Go{\Here-e-1-65-4}{(4)} auf sechs verschiedene Arten herstellen, die aber nur
drei verschiedene Werthe von $a_2'$ liefern. Diese drei Werthe
sind, wenn wie oben
\Weq{}{6}{\begin{gathered}
U = (\alpha - \beta)\,(\gamma - \delta),\\
V = (\alpha - \gamma)\,(\delta - \beta),\\
W = (\alpha - \delta)\,(\beta - \gamma),\\
U + V + W = 0
\end{gathered}}
gesetzt wird,
\Weq{}{7}{\Folio{1}{202}\begin{gathered}
a_2' = a_0\,(V - W),\\
a_2'' = a_0\,(W - U),\\
a_2''' = a_0\,(U - V).
\end{gathered}}

Kennt man die $a_2', a_2'', a_2'''$, so kann man auch die $U, V, W$
bestimmen durch
\Weq{}{8}{\begin{gathered}
3\,a_0\,U = a_2''' - a_2''\\
3\,a_0\,V = a_2' - a_2'''\\
3\,a_0\,W = a_2'' - a_2',
\end{gathered}}
woraus hervorgeht, dass, wenn von den drei Grössen $a_2', a_2'', a_2'''$
zwei einander gleich sind, eine der Grössen $U, V, W$ verschwindet, also zwei der Wurzeln der biquadratischen Gleichung
einander gleich sind, und folglich ihre Discriminante verschwindet.

Setzen wir noch
\Weq{}{9}{\begin{gathered}
\alpha\beta + \gamma\delta = u,\\
\alpha\gamma + \delta\beta = v,\\
\alpha\delta + \beta\gamma = w,
\end{gathered}}
so ist
\[a_0\,(u + v + w) = a_2,\]
[die Summe der Producte der Wurzeln von $f(x,\,y)$ zu je zweien],
\[\begin{gathered}
U = v - w,\\
V = w - u,\\
W = u - v,
\end{gathered}\]
also
\Weq{}{10}{\begin{gathered}
3\,a_0\,u = a_2 - a_2',\\
3\,a_0\,v = a_2 - a_2'',\\
3\,a_0\,w = a_2 - a_2'''.
\end{gathered}}

Es sind also mit den Grössen $a_2', a_2'', a_2'''$ zugleich die $u, v, w$
bekannt. Wenn man aber die Grössen $u, v, w$ kennt, so ist
die Lösung der biquadratischen Gleichung auf Quadratwurzeln
zurückgeführt. Denn es ist
\[\alpha\beta + \gamma\delta = u, \quad a_0\,\alpha\beta\cdot \gamma\delta = a_4\]
und daraus
\[2\,\alpha\beta = v_1 + \sqrt{\frac{a_0\,u^2 - 4\,a_4}{a_0}}, \quad
2\,\gamma\delta = v_1 - \sqrt{\frac{a_0\,u^2 - 4\,a_4}{a_0}}.
\Sic{1x51}\]

Da man nun ebenso die Producte
\[\alpha\gamma, \quad \alpha\delta, \quad \beta\gamma, \quad \beta\delta\]
\NFolio{1}{203}bestimmen kann, so kann daraus $\alpha^2$ etwa aus
\[\frac{\alpha\beta\cdot \alpha\gamma}{\beta\gamma}\]
berechnet werden.

Es kommt also jetzt noch darauf an, die cubische Gleichung
zu bilden, deren Wurzeln $a_2', a_2'', a_2'''$ sind. Diese erhält man
aber sofort aus den Invarianten.

Wenn man die Invarianten $A', B'$ aus der transformirten
Form \Go{\Here-e-1-65-4}{(4)} bildet, so ergiebt sich nach \Go{\Here-e-1-64-8}{\S.\,64, (8)}, \Go{\Here-e-1-64-9}{(9)}, \Go{\Here-e-1-64-12}{(12)}, da
$r = 1$ ist,
\Weq{e-1-65-11}{11}{\begin{gathered}
A = a_2'^{\,2} - 3\,a_1'\,a_3',\\
B = 2\,a_2'^{\,3} - 9\,a_1'\,a_2'\,a_3',\\
D = a_1'^{\,2}\,a_2'^{\,2}\,a_3'^{\,2} - 4\,a_1'^{\,3}\,a_3'^{\,3},
\end{gathered}}
und daraus durch Elimination von $a_1'\,a_3'$
\[a_2'^{\,3} - 3\,a_2'\,A + B = 0.\]
Daher sind $a_2', a_2'', a_2'''$ die Wurzeln der für $z$ cubischen
Gleichung
\Weq{e-1-65-12}{12}{z^3 - 3\,A\,z + B = 0.}

Dies ist wohl die einfachste Form, die man der cubischen
Resolvente der biquadratischen Gleichung geben kann.

\WSec{1}{66}{Die Covarianten.}{Die Covarianten.}
Wenn wir die Covariante $H$, nach \Go{\Here-e-1-64-2}{\S.\,64, (2)} für die transformirte
Form
\Weq{e-1-66-1}{1}{f(x,\,y) = F(\xi,\,\eta) = a_1'\,\xi^3\eta + a_2'\,\xi^2\eta^2 + a_3'\,\xi\eta^3}
bilden, so erhalten wir
\Weq{e-1-66-2}{2}{\begin{gathered}
-H = 3\,a_1'^{\,2}\,\xi^4 + 4\,a_1'\,a_2'\,\xi^3\eta - (6\,a_1'\,a_3' - 4\,a_2'^{\,2})\,\xi^2\eta^2\\
{} + 4\,a_2'\,a_3'\,\xi\eta^3 + 3\,a_3'^{\,2}\,\eta^4,
\end{gathered}}
und daraus folgt
\Weq{}{3}{H + 4\,a_2'\,f = -3\,(a_1'\,\xi^2 - a_3'\,\eta^2)^2.}

Es ist also diese Verbindung, von dem Factor $-3$ abgesehen,
das Quadrat einer quadratischen Form, und dasselbe gilt, wenn
wir $a_2'$ durch $a_2'', a_2'''$ ersetzen. Wir setzen also zur
Abkürzung
\Weq{e-1-66-4}{4}{\Folio{1}{204}\begin{gathered}
H + 4\,a_2'\,f = -3\,\psi_1^2\\
H + 4\,a_2''\,f = -3\,\psi_2^2\\
H + 4\,a_2'''\,f = -3\,\psi_3^2.
\end{gathered}}

Von den drei Functionen $\psi_1, \psi_2, \psi_3$ können \emph{keine zwei
einen gemeinschaftlichen Theiler haben}, wenn die Discriminante
$D$ von Null verschieden vorausgesetzt wird. Denn
dann sind auch die drei Grössen $a_2', a_2'', a_2'''$ von einander verschieden. Wenn also $\psi_1$ und $\psi_2$ verschwinden, so müssen $H$ und
$f$ verschwinden, d.\,h. ein gemeinsamer Theiler von $\psi_1$ und $\psi_2$
müsste gemeinsamer Theiler von $H$ und $f$ sein. Nun war aber $\xi$
ein beliebiger Lineartheiler von $f$. Dieser kann nach \Go{\Here-e-1-66-2}{(2)} nur
dann Theiler von $H$ sein, wenn $a_3' = 0$ ist, also wieder, wenn
die Discriminante $D$ verschwindet [\Go{\Here-e-1-65-11}{\S.\,65, (11)}].

Nun ist die Functionaldeterminante $T$ von $f$ und $H$ identisch
mit der Functionaldeterminante von $f$ und $H + \lambda f$, was auch
$\lambda$ sein mag, und daraus ergiebt sich, wenn $\lambda = 4\,a_2'$ gesetzt
wird,
\[T = -\tfrac{1}{2}\,\psi_1\,[F'(\xi)\,\psi_1'(\eta) - F'(\eta)\,\psi_1'(\xi)].\]

Es ist also $T$ theilbar durch $\psi_1$, und aus gleichen Gründen
durch $\psi_2$ und $\psi_3$, und folglich ist $T$ bis auf einen von $\xi, \eta$ unabhängigen
Factor identisch mit dem Product $\psi_1\,\psi_2\,\psi_3$.

Bilden wir demnach das Product der drei Gleichungen \Go{\Here-e-1-66-4}{(4)},
so folgt mit Rücksicht auf die cubische Gleichung \Go{\Here-e-1-65-12}{\S.\,65, (12)},
der die Grössen $a_2', a_2'', a_2'''$ genügen:
\[H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = c\,T^2,\]
wo $c$ eine noch zu bestimmende Constante ist. Nach \Go{\Here-e-1-64-12}{\S.\,64, (12)}
bleibt $c$ bei einer linearen Transformation ungeändert, und man
findet also seinen Werth, wenn man aus der Normalform \Go{\Here-e-1-66-1}{(1)}, \Go{\Here-e-1-66-2}{(2)}
die Glieder mit der höchsten Potenz von $\xi$ beiderseits einander
gleich setzt, $c = -27$.

Wir haben also zwischen den Invarianten und Covarianten
die folgende identische Relation
\Weq{e-1-66-5}{5}{H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = -27\,T^2.}

Die Functionen $\psi_1, \psi_2, \psi_3$ sind gleichfalls Covarianten, freilich
mit Coëfficienten, die in den Coëfficienten von $f$ nicht rational
sind. Wir können sie leicht durch die Wurzeln $\alpha, \beta, \gamma, \delta$
von $f = 0$ ausdrücken. Setzt man zur Vereinfachung $y = 1$,
so folgt nach \Go{\Here-e-1-65-3}{\S.\,65, (3)} und \Go{\Here-e-1-65-5}{(5)}
\[\Folio{1}{205}\psi_1 = a_1'\xi^2 - a_3'\eta^2\]
\[\Tight = a_0\,\frac{(\beta-\gamma)(\beta-\delta)(x-\alpha)^2 - (\alpha-\gamma)(\alpha-\delta)(x-\beta)^2}{\alpha-\beta}.\]

Darin aber lässt sich $\alpha - \beta$ im Zähler und Nenner wegheben, und man kann
$\psi_1$ in zwei Formen darstellen; um $\psi_2$ und $\psi_3$ zu erhalten, braucht man
dann nur $\beta$, $\gamma$, $\delta$ cyklisch zu vertauschen.

Man findet so
\[\begin{aligned}
\frac{\psi_1}{a_0} &= (\gamma-\beta)(x-\alpha)(x-\delta) - (\alpha-\delta)(x-\beta)(x-\gamma) \\
&= (\delta-\beta)(x-\alpha)(x-\gamma) - (\alpha-\gamma)(x-\beta)(x-\delta)
\end{aligned}\]
\Weq{e-1-66-6}{6}{\Tight \begin{aligned}
\frac{\psi_2}{a_0} &= (\delta-\gamma)(x-\alpha)(x-\beta) - (\alpha-\beta)(x-\gamma)(x-\delta) \\
&= (\beta-\gamma)(x-\alpha)(x-\delta) - (\alpha-\delta)(x-\gamma)(x-\beta) \\
\frac{\psi_3}{a_0} &= (\beta-\delta)(x-\alpha)(x-\gamma) - (\alpha-\gamma)(x-\delta)(x-\beta) \\
&= (\gamma-\delta)(x-\alpha)(x-\beta) - (\alpha-\beta)(x-\delta)(x-\gamma).
\end{aligned}}

Die Grössen $\psi_1^2$, $\psi_2^2$, $\psi_3^2$ kann man auffassen als die Wurzeln
einer cubischen Gleichung, deren Coëfficienten Covarianten sind. Man erhält
diese Gleichung leicht aus \Go{\Here-e-1-66-4}{(4)} in der Form
\[\left(z + \frac{H+4a_2'f}{3}\right)\left(z + \frac{H+4a_2''f}{3}\right)\left(z + \frac{H+4a_2'''f}{3}\right) = 0.\]

Diese Gleichung ergiebt nach \Go{\Here-e-1-65-12}{\S.\,65, (12)} und mit Benutzung des Ausdruckes \Go{\Here-e-1-66-5}{(5)}
für $T^2$
\Weq{e-1-66-7}{7}{z^3 + Hz^2 + \tfrac{1}{3}(H^2 - 16Af^2)z - T^2 = 0.}

Es ist noch von Interesse, die Discriminante dieser Gleichung zu bilden. Man
erhält sie am einfachsten aus dem Ausdruck
\[\Delta = (\psi_1^2 - \psi_2^2)^2(\psi_1^2 - \psi_3^2)^2(\psi_2^2 - \psi_3^2)^2,\]
wenn man die Ausdrücke \Go{\Here-e-1-66-4}{(4)} einsetzt und dann für $(a_2'-a_2'')^2(a_2'-a_2''')^2(a_2''-a_2''')^2$
die Discriminante der Gleichung \Go{\Here-e-1-65-12}{\S.\,65, (12)}
\[27(4A^3 - B^2) = 3^6 D\]
setzt, wo dann $D$ die Discriminante von $f$ ist. Man erhält so
\Weq{}{8}{\Delta = 2^{12} D f^6.}

\NextFolio{1}{206}\WSec{1}{67}{Das volle Invariantensystem der binären biquadratischen Form.}{Das volle Invariantensystem der binären biquadratischen Form.}
Wir wollen noch beweisen, dass mit den Bildungen $A$, $B$ das System der
unabhängigen Invarianten der binären, biquadratischen Form erschöpft ist.
Während man sich aber gewöhnlich mit dem Nachweis begnügt, dass jede
Invariante eine ganze \emph{rationale} Function von $A$, $B$ ist, wollen wir, wie wir
es schon in \Go{\Here-s-1-63}{\S.\,63} für die Covarianten der cubischen Form gethan haben, auch
die Frage nach den numerischen Coëfficienten berühren, und hier zeigt sich
eine neue Erscheinung.

Die Invariante $D$ z.\,B. ist zwar nach \Go{\Here-e-1-64-11}{\S.\,64, (11)} rational durch $A$, $B$
ausgedrückt. Aber die Zahlencoëfficienten sind nicht ganze Zahlen, sondern
haben den Nenner 27, obwohl die Coëfficienten in der entwickelten Function
$D$ alle ganze Zahlen sind.

Wir betrachten also jetzt als ganze \emph{Invarianten} ganze rationale homogene
Functionen $\mu^{\text{ten}}$ Grades der fünf Veränderlichen $a_0, a_1, a_2, a_3, a_4$
\Weq{}{1}{I(a_0, a_1, a_2, a_3, a_4) = I(a),}
deren Coëfficienten \emph{ganze Zahlen} sind, und denen die Invarianteneigenschaft
\Weq{e-1-67-2}{2}{I' = r^{2\mu} I}
zukommt, wenn $I'$ oder $I(a')$ dieselbe Function der Coëfficienten einer
transformirten Function ist.

Solche Invarianten sind $A$, $B$, $D$, zwischen denen die Relation besteht
\Weq{e-1-67-3}{3}{27 D = 4A^3 - B^2,}
und unser Ziel ist, zu beweisen, dass alle ganzen Invarianten ganze und
ganzzahlige rationale Functionen von diesen dreien sind.

Wenn wir die Function $I'$ in der Normalform \Go{\Here-e-1-65-4}{(4) des \S.\,65} bilden, so
erhalten wir zunächst aus \Go{\Here-e-1-67-2}{(2)}, da $r = 1$ ist,
\[I(a) = I'(0, a_1', a_2', a_3', 0),\]
und diese Function $I$ kann nur von $a_2'$ und dem Product $a_1'a_3'$
abhängen; denn die Substitution
\[\Folio{1}{207}\xi = \lambda\xi', \quad \eta = \frac{1}{\lambda}\eta',\]
deren Determinante $= 1$ ist, lässt die Normalform \Go{\Here-e-1-65-4}{\S.\,65, (4)} und in ihr
$a_2'$ ungeändert, während $a_1'$, $a_3'$ in $\lambda^2 a_1'$, $a_3' : \lambda^2$
übergehen, und darin ist $\lambda$ eine willkürliche Grösse.

Wenn wir also
\[a_2' = z\]
setzen, so ist
\Weq{e-1-67-4}{4}{I = \varphi(a_1'a_3', z),}
wenn $\varphi$ eine ganze, rationale, ganzzahlige Function der beiden
Argumente $a_1'a_3'$ und $z$ ist.

Nun ist aber nach \Go{\Here-e-1-65-11}{\S.\,65, (11)}
\[3a_1'a_3' = z^2 - A,\]
und wenn wir also \Go{\Here-e-1-67-4}{(4)} mit einer geeigneten Potenz von 3, etwa $3^\nu$,
multipliciren, so erhalten wir
\Weq{}{5}{3^\nu I = \psi(A, z),}
worin $\psi$ wieder eine ganzzahlige Function von $A$ und $z$ ist. Nach
\Go{\Here-e-1-65-12}{\S.\,65, (12)} ist aber
\[z^3 = 3Az - B,\]
und hiernach können wir alle höheren Potenzen von $z$ durch die erste und
zweite ausdrücken, erhalten also
\Weq{e-1-67-6}{6}{3^\nu I = \chi(A, B, z),}
worin $\chi$ in Bezug auf $z$ höchstens vom zweiten Grade ist.

Die linke Seite von \Go{\Here-e-1-67-6}{(6)} bleibt aber ungeändert, wenn $z$ durch $a_2'$,
$a_2''$, $a_2'''$, also durch drei verschiedene Werthe, ersetzt wird, und
folglich kann die Function $\chi$ die Variable $z$ überhaupt nicht mehr
enthalten (\Go{\Here-s-1-30}{\S.\,30}, II).

Es ist daher
\Weq{e-1-67-7}{7}{3^\nu I = \chi(A, B),}
worin $\chi$ eine ganzzahlige, ganze, rationale Function ist.

Wenn wir in \Go{\Here-e-1-67-7}{(7)} nach \Go{\Here-e-1-67-3}{(3)}
\[B^2 = 4A^3 - 27 D\]
setzen, so folgt, dass \Go{\Here-e-1-67-7}{(7)} eine der beiden folgenden Formen hat
\Weq{}{8}{3^\nu I = \Phi(A, D), \quad B\Phi(A, D),}
je nachdem der Grad von $I$ gerade oder ungerade ist.

\NFolio{1}{208}Ist $I$ eine \emph{ursprüngliche} Function der $a$, d.\,h. eine solche,
deren Zahlencoëfficienten keinen gemeinsamen Theiler haben, so können die
Coëfficienten der Functionen $\Phi$ jedenfalls keinen anderen
gemeinschaftlichen Theiler haben, als eine Potenz von 3.

Was uns zu beweisen obliegt, ist, dass sie alle durch $3^\nu$ theilbar sind,
oder was dasselbe ist, dass, wenn wir $\Phi(A, D)$ als \emph{ursprüngliche} Function
voraussetzen, $\nu = 0$ sein muss.

Es ist also die Frage: Können aus der ursprünglichen Function $\Phi(A, D)$
oder $B\Phi(A, D)$ Functionen mit dem Theiler 3 entstehen, wenn man die $A$,
$B$, $D$ durch ihre Ausdrücke in den $a$ ersetzt? Da $B$ ursprünglich ist, so
kann nach \Go{\Here-s-1-2}{\S.\,2} die in den $a$ ausgedrückte Function $B\Phi(A, D)$ nur dann
den Theiler 3 haben, wenn ihn $\Phi(A, D)$ hat.

Also ist die Frage darauf zurückgeführt: Kann die ursprüngliche Function
$\Phi(A, D)$ den Theiler 3 erhalten, wenn $A$, $D$ durch ihre Ausdrücke
ersetzt werden?

Dass diese Frage verneint werden muss, können wir leicht so einsehen. Wir
denken uns zunächst in $\Phi(A, D)$ alle die Glieder beseitigt, deren
Coëfficienten durch 3 theilbar sind; denn offenbar müssen auch die übrigen
Glieder noch dieselbe Eigenschaft behalten, durch Substitution der Ausdrücke
für $A$, $D$ den Theiler 3 zu erhalten.

Wir können zweitens annehmen, dass $\Phi(A, D)$ nicht den Factor $D$ hat,
denn durch Weglassen dieses Factors würde nach dem schon erwähnten Satze
(\Go{\Here-s-1-2}{\S.\,2}) die fragliche Eigenschaft nicht aufgehoben.

Dann aber müsste aus $\Phi(A, D)$ eine durch 3 theilbare Zahl entstehen, wenn
alle $a$, mit Ausnahme von $a_2$, gleich Null, $a_2 = 1$ gesetzt werden.
Dadurch wird $D = 0$, $A = 1$, und es müsste also $\Phi(1, 0)$ eine durch 3
theilbare Zahl sein; dies ist aber der Coëfficient der höchsten Potenz von
$A$ in $\Phi(A, D)$, der nach Voraussetzung nicht durch 3 theilbar ist.
Damit haben wir also bewiesen:

\emph{Jede ganzzahlige Invariante der biquadratischen Form lässt sich
rational und ganzzahlig durch $A$, $B$, $D$ darstellen, und zwar in einer der
beiden Formen}
\[\Phi(A, D), \quad B\Phi(A, D).\]

\NFolio{1}{209}Dass auch umgekehrt jeder solche Ausdruck, wenn er in
den Coëfficienten $a$ homogen ist, eine ganzzahlige Invariante
darstellt, ist von selbst klar\footnote{Die Theorie der Invarianten findet man ausführlich dargestellt in
den Werken: Clebsch, „Theorie der binären algebraischen Formen“.
Leipzig 1872. Faà di Bruno, „Einleitung in die Theorie der binären
Formen“. Deutsch von Walter. Leipzig 1881. P. Gordans, „Vorlesungen
über Invariantentheorie“, herausgegeben von Kerschensteiner. Leipzig
1885. Vgl. auch Franz Meyer, „Bericht über den gegenwärtigen Stand
der Invariantentheorie“ im Jahresbericht der deutschen Mathematiker-Vereinigung 1890/91 (Berlin 1892).}.

\UnitStart{c-1-6}{1}{Abschnitt 6. Tschirnhausen-Transformation.}{Band I, Abschnitt 6}
\NextFolio{1}{210}\ChapterHead{Sechster Abschnitt.}{Tschirnhausen-Transformation.}
\WSec{1}{68}{Die Hermite'sche Form der Tschirnhausen-Transformation.}{Die Hermite’sche Form der Tschirnhausen-Transformation.}
Wir haben im vierten Abschnitt den Grundgedanken der
\emph{Tschirnhausen-Transformation} schon kennen gelernt.

Die Aufgabe war die, eine algebraische Gleichung $n^{\text{ten}}$
Grades
\Weq{e-1-68-1}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
durch eine Substitution $(n-1)^{\text{ten}}$ Grades
\Weq{e-1-68-2}{2}{y = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_{n-1} x^{n-1}}
umzuformen, um in den willkürlichen Coëfficienten $\alpha$ Mittel zu
gewinnen, die Gleichung zu vereinfachen.

Hermite hat dadurch, dass er der Substitution \Go{\Here-e-1-68-2}{(2)} eine
besondere Form gab, diese Aufgabe sehr vereinfacht und mit
der Invariantentheorie in Verbindung gebracht\footnote{Hermite, Sur quelques théorèmes d'algèbre et la résolution de
l'équation du quatrième degré, aus den Comptes rendus der Pariser Akademie besonders erschienen. Paris 1859.}.

Wir haben in \Go{\Here-s-1-4}{\S.\,4} eine Reihe von Functionen kennen gelernt,
$f_0, f_1, f_2 \ldots f_{n-1}$, durch die sich die Potenzen von $x$ bis zur
$(n-1)^{\text{ten}}$ rational ausdrücken lassen, und diese Functionen sind
es, die Hermite zur Darstellung der Substitution \Go{\Here-e-1-68-2}{(2)} verwendet.

Wir bezeichnen hier mit $x$ eine Wurzel der Gleichung \Go{\Here-e-1-68-1}{(1)},
während unter $t$ eine unbestimmte Veränderliche verstanden sein
soll. Dann ist nach \Go{\Here-s-1-4}{\S.\,4}
\Weq{e-1-68-3}{3}{\Folio{1}{211}\frac{f(t)}{t-x} = t^{n-1}f_0(x) + t^{n-2}f_1(x) + \cdots + t f_{n-2}(x) + f_{n-1}(x)}
und
\Weq{e-1-68-4}{4}{\begin{aligned}
f_0(x) &= a_0\\
f_1(x) &= a_0 x + a_1\\
f_2(x) &= a_0 x^2 + a_1 x + a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
f_{n-1}(x) &= a_0 x^{n-1} + a_1 x^{n-2} + a_2 x^{n-3} + \cdots + a_{n-1}.
\end{aligned}}

Wir nehmen nun die Substitution \Go{\Here-e-1-68-2}{(2)} in der Form an
\Weq{e-1-68-5}{5}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_1 f_{n-2}(x) + t_0 f_{n-1}(x),}
worin die $t_{n-1}, t_{n-2} \ldots t_1, t_0$ die an Stelle der $\alpha$ getretenen
unbestimmten Grössen und nicht mit den Potenzen von $t$ zu
verwechseln sind. Es geht aber $y$ \emph{aus dem Ausdruck \Go{\Here-e-1-68-3}{(3)}
hervor, wenn $t^k$ durch $t_k$ ersetzt wird.}

Bezeichnen wir, wie im \Go{\Here-s-1-42}{\S.\,42}, durch das vor eine Function
gesetzte Zeichen $S$, dass die Summe über sämmtliche Wurzeln
$x$ der Gleichung \Go{\Here-e-1-68-1}{(1)} zu nehmen ist, so haben wir
\Weq{e-1-68-6}{6}{\begin{aligned}
S[f_0(x)] &= n a_0\\
S[f_1(x)] &= (n-1) a_1\\
S[f_2(x)] &= (n-2) a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
S[f_{n-1}(x)] &= a_{n-1},
\end{aligned}}
also
\Weq{e-1-68-7}{7}{S(y) = n a_0 t_{n-1} + (n-1) a_1 t_{n-2} + \cdots + 2 a_{n-2} t_1 + a_{n-1} t_0,}
ein Ausdruck, der sich aus $f'(t)$ ergiebt, wenn $t^k$ durch $t_k$ ersetzt
wird.

Eliminiren wir mit Hülfe von \Go{\Here-e-1-68-7}{(7)} die Variable $t_{n-1}$ aus \Go{\Here-e-1-68-5}{(5)},
so folgt
\Weq{e-1-68-8}{8}{y - \frac{1}{n} S(y) = t_{n-2} F_0(x) + t_{n-3} F_1(x) + \cdots + t_0 F_{n-2}(x),}
wenn
\Weq{e-1-68-9}{9}{\begin{aligned}
F_0 &= f_1 - \frac{n-1}{n} a_1 = a_0 x + \frac{a_1}{n},\\
F_1 &= f_2 - \frac{n-2}{n} a_2 = a_0 x^2 + a_1 x + \frac{2 a_2}{n},\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
F_{n-2} &= f_{n-1} - \frac{1}{n} a_{n-1} = a_0 x^{n-1} + a_1 x^{n-2} + \cdots + \frac{n-1}{n} a_{n-1},
\end{aligned}}
so dass
\Weq{}{10}{\Folio{1}{212}S[F_0(x)] = 0, \quad S[F_1(x)] = 0, \ \ldots \ S[F_{n-2}(x)] = 0.}

Setzen wir nach \Go{\Here-e-1-68-3}{(3)}
\Weq{e-1-68-11}{11}{\begin{aligned}
F(t, x) &= \frac{f(t)}{t-x} - \frac{1}{n} f'(t)\\
&= t^{n-2} F_0(x) + t^{n-3} F_1(x) + \cdots + t F_{n-3}(x) + F_{n-2}(x),
\end{aligned}}
so geht die rechte Seite von \Go{\Here-e-1-68-8}{(8)} aus $F(t, x)$ hervor durch die
Ersetzung von $t^k$ durch $t_k$.

Nehmen wir von vornherein $y$ in der Form
\Weq{e-1-68-12}{12}{y = t_{n-2} F_0(x) + t_{n-3} F_1(x) + \cdots + t_0 F_{n-2}(x)}
an, so ist die Gleichung
\Weq{}{13}{S(y) = 0}
identisch befriedigt. Welchen Nutzen diese Form der Substitution
gewährt, werden die nächsten Betrachtungen zeigen.

\WSec{1}{69}{Invarianten-Eigenschaft der Tschirnhausen-Transformation.}{Invarianten-Eigenschaft der Tschirnhausen-Transformation.}
Es ist jetzt der Einfluss zu untersuchen, den eine lineare
Transformation, der wir die Function $f(x)$ unterwerfen, auf die
Tschirnhausen-Transformation hat.

Wir machen in $f(x)$ die lineare Substitution
\Weq{e-1-69-1}{1}{x = \frac{\alpha \xi + \beta}{\gamma \xi + \delta}, \quad \alpha \delta - \beta \gamma = r,}
wodurch wir erhalten
\Weq{}{2}{\varphi(\xi) = (\gamma \xi + \delta)^n f\left(\frac{\alpha \xi + \beta}{\gamma \xi + \delta}\right),}
so dass $\varphi(\xi)$ eine ganze rationale Function $n^{\text{ten}}$ Grades und
$\varphi(\xi) = 0$ die durch \Go{\Here-e-1-69-1}{(1)} transformirte Gleichung $f(x) = 0$ ist.

Wir leiten nun eine Function $\Phi(\tau, \xi)$ ganz in derselben
Weise aus $\varphi(\xi)$ ab, wie wir \Go{\Here-s-1-68}{im vorigen Paragraphen} $F(t, x)$ aus
$f(x)$ abgeleitet haben, nämlich
\Weq{}{3}{\begin{aligned}
\Phi(\tau, \xi) &= \frac{\varphi(\tau)}{\tau - \xi} - \frac{1}{n} \varphi'(\tau)\\
&= \tau^{n-2} \Phi_0(\xi) + \tau^{n-3} \Phi_1(\xi) + \cdots + \tau \Phi_{n-3}(\xi) + \Phi_{n-2}(\xi),
\end{aligned}}
worin $\tau$ ebenso wie $t$ eine Variable ist und die Functionen
$\Phi_0(\xi),\Br  \Phi_1(\xi) \ldots\Br  \Phi_{n-2}(\xi)$, ebenso aus $\xi$ und den Coëfficienten
\NFolio{1}{213}von $\varphi(\xi)$ gebildet sind, wie die entsprechenden Functionen
$F_0(x), F_1(x) \cdots F_{n-2}(x)$ aus $x$ und den Coëfficienten von $f(x)$.

Wenn wir nun andererseits in $F(t, x)$ gleichzeitig mit der
Substitution \Go{\Here-e-1-69-1}{(1)} die Substitution
\Weq{}{4}{t = \frac{\alpha\tau+\beta}{\gamma\tau+\delta}}
ausführen, so erhalten wir
\Weq{e-1-69-5}{5}{(\gamma\tau+\delta)^n f(t) = \varphi(\tau),}
\Weq{e-1-69-6}{6}{\Tight (\gamma\xi+\delta)(\gamma\tau+\delta)(t-x) = r(\tau-\xi)}
und, indem wir von \Go{\Here-e-1-69-5}{(5)} die Ableitung, am einfachsten durch
Differentiation mittelst der Formel
\[\frac{dt}{d\tau} = \frac{r}{(\gamma\tau+\delta)^2}\]
bilden,
\Weq{e-1-69-7}{7}{r(\gamma\tau+\delta)^{n-1}\frac{1}{n}f'(t) = (\gamma\tau+\delta)\frac{1}{n}\varphi'(\tau) - \gamma\varphi(\tau).}

Aus \Go{\Here-e-1-69-5}{(5)}, \Go{\Here-e-1-69-6}{(6)} und \Go{\Here-e-1-69-7}{(7)} folgt
\[r(\gamma\tau+\delta)^{n-2}\frac{f(t)}{t-x} = \frac{\varphi(\tau)}{\tau-\xi}\frac{\gamma\xi+\delta}{\gamma\tau+\delta}\]
\[\Tight r(\gamma\tau+\delta)^{n-2}\frac{1}{n}f'(t) = -\frac{\gamma(\tau-\xi)\varphi(\tau)}{(\gamma\tau+\delta)(\tau-\xi)} + \frac{1}{n}\varphi'(\tau),\]
und durch Subtraction beider Formeln
\[r(\gamma\tau+\delta)^{n-2}\left(\frac{f(t)}{t-x} - \frac{1}{n}f'(t)\right) = \frac{\varphi(\tau)}{\tau-\xi} - \frac{1}{n}\varphi'(\tau),\]
also
\Weq{}{8}{r(\gamma\tau+\delta)^{n-2}F(t, x) = \Phi(\tau, \xi)}
oder, ausführlicher geschrieben
\Weq{e-1-69-9}{9}{\tau^{n-2}\Phi_0 + \tau^{n-3}\Phi_1 + \cdots + \Phi_{n-2} = r[(\alpha\tau+\beta)^{n-2}F_0 +(\alpha\tau+\beta)^{n-3}(\gamma\tau+\delta)F_1 +\cdots+(\gamma\tau+\delta)^{n-2}F_{n-2}].}

Wir setzen nun, indem wir in $F(t, x)$ die Potenzen $t^k$ durch
beliebige Variable $t_k$ ersetzen und ebenso in $\Phi(\tau, k)$\Sic{1x52}
$\tau^k$ durch $\tau_k$,
\Weq{}{10}{\begin{aligned}
Y(t, x) &= t_{n-2}F_0 + t_{n-3}F_1 + \cdots + t_0 F_{n-2},\\
H(\tau, \xi) &= \tau_{n-2}\Phi_0 + \tau_{n-3}\Phi_1 + \cdots + \tau_0\Phi_{n-2},
\end{aligned}}
so dass die Substitutionen der Tschirnhausen-Transformation
\Weq{}{11}{y = Y(t, x), \qquad \eta = H(\tau, \xi)}
lauten [\Go{\Here-e-1-68-12}{\S.\,68, (12)}].

\NFolio{1}{214}Die Gleichung \Go{\Here-e-1-69-9}{(9)}, die in Bezug auf $\tau$ identisch ist, bleibt
aber auch richtig, wenn nach Ausführung der angedeuteten
Potenzirung rechts $\tau^k$ durch $\tau_k$ ersetzt wird, und sie lehrt also,
dass zwischen den Functionen $Y(t, x)$, $H(\tau, \xi)$ die Relation besteht
\Weq{e-1-69-12}{12}{H(\tau, \xi) = r\, Y(t, x),}
wenn wir die $t$ von den $\tau$ in folgender Weise abhängen lassen:

Man setze
\Weq{e-1-69-13}{13}{\begin{aligned}
t_{n-2} &= (\alpha\tau+\beta)^{n-2}\\
t_{n-3} &= (\alpha\tau+\beta)^{n-3}(\gamma\tau+\delta)\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
t_0 &= (\gamma\tau+\delta)^{n-2},
\end{aligned}}
und ersetze \emph{nach Ausführung der Potenzen} $\tau^k$ durch $\tau_k$.

Es sei nun $z$ eine beliebige Veränderliche, und wir multipliciren,
ehe wir die Potenzirungen in \Go{\Here-e-1-69-13}{(13)} ausführen, diese
Gleichungen der Reihe nach mit
\[1, \quad -(n-2)z, \quad \frac{(n-2)(n-3)}{1\cdot 2}z^2, \cdots \pm z^{n-2};\]
dann bekommen wir links eine ganze rationale Function von $z$
vom $(n-2)^{\text{ten}}$ Grade
\Weq{}{14}{\begin{aligned}
T(z) &= t_{n-2} - (n-2)t_{n-3}z\\
&\quad + \frac{(n-2)(n-3)}{1\cdot 2}t_{n-4}z^2 - \cdots \pm t_0 z^{n-2},
\end{aligned}}
und die rechte Seite ergiebt nach dem binomischen Satz
\[[(\alpha\tau+\beta) - z(\gamma\tau+\delta)]^{n-2} = [\tau(\alpha-\gamma z) + (\beta-\delta z)]^{n-2},\]
was, wenn wir
\Weq{}{15}{z = \frac{\alpha\zeta+\beta}{\gamma\zeta+\delta}, \qquad \zeta = \frac{\delta z-\beta}{-\gamma z+\alpha}}
setzen, in
\[(\alpha-\gamma z)^{n-2}(\tau-\zeta)^{n-2} = \frac{r^{n-2}(\tau-\zeta)^{n-2}}{(\gamma\zeta+\delta)^{n-2}}\]
übergeht.

Wenn wir hierin die Potenz $(\tau-\zeta)^{n-2}$ nach dem binomischen
Satze ausführen, und dann $\tau^k$ durch $\tau_k$ ersetzen, so erhalten
wir eine Umformung der Function $T(z)$. Wir setzen also
\[\begin{aligned}
\Theta(\zeta) &= \tau_{n-2} - (n-2)\tau_{n-3}\zeta\\
&\quad + \frac{(n-2)(n-3)}{1\cdot 2}\tau_{n-4}\zeta^2 + \cdots \pm \tau_0\zeta^{n-2}
\end{aligned}
\Sic{1x53}\]
und erhalten die identische Umformung
\Weq{}{16}{\Folio{1}{215}(\gamma\zeta+\delta)^{n-2}\, T\!\left(\frac{\alpha\zeta+\beta}{\gamma\zeta+\delta}\right) = r^{n-2}\Theta(\zeta),}
worin der Zusammenhang zwischen den Coëfficienten $t$ und $\tau$
durch die symbolischen Gleichungen \Go{\Here-e-1-69-13}{(13)} ausgedrückt, also derselbe
ist, wie in den Functionen $Y$ und $H$.

\emph{Es ist also hiernach $r^{n-2}\Theta(\zeta)$ die Umformung der
Function $(\gamma\zeta+\delta)^{n-2}T(z)$ durch dieselbe lineare Substitution,
durch die $(\gamma\zeta+\delta)^n f(z)$ in $\varphi(\zeta)$ übergeht.}

Bezeichnen wir die Coëfficienten dieser umgeformten Function,
also die Grössen $r^{n-2}\tau_k$ mit $t'$, so ergiebt die Gleichung \Go{\Here-e-1-69-12}{(12)},
die in Bezug auf $\tau$ linear ist,
\Weq{e-1-69-17}{17}{H(t', \xi) = r^{n-1}Y(t, x).}

Aus $Y(t, x)$ gehen nun $n$ Functionen hervor, wenn man
für $x$ die $n$ Wurzeln von $f(x)$ setzt. Jede homogene, rationale,
symmetrische Function dieser $n$ Functionen ist rational durch
die Coëfficienten von $f(x)$ ausdrückbar, und wenn wir also eine
solche Function mit $K(t, a)$ bezeichnen, so ergiebt die Gleichung
\Go{\Here-e-1-69-17}{(17)}, wenn wir die Coëfficienten von $\varphi(\xi)$ mit $a'$ bezeichnen,
\Weq{}{18}{K(t', a') = r^{\nu(n-1)}K(t, a),}
wenn $\nu$ den Grad der symmetrischen Function bedeutet. Damit
ist der schöne Satz von Hermite bewiesen:

\emph{Die Coëfficienten in der durch die Tschirnhausen-Transformation}
\[y = Y(t, x)\]
\emph{umgeformten Gleichung $f(x) = 0$ und alle symmetrischen
Functionen der $n$ Werthe $y$ sind simultane
Invarianten der beiden Functionen}
\[f(z), \quad T(z).\]

\WSec{1}{70}{Ausführungen über den Hermite'schen Satz.}{Ausführungen über den Hermite’schen Satz.}
Durch die Betrachtungen des letzten Paragraphen hat sich
ergeben, dass, wenn wir
\Weq{e-1-70-1}{1}{y = t_{n-2}F_0(x) + t_{n-3}F_1(x) \cdots + t_0 F_{n-2}(x)}
setzen, die symmetrischen Functionen der $n$ Werthe $y_1, y_2 \cdots y_n$,
die man aus $y$ erhält, wenn man für $x$ die $n$ Wurzeln von
\NFolio{1}{216}$f(x) = 0$ setzt, simultane Invarianten von zwei Formen $n^{\text{ten}}$ und
$(n-2)^{\text{ten}}$ Grades, $f(z)$, $T(z)$ sind.

Eine solche ganze rationale und homogene symmetrische
Function $\nu^{\text{ter}}$ Ordnung
\[P(y_1, y_2 \cdots y_n)\]
ist wegen \Go{\Here-e-1-70-1}{(1)} offenbar eine homogene Function $\nu^{\text{ter}}$ Ordnung der
Variablen $t$. Sie ist ebenso eine homogene Function $\nu^{\text{ter}}$ Ordnung
in den $a$, da der Ausdruck \Go{\Here-e-1-70-1}{(1)}, wie er die $a$ explicite enthält,
linear ist, und da die symmetrischen Functionen der $x$ nur
von den Verhältnissen $a_1 : a_0,\Br  a_2 : a_0,\Br  \ldots\Br  a_n : a_0$ abhängen. Bei dem
Ausdruck von $P$ durch die $a$ könnte aber möglicherweise eine
Potenz von $a_0$ im Nenner bleiben, und wir haben noch nachzuweisen,
dass dies nicht eintritt.

Setzen wir
\[a_0^{\lambda} P(y_1, \ldots y_n) = K(t, a)\]
und bestimmen die Potenz $a_0^{\lambda}$ so, dass $K(t, a)$ eine ganze Function
der $a$ ist, aber für $a_0 = 0$ nicht mehr verschwindet, so
wird folgen, dass $\lambda = 0$ sein muss, wenn wir nachweisen, dass für
$a_0 = 0$ die sämmtlichen $y$ endliche Werthe behalten.

Wenn wir $a_0 = 0$ werden lassen, während die übrigen $a$
ungeändert bleiben, so wird eine der Wurzeln $x$, wie wir im
\Go{\Here-s-1-40}{\S.\,40} gesehen haben, unendlich wachsen. Dass aber das zugehörige
$y$ gleichwohl endlich bleibt, ergiebt sich aus der in Bezug auf
$t$ identischen Gleichung \Go{\Here-e-1-68-11}{\S.\,68, (11)}
\Weq{}{2}{\frac{f(t)}{t-x} - \frac{1}{n}f'(t) = t^{n-2}F_0(x) + t^{n-3}F_1(x) + \cdots + F_{n-2}(x),}
aus der zu ersehen ist, dass, wenn $a_0 = 0$ und $x$ unendlich wird,
die Functionen
\[F_0(x), \quad F_1(x) \cdots F_{n-2}(x)\]
gleich den Coëfficienten von $-\dfrac{1}{n}f'(t)$, also gleich
\[0, \quad -\frac{n-1}{n}a_1 \ldots, \quad -\frac{1}{n}a_{n-1}
\Sic{1x54}\]
werden. Es bleiben also auch die $y$ endlich, und $P(y_1, y_2 \cdots y_n)$
ist gleich einer \emph{ganzen rationalen Invariante} vom Grade $\nu$
sowohl in den $t$ als in den $a$.

Wenn wir also die Gleichung für $y$ in der Form annehmen
\Weq{e-1-70-3}{3}{y^n + P_2 y^{n-2} + P_3 y^{n-3} + \cdots + P_n = 0,}
so ist $P_{\nu}$ eine solche Invariante $\nu^{\text{ten}}$ Grades.

\NFolio{1}{217}Eine Invariante vom Grade $n(n-1)$ ist auch die Discriminante $\Delta$ der Gleichung \Go{\Here-e-1-70-3}{(3)}, oder das Quadrat des Differenzenproductes
\Weq{}{4}{\begin{gathered} \Pi = (y_1 - y_2)(y_1 - y_3)\cdots \\ (y_2-y_3)\cdots \end{gathered}}
Um über die Bildung dieser Grösse näheren Aufschluss zu bekommen, erinnern wir uns, dass wir $y$ erhalten, wenn wir in
\[\frac{f(t)}{t-x} - \frac{1}{n}f'(t)\]
$t^k$ durch $t_k$ ersetzen. Wir erhalten also $y_1-y_2$ aus der Formel
\Weq{}{5}{y_1-y_2 = (x_1-x_2)\frac{f(t)}{(t-x_1)(t-x_2)},}
wenn wir dieselbe Vertauschung machen.

Der Quotient
\[\frac{f(t)}{(t-x_i)(t-x_k)}\]
ist eine ganze rationale Function von $t$ vom Grade $n-2$. Ersetzen wir darin $t^k$ durch $t_k$, so möge er in $t_{i,k}$ übergehen; wir haben dann
\Weq{e-1-70-6}{6}{y_i - y_k = (x_i-x_k)t_{i,k}.}

Wenn wir also
\Weq{e-1-70-7}{7}{\begin{gathered} a_0^{n-1}\Theta = t_{1,2}t_{1,3}\ldots t_{1,n} \\ t_{2,3}\ldots t_{2,n} \\ t_{n-1,n} \end{gathered}}
setzen, so ist $\Theta$ eine homogene ganze Function vom Grade $\frac{1}{2}n(n-1)$ in Bezug auf die $t$, und sie ist ausserdem als symmetrische Function der $x$ rational durch die Coëfficienten $a$ darstellbar.

Aus \Go{\Here-e-1-70-6}{(6)} folgt aber, wenn $D$, wie im \Go{\Here-e-1-46-3}{\S.\,46, (3)} die Discriminante von $f(x)$ bedeutet,
\Weq{e-1-70-8}{8}{\Delta = D\Theta^2,}
woraus zu schliessen ist, dass $\Theta$ eine Invariante ist, \emph{die den Nenner $a_0$ nicht mehr enthält}. $\Delta$ ist in den Coëfficienten $a$ vom Grade $n(n-1)$, während $D$ nach \Go{\Here-s-1-46}{\S.\,46} vom Grade $2n-2$ ist; daraus folgt, dass $\Theta$ vom Grade $\frac{1}{2}(n-1)(n-2)$ in den Coëfficienten $a$ ist.

\NFolio{1}{218}$\Theta$ ist eine sogenannte zerlegbare Form $\frac{1}{2}n(n-1)^{\text{ten}}$ Grades in den Variablen $t$; denn sie lässt sich nach \Go{\Here-e-1-70-7}{(7)} in lauter lineare Factoren zerlegen, die freilich nicht rational in den $a$ sind.

Wir haben schon im \Go{\Here-s-1-52}{\S.\,52} darauf hingewiesen, dass bei der Tschirnhausen-Transformation auch $x$ rational durch $y$ ausdrückbar ist; und dasselbe gilt also auch für jede rationale Function von $x$.

Betrachten wir irgend eine solche Function $\varphi(x)$, die auch noch die Coëfficienten $a$ und $t$ enthalten kann, aber immer für beide Arten von Variablen ganz und homogen vorausgesetzt sei, so können wir setzen
\Weq{e-1-70-9}{9}{\varphi(x) = C_0 + C_1y + C_2y^2 + \cdots + C_{n-1}y^{n-1},}
worin die $C_0, C_1, \ldots C_{n-1}$ rational in $a$ und in $t$ ausdrückbar sind.

Stellen wir die Gleichung \Go{\Here-e-1-70-9}{(9)} für $x=x_1,x_2\ldots x_n$, $y=y_1,y_2,\ldots y_n$ auf, so erhalten wir für die Bestimmung der $C$ ein System linearer Gleichungen, dessen Determinante
\Weq{e-1-70-10}{10}{\begin{vmatrix} 1, & y_1, & y_1^2 & \ldots & y_1^{n-1} \\ 1, & y_2, & y_2^2 & \ldots & y_2^{n-1} \\ \cdot & \cdot & \cdot & \cdot & \cdot \\ 1, & y_n, & y_n^2 & \ldots & y_n^{n-1} \end{vmatrix},}
also gleich $\Theta\sqrt{D}$ ist. Der Zähler des Ausdruckes für $C_\nu$ geht aus der Determinante \Go{\Here-e-1-70-10}{(10)} hervor, indem man die Elemente der $(\nu+1)^{\text{ten}}$ Colonne durch $\varphi(x_1),\Br  \varphi(x_2)\ldots\Br \varphi(x_n)$ ersetzt, und folglich hat der Zähler, wenn man Alles durch die $x_i$ ausdrückt, den Factor $\sqrt{D}$ (weil er verschwindet, wenn zwei $x_i$ einander gleich werden).

Wir können also setzen
\[\Theta C_\nu = Q_\nu,\]
worin $Q_\nu$ eine ganze rationale Function der $t$ und der $a$ ist, die höchstens noch eine Potenz von $a_0$ im Nenner enthalten kann. Wir bekommen dann
\Weq{}{11}{\Theta\varphi(x) = Q_0 + Q_1y + Q_2y^2 + \cdots + Q_{n-1}y^{n-1}.}

Die Coëfficienten $Q_\nu$ sind aber keine Invarianten und ihre Berechnung ist in den meisten Fällen schwierig.

\NextFolio{1}{219}\WSec{1}{71}{Transformation der cubischen Gleichung.}{Transformation der cubischen Gleichung.}
Der Hermite'sche Satz (\Go{\Here-s-1-69}{\S.\,69}) reicht für die cubische Gleichung aus, die Transformation ohne weitere Rechnung auszuführen.

Wir haben dazu, wenn wir homogene Variable $z_1, z_2$ anwenden, simultane Invarianten der cubischen Form
\Weq{}{1}{f(z_1,z_2) = a_0z_1^3 + a_1z_1^2z_2 + a_2z_1z_2^2 + a_3z_2^3}
und der Linearform
\Weq{}{2}{T = -t_0z_1 + t_1z_2}
zu bilden. Wenn wir aber die lineare Substitution
\Weq{e-1-71-3}{3}{\begin{gathered} z_1 = \alpha z_1' + \beta z_2' \\ z_2 = \gamma z_1' + \delta z_2' \end{gathered}}
auf $T$ anwenden, so ergiebt sich
\[-t_0z_1 + t_1z_2 = -t_0'z_1' + t_1'z_2',\]
wenn
\[\begin{gathered} t_0' = +t_0\alpha - t_1\gamma, \\ t_1' = -t_0\beta + t_1\delta, \end{gathered}\]
oder
\Weq{}{4}{\begin{gathered} rt_1 = \alpha t_1' + \beta t_0' \\ rt_0 = \gamma t_1' + \delta t_0'. \end{gathered}}

Diese Substitution geht aber aus \Go{\Here-e-1-71-3}{(3)} hervor, wenn man $z_1, z_2, z_1', z_2'$ durch $rt_1, rt_0, t_1', t_0'$ ersetzt. Wenn nun $I(a,t_1,t_0)$ eine simultane Invariante von $f$ und $T$ ist, homogen und vom $\nu^{\text{ten}}$ Grade in $t_0, t_1$ und vom Gewicht $\lambda$, also
\[I(a',t_1',t_0') = r^\lambda I(a,t_1,t_0),\]
so folgt durch diese Vertauschung
\[I(a',z_1',z_2') = r^{\lambda-\nu}I(a,z_1,z_2),\]
d.\,h. es ist $I(a,z_1,z_2)$ eine Covariante von $f$.

\emph{Man erhält also alle simultanen Invarianten von $f$ und $T$ aus den Covarianten von $f$, wenn man darin $z_1, z_2$ durch $t_1, t_0$ ersetzt.}

Die Covarianten von $f$ haben wir aber in \Go{\Here-s-1-62}{\S.\,62}, 63 vollständig kennen gelernt.

Danach ist es leicht, die cubische Gleichung zu bilden, die sich aus der Substitution \Go{\Here-e-1-68-12}{\S.\,68, (12)}
\Weq{}{5}{\Folio{1}{220}y = t_1\Bigl(a_0x + \frac{a_1}{3}\Bigr) + t_0\Bigl(a_0x^2 + a_1x + \frac{2a_2}{3}\Bigr)}
für $y$ ergiebt. Schreiben wir die Gleichung in der Form
\[y^3 + P_2y + P_3 = 0,\]
so sind $P_2, P_3$ Covarianten von $f$, und zwar $P_2$ von der zweiten, $P_3$ von der dritten Ordnung, sowohl in $t$ als in $a$.

Da nun $P_2$ und $P_3$ Covarianten der cubischen Form sind, so können sie sich nach \Go{\Here-s-1-62}{\S.\,62} und 63 von den beiden dort definirten Functionen
\[H(t_1,t_0), \qquad Q(t_1,t_0)\]
nur um constante, d.\,h. numerische Factoren unterscheiden. Diese constanten Factoren lassen sich durch irgend eine specielle Annahme bestimmen.

Wir können z.\,B. annehmen
\[t_1 = 1, \quad t_0 = 0, \quad a_0 = 1, \quad a_1 = 0,\]
dann wird $y=x$, also
\[P_2 = a_2, \qquad P_3 = a_3.\]

Andererseits ergiebt sich aber nach den im \Go{\Here-s-1-62}{\S.\,62} gegebenen Formeln \Go{\Here-e-1-62-2}{(2)}, \Go{\Here-e-1-62-3}{(3)}, \Go{\Here-e-1-62-7}{(7)} für diese besondere Annahme
\[H(1,0) = 3a_2, \qquad Q(1,0) = 27a_3,\]
woraus man allgemein schliesst
\[P_2 = \frac{1}{3}H(t_1,t_0), \qquad P_3 = \frac{1}{27}Q(t_1,t_0),\]
so dass wir für $y$ die cubische Gleichung erhalten
\Weq{e-1-71-6}{6}{y^3 + \frac{1}{3}H(t_1,t_0)y + \frac{1}{27}Q(t_1,t_0) = 0.}

Die Discriminante $\Delta$ dieser cubischen Gleichung ist
\[\Delta = -\frac{1}{27}(4H^3 + Q^2),\]
also mit Anwendung der Relation \Go{\Here-e-1-62-12}{\S.\,62, (12)}
\Weq{e-1-71-7}{7}{4H^3 + Q^2 + 27Df^2 = 0}
\Weq{}{8}{\Tight \Delta = Df(t_1,t_0)^2,}
wenn $D$ die Discriminante der gegebenen cubischen Gleichung ist, in Uebereinstimmung mit den allgemeinen Resultaten \Go{\Here-s-1-70}{des vorigen Paragraphen}.

Wollen wir hierauf die Auflösung der cubischen Gleichung gründen, so müssen wir zunächst nach den Vorschriften des vorigen Paragraphen $x$ rational durch $y$ darstellen. Wir setzen
\Weq{e-1-71-9}{9}{a_0f(t_1,t_0)x = Q_0 + Q_1y + Q_2y^2.}

\NFolio{1}{221}Die Berechnung der Coëfficienten $Q$ ist leicht auszuführen, wenn man diese Gleichung für $x_1$, $x_2$, $x_3$ und entsprechend $y_1$, $y_2$, $y_3$ aufstellt.

Wir wollen über den Gang der Rechnung, die nur die Darstellung symmetrischer Functionen der Wurzeln einer cubischen Gleichung durch die Coëfficienten nach den Vorschriften des vierten Abschnittes (\Go{\Here-s-1-42}{\S.\,42}, 45) erfordert, einige Andeutungen machen. Nimmt man zunächst die Summe der drei Gleichungen \Go{\Here-e-1-71-9}{(9)}, so erhält man nach \Go{\Here-e-1-71-6}{(6)}
\[3 Q_0 = \frac{2}{3} H(t_1, t_0) Q_2 - a_1 f(t_1, t_0),\]
so dass also nur noch $Q_1$ und $Q_2$ berechnet zu werden brauchen; diese findet man, wenn man die für $x = x_1$ gebildete Gleichung \Go{\Here-e-1-71-9}{(9)} mit
\[y_2 - y_3 = a_0 (x_2 - x_3) (t_1 - t_0 x_1)\]
und mit
\[y_2^2 - y_3^2 = -a_0 (x_2 - x_3) y_1 (t_1 - t_0 x_1)\]
multiplicirt und die drei durch cyklische Vertauschung der Indices 1, 2, 3 gebildeten analogen Gleichungen addirt.

Man hat dann nur Gebrauch zu machen von den beiden Formeln
\[a_0^2 \sum x_1^2 (x_2 - x_3) = -\sqrt{D}\]
\[\Tight a_0^3 \sum x_1^3 (x_2 - x_3) = a_1 \sqrt{D},\]
und findet so
\[Q_0 = \frac{-a_1}{3} f(t_1, t_0) - \frac{2}{3} t_0 H(t_1, t_0)
\Sic{1x55}\]
\[\Tight Q_1 = a_0 t_1^2 + \frac{2}{3} a_1 t_0 t_1 + \frac{1}{3} a_2 t_0^2\]
\[\Tight Q_2 = -t_0.\]

Setzen wir zur Vereinfachung $t_1 = t$, $t_0 = 1$, gehen also zu den inhomogenen Ausdrücken über, so ergiebt sich
\Weq{e-1-71-10}{10}{(3 a_0 x + a_1) f(t) = -\frac{2}{3} H(t) + y f'(t) - 3 y^2,}
während die Gleichung für $y$ lautet
\Weq{e-1-71-11}{11}{y^3 + \frac{1}{3} H(t) y + \frac{1}{27} Q(t) = 0,}
wenn wir $H(t)$, $Q(t)$ für $H(t, 1)$, $Q(t, 1)$ setzen.

Um nun die cubische Gleichung zu lösen, bestimmen wir $t$ aus der quadratischen Gleichung
\[H(t) = 0.\]

\NFolio{1}{222}Wir wollen für den Augenblick zur Abkürzung
\Weq{}{12}{\varrho = \sqrt{-3 D}}
setzen; dann folgt aus \Go{\Here-e-1-71-7}{(7)}
\Weq{e-1-71-13}{13}{Q = 3 \varrho f(t),}
und aus \Go{\Here-e-1-71-11}{(11)}
\Weq{e-1-71-14}{14}{y = -\frac{1}{3} \sqrt[3]{3 \varrho f(t)},}
und der Ausdruck \Go{\Here-e-1-71-10}{(10)} ergiebt
\Weq{e-1-71-15}{15}{(3 a_0 x + a_1) f(t) = y f'(t) - 3 y^2.}

Um die Uebereinstimmung dieses Resultats mit der Cardanischen Formel herzuleiten, gehen wir auf den \Go{\Here-s-1-62}{\S.\,62} zurück und setzen in den dortigen Formeln $x = t$, $y = 1$.

Wegen \Go{\Here-e-1-71-13}{(13)} wird, nach \Go{\Here-e-1-62-11}{\S.\,62, (11)}, \Go{\Here-e-1-62-13}{(13)}
\[\eta = 0, \quad \xi = -h \varrho,\]
und nach \Go{\Here-e-1-62-10}{\S.\,62, (10)}
\[f(t) = \xi^3, \quad f'(t) = 3 \xi^2 \xi',\]
worin $\xi' = h A_0$ nach \Go{\Here-e-1-62-13}{\S.\,62, (13)} die Ableitung von $\xi$ nach $t$ ist,
\[f(t) = -h^3 \varrho^3, \quad f'(t) = 3 h^3 A_0 \varrho^2.\]
Danach folgt aus \Go{\Here-e-1-71-14}{(14)}
\[y = \frac{h \varrho \sqrt[3]{3 \varrho}}{3}\]
und aus \Go{\Here-e-1-71-15}{(15)}
\[3 a_0 x + a_1 = -h A_0 \sqrt[3]{3 \varrho} - \frac{1}{h \sqrt[3]{3 \varrho}},
\Sic{1x57}\]
oder nach \Go{\Here-e-1-62-14}{\S.\,62, (14)}, \Go{\Here-e-1-62-15}{(15)}
\Weq{e-1-71-16}{16}{3 a_0 x + a_1 = A_0 (k - h) \sqrt[3]{3 \varrho},}
worin nach \Go{\Here-e-1-62-15}{\S.\,62, (15)}
\[h A_0 \sqrt[3]{3 \varrho} = \sqrt[3]{\frac{-q_0 + 3 \varrho a_0}{2}}
\Sic{1x56}\]
\[\Tight k A_0 \sqrt[3]{3 \varrho} = \sqrt[3]{\frac{+q_0 + 3 \varrho a_0}{2}}.\]

Nehmen wir $a_0 = 1$, $a_1 = 0$ an, so erhalten wir aus \Go{\Here-e-1-71-16}{(16)} die Cardanische Formel (\Go{\Here-s-1-35}{\S.\,35})
\Weq{}{17}{x = \sqrt[3]{\frac{-a_3}{2} + \sqrt{\frac{a_2^3}{27} + \frac{a_3^2}{4}}} + \sqrt[3]{\frac{-a_3}{2} - \sqrt{\frac{a_2^3}{27} + \frac{a_3^2}{4}}}.}

\NextFolio{1}{223}\WSec{1}{72}{Allgemeine Ausführung der Transformation.}{Allgemeine Ausführung der Transformation.}
In der allgemeinen Durchführung der Tschirnhausen-Transformation in der Hermite'schen Form können wir noch einen bedeutenden Schritt weiter gehen.

Wir betrachten zunächst die allgemeine Substitution \Go{\Here-e-1-68-5}{\S.\,68, (5)}
\Weq{e-1-72-1}{1}{y = t_{n-1} f_0 + t_{n-2} f_1 + t_{n-3} f_2 + \cdots + t_0 f_{n-1},}
aus der wir die speciellere Form \Go{\Here-e-1-68-12}{\S.\,68 (12)} erhalten, wenn wir die Variablen $t$ an die eine lineare Bedingung
\Weq{}{2}{S(y) = n a_0 t_{n-1} + (n-1) a_1 t_{n-2} + \cdots + a_{n-1} t_0 = 0}
binden, was aber fürs Erste noch nicht geschehen soll.

Durch die Functionen $f_0, f_1, f_2 \ldots f_{n-1}$ lassen sich nach \Go{\Here-e-1-68-4}{\S.\,68, (4)} alle Potenzen von $x$ und also auch alle rationalen Functionen von $x$ \emph{linear} und homogen darstellen.

Wenn wir diese Darstellung für die verschiedenen Potenzen von $y$ finden können, so lässt sich durch Elimination der $f_i$ die Gleichung $n^{\text{ten}}$ Grades für $y$ bilden.

Denselben Zweck erreichen wir aber noch einfacher, wenn wir die $n$ Producte $y f_s$ linear durch die $f$ darstellen. Denn wenn wir die Gleichungen haben
\Weq{e-1-72-3}{3}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + E_{2,s} f_2 + \cdots + E_{n-1,s} f_{n-1}}
\[\Tight s = 0, 1, 2 \ldots n-1,\]
so erhalten wir durch Elimination von $f_0, f_1 \ldots f_{n-1}$ aus dem System \Go{\Here-e-1-72-3}{(3)}
\Weq{e-1-72-4}{4}{E =
\begin{vmatrix}
E_{0,0} - y, & E_{1,0}, & E_{2,0} & \cdots & E_{n-1,0} \\
E_{0,1}, & E_{1,1} - y, & E_{2,1} & \cdots & E_{n-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
E_{0,n-1}, & E_{1,n-1}, & E_{2,n-1} & \cdots & E_{n-1,n-1} - y
\end{vmatrix}
= 0,}
also eine Gleichung $n^{\text{ten}}$ Grades für $y$, die die gesuchte transformirte Gleichung ist. Alles ist daher zurückgeführt auf die Bestimmung der Coëfficienten $E_{r,s}$, die, wie aus \Go{\Here-e-1-72-1}{(1)} hervorgeht, jedenfalls lineare Functionen der Variablen $t$ sind. Insbesondere ist
\Weq{}{5}{E_{0,0} = a_0 t_{n-1}, \quad E_{1,0} = a_0 t_{n-2}, \quad \ldots \quad E_{n-1,0} = a_0 t_0.}

Um die übrigen $E$ zu berechnen, bemerken wir, dass nach der Definition \Go{\Here-e-1-68-4}{\S.\,68, (4)} zwischen den Functionen $f$ die folgenden Relationen bestehen:
\Weq{e-1-72-6}{6}{\Folio{1}{224}\begin{aligned}
x f_0 &= f_1 - a_1 \\
x f_1 &= f_2 - a_2 \\
&\cdots\cdots\cdots\cdots \\
x f_{n-2} &= f_{n-1} - a_{n-1} \\
x f_{n-1} &= -a_n;
\end{aligned}}
von denen die letzte eine Folge der Gleichung $f(x) = 0$ ist.

Wenn wir nun die Reihe der Variablen $t_0, t_1 \ldots t_{n-1}$ fortsetzen, indem wir die neuen Variablen $t_n, t_{n+1}, t_{n+2} \ldots$ durch folgende Gleichungen definiren
\Weq{e-1-72-7}{7}{\begin{aligned}
a_0 t_n &+ a_1 t_{n-1} + a_2 t_{n-2} + \cdots + a_n t_0 = 0, \\
a_0 t_{n+1} &+ a_1 t_n + a_2 t_{n-1} + \cdots + a_n t_1 = 0, \\
a_0 t_{n+2} &+ a_1 t_{n+1} + a_2 t_n + \cdots + a_n t_2 = 0, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}}
so erhalten wir, wenn wir die Gleichungen \Go{\Here-e-1-72-6}{(6)} der Reihe nach mit $t_{n-1}, t_{n-2} \ldots t_0$ multipliciren und addiren,
\[x y = t_n f_0 + t_{n-1} f_1 + \cdots + t_1 f_{n-1},\]
und wenn wir nun \Go{\Here-e-1-72-6}{(6)} ebenso mit $t_n, t_{n-1} \ldots t_1$ multipliciren
\[x^2 y = t_{n+1} f_0 + t_n f_1 + \cdots + t_2 f_{n-1}.\]

So ergiebt sich das folgende System
\Weq{}{8}{\begin{aligned}
y &= t_{n-1} f_0 + t_{n-2} f_1 + \cdots + t_0 f_{n-1} \\
x y &= t_n f_0 + t_{n-1} f_1 + \cdots + t_1 f_{n-1} \\
x^2 y &= t_{n+1} f_0 + t_n f_1 + \cdots + t_2 f_{n-1} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x^s y &= t_{n+s-1} f_0 + t_{n+s-2} f_1 + \cdots + t_s f_{n-1},
\end{aligned}}
und wenn wir diese Gleichungen wieder mit $a_s, a_{s-1} \ldots a_0$ multipliciren und addiren, so folgt der gesuchte Ausdruck
\[y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1},\]
worin nach \Go{\Here-e-1-72-7}{(7)}
\Weq{e-1-72-9}{9}{\begin{aligned}
E_{0,s} &= a_0 t_{n+s-1} + a_1 t_{n+s-2} + \cdots + a_s t_{n-1} \\
&= -a_{s+1} t_{n-2} \cdots - a_n t_{s-1} \\
E_{1,s} &= a_0 t_{n+s-2} + a_1 t_{n+s-3} + \cdots + a_s t_{n-2} \\
&= -a_{s+1} t_{n-3} \cdots - a_n t_{s-2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
E_{s-1,s} &= a_0 t_n + a_1 t_{n-1} + \cdots + a_s t_{n-s} \\
&= -a_{s+1} t_{n-s-1} \cdots - a_n t_0 \\
E_{s,s} &= a_0 t_{n-1} + a_1 t_{n-2} + \cdots + a_s t_{n-s-1} \\
E_{s+1,s} &= a_0 t_{n-2} + a_1 t_{n-3} + \cdots + a_s t_{n-s-2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
E_{n-1,s} &= a_0 t_s + a_1 t_{s-1} + \cdots + a_s t_0.
\end{aligned}}

\NFolio{1}{225}Hierzu ist noch zu bemerken, dass die überzählig eingeführten
Variabeln $t_n, t_{n+1} \ldots$ in der zweiten Form von $E_{0,s}, E_{1,s} \ldots E_{s-1,s}$
bereits wieder eliminirt sind, und dass die Variable $t_{n-1}$ nur
in $E_{s,s}$ vorkommt.

\WSec{1}{73}{Die Bezoutiante.}{Die Bezoutiante.}
Die Gleichung \Go{\Here-e-1-72-4}{(4) des vorigen Paragraphen} wird, entwickelt,
die Gestalt haben
\[y^n + P_1 y^{n-1} + P_2 y^{n-2} + \cdots + P_n = 0,\]
oder wenn wir $t_{n-1}$ so bestimmen, dass $S(y) = 0$ wird,
\Weq{}{1}{y^n + P_2 y^{n-2} + \cdots + P_n = 0;}
darin ist dann
\[- 2 P_2 = S(y^2)\]
eine Function zweiten Grades in Bezug auf die $t$ und in Bezug
auf die $a$. Diese Function ist für viele Anwendungen besonders
wichtig und hat von Sylvester den Namen Bezoutiante
der Function $f(x)$ erhalten, zu Ehren des französischen Mathematikers
Bezout, der schon im vorigen Jahrhundert die ersten
richtigen Ausführungen über Elimination gegeben hat.

Nach den Formeln des letzten Paragraphen lässt sich diese
Function verhältnissmässig einfach berechnen. Wir führen zunächst
neben den Variablen $t_{n-1}, t_{n-2} \ldots t_0$ noch ein zweites
System davon unabhängiger Variabeln $\tau_{n-1},\Br  \tau_{n-2} \ldots \tau_0$ ein und
setzen
\Weq{}{2}{\begin{aligned}
y &= t_{n-1} f_0 + t_{n-2} f_1 + \cdots + t_0 f_{n-1} \\
z &= \tau_{n-1} f_0 + \tau_{n-2} f_1 + \cdots + \tau_0 f_{n-1}.
\end{aligned}}

Statt nun $S(y^2)$ zu bilden, berechnen wir zunächst $S(yz)$,
woraus dann $S(y^2)$ hervorgeht, wenn man die $\tau$ gleich den $t$
setzt.

Wenn man die Formel \Go{\Here-e-1-72-3}{(3) des vorigen Paragraphen}
\Weq{e-1-73-3}{3}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1}}
mit $\tau_{n-s-1}$ multiplicirt und dann in Bezug auf $s$ von $0$ bis $n-1$
summirt, so findet man
\Weq{e-1-73-4}{4}{\begin{aligned}
y z = {} & f_0 \sum\limits_{0,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + f_1 \sum\limits_{0,\,n-1}^{s} E_{1,s} \tau_{n-s-1} + \cdots + f_{n-1} \sum\limits_{0,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1}.
\end{aligned}}

\NFolio{1}{226}Nun ist nach \Go{\Here-e-1-68-6}{\S.\,68, (6)}
\[S f_0 = n a_0, \quad S f_1 = (n-1) a_1, \ldots S f_{n-1} = a_{n-1},\]
so dass man erhält
\[\begin{aligned}
S(y z) = {} & n a_0 \sum\limits_{0,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + (n-1) a_1 \sum\limits_{0,\,n-1}^{s} E_{1,s} \tau_{n-s-1} \\
& \cdots\cdots\cdots\cdots \\
& + a_{n-1} \sum\limits_{0,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1}.
\end{aligned}\]

Hierin ist nun der Coëfficient von $\tau_{n-1}$
\[n a_0 E_{0,0} + (n-1) a_1 E_{1,0} + \cdots + a_{n-1} E_{n-1,0},\]
also nach \Go{\Here-e-1-73-3}{(3)}
\[= a_0 S(y).\]

Da nun $S(z)$ mit dem Gliede $n a_0 \tau_{n-1}$ anfängt, so wird in
der Differenz
\Weq{}{5}{S(y z) - \frac{1}{n} S(y) S(z)}
kein Glied vorkommen, das mit $\tau_{n-1}$ multiplicirt ist. Da dieser
Ausdruck aber ausserdem in Bezug auf $t$ und $\tau$ symmetrisch ist,
so enthält er auch nicht $t_{n-1}$, und wir können bei seiner Bildung
einfach $t_{n-1}$ und $\tau_{n-1} = 0$ annehmen.

Wir setzen nun
\[S(y) = n a_0 t_{n-1} + \varphi(t),\]
worin
\Weq{}{6}{\varphi(t) = (n-1) a_1 t_{n-2} + (n-2) a_2 t_{n-3} + \cdots + a_{n-1} t_0.}

Dann wird
\Weq{e-1-73-7}{7}{\begin{aligned}
S(y z) - \frac{1}{n} S(y) S(z) = {} & n a_0 \sum\limits_{1,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + (n-1) a_1 \sum\limits_{1,\,n-1}^{s} E_{1,s} \tau_{n-s-1} \\
& \cdots\cdots\cdots\cdots \\
& + a_{n-1} \sum\limits_{1,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1} - \frac{1}{n} \varphi(t) \varphi(\tau),
\end{aligned}}
wobei jedoch zu bemerken ist, dass $t_{n-1} = 0$ anzunehmen, also
\[E_{s,s} = a_1 t_{n-2} + \cdots + a_s t_{n-s-1}\]
zu setzen ist, während die übrigen $E$ durch die Formeln \Go{\Here-e-1-72-9}{(9) des
vorigen Paragraphen} bestimmt sind.

\NFolio{1}{227}Der Ausdruck auf der rechten Seite von \Go{\Here-e-1-73-7}{(7)} ist eine \emph{bilineare}
Function der $t$ und $\tau$; er möge entwickelt die Form
haben
\[\sum\limits_{0,\,n-2}^{h} \sum\limits_{0,\,n-2}^{k} B_{h,k} t_h \tau_k,\]
mit der Bedingung $B_{i,k} = B_{k,i}$. Die \Example{12}\emph{Bezoutiante} ergiebt
sich dann, wenn man $\tau = t$ setzt, also
\Weq{}{8}{B = \sum\limits_{0,\,n-2}^{h,k} B_{h,k} t_h t_k,}
worin die Coëfficienten $B_{i,k}$ quadratische Functionen der $a$ sind;
und aus \Go{\Here-e-1-73-7}{(7)} folgt
\Weq{e-1-73-9}{9}{S(y z) - \frac{1}{n} S(y) S(z) = \sum\limits_{0,\,n-2}^{h,k} B_{h,k} t_h \tau_k,}
\Weq{e-1-73-10}{10}{\Tight S(y^2) = \frac{1}{n} [S(y)]^2 + B.}

Nach der Formel \Go{\Here-e-1-68-8}{(8), \S.\,68} ist
\[\begin{aligned}
y - \frac{1}{n} S(y) &= t_{n-2} F_0 + t_{n-3} F_1 + \cdots + t_0 F_{n-2} \\
z - \frac{1}{n} S(z) &= \tau_{n-2} F_0 + \tau_{n-3} F_1 + \cdots + \tau_0 F_{n-2},
\end{aligned}\]
und wenn wir beides multipliciren,
\[y z - \frac{1}{n} [y S(z) + z S(y)] + \frac{1}{n^2} S(y) S(z)
= \sum\limits_{0,\,n-2}^{h,k} \tau_h t_k F_{n-h-2} F_{n-k-2}.\]

Summiren wir diese Formel über alle Wurzeln $x$, d.\,h. nehmen
wir die mit $S$ bezeichnete Summe, so folgt
\[S(y z) - \frac{1}{n} S(y) S(z) = \sum\limits^{h,k} \tau_h t_k S(F_{n-h-2} F_{n-k-2}),\]
und die Vergleichung mit \Go{\Here-e-1-73-9}{(9)} lehrt
\Weq{e-1-73-11}{11}{B_{h,k} = S(F_{n-h-2} F_{n-k-2})}

Wir bezeichnen mit $\Delta$ die Determinante der Function $B$,
setzen also
\[\Delta = \sum \pm B_{0,0} B_{1,1} \ldots B_{n-2,\,n-2}.\]

Nach dem Multiplicationssatz der Determinanten und mit
Rücksicht auf die Formeln
\[S F_0 = 0, \quad S F_1 = 0, \ldots S F_{n-2} = 0\]
\NFolio{1}{228}ist aber, wenn wir
\[\Phi =
\begin{vmatrix}
1, & F_0(x_1), & F_1(x_1) & \ldots & F_{n-2}(x_1) \\
1, & F_0(x_2), & F_1(x_2) & \ldots & F_{n-2}(x_2) \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots} \\
1, & F_0(x_n), & F_1(x_n) & \ldots & F_{n-2}(x_n)
\end{vmatrix}\]
setzen, nach \Go{\Here-e-1-73-11}{(11)}
\Weq{e-1-73-12}{12}{\Phi^2 = n \Delta.}

Beachtet man nun die Ausdrücke \Go{\Here-e-1-68-9}{(9) in \S.\,68} für die Functionen
$F_0, F_1 \ldots F_{n-2}$, so ergiebt sich leicht nach dem Satze,
dass man in einer Determinante eine mit einem beliebigen Factor
multiplicirte Colonne zu einer anderen Colonne addiren kann
(\Go{\Here-s-1-22}{\S.\,22}, VII), für $\Phi$ der Ausdruck
\[a_0^{n-1}
\begin{vmatrix}
1, & x_1, & x_1^2 & \ldots & x_1^{n-1} \\
1, & x_2, & x_2^2 & \ldots & x_2^{n-1} \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots} \\
1, & x_n, & x_n^2 & \ldots & x_n^{n-1}
\end{vmatrix},\]
dessen Quadrat nach \Go{\Here-s-1-46}{\S.\,46} die Discriminante von $f(x)$ ist. Hiernach
haben wir also nach \Go{\Here-e-1-73-12}{(12)} den wichtigen Satz:

\emph{Die Determinante der Bezoutiante von $f(x)$ ist der
$n^{\text{te}}$ Theil der Discriminante von $f(x)$.}

Die Berechnung der Bezoutiante hat nach unseren Formeln
gar keine Schwierigkeit mehr und gestaltet sich ziemlich einfach.

Für $n = 3$ erhält man das schon aus den Formeln des
\Go{\Here-s-1-71}{\S.\,71} zu schliessende Resultat
\Weq{e-1-73-13}{13}{B = - \frac{2}{3} H(t_1, t_0).}

Für die Berechnung der Bezoutiante der biquadratischen
Form wollen wir zur Veranschaulichung des Vorhergehenden
das Formelsystem vollständig aufführen, indem wir die Durchführung
der wenig längeren Rechnung für die Form fünften
Grades dem Leser überlassen.

Es ist für die Form vierten Grades nach \Go{\Here-e-1-73-7}{(7)} und \Go{\Here-e-1-72-9}{\S.\,72, (9)}
\[f(x) = a_0 x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4\]
\[\Tight 
\begin{array}{rcl|r}
E_{0,1} &=& -a_2 t_2 - a_3 t_1 - a_4 t_0 & 4 a_0 \tau_2 \\
E_{1,1} &=& a_1 t_2 & 3 a_1 \tau_2 \\
E_{2,1} &=& a_0 t_2 + a_1 t_1 & 2 a_2 \tau_2 \\
E_{3,1} &=& a_0 t_1 + a_1 t_0 & a_3 \tau_2 \\
\hline
\end{array}\]
\[\Folio{1}{229}\begin{array}{rcl|r}
E_{0,2} &=& - a_3\,t_2 - a_4\,t_1 & 4\,a_0\,\tau_1 \\
E_{1,2} &=& - a_3\,t_1 - a_4\,t_0 & 3\,a_1\,\tau_1 \\
E_{2,2} &=& a_1\,t_2 + a_2\,t_1 & 2\,a_2\,\tau_1 \\
E_{3,2} &=& a_0\,t_2 + a_1\,t_1 + a_2\,t_0 & a_3\,\tau_1 \\
\hline
E_{0,3} &=& - a_4\,t_2 & 4\,a_0\,\tau_0 \\
E_{1,3} &=& - a_4\,t_1 & 3\,a_1\,\tau_0 \\
E_{2,3} &=& - a_4\,t_0 & 2\,a_2\,\tau_0 \\
E_{3,3} &=& a_1\,t_2 + a_2\,t_1 + a_3\,t_0 & a_3\,\tau_0.
\end{array}\]

Man hat diese Ausdrücke mit den rechts daneben gesetzten
Factoren zu multipliciren und zu addiren, dann noch
\[\begin{array}{r}
-\dfrac{1}{4}\,\varphi(t)\,\varphi(\tau) \\[1ex]
= -\dfrac{1}{4}\cdot (3\,a_1\,t_2 + 2\,a_2\,t_1 + a_3\,t_0)\,(3\,a_1\,\tau_2 + 2\,a_2\,\tau_1 + a_3\,\tau_0)
\end{array}\]
hinzuzufügen und die Coëfficienten von $\tau_h t_k$ aufzusuchen. So
ergiebt sich
\Weq{e-1-73-14}{14}{\begin{array}{rl@{\qquad}rl}
B_{2,2} &= -\dfrac{1}{4}(8\,a_0\,a_2 - 3\,a_1^2), & B_{0,1} &= -\dfrac{1}{2}\;(6\,a_1\,a_4 - a_2\,a_3) \\[1.5ex]
B_{1,1} &= -4\,a_0\,a_4 - 2\,a_1\,a_3 + a_2^2, & B_{1,2} &= -\dfrac{1}{2}\;(6\,a_0\,a_3 - a_1\,a_2) \\[1.5ex]
B_{0,0} &= -\dfrac{1}{4}(8\,a_2\,a_4 - 3\,a_3^2), & B_{0,2} &= -\dfrac{1}{4}(16\,a_0\,a_4 - a_1\,a_3).
\end{array}}

Auf dieselbe Weise kann man bei einer Form fünften Grades
verfahren, und findet für die Coëfficienten der Bezoutiante folgende Ausdrücke
\[\begin{array}{rcl@{\qquad}rcl}
5\,B_{0,0} &=& 4\,a_4^2 - 10\,a_3\,a_5 \\
5\,B_{1,1} &=& 6\,a_3^2 - 10\,a_2\,a_4 - 20\,a_1\,a_5 \\
5\,B_{2,2} &=& 6\,a_2^2 - 10\,a_1\,a_3 - 20\,a_0\,a_4 \\
5\,B_{3,3} &=& 4\,a_1^2 - 10\,a_0\,a_2 \\
\end{array}\]
\[\Tight \begin{array}{rcl}
5\,B_{0,1} &=& 3\,a_3\,a_4 - 15\,a_2\,a_5 \\
5\,B_{0,2} &=& 2\,a_2\,a_4 - 20\,a_1\,a_5 \\
5\,B_{0,3} &=& a_1\,a_4 - 25\,a_0\,a_5 \\
5\,B_{1,2} &=& 4\,a_2\,a_3 - 15\,a_1\,a_4 - 25\,a_0\,a_5 \\
5\,B_{1,3} &=& 2\,a_1\,a_3 - 20\,a_0\,a_4 \\
5\,B_{2,3} &=& 3\,a_1\,a_2 - 15\,a_0\,a_3.
\end{array}\]

\NextFolio{1}{230}\WSec{1}{74}{Transformation der Gleichung fünften Grades.}{Transformation der Gleichung fünften Grades.}
Diese Entwickelungen sollen nun angewandt werden, um
die Transformation der Gleichung fünften Grades, wie wir sie
im \Go{\Here-s-1-54}{\S.\,54} skizzirt haben, durchzuführen.

Es lässt sich auf unendlich viele Arten ein Werthsystem
$t_0, t_1, t_2, t_3$ so bestimmen, dass die Bezoutiante $B$ verschwindet;
im Allgemeinen ist dazu die Auflösung einer quadratischen
Gleichung erforderlich. Wir können z.\,B.
\[t_2 = 0, \quad t_3 = 0\]
setzen und das Verhältniss $t_0 : t_1$ aus der quadratischen Gleichung
\[B_{0,0}\,t_0^2 + 2\,B_{0,1}\,t_0\,t_1 + B_{1,1}\,t_1^2 = 0\,.\]
bestimmen. Diese Werthe von $t$ enthalten dann die Quadratwurzel
\[\sqrt{B_{0,1}^2 - B_{0,0}\,B_{1,1}}\,.\]
Statt dessen kann man aber auch andere Bestimmungen treffen
und bekommt andere und andere Quadratwurzeln. In der Auswahl
dieser Quadratwurzel liegt etwas Willkürliches und Unbestimmtes.

Wir greifen unter diesen verschiedenen Bestimmungsweisen
eine heraus und transformiren damit die gegebene Gleichung
fünften Grades in eine \emph{Hauptgleichung}, d.\,h. in eine solche,
in der die dritte und vierte Potenz der Unbekannten nicht vorkommt, oder wir nehmen an, nach F. Klein's Vorgang, die zu
transformirende Gleichung sei \emph{von Haus aus eine Hauptgleichung}
\Weq{e-1-74-1}{1}{f(x) = a_0\,x^5 + a_3\,x^2 + a_4\,x + a_5 = 0\,.}

Wir wollen aber noch ausdrücklich hervorheben, dass nach
\Go{\Here-e-1-70-8}{\S.\,70, (8)} durch diese vorläufige Tschirnhausen-Transformation
die Discriminante der gegebenen Gleichung nur um einen Factor
$\Theta^2$ geändert wird, worin $\Theta$ \emph{rational} von den angewandten $t$,
also auch von der zu ihrer Bestimmung benutzten Quadratwurzel
abhängt.

Unter der Voraussetzung \Go{\Here-e-1-74-1}{(1)} werden nun die Coëfficienten
der Bezoutiante nach den Formeln \Go{\Here-s-1-73}{des vorigen Paragraphen}
folgende:
\Weq{e-1-74-2}{2}{\Folio{1}{231}\begin{array}{rcl@{\qquad}rcl}
5\,B_{0,0} &=& 4\,a_4^2 - 10\,a_3\,a_5, & 5\,B_{0,1} &=& 3\,a_3\,a_4 \\[1ex]
5\,B_{1,1} &=& 6\,a_3^2, & 5\,B_{0,2} &=& 0 \\[1ex]
5\,B_{2,2} &=& -20\,a_0\,a_4, & 5\,B_{0,3} &=& -25\,a_0\,a_5 \\[1ex]
5\,B_{3,3} &=& 0 & 5\,B_{1,2} &=& -25\,a_0\,a_5 \\[1ex]
5\,B_{1,3} &=& -20\,a_0\,a_4, & 5\,B_{2,3} &=& -15\,a_0\,a_3.
\end{array}}

Wenn man hieraus die Determinante berechnet, so erhält
man ohne Schwierigkeit nach \Go{\Here-e-1-73-12}{\S.\,73, (12)} für die Discriminante
der \emph{Hauptgleichung fünften Grades}
\Weq{e-1-74-3}{3}{D = a_0^2\bigl(5^5\,a_0^2\,a_5^4 + 2^8\,a_0\,a_4^5 + 2250\,a_0\,a_3^2\,a_4\,a_5^2 - 1600\,a_0\,a_3\,a_4^3\,a_5 + 108\,a_3^5\,a_5 - 27\,a_3^4\,a_4^2\bigr)\,.}

Da nun hier $B_{3,3} = 0$ ist, so haben wir ein Werthsystem
der $t$, wofür die Bezoutiante verschwindet, nämlich
\[t_0 = 0, \quad t_1 = 0, \quad t_2 = 0\,.\]

Wir nehmen nun unsere Tschirnhausen-Substitution in folgender Form [\Go{\Here-e-1-68-12}{\S.\,68, (12)}]
\Weq{e-1-74-4}{4}{y = t_3\,F_0 + t_2\,(\alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3)}
und wollen über die $\alpha_0, \alpha_1, \alpha_2$ so verfügen, dass die Gleichung
fünften Grades für $y$ \emph{unabhängig von} $t_3, t_2$ zu einer Hauptgleichung wird, dass also $S(y^2)$ identisch für alle $t_2, t_3$ verschwindet.

Da $S(F_0^2) = B_{3,3}$ hier verschwindet, so geschieht dieser
Forderung nach \Go{\Here-e-1-73-11}{\S.\,73, (11)} genüge, wenn wir $\alpha_0, \alpha_1, \alpha_2$ so bestimmen, dass
\Weq{e-1-74-5}{5}{\alpha_0^2\,B_{0,0} + \alpha_1^2\,B_{1,1} + \alpha_2^2\,B_{2,2} + 2\,\alpha_0\,\alpha_1\,B_{0,1} + 2\,\alpha_0\,\alpha_2\,B_{0,2} + 2\,\alpha_1\,\alpha_2\,B_{1,2} = 0\,,}
\Weq{e-1-74-6}{6}{\Tight \alpha_0\,B_{0,3} + \alpha_1\,B_{1,3} + \alpha_2\,B_{2,3} = 0\,.}

Diese Gleichungen führen durch Elimination von einer der
drei Grössen $\alpha$ auf eine quadratische Gleichung für das Verhältniss der beiden anderen. An sich ist es nicht nothwendig,
irgend einen besonderen Fall auszuschliessen, auch nicht den,
dass $B_{0,3}, B_{1,3}, B_{2,3}$ alle drei verschwinden; man hätte dann nur
für die $\alpha$ irgend eine Lösung der Gleichung \Go{\Here-e-1-74-5}{(5)} zu nehmen.

Um aber nicht weitläufig zu sein, wollen wir annehmen,
dass $B_{0,3}$ von Null verschieden sei, weil die hierdurch ausgeschlossenen Fälle, in denen eine Wurzel der gegebenen Gleichung Null oder unendlich wird, hier eigentlich kein Interesse
bieten, weil sie auf eine Gleichung niedrigeren Grades zurückkommen. Die Behandlung bleibt übrigens ganz dieselbe, wenn
\NFolio{1}{232}wir annehmen, dass eine andere von den drei Grössen $B_{0,3}, B_{1,3}, B_{2,3}$
von Null verschieden ist.

Um nun die Gleichungen \Go{\Here-e-1-74-5}{(5)}, \Go{\Here-e-1-74-6}{(6)} in symmetrischer Weise zu
behandeln und namentlich zu erkennen, welche Quadratwurzel
zu ihrer Lösung erfordert wird, verfahren wir so. Wir setzen
zur Abkürzung
\Weq{}{7}{
\begin{array}{rcl}
B_0 &=& \alpha_0\,B_{0,0} + \alpha_1\,B_{0,1} + \alpha_2\,B_{0,2} \\
B_1 &=& \alpha_0\,B_{1,0} + \alpha_1\,B_{1,1} + \alpha_2\,B_{1,2} \\
B_2 &=& \alpha_0\,B_{2,0} + \alpha_1\,B_{2,1} + \alpha_2\,B_{2,2}\,.
\end{array}}
Dann können wir die Gleichungen \Go{\Here-e-1-74-5}{(5)} und \Go{\Here-e-1-74-6}{(6)} so darstellen:
\Weq{}{8}{\begin{array}{rcccccl}
\alpha_0\,B_0 & + & \alpha_1\,B_1 & + & \alpha_2\,B_2 & = & 0 \\
\alpha_0\,B_{0,3} & + & \alpha_1\,B_{1,3} & + & \alpha_2\,B_{2,3} & = & 0\,.
\end{array}}

Wir multipliciren die zweite mit einem unbestimmten Factor
$\alpha_3$ und addiren sie zur ersten, wodurch wir erhalten
\Weq{}{9}{\alpha_0\,(B_0 + \alpha_3\,B_{0,3}) + \alpha_1\,(B_1 + \alpha_3\,B_{1,3}) + \alpha_2\,(B_2 + \alpha_3\,B_{2,3}) = 0\,,}
eine Gleichung, die erfüllt ist, wenn wir setzen
\Weq{}{10}{\begin{array}{rcl}
B_0 + \alpha_3\,B_{0,3} &=& 0 \\
B_1 + \alpha_3\,B_{1,3} &=& \sigma\,\alpha_2 \\
B_2 + \alpha_3\,B_{2,3} &=& -\,\sigma\,\alpha_1\,.
\end{array}}
Aus diesen drei Gleichungen, in Verbindung mit der Gleichung
\Go{\Here-e-1-74-6}{(6)} haben wir die Unbekannten $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \sigma$ zu bestimmen.
Wir setzen die Gleichungen zunächst ausführlich hierher
\Weq{}{11}{\begin{array}{rcrcrcrcl}
\alpha_0\,B_{0,0} & + & \alpha_1\,B_{0,1} & + & \alpha_2\,B_{0,2} & + & \alpha_3\,B_{0,3} & = & 0 \\
\alpha_0\,B_{1,0} & + & \alpha_1\,B_{1,1} & + & \alpha_2\,(B_{1,2} - \sigma) & + & \alpha_3\,B_{1,3} & = & 0 \\
\alpha_0\,B_{2,0} & + & \alpha_1\,(B_{2,1} + \sigma) & + & \alpha_2\,B_{2,2} & + & \alpha_3\,B_{2,3} & = & 0 \\
\alpha_0\,B_{3,0} & + & \alpha_1\,B_{3,1} & + & \alpha_2\,B_{3,2} & & & = & 0\,,
\end{array}}
und wenn wir hieraus $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3$ eliminiren, so ergiebt sich
eine quadratische Gleichung für $\sigma$, nach deren Lösung man die
Verhältnisse $\alpha_0 : \alpha_1 : \alpha_2 : \alpha_3$ aus linearen Gleichungen bestimmen
kann.

Die quadratische Gleichung für $\sigma$ aber lautet in Determinantenform
\[%
 = 0\,.\]

\NFolio{1}{233}Da sich die linke Seite durch Vertauschung von $\sigma$ mit $-\sigma$ nicht ändert, so ist es eine reine quadratische Gleichung und sie giebt mit Rücksicht auf \Go{\Here-e-1-73-12}{\S.\,73, (12)}
\[B_{0,3}^2\,\sigma^2 - 5\,D = 0,
\Sic{1x58}\]
wenn $D$ die Discriminante der gegebenen Gleichung ist. Wir bekommen also nach \Go{\Here-e-1-74-2}{(2)}
\Weq{}{12}{5\,a_0\,a_5\,\sigma = \sqrt{5\,D},}
worin das Vorzeichen beliebig ist.

\WSec{1}{75}{Normalform der Gleichung fünften Grades.}{Normalform der Gleichung fünften Grades.}
Wie schon früher bemerkt, ist das hauptsächlichste Ziel dieser Betrachtungen, eine Normalform der Gleichung fünften Grades herzustellen, die nur von \emph{einem} unbestimmten Coëfficienten, \emph{einem Parameter}, abhängt. Eine solche Normalform ist die Bring-Jerrard'sche Form. Um diese zu erhalten, haben wir nach \Go{\Here-e-1-74-4}{(4) des vorigen Paragraphen}
\Weq{}{1}{y = t_3\,F_0 + t_2\,(\alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3)}
zu setzen, so dass identisch
\[S(y) = 0, \quad S(y^2) = 0\]
wird, und dann ist das Verhältniss $t_3 : t_2$ aus der cubischen Gleichung
\[S(y^3) = 0\]
zu bilden. Diese cubische Gleichung lässt sich wirklich bilden, wenn auch ihr Ausdruck lang wird. Die hierzu nöthigen Formeln sind von Cayley berechnet\footnote{Cayley, on Tschirnhausen's Transformation, Phil. Trans. 1861, Mathematical Papers, Tom. IV, Nr.~275.}.

Es ist das Ergebniss einer merkwürdigen Untersuchung von Gordan, dass man eine andere, die Brioschi'sche Normalform ohne neue Irrationalität erhalten kann, und wir wollen zum Beschluss dieser Betrachtungen über die Tschirnhausen-Transformation dies Resultat noch ableiten\footnote{Gordan, Mathematische Annalen, Bd.~28, 1886.}.

Wir halten an den Voraussetzungen des vorigen Paragraphen fest und setzen für den Augenblick zur Abkürzung
\Weq{e-1-75-2}{2}{\Folio{1}{234}u = F_0, \quad v = \alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3,}
worin $\alpha_0, \alpha_1, \alpha_2$ die im vorigen Paragraphen bestimmten Werthe haben sollen.

Nach der Formel \Go{\Here-e-1-73-4}{\S.\,73, (4)} lassen sich die drei Functionen
\[u^2, \quad u\,v, \quad v^2\]
linear und homogen durch $f_0, f_1, f_2, f_3, f_4$ darstellen, und weil
\Weq{e-1-75-3}{3}{S(u^2) = 0, \quad S(u\,v) = 0, \quad S(v^2) = 0}
ist, so werden diese Ausdrücke auch in $F_0, F_1, F_2, F_3$ linear und homogen.

Die Rechnung ist nach den Formeln der \Go{\Here-s-1-72}{\S\S.\,72}, 73 leicht auszuführen, soll aber hier nicht weiter verfolgt werden, da es uns nur auf die Darlegung des Grundgedankens ankommt. Wir wollen nur bemerken, dass die Coëfficienten in den Ausdrücken für $u^2$, $u\,v$, $v^2$ linear in den Coëfficienten der ursprünglichen Gleichung fünften Grades und quadratisch in den $\alpha_0, \alpha_1, \alpha_2$ sind. Wenn wir nun aus diesen Ausdrücken mit Hülfe von \Go{\Here-e-1-75-2}{(2)} die Functionen $F_0, F_1, F_2, F_3$ eliminiren, so erhalten wir eine Relation von der Form
\Weq{e-1-75-4}{4}{p\,u^2 + 2\,q\,u\,v + r\,v^2 = a\,u + b\,v,}
worin die $p, q, r, a, b$ von den Coëfficienten $a_i$ und $\alpha_i$ rational abhängen und jedenfalls nicht alle zugleich verschwinden.

Setzen wir für den Augenblick
\[p\,u^2 + 2\,q\,u\,v + r\,v^2 = \varphi(u,v),\]
so ist nach \Go{\Here-s-1-57}{\S.\,57}
\[4\,\varphi(u',v')\,\varphi(u,v) - [u'\,\varphi'(u) + v'\,\varphi'(v)]^2\]
das Quadrat einer linearen Function von $u, v$, so dass dadurch $\varphi(u,v)$ in die Summe von zwei Quadraten zerlegt wird. Wählen wir $u' = b$, $v' = -a$, so folgt
\[\varphi(b,-a)\,\varphi(u,v) = [b\,(p\,u + q\,v) - a\,(q\,u + r\,v)]^2 + (p\,r - q^2)\,(a\,u + b\,v)^2,\]
oder wenn man zur Abkürzung
\Weq{e-1-75-5}{5}{\begin{aligned}
p\,b^2 - 2\,q\,a\,b + r\,a^2 &= m,\\
b\,p - a\,q &= a',\\
b\,q - a\,r &= b',\\
q^2 - p\,r &= c
\end{aligned}}
setzt,
\Weq{}{6}{m\,(p\,u^2 + 2\,q\,u\,v + r\,v^2) = (a'\,u + b'\,v)^2 - c\,(a\,u + b\,v)^2,}
\NFolio{1}{235}und nach \Go{\Here-e-1-75-4}{(4)} kann diese Gleichung auch so dargestellt werden:
\Weq{e-1-75-7}{7}{m\,(a\,u + b\,v) = (a'\,u + b'\,v)^2 - c\,(a\,u + b\,v)^2.}

Man setze nun
\Weq{e-1-75-8}{8}{y = \frac{a'\,u + b'\,v}{a\,u + b\,v},}
und bilde die Gleichung fünften Grades, deren Wurzeln die fünf Werthe von $y$ sind:
\Weq{e-1-75-9}{9}{y^5 + c_1\,y^4 + c_2\,y^3 + c_3\,y^2 + c_4\,y + c_5 = 0;}
darin lassen sich die Coëfficienten $c$ auf folgende Weise näher bestimmen.

Aus \Go{\Here-e-1-75-8}{(8)} leiten wir ab
\[y + \sqrt{c} = \frac{a'\,u + b'\,v + \sqrt{c}\,(a\,u + b\,v)}{a\,u + b\,v}\]
und daraus nach \Go{\Here-e-1-75-7}{(7)}
\[y + \sqrt{c} = \frac{m}{a'\,u + b'\,v - \sqrt{c}\,(a\,u + b\,v)},\]
\[\Tight \frac{m}{y + \sqrt{c}} = a'\,u + b'\,v - \sqrt{c}\,(a\,u + b\,v).\]
Daraus folgt aber nach \Go{\Here-e-1-75-3}{(3)}
\[S\left[\frac{1}{y + \sqrt{c}}\right] = 0, \quad S\left[\frac{1}{(y + \sqrt{c})^2}\right] = 0.\]

Wenn wir also aus \Go{\Here-e-1-75-9}{(9)} die Gleichung ableiten, deren Wurzeln die Werthe
\[\xi = \frac{1}{y + \sqrt{c}}\]
sind, also
\[y = \frac{1 - \xi\,\sqrt{c}}{\xi}\]
setzen, so muss eine Gleichung für $\xi$ entstehen, in der die Coëfficienten von $\xi^4$ und $\xi^3$ verschwinden, und zwar \emph{welches Zeichen wir auch der} Quadratwurzel $\sqrt{c}$ geben. Dadurch erhält man vier Gleichungen zwischen den Coëfficienten $c_\nu$ der Gleichung \Go{\Here-e-1-75-9}{(9)}.

Die Gleichung für $\xi$ wird nämlich
\[(1 - \xi\,\sqrt{c})^5 + c_1\,\xi\,(1 - \xi\,\sqrt{c})^4 + c_2\,\xi^2\,(1 - \xi\,\sqrt{c})^3 + c_3\,\xi^3\,(1 - \xi\,\sqrt{c})^2 + c_4\,\xi^4\,(1 - \xi\,\sqrt{c}) + c_5\,\xi^5 = 0.\]

Setzt man hierin die Coëfficienten von $\xi^4$ und $\xi^3$ gleich 0, so folgt
\[\Folio{1}{236}\begin{aligned}
5\,\sqrt{c}^{\,4} - 4\,c_1\,\sqrt{c}^{\,3} + 3\,c_2\,\sqrt{c}^{\,2} - 2\,c_3\,\sqrt{c} + c_4 &= 0,\\
-10\,\sqrt{c}^{\,3} + 6\,c_1\,\sqrt{c}^{\,2} - 3\,c_2\,\sqrt{c} + c_3 &= 0,
\end{aligned}\]
und diese Gleichungen zerfallen wegen des doppelten Zeichens von $\sqrt{c}$ in die vier
\[\begin{aligned}
5\,c^2 + 3\,c_2\,c + c_4 &= 0,\\
4\,c_1\,c + 2\,c_3 &= 0,\\
10\,c + 3\,c_2 &= 0,\\
6\,c_1\,c + c_3 &= 0.
\end{aligned}\]

Aus der zweiten und vierten dieser Gleichungen folgt
\[c_1 = 0, \quad c_3 = 0,\]
und dann aus der dritten und ersten
\[c_2 = -\frac{10}{3}\,c, \quad c_4 = -5\,c^2,
\Sic{1x59}\]
so dass also die Gleichung für $y$ die Gestalt erhält
\Weq{e-1-75-10}{10}{y^5 - \frac{10}{3}\,c\,y^3 + 5\,c^2\,y + c_5 = 0.}

Diese Gleichung hängt noch von den beiden Parametern $c_5$ und $c$ ab; man kann sie auf eine Gleichung mit einem Parameter reduciren durch die Substitution
\Weq{e-1-75-11}{11}{y = \sqrt{\frac{c}{3}}\,z, \quad \gamma = c_5\,\sqrt{\frac{3^5}{c^5}},}
wodurch sie die einfache und elegante Form erhält
\Weq{}{12}{z^5 - 10\,z^3 + 45\,z + \gamma = 0.}

Dies ist die \emph{Brioschi'sche Normalform}. Die Substitution \Go{\Here-e-1-75-11}{(11)} leidet aber an dem Uebelstande, dass sie noch eine Quadratwurzel enthält; während in den Formeln \Go{\Here-e-1-75-8}{(8)} und \Go{\Here-e-1-75-10}{(10)} nur die zwei \Go{\Here-s-1-74}{im vorigen Paragraphen} besprochenen Quadratwurzeln vorkommen. Man kann aber auch nach einer Bemerkung von Klein auf rationalem Wege aus \Go{\Here-e-1-75-10}{(10)} zu einer Normalform kommen, die nur einen Parameter enthält.

Setzt man z.\,B.
\Weq{}{13}{y = \frac{3\,c_5}{c^2}\,\frac{1}{z}, \quad \gamma = \frac{9\,c_5^2}{c^5},}
so erhält man aus \Go{\Here-e-1-75-10}{(10)} die Gleichung
\Weq{}{14}{z^5 + 15\,z^4 - 10\,\gamma\,z^2 + 3\,\gamma^2 = 0.}

\NFolio{1}{237}Es ist bei dieser Transformation stillschweigend die Voraussetzung gemacht, dass die in \Go{\Here-e-1-75-5}{(5)} mit $m$ und $c$ bezeichneten Grössen nicht Null seien.

Ist $m = 0$, so ist in der Formel \Go{\Here-e-1-75-4}{(4)} $p\,u^2 + 2\,q\,u\,v + r\,v^2$ durch $a\,u + b\,v$ theilbar, es muss dann also wenigstens für einige der Wurzeln die Gleichung
\[a\,u + b\,v = 0,\]
d.\,h. eine Gleichung von nicht höherem als dem vierten Grade bestehen.

Ist $c = 0$, also $p\,u^2 + 2\,q\,u\,v + r\,v^2$ ein Quadrat einer linearen Function, so ergiebt sich aus \Go{\Here-e-1-75-7}{(7)}, dass, wenn
\[y = a'\,u + b'\,v\]
gesetzt wird
\[S(y) = 0, \quad S(y^2) = 0, \quad S(y^3) = 0\]
ist, dass also die Bring-Jerrard'sche Form in rationaler Weise herstellbar ist.

Wir können schliesslich die Resultate dieser Betrachtungen dahin zusammenfassen:

\emph{Die Hauptgleichung fünften Grades lässt sich durch eine Transformation, die als einzige Irrationalität die Quadratwurzel aus der Discriminante enthält, auf eine Normalform mit einem Parameter transformiren.}

\UnitStart{c-1-7}{1}{Abschnitt 7. Realität der Wurzeln.}{Band I, Abschnitt 7}
\NextFolio{1}{239}\BookHead{Zweites Buch.}{Die Wurzeln.}
\NextFolio{1}{241}\ChapterHead{Siebenter Abschnitt.}{Realität der Wurzeln.}
\WSec{1}{76}{Allgemeines über Realität von Gleichungswurzeln und über die Discriminante.}{Allgemeines über Realität von Gleichungswurzeln und über die Discriminante.}
In diesem Abschnitt werden wir uns mit der Frage beschäftigen, wie viele Wurzeln einer algebraischen Gleichung reell sind. Die Coëfficienten der Gleichung werden dabei als \emph{reelle Zahlen} vorausgesetzt. Wir wollen solche Gleichungen kurz \emph{reelle} Gleichungen nennen und beginnen mit einigen allgemeinen Betrachtungen.

Die reelle Gleichung $n^{\text{ten}}$ Grades
\[f(x) = 0\]
hat, wie wir im dritten Abschnitt gesehen haben, $n$ Wurzeln, die entweder reell oder imaginär, d.\,h. von der Form $\xi + i\eta$ sind, mit reellen $\xi$, $\eta$. Die Zahl von $n$ Wurzeln ergiebt sich aber nur dann allgemein, wenn wir unter Umständen eine Wurzel mehrfach zählen, nämlich $(m+1)$fach, wenn mit $f(x)$ zugleich die $m$ ersten Derivirten von $f(x)$ verschwinden. Da nun ein complexer Ausdruck von der Form $X + iY$ nur dann gleich Null ist, wenn die beiden reellen Bestandtheile $X$ und $Y$ einzeln verschwinden, wenn also mit $X+iY$ zugleich $X-iY$ verschwindet, und da ferner bei reellen Coëfficienten, wenn $f(\xi+i\eta) = X+iY$ ist, sich $f(\xi-i\eta) = X-iY$ ergiebt, so folgt aus $f(\xi+i\eta)=0$, dass zugleich $f(\xi-i\eta)=0$ sein muss, dass also zu jeder \emph{imaginären} Wurzel $\xi+i\eta$ eine zweite davon verschiedene imaginäre $\xi-i\eta$, d.\,h. die \emph{conjugirt imaginäre} Wurzel
\NFolio{1}{242}gehört. Da mit den Derivirten $f'(\xi+i\eta), f''(\xi+i\eta)\ldots$ zugleich die conjugirten Grössen $f'(\xi-i\eta), f''(\xi-i\eta)\ldots$ verschwinden, so folgt, \emph{dass conjugirt imaginäre Wurzeln denselben Grad der Vielfachheit} haben.

Daraus folgt, dass die imaginären Wurzeln immer in gerader Zahl vorkommen, und dass eine Gleichung ungeraden Grades immer mindestens eine reelle Wurzel haben muss.

Unser nächstes Ziel wird das sein, die Zahl der reellen Wurzeln, ohne die Gleichung aufzulösen, direct aus den Werthen gewisser \emph{rationaler Functionen der Coëfficienten der Gleichung} zu bestimmen.

Eine sehr wichtige Rolle spielt hierbei die Discriminante, auf deren Bedeutung für unsere Frage wir zunächst eingehen müssen.

Wir haben in \Go{\Here-s-1-46}{\S.\,46} die Discriminante erklärt als das Product aus den Quadraten der sämmtlichen Wurzeldifferenzen
\[(x_1 - x_2)^2,\]
noch multiplicirt mit $a_0^{2n-2}$, wenn $a_0$ der Coëfficient der höchsten Potenz der Unbekannten in der gegebenen Gleichung ist, und wir haben dort gezeigt, wie die Discriminante als rationale Function der Coëfficienten berechnet werden kann. Der Factor $a_0^{2n-2}$ ist immer positiv und könnte hier ohne wesentliche Beschränkung der Allgemeinheit auch gleich 1 vorausgesetzt werden. Wir wollen, wie schon früher, für die Discriminante das Zeichen $D$ gebrauchen.

\emph{Die Discriminante verschwindet dann und nur dann, wenn unter den Wurzeln zwei gleiche vorkommen.}

Nehmen wir an, dass $f(x)$ durch Absonderung des grössten gemeinschaftlichen Theilers von $f(x)$ und $f'(x)$, was durch rationale Rechnung geschieht, von mehrfachen Factoren befreit sei, so wird also $D$ nicht verschwinden.

Sind $x_1$ und $x_2$ reell, so ist $(x_1 - x_2)^2$ positiv. Ist $x_1$ reell und $x_2$ imaginär, so giebt es eine zu $x_2$ conjugirte Wurzel $x_2'$, und das Product
\[(x_1 - x_2)(x_1 - x_2')\]
ist als Product zweier conjugirt imaginärer Grössen positiv, also auch sein Quadrat.

\NFolio{1}{243}Sind $x_1$ und $x_2$ beide imaginär, aber nicht conjugirt, so ist das Product
\[(x_1 - x_2)(x_1' - x_2')\]
und sein Quadrat positiv.

Sind aber endlich $x_1$ und $x_2$ conjugirt imaginär, so ist ihre Differenz \emph{rein imaginär} und deren Quadrat negativ.

Es kommen also in dem Product, durch das wir die Discriminante erklärt haben, genau so viel negative Factoren vor, als es Paare conjugirt imaginärer Wurzeln giebt, und wir schliessen daraus auf den wichtigen Fundamentalsatz:

\emph{Ist $f(x) = 0$ eine reelle Gleichung ohne mehrfache Wurzeln, so ist die Discriminante positiv oder negativ, je nachdem die Anzahl der Paare conjugirt imaginärer Wurzeln gerade oder ungerade ist.}

Der Fall, wo nur reelle Wurzeln vorhanden sind, gehört zu denen, wo die Discriminante positiv ist.

Für die Fälle der quadratischen und cubischen Gleichungen, in denen nur ein Paar imaginärer Wurzeln auftreten kann, ist durch diesen Hauptsatz bereits die Unterscheidung der verschiedenen Fälle, die in Bezug auf die Wurzelrealität möglich sind, die Determination, vollendet.

\WSec{1}{77}{Discussion der quadratischen und cubischen Gleichung.}{Discussion der quadratischen und cubischen Gleichung.}
Für die quadratische Gleichung
\[a_0 x^2 + a_1 x + a_2 = 0\]
haben wir (\Go{\Here-s-1-46}{\S.\,46})
\[\begin{array}{l}
D = a_1^2 - 4a_0a_2 > 0 \quad \text{reelle Wurzeln.}\\
\phantom{D = a_1^2 - 4a_0a_2 } < 0 \quad \text{imaginäre Wurzeln.}
\end{array}\]
Für die cubische Gleichung
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
ist
\[D = a_1^2a_2^2 + 18a_0a_1a_2a_3 - 4a_0a_2^3 - 4a_1^3a_3 - 27a_0^2a_3^2,\]
\[\Tight \begin{array}{l}
D > 0 \quad \text{drei reelle Wurzeln,}\\
D < 0 \quad \text{eine reelle, zwei imaginäre Wurzeln.}
\end{array}\]

\NFolio{1}{244}Auch der Fall $D=0$ giebt hier zu keinen weiteren Unterscheidungen Anlass; denn in diesem Falle sind die beiden Wurzeln der quadratischen Gleichung einander gleich und reell, von den drei Wurzeln der cubischen Gleichung zwei einander gleich und alle drei reell; denn eine imaginäre Wurzel kann hier nicht doppelt vorkommen, weil sonst auch die conjugirte doppelt vorkommen würde, und ebenso wenig kann die einzelne Wurzel imaginär sein, weil sonst eine zweite vorhanden sein müsste.

Es kann sich bei der cubischen Gleichung nur noch darum handeln, die Bedingung dafür aufzusuchen, dass alle drei Wurzeln einander gleich sind.

In diesem Falle muss die linke Seite der cubischen Gleichung ein vollständiger Cubus sein, also
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = a_0 (x - \alpha)^3.\]
Die Vergleichung beider Seiten dieser identischen Gleichung ergiebt
\[a_1 = -3a_0\alpha, \quad a_2 = 3a_0\alpha^2, \quad a_3 = -a_0\alpha^3,\]
woraus man durch Elimination von $\alpha$ erhält
\Weq{e-1-77-1}{1}{\begin{aligned} a_1^2 - 3a_0a_2 &= 0,\\ a_1a_2 - 9a_0a_3 &= 0. \end{aligned}}
Daraus ergiebt sich als Folge (indem man die erste dieser Gleichungen mit $a_2$, die zweite mit $a_1$ multiplicirt und subtrahirt)
\[a_2^2 - 3a_1a_3 = 0;\]
und wenn diese Bedingungen erfüllt sind, so folgt daraus umgekehrt
\[f(x) = a_0\left(x + \frac{a_1}{3a_0}\right)^3,\]
d.\,h. die Gleichheit aller drei Wurzeln.

Bei der cubischen Gleichung
\[x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
können wir ausser über die Realität auch noch über die Vorzeichen der Wurzeln vollständig entscheiden.

Bezeichnen wir nämlich mit $\alpha$, $\beta$, $\gamma$ die drei Wurzeln, so ist
\Weq{e-1-77-2}{2}{a_1 = -(\alpha+\beta+\gamma), \quad a_2 = \alpha\beta+\alpha\gamma+\beta\gamma, \quad a_3 = -\alpha\beta\gamma.}

Ist nun $D<0$, also nur eine Wurzel, etwa $\alpha$, reell, so ist $\beta\gamma$ positiv und $\alpha$ wird negativ oder positiv sein, je nachdem $a_3$ positiv oder negativ ist. Ist aber $D$ positiv, also alle drei Wurzeln reell, so ist, wenn $\alpha$, $\beta$, $\gamma$ positiv sind, nach \Go{\Here-e-1-77-2}{(2)}
\Weq{}{3}{\Folio{1}{245}a_1 < 0, \quad a_2 > 0, \quad a_3 < 0;}
diese Bedingungen sind nothwendig dafür, dass alle drei Wurzeln
positiv sind. Sie sind aber auch hinreichend; denn wenn eine
oder drei Wurzeln negativ sind, so ist $a_3 > 0$. Sind aber zwei
Wurzeln, etwa $\beta, \gamma$, negativ, so ist entweder
\[a_1 \geqq 0 \quad \text{oder} \quad \alpha > -(\beta + \gamma).\]
In letzterem Falle aber folgt
\[a_2 < \beta\gamma - (\beta + \gamma)^2 = -\beta^2 - \beta\gamma - \gamma^2,\]
also $a_2$ negativ.

Ist endlich eine Wurzel gleich 0, so muss nothwendig $a_3$
verschwinden.

Indem man $x$ durch $-x$ ersetzt, schliesst man, dass für drei
negative Wurzeln die nothwendige und hinreichende Bedingung die
ist
\Weq{}{4}{a_1 > 0, \quad a_2 > 0, \quad a_3 > 0.}

Wir erhalten daher unter Voraussetzung einer positiven
Discriminante folgende Tabelle:
\[\begin{array}{ccc|c}
a_1 & a_2 & a_3 & \\ \hline
- & + & - & 3\\[2pt]
- & - & - & \\
+ & + & - & \raisebox{1.2em}{$\big\}1$}\\
+ & - & - & \\ \hline
+ & + & + & 0\\[2pt]
- & - & + & \\
- & + & + & \raisebox{1.2em}{$\big\}2$}\\
+ & - & + &
\end{array}\]
wo in der letzten Columne die Zahl der positiven Wurzeln angegeben
ist. Wir können das Resultat dieser Betrachtung so aussprechen:

\emph{Bei positiver Discriminante ist die Anzahl der
positiven Wurzeln der cubischen Gleichung gleich der Anzahl der
\Example{177}Zeichenwechsel in der Reihe}
\[1, \; a_1, \; a_2, \; a_3,\]
wenn wir unter einem Zeichenwechsel die Aufeinanderfolge einer
positiven und einer negativen oder einer negativen und einer
positiven Grösse verstehen.

\NFolio{1}{246}Wenn eine der beiden Grössen $a_1$, $a_2$ verschwindet, so haben wir, da dann nicht alle Wurzeln von gleichem Zeichen sein können, eine oder zwei positive Wurzeln.

Wenn $a_3 = 0$ ist, so reducirt sich die Discriminante auf
\[a_2^2(a_1^2 - 4a_2),\]
und wenn diese positiv ist, so hat die cubische Gleichung eine verschwindende und noch zwei andere reelle Wurzeln. Diese sind \emph{positiv}, wenn
\[a_1 < 0, \quad a_2 > 0,\]
negativ, wenn
\[a_1 > 0, \quad a_2 > 0,\]
und es ist eine von ihnen positiv und eine negativ, wenn
\[a_1 \gtreqless 0, \quad a_2 < 0\]
ist.

\WSec{1}{78}{Discussion der biquadratischen Gleichung.}{Discussion der biquadratischen Gleichung.}
Bei den Gleichungen vierten und fünften Grades existiren entweder keine oder zwei oder vier imaginäre Wurzeln. Ist die Discriminante negativ, so hat man zwei imaginäre Wurzeln. Bei positiver Discriminante können entweder vier oder keine imaginären Wurzeln vorhanden sein. Diese beiden Fälle zu unterscheiden, wird weiterhin unsere Aufgabe sein. Wir wenden uns aber zunächst zu einer elementaren Betrachtung der biquadratischen Gleichung, die wir der Einfachheit halber in der verkürzten Form
\Weq{e-1-78-1}{1}{x^4 + ax^2 + bx + c = 0}
annehmen wollen, von der wir leicht zur allgemeinen Form zurückkehren können.

Bezeichnen wir die Wurzeln mit $\alpha$, $\beta$, $\gamma$, $\delta$ und setzen, wie in \Go{\Here-s-1-47}{\S.\,47}
\Weq{e-1-78-2}{2}{\begin{aligned} \alpha - \beta &= v+w, & \gamma - \delta &= v-w,\\ \alpha - \gamma &= w+u, & \delta - \beta &= w-u,\\ \alpha - \delta &= u+v, & \beta - \gamma &= u-v, \end{aligned}}
so sind $u^2$, $v^2$, $w^2$ die Wurzeln der cubischen Resolvente
\Weq{e-1-78-3}{3}{y^3 + 2ay^2 + (a^2-4c)y - b^2 = 0,}
und die Discriminante $D$ dieser cubischen Gleichung, die durch
\Weq{}{4}{\Folio{1}{247}27D = 4(a^2+12c)^3 - (2a^3-72ac+27b^2)^2}
bestimmt ist, ist zugleich die Discriminante der biquadratischen Gleichung \Go{\Here-e-1-78-1}{(1)}, und die Vorzeichen der Grössen $u$, $v$, $w$ sind durch die Bedingung
\Weq{}{5}{uvw = -b}
beschränkt [\Go{\Here-e-1-37-3}{\S.\,37, (3)}].

Wenn die Discriminante negativ ist, so hat die Gleichung \Go{\Here-e-1-78-3}{(3)} ebenso wie \Go{\Here-e-1-78-1}{(1)} zwei conjugirt imaginäre Wurzeln.

Ist $D$ positiv und alle vier Wurzeln $\alpha$, $\beta$, $\gamma$, $\delta$ reell, so werden auch $u$, $v$, $w$ reell und also ihre Quadrate, d.\,h. die Wurzeln von \Go{\Here-e-1-78-3}{(3)}, \emph{positiv}.

Sind alle vier Wurzeln imaginär, etwa $\alpha$ mit $\beta$ und $\gamma$ mit $\delta$ conjugirt, so folgt aus \Go{\Here-e-1-78-2}{(2)}, dass $v$ und $w$ rein imaginär, $u$ reell ist; also hat in diesem Falle die Gleichung \Go{\Here-e-1-78-3}{(3)} eine positive und zwei negative Wurzeln.

In beiden Fällen kann aber auch, wenn $b$ verschwindet, eine der Grössen $u$, $v$, $w$ gleich Null sein.

Mit Rücksicht auf die Ergebnisse des letzten Paragraphen über die cubische Gleichung kommen wir also zu folgendem Resultat:

\emph{Die nothwendige und hinreichende Bedingung für die Existenz von vier verschiedenen reellen Wurzeln ist}
\Weq{e-1-78-6}{6}{D > 0, \quad a < 0, \quad a^2 - 4c > 0.}

In allen anderen Fällen, wo $D$ positiv ist, hat die Gleichung vier imaginäre Wurzeln.

Wir können auch für $D=0$, also im Falle der Gleichheit zweier Wurzeln, die Discussion vollständig durchführen.

Nehmen wir $\gamma = \delta$ an, so folgt aus \Go{\Here-e-1-78-2}{(2)}, da wir die Annahme $\alpha+\beta+\gamma+\delta = 0$ gemacht haben,
\[2v = 2w = \alpha - \beta\]
\[\Tight 2u = \alpha+\beta-2\gamma = 2(\alpha+\beta)\]
und daraus nach \Go{\Here-e-1-78-3}{(3)}
\Weq{e-1-78-7}{7}{\begin{aligned} -4a &= 2(\alpha+\beta)^2 + (\alpha-\beta)^2\\ 16(a^2-4c) &= (\alpha-\beta)^2[8(\alpha+\beta)^2+(\alpha-\beta)^2]. \end{aligned}}

Um zunächst den Fall zu erledigen, dass auch $\alpha=\beta$ ist, so erhalten wir aus \Go{\Here-e-1-78-7}{(7)} dafür die Bedingung $a^2-4c=0$, und die erste Gleichung \Go{\Here-e-1-78-7}{(7)} zeigt, dass $a$ negativ ist, wenn $\alpha$ und $\gamma$
\NFolio{1}{248}reell, dagegen positiv, wenn $\alpha$ und $\gamma$ conjugirt (und dann wegen $\alpha+\gamma=0$ rein imaginär) sind. Daraus folgt:

Die biquadratische Gleichung hat zwei Paare gleicher, reeller Wurzeln, wenn
\Weq{}{8}{D = 0, \quad a < 0, \quad a^2-4c = 0}
und zwei Paare gleicher imaginärer Wurzeln, wenn
\Weq{}{9}{D = 0, \quad a > 0, \quad a^2-4c = 0.}

Ist aber $\alpha$ von $\beta$ verschieden, so muss $\gamma$ reell sein und \Go{\Here-e-1-78-7}{(7)} zeigt, dass, wenn $\alpha$ und $\beta$ reell sind, $a$ negativ und $a^2-4c$ positiv ist, dass dagegen, wenn $\alpha$ und $\beta$ conjugirt imaginär sind, entweder $a$ positiv oder $a^2-4c$ negativ sein muss, da in diesem Falle $(\alpha-\beta)^2$ negativ ist, und wenn $2(\alpha+\beta)^2+(\alpha-\beta)^2$ positiv ist, jedenfalls auch $8(\alpha+\beta)^2+(\alpha-\beta)^2$ positiv sein muss.

Wir können also \Go{\Here-e-1-78-6}{(6)} dahin ergänzen, dass wir sagen:

\emph{Die nothwendige und hinreichende Bedingung für die Existenz von vier reellen Wurzeln, von denen auch zwei (aber nicht mehr) einander gleich sein können, ist}
\Weq{}{10}{D \geqq 0, \quad a < 0, \quad a^2-4c > 0.}

\emph{Die nothwendige und hinreichende Bedingung für drei gleiche Wurzeln,} die nothwendig alle reell sind, ist nach \Go{\Here-e-1-78-2}{(2)}
\[u^2 = v^2 = w^2,\]
es muss also die cubische Resolvente \Go{\Here-e-1-78-3}{(3)} drei gleiche Wurzeln haben, und dafür sind nach \Go{\Here-e-1-77-1}{\S.\,77 (1)} die nothwendigen und hinreichenden Bedingungen
\Weq{e-1-78-11}{11}{\begin{aligned} a^2+12c &= 0\\ 2a^3-8ac+9b^2 &= 0. \end{aligned}}

Nach \Go{\Here-e-1-47-15}{\S.\,47, (15)}, \Go{\Here-e-1-47-16}{(16)} sind die beiden Invarianten $A$ und $B$ der biquadratischen Gleichung
\[A = a^2+12c, \quad B = 2a^3-72ac+27b^2.\]
Also können wir die Gleichungen \Go{\Here-e-1-78-11}{(11)} auch so schreiben
\[A = 0, \quad B+4aA = 0,\]
so dass \Go{\Here-e-1-78-11}{(11)} gleichbedeutend ist mit
\[A = 0, \quad B = 0.\]

Durch Elimination von $c$ kann man aus \Go{\Here-e-1-78-11}{(11)} auch noch die Gleichung ableiten:
\Weq{e-1-78-12}{12}{8a^3+27b^2 = 0,}

\NFolio{1}{249}Endlich ist noch die \emph{Bedingung für die Gleichheit aller vier Wurzeln}
\Weq{}{13}{a = 0, \quad b = 0, \quad c = 0.}

Man kann diese Verhältnisse sehr anschaulich machen durch eine geometrische Deutung, und wenn auch geometrische Betrachtungen nicht eigentlich in unserem Plane liegen, so wollen wir doch nicht unterlassen, den Leser darauf gelegentlich hinzuweisen.

Deutet man $a$, $b$, $c$ als rechtwinklige Coordinaten im Raume, so ist jeder Raumpunkt als Träger einer gewissen biquadratischen Gleichung von der Form \Go{\Here-e-1-78-1}{(1)}, $f(x) = 0$, zu betrachten; alle Gleichungen, die eine bestimmte Zahl $x$ zur Wurzel haben, werden durch Punkte einer Ebene $[f(x) = 0]$ repräsentirt. Die Gleichung $D = 0$ ist die Gleichung einer krummen Oberfläche (fünften Grades), der \emph{Discriminantenfläche}, die von den Schnittlinien der Ebenen $f(x) = 0$, $f'(x) = 0$ erzeugt wird, und also eine abwickelbare Fläche ist. Sie ist die Einhüllende aller Ebenen $f(x) = 0$.

Die Fläche hat eine aus zwei Zweigen bestehende \emph{Rückkehrkante}, die durch die Gleichungen \Go{\Here-e-1-78-11}{(11)}, \Go{\Here-e-1-78-12}{(12)} dargestellt ist, und eine Doppellinie, die durch die Gleichungen $b = 0$, $a^2 - 4c = 0$ bestimmt ist und also die Gestalt einer Parabel hat. Auf der Seite der negativen $a$ durchsetzt sich in dieser Parabel die Fläche selbst. Auf der Seite der positiven $a$ setzt sich die Parabel als isolirte Linie fort.

Die Discriminantenfläche theilt den ganzen Raum in drei Fächer, von denen zwei nur längs der Doppelparabel zusammenhängen, und diese Fächer enthalten die Punkte, denen keine, zwei und vier reelle Wurzeln entsprechen. Nennen wir für den Augenblick diese drei Fächer $[0]$, $[2]$, $[4]$, so grenzt $[0]$ an $[4]$ nur längs der Doppelparabel, während $[0]$ sowohl als $[4]$ längs der Flächentheile an $[2]$ grenzen.

Wir wollen mit $[0, 2]$ und $[4, 2]$ die Grenzflächen von $[0]$, $[2]$ und von $[0]$, $[4]$\Sic{1x60} bezeichnen. Der isolirte Theil der Parabel setzt sich in das Innere von $[0]$ fort. Die Rückkehrkanten liegen auf dem Theil der Fläche, der $[4]$ von $[2]$ scheidet.

Im Coordinatenanfang stossen die drei Raumtheile und ihre Grenzflächen und Grenzlinien zusammen. Die Punkte der Flächentheile $[0, 2]$ stellen Gleichungen mit zwei gleichen und
\NFolio{1}{250}zwei imaginären Wurzeln dar, die Punkte von $[2, 4]$ Gleichungen mit zwei gleichen und zwei davon verschiedenen reellen Wurzeln.

Auf der Doppelparabel finden zweimal zwei gleiche Wurzeln statt, und zwar auf dem Theil, in dem $[0]$ an $[4]$ grenzt, reelle, in dem isolirten Theil imaginäre.

\FigLine{\Fig{5}}

Die Punkte der Rückkehrkanten repräsentiren Gleichungen mit drei gleichen Wurzeln und der Coordinaten-Anfangspunkt die Gleichung mit vier gleichen Wurzeln.

Auf die Discriminantenfläche und ihre Bedeutung für die Discussion der biquadratischen Gleichung hat zuerst Kronecker hingewiesen. Ein Modell der Fläche ist von Kerschensteiner construirt.\footnote{Kronecker, Monatsbericht der Berliner Akademie vom 14. Februar 1878. Eine Beschreibung des Modells findet sich in dem von Dyck herausgegebenen Katalog mathematischer Modelle, München 1892, dem die oben stehende Fig.~5 entnommen ist.}

Der analytische Ausdruck für die Bedingungen der Realität der Wurzeln lässt sich in eine Gestalt bringen, in der nur die Covarianten der biquadratischen Form vorkommen.\footnote{Clebsch, „Theorie der binären Formen“ \S.\,47. Faà di Bruno, „Theorie der binären Formen“, deutsch von Walter (Leipzig 1881), \S.\,20, woselbst sich ein wesentlicher Zusatz von Nöther findet.}

Den Ausgangspunkt dazu bilden die Ausdrücke für die Functionen $\psi_1$, $\psi_2$, $\psi_3$, die \Go{\Here-e-1-66-6}{\S.\,66, (6)} gegeben sind. Wenn wir in
\NFolio{1}{251}jenen Ausdrücken $\alpha$ mit $\beta$ vertauschen, so gehen $\psi_1$, $\psi_2$, $\psi_3$ in $\psi_1$, $-\psi_3$, $-\psi_2$ über, und wenn wir gleichzeitig $\alpha$ mit $\beta$ und $\gamma$ mit $\delta$ vertauschen, $\psi_1$, $\psi_2$, $\psi_3$ in $\psi_1$, $-\psi_2$, $-\psi_3$. Daraus ergiebt sich Folgendes:

Setzt man für die Variable $x$ einen beliebigen reellen Werth und sind die Wurzeln $\alpha$, $\beta$, $\gamma$, $\delta$ der biquadratischen Form alle reell, so sind auch $\psi_1$, $\psi_2$, $\psi_3$ reell.

Sind $\alpha$, $\beta$ conjugirt imaginär, $\gamma$, $\delta$ reell, so ist die Vertauschung von $\alpha$ und $\beta$ gleichbedeutend mit der Vertauschung von $i$ mit $-i$. Es sind also in diesem Falle $\psi_1$ reell, $\psi_2$, $\psi_3$ conjugirt\Sic{1x61} imaginär.

Sind endlich $\alpha$, $\beta$ und $\gamma$, $\delta$ zwei Paare conjugirt imaginärer Wurzeln, so werden $\alpha$ mit $\beta$ und $\gamma$ mit $\delta$ vertauscht, wenn $i$ in $-i$ übergeht; also sind in diesem Falle $\psi_1$ reell, $\psi_2$, $\psi_3$ \emph{rein imaginär}.

Sind vier Wurzeln reell, so werden $\psi_1^2$, $\psi_2^2$, $\psi_3^2$ reell und positiv.

Sind zwei Wurzeln reell, so ist $\psi_1^2$ reell und positiv, $\psi_2^2$, $\psi_3^2$ sind conjugirt imaginär.

Sind vier Wurzeln imaginär, so ist $\psi_1^2$ positiv, $\psi_2^2$, $\psi_3^2$ sind reell und negativ.

Nun haben wir im \Go{\Here-e-1-66-7}{\S.\,66, (7)} die cubische Gleichung aufgestellt, deren Wurzeln $\psi_1^2$, $\psi_2^2$, $\psi_3^2$ sind, und haben auch ihre Discriminante gebildet. Im vorigen Paragraphen haben wir ein Kennzeichen für die Anzahl der positiven Wurzeln einer cubischen Gleichung kennen gelernt, woraus sich folgendes Resultat ergiebt:

Ist $D < 0$, so hat die biquadratische Gleichung zwei reelle und zwei imaginäre Wurzeln.

Ist $D > 0$, so müssen, wenn vier reelle Wurzeln vorhanden sein sollen, in der Reihe
\[1, \quad H, \quad H^2 - 16 A f^2, \quad -T^2\]
drei Zeichenwechsel vorkommen, d.\,h. es muss
\[H < 0, \quad H^2 - 16 A f^2 > 0\]
sein. Bei den drei anderen noch möglichen Zeichencombinationen sind alle vier Wurzeln imaginär. Hierbei aber kann für $x$ ein beliebiger reeller Werth gesetzt werden.

\NextFolio{1}{252}\WSec{1}{79}{Die Bezoutiante und ihre Bedeutung für die Wurzelrealität.}{Die Bezoutiante und ihre Bedeutung für die Wurzelrealität.}
Für die Untersuchung der Realität der Wurzeln einer beliebigen reellen Gleichung in allgemeineren Fällen kann die Function mit Nutzen angewandt werden, die wir im \Go{\Here-s-1-73}{\S.\,73} als \emph{Bezoutiante} der Gleichung bezeichnet haben.

Ist
\Weq{e-1-79-1}{1}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n = 0}
irgend eine reelle Gleichung $n^{\text{ten}}$ Grades, so war die Bezoutiante folgendermaassen definirt:

Man setze
\Weq{}{2}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_0 f_{n-1}(x),}
worin die $t_0, t_1 \ldots t_{n-1}$ unbestimmte Variable bedeuten und
\[f_0(x) = 1, \quad f_1(x) = x + a_1, \quad f_2(x) = x^2 + a_1 x + a_2 \ldots\]

Es ist dann [\Go{\Here-e-1-73-10}{\S.\,73, (10)}]
\Weq{e-1-79-3}{3}{S(y^2) = \frac{1}{n}\left[S(y)\right]^2 + B,}
wo $B$ eine quadratische Form der $n - 1$ Variablen $t_0, t_1 \ldots t_{n-2}$ ist mit Coëfficienten, die rational aus den Coëfficienten $a_i$ zusammengesetzt sind. Diese Function $B$ haben wir als Bezoutiante definirt und für die Fälle $n = 4$ und $n = 5$ wirklich gebildet.

Nun sind in der Summe auf der linken Seite von \Go{\Here-e-1-79-3}{(3)}
\Weq{e-1-79-4}{4}{y_1^2 + y_2^2 + y_3^2 + \cdots + y_n^2,}
die $y_1, y_2 \ldots y_n$ lineare Functionen der Variablen $t_0, t_1 \ldots t_{n-1}$, und wir haben also in der Formel \Go{\Here-e-1-79-3}{(3)} eine Transformation der quadratischen Form
\Weq{e-1-79-5}{5}{\frac{1}{n}\left[S(y)\right]^2 + B = \Phi(t_0, t_1 \ldots t_{n-1})}
auf eine \emph{Summe von $n$ Quadraten}.

Wir machen fürs erste keinerlei beschränkende Voraussetzungen über Gleichheit oder Verschiedenheit der Wurzeln von $f(x)$ und müssen nun zunächst untersuchen, inwieweit die linearen Functionen $y_1, y_2 \ldots y_n$ von einander unabhängig sind. In dieser Beziehung gilt der Satz:

\NFolio{1}{253}\emph{Sind $x_1, x_2 \ldots x_\nu$ von einander verschiedene Wurzeln der
Gleichung \Go{\Here-e-1-79-1}{(1)}, so sind $y_1, y_2 \ldots y_\nu$ linear unabhängig.}

Denn angenommen, es existire zwischen $y_1, y_2 \ldots y_\nu$ eine in
Bezug auf $t$ identische lineare Relation
\[\alpha_1 y_1 + \alpha_2 y_2 + \cdots + \alpha_\nu y_\nu = 0,\]
deren Coëfficienten $\alpha$ von den $t$ unabhängig und nicht alle gleich
Null sind, so würde diese in die folgenden Gleichungen zerfallen
\[\begin{aligned}
\alpha_1 f_0(x_1) + \alpha_2 f_0(x_2) + \cdots + \alpha_\nu f_0(x_\nu) &= 0, \\
\alpha_1 f_1(x_1) + \alpha_2 f_1(x_2) + \cdots + \alpha_\nu f_1(x_\nu) &= 0, \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
\alpha_1 f_{n-1}(x_1) + \alpha_2 f_{n-1}(x_2) + \cdots + \alpha_\nu f_{n-1}(x_\nu) &= 0.
\end{aligned}\]

Da nun $\nu \leqq n$ ist,
so muss die Determinante der $\nu$ ersten
von diesen Gleichungen verschwinden, also
\[\begin{vmatrix}
f_0(x_1), & f_1(x_1) & \ldots & f_{\nu-1}(x_1) \\
f_0(x_2), & f_1(x_2) & \ldots & f_{\nu-1}(x_2) \\
\cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \cdot \\
f_0(x_\nu), & f_1(x_\nu) & \ldots & f_{\nu-1}(x_\nu)
\end{vmatrix}
= 0,\]
oder
\[\begin{vmatrix}
1, & x_1 + a_1, & x_1^2 + a_1 x_1 + a_2 \ldots \\
1, & x_2 + a_1, & x_2^2 + a_1 x_2 + a_2 \ldots \\
\cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
1, & x_\nu + a_1, & x_\nu^2 + a_1 x_\nu + a_2 \ldots
\end{vmatrix}
= 0.\]

Diese Determinante lässt sich aber durch wiederholte Anwendung
des Satzes von der Addition der Colonnen \Go{\Here-s-1-22}{\S.\,22}, (VII)
auf die Form bringen
\[\pm
\begin{vmatrix}
1, & x_1, & x_1^2 & \ldots & x_1^{\nu-1} \\
1, & x_2, & x_2^2 & \ldots & x_2^{\nu-1} \\
\cdot & \cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot & \cdot \\
1, & x_\nu, & x_\nu^2 & \ldots & x_\nu^{\nu-1}
\end{vmatrix}
=
\begin{aligned}
&(x_1 - x_2)(x_1 - x_3) \ldots (x_1 - x_\nu) \\
&\hphantom{(x_1 - x_2)}(x_2 - x_3) \ldots (x_2 - x_\nu) \\
&\hphantom{(x_1 - x_2)(x_2 - x_3)}\cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
&\hphantom{(x_1 - x_2)(x_2 - x_3)\cdot\cdot}(x_{\nu-1} - x_\nu),
\end{aligned}\]
und kann also nicht verschwinden, wenn, wie vorausgesetzt war,
die $x_1, x_2 \ldots x_\nu$ verschieden sind.

Wenn wir daher in der Summe \Go{\Here-e-1-79-4}{(4)} alle unter einander gleichen
Glieder zusammenfassen, \emph{so bleiben so viele Quadrate
linear unabhängiger Functionen übrig, als die Gleichung \Go{\Here-e-1-79-1}{(1)}
verschiedene Wurzeln hat.}

\NFolio{1}{254}Wenn nun $x_1$ eine reelle Wurzel von \Go{\Here-e-1-79-1}{(1)} ist, so ist $y_1^2$ ein
positives Quadrat in der Summe \Go{\Here-e-1-79-4}{(4)}. Sind aber $x_1$ und $x_2$ conjugirt
imaginär, so zerfallen auch $y_1$ und $y_2$ in zwei conjugirt
imaginäre Bestandtheile
\[y_1 = u + vi, \quad y_2 = u - vi,\]
wo $u$ und $v$ lineare reelle Functionen von den $t$ sind. Demnach
wird
\[y_1^2 + y_2^2 = 2u^2 - 2v^2.\]

Es ist also durch \Go{\Here-e-1-79-4}{(4)} die durch \Go{\Here-e-1-79-5}{(5)} definirte Function
$\Phi(t)$ in eine Summe von Quadraten zerlegt, deren Anzahl
gleich der Zahl der \emph{verschiedenen Wurzeln} von $f(x) = 0$
ist, und unter denen so viele negative sind, als unter diesen
von einander verschiedenen Wurzeln Paare imaginärer
Wurzeln vorkommen.

Diese Anzahlen bleiben aber nach dem Trägheitsgesetz der
quadratischen Formen (\Go{\Here-s-1-58}{\S.\,58}) bei jeder anderen linearen reellen
Transformation der quadratischen Form in eine Summe von
Quadraten dieselben. Nun ist $S(y)$ eine reelle lineare Function
der $t$, und $B$ enthält die Variable $t_{n-1}$ nicht mehr; hiernach ergiebt
sich aus der Formel \Go{\Here-e-1-79-5}{(5)} der Satz:

I. \emph{Wenn die Bezoutiante $B$ durch reelle lineare
Transformation in eine Summe von $\pi$ positiven
und $\nu$ negativen Quadraten, die nicht auf eine
kleinere Zahl reducirt werden können, zerlegt
ist, so ist $\pi + \nu + 1$ die Zahl der verschiedenen
Wurzeln von $f(x) = 0$; und $\nu$ ist die Anzahl der
darunter enthaltenen Paare conjugirt imaginärer
Wurzeln, $\pi - \nu + 1$ die der reellen.}

Ist die Determinante von $B$, also auch die Discriminante
von $f(x)$ (\Go{\Here-s-1-73}{\S.\,73}) von Null verschieden, so ist $\pi + \nu = n - 1$
und $\nu$ ist kleiner oder höchstens gleich $\frac{1}{2}n$.

Die Bezoutiante ist also eine quadratische Form von einer
\emph{besonderen Natur}, die sich eben darin ausspricht, dass unter
den Quadraten, in die sie sich zerlegen lässt, höchstens $\frac{1}{2}n$ negative
vorkommen können.

\NextFolio{1}{255}\WSec{1}{80}{Die Trägheit der Formen zweiten Grades.}{Die Trägheit der Formen zweiten Grades.}
Durch den Satz des vorigen Paragraphen sind wir auf die Untersuchung der homogenen Functionen zweiten Grades mit reellen Coëfficienten hingewiesen. Ueber diese Functionen haben wir in \Go{\Here-s-1-58}{\S.\,58} unter dem Namen des \emph{Trägheitsgesetzes} einen Satz kennen gelernt, der für das Folgende die Grundlage bildet.
Der Satz bestand darin, dass, wie man auch eine quadratische Form von $m$ Veränderlichen in eine Summe von positiven und negativen Quadraten von linear unabhängigen linearen Functionen transformiren mag, was auf unendlich viele verschiedene Arten möglich ist, die Anzahl der positiven und ebenso die der negativen Quadrate immer dieselbe ist.

Bezeichnen wir mit $\pi$ die Anzahl der positiven und mit $\nu$ die Anzahl der negativen Quadrate, so ist $\pi + \nu$ höchstens gleich $m$.

Wenn wir den Unterschied $m - \pi - \nu$ mit $\varrho$ bezeichnen, so kann, wenn wir die allgemeine quadratische Form von $m$ Variablen als Summe von $m$ Quadraten darstellen, $\varrho$ als die Anzahl der Quadrate mit verschwindenden Coëfficienten bezeichnet werden.

Die drei Zahlen $\pi$, $\nu$, $\varrho$, von denen keine negativ sein kann und deren Summe gleich der Anzahl der Variablen ist,
\Weq{}{1}{\pi + \nu + \varrho = m,}
sind also für eine bestimmte quadratische Form unveränderlich.

Wir haben nach Mitteln zu suchen, um aus den Coëfficienten der quadratischen Form die Zahlen $\pi$, $\nu$, $\varrho$ zu ermitteln. Wenden wir diese Mittel auf die Bezoutiante an, so erhalten wir Kennzeichen, um aus den Coëfficienten einer Gleichung auf die Anzahl ihrer reellen Wurzeln zu schliessen.

Es sei also jetzt, wie in \Go{\Here-s-1-56}{\S.\,56}
\Weq{}{2}{\varphi(x_1, x_2 \ldots x_m) = \sum\limits_{1,\,m}^{i,k} a_{i,k} x_i x_k, \qquad a_{i,k} = a_{k,i}}
eine quadratische Form von $m$ Veränderlichen mit \emph{reellen} Coëfficienten $a_{i,k}$.

\NFolio{1}{256}Die Determinante
\Weq{e-1-80-3}{3}{R = \sum \pm a_{1,1},\, a_{2,2} \ldots a_{m,m}\Sic{1x62}}
zeigt durch ihr Verschwinden an, dass $\varphi$ durch lineare Transformation in eine Function von weniger als $m$ Variablen transformirt werden kann, dass also $\varrho$ grösser als Null ist.

Die Determinante $R$ ist eine symmetrische Determinante. Unter ihren Unterdeterminanten verschiedener Ordnung kommen gewisse vor, die wieder symmetrische Determinanten sind, nämlich die, die man aus $R$ erhält, wenn man Zeilen und Colonnen, die sich in Diagonalgliedern schneiden, ausstreicht, die also, wenn $\alpha, \beta, \gamma \ldots$ irgend welche unter den Indices $1, 2 \ldots m$ bedeuten, durch
\Weq{}{4}{\sum \pm a_{\alpha,\alpha}\, a_{\beta,\beta}\, a_{\gamma,\gamma} \ldots}
zu bezeichnen sind. Diese wollen wir die \emph{Haupt-Unterdeterminanten} von $R$ nennen.

Wir wollen die Anzahl der Haupt-Unterdeterminanten bestimmen.

Die Anzahl der $\mu$-reihigen Haupt-Unterdeterminanten ist gleich der Anzahl der Arten, wie man aus der Reihe der Indices $1, 2, 3 \ldots m$ Gruppen von $\mu$ verschiedenen auswählen kann, also gleich der Anzahl der Combinationen von $m$ Elementen zu je $\mu$, und diese Zahl ist gleich dem Binomialcoëfficienten $B_\mu^m$. Die Anzahl aller Haupt-Unterdeterminanten ist also, wenn wir die Determinante $R$ selbst und ausserdem noch die Einheit als eine nullreihige Determinante mitzählen,
\[1 + m + \frac{m(m-1)}{1\cdot 2} + \cdots + m + 1 = 2^m.\]

Es ist aber meist nur ein kleiner Theil von diesen wirklich zu berücksichtigen.

Die Indices $1, 2, 3 \ldots m$ lassen sich auf $\Pi(m) = 1\cdot 2\cdot 3 \ldots m$ verschiedene Arten anordnen; wenn wir mit irgend einer dieser Anordnungen die Determinante bilden
\[\webercut{\begin{vmatrix}
a_{1,1}, & a_{1,2}, & a_{1,3} & \cdots & a_{1,m} \\
a_{2,1}, & a_{2,2}, & a_{2,3} & \cdots & a_{2,m} \\
a_{3,1}, & a_{3,2}, & a_{3,3} & \cdots & a_{3,m} \\
\cdot & \cdot & \cdot & \cdots & \cdot \\
a_{m,1}, & a_{m,2}, & a_{m,3} & \cdots & a_{m,m}
\end{vmatrix}},\]
so lässt sich eine Reihe von Haupt-Unterdeterminanten daraus
\NFolio{1}{257}ableiten, wie es durch die Striche angedeutet ist, d.\,h. so, dass
man jede vorhergehende aus der nachfolgenden erhält, indem
man die letzte Zeile und Colonne weglässt; es ist also
\[R_0 = 1, \quad R_1 = a_{1,1}, \quad R_2 = a_{1,1}a_{2,2} - a_{1,2}^2,\]
\[\Tight R_3 = \begin{vmatrix} a_{1,1}, & a_{1,2}, & a_{1,3} \\ a_{2,1}, & a_{2,2}, & a_{2,3} \\ a_{3,1}, & a_{3,2}, & a_{3,3} \end{vmatrix}, \ldots R_m = R.\]

Ein solches System soll, wenn es in absteigender Reihe
\[R_m,\ R_{m-1} \ldots R_1,\ R_0\]
geordnet ist, eine \emph{Kette von Haupt-Unterdeterminanten} heissen.
Solcher Ketten lassen sich $\Pi(m)$ verschiedene bilden, in denen
allen das erste Glied $R$, das letzte Glied 1 ist.

\WSec{1}{81}{Quadratische Formen mit verschwindender Determinante.}{Quadratische Formen mit verschwindender Determinante.}
Wenn die in \Go{\Here-e-1-80-3}{(3), \S.\,80} definirte Determinante $R$ der quadratischen
Form $\varphi(x_1, x_2 \ldots x_m)$ verschwindet, so lässt sich, wie wir
schon im \Go{\Here-s-1-57}{\S.\,57} gesehen haben, $\varphi$ durch weniger als $m$ von einander
unabhängige lineare Functionen von $x$ ausdrücken. Wenn
wir mit $m - \varrho$ die kleinste Zahl von Variablen bezeichnen, durch
die sich $\varphi$ ausdrücken lässt, so hat $\varrho$ dieselbe Bedeutung, wie
im vorigen Paragraphen.

Wenn sich nun unter den Haupt-Unterdeterminanten von $R$
eine $k$-reihige findet, die von Null verschieden ist, etwa
\[R_k = \sum \pm a_{1,1}a_{2,2} \ldots a_{k,k},\]
so ist, wenn wir
\[x_{k+1} = 0,\quad x_{k+2} = 0, \ldots x_m = 0\]
setzen,
\[\varphi(x_1, x_2 \ldots x_k, 0, 0, 0)\]
eine quadratische Form von $k$ Variablen $x_1, x_2 \ldots x_k$, deren
Determinante $R_k$ von Null verschieden ist, die sich sonach nicht
durch weniger als $k$ Variable ausdrücken lässt. Um so weniger
kann also bei unbeschränkt veränderlichen $x_1, x_2 \ldots x_m$ die
Function $\varphi$ von weniger als $k$ Variablen abhängen und es folgt
\Weq{e-1-81-1}{1}{\varrho \leqq m - k.}

\NFolio{1}{258}Wir nehmen nun an, die Form $\varphi(x_1, x_2 \ldots x_m)$ lasse sich
durch $k$ von einander unabhängige lineare Formen von $x$ ausdrücken,
die wir mit
\Weq{e-1-81-2}{2}{\begin{aligned}
z_1 &= \beta_1^{(1)}x_1 + \beta_2^{(1)}x_2 + \cdots + \beta_k^{(1)}x_k + \beta_{k+1}^{(1)}x_{k+1} + \cdots + \beta_m^{(1)}x_m \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
z_k &= \beta_1^{(k)}x_1 + \beta_2^{(k)}x_2 + \cdots + \beta_k^{(k)}x_k + \beta_{k+1}^{(k)}x_{k+1} + \cdots + \beta_m^{(k)}x_m
\end{aligned}}
bezeichnen wollen.

Da $z_1, z_2 \ldots z_k$ von einander linear unabhängig sein sollen, so
muss unter den aus der Matrix
\[\begin{matrix}
\beta_1^{(1)}, & \beta_2^{(1)} & \ldots & \beta_m^{(1)} \\
\cdot & \cdot & \cdot & \cdot \\
\beta_1^{(k)}, & \beta_2^{(k)} & \ldots & \beta_m^{(k)}
\end{matrix}\]
zu bildenden $k$-reihigen Determinanten wenigstens eine von Null
verschieden sein. Denn wären sie alle gleich Null, so liessen
sich die Unbekannten $h_1, h_2 \ldots h_k$, die nicht alle verschwinden
sollen, aus den Gleichungen
\[h_1 \beta_s^{(1)} + h_2 \beta_s^{(2)} + \cdots + h_k \beta_s^{(k)} = 0, \quad s = 1, 2, 3 \ldots m\]
bestimmen (\Go{\Here-s-1-24}{\S.\,24}), und die $z_1, z_2 \ldots z_k$ würden einer Gleichung
\[h_1 z_1 + h_2 z_2 + \cdots + h_k z_k = 0\]
genügen, also nicht unabhängig sein.

Wir können aber, ohne die Allgemeinheit zu beschränken, annehmen,
dass die Determinante
\[\sum \pm \beta_1^{(1)}\beta_2^{(2)} \ldots \beta_k^{(k)}\]
von Null verschieden sei, und dann können wir die Gleichungen
\Go{\Here-e-1-81-2}{(2)} in Bezug auf die Variablen $x_1, x_2 \ldots x_k$ auflösen.

Diesen Auflösungen geben wir die Form
\Weq{e-1-81-3}{3}{\begin{aligned}
x_1 &= y_1 + \alpha_{k+1}^{(1)}x_{k+1} + \cdots + \alpha_m^{(1)}x_m \\
x_2 &= y_2 + \alpha_{k+1}^{(2)}x_{k+1} + \cdots + \alpha_m^{(2)}x_m \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
x_k &= y_k + \alpha_{k+1}^{(k)}x_{k+1} + \cdots + \alpha_m^{(k)}x_m,
\end{aligned}}
worin die $y_s$ lineare homogene Verbindungen der $z_s$ sind, die
aus den Gleichungen
\[\begin{aligned}
\beta_1^{(1)}y_1 + \beta_2^{(1)}y_2 + \cdots + \beta_k^{(1)}y_k &= z_1, \\
\beta_1^{(2)}y_1 + \beta_2^{(2)}y_2 + \cdots + \beta_k^{(2)}y_k &= z_2, \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\beta_1^{(k)}y_1 + \beta_2^{(k)}y_2 + \cdots + \beta_k^{(k)}y_k &= z_k
\end{aligned}\]
\NFolio{1}{259}bestimmt werden, während die $\alpha$ neue Coëfficienten sind, die in
einer leicht zu übersehenden Weise aus den $\beta$ abgeleitet werden,
auf deren Bildung es uns hier nicht weiter ankommt.

Nun lässt sich nach der Voraussetzung die Function
$\varphi(x_1, x_2 \ldots x_m)$ durch $z_1, z_2 \ldots z_k$, also auch durch $y_1, y_2 \ldots y_k$
allein ausdrücken. Bezeichnen wir diesen Ausdruck mit
$\Phi(y_1, y_2 \ldots y_k)$, so haben wir [durch Vermittelung von \Go{\Here-e-1-81-3}{(3)}] die
Identität
\Weq{}{4}{\varphi(x_1, x_2 \ldots x_k, x_{k+1} \ldots x_m) = \Phi(y_1, y_2 \ldots y_k),}
und wenn wir darin $x_{k+1}, x_{k+2}, \ldots x_m = 0$ setzen,
\Weq{}{5}{\Phi(x_1, x_2 \ldots x_k) = \varphi(x_1, x_2 \ldots x_k, 0, 0 \ldots 0),}
wodurch, da es auf die Bezeichnung der Variablen nicht ankommt,
$\Phi$ vollständig bestimmt ist; wir können daher setzen
\Weq{e-1-81-6}{6}{\begin{aligned}
\Phi(y_1, y_2 \ldots y_k) &= \varphi(y_1, y_2 \ldots y_k, 0, 0 \ldots 0)\\
&= \varphi(x_1, x_2 \ldots x_m);
\end{aligned}}
$\Phi$ entsteht also aus $\varphi$ dadurch, dass man die $m-k$ letzten
Variablen (bei der hier gewählten Anordnung) gleich Null setzt:
\Weq{e-1-81-7}{7}{\Phi(x_1, \ldots x_k) = \sum\limits_{1,\,k}^{r,s} a_{r,s} x_r x_s.}

Die Determinante von $\Phi$ ist eine der Haupt-Unterdeterminanten von $R$, und zwar erhält man sie, indem man in $R$ die
$m-k$ letzten Zeilen und Colonnen wegstreicht.

Nehmen wir an, dass $\varphi$ sich nicht durch noch weniger als
$k$ Variable ausdrücken lässt, dass also $k = m - \varrho$ sei, so kann
die Determinante dieser Function $\Phi$ nicht verschwinden.

Hieraus und aus dem zuvor Bewiesenen ergiebt sich nun
der Satz:

II. \emph{Wenn alle Haupt-Unterdeterminanten von $R$ von
mehr als $k$ Reihen verschwinden, während unter
den Haupt-Unterdeterminanten von $k$ Reihen
wenigstens eine von Null verschieden ist, so ist}
\[\varrho = m - k.\]

Denn aus \Go{\Here-e-1-81-7}{(7)} folgt, dass, wenn $\varrho = m - k$ ist, wenigstens
eine $k$-reihige Haupt-Unterdeterminante von Null verschieden
sein muss, und aus \Go{\Here-e-1-81-1}{(1)}, dass, wenn auch noch eine Haupt-Unterdeterminante von mehr als $k$ Reihen von Null verschieden ist,
\[\varrho < m - k\]
ist.

\NFolio{1}{260}Sind $\pi, \nu, \varrho$ die Anzahl der positiven, negativen, verschwindenden Quadrate, in die sich $\varphi$ zerlegen lässt, so sind $\pi, \nu$ die
Anzahlen der positiven und negativen Quadrate, in die sich die
durch \Go{\Here-e-1-81-7}{(7)} bestimmte Form $\Phi$ zerlegen lässt, und die Bestimmung der Zahlen $\pi, \nu$ braucht also nur noch für letztere Function, deren Determinante von Null verschieden ist, durchgeführt
zu werden.

\WSec{1}{82}{Quadratische Formen mit nicht verschwindender Determinante.}{Quadratische Formen mit nicht verschwindender Determinante.}
Bei der Untersuchung der Formen $\varphi(x_1, x_2 \ldots x_m)$ mit nicht
verschwindender Determinante machen wir von einem Determinantensatz Gebrauch, den wir am Schluss des \Go{\Here-s-1-28}{\S.\,28} bewiesen
haben, und an den wir hier erinnern wollen.

Ist $A$ eine Determinante von $m$ Reihen, und sind $A_i^{(k)}$ ihre
ersten, $A_{i,i'}^{k,k'}$ ihre zweiten Unterdeterminanten, so ist
\Weq{e-1-82-1}{1}{A_1^{(1)} A_i^{(i)} - A_1^{(i)} A_i^{(1)} = A A_{1,i}^{1,i}.}

Ist $A$ eine von Null verschiedene \emph{symmetrische Determinante}, so ist $A_1^{(i)} = A_i^{(1)}$ und wir können die Formel \Go{\Here-e-1-82-1}{(1)} so
schreiben:
\Weq{e-1-82-2}{2}{A_1^{(1)} A_i^{(i)} - A_1^{(i)2} = A A_{1,i}^{1,i}.}
Darin kann $i$ jeden der Indices $2, 3 \ldots m$ bedeuten. Wenn
$A_1^{(1)} = 0$ und $A_{1,i}^{1,i} = 0$ ist, so folgt hieraus, dass auch $A_1^{(i)} = 0$
sein muss, und daraus schliessen wir, dass nicht zugleich
\[A_1^{(1)}, \; A_{1,2}^{1,2}, \; A_{1,3}^{1,3} \ldots A_{1,m}^{1,m}\]
verschwinden können, da sonst auch
\[A_1^{(2)}, \; A_1^{(3)} \ldots A_1^{(m)},\]
also auch, gegen die Voraussetzung, $A$ verschwinden würde (\Go{\Here-s-1-22}{\S.\,22}).

Wenden wir dies auf die jetzt von Null verschieden angenommene Determinante $R = R_m$ unserer Function $\varphi$ an, so
folgt, dass zwar die erste Haupt-Unterdeterminante $R_{m-1}$, dann
aber nicht alle zweiten Haupt-Unterdeterminanten $R_{m-2}$ verschwinden können. Dieselbe Schlussweise lässt sich anwenden,
wenn wir $R$ durch ein nicht verschwindendes $R_{m-1}, R_{m-2} \ldots$
ersetzen, und wir gelangen also zu folgendem wichtigen Satz:

\NFolio{1}{261}III. \emph{Man kann, wenn $R$ von Null verschieden ist, die Indices $1, 2 \ldots m$ so anordnen, dass in der Kette der Haupt-Unterdeterminanten}
\Weq{e-1-82-3}{3}{R_m,\ R_{m-1} \ldots R_1,\ R_0}
\emph{nicht zwei auf einander folgende Glieder verschwinden.}

Die Determinantenrelation \Go{\Here-e-1-82-2}{(2)} ergiebt, wenn man
\[A = R_{k+1}, \quad (k = 1, 2 \ldots m-1)\]
setzt, eine Gleichung zwischen drei auf einander folgenden Gliedern der Kette \Go{\Here-e-1-82-3}{(3)}, die wir so schreiben können:
\Weq{e-1-82-4}{4}{R_k S_k - T_k^2 = R_{k-1} R_{k+1},}
worin $S_k$ und $T_k$ gewisse Unterdeterminanten von $R$, also ganze rationale Functionen der Coëfficienten $a_{i,k}$ sind.

Näher bezeichnet, sind $R_k$, $S_k$, $T_k$ erste Unterdeterminanten von $R_{k+1}$, und zwar ist
\[R_k = \frac{\partial R_{k+1}}{\partial a_{k+1,k+1}}, \quad S_k = \frac{\partial R_{k+1}}{\partial a_{k,k}}, \quad T_k = \frac{\partial R_{k+1}}{\partial a_{k,k+1}}.\]

Eine dem Satz \Go{\Here-e-1-82-3}{(3)} entsprechende Anordnung der Indices wollen wir für die Folge als gewählt voraussetzen. Dann ist, wenn $R_k$ verschwindet, $R_{k-1}$ und $R_{k+1}$ von Null verschieden und \Go{\Here-e-1-82-4}{(4)} zeigt, dass sie entgegengesetzte Vorzeichen haben, also:

IV. \emph{Wenn ein inneres Glied einer Kette von Haupt-Unterdeterminanten verschwindet, so haben die beiden angrenzenden Glieder entgegengesetzte Vorzeichen.}

\WSec{1}{83}{Anzahl der positiven und negativen Quadrate.}{Anzahl der positiven und negativen Quadrate.}
Um die Anzahl der positiven und negativen Quadrate einer Form mit nicht verschwindender Determinante zu bestimmen, nehmen wir \emph{zunächst} an, dass in der Kette der Haupt-Unterdeterminanten
\[R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0 = 1\]
kein Glied verschwinde. Wir können dann den Coëfficienten $\lambda$ so bestimmen, dass die Determinante der Form
\Weq{e-1-83-1}{1}{\Folio{1}{262}\psi = \varphi(x_1, x_2, x_3 \ldots x_m) - \lambda x_m^2}
verschwindet. Die Determinante ist nämlich
\[\begin{vmatrix}
a_{1,1},\, a_{1,2} \ldots a_{1,m} \\
a_{2,1},\, a_{2,2} \ldots a_{2,m} \\
\cdots\cdots\cdots\cdots \\
a_{m,1},\, a_{m,2} \ldots a_{m,m} - \lambda
\end{vmatrix}
= R_m - \lambda R_{m-1},\]
und sie verschwindet, wenn
\[\lambda = \frac{R_m}{R_{m-1}}\]
gesetzt wird.

Die Function $\psi$ lässt sich dann durch $m-1$ Variable $y$ ausdrücken, und man erhält nach der Formel \Go{\Here-e-1-81-6}{(6), \S.\,81}
\[\psi(x_1, x_2 \ldots x_m) = \psi(y_1, y_2 \ldots y_{m-1}, 0),\]
oder nach \Go{\Here-e-1-83-1}{(1)}
\Weq{}{2}{\varphi(x_1, x_2 \ldots x_m) = \frac{R_m}{R_{m-1}}\, x_m^2 + \varphi(y_1, y_2 \ldots y_{m-1}, 0),}
und die Untersuchung der Function $\varphi$ von $m$ Variablen ist dadurch auf die Untersuchung von $\varphi_1(y) = \varphi(y_1, y_2 \ldots y_{m-1}, 0)$ von $m-1$ Variablen zurückgeführt, deren Determinante gleich $R_{m-1}$, also von Null verschieden ist. Je nachdem $R_m : R_{m-1}$ positiv oder negativ ist, wird die Function $\varphi(x)$ ein positives oder ein negatives Quadrat mehr haben als $\varphi_1(y)$.

Durch Anwendung des gleichen Verfahrens auf $\varphi_1(y)$ und die folgenden Functionen ergiebt sich der Satz:

Die Anzahl der positiven und negativen Glieder der Reihe
\Weq{}{3}{\frac{R_m}{R_{m-1}}, \quad \frac{R_{m-1}}{R_{m-2}}, \ldots \frac{R_1}{R_0}}
stimmt überein mit der Anzahl der positiven und negativen Quadrate, in die sich die Function $\varphi(x)$ zerlegen lässt.

Wir wollen diesem Satze noch einen etwas anderen Ausdruck geben, schicken aber folgende Erklärung voraus.

Wenn eine Reihe von Null verschiedener reeller Zahlen in bestimmter Anordnung vorliegt, so können die Vorzeichen dieser Grössen in mannigfaltiger Weise wechseln; folgen zwei Grössen von gleichem Zeichen auf einander, so findet eine \Example{176}\emph{Zeichenfolge} (Permanenz) statt, folgt aber auf eine Grösse eine andere von entgegengesetztem Zeichen, so haben wir einen \emph{Zeichenwechsel} (Variation).

\NFolio{1}{263}Betrachten wir nun von diesem Gesichtspunkte die Reihe der Grössen
\[R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0,\]
so findet beim Uebergang von $R_k$ zu $R_{k-1}$ eine Zeichenfolge oder ein Zeichenwechsel statt, je nachdem der Quotient $R_k : R_{k-1}$ positiv oder negativ ist.

Wir können also auch den folgenden Satz aussprechen:

V. \emph{Ist $\pi$ die Anzahl der positiven, $\nu$ die der negativen Quadrate von $\varphi$, so ist $\pi$ gleich der Anzahl der Zeichenfolgen, $\nu$ gleich der Anzahl der Zeichenwechsel in der Kette}
\Weq{e-1-83-4}{4}{R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0.}

Diese Fassung des Satzes hat den Vorzug, dass sie sich auf den Fall übertragen lässt, dass in der Reihe \Go{\Here-e-1-83-4}{(4)} einzelne innere Glieder verschwinden, wenn nur nicht zwei auf einander folgende Glieder Null sind (was nach \Go{\Here-s-1-82}{\S.\,82}, III. immer angenommen werden kann). Wenn nämlich $R_k = 0$, $R_{k-1}$, $R_{k+1}$ von Null verschieden sind, so haben nach \Go{\Here-s-1-82}{\S.\,82}, Satz IV $R_{k-1}$ und $R_{k+1}$ verschiedene Vorzeichen. In der Reihe
\[R_{k+1},\ R_k,\ R_{k-1}\]
findet also \emph{ein Zeichenwechsel} und \emph{eine Zeichenfolge} statt, gleichviel ob wir das verschwindende $R_k$ durch eine positive oder eine negative Grösse ersetzen.

Wenn wir nun die Kette \Go{\Here-e-1-83-4}{(4)}
\[R_m,\ R_{m-1} \ldots R_1,\ R_0,\]
in der einzelne Glieder verschwinden, durch eine andere ersetzen,
\Weq{e-1-83-5}{5}{R'_m,\ R'_{m-1} \ldots R'_1,\ R'_0,}
in der kein Glied verschwindet, und in der den nicht verschwindenden Gliedern der Reihe \Go{\Here-e-1-83-4}{(4)} Glieder von demselben Vorzeichen entsprechen, so haben die Reihen \Go{\Here-e-1-83-4}{(4)} und \Go{\Here-e-1-83-5}{(5)} gleich viele \emph{Zeichenwechsel}, welches Zeichen auch die den verschwindenden $R$ entsprechenden $R'$ haben mögen.

Es sei nun $\psi(x)$ eine zweite beliebige quadratische Form der Variablen $x$, mit der wir die Form
\Weq{}{6}{\varphi' = \varphi + \varepsilon \psi}
bilden, worin $\varepsilon$ ein noch unbestimmter Coëfficient ist. Wir werden nun sogleich zeigen, dass wir $\varepsilon$ so wählen können, dass $\varphi'$ und $\varphi$ dieselbe Zahl von positiven und negativen Quadraten
\NFolio{1}{264}haben, dass aber in der Kette der Haupt-Unterdeterminanten
$R'_k$ der Form $\varphi'$ keine verschwindenden Glieder vorkommen, und
dass endlich einem nicht verschwindenden $R_k$ ein $R'_k$ von demselben
Vorzeichen entspricht. Dann können die Zahlen $\pi$, $\nu$ für
$\varphi$ und für $\varphi'$ sowohl aus der Reihe \Go{\Here-e-1-83-4}{(4)}, als auch aus der Reihe
\Go{\Here-e-1-83-5}{(5)} ermittelt werden, und die Anzahl der \emph{Zeichenwechsel}, die
in beiden gleich ist, giebt die Anzahl $\nu$ der negativen Quadrate.

Um nun den Nachweis zu führen, dass der Coëfficient $\varepsilon$ in
der angegebenen Weise bestimmt werden kann, nehmen wir an,
es sei $\varphi$ irgendwie in eine Summe von Quadraten verwandelt
\[\varphi = \lambda_1 y_1^2 + \lambda_2 y_2^2 + \cdots + \lambda_m y_m^2,\]
und $\psi$, in den Variablen $y_1, y_2 \ldots y_m$ dargestellt, habe den
Ausdruck
\[\psi = \sum \beta_{i,k} y_i y_k.\]

Die Zahlen $\pi$, $\nu$ für die Function $\varphi'$ werden dann aus der
Kette der Haupt-Unterdeterminanten von
\[\begin{vmatrix}
\lambda_1 + \varepsilon\beta_{1,1}, & \varepsilon\beta_{1,2} \ldots & \varepsilon\beta_{1,m} \\
\varepsilon\beta_{2,1}, & \lambda_2 + \varepsilon\beta_{2,2} \ldots & \varepsilon\beta_{2,m} \\
\cdot & \cdot & \cdot \\
\varepsilon\beta_{m,1}, & \varepsilon\beta_{m,2} \ldots & \lambda_m + \varepsilon\beta_{m,m}
\end{vmatrix}\]
nach dem Satze V bestimmt.

Nun kann man aber $\varepsilon$ so klein annehmen, dass diese Haupt-Unterdeterminanten \emph{dem Zeichen nach} übereinstimmen mit
\[\lambda_1\lambda_2\lambda_3 \ldots \lambda_m, \quad \lambda_1\lambda_2\lambda_3 \ldots \lambda_{m-1}, \quad \ldots, \quad \lambda_1\lambda_2, \quad \lambda_1, \quad 1,\]
und dann ist die Anzahl der positiven und negativen Quadrate
von $\varphi'$ gleich der Anzahl der positiven und negativen unter den
Coëfficienten $\lambda$, von denen keiner verschwindet, d.\,h. die Zahlen
$\pi$ und $\nu$ sind für $\varphi$ und $\varphi'$ dieselben.

Sind nun die Coëfficienten von $\psi$, in den ursprünglichen
Variablen ausgedrückt, $b_{i,k}$, also
\[\psi = \sum b_{i,k} x_i x_k,\]
so ist eine der Haupt-Unterdeterminanten von $\varphi'$
\[R'_k = \begin{vmatrix}
a_{1,1} + \varepsilon b_{1,1} & \ldots & a_{1,k} + \varepsilon b_{1,k} \\
\cdot & \cdot & \cdot \\
a_{k,1} + \varepsilon b_{k,1} & \ldots & a_{k,k} + \varepsilon b_{k,k}
\end{vmatrix},\]
und ist also eine ganze rationale Function $k^{\text{ten}}$ Grades von $\varepsilon$,
\[R'_k = R_k + \varepsilon M_1 + \varepsilon^2 M_2 + \ldots \varepsilon^k M_k,\]
\NFolio{1}{265}worin die $M_1, M_2 \ldots M_k$ rational von den $a_{i,k}, b_{i,k}$ abhängen. Insbesondere ist
\[M_k = \sum \pm b_{1,1} b_{2,2} \ldots b_{k,k},\]
und man kann die $b_{i,k}$ immer so annehmen, dass $M_k$ von Null verschieden ist. Nach \Go{\Here-s-1-31}{\S.\,31} kann man also $\varepsilon$ so annehmen, dass, wenn $R_k$ von Null verschieden ist, $R_k'$ dasselbe Zeichen hat, wie $R_k$, und wenn $R_k$ verschwindet, $R_k'$ \emph{nicht} verschwindet.

Wir können das hierdurch Bewiesene mit den Ergebnissen des \Go{\Here-s-1-81}{\S.\,81} in eine allgemeine Regel zur Bestimmung der Anzahl der negativen Quadrate, auch für den Fall verschwindender Determinante, zusammenfassen.

VI. \emph{Um die Zahlen $\pi$, $\nu$, $\varrho$ der Function $\varphi(x)$ zu bestimmen, ordne man die Variablen $x_1, x_2 \ldots x_m$ so an, dass in der Kette der Haupt-Unterdeterminanten}
\Weq{e-1-83-7}{7}{R_m, R_{m-1} \ldots R_1, R_0}
\emph{eine möglichst kleine Anzahl von Anfangsgliedern verschwindet, und dass von den folgenden Gliedern nicht zwei neben einander stehende verschwinden; $\varrho$ ist dann die Anzahl der verschwindenden Anfangsglieder, $\nu$ die Anzahl der Zeichenwechsel und $\pi = m - \nu - \varrho$.}

Schliesslich sei noch bemerkt, dass man die Anzahl der Zeichenwechsel in der Reihe \Go{\Here-e-1-83-7}{(7)} auch von rechts nach links abzählen kann, d.\,h. dass man dieselbe Anzahl von Zeichenwechseln findet, wenn man die Reihe in umgekehrter Ordnung schreibt.

\WSec{1}{84}{Anwendung auf die Bezoutiante.}{Anwendung auf die Bezoutiante.}
Die genaue Discussion der Trägheit der quadratischen Formen hatte für uns nur den Zweck, die Anzahl der reellen und imaginären Wurzeln einer algebraischen Gleichung durch Abzählung der positiven und negativen Quadrate der Bezoutiante zu bestimmen. Ist $n$ der Grad der Gleichung, so ist ihre Bezoutiante eine quadratische Form von $n - 1$ Veränderlichen, und im \Go{\Here-s-1-73}{\S.\,73} haben wir sie für $n = 3, 4, 5$ vollständig gebildet
\NFolio{1}{266}und die Wege kennen gelernt, wie man auch in anderen Fällen zu ihrer Berechnung gelangen kann.

Wir haben schon früher bemerkt, dass die Bezoutiante nicht eine allgemeine quadratische Form ist, sondern dass sie die besondere Eigenthümlichkeit hat, dass die Anzahl $\nu$ ihrer negativen Quadrate niemals grösser als $\frac{1}{2}n$ werden kann. Diese Eigenthümlichkeit muss in gewissen Ungleichheitsbedingungen zwischen den Coëfficienten ihren Ausdruck finden, die aber zur Zeit noch nicht bekannt sind. Nur in dem Falle $n = 3$ können wir den algebraischen Charakter dieser Beschränkung vollständig angeben.

Für die cubische Gleichung
\[f(x) = a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
ist die Bezoutiante nach \Go{\Here-e-1-73-13}{\S.\,73, (13)} nichts Anderes, als die Hessesche Covariante
\[-\tfrac{2}{3} H(t_1, t_0) = -\tfrac{2}{3}(A_0 t_1^2 + A_1 t_1 t_0 + A_2 t_0^2).\]

Es besteht aber, wenn $D$ die Discriminante, also
\[3D = 4A_0 A_2 - A_1^2\]
ist, die Relation [\Go{\Here-e-1-62-4}{\S.\,62, (4)}, \Go{\Here-e-1-62-12}{(12)}]
\[4H^3 + Q^2 + 27Df^2 = 0,\]
mithin, wenn wir darin $t_0 = 0$ setzen,
\Weq{}{1}{4A_0^3 + q_0^2 + 27Da_0^2 = 0,}
wenn
\[q_0 = 27a_0^2 a_3 - 9a_0 a_1 a_2 + 2a_1^3\]
ist. Diese Relation zeigt, dass $A_0$ und $D$ nicht zugleich positiv sein können; und dass also die Form $-H$ \emph{nicht in zwei negative Quadrate zerlegbar ist}.

Wir wollen den allgemeinen Satz \Go{\Here-s-1-83}{des vorigen Paragraphen} noch auf die biquadratische Gleichung anwenden, die wir der Einfachheit halber in der Form
\Weq{}{2}{x^4 + ax^2 + bx + c = 0}
annehmen. Um die Coëfficienten der Bezoutiante zu bilden, haben wir in den Formeln \Go{\Here-e-1-73-14}{\S.\,73, (14)}
\[a_0,\ a_1,\ a_2,\ a_3,\ a_4\]
durch
\[1,\ 0,\ a,\ b,\ c\]
zu ersetzen. Wir erhalten so
\[\begin{aligned}
&B_{2,2} = -2a, \quad B_{1,1} = a^2 - 4c, \quad B_{0,0} = -\tfrac{1}{4}(8ac - 3b^2), \\
&B_{0,1} = \tfrac{1}{2}ab, \quad B_{2,0} = -4c, \quad B_{1,2} = -3b.
\end{aligned}\]

\NFolio{1}{267}Wir ordnen die Determinante so an:
\[\begin{vmatrix}
-2a, & -3b, & -4c \\
-3b, & a^2 - 4c, & \tfrac{1}{2} a b \\
-4c, & \tfrac{1}{2} a b, & -\tfrac{1}{4} (8ac - 3b^2)
\end{vmatrix}\]
und erhalten die Kette der Haupt-Unterdeterminanten
\Weq{}{3}{D, \; -2a^3 + 8ac - 9b^2, \; -2a, \; 1,\Sic{1x63}}
wenn $D$ die Discriminante bedeutet, die nach \Go{\Here-e-1-64-11}{\S.\,64, (11)} bestimmt ist durch
\Weq{e-1-84-4}{4}{27 D = 4(a^2 + 12c)^3 - (2a^3 - 72ac + 27b^2)^2.}

Das Kennzeichen dafür, dass alle vier Wurzeln reell sind, ist hiernach
\Weq{e-1-84-5}{5}{D > 0, \quad -2a^3 + 8ac - 9b^2 > 0, \quad -2a > 0.}

Dies Kennzeichen ist scheinbar verschieden und jedenfalls weniger einfach, als das in \Go{\Here-s-1-78}{\S.\,78} aufgestellte
\Weq{e-1-84-6}{6}{D > 0, \quad a < 0, \quad a^2 - 4c > 0.}

Wir wollen aber nun noch nachweisen, dass beides genau dasselbe besagt.

Zunächst ist sofort zu übersehen, dass \Go{\Here-e-1-84-6}{(6)} erfüllt sein muss, wenn \Go{\Here-e-1-84-5}{(5)} erfüllt ist, denn
\[- 2a(a^2 - 4c) - 9b^2\]
kann nicht positiv sein, wenn $a$ und $a^2 - 4c$ negativ sind; um aber umgekehrt einzusehen, dass aus \Go{\Here-e-1-84-6}{(6)} die Bedingungen \Go{\Here-e-1-84-5}{(5)} folgen, müssen wir den Werth von $D$ in Betracht ziehen.

Wir setzen zur Abkürzung
\Weq{e-1-84-7}{7}{\alpha = -2a, \quad \beta = -6a^3 + 24ac - 27b^2, \quad \gamma = 3a^2 - 12c,}
so dass die Bedingungen \Go{\Here-e-1-84-5}{(5)}
\[\alpha > 0, \quad \beta > 0, \quad D > 0,\]
die Bedingungen \Go{\Here-e-1-84-6}{(6)}
\[\alpha > 0, \quad \gamma > 0, \quad D > 0\]
lauten; dann ist nachzuweisen, dass, wenn $\alpha$, $\gamma$ und $D$ positiv sind, auch $\beta$ positiv sein muss. Hierzu drücken wir $D$ in \Go{\Here-e-1-84-4}{(4)} nach \Go{\Here-e-1-84-7}{(7)} durch $\alpha, \beta, \gamma$ aus und erhalten
\[27 D = 4(\alpha^2 - \gamma)^3 - [2\alpha(\alpha^2 - \gamma) - \beta]^2.\]

Wenn $D$ positiv ist, so muss hiernach gewiss $\alpha^2 - \gamma$ positiv sein. Setzen wir also
\[\Folio{1}{268}\alpha^2 - \gamma = \delta^2,\]
so ist $\alpha^2 > \delta^2$, also, wenn $\delta$ positiv genommen wird
\[\alpha > \delta\]
und
\[27 D = 4 \delta^6 - (2\alpha\delta^2 - \beta)^2.\]

Hiernach kann $D$ bei negativem $\beta$ nicht positiv sein; denn ist $\beta$ negativ, so ist
\[2\alpha\delta^2 - \beta > 2\alpha\delta^2 > 2\delta^3,\]
also $4\delta^6 - (2\alpha\delta^2 - \beta)^2$ negativ.

Es ist hiermit direct nachgewiesen, dass die Kriterien \Go{\Here-e-1-84-5}{(5)} und \Go{\Here-e-1-84-6}{(6)} genau dasselbe besagen.

Nach der im \Go{\Here-s-1-78}{\S.\,78} gegebenen geometrischen Interpretation bedeutet $\beta = 0$ eine Fläche dritter Ordnung, die durch die Parabel $b = 0$, $\gamma = 0$ hindurchgeht, und die, soweit negative Werthe von $a$ in Betracht kommen, ganz in dem Raumtheil verläuft, in dem $D$ negativ ist.

Um für die Gleichung fünften Grades ein Beispiel vor Augen zu haben, betrachten wir die Gleichung
\[x^5 + x^2 + a = 0.\]

Wir haben also in unseren allgemeinen Ausdrücken \Go{\Here-s-1-73}{\S.\,73} oder auch \Go{\Here-e-1-74-2}{\S.\,74, (2)}, \Go{\Here-e-1-74-3}{(3)} zu setzen
\[a_0, a_1, a_2, a_3, a_4, a_5 =\]
\[\Tight 1, 0, 0, 1, 0, a,\]
und wir erhalten für die Determinante der Bezoutiante
\[\begin{vmatrix}
-2a, & 0, & 0, & -5a \\
0, & \tfrac{6}{5}, & -5a, & 0 \\
0, & -5a, & 0, & -3 \\
-5a, & 0, & -3, & 0
\end{vmatrix}\]
und für die Discriminante
\[D = 108 a + 3125 a^4.\]
Eine Kette von Haupt-Unterdeterminanten ist
\Weq{e-1-84-8}{8}{D, \; 50a^3, \; \frac{-12a}{5}, \; -2a, \; 1.\Sic{1x64}}

Die Discriminante ist negativ, wenn
\Weq{e-1-84-9}{9}{0 < -a < \sqrt[3]{\frac{108}{3125}},}
sonst positiv, besonders also für alle positiven $a$ positiv. Man sieht, dass bei positiver Discriminante in \Go{\Here-e-1-84-8}{(8)} immer \emph{zwei}
\NFolio{1}{269}Zeichenwechsel, bei negativer Discriminante, wo auch $a$ negativ ist, \emph{ein} Zeichenwechsel stattfindet.

Unsere Gleichung hat also, so lange $a$ in dem Intervall \Go{\Here-e-1-84-9}{(9)} liegt, zwei imaginäre Wurzeln, wenn es ausserhalb dieses Intervalles liegt, vier imaginäre Wurzeln, niemals vier reelle Wurzeln.

Ein rein numerisches Beispiel bietet die der complexen Multiplication der elliptischen Functionen entnommene Gleichung
\[x^5 - x^3 - 2x^2 - 2x - 1 = 0.\]

Für die Determinante der Bezoutiante erhalten wir aus \Go{\Here-s-1-73}{\S.\,73}
\[\begin{vmatrix}
\dfrac{-4}{5}, & \dfrac{-3}{5}, & \dfrac{4}{5}, & 5 \\[6pt]
\dfrac{-3}{5}, & \dfrac{4}{5}, & \dfrac{33}{5}, & 8 \\[6pt]
\dfrac{4}{5}, & \dfrac{33}{5}, & \dfrac{46}{5}, & 6 \\[6pt]
5, & 8, & 6, & 2
\end{vmatrix}\]
die Kette der Haupt-Unterdeterminanten
\[\frac{47^2}{5}, \; \frac{94}{5}, \; -1, \; \frac{-4}{5}, \; 1,\]
so dass die Discriminante unserer Gleichung $47^2$ ist. Die Gleichung hat also zwei Paar imaginäre und eine reelle Wurzel. Das zweite Glied dieser Kette $94 : 5$ braucht man, wenn man die Discriminante kennt, nicht zu berechnen, ja es genügt schon die Kenntniss des negativen Vorzeichens im vorletzten Gliede, um die vorstehende Entscheidung über die Realität der Wurzeln zu treffen.

\UnitStart{c-1-8}{1}{Abschnitt 8. Der Sturm’sche Lehrsatz.}{Band I, Abschnitt 8}
\NextFolio{1}{270}\ChapterHead{Achter Abschnitt.}{Der Sturm'sche Lehrsatz.}
\WSec{1}{85}{Das Sturm'sche Problem.}{Das Sturm’sche Problem.}
Die im vorigen Abschnitt behandelte Frage nach der Anzahl der reellen Wurzeln einer Gleichung ist ein specieller Fall eines allgemeineren Problems, das den Gegenstand dieses Abschnittes ausmachen soll, und das die Grundlage ist für alle Methoden der genäherten numerischen Berechnung von Gleichungswurzeln.

Es handelt sich um die Frage: \emph{wie viele reelle Wurzeln einer reellen numerischen Gleichung liegen zwischen zwei gegebenen reellen Zahlwerthen $a$ und} $b$?

Ist dies entschieden, so handelt es sich weiter darum, die Grenzen $a$, $b$ so weit einzuengen, dass nur noch \emph{eine Wurzel} der gegebenen Gleichung zwischen ihnen liegt, und sie endlich einander so weit zu nähern, dass jede von ihnen als ein \emph{genäherter Werth} dieser Wurzel betrachtet werden kann.

Nehmen wir $a = -\infty$, $b = +\infty$, oder doch $a$ negativ, $b$ positiv so gross an, dass jenseits dieser Grenzen keine Wurzeln mehr liegen können, so fällt diese Aufgabe mit der im vorigen Abschnitt behandelten, die Anzahl aller reellen Wurzeln zu bestimmen, zusammen.

Wir wollen zunächst zeigen, wie sich das allgemeine Problem auf das specielle zurückführen lässt, wie also unsere jetzt aufgeworfene Frage, im Princip wenigstens, durch die Betrachtungen des vorigen Abschnittes beantwortet ist. Es möge sich zunächst
\NFolio{1}{271}darum handeln, die Anzahl der \emph{positiven Wurzeln} einer Gleichung $f(x) = 0$ zu ermitteln. Setzen wir $x = y^2$, so wird jedem \emph{reellen Werth} von $y$ ein positiver Werth von $x$ entsprechen, und umgekehrt entsprechen jedem positiven Werth von $x$ zwei reelle, entgegengesetzte Werthe von $y$.
\emph{Die Anzahl der positiven Wurzeln von $f(x) = 0$ ist also halb so gross, als die Anzahl der reellen Wurzeln von} $f(y^2) = 0$. Setzen wir ferner
\[y = \frac{x - a}{b - x},\]
so wird, während $x$ von $a$ bis $b$ geht, $y$ durch positive Werthe von $0$ bis Unendlich gehen, und wenn wir durch diese Substitution $f(x)$ in $F(y)$ transformiren, so wird $f(x) = 0$ ebenso viele Wurzeln zwischen $a$ und $b$ haben, als $F(y) = 0$ positive Wurzeln hat, mithin halb so viel als $F(z^2) = 0$ reelle Wurzeln hat. Unsere Aufgabe ist also dadurch in der That auf die Ermittelung der Anzahl der reellen Wurzeln einer gewissen anderen Gleichung zurückgeführt, deren Grad doppelt so gross ist, als der Grad der gegebenen Gleichung. Diese Zurückführung des Problems giebt aber seine Lösung nicht in der einfachsten Form, und wir müssen nach einer einfacheren Beantwortung der Frage suchen.

\WSec{1}{86}{Die Sturm'schen Ketten.}{Die Sturm’schen Ketten.}
Zu einer Lösung des Problems, das wir uns im vorigen Paragraphen gestellt haben, führt uns folgende Betrachtung.

Es seien $\alpha$ und $\beta$ irgend zwei reelle Zahlen und $\alpha < \beta$. Es sei ferner $f(x)$ eine gegebene ganze rationale Function von $x$, von der ermittelt werden soll, wie viele ihrer Wurzeln in dem Intervall $\Delta$
\[\alpha < x < \beta\]
liegen. Wir nehmen an, dass $\alpha$, $\beta$ nicht selbst zu den Wurzeln von $f(x) = 0$ gehören, dass also $f(\alpha)$ und $f(\beta)$ von Null verschieden sind. Ausserdem wollen wir noch fürs erste annehmen, dass $f(x)$, wenigstens in dem Intervall $\Delta$, keine mehrfache Wurzel habe, dass also für keinen Werth des Intervalls $f(x)$ und $f'(x)$ zugleich verschwinden sollen.

\NFolio{1}{272}Wir nehmen an, dass wir auf irgend eine Weise eine Reihe von $m + 1$ stetigen Functionen herstellen können
\Weq{}{1}{f(x), f_1(x), f_2(x) \ldots f_m(x), \quad (\mathfrak{K})}
denen folgende Eigenschaften zukommen:

1. \emph{Von den Functionen $f_\nu$ sollen im Intervall $\Delta$ nicht zwei auf einander folgende zugleich verschwinden}.

2. \emph{Die letzte von ihnen, $f_m(x)$, soll im Intervall $\Delta$ überhaupt nicht verschwinden, also ein unveränderliches Zeichen behalten}.

3. \emph{Wenn ein mittleres Glied, etwa $f_\nu(x)$ für irgend ein $x$ im Intervall $\Delta$ verschwindet, so sollen für dieses $x$ die beiden angrenzenden Functionen $f_{\nu-1}(x)$ und $f_{\nu+1}(x)$ entgegengesetztes Vorzeichen haben}.

4. \emph{Wenn $f(x)$ im Intervall $\Delta$ verschwindet, so soll $f_1(x)$ für diesen Werth von $x$ dasselbe Vorzeichen haben wie} $f'(x)$.

Eine solche Functionenreihe ($\mathfrak{K}$) wollen wir eine \Example{150}\emph{Sturm'sche Kette} nennen. Wie man sie bilden kann, werden wir später sehen; zunächst sollen aus der Definition Folgerungen gezogen werden.

Für jeden Werth von $x$, für den keine der Functionen von ($\mathfrak{K}$) verschwindet, hat jede dieser Functionen ein bestimmtes Vorzeichen. Wir zählen einen \emph{Zeichenwechsel}, so oft beim Durchlaufen der Kette von links nach rechts auf ein positives Glied ein negatives oder auf ein negatives Glied ein positives folgt. Die Anzahl der so gezählten Zeichenwechsel (Variationen) für einen bestimmten Werth von $x$ wollen wir mit $V(x)$ bezeichnen. Wenn ein mittleres Glied $f_\nu(x)$ verschwindet, so haben wir nach 3. beim Uebergang von $f_{\nu-1}(x)$ zu $f_{\nu+1}(x)$ einen Zeichenwechsel zu zählen.

Sind $\alpha$, $\beta$ zwei Werthe, für die keine der Functionen $f_\nu$ verschwindet, und lassen wir nun $x$ stetig wachsen von $\alpha$ bis $\beta$, so wird eine Aenderung in der Zahl der Zeichenwechsel nur dann eintreten können, wenn eine der Functionen von ($\mathfrak{K}$) ihr Zeichen wechselt, also durch den Werth Null hindurchgeht (wegen der vorausgesetzten Stetigkeit).

Ist dies aber eine mittlere Function, so ändert sich die Zahl der Zeichenwechsel nicht (nach 3). Denn in
\[f_{\nu-1}, \; f_\nu, \; f_{\nu+1}\]
\NFolio{1}{273}findet vor und nach dem Durchgang von $f_\nu$ durch Null immer
\emph{ein} Zeichenwechsel statt, weil $f_{\nu+1}$ und $f_{\nu-1}$
entgegengesetzte Zeichen haben.

Wenn aber $f(x)$ durch Null geht, so geht beim Durchgang durch
$x$ wegen 4. ein Zeichenwechsel verloren. Denn geht $f(x)$ von
negativen zu positiven Werthen, so ist (vgl. \Go{\Here-s-1-32}{\S.\,32}) $f'(x)$
und mithin $f_1(x)$ positiv und die Vorzeichen ändern sich so:
\[\begin{array}{c}
f(x), \; f_1(x) \\
- \quad + \\
+ \quad +,
\end{array}\]
und wenn $f(x)$ von positiven zu negativen Werthen übergeht, so
ist $f'(x)$ und $f_1(x)$ negativ, also die Zeichen so:
\[\begin{array}{c}
f(x), \; f_1(x) \\
+ \quad - \\
- \quad -,
\end{array}\]
mithin ist in beiden Fällen ein \emph{Zeichenwechsel} verloren gegangen.

Da nun $f_m(x)$ nach 2. sein Zeichen nicht wechselt, so folgt,
dass $V(\alpha) - V(\beta)$ gleich der Anzahl der zwischen
$\alpha$ und $\beta$ gelegenen Wurzeln von $f(x) = 0$ ist, oder:

\emph{Die Anzahl der Wurzeln von $f(x) = 0$ zwischen $\alpha$ und
$\beta$ ist gleich dem Ueberschuss der Anzahl der
Zeichenwechsel der Kette für $x = \alpha$ über die Anzahl der
Zeichenwechsel für $x = \beta$.}

Wenn für $x = \alpha$ oder $x = \beta$ eine oder einige der
mittleren Functionen von $(\mathfrak{K})$ verschwinden sollten,
so ist es wegen 3. gleichgültig, ob wir diesen verschwindenden
Werth durch einen positiven oder einen negativen ersetzen.

\WSec{1}{87}{Erstes Beispiel: Kugelfunctionen.}{Erstes Beispiel: Kugelfunctionen.}
Ehe wir nun zu den allgemeinen Methoden übergehen, nach denen
Sturm'sche Ketten zu bilden sind, wollen wir einige Beispiele
betrachten, in denen sich durch besondere Umstände solche Ketten
darbieten.

\NFolio{1}{274}Wir betrachten zunächst die sogenannten \Example{91}\emph{Kugelfunctionen}, die in
der mathematischen Physik und Mechanik vielfach gebraucht
werden.

Unter Kugelfunctionen versteht man ein System ganzer rationaler
Functionen von steigendem Grade, das folgendermaassen definirt
ist:
\[\begin{array}{l}
P_0(x) = 1 \\
P_1(x) = x \\
P_2(x) = \frac{3}{2}(x^2 - \frac{1}{3}) \\
P_3(x) = \frac{5}{2}(x^3 - \frac{3}{5}x) \\
\text{\quad\quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad .}
\end{array}\]
\[\Tight P_n(x) = \frac{1\cdot 3 \ldots (2n-1)}{1\cdot 2 \ldots n}
\left(x^n - \frac{n(n-1)}{2(2n-1)}x^{n-2}
+ \frac{n(n-1)(n-2)(n-3)}{2\cdot 4(2n-1)(2n-3)}x^{n-4} - \cdots\right),\]
so dass $P_n(x)$ eine ganze rationale Function $n^{\text{ten}}$
Grades ist, und, je nachdem $n$ gerade oder ungerade ist, nur
die geraden oder nur die ungeraden Potenzen enthält. Durch
Anwendung des Zeichens $\Pi(n)$ kann man den allgemeinen
Ausdruck für die Kugelfunctionen auch so darstellen:
\Weq{e-1-87-1}{1}{P_n(x) = \sum\limits^{\mu} \frac{(-1)^\mu}{2^n}
\frac{\Pi(2n-2\mu)x^{n-2\mu}}{\Pi(\mu)\,\Pi(n-2\mu)\,\Pi(n-\mu)},}
worin die Summe in Bezug auf $\mu$ von $\mu = 0$ an so weit zu
erstrecken ist, als $n - 2\mu$ nicht negativ wird.

Zwischen diesen Functionen bestehen die folgenden Relationen,
die sich nach Einsetzen des Ausdruckes \Go{\Here-e-1-87-1}{(1)} durch einfache
Vergleichung der Coëfficienten gleicher Potenzen von $x$
verificiren lassen,
\Weq{e-1-87-2}{2}{\begin{aligned}
n P_n(x) - (2n-1) x P_{n-1}(x) + (n-1) P_{n-2}(x) &= 0 \\
P_1(x) - x P_0(x) &= 0
\end{aligned}}
\Weq{e-1-87-3}{3}{\Tight (1-x^2) P_n'(x) + n x P_n(x) - n P_{n-1}(x) = 0.}

Aus der letzten Gleichung folgt für $x = \pm 1$
\[\pm P_n(\pm 1) = P_{n-1}(\pm 1),\]
also
\Weq{e-1-87-4}{4}{P_n(1) = 1, \quad P_n(-1) = (-1)^n.}

Aus \Go{\Here-e-1-87-2}{(2)} und \Go{\Here-e-1-87-3}{(3)} folgt nun, dass die Functionen $P_n$, von einem
beliebigen $m$ an abwärts geordnet,
\Weq{e-1-87-5}{5}{\Folio{1}{275}P_m, \; P_{m-1}, \; P_{m-2} \ldots P_0}
in dem Intervall von $-1$ bis $+1$ die Eigenschaften einer Sturm'schen Kette haben. Denn wenn $P_n$ und $P_{n-1}$ für irgend ein $x$ zugleich verschwänden, so müsste nach \Go{\Here-e-1-87-2}{(2)} auch $P_{n-2}$, folglich $P_{n-3}$ etc. bis $P_0$ verschwinden, was unmöglich ist, da $P_0=1$ ist. Demnach ist auch die Bedingung \Go{\Here-s-1-86}{\S.\,86}, 2. für jedes beliebige Intervall befriedigt.

Ist $P_{n-1}=0$, so ist nach \Go{\Here-e-1-87-2}{(2)} $P_n$ und $P_{n-2}$ von entgegengesetztem Vorzeichen, wie die Bedingung \Go{\Here-s-1-86}{\S.\,86}, 3. fordert.

Aus \Go{\Here-e-1-87-3}{(3)} folgt, dass niemals $P_n(x)$ und $P_n'(x)$ zugleich verschwinden, da sonst auch $P_{n-1}(x)$ verschwinden müsste, und endlich ergiebt sich aus \Go{\Here-e-1-87-3}{(3)}, dass, wenn $P_n(x)$ verschwindet und $-1<x<1$ ist, $P_n'(x)$ und $P_{n-1}(x)$ dasselbe Vorzeichen haben.

Setzen wir nun in \Go{\Here-e-1-87-5}{(5)} für $x$ die Werthe $-1, +1$ ein, so folgt aus \Go{\Here-e-1-87-4}{(4)}, dass für $x=-1$ in \Go{\Here-e-1-87-5}{(5)} lauter Zeichenwechsel stattfinden, für $x=+1$ gar kein Zeichenwechsel; und daraus folgt:

\emph{Die Gleichung $P_m(x)=0$ hat $m$ reelle Wurzeln zwischen $x=-1$ und $x=+1$, und da $P_m$ vom $m^{\text{ten}}$ Grade ist, so sind dies alle Wurzeln.}

Wir können aber einen noch etwas weiter gehenden Schluss ziehen. Nehmen wir ein Intervall $\Delta=(\alpha,\beta)$, in dem zwei und nicht mehr Wurzeln $\xi, \eta$ von $P_m=0$ enthalten sind, so gehen beim Uebergang von $\alpha$ zu $\beta$ in der Kette \Go{\Here-e-1-87-5}{(5)} zwei Zeichenwechsel verloren. Wir nehmen $\alpha$ so nahe an $\xi$, $\beta$ so nahe an $\eta$, dass $P_{m-1}(\alpha)$ mit $P_{m-1}(\xi)$ und $P_{m-1}(\beta)$ mit $P_{m-1}(\eta)$ von gleichem Vorzeichen ist. Wenn $P_m$ beim Durchgang durch $\xi$ vom Negativen zum Positiven geht, so geht es beim Durchgang durch $\eta$ vom Positiven zum Negativen; es ist also $P_m'(\xi)$ und folglich $P_{m-1}(\xi)$ und $P_{m-1}(\alpha)$ positiv, $P_m'(\eta)$ und folglich $P_{m-1}(\eta)$ und $P_{m-1}(\beta)$ negativ, und das Umgekehrte findet statt, wenn $P_m$ beim Durchgang durch $\xi$ vom Positiven zum Negativen geht. Man sieht also daraus, dass beim Uebergang von $\alpha$ zu $\beta$ in
\[P_m, \quad P_{m-1}\]
\emph{ein} Zeichenwechsel verloren geht, also muss bei dem gleichen Uebergang, und folglich auch bei dem Uebergang von $\xi$ zu $\eta$ in der Kette
\[P_{m-1}, \quad P_{m-2} \ldots P_0\]
\NFolio{1}{276}gleichfalls \emph{ein Zeichenwechsel verloren} gehen; daraus schliessen wir auf den Satz:

\emph{Zwischen zwei auf einander folgenden Wurzeln von $P_m=0$ liegt eine und nur eine Wurzel von $P_{m-1}=0$.}

\WSec{1}{88}{Zweites Beispiel.}{Zweites Beispiel.}
Als zweites Beispiel betrachten wir eine Gleichung, die wir der Kürze wegen die \emph{Säcular-Gleichung} nennen wollen, weil die Untersuchung der säcularen Störungen der Planeten zuerst auf sie geführt hat\footnote{Laplace, Histoire de l'Académie des Sciences 1772. Von neueren Werken kann man darüber vergleichen Dziobek, Theorie der Planetenbewegung, Leipzig 1888.}. Sie ist auch sonst wohl unter diesem Namen bekannt, kommt aber auch in vielen anderen Untersuchungen vor, z.\,B. bei der Bestimmung der Hauptaxen einer Fläche zweiten Grades, in der Theorie der kleinen Schwingungen; ihre allgemeine analytische Bedeutung liegt darin, dass sie eine besondere, die sogenannte orthogonale Transformation einer quadratischen Form in eine Summe von Quadraten liefert. Wir wollen hier die Gleichung nehmen, wie sie vorliegt, ohne Beziehung auf irgend eine Anwendung, und wollen sie nach unseren allgemeinen Sätzen discutiren.

Es sei $a_{i,k}$, wenn $i$ und $k$ die Reihe der Indices $1, 2, 3 \ldots n$ durchlaufen, irgend ein System reeller Grössen und
\Weq{}{1}{a_{i,k} = a_{k,i}}
vorausgesetzt. Wir betrachten die symmetrische Determinante
\Weq{}{2}{L_n(x) = \begin{vmatrix} a_{1,1}-x, & a_{1,2} & \ldots & a_{1,n} \\ a_{2,1}, & a_{2,2}-x & \ldots & a_{2,n} \\ \cdot & \cdot & \cdot & \cdot \\ a_{n,1}, & a_{n,2} & \ldots & a_{n,n}-x \end{vmatrix}}
die eine ganze rationale Function $n^{\text{ten}}$ Grades von $x$ ist, in der $x^n$ den Coëfficienten $(-1)^n$ hat. Die Gleichung $L_n(x)=0$ soll der Gegenstand unserer Betrachtung sein.

Wir bilden die mit abwechselnden Zeichen genommene Kette der Haupt-Unterdeterminanten
\Weq{e-1-88-3}{3}{L_n(x), \; -L_{n-1}(x), \; L_{n-2}(x) \ldots, \; (-1)^{n-1}L_1(x), \; (-1)^n,}
\NFolio{1}{277}und wollen nun nachweisen, dass, wenn wir die Voraussetzung hinzufügen, \emph{dass von den Grössen \Go{\Here-e-1-88-3}{(3)} keine zwei auf einander folgende zugleich verschwinden}, wir eine Sturm'sche Kette vor uns haben.

Es ist dies eine einfache Folgerung aus der Formel, die wir schon im \Go{\Here-s-1-82}{\S.\,82} zu einem ähnlichen Zwecke benutzt haben, und die wir so darstellen können:
\Weq{e-1-88-4}{4}{L_k S_k - T_k^2 = L_{k-1} L_{k+1},}
worin $S_k$ und $T_k$ ganze rationale Functionen von $x$ sind.

Wir haben nur zu zeigen, dass die Forderungen \Go{\Here-s-1-86}{\S.\,86}, 1. bis 4. befriedigt sind. Davon ist aber 1. in die Voraussetzung aufgenommen, 2. ist erfüllt, da das letzte Element gleich $\pm 1$ ist. Aus der Formel \Go{\Here-e-1-88-4}{(4)} folgt, dass, wenn $L_k=0$ ist, $L_{k-1}$ und $L_{k+1}$ entgegengesetzte Zeichen haben, dass also die Bedingung 3. erfüllt ist.

Es bleibt nur noch die Bedingung 4. übrig. Wenden wir aber die Formel \Go{\Here-e-1-88-4}{(4)} auf $k=n-1$ an, so lautet sie
\[\frac{\partial L_n}{\partial a_{n,n}} \cdot \frac{\partial L_n}{\partial a_{n-1,n-1}} - \left(\frac{\partial L_n}{\partial a_{n,n-1}}\right)^2 = L_n L_{n-2},\]
und daraus folgt, dass, wenn $L_n=0$ ist,
\[\frac{\partial L_n}{\partial a_{n,n}}, \quad \frac{\partial L_n}{\partial a_{n-1,n-1}}\]
\emph{gleiche Zeichen} haben; und ebenso kann man schliessen, dass alle Haupt-Unterdeterminanten von $L_n$
\[\frac{\partial L_n}{\partial a_{i,i}}\]
dasselbe Zeichen haben.

Nun ist aber die Derivirte von $L_n$ (vgl. \Go{\Here-s-1-22}{\S.\,22})
\[L_n'(x) = -\sum\limits_{1,\,n}^{i} \frac{\partial L_n}{\partial a_{i,i}},\]
und hat also für einen Werth $x$, für den $L_n(x)$ verschwindet, das entgegengesetzte Zeichen, wie $L_{n-1}$, was eben die Forderung 4. verlangt. Daraus folgt der Satz:

I. \emph{Sind $\alpha, \beta$ zwei reelle Werthe, $\alpha<\beta$, so ist die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen Wurzeln von $L_n(x)$ gleich dem Ueberschuss der Anzahl der Zeichenwechsel der Kette \Go{\Here-e-1-88-3}{(3)} für $x=\alpha$ über die Anzahl der Zeichenwechsel für $x=\beta$.}

Die höchste Potenz von $x$, die in $L_k(x)$ vorkommt, ist, wie schon oben bemerkt,
\[\Folio{1}{278}(-1)^k x^k,\]
und wenn der absolute Werth von $x$ hinlänglich gross ist, so wird das Vorzeichen dieses Gliedes über das Vorzeichen von $L_k(x)$ entscheiden. Nehmen wir also für $\alpha$ einen genügend grossen negativen, für $\beta$ einen genügend grossen positiven Werth, so finden in \Go{\Here-e-1-88-3}{(3)} für $x=\alpha$ lauter Zeichenwechsel, für $x=\beta$ lauter Zeichenfolgen statt. Es werden also $n$ Wurzeln zwischen $\alpha$ und $\beta$ liegen, und daraus folgt der Satz:

II. \emph{Die Gleichung $L_n(x)=0$ hat lauter reelle Wurzeln.}

Diese beiden Sätze sind aber nur von beschränkter Anwendbarkeit, so lange wir uns nicht von der Voraussetzung frei machen können, dass in der Kette der $L_k$ nicht zwei auf einander folgende Glieder zugleich verschwinden sollen. Von dieser Beschränkung können wir den Satz aber durch folgende einfache Ueberlegung befreien.

Nehmen wir an, für irgend einen Werth von $x$ verschwinde $L_k$, aber nicht $L_{k-1}$; wir können dann Grössen $a_{k+1,i}$, die in $L_k$ nicht vorkommen, so bestimmen, dass $L_{k+1}$ für diesen Werth von $x$ nicht verschwindet; denn es kann $L_{k+1}$ nicht identisch für alle $a_{k+1,i}$ verschwinden, weil es das Glied
\[-a_{k+1,k}^2 L_{k-1}\]
enthält [\Go{\Here-e-1-23-12}{\S.\,23, (12)}].

Hiernach können wir, wenn in der Kette
\Weq{e-1-88-5}{5}{L_n, \; -L_{n-1}, \; L_{n-2} \cdots \pm L_1, \; \mp 1}
einige auf einander folgende Glieder für irgend einen Werth von $x$ verschwinden, durch Abänderung der $a_{i,k}$ eine andere Reihe
\Weq{e-1-88-6}{6}{L_n', \; -L_{n-1}', \; L_{n-2}' \cdots \pm L_1', \; \mp 1}
ableiten, in der keine zwei auf einander folgenden Glieder für irgend einen Werth $x$ (des Intervalles $\alpha \ldots \beta$) verschwinden.

Zugleich können die $a_{i,k}'$, von denen die $L'$ abhängen, so angenommen werden, dass sie sich von den $a_{i,k}$ \emph{um weniger als eine beliebig gegebene Grösse $\omega$ unterscheiden}.

Wenn nun die Zahlen $\alpha, \beta$ so angenommen sind, dass in der Reihe \Go{\Here-e-1-88-5}{(5)} kein Glied für $x=\alpha$ oder $x=\beta$ verschwindet, so können wir $\omega$ so klein annehmen, dass entsprechende Glieder von \Go{\Here-e-1-88-5}{(5)} und \Go{\Here-e-1-88-6}{(6)} dasselbe Vorzeichen haben. Durch unseren Satz ist aber die Anzahl der Wurzeln von $L_n'=0$ zwischen $\alpha$ und $\beta$ durch die Zeichen der Reihe \Go{\Here-e-1-88-6}{(6)} bestimmt.

\NFolio{1}{279}Nun lässt sich andererseits wieder $\omega$ so klein annehmen, dass die Wurzeln von $L_n' = 0$ von denen von $L_n = 0$ beliebig wenig unterschieden sind (\Go{\Here-s-1-40}{\S.\,40}).

Es kann zwar eine Doppelwurzel von $L_n=0$ in zwei einfache Wurzeln von $L_n'=0$ übergehen; aber da $L_n'=0$ keine imaginären Wurzeln hat, so sind diese reell; und dasselbe findet statt, wenn $L_n=0$ mehrfache Wurzeln hat.

\emph{Hiernach behalten die Sätze I, II ihre Gültigkeit, wenn die Voraussetzung aufgegeben wird, dass in der Kette der $L_k$ keine auf einander folgenden Glieder verschwinden; nur müssen die mehrfachen Wurzeln dabei nach ihrer Vielfachheit gezählt werden.}

\WSec{1}{89}{Die Sturm'schen Functionen.}{Die Sturm’schen Functionen.}
Nach diesen besonderen Beispielen wenden wir uns zur Betrachtung des Verfahrens, durch das man in allen Fällen eine Sturm'sche Kette erhält\footnote{Sturm, Mém. sur la résolution des équations numériques. Mém. de l'académie de Paris. Sav. étrang. VI, 1835. Auszug in Bull. de Ferussac XI, 1829.}. Die Bildungsweise dieser Functionen ist principiell ausserordentlich einfach, wenn auch in der praktischen Ausführung meist nicht durchführbar.

Wir beschränken uns hier auf die Betrachtung von Gleichungen \emph{ohne mehrfache Wurzeln}, oder wir nehmen an, dass vor der Anwendung $f(x)$ von jedem gemeinschaftlichen Factor mit seiner Derivirten $f'(x)$ befreit sei.

Wenn wir dann
\Weq{}{1}{f_1(x) = f'(x)}
annehmen, so ist sicher die Bedingung \Go{\Here-s-1-86}{\S.\,86}, 4. befriedigt. Nun verfahren wir so, als ob es sich um die Aufsuchung des grössten gemeinschaftlichen Theilers von $f(x)$ und $f_1(x)$ handle, indem wir dabei jedesmal das Vorzeichen des Restes umkehren; wir bilden also durch Division die Gleichungen
\Weq{e-1-89-2}{2}{\begin{gathered}
f = q_1 f_1 - f_2\\
f_1 = q_2 f_2 - f_3\\
\cdots\cdots\\
f_{m-2} = q_{m-1} f_{m-1} - f_m,
\end{gathered}}
\NFolio{1}{280}worin die $q_1, q_2 \ldots q_{m-1}$ und ebenso die $f_1, f_2 \ldots f_m$ ganze rationale Functionen von $x$ sind; die Grade der Functionen $f, f_1, f_2, \ldots f_m$ \emph{nehmen ab} und man kann daher die Operation so weit fortsetzen, dass $f_m$ constant ist, oder wenigstens in dem betrachteten Intervall nicht mehr verschwindet. Dass $f_m$ nicht Null werden kann, ist eine Folge der Voraussetzung, dass $f$ und $f_1$ ohne gemeinsamen Theiler sind.

Dass man dann in der Reihe
\Weq{e-1-89-3}{3}{f,\, f_1,\, f_2 \ldots f_m}
wirklich eine Sturm'sche Kette hat, ergiebt sich unmittelbar, wenn man die Kriterien \Go{\Here-s-1-86}{\S.\,86}, 1. bis 4. durchgeht. Denn wenn zwei auf einander folgende der Functionen \Go{\Here-e-1-89-3}{(3)} zugleich verschwinden, so verschwinden nach \Go{\Here-e-1-89-2}{(2)} auch alle nachfolgenden, dies ist aber unmöglich, weil $f_m$ von Null verschieden ist.

Ist aber $f_\nu(x) = 0$, so folgt aus \Go{\Here-e-1-89-2}{(2)}
\[f_{\nu-1}(x) = -f_{\nu+1}(x),\]
womit alle die Forderungen des \Go{\Here-s-1-86}{\S.\,86} befriedigt sind.

Es ist, wie sich von selbst versteht, gestattet, die Functionen der Reihe \Go{\Here-e-1-89-3}{(3)} mit positiven, z.\,B. constanten Factoren zu multipliciren, ohne dass sie aufhören, eine Sturm'sche Kette zu bilden.

Für $n=2$ können wir demnach als die Sturm'schen Functionen folgende nehmen:
\[\begin{gathered}
f(x) = x^2 + a x + b\\
f_1(x) = 2x + a\\
f_2(x) = a^2 - 4b.
\end{gathered}\]

\WSec{1}{90}{Hermite's Lösung des Sturm'schen Problems.}{Hermite’s Lösung des Sturm’schen Problems.}
Ein anderer Weg zur Lösung des Sturm'schen Problems, der zu einfacheren Resultaten führt, wenigstens was die Durchführung der Rechnung im Einzelnen betrifft, ist von Hermite eingeschlagen, der an das Trägheitsgesetz der quadratischen Formen und die Tschirnhausen-Transformation anknüpft\footnote{Hermite, Remarques sur le théorème de M. Sturm. Comptes rendus der Pariser Akademie, T.\,36 (1853).}.

\NFolio{1}{281}Es sei
\Weq{}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
die vorgelegte Gleichung und
\Weq{}{2}{x_1,\, x_2 \ldots x_n}
ihre Wurzeln, die wir \emph{von einander verschieden} annehmen.

Wir benutzen die in \Go{\Here-s-1-68}{\S.\,68} definirten Functionen
\Weq{}{3}{f_0(x),\, f_1(x),\, f_2(x) \ldots f_{n-1}(x)}
und setzen wie dort, indem wir unter $t_0, t_1 \ldots t_{n-1}$ unabhängige Variable verstehen,
\Weq{}{4}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_1 f_{n-2}(x) + t_0 f_{n-1}(x).}

Es mögen $y_1, y_2 \ldots y_n$ die Werthe sein, die $y$ für $x = x_1, x_2 \ldots x_n$ annimmt.

Ist nun $\alpha$ ein beliebiger reeller Werth, so setzen wir
\Weq{}{5}{H_\alpha = (x_1-\alpha)y_1^2 + (x_2-\alpha)y_2^2 + \cdots + (x_n-\alpha)y_n^2.}

Dies ist eine quadratische Form der $n$ Variablen $t$, und wir wollen zunächst die Zahl ihrer negativen und positiven Glieder bestimmen. Ist $x_1$ eine reelle Wurzel, also auch $y_1$ reell, so ist das Quadrat $(x_1-\alpha)y_1^2$ positiv oder negativ, je nachdem $x_1$ grösser oder kleiner als $\alpha$ ist. Bilden aber $x_1, x_2$ ein imaginäres Paar, so sind auch $y_1, y_2$ conjugirt imaginär, und
\[(x_1-\alpha)y_1^2 + (x_2-\alpha)y_2^2\]
zerlegt sich in ein \emph{positives} und ein \emph{negatives} Quadrat. Dies ergiebt sich wie im \Go{\Here-s-1-79}{\S.\,79}, wenn man $y_1\sqrt{x_1-\alpha} = u+iv$, $y_2\sqrt{x_2-\alpha} = u-iv$ setzt.

Daraus folgt, dass die Anzahl $N_\alpha$ der negativen Quadrate in $H_\alpha$ gleich ist der Anzahl der imaginären Paare, vermehrt um die Anzahl der reellen Wurzeln, die kleiner als $\alpha$ sind.

Nehmen wir also eine zweite reelle Zahl $\beta > \alpha$, bilden die Function $H_\beta$ und bezeichnen mit $N_\beta$ die Anzahl ihrer negativen Quadrate, so ist die \emph{Differenz}
\[N_\beta - N_\alpha\]
\emph{gleich der Anzahl der reellen Wurzeln zwischen $\alpha$ und $\beta$.}

Man erhält also ein Mittel zur Bestimmung dieser Zahl, d.\,h. zur Lösung des Sturm'schen Problems, wenn man die Coëfficienten der Function $H_\alpha$ als Functionen der Coëfficienten von $f(x)$ und von $\alpha$ darstellt, und dann die Zahl $N_\alpha$ untersucht,

\NextFolio{1}{282}\WSec{1}{91}{Bestimmung der Hermite'schen Form $H$.}{Bestimmung der Hermite’schen Form H.}
Zur Bestimmung der Hermite'schen Form $H$ können wir die Mittel anwenden, die wir im VI. Abschnitt kennen gelernt haben. Wir haben im \Go{\Here-s-1-72}{\S.\,72} die Formel abgeleitet:
\Weq{e-1-91-1}{1}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1}.}

Mit Benutzung der Relationen
\[x f_0 = f_1 - a_1,\quad x f_1 = f_2 - a_2, \ldots x f_{n-1} = -a_n,\]
folgt hieraus
\Weq{e-1-91-2}{2}{\begin{aligned}
x y f^s &= E_{0,s} f_1 + E_{1,s} f_2 + \cdots + E_{n-2,s} f_{n-1}\\
&\quad - a_1 E_{0,s} - a_2 E_{1,s} - \cdots - a_n E_{n-1,s}.
\end{aligned}\Sic{1x65}}

Wir bestimmen also noch eine Functionenreihe $E_{-1,s}$ durch die Gleichung
\Weq{}{3}{a_0 E_{-1,s} + a_1 E_{0,s} + a_2 E_{1,s} + \cdots + a_n E_{n-1,s} = 0}
und erhalten dann aus \Go{\Here-e-1-91-1}{(1)} und \Go{\Here-e-1-91-2}{(2)}
\Weq{e-1-91-4}{4}{\begin{aligned}
(x-\alpha) y f_s &= (E_{-1,s} - \alpha E_{0,s}) f_0 + (E_{0,s} - \alpha E_{1,s}) f_1 + \cdots\\
&\quad + (E_{n-2,s} - \alpha E_{n-1,s}) f_{n-1}.
\end{aligned}}

Die Function $E_{-1,s}$ lässt sich aber durch die Relation [\Go{\Here-e-1-72-7}{\S.\,72. (7)}]
\[a_0 t_{n+s} + a_1 t_{n+s-1} + \cdots + a_n t_s = 0\]
ganz in der gleichen Weise ausdrücken, wie die übrigen $E$, so dass wir folgendes System von Formeln erhalten [\Go{\Here-e-1-72-9}{\S.\,72, (9)}]:
\Weq{}{5}{\begin{aligned}
E_{-1,s} &= a_0 t_{n+s} + a_1 t_{n+s-1} + \cdots + a_s t_n\\
&= -a_{s+1} t_{n-1} \cdots - a_n t_s\\
E_{0,s} &= a_0 t_{n+s-1} + a_1 t_{n+s-2} + \cdots + a_s t_{n-1}\\
&= -a_{s+1} t_{n-2} \cdots - a_n t_{s-1}\\
E_{1,s} &= a_0 t_{n+s-2} + a_1 t_{n+s-3} + \cdots + a_s t_{n-2}\\
&= -a_{s+1} t_{n-3} \cdots - a_n t_{s-2}\\
&\;\vdots\\
E_{s-1,s} &= a_0 t_n + a_1 t_{n-1} + \cdots + a_s t_{n-s}\\
&= -a_{s+1} t_{n-s-1} \cdots - a_n t_0\\
E_{s,s} &= a_0 t_{n-1} + a_1 t_{n-2} + \cdots + a_s t_{n-s-1}\\
E_{s+1,s} &= a_0 t_{n-2} + a_1 t_{n-3} + \cdots + a_s t_{n-s-2}\\
&\;\vdots\\
E_{n-1,s} &= a_0 t_s + a_1 t_{s-1} + \cdots + a_s t_0.
\end{aligned}}

\NFolio{1}{283}Führen wir ein zweites System von Variablen $\tau$ ein und setzen
\[z = \tau_{n-1} f_0 + \tau_{n-2} f_1 + \cdots + \tau_0 f_{n-1},\]
so ergiebt sich aus \Go{\Here-e-1-91-4}{(4)} mit Benutzung der Formeln [\Go{\Here-e-1-68-6}{\S.\,68, (6)}]
\[S(f_s) = (n-s)\,a_s\]
\Weq{e-1-91-6}{6}{\Tight \begin{aligned}
S[(x-\alpha)\,y\,z] &= n\,a_0 \sum\limits_{0,\,n-1}^{s} (E_{-1,s} - \alpha\,E_{0,s})\,\tau_{n-s-1} \\
&\quad + (n-1)\,a_1 \sum\limits_{0,\,n-1}^{s} (E_{0,s} - \alpha\,E_{1,s})\,\tau_{n-s-1} \\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
&\quad + a_{n-1} \sum\limits_{0,\,n-1}^{s} (E_{n-2,s} - \alpha\,E_{n-1,s})\,\tau_{n-s-1},
\end{aligned}}
und dies geht geradezu in die Function $H$ über, wenn wir $\tau = t$ setzen.

Nehmen wir als Beispiel den Fall $n = 3$, so ergiebt sich
\[\begin{aligned}
E_{-1,0} &= -a_1 t_2 - a_2 t_1 - a_3 t_0, & E_{0,0} &= a_0 t_2, \\
E_{-1,1} &= -a_2 t_2 - a_3 t_1, & E_{0,1} &= -a_2 t_1 - a_3 t_0, \\
E_{-1,2} &= -a_3 t_2, & E_{0,2} &= -a_3 t_1, \\
E_{1,0} &= a_0 t_1, & E_{2,0} &= a_0 t_0, \\
E_{1,1} &= a_0 t_2 + a_1 t_1, & E_{2,1} &= a_0 t_1 + a_1 t_0, \\
E_{1,2} &= -a_3 t_0, & E_{2,2} &= a_0 t_2 + a_1 t_1 + a_2 t_0,
\end{aligned}\]
und hieraus kann man die Coëfficienten der Form $H$ nach \Go{\Here-e-1-91-6}{(6)} leicht berechnen:
\[\begin{aligned}
H_{2,2} &= -a_0 (a_1 + 3 a_0 \alpha) \\
H_{1,1} &= -3 a_0 a_3 - a_1 a_2 - 2(a_1^2 - a_0 a_2)\alpha \\
H_{0,0} &= -a_2 a_3 + (2 a_1 a_3 - a_2^2)\alpha \\
H_{1,0} &= -2 a_1 a_3 + (3 a_0 a_3 - a_1 a_2)\alpha \\
H_{2,1} &= -2 a_0 (a_2 + a_1 \alpha) \\
H_{0,2} &= -a_0 (3 a_3 + a_2 \alpha).
\end{aligned}\]

\WSec{1}{92}{Die Determinante der Hermite'schen Form.}{Die Determinante der Hermite’schen Form.}
Für die Frage nach der Anzahl der negativen Quadrate der Form $H$ ist die Kenntniss ihrer Determinante von Wichtigkeit. Diese Determinante lässt sich allgemein auf folgende Art berechnen.

\NFolio{1}{284}Setzen wir
\[H = \sum\limits_{0,\,n-1}^{i} \sum\limits^{k} H_{i,k}\, t_i\, t_k,\]
so sind die Coëfficienten $H_{i,k}$, deren Determinante gebildet werden soll, durch die Formel \Go{\Here-e-1-91-6}{\S.\,91, (6)} gegeben. Es ist $H_{i,k}$ der Coëfficient von $t_i \tau_k$ in jener Formel, also
\[H_{i,k} = S(x-\alpha)\,f_{n-i-1}\,f_{n-k-1}.\]

Die Determinante aus diesen $n^2$ Grössen lässt sich aber nach dem Multiplicationssatz in die Form setzen:
\[\Delta =
\begin{vmatrix}
(x_1-\alpha)f_0(x_1), & (x_1-\alpha)f_1(x_1), & \dots & (x_1-\alpha)f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
(x_n-\alpha)f_0(x_n), & (x_n-\alpha)f_1(x_n), & \dots & (x_n-\alpha)f_{n-1}(x_n)
\end{vmatrix}
\times
\begin{vmatrix}
f_0(x_1), & f_1(x_1), & \dots & f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
f_0(x_n), & f_1(x_n), & \dots & f_{n-1}(x_n)
\end{vmatrix},\]
oder auch, da
\[a_0 (x_1-\alpha)(x_2-\alpha)\cdots(x_n-\alpha) = (-1)^n f(\alpha)\]
ist, in die Form
\[\frac{(-1)^n f(\alpha)}{a_0}
\begin{vmatrix}
f_0(x_1), & f_1(x_1) & \dots & f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
f_0(x_n), & f_1(x_n) & \dots & f_{n-1}(x_n)
\end{vmatrix}^2.\]

Die hier noch vorkommende Determinante der $f_k(x_i)$ ist das Product der beiden folgenden:
\[\begin{vmatrix}
a_0, & 0 & \dots & 0 \\
a_1, & a_0 & \dots & 0 \\
\cdots & \cdots & \cdots & \cdots \\
a_{n-1}, & a_{n-2} & \dots & a_0
\end{vmatrix}
\begin{vmatrix}
1, & x_1, & x_1^2 & \dots & x_1^{n-1} \\
1, & x_2, & x_2^2 & \dots & x_2^{n-1} \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
1, & x_n, & x_n^2 & \dots & x_n^{n-1}
\end{vmatrix}.\]

Das Quadrat dieses Productes ist aber, wenn $D$ die Discriminante der Function $f(x)$ bedeutet (\Go{\Here-s-1-46}{\S.\,46}), gleich $a_0^2 D$, so dass sich für $\Delta$ ergiebt
\Weq{}{1}{\Delta = (-1)^n a_0 f(\alpha)\, D.}

Da nach der Voraussetzung $D$ nicht verschwinden soll, so wird $\Delta$ also nur dann verschwinden, wenn für $\alpha$ eine der Wurzeln von $f(x) = 0$ gesetzt wird, und dies soll auch ausgeschlossen sein.

Bezeichnen wir eine Kette von Haupt-Unterdeterminanten von $\Delta$, mit der niedrigsten angefangen, mit
\[\Delta_1(\alpha),\ \Delta_2(\alpha), \dots, \Delta_n(\alpha) = \Delta,\]
\NFolio{1}{285}so ist nach \Go{\Here-s-1-83}{\S.\,83}, V. die Anzahl der Zeichenwechsel in
\Weq{e-1-92-2}{2}{1,\ \Delta_1(\alpha), \Delta_2(\alpha) \dots \Delta_n(\alpha)}
gleich der Anzahl $N_\alpha$ der negativen Quadrate in $H$, und wenn wir also die entsprechende Zahl $N_\beta$ in
\[1,\ \Delta_1(\beta), \Delta_2(\beta) \dots \Delta_n(\beta)\]
abzählen, so ist $N_\beta - N_\alpha$ die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen Wurzeln von $f(x)$.

Für die cubische Gleichung ergeben sich die Ausdrücke aus dem Schluss des vorigen Paragraphen. Wir bilden die Kette
\[a_0,\quad \frac{1}{a_0} H_{2,2},\quad \frac{1}{a_0}\left(H_{2,2} H_{1,1} - H_{1,2}^2\right),\quad \frac{1}{a_0} \Delta,\]
die offenbar dieselbe Anzahl von Zeichenwechseln hat wie \Go{\Here-e-1-92-2}{(2)}, und erhalten so die vier Functionen
\[\begin{aligned}
&a_0,\qquad -3 a_0 \alpha - a_1,\\
&2\alpha^2 a_0(a_1^2 - 3a_0 a_2) + \alpha(2a_1^3 + 9a_0^2a_3 - 7a_0a_1a_2)\\
&\quad + 3a_0a_1a_3 + a_1^2a_2 - 4a_0a_2^2,\qquad -f(\alpha)\,D.
\end{aligned}\]

Nehmen wir zur Probe $\alpha = -\infty$, $\beta = +\infty$, so erhalten wir, wenn noch $a_0 = 1$ gesetzt wird, die Zeichenbestimmung
\[\begin{aligned}
1, &\quad +1, \quad (a_1^2 - 3a_2), \quad D,\\
1, &\quad -1, \quad (a_1^2 - 3a_2), \quad -D.
\end{aligned}\]

Man muss bei der Abzählung beachten, dass, wenn $D$ positiv ist, $a_1^2 - 3a_2$ nicht negativ sein kann [\Go{\Here-e-1-47-8}{\S.\,47, (8)}].

\WSec{1}{93}{Grundzüge der Charakteristikentheorie.\footnote{Monatsberichte der Berliner Akademie, März und August 1869, Februar 1873, Februar 1878.}}{Grundzüge der Charakteristikentheorie.}
Die Sturm'schen Sätze werden in ausserordentlicher Weise durch die Charakteristikentheorie von Kronecker verallgemeinert, die dasselbe Ziel wie der Sturm'sche Satz für Gleichungssysteme mit beliebig vielen Veränderlichen verfolgt. Wir beschränken uns hier auf die Betrachtung des einfachsten Falles, den wir zur Einschliessung der complexen Wurzeln einer Gleichung anwenden wollen; auch bedienen wir uns hier uneingeschränkt
\NFolio{1}{286}der geometrischen Anschauung und der Bezeichnungsweise der Differentialrechnung.

Wir betrachten zunächst zwei reelle Functionen $\varphi(x,y)$, $\psi(x,y)$, und deuten die reellen Variablen $x, y$ als rechtwinklige Coordinaten in einer Ebene. Die Gleichungen
\Weq{}{1}{\varphi(x,y) = 0,\qquad \psi(x,y) = 0}
stellen dann zwei Curven dar, die wir kurz die Curve $\varphi$ und die Curve $\psi$ nennen. Wir nehmen zunächst an, diese Curven seien geschlossen und erstrecken sich nicht ins Unendliche. Wir nehmen ausserdem an, $\varphi$ sei im \emph{Inneren} der Curve $\varphi$ \emph{negativ}, im \emph{Aeusseren positiv}; ebenso $\psi$ im \emph{Inneren} von $\psi$ negativ, im \emph{Aeusseren} positiv.

Bezeichnen wir, wie die Fig.~6 zeigt, den Winkel, den die Normale $n$ in irgend einem Punkte von $\varphi$, in der Richtung, in der $\varphi$ wächst, also nach aussen gezogen, mit der Richtung der positiven $x$-Axe bildet, mit $\vartheta$, so ist, wenn $\varphi'(x)$ und $\varphi'(y)$ die partiellen Ableitungen von $\varphi$ sind, und die Quadratwurzel positiv genommen ist,
\[\cos\vartheta = \frac{\varphi'(x)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}},\qquad \sin\vartheta = \frac{\varphi'(y)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}}.\]

Ziehen wir die Tangente $t$ so, dass sie zu der eben bezeichneten Normale $n$ so liegt, wie die positive $y$-Axe zur positiven $x$-Axe und bezeichnen den Winkel, den sie mit der positiven $x$-Axe bildet, mit $\xi$, so ist
\[\cos\xi = -\frac{\varphi'(y)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}},\qquad \sin\xi = \frac{\varphi'(x)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}}.\]

Bezeichnen wir den Fortschritt auf $\varphi$ in der Richtung $t$ als den \emph{positiven} und sind $dx, dy$ die Projectionen dieses Fortschrittes, so sind $dx$ und $dy$ proportional und im Zeichen übereinstimmend mit $-\varphi'(y)$, $\varphi'(x)$, und wenn $\Phi$ eine beliebige andere Function ist, so ist
\[d\Phi = \Phi'(x)\,dx + \Phi'(y)\,dy\]
im Vorzeichen übereinstimmend mit der \emph{Functionaldeterminante}
\Weq{}{2}{[\varphi, \Phi] = \varphi'(x)\Phi'(y) - \varphi'(y)\Phi'(x).}

Bei der üblichen Annahme über die Coordinatenrichtung ist die positive Fortschrittsrichtung die, bei der das Innere der Fläche zur Linken liegt.

\NFolio{1}{287}Wenn nun die positive Fortschrittsrichtung auf $\varphi$ an einem
der Durchschnittspunkte der Curven $\varphi$, $\psi$ in das Innere von $\psi$
hineinführt, so ist $d\psi$, also auch die Functionaldeterminante
$[\varphi, \psi]$ negativ, und im entgegengesetzten Falle positiv (Fig.~7).
Wir nennen einen Schnittpunkt von $\varphi$ und $\psi$ einen
\emph{Austrittspunkt} $A(\varphi, \psi)$ oder einen Eintrittspunkt
$E(\varphi,\psi)$, je nachdem
die positive Fortschrittsrichtung von $\varphi$ aus dem Inneren von $\psi$
ins Aeussere oder vom Aeusseren ins Innere führt, und haben also den Satz:
\Weq{}{4}{\begin{array}{lll}
\text{an einem } A(\varphi, \psi) & \text{ist} & [\varphi, \psi] > 0 \\
\text{\dito}\ \ \text{\dito} & E(\varphi, \psi) & \text{\dito}\ \ [\varphi, \psi] < 0.
\end{array}}

\FigLine{\Fig{6}\hfil \Fig{7}}

Die Anzahl der $A(\varphi, \psi)$ ist ebenso gross, wie die der $E(\varphi, \psi)$;
und wenn wir $\varphi$ mit $\psi$ vertauschen, so gehen die $A(\varphi, \psi)$, $E(\varphi, \psi)$
in $E(\psi, \varphi)$ und $A(\psi, \varphi)$ über.

Die zwei Functionen $\varphi$, $\psi$ bestimmen in eindeutiger Weise
einen Flächenraum, der dadurch charakterisirt ist, dass in ihm
das Product $\varphi\psi$ negativ ist. Wir wollen ihn den \emph{Binnenraum
$(\varphi, \psi)$ oder} $(\psi, \varphi)$ nennen. In unserer Fig.~7 ist es die schraffirte
Fläche.

\WSec{1}{94}{Charakteristik eines Systems von drei Functionen.}{Charakteristik eines Systems von drei Functionen.}
Wir nehmen nun zu den beiden Functionen $\varphi$, $\psi$ eine dritte
$f(x, y)$ hinzu. Die durch die Gleichung $f = 0$ dargestellte
Curve, oder die Curve $f$ soll gleichfalls im Endlichen geschlossen
\NFolio{1}{288}sein, und wir wollen ausserdem noch annehmen, dass sie durch
keinen der Schnittpunkte von $\varphi$ und $\psi$ hindurchgeht.

Wir geben diesen drei Functionen eine bestimmte cyklische
Reihenfolge
\[f,\ \varphi,\ \psi,\]
so dass auf $\psi$ wieder $f$ folgen soll, und verbinden mit dieser
Reihenfolge eine bestimmte, etwa die positive Fortschrittsrichtung
auf jeder der drei Curven. Wir wollen festsetzen, dass mit der
umgekehrten Reihenfolge
\[f,\ \psi,\ \varphi\]
auf jeder der drei Curven die entgegengesetzte, also die negative,
Fortschrittsrichtung verbunden sei.

Wir durchlaufen nun, bei der ersten Reihenfolge, die Curve
$f$ in positivem Sinne, und achten auf die Schnittpunkte von $f$
und $\varphi$. Ein solcher soll ein Austrittspunkt $A(f; \varphi, \psi)$ genannt
werden, wenn die positive Richtung von $f$ aus dem Inneren des
Binnenraumes $(\varphi, \psi)$ in das Aeussere, und ein Eintrittspunkt
$E(f; \varphi, \psi)$, wenn er aus dem Aeusseren in das Innere führt.

\FigLine{\Fig{8}}

In der Fig.~8 sind die Punkte $a$ die Austrittspunkte, der Punkt
$e$ ein Eintrittspunkt.

Die Gesammtanzahl der Ein- und Austrittspunkte stimmt überein
mit der Anzahl der Schnittpunkte von $f$ und $\varphi$, und ist also, da
beide Curven geschlossen sind, eine \emph{gerade Zahl}. Ist $a$ die Anzahl
der Punkte $A(f; \varphi, \psi)$, $e$ die Anzahl der Punkte $E(f; \varphi, \psi)$, so
ist also auch $e - a$ eine gerade Zahl und
\[\tfrac{1}{2}(e - a) = k\]
eine ganze Zahl, die nach Kronecker die \Example{16}\emph{Charakteristik
des Functionensystems} $f$, $\varphi$, $\psi$ heisst. (Im Falle der Fig.~8
ist sie gleich $-1$).

Wenn wir die Functionen $f$, $\varphi$, $\psi$ cyklisch vertauschen, so
erhalten wir drei Bestimmungen für die Charakteristik, und wenn
wir die Reihenfolge umkehren und dabei nach der getroffenen
Vereinbarung auch die positiven Richtungen durch die negativen
ersetzen, drei weitere. Diese Bestimmungen sind, wenn wir jetzt
die Symbole $A(f; \varphi, \psi)$, $E(f; \varphi, \psi)$ zugleich als Bezeichnung
für die Anzahlen der betreffenden Punkte brauchen,
\[\Folio{1}{289}\begin{array}{ll}
1. & \tfrac{1}{2}\big[E(f; \varphi, \psi) - A(f; \varphi, \psi)\big], \\
2. & \tfrac{1}{2}\big[E(\varphi; \psi, f) - A(\varphi; \psi, f)\big], \\
3. & \tfrac{1}{2}\big[E(\psi; f, \varphi) - A(\psi; f, \varphi)\big], \\
4. & \tfrac{1}{2}\big[E(f; \psi, \varphi) - A(f; \psi, \varphi)\big], \\
5. & \tfrac{1}{2}\big[E(\psi; \varphi, f) - A(\psi; \varphi, f)\big], \\
6. & \tfrac{1}{2}\big[E(\varphi; f, \psi) - A(\varphi; f, \psi)\big],
\end{array}\]
\emph{und es gilt nun der fundamentale Satz, dass diese sechs Bestimmungen
dieselbe Zahl ergeben.}

Um ihn zu beweisen, durchlaufen wir die Curve $f$ in positivem
Sinne, und achten auf die sämmtlichen Schnittpunkte mit $\varphi$
und $\psi$. Der Weg längs der Curve $f$ wird dabei ebenso oft in
den Binnenraum $(\varphi, \psi)$ eintreten müssen, wie er aus ihm heraustritt,
weil er wieder in seinen Ausgangspunkt zurückkehren
muss. Die Curve $f$ tritt aber ein in den Punkten $E(f; \varphi, \psi)$
und $A(f; \psi, \varphi)$ und tritt aus in den Punkten $A(f; \varphi, \psi)$ und
$E(f; \psi, \varphi)$. Also ist
\[E(f; \varphi, \psi) + A(f; \psi, \varphi) = A(f; \varphi, \psi) + E(f; \psi, \varphi),\]
wodurch die Uebereinstimmung von 1. und 4. nachgewiesen ist.

\FigLine{\Fig{9}}

Wenn wir nun zweitens die Curve $\varphi$ in negativem Sinne
durchlaufen, und auf ihre Schnittpunkte mit $f$ achten, so ergiebt
sich, dass jeder Punkt $E(f; \varphi, \psi)$ zugleich ein Punkt $E(\varphi; f, \psi)$,
und jeder Punkt $A(f; \varphi, \psi)$ ein Punkt $A(\varphi; f, \psi)$ ist. Denn in
der Fig.~9, worin der Punkt $\alpha$ irgend einen der Schnittpunkte
von $f$ und $\varphi$ darstellt, ist dieser Punkt ein $E(f; \varphi, \psi)$ und
ein $E(\varphi; f, \psi)$, wenn $\psi$ in $\alpha$ positiv ist, und ein $A(f; \varphi, \psi)$ und
ein $A(\varphi; f, \psi)$, wenn $\psi$ in $\alpha$ negativ ist.

Daraus folgt die Uebereinstimmung von 1. mit 6. Es folgt
ferner durch nochmalige Anwendung des ersten Schlusses die
Uebereinstimmung von 6. mit 2. und dann durch Anwendung des
zweiten Schlusses die von 2. mit 5. und endlich des ersten die
von 5. mit 3., \emph{also die Uebereinstimmung aller sechs Ausdrücke.}

Man ist daher berechtigt, die so bestimmte Zahl schlechtweg
als die \emph{Charakteristik des Functionensystems} $(f, \varphi, \psi)$ zu
bezeichnen.

\NextFolio{1}{290}\WSec{1}{95}{Beziehung der Charakteristik zu den Schnittpunkten.}{Beziehung der Charakteristik zu den Schnittpunkten.}
Man hat nun zu beachten, dass die Bezeichnung der Schnittpunkte
zweier Curven als Ein- oder Austrittsstellen in \Go{\Here-s-1-93}{\S.\,93}
wesentlich verschieden ist von der in \Go{\Here-s-1-94}{\S.\,94}. Dort kam nur
die Beziehung der Punkte zu den beiden sich schneidenden
Curven in Betracht, während in \Go{\Here-s-1-94}{\S.\,94} noch die Beziehung zu
einer dritten Curve in Frage kam; dies ist in den gewählten
Bezeichnungen $E(\varphi, \psi)$, $A(\varphi, \psi)$ und
$E(f; \varphi, \psi)$, $A(f; \varphi, \psi)$ vollständig ausgedrückt. Nun müssen
wir aber genauer untersuchen, wie sich die beiden Bezeichnungsweisen
zu einander verhalten.

\FigLine{\Fig{10}}

Wir wählen der Deutlichkeit halber eine etwas einfachere
Figur als oben, die zugleich alle möglichen Verhältnisse veranschaulicht
(Fig.~10).

In einem Punkte $E(\varphi, \psi)$ tritt die $\varphi$-Curve in die Fläche
der Curve $\psi$ ein, d.\,h. es geht $\psi$ von positiven zu negativen
Werthen. Ist dann zugleich $f$ positiv, so ist dieser Punkt ein
$E(\varphi; \psi, f)$, wie der Punkt 1 in unserer Figur, ist aber $f$ negativ,
so ist es ein $A(\varphi; \psi, f)$, wie der Punkt 3. So haben wir:
\[\begin{array}{ll}
\text{Ein Punkt } E(\varphi, \psi) \text{ ist ein} & \\
\quad E(\varphi; \psi, f), \text{ wenn } f > 0, & \text{(Punkt 1 der Fig.~10)} \\
\quad A(\varphi; \psi, f), \text{ wenn } f < 0, & \text{(Punkt 3 der Fig.~10).} \\
\text{Ein Punkt } A(\varphi, \psi) \text{ ist ein} & \\
\quad E(\varphi; \psi, f), \text{ wenn } f < 0, & \text{(Punkt 2 der Fig.~10)} \\
\quad A(\varphi; \psi, f), \text{ wenn } f > 0, & \text{(Punkt 4 der Fig.~10).}
\end{array}\]

Nun ist in den Punkten $E(\varphi, \psi)$ die Functionaldeterminante
$[\varphi, \psi]$ negativ, in $A(\varphi, \psi)$ positiv (\Go{\Here-s-1-93}{\S.\,93}), und wir können
also das Bewiesene so zusammenfassen:

Es ist $E(\varphi; \psi, f)$ die Anzahl der Schnittpunkte von $\varphi$, $\psi$, in
denen $[\varphi, \psi]\, f < 0$,

$A(\varphi; \psi, f)$ die Anzahl der Schnittpunkte von $\varphi$, $\psi$, in
denen $[\varphi, \psi]\, f > 0$;
\NFolio{1}{291}also ist die Charakteristik gleich dem halben Ueberschuss der ersten Zahl über die zweite.

Diesem Satz können wir folgenden Ausdruck geben, wobei er von Grössenverhältnissen gänzlich unabhängig erscheint und nur von den Lagenverhältnissen der Curven und ihrer Schnittpunkte abhängt.

Unterscheiden wir die Schnittpunkte von $\varphi$, $\psi$, je nachdem sie Austrittspunkte $A(\varphi,\psi)$ oder Eintrittspunkte $E(\varphi,\psi)$ sind, durch das Zeichen $\alpha$ und $\varepsilon$, ebenso, je nachdem sie äussere oder innere Punkte zu der Curve $f$ sind, durch $\alpha$ und $\varepsilon$, geben dann den Punkten $\alpha,\varepsilon$ und $\varepsilon,\alpha$ den \emph{Charakter} $+1$, den Punkten $\alpha,\alpha$ und $\varepsilon,\varepsilon$ den \emph{Charakter} $-1$\footnote{Kronecker versteht unter Charakter eines Punktes etwas Anderes.}, so ist \emph{die Charakteristik des Functionensystems $(f,\varphi,\psi)$ gleich der halben Summe der Charaktere der sämmtlichen Schnittpunkte von} $\varphi,\psi$.

Die Sätze und Begriffsbestimmungen, die wir hier gegeben haben, bleiben unverändert bestehen, auch wenn die betrachteten Curven aus mehreren in sich geschlossenen Zügen bestehen; auch können Doppelpunkte bei den Curven vorhanden sein; es muss nur von jeder Fortschrittsrichtung auf einer der Curven völlig bestimmt sein, ob sie als positiv oder als negativ zu betrachten ist, d.\,h. es muss jedes Stück einer Curve $f$ oder $\varphi$ oder $\psi$ Flächentheile von einander trennen, in denen die Functionen $f$ oder $\varphi$ oder $\psi$ entgegengesetzte Vorzeichen haben.

Auszuschliessen sind nur die Fälle, in denen eine der Curven durch einen Doppelpunkt der anderen hindurchgeht, oder in denen die Curven einander berühren, oder in denen die drei Curven $f$, $\varphi$, $\psi$ durch \emph{einen} Punkt gehen; denn in diesen Fällen würde die Bestimmung eines Punktes als Eintrittspunkt oder Austrittspunkt zweifelhaft werden.

Erstrecken sich die Curven ins Unendliche, so muss man sie, um unsere Sätze anwendbar zu machen, durch willkürlich hinzugefügte Curvenstücke abschliessen, wie wir im nächsten Paragraphen sehen werden.

\NextFolio{1}{292}\WSec{1}{96}{Anwendung der Charakteristiken auf die Eingrenzung der complexen Wurzeln einer Gleichung.}{Anwendung der Charakteristiken auf die Eingrenzung der complexen Wurzeln einer Gleichung.}
Es sei jetzt
\[z = x + y i\]
eine complexe Veränderliche und
\Weq{e-1-96-1}{1}{F(z) = \varphi(x,y) + i\,\psi(x,y)}
eine ganze rationale Function von $z$ mit reellen oder complexen Coëfficienten, und darin $\varphi(x,y)$, $\psi(x,y)$ reelle Functionen der reellen Veränderlichen $x, y$. Wir setzen voraus, dass $F(z)$ und $F'(z)$ nicht zugleich verschwinden. $F(z)$ verschwindet nur in den Schnittpunkten der beiden Curven $\varphi$ und $\psi$. Die Ableitung von \Go{\Here-e-1-96-1}{(1)} ergiebt
\[F'(z) = \varphi'(x) + i\,\psi'(x) = -\,i\,\varphi'(y) + \psi'(y),\]
also
\Weq{}{2}{\varphi'(x) = \psi'(y), \quad \varphi'(y) = -\,\psi'(x),}
und folglich
\Weq{}{3}{\begin{aligned}
[\varphi,\psi] &= \varphi'(x)\,\psi'(y) - \varphi'(y)\,\psi'(x)\\
&= \varphi'(x)^2 + \varphi'(y)^2 = \psi'(x)^2 + \psi'(y)^2.
\end{aligned}}

Hieraus ergiebt sich, dass die Functionaldeterminante $[\varphi,\psi]$ niemals negativ wird und nur da verschwindet, wo $\varphi'(x)$ und $\varphi'(y)$, also auch $\psi'(x)$ und $\psi'(y)$ zugleich verschwinden.

Dies tritt aber nie in einem Schnittpunkte von $\varphi$ und $\psi$ ein, da sonst hier $F(z)$ und $F'(z)$ zugleich verschwinden würden. Die positive Fortschrittsrichtung ist in jedem Theil der Curve $\varphi$ oder $\psi$ völlig bestimmt durch das Vorzeichen der Function in den angrenzenden Flächentheilen; auch etwaige Doppelpunkte, in denen $\varphi$, $\varphi'(x)$ und $\varphi'(y)$ zugleich verschwinden, machen dabei keine Ausnahme.

Da die Functionaldeterminante $[\varphi,\psi]$ in allen Schnittpunkten der Curven $\varphi, \psi$ positiv ist, so sind alle diese Punkte Austrittspunkte $A(\varphi,\psi)$, und daraus folgt, dass die Curven $\varphi$ und $\psi$ nicht geschlossen sein können, sondern sich ins Unendliche erstrecken müssen, da sonst auf eine Austrittsstelle nothwendig eine Eintrittsstelle folgen müsste. Im Uebrigen bestimmen auch hier die Curven $\varphi, \psi$ einen Binnenraum, in dem das Product $\varphi\psi$ negativ ist.

\NFolio{1}{293}Wir fügen nun zu den beiden Functionen $\varphi, \psi$ eine dritte Function $f$ hinzu, die, gleich Null gesetzt, eine \emph{geschlossene Curve} darstellt, und bestimmen die Charakteristik des Functionensystems ganz in der früheren Weise, indem wir längs der Curve $f$ fortschreiten
\Weq{e-1-96-1-2}{1}{k = \tfrac{1}{2}\big[E(f;\varphi,\psi) - A(f;\varphi,\psi)\big] = \tfrac{1}{2}\big[E(f;\psi,\varphi) - A(f;\psi,\varphi)\big].}

So ist z.\,B. in der Fig.~11 die Charakteristik $k = 2$.

\FigLine{\Fig{11}\hfil \Fig{12}}

Um unsere Sätze anwenden zu können, müssen wir die Curven $\varphi, \psi$ irgendwie durch willkürlich hergestellte Verbindungen, die aber alle ausserhalb $f$ verlaufen sollen, zu geschlossenen machen. Die Charakteristik dieses Systems ist dann gleichfalls durch \Go{\Here-e-1-96-1-2}{(1)} bestimmt. Als Beispiel ergänzen wir die Fig.~11 durch Fig.~12, in der diese abschliessenden Verbindungen gezeichnet sind. Die so hinzugefügten Schnittpunkte können theils Austrittspunkte $A(\varphi,\psi)$, theils Eintrittspunkte $E(\varphi,\psi)$ sein. Wir wollen ihre Anzahlen mit
\[A'(\varphi,\psi), \quad E'(\varphi,\psi)\]
bezeichnen, während $A(\varphi,\psi)$ die Zahl der ursprünglich vorhandenen Schnittpunkte bedeutet. Immer muss jetzt
\Weq{e-1-96-2-2}{2}{A(\varphi,\psi) + A'(\varphi,\psi) = E'(\varphi,\psi)}
sein. Wir theilen die Punkte $A(\varphi,\psi)$ in zwei Gruppen $A_\alpha(\varphi,\psi)$, $A_\varepsilon(\varphi,\psi)$, von denen die ersten ausserhalb, die anderen innerhalb von $f$ liegen sollen. Dann haben wir folgende Charaktere der Schnittpunkte
\[\Folio{1}{294}\begin{aligned}
A_\alpha(\varphi,\psi) &\quad -1,\\
A_\varepsilon(\varphi,\psi) &\quad +1,\\
A'(\varphi,\psi) &\quad -1,\\
E'(\varphi,\psi) &\quad +1.
\end{aligned}\]

Der doppelte Werth der Charakteristik ist dann, wenn wir der Einfachheit halber die Bezeichnung $(\varphi,\psi)$ weglassen (\Go{\Here-s-1-95}{\S.\,95})
\Weq{}{3}{-A_\alpha + A_\varepsilon - A' + E' = 2k;}
dazu die Gleichung \Go{\Here-e-1-96-2-2}{(2)} addirt, ergiebt
\Weq{}{4}{k = A_\varepsilon,}
d.\,h. \emph{die Charakteristik ist gleich der Anzahl der im Inneren von $f$ gelegenen Schnittpunkte von $\varphi, \psi$.}

Damit haben wir also ein Mittel gefunden, um die Anzahl der Wurzeln der Gleichung
\[F(z) = 0,\]
deren geometrische Bilder im Inneren einer beliebig gegebenen Curve liegen, aus der Charakteristik zu bestimmen. Die willkürlich hinzugefügten äusseren Verbindungen spielen hierbei gar keine Rolle mehr und können vollständig unterdrückt werden.

\WSec{1}{97}{Bestimmung der Charakteristik.}{Bestimmung der Charakteristik.}
Um den im Vorigen bewiesenen Satz anwendbar zu machen, müssen wir noch zeigen, wie wir die Charakteristiken wirklich bestimmen können. Denken wir uns zu diesem Zweck die Curve $f$ so in Theilstrecken getheilt, dass in einer von ihnen nur ein Schnittpunkt mit der Curve $\varphi$ oder ein Schnittpunkt mit der Curve $\psi$ liegt, und bezeichnen wir mit $a$ (Fig.~13) den Anfang, mit $b$ das Ende einer solchen Strecke, mit $\xi$ den in ihr liegenden Schnittpunkt von $f$ mit $\varphi$, so wird der Punkt $\xi$ ein Punkt $E(f;\varphi,\psi)$ sein, wenn das Product $\varphi\psi$ in $a$ positiv ist, und ein Punkt $A(f;\varphi,\psi)$, wenn $\varphi\psi$ in $a$ negativ ist; und damit ist die
\NFolio{1}{295}Möglichkeit gegeben, aus den Vorzeichen der Functionen $\varphi, \psi$
in den Theilpunkten der Strecken die Charakteristik vollständig
zu bestimmen. Wie wir aber die Curve $f$ in solche Theilstrecken
eintheilen, das lehrt uns der Sturm'sche Lehrsatz. Wir denken
uns zu diesem Zweck $x$ und $y$ als Functionen einer Variablen $t$ dargestellt, die längs der Curve $f$ alle
reellen Werthe von $-\infty$ bis $+\infty$
(oder auch nur die Werthe eines
endlichen Intervalles) durchläuft. Dadurch gehen $\varphi$ und $\psi$ auch in Functionen der Variablen $t$ über und man
hat die Lage ihrer Wurzeln nur nach dem Sturm'schen Lehrsatz zu untersuchen.

\FigLine{\Fig{13}}

\FigLine{\Fig{14}}

Ist z.\,B. wie in Fig.~14 die Curve $f$ ein Kreis mit der
Gleichung
\[(x - \alpha)^2 + (y - \beta)^2 = \varrho^2,\]
so können wir setzen:
\[x - \alpha = \varrho\, \frac{1 - t^2}{1 + t^2},\]
\[\Tight y - \beta = \varrho\, \frac{2t}{1 + t^2},\]
und $t$ durchläuft einfach alle Werthe von $-\infty$ bis $+\infty$, während
der Punkt $x, y$ sich über den ganzen Kreis in positivem Sinne
bewegt. $\varphi$ und $\psi$ gehen, mit einer geeigneten Potenz von
$1 + t^2$ multiplicirt, in ganze rationale Functionen von $t$ über,
die die Anwendung des Sturm'schen Satzes gestatten.

\WSec{1}{98}{Gauss' erster Beweis des Fundamentalsatzes der Algebra.}{Gauss’ erster Beweis des Fundamentalsatzes der Algebra.}
Gauss hat für den Hauptsatz der Algebra, dass eine Gleichung
$n^{\text{ten}}$ Grades $n$ Wurzeln hat, drei verschiedene Beweise
gegeben. Der erste von diesen, der sich in seiner Doctordissertation findet, und den er später noch weiter ausgeführt und
anders dargestellt hat, beruht, wenn auch in anderer Einkleidung,
\NFolio{1}{296}auf dem Gedanken, der dem Charakteristikenbegriff zu Grunde
liegt\,\footnote{Gauss, Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel
secundi gradus resolvi posse (1799). Beiträge zur Theorie der algebraischen
Gleichungen (1849). Kronecker, Monatsberichte der Berliner Akademie,
21. Februar 1878.}. Wir schliessen daher diesen Abschnitt passend mit einer
Darlegung dieses Beweises.

Es sei also $z = x + yi$ und
\Weq{}{1}{F(z) = \varphi(x, y) + i\,\psi(x, y)}
eine ganze rationale Function von $z$ vom $n^{\text{ten}}$ Grade mit reellen
oder complexen Coëfficienten, in der $z^n$ den Coëfficienten 1 hat,
also
\Weq{}{2}{F(z) = z^n + a_1 z^{n-1} + a_2 z^{n-2} + \cdots + a_n.}

Wir setzen wieder voraus, dass $F(z)$ und $F'(z)$ keinen gemeinsamen Theiler haben, und der Beweis, dass $F(z)$ für $n$
Werthe von $z$ verschwindet, beruht nun darauf, dass, wenn wir
für $f$ einen Kreis von hinlänglich grossem Radius wählen, die
Charakteristik des Functionensystems $f, \varphi, \psi$ direct bestimmt
werden kann und sich gleich $n$ findet. Dann folgt nach \Go{\Here-s-1-96}{\S.\,96},
dass in dem so gewählten Kreise $n$ Punkte $z$ liegen, in denen
$F(z)$ verschwindet.

Wir bedienen uns der Polarcoordinaten, und setzen, da
$a_1, a_2, a_3 \dots a_n$ auch complex sein können
\[a_1 = p_1 e^{iq_1},\quad a_2 = p_2 e^{iq_2}, \dots a_n = p_n e^{iq_n}\]
\[\Tight z = R e^{i\vartheta},\]
worin $p_1, p_2, \dots p_n, R$ positiv sind und die Winkel $q_1, q_2, \dots q_n, \vartheta$
in irgend einem Intervall vom Umfang $2\pi$ gewählt werden können.
Hierdurch wird
\Weq{}{3}{\begin{aligned}
\varphi(x, y) &= R^n \cos n\vartheta + p_1 R^{n-1} \cos[(n-1)\vartheta + q_1] \\
&\quad + \cdots + p_n \cos q_n \\[4pt]
\psi(x, y) &= R^n \sin n\vartheta + p_1 R^{n-1} \sin[(n-1)\vartheta + q_1] \\
&\quad + \cdots + p_n \sin q_n,
\end{aligned}}
und wir bilden auch noch die nach $\vartheta$ genommenen Ableitungen
\Weq{}{4}{\Folio{1}{297}\begin{aligned}
\frac{d\varphi}{d\vartheta} &= -n R^n \sin n\vartheta - (n-1) p_1 R^{n-1} \sin[(n-1)\vartheta + q_1] \\
&\quad - \cdots - p_{n-1} \sin(\vartheta + q_{n-1}) \\[4pt]
\frac{d\psi}{d\vartheta} &= n R^n \cos n\vartheta + (n-1) p_1 R^{n-1} \cos[(n-1)\vartheta + q_1)] \\
&\quad + \cdots + p_{n-1} \cos(\vartheta + q_{n-1}).
\end{aligned}
\Sic{1x66}}

Wir theilen jetzt die Kreisperipherie mit dem Radius $R$ in
$4n$ Theile ein von der Winkelgrösse
\[2\omega = 2\,\frac{\pi}{4n},\]
indem wir bei $\vartheta = -\omega$ anfangen. Die Theilpunkte sind also
\[-\omega,\ \omega,\ 3\omega,\ 5\omega,\ \dots (8n - 3)\omega,\]
und die Intervalle mögen der Reihe nach mit $1, 2, 3 \dots 4n$
bezeichnet sein. Die Fig.~15 zeigt diese Eintheilung für $n = 3$.

\FigLine{\Fig{15}}

In den Intervallen
\[1, 3, 5 \dots (4n - 1)\]
ist $\cos n\vartheta$, absolut genommen, grösser als $1 : \sqrt{2}$, und
abwechselnd von positivem und negativem Vorzeichen. In den
Intervallen
\[2, 4, 6 \dots 4n\]
ist $\sin n\vartheta$ absolut grösser als $1 : \sqrt{2}$ und gleichfalls
abwechselnd von positivem und negativem Vorzeichen.

Man kann aber $R$ so gross annehmen, dass in den Intervallen
$1, 3, 5 \dots (4n - 1)$ das Vorzeichen von $\varphi$ und $\dfrac{d\psi}{d\vartheta}$ mit dem
von $\cos n\vartheta$, und in den Intervallen $2, 4, 6 \dots 4n$ das Vorzeichen
von $\psi$ und $\dfrac{d\varphi}{d\vartheta}$\Sic{1x67} mit dem von $\sin n\vartheta$ übereinstimmt.

Da also $\varphi$ in den Intervallen $2, 4, 6 \dots 4n$ sein Zeichen
ändert, so muss es in jedem dieser Intervalle durch Null gehen,
und da die Abgeleitete $\dfrac{d\varphi}{d\vartheta}$ ihr Zeichen nicht ändert, so kann
es nur \emph{einmal} in \emph{jedem} durch Null gehen.

\NFolio{1}{298}Ebenso ist zu schliessen, dass $\psi$ in jedem der Intervalle
$1, 3, 5 \dots 4n - 1$ einmal und nur einmal durch Null geht.
Wir haben also eine Eintheilung der Kreisperipherie, wie sie im
vorigen Paragraphen zur Bestimmung der Charakteristik verlangt
wurde, und da in den Theilpunkten $\omega,\Br  5\omega,\Br  9\omega \dots\Br  (4n - 3)\omega$\Sic{1x68}
das Product $\varphi\psi$ positiv ist, so kommen auf der Kreisperipherie
nur Punkte $E(f; \varphi, \psi)$ vor und ihre Anzahl ist $2n$; die Anzahl
der Wurzeln von $F(z)$ ist also gleich $n$, was zu beweisen war.

\UnitStart{c-1-9}{1}{Abschnitt 9. Abschätzung der Wurzeln.}{Band I, Abschnitt 9}
\NextFolio{1}{299}\ChapterHead{Neunter Abschnitt.}{Abschätzung der Wurzeln.}
\WSec{1}{99}{Das Budan-Fourier'sche Theorem.}{Das Budan-Fourier’sche Theorem.}
Die Functionen der Sturm'schen Ketten lösen zwar vollständig und ausnahmslos das Problem der Bestimmung der Anzahl der Wurzeln einer Gleichung zwischen gegebenen Grenzen; aber ihre wirkliche Berechnung ist meist schwierig und oft unausführbar. Man kennt eine Reihe von Sätzen zur \emph{Abschätzung} der Zahl der Wurzeln zwischen gegebenen Grenzen, die viel einfachere Regeln liefern, aber freilich auch die Frage nicht vollständig beantworten, sondern nur eine Maximalzahl geben, worüber die Anzahl der Wurzeln nicht hinausgehen kann. Diese Regeln sind oft für die Anwendung sehr nützlich und ausreichend, und sie dürfen daher hier nicht fehlen.

Wir betrachten zunächst ein Verfahren, das von Budan herrührt, dann aber von Fourier benutzt und erweitert wurde\footnote{Budan, Nouvelle methode pour la résolution des équations numériques, (1803 der Pariser Akademie vorgelegt). Fourier, Analyse des équations déterminées. Paris 1831. Ueber das Geschichtliche dieser Frage vergleiche man Lagrange, Traité de la résolution des équations, Note VIII (Werke Bd.~8).}.

Betrachten wir an Stelle einer Sturm'schen Kette die Reihe der Ableitungen einer reellen Function $f(x)$ vom $n^{\text{ten}}$ Grade
\Weq{e-1-99-1}{1}{f(x),\ f'(x),\ f''(x)\ .\ .\ .\ f^{(n)}(x),}
worin also $f^{(n)}(x)$ eine Constante ist, die wir von Null verschieden und positiv voraussetzen. Sie ist, von einem positiven Zahlenfactor abgesehen, der Coëfficient von $x^n$ in $f(x)$.

\NFolio{1}{300}Es seien wieder $\alpha$ und $\beta > \alpha$ zwei reelle Zahlen, die das Intervall $(\alpha, \beta)$ bestimmen, in dem die Anzahl der reellen Wurzeln von $f(x)$ gezählt werden sollen.

Wir wollen zunächst annehmen, dass in dem Intervall $(\alpha, \beta)$ nicht zwei Glieder der Reihe \Go{\Here-e-1-99-1}{(1)} zugleich verschwinden, und dass für $x = \alpha$, $x = \beta$ kein Glied der Reihe verschwindet.

Lassen wir nun $x$ von $\alpha$ bis $\beta$ stetig wachsen, so kann in der Vorzeichenfolge der Reihe \Go{\Here-e-1-99-1}{(1)} nur dann eine Aenderung eintreten, wenn eine der Functionen durch Null geht. Wenn $f^{(\nu)}(x)$ für $x = \xi$ durch Null geht, so geht $f^{(\nu)}(x)$, je nachdem $f^{(\nu+1)}(x)$ positiv oder negativ ist, von negativen zu positiven oder von positiven zu negativen Werthen über, und es geht also zwischen $f^{(\nu)}$ und $f^{(\nu+1)}$ beim Durchgang durch $\xi$ ein Zeichenwechsel verloren. Dies gilt auch, wenn $f^{(\nu)}$ die Function $f(x)$ selbst ist. Wenn aber $f^{(\nu)}$ eine der Derivirten ist, so geht ihr eine Function $f^{(\nu-1)}$ voran, und da $f^{(\nu-1)}$ nach Voraussetzung für $x = \xi$ nicht Null ist, und $f^{(\nu)}$ beim Durchgang durch $\xi$ sein Zeichen wechselt, so findet zwischen $f^{(\nu-1)}$ und $f^{(\nu)}$ beim Durchgang durch $\xi$ entweder ein Verlust oder ein Gewinn von einem Zeichenwechsel statt. Wenn also ein inneres Glied der Reihe \Go{\Here-e-1-99-1}{(1)} durch Null geht, so bleibt die Anzahl der Zeichenwechsel ungeändert, oder es gehen zwei Zeichenwechsel verloren.

Geht aber $f(x)$ selbst durch Null, so geht ein Zeichenwechsel verloren.

Daraus folgt das Theorem:

I. \emph{Die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen Wurzeln von $f(x)$ ist höchstens so gross, wie die Zahl der zwischen $\alpha$ und $\beta$ verlorenen Zeichenwechsel, und wenn sie kleiner ist, so ist der Unterschied eine gerade Zahl.}

Mit Benutzung einer Formel können wir auch sagen:

Ist $V(x)$ die Anzahl der Zeichenwechsel (Variationen), die die Reihe \Go{\Here-e-1-99-1}{(1)} für irgend einen Werth $x$ darbietet, so ist die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen Wurzeln von $f(x)$
\Weq{}{2}{V(\alpha) - V(\beta) - 2h,}
worin $h$ eine nicht negative ganze Zahl ist.

Der Beweis des Satzes I. bedarf noch einer Ergänzung für den Fall, dass in der Reihe \Go{\Here-e-1-99-1}{(1)} mehrere auf einander folgende Glieder zugleich verschwinden.

\NFolio{1}{301}Es mögen also für einen Werth $\xi$ von $x$ zwischen $\alpha$ und $\beta$ in der Reihe
\Weq{e-1-99-3}{3}{f^{(\nu)}(x),\ f^{(\nu+1)}(x),\ .\ .\ .\ f^{(\nu+\mu-1)}(x),\ f^{(\nu+\mu)}(x)}
alle Glieder, mit Ausnahme des letzten, verschwinden, und das letzte $f^{(\nu+\mu)}(x)$ möge etwa einen positiven Werth haben.

Wir grenzen um $\xi$ zwei Intervalle $\delta_1$, $\delta_2$ ab, so dass alle Werthe von $x$ im Intervall $\delta_1$ kleiner, im Intervall $\delta_2$ grösser als $\xi$ sind, und nehmen diese Intervalle so klein, dass die Functionen \Go{\Here-e-1-99-3}{(3)} ausser in $\xi$ darin nicht verschwinden, also auch $f^{(\nu+\mu)}(x)$ positiv bleibt.

Da nun, wenn $f^{(\nu+\mu)}(x)$ positiv ist, $f^{(\nu+\mu-1)}(x)$ mit $x$ zugleich wächst, so ist
\[\begin{array}{l}
f^{(\nu+\mu-1)}(x) \text{ in } \delta_1 \text{ negativ,} \\
\text{in } \delta_2 \text{ positiv.}
\end{array}\]

Daraus folgt, dass $f^{(\nu+\mu-2)}(x)$ in $\delta_1$ abnimmt, in $\delta_2$ wächst, also in beiden Intervallen positiv ist, und so schliessen wir weiter auf die Vorzeichenfolge in der Reihe \Go{\Here-e-1-99-3}{(3)}:
\Weq{e-1-99-4}{4}{\begin{array}{ccccccc}
& f^{(\nu)}(x), & f^{(\nu+1)}(x), & f^{(\nu+2)}(x), & \ldots & f^{(\nu+\mu-1)}(x), & f^{\nu+\mu}(x) \\[4pt]
\delta_1, & (-1)^\mu & -(-1)^\mu & (-1)^\mu & \ldots & - & + \\[2pt]
\delta_2, & + & + & + & & + & +
\end{array}\Sic{1x70}}
d.\,h. in der Reihe \Go{\Here-e-1-99-3}{(3)} werden beim Durchgang durch $\xi$ aus lauter Zeichenwechseln Zeichenfolgen, und es gehen in der Reihe \Go{\Here-e-1-99-3}{(3)} $\mu$ Zeichenwechsel verloren.

Ist $f^{(\nu+\mu)}(\xi)$ negativ, so sind alle Zeichen in \Go{\Here-e-1-99-4}{(4)} die entgegengesetzten, und der Schluss bleibt sonst derselbe.

Wenn nun $\nu = 0$, d.\,h. $f^{(\nu)}(x)$ die ursprüngliche Function $f(x)$ selbst ist, die dann in $\xi$ eine $(\mu+1)$fache Wurzel\Sic{1x69} hat, so findet also beim Durchgang durch $\xi$ auch in der Reihe \Go{\Here-e-1-99-1}{(1)} ein Verlust von $\mu$ Zeichenwechseln statt.

Ist aber $\nu > 0$ und die dem $f^{(\nu)}(x)$ vorangehende Function $f^{(\nu-1)}(x)$ von Null verschieden, so haben wir folgende Zeichen:

1. $\mu$ gerade:
\[\begin{array}{ll}
\text{a)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x), & \text{b)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x) \\[2pt]
\delta_1,\quad + \quad + & \quad - \quad + \\[2pt]
\delta_2.\quad + \quad + & \quad - \quad +
\end{array}\]

\NFolio{1}{302}2. $\mu$ ungerade:
\[\begin{array}{ll}
\text{a)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x), & \text{b)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x) \\[2pt]
\delta_1,\quad + \quad - & \quad - \quad - \\[2pt]
\delta_2,\quad + \quad + & \quad - \quad +
\end{array}\]

Es geht also bei geradem $\mu$ zwischen $f^{(\nu-1)}$ und $f^{(\nu)}$ kein Zeichenwechsel verloren, bei ungeradem $\mu$ geht ein Zeichenwechsel verloren oder es wird einer gewonnen. Es ist also der Verlust an Zeichenwechseln beim Durchgang durch $\xi$ in der Reihe
\Weq{}{5}{f^{(\nu-1)},\ f^{(\nu)},\ f^{(\nu+1)}\ .\ .\ .\ f^{(\nu+\mu)}}
bei geradem $\mu$ gleich $\mu$, bei ungeradem $\mu$ gleich $\mu \pm 1$, also immer eine \emph{gerade Zahl} und nie negativ.

Wir können diesen Ergebnissen einen übersichtlichen analytischen Ausdruck geben, der ihre Bedeutung besser erkennen lässt.

Wir bezeichnen mit $V(x)$ wie früher die Anzahl der Zeichenwechsel in der Reihe \Go{\Here-e-1-99-1}{(1)} für einen bestimmten Werth von $x$, jedoch mit der näheren Bestimmung, dass, wenn für einen Werth von $x$ einige der Glieder der Reihen verschwinden, diese bei Abzählung der Zeichenwechsel einfach übergangen werden. Wir können dann $V(x)$ als eine Function von $x$ auffassen, die sich aber nur um ganze Zahlen ändern kann, also unstetig ist für die Werthe von $x$, für welche einige Glieder der Reihe \Go{\Here-e-1-99-1}{(1)} verschwinden. Wir wollen dann mit $V(x-0)$ und $V(x+0)$ die Werthe der Function $V(x)$ unmittelbar vor und unmittelbar nach einer solchen Stelle bezeichnen. Dann zeigt die Betrachtung von \Go{\Here-e-1-99-4}{(4)}, dass in allen Fällen
\Weq{}{6}{V(\xi + 0) = V(\xi)}
ist, und dass, wenn $\xi$ eine $\mu$-fache Wurzel von $f(x)$ ist,
\Weq{}{7}{V(\xi - 0) = V(\xi) + \mu + 2h,}
worin $h$ eine nicht negative ganze Zahl ist.

Daraus ergiebt sich also, wenn wir zunächst daran festhalten, dass für $x = \alpha$ und $x = \beta$ keine der Functionen \Go{\Here-e-1-99-1}{(1)} verschwindet, dass $V(\alpha) - V(\beta)$ sich von der Summe aller Zahlen $\mu$, d.\,h. von der Anzahl der im Intervall $(\alpha, \beta)$ gelegenen Wurzeln, jede nach dem Grade ihrer Vielfachheit gerechnet, um eine gerade, nicht negative Zahl unterscheidet, \emph{und damit ist also das Theorem I von seiner Beschränkung befreit}.

\NFolio{1}{303}Wir können aber auch noch die Voraussetzung aufgeben, dass für $\alpha$ und
$\beta$ keine der Functionen \Go{\Here-e-1-99-1}{(1)} verschwindet, wenn $\alpha$ und $\beta$
nicht unter den Wurzeln von $f(x)$ vorkommen.

Denn dann ist unser Theorem anwendbar auf zwei Werthe, von denen der erste
etwas grösser als $\alpha$, der andere etwas kleiner als $\beta$ ist, und
die dieselben Wurzeln einschliessen, wie $\alpha$ und $\beta$; d.\,h. es
ist, wenn wir mit $\mathfrak{z}$ die Anzahl dieser Wurzeln bezeichnen
\[V(\alpha + 0) - V(\beta - 0) = \mathfrak{z} + 2h,\]
und da
\[V(\alpha + 0) = V(\alpha), \quad V(\beta - 0) = V(\beta) + 2h',\]
so folgt
\[V(\alpha) - V(\beta) = \mathfrak{z} + 2(h + h'),\]
was wieder der Ausdruck unseres Theorems ist.

Wenn aber $\alpha$ oder $\beta$ selbst zu den Wurzeln von $f(x)$ gehört,
dann ist unser Theorem nur dann richtig, \emph{wenn diese Grenzwerthe nicht mit
zum Intervall gezählt werden}.

Das Budan-Fourier'sche Theorem giebt zwar nicht, wie der Sturm'sche Satz, eine vollständig sichere Entscheidung über die
Zahl der Wurzeln in einem Intervall, es kann aber doch in manchen Fällen
den Sturm'schen Satz ersetzen; denn hat man das Intervall
$(\alpha, \beta)$ so weit eingeschränkt, dass \emph{kein} oder nur \emph{ein
Zeichenwechsel} von $\alpha$ bis $\beta$ verloren geht, so folgt mit
Sicherheit, dass im ersten Falle keine, im zweiten eine und nur eine
Wurzel im Intervall liegt.

Die Abgrenzung der Wurzeln kann also durch die Budan'sche Reihe nur dann
vollständig gegeben werden, wenn nicht beim Durchgang durch \emph{einen Werth}
$\xi$ gleichzeitig mehrere Zeichenwechsel verloren gehen. Dies Verhalten
kann, wie klein auch das Intervall $(\alpha, \beta)$ gewählt sein mag,
nicht mit Sicherheit erkannt werden, und man wird also, wenn nach einer
angemessenen Einengung des Intervalles die Abgrenzung nicht gelungen ist,
doch zu einem anderen Verfahren, in letzter Instanz zum
Sturm'schen Satze greifen müssen.

\NextFolio{1}{304}\WSec{1}{100}{Die Newton'sche Regel.}{Die Newton’sche Regel.}
Eine Ergänzung der vorstehenden Regel, die eine weitere Annäherung an
die genaue Festsetzung der Grenzen der Wurzeln gestattet, giebt die
jetzt zu besprechende, von Newton herrührende, aber erst von
Sylvester bewiesene Vorschrift\footnote{Newton,
Arithmetica universalis. Sylvester, Transactions of the
R. Irish Academy, t.\,24 (1871). Phil. Mag., 4.\,ser., t.\,31. Vgl. auch
Petersen, Theorie der algebr. Gleichungen. Kopenhagen 1878.}.

Es sei wieder
\Weq{}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
die zu untersuchende Gleichung. Wir setzen, indem wir mit $\Pi(m)$ wie
immer das Product $1\cdot 2\cdot 3 \ldots m$ und mit $f^{(\nu)}(x)$ die
$\nu^{\text{te}}$ Derivirte bezeichnen,
\Weq{e-1-100-2}{2}{f_\nu(x) = \frac{\Pi(n - \nu)}{\Pi(n)} f^{(\nu)}(x),}
\Weq{e-1-100-3}{3}{\Tight F_\nu(x) = f_\nu^2(x) - f_{\nu+1}(x) f_{\nu-1}(x),}
mit dem Zusatz, dass
\Weq{}{4}{F_0 = F = 1, \quad F_n = f_n^2,}
also, worauf es wesentlich ankommt, positiv sein sollen.

Für die Abgeleiteten der Functionen $f_\nu$, $F_\nu$ erhalten wir aus
\Go{\Here-e-1-100-2}{(2)} und \Go{\Here-e-1-100-3}{(3)}
\Weq{}{5}{f_\nu'(x) = (n - \nu) f_{\nu+1},}
\Weq{e-1-100-6}{6}{\Tight f_\nu F_\nu'(x) = (n - \nu - 1)(F_\nu f_{\nu+1} + F_{\nu+1} f_{\nu-1}).}

Da es auf die positiven Zahlenfactoren nicht ankommt, so können wir die
Budan'sche Reihe durch die Reihe der Functionen
\[f, f_1, f_2 \ldots f_n\]
ersetzen.

Die Newton'sche Regel macht nun von der Doppelreihe Gebrauch:
\Weq{e-1-100-7}{7}{\begin{array}{l}
f,\ f_1,\ f_2 \ldots f_n \\
F,\ F_1,\ F_2 \ldots F_n.
\end{array}}
\NFolio{1}{305}Wenn wir zwei auf einander folgende Glieder dieser Doppelreihe, wie
\[\begin{array}{l}
f_\nu,\ f_{\nu+1} \\
F_\nu,\ F_{\nu+1}
\end{array}\]
für einen Werth von $x$ betrachten, für den keine der vier Functionen
verschwindet, so sind in Bezug auf die Zeichenfolge die nachstehenden
Fälle möglich:
\[\text{a)}\quad
\begin{array}{c}+\ +\\+\ +\end{array},\
\begin{array}{c}+\ +\\-\ -\end{array},\
\begin{array}{c}-\ -\\+\ +\end{array},\
\begin{array}{c}-\ -\\-\ -\end{array},\quad PP,\]
\[\Tight \text{b)}\quad
\begin{array}{c}+\ -\\+\ -\end{array},\
\begin{array}{c}+\ -\\-\ +\end{array},\
\begin{array}{c}-\ +\\+\ -\end{array},\
\begin{array}{c}-\ +\\-\ +\end{array},\quad VV,\]
\[\Tight \text{c)}\quad
\begin{array}{c}+\ +\\+\ -\end{array},\
\begin{array}{c}+\ +\\-\ +\end{array},\
\begin{array}{c}-\ -\\+\ -\end{array},\
\begin{array}{c}-\ -\\-\ +\end{array},\quad PV,\]
\[\Tight \text{d)}\quad
\begin{array}{c}+\ -\\+\ +\end{array},\
\begin{array}{c}+\ -\\-\ -\end{array},\
\begin{array}{c}-\ +\\+\ +\end{array},\
\begin{array}{c}-\ +\\-\ -\end{array},\quad VP.\]

Dies Verhalten bezeichnen wir mit folgenden Ausdrücken und Symbolen:

a) Folge-Folge (Permanenz-Permanenz) $PP$,

b) Wechsel-Wechsel (Variation-Variation) $VV$,

c) Folge-Wechsel (Permanenz-Variation) $PV$,

d) Wechsel-Folge (Variation-Permanenz) $VP$.

Die zwei Sätze, die wir beweisen wollen, lauten:

II. \emph{Die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen
Wurzeln von $f(x)$ ist entweder genau so gross oder um eine gerade Zahl
kleiner, als die Zahl der beim Uebergang von $\alpha$ zu $\beta$ in der
Doppelreihe \Go{\Here-e-1-100-7}{(7)} verlorenen Wechsel-Folgen}.

III. \emph{Die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen
Wurzeln von $f(x)$ ist entweder genau so gross oder um eine gerade Zahl
kleiner, als die Zahl der beim Uebergang von $\alpha$ zu $\beta$ in der
Doppelreihe \Go{\Here-e-1-100-7}{(7)} gewonnenen Folge-Folgen}.

Von diesen beiden Sätzen, die nicht immer dieselbe obere Grenze für die
Zahl der Wurzeln geben, wird man den anwenden, der die niedrigste Grenze
giebt.

\NFolio{1}{306}Wir machen beim Beweis dieses Satzes die folgenden Voraussetzungen, von
denen wir uns zum Theil später wieder befreien werden.

1. $f(x)$ hat keine doppelten oder mehrfachen Wurzeln.

2. Von den Functionen $f_\nu(x)$ verschwinden nicht zwei benachbarte für
denselben Werth von $x$.

3. Auch von den Functionen $F_\nu(x)$ verschwinden nicht zwei benachbarte
für denselben Werth von $x$.

4. Eine Folge von 2. ist [nach Formel \Go{\Here-e-1-100-3}{(3)}], dass nicht $f_\nu(x)$ und
$F_\nu(x)$ für denselben Werth von $x$ verschwinden.

5. Für $x = \alpha$ und $x = \beta$ selbst soll keine der Functionen
$f_\nu$, $F_\nu$ verschwinden.

Der Beweis der Sätze II und III ist nun folgender:

Lassen wir $x$, stetig wachsend, von $\alpha$ bis $\beta$ gehen, so kann
eine Aenderung in der Zeichenfolge nur dann eintreten, wenn eine der
Functionen $f_\nu$ oder $F_\nu$ durch Null hindurchgeht, und es kommt nur
darauf an, den Effect zu untersuchen, den ein solcher Durchgang durch
Null in den verschiedenen Fällen hervorruft. Nehmen wir zunächst an, es
gehe eine der mittleren Functionen $f$, etwa $f_\nu$, durch Null, wobei
also $0 < \nu < n$. Je nachdem $f_{\nu+1}$ positiv oder negativ ist,
wird $f_\nu$ wachsen oder abnehmen. Es wird also im ersten Falle
$f_\nu(x - 0)$ negativ, $f_\nu(x + 0)$ positiv sein, und im zweiten
Falle umgekehrt; ausserdem folgt aus \Go{\Here-e-1-100-3}{(3)}, dass, wenn $f_\nu = 0$ ist,
$F_{\nu-1}$ und $F_{\nu+1}$ positiv sind, und dass $F_\nu$ das
entgegengesetzte Vorzeichen von $f_{\nu-1} f_{\nu+1}$ hat. Wir stellen
die hiernach bleibenden Möglichkeiten tabellarisch zusammen, lassen aber
in der Aufzählung solche Fälle weg, die durch gleichzeitige
Vorzeichenänderung der drei Functionen $f_{\nu-1}$, $f_\nu$,
$f_{\nu+1}$ aus den aufgeführten entstehen, da diese offenbar keine
verschiedenen Resultate ergeben. Es bleiben uns hiernach nur zwei
Fälle:
\[\begin{array}{|c|ccc|}
 & \nu-1, & \nu, & \nu+1 \\ \hline
f(x-0) & + & - & + \\
f(x+0) & + & + & + \\ \hline
F & + & - & +
\end{array}
\qquad
\begin{array}{|ccc|}
\nu-1, & \nu, & \nu+1 \\ \hline
- & - & + \\
- & + & + \\ \hline
+ & + & +
\end{array}.\]

In diesen Fällen ist also
\[\begin{array}{|c|cc|}
x-0 & VV, & VV \\
x+0 & PV, & PV
\end{array}
\qquad
\begin{array}{|cc|}
PP, & VP \\
VP, & PP
\end{array}.\]

\NFolio{1}{307}\emph{Es wird also weder ein $VP$ noch ein $PP$ verloren oder gewonnen.}

Wenn aber $f(x)$ selbst durch Null geht, so haben wir, wenn wir $f_1(x)$ positiv voraussetzen, was mit Rücksicht auf die vorher gemachte Bemerkung genügt,
\[\begin{array}{c|cc}
 & 0 & 1 \\ \hline
f(x-0) & - & + \\
f(x+0) & + & + \\ \hline
F & + & +
\end{array}
\text{.}\]

Es geht also hier ein $VP$ in ein $PP$ über, d.\,h. \emph{es wird ein $VP$ verloren, ein $PP$ gewonnen.}

Wenn endlich $F_\nu$ durch Null geht, wo natürlich $0 < \nu < n$ sein muss, so ist das Verhalten folgendes:

Wenn $F_\nu = 0$ ist, so müssen nothwendig $f_{\nu-1}$ und $f_{\nu+1}$ gleiche Vorzeichen haben, da sonst $F_\nu$ aus zwei positiven Gliedern bestehen würde, und nicht verschwinden könnte. Es ist ferner $F_\nu'(x)$ nach \Go{\Here-e-1-100-6}{(6)} vom selben Vorzeichen wie das Product $f_{\nu-1} f_\nu F_{\nu+1}$, und also hat $F_\nu(x-0)$ das entgegengesetzte, $F_\nu(x+0)$ das gleiche Vorzeichen, wie das Product.

Auch hier können wir in der Aufzählung die Fälle weglassen, die aus den aufgeführten durch gleichzeitige Zeichenänderung in allen drei Functionen $F_{\nu-1}, F_\nu, F_{\nu+1}$ entstehen, und es bleiben also folgende Fälle:
\[\begin{array}{c|ccc||ccc}
f & \nu-1, & \nu, & \nu+1 & \nu-1, & \nu, & \nu+1 \\
 & + & + & + & + & + & + \\ \hline
F(x-0) & + & - & + & - & - & + \\ \hline
F(x+0) & + & + & + & - & + & +
\end{array}\]
\[\Tight \begin{array}{c|ccc||ccc}
f & \nu-1, & \nu, & \nu+1 & \nu-1, & \nu, & \nu+1 \\
 & + & - & + & + & - & + \\ \hline
F(x-0) & + & + & + & - & + & + \\ \hline
F(x+0) & + & - & + & - & - & +
\end{array}
\text{.}\]

Die Zeichenwechsel sind in diesen vier Fällen:
\[\Folio{1}{308}\left|\begin{array}{c|cc|cc|cc|cc}
x-0 & PV, & PV & PP, & PV & VP, & VP & VV, & VP \\ \hline
x+0 & PP, & PP & PV, & PP & VV, & VV & VP, & VV
\end{array}\right|
\text{.}\]

Im ersten Falle werden zwei $PP$ \emph{gewonnen}, im zweiten und vierten Falle tritt keine Aenderung ein, im dritten Falle gehen zwei $VP$ \emph{verloren}.

Damit aber sind die Sätze II, III bewiesen.

Die Voraussetzungen 2., 3., dass von den Functionen $f_\nu$ und $F_\nu$ nicht zwei benachbarte für dasselbe $x$ verschwinden sollen, können wir aufgeben. Denn wenn wir an der ersten Voraussetzung festhalten, dass keine mehrfachen Wurzeln vorhanden sind, so können wir dem Coëfficienten $a_\nu$ so kleine Aenderungen ertheilen, dass erstens die Voraussetzungen 2., 3. befriedigt sind, und zweitens die zwischen $\alpha$ und $\beta$ gelegenen Wurzeln sich so wenig ändern, dass keine von ihnen aus dem Intervall heraustritt. Da die Wurzeln nur einzeln vorkommen, so können dabei auch nicht reelle Wurzeln in imaginäre übergehen.

Ob der Satz bei richtiger Zählung der mehrfachen Wurzeln auch noch im Falle mehrfacher Wurzeln gültig bleibt, mag dahin gestellt bleiben.

\WSec{1}{101}{Der Cartesische Lehrsatz.}{Der Cartesische Lehrsatz.}
Der Cartesische Lehrsatz, der auch nach Harriot\footnote{Harriot, Artis analyticae praxis ad aequationes algebraicas resolvendas 1631. Gauss' Werke, Bd.~III, S.~67. Lagrange, l. c.} benannt wird, giebt eine Regel zur Abschätzung der Zahl der positiven Wurzeln. Wir können ihn einfach als speciellen Fall des Budan'schen Theorems betrachten, indem wir $\alpha = 0$ und $\beta = \infty$ oder wenigstens so gross annehmen, dass die Functionen
\Weq{e-1-101-1}{1}{f(x), f'(x), f''(x) \ldots f^{(n)}(x)}
für $x > \beta$ alle dasselbe Zeichen haben. Dies Zeichen stimmt überein mit dem Zeichen des Coëfficienten der höchsten Potenz von $x$ in $f(x)$ und kann positiv angenommen werden.

Ist
\[f(x) = a_0 x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n,\]
\NFolio{1}{309}so erhalten die Functionen \Go{\Here-e-1-101-1}{(1)}, von positiven Zahlenfactoren abgesehen, für $x = 0$ die Werthe
\Weq{}{2}{a_n, a_{n-1}, a_{n-2} \ldots a_0,}
und daraus ergiebt sich also das Theorem:

IV. \emph{Die Anzahl der positiven Wurzeln der Gleichung $f(x) = 0$ ist gleich oder um eine gerade Zahl kleiner, als die Anzahl der Zeichenwechsel in der Reihe der Coëfficienten von $f(x)$, wobei etwa verschwindende Coëfficienten einfach zu übergehen sind und die Wurzel $x = 0$, wenn sie vorhanden ist, nicht mitzählt.}

Um auch die Anzahl der negativen Wurzeln abzuschätzen, kann man entweder das Budan-Fourier'sche Theorem auf das Intervall $(-\infty, 0)$ anwenden, oder man ersetzt $x$ durch $-x$, d.\,h. man ändert die Vorzeichen von $a_1, a_3, a_5 \ldots$ und wendet dann das Theorem IV. an.

In ähnlicher Weise wollen wir das Newton'sche Kriterium des \Go{\Here-s-1-100}{\S.\,100} specialisiren.

Wir bemerken dazu, dass
\[f_\nu(0) = \frac{\Pi(n-\nu)\,\Pi(\nu)}{\Pi(n)}\, a_{n-\nu},\]
und folglich
\[F_\nu(0) = \frac{\Pi(\nu)\,\Pi(\nu-1)\,\Pi(n-\nu)\,\Pi(n-\nu-1)}{\Pi(n)\,\Pi(n)}\left[\nu(n-\nu)\,a_{n-\nu}^2 - (\nu+1)(n-\nu+1)\,a_{n-\nu-1}\,a_{n-\nu+1}\right]\]
wird, dass ferner die Reihe der $f_\nu(x)$ für $x = +\infty$ \emph{nur Zeichenfolgen}, für $x = -\infty$ nur Zeichenwechsel darbietet.

Wenn wir also
\Weq{}{3}{A_\nu = \nu(n-\nu)\,a_\nu^2 - (\nu+1)(n-\nu+1)\,a_{\nu-1}\,a_{\nu+1},}
\[\Tight A_0 = 1, \quad A_n = 1,\]
setzen, so dass $A_\nu$, von einem positiven Factor abgesehen, mit $F_{n-\nu}(0)$ übereinstimmt, so folgt, dass für $x = 0$ die Doppelreihe \Go{\Here-e-1-100-7}{(7), \S.\,100}, in umgekehrter Ordnung geschrieben, den Vorzeichen nach übereinstimmt mit
\Weq{e-1-101-4}{4}{\begin{array}{c}
a_0,\ a_1,\ a_2 \ldots a_n \\
A_0,\ A_1,\ A_2 \ldots A_n.
\end{array}}

Beim Uebergang zu $x = +\infty$ sind in der Reihe $f(x), f_1(x) \ldots f_n(x)$ alle Zeichenwechsel und beim Uebergang zu
\NFolio{1}{310}$x = -\infty$ alle Zeichenfolgen verloren gegangen, also in der Doppelreihe der $f_\nu, F_\nu$ für $x = +\infty$ alle $VP$, für $x = -\infty$ alle $PP$.

Danach können wir nach \Go{\Here-s-1-100}{\S.\,100}, II, III folgende beiden Theoreme aussprechen:

V. \emph{Die Zahl der positiven Wurzeln von $f(x)$ ist so gross oder um eine gerade Zahl kleiner als die Zahl der Wechsel-Folgen in der Doppelreihe \Go{\Here-e-1-101-4}{(4)}.}

VI. \emph{Die Zahl der negativen Wurzeln von $f(x)$ ist so gross oder um eine gerade Zahl kleiner als die Zahl der Folge-Folgen in der Doppelreihe} \Go{\Here-e-1-101-4}{(4)}.

Die Summe der Anzahlen der $VP$ und der $PP$ ist aber gleich der Anzahl der Zeichenfolgen in der einfachen Reihe
\Weq{e-1-101-5}{5}{A_0, A_1, A_2 \ldots A_n,}
und wir können also V. und VI. in den einen Satz zusammenfassen:

VII. \emph{Die Anzahl aller reeller Wurzeln von $f(x)$ ist so gross oder um eine gerade Zahl kleiner als die Zahl der Zeichenfolgen in der Reihe} \Go{\Here-e-1-101-5}{(5)}.

Die Gesammtanzahl der Zeichenwechsel und Zeichenfolgen in der Reihe \Go{\Here-e-1-101-5}{(5)} ist so gross, wie die Zahl aller reellen und imaginären Wurzeln zusammengenommen, nämlich $n$. Denn der Fall, dass in der Reihe \Go{\Here-e-1-101-5}{(5)} einige Glieder verschwinden, ist hier auszunehmen. Da überdies das erste und letzte Glied der Reihe \Go{\Here-e-1-101-5}{(5)} dasselbe Vorzeichen haben, so ist die Anzahl der Zeichenwechsel in dieser Reihe eine gerade Zahl. Wir können also zu VII., ohne damit etwas Neues zu sagen, noch das Theorem hinzufügen:

VIII. \emph{Die Anzahl der imaginären Wurzeln von $f(x)$ ist mindestens gleich der Anzahl der Zeichenwechsel in der Reihe} \Go{\Here-e-1-101-5}{(5)}.

In der Fassung der beiden letzten Sätze ist es gleichgültig, ob einige der Coëfficienten $a_1, a_2 \ldots a_n$ verschwinden, wenn nur keines der $A_\nu$ Null ist.

Bei der cubischen Gleichung
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
ist
\[A_1 = 2(a_1^2 - 3a_0a_2)\]
\[\Tight A_2 = 2(a_2^2 - 3a_1a_3),\]
\NFolio{1}{311}und in der Reihe
\[1,\ A_1,\ A_2,\ 1\]
kommen also zwei Zeichenwechsel vor, wenn von den beiden Grössen $A_1$, $A_2$ eine oder auch beide negativ sind, und in diesen Fällen hat also die Gleichung \emph{zwei imaginäre Wurzeln}. Sind aber $A_1$ und $A_2$ positiv, so ist die Entscheidung aus diesem Satze allein nicht zu treffen; es ist dann nöthig, noch die Grösse
\[B = 9\,a_0\,a_3 - a_1\,a_2\]
in Betracht zu ziehen und das Zeichen von
\[3\,D = A_1\,A_2 - B^2\]
zu untersuchen (\Go{\Here-s-1-62}{\S.\,62}).

Im Falle der biquadratischen Gleichungen hat man die drei Ausdrücke zu betrachten:
\[\begin{aligned}
A_1 &= 3\,a_1^2 - 8\,a_0\,a_2,\\
A_2 &= 4\,a_2^2 - 9\,a_1\,a_3,\\
A_3 &= 3\,a_3^2 - 8\,a_2\,a_4.
\end{aligned}\]

Sind die Zeichen der Reihe nach $-+-$, so hat man vier imaginäre Wurzeln. Sind die Zeichen alle drei positiv, so können vier oder zwei oder keine imaginäre Wurzeln vorhanden sein; in allen anderen Fällen hat man zwei oder vier imaginäre Wurzeln.

\WSec{1}{102}{Das Jacobi'sche Kriterium.}{Das Jacobi’sche Kriterium.}
Um die Anzahl der Wurzeln abzuschätzen, die zwischen zwei Grenzen $\alpha$, $\beta$ liegen, hat Jacobi ein Kriterium aus dem Cartesischen Lehrsatz abgeleitet. Wenn nämlich
\Weq{}{1}{f(x) = 0}
die vorgelegte Gleichung $n^{\text{ten}}$ Grades ist, von der entschieden werden soll, wie viele Wurzeln sie zwischen den beiden Grenzen $\alpha$, $\beta$ hat, so setzt Jacobi\footnote{Observatiunculae ad theoriam aequationum algebraicarum pertinentes. Crelle's Journal, Bd.~13. Gesammelte Werke, Bd.~III.}
\Weq{}{2}{y = \frac{x-\alpha}{\beta-x},\qquad x = \frac{\alpha+\beta y}{1+y}}
und bildet nun die Gleichung
\Weq{}{3}{\Folio{1}{312}(1+y)^n f\left(\frac{\alpha+\beta y}{1+y}\right) = \varphi(y) = b_0\,y^n + b_1\,y^{n-1} + \cdots + b_n,}
worin die $b_0$, $b_1 \ldots b_n$ ganze homogene Functionen $n^{\text{ten}}$ Grades von $\alpha$ und $\beta$ und lineare Functionen der Coëfficienten von $f(x)$ sind. Wenn nun $x$ von $\alpha$ bis $\beta$ wächst, so geht $y$, gleichfalls wachsend, von $0$ bis $\infty$. So viele Wurzeln also $f(x)$ zwischen $\alpha$ und $\beta$ hat, genau so viele positive Wurzeln hat $\varphi(y)$.

Es folgt also aus dem Cartesischen Satz:

IX. \emph{Die Anzahl der Wurzeln von $f(x)$ zwischen $\alpha$ und $\beta$ ist so gross oder um eine gerade Zahl kleiner, wie die Anzahl der Zeichenwechsel in der Reihe}
\[b_0,\ b_1,\ b_2 \ldots b_n.\]

Während also bei dem Budan'schen Theorem die Vorzeichenwechsel in \emph{zwei Werthreihen} abzuzählen und zu vergleichen sind, verlangt das Jacobi'sche Kriterium nur die Abzählung der Vorzeichenwechsel in \emph{einer Werthreihe}.

Auf dieselbe Weise lässt sich auch die Newton'sche Regel umgestalten, wenn man die Grössen
\[B_\nu = \nu(n-\nu)\,b_\nu^2 - (\nu+1)(n-\nu+1)\,b_{\nu-1}\,b_{\nu+1}\]
in Betracht zieht, und man erhält so den Satz:

X. \emph{Die Anzahl der Wurzeln von $f(x)$ zwischen $\alpha$ und $\beta$ ist so gross oder um eine gerade Zahl kleiner, wie die Zahl der Wechselfolgen in der Doppelreihe}
\[\begin{aligned}
&b_0,\ b_1,\ b_2 \ldots b_n,\\
&B_0,\ B_1,\ B_2 \ldots B_n.
\end{aligned}\]

\WSec{1}{103}{Klein's geometrische Vergleichung der verschiedenen Kriterien.}{Klein’s geometrische Vergleichung der verschiedenen Kriterien.}
Um die Tragweite der verschiedenen Kriterien unter einander zu vergleichen, hat Klein eine geometrische Interpretation angewandt, die wir jetzt besprechen wollen. Wenn man nicht mit Räumen von mehr Dimensionen operiren und damit die geometrische Anschauung verlieren will, muss man sich hierbei
\NFolio{1}{313}auf die ersten Fälle beschränken, und wir beginnen also mit den quadratischen Gleichungen
\Weq{e-1-103-1}{1}{x^2 + a\,x + b = 0.}

Sehen wir $a$ und $b$ als rechtwinklige Coordinaten in einer Ebene an, so ist jeder Punkt dieser Ebene das Bild einer und nur einer quadratischen Gleichung, und umgekehrt hat jede quadratische Gleichung mit reellen Coëfficienten einen Punkt der Ebene zum Bilde.

Die Gleichung
\Weq{}{2}{a^2 - 4\,b = 0}
stellt eine Parabel dar, auf der die Bilder der Gleichungen mit gleichen Wurzeln liegen. Die inneren Punkte, d.\,h. die in der Höhlung der Parabel liegenden, stellen die Gleichungen mit imaginären Wurzeln, die äusseren Punkte die Gleichungen mit reellen Wurzeln dar.

Wir bilden nun nach \Go{\Here-s-1-89}{\S.\,89} die Sturm'sche Kette
\Weq{e-1-103-3}{3}{x^2 + a\,x + b,\quad 2\,x + a,\quad a^2 - 4\,b}
und untersuchen die Zeichenwechsel. Ist $x$ constant und $a$, $b$ variabel, so ist
\[x^2 + a\,x + b = 0\]
die Gleichung der Parabeltangente in dem Punkte
\[a = -2\,x,\quad b = x^2,\]
und zwar ist $x^2 + a\,x + b$ positiv in dem Theil der Ebene, der zugleich die Parabel enthält.

Durch diese Tangente und durch die Parabel wird die Ebene in vier Felder getheilt, in denen in der Reihe \Go{\Here-e-1-103-3}{(3)}, wie in der Fig.~16 (a. f. S.) angedeutet ist, 0, 1, 2 Zeichenwechsel vorkommen.

Wenn man also $x = \alpha$ und $x = \beta$ setzt, so erhält man zwei solche Tangenten und eine Eintheilung der Ebene in vier Felder, worin die repräsentirenden Punkte für solche Gleichungen liegen, die zwischen $\alpha$ und $\beta$ keine, eine oder zwei Wurzeln haben. In der Fig.~17 sind diese vier Felder durch die betreffenden Ziffern gekennzeichnet.

Es ist der Unterschied zwischen solchen Punkten, von denen aus keine, eine oder zwei Tangenten an die Parabel gezogen werden können, die ihren Berührungspunkt zwischen $\alpha$ und $\beta$ haben. Die Fig.~17 also giebt die genaue und vollständige Unterscheidung der verschiedenen Fälle.

\NFolio{1}{314}Vergleichen wir nun hiermit den Budan'schen Satz, so haben wir die drei Functionen $f(x)$, $f'(x)$, $f''(x)$, also
\Weq{e-1-103-4}{4}{x^2 + a\,x + b,\quad 2\,x + a,\quad 1}
in Bezug auf die Zeichenwechsel zu untersuchen.

\FigLine{\Fig{16}\hfil \Fig{17}}

Die beiden geraden Linien
\[x^2 + a\,x + b = 0,\quad 2\,x + a = 0\]
theilen die Ebene in drei Felder, in denen die Reihe \Go{\Here-e-1-103-4}{(4)} die in der Fig.~18 angedeuteten Zeichenwechsel bietet.

\FigLine{\Fig{18}\hfil \Fig{19}}

Nehmen wir wieder zwei Werthe $x = \alpha$ und $x = \beta$, so ergeben sich sechs Felder, in denen der Verlust an Zeichenwechseln in der Fig.~19 angegeben ist. In den mit 0 und 1 bezeichneten
\NFolio{1}{315}Feldern giebt also der Verlust an Zeichenwechseln die richtige Anzahl von
Wurzeln. In dem Felde 2 dagegen ist die Entscheidung zwischen zwei und
keiner Wurzel nicht getroffen.

Nehmen wir nun das Jacobi'sche Kriterium (\Go{\Here-s-1-102}{\S.\,102}). Danach
müssen wir, um die Anzahl der zwischen $\alpha$ und $\beta$ gelegenen
Wurzeln abzuschätzen, die Gleichung \Go{\Here-e-1-103-1}{(1)} erst transformiren auf
\[(\alpha+\beta y)^2+a(\alpha+\beta y)(1+y)+b(1+y)^2=0\]
oder
\[\begin{aligned}
&(\beta^2+a\beta+b)y^2+(2\alpha\beta+a(\alpha+\beta)+2b)y\\
&\quad{}+(\alpha^2+a\alpha+b)=0,
\end{aligned}\]
und es ist nun die Anzahl der Zeichenwechsel in den drei Functionen
\[\begin{aligned}
&\beta^2+a\beta+b\\
&2\alpha\beta+a(\alpha+\beta)+2b\\
&\alpha^2+a\alpha+b
\end{aligned}\]
abzuzählen. Der erste und der dritte dieser Ausdrücke stellen, gleich Null
gesetzt, die beiden vorhin betrachteten Parabeltangenten dar. Der mittlere,
$2\alpha\beta+a(\alpha+\beta)+2b$, verschwindet für $a=-2\alpha$,
$b=\alpha^2$ und für $a=-2\beta$, $b=\beta^2$ stellt also die
Verbindungslinie der beiden Punkte $\alpha$, $\beta$ dar, und zwar so,
dass er auf der Seite, die den Schnittpunkt der beiden Tangenten enthält,
negativ wird [in diesem Schnittpunkte selbst ist er gleich
$-(\beta-\alpha)^2$].

\FigLine{\Fig{20}}

Wir erhalten hier fünf Felder mit keinem, einem oder zwei
Zeichenwechseln, wie die Fig.~20 angiebt.

Man sieht hieraus, dass diese Figur die Unentschiedenheit auf einen viel
kleineren Raum beschränkt als die vorige. Von diesem Gesichtspunkte aus
erscheint es also nicht gerechtfertigt, wenn Jacobi dem
Budan-Fourier'schen Kriterium vor dem seinigen so entschieden
den Vorzug giebt\footnote{Vgl. F.\ Klein, Geometrisches zur
Abzählung der reellen Wurzeln einer algebraischen Gleichung in
Dyck's Catalog mathematischer Modelle (München 1892).}.

\NextFolio{1}{316}\WSec{1}{104}{Bestimmung einer oberen Grenze für die Wurzeln.}{Bestimmung einer oberen Grenze für die Wurzeln.}
Wir haben schon im dritten Abschnitt von dem Satze Gebrauch gemacht, dass
man immer eine positive Zahl finden kann, die grösser ist als die
absoluten Werthe sämmtlicher Wurzeln einer gegebenen Gleichung. Es kommt
aber jetzt darauf an, eine möglichst einfache und zugleich möglichst
genaue Bestimmung einer solchen oberen Grenze zu geben.

Wir betrachten zunächst nur die reellen Wurzeln, und suchen also eine
positive Zahl, die grösser ist als die grösste positive Wurzel einer
gegebenen Gleichung $f(x)=0$.

Eine solche Bestimmung giebt uns das Budan'sche Theorem.

Nehmen wir den Coëfficienten der höchsten Potenz von $x$ in $f(x)$
gleich 1 (oder wenigstens positiv) an, so kann man die positive Zahl
$\alpha$ immer so gross annehmen, dass
\Weq{e-1-104-1}{1}{f(\alpha),\ f'(\alpha),\ f''(\alpha)\ldots f^{(n)}(\alpha)}
alle positiv werden. Dann geht in der Reihe der Functionen
\[f(x),\ f'(x),\ f''(x)\ldots f^{(n)}(x)\]
zwischen $x=\alpha$ und $x=\infty$ kein Zeichenwechsel mehr verloren, und
es kann also auch nach dem Theorem I keine Wurzel von $f(x)$ zwischen
$\alpha$ und $\infty$ liegen.

Will man aus dem gleichen Satze für die negativen Wurzeln eine untere
Grenze haben, so nehme man die positive Zahl $\beta$ so an, dass
\Weq{}{2}{(-1)^n f(-\beta),\ (-1)^{n-1} f'(-\beta),\ \ldots f^{(n)}(-\beta)}
alle positiv werden, dann hat die Gleichung $f(x)=0$ sicher keine
negative Wurzel unter $-\beta$.

Diese Bestimmung der Grenzen rührt schon von Newton her.

Eine andere Bestimmung einer oberen Grenze, die für die Rechnung
einfacher ist, hat Laguerre angegeben\footnote{Laguerre,
Nouvelles Annales d.\ math., 2.\ ser., t.\ XIX, 1880. Journal de math.,
3.\ ser., t.\ IX, 1883.}.

Er benutzt statt der Ableitungen $f(x), f'(x), f''(x)\ldots$ die
Functionen $f_0(x),\Br  f_1(x),\Br  f_2(x),\Br  \ldots\Br  f_{n-1}(x)$, die uns schon mehrfach,
\NFolio{1}{317}besonders in der Tschirnhausen-Transformation gute Dienste
geleistet haben.

Wir haben diese Functionen im \Go{\Here-s-1-4}{\S.\,4} definirt durch
\[\begin{aligned}
f_0(x) &= 1\\
f_1(x) &= x+a_1\\
f_2(x) &= x^2+a_1x+a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
f_{n-1}(x) &= x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1}\\
f(x)=f_n(x) &= x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n.
\end{aligned}\]
und dafür die Recursionsformel aufgestellt
\[f_\nu(x)-xf_{\nu-1}(x)=a_\nu.\]

Man hat nun, wie schon an der angeführten Stelle gezeigt ist,
\Weq{e-1-104-3}{3}{f(x)=(x-\alpha)\left[x^{n-1}f_0(\alpha)+x^{n-2}f_1(\alpha)+\cdots+f_{n-1}(\alpha)\right]+f(\alpha).}

Der Anblick dieser Formel zeigt, dass, wenn $\alpha$ eine Zahl ist, die
die Functionen
\Weq{e-1-104-4}{4}{f_0(\alpha),\ f_1(\alpha),\ f_2(\alpha)\ldots f_{n-1}(\alpha),\ f(\alpha)}
positiv macht, kein positives $x$ grösser als $\alpha$ existiren kann,
was $f(x)$ zu Null macht, da dann auf der rechten Seite von \Go{\Here-e-1-104-3}{(3)} lauter
positive Glieder stehen.

Wenn also ein positives $\alpha$ so bestimmt ist, dass die Functionen
\Go{\Here-e-1-104-4}{(4)} alle positiv sind, so ist dies eine obere Grenze für die positiven
Wurzeln von $f(x)$.

Ebenso erhält man eine untere Grenze $-\beta$ für die negativen Wurzeln,
wenn man die positive Grösse $\beta$ so bestimmt, dass
\Weq{}{5}{f_0(-\beta),\ -f_1(-\beta),\ f_2(-\beta),\ \ldots (-1)^n f(-\beta)}
alle positiv werden.

Diese Bestimmung der Grenzen ist zwar in der Rechnung einfacher zu
handhaben, giebt aber doch unter Umständen minder genaue Grenzen als
die Newton'sche Bestimmung.

Wenn man nämlich \Go{\Here-e-1-104-3}{(3)} fortgesetzt nach $x$ differentiirt und dann
$x=\alpha$ setzt, so erhält man unter der Voraussetzung, dass die
Grössen \Go{\Here-e-1-104-4}{(4)} alle positiv sind, für die Derivirten $f'(x)f''(x)\ldots$\Sic{1x71}
Ausdrücke, die für $x=\alpha$ aus lauter positiven Gliedern bestehen.
Wenn also die Ausdrücke \Go{\Here-e-1-104-4}{(4)} positiv sind, so sind nothwendiger Weise
auch die Derivirten \Go{\Here-e-1-104-1}{(1)} alle positiv, während das Umgekehrte nicht
nothwendig der Fall ist.

\NFolio{1}{318}Um eine obere Grenze für den absoluten Werth der imaginären Wurzeln, der
auch für den Fall complexer Coëfficienten noch gültig ist, zu finden,
betrachten wir die Function
\[f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\]
worin die Coëfficienten $a_1, a_2\ldots a_n$ reell oder imaginär sind.
Wir bezeichnen den absoluten Werth einer complexen Grösse $a$ wie früher
durch $|a|$ und haben dann, wenn wir annehmen, der absolute Werth von
$x$ sei grösser als 1,
\[\left| a_1+\frac{a_2}{x}+\cdots+\frac{a_n}{x^{n-1}} \right| <
|a_1|+|a_2|+\cdots+|a_n|=\alpha.\]

Nehmen wir also $x$ so an, dass sein absoluter Werth grösser ist als
jede der beiden Zahlen 1 und $\alpha$, so kann der Ausdruck
\[x^{1-n}f(x)=x+a_1+\frac{a_2}{x}+\cdots+\frac{a_n}{x^{n-1}}\]
nicht verschwinden, da der absolute Werth von $x$ grösser ist als der
absolute Werth der Summe aller übrigen Glieder der rechten Seite.

Wenn wir also, je nachdem $\alpha$ grösser oder kleiner als 1 ist, einen
Kreis mit dem Radius $\alpha$ oder 1 um den Nullpunkt als Mittelpunkt
legen, so liegen ausserhalb dieses Kreises gewiss keine Wurzeln von
$f(x)$ mehr.

\WSec{1}{105}{Abschätzung der imaginären Wurzeln.}{Abschätzung der imaginären Wurzeln.}
Wir haben im \Go{\Here-s-1-96}{\S.\,96} gesehen, wie wir aus der Charakteristik eines
gewissen Curvensystems die genaue Anzahl der complexen Wurzeln einer
Gleichung bestimmen können, die im Inneren einer geschlossenen Curve
liegen. Auch dies Kennzeichen lässt sich vereinfachen, wenn man nicht
mehr die genaue Anzahl der Wurzeln, sondern nur eine obere Grenze für
diese Zahl finden will, was in vielen Fällen auch zur genauen
Bestimmung ausreicht.

Es sei also wie in \Go{\Here-s-1-96}{\S.\,96}
\Weq{}{1}{F(x)=\varphi(x,y)+i\psi(x,y)\Sic{1x72}}
eine reelle oder complexe Function des complexen Arguments
\NFolio{1}{319}$z = x + yi$, darin seien $\varphi$ und $\psi$ reelle Functionen von $x$ und
$y$, und es werde nun eine geschlossene Curve $f$ gezeichnet. Wir haben dann
den Satz:

XI. \emph{Wenn die Curve $f$ durch die Curve $\varphi$ in $2m$ Segmente
getheilt wird, in denen $\varphi$ abwechselnd positiv und negativ ist, so ist
die Zahl der innerhalb $f$ liegenden Wurzeln von $F(z)$ höchstens gleich $m$;
und dasselbe gilt auch, wenn $f$ durch $\psi$ in $2m$ solcher Segmente
getheilt wird.}

Der Satz ist eine unmittelbare Folge des Charakteristikensatzes II,
\Go{\Here-s-1-96}{\S.\,96}\Sic{1x73}; denn danach ist
\[k = \tfrac{1}{2}[E(f;\varphi,\psi) - A(f;\varphi,\psi)];\]
und wenn nun die Curve $f$ von der $\varphi$-Curve in $2m$ Punkten
geschnitten wird, so ist
\[m = \tfrac{1}{2}[E(f;\varphi,\psi) + A(f;\varphi,\psi)],\]
also
\[k = m - A(f;\varphi,\psi).\]

Darin ist aber nach dem erwähnten Satze $k$ gleich der Anzahl der im Inneren
von $f$ liegenden Wurzeln von $F$, und $A(f;\varphi,\psi)$ ist eine
jedenfalls nicht negative Zahl. Ganz ebenso kann man mit der Formel
\[k = \tfrac{1}{2}[E(f;\psi,\varphi) - A(f;\psi,\varphi)]\]
verfahren.

\WSec{1}{106}{Das Theorem von Rolle.}{Das Theorem von Rolle.}
Wenn die Gleichung $f(x) = 0$ zwei reelle Wurzeln $\alpha$ und $\beta$ hat,
von denen die erste eine $a$-fache, die zweite eine $b$-fache ist, so können
wir
\Weq{e-1-106-1}{1}{f(x) = (x - \alpha)^a (x - \beta)^b f_1(x)}
setzen.

Ist nun $\alpha < \beta$ und liegt zwischen $\alpha$ und $\beta$ keine
Wurzel von $f(x) = 0$, so wird $f(x)$ und $f_1(x)$ in diesem ganzen
Intervall ein unverändertes Vorzeichen haben. Bilden wir von \Go{\Here-e-1-106-1}{(1)} die
Ableitung, so ergiebt sich
\Weq{e-1-106-2}{2}{\Folio{1}{320}\dfrac{(x-\alpha)(x-\beta)f'(x)}{f(x)} = a(x-\beta) + b(x-\alpha) + (x-\alpha)(x-\beta)\dfrac{f_1'(x)}{f_1(x)}.}

Die rechte Seite dieses Ausdruckes wird für $x = \alpha$ negativ, nämlich
$a(\alpha - \beta)$, und für $x = \beta$ positiv, nämlich $b(\beta - \alpha)$,
und muss also, während $x$ von $\alpha$ bis $\beta$ geht, einmal, oder
allgemeiner eine ungerade Anzahl von Malen durch Null gehen. Auf der linken
Seite von \Go{\Here-e-1-106-2}{(2)} haben $(x-\alpha)(x-\beta)$ und $f(x)$ ein unverändertes
Vorzeichen, und also muss $f'(x)$ eine ungerade Anzahl von Malen durch Null
gehen. Daraus folgt das Rolle'sche Theorem:

XII. \emph{Sind $\alpha$ und $\beta$ zwei auf einander folgende Wurzeln
von $f(x) = 0$, so liegen zwischen $\alpha$ und $\beta$ (ohne die Grenzen
mitzurechnen) Wurzeln von $f'(x) = 0$ in ungerader Anzahl, also mindestens
eine}.

Wichtige Folgerungen ergeben sich hieraus für den Fall, dass die Gleichung
$f(x) = 0$ \emph{nur reelle Wurzeln} hat. Sind diese der Grösse nach geordnet
$\alpha, \beta, \gamma, \dots$, und ist $\alpha$ eine $a$-fache, $\beta$ eine
$b$-fache, $\gamma$ eine $c$-fache etc. Wurzel, so hat $f'(x) = 0$ in
$\alpha$ eine $(a-1)$-fache, in $\beta$ eine $(b-1)$-fache, in $\gamma$ eine
$(c-1)$-fache Wurzel und zwischen $\alpha$ und $\beta$, zwischen $\beta$ und
$\gamma$ u.\,s.\,f. je mindestens eine reelle Wurzel. Die Gesammtzahl dieser
Wurzeln ist aber
\[a + b + c + \cdots - 1 = n - 1,\]
und da $f'(x)$ vom $(n-1)^{\text{ten}}$ Grade ist, so wird diese
Minimalzahl auch nicht überschritten. Daraus folgt der Satz:

XIII. \emph{Hat $f(x) = 0$ nur reelle Wurzeln, so hat auch
$f'(x) = 0$ nur reelle Wurzeln, und von diesen sind die, die nicht
mit mehrfachen Wurzeln von $f(x)$ zusammenfallen, einfache Wurzeln, die von
den Wurzeln von $f(x)$ getrennt werden.}

Wenn wir dies Theorem wiederholt anwenden, so können wir es
folgendermaassen verallgemeinern:

XIV. \emph{Hat $f(x)$ nur reelle Wurzeln, so haben auch $f'(x), f''(x),
f'''(x) \dots$ nur reelle Wurzeln. Hat eine dieser Functionen $f^{(\nu)}(x)$
eine $a$-fache Wurzel $\alpha$, und ist $a > 1$, so ist $\alpha$ eine
$(a+\nu)$-fache Wurzel von $f(x)$.}

\NFolio{1}{321}Diese Sätze werden wesentlich verallgemeinert, wenn man eine lineare
Transformation darauf anwendet\footnote{Laguerre, Nouvelles
Annales de Mathématiques, 2.\,Sér., Vol.~19, 1880.}.

Dies wird leichter ausgeführt, wenn man die homogene Schreibweise anwendet,
also unter $f(x,y)$ eine ganze homogene Function $n^{\text{ten}}$ Grades
versteht. Bildet man für einen beliebigen Werth $\xi:\eta$ die Polaren
dieser Function (\Go{\Here-s-1-60}{\S.\,60}):
\[P_1(x,\xi) = \frac{1}{n}\{\xi f'(x) + \eta f'(y)\}\]
\Weq{}{3}{\Tight P_2(x,\xi) = \frac{1}{n(n-1)}\{\xi^2 f''(x,x) + 2\xi\eta f''(x,y) + \eta^2 f''(y,y)\}}
\[\Tight P_3(x,\xi) = \frac{1}{n(n-1)(n-2)}\{\xi^3 f'''(x,x,x) + 3\xi^2\eta f'''(x,x,y) + 3\xi\eta^2 f'''(x,y,y) + \eta^3 f'''(y,y,y)\}\]
\[\Tight \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\]
so bleiben diese Functionen ungeändert, wenn man $\xi, \eta$ und $x, y$
gleichzeitig durch eine lineare Transformation umformt und für $f$ und
seine Ableitungen die entsprechenden transformirten Functionen setzt. In
Bezug auf die Realität der Wurzeln wird durch eine reelle lineare
Transformation nichts geändert. Nun lässt sich aber, wenn $\xi, \eta$ reell
sind, die reelle lineare Substitution so bestimmen, dass die transformirten
Werthe $\xi' = 1$, $\eta' = 0$ werden, und dadurch gehen, wenn man noch
$y = 1$ setzt, die Polaren in die Derivirten der Function $f(x)$ nach $x$
über (abgesehen von Zahlenfactoren).

\emph{Daraus folgt, dass in den Sätzen XIII, XIV die Derivirten $f'(x), f''(x)
\dots$ durch die Polaren $P_1(x,\xi), P_2(x,\xi) \dots$ für ein beliebiges,
reelles $\xi, \eta$ ersetzt werden können.}

Wir machen hiervon die Anwendung auf die Gleichung, die man erhält, wenn
man die $(n-2)^{\text{te}}$ Polare gleich Null setzt:
\Weq{e-1-106-4}{4}{x^2 f''(\xi,\xi) + 2xy f''(\xi,\eta) + y^2 f''(\eta,\eta) = 0.}

Hat $f(x,y) = 0$, wie wir voraussetzen, nur reelle Wurzeln, so muss auch die
quadratische Gleichung \Go{\Here-e-1-106-4}{(4)} reelle Wurzeln haben, d.\,h. es muss die
Hesse'sche Determinante
\Weq{e-1-106-5}{5}{f''(\xi,\xi) f''(\eta,\eta) - f''(\xi,\eta)^2}
für alle reellen $\xi, \eta$ negativ sein. Sie kann nur dann verschwinden,
\NFolio{1}{322}wenn \Go{\Here-e-1-106-4}{(4)} zwei gleiche Wurzeln hat, und dies ist nach XIV nur dann
möglich, wenn $f(x,y)$ die $n^{\text{te}}$ Potenz einer linearen Function
ist. In diesem Falle verschwindet die Determinante \Go{\Here-e-1-106-5}{(5)} identisch: Wenn wir
also von diesem Falle absehen, so folgt, \emph{dass für eine Gleichung mit nur
reellen Wurzeln die Gleichung, die man durch Nullsetzen der Hesse'schen
Determinante erhält, nur imaginäre Wurzeln hat.}

Wollen wir zur inhomogenen Darstellung zurückkehren, so können wir mit
Benutzung des Euler'schen Satzes
\Weq{}{6}{\begin{aligned}
xf'(x) + yf'(y) &= nf(x)\\
xf''(x,x) + yf''(x,y) &= (n-1)f'(x)\\
xf''(y,x) + yf''(y,y) &= (n-1)f'(y)
\end{aligned}}
setzen, und damit $f'(y), f''(x,y), f''(y,y)$ eliminiren. Man erhält so,
wenn man $y = 1$ setzt,
\Weq{e-1-106-7}{7}{\begin{aligned}
f'(y) &= nf(x) - xf'(x)\\
f''(x,y) &= (n-1)f'(x) - xf''(x)\\
f''(y,y) &= n(n-1)f(x) - 2(n-1)xf'(x) + x^2 f''(x),
\end{aligned}}
also wenn
\Weq{}{8}{(n-1)H(x,y) = f''(x,x)f''(y,y) - f''(x,y)^2}
gesetzt wird:
\Weq{e-1-106-9}{9}{H(x,y) = H(x) = nf(x)f''(x) - (n-1)f'(x)^2.}

$H(x)$ ist in Bezug auf $x$ höchstens vom Grade $2n-4$.

\WSec{1}{107}{Die Sätze von Laguerre für Gleichungen mit nur reellen Wurzeln.}{Die Sätze von Laguerre für Gleichungen mit nur reellen Wurzeln.}
Von den zuletzt abgeleiteten Sätzen hat Laguerre eine Anwendung
auf Gleichungen mit nur reellen Wurzeln gemacht, die wir noch kennen lernen
wollen.

Es sei $f(x) = 0$ eine Gleichung $n^{\text{ten}}$ Grades mit $n$ \emph{reellen}
Wurzeln $\alpha, \alpha_1, \alpha_2 \dots$, die wir \emph{von einander verschieden}
voraussetzen.

Ist $x$ eine veränderliche Grösse, so haben wir die schon mehrfach
angewandte Formel [\Go{\Here-e-1-14-11}{\S.\,14, (11)}]:
\Weq{}{1}{\Folio{1}{323}S\left(\frac{1}{x-\alpha}\right) = \frac{f'(x)}{f(x)},}
worin sich das Summenzeichen $S$ auf die verschiedenen Wurzeln
$\alpha, \alpha_1, \alpha_2 \dots$ bezieht. Wenn wir hiervon nochmals die
Ableitung nach $x$ bilden, so folgt
\Weq{}{2}{S\frac{1}{(x-\alpha)^2} = \frac{f'(x)^2 - f(x)f''(x)}{f(x)^2},}
und wenn wir auf der rechten Seite die Function $H$ [\Go{\Here-e-1-106-9}{\S.\,106, (9)}]
einführen,
\Weq{e-1-107-3}{3}{S\frac{1}{(x-\alpha)^2} = \frac{f'(x)^2 - H(x)}{nf(x)^2}.}

Wendet man auf diese Formel eine lineare Transformation an, bei der
dem Werth $x = \infty$ ein beliebiger anderer reeller Werth der neuen
Veränderlichen entspricht, so erhält man eine allgemeinere Formel,
die wir zunächst ableiten wollen. Wir führen homogene Variable ein,
indem wir $x$ durch $x:y$ und $\alpha$ durch $\alpha:\beta$ ersetzen.
Dadurch wird \Go{\Here-e-1-107-3}{(3)}
\Weq{e-1-107-4}{4}{S\frac{\beta^2}{(x\beta - y\alpha)^2} = \frac{f'(x)^2 - y^2H(x,y)}{nf(x,y)^2};}
nun wenden wir eine beliebige lineare Transformation an:
\Weq{}{5}{\begin{aligned}
x &= ax' + by', & \alpha &= a\alpha' + b\beta', \\
y &= cx' + dy', & \beta &= c\alpha' + d\beta',
\end{aligned}}
oder aufgelöst:
\Weq{}{6}{\begin{aligned}
rx' &= dx - by, \\
ry' &= -cx + ay, & r &= ad - bc.
\end{aligned}}

Wenn durch diese Transformation
\[f(x,y) = \varphi(x', y')\]
wird, so wird
\[rf'(x) = d\varphi'(x') - c\varphi'(y'),\]
und wegen der Covarianteneigenschaft der Function $H$ (\Go{\Here-s-1-59}{\S.\,59})
\[r^2 H(x,y) = H'(x', y'),\]
wenn $H'$ ebenso aus $\varphi$ abgeleitet ist, wie $H$ aus $f$. Hiernach
folgt aus \Go{\Here-e-1-107-4}{(4)}:
\Weq{}{7}{S\frac{(c\alpha' + d\beta')^2}{(x'\beta' - y'\alpha')^2} = \frac{[d\varphi'(x') - c\varphi'(y')]^2 - (cx' + dy')^2 H'(x', y')}{n\varphi(x', y')^2}.}

In dieser Formel können, da dies nur Sache der Bezeichnung ist, bei
$x'$, $y'$, $\alpha'$, $\beta'$, $H'$ die Accente weggelassen und $f$ an
\NFolio{1}{324}Stelle von $\varphi$ gesetzt werden. Es bleiben die beiden willkürlichen
Grössen $c$ und $d$ darin.

Setzen wir der eleganteren Bezeichnung wegen noch $c = -\eta$,
$d = \xi$, so erhalten wir also:
\Weq{e-1-107-8}{8}{S\left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2 = \frac{[\xi f'(x) + \eta f'(y)]^2 - (x\eta - \xi y)^2 H(x,y)}{nf(x,y)^2},}
und in dieser Form bleibt sowohl die rechte als die linke Seite
vollkommen ungeändert, wenn wir auf die Variablenpaare $x, y$;
$\xi, \eta$; $\alpha, \beta$ gleichzeitig eine beliebige lineare Transformation
anwenden.

Die Formel \Go{\Here-e-1-107-8}{(8)} ist eine identische; sie gilt für jede Function
$f(x, y)$ und für alle Werthe der Variablen $x, y$; $\xi, \eta$. Jetzt aber
machen wir die Voraussetzung, dass $f(x, y)$ nur reelle Wurzeln habe,
dass also die $\alpha, \beta$ reell seien, und wir setzen auch $\xi, \eta$ und
$x, y$ als reell voraus. Beide Seiten der Gleichung \Go{\Here-e-1-107-8}{(8)} sind dann
wesentlich positiv. Wir bezeichnen ihren gemeinsamen Werth durch
$P$, und bestimmen nun eine Grösse $X:Y$ durch die quadratische
Gleichung
\[P = \left(\frac{X\eta - Y\xi}{Xy - Yx}\right)^2,\]
oder
\Weq{e-1-107-9}{9}{\Phi = (Xy - Yx)^2 P - (X\eta - Y\xi)^2 = 0.}

Diese Gleichung hat zwei reelle Wurzeln, die man aus
\[X\eta - Y\xi = \pm \sqrt{P}\,(Xy - Yx)\]
erhält. Ueber die Lage der Wurzeln dieser Gleichung können wir aber
Folgendes aussagen:

Setzen wir $X = x$, $Y = y$, so wird $\Phi$ negativ.

Setzen wir aber $X = \alpha$, $Y = \beta$, wenn $\alpha:\beta$ irgend eine
der Wurzeln von $f = 0$ ist, so ist
\[\left(\frac{X\eta - Y\xi}{Xy - Yx}\right)^2 = \left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2,\]
also gleich \emph{einem Gliede} der Summe
\[P = S\left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2\]
und daher kleiner als $P$. Daraus folgt, dass $\Phi$ für $X:Y = \alpha:\beta$
\emph{positiv} ist.

Wenn wir nun die Werthe der sämmtlichen $\alpha:\beta$ und $x:y$, der
Grösse nach cyklisch geordnet, etwa auf einem Kreise anordnen,
\NFolio{1}{325}und den Werth $X:Y$ durch einen variablen Punkt dieses Kreises
darstellen, und die betreffenden Punkte mit $\alpha, x, X$ bezeichnen, so
geht $\Phi$ durch Null, wenn $X$ von $x$ aus nach vorwärts oder nach
rückwärts bis zu den nächst gelegenen Punkten, die wir mit $\alpha_1$ und
$\alpha_2$ bezeichnen wollen, geht. Sind also $X_1$, $X_2$ die Wurzeln der
Gleichung \Go{\Here-e-1-107-9}{(9)}, so haben wir folgende Anordnung auf dem Kreise
\Weq{e-1-107-10}{10}{\alpha_1,\ X_1,\ x,\ X_2,\ \alpha_2,}
\emph{und $(X_1, X_2)$ stellt ein Intervall dar, in dem zwar der beliebig
gewählte Punkt $x$, aber kein Wurzelpunkt der Gleichung $f = 0$
liegt. $X_1$ und $X_2$ sind also den beiden nächst gelegenen Wurzeln
$\alpha_1, \alpha_2$ näher als der Ausgangswerth $x$.}

Dies gilt, welche Lage auch der zweite willkürliche Punkt $\xi$
haben mag. Es werden davon zwar die Punkte $X_1, X_2$ abhängig
sein; immer aber werden sie in dem Intervall $(\alpha_1, x)$ und $(x, \alpha_2)$
liegen.

Es entsteht nun die Frage: wie ist der Punkt $\xi$ zu wählen, damit
$X_1$ möglichst nahe an $\alpha_1$ oder $X_2$ möglichst nahe an $\alpha_2$ liege,
oder vielmehr, da es auf die Kenntniss von $\xi$ selbst nicht ankommt,
welches ist der möglichst nahe bei $\alpha_1$ gelegene Punkt $X_1$ und der
möglichst nahe bei $\alpha_2$ gelegene Punkt $X_2$?

Denken wir uns den Punkt $X$ gegeben, so ist \Go{\Here-e-1-107-9}{(9)} eine
quadratische Gleichung für den Punkt $\xi$; zu jeder Lage von $X$
gehören also zwei Lagen von $\xi$. Aber nur solche Werthe von
$X_1$ oder $X_2$ sind in \Go{\Here-e-1-107-10}{(10)} zulässig, für die diese quadratische
Gleichung reelle Wurzeln ergiebt. Also nur solche Werthe von
$X_1$ und $X_2$ können vorkommen, bei denen die Discriminante von
\Go{\Here-e-1-107-9}{(9)} in Bezug auf $\xi$ positiv ist, und wir erhalten die Grenzlagen
von $X_1$ und $X_2$, wenn wir die Discriminante von \Go{\Here-e-1-107-9}{(9)} gleich
Null setzen. Die Coëfficienten von $\xi^2$, $2\xi\eta$, $\eta^2$ in \Go{\Here-e-1-107-9}{(9)} sind aber
\[\frac{f'(x)^2 - y^2 H}{nf^2}(Xy - Yx)^2 - Y^2\]
\[\Tight \frac{f'(x)f'(y) + xyH}{nf^2}(Xy - Yx)^2 + XY\]
\[\Tight \frac{f'(y)^2 - x^2 H}{nf^2}(Xy - Yx)^2 - X^2,\]
und die Discriminante erhält man, wenn man von dem Quadrat
\NFolio{1}{326}des mittleren das Product der beiden äusseren abzieht, nämlich,
mit Benutzung der Relation $xf'(x) + yf'(y) = nf$:
\[\frac{(Xy - Yx)^2}{nf^2}\left\{(n-1)H(Xy - Yx)^2 + [Xf'(x) + Yf'(y)]^2\right\},\]
und man erhält also die Grenzwerthe von $X:Y$ aus der Gleichung
\Weq{}{11}{[Xf'(x) + Yf'(y)]^2 + (n-1)(Xy - Yx)^2 H = 0,}
die in Bezug auf $X:Y$ quadratisch ist.

Da $H$ negativ ist, hat diese Gleichung zwei reelle Wurzeln,
die man aus
\Weq{e-1-107-12}{12}{Xf'(x) + Yf'(y) = \pm(Xy - Yx)\sqrt{(1-n)H}}
findet.

Diese Formel umfasst mehrere besondere Resultate, die man
erhält, wenn man die homogene Form verlässt.

Nehmen wir zunächst $y = 0$, also $x:y$ unendlich und
setzen $Y = 1$, so ergeben sich zwei Werthe $X_1$, $X_2$, zwischen
denen die Gesammtheit aller Wurzeln von $f(x)$ enthalten sind.
Setzen wir
\[f(x, y) = a_0 x^n + a_1 x^{n-1} y + a_2 x^{n-2} y^2 + \cdots,\]
so wird
\Weq{}{13}{H = [2na_0a_2 - (n-1)a_1^2]x^{2n-4},}
und man erhält diese beiden Werthe aus
\Weq{}{14}{na_0 X = -a_1 \pm \sqrt{(n-1)^2a_1^2 - 2n(n-1)a_0a_2}.}

Lässt man $x:y$ unbestimmt, kehrt aber zur inhomogenen
Form zurück, indem man $y = 1$, $Y = 1$ setzt und die Formeln
\Go{\Here-e-1-106-7}{(7)} und \Go{\Here-e-1-106-9}{(9) des \S.\,106} anwendet, so erhält man aus \Go{\Here-e-1-107-12}{(12)}
\Weq{e-1-107-15}{15}{x - X = \frac{nf(x)}{f'(x) \pm \sqrt{(n-1)^2f'(x)^2 - n(n-1)f(x)f''(x)}},}
und diese Werthe haben folgende Bedeutung:

Liegt $x$ zwischen zwei Wurzeln $\alpha_1, \alpha_2$ von $f(x)$, so liegt von
den beiden durch \Go{\Here-e-1-107-15}{(15)} dargestellten Werthen von $X$ der eine
näher an $\alpha_1$, der andere näher an $\alpha_2$, aber beide noch innerhalb
des Intervalles $(\alpha_1, \alpha_2)$.

Ist aber $x$ grösser als die grösste, oder kleiner als die
kleinste Wurzel von $f(x)$, so liegen die sämmtlichen Wurzeln
zwischen den beiden Werthen von $X$, während $x$ ausserhalb liegt.
\NFolio{1}{327}Liegt $x$ nahe an einer Wurzel, so giebt einer der beiden Werthe
von $X$ einen noch genaueren Werth dieser Wurzel.

\Strich

Ebenso wie durch $X_1, X_2$ ein Intervall bestimmt ist, in dem
gar keine Wurzel der Gleichung liegt, so kann man auch ein
Intervall bestimmen, in dem gewiss Wurzeln liegen. Auch hierbei
geht man am besten von der homogenen Form aus und benutzt
die lineare Transformation.

Sei also wie vorher $f(x, y)$ eine Form $n^{\text{ten}}$ Grades mit lauter
reellen Wurzeln; und seien ferner $x:y$, $\xi:\eta$, $\xi':\eta'$ drei reelle
Werthe, von denen zwei willkürlich sind, und von denen der
dritte durch die Relation
\Weq{e-1-107-16}{16}{\begin{aligned}
{}[\xi f'(x) + \eta f'(y)]\,[\xi' f'(x) + \eta' f'(y)] \\
{}- H(\xi y - \eta x)\,(\xi' y - \eta' x) = 0
\end{aligned}}
von den beiden anderen abhängt. Die Gleichung \Go{\Here-e-1-107-16}{(16)} bleibt
ungeändert, wenn wir die drei Grössenpaare $x, y$; $\xi, \eta$; $\xi', \eta'$
gleichzeitig derselben linearen Transformation unterwerfen. Daher
können alle Schlüsse, die wir aus einer speciellen Form dieser
Gleichung ziehen, verallgemeinert werden. Die lineare Substitution
lässt sich so bestimmen, dass für die neuen Variablen $y = 0$,
$\xi = 0$ wird; dann ergiebt \Go{\Here-e-1-107-16}{(16)} für $\xi'$, $\eta'$ die Gleichung
\[a_1(n\,a_0\,\xi' + a_1\,\eta') = [2\,n\,a_0\,a_2 - (n-1)\,a_1^2]\eta',\]
oder also, wenn man $a_0 = 1$, $\eta' = 1$ annimmt,
\[\xi' = -\frac{a_1^2 - 2\,a_2}{a_1}.\]

Es ist aber, wenn wir, wie oben, mit $\alpha$ die Wurzeln von $f$
bezeichnen
\[a_1^2 - 2\,a_2 = S(\alpha^2), \quad a_1 = -S(\alpha);\]
also wird
\[\xi' = \frac{S(\alpha^2)}{S(\alpha)}.\]

Dafür lässt sich auch setzen:
\[S[\alpha(\alpha - \xi')] = 0,\]
und daraus ergiebt sich, da alle $\alpha$ reell sein sollen, dass die
Producte $\alpha(\alpha - \xi')$ weder alle positiv noch alle negativ sein
können, oder mit anderen Worten, es muss ein Theil der Wurzeln
\NFolio{1}{328}zwischen $0$ und $\xi'$, ein anderer Theil ausserhalb dieses Intervalles liegen.

Daraus folgt nun durch Anwendung der linearen Transformation allgemein, \emph{dass auf dem Kreise, der die Punkte $\alpha, x, \xi, \xi'$ trägt, wenn $\xi, \xi'$ durch \Go{\Here-e-1-107-16}{(16)} verknüpft sind, in jedem der beiden Theile, in die der Kreis durch $\xi$ und $\xi'$ getheilt wird, wenigstens eine der Wurzeln $\alpha$ liegt.} Der Punkt $x$ und einer der Punkte $\xi, \xi'$ sind willkürlich; der dritte Punkt ist durch \Go{\Here-e-1-107-16}{(16)} bestimmt.

Wir wollen insbesondere die Annahme machen, dass der Punkt $\xi'$ mit einem der beiden durch die Gleichung \Go{\Here-e-1-107-12}{(12)} bestimmten Punkte $X$ zusammenfalle, also etwa
\Weq{e-1-107-17}{17}{X f'(x) + Y f'(y) + (Xy - Yx)\sqrt{(1-n)H} = 0}
setzen.

Führen wir dies in \Go{\Here-e-1-107-16}{(16)} ein, indem wir $\xi', \eta' = X, Y$ setzen und dann den Factor $Xy - Yx$ wegheben, so ergiebt sich
\Weq{e-1-107-18}{18}{(n-1)\,[\xi f'(x) + \eta f'(y)] + (\xi y - \eta x)\sqrt{(1-n)H} = 0,
\Sic{1x74}}
wodurch der Punkt $\xi$ eindeutig bestimmt ist.

Gehen wir zur inhomogenen Form über, so erhalten wir [\Go{\Here-e-1-106-7}{\S.\,106, (7)} und \Go{\Here-e-1-106-9}{(9)}] aus \Go{\Here-e-1-107-17}{(17)} und \Go{\Here-e-1-107-18}{(18)}
\Weq{e-1-107-19}{19}{x - X = \dfrac{n f(x)}{f'(x) + (n-1)\sqrt{\displaystyle f'(x)^2 - \frac{n}{n-1} f(x) f''(x)}},}
\Weq{e-1-107-20}{20}{\Tight x - \xi = \dfrac{n f(x)}{f'(x) + \sqrt{\displaystyle f'(x)^2 - \frac{n}{n-1} f(x) f''(x)}},}
worin die Quadratwurzel beide Zeichen haben kann.

Die Lage der Punkte lässt sich dann so charakterisiren. Es giebt wenigstens eine Wurzel $\alpha$, so dass
\Weq{}{21}{\xi,\ \alpha,\ X,\ x,}
der Grösse nach auf einander folgen, und so, dass zwischen $x$ und $X$ keine Wurzel liegt. Wir können auch $\alpha$ so auswählen, dass zwischen $\alpha$ und $X$ keine weitere Wurzel liegt. Zwischen $\alpha$ und $\xi$ können aber möglicher Weise noch andere Wurzeln liegen.

\NFolio{1}{329}Lassen wir aber nun $x$ sich der Wurzel $\alpha$ annähern, so
wird $X$ sich derselben Wurzel nähern, und \Go{\Here-e-1-107-20}{(20)} zeigt, dass auch
$\xi$ derselben Grenze zustrebt. Es folgt also, dass, wenn $x$ hinlänglich
nahe an einer Wurzel liegt, diese nächste Wurzel in
dem Intervall $(\xi, X)$ liegt, in dem keine zweite Wurzel enthalten
ist, und dass dies Intervall sich mehr und mehr um $\alpha$ schliesst.

Wir nehmen als Beispiel (mit Laguerre) die Kugelfunctionen,
von denen wir schon früher (\Go{\Here-s-1-87}{\S.\,87}) nachgewiesen haben,
dass sie nur reelle Wurzeln haben, die alle zwischen $-1$ und
$+1$ liegen. Die Function
\[P_n(x) = \frac{1\cdot 3 \ldots (2\,n-1)}{1\cdot 2 \ldots n} \left( x^n - \frac{n(n-1)}{2(2\,n-1)}\,x^{n-2} + \cdots \right)\]
hat die Eigenschaft, dass
\[P_n(1) = 1, \qquad P_n'(1) = \frac{n(n+1)}{2},\]
\[\Tight P_n''(1) = \frac{n(n-1)(n+1)(n+2)}{8}\]
ist. Man beweist dies leicht durch vollständige Induction, indem
man in den ersten Fällen $n = 2, 3 \ldots$ die Formeln direct
nachweist, und dann aus der Recursionsformel
\[(1 - x^2)\,P_n'(x) + n\,x\,P_n(x) - n\,P_{n-1}(x) = 0\]
durch zweimalige Ableitung die Richtigkeit für den Index $n$ nachweist,
falls sie für den Index $n-1$ vorausgesetzt wird.

Wenn wir dann in \Go{\Here-e-1-107-19}{(19)} und \Go{\Here-e-1-107-20}{(20)} $x = 1$ setzen, so erhalten
wir zwei Grenzen, zwischen denen die der 1 am nächsten kommende
Wurzel liegt, nämlich
\[X = 1 - \frac{2}{n + 1 + (n-1)\sqrt{\dfrac{n(n+1)}{2}}},\]
\[\Tight \xi = 1 - \frac{2}{n + 1 + \sqrt{\dfrac{n(n+1)}{2}}}.\]

Für $n = 7$ z.\,B. ergiebt sich
\[X = 0{,}94967 \ldots
\Sic{1x75}\]
\[\Tight \xi = 0{,}84952 \ldots\]

\NFolio{1}{330}Die genaueren Werthe der beiden der 1 am nächsten liegenden Wurzeln, die wir der Vergleichung wegen anführen, sind nach der Berechnung von Gauss (Gauss Werke, Bd.~III, S.~195):
\[0,94911 \ldots; \quad 0,74153 \ldots\]

Es liegt also hier nur eine Wurzel zwischen $X$ und $\xi$, und $X$ zeigt erst in der vierten Decimale den Ueberschuss über den Werth dieser Wurzel.

\UnitStart{c-1-10}{1}{Abschnitt 10. Genäherte Berechnung der Wurzeln.}{Band I, Abschnitt 10}
\NextFolio{1}{331}\ChapterHead{Zehnter Abschnitt.}{Genäherte Berechnung der Wurzeln.}
\WSec{1}{108}{Interpolation. \Example{134}Regula falsi.}{Interpolation. Regula falsi.}
Mit der Abgrenzung der Intervalle, in denen nur je eine Wurzel einer algebraischen Gleichung liegt, ist die Möglichkeit gegeben, die reellen Wurzeln mit beliebiger Genauigkeit numerisch zu berechnen, indem man das Intervall mehr und mehr einengt, z.\,B. fortgesetzt halbirt. Theilt man ein Intervall von der Grösse 1 fortgesetzt in zehn Theile, so liefert jeder neue Schritt eine weitere Decimalstelle.

Wenn einmal erst eine Wurzel von allen übrigen abgesondert ist, so hat man bei der weiteren Einengung des Intervalles immer nur das Vorzeichen der Function $f(x)$ selbst zu berücksichtigen. Die dazu nöthigen Rechnungen können sehr erleichtert werden durch die Anwendung der Interpolationsformel, die wir im ersten Abschnitt kennen gelernt haben.

Wir haben nämlich in \Go{\Here-e-1-10-7}{\S.\,10, (7)} eine Formel hergeleitet, nach der man eine Function $n^{\text{ten}}$ Grades, die wir jetzt mit $\varphi(\xi)$ bezeichnen wollen, bestimmen kann, wenn $n+1$ auf einander folgende Werthe $\varphi(0),\Br  \varphi(1) \ldots\Br  \varphi(n)$ gegeben sind. Diese Formel ist, wenn
\Weq{}{1}{\begin{aligned}
B_\nu^{(\xi)} &= \frac{\xi(\xi-1)\ldots(\xi-\nu+1)}{1\cdot 2\cdot 3\ldots\nu}\\
\Delta_\xi &= \varphi(\xi+1) - \varphi(\xi),
\end{aligned}}
\Weq{}{2}{\Folio{1}{332}\begin{aligned}
\Delta'_\xi &= \Delta_{\xi+1} - \Delta_\xi. \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\Delta_\xi^{(n-1)} &= \Delta_{\xi+1}^{(n-2)} - \Delta_\xi^{(n-2)}
\end{aligned}}
gesetzt wird,
\Weq{e-1-108-3}{3}{\varphi(\xi) = \varphi(0) + \Delta_0 B_1^{(\xi)} + \Delta'_0 B_2^{(\xi)} + \cdots + \Delta_0^{(n-1)} B_n^{(\xi)}.}

Der Werth der Formel liegt darin, dass die Reihe der Differenzen $\Delta_0,\Br  \Delta'_0,\Br  \Delta''_0 \ldots$ in vielen Fällen so rasch abnehmende Zahlenwerthe bietet, dass man sich mit einigen der ersten Glieder der Reihe \Go{\Here-e-1-108-3}{(3)} begnügen kann.

Ist nun $f(x)$ die zu untersuchende Function und $(\alpha, \beta)$ das Intervall, in dem eine der gesuchten Wurzeln liegt, so setzen wir, indem wir unter $m$ irgend eine geeignete ganze Zahl verstehen,
\[\delta = \frac{\beta - \alpha}{m}; \qquad x = \alpha + \delta \xi,\]
und wenn wir also
\[\begin{aligned}
\Delta_x &= f(x + \delta) - f(x) \\
\Delta'_x &= \Delta_{x+\delta} - \Delta_x \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}\]
setzen
\Weq{e-1-108-4}{4}{f(x) = f(\alpha) + \frac{\Delta_\alpha}{\delta}(x - \alpha) + \frac{\Delta'_\alpha}{\delta^2}\frac{(x-\alpha)(x-\alpha-\delta)}{2} + \cdots}

Man könnte ebensogut auch von dem anderen Endpunkt $\beta$ des Intervalles ausgehen, und müsste dann in \Go{\Here-e-1-108-3}{(3)}
\[x = \beta - \delta \xi\]
setzen. Man würde dann erhalten
\[\begin{aligned}
\Delta_x &= f(x - \delta) - f(x) \\
\Delta'_x &= \Delta_{x-\delta} - \Delta_x \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}\]
\Weq{}{5}{\Tight f(x) = f(\beta) + \frac{\Delta_\beta}{\delta}(x - \beta) + \frac{\Delta'_\beta}{\delta^2}\frac{(x-\beta)(x-\beta+\delta)}{2} + \cdots\Sic{1x76}}

Wenn man die Gleichung
\[y = f(x)\]
als Gleichung einer Curve in einem rechtwinkligen Coordinatensystem $x, y$ deutet, so lassen sich die Verhältnisse geometrisch veranschaulichen.

Wenn man z.\,B. die Gleichung \Go{\Here-e-1-108-4}{(4)} auf das Intervall von $\alpha$ bis $(\alpha + \delta)$ anwendet und sich mit der Berücksichtigung der ersten Differenz begnügt, so heisst das in der Sprache der Geometrie,
\NFolio{1}{333}dass man den zwischen den beiden Curvenpunkten $\alpha, f(\alpha)$ und
$\alpha + \delta, f(\alpha + \delta)$ verlaufenden Curvenbogen durch die Sehne
ersetzt. Berücksichtigt man auch die zweite Differenz, so wird der durch die
drei auf einander folgenden Punkte mit den Abscissen $\alpha,\Br  \alpha + \delta,\Br 
\alpha + 2\delta$ gehende Curvenbogen durch den Bogen einer Parabel ersetzt,
die durch dieselben Punkte geht und deren Axe der Ordinatenaxe parallel ist;
und diese Parabel wird sich der Curve noch enger anschliessen als die Sehne.
Je kleiner das Intervall $\delta$ ist, um so weniger werden die höheren
Differenzen von Einfluss sein.

Wie weit man also bei der Annäherung zu gehen hat, das hängt nicht nur von der
Genauigkeit ab, mit der man $f(x)$ zu kennen wünscht, sondern wesentlich auch
von der Dichtigkeit der Werthe $\alpha,\Br  \alpha + \delta,\Br  \alpha + 2\delta
\ldots$, für die die Function bekannt ist. Auf diesen Sätzen beruht die
Einrichtung unserer Tabellenwerke, besonders der Logarithmentafeln. Es
handelt sich dabei freilich nicht um ganze rationale Functionen; allein bei
den stetigen Functionen überhaupt gelten hier dieselben Gesetze. Man findet
in den Tafeln daher auch neben den Werthen $f(\alpha),\Br  f(\alpha + \delta),\Br 
f(\alpha + 2\delta) \ldots$ die Werthe der ersten oder der beiden ersten
Differenzen angegeben. Bei den gebräuchlichen siebenstelligen Tafeln genügt
die erste Differenz. In der zehnstelligen Tafel „Thesaurus
logarithmorum“ von Vega sind auch die zweiten Differenzen
angegeben und müssen bei ganz scharfen Rechnungen berücksichtigt werden.

Unsere Interpolationsformeln lassen sich mit Nutzen anwenden, um die Wurzeln
der Gleichungen zu berechnen, oder, genauer ausgedrückt, die auf anderem
Wege gefundenen Näherungswerthe zu verbessern.

Wir können die Aufgabe so formuliren, dass zu einem gegebenen, zwischen
$f(\alpha)$ und $f(\alpha + \delta)$ gelegenen Werth von $f(x)$ der
zugehörige Werth von $x$ gefunden werden soll.

Wir betrachten $x = \alpha$ als einen ersten Näherungswerth. Setzen wir nun
\[f(x) - f(\alpha) = \Delta,\]
so ist $\Delta$ ein gegebener Werth von demselben Zeichen wie
$\Delta_\alpha = f(\alpha + \delta) - f(\alpha)$ und absolut kleiner als
$\Delta_\alpha$. Setzen wir noch $x - \alpha = u$, so giebt die Formel \Go{\Here-e-1-108-4}{(4)}
\Weq{e-1-108-6}{6}{\Delta = \frac{\Delta_\alpha u}{\delta} + \frac{\Delta'_\alpha}{\delta^2}\,\frac{u(u-\delta)}{2} + \cdots}

\NFolio{1}{334}Bleiben wir zunächst bei der ersten Differenz stehen, so ergiebt sich
als \emph{erste Correction}
\Weq{e-1-108-7}{7}{u = \delta\frac{\Delta}{\Delta_\alpha},}
und wenn wir nun
\[u = \delta\frac{\Delta}{\Delta_\alpha} + u'\]
setzen, so folgt aus \Go{\Here-e-1-108-6}{(6)}, wenn man im zweiten Gliede $u'$ weglässt,
\[0 = \frac{\Delta_\alpha}{\delta}u' +
  \frac{\Delta'_\alpha \Delta(\Delta-\Delta_\alpha)}{2\Delta_\alpha^2},\]
also als zweite Correction:
\Weq{e-1-108-8}{8}{u' = \delta\frac{\Delta'_\alpha
  \Delta(\Delta_\alpha-\Delta)}{2\Delta_\alpha^3}.}

Die erste Correction erhält man dadurch, dass man den zwischen $\alpha$
und $\alpha+\delta$ verlaufenden Curvenbogen durch die Sehne ersetzt,
wie oben, die zweite dadurch, dass man den Bogen zwischen $\alpha,\Br 
\alpha+\delta,\Br  \alpha+2\delta$ durch eine Parabel ersetzt, die durch
dieselben Punkte geht, die aber jetzt ihre \emph{Axe mit der $x$-Axe parallel}
hat.

Nehmen wir als Beispiel die Gleichung
\[f(x) = x^3 - 2x - 2 = 0,\]
die zwischen 1,7 und 1,8 eine reelle Wurzel hat.

Man berechnet
\[\begin{array}{llll}
x = 1,7, & f(x) = -0,487, & \Delta_\alpha = 0,719, & \Delta'_\alpha = 0,108,\\
\phantom{x = {}}1,8, & \phantom{f(x) {}}{=} +0,232, & \phantom{\Delta_\alpha {}}{=} 0,827, & \\
\phantom{x = {}}1,9, & \phantom{f(x) {}}{=} \phantom{+}1,059. & &
\end{array}\]
Da $f(x) = 0$ sein soll, so ist
\[\Delta = 0,487\]
zu setzen und die erste Correction zu $\alpha = 1,7$ ist nach \Go{\Here-e-1-108-7}{(7)}
\[u = 0,06773,\]
die zweite Correction ergiebt nach \Go{\Here-e-1-108-8}{(8)}
\[u' = 0,0164, \Sic{1x77}\]
also
\[\alpha + u + u' = 1,76937.\]

Der auf andere Weise berechnete genauere Werth ist 1,76929\ldots\ Wir
haben also ein in den ersten drei Decimalen genaues Resultat. Wir haben
aber hier kein anderes Mittel, um die Genauigkeit
\NFolio{1}{335}von vornherein zu schätzen, als die Abnahme der Differenzen
$\Delta, \Delta', \Delta''\ldots$ Ist $\Delta'$ so klein,
dass es ausserhalb der Grenzen der beabsichtigten Genauigkeit fällt, so
giebt die Berücksichtigung der ersten Differenz ein genaues Resultat.
Die hier aus einander gesetzte Vorschrift zur Wurzelberechnung wird die
\emph{Regula falsi} genannt.

Die einfachste, für die erste Annäherung geeignete, Form dieser
Vorschrift ist die:

Liegt zwischen $\alpha$ und $\beta$ eine Wurzel $x$ der Gleichung
$f(x)=0$ und ist $f(\alpha) = -a, f(\beta) = b$, so ist
\Weq{}{9}{x = \frac{b\alpha + a\beta}{a+b}}
ein genäherter Werth von $x$. Dies ist nur eine andere Schreibweise für
die Formel \Go{\Here-e-1-108-7}{(7)}.

\WSec{1}{109}{Die Newton'sche Näherungsmethode.}{Die Newton’sche Näherungsmethode.}
Eine Methode, die zur genäherten Berechnung der Wurzeln einer Gleichung
meist besser ist als die Interpolation, rührt von Newton her
und wurde von Fourier ausgebildet und genauer untersucht.

Die Methode besteht einfach in Folgendem. Es sei
\Weq{e-1-109-1}{1}{f(x) = 0}
die aufzulösende Gleichung und es sei ein Werth $x = \alpha$ gefunden,
den man als eine gewisse Annäherung an eine Wurzel betrachten kann. Wir
setzen in \Go{\Here-e-1-109-1}{(1)}
\[x = \alpha + h,\]
und erhalten
\Weq{}{2}{f(\alpha+h) = f(\alpha) + hf'(\alpha) +
  \frac{h^2}{1\cdot 2}f''(\alpha) + \cdots}

Wenn man nun $h$ aus der Gleichung bestimmt
\Weq{}{3}{f(\alpha) + hf'(\alpha) = 0,}
was voraussetzt, dass $f'(\alpha)$ von Null verschieden ist, so wird
\[f(\alpha+h) = \frac{h^2}{1\cdot 2}f''(\alpha) + \cdots,\]
und wird also, wenn $h$ eine kleine Zahl ist, da nur das Quadrat
\NFolio{1}{336}und höhere Potenzen von $h$ vorkommen, einen kleinen Werth haben. Es
wird also unter den geeigneten Voraussetzungen
\Weq{}{4}{\alpha' = \alpha - \frac{f(\alpha)}{f'(\alpha)}}
als eine bessere Annäherung an den wahren Werth der Wurzel zu betrachten
sein.

Ersetzt man dann $\alpha$ durch $\alpha'$, so wird man in
\[\alpha'' = \alpha' - \frac{f(\alpha')}{f'(\alpha')}\]
eine noch bessere Näherung erhalten u.\,s.\,f.

Es bleiben hier aber noch folgende beiden Fragen zu beantworten:

1. Unter welchen Voraussetzungen ist $\alpha'$
  wirklich ein besserer Werth als $\alpha$?

2. Wie kann man den Grad der Genauigkeit schätzen, den
  man so erreicht?

Diese Fragen hat Fourier beantwortet; er macht aber dabei
folgende Voraussetzung:

\emph{Es ist eine Wurzel von $f(x)$ in einem Intervall $(\alpha,\beta)$
eingeschlossen, das keine zweite Wurzel enthält.}

\emph{In dem Intervall $(\alpha,\beta)$ ist $f'(x)$ von Null verschieden und
$f''(x)$ auch von Null verschieden.}

Was die letztere Voraussetzung betrifft, dass $f''(x)$ im Intervall von
Null verschieden ist, so ist sie nur gemacht, um einfacher
auszudrückende Bedingungen für die Anwendung der Methode zu erhalten.
An sich ist ihre Brauchbarkeit bei genügender Einengung des Intervalles
davon nicht abhängig. Wenn aber $f(x)$ und $f''(x)$ keinen gemeinsamen
Theiler haben, also nicht zugleich verschwinden, so kann man die
Fourier'sche Voraussetzung durch Einengung des Intervalles
immer erfüllen, und wenn $f(x)$ und $f''(x)$ einen gemeinsamen Theiler
haben, so kann man diesen zuvor absondern und dann auf die einzelnen
Factoren von $f(x)$ die Näherungsmethoden anwenden.

Am einfachsten übersieht man die Verhältnisse in der Geometrie, wenn
man $y=f(x)$ als Gleichung einer ebenen Curve in einem rechtwinkligen
Coordinatensystem deutet.

Die Gleichung
\Weq{}{3}{y = f(\alpha) + (x-\alpha)f'(\alpha)}
ist die Gleichung der Curventangente in dem Punkte $\alpha, f(\alpha)$
\NFolio{1}{337}und die Newton'sche Näherungsmethode kommt also darauf
hinaus, dass man die Curve in dem Intervall $(\alpha, \beta)$ in erster
Annäherung durch die Tangente in einem der Endpunkte ersetzt,
anstatt wie bei der Interpolationsmethode durch ihre Sehne.

\FigLine{\Fig{21}\hfil \Fig{22}}

Wenn der zweite Differentialquotient in dem Intervall $(\alpha, \beta)$
verschwindet, also die Curve einen Wendepunkt hat, so kann der
Fall eintreten, dass beide Endtangenten aus dem Intervall hinausführen; dann ist die Newton'sche Methode also nicht anwendbar (Fig.~21).

\FigLine{\Fig{23}\hfil \Fig{24}}

Es kann aber auch, wenn das Intervall $(\alpha, \beta)$
schon genügend eingeengt ist, der andere Fall eintreten, dass
beide Tangenten nach inneren Punkten des Intervalles führen
(Fig.~22). Indessen wird in diesen Fällen immer die Regula
falsi eine bessere Annäherung geben.

Wir wollen aber jetzt annehmen, dass $f'(x)$ und $f''(x)$ in
dem Intervall $(\alpha, \beta)$ nicht verschwinden. Dann ändert die Curve
den Sinn ihrer Krümmung nicht, und dann hat gewiss immer
\emph{eine der beiden Endtangenten ihren} Schnittpunkt mit der
$x$-Axe im Inneren des Intervalles. Dies trifft sicher zu, wenn
die Tangente in dem Endpunkt des Intervalles genommen wird,
\NFolio{1}{338}in dem $f(x)$ und $f''(x)$ \emph{dasselbe Vorzeichen} haben. Die
beiden Fig.~23 und 24 veranschaulichen das Verhältniss bei positivem
$f'(x)$ und positivem und negativem $f''(x)$.

Es ist also im ersten Falle $\beta'$, im zweiten $\alpha'$ ein besserer
Annäherungswerth, als $\beta$ und $\alpha$.

Will man gleichzeitig die andere Grenze verschieben, um
ein neues engeres Intervall zu bekommen, so kann man nach
Fourier von dem anderen Endpunkte, also im Falle der Fig.~23
in $a$ die zu $b\beta'$ parallele gerade Linie ziehen, und erhält den
Punkt $\alpha'$ als unteren Grenzpunkt des neuen Intervalles. Es ist
dann im ersten Falle
\[\alpha' = \alpha - \frac{f(\alpha)}{f'(\beta)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)},\]
im zweiten Falle
\[\alpha' = \alpha - \frac{f(\alpha)}{f'(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\alpha)},\]
und $(\alpha', \beta')$ ist ein engeres Intervall, in dem die gesuchte Wurzel liegt.

\FigLine{\Fig{25}}

Es ist kaum nöthig, die beiden
anderen Fälle, in denen $f'(x)$ im Intervall
negativ ist, noch besonders zu
betrachten.

Man kann aber auch, um zwei
neue Grenzen zu erhalten, mit noch
besserem Erfolge die Newton'sche
Methode mit der Interpolationsmethode
verbinden, wie die Fig.~25 zeigt.

Man erhält dann als die beiden
neuen Grenzen:
\[\begin{gathered}
\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)} = \frac{\alpha f(\beta) - \beta f(\alpha)}{f(\beta) - f(\alpha)}, \\
\beta' = \beta - \frac{f(\beta)}{f'(\beta)}.
\end{gathered}\]

Wir fassen die Resultate in folgendem Satze zusammen:

\emph{Ist ein Intervall $(\alpha, \beta)$ abgegrenzt, in dem
$f(x)$ einmal, $f'(x)$ und $f''(x)$ gar nicht ihr Zeichen
wechseln, und ist $\beta$ der Endpunkt des Intervalles, in dem $f(\beta)$ und $f''(\beta)$ dasselbe Vorzeichen
haben, gleichviel, ob $\beta$ kleiner oder grösser als}
\NFolio{1}{339}\emph{$\alpha$ ist, so erhält man ein engeres Intervall $(\alpha', \beta')$
von denselben Eigenschaften, wenn man}
\Weq{e-1-109-4-2}{4}{\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)}}
\emph{setzt.}

Um diese Resultate der geometrischen Anschauung analytisch
zu beweisen, nehmen wir an, es sei im Intervall $f'(x)$ und
$f''(x)$ positiv, also $\alpha < \beta$, und
\[f(\alpha) < 0, \quad f(\beta) > 0.\]

Wir beschränken uns auf die Betrachtung dieses einen
Falles, da die drei anderen genau in derselben Weise zu behandeln
sind.

Wir bilden die Function
\[\varphi(x) = \frac{f(\beta) - f(x)}{\beta - x}\]
und deren erste Derivirte
\[\varphi'(x) = \frac{-(\beta - x)f'(x) + f(\beta) - f(x)}{(\beta - x)^2}.\]

Der Zähler dieses Ausdruckes
\[\psi(x) = -(\beta - x)f'(x) + f(\beta) - f(x)\]
verschwindet für $x = \beta$, und seine Derivirte ist
\[\psi'(x) = -(\beta - x)f''(x),\]
also im Intervall negativ. Daraus folgt, dass $\psi(x)$ im Intervall
mit wachsendem $x$ abnimmt und daher, weil es für den grössten
Werth $x = \beta$ verschwindet, positiv bleibt. Folglich ist auch
$\varphi'(x)$ positiv und $\varphi(x)$ wächst im Intervall mit wachsendem $x$
beständig. Wir haben demnach
\Weq{e-1-109-5}{5}{\begin{gathered}
\frac{f(\beta) - f(\alpha)}{\beta - \alpha} < \frac{f(\beta) - f(x)}{\beta - x} < f'(\beta) \\
\alpha < x < \beta.
\end{gathered}}

Setzen wir nun
\[\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)},\]
so wird
\Weq{e-1-109-6}{6}{\beta' - \alpha' = f(\beta)\left\{\frac{\beta - \alpha}{f(\beta) - f(\alpha)} - \frac{1}{f'(\beta)}\right\},}
und nach \Go{\Here-e-1-109-5}{(5)} folgt, dass diese Differenz positiv ist, also
\[\alpha < \alpha' < \beta' < \beta.\]

\NFolio{1}{340}Setzt man dann in \Go{\Here-e-1-109-5}{(5)}
\[x = \alpha' \quad \text{und} \quad x = \beta'\]
und beachtet, dass
\[\beta - \alpha' = \frac{(\beta - \alpha)f(\beta)}{f(\beta) - f(\alpha)}, \quad \beta - \beta' = \frac{f(\beta)}{f'(\beta)},\]
so ergiebt sich
\[f(\alpha') < 0, \quad f(\beta') > 0.\]

Es ist also die gesuchte Wurzel zwischen $\alpha'$ und $\beta'$ enthalten,
und das Intervall $(\alpha', \beta')$ ist kleiner als $(\alpha, \beta)$.

Setzen wir in diesen Ausdrücken $\alpha', \beta'$ an Stelle von $\alpha, \beta$,
so erhalten wir ein neues, noch engeres Intervall u.\,s.\,f.

Was die Convergenz dieses Verfahrens betrifft, so können
wir uns darüber folgendermaassen vergewissern. Wir setzen
nach \Go{\Here-e-1-109-6}{(6)}:
\Weq{e-1-109-7}{7}{\frac{\beta' - \alpha'}{\beta - \alpha} = \Phi(\alpha, \beta) = \frac{f(\beta)\{f(\alpha) - f(\beta) + (\beta - \alpha)f'(\beta)\}}{(\beta - \alpha)f'(\beta)\{f(\beta) - f(\alpha)\}}.}

Zähler und Nenner sind hier durch $(\beta - \alpha)^2$ theilbar, und
wenn wir den gemeinsamen Factor $(\beta - \alpha)^2$ wegheben und $\xi, \eta$
für $\alpha, \beta$ setzen, so erhalten wir einen Ausdruck von der Form
\[\Phi(\xi, \eta) = \frac{\psi_1(\xi, \eta)}{\psi_2(\xi, \eta)},\]
worin $\psi_1$ und $\psi_2$ ganze rationale Functionen der beiden Variablen
$\xi, \eta$ sind.

Ist $x$ die im Intervall $(\alpha, \beta)$ gelegene Wurzel, so werden die
beiden Functionen $\psi_1$ und $\psi_2$ nach unseren Voraussetzungen
über $f(x)$ nicht gleich Null, wenn
\Weq{e-1-109-8}{8}{\alpha \leqq \xi < x, \quad x < \eta \leqq \beta.}

Die Function $\Phi(\xi, \eta)$ ist für $\xi = \alpha, \eta = \beta$, aber auch für
jedes andere Werthpaar in dem Intervall $(\alpha, \beta)$, wofür $f(\xi)$
negativ, $f(\eta)$ positiv ist, kleiner als 1, da jedes solche Intervall
$(\xi, \eta)$ an Stelle von $(\alpha, \beta)$ genommen werden könnte.

Da nun $\Phi(\xi, \eta)$ eine stetige Function der beiden Veränderlichen
$\xi, \eta$ ist, so lange diese in dem Bereich \Go{\Here-e-1-109-8}{(8)} bleiben, so
muss in diesem Bereich die Function $\Phi(\xi, \eta)$ einen Maximumwerth
haben, und dieser muss kleiner als 1 sein, weil $\Phi(\xi, \eta)$
auch noch in den Grenzfällen $\xi = x, \eta = x$ kleiner als 1 bleibt.

Es lässt sich also ein positiver echter Bruch $\Theta$ angeben,
so dass
\[\Phi(\xi, \eta) < \Theta\]
\NFolio{1}{341}ist, so lange $\xi, \eta$ dem Bereich \Go{\Here-e-1-109-8}{(8)} angehören. Dann folgt aus \Go{\Here-e-1-109-7}{(7)}
\[\beta' - \alpha' < (\beta - \alpha)\Theta.\]

Ebenso folgt, wenn wir auf dieselbe Weise von dem Intervall $(\alpha', \beta')$ zu einem engeren Intervall $(\alpha'', \beta'')$ fortschreiten,
\[\beta'' - \alpha'' < (\beta' - \alpha')\Theta',\]
worin $\Theta'$ dieselbe Bedeutung für $\alpha', \beta'$ hat, wie $\Theta$ für $\alpha, \beta$. Da aber $\alpha', \beta'$ dem Bereich \Go{\Here-e-1-109-8}{(8)} angehören, so ist $\Theta'$ nicht grösser als $\Theta$ und statt $\Theta'$ kann auch $\Theta$ gesetzt werden. Es folgt also:
\[\beta'' - \alpha'' < (\beta - \alpha)\Theta^2,\]
und so schliessen wir weiter
\[\beta^{(\nu)} - \alpha^{(\nu)} < (\beta - \alpha)\Theta^\nu.\]

Die Intervalle nehmen also mindestens so stark ab, wie die Glieder einer fallenden geometrischen Progression.

Als Beispiel mag die Gleichung dienen:
\[x^3 - 2x^2 - 2 = 0,\]
die eine Wurzel zwischen
\[\alpha = 2{,}35 \quad \text{und} \quad \beta = 2{,}36\]
hat.

Man erhält aus den Formeln \Go{\Here-e-1-109-4-2}{(4)} für
\[\beta' = 2{,}35931\ldots, \quad \alpha' = 2{,}359298\ldots,
\Sic{1x78}\]
so dass ein in der vierten Decimale genauer Werth der Wurzel
\[2{,}3593\]
ist. Für diesen Werth selbst ist, wie eine genauere Rechnung ergiebt, $f(x)$ noch negativ, so dass er für $\alpha'$ genommen werden kann. Der nächste Schritt der Annäherung ergiebt.
\[2{,}359304.\]

\WSec{1}{110}{Die Näherungsmethode von Daniel Bernoulli und verwandte Methoden.}{Die Näherungsmethode von Daniel Bernoulli und verwandte Methoden.}
Die Methode zur genäherten Auflösung einer Gleichung, die von Daniel Bernoulli herrührt, beruht darauf, dass, wenn man eine Reihe reeller Grössen hat, die Potenzen der grössten unter ihnen um so mehr die gleich hohen Potenzen der übrigen überwiegen werden, je höher die Potenzen sind.

\NFolio{1}{342}Sind $\alpha, \beta, \gamma \ldots$ beliebige reelle oder complexe Grössen, so jedoch, dass der absolute Werth von $\alpha$ \emph{grösser} ist, als der absolute Werth aller übrigen, dass also die absoluten Werthe der Brüche $\beta:\alpha, \gamma:\alpha \ldots$ echte Brüche sind, so ist
\Weq{e-1-110-1}{1}{\frac{\alpha^m + \beta^m + \gamma^m + \cdots}{\alpha^{m-1}+\beta^{m-1}+\gamma^{m-1}+\cdots}
= \alpha\,\frac{1+\left(\dfrac{\beta}{\alpha}\right)^m+\left(\dfrac{\gamma}{\alpha}\right)^m+\cdots}{1+\left(\dfrac{\beta}{\alpha}\right)^{m-1}+\left(\dfrac{\gamma}{\alpha}\right)^{m-1}+\cdots},}
und je grösser $m$ wird, um so mehr wird sich dieser Ausdruck, wie die zweite Darstellung zeigt, der Grenze $\alpha$ nähern.

Sind $\alpha, \beta, \gamma \ldots$ die Wurzeln einer algebraischen Gleichung, so ist die linke Seite von \Go{\Here-e-1-110-1}{(1)} der Quotient der $m^{\text{ten}}$ und $(m-1)^{\text{ten}}$ Potenzsumme, und wir erhalten also den Satz:

\emph{Der Quotient der $m^{\text{ten}}$ und $(m-1)^{\text{ten}}$ Potenzsumme nähert sich mit wachsendem $m$ der absolut grössten unter den Wurzeln.}

Nimmt man $m$ negativ an, und setzt $\alpha$ absolut \emph{kleiner} als $\beta, \gamma \ldots$ voraus, so folgt auf die gleiche Weise:

\emph{Der Quotient der $-m^{\text{ten}}$ und $-(m+1)^{\text{ten}}$ Potenzsumme nähert sich mit wachsendem $m$ der absolut kleinsten unter den Wurzeln.}

Da man die Potenzsummen als symmetrische Functionen durch die Coëfficienten berechnen kann, so braucht man nur ein hinlänglich grosses $m$ zu nehmen, um einen angenäherten Werth der absolut grössten und absolut kleinsten Wurzel zu erhalten.

Wenn aber unter den Wurzeln der Gleichung solche vorkommen, die denselben absoluten Werth haben, und dieser der grösste oder der kleinste ist, so ist diese Methode nicht anwendbar, also z.\,B. nicht auf reelle Gleichungen, bei denen ein Paar imaginärer Wurzeln vorkommt, das die reellen an absolutem Werth übertrifft.

Wenn aber die grösste Wurzel zwar einzeln vorkommt, aber die nächstfolgende nicht viel übertrifft, so wird das Verfahren nur langsam einige Genauigkeit geben.

Jacobi hat die Bernoulli'sche Methode nach einer Richtung ergänzt\footnote{Observatiunculae etc. Werke, Bd.~3, S.~280.}.

\NFolio{1}{343}Nehmen wir an, es seien
\[x_1, x_2 \ldots x_k\]
unter den Wurzeln $x_1, x_2 \ldots x_n$ solche, deren absolute Werthe grösser sind, als die absoluten Werthe der folgenden $x_{k+1}, x_{k+2} \ldots x_n$, und setzen
\Weq{}{2}{\begin{array}{rcl}
p_m &=& x_1^m + x_2^m + \cdots + x_k^m\\
p_{m+1} &=& x_1^{m+1}+x_2^{m+1}+\cdots+x_k^{m+1}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\\
p_{m+k} &=& x_1^{m+k}+x_2^{m+k}+\cdots+x_k^{m+k},
\end{array}}
so werden, wenn wir
\Weq{}{3}{(x-x_1)(x-x_2)\ldots(x-x_k) = x^k + A_1 x^{k-1} + \cdots + A_k}
setzen, die Coëfficienten $A_1, A_2 \ldots A_k$ den Gleichungen genügen
\Weq{e-1-110-4}{4}{\begin{array}{rcl}
p_{m+k} + p_{m+k-1}A_1 + p_{m+k-2}A_2 + \cdots + p_m A_k &=& 0\\
p_{m+k+1} + p_{m+k}A_1 + p_{m+k-1}A_2 + \cdots + p_{m+1}A_k &=& 0\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\\
p_{m+2k-1}+p_{m+2k-2}A_1+p_{m+2k-3}A_2+\cdots+p_{m+k-1}A_k &=& 0.
\end{array}}

Wenn man den Gleichungen \Go{\Here-e-1-110-4}{(4)} noch die Gleichung
\[x^k + A_1 x^{k-1} + A_2 x^{k-2} + \cdots + A_k = 0\]
zugesellt und die $A_1, A_2 \ldots A_k$ eliminirt, so ergiebt sich die Gleichung $k^{\text{ten}}$ Grades
\[\left|
\begin{array}{llll}
x^k, & x^{k-1}, & \cdots & 1\\
p_{m+k}, & p_{m+k-1}, & \cdots & p_m\\
p_{m+k+1}, & p_{m+k}, & \cdots & p_{m+1}\\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}\\
p_{m+2k-1}, & p_{m+2k-2}, & \cdots & p_{m+k-1}
\end{array}
\right| = 0,\]
deren Wurzeln $x_1, x_2 \ldots x_k$ sind. Die Grössen $p_m, p_{m+1} \ldots$ können aber mit um so grösserer Genauigkeit durch die entsprechenden Potenzsummen aller Wurzeln ersetzt werden, je grösser $m$ ist.

So bekommt man z.\,B. für $k = 2$:
\[x^2 + \frac{p_m p_{m+3} - p_{m+1}p_{m+2}}{p_{m+1}^2 - p_m p_{m+2}}\, x + \frac{p_{m+2}^2 - p_{m+1}p_{m+3}}{p_{m+1}^2 - p_m p_{m+2}} = 0,\]
eine Gleichung, die man anwenden kann, wenn bei einer reellen Gleichung ein Paar conjugirter Wurzeln den absolut grössten Werth haben.

Wenn man die Bernoulli'sche Methode auf die Summe der negativen Potenzen anwendet, so erhält man, wie schon bemerkt,
\NFolio{1}{344}eine Annäherung an die absolut kleinste Wurzel. Man kann aber, durch Verlegung des Anfangspunktes, jede Wurzel zur absolut kleinsten machen, wozu freilich die Kenntniss eines bis zu einem gewissen Grade genäherten Werthes nöthig ist.

Eine Formel, die für alle Fälle ausreicht, hat Fr. Meyer gegeben\footnote{Mathematische Annalen, Bd.~33.}. Es seien $\alpha_1,\Br  \alpha_2,\Br  \alpha_3 \ldots\Br  \alpha_n$ die Wurzeln der Gleichung $f(x) = 0$, die reell oder imaginär sein können. Man suche einen Punkt $p$ in der $x$-Ebene, so dass sich um $p$ als Mittelpunkt ein Kreis beschreiben lässt, der \emph{nur einen} der Punkte $\alpha_1, \alpha_2 \ldots \alpha_n$ enthält, etwa den Punkt $\alpha_1$, dass also die absoluten Werthe von
\Weq{e-1-110-5}{5}{\frac{p-\alpha_1}{p-\alpha_2}, \quad \frac{p-\alpha_1}{p-\alpha_3}, \quad \cdots \quad \frac{p-\alpha_1}{p-\alpha_n}}
echte Brüche sind. Solche Punkte existiren immer; sie müssen nöthigenfalls nach der Sturm'schen Methode gefunden werden. Wählt man ausserdem noch eine beliebige Function $\varphi(x)$, die mit $f(x)$ keinen gemeinsamen Theiler hat, z.\,B. $\varphi(x) = 1$ und bildet die symmetrischen Functionen
\Weq{e-1-110-6}{6}{y_m = \dfrac{\dfrac{\alpha_1\varphi(\alpha_1)}{(p-\alpha_1)^m} + \dfrac{\alpha_2\varphi(\alpha_2)}{(p-\alpha_2)^m} + \cdots + \dfrac{\alpha_n\varphi(\alpha_n)}{(p-\alpha_n)^m}}{\dfrac{\varphi(\alpha_1)}{(p-\alpha_1)^m} + \dfrac{\varphi(\alpha_2)}{(p-\alpha_2)^m} + \cdots + \dfrac{\varphi(\alpha_n)}{(p-\alpha_n)^m}},}
so nähern sich diese mit wachsendem $m$ der Grenze $\alpha_1$, und zwar um so schneller, je kleiner die absoluten Werthe der Brüche \Go{\Here-e-1-110-5}{(5)} bereits sind.

Die Richtigkeit hiervon zeigt sich sofort, wenn man die Formel \Go{\Here-e-1-110-6}{(6)} in der Weise schreibt:
\[y_m = \frac{\alpha_1\varphi(\alpha_1) + \alpha_2\varphi(\alpha_2)\left(\dfrac{p-\alpha_1}{p-\alpha_2}\right)^m + \cdots + \alpha_m\varphi(\alpha_m)\left(\dfrac{p-\alpha_1}{p-\alpha_n}\right)^m}{\varphi(\alpha_1) + \varphi(\alpha_2)\left(\dfrac{p-\alpha_1}{p-\alpha_2}\right)^m + \cdots + \varphi(\alpha_m)\left(\dfrac{p-\alpha_1}{p-\alpha_n}\right)^m}.
\Sic{1x79}\]

\WSec{1}{111}{Die Näherungsmethode von Gräffe.}{Die Näherungsmethode von Gräffe.}
Auf einem ähnlichen Gedanken, wie die Bernoulli'sche Näherung, beruht auch ein Verfahren, das von Gräffe angegeben
\NFolio{1}{345}und von Encke weiter ausgebildet ist\footnote{Crelle's Journal, Bd.~22 (1841).}, und das sich besonders zu einer praktischen Durchführung der numerischen Rechnungen eignet.

Sind, wie oben, $\alpha, \beta, \gamma \ldots$ die Wurzeln einer Gleichung und ist $\alpha$ die absolut grösste unter ihnen, so dass keine der anderen der Wurzel $\alpha$ an absolutem Werth gleichkommt, so hat
\Weq{e-1-111-1}{1}{\sqrt[m]{\alpha^m + \beta^m + \gamma^m + \cdots}}
mit unbegrenzt wachsendem $m$ den Werth $\alpha$ zur Grenze; es ist sogar die Convergenz gegen $\alpha$ eine noch bessere, als bei dem im vorigen Paragraphen betrachteten Quotienten
\[\frac{\alpha^m + \beta^m + \gamma^m + \cdots}{\alpha^{m-1} + \beta^{m-1} + \gamma^{m-1} + \cdots},\]
wie man erkennt, wenn man nach dem verallgemeinerten binomischen Lehrsatz:
\[\begin{aligned}
\sqrt[m]{\alpha^m + \beta^m + \gamma^m + \cdots} &= \alpha\sqrt[m]{1 + \left(\frac{\beta}{\alpha}\right)^m + \left(\frac{\gamma}{\alpha}\right)^m + \cdots} \\
&= \alpha\left[1 + \frac{1}{m}\left(\frac{\beta}{\alpha}\right)^m + \frac{1}{m}\left(\frac{\gamma}{\alpha}\right)^m + \cdots\right]
\end{aligned}\]
setzt.

Die absolut kleinste unter den Wurzeln erhält man nach demselben Princip als Grenzwerth von
\Weq{e-1-111-2}{2}{\dfrac{1}{\sqrt[m]{\dfrac{1}{\alpha^m} + \dfrac{1}{\beta^m} + \dfrac{1}{\gamma^m} + \cdots}},}
und wenn $p$ ein beliebiger Werth ist, so erhält man die dem Werth $p$ am nächsten liegende Wurzel als Grenzwerth von
\Weq{e-1-111-3}{3}{p + \dfrac{1}{\sqrt[m]{\dfrac{1}{(\alpha-p)^m} + \dfrac{1}{(\beta-p)^m} + \cdots}}.}

Wenn man die Gleichung $f(x)$ durch die Substitution
\[y = \frac{1}{x}, \qquad y = \frac{1}{x - p}\]
transformirt, so gehen die Ausdrücke \Go{\Here-e-1-111-2}{(2)}, \Go{\Here-e-1-111-3}{(3)} aus dem Ausdruck \Go{\Here-e-1-111-1}{(1)} hervor, auf den wir uns daher jetzt beschränken wollen.

\NFolio{1}{346}Wendet man die Formel \Go{\Here-e-1-111-1}{(1)} auf eine reelle Gleichung an, so ist $\alpha^m + \beta^m + \gamma^m + \cdots$ eine reelle Zahl; und wenn die absolut grösste Wurzel $\alpha$ reell ist, so ist auch die $m^{\text{te}}$ Wurzel reell zu nehmen. Ist aber $m$ eine gerade Zahl, so muss man, um über das Vorzeichen zu entscheiden, noch wissen, ob $\alpha$ positiv oder negativ ist. Nöthigenfalls wird darüber durch Einsetzen des gefundenen Näherungswerthes in die gegebene Gleichung entschieden.

Ebenso wird man, wenn man die Formel \Go{\Here-e-1-111-1}{(1)} auf eine imaginäre Gleichung anwendet, entscheiden müssen, welche der verschiedenen $m^{\text{ten}}$ Wurzeln die richtige Annäherung giebt.

Die Ausdrücke
\[s_m = \alpha^m + \beta^m + \gamma^m + \cdots\]
lassen sich besonders einfach dann berechnen, wenn man für $m$ die auf einander folgenden Potenzen von 2, also $m = 2, 4, 8, 16 \ldots$ setzt, und liefern dann sehr gute Resultate.

Es ist $s_2$ der negative Coëfficient der $(n-1)^{\text{ten}}$ Potenz der Unbekannten in der Gleichung, deren Wurzeln die Quadrate der Wurzeln von $f(x)$ sind. Diese Gleichung wird aber leicht auf folgende Weise gebildet.

Man fasse in $f(x)$ die Glieder mit geraden und mit ungeraden Potenzen von $x$ zusammen und setze demnach
\[f(x) = \varphi(x^2) + x\,\psi(x^2).\]

Es ist dann
\[f_1(x) = \varphi(x)^2 - x\,\psi(x)^2 = 0\]
die Gleichung, deren Wurzeln die Quadrate der Wurzeln von $f(x)$ sind. Behandelt man $f_1(x)$ ebenso, so erhält man eine Gleichung, deren Wurzeln die vierten Potenzen der Wurzeln von $f(x)$ sind u.\,s.\,f.

Die Ausführung dieser Rechnung ist sehr einfach und führt meist nach wenigen Schritten zu einer guten Näherung.

Wir betrachten einige Beispiele.

Zunächst nehmen wir die Gleichung
\Weq{e-1-111-4}{4}{x^3 - 2x - 2 = 0,}
die eine reelle positive und zwei imaginäre Wurzeln hat. Die reelle Wurzel ist grösser als 1,7, und da das Product aller drei Wurzeln gleich 2 und $(1,7)^3 > 2$ ist, so ist der absolute Werth der beiden imaginären Wurzeln kleiner als die reelle Wurzel. Also ist die reelle Wurzel die absolut grösste und die Gräffe'sche
\NFolio{1}{347}Näherungsmethode muss auf sie führen. Man bekommt nun die Gleichungen, deren Wurzeln die zweite, vierte, achte \ldots\ Potenz der Gleichung \Go{\Here-e-1-111-4}{(4)} sind:
\[\begin{aligned}
x^3 - 4x^2 + 4x - 4 &= 0 \\
x^3 - 8x^2 - 16x - 16 &= 0 \\
x^3 - 96x^2 - 16^2 &= 0
\end{aligned}\]
und
\[x = \sqrt[8]{96} = 1{,}7692\ldots\]
ist bereits ein in den vier ersten Decimalen genauer Werth. Der nächste Schritt würde kein anderes Resultat ergeben (weil die erste Potenz der Unbekannten in der letzten Gleichung fehlt); aber der darauf folgende ergiebt den in der sechsten Decimale genauen Werth
\[x = \sqrt[32]{85032960} = 1{,}769293\ldots\]

Wir wollen noch ein zweites Beispiel einer Gleichung fünften Grades betrachten, das Gelegenheit bietet, mehrere der Sätze \Go{\Here-s-1-110}{des vorigen Paragraphen} anzuwenden. Das Beispiel ist, wie die früheren, der Theorie der complexen Multiplication der elliptischen Functionen entnommen. Es ist die Gleichung fünften Grades
\Weq{e-1-111-5}{5}{x^5 - x^3 - 2x^2 - 2x - 1 = 0.}

Wir leiten daraus die Gleichung ab, deren Wurzeln die Quadrate der Wurzeln von \Go{\Here-e-1-111-5}{(5)} sind, indem wir in
\[(x^5 - x^3 - 2x)^2 - (2x^2 - 1)^2 = 0
\Sic{1x80}\]
$x^2$ durch $x$ ersetzen. Dies giebt
\Weq{}{6}{x^5 - 2x^4 - 3x^3 - 1 = 0,}
und wenn wir dasselbe Verfahren zunächst noch zweimal anwenden, so erhalten wir die Gleichungen, deren Wurzeln die vierten und achten Potenzen der Wurzeln von \Go{\Here-e-1-111-5}{(5)} sind:
\Weq{}{7}{x^5 - 10x^4 + 9x^3 - 4x^2 - 1 = 0,}
\Weq{e-1-111-8}{8}{\Tight x^5 - 82x^4 + x^3 - 36x^2 - 8x - 1 = 0.}

Die letzte dieser Gleichungen eignet sich zur Discussion. Sie hat nach dem Cartesischen Lehrsatz (\Go{\Here-s-1-101}{\S.\,101}) wenigstens eine positive Wurzel.

Wenn wir für die Gleichung \Go{\Here-e-1-111-8}{(8)} die in dem Newton'schen Kriterium (\Go{\Here-s-1-101}{\S.\,101}) vorkommenden Functionen
\NFolio{1}{348}\[1, \quad 4a_1^2 - 10a_0a_2, \quad 6a_2^2 - 12a_1a_3\]
\[\Tight 6a_3^2 - 12a_2a_4, \quad 4a_4^2 - 10a_3a_5, \quad 1\]
bilden, so erhalten wir die Vorzeichen
\[+ \quad + \quad - \quad + \quad - \quad +\]
und \Go{\Here-e-1-111-8}{(8)} hat also nach \Go{\Here-s-1-101}{\S.\,101}, Lehrsatz VIII vier imaginäre Wurzeln. Die positive Wurzel ist jedenfalls grösser als 1, da die linke Seite von \Go{\Here-e-1-111-8}{(8)} für $x = 0$ und $x = 1$ negativ ist.

Um nun zu entscheiden, welche der Wurzeln den grössten absoluten Werth hat, wollen wir in \Go{\Here-e-1-111-8}{(8)} $x = 1 : z$ setzen und dann nach \Go{\Here-s-1-96}{\S.\,96}, 97 untersuchen, wie viele Wurzeln im Inneren des Einheitskreises in der $z$-Ebene liegen. Setzen wir also in
\[z^5 + 8z^4 + 36z^3 - z^2 + 82z - 1\]
$z = \cos\vartheta + i\sin\vartheta$, so erhalten wir den reellen und imaginären Theil:
\[\varphi = \cos 5\vartheta + 8\cos 4\vartheta + 36\cos 3\vartheta - \cos 2\vartheta + 82\cos\vartheta - 1\]
\[\Tight \psi = \sin 5\vartheta + 8\sin 4\vartheta + 36\sin 3\vartheta - \sin 2\vartheta + 82\sin\vartheta.\]

Es lässt sich nun zeigen, dass $\psi$ positiv ist, wenn $0 < \vartheta < \pi$ und folglich negativ, wenn $0 > \vartheta > -\pi$, dass also der Einheitskreis in zwei Segmente getheilt ist, in denen $\psi$ entgegengesetzte Vorzeichen hat. Daraus folgt nach \Go{\Here-s-1-96}{\S.\,96}, dass im Inneren des Kreises nur eine Wurzel liegen kann, und dies ist die reelle Wurzel, während die imaginären Wurzeln ausserhalb liegen. Es folgt dann daraus für die Gleichung \Go{\Here-e-1-111-8}{(8)}, dass die reelle Wurzel den grössten absoluten Werth hat, und dass also dieser durch die Gräffe'sche Methode gefunden wird.

Um nun diese Eigenschaft der Function $\psi$ nachzuweisen, setzen wir $2\cos\vartheta = \xi$, und wenden die goniometrischen Formeln an:
\[\begin{aligned}
\sin 5\vartheta &= \sin\vartheta(\xi^4 - 3\xi^2 + 1) \\
\sin 4\vartheta &= \sin\vartheta(\xi^3 - 2\xi) \\
\sin 3\vartheta &= \sin\vartheta(\xi^2 - 1) \\
\sin 2\vartheta &= \sin\vartheta\,\xi.
\end{aligned}\]

Dadurch erhalten wir
\[\psi = \sin\vartheta[\xi^4 + \xi^2(8\xi + 33) + (47 - 17\xi)],\]
woraus man sofort sieht, dass der Factor von $\sin\vartheta$ positiv bleibt, so lange $\xi$ zwischen $-2$ und $+2$ liegt.

\NFolio{1}{349}Die Gleichung \Go{\Here-e-1-111-8}{(8)} giebt nun selbst schon einen ziemlich guten Näherungswerth für die reelle Wurzel
\[x = \sqrt[8]{82} = 1{,}73471.\]

Ein genauerer Werth, den man erhält, wenn man noch zwei Schritte weiter geht, ist 1,73469, der in der fünften Decimale noch richtig ist.

Eine Einschliessung der gesuchten Wurzel in zwei Grenzen giebt diese Methode nicht. Das Kennzeichen, ob ein genügender Grad von Genauigkeit erreicht ist, besteht darin, dass, wenn $s_\mu$, $s_{\mu'}$ zwei auf einander folgende, zur Berechnung benutzte Potenzsummen der Wurzeln sind, diese sich mit genügender Genauigkeit verhalten, wie die $\mu^{\text{te}}$ zur $\mu'^{\text{ten}}$ Potenz einer Grösse, oder dass annähernd
\[\mu \log s_{\mu'} - \mu' \log s_\mu = 0\]
ist. Man muss aber diese Prüfung bei mehreren auf einander folgenden Gliedern vornehmen, da in besonderen Fällen diese Relation scheinbar erfüllt sein kann und bei der späteren Rechnung wieder aufhört.

\WSec{1}{112}{Trigonometrische Auflösung cubischer Gleichungen.}{Trigonometrische Auflösung cubischer Gleichungen.}
Wir besprechen nun noch einige auf Gleichungen von speciellen Formen anwendbare Methoden der numerischen Auflösung. Das Ziel dieser Methoden ist, die allgemein verbreiteten Tafeln der trigonometrischen Functionen und der Logarithmen für die Auflösung von Gleichungen nutzbar zu machen. Wir wenden uns zunächst zur Betrachtung der cubischen Gleichungen, die wir immer in der reducirten Form
\Weq{}{1}{x^3 + a x + b = 0}
annehmen, worin $a$ und $b$ reelle Zahlen sind. Da die Vertauschung von $x$ mit $-x$ gleichbedeutend ist mit der Vertauschung von $b$ mit $-b$, so können wir uns auf die Annahme beschränken, dass $b$ negativ sei, und es bleiben dann noch drei verschiedene Fälle zu betrachten. Wir setzen $b = -g$ und, je nachdem $a$ positiv oder negativ ist, $a = \pm e$. Dann haben wir
\[\Folio{1}{350}\begin{aligned}
&\text{a)}\quad x^3 + e x - g = 0\\
&\text{b)}\quad x^3 - e x - g = 0, &&\frac{e^3}{27} < \frac{g^2}{4}\\
&\text{c)}\quad x^3 - e x - g = 0, &&\frac{e^3}{27} > \frac{g^2}{4}.
\end{aligned}\]

Die Grenzfälle, dass eine der Grössen $e$, $g$, $4e^3 - 27g^2$ verschwindet, schliessen wir aus.

Um die Cardanische Formel anzuwenden (\Go{\Here-s-1-35}{\S.\,35}), setzen wir
\Weq{}{2}{R = \frac{g^2}{4} \pm \frac{e^3}{27},}
wo das obere Zeichen im Falle a), das untere in den Fällen b) und c) gilt. In den Fällen a) und b) ist nur eine Wurzel reell, in dem Falle c) (dem Casus irreducibilis) sind alle drei Wurzeln reell. Die Cardanische Formel giebt
\Weq{}{3}{x = \sqrt[3]{\frac{g}{2} + \sqrt{R}} + \sqrt[3]{\frac{g}{2} - \sqrt{R}}.}

Wir verfahren nun so in den drei Fällen:

a) Wir führen einen Winkel $\vartheta$ ein, den wir zwischen $0^0$ und $90^0$ wählen können, durch die Gleichung:
\Weq{e-1-112-4}{4}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\,\cotg \vartheta,}
also
\[\sqrt{R} = \sqrt{\frac{e^3}{27}}\,\frac{1}{\sin\vartheta},\]
\[\Tight \begin{aligned}
x &= \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \vartheta + \frac{1}{\sin\vartheta}} + \sqrt[3]{\cotg \vartheta - \frac{1}{\sin\vartheta}}\right)\\
&= \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \frac{\vartheta}{2}} - \sqrt[3]{\tg \frac{\vartheta}{2}}\right),
\end{aligned}\]
und wenn wir noch einen Winkel $\varphi$ aus
\Weq{e-1-112-5}{5}{\tg \frac{\vartheta}{2} = \tg \varphi^3}
bestimmen, so ergiebt sich
\Weq{e-1-112-6}{6}{x = 2\sqrt{\frac{e}{3}}\,\cotg 2\varphi.}

Die Winkel $\vartheta$, $\varphi$ und zuletzt $x$ findet man aus den logarithmisch trigonometrischen Tafeln nach den Formeln \Go{\Here-e-1-112-4}{(4)}, \Go{\Here-e-1-112-5}{(5)}, \Go{\Here-e-1-112-6}{(6)}.

\NFolio{1}{351}Um die imaginären Wurzeln zu erhalten, ersetzt man $\tg \varphi$ durch $\varrho\,\tg \varphi$, wenn $\varrho$ eine imaginäre dritte Einheitswurzel bedeutet.

b) Im zweiten Falle bestimmen wir den Winkel $\vartheta$, gleichfalls im ersten Quadranten, aus
\Weq{}{7}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\,\frac{1}{\sin\vartheta}}
\[\Tight \sqrt{R} = \sqrt{\frac{e^3}{27}}\,\cotg \vartheta\]
\[\Tight x = \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \frac{\vartheta}{2}} + \sqrt[3]{\tg \frac{\vartheta}{2}}\right),\]
\Weq{}{8}{\Tight \tg \frac{\vartheta}{2} = \tg \varphi^3,}
\Weq{}{9}{\Tight x = 2\sqrt{\frac{e}{3}}\,\frac{1}{\sin 2\varphi}.}
c) Im letzten Falle endlich, wo drei reelle Wurzeln vorhanden sind, setzen wir
\Weq{}{10}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\cos\vartheta}
\[\Tight \sqrt{R} = i\sqrt{\frac{e^3}{27}}\sin\vartheta\]
\[\Tight x = \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cos\vartheta + i\sin\vartheta} + \sqrt[3]{\cos\vartheta - i\sin\vartheta}\right),\]
oder nach dem Moivre'schen Satze:
\Weq{}{11}{x = 2\sqrt{\frac{e}{3}}\cos\frac{1}{3}\vartheta.}

Nimmt man $\vartheta$ wieder im ersten Quadranten, so erhält man für die beiden anderen gleichfalls reellen Wurzeln
\[-2\sqrt{\frac{e}{3}}\cos\frac{\pi + \vartheta}{3}, \qquad -2\sqrt{\frac{e}{3}}\cos\frac{\pi - \vartheta}{3}.\]

Alle diese Formeln sind für die logarithmische Rechnung eingerichtet.

\NextFolio{1}{352}\WSec{1}{113}{Die Gauss'sche Methode der Auflösung trinomischer Gleichungen.}{Die Gauss’sche Methode der Auflösung trinomischer Gleichungen.}
Gauss hat eine Methode angegeben, um die Wurzeln einer Gleichung, die nur drei Glieder enthält, in einfacher Weise numerisch aufzulösen. Solche Gleichungen kommen häufig vor und umfassen als Specialfälle alle quadratischen und die reducirten cubischen Gleichungen.

Es wird zunächst von einer solchen Gleichung, deren allgemeine Form
\Weq{}{1}{x^{m+n} + a x^m + b = 0}
ist, nur die positive Wurzel, wenn sie existirt, gesucht. Die etwaige negative ergiebt sich, wenn man $x$ durch $-x$ ersetzt.

Nach den Vorzeichen von $a$, $b$ hat man drei Fälle zu unterscheiden, da, wenn beide Vorzeichen positiv sind, keine positive Wurzel vorhanden ist. Wir betrachten also, indem wir mit $e$ und $g$ positive Zahlen bezeichnen, die drei Fälle:
\[\begin{aligned}
&\text{a)}\quad x^{m+n} + e x^m - g = 0,\\
&\text{b)}\quad x^{m+n} - e x^m - g = 0,\\
&\text{c)}\quad x^{m+n} - e x^m + g = 0.
\end{aligned}\]

In den beiden ersten Fällen haben wir nach dem Cartesischen Lehrsatz je eine positive Wurzel, im dritten können zwei oder keine positive Wurzel vorhanden sein.

Wir setzen nun mit Gauss
\[\lambda = \frac{g^n}{e^{m+n}},\]
und suchen die drei Gleichungen a), b), c) durch passende Substitutionen auf die Form:
\[\sin^2\Theta + \cos^2\Theta = 1\]
zurückzuführen. Wir setzen:
\Weq{e-1-113-2}{2}{\begin{aligned}
&\text{a)}\quad \frac{x^{m+n}}{g} = \sin\Theta^2, \quad \frac{e x^m}{g} = \cos\Theta^2, \quad \lambda = \frac{\sin\Theta^{2m}}{\cos\Theta^{2m+2n}},\\
&\text{b)}\quad g x^{-m-n} = \sin\Theta^2, \quad e x^{-n} = \cos\Theta^2, \quad \lambda = \frac{\sin\Theta^{2n}}{\cos\Theta^{2m+2n}},\\
&\text{c)}\quad \frac{x^n}{e} = \sin\Theta^2, \quad \frac{g x^{-m}}{e} = \cos\Theta^2, \quad \lambda = \sin\Theta^{2m}\cos\Theta^{2n}.
\end{aligned}}

\NFolio{1}{353}Die letzte Gleichung ergiebt die Unterscheidung der beiden Fälle, in denen die Gleichung c) zwei oder keine positive Wurzel hat.

Man erhält nämlich für das Maximum von $\sin\Theta^{2m}\cos\Theta^{2n}$ nach den Regeln der Differentialrechnung
\[\frac{m^m n^n}{(m+n)^{m+n}},\]
das für $\tg \Theta^2 = m:n$ erreicht wird. Wenn also $\lambda$ unter dieser Grenze liegt, so haben wir in c) zwei reelle Wurzeln, sonst keine. In den Formeln \Go{\Here-e-1-113-2}{(2)} ist $\lambda$ eine gegebene Grösse, und man hat nun aus den Tafeln den Winkel $\Theta$ zu suchen, der diesen Gleichungen genügt. Wenn man noch gar keine Kenntniss über die ungefähre Lage dieses Winkels hat, so ist es zweckmässig, für die erste Annäherung eine etwa von Grad zu Grad fortschreitende, auf zwei Decimalen abgekürzte Tafel zu benutzen, um den so gefundenen Werth mit Hülfe genauerer Tafeln zu verbessern.

Gauss benutzt nicht die trigonometrischen Tafeln, sondern die von ihm zuerst eingeführten Additions- und Subtractions-Logarithmen. Wir wollen dies an einem der Fälle in der Kürze zeigen. Die Einzelheiten für die praktische Anwendung der Methode sind in der Gauss'schen Abhandlung zu suchen\footnote{Beiträge zur Theorie der algebraischen Gleichungen, zweite Abtheilung (1849). Gauss Werke, Bd.~III, S.~85.}.

Die Tafeln der Additions- und Subtractions-Logarithmen, wie sie zuerst von Gauss eingeführt und berechnet sind, und wie sie sich jetzt auch in den gebräuchlichen Tabellenwerken finden, geben zu drei Zahlen, die grösser als 1 sind:
\[a, \quad b = 1+\frac{1}{a}, \quad c = 1+a,\]
die Brigg'schen Logarithmen:
\[A, \quad B, \quad C.\]

Ist $\Theta$ ein Winkel im \emph{ersten} Octanten, so kann man setzen:
\Weq{}{3}{a = \cotg \Theta^2, \quad b = \frac{1}{\cos\Theta^2}, \quad c = \frac{1}{\sin\Theta^2}, \quad 0 < \Theta < 45^0,}
und wenn $\Theta$ im \emph{zweiten} Octanten liegt:
\Weq{}{4}{a = \tg \Theta^2, \quad b = \frac{1}{\sin\Theta^2}, \quad c = \frac{1}{\cos\Theta^2}, \quad 45^0 < \Theta < 90^0.}

\NFolio{1}{354}Wir wollen dies auf den Fall b) anwenden; dabei ist zu unterscheiden, ob $\lambda$ kleiner oder grösser als $2^m$ ist, weil davon abhängt, ob $\Theta$ im ersten oder zweiten Octanten liegt. Es sind also wieder zwei Fälle zu unterscheiden:
\[\alpha)\quad \lambda < 2^m,\]
\[\Tight \lambda = \frac{b^m}{a^n} = \frac{c^m}{a^{m+n}} = \frac{b^{m+n}}{c^n},\]
\Weq{}{5}{\Tight x^{m+n} = gc, \quad x^n = eb, \quad x^m = \frac{ga}{e}.}
\[\Tight \beta)\quad \lambda > 2^m,\]
\[\Tight \lambda = a^{m+n}b^m = a^n c^m = \frac{c^{m+n}}{b^n},\]
\[\Tight x^{m+n} = gb, \quad x^n = ec, \quad x^m = \frac{g}{ea}.\]

Im Falle $\alpha)$ würde man also
\Weq{e-1-113-6}{6}{\log\lambda = mB - nA}
setzen und danach aus der Tafel die zusammengehörigen Werthe von $A$ und $B$ aufsuchen. Hat man diese gefunden, so ergiebt sich
\Weq{e-1-113-7}{7}{m\log x = A + \log g - \log e.}

Um den Gebrauch dieser Formeln an einem Beispiel zu erläutern, wollen wir die Gleichung betrachten:
\[x^3 - 2x - 2 = 0,\]
also $e = g = 2$, $m = 1$, $n = 2$, $\lambda = \frac{1}{2}$ setzen. Die Formel \Go{\Here-e-1-113-6}{(6)} giebt also
\Weq{}{8}{2A - B = 0{,}3010300}
und \Go{\Here-e-1-113-7}{(7)}
\Weq{}{9}{\log x = A.}

Um den ersten Näherungswerth von $A$ zu finden, benutzt man einen kleinen Auszug aus der Tafel:
\[\left|
\begin{array}{ll}
A = 0, & B = 0{,}301 \\
A = 0{,}1, & B = 0{,}254 \\
A = 0{,}2, & B = 0{,}212 \\
A = 0{,}3, & B = 0{,}176
\end{array}
\right|.\]

Es ergiebt sich daraus:
\[\begin{array}{c|c|c}
A & 2A - B & \text{Fehler} \\
\hline
0{,}2 & 0{,}188 & -0{,}113 \\
0{,}3 & 0{,}424 & +0{,}123
\end{array}\]

\NFolio{1}{355}Man kann hierauf die Interpolationsmethode anwenden, um einen genaueren Werth von $A$ zu erhalten, indem man den Gesammtfehler von $0{,}236$ nach Verhältniss der Theilfehler auf beide Werthe von $A$ vertheilt, also
\[A = 0{,}2 + \frac{0{,}1}{0{,}236}\,0{,}113 = 0{,}247\ldots\]
setzt.

Mit Hülfe einer siebenstelligen Tafel von Zach erhält man nun:
\[\begin{array}{c|c|c|c}
A & B & 2A - B & \text{Fehler} \\
\hline
0{,}247 & 0{,}1948581 & 0{,}2991419 & -0{,}0018881 \\
0{,}248 & 0{,}1944969 & 0{,}3015031 & +0{,}0004731
\end{array}\]
und durch abermalige Anwendung der Interpolation
\[A = 0{,}2477996\]
odre\Sic{1x81}
\[x = 1{,}769292.\]

\WSec{1}{114}{Berechnung der imaginären Wurzeln einer trinomischen Gleichung.}{Berechnung der imaginären Wurzeln einer trinomischen Gleichung.}
Gauss hat auch für die Berechnung der imaginären Wurzeln einer trinomischen Gleichung ein Verfahren angegeben, das wir hier noch kurz besprechen wollen. Wir machen die Annahme reeller Coëfficienten, obwohl die Methode auch auf den allgemeinen Fall anwendbar ist. Wir wollen die Gleichung in die Form setzen:
\Weq{e-1-114-1}{1}{x^{m+n} - ex^m - g = 0,}
brauchen uns aber hier nicht auf positive Werthe von $e$ und $g$ zu beschränken.

Wir setzen
\[x = re^{i\vartheta}\]
und erhalten, indem wir den imaginären Theil in \Go{\Here-e-1-114-1}{(1)} für sich Null setzen,
\Weq{e-1-114-2}{2}{r^n = \frac{e\sin m\vartheta}{\sin(n+m)\vartheta};}
\NFolio{1}{356}solcher Gleichungen erhalten wir aber noch zwei, wenn wir \Go{\Here-e-1-114-1}{(1)} mit $x^{-m}$ und mit $x^{-m-n}$ multipliciren. Dies giebt
\Weq{e-1-114-3}{3}{r^{n+m} = \frac{-g\sin m\vartheta}{\sin n\vartheta},}
\Weq{e-1-114-4}{4}{\Tight r^m = \frac{-g\sin(n+m)\vartheta}{e\sin n\vartheta},}
und von diesen drei Gleichungen folgt jede aus den beiden anderen. Wenn man $r$ aus zwei von ihnen eliminirt, so ergiebt sich, wenn, wie oben
\[\lambda = \frac{g^n}{e^{n+m}}\]
gesetzt wird,
\Weq{e-1-114-5}{5}{\lambda = (-1)^n \frac{\sin n\vartheta^n \sin m\vartheta^m}{\sin(n+m)\vartheta^{n+m}}.}

Man kann, da man von den beiden conjugirten Wurzeln nur die eine zu berechnen braucht, $\vartheta$ auf den ersten Quadranten beschränken, muss aber dann unter Umständen auch $r$ negativ annehmen.

Wie man nun aus der Formel \Go{\Here-e-1-114-5}{(5)} mittelst der trigonometrischen Tafeln den Winkel $\vartheta$ und dann aus einer der drei Formeln \Go{\Here-e-1-114-2}{(2)}, \Go{\Here-e-1-114-3}{(3)}, \Go{\Here-e-1-114-4}{(4)} den zugehörigen Werth von $r$ berechnet, das wollen wir nun an dem vorhin betrachteten Beispiel
\[x^3 - 2x - 2 = 0\]
noch nachweisen.

Hier wird die Gleichung \Go{\Here-e-1-114-5}{(5)}
\Weq{}{6}{\frac{1}{2} = \frac{\sin 2\vartheta^2 \sin\vartheta}{\sin 3\vartheta^3},}
oder
\Weq{}{7}{3\log\sin 3\vartheta - 2\log\sin 2\vartheta - \log\sin\vartheta = 0{,}3010300,}
woraus zunächst ersichtlich ist, dass der Winkel $\vartheta$ in dem Intervall von 0 bis $60^0$ liegt. Man findet zunächst nach wenigen Versuchen, dass $\vartheta$ zwischen $33^0$ und $34^0$ liegt, und wenn man dann für diese beiden Werthe die Differenz
\Weq{e-1-114-8}{8}{3\log\sin 3\vartheta - 2\log\sin 2\vartheta - \log\sin\vartheta - 0{,}3010300}
berechnet, so erhält man zunächst auf drei Decimalen
\[0{,}026, \quad -0{,}013,
\Sic{1x82}\]
und hieraus ergiebt sich durch Interpolation der genauere Werth
\[\vartheta = 33^0\,40'.\]

\NFolio{1}{357}Hierauf berechnet man die Differenz \Go{\Here-e-1-114-8}{(8)} mit etwas grösserer Genauigkeit, etwa auf fünf Stellen für einige Winkel in der Nähe der Werthe $30^0\,40'$\Sic{1x83}, von Minute zu Minute fortschreitend, und findet aus der Vorzeichenänderung, dass $\vartheta$ zwischen
\[33^0\,41' \text{ und } 33^0\,42'\]
liegt. Wenn man nun für diese beiden Werthe die Rechnung auf sieben Stellen durchführt, so ergiebt sich wieder durch Interpolation der genauere Werth
\[\vartheta = 33^0 \quad 41' \quad 20{,}6''.\]

Aus den Formeln \Go{\Here-e-1-114-3}{(3)} oder \Go{\Here-e-1-114-4}{(4)} sieht man, dass hier $r$ negativ ist, und man erhält $r$ sehr einfach aus einer dieser Gleichungen. Man findet die Brigg'schen Logarithmen:
\[\begin{aligned}
\log(-r) &= 0{,}0266148\\
\log\cos\vartheta &= 9{,}9201547 - 10\\
\log\sin\vartheta &= 9{,}7440458 - 10.
\end{aligned}
\Sic{1x84}\]

Also sind die beiden imaginären Wurzeln:
\[-0{,}884646 \pm 0{,}589740\,i.\]

\UnitStart{c-1-11}{1}{Abschnitt 11. Kettenbrüche.}{Band I, Abschnitt 11}
\NextFolio{1}{358}\ChapterHead{Elfter Abschnitt.}{Kettenbrüche.}
\WSec{1}{115}{Verwandlung rationaler Brüche in Kettenbrüche.}{Verwandlung rationaler Brüche in Kettenbrüche.}
Wenn man eine natürliche Zahl $m$ durch eine andere $n$ nach den gewöhnlichen Regeln dividirt, so erhält man einen Quotienten und einen Rest, der positiv und kleiner als der Divisor $n$ ist. Bedeutet $a$ den Quotienten und $r$ den Rest, so ist
\Weq{e-1-115-1}{1}{m = an + r.}

Alle Zahlen $m, m', m''\ldots$, die denselben Rest geben, heissen \emph{restgleich} oder \emph{congruent} nach dem \emph{Modul} $n$, und man drückt dies nach Gauss durch das Zeichen aus:
\Weq{}{2}{m \equiv m' \pmod{n}.}
Eine solche Formel wird eine \emph{Congruenz} genannt.

Wenn wir also das System der Zahlen
\[r = 0, 1, 2 \ldots n - 1\]
betrachten, so ist jede beliebige (positive oder negative) ganze Zahl $m$ \emph{einer} und nur \emph{einer} von diesen Zahlen nach dem Modul $n$ congruent. Dieselbe Eigenschaft hat aber auch jedes System von Zahlen
\[s = m_0, m_1, m_2 \ldots m_{n-1},\]
die so ausgewählt sind, dass unter ihren Resten alle Zahlen $r$ (und jede nur einmal) vorkommt. Es ist dann jede beliebige Zahl $m$ einer und nur einer der Zahlen $s$ nach dem Modul $n$
\NFolio{1}{359}congruent. Ein solches Zahlensystem wollen wir ein \emph{volles Restsystem} für den Modul $n$ nennen. Ein solches volles Restsystem bilden z.\,B. bei ungeradem $n$ die Zahlen
\[\varrho = \frac{-n+1}{2}, \ \frac{-n+3}{2} \cdots -1, 0, 1, 2 \cdots \frac{n-1}{2}.\]

Die Zahlen $r$ heissen die \emph{kleinsten} (oder \emph{kleinsten positiven) Reste}, die Zahlen $\varrho$ die \emph{absolut kleinsten Reste}.

Um nun die in \Go{\Here-e-1-115-1}{(1)} angedeutete Division fortzusetzen, wollen wir $m, n, r$ durch $m, m_1, m_2$ bezeichnen, und dann wieder den Quotienten und den Rest der Division von $m_1$ durch $m_2$ mit $a_1, m_3$ u.\,s.\,f. Setzen wir ausserdem noch $a_0$ für $a$, so ergiebt sich eine Reihe von Gleichungen:
\Weq{e-1-115-3}{3}{\begin{aligned}
m &= a_0\, m_1 + m_2\\
m_1 &= a_1\, m_2 + m_3\\
m_2 &= a_2\, m_3 + m_4\\
&\ \cdots\cdots\cdots\cdots\\
m_{\nu-1} &= a_{\nu-1}\, m_\nu + m_{\nu+1},
\end{aligned}}
die sich so lange fortsetzen lässt, als keiner der Reste verschwindet, d.\,h. so lange, als keine der Divisionen aufgeht. Weil aber
\[m_1 > m_2 > m_3 > \cdots\]
ist, so muss, da es nur eine endliche Anzahl von positiven Zahlen giebt, die kleiner als $m_1$ sind, nach einer endlichen Anzahl von Theilungen die Division aufgehen. Wenn $m_\nu$ durch $m_{\nu+1}$ theilbar ist, so ist $m_{\nu+1}$ der \emph{grösste gemeinschaftliche Theiler von $m$ und} $m_1$.

Denn $m_{\nu+1}$ ist dann nach den Gleichungen \Go{\Here-e-1-115-3}{(3)} Theiler aller vorausgehenden $m_\mu$, und umgekehrt ist jeder gemeinsame Theiler zweier benachbarter $m_\mu$ auch Theiler aller folgenden, also auch von $m_{\nu+1}$.

Wenn daher $m$ und $m_1$ ausser 1 keinen gemeinsamen Theiler haben (wenn sie also \emph{theilerfremd} oder \emph{relativ prim} sind), so muss $m_{\nu+1} = 1$ sein, und wir können die Gleichungen \Go{\Here-e-1-115-3}{(3)} so darstellen:
\Weq{}{4}{\frac{m}{m_1} = a_0 + \frac{m_2}{m_1}, \quad
\frac{m_1}{m_2} = a_1 + \frac{m_3}{m_2}, \cdots
\frac{m_{\nu-1}}{m_\nu} = a_{\nu-1} + \frac{1}{m_\nu}.}

\NFolio{1}{360}Dies giebt die Entwickelung des Bruches $m:m_1$ oder $m:n$ in einen \Example{78}\emph{Kettenbruch}. Wir erhalten successive
\Weq{e-1-115-5}{5}{\frac{m}{n} = a_0 + \cfrac{1}{\dfrac{m_1}{m_2}}, \quad
\frac{m}{n} = a_0 + \cfrac{1}{a_1 + \cfrac{1}{\dfrac{m_2}{m_3}}} \cdots,}
und endlich
\Weq{e-1-115-6}{6}{\frac{m}{n} = a_0 + \cfrac{1}{a_1 + \cfrac{1}{a_2 + \cdots + \cfrac{1}{a_{\nu-1} + \cfrac{1}{m_\nu}}}},}
wofür wir, des bequemeren Druckes wegen, auch
\Weq{e-1-115-7}{7}{\begin{aligned}
\frac{m}{n} &= \left(a_0, \frac{m_1}{m_2}\right), \quad \frac{m}{n} = \left(a_0, a_1, \frac{m_2}{m_3}\right)\\
\frac{m}{n} &= (a_0, a_1, a_2 \ldots a_{\nu-1}, m_\nu)
\end{aligned}}
setzen.

Hierzu ist noch Folgendes zu bemerken: Jeder positive rationale Bruch lässt sich in die Form $m:n$ setzen, so dass $m$ und $n$ relativ prim sind, und daher können wir jeden solchen Bruch in einen Kettenbruch von der Form \Go{\Here-e-1-115-6}{(6)} oder \Go{\Here-e-1-115-7}{(7)} entwickeln. Auch für negative rationale Brüche gilt dies, wenn wir für die Zahl $a_0$ auch negative Werthe zulassen. Die $a_1, a_2 \ldots a_{\nu-1}, m_\nu$ sind aber auch dann positive ganze Zahlen. Diese Zahlen sind vollkommen und unzweideutig bestimmt. Nur in einer Beziehung steht uns noch eine Willkür offen.

Es ist nämlich nach der bis jetzt getroffenen Bestimmung der letzte der Theilnenner $m_\nu$ grösser als 1, da wir angenommen haben, dass $m_{\nu+1}$ der erste unter den Resten sein sollte, der gleich 1 ist. Demnach können wir, wenn $a_\nu$ eine positive ganze Zahl ist, entweder
\[m_\nu = a_\nu,\]
oder
\[m_\nu = a_\nu + \frac{1}{1}\]
setzen und erhalten daher die zwei Darstellungen durch Kettenbrüche:
\Weq{}{8}{\Folio{1}{361}\frac{m}{n} = (a_0, a_1, a_2 \ldots a_\nu)
= (a_0, a_1, a_2 \ldots a_\nu, 1).}

I. \emph{Es lässt sich also jeder rationale Bruch in einen Kettenbruch entwickeln, der nach Belieben eine gerade oder eine ungerade Anzahl von \Example{159}Theilnennern hat.}

Die in den Formeln \Go{\Here-e-1-115-5}{(5)} vorkommenden Zahlen
\[\frac{m_1}{m_2}, \ \frac{m_2}{m_3}, \ \frac{m_3}{m_4} \ldots,\]
nennen wir die \emph{Schlusszahlen} des Kettenbruches, die Zahlen $a_0, a_1, a_2 \ldots$ sollen die \emph{Theilnenner} heissen (obwohl $a_0$ nicht eigentlich als Nenner auftritt).

Ersetzen wir $m$ durch eine nach dem Modul $n$ congruente Zahl $m'$, so unterscheiden sich die beiden Brüche $m:n$ und $m':n$ nur um eine ganze Zahl; die Kettenbruchentwickelungen unterscheiden sich also nur in ihren ersten Gliedern $a_0$.

\WSec{1}{116}{Kettenbruchentwickelung irrationaler Zahlen.}{Kettenbruchentwickelung irrationaler Zahlen.}
Wenn $x$ eine reelle irrationale Zahl ist, so wird es immer eine und nur eine ganze Zahl $a_0$ geben, so dass $x$ zwischen $a_0$ und $a_0 + 1$ liegt. $a_0$ ist positiv, wenn $x$ grösser als 1 ist, Null, wenn $x$ ein positiver echter Bruch ist, und negativ, wenn $x$ negativ ist. Setzen wir also
\[x = a_0 + \frac{1}{x_1},\]
so ist $x_1$ ein positiver unechter Bruch, also wenn $a_1$ die zunächst \emph{unter} $x_1$ gelegene ganze Zahl ist, $a_1$ positiv. Wir setzen
\[\begin{aligned}
x_1 &= a_1 + \frac{1}{x_2}, \\
x_2 &= a_2 + \frac{1}{x_3}, \\
&\ \cdots\cdots\cdots \\
x_{n-1} &= a_{n-1} + \frac{1}{x_n},
\end{aligned}\]
\NFolio{1}{362}so dass $x_1, x_2 \ldots x_n$ positive unechte Brüche, $a_1, a_2 \ldots a_{n-1}$ ganze positive Zahlen sind.

Nach der Bezeichnung des vorigen Paragraphen ist also $x$ gleich dem Kettenbruch
\[(a_0, a_1, a_2 \ldots a_{n-1}, x_n).\]

Diese Kettenbruchentwickelung lässt sich aber, wenn $x$ irrational ist, \emph{unbegrenzt fortsetzen}, d.\,h. wir können $n$ beliebig gross annehmen. Es entsteht der folgende aus dem vorangehenden dadurch, dass man
\[x_n = a_n + \frac{1}{x_{n+1}}\]
setzt. Auch hier nennen wir die ganzen Zahlen $a_0, a_1, a_2 \ldots a_{n-1}$ die \emph{Theilnenner}, $x_n$ die \emph{Schlusszahl}.

Die Kettenbruchentwickelung der rationalen Zahlen ist als Specialfall darin enthalten. Der Kettenbruch kann (nach Satz I.) höchstens um ein Glied fortgesetzt werden, wenn die Schlusszahl eine ganze Zahl ist.

\WSec{1}{117}{Die Näherungsbrüche.}{Die Näherungsbrüche.}
Wenn wir einen Kettenbruch
\Weq{e-1-117-1}{1}{x = (a_0, a_1, a_2 \ldots a_{n-1}, x_n),}
worin wir $x_n$ als eine variable Grösse ansehen können, in einen gewöhnlichen Bruch verwandeln, so erhalten wir im Zähler und im Nenner einen linearen Ausdruck in $x_n$. Es wird also
\Weq{e-1-117-2}{2}{x = \frac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}},}
worin $P_n$, $Q_n$, $P_{n-1}$, $Q_{n-1}$ ganze rationale Functionen der $a_0, a_1, a_2 \ldots a_{n-1}$ sind. Dass dies richtig ist, ergiebt sich für die ersten Werthe $n = 1, 2 \ldots$ durch unmittelbare Rechnung:
\[\begin{aligned}
x &= a_0 + \frac{1}{x_1} = \frac{a_0 x_1 + 1}{x_1}\\
&= a_0 + \cfrac{1}{a_1 + \cfrac{1}{x_2}} = \frac{(a_0 a_1 + 1)x_2 + a_0}{a_1 x_2 + 1}.
\end{aligned}\]

\NFolio{1}{363}Wenn wir die Formel \Go{\Here-e-1-117-2}{(2)} für $n$ schon als bewiesen voraussetzen, so erhalten wir, wenn wir
\[x_n = a_n + \frac{1}{x_{n+1}}\]
setzen:
\[x = \frac{(P_n a_n + P_{n-1}) x_{n+1} + P_n}{(Q_n a_n + Q_{n-1}) x_{n+1} + Q_n}.\]

\emph{Das ist aber die Formel, die sich aus \Go{\Here-e-1-117-2}{(2)} durch Vertauschung von $n$ mit $n+1$ ergiebt, wenn wir das folgende Bildungsgesetz für die $P_n$, $Q_n$ annehmen:}
\Weq{e-1-117-3}{3}{\begin{aligned}
P_{n+1} &= a_n P_n + P_{n-1} \\
Q_{n+1} &= a_n Q_n + Q_{n-1}.
\end{aligned}}

Diese Formeln bestimmen vollständig die $P_n$, $Q_n$ für $n = 2, 3, 4 \ldots$, wenn wir noch die Bestimmung hinzufügen:
\Weq{}{4}{\begin{aligned}
P_0 &= 1, & P_1 &= a_0, \\
Q_0 &= 0, & Q_1 &= 1.
\end{aligned}}

Die Brüche
\[\frac{P_0}{Q_0}, \ \frac{P_1}{Q_1}, \ \frac{P_2}{Q_2} \ldots,\]
von denen der erste mit dem Nenner Null nur formell, der Uebereinstimmung wegen, eingeführt ist, heissen die \Example{101}\emph{Näherungsbrüche} des Kettenbruches \Go{\Here-e-1-117-1}{(1)}, $P_n$ der Zähler und $Q_n$ der Nenner des $n^{\text{ten}}$ Näherungsbruches.

Das Bildungsgesetz \Go{\Here-e-1-117-3}{(3)} zeigt, dass, wenn die $a$ ganze Zahlen sind, auch $P_n$ und $Q_n$ ganze Zahlen sind. Sind die Theilnenner von $a_1$ an positiv, so sind die Nenner $Q_1, Q_2, Q_3 \ldots$ alle \emph{positiv} und wachsen mit $n$, und zwar, da es ganze Zahlen sind, ins Unendliche. Nur in dem besonderen Falle, wo $a_1 = 1$ ist, ist $Q_1 = Q_2 = 1$ und das Wachsen beginnt erst von $Q_3$ an, und wir können also den Satz formuliren:

II. \emph{Sind} $Q_{n-1}, Q_n$ \emph{die Nenner von zwei auf einander folgenden Näherungsbrüchen, so ist}
\[0 \leqq Q_{n-1} \leqq Q_n, \quad Q_n = \infty \ \text{für} \ n = \infty,\]
\emph{wo die Gleichheit mit der unteren Grenze 0 nur bei $n = 1$, mit der oberen Grenze $Q_n$ nur bei $n = 2$ vorkommen kann.}

\NFolio{1}{364}Die $P_1, P_2, P_3 \ldots$ sind, wenn $a_0$ positiv ist, gleichfalls alle positiv, wenn $a_0$ negativ ist, so sind sie alle negativ, mit etwaiger Ausnahme von $P_2 = a_0 a_1 + 1$, was gleich Null sein kann. Die $Q_n$ sind von $a_0$ ganz unabhängig. In welcher Weise die $P_n$ von $a_0$ abhängen, können wir auf folgende Art erkennen.

Nehmen wir die Zahlenreihe
\[a_1, \ a_2, \ a_3, \ a_4 \ldots\]
als gegeben an und betrachten die Recursionsformel
\Weq{e-1-117-5}{5}{T_{n+1} = a_n T_n + T_{n-1},}
so ist dadurch $T_n$ vollständig für alle $n$ bestimmt, wenn $T_0$ und $T_1$ gegeben sind.

Nehmen wir zwei specielle Fälle $Q_n$ und $R_n$, die durch die Bedingungen
\Weq{e-1-117-6}{6}{\begin{aligned}
R_0 &= 1, & R_1 &= 0 \\
Q_0 &= 0, & Q_1 &= 1
\end{aligned}}
bestimmt sind, so erhält man die allgemeine Lösung der Gleichung \Go{\Here-e-1-117-5}{(5)} in der Form
\Weq{}{7}{T_n = T_0 R_n + T_1 Q_n}
und hierin ist also auch
\Weq{}{8}{P_n = R_n + a_0 Q_n}
enthalten. Wenn wir zwei Lösungen von \Go{\Here-e-1-117-5}{(5)} betrachten, $T_n$ und $S_n$, also:
\[\begin{aligned}
T_{n+1} &= a_n T_n + T_{n-1} \\
S_{n+1} &= a_n S_n + S_{n-1},
\end{aligned}\]
so folgt durch Elimination von $a_n$
\[T_{n+1} S_n - T_n S_{n+1} = -(T_n S_{n-1} - T_{n-1} S_n),\]
oder wenn wir
\[T_n S_{n+1} - S_n T_{n+1} = \Delta_n\]
setzen,
\Weq{e-1-117-9}{9}{\Delta_n = -\Delta_{n-1} = \Delta_{n-2} = \cdots = (-1)^n \Delta_0.}

Für $T_n = R_n$ und $S_n = Q_n$ ist aber $\Delta_0 = 1$, [nach \Go{\Here-e-1-117-6}{(6)}], also nach \Go{\Here-e-1-117-9}{(9)}
\[R_n Q_{n+1} - Q_n R_{n+1} = (-1)^n,\]
oder, indem man $n$ in $n-1$ verwandelt und das Zeichen umkehrt:
\Weq{}{10}{R_n Q_{n-1} - Q_n R_{n-1} = (-1)^n.}

Wendet man dies auf zwei Functionen $T_n$, $S_n$ an, die durch
\[T_n = T_0 R_n + T_1 Q_n, \quad S_n = S_0 R_n + S_1 Q_n\]
\NFolio{1}{365}definirt sind, so folgt
\[T_n S_{n-1} - S_n T_{n-1} = (-1)^n (T_0 S_1 - T_1 S_0),\]
also im Besonderen
\Weq{}{11}{P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n.}

Diese Formel, von der wir noch mannigfache Anwendung machen werden, zeigt, dass die Zahlen $P_n$, $Q_n$ ohne gemeinsamen Theiler sind, dass also die Näherungsbrüche $P_n : Q_n$ nicht durch Heben reducirt werden können.

Ist der Kettenbruch ein endlicher, ist also die Schlusszahl $x_{n-1} = a_{n-1}$ eine ganze Zahl, so setzen wir die Bildung der Näherungsbrüche nicht weiter fort als bis zu
\[\frac{P_n}{Q_n} = \frac{P_{n-1} a_{n-1} + P_{n-2}}{Q_{n-1} a_{n-1} + Q_{n-2}},\]
und die Formel \Go{\Here-e-1-117-2}{(2)} zeigt, dass dann also der \emph{letzte Näherungsbruch mit dem Werthe des Kettenbruches übereinstimmt.}

\WSec{1}{118}{Lösung unbestimmter Gleichungen mit zwei Unbekannten.}{Lösung unbestimmter Gleichungen mit zwei Unbekannten.}
Die zuletzt gefundenen Formeln führen zur Lösung einer Aufgabe, die in vielen Anwendungen vorkommt:

\emph{Es seien $\alpha$, $\beta$ zwei gegebene ganze Zahlen ohne gemeinsamen Theiler, es sollen zwei andere ganze Zahlen gefunden werden, die der Bedingung genügen:}
\Weq{e-1-118-1}{1}{\alpha y - \beta x = 1.}

Diese Aufgabe hat, wenn sie überhaupt lösbar ist, unendlich viele Lösungen, die alle aus einer von ihnen abgeleitet werden können.

Ist nämlich $x_0$, $y_0$ eine Lösung, also
\Weq{e-1-118-2}{2}{\alpha y_0 - \beta x_0 = 1,}
so folgt durch Subtraction von \Go{\Here-e-1-118-1}{(1)} und \Go{\Here-e-1-118-2}{(2)}
\[\alpha (y - y_0) = \beta (x - x_0),\]
woraus zu schliessen ist, da $\alpha$ mit $\beta$ keinen gemeinsamen Theiler
\NFolio{1}{366}hat, dass $x - x_0$ durch $\alpha$ theilbar ist; setzen wir demnach, indem wir mit $h$ eine willkürliche ganze Zahl bezeichnen,
\[x = x_0 + h \alpha,\]
so folgt:
\[y = y_0 + h \beta,\]
und in dieser Form sind alle Lösungen von \Go{\Here-e-1-118-1}{(1)} enthalten.

Wir brauchen also nur noch \emph{eine} Lösung von \Go{\Here-e-1-118-1}{(1)} zu suchen, die wir immer auf folgende Weise erhalten. Wir setzen $\beta$ als positiv voraus, was die Allgemeinheit nicht wesentlich beschränkt, da wir eventuell $x$ in $-x$ verwandeln können, und entwickeln nach \Go{\Here-s-1-115}{\S.\,115} die rationale Zahl $\alpha : \beta$ in einen Kettenbruch:
\[\frac{\alpha}{\beta} = (a_0, a_1, a_2 \ldots a_{n-1}).\]

Hiervon bilden wir die Näherungsbrüche
\[\frac{P_0}{Q_0}, \quad \frac{P_1}{Q_1}, \quad \frac{P_2}{Q_2} \cdots \frac{P_{n-1}}{Q_{n-1}}, \quad \frac{P_n}{Q_n},\]
so dass
\[\frac{\alpha}{\beta} = \frac{P_n}{Q_n}.\]

Da aber $\alpha$, $\beta$ sowohl als $P_n$, $Q_n$ ohne gemeinsamen Theiler sind, und da $\beta$ und $Q_n$ positiv sind, so folgt
\[\alpha = P_n, \quad \beta = Q_n.\]
Da nun ferner nach \Go{\Here-s-1-117}{\S.\,117}
\[P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n\]
ist, so folgt, dass
\Weq{}{3}{x = (-1)^n P_{n-1}, \quad y = (-1)^n Q_{n-1}}
ganze Zahlen sind, die der Gleichung \Go{\Here-e-1-118-1}{(1)} genügen, womit also die Aufgabe vollständig gelöst ist.

Die Rechnung ist bei mässig grossen Zahlen ziemlich einfach.

Setzen wir z.\,B. $\alpha = 24335$, $\beta = 3588$, so erhalten wir zunächst nach \Go{\Here-s-1-115}{\S.\,115} den Kettenbruch:
\[\frac{24335}{3588} = (6,\ 1,\ 3,\ 1,\ 1,\ 2,\ 6,\ 2,\ 1,\ 1,\ 4),\]
und die Näherungsbrüche
\[\frac{1}{0}, \quad \frac{6}{1}, \quad \frac{7}{1}, \quad \frac{27}{4}, \quad \frac{34}{5}, \quad \frac{61}{9}, \quad \frac{156}{23}, \quad \frac{997}{147}, \quad \frac{2150}{317}, \quad \frac{3147}{464},\]
\[\Tight \frac{5297}{781}, \quad \frac{24335}{3588},\]
\NFolio{1}{367}und da hier $n = 11$, also ungerade ist, so hat man zu setzen:
\[x = -5297, \quad y = -781.\]

Dies sind die absolut kleinsten Werthe von $x$, $y$, die der Gleichung \Go{\Here-e-1-118-1}{(1)} genügen.

Die kleinste positive Lösung erhält man daraus, wenn man $\alpha$ und $\beta$ dazu addirt, also
\[x = 19038, \quad y = 2807.\]

Hierauf wird auch die Lösung der allgemeineren Gleichung
\Weq{e-1-118-4}{4}{\alpha y - \beta x = \gamma}
in ganzen Zahlen $x$, $y$ zurückgeführt.

Zunächst ist klar, dass, wenn \Go{\Here-e-1-118-4}{(4)} überhaupt lösbar sein soll, jeder gemeinsame Theiler von $\alpha$ und $\beta$ auch Theiler von $\gamma$ sein muss. Ein solcher gemeinsamer Theiler wird dann durch Division weggeschafft. Wir nehmen also auch hier an, dass $\alpha$ und $\beta$ keinen gemeinsamen Theiler haben. Dann folgt ebenso wie oben, dass alle Lösungen von \Go{\Here-e-1-118-4}{(4)} aus einer von ihnen, $x_0$, $y_0$, erhalten werden in der Form
\[x = x_0 + h \alpha, \quad y = y_0 + h \beta,\]
worin $h$ eine unbestimmte ganze Zahl ist. Setzt man dann in \Go{\Here-e-1-118-4}{(4)}
\[x = \gamma \xi, \quad y = \gamma \eta,\]
und theilt durch $\gamma$, so geht \Go{\Here-e-1-118-4}{(4)} über in
\[\alpha \eta - \beta \xi = 1,\]
also in eine Gleichung von der Form \Go{\Here-e-1-118-1}{(1)}.

Die Lösung wird zu einer völlig bestimmten, wenn noch eine Bedingung gegeben ist, aus der $h$ bestimmt werden kann, z.\,B. die, dass $y$ zwischen $0$ und $\beta$ liegen soll, mit Einschluss der einen der beiden Grenzen. Wir wollen dies in folgendem Lehrsatz zusammenfassen:

III. \emph{Die unbestimmte Gleichung}
\[\alpha y - \beta x = \gamma\]
\emph{hat, wenn $\alpha$, $\beta$, $\gamma$ ganze Zahlen und $\alpha$ und $\beta$ ohne gemeinsamen Theiler sind, immer eine ganzzahlige Lösung $x$, $y$ und nur eine, wenn noch die Bedingung}
\[0 \leqq y < \beta,\]
\emph{oder}
\[0 < y \leqq \beta\]
\emph{hinzukommt}.

\NFolio{1}{368}Nach dem oben Bemerkten giebt es aber auch immer Lösungen der Gleichung \Go{\Here-e-1-118-4}{(4)}, wenn $\gamma$ durch den grössten gemeinschaftlichen Theiler von $\alpha$ und $\beta$ theilbar ist. Insbesondere können wir den Satz aussprechen: \emph{Der grösste gemeinschaftliche Theiler $\delta$ zweier Zahlen $\alpha$, $\beta$ lässt sich in der Form}
\[\alpha x - \beta y = \delta\]
\emph{darstellen, worin $x$, $y$ ganze Zahlen sind.}

Das Theorem III lässt sich in folgender Weise verallgemeinern:

\emph{Sind $\alpha_1$, $\alpha_2$, $\alpha_3 \ldots$ gegebene ganze Zahlen in beliebiger Anzahl, ohne einen allen gemeinsamen Theiler, $m$ eine beliebig gegebene Zahl, so lassen sich immer die ganzen Zahlen $x_1$, $x_2$, $x_3 \ldots$ so bestimmen, dass}
\Weq{e-1-118-5}{5}{m = \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3 + \cdots}
\emph{wird.}

Besteht die rechte Seite von \Go{\Here-e-1-118-5}{(5)} nur aus zwei Gliedern, so fällt dieser Satz mit dem Theorem III zusammen. Nehmen wir also die Möglichkeit, eine Formel \Go{\Here-e-1-118-5}{(5)} zu befriedigen, als bewiesen an, wenn die rechte Seite aus weniger Gliedern besteht, so können wir, wenn $\delta$ der grösste gemeinschaftliche Theiler von $\alpha_2$, $\alpha_3 \ldots$ ist, da $\delta$ relativ prim zu $\alpha_1$ sein muss, die beiden Gleichungen:
\[\delta = \alpha_2 y_2 + \alpha_3 y_3 + \cdots\]
\[\Tight m = \alpha_1 x_1 + \delta x\]
durch ganzzahlige $x$, $x_1$, $y_2$, $y_3 \ldots$ befriedigen. Dann ist aber die Gleichung \Go{\Here-e-1-118-5}{(5)} durch
\[x_1, \quad x_2 = x y_2, \quad x_3 = x y_3 \ldots\]
befriedigt.

Das durch den Satz III gelöste Problem wird in der Zahlentheorie auch so ausgedrückt: Sind $\alpha$, $\beta$, $\gamma$ gegebene Zahlen, so soll eine Zahl $y$ gefunden werden, die der Congruenz
\[\alpha y \equiv \gamma \pmod{\beta}\]
genügt. Diese Aufgabe hat also immer eine Lösung, wenn $\gamma$ durch den grössten gemeinschaftlichen Theiler von $\alpha$ und $\beta$ theilbar ist.

\NextFolio{1}{369}\WSec{1}{119}{Convergenz der Näherungsbrüche.}{Convergenz der Näherungsbrüche.}
Wir nehmen jetzt an, dass die Reihe der Zahlen $a_1, a_2, a_3 \ldots$
eine unbegrenzte sei, und bilden die Differenz zweier auf einander
folgender Näherungsbrüche:
\Weq{e-1-119-1}{1}{\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}} = \frac{(-1)^n}{Q_n Q_{n-1}}.}

Diese Differenz hat also bei geradem $n$ das positive, bei
ungeradem $n$ das negative Zeichen und nimmt, dem absoluten
Werthe nach, mit unendlich wachsendem $n$ unbegrenzt ab. Bilden
wir noch aus \Go{\Here-e-1-119-1}{(1)}:
\Weq{}{2}{\begin{aligned}
\frac{P_n}{Q_n} - \frac{P_{n-2}}{Q_{n-2}} &= \frac{(-1)^n}{Q_n Q_{n-1}} + \frac{(-1)^{n+1}}{Q_{n-1} Q_{n-2}} \\
&= \frac{(-1)^n}{Q_{n-1}}\left(\frac{1}{Q_n} - \frac{1}{Q_{n-2}}\right),
\end{aligned}}
so folgt, da $Q_{n-2} < Q_n$ ist, dass diese Differenz bei geradem $n$
negativ, bei ungeradem $n$ positiv ist.

Hieraus folgt, dass die Reihe der Näherungsbrüche mit geradem
Index
\Weq{e-1-119-3}{3}{\frac{P_2}{Q_2}, \quad \frac{P_4}{Q_4}, \quad \frac{P_6}{Q_6} \ldots}
eine \emph{abnehmende}, die Reihe der Näherungsbrüche mit ungeradem
Index
\Weq{e-1-119-4}{4}{\frac{P_1}{Q_1}, \quad \frac{P_3}{Q_3}, \quad \frac{P_5}{Q_5} \ldots}
eine \emph{zunehmende} ist.

Nun ist nach \Go{\Here-s-1-117}{\S.\,117}
\[x = \frac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}},\]
also
\Weq{e-1-119-5}{5}{\frac{P_n}{Q_n} - x = \frac{(-1)^n}{Q_n(Q_n x_n + Q_{n-1})},}
und da $Q_n, Q_{n-1}, x_n$ positiv sind, so sind alle Zahlen der Reihe
\Go{\Here-e-1-119-3}{(3)} grösser als $x$, alle Zahlen der Reihe \Go{\Here-e-1-119-4}{(4)} kleiner als $x$.

\NFolio{1}{370}Der Unterschied \Go{\Here-e-1-119-5}{(5)} sinkt mit unendlich wachsendem $n$
unter jede Grenze und ist, da $x_n > a_n$, also $Q_n x_n + Q_{n-1} > Q_{n+1}$
ist, dem absoluten Werth nach kleiner als
\Weq{e-1-119-6}{6}{\frac{1}{Q_n Q_{n+1}}}
und um so mehr kleiner als $1 : Q_n^2$.

Die Zahlen der Reihe \Go{\Here-e-1-119-3}{(3)} nähern sich also abnehmend, die
der Reihe \Go{\Here-e-1-119-4}{(4)} zunehmend der Grenze $x$. Der Ausdruck \Go{\Here-e-1-119-6}{(6)} giebt
ein Maass für den Fehler, den man begeht, wenn man $x$ durch
den Näherungsbruch $P_n : Q_n$ ersetzt.

\emph{Die Näherungsbrüche sind also angenäherte
Ausdrücke von Irrationalzahlen durch rationale
Brüche}.

Dass diese Näherungsbrüche bei gleichem Grade der Annäherung
an die Irrationalzahl $x$ die möglichst einfachen sind,
das wird durch folgenden Satz ausgedrückt:

IV. \emph{Es lässt sich zwischen den zwei rationalen
Brüchen}
\[\frac{P_n}{Q_n}, \quad \frac{P_{n-1}}{Q_{n-1}}\]
\emph{kein anderer rationaler Bruch einschieben,
dessen Nenner kleiner als $Q_n$ oder auch nur
gleich $Q_n$ ist}.

Angenommen, es liege der rationale Bruch $M : N$ zwischen
den Näherungsbrüchen $P_n : Q_n$ und $P_{n-1} : Q_{n-1}$. Dann ist die
Differenz
\[\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}}\]
absolut grösser und vom selben Vorzeichen wie
\[\frac{M}{N} - \frac{P_{n-1}}{Q_{n-1}},\]
also
\[(-1)^n \left(\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}}\right) > (-1)^n \left(\frac{M}{N} - \frac{P_{n-1}}{Q_{n-1}}\right).\]

Multiplicirt man beiderseits mit $N Q_{n-1}$, so folgt nach \Go{\Here-e-1-119-1}{(1)}
\[\frac{N}{Q_n} > (-1)^n (M Q_{n-1} - N P_{n-1}),\]
und da rechts eine positive ganze Zahl steht, die also mindestens
gleich 1 ist, so folgt
\[N > Q_n.\]

\NextFolio{1}{371}\WSec{1}{120}{\Example{8}Aequivalente Zahlen.}{Aequivalente Zahlen.}
Die Kettenbrüche führen uns auf die Betrachtung einer
besonderen Art von linearen Substitutionen, die in der Algebra
und Zahlentheorie überhaupt eine grosse Bedeutung haben, und
die wir etwas näher betrachten wollen.

Sind $x$ und $y$ zwei Zahlen oder auch veränderliche Grössen,
die in der Abhängigkeit von einander stehen
\Weq{e-1-120-1}{1}{y = \frac{\alpha x + \beta}{\gamma x + \delta},}
worin $\alpha, \beta, \gamma, \delta$ \emph{ganze Zahlen} sind, die der Bedingung
\Weq{}{2}{\alpha \delta - \beta \gamma = \varepsilon = \pm 1}
genügen, so nennen wir $x$ und $y$ mit einander \emph{äquivalent}\footnote{Vgl. Dedekind, Schreiben an Herrn Borchardt über die Theorie
der elliptischen Modulfunctionen. Crelle's Journal, Bd.~83 (1877).}.
Wir nennen sie \emph{eigentlich} oder \emph{uneigentlich äquivalent}, je nachdem $\varepsilon = +1$ oder $\varepsilon = -1$ ist. Diese Beziehung ist
eine gegenseitige, denn aus \Go{\Here-e-1-120-1}{(1)} folgt
\Weq{}{3}{x = \frac{\delta y - \beta}{-\gamma y + \alpha}.}

\emph{Wenn zwei Grössen mit einer dritten äquivalent
sind, so sind sie auch mit einander äquivalent.}

Denn ist
\Weq{e-1-120-4}{4}{x = \frac{\alpha' z + \beta'}{\gamma' z + \delta'},}
so folgt aus \Go{\Here-e-1-120-1}{(1)}
\Weq{e-1-120-5}{5}{y = \frac{\alpha'' z + \beta''}{\gamma'' z + \delta''},}
wenn
\Weq{e-1-120-6}{6}{\begin{aligned}
\alpha'' &= \alpha \alpha' + \beta \gamma', \quad \beta'' = \alpha \beta' + \beta \delta', \\
\gamma'' &= \gamma \alpha' + \delta \gamma', \quad \delta'' = \gamma \beta' + \delta \delta',
\end{aligned}}
\Weq{e-1-120-7}{7}{\Tight \alpha'' \delta'' - \beta'' \gamma'' = (\alpha \delta - \beta \gamma)(\alpha' \delta' - \beta' \gamma'),}
oder
\Weq{e-1-120-8}{8}{\varepsilon'' = \varepsilon \varepsilon'.}

\NFolio{1}{372}Die Substitution \Go{\Here-e-1-120-5}{(5)} heisst aus \Go{\Here-e-1-120-1}{(1)} und \Go{\Here-e-1-120-4}{(4)} \emph{zusammengesetzt}.

Es macht sich das Bedürfniss nach einer abgekürzten Bezeichnung
dieser Substitutionen geltend. Da es häufig nicht auf
die Variablen, sondern nur auf die Substitutionszahlen $\alpha, \beta, \gamma, \delta$
ankommt, so bezeichnet man die ganze Substitution \Go{\Here-e-1-120-1}{(1)} durch
die Substitutionszahlen oder auch nur durch einen einfachen
Buchstaben
\Weq{}{9}{S = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},}
und schreibt dann, wenn es nöthig ist, die Gleichung \Go{\Here-e-1-120-1}{(1)} so:
\[y = S(x) = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}(x).\]

Die Zusammensetzung zweier Substitutionen bezeichnet man
durch Nebeneinandersetzen der Zeichen, wobei aber auf die
\emph{Reihenfolge} zu achten ist, also
\Weq{e-1-120-10}{10}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = \begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix},}
oder
\Weq{}{11}{S S' = S''.}

Die Formeln \Go{\Here-e-1-120-6}{(6)} enthalten die Vorschrift, nach der eine
zusammengesetzte Substitution zu bilden ist. Man kann sie aus
der Multiplicationsregel der Determinanten ableiten, muss aber
beachten, dass im ersten Factor nach Zeilen, im zweiten nach
Colonnen summirt werden muss, wie eben die Formeln \Go{\Here-e-1-120-6}{(6)} zeigen.

Ebenso wie man zwei Substitutionen zusammensetzt, kann
man auch die Zusammensetzung von mehreren bilden:
\[S S_1 S_2 S_3 \ldots\]

Bei der Bildung der zusammengesetzten Substitution dürfen,
im Allgemeinen wenigstens, die Componenten nicht vertauscht
werden; wohl aber kann man nach Belieben zwei benachbarte
zu einer zusammenfassen, dann wieder zwei u.\,s.\,f., d.\,h. es gilt
zwar nicht das \emph{commutative}, wohl aber das \emph{associative}
Gesetz.

Dies folgt unmittelbar daraus, dass, wenn $x$ durch $x_1$, $x_1$
durch $x_2$, $x_2$ durch $x_3$ ausgedrückt ist, der Ausdruck von $x$ durch
$x_3$ entweder dadurch gefunden werden kann, dass man zuerst
$x_1$ in $x$ durch $x_2$ und dann $x_2$ durch $x_3$ ausdrückt, oder dass
\NFolio{1}{373}man zuerst $x_1$ durch $x_3$ ausdrückt und dies in dem Ausdruck
von $x$ durch $x_1$ einsetzt.

Nach \Go{\Here-e-1-120-8}{(8)} ist eine zusammengesetzte Aequivalenz eine \emph{eigentliche} oder \emph{uneigentliche}, je nachdem sich unter den Componenten eine gerade oder eine ungerade Zahl von uneigentlichen findet.

Wenn man die beiden Substitutionen
\Weq{e-1-120-12}{12}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}, \quad
\begin{pmatrix}\varepsilon\delta, & -\varepsilon\beta\\ -\varepsilon\gamma, & \varepsilon\alpha\end{pmatrix}}
zusammensetzt, so erhält man, gleichviel welche von beiden man an die erste Stelle setzt,
\Weq{e-1-120-13}{13}{\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}.}

Diese Substitution ist nach \Go{\Here-e-1-120-1}{(1)} gleichbedeutend mit $y = x$; sie ändert nichts und wird die \emph{identische Substitution} genannt und wohl auch kurz durch \Go{\Here-e-1-120-1}{(1)} bezeichnet. Demnach nennt man die beiden Substitutionen \Go{\Here-e-1-120-12}{(12)} zu einander \emph{reciprok} und bezeichnet sie mit
\[S, \; S^{-1},\]
oder man setzt
\Weq{}{14}{\begin{pmatrix}\varepsilon\delta, & -\varepsilon\beta\\ -\varepsilon\gamma, & \varepsilon\alpha\end{pmatrix} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}^{-1}.}

Durch die Zusammensetzung mit der identischen Substitution \Go{\Here-e-1-120-13}{(13)} bleibt jede andere Substitution ungeändert.

Wir leiten hieraus sehr einfach den Beweis des Satzes ab:

V. \emph{Alle rationalen Zahlen sind unter einander äquivalent, und zwar sowohl eigentlich als uneigentlich.}

Sind nämlich $m:n$ und $m':n'$ zwei rationale Brüche und $m$ und $n$ sowohl als $m'$ und $n'$ ohne gemeinsamen Theiler, so können wir, wenn $\varepsilon, \varepsilon'$ nach Belieben $\pm 1$ sind, die Zahlen $\mu, \nu$ und $\mu', \nu'$ nach \Go{\Here-s-1-118}{\S.\,118} so bestimmen, dass
\[m\nu - n\mu = \varepsilon, \qquad m'\nu' - n'\mu' = \varepsilon'\]
wird, dass also
\[M = \begin{pmatrix}m, & \mu\\ n, & \nu\end{pmatrix}, \quad M' = \begin{pmatrix}m', & \mu'\\ n', & \nu'\end{pmatrix}\]
zwei lineare Substitutionen sind. Es ist dann auch
\[M M'^{-1} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\]
\NFolio{1}{374}eine lineare Substitution, und
\[\begin{pmatrix}m, & \mu\\ n, & \nu\end{pmatrix} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\begin{pmatrix}m', & \mu'\\ n', & \nu'\end{pmatrix},\]
woraus folgt:
\[m = \alpha m' + \beta n', \qquad n = \gamma m' + \delta n',\]
also
\[\frac{m}{n} = \dfrac{\alpha\dfrac{m'}{n'}+\beta}{\gamma\dfrac{m'}{n'}+\delta},\]
was zu beweisen war. Die Aequivalenz ist eine eigentliche oder eine uneigentliche, je nachdem $\varepsilon = \varepsilon'$ oder $\varepsilon = -\varepsilon'$ ist.

Jede Zahl ist mit ihrer entgegengesetzten und mit ihrer reciproken uneigentlich äquivalent, denn es ist
\[-x = \begin{pmatrix}-1, & 0\\ 0, & 1\end{pmatrix}(x), \qquad \frac{1}{x} = \begin{pmatrix}0, & 1\\ 1, & 0\end{pmatrix}(x).\]

\WSec{1}{121}{Entwickelung äquivalenter Zahlen in Kettenbrüchen.}{Entwickelung äquivalenter Zahlen in Kettenbrüchen.}
Wenn von zwei äquivalenten Zahlen die eine irrational ist, so ist es die andere auch, und wenn die eine reell ist, so ist es auch die andere. Wir machen diese beiden Annahmen, setzen also in
\Weq{e-1-121-1}{1}{y = \dfrac{\alpha x + \beta}{\gamma x + \delta}, \qquad \alpha\delta - \beta\gamma = \varepsilon}
$x$ als irrational und reell voraus, und wollen nun untersuchen, wie sich aus der Kettenbruchentwickelung von $x$ die Kettenbruchentwickelung von $y$ herleiten lässt.

Es sei also $x$ in einen Kettenbruch mit der Schlusszahl $x_n$ entwickelt:
\Weq{e-1-121-2}{2}{x = (a_0, a_1, a_2 \ldots a_{n-1}, x_n),}
worin wir $n$ vorläufig unbestimmt lassen.

Durch die Näherungsbrüche ausgedrückt, wird
\Weq{}{3}{x = \dfrac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}}, \qquad P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n.}

\NFolio{1}{375}Wenn wir dies in \Go{\Here-e-1-121-1}{(1)} substituiren, so folgt
\Weq{}{4}{y = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} P_n, & P_{n-1} \\ Q_n, & Q_{n-1} \end{pmatrix}(x_n) = \begin{pmatrix} R_n, & R_{n-1} \\ S_n, & S_{n-1} \end{pmatrix}(x_n),}
worin nach \Go{\Here-e-1-120-10}{\S.\,120, (10)} und \Go{\Here-e-1-120-6}{(6)}, \Go{\Here-e-1-120-7}{(7)}
\Weq{e-1-121-5}{5}{\begin{aligned}
R_n &= \alpha P_n + \beta Q_n, & R_{n-1} &= \alpha P_{n-1} + \beta Q_{n-1}, \\
S_n &= \gamma P_n + \delta Q_n, & S_{n-1} &= \gamma P_{n-1} + \delta Q_{n-1},
\end{aligned}}
\Weq{e-1-121-6}{6}{\Tight R_n S_{n-1} - S_n R_{n-1} = (-1)^n \varepsilon.}

Setzt man $S_n$ in die Form
\[S_n = Q_n\left(\gamma \frac{P_n}{Q_n} + \delta\right),\]
so ergiebt sich, da sich $P_n : Q_n$ dem Werthe $x$ bis auf jeden beliebigen Grad annähert und $Q_n$ positiv ist, dass, wenn $n$ gross genug gewählt ist, $S_n$ im Vorzeichen mit
\[(\gamma x + \delta)\]
übereinstimmt. Da $x$ irrational ist, so ist diese Grösse von Null verschieden, und wir wollen sie als positiv voraussetzen. Wäre sie negativ, so hätten wir nur die Vorzeichen der vier Zahlen $\alpha, \beta, \gamma, \delta$ gleichzeitig zu ändern, wodurch \Go{\Here-e-1-121-1}{(1)} ungeändert bleibt, um sie positiv zu machen.

Es wird also $S_n$ für hinlänglich grosse $n$ positiv sein. Nun folgt aber aus \Go{\Here-e-1-121-5}{(5)} mit Rücksicht auf \Go{\Here-s-1-117}{\S.\,117}
\[S_{n+1} = a_n S_n + S_{n-1},\]
woraus man schliesst, dass, wenn $n$ so gross ist, dass $S_{n-2}$ und die folgenden $S$ positiv sind, $S_n$ mit $n$ zugleich wächst, also:
\Weq{e-1-121-7}{7}{S_n > S_{n-1} > 0.}

Wir entwickeln nun den rationalen Bruch $R_n : S_n$ in einen endlichen Kettenbruch
\Weq{}{8}{\frac{R_n}{S_n} = (b_0, b_1, b_2 \ldots b_{m-1}),}
und bezeichnen den vorletzten Näherungsbruch mit $R' : S'$, so dass wir die Relation haben:
\Weq{e-1-121-9}{9}{R_n S' - S_n R' = (-1)^m.}

Nach dem Satze I in \Go{\Here-s-1-115}{\S.\,115} können wir aber $m$ nach Belieben gerade oder ungerade voraussetzen, und wir wollen so darüber verfügen, dass
\[(-1)^m = (-1)^n \varepsilon\]
wird. Ausserdem ist, wie wir aus \Go{\Here-s-1-117}{\S.\,117}, II wissen,
\Weq{e-1-121-10}{10}{\Folio{1}{376}S_n \geqq S' \geqq 0,}
worin aber das Gleichheitszeichen in der unteren Grenze nur für $m = 1$ und in der oberen Grenze nur für $m = 2$ und $b_1 = 1$, also überhaupt nur, wenn $S_n = 1$ ist, vorkommen kann, und dies kann man nach \Go{\Here-e-1-121-7}{(7)} vermeiden, wenn man $n$ gross genug annimmt.

Da aber nach \Go{\Here-s-1-118}{\S.\,118}, III durch die Bedingungen \Go{\Here-e-1-121-9}{(9)}, \Go{\Here-e-1-121-10}{(10)} die Zahlen $S', R'$ völlig bestimmt sind, und $S_{n-1}, R_{n-1}$ nach \Go{\Here-e-1-121-6}{(6)}, \Go{\Here-e-1-121-7}{(7)} denselben Bedingungen genügen, so folgt
\[S' = S_{n-1}, \qquad R' = R_{n-1}.\]

Hieraus ergiebt sich nun weiter, dass der Kettenbruch mit der Schlusszahl $x_n$
\Weq{e-1-121-11}{11}{(b_0, b_1, b_2 \ldots b_{m-1}, x_n)}
den Werth hat
\[\dfrac{R_n x_n + R_{n-1}}{S_n x_n + S_{n-1}},\]
\emph{also mit $y$ übereinstimmt}.

Wenn man nun $x_n$ weiter in einen Kettenbruch entwickelt
\[x_n = (a_n, a_{n+1}, a_{n+2} \ldots),\]
so erhält man aus \Go{\Here-e-1-121-2}{(2)} und \Go{\Here-e-1-121-11}{(11)}:
\[x = (a_0, a_1, a_2 \ldots a_{n-1}, a_n, a_{n+1}, a_{n+2} \ldots)\]
\[\Tight y = (b_0, b_1, b_2 \ldots b_{m-1}, a_n, a_{n+1}, a_{n+2} \ldots),\]
oder in Worten ausgesprochen den Satz:

VI. \emph{Die Kettenbruchentwickelungen zweier äquivalenter Zahlen stimmen von einem gewissen Theilnenner an mit einander überein}.

Wir können noch hinzufügen, dass, wenn die Aequivalenz eine eigentliche ist ($\varepsilon = +1$), die Zahl der den übereinstimmenden vorangehenden Theilnenner in beiden eine gerade, oder in beiden eine ungerade ist, und dass, wenn die Aequivalenz uneigentlich ist, diese Zahl in der einen eine gerade, in der anderen eine ungerade ist.

Dass der Satz auch umgekehrt gilt, ist leicht einzusehen. Denn wenn zwei Kettenbrüche, von einem gewissen Theilnenner an übereinstimmen, so können sie so geschrieben werden, dass sie dieselbe Schlusszahl haben. Nun ist der Werth eines Kettenbruches aber immer äquivalent mit jeder seiner Schlusszahlen [\Go{\Here-e-1-117-2}{\S.\,117, (2)}]; \emph{also sind auch zwei Kettenbrüche mit gleicher Schlusszahl unter einander äquivalent.}

\NextFolio{1}{377}\WSec{1}{122}{Quadratische Irrationalzahlen.}{Quadratische Irrationalzahlen.}
Einfache und schöne Gesetze ergeben sich, wenn man die Kettenbruchentwickelung auf die Bestimmung der Wurzeln einer quadratischen Gleichung anwendet. Die Wurzel einer ganzzahligen quadratischen Gleichung hat die Form
\Weq{}{1}{\omega = x + y\sqrt{d},}
worin $x$, $y$, $d$ ganze oder gebrochene rationale Zahlen sind. Wir können aber, ohne die Allgemeinheit zu beschränken, $d$ \emph{als ganze Zahl und ohne quadratischen Theiler} voraussetzen; denn wenn $d$ einen Nenner hat, so können wir mit diesem Nenner erweitern und können die Wurzel aus dem quadratischen Nenner und aus einem etwaigen quadratischen Theiler des Zählers zu $y$ rechnen; wir nehmen dann weiter an, dass $d$ nicht gleich 1 ist, da sonst $\omega$ rational wäre; $d$ kann positiv oder negativ sein, und davon hängt es ab, ob $\omega$ reell oder imaginär ist.

Aendern wir das Vorzeichen der Wurzel, so erhalten wir
\Weq{}{2}{\omega' = x - y\sqrt{d},}
was die zu $\omega$ \emph{conjugirte Zahl} genannt wird. Das Product der beiden Zahlen $\omega$, $\omega'$
\[\omega\omega' = x^2 - y^2 d\]
heisst die \emph{Norm von} $\omega$ (oder auch von $\omega'$). \emph{Die Norm eines Productes zweier quadratischer Irrationalzahlen ist gleich dem Product der Normen}.

Die Zahlen $\omega$ und $\omega'$ sind die Wurzeln einer Gleichung mit rationalen Coëfficienten:
\Weq{e-1-122-3}{3}{\omega^2 - 2x\omega + (x^2 - y^2 d) = 0.}

Um sie in eine ganzzahlige Gleichung zu verwandeln, setzen wir
\Weq{e-1-122-4}{4}{x^2 - y^2 d = -\frac{a}{c}, \quad 2x = \frac{b}{c},}
worin $a$, $b$, $c$ ganze Zahlen ohne gemeinsamen Theiler sind, und erhalten aus \Go{\Here-e-1-122-3}{(3)}
\Weq{e-1-122-5}{5}{c\omega^2 = a + b\omega,}
also eine ganzzahlige \emph{primitive} Gleichung

\NFolio{1}{378}Die Zahlen $a$, $b$, $c$ sind durch \Go{\Here-e-1-122-4}{(4)} nur bis auf ein gemeinsames Vorzeichen bestimmt.

Die Discriminante von \Go{\Here-e-1-122-3}{(3)}\Sic{1x87} ist
\Weq{e-1-122-6}{6}{D = b^2 + 4ac = 4c^2 y^2 d,}
und soll auch die \emph{Discriminante der Irrationalzahl} $\omega$ heissen. $D$ ist also eine ganze Zahl, die im Vorzeichen mit $d$ übereinstimmt und die durch $d$ theilbar ist; denn ist $p$ ein Primtheiler von $d$, der also in $d$ nach Voraussetzung nur einmal aufgeht, so kann $p$ nicht im Nenner von $2cy$ aufgehen und muss also nach \Go{\Here-e-1-122-6}{(6)} in $D$ aufgehen. Also ist auch $2cy$ eine ganze Zahl und der Quotient $D:d$ ist eine Quadratzahl.

Nach \Go{\Here-e-1-122-4}{(4)} und \Go{\Here-e-1-122-6}{(6)} lässt sich $\omega$ und $\omega'$ so darstellen:
\Weq{e-1-122-7}{7}{\omega = \frac{\sqrt{D}+b}{2c}, \quad \omega' = \frac{-\sqrt{D}+b}{2c},}
oder was dasselbe ist:
\Weq{e-1-122-8}{8}{\omega = \frac{2a}{\sqrt{D}-b}, \quad \omega' = \frac{-2a}{\sqrt{D}+b},}
wenn das Vorzeichen der Wurzel aus
\Weq{e-1-122-9}{9}{\sqrt{D} = 2cy\sqrt{d}}
bestimmt wird. Da eine gerade Quadratzahl durch 4 theilbar ist, eine ungerade durch 4 getheilt, den Rest 1 lässt, so ergiebt sich aus \Go{\Here-e-1-122-6}{(6)}, dass
\Weq{}{10}{D \equiv 0 \quad \text{oder} \quad \equiv 1 \pmod{4}}
sein muss.

Wir wollen noch untersuchen, wie sich die Zahlen $a$, $b$, $c$, $D$ ändern, wenn wir von $\omega$ zu einer äquivalenten Zahl $\omega_1$ übergehen. Es sei also
\Weq{}{11}{\omega_1 = \frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \omega = \frac{\delta\omega_1-\beta}{-\gamma\omega_1+\alpha_1}, \quad \alpha\delta - \beta\gamma = \varepsilon.\Sic{1x85}}

Aus \Go{\Here-e-1-122-5}{(5)} ergiebt sich für $\omega_1$ die quadratische Gleichung
\Weq{}{12}{c_1\omega_1^2 = a_1 + b_1\omega_1,}
wenn
\Weq{e-1-122-13}{13}{\begin{aligned}
-a_1 &= -a\alpha^2 + b\alpha\beta + c\beta^2\\
b_1 &= -2a\alpha\gamma + b(\alpha\delta+\beta\gamma) + 2c\beta\delta,\\
c_1 &= -a\gamma^2 + b\gamma\delta + c\delta^2
\end{aligned}\Sic{1x86}}
gesetzt wird. Aus \Go{\Here-e-1-122-13}{(13)} erhält man durch Auflösung nach $a$, $b$, $c$:
\Weq{e-1-122-14}{14}{\Folio{1}{379}\begin{aligned}
a &= a_1\delta^2 + b_1\beta\delta - c_1\beta^2\\
b &= 2a_1\gamma\delta + b_1(\alpha\delta + \beta\gamma) - 2c_1\alpha\beta,\\
-c &= a_1\gamma^2 + b_1\alpha\gamma - c_1\alpha^2,
\end{aligned}}
und ferner
\Weq{e-1-122-15}{15}{b^2 + 4ac = b_1^2 + 4a_1c_1 = D.}

Da $a$, $b$, $c$ ohne gemeinsamen Theiler sind, so haben auch $a_1$, $b_1$, $c_1$ keinen gemeinsamen Theiler, wie man aus \Go{\Here-e-1-122-14}{(14)} ersieht, und $a_1$, $b_1$, $c_1$ haben dieselbe Bedeutung für $\omega_1$, wie $a$, $b$, $c$ für $\omega$.

VII. \emph{Man sieht ferner aus \Go{\Here-e-1-122-15}{(15)}, dass bei äquivalenten Zahlen nicht nur die Irrationalität $\sqrt{d}$, sondern auch die Discriminante dieselbe ist}.

Setzt man
\Weq{e-1-122-16}{16}{\omega_1 = x_1 + y_1\sqrt{d} = \frac{\alpha(x+y\sqrt{d})+\beta}{\gamma(x+y\sqrt{d})+\delta},}
und erweitert, um $x_1$, $y_1$ zu bestimmen, den letzten Bruch mit $\gamma(x-y\sqrt{d})+\delta$, so ergiebt sich nach \Go{\Here-e-1-122-4}{(4)} und \Go{\Here-e-1-122-13}{(13)}
\Weq{}{17}{2x_1 = \frac{b_1}{c_1}, \qquad y_1 = \frac{\varepsilon y c}{c_1},}
also wenn die $\sqrt{D}$ ebenso verstanden wird wie in \Go{\Here-e-1-122-7}{(7)} und \Go{\Here-e-1-122-8}{(8)}, nach \Go{\Here-e-1-122-9}{(9)}:
\Weq{}{18}{\omega_1 = \frac{b_1 + \varepsilon\sqrt{D}}{2c_1}.}

\WSec{1}{123}{Reducirte Zahlen mit negativer Discriminante.}{Reducirte Zahlen mit negativer Discriminante.}
Die bisherigen Betrachtungen sind gleichmässig auf die beiden Fälle der reellen und imaginären quadratischen Irrationalzahlen, also auf positive und negative Discriminanten anwendbar. Jetzt aber müssen beide Fälle von einander getrennt werden, und wir beginnen mit den negativen Discriminanten. Es handelt sich also um imaginäre Zahlen:
\Weq{}{1}{\omega = x + y\sqrt{d} = \xi + i\eta,}
worin $\xi$ und $\eta$ reell sind; es genügt, von den beiden conjugirten Zahlen $\xi+i\eta$, $\xi-i\eta$ die eine zu betrachten. Wir nehmen also $\eta$ positiv an und setzen folgende Definition fest:

\NFolio{1}{380}\emph{Eine complexe Zahl $\omega = \xi + i\eta$ heisst bei positivem $\eta$ reducirt, wenn}
\Weq{e-1-123-2}{2}{-\tfrac12 \leqq \xi \leqq \tfrac12, \quad \xi^2+\eta^2 \geqq 1.}

Betrachtet man $\xi$, $\eta$ als rechtwinklige Coordinaten in einer Ebene, so wird jede Zahl $\omega$ durch einen Punkt dieser Ebene veranschaulicht, und die Lage der Punkte, die den \Example{133}reducirten Zahlen entsprechen, wird durch das in der Fig.~26 schraffirte Feld (mit Einschluss der Grenzen), das wir das Grundfeld nennen, veranschaulicht.

\FigLine{\Fig{26}}

Aus den Bedingungen \Go{\Here-e-1-123-2}{(2)} folgt dann noch, was auch in der Figur leicht zu bestätigen ist,
\Weq{e-1-123-3}{3}{\eta^2 \geqq \tfrac34.}

Geht man nun von einer Zahl $\omega$ zu einer äquivalenten Zahl $\omega_1$ über, so ergiebt die Formel \Go{\Here-e-1-122-16}{(16) des vorigen Paragraphen}
\Weq{e-1-123-4}{4}{\omega_1 = \frac{(\alpha\xi+\beta)+i\alpha\eta}{(\gamma\xi+\delta)+i\gamma\eta} = \frac{[(\alpha\xi+\beta)(\gamma\xi+\delta)+\alpha\gamma\eta^2]+i\varepsilon\eta}{(\gamma\xi+\delta)^2+\gamma^2\eta^2},}
und diese Formel zeigt, dass $\eta_1$ dasselbe oder das entgegengesetzte Zeichen wie $\eta$ hat, je nachdem $\varepsilon = +1$ oder $=-1$ ist, also je nachdem die Aequivalenz eine eigentliche oder eine uneigentliche ist.

Beschränken wir uns also auf Zahlen mit positiv imaginärem Bestandtheil, so kommt nur die eigentliche Aequivalenz in Betracht, und wir beweisen jetzt den Fundamentalsatz:

1. \emph{Jede imaginäre quadratische Irrationalzahl $x+y\sqrt{d}$ mit positiv imaginärem Bestandtheil ist mit einer reducirten Zahl äquivalent.}

Verstehen wir unter $\alpha$ die dem $\xi$ nächstgelegene ganze Zahl, so wird $\omega-\alpha$ der ersten der Bedingungen \Go{\Here-e-1-123-2}{(2)} genügen, dass nämlich $-\tfrac12 \leqq \xi-\alpha \leqq \tfrac12$ ist.

Wenn nun
\Weq{e-1-123-5}{5}{r^2 = (\xi-\alpha)^2+\eta^2 = (\omega-\alpha)(\omega'-\alpha)}
grösser oder gleich 1 ist, so ist $\omega-\alpha$, was mit $\omega$ äquivalent ist, bereits reducirt; anderenfalls setzen wir, indem wir eine Kettenbruchentwickelung anwenden,
\Weq{e-1-123-6}{6}{\Folio{1}{381}\omega = \alpha - \dfrac{1}{\omega_1},}
so dass auch $\omega_1 = \xi_1 + i\eta_1$ mit $\omega$ äquivalent ist. Die Zahl $\omega_1$
behandeln wir nun wieder ebenso wie $\omega$, indem wir, wenn $\omega_1 - \alpha_1$
noch nicht reducirt ist,
\Weq{}{7}{\omega_1 = \alpha_1 - \dfrac{1}{\omega_2}}
setzen u.\,s.\,f. Betrachten wir die Reihe der nach Analogie von \Go{\Here-e-1-123-5}{(5)} gebildeten
Grössen
\[r_1^2 = (\xi_1-\alpha_1)^2 + \eta_1^2, \quad r_2^2 = (\xi_2-\alpha_2)^2 + \eta_2^2 \ldots,\]
so kommt es also jetzt nur darauf an, nachzuweisen, dass wir nach einer
endlichen Zahl von Schritten dieser Art zu einem $r_\nu^2$ kommen, das gleich
oder grösser als 1 ist.

Nach \Go{\Here-e-1-123-6}{(6)} ist aber
\[r^2 = (\omega-\alpha)(\omega'-\alpha) = \dfrac{1}{\xi_1^2+\eta_1^2},\]
und danach ergiebt die Vergleichung der imaginären Theile auf beiden
Seiten von \Go{\Here-e-1-123-6}{(6)}:
\[\eta = r^2 \eta_1.\]

Ebenso folgt die Reihe der Gleichungen
\Weq{e-1-123-8}{8}{\eta = r^2\eta_1, \quad \eta_1 = r_1^2\eta_2, \quad \eta_2 = r_2^2\eta_3 \ldots}
Nun ist aber $i\eta = y\sqrt{d}$, und also nach der Formel \Go{\Here-e-1-122-6}{(6), \S.\,122}
\[i\eta = \dfrac{\sqrt{D}}{2c},\]
worin $c$ eine ganze Zahl ist. Weil aber äquivalente Zahlen dieselbe
Discriminante haben, so folgt ebenso:
\[i\eta_1 = \dfrac{\sqrt{D}}{2c_1}, \quad i\eta_2 = \dfrac{\sqrt{D}}{2c_2}, \ldots,\]
worin $c, c_1, c_2 \ldots$ eine Reihe positiver ganzer Zahlen ist. Danach
erhält man aus \Go{\Here-e-1-123-8}{(8)}:
\Weq{}{9}{c_1 = r^2 c, \quad c_2 = r_1^2 c_1, \quad c_3 = r_2^2 c_2 \ldots}
So lange aber die Zahlen $r^2, r_1^2 \ldots r_\nu^2$ kleiner als 1 sind, folgt hieraus
\Weq{}{10}{c > c_1 > c_2 \ldots > c_{\nu+1},}
und weil es nur eine endliche Anzahl positiver Zahlen geben kann, die
kleiner als $c$ sind, so muss diese Reihe abbrechen, womit unser Satz 1.
bewiesen ist.

\NFolio{1}{382}Die reducirten Zahlen, deren Bilder an der Begrenzung des Grundfeldes
liegen, sind paarweise äquivalent, nämlich
\[\begin{aligned}
&\text{a)} & \omega &= -\tfrac{1}{2} + i\eta & &\text{und} & \omega_1 &= \omega + 1 = \tfrac{1}{2} + i\eta & &\text{($a$ und $a'$ in der Figur),}\\
&\text{b)} & \omega &= -\xi + i\eta & &\text{und} & \omega_1 &= -\frac{1}{\omega} = \xi + i\eta
\end{aligned}\]
wenn $\xi^2+\eta^2 = 1$ ist ($b$ und $b'$ in der Figur). Es gilt aber ferner der
Satz:

2. \emph{Von den Fällen a), b) abgesehen, sind keine zwei reducirte Zahlen äquivalent.}

Nehmen wir nämlich zwei nicht identische reducirte Zahlen an,
\Weq{}{11}{\omega = \xi + \eta i, \quad \omega_1 = \xi_1 + \eta_1 i,}
und setzen voraus, was die Allgemeinheit nicht beeinträchtigt,
\Weq{e-1-123-12}{12}{\eta_1 \geqq \eta,}
so folgt aus der Formel \Go{\Here-e-1-123-4}{(4)}:
\Weq{e-1-123-13}{13}{\eta_1 = \dfrac{\eta}{(\gamma\xi+\delta)^2 + \gamma^2\eta^2},}
also wegen \Go{\Here-e-1-123-12}{(12)}:
\Weq{e-1-123-14}{14}{(\gamma\xi+\delta)^2 + \gamma^2\eta^2 \leqq 1,}
also auch, nach \Go{\Here-e-1-123-3}{(3)}:
\Weq{}{15}{1 \geqq \gamma^2\eta^2 \geqq \tfrac{3}{4}\gamma^2;}
also sind zwei Möglichkeiten:
\[\alpha)\ \gamma = 0, \qquad \beta)\ \gamma = \pm 1.\]

Im Falle $\alpha$) ist $\alpha\delta = 1$, also $\alpha = \delta = \pm 1$, aus \Go{\Here-e-1-123-12}{(12)} und \Go{\Here-e-1-123-13}{(13)}
ergiebt sich $\eta_1 = \eta$, ferner aus \Go{\Here-e-1-123-4}{(4)}:
\[\xi_1 = \xi \pm \beta.\]

Dies ist aber nur dann mit den Bedingungen \Go{\Here-e-1-123-2}{(2)} verträglich, wenn
entweder $\xi_1 = \xi$, $\beta = 0$ und also $\omega_1$ mit $\omega$ identisch ist, oder wenn
$\beta = \pm 1$ und $\xi_1 = -\xi = \pm \tfrac{1}{2}$ ist, also in dem Falle a).

Im Falle $\beta$) ist nach \Go{\Here-e-1-123-14}{(14)} $(\xi \pm \delta)^2 \leqq 1$, und also \emph{entweder}:
$\delta = 0$, $\beta\gamma = -1$ und $\xi^2+\eta^2 = 1$, $\eta_1 = \eta$, ferner nach \Go{\Here-e-1-123-4}{(4)}
$\xi_1 = \pm\alpha - \xi$, also, da $\xi_1 = \xi$ ausgeschlossen ist, $\xi_1 = -\xi$,
$\alpha = 0$, das ist der Ausnahmefall b),

\emph{oder}: $\delta = \pm 1$, also $(\xi\pm 1)^2 + \eta^2 \leqq 1$, und folglich nach \Go{\Here-e-1-123-3}{(3)}
$(\xi\pm 1)^2 \leqq \tfrac{1}{4}$. Weil aber $(\xi\pm 1)$ nach \Go{\Here-e-1-123-2}{(2)} dem absoluten Werth nach
mindestens gleich $\tfrac{1}{2}$ sein muss, so folgt hieraus $\xi = \mp\tfrac{1}{2}$,
$\eta^2 = \tfrac{3}{4}$; mithin nach \Go{\Here-e-1-123-13}{(13)} $\eta_1^2 = \eta^2 = \tfrac{3}{4}$, und nach
\NFolio{1}{383}\Go{\Here-e-1-123-2}{(2)} $\xi_1^2 = \tfrac{1}{4}$, $\xi_1 = \mp\tfrac{1}{2}$, was sowohl unter dem Fall a) als unter dem
Fall b) enthalten ist;

und hiermit ist also der Satz 2. bewiesen. Dem fügen wir nun noch als
dritten Satz hinzu:

3. \emph{Zu einer gegebenen negativen Discriminante $D$ giebt es nur eine endliche Anzahl reducirter Irrationalzahlen.}

Aus der Darstellung der Irrationalzahlen \Go{\Here-e-1-122-7}{\S.\,122, (7)}:
\[\omega = \dfrac{\sqrt{D}+b}{2c}, \qquad \xi = \dfrac{b}{2c}, \qquad \eta = \dfrac{\sqrt{-D}}{2c}\]
und aus der Ungleichung \Go{\Here-e-1-123-3}{(3)} $\eta^2 \geqq \tfrac{3}{4}$ folgt
\[\dfrac{-D}{4c^2} \geqq \tfrac{3}{4},\]
oder
\[c \leqq \sqrt{\dfrac{-D}{3}};\]
also giebt es, wenn $D$ gegeben ist, nur eine \emph{endliche Zahl} von Werthen
der positiven ganzen Zahl $c$. Ferner folgt aus $-\tfrac{1}{2} \leqq \xi \leqq \tfrac{1}{2}$:
\[-c \leqq b \leqq c.\]

Also giebt es zu jedem Werth von $c$ nur eine endliche Zahl von Werthen
für $b$, w.\,z.\,b.\,w.

Vereinigt man alle unter einander äquivalenten Zahlen zu einer
\emph{Zahlclasse}, so haben wir dann also nach 1. bewiesen:

4. \emph{Die Anzahl der Classen von imaginären quadratischen Irrationalzahlen einer gegebenen Discriminante ist endlich.}

\WSec{1}{124}{Reducirte Zahlen mit positiver Discriminante.}{Reducirte Zahlen mit positiver Discriminante.}
Wir haben nun eine ähnliche Untersuchung durchzuführen für ein
positives $d$, also für \emph{reelle quadratische Irrationalzahlen}. Eine solche
Zahl $\omega = x + y\sqrt{d}$ soll \emph{reducirt} heissen, wenn sie folgenden
Bedingungen genügt:

\NFolio{1}{384}\emph{$\omega$ ist positiv und grösser als 1, und die mit $\omega$ conjugirte Zahl $\omega'$
ist negativ und dem absoluten Werth nach kleiner als 1,}

\noindent oder in Zeichen:
\Weq{}{1}{0 < y\sqrt{d} - x < 1 < y\sqrt{d} + x.}

Deutet man in einer Ebene $x, y$ als rechtwinklige Coordinaten, so
dass die Punkte der Ebene die Bilder der Zahlen $\omega$ werden, so liegen
also die Bilder der reducirten Zahlen in dem Theile der Ebene, der in
der Fig.~27, die der Annahme $d = 2$ entspricht, schraffirt ist.

\FigLine{\Fig{27}}

Wir nehmen hier eigentliche und uneigentliche Aequivalenz zusammen
und beweisen zunächst die Sätze:

1. \emph{Jede Zahl $\omega$ ist mit einer reducirten Zahl äquivalent.}

Man sieht dies leicht ein, wenn man $\omega$ in einen Kettenbruch entwickelt
und bis zur Schlusszahl $\omega_n$ geht:
\Weq{e-1-124-2}{2}{\omega = (\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}, \omega_n).}

Dann ist $\omega$ mit $\omega_n$ äquivalent, und $\omega_n$ ist, sobald $n$ grösser als 0
ist, positiv und grösser als 1. Da $\omega_n$ mit $\omega$ äquivalent ist, so handelt
es sich nur noch um den Nachweis, dass, wenn $n$ hinlänglich gross ist,
die zu $\omega_n$ conjugirte Zahl $\omega'_n$ negativ und absolut kleiner als 1 ist.
Dies aber ersieht man aus nachstehenden Formeln: Aus \Go{\Here-e-1-124-2}{(2)} folgt, wenn
$P_n : Q_n$ die Näherungsbrüche sind,
\[\omega = \dfrac{P_n \omega_n + P_{n-1}}{Q_n \omega_n + Q_{n-1}},\]
oder durch Auflösung
\Weq{e-1-124-3}{3}{\omega_n = -\dfrac{Q_{n-1}\omega - P_{n-1}}{Q_n\omega - P_n} = -\dfrac{Q_{n-1}}{Q_n} - \dfrac{(-1)^n}{Q_n(Q_n\omega - P_n)}.}

Verwandeln wir in dieser Gleichung $\sqrt{d}$ in $-\sqrt{d}$, so geht gleichzeitig
$\omega$ in $\omega'$, $\omega_n$ in $\omega'_n$ über und wir erhalten aus \Go{\Here-e-1-124-3}{(3)}
\Weq{e-1-124-4}{4}{\omega'_n = -\dfrac{Q_{n-1}\omega' - P_{n-1}}{Q_n\omega' - P_n} = -\dfrac{Q_{n-1}}{Q_n} \dfrac{\omega' - \dfrac{P_{n-1}}{Q_{n-1}}}{\omega' - \dfrac{P_n}{Q_n}},}
\Weq{e-1-124-5}{5}{\Folio{1}{385}\omega_n' + 1 = \frac{1}{Q_n}\left\{ Q_n - Q_{n-1} - \frac{(-1)^n}{Q_n\left(\omega' - \dfrac{P_n}{Q_n}\right)} \right\}.}

Wenn nun $n$ hinlänglich gross angenommen wird, so unterscheiden sich
\[\omega' - \frac{P_n}{Q_n}, \quad \omega' - \frac{P_{n-1}}{Q_{n-1}}\]
beliebig wenig von der nicht verschwindenden Differenz $\omega' - \omega = 2y\sqrt{d}$\Sic{1x88}, wonach \Go{\Here-e-1-124-4}{(4)} zeigt, dass $\omega_n'$ negativ ist. Aus \Go{\Here-e-1-124-5}{(5)} aber folgt, dass $\omega_n' + 1$ positiv ist, da $Q_n - Q_{n-1}$ als positive ganze Zahl mindestens gleich 1 ist, und
\[\frac{1}{Q_n\left(\omega' - \dfrac{P_n}{Q_n}\right)}\]
für ein hinlänglich grosses $n$ beliebig klein wird; und dadurch ist der Beweis des Satzes 1. geführt.

Da die conjugirte Zahl von der conjugirten $\omega'$ die ursprüngliche Zahl $\omega$ ist, so folgt aus der Definition der reducirten Zahlen, \emph{dass $\omega$ und $-1:\omega'$ gleichzeitig reducirt sind.}

2. \emph{Ist $\omega$ reducirt und für ein ganzzahliges $\alpha$}
\Weq{}{6}{\omega = \alpha + \frac{1}{\omega_1},}
\emph{so ist $\omega_1$ dann und nur dann reducirt, wenn $\alpha$ die grösste in $\omega$ enthaltene ganze Zahl ist, wenn also}
\Weq{e-1-124-7}{7}{\alpha < \omega < \alpha + 1.}
Ist die Bedingung \Go{\Here-e-1-124-7}{(7)} erfüllt, so ist $\omega_1$ positiv und grösser als 1, und
\Weq{e-1-124-8}{8}{\omega_1' = \frac{1}{\omega' - \alpha}}
ist, da $\omega'$ negativ ist, ein negativer echter Bruch; also ist $\omega_1$ reducirt. Dagegen kann $\omega_1$ nicht reducirt sein, wenn $\alpha > \omega$ ist, da dann $\omega_1$ negativ wäre, oder wenn $\alpha + 1 < \omega$ wäre, da sonst $\omega_1$ kleiner als 1 wäre.

Setzt man \Go{\Here-e-1-124-8}{(8)} in die Form
\Weq{e-1-124-9}{9}{-\frac{1}{\omega_1'} = \alpha + \frac{1}{-\dfrac{1}{\omega'}},}
\NFolio{1}{386}so ist, da $-1:\omega'$ und $-1:\omega_1'$ auch reducirt sind, $\alpha$ die grösste in $-1:\omega_1'$ enthaltene ganze Zahl, und $\omega'$ ist nach \Go{\Here-e-1-124-9}{(9)} durch $\omega_1'$, also auch $\omega$ durch $\omega_1$ völlig bestimmt.

Hieraus folgt:

3. \emph{Entwickelt man eine reducirte Zahl $\omega$ in einen Kettenbruch, so sind alle Schlusszahlen $\omega_n$ wieder reducirte Zahlen, und durch eine dieser Schlusszahlen $\omega_n$ ist sowohl die folgende $\omega_{n+1}$ als die vorangehende $\omega_{n-1}$ vollkommen bestimmt.}

\WSec{1}{125}{Entwickelung reeller quadratischer Irrationalzahlen in Kettenbrüche.}{Entwickelung reeller quadratischer Irrationalzahlen in Kettenbrüche.}
4. \emph{Für eine gegebene Discriminante giebt es nur eine endliche Anzahl reducirter Zahlen.}

Die Richtigkeit dieses Satzes sieht man leicht ein, wenn man nach \Go{\Here-s-1-122}{\S.\,122} die Irrationalzahl $\omega$ in die Form setzt:
\Weq{}{1}{\omega = \frac{b+\sqrt{D}}{2c} = \frac{-2a}{b-\sqrt{D}}, \quad D = b^2 + 4ac.}

Die conjugirte Zahl ist
\Weq{}{2}{\omega' = \frac{b-\sqrt{D}}{2c} = \frac{-2a}{b+\sqrt{D}}.}

Soll $\omega$ reducirt sein, so ist
\Weq{}{3}{0 < \frac{\sqrt{D}-b}{2c} < 1 < \frac{\sqrt{D}+b}{2c}.}
Es muss also $\sqrt{D}$ dasselbe Vorzeichen haben wie $c$; nehmen wir es positiv an, so ist
\Weq{e-1-125-4}{4}{0 < \sqrt{D} - b < 2c < \sqrt{D} + b.}

Eine zweite Form dieser Bedingungen erhalten wir aus der zweiten Darstellung
\Weq{}{5}{0 < \sqrt{D} - b < 2a < \sqrt{D} + b.}
Es sind also $a$, $b$, $c$ positiv und $b$ kleiner als $\sqrt{D}$.

Bedeutet $\lambda$ die grösste in $\sqrt{D}$ enthaltene ganze Zahl, also
\[\lambda < \sqrt{D} < \lambda + 1,\]
\NFolio{1}{387}so hat $b$ einen der Werthe 1, 2, 3 \ldots{} $\lambda$, jedoch mit der Beschränkung, dass bei geradem $D$ nur die geraden, bei ungeradem $D$ nur die ungeraden unter diesen Zahlen für $b$ zu nehmen sind. Es ist dann $a$ und $c$ so zu bestimmen, dass
\Weq{}{6}{\frac{D-b^2}{4} = ac,}
und dass
\Weq{e-1-125-7}{7}{\frac{\lambda-b+1}{2} \leqq c \leqq \frac{\lambda+b}{2},}
und $a$ muss zwischen denselben Grenzen liegen. Nur einer von diesen beiden Grenzwerthen ist eine ganze Zahl, der andere kann für die untere Grenze durch die nächst grössere, für die obere Grenze durch die nächst kleinere ganze Zahl ersetzt werden. Es ist also für $b$ nur eine endliche Zahl von Werthen zulässig; dann ist $(D-b^2):4$ nur auf eine endliche Anzahl von Arten in zwei Factoren zerlegbar, und von diesen Zerlegungen sind nur die beizubehalten, in denen beide Factoren der Bedingung \Go{\Here-e-1-125-7}{(7)} genügen. Ausserdem sind noch solche Combinationen wegzulassen, in denen $a$, $b$, $c$ einen gemeinsamen Theiler bekommen. Darin liegt das Mittel, um für ein gegebenes $D$ alle reducirten Zahlen wirklich zu bestimmen.

Wir wollen für das Folgende die so bestimmten Zahlen $\omega$ durch das Symbol
\Weq{}{8}{\omega = \frac{\sqrt{D}+b}{2c} = \frac{2a}{\sqrt{D}-b} = \{a, b, c\}}
bezeichnen.

Aus 3. \Go{\Here-s-1-124}{\S.\,124} und 4. \Go{\Here-s-1-125}{\S.\,125} ergiebt sich nun der folgende wichtige Satz:

5. \emph{Die Kettenbruchentwickelung einer reducirten Zahl $\omega$ ist periodisch,}

\noindent d.\,h. wenn $\omega$ in einen Kettenbruch
\Weq{e-1-125-9}{9}{\omega = (\alpha_0, \alpha_1, \alpha_2 \ldots)}
entwickelt wird, so kehren immer nach einer bestimmten Anzahl von Theilnennern dieselben Theilnenner in derselben Reihenfolge wieder, also, wenn die Periode aus $\nu$ Gliedern besteht, so ist
\[\begin{array}{ccccc}
\alpha_0 &=& \alpha_\nu &=& \alpha_{2\nu} \ldots\\
\alpha_1 &=& \alpha_{\nu+1} &=& \alpha_{2\nu+1} \ldots\\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}\\
\alpha_{\nu-1} &=& \alpha_{2\nu-1} &=& \alpha_{3\nu-1} \ldots,
\end{array}\]
\NFolio{1}{388}und es genügt also, den ganzen Kettenbruch durch die Periode zu bezeichnen, etwa so:
\Weq{}{10}{\omega = [\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}].}

Dieser Satz ist offenbar gleichbedeutend damit, dass die Schlusszahl $\omega_\nu$ des Kettenbruches \Go{\Here-e-1-125-9}{(9)} mit $\omega$ selbst identisch ist, und darin liegt auch der Beweis der Behauptung. Denn die Schlusszahlen $\omega_\nu$ gehören als äquivalente Zahlen alle zur selben Discriminante, und daher ist nach 4. die Zahl aller möglichen Schlusszahlen nur eine endliche. In der Reihe der Schlusszahlen $\omega, \omega_1, \omega_2 \ldots$ muss daher einmal eine schon dagewesene zum zweitenmal auftreten. Ist $\omega_\nu$ die erste, die zum zweitenmal auftritt, so muss $\omega_\nu = \omega$ sein, da sonst nach 3. \Go{\Here-s-1-124}{\S.\,124} auch $\omega_{\nu-1}$ zum zweitenmal auftreten würde.

Es lassen sich also die sämmtlichen, zu einer Discriminante gehörigen reducirten Zahlen in Perioden anordnen:
\Weq{}{11}{\omega, \omega_1, \omega_2 \ldots \omega_{\nu-1},}
so dass, wenn
\[\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{\nu-1}\]
die grössten darin enthaltenen ganzen Zahlen sind
\[\begin{array}{l}
\omega = [\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}]\\
\omega_1 = [\alpha_1, \alpha_2 \ldots \alpha_0]\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{array}\]
ist, womit die Kettenbruchentwickelung für jede von diesen Zahlen gegeben ist.

Ist durch \emph{eine} Periode das ganze System der reducirten Zahlen noch nicht erschöpft, so bildet man eine zweite Periode u.\,s.\,f. Da durch eine Zahl $\omega$ sowohl die in der Periode vorhergehende, wie die nachfolgende völlig bestimmt ist, so enthalten zwei verschiedene Perioden niemals eine gemeinschaftliche Zahl.

Von diesen Perioden gilt nun der Satz:

6. \emph{Reducirte Zahlen aus derselben Periode sind äquivalent, aus verschiedenen Perioden sind nicht äquivalent.}

Der erste Theil der Behauptung ist von vornherein klar, da reducirte Zahlen derselben Periode Schlusszahlen von einander sind; der zweite Theil ist durch den Satz \Go{\Here-s-1-121}{\S.\,121}, VI bewiesen, dass äquivalente Zahlen, bei hinlänglich weit fortgesetzter Kettenbruchentwickelung
\NFolio{1}{389}schliesslich dieselben Schlusszahlen bekommen.
Sind also beide Kettenbrüche periodisch, so müssen sie derselben
Periode angehören.

Hat man für eine gegebene Discriminante $D$ nach den am
Anfang des Paragraphen gegebenen Vorschriften das vollständige
System der reducirten Zahlen entwickelt, so ist es leicht, diese
Zahlen in Perioden zu ordnen und die Theilnenner $\alpha$ des Kettenbruches
zu finden. Es sei nämlich
\Weq{e-1-125-12}{12}{\omega = \frac{\sqrt{D}+b}{2c} = \frac{2a}{\sqrt{D}-b}}
eine von diesen Zahlen und
\Weq{e-1-125-13}{13}{\omega_1 = \frac{\sqrt{D}+b_1}{2c_1} = \frac{2a_1}{\sqrt{D}-b_1}}
die ihr in der Periode unmittelbar folgende Zahl, so dass
\Weq{e-1-125-14}{14}{\omega = \alpha + \frac{1}{\omega_1}, \quad \omega_1 = \frac{1}{\omega-\alpha}}
ist, wenn $\alpha$ die grösste in $\omega$ enthaltene ganze Zahl bedeutet.
Nach \Go{\Here-e-1-125-12}{(12)} und \Go{\Here-e-1-125-14}{(14)} ist dann
\[\omega_1 = \frac{2c}{\sqrt{D}+b-2c\alpha},\]
und die Vergleichung mit \Go{\Here-e-1-125-13}{(13)} giebt
\Weq{e-1-125-15}{15}{a_1 = c, \quad b_1 = 2c\alpha - b.}

Wenn umgekehrt zwei der zu $D$ gehörigen reducirten Zahlen
$\{a, b, c\}$, $\{a_1, b_1, c_1\}$ in der durch \Go{\Here-e-1-125-15}{(15)} dargestellten Beziehung
stehen, worin $\alpha$ irgend eine ganze Zahl ist, so folgt die zweite
der ersten in der Periode unmittelbar nach. Denn aus \Go{\Here-e-1-125-15}{(15)}
folgt \Go{\Here-e-1-125-14}{(14)}, und daher muss $\alpha$ nach 2. die grösste in $\omega$ enthaltene
Zahl sein.

Die Zahl $\omega_1$ ist also aus $\omega$ durch die Bedingungen \Go{\Here-e-1-125-15}{(15)}
vollständig und eindeutig bestimmt.

7. \emph{Man ordnet also die Zahlen $\{a, b, c\}$ von links
nach rechts in der Weise, dass die letzte Zahl $c$
der vorangehenden zugleich die erste Zahl $a_1$ der
folgenden wird, und dass die Summe der beiden
mittleren Zahlen $b + b_1$ durch $2c$ theilbar ist.
Diese Anordnung ist nur auf eine Art möglich,
und der Quotient $b + b_1 : 2c$\Sic{1x89} ist die Zahl $\alpha$, die
als Theilnenner im Kettenbruch auftritt.}

\NFolio{1}{390}Betrachten wir nun irgend eine primitive ganzzahlige quadratische
Gleichung
\Weq{e-1-125-16}{16}{A + B\Omega + C\Omega^2 = 0,}
in der $A$, $B$, $C$ ganze Zahlen ohne gemeinsamen Theiler sind,
die der Bedingung
\[B^2 - 4AC = D\]
genügen, so sind die beiden Wurzeln $\Omega$, $\Omega'$ dieser Gleichung
quadratische, zur Discriminante $D$ gehörige Irrationalzahlen, und
wenn wir sie in Kettenbrüche entwickeln, so werden wir nach
\Go{\Here-s-1-124}{\S.\,124} endlich auf Schlusszahlen $\omega_1$, $\omega_2$ kommen, die zu den reducirten
gehören, und die also in den oben besprochenen Perioden
enthalten sein müssen.

Es ist noch festzustellen, ob diese Schlusszahlen $\omega_1$, $\omega_2$ in
derselben oder in verschiedenen Perioden enthalten sind.

Nach 6. sind sie dann und nur dann in derselben Periode
enthalten, wenn $\Omega$ und $\Omega'$ mit einander äquivalent sind. Nennen
wir solche quadratische Irrationalzahlen, die mit ihren conjugirten
äquivalent sind, \Example{179}\emph{zweiseitige Zahlen}\footnote{„Zweiseitig“\ brauchen wir nach Dedekind's Vorschlag statt des
Gauss'schen \emph{anceps} oder des sonst üblichen \emph{ambig}: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie. 4. Auflage, 1894, S.~139.}, so können wir
also sagen, dass die Kettenbruchentwickelung der Wurzeln der
Gleichung \Go{\Here-e-1-125-16}{(16)} zu einer oder zu zwei verschiedenen Perioden
führt, je nachdem die Wurzeln zweiseitig sind oder nicht.
Welcher von beiden Fällen eintritt, kann man an der Periode
selbst erkennen.

Wenn nämlich $\omega$ eine reducirte Zahl ist, und $\omega'$ conjugirt
zu $\omega$, so ist auch $-1 : \omega'$ reducirt; und wenn $\Omega$ äquivalent ist
mit $\omega$, so ist $\Omega'$ äquivalent mit $\omega'$, also auch mit $-1 : \omega'$ (\Go{\Here-s-1-120}{\S.\,120}).

Ist
\[\omega = \{a, b, c\},\]
so ist nach \Go{\Here-e-1-125-12}{(12)}:
\[-\frac{1}{\omega'} = \{c, b, a\}.\]

Nach \Go{\Here-e-1-124-9}{\S.\,124, (9)} schliesst sich also $-1 : \omega'$ ebenso an $-1 : \omega_1'$
an, wie $\omega_1$ an $\omega$. Ist daher die Periode von $\omega$
\[\omega, \omega_1, \omega_2 \ldots \omega_{\nu-1},\]
so ist die Periode von $-1 : \omega'$:
\[\frac{-1}{\omega'_{\nu-1}}, \frac{-1}{\omega'_{\nu-2}} \cdots \frac{-1}{\omega_1'}, \frac{-1}{\omega'}.\]

\NFolio{1}{391}Ist die Periode der Kettenbruchentwickelung von $\omega$
\Weq{}{17}{[\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}],}
so ist sie für $-1 : \omega'$:
\Weq{}{18}{[\alpha_{\nu-1}, \alpha_{\nu-2} \ldots \alpha_0],}
also die umgekehrte.

Ist nun $\omega$ mit $\omega'$, also auch mit $-1 : \omega'$ äquivalent, so müssen
nach 6. diese beiden Perioden mit einander übereinstimmen, wenn
man bei einem geeigneten Gliede beginnt, oder die Periode von
$\omega$ muss \emph{umkehrbar} sein.

Das besagt: Es müssen sich in der Kettenbruchentwickelung
für $\omega$ zwei Elemente so auswählen lassen, dass die Entwickelung
gleich lautet, wenn man sie von der einen dieser Zahlen nach
links oder von der anderen nach rechts fortschreitend liest.
In Zeichen: es muss für irgend ein passend bestimmtes $k$ und
für $i = 0, 1, 2 \ldots \nu - 1$
\[\alpha_i = \alpha_{\nu+k-i}\]
sein. Wenn die Periode umkehrbar ist, so ist auch umgekehrt
(nach 6.) $\omega$ mit $-1 : \omega'$, also auch mit $\omega'$ äquivalent. Daraus
also das Resultat:

8. \emph{Zweiseitige Zahlen haben in ihrer Kettenbruchentwickelung
eine umkehrbare Periode und umgekehrt
sind Zahlen, die in der Kettenbruchentwickelung
eine umkehrbare Periode haben,
zweiseitig.}

Schliesslich wollen wir noch bemerken, dass durch die Eigenschaft,
in einen periodischen Kettenbruch entwickelbar zu sein,
die reellen quadratischen Irrationalzahlen von allen anderen
Zahlen unterschieden sind. Denn ist $\omega$ eine in einen Kettenbruch
entwickelte Zahl, und sind $\omega_n$, $\omega_m$ zwei Schlusszahlen
dieses Kettenbruches, so ist
\[\omega = \frac{P_n\omega_n + P_{n-1}}{Q_n\omega_n + Q_{n-1}} = \frac{P_m\omega_m + P_{m-1}}{Q_m\omega_m + Q_{m-1}}.\]

Wenn nun der Kettenbruch periodisch ist, gleichviel, ob
die Periodicität gleich von Anfang beginnt oder erst im Verlaufe
der Entwickelung, so ist für zwei verschiedene Werthe von $n$
und $m$, $\omega_n = \omega_m$, und man erhält also durch Elimination von
\NFolio{1}{392}$\omega_n$ eine quadratische Gleichung für $\omega$, die man in die Form
setzen kann:
\[\begin{vmatrix} P_n - \omega Q_n, & P_{n-1} - \omega Q_{n-1} \\ P_m - \omega Q_m, & P_{m-1} - \omega Q_{m-1} \end{vmatrix} = 0.\]

\WSec{1}{126}{Beispiele.}{Beispiele.}
Wir wollen einige Beispiele für die Bestimmung der reducirten
Zahlen und Perioden hier durchführen, um die Anwendung
der Methode zu zeigen; die Beispiele lassen sich natürlich ganz
nach Belieben vermehren.

1. $D = 29$.

Wir bestimmen zunächst nach \Go{\Here-s-1-125}{\S.\,125}, 4. die sämmtlichen
zu $D$ gehörigen reducirten Zahlen. Die grösste in $\sqrt{D}$ enthaltene
ganze Zahl $\lambda$ ist hier $= 5$; also kann $b$ nur die Werthe haben:
\[b = 1, 3, 5,\]
woraus
\[ac = \frac{D-b^2}{4} = 7, 5, 1.\]

Die Grenzen, in denen $a$ und $c$ liegen müssen, sind nach
\Go{\Here-e-1-125-7}{\S.\,125, (7)} für die drei Werthe von $b$:
\[3, 3; \quad 2, 4; \quad 1, 5.\]

Man erhält also nur die einzige reducirte Zahl:
\[\{1, 5, 1\}.\]

Die Periode besteht aus einem einzigen Gliede, und der
Kettenbruch für $\omega$ ist:
\[\omega = \frac{5+\sqrt{29}}{2} = (5, 5, 5 \ldots)\]

2. $D = 116 = 4\cdot 29$.

Hier ist $\lambda = 10$ und $b$ hat einen der Werthe
\[b = 2, 4, 6, 8, 10,\]
also
\[ac = 28, 25, 20, 13, 4;\]
die Grenzen für $a$ und $c$ sind
\[5, 6; \quad 4, 7; \quad 3, 8; \quad 2, 9; \quad 1, 10,\]
also, da die Fälle, in denen $a$, $b$, $c$ den gemeinschaftlichen Factor
\NFolio{1}{393}2 haben, noch wegzulassen sind, ergeben sich die reducirten
Zahlen:
\[\{5, 4, 5\}, \quad \{4, 6, 5\}, \quad \{5, 6, 4\}, \quad \{1, 10, 4\}, \quad \{4, 10, 1\},\]
die sich so in eine Periode ordnen, wobei das erste Glied am
Ende noch einmal zugesetzt ist:
\[\{4, 10, 1\}, \quad \{1, 10, 4\}, \quad \{4, 6, 5\}, \quad \{5, 4, 5\}, \quad \{5, 6, 4\}, \quad \{4, 10, 1\},\]
und für $\omega$ ergiebt sich die Kettenbruchperiode:
\[5 + \sqrt{29} = [10, 2, 1, 1, 2].\]
Wenn man mit dem vierten Gliede anfängt, also den Kettenbruch
$[1, 2, 10, 2, 1]$ betrachtet, der die Entwickelung von $\dfrac{2 + \sqrt{29}}{5}$
ist, so sieht man, dass die Periode \emph{umkehrbar} ist.

3. $D = 76 = 4\cdot 19,\Br  \quad \lambda = 8$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8\phantom{.} \\
a\,c & = & 18, & 15, & 10, & 3.
\end{array}\]

\emph{Grenzen} für $a$ und $c$:
\[4, 5; \quad 3, 6; \quad 2, 7; \quad 1, 8;\]
also sind die reducirten Zahlen:
\[\{3, 4, 5\}, \quad \{5, 4, 3\}, \quad \{2, 6, 5\}, \quad \{5, 6, 2\}, \quad \{1, 8, 3\}, \quad \{3, 8, 1\}.\]

Wir erhalten eine Periode:
\[\{3, 8, 1\}, \quad \{1, 8, 3\}, \quad \{3, 4, 5\}, \quad \{5, 6, 2\}, \quad \{2, 6, 5\}, \quad \{5, 4, 3\}, \quad \{3, 8, 1\}\]
und die Periode des Kettenbruches für $4 + \sqrt{19}$ wird
\[[8, 2, 1, 3, 1, 2].\]

Auch dieser Kettenbruch hat eine umkehrbare Periode, da
man dieselbe Reihenfolge der Zahlen erhält, mag man von der
ersten 2 nach rechts oder von der zweiten 2 nach links lesen.

4. $D = 37, \qquad \lambda = 6,$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r}
b & = & 1, & 3, & 5\phantom{;} \\
a\,c & = & 9, & 7, & 3;
\end{array}\]

\emph{Grenzen} für $a$, $c$:
\[3, 3; \quad 2, 4; \quad 1, 5;\]

\emph{reducirte Zahlen}:
\[\{3, 1, 3\}, \quad \{1, 5, 3\}, \quad \{3, 5, 1\};\]

\emph{Periode}:
\[\{3, 5, 1\}, \quad \{1, 5, 3\}, \quad \{3, 1, 3\}, \quad \{3, 5, 1\};\]

\emph{Kettenbruch} mit umkehrbarer Periode $[1, 5, 1]$:
\[\Folio{1}{394}\frac{5 + \sqrt{37}}{2} = [5, 1, 1].\]
5. $D = 148 = 4\cdot 37 \quad \lambda = 12$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8, & 10, & 12\phantom{;} \\
a\,c & = & 36, & 33, & 28, & 21, & 12, & 1;
\end{array}\]

\emph{Grenzen} für $a$, $c$:
\[6, 7; \quad 5, 8; \quad 4, 9; \quad 3, 10; \quad 2, 11; \quad 1, 12;\]

\emph{reducirte Zahlen}:
\[\begin{gathered}
\{4, 6, 7\}, \quad \{7, 6, 4\}, \quad \{3, 8, 7\}, \quad \{7, 8, 3\} \\
\{3, 10, 4\}, \quad \{4, 10, 3\}, \quad \{1, 12, 1\}.
\end{gathered}\]

Hier erhalten wir drei Perioden von 1, 3 und 3 Gliedern:
\[\begin{gathered}
\{1, 12, 1\}, \quad \{1, 12, 1\}, \\
\{3, 10, 4\}, \quad \{4, 6, 7\}, \quad \{7, 8, 3\}, \quad \{3, 10, 4\}, \\
\{4, 10, 3\}, \quad \{3, 8, 7\}, \quad \{7, 6, 4\}, \quad \{4, 10, 3\}
\end{gathered}\]
und die Kettenbruchperioden
\[[12], \quad [2, 1, 3], \quad [3, 1, 2];\]
von diesen ist die erste umkehrbar, die anderen beiden gehen
durch Umkehrung in einander über.

6. $D = 136 = 4\cdot 34,\Br  \quad \lambda = 11,$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8, & 10, \\
a\,c & = & 33, & 30, & 25, & 18, & 9;
\end{array}\]

\emph{Grenzen} für $a$, $c$:
\[5, 6; \quad 4, 7; \quad 3, 8; \quad 2, 9; \quad 1, 10;\]

\emph{reducirte Zahlen}:
\[\begin{gathered}
\{5, 4, 6\}, \quad \{6, 4, 5\}, \quad \{5, 6, 5\}, \quad \{2, 8, 9\}, \quad \{9, 8, 2\} \\
\{3, 8, 6\}, \quad \{6, 8, 3\}, \quad \{1, 10, 9\}, \quad \{9, 10, 1\}, \quad \{3, 10, 3\};
\end{gathered}\]

\emph{Perioden}:
\[\begin{gathered}
\{5, 4, 6\}, \quad \{6, 8, 3\}, \quad \{3, 10, 3\}, \quad \{3, 8, 6\}, \quad \{6, 4, 5\}, \quad \{5, 6, 5\}, \quad \{5, 4, 6\}, \\
\{9, 10, 1\}, \quad \{1, 10, 9\}, \quad \{9, 8, 2\}, \quad \{2, 8, 9\}, \quad \{9, 10, 1\};
\end{gathered}\]

\emph{Kettenbruch-Perioden}:
\[[1, 3, 3, 1, 1, 1], \quad [10, 1, 4, 1].\]

Wir haben also hier zwei verschiedene Perioden, die beide
umkehrbar sind.

\NextFolio{1}{395}\WSec{1}{127}{Die \Example{115}Pell'sche Gleichung.}{Die Pell’sche Gleichung.}
Ist $\omega$ eine zur Discriminante $D$ gehörige reducirte Zahl, so
erhält man durch die Kettenbruchentwickelung
\Weq{e-1-127-1}{1}{\omega = \dfrac{P_n \omega_n + P_{n-1}}{Q_n \omega_n + Q_{n-1}},}
und es ist $\omega_n = \omega$ immer dann, wenn $n$ ein Vielfaches von der
Gliederzahl der Periode $\nu$ ist. Dann aber folgt aus \Go{\Here-e-1-127-1}{(1)}:
\Weq{e-1-127-2}{2}{Q_n \omega^2 = (P_n - Q_{n-1}) \omega + P_{n-1}.}

Es genüge nun $\omega$ der quadratischen Gleichung \Go{\Here-e-1-122-5}{\S.\,122, (5)}:
\Weq{e-1-127-3}{3}{c \omega^2 = a + b \omega, \quad D = b^2 + 4 a c,}
und aus dieser muss, da $a$, $b$, $c$ ohne gemeinsamen Theiler
sind, die Gleichung \Go{\Here-e-1-127-2}{(2)} durch Multiplication mit einer ganzen
Zahl folgen. Bezeichnen wir diese ganze Zahl mit $u$, so ist also
\Weq{e-1-127-4}{4}{Q_n = u c, \quad P_{n-1} = u a, \quad P_n - Q_{n-1} = u b.}

Setzen wir noch
\Weq{e-1-127-5}{5}{P_n + Q_{n-1} = t,}
so dass auch $t$ eine ganze positive Zahl ist, so folgt aus \Go{\Here-e-1-127-4}{(4)} und \Go{\Here-e-1-127-5}{(5)}
\[P_n = \frac{t + u b}{2}, \quad Q_n = u c,\]
\Weq{e-1-127-6}{6}{\Tight P_{n-1} = u a, \quad Q_{n-1} = \frac{t - u b}{2},}
und also mit Rücksicht auf die Gleichung
\[P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n\text{:}\]
\Weq{e-1-127-7}{7}{\Tight t^2 - D u^2 = (-1)^n 4.}

Die Gleichung \Go{\Here-e-1-127-7}{(7)} heisst die \emph{Pell'sche Gleichung}. Die
Aufgabe ist die, für ein gegebenes $D$ alle ihre ganzzahligen
Lösungen $t$, $u$ zu finden. Da, wenn $t$, $u$ der Gleichung genügen,
auch $\pm t$, $\pm u$ ihr genügen, so können wir uns auf die Ermittelung
ihrer positiven Lösungen beschränken.

Die Formeln \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} geben uns eine unendliche Zahl solcher
Lösungen; wir haben nur für $n$ ein beliebiges Vielfaches der
Periodenzahl $\nu$ zu wählen, für $u$ den grössten gemeinschaftlichen
Theiler von $Q_n$, $P_{n-1}$, $P_n - Q_{n-1}$, oder auch einfach die Zahl
\NFolio{1}{396}$Q_n : c$ zu setzen und $t$ aus \Go{\Here-e-1-127-5}{(5)} oder auch, nachdem $u$ bestimmt
ist, direct aus \Go{\Here-e-1-127-7}{(7)} zu ermitteln.

Ist $\nu$ ungerade und $n$ ein ungerades Vielfaches von $\nu$, so ist
\Weq{e-1-127-8}{8}{t^2 - D u^2 = -4,}
ist aber $\nu$ gerade oder $n$ ein gerades Vielfaches von $\nu$, so ist
\Weq{e-1-127-9}{9}{t^2 - D u^2 = 4.}

Die Gleichung \Go{\Here-e-1-127-9}{(9)} hat die selbstverständliche Lösung $t = 2$,
$u = 0$; in allen anderen Lösungen von \Go{\Here-e-1-127-8}{(8)} oder \Go{\Here-e-1-127-9}{(9)} sind $t$ und
$u$ von Null verschieden und wir betrachten hier nur die positiven
Lösungen.

Wir wollen nun nachweisen, dass man aus einer beliebigen
Gleichung von der Form \Go{\Here-e-1-127-3}{(3)} durch die Formeln \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} \emph{alle
Lösungen} von \Go{\Here-e-1-127-8}{(8)} und \Go{\Here-e-1-127-9}{(9)} erhält.

Nehmen wir also an, es sei $t$, $u$ irgend eine positive Lösung
der Gleichung \Go{\Here-e-1-127-8}{(8)} oder \Go{\Here-e-1-127-9}{(9)}, und $\omega = \{a, b, c\}$ eine zur Discriminante $D$ gehörige reducirte irrationale Zahl. Wir bestimmen
durch die Gleichungen \Go{\Here-e-1-127-6}{(6)} $P_n$, $Q_n$, $P_{n-1}$, $Q_{n-1}$ die offenbar ganze
Zahlen werden, da $t$ und $u b$ entweder beide gerade oder beide
ungerade sind. Aus der Gleichung \Go{\Here-e-1-127-3}{(3)}, der $\omega$ genügt, ergiebt sich
dann \Go{\Here-e-1-127-2}{(2)}, woraus wieder auf
\Weq{e-1-127-10}{10}{\omega = \dfrac{P_n \omega + P_{n-1}}{Q_n \omega + Q_{n-1}}}
zu schliessen ist; und aus \Go{\Here-e-1-127-8}{(8)} oder \Go{\Here-e-1-127-9}{(9)} ergiebt sich
\Weq{}{11}{P_n Q_{n-1} - Q_n P_{n-1} = \mp 1,}
worin, wie auch in den folgenden Formeln, das obere oder das
untere Zeichen gilt, je nachdem $t$, $u$ die Gleichung \Go{\Here-e-1-127-8}{(8)} oder \Go{\Here-e-1-127-9}{(9)}
befriedigt. Nun folgt aber aus \Go{\Here-e-1-127-6}{(6)}
\[Q_n - Q_{n-1} = \frac{(2 c + b) u - t}{2},\]
und weil $\{a, b, c\}$ eine reducirte Zahl ist, so ist $2 c + b > \sqrt{D}$
[\Go{\Here-e-1-125-4}{\S.\,125, (4)}], also
\[Q_n - Q_{n-1} > \frac{u \sqrt{D} - t}{2} = \frac{u^2 D - t^2}{2(u \sqrt{D} + t)} = \frac{\pm 2}{u \sqrt{D} + t};\]
da aber $u$ und $t$ positive ganze Zahlen sind und $D > 1$, so ist
$u \sqrt{D} + t > 2$, also $Q_n - Q_{n-1} > 0$ für das obere und $> -1$
für das untere Zeichen.

Weil nun $Q_n - Q_{n-1}$ eine ganze Zahl sein muss, so ist
sie hiernach gleich oder grösser als Null, und wir haben
\NFolio{1}{397}\[Q_{n-1} \leqq Q_n,\]
wo das Gleichheitszeichen nur im Falle des unteren Zeichens,
also im Falle der Gleichung \Go{\Here-e-1-127-9}{(9)} möglich ist.

Ferner ist (da $b < \sqrt{D}$ ist)
\[Q_{n-1} = \frac{t-ub}{2} > \frac{t-u\sqrt{D}}{2} = \frac{t^2-u^2D}{2(t+u\sqrt{D})} = \frac{\mp 2}{t+u\sqrt{D}},\]
also $Q_{n-1}$ Null oder positiv, und Null kann nur im Falle des
oberen Zeichens, also im Falle der Gleichung \Go{\Here-e-1-127-8}{(8)} auftreten.
Daraus schliessen wir
\Weq{e-1-127-12}{12}{0 \leqq Q_{n-1} \leqq Q_n,}
wo das Gleichheitszeichen in der unteren Grenze nur im Falle
der Gleichung \Go{\Here-e-1-127-8}{(8)}, also der oberen Zeichen, in der oberen Grenze
nur im Falle der Gleichung \Go{\Here-e-1-127-9}{(9)}, also der unteren Zeichen vorkommen kann.

Wir entwickeln nun den rationalen Bruch $P_n : Q_n$ in einen
endlichen Kettenbruch
\[\frac{P_n}{Q_n} = (\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}),\]
indem wir $n$ nach \Go{\Here-s-1-115}{\S.\,115}, I, so annehmen, dass
\[(-1)^n = \mp 1\]
wird. Bedeutet dann $P' : Q'$ den vorletzten Näherungsbruch, so ist
\[P_n Q' - Q_n P' = \mp 1\]
und es ist nach \Go{\Here-s-1-117}{\S.\,117}, II:
\[0 \leqq Q' \leqq Q_n,\]
wo das Gleichheitszeichen in der unteren Grenze nur für $n=1$,
also im Falle der oberen Zeichen, in der oberen Grenze nur für
$n=2$, also der unteren Zeichen vorkommen kann, ebenso wie
in \Go{\Here-e-1-127-12}{(12)}. Daraus folgt nach \Go{\Here-s-1-118}{\S.\,118}, III:
\[Q' = Q_{n-1}, \quad P' = P_{n-1},\]
und es ist also nach \Go{\Here-e-1-127-10}{(10)}
\[(\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}, \omega) = \omega,\]
d.\,h. $[\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}]$ ist eine Periode des Kettenbruches für
$\omega$, aus der nach den Formeln \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} die Lösung $t, u$ von \Go{\Here-e-1-127-7}{(7)}
hergeleitet wird. Damit ist bewiesen, dass wir auf diese Weise
\emph{alle Lösungen} der Gleichung \Go{\Here-e-1-127-7}{(7)} finden.

Hieraus lassen sich noch einige wichtige Folgerungen ziehen.

\NFolio{1}{398}Aus \Go{\Here-e-1-127-7}{(7)} ergiebt sich, dass, wenn $u$ wächst, auch $t$ wachsen
muss, dass also, wenn $u$ einen möglichst kleinen positiven Werth
hat, auch $t$ möglichst klein ist. Man kann also von einer kleinsten
positiven Lösung reden, die wir mit $T$, $U$ bezeichnen wollen. Man
erhält sie, wenn man in den Formeln \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} $n$ möglichst klein,
also gleich der Gliederzahl $\nu$ der Periode setzt. Ist daher $\nu$
gerade, so ist nur die Gleichung \Go{\Here-e-1-127-9}{(9)}, nicht die Gleichung \Go{\Here-e-1-127-8}{(8)}
lösbar; ist aber $\nu$ ungerade, so ist sowohl \Go{\Here-e-1-127-8}{(8)} als \Go{\Here-e-1-127-9}{(9)} lösbar. Da
dies nur von der Discriminante $D$, nicht von der besonderen
Zahl $\omega$ abhängen kann, so folgt,

9. \emph{dass bei einer Discriminante die verschiedenen
Perioden entweder alle eine gerade oder alle
eine ungerade Gliederzahl enthalten.}

Ist $D$ gerade, also durch 4 theilbar, so muss auch $t$ gerade
sein, und die Gleichung \Go{\Here-e-1-127-7}{(7)} lässt sich Glied für Glied durch 4
theilen. Ist $D$ ungerade, so sind auch $t$, $u$ entweder beide gerade
oder beide ungerade; sind sie beide ungerade, so sind ihre Quadrate,
wie alle ungeraden Quadratzahlen, nach dem Modul 8 mit
1 congruent, also muss $D \equiv 5 \pmod{8}$ sein. Aber es ist nicht
immer möglich, wenn $D \equiv 5 \pmod{8}$ ist, die Gleichung \Go{\Here-e-1-127-7}{(7)}
durch ungerade Zahlen zu lösen\footnote{Vgl. Cayley, Note sur l'équation $x^2 - D y^2 = \pm 4$, $D \equiv 5 \pmod{8}$
Crelle's Journal, Bd.~53. Mathematical papers, Vol.~IV. Tafeln für die
Lösungen der Pell'schen Gleichung in der Form $y^2 = a x^2 + 1$ hat
Degen berechnet (Canon Pellianus, Havniae 1817). Auch in Legendre's
Zahlentheorie (deutsch von Maser) findet sich eine solche Tafel.}. Ist $D \equiv 1 \pmod{8}$, so
müssen $t$, $u$ gerade sein.

Die Beispiele des \Go{\Here-s-1-126}{\S.\,126} geben, auf diese Weise behandelt,
die folgenden kleinsten positiven Lösungen der Pell'schen
Gleichung, wobei der Factor 4, wo es möglich ist, weggehoben ist.
\[\begin{aligned}
5^2 - 29\cdot 1^2 &= -4\\
70^2 - 29\cdot 13^2 &= -1\\
170^2 - 19\cdot 39^2 &= 1\\
6^2 - 37\cdot 1^2 &= -1\\
35^2 - 34\cdot 6^2 &= 1.
\end{aligned}\]

\NextFolio{1}{399}\WSec{1}{128}{Ableitung aller Lösungen der Pell'schen Gleichung aus der kleinsten positiven.}{Ableitung aller Lösungen der Pell’schen Gleichung aus der kleinsten positiven.}
Ist $t$, $u$ irgend eine Lösung der Pell'schen Gleichung, so
ist der Ausdruck
\[\frac{t^2 - D u^2}{4},\]
der den Werth $\pm 1$ hat, die Norm der beiden conjugirten Zahlen
\[\frac{t + u\sqrt{D}}{2}, \quad \frac{t - u\sqrt{D}}{2}.\]

Wir wollen sie die zu $\sqrt{D}$ gehörigen \emph{Einheiten} nennen.
Sind also $(t_1, u_1)$, $(t_2, u_2)$ irgend zwei (positive oder negative)
Lösungen der Pell'schen Gleichung
\[t^2 - D u^2 = \pm 4,\]
so haben die beiden Zahlen
\[\Theta_1 = \frac{t_1 + u_1 \sqrt{D}}{2}, \quad \Theta_2 = \frac{t_2 + u_2 \sqrt{D}}{2}\]
die Norm $\pm 1$, und das Gleiche gilt also auch von ihrem Product
\[\Theta_3 = \Theta_1 \Theta_2 = \frac{t_3 + u_3 \sqrt{D}}{2}.\]
Darin ist
\[t_3 = \frac{t_1 t_2 + u_1 u_2 D}{2}, \quad u_3 = \frac{t_1 u_2 + t_2 u_1}{2},\]
und $t_3$ und $u_3$ sind, wie man sofort sieht, ganze Zahlen.

Denn wenn $D$ gerade ist, so sind $t_1$, $t_2$ gerade, und wenn $D$
ungerade ist, so sind $t_1$, $u_1$ entweder beide gerade oder beide
ungerade, und ebenso $t_2$, $u_2$. Es ist also $\Theta_3$ gleichfalls eine zu
$\sqrt{D}$ gehörige Einheit, und es folgt, \emph{dass das Product zweier}
(und folglich auch mehrerer) \emph{Einheiten wieder eine Einheit ist.}

Ist $\Theta$ eine beliebige Einheit, so ist $\pm \Theta^{-1}$ die zu $\Theta$ conjugirte
Einheit. Es gehören unter den von $\pm 1$ verschiedenen
Einheiten immer vier zusammen,
\[\pm \Theta, \quad \pm \Theta^{-1},\]
unter denen \emph{eine} positiv und grösser als 1 ist. Diese entspricht
\NFolio{1}{400}den positiven Werthen von $t$, $u$; eine zweite ist positiv und
kleiner als 1 und die beiden anderen sind negativ. Ist $T$, $U$
die kleinste positive Lösung der Pell'schen Gleichung, so ist
\[\Theta = \frac{T + U\sqrt{D}}{2}\]
die kleinste unecht gebrochene zu $\sqrt{D}$ gehörige positive Einheit,
und wir können nachweisen, dass in der Form $\pm \Theta^n$, worin $n$
eine ganze Zahl bedeutet, alle zu $\sqrt{D}$ gehörigen Einheiten enthalten
sind. Es genügt dazu, zu zeigen, dass der Ausdruck $\Theta^n$
für ein positives $n$ alle Einheiten, die grösser als 1 sind, liefert.
Dies ist aber sehr einfach; denn ist $\Theta_1$ irgend eine von diesen
Einheiten, so wird sie zwischen zwei auf einander folgenden
Potenzen von $\Theta$ liegen, da diese Potenzen mit dem Exponenten
ins Unendliche wachsen; also
\[\Theta^n \leqq \Theta_1 < \Theta^{n+1},\]
mithin
\[1 \leqq \Theta_1 \Theta^{-n} < \Theta.\]
Da aber $\Theta_1 \Theta^{-n}$ gleichfalls eine Einheit ist, so ist, wenn nicht
das Gleichheitszeichen gilt, $\Theta_1 \Theta^{-n}$ grösser als 1 und kleiner als
$\Theta$, was gegen die Voraussetzung ist, dass $\Theta$ die kleinste unecht
gebrochene Einheit sei; es muss also
\[\Theta_1 = \Theta^n\]
sein, was zu beweisen war.

\emph{Anmerkung, die Gauss'sche Theorie der quadratischen
Formen betreffend}\footnote{Vergl. Disq. ar. art.~183 ff., Dirichlet-Dedekind, Vorlesungen
über Zahlentheorie. Vierte Auflage. \S.\,72 ff.}.

Wir fügen, um die Verbindung unserer Betrachtungen mit
der sonst bekannten Gauss'schen Theorie der quadratischen
Formen herzustellen, einige Bemerkungen bei, die in unserem
Zusammenhange nicht gerade erforderlich sind, und die daher
auch übergangen werden können.

Zwei quadratische Formen,
\[(A, B, C), \quad (-A, B, -C)\]
nach der Bezeichnung von Gauss, sind im Gauss'schen Sinne
dann und nur dann mit einander äquivalent, wenn die Periode
\NFolio{1}{401}der Kettenbruchentwickelung aus einer ungeraden Gliederzahl
besteht. Nun ist eine reducirte Zahl $\omega = \{a, b, c\}$ die \emph{erste
Wurzel} von
\[(a, \tfrac{1}{2}b, -c) \quad \text{oder} \quad (2a, b, -2c)\]
(je nachdem $D$ gerade oder ungerade ist) und die zweite Wurzel\Sic{1x90} von
\[(-a, \tfrac{1}{2}b, c) \quad \text{oder} \quad (-2a, b, 2c).\]

Sind diese beiden Formen äquivalent, bestehen also die
Perioden von $\omega$ aus einer ungeraden Gliederzahl, so entspricht
jeder zweiseitigen Formenclasse ein, und jedem Paar entgegengesetzter Classen zwei Systeme äquivalenter Zahlen $\omega$, es ist also
die Classenzahl im Gauss'schen Sinne ebenso gross, wie die
Anzahl der Perioden der reducirten Zahlen $\omega$.

Wenn aber die Zahl der Periodenglieder gerade ist, so sind
die Formen $(A, B, C), (-A, B, -C)$ nicht äquivalent und die
Gauss'sche Classenzahl ist doppelt so gross, als die Zahl der
Perioden der $\omega$.

\WSec{1}{129}{Genäherte Berechnung der reellen Wurzeln einer numerischen Gleichung durch Kettenbrüche.}{Genäherte Berechnung der reellen Wurzeln einer numerischen Gleichung durch Kettenbrüche.}
Auf die Theorie der Kettenbrüche gründet sich ein von
Lagrange herrührendes Verfahren, um die reellen Wurzeln
einer numerischen Gleichung mit beliebiger Annäherung zu berechnen, das sich jetzt mit wenig Worten auseinander setzen
lässt.

Es sei $f(x) = 0$ eine reelle Gleichung, die wenigstens eine
reelle Wurzel hat. Nach einer der verschiedenen Methoden des
VIII. und IX. Abschnittes können wir dann immer eine ganze
Zahl $a_0$ finden, so dass zwischen $a_0$ und $a_0 + 1$ eine oder mehrere
der Wurzeln von $f(x)$ liegen. Transformiren wir also $f(x)$ durch
die Substitution
\[x = a_0 + \frac{1}{x_1}\]
in $f_1(x_1)$, so wird $f_1(x_1)$ eine oder mehrere Wurzeln haben, die
grösser als 1 sind. Wir bestimmen also eine \emph{positive ganze
Zahl} $a_1$, so dass zwischen $a_1$ und $a_1 + 1$ eine oder mehrere der
Wurzeln von $f_1(x_1)$ liegen, und transformiren $f_1(x_1)$ durch die
Substitution
\NFolio{1}{402}\[x_1 = a_1 + \frac{1}{x_2}\]
in $f_2(x_2)$. Die Gleichung $f_2 = 0$ hat dann wieder mindestens
eine Wurzel, die grösser als 1 ist, und die also zwischen den
beiden positiven ganzen Zahlen $a_2$ und $a_2 + 1$ liegt, u.\,s.\,f.
Schliesslich wird man auf diese Weise dazu kommen, eine einzige
Wurzel zu isoliren, und man erhält in der Reihe der Näherungsbrüche
\[(a_0), \quad (a_0, a_1), \quad (a_0, a_1, a_2), \quad (a_0, a_1, a_2, a_3) \ldots\]
eine Reihe rationaler Zahlen, die abwechselnd über und unter
einer der Wurzeln $x$ liegen und sich dieser Wurzel unbegrenzt
annähern. Ist man so bis zu dem Näherungsbruch
\[(a_0, a_1, a_2 \ldots a_{\nu-1}) = \frac{P_\nu}{Q_\nu}\]
vorgedrungen, so unterscheidet sich dieser von dem wahren Werth
von $x$ um weniger als $1 : Q_\nu^2$. Die Grösse des Nenners giebt
also unmittelbar ein Maass für die bereits erreichte Genauigkeit.

In den gewöhnlichen Fällen wird man die Zahlen $a_0, a_1, a_2 \ldots$
einfach dadurch erhalten, dass man auf die Zeichenwechsel der
Functionen $f, f_1, f_2 \ldots$ achtet.

Um dies Verfahren an einem Beispiel zu erproben, nehmen
wir die cubische Gleichung, die wir schon früher betrachtet
haben:
\[x^3 - 2x - 2 = 0.\]
Sie hat eine Wurzel zwischen 1 und 2, also haben wir $a_0 = 1$
zu setzen.

Man erhält, wenn man die oben angegebene Transformation
wirklich ausführt, die folgende Kette von Gleichungen:
\[\begin{aligned}
x^3 - 2x - 2 &= 0, & a_0 &= 1\\
3x^3 - x^2 - 3x - 1 &= 0, & a_1 &= 1\\
2x^3 - 4x^2 - 8x - 3 &= 0, & a_2 &= 3\\
9x^3 - 22x^2 - 14x - 2 &= 0, & a_4 &= 1\\
46x^3 - 6x^2 - 32x - 9 &= 0, & a_3 &= 2\\
x^3 - 94x^2 - 132x - 46 &= 0, & a_5 &= 95\\
3561x^3 - 9183x^2 - 191x - 1 &= 0, & a_6 &= 2,
\end{aligned}
\Sic{1x92}\Sic{1x91}\]
also
\[x = (1, 1, 3, 2, 1, 95, 2 \ldots)\]
und die Näherungsbrüche:
\[\Folio{1}{403}\frac{1}{1}, \frac{2}{1}, \frac{7}{4}, \frac{16}{9}, \frac{23}{13}, \frac{2201}{1244}, \frac{4425}{2501} \cdots\]

Wenn wir die beiden letzten Brüche in Decimalbrüche verwandeln, so erhalten wir für $x$ die beiden Grenzen:
\[1{,}7692926; \quad 1{,}76929228,\]
und der Fehler in der letzteren etwas zu kleinen Zahl ist kleiner als
\[0{,}00000016.\]

Dass man hier nach wenig Schritten ein gutes Resultat erhält, beruht auf dem Umstande, dass hier ziemlich früh ein grösserer Theilnenner 95 auftritt. In den meisten Fällen bekommt man für die Theilnenner kleine Zahlen; dann wachsen die Nenner der Näherungsbrüche langsam, und man erhält nur mühselig ein Resultat von grösserer Genauigkeit.

Die Auffindung grösserer Theilnenner, z.\,B. 95, wird durch die Bemerkung erleichtert, dass, wenn eine Wurzel einer Gleichung einen grossen Werth hat, der negative Coëfficient der zweithöchsten Potenz der Unbekannten eine, wenn auch nur rohe Annäherung an diese Wurzel giebt, wie z.\,B. in der vorletzten der obigen Gleichungen 94 an 95.

\WSec{1}{130}{Rationale Wurzeln ganzzahliger Gleichungen. Reducible Gleichungen.}{Rationale Wurzeln ganzzahliger Gleichungen. Reducible Gleichungen.}
Wir schliessen diesen Abschnitt mit einer Betrachtung über ganzzahlige Gleichungen, die, wenn sie auch nicht unmittelbar mit der Theorie der Kettenbrüche in Beziehung steht, doch hier am passendsten eine Stelle findet.

Wenn man es mit Gleichungen zu thun hat, deren Coëfficienten rationale Zahlen sind, so wird man zunächst nach etwaigen rationalen Wurzeln suchen. Wenn die Gleichung
\[f(x) = a_0 x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n = 0\]
rationale Coëfficienten hat, so können wir immer annehmen, dass diese Coëfficienten ganze Zahlen sind; man hat nur nöthig, um den Fall gebrochener Coëfficienten darauf zurückzuführen, die ganze Gleichung mit einem gemeinschaftlichen Vielfachen aller Nenner zu multipliciren.

\NFolio{1}{404}Wir können aber auch noch weiter annehmen, dass $a_0 = 1$ sei; denn setzen wir in dem Product $a_0^{n-1} f(x)$
\[a_0 x = x_1,\]
so wird die Gleichung
\[x_1^n + a_1 x_1^{n-1} + a_0 a_2 x_1^{n-2} + \cdots + a_0^{n-1} a_n = 0.\]

Wir wollen also jetzt annehmen, dass in der Gleichung
\Weq{e-1-130-1}{1}{x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n = 0}
die Coëfficienten $a_1, a_2 \ldots a_n$ ganze Zahlen sind. Eine \emph{rationale} Wurzel von \Go{\Here-e-1-130-1}{(1)} kann nicht eine gebrochene Zahl sein; denn nehmen wir an, es werde \Go{\Here-e-1-130-1}{(1)} befriedigt durch den Bruch
\[x = \frac{p}{q},\]
wo $p$ und $q$ ganze Zahlen ohne gemeinsamen Theiler sind, und $q$ positiv und grösser als 1 ist, so folgt durch Multiplication mit $q^{n-1}$
\[\frac{p^n}{q} + a_1 p^{n-1} + a_2 q p^{n-2} + \cdots + a_n q^{n-1} = 0.\]
Es müsste also $p^n : q$ eine ganze Zahl sein, was unmöglich ist.

Wenn nun die Gleichung \Go{\Here-e-1-130-1}{(1)} dadurch befriedigt werden kann, dass man für $x$ eine ganze Zahl setzt, so muss diese ganze Zahl, wie die Gleichung \Go{\Here-e-1-130-1}{(1)} zeigt, nothwendig ein Theiler von $a_n$ sein, und man hat also nur die verschiedenen Divisoren von $a_n$, mit positivem und negativem Zeichen behaftet, versuchsweise in die Gleichung einzusetzen.

Auf die Frage nach rationalen Wurzeln einer ganzzahligen Gleichung kommt auch die allgemeine Frage zurück, ob eine ganze rationale Function
\[f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n,\]
deren Coëfficienten $a_1, a_2 \ldots a_n$ ganze Zahlen sind, durch eine rationale Function von niedrigerem Grade $\nu$:
\[\varphi(x) = x^\nu + \alpha_1 x^{\nu-1} + \alpha_2 x^{\nu-2} + \cdots + \alpha_{\nu-1} x + \alpha_\nu\]
mit rationalen Coëfficienten $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ theilbar sein kann. Wenn $f(x)$ durch $\varphi(x)$ theilbar ist, so ist der Quotient $\psi(x)$ wieder eine ganze rationale Function mit rationalen Coëfficienten vom Grade $n - \nu$:
\[\psi(x) = x^{n-\nu} + \beta_1 x^{n-\nu-1} + \cdots + \beta_{n-\nu-1} x + \beta_{n-\nu},\]
und da $f(x)$ auch durch $\psi(x)$ theilbar ist, so können wir bei
\NFolio{1}{405}der Entscheidung unserer Frage $\nu\leqq\frac{1}{2}n$ annehmen. Ausserdem
folgt aus \Go{\Here-s-1-2}{\S.\,2}, dass die Coëfficienten $\alpha$ und $\beta$ von $\varphi$ und $\psi$
\emph{ganze Zahlen} sein müssen.

Um nun über die Möglichkeit einer solchen Theilung zu
entscheiden, nehme man die Function $\varphi(x)$ mit unbestimmten
Coëfficienten $\alpha$, und dividire $f(x)$ durch $\varphi(x)$ (nach \Go{\Here-s-1-3}{\S.\,3}). Es
ergiebt sich dann ein Rest vom Grade $\nu-1$, und wenn man
dessen Coëfficienten, die sämmtlich rationale Functionen der $\alpha$
sind, gleich Null setzt, so erhält man $\nu$ Gleichungen, denen diese
Coëfficienten genügen müssen. Man kann durch Elimination (\Go{\Here-s-1-50}{\S.\,50})
eine Gleichung herstellen, die nur noch eine dieser Unbekannten
enthält, und die dann eine ganzzahlige Wurzel haben muss. Es
wird aber oft zweckmässiger sein, diese Elimination nicht wirklich
auszuführen, sondern direct zu versuchen, dem System der
$\nu$ Gleichungen durch ganzzahlige Werthe der $\alpha$ zu genügen. Die
Auswahl der zu erprobenden Zahlen kann durch manchen Kunstgriff,
der auf zahlentheoretischen Sätzen beruht, sehr eingeschränkt
werden.

Wir wollen beispielsweise eine Gleichung zehnten Grades
aus der Theorie der elliptischen Functionen entnehmen, wo
solche Aufgaben sehr häufig in der Weise vorkommen, dass die
Zerlegbarkeit in Factoren bestimmten Grades theoretisch feststeht,
und wo es sich dann darum handelt, diese Factoren zu
finden\footnote{Vgl. des Verfassers Werk: „Elliptische Functionen und algebraische
Zahlen“, Braunschweig 1891. Das hier behandelte Beispiel aus der Theorie
der Transformation $47^{\text{ten}}$ Grades ist aus der Abhandlung genommen: „Ein
Beitrag zur Transformationstheorie der elliptischen Functionen etc.“ von
H.\ Weber (1893). Mathematische Annalen, Bd.~43.}. Eine solche Gleichung ist
\[x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 = 0.\]

Wir fragen, ob die linke Seite in zwei Factoren fünften
Grades zerlegbar ist. Wenn der eine der beiden Factoren
\[x^5 + \alpha x^4 + \beta x^3 + \gamma x^2 + \delta x + \varepsilon\]
ist, so ist der andere, da in der gegebenen Gleichung keine
ungeraden Potenzen vorkommen,
\[x^5 - \alpha x^4 + \beta x^3 - \gamma x^2 + \delta x - \varepsilon,\]
und es muss also sein:
\[\begin{aligned}
x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 \\
= (x^5 + \beta x^3 + \delta x)^2 - (\alpha x^4 + \gamma x^2 + \varepsilon)^2.
\end{aligned}\]

\NFolio{1}{406}Setzt man entsprechende Coëfficienten einander gleich, so
folgt
\[\begin{aligned}
1.&\quad \alpha^2 - 2\beta = 36,\\
2.&\quad \beta^2 + 2\delta - 2\alpha\gamma = 528,\\
3.&\quad \gamma^2 + 2\alpha\varepsilon - 2\beta\delta = 3897,\\
4.&\quad \delta^2 - 2\gamma\varepsilon = 14354,\\
5.&\quad \varepsilon^2 = 21025,
\end{aligned}\]
und es sind nun ganzzahlige Werthe von $\alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$ zu suchen,
die diesen fünf Gleichungen genügen. Zunächst erhält man aus 5.:
\[\varepsilon = \sqrt{21025} = 145 = 5\cdot 29;\]
und man kann $\varepsilon$ positiv annehmen, weil das von $x$ unabhängige
Glied jedenfalls in einem der beiden Factoren positiv ist. Die
Gleichung 4. ergiebt, wenn man rechts den Rest nach dem Modul
145 nimmt,
\Weq{}{4}{\delta^2 \equiv -1 \pmod{145},}
und diese Congruenz hat die vier Lösungen
\[\delta \equiv \pm 12,\ \pm 17 \pmod{145}.\]
Da $\delta$ nach 4. ausserdem gerade sein muss, so könnte $\delta$ folgende
Werthe haben:
\[\delta = \pm 12,\ \pm 128,\ \pm 162.\]
Weiter wird man vorläufig nicht gehen, da grosse Zahlwerthe für
$\delta$ von vornherein unwahrscheinlich sind. Diesen Werthen von $\delta$
entsprechend erhält man aus 4. für $\gamma$:
\[\gamma = -49,\ 7,\ 41.\]

Wenden wir noch den Modul 5 an, so folgt:
\[\gamma^2 \equiv 1,\ -1,\ 1 \pmod{5}\]
und aus 3.:
\[\beta \equiv \pm 1,\ \pm 2,\ \pm 1 \pmod{5}\]
und aus 1.:
\[\alpha^2 \equiv 1 \pm 2,\ 1 \mp 1,\ 1 \pm 2 \pmod{5}.\]

Daraus ergiebt sich, da nur 0, 1 und 4, nicht 2 und 3 nach
dem Modul 5 mit einem Quadrat congruent sein können, dass
in $\delta$ die Zeichen so genommen werden müssen:
\[\begin{aligned}
\delta &= -12,\ +128,\ -162\\
\alpha &\equiv \pm 2,\ 0,\ \pm 2 \pmod{5}.
\end{aligned}\]

Die Gleichung 2. zeigt noch, dass der mittlere Fall auszuschliessen ist, da die rechte Seite nicht durch 5 theilbar ist.
\NFolio{1}{407}Dass auch $\delta = -12$ ausgeschlossen werden muss, ergiebt sich
aus der Gleichung 2., die für $\delta = -12$, $\gamma = -49$ die Congruenz
\[\beta^2 \equiv 6 \pmod{7}\]
zur Folge hat, die aber nicht lösbar ist.

Es bleibt also nur noch übrig:
\[\delta = -162,\quad \gamma = 41.\]

Aus 3. folgt für $\beta$ die Congruenz:
\[17\,\beta \equiv 93 \pmod{145}\]
oder
\[\beta \equiv -1 \pmod{5},\quad 2\,\beta \equiv -1 \pmod{29},\]
also
\[\beta \equiv 14 \pmod{145}.\]

Nimmt man $\beta = 14$ an, so folgt $\alpha = -8$, und alle Gleichungen 1. bis 5. sind befriedigt. Es hat sich also damit die
Zerlegung ergeben, die nachträglich leicht zu verificiren ist.
\[\begin{aligned}
x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 = \\
(x^5 - 8\,x^4 + 14\,x^3 + 41\,x^2 - 162\,x + 145)\\
(x^5 + 8\,x^4 + 14\,x^3 - 41\,x^2 - 162\,x - 145).
\end{aligned}\]

\UnitStart{c-1-12}{1}{Abschnitt 12. Theorie der Einheitswurzeln.}{Band I, Abschnitt 12}
\NextFolio{1}{408}\ChapterHead{Zwölfter Abschnitt.}{Theorie der Einheitswurzeln.}
\WSec{1}{131}{Die Einheitswurzeln.}{Die Einheitswurzeln.}
Unter einer Einheitswurzel versteht man allgemein eine
reelle oder imaginäre Zahl von der Beschaffenheit, dass irgend
eine ihrer Potenzen mit einem ganzzahligen Exponenten gleich
1 ist. Diese Einheitswurzeln haben wir schon im \Go{\Here-s-1-33}{\S.\,33} kennen
gelernt und durch trigonometrische und Exponentialfunctionen
dargestellt. Wir haben ferner specielle Fälle, z.\,B. im \Go{\Here-s-1-35}{\S.\,35} die
dritten Einheitswurzeln, benutzt, die dort ohne trigonometrische
Functionen ausgedrückt wurden.

In allen tiefer gehenden Untersuchungen über algebraische
Gleichungen ist nun eine genauere Kenntniss der Einheitswurzeln
und ihrer Eigenschaften unerlässlich. Wir werden uns daher in
diesem Abschnitt mit dem elementaren Theil der algebraischen
Theorie der Einheitswurzeln eingehender beschäftigen, ohne von
ihrer Darstellung durch trigonometrische Functionen Gebrauch
zu machen. Wegen der geometrischen Anwendung auf die Construction
der regulären Vielecke, auf die wir schon im \Go{\Here-s-1-33}{\S.\,33}
hingewiesen haben, wird die Theorie der Einheitswurzeln auch
die \emph{Kreistheilungstheorie} genannt. Sie ist im Wesentlichen
eine Schöpfung von Gauss\footnote{Gauss, Disq. ar. Sectio VII.}.

\NFolio{1}{409}Wenn die $n^{\text{te}}$ Potenz einer Zahl $r$ gleich 1 ist, wenn also die Gleichung
\Weq{}{1}{r^n = 1}
für ein ganzes positives $n$ befriedigt ist, so heisst $r$ eine $n^{\text{te}}$
\emph{Einheitswurzel} oder eine \emph{Einheitswurzel vom Grade $n$}. Es sind also alle $n^{\text{ten}}$
Einheitswurzeln, und nur diese, Wurzeln der Gleichung $n^{\text{ten}}$ Grades
\Weq{}{2}{f(x) = x^n - 1 = 0.}

Es ist
\Weq{}{3}{f'(x) = n\,x^{n-1},}
und folglich hat $f(x)$ mit $f'(x)$ keinen Theiler gemein; also hat $f(x)$ keine
mehrfachen Wurzeln, und es giebt $n$ und nicht mehr von einander verschiedene
$n^{\text{te}}$ Einheitswurzeln.

Ist $r$ eine $n^{\text{te}}$ Einheitswurzel, so ist es auch jede ganze Potenz von $r$,
denn aus $r^n = 1$ folgt $r^{kn} = 1$, wenn $k$ eine beliebige positive oder negative
ganze Zahl ist (auch $k = 0$ nicht ausgeschlossen); also ist auch $r^k$ eine $n^{\text{te}}$
Einheitswurzel. Da es aber nur $n$ Einheitswurzeln vom Grade $n$ giebt, so sind die
Potenzen $r^k$ nicht alle von einander verschieden. Hierüber gilt nun Folgendes:

Wenn zwei Zahlen $k, k'$ sich um ein Vielfaches von $n$ unterscheiden, wenn also
\Weq{}{4}{k' \equiv k \pmod{n}}
ist, so ist auch
\Weq{e-1-131-5}{5}{r^k = r^{k'}.}
Denn ist $k' = k + h\,n$, so ist
\[r^{k'} = r^k r^{h n},\]
woraus, da $r^n = 1$ ist, die Gleichung \Go{\Here-e-1-131-5}{(5)} folgt.

Es sind also in der Reihe der Zahlen
\Weq{e-1-131-6}{6}{1, r, r^2, r^3 \ldots r^{n-1}}
gewiss alle von einander verschiedenen $r^k$ enthalten; aber es müssen nicht umgekehrt
die Grössen \Go{\Here-e-1-131-6}{(6)} alle von einander verschieden sein.

Nehmen wir an, es seien $k$ und $k' = k + \mu$ zwei Zahlen der Reihe
\[0, 1, 2 \ldots n-1\]
und
\[r^k = r^{k+\mu},\]
\NFolio{1}{410}so folgt, dass $r^\mu = 1$ sein muss. Es kann also in der Reihe \Go{\Here-e-1-131-6}{(6)} kein früher
dagewesenes Glied wiederkehren, ehe das erste Glied 1 zum zweiten Male vorkommt, und
wenn $\mu$ die \emph{kleinste positive} Zahl ist, für die $r^\mu = 1$ ist, so sind die Zahlen:
\Weq{}{7}{1, r, r^2 \ldots r^{\mu - 1}}
alle von einander verschieden.

\emph{Es muss dann $\mu$ ein Theiler von $n$ sein.} Denn durch Division lassen sich die ganzen
Zahlen $h, \mu'$ so bestimmen, dass
\[n = h\mu + \mu'; \quad 0 \leqq \mu' < \mu.\]

Dann ist aber auch, wie aus
\[r^n = r^{h\mu} r^{\mu'}\]
hervorgeht, $r^{\mu'} = 1$, d.\,h. da $\mu$ die kleinste positive Zahl sein soll, für die
$r^\mu = 1$ ist, $\mu' = 0$, oder $n$ durch $\mu$ theilbar.

\emph{Es ist also $r$ zugleich $\mu^{\text{te}}$ Einheitswurzel, aber nicht Einheitswurzel
von noch niedrigerem Grade.}

\emph{Man nennt die Zahl $r$ eine primitive $n^{\text{te}}$ Einheitswurzel, wenn
sie nicht zugleich Einheitswurzel eines niedrigeren Grades ist.}

Aus dieser Definition folgt, dass die Zahlen der Reihe \Go{\Here-e-1-131-6}{(6)}, wenn $r$ eine primitive
$n^{\text{te}}$ Einheitswurzel ist, alle von einander verschieden sind, und dass
sämmtliche $n^{\text{ten}}$ Einheitswurzeln darunter enthalten sind, dass sie aber nur
einen Theil der $n^{\text{ten}}$ Einheitswurzeln ausmachen, wenn $r$ eine imprimitive
$n^{\text{te}}$ Einheitswurzel ist.

Jede Einheitswurzel, deren Grad ein von $n$ verschiedener Theiler von $n$ ist, ist
zugleich imprimitive $n^{\text{te}}$ Einheitswurzel.

\emph{Ist $r$ zugleich $n^{\text{te}}$ und $m^{\text{te}}$ Einheitswurzel, so ist es auch
$\mu^{\text{te}}$ Einheitswurzel, wenn $\mu$ der grösste gemeinschaftliche Theiler von
$n$ und $m$ ist.}

Denn nach \Go{\Here-s-1-118}{\S.\,118} kann man die ganzen Zahlen $x, y$ so bestimmen, dass
\[m x + n y = \mu\]
wird, und folglich ist
\[r^\mu = r^{mx} r^{ny} = 1.\]

Dem entspricht der andere Satz:

\emph{Sind $r_1, r_2 \ldots$ Einheitswurzeln der Grade $n_1, n_2 \ldots$, so sind sie alle
zugleich Einheitswurzeln des Grades $m$, wenn $m$ irgend ein gemeinschaftliches
Vielfaches von $n_1, n_2 \ldots$ bedeutet.}

\NextFolio{1}{411}\WSec{1}{132}{Primitive Einheitswurzeln.}{Primitive Einheitswurzeln.}
Dass primitive Einheitswurzeln für jeden Grad $n$ existiren, haben wir im vorigen
Paragraphen noch nicht bewiesen. Wir müssen dies zunächst nachholen und werden dabei
auch die genaue Zahl der primitiven Einheitswurzeln feststellen.

Sei der Grad $n$ in zwei Factoren $a, b$ zerlegt, die zu einander relativ prim sind, also
\[n = ab,\]
und sei $\alpha$ eine $a^{\text{te}}$, $\beta$ eine $b^{\text{te}}$ Einheitswurzel. Dann
ist das Product
\Weq{e-1-132-1}{1}{r = \alpha\beta}
eine $n^{\text{te}}$ Einheitswurzel. Sind $\alpha', \beta'$ zwei andere $a^{\text{te}}$
und $b^{\text{te}}$ Einheitswurzeln, so ist $r' = \alpha'\beta'$ auch eine
$n^{\text{te}}$ Einheitswurzel, und es ist zu zeigen, dass $r'$ von $r$ verschieden ist,
wenn nicht gleichzeitig $\alpha = \alpha'$ und $\beta = \beta'$ ist.

Da nämlich $a, b$ relativ prim sind, so kann man nach \Go{\Here-s-1-118}{\S.\,118} die ganzen Zahlen $x, y$ so
bestimmen, dass
\Weq{e-1-132-2}{2}{ax + by = 1}
ist; und dann folgt aus \Go{\Here-e-1-132-1}{(1)}
\[\alpha = r^{by}, \quad \beta = r^{ax}.\]

Demnach ist $\alpha$ und $\beta$ durch $r$ vollständig bestimmt, und wenn $\alpha'\beta'$
auch gleich $r$ sein soll, so muss $\alpha = \alpha'$, $\beta = \beta'$ sein.

Lässt man also in \Go{\Here-e-1-132-1}{(1)} $\alpha$ alle $a^{\text{ten}}$, $\beta$ alle $b^{\text{ten}}$
Einheitswurzeln durchlaufen, so erhält $r$ genau $ab = n$ verschiedene Werthe, und es
folgt:

I. \emph{dass in der Form $\alpha\beta$ alle $n^{\text{ten}}$ Einheitswurzeln
darstellbar sind,}

\noindent und weiter:

II. \emph{dass $r$ dann und nur dann eine primitive $n^{\text{te}}$ Einheitswurzel
ist, wenn $\alpha$ eine primitive $a^{\text{te}}$ und $\beta$ eine primitive
$b^{\text{te}}$ Einheitswurzel ist.}

Denn erstens sei $\mu$ der kleinste positive Exponent, für den $r^\mu = 1$ ist; dann ist
auch $\alpha^\mu \beta^\mu = 1$, und daraus folgt nach \Go{\Here-e-1-132-2}{(2)}, wenn man beiderseits zur
Potenz $by$ und $ax$ erhebt,
\[\alpha^\mu = 1, \quad \beta^\mu = 1.\]

\NFolio{1}{412}Wenn nun $\mu < n$ ist, so kann es nicht zugleich durch $a$ und durch $b$ theilbar sein,
und also können auch $a$ und $b$ nicht beide die kleinsten positiven Exponenten der
Potenzen von $\alpha$ und $\beta$ sein, die gleich 1 werden, d.\,h. also, wenn $r$ nicht
primitive $n^{\text{te}}$ Einheitswurzel ist, so sind auch $\alpha$ und $\beta$ nicht
zugleich primitive $a^{\text{te}}$ und $b^{\text{te}}$ Einheitswurzeln, oder wenn
$\alpha$ und $\beta$ primitive $a^{\text{te}}$ und $b^{\text{te}}$ Einheitswurzeln
sind, so ist ihr Product $r$ primitive $n^{\text{te}}$ Einheitswurzel. Auf der anderen
Seite ist klar, dass, wenn $\alpha$ oder $\beta$ zugleich Einheitswurzel von niedrigerem
Grade als $a$ oder $b$ ist, auch $r$ Einheitswurzel von niedrigerem als dem
$n^{\text{ten}}$ Grade sein wird.

Zerfällt $n$ in mehrere Factoren $a, b, c \ldots$, von denen je zwei zu einander
relativ prim sind, und sind $\alpha, \beta, \gamma \ldots$ Einheitswurzeln der Grade
$a, b, c \ldots$, und setzt man
\Weq{e-1-132-3}{3}{r = \alpha\beta\gamma \ldots,}
so schliesst man durch mehrmalige Anwendung der vorigen Sätze, dass in \Go{\Here-e-1-132-3}{(3)} alle
$n^{\text{ten}}$ Einheitswurzeln, und jede nur einmal, enthalten sind, und ferner, dass
$r$ dann und nur dann \emph{primitive} $n^{\text{te}}$ Einheitswurzel ist, wenn
$\alpha, \beta, \gamma \ldots$ primitive Einheitswurzeln der Grade $a, b, c \ldots$ sind.

Bezeichnen wir jetzt die Anzahl der primitiven $n^{\text{ten}}$ Einheitswurzeln durch
$\varphi(n)$, so folgt aus dem hier Bewiesenen
\Weq{e-1-132-4}{4}{\varphi(n) = \varphi(a)\varphi(b)\varphi(c) \ldots,}
wenn
\[n = abc \ldots\]
und $a, b, c \ldots$ Zahlen sind, die, je zwei und zwei, zu einander relativ prim sind.

Nun kann man jede Zahl $n$ auf eine und nur auf eine Weise in ein Product von
Primzahlpotenzen zerlegen
\[n = p^\pi p_1^{\pi_1} p_2^{\pi_2} \ldots,\]
worin $p, p_1, p_2 \ldots$ verschiedene Primzahlen und $\pi, \pi_1, \pi_2 \ldots$
positive Exponenten sind, so dass aus der Formel \Go{\Here-e-1-132-4}{(4)} folgt:
\Weq{e-1-132-5}{5}{\varphi(n) = \varphi(p^\pi)\, \varphi(p_1^{\pi_1})\, \varphi(p_2^{\pi_2}) \ldots,}
und dass es also nur noch darauf ankommt, zu entscheiden, ob und wie viele primitive
Einheitswurzeln des Grades $p^\pi$ existiren.

Diese Frage ist aber sehr einfach zu entscheiden. Wenn nämlich $\varrho$ eine
Einheitswurzel vom Grade $p^\pi$ ist, so ist der niedrigste Grad, zu dem $\varrho$ als
Einheitswurzel gehört, ein Theiler von $p^\pi$, also eine Potenz von $p$, und wenn er
also nicht gleich
\NFolio{1}{413}$p^\pi$ ist, ein Theiler von $p^{\pi-1}$; d.\,h. jede nicht primitive Einheitswurzel vom Grade $p^\pi$ ist zugleich Einheitswurzel vom Grade $p^{\pi-1}$. Da es aber $p^\pi$ Einheitswurzeln vom Grade $p^\pi$ und nur $p^{\pi-1}$ Einheitswurzeln vom Grade $p^{\pi-1}$ giebt, so müssen
\[p^\pi - p^{\pi-1} = p^\pi \left(1 - \frac{1}{p}\right)\]
primitive Einheitswurzeln des Grades $p^\pi$ vorhanden sein. Daraus erhält man nach \Go{\Here-e-1-132-5}{(5)} die Anzahl aller primitiven $n^{\text{ten}}$ Einheitswurzeln
\Weq{e-1-132-6}{6}{\varphi(n) = n\,\prod\left(1 - \frac{1}{p}\right),}
worin das Productzeichen $\prod$ sich auf alle von einander verschiedenen in $n$ aufgehenden Primzahlen bezieht. Nur für den Fall $n = 1$ passt die Formel \Go{\Here-e-1-132-6}{(6)} nicht mehr; in diesem Falle ist $\varphi(1) = 1$ zu setzen. Die Zahl $\varphi(n)$ ist also niemals gleich Null. Da es hiernach für jeden Grad $n$ wenigstens eine primitive Einheitswurzel $r$ giebt, so lassen sich alle $n^{\text{ten}}$ Einheitswurzeln durch die Potenzen von $r$ darstellen:
\Weq{}{7}{1, r, r^2, r^3 \ldots r^{n-1}.}

Ist $r^k$ irgend eine Potenz von $r$, so wird dann und nur dann $r^{km} = 1$ sein, wenn $km$ durch $n$ theilbar ist. Ist also $n = n'n''$ und $n'$ der grösste gemeinsame Theiler von $k$ und $n$, so muss $m$ durch $n''$ theilbar sein und $n''$ ist der Exponent der niedrigsten Potenz von $r^k$, die gleich 1 wird, d.\,h. $r^k$ ist eine primitive $n''^{\text{te}}$ Einheitswurzel. Es folgt hieraus der Satz:

III. \emph{Ist $r$ primitive $n^{\text{te}}$ Einheitswurzel, so ist $r^k$ dann und nur dann primitive $n^{\text{te}}$ Einheitswurzel, wenn $k$ relativ prim zu $n$ ist}.

Nehmen wir $k$ aus der Reihe der Zahlen $1, 2, 3 \ldots n$, so ergiebt sich der Satz der Zahlentheorie, \emph{dass $\varphi(n)$ gleich der Anzahl der Zahlen ist, die nicht grösser als $n$ und relativ prim zu $n$ sind}. Dies ist die ursprüngliche Definition des in der Zahlentheorie allgemein gebrauchten Zeichens $\varphi(n)$.

Ist $k$ relativ prim zu $n$, so kann man eine ganze Zahl $x$ so bestimmen, dass $kx \equiv 1 \pmod{n}$ wird. Sind dann $r, r_1$ zwei $n^{\text{te}}$ Einheitswurzeln, so kann nur dann $r^k = r_1^k$ sein, wenn $r = r_1$ ist, wie sich durch Erheben zur Potenz $x$ ergiebt. Daraus folgt nach III.:

\NFolio{1}{414}IV. \emph{Ist $k$ relativ prim zu $n$ und durchläuft $r$ die Reihe der primitiven $n^{\text{ten}}$ Einheitswurzeln, so durchläuft $r^k$ dieselbe Zahlenreihe, wenn auch in anderer Ordnung}.

Endlich führen wir noch den Satz an: --

V. \emph{Ist $n$ eine Primzahl, so ist jede $n^{\text{te}}$ Einheitswurzel mit Ausnahme von 1 primitive $n^{\text{te}}$ Einheitswurzel.}

\WSec{1}{133}{Gleichungen für die primitiven Einheitswurzeln $n^{\text{ten}}$ Grades.}{Gleichungen für die primitiven Einheitswurzeln n ten Grades.}
Alle $n^{\text{ten}}$ Einheitswurzeln sind, wie wir gesehen haben, Wurzeln einer Gleichung $f_n(x) = 0$, wenn
\Weq{e-1-133-1}{1}{f_n(x) = x^n - 1}
ist; wenn wir die Function $f_n(x)$ von allen Factoren befreien, die sie mit anderen Functionen derselben Form $f_{n_1}(x)$ gemein hat, was durch rationale Operationen geschieht (\Go{\Here-s-1-6}{\S.\,6}), so erhalten wir eine Gleichung $X_n = 0$, der die primitiven $n^{\text{ten}}$ Einheitswurzeln und nur diese genügen und $X_n$ hat die Form
\Weq{}{2}{X_n = x^\nu + a_1 x^{\nu-1} + \cdots + a_\nu.}

Der Grad $\nu$ ist gleich $\varphi(n)$ und die Coëfficienten $a_1, a_2 \ldots a_\nu$ sind \emph{rationale Zahlen}.

Beim Aufsuchen der gemeinschaftlichen Factoren von $f_n$ und $f_{n_1}$ können wir uns für $n_1$ auf die Theiler von $n$ beschränken. Wie man die Function $X_n$ einfach bilden kann, werden wir gleich noch näher sehen. Wir beweisen aber zunächst einen allgemeinen Satz über diese Functionen.

Die $n^{\text{ten}}$ Einheitswurzeln umfassen alle primitiven $\mu^{\text{ten}}$ Einheitswurzeln, worin $\mu$ irgend ein Theiler von $n$ ist, $n$ selbst und 1 eingeschlossen, da als primitive erste Einheitswurzel eben die Einheit 1 selbst zu betrachten ist. Lassen wir also $\mu$ alle Divisoren von $n$ durchlaufen und beachten, dass zwei verschiedene $X_\mu$ niemals einen gemeinschaftlichen Theiler haben, und dass sowohl $f_n(x)$ als $X_\mu$ keine mehrfachen Factoren enthalten, so folgt
\Weq{e-1-133-3}{3}{f_n(x) = \prod X_\mu,}
\NFolio{1}{415}worin sich das Productzeichen $\prod$ auf alle Theiler $\mu$ von $n$
bezieht.

Daraus erhalten wir nebenbei einen Beweis des zahlentheoretischen
Satzes
\Weq{}{4}{n = \sum\limits^{\mu}\varphi(\mu),}
wenn wir den Grad der Functionen auf der rechten und der
linken Seite von \Go{\Here-e-1-133-3}{(3)} einander gleich setzen.

Andererseits schliessen wir nach dem Gauss'schen Theorem
(\Go{\Here-s-1-2}{\S.\,2}), dass die Coëfficienten der sämmtlichen $X_\mu$ \emph{ganze Zahlen}
sind. Denn kämen darunter auch gebrochene Zahlen vor, so
könnte das Product nicht lauter ganzzahlige Coëfficienten enthalten, wie es doch nach \Go{\Here-e-1-133-3}{(3)} und \Go{\Here-e-1-133-1}{(1)} sein muss.

Alle Functionen $f_n(x)$ haben den Theiler $x-1$, und wenn
wir die Theilung ausführen, so ergiebt sich
\Weq{}{5}{\frac{x^n-1}{x-1} = x^{n-1} + x^{n-2} + \cdots + x + 1.}

Hieraus schliessen wir, dass, wenn $r$ irgend eine primitive
oder nicht primitive $n^{\text{te}}$ Einheitswurzel ist, mit alleiniger Ausnahme von $r=1$, immer
\Weq{e-1-133-6}{6}{1 + r + r^2 + \cdots + r^{n-1} = 0,}
während für $r=1$ die Summe auf der linken Seite von \Go{\Here-e-1-133-6}{(6)}
offenbar den Werth $n$ hat.

Wenn $n$ eine Primzahl ist, so giebt es ausser 1 keine imprimitiven $n^{\text{ten}}$ Einheitswurzeln, und daher ist, wenn $n$ eine Primzahl ist, was wir dadurch andeuten wollen, dass wir $p$ dafür
setzen,
\Weq{}{7}{X_p = x^{p-1} + x^{p-2} + \cdots + x + 1.}

Ebenso einfach lässt sich $X_n$ bilden, wenn $n$ eine \emph{Primzahlpotenz} ist, also
\[n = p^{\pi},\]
oder, wenn wir zur Abkürzung $p^{\pi-1} = p'$ setzen:
\[n = p'p.\]

Die $n^{\text{ten}}$ Einheitswurzeln bestehen in diesem Falle aus den
primitiven $n^{\text{ten}}$ Einheitswurzeln und aus den $p'^{\text{ten}}$ Einheitswurzeln
und es ist also:
\Weq{e-1-133-8}{8}{X_n = \frac{x^{pp'}-1}{x^{p'}-1} = x^{p'(p-1)} + x^{p'(p-2)} + \cdots + x^{p'} + 1}

\NFolio{1}{416}Ist $p' > 1$, also $\pi > 1$, so fehlt in dieser Gleichung das
Glied mit der $(\nu-1)^{\text{ten}}$ Potenz der Unbekannten, dessen Coëfficient der negativen Summe der Wurzeln gleich ist. Wir haben
also den Satz:

\emph{Die Summe aller primitiven $n^{\text{ten}}$ Einheitswurzeln
ist, wenn $n$ eine höhere Potenz einer Primzahl ist,
immer gleich Null.}

Zur allgemeinen Bildung von $X_n$ wollen wir ein recurrentes
Verfahren anwenden; wir nehmen $X_n$ als schon gebildet an,
bezeichnen mit $p$ eine in $n$ nicht aufgehende Primzahl, mit $p'$
wie oben die $(\pi-1)^{\text{te}}$ Potenz von $p$, und bilden nun $X_{np'p}$,
worin natürlich $p'$ auch gleich 1 sein kann.

Bezeichnen wir mit $r$ die \emph{primitiven} $n^{\text{ten}}$ Einheitswurzeln,
mit $\alpha$ jede Einheitswurzel des Grades $pp'$, und mit $\alpha'$ jede Einheitswurzel des Grades $p'$, so erhält man die sämmtlichen primitiven Einheitswurzeln des Grades $npp'$, wenn man von den
sämmtlichen $r\alpha$ die $r\alpha'$ wegnimmt (\Go{\Here-s-1-132}{\S.\,132}, II). Die $r\alpha$ sind aber
die Wurzeln der Gleichung:
\[X_n(x^{pp'}) = 0,\]
weil die Grössen
\[(r\alpha)^{pp'} = r^{pp'},\]
von der Reihenfolge abgesehen, mit den $r$ selbst übereinstimmen
(\Go{\Here-s-1-132}{\S.\,132}, IV). Ebenso sind die $r\alpha'$ die Wurzeln der Gleichung
\[X_n(x^{p'}) = 0;\]
und daraus ergiebt sich
\Weq{e-1-133-9}{9}{X_{npp'}(x) = \frac{X_n(x^{pp'})}{X_n(x^{p'})}.}

Hiervon macht auch der Werth $n=1$ keine Ausnahme,
wenn wir unter $X_1$ die Function $x-1$ verstehen. Danach
können wir $X_n$ in allen Fällen verhältnissmässig einfach bilden.
Wir betrachten einige besondere Fälle.

Nehmen wir an, es enthalte $n$ nur zwei von einander verschiedene Primzahlen $p$, $q$ und sei also
\[n = pp'qq',\]
dann ergiebt die Formel \Go{\Here-e-1-133-8}{(8)} und \Go{\Here-e-1-133-9}{(9)}:
\[X_n = \frac{(x^n-1)\left(x^{\frac{n}{pq}}-1\right)}{\left(x^{\frac{n}{p}}-1\right)\left(x^{\frac{n}{q}}-1\right)},\]
\NFolio{1}{417}eine Formel, die sich leicht durch vollständige Induction folgendermaassen
verallgemeinern lässt.

Bezeichnet man mit $\mu_1$ alle Zahlen, die aus $n$ entstehen, wenn man $n$
durch eine gerade Zahl verschiedener Primtheiler von $n$ dividirt ($n$ selbst
eingeschlossen), mit $\mu_2$ die Zahlen, die aus $n$ entstehen, wenn man $n$
durch eine ungerade Zahl solcher Primtheiler dividirt, so ist
\Weq{}{10}{X_n = \dfrac{\prod\limits_{\mu_1}(x^{\mu_1} - 1)}{\prod\limits_{\mu_2}(x^{\mu_2} - 1)}.}

Der Beweis ergiebt sich aus \Go{\Here-e-1-133-9}{(9)} für $npp'$, wenn man annimmt, die Richtigkeit
sei für $n$ schon bewiesen.

Bedeutet $r$ jede der primitiven $n^{\text{ten}}$ Einheitswurzeln, so sind
bei \emph{ungeradem} $n$ die $-r$ die primitiven $2n^{\text{ten}}$ Einheitswurzeln
(\Go{\Here-s-1-132}{\S.\,132}, I, II). Demnach ist bei ungeradem $n$
\Weq{}{11}{X_{2n}(x) = X_n(-x).}

Ist $n$ eine Potenz von $2$, so ist nach \Go{\Here-e-1-133-8}{(8)}:
\Weq{}{12}{X_n = \dfrac{x^n - 1}{x^{\frac{n}{2}} - 1} = x^{\frac{n}{2}} + 1.}

Setzen wir in der Formel \Go{\Here-e-1-133-8}{(8)} $x = 1$, so erhält $X_n$ den Werth $p$, wenn $n$
eine Potenz von $p$ ist. Dagegen ergiebt die Formel \Go{\Here-e-1-133-9}{(9)}, wenn $n > 1$ ist, für
$X_{npp'}$ den Werth $1$ (für $n = 1$ würde auf der rechten Seite Zähler und
Nenner $= 0$).

Wir erhalten also den Satz:

V. \emph{Die Function $X_n$ erhält für $x = 1$ den Werth $p$, wenn $n$
eine Potenz der Primzahl $p$ ist, und den Werth $1$, wenn $n$ mehr als eine
Primzahl als Theiler hat}.

\WSec{1}{134}{Irreducibilität.}{Irreducibilität.}
Die Functionen $X_n$, die im vorhergehenden Paragraphen definirt sind, haben
die für ihr tieferes Studium und alle Anwendungen sehr wichtige Eigenschaft
der \emph{Irreducibilität}, d.\,h.

\emph{Es ist nicht möglich, eine Function $X_n$ von $x$ in Factoren niedrigeren
Grades zu zerlegen, die selbst}
\NFolio{1}{418}\emph{ganze rationale Functionen von $x$ mit rationalen Zahlencoëfficienten sind.}

Dieser wichtige Satz ist für den Fall, dass $n$ eine Primzahl ist, von
Gauss aufgestellt und zuerst bewiesen. Später sind noch viele
andere Beweise gegeben worden, die zum Theil allgemeiner und einfacher sind.
Wir folgen hier einem Beweis von Kronecker.

In der Function $X_n$ hat, wie wir vorhin gesehen haben, die höchste Potenz
von $x$ den Coëfficienten $1$, während die übrigen Coëfficienten ganze
Zahlen sind. Nehmen wir nun an, es könne $X_n$ in zwei Factoren mit
rationalen Coëfficienten
\Weq{}{1}{X_n = \varphi(x)\,\psi(x)}
zerlegt werden, so muss das Product der Coëfficienten der höchsten Potenzen
von $x$ in $\varphi$ und $\psi$ gleich $1$ sein, und wir können also
annehmen, dass diese höchsten Coëfficienten in $\varphi$ und $\psi$ selbst
den Werth $1$ haben (da wir anderenfalls durch das Product der beiden
Coëfficienten dividiren würden). Dann folgt aber aus dem
Gauss'schen Satz (\Go{\Here-s-1-2}{\S.\,2}), dass die übrigen Coëfficienten von
$\varphi(x)$ und $\psi(x)$ \emph{ganze Zahlen} sein müssen, dass also $\varphi(x)$
und $\psi(x)$, wenn für $x$ eine ganze Zahl gesetzt wird, selbst in ganze
Zahlen übergehen müssen.

Setzen wir also $x = 1$, so folgt:
\[\varphi(1)\,\psi(1) = X_n(1),\]
also nach Satz V. gleich $1$ oder gleich einer Primzahl $p$. Demnach muss von
den beiden Factoren $\varphi(1)$, $\psi(1)$ gewiss einer den Werth $\pm 1$
haben, während der andere gleich $\pm 1$ oder $\pm p$ ist. Wir nehmen also
an, es sei
\Weq{e-1-134-2}{2}{\varphi(1) = \pm 1.}

Die Wurzeln $r$ der Gleichung $X_n = 0$ vertheilen sich nun auf die beiden
Gleichungen $\varphi = 0$, $\psi = 0$, und da keiner der beiden Factoren
$\varphi$, $\psi$ von $x$ unabhängig ist, so muss es unter den primitiven
$n^{\text{ten}}$ Einheitswurzeln $r$ gewiss eine geben, die wir mit $\varrho$
bezeichnen wollen, für die
\[\varphi(\varrho) = 0\]
ist.

Wenn nun $r$ irgend eine primitive $n^{\text{te}}$ Einheitswurzel
bedeutet, so sind unter den Potenzen
\[r,\ r^2,\ r^3\ \dots\ r^{n-1}\]
alle $n^{\text{ten}}$ Einheitswurzeln mit Ausnahme von $1$, also auch
$\varrho$ enthalten, und es folgt also, dass das Product
\Weq{e-1-134-3}{3}{\Folio{1}{419}\Phi(x) = \varphi(x)\,\varphi(x^2)\,\varphi(x^3)\dots\varphi(x^{n-1})}
für $x = r$ verschwindet. Da aber $r$ jede Wurzel von $X_n$ sein kann, und
diese Wurzeln alle von einander verschieden sind, so muss $\Phi(x)$ durch
$X_n$ theilbar sein, also
\Weq{}{4}{\Phi(x) = X_n\,\Psi(x).}

Die Function $\Phi(x)$ hat, wie aus ihrer Bildungsweise hervorgeht, den
Coëfficienten $1$ der höchsten Potenz von $x$ und sonst ganzzahlige
Coëfficienten; ebenso $X_n$. Es muss also auch $\Psi(x)$ den
Coëfficienten $1$ der höchsten Potenz von $x$ und sonst ganzzahlige
Coëfficienten haben. Es folgt aber aus \Go{\Here-e-1-134-2}{(2)} und \Go{\Here-e-1-134-3}{(3)}, dass $\Phi(x)$ für
$x = 1$ den Werth $\pm 1$ erhält, also
\Weq{e-1-134-5}{5}{\pm 1 = X_n(1)\,\Psi(1),}
worin $\Psi(1)$ eine ganze Zahl sein muss.

Wenn nun $n$ eine Primzahlpotenz $p^{\pi}$ ist, so ist $X_n(1) = p$, und dies
widerspricht der Gleichung \Go{\Here-e-1-134-5}{(5)}. Also ist die Irreducibilität von $X_n$ für
den Fall bewiesen, dass $n$ eine Primzahl oder eine Potenz einer Primzahl
ist.

Der allgemeine Beweis verlangt also noch Folgendes: \emph{Sind $a$ und
$b$ zwei ganze Zahlen ohne gemeinsamen Theiler, wird ferner vorausgesetzt,
dass $X_a$ und $X_b$ irreducibel sind, so folgt, dass auch $X_{ab}$
irreducibel ist.}

Um dies zu beweisen, setzen wir $n = ab$ und nehmen an, es sei $\varphi(x)$
ein rationaler Factor von $X_n$. Die Wurzeln von $\varphi(x) = 0$ sind dann
unter den primitiven $n^{\text{ten}}$ Einheitswurzeln enthalten, und sind
also von der Form
\Weq{e-1-134-6}{6}{\varrho = \alpha\beta,}
worin $\alpha$ und $\beta$ gewisse primitive $a^{\text{te}}$ und
$b^{\text{te}}$ Einheitswurzeln bedeuten (\Go{\Here-s-1-132}{\S.\,132}).

Nun lässt sich (durch einen speciellen Fall der Tschirnhausen-Transformation)
aus $\varphi(x)$ eine Function $\Phi(x)$ mit rationalen Coëfficienten
ableiten, deren Wurzeln die $a^{\text{ten}}$ Potenzen der Wurzeln von
$\varphi(x)$ sind. Es sind also die Wurzeln von $\Phi(x)$
\[\varrho^a = \beta^a,\]
d.\,h., da $a$ relativ prim zu $b$ ist, lauter primitive $b^{\text{te}}$
Einheitswurzeln, und wenn also überhaupt ein $\varrho$ vorhanden ist, so muss
$\Phi(x)$ mit $X_b$ einen nicht constanten Factor gemein haben. Nun haben
wir aber als schon bewiesen vorausgesetzt, dass $X_b$ keinen rationalen
Factor ausser sich selbst habe; also muss $\Phi(x)$ durch
\NFolio{1}{420}$X_b$ theilbar sein, und die $\beta^a$ und folglich auch die $\beta$ selbst,
die in \Go{\Here-e-1-134-6}{(6)} vorkommen, \emph{umfassen zusammen alle primitiven $b^{\text{ten}}$
Einheitswurzeln.} Ebenso wird nun bewiesen, dass $\alpha$ in \Go{\Here-e-1-134-6}{(6)} alle
primitiven $a^{\text{ten}}$ Einheitswurzeln durchläuft, und dass also
$\varrho$ alle primitiven $n^{\text{ten}}$ Einheitswurzeln durchläuft.

Die Wurzeln von $\varphi(x)$ stimmen also völlig überein mit den sämmtlichen
Wurzeln von $X_n$, und folglich muss, wenn wir zur Bestimmung eines
Zahlenfactors etwa noch festsetzen, dass die höchste Potenz von $x$ in
$\varphi(x)$ den Coëfficienten $1$ haben soll, $\varphi(x)$ \emph{mit $X_n$
identisch sein}.

\emph{Es ist also unter den gemachten Voraussetzungen $X_n$ nicht in Factoren
niedrigeren Grades mit rationalen Coëfficienten zerlegbar.}

Mit denselben Hülfsmitteln können wir den folgenden Satz von
Kronecker beweisen, der die Irreducibilität der Functionen $X_n$
in einem weiteren Sinne ausspricht\footnote{Mém. sur les facteurs
irréductibles de l'expression $(x^n - 1)$. Liouville's Journal, Vol.~XIV.}.

\emph{Die Function $X_n$ kann nicht in Factoren zerlegt werden, die in
Bezug auf $x$ ganz und rational sind, und in den Coëfficienten nur
rationale Zahlen und Einheitswurzeln enthalten, deren Grad relativ prim zu
$n$ ist}.

Angenommen, es sei $a$ relativ prim zu $n$, und $r$ eine primitive
$n^{\text{te}}$, $\alpha$ eine primitive $a^{\text{te}}$ Einheitswurzel,
und es sei $\varphi(x,\alpha)$ ein Theiler von $X_n$, also wenigstens für
ein $r$
\Weq{e-1-134-7}{7}{\varphi(r,\alpha) = 0.}

Es sei nun $\varrho$ eine primitive $na^{\text{te}}$ Einheitswurzel, also
eine Wurzel von $X_{na} = 0$; dann ist sowohl $r$ als $\alpha$ eine Potenz
von $\varrho$ (\Go{\Here-s-1-131}{\S.\,131}), etwa
\[r = \varrho^{\xi},\quad \alpha = \varrho^{\eta},\]
worin $\xi$ relativ prim zu $n$, aber theilbar durch $a$, $\eta$ relativ
prim zu $a$, aber theilbar durch $n$ ist. Es ist also
\Weq{}{8}{\varphi(\varrho^{\xi}, \varrho^{\eta}) = 0.}

Nun ist, wie wir soeben bewiesen haben, $X_{na}$ irreducibel, und folglich
muss die Function $\varphi(x^{\xi}, x^{\eta})$, die mit $X_{na}$ einen
Theiler gemein hat, durch diese Function theilbar sein, d.\,h. es ist für
jedes ganzzahlige $h$, was zu $na$ relativ prim ist:
\Weq{e-1-134-9}{9}{\varphi(\varrho^{h\xi}, \varrho^{h\eta}) = 0.}

\NFolio{1}{421}Ist nun $s$ eine beliebige zu $n$ theilerfremde Zahl, so können wir $h$ so bestimmen, dass
\[h \equiv s \pmod{n}, \quad h \equiv 1 \pmod{a}\]
wird, und demnach folgt aus \Go{\Here-e-1-134-9}{(9)}
\[\varphi(r^s, \alpha) = 0,\]
d.\,h. die Gleichung \Go{\Here-e-1-134-7}{(7)} ist für \emph{alle} Wurzeln von $X_n$ befriedigt. Es ist also $\varphi(x,\alpha)$ durch $X_n$ theilbar und muss also, da andererseits $X_n$ durch $\varphi(x,\alpha)$ theilbar vorausgesetzt war, bis auf einen numerischen Factor mit $X_n$ identisch sein.

\WSec{1}{135}{Die Discriminante der Kreistheilungsgleichung.}{Die Discriminante der Kreistheilungsgleichung.}
Die Einheitswurzeln vom Grade $n$ lassen sich in transcendenter Form darstellen durch
\Weq{e-1-135-1}{1}{r = e^{\frac{2\pi i k}{n}} = \cos\frac{2\pi k}{n} + i \sin\frac{2\pi k}{n}.}

Diese Einheitswurzel ist primitiv oder nicht primitiv, je nachdem $k$ theilerfremd zu $n$ ist oder nicht. Die einfachste unter den primitiven erhält man für $k = 1$, nämlich
\Weq{}{2}{r_0 = e^{\frac{2\pi i}{n}} = \cos\frac{2\pi}{n} + i \sin\frac{2\pi}{n} = a + bi.}

Der Winkel $2\pi : n$ ist der $n^{\text{te}}$ Theil der ganzen Kreisperipherie. Die verschiedenen Theilpunkte, die man erhält, wenn man diesen Winkel von einem beliebigen Anfangspunkte an auf der Peripherie aufträgt, bestimmen das dem Kreise eingeschriebene reguläre $n$-Eck.

\FigLine{\Fig{28}}

Die Theilpunkte lassen sich construiren, wenn man $r$ und damit $a$ und $b$ (oder auch nur eine dieser beiden Grössen) kennt. Insbesondere ergiebt sich für die Seite $s$ des regulären $n$-Eckes, wenn der Radius $c$ des umgeschriebenen Kreises gleich 1 angenommen wird,
\[s = 2 \sin\frac{\pi}{n} = \sqrt{2\left(1 - \cos\frac{2\pi}{n}\right)}.\]

Die übrigen Grössen $r$ stehen in derselben Beziehung zu den anderen Theilpunkten. Wegen dieser geometrischen Bedeutung
\NFolio{1}{422}nennen wir die Gleichung $X_n = 0$, deren Wurzeln die Grössen \Go{\Here-e-1-135-1}{(1)} sind, die \Example{88}\emph{Kreistheilungsgleichung}.

Wir bestimmen jetzt die Discriminante der Kreistheilungsgleichung $X_n = 0$, beschränken uns aber auf den Fall, dass $n$ eine \emph{ungerade Primzahl} ist.

Es ist dann
\Weq{}{3}{X_n = x^{n-1} + x^{n-2} + \cdots + x + 1,}
und da nur die eine imprimitive $n^{\text{te}}$ Einheitswurzel 1 existirt, so ist
\Weq{}{4}{f_n(x) = x^n - 1 = (x-1) X_n,}
also
\Weq{e-1-135-5}{5}{f_n'(x) = n x^{n-1} = X_n + (x-1) X_n'.}

Ist nun $D$ die Discriminante von $X_n$, so ist nach \Go{\Here-s-1-46}{\S.\,46}
\Weq{e-1-135-6}{6}{D = (-1)^{\frac{n-1}{2}} \prod X_n'(r),}
worin sich das Productzeichen $\prod$ auf alle Wurzeln $r$ der Gleichung $X_n = 0$ erstreckt, und worin, da $n$ ungerade ist,
\[(-1)^{\frac{n(n-1)}{2}} = (-1)^{\frac{n-1}{2}}
\Sic{1x93}\]
gesetzt werden konnte.

Es ist aber nach \Go{\Here-e-1-135-5}{(5)}
\Weq{e-1-135-7}{7}{n r^{n-1} = (r-1) X_n'(r),}
und da das Product aller $r$ gleich 1 ist (weil es gleich dem von $x$ unabhängigen Gliede in $X_n$ ist), und da
\[\prod(x-r) = \prod(r-x) = X_n,\]
also
\[\prod(r-1) = X_n(1) = n, \qquad (\text{\S.\,133})\]
so folgt aus \Go{\Here-e-1-135-6}{(6)} und \Go{\Here-e-1-135-7}{(7)}
\Weq{e-1-135-8}{8}{D = (-1)^{\frac{n-1}{2}} n^{n-2}.}

Die Wurzeln von $X_n$ sind, wenn $r$ eine von ihnen ist, alle in der Form enthalten
\[r, r^2, r^3 \ldots r^{n-1},\]
und wenn wir also das Differenzenproduct
\Weq{e-1-135-9}{9}{\begin{aligned}
P = (r - r^2)(r - r^3) \cdots (r - r^{n-1})& \\
(r^2 - r^3) \cdots (r^2 - r^{n-1})& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
(r^{n-2} - r^{n-1})&
\end{aligned}}
\NFolio{1}{423}einführen, so ist (\Go{\Here-s-1-46}{\S.\,46})
\[D = P^2.\]

Es ist also auch nach \Go{\Here-e-1-135-8}{(8)}
\Weq{e-1-135-10}{10}{P = n^{\frac{n-3}{2}} \sqrt{(-1)^{\frac{n-1}{2}} n},}
wodurch $P$, abgesehen vom Vorzeichen, bestimmt ist. Es ist $P$ reell, wenn $n \equiv 1$, und imaginär, wenn $n \equiv -1 \pmod{4}$ ist, also reell für $n = 5, 13, 17, 29, 37 \ldots$, imaginär für $n = 3, 7, 11, 19, 23, 31 \ldots$ Das Vorzeichen, das wir in \Go{\Here-e-1-135-10}{(10)} der Wurzel zu geben haben, hängt davon ab, welches $r$ wir in dem Ausdruck \Go{\Here-e-1-135-9}{(9)} gewählt haben.

Wählen wir ein bestimmtes $r$, z.\,B. $r = r_0$, so können wir das Vorzeichen in \Go{\Here-e-1-135-10}{(10)} noch bestimmen. Um dies auszuführen, theilen wir die binomischen Factoren von $P$,
\[r^\nu - r^\mu, \quad \nu < \mu,\]
deren Anzahl $\frac{n(n-1)}{2}$\Sic{1x94} beträgt, in zwei Classen. Die Differenzen der einen Classe bilden das Product
\Weq{e-1-135-11}{11}{Q = (r - r^{n-1})(r^2 - r^{n-2}) \cdots \left(r^{\frac{n-1}{2}} - r^{\frac{n+1}{2}}\right),}
das also alle die Factoren enthält, in denen $\mu + \nu = n$ ist.

Die übrigen Factoren lassen sich in Paaren von folgender Form zusammenfassen
\Weq{}{12}{R = (r^\nu - r^\mu)(r^{n-\mu} - r^{n-\nu}).}

Die Anzahl der Factoren in $Q$ ist $\frac{n-1}{2}$, und also ist die Anzahl der Paare $R$
\[\frac{1}{2}\left(\frac{n(n-1)}{2} - \frac{n-1}{2}\right) = \left(\frac{n-1}{2}\right)^2.
\Sic{1x95}\]

Nun ist, wenn
\[r = e^{\frac{2\pi i k}{n}}\]
ist,
\[R = -2 + r^{\mu-\nu} + r^{\nu-\mu} = -2\left(1 - \cos\frac{2\pi(\mu-\nu)}{n}\,k\right),\]
d.\,h. $R$ ist immer negativ. Folglich hat das Product aller $R$ das Vorzeichen
\[(-1)^{\frac{n-1}{2}}.
\Sic{1x96}\]

Es ist ferner
\Weq{e-1-135-13}{13}{Q = (2i)^{\frac{n-1}{2}} \sin\frac{2\pi k}{n} \sin\frac{4\pi k}{n} \cdots \sin\frac{(n-1)\pi k}{n},}
\NFolio{1}{424}und das Vorzeichen hiervon ist von $k$ abhängig. Nehmen wir aber $k = 1$, also $r = r_0$, so sind alle die Winkel
\[\frac{2\pi}{n}, \frac{4\pi}{n} \ldots \frac{(n-1)\pi}{n}\]
zwischen Null und $\pi$ gelegen und die Sinus alle positiv. Wir schliessen hieraus, dass in diesem Falle
\Weq{}{14}{P = (-i)^{\frac{n-1}{2}} n^{\frac{n-2}{2}} \sqrt{n}\Sic{1x97}}
ist, und $\sqrt{n}$ positiv zu nehmen ist.

Das Vorzeichen des Productes der $R$ hängt von der Wahl von $r$ nicht ab, sondern nur von der Beschaffenheit von $n$. Es ist daher von Interesse, das Product $Q$, dessen Vorzeichen von der Wahl von $r$ abhängt, für sich zu bestimmen. Wir erhalten es auf folgende Weise:

Multipliciren wir den Ausdruck \Go{\Here-e-1-135-11}{(11)} mit
\[r \cdot r^2 \cdot r^3 \cdots r^{\frac{n-1}{2}} = r^{\frac{n^2-1}{8}}\]
und sodann mit
\[r^{-1} \cdot r^{-2} \cdot r^{-3} \cdots r^{-\frac{n-1}{2}} = r^{-\frac{n^2-1}{8}},\]
so erhalten wir
\[r^{\frac{n^2-1}{8}} Q = (r^2 - 1)(r^4 - 1) \cdots (r^{n-1} - 1)\]
\[\Tight r^{-\frac{n^2-1}{8}} Q = (1 - r^{n-2})(1 - r^{n-4}) \cdots (1 - r).\]

Da nun die Exponenten $2, 4 \ldots n-1, n-2, n-4 \ldots 1$ zusammen alle Zahlen $1, 2 \ldots n-1$ umfassen, so ergiebt sich durch Multiplication dieser beiden Ausdrücke:
\[Q^2 = (-1)^{\frac{n-1}{2}} \prod(r-1) = (-1)^{\frac{n-1}{2}} n,\]
also
\Weq{e-1-135-15}{15}{Q = \pm i^{\frac{n-1}{2}} \sqrt{n}.}

Die Vergleichung mit \Go{\Here-e-1-135-13}{(13)} ergiebt
\Weq{e-1-135-16}{16}{2^{\frac{n-1}{2}} \sin\frac{2\pi k}{n} \sin\frac{4\pi k}{n} \cdots \sin\frac{(n-1)\pi k}{n} = \pm \sqrt{n}.}

Das Vorzeichen in dieser Formel hängt, wie in \Go{\Here-e-1-135-15}{(15)}, noch von $k$ ab; es ist aber das positive, wenn $k = 1$ ist. Im Uebrigen wollen wir über dies Vorzeichen, das weiterhin noch genauer untersucht werden wird, noch einen wichtigen Satz ableiten.

\NFolio{1}{425}Nach der Definition \Go{\Here-e-1-135-11}{(11)} ist $Q$ eine ganze rationale Function
von $r$, die, wenn man sie nach Potenzen von $r$ ordnet, ganze
rationale Zahlencoëfficienten erhält. Setzen wir also
\[r = r_0^k,\]
so wird
\[Q = F(r_0^k),\]
worin $F$ das Zeichen für eine rationale Function ist, deren
Coëfficienten von $k$ nicht abhängig sind. Setzen wir nun für
$k$ der Reihe nach die Werthe
\[k = 1,\ 2 \ldots n-1,\]
so stellt $r_0^k$ alle Wurzeln der Kreistheilungsgleichung $X_n = 0$
dar, und die Summe
\[\sum\limits^{k} Q = F(r_0) + F(r_0^2) + \cdots + F(r_0^{n-1})\]
ist eine \emph{symmetrische Function} der Wurzeln dieser Gleichung; sie
lässt sich also rational durch die Coëfficienten der Gleichung,
d.\,h. durch rationale Zahlen ausdrücken und ist mithin selbst eine
\emph{rationale Zahl}. Andererseits ist aber nach der Formel \Go{\Here-e-1-135-15}{(15)}
\[\sum\limits^{k} Q = h\, i^{\frac{n-1}{2}} \sqrt{n},\]
wenn $h$ eine ganze Zahl bedeutet, nämlich die Anzahl der Fälle,
in denen in \Go{\Here-e-1-135-15}{(15)} das positive Zeichen zu nehmen ist, vermindert um
die Anzahl der Fälle, in denen das negative Zeichen gilt. Beides
ist aber nur dann mit einander verträglich, wenn $h = 0$ ist; und
damit ist der folgende Satz bewiesen:

1. \emph{Durchläuft $k$ die Reihe der Zahlen 1, 2, 3, \dots\ $n-1$,
so gilt in der Formel \Go{\Here-e-1-135-16}{(16)} ebenso oft das positive wie das negative
Zeichen.}

Es braucht kaum besonders erwähnt zu werden, dass man für $k$
auch ein anderes volles Restsystem von $n$, mit Ausschluss der durch
$n$ theilbaren Zahl, nehmen kann.

\WSec{1}{136}{Primitive Congruenzwurzeln.}{Primitive Congruenzwurzeln.}
Parallel mit der Theorie der Einheitswurzeln geht eine Theorie der
sogenannten binomischen Congruenzen, ohne die in der Theorie der
Kreistheilungsgleichungen weitere Schritte nicht
\NFolio{1}{426}gemacht werden können, deren Grundzüge passend hier eingeschoben
werden, wo sich die Analogie mit der Theorie der Einheitswurzeln
deutlich zeigt.

Es sei also jetzt $n$ eine \emph{Primzahl} und
\Weq{}{1}{f(x) = a_0 x^m + a_1 x^{m-1} + \cdots + a_{m-1} x + a_m}
eine ganze Function von $x$, deren Coëfficienten $a$ ganze Zahlen
sind, und $a_0$ nicht durch $n$ theilbar. Setzen wir für $x$ eine
solche ganze Zahl $\alpha$, dass $f(\alpha)$ durch $n$ theilbar
wird, so sagen wir (nach Analogie der Gleichungen), $\alpha$ sei
eine Wurzel der Congruenz $m^{\text{ten}}$ Grades:
\Weq{e-1-136-2}{2}{f(x) \equiv 0 \pmod{n}.}

Wird $\alpha$ um ein Vielfaches von $n$ vermehrt, so bleibt es
Wurzel der Congruenz \Go{\Here-e-1-136-2}{(2)}. Solche nach dem Modul $n$ congruente
Wurzeln gelten nicht als verschieden. Unter dieser Voraussetzung
können wir den Satz aussprechen:

1. \emph{Eine Congruenz $m^{\text{ten}}$ Grades für einen
Primzahlmodul kann nicht mehr als $m$ verschiedene Wurzeln haben}.

Der Satz ist richtig für $m = 1$, denn die Congruenz $a_0 x + a
\equiv 0 \pmod{n}$ hat nur eine Wurzel, nämlich, wenn
$a_0'$ so bestimmt wird, dass $a_0 a_0' \equiv 1 \pmod{m}$\Sic{1x98}
ist, $\alpha \equiv -a a_0' \pmod{n}$. Wir nehmen unseren
Satz also jetzt als bewiesen an für den Grad $m-1$ und leiten
seine Richtigkeit für den Grad $m$ daraus her. Nach \Go{\Here-s-1-4}{\S.\,4} können
wir, wenn zunächst $\alpha$ beliebig ist, setzen
\Weq{e-1-136-3}{3}{\frac{f(x) - f(\alpha)}{x - \alpha} = f_1(x),}
worin $f_1(x)$ eine ganze Function vom $(m-1)^{\text{ten}}$ Grade
ist, die, wenn $\alpha$ eine ganze Zahl ist, ganzzahlige
Coëfficienten hat. Wenn also $f(\alpha) \equiv 0$ ist, so folgt
aus \Go{\Here-e-1-136-3}{(3)}
\Weq{e-1-136-4}{4}{f(x) \equiv (x - \alpha)\, f_1(x) \pmod{n}.}

Jede Wurzel $\beta$ der Congruenz \Go{\Here-e-1-136-2}{(2)} muss also der Bedingung
$(\beta - \alpha)\, f_1(\beta) \equiv 0 \pmod{n}$
genügen. Also ist entweder $\beta - \alpha$ oder $f_1(\beta)$
durch $n$ theilbar.

Nun giebt es nach Voraussetzung höchstens $m-1$ Werthe $\beta$,
für die $f_1(\beta)$ durch $n$ theilbar wird; giebt es also noch
eine $m^{\text{te}}$ Wurzel von \Go{\Here-e-1-136-4}{(4)}, so muss diese gleich $\alpha$
sein.

Wenn also eine Congruenz von der Form $f(x) \equiv 0 \pmod{\
n}$ mehr Wurzeln hat, als ihr Grad beträgt, so schliessen wir,
dass
\NFolio{1}{427}die Congruenz identisch ist, d.\,h. dass alle Coëfficienten von $f(x)$
durch $n$ theilbar sein müssen.

Dieser Satz ist, wie man sieht, ganz analog dem algebraischen Satz, dass eine Gleichung nicht mehr Wurzeln haben
kann, als ihr Grad angiebt. Es lässt sich aber nicht der andere
Satz übertragen, dass jede Gleichung auch wirklich so viele
Wurzeln hat. Eine Congruenz $m^{\text{ten}}$ Grades kann weniger, selbst
gar keine Wurzeln haben. Um so bemerkenswerther ist eine
besondere Congruenz, bei der die Zahl der Wurzeln immer dem
Grade gleichkommt, auf Grund eines Lehrsatzes, der der \emph{Fermat'sche Lehrsatz} genannt wird, und den wir hier so formuliren.

2. \emph{Die Congruenzen}
\Weq{e-1-136-5}{5}{x^n - x \equiv 0, \quad x^{n-1} - 1 \equiv 0 \pmod{n}}
\emph{haben, wenn $n$ eine Primzahl ist, so viele Wurzeln
als ihr Grad beträgt, nämlich $n$ und $n-1$.}

Beide Behauptungen sind nicht wesentlich verschieden, denn
die erste der Congruenzen \Go{\Here-e-1-136-5}{(5)} hat alle Wurzeln der zweiten und
ausserdem die Wurzel 0, die der zweiten nicht genügt. Ebenso
hat die zweite alle Wurzeln der ersten, mit Ausnahme der
Wurzel 0.

Da es nun für den Modul $n$ überhaupt nur $n$ verschiedene
Zahlen giebt, so ist also zu beweisen, dass für jede ganze Zahl
$\alpha$ die Congruenz besteht
\Weq{e-1-136-6}{6}{\alpha^n \equiv \alpha \pmod{n}.}

Diese Congruenz ist richtig für $\alpha = 0$ und $\alpha = 1$. Wir
beweisen sie also wieder durch vollständige Induction, indem wir
aus der als richtig vorausgesetzten Congruenz \Go{\Here-e-1-136-6}{(6)} die Richtigkeit von
\Weq{e-1-136-7}{7}{(\alpha + 1)^n \equiv \alpha + 1 \pmod{n}}
ableiten. Dies ist aber aus dem binomischen Satz zu schliessen,
wenn man beachtet, dass alle Binomialcoëfficienten, mit Ausnahme des ersten und des letzten, die gleich 1 sind, nämlich
\[n, \quad \frac{n(n-1)}{1\cdot 2}, \quad \frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}, \dots\]
durch $n$ theilbare ganze Zahlen sind, weil der Zähler, nicht aber
der Nenner durch $n$ theilbar ist. Demnach ist
\[(\alpha + 1)^n \equiv \alpha^n + 1 \pmod{n},\]
also folgt die Formel \Go{\Here-e-1-136-7}{(7)} aus der Formel \Go{\Here-e-1-136-6}{(6)}.

\NFolio{1}{428}Die Differenz
\[x(x-1)(x-2)\dots(x-n+1) - x^n + x\]
ist eine Function, höchstens vom $n-1^{\text{ten}}$ Grade. Sie ist aber
für $n$ Werthe von $x$, nämlich für $x = 0, 1, 2, \dots n-1$ congruent mit Null, und daher haben wir identisch
\[x(x-1)(x-2)\dots(x-n+1) \equiv x^n - x \pmod{n}.\]

Daraus ergiebt sich der \emph{Wilson'sche Lehrsatz}:
\[1\cdot 2\cdot 3\dots(n-1) \equiv -1 \pmod{n},\]
wenn man die Coëfficienten der ersten Potenz von $x$ beiderseits
vergleicht.

Wir beschränken uns jetzt auf die zweite der Congruenzen \Go{\Here-e-1-136-5}{(5)}
\Weq{e-1-136-8}{8}{x^{n-1} \equiv 1 \pmod{n}}
und beweisen zunächst den Satz:

3. \emph{Ist $a$ ein Theiler von $n-1$, so hat die Congruenz}
\Weq{e-1-136-9}{9}{x^a \equiv 1 \pmod{n}}
\emph{genau $a$ verschiedene Wurzeln.}

Denn es ist, wenn $n-1 = ab$ ist,
\[x^{n-1} - 1 = (x^a - 1)(x^{a(b-1)} + x^{a(b-2)} + \cdots + x^a + 1),\]
und da jede Wurzel der linken Seite Wurzel entweder des einen
oder des anderen Factors auf der rechten Seite sein muss, so
folgt, dass, wenn $x^a - 1 \equiv 0$ weniger als $a$ Wurzeln hätte, der
zweite Factor mehr Wurzeln haben müsste, als sein Grad angiebt,
entgegen dem Satz 1.

Ist $\alpha$ eine durch $n$ nicht theilbare Zahl, und $a$ die kleinste
positive Zahl, für die $\alpha^a \equiv 1 \pmod{n}$ wird, ist ferner $h$ irgend
eine positive ganze Zahl, für die $\alpha^h \equiv 1 \pmod{n}$ ist, so ist $a$
nothwendig ein Theiler von $h$, insbesondere also $a$ ein Theiler
von $n - 1$.

Denn setzen wir $h = qa + a'$, worin $q$ eine ganze Zahl und
$a' < a$ ist, so ist auch $\alpha^{a'} \equiv 1$; also muss $a' = 0$ sein, weil $a$ die
kleinste positive Zahl sein sollte, wofür diese Congruenz befriedigt ist.

\emph{Eine Wurzel $\alpha$ der Congruenz \Go{\Here-e-1-136-9}{(9)} von der
Eigenschaft, dass keine niedrigere als die $a^{\text{te}}$
Potenz der Einheit congruent wird, heisst eine
\Example{128}primitive Wurzel dieser Congruenz, oder primitive $a^{\text{te}}$ Congruenzwurzel der Primzahl $n$, und eine
primitive Wurzel $g$ der Congruenz \Go{\Here-e-1-136-8}{(8)} nennen wir
auch kurz eine primitive Wurzel der Primzahl $n$.}

\NFolio{1}{429}Wir wollen beweisen, dass für jede Primzahl $n$ primitive Wurzeln existiren
und ihre Anzahl bestimmen, und gehen dabei denselben Weg, wie bei den
Einheitswurzeln.

Es seien $a$ und $b$ zwei Theiler von $n-1$, die unter sich relativ prim
sind, und $\alpha$ eine $a^{\text{te}}$, $\beta$ eine $b^{\text{te}}$
primitive Congruenzwurzel von $n$. Setzen wir $ab=c$, so ist
$\gamma=\alpha\beta$ eine primitive $c^{\text{te}}$ Congruenzwurzel, und
umgekehrt lässt sich auch jede primitive $c^{\text{te}}$ Congruenzwurzel
in der Form $\alpha\beta$ darstellen.

Denn es ist erstens: $(\alpha\beta)^c = \alpha^c\beta^c \equiv 1 \pmod{n}$,
und zweitens: wenn $(\alpha\beta)^h = \alpha^h\beta^h \equiv 1 \pmod{n}$
ist, so ist auch $\alpha^{hb}\beta^{hb}\equiv 1$, also $\alpha^{hb}\equiv 1$,
also $hb$ durch $a$ theilbar, also auch $h$ durch $a$ theilbar, und ebenso
schliesst man, dass $h$ durch $b$, also auch durch $ab=c$ theilbar sein
muss; d.\,h. $\alpha\beta$ ist primitive $c^{\text{te}}$
Congruenzwurzel.

Ist umgekehrt $\gamma$ eine primitive $c^{\text{te}}$ Congruenzwurzel, so
bestimmen wir die positiven ganzen Zahlen $x, y$ so, dass
\Weq{e-1-136-10}{10}{a y + b x \equiv 1 \pmod{c}}
wird, indem wir zunächst $x$ aus $bx \equiv 1 \pmod{a}$ und dann $y$ aus
$y \equiv \dfrac{1-bx}{a} \pmod{b}$ bestimmen. Dann ist $y$ relativ prim
zu $b$ und $x$ relativ prim zu $a$. Hiernach ist
\[\gamma \equiv \gamma^{bx}\gamma^{ay} = \alpha\beta \pmod{n}\]
und $\gamma^{bx} = \alpha$ ist primitive $a^{\text{te}}$
Congruenzwurzel, $\gamma^{ay} = \beta$ primitive $b^{\text{te}}$
Congruenzwurzel (weil $\alpha^h = \gamma^{bxh}$ nur dann $\equiv 1$ sein
kann, wenn $h$ durch $a$ theilbar ist).

Es ist noch zu zeigen, dass die Producte $\alpha\beta$ alle von einander
verschieden sind, d.\,h. dass die Congruenz
\Weq{e-1-136-11}{11}{\alpha\beta \equiv \alpha'\beta' \pmod{n},}
wenn $\alpha, \alpha'$; $\beta, \beta'$ primitive $a^{\text{te}}$ und
$b^{\text{te}}$ Congruenzwurzeln sind, nur befriedigt werden kann, wenn
\[\alpha \equiv \alpha', \quad \beta \equiv \beta' \pmod{n}\]
ist. Dies folgt aber nach \Go{\Here-e-1-136-10}{(10)}, wenn man \Go{\Here-e-1-136-11}{(11)} in die Potenz
\[bx \equiv 1 \pmod{a}\]
erhebt, woraus sich $\alpha \equiv \alpha'$ ergiebt, und dann auch
$\beta \equiv \beta'$.

Bezeichnen wir also die Anzahl der primitiven $a^{\text{ten}}$
Congruenzwurzeln mit $\varphi(a)$, so folgt aus dem Bewiesenen
\Weq{}{12}{\varphi(c) = \varphi(a)\varphi(b).}

\NFolio{1}{430}Es bleibt noch übrig, wenn $p$ eine Primzahl und $pp_1$ eine in $n-1$
aufgehende Potenz von $p$ ist, $\varphi(pp_1)$ zu bestimmen.

Ist $\alpha$ eine nicht primitive Congruenzwurzel vom Grade $p^{\pi}$ und
$p^{\pi-1} = p_1$, so ist, wenn $\alpha^h$ die niedrigste nach dem Modul
$n$ mit 1 congruente Potenz von $\alpha$ ist, $h$ ein Theiler von $pp_1$,
d.\,h. eine Potenz von $p$; da $h$ aber kleiner als $pp_1$ sein soll, so
ist es auch ein Theiler von $p_1$, und folglich $\alpha^{p_1} \equiv 1
\pmod{n}$, also: eine nicht primitive Congruenzwurzel des Grades $pp_1$
ist zugleich eine Congruenzwurzel des Grades $p_1$. Umgekehrt ist jede
Congruenzwurzel des Grades $p_1$ zugleich eine imprimitive
Congruenzwurzel des Grades $pp_1$. Da nun die beiden Congruenzen
$x^{pp_1} \equiv 1$, $x^{p_1} \equiv 1$ so viele Wurzeln haben, als ihr
Grad beträgt, so bleiben $pp_1 - p_1$ \emph{primitive Congruenzwurzeln} der
ersten übrig, und es ist also
\Weq{}{13}{\varphi(pp_1) = p_1(p-1).}

Die Function $\varphi(a)$ hat also dieselbe Bedeutung, wie im \Go{\Here-s-1-132}{\S.\,132},
und es ist damit zugleich die Anzahl der primitiven Wurzeln der Primzahl
$n$ gleich $\varphi(n-1)$ gefunden. Wir sprechen also noch den Satz aus:

4. \emph{Eine Primzahl $n$ hat $\varphi(n-1)$ primitive Wurzeln.}

Damit ist die Existenz von primitiven Wurzeln für jede Primzahl
nachgewiesen und zugleich ihre Anzahl bestimmt. Zur Auffindung der
primitiven Wurzeln haben wir freilich keine andere allgemeine Methode
als das Probiren, was durch einige Kunstgriffe etwas abgekürzt werden
kann.

Ist $g$ eine primitive Wurzel der Primzahl $n$, so sind die Reste der
Potenzen
\Weq{e-1-136-14}{14}{1, g, g^2, g^3 \ldots g^{n-2}}
alle von einander verschieden, da, wenn $g^m \equiv g^{m+\mu}$ wäre,
$g^{\mu} \equiv 1$ sein müsste, was nicht möglich ist, so lange $\mu$
kleiner als $n-1$ ist. Es muss also unter den Resten der Reihe \Go{\Here-e-1-136-14}{(14)},
unter denen der Rest 0 nicht vorkommt, jede der Zahlen
\Weq{}{15}{1, 2, 3 \ldots n-1}
und jede nur einmal enthalten sein, oder mit anderen Worten:

5. \emph{Ist $a$ eine durch $n$ nicht theilbare Zahl, so giebt es
eine und nur eine Zahl $\alpha$ aus der Reihe der Zahlen
$0, 1, 2 \ldots n-2$, durch die die Congruenz}
\Weq{}{16}{g^{\alpha} \equiv a \pmod{n}}
\NFolio{1}{431}\emph{befriedigt wird. Dieselbe Congruenz wird aber auch befriedigt, wenn als
Exponent eine mit $\alpha$ nach dem Modul $n-1$ congruente Zahl gesetzt
wird, und man findet in jedem vollen Restsystem nur eine solche Zahl
$\alpha$.}

Der Exponent $\alpha$ heisst der \Example{72}\emph{Index} von $a$ in Bezug auf die \emph{Basis}
$g$, und es wird geschrieben
\Weq{e-1-136-17}{17}{\alpha \equiv \ind a \pmod{n-1}.}

Man hat also für jede durch $n$ nicht theilbare Zahl
\Weq{}{18}{g^{\ind a} \equiv a \pmod{n}.}

Aus den beiden Formeln
\Weq{}{19}{g^{\ind a + \ind b} \equiv ab, \quad g^{m \ind a} \equiv a^m \pmod{n}}
ergiebt sich der Satz:

6. \emph{Der Index eines Productes ist gleich der Summe der Indices
der Factoren; der Index der $m^{\text{ten}}$ Potenz von $a$ ist gleich
dem $m$fachen des Index von $a$.}

Diese Sätze sind ganz analog den entsprechenden Sätzen, die sich auf die
Rechnung mit Logarithmen beziehen, und die Analogie lässt sich noch
weiter verfolgen. So wird z.\,B. der Uebergang von einer Basis $g$ zu
einer anderen Basis $g'$ durch die Formel
\Weq{}{20}{\overset{g}{\ind}\, a \equiv \overset{g}{\ind}\, g' \; \overset{g'}{\ind}\, a \pmod{n-1}}
vermittelt.

Wir wollen noch den leicht zu beweisenden Satz anführen,
dass unter den durch $n$ nicht theilbaren Zahlen $a$ \emph{die} und \emph{nur die}
primitive Wurzeln sind, deren Indices relativ prim zu $n-1$ sind.

Für praktische Rechnungen bedient man sich zweckmässig sogenannter
Indextabellen, die den Logarithmentafeln entsprechen.

Man nennt in der Congruenz \Go{\Here-e-1-136-17}{(17)} $\alpha$ den Index und $a$ den Numerus,
und stellt am besten zwei Tabellen auf, von denen die eine zu jedem
Index den Numerus, die andere zu jedem Numerus den Index giebt, wo die
zweite durch Umstellung aus der ersten gewonnen wird. Dabei ist zu
beachten, dass für die Indices der Modul $n-1$, für die Numeri der
Modul $n$ in Betracht kommt und congruente Zahlen als gleichwerthig
gelten. So erhält man z.\,B. für $n = 13$ und die Basis 2
\[\Folio{1}{432}\begin{array}{c|cccccccccccc}
I & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\ \hline
N & 1 & 2 & 4 & 8 & 3 & 6 & 12 & 11 & 9 & 5 & 10 & 7
\end{array}\]
\[\Tight \begin{array}{c|cccccccccccc}
N & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\ \hline
I & 0 & 1 & 4 & 2 & 9 & 5 & 11 & 3 & 8 & 10 & 7 & 6
\end{array}.\]

Im Canon Arithmeticus von Jacobi (1839) sind für alle
Primzahlen im ersten Tausend Indextabellen zusammengestellt. In
kleinerem Umfange nach Berechnungen von Ostrogradsky in der „Theorie
der Congruenzen“ von Tschebyscheff (deutsch von
Schapira, Berlin 1889).

Es ist noch zu bemerken, dass der Index von 1 immer gleich 0 ist, und
dass der Index von $-1$ (oder von $n-1$) immer gleich $\dfrac{n-1}{2}$
ist. Denn da $(-1)^2$ den Index 0 oder $n-1$ hat, so muss $-1$, da es
nicht den Index 0 hat, und das Doppelte seines Index gleich 0 oder
$n-1$ ist, den Index $\dfrac{n-1}{2}$ haben; in Formeln:
\Weq{}{21}{\ind 1 \equiv 0, \quad \ind(-1) \equiv \frac{n-1}{2} \pmod{n-1}.}

\WSec{1}{137}{Multiplication und Theilung der trigonometrischen Functionen.}{Multiplication und Theilung der trigonometrischen Functionen.}
Wir haben schon auf den Zusammenhang hingewiesen, der zwischen der
Theorie der Einheitswurzeln und der geometrischen Aufgabe der Theilung
der Kreisperipherie besteht. Die Verallgemeinerung dieser Aufgabe
führt auf die Theilung eines beliebigen Winkels. Auch diese Aufgabe
führt auf algebraische Gleichungen, von denen wir die für die
Dreitheilung schon früher für die allgemeine Auflösung der cubischen
Gleichungen benutzt haben (\Go{\Here-s-1-112}{\S.\,112}).

Wir beginnen jetzt mit der Aufstellung der allgemeinen Formeln.

Nach dem Moivre'schen Satze (\Go{\Here-s-1-33}{\S.\,33}) ist, wenn $n$ eine
beliebige positive ganze Zahl und $\varphi$ ein beliebiger Winkel ist,
\Weq{}{1}{\Folio{1}{433}\cos n\varphi + i\sin n\varphi = (\cos\varphi + i\sin\varphi)^n,}
und wenn wir auf der rechten Seite den binomischen Satz anwenden, so folgt durch Trennung des Reellen vom Imaginären
\[\begin{aligned}
\cos n\varphi &= \cos^n\varphi - B_2^{(n)}\cos^{n-2}\varphi\sin^2\varphi\\
&\quad + B_4^{(n)}\cos^{n-4}\varphi\sin^4\varphi - \cdots
\end{aligned}\]
\Weq{}{2}{\Tight \begin{aligned}
\frac{\sin n\varphi}{\sin\varphi} &= n\cos^{n-1}\varphi - B_3^{(n)}\cos^{n-3}\varphi\sin^2\varphi\\
&\quad + B_5^{(n)}\cos^{n-5}\varphi\sin^4\varphi - \cdots
\end{aligned}}
worin $B_\nu^{(n)}$ wie früher die Binomialcoëfficienten sind, und die Summen auf der rechten Seite so weit fortzusetzen sind, als keine negativen Exponenten von $\cos\varphi$ vorkommen. Da nun $\sin^2\varphi = 1 - \cos^2\varphi$ ist, so lassen sich diese beiden Ausdrücke rational durch $\cos\varphi$ darstellen; wir setzen
\Weq{}{3}{2\cos\varphi = x,}
und führen die Bezeichnung ein
\Weq{}{4}{2\cos n\varphi = A_n(x), \qquad \frac{\sin n\varphi}{\sin\varphi} = B_n(x),}
worin also $A_n(x)$ und $B_n(x)$ ganze rationale Functionen von $x$ sind, $A_n(x)$ vom Grade $n$, $B_n(x)$ vom Grade $n-1$. Wir wollen das allgemeine Gesetz dieser Functionen ermitteln. Wir stellen sie für die ersten Werthe $n = 1, 2, 3\ldots$ auf, und leiten dann eine Recursionsformel zur Berechnung der höheren Functionen ab. Man findet
\Weq{}{5}{\begin{aligned}
A_1(x) &= x & B_1(x) &= 1\\
A_2(x) &= x^2 - 2, & B_2(x) &= x\\
A_3(x) &= x^3 - 3x, & B_3(x) &= x^2 - 1.
\end{aligned}}

Nun ist aber nach bekannten Formeln
\[\begin{aligned}
\cos(n+1)\varphi + \cos(n-1)\varphi &= 2\cos\varphi\cos n\varphi\\
\sin(n+1)\varphi + \sin(n-1)\varphi &= 2\cos\varphi\sin n\varphi,
\end{aligned}\]
woraus für $A_n$ und $B_n$ die Recursionsformeln folgen:
\Weq{e-1-137-6}{6}{\begin{aligned}
A_{n+1}(x) &= x A_n(x) - A_{n-1}(x),\\
B_{n+1}(x) &= x B_n(x) - B_{n-1}(x).
\end{aligned}}

Daraus kann man $A_n$, $B_n$ für jedes beliebige $n$ berechnen, wenn diese Functionen für $n = 1$ und $n = 2$ bekannt sind. So findet man
\[\Folio{1}{434}\begin{gathered}
A_4(x) = x^4 - 4x^2 + 2\\
A_5(x) = x^5 - 5x^3 + 5x\\
A_6(x) = x^6 - 6x^4 + 9x^2 - 2
\end{gathered}\]
\[\Tight \begin{gathered}
B_4(x) = x^3 - 2x\\
B_5(x) = x^4 - 3x^2 + 1\\
B_6(x) = x^5 - 4x^3 + 3x,
\end{gathered}\]
und so kann man fortfahren. Man kommt durch Induction zu folgendem allgemeinen Gesetz:
\Weq{e-1-137-7}{7}{A_n(x) = \sum\limits^{\nu}(-1)^\nu \dfrac{n}{n-\nu} B_\nu^{(n-\nu)} x^{n-2\nu}, \quad 0 \leqq \nu \leqq \dfrac{n}{2},}
\Weq{e-1-137-8}{8}{\Tight B_n(x) = \sum\limits^{\nu}(-1)^\nu B_\nu^{(n-\nu-1)} x^{n-2\nu-1}, \quad 0 \leqq \nu \leqq \dfrac{n-1}{2},}
wo die Summen mit $\nu=0$ beginnen, und so lange fortzusetzen sind, als die Exponenten von $x$ nicht negativ werden.

Da sich diese Formeln in den ersten Fällen als richtig erweisen, so ist, um sie allgemein zu beweisen, nur noch der Nachweis nöthig, dass sie die Formeln \Go{\Here-e-1-137-6}{(6)} verificiren. Bilden wir zu diesem Zweck
\[A_{n-1}(x) = \sum\limits^{\nu}(-1)^\nu \dfrac{n-1}{n-\nu-1} B_\nu^{(n-\nu-1)} x^{n-2\nu-1},\]
und setzen $\nu-1$ an Stelle von $\nu$, so folgt
\Weq{e-1-137-9}{9}{\begin{gathered} A_{n-1}(x) = -\sum\limits^{\nu}(-1)^\nu \dfrac{n-1}{n-\nu} B_{\nu-1}^{(n-\nu)} x^{n-2\nu+1}, \\ 1 \leqq \nu \leqq \dfrac{n+1}{2}. \end{gathered}}

Wenn wir $B_{-1}^{(n)} = 0$ annehmen, können wir auch hierin $\nu$ von 0 an wachsen lassen.

Die Werthe, die $\nu$ in der Formel \Go{\Here-e-1-137-7}{(7)} annimmt, unterscheiden sich dann von denen in der Formel \Go{\Here-e-1-137-9}{(9)} nur wenn $n$ ungerade ist, weil dann der Werth $\nu = (n+1):2$ in \Go{\Here-e-1-137-9}{(9)}, aber nicht in \Go{\Here-e-1-137-7}{(7)} vorkommt. Wir können aber diesen Werth in \Go{\Here-e-1-137-7}{(7)} zufügen, wenn wir
\[B_{\frac{n+1}{2}}^{\left(\frac{n-1}{2}\right)} = 0\]
annehmen. Dann ergiebt sich
\Weq{e-1-137-10}{10}{\Folio{1}{435}\begin{gathered} x A_n(x) - A_{n-1}(x) \\ = \sum\limits^{\nu}(-1)^\nu x^{n-2\nu+1} \dfrac{n B_\nu^{(n-\nu)} + (n-1) B_{\nu-1}^{(n-\nu)}}{n-\nu}, \quad 0 \leqq \nu \leqq \dfrac{n+1}{2}. \end{gathered}}

Nun ist aber, wie sich aus den Ausdrücken für die Binomialcoëfficienten leicht ergiebt (\Go{\Here-s-1-8}{\S.\,8}),
\[\dfrac{n B_\nu^{(n-\nu)} + (n-1) B_{\nu-1}^{(n-\nu)}}{n-\nu} = \dfrac{n+1}{n-\nu+1} B_\nu^{(n-\nu+1)},\]
auch in den beiden Grenzfällen $\nu=0$, $\nu=(n+1):2$, und somit stimmt also \Go{\Here-e-1-137-10}{(10)} mit dem überein, was sich aus der rechten Seite von \Go{\Here-e-1-137-7}{(7)} durch Vertauschung von $n$ mit $n+1$ ergiebt.

Ganz ebenso ergiebt die Formel \Go{\Here-e-1-137-8}{(8)}
\[x B_n(x) - B_{n-1}(x) = \sum\limits^{\nu}(-1)^\nu x^{n-2\nu}\left(B_\nu^{(n-\nu-1)} + B_{\nu-1}^{(n-\nu-1)}\right),\]
und da
\[B_\nu^{(n-\nu-1)} + B_{\nu-1}^{(n-\nu-1)} = B_\nu^{(n-\nu)}\]
ist, so ist damit auch \Go{\Here-e-1-137-8}{(8)} allgemein bewiesen.

Der Uebersicht halber setzen wir die Formeln etwas ausführlicher her:
\Weq{e-1-137-11}{11}{A_n(x) = x^n - n x^{n-2} + \dfrac{n(n-3)}{1\cdot 2} x^{n-4} - \dfrac{n(n-4)(n-5)}{1\cdot 2\cdot 3} x^{n-6} + \cdots}
\Weq{}{12}{\Tight B_n(x) = x^{n-1} - (n-2) x^{n-3} + \dfrac{(n-3)(n-4)}{1\cdot 2} x^{n-5} - \dfrac{(n-4)(n-5)(n-6)}{1\cdot 2\cdot 3} x^{n-7} + \cdots}

Nehmen wir $\cos n\varphi$ und $\sin n\varphi$ als gegeben an, so dient die Gleichung $n^{\text{ten}}$ Grades
\Weq{e-1-137-13}{13}{2 \cos n\varphi = A_n(x)}
zur Bestimmung der Unbekannten $x = 2\cos\varphi$. Die Bedeutung der $n$ Wurzeln dieser Gleichung ergiebt sich daraus, dass der Cosinus sich nicht ändert, wenn der Winkel um ein Vielfaches von $2\pi$ wächst. Demnach genügt der Gleichung \Go{\Here-e-1-137-13}{(13)} jeder Werth
\Weq{e-1-137-14}{14}{x = 2\cos\left(\varphi + \dfrac{2\nu\pi}{n}\right),}
wenn $\nu$ eine beliebige ganze positive oder negative Zahl bedeutet. Man erhält aber alle von einander verschiedenen Werthe von \Go{\Here-e-1-137-14}{(14)}, wenn man $\nu$ ein volles Restsystem in Bezug auf $n$ durchlaufen lässt, also z.\,B. $\nu = 0, 1, 2 \ldots n-1$ setzt, und man
\NFolio{1}{436}sieht auch leicht, dass diese $n$ Werthe alle von einander verschieden sind, wenn man von dem besonderen Falle absieht, dass $\varphi$ ein Vielfaches von $\pi$ ist. Denn\Sic{1x99} zwei Cosinus sind nur dann einander gleich, wenn die Summe oder die Differenz der Winkel ein Vielfaches von $2\pi$ ist.

Die Gleichung
\Weq{}{15}{\sin n\varphi = \sin\varphi\, B_n(x)}
bestimmt, wenn $B_n(x)$ nicht gleich Null ist, $\sin\varphi$ eindeutig durch $x$.

Suchen wir in der Gleichung \Go{\Here-e-1-137-13}{(13)} das von $x$ unabhängige Glied, so ergiebt sich mit Benutzung von \Go{\Here-e-1-137-6}{(6)} für ein gerades $n$
\[2(-1)^{\frac{n}{2}} - 2\cos n\varphi,\]
und für ein ungerades $n$
\[-2\cos n\varphi,\]
und wenn man dies dem positiven oder negativen Product der Wurzeln gleichsetzt, so erhält man für ein gerades $n$
\Weq{}{16}{2^{n-1} \prod\limits^{\nu} \cos\left(\varphi + \dfrac{2\nu\pi}{n}\right) = (-1)^{\frac{n}{2}} - \cos n\varphi,}
und für ein ungerades $n$
\Weq{e-1-137-17}{17}{2^{n-1} \prod\limits^{\nu} \cos\left(\varphi + \dfrac{2\nu\pi}{n}\right) = \cos n\varphi,}
und diese Formeln gelten, da rechts und links stetige Functionen von $\varphi$ stehen, auch noch für den zunächst ausgeschlossenen Fall, wo $\varphi$ ein Vielfaches von $\pi$ ist.

Hierin\Sic{1x100} können wir unter dem Productzeichen $\nu m$ für $\nu$ setzen, wenn $m$ irgend eine zu $n$ theilerfremde Zahl ist, weil dann $\nu m$ zugleich mit $\nu$ ein volles Restsystem nach dem Modul $n$ durchläuft. Sondern wir den Werth $\nu=0$ ab, und lassen dann $\nu$ sowohl die positiven als die negativen Zahlen durchlaufen, die absolut kleiner als $n:2$ sind, so erhalten wir aus \Go{\Here-e-1-137-17}{(17)} die für jedes ungerade $n$ gültige Formel
\Weq{e-1-137-18}{18}{2^{n-1} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\left(\varphi + \dfrac{2\nu m\pi}{n}\right) \cos\left(\varphi - \dfrac{2\nu m\pi}{n}\right) = \dfrac{\cos n\varphi}{\cos\varphi}.}

Setzen wir hierin $\varphi = 0$ und ziehen die Quadratwurzel, so ergiebt sich
\Weq{}{19}{\Folio{1}{437}2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{2\nu m\pi}{n} = \pm 1,}
worin einstweilen das Vorzeichen noch unbestimmt bleibt.

Wenn wir aber in \Go{\Here-e-1-137-18}{(18)} $\varphi$ in $\pi:2$ übergehen lassen, so erhält die rechte Seite, die sich unter der unbestimmten Form $0:0$ darstellt, den Grenzwerth $(-1)^{\frac{n-1}{2}} n$, und wir erhalten wieder die Formel, die wir \Go{\Here-s-1-136}{im vorigen Paragraphen}\Sic{1x101} für eine Primzahl $n$ abgeleitet haben, allgemein für jedes ungerade $n$
\Weq{e-1-137-20}{20}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \sin\frac{2\nu m\pi}{n} = \pm \sqrt{n},}
und für $m=1$ ist das positive Zeichen zu nehmen.

Die Function $B_n$, die in Bezug auf $x$ vom $(n-1)^{\text{ten}}$ Grade ist, verschwindet, wenn $n\varphi$, aber nicht $\varphi$, ein Vielfaches von $\pi$ ist, also für
\Weq{e-1-137-21}{21}{x = 2\cos\frac{h\pi}{n},}
worin $h$ eine ganze, nicht durch $n$ theilbare Zahl ist. Nehmen wir zunächst $n$ gerade an, so erhalten wir alle in \Go{\Here-e-1-137-21}{(21)} enthaltenen \emph{verschiedenen} Werthe, wenn wir für $m$ eine beliebige zu $n$ theilerfremde Zahl setzen und
\Weq{e-1-137-22}{22}{h = m,\ 2m,\ 3m \ldots (n-1)m}
annehmen; denn es ist nur dann
\[\cos\frac{h\pi}{n} = \cos\frac{h'\pi}{n},\]
wenn entweder $h+h'$ oder $h-h'$ ein Vielfaches von $2n$ ist, was nicht eintreten kann, wenn $h$ und $h'$ beide aus der Reihe \Go{\Here-e-1-137-22}{(22)} genommen sind.

Unter den Werthen \Go{\Here-e-1-137-21}{(21)} ist einer, nämlich der dem Werth $h = nm:2$ entsprechende, gleich Null und die übrigen sind paarweise entgegengesetzt. Hiernach ergiebt sich für ein \emph{gerades} $n$
\Weq{}{23}{B_n(x) = x \prod\limits_{1,\,\frac{n}{2}-1}^{\nu} \left(x^2 - 4\cos^2\frac{\nu m\pi}{n}\right).}

Wenn $n$ ungerade ist, so ist $B_n(x)$ nur von $x^2$ abhängig; also sind je zwei der Werthe \Go{\Here-e-1-137-21}{(21)} entgegengesetzt gleich (für $h$ und $h+n$). Wenn man, indem man wieder $m$ zu $n$ relativ prim voraussetzt,
\NFolio{1}{438}\[h = 2m,\ 4m,\ 6m,\ \ldots (n-1)m\]
annimmt, so erhält man in \Go{\Here-e-1-137-21}{(21)} weder zwei gleiche, noch zwei entgegengesetzte Werthe, und es ergeben sich alle von einander verschiedenen Werthe von $x^2$.

Es wird also für ein \emph{ungerades} $n$
\Weq{}{24}{B_n(x) = \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(x^2 - 4\cos^2\frac{2\nu m\pi}{n}\right).}

Setzen wir in dieser Formel
\[x = 2\cos\varphi,\quad x^2 = 4(1-\sin^2\varphi),\quad \cos^2\frac{2\nu m\pi}{n} = 1 - \sin^2\frac{2\nu m\pi}{n},\]
so können wir sie so darstellen:
\Weq{e-1-137-25}{25}{\frac{\sin n\varphi}{\sin\varphi} = (-1)^{\frac{n-1}{2}} 2^{n-1} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(\sin^2\varphi - \sin^2\frac{2\nu m\pi}{n}\right),}
woraus wieder für $\varphi=0$ die Formel \Go{\Here-e-1-137-20}{(20)} folgt.

Da $\cos n\varphi$ bei ungeradem $n$ verschwindet, wenn
\[\cos\varphi = \pm \sin\frac{2\nu m\pi}{n}\]
ist, so haben wir damit auch für diesen Fall die Factorenzerlegung der Function $A_n(x)$ gefunden. Es ist für \emph{ungerades} $n$
\Weq{}{26}{A_n(x) = x \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(x^2 - 4\sin^2\frac{2\nu m\pi}{n}\right).}

Die Grössen
\Weq{}{27}{\alpha = \sin^2\frac{2\nu m\pi}{n}}
sind also die Wurzeln einer algebraischen Gleichung vom Grade $(n-1):2$
\[\Phi_n(x) = 0,\]
und wir erhalten die Function $\Phi_n(x)$, wenn wir an Stelle der Variablen $x^2$ in der Function $A_n(x):x$ eine neue Variable $4x$ setzen und durch $2^{n-1}$ dividiren. Es wird daher [Formel \Go{\Here-e-1-137-11}{(11)}]
\Weq{}{28}{\Phi_n(x) = \prod\limits^{\alpha}(x-\alpha) = x^{\frac{n-1}{2}} - \frac{n}{4} x^{\frac{n-3}{2}} + \frac{n(n-3)}{1\cdot 2}\,\frac{1}{16}\, x^{\frac{n-5}{2}} - \cdots,}
und für \Go{\Here-e-1-137-25}{(25)} können wir schreiben
\Weq{e-1-137-29}{29}{\frac{\sin n\varphi}{\sin\varphi} = (-1)^{\frac{n-1}{2}} 2^{n-1} \prod\limits^{\alpha}(\sin^2\varphi - \alpha).}

\NextFolio{1}{439}\WSec{1}{138}{Vorzeichenbestimmung. Quadratische Reste.}{Vorzeichenbestimmung. Quadratische Reste.}
Wir haben im vorigen Paragraphen zwei Formeln abgeleitet, in denen noch Vorzeichen zu bestimmen waren, nämlich
\Weq{e-1-138-1}{1}{2^{\frac{n-1}{2}} \prod\limits^{\nu} \cos\frac{2\nu m\pi}{n} = \pm 1,}
\Weq{e-1-138-2}{2}{\Tight 2^{\frac{n-1}{2}} \prod\limits^{\nu} \sin\frac{2\nu m\pi}{n} = \pm \sqrt{n},}
worin $m$ relativ prim zu der ungeraden Zahl $n$ ist und $\nu$ die Reihe der Zahlen
\Weq{}{$\nu$}{1,\ 2,\ \cdots\ \frac{n-1}{2}}
durchläuft. Wir wollen das Zeichen $\nu$ für die Zahlen dieser Reihe hier festhalten.

Jede beliebige ganze Zahl giebt bei der Theilung durch $n$ als Rest eine der Zahlen $\nu$ oder $0$ oder $n-\nu$. Statt $n-\nu$ können wir, wenn wir auch negative Reste zulassen, $-\nu$ wählen, und wenn wir also von den durch $n$ theilbaren Zahlen absehen, so bleibt eine der Zahlen $\pm\nu$ als Rest. Wir nennen diese den \emph{absolut kleinsten Rest} (zum Unterschied von dem kleinsten Rest im gewöhnlichen Sinne, der aus den Zahlen $1, 2, \ldots n-1$ genommen ist).

Es sei nun also $m$ eine zu $n$ theilerfremde Zahl; wir betrachten die Reihe der Zahlen
\Weq{}{$m\nu$}{m,\ 2m,\ 3m \cdots \frac{n-1}{2}\, m}
und bilden zu jeder den absolut kleinsten Rest $\varrho$:
\Weq{}{$\varrho$}{\pm \nu_1,\ \pm \nu_2,\ \pm \nu_3 \cdots \pm \nu_{\frac{1}{2}(n-1)};}
unter diesen Zahlen $\varrho$ kommen nicht zwei gleiche und auch nicht zwei entgegengesetzte vor; denn wenn die Summe oder die Differenz zweier Zahlen $(\varrho)$, also $\varrho+\varrho'$ oder $\varrho-\varrho'$ gleich Null wäre, so müsste für zwei verschiedene Zahlen $\nu, \nu'$ aus $(\nu)$
\[m(\nu \pm \nu')\]
durch $n$ theilbar sein, also müsste auch $\nu \pm \nu'$ durch $n$ theilbar sein, was unmöglich ist, da jede der Zahlen $\nu, \nu'$ kleiner als $n:2$ ist,

\NFolio{1}{440}\emph{Die Gesammtheit der Zahlen $(\varrho)$ stimmt also, vom Vorzeichen und von der Reihenfolge abgesehen, mit der Gesammtheit der Zahlen $(\nu)$ überein.}

In den Formeln \Go{\Here-e-1-138-1}{(1)} und \Go{\Here-e-1-138-2}{(2)} können wir, aber wegen der Periodicität von Sinus und Cosinus, $\nu m$ durch $\varrho$ ersetzen, und da $\cos(-\varphi) = \cos\varphi$ ist, so können wir in der Formel \Go{\Here-e-1-138-1}{(1)} $m\nu$ auch durch $\nu$ ersetzen, d.\,h. das Vorzeichen ist von $m$ nicht abhängig. Um es zu bestimmen, berücksichtigen wir, dass der Cosinus eines Winkels im ersten Quadranten positiv, im zweiten Quadranten negativ ist, dass also das Vorzeichen in \Go{\Here-e-1-138-1}{(1)} positiv oder negativ ist, je nachdem von den Winkeln
\[\frac{2\nu\pi}{n}\]
eine gerade oder eine ungerade Anzahl im zweiten Quadranten liegt, oder je nachdem eine gerade oder eine ungerade Anzahl von Zahlen $\nu$ zwischen $\dfrac{n}{4}$ und $\dfrac{n}{2}$ liegt.

Wir bezeichnen, wenn $x$ irgend eine nicht ganze Zahl ist, mit $E(x)$ die grösste ganze Zahl, die kleiner als $x$ ist, so dass $x$ zwischen $E(x)$ und $E(x)+1$ liegt. Die Anzahl der ganzen Zahlen, die zwischen zwei Zahlen $x$ und $y$ liegt, ist dann gleich $E(y) - E(x)$, und wir haben also zu untersuchen, ob
\[E\left(\frac{n}{2}\right) - E\left(\frac{n}{4}\right)\]
eine gerade oder eine ungerade Zahl ist. Wir müssen vier Fälle unterscheiden, wie sich aus der folgenden Zusammenstellung ergiebt, worin $k$ eine nicht negative ganze Zahl bedeutet:
\[\begin{array}{lll}
n = 8k+1, & E\left(\dfrac{n}{2}\right) = 4k, & E\left(\dfrac{n}{4}\right) = 2k, \\[2ex]
n = 8k+3, & E\left(\dfrac{n}{2}\right) = 4k+1, & E\left(\dfrac{n}{4}\right) = 2k, \\[2ex]
n = 8k+5, & E\left(\dfrac{n}{2}\right) = 4k+2, & E\left(\dfrac{n}{4}\right) = 2k+1, \\[2ex]
n = 8k+7, & E\left(\dfrac{n}{2}\right) = 4k+3, & E\left(\dfrac{n}{4}\right) = 2k+1.
\end{array}\]

Es ist also in \Go{\Here-e-1-138-1}{(1)} das positive Zeichen zu nehmen, wenn $n$ von der Form $8k+1$ oder $8k+7$, das negative, wenn $n$ von der Form $8k+3$ oder $8k+5$ ist. In den ersten Fällen ist
\NFolio{1}{441}$\dfrac{n^2-1}{8}$ eine gerade, in den beiden letzten eine ungerade Zahl,
und demnach erhalten wir die genaue Formel \Go{\Here-e-1-138-1}{(1)}:
\Weq{e-1-138-3}{3}{2^{\frac{n-1}{2}} \prod\limits^{\nu} \cos \frac{2\nu m \pi}{n} = (-1)^{\frac{n^2-1}{8}}.}

In der Formel \Go{\Here-e-1-138-2}{(2)} hängt das Vorzeichen von $m$ ab; es ist
positiv oder negativ, je nachdem unter den Zahlen $(\varrho)$ eine
gerade oder eine ungerade Anzahl negativer vorkommt.

Wir setzen nun, um die Abhängigkeit des Vorzeichens von
$m$ und $n$ in der Bezeichnung auszudrücken, für \Go{\Here-e-1-138-2}{(2)}
\Weq{e-1-138-4}{4}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \sin \frac{2\nu m \pi}{n} = \left(\frac{m}{n}\right)\sqrt{n},}
worin
\[\left(\frac{m}{n}\right) = \pm 1\]
ist.

Das Symbol $\left(\dfrac{m}{n}\right)$ ist von einer anderen Seite her und in
speciellerer Fassung von Legendre in die Zahlentheorie eingeführt
und von Jacobi verallgemeinert worden. Wir wollen
es das \emph{Legendre'sche Symbol} nennen. Seine Bedeutung für
die Zahlentheorie wird sich gleich ergeben; zunächst haben
wir den Satz:

1. \emph{Es ist} $\left(\dfrac{m}{n}\right)$ \emph{gleich} $+1$ \emph{oder gleich} $-1$,
\emph{je nachdem die Anzahl der negativen unter den absolut
kleinsten Resten von} $m\nu$ \emph{eine gerade oder eine ungerade
ist.}

Für $m = 1$ gilt, wie wir schon gesehen haben, das positive
Zeichen in der Formel \Go{\Here-e-1-138-2}{(2)}; also haben wir, wie auch die
Formel \Go{\Here-e-1-138-4}{(4)} direct zeigt,
\[2.\quad \left(\frac{1}{n}\right) = +1.\]

Verwandeln wir $m$ in $-m$, so ändert sich in allen Factoren
des Productes auf der linken Seite von \Go{\Here-e-1-138-4}{(4)} das Vorzeichen; da
die Anzahl der Factoren $\dfrac{n-1}{2}$ beträgt, so ergiebt sich
\[3.\quad \left(\frac{-m}{n}\right) = (-1)^{\frac{n-1}{2}} \left(\frac{m}{n}\right)\]
\emph{und für} $m = 1$
\NFolio{1}{442}\[4.\quad \left(\frac{-1}{n}\right) = (-1)^{\frac{n-1}{2}}.\]

Setzen wir $2m$ für $m$ und benutzen die Formel
\[\sin \frac{4\nu m \pi}{n} = 2 \sin \frac{2\nu m \pi}{n} \cos \frac{2\nu m \pi}{n},\]
so folgt aus \Go{\Here-e-1-138-3}{(3)}
\[5.\quad \left(\frac{2m}{n}\right) = (-1)^{\frac{n^2-1}{8}} \left(\frac{m}{n}\right)\]
\emph{und für} $m = 1$
\[6.\quad \left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}.\]

Aendert man $m$ um ein Vielfaches von $n$, so bleiben alle
Factoren des Productes \Go{\Here-e-1-138-4}{(4)} ungeändert, und daraus folgt:

7. \emph{Es ist}
\[\left(\frac{m}{n}\right) = \left(\frac{m'}{n}\right),\]
\emph{wenn} $m \equiv m'$ \emph{(mod} $n$\emph{).}

Wir setzen jetzt nicht nur $n$, sondern auch $m$ als ungerade
und positiv voraus und wenden die Formel \Go{\Here-e-1-137-29}{(29) des \S.\,137} an,
in der wir $n$ durch $m$ ersetzen:
\Weq{e-1-138-5}{5}{\frac{\sin m \varphi}{\sin \varphi} = (-1)^{\frac{m-1}{2}} 2^{m-1} \prod\limits^{\beta} (\sin^2 \varphi - \beta),}
worin $\beta$ die sämmtlichen Wurzeln der Gleichung $\Phi_m(x) = 0$
durchläuft, die den Ausdruck
\Weq{}{6}{\beta = \sin^2 \frac{2\mu\pi}{m}}
haben. Ist nun $m'$ eine zu $n$ theilerfremde Zahl, so durchläuft
\Weq{}{7}{\alpha = \sin^2 \frac{2\nu m' \pi}{n}}
die sämmtlichen Wurzeln der Gleichung $\Phi_n(x) = 0$, und wenn
wir in \Go{\Here-e-1-138-5}{(5)}
\Weq{}{8}{\varphi = \frac{2\nu m' \pi}{n}}
setzen und das Product in Bezug auf alle $\nu$ nehmen, so folgt:
\Weq{e-1-138-9}{9}{\frac{\prod\limits^{\nu} \sin \dfrac{2\nu m m' \pi}{n}}{\prod\limits^{\nu} \sin \dfrac{2\nu m' \pi}{n}} = (-1)^{\frac{(m-1)(n-1)}{4}} 2^{\frac{(m-1)(n-1)}{2}} \prod\limits^{\alpha}\prod\limits^{\beta} (\alpha - \beta).}

\NFolio{1}{443}Die rechte Seite dieser Formel ist aber von $m'$ ganz unabhängig.
Der Werth der linken Seite ist also derselbe, als ob
$m' = 1$ wäre, und wenn man für die Producte die Werthe aus
\Go{\Here-e-1-138-4}{(4)} setzt, so folgt
\[\left(\frac{mm'}{n}\right) : \left(\frac{m'}{n}\right) = \left(\frac{m}{n}\right) : \left(\frac{1}{n}\right),\]
oder
\[8.\quad \left(\frac{mm'}{n}\right) = \left(\frac{m}{n}\right)\left(\frac{m'}{n}\right).\]

Hier war zunächst vorausgesetzt, dass $m$ und $m'$ positiv und
ungerade seien. Nach 3. und 5. aber bleibt 8. auch noch richtig,
wenn $m$ oder $m'$ negativ oder gerade ist, wenn nur $m$ und $m'$
relativ prim zu $n$ sind.

Nehmen wir wieder $m$ ungerade und positiv an, so folgt
jetzt aus \Go{\Here-e-1-138-4}{(4)} und \Go{\Here-e-1-138-9}{(9)}
\Weq{}{10}{\left(\frac{m}{n}\right) = (-1)^{\frac{(m-1)(n-1)}{4}} 2^{\frac{(m-1)(n-1)}{2}} \prod\limits^{\alpha}\prod\limits^{\beta} (\alpha - \beta).}

Wenn wir hierin $m$ mit $n$ vertauschen, so ändert in dem
Doppelproduct auf der rechten Seite jeder Factor sein Vorzeichen;
alles Andere bleibt ungeändert. Die Anzahl dieser Factoren
ist aber
\[\frac{n-1}{2} \cdot \frac{m-1}{2}\]
und daraus folgt
\[9.\quad \left(\frac{m}{n}\right) = (-1)^{\frac{(m-1)(n-1)}{4}} \left(\frac{n}{m}\right),\]
\emph{oder} $\left(\dfrac{m}{n}\right)$ \emph{ist gleich} $\left(\dfrac{n}{m}\right)$\emph{, wenn von den beiden
ungeraden Zahlen} $m, n$ \emph{wenigstens eine von der Form}
$4k+1$ \emph{ist, und} $\left(\dfrac{m}{n}\right)$ \emph{ist entgegengesetzt
zu} $\left(\dfrac{n}{m}\right)$\emph{, wenn beide Zahlen von der
Form} $4k+3$ \emph{sind.}

Dieser berühmte Satz ist unter dem Namen des \emph{Reciprocitätsgesetzes}
bekannt. Der hier gegebene Beweis rührt von
Eisenstein her. Man kann mit seiner Hülfe und nach 5. und
6. den Werth des Symbols $\left(\dfrac{m}{n}\right)$ sehr schnell ermitteln, indem
\NFolio{1}{444}man so verfährt, als ob es sich um die Bestimmung des grössten
gemeinschaftlichen Theilers von $m$ und $n$ handelte.

Aus 8. und 9. ergiebt sich noch ein letzter Satz, der gilt, wenn
$n$ und $n'$ zwei positive ungerade zu $m$ theilerfremde Zahlen sind:
\[10.\quad \left(\frac{m}{n}\right)\left(\frac{m}{n'}\right) = \left(\frac{m}{nn'}\right).\]

Seine Richtigkeit ergiebt sich, wenn $m$ ungerade und positiv
ist auf Grund der Congruenz
\Weq{}{7}{(n-1)(n'-1) = (nn'-1) - (n-1) - (n'-1) \equiv 0 \pmod{4},}
wenn man auf beide Seiten von 10. die Formel 9. und dann 8.
anwendet, und wenn $m$ gerade oder negativ ist, aus 4. und 6.

Nach diesen Sätzen kann man $\left(\dfrac{m}{n}\right)$ auf ein Product von
Werthen $\left(\dfrac{q}{p}\right)$ zurückführen, worin $p, q$ Primzahlen sind. Die
Berechnung von $\left(\dfrac{m}{n}\right)$ geschieht aber leichter nach 9. ohne diese
Zerlegung.

Wir wollen nun noch eine andere Bedeutung des Symbols
$\left(\dfrac{m}{p}\right)$ kennen lernen, für den Fall, dass $p$ eine ungerade Primzahl
ist, durch die ursprünglich das Symbol von Legendre eingeführt
ist.

Wenn wir alle durch $p$ nicht theilbaren ganzen Zahlen $x$
ins Quadrat erheben und die Reste der Division durch $p$ aufsuchen,
so erhalten wir im Ganzen nur $\dfrac{p-1}{2}$ verschiedene
Reste; denn erstens geben die Quadrate congruenter Zahlen dieselben
Reste, und zweitens geben die Quadrate entgegengesetzter
Zahlen auch dieselben Reste. Wir bekommen also gewiss alle
Reste, wenn wir die $\dfrac{p-1}{2}$ Zahlen $\nu$
\[(\nu)\qquad 1,\ 2,\ 3\cdots\frac{p-1}{2}\]
ins Quadrat erheben. Auf der anderen Seite ergeben auch die
Quadrate dieser Zahlen $\nu$ lauter verschiedene Reste; denn es
kann, wenn $\nu$ und $\nu'$ verschiedene von ihnen sind, niemals
\[\nu^2 - \nu'^2 = (\nu - \nu')(\nu + \nu')\]
\NFolio{1}{445}durch $p$ theilbar sein, weil sowohl $\nu - \nu'$ als $\nu + \nu'$ kleiner als
$p$ ist. Unter den Zahlen
\Weq{}{$s$}{1, 2, 3 \ldots p - 1}
kommt also die Hälfte unter den Resten von $x^2$ vor, die Hälfte
nicht. Die ersteren Zahlen und alle mit ihnen nach $p$ congruenten
heissen die \Example{131}\emph{quadratischen Reste von $p$}, die anderen die
\emph{quadratischen Nichtreste von $p$}.

Wenn nun $m$ quadratischer Rest ist, so ist die Congruenz
\[x^2 \equiv m \pmod{p}\]
möglich, und aus 7. und 8. folgt
\[\left(\frac{m}{p}\right) = \left(\frac{x^2}{p}\right) = \left(\frac{x}{p}\right)^2 = +1.\]

Es ist also $\left(\dfrac{m}{p}\right) = +1$, wenn $m$ quadratischer Rest von
$p$ ist.

Es ist aber in \Go{\Here-s-1-135}{\S.\,135}, 1. der Satz ausgesprochen, dass, wenn
für $m$ die Reihe der Zahlen $1, 2, \ldots p-1$ gesetzt wird,
$\left(\dfrac{m}{p}\right)$ ebenso oft das positive wie das negative
Zeichen hat, und daraus ersieht man, dass das negative Zeichen gilt,
wenn $m$ quadratischer Nichtrest ist, es folgt also:

11. \emph{Ist $p$ eine ungerade Primzahl und $m$ durch $p$
nicht theilbar, so ist $\left(\dfrac{m}{p}\right) = +1$ oder $= -1$,
je nachdem $m$ quadratischer Rest oder quadratischer Nichtrest von
$p$ ist.}

Darin sind alle Hauptsätze über die quadratischen Reste
enthalten, z.\,B. der Satz:

Das Product zweier quadratischer Reste oder zweier Nichtreste
ist ein Rest; das Product aus einem Rest und einem Nichtrest ist
ein Nichtrest.

\UnitStart{c-1-13}{1}{Abschnitt 13. Die Galois’sche Theorie.}{Band I, Abschnitt 13}
\NextFolio{1}{447}\BookHead{Drittes Buch.}{Algebraische Grössen.}
\NextFolio{1}{449}\ChapterHead{Dreizehnter Abschnitt.}{Die Galois'sche Theorie.}
\WSec{1}{139}{Der Körperbegriff.}{Der Körperbegriff.}
Ein System von Zahlen wird ein \emph{Zahlkörper} genannt, wenn es so in sich vollendet und abgeschlossen ist, dass die vier fundamentalen Rechenoperationen (die vier Species), die \emph{Addition}, die \emph{Subtraction}, die \emph{Multiplication} und die \emph{Division}, ausgeführt mit irgend welchen Zahlen des Systems, ausgenommen die Division durch Null, immer auf Zahlen führen, die demselben System angehören. Dieser Begriff, der eine Eintheilung der Zahlenarten nach einem natürlichen Gesichtspunkte giebt, ist von Dedekind eingeführt (Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 2. Aufl. 1871, \S.\,159). Er ist für die Algebra von der grössten Bedeutung, und es ist nicht gleichgültig, dafür einen bezeichnenden und ausdrucksvollen Namen zu haben. Das Wort \emph{Zahlkörper} ist von Dedekind nach zahlreichen Analogien gebildet, in denen das Wort Körper (corpus, corps) in ähnlicher Weise eine Vereinigung von zusammengehörigen Dingen, der eine gewisse Vollständigkeit zukommt, bedeutet.

Der Begriff des Zahlkörpers kann erweitert und auf alle Grössen übertragen werden, mit denen nach den Regeln der vier Species gerechnet werden kann; insbesondere also auf rationale Functionen irgend welcher Veränderlichen.

Wir nennen also einen Functionenkörper ein System von Functionen von einer oder mehreren Veränderlichen von der Beschaffenheit, dass in diesem System die Rechnungen mit den vier Species unbegrenzt ausgeführt werden können und immer auf eine bestimmte Function desselben Systems führen (immer mit Ausnahme der Division durch Null). Die Veränderlichen
\NFolio{1}{450}können ganz von einander unabhängig sein; es ist aber auch der Fall nicht ausgeschlossen, dass gewisse Beziehungen zwischen ihnen festgesetzt sind, die beim Rechnen zu berücksichtigen sind.

Eine Function eines Functionenkörpers gilt nur dann als Null, wenn sie identisch, d.\,h. für alle in Betracht kommenden Werthe der Veränderlichen, verschwindet.

Da wir vorläufig unsere Betrachtungen nicht einschränken wollen, so werden wir jetzt von \Example{86}\emph{Körpern} schlechtweg sprechen, und die Objecte, mit denen die Rechnungen auszuführen sind, die sowohl Zahlen als Functionen sein können, als \emph{Grössen} oder auch als die \emph{Elemente} des Körpers bezeichnen\footnote{Vgl. des Verfassers Abhandlung: „Die allgemeinen Grundlagen der Galois'schen Gleichungstheorie.“ Mathematische Annalen, Bd.~43.}.

Ein \emph{Körper} ist dann also ein System von Grössen von der Vollständigkeit, dass in ihm die Grössen addirt, subtrahirt, multiplicirt und dividirt werden können.

Wenn alle Grössen eines Körpers in einem zweiten Körper enthalten sind, so heisst der erste Körper ein \emph{Theiler} des zweiten.

Ist $\Omega$ ein Theiler von $\Omega'$, so werden wir auch sagen, $\Omega'$ \emph{ist ein Körper über} $\Omega$.

Streng genommen, bildet die einzige Zahl „Null“ für sich einen Körper. Diesen wollen wir aber der Kürze wegen ein- für\Sic{1x102} allemal ausnehmen.

Dann ist das nächstliegende Beispiel eines Körpers der \emph{Inbegriff aller rationalen Zahlen}.

Dieser Körper ist ein Theiler von jedem anderen Körper; denn jeder Körper enthält wenigstens eine von Null verschiedene Grösse $\omega$, also auch den Quotienten $\omega:\omega=1$, d.\,h. die Zahl 1, also auch, da alle ganzen Zahlen durch Addition und Subtraction von Einern entstehen, alle ganzen Zahlen; und aus den ganzen Zahlen kann man wieder durch Division alle Brüche ableiten.

Andere Beispiele von Zahlkörpern sind: der Inbegriff aller complexen Zahlen von der Form $x+yi$, worin $i=\sqrt{-1}$, $x$ und $y$ alle rationalen Zahlen bedeuten; ferner der Inbegriff aller (rationalen und irrationalen) \emph{reellen Zahlen}, oder der Inbegriff aller überhaupt existirenden complexen Zahlen $x+yi$.

Als Beispiel eines Functionenkörpers mag der Inbegriff aller ganzen und gebrochenen rationalen Functionen einer Veränderlichen
\NFolio{1}{451}(mit Einschluss der Constanten) dienen, wobei man die constanten Coëfficienten auf einen beliebigen Zahlkörper, etwa auf den der rationalen Zahlen beschränken oder auch ganz unbeschränkt annehmen kann.

Wir wollen hier nicht weiter die Beispiele häufen, da die genaue Untersuchung von Körpern besonderer Art eine der Hauptaufgaben unserer späteren Ausführungen sein wird.

\WSec{1}{140}{\Example{5}Adjunction.}{Adjunction.}
Wenn einem Körper irgend welcher Grössen, den wir mit $\Omega$ bezeichnen wollen, irgend eine Grösse $\alpha$ hinzugefügt wird, die nicht in ihm enthalten ist, so entsteht ein neues Grössensystem
\[\Omega,\ \alpha,\]
das aber kein Körper sein wird; um daraus einen Körper abzuleiten, muss man alle Grössen hinzufügen, die sich durch die Verbindung von $\alpha$ mit den Zahlen von $\Omega$ mittelst der Grundrechnungsarten ableiten lassen. So erhält man einen erweiterten Körper $\Omega'$, der zugleich $\alpha$ und $\Omega$ enthält, und der durch $\alpha$ und $\Omega$ völlig bestimmt ist. Wir wollen ihn den Körper $\Omega, \alpha$ nennen.

Dies Hinzufügen einer neuen Grösse $\alpha$ zu einem Körper $\Omega$ heisst \emph{Adjungiren}, und man sagt, der Körper $\Omega'$ entsteht aus $\Omega$ durch \emph{Adjunction von} $\alpha$.

Zu $\Omega'$ kann man wieder eine Grösse $\alpha'$ adjungiren, und erhält einen dritten Körper $\Omega''$, der dann $\Omega$, $\alpha$ und $\alpha'$ enthält u.\,s.\,f. Man kann aber gleichzeitig zwei oder mehrere Zahlen zu $\Omega$ adjungiren, und erhält so denselben Körper $\Omega''$, wenn man gleichzeitig $\alpha$ und $\alpha'$ dem $\Omega$ adjungirt. Man kann auch einem Körper einen zweiten Körper adjungiren und erhält so einen Körper, der zugleich die Zahlen der beiden Körper enthält. In dem obigen Beispiel würde man durch Adjunction des Körpers $\Omega, \alpha'$ zu dem Körper $\Omega' = \Omega, \alpha$ wieder denselben Körper $\Omega''$ erhalten.

Adjungirt man einem Körper einen seiner Theile, so entsteht kein neuer Körper.

So erhält man z.\,B., wenn man zum Körper der rationalen Zahlen, der mit $\mathfrak{R}$ bezeichnet sein mag, die Zahl $i=\sqrt{-1}$
\NFolio{1}{452}adjungirt, den Körper der complexen Zahlen $x+yi$, mit rationalen $x, y$, den wir $\mathfrak{J}$ nennen wollen. Durch Adjunction einer Variablen $u$ zum Körper $\mathfrak{R}$ erhält man den Körper, der aus allen ganzen und gebrochenen rationalen Functionen von $u$ mit rationalen Coëfficienten besteht, durch Adjunction von $u$ und $i$ zu $\mathfrak{R}$ den Körper der rationalen Functionen von $u$, deren Coëfficienten Zahlen in $\mathfrak{J}$ sind u.\,s.\,f.

Es sei schliesslich noch bemerkt, dass ein \emph{Körper} von Grössen vielfach auch, nach Kronecker's Vorgang, ein \Example{132}\emph{Rationalitätsbereich} genannt wird. Es ist bisweilen nützlich, den Ausdruck Rationalitätsbereich für einen Körper dann zu brauchen, wenn damit ausgedrückt werden soll, dass bei einer bestimmten Aufgabe die Grössen dieses Körpers als bekannt oder rational betrachtet werden sollen.

\WSec{1}{141}{Functionen in einem Körper.}{Functionen in einem Körper.}
Wir haben oft Veranlassung, ganze rationale Functionen einer Veränderlichen $x$
\Weq{e-1-141-1}{1}{f(x) = a_0 x^m + a_1 x^{m-1} + \cdots + a_{m-1} x + a_m}
zu betrachten, deren Coëfficienten einem bestimmten Körper $\Omega$ angehören, und die wir \emph{in $\Omega$ enthaltene Functionen}, oder kurz \emph{Functionen in} $\Omega$ nennen wollen. Sie sind nicht zu verwechseln mit Functionen, die etwa dem Körper $\Omega$ \emph{angehören}, wenn $\Omega$ ein Functionenkörper ist.

Im dritten Abschnitt haben wir gesehen, dass, wenn die Coëfficienten $a_0, a_1 \ldots a_m$ bestimmte Zahlenwerthe haben, $m$ Wurzeln $\alpha_1, \alpha_2 \ldots \alpha_m$ von $f(x)$ existiren, die gleichfalls bestimmte Zahlenwerthe haben, unter denen aber mehrere einander gleiche vorkommen, wenn die Discriminante $\Delta(a)$ der Function \Go{\Here-e-1-141-1}{(1)} verschwindet. Sind die Coëfficienten $a$ von $f(x)$ unabhängige Variable, so giebt es für jedes bestimmte Werthsystem der $a$ ein bestimmtes Werthsystem der $\alpha$ und die $\alpha$ ändern sich stetig mit den $a$ (\Go{\Here-s-1-40}{\S.\,40}). So lange wir also die Veränderung der $a$ auf ein hinlänglich enges Gebiet beschränken, in dem solche Werthe nicht vorkommen, für welche die Discriminante $\Delta(a)$ verschwindet, so sind die $m$ Grössen $\alpha$ als Functionen der $a$ vollständig bestimmt und von einander unterschieden, wenn der Werth einer jeden von ihnen für irgend ein bestimmtes Werthsystem der $a$ gegeben ist.

\NFolio{1}{453}Sind die $a$ nicht unabhängige Veränderliche, sondern selbst wieder Functionen von anderen Veränderlichen, so bleibt alles dies gültig, so lange nur die Aenderungen der $a$ nach der Stetigkeit erfolgen.

Wir können also hiernach in allen diesen Fällen von den $m$ Wurzeln einer Gleichung $m^{\text{ten}}$ Grades sprechen, die als Zahlen oder als algebraische Functionen ihrer Coëfficienten aufzufassen sind.

Wenn nun $\Omega$ ein beliebiger Körper und $f(x)$ eine Function in $\Omega$ ist, so sind zwei Fälle möglich.

Die Function $f(x)$ ist entweder zerlegbar oder nicht zerlegbar in Factoren niedrigeren Grades, deren Coëfficienten dem Körper $\Omega$ angehören. Im ersten Falle heisst die Function $f(x)$ \emph{reducibel}, im zweiten \emph{irreducibel} in $\Omega$. Man spricht bisweilen auch, wenn der Körper $\Omega$ als bekannt und feststehend betrachtet werden kann, wenn es z.\,B. der Körper der rationalen Zahlen ist, schlechtweg von reducibeln oder irreducibeln Functionen, ohne die Bezeichnung „im Körper $\Omega$“ ausdrücklich hinzuzufügen. Dass aber an sich die genaue Präcisirung des Körpers, auf den sich die Reducibilität bezieht, oder der als Rationalitätsbereich betrachtet wird, sehr wesentlich ist, ergiebt sich aus folgenden Bemerkungen.

Eine lineare Function ist selbstverständlich in jedem Körper irreducibel. Multiplicirt man mehrere Functionen der Form \Go{\Here-e-1-141-1}{(1)} mit einander, so entsteht eine Function derselben Form, die aber dann natürlich reducibel ist, da sie wieder in die Factoren zerlegt werden kann, aus denen sie entstanden ist.

Eine Function $f(x)$, die in $\Omega$ irreducibel ist, kann in einem erweiterten Körper $\Omega'$, der aus $\Omega$ durch irgend eine Adjunction entsteht, reducibel werden; so wird jede Function $f(x)$ reducibel in dem Körper $\Omega'$, der aus $\Omega$ durch Adjunction einer Wurzel $\alpha$ von $f(x) = 0$ entsteht; denn es kann von $f(x)$ ein linearer Factor $x - \alpha$ abgesondert werden. In dem Körper, der aus \emph{allen} Zahlen besteht, ist jede Function mit Zahlencoëfficienten reducibel.

I. \emph{Eine irreducible Function $f(x)$ kann mit einer anderen Function $F(x)$, deren Coëfficienten demselben Körper angehören, keinen gemeinsamen Theiler haben, wenn nicht $F(x)$ durch $f(x)$ theilbar ist.}

\NFolio{1}{454}Dieser Satz, der uns in der Folge noch sehr wichtige Dienste leisten wird, ist fast selbstverständlich; denn der grösste gemeinschaftliche Theiler zweier Functionen $F(x)$ und $f(x)$ lässt sich durch rationale Rechnung finden, und ist daher auch in $\Omega$ enthalten. Da nun aber $f(x)$ keinen in $\Omega$ enthaltenen Theiler hat als sich selbst oder eine Constante (d.\,h. eine in $\Omega$ enthaltene Grösse), so muss also dieser grösste gemeinschaftliche Theiler entweder eine Constante oder $f(x)$ selbst sein.

Es folgt aus diesem Satz, dass eine irreducible Function niemals mehrfache Factoren haben kann; denn sie müsste sonst mit ihrer Ableitung $f'(x)$ einen gemeinsamen Theiler haben; also müsste $f'(x)$ durch $f(x)$ theilbar sein, was unmöglich ist, da der Grad von $f'(x)$ niedriger ist als der von $f(x)$.

Wir können dem Satze I auch den folgenden Ausdruck geben:

II. \emph{Ist $f(x)$ irreducibel, und verschwindet $F(x)$ für eine Wurzel von $f(x) = 0$, so verschwindet es auch für alle anderen Wurzeln von $f(x) = 0$.}

Insbesondere können wir daraus schliessen:

III. \emph{Ist $F(x)$ von niedrigerem Grade als die irreducible Function $f(x)$, und verschwindet $F(x)$ für eine Wurzel von $f(x)$, so muss $F(x)$ identisch verschwinden, d.\,h. alle Coëfficienten von $F(x)$ müssen Null sein}.

Auch ganze rationale Functionen von mehreren Variablen, $f(x, y, z \ldots)$, deren Coëfficienten dem Körper $\Omega$ angehören, heissen Functionen in $\Omega$. Auch diese werden als \emph{reducible} und \emph{irreducible} Functionen bezeichnet, je nachdem sie zerlegbar oder nicht zerlegbar sind in mehrere Factoren, die selbst Functionen in $\Omega$ sind, und wenigstens einige der Variablen $x, y, z \ldots$ wirklich enthalten.

Hier ist aber auf einen Unterschied aufmerksam zu machen.

Unter den Functionen von mehr als einer unabhängigen Veränderlichen giebt es solche, die überhaupt nicht in Factoren niedrigeren Grades, die rational von den Veränderlichen abhängen, zerlegbar sind, und wieder andere, die zwar zerlegbar sind, aber nur in solche Factoren, deren Coëfficienten nicht in $\Omega$ enthalten sind, und endlich drittens Functionen, die in mehrere Functionen in $\Omega$ zerlegbar sind; nur die letztere Art werden wir reducibel in $\Omega$ nennen, während die der zweiten Art als \emph{zerlegbare},
\NFolio{1}{455}die der ersten Art als \emph{unzerlegbare Functionen} bezeichnet werden. Ist z.\,B. $\Omega$ der Körper der rationalen Zahlen, so ist $x^2 - y^2 = (x - y)(x + y)$ reducibel in $\Omega$. Die Function $x^2 - 2y^2$ ist zwar in die Factoren $x + y\sqrt{2}, x - y\sqrt{2}$ zerlegbar, aber diese Factoren sind nicht Functionen in $\Omega$. Die Function $x^2 + y^2 + 1$ endlich ist überhaupt nicht zerlegbar. Eine in einem Körper $\Omega$ irreducible, aber zerlegbare Function wird in einem erweiterten Körper reducibel.

Die fundamentalen Sätze über irreducible Functionen haben wir in \Go{\Here-s-1-51}{\S.\,51} kennen gelernt. Bei jenen Ausführungen war zwar zunächst, dem dortigen Standpunkte entsprechend, der Körper aller Zahlen als Rationalitätsbereich vorausgesetzt, in dem der Unterschied zwischen unzerlegbaren und irreducibeln Functionen wegfällt. Benutzt ist aber immer nur die Reducibilität oder Irreducibilität einer Function, und die besondere Natur des Körpers $\Omega$ kommt nicht in Betracht. So ist also darin der Beweis des Satzes enthalten:

IV. \emph{Eine reducible Function in $\Omega$ kann nur auf eine Art in irreducible Factoren zerlegt werden, wenn man rationale Functionen, die sich nur durch einen constanten Factor unterscheiden, als nicht verschieden betrachtet}.

\WSec{1}{142}{Algebraische Körper.}{Algebraische Körper.}
Ist $\Omega$ ein beliebiger Körper, und $F(x)$ eine Function in $\Omega$, so heisst die Gleichung
\Weq{e-1-142-1}{1}{F(x) = 0}
eine \emph{Gleichung in} $\Omega$. Diese Gleichung heisst reducibel oder irreducibel, je nachdem die Function $F(x)$ reducibel oder irreducibel ist. Durch Adjunction einer Wurzel $\alpha$ einer solchen Gleichung zu $\Omega$ entsteht (wenn $\alpha$ nicht selbst schon zu $\Omega$ gehört) ein neuer Körper $\Omega'$, den wir einen \emph{algebraischen Körper} „\emph{über}“ $\Omega$ oder auch, wenn Zweifel über die Bedeutung ausgeschlossen sind, kurz, einen \emph{algebraischen Körper} nennen wollen. Wir brauchen für einen solchen Körper das Zeichen
\[\Omega(\alpha).\]

\NFolio{1}{456}Sind $\beta, \gamma \ldots$ Wurzeln von anderen Gleichungen in $\Omega$ oder auch andere Wurzeln derselben Gleichung, so erhalten wir durch gleichzeitige Adjunction von $\alpha, \beta, \gamma \ldots$ gleichfalls algebraische Körper über $\Omega$, die wir mit
\[\Omega(\alpha, \beta, \gamma \ldots)\]
bezeichnen. Wir werden gleich sehen, dass diese Erweiterung des Begriffes algebraischer Körper nur eine scheinbare ist, und bleiben also zunächst bei der Adjunction \emph{einer} Grösse $\alpha$, also bei der Betrachtung von $\Omega(\alpha)$ stehen.

Die Gleichung \Go{\Here-e-1-142-1}{(1)}, deren Wurzel $\alpha$ ist, kann reducibel sein. Unter den irreducibeln Factoren von $F(x)$ ist aber wenigstens einer, der für $x = \alpha$ verschwindet, den wir mit $f(x)$ bezeichnen wollen; diese Function $f(x)$ ist, wenn wir den Coëfficienten der höchsten Potenz von $x$ gleich 1 annehmen, völlig bestimmt, weil nach dem vorigen Paragraphen $x = \alpha$ nicht die Wurzel von zwei verschiedenen irreducibeln Gleichungen sein kann.

Die Gleichung $f(x) = 0$ hat also die Form
\Weq{}{2}{x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a_{n-1}x + a_n = 0,}
worin $a_1, a_2 \ldots a_n$ Grössen in $\Omega$ sind. Ist $n$ der Grad dieser Gleichung, so nennen wir $n$ auch den \emph{Grad des Körpers} $\Omega(\alpha)$.

Alle Grössen $\Theta$ des Körpers $\Omega(\alpha)$ lassen sich ableiten durch Addition, Subtraction, Multiplication und Division aus $\alpha$ und aus Zahlen in $\Omega$; sie lassen sich also darstellen als rationale Functionen von $\alpha$ mit Coëfficienten in $\Omega$, oder in der Form
\Weq{}{3}{\Theta = \dfrac{\chi(\alpha)}{\psi(\alpha)},}
worin $\chi(x)$ und $\psi(x)$ Functionen in $\Omega$ sind. Da aber $\psi(\alpha)$ von Null verschieden sein muss, so ist $\psi(x)$ nicht durch $f(x)$ theilbar, und da $f(x)$ irreducibel angenommen ist, so ist $\psi(x)$ relativ prim zu $f(x)$.

Danach können wir nach \Go{\Here-s-1-6}{\S.\,6}, Satz II die Functionen $Q(x)$, $\varphi(x)$ in $\Omega$, und zwar $\varphi(x)$ höchstens vom Grade $n - 1$, so bestimmen, dass
\Weq{}{4}{Q(x) f(x) + \varphi(x) \psi(x) = \chi(x)}
wird, und wenn wir also hierin $x = \alpha$ setzen, so dass $f(\alpha) = 0$ wird, so folgt
\Weq{}{5}{\dfrac{\chi(\alpha)}{\psi(\alpha)} = \varphi(\alpha).}

\NFolio{1}{457}Bezeichnen wir die Coëfficienten von $\varphi(x)$, die, wie wir gesehen haben, Grössen in $\Omega$ sind, mit $c_0, c_1 \ldots c_{n-1}$, so kann also jede Grösse $\Theta$ in $\Omega(\alpha)$ in der Form dargestellt werden:
\[\Theta = c_0 + c_1\alpha + c_2\alpha^2 + \cdots + c_{n-1}\alpha^{n-1}.\]

Diese Darstellung ist nur auf \emph{eine Art} möglich; denn ist gleichzeitig
\Weq{}{6}{\Theta = c_0' + c_1'\alpha + c_2'\alpha^2 + \cdots + c_{n-1}'\alpha^{n-1},}
so verschwindet die Function $(n-1)^{\text{ten}}$ Grades
\[c_0 - c_0' + (c_1 - c_1')x + (c_2 - c_2')x^2 + \cdots + (c_{n-1} - c_{n-1}')x^{n-1}\]
für $x = \alpha$. Das ist aber nach dem Satz III des vorigen Paragraphen nur möglich, wenn
\[c_0 = c_0', \quad c_1 = c_1', \ldots c_{n-1} = c_{n-1}'\]
ist.

Wenn wir die Grössen des Körpers $\Omega$ als die gegebenen, seine Grössen als rational, den Körper $\Omega(\alpha)$ als den daraus abgeleiteten betrachten, so bezeichnen wir eine rationale Function in $\Omega$ auch kurz als eine \emph{rationale Function}, und können demnach auch sagen:

\emph{Der Körper $\Omega(\alpha)$ besteht aus allen rationalen Functionen von $\alpha$.}

\WSec{1}{143}{Gleichzeitige Adjunction mehrerer algebraischer Grössen.}{Gleichzeitige Adjunction mehrerer algebraischer Grössen.}
Einer genaueren Untersuchung des Körpers $\Omega(\alpha)$ schicken wir einen allgemeinen, sehr einfachen, aber doch folgereichen Satz voraus.

1. \emph{Sind $\Phi_1(x,y,z\ldots)$, $\Phi_2(x,y,z\ldots)$, $\Phi_3(x,y,z\ldots)\ldots$ ganze rationale Functionen der Veränderlichen $x,y,z\ldots$ mit beliebigen Coëfficienten, die in keiner der Functionen alle zugleich verschwinden, so kann man für die Veränderlichen auf unendlich viele Arten solche rationale Zahlwerthe setzen, dass keine der Functionen $\Phi_1, \Phi_2, \Phi_3\ldots$ verschwindet.}

\NFolio{1}{458}Der Satz ist zunächst evident, wenn die Functionen $\Phi_1, \Phi_2, \Phi_3\ldots$ nur von einer Veränderlichen abhängen; denn dann giebt es überhaupt nur eine endliche Anzahl von Zahlwerthen für diese Veränderliche, wofür eine dieser Functionen Null wird.

Dann aber können wir die Richtigkeit des Satzes für Functionen von $n+1$ Veränderlichen leicht einsehen, falls wir ihn für Functionen von $n$ Veränderlichen als bewiesen betrachten. Denn ordnen wir die Functionen nach der $(n+1)^{\text{ten}}$ Veränderlichen $t$, so können wir für die übrigen $n$ Veränderlichen nach Voraussetzung solche rationale Werthe setzen, dass in keiner der Functionen alle Coëfficienten der Potenzen von $t$ verschwinden; dann haben wir Functionen der einen Veränderlichen $t$ und können für diese einen solchen rationalen Werth setzen, dass keine der Functionen verschwindet. Damit ist also der Satz allgemein bewiesen.

Es soll jetzt zunächst nachgewiesen werden, dass man die gleichzeitige Adjunction \emph{mehrerer} algebraischen Grössen durch die Adjunction \emph{einer einzigen} ersetzen kann, mit anderen Worten, dass jeder Körper $\Omega(\alpha, \beta, \gamma\ldots)$ angesehen werden kann als ein Körper $\Omega(\alpha)$.

Es seien also $\alpha, \beta, \gamma\ldots$ algebraische Grössen in beliebiger Anzahl und
\Weq{e-1-143-1}{1}{A(x) = 0, \quad B(x) = 0, \quad C(x) = 0\ldots}
Gleichungen in $\Omega$, deren Wurzeln $x=\alpha$, $x=\beta$, $x=\gamma\ldots$ sind. Keine dieser Gleichungen soll eine mehrfache Wurzel haben, eine Voraussetzung, durch die die Allgemeinheit nicht beschränkt wird.

Wir haben im vorigen Paragraphen gesehen, dass sich jede Grösse eines Körpers $\Omega(\alpha)$ als \emph{ganze rationale Function} in $\Omega$ von $\alpha$ darstellen lässt. Setzen wir in diesem Satze an Stelle des Körpers $\Omega$ den Körper $\Omega(\beta, \gamma\ldots)$, so folgt, dass jede Zahl in $\Omega(\alpha, \beta, \gamma\ldots)$ als ganze rationale Function von $\alpha$ mit Coëfficienten aus $\Omega(\beta, \gamma\ldots)$ dargestellt werden kann; und wenn wir dieselbe Schlussweise in Beziehung auf die Coëfficienten wiederholen, so ergiebt sich:

2. \emph{Jede Grösse des Körpers $\Omega(\alpha, \beta, \gamma\ldots)$ kann als ganze rationale Function in $\Omega$ von $\alpha, \beta, \gamma\ldots$ dargestellt werden.}

\NFolio{1}{459}Wir bilden eine lineare Function der $\alpha, \beta, \gamma \ldots$
\[\xi = x\alpha + y\beta + z\gamma + \cdots,\]
und beachten, dass jede der Gleichungen \Go{\Here-e-1-143-1}{(1)} nicht nur eine,
sondern mehrere Wurzeln hat, deren Zahl gleich dem Grade der
Gleichung ist. Ist also $\alpha', \beta', \gamma' \ldots$ irgend eine von
$\alpha, \beta, \gamma \ldots$ verschiedene Combination von je einer Wurzel von jeder der Gleichungen \Go{\Here-e-1-143-1}{(1)}, so setzen wir:
\[\xi' = x\alpha' + y\beta' + z\gamma' + \ldots\]
und bilden auf die gleiche Weise $\xi'', \xi''' \ldots$. Die Anzahl der so
gebildeten Grössen $\xi$ ist, wenn $a$ der Grad von $A(x)$, $b$ der
Grad von $B(x)$, $c$ der Grad von $C(x)$ ist u.\,s.\,f.,
\[m = abc \ldots\]

Die Differenzen $\xi - \xi'$, $\xi - \xi''$, $\xi' - \xi'' \ldots$ sind lineare
Functionen von $x, y, z \ldots$ und keine von ihnen ist identisch
Null, da wir angenommen haben, dass keine der Gleichungen \Go{\Here-e-1-143-1}{(1)}
gleiche Wurzeln habe. Nach dem Satz 1 können wir also für
$x, y, z \ldots$ solche \emph{rationale Zahlen} setzen, dass keine von
diesen Differenzen verschwindet, dass also die $m$ Werthe $\xi, \xi', \xi'' \ldots$
alle von einander verschieden sind.

Nun ist jede rationale Function, die in Bezug auf die Wurzeln
jeder der Gleichungen \Go{\Here-e-1-143-1}{(1)} symmetrisch ist, rational durch die
Coëfficienten dieser Gleichungen ausdrückbar, d.\,h. es ist eine
Zahl in $\Omega$. Dazu gehören auch die Coëfficienten der Function
$m^{\text{ten}}$ Grades von $t$:
\Weq{}{2}{F(t) = (t - \xi)(t - \xi')(t - \xi'') \ldots,}
und $F(t) = 0$ ist also eine Gleichung in $\Omega$, die keine gleichen
Wurzeln hat, und deren eine Wurzel $\xi$ ist.

Ist ferner $\Theta$ eine Grösse in $\Omega(\alpha, \beta, \gamma \ldots)$, also eine ganze
rationale Function von $\alpha, \beta, \gamma \ldots$, und bezeichnen wir mit
$\Theta', \Theta'' \ldots$ die Grössen, die aus dieser rationalen Function
hervorgehen, wenn die Variablen durch $\alpha', \beta', \gamma' \ldots$ oder
$\alpha'', \beta'', \gamma'' \ldots$ u.\,s.\,f. ersetzt werden, so ist
\[F(t) \left( \frac{\Theta}{t - \xi} + \frac{\Theta'}{t - \xi'} + \frac{\Theta''}{t - \xi''} + \cdots \right) = \psi(t)\]
als symmetrische Function der $\alpha$ und der $\beta \ldots$ eine ganze
rationale Function $(m-1)^{\text{ten}}$ Grades von $t$ in $\Omega$, und wenn
man $t = \xi$ setzt, so folgt
\Weq{}{3}{\Folio{1}{460}\Theta = \frac{\psi(\xi)}{F'(\xi)},}
und $\Theta$ ist also in $\Omega(\xi)$ enthalten. Da umgekehrt auch jede
Grösse in $\Omega(\xi)$ zugleich in $\Omega(\alpha, \beta, \gamma \dots)$ enthalten ist, so sind
beide Körper identisch, d.\,h. es ist
\[\Omega(\xi) = \Omega(\alpha, \beta, \gamma \dots).\]

Damit ist aber unsere Behauptung erwiesen.

\WSec{1}{144}{Primitive und imprimitive Körper.}{Primitive und imprimitive Körper.}
Nach dem zuletzt bewiesenen Satze beschränken wir uns
jetzt auf die Betrachtung algebraischer Körper $\Omega(\alpha)$, worin $\alpha$
die Wurzel einer Gleichung in $\Omega$ ist. Diese Gleichung möge,
von mehrfachen Factoren befreit, mit
\Weq{}{1}{F(x) = 0}
bezeichnet und vom Grade $m$ sein. Ihre Wurzeln seien
\Weq{e-1-144-2}{2}{\alpha, \alpha_1, \alpha_2 \dots \alpha_{m-1}.}

Es kann $F(x)$ in $\Omega$ reducibel sein; dann wird es einen und
nur einen \emph{irreducibeln Factor} $f(x)$ von $F(x)$ geben, so
dass $\alpha$ eine Wurzel der Gleichung
\Weq{e-1-144-3}{3}{f(x) = 0}
ist. Der Grad von $f(x)$ sei $n$ und die Wurzeln von \Go{\Here-e-1-144-3}{(3)}, die alle
unter den Wurzeln \Go{\Here-e-1-144-2}{(2)} enthalten sind, seien
\Weq{e-1-144-4}{4}{\alpha, \alpha_1, \alpha_2 \dots \alpha_{n-1}.}

Der Grad des Körpers $\Omega(\alpha)$ ist dann nach der in \Go{\Here-s-1-142}{\S.\,142}
gemachten Festsetzung gleichfalls $n$.

Jede der Grössen \Go{\Here-e-1-144-4}{(4)} giebt zu einem algebraischen Körper
Anlass, und so entstehen die Körper
\Weq{}{5}{\Omega(\alpha), \Omega(\alpha_1) \dots \Omega(\alpha_{n-1}),}
die wir die mit $\Omega(\alpha)$ \emph{conjugirten Körper} nennen. Es kann
sein, dass diese Körper alle oder theilweise identisch sind, sie
können aber auch alle von einander verschieden sein, wovon
später Näheres.

Nach \Go{\Here-s-1-142}{\S.\,142} erhalten wir jede Grösse $\Theta$ in $\Omega(\alpha)$, wenn wir
in einer ganzen rationalen Function $\chi(t)$ in $\Omega$, höchstens vom
Grade $(n-1)$, für die Variable $t$ die Zahl $\alpha$ setzen.

\NFolio{1}{461}Setzen wir für $t$ in $\chi(t)$ die verschiedenen Grössen \Go{\Here-e-1-144-4}{(4)}, so
erhalten wir $n$ Grössen, eine aus jedem der \Example{21}conjugirten Körper
\Weq{}{6}{\Theta = \chi(\alpha),\ \Theta_1 = \chi(\alpha_1) \ldots \Theta_{n-1} = \chi(\alpha_{n-1}),}
und diese heissen die \emph{mit $\Theta$ conjugirten Grössen}.

Jede symmetrische Function dieser Grössen ist zugleich eine
symmetrische Function der Wurzeln der Gleichung \Go{\Here-e-1-144-3}{(3)}, und mithin in
$\Omega$ enthalten.

Unter diesen symmetrischen Functionen wollen wir zwei, die
häufig vorkommen, durch besondere Namen und Bezeichnungen
hervorheben; es ist die Summe
\Weq{}{7}{S(\Theta) = \Theta + \Theta_1 + \Theta_2 + \cdots + \Theta_{n-1},}
die wir die \Example{144}\emph{Spur} von $\Theta$ nennen, und das Product
\Weq{}{8}{N(\Theta) = \Theta \Theta_1 \Theta_2 \ldots \Theta_{n-1},}
das die \emph{Norm} von $\Theta$ heisst. Conjugirte Zahlen haben hiernach
dieselben Spuren und Normen.

Das Product
\Weq{}{9}{(t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n-1}) = \Phi(t)}
ist eine ganze rationale Function $n^{\text{ten}}$ Grades von $t$ in
$\Omega$ und ihre Wurzeln sind $\Theta$ und die mit $\Theta$
conjugirten Grössen. Daraus ergiebt sich der Satz:

1. \emph{Jede Grösse in $\Omega(\alpha)$ ist Wurzel einer
Gleichung $n^{\text{ten}}$ Grades in $\Omega$, deren übrige Wurzeln
die mit $\Theta$ conjugirten Grössen sind.}

Die Berechnung der Function $\Phi(t)$ aus $f(x)$ ist nichts
Anderes als die von einem anderen Gesichtspunkte im vierten und
sechsten Abschnitt betrachtete \emph{Tschirnhausen-Transformation}.

Wir haben nun die Function $\Phi(t)$ auf ihre Irreducibilität zu
untersuchen.

Wenn die Function $\Phi(t)$ reducibel ist, so hat sie einen
irreducibeln Factor $\varphi(t)$, in dem wir den Coëfficienten der
höchsten Potenz von $t$ gleich 1 annehmen können, und jeder solche
Factor verschwindet wenigstens für einen der Werthe $\Theta,\Br 
\Theta_1 \ldots\Br  \Theta_{n-1}$.

Es sei also
\[\varphi(\Theta) = \varphi[\chi(\alpha)] = 0,\]
d.\,h. die Gleichungen $\varphi[\chi(x)] = 0$ und $f(x) = 0$ haben
eine gemeinsame Wurzel. Da aber $f(x)$ irreducibel vorausgesetzt
ist, so muss $\varphi[\chi(x)]$ nach dem Theorem II, \Go{\Here-s-1-141}{\S.\,141} für alle Wurzeln
\NFolio{1}{462}$\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{n-1}$ von $f(x) = 0$ verschwinden, d.\,h. es ist
\[\varphi(\Theta) = 0,\quad \varphi(\Theta_1) = 0,\quad \varphi(\Theta_2) = 0 \ldots \varphi(\Theta_{n-1}) = 0.\]

Wenn also die mit $\Theta$ conjugirten Werthe alle von einander
verschieden sind, so ist $\varphi(t)$ mit $\Phi(t)$ identisch, d.\,h.
$\Phi(t)$ ist irreducibel. Sind aber unter den mit $\Theta$
conjugirten Werthen nur $n_1$ von einander verschiedene vorhanden,
etwa $\Theta,\Br  \Theta_1,\Br  \Theta_2 \ldots\Br  \Theta_{n_1-1}$, so ist
\Weq{}{10}{\varphi(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n_1-1}),}
und jeder andere irreducibele Factor von $\Phi(t)$ ist, da er
wenigstens für einen der conjugirten Werthe $\Theta$ und folglich
für alle verschwinden muss, mit $\varphi(t)$ identisch. Es ist also
$\Phi(t)$ eine Potenz von $\varphi(t)$, etwa
\Weq{}{11}{\Phi(t) = \varphi(t)^{n_2}}
und
\Weq{}{12}{n = n_1 n_2.}

Daraus ergiebt sich also der Satz:

2. \emph{Die Function $\Phi(t)$ ist entweder irreducibel oder sie
ist eine Potenz einer irreducibeln Function. Die $n$ mit einer Zahl
in $\Omega(\alpha)$ conjugirten Zahlen sind entweder alle von
einander verschieden, oder sie zerfallen in $n_1$ Systeme von je
$n_2$ unter einander gleichen Zahlen. Im ersten Falle ist $\Phi(t)$
irreducibel, im zweiten die $n_2^{\text{te}}$ Potenz einer
irreducibeln Function $n_1^{\text{ten}}$ Grades in $\Omega$.}

Eine Grösse $\Theta$ in $\Omega(\alpha)$, die von allen ihren
conjugirten Zahlen verschieden ist, und die also einer
irreducibeln Gleichung $n^{\text{ten}}$ Grades genügt, heisst eine
\Example{127}\emph{primitive Grösse des Körpers}. Nach dem Satz \Go{\Here-s-1-143}{\S.\,143}, 1. lassen sich
unendlich viele solche primitive Grössen bestimmen, sogar so, dass
die Coëfficienten von $\Theta = \chi(\alpha)$ rationale Zahlen sind.
Man braucht nur über die Coëfficienten von $\chi$ so zu verfügen,
dass unter den conjugirten Grössen $\chi(\alpha)$ keine gleichen
vorkommen.

3. \emph{Jede Grösse $\omega$ des Körpers $\Omega(\alpha)$ kann
rational durch eine beliebige primitive Grösse $\Theta$ des Körpers
ausgedrückt werden.}

Denn sind $\omega,\Br  \omega_1,\Br  \omega_2 \ldots\Br  \omega_{n-1}$ die zu
$\omega$ conjugirten Zahlen, ebenso $\Theta,\Br  \Theta_1,\Br  \Theta_2
\ldots\Br  \Theta_{n-1}$ die zu $\Theta$ conjugirten und
\[\Folio{1}{463}\Phi(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n-1}),\]
so ist
\[\Phi(t) \left( \frac{\omega}{t - \Theta} + \frac{\omega_1}{t - \Theta_1} + \cdots + \frac{\omega_{n-1}}{t - \Theta_{n-1}} \right) = \Psi(t)\]
eine ganze rationale Function $n - 1^{\text{ten}}$ Grades von $t$,
deren Coëfficienten Zahlen in $\Omega$ sind, und daraus ergiebt
sich, wenn man $t = \Theta$ setzt,
\[\omega = \frac{\Psi(\Theta)}{\Phi'(\Theta)},\]
worin $\Phi'(\Theta)$ von Null verschieden ist.

\emph{Es ist hiernach der Körper $\Omega(\Theta)$ mit dem Körper
$\Omega(\alpha)$ identisch.}

4. \emph{Ist $\Theta$ nicht primitiv, so kann nicht jede Grösse
in $\Omega(\alpha)$ rational durch $\Theta$ ausgedrückt werden. Der
Körper $\Omega(\Theta)$ ist ein \Example{157}Theiler des Körpers $\Omega(\alpha)$
und der Grad von $\Omega(\Theta)$ ist ein Theiler des Grades von
$\Omega(\alpha)$.}

Denn jede Zahl des Körpers $\Omega(\Theta)$ genügt einer Gleichung
in $\Omega$ vom Grade $n_1$, wenn $n_1$ ein Theiler von $n$ und
kleiner als $n$ ist. Also kann eine primitive Grösse des Körpers
$\Omega(\alpha)$, die einer irreducibeln Gleichung $n^{\text{ten}}$
Grades genügt, nicht in $\Omega(\Theta)$ enthalten sein.

\emph{Der Körper $\Omega(\alpha)$ heisst primitiv, wenn er ausser den
Grössen in $\Omega$ keine imprimitiven Grössen enthält, imprimitiv,
wenn er noch andere imprimitive Grössen enthält.}

Aus dieser Definition ergiebt sich zunächst, dass ein Körper,
dessen Grad eine Primzahl ist, nothwendig primitiv ist; denn eine
imprimitive Grösse $\Theta$ in $\Omega(\alpha)$ genügt einer
Gleichung, deren Grad ein von $n$ verschiedener Theiler des Grades
$n$ von $\Omega(\alpha)$ ist. Wenn dieser Theiler gleich 1 ist, so
ist $\Theta$ in $\Omega$ enthalten.

Wir wollen jetzt noch einige der wichtigsten Eigenschaften der
imprimitiven Körper kennen lernen.

Hat $\Omega(\alpha)$ einen von $\Omega$ verschiedenen Theiler
$\Omega'$, der seinerseits $\Omega$ als Theiler enthält (ist also
$\Omega'$ Körper über $\Omega$), und ist $\beta$ eine Grösse, die
dem Körper $\Omega'$, aber nicht $\Omega$ angehört, so ist der
Körper $\Omega(\beta)$ ein algebraischer Körper über $\Omega$ und
zugleich ein Theiler von $\Omega'$ und von $\Omega(\alpha)$, und
nach dem, was wir vorhin
\NFolio{1}{464}bewiesen haben, ist der Grad $n_1$ des Körpers $\Omega(\beta)$ ein
Theiler von $n$. Ist nun durch $\Omega(\beta)$ der Körper $\Omega'$
nicht erschöpft, so nehmen wir eine Grösse $\gamma$ in $\Omega'$,
aber nicht in $\Omega(\beta)$; dann ist der Körper $\Omega(\beta,
\gamma)$ ein Theiler von $\Omega'$ und von $\Omega(\alpha)$ und hat
seinerseits $\Omega(\beta)$ zum Theiler. Der Grad von $\Omega(\beta,
\gamma)$ ist also grösser als der von $\Omega(\beta)$ und kleiner
als der von $\Omega(\alpha)$. Ist damit $\Omega'$ noch nicht
erschöpft, so fahren wir so fort, müssen aber endlich zum Abschluss
kommen, da die Grade der Körper $\Omega(\beta),\Br  \Omega(\beta,
\gamma) \ldots$ immer wachsen und doch kleiner als $n$ bleiben.
Daraus folgt:

5. \emph{Jeder Theiler von $\Omega(\alpha)$, der den Körper
$\Omega$ enthält, ist ein algebraischer Körper $\Omega(\beta)$ über
$\Omega$. Der Grad von $\Omega(\beta)$ ist ein Theiler des Grades
von $\Omega(\alpha)$, und wenn beide Körper den gleichen Grad haben,
so sind sie identisch.}

Wir können daher unsere Definition auch so fassen:

6. \emph{Ein algebraischer Körper über $\Omega$ ist primitiv,
wenn er ausser $\Omega$ und sich selbst keinen Körper über $\Omega$
zum Theiler hat.}

\WSec{1}{145}{\Example{107}Normalkörper. Galois'sche Resolvente.}{Normalkörper. Galois’sche Resolvente.}
Ist $\Omega(\alpha)$ ein algebraischer Körper, so sind die
conjugirten Körper
\[\Omega(\alpha), \Omega(\alpha_1) \ldots \Omega(\alpha_{m-1})
\Sic{1x103}\]
alle von gleichem Grade, und wenn also einer von ihnen im anderen
enthalten ist, so sind beide identisch.

Ein Körper, der mit allen seinen conjugirten Körpern identisch
ist, heisst ein \emph{Normalkörper}. In den Normalkörpern
herrschen viel einfachere Gesetze, und der grosse Fortschritt, den
die Algebra Galois verdankt, beruht im Wesentlichen
darauf, dass beliebige Körper auf Normalkörper zurückgeführt
werden. Die Normalkörper heissen daher auch \emph{Galois'sche
Körper}.

Wenn ein Körper $\mu^{\text{ten}}$ Grades $\Omega(\varrho)$ die
Eigenschaft hat, dass die zu $\varrho$ conjugirten Zahlen $\varrho_1,\Br 
\varrho_2 \ldots\Br  \varrho_{\mu-1}$ alle in $\Omega(\varrho)$
enthalten sind, so ist es ein Normalkörper; denn dann sind die
Körper $\Omega(\varrho_1),\Br  \Omega(\varrho_2) \ldots\Br 
\Omega(\varrho_{\mu-1})$ auch alle in $\Omega(\varrho)$ enthalten
und also alle mit $\Omega(\varrho)$ identisch.

\NFolio{1}{465}Wir wollen eine Gleichung eine \Example{106}\emph{Normalgleichung} nennen, wenn sie \emph{irreducibel ist, und die Eigenschaft hat, dass alle ihre Wurzeln rational (in $\Omega$) durch eine von ihnen ausgedrückt werden können}. Dann ist ein primitives Element eines Normalkörpers $\mu^{\text{ten}}$ Grades Wurzel einer Normalgleichung $\mu^{\text{ten}}$ Grades. Aber es gilt auch das Umgekehrte, dass nämlich, wenn $\varrho$ eine Wurzel einer Normalgleichung ist, $\Omega(\varrho)$ ein Normalkörper gleichen Grades ist. Denn ist $\varrho_0$ die Wurzel der Normalgleichung, durch die alle anderen rational ausgedrückt sind, so ist sicher $\Omega(\varrho_0)$ ein Normalkörper. Mit diesem ist aber $\Omega(\varrho)$ conjugirt und also identisch. Es folgt daraus noch, dass bei einer Normalgleichung jede Wurzel nicht nur durch eine bestimmte unter ihnen, \emph{sondern durch jede beliebige rational ausdrückbar ist}.

Man kann nun auf folgendem Wege beliebige algebraische Körper auf Normalkörper zurückführen.

Es sei
\Weq{e-1-145-1}{1}{F(x) = 0}
eine beliebige reducible oder irreducible Gleichung in $\Omega$ vom $m^{\text{ten}}$ Grade, von der wir nur voraussetzen wollen, \emph{dass sie keine mehrfachen Wurzeln habe}. Ihre Wurzeln seien
\Weq{e-1-145-2}{2}{\alpha,\ \alpha_1 \ldots \alpha_{m-1}.}

Man erhält daraus $m$ algebraische Körper
\Weq{e-1-145-3}{3}{\Omega(\alpha),\ \Omega(\alpha_1) \ldots \Omega(\alpha_{m-1}),}
und man kann offenbar die Function $F(x)$ so wählen, dass unter den Körpern \Go{\Here-e-1-145-3}{(3)} irgend welche gegebene algebraische Körper über $\Omega$ vorkommen. Wir nennen den aus allen Grössen \Go{\Here-e-1-145-2}{(2)}, d.\,h. aus allen Wurzeln der Gleichung \Go{\Here-e-1-145-1}{(1)} abgeleiteten Körper über $\Omega$
\Weq{}{4}{N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1})}
den \emph{Galois'schen Körper der Gleichung} $F(x) = 0$.

Ist $F(x)$ irreducibel, so sind die Körper \Go{\Here-e-1-145-3}{(3)} die mit $\Omega(\alpha)$ conjugirten Körper. In diesem Falle soll der Körper $N$ die \emph{Norm eines jeden der Körper} $\Omega(\alpha),\Br  \Omega(\alpha_1) \ldots\Br  \Omega(\alpha_{m-1})$ heissen.

Ist $\Omega(\alpha)$ ein Normalkörper, so ist er mit seiner Norm identisch. Im allgemeinen Falle ist nachzuweisen, \emph{dass $N$ ein Normalkörper} ist. Wir wählen ein primitives Element $\varrho$ des Körpers $N$ (nach \Go{\Here-s-1-143}{\S.\,143}) und können dann den Körper $N$ auch
\NFolio{1}{466}durch $\Omega(\varrho)$ bezeichnen. Ist $\mu$ der Grad von $N$, so genügt $\varrho$ einer irreducibeln Gleichung $\mu^{\text{ten}}$ Grades
\Weq{}{5}{g(t) = 0,}
von der zu zeigen ist, dass es eine Normalgleichung ist. Zu diesem Zweck bemerken wir zunächst, dass die eine Wurzel $\varrho$ dieser Gleichung eine rationale Function der $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ ist, weil sie in $N$ enthalten war. Setzen wir, um dies anzudeuten,
\[\varrho = \varrho(\alpha, \alpha_1 \ldots \alpha_{m-1}),\]
und bilden nun alle verschiedenen Anordnungen der Ziffern
\[0,\ 1,\ 2 \ldots m - 1,\]
deren Anzahl $\Pi(m)$ beträgt:
\Weq{e-1-145-6}{6}{(0, 1, 2 \ldots m - 1),\ (0', 1', 2' \ldots (m-1)'),\ (0'', 1'', 2'' \ldots (m-1)'')\,\ldots,}
worin die Ziffern mit einem, zwei etc. Accenten dieselben sind, wie die ohne Accent, nur in anderer Reihenfolge, und bilden hieraus die Functionen
\Weq{e-1-145-7}{7}{\varrho = \varrho(\alpha_0, \alpha_1 \ldots \alpha_{m-1}),\ \varrho' = \varrho(\alpha_{0'}, \alpha_{1'} \ldots \alpha_{(m-1)'}),\ \varrho'' = \varrho(\alpha_{0''}, \alpha_{1''} \ldots \alpha_{(m-1)''})\,\ldots,}
unbekümmert darum, ob darunter etwa unter einander gleiche vorkommen oder nicht.

Wenn wir in allen den Anordnungen \Go{\Here-e-1-145-6}{(6)} ein und dieselbe Vertauschung vornehmen, z.\,B. 0 mit 1, so ändert sich die Gesammtheit dieser Anordnungen nicht, sondern nur ihre Reihenfolge wird eine andere. Denn erstens kann durch eine solche Vertauschung nichts Anderes entstehen, als Anordnungen der Ziffern, und zweitens können nicht zwei verschiedene Anordnungen durch eine und dieselbe Vertauschung in dieselbe Anordnung übergehen.

Es werden also auch durch jede solche Vertauschung die Functionen \Go{\Here-e-1-145-7}{(7)} nur unter einander permutirt werden. Bilden wir also das Product
\[G(t) = (t - \varrho)\,(t - \varrho')\,(t - \varrho'')\,\ldots\]
für eine Veränderliche $t$, so bleiben seine Coëfficienten, die gewiss Functionen von $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ sind, ungeändert, wenn diese Grössen irgendwie permutirt werden; d.\,h. es sind symmetrische Functionen der Wurzeln der Function $F(x)$, und also ist $G(t)$ eine Function von $t$ in $\Omega$. Alle Wurzeln von $G(t)$ sind Grössen in $N$, da sie durch die $\alpha$ rational ausgedrückt sind.

\NFolio{1}{467}Nun haben $G(t)$ und $g(t)$ eine Wurzel gemein. Da aber $g(t)$ irreducibel ist, so muss $G(t)$ durch $g(t)$ theilbar sein; also sind auch alle Wurzeln von $g(t)$ in $N$ enthalten, d.\,h. $N$ ist ein Normalkörper, w.\,z.\,b.\,w.

Jede Gleichung $g(t) = 0$ heisst eine \Example{49}\emph{Galois'sche Resolvente} der Gleichung $F(x) = 0$, und eine Galois'sche Resolvente ist also durch folgende Bestimmung definirt:

\emph{Eine Gleichung $g(t) = 0$ ist eine Galois'sche Resolvente einer gegebenen Gleichung $F(x) = 0$ in $\Omega$, wenn 1) $g(t)$ irreducibel ist, wenn 2) alle Wurzeln von $F(x)$ rational durch eine Wurzel $\varrho$ von $g(t)$ ausdrückbar sind, und 3) eine Wurzel von $g(t)$ rational durch die Wurzeln von $F(x)$ ausdrückbar ist.}

Denn nach 2) ist $N$ in $\Omega(\varrho)$ enthalten, und nach 3) ist einer der mit $\Omega(\varrho)$ conjugirten Körper, $\Omega(\varrho_1)$, in $N$ enthalten. Die Grade von $N$ und $\Omega(\varrho)$ können also nicht verschieden sein und folglich ist $N = \Omega(\varrho)$.

\emph{Jede Galois'sche Resolvente ist eine Normalgleichung, und eine Normalgleichung ist ihre eigene Galois'sche Resolvente.}

\WSec{1}{146}{Die Substitutionen eines Normalkörpers.}{Die Substitutionen eines Normalkörpers.}
Es sei jetzt $\Omega(\varrho)$ ein Normalkörper $\mu^{\text{ten}}$ Grades und $\varrho$ eine seiner primitiven Zahlen, ferner
\Weq{e-1-146-1}{1}{g(t) = 0}
die irreducible Gleichung $\mu^{\text{ten}}$ Grades, deren eine Wurzel $t = \varrho$ ist. Die zu $\varrho$ conjugirten Elemente seien
\Weq{e-1-146-2}{2}{\varrho,\ \varrho_1,\ \varrho_2 \ldots \varrho_{\mu-1}.}

Da nach der Definition des Normalkörpers die Grössen \Go{\Here-e-1-146-2}{(2)} alle in $\Omega(\varrho)$ enthalten sind, so können wir $\Theta_1(t),\Br  \Theta_2(t) \ldots\Br  \Theta_{\mu-1}(t)$ als ganze rationale Functionen in $\Omega$, höchstens vom Grade $\mu - 1$, so bestimmen, dass
\Weq{e-1-146-3}{3}{\varrho_1 = \Theta_1(\varrho),\ \varrho_2 = \Theta_2(\varrho) \ldots \varrho_{\mu-1} = \Theta_{\mu-1}(\varrho)}
\NFolio{1}{468}wird. Ist $\omega$ eine beliebige Grösse in $\Omega(\varrho)$, so kann man die mit $\omega$ conjugirten Grössen so darstellen:
\Weq{}{4}{\omega = \varphi(\varrho),\ \omega_1 = \varphi(\varrho_1) \ldots \omega_{\mu-1} = \varphi(\varrho_{\mu-1}),}
worin $\varphi(t)$ eine rationale Function in $\Omega$ ist.

Da nun $g(t)$ irreducibel ist, so gilt der Satz \Go{\Here-s-1-141}{\S.\,141}, II, den wir jetzt so aussprechen:

1. \emph{Wenn eine rationale Function $\Phi(t)$ in $\Omega$ eine Wurzel mit $g(t)$ gemeinsam hat, so verschwinden alle conjugirten Grössen}
\[\Phi(\varrho),\ \Phi(\varrho_1) \ldots \Phi(\varrho_{\mu-1}).\]

Wenn in einer der Functionen $\Theta_k(\varrho)$, durch die nach \Go{\Here-e-1-146-3}{(3)} die Wurzeln von \Go{\Here-e-1-146-1}{(1)} ausgedrückt sind, $\varrho$ durch eine andere Wurzel $\varrho_h$ ersetzt wird, so entsteht daraus wieder eine der Wurzeln; denn ist
\[g[\Theta_k(\varrho)] = 0,\]
so ist nach 1. auch
\[g[\Theta_k(\varrho_h)] = 0,\]
und die Reihe der Grössen
\Weq{e-1-146-5}{5}{\varrho_h,\ \Theta_1(\varrho_h),\ \Theta_2(\varrho_h) \ldots \Theta_{\mu-1}(\varrho_h)}
stimmt, von der Anordnung abgesehen, mit der Reihe
\Weq{e-1-146-6}{6}{\varrho,\ \Theta_1(\varrho),\ \Theta_2(\varrho) \ldots \Theta_{\mu-1}(\varrho)}
überein. Dies wird erwiesen sein, wenn wir zeigen, dass in \Go{\Here-e-1-146-5}{(5)} keine zwei gleichen Werthe vorkommen. Bezeichnen wir der Uebereinstimmung halber mit $\Theta_0(\varrho)$ oder $\Theta(\varrho)$ die Wurzel $\varrho$ selbst, so folgt aus der Gleichheit zweier der Grössen \Go{\Here-e-1-146-5}{(5)}
\Weq{e-1-146-7}{7}{\Theta_i(\varrho_h) = \Theta_k(\varrho_h)}
nach dem Satze 1.
\Weq{e-1-146-8}{8}{\Theta_i(\varrho) = \Theta_k(\varrho),}
was aber, wenn $i$ von $k$ verschieden ist, nicht möglich ist. Also sind zugleich mit den Grössen \Go{\Here-e-1-146-6}{(6)} auch die Grössen \Go{\Here-e-1-146-5}{(5)} unter einander verschieden.

Wir können dies als Satz zusammenfassen:

2. \emph{Vertauscht man $\varrho$ mit $\varrho_h$, so geht zugleich jede mit $\varrho$ conjugirte Grösse in eine bestimmte andere über, und niemals zwei verschiedene in dieselbe.}

Wenn wir in allen Functionen von $\varrho$ statt $\varrho$ eine andere Wurzel $\varrho_a$ setzen, so führen wir eine \emph{Substitution} aus. Wir bezeichnen diese Substitution mit
\[\Folio{1}{469}\sigma_a = (\varrho, \varrho_a), \qquad a = 0, 1, 2 \ldots \mu - 1,\]
wobei unter $\sigma_0$ oder $\sigma$ die sogenannte \emph{identische Substitution} $(\varrho, \varrho)$ verstanden wird, die darin besteht, dass $\varrho$ durch sich selbst ersetzt wird, also alle Zahlen in $\Omega(\varrho)$ ungeändert bleiben.

Wenn wir in einer beliebigen der Wurzeln \Go{\Here-e-1-146-3}{(3)}
\[\varrho_h = \Theta_h(\varrho)\]
die Substitution $\sigma_a$ ausführen, so geht $\varrho_h$ in eine andere Wurzel $\varrho_k$ über, die bestimmt ist durch
\[\varrho_k = \Theta_h(\varrho_a) = \Theta_h \Theta_a(\varrho) = \Theta_k(\varrho).\]
Es ist also $\varrho_k$ dieselbe Function von $\varrho_a$, wie $\varrho_h$ von $\varrho$.

Eine beliebige Grösse $\omega = \varphi(\varrho)$ des Körpers $\Omega(\varrho)$ geht durch die Substitution $\sigma_a$ in $\omega_a = \varphi(\varrho_a)$ über. Drücken wir $\omega$ durch $\varrho_h$ und $\omega_a$ durch $\varrho_k$ aus:
\[\omega = \psi(\varrho_h), \qquad \omega_a = \psi(\varrho_k),\]
so sieht man, dass $\omega$ in $\omega_a$ übergeht durch die Substitution
\Weq{}{9}{\sigma_a = (\varrho_h, \varrho_k) = (\varrho_h, \Theta_h \Theta_a(\varrho)),}
und dies ist nur ein anderer Ausdruck für die Substitution $(\varrho, \varrho_a)$.

Hierin ist $\varrho_h$ eine beliebige Wurzel von $g(t)$ und das zugehörige $\varrho_k$ ist durch $\sigma_a$ bestimmt. Man kann aber bei gegebenem $\sigma_a$ auch $\varrho_k$ beliebig annehmen, und das zugehörige $\varrho_h$ bestimmen, indem man in $\Theta_h(\varrho_a)$ den Index $h$ die Werthe $0, 1, 2 \ldots \mu - 1$ durchlaufen lässt, wobei jede Wurzel $\varrho_k$ einmal zum Vorschein kommt. Also:

3. \emph{Jede Substitution $\sigma_a$ kann in der Form $(\varrho_h, \varrho_k)$ dargestellt werden, worin entweder $\varrho_h$ oder $\varrho_k$ eine beliebig gegebene der $\mu$ Wurzeln $\varrho$ ist, während die andere durch $\sigma_a$ völlig bestimmt ist.}

Die Anzahl aller von einander verschiedenen Substitutionen $\sigma_a$ ist also, die identische Substitution mit gerechnet, gleich dem Grade des Körpers $\Omega(\varrho)$, den wir oben schon mit $\mu$ bezeichnet haben. Jede dieser Substitutionen führt die Gesammtheit der Grössen des Körpers $\Omega(\varrho)$ in sich selbst über, so dass jede in eine bestimmte andere übergeht, und niemals zwei verschiedene Grössen in die gleiche [Formel\Sic{1x104} \Go{\Here-e-1-146-7}{(7)}, \Go{\Here-e-1-146-8}{(8)}].

Wir nennen daher die $\sigma_a$ \emph{die Substitutionen des Körpers} $\Omega(\varrho)$.

Wenn $\omega = \varphi(\varrho)$ im Körper $\Omega(\varrho)$ ungeändert bleibt, wenn $\varrho$ durch $\varrho_a$ ersetzt wird, wenn also
\[\Folio{1}{470}\varphi(\varrho) = \varphi(\varrho_a)\]
ist, so sagen wir, \emph{$\omega$ erlaubt oder gestattet die Substitution $(\varrho, \varrho_a)$ oder $\sigma_a$}.

Die Grössen $\omega$, die ausser der identischen Substitution keine Substitution $\sigma_a$ gestatten, sind die primitiven Elemente des Körpers $\Omega(\varrho)$.

4. \emph{Eine Grösse, die alle Substitutionen $\sigma_a$ gestattet, ist nothwendig ein Element von $\Omega$.}

Denn eine solche Grösse ist mit allen ihren conjugirten Grössen identisch, und genügt also nach \Go{\Here-s-1-144}{\S.\,144} einer Gleichung ersten Grades in $\Omega$.

\WSec{1}{147}{Zusammensetzung der Substitutionen.}{Zusammensetzung der Substitutionen.}
Wenn wir in irgend einer Function von $\varrho$ die Wurzel $\varrho$ zuerst durch $\varrho_a$ und dann $\varrho_a$ durch $\varrho_b$ ersetzen, so ist der Erfolg derselbe, als ob wir gleich von vornherein $\varrho$ mit $\varrho_b$ vertauscht hätten. Setzen wir also
\Weq{}{1}{\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho, \varrho_b),}
so ist es für das Ergebniss gleichgültig, ob wir in allen Zahlen des Körpers $\Omega(\varrho)$ zuerst die Substitution $\sigma$ und dann die Substitution $\sigma'$ ausführen, oder ob wir für einmal die Substitution $\sigma''$ machen.

1. \emph{Wir nennen daher $\sigma''$ aus $\sigma$ und $\sigma'$ componirt oder zusammengesetzt, und bezeichnen diese Beziehung durch die symbolische Gleichung}
\Weq{}{2}{\sigma \sigma' = \sigma''.}

Da wir nach dem Satz 3.\ des vorigen Paragraphen in der Bezeichnung einer Substitution $(\varrho_h, \varrho_k)$ das erste oder das zweite Element beliebig wählen können, so lassen sich $\varrho_a, \varrho_b$ so auswählen, dass $\sigma, \sigma'$ zwei beliebig gegebene unter den $\mu$ Substitutionen des Körpers $\Omega(\varrho)$ sind; $\sigma''$ ist aber dadurch völlig bestimmt. Ebenso ist aber auch, wenn $\sigma$ und $\sigma''$ gegeben sind, $\sigma'$ eindeutig bestimmt. Denn wählen wir $\varrho$ beliebig, so ist $\varrho_a$ durch $\sigma$ völlig bestimmt und $\varrho_b$ durch $\sigma''$, womit auch $\sigma' = (\varrho_a, \varrho_b)$ gegeben ist. Ist endlich $\sigma'$ und $\sigma''$ gegeben, so ist $\sigma$ eindeutig bestimmt, da zunächst $\varrho_b$ durch $\sigma''$ und dann $\varrho_a$ durch $\sigma'$ bestimmt ist. Wir haben daher:

\NFolio{1}{471}2. \emph{Von den durch die symbolische Gleichung $\sigma \sigma' = \sigma''$ verbundenen drei Substitutionen des Körpers $\Omega(\varrho)$ können irgend zwei beliebig gegeben sein, während die dritte dadurch eindeutig bestimmt ist.}

Wir haben die Composition der Substitutionen symbolisch durch das Zeichen der Multiplication ausgedrückt. Es ist hier aber wohl auf die Reihenfolge der Factoren oder Componenten zu achten, weil $\sigma \sigma'$ von $\sigma' \sigma$ verschieden sein kann; d.\,h. bei der die Composition ausdrückenden symbolischen Multiplication gilt nicht das commutative Gesetz der gewöhnlichen Multiplication; wohl aber gilt das sogenannte associative Gesetz, das sich in folgendem Satz ausspricht:

3. \emph{Sind $\sigma, \sigma', \sigma''$ irgend drei der $\mu$ Substitutionen des Körpers $\Omega(\varrho)$, so ist}
\Weq{}{3}{(\sigma \sigma') \sigma'' = \sigma (\sigma' \sigma'').}

Der Beweis ist sehr einfach; denn nach dem Satz 3., \Go{\Here-s-1-146}{\S.\,146} können wir $\varrho_a, \varrho_b, \varrho_c$ so bestimmen, dass
\Weq{}{4}{\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho_b, \varrho_c),}
und dann ist
\[\sigma \sigma' = (\varrho, \varrho_b), \qquad (\sigma \sigma') \sigma'' = (\varrho, \varrho_b)(\varrho_b, \varrho_c) = (\varrho, \varrho_c),\]
\[\Tight \sigma' \sigma'' = (\varrho_a, \varrho_c), \qquad \sigma (\sigma' \sigma'') = (\varrho, \varrho_a)(\varrho_a, \varrho_c) = (\varrho, \varrho_c).\]

Wir bezeichnen daher kurz die aus den drei Substitutionen $\sigma, \sigma', \sigma''$ zusammengesetzte Substitution mit
\[\sigma \sigma' \sigma'',\]
und können überhaupt aus beliebig vielen Componenten eine bestimmte Substitution
\[\sigma \sigma' \sigma'' \sigma''' \ldots\]
dadurch zusammensetzen, dass wir nach einander immer zwei benachbarte unter den Componenten zu einer einzigen Substitution vereinigen, bis das ganze symbolische Product sich auf eine einzige Substitution zusammengezogen hat. Denn wir können nach \Go{\Here-s-1-146}{\S.\,146}, 3.\ setzen
\[\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho_b, \varrho_c), \quad \sigma''' = (\varrho_c, \varrho_e),\]
und erhalten immer
\[(\varrho, \varrho_a)(\varrho_a, \varrho_b)(\varrho_b, \varrho_c)(\varrho_c, \varrho_e) = (\varrho, \varrho_e),\]
was offenbar auf eine beliebige Anzahl von Componenten ausgedehnt werden kann.

\NFolio{1}{472}Auf Grund der Eigenschaften 1., 2., 3.\ nennen wir die Gesammtheit der $\mu$ Substitutionen des Normalkörpers $\Omega(\varrho)$ eine \emph{Gruppe}, und zwar eine \emph{endliche Gruppe vom Grade} $\mu$. Sie heisst auch die \emph{Gruppe der Substitutionen des Körpers} $\Omega(\varrho)$.

Mit der allgemeinen Theorie der Gruppen werden wir uns in späteren Abschnitten eingehend beschäftigen.

\WSec{1}{148}{Permutationsgruppen.}{Permutationsgruppen.}
Im \Go{\Here-s-1-145}{\S.\,145} haben wir gesehen, wie man zu einer beliebigen Gleichung in $\Omega$ vom Grade $m$
\Weq{e-1-148-1}{1}{F(x) = 0,}
von der nur vorausgesetzt wird, dass sie keine gleichen Wurzeln hat, einen Normalkörper $\Omega(\varrho)$ bestimmen kann, dem alle Wurzeln von \Go{\Here-e-1-148-1}{(1)} angehören. Wenn also die Wurzeln von \Go{\Here-e-1-148-1}{(1)} mit
\Weq{}{2}{\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1}}
bezeichnet werden, so ist
\Weq{e-1-148-3}{3}{\alpha = \chi(\varrho), \quad \alpha_1 = \chi_1(\varrho), \ldots \alpha_{m-1} = \chi_{m-1}(\varrho),}
und die $\chi$ sind rationale Functionen in $\Omega$.

Setzen wir aber für $\varrho$ eine mit $\varrho$ conjugirte Grösse $\varrho_1$, führen wir also eine Substitution $\sigma = (\varrho, \varrho_1)$ aus, so geht jede Wurzel $\alpha$ in eine bestimmte andere über, und niemals zwei verschiedene in dieselbe; denn wenn
\[F(\alpha) = F[\chi(\varrho)] = 0\]
ist, so ist nach \Go{\Here-s-1-146}{\S.\,146}, 1:
\[F[\chi(\varrho_1)] = 0,\]
d.\,h. $\chi(\varrho_1)$ ist auch eine Wurzel der Gleichung \Go{\Here-e-1-148-1}{(1)}. Dass aber nicht zwei verschiedene Grössen des Körpers $\Omega(\varrho)$ durch eine Substitution $\sigma$ in die gleiche Grösse übergehen können, haben wir im \Go{\Here-s-1-146}{\S.\,146} schon allgemein gezeigt.

1. \emph{Eine Substitution $\sigma$ ruft also unter den Wurzeln $\alpha$ eine gewisse Permutation hervor, indem jeder der Indices $0, 1, 2 \ldots m-1$ durch einen bestimmten anderen ersetzt wird.}

\NFolio{1}{473}Dies führt uns also darauf, die Permutationen von $m$ Ziffern
\[0, 1, 2 \ldots m-1\]
und ihre Eigenschaften im Allgemeinen genauer zu studiren.

Geht die Ziffer 0 in $a_0$, 1 in $a_1$, 2 in $a_2$ u.\,s.\,f., $m-1$ in
$a_{m-1}$ über, so muss
\Weq{}{4}{a_0, a_1, a_2 \ldots a_{m-1}}
irgend eine andere Anordnung der Ziffern $0, 1, 2 \ldots m-1$ sein. Den
Uebergang von der einen zu der anderen Anordnung bezeichnen wir durch
ein Symbol, wie
\Weq{e-1-148-5}{5}{\pi_a = 
}
und nennen diesen Uebergang eine \emph{Permutation}.

Die Anzahl aller möglichen Permutationen von $m$ Elementen ist
\[\Pi(m) = 1\cdot 2\cdot 3 \ldots m,\]
worunter auch die \emph{identische Permutation}
\[%
,\]
die jedes Element an seiner Stelle lässt, mitgezählt ist.

Das Symbol \Go{\Here-e-1-148-5}{(5)} ändert seine Bedeutung nicht, wenn man die einzelnen
Paare
\[\begin{array}{ccccc}
0, & 1, & 2, & \ldots & m-1 \\
a_0, & a_1, & a_2, & \ldots & a_{m-1}
\end{array}\]
anders anordnet. Ist also
\[b_0, b_1, b_2 \ldots b_{m-1}\]
irgend eine Anordnung der Ziffern $0, 1, 2 \ldots m-1$, so können wir
für \Go{\Here-e-1-148-5}{(5)} auch setzen:
\Weq{e-1-148-6}{6}{\pi_a = %
,}
was mit \Go{\Here-e-1-148-5}{(5)} völlig gleichbedeutend ist.

Hieraus lässt sich der sehr wichtige Begriff der \emph{Zusammensetzung von
Permutationen} ableiten. Ersetzen wir einen Index $a$ durch einen Index
$b$, dann $b$ durch $c$, so ist der Erfolg derselbe, als wenn sogleich
$a$ durch $c$ ersetzt wird. Wenn wir also zwei Permutationen nach
einander ausführen, so ist das Ergebniss eine bestimmte Permutation,
die wir in folgender Weise darstellen können. Sind
\[\Folio{1}{474}\pi_a = %
\]
irgend zwei Permutationen, so können wir nach \Go{\Here-e-1-148-6}{(6)} die zweite auch so
schreiben:
\[\pi_b = %
,\]
und wenn wir also beide nach einander ausführen, zuerst $\pi_a$,
sodann $\pi_b$, so entsteht eine dritte Permutation, die wir aus
$\pi_a$ und $\pi_b$ zusammengesetzt (componirt) nennen und die wir als
symbolisches Product von $\pi_a$ und $\pi_b$ darstellen:
\Weq{e-1-148-7}{7}{\pi_a \pi_b = %
.}

Es ist bei dieser Zusammensetzung meist nicht die Vertauschung
gestattet, da $\pi_a \pi_b$ im Allgemeinen nicht mit $\pi_b \pi_a$
übereinstimmt. Aber es gilt das associative Princip, was sich in der
symbolischen Gleichung
\Weq{e-1-148-8}{8}{(\pi_a \pi_b)\pi_c = \pi_a(\pi_b \pi_c) = \pi_a \pi_b \pi_c}
ausspricht. Davon überzeugt man sich durch folgende einfache
Ueberlegung.

Wird irgend ein Index $p$ durch $\pi_a$ in $q$, dieser durch $\pi_b$
in $r$, und $r$ durch $\pi_c$ in $s$ verwandelt, so geht $p$ durch
$\pi_a \pi_b$ in $r$, und $q$ durch $\pi_b \pi_c$ in $s$ über; mithin
wird $p$ sowohl durch $(\pi_a \pi_b)\pi_c$ als durch
$\pi_a(\pi_b \pi_c)$ in $s$ verwandelt. Nichts anderes aber besagt die
Formel \Go{\Here-e-1-148-8}{(8)}.

Zu jeder Permutation $\pi_a$ giebt es eine bestimmte
\emph{entgegengesetzte} (inverse) Permutation, die darin besteht,
dass die durch $\pi_a$ hervorgerufene Veränderung wieder rückgängig
gemacht wird, die also, mit $\pi_a$ zusammengesetzt, die identische
Permutation hervorbringt. Wir bezeichnen diese Permutation mit
$\pi_a^{-1}$ und wir haben, wenn $\pi_a$ den Ausdruck \Go{\Here-e-1-148-5}{(5)} hat,
\Weq{}{9}{\pi_a^{-1} = \begin{pmatrix} a_0, & a_1 & \ldots & a_{m-1} \\ 0, & 1 & \ldots & m-1 \end{pmatrix}.}

Denn nach der Vorschrift der Zusammensetzung in \Go{\Here-e-1-148-7}{(7)} ist
\[\pi_a \pi_a^{-1} = \begin{pmatrix} 0, & 1 & \ldots & m-1 \\ 0, & 1 & \ldots & m-1 \end{pmatrix}.\]
Ebenso ist aber auch
\[\pi_a^{-1}\pi_a = \begin{pmatrix} a_0, & a_1 & \ldots & a_{m-1} \\ a_0, & a_1 & \ldots & a_{m-1} \end{pmatrix},\]
\NFolio{1}{475}was wieder die identische Permutation ist. \emph{Es ist also die zu
$\pi_a^{-1}$ entgegengesetzte Permutation wieder die ursprüngliche
Permutation $\pi_a$.}

Ist $\pi_a \pi_b = \pi_c$, so ist
\[\pi_c^{-1} = \pi_b^{-1} \pi_a^{-1},\]
denn es ist $\pi_a \pi_b \pi_b^{-1} \pi_a^{-1}$ die identische
Permutation.

Bezeichnen wir die identische Permutation mit $\pi_0$, so
ist also
\Weq{}{10}{\pi_a \pi_a^{-1} = \pi_a^{-1} \pi_a = \pi_0,}
und $\pi_0$ ist sich selbst entgegengesetzt (wodurch nicht
ausgeschlossen ist, dass es noch andere sich selbst entgegengesetzte
Permutationen giebt). Durch die Composition mit der identischen
Permutation wird keine andere Permutation geändert, also
\Weq{}{11}{\pi_0 \pi_a = \pi_a \pi_0 = \pi_a.}

2. \emph{Ist $\pi_c$ aus $\pi_a$ und $\pi_b$ zusammengesetzt, also}
\Weq{e-1-148-12}{12}{\pi_a \pi_b = \pi_c,}
\emph{so ist nicht nur $\pi_c$ aus $\pi_a$ und $\pi_b$, sondern
auch $\pi_a$ aus $\pi_b$ und $\pi_c$, und $\pi_b$ aus $\pi_a$ und
$\pi_c$ völlig und eindeutig bestimmt.}

Denn es folgt aus \Go{\Here-e-1-148-12}{(12)}
\Weq{}{13}{\pi_a = \pi_c \pi_b^{-1}, \quad \pi_b = \pi_a^{-1} \pi_c.}

3. {\itshape Ein aus der Gesammtheit aller $\Pi(m)$ Permutationen von
$m$ Elementen herausgegriffenes System
\[Q = \pi, \pi', \pi'', \pi''' \ldots,\]
das so in sich abgeschlossen und vollendet ist, dass je zwei und
folglich auch beliebig viele Permutationen von $Q$ durch
Zusammensetzung immer wieder eine Permutation desselben Systems
ergeben, \Example{117}heisst eine Permutationsgruppe. Unter dem Grad einer
Permutationsgruppe verstehen wir die Anzahl der Permutationen, die sie
enthält.}

Die Gesammtheit \emph{aller} $\Pi(m)$ Permutationen bildet eine solche
Gruppe. Ebenso ist die einzige identische Permutation eine Gruppe für
sich. Was zwischen diesen beiden extremen Fällen von Gruppen noch
liegen kann, das wird uns in den folgenden Abschnitten beschäftigen.

\NFolio{1}{476}Als einfaches Beispiel möge hier nur noch die \emph{Gruppe der cyklischen
Permutationen}, kurz die \Example{26}\emph{cyklische Gruppe}, angeführt werden, die man
erhält, wenn man in irgend einer Anordnung von Ziffern $(1, 2, 3
\ldots n)$ jede Ziffer durch die folgende und die letzte durch die
erste ersetzt, und wenn man diese Permutation so oft wiederholt, bis
man zu der ursprünglichen Anordnung zurückkommt. Der Grad der
cyklischen Gruppe ist gleich der Anzahl der Ziffern, z.\,B. bei drei
Ziffern:
\[\begin{pmatrix} 1, & 2, & 3 \\ 2, & 3, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 1, & 2, & 3 \\ 3, & 1, & 2 \end{pmatrix}, \quad
\begin{pmatrix} 1, & 2, & 3 \\ 1, & 2, & 3 \end{pmatrix}.\]

Es giebt besondere Gruppen, die uns später noch mehr beschäftigen
werden, die nur aus solchen Permutationen bestehen, bei deren
Zusammensetzung ausser den oben erwähnten auch noch das commutative
Gesetz gilt, bei denen also immer $\pi_1 \pi_2 = \pi_2 \pi_1$ ist, und
in Folge dessen die Analogie mit der Multiplication eine viel
vollständigere ist. Solche Gruppen, zu denen die cyklischen Gruppen
gehören, heissen \emph{commutative} oder
Abel'sche \emph{Gruppen}. Wenn die sämmtlichen Elemente einer
Permutationsgruppe $Q_1$ in einer Gruppe $Q$ enthalten sind, so heisst
$Q_1$ \emph{ein Theiler von $Q$, und $Q$ durch $Q_1$ theilbar}.

\WSec{1}{149}{Galois'sche Gruppe.}{Galois’sche Gruppe.}
Wenn wir in den Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br 
\alpha_{m-1}$ einer Gleichung $F(x) = 0$, wie sie durch \Go{\Here-e-1-148-3}{\S.\,148, (3)}
als Grössen des Normalkörpers $\Omega(\varrho)$ vom $\mu^{\text{ten}}$
Grade ausgedrückt sind, eine der $\mu$ Substitutionen $\sigma$ des
Normalkörpers ausführen, so vollzieht sich unter diesen Wurzeln eine
gewisse Permutation, wie schon oben gezeigt ist. Es entspricht also
jeder Substitution $\sigma$ eine gewisse Permutation $\pi$ der $m$
Ziffern $0, 1, 2 \ldots m-1$. Zwei \emph{verschiedene Substitutionen}
$\sigma_h, \sigma_k$ führen auch zu zwei \emph{verschiedenen Permutationen}
$\pi_h, \pi_k$.

Denn nach \Go{\Here-s-1-145}{\S.\,145} ist $\varrho$ eine rationale Function von $\alpha,\Br 
\alpha_1 \ldots\Br  \alpha_{m-1}$, die wir durch
\[\varrho = \Phi(\alpha, \alpha_1 \ldots \alpha_{m-1})\]
bezeichnen wollen. Wenn wir hierin
\[\alpha_s = \chi_s(\varrho)\]
setzen, so folgt
\Weq{}{1}{\varrho = \Phi[\chi(\varrho), \chi_1(\varrho) \ldots \chi_{m-1}(\varrho)],}
\NFolio{1}{477}und nach \Go{\Here-s-1-146}{\S.\,146}, 1. ist also für jeden Index $k$
\Weq{e-1-149-2}{2}{\varrho_k = \Phi[\chi(\varrho_k), \chi_1(\varrho_k) \ldots \chi_{m-1}(\varrho_k)].}

Wenn nun die Substitutionen $\sigma_h, \sigma_k$ dieselbe Permutation unter den $\alpha$ hervorrufen, so ist für jeden Index $s = 0, 1 \ldots m-1$
\[\chi_s(\varrho_h) = \chi_s(\varrho_k),\]
und daraus folgt nach \Go{\Here-e-1-149-2}{(2)}, dass auch $\sigma_h = \sigma_k$ sein muss.

Wird durch die Substitution $\sigma_h$ die Permutation $\pi_h$ unter den Wurzeln von $F(x) = 0$ hervorgerufen, so sagen wir, dass die \emph{Permutation $\pi_h$ der Substitution $\sigma_h$ entspricht}.

Jeder Substitution entspricht eine bestimmte Permutation, und die Anzahl dieser Permutationen ist also, die identische Permutation mitgerechnet, die der identischen Substitution entspricht, gleich $\mu$.

Wenn den Substitutionen $\sigma_h$ und $\sigma_k$ die Permutationen $\pi_h$ und $\pi_k$ entsprechen, so entspricht der zusammengesetzten Substitution $\sigma_h \sigma_k$ die zusammengesetzte Permutation $\pi_h \pi_k$. Denn die Permutationen sind das Ergebniss der entsprechenden Substitutionen auf gewisse Grössen des Körpers $\Omega(\varrho)$, und dabei ist es gleichgültig, ob wir zwei Substitutionen nach einander oder mit einem Male die aus beiden zusammengesetzte Substitution ausführen (nach \Go{\Here-s-1-147}{\S.\,147}). Wir haben also den Satz:

I. \emph{Es entsprechen den $\mu$ Substitutionen des Körpers $\Omega(\varrho)$}
\Weq{}{3}{\sigma, \sigma_1, \sigma_2 \ldots \sigma_{\mu-1},}
\emph{$\mu$ Permutationen von $m$ Ziffern}
\Weq{e-1-149-4}{4}{\pi, \pi_1, \pi_2 \ldots \pi_{\mu-1}}
\emph{in der Weise, dass der aus zwei Substitutionen zusammengesetzten Substitution die aus den entsprechenden Permutationen zusammengesetzte Permutation entspricht.}

Daraus folgt aber, dass die Permutationen \Go{\Here-e-1-149-4}{(4)} eine \emph{Gruppe} bilden. Wir bezeichnen diese Gruppe mit $P$ und nennen sie die \Example{48}\emph{Galois'sche Gruppe der Gleichung} $F(x) = 0$, oder auch die \emph{Galois'sche Gruppe eines jeden der Körper} $\Omega(\alpha),\Br  \Omega(\alpha_1) \ldots\Br  \Omega(\alpha_{m-1})$.

Diese Gruppe steht zu der Gruppe der Substitutionen des Körpers $\Omega(\varrho)$ in der durch den Satz I. ausgedrückten Beziehung, weshalb die beiden Gruppen \emph{isomorph} genannt werden.

\NFolio{1}{478}Um die charakteristischen Eigenschaften der Galois'schen Gruppe zu finden, haben wir nur die Sätze \Go{\Here-s-1-146}{\S.\,146}, 1. bis 4. etwas anders auszudrücken. Wir sagen von einer Function der $m$ Wurzeln, die bei irgend einer Permutation ungeändert bleibt, sie \emph{gestatte diese Permutation}, und erhalten so:

a) \emph{Jede rationale Gleichung in $\Omega$, die zwischen den $m$ Wurzeln von $F(x)$ besteht, bleibt richtig, wenn die Wurzeln irgend einer Permutation der Galois'schen Gruppe unterworfen werden.}

b) \emph{Jede rationale Function in $\Omega$ von den $m$ Wurzeln von $F(x)$, die sämmtliche Permutationen der Galois'schen Gruppe gestattet, ist eine Zahl in} $\Omega$.

Denn drücken wir die Wurzeln von $F(x)$ als rationale Functionen von $\varrho$ aus, so geht eine Function der Wurzeln $\alpha$ in eine Function $\varphi(\varrho)$ über. Hat man zuvor eine Permutation der Galois'schen Gruppe ausgeführt, so erhält man eine der conjugirten Zahlen $\varphi(\varrho_a)$, die aus $\varphi(\varrho)$ durch eine Substitution $\sigma_a = (\varrho, \varrho_a)$ entsteht. Ist nun $\varphi(\varrho) = 0$, so sind nach dem Satz \Go{\Here-s-1-146}{\S.\,146}, 1. auch alle conjugirten $\varphi(\varrho_a) = 0$, womit a) bewiesen ist; und sind die conjugirten Grössen $\varphi(\varrho_a)$ alle einander gleich, so ist ihr gemeinsamer Werth nach \Go{\Here-s-1-146}{\S.\,146}, 4. in $\Omega$ enthalten, wodurch b) bewiesen ist.

Zu a) b) kommt noch als Drittes:

c) \emph{Wenn irgend eine Permutation $\pi$ der Wurzeln von $F(x)$ auf alle rationalen Gleichungen in $\Omega$, die zwischen den Wurzeln bestehen, anwendbar ist, so gehört $\pi$ der Galois'schen Gruppe an, und die Galois'sche Gruppe kann daher auch erklärt werden als der Inbegriff aller Permutationen, die auf sämmtliche rationale Gleichungen zwischen den Wurzeln anwendbar sind}.

Denn nach \Go{\Here-s-1-143}{\S.\,143} kann man $\varrho$ als rationale (z.\,B. lineare) Function der $m$ Grössen $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ so annehmen, dass alle $\Pi(m)$ Werthe, die man durch die $\Pi(m)$ Permutationen der $\alpha$ daraus erhält, von einander verschieden sind. Ist dann $g(t) = 0$ die Galois'sche Resolvente von $F(x) = 0$, deren Wurzel dieses $\varrho$ ist, so ist
\[g(\varrho) = 0.\]

\NFolio{1}{479}Hierauf können wir, wenn $\varrho$ durch die Wurzeln $\alpha$ ausgedrückt ist, nach Voraussetzung die Permutation $\pi$ anwenden und erhalten also, wenn dadurch $\varrho$ in $\varrho_a$ übergeht, $g(\varrho_a) = 0$; d.\,h. $\varrho_a$ ist auch eine Wurzel der Resolvente, und die Permutation $\pi$ entspricht also einer Substitution $(\varrho, \varrho_a)$ des Körpers $\Omega(\varrho)$, d.\,h. $\pi$ gehört zur Galois'schen Gruppe.

Daraus schliessen wir noch auf folgenden wichtigen Satz:

d) \emph{Ist $P$ eine Gruppe von Permutationen der $m$ Wurzeln $\alpha$, der die Eigenschaften a) und b) zukommen, so ist $P$ die Galois'sche Gruppe der Gleichung $F(x) = 0$.}

Denn zunächst gehört nach c) jede Permutation von $P$ der Galois'schen Gruppe an, und $P$ ist also gewiss ein Theiler von dieser.

Wenn aber $P$ nur $\nu$ Permutationen umfasst, so mögen diese mit
\Weq{e-1-149-5}{5}{\pi_1, \pi_2 \ldots \pi_\nu}
bezeichnet sein. Wenden wir diese Permutationen auf $\varrho$ an, so möge sich ergeben:
\Weq{e-1-149-6}{6}{\varrho_1, \varrho_2 \ldots \varrho_\nu.}

Wenden wir eine der Permutationen \Go{\Here-e-1-149-5}{(5)}, etwa $\pi_k$, auf eine der Grössen \Go{\Here-e-1-149-6}{(6)}, etwa auf $\varrho_i$ an, so ist der Erfolg derselbe, als ob $\pi_i \pi_k$ auf $\varrho$ angewandt worden sei; das Ergebniss dieser Permutation soll $\varrho_i'$ sein. Nun liegt aber in der Voraussetzung, dass $P$ eine Gruppe sei, dass auch die componirte Permutation $\pi_i \pi_k$ zu $P$ gehört, dass also $\varrho_i'$ unter den Grössen \Go{\Here-e-1-149-6}{(6)} enthalten sei. Zugleich ist $\varrho_i'$ nach \Go{\Here-s-1-146}{\S.\,146}, 2. von $\varrho_h'$ verschieden, sobald $\varrho_i$ von $\varrho_h$ verschieden ist. Daraus folgt, dass die Grössen
\Weq{}{7}{\varrho_1', \varrho_2' \ldots \varrho_\nu'}
mit den Grössen \Go{\Here-e-1-149-6}{(6)}, von der Ordnung abgesehen, übereinstimmen.

Das Product
\[g'(t) = (t - \varrho_1)(t - \varrho_2) \ldots (t - \varrho_\nu)\]
bleibt also durch die Permutationen der Gruppe $P$ ungeändert, und ist folglich, da wir die Eigenschaft b) von $P$ voraussetzen, eine rationale Function von $t$ in $\Omega$. Zugleich ist $g'(t)$ ein Theiler von $g(t)$ und muss daher, da $g(t)$ irreducibel ist, mit $g(t)$ übereinstimmen, also ist $\nu$ nicht kleiner als der Grad der Galois'schen Gruppe und $P$ ist mit der Galois'schen Gruppe identisch.

\NFolio{1}{480}Wählen wir, wie oben, die Grösse $\varrho$ als rationale Function der $\alpha$ so, dass die $\Pi(m)$ durch die Permutationen der $\alpha$ sich ergebenden Grössen
\[\varrho, \varrho', \varrho'' \ldots\]
alle von einander verschieden sind, so ist
\[G(t) = (t - \varrho)(t - \varrho')(t - \varrho'') \ldots\]
eine Function in $\Omega$. Nun ist jede von den Grössen $\varrho, \varrho', \varrho'' \ldots$ eine primitive Grösse des Normalkörpers $N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1})$, und jede von ihnen ist also die Wurzel einer Galois'schen Resolvente $\mu^{\text{ten}}$ Grades. Je $\mu$ von diesen Grössen sind die Wurzeln von einer solchen Gleichung. Es muss also $G(t)$, was keine gleichen Wurzeln hat, in lauter irreducible Factoren $\mu^{\text{ten}}$ Grades zerfallen, und daraus ergiebt sich noch, \emph{dass $\mu$ ein Theiler von $\Pi(m)$ ist}. Zugleich ist $\mu$ der \emph{Grad der Galois'schen Gruppe} von $F(x)$.

Hat der Grad der Galois'schen Resolvente einer Gleichung $m^{\text{ten}}$ Grades den grössten Werth $\Pi(m)$, so sagen wir, mit einem von Kronecker herrührenden Ausdruck, die Gleichung hat keinen \Example{6}\emph{Affect}. Sie hat einen um so höheren Affect, je niedriger der Grad $\mu$ der Galois'schen Resolvente ist. Den Quotienten $\Pi(m) : \mu$, der immer eine ganze Zahl, höchstens gleich $\Pi(m)$ und mindestens gleich 1 sein muss, wollen wir den \emph{Grad des Affectes} nennen, der also bei einer Gleichung ohne Affect den Werth 1 hat. Wenn der Affect den möglichst hohen Grad $\Pi(m)$ hat, dann sind die Wurzeln der Gleichung selbst im Rationalitätsbereich $\Omega$ enthalten, die Gleichung also gelöst.

Wenn durch Adjunction einer algebraischen Grösse zu $\Omega$ die Galois'sche Resolvente reducibel wird, so entsteht eine neue Resolvente niedrigeren Grades, und der Grad des Affects der Gleichung $F(x) = 0$ vergrössert sich. Man nähert sich also dadurch der Lösung der Gleichung.

Die Galois'sche Auffassung der Aufgabe, eine Gleichung $F(x) = 0$ zu lösen, besteht darin, dass durch auf einander folgende Adjunction von algebraischen Grössen möglichst einfacher Art die Gruppe allmählich verkleinert oder der Affect erhöht werden soll, bis er seinen höchsten Grad erreicht hat.

\emph{Die allgemeine Gleichung $m^{\text{ten}}$ Grades hat in dem Körper $\Omega$, der aus den rationalen Functionen der Coëfficienten $a_1, a_2 \ldots a_m$ besteht, keinen Affect.}

\NFolio{1}{481}Denn die als unabhängige Variable betrachteten Coëfficienten
$a_1, a_2 \ldots a_m$ können auch dargestellt werden als die symmetrischen
Grundfunctionen der Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$.
Ist dann $g(t)$ ein rational durch die $a$ ausgedrückter, irreducibler Factor
von $G(t)$, der für $t = \varrho$ verschwindet, so erhält man, wenn man $a_i$
und $\varrho$ durch die $\alpha$ darstellt, in $g(\varrho) = 0$ eine identische
Gleichung. In dieser können aber die $\alpha$ beliebig permutirt werden,
wodurch sich die $a$ nicht ändern, während $\varrho$ in jede der Wurzeln
$\varrho, \varrho', \varrho'' \ldots$ von $G(t)$ übergehen kann. Es
verschwindet also $g(t)$ für alle Wurzeln von $G(t)$ und muss folglich mit
$G(t)$ übereinstimmen\footnote{Évariste Galois ist im Jahre 1832,
kaum 20jährig, im Duell gefallen. Die erste Andeutung über die Theorie, die
heute seinen Namen trägt, findet sich in einer 1830 im „Bulletin des sciences
mathém.“ von Férussac erschienenen Abhandlung „Analyse d'un mémoire sur la
résolution algébrique des équations“. Ausführlichere Mittheilungen enthält
der berühmte, am Vorabend seines Todes geschriebene Brief an Auguste
Chevalier, der in der „Revue encyclopédique“ vom September 1832
veröffentlicht ist. Erst im Jahre 1846 hat Liouville die sämmtlichen schon
veröffentlichten Arbeiten von Galois nebst einigen Untersuchungen aus dem
Nachlass, darunter die wichtigste „Mém. sur les conditions de résolubilité
des équations par radicaux“ in Bd.~XI seines Journals abdrucken lassen. Eine
deutsche Ausgabe von Maser ist 1889 erschienen (Berlin, bei Springer).
Interessante biographische Mittheilungen finden sich in der „Revue
encyclopédique“ vom September 1832, die Liouville nicht mit abgedruckt hat
und die auch in der deutschen Ausgabe fehlen. Von weiteren Schriften, die zum
Verständniss oder zur Weiterbildung der Galois'schen Theorie beigetragen
haben, seien noch erwähnt: J. A. Serret („Cours d'algèbre supérieure“,
II. Ausgabe, 1854, IV. 1879); Betti (Annali di scienze fisiche e matematiche
[1853]); C. Jordan, „Traité des substitutions“ (1870). E. Netto,
„Substitutionentheorie“ (Leipzig 1882).}.

\WSec{1}{150}{Transitive und intransitive Gruppen.}{Transitive und intransitive Gruppen.}
Aus der Galois'schen Gruppe $P$ können wir ein sehr
einfaches Kennzeichen dafür herleiten, ob die Gleichung $F(x) = 0$ reducibel
oder irreducibel ist.

Nehmen wir an, es sei $F(x)$ vom Grade $m$ reducibel und $f(x)$ ein Factor
von $F(x)$ in $\Omega$ vom Grade $n$ und $n < m$. Es mögen die Wurzeln von
$f(x)$
\Weq{e-1-150-1}{1}{\Folio{1}{482}\alpha, \alpha_1, \alpha_2 \ldots \alpha_{n-1}}
sein, die übrigen Wurzeln von $F(x)$
\Weq{e-1-150-2}{2}{\alpha_n, \alpha_{n+1} \ldots \alpha_{m-1}.}

Ist $\alpha'$ irgend eine der Grössen \Go{\Here-e-1-150-1}{(1)}, $\alpha''$ eine der Grössen \Go{\Here-e-1-150-2}{(2)},
so kann in der Gruppe $P$ keine Permutation vorkommen, durch die $\alpha'$ in
$\alpha''$ übergeführt wird; denn nach Voraussetzung ist
\[f(\alpha') = 0,\]
und wenn nun in $P$ eine Permutation vorkäme, durch die $\alpha'$ durch
$\alpha''$ ersetzt würde, so müsste wegen der Eigenschaft \Go{\Here-s-1-149}{\S.\,149}, a) auch
$f(\alpha'') = 0$ sein, was unserer Annahme widerspricht.

\emph{Es werden also durch die Permutationen von} $P$ \emph{die
Wurzeln \Go{\Here-e-1-150-1}{(1)} von} $f(x)$ \emph{nur unter einander permutirt.}

Wenn umgekehrt die Gruppe $P$ die Eigenschaft hat, dass ihre Permutationen
einen Theil der $m$ Wurzeln $\alpha$ wie das System \Go{\Here-e-1-150-1}{(1)} nur unter einander
vertauschen, so gestattet das Product
\[(x - \alpha)(x - \alpha_1) \ldots (x - \alpha_{n-1}) = f(x)\]
alle Permutationen von $P$, und ist also nach \Go{\Here-s-1-149}{\S.\,149}, b) in $\Omega$
enthalten; d.\,h. $F(x)$ ist reducibel.

Man nennt eine Permutationsgruppe \Example{165}\emph{transitiv}, wenn sie wenigstens
eine Permutation enthält, die ein beliebiges Element in ein beliebiges
anderes überführt; im entgegengesetzten Falle, wenn also die Elemente so in
zwei oder mehr Partien zerlegt werden können, dass durch keine Permutation
der Gruppe ein Element der einen Partie in ein Element der anderen übergeht,
heisst die Gruppe
\emph{intransitiv}. Demnach können wir das Bewiesene in dem Satze
zusammenfassen:

1. \emph{Die Gleichung $F(x) = 0$ ist reducibel oder irreducibel\Sic{1x105}, je
nachdem ihre Galois'sche Gruppe transitiv oder intransitiv ist.}

Wenn ein Theil der Elemente so zusammenhängt, dass durch Permutationen aus
$P$ jedes Element dieses Theiles in jedes andere übergehen kann, so nennen
wir die Elemente dieses Theiles \emph{transitiv verbunden}. Die
verschiedenen transitiv verbundenen Systeme, die durch alle Permutationen von
$P$ nur unter einander permutirt werden, heissen die \emph{Systeme der
Intransitivität}.

\NextFolio{1}{483}\WSec{1}{151}{Primitive und imprimitive Gruppen.}{Primitive und imprimitive Gruppen.}
Es sei jetzt $f(x) = 0$ eine irreducible Gleichung $n^{\text{ten}}$ Grades,
also ihre Galois'sche Gruppe $P$ transitiv. Die Wurzeln von $f(x)$ seien
\Weq{e-1-151-1}{1}{\alpha, \alpha_1, \alpha_2 \ldots \alpha_{n-1}.}

Wenn der Körper $\Omega(\alpha)$ imprimitiv ist (\Go{\Here-s-1-144}{\S.\,144}) und
$\Theta = \chi(\alpha)$ ein imprimitives Element, dessen conjugirte Werthe in
$s$ Systeme von je $r$ unter einander gleichen zerfallen, so dass
\[n = rs\]
und $r > 1$, $s < n$\Sic{1x106} ist, so lassen sich die Werthe \Go{\Here-e-1-151-1}{(1)} in $s$ Reihen von je
$r$ Elementen zerlegen, die wir mit
\Weq{e-1-151-2}{2}{\begin{array}{l}
A = \alpha, \alpha_1 \ldots \alpha_{r-1} \\
B = \beta, \beta_1 \ldots \beta_{r-1} \\
\cdots\cdots\cdots\cdots \\
S = \sigma, \sigma_1 \ldots \sigma_{r-1}
\end{array}}
bezeichnen wollen, so dass
\Weq{e-1-151-3}{3}{\begin{array}{l}
\Theta = \chi(\alpha) = \chi(\alpha_1) \ldots = \chi(\alpha_{r-1}) \\
\Theta_1 = \chi(\beta) = \chi(\beta_1) \ldots = \chi(\beta_{r-1}) \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\Theta_{s-1} = \chi(\sigma) = \chi(\sigma_1) \ldots = \chi(\sigma_{r-1})
\end{array}}
die conjugirten Werthe von $\Theta$ sind. Nach \Go{\Here-s-1-144}{\S.\,144} ist dann
\Weq{}{4}{(t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{s-1}) = \varphi(t)}
eine irreducible Function in $\Omega$ vom Grade $s$ in Bezug auf $t$, deren
Wurzeln die Werthe \Go{\Here-e-1-151-3}{(3)} sind.

Es ergiebt sich nun aus \Go{\Here-e-1-151-3}{(3)}, dass die Gruppe $P$ so beschaffen sein muss,
dass alle ihre Permutationen die Elemente der einzelnen Reihen $A, B \ldots
S$ nur unter einander vertauschen und ausserdem die ganzen Reihen $A, B
\ldots S$ mit einander vertauschen, so dass niemals an Stelle von zwei
Elementen einer Reihe zwei Elemente verschiedener Reihen treten. Denn wenn
etwa durch eine Permutation $\pi$ von $P$, $\alpha$ und $\alpha_1$ in $\beta$
und $\sigma$ übergeführt würden, so würde folgen, da man die Permutation
$\pi$ [nach a), \Go{\Here-s-1-149}{\S.\,149}] in der Gleichung $\chi(\alpha) = \chi(\alpha_1)$
ausführen darf, dass auch $\chi(\beta) = \chi(\sigma)$ sein müsste, was der
Annahme widerspricht,
\NFolio{1}{484}dass die Werthe \Go{\Here-e-1-151-3}{(3)} von einander verschieden sind.
Permutationsgruppen $P$, die diese Eigenschaft haben, dass nämlich
die permutirten Elemente sich so in Reihen $A, B \dots S$ von
gleich vielen Elementen zerlegen lassen, dass durch keine Permutation von $P$ zwei Elemente derselben Reihe in Elemente verschiedener Reihen übergehen, heissen \Example{71}\emph{imprimitiv}. Die einzelnen
Reihen $A, B \dots S$ heissen die \emph{Systeme der Imprimitivität}.
Permutationsgruppen, bei denen eine solche Zerlegung der Elemente nicht möglich ist, heissen \emph{primitive Gruppen}.

Es kann sehr wohl vorkommen, dass eine Gruppe in mehrfacher Art imprimitiv ist, dass sie ganz verschiedene Systeme
der Imprimitivität besitzt. So ist z.\,B. die Gruppe der cyklischen
Permutationen von sechs Elementen $(1, 2, 3, 4, 5, 6)$ in doppelter
Weise imprimitiv und hat die Systeme der Imprimitivität
\[A = 1, 3, 5, \quad B = 2, 4, 6\]
und
\[A = 1, 4, \quad B = 2, 5, \quad C = 3, 6.\]

Nachdem also der Begriff der primitiven und imprimitiven
Gruppen festgesetzt ist, können wir dem oben Bewiesenen den
Ausdruck geben:

1. \emph{Ein imprimitiver Körper hat eine imprimitive
Gruppe.}

Es ergiebt sich aus der Imprimitivität der Gruppe für die
imprimitiven Körper ein wichtiges Resultat.

Wir wollen mit
\[\psi(x, x_1, \dots x_{r-1})\]
eine rationale \emph{symmetrische Function} der $r$ Veränderlichen
$x, x_1 \dots x_{r-1}$ bezeichnen und setzen
\Weq{}{4}{\begin{aligned}
\omega &= \psi(\alpha, \alpha_1 \dots \alpha_{r-1}) \\
\omega_1 &= \psi(\beta, \beta_1 \dots \beta_{r-1}) \\
& \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \\
\omega_{s-1} &= \psi(\sigma, \sigma_1 \dots \sigma_{r-1});
\end{aligned}}
dann ist zu beweisen, dass $\omega$ rational durch $\Theta$ ausgedrückt
werden kann, d.\,h. im Körper $\Omega(\Theta)$ enthalten ist. Es ist
nämlich
\Weq{e-1-151-5}{5}{\varphi(t)\left(\dfrac{\omega}{t - \Theta} + \dfrac{\omega_1}{t - \Theta_1} + \cdots + \dfrac{\omega_{s-1}}{t - \Theta_{s-1}}\right) = \Phi(t)}
\NFolio{1}{485}eine ganze rationale Function von $t$, deren Coëfficienten rationale
Functionen der $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$ sind, die ungeändert bleiben,
wenn irgend eine Permutation der Gruppe $P$ vorgenommen wird,
weil durch diese Permutationen die $\omega$ entweder ungeändert
bleiben, oder in derselben Weise wie die $\Theta$ mit einander permutirt werden. Nach \Go{\Here-s-1-149}{\S.\,149} b) sind diese Coëfficienten also in $\Omega$
enthalten. Setzen wir dann in \Go{\Here-e-1-151-5}{(5)} für das unbestimmte $t$ den
Werth $\Theta$ ein, so folgt, da $\varphi'(\Theta)$ von Null verschieden ist,
\Weq{}{6}{\omega = \frac{\Phi(\Theta)}{\varphi'(\Theta)}.}

Wenden wir dies an auf die Coëfficienten des Productes
\Weq{}{7}{(u - \alpha)(u - \alpha_1) \ldots (u - \alpha_{r-1}) = \varphi(u, \Theta),}
wo $u$ eine Variable bedeutet, so ergiebt sich, dass diese Function
$r^{\text{ten}}$ Grades, deren Wurzeln die $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$ sind, rational
durch $\Theta$ ausgedrückt werden kann.

Es ist also die Grösse $\alpha$, die ursprünglich Wurzel einer
Gleichung $n^{\text{ten}}$ Grades in $\Omega$ ist, zugleich Wurzel einer Gleichung
$r^{\text{ten}}$ Grades, deren Coëfficienten rational von der Wurzel einer
Gleichung $s^{\text{ten}}$ Grades abhängen. Eine Gleichung $f(x) = 0$,
deren Wurzel $\alpha$ diese Eigenschaft hat, nennt man eine \emph{imprimitive Gleichung}.

Wir können das Bewiesene auch so ausdrücken:

2. \emph{Der imprimitive Körper $\Omega(\alpha)$ vom $n^{\text{ten}}$ Grade geht
durch Adjunction des Körpers $s^{\text{ten}}$ Grades $\Omega' = \Omega(\Theta)$
zu $\Omega$ in einen Körper $\Omega'(\alpha)$ vom $r^{\text{ten}}$ Grade über.}

Wir wollen noch untersuchen, ob die Imprimitivität der
Gruppe ein ausreichendes Kennzeichen für die Imprimitivität des
Körpers ist, ob man also in einem Körper $\Omega(\alpha)$ mit imprimitiver
Gruppe immer imprimitive Elemente finden kann.

Sei also jetzt $f(x) = 0$ eine irreducible Gleichung $n^{\text{ten}}$
Grades mit imprimitiver Gruppe, und seien \Go{\Here-e-1-151-1}{(1)} die Wurzeln
dieser Gleichung, die so in die Reihen \Go{\Here-e-1-151-2}{(2)} zerlegt sind, dass die
Elemente dieser Reihen durch die Permutationen der Gruppe
nicht von einander getrennt werden.

Wir wählen irgend eine symmetrische Function $\psi(x, x_1 \ldots x_{r-1})$
so, dass die Werthe
\Weq{e-1-151-8}{8}{\Folio{1}{486}\begin{aligned} y &= \psi(\alpha, \alpha_1 \ldots \alpha_{r-1}) \\ y_1 &= \psi(\beta, \beta_1 \ldots \beta_{r-1}) \\ & \phantom{=} \; \cdots\cdots\cdots\cdots \\ y_{s-1} &= \psi(\sigma, \sigma_1 \ldots \sigma_{r-1}) \end{aligned}}
alle von einander verschieden sind.

Um die Möglichkeit hiervon einzusehen, können wir z.\,B.
\Weq{}{9}{\begin{aligned} \psi(t, A) &= (t - \alpha)(t - \alpha_1) \ldots (t - \alpha_{r-1}), \\ \psi(t, B) &= (t - \beta)(t - \beta_1) \ldots (t - \beta_{r-1}), \\ & \phantom{=} \; \cdots\cdots\cdots\cdots \\ \psi(t, S) &= (t - \sigma)(t - \sigma_1) \ldots (t - \sigma_{r-1}) \end{aligned}}
setzen, und dann lässt sich (nach \Go{\Here-s-1-143}{\S.\,143}, 1.) für $t$ ein solcher
rationaler Werth finden, dass diese Grössen alle von einander
verschieden ausfallen. Diese Werthe können also für die $y$ in \Go{\Here-e-1-151-8}{(8)}
genommen werden.

Wenn wir nun unter $u$ eine unabhängige Variable verstehen und
\Weq{}{10}{\varphi(u) = (u - y)(u - y_1) \ldots (u - y_{s-1})}
setzen, so ist $\varphi(u)$, da seine Coëfficienten durch die Permutationen
der Gruppe ungeändert bleiben, eine Function in $\Omega$, deren Wurzeln die Grössen $y$ sind. \emph{Sie ist überdies irreducibel}, denn
aus der vorausgesetzten Transitivität der Gruppe folgt, dass,
wenn eine rationale Function von $y$ für einen der Werthe \Go{\Here-e-1-151-8}{(8)}
verschwindet, sie auch für alle anderen verschwinden muss.

Ist $\omega$ irgend eine symmetrische Function der $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$,
so schliessen wir aus der Betrachtung des Ausdruckes
\[\varphi(u) \left( \frac{\omega}{u - y} + \frac{\omega_1}{u - y_1} + \cdots + \frac{\omega_{s-1}}{u - y_{s-1}} \right),\]
der eine ganze rationale Function von $u$ in $\Omega$ ist, ganz wie oben,
indem wir $u = y$ setzen, dass $\omega$ rational durch $y$ dargestellt
werden kann, und demnach kann auch die Function
\Weq{e-1-151-11}{11}{\psi(t, A) = \psi(t, y),}
deren Wurzeln die Grössen $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$ sind, rational durch
$y$ ausgedrückt werden.

\emph{Auch die Gleichung $\psi(t, A) = 0$ ist irreducibel
in dem Körper $\Omega(y)$}; denn ist $\psi_1(t, y)$ ein rationaler Theiler
von $\psi(t, y)$, und ist
\[\Folio{1}{487}\psi_1(\alpha, y) = 0,\]
so können wir wegen der Transitivität der Gruppe auf diese Gleichung eine Permutation anwenden, durch die $\alpha$ in eine beliebige Grösse der Reihe $A$ übergeht, wodurch $y$ ungeändert bleibt; es ist also jede Wurzel von $\psi(t, y)$ zugleich Wurzel von $\psi_1(t, y)$ und also sind beide Functionen identisch.

Es ist also die Gleichung $n^{\text{ten}}$ Grades $f(x) = 0$ imprimitiv in dem oben festgesetzten Sinne, d.\,h. eine Wurzel $\alpha$ dieser Gleichung kann betrachtet werden als Wurzel einer Gleichung $r^{\text{ten}}$ Grades, deren Coëfficienten von der Wurzel $y$ einer Gleichung $s^{\text{ten}}$ Grades abhängen.

Um zu beweisen, dass dann auch der Körper $\Omega(\alpha)$ (in dem Sinne des \Go{\Here-s-1-144}{\S.\,144}) imprimitiv ist, haben wir noch nachzuweisen, dass es in $\Omega(\alpha)$ Grössen giebt, die einer irreducibeln Gleichung $s^{\text{ten}}$ Grades genügen.

Wir werden nachweisen, dass $y$ selbst eine solche Grösse ist, dass also $y$ rational durch $\alpha$ allein darstellbar ist.

Dies ist aber sehr einfach zu schliessen. Nach \Go{\Here-e-1-151-11}{(11)} ist
\Weq{}{12}{\psi(\alpha, y) = 0,}
während $\psi(\alpha, y_1),\Br  \ldots\Br  \psi(\alpha, y_{s-1})$ von Null verschieden sind. Denn wäre etwa $\psi(\alpha, y_1) = 0$, so wäre $\alpha$ eine Wurzel der Gleichung $r^{\text{ten}}$ Grades $\psi(t, y_1) = 0$, deren Wurzeln ja die von $\alpha$ verschiedenen Grössen $\beta, \beta_1 \ldots \beta_{r-1}$ sind. Es haben also die beiden Gleichungen
\Weq{}{13}{\psi(\alpha, u) = 0, \quad \varphi(u) = 0}
eine und nur eine gemeinsame Wurzel $u = y$. Der grösste gemeinschaftliche Theiler dieser beiden Functionen ist daher in Bezug auf $u$ linear, und er giebt $y$ rational durch die Coëfficienten von $\varphi(u)$ und $\psi(\alpha, u)$, also \emph{rational durch} $\alpha$. Damit ist die Umkehrung von 1. bewiesen:

3. \emph{Ein primitiver Körper hat eine primitive Gruppe.}

\UnitStart{c-1-14}{1}{Abschnitt 14. Anwendung der Permutationsgruppen auf Gleichungen.}{Band I, Abschnitt 14}
\NextFolio{1}{488}\ChapterHead{Vierzehnter Abschnitt.}{Anwendung der Permutationsgruppen auf Gleichungen.}
\WSec{1}{152}{Wirkung der Permutationsgruppen auf Functionen von unabhängigen Veränderlichen.}{Wirkung der Permutationsgruppen auf Functionen von unabhängigen Veränderlichen.}
Für ein tieferes Eindringen in die Algebra ist nach den Ergebnissen des vorigen Abschnittes ein genaueres Studium der Permutationsgruppen erforderlich. Wir stellen zunächst einige allgemeine Sätze darüber auf, die für das Folgende die Grundlage bilden\footnote{Für die Theorie der Permutationen sind besonders hervorzuheben: Cauchy, „Journal de l'École polytechn. X. cah. (1815)“ (mehrere Abhandlungen). „C. Jordan, Traité des substitutions et des équations algébriques“, Paris 1870. Netto, „Substitutionentheorie und ihre Anwendung auf die Algebra.“ Leipzig 1882.}.

Es sei
\Weq{}{1}{u,\ u_1,\ u_2 \ldots u_{m-1}}
ein System von einander unabhängiger Zeichen (Veränderliche) und
\Weq{}{2}{\psi(u,\ u_1,\ u_2 \ldots u_{m-1})}
eine ganze rationale Function von ihnen mit Coëfficienten aus einem beliebigen Körper.

Als gleich sind zwei solche Functionen $\psi$ nur dann zu betrachten, wenn in den nach Potenzen und Producten der $u$ geordneten Ausdrücken entsprechende Glieder die gleichen Coëfficienten haben.

\NFolio{1}{489}Wenn wir die Indices der Variablen $u$, oder was damit gleichbedeutend ist, die $u$ selbst einer Permutation $\pi$ unterwerfen, so kann die Function $\psi$ sich ändern oder sie kann ungeändert bleiben. Bleibt sie ungeändert, so sagen wir, \emph{sie gestatte die Permutation $\pi$}. Gestattet sie alle $\Pi(m)$ überhaupt möglichen Permutationen, so ist sie symmetrisch und kann durch die symmetrischen Grundfunctionen ausgedrückt werden (\Go{\Here-s-1-44}{\S.\,44}). Der andere extreme Fall ist der, dass die Function für alle $\Pi(m)$ Anordnungen lauter verschiedene Werthe annimmt. Im Allgemeinen werden gewisse Permutationen die Function $\psi$ ungeändert lassen, andere werden sie ändern. Wir stellen nun den Satz auf:

1. \emph{Der Inbegriff aller der Permutationen der $u, u_1, u_2 \ldots u_{m-1}$, die eine ganze Function $\psi(u, u_1, u_2 \ldots u_{m-1})$ ungeändert lassen, ist eine Gruppe von Permutationen.}

Um ihn zu beweisen, nehmen wir an, es sei $\pi$ eine der Permutationen, die $\psi$ ungeändert lässt, was wir durch
\[\psi = \psi_\pi\]
ausdrücken. Da nun die $u$ unabhängige Variable sind, so muss diese identische Gleichung richtig bleiben, wenn die Variablen irgend einer Permutation $\pi'$ unterworfen werden. Wenn aber $\pi'$ auf $\psi_\pi$ angewandt wird, so ist das Ergebniss dasselbe, als wenn die zusammengesetzte Permutation $\pi\pi'$ auf $\psi$ angewandt wird. Es folgt also
\[\psi_{\pi'} = \psi_{\pi\pi'}\]
und wenn nun
\[\psi = \psi_{\pi'}\]
ist, so folgt
\[\psi = \psi_{\pi\pi'},\]
d.\,h. wenn die Function $\psi$ durch die Permutationen $\pi$ und $\pi'$ ungeändert bleibt, so bleibt sie auch durch $\pi\pi'$ ungeändert, wodurch nach der Definition der Gruppe der Satz, den wir ausgesprochen haben, bewiesen ist.

Wir haben darin ein Mittel, um Permutationsgruppen zu bilden, indem wir irgend eine Function von $m$ Variablen nehmen und alle Permutationen aufsuchen, die eine solche Function ungeändert lassen. Dass man auf diese Weise alle Permutationsgruppen bilden kann, wird sich nachher ergeben.

\NFolio{1}{490}2. \emph{Ist}
\[P = \pi,\ \pi',\ \pi'',\ \pi''' \ldots\]
\emph{eine Gruppe von Permutationen von $m$ Elementen und $\pi_1$ eine beliebige unter ihnen, so stimmt das System}
\[P_1 = \pi\pi_1,\ \pi'\pi_1,\ \pi''\pi_1,\ \pi'''\pi_1 \ldots,\]
\emph{von der Reihenfolge abgesehen, vollständig mit $P$ überein.}

Denn die in $P_1$ enthaltenen Permutationen, deren Anzahl ebenso gross ist, wie die der Permutationen $P$, sind wegen der Gruppeneigenschaft von $P$ (\Go{\Here-s-1-148}{\S.\,148}, 3.) jedenfalls alle unter den Permutationen von $P$ enthalten. Ausserdem sind die Permutationen von $P_1$ (nach \Go{\Here-s-1-148}{\S.\,148}, 2.) alle von einander verschieden, und also ist $P$ mit $P_1$, von der Reihenfolge abgesehen, identisch. Ebenso kann man auch zeigen, dass
\[P_1' = \pi_1\pi,\ \pi_1\pi',\ \pi_1\pi'',\ \pi_1\pi''', \ldots\]
mit $P$ identisch ist.

Hieraus ergeben sich die folgenden Sätze:

3. \emph{Jede Permutationsgruppe enthält die identische Permutation.}

Denn unter den Permutationen von $P_1$ muss auch $\pi_1$ selbst vorkommen und wenn $\pi_0\pi_1 = \pi_1$ ist, so ist (nach \Go{\Here-s-1-148}{\S.\,148}, 2.) $\pi_0$ die identische Permutation.

4. \emph{Eine Permutationsgruppe $P$ enthält zu jeder Permutation auch die entgegengesetzte.}

Denn in $P_1$ muss nach 3. die identische Permutation vorkommen. Ist aber $\pi\pi_1$ die identische Permutation, so ist $\pi = \pi_1^{-1}$. Hierin kann $\pi_1$ jede Permutation aus $P$ sein.

Wenn an Stelle der Variablen $u, u_1 \ldots u_{m-1}$ bestimmte Grössen $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$, seien es Zahlenwerthe oder Grössen irgend eines Körpers, gesetzt werden, so verliert der Satz 1. seine allgemeine Gültigkeit. Nehmen wir z.\,B. $m = 3$ und setzen zwischen den drei Grössen $\alpha, \alpha_1, \alpha_2$ die Relation $2\alpha_2 = \alpha + \alpha_1$
fest, indem wir sie sonst nicht weiter beschränken, so bleibt die Function $\alpha_1 - \alpha_2$ ungeändert nur durch die identische Permutation und durch die Permutation
\[\begin{pmatrix} 0, & 1, & 2 \\ 1, & 2, & 0 \end{pmatrix}.\]

\NFolio{1}{491}Diese beiden Permutationen aber bilden keine Gruppe, weil die Wiederholung der letzteren
\[\begin{pmatrix} 0, & 1, & 2 \\ 2, & 0, & 1 \end{pmatrix}\]
nicht darunter vorkommt.

Für diese Functionen gilt nun der folgende Satz:

5. \emph{Ist $P$ eine Permutationsgruppe von $m$ Ziffern, und sind $\alpha, \alpha_1 \dots \alpha_{m-1}$ beliebige von einander verschiedene Grössen, so giebt es rationale Functionen der $\alpha$, sogar mit rationalen Coëfficienten, die sich nicht ändern, wenn auf die Indices von $\alpha$ eine Permutation der Gruppe $P$ angewandt wird, und die sich ändern, wenn eine nicht zu $P$ gehörige Permutation angewandt wird.}

Um ihn zu beweisen, nehmen wir eine Function
\[\varrho = \Phi(\alpha, \alpha_1 \dots \alpha_{m-1}),\]
wie wir sie schon im \Go{\Here-s-1-143}{\S.\,143} betrachtet haben, die $\Pi(m)$ verschiedene Werthe erhält, wenn die $\alpha$ auf alle mögliche Arten vertauscht werden.

Bezeichnen wir die Werthe, die $\varrho$ durch Anwendung der Permutationen einer Gruppe $P$ erhält, mit
\Weq{e-1-152-1-2}{1}{\varrho, \varrho_1 \dots \varrho_{\mu-1},}
so werden nach dem Satze 2. diese Grössen nur unter einander vertauscht, wenn auf alle zugleich eine Permutation $\pi_1$ aus der Gruppe $P$ ausgeübt wird. Denn die Anwendung der Permutation $\pi_1$ auf die sämmtlichen Functionen \Go{\Here-e-1-152-1-2}{(1)} hat denselben Erfolg, wie die Anwendung der in $P_1$ enthaltenen Permutationen auf $\varrho$. Nach 2. ist aber $P_1$ mit $P$, von der Reihenfolge abgesehen, identisch.

Bedeutet also $t$ eine Variable, so bleibt die Function
\Weq{}{2}{\psi = (t - \varrho)(t - \varrho_1) \dots (t - \varrho_{\mu-1})}
ungeändert, wenn irgend eine Permutation aus $P$ angewandt wird. Wenn nun durch eine nicht in $P$ enthaltene Permutation die Grössen \Go{\Here-e-1-152-1-2}{(1)} in
\Weq{}{3}{\varrho', \varrho_1' \dots \varrho_{\mu-1}'}
übergehen, so kommt wenigstens $\varrho'$ sicher nicht unter den Grössen \Go{\Here-e-1-152-1-2}{(1)} vor, und folglich ist
\[\psi_1 = (t - \varrho')(t - \varrho_1') \dots (t - \varrho_{\mu-1}')\]
\NFolio{1}{492}mit $\psi$ nicht identisch. Man kann daher (nach \Go{\Here-s-1-143}{\S.\,143}, 1.) dem $t$ einen solchen rationalen Werth geben, dass $\psi$ von allen nach Art von $\psi_1$ gebildeten Functionen verschieden ist.

Selbstverständlich gelten diese Betrachtungen auch, wenn an Stelle der $\alpha$ unabhängige Variable treten.

Eine Function, die alle Permutationen einer Gruppe $P$ gestattet, während sie sich bei allen nicht zu $P$ gehörigen Permutationen ändert, heisst eine zur \emph{Gruppe $P$ gehörige Function}.

Zu der Gruppe $P_0$, die \emph{alle} Permutationen von $m$ Ziffern umfasst, gehören die symmetrischen Functionen. Man nennt diese Gruppe daher auch die \emph{symmetrische Gruppe}.

Eine Function $\varrho$, die zu der aus der einzigen identischen Permutation bestehenden Gruppe gehört, kann zu einer eindeutigen Bezeichnungsweise der Permutationen dienen; denn es giebt nur eine Permutation $\pi'$, durch die $\varrho$ in $\varrho'$ übergeht. Wir können also für diese Permutation das Symbol
\[\pi' = (\varrho, \varrho')\]
benutzen, so dass durch
\[(\varrho, \varrho), \quad (\varrho, \varrho'), \quad (\varrho, \varrho'') \dots\]
alle Permutationen der $m$ Ziffern eindeutig bezeichnet sind.

\WSec{1}{153}{Zerlegung von Permutationen in Transpositionen und in Cyklen.}{Zerlegung von Permutationen in Transpositionen und in Cyklen.}
Wir haben schon im zweiten Abschnitt bei Gelegenheit der Determinanten die Zusammensetzung beliebiger Permutationen aus einer Reihe von Transpositionen, d.\,h. Vertauschung nur zweier Ziffern, erwähnt. Solche Transpositionen bezeichnen wir durch Nebeneinanderstellen der betreffenden Ziffern, z.\,B. durch $(0,1)$ die Vertauschung der Ziffern 0 und 1.

Eine Transposition, zweimal wiederholt, führt zur Identität, so dass jede Transposition sich selbst entgegengesetzt ist. Ist nun
\[\pi = \begin{pmatrix} 0, & 1, & 2 \dots m-1 \\ a_0, & a_1, & a_2 \dots a_{m-1} \end{pmatrix}\]
eine beliebige Permutation von $m$ Ziffern, so ist
\[\pi(m-1, a_{m-1}) = \pi_1\]
eine Permutation, die $m-1$ ungeändert lässt, die also durch
\[\Folio{1}{493}\begin{pmatrix} 0, & 1, & 2 \dots m-2 \\ b_0, & b_1, & b_2 \dots b_{m-2} \end{pmatrix}\]
dargestellt werden kann und also eine Permutation von höchstens $m-1$ Ziffern ist. Da nun auch
\[\pi = \pi_1(m-1, a_{m-1})\]
ist, so folgt hieraus durch vollständige Induction

1. \emph{dass man jede Permutation (und zwar auf unendlich viele verschiedene Arten) in Transpositionen zerlegen kann.}

Und daraus folgt weiter:

2. {\itshape Wenn eine Permutationsgruppe von $m$ Ziffern alle Transpositionen mit einer festen Ziffer, z.\,B.:
\[(0,1), (0,2) \dots (0, m-1)\]
enthält, so ist sie mit der symmetrischen Gruppe identisch.}

Denn eine solche Gruppe enthält, wie man aus der Zusammensetzung
\[(1,2) = (0,1)(0,2)(0,1)\]
erkennt, auch alle anderen Transpositionen, und nach 1. lassen sich daraus alle Permutationen der symmetrischen Gruppe zusammensetzen.

Eine Permutation $\pi$ heisst \emph{cyklisch}, wenn sich die Ziffern so in eine Reihe ordnen lassen, dass durch $\pi$ jede Ziffer in die folgende und die letzte wieder in die erste übergeht, also z.\,B.
\[\begin{pmatrix} 0, & 1, & 2 \dots m-2, & m-1 \\ 1, & 2, & 3 \dots m-1, & 0 \end{pmatrix};\]
solche cyklische Permutationen bezeichnet man einfacher, indem man die Ziffern des Cyklus neben einander setzt, durch
\[(0, 1, 2 \dots m-1).\]

Dabei ist es gleichgültig, mit welcher Ziffer man anfängt; man könnte also auch
\[(1, 2 \dots m-1, 0)\]
dafür setzen. Es gilt nun der folgende Satz:

3. \emph{Jede Permutation $\pi$ lässt sich, und zwar nur auf eine Weise, in eine Reihe von cyklischen Permutationen zerlegen, so dass keine zwei dieser Cyklen eine Ziffer gemeinschaftlich haben.}

\NFolio{1}{494}Ist nämlich
\Weq{e-1-153-1}{1}{\pi = \begin{pmatrix} 0, & 1, & 2 \dots m-1 \\ a_0, & a_1 & a_2 \dots a_{m-1} \end{pmatrix},\Sic{1x107}}
so fange man mit einer beliebigen Ziffer, etwa mit 0 an und setze die Reihe
\Weq{e-1-153-2}{2}{0, \quad a_0 = b, \quad a_b = c \dots}
so lange fort, bis man auf eine Ziffer zum zweiten Male stösst. Die zuerst wiederkehrende Ziffer muss 0 sein, da zu jeder Ziffer die in der Reihe \Go{\Here-e-1-153-2}{(2)} vorangehende durch \Go{\Here-e-1-153-1}{(1)} eindeutig bestimmt ist. Dann bilden die Ziffern
\Weq{}{3}{(0, b, c \dots)}
einen ersten Cyklus. Sind dadurch noch nicht alle $m$ Ziffern von \Go{\Here-e-1-153-1}{(1)} erschöpft, so greift man aus den übrigen eine heraus und verfährt ebenso, bis alle $m$ Ziffern von \Go{\Here-e-1-153-1}{(1)} in den Cyklen untergebracht sind. Da in jedem solchen Cyklus zu jeder Ziffer, die vorangehende sowohl als die nachfolgende, durch \Go{\Here-e-1-153-1}{(1)} völlig bestimmt ist, so sind auch die Cyklen selbst eindeutig bestimmt. Bei der \emph{Bezeichnung} von $\pi$ durch die Cyklen können aber nicht nur die verschiedenen Cyklen beliebig angeordnet, sondern auch in jedem Cyklus mit einer beliebigen seiner Ziffern angefangen werden. Eine Ziffer, die nicht geändert wird, bildet für sich einen eingliedrigen Cyklus.

Wir wählen ein ganz beliebiges Beispiel, wodurch das Verfahren sofort klar wird:
\[\pi_1 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 2, & 3, & 6, & 7, & 1, & 4, & 5, & 0 \end{pmatrix} = (0, 2, 6, 5, 4, 1, 3, 7)\]
\[\Tight \pi_2 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 4, & 2, & 1, & 3, & 5, & 7, & 0, & 6 \end{pmatrix} = (0, 4, 5, 7, 6)(1, 2)(3)\]
\[\Tight \pi_3 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 7, & 2, & 3, & 6, & 5, & 0, & 1, & 4 \end{pmatrix} = (0, 7, 4, 5)(1, 2, 3, 6).\]

Das Nebeneinandersetzen der Cyklen ist mit einer Composition in dem bisherigen Sinne gleichbedeutend, nur ist zu bemerken, dass Permutationen, die gar keine gemeinschaftliche Ziffer enthalten, bei der Composition immer vertauscht werden können.

Eingliedrige Cyklen, die nichts ändern, werden in der Bezeichnung auch oft weggelassen.

\NFolio{1}{495}Aus der gleichzeitigen Betrachtung der Zerlegung der Permutationen in Cyklen und in Transpositionen ergiebt sich ein Beweis für die Eintheilung der Permutationen in zwei Classen, die wir schon im zweiten Abschnitt bei den Determinanten kennen gelernt haben.

Bedeutet $\tau$ eine Transposition und $\pi$ eine beliebige Permutation, so ist in der zusammengesetzten Permutation $\tau\pi$ die Anzahl der Cyklen um eins grösser oder um eins kleiner als in $\pi$. Die beiden Ziffern, die durch $\tau$ mit einander vertauscht werden, können entweder in demselben Cyklus von $\pi$ vorkommen oder in zwei verschiedenen Cyklen. Nehmen wir an, es sei ein in $\pi$ vorkommender Cyklus $\gamma = (1, 2 \dots a, a + 1 \dots b)$ und es enthalte $\tau$ zwei Ziffern, die in $\gamma$ vorkommen, etwa $\tau = (1, a)$, dann ist
\[\tau\gamma = (1, a + 1 \dots b)\ (2, 3 \dots a),\]
d.\,h. $\gamma$ wird durch Zusammensetzung mit $\tau$ in zwei Cyklen zerlegt, während die übrigen Cyklen durch $\tau$ nicht berührt werden.

Wenn aber die beiden Ziffern von $\tau$ in zwei verschiedenen Cyklen von $\pi$ vorkommen, so mögen diese beiden Cyklen
\[\gamma = (1, 2, 3 \dots a), \quad \gamma' = (1', 2', 3' \dots a')\]
sein und $\tau = (1, 1')$. Es ist dann
\[\tau\gamma\gamma' = (1, 2', 3' \dots a', 1', 2, 3 \dots a),\]
d.\,h. die beiden Cyklen $\gamma$, $\gamma'$ werden durch $\tau$ zu einem einzigen Cyklus vereinigt, während wieder die übrigen Cyklen ungeändert bleiben.

Wenn wir also eine Permutation $\pi$ von $m$ Ziffern, die aus $\nu$ Cyklen besteht (wobei die eingliedrigen Cyklen mitgezählt werden), durch $\mu$ Transpositionen dargestellt haben, so kann sie durch Zusammensetzung mit diesen $\mu$ Transpositionen in umgekehrter Reihenfolge in die identische Permutation verwandelt werden, die aus $m$ eingliedrigen Cyklen besteht. Es sind daher im Ganzen $m - \nu$ Cyklen gewonnen, und da jeder Transposition ein gewonnener oder ein verlorener Cyklus entspricht, so muss $\mu \equiv m - \nu \pmod{.\ 2}$ sein, d.\,h. $\mu$ ist eine gerade oder eine ungerade Zahl, je nachdem $m - \nu$ gerade oder ungerade ist. Die letzte Zahl ist aber nur von der Permutation $\pi$, nicht von der Art der Zerlegung in Transpositionen abhängig. Wir haben damit den Satz:

\NFolio{1}{496}4. \emph{Die Permutationen von $m$ Ziffern zerfallen in zwei Arten, von denen die erste in eine gerade, die zweite in eine ungerade Anzahl von Transpositionen zerlegbar ist.}

Jede dieser beiden Arten umfasst gleich viel Permutationen, nämlich $\frac{1}{2}\Pi(m)$; denn durch Hinzufügung einer festen Transposition geht jede Permutation der ersten Art in eine der zweiten Art über und umgekehrt.

Die Zusammensetzung zweier Permutationen von gleicher Art giebt stets eine Permutation der ersten Art, während eine Permutation erster und zweiter Art zusammengesetzt, eine Permutation zweiter Art ergeben, wie aus der Zerlegung in Transpositionen sofort zu ersehen ist. Daraus folgt:

5. \emph{Die Permutationen der ersten Art bilden eine Gruppe.}

Nennen wir eine Function von $m$ Veränderlichen $u_0, u_1 \dots u_{m-1}$ oder auch von $m$ von einander verschiedenen Grössen $\alpha_0,\Br  \alpha_1 \dots\Br  \alpha_{m-1}$, die ihr Zeichen ändert, wenn zwei der Variablen mit einander vertauscht werden, wie z.\,B. das Product aller Differenzen:
\[(u_0 - u_1)(u_0 - u_2) \dots (u_0 - u_{m-1})\]
\[\Tight (u_1 - u_2) \dots (u_1 - u_{m-1})\]
\[\Tight \cdots\cdots\cdots\cdots\]
eine \Example{7}\emph{alternirende Function}, so wird durch die Permutationen der ersten Art eine solche Function nicht verändert, während sie durch eine Permutation der zweiten Art geändert, nämlich in den entgegengesetzten Werth verwandelt wird. Die alternirenden Functionen \emph{gehören} also zu der Gruppe der Permutationen der ersten Art.

Wie wir früher die Gruppe, zu der die symmetrischen Functionen gehören, symmetrische Gruppe genannt haben, so nennen wir die Gruppe der Permutationen der ersten Art, zu der die alternirenden Functionen gehören, \emph{alternirende Gruppe}. Die Gruppe, die aus der einzigen identischen Permutation besteht, nennen wir die \emph{identische Gruppe} oder auch die \emph{Einheitsgruppe}.

Eine cyklische Permutation von $n$ Gliedern lässt sich in $n - 1$ Transpositionen zerlegen, wie man aus der Zusammensetzung
\[(1, 2, 3 \dots n) = (1, 2)(1, 3) \dots (1, n)\]
\NFolio{1}{497}erkennt, und daraus folgt, dass eine cyklische Permutation zur ersten oder zur zweiten Art gehört, je nachdem die Anzahl der Ziffern eine ungerade oder eine gerade ist.

Wie man jede Permutation aus Transpositionen zusammensetzen kann, ebenso kann man jede Permutation der ersten Art aus dreigliedrigen Cyklen zusammensetzen. Es genügt, wenn dies für jedes Paar von Transpositionen bewiesen ist, da jede Permutation der ersten Art sich aus solchen Paaren componiren lässt. Es ist aber
\[(0, 1)(0, 2) = (0, 1, 2)\]
\[\Tight (0, 3)(1, 2) = (0, 1, 2)(0, 1, 3),\]
woraus die Richtigkeit der Behauptung zu ersehen ist, da die beiden Transpositionen eines Paares entweder eine oder keine Ziffer gemein haben. Also:

6. \emph{Alle Permutationen der ersten Art lassen sich (auf unendlich viele Weisen) in cyklische Permutationen von drei Elementen zerlegen.}

Aus 6. folgt weiter

7. \emph{Eine Permutationsgruppe, die alle dreigliedrigen cyklischen Permutationen mit zwei festen Ziffern enthält, muss die ganze alternirende Gruppe enthalten.}

Denn aus den Cyklen $(0, 1, 2),\Br  (0, 1, 3),\Br  (0, 1, 4) \dots\Br  (0, 1, m - 1)$ lassen sich alle dreigliedrigen Cyklen und also nach 6. alle Permutationen der ersten Art componiren, wie man aus den Zusammensetzungen
\[(1, 0, 2) = (0, 1, 2)(0, 1, 2),\]
\[\Tight (0, 2, 3) = (0, 1, 2)(1, 0, 3)(1, 0, 2),\]
\[\Tight (1, 3, 4) = (1, 0, 3)(0, 1, 4)(0, 1, 3)\]
\[\Tight (2, 3, 4) = (1, 0, 2)(1, 3, 4)(0, 1, 2)\]
ersieht.

8. \emph{Ist $m$ grösser als 4, so ist eine Permutationsgruppe, die alle aus je zwei Transpositionen ohne gemeinsame Ziffer zusammengesetzten Permutationen $(0, 1)(2, 3)$ enthält, durch die alternirende Gruppe theilbar.}

Denn es ist
\[(0, 1, 2) = (0, 1)(3, 4)(3, 4)(0, 2)\]
\NFolio{1}{498}und man kann also, wenn ausser den vier Ziffern 0, 1, 2, 3 noch eine fünfte, 4, vorhanden ist, alle dreigliedrigen Cyklen aus Transpositionspaaren von der Form $(0, 1)(3, 4)$ zusammensetzen.

Hieran schliessen wir die Beweise von zwei weiteren wichtigen Sätzen, die sich auf transitive Permutationsgruppen beziehen:

9. \emph{Wenn eine transitive Permutationsgruppe von $m$ Ziffern eine einzelne Transposition enthält, so ist sie entweder die symmetrische Gruppe oder sie ist imprimitiv.}

Die vorgelegte Gruppe sei $P$, die $m$ Ziffern, die durch sie permutirt werden, $0, 1, 2 \dots m - 1$, und es komme darin die Transposition $(0, 1)$ vor. Sie möge überhaupt die Transpositionen
\[(0, 1), (0, 2), (0, 3), \dots (0, \mu - 1),\]
aber keine andere Transposition mit der Ziffer 0 enthalten. Ist nun $\mu = m$, so ist $P$ nach 2. die symmetrische Gruppe. Ist aber $\mu < m$, so enthält $P$ nach demselben Satze alle Permutationen der Ziffern
\[M = 0, 1, 2 \dots \mu - 1.\]

Daraus folgt, dass $P$ keine Transposition von einer der Ziffern $0, 1, 2, 3 \dots \mu - 1$ mit einer anderen Ziffer, etwa mit $\mu$, enthalten kann. Denn wenn $(1, \mu)$ in $P$ vorkommt, so kommt auch $(0, \mu) = (0, 1)(1, \mu)(0, 1)$ darin vor, gegen die Voraussetzung.

Wenn nun $P$ transitiv ist, so giebt es darin eine Permutation $\pi$, durch die die Ziffer 0 in eine nicht in dem System $M$ enthaltene Ziffer, etwa in $\mu$ übergeht, und dann kann durch $\pi$ keine der Ziffern von $M$ in eine Ziffer von $M$ übergehen; denn wenn z.\,B. 1 in $r$ übergeht, so ist
\[\pi^{-1}(0, 1)\pi = (\mu, r)\]
und $(\mu, r)$ kann, wenn $r$ zu $M$ gehört, wie wir gesehen haben, nicht in $P$ vorkommen. Durch jede Permutation von $P$ werden also die Ziffern des Systems $M$ entweder nur unter sich vertauscht, oder sie werden in die Ziffern eines ganz davon verschiedenen Systems $M'$ übergeführt, und in $P$ kommen auch alle Permutationen der Ziffern $M'$ vor.

Wenn mit $M$ und $M'$ noch nicht alle Ziffern erschöpft sind, so giebt es eine Permutation in $P$, durch die $M$ in ein drittes System $M''$ übergeführt wird, was wieder mit $M$ und mit $M'$ keine Ziffer gemein haben kann.

\NFolio{1}{499}Denn bezeichnen wir, wenn $\alpha$ irgend eine der Ziffern
$0, 1, 2, \ldots n - 1$\Sic{1x108} bedeutet, mit $\alpha_\pi$ und $\alpha_{\pi'}$ die Ziffern, in die $\alpha$
durch $\pi$ und durch $\pi'$ übergeht, so ist $\alpha_{\pi\pi'}$ die Ziffer, in die $\alpha_\pi$
durch $\pi'$ oder $\alpha$ durch $\pi\pi'$ übergeht. Sind $\alpha, \beta, \gamma \ldots$ die Ziffern
aus dem System $M$, so ist
\[\begin{gathered}
\pi'^{-1}(\alpha, \beta) \pi' = (\alpha_{\pi'}, \beta_{\pi'}) \\
\pi\pi'^{-1}(\alpha, \beta) \pi'\pi^{-1} = (\alpha_{\pi'\pi^{-1}}, \beta_{\pi'\pi^{-1}}) = (\gamma, \delta).
\end{gathered}\]

Ist nun $\alpha_{\pi'} = \gamma_\pi$ in $M'$ enthalten, so ist $\alpha_{\pi'\pi^{-1}} = \gamma$ in $M$
enthalten, und folglich muss $\beta_{\pi'\pi^{-1}} = \delta$ gleichfalls in $M$ enthalten sein,
da die Transposition $(\gamma, \delta)$ in $P$ vorkommt. Folglich ist $\alpha_{\pi'} = \gamma_\pi$
und $\beta_{\pi'} = \delta_\pi$, d.\,h. wenn eine der Ziffern aus $M''$ in $M'$ enthalten ist, so
müssen $M'$ und $M''$ identisch sein.

Es zerfällt also die Gesammtheit der Ziffern $0, 1 \ldots n - 1$
in Systeme $M, M', M'' \ldots$ von je $m$ Ziffern\Sic{1x109}, die durch $P$ imprimitiv permutirt
werden, d.\,h. die Gruppe $P$ ist imprimitiv.

Wenn $n$ eine Primzahl ist, so giebt es keine imprimitiven Permutationsgruppen;
also ist in diesem Falle eine transitive Gruppe, die eine Transposition enthält,
nur die symmetrische Gruppe.

Ganz auf dieselbe Weise schliessen wir aus dem Satze 7:

10. \emph{Wenn eine transitive Permutationsgruppe von
$n$ Ziffern einen dreigliedrigen Cyklus enthält,
so enthält sie die ganze alternirende Gruppe
oder sie ist imprimitiv.}

Denn enthält die Gruppe $P$ die dreigliedrigen Cyklen
\[(0, 1, 2), (0, 1, 3) \ldots (0, 1, m - 1),\]
aber keinen anderen mit den Ziffern $0, 1$, so enthält sie nach 7.
die ganze alternirende Gruppe der Ziffern $M = 0, 1, 2 \ldots m - 1$.
Ist nun $m < n$, so kann in $P$ kein dreigliedriger Cyklus vorkommen, der eine
oder zwei der Ziffern von $M$ mit anderen Ziffern verbindet. Denn enthält $P$
z.\,B. $(0, m, m + 1)$, so enthält es, wie man aus den Zusammensetzungen
\[(0, 2, 1) (0, m, m + 1) (0, 1, 2) = (1, m, m + 1)\]
ersieht, auch $(1, m, m + 1),\Br  \ldots\Br  (m - 1, m, m + 1)$ und also
nach 7. die ganze alternirende Gruppe der Ziffern $0, 1, 2 \ldots m + 1$,
was gegen die Voraussetzung ist. Es zerfallen also die $n$ Ziffern
von $P$, wie vorhin, in mehrere Systeme $M, M', M'' \ldots$ der Imprimitivität. Wir können noch hinzufügen,

\NFolio{1}{500}11. \emph{dass, wenn der Fall der Imprimitivität eintritt, die Gruppe $P$ im Falle 9. die ganze symmetrische Gruppe, im Falle 10. die ganze alternirende Gruppe für jedes einzelne System der Imprimitivität enthält.}

Die wiederholte Zusammensetzung einer und derselben Permutation mit
sich selbst bezeichnet man wie Potenzen. Wenn
also $\pi$ irgend eine Permutation ist, so muss unter den auf einander
folgenden Potenzen
\[\pi^0, \pi^1, \pi^2, \pi^3 \ldots,\]
worin $\pi^0 = 1$ die identische Permutation bedeutet, nothwendig
dieselbe Permutation wiederkehren. Aus $\pi^\mu = \pi^{\mu+e}$ folgt aber
$\pi^e = 1$. Ist $e$ der kleinste positive Exponent, für den $\pi^e = 1$
wird, so sind die Permutationen
\Weq{e-1-153-4}{4}{1, \pi, \pi^2 \ldots \pi^{e-1}}
alle von einander verschieden, während sie sich bei der Fortsetzung $\pi^e,\Br  \pi^{e+1},\Br  \ldots \pi^{2e-1} \ldots$ in derselben Reihenfolge periodisch
wiederholen. Die Reihe \Go{\Here-e-1-153-4}{(4)} heisst die \emph{Periode der Permutation}
$\pi$ und $e$ wird der \emph{Grad von} $\pi$ genannt. Die Periode
von $\pi$ bildet eine Gruppe, da durch Zusammensetzung zweier
ihrer Elemente ein Element derselben Periode entsteht.

Ist $\pi$ eine cyklische Permutation
\[\pi = (0, 1, 2 \ldots n - 1),\]
so ist bei geradem $n$
\[\pi^2 = (0, 2, 4 \ldots n - 2) (1, 3 \ldots n - 1),\]
und bei ungeradem $n$
\[\pi^2 = (0, 2, 4 \ldots n - 1, 1, 3 \ldots n - 2),\]
und der Grad von $\pi$ ist in beiden Fällen gleich $n$.

Ist $\pi$ in mehrere Cyklen zerlegt, so ist der Grad von $\pi$
gleich dem kleinsten gemeinschaftlichen Vielfachen der Gliederzahl der einzelnen Cyklen, z.\,B.
\[\pi = (0, 1) (2, 3, 4), \; \pi^2 = (0) (1) (2, 4, 3), \; \pi^3 = (0, 1) (2) (3) (4),\]
\[\Tight \pi^4 = (0), (1), (2, 3, 4), \; \pi^5 = (0, 1), (2, 4, 3), \; \pi^6 = 1.\]

Wenn $\pi$ in irgend einer Permutationsgruppe $P$ vorkommt,
so enthält $P$ die ganze Periode von $\pi$.

\NextFolio{1}{501}\WSec{1}{154}{Divisoren der Gruppen. Nebengruppen und conjugirte Gruppen.}{Divisoren der Gruppen. Nebengruppen und conjugirte Gruppen.}
Wir haben im \Go{\Here-s-1-152}{\S.\,152} gesehen, dass eine Function von $m$ unabhängigen Veränderlichen immer eine Permutationsgruppe von $m$ Ziffern bestimmt, dass aber dies nicht immer zutrifft, wenn an Stelle der unabhängigen Veränderlichen bestimmte Grössen gesetzt werden. Durch die Galois'sche Theorie wird aber dieser Unterschied ausgeglichen oder wenigstens auf seinen Kern zurückgeführt. Es sei jetzt $F(x) = 0$ irgend eine Gleichung $m^{\text{ten}}$ Grades in einem gegebenen Körper $\Omega$ mit den von einander verschiedenen Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$.

Den Normalkörper
\[\Omega(\varrho) = \Omega(\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1})\]
wollen wir mit $N$ bezeichnen.

Unter der Galois'schen Gruppe $P$ des Körpers $N$ oder der Gleichung $F(x) = 0$ können wir (nach \Go{\Here-s-1-146}{\S.\,146}, 149) entweder die Gruppe der Substitutionen des Körpers $N$ oder auch die damit isomorphe Permutationsgruppe der Indices der $\alpha$ verstehen.

Es sei $p$ der Grad von $P$ und wir wollen die Operationen von $P$ (seien es nun Substitutionen von $N$ oder Permutationen der $\alpha$) mit
\Weq{}{1}{P = \pi,\ \pi_1,\ \pi_2, \ldots \pi_{p-1}}
bezeichnen. Wenn das System $Q$ der in $P$ enthaltenen Permutationen
\Weq{e-1-154-2}{2}{\varkappa,\ \varkappa_1,\ \varkappa_2, \ldots \varkappa_{q-1}.}
für sich eine Gruppe ausmacht, wenn also je zwei der Elemente von $Q$, mit einander componirt, wieder ein Element aus $Q$ ergeben, so heisst die Gruppe $Q$ \emph{ein Theiler} oder Divisor von $P$\footnote{Auch Untergruppe genannt.}. Wir leiten zunächst einen wichtigen allgemeinen Satz über die Theiler einer Gruppe her.

Wenn der Grad $q$ des Theilers kleiner ist als der Grad $p$ von $P$, so nehmen wir ein nicht in $Q$ enthaltenes Element $\pi_1$ in $P$ und bilden das System
\Weq{e-1-154-3}{3}{Q\,\pi_1 = \varkappa\,\pi_1,\ \varkappa_1\,\pi_1 \ldots \varkappa_{q-1}\,\pi_1,}
\NFolio{1}{502}das wir als symbolisches Product $Q\pi_1$ darstellen. Die Elemente
von \Go{\Here-e-1-154-3}{(3)} sind sowohl unter einander als von den Elementen von
$Q$ verschieden, denn aus $\varkappa_1\pi_1 = \varkappa_2\pi_1$ würde $\varkappa_1 = \varkappa_2$, und aus
$\varkappa = \varkappa_1\pi_1$ würde $\pi_1 = \varkappa_1^{-1}\varkappa$ folgen, was nicht möglich ist, wenn
$\pi_1$ nicht zu $Q$ gehört. Die Elemente von $Q\pi_1$ bilden keine
Gruppe, denn sonst müsste $\varkappa_1\pi_1\varkappa_2\pi_1 = \varkappa_3\pi_1$ oder $\pi_1 = \varkappa_1^{-1}\varkappa_3\varkappa_2^{-1}$
sein, was wieder erfordern würde, dass $\pi_1$ in $Q$ enthalten ist.

Wir nennen das System $Q\pi_1$ eine \Example{103}\emph{Nebengruppe} zu $Q$
(innerhalb $P$). Die Nebengruppe bleibt in ihrer Gesammtheit
ungeändert, wenn $\pi_1$ durch irgend ein Element $\varkappa\pi_1$ von $Q\pi_1$
ersetzt wird, weil $Q\varkappa$ mit $Q$ identisch ist.

Nennen wir überhaupt jedes System $Q\pi$ eine Nebengruppe,
so dass $Q$ selbst darunter mitgerechnet ist, so können wir zeigen,
dass zwei Nebengruppen entweder \emph{ganz identisch sind}, oder
\emph{kein gemeinsames Element enthalten.} Denn sind $Q\pi_1$,
$Q\pi_2$ zwei Nebengruppen, und ist $\varkappa_1\pi_1 = \varkappa_2\pi_2$, worin $\varkappa_1, \varkappa_2$ zwei
Elemente aus $Q$ sind, so folgt, wenn $\varkappa = \varkappa_2^{-1}\varkappa_1$ gesetzt wird,
$\pi_2 = \varkappa\pi$\Sic{1x110}. Da aber $\varkappa$ zu $Q$ gehört, und folglich $Q\varkappa = Q$ ist,
so folgt
\[Q\pi_2 = Q\varkappa\pi_1 = Q\pi_1.\]

Ist durch \Go{\Here-e-1-154-2}{(2)} und \Go{\Here-e-1-154-3}{(3)} die Gruppe $P$ noch nicht völlig erschöpft, so können wir eine weitere Nebengruppe $Q\pi_2$ bilden
und können in der Bildung der Nebengruppen so lange fortfahren, bis $P$ in lauter Nebengruppen zerlegt ist. Da jede dieser
Nebengruppen $\nu$ Elemente\Sic{1x111} enthält, so folgt der wichtige Fundamentalsatz von Cauchy:

1. \emph{Der Grad eines Theilers einer Gruppe $P$ ist
ein Theiler des Grades von $P$.}

Als specieller Fall ist darin enthalten, dass der \emph{Grad
eines Elementes der Gruppe} (\Go{\Here-s-1-153}{\S.\,153}) \emph{immer ein Theiler
des Grades der Gruppe ist}.

Die Zerlegung von $P$ in seine Nebengruppen können wir
(nach Galois) sehr bezeichnend durch die symbolische Gleichung
ausdrücken
\Weq{e-1-154-4}{4}{P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{j-1},}
wenn
\Weq{}{5}{p = jq}
ist. Den Quotienten $j$ nennen wir den \Example{73}\emph{Index des Theilers}
$Q$. Diese Zahl drückt keine Eigenthümlichkeit der Gruppe $Q$
an sich aus, sondern nur eine Beziehung von $Q$ zu $P$.

\NFolio{1}{503}Da, wie wir oben schon gesehen haben, zwei Nebengruppen zu $Q$ entweder ganz identisch sind, oder kein gemeinschaftliches Element enthalten, so können wir noch den Satz aussprechen:

2. \emph{Ist $\pi$ eine beliebige Permutation aus $P$, so ist das System der Nebengruppen}
\[Q\pi,\ Q\pi_1\pi,\ Q\pi_2\pi\ldots Q\pi_{j-1}\pi\]
\emph{von dem System}
\[Q,\ Q\pi_1,\ Q\pi_2\ldots Q\pi_{j-1}\]
\emph{nur durch die Anordnung unterschieden.}

Wir dehnen die Bezeichnung Nebengruppen auch auf Systeme von der Form $\pi Q$ aus, und können $P$ auch in solche Systeme zerlegen. Es folgt speciell aus der Zerlegung \Go{\Here-e-1-154-4}{(4)} die zweite
\[P = Q + \pi_1^{-1}Q + \pi_2^{-1}Q + \cdots \pi_{j-1}^{-1}Q.\]
Denn wenn $\pi_1$ nicht in $Q$ vorkommt, so kommt auch $\pi_1^{-1}$ nicht darin vor, und wir erhalten eine erste Nebengruppe $\pi_1^{-1}Q$. Wenn dann $\pi_2$ nicht in $Q\pi_1$ vorkommt, so kommt auch $\pi_2^{-1}$ nicht in $\pi_1^{-1}Q$ vor; denn aus $\pi_2^{-1} = \pi_1^{-1}\varkappa$ würde $\pi_2 = \varkappa^{-1}\pi_1$ folgen u.\,s.\,f.

Wir geben hier der Zerlegung \Go{\Here-e-1-154-4}{(4)} den Vorzug wegen der Bedeutung, die sie, wie wir sogleich sehen werden, für das algebraische Problem hat.

Wir nennen eine Grösse $\psi$ des Körpers $N$ \emph{zu der Gruppe $Q$ gehörig} (wenn nöthig mit dem Zusatz „innerhalb $P$“), wenn $\psi$ sich nicht ändert, falls eine der Operationen von $Q$ darauf angewandt wird, dagegen sich ändert, wenn irgend eine andere Operation aus $P$ angewandt wird. Wie man sieht, ist dieser Begriff der Zugehörigkeit gegen den im \Go{\Here-s-1-152}{\S.\,152} festgesetzten etwas erweitert, insofern die Permutationen, die ausserhalb $P$ liegen, hier gar nicht in Betracht kommen. Für den Fall, dass $P$ die symmetrische Gruppe ist, fallen aber beide Begriffsbestimmungen zusammen.

Bei dieser Definition der Zugehörigkeit gelten nun die folgenden Sätze allgemein.

3. \emph{Zu jedem Theiler $Q$ von $P$ gehören Grössen in $N$, und jede Grösse in $N$ gehört zu einem bestimmten Theiler $Q$ von $P$.}

Der erste Theil des Satzes ist bereits im \Go{\Here-s-1-152}{\S.\,152}, 5. bewiesen. Denn wenn eine Function der Grössen $\alpha$ innerhalb der symmetrischen
\NFolio{1}{504}Gruppe zu einer Gruppe $Q$ gehört, so gehört sie auch innerhalb jeder anderen Gruppe $P$, von der $Q$ ein Theiler ist, zu $Q$.

Der zweite Theil aber folgt aus den Grundeigenschaften der Galois'schen Gruppe.

Um dies einzusehen, wollen wir folgende Bezeichnung einführen. Wird auf eine Function $\psi$ des Körpers $N$ irgend eine Permutation $\pi$ der Gruppe $P$ ausgeübt, so möge $\psi$ in $\psi(\pi)$ übergehen; wird auf $\psi(\pi)$ eine Permutation $\pi'$ ausgeübt, so ist der Erfolg derselbe, als ob auf $\psi$ die zusammengesetzte Permutation $\pi\pi'$ ausgeübt wäre, d.\,h. es ist
\Weq{}{6}{\psi(\pi)(\pi') = \psi(\pi\pi').}

Bleibt nun $\psi$ ungeändert durch die Permutation $\varkappa$, so ist
\[\psi = \psi(\varkappa),\]
und hierin kann nach \Go{\Here-s-1-149}{\S.\,149}, a) jede Permutation $\pi$ aus der Gruppe $P$ angewandt werden. Dadurch ergiebt sich
\[\psi(\pi) = \psi(\varkappa\pi).\]

Wenn daher $\psi(\pi)$ auch gleich $\psi$ ist, so ist auch $\psi(\varkappa\pi) = \psi$, d.\,h. die Permutationen, die $\psi$ ungeändert lassen, bilden eine Gruppe, w.\,z.\,b.\,w.

Ist $\psi$ eine zur Gruppe $Q$ gehörige Function in $N$, ist also
\Weq{e-1-154-7}{7}{\psi(\varkappa) = \psi(\varkappa_1) = \cdots = \psi(\varkappa_{q-1}) = \psi,}
und $\pi_1$ irgend eine nicht zu $Q$ gehörige Permutation von $P$, so können wir $\pi_1$ auf die Gleichungen \Go{\Here-e-1-154-7}{(7)} anwenden und erhalten
\[\psi(\varkappa\pi_1) = \psi(\varkappa_1\pi_1) = \cdots = \psi(\varkappa_{q-1}\pi_1) = \psi_1,\]
und $\psi_1$ ist von $\psi$ verschieden. Wenn umgekehrt für irgend ein $\pi$
\Weq{e-1-154-8}{8}{\psi_1 = \psi(\pi) = \psi(\varkappa\pi_1)}
ist, so muss $\pi$ unter der Reihe der Substitutionen
\Weq{e-1-154-9}{9}{Q\pi_1 = \varkappa\pi_1,\ \varkappa_1\pi_1,\ldots \varkappa_{\nu-1}\pi_1\Sic{1x112}}
enthalten sein; denn durch Anwendung von $\pi^{-1}$ auf \Go{\Here-e-1-154-8}{(8)} folgt, dass $\varkappa\pi_1\pi^{-1}$ in $Q$ enthalten, etwa gleich $\varkappa_1$ sein muss; daraus aber folgt
\[\pi = \varkappa_1^{-1}\varkappa\pi_1,\]
was in der That in \Go{\Here-e-1-154-9}{(9)} enthalten ist.

Wir können demnach folgenden Satz aussprechen:

4. \emph{Eine zu $Q$ gehörige Function $\psi$ geht durch alle Permutationen einer Nebengruppe $Q\pi$, und}
\NFolio{1}{505}\emph{durch keine andere Operation aus $P$ in eine bestimmte von $\psi$ verschiedene Grösse $\psi_1$ über.}

Demnach entsprechen den $j$ Nebengruppen ebenso viele Functionen $\psi$, nämlich
\Weq{e-1-154-10}{10}{\psi,\ \psi_1,\ \psi_2\ldots\psi_{j-1},}
und aus dem Theorem 2. ergiebt sich der Satz:

5. \emph{Die Grössen \Go{\Here-e-1-154-10}{(10)} erleiden eine Permutation, wenn auf alle gleichzeitig eine und dieselbe Operation $\pi$ aus $P$ angewandt wird.}

Denn wir können die Grössen \Go{\Here-e-1-154-10}{(10)} so darstellen
\[\psi(\varkappa),\ \psi(\varkappa\pi_1),\ \psi(\varkappa\pi_2),\ldots \psi(\varkappa\pi_{j-1}),\]
und wenn also $\pi$ darauf angewandt wird,
\[\psi(\varkappa\pi),\ \psi(\varkappa\pi_1\pi),\ \psi(\varkappa\pi_2\pi),\ldots \psi(\varkappa\pi_{j-1}\pi),\]
worin $\varkappa$ und $\pi$ beliebige Permutationen aus $Q$ und $P$ sind. In jeder der beiden Reihen
\[\begin{aligned}
&\varkappa,\ \varkappa\pi_1,\ \varkappa\pi_2\ldots\varkappa\pi_{j-1}\\
&\varkappa\pi,\ \varkappa\pi_1\pi,\ \varkappa\pi_2\pi\ldots\varkappa\pi_{j-1}\pi
\end{aligned}\]
kommt aber aus jeder der Nebengruppen \Go{\Here-e-1-154-4}{(4)} eine und nur eine Permutation vor.

Die Functionen \Go{\Here-e-1-154-10}{(10)}, die, wie wir gesehen haben, alle von einander verschieden sind, heissen \emph{conjugirte Functionen}.

Wir können nach dem Vorhergehenden leicht die Gruppen bilden, zu denen die einzelnen Functionen \Go{\Here-e-1-154-10}{(10)} gehören. Es ist z.\,B. $\psi_1 = \psi(\pi_1)$, und wenn nun $\pi$ eine Permutation aus $P$ ist, durch die $\psi_1$ ungeändert bleibt, so muss
\[\psi(\pi_1\pi) = \psi(\pi_1)\]
sein. Auf diese Gleichung können wir aber die in $P$ enthaltene Permutation $\pi_1^{-1}$ anwenden, wodurch sich
\[\psi(\pi_1\pi\pi_1^{-1}) = \psi\]
ergiebt; d.\,h. es muss $\pi_1\pi\pi_1^{-1}$ zu $Q$ gehören. Setzen wir es gleich $\varkappa$, so folgt
\Weq{}{11}{\pi = \pi_1^{-1}\varkappa\pi_1.}
Wenn umgekehrt $\pi$ diese Form hat, so ist
\[\psi_1(\pi) = \psi(\pi_1\pi) = \psi(\pi_1\pi_1^{-1}\varkappa\pi_1) = \psi(\varkappa\pi_1) = \psi_1,\]
und $\psi_1$ gestattet also diese Permutation. Demnach können wir die Gruppe, zu der $\psi_1$ gehört, durch das Symbol
\[\pi_1^{-1}Q\pi_1\]
\NFolio{1}{506}darstellen, was in der That eine Gruppe ist, wie aus $\pi_1^{-1}\varkappa\pi_1\pi_1^{-1}\varkappa_1\pi_1 = \pi_1^{-1}\varkappa\varkappa_1\pi_1$ zu ersehen ist. Daraus folgt zugleich, dass $\pi_1^{-1}Q\pi_1$ mit $Q$ \emph{isomorph} ist (\Go{\Here-s-1-149}{\S.\,149}).

Die Gruppen, zu denen die conjugirten Functionen \Go{\Here-e-1-154-10}{(10)} gehören, nämlich
\Weq{e-1-154-12}{12}{Q,\quad \pi_1^{-1}Q\pi_1,\quad \pi_2^{-1}Q\pi_2,\ldots \pi_{j-1}^{-1}Q\pi_{j-1}}
nennen wir \Example{22}\emph{conjugirte Theiler} von $P$ oder kurz conjugirte Gruppen\footnote{Auch der Name „gleichberechtigte Untergruppe“ ist dafür im Gebrauch.}.

Wenn $\pi$ eine beliebige Permutation aus $P$, also von der Form $\varkappa\pi_r$ ist, so ist die Gruppe $\pi^{-1}Q\pi$ immer unter den conjugirten Gruppen \Go{\Here-e-1-154-12}{(12)} enthalten, nämlich $= \pi_r^{-1}\varkappa^{-1}Q\varkappa\pi_r = \pi_r^{-1}Q\pi_r$.

Die Ableitung von $\pi^{-1}Q\pi$ aus $Q$ heisst auch eine \emph{Transformation der Gruppe $Q$ durch $\pi$} und $\pi^{-1}Q\pi$ eine \emph{aus $Q$ transformirte Gruppe}.

Zur Bildung der Permutationen der conjugirten Gruppen $\pi^{-1}Q\pi$ führt folgende einfache Regel:

6. \emph{Man erhält die Permutation $\pi^{-1}\varkappa\pi$ dadurch, dass man in den Cyklen von $\varkappa$ die Permutation $\pi$ ausführt.}

Um die Regel zu beweisen, sei, in die Cyklen zerlegt (\Go{\Here-s-1-153}{\S.\,153}),
\[\varkappa = (\alpha,\beta,\gamma\ldots)(\alpha',\beta',\gamma'\ldots)\ldots\]
und es sei
\[\pi =
\begin{pmatrix}
\alpha, & \beta, & \gamma & \ldots \alpha', & \beta', & \gamma' & \ldots \\
\alpha_\pi, & \beta_\pi, & \gamma_\pi & \ldots \alpha'_\pi, & \beta'_\pi, & \gamma'_\pi & \ldots
\end{pmatrix}.\]

Durch $\pi^{-1}$ geht $\alpha_\pi$ in $\alpha$ über, durch $\varkappa$ geht $\alpha$ in $\beta$ über und durch $\pi$ wird $\beta$ in $\beta_\pi$ übergeführt. Durch $\pi^{-1}\varkappa\pi$ geht also $\alpha_\pi$ in $\beta_\pi$ über. Da dieselbe Betrachtung auf $\beta_\pi, \gamma_\pi\ldots$ u.\,s.\,f. anwendbar ist, so folgt:
\[\pi^{-1}\varkappa\pi = (\alpha_\pi,\beta_\pi,\gamma_\pi\ldots)(\alpha'_\pi,\beta'_\pi,\gamma'_\pi\ldots),\]
wodurch die Regel 6. erwiesen ist.

Von der Zerlegung in Nebengruppen können wir noch eine Anwendung machen auf den Beweis des Satzes:

7. \emph{Der Grad einer transitiven Permutationsgruppe von $m$ Ziffern ist immer ein Vielfaches von $m$.}

\NFolio{1}{507}Denn alle Permutationen aus $P$, die die Ziffer $0$ ungeändert
lassen, bilden einen Theiler $Q$ von $P$. Ausserdem giebt es wegen
der Transitivität in $P$ Permutationen $\pi_1, \pi_2 \ldots \pi_{m-1}$, die die
Ziffer $0$ in $1, 2 \ldots m-1$ überführen und es ist
\[P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{m-1},\]
also der Grad von $P$ gleich dem $m$fachen des Grades von $Q$.

\WSec{1}{155}{Reduction der Galois'schen Resolvente durch Adjunction. Normaltheiler einer Gruppe.}{Reduction der Galois’schen Resolvente durch Adjunction. Normaltheiler einer Gruppe.}
Wir haben nun die allmähliche Reduction der Gruppe einer
gegebenen Gleichung zu betrachten, die durch die Adjunction
von gewissen algebraischen Grössen eintreten kann.

Es sei, wie im vorigen Paragraphen, $P$ die Galois'sche
Gruppe vom Grade $p$ und $Q$ einer ihrer Theiler vom Grade $q$
und vom Index $j$, ferner $\psi$ eine zu $Q$ gehörige Function der
Wurzeln und
\Weq{e-1-155-1}{1}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
seien die conjugirten Grössen. Wir stellen den folgenden Satz
an die Spitze.

1. \emph{Die conjugirten Grössen \Go{\Here-e-1-155-1}{(1)} sind die Wurzeln
einer irreducibeln Gleichung vom Grade $j$
in $\Omega$.}

Denn bedeutet $t$ eine Veränderliche, so bleibt
\Weq{e-1-155-2}{2}{\varphi(t) = (t - \psi)(t - \psi_1) \ldots (t - \psi_{j-1})}
(nach \Go{\Here-s-1-154}{\S.\,154}, 5.) ungeändert, wenn eine Permutation aus $P$ angewandt
wird; also sind die Coëfficienten der Function $\varphi(t)$, deren
Wurzeln die Grössen \Go{\Here-e-1-155-1}{(1)} sind, in $\Omega$ enthalten [\Go{\Here-s-1-149}{\S.\,149}, b)].

Um die Irreducibilität von $\varphi(t)$ nachzuweisen, nehmen wir
an, es sei $\Phi(t)$ irgend eine Function in $\Omega$, die für $t = \psi$ verschwindet,
also $\Phi(\psi) = 0$. Da auf diese Gleichung alle Permutationen
von $P$ angewandt werden dürfen, so folgt, dass auch
$\Phi(\psi_1),\Br  \Phi(\psi_2) \ldots\Br  \Phi(\psi_{j-1})$ Null sein müssen, dass also $\Phi(t)$
durch $\varphi(t)$ theilbar sein muss. Darin aber ist die Irreducibilität
enthalten.

\NFolio{1}{508}Hieran schliesst sich der \emph{Satz von Lagrange}\footnote{Lagrange, Réflexions sur la résolution algébrique des équations. Mémoires de l'Académie de Berlin, années 1770, 1771. Oeuvres de Lagrange. Tome III. Der Satz ist von Lagrange allerdings nur in einer specielleren Fassung gegeben. Die allgemeine Formulirung rührt von Galois her.}:

2. \emph{Jede Grösse des Körpers $N$, die die Permutationen
der Gruppe $Q$ gestattet, ist in dem
Körper $\Omega(\psi)$ enthalten, wenn $\psi$ eine zu $Q$ gehörige
Function ist.}

Eine die Permutationen von $Q$ gestattende Function $\omega$ geht
durch die Permutationen einer Nebengruppe $Q\pi_1$ in ein und
dieselbe Function über. Es entsprechen also den conjugirten
Werthen
\Weq{e-1-155-3}{3}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
die Werthe
\Weq{e-1-155-4}{4}{\omega, \omega_1, \omega_2 \ldots \omega_{j-1},}
die jedoch nicht nothwendig alle von einander verschieden sind.

Wendet man auf die Grössenreihen \Go{\Here-e-1-155-3}{(3)}, \Go{\Here-e-1-155-4}{(4)} eine der Permutationen
von $P$ an, so tritt eine gewisse Permutation ein, und
zwar in beiden Reihen die gleiche, da, wenn z.\,B. $\psi_1$ in $\psi_2$ übergeht,
auch $\omega_1$ in $\omega_2$ übergehen muss (\Go{\Here-s-1-154}{\S.\,154}, 5.).

Betrachten wir nun die Summe
\[\varphi(t) \left( \frac{\omega}{t - \psi} + \frac{\omega_1}{t - \psi_1} + \cdots + \frac{\omega_{j-1}}{t - \psi_{j-1}} \right) = \chi(t),\]
die eine ganze Function $(j-1)^{\text{ten}}$ Grades von $t$ ist, so finden
wir, dass sie durch alle Permutationen $P$ ungeändert bleibt und
folglich in $\Omega$ enthalten ist. Setzt man dann $t = \psi$ und beachtet,
dass $\varphi(t)$ keine gleichen Wurzeln hat, so folgt
\Weq{}{5}{\omega = \frac{\chi(\psi)}{\varphi'(\psi)}.}

Es ist also $\omega$ rational durch $\psi$ ausgedrückt, und dies ist der
Inhalt des Satzes 2.

3. \emph{Wenn wir eine zu $Q$ gehörige Function $\psi$ dem
Körper $\Omega$ adjungiren, so reducirt sich die
Gruppe des Körpers $N$ auf $Q$.}

Denn bezeichnen wir den Körper $\Omega(\psi)$ mit $\Omega'$, so gestattet
\emph{erstens} jede Gleichung in $\Omega'$ zwischen $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ die Permutationen
von $Q$, weil $Q$ in $P$ enthalten ist, und weil $\psi$ durch
\NFolio{1}{509}$Q$ ungeändert bleibt; und \emph{zweitens} ist jede Function, die
durch $Q$ ungeändert bleibt, nach dem Lagrange'schen Satze in
$\Omega'$ enthalten. Dies sind aber [nach \Go{\Here-s-1-149}{\S.\,149}, a), b)] die charakteristischen
Merkmale der Galois'schen Gruppe im Körper $\Omega'$.
Um also die Galois'sche Gruppe vom Grade $p$ auf den Grad $q$
zu reduciren, muss \emph{eine} Wurzel einer Hülfsgleichung $j^{\text{ten}}$ Grades
in $\Omega$ adjungirt werden.

Den Satz 3. können wir auch so ausdrücken:

\emph{Der Normalkörper $N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1})$ ist ein Körper
$p^{\text{ten}}$ Grades über $\Omega$ und $q^{\text{ten}}$ Grades über $\Omega' = \Omega(\psi)$.}

Der Erniedrigung der Gruppe durch Adjunction von $\psi$ entspricht,
wie schon aus den allgemeinen Grundsätzen hervorgeht,
eine Zerfällung der Galois'schen Resolvente. Nehmen wir an,
es sei (wie im \Go{\Here-s-1-145}{\S.\,145}) $g(t) = 0$ die Galois'sche Resolvente und
$\varrho$ eine ihrer Wurzeln, und durch die Permutationen von $Q$ gehe
$\varrho$ über in
\[\varrho, \varrho_1, \varrho_2 \ldots \varrho_{q-1},\]
und durch die Permutationen der Nebengruppe $Q\pi_i$ in
\[\varrho_{0,i}\ \varrho_{1,i}, \varrho_{2,i} \ldots \varrho_{q-1,i},
\Sic{1x113}\]
so ist jeder der Factoren von $g(t)$
\[g_i(t) = (t - \varrho_{0,i})(t - \varrho_{1,i}) \ldots (t - \varrho_{q-1,i})\]
durch die Substitutionen von $Q$ ungeändert und also in $\Omega(\psi)$
enthalten.

Setzen wir
\[g(t, \psi) = (t - \varrho)(t - \varrho_1) \ldots (t - \varrho_{q-1}),\]
so ergiebt sich, wenn wir darin eine Permutation aus $Q\pi_i$ ausführen,
\[g_i(t) = g(t, \psi_i),\]
und $g(t)$ ist also in folgender Art zerlegbar:
\Weq{e-1-155-6}{6}{g(t) = g(t, \psi)\, g(t, \psi_1) \ldots g(t, \psi_{j-1}),}
worin jeder Factor vom Grade $q$ ist, und keine zwei dieser
Factoren einen gemeinschaftlichen Theiler haben.

Sind $Q$ und $Q'$ zwei verschiedene Theiler der Gruppe $P$, so
werden $Q$ und $Q'$ gewisse Permutationen gemein haben, unter
denen sich immer die identische Permutation findet. Es ist
möglich, dass dies die einzige gemeinsame Permutation von $Q$
und $Q'$ ist, und dann heissen diese beiden Gruppen \emph{theilerfremd}.
Es können aber noch mehr gemeinsame Elemente vorhanden
\NFolio{1}{510}sein. Den Inbegriff $R$ aller gemeinsamen Permutationen von $Q$
und $Q'$ nennen wir den \emph{grössten gemeinschaftlichen Theiler},
oder auch den \emph{Durchschnitt} von $Q$ und $Q'$. Dies $R$ ist immer eine
Gruppe, denn wenn $\pi_1$ und $\pi_2$ beide sowohl in $Q$ als in $Q'$
vorkommen, so muss auch $\pi_1 \pi_2$ in $Q$ und in $Q'$, also auch in $R$
vorkommen. Der Begriff ist sofort übertragbar auf mehrere
Gruppen $Q, Q', Q'' \ldots$

Ist $\psi$ eine zu $Q$ und $\psi'$ eine zu $Q'$ gehörige Function, so
können wir die rationalen Zahlen $x, x'$ (nach \Go{\Here-s-1-143}{\S.\,143}, 1.) so bestimmen,
dass $\omega = x\psi + x'\psi'$ eine zu $R$ gehörige Function
wird. Denn jedenfalls gestattet $\omega$ die Permutationen von $R$, da
$\psi$ und $\psi'$ sie gestatten. Ist dann $\pi$ eine nicht in $R$ enthaltene
Permutation aus $P$, so ist sicher nicht zugleich $\psi = \psi(\pi)$ und
$\psi' = \psi'(\pi)$; also können wir $x, x'$ so bestimmen, dass auch nicht
$\omega = \omega(\pi)$ wird. Wenn wir also gleichzeitig $\psi$ und $\psi'$ und folglich
$\omega$ adjungiren, so reducirt sich die Gruppe des Körpers $N$
nach 3. auf $R$. Ebenso können wir bei mehr als zwei Gruppen $Q$
schliessen, und erhalten den Satz:

4. \emph{Sind $Q, Q', Q'' \ldots$ Theiler von $P$, $R$ ihr Durchschnitt,
$\psi, \psi', \psi'' \ldots$ Functionen, die zu $Q, Q', Q'' \ldots$
gehören, so reducirt sich die Gruppe des
Körpers $N$ durch gleichzeitige Adjunction von
$\psi, \psi', \psi'' \ldots$ auf $R$.}

Wenn wir nicht bloss eine Wurzel $\psi$ der Hülfsgleichung
$\varphi(t) = 0$ adjungiren, sondern alle mit $\psi$ conjugirten Grössen
$\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{j-1}$, wenn wir also aus $\Omega$ den Körper
\[\Omega'' = \Omega(\psi, \psi_1, \psi_2 \ldots \psi_{j-1})\]
ableiten, so ist nach diesem Satze der Erfolg der, dass die
Gruppe von $N$ in $\Omega''$ der grösste gemeinschaftliche Theiler $R$
aller mit $Q$ conjugirten Gruppen wird, so dass (nach \Go{\Here-s-1-154}{\S.\,154})
$R$ der grösste gemeinschaftliche Theiler aller Gruppen $\pi^{-1}Q\pi$
ist, wenn $\pi$ die Permutationen von $P$ durchläuft.

\emph{Von besonderem Interesse ist nun der Fall, dass alle conjugirten
Gruppen $\pi^{-1}Q\pi$ mit einander identisch sind.} In diesem
Falle ist nach dem Theorem 2. jede der conjugirten Grössen
$\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{j-1}$ in $\Omega(\psi)$ enthalten, die Körper
$\Omega(\psi),\Br  \Omega(\psi_1) \ldots\Br  \Omega(\psi_{j-1})$ und $\Omega(\psi, \psi_1 \ldots \psi_{j-1})$ sind identisch,
und $\Omega(\psi)$ ist ein \emph{Normalkörper} über $\Omega$.

\NFolio{1}{511}Wir nennen daher einen Theiler $Q$ der Gruppe $P$, der diese
Eigenschaft hat, einen \Example{108}\emph{Normaltheiler} (oder normalen Theiler)\footnote{Galois spricht von der eigentlichen Zerlegung (décomposition propre) einer Gruppe; daher der Ausdruck „eigentliche Theiler“ der auch im Gebrauch ist; neuere Schriftsteller bezeichnen die Normaltheiler als „ausgezeichnete oder invariante Untergruppen“.}.

Ist aber $Q$ ein Normaltheiler, so ist die Adjunction einer
einzigen Wurzel $\psi$ der Hülfsgleichung gleichbedeutend mit der
gleichzeitigen Adjunction aller dieser Wurzeln.

5. \emph{Ist $Q$ selbst nicht normal, so ist der grösste
gemeinschaftliche Theiler $R$ aller conjugirten
Theiler $\pi^{-1}Q\pi$ gewiss normal.}

Denn ist eine Permutation $\varkappa$ in $R$, also in allen Gruppen
$\pi^{-1}Q\pi$ enthalten, so gilt das Gleiche auch von jedem $\pi^{-1}\varkappa\pi$,
d.\,h. $\pi^{-1}R\pi$ ist Theiler von $R$, und folglich, da es von gleichem
Grade ist, $= R$.

Eine Gruppe, die ausser sich selbst und der identischen
Gruppe keinen Normaltheiler hat, heisst eine \Example{34}\emph{einfache Gruppe}.
Der Durchschnitt aller mit einer einfachen Gruppe conjugirten
Gruppen ist entweder die Gruppe selbst oder die identische Gruppe.

Ist $Q$ ein Normaltheiler von $P$, und $R$ ein Normaltheiler
von $Q$, so ist zwar $R$ ein Theiler von $P$, aber keineswegs immer
normal. Dagegen ist, wenn $R$ ein Normaltheiler von $P$ ist, $R$
auch Normaltheiler von jedem Theiler $Q$ von $P$, von dem $R$
Theiler ist.

\WSec{1}{156}{Die Gruppe der Resolventen.}{Die Gruppe der Resolventen.}
Die Hülfsgleichung $\varphi(t) = 0$, von der die Bestimmung der
Function $\psi$ abhängt, geht in die Galois'sche Resolvente über,
wenn der Theiler $Q$, zu dem $\psi$ gehört, die identische Gruppe
ist. Denn dann kann nach dem Satze von Lagrange (\Go{\Here-s-1-155}{\S.\,155}, 2.)
jede Function des Körpers $N$, also auch die Wurzeln $\alpha$ selbst
rational durch $\psi$ ausgedrückt werden, und $N$ ist mit $\Omega(\psi)$
identisch.

Wir wollen diese Gleichungen $\varphi(t) = 0$ daher in einem allgemeinen Sinne \emph{Resolventen} nennen. Es sind aber hier zwei
Fälle zu unterscheiden.

\NFolio{1}{512}1. Wenn die conjugirten Gruppen $\pi^{-1}Q\pi$ theilerfremd sind,
so ist die gleichzeitige Adjunction sämmtlicher Wurzeln der
Resolvente $\varphi(t) = 0$ (nach Satz 4., \Go{\Here-s-1-155}{\S.\,155}) gleichbedeutend mit
der Adjunction einer zur Einheitsgruppe gehörigen Function,
und die Lösung der gegebenen Gleichung ist auf die vollständige
Lösung der Resolvente zurückgeführt. Es ist
\[N = \Omega(\psi, \psi_1 \ldots \psi_{j-1}),\]
und eine Galois'sche Resolvente der Gleichung $\varphi(t) = 0$ ist
zugleich eine Galois'sche Resolvente der ursprünglichen Gleichung.
In diesem Falle nennen wir $\varphi(t) = 0$ eine \Example{161}\emph{Totalresolvente}
der gegebenen Gleichung.

2. Haben die conjugirten Gruppen $\pi^{-1}Q\pi$ einen von der
Einheitsgruppe verschiedenen Theiler $R$ vom Grade $r$, der dann
ein Normaltheiler von $P$ ist, so ist die gleichzeitige Adjunction
von sämmtlichen zu $\psi$ conjugirten Functionen gleichbedeutend
mit der Adjunction einer zu $R$ gehörigen Grösse. Die Galois'sche
Resolvente der gegebenen Gleichung ist durch diese Adjunction
noch nicht vollständig gelöst, sondern sie ist nur in Factoren
vom Grade $r$ zerlegt. In diesem Falle heisst $\varphi(t) = 0$ eine
\emph{Partialresolvente}.

Ist $P$ eine \emph{einfache Gruppe}, so existiren nur Totalresolventen,
während, wenn $P$ Normaltheiler hat, zu jedem
solchen Normaltheiler eine Partialresolvente gefunden werden
kann.

Derselbe Unterschied tritt auch hervor, wenn wir die
Galois'sche Gruppe der Resolvente $\varphi(t)$ untersuchen. Diese
Gruppe besteht aus allen Vertauschungen, die in der Reihe der
Grössen
\Weq{e-1-156-1}{1}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
durch Anwendung der sämmtlichen Operationen $\pi$ von $P$ hervorgerufen werden; denn jede Gleichung in $\Omega$ zwischen den Grössen \Go{\Here-e-1-156-1}{(1)}
bleibt richtig, wenn eine solche Permutation vorgenommen wird,
da man die Operationen $\pi$ auf eine solche Gleichung anwenden
kann; und wenn eine Function in $\Omega$ der Grössen \Go{\Here-e-1-156-1}{(1)} alle diese
Permutationen gestattet, so gestattet sie auch alle Permutationen $\pi$
und ist also gleich einer Grösse in $\Omega$.

Es ist nun der Grad dieser Gruppe zu bestimmen. Unter
den Operationen von $P$ werden die und \emph{nur} die unter den
Grössen \Go{\Here-e-1-156-1}{(1)} keine Veränderung hervorrufen, die gleichzeitig in
\NFolio{1}{513}den Gruppen $\pi^{-1}Q\pi$ aller dieser Functionen, also auch in ihrem
grössten gemeinsamen Theiler $R$ vorkommen. Die Operationen
von $R$ mögen mit $\sigma$ bezeichnet sein. Sind dann $\pi$ und $\pi'$ zwei
Operationen, die unter den Grössen \Go{\Here-e-1-156-1}{(1)} dieselbe Permutation
hervorrufen, so wird $\pi'\pi^{-1}$ die ursprüngliche Anordnung der $\psi$
wieder herstellen, also gleich einer der Grössen $\sigma$ sein, oder
\[\pi' = \sigma\pi.\]

Wir haben daher das Ergebniss:

\emph{Die Permutationen der Nebengruppe $R\pi$ und nur
diese rufen unter den Grössen \Go{\Here-e-1-156-1}{(1)} eine und dieselbe
Permutation hervor.}

Der Grad der Galois'schen Gruppe der Resolvente $\varphi(t) = 0$
ist also gleich der Anzahl dieser Nebengruppen, d.\,h. gleich dem
Quotienten $p : r$ oder dem Index des Theilers $R$ von $P$.

Ist $R$ die identische Gruppe, also $r = 1$, und folglich $\varphi(t) = 0$
eine Totalresolvente, so ist der Grad ihrer Gruppe ebenso hoch,
wie der Grad der Gruppe der ursprünglichen Gleichung, und beide
Gruppen sind überdies isomorph. In Bezug auf die Gruppe ist
also nichts gewonnen. Die gegebene Gleichung ist mit der
Resolvente, so verschieden auch ihre Grade sein mögen, äquivalent.

Ist auf der anderen Seite $Q$ ein Normaltheiler, also $R$ mit $Q$
identisch, so ist $\varphi(t) = 0$ eine Partialresolvente und der Grad
ihrer Gruppe ist gleich dem Index $j$ des Theilers $Q$ von $P$.
Nach der Adjunction einer Wurzel dieser Resolvente reducirt
sich die Gruppe der ursprünglichen Gleichung auf $Q$, also auf
den Grad $q$. Es ist also eine Spaltung der Gruppe erfolgt.

Wenn man Resolventen bilden will von möglichst niedrigem
Grade, so hat man Theiler der Gruppe $P$ aufzusuchen von möglichst kleinem Index, also von möglichst hohem Grade; soll aber
gleichzeitig eine Reduction der Gruppe eintreten, so müssen die
Theiler Normaltheiler sein.

\WSec{1}{157}{Reduction der Galois'schen Gruppe durch Adjunction beliebiger Irrationalitäten.}{Reduction der Galois’schen Gruppe durch Adjunction beliebiger Irrationalitäten.}
Die Aufgabe der Lösung einer algebraischen Gleichung wird
nach der Galois'schen Auffassung durch eine andere ersetzt,
\NFolio{1}{514}nämlich durch Adjunction von algebraischen Grössen möglichst
einfacher Natur eine Zerfällung der Galois'schen Resolvente,
also eine Erniedrigung des Grades der Gruppe herbeizuführen.

Wir stellen jetzt die Frage so. In dem ursprünglichen
Körper $\Omega$ ist die Galois'sche Resolvente $g(t)$ irreducibel. Der
Körper $\Omega$ soll zu einem anderen Körper $\Omega'$ so erweitert werden,
dass $g(t)$ reducibel wird. $\Omega'$ soll dabei ein algebraischer Körper
über $\Omega$ sein, und es muss also nach \Go{\Here-s-1-143}{\S.\,143} eine algebraische
Grösse $\varepsilon$ geben, so dass $\Omega' = \Omega(\varepsilon)$ wird. Diese Grösse $\varepsilon$ wird
Wurzel einer gewissen irreducibeln Gleichung in $\Omega$ sein, die
wir mit
\Weq{}{1}{\chi(\varepsilon) = 0}
bezeichnen wollen.

Nehmen wir an, in dem Körper $\Omega(\varepsilon)$ sondere sich von $g(t)$
der irreducible Factor
\Weq{}{2}{g_1(t) = g_1(t, \varepsilon)}
ab, der die Wurzel $t = \varrho$ hat. Den Grad von $g_1(t, \varepsilon)$ wollen wir
mit $q$ bezeichnen und die Wurzeln mit
\Weq{e-1-157-3}{3}{\varrho, \varrho_1, \varrho_2 \ldots \varrho_{q-1};}
so dass
\Weq{e-1-157-4}{4}{g_1(t, \varepsilon) = (t - \varrho)(t - \varrho_1) \ldots (t - \varrho_{q-1}).}

Zunächst ist nun nachzuweisen, dass die in der Gruppe $P$
enthaltenen Substitutionen
\[(\varrho, \varrho), (\varrho, \varrho_1), (\varrho, \varrho_2) \ldots (\varrho, \varrho_{q-1})\]
eine Gruppe $Q$ bilden. Um dies zu zeigen, setzen wir wie
früher (\Go{\Here-s-1-146}{\S.\,146})
\[\varrho_i = \Theta_i(\varrho)\]
und bedenken, dass dann die Gleichung
\[g_1[\Theta_i(t), \varepsilon] = 0\]
eine Wurzel, nämlich $t = \varrho$ mit $g_1(t)$ gemein hat und mithin,
da $g_1(t)$ irreducibel ist, durch $g_1(t)$ theilbar ist. Daraus folgt,
dass, wenn $\varrho_1$ und $\varrho_2$ irgend zwei der Wurzeln \Go{\Here-e-1-157-3}{(3)} sind, auch
$\Theta_i(\varrho_2) = \varrho_3$\Sic{1x114} unter diesen Wurzeln enthalten ist. Es ist aber die
Substitution $(\varrho, \varrho_3)$ aus $(\varrho, \varrho_1)$ und $(\varrho, \varrho_2)$ zusammengesetzt, und
damit ist die Gruppeneigenschaft von $Q$ nachgewiesen. Wir bezeichnen den Index von $Q$ mit $j$ und setzen
\Weq{}{5}{p = jq.}

\NFolio{1}{515}Das Product \Go{\Here-e-1-157-4}{(4)} gestattet nun die Substitutionen der Gruppe $Q$,
und wenn also $\psi$ wie oben eine zu dieser Gruppe gehörige
Function in $N$ bedeutet, so lässt sich nach \Go{\Here-s-1-155}{\S.\,155}, 2. die
Function $g_1(t,\varepsilon)$ rational durch $\psi$ ausdrücken,
d.\,h. $g_1(t,\varepsilon)$ ist eine Function von $t$ im Körper
$j^{\text{ten}}$ Grades $\Omega(\psi)$, und soll demnach durch
$g(t,\psi)$ bezeichnet werden.

Die Grösse $\psi$ ist eine der Wurzeln einer irreducibeln
Gleichung vom Grade $j$
\Weq{e-1-157-6}{6}{\varphi(u) = 0,}
deren übrige Wurzeln $\psi_1, \psi_2 \dots \psi_{j-1}$ sind, und
nach \Go{\Here-e-1-155-6}{\S.\,155, (6)} ist $g(t)$ in die Factoren zerlegbar
\Weq{e-1-157-7}{7}{g(t) = g(t,\psi)\, g(t,\psi_1) \dots g(t,\psi_{j-1}).}

Nun ist
\[g(t,\psi) = g_1(t,\varepsilon),\]
und aus \Go{\Here-e-1-157-7}{(7)} folgt, dass diese Gleichung nicht bestehen bleibt,
wenn auf der linken Seite für $\psi$ eine der anderen Wurzeln
von \Go{\Here-e-1-157-6}{(6)} gesetzt wird. Man kann also für $t$ einen solchen
rationalen Werth setzen, dass die Gleichung
\Weq{e-1-157-8}{8}{g(t,u) - g_1(t,\varepsilon) = 0}
nur die eine Wurzel $u = \psi$ mit der Gleichung \Go{\Here-e-1-157-6}{(6)} gemein hat.
Der grösste gemeinschaftliche Theiler von \Go{\Here-e-1-157-6}{(6)} und \Go{\Here-e-1-157-8}{(8)} ist dann
in Bezug auf $u$ linear, und wenn man darin $u = \psi$ setzt, so
ergiebt sich, \emph{dass $\psi$ rational durch $\varepsilon$
ausdrückbar ist}. Der Körper $\Omega(\psi)$ ist also sicher ein
Theiler des Körpers $\Omega(\varepsilon)$. Der Grad des Körpers
$\Omega(\varepsilon)$, d.\,h. der Grad der Hülfsgleichung
$\chi(\varepsilon) = 0$, ist daher ein Vielfaches von $j$ und
niemals niedriger als $j$. Wenn der Grad der Hülfsgleichung
gleich $j$ ist, was z.\,B. dann immer eintritt, wenn der Grad
von $\chi$ eine Primzahl ist, so ist $\Omega(\varepsilon)$ mit
$\Omega(\psi)$ identisch, d.\,h. $\varepsilon$ ist auch rational
durch $\psi$ ausdrückbar. In diesem Falle sind die conjugirten
Werthe $\varepsilon,\Br  \varepsilon_1 \dots\Br  \varepsilon_{j-1}$ die
sämmtlichen Wurzeln von $\chi = 0$, und man erhält sie, wenn man
in dem rationalen Ausdruck von $\varepsilon$ durch $\psi$ die
Function $\psi$ durch jede der conjugirten Functionen $\psi,
\psi_1 \dots \psi_{j-1}$ ersetzt. Es kann also $\varepsilon$
selbst für $\psi$ genommen werden, und man findet eine
Zerlegung
\[g(t) = g(t,\varepsilon)\, g(t,\varepsilon_1) \dots g(t,\varepsilon_{j-1}).\]

Die Grössen $\varepsilon,\Br  \varepsilon_1,\Br  \varepsilon_2 \dots\Br 
\varepsilon_{j-1}$ gehören sämmtlich dem Körper $\Omega(\varrho)$
an.

\NFolio{1}{516}Diese Resultate sind von grosser Wichtigkeit und verdienen
besonders hervorgehoben zu werden.

Nach Kronecker heissen, wenn $F(x) = 0$ die gegebene
Gleichung ist und $N$ der zugehörige Galois'sche Körper, die
Grössen von $N$ \emph{die der Gleichung $F(x) = 0$ natürlichen
Irrationalitäten}.

Wir haben dann den Satz:

\emph{Jede mögliche Reduction der Galois'schen Gruppe wird
herbeigeführt durch Adjunction einer natürlichen
Irrationalität. Ist $j$ der Index der reducirten Gruppe in
Bezug auf die ursprüngliche, so kann die Reduction nicht
eintreten durch Adjunction eines Körpers von niedrigerem als
dem $j^{\text{ten}}$ Grade. Der Grad kann aber gleich $j$ sein
und dann ist die adjungirte Irrationalität eine natürliche. Ist
der Grad des adjungirten Körpers grösser als $j$, so ist er ein
Vielfaches von $j$.}

\WSec{1}{158}{Imprimitive Gruppen.}{Imprimitive Gruppen.}
Wir machen von unseren allgemeinen Sätzen die Anwendung auf
Gruppen von besonderer Natur. Zunächst nehmen wir die
\emph{imprimitiven Gruppen}. Wir haben im \Go{\Here-s-1-151}{\S.\,151} gesehen, dass, wenn
$f(x) = 0$ eine irreducibele Gleichung $n^{\text{ten}}$
Grades mit imprimitiver Gruppe ist, sich $n$ so in zwei
Factoren $r \boldsymbol{.} s$ zerlegen lässt, dass die Wurzeln in
$s$ Reihen von je $r$ Gliedern zerfallen:
\Weq{}{1}{\begin{aligned}
A &= \alpha,\ \alpha_1 \dots \alpha_{r-1},\\
B &= \beta,\ \beta_1 \dots \beta_{r-1},\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
S &= \sigma,\ \sigma_1 \dots \sigma_{r-1},
\end{aligned}}
und dass durch die Permutationen der Gruppe $P$ die Grössen der
einzelnen Reihen nicht von einander getrennt, sondern nur unter
einander permutirt werden, während andererseits die Reihen
wieder unter sich permutirt werden.

Unter den Permutationen der Galois'schen Gruppe $P$ von $f(x)$
wird es nun gewisse geben, deren Inbegriff wir mit $Q$
\NFolio{1}{517}bezeichnen, die die einzelnen Reihen $A, B \dots S$ an ihrer
Stelle lassen und nur die Indices in jeder Reihe permutiren.
Diese Permutationen bilden für sich eine Gruppe, da durch die
Zusammensetzung von zweien unter ihnen die Reihen $A, B \dots
S$ nicht vertauscht werden können. Diese Gruppe $Q$ ist ein
\emph{Normaltheiler} von $P$. Denn ist $\varkappa$ eine Permutation von
$Q$, und $\pi$ eine aus $P$, so gehört die zusammengesetzte
Permutation $\pi^{-1} \varkappa \pi$ wieder zu $Q$, weil die
Permutation unter den $A, B \dots S$, die durch $\pi^{-1}$
hervorgerufen ist, durch $\varkappa$ nicht geändert und durch
$\pi$ wieder rückgängig gemacht wird. Die Gruppe $Q$ ist
intransitiv, und durch Adjunction einer zu $Q$ gehörigen
Function $\psi$ wird nicht nur die Galois'sche Resolvente
reducibel, sondern die Function $f(x)$ selbst zerfällt in $s$
Factoren vom $r^{\text{ten}}$ Grade,
\Weq{e-1-158-2}{2}{f(x) = f_\alpha(x,\psi)\, f_\beta(x,\psi) \dots f_\sigma(x,\psi).}

Die Wurzeln von $f_\alpha(x,\psi) = 0$ sind die Grössen $\alpha$,
und die Galois'sche Gruppe dieser Gleichung besteht aus allen
Permutationen, die durch $Q$ unter den $\alpha$ hervorgerufen
werden.

Die Grösse $\psi$ ist, wenn $j$ der Index des Theilers $Q$ von
$P$ ist, Wurzel einer Partialresolvente $j^{\text{ten}}$
Grades $\chi(u) = 0$, die eine Normalgleichung und also ihre
eigene Galois'sche Resolvente ist (\Go{\Here-s-1-155}{\S.\,155}). Bezeichnen wir
ihre Wurzeln mit
\Weq{}{3}{\psi,\ \psi_1,\ \psi_2 \dots \psi_{j-1},}
so besteht die Galois'sche Gruppe dieser Resolvente aus den
Substitutionen
\Weq{}{4}{(\psi,\psi),\ (\psi,\psi_1),\ (\psi,\psi_2) \dots (\psi,\psi_{j-1}),}
die durch die Permutationen der Nebengruppen
\Weq{}{5}{Q,\ Q\pi_1,\ Q\pi_2 \dots Q\pi_{j-1}}
hervorgerufen werden. Jede dieser Nebengruppen bringt eine
gewisse Permutation unter den Reihen $A, B \dots S$ hervor, und
zwar sind diese Permutationen alle von einander verschieden;
denn wenn etwa durch $\pi_1$ und $\pi_2$ dieselbe Permutation
unter den Reihen hervorgerufen wird, so gehört $\pi_2 \pi_1^{-1}$
zu $Q$ und $Q\pi_1$, $Q\pi_2$ sind nicht verschiedene
Nebengruppen. Die Permutationsgruppe der Partialresolvente
$\chi(u) = 0$ ist also mit der Gruppe der Permutationen, die
durch $P$ unter den Reihen $A, B \dots S$ hervorgerufen werden,
isomorph.

Verstehen wir unter $Q_\alpha$ den Inbegriff der Permutationen
von $P$, durch die die Reihe $A$ nicht verschoben wird, so ist
$Q_\alpha$
\NFolio{1}{518}gewiss eine Gruppe. Ist $\pi_\beta$ eine Permutation, durch die
die Reihe $A$ in die Reihe $B$ übergeht, die nach der
Voraussetzung der Transitivität in $P$ existiren muss, so ist
$Q_\alpha \pi_\beta$ eine Nebengruppe zu $Q_\alpha$, durch die
$A$ in $B$ übergeht. $\pi_\beta^{-1} Q_\alpha \pi_\beta =
Q_\beta$ ist eine zu $Q_\alpha$ conjugirte Gruppe, und zwar die,
durch deren Permutation die Reihe $B$ nicht verschoben wird.
Auf diese Weise erhalten wir die conjugirten Gruppen
\[Q_\alpha,\ Q_\beta \dots Q_\sigma,\]
deren grösster gemeinschaftlicher Theiler die vorhin
betrachtete Gruppe $Q$ vom Index $j$ ist.

Eine zu $Q_\alpha$ gehörige Function $y_\alpha$ ist die Wurzel
einer Gleichung vom $s^{\text{ten}}$ Grade in $\Omega$,
$\varphi(y) = 0$, und die übrigen Wurzeln $y_\beta \dots y_\sigma$
gehen aus $y_\alpha$ hervor durch Anwendung der Permutationen
der Nebengruppen $Q_\alpha \pi_\beta,\Br  \dots\Br  Q_\alpha \pi_\sigma$.
Die vorhin gefundene Gleichung $\chi(u) = 0$ vom Grade $j$ ist
die Galois'sche Resolvente der Gleichung $\varphi(y) = 0$. Wir
haben oben bemerkt, dass die Gruppe der Gleichung $\chi(u) = 0$
vom Grade $j$ isomorph ist mit der Gruppe der Permutationen,
die durch $P$ unter den Systemen der $A, B \dots S$
hervorgerufen werden. Da aber wegen der Transitivität von $P$
auch diese Systeme transitiv in einander übergehen, so muss $j$
nach dem Satze \Go{\Here-s-1-154}{\S.\,154}, 7. durch $s$ theilbar sein, und in dem
besonderen Falle, wo $j$ eine Primzahl ist, muss $j = s$ sein.

Die gleichzeitige Adjunction sämmtlicher Wurzeln von $\varphi(y)$
hat denselben Erfolg wie die Adjunction der Function $\psi$,
nämlich den, die Gruppe der Gleichung $f(x) = 0$ von $P$ auf $Q$
zu reduciren.

Durch Adjunction von $y_\alpha$ sondert sich von $f(x)$ ein
rationaler Factor $f(x, y_\alpha)$ ab, dessen Wurzeln die
Grössen der Reihe $A$ sind, und durch Adjunction der übrigen $y$
erhält man die Zerlegung
\Weq{}{6}{f(x) = f(x,y_\alpha)\, f(x,y_\beta) \dots f(x,y_\sigma),}
und diese Functionen $f(x,y_\alpha),\Br  f(x,y_\beta) \dots\Br 
f(x,y_\sigma)$ stimmen überein mit den Factoren in \Go{\Here-e-1-158-2}{(2)},
$f_\alpha(x,\psi),\Br  f_\beta(x,\psi) \dots\Br  f_\sigma(x,\psi)$.

Zu bemerken ist hierbei noch, dass $f(x,y_\alpha)$ im Körper
$\Omega(y_\alpha)$ irreducibel ist. Denn wegen der
vorausgesetzten Irreducibilität von $f(x)$ giebt es in $P$
Permutationen, durch die $\alpha$ in jedes $\alpha_i$
übergeführt wird, und diese Permutationen gehören zu
$Q_\alpha$. Wenn also eine rationale Function $\varphi(x,
y_\alpha)$ für $x = \alpha$ verschwindet,
\NFolio{1}{519}so muss jedes $\varphi(\alpha_i, y_\alpha)$ gleich Null sein, d.\,h. $\varphi(x, y_\alpha)$ muss
durch $f(x, y_\alpha)$ theilbar sein. Es folgt aber hieraus nicht, dass
$f(x, y_\alpha) = f_\alpha(x, \psi)$ auch im Körper $\Omega(\psi)$ irreducibel ist.

Dies sind dieselben Sätze, wie im \Go{\Here-s-1-151}{\S.\,151}. Es ist dort noch
gezeigt, dass man für $y_\alpha$ eine Function von $\alpha$ allein nehmen kann,
worauf wir nicht nochmals eingehen wollen.

Von Interesse ist es aber, den Zusammenhang der Galois'schen
Gruppen der einzelnen Factoren $f(x, y_\alpha),\Br  f(x, y_\beta),\Br  \ldots\Br  f(x, y_\sigma)$
zu verfolgen. Wir haben schon oben gesehen, dass man die
Gruppe des Factors $f(x, y_\alpha)$ im Körper $\Omega(\psi)$ erhält, wenn man
alle Permutationen der $\alpha$ aufsucht, die durch $Q$ hervorgerufen
werden. Wir wollen diese Gruppe mit $P_\alpha$ bezeichnen, und ebenso
für die anderen Factoren die Zeichen $P_\beta, \ldots P_\sigma$ gebrauchen.

Wir greifen aus $P$ irgend $s - 1$ Permutationen $\pi_\beta \ldots \pi_\sigma$
von der Art heraus, dass durch $\pi_\beta$ die Reihe $A$ in $B$ etc.
durch $\pi_\sigma$ die Reihe $A$ in $S$ übergeht, und wir wollen nun der
Einfachheit halber, was offenbar noch vollkommen freisteht, die
Bezeichnung der $\beta, \ldots \sigma$ so gewählt annehmen, dass $\pi_\beta, \ldots \pi_\sigma$
folgende Vertauschungen hervorrufen:
\[\begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \beta_0, & \beta_1 & \ldots & \beta_{r-1} \end{pmatrix}, \ldots
\begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \sigma_0, & \sigma_1 & \ldots & \sigma_{r-1} \end{pmatrix}.\]

Es sei nun $\varkappa$ irgend ein Element von $Q$, das unter den $\alpha$ die
Vertauschung
\[(\alpha) = \begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \alpha_{a_0}, & \alpha_{a_1} & \ldots & \alpha_{a_{r-1}} \end{pmatrix}\]
bewirkt, dann ist
\[\varkappa_\beta = \pi_\beta^{-1} \varkappa \pi_\beta\]
ebenfalls in $Q$ enthalten, und es wird durch $\varkappa_\beta$ unter den $\beta$ die
Vertauschung
\[(\beta) = \begin{pmatrix} \beta_0, & \beta_1 & \ldots & \beta_{r-1} \\ \beta_{a_0}, & \beta_{a_1} & \ldots & \beta_{a_{r-1}} \end{pmatrix},\]
also unter den Indices der $\beta$ genau dieselbe Permutation hervorgerufen,
wie durch $\varkappa$ unter den Indices von $\alpha$. Nehmen wir
$(\beta)$ und ein zugehöriges $\varkappa_\beta$ als gegeben an, so ergiebt $\pi_\beta \varkappa_\beta \pi_\beta^{-1}$
wieder $\varkappa$, so dass also die durch $Q$ hervorgerufenen Permutationen
der $\beta$ genau übereinstimmen mit denen, die unter den
$\alpha$ hervorgerufen werden; und dasselbe gilt für die übrigen
Reihen. Damit ist aber der Satz bewiesen.

\NFolio{1}{520}1. \emph{Bei einer irreducibeln imprimitiven Gleichung
können in den einzelnen Reihen die Wurzeln
so bezeichnet werden, dass die Theilgleichungen}
$f(x, y_\alpha) = 0,\Br  f(x, y_\beta) = 0,\Br  \ldots\Br  f(x, y_\sigma) = 0$ im Körper
$\Omega(\psi)$ \emph{alle dieselbe Gruppe bekommen}.

Will man die Bezeichnung der Wurzeln nicht in der angegebenen
Weise wählen, so werden die Gruppen wenigstens
isomorph.

Wir stellen noch die Frage, die gewissermaassen durch die
Umkehrung dieses Satzes beantwortet wird: \emph{Wann hat eine
transitive Gruppe einen intransitiven Normaltheiler?}

Ist $P$ eine transitive Permutationsgruppe und $Q$ ein intransitiver
Normaltheiler von $P$, so möge
\[A = \alpha, \alpha_1 \ldots \alpha_{r-1}\]
eines der Systeme sein, deren Elemente durch $Q$ nur unter einander
vertauscht werden, so jedoch, dass die Elemente von $A$
durch $Q$ transitiv verbunden sind, d.\,h. dass durch Permutationen
aus $Q$ jedes $\alpha$ in jedes andere $\alpha$ übergehen kann. Wenn nun
durch ein Element $\pi$ aus $P$ die Grössen $A$ in
\[B = \beta, \beta_1 \ldots \beta_{r-1}\]
übergehen, so müssen diese Elemente entweder alle mit den $\alpha$
übereinstimmen, oder alle von den $\alpha$ verschieden sein; denn
durch die Gruppe $\pi^{-1} Q \pi$, die nach Voraussetzung mit $Q$ identisch
ist, werden die $\beta$ nur unter einander vertauscht, und zwar
ebenso wie die $\alpha$, also transitiv. Wenn also in $B$ nur ein Theil
der $\alpha$ vorkäme, so würden gegen die Voraussetzung durch $Q$
diese $\alpha$ mit anderen nicht in $A$ vorkommenden Grössen vertauscht
werden.

Sind durch die $A$ nicht alle Elemente erschöpft, auf die
sich die Permutationen von $P$ erstrecken, so giebt es, da $P$
transitiv ist, eine Permutation $\pi$, durch die $A$ in ein ganz davon
verschiedenes System $B$ übergeführt wird. Ist $\varkappa$ eine Permutation
aus $Q$, so wird durch die gleichfalls zu $Q$ gehörige Permutation
$\pi^{-1} \varkappa \pi$ dieselbe Vertauschung unter den Indices der $\beta$
hervorgerufen wie durch $\varkappa$ unter den Indices der $\alpha$. Daraus
folgt, dass durch $Q$ auch die $\beta$ nur unter einander permutirt
werden. Wenn mit $A$ und $B$ die Elemente noch nicht erschöpft
sind, so kann man in derselben Weise ein drittes System $C$
bilden, das durch $\pi'$ aus $A$ und durch $\pi^{-1}\pi'$ aus $B$ entsteht,
\NFolio{1}{521}und das weder mit $A$ noch mit $B$ ein Element gemein hat. So
fährt man fort, bis alle Elemente erschöpft sind, und kommt zu
folgendem Satze:

2. \emph{Eine transitive Gruppe hat nur wenn sie imprimitiv
ist, einen von der identischen Gruppe
verschiedenen intransitiven Normaltheiler. Die
Systeme der Intransitivität des Normaltheilers
sind Systeme der Imprimivität\Sic{1x115} der gegebenen
Gruppe.}

In Bezug auf die Gleichungen können wir mit Rücksicht auf
1. den Satz 2. auch so aussprechen:

3. \emph{Eine irreducible Gleichung $f(x) = 0$ zerfällt,
wenn sie durch Adjunction aller Wurzeln einer
Resolvente oder einer Wurzel einer Normalgleichung
$j^{\text{ten}}$ Grades reducibel wird, in mehrere
irreducible Factoren von gleichem Grade und
von gleicher Gruppe. Die Anzahl dieser Factoren
ist ein Theiler des Grades $j$ und ist gleich $j$,
wenn $j$ eine Primzahl ist.}

Wenn also eine irreducible primitive Gleichung durch
Adjunction der Wurzeln einer Resolvente reducirt wird, so zerfällt
sie in lineare Factoren, d.\,h. sie ist vollständig gelöst.
Dieser Fall tritt immer ein, wenn der Grad der Gleichung
$f(x) = 0$ eine Primzahl ist, weil eine solche Gleichung nicht
imprimitiv sein kann.

\UnitStart{c-1-15}{1}{Abschnitt 15. Cyklische Gleichungen.}{Band I, Abschnitt 15}
\NextFolio{1}{522}\ChapterHead{Fünfzehnter Abschnitt.}{Cyklische Gleichungen.}
\WSec{1}{159}{Cubische Gleichungen.}{Cubische Gleichungen.}
Wir wollen von dem jetzt gewonnenen Standpunkte aus zunächst die
Auflösung der Gleichungen dritten und vierten Grades
betrachten.

Die Gruppe der Permutationen von drei Ziffern besteht aus
sechs Elementen, nämlich aus der identischen Permutation 1, aus
zwei dreigliedrigen Cyklen und drei Transpositionen:
\Weq{e-1-159-1}{1}{\begin{array}{ccc} 1 & (0,\,1,\,2) & (0,\,2,\,1) \\ (1,\,2) & (2,\,0) & (0,\,1). \end{array}}

Die drei ersten
\[1, \; (0,\,1,\,2) \quad (0,\,2,\,1)\]
bilden die alternirende Gruppe, sie besteht aus den Potenzen der
cyklischen Permutation $\pi = (0, 1, 2)$:
\Weq{e-1-159-2}{2}{\pi^0 = 1, \; \pi, \; \pi^2}
und wird daher \emph{cyklische Gruppe} genannt.

Es seien nun $\alpha, \alpha_1, \alpha_2$ die drei Wurzeln der cubischen
Gleichung:
\Weq{e-1-159-3}{3}{f(x) = x^3 - ax^2 + bx - c = 0.}

Legen wir den Körper $\Omega$ zu Grunde, der aus allen rationalen
Functionen der unabhängigen Veränderlichen $a, b, c$ besteht,
so ist \Go{\Here-e-1-159-1}{(1)} die Gruppe dieser Gleichung; wenn wir aber
\Weq{}{4}{\sqrt{D} = (\alpha - \alpha_1)(\alpha - \alpha_2)(\alpha_1 - \alpha_2)}
\NFolio{1}{523}adjungiren, worin
\Weq{}{5}{D = + a^2b^2 + 18\,abc - 4a^3c - 4b^3 - 27c^2}
die Discriminante der Gleichung \Go{\Here-e-1-159-3}{(3)} ist, so reducirt sich die Gruppe
auf \Go{\Here-e-1-159-2}{(2)}.

In dem Körper $\Omega'$, der durch diese Adjunction aus $\Omega$
entsteht, kann jede Wurzel rational durch jede andere ausgedrückt
werden, denn es ist
\[\begin{gathered}
\alpha_1 + \alpha_2 = a - \alpha\\
\alpha_1 - \alpha_2 = \dfrac{\sqrt{D}}{f'(\alpha)},
\end{gathered}\]
also
\Weq{}{6}{\begin{gathered}
2\alpha_1 = a - \alpha + \dfrac{\sqrt{D}}{f'(\alpha)}\\
2\alpha_2 = a - \alpha - \dfrac{\sqrt{D}}{f'(\alpha)},
\end{gathered}}
und hierin können die Vertauschungen $\pi$, $\pi^2$ ausgeführt
werden. Die cubische Gleichung ist also nach Adjunction von $\sqrt{D}$
ihre eigene Galois'sche Resolvente.

Alles dies bleibt gültig, wenn der Rationalitätsbereich irgend
ein specieller Körper $\Omega$ ist, in dem $a$, $b$, $c$ und
$\sqrt{D}$ enthalten sind, wenn nicht $f(x)$ selbst in $\Omega$
reducibel ist, also eine rationale Wurzel hat. Denn ausser sich
selbst und der cyklischen Gruppe \Go{\Here-e-1-159-2}{(2)} hat die Gruppe \Go{\Here-e-1-159-1}{(1)} nur noch
intransitive Theiler, nämlich die Einheitsgruppe und drei Gruppen
vom Typus (1, 2).

Wollen wir die cubische Gleichung nun auflösen, d.\,h. auf eine
reine cubische Gleichung zurückführen, so müssen wir eine
Function $v$ der Wurzeln suchen, die zwar nicht selbst, deren Cubus
aber die cyklische Permutation $\pi$ gestattet. Eine solche Function
kann aber nur existiren, wenn die dritten Einheitswurzeln, oder, was
dasselbe ist, $\sqrt{-3}$ dem Körper $\Omega$ adjungirt wird; denn
$v$ muss durch Anwendung von $\pi$ eine dritte Einheitswurzel als
Factor erhalten.

Durch diese Adjunction kann eine Reduction der Gruppe nicht
eintreten, weil die Gruppe \Go{\Here-e-1-159-2}{(2)} ausser der Einheitsgruppe keinen
Theiler hat und die Reduction auf die Einheitsgruppe nicht durch
eine quadratische, sondern nur durch eine cubische Gleichung
geschehen kann (\Go{\Here-s-1-157}{\S.\,157}). Wir setzen also
\[\varepsilon = \dfrac{-1+\sqrt{-3}}{2}, \qquad
\varepsilon^2 = \dfrac{-1-\sqrt{-3}}{3}
\Sic{1x116}\]
\NFolio{1}{524}und
\Weq{e-1-159-7}{7}{\begin{gathered}
v = \alpha + \varepsilon\alpha_1 + \varepsilon^2\alpha_2 \\
v' = \alpha + \varepsilon^2\alpha_1 + \varepsilon\alpha_2;
\end{gathered}}
dann ist der Erfolg von $\pi$ der, dass $v$ in $\varepsilon^2 v$, $v'$ in $\varepsilon v'$ übergeht, während $v^3$, $v'^3$ und $vv'$ ungeändert bleiben, also in dem Körper $\Omega'$ enthalten sind. Es hat keine Schwierigkeit, diese Grössen zu berechnen. Setzen wir zur Abkürzung
\[\begin{gathered}
A = \alpha^2\alpha_1 + \alpha_1^2\alpha_2 + \alpha_2^2\alpha, \\
A' = \alpha_1^2\alpha + \alpha_2^2\alpha_1 + \alpha^2\alpha_2,
\end{gathered}\]
so ist
\[\begin{gathered}
A + A' = ab - 3c \\
A - A' = \sqrt{D},
\end{gathered}\]
und für $v^3$ erhält man
\[v^3 = \alpha^3 + \alpha_1^3 + \alpha_2^3 + 6\alpha\alpha_1\alpha_2 + 3\varepsilon A + 3\varepsilon^2 A',\]
also
\Weq{e-1-159-8}{8}{v^3 = a^3 - \frac{9}{2}ab + \frac{27}{2}c + \frac{3}{2}\sqrt{-3D},}
und ebenso
\Weq{e-1-159-9}{9}{v'^3 = a^3 - \frac{9}{2}ab + \frac{27}{2}c - \frac{3}{2}\sqrt{-3D}.}

Es ist aber auch
\Weq{e-1-159-10}{10}{vv' = \alpha^2 + \alpha_1^2 + \alpha_2^2 - \alpha\alpha_1 - \alpha\alpha_2 - \alpha_1\alpha_2 = a^2 - 3b,}
und aus \Go{\Here-e-1-159-8}{(8)}, \Go{\Here-e-1-159-9}{(9)}, \Go{\Here-e-1-159-10}{(10)} erhält man in Uebereinstimmung mit einer früheren Formel [\Go{\Here-e-1-47-8}{\S.\,47, (8)}]
\[27D = 4(a^2 - 3b)^3 - (2a^3 - 9ab + 27c)^2.\]

Fügt man zu \Go{\Here-e-1-159-7}{(7)} noch die Gleichung
\[a = \alpha + \alpha_1 + \alpha_2,\]
so findet man in Uebereinstimmung mit der Cardanischen Formel
\[\begin{gathered}
3\alpha = a + v + v' \\
3\alpha_1 = a + \varepsilon^2 v + \varepsilon v' \\
3\alpha_2 = a + \varepsilon v + \varepsilon^2 v'.
\end{gathered}\]

\WSec{1}{160}{Permutationsgruppen von vier Elementen.}{Permutationsgruppen von vier Elementen.}
Ein gutes Beispiel für die Galois'sche Theorie bieten die Gleichungen vierten Grades, wo die Verhältnisse so einfach
\NFolio{1}{525}liegen, dass sich Alles leicht übersehen lässt, und doch die wichtigsten Erscheinungen der Gruppenbildung dabei zu Tage treten.

Aus vier Ziffern, 0, 1, 2, 3, lassen sich 24 Permutationen bilden, und so hoch ist also der Grad der Galois'schen Gruppe der \emph{allgemeinen} Gleichung vierten Grades im Körper der rationalen Functionen der Coëfficienten (vgl. den Schluss von \Go{\Here-s-1-149}{\S.\,149}). Wir stellen diese Permutationen durch ihre Cyklen in folgender Weise dar, wobei 1 die identische Permutation bedeutet:
\Weq{}{1}{\begin{gathered}
P = 1, \quad (0,1), \quad (0,2), \quad (0,3), \quad (1,2), \quad (1,3), \quad (2,3) \\
(0,1)(2,3), \quad (0,2)(1,3), \quad (0,3)(1,2) \\
(0,1,2), \quad (0,1,3), \quad (0,2,3), \quad (1,2,3) \\
(0,2,1), \quad (0,3,1), \quad (0,3,2), \quad (1,3,2) \\
(0,1,2,3), \quad (0,1,3,2), \quad (0,2,3,1) \\
(0,2,1,3), \quad (0,3,1,2), \quad (0,3,2,1).
\end{gathered}}

Wir haben also in $P$ ausser der identischen Permutation sechs Transpositionen, acht dreigliedrige, sechs viergliedrige Cyklen und drei Permutationen von der Form $(0,1)(2,3)$, die wir \emph{Transpositionspaare} nennen wollen.

In $P$ ist die alternirende Gruppe vom Grade 12 als Normaltheiler enthalten. Diese Gruppe kann keine einzelne Transposition und keine viergliedrige cyklische Permutation enthalten, und es bleiben also folgende übrig:
\Weq{}{2}{\begin{gathered}
Q = 1, \quad (0,1)(2,3), \quad (0,2)(1,3), \quad (0,3)(1,2) \\
(0,1,2), \quad (0,1,3), \quad (0,2,3), \quad (1,2,3) \\
(0,2,1), \quad (0,3,1), \quad (0,3,2), \quad (1,3,2).
\end{gathered}}

Wir wollen nun alle vorhandenen Theiler der Gruppe $P$ aufsuchen. Dabei lassen wir die intransitiven Gruppen beiseite, die alle entweder aus drei oder aus sechs Permutationen von nur drei Elementen, oder aus den Permutationen von zwei Paaren von zwei Elementen bestehen. Wir suchen also nur die \emph{transitiven Theiler} von $P$ auf. Ausserdem beschränken wir uns bei einem System conjugirter Theiler auf einen Repräsentanten, aus dem die anderen ja durch Ziffernvertauschung hergeleitet werden können (\Go{\Here-s-1-154}{\S.\,154}, 6.).

Eine wesentliche Vereinfachung wird durch folgende beiden Sätze herbeigeführt:

1. \emph{Wenn eine transitive Permutationsgruppe von vier Ziffern einen dreigliedrigen Cyklus enthält,}
\NFolio{1}{526}\emph{so ist sie die symmetrische oder die alternirende Gruppe}, und

2. \emph{wenn sie zwei Transpositionen mit einem gemeinsamen Element enthält, so ist sie die symmetrische Gruppe.}

Wenn nämlich in einer Gruppe der Cyklus $(0,1,2)$ vorkommt, und die Gruppe ausserdem transitiv ist, so enthält sie eine Permutation $\pi$, durch die 0 in 3 übergeführt wird. In dem dreigliedrigen Cyklus $\pi^{-1}(0,1,2)\pi$ kommt also gewiss die Ziffer 3 vor; er ist also etwa $(0,1,3)$, und demnach haben wir in der Gruppe
\[\begin{gathered}
(0,1,2), \quad (0,1,2)^2 = (0,2,1) \\
(0,1,3), \quad (0,1,3)^2 = (0,3,1) \\
(0,1,2)(0,3,1) = (1,2,3) \\
(1,2,3)^2 = (1,3,2) \\
(0,3,1)(0,1,2) = (0,3,2) \\
(0,3,2)^2 = (0,2,3),
\end{gathered}\]
d.\,h. alle überhaupt vorhandenen dreigliedrigen Cyklen. Demnach kommen alle Permutationen der alternirenden Gruppe in der fraglichen Gruppe vor (\Go{\Here-s-1-153}{\S.\,153}), und sie ist also entweder damit erschöpft, oder sie enthält noch eine Permutation der zweiten Art und ist dann die symmetrische Gruppe.

Enthält aber eine transitive Gruppe die beiden Transpositionen $(0,1)$, $(0,2)$, so enthält sie auch
\[(0,1)(0,2) = (0,1,2),\]
und damit die ganze alternirende Gruppe, und da sie auch eine Transposition enthält, so ist es die symmetrische Gruppe.

Wenn also nun eine von $P$ und $Q$ verschiedene Gruppe zunächst eine Transposition $(0,2)$ enthält, so muss sie, wenn sie transitiv ist, auch $(1,3)$ enthalten, und demnach die ganze intransitive Gruppe vierten Grades:
\Weq{e-1-160-3}{3}{1, \quad (0,2), \quad (1,3), \quad (0,2)(1,3).}

Soll also die Gruppe transitiv sein, so müssen noch weitere Permutationen dazu kommen. Diese können nur unter den viergliedrigen Cyklen oder unter den Transpositionspaaren gesucht werden. Ein viergliedriger Cyklus aber, in dem 0 und 2 cyklisch an einander stossen, kann nicht vorkommen, weil er, mit $(0,2)$ combinirt, einen dreigliedrigen Cyklus geben würde, wie:
\[(0,2)(0,2,3,1) = (0,3,1).\]

\NFolio{1}{527}Ebenso können nicht 1 und 3 cyklisch an einander stossen, und es bleiben also nur folgende übrig:
\Weq{e-1-160-4}{4}{(0,1,2,3), \quad (0,3,2,1), \quad (0,3)(1,2), \quad (0,1)(2,3).}

Wenn aber von diesen Permutationen eine zu \Go{\Here-e-1-160-3}{(3)} hinzutritt, so müssen auch alle anderen aufgenommen werden, denn es ist
\[\begin{gathered}
(0,2)(0,1,2,3) = (0,3)(1,2) \\
(1,3)(0,1,2,3) = (0,1)(2,3) \\
(0,2)(1,3)(0,1,2,3) = (0,3,2,1),
\end{gathered}\]
und man kann also durch Vermittelung der Transpositionen $(0,2)$ und $(1,3)$ jede der Permutationen \Go{\Here-e-1-160-4}{(4)} aus jeder anderen herleiten. Aus der Voraussetzung also, dass überhaupt in einer von $P$ und $Q$ verschiedenen transitiven Gruppe eine Transposition vorkommt, folgt, dass dies die Gruppe achten Grades
\Weq{}{5}{\begin{gathered}
P_1 = 1, \quad (0,2), \quad (1,3), \quad (0,2)(1,3), \quad (0,1)(2,3), \quad (0,3)(1,2) \\
(0,1,2,3), \quad (0,3,2,1)
\end{gathered}}
oder wenigstens eine damit conjugirte sein muss.

Dass $P_1$ wirklich eine Gruppe ist, erkennt man leicht, wenn man je zwei seiner Permutationen zusammensetzt.

Es giebt drei verschiedene mit $P_1$ conjugirte Gruppen, die man erhält, wenn man statt von $(0,2)$, $(1,3)$ von den Transpositionen $(0,1)$, $(2,3)$ oder $(0,3)$, $(1,2)$ ausgeht. Der Durchschnitt dieser drei Gruppen ist ein Normaltheiler von $P$ und zugleich von $Q$, nämlich
\Weq{e-1-160-6}{6}{Q_1 = 1, \quad (0,2)(1,3), \quad (0,1)(2,3), \quad (0,3)(1,2).}

Wenn eine transitive, von $P$ und $Q$ verschiedene Gruppe keine Transposition enthält, so enthält sie entweder keinen viergliedrigen Cyklus und ist dann mit \Go{\Here-e-1-160-6}{(6)} identisch, oder sie enthält einen viergliedrigen Cyklus und enthält dann auch die ganze cyklische Gruppe, wie
\Weq{}{7}{P_2 = 1, \quad (0,1,2,3), \quad (0,2)(1,3), \quad (0,3,2,1).}

Enthält eine solche Gruppe noch einen zweiten viergliedrigen Cyklus, etwa $(0,1,3,2)$, so ist sie wegen $(0,1,2,3)(0,1,3,2) = (0,3,1)$ die symmetrische Gruppe. Enthält sie aber ausser $P_2$ noch eine der Permutationen von \Go{\Here-e-1-160-6}{(6)}, etwa $(0,1)(2,3)$, so ist sie wegen
\[(0,1,2,3)(0,1)(2,3) = (1,3)\]
mit $P_1$ identisch.

\NFolio{1}{528}Aus $P_2$ gehen ebenfalls drei conjugirte Gruppen hervor, die aber ausser 1 keinen gemeinschaftlichen Theiler haben.

\emph{Es giebt also ausser $P$, $Q$, $P_1$, $Q_1$, $P_2$ und den mit $P_1$ und $P_2$ conjugirten Theilern von $P$ keine transitiven Permutationsgruppen von vier Elementen.}

Unter den intransitiven Gruppen verdient noch die Gruppe \Go{\Here-e-1-160-3}{(3)}:
\[P_3 = 1, \ (0,2), \ (1,3), \ (0,2)(1,3),\]
hervorgehoben zu werden, die gleichfalls zu einem System von drei conjugirten Gruppen Anlass giebt.

\WSec{1}{161}{Auflösung der biquadratischen Gleichungen.}{Auflösung der biquadratischen Gleichungen.}
Die verschiedenen Methoden der Auflösung der biquadratischen Gleichungen unterscheiden sich von einander durch die Reihenfolge, in der die verschiedenen Divisoren der Gruppe $P$ benutzt werden.

Es seien $\alpha$, $\alpha_1$, $\alpha_2$, $\alpha_3$ die Wurzeln der biquadratischen Gleichung
\Weq{}{1}{f(x) = x^4 - a_1x^3 + a_2x^2 - a_3x + a_4 = 0.}

Wir bezeichnen mit $D$ die Discriminante und setzen
\Weq{}{2}{\sqrt{D} = (\alpha-\alpha_1)(\alpha-\alpha_2)(\alpha-\alpha_3)(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_2-\alpha_3).}
Ausserdem erinnern wir noch an die Ausdrücke für die Invarianten (\Go{\Here-s-1-64}{\S.\,64}):
\Weq{}{3}{A = a_2^2 - 3a_1a_3 + 12a_4}
\Weq{}{4}{\Tight B = 27a_1^2a_4 + 27a_3^2 + 2a_2^3 - 72a_2a_4 - 9a_1a_2a_3,}
durch die man $D$ in der Form ausdrückt:
\Weq{}{5}{27D = 4A^3 - B^2.}

Adjungirt man zunächst $\sqrt{D}$, so reducirt sich die Gruppe der Gleichung auf $Q$, und wenn man weiter eine zu $Q_1$ gehörige Function sucht, so wird durch diese die Gruppe auf $Q_1$ reducirt. Da $Q_1$ innerhalb $Q$ den Index 3 hat, so wird eine solche Function von einer cubischen Gleichung abhängen, und zwar, da $Q_1$ ein Normaltheiler von $Q$ ist, von einer Normalgleichung. Nehmen wir z.\,B.
\Weq{}{6}{y = (\alpha-\alpha_1)(\alpha_2-\alpha_3)}
\NFolio{1}{529}als eine zu $Q_1$ gehörige Function, so sind die beiden dazu conjugirten Werthe
\Weq{}{7}{\begin{aligned}
y_1 &= (\alpha-\alpha_2)(\alpha_3-\alpha_1)\\
y_2 &= (\alpha-\alpha_3)(\alpha_1-\alpha_2).
\end{aligned}}

Diese drei Grössen sind die Wurzeln einer cubischen Partialresolvente, deren Coëfficienten als Invarianten von $f$ leicht zu bilden sind (vergl. \Go{\Here-s-1-64}{\S.\,64}, 65, wo die Grössen $y$, $y_1$, $y_2$ mit $U$, $V$, $W$ bezeichnet waren). Die Gleichung wird
\Weq{e-1-161-8}{8}{y^3 - Ay + \sqrt{D} = 0.}

Ihre Discriminante ist $B^2$, und für das Product der Wurzeldifferenzen kann man das Vorzeichen leicht (durch Vergleichung der Glieder höchster Ordnung nach der Gauss'schen Definition, \Go{\Here-s-1-45}{\S.\,45}, oder auch aus \Go{\Here-s-1-64}{\S.\,64}) bestimmen. So erhält man:
\Weq{e-1-161-9}{9}{(y-y_1)(y-y_2)(y_1-y_2) = B.}

Die Gleichung \Go{\Here-e-1-161-8}{(8)} ist, wie schon bemerkt, eine Normalgleichung, und es ist leicht, $y_1$, $y_2$ durch $y$ wirklich darzustellen. Wenn man \Go{\Here-e-1-161-9}{(9)} mit $(y_1-y_2)$ multiplicirt, so findet man durch Benutzung der Formeln $(y-y_1)(y-y_2) = 3y^2 - A$, $(y_1-y_2)^2 = y^2 - 4y_1y_2 = 4A - 3y^2$:
\Weq{e-1-161-10}{10}{\begin{aligned}
B(y_1-y_2) &= -9y^4 + 15Ay^2 - 4A^2\\
 &= 6Ay^2 + 9y\sqrt{D} - 4A^2\\
y_1+y_2 &= -y,
\end{aligned}}
wodurch $y_1$, $y_2$ bestimmt sind. Adjungirt man also fernerhin $y$, so reducirt sich die Gruppe der biquadratischen Gleichung auf
\[Q_1 = 1, \ (0,2)(1,3), \ (0,1)(2,3), \ (0,3)(1,2).\]

Diese Gruppe ist imprimitiv (und zwar nach drei Arten), und die Gleichung kann jetzt durch zwei Quadratwurzeln gelöst werden. Am besten gelangt man dazu auf folgendem Wege. Die drei Grössen
\Weq{}{11}{\begin{aligned}
v_1 &= (\alpha+\alpha_1-\alpha_2-\alpha_3)^2\\
v_2 &= (\alpha-\alpha_1+\alpha_2-\alpha_3)^2\\
v_3 &= (\alpha-\alpha_1-\alpha_2+\alpha_3)^2
\end{aligned}}
gestatten alle die Permutationen der Gruppe $Q_1$ und sind daher rational durch $y$ darstellbar. Man erhält diese Darstellung folgendermaassen: Es ist
\[\Folio{1}{530}\begin{aligned}
v_1 &= a_1^2 - 4(\alpha+\alpha_1)(\alpha_2+\alpha_3)\\
y_1-y_2 &= (\alpha+\alpha_1)(\alpha_2+\alpha_3) - 2(\alpha\alpha_1+\alpha_2\alpha_3)\\
a_2 &= (\alpha+\alpha_1)(\alpha_2+\alpha_3) + \alpha\alpha_1 + \alpha_2\alpha_3,
\end{aligned}\]
also, wenn man $v_2$, $v_3$ ebenso bildet:
\Weq{e-1-161-12}{12}{\begin{aligned}
3v_1 &= 3a_1^2 - 8a_2 - 4y_1 + 4y_2\\
3v_2 &= 3a_1^2 - 8a_2 - 4y_2 + 4y\\
3v_3 &= 3a_1^2 - 8a_2 - 4y + 4y_1.
\end{aligned}}

Es kommt aber noch eine Relation hinzu, die sich daraus ergiebt, dass das Product
\[(\alpha+\alpha_1-\alpha_2-\alpha_3)(\alpha-\alpha_1+\alpha_2-\alpha_3)(\alpha-\alpha_1-\alpha_2+\alpha_3)\]
eine symmetrische Function der $\alpha$ ist, die man leicht gleich
\[a_1^3 - 4a_1a_2 + 8a_3\]
findet. Wir machen also die Vorzeichen der drei Wurzelgrössen durch die Relation
\Weq{e-1-161-13}{13}{\sqrt{v_1}\sqrt{v_2}\sqrt{v_3} = a_1^3 - 4a_1a_2 + 8a_3}
von einander abhängig und setzen:
\Weq{}{14}{\begin{aligned}
\sqrt{v_1} &= \alpha+\alpha_1-\alpha_2-\alpha_3\\
\sqrt{v_2} &= \alpha-\alpha_1+\alpha_2-\alpha_3\\
\sqrt{v_3} &= \alpha-\alpha_1-\alpha_2+\alpha_3\\
a_1 &= \alpha+\alpha_1+\alpha_2+\alpha_3.
\end{aligned}}

Daraus ergiebt sich dann:
\Weq{e-1-161-15}{15}{\begin{aligned}
4\alpha &= a_1+\sqrt{v_1}+\sqrt{v_2}+\sqrt{v_3}\\
4\alpha_1 &= a_1+\sqrt{v_1}-\sqrt{v_2}-\sqrt{v_3}\\
4\alpha_2 &= a_1-\sqrt{v_1}+\sqrt{v_2}-\sqrt{v_3}\\
4\alpha_3 &= a_1-\sqrt{v_1}-\sqrt{v_2}+\sqrt{v_3}.
\end{aligned}}

Wenn man der $\sqrt{D}$ in \Go{\Here-e-1-161-8}{(8)} das entgegengesetzte Zeichen giebt, und $y$ durch $-y$ ersetzt, so muss man nach \Go{\Here-e-1-161-10}{(10)} $y_1$, $y_2$ mit $-y_2$, $-y_1$ vertauschen. Es bleibt also $v_1$ ungeändert und $v_2$ und $v_3$ werden mit einander vertauscht. Nimmt man für $y$ eine andere Wurzel der Gleichung \Go{\Here-e-1-161-8}{(8)}, etwa $y_1$, so muss wegen \Go{\Here-e-1-161-9}{(9)} $y_1$, $y_2$ durch $y_2$, $y$ ersetzt werden und die Grössen $v_1$, $v_2$, $v_3$ erleiden eine cyklische Permutation, wodurch auch die Grössen $\alpha_1$, $\alpha_2$, $\alpha_3$ in \Go{\Here-e-1-161-15}{(15)} cyklisch vertauscht werden. Wenn man endlich die Vorzeichen von $\sqrt{v_1}$, $\sqrt{v_2}$, $\sqrt{v_3}$ anders wählt, aber so, dass immer \Go{\Here-e-1-161-13}{(13)} erfüllt bleibt, so treten unter den Grössen \Go{\Here-e-1-161-15}{(15)} gleichfalls gewisse Permutationen ein.

\NFolio{1}{531}\emph{Welche Werthe man den mehrwerthigen algebraischen Grössen, die bei der Auflösung auftreten, auch beilegen mag, die Ausdrücke \Go{\Here-e-1-161-15}{(15)} stellen also immer die Wurzeln unserer biquadratischen Gleichung in irgend einer Reihenfolge dar.}

In Bezug auf die übrigen Wege zur Auflösung der biquadratischen Gleichung können wir uns kürzer fassen.

Wenn wir zunächst nicht $\sqrt{D}$ adjungiren, sondern eine zu der Gruppe $P_1$ gehörige Function, so erhalten wir eine cubische Resolvente, die nicht Normalgleichung ist. Wir können für diese Function etwa $y^2$\Sic{1x117} wählen, was der cubischen Gleichung
\Weq{}{16}{y^6 - 2Ay^4 + A^2y^2 - D = 0}
genügt. Besser noch nimmt man als Wurzeln der cubischen Resolvente
\Weq{}{17}{z = y_1 - y_2, \quad z_1 = y_2 - y, \quad z_2 = y - y_1.}

Es gehört dann $z$\Sic{1x118} zur Gruppe $P_1$, wie schon aus der zweiten Gleichung \Go{\Here-e-1-161-10}{(10)} hervorgeht, oder auch direct eingesehen wird. Aus \Go{\Here-e-1-161-8}{(8)} und \Go{\Here-e-1-161-9}{(9)} erhält man für $z$ die cubische Gleichung
\Weq{e-1-161-18}{18}{z^3 - 3Az + B = 0.}

Man erhält ferner, wenn man
\Weq{}{19}{u = \alpha\alpha_1 + \alpha_2\alpha_3}
setzt,
\[z = a_2 - 3u\]
und daraus die Resolvente für $u$:
\Weq{e-1-161-20}{20}{u^3 - a_2u^2 + (a_1a_3 - 4a_4)u + 4a_2a_4 - a_1^2a_4 - a_3^2 = 0.}

Wenn man aber von der Gleichung \Go{\Here-e-1-161-18}{(18)} oder \Go{\Here-e-1-161-20}{(20)} nicht eine, sondern alle Wurzeln adjungirt, so gelangt man wieder zu der Gruppe $Q_1$. Die Grössen $v_1, v_2, v_3$ sind nach \Go{\Here-e-1-161-12}{(12)} unmittelbar durch $z, z_1, z_2$ ausgedrückt, und man kann also die Formeln \Go{\Here-e-1-161-15}{(15)} zur Darstellung der $\alpha$ auch nach diesem Verfahren anwenden.

Man kann ferner zur Lösung der biquadratischen Gleichung dadurch gelangen, dass man zuerst eine zu der cyklischen Gruppe $P_2$ gehörige (eine cyklische) Function der Wurzeln adjungirt, wie z.\,B.
\Weq{}{21}{w = \alpha\alpha_1^2 + \alpha_1\alpha_2^2 + \alpha_2\alpha_3^2 + \alpha_3\alpha^2.}

Diese Function ist sechswerthig und ist also die Wurzel einer Gleichung sechsten Grades. Diese Gleichung sechsten Grades ist aber, wie man leicht sieht, imprimitiv, und kann auf
\NFolio{1}{532}eine Gleichung dritten Grades und auf zwei Quadratwurzeln
zurückgeführt werden. Diese Gleichung sechsten Grades ist eine
Totalresolvente, und zwei ihrer Wurzeln genügen zur rationalen
Darstellung der Wurzeln $\alpha$. Die Form dieser Resolventen wird
nicht einfach.

Man kann endlich noch darauf ausgehen, durch Adjunction
einer zur Gruppe $P_3$ gehörigen Function $\xi$ die Function $f(x)$
direct reducibel zu machen und in zwei quadratische Factoren
zu zerlegen. Eine solche Function $\xi$ ist gleichfalls die Wurzel
einer Gleichung sechsten Grades, die sich aber auch durch Imprimitivität
auf den dritten und zweiten Grad reducirt. Nimmt
man z.\,B.
\Weq{}{22}{\xi = \alpha + \alpha_2 - \tfrac{1}{2}a_1 = \tfrac{1}{2}\sqrt{v_2},}
so sind von den sechs Wurzeln je zwei entgegengesetzt gleich,
so dass eine cubische Gleichung für $\xi^2$ resultirt. Durch eine
dieser Grössen $\xi$ lassen sich dann die quadratischen Factoren
von $f(x)$ rational darstellen.

Nehmen wir zur Vereinfachung der Formeln $a_1 = 0$ an und
\Weq{}{23}{f(x) = x^4 + ax^2 - bx + c,\Sic{1x119}}
so wird
\[\begin{aligned}
(\alpha\alpha_2 - \alpha_1\alpha_3)\,\xi &= b \\
\alpha\alpha_2 + \alpha_1\alpha_3 &= \xi^2 + a,
\end{aligned}\]
also
\Weq{e-1-161-24}{24}{2\,\alpha\alpha_2 = \frac{b}{\xi} + \xi^2 + a, \qquad 2\,\alpha_1\alpha_3 = -\frac{b}{\xi} + \xi^2 + a,}
so dass die beiden quadratischen Factoren von $f(x)$ folgende werden:
\Weq{e-1-161-25}{25}{\begin{aligned}
x^2 - \xi x + \tfrac{1}{2}\Bigl(\dfrac{b}{\xi} + \xi^2 + a\Bigr) &= 0 \\
x^2 + \xi x + \tfrac{1}{2}\Bigl(-\dfrac{b}{\xi} + \xi^2 + a\Bigr) &= 0,
\end{aligned}}
und für $\xi^2$ ergiebt sich aus \Go{\Here-e-1-161-24}{(24)} durch Multiplication die cubische
Gleichung
\[4c = (\xi^2 + a)^2 - \frac{b^2}{\xi^2}\]
oder
\Weq{}{26}{\xi^6 + 2a\xi^4 + (a^2 - 4c)\xi^2 - b^2 = 0.}

Nimmt man für $\xi$ irgend eine Wurzel dieser Gleichung
sechsten Grades, so giebt jede der Gleichungen \Go{\Here-e-1-161-25}{(25)} ein Paar
Wurzeln von $f(x) = 0$.

\NextFolio{1}{533}\WSec{1}{162}{Abel'sche Gleichungen.}{Abel’sche Gleichungen.}
Der Grad einer transitiven Permutationsgruppe von $m$ Ziffern
ist immer durch $m$ theilbar und also niemals kleiner als $m$.
Denn ist $P$ eine solche Gruppe und $Q_0$ der Inbegriff der Permutationen
von $P$, die die Ziffer 0 ungeändert lassen, so ist auch
$Q_0$ eine Gruppe und also ein Theiler von $P$. Nun kann man
wegen der vorausgesetzten Transitivität in $P$ ein System von
Permutationen $\pi_1, \pi_2 \ldots \pi_{m-1}$ finden, die 0 in 1, 0 in 2, \ldots{}
0 in $m-1$ überführen, und dann ist $Q\pi_1$\Sic{1x120} das System aller der
Permutationen von $P$, die 0 in 1 verwandeln. Danach ist
\Weq{}{1}{P = Q_0 + Q_0\pi_1 + Q_0\pi_2 + \cdots + Q_0\pi_{m-1},}
also der Grad von $P$ gleich dem Producte aus $m$ und dem Grade
von $Q_0$.

\emph{Die Galois'sche Gruppe einer irreducibeln Gleichung ist also niemals von niedrigerem Grade, als die Gleichung selbst.}

Eine Normalgleichung haben wir früher durch die Bestimmung
erklärt, dass sie irreducibel sei und dass jede ihrer
Wurzeln rational durch jede andere ausdrückbar sein sollte
(\Go{\Here-s-1-145}{\S.\,145}). Daraus ergiebt sich, dass die Gruppe einer Normalgleichung
sich auf die identische Gruppe reduciren muss, wenn
man eine Wurzel adjungirt; und umgekehrt ist eine Gleichung,
deren Gruppe so beschaffen ist, wenn sie zugleich irreducibel
ist, immer eine Normalgleichung.

Nun reducirt sich $P$ durch Adjunction der Wurzel $\alpha_0$ auf
$Q_0$, durch $\alpha_1$ auf $\pi_1^{-1}Q_0\pi_1$ etc. und wenn also $P$ die Gruppe
einer Normalgleichung sein soll, so ist nothwendig und hinreichend,
dass $Q_0$ die Einheitsgruppe ist, dass also durch
$\pi, \pi_1, \pi_2, \ldots \pi_{m-1}$ die Gruppe erschöpft sei. Wir haben also:

\emph{Damit eine irreducible Gleichung eine Normalgleichung sei, ist nothwendig und hinreichend, dass der Grad der Gruppe mit dem Grade der Gleichung übereinstimme.}

Wir betrachten hier zunächst die specielle Art von Gleichungen,
zu denen die von Gauss zuerst aufgelösten Kreistheilungsgleichungen
\NFolio{1}{534}gehören, die Abel allgemein auflösen gelehrt hat, und die wir also nach ihm \Example{1}\emph{Abel'sche Gleichungen} nennen wollen\footnote{Abel, Mémoire sur une classe d'équations résolubles algébriquement. Crelle's Journal f. Mathematik, Bd.~4, 1829. Oeuvres complètes, nouvelle édition, 1881, Bd.~1, S.~418.}.

\emph{Eine Gleichung $m^{\text{ten}}$ Grades $F(x) = 0$ mit den Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ heisst eine Abel'sche Gleichung, wenn jede Wurzel rational durch eine von ihnen, $\alpha$, ausdrückbar ist, und wenn, falls}
\Weq{e-1-162-2}{2}{\alpha_1 = \Theta_1(\alpha), \quad \alpha_2 = \Theta_2(\alpha) \ldots \alpha_{m-1} = \Theta_{m-1}(\alpha)}
\emph{diese rationalen Ausdrücke sind, die Bedingung}
\Weq{e-1-162-3}{3}{\Theta_h\Theta_k(\alpha) = \Theta_k\Theta_h(\alpha)}
\emph{für je zwei dieser Functionen besteht.}

Es bedeutet hierin das Zeichen $\Theta_h\Theta_k(\alpha)$, dass die Function $\Theta_h(x)$ für das Argument $x = \Theta_k(\alpha)$ gebildet werden soll. Selbstverständlich bezieht sich diese ganze Definition auf einen bestimmten als rational angenommenen Körper $\Omega$. Zu diesen Gleichungen gehören gewiss, wenn $\Omega$ der Körper der rationalen Zahlen ist, die Gleichungen, durch die die Einheitswurzeln bestimmt sind. Denn jede $m^{\text{te}}$ Einheitswurzel ist, wenn $r$ eine primitive unter ihnen ist, in der Form $\Theta_h(r) = r^h$ enthalten, und es ist
\[\Theta_h\Theta_k(r) = \Theta_k\Theta_h(r) = r^{hk}.\]

Ebenso gehört, wenn der Körper $\Omega$ die $m^{\text{ten}}$ Einheitswurzeln $r$ enthält, die \emph{reine Gleichung}
\[x^m - a = 0,\]
in der $a$ dem Körper $\Omega$ angehört, zu den Abel'schen Gleichungen. Denn ist $\alpha$ eine ihrer Wurzeln, so sind alle Wurzeln in der Form
\[\alpha_h = r^h\alpha\]
enthalten; es ist also $\Theta_h(x) = r^hx$ und daher
\[\Theta_h\Theta_k(x) = \Theta_k\Theta_h(x) = r^{h+k}x.\]

Wenn die Function $F(x)$ nicht irreducibel ist, so hat sie einen bestimmten irreducibeln Factor $\varphi(x)$, der die Wurzel $\alpha$ hat, und unter den Wurzeln von $\varphi(x) = 0$ bestehen gleichfalls die durch \Go{\Here-e-1-162-2}{(2)} und \Go{\Here-e-1-162-3}{(3)} ausgesprochenen Relationen. Es ist daher $\varphi(x) = 0$ nach \Go{\Here-s-1-145}{\S.\,145} eine Galois'sche Resolvente von
\NFolio{1}{535}$F(x) = 0$, und wenn $\varphi(x) = 0$ gelöst ist, so sind damit alle
Wurzeln von $F(x)$ bekannt. Es genügt also, wenn wir uns auf
die Betrachtung \emph{irreducibler Abel'scher Gleichungen}
beschränken.

Die Galois'sche Gruppe einer Abel'schen Gleichung, sei
sie irreducibel oder nicht (wenn nur ihre Wurzeln von einander
verschieden sind), hat die Eigenschaft, dass bei der Zusammensetzung
ihrer Permutationen das commutative Gesetz gilt; sie
ist also eine \emph{commutative Gruppe}.

Es seien nämlich
\Weq{}{4}{\alpha,\ \alpha_1 = \Theta_1(\alpha),\ \alpha_2 = \Theta_2(\alpha) \ldots \alpha_{m-1} = \Theta_{m-1}(\alpha)}
die Wurzeln von $F(x)$ und
\Weq{}{5}{\alpha,\ \alpha' = \Theta'(\alpha),\ \alpha'' = \Theta''(\alpha) \ldots}
die darunter enthaltenen Wurzeln des irreducibeln Factors $\varphi(x)$
von $F(x)$.

Da, wie schon bemerkt, $\varphi(x) = 0$ eine Galois'sche Resolvente
ist, so besteht die Gruppe der Gleichung aus den Substitutionen
des Körpers $\Omega(\alpha)$, also aus den Substitutionen
\Weq{}{6}{\sigma = (\alpha, \alpha),\ \sigma' = (\alpha, \alpha'),\ \sigma'' = (\alpha, \alpha'') \ldots}

Diese Gruppe befolgt aber das commutative Gesetz; denn
es sei
\[\begin{aligned}
\sigma' &= (\alpha, \alpha') = [\alpha, \Theta'(\alpha)]\\
\sigma'' &= (\alpha, \alpha'') = [\alpha, \Theta''(\alpha)];
\end{aligned}\]
dann ist nach \Go{\Here-s-1-147}{\S.\,147}
\[\begin{aligned}
\sigma'\sigma'' &= [\alpha, \Theta'(\alpha)][\Theta'(\alpha), \Theta'\Theta''(\alpha)] = [\alpha, \Theta'\Theta''(\alpha)]\\
\sigma''\sigma' &= [\alpha, \Theta''(\alpha)][\Theta''(\alpha), \Theta''\Theta'(\alpha)] = [\alpha, \Theta''\Theta'(\alpha)].
\end{aligned}\]
Wegen \Go{\Here-e-1-162-3}{(3)} ist daher $\sigma'\sigma'' = \sigma''\sigma'$, worin $\sigma', \sigma''$ zwei beliebige der
Substitutionen $\sigma$ sein können. Folglich ist die Gruppe der
Substitutionen des Körpers $\Omega(\alpha)$ und damit auch die isomorphe
Permutationsgruppe der Gleichung $F(x) = 0$ \emph{commutativ}.

Es gilt nun auch das Umgekehrte, wobei aber die \emph{Irreducibilität}
vorausgesetzt sein muss.

\emph{Eine irreducible Gleichung $\varphi(x) = 0$ mit commutativer Gruppe ist eine Abel'sche Gleichung.}

Es seien $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ die Wurzeln von $\varphi(x) = 0$ und
$P$ die Gruppe dieser Gleichung, die wegen der Irreducibilität von
$\varphi(x)$ transitiv ist, und die wir jetzt ausserdem als commutativ
annehmen. Es sei $Q$ der Theiler von $P$, der das Element $0$ in
\NFolio{1}{536}Ruhe lässt. Ist dann $\pi_i$ eine Permutation, die die Ziffer 0 in $i$ überführt, so ist $\pi_i^{-1}\,Q\,\pi_i$ die Gruppe der Permutationen in $P$, die die Ziffer $i$ nicht ändern. Da nun aber in jeder Zusammensetzung von Permutationen aus $P$ die Componenten vertauscht werden können, so ist
\[\pi_i^{-1}\,Q\,\pi_i = \pi_i^{-1}\pi_i\,Q = Q,\]
d.\,h. die Gruppe $Q$ lässt auch die Ziffer $i$ ungeändert. Wegen der Transitivität von $P$ kann aber $i$ jede der Ziffern $1,2\ldots m-1$ bedeuten, folglich besteht $Q$ aus der einzigen identischen Permutation, und es giebt in $P$ ausser der identischen keine Permutation, die eine Ziffer ungeändert lässt. Adjungirt man aber \emph{eine} Wurzel $\alpha$, so reducirt sich die Gruppe $P$ auf die Einheitsgruppe oder die Gleichung ist gelöst; $\varphi(x)=0$ ist eine Normalgleichung und somit ihre eigene Galois'sche Resolvente. Ist $\alpha_k=\Theta_k(\alpha)$, so besteht die Galois'sche Gruppe dieser Gleichung aus den Substitutionen:
\[\sigma_k = [\alpha,\Theta_k(\alpha)],\]
und es ist
\[\sigma_h\sigma_k = [\alpha,\Theta_h\Theta_k(\alpha)],\quad \sigma_k\sigma_h = [\alpha,\Theta_k\Theta_h(x)].
\Sic{1x121}\]

Da die Gruppe commutativ sein soll, so muss
\[\Theta_h\Theta_k(\alpha) = \Theta_k\Theta_h(\alpha)\]
sein, d.\,h. $\varphi(x)=0$ ist eine \emph{Abel'sche Gleichung}. Dies ist der Grund, weshalb die commutativen Gruppen auch Abel'sche Gruppen genannt werden (\Go{\Here-s-1-148}{\S.\,148}). Es folgt also noch aus dem oben gegebenen Satze über die Gruppe von Normalgleichungen, dass bei einer transitiven Abel'schen Permutationsgruppe die Zahl der Permutationen mit der Zahl der vertauschten Ziffern übereinstimmt.

Hier haben wir die Irreducibilität der gegebenen Gleichung vorausgesetzt. Wollen wir auch reducible Gleichungen mit commutativer Gruppe in Betracht ziehen, so brauchen wir nur an Stelle der Gleichung selbst eine ihrer Galois'schen Resolventen zu setzen.

Es ist endlich noch zu bemerken, dass bei einer commutativen Gruppe jeder Theiler normal ist, da ja immer $\pi^{-1}\varkappa\pi = \varkappa$ ist, wenn $\pi$ und $\varkappa$ beliebige Elemente einer commutativen Gruppe sind.

\NextFolio{1}{537}\WSec{1}{163}{Reduction der Abel'schen Gleichungen auf cyklische.}{Reduction der Abel’schen Gleichungen auf cyklische.}
Wir haben schon vorhin gesehen, dass in einer transitiven Abel'schen Gruppe ausser der identischen keine Permutation vorkommt, die eine Ziffer ungeändert lässt. Daraus aber folgt noch ein anderer Satz. Nehmen wir an, eine Permutation $\pi$ einer solchen Gruppe sei in ihre Cyklen zerlegt und der Cyklus, der die wenigsten Glieder enthält, sei ein $r$-gliedriger. Dann wird $\pi^r$ die Glieder dieses Cyklus ungeändert lassen und muss also die identische Permutation sein. Daraus folgt aber, dass auch alle übrigen Cyklen von $\pi$, wenn noch andere vorhanden sind, aus $r$ Gliedern bestehen müssen, also:

1. \emph{Eine Permutation einer transitiven Abel'schen Gruppe enthält nur Cyklen von gleicher Gliederzahl.}

Die Anzahl $r$ der Glieder eines Cyklus muss ein Theiler von $m$ sein, wenn $m$ der Grad der Gruppe ist, und wenn $m=rs$ ist, so ist $s$ die Anzahl der $r$-gliedrigen Cyklen, aus denen $\pi$ besteht.

Ist nun $P$ die Gruppe einer Abel'schen Gleichung $F(x)=0$, so nehmen wir irgend eine nicht identische Permutation $\pi$ aus $P$ heraus und zerlegen sie in ihre Cykeln
\Weq{}{1}{\pi = \gamma\gamma_1\gamma_2\cdots\gamma_{s-1},}
worin jeder der Cyklen $\gamma$ sich auf $r$ Wurzeln der Gleichung $F(x)=0$ bezieht. Wir wollen diese Wurzeln so anordnen, dass
\Weq{}{2}{\begin{aligned}
\gamma &= (\alpha,\alpha_1,\alpha_2\ldots\alpha_{r-1})\\
\gamma_1 &= (\beta,\beta_1,\beta_2\ldots\beta_{r-1})\\
&\ \,\vdots\\
\gamma_{s-1} &= (\sigma,\sigma_1,\sigma_2\ldots\sigma_{r-1})
\end{aligned}}
wird.

Ist $\pi_1$ irgend eine Permutation von $P$, so ist wegen der Vertauschbarkeit
\Weq{}{3}{\pi_1^{-1}\pi\pi_1 = \pi.}

Nach dem Satze über die Bildung der Permutationen $\pi_1^{-1}\pi\pi_1$ (\Go{\Here-s-1-154}{\S.\,154}, 6.) darf also $\pi$ nicht geändert werden, wenn die Permutationen $\pi_1$ in den Cyklen von $\pi$ ausgeführt werden. Da aber die Cyklen vollständig bestimmt sind, abgesehen von ihrer Anordnung
\NFolio{1}{538}und von ihrem Anfangselement, so ergiebt sich, dass durch Anwendung irgend einer Permutation $\pi_1$ aus $P$ die Elemente der einzelnen Cyklen $\gamma$ nicht von einander getrennt, sondern nur unter einander (cyklisch) vertauscht und ausserdem die Cyklen mit einander vertauscht werden können. Die Gruppe ist also, wenn $s>1$ ist, \emph{imprimitiv}.

Eine rationale Function der Argumente $\alpha,\alpha_1,\ldots\alpha_{r-1}$, die ihren Werth nicht ändert, wenn die $\alpha$ der cyklischen Permutation $\gamma$ und ihren Wiederholungen unterworfen werden, heisst eine \emph{cyklische Function} der $\alpha$. Bezeichnet man mit
\Weq{}{4}{\omega = \psi(\alpha,\alpha_1\ldots\alpha_{r-1})}
eine solche cyklische Function und mit
\Weq{e-1-163-5}{5}{\omega,\ \omega_1,\ \omega_2\ldots\omega_{s-1}}
die conjugirten Werthe von $\omega$, setzt also z.\,B.
\Weq{}{6}{\omega_1 = \psi(\beta,\beta_1\ldots\beta_{r-1}),}
so sind diese Grössen nach \Go{\Here-s-1-158}{\S.\,158} die Wurzeln einer irreducibeln Gleichung $s^{\text{ten}}$ Grades:
\Weq{}{7}{\Phi(t) = 0,}
deren Gruppe man erhält, wenn man die durch $P$ hervorgerufenen Permutationen der Grössen \Go{\Here-e-1-163-5}{(5)} aufsucht.

Man erhält aber die durch $\pi_1\pi_2$ unter den Grössen \Go{\Here-e-1-163-5}{(5)} bewirkte Permutation, wenn man die beiden durch $\pi_1$ und $\pi_2$ einzeln hervorgerufenen Permutationen zusammensetzt, und die Gruppe der Permutationen von \Go{\Here-e-1-163-5}{(5)} ist daher auch commutativ. Daher ist $\Phi(t)=0$ eine Abel'sche Gleichung $s^{\text{ten}}$ Grades.

Adjungirt man $\omega$, so zerfällt $F(x)$ in $s$ Factoren $r^{\text{ten}}$ Grades:
\[F(x) = F(x,\omega)F(x,\omega_1)\ldots F(x,\omega_{s-1}),\]
von denen der erste, $F(x,\omega)$, die Wurzeln $\alpha,\alpha_1\ldots\alpha_{r-1}$ hat, und die Gruppe der Gleichung $F(x,\omega)=0$ besteht allein aus der Periode der cyklischen Permutation $\gamma$.

Wir wollen eine Gleichung, deren Gruppe aus einem einzigen Cyklus und seinen Wiederholungen besteht, eine \Example{25}\emph{cyklische Gleichung} nennen, so dass die cyklischen Gleichungen der einfachste Specialfall der Abel'schen Gleichungen sind. Wir haben dann also bewiesen, dass die Lösung jeder Abel'schen Gleichung zurückgeführt wird auf die Lösung einer Abel'schen Gleichung niedrigeren Grades und auf die Lösung einer Reihe
\NFolio{1}{539}cyklischer Gleichungen. Diesen Satz kann man wieder auf die
Hülfsgleichung $s^{\text{ten}}$ Grades anwenden, und damit so lange fortfahren, bis diese Hülfsgleichung sich auf den ersten Grad reducirt. Damit erhält man also das Resultat:

\emph{Die Lösung einer Abel'schen Gleichung lässt sich immer auf die Lösung einer Reihe von cyklischen Gleichungen zurückführen, deren Grade Theiler des Grades der gegebenen Gleichung sind.}

Es ist nicht nothwendig, in die Definition der cyklischen Gleichungen die Irreducibilität mit aufzunehmen. Wir können daher allgemein die Definition so fassen:

\emph{Eine Gleichung $m^{\text{ten}}$ Grades $F(x) = 0$ mit $m$ verschiedenen Wurzeln heisst eine cyklische Gleichung im Körper $\Omega$, wenn ihre Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ nicht rational sind, aber sich so anordnen lassen, dass die cyklischen Functionen der Wurzeln in $\Omega$ rational sind.}

Wenn also
\Weq{}{7}{\pi = (\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1})}
ist, so muss jede Function in $\Omega$ enthalten sein, die die Permutationen der cyklischen Gruppe
\Weq{}{8}{C = 1, \pi, \pi^2, \pi^3 \ldots \pi^{m-1}}
gestattet. Die Galois'sche Gruppe einer cyklischen Gleichung ist entweder die Periode $C$ selbst und dann ist die Gleichung irreducibel, oder sie ist ein Theiler von $C$; sie besteht dann, wenn $e$ und $f$ zwei ganzzahlige Factoren von $m$ sind und
\[m = ef\]
ist, aus den Permutationen
\Weq{}{9}{C_e = 1, \pi^e, \pi^{2e} \ldots \pi^{(f-1)e},}
und die cyklische Gleichung zerfällt in $e$ Factoren $f^{\text{ten}}$ Grades. Denn nehmen wir eine zu der Gruppe $C$ \emph{gehörige} Function $\psi(\alpha, \alpha_1 \ldots \alpha_{m-1})$, so ist diese nach Voraussetzung gleich einer Grösse in $\Omega$, die wir mit $a$ bezeichnen. Auf die rationale Gleichung $\psi = a$ ist dann keine nicht in $C$ enthaltene Permutation anwendbar, und folglich kann die Gruppe der Gleichung keine anderen Substitutionen enthalten als solche, die in $C$ vorkommen. Wenn nun $\pi$ in der Gruppe der Gleichung vorkommt, so ist sie mit $C$ identisch, und da $C$ transitiv ist, ist die Gleichung irreducibel. Ist aber $\pi^e$ die niedrigste Potenz von $\pi$, die in der
\NFolio{1}{540}Gruppe der Gleichung vorkommt, so ist $C_e$ diese Gruppe. $C_e$ ist aber, wenn $e < m$ ist, intransitiv\Sic{1x123}, und die Gleichung ist reducibel.

Auch auf die cyklischen Gleichungen, deren Grad keine Primzahl ist, lässt sich die oben durchgeführte Reduction anwenden.

Wenn nämlich $m = ef$ irgend eine Zerlegung von $m$ in zwei Factoren ist, so zerfällt die Permutation $\pi^e$ in $e$ Cyklen $\gamma$ von je $f$ Gliedern:
\Weq{}{10}{\begin{aligned}
\gamma &= (\alpha, \alpha_e, \alpha_{2e} \ldots \alpha_{(f-1)e}), \\
\gamma_1 &= (\alpha_1, \alpha_{e+1}, \alpha_{2e+1} \ldots \alpha_{(f-1)e+1}), \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\gamma_{c-1} &= (\alpha_{e-1}, \alpha_{2e-1}, \alpha_{3e-1} \ldots \alpha_{m-1}).
\end{aligned}
\Sic{1x122}}

Nun bestimmen wir eine zu dem ersten dieser Cyklen gehörige Function $\psi$ und setzen
\Weq{}{11}{\begin{aligned}
\eta &= \psi(\alpha, \alpha_e, \alpha_{2e} \ldots \alpha_{(f-1)e}), \\
\eta_1 &= \psi(\alpha_1, \alpha_{e+1}, \alpha_{2e+1} \ldots \alpha_{(f-1)e+1}), \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{e-1} &= \psi(\alpha_{e-1}, \alpha_{2e-1}, \alpha_{3e-1} \ldots \alpha_{m-1}).
\end{aligned}}

Diese Grössen sind alle von einander verschieden, aber bei einer cyklischen Permutation ihrer Argumente bleiben sie ungeändert. Durch Anwendung der Permutation $\pi$ gehen die Grössen
\[\eta, \eta_1, \eta_2 \ldots \eta_{e-1}\]
cyklisch in einander über, und nach der Voraussetzung sind also ihre cyklischen Functionen, und folglich auch ihre symmetrischen Functionen rational. Sie sind also die Wurzeln einer cyklischen Gleichung $e^{\text{ten}}$ Grades, während $F(x)$ in $e$ Factoren $f^{\text{ten}}$ Grades
\[F(x) = F(x, \eta)\, F(x, \eta_1) \ldots F(x, \eta_{e-1})\]
zerfällt, deren jeder eine cyklische Gleichung $f^{\text{ten}}$ Grades für die Wurzeln eines der Cyklen $\gamma$ ergiebt.

Denn setzen wir etwa
\[F_1 = (x - \alpha)(x - \alpha_e) \ldots (x - \alpha_{(f-1)e}),\]
so gestattet diese Function die Permutationen der Periode von $\gamma$. Also gestattet sie auch die Permutationen der Gruppe, die nach Adjunction von $\eta$ zur Galois'schen Gruppe unserer Gleichung wird, die ja nur aus Potenzen von $\gamma,\Br  \gamma_1 \ldots\Br  \gamma_{e-1}$ bestehen kann. Es ist daher nach dem Satze von Lagrange [\Go{\Here-e-1-155-2}{\S.\,155, (2)}]\Sic{1x124} $F_1$ rational durch $\eta$ darstellbar, also $F_1 = F(x, \eta)$. Die Gleichung
\NFolio{1}{541}$F(x, \eta) = 0$ ist aber wieder cyklisch in $\Omega(\eta)$, da die cyklischen Functionen ihrer Wurzeln diesem Körper angehören.

Die cyklischen Gleichungen haben, wie alle Abel'schen Gleichungen, die Eigenschaft, dass jede Wurzel rational durch jede andere ausdrückbar ist. Hier lassen sich diese Ausdrücke folgendermaassen cyklisch anordnen. Sind $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ die Wurzeln der cyklischen Gleichung $F(x) = 0$, so ist die ganze Function $(m-1)^{\text{ten}}$ Grades von $x$
\[F(x)\left(\frac{\alpha_1}{x-\alpha} + \frac{\alpha_2}{x-\alpha_1} + \cdots + \frac{\alpha}{x-\alpha_{m-1}}\right) = \Psi(x)\]
ungeändert durch die Permutation $\pi$ und also in $\Omega$ enthalten. Wenn wir darin $x = \alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ setzen und das Zeichen
\[\frac{\Psi(x)}{F'(x)} = \Theta(x)\]
einführen, so folgt
\Weq{}{11}{\alpha_1 = \Theta(\alpha), \alpha_2 = \Theta(\alpha_1), \ldots \alpha_{m-1} = \Theta(\alpha_{m-2}), \alpha = \Theta(\alpha_{m-1}),}
und dies gilt, mag $F(x)$ reducibel oder irreducibel sein, wenn nur $F(x)$ und $F'(x)$ keinen gemeinsamen Theiler haben.

Die Auflösung der cyklischen Gleichungen $m^{\text{ten}}$ Grades ist hierdurch abhängig gemacht von der Lösung cyklischer Gleichungen, deren Grade die Primfactoren von $m$ sind. Ist also z.\,B. $m$ eine Potenz von $2$, so wird die Lösung durch eine Reihe von Quadratwurzeln bewerkstelligt. Auf diesem Wege hat Gauss zuerst die Kreistheilungsgleichungen behandelt\footnote{Gauss, Disquisitiones arithmeticae, Sectio VII.}.

Wir knüpfen endlich noch die für die Folge wichtige Bemerkung hier an, dass für einen Primzahlgrad die Begriffe der \emph{Normalgleichung} und der \emph{cyklischen Gleichung} zusammenfallen. Denn jedenfalls ist eine cyklische Gleichung vom Primzahlgrad, da sie irreducibel ist, eine Normalgleichung. Und wenn umgekehrt der Grad $n$ einer Normalgleichung, der zugleich der Grad der Gruppe dieser Gleichung ist, eine Primzahl ist, und $\pi$ eine nicht identische Permutation dieser Gruppe, so ist der Grad von $\pi$, der ja ein Theiler von $n$ sein muss, gleich $n$, und die Gruppe der Gleichung ist $1, \pi, \pi^2 \ldots \pi^{n-1}$, also cyklisch.

\NextFolio{1}{542}\WSec{1}{164}{\Example{139}Resolventen von Lagrange.}{Resolventen von Lagrange.}
Die Methode der Auflösung cyklischer Gleichungen, die wir jetzt kennen lernen wollen, ist gleichmässig auf Primzahlgrade und zusammengesetzte Grade anwendbar. Man bedient sich dazu gewisser Ausdrücke, die unter dem Namen der \emph{Resolventen von Lagrange} bekannt sind\footnote{Lagrange, Réflexions etc., s. \Go{\Here-f-1-508}{S.~508}. Früher haben wir unter Resolventen auflösende Gleichungen verstanden, hier sind es auflösende Functionen.}, die bei allen Untersuchungen über die algebraische Auflösung von Gleichungen von grossem Nutzen sind.

Es sei $F(x) = 0$ eine Gleichung mit den Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$. Wir bezeichnen mit $\varepsilon$ irgend eine $m^{\text{te}}$ Einheitswurzel und führen die Bezeichnung ein
\Weq{e-1-164-1}{1}{(\varepsilon, \alpha) = \alpha + \varepsilon\alpha_1 + \varepsilon^2\alpha_2 + \cdots + \varepsilon^{m-1}\alpha_{m-1}.}

Die so definirten Summen sind es, die man die \emph{Lagrange'schen Resolventen} nennt. Wenn diese Functionen für alle $m^{\text{ten}}$ Einheitswurzeln $\varepsilon$ bekannt sind, so ist auch die Gleichung selbst gelöst, denn es ist nach \Go{\Here-e-1-133-6}{\S.\,133 (6)}
\Weq{e-1-164-2}{2}{\sum\limits^{\varepsilon}\,\varepsilon^k = m \ \text{oder} = 0,}
je nachdem $k$ durch $m$ theilbar ist oder nicht, und daraus folgt
\Weq{e-1-164-3}{3}{m\alpha = \sum\limits^{\varepsilon}(\varepsilon, \alpha),}
worin sich die Summen über alle $m^{\text{ten}}$ Einheitswurzeln $\varepsilon$ erstrecken. Man kann auch die anderen Wurzeln in gleicher Weise ausdrücken:
\Weq{e-1-164-4}{4}{m\alpha_k = \sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon, \alpha),}
so dass in der That Alles auf die Kenntniss von $\varepsilon$ und der Functionen $(\varepsilon, \alpha)$ zurückgeführt ist.

Die Summen \Go{\Here-e-1-164-2}{(2)} und \Go{\Here-e-1-164-3}{(3)} lassen sich noch in etwas anderer Weise darstellen, da die sämmtlichen $m^{\text{ten}}$ Einheitswurzeln Potenzen einer primitiven unter ihnen sind. Versteht man also unter $\varepsilon$ eine festgehaltene primitive $m^{\text{te}}$ Einheitswurzel und unter $\lambda$ einen Index, der ein volles Restsystem nach dem Modul $m$, etwa die
\NFolio{1}{543}Zahlenreihe $0, 1 \ldots m-1$ durchläuft, so können wir für die Gleichungen \Go{\Here-e-1-164-2}{(2)}, \Go{\Here-e-1-164-3}{(3)} setzen
\[m\alpha = \sum\limits^{\lambda}(\varepsilon^\lambda, \alpha), \quad m\alpha_k = \sum\limits^{\lambda}\varepsilon^{-\lambda k}(\varepsilon^\lambda, \alpha).\]

Wir untersuchen diese Resolventen $(\varepsilon, \alpha)$ zunächst als Functionen der $m$ \emph{unabhängigen Veränderlichen} $\alpha$, und wollen wegen der einfacheren Darstellungsweise der Formeln übereinkommen, dass $\alpha_m = \alpha_0 = \alpha$ und überhaupt $\alpha_h = \alpha_k$ sein soll, wenn $h \equiv k \pmod{m}$ ist. Wir erhalten dann das ganze System der Variablen $\alpha$, wenn wir in $\alpha_h$ den Index ein volles Restsystem nach dem Modul $m$ durchlaufen lassen.

Für diese Resolventen gelten nun die folgenden Sätze.

1. \emph{Wenn man auf die Indices der $\alpha$ die cyklische Permutation $\pi = (0, 1, \ldots m-1)$ anwendet, so geht $(\varepsilon, \alpha)$ in $\varepsilon^{-1}(\varepsilon, \alpha)$ über, und durch die Permutation $\pi^k$ geht $(\varepsilon, \alpha)$ in $\varepsilon^{-k}(\varepsilon, \alpha)$ über.}

Dies zeigt die Definition \Go{\Here-e-1-164-1}{(1)} der Resolventen unmittelbar.

Wir verstehen ferner unter $\nu$ einen beliebigen positiven Exponenten und bilden nach dem \Example{122}polynomischen Lehrsatze $(\varepsilon, \alpha)^\nu$. In der entwickelten Potenz setzen wir $\varepsilon^m = 1$ und ordnen dann nach Potenzen von $\varepsilon$. Es ergiebt sich dann ein Ausdruck von der Form
\Weq{e-1-164-5}{5}{\begin{aligned}(\varepsilon, \alpha)^\nu &= A_0^{(\nu)} + \varepsilon A_1^{(\nu)} + \varepsilon^2 A_2^{(\nu)} + \cdots + \varepsilon^{m-1}A_{m-1}^{(\nu)}\\ &= \sum\limits_{0,\,m-1}^{h} \varepsilon^h A_h^{(\nu)},\end{aligned}}
worin die $A_0^{(\nu)},\Br  A_1^{(\nu)} \ldots\Br  A_{m-1}^{(\nu)}$ Formen $\nu^{\text{ten}}$ Grades mit ganzzahligen Coëfficienten und den Variablen $\alpha$ sind, aber von $\varepsilon$ unabhängig. Auch hier möge $A_h = A_k$ sein, so oft $h \equiv k \pmod{m}$. Danach beweisen wir den Satz:

2. \emph{Wenn man auf die Indices der $\alpha$ die cyklische Permutation $\pi$ anwendet, so erleiden die Indices der Coëfficienten von $(\varepsilon, \alpha)^\nu$ die cyklische Permutation $\pi^\nu$, d.\,h. $A_h^{(\nu)}$ geht in $A_{h+\nu}^{(\nu)}$ über}.

Um dies nachzuweisen, bemerken wir, dass die Formel \Go{\Here-e-1-164-5}{(5)} für jede beliebige $m^{\text{te}}$ Einheitswurzel $\varepsilon$, einschliesslich $1$, richtig bleibt, und hiernach folgt aus \Go{\Here-e-1-164-2}{(2)}
\Weq{}{6}{mA_k^{(\nu)} = \sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon, \alpha)^\nu.}

\NFolio{1}{544}Macht man auf der rechten Seite dieser Formel in den Indices der $\alpha$ die Permutation $\pi$, so ergiebt sich nach 1.
\[\sum\limits^{\varepsilon} \varepsilon^{-k-\nu}(\varepsilon,\alpha)^{\nu},\]
d.\,h. $A_k^{(\nu)}$ geht in $A_{k+\nu}^{(\nu)}$ über, wie im Satz 2. behauptet ist.

Der Satz 2. ist ein specieller Fall eines allgemeinen Theorems. Entwickeln wir ein Product von beliebig vielen Factoren
\[(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots,\]
worin $\nu, \nu_1, \nu_2\dots$ positive, $\lambda_1, \lambda_2\dots$ beliebige ganze Zahlen sind, und ordnen es, wie vorher $(\varepsilon,\alpha)^{\nu}$, nach Potenzen von $\varepsilon$, so mag sich ergeben
\Weq{e-1-164-7}{7}{(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots = \sum\limits_{0,\,m-1}^{h}\varepsilon^h B_h,}
worin die $B_h$ von $\varepsilon$ unabhängige Formen von der Variablen $\alpha$ sind. Da auch diese Entwickelung für alle $m^{\text{ten}}$ Einheitswurzeln $\varepsilon$ gilt, so kann man die Formel \Go{\Here-e-1-164-2}{(2)} anwenden und erhält
\[B_k = \sum\limits^{\varepsilon} \varepsilon^{-k}(\varepsilon,\alpha)^{\nu}(\varepsilon,\alpha^{\lambda_1})^{\nu_1}(\varepsilon,\alpha^{\lambda_2})^{\nu_2}\dots
\Sic{1x125}\]
woraus man nach 1. schliessen kann, dass $B_k$ durch die Substitution $\pi$ in
\[B_{k+\nu+\lambda_1\nu_1+\lambda_2\nu_2+\cdots}\]
übergeht. Wir haben also:

3. \emph{Die Permutation $\pi$, auf die Indices der $\alpha$ angewandt, ruft unter den Indices der Coëfficienten des nach $\varepsilon$ geordneten Productes}
\Weq{}{8}{(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{2},\alpha)^{\nu_2}\dots\Sic{1x126}}
\emph{die Permutation $\pi^{\nu+\lambda_1\nu_1+\lambda_2\nu_2\cdots}$ hervor.}

In diesen Theoremen kann die Permutation $\pi$ wiederholt werden; sie bleiben richtig, wenn $\pi$ durch irgend eine Potenz von $\pi$ ersetzt wird und sie gelten, was auch $\varepsilon$ für eine $m^{\text{te}}$ Einheitswurzel sein mag. Ist aber $\varepsilon$ eine imprimitive Einheitswurzel, so treten gewisse Vereinfachungen ein, die wir noch kennen lernen müssen. Ist $e$ ein Theiler von $m$,
\[m = ef\]
und $\varepsilon$ irgend eine $e^{\text{te}}$ Einheitswurzel, so wird der Ausdruck \Go{\Here-e-1-164-1}{(1)}
\[\begin{aligned}
(\varepsilon,\alpha) &= \alpha + \varepsilon\alpha_1 + \cdots + \varepsilon^{e-1}\alpha_{e-1}\\
&\quad + \alpha_e + \varepsilon\alpha_{e+1} + \cdots + \varepsilon^{e-1}\alpha_{2e-1}\\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&\quad + \alpha_{e(f-1)} + \varepsilon\alpha_{e(f-1)+1} + \cdots + \varepsilon^{e-1}\alpha_{m-1}
\end{aligned}\]

\NFolio{1}{545}Wir führen nun die Bezeichnung ein:
\Weq{}{9}{\begin{aligned}
\eta &= \alpha + \alpha_e + \alpha_{2e} + \cdots + \alpha_{(f-1)e}\\
\eta_1 &= \alpha_1 + \alpha_{e+1} + \alpha_{2e+1} + \cdots + \alpha_{(f-1)e+1},\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
\eta_{e-1} &= \alpha_{e-1} + \alpha_{2e-1} + \alpha_{3e-1} + \cdots + \alpha_{m-1},
\end{aligned}}
und nennen diese Grössen, wie es Gauss in dem speciellen Falle der Kreistheilung gethan hat, die $f$-gliedrigen Perioden der Grössen $\alpha$. Es wird dann
\Weq{e-1-164-10}{10}{(\varepsilon,\alpha) = \eta + \varepsilon\eta_1 + \varepsilon^2\eta_2 + \cdots + \varepsilon^{e-1}\eta_{e-1},}
wofür wir auch $(\varepsilon,\eta)$ schreiben können.

Die Anwendung der Permutation $\pi$ auf die Indices von $\alpha$ bringt unter den nach dem Modul $e$ zu nehmenden Indices der Grössen $\eta$ die cyklische Permutation
\Weq{}{11}{\gamma = (0, 1, 2\dots e-1)}
hervor.

Entsprechend der Formel \Go{\Here-e-1-164-10}{(10)} können wir die Formeln \Go{\Here-e-1-164-5}{(5)} und \Go{\Here-e-1-164-7}{(7)} nun auch so schreiben:
\[(\varepsilon,\eta)^{\nu} = E_0^{(\nu)} + \varepsilon E_1^{(\nu)} + \varepsilon^2 E_2^{(\nu)} + \cdots + \varepsilon^{e-1}E_{e-1}^{(\nu)}\]
\[\Tight (\varepsilon,\eta)^{\nu}(\varepsilon^{\lambda_1},\eta)^{\nu_1}(\varepsilon^{\lambda_2},\eta)^{\nu_2}\dots = G_0 + \varepsilon G_1 + \varepsilon^2 G_2 + \cdots + \varepsilon^{e-1}G_{e-1},\]
worin dann
\[E_k^{(\nu)} = A_k^{(\nu)} + A_{e+k}^{(\nu)} + \cdots + A_{(f-1)e+k}^{(\nu)}\]
\[\Tight G_k = B_k + B_{e+k} + \cdots + B_{(f-1)e+k}\]
ist, und $E_k^{(\nu)}$ und $G_k$ ganze homogene Functionen der $\alpha$ sind, die sich auch als Functionen der $\eta$ darstellen lassen.

Die Grössen $\eta_k$, $E_k^{(\nu)}$, $G_k$ bleiben ungeändert, wenn die Permutation $\pi^e$ auf ihre Indices angewandt wird, d.\,h. wenn der Index um ein Vielfaches von $e$ verändert wird, und wir können also jetzt die Sätze 2. und 3. so vervollständigen:

4. \emph{Ist $\varepsilon$ eine beliebige $e^{\text{te}}$ Einheitswurzel und $e$ ein Theiler von $m$, so erleiden, wenn auf die Indices von $\alpha$ die Permutation $\pi$ ausgeübt wird, die Indices $k$ der Coëfficienten $E_k^{(\nu)}$ von $(\varepsilon,\eta)^{\nu}$ die Permutation $\gamma^{\nu}$ und die Indices der Coëfficienten $G$ des Productes $(\varepsilon,\eta)^{\nu}(\varepsilon^{\lambda_1},\eta)^{\nu_1}(\varepsilon^{\lambda_2},\eta)^{\nu_2}\dots$ die Permutation $\gamma^{\nu+\lambda_1\nu_1+\lambda_2\nu_2\dots}$}

\NextFolio{1}{546}\WSec{1}{165}{Auflösung der cyklischen Gleichungen.}{Auflösung der cyklischen Gleichungen.}
Die Lagrange'schen Resolventen führen durch Anwendung der jetzt bewiesenen Sätze zu der Auflösung der cyklischen Gleichungen, genauer gesagt, zur Reduction auf \emph{reine Gleichungen}.

Wir verstehen jetzt unter den $\alpha$ nicht mehr beliebige Variable, sondern die Wurzeln einer cyklischen Gleichung, so dass die cyklischen Functionen der $\alpha$ als bekannte Grössen zu betrachten sind.

Nach dem Theorem \Go{\Here-s-1-164}{\S.\,164}, 2. sind die Coëfficienten von $(\varepsilon,\alpha)^m$ cyklische Functionen der $\alpha$.

Verstehen wir unter $a_0, a_1\dots a_{m-1}$ Grössen in $\Omega$ und setzen
\Weq{}{1}{\psi_\lambda = a_0 + a_1\varepsilon^\lambda + a_2\varepsilon^{2\lambda} + \cdots + a_{m-1}\varepsilon^{(m-1)\lambda},}
so folgt aus diesem Theorem
\Weq{e-1-165-2}{2}{(\varepsilon^\lambda,\alpha) = \sqrt[m]{\psi_\lambda}.}

Bezeichnet darin $\varepsilon$ eine primitive $m^{\text{te}}$ Einheitswurzel, so sind in der Form $(\varepsilon^\lambda,\alpha)$ alle Resolventen enthalten.

Bemerken wir noch, dass $(1,\alpha) = a$ als die Summe der Wurzeln zu den bekannten Grössen gehört, so haben wir nach \Go{\Here-e-1-164-3}{\S.\,164 (3)}
\Weq{e-1-165-3}{3}{m\alpha = a + \sqrt[m]{\psi_1} + \sqrt[m]{\psi_2} + \cdots + \sqrt[m]{\psi_{m-1}},}
und damit also $\alpha$ durch Radicale $m^{\text{ten}}$ Grades ausgedrückt, die unter den Wurzelzeichen ausser den Grössen, die von Hause aus in $\Omega$ vorkommen, noch $m^{\text{te}}$ Einheitswurzeln enthalten.

Jedes dieser Radicale hat, für sich betrachtet, $m$ verschiedene Werthe, die sich um $m^{\text{te}}$ Einheitswurzeln als Factoren von einander unterscheiden. Geben wir jeder $m^{\text{ten}}$ Wurzel alle ihre Werthe, so erhalten wir aus \Go{\Here-e-1-165-3}{(3)} viele verschiedene Werthe von $\alpha$, unter denen nach \Go{\Here-e-1-164-4}{\S.\,164, (4)} die sämmtlichen Wurzeln $\alpha,\Br  \alpha_1,\Br  \alpha_2\dots\Br \alpha_{m-1}$ vorkommen. Aber die Zahl der so aus \Go{\Here-e-1-165-3}{(3)} abgeleiteten Ausdrücke ist viel grösser, und es handelt sich noch darum, die beizubehaltenden von den auszusondernden zu unterscheiden. Am einfachsten führt dazu folgender Weg.

\NFolio{1}{547}Wenden wir das Theorem \Go{\Here-s-1-164}{\S.\,164}, 3. auf nur zwei Factoren an, so ergiebt sich, dass
\[(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda},\alpha)^{u}
\Sic{1x127}\]
eine Function in $\Omega(\varepsilon)$ ist, wenn $\nu + \lambda\mu \equiv 0 \pmod{m}$. Setzen wir also $\mu = 1$, $\nu = m - \lambda$, so folgt, wenn
\[\chi_\lambda = b_0^{(\lambda)} + b_1^{(\lambda)}\varepsilon + \cdots + b_{m-1}^{(\lambda)}\varepsilon^{m-1}\]
eine Grösse in $\Omega(\varepsilon)$ bedeutet,
\[(\varepsilon,\alpha)^{m-\lambda}(\varepsilon^{\lambda},\alpha) = \chi_\lambda,\]
also nach \Go{\Here-e-1-165-2}{(2)}
\Weq{}{4}{\sqrt[m]{\psi_\lambda} = \frac{\chi_\lambda}{\left(\sqrt[m]{\psi_1}\right)^{m-\lambda}} = \frac{\chi_\lambda\left(\sqrt[m]{\psi_1}\right)^{\lambda}}{\psi_1},}
und dadurch sind, wenn $\varepsilon$ eine festgehaltene primitive $m^{\text{te}}$ Einheitswurzel bedeutet, die sämmtlichen in \Go{\Here-e-1-165-3}{(3)} vorkommenden Radicale rational durch eines von ihnen, $\sqrt[m]{\psi_1}$, ausgedrückt.

Giebt man diesem einen seine $m$ verschiedenen Werthe, so erhält man aus \Go{\Here-e-1-165-3}{(3)} gerade die $m$ verschiedenen Werthe $\alpha$.

Es ist nur ein Ausnahmefall, in dem dieses Verfahren nicht anwendbar ist, das ist der, wenn $\psi_1 = 0$ ist. Wir können aber durch eine kleine Modification des Verfahrens uns von einem solchen Ausnahmefall frei machen. Dem schicken wir Folgendes voraus.

Es sei $p$ eine in $m$ aufgehende Primzahl und $m = pn$; wie oben sei $\varepsilon$ irgend eine festgehaltene primitive $m^{\text{te}}$ Einheitswurzel. Dann giebt es immer ein durch $p$ nicht theilbares $\lambda$, so dass $(\varepsilon^{\lambda},\alpha)$ von Null verschieden ist. Denn bilden wir nach der Formel \Go{\Here-e-1-164-4}{\S.\,164, (4)} die Differenz $\alpha_n - \alpha_0$, so erhalten wir
\[m(\alpha_n - \alpha_0) = \sum\limits_{0,\,m-1}^{\lambda}(\varepsilon^{-n\lambda} - 1)(\varepsilon^{\lambda},\alpha).\]
Nun ist aber $\varepsilon^{-n\lambda} - 1$ immer $= 0$, so oft $\lambda$ durch $p$ theilbar ist, und wenn $(\varepsilon^{\lambda},\alpha)$ in allen anderen Fällen, wo also $\lambda$ nicht durch $p$ theilbar ist, verschwindet, so ist $\alpha_n = \alpha_0$, gegen die Voraussetzung, dass die $\alpha$ alle verschieden sein sollen. Es giebt also wenigstens ein durch $p$ nicht theilbares $\lambda$, so dass $(\varepsilon^{\lambda},\alpha)$ von Null verschieden ist.

Nun zerlegen wir $m$ in seine Primfactoren und setzen
\[m = p_1 p_2 \dots,\]
\NFolio{1}{548}worin $p_1, p_2 \ldots$ Potenzen von \emph{verschiedenen} Primzahlen sind.
Wir setzen noch
\[m = p_1 m_1 = p_2 m_2 \ldots,\]
und wählen, was nach dem soeben Bewiesenen stets möglich ist,
$\lambda_1$ relativ prim zu $p_1$, $\lambda_2$ relativ prim zu $p_2$ etc., so dass
\[(\varepsilon^{\lambda_1}, \alpha), \quad (\varepsilon^{\lambda_2}, \alpha) \ldots\]
von Null verschieden sind. Dann ist nach dem Theorem \Go{\Here-s-1-164}{\S.\,164}, 3.:
\Weq{e-1-165-5}{5}{(\varepsilon^{\lambda}, \alpha)(\varepsilon^{\lambda_1}, \alpha)^{m_1 \nu}(\varepsilon^{\lambda_2}, \alpha)^{m_2 \nu} \ldots = \chi_{\lambda}}
eine in $\Omega(\varepsilon)$ enthaltene Grösse, wenn
\Weq{e-1-165-6}{6}{\lambda \equiv -\nu(\lambda_1 m_1 + \lambda_2 m_2 + \cdots) \pmod{m}.}

Es ist aber $(\varepsilon^{\lambda_1}, \alpha)^{m_1}$ eine Wurzel $p_1^{\text{ten}}$ Grades einer Function
in $\Omega(\varepsilon)$, und wir setzen also
\Weq{}{7}{(\varepsilon^{\lambda_1}, \alpha)^{m_1} = \sqrt[p_1]{\varphi_1}, \quad (\varepsilon^{\lambda_2}, \alpha) = \sqrt[p_2]{\varphi_2} \ldots, \quad (\varepsilon^{\lambda}, \alpha) = \sqrt[m]{\psi_{\lambda}}.\Sic{1x128}}

Dann wird nach \Go{\Here-e-1-165-5}{(5)}
\Weq{e-1-165-8}{8}{\sqrt[m]{\psi_{\lambda}} = \frac{\chi_{\lambda}}{\left(\sqrt[p_1]{\varphi_1}\sqrt[p_2]{\varphi_2} \ldots \right)^{\nu}}.}

Nun ist $(\lambda_1 m_1 + \lambda_2 m_2 + \cdots)$ relativ prim zu $m$, da $m_2 \ldots$
durch $p_1$ theilbar, $\lambda_1 m_1$ zu $p_1$ relativ prim ist, und also erhält
man aus \Go{\Here-e-1-165-6}{(6)} für jedes $\lambda$ eine nach dem Modul $m$ völlig bestimmte
Zahl $\nu$.

Wenn wir also die Ausdrücke \Go{\Here-e-1-165-8}{(8)} in \Go{\Here-e-1-165-3}{(3)} einsetzen und den
Radicalen $\sqrt[p_1]{\varphi_1},\Br  \sqrt[p_2]{\varphi_2} \ldots$ alle ihre Werthe beilegen, so erhalten
wir genau $m$ verschiedene Werthe und nicht mehr für $\alpha$.

Die letzten Resultate können wir benutzen, um eine Form
der Darstellung der Wurzeln $\alpha$ in etwas verallgemeinerter Gestalt
abzuleiten, die Abel an der angeführten Stelle mittheilt, und die
sich auf den Fall bezieht, wo der Körper $\Omega$ reell ist, d.\,h. aus
lauter reellen Zahlen besteht. Die Functionen $\varphi, \psi, \chi$, wie wir
sie oben benutzt haben, sind dann zusammengesetzt aus reellen
Zahlen und aus der Einheitswurzel $\varepsilon$, die man durch die Theilung der Kreisperipherie in $m$ gleiche Theile findet; man kann etwa
\[\varepsilon = e^{\frac{2\pi i}{m}} = \cos\frac{2\pi}{m} + i \sin\frac{2\pi}{m}\]
setzen.

Die Function $\varphi_1$ geht, wenn $\varepsilon$ in $\varepsilon^{-1}$ verwandelt wird, in
den conjugirt imaginären Werth über, den wir mit $\varphi_1'$ bezeichnen.

\NFolio{1}{549}Wir wollen eine positive Grösse $\varrho_1$ und einen Winkel $\Theta_1$ so
annehmen, dass
\Weq{}{9}{\varphi_1 = \varrho_1 e^{i\Theta_1}, \qquad \varphi_1' = \varrho_1 e^{-i\Theta_1},}
oder
\Weq{e-1-165-10}{10}{\begin{aligned} \varphi_1 &= \varrho_1(\cos\Theta_1 + i\sin\Theta_1) \\ \varphi_1' &= \varrho_1(\cos\Theta_1 - i\sin\Theta_1), \end{aligned}}
woraus noch folgt:
\Weq{e-1-165-11}{11}{\varrho_1^2 = \varphi_1 \varphi_1'.}

Nun ist
\Weq{}{12}{(\varepsilon^{\lambda_1}, \alpha)(\varepsilon^{-\lambda_1}, \alpha) = \pm a_1}
eine Grösse des Körpers $\Omega(\varepsilon)$ nach (\Go{\Here-s-1-164}{\S.\,164}, 3.), und zwar ist es,
da sie sich beim Uebergang zum conjugirt imaginären Werth,
d.\,h. bei der Vertauschung von $\varepsilon$ und $\varepsilon^{-1}$ nicht ändert, eine
reelle Grösse. Das Vorzeichen wollen wir so bestimmen, dass $a_1$
positiv ist. Es ist also nach \Go{\Here-e-1-165-11}{(11)}, da $\varrho_1^2$ positiv ist,
\[\varrho_1^2 = (\pm a_1)^m = a_1^m,\]
und es ergiebt sich daraus, dass bei ungeradem $m$ jedenfalls das
obere Zeichen gilt; bei geradem $m$ kann auch das untere eintreten. Es ist dann
\Weq{}{13}{\varrho_1 = \sqrt{a_1^m},}
wo die Quadratwurzel positiv zu nehmen ist.

Ferner sind aus gleichem Grunde
\Weq{}{14}{\frac{\varphi_1 + \varphi_1'}{2} = b_1, \qquad \frac{\varphi_1 - \varphi_1'}{2i} = c_1}
reelle Grössen in $\Omega(\varepsilon)$, und es ergiebt sich aus \Go{\Here-e-1-165-10}{(10)}
\Weq{e-1-165-15}{15}{\cos\Theta_1 = \frac{b_1}{\sqrt{a_1^m}}, \qquad \sin\Theta_1 = \frac{c_1}{\sqrt{a_1^m}},}
woraus noch die Relation folgt:
\[a_1^m = b_1^2 + c_1^2.\]

Demnach ergiebt sich
\[\sqrt[p_1]{\varphi_1} = \sqrt{a_1}^{\,m_1}\, e^{\frac{i\Theta_1}{p_1}};\]
und nun verfährt man mit den Functionen $\varphi_2$ u.\,s.\,f. ebenso.
Man bestimmt also $\Theta_2 \ldots$ aus einem System von Gleichungen
wie \Go{\Here-e-1-165-15}{(15)} und erhält, wenn man noch
\Weq{e-1-165-16}{16}{m_1\Theta_1 + m_2\Theta_2 + \cdots = \Theta}
setzt, nach \Go{\Here-e-1-165-8}{(8)}
\Weq{}{17}{\Folio{1}{550}\sqrt[m]{\psi_{\lambda}} = \chi_{\lambda}\left(\sqrt{a_1^{m_1} a_2^{m_2} \ldots}\right)^{-\nu} e^{-\frac{i\Theta}{m}\nu}.}

Nach \Go{\Here-e-1-165-15}{(15)} können wir setzen
\[e^{i\Theta_1} = \frac{b_1 + ic_1}{\sqrt{a_1^m}}, \qquad e^{i\Theta_2} = \frac{b_2 + ic_2}{\sqrt{a_2^m}} \cdots,\]
und wenn wir also durch Zerlegung in den reellen und imaginären Bestandtheil
\Weq{}{18}{(b_1 + ic_1)^{m_1}(b_2 + ic_2)^{m_2} \cdots = B + iC}
erhalten und
\Weq{}{19}{a_1^{m_1} a_2^{m_2} \cdots = A}
setzen, so folgt nach \Go{\Here-e-1-165-16}{(16)}
\[e^{i\Theta} = \frac{B + iC}{\sqrt{A}^{\,m}},\]
also
\Weq{e-1-165-20}{20}{\sqrt{A}^{\,m}\cos\Theta = B, \qquad \sqrt{A}^{\,m}\sin\Theta = C,}
und
\Weq{e-1-165-21}{21}{\sqrt[m]{\psi_{\lambda}} = \chi_{\lambda}\sqrt{A}^{-\nu}\left(\cos\frac{\Theta\nu}{m} - i\sin\frac{\Theta\nu}{m}\right).}

Der Winkel $\Theta$ ist durch \Go{\Here-e-1-165-20}{(20)} nur bis auf ein Vielfaches von
$2\pi$ bestimmt, und wenn man also $\Theta + 2h\pi$ für $\Theta$ setzt und $h$
von $0$ bis $m - 1$ gehen lässt, so erhält man aus \Go{\Here-e-1-165-21}{(21)} die $m$ verschiedenen Werthe der Wurzelgrösse. Die Functionen $\cos\dfrac{\Theta\nu}{m}$
und $\sin\dfrac{\Theta\nu}{m}$ können noch rational durch $\cos\dfrac{\Theta}{m}$, $\sin\dfrac{\Theta}{m}$ ausgedrückt werden. Die Auflösung der cyklischen Gleichungen in
dem reellen Körper $\Omega$ ist also auf Folgendes zurückgeführt.

\emph{Man adjungirt zunächst dem Körper} $\Omega$ die $m^{\text{te}}$ \emph{Einheitswurzel $\varepsilon$ (Theilung der Kreisperipherie in $m$ gleiche
Theile). Hierauf sind $A, B, C$ bekannt. Man adjungirt
ferner die positive Quadratwurzel $\sqrt{A}$, dann sind
$\cos\Theta$ und $\sin\Theta$ durch \Go{\Here-e-1-165-20}{(20)} bekannt. Endlich adjungirt
man $\cos\dfrac{\Theta}{m}$, $\sin\dfrac{\Theta}{m}$ (Theilung des Winkels $\Theta$ in $m$ Theile).
Dann ist die cyklische Gleichung durch \Go{\Here-e-1-165-21}{(21)} gelöst}.

Diese Betrachtungen führen noch zu einem interessanten
Resultat über die Realitätsverhältnisse der Wurzeln cyklischer
Gleichungen.

\NFolio{1}{551}Stellen wir, wie in \Go{\Here-s-1-163}{\S.\,163}, in der Reihe der Wurzeln
$\alpha,\Br  \alpha_1,\Br  \ldots\Br  \alpha_{m-1}$ jede rational durch die vorangehende dar:
\[\alpha_1 = \Theta(\alpha), \quad \alpha_2 = \Theta(\alpha_1), \ldots \alpha_{m-1} = \Theta(\alpha_{m-2}), \quad \alpha = \Theta(\alpha_{m-1}),\]
worin, da hier $\Omega$ reell vorausgesetzt ist, $\Theta(x)$ eine reelle rationale Function von $x$ bedeutet, so folgt zunächst, dass, wenn
eine der Wurzeln reell ist, auch alle übrigen reell sein müssen.
Dies findet immer bei ungeradem $m$ statt, da eine reelle Gleichung ungeraden Grades immer wenigstens eine reelle Wurzel
haben muss.

Bei geradem $m$ können auch imaginäre Wurzeln vorhanden
sein, und wenn eine Wurzel imaginär ist, so müssen es alle sein,
da, wenn eine reelle Wurzel vorkommt, alle anderen auch reell
sind. Bezeichnen wir mit $\Theta^{\nu}(x)$ die $\nu$ malige Wiederholung der
Function $\Theta$, so ist
\[\alpha_{\nu+k} = \Theta^{\nu}(\alpha^k).
\Sic{1x129}\]

Ist also $\alpha = \alpha_0$ mit $\alpha_k$ conjugirt imaginär, so sind auch für
jedes $\nu$ die Functionen $\Theta^{\nu}(\alpha_0)$ und $\Theta^{\nu}(\alpha_k)$, d.\,h. $\alpha_{\nu}$ und $\alpha_{\nu+k}$
conjugirt imaginär.

Daraus folgt, dass $2k = m$ sein muss, und wir schliessen,
dass im Falle imaginärer Wurzeln
\[\alpha_k \quad \text{und} \quad \alpha_{k + \frac{m}{2}}\]
für jeden Index $k$ ein Paar conjugirt imaginärer Wurzeln bilden.

Die cubischen Gleichungen werden durch Adjunction der
Quadratwurzel aus der Discriminante cyklische Gleichungen.
Wenn die Discriminante positiv ist, so sind die Wurzeln in
Uebereinstimmung mit diesem Satze reell.

\WSec{1}{166}{Theilung des Winkels.}{Theilung des Winkels.}
Zu den cyklischen Gleichungen gehören auch die Gleichungen,
von denen die Theilung eines Winkels in $m$ gleiche Theile abhängt, auf die wir die allgemeinen cyklischen Gleichungen in
einem reellen Körper zurückgeführt haben.

Die Aufgabe kann so formulirt werden:

\emph{Wenn} $\cos m\varphi$ und $\sin m\varphi$ \emph{gegeben sind, so sollen
daraus $\cos\varphi$ und $\sin\varphi$ gefunden werden}.

\NFolio{1}{552}Die Werthe von $\cos m\varphi$ und $\sin m\varphi$ denken wir uns kleiner als 1 und so, dass ihre Quadratsumme $= 1$ ist, gegeben.

Wir adjungiren noch $m^{\text{te}}$ Einheitswurzeln, mit denen wir uns im nächsten Abschnitte noch eingehender beschäftigen werden, die aber jedenfalls von Gleichungen abhängen, deren Grad niedriger als $m$ ist. Um aber den Körper reell zu behalten, wollen wir nicht die Einheitswurzeln selbst, sondern
\Weq{e-1-166-1}{1}{\sin\frac{2\pi}{m}, \qquad \cos\frac{2\pi}{m}}
adjungiren.

Es möge also der Körper $\Omega$ aus allen rationalen Zahlen und aus den rationalen Functionen von $\cos m\varphi$, $\sin m\varphi$, $\cos\frac{2\pi}{m}$, $\sin\frac{2\pi}{m}$ bestehen.

Die Gleichung $m^{\text{ten}}$ Grades, von der $x = 2\cos\varphi$ abhängt, haben wir in \Go{\Here-s-1-137}{\S.\,137} aufgestellt in der Form
\Weq{e-1-166-2}{2}{2\cos m\varphi = A_m(x),}
worin $A_m(x)$ eine ganze Function $m^{\text{ten}}$ Grades von $x$ ist; wir haben aber dort auch noch die Gleichung
\Weq{e-1-166-3}{3}{\sin\varphi = \frac{\sin m\varphi}{B_m(x)}}
gefunden, durch die $\sin\varphi$ rational durch $x$ ausgedrückt ist. In diesen Formeln sind die Einheitswurzeln noch nicht enthalten.

Die $m$ Wurzeln von \Go{\Here-e-1-166-2}{(2)} haben nun folgende Bedeutung:
\[x_0 = 2\cos\varphi, \qquad x_1 = 2\cos\left(\varphi + \frac{2\pi}{m}\right)\dots,\]
\[\Tight x_{m-1} = 2\cos\left(\varphi + \frac{2(m-1)\pi}{m}\right),\]
und mit Hülfe von \Go{\Here-e-1-166-2}{(2)} und \Go{\Here-e-1-166-3}{(3)} und unter Adjunction der Grössen \Go{\Here-e-1-166-1}{(1)} kann jede von ihnen als rationale Function einer anderen dargestellt werden, und zwar so:
\[x_1 = f(x_0), \qquad x_2 = f(x_1)\dots, \qquad x_0 = f(x_{m-1}).\]

Irgend eine Function der $x_0, x_1 \dots x_{m-1}$ kann also dargestellt werden als rationale Function $F(x_0)$, und bei einer cyklischen Permutation geht
\[F(x_0) \text{ in } F(x_1), \ F(x_1) \text{ in } F(x_2) \dots F(x_{m-1}) \text{ in } F(x_0)\]
über. Für eine \emph{cyklische Function} ist also
\NFolio{1}{553}\[F(x_0) = F(x_1) \cdots = F(x_{m-1}) = \frac{1}{m}\left[F(x_0) + F(x_1) \cdots + F(x_{m-1})\right],\]
und es ist folglich $F(x_0)$ rational, da es als symmetrische Function der Wurzeln dargestellt ist.

\emph{Die Theilung des Winkels hängt also von einer cyklischen Gleichung ab.}

Diese cyklische Gleichung ist irreducibel; denn ersetzt man in irgend einer rationalen Gleichung $\Phi(x_0, \cos m\varphi, \sin m\varphi) = 0$, $\varphi$ durch $\varphi + \frac{2\pi k}{m}$, so geht sie in
\[\Phi(x_k, \cos m\varphi, \sin m\varphi) = 0\]
über und ist also für \emph{alle} Wurzeln von \Go{\Here-e-1-166-2}{(2)} befriedigt.

Wollten wir nur $\cos m\varphi$ adjungiren, nicht zugleich $\sin m\varphi$, dann würde die Gleichung keine cyklische mehr sein, was man leicht an dem Beispiel der Dreitheilung bestätigt, wo eben $\sin m\varphi$ die Quadratwurzel aus der Discriminante wird (\Go{\Here-s-1-112}{\S.\,112}).

\UnitStart{c-1-16}{1}{Abschnitt 16. Kreistheilung.}{Band I, Abschnitt 16}
\NextFolio{1}{554}\ChapterHead{Sechzehnter Abschnitt.}{Kreistheilung.}
\WSec{1}{167}{Die Kreistheilungsperioden und die Periodengleichungen.}{Die Kreistheilungsperioden und die Periodengleichungen.}
Die wichtigsten unter den Abel'schen Gleichungen sind die, von denen die Bestimmung der Einheitswurzeln abhängt, deren elementare Eigenschaften wir schon im zwölften Abschnitt kennen gelernt haben. Wegen der Beziehung zu der geometrischen Aufgabe, die Kreisperipherie in eine bestimmte Anzahl gleicher Theile zu theilen, heissen alle damit zusammenhängenden Gleichungen auch die \emph{Kreistheilungsgleichungen}.

Der Körper $\Omega$, der die als bekannt angesehenen Grössen enthält, ist hier nur der \emph{Körper der rationalen Zahlen}, den wir den Körper $R$ nennen wollen.

Wir wollen uns zunächst mit den $n^{\text{ten}}$ Einheitswurzeln unter der Voraussetzung beschäftigen, dass $n$ eine ungerade Primzahl sei (die Primzahl 2 bietet zu keinen weiteren Fragen Anlass, da die einzigen zweiten Einheitswurzeln, $\pm 1$, in $R$ enthalten sind).

Ausser der rationalen $n^{\text{ten}}$ Einheitswurzel 1 existiren noch $n - 1$ primitive, die durch die transcendenten Ausdrücke
\[e^{\frac{2\pi i}{n}}, \quad e^{\frac{4\pi i}{n}}, \quad e^{\frac{6\pi i}{n}} \dots e^{\frac{2(n-1)\pi i}{n}}\]
dargestellt werden können. Wenn wir eine von ihnen mit $r$ bezeichnen, so ist das ganze System auch durch
\Weq{e-1-167-1}{1}{r, \ r^2, \ r^3 \dots r^{n-1}}
\NFolio{1}{555}darstellbar. Im Exponenten von $r$ kommt es nur auf den Rest nach dem Modul $n$ an, da immer und nur dann $r^h = r^k$ ist, wenn $h \equiv k \pmod{n}$.

Wie wir schon im zwölften Abschnitt gesehen haben, sind die Grössen \Go{\Here-e-1-167-1}{(1)} die Wurzeln einer \emph{irreducibeln Gleichung} $(n-1)^{\text{ten}}$ Grades
\Weq{e-1-167-2}{2}{X = x^{n-1} + x^{n-2} + x^{n-3} + \cdots + x + 1 = 0,}
und wir wollen zunächst nachweisen, dass diese Gleichung \emph{cyklisch} ist. Diese Eigenschaft ergiebt sich aus der Existenz primitiver Wurzeln der Primzahl $n$, mit denen wir uns im \Go{\Here-s-1-136}{\S.\,136} beschäftigt haben. Es wurde dort nachgewiesen, dass es für jede Primzahl $n$ gewisse Zahlen $g$ giebt, die man primitive Wurzeln von $n$ nennt, die durch die Eigenschaft charakterisirt sind, dass unter den Resten der Potenzen
\[1, \ g, \ g^2, \ g^3 \dots g^{n-2},\]
bei der Theilung durch $n$ jede der Zahlen
\[0, \ 1, \ 2, \dots n-1
\Sic{1x130}\]
ein und nur einmal vorkommt. Der Rest einer Potenz $g^h$ bleibt derselbe, wenn $h$ um ein Vielfaches von $n-1$ verändert wird. Ist
\[g^\alpha \equiv a \pmod{n},\]
so heisst $\alpha$ der Index von $a$ ($\alpha = \ind a$) und $a$ die Zahl oder der Numerus. Der Index wird nach dem Modul $n-1$ genommen, der Numerus nach dem Modul $n$ (\Go{\Here-s-1-136}{\S.\,136}).

Nehmen wir also eine solche primitive Wurzel von $n$ an, so können wir, von der Reihenfolge abgesehen, die Grössen \Go{\Here-e-1-167-1}{(1)} so darstellen:
\[r, \ r^g, \ r^{g^2} \dots r^{g^{n-2}},\]
oder, wenn wir
\Weq{e-1-167-3}{3}{r^{g^h} = r_h}
setzen,
\Weq{e-1-167-4}{4}{r, \ r_1, \ r_2 \dots r_{n-2}.}

Jede Zahl des Körpers $R(r)$, d.\,h. jede rationale Function von $r$ lässt sich in die Form bringen
\Weq{e-1-167-5}{5}{\varphi(r) = b_0 + b_1 r + b_2 r^2 + \cdots + b_{n-2} r^{n-2},}
oder, da nach \Go{\Here-e-1-167-2}{(2)}
\[1 + r + r^2 + \cdots + r^{n-1} = 0\]
ist,
\Weq{e-1-167-6}{6}{\Folio{1}{556}\varphi(r) = (b_1 - b_0)\,r + (b_2 - b_0)\,r^2 + \cdots + (b_{n-2} - b_0)\,r^{n-2} - b_0 r^{n-1};}
oder da die Potenzen $r, r^2, \ldots r^{n-1}$, von der Reihenfolge abgesehen, mit $r, r_1, r_2 \ldots r_{n-2}$ übereinstimmen, in die Form
\Weq{e-1-167-7}{7}{\varphi(r) = a\,r + a_1 r_1 + a_2 r_2 + \cdots + a_{n-2} r_{n-2},}
worin die Coëfficienten $b$ und $a$ rationale Zahlen sind.

I. \emph{Eine solche Function $\varphi(r)$ kann nur dann gleich Null sein, wenn alle ihre Coëfficienten $a, a_1 \ldots a_{n-2}$ verschwinden;}

\noindent denn der Ausdruck \Go{\Here-e-1-167-5}{(5)} zeigt, dass $\varphi(r)$ nicht anders verschwinden kann, als wenn die $b_0, b_1 \ldots b_{n-2}$ Null sind. Sind aber diese Null, so zeigt \Go{\Here-e-1-167-6}{(6)}, dass auch die Coëfficienten $a$ alle Null sein müssen. Es kann also $\varphi(r)$ nur auf eine Weise in die Form \Go{\Here-e-1-167-7}{(7)} gebracht werden.

Treffen wir die Festsetzung, dass $a_h$ und $r_h$ sich nicht ändern sollen, wenn der Index $h$ um ein Vielfaches von $n - 1$ wächst, so können wir auch
\Weq{}{8}{\varphi(r) = \sum\limits^{h} a_h r_h}
setzen und darin $h$ ein volles Restsystem nach dem Modul $n - 1$ durchlaufen lassen.

Wir haben nun nachzuweisen, dass die Gruppe der Gleichung $X = 0$ keine andere ist, als die Periode der cyklischen Permutation
\[\pi = (r, r_1, r_2 \ldots r_{n-2}).\]

Diese Periode oder cyklische Gruppe bezeichnen wir mit
\Weq{}{9}{C = 1, \pi, \pi^2 \ldots \pi^{n-2}.}

Die Gleichung $X = 0$ ist jedenfalls eine \emph{Normalgleichung}, weil sie irreducibel ist, und weil alle ihre Wurzeln nach \Go{\Here-e-1-167-3}{(3)} rational durch eine unter ihnen ausdrückbar sind; sie ist also ihre eigene Galois'sche Resolvente (\Go{\Here-s-1-145}{\S.\,145}). Ihre Substitutionen sind
\Weq{e-1-167-10}{10}{(r, r), (r, r_1), (r, r_2) \ldots (r, r_{n-2}),}
und nach \Go{\Here-e-1-167-3}{(3)} ist
\[(r, r_h) = (r_k, r_{k+h}).\]

Daraus folgt, dass $(r, r_1)$ unter den Wurzeln \Go{\Here-e-1-167-4}{(4)} die cyklische Permutation $\pi$ hervorruft, und dass also die Substitutionsgruppe
\NFolio{1}{557}\Go{\Here-e-1-167-10}{(10)} mit der Permutationsgruppe $C$ isomorph ist. Also ist $C$ die Galois'sche Gruppe von $X = 0$.

Nach \Go{\Here-s-1-163}{\S.\,163} lässt sich die Gleichung $X = 0$ auf eine Reihe von cyklischen Gleichungen niedrigeren Grades zurückführen, wenn man Functionen aufsucht, die zu den Theilern der Gruppe $C$ gehören. Die Theiler von $C$ sind aber, wenn $n - 1$ in zwei Factoren $e, f$ zerlegt, also
\[n - 1 = ef\]
gesetzt wird, die cyklischen Gruppen
\Weq{}{11}{C_e = 1, \pi^e, \pi^{2e} \ldots \pi^{(f-1)e},}
und die Permutation $\pi^e$ ist darin gleichbedeutend mit der Substitution $(r, r_e)$.

Um zu einer zu $C_e$ gehörigen Function der Wurzeln von möglichst einfacher Form zu gelangen, betrachten wir nach Gauss die $f$-\emph{gliedrigen Perioden}
\Weq{e-1-167-12}{12}{\begin{aligned}
\eta &= r + r_e + r_{2e} + \cdots + r_{(f-1)e} \\
\eta_1 &= r_1 + r_{e+1} + r_{2e+1} + \cdots + r_{(f-1)e+1} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{e-1} &= r_{e-1} + r_{2e-1} + r_{3e-1} + \cdots + r_{n-2},
\end{aligned}}
die aus der ersten von ihnen durch die Substitutionen $(r, r),\Br  (r, r_1),\Br  (r, r_2) \ldots\Br  (r, r_{e-1})$ hervorgehen. Wir bezeichnen die Grössen \Go{\Here-e-1-167-12}{(12)} auch als ein System \emph{conjugirter Perioden}.

Jede dieser Functionen bleibt durch die Substitution $(r, r_e)$ ungeändert, und sie sind alle von einander verschieden, da sich eine Gleichung $\eta_h - \eta_k = 0$, wenn $h$ von $k$ verschieden ist, in der Form
\[a r + a_1 r_1 + \cdots + a_{n-2} r_{n-2} = 0\]
schreiben liesse, wo die $a, a_1 \ldots a_{n-2}$ nicht alle zugleich verschwindende ganze Zahlen sind ($+ 1$, $0$ oder $- 1$), was nach dem Theorem I nicht möglich ist. Jede der Perioden \Go{\Here-e-1-167-12}{(12)} ist also eine zu der Gruppe $C_e$ \emph{gehörige} Function, und diese Grössen sind daher die Wurzeln einer irreducibeln ganzzahligen Gleichung $e^{\text{ten}}$ Grades. Adjungirt man eine dieser Grössen, so hängt die Bestimmung von $r$ noch von einer Gleichung vom Grade $f$ ab.

Nach den allgemeinen Sätzen des vierzehnten Abschnittes kann jede Function der $r$, die die Substitutionen der Gruppe $C_e$ gestattet, rational durch jede der Grössen $\eta$ dargestellt werden. Hier können wir aber noch den folgenden Satz aufstellen:

\NFolio{1}{558}II. \emph{Jede Zahl in $R(r)$, die die Substitution $(r, r_e)$ gestattet, also auch jede Zahl des Körpers $R(\eta)$ lässt sich als homogene lineare Function der \Example{90}Perioden $\eta, \eta_1 \ldots \eta_{e-1}$ darstellen}.

Denn nach I. können wir jede Zahl von $R(r)$ auf eine Weise in die Form
\Weq{e-1-167-13}{13}{\varphi(r) = \sum a_h r_h}
setzen, wo die Coëfficienten $a_h$ rationale Zahlen sind, und $h$ ein volles Restsystem nach dem Modul $n - 1$ durchläuft. Es ist aber
\[\varphi(r_e) = \sum a_h r_{h+e} = \sum a_{h-e} r_h,\]
und daher muss, wenn $\varphi(r) = \varphi(r_e)$ sein soll, $a_{h-e} = a_h$ sein für jedes $h$; also auch $a_h = a_{h+e} = a_{h+2e} \ldots$ Danach lässt sich \Go{\Here-e-1-167-13}{(13)} in die Form setzen
\[\varphi(r) = \sum\limits_{0,\,e-1}^{h} a_h r_h + \sum\limits_{0,\,e-1}^{h} a_h r_{h+e} + \cdots + \sum\limits_{0,\,e-1}^{h} a_h r_{h+(f-1)e},\]
oder
\Weq{e-1-167-14}{14}{\varphi(r) = a\eta + a_1\eta_1 + \cdots + a_{e-1}\eta_{e-1},}
was zu beweisen war. Zu bemerken ist dabei noch, dass, wenn $\varphi$ ganzzahlige Coëfficienten hat, auch die Coëfficienten der $\eta_h$ ganze Zahlen werden.

Da jede Zahl des Körpers $R(\eta)$ auf eine und nur auf eine Art in der linearen Form \Go{\Here-e-1-167-14}{(14)} dargestellt werden kann, so nennen wir das Grössensystem $\eta,\Br  \eta_1,\Br  \eta_2 \ldots\Br  \eta_{e-1}$ eine \emph{Basis des Körpers $R(\eta)$}.

Wenn man die Darstellung des Productes je zweier Perioden $\eta_h \eta_k$ in der Form \Go{\Here-e-1-167-14}{(14)} kennt, so kann man daraus durch eine wiederholte Anwendung alle rationalen Functionen der Perioden $\eta$ in derselben Form darstellen. Ebenso kann man auch leicht die Gleichung bilden, deren Wurzeln die $e$ Grössen $\eta$ sind, wenn man das Verfahren auf das Product
\Weq{}{15}{F_e(x) = (x - \eta)(x - \eta_1) \cdots (x - \eta_{e-1})}
anwendet. Diese Gleichung lässt sich auch in Determinantenform darstellen.

Man setze nämlich
\Weq{}{16}{\eta\eta_h = a_{0,h}\eta + a_{1,h}\eta_1 + \cdots + a_{e-1,h}\eta_{e-1},}
worin die $a_{0,h}, a_{1,h} \ldots a_{e-1,h}$ ganze Zahlen sind, über deren Berechnung später das Nähere folgen wird. Stellt man diese Gleichung für $h = 0, 1, \ldots e - 1$ in der Form auf:
\[\Folio{1}{559}\begin{aligned}
(a_{0,0} - \eta)\,\eta + &\ a_{1,0}\eta_1 + \cdots \hspace{2em} a_{e-1,0}\eta_{e-1} = 0 \\
a_{0,1}\eta \ + &\ (a_{1,1} - \eta)\eta_1 + \cdots \hspace{2em} a_{e-1,1}\eta_{e-1} = 0 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
a_{0,e-1} \ + &\ a_{1,e-1}\eta_1 + \cdots (a_{e-1,e-1} - \eta)\eta_{e-1} = 0,
\end{aligned}
\Sic{1x131}\]
so sieht man, da die $\eta, \eta_1 \ldots \eta_{e-1}$ nicht verschwinden, dass die Determinante dieses Systems Null sein muss, also
\Weq{e-1-167-17}{17}{\begin{vmatrix} a_{0,0}-\eta, & a_{1,0}, & \ldots & a_{e-1,0} \\ a_{0,1}, & a_{1,1}-\eta, & \ldots & a_{e-1,1} \\ \cdots & \cdots & \cdots & \cdots \\ a_{0,e-1}, & a_{1,e-1}, & \ldots & a_{e-1,e-1}-\eta \end{vmatrix} = 0,}
was, wenn man $x$ für $\eta$ schreibt, vom Vorzeichen abgesehen, mit $F_e(x)$ übereinstimmen muss.

\emph{Die Function $F_e(x)$ hat also nicht bloss rationale, sondern ganzzahlige Coëfficienten.}

Man kann nun auch die Gleichung $f^{\text{ten}}$ Grades bilden, deren Wurzeln $r, r_e, r_{2e} \ldots r_{(f-1)e}$ sind; denn es ist für ein unbestimmtes $r$\Sic{1x132}
\Weq{e-1-167-18}{18}{\Phi_e(x) = (x - r)(x - r_e) \cdots (x - r_{(f-1)e})}
eine Function im Körper $R(\eta)$. Ihre Coëfficienten lassen sich leicht aus den Newton'schen Formeln berechnen, durch die die Coëfficienten einer Gleichung mittelst der Potenzsummen der Wurzeln ausgedrückt werden (\Go{\Here-s-1-42}{\S.\,42}). Denn es ist nach \Go{\Here-e-1-167-12}{(12)} und \Go{\Here-e-1-167-3}{(3)}
\[r^{g^h} + r_e^{g^h} + \cdots + r_{(f-1)e}^{g^h} = \eta_h,\]
also geradezu einer der Potenzsummen gleich, und jede Potenzsumme ist einer der Perioden gleich.

Die Gleichung \Go{\Here-e-1-167-18}{(18)} lässt sich aber ebenso behandeln wie die Gleichung \Go{\Here-e-1-167-2}{(2)}; denn die Gruppe von $\Phi_e(x) = 0$ ist eben $C_e$, und wenn $e'$ ein Theiler von $f$ ist, etwa $f = e'f'$, so ist $C_{ee'}$ ein Theiler von $C_e$. Zu $C_{ee'}$ gehört aber die Periode
\[\eta' = r + r_{ee'} + r_{2ee'} + \cdots + r_{(f'-1)ee'},\]
die also von einer Gleichung des Grades $e'$ im Körper $R(\eta)$ abhängt.

Wenn man die Zahlen $e, e' \ldots$ als Primzahlen annimmt, so besteht die Reihe der Resolventen aus einer Reihe von Gleichungen, deren Grade die Primfactoren von $n - 1$ sind.

Was die Gruppe der Gleichung $e^{\text{ten}}$ Grades betrifft, deren Wurzeln die $e$ Grössen $\eta$ sind, so finden wir diese sehr einfach
\NFolio{1}{560}aus der Bemerkung, dass die Substitution $(r, r_h)$ unter den $\eta_k$
die Substitution $(\eta_k, \eta_{k+h})$ hervorruft, wenn der Index von $\eta$
nach dem Modul $e$ genommen wird. Die Gruppe von $F_e(x) = 0$
besteht daher aus den Potenzen der cyklischen Permutation
\[(\eta, \eta_1, \eta_2 \ldots \eta_{e-1}).\]

\WSec{1}{168}{Die Gauss'sche Methode zur Berechnung der Resolventen.}{Die Gauss’sche Methode zur Berechnung der Resolventen.}
Um in concreten Fällen die Auflösung der Kreistheilungsgleichung
wirklich durchzuführen, kommt es nach dem, was wir
im vorigen Paragraphen entwickelt haben, nur darauf an, die
Producte je zweier conjugirter Perioden als lineare Functionen
derselben Perioden darzustellen. Dafür hat Gauss ein einfaches
Verfahren angegeben, das wir jetzt kennen lernen wollen. Wir
müssen dazu die Bezeichnung der Perioden ein wenig verändern.

Wir schreiben zwei beliebige der Perioden \Go{\Here-e-1-167-12}{\S.\,167, (12)} in
der Weise
\Weq{e-1-168-1}{1}{\begin{aligned}
\eta^{(\lambda)} &= r^\lambda + r^{\lambda'} + r^{\lambda''} + \cdots\\
\eta^{(\mu)} &= r^\mu + r^{\mu'} + r^{\mu''} + \cdots
\end{aligned}}
so dass, wenn $\lambda \equiv g^h \pmod{n}$ ist, $\eta^{(\lambda)} = \eta_h$ oder auch
$\eta^{(\lambda)} = \eta_{\ind \lambda}$; es ist dann
\Weq{e-1-168-2}{2}{\begin{aligned}
\lambda' &\equiv \lambda g^e, & \lambda'' &\equiv \lambda g^{2e} \cdots\\
\mu' &\equiv \mu g^e, & \mu'' &\equiv \mu g^{2e} \cdots
\end{aligned} \pmod{n};}
lassen wir also die Zeichen $s$ und $t$ je ein volles Restsystem
nach dem Modul $f$ durchlaufen, so ist
\[\eta^{(\lambda)} = \sum\limits^{s} r^{\lambda g^{se}}, \qquad \eta^{(\mu)} = \sum\limits^{t} r^{\mu g^{te}}.\]
Das Product davon ist
\[\eta^{(\lambda)} \eta^{(\mu)} = \sum\limits^{s}\sum\limits^{t} r^{\lambda g^{se} + \mu g^{te}}.\]

Halten wir bei der Bildung dieser Summe zunächst $s$ fest,
und summiren in Bezug auf $t$, so dürfen wir $t$ durch $t + s$ ersetzen, weil beide gleichzeitig ein volles Restsystem nach dem
Modul $f$ durchlaufen. Demnach wird
\[\eta^{(\lambda)}\eta^{(\mu)} = \sum\limits^{s}\sum\limits^{t} r^{(\lambda + \mu g^{te})g^{se}}.\]

\NFolio{1}{561}Hierin aber darf die Reihenfolge der Summation vertauscht
werden, so dass auch
\Weq{e-1-168-3}{3}{\eta^{(\lambda)}\eta^{(\mu)} = \sum\limits^{t}\sum\limits^{s} r^{(\lambda + \mu g^{te})g^{se}}}
ist. Die nach $s$ genommene Summe
\[\sum\limits^{s} r^{(\lambda + \mu g^{te})g^{se}}\]
ist aber selbst eine der Perioden, nämlich nach der Bezeichnung \Go{\Here-e-1-168-1}{(1)} die Periode
\[\eta^{(\lambda + \mu g^{te})}.\]

Es ergiebt sich also aus \Go{\Here-e-1-168-2}{(2)} und \Go{\Here-e-1-168-3}{(3)}
\Weq{e-1-168-4}{4}{\eta^{(\lambda)}\eta^{(\mu)} = \eta^{(\lambda+\mu)} + \eta^{(\lambda+\mu')} + \eta^{(\lambda+\mu'')} + \cdots}

Die rechte Seite dieses Ausdruckes enthält $f$ Glieder; darunter kann natürlich auch dieselbe Periode mehrmals auftreten;
auch kann darunter die uneigentliche Periode $\eta^{(0)}$ vorkommen,
die gleich der ganzen Zahl $f$ zu setzen ist. Will man die homogene Form des Ausdruckes wieder herstellen, so benutzt man
die Relation
\[\eta + \eta_1 + \eta_2 + \cdots + \eta_{e-1} = -1,\]
die ja nur eine andere Schreibweise der Gleichung \Go{\Here-e-1-167-2}{\S.\,167, (2)} ist.

Wenn man nach \Go{\Here-e-1-168-4}{(4)} den Ausdruck für ein Product $\eta\eta_h$
berechnet hat, dem wir oben schon die Form gegeben haben,
\Weq{}{5}{\eta\eta_h = a_{0,h}\eta + a_{1,h}\eta_1 + \cdots + a_{e-1,h}\eta_{e-1},}
so erhält man das Product von zwei beliebigen der Perioden
durch die Substitution $(\eta, \eta_k)$,
\Weq{}{6}{\eta_k\eta_{h+k} = a_{0,h}\eta_k + a_{1,h}\eta_{k+1} + \cdots + a_{e-1,h}\eta_{k-1}.}

Um an einem einfachen Beispiele diese Regeln zu erläutern,
nehmen wir $n = 13$. Für 13 ist 2 eine primitive Wurzel, und
wir können die im \Go{\Here-s-1-136}{\S.\,136} gegebene Indextabelle anwenden:
\Weq{e-1-168-7}{7}{\begin{array}{c|cccccccccccc}
I & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11\\
\hline
N & 1, & 2, & 4, & 8, & 3, & 6, & 12, & 11, & 9, & 5, & 10, & 7
\end{array}.}

Wenn wir zuerst $e = 3$, $f = 4$ annehmen, so erhalten wir
eine cubische Resolvente, deren Wurzeln
\Weq{}{8}{\begin{aligned}
\eta &= r + r_3 + r_6 + r_9\\
\eta_1 &= r_1 + r_4 + r_7 + r_{10}\\
\eta_2 &= r_2 + r_5 + r_8 + r_{11}
\end{aligned}}
sind. Aus der Tabelle \Go{\Here-e-1-168-7}{(7)} ergiebt sich dafür auch
\Weq{}{9}{\Folio{1}{562}\begin{aligned}
\eta &= r + r^{-5} + r^{-1} + r^5 = \eta^{(1)}\\
\eta_1 &= r^2 + r^3 + r^{-2} + r^{-3} = \eta^{(2)}\\
\eta_2 &= r^4 + r^6 + r^{-4} + r^{-6} = \eta^{(4)}
\end{aligned}}
Wendet man die Formel \Go{\Here-e-1-168-4}{(4)} an, so erhält man z.\,B.
\[\begin{aligned}
\eta\eta &= \eta^{(2)} + \eta^{(-4)} + \eta^{(0)} + \eta^{(6)} = 4 + \eta^{(2)} + 2\eta^{(4)}\\
&= -4\eta - 3\eta_1 - 2\eta_2,
\end{aligned}\]
und so ergeben sich die Formeln
\[\begin{aligned}
\eta^2 &= -4\eta - 3\eta_1 - 2\eta_2,\\
\eta\eta_1 &= \eta + 2\eta_1 + \eta_2,\\
\eta\eta_2 &= 2\eta + \eta_1 + \eta_2,
\end{aligned}\]
woraus nach \Go{\Here-e-1-167-17}{\S.\,167, (17)} die Gleichung für $\eta$
\[\begin{vmatrix}
-4-\eta, & -3, & -2\\
1, & 2-\eta, & 1\\
2, & 1, & 1-\eta
\end{vmatrix} = 0,\]
oder
\Weq{}{10}{\eta^3 + \eta^2 - 4\eta + 1 = 0}
folgt. Die Discriminante dieser Gleichung ergiebt sich gleich
$169 = 13^2$, also positiv. Die Gleichung hat folglich drei reelle,
und zwar, da das letzte Glied positiv ist, zwei positive und eine
negative Wurzel.

Setzen wir $r = e^{\frac{2\pi i}{13}}$, so wird
\[\begin{aligned}
\eta &= 2\cos\frac{2\pi}{13} + 2\cos\frac{10\pi}{13} = 2\left(\cos\frac{2\pi}{13} - \cos\frac{3\pi}{13}\right),\\
\eta_1 &= 2\cos\frac{4\pi}{13} + 2\cos\frac{6\pi}{13} = 2\left(\cos\frac{4\pi}{13} + \cos\frac{6\pi}{13}\right),\\
\eta_2 &= 2\cos\frac{8\pi}{13} + 2\cos\frac{12\pi}{13} = -2\left(\cos\frac{\pi}{13} + \cos\frac{5\pi}{13}\right),
\end{aligned}\]
oder auch
\[\begin{aligned}
\eta &= 4\cos\frac{4\pi}{13}\cos\frac{6\pi}{13}, \qquad \eta_1 = 4\cos\frac{\pi}{13}\cos\frac{5\pi}{13},\\
\eta_2 &= -4\cos\frac{2\pi}{13}\cos\frac{3\pi}{13}.
\end{aligned}\]
Es ist also $\eta_2$ die negative, $\eta_1$ die grössere, $\eta$ die kleinere der
beiden positiven Wurzeln.

Die Gleichung $4^{\text{ten}}$ Grades, deren Wurzeln $r$, $r^{-1}$, $r^5$, $r^{-5}$
sind, lässt sich nun leicht bilden, wenn man
\[\Folio{1}{563}\xi = r + r^{-1} = 2\cos\frac{2\pi}{13}, \qquad \xi' = r^5 + r^{-5} = 2\cos\frac{10\pi}{13}\]
setzt. Es ist nämlich
\[\xi + \xi' = \eta, \qquad \xi\xi' = \eta_2,\]
also
\Weq{e-1-168-11}{11}{\xi^2 - \eta\xi + \eta_2 = 0}
die quadratische Gleichung für $\xi$, aus der man die biquadratische
Gleichung für $r$ erhält,
\Weq{}{12}{r^4 - \eta r^3 + (\eta_2 + 2)r^2 - \eta r + 1 = 0.}

Die quadratische Gleichung \Go{\Here-e-1-168-11}{(11)} hat eine positive und eine
negative Wurzel. Die positive Wurzel ist $2\cos\frac{2\pi}{13}$. Anstatt $r$
selbst zu berechnen, berechnet man noch $2\sin\frac{2\pi}{13}$, was man als
die positive Quadratwurzel $\sqrt{4 - \xi^2}$ erhält.

An Stelle der drei viergliedrigen Perioden $\eta$ hätte man auch
zuerst zwei Perioden von sechs Gliedern betrachten können.
\Weq{}{13}{\begin{aligned}
\zeta &= r + r^3 + r^4 + r^{-1} + r^{-3} + r^{-4} \\
\zeta_1 &= r^2 + r^5 + r^6 + r^{-2} + r^{-5} + r^{-6}.
\end{aligned}}

Für das Product $\zeta\zeta_1$ findet man nach der Formel \Go{\Here-e-1-168-4}{(4)} den
Werth $3(\zeta + \zeta_1)$ oder $-3$, so dass $\zeta$, $\zeta_1$ die Wurzeln der quadratischen Gleichung
\Weq{}{14}{\zeta^2 + \zeta - 3 = 0}
sind, woraus, da aus dem Ausdruck durch die Cosinus leicht zu
sehen ist, dass $\zeta$ positiv ist:
\Weq{}{15}{\zeta = \frac{-1 + \sqrt{13}}{2}, \qquad \zeta_1 = \frac{-1 - \sqrt{13}}{2}.}

Nach Adjunction der Werthe $\zeta$, $\zeta_1$ kann man eine cubische
Gleichung für die zweigliedrigen Perioden bilden. Setzt man
nämlich
\[\begin{aligned}
\xi &= r + r^{-1}, & \xi_1 &= r^2 + r^{-2},\\
\xi_2 &= r^4 + r^{-4}, & \xi_3 &= r^5 + r^{-5},\\
\xi_4 &= r^3 + r^{-3}, & \xi_5 &= r^6 + r^{-6},
\end{aligned}\]
so folgt
\[\zeta = \xi + \xi_2 + \xi_4, \qquad \zeta_1 = \xi_1 + \xi_3 + \xi_5, \qquad \zeta + \zeta_1 = -1,\]
ferner
\[\xi\xi_2 = \xi_3 + \xi_4, \qquad \xi\xi_4 = \xi_1 + \xi_2, \qquad \xi_2\xi_4 = \xi + \xi_5,\]
\[\Tight \xi\xi_2\xi_4 = 2 + \zeta_1 = 1 - \zeta,\]
\NFolio{1}{564}also sind $\xi$, $\xi_2$, $\xi_4$ die Wurzeln der cubischen Gleichung
\Weq{}{16}{x^3 - \zeta x^2 - x - 1 + \zeta = 0.}

\WSec{1}{169}{Zurückführung der Kreistheilungsgleichung auf reine Gleichungen.}{Zurückführung der Kreistheilungsgleichung auf reine Gleichungen.}
Gauss hat schon in seiner ersten Darstellung in den disq.
arithm. die Kreistheilungsgleichungen durch Benutzung der Resolventen
direct auf \emph{reine Gleichungen} zurückgeführt\footnote{Gauss, disq. arithm. art.~359, 360; disq. circa aequationes puras ulterior evolutio, Werke Bd.~II. Lagrange, rés. des équations numériques. Jacobi, „Ueber die Kreistheilung und ihre Anwendung in der Zahlentheorie“. Werke Bd.~6. Kummer, Crelle's Journal, Bd.~35 und Abhandl. d. Berl. Akademie 1856. Zu erwähnen sind noch Eisenstein und Cauchy. Die Lehre von der Kreistheilung ist im Zusammenhange dargestellt und von den historischen Nachweisen begleitet in dem Buche von Bachmann, „Die Lehre von der Kreistheilung“. Leipzig 1872.}. Um
dies durchzuführen, setzen wir
\[n - 1 = m,\]
und bezeichnen, wie im vorigen Abschnitt, mit $\varepsilon$ eine primitive
Einheitswurzel $m^{\text{ten}}$ Grades, mit $r, r_1, r_2 \ldots r_{m-1}$ die $n^{\text{ten}}$ Einheitswurzeln
in der oben festgesetzten Reihenfolge. Die Lagrange'schen
Resolventen sind dann
\[(\varepsilon^\lambda, r) = \sum\limits_{0,\,n-2}^{h} \varepsilon^{\lambda h} r_h = \sum\limits_{0,\,n-2}^{h} \varepsilon^{\lambda h} r^{g^h},\]
worin $\lambda$ ein beliebiger, nach dem Modul $m$ genommener Exponent
ist.

Setzen wir $g^h = s$, also $h \equiv \ind s \pmod{m}$; so können wir
auch setzen
\Weq{}{1}{(\varepsilon^\lambda, r) = \sum\limits_{1,\,n-1}^{s} \varepsilon^{\lambda\,\ind s} r^s.}

Als Grundlage für die weitere Reduction dieser Ausdrücke
dient die Berechnung des Productes zweier solcher Resolventen.
Wir bezeichnen mit $\mu$ eine zweite Zahl wie $\lambda$ und verstehen
unter $s$ und $t$ zwei Zeichen, die von einander unabhängig je
ein Restsystem nach dem Modul $n$ durchlaufen, mit Ausschluss
der Null.

Dann ist
\[(\varepsilon^\lambda, r)(\varepsilon^\mu, r) = \sum\limits^{s} \sum\limits^{t} r^{(s+t)} \varepsilon^{\lambda\,\ind s + \mu\,\ind t}.\]

\NFolio{1}{565}Wenn die Summation in Bezug auf $t$ zuerst ausgeführt wird,
so kann $st$ an Stelle von $t$ gesetzt werden, da $s$ von Null verschieden
ist, und also $st$ und $t$ zugleich ein volles Restsystem
nach dem Modul $n$ durchlaufen. Also wird
\Weq{e-1-169-2}{2}{(\varepsilon^\lambda, r)(\varepsilon^\mu, r) = \sum\limits^{s} \sum\limits^{t} r^{s(t+1)} \varepsilon^{(\lambda+\mu)\,\ind s} \varepsilon^{\mu\,\ind t}.}

Wir erledigen zuerst den speciellen Fall $\mu = -\lambda$, den
wir aus \Go{\Here-e-1-169-2}{(2)} erhalten, wenn wir die Summation nach $s$ zuerst
ausführen:
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = \sum\limits^{t} \varepsilon^{-\lambda\,\ind t} \sum\limits^{s} r^{s(t+1)}.\]

Hierin ist
\[\begin{aligned}
\sum\limits^{s} r^{s(t+1)} &= -1, \quad \text{wenn } t = 1, 2 \ldots n-2\\
&= n-1, \quad \text{wenn } t = n-1,
\end{aligned}\]
also, da nach \Go{\Here-s-1-136}{\S.\,136} $\ind(n-1) = \frac{1}{2}(n-1)$ und
\[\varepsilon^{\frac{n-1}{2}} = -1\]
ist,
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = -\sum\limits_{1,\,n-1}^{t} \varepsilon^{-\lambda\,\ind t} + (-1)^\lambda n.\]

In der nach $t$ genommenen Summe durchläuft $\ind t$ ein volles
Restsystem nach dem Modul $n-1$, und also ist, wenn $\lambda$ durch
$n-1$ \emph{nicht theilbar} angenommen wird,
\[\sum\limits_{1,\,n-1}^{t} \varepsilon^{-\lambda\,\ind t} = 0,\]
und daher
\Weq{e-1-169-3}{3}{(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = (-1)^\lambda n,}
während, wenn $\lambda$ durch $n-1$ theilbar ist, $(\varepsilon^\lambda, r) = (1, r) = -1$ wird.

Wir behandeln also nun die Summe \Go{\Here-e-1-169-2}{(2)} weiter unter der
Voraussetzung, dass $\lambda + \mu$ nicht durch $(n-1)$ theilbar ist.
Dann ist $\sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s} = 0$, und es können in der Summe auf der
rechten Seite von \Go{\Here-e-1-169-2}{(2)} die dem Werthe $t = n-1$ entsprechenden
Glieder weggelassen werden. Man erhält so
\Weq{e-1-169-4}{4}{\begin{aligned}
(\varepsilon^\lambda, r)(\varepsilon^\mu, r) &= \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t} \sum\limits_{1,\,n-1}^{s} \varepsilon^{(\lambda+\mu)\,\ind s} r^{s(t+1)}\\
&= \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind(t+1)} \sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s(t+1)} r^{s(t+1)}.
\end{aligned}}

Nun durchläuft $s(t+1)$ bei feststehendem $t$ zugleich mit $s$
ein volles Restsystem nach dem Modul $n$, und es ist also
\[\Folio{1}{566}\sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s(t+1)} r^{s(t+1)} = \sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s} r^s = (\varepsilon^{\lambda+\mu}, r),\]
und die Formel \Go{\Here-e-1-169-4}{(4)} ergiebt
\Weq{e-1-169-5}{5}{\frac{(\varepsilon^\lambda, r)(\varepsilon^\mu, r)}{(\varepsilon^{\lambda+\mu}, r)} = \psi_{\lambda,\mu}(\varepsilon),}
wenn zur Abkürzung
\Weq{e-1-169-6}{6}{\sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind(t+1)} = \psi_{\lambda,\mu}(\varepsilon)}
gesetzt und $\lambda + \mu$ durch $n - 1 = m$ nicht theilbar angenommen
wird. Diese Functionen $\psi$ sind dann aus den $(n-1)^{\text{ten}}$ Einheitswurzeln
$\varepsilon$ mit ganzzahligen Coëfficienten zusammengesetzt und
sind also bekannt, wenn die $(n-1)^{\text{ten}}$ Einheitswurzeln als bekannt
vorausgesetzt werden. Es sind Zahlen des Körpers $R(\varepsilon)$.

Wir nehmen jetzt $\lambda$ durch $\mu$ theilbar an, ersetzen also $\lambda$
durch $\mu\lambda$ und setzen
\Weq{}{7}{\alpha = \varepsilon^\mu,}
so dass $\alpha$ auch eine nicht primitive $(n-1)^{\text{te}}$ Einheitswurzel,
z.\,B. eine $e^{\text{te}}$ Einheitswurzel sein kann (wenn, wie oben, $m = ef$
ist und $\mu$ durch $f$ theilbar, etwa $= f$ genommen wird), wobei
jedoch der Fall $\alpha = 1$, also $e = 1$ auszuschliessen ist.

Dann setzen wir
\Weq{e-1-169-8}{8}{\sum\limits_{1,\,n-2}^{t} \alpha^{\ind t - (\lambda+1)\,\ind(t+1)} = \psi_\lambda(\alpha);}
darin ist $\psi_\lambda(\alpha)$ eine Zahl des Körpers $R(\alpha)$, die mit Hülfe einer
Indextabelle leicht berechnet werden kann; $\lambda$ kann dabei nach
dem Modul $e$ genommen werden. Die Formel \Go{\Here-e-1-169-5}{(5)} giebt für diese
Annahme
\Weq{e-1-169-9}{9}{(\alpha^\lambda, r)(\alpha, r) = (\alpha^{\lambda+1}, r)\psi_\lambda(\alpha),}
und diese Formel gilt, so lange $\mu(\lambda+1)$ nicht durch $n - 1$
theilbar ist, also, wenn $\mu$ zu $m$ theilerfremd, und daher $\alpha$ eine
primitive $m^{\text{te}}$ Einheitswurzel ist, für $\lambda = 1, 2 \ldots n-3$, und
wenn $f$ der grösste gemeinschaftliche Theiler von $\mu$ und $m$ und
$m = ef$ ist, für $\lambda = 1, 2 \ldots e-2$.

Die Formel \Go{\Here-e-1-169-3}{(3)} giebt jetzt, wenn $\alpha^\lambda$ nicht $= 1$ ist,
\Weq{e-1-169-10}{10}{(\alpha^\lambda, r)(\alpha^{-\lambda}, r) = (-1)^{\mu\lambda} n.}

Die Formeln \Go{\Here-e-1-169-9}{(9)}, \Go{\Here-e-1-169-10}{(10)} genügen, um nicht nur die $r$ selbst,
sondern auch die sämmtlichen Perioden $\eta$ durch Radicale zu
bestimmen, deren Grade die in $m$ aufgehenden Primzahlen sind,
und unter denen die Functionen $\psi_\lambda$ als die bekannten Grössen
vorkommen.

\NFolio{1}{567}Da die $f$-gliedrigen Perioden (für $f = 1$) die Grössen $r$ mit
umfassen, so wollen wir gleich zur Bestimmung dieser Perioden
übergehen.

Wir wollen also unter $\alpha$ eine primitive $e^{\text{te}}$ Einheitswurzel
verstehen und $\mu = f$ setzen.

Dann ist
\[(\alpha^\lambda, r) = r + \alpha^\lambda r_1 + \alpha^{2\lambda} r_2 + \cdots + \alpha^{(n-2)\lambda} r_{n-2},\]
oder nach \Go{\Here-e-1-167-12}{\S.\,167, (12)}
\Weq{}{11}{(\alpha^\lambda, r) = (\alpha^\lambda, \eta) = \eta + \alpha^\lambda \eta_1 + \alpha^{2\lambda} \eta_2 + \cdots + \alpha^{(e-1)\lambda} \eta_{e-1},}
und die Formeln \Go{\Here-e-1-169-9}{(9)} und \Go{\Here-e-1-169-10}{(10)} ergeben
\Weq{e-1-169-12}{12}{(\alpha^\lambda, \eta)(\alpha, \eta) = (\alpha^{\lambda+1}, \eta)\psi_\lambda(\alpha) \qquad \lambda = 1, 2 \ldots (e-2),}
\Weq{e-1-169-13}{13}{\Tight (\alpha^\lambda, \eta)(\alpha^{-\lambda}, \eta) = (-1)^{f\lambda} n.}

Die Gleichung \Go{\Here-e-1-169-13}{(13)} zeigt, dass keine der Zahlen $(\alpha^\lambda, \eta)$ verschwindet,
und nach \Go{\Here-e-1-169-12}{(12)} sind auch die $\psi_\lambda(\alpha)$ von Null verschieden,
und wenn wir die Gleichung \Go{\Here-e-1-169-12}{(12)} für $\lambda = 1, 2 \ldots \lambda - 1$
bilden, so folgt
\[\begin{aligned}
(\alpha, \eta)(\alpha, \eta) &= (\alpha^2, \eta)\psi_1(\alpha)\\
(\alpha^2, \eta)(\alpha, \eta) &= (\alpha^3, \eta)\psi_2(\alpha)\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
(\alpha^{\lambda-1}, \eta)(\alpha, \eta) &= (\alpha^\lambda, \eta)\psi_{\lambda-1}(\alpha).
\end{aligned}\]

Daraus erhalten wir durch Multiplication und Wegheben
des Factors $(\alpha^2, \eta) \ldots\Br  (\alpha^{\lambda-1}, \eta)$
\Weq{e-1-169-14}{14}{(\alpha, \eta)^\lambda = (\alpha^\lambda, \eta)\psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{\lambda-1}(\alpha).}

Dadurch ist $(\alpha^\lambda, \eta)$ rational durch $(\alpha, \eta)$ ausgedrückt. Setzen
wir aber in \Go{\Here-e-1-169-14}{(14)} $\lambda = e - 1$, so ergiebt sich
\[(\alpha, \eta)^{e-1} = (\alpha^{-1}, \eta)\psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{e-2}(\alpha),\]
und durch Multiplication mit $(\alpha, \eta)$, wenn \Go{\Here-e-1-169-13}{(13)} in der Form
\[(\alpha, \eta)(\alpha^{-1}, \eta) = (-1)^f n\]
benutzt wird,
\Weq{e-1-169-15}{15}{(\alpha, \eta)^e = (-1)^f n\, \psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{e-2}(\alpha),}
wodurch die Bildung von $(\alpha, \eta)$ auf eine $e^{\text{te}}$ Wurzel zurückgeführt ist. Setzen wir $e = m$, so erhalten wir $(\varepsilon, r)$.

Wir wollen dies Verfahren auf den interessanten Fall $n = 17$
anwenden, der zu dem geometrisch merkwürdigen, von Gauss
zuerst gefundenen Resultat führt, dass die Theilung der Kreisperipherie
in 17 Theile von einer Reihe quadratischer Gleichungen
abhängt, und dass daher das reguläre Siebzehneck mit
Cirkel und Lineal construirt werden kann.

\NFolio{1}{568}Für die Primzahl 17 ist 3 eine primitive Wurzel, und man
findet die Indextabelle
\[\begin{array}{c|cccccccccccccccc}
I & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\hline
N & 1 & 3 & 9 & 10 & 13 & 5 & 15 & 11 & 16 & 14 & 8 & 7 & 4 & 12 & 2 & 6
\end{array}
.\]

Die zweigliedrigen Perioden sind, wenn wir $r = e^{\frac{2\pi i}{17}}$ setzen,
\Weq{e-1-169-16}{16}{\begin{aligned}
\eta &= 2\cos\frac{2\pi}{17}, & \eta_1 &= 2\cos\frac{6\pi}{17} \\
\eta_2 &= 2\cos\frac{18\pi}{17} = -2\cos\frac{\pi}{17}, & \eta_3 &= 2\cos\frac{20\pi}{17} = -2\cos\frac{3\pi}{17}, \\
\eta_4 &= 2\cos\frac{26\pi}{17} = 2\cos\frac{8\pi}{17}, & \eta_5 &= 2\cos\frac{10\pi}{17} = -2\cos\frac{7\pi}{17}, \\
\eta_6 &= 2\cos\frac{30\pi}{17} = 2\cos\frac{4\pi}{17}, & \eta_7 &= 2\cos\frac{22\pi}{17} = -2\cos\frac{5\pi}{17}.
\end{aligned}}

Zur Berechnung der Functionen $\psi$ wendet man am einfachsten
folgende Tabelle an:
\[\begin{array}{r|ccccccccccccccc}
t & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\hline
\ind t & 0 & 14 & 1 & 12 & 5 & 15 & 11 & 10 & 2 & 3 & 7 & 13 & 4 & 9 & 6 \\
\hline
\ind(t+1) & 14 & 1 & 12 & 5 & 15 & 11 & 10 & 2 & 3 & 7 & 13 & 4 & 9 & 6 & 8
\end{array}
,\]
woraus man, wenn $\alpha$ eine $8^{\text{te}}$ Einheitswurzel bedeutet, nach der
Formel \Go{\Here-e-1-169-8}{(8)} findet:
\Weq{}{17}{\begin{aligned}
\psi_1(\alpha) &= \psi_6(\alpha) = 2\alpha + 2\alpha^2 + 3\alpha^4 + 4\alpha^5 + 2\alpha^6 + 2\alpha^7 \\
\psi_2(\alpha) &= \psi_5(\alpha) = 2 + 3\alpha + \alpha^3 + \alpha^4 + 3\alpha^5 + 4\alpha^6 + \alpha^7 \\
\psi_3(\alpha) &= \psi_4(\alpha) = 3 + 3\alpha + 2\alpha^2 + 3\alpha^3 + \alpha^5 + 2\alpha^6 + \alpha^7.
\end{aligned}}

Nimmt man
\[\alpha = \frac{1+i}{\sqrt{2}}, \qquad \alpha^2 = i, \qquad \alpha^4 = -1,\]
so ergiebt sich
\Weq{}{18}{\begin{aligned}
\psi_1(\alpha) &= \psi_6(\alpha) = -3 - i\sqrt{8} \\
\psi_2(\alpha) &= \psi_5(\alpha) = 1 - 4i \\
\psi_3(\alpha) &= \psi_4(\alpha) = 3 + i\sqrt{8} \\
\psi_1(i) &= -1 + 4i,
\end{aligned}}
also nach \Go{\Here-e-1-169-15}{(15)}
\Weq{}{19}{(\alpha, \eta)^8 = 17\,(3 + i\sqrt{8})^4\,(1 - 4i)^2.}

Aus \Go{\Here-e-1-169-13}{(13)} und \Go{\Here-e-1-169-14}{(14)} aber erhält man
\Weq{e-1-169-20}{20}{\Folio{1}{569}\begin{aligned}
(-1,\eta)^2 &= 17 \\
(i,\eta)^2 &= (-1,\eta)(-1+4i) \\
(\alpha,\eta)^2 &= -(i,\eta)(3+i\sqrt{8});
\end{aligned}}
ausserdem hat man $(1,\eta) = -1$,
\Weq{}{21}{\begin{aligned}
(i,\eta)(-i,\eta) &= 17 \\
(\alpha,\eta)(\alpha^{-1},\eta) &= 17 \\
(\alpha^3,\eta)(\alpha^{-3},\eta) &= 17
\end{aligned}}
und nach \Go{\Here-e-1-169-9}{(9)}
\Weq{}{22}{(\alpha,\eta)(\alpha^3,\eta) = (-1,\eta)(3+i\sqrt{8}),}
wodurch $(1,\eta)$, $(-1,\eta)$, $(\pm i,\eta)$, $(\alpha,\eta)$, $(\alpha^{-1},\eta)$, $(\alpha^{-3},\eta)$\Sic{1x133} durch
Quadratwurzeln bestimmt sind.

Bei der Bestimmung, die wir über $r$ und $\alpha$ getroffen haben,
ergiebt sich leicht aus der Betrachtung der Werthe der Cosinus
\Go{\Here-e-1-169-16}{(16)}, dass $(-1,\eta)$ positiv, also gleich der positiven Quadratwurzel
$\sqrt{17}$ ist, und dass ferner $(i,\eta)$ und $(\alpha,\eta)$ positive reelle
Theile haben, wodurch auch diese Grössen völlig bestimmt sind.
Es ist also
\[\begin{aligned}
(-1,\eta) &= \sqrt{17} \\
(i,\eta) &= \sqrt[4]{17}\left\{\sqrt{\frac{\sqrt{17}-1}{2}} + i\sqrt{\frac{\sqrt{17}+1}{2}}\right\},
\end{aligned}\]
wenn alle Wurzeln positiv genommen werden, und nach der
letzten Gleichung \Go{\Here-e-1-169-20}{(20)} lässt sich durch eine, wenn auch etwas
lange Formel $(\alpha,\eta)$ durch Quadratwurzeln aus reellen Grössen
darstellen. Auf die geometrischen Constructionen, die sich hier
anknüpfen, gehen wir nicht ein\footnote{Vgl. hierüber v. Staudt, Construction des regulären Siebzehnecks. Crelle's Journ. Bd.~24, 1842.}.

Die benutzte Vorzeichenbestimmung erhält man einfach,
wenn man nach \Go{\Here-e-1-169-16}{(16)} setzt
\[\frac{1}{2}(-1,\eta) = \cos\frac{2\pi}{17} - \cos\frac{\pi}{17} + \cos\frac{8\pi}{17} + \cos\frac{4\pi}{17}
- \cos\frac{6\pi}{17} + \cos\frac{3\pi}{17} + \cos\frac{7\pi}{17} + \cos\frac{5\pi}{17}.\]

Nach einer bekannten trigonometrischen Formel ist aber
\[\begin{aligned}
\cos\frac{2\pi}{17} - \cos\frac{\pi}{17} &= -2\sin\frac{\pi}{34}\sin\frac{3\pi}{34} \\
-\cos\frac{6\pi}{17} + \cos\frac{5\pi}{17} &= 2\sin\frac{\pi}{34}\sin\frac{11\pi}{34},
\end{aligned}\]
\NFolio{1}{570}und da $\sin\frac{11\pi}{34}$ grösser ist als $\sin\frac{3\pi}{34}$, so ist die Summe dieser
beiden Ausdrücke und damit die ganze Summe $(-1,\eta)$ positiv

Es ergiebt sich ferner für den reellen Theil von $(i,\eta)$
\[\eta - \eta_2 + \eta_4 - \eta_6 = 2\cos\frac{2\pi}{17} + 2\cos\frac{\pi}{17} + 2\cos\frac{8\pi}{17} - 2\cos\frac{4\pi}{17},\]
was unmittelbar als positiv erkannt wird; endlich für den reellen
Theil von $(\alpha,\eta)$
\[\eta - \eta_4 + \frac{1}{\sqrt{2}}(\eta_1 - \eta_3 - \eta_5 + \eta_7)
= 2\cos\frac{2\pi}{17} - 2\cos\frac{8\pi}{17} + \sqrt{2}\left(\cos\frac{6\pi}{17} + \cos\frac{3\pi}{17} + \cos\frac{7\pi}{17} - \cos\frac{5\pi}{17}\right),\]
was sich gleichfalls als positiv erweist.

\WSec{1}{170}{Eigenschaften der Zahlen $\psi$.}{Eigenschaften der Zahlen ψ.}
Die im vorigen Paragraphen abgeleiteten Formeln für die
Resolventen gestatten eine Fülle von Anwendungen, auch ohne
eine genaue Bestimmung der Primzahl $n$, für specielle Annahmen
über die Zahl $e$; sie geben also zahlentheoretische Sätze für
ganze Kategorien von Primzahlen.

Für die Algebra liefern sie uns die Lösungen cyklischer
Gleichungen von vorgeschriebenem Grade in beliebiger Menge.

Der Ableitung der für die Algebra wichtigsten dieser Anwendungen
schicken wir einige allgemeine Betrachtungen über
die Functionen $\psi$ voraus, die wir im vorigen Paragraphen definirt
haben.

Zur Berechnung der Zahlen $\psi_{\lambda,\mu}(\varepsilon)$ [\Go{\Here-e-1-169-5}{\S.\,169, (5)}] bedient man
sich, wie wir im Falle $n = 17$ gesehen haben, einer Indextabelle.
Es bestehen aber zwischen diesen Functionen Relationen, durch
die sie sich auf eine geringere Zahl zurückführen lassen, worüber
Jacobi merkwürdige Untersuchungen angestellt hat\footnote{Vergl. Kronecker, Zur Theorie der Abel'schen Gleichungen. Journ. f. Mathem. Bd.~93.}.

Die Function $\psi_{\lambda,\mu}(\varepsilon)$ ändert sich nach ihrer Definition
nicht, wenn $\lambda,\mu$ vertauscht werden, obwohl ihr Ausdruck
\NFolio{1}{571}[\Go{\Here-e-1-169-6}{\S.\,169, (6)}] dadurch eine andere Gestalt erhält. Wir bekommen
also dieselbe Function $\psi_\lambda(\alpha)$, wenn wir $\lambda,\mu$ durch $\lambda f, f$ oder
durch $f, \lambda f$ ersetzen, also [\Go{\Here-e-1-169-8}{\S.\,169, (8)}]
\[\psi_\lambda(\alpha) = \sum\limits^{t} \alpha^{\ind t - (\lambda+1)\ind(t+1)}
= \sum\limits^{t} \alpha^{\lambda \ind t - (\lambda+1)\ind(t+1)}.\]
Hängen also zwei Zahlen $\lambda,\lambda'$ durch die Congruenz
\Weq{}{1}{\lambda\lambda' \equiv 1 \pmod{e}}
mit einander zusammen, so ergiebt sich
\[\psi_\lambda(\alpha^{\lambda'}) = \sum\limits^{t} \alpha^{\lambda\lambda' \ind t - (\lambda\lambda'+\lambda')\ind(t+1)}
= \sum\limits^{t} \alpha^{\ind t - (\lambda'+1)\ind(t+1)},\]
also die Formel
\Weq{e-1-170-2}{2}{\psi_\lambda(\alpha^{\lambda'}) = \psi_{\lambda'}(\alpha).}

Wenn wir sodann in \Go{\Here-e-1-169-5}{\S.\,169, (5)} für $\lambda$ setzen $-\lambda-\mu$ und
also $-\lambda$ für $\lambda+\mu$ (wobei dann vorausgesetzt sein muss, dass
$\lambda$ durch $m$ nicht theilbar ist), so folgt
\[\frac{(\varepsilon^{-\lambda-\mu}, r)(\varepsilon^\mu, r)}{(\varepsilon^{-\lambda}, r)} = \psi_{-\lambda-\mu,\mu}(\varepsilon).\]

Die linke Seite multipliciren wir mit
\[\frac{(\varepsilon^{\lambda+\mu}, r)(\varepsilon^\lambda, r)}{(\varepsilon^{\lambda+\mu}, r)(\varepsilon^\lambda, r)} = 1,\]
und wenden im Zähler und Nenner die Formel
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = (-1)^\lambda n\]
[\Go{\Here-e-1-169-3}{\S.\,169, (3)}] an, dann folgt
\[(-1)^\mu \frac{(\varepsilon^\lambda, r)(\varepsilon^\mu, r)}{(\varepsilon^{\lambda+\mu}, r)} = \psi_{-\lambda-\mu,\mu}(\varepsilon),\]
oder
\[\psi_{-\lambda-\mu,\mu}(\varepsilon) = (-1)^\mu \psi_{\lambda,\mu}(\varepsilon),\]
und wenn wir $\lambda,\mu$ durch $\lambda f, f$ ersetzen und $\lambda''$ aus der
Congruenz
\Weq{}{3}{\lambda + \lambda'' + 1 \equiv 0 \pmod{e}}
bestimmen,
\Weq{e-1-170-4}{4}{\psi_\lambda(\alpha) = (-1)^f \psi_{\lambda''}(\alpha).}

Diese Formel kann dann wieder mit der Formel \Go{\Here-e-1-170-2}{(2)} verbunden
werden, und so die Anzahl der für ein bestimmtes $e$ zu berechnenden
Functionen $\psi_\lambda$, deren Anzahl $e-2$ beträgt, etwa auf den
sechsten Theil zurückgeführt werden.

Eine dritte Formel ergiebt sich, wenn man in \Go{\Here-e-1-169-5}{\S.\,169, (5)} für
$\varepsilon$ setzt $\varepsilon^{-1}$ und dann multiplicirt, also
\[\Folio{1}{572}\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1})
= \frac{(\varepsilon^\lambda,\,r)(\varepsilon^{-\lambda},\,r)(\varepsilon^\mu,\,r)(\varepsilon^{-\mu},\,r)}
       {(\varepsilon^{\lambda+\mu},\,r)(\varepsilon^{-\lambda-\mu},\,r)}\]
bildet. Und mit Hülfe von \Go{\Here-e-1-169-3}{\S.\,169, (3)} findet man so die Formel
\Weq{}{5}{\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1}) = n,}
die nun wieder durch die Substitution $\lambda f, f$ für $\lambda, \mu$ specialisirt wird:
\Weq{e-1-170-6}{6}{\psi_\lambda(\alpha)\,\psi_\lambda(\alpha^{-1}) = n.}

Schliesslich wollen wir noch eine Eigenschaft der Functionen $\psi$ erwähnen, die sich auch unmittelbar aus ihrer Definition \Go{\Here-e-1-169-5}{\S.\,169, (5)} ablesen lässt. Danach ist nämlich, wenn $\lambda, \mu, \nu$ drei solche Zahlen sind, dass $\lambda + \mu$, $\lambda + \mu + \nu$ nicht durch $m$ theilbar ist
\Weq{}{7}{\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon) = \frac{(\varepsilon^\lambda,\,r)(\varepsilon^\mu,\,r)(\varepsilon^\nu,\,r)}{(\varepsilon^{\lambda+\mu+\nu},\,r)},}
d.\,h. das Product $\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon)$ bleibt ungeändert, wenn die drei Zahlen $\lambda, \mu, \nu$ beliebig vertauscht werden (falls auch $\lambda + \nu$ und $\mu + \nu$ durch $m$ nicht theilbar sind). Danach ergiebt sich z.\,B.
\[\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon) = \psi_{\mu,\nu}(\varepsilon)\,\psi_{\mu+\nu,\lambda}(\varepsilon),\]
und wenn man darin $\lambda, \mu, \nu$ durch $2\lambda f, f, f$ ersetzt, und beachtet, dass $\psi_{2f,2\lambda f}(\varepsilon) = \psi_\lambda(\alpha^2)$ ist,
\Weq{e-1-170-8}{8}{\psi_{2\lambda}(\alpha)\,\psi_{2\lambda+1}(\alpha) = \psi_1(\alpha)\,\psi_\lambda(\alpha^2),}
vorausgesetzt, dass $2, 2\lambda + 1, 2\lambda + 2$ nicht durch $e$ theilbar sind.

Jacobi hat den Versuch gemacht, mit Hülfe dieser Formeln für ein gegebenes, als Primzahl vorausgesetztes $e$ die sämmtlichen $e - 2$ Functionen $\psi_\lambda(\alpha)$ durch die conjugirten Werthe einer einzigen, d.\,h. durch $\psi_1(\alpha),\Br  \psi_1(\alpha^2),\Br  \psi_1(\alpha^3) \ldots$ auszudrücken, und hat die Rechnung bis $e = 23$ durchgeführt.

Seine Vermuthung aber, dass eine solche Darstellung allgemein möglich sei, ist nach den Untersuchungen von Kronecker wahrscheinlich nicht richtig.

Wir wollen als Beispiel den Fall $e = 7$ durchführen. Für diesen Fall ist
\[\begin{aligned}
\lambda &= 1, 2, 3, 4, 5\\
\lambda' &= 1, 4, 5, 2, 3\\
\lambda'' &= 5, 4, 3, 2, 1,
\end{aligned}\]
also ergeben die Formeln \Go{\Here-e-1-170-2}{(2)} und \Go{\Here-e-1-170-4}{(4)}
\[\begin{aligned}
&\psi_4(\alpha) = \psi_2(\alpha^4), \quad \psi_5(\alpha) = \psi_3(\alpha^5)\\
&\psi_1(\alpha) = \psi_5(\alpha), \quad \psi_2(\alpha) = \psi_4(\alpha),
\end{aligned}\]
und daraus noch
\[\Folio{1}{573}\begin{aligned}
\psi_1(\alpha) &= \psi_3(\alpha^5)\\
\psi_3(\alpha) &= \psi_1(\alpha^3),
\end{aligned}\]
und wenn man in \Go{\Here-e-1-170-8}{(8)} $\lambda = 1$ setzt
\[\psi_2(\alpha)\,\psi_3(\alpha) = \psi_1(\alpha)\,\psi_1(\alpha^2);\]
endlich nach \Go{\Here-e-1-170-6}{(6)}
\[n = \psi_3(\alpha)\,\psi_3(\alpha^6) = \psi_3(\alpha)\,\psi_1(\alpha^4).\]

Berechnet man hiernach die Formel \Go{\Here-e-1-169-15}{\S.\,169, (15)}
\[(\alpha, \eta)^7 = n\,\psi_1(\alpha)\,\psi_2(\alpha)\,\psi_3(\alpha)\,\psi_4(\alpha)\,\psi_5(\alpha),\]
so ergiebt sich
\Weq{}{9}{(\alpha, \eta)^7 = \psi_1(\alpha)^4\,\psi_1(\alpha^2)^2\,\psi_1(\alpha^4).}

Durch diese Formel lässt sich unmittelbar die Relation aus \Go{\Here-e-1-169-14}{\S.\,169, (14)}
\[(\alpha, \eta)^{14} = (\alpha^2, \eta)^7\,\psi_1(\alpha)^7\]
verificiren.

Wir wollen diese Betrachtungen über die Functionen $\psi$ mit dem Beweise eines Satzes beschliessen, der uns später nützlich sein wird.

Bestimmen wir eine positive ganze Zahl $\nu < m$ aus der Congruenz
\Weq{}{10}{\lambda + \mu + \nu \equiv 0 \pmod{m},}
so können wir die Function $\psi_{\lambda,\mu}(\varepsilon)$, wie sie durch \Go{\Here-e-1-169-6}{\S.\,169, (6)} definirt ist, so darstellen
\Weq{}{11}{\psi_{\lambda,\mu}(\varepsilon) = \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t + \nu\,\ind(t+1)}.}

Hierin wollen wir nun die $m^{\text{te}}$ Einheitswurzel $\varepsilon$ durch die primitive Congruenzwurzel $g$ der Primzahl $n$, die dem Indexsystem zu Grunde liegt, ersetzen, d.\,h. wir wollen die ganze Zahl
\Weq{}{12}{\psi_{\lambda,\mu}(g) = \sum\limits_{1,\,n-2}^{t} g^{\mu\,\ind t + \nu\,\ind(t+1)} \equiv \sum\limits_{1,\,n-2}^{t} t^\mu(t+1)^\nu \pmod{n}}
bilden. Betrachten wir diese Zahl nach dem Modul $n$, so können wir die Summation bis $t = n - 1$ ausdehnen, da für diesen Werth $(t + 1)$ congruent mit Null ist. Wir erhalten also
\Weq{}{13}{\psi_{\lambda,\mu}(g) \equiv \sum\limits_{1,\,n-1}^{t} t^\mu(t+1)^\nu \pmod{n}.}

Auf die Potenz $(t + 1)^\nu$ können wir den binomischen Lehrsatz anwenden und erhalten, wenn, wie früher, $B_h^{(\nu)}$ die Binomialcoëfficienten bedeuten,
\Weq{e-1-170-14}{14}{\psi_{\lambda,\mu}(g) \equiv \sum\limits_{0,\,\nu}^{h} B_h^{(\nu)} \sum\limits_{1,\,n-1}^{t} t^{\mu+h} \pmod{n}.}

\NFolio{1}{574}Setzen wir $t \equiv g^s \pmod{n}$, so durchläuft $s$ ein Restsystem nach dem Modul $m$, und wir erhalten
\[\sum\limits_{1,\,n-1}^{t} t^{\mu+h} \equiv \sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \pmod{n}.\]

Es ist aber nach der Summenformel für die geometrische Reihe
\[(g^{\mu+h} - 1) \sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} = g^{m(\mu+h)} - 1 \equiv 0 \pmod{n},\]
und folglich ist
\Weq{e-1-170-15}{15}{\sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \equiv 0 \pmod{n},}
ausser wenn $\mu + h \equiv 0 \pmod{m}$ ist, und in diesem Falle ist
\Weq{e-1-170-16}{16}{\sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \equiv m \equiv -1 \pmod{n}.}

Nehmen wir $\lambda, \mu$ zwischen $0$ und $m$ an, so ist
\begin{quote}
1) wenn $\lambda + \mu < m$ ist, \quad $\nu = m - \lambda - \mu$,\\
2) \dito{} $\lambda + \mu > m$ ist, \quad $\nu = 2m - \lambda - \mu$.
\end{quote}
Der Exponent $\mu + h$ in der Summe \Go{\Here-e-1-170-14}{(14)} durchläuft also im Falle 1) die Werthe $\mu + h = \mu,\Br  \mu + 1,\Br  \ldots\Br  m - \lambda$, im Falle 2) $\mu, \mu + 1, \ldots 2m - \lambda$.

Im Falle 1) kommt also der in \Go{\Here-e-1-170-16}{(16)} vorausgesetzte Fall $\mu + h \equiv 0 \pmod{m}$ gar nicht vor, im Falle 2) kommt er einmal vor, für $h = m - \mu$.

Demnach haben wir aus \Go{\Here-e-1-170-14}{(14)} mit Rücksicht auf \Go{\Here-e-1-170-15}{(15)} und \Go{\Here-e-1-170-16}{(16)}, wenn für den Binomialcoëfficienten $B_h^{(\nu)}$ der Werth $\dfrac{\Pi(\nu)}{\Pi(h)\,\Pi(\nu-h)}$ gesetzt wird,
\Weq{e-1-170-17}{17}{\begin{aligned}
&\text{1)}\quad \psi_{\lambda,\mu}(g) \equiv 0, \quad \lambda + \mu < m\\
&\text{2)}\quad \psi_{\lambda,\mu}(g) \equiv -\frac{\Pi(2m-\lambda-\mu)}{\Pi(m-\lambda)\,\Pi(m-\mu)}, \quad m < \lambda + \mu < 2m.
\end{aligned}
\pmod{n}}

\WSec{1}{171}{Die Gauss'schen Summen.}{Die Gauss’schen Summen.}
Im \Go{\Here-s-1-169}{\S.\,169} ist gezeigt, dass, wenn $n - 1 = ef$ ist, die Perioden $\eta, \eta_1, \ldots \eta_{e-1}$ einer ganzzahligen Gleichung $e^{\text{ten}}$ Grades
\NFolio{1}{575}genügen. Diese Gleichung hat nur reelle Wurzeln, wenn $f$ gerade ist, weil dann $\tfrac{1}{2}(n - 1)$ ein Vielfaches von $e$ ist, und folglich $r$ und $r^{-1}$ in derselben Periode vorkommen. Ist aber $f$ ungerade, so sind alle Wurzeln imaginär.

Es ist nun vom höchsten Interesse diese Gleichung $e^{\text{ten}}$ Grades für einzelne besondere Werthe von $e$ ohne eine specielle Annahme über die Primzahl $n$, ausser der, dass $n - 1$ durch $e$ theilbar sein soll, zu untersuchen.

Wir betrachten die ersten speciellen Fälle und nehmen zunächst $e = 2$ an, was bei jeder ungeraden Primzahl $n$ zulässig ist; $\eta, \eta_1$ sind hier also die zwei Perioden von $\tfrac{1}{2}(n - 1)$ Gliedern, die wir jetzt mit $A, B$ bezeichnen wollen, so dass
\[\begin{aligned}
A &= r + r_2 + r_4 + \cdots + r_{n-3}\\
B &= r_1 + r_3 + r_5 + \cdots + r_{n-2}.
\end{aligned}\]

Die $r, r_2, r_4 \ldots$ haben die Exponenten $g^0, g^2 \ldots g^{n-3}$, d.\,h. die Exponenten von $g$ sind gerade Zahlen. Die Exponenten von $r$ sind also die \emph{quadratischen Reste} von $n$ (\Go{\Here-s-1-138}{\S.\,138}). Ebenso sind die Exponenten von $r$ in der Summe $B$ die Nichtreste. Bezeichnen wir also die Reste mit $a$, die Nichtreste mit $b$, so ist
\Weq{}{1}{A = \sum r^a, \quad B = \sum r^b,}
und es ist $(-1, r) = A - B$. Diese Ausdrücke $A, B$, werden die \Example{52}\emph{Gauss'schen Summen} genannt.

Machen wir in der Formel \Go{\Here-e-1-169-10}{\S.\,169, (10)} die Annahme
\[e = 2, \quad \mu = f = \frac{n-1}{2}, \quad \lambda = 1, \quad \alpha = -1,\]
so ergiebt sich
\Weq{}{2}{A - B = \pm \sqrt{(-1)^{\frac{n-1}{2}}\, n},}
während andererseits
\[A + B = -1,\]
also
\Weq{}{3}{2A = -1 \pm \sqrt{(-1)^{\frac{n-1}{2}}\, n}, \quad 2B = -1 \mp \sqrt{(-1)^{\frac{n-1}{2}}\, n}.}

Das Vorzeichen, das man der Wurzel zu geben hat, hängt von der Wahl von $r$ ab. Ist aber über $r$ verfügt, so ist das Vorzeichen völlig bestimmt. Seine Ermittelung bietet eigenthümliche Schwierigkeiten, die zu einer eigenen Abhandlung von Gauss Anlass gegeben haben\footnote{Summatio quarundam serierum singularium. Gauss Werke, Bd.~II. Auf andere Weise, mit Anwendung der höheren Analysis, ist das Zeichen von Dirichlet, Cauchy, Kronecker bestimmt worden. Der Weg, den
Gauss einschlägt, dem wir im Texte folgen, benutzt nur algebraische
Hülfsmittel. Kronecker hat in Liouville's Journal Ser.\,2, Bd.~1 einen
Weg für die Vorzeichenbestimmung angegeben, der mit Benutzung einer
Bemerkung von Dedekind (Schlömilch's Ztschr. Bd.~15, Literaturzeitung
S.~21) gleichfalls zu einem rein algebraischen wird.}.

\NFolio{1}{576}Es seien $\mu$ und $\nu$ zwei positive ganze Zahlen und $x$ eine
Variable. Wir definiren eine rationale Function von $x$ durch
die Gleichung
\Weq{e-1-171-4}{4}{(\mu, \nu) = \frac{(1 - x^{\mu})(1 - x^{\mu - 1}) \ldots (1 - x^{\mu - \nu + 1})}{(1 - x)(1 - x^2) \ldots (1 - x^{\nu})}.}

Wenn $\nu = \mu + 1$ wird, so verschwindet diese Function
identisch, wegen des Factors $1 - x^{\mu - \nu + 1}$ und ebenso, wenn $\nu$
noch grösser wird.

Wir stellen für diese Functionen einige Recursionsformeln
auf, die sich unmittelbar aus dem Anblick der Formel \Go{\Here-e-1-171-4}{(4)} ergeben:
\Weq{e-1-171-5}{5}{(1 - x^{\mu - \nu + 1})(\mu + 1, \nu) = (1 - x^{\mu + 1})(\mu, \nu)}
\Weq{e-1-171-6}{6}{\Tight (1 - x^{\nu + 1})\ (\mu, \nu + 1) = (1 - x^{\mu - \nu})(\mu, \nu),}
und durch die Verbindung von \Go{\Here-e-1-171-5}{(5)} und \Go{\Here-e-1-171-6}{(6)}, nachdem in \Go{\Here-e-1-171-6}{(6)} $\mu$
durch $\mu + 1$ ersetzt ist,
\Weq{e-1-171-7}{7}{(1 - x^{\nu + 1})(\mu + 1, \nu + 1) = (1 - x^{\mu + 1})(\mu, \nu).}
Wenn man \Go{\Here-e-1-171-6}{(6)} von \Go{\Here-e-1-171-7}{(7)} subtrahirt und durch das nicht verschwindende $1 - x^{\nu + 1}$ dividirt, so folgt noch
\Weq{e-1-171-8}{8}{(\mu + 1, \nu + 1) = (\mu, \nu + 1) + x^{\mu - \nu}(\mu, \nu).}

Setzen wir definitionsweise $(\mu, 0) = 1$, und $(\mu, \nu) = 0$ für
negative $\nu$, so gelten diese Formeln alle allgemein für jedes
ganzzahlige $\nu$.

Aus der letzten Formel schliessen wir durch vollständige
Induction, dass $(\mu, \nu)$ eine \emph{ganze Function} von $x$ ist. Denn
ist diese Eigenschaft für irgend ein $\mu$ bewiesen, so folgt sie für
das nächst grössere $\mu$ aus der Formel \Go{\Here-e-1-171-8}{(8)}. Es ist aber z.\,B.
$(1, \nu)$ gleich 1 oder gleich 0, also der Satz allgemein richtig.

Setzen wir in \Go{\Here-e-1-171-8}{(8)} $\mu + 1$ an Stelle von $\mu$, so können wir
die Formel \Go{\Here-e-1-171-5}{(5)} mit ihrer Hülfe so umformen,
\Weq{e-1-171-9}{9}{(1 - x^{\mu + 1})(\mu, \nu) = (\mu + 1, \nu) + (\mu + 1, \nu + 1) - (\mu + 2, \nu + 1).}

Wir betrachten nun eine ganze Function
\Weq{e-1-171-10}{10}{f(x, \mu) = 1 - (\mu, 1) + (\mu, 2) - (\mu, 3) + \cdots = \sum\limits^{\nu} (-1)^{\nu} (\mu, \nu),}
\NFolio{1}{577}worin die Summation über $\nu$ von 0 bis $\mu$ erstreckt, aber auch
beliebig weiter ausgedehnt werden kann, da $(\mu, \nu)$ verschwindet,
wenn $\nu$ negativ oder grösser als $\mu$ ist. Demnach ist auch
\[f(x, \mu) = -\sum\limits^{\nu} (-1)^{\nu} (\mu, \nu + 1),\]
und wenn wir also die Formel \Go{\Here-e-1-171-9}{(9)} mit $(-1)^{\nu}$ multipliciren und
in Bezug auf $\nu$ summiren, so ergiebt sich
\Weq{e-1-171-11}{11}{(1 - x^{\mu + 1}) f(x, \mu) = f(x, \mu + 2).}

Hieraus geht hervor, dass $f(x, \mu)$ für jedes ungerade $\mu$ verschwindet, da $f(x, 1) = 0$ ist. Andererseits ergiebt sich direct
aus \Go{\Here-e-1-171-10}{(10)}
\[f(x, 2) = 1 - x,\]
und also aus \Go{\Here-e-1-171-11}{(11)} für jedes geradzahlige $\mu$
\Weq{e-1-171-12}{12}{f(x, \mu) = (1 - x)(1 - x^3)(1 - x^5) \ldots (1 - x^{\mu - 1}).}

Denn ist diese Formel für $\mu$ richtig, so folgt aus \Go{\Here-e-1-171-11}{(11)} ihre
Richtigkeit für $\mu + 2$.

Diese identische Umformung wenden wir nun auf unser
Problem an, indem wir $\mu = m = n - 1$ und $x = r$ setzen. Dann wird
\[\frac{1 - x^m}{1 - x} = \frac{1 - r^{-1}}{1 - r} = -r^{-1}, \quad \frac{1 - x^{m - 1}}{1 - x^2} = \frac{1 - r^{-2}}{1 - r^2} = -r^{-2} \cdots,\]
also, so lange $0 \leqq \nu \leqq m$ ist,
\[(m, \nu) = (-1)^{\nu} r^{-(1 + 2 + \cdots + \nu)} = (-1)^{\nu} r^{-\frac{\nu(\nu + 1)}{2}},\]
oder, indem wir $r$ durch $r^{-2}$ ersetzen
\[(m, \nu) = (-1)^{\nu} r^{\nu^2 + \nu}.\]

Nun ist
\[\nu^2 + \nu \equiv \nu^2 - (n - 1) \nu \equiv \left( \nu - \frac{n - 1}{2} \right)^2 - \left( \frac{n - 1}{2} \right)^2 \pmod{n},\]
also
\[(m, \nu) = (-1)^{\nu} r^{-\frac{m^2}{4}} r^{\left( \nu - \frac{m}{2} \right)^2},\]
und es wird also nach der Definitionsgleichung \Go{\Here-e-1-171-10}{(10)}
\[f(r^{-2}, m) = r^{-\frac{m^2}{4}} \sum r^{\left( \nu - \frac{m}{2} \right)^2},\]
worin $\nu$ ein volles Restsystem nach dem Modul $n$ durchläuft.
Nun durchläuft gleichzeitig mit $\nu$ auch $\nu - {}^1/_2 m$ ein solches
Restsystem, so dass wir auch
\[f(r^{-2}, m) = r^{-\frac{m^2}{4}} \sum r^{\nu^2}\]
\NFolio{1}{578}setzen können. Da nun in der Reihe der Zahlen $\nu^2$ die Zahl 0
und ausserdem jeder quadratische Rest zweimal vorkommt [für
$\nu^2$ und $(-\nu)^2$], so ist
\[r^{\frac{m^2}{4}} f(r^{-2}, m) = 1 + 2A = A - B,\]
und aus der Formel \Go{\Here-e-1-171-12}{(12)} ergiebt sich
\[A - B = r^{\frac{m^2}{4}} (1 - r^{-2})(1 - r^{-6}) \ldots (1 - r^{-2n + 4}).\]

Nun ist
\[r^{\frac{m^2}{4}} = r\, r^3 r^5 \ldots r^{n - 2},\]
und wir bekommen also schliesslich die Formel
\Weq{}{13}{A - B = (r - r^{-1})(r^3 - r^{-3}) \ldots (r^{n - 2} - r^{-n + 2}).}

Bedeutet $\nu$ eine ungerade und $\mu$ eine gerade Zahl zwischen
0 und ${}^1/_2 n$, so besteht dies Product aus den Factoren
\[r^{\nu} - r^{-\nu}, \quad r^{n - \mu} - r^{-n + \mu} = -(r^{\mu} - r^{-\mu}).\]

Die Anzahl der Factoren der zweiten Kategorie ist so gross,
als die Anzahl der geraden Zahlen zwischen 0 und ${}^1/_2 n$, oder
gleich der Anzahl der ganzen positiven Zahlen, die kleiner als
${}^1/_4 n$ sind. Setzen wir also, indem wir unter $l$ eine ganze Zahl
verstehen, $n = 4l + 1$ oder $4l + 3$, so ist $l$ diese Anzahl, und
wir können setzen
\[A - B = (-1)^{l} \prod\limits^{\nu} (r^{\nu} - r^{-\nu}) \prod\limits^{\mu} (r^{\mu} - r^{-\mu}),\]
wofür auch, wenn $h$ die Reihe der Zahlen von 1 bis ${}^1/_2 (n - 1)$
durchläuft, gesetzt werden kann
\[A - B = (-1)^{l} \prod\limits_{1,\,\frac{n - 1}{2}}^{h} (r^{h} - r^{-h}).\]

Setzen wir nun
\[r = e^{\frac{2 \pi i k}{n}}, \quad r^{h} - r^{-h} = 2i \sin \frac{2 \pi k h}{n},\]
so wird
\[A - B = (-1)^{l} (2i)^{\frac{n - 1}{2}} \prod\limits^{h} \sin \frac{2 \pi h k}{n}.\]

Das Product, was hier noch vorkommt, haben wir schon
früher bestimmt [\Go{\Here-e-1-138-4}{\S.\,138, (4)}]:
\[2^{\frac{n - 1}{2}} \prod\limits^{h} \sin \frac{2 \pi k h}{n} = \left( \frac{k}{n} \right) \sqrt{n},\]
worin die $\sqrt{n}$ positiv zu nehmen ist.

\NFolio{1}{579}Setzen wir noch ${}^1/_2 (n - 1) = 2l$ oder $= 2l + 1$, je nachdem
$n = 4l + 1$ oder $4l + 3$ ist, so erhalten wir jetzt mit
genauer Vorzeichenbestimmung
\Weq{}{14}{\begin{aligned} A - B &= \left( \frac{k}{n} \right) \sqrt{n}, & n \equiv 1 \pmod{4} \\ &= i \left( \frac{k}{n} \right) \sqrt{n}, & n \equiv 3 \pmod{4}. \end{aligned}}

\WSec{1}{172}{Die Perioden von ${}^1/_3 (n - 1)$ und ${}^1/_4 (n - 1)$ Gliedern.}{Die Perioden von 1/3 (n - 1) und 1/4 (n - 1) Gliedern.}
Wir gehen jetzt zu dem Falle $e = 3$ über, wobei $n - 1$
durch 3 theilbar angenommen werden muss, also $n = 7, 13, 19,
31, 37, 43 \ldots$ Wir bezeichnen mit $\varrho$ eine imaginäre dritte
Einheitswurzel:
\[\varrho = \frac{-1 + \sqrt{-3}}{2},\]
und bestimmen die drei Perioden $\eta, \eta_1, \eta_2$ von je ${}^1/_3 (n - 1)$
Gliedern, die, wie wir in \Go{\Here-s-1-168}{\S.\,168} gesehen haben, die Wurzeln
einer cyklischen cubischen Gleichung sind. Nach \Go{\Here-s-1-169}{\S.\,169} ist
\[\psi_1(\varrho) = \sum\limits_{1,\,n - 2}^{t} \varrho^{\ind t - 2\, \ind(t + 1)},\]
wofür, da $-2 \equiv 1 \pmod{3}$, auch
\Weq{e-1-172-1}{1}{\psi_1(\varrho) = \sum\limits_{1,\,n - 2}^{t} \varrho^{\ind(t^2 + t)}}
gesetzt werden kann. Diese Zahl $\psi_1(\varrho)$ kann in einer der beiden
Formen
\Weq{e-1-172-2}{2}{\psi_1(\varrho) = a + b\varrho = \frac{A + b\sqrt{-3}}{2}}
dargestellt werden, worin $a, b, A$ ganze Zahlen sind und $A = 2a - b$
ist.

Es ist dann
\Weq{e-1-172-3}{3}{\psi_1(\varrho^2) = a + b\varrho^2 = \frac{A - b\sqrt{-3}}{2},}
und die Formeln \Go{\Here-e-1-169-10}{(10)}, \Go{\Here-e-1-169-15}{(15) des \S.\,169} ergeben
\Weq{e-1-172-4}{4}{\eta + \eta_1 + \eta_2 = -1}
\Weq{e-1-172-5}{5}{\Tight (\varrho, \eta)^3 = n \psi_1(\varrho), \quad (\varrho^2, \eta)^3 = n \psi_1(\varrho^2)}
\Weq{e-1-172-6}{6}{\Folio{1}{580}(\varrho,\eta)(\varrho^2,\eta) = n, \quad \psi_1(\varrho)\psi_1(\varrho^2) = n,}
worin
\Weq{}{7}{(\varrho,\eta) = \eta + \varrho\eta_1 + \varrho^2\eta_2, \quad (\varrho^2,\eta) = \eta + \varrho^2\eta_1 + \varrho\eta_2.}

Beispielsweise erhält man für $n = 7, 13$, wenn man die
primitiven Wurzeln 3, 2 zu Grunde legt und die Indextabellen
anwendet:
\[n = 7\]
\[\Tight \begin{array}{c|c|c|c|c|c|c}
N & 1 & 2 & 3 & 4 & 5 & 6 \\
\hline
I & 0 & 2 & 1 & 4 & 5 & 3
\end{array}\]
\[\Tight n = 13\]
\[\Tight \begin{array}{c|c|c|c|c|c|c|c|c|c|c|c}
1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\
\hline
0 & 1 & 4 & 2 & 9 & 5 & 11 & 3 & 8 & 10 & 7 & 6
\end{array}\]
\[\Tight \text{für } n = 7, \quad a + b\varrho = -(1 + 3\varrho),\]
\[\Tight \text{für } n = 13, \quad a + b\varrho = -(4 + 3\varrho).\]

Aus diesen Formeln können wir leicht die cubische Gleichung herleiten, deren Wurzeln die $\eta, \eta_1, \eta_2$ sind. Sie hat wegen
\Go{\Here-e-1-172-4}{(4)} die Form
\Weq{e-1-172-8}{8}{\eta^3 + \eta^2 + \beta\eta + \gamma = 0,}
und die ganzen Zahlen $\beta, \gamma$ sind zu bestimmen.

Führen wir die Multiplication in \Go{\Here-e-1-172-6}{(6)} aus, so ergiebt sich
\[\begin{aligned}
n &= \eta^2 + \eta_1^2 + \eta_2^2 - \eta\eta_1 - \eta\eta_2 - \eta_1\eta_2 \\
  &= (\eta + \eta_1 + \eta_2)^2 - 3\beta,
\end{aligned}\]
also
\Weq{e-1-172-9}{9}{3\beta = -(n - 1).}

Die Ausführung der Cuben in \Go{\Here-e-1-172-5}{(5)} ergiebt, wenn wir für den
Augenblick
\[s_3 = \eta^3 + \eta_1^3 + \eta_2^3, \quad s = \eta^2\eta_1 + \eta_1^2\eta_2 + \eta_2^2\eta,\]
\[\Tight s' = \eta_1^2\eta + \eta_2^2\eta_1 + \eta^2\eta_2\]
setzen
\[n\psi_1(\varrho) = s_3 - 6\gamma + 3s\varrho + 3s'\varrho^2.\]

Aus \Go{\Here-e-1-172-8}{(8)} und \Go{\Here-e-1-172-9}{(9)} erhält man aber $s_3 = -n - 3\gamma$, also
\Weq{e-1-172-10}{10}{n[\psi_1(\varrho) + 1] = -9\gamma + 3s\varrho + 3s'\varrho^2,}
und ebenso
\Weq{e-1-172-11}{11}{n[\psi_1(\varrho^2) + 1] = -9\gamma + 3s\varrho^2 + 3s'\varrho,}
wozu noch, wenn man \Go{\Here-e-1-172-4}{(4)} in den Cubus erhebt,
\[n - 1 = -9\gamma + 3s + 3s'\]
kommt. Addirt man die drei letzten Gleichungen, so folgt
\[n[\psi_1(\varrho) + \psi_1(\varrho^2)] + 3n - 1 = -27\gamma,\]
\NFolio{1}{581}oder endlich nach \Go{\Here-e-1-172-2}{(2)} und \Go{\Here-e-1-172-3}{(3)}
\Weq{e-1-172-12}{12}{-27\gamma = nA + 3n - 1.}

Aus dieser Relation folgt, da $\gamma$ eine ganze Zahl ist,
\Weq{}{13}{A \equiv 1 \pmod{3}}
und daraus $A^3 \equiv 1 \pmod{9}$. Nun ist nach \Go{\Here-e-1-172-2}{(2)}, \Go{\Here-e-1-172-3}{(3)} und \Go{\Here-e-1-172-6}{(6)}
\Weq{e-1-172-14}{14}{n = a^2 - ab + b^2}
oder
\Weq{e-1-172-15}{15}{4n = A^2 + 3b^2}
und wenn wir diesen Werth in \Go{\Here-e-1-172-12}{(12)} substituiren,
\[-4\cdot 27\gamma = A^3 + 3Ab^2 + 3A^2 + 9b^2 - 4,\]
und daraus
\[3b^2 \equiv 0 \pmod{9}.\]

Es ist also $b$ durch 3 theilbar, und wenn wir $b = 3B$ setzen,
so folgt aus \Go{\Here-e-1-172-15}{(15)}
\Weq{e-1-172-16}{16}{4n = A^2 + 27B^2.}

Wir können auch leicht die Quadratwurzel aus der Discriminante bilden, nämlich
\Weq{e-1-172-17}{17}{\sqrt{D} = (\eta - \eta_1)(\eta - \eta_2)(\eta_1 - \eta_2) = s - s',}
wenn wir \Go{\Here-e-1-172-10}{(10)} und \Go{\Here-e-1-172-11}{(11)} von einander subtrahiren. Man erhält
daraus
\Weq{e-1-172-18}{18}{\sqrt{D} = nB.}

Die cubische Gleichung, deren Wurzeln die drei Grössen $\eta$
sind, hat also, was übrigens schon aus dem am Anfang von
\Go{\Here-s-1-171}{\S.\,171} Bemerkten folgt, drei reelle Wurzeln. Sie vereinfacht
sich, wenn man
\[3\eta + 1 = \zeta\]
setzt, und ergiebt dann
\Weq{e-1-172-19}{19}{\zeta^3 - 3n\zeta - nA = 0.}

Substituirt man auf der linken Seite für $\zeta$ der Reihe nach
\Weq{e-1-172-20}{20}{-2\sqrt{n}, \quad -\sqrt{n}, \quad +\sqrt{n}, \quad +2\sqrt{n},}
so ergeben sich die Werthe
\[-n(2\sqrt{n} + A), \quad +n(2\sqrt{n} - A), \quad -n(2\sqrt{n} + A),\]
\[\Tight +n(2\sqrt{n} - A),\]
die, weil nach \Go{\Here-e-1-172-16}{(16)} $A$ absolut kleiner als $2\sqrt{n}$ ist, abwechselnde
Vorzeichen haben. Es liegt also in jedem der drei durch die
Werthe \Go{\Here-e-1-172-20}{(20)} begrenzten Intervalle \emph{eine} Wurzel der Gleichung \Go{\Here-e-1-172-19}{(19)}.

\NFolio{1}{582}Ueber die Frage, welche der drei Wurzeln der cubischen
Gleichung \Go{\Here-e-1-172-19}{(19)} für $\zeta = 3\eta + 1$, welche für $3\eta_1 + 1$ oder für
$3\eta_2 + 1$ zu setzen ist, lässt sich allgemein so viel sagen, dass
das Vorzeichen des Productes \Go{\Here-e-1-172-17}{(17)} mit dem Vorzeichen von \Go{\Here-e-1-172-18}{(18)},
das durch die Definition \Go{\Here-e-1-172-1}{(1)}, \Go{\Here-e-1-172-2}{(2)} bestimmt ist, freilich aber noch
von der Wahl der primitiven Wurzel $g$ abhängt, übereinstimmen
muss. Dadurch sind von den sechs möglichen Zuordnungen drei
ausgeschlossen. Welche Zuordnung unter den drei übrigen zu
treffen ist, hängt von der Wahl von $r$ ab, und würde zu ähnlichen
Untersuchungen Anlass geben, wie sie \Go{\Here-s-1-171}{im vorigen Paragraphen} zur
Bestimmung des Zeichens der Quadratwurzel durchgeführt sind\footnote{Kummer, Journ. f. Mathematik, Bd.~32.}.

Wir heben noch den durch die Formeln \Go{\Here-e-1-172-14}{(14)}, \Go{\Here-e-1-172-16}{(16)} bewiesenen
Satz hervor:

\emph{Ist} $n$ \emph{eine Primzahl von der Form} $3k + 1$, \emph{so ist} $n$
\emph{durch die Form} $a^2 - ab + b^2$ und $4n$ \emph{durch die Form}
$A^2 + 27B^2$ \emph{darstellbar, wo} $a, b, A, B$ \emph{ganze Zahlen sind.}

Daraus ergiebt sich noch, dass $n$ auch in der Form $x^2 + 3y^2$
darstellbar ist. Denn wenn von den beiden Zahlen $a, b$ eine,
etwa $a$ gerade ist, so ist
\[n = \left(\frac{a}{2} - b\right)^2 + \tfrac{3}{4}a^2,\]
und wenn $a$ und $b$ beide ungerade sind, so ist
\[n = \tfrac{1}{4}(a + b)^2 + \tfrac{3}{4}(a - b)^3.
\Sic{1x134}\]

Auch die zweigliedrigen Perioden der $9^{\text{ten}}$ Einheitswurzeln
genügen einer cubischen Gleichung, und weil diese Gleichung
bei der später zu behandelnden allgemeinen Theorie der cubischen
Kreistheilungskörper eine wichtige Rolle spielt, wollen wir
sie der Vollständigkeit halber hier betrachten, obwohl sie eigentlich in ein allgemeineres Gebiet gehört, in dem die Grade der
Einheitswurzeln keine Primzahlen mehr sind.

Eine $9^{\text{te}}$ Einheitswuzel\Sic{1x135} $r$ genügt der Gleichung $6^{\text{ten}}$ Grades
\Weq{e-1-172-21}{21}{r^6 + r^3 + 1 = 0,}
und wir haben drei conjugirte zweigliedrige Perioden
\Weq{e-1-172-22}{22}{\eta = r + r^{-1}, \quad \eta' = r^2 + r^{-2}, \quad \eta'' = r^4 + r^{-4},}
die die Wurzeln der cubischen Gleichung
\Weq{}{23}{\eta^3 - 3\eta + 1 = 0}
\NFolio{1}{583}sind. Ist $\varrho$ eine dritte Einheitswurzel, so können wir $\varrho = r^3$
setzen, und erhalten die Resolventen
\Weq{}{24}{(\varrho,\eta) = \eta + \varrho\eta' + \varrho^2\eta'', \quad (\varrho^{-1},\eta) = \eta + \varrho^{-1}\eta' + \varrho^{-2}\eta'',}
für die man nach \Go{\Here-e-1-172-22}{(22)} mit Benutzung von \Go{\Here-e-1-172-21}{(21)} erhält
\[(\varrho, r) = 3r, \quad (\varrho^{-1}, r) = 3r^{-1},
\Sic{1x136}\]
also
\Weq{e-1-172-25}{25}{(\varrho, r)^3 = 27\varrho,}
\Weq{e-1-172-26}{26}{\Tight (\varrho, r)(\varrho^{-1}, r) = 9,}
was den Formeln \Go{\Here-e-1-172-5}{(5)} und \Go{\Here-e-1-172-6}{(6)} ganz analog ist.

Wir gehen noch in der Kürze auf den Fall $e = 4$ ein, der
bei den Primzahlen $n$ von der Form $4f + 1$ ($f$ eine ganze Zahl)
eintritt, also bei $n = 5, 13, 17, 29, 37, 41 \dots$

Die vier Perioden von je $f$ Gliedern seien wieder $\eta, \eta_1, \eta_2, \eta_3$.

Für $\alpha$ in \Go{\Here-e-1-169-8}{\S.\,169 (8)}, haben wir $i$ zu setzen, erhalten also,
da $-2 \equiv +2 \pmod{4}$ ist,
\Weq{e-1-172-27}{27}{\begin{aligned}
\psi_1(i) &= \sum i^{\ind t + 2\ind(t+1)}\\
\psi_2(i) &= \sum i^{\ind(t^2+t)} = a + bi,
\end{aligned}}
worin $a$ und $b$ ganze Zahlen sind. $\psi_1(i)$ hat dieselbe Form
wie $\psi_2(i)$. Wir werden aber sogleich die eine Function auf die
andere zurückführen.

Nach den Resultaten des \Go{\Here-s-1-171}{\S.\,171} ist
\Weq{e-1-172-28}{28}{(-1,\eta) = \eta + \eta_2 - \eta_1 - \eta_3 = \sqrt{n},}
und also
\Weq{e-1-172-29}{29}{2(\eta + \eta_2) = -1 + \sqrt{n}, \quad 2(\eta_1 + \eta_3) = -1 - \sqrt{n},}
wo das Vorzeichen von $\sqrt{n}$ nach \Go{\Here-s-1-171}{\S.\,171} zu bestimmen ist und
bei passender Annahme über $r$ positiv genommen werden darf.

Wir haben ferner nach \Go{\Here-e-1-169-14}{\S.\,169, (14)}, \Go{\Here-e-1-169-15}{(15)}
\Weq{e-1-172-30}{30}{\begin{aligned}
(i,\eta)(-i,\eta) &= (-1)^f n\\
(i,\eta)^2 &= (-1,\eta)\psi_1(i),
\end{aligned}}
also nach \Go{\Here-e-1-172-28}{(28)}
\Weq{e-1-172-31}{31}{(i,\eta)^2 = \psi_1(i)\sqrt{n}, \quad (-i,\eta)^2 = \psi_1(-i)\sqrt{n}}
\Weq{}{32}{\Tight (i,\eta)^4 = (-1)^f n\,\psi_1(i)\psi_2(i) = n\,\psi_1(i)^2,}
woraus folgt
\Weq{e-1-172-33}{33}{\psi_1(i) = (-1)^f \psi_2(i) = (-1)^f(a + bi),}
und hieraus nach \Go{\Here-e-1-172-30}{(30)}
\Weq{e-1-172-34}{34}{\psi_1(i)\psi_1(-i) = \psi_2(i)\psi_2(-i) = a^2 + b^2 = n.}

\NFolio{1}{584}Um die biquadratische Gleichung zu bilden, deren Wurzeln $\eta$,
$\eta_1$, $\eta_2$, $\eta_3$ sind, suchen wir zunächst die quadratische Gleichung
mit den Wurzeln $\eta$, $\eta_2$ und erhalten sie aus
\[\begin{aligned}
2(\eta+\eta_2)&=-1+\sqrt{n}\\
2(\eta-\eta_2)&=(i,\eta)+(-i,\eta).
\end{aligned}\]

Quadriren wir diese beiden Gleichungen und subtrahiren die
zweite von der ersten, so folgt wegen \Go{\Here-e-1-172-30}{(30)}, \Go{\Here-e-1-172-31}{(31)} und \Go{\Here-e-1-172-33}{(33)}
\Weq{e-1-172-35}{35}{16\,\eta\,\eta_2=1+n-2\sqrt{n}-2n(-1)^f-2a(-1)^f\sqrt{n}.}

Durch \Go{\Here-e-1-172-29}{(29)} und \Go{\Here-e-1-172-35}{(35)} sind aber die Coëfficienten der gesuchten
quadratischen Gleichung bestimmt. Sie lautet:
\[\eta^2+\frac{\eta}{2}+\frac{1+n-2n(-1)^f}{16}=\left(\frac{\eta}{2}+\frac{a(-1)^f+1}{8}\right)\sqrt{n},\]
und die biquadratische Gleichung für die vier Perioden erhält
man, wenn man beiderseits quadrirt:
\Weq{e-1-172-36}{36}{\left(\eta^2+\frac{\eta}{2}+\frac{1+n-2n(-1)^f}{16}\right)^2-n\left(\frac{\eta}{2}+\frac{a(-1)^f+1}{8}\right)^2=0.}

Suchen wir den Coëfficienten der ersten Potenz von $\eta$, der
eine ganze Zahl sein muss, so finden wir dafür
\Weq{e-1-172-37}{37}{\frac{1+n-2n(-1)^f}{16}-n\,\frac{a(-1)^f+1}{8};}
$f$ ist gerade, wenn $n\equiv 1$, ungerade, wenn $n\equiv 5 \pmod{8}$ ist,
demnach ist
\[1+n-2n(-1)^f\equiv 0 \pmod{8}.\]

Daraus aber folgt wegen \Go{\Here-e-1-172-37}{(37)}, dass $a(-1)^f+1$ durch 4
theilbar sein muss, also
\Weq{e-1-172-38}{38}{a\equiv -(-1)^f \pmod{4},}
und daraus ist nach \Go{\Here-e-1-172-34}{(34)} weiter zu schliessen, dass $b$ gerade
sein muss, also
\Weq{e-1-172-39}{39}{b\equiv 0 \pmod{2}.}

Die biquadratische Gleichung nimmt eine einfachere Gestalt
an, wenn wir
\Weq{}{40}{4\eta+1=\zeta}
setzen. Sie erhält dann nach \Go{\Here-e-1-172-36}{(36)} die Gestalt:
\Weq{}{41}{[\zeta^2+n(1-2(-1)^f)]^2-4n[\zeta+(-1)^f a]^2=0,}
oder wenn wir die beiden Fälle $n\equiv 1$ oder $\equiv 5 \pmod{8}$ trennen:
\Weq{}{42}{\begin{aligned}(\zeta^2-n)^2-4n(\zeta+a)^2&=0\\(\zeta^2+3n)^2-4n(\zeta-a)^2&=0.\end{aligned}}

\NFolio{1}{585}Wir wollen auch hier den in der Formel \Go{\Here-e-1-172-34}{(34)} ausgedrückten
Satz hervorheben:

\emph{Jede Primzahl von der Form} $4f+1$ \emph{lässt sich in
die Summe zweier Quadrate zerlegen.}

\WSec{1}{173}{Die complexen Zahlen von Gauss.}{Die complexen Zahlen von Gauss.}
Der zuletzt bewiesene Satz bildet die Grundlage für die
Theorie des Zahlkörpers, der durch Adjunction der imaginären
Einheit $i=\sqrt{-1}$ aus dem Körper der rationalen Zahlen entsteht,
den wir nach unserer Festsetzung mit $R(i)$ zu bezeichnen
haben\footnote{Gauss, Theoria residuorum biquadraticorum, commentatio
secunda. Werke, Bd.~II.}.

Wir haben hier die Primzahlen von der Form $4f+1$ zu
unterscheiden von denen der Form $4f+3$ und wir wollen der
Kürze wegen die ersten mit der Primzahl 2 zusammenfassen und
mit $p$, die zweiten mit $q$ bezeichnen, also
\[p=4f+1,2;\quad q=4f+3\]
setzen. Es gelten dann folgende Sätze:

1. \emph{Für jedes $p$ giebt es zwei ganze Zahlen $a$ und $b$,
so dass}
\[p=a^2+b^2\]
\emph{ist.}

Dies ist für die Primzahlen von der Form $4f+1$ im Schlusssatze
des letzten Paragraphen bewiesen und ist für $p=2$ aus
$2=1^2+1^2$ unmittelbar ersichtlich.

Dem steht ein zweiter Satz gegenüber:

2. \emph{Eine Primzahl $q$ ist niemals in der Form $a^2+b^2$
darstellbar,} oder der noch allgemeinere:

3. \emph{Die Summe zweier Quadrate ganzer Zahlen $a^2+b^2$
ist nur dann durch eine Primzahl $q$ theilbar, wenn $a$ und $b$
durch $q$ theilbar sind.}

Der Satz 2. ergiebt sich einfach daraus, dass, wenn $a^2+b^2$
ungerade ist, die eine der beiden Zahlen $a$, $b$ gerade, also ihr
Quadrat durch 4 theilbar, die andere ungerade, also ihr Quadrat
\NFolio{1}{586}$\equiv 1 \pmod{4}$, also $a^2+b^2\equiv 1 \pmod{4}$ sein muss. Der Satz 3.,
der übrigens den zweiten in sich schliesst, wird so bewiesen.

Angenommen, es sei $a^2+b^2$, aber nicht $b$, durch $q$ theilbar,
so bestimmen wir $b'$ aus der Congruenz $bb'\equiv 1 \pmod{q}$ und
erhalten aus $a^2+b^2\equiv 0 \pmod{q}$
\[(ab')^2\equiv -1 \pmod{q}.\]
Dies ist aber unmöglich, da nach \Go{\Here-s-1-138}{\S.\,138}, 4. für jede Primzahl $q$
die Zahl $-1$ quadratischer Nichtrest ist.

Der Körper $R(i)$ ist der Inbegriff aller Zahlen von der
Form $x+yi$, wenn $x$, $y$ ganze oder gebrochene rationale Zahlen
sind.

\emph{Die Zahlen} $a+bi$, \emph{in denen} $a$ und $b$ \emph{ganze Zahlen
in} $R$ \emph{sind, heissen die ganzen Zahlen des Körpers} $R(i)$.

Das Product zweier conjugirter Zahlen
\[\xi=x+yi,\quad \xi'=x-yi,\]
also
\[\xi\xi'=x^2+y^2\]
heisst die Norm von $\xi$ und wird mit $N(\xi)$ bezeichnet. Die Norm
einer nicht verschwindenden Zahl $\xi$ ist eine positive rationale
Zahl und die Norm einer ganzen Zahl ist eine ganze Zahl. Die
Norm eines Productes oder eines Quotienten ist gleich dem Product
oder dem Quotienten der Normen.

\emph{Eine ganze Zahl, deren Norm gleich 1 ist, heisst
eine Einheit.}

Da $a^2+b^2$ (für ganzzahlige $a$, $b$) nur dann $=1$ sein kann,
wenn $a=\pm 1$, $b=0$ oder $a=0$, $b=\pm 1$ ist, so giebt es in
$R(i)$ nur die vier Einheiten
\[+1,\quad -1,\quad +i,\quad -i.\]
Der reciproke Werth einer Einheit ist auch eine Einheit.

Zwei Zahlen, von denen die eine aus der anderen durch
Multiplication mit einer Einheit entsteht, heissen \Example{10}\emph{associirte
Zahlen}.

Jede complexe Zahl gehört zu einem System von vier associirten
Zahlen
\[a+bi,\quad -a-bi,\quad -b+ai,\quad b-ai.\]

Summe, Differenz und Product zweier ganzer Zahlen sind
wieder ganze Zahlen.

\emph{Eine ganze Zahl} $\alpha$ \emph{heisst durch eine ganze Zahl} $\beta$
\emph{theilbar, wenn eine dritte ganze Zahl} $\gamma$ \emph{existirt, so
dass} $\alpha=\beta\gamma$ \emph{ist.}

\NFolio{1}{587}Ist $\alpha$ durch $\beta$ theilbar, so ist $N(\alpha)$ durch $N(\beta)$ theilbar.
Denn aus $\alpha=\beta\gamma$ folgt $N(\alpha)=N(\beta)N(\gamma)$.

Sind $\alpha$, $\beta$, $\gamma$ ganze Zahlen in $R(i)$ und ist $\alpha$ durch $\gamma$ theilbar,
so ist auch $\alpha\beta$ durch $\gamma\beta$ theilbar, und ist $\alpha$ und $\beta$ durch $\gamma$
theilbar, so ist auch $\alpha\pm\beta$ durch $\gamma$ theilbar.

Jede ganze Zahl ist durch jede Einheit theilbar.

Die Einheiten sind aber nur durch Einheiten theilbar; denn
ist $\alpha\beta$ eine Einheit, so ist $N(\alpha)N(\beta)=1$, also $N(\alpha)$ und
$N(\beta)=1$, d.\,h. $\alpha$ und $\beta$ sind Einheiten.

Associirte Zahlen sind gegenseitig durch einander theilbar,
und wenn zwei Zahlen gegenseitig theilbar sind, so sind sie
associirt. Denn sind $\alpha:\beta$ und $\beta:\alpha$ beides ganze Zahlen, so ist
das Product dieser beiden Zahlen $=1$; also sind beides Einheiten.

Für die Zahlen des Körpers $R(i)$ gelten dieselben
Gesetze über die Zerlegung in Primfactoren, wie bei den reellen
ganzen Zahlen.

\emph{Eine ganze Zahl $\alpha$ des Körpers $R(i)$, die keine Einheit
ist, heisst zusammengesetzt, wenn sie sich in mehrere
ganzzahlige Factoren, deren keiner eine Einheit ist, zerlegen
lässt.}

\emph{Lässt sie sich nicht so zerlegen, so soll sie eine
Primzahl im Körper $R(i)$ heissen.}

Ist $\xi=x+yi$ eine gebrochene Zahl des Körpers $R(i)$, so
lässt sich eine ganze Zahl $\mu=m+ni$ so bestimmen, dass die
Norm der Differenz $\xi-\mu$, also $(x-m)^2+(y-n)^2$, kleiner
oder wenigstens nicht grösser als $1/2$ ist; denn man braucht die
ganzen rationalen Zahlen $m$, $n$ nur so zu wählen, dass $x-m$
und $y-n$ absolut genommen nicht grösser als $1/2$, ihre Quadrate
also nicht grösser als $1/4$ sind.

Sind also $\alpha$ und $\alpha_1$ zwei ganze Zahlen in $R(i)$, und $\alpha_1$ von
Null verschieden, so kann man hiernach die ganzen Zahlen $\mu$
und $\alpha_2$, so bestimmen, dass
\[\frac{\alpha}{\alpha_1}-\mu=\frac{\alpha_2}{\alpha_1},\quad \frac{N(\alpha_2)}{N(\alpha_1)}\leqq \frac{1}{2},\]
also
\[\alpha=\mu\alpha_1+\alpha_2,\quad N(\alpha_2)<N(\alpha_1).\]

Ist $\alpha_2$ nicht Null, so kann man ebenso mit den Zahlen
$\alpha_1$, $\alpha_2$ verfahren und erhält
\[\alpha_1=\mu_1\alpha_2+\alpha_3,\quad N(\alpha_3)<N(\alpha_2),\]
\NFolio{1}{588}und so bestimmt man eine Reihe ganzer Zahlen $\alpha,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3 \dots$
mit stets abnehmender Norm, die sich fortsetzen lässt, so lange
die Null nicht darunter vorkommt. Da diese Normen ganze rationale
positive Zahlen sind, die immer abnehmen, so muss nach
einer endlichen Zahl von Schritten die Null auftreten und man
erhält also ein Gleichungssystem
\Weq{e-1-173-1}{1}{\begin{aligned}
\alpha &= \mu\alpha_1 + \alpha_2,\\
\alpha_1 &= \mu_1\alpha_2 + \alpha_3,\\
&\cdots\cdots\cdots\cdots\\
\alpha_{h-2} &= \mu_{h-2}\alpha_{h-1} + \alpha_h,\\
\alpha_{h-1} &= \mu_{h-1}\alpha_h.
\end{aligned}}

Daraus schliesst man, dass die ganze Reihe der Zahlen
$\alpha, \alpha_1, \alpha_2 \dots$, also insbesondere auch $\alpha$ und $\alpha_1$ durch $\alpha_h$ theilbar
sind, und umgekehrt, dass jeder gemeinsamer Theiler von $\alpha$
und $\alpha_1$ Theiler von allen folgenden $\alpha$, also auch von $\alpha_h$ ist.
Jede andere Zahl, die diese beiden Eigenschaften hat, muss
mit $\alpha_h$ associirt sein, und man nennt also $\alpha_h$ (und jede mit $\alpha_h$
associirte Zahl) den \emph{grössten} gemeinschaftlichen Theiler von
$\alpha$ und $\alpha_1$.

Wenn wir aus dem Algorithmus \Go{\Here-e-1-173-1}{(1)} die zwischenliegenden $\alpha$
eliminiren, indem wir $\alpha_2$ aus der ersten in die zweite, dann $\alpha_3$
aus der zweiten in die dritte Gleichung substituiren, so ergiebt
sich ein Resultat von der Form $\alpha\varkappa + \alpha_1\lambda = \alpha_h$, und wir können
also, wenn wir statt $\alpha, \alpha_1, \alpha_h$ setzen $\alpha, \beta, \delta$, den Satz aussprechen:

4. \emph{Wenn $\alpha, \beta$ irgend zwei ganze Zahlen in $R(i)$
sind, und $\delta$ ihr grösster gemeinschaftlicher
Theiler, so kann man die ganzen Zahlen $\varkappa, \lambda$
so bestimmen, dass}
\Weq{}{2}{\alpha\varkappa + \beta\lambda = \delta}
\emph{wird.}

Ist der grösste gemeinschaftliche Theiler $\delta$ zweier Zahlen
$\alpha, \beta$ eine Einheit, so heissen $\alpha$ und $\beta$ relativ prim und wir
können in diesem Falle der Gleichung
\Weq{e-1-173-3}{3}{\alpha\varkappa + \beta\lambda = 1}
durch ganzzahlige $\varkappa, \lambda$ genügen.

Ist $\beta$ eine Primzahl, so ist entweder $\alpha$ durch $\beta$ theilbar,
oder $\alpha$ und $\beta$ sind relativ prim. Im letzteren Fall besteht die
Gleichung \Go{\Here-e-1-173-3}{(3)}. Ist dann $\gamma$ eine andere Zahl in $R(i)$, so folgt aus \Go{\Here-e-1-173-3}{(3)}
\[\alpha\gamma\varkappa + \beta\gamma\lambda = \gamma.\]

\NFolio{1}{589}Es muss demnach, wenn $\alpha\gamma$ durch $\beta$ theilbar ist, auch $\gamma$
durch $\beta$ theilbar sein. Also haben wir folgenden Fundamentalsatz:

5. \emph{Ein Product aus zwei oder mehr ganzen Zahlen
in $R(i)$ ist nur dann durch eine Primzahl in $R(i)$
theilbar, wenn wenigstens einer seiner Factoren
durch diese Primzahl theilbar ist.}

Macht man nun noch die Bemerkung, dass eine Primzahl nur
dann durch eine andere theilbar sein kann, wenn der Quotient
eine Einheit ist, wenn also beide associirt sind, und betrachtet
associirte Primzahlen als nicht wesentlich verschieden, so folgt:

6. \emph{Eine ganze Zahl des Körpers $R(i)$ kann immer
und nur auf eine Art in ein Product von Primzahlen
zerlegt werden.}

Denn sei $\alpha$ irgend eine ganze Zahl in $R(i)$. Ist $\alpha$ nicht
selbst eine Primzahl, so ist sie zerlegbar, etwa in $\gamma\beta$; die Normen
von $\gamma$ und von $\beta$ sind aber kleiner als die Norm von $\alpha$. Ist $\beta$
noch keine Primzahl, so ist es wieder zerlegbar, etwa in $\delta\varepsilon$; die
Normen dieser Factoren, die alle positive ganze Zahlen sind,
nehmen immer ab, und man muss also nothwendig einmal auf
einen Factor stossen, der eine Primzahl ist. Also ist jede Zahl $\alpha$
gewiss durch eine Primzahl $\pi$ theilbar. Ist demnach $\alpha = \pi\alpha'$,
so gilt von $\alpha'$ dasselbe und es ist etwa $\alpha' = \pi'\alpha'' \dots$ Da die
Normen von $\alpha, \alpha', \alpha'' \dots$ wieder alle abnehmen, so muss man
bei der Fortsetzung dieser Reihe schliesslich auf eine Einheit
stossen. Es ist daher $\alpha$ in eine endliche Anzahl von Primfactoren
zerlegbar, also
\[\alpha = \pi\pi'\pi'' \dots,\]
wobei ein zuletzt übrig bleibender Einheitsfactor mit einer der
Primzahlen $\pi$ vereinigt werden kann. Sind nun $\varkappa,\Br  \varkappa',\Br  \varkappa'' \dots$
gleichfalls Primzahlen und ist $\alpha = \varkappa\varkappa'\varkappa'' \dots$, so folgt aus
\[\varkappa\varkappa'\varkappa'' \dots = \pi\pi'\pi'' \dots\]
nach 5., dass eine der Primzahlen $\pi$, z.\,B. die erste durch $\varkappa$ theilbar,
also von $\varkappa$ nicht wesentlich verschieden ist. Hebt man
beiderseits mit $\varkappa = \pi$, so kann man denselben Schluss mit $\varkappa'$
wiederholen u.\,s.\,f. und findet also, dass jede der Primzahlen $\varkappa$
auch unter den $\pi$ vorkommen muss, und wenn unter den $\varkappa$ eine
Primzahl mehrmals vorkommt, so muss sie mindestens ebenso
oft unter den $\pi$ vorkommen. Derselbe Schluss lässt sich aber
auch umgekehrt machen, und daraus folgt, dass die Gesammtheit
\NFolio{1}{590}der $\varkappa$, von Einheitsfactoren abgesehen, mit der Gesammtheit
der $\pi$ übereinstimmen muss.

Es handelt sich nun noch darum, die Primzahlen des
Körpers $R(i)$ wirklich zu ermitteln.

Jede Primzahl ist Theiler von unendlich vielen rationalen
ganzen Zahlen, z.\,B. von der Norm und allen ihren Vielfachen.
Unter den rationalen positiven ganzen Zahlen, die durch eine Primzahl
$\pi$ theilbar sind, ist eine, die wir mit $n$ bezeichnen wollen,
die kleinste, und diese muss eine Primzahl im Körper $R$ sein.
Denn wäre sie in $R$ zerlegbar, so müsste nach 5. einer ihrer Factoren,
also eine noch kleinere Zahl, durch $\pi$ theilbar sein. Ebenso
ist auch umgekehrt jede reelle Primzahl $n$ wenigstens durch eine
Primzahl $\pi$ theilbar. Es sei also $n = \pi\alpha$, woraus durch Bildung
der Norm $n^2 = N(\pi)N(\alpha)$ folgt. Da $n$ eine Primzahl ist und
$N(\pi)N(\alpha)$ ganze\Sic{1x138} Zahlen, so sind zwei Fälle möglich:
\[\begin{aligned}
1.\quad & N(\pi) = n, \quad N(\alpha) = n,\\
2.\quad & N(\pi) = n^2, \quad N(\alpha) = 1.
\end{aligned}\]

Im ersten Falle ist, wenn $\pi'$ die zu $\pi$ conjugirte Zahl bedeutet
und $\pi = a+bi$ gesetzt wird, $n = \pi\pi' = a^2+b^2$,
$\alpha = \pi'$, und man sieht, dass dieser Fall nur dann eintritt, wenn
$n$ zu den Primzahlen $p$ gehört, die in die Summe von zwei
Quadraten zerlegbar sind. Umgekehrt kann jede solche Zahl $p$
in zwei conjugirte Factoren $\pi\pi'$ zerlegt werden, deren keine
eine Einheit ist. \emph{Die Primzahlen} $p$ \emph{sind also im Körper}
$R(i)$ \emph{nicht Primzahlen.}

Im zweiten Falle, der hiernach bei den Primzahlen $q$ eintritt,
ist $\alpha$ eine Einheit, also $n$ mit $\pi$ associirt, d.\,h. die \emph{reellen
Primzahlen} $q$ \emph{sind auch im Körper} $R(i)$ \emph{Primzahlen.}

Die Primzahl 2 gehört, wie schon bemerkt, zu der ersten
Art, und es ist $2 = (1+i)(1-i)$. Aber sie nimmt eine besondere
Stellung ein, weil $1-i = -i(1+i)$, also $2 = -i(1+i)^2$
ist. Die reelle Primzahl 2 ist also (von dem Factor $-i$ abgesehen)
im Körper $R(i)$ das \emph{Quadrat einer Primzahl}. Dieser
Fall tritt, wie man leicht sieht, bei keiner der übrigen Primzahlen
$p$ ein.

Die Gesammtheit der Primzahlen des Körper $R(i)$\Sic{1x137} besteht
also aus den reellen Primzahlen $q$ und aus den Factoren der Primzahlen
$p$. Ist $p$ in die Summe zweier Quadrate, $a^2+b^2$, zerlegt, so
kennt man auch die conjugirten Factoren $a\pm bi$ von $p$. Dazu
\NFolio{1}{591}kommen noch die associirten Zahlen. Aus 5. folgt dann noch,
dass eine Primzahl $p$ nur auf \emph{eine Art} in die Summe von zwei
Quadraten zerlegt werden kann. Durch diese Zerlegung sind
aber die Zahlen $a, b$ noch nicht völlig bestimmt, sondern sie
können noch mit einander vertauscht und mit zwei Vorzeichen
versehen werden. Das kommt darauf hinaus, dass man $\pi$ durch
jede der vier associirten Zahlen $a+bi, -a-bi, -b+ai,$
$b-ai$ ersetzen kann. Ist $p$ ungerade, so muss von den beiden
Zahlen $a, b$ die eine gerade, die andere ungerade sein. Wählen
wir etwa für $b$ die gerade der beiden Zahlen, und bestimmen
das Vorzeichen so, dass $a \equiv 1 \pmod{4}$ wird, so ist unter den
vier associirten Zahlen eine bestimmte ausgewählt, die man die
\Example{124}\emph{primäre nennen kann}\footnote{Gauss giebt an der erwähnten Stelle zwei verschiedene Bestimmungen
für die primären Zahlen zur Auswahl, von denen dies die erste
ist. Er behält weiterhin die zweite bei.}.

Diese Definition der primären Zahlen lässt sich auf alle
ganzen Zahlen des Körpers $R(i)$ übertragen, deren Norm ungerade
ist, und man hat dann das Gesetz, dass das Product
zweier primären Zahlen wieder eine primäre Zahl ergiebt.

Das System von vier associirten Zahlen im Körper $R(i)$ ist
analog dem Paar entgegengesetzter Zahlen im Körper $R$. In $R$
betrachtet man die positiven Zahlen als die primären.

Durch die Formel \Go{\Here-e-1-172-27}{(27) des vorigen Paragraphen} ist für
irgend eine gegebene Primzahl $p$ einer der Factoren $a+bi$ aus
der Kreistheilung abgeleitet. Nach den Formeln \Go{\Here-e-1-172-38}{\S.\,172, (38)}, \Go{\Here-e-1-172-39}{(39)}
ist diese Zahl primär, wenn $p \equiv 5 \pmod{8}$, dagegen der primären
entgegengesetzt, wenn $p \equiv 1 \pmod{8}$ ist. Darüber aber,
welche von den beiden conjugirten Zahlen $a \pm bi$ durch diese
Formeln dargestellt ist, haben wir kein allgemeines Kennzeichen.

Beispielsweise sind die complexen Primzahlen in $R(i)$, deren
Normen kleiner als 200 sind:
\[\begin{aligned}
&1+i,\ 1+2i,\ 3+2i,\ 1+4i,\ 5+2i,\ 1+6i,\ 5+4i,\\
&7+2i,\ 5+6i,\ 3+8i,\ 5+8i,\ 9+4i,\ 1+10i,\ 3+10i,\\
&7+8i,\ 11+4i,\ 7+10i,\ 11+6i,\ 13+2i,\ 9+10i,\ 7+12i,\\
&1+14i.
\end{aligned}\]

\NextFolio{1}{592}\WSec{1}{174}{Der Körper der dritten Einheitswurzeln.}{Der Körper der dritten Einheitswurzeln.}
Der Hauptsatz des vorigen Paragraphen, dass jede ganze Zahl des Körpers $R(i)$ sich nur auf eine Art in unzerlegbare Factoren zerlegen lässt, demzufolge der Begriff der unzerlegbaren Zahl mit dem der Primzahl zusammenfällt, beruht, wie man sieht, in der Hauptsache auf dem Algorithmus des grössten gemeinschaftlichen Theilers, der in den Formeln \Go{\Here-e-1-173-1}{\S.\,173, (1)} enthalten ist, und wenn man also in einem anderen Körper einen solchen, im Endlichen abbrechenden Algorithmus hat, so lassen sich dieselben Schlüsse ziehen.

Dies findet statt bei dem Körper, der sich aus $R$ mittelst der dritten Einheitswurzel $\varrho = \dfrac{-1+\sqrt{-3}}{2}$ ableiten lässt und mit $R(\varrho)$ oder auch mit $R(\sqrt{-3})$ bezeichnet werden kann. Dieser Körper besteht aus dem Inbegriff aller Zahlen der Form $\xi = x+\varrho y$, worin $x$, $y$ rationale Zahlen sind, und die Norm einer solchen Zahl ist
\[\begin{aligned}
N(\xi) &= (x+\varrho y)(x+\varrho^2 y) = x^2 - xy + y^2\\
&= \frac{2x-y+y\sqrt{-3}}{2}\cdot\frac{2x-y-y\sqrt{-3}}{2} = \frac{(2x-y)^2+3y^2}{4}.
\end{aligned}\]

Eine Zahl $\alpha = a+b\varrho$ heisst eine ganze Zahl in $R(\varrho)$, wenn $a$, $b$ ganze rationale Zahlen sind. Die Einheiten in diesem Körper ergeben sich aus
\[N(\alpha) = a^2 - ab + b^2 = 1,\]
oder
\[(2a-b)^2 + 3b^2 = 4,\]
die nur erfüllt ist für $b=0$, $a=\pm 1$ oder $b=\pm 1$, $a=\pm 1$\Sic{1x139}, so dass man also hier sechs Einheiten hat
\[\pm 1,\quad \pm\varrho,\quad \pm\varrho^2.\]
Ein System associirter Zahlen ist hier
\[\begin{aligned}
&\pm(a+b\varrho),\quad \pm(a\varrho+b\varrho^2) = \pm[-b+(a-b)\varrho]\\
&\pm(a\varrho^2+b) = \pm(b-a-a\varrho).
\end{aligned}\]

Ist $\xi$ eine beliebige gebrochene Zahl in $R(\varrho)$, so kann man die ganze Zahl $\mu$ so bestimmen, dass in $\xi-\mu = x+\varrho y$ die
\NFolio{1}{593}Componenten $x$ und $y$ absolut nicht grösser als $1/2$ sind und dass also
\[N(\xi-\mu) = x^2 - xy + y^2 \leqq \frac{3}{4}.\]

Auf Grund dieser Eigenschaft lässt sich, ganz wie \Go{\Here-s-1-173}{im vorigen Paragraphen}, der grösste gemeinschaftliche Theiler zweier Zahlen $\alpha$, $\beta$ bestimmen und damit beweisen, dass sich jede ganze Zahl in $R(\varrho)$ nur auf eine Weise in Primzahlen dieses Körpers zerlegen lässt, wenn associirte Zahlen nicht als wesentlich verschieden betrachtet werden.

Wie im vorigen Paragraphen schliesst man, dass man alle Primzahlen des Körpers $R(\varrho)$ erhält, wenn man alle reellen Primzahlen zerlegt, und dass eine reelle Primzahl entweder in zwei conjugirte Primfactoren in $R(\varrho)$ zerfällt, $p=\pi\pi'$, oder dass sie auch im Körper $R(\varrho)$ eine Primzahl ist.

Die Primzahl 3 zerfällt in die beiden Factoren $(1-\varrho)$, $(1-\varrho^2)$; diese sind aber associirt und also ist $3=-\varrho^2(1-\varrho)^2$ mit dem Quadrat einer Primzahl in $R(\varrho)$ associirt. Man kann $\sqrt{-3}$ für diese Primzahl wählen. Alle Primzahlen von der Form $3f+1$ lassen sich nach \Go{\Here-s-1-172}{\S.\,172} in zwei conjugirte Factoren in $R(\varrho)$ zerlegen, während die Primzahlen von der Form $3f+2$ niemals zerlegbar sind, weil ein Ausdruck von der Form $a^2-ab+b^2$ nicht $\equiv 2 \pmod{3}$ sein kann. Also erhält man alle Primzahlen in $R(\varrho)$, wenn man die reellen Primzahlen der Form $3f+2$ und die conjugirten Factoren der übrigen reellen Primzahlen aufsucht.

Ist $a+b\varrho$ eine complexe ganze Zahl, deren Norm $a^2-ab+b^2$ nicht durch 3 theilbar ist, so muss von den beiden Zahlen $a$, $b$ entweder eine durch 3 theilbar sein, die andere nicht, oder es muss $a\equiv b$ und folglich $a^2-ab+b^2\equiv 1 \pmod{3}$ sein. Es ist also unter den associirten Zahlen
\[a+b\varrho,\quad b+a\varrho^2,\quad b-(a-b)\varrho,\]
immer eine und nur eine, in der der Coëfficient von $\varrho$ (oder von $\varrho^2$) durch 3 theilbar ist. Nehmen wir an, es sei $b=3B$ durch 3 theilbar, und setzen $N(a+b\varrho)=p$, so folgt, wenn noch $2a-b=A$ gesetzt wird,
\[4p = A^2 + 27B^2,\]
in Uebereinstimmung mit \Go{\Here-s-1-172}{\S.\,172}. Ist $p$ eine reelle Primzahl, und hat man $4p$ in dieser Form dargestellt, so erhält man daraus die complexen Factoren von $p$
\NFolio{1}{594}\[p = \left(\frac{A+3B}{2}+3\varrho B\right)\left(\frac{A-3B}{2}-3\varrho B\right)\!.\]

Die complexen Primzahlen, deren Norm unter 200 ist, sind hier $1-\varrho$, $1+3\varrho$, $4+3\varrho$, $5+3\varrho$, $5+6\varrho$, $7+3\varrho$, $7+6\varrho$, $5+9\varrho$, $7+9\varrho$, $8+9\varrho$, $10+3\varrho$, $11+3\varrho$, $11+9\varrho$, $7+12\varrho$, $13+6\varrho$, $13+3\varrho$, $14+9\varrho$, $13+12\varrho$, $14+3\varrho$, $11+15\varrho$, $16+9\varrho$, $13+15\varrho$.

\UnitStart{c-1-17}{1}{Abschnitt 17. Algebraische Auflösung von Gleichungen.}{Band I, Abschnitt 17}
\NextFolio{1}{595}\ChapterHead{Siebzehnter Abschnitt.}{Algebraische Auflösung von Gleichungen.}
\WSec{1}{175}{Reduction der Gruppe durch reine Gleichungen.}{Reduction der Gruppe durch reine Gleichungen.}
Eine der ältesten Fragen, an der sich vorzugsweise die
neuere Algebra entwickelt hat, ist die nach der sogenannten
\emph{algebraischen Auflösung} der Gleichungen, worunter man eine
Darstellung der Wurzeln einer Gleichung durch eine Reihe von
Radicalen, oder die Berechnung durch eine endliche Kette von
Wurzelziehungen versteht. Auf diese Frage fällt von der Gruppentheorie das hellste Licht.

Präcisiren wir zunächst die Frage, um die es sich handelt,
so ist es offenbar die, ob und wie man den Körper $\Omega$ durch
successive Adjunction von Wurzelgrössen (Radicalen) so erweitern
kann, dass entweder alle oder wenigstens ein Theil der Wurzeln
im erweiterten Körper enthalten sind. Eine Wurzelgrösse ist
aber eine solche, die zwar nicht selbst, von der aber irgend eine
ganze Potenz in $\Omega$ enthalten ist, also, wenn $a$ eine Grösse in $\Omega$
ist, die Wurzel einer Gleichung von der Form
\[y^m - a = 0,\]
d.\,h. einer \emph{reinen Gleichung}.

Soll eine \emph{irreducible} Gleichung algebraisch auflösbar sein,
oder wenigstens eine oder einige algebraisch darstellbare Wurzeln
haben, so muss nach einer successiven Adjunction von Wurzeln
reiner Gleichungen in endlicher Anzahl die gegebene Gleichung
reducibel werden, da ein Theil ihrer Wurzeln in dem erweiterten
Körper enthalten sein soll. Da die anfängliche Gruppe $P$ transitiv
ist, so muss diese Gruppe schliesslich intransitiv werden, oder
\NFolio{1}{596}sich auf die Einheitsgruppe reduciren. Es muss also jedenfalls
einmal der Fall eintreten, dass die Gruppe $P$ durch Adjunction
einer Wurzel einer reinen Gleichung reducirt wird.

Die Untersuchung dieser Frage wird ausserordentlich vereinfacht,
wenn man sie noch etwas umformt\,\footnote{Auf diese Form der Fragestellung hat zuerst C. Jordan hingewiesen (Traité des substitutions p.~386).}.

Wir haben im \Go{\Here-s-1-162}{\S.\,162} gesehen, dass die reinen Gleichungen zu den
Abel'schen gehören, dass alle Abel'schen Gleichungen durch eine
Kette von cyklischen Gleichungen vom Primzahlgrad und diese
letzteren durch Radicale lösbar sind.

Wir ersetzen also die Frage nach der Lösbarkeit durch Radicale
durch die damit gleichbedeutende der Lösbarkeit durch Wurzeln
Abel'scher Gleichungen. Ersetzen wir die Abel'sche Gleichung durch
eine Kette von cyklischen Gleichungen von Primzahlgrad, so wird
die erste Reduction der Gruppe durch Adjunction der Wurzel einer
solchen Gleichung eintreten, und wir stehen also zunächst vor der
Frage:

\emph{Unter welchen Bedingungen wird die Gruppe $P$
einer Gleichung $n^{\text{ten}}$ Grades $f(x) = 0$ durch Adjunction
einer Wurzel einer cyklischen Gleichung von Primzahlgrad $m$
reducirt?}

Wir beschränken uns hierbei nicht auf irreducible Gleichungen
$f(x) = 0$, sondern erörtern die Frage allgemein, immer unter der
selbstverständlichen Voraussetzung, dass $f(x)$ keine mehrfachen
Wurzeln hat.

Es ist denkbar, dass es nöthig ist, dem Körper $\Omega$ zunächst
verschiedene Wurzeln cyklischer Gleichungen (z.\,B. Einheitswurzeln)
zu adjungiren, die die Gruppe $P$ nicht verändern. Da es sich aber
jetzt nur um die Ermittelung der nothwendigen Eigenschaften der
Gruppe $P$ handelt, so nehmen wir an, es seien alle nöthigen
Vorbereitungen getroffen und der Körper $\Omega$ so beschaffen,
dass durch Adjunction einer Wurzel der cyklischen Gleichung
$\varphi(x) = 0$, von Primzahlgrad $m$, die Gruppe $P$ sich auf
einen ihrer Theiler, $Q$, reducirt.

Bezeichnen wir die Wurzeln von $\varphi(x) = 0$ mit
\[\varepsilon,\ \varepsilon_1,\ \varepsilon_2 \ldots \varepsilon_{m-1},\]
so sind alle diese Grössen rational (in $\Omega$) durch eine
beliebige unter ihnen ausdrückbar, und wenn $P$ die Gruppe von
$f(x) = 0$
\NFolio{1}{597}in $\Omega$ ist, so ist $Q$ die Gruppe derselben Gleichung in $\Omega(\varepsilon)$, oder
was dasselbe ist, in $\Omega(\varepsilon_1),\Br  \Omega(\varepsilon_2) \ldots\Br  \Omega(\varepsilon_{m-1})$. Nun können wir
aber den Schlusssatz in \Go{\Here-s-1-157}{\S.\,157} anwenden. Nach diesem Satze muss
der Index $j$ des Theilers $Q$ von $P$ ein Theiler von $m$ sein, und
da $m$ als Primzahl vorausgesetzt ist, so ist $m = j$. Ausserdem ist
nach demselben Satze $\varepsilon$ rational durch die Wurzeln der Gleichung
$f(x) = 0$ darstellbar:
\[\varepsilon = \psi(x_0, x_1 \ldots x_{m-1}).
\Sic{1x140}\]

Diese Function gehört zur Gruppe $Q$, und wenn wir darauf
sämmtliche Permutationen der Gruppe $P$ anwenden, so erhalten
wir die Functionen $\varepsilon,\Br  \varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_{m-1}$ und keine anderen. Diese
Functionen gehören zu den conjugirten Gruppen $\pi^{-1}Q\pi$. Da
aber jede dieser Functionen rational durch jede andere ausdrückbar ist, so müssen sie alle zu derselben Gruppe gehören,
d.\,h. $Q$ ist ein Normaltheiler von $P$.

Wir haben also hiermit den ersten Satz bewiesen:

I. \emph{Wenn die Gruppe einer Gleichung $P$ durch
Adjunction der Wurzeln einer Abel'schen Gleichung reducirt wird, so hat $P$ einen Normaltheiler $Q$ von Primzahlindex.}

Dieser Satz lässt sich auch umkehren.

Wenn nämlich die Gruppe $P$ einen Normaltheiler $Q$ vom
Index $m$ hat, so können wir eine zu $Q$ gehörige Function $\psi$
wählen, und die damit conjugirten Functionen $\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{m-1}$
gehören alle zu derselben Gruppe. Der Körper $\Omega(\psi)$ ist ein
Normalkörper und $\psi$ die Wurzel einer Normalgleichung. Im
Körper $\Omega(\psi)$ ist $Q$ die Gruppe von $f(x) = 0$ (\Go{\Here-s-1-155}{\S.\,155}). Wenn
aber $m$ eine Primzahl ist, so ist $\psi$ nach \Go{\Here-s-1-163}{\S.\,163} die Wurzel einer
cyklischen Gleichung, und damit ist also bewiesen:

II. \emph{Wenn die Gruppe $P$ von $f(x) = 0$ einen Normaltheiler $Q$ von Primzahlindex $m$ besitzt, so wird
durch Adjunction der Wurzel einer cyklischen
Gleichung $m^{\text{ten}}$ Grades die Gruppe $P$ auf $Q$
reducirt.}

\WSec{1}{176}{Metacyklische Gleichungen.}{Metacyklische Gleichungen.}
Wir wollen eine Gleichung, deren vollständige Lösung sich
auf eine Kette von cyklischen Gleichungen zurückführen lässt,
\NFolio{1}{598}eine \Example{95}\emph{metacyklische Gleichung} nennen. Die cyklischen
Gleichungen selbst sind als specieller Fall darunter mit enthalten,
und nach dem im \Go{\Here-s-1-175}{\S.\,175} Bemerkten sind die metacyklischen
Gleichungen dieselben, wie die durch Radicale lösbaren Gleichungen. Ist $P$ die Gruppe einer solchen Gleichung, so muss sie
nach dem vorigen Paragraphen einen Normaltheiler von Primzahlindex $j_1$, den wir jetzt mit $P_1$ bezeichnen wollen, besitzen.
Besteht $P_1$ aus der einzigen identischen Permutation, so ist $P$
selbst cyklisch und von Primzahlgrad. Ist $P_1$ nicht die Einheitsgruppe, so muss $P_1$ wieder einen Normaltheiler $P_2$ von Primzahlindex $j_2$ enthalten u.\,s.\,f., bis wir endlich zur Einheitsgruppe
gelangen.

Dass es auch die für eine metacyklische Gleichung ausreichende Bedingung ist, wenn ihre Gruppe $P$ diese Zusammensetzung hat, ergiebt sich aus dem vorigen Paragraphen. Wir
sprechen also den Satz aus:

III. \emph{Die nothwendige und hinreichende Bedingung für
eine metacyklische Gleichung ist die, dass es
eine Reihe von Gruppen}
\[P, P_1, P_2, P_3 \ldots\]
\emph{giebt, deren erste die Galois'sche Gruppe der
Gleichung, deren letzte die Einheitsgruppe ist,
von denen jede folgende ein normaler Theiler
der nächst vorangehenden von Primzahlindex ist.}

Hiernach nennen wir eine Permutationsgruppe $P$, die diese
Eigenschaft hat, zu der sich also eine Kette von Gruppen
\[P, P_1, P_2 \ldots P_{\mu-1}, 1\]
so bestimmen lässt, dass jedes Glied Normaltheiler des vorangehenden von Primzahlindex ist, eine \emph{metacyklische
Gruppe}\footnote{Der Ausdruck „metacyklische Gruppen“ ist zuerst von Kronecker,
wenn auch in beschränkterem Sinne gebraucht. Ich möchte hier diese
leichte Verallgemeinerung eines schon bekannten Ausdruckes an Stelle des
von Frobenius und Hölder benutzten Ausdruckes „auflösbare Gruppen“
vorschlagen.}.

Wir haben hier die Bedingung für die \emph{vollständige} Auflösbarkeit einer Gleichung durch eine Kette von cyklischen
Gleichungen erhalten. Es handelt sich aber noch um die Frage,
\NFolio{1}{599}ob eine oder einige der Wurzeln auf diese Weise dargestellt
werden können, während andere eine solche Darstellung nicht
gestatten. Diese Frage ist nur berechtigt bei irreduciblen Gleichungen, da bei reduciblen Gleichungen alle denkbaren Combinationen vorkommen können, und hier gilt nun der Satz:

IV. \emph{Wenn eine Wurzel einer irreduciblen Gleichung
durch Lösung cyklischer Gleichungen bestimmbar ist, so ist die Gleichung metacyklisch.}

Wenn eine irreducible Gleichung $n^{\text{ten}}$ Grades $f(x) = 0$ auch
nur eine Wurzel hat, die durch successive Adjunction von Wurzeln
cyklischer Gleichungen rational wird, so muss sie nothwendig
durch diese Adjunction reducibel werden, da sich ja schliesslich
ein linearer Factor absondern muss. Es sei also $P$ die Gruppe
unserer Gleichung, nachdem alles Nöthige so weit adjungirt ist,
dass zwar $f(x)$ noch nicht reducibel ist, aber durch die nächste
Adjunction der Wurzel $\varepsilon$ einer cyklischen Gleichung von Primzahlgrad $m$ in Factoren zerfällt. Es muss dann $P$ nach \Go{\Here-s-1-175}{\S.\,175}
einen Normaltheiler $Q$ vom Index $m$ haben, auf den sich die
Gruppe der Gleichung nach Adjunction von $\varepsilon$ reducirt, und die
Permutationsgruppe $Q$ muss intransitiv sein. Wenn $Q$ die Einheitsgruppe ist, so ist $f(x) = 0$ durch Adjunction von $\varepsilon$ vollständig gelöst. Ist aber $Q$ noch von der Einheitsgruppe verschieden, so treten die Sätze des \Go{\Here-s-1-158}{\S.\,158} in Kraft. Danach zerfällt
$f(x)$ nach Adjunction von $\varepsilon$, da ja hier der Index von $Q$ eine
Primzahl ist, in $m$ Factoren, $\varphi(x, \varepsilon),\Br  \varphi_1(x, \varepsilon),\Br  \ldots\Br  \varphi_{m-1}(x, \varepsilon)$, vom
gleichen Grade $\mu$ und es ist $\mu m = n$.

Ist z.\,B. $n$ eine Primzahl, so muss $\mu = 1$ sein; die Functionen $\varphi$ sind linear, und die Gleichung $f(x) = 0$ ist vollständig gelöst; also ist der Satz IV für Gleichungen von Primzahlgrad richtig. Im allgemeinen Falle muss einer der Factoren
$\mu^{\text{ten}}$ Grades $\varphi(x, \varepsilon),\Br  \varphi_1(x, \varepsilon),\Br  \ldots\Br  \varphi_{m-1}(x, \varepsilon)$ etwa $\varphi(x, \varepsilon)$ eine
Wurzel haben, die durch Adjunction der Wurzeln cyklischer
Gleichungen rational wird, und wenn wir also annehmen, dass
unser Satz für Gleichungen $\mu^{\text{ten}}$ Grades schon bewiesen sei, so
folgt, dass $\varphi(x, \varepsilon) = 0$ selbst und also auch ihre Gruppe metacyklisch ist.

Da aber nach \Go{\Here-s-1-158}{\S.\,158} die verschiedenen Gleichungen $\varphi = 0$,
$\varphi_1 = 0,\Br  \ldots\Br  \varphi_{m-1} = 0$ dieselbe Gruppe haben, so sind sie alle
und mithin auch $f(x) = 0$ metacyklisch.

\NFolio{1}{600}Unter der Voraussetzung also, dass der Satz IV für Gleichungen $\mu^{\text{ten}}$ Grades richtig ist, folgt seine Richtigkeit für Gleichungen $\mu m^{\text{ten}}$ Grades; und da er für Gleichungen von Primzahlgrad gilt, so ist er allgemein nachgewiesen.

\WSec{1}{177}{Einfachheit der alternirenden Gruppe.}{Einfachheit der alternirenden Gruppe.}
Wir haben früher gesehen (\Go{\Here-s-1-149}{\S.\,149}), dass, wenn wir die Coëfficienten einer Gleichung $n^{\text{ten}}$ Grades als unabhängige Variable und den Körper aller rationalen Functionen dieser Coëfficienten als Rationalitätsbereich betrachten, die Galois'sche Gruppe der Gleichung die symmetrische Gruppe ist. In der symmetrischen Gruppe ist immer ein Normaltheiler vom Index 2 enthalten, die \emph{alternirende Gruppe}, auf die sich die Gruppe der Gleichung reducirt, wenn die Quadratwurzel aus der Discriminante adjungirt wird. Bei vier Ziffern hat die alternirende Gruppe, die aus der identischen Permutation, acht dreigliedrigen Cykeln und drei Paaren von Transpositionen besteht, den Normaltheiler vom Index 3:
\[1, \quad (0,\,1)(2,\,3), \quad (0,\,2)(1,\,3), \quad (0,\,3)(1,\,2).\]

Diese Gruppe hat drei verschiedene Normaltheiler vom Index 2, von denen wir einen 1, $(0,\,1)(2,\,3)$ bevorzugen, von dem wieder die Einheitsgruppe ein Normaltheiler vom Index 2 ist. Die Gruppe der 24 Permutationen von vier Ziffern ist also metacyklisch, und darauf beruht jede Auflösungsmethode der biquadratischen Gleichung (\Go{\Here-s-1-160}{\S.\,160}, 161).

Wir wollen nun nachweisen, dass, wenn $n$ grösser als 4 ist, die alternirende Gruppe ausser der Einheitsgruppe überhaupt keine normalen Theiler hat, oder nach der früher eingeführten Bezeichnung \emph{einfach} ist. Daraus folgt dann, dass die Bedingung, die wir für die algebraische Auflösbarkeit einer Gleichung als nothwendig gefunden haben, für die Gleichungen von höherem als dem vierten Grade, deren Gruppe die symmetrische oder die alternirende ist, nicht erfüllt ist, und \emph{dass also Gleichungen von höherem als dem vierten Grade, so lange die Coëfficienten unabhängige Variable sind, nicht mehr algebraisch lösbar sind}.

\NFolio{1}{601}Der Beweis, dass die alternirende Gruppe einfach ist, lässt sich so führen:

Sei $A$ die alternirende Gruppe der Permutationen von $n$ Ziffern $0, 1, 2 \ldots n-1$ und $Q$ ein normaler Theiler von $A$. Wir haben im \Go{\Here-s-1-153}{\S.\,153}, 6. und \Go{\Here-s-1-154}{\S.\,154}, 6. gesehen, dass sich alle Permutationen von $A$ aus dreigliedrigen Cyklen zusammmensetzen\Sic{1x141} lassen, und dass man, wenn $\varkappa$ und $\pi$ irgend welche Permutationen sind, die transformirte Permutation zu $\varkappa$, $\pi^{-1}\varkappa\pi$ erhält, wenn man in den Cyklen von $\varkappa$ die Vertauschungen $\pi$ vornimmt. Ist nun $\varkappa$ ein dreigliedriger Cyklus, etwa $(0,\,1,\,2)$, so kann man $\pi$ aus $A$ so wählen, dass $\pi^{-1}\varkappa\pi$ jeden beliebigen dreigliedrigen Cyklus der $n$ Ziffern darstellt; denn man kann in
\[\pi = \begin{pmatrix} 0,\,1,\,2,\,3 \ldots n-1 \\ a_0,\,a_1,\,a_2,\,a_3 \ldots a_{n-1} \end{pmatrix}\]
die drei ersten Ziffern $a_0, a_1, a_2$ beliebig wählen, und, wenn es nöthig ist, damit $\pi$ zu $A$ gehöre, noch $a_1$ und $a_2$ vertauschen. Dadurch geht aus $\varkappa$ einer der beiden Cyklen $(a_0,\,a_1,\,a_2)$, $(a_0,\,a_2,\,a_1)$ hervor, von denen jeder die zweite Potenz des anderen ist. Wenn nun $Q$ ein Normaltheiler von $A$ ist, und $\varkappa$ eine Permutation aus $Q$, so ist $\pi^{-1}\varkappa\pi$ auch in $Q$ enthalten, wenn $\pi$ in $A$ enthalten ist, und daraus folgt, dass, wenn in $Q$ ein dreigliedriger Cyklus vorkommt, $Q$ mit $A$ identisch ist.

Unser Beweis beruht nun darauf, dass, wenn $\varkappa$ irgend eine Permutation in $Q$ ist, auch $\pi^{-1}\varkappa\pi$ und folglich auch
\Weq{}{1}{\lambda = \varkappa^{-1}\pi^{-1}\varkappa\pi}
in $Q$ vorkommen muss, und es ist dann zu zeigen, dass man, wenn $\varkappa$ irgend eine nicht identische Permutation ist, $\pi$ immer so aus $A$ wählen kann, dass die Permutation $\lambda$ ein dreigliedriger Cyklus, und folglich $Q$ mit $A$ identisch wird.

Wir nehmen zu diesem Zwecke sowohl $\varkappa$ als $\pi$ in ihre Cykeln zerlegt an und bemerken, dass man bei der Bildung von $\lambda$ solche Cykeln von $\varkappa$ gar nicht zu berücksichtigen braucht, deren Ziffern durch $\pi$ ungeändert bleiben, weil sie sich in $\varkappa^{-1}$ und $\varkappa$ gegenseitig aufheben. Wir müssen nun die verschiedenen möglichen Formen von $\varkappa$ einzeln betrachten.

1. Es enthalte $\varkappa$ einen Cyklus von mehr als drei Ziffern etwa $(1,\,2,\,3 \ldots m)$, wir nehmen $\pi = (1,\,2,\,3)$ an und erhalten
\[\lambda = \varkappa^{-1}\pi^{-1}\varkappa\pi = (1,\,m,\,m-1 \ldots 2)(2,\,3,\,1,\,4 \ldots m) = (1,\,2,\,4)\]

\NFolio{1}{602}In $Q$ kommt also ein dreigliedriger Cyklus vor.

2. Es enthalte $\varkappa$ zwei dreigliedrige Cyklen $(1,\,2,\,3)(4,\,5,\,6)$. Wir nehmen $\pi = (1,\,3,\,4)$ an und erhalten
\[\lambda = (1,\,3,\,2)(4,\,6,\,5)(3,\,2,\,4)(1,\,5,\,6) = (1,\,2,\,5,\,3,\,4).\]

Diese Permutation $\lambda$, die in $Q$ enthalten ist, fällt aber unter den Fall 1.

3. Es enthalte $\varkappa$ einen dreigliedrigen und einen zweigliedrigen Cyklus $(1,\,2,\,3)(4,\,5)$. (Dass in $\varkappa$, wenn es zu $A$ gehört, noch ein zweiter Cyclus von gerader Gliederzahl vorkommen muss, ist hier gleichgültig). Für $\pi = (1,\,2,\,4)$ ergiebt sich
\[\lambda = (1,\,3,\,2)(4,\,5)(2,\,4,\,3)(1,\,5) = (1,\,2,\,5,\,3,\,4),\]
was wieder unter den Fall 1. fällt.

4. Es enthalte $\varkappa$ drei Transpositionen, $(1,\,2)(3,\,4)(5,\,6)$. Für $\pi = (1,\,3,\,5)$ folgt
\[\lambda = (1,\,2)(3,\,4)(5,\,6)(3,\,2)(5,\,4)(1,\,6) = (1,\,3,\,5)(2,\,6,\,4),\]
was unter den Fall 2. fällt.

5. Es enthalte $\varkappa$ zwei Transpositionen und ein unverändertes Element $(1,\,2)(3,\,4)(5)$. Man setzt $\pi = (1,\,2,\,5)$ und erhält
\[\lambda = (1,\,2)(3,\,4)(5)(2,\,5)(3,\,4)(1) = (1,\,5,\,2).\]

Damit sind alle Fälle erschöpft, wenn $n > 4$ ist. Für $n = 4$ bleibt der eine Fall noch übrig, dass $\varkappa$ aus zwei Transpositionen besteht, der eben das besondere Verhalten bei $n = 4$ herbeiführt, wodurch die algebraische Auflösung der Gleichung $4^{\text{ten}}$ Grades ermöglicht wird\footnote{Der erste vollständige Beweis, dass die allgemeine Gleichung von höherem als dem $4^{\text{ten}}$ Grade durch Radicale nicht lösbar ist, rührt von Abel her (Crelle's Journal, Bd I, 1826). Ueber die älteren Beweisversuche von Ruffini (1799 bis 1806) und ihr Verhältniss zum Abel'schen Beweis vergleiche man die Abhandlung von Burkhardt, \dito{}Die Anfänge der Gruppentheorie und Paolo Ruffini\dito{} (Abhandlungen zur Geschichte der Mathematik VI. Supplement zu Schlömilch's Zeitschrift. Leipzig 1892).}.

Es folgt aus diesem Satze weiter, dass die symmetrische Gruppe keine anderen normalen Theiler hat, als sich selbst, die alternirende Gruppe und die Einheitsgruppe. Denn ist $S$ die symmetrische, $A$ die alternirende Gruppe und $Q$ ein normaler Theiler von $S$, so ist der grösste gemeinschaftliche Theiler $Q'$ von $A$ und $Q$ ein normaler Theiler von $A$, ist also gleich $A$ oder gleich 1.

\NFolio{1}{603}Ist $Q'$ gleich $A$, so ist $Q$ entweder auch gleich $A$ oder gleich $S$. Ist $Q'$ aber $=1$, so enthält $Q$ ausser der Einheit keine Permutation der ersten Art. Sind also $\varkappa$ und $\lambda$ zwei verschiedene und von der Einheit verschiedene Permutationen von $Q$, so müssen $\varkappa^2$ und $\varkappa\lambda$ als von der ersten Art $=1$ sein, d.\,h. $\lambda$ muss $=\varkappa$ sein. Es kann also $Q$ höchstens eine von der identischen verschiedene Permutation $\varkappa$ enthalten. Da aber $Q$ ein Normaltheiler von $S$ sein soll, so muss für jede Permutation $\pi$ aus der symmetrischen Gruppe $\pi^{-1}\varkappa\pi = \varkappa$ sein, d.\,h. $\varkappa$ darf sich nicht ändern, wenn in seinen Cyklen irgend eine Permutation ausgeführt wird. Dies ist aber nur dann möglich, wenn überhaupt nur zwei Ziffern 1, 2 vorhanden sind und $\varkappa = (1,\,2)$ ist. Dann aber ist $1, (1,\,2)$ die ganze Gruppe $S$.

\WSec{1}{178}{Nicht metacyklische Gleichungen im Körper der rationalen Zahlen.}{Nicht metacyklische Gleichungen im Körper der rationalen Zahlen.}
Durch den Satz des vorigen Paragraphen ist der Nachweis geführt, dass eine Gleichung $n^{\text{ten}}$ Grades, wenn $n$ grösser als 4 ist, nicht mehr algebraisch gelöst werden kann, wenn die Coëfficienten als unabhängige Veränderliche betrachtet werden. Von grösserem Interesse noch ist aber die Frage, ob es in dem Körper der rationalen Zahlen Gleichungen $n^{\text{ten}}$ Grades giebt, die nicht algebraisch lösbar sind. Die Frage lässt sich noch etwas allgemeiner stellen, nämlich so, ob es ganzzahlige Gleichungen giebt, deren Gruppe die symmetrische Gruppe ist, die also nach einer früher erklärten Ausdrucksweise keinen Affect haben.

Bildet man die Galois'sche Resolvente $G(t)=0$ vom Grade $\Pi(n)$ einer allgemeinen Gleichung $n^{\text{ten}}$ Grades $f(x)=0$ mit unbestimmten Coëfficienten $a$, so ist $G(t)$ eine ganze Function der Veränderlichen $t$ und $a$, welche sich nicht in Factoren zerlegen lässt, die wieder rationale Functionen von $t$ und $a$ sind. Substituirt man für die Variablen $a$ Grössen irgend eines Körpers $\Omega$, und wird dann $G(t)$ in diesem Körper reducibel, so hat die Gleichung $f(x)=0$ im Rationalitätsbereich $\Omega$ einen Affect. Unsere Frage kommt also darauf hinaus, ob man in $G(t)$ für die Variablen $a$ solche rationale Zahlen setzen kann, dass $G(t)$ im Körper der rationalen Zahlen irreducibel bleibt.

\NFolio{1}{604}Diese Frage hat eine ganz allgemeine Beantwortung gefunden in einer Abhandlung von Hilbert\footnote{Ueber die Irreducibilität ganzer rationaler Functionen mit ganzzahligen Coëfficienten. Journal für Mathematik, Bd.~110.}, wo der allgemeine Satz bewiesen ist, dass man in einer irreduciblen Function beliebig vieler Variablen für einen beliebigen Theil der Variablen solche rationale Zahlen setzen kann, dass eine irreducible Function der übrigen Variablen entsteht. Auf diesen allgemeinen Satz können wir hier nicht eingehen.

Wir werden aber die gestellte Frage viel einfacher, wenn auch bei Weitem nicht so allgemein beantworten, indem wir zeigen, dass sich für jeden Primzahlgrad Gleichungen ohne Affect finden lassen.

Wir haben in \Go{\Here-s-1-153}{\S.\,153}, 9. bewiesen, dass eine transitive Permutationsgruppe von $n$ Ziffern, die nicht die symmetrische Gruppe ist, wenn $n$ eine Primzahl ist, keine einzelne Transposition enthalten kann.

Unter einer Gleichung mit einem Affect haben wir eine solche verstanden, deren Gruppe nicht die symmetrische ist. Hat also die irreducible Gleichung $f(x) = 0$ einen Affect und ist ihr Grad eine Primzahl, so muss ihre Gruppe $P$ transitiv sein, und sie kann keine Transposition zweier Wurzeln enthalten. Wenn wir also irgend $n - 2$ der Wurzeln dem Rationalitätsbereich adjungiren, so muss sie sich auf die Einheitsgruppe reduciren, da ja ausserdem nur noch die Vertauschung der beiden letzten Wurzeln übrig bleiben könnte, die in $P$ nicht vorkommt. Daraus folgt also, dass die beiden letzten Wurzeln in dem erweiterten Körper $\Omega$ enthalten sind, oder der Satz:

1. \emph{Wenn eine irreducible Gleichung, deren Grad $n$ eine Primzahl ist, einen Affect hat, so können zwei beliebige von ihren Wurzeln rational durch die übrigen ausgedrückt werden}.

Daraus folgt als Corollar:

2. \emph{Wenn der Körper $\Omega$ nur reelle Zahlen enthält, so kann eine irreducible Gleichung von Primzahlgrad $n$ mit einem Affect in $\Omega$ nicht zwei imaginäre und $n - 2$ reelle Wurzeln haben.}

Nun giebt es aber unzählige Gleichungen von jedem beliebigen
\NFolio{1}{605}Grade $n$, mit reellen Coëfficienten, die zwei conjugirt imaginäre und $n - 2$ reelle Wurzeln haben; man kann ja in
\[f(x) = (x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n)\]
\[\Tight = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n\]
$\alpha_1, \alpha_2$ beliebig conjugirt imaginär und die übrigen $\alpha$ reell annehmen. Die Anzahl der reellen und imaginären Wurzeln von $f(x)$ ändert sich aber nicht, wenn die Coëfficienten innerhalb gewisser endlicher Grenzen stetig verändert werden (vergl. den siebenten Abschnitt), und folglich giebt es auch solche Gleichungen, deren Coëfficienten rationale Zahlen sind, da man in beliebiger Nähe von irgend welchen gegebenen reellen Zahlen immer rationale Zahlen finden kann.

Es ist also nur noch nachzuweisen, dass man diese rationalen Coëfficienten so wählen kann, dass $f(x)$ irreducibel wird. Dies ergiebt sich aber aus folgendem Satze:

3. \emph{Ist $p$ eine Primzahl, $c_0, c_1, c_2 \ldots c_n$ eine Reihe ganzer Zahlen, von denen $c_0$ durch $p$ nicht theilbar, $c_1, c_2 \ldots c_n$ durch $p$ theilbar, aber $c_n$ nicht durch $p^2$ theilbar ist, so ist die Function}
\[\varphi(x) = c_0 x^n + c_1 x^{n-1} + \cdots + c_n\]
\emph{irreducibel.}

Denn wenn $\varphi(x)$ in zwei Factoren mit rationalen Coëfficienten zerfällt, so können (nach \Go{\Here-s-1-2}{\S.\,2}) die Factoren auch ganzzahlig angenommen werden. Sei also
\[\varphi(x) = (\alpha_0 x^h + \alpha_1 x^{h-1} + \cdots + \alpha_h)(\beta_0 x^k + \beta_1 x^{k-1} + \cdots + \beta_k),\]
$h$ und $k$ beide grösser als Null und ihre Summe gleich $n$.

Da $\alpha_h \beta_k = c_n$ ist, so muss einer der beiden Factoren $\alpha_h, \beta_k$ durch $p$ theilbar sein, der andere nicht. Es möge $\beta_k$ durch $p$ theilbar, $\alpha_h$ nicht theilbar sein, und da nicht alle $\beta$ durch $p$ theilbar sein können, weil sonst auch $c_0$ durch $p$ theilbar wäre, so sei $\beta_\nu$ nicht durch $p$ theilbar, $\beta_{\nu+1},\Br  \beta_{\nu+2} \ldots\Br  \beta_k$ durch $p$ theilbar. Der Coëfficient von $x^{k-\nu}$ in dem Product der beiden Factoren ist dann $\alpha_h \beta_\nu + \alpha_{h-1}\beta_{\nu+1} + \cdots$, also durch $p$ nicht theilbar. Es müsste also $k - \nu = n$ sein, was nicht möglich ist, da schon $k < n$ sein muss.

Setzt man also für die Coëfficienten von $f(x)$:
\[a_1 = \frac{c_1}{c_0}, \quad a_2 = \frac{c_2}{c_0} \cdots a_n = \frac{c_n}{c_0},\]
\NFolio{1}{606}so ist $f(x)$ irreducibel, und man hat in der Wahl der ganzen Zahlen $c$ noch Freiheit genug, um die rationalen Brüche $a_1, a_2 \ldots a_n$ einem beliebig gegebenen Werthsystem beliebig nahe zu bringen.

Damit ist aber der Satz bewiesen:

4. \emph{Es giebt von jedem beliebigen Primzahlgrade unendlich viele Gleichungen mit rationalen Coëfficienten ohne Affect.}

Der Beweis, der hier geführt ist, zeigt, dass solche affectfreie Gleichungen gefunden werden können, deren Coëfficienten ein endliches Gebiet überall dicht erfüllen, das Gebiet nämlich, in dem die reellen Coëfficienten der Gleichungen mit nur zwei
conjugirt imaginären Wurzeln liegen. Der Beweis ist also, abgesehen davon, dass er sich nur auf Primzahlgrade beschränkt, auch insofern nicht erschöpfend, als er uns keinen Aufschluss giebt über die übrigen Gebiete, in denen aller Wahrscheinlichkeit nach die Sache sich ebenso verhält.

\WSec{1}{179}{Auflösung durch reelle Radicale.}{Auflösung durch reelle Radicale.}
Bei der Auflösung der cubischen Gleichungen mit reellen Coëfficienten hat man von Alters her die zwei Fälle unterschieden, in denen die Discriminante negativ oder positiv ist. Im zweiten Falle hat man, obwohl die Gleichung dann gerade drei reelle Wurzeln hat, bei der Anwendung der Cardanischen Formel die dritte Wurzel aus einem imaginären Ausdruck zu ziehen, und der Versuch, die Wurzeln in reeller Form darzustellen, führt immer wieder auf eine cubische Gleichung von derselben Beschaffenheit. Darum hat man diesen Fall den \emph{casus irreducibilis} genannt. Die cubischen Gleichungen des casus irreducibilis sind ein specieller Fall der \emph{cyklischen Gleichungen mit reellen Wurzeln}, die wir im \Go{\Here-s-1-165}{\S.\,165} kennen gelernt haben, bei deren Lösung gleichfalls Wurzeln aus imaginären Grössen, oder was auf dasselbe hinauskommt, Winkeltheilungen, vorkommen. Dass diese Wurzeln aus imaginären Grössen oder Winkeltheilungen auf keine Weise zu vermeiden sind, können wir jetzt beweisen.\footnote{Vgl. Hölder, Mathematische Annalen, Bd.~38; Kneser, ebendas., Bd.~41.}

\NFolio{1}{607}Wir setzen einen \emph{reellen Rationalitätsbereich} $\Omega$ voraus,
und nehmen in ihm eine Normalgleichung $g(t) = 0$ an,
d.\,h. eine irreducible Gleichung, deren Wurzeln alle rational
durch eine beliebige von ihnen, $\varrho$, ausdrückbar sind. Wenn eine
von den Wurzeln reell ist, so müssen auch alle anderen reell
sein, und $g(t)$ hat also entweder lauter reelle oder lauter paarweise
conjugirte imaginäre Wurzeln. $g(t) = 0$ kann die Galois'sche
Resolvente irgend einer gegebenen, sei es irreduciblen, sei es
reduciblen Gleichung $F(x) = 0$ sein, und wenn also $g(t)$ nur
reelle Wurzeln hat, so kann auch $F(x)$ nur relle\Sic{1x142} Wurzeln haben,
weil die Wurzeln von $F(x)$ rational durch eine Wurzel von $g(t)$
darstellbar sind. Wenn unter den Wurzeln von $F(x)$ imaginäre
sind, so hat $g(t)$ nur imaginäre Wurzeln. Hat aber $F(x)$
lauter reelle Wurzeln, so sind auch die Wurzeln von $g(t)$ reell,
weil sie ja rational durch die Wurzeln von $F(x)$ ausgedrückt
werden können.

Wenn nun $g(t)$ durch Adjunction einer Wurzel $\varepsilon$ einer
irreduciblen Gleichung $\chi = 0$, \emph{deren Grad eine Primzahl ist},
reducirt wird, so sind, wie wir im \Go{\Here-s-1-157}{\S.\,157} gesehen haben, die
sämmtlichen Wurzeln von $\chi$ in $\Omega(\varrho)$ enthalten, und wenn also
$\varrho$ reell ist, so sind alle Wurzeln von $\chi$ reell.

1. \emph{Eine Normalgleichung mit reellen Wurzeln kann
also nur durch solche irreducible Gleichungen
von Primzahlgrad reducirt werden, die lauter
reelle Wurzeln haben.}

Wir fragen nun, ob eine Reduction der Normalgleichung
durch Adjunction eines reellen Radicales $\sqrt[p]{a}$ bewirkt werden
kann. Wir dürfen dabei annehmen, dass der Grad $p$ des Radicales
eine Primzahl sei, weil jedes Radical sich auf eine Reihe von
Wurzelziehungen von Primzahlgrad reduciren lässt. Auch können
wir voraussetzen, dass $a$ nicht die $p^{\text{te}}$ Potenz einer rationalen
Grösse sei, weil sonst die reelle Wurzel $\sqrt[p]{a}$ rational wäre.

Unter dieser Vorraussetzung\Sic{1x143} ist, wie wir jetzt beweisen wollen,
$x^p - a$ irreducibel. Denn bezeichnen wir einen, z.\,B. den reellen
Werth $\sqrt[p]{a}$ mit $\alpha$ und eine imaginäre $p^{\text{te}}$ Einheitswurzel mit $\varepsilon$,
so sind
\Weq{e-1-179-1}{1}{\alpha,\ \varepsilon\alpha,\ \varepsilon^2\alpha \ldots \varepsilon^{p-1}\alpha}
\NFolio{1}{608}die Wurzeln der Gleichung
\Weq{e-1-179-2}{2}{x^p - a = 0.}

Ist diese Gleichung reducibel, so ist
\Weq{}{3}{x^p - a = f_1(x) f_2(x),}
und $f_1$, $f_2$ sind Functionen in $\Omega$ von niedrigerem als dem $p^{\text{ten}}$ Grade.
Ein Theil der Wurzeln \Go{\Here-e-1-179-1}{(1)} wird auf $f_1 = 0$, ein anderer Theil auf $f_2 = 0$ fallen. Ist
also $\mu$ der Grad von $f_1$, so muss für irgend einen Exponenten $\lambda$
\[\varepsilon^\lambda \alpha^\mu = b\]
eine Grösse in $\Omega$ sein [das von $x$ unabhängige Glied in $f_1(x)$], also, wenn man
in die $p^{\text{te}}$ Potenz erhebt,
\Weq{e-1-179-4}{4}{a^\mu = b^p.}

Nun ist $0 < \mu < p$ und daher $\mu$ und $p$ relativ prim, so dass sich zwei ganze Zahlen
$h$ und $k$ aus der Gleichung
\[\mu h + p k = 1\]
bestimmen lassen. Es ist dann also nach \Go{\Here-e-1-179-4}{(4)}
\[a = a^{\mu h} a^{p k} = (b^h a^k)^p;\]
also wäre, gegen die Voraussetzung, $a$ die $p^{\text{te}}$ Potenz einer Grösse in $\Omega$.

Dieser Satz ist, wie man sieht, unabhängig von der Voraussetzung, dass $\Omega$ ein
reeller Körper sei. Nehmen wir ihn aber reell an und ist $p$ nicht gleich 2, so hat die
Gleichung \Go{\Here-e-1-179-2}{(2)} imaginäre Wurzeln, und kann nach 1. eine Normalgleichung $g(t) = 0$ nicht
reduciren. Wenn aber $p = 2$ ist, dann kann $g(t)$ nur dann durch diese Gleichung \Go{\Here-e-1-179-2}{(2)}
reducirt werden, wenn $a$ positiv und der Grad von $g(t)$ eine \emph{gerade Zahl} ist; also:

2. \emph{Eine Normalgleichung ungeraden Grades kann nicht durch Adjunction eines
reellen Radicals reducirt werden.}

Dieser Fall trifft bei dem casus irreducibilis der cubischen Gleichung zu, wenn man die
Quadratwurzel aus der Discriminante dem Rationalitätsbereich der Coëfficienten
adjungirt hat. Denn da die Discriminante positiv ist, so bleibt der Rationalitätsbereich
reell, und er bleibt auch reell, wenn man noch so viele reelle Radicale adjungirt. Soll
die Gleichung also durch reelle Radicale lösbar sein, so muss sie bei solchen
Adjunctionen endlich zerfallen, was nach 2. unmöglich ist.

\NFolio{1}{609}In demselben Falle finden sich die cyklischen und überhaupt alle irreduciblen
Abel'schen Gleichungen von ungeradem Grade, die also niemals durch reelle
Radicale lösbar sind.

Hiernach können wir z.\,B. die cubischen Gleichungen im Körper der rationalen Zahlen in
drei oder vier Arten unterscheiden, die alle in gewissen von Alters her berühmten
geometrischen Problemen auftreten. Wir sehen dabei von den reduciblen Gleichungen ab.
Der Grad der Galois'schen Gruppe muss dann immer durch 3 theilbar sein
(\Go{\Here-s-1-154}{\S.\,154}, 7.) und ist also entweder gleich 3 oder gleich 6. Die Gruppe kann also nach
\Go{\Here-s-1-157}{\S.\,157} niemals durch Adjunction von blossen Quadratwurzeln auf einen niedrigeren als
den dritten Grad reducirt werden; also kann auch die Gleichung nicht durch
Quadratwurzeln gelöst werden. Die entsprechenden geometrischen Probleme sind nicht mit
Cirkel und Lineal zu lösen.

Ist die Gruppe vom Grade 3, so haben wir eine cyklische Gleichung. Hierher gehören die
aus der Kreistheilung stammenden Gleichungen, z.\,B. die, von der die Construction des
regelmässigen Siebenecks abhängt. Die drei Wurzeln einer solchen Gleichung sind reell
und können nicht durch reelle Radicale ausgedrückt werden. Unter den cubischen
Gleichungen mit einer Gruppe $6^{\text{ten}}$ Grades sind zu unterscheiden die mit
positiver und mit negativer Discriminante.

Die ersten gehören zum casus irreducibilis und lassen sich zurückführen auf die
Gleichung, von der die Dreitheilung eines beliebigen Winkels abhängt. Zu den
Gleichungen mit negativer Discriminante gehören als specielle Fälle auch die reinen
cubischen Gleichungen $x^3 = a$, wenn $a$ keine Cubikzahl ist. Für $a = 2$ ergiebt sich
die Gleichung, von der das \emph{Delische Problem} der Würfelverdoppelung abhängt.

\WSec{1}{180}{Metacyklische Gleichungen von Primzahlgrad.}{Metacyklische Gleichungen von Primzahlgrad.}
Die allgemeinen Bedingungen, die wir im \Go{\Here-s-1-176}{\S.\,176} gefunden haben, sind noch nicht
einfach genug, um eine unmittelbare Anwendung auf die Ermittelung von metacyklischen
Gleichungen oder auf die Entscheidung über die Lösbarkeit einer vorgelegten
\NFolio{1}{610}Gleichung durch Radicale zu gestatten. Wir leiten also, zunächst unter der
Voraussetzung, dass der Grad $n$ der Gleichung eine Primzahl sei, ein anderes von
Galois zuerst aufgestelltes Kriterium her.

Es sei jetzt $f(x) = 0$ eine irreducible Gleichung vom Grade $n$ und $n$ eine Primzahl
grösser als 2. Soll $f(x)$ algebraisch lösbar sein, so muss nach \Go{\Here-s-1-176}{\S.\,176} ihre Gruppe
$P$ metacyklisch sein, d.\,h. es muss eine Kette von Gruppen
\Weq{e-1-180-1}{1}{P,\ P_1,\ P_2 \ldots P_{\mu-1},\ 1}
geben, deren jede ein Normaltheiler der nächst vorangehenden mit Primzahlindex ist.
Durch successive Adjunction von Wurzeln cyklischer Gleichungen von Primzahlgrad wird
die Gruppe der Gleichung von $P$ auf $P_1, P_2 \ldots P_{\mu-1}, 1$ reducirt.

Die Function $f(x)$ selbst kann, wie schon im \Go{\Here-s-1-176}{\S.\,176} gezeigt ist, nicht reducirt
werden, ehe die letzte Adjunction gemacht ist, worauf sie in $n$ lineare Factoren
zerfällt. Der Grad der letzten cyklischen Gleichung und mithin der Grad der vorletzten
Gruppe $P_{\mu-1}$ muss also nach \Go{\Here-s-1-158}{\S.\,158}, 3. gleich $n$ sein.

Der Grad eines Elementes einer Gruppe ist immer ein Theiler vom Grade der Gruppe und
daher kann $P_{\mu-1}$ ausser der identischen nur Permutationen von der Ordnung $n$
enthalten. Sie ist also mit der Periode $1, \pi, \pi^2 \ldots \pi^{n-1}$ eines ihrer
Elemente identisch. Daraus folgt nach \Go{\Here-s-1-153}{\S.\,153}, dass $\pi$ eine cyklische Permutation
von sämmtlichen $n$ Ziffern sein muss, und wir können die Bezeichnung der Wurzeln von
$f(x)$ so wählen, dass
\[\pi = (0,\ 1,\ 2 \ldots n-1)\]
wird. Bezeichnen wir die Wurzeln mit $x_z$, und setzen fest, dass $x_z = x_{z'}$ sein
soll, wenn $z \equiv z' \pmod{n}$ ist, so geht durch $\pi$ jedes $z$ in
$z+1$ über, durch $\pi^2$ in $z+2$ u.\,s.\,f., und wir können also sagen, dass die
Gruppe $P_{\mu-1}$ aus den Substitutionen für $z$
\Weq{e-1-180-2}{2}{(z,\ z+b), \qquad b = 0,\ 1,\ 2 \ldots n-1}
besteht. Jede irreducible metacyklische Gleichung von Primzahlgrad kann also durch
Adjunction von Radicalen in eine cyklische Gleichung verwandelt werden.

Die Substitutionen $(z, z+b)$ bilden einen speciellen Fall der allgemeineren linearen
Substitution
\Weq{e-1-180-3}{3}{(z,\ az+b),}
worin $a$ und $b$ feste Zahlen sind, die auch nach dem Modul $n$ reducirt werden
können, wo aber für $a$ der Werth 0 natürlich
\NFolio{1}{611}auszuschliessen ist, weil sonst ja durch \Go{\Here-e-1-180-3}{(3)} alle verschiedenen $z$ in dasselbe $b$
übergehen, also gar keine Permutation der Grössen $x_z$ ausgedrückt wäre. Ist aber $a$
von 0 verschieden $ \pmod{n}$, so wird durch \Go{\Here-e-1-180-3}{(3)} immer eine Permutation
dargestellt sein, weil dann nur, wenn $z \equiv z'$ ist, $az+b \equiv az'+b$ sein kann.
Wir nennen \Go{\Here-e-1-180-3}{(3)} eine Substitution für $z$, die unter den $x$ eine Permutation
hervorbringt. Die Anzahl der verschiedenen linearen Substitutionen von der Form \Go{\Here-e-1-180-3}{(3)}
ist $n(n-1)$. Ihnen entsprechen ebenso viele verschiedene Permutationen unter den $x$;
denn es kann nur dann für jedes $z$
\[az + b \equiv a'z + b' \pmod{n}\]
sein, wenn $b \equiv b'$ (aus $z = 0$ zu schliessen) und $a \equiv a'$ (aus $z = 1$ zu
schliessen).

Die Gesammtheit der Permutationen, die durch \Go{\Here-e-1-180-3}{(3)} dargestellt sind, bildet eine Gruppe;
denn es seien
\[\lambda = (z,\ az+b), \qquad \lambda' = (z,\ a'z+b')\]
zwei von diesen Permutationen, so ist
\[\lambda \lambda' =
\begin{pmatrix} x_z \\ x_{az+b} \end{pmatrix}
\begin{pmatrix} x_z \\ x_{a'z+b'} \end{pmatrix}
=
\begin{pmatrix} x_z \\ x_{a'(az+b)+b'} \end{pmatrix},\]
also
\Weq{e-1-180-4}{4}{\lambda \lambda' = \lambda'' = (z,\ aa'z + a'b + b'),}
was wieder von der Form $(z, a''z+b'')$ ist.

Die durch alle Substitutionen von der Form \Go{\Here-e-1-180-3}{(3)} gebildete Gruppe, die eine
Verallgemeinerung der cyklischen Gruppe \Go{\Here-e-1-180-2}{(2)} ist, wollen wir eine
\emph{lineare Gruppe} nennen\footnote{Kronecker nennt nur diese Gruppe
metacyklisch.}; die in ihr enthaltenen Permutationen sollen
lineare Permutationen heissen.

In der linearen Gruppe sind verschiedene Divisoren enthalten. Wir finden darunter eine
Gruppe vom Grade $n-1$, nämlich $(z, az)$, die selbst wieder Divisoren haben kann.

Die Compositionsregel \Go{\Here-e-1-180-4}{(4)} zeigt, wie wir alle Divisoren der linearen Gruppe bilden
können. Ist $\lambda = (z, az+b)$ eine lineare Substitution, so ergiebt sich nach \Go{\Here-e-1-180-4}{(4)}
durch Wiederholung für jeden Exponenten $h$
\[\lambda^h = [z,\ a^h z + (1 + a + \cdots + a^{h-1})b],\]
und für $a = 1$
\[\lambda^h = (z,\ z + hb).\]

\NFolio{1}{612}Wenn also in einer Gruppe $L$ eine Substitution $\lambda$ vorkommt, in der $a = 1$ und $b$ von Null verschieden ist, so enthält hiernach $L$ die ganze \emph{cyklische Gruppe} $(z, z + b)$ $(b = 0, 1, \ldots n - 1)$.

Ist $a$ nicht gleich 1, so setzen wir
\[1 + a + \cdots + a^{h-1} = \frac{a^h - 1}{a - 1},\]
und schliessen daraus, dass, wenn $e$ der kleinste positive Exponent ist, für den $a^e \equiv 1 \pmod{n}$ ist, $\lambda$ vom Grade $e$ ist.

Die Periode der Substitution $\lambda$ ist, wenn nicht $a = 1$ ist, eine intransitive Gruppe. Es giebt eine Ziffer $z$, die durch $\lambda$ und seine Wiederholungen nicht geändert wird, die aus der Congruenz $z \equiv az + b \pmod{n}$ bestimmt wird, und mit
\[z_0 \equiv \frac{b}{a - b} \pmod{n}
\Sic{1x144}\]
bezeichnet werden kann, wenn unter $\dfrac{\mu}{\nu} \pmod{n}$ eine ganze Zahl verstanden wird, die durch Multiplication mit dem Factor $\nu$ nach dem Modul $n$ mit $\mu$ congruent wird.

Die cyklische Gruppe $(z, z + b)$ ist transitiv und vom Grade $n$. Es lässt sich nachweisen, dass jede transitive lineare Gruppe $ \pmod{n}$ die cyklische Gruppe enthalten muss.

Es sei $g$ eine primitive Wurzel von $n$ und $\alpha$ der Index von $a$, d.\,h. $g^\alpha \equiv a \pmod{n}$ (\Go{\Here-s-1-136}{\S.\,136}). Der Kürze wegen nennen wir für den Augenblick $\alpha$ zugleich den \emph{Index der Substitution} $\lambda = (z, az + b)$. Der Index kann kleiner als $n - 1$ und gleich oder grösser als Null angenommen werden. Ist er gleich Null, so ist $\lambda$ entweder die identische Substitution, oder sie gehört der cyklischen Gruppe an. Nach \Go{\Here-e-1-180-4}{(4)} gilt die Regel, dass der Index einer zusammengesetzten Substitution gleich der Summe der Indices der Componenten ist.

Daraus folgt, dass alle Indices der Substitutionen einer linearen Gruppe $L$ Vielfache des kleinsten positiven unter ihnen sind, und dass folglich, wenn $\alpha_0$ dieser kleinste positive Index ist und $a^{\alpha_0} = a_0$\Sic{1x145} gesetzt wird, alle Substitutionen von $L$ in der Form
\[\lambda = (z, a_0^h z + b)\]
dargestellt werden können, worin $a_0$ festgehalten wird, und nur $h$ und $b$ gewisse Zahlenreihen durchlaufen.

Eine Substitution von der Form $\lambda_0 = (z, a_0 z + b_0)$ muss in der Gruppe $L$ vorkommen.

\NFolio{1}{613}Bilden wir nun nach \Go{\Here-e-1-180-4}{(4)} die Zusammensetzung
\[\lambda \lambda_0^{-h} = \left(z,\, z + a_0^{-h} b + \frac{a_0^{-h} - 1}{a_0 - 1} b_0\right),\]
so erhalten wir dann und nur dann die identische Substitution, wenn
\[\frac{b_0}{a_0 - 1} \equiv \frac{b}{a_0^h - 1} \pmod{n}.\]

Wenn diese Congruenz für \emph{alle} Substitutionen $\lambda$ von $L$ erfüllt ist, so bleibt das Element $\dfrac{b_0}{a_0 - 1}$\Sic{1x146} durch die ganze Gruppe ungeändert, und $L$ ist intransitiv. Folglich giebt es in einer transitiven Gruppe $L$ immer ein Element $\lambda$, für das $\lambda \lambda_0^{-h}$ nicht die identische Substitution ist, obwohl der Index Null ist, und $L$ enthält also die ganze cyklische Gruppe.

Bildet man die verschiedenen Potenzen von $\lambda_0$, so ergiebt sich, dass der Exponent $h$ in den Substitutionen $\lambda$ der Gruppe $L$ jeden Werth annehmen kann. Ist $e$ der kleinste positive Exponent, der der Bedingung $a_0^e \equiv 1 \pmod{n}$ genügt, so kommen also die Werthe $h = 0, 1, 2 \ldots e - 1$ vor, und darin ist $e$ ein Theiler von $n - 1$. Aus der zusammengesetzten Substitution
\[(z, a_0^h z + b)(z, z + 1) = (z, a_0^h z + b + 1),\]
die ja auch in $L$ vorkommen muss, sieht man weiter, dass mit jedem Werth von $h$ jeder der Werthe $b = 0, 1, 2, \ldots n - 1$ verbunden vorkommt, und die ganze Gruppe $L$ besteht daher aus den Substitutionen
\Weq{e-1-180-5}{5}{\lambda = (z, a_0^h z + b), \quad \begin{array}{l} h = 0, 1 \ldots e - 1 \\ b = 0, 1 \ldots n - 1, \end{array}}
und ist vom Grade $en$. Umgekehrt bildet jedes System von Substitutionen dieser Form eine Gruppe.

Von den linearen Gruppen gilt nun der folgende Satz:

I. \emph{Ist eine transitive lineare Gruppe $L$ Normaltheiler einer anderen Permutationsgruppe $P$ derselben $n$ Ziffern, so ist auch $P$ eine lineare Gruppe.}

Der Satz lässt sich so beweisen:

Wenn $\pi$ eine beliebige Permutation ist:
\[\pi = \begin{pmatrix} 0, & 1, & 2 \ldots n - 1 \\ a_0, & a_1, & a_2 \ldots a_{n-1} \end{pmatrix},\]
\NFolio{1}{614}die auch durch $(z, a_z)$ dargestellt werden kann, so kann man eine ganze Function $\varphi(z)$ von $z$ mit rationalen Coëfficienten, deren Grad nicht höher als $n - 1$ ist, so bestimmen, dass $a_z = \varphi(z)$ gesetzt werden kann. Man braucht nur die $n$ Coëfficienten in $\varphi(z)$ aus den $n$ linearen Gleichungen
\[a_0 = \varphi(0), \quad a_1 = \varphi(1), \ldots a_{n-1} = \varphi(n - 1)\]
zu bestimmen. Man kann dazu die im \Go{\Here-s-1-29}{\S.\,29} abgeleitete Lagrange'sche Interpolationsformel verwenden, der man aber noch eine einfachere Gestalt geben kann, da es hier nur auf Congruenzen nach dem Modul $n$ ankommt. Setzt man nämlich
\[\psi(z) = z(z - 1)(z - 2) \ldots (z - n + 1),\]
so giebt die erwähnte Interpolationsformel
\[\varphi(z) = \psi(z)\left(\frac{a_0}{\psi'(0) z} + \frac{a_1}{\psi'(1)(z - 1)} + \cdots + \frac{a_{n-1}}{\psi'(n-1)(z - n + 1)}\right).\]

Nun ist, wie wir im \Go{\Here-s-1-136}{\S.\,136} gesehen haben, die Congruenz
\[\psi(z) \equiv z^n - z \pmod{n}\]
identisch; also ist auch
\[\psi'(z) \equiv n z^{n-1} - 1 \equiv -1 \pmod{n},\]
und daher können wir $\varphi(z)$ mit ganzzahligen Coëfficienten so darstellen:
\Weq{}{6}{\varphi(z) \equiv -a_0 \frac{\psi(z)}{z} - a_1 \frac{\psi(z)}{z - 1} - \cdots - a_{n-1}\frac{\psi(z)}{z - n + 1} \pmod{n}.}

Wenn, wie in unserer Aufgabe, die Zahlen $a_0, a_1 \ldots a_{n-1}$, von der Ordnung abgesehen, mit den Zahlen $0, 1, 2 \ldots n - 1$ übereinstimmen, so ist, wenn $n > 2$ ist, $a_0 + a_1 + \cdots + a_{n-1} \equiv 0 \pmod{n}$ und also $\varphi(z)$ höchstens vom Grade $n - 2$, was aber für unseren Beweis nicht von Bedeutung ist.

Hiernach lässt sich also jede beliebige Permutation $\pi$ durch eine Substitution $[z, \varphi(z)]$ darstellen.

Ist nun $L$ eine transitive lineare Gruppe und zugleich Normaltheiler von einer anderen Gruppe $P$, ist $\lambda$ eine beliebige Permutation von $L$, $\pi$ eine gleichfalls beliebige Permutation von $P$, so ist $\pi^{-1}\lambda\pi = \lambda'$ in $L$ enthalten, und $\lambda\pi = \pi\lambda'$. Setzen wir nach dem, was eben bewiesen ist, $\pi = [z, \varphi(z)]$ und wählen für $\lambda$ die cyklische Substitution $(z, z + 1)$, die nach der Voraussetzung der Transitivität in $L$ vorkommt, so muss sich $a'$ und $a$ so bestimmen lassen, dass
\[(z, z + 1)[z, \varphi(z)] = [z, \varphi(z)](z, a'z + a),\]
\NFolio{1}{615}oder, wenn man die Zusammensetzung ausführt,
\Weq{e-1-180-7}{7}{\varphi(z + 1) \equiv a' \varphi(z) + a \pmod{n}}
für jedes ganzzahlige $z$. Da $\varphi(z)$ den Grad $n$ nicht erreicht, so müssen (\Go{\Here-s-1-136}{\S.\,136}) in \Go{\Here-e-1-180-7}{(7)} die Coëfficienten der einzelnen Potenzen von $z$ auf beiden Seiten congruent sein, und aus der Vergleichung der Coëfficienten der höchsten Potenzen von $z$ ergiebt sich $a' \equiv 1 \pmod{n}$, also
\[\varphi(z + 1) \equiv \varphi(z) + a \pmod{n}.\]

Setzt man hier $z + 1, z + 2 \ldots z + h - 1$ für $z$, so folgt
\[\varphi(z + h) = \varphi(z) + ah,\]
wo $h$ mit jeder beliebigen ganzen Zahl nach dem Modul $n$ congruent sein kann. Darin kann man nun $z = 0$ setzen und erhält, wenn man wieder $z$ für $h$ schreibt und $\varphi(0) = b$ setzt,
\Weq{}{8}{\varphi(z) = az + b.}

Es besteht also die Gruppe $P$ aus lauter linearen Permutationen und unser Satz ist bewiesen.

Wir fügen noch die Bemerkung hinzu, die sich unmittelbar aus dem Anblick der Formeln ergiebt, dass die \emph{cyklische Gruppe ein normaler Theiler einer jeden linearen Gruppe ist, in der sie überhaupt enthalten ist}.

Wenn wir von dem bewiesenen Satze die Anwendung auf die Gruppe der metacyklischen Gleichung machen, so erhalten wir den Satz von Galois:

II. \emph{Die Gruppe einer metacyklischen Gleichung von Primzahlgrad ist linear.}

Denn kehren wir zu der Kette der Gruppen \Go{\Here-e-1-180-1}{(1)} zurück, so haben wir gesehen, dass $P_{\mu - 1}$ die cyklische Gruppe ist. Ist $P_{\mu - 1}$ nicht mit $P$ identisch, so ist $P_{\mu - 1}$ ein Normaltheiler von $P_{\mu - 2}$ und also $P_{\mu - 2}$ linear. $P_{\mu - 2}$ ist wieder Normaltheiler von $P_{\mu - 3}$, also ist auch $P_{\mu - 3}$ linear u.\,s.\,f., bis wir zu dem Schluss gelangen, dass auch $P$ selbst linear sein muss. Zugleich ergiebt sich, dass $P_{\mu - 1}$ Normaltheiler aller vorangehenden Gruppen, also auch von $P$ selbst ist.

Es gilt auch der umgekehrte Satz:

III. \emph{Jede irreducible Gleichung von Primzahlgrad, deren Gruppe linear ist, ist metacyklisch.}

Um ihn zu beweisen, genügt es, zu zeigen, dass jede transitive lineare Gruppe $L$ einen Normaltheiler $L'$ hat, dessen Index
\NFolio{1}{616}eine Primzahl und der selbst, wenn er nicht die Einheitsgruppe
ist, eine transitive lineare Gruppe ist.

Dies zeigt aber unmittelbar die Darstellung der Substitutionen der Gruppe $L$ durch die Formel \Go{\Here-e-1-180-5}{(5)}.

Wenn darin $e=1$ ist, so ist $L$ die cyklische Gruppe vom Grade $n$ mit dem Normaltheiler 1. Ist aber $e>1$, so sei $p$ eine in $e$ aufgehende Primzahl und $e=pe'$. Die lineare Gruppe $L'$ vom Grade $ne'$, die aus den Substitutionen besteht:
\[\lambda' = (z, a_0^{ph} z + b), \quad
\begin{aligned}
h &= 0, 1, 2 \ldots e'-1\\
b &= 0, 1, 2 \ldots n-1,
\end{aligned}\]
ist gewiss ein Theiler von $L$ vom Index $p$. Er ist aber auch normal, wie man aus der Compositionsregel \Go{\Here-e-1-180-4}{(4)} ohne Mühe erkennt.

Die Begriffe der transitiven linearen und der metacyklischen Gruppen decken sich also bei den Gleichungen von Primzahlgrad vollständig, und wir können daher auch in der Folge beide Ausdrücke synonym gebrauchen.

Wenn wir von einer Gruppe $P$ zu einer conjugirten Gruppe $P' = \pi^{-1}P\pi$ übergehen wollen, so geschieht dieser Uebergang dadurch, dass bei allen Permutationen von $P$ in den Cykeln die Vertauschung $\pi$ vorgenommen wird. $P'$ wird also mit $P$ bis auf die Bezeichnung der Wurzeln übereinstimmen, und ist daher, wenn $P$ linear ist, auch als linear zu bezeichnen, wenn auch eine Aenderung in der Numerirung der Wurzeln nöthig ist, um sie durch lineare Substitutionen darzustellen.

Zur Vereinfachung der Anwendung bemerke man noch, dass man die \emph{volle lineare Gruppe} durch Wiederholung und Zusammensetzung der beiden Substitutionen
\Weq{e-1-180-9}{9}{s = (z, z+1), \quad t = (z, gz),}
und jeden Theiler $L$ der vollen linearen Gruppe ebenso aus
\Weq{e-1-180-10}{10}{s = (z, z+1), \quad t^{\alpha_0} = (z, a_0 z)}
ableiten kann. Man nennt daher die beiden Substitutionen \Go{\Here-e-1-180-9}{(9)} oder \Go{\Here-e-1-180-10}{(10)} die \emph{erzeugenden Substitutionen dieser Gruppen}.

Setzen wir $a_0 = g^2$, so erhalten wir eine häufig vorkommende lineare Gruppe $(z, az+b)$, in der $a$ nur die quadratischen Reste von $n$ durchläuft, die von Kronecker die \emph{halbmetacyklische Gruppe} genannt worden ist.

Diese Darstellung durch die erzeugenden Substitutionen gestattet einen einfachen Schluss auf die Beziehung der metacyklischen
\NFolio{1}{617}Gruppen zu der symmetrischen und der alternirenden Gruppe.

Die aus $s$ hervorgehende Permutation besteht aus einem einzigen Cyklus mit einer ungeraden Gliederzahl $(0, 1, 2 \ldots n-1)$ und gehört daher zu der alternirenden Gruppe. Die Substitution $t$ lässt den Index 0 ungeändert und liefert für die übrigen Ziffern wieder einen einzigen Cyklus. Denn durch $t$ geht 1 in $g$, $g$ in $g^2$, $g^2$ in $g^3$ etc. über und da die Potenzen $1, g, g^2 \ldots g^{n-2}$, von der Reihenfolge abgesehen, mit den Ziffern $1, 2 \ldots n-1$ übereinstimmen, so entspricht $t$ dem Cyklus $(1, g, g^2 \ldots g^{n-2})$, der aus einer geraden Gliederzahl besteht und folglich zu den Permutationen zweiter Art gehört, also nicht in der alternirenden Gruppe enthalten ist. Dagegen ist $t^2$ wieder darin enthalten.
Daraus ergiebt sich das Resultat:

IV. \emph{Die volle metacyklische Gruppe ist kein Theiler der alternirenden Gruppe. Der grösste gemeinschaftliche Theiler beider Gruppen ist die halbmetacyklische Gruppe.}

Jeder transitive Theiler der metacyklischen Gruppe ist selbst metacyklisch.

Man kann der Bedingung für die metacyklischen Gleichungen verschiedene Formen geben, die sich aus dem Bisherigen ableiten lassen.

Die volle lineare Gruppe ist als Theiler vom Index $\nu = 1\cdot 2\cdot 3 \ldots (n-2)$ in der symmetrischen Gruppe enthalten. Eine zu der vollen linearen Gruppe gehörige Function $y$ der $n$ Variablen $x_0, x_1 \ldots x_{n-1}$, die wir eine \emph{metacyklische Function} nennen können, genügt daher einer Resolvente $F(y)=0$ vom Grade $\nu$, deren Coëfficienten symmetrische Functionen der $x$ sind.

Substituirt man nun für $x$ die Wurzeln einer metacyklischen Gleichung $f(x)=0$, so wird $y$ rational.

Wenn umgekehrt die Function $y$ durch die Substitution der Wurzeln einer irreduciblen Gleichung $f(x)=0$ für die $x$ rational wird, während $F'(y)$ von Null verschieden bleibt, so ist $f(x)$ metacyklisch; denn dann ist die Gruppe von $f(x)=0$ gewiss ein Theiler der vollen metacyklischen Gruppe, und also, da $f(x)$ irreducibel ist, selbst metacyklisch. Es genügt aber auch für die algebraische Auflösbarkeit von $f(x)=0$, wenn die Resolvente $F(y)=0$ nur überhaupt eine rationale Wurzel hat, die
\NFolio{1}{618}nicht Doppelwurzel ist. Denn die verschiedenen Wurzeln dieser Resolvente gehören zu conjugirten Gruppen, und wenn daher eine von diesen Wurzeln rational ist, so ist eine der conjugirten Gruppen metacyklisch. Wir haben also den Satz:

V. \emph{Die nothwendige und hinreichende Bedingung für die Lösbarkeit der Gleichung $f(x)=0$ durch Radicale ist die, dass die Resolvente $\nu^{\text{ten}}$ Grades $F(y)=0$, die man durch passende Wahl der Function $y$ so eingerichtet hat, dass sie keine Doppelwurzeln erhält, eine rationale Wurzel hat.}

Eine andere Form dieser Bedingung ergiebt sich auf folgende Weise.

Unter den Permutationen einer linearen Gruppe ist nur die identische, die irgend zwei Ziffern ungeändert lässt. Denn wenn $(z, az+b)$ zwei Ziffern nicht ändert, so muss die Congruenz $az+b \equiv z \pmod{n}$ zwei verschiedene Lösungen haben. Das ist aber nur möglich, wenn $a \equiv 1$, $b \equiv 0 \pmod{n}$ ist.

Ist also die Gruppe $P$ von $f(x)$ metacyklisch, so reducirt sie sich durch Adjunction von zwei beliebigen Wurzeln auf die Einheit, und folglich sind alle Wurzeln rational durch zwei beliebige unter ihnen ausdrückbar. Also:

VI. \emph{Ist eine irreducible Gleichung von Primzahlgrad metacyklisch, so sind alle Wurzeln rational durch zwei beliebige unter ihnen ausdrückbar.}

Aber dieser Satz gilt auch umgekehrt, was wir folgendermaassen einfach beweisen können.

Es habe eine irreducible Gleichung vom Primzahlgrad $n$ die Eigenschaft, dass alle Wurzeln rational durch zwei beliebige unter ihnen ausdrückbar sind. Ist etwa $x_\nu = \psi(x_0, x_1)$ eine solche Darstellung, so können auf diese Relation alle Permutationen der Gruppe $P$ unserer Gleichung angewandt werden, und wenn also eine von diesen Permutationen $x_0$ und $x_1$ ungeändert lässt, so lässt sie auch alle $x_\nu$ ungeändert, d.\,h. es ist die identische Permutation. \emph{Also enthält $P$ ausser der identischen Permutation keine, die zwei Ziffern nicht ändert.}

Enthält nun eine der Permutationen $\pi = cc_1 \ldots$ von $P$ zwei oder mehr verschiedene Cyklen $c, c_1 \ldots$ und ist $c$ vom Grade $h$, $c_1$ aber von einem höheren Grade, so ist $\pi^h = c_1 \ldots$\Sic{1x147}, und $\pi^h$ lässt
\NFolio{1}{619}die Ziffern von $c$ ungeändert, während sie doch nicht die identische Substitution ist, weil $c_1^h$ nicht alle Ziffern ungeändert lässt. Dies ist aber nicht möglich, wenn $h>1$ ist. Es muss also entweder $\pi$ eine Ziffer ungeändert lassen, oder es muss aus Cyklen von gleichem Grade bestehen. Da aber $n$ Primzahl ist, so kann $\pi$ in diesem Falle nur einen Cyklus vom $n^{\text{ten}}$ Grade bilden.

Es enthält also $P$ ausser der identischen nur cyklische Permutationen $n^{\text{ten}}$ Grades, die wir mit $\gamma$ bezeichnen wollen, und Permutationen $\varkappa$, die eine Ziffer ungeändert lassen und ausserdem aus Cyklen von gleichem Grade bestehen.

Jede der Permutationen $\varkappa$, durch die die Ziffer 0 ungeändert bleibt, wollen wir mit $\varkappa_0$ bezeichnen. Ebenso bedeuten $\varkappa_1,\Br  \varkappa_2 \ldots \varkappa_{n-1}$ die Permutationen $\varkappa$, die die Ziffern 1, 2 \ldots{} $n-1$ ungeändert lassen. Da $P$ transitiv ist, so müssen ebensoviel $\varkappa_0$, wie $\varkappa_1$, wie $\varkappa_2$ etc. vorhanden sein.

Denn ist $\pi$ eine Permutation, die 0 in 1 überführt, so ist jedes $\pi^{-1}\varkappa_0\pi$ ein $\varkappa_1$, und umgekehrt jedes $\pi\varkappa_1\pi^{-1}$ ein $\varkappa_0$, und ebenso für die übrigen Ziffern. Ist also $\mu$ die Anzahl der $\varkappa_0$, $\nu$ die Anzahl der $\gamma$, $m$ der Grad von $P$, so ist, da noch die identische Permutation hinzukommt,
\Weq{e-1-180-11}{11}{m = \mu n + \nu + 1.}

Nun bilden die $\varkappa_0$ mit der identischen Permutation zusammen eine Gruppe $Q$ vom Grade $\mu+1$ und einen Theiler von $P$, nämlich den Inbegriff aller Permutationen von $P$, die 0 ungeändert lassen. Sind also $\pi_1, \pi_2 \ldots \pi_{n-1}$ Permutationen in $P$, die 0 in $1, 2 \ldots n-1$ überführen, so ist $Q\pi_1$ der Inbegriff aller der Permutationen von $P$, die 0 in 1 überführen u.\,s.\,f.

\noindent Wir erhalten also die Zerlegung von $P$ in die Nebengruppen
\[P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{n-1},\]
woraus folgt
\Weq{e-1-180-12}{12}{m = n(\mu+1),}
also aus \Go{\Here-e-1-180-11}{(11)} und \Go{\Here-e-1-180-12}{(12)} $\nu = n-1$.

Es giebt also $n-1$ und nicht mehr cyklische Permutationen $n^{\text{ten}}$ Grades in $P$ und diese bilden folglich wieder mit der Einheit zusammen eine cyklische Gruppe
\[C = 1, \gamma, \gamma^2 \ldots \gamma^{n-1},\]
da mit $\gamma$ zugleich alle Potenzen von $\gamma$ in $P$ vorkommen.

Wenn nun $\gamma$ eine cyklische Permutation $n^{\text{ten}}$ Grades ist, so ist auch jedes $\pi^{-1}\gamma^h\pi$ cyklisch und muss also, wenn $\pi$ zu $P$
\NFolio{1}{620}gehört, auch in $C$ enthalten sein. $C$ ist also ein Normaltheiler
von $P$, und folglich muss nach dem Theorem I. die Gruppe $P$
linear sein.

VII. \emph{Eine irreducible Gleichung von Primzahlgrad,
bei der alle Wurzeln rational durch zwei beliebige von ihnen
ausdrückbar sind, ist metacyklisch.}

Wir schliessen aus diesen Sätzen noch auf eine merkwürdige,
zuerst von Kronecker bemerkte Eigenschaft der metacyklischen
Gleichungen für den Fall eines reellen Rationalitätsbereichs\footnote{Ueber algebraisch auflösbare Gleichungen. Monatsbericht der Berliner
Akademie, 14. April 1856.}.
Wenn bei einer solchen Gleichung zwei Wurzeln reell sind, so
folgt aus VI, dass alle ihre Wurzeln reell sind. Eine reelle
Wurzel muss aber eine solche Gleichung, da sie ungeraden
Grades ist, immer haben. Also folgt

VIII. \emph{Eine irreducible metacyklische Gleichung von
ungeradem Primzahlgrad mit reellen Coëfficienten hat entweder
lauter reelle Wurzeln oder nur eine.}

Sind alle Wurzeln reell, so ist die Discriminante als Product
von lauter Quadraten reeller Grössen $(x_h - x_k)^2$ positiv. Ist nur
eine Wurzel reell, so entspricht jedem complexen Factor der
Discriminante $(x_h - x_k)^2$ ein conjugirter, und deren Product ist
positiv. Nur wenn $x_h$ und $x_k$ conjugirt imaginär, also $x_h - x_k$
rein imaginär ist, so ist $(x_h - x_k)^2$ negativ und die Discriminante
erhält also für jedes Paar conjugirt imaginärer Wurzeln den
Factor $-1$. Das Vorzeichen der Discriminante ist also $(-1)^{\frac{n-1}{2}}$.
Daraus folgt:

IX. \emph{Wenn $n \equiv 1 \pmod{4}$ ist, so ist die
Discriminante immer positiv, ist aber $n \equiv 3 \pmod{4}$, so
entscheidet das Vorzeichen der Discriminante, welcher der beiden
Fälle des Theorems VIII. eintritt}.

\NextFolio{1}{621}\WSec{1}{181}{Anwendung auf die metacyklischen Gleichungen $5^{\text{ten}}$ Grades.}{Anwendung auf die metacyklischen Gleichungen 5 ten Grades.}
Wir machen noch eine Anwendung der allgemeinen Sätze
auf die Gleichungen $5^{\text{ten}}$ Grades. Ist $n = 5$, so hat die cyklische
Gruppe $5$, die halbmetacyklische $10$ und die volle metacyklische
Gruppe $20$ Permutationen. Eine metacyklische Function genügt
bei einer allgemeinen Gleichung $5^{\text{ten}}$ Grades einer Resolvente
$6^{\text{ten}}$ Grades, und wenn diese Gleichung $6^{\text{ten}}$ Grades eine rationale
Wurzel hat, so ist die gegebene Gleichung $5^{\text{ten}}$ Grades metacyklisch.
Die halbmetacyklischen Functionen, d.\,h. die Functionen,
die die Permutationen der halbmetacyklischen Gruppe
gestatten, genügen einer Resolvente $12^{\text{ten}}$ Grades, die aber nach
Adjunction der Quadratwurzel aus der Discriminante in zwei
Factoren $6^{\text{ten}}$ Grades zerfällt.

Wenn man die erzeugenden Substitutionen für den Modul $5$
\[s = (z, z+1),\quad t = (z, 2z),\quad t^2 = (z, 4z)\]
auf die Ziffern $0, 1, 2, 3, 4$ anwendet, so ergeben sich die Vertauschungen
\Weq{}{1}{\begin{array}{lccccc}
 & 0, & 1, & 2, & 3, & 4\\
(s) & 1, & 2, & 3, & 4, & 0\\
(t) & 0, & 2, & 4, & 1, & 3\\
(t^2) & 0, & 4, & 3, & 2, & 1.
\end{array}}

Wenden wir die Substitutionen $s, t^2, t$ auf die Paare von
Ziffern $(0,1), (1,2), (2,3), (3,4), (4,0)$ an, so folgt
\Weq{}{2}{\begin{array}{lccccc}
 & (0,1), & (1,2), & (2,3), & (3,4), & (4,0)\\
(s) & (1,2), & (2,3), & (3,4), & (4,0), & (0,1)\\
(t^2) & (0,4), & (4,3), & (3,2), & (2,1), & (1,0);
\end{array}}
diese Paare bleiben also in ihrer Gesammtheit durch $s$ und
durch $t^2$, und folglich durch die halbmetacyklische Gruppe ungeändert,
und eine symmetrische Function der entsprechenden
Wurzelpaare ist halbmetacyklisch. Die Substitution $t$ bewirkt
die Vertauschungen
\Weq{e-1-181-3}{3}{\begin{array}{lccccc}
 & (0,1), & (1,2), & (2,3), & (3,4), & (4,0)\\
(t) & (0,2), & (2,4), & (4,1), & (1,3), & (3,0),
\end{array}}
\NFolio{1}{622}führt also die fünf Paare in fünf andere über; und da es nur
zehn Paare von fünf Dingen giebt, so kommen in den beiden
Reihen \Go{\Here-e-1-181-3}{(3)} alle Paare vor.

Man kann nun auf sehr verschiedene Arten halbmetacyklische
Functionen bilden. Die einfachste ist
\Weq{}{4}{u = x_0x_1 + x_1x_2 + x_2x_3 + x_3x_4 + x_4x_0,}
die durch $t$ in
\Weq{}{5}{u' = x_0x_2 + x_2x_4 + x_4x_1 + x_1x_3 + x_3x_0}
übergeht, und $u'$ gehört selbst zu den halbmetacyklischen Functionen.

Ist
\Weq{e-1-181-6}{6}{f(x) = x^5 - ax^4 + bx^3 - cx^2 + dx - e = 0}
die Gleichung, deren Wurzeln $x_0, x_1, x_2, x_3, x_4$ sind, so ist also
\Weq{e-1-181-7}{7}{u + u' = b.}

Die Function
\Weq{e-1-181-8}{8}{y = u - u'}
ist gleichfalls halbmetacyklisch, das Quadrat $y^2$ aber ist vollmetacyklisch
und also die Wurzel einer Resolvente $6^{\text{ten}}$ Grades,
wie schon Lagrange gefunden hat.

Ist $\sqrt{\Delta}$ das Product der zehn Wurzeldifferenzen $(x_0 - x_1)$,
$(x_0 - x_2) \dots$, also $\Delta$ die Discriminante von $f(x)$, so ist
\Weq{}{9}{Y = \dfrac{u - u'}{\sqrt{\Delta}}}
ebenfalls vollmetacyklisch und Wurzel einer Gleichung $6^{\text{ten}}$ Grades\footnote{Jacobi, „observatiunculae ad theoriam aequationum pertinentes“,
Crelle's Journ. Bd.~13. Jacobi's Werke, Bd.~3. Cayley, philos. transactions
 1861, Collected math. papers, Vol.~IV, p.~309.}.

Um die conjugirten Functionen zu $u$ zu bilden, bezeichnen
wir mit $M$ die vollmetacyklische, mit $N$ die halbmetacyklische,
mit $A$ die alternirende Gruppe und zerlegen $A$ in die Nebengruppen:
\Weq{}{10}{\begin{aligned}A &= N + N(1,2)(3,4) + Nt(0,1) + Nt(0,2)\\ &+ Nt(0,3) + Nt(0,4).\end{aligned}}

Diese Nebengruppen sind in der That alle von einander
verschieden. Denn wäre z.\,B. $N = N(1,2)(3,4)$, so müsste
$(1,2)(3,4)$ in $N$, also
\[(1,2)(3,4)t = (1,2)(3,4)(1,2,4,3) = (1,4)\]
in $M$ vorkommen und dies ist nicht möglich, weil in $M$ keine
Permutation auftritt, die zwei Ziffern ungeändert lässt; und in
\NFolio{1}{623}ähnlicher Weise zeigt man, dass keine zwei anderen dieser
Nebengruppen einander gleich sind.

Hiernach ergeben sich für $u$ die innerhalb $A$ conjugirten
Werthe durch Anwendung der Permutationen
\[(1,\,2)(3,\,4), \quad t(0,1) = (0,1,2,4,3), \quad t(0,2) = (0,2,4,3,1)\]
\[\Tight t(0,3) = (0,3,1,2,4), \quad t(0,4) = (0,4,3,1,2)\text{:}\]
\Weq{e-1-181-11}{11}{\Tight \begin{aligned}
u_1 &= x_0x_1 + x_1x_2 + x_2x_3 + x_3x_4 + x_4x_0, \\
u_2 &= x_0x_2 + x_2x_1 + x_1x_4 + x_4x_3 + x_3x_0, \\
u_3 &= x_1x_2 + x_2x_4 + x_4x_0 + x_0x_3 + x_3x_1, \\
u_4 &= x_2x_0 + x_0x_4 + x_4x_1 + x_1x_3 + x_3x_2, \\
u_5 &= x_3x_2 + x_2x_4 + x_4x_1 + x_1x_0 + x_0x_3, \\
u_6 &= x_4x_2 + x_2x_0 + x_0x_1 + x_1x_3 + x_3x_4,
\end{aligned}}
und die entsprechenden $u_1', u_2', u_3', u_4', u_5', u_6'$ findet man, wenn
man auf die $u_1$ die Permutation $t$ anwendet, und dann mit $u_1'$
ebenso verfährt, wie eben mit $u_1$, oder auch einfach, indem man
die in jedem $u$ fehlenden Paare zu dem entsprechenden $u'$ vereinigt, so dass für alle diese $u$ die Bedingung \Go{\Here-e-1-181-7}{(7)} befriedigt ist.
\Weq{e-1-181-12}{12}{\begin{aligned}
u_1' &= x_0x_2 + x_0x_3 + x_1x_3 + x_1x_4 + x_2x_4, \\
u_2' &= x_0x_1 + x_0x_4 + x_1x_3 + x_2x_3 + x_2x_4, \\
u_3' &= x_0x_1 + x_0x_2 + x_2x_3 + x_3x_4 + x_1x_4, \\
u_4' &= x_0x_1 + x_0x_3 + x_1x_2 + x_2x_4 + x_3x_4, \\
u_5' &= x_0x_2 + x_0x_4 + x_1x_2 + x_1x_3 + x_3x_4, \\
u_6' &= x_0x_3 + x_0x_4 + x_1x_2 + x_1x_4 + x_2x_3.
\end{aligned}}

Die sechs Grössen \Go{\Here-e-1-181-8}{(8)}: $y_1, y_2, y_3, y_4, y_5, y_6$ sind die Wurzeln einer
Gleichung $6^{\text{ten}}$ Grades, deren Coëfficienten rational von $a, b, c, d, e$
und $\sqrt{\Delta}$ abhängen. Da die $y$ alle ihr Vorzeichen ändern, wenn
$\sqrt{\Delta}$ das Vorzeichen ändert, so hat diese Gleichung die Form
\Weq{}{12}{y^6 + a_2y^4 + a_4y^2 + a_6 - \sqrt{\Delta}(a_1y^5 + a_3y^3 + a_5y) = 0,}
worin die $a$ rationale Functionen der Coëfficienten von $f(x)$ sind.
Es müssen aber auch ganze Functionen dieser Coëfficienten sein;
denn $a_2,\Br  a_4,\Br  \alpha_6,\Br  a_1\sqrt{\Delta},\Br  a_3\sqrt{\Delta},\Br  a_5\sqrt{\Delta}$\Sic{1x148} sind ganze Functionen der
$x$, die ja hier als unabhängige Variable gelten können, und es
müssen also die drei letzteren durch das Differenzenproduct $\sqrt{\Delta}$
theilbar sein, und dann müssen sich $a_2, a_4, a_6, a_1, a_3, a_5$ als ganze
symmetrische Functionen der $x$ erweisen. Bestimmt man die
Grade in Bezug auf die $x$, so ergeben sich, da die $y$ vom zweiten
Grade sind, für
\[\Folio{1}{624}\begin{array}{lcccccc}
 & a_1\sqrt{\Delta}, & a_2, & a_3\sqrt{\Delta}, & a_4, & a_5\sqrt{\Delta}, & a_6\\
\text{die Grade} & 2 & 4 & 6 & 8 & 10 & 12.
\end{array}\]
$\sqrt{\Delta}$ ist aber vom $10^{\text{ten}}$ Grade in den $x$, und folglich muss $a_1=0$,
$a_3=0$ und $a_5$ eine Zahl sein.

Man kann die Coëfficienten $a_2$, $a_4$, $a_5$, $a_6$ durch wirkliche
Bildung der Ausdrücke nach den Vorschriften über die Darstellung der symmetrischen
Functionen berechnen, was von Cayley geschehen ist. Rechnung und Formeln sind aber sehr
weitläufig.

Wir wollen uns hier damit begnügen, die Resolvente für
einen besonderen Fall zu bilden. Der dabei gefundene Werth
für die Zahl $a_5$ ist dann natürlich allgemein gültig.

Die Gleichung $5^{\text{ten}}$ Grades habe die Bring-Jerrard'sche
Form\footnote{Runge, Acta mathematica, Bd.~7.}
\Weq{e-1-181-13}{13}{x^5+\alpha x+\beta=0.}
Dann sind $a_2$, $a_4$, $a_6$ ganze rationale Functionen von $\alpha$ und $\beta$.
Von den Coëfficienten der allgemeinen Gleichung \Go{\Here-e-1-181-6}{(6)} ist $d$ von
der $4^{\text{ten}}$, $e$ von der $5^{\text{ten}}$ Ordnung in den $x$. Daraus folgt, dass
in $a_2$, $a_4$, $a_6$ der Coëfficient $e$ nur mit einem der Coëfficienten
$a$, $b$, $c$ multiplicirt vorkommen kann, und dass also, wenn $a$, $b$, $c$
Null gesetzt werden, $e$ aus diesen Ausdrücken herausgehen muss.
Für die Gleichung \Go{\Here-e-1-181-13}{(13)} können also $a_2$, $a_4$, $a_6$ nicht von $\beta$ abhängen, und man erhält mit Rücksicht auf den Grad, wenn
$m$, $m_1$, $m_2$, $m_3$ Zahlen bedeuten
\Weq{}{14}{a_2=m_1\alpha,\quad a_4=m_2\alpha^2,\quad a_6=m_3\alpha^3,\quad a_5=m.}

Die Zahlen $m$, $m_1$, $m_2$, $m_3$ lassen sich aus einer speciellen
Annahme bestimmen. Setzen wir $\beta=0$, so wird
\Weq{e-1-181-15}{15}{\begin{aligned}
x_0&=0,\quad x_1=\sqrt[4]{-\alpha},\quad x_2=i\sqrt[4]{-\alpha},\\
&\hphantom{{}=0,\quad{}} x_3=-\sqrt[4]{-\alpha},\quad x_4=-i\sqrt[4]{-\alpha},
\end{aligned}}
und daraus ergiebt sich
\Weq{e-1-181-16}{16}{\begin{aligned}
\sqrt{\Delta} &= (x_0-x_1)(x_0-x_2)(x_0-x_3)(x_0-x_4)(x_1-x_2)\\
&\quad (x_1-x_3)(x_1-x_4)(x_2-x_3)(x_2-x_4)(x_3-x_4)\\
&= 16i\sqrt{-\alpha}^5 = -16\sqrt{\alpha}^5\\
\Delta &= 256\alpha^5.
\end{aligned}}

\NFolio{1}{625}Da hier $b=0$ ist, so wird nach \Go{\Here-e-1-181-7}{(7)} und \Go{\Here-e-1-181-8}{(8)} $y=2u$, und
aus \Go{\Here-e-1-181-11}{(11)} und \Go{\Here-e-1-181-15}{(15)} ergeben sich die Werthe der $y$:
\[\begin{aligned}
y_1&=y_2=y_3=y_6=-2\sqrt{\alpha}\\
y_4&=(4-2i)\sqrt{\alpha},\quad y_5=(4+2i)\sqrt{\alpha}.
\end{aligned}\]

Danach erhält man für $\beta=0$ die folgende in $y$ identische
Gleichung:
\Weq{e-1-181-17}{17}{\begin{aligned}
&y^6+a_2y^4+a_4y^2+a_6-a_5\sqrt{\Delta}\,y\\
&=(y+2\sqrt{\alpha})^4(y^2-8y\sqrt{\alpha}+20\alpha)\\
&=y^6-20\alpha y^4+240\alpha^2y^2+512\sqrt{\alpha}^5y+320\alpha^3.
\end{aligned}}

Daraus findet man aber die allgemeine Resolvente für die
Gleichung \Go{\Here-e-1-181-13}{(13)}, wenn man nach \Go{\Here-e-1-181-16}{(16)} für $-16\sqrt{\alpha}^5$ setzt $\sqrt{\Delta}$, also
\Weq{}{18}{y^6-20\alpha y^4+240\alpha^2y^2-32\sqrt{\Delta}\,y+320\alpha^3=0.}

Die Discriminante $\Delta$ hat hier, wie sich aus der Formel \Go{\Here-e-1-74-3}{(3)
im \S.\,74} ergiebt, den Ausdruck
\Weq{e-1-181-19}{19}{\Delta=5^5\beta^4+2^8\alpha^5.}

Einfacher noch wird die Gleichung für $u$, nämlich
\Weq{e-1-181-20}{20}{u^6-5\alpha u^4+15\alpha^2u^2-\sqrt{\Delta}\,u+5\alpha^3=0,}
und wenn man $u^2=v$ setzt, so ergiebt sich für $v$ die rationale
Gleichung $6^{\text{ten}}$ Grades
\Weq{e-1-181-21}{21}{(v^3-5\alpha v^2+15\alpha^2v+5\alpha^3)^2=\Delta v.}

Eine andere Form dieser Gleichung erhält man aus \Go{\Here-e-1-181-17}{(17)},
wenn man den zweiten der drei Ausdrücke mit dem multiplicirt,
den man daraus erhält, wenn man $\sqrt{\alpha}$ in $-\sqrt{\alpha}$ verwandelt.
Dadurch bekommt man
\[(v-\alpha)^4(v^2+6\alpha v+25\alpha^2)=0,
\Sic{1x149}\]
und in diesen muss \Go{\Here-e-1-181-21}{(21)} übergehen, wenn $\beta=0$ gesetzt wird.
Da aber in \Go{\Here-e-1-181-21}{(21)} der von $\beta$ abhängige Theil durch \Go{\Here-e-1-181-19}{(19)} bestimmt
ist, so folgt die gesuchte Form der Resolvente
\Weq{e-1-181-22}{22}{(v-\alpha)^4(v^2+6\alpha v+25\alpha^2)=5^5\beta^4v.}

Man kann noch die Frage aufwerfen, ob die hier eingeführte
Function $v$ immer wirklich metacyklisch ist, ob sie nicht vielleicht
bei besonderen Gleichungen noch bei anderen Permutationen
ungeändert bleibt.

Wenn dieser Fall eintreten sollte, so müsste die Gleichung
\Go{\Here-e-1-181-21}{(21)} oder \Go{\Here-e-1-181-22}{(22)} gleiche Wurzeln oder \Go{\Here-e-1-181-20}{(20)} gleiche oder entgegengesetzte
Wurzeln haben.

\NFolio{1}{626}Der Werth $u=0$ oder $v=0$ tritt nur dann ein, wenn
$\alpha=0$ ist. Dann haben wir in der That in \Go{\Here-e-1-181-13}{(13)} die wohlbekannte
metacyklische Gleichung $x^5+\beta=0$; diesen Fall also
lassen wir jetzt bei Seite. Die Gleichung \Go{\Here-e-1-181-20}{(20)} kann nur dann
zwei entgegengesetzte Wurzeln haben, wenn $\Delta=0$ ist, wenn
also die Gleichung \Go{\Here-e-1-181-13}{(13)} gleiche Wurzeln hat. Auch dies ist
auszuschliessen, da wir \Go{\Here-e-1-181-13}{(13)} als irreducibel vorausgesetzt haben.

Es bleibt also nur die Frage übrig, ob \Go{\Here-e-1-181-20}{(20)} gleiche Wurzeln
haben kann. Es müsste dann mit \Go{\Here-e-1-181-20}{(20)} zugleich die abgeleitete
Gleichung
\[6u^5-20\alpha u^3+30\alpha^2u-\sqrt{\Delta}=0\]
befriedigt sein, und wenn wir aus dieser und aus \Go{\Here-e-1-181-20}{(20)} $\sqrt{\Delta}$
eliminiren,
\[5u^6-15\alpha u^4+15\alpha^2u^2-5\alpha^3=5(u^2-\alpha)^3=0.\]

Es müsste also $v=\alpha$ sein und also nach \Go{\Here-e-1-181-22}{(22)} $\beta=0$.
Dann wäre aber die Gleichung $5^{\text{ten}}$ Grades wieder reducibel, da
sie den Factor $x$ hat.

Will man also eine gegebene Gleichung von der Form \Go{\Here-e-1-181-13}{(13)}
in Bezug auf ihre Auflösbarkeit prüfen, so hat man zuerst die
Irreducibilität festzustellen, und dann zu untersuchen, ob \Go{\Here-e-1-181-21}{(21)}
oder \Go{\Here-e-1-181-22}{(22)} eine rationale Wurzel hat.

Sind $\alpha$ und $\beta$ ganze Zahlen, so muss auch ein rationales $v$
eine ganze Zahl sein, die unter den Factoren von $25\alpha^6$ zu
suchen ist.

Ist z.\,B. $\alpha=5$, $\beta=5t$, so ist, wenn $t$ eine durch 5 nicht
theilbare ganze Zahl ist, $x^5+\alpha x+\beta$ nach \Go{\Here-s-1-178}{\S.\,178}, 3. irreducibel. Für $v$ hat man Potenzen von 5, mit positivem oder
negativem Vorzeichen einzusetzen, aber für keine solche Zahl
kann \Go{\Here-e-1-181-22}{(22)} erfüllt sein, weil auf der linken Seite die Potenz von
5 nicht hoch genug wird.

\emph{Es ist also keine Gleichung von der Form}
$x^5+5x+5t=0$ \emph{metacyklisch}.

Will man metacyklische Gleichungen ermitteln, so setze man
in \Go{\Here-e-1-181-22}{(22)}
\[\beta=\alpha\mu,\quad v=\alpha\lambda,\]
wodurch man erhält:
\Weq{e-1-181-23}{23}{\begin{aligned}
\alpha&=\dfrac{5^5\mu^4\lambda}{(\lambda-1)^4(\lambda^2+6\lambda+25)}\\
\beta&=\dfrac{5^5\mu^5\lambda}{(\lambda-1)^4(\lambda^2+6\lambda+25)},
\end{aligned}\Sic{1x150}}
\NFolio{1}{627}und wenn man hierin für $\lambda$ und $\mu$ rationale Grössen setzt (aus
einem beliebigen Rationalitätsbereich, z.\,B. auch aus dem Körper
der rationalen Functionen von $\lambda$ und $\mu$), so ist die Gleichung
$5^{\text{ten}}$ Grades
\Weq{e-1-181-24}{24}{x^5+\alpha x+\beta=0}
algebraisch lösbar, da ja der Fall, dass diese Gleichung reducibel
wird, auch auf algebraisch lösbare Gleichungen führt.

Umgekehrt können wir sagen, dass keine irreducible Gleichung
$5^{\text{ten}}$ Grades von der Form \Go{\Here-e-1-181-24}{(24)} algebraisch lösbar ist, in
der die Coëfficienten $\alpha$, $\beta$ nicht in der Form \Go{\Here-e-1-181-23}{(23)} darstellbar sind.

Setzen wir z.\,B. $\lambda=-1$, $\mu=1$, so erhalten wir $64\alpha=-5^4$,
$64\beta=-5^4$\Sic{1x151}. Die Gleichung \Go{\Here-e-1-181-24}{(24)} vereinfacht sich, wenn wir für
$x$ eine neue Unbekannte $\xi$ einführen, durch die Gleichung $x\xi=5$.
Wir erhalten so die Gleichung
\[\xi^5+5\xi^4-5\cdot 64=0
\Sic{1x152}\]
als Beispiel einer \emph{algebraisch lösbaren} Gleichung, die überdies
nach dem vorhin erwähnten Satze\Sic{1x153} \emph{irreducibel} ist.

\WSec{1}{182}{Die Gruppe der Resolvente.}{Die Gruppe der Resolvente.}
Die Sätze, die wir im vorigen Paragraphen abgeleitet haben,
gestatten einen merkwürdigen Schluss über die Gleichungen
$6^{\text{ten}}$ Grades.

Wir nehmen jetzt wieder die $x_0$, $x_1$, $x_2$, $x_3$, $x_4$ des vorigen
Paragraphen als unabhängige Variable an. Dann sind die sechs
Grössen
\Weq{}{1}{\begin{aligned}
v_1&=(u_1-u_1')^2, & v_2&=(u_2-u_2')^2, & v_3&=(u_3-u_3')^2\\
v_4&=(u_4-u_4')^2, & v_5&=(u_5-u_5')^2, & v_6&=(u_6-u_6')^2
\end{aligned}}
die Wurzeln einer Gleichung $6^{\text{ten}}$ Grades, $F(v)=0$, deren
Coëfficienten rational durch die symmetrischen Grundfunctionen
$a$, $b$, $c$, $d$, $e$ der $x$ ausdrückbar sind, und die in dem Körper
der rationalen Functionen dieser Grössen irreducibel ist. Diese
Gleichung ist eine Resolvente der Gleichung $5^{\text{ten}}$ Grades, $f(x)=0$,
deren Wurzeln die $x$ sind.

Ist $M$ die volle metacyklische Gruppe der $x$, so haben die
zu $M$ conjugirten Gruppen $\pi^{-1}M\pi$ keinen anderen gemeinschaftlichen
\NFolio{1}{628}Theiler, als die identische Permutation. Denn jeder gemeinsame Theiler aller dieser Gruppen müsste ein Normaltheiler der symmetrischen und folglich auch der alternirenden Gruppe sein; da er aber nicht die alternirende Gruppe selbst sein kann, so muss er sich nach \Go{\Here-s-1-177}{\S.\,177} auf die Einheitsgruppe reduciren.

Die Resolvente $F(v) = 0$ ist also nach der in \Go{\Here-s-1-156}{\S.\,156} eingeführten Bezeichnung eine \emph{Totalresolvente} von $f(x) = 0$, und ihre Gruppe muss von gleichem Grade sein, wie die Gruppe von $f(x) = 0$, deren Grad $1\cdot 2\cdot 3\cdot 4\cdot 5 = 120$ ist. Da $F(z)$\Sic{1x154} auch irreducibel ist, so ist die Permutationsgruppe unter den Indices der sechs Grössen $v$ transitiv. Sie ist vom Grade 120, während der Grad der symmetrischen Gruppe der Permutationen von sechs Ziffern $6\cdot 120$ ist. Damit haben wir den Satz:

\emph{Die symmetrische Permutationsgruppe von sechs Ziffern hat einen transitiven Divisor vom Index 6.}

Um diese merkwürdige Gruppe, die wir mit $C$ bezeichnen wollen, zu finden, haben wir nur den Einfluss zu untersuchen, den die sämmtlichen 120 Permutationen der $x$ auf die $v$ oder auf die Grössen \Go{\Here-e-1-181-11}{(11) des vorigen Paragraphen} ausüben.

Wir haben nun früher gesehen (\Go{\Here-s-1-153}{\S.\,153}, 2.), dass die Transpositionen $(0, 1)$, $(0, 2)$, $(0, 3)$, $(0, 4)$ durch wiederholte Zusammensetzung die ganze symmetrische Gruppe der Permutationen von fünf Ziffern erzeugen. Es genügt also, den Einfluss dieser vier Transpositionen auf die Indices der $v$ zu ermitteln. Durch Anwendung einer Transposition $(0, 1)$ geht jeder der Ausdrücke \Go{\Here-e-1-181-11}{(11), \S.\,181} in einen der Ausdrücke \Go{\Here-e-1-181-12}{(12)} über und umgekehrt, und wenn man für die vier genannten Transpositionen diese Aenderung ermittelt, so erhält man die folgenden vier erzeugenden Permutationen $\pi_1, \pi_2, \pi_3, \pi_4$ der Gruppe $C$
\[\begin{aligned}
(0, 1)&: \quad \pi_1 = (1, 3) (2, 5) (4, 6) \\
(0, 2)&: \quad \pi_2 = (1, 4) (2, 3) (5, 6) \\
(0, 3)&: \quad \pi_3 = (1, 5) (2, 6) (3, 4) \\
(0, 4)&: \quad \pi_4 = (1, 6) (2, 4) (3, 5),
\end{aligned}\]
wo sich die in den $\pi$ vorkommenden Transpositionen $(1, 3) \ldots$ auf die Indices der $u$ oder der $v$ beziehen.

Unter den 120 Permutationen der Gruppe $C$ kommen unter anderen auch vor
\[\Folio{1}{629}\begin{aligned}
\pi_1 \pi_2 &= (1, 2, 6) (3, 4, 5) \\
\pi_1 \pi_2 \pi_3 &= (1, 6, 5, 4) \\
\pi_1 \pi_2 \pi_3 \pi_4 &= (2, 4, 6, 3, 5) \\
(\pi_1 \pi_2 \pi_3 \pi_4)^3 &= (2, 3, 4, 5, 6).
\end{aligned}\]

Hiernach lässt sich leicht eine zur Gruppe $C$ gehörige Function der sechs Grössen $v$ bilden.

Eine Function, wie
\[v_1 v_3 + v_2 v_4 + v_5 v_6,\]
bleibt durch $\pi_1$ und durch $\pi_1 \pi_2$ ungeändert; wenden wir darauf aber die Potenzen der cyklischen Permutation $(2, 3, 4, 5, 6)$ an, so gehen daraus fünf Functionen hervor, die wir so bezeichnen wollen:
\Weq{e-1-182-2}{2}{\begin{aligned}
w_0 &= v_1 v_2 + v_4 v_5 + v_3 v_6 \\
w_1 &= v_1 v_4 + v_2 v_6 + v_3 v_5 \\
w_2 &= v_1 v_6 + v_2 v_5 + v_3 v_4 \\
w_3 &= v_1 v_3 + v_2 v_4 + v_5 v_6 \\
w_4 &= v_1 v_5 + v_2 v_3 + v_4 v_6.
\end{aligned}}

Wenn wir auf die Functionen \Go{\Here-e-1-182-2}{(2)} die Permutationen $\pi_1, \pi_2, \pi_3, \pi_4$ anwenden, so gehen diese Functionen nur in einander über, und zwar in folgender Weise:
\[\pi_1 = (w_0, w_1), \quad \pi_2 = (w_0, w_2), \quad \pi_3 = (w_0, w_3), \quad \pi_4 = (w_0, w_4),\]
d.\,h. die $\pi_1, \pi_2, \pi_3, \pi_4$ entsprechen den Transpositionen $(0, 1)$, $(0, 2)$, $(0, 3)$, $(0, 4)$ unter den Indices der $w$, und also entspricht nach \Go{\Here-s-1-153}{\S.\,153}, 2. der ganzen Gruppe $C$ die symmetrische Gruppe der Indices der $w$. Eine symmetrische Function der fünf Grössen $w$ die nicht zugleich eine symmetrische Function der $v$ ist, wie die Summe der $w$, ist also eine zu $C$ gehörige Function.

Man kann z.\,B. die Summe der Quadrate dafür nehmen
\[W = w_0^2 + w_1^2 + w_2^2 + w_3^2 + w_4^2,\]
oder eine Function
\[(\lambda - w_0) (\lambda - w_1) (\lambda - w_2) (\lambda - w_3) (\lambda - w_4)\]
für ein beliebiges rationales $\lambda$.

Eine solche Grösse $W$ ist die Wurzel einer irreduciblen Gleichung $6^{\text{ten}}$ Grades, deren Coëfficienten symmetrische Functionen der sechs Grössen $v$ sind.

\UnitStart{c-1-18}{1}{Abschnitt 18. Wurzeln metacyklischer Gleichungen.}{Band I, Abschnitt 18}
\NextFolio{1}{630}\ChapterHead{Achtzehnter Abschnitt.}{Wurzeln metacyklischer Gleichungen.}
\WSec{1}{183}{Stellung der Aufgabe. Hülfssatz.}{Stellung der Aufgabe. Hülfssatz.}
Wir haben im vorigen Abschnitte allgemeine Kennzeichen gefunden, durch die man entscheiden kann, ob eine vorgelegte Gleichung von Primzahlgrad metacyklisch ist oder nicht. Damit ist aber der Gegenstand noch bei Weitem nicht erschöpft. Es handelt sich vielmehr nach der Form der Problemstellung, wie sie von Abel herrührt, darum, ein Verfahren anzugeben, nach dem man alle metacyklischen Gleichungen finden kann. In dieser Form ist das Problem, über das Abel nur kurze Andeutungen ohne Beweise hinterlassen hat, von Kronecker aufgenommen worden, und in der Weise vollständig gelöst, dass zunächst nicht die Gleichungen selbst, sondern ihre Wurzeln gefunden werden\footnote{Abel, Sur la résolution algébrique des équations (Oeuvres complètes, ed. Sylow, tome II, p.~217), Brief an Crelle am 14. März 1826 (Oeuvres tome II, p.~266). --- Kronecker, Ueber die algebraisch auflösbaren Gleichungen. Monatsberichte der Berl. Akademie 1853, 1856. --- H. Weber, Ueber algebraisch auflösbare Gleichungen von Primzahlgrad. Sitzungsberichte der Gesellschaft zur Beförderung der Naturwissenschaften zu Marburg 1892. Die folgende Darstellung ist gegen die dort gegebene vereinfacht und in einem Punkte berichtigt.}. So hat Kronecker für jede Primzahl $n$ einen Ausdruck angegeben, der aus einem gegebenen Körper $\Omega$ durch wiederholtes Wurzelziehen abgeleitet ist, und der die doppelte
\NFolio{1}{631}Eigenschaft hat, dass jede Wurzel einer irreduciblen metacyklischen Gleichung $n^{\text{ten}}$ Grades in $\Omega$ in diesem Ausdruck enthalten ist, und dass auch umgekehrt jeder solche Ausdruck einer irreduciblen Gleichung $n^{\text{ten}}$ Grades in $\Omega$ genügt.

Die Grundlage für diese Untersuchung liefern uns die Resolventen von Lagrange.

Es sei jetzt $n$ eine Primzahl, $x_0, x_1, x_2 \ldots x_{n-1}$ sei ein System unabhängiger Variablen, und die Bezeichnung so gewählt, dass $x_n = x_0$, $x_{n+1} = x_1 \ldots$ ist. Endlich sei $\varepsilon$ eine $n^{\text{te}}$ Einheitswurzel. Wir setzen dann
\Weq{}{1}{(\varepsilon, x) = x_0 + \varepsilon x_1 + \varepsilon^2 x_2 + \cdots + \varepsilon^{n-1} x_{n-1} = \sum\limits_{0,\,n-1}^{h} \varepsilon^h x_h.}

Diese Ausdrücke haben wir schon im vierzehnten Abschnitte unter dem Namen der \emph{Resolventen von Lagrange} kennen gelernt, und wir haben dort (\Go{\Here-s-1-164}{\S.\,164}) ihr Verhalten gegenüber den \emph{cyklischen Permutationen} untersucht.

Es kommt jetzt darauf an, den Einfluss linearer Permutationen von der im \Go{\Here-s-1-180}{\S.\,180} betrachteten Art auf diese Functionen festzustellen.

Wir schicken einen Hülfssatz voraus, den wir eigentlich nur aus dem Früheren zu reproduciren brauchen. Die \emph{imaginären} $n^{\text{ten}}$ Einheitswurzeln $\varepsilon$ sind die Wurzeln einer Gleichung $X = 0$, wenn
\Weq{}{2}{X = \xi^{n-1} + \xi^{n-2} + \cdots + \xi + 1}
gesetzt ist, und $\xi$ eine Variable bedeutet.

Die Function $X$ ist, wie wir früher gesehen haben (\Go{\Here-s-1-134}{\S.\,134}), irreducibel im Körper $R$ der rationalen Zahlen.

Legen wir irgend einen Körper $\Omega$ zu Grunde, in dem $X$ irreducibel ist, und leiten daraus den Körper $\Omega(\varepsilon)$ ab, der aus allen rationalen Functionen von $\varepsilon$ mit Coëfficienten in $\Omega$ besteht, so ergiebt sich nach \Go{\Here-s-1-142}{\S.\,142}, dass jede Grösse dieses Körpers auf eine und nur auf eine Weise in die Form
\Weq{e-1-183-3}{3}{c_0 + c_1 \varepsilon + c_2 \varepsilon^2 + \cdots + c_{n-2} \varepsilon^{n-2}}
gesetzt werden kann, worin die $c$ Grössen in $\Omega$ sind.

Der Kürze wegen wollen wir diese Form der Grössen in $\Omega(\varepsilon)$ die \emph{Normalform} nennen und wollen also den Satz aussprechen:

1. \emph{Ist $\Omega$ ein Körper, in dem die Kreistheilungsgleichung $X = 0$ irreducibel ist, so kann jede}
{\itshape \NFolio{1}{632}Grösse des Körpers $\Omega(\varepsilon)$ nur auf eine Weise in die Normalform
\[\Phi(\varepsilon) = c_0 + c_1\varepsilon + c_2\varepsilon^2 + \cdots + c_{n-2}\varepsilon^{n-2}\]
gebracht werden, worin die Coëfficienten $c$ in $\Omega$ enthalten sind.}

Wir können in diesem Satze für $\Omega$ den Körper nehmen, der aus $R$ durch Adjunction von $n$ unabhängigen Variablen $x_0, x_1, x_2 \ldots x_{n-1}$ entsteht; denn wäre $X$ in diesem Körper reducibel, also
\[X = X_1 X_2,\]
wo $X_1, X_2$ ganze Functionen von $\varepsilon$ und rationale Functionen der $x$ sind, so könnte man für die Variablen $x_0, x_1 \ldots x_{n-1}$ solche rationale Zahlen setzen, dass $X_1, X_2$, ohne ihren Grad in Bezug auf $\varepsilon$\Sic{1x155} zu ändern, in Functionen in $R$ übergehen (\Go{\Here-s-1-143}{\S.\,143}), und dieses widerspricht der Irreducibilität von $X$ in $R$.

Dieser Körper $\Omega$ hat verschiedene Divisoren, in denen $X$ gleichfalls irreducibel ist, und die also alle im Theorem 1. für $\Omega$ genommen werden können. Solche Divisoren erhält man, wenn man irgend eine \emph{Permutationsgruppe} $P$ der $n$ Ziffern $0, 1, 2 \ldots n-1$ festsetzt und den Inbegriff aller rationalen Functionen der $x_0, x_1 \ldots x_{n-1}$ in $R$ betrachtet, die die Permutationen dieser Gruppe \emph{gestatten}.

Der Inbegriff aller dieser Functionen bildet offenbar einen Körper, und so bekommt man zu jeder Permutationsgruppe der $n$ Ziffern einen bestimmten zugehörigen Körper $\Omega$. Man kann die Grössen eines solchen Körpers rational darstellen durch die \emph{symmetrischen Functionen} der $x$ und durch \emph{eine zu der Gruppe $P$ gehörige Function}.

Wir nennen den so bestimmten Körper $\Omega$ den \emph{zu der Gruppe $P$ gehörigen Körper}. Jeder solche Körper kann in 1. die Stelle von $\Omega$ vertreten. (Vgl. \Go{\Here-s-1-152}{\S.\,152}.)

Wir können also den zweiten Satz aufstellen:

2. \emph{Wenn eine rationale Function $\Phi(x_0, x_1 \ldots x_{n-1}, \varepsilon)$ des Körpers $\Omega(\varepsilon)$ ungeändert bleibt, wenn auf die Indices der $x$ die Permutationen einer Gruppe $P$ angewandt werden, so gestatten auch die Coëfficienten $c_0, c_1, c_2 \ldots c_{n-2}$ der Normalform von $\Phi$ die Permutationen von $P$.}

Ist $\Phi(\varepsilon)$ irgend ein Element des Körpers $\Omega(\varepsilon)$, so erhält man die conjugirten Grössen, wenn man für $\varepsilon$ irgend eine andere
\NFolio{1}{633}Wurzel von $X = 0$ setzt, also die Substitution $(\varepsilon, \varepsilon^h)$ für $h = 1, 2 \ldots n-1$ ausführt. Alle diese Körper sind wieder in $\Omega(\varepsilon)$ enthalten; sie sind also mit einander identisch, d.\,h. $\Omega(\varepsilon)$ ist ein \emph{Normalkörper}. Wenn eine Grösse $\Phi(\varepsilon)$ die Eigenschaft hat, ungeändert zu bleiben, wenn $\varepsilon$ durch alle $\varepsilon^h$ ersetzt wird, so ist sie selbst in $\Omega$ enthalten. Dies folgt schon aus den allgemeinen Sätzen des \Go{\Here-s-1-144}{\S.\,144}. Wir sehen aber die Richtigkeit sofort ein, wenn wir unter der Voraussetzung $\Phi(\varepsilon^h) = \Phi(\varepsilon)$
\[\Phi(\varepsilon) = \frac{1}{n-1}\sum\limits_{1,\,n-1}^{h}\Phi(\varepsilon^h) = c_0 - \frac{c_1 + c_2 + \cdots + c_{n-2}}{n-1}\]
setzen, woraus dann nach 2.\Sic{1x156} zu schliessen ist, dass $c_1, c_2 \ldots c_{n-2}$ gleich Null sind. Also:

3. \emph{Wenn eine Grösse in $\Omega(\varepsilon)$ die sämmtlichen Substitutionen $(\varepsilon, \varepsilon^h)$ gestattet, so ist sie in $\Omega$ enthalten.}

\WSec{1}{184}{Sätze über die Resolventen.}{Sätze über die Resolventen.}
Wir betrachten jetzt die Lagrange'schen Resolventen $(\varepsilon, x)$ unter der Voraussetzung, dass $\varepsilon$ eine \emph{imaginäre} $n^{\text{te}}$ Einheitswurzel und die $x$ unabhängige Variable sind, und wenden darauf die Sätze des vorigen Paragraphen an.

Wir untersuchen zunächst den Einfluss der linearen Permutationen auf $(\varepsilon, x)$; dazu genügt es, wenn wir den Einfluss der beiden erzeugenden Substitutionen
\Weq{}{1}{s = (h, h+1), \quad t = (h, gh)}
feststellen, worin das nach dem Modul $n$ genommene $h$ die Indices von $x$ durchläuft und $g$ eine primitive Wurzel der Primzahl $n$ bedeutet (\Go{\Here-s-1-180}{\S.\,180}).

Wenden wir aber auf
\Weq{}{2}{(\varepsilon, x) = x_0 + \varepsilon x_1 + \varepsilon^2 x_2 + \cdots + \varepsilon^{n-1}x_{n-1}}
die Substitution $s$ an, so geht diese Function über in
\[x_1 + \varepsilon x_2 + \varepsilon^2 x_3 + \cdots + \varepsilon^{n-1}x_0 = \varepsilon^{-1}(\varepsilon, x).\]

Der Einfluss der Substitution $s$ ist also, dass
\[(\varepsilon, x) \quad \text{in} \quad \varepsilon^{-1}(\varepsilon, x)\]
übergeht.

\NFolio{1}{634}Gehen wir nun zur Substitution $t$ über und setzen in
\Weq{}{2}{(\varepsilon, x) = x_0 + \sum\limits_{1,\,n-1}^{h}\varepsilon^h x_h}
$x_{gh}$ für $x_h$, so geht diese Function über in
\Weq{e-1-184-3}{3}{x_0 + \sum\limits_{1,\,n}^{h}\varepsilon^h x_{gh}.\Sic{1x157}}

In dieser Summe kann $h$ ein beliebiges Restsystem nach dem Modul $n$ durchlaufen mit Ausschluss von $0$, und wir können also $h$ durch $g^{-1}h$ ersetzen; dadurch wird die Summe \Go{\Here-e-1-184-3}{(3)}
\[x_0 + \sum\limits^{h}\varepsilon^{g^{-1}h}x_h = (\varepsilon^{g^{-1}}, x).\]

Wendet man die Permutationen $s$ und $t$ wiederholt an, so ergiebt sich der Einfluss von $s^\lambda, t^\lambda$, der in den Vertauschungen
\[(\varepsilon, x), \varepsilon^{-\lambda}(\varepsilon, x)\]
\[\Tight (\varepsilon, x), (\varepsilon^{g^{-\lambda}}, x)\]
besteht, speciell also für $\lambda = -1$
\[(\varepsilon, x), \varepsilon(\varepsilon, x)\]
\[\Tight (\varepsilon, x), (\varepsilon^{g}, x),\]
und wir bekommen den folgenden Satz:

4. {\itshape Die erzeugenden Permutationen der metacyklischen Gruppe, $s, t$, bewirken die Vertauschungen
\[(s)\colon (\varepsilon, x), \varepsilon^{-1}(\varepsilon, x); \qquad (s^{-1})\colon (\varepsilon, x), \varepsilon(\varepsilon, x)\]
\[\Tight (t)\colon (\varepsilon, x), (\varepsilon^{g^{-1}}, x); \qquad (t^{-1})\colon (\varepsilon, x), (\varepsilon^{g}, x).\]

}

Aus 2. und 4. aber ergiebt sich, weil $s$ die erzeugende Permutation der cyklischen Gruppe ist, die Folgerung:

5. {\itshape Stellt man die Functionen
\Weq{e-1-184-4}{4}{(\varepsilon, x)^n = \Phi(\varepsilon), \quad (\varepsilon^\lambda, x)(\varepsilon, x)^{-\lambda} = F(\varepsilon)}
in der Normalform [\Go{\Here-e-1-183-3}{\S.\,183, (3)}] dar, so sind die Coëfficienten cyklische Functionen von $x_0, x_1 \ldots x_{n-1}$ (\Go{\Here-s-1-163}{\S.\,163}).}

Hierin kann $\lambda$ jede beliebige ganze Zahl, die nicht durch $n$ theilbar ist, bedeuten.

Aus der Function $F(\varepsilon)$ entspringen, wenn wir $\lambda = g$ annehmen und für $\varepsilon$ seine $n-1$ verschiedenen Werthe setzen, $n-1$ Functionen, die alle durch $s$ ungeändert bleiben, und die wir folgendermaassen bezeichnen wollen:
\Weq{e-1-184-5}{5}{\Folio{1}{635}\begin{aligned}
(\varepsilon^{g}, x)(\varepsilon, x)^{-g} &= f_0\\
(\varepsilon^{g^2}, x)(\varepsilon^{g}, x)^{-g} &= f_1\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
(\varepsilon^{g^{n-1}}, x)(\varepsilon^{g^{n-2}}, x)^{-g} &= f_{n-2}.
\end{aligned}}
so dass also, wenn $(\varepsilon^{g}, x)(\varepsilon, x)^{-g} = f(\varepsilon)$ gesetzt wird,
\Weq{}{6}{f_h = f(\varepsilon^{g^h})}
ist. Wendet man auf \Go{\Here-e-1-184-5}{(5)} die Permutation $t^{-1}$ an, so erleiden, wie nach dem Theorem 4. zu sehen ist, die Functionen
\[f_0, f_1, f_2 \ldots f_{n-2}\]
eine cyklische Permutation $(0, 1, 2 \ldots n-2)$.

Ausserdem sind die Functionen $f_\nu$, so lange die $x$ variabel sind, wie man aus \Go{\Here-e-1-184-5}{(5)} ersieht, alle \emph{von einander verschieden} da sie in verschiedene lineare Factoren zerlegt sind.

Bilden wir also eine cyklische Function dieser $n-1$ Grössen
\Weq{}{7}{C(f_0, f_1, f_2 \ldots f_{n-2}),}
so bleibt diese sowohl durch $s$ als durch $t^{-1}$, also durch $t$ und die ganze metacyklische Gruppe ungeändert, und wir erhalten das Theorem:

6. \emph{Stellt man eine cyklische Function der Grössen $f_0, f_1 \ldots f_{n-1}$\Sic{1x158} in der Normalform dar, so sind die Coëfficienten metacyklische Functionen der Variablen $x_0, x_1 \ldots x_{n-1}$.}

Hierbei ist unter einer metacyklischen Function jede Function zu verstehen, die durch die Permutationen der linearen Gruppe ungeändert bleibt.

Die Functionen $f_0, f_1 \ldots f_{n-2}$ gehen aber auch cyklisch in einander über, wenn man die $x$ ungeändert lässt, und für $\varepsilon$ die Substitution $(\varepsilon, \varepsilon^g)$ macht. Wenn also die cyklische Function $C$ von den $f$ in ihren Coëfficienten $\varepsilon$ nicht enthält, so bleibt $C$ durch sämmtliche Substitutionen $(\varepsilon, \varepsilon^h)$ ungeändert, und wir erhalten aus 3. das Theorem:

7. \emph{Ist $C(f_0, f_1 \ldots f_{n-2})$ eine cyklische Function der Grössen $f_0, f_1 \ldots f_{n-2}$ mit rationalen Coëfficienten, so ist $C$ eine metacyklische Function der Variablen $x_0, x_1 \ldots x_{n-1}$ mit rationalen Coëfficienten.}

Wenn wir die Functionen $f_0, f_1 \ldots f_{n-2}$, wie sie durch \Go{\Here-e-1-184-5}{(5)} gegeben sind, der Reihe nach zu den Potenzen $g^{n-2}, g^{n-3} \ldots 1$
\NFolio{1}{636}erheben und dann alles multipliciren, und wenn wir noch beachten, dass
$\varepsilon^{g^{n-1}} = \varepsilon$ ist, so heben sich im Product der
linken Seite der Gleichungen \Go{\Here-e-1-184-5}{(5)} alle Resolventen mit Ausnahme von
$(\varepsilon, x)$ heraus, und es folgt
\Weq{e-1-184-8}{8}{(\varepsilon, x)^{1-g^{n-1}} = f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

Bezeichnen wir nun mit $\lambda$ einen noch unbestimmten ganzzahligen
Exponenten, so leiten wir aus \Go{\Here-e-1-184-8}{(8)} die folgende Relation her:
\Weq{e-1-184-9}{9}{(\varepsilon^\lambda, x)^n = \left[ (\varepsilon, x)^{\frac{g^{n-1}-1}{n}} (\varepsilon^\lambda, x) \right]^n f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

Verstehen wir unter $g_1$ irgend eine feste primitive Wurzel von $n$, so
können wir $g = g_1 + l n$ setzen, worin $l$ eine beliebige ganze Zahl
bedeutet, da ja die primitiven Wurzeln nur bis auf Vielfache von $n$
definirt sind. Dann ist
\[g^{n-1} \equiv g_1^{n-1} + n(n-1) l g_1^{n-2} \pmod{n^2},\]
woraus
\[\frac{g^{n-1}-1}{n} \equiv \frac{g_1^{n-1}-1}{n} - l g^{n-2} \pmod{n},\]
und $l$ lässt sich so bestimmen, dass
\[\frac{g^{n-1}-1}{n} \equiv 1 \pmod{n}
\Sic{1x159}\]
wird.

In \Go{\Here-e-1-184-9}{(9)} setzen wir nun unter dieser Voraussetzung
\Weq{e-1-184-10}{10}{\lambda = \frac{g^{n-1}-1}{n} \equiv 1 \pmod{n},}
und wie in \Go{\Here-e-1-184-4}{(4)}
\Weq{}{11}{F(\varepsilon) = (\varepsilon^\lambda, x)(\varepsilon, x)^{-\lambda} = (\varepsilon, x)^{nk},}
worin $\varepsilon^\lambda = \varepsilon$ und $1 - \lambda$, was durch $n$
theilbar ist, $= nk$ gesetzt ist. Daraus erhalten wir
\Weq{e-1-184-12}{12}{(\varepsilon, x)^n = [F(\varepsilon)]^n f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

Diese Formeln lassen sich verallgemeinern, wenn man beachtet, dass die
Functionen $f_0, f_1 \ldots f_{n-2}$ eine cyklische Permutation erleiden,
wenn die Substitution $(\varepsilon, \varepsilon^g)$ ausgeführt wird.
Setzen wir also fest, dass $f_h = f_k$ sein soll, wenn $h \equiv k
\pmod{n-1}$ ist, und setzen
\Weq{e-1-184-13}{13}{F(\varepsilon^{g^\nu}) = F_\nu = (\varepsilon^{g^\nu}, x)^{nk},}
so ergiebt die Substitution $(\varepsilon, \varepsilon^{g^\nu})$ in \Go{\Here-e-1-184-12}{(12)}
\Weq{e-1-184-14}{14}{(\varepsilon^{g^\nu}, x)^n = F_\nu^n f_\nu^{g^{n-2}} f_{\nu+1}^{g^{n-3}} \cdots f_{\nu+n-2}.}

\NFolio{1}{637}Diese Formeln gelten für jedes $\nu$, wenn wir auch noch in Bezug auf die
$F_\nu$ festsetzen, dass $F_h = F_k$ sein soll, wenn $h \equiv k
\pmod{n-1}$ ist. Es ergiebt sich dann aus 4., dass die Functionen $F_0,
F_1 \ldots F_{n-2}$ durch die Substitution $s$ ungeändert bleiben, und
durch $t^{-1}$ eine cyklische Permutation erfahren.

Wenn wir hier die Exponenten auf ihre kleinsten positiven Reste nach dem
Modul $n$ reduciren wollen, so setzen wir
\Weq{e-1-184-15}{15}{g^\nu = n q_\nu + r_\nu, \quad 0 < r_\nu < n, \quad r_0 = 1,}
und die Zahlen $r_\nu$ fallen in irgend einer Reihenfolge mit den Zahlen
$1, 2 \ldots n-1$ zusammen, so dass $r_0$ immer $= 1$ ist.

Dann wird nach \Go{\Here-e-1-184-5}{(5)}
\Weq{e-1-184-16}{16}{f_{\nu-1} = (\varepsilon^{r_\nu}, x)(\varepsilon^{r_{\nu-1}}, x)^{-g},}
und wir setzen noch
\Weq{e-1-184-17}{17}{\Phi_\nu = F_\nu f_\nu^{q_{n-2}} f_{\nu+1}^{q_{n-3}} \cdots f_{\nu+n-3},\Sic{1x160}}
und erhalten aus \Go{\Here-e-1-184-14}{(14)}
\Weq{e-1-184-18}{18}{(\varepsilon^{r_\nu}, x)^n = \Phi_\nu^n f_\nu^{r_{n-2}} f_{\nu+1}^{r_{n-3}} \cdots f_{\nu+n-2}^{r_0}.}

Die Exponenten $r_\nu$ bleiben ungeändert, wenn $g$ durch $g - l n$
ersetzt wird, sind also von der Bedingung \Go{\Here-e-1-184-10}{(10)} unabhängig und können aus
einer \emph{beliebigen} primitiven Wurzel $g$ abgeleitet werden.

Die charakteristischen Eigenschaften der in diesen Formeln vorkommenden
Functionen $f_\nu, F_\nu, \Phi_\nu$, deren Gesammtheit wir mit $\omega_\nu$
bezeichnen wollen, sind, um es nochmals zu wiederholen, folgende:

$\alpha)$ \emph{Durch die cyklische Permutation $s = (h, h+1)$ unter den
Indices von $x$ ändern sich die Functionen $\omega_\nu$ nicht.}

$\beta)$ \emph{Durch die lineare Permutation $t^{-1} = (h, g^{-1} h)$ unter den
Indices der $x$ wird unter den Indices der $\omega$ die cyklische
Permutation $(0, 1, 2 \ldots n-2)$ hervorgerufen.}

$\gamma)$ \emph{Durch die Substitution $\sigma = (\varepsilon, \varepsilon^g)$
wird unter den Indices von $\omega$ dieselbe cyklische Permutation
$(0, 1, 2 \ldots n-2)$ bewirkt.}

$\delta)$ \emph{Die cyklischen Functionen von $\omega_\nu$ sind metacyklische
Functionen der $x$ und von $\varepsilon$ frei.}

\NFolio{1}{638}Nach dem Satze von Lagrange (\Go{\Here-s-1-155}{\S.\,155}) kann man jede Function
$\Theta_\nu$, der die vier Eigenschaften $\alpha)$, $\beta)$, $\gamma)$,
$\delta)$ zukommen, rational im Körper $\Omega$ der metacyklischen
Functionen von $x$ durch eine von ihnen, $\omega_\nu$, ausdrücken, wenn
nur die $\omega_0,\Br  \omega_1 \ldots\Br  \omega_{n-2}$ von einander verschieden
sind; man kann also für diese Functionen die $f_\nu$ wählen.

Denn bedeutet $u$ eine Variable, und ist
\Weq{}{19}{(u - \omega_0)(u - \omega_1) \cdots (u - \omega_{n-2}) = \varphi(u),}
so gestattet die Function $\varphi(u)$ die Permutationen $s, t$ und auch
die Substitution $\sigma = (\varepsilon, \varepsilon^g)$; und ist also
nach dem Satze 3. des \Go{\Here-s-1-183}{\S.\,183} eine ganze Function von $u$ mit in Bezug auf
$x$ metacyklischen Coëfficienten und unabhängig von $\varepsilon$.

Ist nun also $\Theta_0,\Br  \Theta_1 \ldots\Br  \Theta_{n-2}$ ein
Functionensystem, dem die Eigenschaften $\alpha) \beta) \gamma) \delta)$
zukommen, so ist die Summe
\Weq{e-1-184-20}{20}{\sum\limits_{0,\,n-2}^{\nu} \frac{\Theta_\nu\, \varphi(u)}{u - \omega_\nu} = \chi(u)}
eine ganze Function $(n-2)^{\text{ten}}$ Grades von $u$, die gleichfalls
die Substitutionen $s, t, \sigma$ gestattet und die also Coëfficienten in
$\Omega$ hat. Setzt man
\Weq{}{21}{\frac{\chi(u)}{\varphi'(u)} = \Theta(u)}
und setzt dann in \Go{\Here-e-1-184-20}{(20)} $u = \omega_\nu$, so folgt
\[\Theta_\nu = \Theta(\omega_\nu),\]
worin $\Theta$ eine rationale Function bedeutet, deren Coëfficienten
metacyklische Functionen der $x$ sind, und $\varepsilon$ nicht mehr
enthalten.

\WSec{1}{185}{Wurzeln metacyklischer Gleichungen.}{Wurzeln metacyklischer Gleichungen.}
Es sollen jetzt in den Formeln des vorigen Paragraphen für die Variablen
$x_0, x_1 \ldots x_{n-1}$ die Wurzeln $\xi_0, \xi_1 \ldots \xi_{n-1}$
einer in irgend einem Körper $\mathfrak{K}$
irreduciblen metacyklischen Gleichung vom Grade $n$ eingeführt werden,
und zwar in der Reihenfolge, dass die metacyklischen Functionen der
$\xi$ rational (in $\mathfrak{K}$) sind, was nach den Sätzen des vorigen
Abschnittes immer möglich ist. Wir machen aber dabei zunächst noch zwei
beschränkende Voraussetzungen,
\NFolio{1}{639}von denen wir nachträglich das Resultat wieder befreien
werden. Diese Voraussetzungen sind:

1. dass durch diese Substitution der $\xi$ für die $x$ keine
der Resolventen $(\varepsilon, \xi)$, in der $\varepsilon$ eine
imaginäre $n^{\text{te}}$ Einheitswurzel ist, verschwindet.

Nach \Go{\Here-e-1-184-13}{(13)}, \Go{\Here-e-1-184-16}{(16)}, \Go{\Here-e-1-184-17}{(17), \S.\,184} bekommen dann die Functionen $f_\nu, F_\nu,
\Phi_\nu$ bestimmte von Null verschiedene Werthe und wir machen die
zweite Voraussetzung,

2. dass durch dieselbe Substitution nicht zwei der Functionen
$f_0, f_1 \ldots f_{n-1}$\Sic{1x161} einander gleich werden.

Wir nehmen an, es gehe durch die Substitution der $\xi$ für die $x$
\[f_0, f_1 \ldots f_{n-2}\]
in
\[k_0, k_1 \ldots k_{n-2},\]
so dass also die $k_0, k_1 \ldots k_{n-2}$ von einander verschieden sind,
und
\[\Phi_0, \Phi_1 \ldots \Phi_{n-2}\]
in
\[K_0, K_1 \ldots K_{n-2}\]
über, wo aber unter den $K$ auch gleiche vorkommen können.

Wegen der Eigenschaft $\delta)$ der Functionen $f_\nu$ sind die Grössen
$k_0, k_1 \ldots k_{n-2}$ die Wurzeln einer cyklischen Gleichung
$(n-1)^{\text{ten}}$ (also geraden) Grades $\psi(u) = 0$, so dass, wenn
$u$ eine Variable bedeutet,
\Weq{}{1}{\psi(u) = (u - k_0)(u - k_1) \cdots (u - k_{n-2})}
eine Function $(n-1)^{\text{ten}}$ Grades von $u$ mit rationalen
Coëfficienten ist. Die Grössen $k_0, k_1 \ldots k_{n-2}$ können rational
durcheinander ausgedrückt werden in der Form
\Weq{}{2}{k_1 = \Theta(k_0), \quad k_2 = \Theta(k_1), \ldots k_{n-1} = \Theta(k_{n-2}), \quad k_0 = \Theta(k_{n-1})\Sic{1x162}}

(\Go{\Here-s-1-163}{\S.\,163}).

Ebenso können die Grössen $K_\nu$ nach dem Schlusssatze des \Go{\Here-s-1-184}{\S.\,184} durch
die $k_\nu$ ausgedrückt werden, und zwar in der Form
\Weq{}{3}{K_0 = \Phi(k_0), \quad K_1 = \Phi(k_1), \ldots K_{n-2} = \Phi(k_{n-2}),}
worin $\Phi$ eine rationale Function (in $\mathfrak{K}$) bedeutet.

Danach liefert uns die Formel \Go{\Here-e-1-184-18}{(18), \S.\,184} folgendes Resultat:

Wir setzen
zur Abkürzung
\Weq{}{4}{\tau_\nu = \sqrt[n]{k_\nu},}
\NFolio{1}{640}und erhalten
\Weq{e-1-185-5}{5}{(\varepsilon^{r_\nu}, \xi) = K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0},}
und wenn man diese Formeln alle addirt, und noch die rationale Grösse $(1, x) = A$\Sic{1x163} setzt:
\Weq{e-1-185-6}{6}{n\xi_0 = A + \sum\limits_{0,\,n-2}^{\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0}.}

Nach \Go{\Here-e-1-184-16}{\S.\,184, (16)} und \Go{\Here-e-1-184-17}{(17)} sind die Grössen $K_\nu$ und $k_\nu$ alle von Null verschieden.

Durch \Go{\Here-e-1-185-6}{(6)} ist eine der Wurzeln $\xi$ dargestellt.

Setzen wir zur Abkürzung
\[R_\nu = k_\nu^{r_{n-2}} k_{\nu+1}^{r_{n-3}} \ldots k_{\nu+n-2}\]
und schreiben \Go{\Here-e-1-185-6}{(6)} in der Form
\Weq{e-1-185-7}{7}{n\xi_0 = A + K_0 \sqrt[n]{R_0} + K_1 \sqrt[n]{R_1} + \cdots + K_{n-2} \sqrt[n]{R_{n-2}},}
so ist also $\xi_0$ durch $n-1$ Radicale $n^{\text{ten}}$ Grades ausgedrückt, von denen jedes an sich $n$ verschiedene Werthe haben kann. Diese Werthe können aber nicht von einander unabhängig sein, weil sonst die Anzahl der Werthe von $\xi$, die sich aus \Go{\Here-e-1-185-7}{(7)} ergeben, zu gross wäre. Man erhält in der That aus \Go{\Here-e-1-185-5}{(5)}, wenn man nach \Go{\Here-e-1-184-16}{\S.\,184, (16)}
\[(\varepsilon^{r_\nu}, \xi) (\varepsilon^{r_{\nu-1}}, \xi)^{-g} = k_{\nu-1}\]
setzt,
\Weq{e-1-185-8}{8}{K_\nu \sqrt[n]{R_\nu} = K_{\nu-1}^g k_{\nu-1} \left( \sqrt[n]{R_{\nu-1}} \right)^g,}
und kann also hiernach alle diese Radicale rational durch eines von ihnen und durch $k_\nu$ ausdrücken.

Der Ausdruck \Go{\Here-e-1-185-6}{(6)} hat aber vor \Go{\Here-e-1-185-7}{(7)} den grossen Vorzug, \emph{dass er, wie man auch die $n-1$ Radicale $\sqrt[n]{k_\nu}$ bestimmen mag, doch nur $n$ verschiedene Werthe, nämlich die $n$ Wurzeln $\xi$ darstellt}.

Um dies nachzuweisen, bezeichnen wir mit $\varepsilon_0,\Br  \varepsilon_1 \ldots\Br  \varepsilon_{n-2}$ irgend ein beliebiges System $n^{\text{ter}}$ Einheitswurzeln, und ersetzen in \Go{\Here-e-1-185-5}{(5)}
\[\sqrt[n]{k_0}, \quad \sqrt[n]{k_1} \ldots \sqrt[n]{k_{n-2}}\]
durch
\[\varepsilon_0 \sqrt[n]{k_0}, \; \varepsilon_1 \sqrt[n]{k_1} \ldots \varepsilon_{n-2} \sqrt[n]{k_{n-2}}:\]
\NFolio{1}{641}Dann geht \Go{\Here-e-1-185-5}{(5)} in\Sic{1x164} eine andere Form über, die wir so darstellen
\Weq{}{9}{n\xi = A + \sum\limits_{0,\,n-2}^{\nu} E_\nu K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0},}
worin $E_\nu$ eine $n^{\text{te}}$ Einheitswurzel ist, die durch $\varepsilon$ so ausgedrückt wird:
\Weq{e-1-185-10}{10}{E_\nu = \varepsilon_\nu^{r_{n-2}} \varepsilon_{\nu+1}^{r_{n-3}} \ldots \varepsilon_{\nu+n-2}^{r_0}.}

Nun ist nach der Definition von $r_\nu$ [\Go{\Here-e-1-184-15}{\S.\,184, (15)}]
\Weq{}{11}{r_\nu \equiv g r_{\nu-1} \pmod{n},}
und nach \Go{\Here-e-1-185-10}{(10)}, da der Index von $r$ nach dem Modul $n-1$ zu nehmen ist,
\[E_{\nu-1} = \varepsilon_{\nu-1}^{r_{n-2}} \varepsilon_\nu^{r_{n-3}} \ldots \varepsilon_{\nu+n-3}^{r_0}\]
\[\Tight E_{\nu-1}^g = \varepsilon_\nu^{r_{n-2}} \varepsilon_{\nu+1}^{r_{n-3}} \ldots \varepsilon_{\nu-1}^{r_0},\]
also
\Weq{e-1-185-12}{12}{E_\nu = E_{\nu-1}^g = E_0^{r_\nu}.}

Sind also die $\varepsilon$ irgend wie bestimmt, so ergiebt sich
\Weq{}{13}{E_0 = \varepsilon_0^{r_{n-2}} \varepsilon_1^{r_{n-3}} \ldots \varepsilon_{n-2}^{r_0},}
und dadurch sind nach \Go{\Here-e-1-185-12}{(12)} die übrigen $E_\nu$ vollkommen bestimmt. Also ergeben sich in der That nur $n$ Werthe aus \Go{\Here-e-1-185-6}{(6)}, die man z.\,B. dadurch erhalten kann, dass man \emph{einem} der Radicale $\tau_\nu$ seine verschiedenen Werthe beilegt. (Man vergleiche hiermit die Cayley'sche Auflösung der cubischen Gleichungen \Go{\Here-s-1-36}{\S.\,36}.)

Will man die Grössen $\xi_0, \xi_1 \ldots \xi_{n-1}$ in der Reihenfolge bestimmen, die der Bildung der cyklischen und metacyklischen Gruppe zu Grunde liegt, so muss man in \Go{\Here-e-1-185-5}{(5)} vor der Summation mit $\varepsilon^{-h r_\nu}$ multipliciren und findet (\Go{\Here-s-1-133}{\S.\,133})
\Weq{}{14}{n\xi_h = A + \sum\limits^{\nu} \varepsilon^{-h r_\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0},}
worin eine veränderte Bestimmung der Radicale nur eine cyklische Vertauschung der $\xi_h$ bedingt.

\WSec{1}{186}{Befreiung von den beschränkenden Voraussetzungen.}{Befreiung von den beschränkenden Voraussetzungen.}
Es wäre eine wesentliche Beschränkung dieser Untersuchungen über auflösbare Gleichungen, wenn die Voraussetzungen 1., 2. des vorigen Paragraphen aufrecht erhalten werden müssten.

\NFolio{1}{642}Das ist aber nicht nothwendig, wie wir jetzt nachweisen wollen.

Es seien jetzt $\eta_0, \eta_1 \ldots \eta_{n-1}$ die $n$ Wurzeln \emph{irgend einer} irreduciblen metacyklischen Gleichung $n^{\text{ten}}$ Grades.

Wir führen die neuen Unbekannten $\xi_0, \xi_1 \ldots \xi_{n-1}$ durch ein System von Gleichungen
\Weq{e-1-186-1}{1}{\xi_0 = \psi(\eta_0), \quad \xi_1 = \psi(\eta_1), \ldots \xi_{n-1} = \psi(\eta_{n-1})}
ein, worin $\psi(y)$ eine ganze Function $(n-1)^{\text{ten}}$ Grades
\Weq{}{2}{\psi(y) = a_0 + a_1 y + a_2 y^2 + \cdots + a_{n-1} y^{n-1}}
mit unbestimmten Coëfficienten aus dem Körper $\mathfrak{K}$ bedeuten soll. Wir nehmen aber an, dass die $n$ Grössen $\xi_0, \xi_1 \ldots \xi_{n-1}$ von einander verschieden sind; dann sind auch die $\xi$ die Wurzeln einer irreduciblen metacyklischen Gleichung, und durch \Go{\Here-e-1-186-1}{(1)} ist eine Tschirnhausen-Transformation ausgedrückt (\Go{\Here-s-1-52}{\S.\,52}); $\xi_0$ ist ein primitives Element des Körpers $\mathfrak{K}(\eta_0)$; folglich sind die Körper $\mathfrak{K}(\xi_0)$ und $\mathfrak{K}(\eta_0)$ und ebenso die conjugirten Körper $\mathfrak{K}(\xi_r)$ und $\mathfrak{K}(\eta_r)$ mit einander identisch. Es ist also auch, wenn
\Weq{e-1-186-3}{3}{\chi(x) = b_0 + b_1 x + b_2 x^2 + \cdots + b_{n-1} x^{n-1}}
gesetzt wird, worin die Coëfficienten $b$ gleichfalls Grössen in $\mathfrak{K}$ sind,
\Weq{}{4}{\eta_0 = \chi(\xi_0), \quad \eta_1 = \chi(\xi_1) \ldots \eta_{n-1} = \chi(\xi_{n-1}).}

Es ist nun leicht einzusehen, dass man über die Coëfficienten $a_0, a_1 \ldots a_{n-1}$ in \Go{\Here-e-1-186-1}{(1)} so verfügen kann, dass die Voraussetzungen 1. und 2. \Go{\Here-s-1-185}{des vorigen Paragraphen} für die $\xi$ erfüllt sind.

Denn betrachten wir die $a$ als unabhängige Variable, so werden die durch \Go{\Here-e-1-186-1}{(1)} bestimmten $\xi$ gleichfalls Variable, die mit den $a$ durch eine lineare Substitution mit nicht verschwindender Determinante zusammenhängen. Die Determinante dieser Substitution ist nämlich
\[\begin{vmatrix}
1, & \eta_0, & \eta_0^2 & \ldots & \eta_0^{n-1} \\
1, & \eta_1, & \eta_1^2 & \ldots & \eta_1^{n-1} \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
1, & \eta_{n-1}, & \eta_{n-1}^2 & \ldots & \eta_{n-1}^{n-1}
\end{vmatrix},\]
d.\,h. gleich dem Differenzenproduct der $\eta$, das nach der Voraussetzung von Null verschieden ist.

Die Functionen $(\varepsilon, x)$ und die Differenzen $f_\alpha - f_\beta$, die nach \Go{\Here-s-1-184}{\S.\,184} nicht verschwindende Functionen der Variablen $x_0, x_1 \ldots x_{n-1}$
\NFolio{1}{643}sind, gehen also, wenn für die $x$ die Substitution $x_h = \psi(\eta_h)$ gemacht wird, in Functionen der Variablen $a$ über, die auch nicht identisch verschwinden können. Nach dem Satze \Go{\Here-s-1-143}{\S.\,143}, 1. kann man also für die Grössen $a_0, a_1 \ldots a_{n-1}$ solche rationale Zahlen setzen, dass die Functionen $(\varepsilon, x)$ und die Differenzen $f_\alpha - f_\beta$, die dann also in $(\varepsilon, \xi)$ und in $k_\alpha - k_\beta$ übergehen, von Null verschieden werden, und dass auch die $\xi_h$ von einander verschieden bleiben, was zu beweisen war.

Nachdem also dies festgestellt ist, führen wir das System der Variablen $x_0, x_1 \ldots x_{n-1}$ und ein davon abhängiges System von Variablen $y$
\Weq{}{5}{y_0 = \chi(x_0), \quad y_1 = \chi(x_1), \ldots y_{n-1} = \chi(x_{n-1})}
ein, worin $\chi$ die Function \Go{\Here-e-1-186-3}{(3)} bedeutet, und setzen
\Weq{e-1-186-6}{6}{\dfrac{(\varepsilon^{r_\nu}, y)}{(\varepsilon^{r_\nu}, x)} = \Theta_\nu.}

Wird auf die Indices der $x$ irgend eine Permutation angewandt, so erleiden die Indices der $y$ die gleiche Permutation. Wenn wir also auf \Go{\Here-e-1-186-6}{(6)} die cyklische Permutation $s$ anwenden, so ändert sich $\Theta_\nu$ nicht (nach \Go{\Here-s-1-184}{\S.\,184}, 4.).

Wenn wir also $\Theta_\nu$ in der Normalform des \Go{\Here-s-1-183}{\S.\,183} darstellen, so sind seine Coëfficienten cyklische Functionen von $x_0, x_1 \ldots x_{n-1}$.

Wendet man auf $\Theta_\nu$ die Permutation $t^{-1} = (h, g^{-1}h)$ an, so geht $\Theta_\nu$ nach \Go{\Here-s-1-184}{\S.\,184}, 4. in $\Theta_{\nu+1}$ über, oder die $\Theta_\nu$ erleiden eine cyklische Permutation.

Denselben Erfolg hat aber auch die Substitution $\sigma = (\varepsilon, \varepsilon^g)$, und also hat das System der Functionen $\Theta_0,\Br  \Theta_1 \ldots\Br  \Theta_{n-2}$ die Eigenschaften $\alpha)\ \beta)\ \gamma)\ \delta)$ (\Go{\Here-s-1-184}{\S.\,184}).

Nach dem am Ende des \Go{\Here-s-1-184}{\S.\,184} bewiesenen Satze geht also, wenn wir die $x$ durch die $\xi$ und folglich die $y$ durch die $\eta$ ersetzen, $\Theta_\nu$ in eine rationale Function von $k_\nu$
\Weq{}{7}{Q_\nu = Q(k_\nu)}
über, und aus \Go{\Here-e-1-186-6}{(6)} ergiebt sich
\Weq{}{8}{(\varepsilon^{r_\nu}, \eta) = Q_\nu (\varepsilon^{r_\nu}, \xi).}
Wenn man hierin für $(\varepsilon^{r_\nu}, \xi)$ den Ausdruck \Go{\Here-e-1-185-5}{(5), \S.\,185} substituirt, so erhält man für $(\varepsilon^{r_\nu}, \eta)$ einen Ausdruck von ganz derselben Form, nur mit dem Unterschiede, dass an Stelle von $K_\nu$ getreten ist $Q_\nu K_\nu$. Die Functionen $Q_\nu K_\nu$ haben im Wesentlichen dieselben Eigenschaften, wie die Function $K_\nu$, nur dass sie auch
\NFolio{1}{644}zum Theil Null sein können. Durch dieselbe Veränderung ergiebt
dann \Go{\Here-e-1-185-6}{\S.\,185 (6)} den Werth von $\eta_0$.

Damit sind also die beschränkenden Voraussetzungen des
\Go{\Here-s-1-185}{\S.\,185} beseitigt, und wir haben das allgemeine Theorem:

I. \emph{Jede Wurzel $\xi$ einer metacyklischen Gleichung
vom Primzahlgrad $n$ kann in der Form dargestellt
werden}
\Weq{e-1-186-9}{9}{\xi = A + \sum\limits_{0,\,n-2}^{\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0},}
\emph{worin $A$ eine rationale Grösse, $k_0, k_1 \dots k_{n-2}$ die
von einander und von Null verschiedenen Wurzeln einer cyklischen
Gleichung $(n-1)^{\text{ten}}$ Grades, $K_\nu$ eine rationale Function
von $k_\nu$ ist, deren Form für alle $\nu$ dieselbe ist. Die Exponenten
$r_0, r_1 \dots r_{n-2}$ sind die kleinsten positiven Reste der
Zahlen $1, g, g^2 \dots g^{n-2}$, wenn $g$ eine primitive
Wurzel von $n$ ist. Die $n$ Werthe, die man aus \Go{\Here-e-1-186-9}{(9)}
erhält, wenn man den Radicalen $\tau_\nu = \sqrt[n]{k_\nu}$ ihre verschiedenen
Werthe beilegt, sind die $n$ Wurzeln
einer und derselben rationalen Gleichung}.

Die Formel \Go{\Here-e-1-186-9}{(9)} ergiebt sich aus \Go{\Here-e-1-185-6}{\S.\,185 (6)}, wenn $A$ und $K_\nu$
durch $nA$ und $nK_\nu$ ersetzt wird, was zur Vereinfachung geschehen
ist.

Das Theorem I. lässt sich nun aber auch umkehren.

Um das nachzuweisen, bezeichnen wir mit $\varepsilon$ irgend eine
imaginäre $n^{\text{te}}$ Einheitswurzel und setzen
\Weq{e-1-186-10}{10}{\begin{aligned}\xi_h &= A + \sum\limits_{0,\,n-2}^{\nu} \varepsilon^{h r_\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0}\\ h &= 0, 1, 2 \dots n-1,\end{aligned}}
oder abgekürzt
\Weq{e-1-186-11}{11}{\xi_h = A + \sum\limits_{0,\,n-2}^{\nu} \varepsilon^{h r_\nu} K_\nu \sqrt[n]{R_\nu},}
worin wie früher
\Weq{e-1-186-12}{12}{\sqrt[n]{R_\nu} = \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0}}
gesetzt ist. Wir haben nun die Aenderungen zu untersuchen,
die sich für $\xi_h$ ergeben, wenn wir

1. eines der Radicale $\tau_\nu = \sqrt[n]{k_\nu}$ anders bestimmen und

2. die $k_0, k_1 \dots k_{n-2}$ cyklisch vertauschen.

\NFolio{1}{645}Wir wollen einem der Radicale, etwa dem $\tau_\alpha$, ein anderes Vorzeichen geben, also die Vertauschung
\Weq{e-1-186-13}{13}{(\tau_\alpha,\ \varepsilon^\beta \tau_\alpha)}
machen, wo $\beta$ ein beliebiger Exponent sein kann, und $\alpha$ einer der Indices $0, 1 \ldots n-2$ ist.

In \Go{\Here-e-1-186-12}{(12)} hat das Radical $\tau_\alpha$ den Exponenten $r_{n+\nu-\alpha-2} = r_{\nu-\alpha-1}$, und also entspricht der Vertauschung \Go{\Here-e-1-186-13}{(13)} die Vertauschung
\Weq{}{14}{\left(\sqrt[n]{R_\nu},\ \varepsilon^{\beta r_{\nu-\alpha-1}} \sqrt[n]{R_\nu}\right).}

Nun ist nach der Bedeutung der Zahlen $r$ allgemein $r_{\alpha+\beta} \equiv r_\alpha r_\beta \pmod{n}$, und wenn man also die Vertauschung \Go{\Here-e-1-186-13}{(13)} in \Go{\Here-e-1-186-11}{(11)} einführt, so geht $h$ in $h + \beta r_{-\alpha-1}$ über.

1. Es ruft also die Vertauschung \Go{\Here-e-1-186-13}{(13)} unter den Indices von $\xi$ die cyklische Permutation
\[(h,\ h + \beta r_{-\alpha-1})\]
hervor.

Machen wir zweitens die cyklische Permutation
\Weq{e-1-186-15}{15}{(\tau_0,\ \tau_1, \ldots \tau_{n-2}),}
so entspricht diese den Vertauschungen
\Weq{}{16}{\left(\sqrt[n]{R_\nu},\ \sqrt[n]{R_{\nu+1}}\right), \quad (K_\nu, K_{\nu+1}), \quad \nu = 0, 1, 2 \ldots n-2,}
und $\xi_h$ geht über in
\[A + \sum\limits^{\nu} \varepsilon^{h r_\nu} K_{\nu+1} \sqrt[n]{R_{\nu+1}} = A + \sum \varepsilon^{h r_{\nu-1}} K_\nu \sqrt[n]{R_\nu}\]
\[\Tight = A + \sum \varepsilon^{h g^{-1} r_\nu} K_\nu \sqrt[n]{R_\nu}.\]

2. Demnach erleiden die Indices von $\xi$ durch die Permutation \Go{\Here-e-1-186-15}{(15)} die Permutation
\[(h,\ g^{-1} h).\]

Betrachten wir nun irgend eine rationale symmetrische (oder auch nur metacyklische) Function der $\xi$:
\[S(\xi_0,\ \xi_1 \ldots \xi_{n-1}),\]
so erhalten wir, wenn wir die Werthe \Go{\Here-e-1-186-10}{(10)} einführen, daraus eine rationale Function der Radicale
\[\tau_0,\ \tau_1, \ldots \tau_{n-2}.\]

Diese Function ändert sich aber nicht, wenn man einem dieser Radicale einen anderen seiner $n$ Werthe giebt, und folglich muss die Function rational von $k_0, k_1 \ldots k_{n-2}$ abhängen. Wegen
\NFolio{1}{646}2. ändert sich diese Function aber auch nicht, wenn unter den $k_\nu$ die cyklische Permutation $(k_0, k_1 \ldots k_{n-2})$ vorgenommen wird, und weil nun die Grössen $k_\nu$ die Wurzeln einer cyklischen Gleichung im Körper $\mathfrak{K}$ sind, so ist die Function $S(\xi_0, \xi_1 \ldots \xi_{n-2})$\Sic{1x165} eine Grösse in $\mathfrak{K}$, d.\,h. rational. Wendet man dies auf die Coëfficienten der Gleichung an, deren Wurzeln die Grössen \Go{\Here-e-1-186-10}{(10)} sind, so folgt, dass diese Grössen die Wurzeln einer Gleichung $n^{\text{ten}}$ Grades in $\mathfrak{K}$ sind.

Was die Irreducibilität dieser Gleichung betrifft, so ist darüber Folgendes zu bemerken:

Die Radicale $\sqrt[n]{R_\nu}$ sind, wenn eines von ihnen rational ist, alle rational\Sic{1x166}, und wenn eines irrational ist, sind es die anderen auch [\Go{\Here-e-1-185-8}{\S.\,185, (8)}]. Welcher der beiden Fälle eintritt, hängt also nach \Go{\Here-s-1-179}{\S.\,179} davon ab, ob die Function $x^n - R_0$ in $\mathfrak{K}$ reducibel oder irreducibel ist. Ist sie reducibel, so ist eine der Grössen $\xi_h$ im Körper $\mathfrak{K}$ rational, und die Gleichung für $\xi$ ist reducibel. Alle Grössen $\xi$ sind\Sic{1x167} in dem Körper $\mathfrak{K}(\varepsilon)$ enthalten, dessen Grad höchstens gleich $n-1$ ist.

Ist aber $\sqrt[n]{R_0}$ irrational, so ist $x^n - R_0$ in $\mathfrak{K}$ irreducibel. Jede Gleichung $\Phi(\xi_0) = 0$ geht durch Substitution des Werthes von $\xi_0$ in eine Gleichung $\Psi\!\left(\sqrt[n]{R_0}\right) = 0$ über, deren Coëfficienten in $\mathfrak{K}$ enthalten sind, und die also bestehen bleiben muss, wenn $\sqrt[n]{R_0}$ durch irgend einen seiner $n$ Werthe ersetzt wird.

Dadurch geht aber $\xi_0$ in jeden der Werthe $\xi_0, \xi_1 \ldots \xi_{n-1}$ über, d.\,h. die Gleichung $n^{\text{ten}}$ Grades, deren Wurzeln die $n$ Grössen $\xi$ sind, ist in $\mathfrak{K}$ irreducibel.

Wir können also das Theorem I. so umkehren:

II. \emph{Jede in der Form \Go{\Here-e-1-186-9}{(9)} enthaltene Grösse $\xi$ ist die Wurzel einer Gleichung $n^{\text{ten}}$ Grades in $\mathfrak{K}$, und diese Gleichung ist irreducibel, wenn man von dem speciellen Falle absieht, dass eine ihrer Wurzeln rational, die anderen in $\mathfrak{K}(\varepsilon)$\Sic{1x168} enthalten sind}.

\NextFolio{1}{647}\WSec{1}{187}{Realitätsverhältnisse.}{Realitätsverhältnisse.}
Wenn der Körper $\mathfrak{K}$ ein reeller ist, so giebt es, wie wir im \Go{\Here-s-1-180}{\S.\,180} gesehen haben, zwei Arten von metacyklischen Gleichungen von Primzahlgrad $n$, solche mit einer reellen und $n-1$ imaginären Wurzeln und solche mit lauter reellen Wurzeln. Ebenso haben wir im \Go{\Here-s-1-165}{\S.\,165} gesehen, dass es zwei Arten von cyklischen Gleichungen eines geraden Grades giebt, nämlich solche mit lauter reellen und solche mit lauter imaginären Wurzeln.

Wenn nun die cyklische Gleichung, deren Wurzeln die Grössen $k_0, k_1 \ldots k_{n-1}$ sind\Sic{1x169}, zur ersten Art gehört, wenn also $k_0, k_1 \ldots k_{n-1}$ reell sind und die Radicale $\tau_0, \tau_1, \ldots \tau_{n-1}$ auch reell genommen werden, so zeigt die Formel \Go{\Here-e-1-186-10}{(10) \S.\,186}, dass $\xi_0$ reell, $\xi_h$ und $\xi_{-h}$ conjugirt imaginär sind.

Wenn andererseits die $k$ imaginär sind, so ist nach \Go{\Here-s-1-165}{\S.\,165} $k_\nu$ und $k_{\nu+\frac{n-1}{2}}$ conjugirt imaginär, und nach der Formel \Go{\Here-e-1-185-8}{(8) in \S.\,185} können wir setzen, wenn $\Phi$ eine rationale Function bedeutet,
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}} = \Phi(k_\nu) \left(\sqrt[n]{R_\nu}\right)^{g^{\frac{n-1}{2}}},\]
oder auch
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}}\ \sqrt[n]{R_\nu} = \Phi(k_\nu) \left(\sqrt[n]{R_\nu}\right)^{g^{\frac{n-1}{2}}+1}.\]

Weil nun $g$ eine primitive Wurzel von $n$ ist, so ist $g^{\frac{n-1}{2}}+1$ durch $n$ theilbar, und die rechte Seite wird daher rational. Bedeutet also $\Psi$ eine rationale Function, so ist
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}}\ \sqrt[n]{R_\nu} = \Psi(k_\nu),\]
und diese Formel zeigt, dass
\[\Psi(k_\nu) = \Psi\!\left(k_{\nu+\frac{n-1}{2}}\right),\]
also dass $\Psi(k_\nu)$ reell ist. Daraus folgt, dass
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}} \quad \text{und} \quad \sqrt[n]{R_\nu}\]
\NFolio{1}{648}conjugirt imaginär sind; denn erstens sind ihre $n^{\text{ten}}$ Potenzen conjugirt
imaginär, sie selbst also zunächst bis auf eine $n^{\text{te}}$ Einheitswurzel als
Factor. Da aber ihr Product reell ist, so muss diese $n^{\text{te}}$ Einheitswurzel
$= 1$ sein. Da nun ausserdem
\[r_\nu \equiv - r_{\nu + \frac{n-1}{2}} \pmod{n}\]
ist, so zeigt die Formel \Go{\Here-e-1-186-11}{(11)}, dass in diesem Falle die Wurzeln $\xi_z$ alle reell sind.

Damit ist also der Satz für einen reellen Körper $\mathfrak{K}$ bewiesen:

\emph{Hat die cyklische Gleichung, deren Wurzeln die $k_0$, $k_1 \ldots k_{n-2}$ sind, reelle
Wurzeln, so ist von den Wurzeln $\xi$ eine reell, die übrigen imaginär; hat diese
cyklische Gleichung imaginäre Wurzeln, so sind alle $\xi$ reell.}

\WSec{1}{188}{Metacyklische Gleichungen fünften Grades.}{Metacyklische Gleichungen fünften Grades.}
Durch die Sätze des vorangehenden Paragraphen sind die Wurzeln einer metacyklischen
Gleichung von Primzahlgrad in eine allgemein gültige Form gebracht, die es gestattet,
alle diese Grössen wirklich zu bilden, wenn man die Kenntniss der Wurzeln cyklischer
Gleichungen voraussetzt. Ganze Systeme cyklischer Gleichungen jeden Grades liefert uns
z.\,B. die Kreistheilungstheorie, deren Wurzeln die Kreistheilungsperioden sind. So
können wir also beispielsweise für den Körper der rationalen Zahlen beliebig viele
metacyklische Gleichungen bilden. Dass darin alle diese Gleichungen im Körper der
rationalen Zahlen enthalten sind, ist ein sehr merkwürdiger von Kronecker
herrührender Satz, den wir im zweiten Bande kennen lernen werden. Hier wollen wir als
Anwendung und Veranschaulichung des Vorhergehenden noch die specielle Aufgabe
behandeln, in einem beliebigen Körper $\mathfrak{K}$ die Wurzeln aller metacyklischen
Gleichungen fünften Grades zu finden.

Dazu ist erforderlich und hinreichend, dass wir die Wurzeln $k_0, k_1, k_2, k_3$ einer
cyklischen Gleichung vierten Grades allgemein bestimmen, und zwar unter der
Voraussetzung, dass $k_0, k_1, k_2, k_3$ \emph{unter einander verschieden und keine
von ihnen Null} sei.

\NFolio{1}{649}Als Grundlage dient uns dabei die Function
\Weq{}{1}{w = (k_0 - k_2)(k_1 - k_3),}
die von Null verschieden sein muss, und die für einen reellen Körper $\mathfrak{K}$
immer reell ist, da entweder $k_0, k_1, k_2, k_3$ reell sind oder $k_0, k_2$ und
$k_1, k_3$ zwei conjugirt imaginäre Paare bilden.

Bei der cyklischen Permutation $(0, 1, 2, 3)$ ändert $w$ sein Vorzeichen. Also ist das
Quadrat von $w$ eine cyklische Function, die nach Voraussetzung bekannt sein soll. Wir
setzen daher, indem wir durch die kleinen lateinischen Buchstaben $a, b, c \ldots$
Grössen in $\mathfrak{K}$, also rationale Grössen bezeichnen,
\Weq{e-1-188-2}{2}{w = 4\sqrt{c},}
und bemerken noch, dass jede Function der $k$, die durch die cyklische Permutation
$(0, 1, 2, 3)$ ihr Vorzeichen ändert, das Product einer rationalen Grösse mit
$\sqrt{c}$ ist.

Es handelt sich dann nur darum, cyklische Functionen in genügender Anzahl zu bilden, so
dass man die vier Grössen $k_0, k_1, k_2, k_3$ daraus berechnen und durch von einander
unabhängige rationale Grössen algebraisch ausdrücken kann.

Nun sind zwei weitere cyklische Functionen
\[(k_0 - k_2)^2 + (k_1 - k_3)^2, \qquad \frac{(k_0 - k_2)^2 - (k_1 - k_3)^2}{(k_0 - k_2)(k_1 - k_3)},\]
und wir bekommen also, wenn $a, b$ rationale Grössen sind,
\Weq{e-1-188-3}{3}{\begin{aligned}
(k_0 - k_2)^2 + (k_1 - k_3)^2 &= 8\,b \\
(k_0 - k_2)^2 - (k_1 - k_3)^2 &= 8\,a\sqrt{c}.
\end{aligned}}

Die drei rationalen Grössen $a, b, c$ sind aber nicht von einander unabhängig, sondern
es besteht nach \Go{\Here-e-1-188-2}{(2)} und \Go{\Here-e-1-188-3}{(3)} zwischen ihnen die Relation
\Weq{e-1-188-4}{4}{b^2 = c\,(1 + a^2).}

Aus \Go{\Here-e-1-188-3}{(3)} ergiebt sich ferner
\Weq{e-1-188-5}{5}{\begin{aligned}
k_0 - k_2 &= 2\sqrt{b + a\sqrt{c}} \\
k_1 - k_3 &= 2\sqrt{b - a\sqrt{c}},
\end{aligned}}
und zwischen den beiden Quadratwurzeln besteht die Relation
\Weq{e-1-188-6}{6}{\sqrt{c} = \sqrt{b + a\sqrt{c}}\; \sqrt{b - a\sqrt{c}}.}

Bezeichnen wir ferner mit $C$ und $B$ wieder zwei rationale Grössen, so ist
\Weq{}{7}{\Folio{1}{650}\begin{aligned}k_0+k_1+k_2+k_3 &= 4\,C,\\ k_0-k_1+k_2-k_3 &= 4\,B\sqrt{c},\end{aligned}}
also
\Weq{}{8}{\begin{aligned}k_0+k_2 &= 2\,(C+B\sqrt{c}),\\ k_1+k_3 &= 2\,(C-B\sqrt{c}),\end{aligned}}
wodurch nach \Go{\Here-e-1-188-5}{(5)} folgt:
\Weq{e-1-188-9}{9}{\begin{aligned}k_0 &= C+B\sqrt{c}+\sqrt{b+a\sqrt{c}}\\ k_1 &= C-B\sqrt{c}+\sqrt{b-a\sqrt{c}}\\ k_2 &= C+B\sqrt{c}-\sqrt{b+a\sqrt{c}}\\ k_3 &= C-B\sqrt{c}-\sqrt{b-a\sqrt{c}}.\end{aligned}}

Es ist auch umgekehrt leicht zu zeigen, dass diese Grössen
die Wurzeln einer biquadratischen cyklischen Gleichung sind.
Denn setzen wir zur Abkürzung
\Weq{}{10}{r = \sqrt{c}, \quad \varrho = \sqrt{b+a\sqrt{c}}, \quad \varrho' = \sqrt{b-a\sqrt{c}},}
also nach \Go{\Here-e-1-188-6}{(6)}
\[r = \varrho\varrho', \quad \varrho^2 = b+ar, \quad \varrho'^2 = b-ar,\]
so können wir jede rationale Function der $k_0, k_1, k_2, k_3$ als lineare
Function mit rationalen Coëfficienten von den sechs Radicalen
\[1, \quad r, \quad \varrho, \quad \varrho', \quad r\varrho, \quad r\varrho'\]
darstellen. Die cyklische Permutation $(k_0, k_1, k_2, k_3)$ entspricht
der Vertauschung
\[\begin{array}{lll}
r, & \varrho, & \varrho',\\
-r, & \varrho', & -\varrho,
\end{array}\]
und wenn man diese Vertauschung wiederholt, so sieht man,
dass eine cyklische Function der $k$ sich nicht ändern kann,
wenn in der linearen Darstellung durch diese sechs Grössen
folgende Vertauschungen gemacht werden:
\[\begin{array}{llllll}
1, & r, & \varrho, & \varrho', & r\varrho, & r\varrho'\\
1, & -r, & \varrho', & -\varrho, & -r\varrho', & r\varrho\\
1, & r, & -\varrho, & -\varrho', & -r\varrho, & -r\varrho'\\
1, & -r, & -\varrho', & \varrho, & r\varrho', & -r\varrho,
\end{array}\]
und wenn man die vier so sich ergebenden Ausdrücke addirt,
so erhält man für die cyklische Function der $k$ einen rationalen
Ausdruck.

Will man die biquadratische Gleichung bilden, deren Wurzeln
die $k$ sind, so führt man am besten $k - C = x$ als Unbekannte
\NFolio{1}{651}ein. Man bekommt so durch einfache Rechnung die Gleichung
\Weq{e-1-188-11}{11}{x^4 - 2\,(B^2c + b)\,x^2 - 4\,B\,a\,c\,x + B^4c^2 - 2\,B^2bc + c = 0.}

Die Darstellung der $k$ durch die Formeln \Go{\Here-e-1-188-9}{(9)} ist aber noch nicht vollständig befriedigend, weil zwischen den darin vorkommenden rationalen Grössen $a$, $b$, $c$ noch die Relation \Go{\Here-e-1-188-4}{(4)} stattfindet, und wir suchen eine Darstellung durch unabhängige Grössen.

Einen besonderen Fall müssen wir zunächst abmachen, nämlich $b = 0$, was $a = i$ zur Folge hat. Dann geben die Formeln \Go{\Here-e-1-188-9}{(9)}
\[\begin{aligned}
k_0 &= C + B\sqrt{c} + \frac{1+i}{\sqrt{2}}\sqrt[4]{c}\\
k_1 &= C - B\sqrt{c} + \frac{1-i}{\sqrt{2}}\sqrt[4]{c}\\
k_2 &= C + B\sqrt{c} - \frac{1+i}{\sqrt{2}}\sqrt[4]{c}\\
k_3 &= C - B\sqrt{c} - \frac{1-i}{\sqrt{2}}\sqrt[4]{c},
\end{aligned}\]
und die biquadratische Gleichung \Go{\Here-e-1-188-11}{(11)} wird
\[x^4 - 2\,B^2c\,x^2 - 4\,i\,B\,c\,x + B^4c^2 + c = 0.\]

Dieser Fall gehört aber nur dann hierher, wenn $i$ im Körper $\mathfrak{K}$ enthalten ist, also niemals bei reellen Körpern.

Wenn aber $b$ nicht verschwindet, so führen wir eine neue rationale Grösse $h$ ein, indem wir
\[b = h\,(1 + a^2), \quad c = h^2\,(1 + a^2)\]
setzen, wodurch dann die Relation \Go{\Here-e-1-188-4}{(4)} identisch befriedigt ist, und es geben die Formeln \Go{\Here-e-1-188-9}{(9)}, wenn man $Bh$ durch $B$ ersetzt,
\Weq{e-1-188-12}{12}{\begin{aligned}
k_0 &= C + B\sqrt{1+a^2} + \sqrt{h\,\bigl(1+a^2+a\sqrt{1+a^2}\bigr)}\\
k_1 &= C - B\sqrt{1+a^2} + \sqrt{h\,\bigl(1+a^2-a\sqrt{1+a^2}\bigr)}\\
k_2 &= C + B\sqrt{1+a^2} - \sqrt{h\,\bigl(1+a^2+a\sqrt{1+a^2}\bigr)}\\
k_3 &= C - B\sqrt{1+a^2} - \sqrt{h\,\bigl(1+a^2-a\sqrt{1+a^2}\bigr)}
\end{aligned}}

Dieser Ausdruck für $k_0$ hat noch den Vorzug, dass er, wie man auch die Vorzeichen der darin vorkommenden Quadratwurzeln bestimmen mag, nur vier verschiedene Werthe darstellt.

\NFolio{1}{652}Bei Abel findet sich für $k_0$ ein etwas anderer Ausdruck,
nämlich
\[k_0 = C + B\sqrt{1+e^2} + \sqrt{h\left(1+e^2+\sqrt{1+e^2}\right)},\]
der aus \Go{\Here-e-1-188-12}{(12)} hervorgeht, wenn man $a = 1:e$ setzt und dann $B$ und $h$
durch $Be$ und $he^2$ ersetzt. Der Ausdruck \Go{\Here-e-1-188-12}{(12)} ist also insofern
allgemeiner, als er auch den besonderen Fall $a=0$ umfasst, in dem die
biquadratische Gleichung in zwei quadratische Gleichungen zerfällt.

Um nun die Wurzel einer metacyklischen Gleichung $5^{\text{ten}}$
Grades darzustellen, sind diese Ausdrücke für $k_0, k_1, k_2, k_3$ in
die Formel \Go{\Here-e-1-186-9}{(9) des \S.\,186} zu substituiren. Nehmen wir $g=2$ an, so
werden die Exponenten $r_0, r_1, r_2, r_3$ der Reihe nach congruent mit
1, 2, 4, 8, also gleich 1, 2, 4, 3, und es ergiebt sich, wenn, wie in
\Go{\Here-s-1-185}{\S.\,185}
\[\begin{aligned}
\tau_0 &= \sqrt[5]{k_0}, & \tau_1 &= \sqrt[5]{k_1} \\
\tau_2 &= \sqrt[5]{k_2}, & \tau_3 &= \sqrt[5]{k_3}
\end{aligned}\]
gesetzt wird,
\Weq{}{13}{\begin{aligned}
\xi = A &+ K_0\, \tau_0^3\tau_1^4\tau_2^2\tau_3 + K_1\, \tau_1^3\tau_2^4\tau_3^2\tau_0 \\
        &+ K_2\, \tau_2^3\tau_3^4\tau_0^2\tau_1 + K_3\, \tau_3^3\tau_0^4\tau_1^2\tau_2.
\end{aligned}}

Die Coëfficienten in diesem Ausdruck, $K_0, K_1, K_2, K_3$, sind
rationale Functionen der $k_0, k_1, k_2, k_3$, die durch cyklische
Permutation der $k$ selbst cyklisch permutirt werden. Nach Abel
ist
\[K_0 = A_1 + A_2 k_0 + A_3 k_2 + A_4 k_0 k_2\]
zu setzen, worin $A_1, A_2, A_3, A_4$ rational sind, was aber nicht
allgemein genug ist, weil zwischen $k_0 k_2$, $k_0$ und $k_2$ eine aus
\Go{\Here-e-1-188-12}{(12)} leicht abzuleitende lineare Relation besteht. Am einfachsten
drückt man die $k$ durch die drei Radicale
\[\begin{aligned}
r &= \sqrt{1+a^2}, & \varrho &= \sqrt{h\left(1+a^2+a\sqrt{1+a^2}\right)} \\
\varrho' &= \sqrt{h\left(1+a^2-a\sqrt{1+a^2}\right)}, & \varrho\varrho' &= hr
\end{aligned}\]
aus.

Man kann das Radical $\varrho'$ linear ausdrücken durch $r\varrho$ und
$\varrho$, wie man aus der Formel
\[hr^2\varrho' = r\varrho\varrho'^2\]
ersieht, wenn man rechts für $\varrho'^2$ seinen Ausdruck durch $r$
einsetzt und bedenkt, dass $r^2$ rational ist. So erhält man, wenn man
statt der cyklischen Permutation der $k$ die Vertauschung
\[\begin{pmatrix}
r, & \varrho, & \varrho' \\
-r, & \varrho', & -\varrho
\end{pmatrix}\]
\NFolio{1}{653}anwendet, und mit $A_1$, $A_2$, $A_3$, $A_4$ rationale Grössen bezeichnet:
\Weq{}{14}{\begin{aligned}
K_0 &= A_1 + A_2 r + A_3 \varrho + A_4 r\varrho\\
K_1 &= A_1 - A_2 r + A_3 \varrho' - A_4 r\varrho'\\
K_2 &= A_1 + A_2 r - A_3 \varrho + A_4 r\varrho\\
K_3 &= A_1 - A_2 r - A_2 \varrho' - A_4 r\varrho'.
\end{aligned}\Sic{1x171}\Sic{1x170}}

Diese Grössen $K_0$, $K_1$, $K_2$, $K_3$ sind selbst wieder die Wurzeln einer cyklischen biquadratischen Gleichung. Sie haben nur scheinbar eine allgemeinere Form, als die $k$; denn setzt man $K_0$ in die Form
\[K_0 = A_1 + A_2 r + \sqrt{\varrho^2(A_3+A_4 r)^2},\]
so erkennt man die Form von $k_0$ in \Go{\Here-e-1-188-9}{(9)} wieder, natürlich mit veränderten $a$, $b$, $c$.

\UnitStart{u-1-corr}{1}{Berichtigungen}{Band I, Berichtigungen}
\begingroup\Corrections
\NextFolio{1}{654}
\CorrHead{Berichtigungen.}
\Errat{Seite \Go{\Here-f-1-182}{182} in der Formel, Zeile 12, ist zu lesen $x_m$ statt $x_n$.}
\Errat{Seite \Go{\Here-f-1-347}{347} in der Formel, Zeile 24, ist zu lesen $(2x^2+1)^2$ statt $(2x^2-1)^2$.}
\par\endgroup

\bookmark[dest=de-u-2-front,level=1]{Band II (1896)}%
\UnitStart{u-2-front}{2}{Titel und Vorwort}{Band II, Titel und Vorwort}
\TitleLeaf{page}{\begin{center}\NFolio{2}{III}{\LARGE LEHRBUCH}\\[21pt]
{\small DER}\\[21pt]
{\Huge \Wide{ALGEBRA}.}\\[35pt]
{\large \textsc{Von}}\\[21pt]
{\LARGE HEINRICH WEBER,}\\[4pt]
{\footnotesize PROFESSOR DER MATHEMATIK AN DER UNIVERSITÄT STRASSBURG.}\\[21pt]
\rule{2.5cm}{0.4pt}\\[21pt]
{\large \Wide{IN ZWEI BÄNDEN}.}\\[14pt]
\rule{2cm}{0.4pt}\\[11pt]
{\large \textbf{ZWEITER BAND.}}\\[62pt]
\rule{.62\linewidth}{.6pt}\\[14pt]
{\Large BRAUNSCHWEIG,}\\[5pt]
{\small DRUCK UND VERLAG VON FRIEDRICH VIEWEG UND SOHN.}\\[5pt]
{\Large 1896.}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{2}{IV}\rule{.36\linewidth}{0.4pt}\\[3pt]
\Wide{Alle Rechte vorbehalten.}\\[1pt]
\rule{.36\linewidth}{0.4pt}
\end{center}}
\PrefaceHead{VORWORT ZUM ZWEITEN BANDE.}
\NFolio{2}{V}Der in dem Vorworte zum ersten Bande angekündigten Absicht gemäss kann ich heute den zweiten Band meines Lehrbuches der Algebra der Oeffentlichkeit übergeben. Der dort aufgestellte Plan ist in den wesentlichen Punkten durchgeführt. Bei den Anwendungen bin ich bemüht gewesen, solche Probleme auszuwählen, die bereits in anderen Gebieten, der Geometrie oder Functionentheorie, ein selbständiges Interesse gewonnen haben, und die zugleich die Hauptpunkte der algebraischen Theorie möglichst vielseitig zur Anschauung bringen.

Die Anwendung der Theorie der algebraischen Zahlen ist bis zur Theorie der Kreistheilungszahlen durchgeführt. Wenn Leben und Arbeitskraft vorhalten, hoffe ich, in einer Fortsetzung meines Werkes die weiteren Anwendungen auf das Gebiet der elliptischen Functionen darzustellen, die nur zum Theil in meinem Buche „Elliptische Functionen und algebraische Zahlen“ enthalten sind.

Auch während der Ausarbeitung und des Druckes des zweiten Bandes hat mir die Hülfe und der Rath der Freunde zur Seite gestanden, die ich schon in der Vorrede zur ersten Auflage genannt habe. Aber auch manchen neuen Freund hat sich der erste Band bereits erworben, der meine Arbeit durch Winke und Rathschläge gefördert hat. Ihnen allen spreche ich an dieser Stelle meinen Dank aus, und füge die Bitte hinzu, dass sie dem Werke auch weiterhin ihr Interesse bewahren mögen.

\smallskip

Strassburg, im Juli 1896.

\Signed{Der Verfasser.}

\UnitStart{u-2-toc}{2}{Inhaltsverzeichnis des Buches}{Band II, Inhalt}
\TocHead{\NFolio{2}{VII}Inhalt des zweiten Bandes.}
\TocBook{Erstes Buch.}{Gruppen.}
\TocChap{Erster Abschnitt.}{Allgemeine Gruppentheorie.}{c-2-1}
\TocSec{2}{1}{Definition der Gruppen}{3}
\TocSec{2}{2}{Die Divisoren endlicher Gruppen}{7}
\TocSec{2}{3}{Normaltheiler einer Gruppe}{10}
\TocSec{2}{4}{Composition der Theile}{12}
\TocSec{2}{5}{Mehrstufiger Isomorphismus}{15}
\TocSec{2}{6}{Die Compositionsreihe und der Satz von C. Jordan}{17}
\TocSec{2}{7}{Weitere Sätze über die Compositionsreihen}{24}
\TocSec{2}{8}{Metacyklische Gruppen}{27}
\TocChap{Zweiter Abschnitt.}{Abel'sche Gruppen.}{c-2-2}
\TocSec{2}{9}{Darstellung Abel'scher Gruppen durch eine Basis}{32}
\TocSec{2}{10}{Die Invarianten der Abel'schen Gruppen}{39}
\TocSec{2}{11}{Gruppencharaktere}{43}
\TocSec{2}{12}{Divisoren einer Abel'schen Gruppe. Reciproke Gruppen}{48}
\TocSec{2}{13}{Die Geschlechter in einer Abel'schen Gruppe}{52}
\TocSec{2}{14}{Indices nach einer ungeraden Primzahlpotenz als Modul}{54}
\TocSec{2}{15}{Indices für eine Potenz von 2 als Modul}{58}
\TocSec{2}{16}{Die Gruppen der Zahlclassen nach einem zusammengesetzten Modul}{60}
\TocChap{Dritter Abschnitt.}{Die Gruppe der Kreistheilungskörper.}{c-2-3}
\TocSec{2}{17}{Die Resolventen der Kreistheilungstheorie}{63}
\TocSec{2}{18}{Kreistheilungskörper}{67}
\TocSec{2}{19}{Primäre und nicht primäre Theiler der Gruppe $\mathfrak{N}$}{72}
\TocSec{2}{20}{Die Kreistheilungsperioden}{74}
\TocSec{2}{21}{Kreistheilungskörper mit gegebener Gruppe}{79}
\TocSec{2}{22}{Bestimmung der Gruppe $\mathfrak{A}$}{92}
\TocChap{\NFolio{2}{VIII}Vierter Abschnitt.}{Cubische und biquadratische Abel'sche Körper.}{c-2-4}
\TocSec{2}{23}{Cubische Kreistheilungskörper}{94}
\TocSec{2}{24}{Biquadratische Kreistheilungskörper}{101}
\TocSec{2}{25}{Cubische Abel'sche Gleichungen}{107}
\TocSec{2}{26}{Biquadratische Abel'sche Gleichungen}{110}
\TocChap{Fünfter Abschnitt.}{Constitution der allgemeinen Gruppen.}{c-2-5}
\TocSec{2}{27}{Bildung von Gruppen nach Cayley}{114}
\TocSec{2}{28}{Beziehung der allgemeinen Gruppen zu den Permutationsgruppen}{117}
\TocSec{2}{29}{Der erste Sylow'sche Satz}{121}
\TocSec{2}{30}{Der zweite Sylow'sche Satz}{125}
\TocSec{2}{31}{Gruppen vom Grade $p^\alpha$}{127}
\TocSec{2}{32}{Satz von Frobenius}{129}
\TocSec{2}{33}{Gruppen vom Grade $p^\alpha q$}{134}
\TocSec{2}{34}{Einfache Gruppen}{136}
\TocSec{2}{35}{Gruppen vom Grade $p q$}{140}
\TocSec{2}{36}{Grenzen des Index eines Theilers der symmetrischen Permutationsgruppe}{143}
\TocBook{Zweites Buch.}{Lineare Gruppen.}
\TocChap{Sechster Abschnitt.}{Gruppen linearer Substitutionen.}{c-2-6}
\TocSec{2}{37}{Lineare Substitutionen und ihre Zusammensetzung}{151}
\TocSec{2}{38}{Substitution der Verhältnisse}{158}
\TocSec{2}{39}{Permutationen als lineare Substitutionen}{159}
\TocSec{2}{40}{Die Invarianten von endlichen Gruppen linearer Substitutionen}{161}
\TocSec{2}{41}{Der Satz von Hilbert}{165}
\TocSec{2}{42}{Endlichkeit des Invariantensystems einer endlichen linearen Substitutionsgruppe}{168}
\TocSec{2}{43}{Das Formenproblem}{171}
\TocSec{2}{44}{Klein's Erweiterung des algebraischen Grundproblems}{176}
\TocSec{2}{45}{Einfluss relativer Invarianten}{177}
\TocSec{2}{46}{Der erweiterte Invariantenbegriff}{179}
\TocSec{2}{47}{Normalformen}{181}
\TocChap{Siebenter Abschnitt.}{Gruppen binärer linearer Substitutionen.}{c-2-7}
\TocSec{2}{48}{Ternäre orthogonale Substitutionen}{184}
\TocSec{2}{49}{Lineare gebrochene Substitutionen}{189}
\TocSec{2}{50}{\NFolio{2}{IX}Realitätsbedingungen}{193}
\TocSec{2}{51}{Endliche Gruppen linearer gebrochener Substitutionen. Pole der Gruppen}{195}
\TocSec{2}{52}{Die verschiedenen Arten möglicher Gruppen}{199}
\TocSec{2}{53}{Transformation der Substitutionen von $G$ auf einfache Formen}{203}
\TocSec{2}{54}{Die Grundformen}{205}
\TocChap{Achter Abschnitt.}{Die Polyëdergruppen.}{c-2-8}
\TocSec{2}{55}{Die cyklischen Gruppen und die Diëdergruppen}{209}
\TocSec{2}{56}{Die Tetraëdergruppe}{212}
\TocSec{2}{57}{Die Octaëdergruppe}{216}
\TocSec{2}{58}{Die Ikosaëdergruppe}{220}
\TocSec{2}{59}{Die Theiler der Ikosaëdergruppe}{227}
\TocSec{2}{60}{Die Grundformen der Ikosaëdergruppe}{230}
\TocSec{2}{61}{Die Invarianten des Ikosaëders}{232}
\TocSec{2}{62}{Polyëdergruppen der zweiten Art. Krystallographische Gruppen}{234}
\TocChap{Neunter Abschnitt.}{Congruenzgruppen.}{c-2-9}
\TocSec{2}{63}{Functionen-Congruenzen}{242}
\TocSec{2}{64}{Congruenzkörper}{245}
\TocSec{2}{65}{Congruenzgruppen im Körper $\mathfrak{E}$}{250}
\TocSec{2}{66}{Einfachheit der Gruppe $E$}{254}
\TocSec{2}{67}{Congruenzkörper zweiten Grades}{259}
\TocSec{2}{68}{Die reelle lineare Congruenzgruppe $L_p$}{261}
\TocSec{2}{69}{Imaginäre Form der Gruppe $L_p$}{266}
\TocSec{2}{70}{Divisoren der Gruppe $L_p$, deren Grad durch $p$ theilbar ist}{271}
\TocSec{2}{71}{Divisoren der Gruppe $L_p$, deren Grad nicht durch $p$ theilbar ist}{273}
\TocSec{2}{72}{Constitution der Gruppe $L_7$ vom Grade 168}{282}
\TocBook{Drittes Buch.}{Anwendungen der Gruppentheorie.}
\TocChap{Zehnter Abschnitt.}{Allgemeine Theorie der metacyklischen Gleichungen.}{c-2-10}
\TocSec{2}{73}{Die Resolventen der Compositionsreihen}{289}
\TocSec{2}{74}{Metacyklische Gleichungen}{292}
\TocSec{2}{75}{Metacyklische Gleichungen, deren Grad eine Primzahlpotenz ist}{297}
\TocSec{2}{76}{Darstellung der Abel'schen Gruppe $Q$}{298}
\TocSec{2}{77}{Analytische Darstellung der Permutationen}{299}
\TocSec{2}{78}{Darstellung der metacyklischen Gruppe $P$}{301}
\TocSec{2}{79}{Ternäre lineare Congruenzgruppe für den Modul 2}{306}
\TocSec{2}{80}{Resolventen der Gleichung 8\textsuperscript{ten} Grades}{308}
\TocSec{2}{81}{\NFolio{2}{X}Die Tripelsysteme der Resolventen}{310}
\TocSec{2}{82}{Anwendung auf Gleichungen 8\textsuperscript{ten} Grades}{313}
\TocSec{2}{83}{Metacyklische Gleichungen 8\textsuperscript{ten} Grades}{314}
\TocSec{2}{84}{Biquadratische Gleichungen}{319}
\TocChap{Elfter Abschnitt.}{Die Wendepunkte einer Curve dritter Ordnung.}{c-2-11}
\TocSec{2}{85}{Ternäre Formen und algebraische Curven}{322}
\TocSec{2}{86}{Singuläre Punkte. Wendepunkte. Doppeltangenten}{324}
\TocSec{2}{87}{Fundamentale Covarianten einer ternären Form}{327}
\TocSec{2}{88}{Die Hesse'sche Curve}{329}
\TocSec{2}{89}{Inflexionspunkte einer Curve dritter Ordnung}{331}
\TocSec{2}{90}{Transformation der cubischen Form auf die canonische Form}{333}
\TocSec{2}{91}{Die Invarianten der Curve dritter Ordnung und die biquadratische Gleichung}{336}
\TocSec{2}{92}{Tripelgleichungen}{342}
\TocSec{2}{93}{Die Gruppe der Tripelgleichungen}{344}
\TocSec{2}{94}{Realitätsverhältnisse der Tripelgleichungen}{348}
\TocChap{Zwölfter Abschnitt.}{Die Doppeltangenten einer Curve vierter Ordnung.}{c-2-12}
\TocSec{2}{95}{Anzahl der Doppeltangenten einer Curve vierter Ordnung}{351}
\TocSec{2}{96}{Die Steiner'schen Complexe}{357}
\TocSec{2}{97}{Complexpaare und Complextripel}{363}
\TocSec{2}{98}{Die Aronhold'schen Siebener-Systeme}{367}
\TocSec{2}{99}{Der Hesse-Cayley'sche Algorithmus zur Bezeichnung der Doppeltangenten}{369}
\TocSec{2}{100}{Rationale Bestimmung der Curve aus einem vollständigen Siebener-Systeme}{374}
\TocSec{2}{101}{Die Galois'sche Gruppe des Doppeltangentenproblems}{380}
\TocSec{2}{102}{Darstellung der Gruppe}{384}
\TocSec{2}{103}{Einfachheit der Gruppe des Doppeltangentenproblems}{387}
\TocSec{2}{104}{Realität der Doppeltangenten}{391}
\TocSec{2}{105}{Beweis der Existenz der vier Fälle}{398}
\TocChap{Dreizehnter Abschnitt.}{Allgemeine Theorie der Gleichung fünften Grades.}{c-2-13}
\TocSec{2}{106}{Fragestellung}{403}
\TocSec{2}{107}{Satz von Lüroth}{404}
\TocSec{2}{108}{Resolventen mit einem Parameter}{407}
\TocSec{2}{109}{Gruppe der Resolventen mit einem Parameter}{410}
\TocSec{2}{110}{Die Ikosaëdergleichung}{415}
\TocSec{2}{111}{Die Resolventen der Ikosaëdergleichung}{419}
\TocSec{2}{112}{Die Hauptresolvente fünften Grades}{422}
\TocSec{2}{113}{\NFolio{2}{XI}Resolventen sechsten Grades}{426}
\TocSec{2}{114}{Ueber die Lösung der Ikosaëdergleichung durch transcendente Functionen}{429}
\TocChap{Vierzehnter Abschnitt.}{Gruppen linearer ternärer Substitutionen.}{c-2-14}
\TocSec{2}{115}{Ternäre lineare Substitutionsgruppe vom 168\textsuperscript{sten} Grade}{433}
\TocSec{2}{116}{Pole und Axen der ternären Gruppen}{438}
\TocSec{2}{117}{Anwendung auf die Gruppe $G_{168}$. Siebenzählige Pole}{442}
\TocSec{2}{118}{Die Hauptaxen}{444}
\TocSec{2}{119}{Die drei- und sechszähligen Pole}{448}
\TocSec{2}{120}{Die Configuration der Gruppe $G_{168}$}{451}
\TocSec{2}{121}{Invariantencurven der Gruppe $G_{168}$}{453}
\TocSec{2}{122}{Die erste Invariante der Gruppe $G_{168}$ und die Grundcurve}{454}
\TocSec{2}{123}{Die höheren Invarianten}{459}
\TocSec{2}{124}{Das volle Invariantensystem}{461}
\TocChap{Fünfzehnter Abschnitt.}{Das Formenproblem der Gruppe $G_{168}$ und die Theorie der Gleichungen siebenten Grades.}{c-2-15}
\TocSec{2}{125}{Die Resolventen des Formenproblems}{466}
\TocSec{2}{126}{Reduction der allgemeinen Resolvente siebenten Grades auf die specielle}{471}
\TocSec{2}{127}{Permutationsgruppe von sieben Ziffern vom Grade 168}{473}
\TocSec{2}{128}{Gleichungen siebenten Grades mit einer Gruppe 168\textsuperscript{sten} Grades}{476}
\TocSec{2}{129}{Contragrediente Gruppen}{478}
\TocSec{2}{130}{Lösung der Gleichung siebenten Grades mit der Gruppe $P_{168}$ durch das Formenproblem der Gruppe $G_{168}$}{481}
\TocSec{2}{131}{Möglichkeit der Bestimmung der Functionen $X_1, X_2, X_3$}{484}
\TocBook{Viertes Buch.}{Algebraische Zahlen.}
\TocChap{Sechzehnter Abschnitt.}{Zahlen und Functionale eines algebraischen Körpers.}{c-2-16}
\TocSec{2}{132}{Definition der algebraischen Zahlen}{489}
\TocSec{2}{133}{Ganze algebraische Zahlen}{490}
\TocSec{2}{134}{Algebraische Körper}{493}
\TocSec{2}{135}{Ganze Functionen in einem algebraischen Körper}{495}
\TocSec{2}{136}{Die Functionale eines algebraischen Körpers $\Omega$ und der erweiterte Körper $\overline{\Omega}$}{499}
\TocSec{2}{137}{Ganze Functionale}{504}
\TocSec{2}{138}{Theilbarkeit. Associirte Functionale. Einheiten}{509}
\TocSec{2}{139}{Grösster gemeinschaftlicher Theiler}{512}
\TocSec{2}{140}{\NFolio{2}{XII}Primfunctionale im Körper $\Omega$}{515}
\TocSec{2}{141}{Zerlegung der ganzen und gebrochenen Functionale in Primfactoren}{516}
\TocSec{2}{142}{Ganze Functionen im Körper $\overline{\Omega}$}{520}
\TocSec{2}{143}{Die Primfactoren der Zahlen des Körpers $\Omega$}{523}
\TocChap{Siebzehnter Abschnitt.}{Theorie der algebraischen Körper.}{c-2-17}
\TocSec{2}{144}{Basis eines algebraischen Zahlkörpers. Discriminanten}{527}
\TocSec{2}{145}{Die Minimalbasis und die Körperdiscriminante}{529}
\TocSec{2}{146}{Die Basen der Functionale}{532}
\TocSec{2}{147}{Die absoluten Normen der Functionale}{536}
\TocSec{2}{148}{Volles Restsystem nach einem Modul}{539}
\TocSec{2}{149}{Congruenzen}{541}
\TocSec{2}{150}{Der Fermat'sche Satz}{544}
\TocSec{2}{151}{Die Dedekind'schen Ideale}{547}
\TocSec{2}{152}{Aequivalenz}{552}
\TocSec{2}{153}{Die Classenzahl des Körpers $\Omega$}{554}
\TocSec{2}{154}{Die Gruppe der Idealclassen}{557}
\TocChap{Achtzehnter Abschnitt.}{Discriminanten.}{c-2-18}
\TocSec{2}{155}{Minimum einer quadratischen Form}{559}
\TocSec{2}{156}{Anwendung auf algebraische Körper}{566}
\TocSec{2}{157}{Primfactoren der natürlichen Primzahlen}{569}
\TocSec{2}{158}{Dedekind's Satz über die Körperdiscriminante}{578}
\TocChap{Neunzehnter Abschnitt.}{Beziehung eines Körpers auf seine Theiler.}{c-2-19}
\TocSec{2}{159}{Relativnormen}{583}
\TocSec{2}{160}{Primideale im relativ normalen Körper}{588}
\TocSec{2}{161}{Primitivwurzeln der Primideale}{591}
\TocSec{2}{162}{Das Partial-Grundideal}{593}
\TocSec{2}{163}{Die Ideale in den Theilern des Körpers $\Omega$}{597}
\TocChap{Zwanzigster Abschnitt.}{Quadratische Körper.}{c-2-20}
\TocSec{2}{164}{Basis eines quadratischen Körpers}{601}
\TocSec{2}{165}{Die Primideale in $\Omega$}{603}
\TocSec{2}{166}{Functionale im quadratischen Körper und quadratische Irrationalzahlen}{607}
\TocSec{2}{167}{Aequivalente Functionale und äquivalente Zahlen}{610}
\TocSec{2}{168}{Composition der quadratischen Irrationalzahlen}{613}
\TocChap{\NFolio{2}{XIII}Einundzwanzigster Abschnitt.}{Kreistheilungskörper.}{c-2-21}
\TocSec{2}{169}{Zerlegung der Primzahl $q$ im Kreistheilungskörper $\Omega_{q^\varkappa}$}{617}
\TocSec{2}{170}{Minimalbasis des Körpers $\Omega_m$}{620}
\TocSec{2}{171}{Die Primideale im Körper $\Omega_m$}{622}
\TocSec{2}{172}{Die conjugirten Primideale}{623}
\TocSec{2}{173}{Darstellung der Primfactoren von $p$}{628}
\TocSec{2}{174}{Das Kummer'sche Theorem}{632}
\TocSec{2}{175}{Die Einheitswurzeln im Körper $\Omega_m$}{638}
\TocSec{2}{176}{Der in $\Omega_m$ enthaltene reelle Körper $H_m$}{641}
\TocSec{2}{177}{Die Primideale des Körpers $H_m$}{643}
\TocSec{2}{178}{Die Einheiten des Körpers $H_m$}{645}
\TocChap{Zweiundzwanzigster Abschnitt.}{Abel'sche Körper und Kreistheilungskörper.}{c-2-22}
\TocSec{2}{179}{Einfache Abel'sche Körper}{648}
\TocSec{2}{180}{Die Resolventen}{651}
\TocSec{2}{181}{Vorbereitung zum Beweis}{654}
\TocSec{2}{182}{Beweis des ersten Hülfssatzes für ein ungerades $m$}{659}
\TocSec{2}{183}{Beweis des zweiten Hülfssatzes für eiu ungerades $m$}{666}
\TocSec{2}{184}{Vorläufiges über den Fall eines geraden $m$}{667}
\TocChap{Dreiundzwanzigster Abschnitt.}{Classenzahl.}{c-2-23}
\TocSec{2}{185}{Der Dirichlet'sche Satz über die Einheiten}{670}
\TocSec{2}{186}{Systeme unabhängiger Einheiten und Exponentensysteme der Einheiten}{677}
\TocSec{2}{187}{Fundamentalsysteme von Einheiten}{681}
\TocSec{2}{188}{Reducirte Zahlen}{684}
\TocSec{2}{189}{Grenzen der Anzahl der durch ein Ideal theilbaren ganzen Zahlen des Körpers $\Omega$}{686}
\TocSec{2}{190}{Bestimmung des Volumens}{690}
\TocSec{2}{191}{Sätze aus der Reihenlehre}{694}
\TocSec{2}{192}{Anwendung auf die Bestimmung der Classenzahl}{701}
\TocChap{Vierundzwanzigster Abschnitt.}{Classenzahl der Kreistheilungskörper.}{c-2-24}
\TocSec{2}{193}{Classenzahldarstellung im Kreistheilungskörper $\Omega_m$}{705}
\TocSec{2}{194}{Bestimmung der Summen $X$}{708}
\TocSec{2}{195}{Ueber die Classenzahl in dem in $\Omega_m$ enthaltenen reellen Körper}{711}
\TocSec{2}{196}{Classenzahl im Körper der achten Einheitswurzeln}{717}
\TocSec{2}{197}{Recurrente Berechnung der Classenzahl im Körpar $\Omega_m$, wenn $m$ eine Potenz von 2 ist}{719}
\TocSec{2}{198}{Der Classenzahlfactor $A$}{722}
\TocSec{2}{199}{Der Classenzahlfactor $B$}{726}
\TocSec{2}{200}{\NFolio{2}{XIV}Normaleinheiten in $H_m$}{728}
\TocSec{2}{201}{Fundamentalsystem von Einheiten des Körpers $H_m$}{735}
\TocSec{2}{202}{Positive Einheiten}{742}
\TocChap{Fünfundzwanzigster Abschnitt.}{Transcendente Zahlen.}{c-2-25}
\TocSec{2}{203}{Abzählbare Mengen}{745}
\TocSec{2}{204}{Unzählbare Mengen}{748}
\TocSec{2}{205}{Transcendenz der Zahl $e$}{751}
\TocSec{2}{206}{Transcendenz der Zahl $\pi$}{756}
\TocSec{2}{207}{Der allgemeine Satz von Lindemann über die Exponentialfunction}{760}
\TocBook{}{Nachträge.}
\TocLine{2}{I. Irreducibilität der Kreistheilungsgleichung}{769}
\TocLine{2}{II. Die Irreducibilität der Kreistheilungsgleichung und der Satz über die in einer Linearform enthaltenen Primzahlen}{777}
\TocLine{2}{Register zu Band I und II}{785}
\TocLine{2}{Berichtigungen}{795}

\UnitStart{c-2-1}{2}{Abschnitt 1. Allgemeine Gruppentheorie.}{Band II, Abschnitt 1}
\NextFolio{2}{1}\BookHead{Erstes Buch.}{Gruppen.}
\NextFolio{2}{3}\ChapterHead{Erster Abschnitt.}{Allgemeine Gruppentheorie.}
\WSec{2}{1}{Definition der Gruppen.}{Definition der Gruppen.}
\noindent Wir haben im ersten Bande bei den Permutationen den Begriff einer Gruppe kennen gelernt und wichtige algebraische Anwendungen von ihm gemacht. Es muss nun unsere nächste Aufgabe sein, diesen in der ganzen neueren Mathematik so überaus wichtigen Begriff allgemeiner zu fassen und die dabei herrschenden Gesetze kennen zu lernen. Wir stellen folgende Definition an die Spitze:

Ein System $P$ von Dingen (Elementen) irgend welcher Art wird zur Gruppe, wenn folgende Voraussetzungen erfüllt sind:

1. \emph{Es ist eine Vorschrift gegeben, nach der aus einem ersten und einem zweiten Elemente des Systems ein ganz bestimmtes drittes Element desselben Systems abgeleitet wird.}

Man schreibt symbolisch, wenn $a$ das erste, $b$ das zweite, $c$ das dritte Element ist:
\[ab = c, \quad c = ab,\]
und nennt $c$ aus $a$ und $b$ \emph{componirt} und $a$ und $b$ die \emph{Componenten} von $c$.

Bei dieser Composition wird im Allgemeinen nicht das commutative Gesetz vorausgesetzt, d.\,h. es kann $ab$ von $ba$ verschieden sein, dagegen wird

2. \emph{das associative Gesetz vorausgesetzt,} d.\,h. wenn $a, b, c$ irgend drei Elemente aus $P$ sind, so ist
\[(ab)c = a(bc),\]
\NFolio{2}{4}und hieraus folgt durch die Schlussweise der vollständigen Induction, dass man immer zu demselben Resultate kommt, wenn man in einer beliebigen Reihe von Elementen aus $P$ in endlicher Anzahl, $a, b, c, d \ldots$ zuerst zwei benachbarte Elemente componirt, dann wieder zwei benachbarte u.\,s.\,w., bis die ganze Reihe auf ein Element reducirt ist, das mit $abcd \ldots$ bezeichnet wird. So ist z.\,B.:
\[\begin{aligned}
abcd &= (ab)cd = [(ab)c]d = (ab)(cd)\\
&= a(bc)d = [a(bc)]d = a[(bc)d]\\
&= ab(cd) = (ab)(cd) = a[b(cd)]\footnotemark{}.
\end{aligned}\]
\footnotetext{Vgl.\ Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, \S.\,2.}

3. \emph{Es wird vorausgesetzt, dass, wenn $ab = ab'$ oder $ab = a'b$ ist, nothwendig im ersten Falle $b = b'$, im zweiten $a = a'$ sein muss.}

Wenn $P$ eine endliche Anzahl von Elementen umfasst, so heisst die Gruppe eine \emph{endliche} und die Anzahl ihrer Elemente ihr \Example{55}\emph{Grad}.

Für endliche Gruppen ergiebt sich aus 1., 2., 3. die \emph{Folgerung:}

4. \emph{Wenn von den drei Elementen $a, b, c$ aus $P$ zwei beliebig gegeben sind, so kann man das dritte immer und nur auf eine Weise so bestimmen, dass}
\[ab = c\]
\emph{ist.}

Sind nämlich $a, b$ die gegebenen Elemente, so fällt die Behauptung 4. mit 1. zusammen. Ist aber $a$ und $c$ gegeben, so lasse man in dem Compositum $ab$ die zweite Componente $b$ das ganze System $P$ durchlaufen, dessen Grad $= n$ sei. Dann erhält man nach 1. und 3. in $ab$ lauter verschiedene Elemente von $P$, und da ihre Anzahl $= n$ ist, so müssen alle Elemente von $P$, also auch $c$, darunter vorkommen. Ebenso schliesst man, wenn $b$ und $c$ gegeben sind, indem man $a$ das ganze System $P$ durchlaufen lässt.

Für unendliche Gruppen kann nicht mehr so geschlossen werden. \emph{Für unendliche Gruppen wird also noch die Eigenschaft 4. als Forderung in die Begriffsbestimmung mit aufgenommen.}

\NFolio{2}{5}Bei den im ersten Bande betrachteten Permutationsgruppen wird man leicht die Merkmale des allgemeinen Gruppenbegriffes erkennen.

Wir ziehen nun aus dieser Definition zunächst einige ganz allgemeine Folgerungen.

Nach 4. giebt es für jedes gegebene $b$ \emph{ein} Element $e$ in $P$, das der Bedingung
\Weq{e-2-1-1}{1}{eb = b}
genügt, und dies $e$ ist von $b$ unabhängig; denn aus \Go{\Here-e-2-1-1}{(1)} folgt für jedes $c$
\[ebc = bc,\]
und $bc$ kann nach 4. jedes Element in $P$ bedeuten. Ebenso giebt es ein Element $e'$, das für jedes $b$ der Bedingung
\Weq{e-2-1-2}{2}{be' = b}
genügt. Dies Element $e'$ ist aber von $e$ nicht verschieden; denn setzen wir $b = e'$ in \Go{\Here-e-2-1-1}{(1)} und $b = e$ in \Go{\Here-e-2-1-2}{(2)}, so folgt
\[e e' = e', \quad e e' = e,\]
also
\[e = e'.\]

Das Element $e$ ändert nichts, wenn es mit irgend welchen Elementen aus $P$ componirt wird, und wird die \Example{36}\emph{Einheit der Gruppe} genannt.

In vielen Fällen kann es ohne Missverständniss geradezu mit „1“ bezeichnet werden.

Zu jedem Element $a$ giebt es nach 4. ein bestimmtes Element $a^{-1}$, das der Bedingung
\Weq{e-2-1-3}{3}{a^{-1} a = e}
genügt. Aus \Go{\Here-e-2-1-3}{(3)}, \Go{\Here-e-2-1-1}{(1)} und \Go{\Here-e-2-1-2}{(2)} folgt
\[a^{-1} a a^{-1} = e a^{-1} = a^{-1} = a^{-1} e,\]
und folglich nach 3.
\Weq{}{4}{a a^{-1} = e.}

Die beiden Elemente $a$, $a^{-1}$ heissen zu einander \emph{entgegengesetzt} oder \emph{reciprok}.

In besonderen Fällen kann bei der Composition der Elemente einer Gruppe $P$ auch das commutative Gesetz gelten, d.\,h. es kann für je zwei Elemente $a$, $b$ der Gruppe
\[a b = b a\]
sein.

\NFolio{2}{6}5. \emph{Gruppen, die diese Eigenschaft haben, heissen commutative Gruppen oder auch Abel'sche Gruppen.}

Wenn sich die Elemente zweier Gruppen
\[a, b, c, d \ldots\]
und
\[a', b', c', d' \ldots\]
in der Weise gegenseitig eindeutig entsprechen, dass immer, wenn $ab = c$ ist, auch $a'b' = c'$ wird, so heissen die Gruppen \emph{isomorph}, und es gilt der evidente Satz, dass zwei mit einer dritten isomorphe Gruppen unter einander isomorph sind. Man kann hiernach alle unter einander isomorphe Gruppen zu einer Classe von Gruppen zusammenfassen, die selbst wieder eine Gruppe ist, deren Elemente die Gattungsbegriffe sind, die man erhält, wenn man die entsprechenden Elemente der einzelnen isomorphen Gruppen zu einem Allgemeinbegriff zusammenfasst. Die einzelnen unter einander isomorphen Gruppen sind dann als verschiedene Repräsentanten eines Gattungsbegriffes aufzufassen.

Die Eigenschaften der Gruppen, die in Betracht kommen können, sind von verschiedener Art. Sie können nämlich entweder den besonderen Gruppen anhaften und aus der Natur der Elemente abgeleitet sein, aus denen die Gruppe besteht, oder auch aus der Natur des Compositionsgesetzes. Oder sie können den Gruppen als solchen anhaften und müssen sich dann lediglich aus der Definition des Gruppenbegriffes ableiten lassen. Die letzteren Eigenschaften kommen allen isomorphen Gruppen gemeinsam zu und können als invariante Eigenschaften der Gruppe bezeichnet werden. Wenn ein Vergleich gestattet ist, so könnte man an den Unterschied zwischen den metrischen und projectiven Eigenschaften in der Geometrie erinnern.

Zu der ersten Art der Eigenschaften, die aus der besonderen Natur der Elemente abgeleitet werden, gehören z.\,B. bei den Permutationsgruppen die Eigenschaften der Transitivität und Intransitivität, der Primitivität und Imprimitivität; zu den invarianten Eigenschaften gehören die Vertauschbarkeit oder Nichtvertauschbarkeit, der Grad, die Divisoren und ihr Index, die Normaltheiler. Mit diesen invarianten Eigenschaften, bei denen es gleichgültig ist, aus welchem Repräsentanten einer Classe isomorpher Gruppen sie abgeleitet sind, haben wir uns zunächst zu beschäftigen.

\NextFolio{2}{7}\WSec{2}{2}{Die Divisoren endlicher Gruppen.}{Die Divisoren endlicher Gruppen.}
Es ist, wie wir schon im ersten Bande gesehen haben, eine besonders wichtige Frage, ob ein Theil der Elemente einer Gruppe selbst wieder eine Gruppe ist. Dazu ist nothwendig und hinreichend, dass je zwei Elemente dieses Theiles bei der Zusammensetzung wieder ein demselben Theile angehöriges Element ergeben. Diese kleinere Gruppe heisst dann ein \emph{Theiler} oder \Example{156}\emph{Divisor}\footnote{Auch Untergruppe genannt.} der ganzen Gruppe. Das Einheitselement „1“ bildet in jeder Gruppe für sich eine Gruppe, ist also in jeder Gruppe ein Divisor.

Wir beschränken uns jetzt, wie in der Folge fast immer, auf \emph{endliche Gruppen}, und wollen annehmen, es sei
\[P = 1, a_1, a_2 \ldots a_{n-1}\]
eine Gruppe vom Grade $n$ mit den Elementen $a_0 = 1$, $a_1$, $a_2 \ldots a_{n-1}$ und
\[Q = 1, a_1, a_2 \ldots a_{\nu-1}\]
sei ein Theiler von $P$ vom Grade $\nu$. Jeder solche Theiler $Q$ muss die Grundeigenschaften einer Gruppe haben und enthält also sicher das Einheitselement „1“ und mit jedem seiner Elemente $a_1$ zugleich das entgegengesetzte $a_1^{-1}$. Ist $\nu < n$, so nennen wir $Q$ einen \emph{echten Theiler} von $P$. Ist dann also $b$ ein nicht in $Q$ enthaltenes Element von $P$, so sind die Elemente
\[Q_1 = b, a_1 b, a_2 b \ldots a_{\nu-1} b\]
alle von einander verschieden (\Go{\Here-s-2-1}{\S.\,1}, 3.) und alle nicht in $Q$ enthalten; denn wenn etwa $a_1 b$ in $Q$ enthalten wäre, so müsste auch, da $Q$ eine Gruppe ist, $a_1^{-1} a_1 b = b$ in $Q$ enthalten sein, gegen die Voraussetzung.

Ist mit $Q$ und $Q_1$ die ganze Gruppe $P$ noch nicht erschöpft, so nehmen wir eines der noch übrigen Elemente, das wir mit $c$ bezeichnen können, und bilden
\[Q_2 = c, a_1 c, a_2 c \ldots a_{\nu-1} c,\]
und überzeugen uns leicht, dass die Elemente von $Q_2$ alle nicht nur von einander, sondern auch von den Elementen von $Q$ und
\NFolio{2}{8}$Q_1$ verschieden sind. Denn wäre etwa $a_1 c = a_2 b$, so würde folgen, dass $c = a_1^{-1} a_2 b$ sein müsste; es ist aber $a_1^{-1} a_2$ in $Q$ enthalten, also mit einem der Elemente $1, a_1, a_2 \ldots a_{\nu-1}$ identisch, und es wäre also $c$ gegen die Voraussetzung in $Q_1$ enthalten. So fahren wir fort, die Systeme $Q, Q_1, Q_2 \ldots Q_{\mu-1}$ zu bilden, von denen das letzte
\[Q_{\mu-1} = g, a_1 g, a_2 g \ldots a_{\nu-1} g\]
sei. Dann muss aber $P$ durch die Systeme $Q, Q_1, Q_2 \ldots Q_{\mu-1}$ erschöpft sein, und es folgt, da diese Systeme lauter verschiedene Elemente enthalten,
\[n = \nu \mu,\]
oder der Satz:

1. \emph{Der Grad einer Gruppe ist durch den Grad jedes ihrer Divisoren theilbar. Der Quotient $\mu = n : \nu$ soll der Index des Theilers $Q$ heissen.}

Die Systeme $Q_1, Q_2 \ldots Q_{\mu-1}$ nennen wir, wie in dem speciellen Falle der Permutationsgruppen, die zu $Q$ gehörigen \emph{Nebengruppen} und bezeichnen sie durch
\[Q_1 = Qb, \quad Q_2 = Qc \ldots Q_{\mu-1} = Qg,\]
so dass wir auch symbolisch
\Weq{e-2-2-1}{1}{P = Q + Qb + Qc + \cdots + Qg}
setzen können.

Bisweilen werden wir auch das ganze System $Q, Q_1 \ldots Q_{\mu-1}$ ($Q$ selbst eingeschlossen) als ein System von Nebengruppen bezeichnen, und also die Darstellung \Go{\Here-e-2-2-1}{(1)} die \emph{Zerlegung von $P$ in ein System von Nebengruppen} nennen.

Aus der Bildungsweise der Nebengruppen folgt noch, dass, wenn $b$, $c$ irgend zwei Elemente aus $P$ sind, die beiden Systeme $Qb$ und $Qc$ entweder ganz identisch sind oder kein gemeinsames Element enthalten. Denn ist $a_1 b = a_2 c$, worin $a_1$, $a_2$ zwei Elemente aus $Q$ sind, so ist auch für jedes andere Element $a$ aus $Q$:
\[a a_1 b = a a_2 c,\]
und wenn $a$ die ganze Gruppe $Q$ durchläuft, so durchläuft, wie schon in \Go{\Here-s-2-1}{\S.\,1} bemerkt, auch jedes der beiden $a a_1$ und $a a_2$ die ganze Gruppe $Q$; folglich sind $Qb$ und $Qc$ identisch.

Wie in Bd.~I, \Go{\Here-s-1-154}{\S.\,154}, 2. können wir $P$ auch in der folgenden Art in Nebengruppen zerlegen:
\[P = Q + b^{-1} Q + c^{-1} Q + \cdots + g^{-1} Q.\]

\NFolio{2}{9}Die Nebengruppen haben nicht die Merkmale einer Gruppe. Denn damit zwei
Elemente aus $Q_1$ bei der Zusammensetzung wieder ein Element von $Q_1$
ergeben, müsste etwa
\[a_1 b a_2 b = a_3 b,\]
also $a_1 b a_2 = a_3$, $b = a_1^{-1} a_3 a_2^{-1}$ sein. Es wäre also $b$ der
Voraussetzung entgegen in $Q$ enthalten.

Die Benennung Nebengruppe ist also nur uneigentlich zu verstehen.

Zwei Theiler $Q$, $Q'$ von $P$ haben immer das Element 1 mit einander
gemein. Sie können aber auch noch andere Elemente gemeinschaftlich haben,
und diese gemeinschaftlichen Elemente bilden eine Gruppe, die wir mit $R$
bezeichnen wollen. Denn gehören die Elemente $a$ und $b$ sowohl zu $Q$ als
zu $Q'$, so gilt wegen des Gruppencharakters von $Q$ und $Q'$ dasselbe von
dem Compositum $ab$; also ist $R$ eine Gruppe. Diese gemeinschaftliche
Gruppe nennen wir den \emph{grössten gemeinschaftlichen Theiler} von $Q$ und $Q'$
oder auch, mit einem geometrischen Anklange, den \emph{Durchschnitt von $Q$ und}
$Q'$. Ebenso folgt, dass die Elemente, die irgend einer Anzahl von
Theilern von $P$ gemeinsam sind, eine Gruppe bilden, die wir ebenso als
den grössten gemeinschaftlichen Theiler oder den Durchschnitt aller dieser
Gruppen bezeichnen.

In jeder Gruppe können wir nach folgendem Verfahren Theiler bilden.

Ein Theiler ist immer das Einheitselement für sich.

Bezeichnen wir die wiederholte Zusammensetzung eines Elementes mit sich
selbst durch Potenzen (mit $a^0$ das Einheitselement), so kann die Reihe
der Elemente
\[1,\ a,\ a^2,\ a^3 \ldots,\]
die alle der Gruppe $P$ angehören, nicht lauter verschiedene Elemente
enthalten. Ist also das erste Element, das zum zweiten Male wiederkehrt,
\[a^\mu = a^{\mu+\alpha},\]
so folgt, dass $a^\alpha = 1$ sein muss, und dass $\alpha$ die kleinste
positive Zahl ist, die dieser Bedingung genügt. Es ist dann, wenn
$m = q\alpha$ ein beliebiges Vielfaches von $\alpha$ ist, $a^m = 1$ und
umgekehrt: so oft $a^m = 1$ ist, muss $m$ durch $\alpha$ theilbar sein;
denn sonst könnte man $m = q\alpha + \alpha'$ setzen, worin $\alpha'$
positiv und kleiner als $\alpha$ ist, und es wäre $a^{\alpha'} = 1$, gegen
die Voraussetzung,
\NFolio{2}{10}dass $\alpha$ der kleinste positive Exponent sei, für den $a^\alpha = 1$
ist. Es ist immer und nur dann
\[a^\mu = a^{\mu'},\]
wenn $\mu \equiv \mu' \pmod{\alpha}$, und hierin können die
Exponenten auch negativ sein, wenn $a^{-r}$ die $r^{\text{te}}$ Potenz
des Elementes $a^{-1}$ oder das zu $a^r$ entgegengesetzte Element
bedeutet.

Die Reihe
\[A = 1,\ a,\ a^2 \ldots a^{\alpha-1}\]
enthält dann $\alpha$ von einander verschiedene Elemente von $P$, wobei
alle Potenzen von $a$ vertreten sind. Die Elemente $A$ bilden aber
offenbar eine Gruppe vom Grade $\alpha$, weil sich die Exponenten bei der
Zusammensetzung einfach addiren. Diese Gruppe ist ein Theiler von $P$ und
also ist $\alpha$ \emph{ein Theiler von $n$}. Es ist also für jedes Element
$a^n = 1$.

\emph{Die Gruppe $A$ heisst die Periode des Elementes $a$ und $\alpha$ wird \Example{56}auch
der Grad des Elementes $a$ genannt.}

\WSec{2}{3}{Normaltheiler einer Gruppe.}{Normaltheiler einer Gruppe.}
Ist $P$ wie oben eine Gruppe und $Q$ ein Divisor von $P$, ferner $b$ ein
nicht in $Q$ enthaltenes Element von $P$, so ist die Nebengruppe $Qb$
keine Gruppe. Dagegen bildet das System $b^{-1}Qb$, oder ausführlich
geschrieben
\[1,\ b^{-1}a_1 b,\ b^{-1}a_2 b \ldots b^{-1}a_{\nu-1} b\]
sicher eine Gruppe, weil
\[b^{-1}a_1 b\cdot b^{-1}a_2 b = b^{-1}a_1 a_2 b\]
ist, und diese Gruppe ist mit $Q$ isomorph. Die Gruppe $b^{-1}Qb$ heisst
\emph{die durch $b$ transformirte Gruppe}. Gehört $b$ selbst zu $Q$, so ist
$b^{-1}Qb$ mit $Q$ identisch. Nimmt man für $b$ die verschiedenen Elemente
von $P$, so erhält man eine ganze Schaar solcher Gruppen, die wir die
\emph{zu $Q$ conjugirten Theiler von $P$} oder auch kurz \emph{conjugirte Gruppen} nennen.

Es kann vorkommen, dass alle conjugirten Theiler mit einander identisch
sind. Wir haben schon bei den Permutationsgruppen gesehen, dass dieser
Fall von besonderer Wichtigkeit ist, und führen also nun allgemein
folgende Definition ein:

\NFolio{2}{11}\emph{Wenn $Q$ ein Theiler von $P$ ist, der mit seinen sämmtlichen conjugirten
Theilern identisch ist, so heisst $Q$ ein Normaltheiler von
$P$}\footnote{Auch ausgezeichnete oder invariante Untergruppe genannt.}.

Die aus dem einzigen Element 1 gebildete Gruppe ist ein Normaltheiler von
jeder Gruppe. Wir erhalten ferner einen Normaltheiler in dem grössten
gemeinschaftlichen Theiler $R$ der sämmtlichen mit irgend einem Theiler
$Q$ von $P$ conjugirten Theiler.

Denn es ist schon oben bewiesen, dass $R$ als der Durchschnitt mehrerer
Theiler von $P$ eine Gruppe ist.

Sind nun
\Weq{e-2-3-1}{1}{Q,\ Q',\ Q'' \ldots}
die zu $Q$ conjugirten Theiler von $P$ und $b$ irgend ein Element von $P$,
dann ist das System der Gruppen
\Weq{e-2-3-2}{2}{b^{-1}Qb,\ b^{-1}Q'b,\ b^{-1}Q''b \ldots}
von dem System \Go{\Here-e-2-3-1}{(1)} nicht verschieden. Wenn aber $R$ der Durchschnitt der
Gruppen \Go{\Here-e-2-3-1}{(1)} ist, so ist $b^{-1}Rb$ der Durchschnitt von \Go{\Here-e-2-3-2}{(2)}, und folglich
ist $R$ mit $b^{-1}Rb$ identisch, d.\,h. $R$ ist ein Normaltheiler von $P$.

Ist $N$ ein Normaltheiler irgend einer Gruppe $P$ und $b$ ein beliebiges
Element in $P$, so ist
\Weq{}{3}{b^{-1}Nb = N \quad \text{oder} \quad Nb = bN.}

Ist $P$ vom Grade $n$, $N$ vom Grade $\nu$ und vom Index $\mu$, also
$n = \mu\nu$, so können wir die $\mu$ Elemente $1, b_1 \ldots b_{\mu-1}$ so
wählen, dass die Zerlegung von $P$ in die Nebengruppen
\[\begin{aligned}
P &= N + Nb_1 + Nb_2 + \cdots + Nb_{\mu-1} \\
  &= N + b_1 N + b_2 N + \cdots + b_{\mu-1} N
\end{aligned}\]
ergiebt. Es ist also
\Weq{e-2-3-4}{4}{N,\ N_1 = Nb_1 = b_1 N,\ N_2 = Nb_2 = b_2 N \ldots,\quad N_{\mu-1} = Nb_{\mu-1} = b_{\mu-1} N}
das System der Nebengruppen.

Ist $a$ irgend ein Element in $N$, so ist $Na$ mit $N$ identisch, also ist
auch $Nab$ mit $Nb$ identisch, und da jedes Element $c$ von $P$ in $N$
oder in einer seiner Nebengruppen vorkommt, also in der Form $ab_k$
enthalten ist, so muss $Nc = cN$ mit einem der Systeme \Go{\Here-e-2-3-4}{(4)}
übereinstimmen.

\NFolio{2}{12}Wir erwähnen noch folgenden Satz, dessen Richtigkeit sich unmittelbar aus
dem Isomorphismus transformirter Gruppen ergiebt:

\emph{Ist $Q$ ein Theiler von $P$, $R$ ein Theiler von $Q$, so ist, wenn $Q'$
und $R'$ aus $Q$ und $R$ durch dasselbe Element von $P$ transformirt
sind, auch $R'$ ein Theiler von $Q'$, und wenn $R$ Normaltheiler von $Q$
ist, so ist auch $R'$ Normaltheiler von $Q'$.}

\WSec{2}{4}{Composition der Theile.}{Composition der Theile.}
Sind $A$ und $B$ irgend zwei Reihen von Elementen aus einer Gruppe $P$
(Gruppen oder nicht), so wollen wir unter dem symbolischen Producte $AB$
den Inbegriff aller Elemente verstehen, die man erhält, wenn man je ein
Element $a$ von $A$ mit je einem Element $b$ von $B$ nach der in $P$
geltenden Vorschrift zu $ab$ componirt. Diese Art der Zusammensetzung von
$A$ und $B$ zu $AB$ wollen wir die \emph{Composition der Theile} (von $P$)
nennen. Wir unterscheiden hier zwischen einem \emph{Theil} und einem \emph{Theiler} von
$P$, so dass ein Theiler immer eine Gruppe sein soll, was bei einem Theil
nicht nothwendig ist.

Man kann ebenso drei und mehr Theile $A, B, C \ldots$ von $P$ componiren,
und es gilt bei der Composition der Theile das associative Gesetz, wie
unmittelbar daraus folgt, dass dieses Gesetz in $P$ gilt. Danach ist die
Bedeutung eines Compositums $ABC \ldots$ eindeutig bestimmt.

In der Zusammensetzung $AB$ kann einer der Theile $A$, $B$ auch aus einem
einzigen Elemente bestehen, und dann stimmt die Bezeichnung $AB$ mit der
oben für die Nebengruppen gebrauchten Bezeichnung überein.

Bei der Composition der Theile gelten folgende Sätze:

1. \emph{Die nothwendige und hinreichende Bedingung
dafür, dass ein Theil $A$ von $P$ eine Gruppe ist, besteht in der
Gleichung}
\Weq{}{1}{AA = A.}

Denn diese Gleichung besagt nichts Anderes als dass, wenn $a$ und $a'$ in
$A$ enthalten sind, auch $aa'$ zu $A$ gehört, also dass $A$ eine Gruppe
ist.

\NFolio{2}{13}2. \emph{Durch die beiden Gleichungen}
\Weq{e-2-4-2}{2}{AA = A,}
\Weq{e-2-4-3}{3}{\Tight AB = BA,}
\emph{worin $A$ ein bestimmter, $B$ jeder beliebige Theil von $P$ sein kann, wird ausgesagt, dass $A$ ein Normaltheiler von $P$ ist.}

Denn nach \Go{\Here-e-2-4-2}{(2)} ist $A$ ein Theiler von $P$ und nach \Go{\Here-e-2-4-3}{(3)} ist für jedes Element $b$ von $P$
\[b^{-1}Ab = A,\]
d.\,h. $A$ ist ein Normaltheiler.

3. \emph{Sind $A$ und $B$ zwei Theiler von $P$ (Gruppen), so ist eine der beiden Gleichungen}
\Weq{e-2-4-4}{4}{AB = A, \quad BA = A,}
\emph{die nothwendige und hinreichende Bedingung dafür, dass $B$ ein Theiler von $A$ ist.}

Denn wenn $B$ eine Gruppe und ein Theiler der Gruppe $A$ ist, und wenn $a$ in $A$, $b$ in $B$ und also auch in $A$ enthalten ist, so ist auch $ab$ in $A$ enthalten. $A$ enthält also jedes Element von $AB$.

Weil aber zweitens $B$ als Gruppe auch das Element 1 enthält, so enthält $AB$ auch jedes Element von $A$, und also ist $AB$ mit $A$ identisch.

Ebenso sieht man, dass $BA$ mit $A$ identisch ist. Andererseits folgt aus jeder der Gleichungen \Go{\Here-e-2-4-4}{(4)}, da $A$ als Gruppe das Einheitselement enthält, dass jedes Element von $B$ in $A$ enthalten, also $B$ ein Theiler von $A$ ist.

4. \emph{Bei der Composition der Theile bildet das System der Nebengruppen zu einem Normaltheiler von $P$ selbst eine Gruppe, in der der Normaltheiler $N$ die Einheit bildet, und}
\[Nb, \quad Nb^{-1}\]
\emph{entgegengesetzte Elemente sind.}

Denn ist $N$ ein Normaltheiler von $P$ und
\Weq{e-2-4-5}{5}{N, \; N_1 = Nb_1, \; N_2 = Nb_2, \dots}
das System der Nebengruppen, so ist
\[N_h N_k = N b_h N b_k.\]

\NFolio{2}{14}Wegen der Eigenschaft der Normaltheiler ist aber $N$ mit jedem $b$ vertauschbar, also $b_h N = N b_h$, und folglich
\[N_h N_k = N N b_h b_k.\]

Weil $b_h b_k$ in $P$ enthalten ist, so ist $N b_h b_k$ mit einer der Nebengruppen \Go{\Here-e-2-4-5}{(5)} identisch, und da $NN = N$ gesetzt werden kann (nach 1.), so folgt, wenn wir $N b_h b_k = N_l$ setzen,
\Weq{}{6}{N_h N_k = N_l.}

Damit ist die Eigenschaft \Go{\Here-s-2-1}{\S.\,1}, 1. der Gruppen für die Composition der Nebengruppen nachgewiesen. Dass auch \Go{\Here-s-2-1}{\S.\,1}, 2., nämlich das associative Gesetz gilt, haben wir schon hervorgehoben. Es ist also noch \Go{\Here-s-2-1}{\S.\,1}, 3. nachzuweisen, nämlich dass, wenn
\Weq{e-2-4-7}{7}{N_h N_i = N_k N_l}
gesetzt wird, und $N_h = N_k$ ist, auch $N_i = N_l$, und wenn $N_i = N_l$ ist, auch $N_h = N_k$ sein muss.

Nach der Darstellung \Go{\Here-e-2-4-5}{(5)} können wir aber \Go{\Here-e-2-4-7}{(7)} in der doppelten Weise darstellen:
\Weq{e-2-4-8}{8}{\begin{aligned}
N b_h b_i &= N b_k b_l \\
b_h b_i N &= b_k b_l N.
\end{aligned}}

Ist nun $N_i = N_l$, so können wir auch $b_i = b_l$ annehmen, und erhalten aus \Go{\Here-e-2-4-8}{(8)} durch Composition mit $b_i^{-1}$
\[N b_h = N b_k;\]
und wenn $N b_h = N b_k$ ist, so nehmen wir $b_h = b_k$ an und erhalten aus \Go{\Here-e-2-4-8}{(8)} durch Composition mit $b_h^{-1}$
\[b_i N = b_l N,\]
also auch $N_i = N_l$.

Damit ist also erwiesen, dass das System der Nebengruppen durch die Composition der Theile zu einer Gruppe wird; dass in dieser Gruppe der Normaltheiler $N$ das Einheitselement ist, folgt unmittelbar aus 1., weil danach
\[N N_k = N N b_k = N_k\]
ist. Und weil $N b_k N b_k^{-1} = N b_k b_k^{-1} = N$ ist, so sind $N b_k$ und $N b_k^{-1}$ entgegengesetzte Elemente.

Die Gruppe der Grössen $N_k$, deren Existenz also hiermit nachgewiesen ist, nennen wir die \emph{Gruppe der Nebengruppen} oder die \emph{zu $N$ complementäre Gruppe} in Bezug auf $P$. Wir
\NFolio{2}{15}bezeichnen sie nach dem Vorgange von Hölder\footnote{Mathematische Annalen, Bd.~34. Das Zeichen erinnert an einen Quotienten, mit dem ja die complementäre Gruppe eine gewisse Analogie hat.} mit $P/N$. Der Grad der complementären Gruppe ist gleich dem Index der Gruppe $N$.

Wir erwähnen am Schluss dieser Betrachtungen noch einen Satz über Normaltheiler.

5. \emph{Ist $N$ ein Theiler von $P$, $N'$ ein Theiler von $N$ und zugleich Normaltheiler von $P$, so ist auch $N'$ Normaltheiler von $N$.}

Dies ist selbstverständlich, weil für jedes Element $b$ von $P$ $b^{-1}N'b = N'$ ist, und weil jedes Element von $N$ auch ein Element von $P$ ist.

\emph{Man darf aber nicht umgekehrt schliessen, dass, wenn $N$ ein Normaltheiler von $P$, $N'$ ein Normaltheiler von $N$ ist, auch $N'$ ein Normaltheiler von $P$ sein müsse.}

\WSec{2}{5}{Mehrstufiger Isomorphismus.}{Mehrstufiger Isomorphismus.}
Ist wie oben $N$ ein Normaltheiler von $P$ vom Grade $\nu$ und Index $\mu$, also $n = \mu \nu$, so ist die zu $P$ complementäre Gruppe\Sic{2x172} $P/N$ vom Grade $\mu$. Wir wollen diese oder eine damit isomorphe Gruppe mit $Q$ bezeichnen und ihre Elemente, die den Nebengruppen $N, Nb_1, Nb_2 \dots$ entsprechen, mit $A, B, C \dots$ Jedem dieser Elemente entsprechen $\nu$ Elemente der Gruppe $P$, etwa
\[\begin{gathered}
\text{dem Elemente $A$ die Elemente $a, a_1 \dots a_{\nu-1}$}\\
\text{dem Elemente $B$ die Elemente $b, b_1 \dots b_{\nu-1}$}\\
\ldots\ldots\ldots\ldots\ldots\ldots\ldots
\end{gathered}\]

Dies Entsprechen ist dann derart, dass jedes zusammengesetzte Element $ab$ dem zusammengesetzten Elemente $AB$ entspricht. Denn die Elemente $A$ und $B$ entsprechen den Nebengruppen $Na$ und $Nb$, und es ist, weil $N$ ein Normaltheiler ist,
\[Na \, Nb = Nab.\]

Es gilt also hier bei der Zusammensetzung der $A, B \dots$ einerseits und der $a, b \dots$ andererseits dasselbe Gesetz, wie bei
\NFolio{2}{16}den isomorphen Gruppen (\Go{\Here-s-2-1}{\S.\,1}), nur mit dem Unterschiede, dass jedem Elemente $A$ nicht bloss ein Element $a$, sondern mehrere entsprechen. Diese Thatsache giebt Anlass, den Begriff des Isomorphismus zu erweitern, wie es durch folgende Definition geschieht:

\Example{77}\emph{Man nennt eine Gruppe $P$ mit den Elementen $a, b, c \dots$ (mehrstufig) isomorph mit einer Gruppe $Q$ mit den Elementen $A, B, C \dots$, wenn beide Gruppen so auf einander bezogen werden können, dass jedem der Elemente $A, B, C \dots$ ein oder mehrere der Elemente $a, b, c \dots$ entsprechen, und zwar so, dass jedes der Elemente von $Q$ einem und nur einem der Elemente von $P$\Sic{2x173} entspricht, und dass, wenn $a$ und $A$, $b$ und $B$ einander entsprechen, $ab$ dem Elemente $AB$ entspricht.}

So lässt sich zunächst beweisen, dass jedem der Elemente $A, B, C \dots$ eine gleiche Zahl von Elementen $a, b, c \dots$ entspricht und dass also \emph{der Grad von $Q$ ein Theiler des Grades von $P$ ist}. Denn es sei $A$ das Einheitselement in $Q$, dem die Elemente $a, a_1 \dots a_{\nu-1}$ in $P$ entsprechen mögen. Diese letzteren Elemente müssen dann eine Gruppe vom Grade $\nu$ bilden, die wir mit $N$ bezeichnen wollen, weil nach der Definition des Isomorphismus das Element $a a_1$ dem Elemente $AA = A$ entsprechen muss. Ist dann $b$ ein dem Elemente $B$ entsprechendes Element von $P$, so müssen wiederum alle Elemente $Nb$ demselben Elemente $B$ aus $Q$ entsprechen. Denn jedes $ab$ muss dem Elemente $AB = B$ entsprechen. Sind $b_1, b$ zwei dem Elemente $B$ entsprechende Elemente, so entspricht $b_1 b^{-1} = a$ dem Elemente $A$, und ist also in $N$ enthalten, also ist $b_1 = ab$ in $Nb$ enthalten. Durch $Nb$ sind also alle Elemente, die dem Elemente $B$ entsprechen, erschöpft, und jedem Elemente von $Q$ entsprechen $\nu$ Elemente von $P$. Der Isomorphismus heisst \emph{$\nu$-stufig}. Jedes Element $b^{-1}ab$ entspricht aber gleichfalls dem Einheitselemente $A$ und also ist $b^{-1}Nb = N$, d.\,h. $N$ ist Normaltheiler von $P$, und $Q$ ist \Example{39}einstufig isomorph mit $P/N$.

Wir sehen also, dass es einen anderen mehrstufigen Isomorphismus als den zwischen der complementären Gruppe eines Normaltheilers und der Gesammtgruppe nicht giebt. Man könnte aber den Begriff des Isomorphismus noch dahin erweitern, dass man zwei Gruppen, die zu einer dritten Gruppe $\mu$- und $\nu$-stufig
\NFolio{2}{17}isomorph sind, $\mu$-$\nu$-stufig isomorph zu einander nennt. Bei
Weitem der wichtigste ist der einstufige Isomorphismus, den wir
daher als Isomorphismus schlechtweg bezeichnen, während ein
mehrstufiger Isomorphismus immer durch einen Zusatz kenntlich
gemacht werden soll\footnote{Vgl. C.\,Jordan, Traité des substitutions. Netto, Substitutionentheorie. Die Bezeichnung „$\mu$-stufig“ rührt von Netto her. Nach Jordan
heisst der einstufige Isomorphismus „holoëdrischer“, der mehrstufige
„meroëdrischer“ Isomorphismus. Der einstufige Isomorphismus wird bisweilen
auch als Aequivalenz bezeichnet.}.

\WSec{2}{6}{\Example{18}Die Compositionsreihe und der Satz von C. Jordan.}{Die Compositionsreihe und der Satz von C. Jordan.}
Eine Gruppe $P$ heisst \emph{einfach}, wenn sie ausser sich selbst
und der Einheit keinen Normaltheiler hat, \emph{zusammengesetzt},
wenn noch andere Normaltheiler vorhanden sind.

Ein Normaltheiler, der keinen anderen Normaltheiler \emph{über
sich hat,} der also nicht Theil eines anderen echten Normaltheilers
von $P$ ist, heisst \emph{ein grösster Normaltheiler}
von $P$\footnote{Ausgezeichnete Maximal-Untergruppe nach anderer Bezeichnung.}. Ist $P_1$ ein grösster Normaltheiler von $P$, $P_2$ ein
grösster Normaltheiler von $P_1$, $P_3$ ein grösster Normaltheiler
von $P_2$ u.\,s.\,f., so heisst die Reihe von Gruppen
\Weq{e-2-6-1}{1}{P,\, P_1,\, P_2,\, P_3 \ldots 1,}
die nothwendig mit der aus dem Einheitselemente allein gebildeten
Gruppe 1 endigt, eine \emph{Compositionsreihe} der
Gruppe $P$.

Wir wollen die Grade der Gruppen \Go{\Here-e-2-6-1}{(1)} mit $n, n_1, n_2, n_3 \ldots 1$
bezeichnen, und die Quotienten $n : n_1$, $n_1 : n_2$, $n_2 : n_3 \ldots$, also
die Indices von $P_1$ in Bezug auf $P$, $P_2$ in Bezug auf $P_1$ u.\,s.\,f.
mit $\nu_1, \nu_2, \nu_3 \ldots$ Die Reihe der ganzen Zahlen
\Weq{}{2}{\nu_1,\, \nu_2,\, \nu_3 \ldots}
nennen wir die \emph{Indexreihe} der Gruppe $P$.

Die grössten Normaltheiler $P_1, P_2, P_3 \ldots$ können für eine
gegebene Gruppe $P$ im Allgemeinen auf mehrere verschiedene
Arten ausgewählt werden, und danach können auch die Gradzahlen
$n_1, n_2, n_3 \ldots$ und die Indices $\nu_1, \nu_2, \nu_3 \ldots$ verschieden
\NFolio{2}{18}ausfallen. Es gilt aber der folgende schöne und wichtige Satz
von C.\,Jordan\footnote{C.\,Jordan, Traité des substitutions, Paris 1870. Netto, Substitutionentheorie,
Leipzig 1882. Wir folgen hier dem Beweise, den
Hölder im Anschluss an Netto gegeben hat (Math. Annalen, Bd.~34).}:

I. \emph{Wie auch die Compositionsreihe einer Gruppe
$P$ gewählt sein mag, die Indexreihe ist, von
der Anordnung abgesehen, immer dieselbe.}

Der Beweis beruht auf der Betrachtung der im vorigen
Paragraphen eingeführten complementären Gruppen.

Es seien $Q$ und $Q_1$ Normaltheiler von $P$ und zugleich $Q_1$
ein Theiler (also nach \Go{\Here-s-2-4}{\S.\,4}, 5. Normaltheiler) von $Q$.

Dann gilt der Satz:

1. \emph{Die Gruppe $Q/Q_1$ ist ein Normaltheiler der
Gruppe $P/Q_1$, und der Index von $Q/Q_1$ in Bezug
auf $P/Q_1$ ist gleich dem Index von $Q$ in Bezug
auf $P$.}

Um seine Richtigkeit einzusehen, braucht man nur die
Bildungsweise der einzelnen Gruppen genauer zu betrachten.

Es seien $n, q, q_1$ die Grade von $P, Q, Q_1$ und
\Weq{}{3}{n = \nu q,\quad q = \nu_1 q_1,\quad n = \mu q_1,\quad \mu = \nu \nu_1.}

Man zerlegt nun $Q$ in die Nebengruppen zu $Q_1$, d.\,h. man
setzt, wenn $b_1, b_2 \ldots b_{\nu_1 - 1}$ passend bestimmte Elemente in $Q$ sind,
\Weq{}{4}{Q = Q_1 + Q_1 b_1 + \cdots Q_1 b_{\nu_1 - 1}.}

Die Elemente der Gruppe $Q/Q_1$ sind
\Weq{e-2-6-5}{5}{Q_1,\, Q_1 b_1,\, \ldots\, Q_1 b_{\nu_1 - 1}.}

Wenn wir $P$ in die Nebengruppen zu $Q_1$ zerlegen, so kommen
darunter sicher die Elemente \Go{\Here-e-2-6-5}{(5)} vor, und folglich ist $Q/Q_1$
ein Theiler von $P/Q_1$.

Es ist also noch nachzuweisen, dass dieser Theiler ein
Normaltheiler ist.

Bezeichnen wir aber mit $a$ irgend ein Element von $P$, so
sind alle Elemente von $P/Q_1$ in der Form $Q_1 a$ enthalten, und
wir haben also nur zu zeigen, dass, wenn $b$ irgend ein Element
in $Q$ ist, jedes Element
\Weq{}{6}{Q_1 a^{-1} Q_1 b Q_1 a}
in $Q/Q_1$, d.\,h. in der Form $Q_1 b$ enthalten ist.

\NFolio{2}{19}Dies folgt aber unmittelbar aus
\Weq{}{7}{Q_1 a^{-1} Q_1 b Q_1 a = Q_1 a^{-1} b a,}
weil zugleich mit $b$ auch $a^{-1} b a$ in $Q$ vorkommt (weil $Q$ ein
Normaltheiler von $P$ ist). Und dass auch die Bestimmung der
Indices richtig ist, zeigt die Abzählung. Denn die Grade von
$P/Q_1$ und $Q/Q_1$ sind $\nu \nu_1$ und $\nu_1$, also der Index $\nu$.

Daneben besteht folgender Satz:

2. \emph{Ist $Q_1$ ein Normaltheiler von $P$ vom Grade $q_1$,
und hat die Gruppe $P/Q_1$ selbst einen Theiler $M$
vom Grade $m$, so hat $P$ einen Theiler $Q$ vom
Grade $q = m q_1$. Zugleich ist $Q_1$ ein Normaltheiler
von $Q$, und es ist $M = Q/Q_1$. Ist $M$ Normaltheiler
von $P/Q_1$, so ist auch $Q$ Normaltheiler
von $P$.}

Es sei $\mu$ der Index von $Q_1$ in Bezug auf $P$, und $P$ sei in
die Nebengruppen zerlegt:
\Weq{}{8}{P = Q_1 + Q_1 e_1 + Q_1 e_2 \cdots + Q_1 e_{\mu - 1},}
so dass $e_1, e_2 \ldots e_{\mu - 1}$ passend gewählte Elemente in $P$ und
\Weq{e-2-6-9}{9}{Q_1,\, Q_1 e_1,\, Q_1 e_2 \ldots Q_1 e_{\mu - 1}}
die Elemente von $P/Q_1$ sind. Wenn nun in der Gruppe $P/Q_1$
ein Theiler $M$ enthalten ist, so muss dieser aus einem Theile
der Elemente \Go{\Here-e-2-6-9}{(9)} bestehen, etwa aus
\Weq{e-2-6-10}{10}{Q_1,\, Q_1 b_1,\, Q_1 b_2 \ldots Q_1 b_{\nu_1 - 1},}
und wenn dies System eine Gruppe bilden soll, so muss für
irgend zwei Elemente $b_i, b_k$ das Product
\Weq{e-2-6-11}{11}{Q_1 b_i Q_1 b_k = Q_1 b_i b_k}
wieder in \Go{\Here-e-2-6-10}{(10)} enthalten, also etwa $= Q_1 b_h$ sein. Wenn also
das System $1, b_1, b_2 \ldots b_{\nu_1 - 1}$ mit $B$ bezeichnet wird, so lässt
sich nach der Methode der Composition der Theile die Relation
 \Go{\Here-e-2-6-11}{(11)} so schreiben:
\Weq{}{12}{Q_1 B Q_1 B = Q_1 B,}
und so besagt sie nach \Go{\Here-s-2-4}{\S.\,4}, 1., dass die in
\Weq{e-2-6-13}{13}{Q = Q_1 B}
enthaltenen Elemente von $P$ eine Gruppe bilden, die die Gruppe
$Q_1$ als Theiler enthält und selbst ein Theiler von $P$ ist. Dass
$Q_1$ Normaltheiler von $Q$ ist, folgt aus \Go{\Here-s-2-4}{\S.\,4}, 5., weil $Q_1$ als Normaltheiler
\NFolio{2}{20}von $P$ vorausgesetzt ist, und aus der Darstellung \Go{\Here-e-2-6-10}{(10)}
der Gruppe $M$ ergiebt sich, dass $M = Q/Q_1$ ist.

Es ist noch zu zeigen, dass, wenn $M$ Normaltheiler von
$P/Q_1$ ist, auch $Q$ Normaltheiler von $P$ ist. Dies folgt so:

Ist $e$ irgend ein Element in $P$ und $Q_1 b_k$ ein Element in $M$,
so folgt aus der Annahme, dass $M$ Normaltheiler von $P/Q_1$ ist:
\[Q_1 e^{-1} Q_1 b_k Q_1 e = Q_1 b_h,\]
was wir auch nach der Composition der Theile durch die Formel
\Weq{e-2-6-14}{14}{Q_1 e^{-1} Q_1 B Q_1 e = Q_1 B}
ausdrücken können. Da nun $Q_1$ Normaltheiler von $P$ ist, so
kann $Q_1$ mit jedem der anderen Factoren vertauscht werden, so
dass aus \Go{\Here-e-2-6-14}{(14)} folgt:
\[e^{-1} Q_1 B e = Q_1 B,\]
oder
\Weq{}{15}{e^{-1} Q e = Q,}
wodurch ausgedrückt ist, dass $Q$ Normaltheiler von $P$ ist.

Aus dem Theorem 1. und 2. ergiebt sich das Corollar:

3. \emph{Ein Normaltheiler $Q$ von $P$ ist dann und nur
dann ein grösster Normaltheiler, wenn die complementäre
Gruppe $P/Q$ einfach ist.}

Wenn $Q$ und $Q'$ zwei Normaltheiler von $P$ sind, so ist auch
das symbolische Product $Q Q'$ ein Normaltheiler.

Denn es ist, weil $Q$ ein Normaltheiler ist
\[Q Q' = Q' Q,\]
also
\[Q Q' Q Q' = Q Q Q' Q' = Q Q',\]
und dies ist nach \Go{\Here-s-2-4}{\S.\,4}, 1. das Kennzeichen, dass $Q Q'$ eine Gruppe
ist. Dass es ein Normaltheiler von $P$ ist, ergiebt sich dann
ebenfalls nach \Go{\Here-s-2-4}{\S.\,4}, 2. aus
\[Q Q' B = Q B Q' = B Q Q',\]
wenn $B$ irgend ein Theil von $P$ ist.

Ist nun $Q$ ein \emph{grösster Normaltheiler} von $P$, und $Q'$ von
$Q$ verschieden\Sic{2x174}, so ist $Q Q'$ ein Normaltheiler von $P$, der sowohl
$Q$ als $Q'$ in sich enthält und also von $Q$ verschieden ist.
Folglich ist, da es über $Q$ keinen Normaltheiler von $P$ giebt,
ausser $P$ selbst,
\Weq{}{16}{Q Q' = P,}
und ebenso muss auch
\Weq{}{17}{Q' Q = P}
\NFolio{2}{21}sein. Diese Sätze gelten, wenn nur eine der beiden Gruppen $Q$, $Q'$
grösster Normaltheiler von $P$ ist. Wir nehmen jetzt an, dass sie
beide diese Eigenschaft haben, und verstehen unter $R$ den grössten
gemeinschaftlichen Theiler von $Q$ und $Q'$. Diese Gruppe $R$ ist
dann ein Normaltheiler von $P$ sowohl als von $Q$ und $Q'$. Denn ist
$a$ irgend ein Element in $P$, und $c$ in $Q$ sowohl als in $Q'$
enthalten, so ist auch $a^{-1}ca$ in $Q$ und in $Q'$, also auch in
$R$ enthalten. Also ist $a^{-1}Ra = R$, und $R$ ist Normaltheiler
von $P$ und mithin Normaltheiler von $Q$ und von $Q'$ (\Go{\Here-s-2-4}{\S.\,4}, 5.).
Um $Q$ in die Nebengruppen von $R$ zu zerlegen, wählen wir ein
passendes System von Elementen $1, b_1, b_2, b_3 \ldots$ in $Q$, so
dass $R, Rb_1, Rb_2, Rb_3 \ldots$ alle von einander verschieden
werden und setzen
\[Q = R + Rb_1 + Rb_2 + Rb_3 + \ldots,\]
was wir auch, wenn wir
\Weq{}{18}{B = 1, b_1, b_2, b_3 \ldots}
setzen, kurz mit
\Weq{}{19}{Q = RB}
bezeichnen können. Nun ist nach \Go{\Here-e-2-6-13}{(13)}\Sic{2x175} $Q'Q = P$, also auch
\Weq{}{20}{P = Q'RB = Q'B}
oder
\[P = Q' + Q'b_1 + Q'b_2 + Q'b_3 \ldots\]

Die Nebengruppen
\Weq{}{21}{Q',\ Q'b_1,\ Q'b_2,\ Q'b_3 \ldots}
sind aber alle von einander verschieden. Denn wäre etwa
\[Q'b_2 = Q'b_1,\]
so würde folgen, da $Q'$ die Einheit enthält, dass es ein Element
$e$ in $Q'$ giebt, so dass
\[b_2 = eb_1\]
wäre. Dies Element $e$ ist aber gleich $b_2b_1^{-1}$, und also, da
die $b$ in $Q$ enthalten sind, gleichfalls in $Q$ und also auch in
$R$ enthalten. Dann aber wäre auch $Rb_2 = Rb_1$, was gegen die
Voraussetzung ist.

Hiernach können wir die Elemente der zu $R$ complementären Gruppe
in Bezug auf $Q$ und der zu $Q'$ complementären Gruppe in Bezug auf
$P$ bilden. Wir erhalten diese beiden Gruppen
\Weq{}{22}{\begin{aligned}
Q/R &= R,\ Rb_1,\ Rb_2,\ Rb_3 \ldots \\
P/Q' &= Q',\ Q'b_1,\ Q'b_2,\ Q'b_3 \ldots
\end{aligned}}

\NFolio{2}{22}Daraus aber erkennt man leicht, dass diese Gruppen nicht nur von
gleichem Grade sind, sondern dass sie \emph{isomorph} sind. Denn es ist
gleichzeitig
\[Rb_1\,Rb_2 = Rb_1b_2\]
und
\[Q'b_1\,Q'b_2 = Q'b_1b_2.\]

Ebenso kann man auch schliessen, dass die beiden Gruppen
\[Q'/R,\quad P/Q\]
isomorph sind.

Die Gruppen $P/Q$ und $P/Q'$ sind aber, da $Q$, $Q'$ grösste
Normaltheiler sind, nach 3) einfach, und folglich sind auch die
damit isomorphen Gruppen $Q'/R$ und $Q/R$ einfach, und folglich
haben wir den Satz:

4. \emph{Sind $Q$ und $Q'$ zwei verschiedene grösste
Normaltheiler von $P$ und ist $R$ der Durchschnitt von $Q$ und
$Q'$, so ist $R$ grösster Normaltheiler sowohl von $Q$ als von
$Q'$, und der Index von $R$ in Bezug auf $Q$ ist gleich dem Index
von $Q'$ in Bezug auf $P$.}

Damit haben wir die Grundlage gewonnen, um sehr einfach den Satz
von der Constanz der Indexreihe nachzuweisen.

Wir schreiben zur besseren Uebersicht die verschiedenen in
Vergleich zu ziehenden Compositionsreihen so, dass wir den Index
eines jeden Gliedes in Bezug auf das vorangehende unter das Glied
setzen.

Danach mögen irgend zwei gegebene Compositionsreihen von $P$ mit
den zugehörigen Indices folgende sein:
\Weq{}{23}{\begin{aligned}
&P,\ Q,\ Q_1,\ Q_2,\ Q_3 \ldots \\
&\hphantom{P,\ }\nu,\ \nu_1,\ \nu_2,\ \nu_3 \ldots
\end{aligned}}
\Weq{}{24}{\Tight \begin{aligned}
&P,\ Q',\ Q_1',\ Q_2',\ Q_3' \ldots \\
&\hphantom{P,\ }\nu',\ \nu_1',\ \nu_2',\ \nu_3' \ldots
\end{aligned}}

Es sei nun $R$ der Durchschnitt von $Q$ und $Q'$, und $\mu$ und
$\mu'$ seien die Indices von $R$ in Bezug auf $Q$ und $Q'$. Wegen
des Isomorphismus der Gruppen $P/Q$ und $Q'/R$ ist dann $\mu' = \nu$,
und aus dem entsprechenden Grunde $\mu = \nu'$. Wir bilden eine
Compositionsreihe von $R$ mit der zugehörigen Indexreihe
\Weq{}{25}{\begin{aligned}
&R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{R,\ }\mu_1,\ \mu_2,\ \mu_3 \ldots,
\end{aligned}}
\NFolio{2}{23}und da nun $R$ ein grösster Normaltheiler von $Q$ und von $Q'$ ist,
so können wir daraus zwei neue Compositionsreihen von $P$ bilden,
nämlich
\Weq{e-2-6-26}{26}{\begin{aligned}
&P,\ Q,\ R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{P,\ }\nu,\ \nu',\ \mu_1,\ \mu_2,\ \mu_3 \ldots
\end{aligned}}
\Weq{e-2-6-27}{27}{\Tight \begin{aligned}
&P,\ Q',\ R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{P,\ }\nu',\ \nu,\ \mu_1,\ \mu_2,\ \mu_3 \ldots
\end{aligned}}
Die beiden Compositionsreihen \Go{\Here-e-2-6-26}{(26)} und \Go{\Here-e-2-6-27}{(27)} von $P$ haben also
dieselbe Indexreihe.

Nehmen wir jetzt an, der zu beweisende Satz sei bereits als richtig
erwiesen für Gruppen, deren Grad $\leqq \frac{1}{2}n$ ist (wenn $n$
den Grad von $P$ bedeutet), so folgt, dass alle Indexreihen von
$Q$, dessen Grad ja ein echter Theiler von $n$ und also höchstens
$= \frac{1}{2}n$ ist, mit einander übereinstimmen, dass also die
Reihen
\[\nu',\ \mu_1,\ \mu_2,\ \mu_3 \ldots\]
\[\Tight \nu_1,\ \nu_2,\ \nu_3,\ \nu_4 \ldots,\]
von der Anordnung abgesehen, übereinstimmen. Ebenso stimmen die
Indexreihen von $Q'$
\[\nu,\ \mu_1,\ \mu_2,\ \mu_3 \ldots\]
\[\Tight \nu_1',\ \nu_2',\ \nu_3',\ \nu_4' \ldots\]
überein. Also stimmen auch die beiden Indexreihen von $P$
\[\nu,\ \nu_1,\ \nu_2,\ \nu_3,\ \nu_4 \ldots\]
\[\Tight \nu',\ \nu_1',\ \nu_2',\ \nu_3',\ \nu_4' \ldots\]
mit einander überein, da die erste mit $\nu,\Br  \nu',\Br  \mu_1,\Br  \mu_2,\Br  \mu_3
\ldots$, die zweite mit $\nu',\Br  \nu,\Br  \mu_1,\Br  \mu_2,\Br  \mu_3 \ldots$
übereinstimmt.

Für Gruppen vom Grade 2, die nur den einen Normaltheiler 1 haben,
ist aber der Satz evident, und also ist er durch vollständige
Induction allgemein bewiesen.

Wenn in zwei Compositionsreihen von $P$, die wir mit ihren
Indexreihen jetzt so darstellen wollen
\Weq{}{28}{\begin{aligned}
&P,\ P_1,\ P_2,\ P_3 \ldots P_{\mu-1},\ 1 \\
&\hphantom{P,\ }j_1,\ j_2,\ j_3 \ldots j_{\mu-1},\ j_\mu
\end{aligned}}
\Weq{}{29}{\Tight \begin{aligned}
&P,\ P_1',\ P_2',\ P_3' \ldots P_{\mu-1}',\ 1 \\
&\hphantom{P,\ }j_1',\ j_2',\ j_3' \ldots j_{\mu-1}',\ j_\mu'
\end{aligned}}
ein gemeinschaftliches Glied $P_r = P_s'$ vorkommt, so gilt der
Satz von der Constanz der Indexreihen auch für die Gruppe $P_r =
P_s'$, und daraus folgt zunächst, dass $s = r$ sein muss, und
\NFolio{2}{24}dass die Indexreihen $j_{r+1}, j_{r+2} \ldots j_\mu$ und $j_{r+1}',
j_{r+2}' \ldots j_\mu'$, von der Ordnung abgesehen, übereinstimmen.
Folglich müssen auch die vorangehenden Theile der Indexreihen
\[j_1, j_2 \ldots j_r \quad \text{und} \quad j_1', j_2' \ldots j_r'\]
übereinstimmen.

\WSec{2}{7}{Weitere Sätze über die Compositionsreihen.}{Weitere Sätze über die Compositionsreihen.}
Von den Compositionsreihen gelten noch mannigfaltige Sätze, von
denen wir hier noch die wichtigsten ableiten.

II. \emph{Ist $P_\nu$ irgend ein Normaltheiler von $P$, so giebt
es eine Compositionsreihe von $P$, in der $P_\nu$ vorkommt}.

Ist $P_\nu$ ein grösster Normaltheiler von $P$, so können wir $P_\nu =
P_1$ setzen und die Compositionsreihe von da an beliebig
fortsetzen. Ist aber $P_\nu$ kein grösster Normaltheiler von $P$, so
suchen wir einen grössten Normaltheiler über $P_\nu$, den wir mit
$P_1$ bezeichnen. Dann ist $P_\nu$ ein Normaltheiler von $P_1$. Ist
es ein grösster, so setzen wir $P_\nu = P_2$ und setzen von da die
Compositionsreihe beliebig fort. Ist aber $P_\nu$ noch kein grösster
Normaltheiler von $P_1$, so suchen wir einen grössten
Normaltheiler von $P_1$ über $P_\nu$ und fahren so fort, bis wir
schliesslich zu $P_\nu$ gelangen, was nach einer endlichen Anzahl von
Schritten nothwendig eintreten muss. Wenn wir dann eine
Compositionsreihe von $P_\nu$ anhängen, so haben wir eine
Compositionsreihe von $P$, in der $P_\nu$ vorkommt, wie es der Satz
II. verlangt.

In einer Compositionsreihe einer Gruppe $P$ ist, vermöge der
Definition, jedes Glied ein Normaltheiler jedes vorangehenden\Sic{2x176}. Das
erste Glied $P_1$ und das letzte Glied 1 sind zugleich
Normaltheiler von $P$ selbst. Bei den zwischenliegenden $P_2, P_3
\ldots$ wird dies im Allgemeinen nicht der Fall sein. In der
Compositionsreihe giebt es also gewisse ausgezeichnete Glieder, die
zugleich Normaltheiler von $P$ selbst sind, die eine besondere
Rolle spielen\footnote{Sie bilden die sogenannte \Example{66}Hauptreihe von $P$
(Netto).}. Hierüber leiten wir im Folgenden noch einen
wichtigen Satz ab.

Angenommen, es sei $Q$ ein Glied einer Compositionsreihe von $P$,
das zugleich Normaltheiler von $P$ ist, während das auf $Q$
\NFolio{2}{25}folgende Glied $Q_1$ nicht Normaltheiler von $P$ ist. Dann giebt
es unter den nach $P$ conjugirten Gruppen $a^{-1} Q_1 a$ mehrere verschiedene,
die wir mit
\Weq{e-2-7-1}{1}{Q_1,\ Q_1',\ Q_1'',\ Q_1''' \cdots}
bezeichnen wollen. \emph{Der grösste gemeinschaftliche Theiler
$R$ aller dieser Gruppen ist wieder Normaltheiler von $P$.}

Nun sind aber alle die Gruppen \Go{\Here-e-2-7-1}{(1)} grösste Normaltheiler
von $Q$, wie sich nach dem Schlusssatze des \Go{\Here-s-2-3}{\S.\,3} daraus ergiebt,
dass $Q, Q_1$ mit $a^{-1} Q a, a^{-1} Q_1 a$ isomorph sind, während $Q$ als
Normaltheiler von $P$ mit $a^{-1} Q a$ identisch ist. Wir können also
in der Compositionsreihe auf $Q$ jede der Gruppen \Go{\Here-e-2-7-1}{(1)} folgen
lassen, die alle denselben Index $\nu$ haben.

Ist nun $Q_2$ der grösste gemeinschaftliche Theiler von $Q_1, Q_1'$
(also von $Q_1$ verschieden), so ist $Q_2$ nach dem Satze \Go{\Here-s-2-6}{\S.\,6}, 4. ein
grösster Normaltheiler von $Q_1$ und $Q_1'$, dessen Index gleichfalls
$\nu$ ist. Also können wir die Compositionsreihe von $Q$ an auf die
folgenden beiden Arten fortsetzen:
\Weq{}{2}{\begin{array}{ccc@{\qquad}ccc}
Q, & Q_1, & Q_2, & Q & Q_1' & Q_2 \\
& \nu & \nu & & \nu & \nu
\end{array}}
Das hierin ausgedrückte Gesetz wollen wir nun verallgemeinern
und durch vollständige Induction beweisen.

Wenn $Q_2$ noch nicht gleich $R$ ist, so fügen wir zu $Q_1, Q_1'$
eine dritte Gruppe $Q_1''$ aus der Reihe \Go{\Here-e-2-7-1}{(1)} hinzu, so dass der
Durchschnitt $Q_3$ von $Q_1, Q_1', Q_1''$ ein echter Theiler von $Q_2$ wird,
und fahren so fort, bis wir zum grössten gemeinschaftlichen
Theiler $R$ aller Gruppen \Go{\Here-e-2-7-1}{(1)} gelangt sind.

Es sei also:
\Weq{e-2-7-3}{3}{\begin{array}{l}
Q_2 \text{ der Durchschnitt von } Q_1,\ Q_1' \\
Q_3 \text{ \ \dito\qquad \dito\qquad \dito\ } Q_1,\ Q_1',\ Q_1'' \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
Q_r \text{ \ \dito\qquad \dito\qquad \dito\ } Q_1,\ Q_1',\ Q_1'' \cdots Q_1^{(r-1)}
\end{array}}
und die Anordnung der Gruppen $Q_1, Q_1' \cdots Q_1^{(r-1)}$ sei so gewählt,
dass von den Gruppen $Q_1, Q_2 \cdots Q_r$ jede ein echter
Theiler der vorangehenden ist. Diese Anordnung lässt sich fortsetzen,
so lange $Q_r$ nicht gleich $R$ ist.

Wir wollen beweisen, dass wir die Compositionsreihe von $P$
so wählen können, dass darin
\Weq{e-2-7-4}{4}{\begin{array}{cccc}
Q, & Q_1, & Q_2 & \cdots\ Q_r\\
& \nu & \nu & \nu
\end{array}}
\NFolio{2}{26}vorkommt, und dass die Indices in diesem Theile der Reihe alle
gleich $\nu$ sind.

Die Behauptung ist richtig für $r = 2$, und wir beweisen sie
allgemein durch vollständige Induction, unter der Voraussetzung,
dass sie für $r$ schon als richtig erwiesen sei.

Ist $Q_r$ nicht gleich $R$, so wählen wir $Q_1^{(r)}$ so, dass $Q_{r+1}$ der
Durchschnitt von $Q_1,\Br  Q_1' \cdots\Br  Q_1^{(r-1)},\Br  Q_1^{(r)}$ ist, und bezeichnen überdies
den Durchschnitt von $Q_1,\Br  Q_1' \cdots\Br  Q_1^{(r-2)},\Br  Q_1^{(r)}$ mit $Q_r'$. Dann
ist $Q_r'$ von $Q_r$ verschieden und $Q_{r+1}$ ist der Durchschnitt von
$Q_r$ und $Q_r'$. Nun haben wir nach der Voraussetzung \Go{\Here-e-2-7-4}{(4)} zwei
entsprechende Stücke der Compositionsreihe mit der constanten
Indexreihe $\nu$
\Weq{}{5}{\begin{array}{l}
Q,\ Q_1 \cdots Q_{r-1}\ Q_r,\\
Q,\ Q_1 \cdots Q_{r-1}\ Q_r';
\end{array}}
denn die zweite dieser Reihen ist genau wie die erste nach der
Vorschrift \Go{\Here-e-2-7-3}{(3)} gebildet, nur dass $Q_1^{(r)}$ an Stelle von $Q_1^{(r-1)}$ getreten
ist. Nach dem Satze \Go{\Here-s-2-6}{\S.\,6}, 2.\Sic{2x177} ist daher $Q_{r+1}$ grösster Normaltheiler
sowohl von $Q_r$ als von $Q_r'$, und zwar vom Index $\nu$, und
es folgt also, was bewiesen werden sollte, dass die Compositionsreihe
so fortgesetzt werden kann:
\Weq{}{6}{Q,\ Q_1 \cdots Q_{r-1},\ Q_r,\ Q_{r+1},}
und dass der neu hinzugekommene Index gleichfalls $\nu$ ist.

Dies können wir nun fortsetzen, bis wir zur Gruppe $R$ gelangt
sind, und erhalten ein Stück der Compositionsreihe
\Weq{}{7}{\begin{array}{ccc}
Q,\ Q_1,\ Q_2 & \cdots & R,\\
\nu\quad\ \nu & & \nu
\end{array}}
deren letztes Glied $R$ wieder Normaltheiler von $P$ ist und in
der alle Indices übereinstimmen.

Setzen wir von $R$ an die Compositionsreihe fort, so kann
sich der Index ändern; er kann aber von da an wieder gleich
gehalten werden, bis man abermals zu einem Normaltheiler von
$P$ gelangt.

Damit ist der folgende Satz bewiesen:

III. \emph{Man kann die Compositionsreihe von $P$ mit ihrer
Indexreihe}
\Weq{}{8}{\begin{array}{c}
P,\ P_1,\ P_2,\ P_3 \cdots\\
j_1,\ j_2,\ j_3 \cdots
\end{array}}
\emph{so anordnen, dass, so oft eine Aenderung in der
Indexreihe eintritt, also $j_{r+1}$ von $j_r$ verschieden
ist, $P_r$ ein Normaltheiler von $P$ ist.}

\NextFolio{2}{27}\WSec{2}{8}{Metacyklische Gruppen.}{Metacyklische Gruppen.}
Wir haben in \Go{\Here-s-1-176}{\S.\,176} des ersten Bandes bei den Permutationsgruppen
metacyklische Gruppen definirt und ihre Bedeutung
für die Auflösung der Gleichungen kennen gelernt. Der Begriff
ist aber von der besonderen Bedeutung der Gruppenelemente
unabhängig, und wir definiren daher jetzt allgemein:

\emph{Eine Gruppe, deren Indexreihe aus lauter Primzahlen
besteht, soll eine metacyklische Gruppe heissen.}

Für diese Gruppen gilt ein für die Anwendungen auf die
Algebra wichtiger Satz, der aber von diesen Anwendungen unabhängig
ist und den wir daher hier noch ableiten. Der Satz
lautet:

IV. \emph{Eine metacyklische Gruppe hat einen von der
Einheitsgruppe verschiedenen commutativen
Normaltheiler}\footnote{C. Jordan, Traité des substitutions, Livre IV.}.

Ist $P$ eine metacyklische Gruppe und
\Weq{e-2-8-1}{1}{\begin{array}{c}
P,\ P_1,\ P_2 \cdots P_{\mu-1},\ 1\\
j_1,\ j_2 \cdots j_{\mu-1},\ j_\mu
\end{array}}
die Compositionsreihe, deren Indexreihe $j_1, j_2 \cdots$ aus lauter
Primzahlen besteht, so ist $P_{\mu-1}$ jedenfalls eine commutative
Gruppe; denn wenn $\pi$ irgend ein von 1 verschiedenes Element
aus $P_{\mu-1}$ ist, so sind die Potenzen
\Weq{e-2-8-2}{2}{1,\ \pi,\ \pi^2 \cdots \pi^{j_\mu - 1}}
(weil $j_\mu$ eine Primzahl ist) alle von einander verschieden und
machen also die ganze Gruppe $P_{\mu-1}$ aus; die cyklische Gruppe \Go{\Here-e-2-8-2}{(2)}
ist aber gewiss commutativ, weil für je zwei Exponenten $h, k$
immer
\[\pi^h \pi^k = \pi^k \pi^h = \pi^{h+k}\]
ist. Zugleich ist, nach der Definition der Compositionsreihe.
$P_{\mu-1}$ Normaltheiler von $P_{\mu-2}$.

Wir nehmen demnach jetzt an, wir haben einen von der
Einheit verschiedenen commutativen Normaltheiler $Q_\nu$ irgend
einer Gruppe $P_\nu$ der Reihe \Go{\Here-e-2-8-1}{(1)} und setzen ausserdem noch voraus,
\NFolio{2}{28}wenn es zu $P_\nu$ mehrere Theiler von der Beschaffenheit wie $Q_\nu$
giebt, dass einer von möglichst niedrigem Grade für $Q_\nu$ genommen
ist.

Wenn wir dann nachweisen, wie man aus $Q_\nu$ einen commutativen
Normaltheiler $Q_{\nu-1}$ von $P_{\nu-1}$ ableiten kann, der zugleich
$Q_\nu$ enthält, so können wir dies Verfahren fortsetzen, bis
wir zu einem commutativen Normaltheiler $Q$ von $P$ selbst gelangt
sind, wie ihn unser Satz verlangt.

Wählen wir irgend ein Element $\gamma$ in der Gruppe $P_{\nu-1}$,
welches nicht in $P_\nu$ enthalten ist, so ist, da $P_\nu$ ein Normaltheiler
von $P_{\nu-1}$ ist,
\Weq{}{3}{\gamma P_\nu = P_\nu \gamma,}
und wenn daher $h$ der niedrigste Exponent ist, für den $\gamma^h$ in
$P_\nu$ enthalten ist, so ist $h$ grösser als 1 und
\Weq{}{4}{\gamma^h P_\nu = P_\nu,}
und die in dem System der Nebengruppen
\Weq{e-2-8-5}{5}{P_\nu,\ \gamma P_\nu,\ \gamma^2 P_\nu \ldots \gamma^{h-1} P_\nu}
enthaltenen Elemente, die alle von einander verschieden sind,
bilden eine Gruppe, deren Grad, wenn der Grad von $P_\nu$ mit $p_\nu$
bezeichnet wird, gleich $h p_\nu$ ist. Die Gruppe \Go{\Here-e-2-8-5}{(5)} ist aber auch
ein Theiler von $P_{\nu-1}$ und folglich muss $h p_\nu$ ein Theiler von
$p_{\nu-1} = j_\nu p_\nu$ sein, und $h$ ist ein Theiler von $j_\nu$. Da aber $j_\nu$
eine Primzahl ist, so muss $h = j_\nu$ sein, und durch \Go{\Here-e-2-8-5}{(5)} ist die
ganze Gruppe $P_{\nu-1}$ erschöpft:
\Weq{}{6}{P_{\nu-1} = P_\nu + \gamma P_\nu + \gamma^2 P_\nu + \cdots \gamma^{j_\nu - 1} P_\nu.}

Wir betrachten nun das System der transformirten Gruppen
\Weq{e-2-8-7}{7}{\gamma^{-1} Q_\nu \gamma,}
worin $\gamma$ alle Elemente von $P_{\nu-1}$ durchläuft.

Diese Gruppen sind alle mit einander isomorph und sind
also ebenso wie $Q_\nu$ commutativ. Sie sind alle in $P_\nu$ enthalten,
und sind, da $\gamma^{-1} P_\nu \gamma = P_\nu$ ist, nach dem Schlusssatze von \Go{\Here-s-2-3}{\S.\,3}
Normaltheiler von $P_\nu$.

Wenn alle Gruppen \Go{\Here-e-2-8-7}{(7)} mit einander identisch sind, so ist
$Q_\nu$ Normaltheiler von $P_{\nu-1}$, und wir erreichen unseren Zweck
der Bestimmung von $Q_{\nu-1}$ schon dadurch, dass wir $Q_\nu$ selbst,
oder, falls noch ein commutativer Normaltheiler niedrigeren
Grades von $P_{\nu-1}$ vorhanden sein sollte, diesen letzteren, für $Q_{\nu-1}$
nehmen.

\NFolio{2}{29}Im anderen Falle wollen wir die von einander verschiedenen der Gruppen \Go{\Here-e-2-8-7}{(7)} mit
\Weq{e-2-8-8}{8}{Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots}
bezeichnen, und daraus eine Gruppe
\Weq{}{9}{R = (Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots)}
ableiten, die dadurch definirt sein soll, dass es die kleinste Gruppe ist, die jede der Gruppen \Go{\Here-e-2-8-8}{(8)} als Theiler enthält, und die wir als das \emph{kleinste gemeinschaftliche Vielfache} der Gruppen $Q_\nu, Q'_\nu, Q''_\nu \ldots$ bezeichnen können.

Dass es eine und nur eine solche Gruppe $R$ giebt, und dass jede Gruppe, die durch $Q_\nu, Q'_\nu, Q''_\nu \ldots$ theilbar ist, auch durch $R$ theilbar sein muss, ist leicht einzusehen. Denn erstens giebt es endliche Gruppen, z.\,B. die Gruppe $P_\nu$, die alle Gruppen \Go{\Here-e-2-8-8}{(8)} als Theiler enthalten, und zweitens, wenn zwei Gruppen $R, R'$ alle diese Gruppen enthalten, so gilt dasselbe auch von dem Durchschnitt von $R$ und $R'$. Ist daher $R$ von möglichst niedrigem Grade, so muss dieser Durchschnitt mit $R$ identisch sein, und $R$ ist also ein \emph{Theiler von} $R'$. Wenn $R'$ auch von möglichst niedrigem Grade ist, so ist $R'$ von $R$ nicht verschieden.

Von dieser Gruppe $R$ weisen wir nun nach:

a) dass sie ein Normaltheiler von $P_{\nu-1}$ ist,

b) dass sie eine commutative Gruppe ist.

Wenn wir dies Beides nachgewiesen haben, so sind wir am Ziele; denn dann können wir, wenn es nicht noch einen commutativen Normaltheiler \emph{niedrigeren Grades} von $P_{\nu-1}$ giebt, $R$ selbst für $Q_{\nu-1}$ wählen.

Das Erste ist aber ohne Weiteres klar. Denn bedeutet $\gamma$ irgend ein Element aus $P_{\nu-1}$, so ist
\[\gamma^{-1} R \gamma = (\gamma^{-1} Q_\nu \gamma, \; \gamma^{-1} Q'_\nu \gamma, \; \gamma^{-1} Q''_\nu \gamma \; \ldots)\]
das kleinste gemeinschaftliche Vielfache der Gruppen
\[\gamma^{-1} Q_\nu \gamma, \; \gamma^{-1} Q'_\nu \gamma, \; \gamma^{-1} Q''_\nu \gamma \; \ldots\]

Diese Gruppen aber sind nach der Definition \Go{\Here-e-2-8-7}{(7)} in ihrer Gesammtheit von den Gruppen
\[Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots\]
nicht verschieden, und folglich ist
\[\gamma^{-1} R \gamma = R,\]
d.\,h. $R$ ist Normaltheiler von $P_{\nu-1}$.

\NFolio{2}{30}Um aber nachzuweisen, dass $R$ eine commutative Gruppe ist, müssen wir zwei Hülfsbetrachtungen voranschicken.

1) Es ist zu beweisen, dass irgend zwei der Gruppen $Q_\nu, Q'_\nu, Q''_\nu \ldots$ ausser der Einheit keinen gemeinschaftlichen Theiler haben.

Wir brauchen hierzu nur nachzuweisen, dass $Q_\nu, Q'_\nu$ diese Eigenschaft haben. Denn haben
\[Q'_\nu = \gamma'^{-1} Q_\nu \gamma', \quad Q''_\nu = \gamma''^{-1} Q_\nu \gamma''\]
den grössten gemeinschaftlichen Theiler $T$, so haben $Q_\nu$ und $Q'''_\nu = \gamma' Q''_\nu \gamma'^{-1}$ den grössten gemeinschaftlichen Theiler $\gamma' T \gamma'^{-1}$.

Nehmen wir also an, es sei $T$ der grösste gemeinschaftliche Theiler von $Q_\nu$ und $Q'_\nu$, so ist $T$ gewiss eine commutative Gruppe, weil $Q_\nu, Q'_\nu$ solche sind. Es ist aber $T$ auch Normaltheiler von $P_\nu$. Denn $Q_\nu$ und $Q'_\nu$ sind solche Theiler; und wenn also $\tau$ ein Element aus $T$ und $\pi$ ein Element aus $P_\nu$ ist, so ist $\pi^{-1}\tau\pi$ sowohl in $Q_\nu$ als in $Q'_\nu$, also auch in $T$ enthalten. Folglich ist $\pi^{-1} T \pi = T$.

Nun haben wir aber angenommen, dass $Q_\nu$ ein commutativer Normaltheiler von $P_\nu$ über der Einheit von möglichst niedrigem Grade sei; ferner waren $Q_\nu$ und $Q'_\nu$ von einander verschieden. Also kann $T$ nur die Einheitsgruppe selbst sein, w.\,z.\,b.\,w.

2) Um die Gruppe $R$ zu bilden, können wir so verfahren, dass wir die Elemente von $Q_\nu, Q'_\nu, Q''_\nu \ldots$ in beliebiger Reihenfolge und Wiederholung so lange mit einander componiren, als noch neue Elemente entstehen. Denn alle so gebildeten Zusammensetzungen bilden eine Gruppe $C$, die in $R$ enthalten ist, weil $R$ die einzelnen Elemente von $Q_\nu, Q'_\nu, Q''_\nu \ldots$ enthält. Andererseits sind auch die Gruppen $Q_\nu, Q'_\nu, Q''_\nu \ldots$ in $C$ enthalten, und folglich ist $R$ in $C$ enthalten und $C$ ist mit $R$ identisch.

Um also endlich zu beweisen, dass $R$ eine commutative Gruppe ist, bleibt uns nur zu zeigen, dass, wenn $\alpha, \beta$ irgend zwei Elemente aus $Q_\nu, Q'_\nu, Q''_\nu \ldots$ sind, die Vertauschbarkeit
\Weq{e-2-8-10}{10}{\alpha\beta = \beta\alpha}
besteht.

Wenn nun $\alpha, \beta$ beide in dieselbe Gruppe $Q_\nu$ gehören, so ist \Go{\Here-e-2-8-10}{(10)} Folge unserer Annahme, dass $Q_\nu$ commutativ sei; und ebenso ist es, wenn beide in einer der anderen Gruppen $Q'_\nu, Q''_\nu \ldots$ vorkommen.

\NFolio{2}{31}Sind aber $\alpha$ und $\beta$ in zwei verschiedenen Gruppen, etwa in $Q_\nu$ und $Q'_\nu$ enthalten, so schliessen wir so: Weil $\beta$ in $P_\nu$ enthalten und $Q_\nu$ ein Normaltheiler von $P_\nu$ ist, so ist auch
\Weq{e-2-8-11}{11}{\beta^{-1}\alpha\beta = \alpha'}
in $Q_\nu$ enthalten. Daraus folgt:
\Weq{e-2-8-12}{12}{\beta\alpha'\alpha^{-1} = \alpha\beta\alpha^{-1} = \beta',}
und weil $\alpha$ in $P_\nu$ enthalten und $Q'_\nu$ ein Normaltheiler von $P_\nu$ ist, so ist auch $\beta'$ in $Q'_\nu$ enthalten. Aus \Go{\Here-e-2-8-12}{(12)} aber folgt
\[\alpha'\alpha^{-1} = \beta^{-1}\beta' = \delta,\]
und demnach ist das Element $\delta$ sowohl in $Q_\nu$ als in $Q'_\nu$ enthalten. Es kann also nach dem, was unter 1) bewiesen ist, nur das Einheitselement sein, d.\,h. es ist
\[\alpha' = \alpha, \quad \beta' = \beta,\]
und demnach folgt aus \Go{\Here-e-2-8-11}{(11)}, dass $\alpha\beta = \beta\alpha$ sein muss, wie bewiesen werden sollte.

\UnitStart{c-2-2}{2}{Abschnitt 2. Abel’sche Gruppen.}{Band II, Abschnitt 2}
\NextFolio{2}{32}\ChapterHead{Zweiter Abschnitt.}{Abel'sche Gruppen.}
\WSec{2}{9}{Darstellung Abel'scher Gruppen durch eine Basis.}{Darstellung Abel’scher Gruppen durch eine Basis.}
Wir haben schon in \Go{\Here-s-2-1}{\S.\,1} solche Gruppen, in denen bei der Composition das commutative Gesetz gilt, commutative oder Abel'sche Gruppen genannt. Bei diesen Gruppen, die in den Anwendungen von besonderer Wichtigkeit sind, herrschen viel einfachere Gesetze, als in den allgemeinen Gruppen, wie wir jetzt sehen werden. Es gelten für die Zusammensetzung der Elemente in diesen Gruppen dieselben Regeln, wie bei der Multiplication von Zahlen, und wir nennen demnach die Composita von Elementen einer solchen Gruppe, wie bei der Multiplication, Producte und Potenzen.

Auch hier beschränken wir uns auf die Betrachtung endlicher Gruppen.

Aus der Definition der Abel'schen Gruppen folgt, dass das commutative Gesetz auch bei der Composition der Theile einer solchen Gruppe gilt (\Go{\Here-s-2-4}{\S.\,4}). Jeder Theiler einer Abel'schen Gruppe ist selbst eine Abel'sche Gruppe, und ist zugleich Normaltheiler, so dass wir bei diesen Gruppen den Zusatz „Normal“ weglassen können.

Eine Gruppe, die nur aus den Wiederholungen eines Elementes besteht, wie
\[1, \; A, \; A^2 \; \ldots \; A^{a-1},\]
haben wir schon früher (Bd.~I, \Go{\Here-s-1-148}{\S.\,148}) eine cyklische Gruppe genannt, und wir behalten diese Bezeichnung hier bei. Wenn $a$ die kleinste positive Zahl ist, für die $A^a = 1$ ist, also $a$ der Grad der Gruppe, so heisst $a$ auch der Grad des Elementes $A$. Ist $m$ irgend ein Exponent, für den $A^m = 1$ ist, so ist $m$ ein
\NFolio{2}{33}Vielfaches von $a$. Das Element 1 hat den Grad 1. Alle cyklischen Gruppen sind commutativ.

Es gilt nun für jede Abel'sche Gruppe $S$ der Fundamentalsatz, dass sich immer ein System von Elementen $A, B, C \ldots$ von den Graden $a, b, c \ldots$ so auswählen lässt, dass sich in der Form
\[\Theta = A^\alpha B^\beta C^\gamma \ldots\]
jedes Element $\Theta$ von $S$, und jedes nur einmal, darstellen lässt, wenn $\alpha$ ein volles Restsystem nach dem Modul $a$, $\beta$ ein volles Restsystem nach dem Modul $b$, $\gamma$ ein volles Restsystem nach dem Modul $c$ etc. durchläuft.

Ein System von Elementen, das zu einer solchen Darstellung geeignet ist, heisst eine \emph{Basis der Gruppe}, und wir können den zu beweisenden Satz demnach so aussprechen:

I. \emph{Jede Abel'sche Gruppe lässt sich durch eine Basis darstellen.}

Der Beweis des Satzes gründet sich auf folgende Reihe von Schlüssen:

1. \emph{Ist $n$ der Grad der Gruppe $S$, sind $A_1, A_2 \ldots A_n$ ihre Elemente und $a_1, a_2 \ldots a_n$ deren Grade; durchlaufen ferner $\alpha_1, \alpha_2 \ldots \alpha_n$ volle Restsysteme nach den Moduln $a_1, a_2 \ldots a_n$, so wird in der Form}
\Weq{e-2-9-1}{1}{\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_n^{\alpha_n}}
\emph{jedes Element von $S$ und jedes gleich oft dargestellt.}

Dass man jedes Element in der Form \Go{\Here-e-2-9-1}{(1)} überhaupt erhält, sieht man unmittelbar; denn man erhält z.\,B. $A_1$, wenn man $\alpha_1 = 1,\Br  \alpha_2 = 0 \ldots\Br  \alpha_n = 0$ setzt.

Es ist noch zu beweisen, dass man jedes Element gleich oft erhält.

Wenn aber
\Weq{e-2-9-2}{2}{1 = A_1^{h_1} A_2^{h_2} \ldots A_n^{h_n}}
eine Darstellung des Elementes 1 ist, so ändert sich $\Theta$ nicht, wenn man $\alpha_1, \alpha_2 \ldots \alpha_n$ in \Go{\Here-e-2-9-1}{(1)} durch $\alpha_1 + h_1,\Br  \alpha_2 + h_2 \ldots\Br  \alpha_n + h_n$ ersetzt. Es wird also jedes Element $\Theta$ durch \Go{\Here-e-2-9-1}{(1)} mindestens so oft dargestellt, als das Element 1 durch \Go{\Here-e-2-9-2}{(2)}.

Geben andererseits die beiden Exponentenreihen $\alpha_1, \alpha_2 \ldots \alpha_n$ und $\alpha_1',\Br  \alpha_2' \ldots\Br  \alpha_n'$ zwei Darstellungen des Elementes $\Theta$, so hat man
\Weq{}{3}{\Folio{2}{34}1 = A_1^{\alpha_1' - \alpha_1} A_2^{\alpha_2' - \alpha_2} \ldots A_n^{\alpha_n' - \alpha_n},}
also eine Darstellung des Elementes 1. Also können wir nach \Go{\Here-e-2-9-2}{(2)} setzen:
\[\alpha_1' = \alpha_1 + h_1,\ \alpha_2' = \alpha_2 + h_2 \ldots \alpha_n' = \alpha_n + h_n.\]

Es kann folglich auch nicht mehr verschiedene Darstellungen des Elementes $\Theta$ geben, als die Anzahl der Darstellungen des Elementes 1 beträgt. Wir bezeichnen die Anzahl dieser Darstellungen mit $h$. Im Ganzen ist aber die Anzahl der verschiedenen möglichen Bestimmungen der $\alpha$ in \Go{\Here-e-2-9-1}{(1)} gleich dem Producte $a_1 a_2 \ldots a_n$, und da $n$ die Anzahl der Elemente von $S$ ist, so folgt
\Weq{e-2-9-4}{4}{n h = a_1 a_2 \ldots a_n.}

Aus der Formel \Go{\Here-e-2-9-4}{(4)} ergiebt sich der Satz:

2. \emph{Wenn $r$ eine im Grade $n$ der Gruppe aufgehende Primzahl ist, so giebt es in $S$ ein Element vom Grade $r$.}

Denn aus \Go{\Here-e-2-9-4}{(4)} sieht man zunächst, dass einer der Grade $a_1, a_2, \ldots a_n$ durch $r$ theilbar ist. Ist also etwa $a_1 = rk$, so ist $A_1^k$ ein Element vom Grade $r$.

3. \emph{Sind $A, B \ldots$ irgend welche Elemente in $S$ von den Graden $a, b \ldots$, so ist auch $AB \ldots$ ein Element in $S$, und der Grad dieses Productes ist ein Theiler des kleinsten gemeinschaftlichen Vielfachen $m$ von $a, b \ldots$}

Denn es ist
\[(AB \ldots)^m = A^m B^m \ldots = 1,\]
und folglich $m$ ein Vielfaches des Grades von $AB \ldots$

4. \emph{Ist der Grad $n$ der Gruppe $S$ in zwei Factoren $n = ab$ zerlegt, so dass $a$ und $b$ relativ prim sind, so giebt es in $S$ genau $a$ Elemente $A$, deren Grad ein Theiler von $a$ ist, und $b$ Elemente $B$, deren Grad ein Theiler von $b$ ist, und in der Form}
\Weq{}{5}{\Theta = AB}
\emph{sind sämmtliche Elemente von $S$ und jedes nur einmal enthalten.}

Um die Richtigkeit dieses Satzes einzusehen, stellen wir folgende Ueberlegung an. Der Inbegriff $\mathfrak{A}$ der Elemente $A$, deren
\NFolio{2}{35}Grad ein Theiler von $a$ ist, ist eine in $S$ enthaltene Gruppe; denn sind $A, A'$ zwei solche Elemente, so ist nach 3. der Grad von $AA'$ ein Theiler von $a$, und $AA'$ ist also auch in $\mathfrak{A}$ enthalten.

Ebenso ist der Inbegriff $\mathfrak{B}$ der Elemente $B$, deren Grad ein Theiler von $b$ ist, eine Gruppe. Das Element 1 kommt sowohl in $\mathfrak{A}$ als in $\mathfrak{B}$ vor, sonst enthalten beide kein gemeinschaftliches Element.

Der Grad $a'$ von $\mathfrak{A}$ ist relativ prim zu $b$. Denn ist $r$ eine in $a'$ aufgehende Primzahl, so giebt es nach 2. in $\mathfrak{A}$ ein Element vom Grade $r$. Da aber der Grad jedes Elementes von $\mathfrak{A}$ ein Theiler von $a$ ist, so ist auch $r$ ein Theiler von $a$ und nicht von $b$.

Ebenso beweist man, dass der Grad $b'$ von $\mathfrak{B}$ relativ prim zu $a$ ist.

Nun bestimme man (nach Bd.~I, \Go{\Here-s-1-118}{\S.\,118}) zwei ganze Zahlen $x$ und $y$, so dass
\Weq{}{6}{a x + b y = 1}
ist, und nehme irgend ein Element $\Theta$ von $S$. Dann ist
\Weq{e-2-9-7}{7}{\Theta = \Theta^{ax} \Theta^{by},}
und nun ist, da $(\Theta^{by})^a = 1$ ist, $\Theta^{by}$ in $\mathfrak{A}$ und aus dem gleichen Grunde $\Theta^{ax}$ in $\mathfrak{B}$ enthalten. Also folgt aus \Go{\Here-e-2-9-7}{(7)}:
\Weq{e-2-9-8}{8}{\Theta = AB.}

Demnach ist jedes Element $\Theta$ in der Form $AB$ enthalten. Eine solche Darstellung ist aber auch nur auf eine Art möglich. Denn sind $A', B'$ zwei Elemente aus $\mathfrak{A}$ und $\mathfrak{B}$, und ist
\[AB = A'B',\]
so folgt, wenn man in die Potenz $by = 1 - ax$ erhebt, $A = A'$ und folglich auch $B = B'$. Die Anzahl der verschiedenen Producte der Form $AB$ ist aber $= a'b'$, und daher hat man
\[n = ab = a'b',\]
und da $a$ relativ prim zu $b'$ und $b$ relativ prim zu $a'$ ist:
\[a' = a,\quad b' = b.\]
Damit ist der Satz 4. in allen seinen Theilen bewiesen.

Wenn nun die beiden Gruppen $\mathfrak{A}, \mathfrak{B}$ durch Basen dargestellt sind, so folgt aus der Formel \Go{\Here-e-2-9-8}{(8)}, dass auch $S$ durch eine Basis dargestellt ist, und die Basis von $S$ enthält die Elemente der Basen von $\mathfrak{A}$ und $\mathfrak{B}$ und keine anderen.

\NFolio{2}{36}Wenn $a$ und $b$ weiter in Factoren zerlegbar sind, die zu einander relativ prim sind, so können wir mit den Gruppen $\mathfrak{A}$ und $\mathfrak{B}$ wieder ebenso verfahren, und wir kommen also zu dem Resultate, dass unser Theorem I. allgemein bewiesen ist, wenn wir es noch für Gruppen nachweisen können, deren Grad eine Potenz einer Primzahl ist.

Es sei also jetzt der Grad $n$ der Gruppe $S$ eine Potenz einer Primzahl $p$
\Weq{}{9}{n = p^k.}

Die Grade aller Elemente von $S$, die ja Divisoren von $n$ sind, müssen dann gleichfalls Potenzen von $p$ sein. Es ist nachzuweisen, dass eine solche Gruppe durch eine Basis darstellbar ist.

Man wähle in $S$ ein Element $A$ von möglichst hohem Grade $a$. Dann ist $a$ eine Potenz von $p$ und die Grade aller anderen Elemente sind Theiler von $a$, so dass für jedes Element $\Theta$ von $S$
\Weq{e-2-9-10}{10}{\Theta^a = 1}
ist. Die Elemente
\Weq{e-2-9-11}{11}{1, A, A^2 \ldots A^{a-1}}
sind alle von einander verschieden, und ihre Gesammtheit ist ein Theiler von $S$. Ist damit die Gruppe $S$ erschöpft, ist also jedes Element von der Form $A^\alpha$, so ist $S$ durch eine eingliedrige Basis dargestellt. Wenn aber $S$ mit \Go{\Here-e-2-9-11}{(11)} noch nicht erschöpft ist, so wird es doch für jedes Element $\Theta$ von $S$ einen gewissen Exponenten $h$ geben, so dass $\Theta^h$ in der Reihe \Go{\Here-e-2-9-11}{(11)} enthalten ist. Gewiss wird das eintreten, wenn $h$ der Grad von $\Theta$, also $\Theta^h = 1$ ist. Unter diesen Zahlen $h$ wird eine die kleinste positive sein, die wir mit $b$ bezeichnen wollen. Es giebt also für jedes Element $\Theta$ eine gewisse kleinste positive Zahl $b$, so dass
\Weq{e-2-9-12}{12}{\Theta^b = A^\lambda}
in der Reihe \Go{\Here-e-2-9-11}{(11)} enthalten ist.

Diese Zahl $b$ ist ein Theiler von $a$, also auch eine Potenz von $p$ und zugleich ein Theiler von $\lambda$. Denn setzen wir $a = qb + b'$, wo $0 \leqq b' < b$ ist, so folgt aus \Go{\Here-e-2-9-10}{(10)} und \Go{\Here-e-2-9-12}{(12)}
\[\Theta^a = A^{\lambda q} \Theta^{b'} = 1,\]
oder $\Theta^{b'} = A^{-\lambda q}$, und wenn also $b'$ nicht Null ist, so giebt es gegen die Voraussetzung eine noch kleinere Zahl als $b$, nämlich $b'$, die der Forderung \Go{\Here-e-2-9-12}{(12)} genügt.

\NFolio{2}{37}Aus \Go{\Here-e-2-9-12}{(12)} folgt ferner
\[1 = \Theta^a = A^{\frac{\lambda a}{b}};\]
also muss $\lambda a : b$ ein Vielfaches von $a$ und folglich $\lambda$ ein Vielfaches von $b$ sein. Wenn wir daher
\Weq{e-2-9-13}{13}{B = \Theta A^{-\frac{\lambda}{b}}}
setzen, so ist $B^b = 1$, und zugleich ist $B^b$ die niedrigste Potenz von $B$, die einer Potenz von $A$ gleich wird, weil, wenn $B^{b'}$ eine Potenz von $A$ ist, dasselbe nach \Go{\Here-e-2-9-13}{(13)} auch von $\Theta^{b'}$ gilt. Wir nehmen das Element $\Theta$ so gewählt an, dass $b$ so gross als möglich wird. Dann ist auch für jedes andere Element $\Theta_1$ aus $S$ immer $\Theta_1^b$ eine Potenz von $A$, deren Exponent durch $b$ theilbar ist.

Ist nun
\[\begin{gathered}
\alpha = 0, 1, 2 \ldots a-1 \\
\beta = 0, 1, 2 \ldots b-1,
\end{gathered}\]
so sind die Elemente
\Weq{e-2-9-14}{14}{A^\alpha B^\beta}
in der Anzahl $ab$ alle von einander verschieden. Sie bilden einen in $S$ enthaltenen Theiler $S'$, der durch die Basis $A, B$ dargestellt ist. Ist $S'$ mit $S$ identisch, so sind wir am Ziele.

Ist aber $S$ durch \Go{\Here-e-2-9-14}{(14)} noch nicht erschöpft, so fahren wir in derselben Weise fort.

Wir wollen durch Anwendung der vollständigen Induction gleich allgemein schliessen.

Es sei ein Theiler $S_{\nu-1}$ von $S$ ermittelt, der durch eine Basis in der Form dargestellt ist
\Weq{}{15}{S_{\nu-1} = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_{\nu-1}^{\alpha_{\nu-1}},}
von dem wir folgende Voraussetzungen machen:

1) Die Grade von $A_1, A_2 \ldots A_{\nu-1}$ seien $a_1, a_2 \ldots a_{\nu-1}$, und es sei
\[a_1 \geqq a_2 \geqq \ldots \geqq a_{\nu-1}.\]

2) Für jedes in $S$ enthaltene Element $\Theta$ sei
\Weq{e-2-9-16}{16}{\Theta^{a_{\nu-1}} = A_1^{\lambda_1} A_2^{\lambda_2} \ldots A_{\nu-2}^{\lambda_{\nu-2}},}
d.\,h. in $S_{\nu-2}$ enthalten, und die Exponenten $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-2}$ seien durch $a_{\nu-1}$ theilbar.

Die oben abgeleitete Gruppe $S'$ genügt diesen Forderungen, wenn $\nu = 3$ und $a_{\nu-1} = b$ gesetzt wird, und es ist nun zu zeigen,
\NFolio{2}{38}wie man, wenn $S_{\nu-1}$ noch nicht die ganze Gruppe $S$ erschöpft, daraus eine eben solche umfassendere Gruppe $S_\nu$ ableiten kann.

Für jedes Element $\Theta$ von $S$ wird es einen gewissen niedrigsten positiven Exponenten $a_\nu$ geben, für den $\Theta^{a_\nu}$ in $S_{\nu-1}$ enthalten ist, und dies $a_\nu$ ist wegen \Go{\Here-e-2-9-16}{(16)} gleich oder kleiner als $a_{\nu-1}$, und ist ausserdem eine Potenz von $p$, da es ein Theiler des Grades von $\Theta$ sein muss. Wir wählen $\Theta$ so, dass der Exponent $a_\nu$ so gross als möglich wird. Ist $\Theta_1$ ein beliebiges anderes Element in $S$, und $\Theta_1^h$ die niedrigste Potenz von $\Theta_1$, die in $S_{\nu-1}$ enthalten ist, so ist auch $h$ eine Potenz von $p$ und gleich oder kleiner als $a_\nu$. Es ist daher $\Theta_1^{a_\nu}$ in $S_{\nu-1}$ enthalten.

Setzen wir aber
\Weq{e-2-9-17}{17}{\Theta_1^{a_\nu} = A_1^{\lambda_1} A_2^{\lambda_2} \ldots A_{\nu-1}^{\lambda_{\nu-1}},}
so sind die sämmtlichen Exponenten $\lambda$ durch $a_\nu$ theilbar. Denn es ist
\[\Theta_1^{a_{\nu-1}} = A_1^{\frac{\lambda_1 a_{\nu-1}}{a_\nu}} A_2^{\frac{\lambda_2 a_{\nu-1}}{a_\nu}} \ldots A_{\nu-1}^{\frac{\lambda_{\nu-1} a_{\nu-1}}{a_\nu}},\]
und nach der Voraussetzung 2) müssen die Exponenten von $A_1, A_2 \ldots A_{\nu-1}$ auf der rechten Seite dieser Formel durch $a_{\nu-1}$ theilbare ganze Zahlen sein. Folglich sind $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-1}$ durch $a_\nu$ theilbar. Wir können also, indem wir zu dem oben betrachteten speciellen $\Theta$ zurückkehren und unter $h_1, h_2 \ldots h_{\nu-1}$ ganze Zahlen verstehen,
\[\Theta^{a_\nu} = A_1^{h_1 a_\nu} A_2^{h_2 a_\nu} \ldots A_{\nu-1}^{h_{\nu-1} a_\nu}\]
setzen, und wenn wir dann
\[A_\nu = \Theta A_1^{-h_1} A_2^{-h_2} \ldots A_{\nu-1}^{-h_{\nu-1}}\]
annehmen, so ist
\Weq{}{18}{A_\nu^{a_\nu} = 1}
die niedrigste Potenz von $A_\nu$, die in $S_{\nu-1}$ enthalten ist (weil sonst auch noch eine niedrigere Potenz von $\Theta$ in $S_{\nu-1}$ enthalten wäre).

Dann ist
\Weq{e-2-9-19}{19}{A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}, \quad \alpha_i = 0, 1, 2 \ldots a_i - 1}
nur $= 1$, wenn $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ durch $a_1, a_2 \ldots a_\nu$ theilbar und folglich $= 0$ sind, und demnach sind die in \Go{\Here-e-2-9-19}{(19)} dargestellten Elemente alle von einander verschieden. Diese Elemente bilden aber eine Gruppe $S_\nu$ mit der Basis $A_1, A_2 \ldots A_\nu$, die der Forderung 1) genügt.

\NFolio{2}{39}Zugleich ist, wie die Formel \Go{\Here-e-2-9-17}{(17)} zeigt, wenn $\Theta_1$ ein beliebiges Element in $S$ ist, $\Theta_1^{a_\nu}$ in $S_{\nu-1}$ enthalten, und die Exponenten $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-1}$ sind durch $a_\nu$ theilbar. Es ist daher auch die Forderung 2) befriedigt.

Damit ist also unser Satz I. bewiesen. Zugleich sehen wir aus dieser Ableitung, \emph{dass man für eine beliebige Abel'sche Gruppe $S$ die Elemente der \Example{11}Basis immer so annehmen kann, dass ihre Grade Primzahlpotenzen sind}.

Aus der Darstellbarkeit durch eine Basis folgt auch, dass jede Abel'sche Gruppe metacyklisch ist; denn sind die Elemente einer solchen Gruppe $S$ in der Form dargestellt:
\[A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu},\]
und ist $p$ eine im Grade $a_1$ von $A_1$ aufgehende Primzahl, so bilden die Elemente
\[A' = A_1^{\alpha_1 p} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu},\]
wenn $\alpha_1$ ein volles Restsystem nach dem Modul $a_1 : p$ durchläuft, einen Theiler $S'$ von $S$ vom Index $p$, der durch die Basis $A_1^p, A_2 \ldots A_\nu$ darstellbar ist. Von $S'$ kann man wieder auf die gleiche Weise einen Theiler von Primzahlindex finden u.\,s.\,f. Also ist $S$ metacyklisch (\Go{\Here-s-2-8}{\S.\,8}).

\WSec{2}{10}{Die Invarianten der Abel'schen Gruppen.}{Die Invarianten der Abel’schen Gruppen.}
Der Beweis, den wir im vorigen Paragraphen für die Möglichkeit der Darstellung einer Abel'schen Gruppe durch eine Basis mitgetheilt haben, enthält zugleich einen Weg, eine solche Basis zu finden, und zwar eine, bei der die Grade der Basiselemente Primzahlpotenzen sind. Gleichwohl kann es vorkommen, dass eine und dieselbe Gruppe auf verschiedene Arten durch Basen dargestellt werden kann.

Betrachten wir z.\,B. zwei Elemente $A, B$, deren Grade $a, b$ relativ prim sind, so wird durch diese als Elemente einer zweigliedrigen Basis eine Gruppe
\Weq{e-2-10-1}{1}{A^\alpha B^\beta \qquad \begin{aligned}
\alpha &= 0, 1, 2 \ldots a-1 \\
\beta &= 0, 1, 2 \ldots b-1
\end{aligned}}
dargestellt. Dieselbe Gruppe kann aber auch durch die eingliedrige Basis $AB$ dargestellt werden in der Form
\Weq{e-2-10-2}{2}{(AB)^s \qquad s = 0, 1, 2 \ldots ab-1.}

\NFolio{2}{40}Denn sind $\alpha$ und $\beta$ beliebig gegeben, so kann man $s$ nach dem Modul $ab$ so bestimmen, dass
\[s \equiv \alpha \pmod{a}, \quad s \equiv \beta \pmod{b},\]
wodurch \Go{\Here-e-2-10-2}{(2)} mit \Go{\Here-e-2-10-1}{(1)} identisch wird. Trotzdem ist in gewissem Sinne die Constitution der Basis durch die Natur der Gruppen völlig bestimmt, nach dem folgenden Satze:

II. {\itshape Sind
\[A_1, A_2 \ldots A_\nu\]
mit den Graden
\[a_1, a_2 \ldots a_\nu\]
und
\[B_1, B_2 \ldots B_\mu\]
mit den Graden
\[b_1, b_2 \ldots b_\mu\]
zwei Basen einer Abel'schen Gruppe $S$ vom Grade $n$, ist $p$ eine in $n$ aufgehende Primzahl und
\Weq{e-2-10-1-2}{1}{a_1 = p_1 a_1', \quad a_2 = p_2 a_2', \quad \ldots \quad a_\nu = p_\nu a_\nu',}
\Weq{e-2-10-2-2}{2}{\Tight b_1 = p_1' b_1', \quad b_2 = p_2' b_2', \quad \ldots \quad b_\mu = p_\mu' b_\mu',}
worin $p_1,\Br  p_2 \ldots\Br  p_\nu,\Br  p_1',\Br  p_2' \ldots\Br  p_\mu'$ die höchsten Potenzen von $p$ sind, die in $a_1,\Br  a_2 \ldots\Br  a_\nu,\Br  b_1,\Br  b_2 \ldots\Br  b_\mu$ aufgehen, so kommen alle Primzahlpotenzen $p_1, p_2 \ldots p_\nu$, die grösser als $1$ sind, auch unter den $p_1', p_2' \ldots p_\mu'$ vor, und umgekehrt.}

Um diesen Satz zu beweisen, nehmen wir die Elemente der beiden Basen $A$ und $B$ so geordnet an, dass
\Weq{}{3}{\begin{aligned}
p_1 &\geqq p_2 \geqq \ldots \geqq p_\nu \\
p_1' &\geqq p_2' \geqq \ldots \geqq p_\mu'.
\end{aligned}}

Die in \Go{\Here-e-2-10-1-2}{(1)} und \Go{\Here-e-2-10-2-2}{(2)} vorkommenden ganzen Zahlen $a_1',\Br  a_2' \ldots\Br  a_\nu',\Br  b_1',\Br  b_2' \ldots\Br  b_\mu'$ sind nach ihrer Definition durch $p$ nicht theilbar, und wenn wir also mit $m$ das kleinste gemeinschaftliche Vielfache von $a_1', a_2' \ldots a_\nu'$ bezeichnen, so ist auch $m$ nicht durch $p$ theilbar. Ist aber
\Weq{e-2-10-4}{4}{\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}}
ein beliebiges Element von $S$, so folgt, dass
\[\Theta^{p_1 m} = 1\]
sein muss.

\NFolio{2}{41}Setzt man hierin $B_1, B_2 \ldots B_\mu$ für $\Theta$, so folgt, dass $p_1 m$
durch jede der Zahlen $b_1, b_2 \ldots b_\mu$ theilbar ist. Es ist also $p_1$
theilbar durch $p_1'$ und $m$ durch das kleinste gemeinschaftliche
Vielfache von $b_1', b_2' \ldots b_\mu'$. In diesem Schlusse können wir nun
durchweg $A$ mit $B$ vertauschen. Es muss also auch $p_1'$ durch $p_1$
theilbar sein, und daher
\Weq{}{5}{p_1 = p_1',}
und ausserdem ergiebt sich, dass $m$ auch das kleinste gemeinschaftliche
Vielfache von $b_1', b_2' \ldots b_\mu'$ ist.

Um daraus unseren Satz allgemein zu beweisen, nehmen wir an,
es sei für irgend ein $s$ bewiesen, dass
\Weq{e-2-10-6}{6}{p_1 = p_1', p_2 = p_2', \ldots p_{s-1} = p_{s-1}'}
sein müsse. Nach \Go{\Here-e-2-10-4}{(4)} ist für jedes Element $\Theta$:
\Weq{e-2-10-7}{7}{\Theta^{p_s m} = A_1^{\alpha_1 p_s m} A_2^{\alpha_2 p_s m} \ldots A_{s-1}^{\alpha_{s-1} p_s m},}
worin $m$ wie oben das kleinste gemeinschaftliche Vielfache von
$a_1', a_2' \ldots a_\nu'$ und zugleich von $b_1', b_2' \ldots b_\mu'$, also durch $p$ nicht
theilbar ist.

Wir bestimmen nun die Anzahl der in der Form \Go{\Here-e-2-10-7}{(7)} enthaltenen
von einander verschiedenen Elemente.

Lassen wir $\alpha_1$ die Reihe der Zahlen $0, 1, 2 \ldots \dfrac{p_1}{p_s} - 1$
durchlaufen, so sind die Elemente
\Weq{e-2-10-8}{8}{1,\ A_1^{p_s m},\ A_1^{2 p_s m} \ldots A_1^{\left(\frac{p_1}{p_s}-1\right) p_s m}}
alle von einander verschieden, während $A_1^{\frac{p_1}{p_s} p_s m}$ wieder $= 1$
wird, so dass sich alle anderen Potenzen $A_1^{\alpha_1 p_s m}$ in der Reihe \Go{\Here-e-2-10-8}{(8)}
wiederfinden. Ebenso schliessen wir in Bezug auf die übrigen
Factoren von \Go{\Here-e-2-10-7}{(7)}, woraus man die genaue Anzahl der von einander
verschiedenen in $\Theta^{p_s m}$ enthaltenen Elemente
\Weq{}{9}{z = \frac{p_1}{p_s} \frac{p_2}{p_s} \ldots \frac{p_{s-1}}{p_s}}
findet.

Von den beiden Zahlen $p_s$, $p_s'$ wird, wenn sie nicht gleich
sind, eine die grössere sein. Wir wollen also annehmen, es sei
\Weq{e-2-10-10}{10}{p_s' \geqq p_s.}

Nun drücken wir $\Theta$ durch die Basis $B$ aus, und setzen
\Weq{}{11}{\Theta^{p_s m} = B_1^{\beta_1 p_s m} B_2^{\beta_2 p_s m} \ldots B_\mu^{\beta_\mu p_s m},}
\NFolio{2}{42}und wir zählen nun wieder ab, wie viel verschiedene Elemente
in dieser Form enthalten sind. Die beiden Werthe für $z$ müssen
dann übereinstimmen.

Zählen wir, wie oben in \Go{\Here-e-2-10-7}{(7)}, die Anzahl der verschiedenen
in der Form
\Weq{}{12}{B_1^{\beta_1 p_s m} B_2^{\beta_2 p_s m} \ldots B_{s-1}^{\beta_{s-1} p_s m}}
enthaltenen Elemente, so ergiebt sich auch hierfür nach der Annahme
 \Go{\Here-e-2-10-6}{(6)} der Werth $z$. Es kann daher in der Form
\Weq{}{13}{B_s^{\beta_s p_s m} \ldots B_\mu^{\beta_\mu p_s m}}
nur das einzige Element $1$ enthalten sein, woraus zu schliessen
ist, dass $p_s$ durch $p_s'$ theilbar sein muss. Das ist aber mit \Go{\Here-e-2-10-10}{(10)}
nur unter der Voraussetzung vereinbar, dass
\Weq{}{14}{p_s = p_s' \text{ ist.}}

Hiermit ist unser Theorem II. bewiesen.

Die in den Gradzahlen einer Basis von $S$ enthaltenen Primzahlpotenzen
sind also von der besonderen Wahl der Basis ganz
unabhängig und wir nennen sie daher die \Example{75}\emph{Invarianten der
Gruppe}. Das Product aller Invarianten ist gleich dem Grade $n$
der Gruppe.

Nach \Go{\Here-s-2-9}{\S.\,9} können wir für $S$ eine Basis bestimmen, bei der
die Grade der Elemente lauter Primzahlpotenzen sind. Nach
dem Theorem II. sind diese Grade die Invarianten der Gruppe
und sind also durch die Gruppe vollständig bestimmt.

Dass die Invarianten auch die Natur der Gruppe vollständig
bestimmen, ergiebt sich aus dem Satze:

III. \emph{Zwei Gruppen mit denselben Invarianten sind
isomorph, und isomorphe Gruppen haben dieselben
Invarianten.}

Wenn nämlich zwei Gruppen $S$ und $S'$ der Anzahl und dem
Grade nach übereinstimmende Basiselemente haben, wenn etwa
\[\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}\]
die Elemente von $S$ sind, und
\[\Theta' = B_1^{\alpha_1} B_2^{\alpha_2} \ldots B_\nu^{\alpha_\nu}\]
die Elemente von $S'$, wo die $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ in beiden Fällen Restsysteme
nach den Moduln $a_1, a_2 \ldots a_\nu$ durchlaufen, so brauchen
wir nur $\Theta$ und $\Theta'$ dann einander entsprechen zu lassen, wenn
\NFolio{2}{43}die Exponenten $\alpha$ in beiden dieselben sind; dann sind beide
Gruppen isomorph auf einander bezogen.

Haben also zwei Gruppen dieselben Invarianten, so können
wir diese Invarianten in beiden Gruppen zu Graden der Basiselemente
machen, und erhalten dann diesen Fall.

Wenn umgekehrt zwei Gruppen isomorph sind, so bilden
die den Basiselementen der einen Gruppe entsprechenden Elemente
der anderen eine Basis der letzteren, und also müssen
auch die Invarianten in beiden dieselben sein\footnote{Ueber die Theorie der Abel'schen Gruppen ist zu vergleichen:

Gauss, Démonstration de quelques théorèmes concernant les
périodes des classes des formes binaires du second degré. Werke,
Bd.~II, S.~266.

Schering, Die Fundamentalclassen der zusammensetzbaren
arithmetischen Formen, Göttinger Abhandlungen, Bd.~14.

Frobenius und Stickelberger, Ueber Gruppen vertauschbarer
Elemente. Crelle's Journal, Bd.~86, S.~217.

Weber, „Theorie der Abel'schen Zahlkörper“, Acta mathematica,
Bd.~8 u. 9.

Der Begriff der Invarianten ist zuerst eingeführt in der Abhandlung
von Frobenius und Stickelberger, aber etwas anders definirt als
hier. Dieser älteren Definition, die sich bei der Anwendung auf die Kreistheilungszahlen
minder zweckmässig erweist, ist der Verfasser in der
citirten Abhandlung in den Acta mathematica gefolgt.}.

\WSec{2}{11}{Gruppencharaktere.}{Gruppencharaktere.}
Es ist ein Hauptproblem in der Theorie der Abel'schen
Gruppen, alle Theiler einer Abel'schen Gruppe zu finden. Die
Lösung dieser Aufgabe wird wesentlich erleichtert durch die
Einführung des Begriffes der Gruppencharaktere, der auch sonst
in mancher Beziehung von Wichtigkeit ist.

Es sei $S$ eine Abel'sche Gruppe $n^{\text{ten}}$ Grades, deren Elemente
durch $A$ bezeichnet werden sollen, und es seien
\Weq{}{1}{A_1, A_2 \ldots A_\nu}
die Elemente einer Basis von $S$ von den Graden $a_1, a_2 \ldots a_\nu$.
Jedes Element $A$ ist also, und zwar nur auf eine Weise, in
der Form
\Weq{e-2-11-2}{2}{A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}}
\NFolio{2}{44}darstellbar, so dass
\Weq{}{3}{0 \leqq \alpha_1 < a_1,\ 0 \leqq \alpha_2 < a_2, \ldots 0 \leqq \alpha_\nu < a_\nu.}

Die Exponenten $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ oder irgend welche ihnen nach
den Moduln $a_1, a_2 \ldots a_\nu$ congruente Zahlen heissen die \emph{Indices}
des Elementes $A$, und es gilt der Satz:

1. \emph{Man erhält die Indices eines Compositums $A A'$,
wenn man die entsprechenden Indices der beiden
Factoren addirt.}

Wenn wir jedem Elemente $A$ irgendwie einen \emph{Zahlenwerth}
zuordnen, so können wir diese Zuordnung eine Function
von $A$ nennen. Eine solche Function $\chi(A)$ soll nun ein
\Example{60}\emph{Gruppencharakter} genannt werden, wenn sie für je zwei Elemente
$A$, $A'$ von $S$ der Bedingung genügt:
\Weq{e-2-11-4}{4}{\chi(AA') = \chi(A)\chi(A'),}
und folglich auch der allgemeineren
\[\chi(AA'A''\ldots) = \chi(A)\chi(A')\chi(A'')\ldots\]

Zwei solche Functionen $\chi$ und $\chi_1$ werden als verschieden
angesehen, wenn es wenigstens ein Element $A$ giebt, wofür $\chi(A)$
von $\chi_1(A)$ verschieden ist. Diese Charaktere wollen wir nun
näher bestimmen.

Setzen wir $A' = 1$, so ergiebt sich aus \Go{\Here-e-2-11-4}{(4)}:
\Weq{}{5}{\chi(A) = \chi(A)\chi(1),}
und wenn wir ein für allemal den Fall ausschliessen, dass alle
$\chi(A) = 0$ sind:
\Weq{e-2-11-6}{6}{\chi(1) = 1,}
also der erste Satz:

2. \emph{Jeder Charakter hat für das Einheitselement den
Werth 1.}

Setzen wir ferner $A' = A$, so folgt aus \Go{\Here-e-2-11-4}{(4)}:
\[\chi(A^2) = [\chi(A)]^2,\]
und daraus durch vollständige Induction für jeden Exponenten $h$:
\Weq{e-2-11-7}{7}{\chi(A^h) = \chi(A)^h.}

Bezeichnen wir also mit $a$ den Grad des Elementes $A$, so
folgt, wenn man in \Go{\Here-e-2-11-7}{(7)} $h = a$ setzt und \Go{\Here-e-2-11-6}{(6)} benutzt:
\Weq{}{8}{\chi(A)^a = 1,}
also:

\NFolio{2}{45}3. \emph{Die Werthe eines Charakters $\chi(A)$ sind Einheitswurzeln, deren Grad ein Theiler des Grades von $A$ ist.}

Danach können wir leicht alle Charaktere bestimmen. Setzen wir nämlich
\Weq{}{9}{\chi(A_1) = \omega_1,\ \chi(A_2) = \omega_2 \ldots \chi(A_\nu) = \omega_\nu,}
so ist
\Weq{e-2-11-10}{10}{\omega_1^{a_1} = 1,\ \omega_2^{a_2} = 1, \ldots \omega_\nu^{a_\nu} = 1,}
und es ist nach \Go{\Here-e-2-11-2}{(2)} und \Go{\Here-e-2-11-4}{(4)}
\Weq{e-2-11-11}{11}{\chi(A) = \omega_1^{\alpha_1}\omega_2^{\alpha_2}\ldots\omega_\nu^{\alpha_\nu}.}

Umgekehrt ist, wenn $\omega_1,\Br  \omega_2 \ldots\Br  \omega_\nu$ irgend eine Lösung der Gleichungen \Go{\Here-e-2-11-10}{(10)} bedeutet, durch \Go{\Here-e-2-11-11}{(11)} eine Function von $A$ bestimmt, die nach 1. der Bedingung \Go{\Here-e-2-11-4}{(4)} genügt und also ein Charakter der Gruppe ist.

Jede der Gleichungen \Go{\Here-e-2-11-10}{(10)} hat $a_1, a_2 \ldots a_\nu$ Wurzeln, und wenn wir jede mit jeder combiniren, so ergeben sich
\[a_1 a_2 \ldots a_\nu = n\]
Combinationen. Alle diese Combinationen führen zu verschiedenen Charakteren $\chi(A)$. Denn bezeichnen wir mit $\omega_1',\Br  \omega_2' \ldots\Br  \omega_\nu'$ eine zweite Combination von Wurzeln der Gleichung \Go{\Here-e-2-11-10}{(10)}, und ist für alle Elemente $A$
\[\omega_1^{\alpha_1}\omega_2^{\alpha_2}\ldots\omega_\nu^{\alpha_\nu} = \omega_1'^{\alpha_1}\omega_2'^{\alpha_2}\ldots\omega_\nu'^{\alpha_\nu},\]
so folgt, wenn man $\alpha_1 = 1,\Br  \alpha_2 = 0 \ldots\Br  \alpha_\nu = 0$ setzt, $\omega_1 = \omega_1'$ und ebenso $\omega_2 = \omega_2' \ldots\Br  \omega_\nu = \omega_\nu'$. Daraus folgt der Satz:

4. \emph{Es giebt $n$ und nicht mehr verschiedene Charaktere einer Abel'schen Gruppe $n^{\text{ten}}$ Grades, die alle durch die Formel \Go{\Here-e-2-11-11}{(11)} dargestellt sind.}

Wenn wir unter $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ ein System \emph{primitiver Wurzeln} der Gleichungen \Go{\Here-e-2-11-10}{(10)} verstehen, so können wir
\Weq{}{12}{\omega_1 = \varepsilon_1^{\beta_1},\ \omega_2 = \varepsilon_2^{\beta_2}, \ldots \omega_\nu = \varepsilon_\nu^{\beta_\nu}}
setzen, und können die $\beta_1, \beta_2 \ldots \beta_\nu$ ebenso wie die $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ je einem vollen Restsysteme nach den Moduln $a_1, a_2 \ldots a_\nu$ entnehmen. Dann bekommen wir die sämmtlichen $n$ Gruppencharaktere bei feststehenden $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ in der Form
\Weq{e-2-11-13}{13}{\chi(A) = \varepsilon_1^{\alpha_1\beta_1}\varepsilon_2^{\alpha_2\beta_2}\ldots\varepsilon_\nu^{\alpha_\nu\beta_\nu}.}

\NFolio{2}{46}Unter diesen Charakteren kommt auch der vor, den man erhält, wenn man $\beta_1 = 0,\Br  \beta_2 = 0 \ldots\Br  \beta_\nu = 0$ setzt, der für alle Elemente $A$ den Werth 1 hat. Diesen wollen wir den \emph{Einheitscharakter} nennen.

Die $n$ Charaktere von $S$ können nun selbst wieder zu einer Abel'schen Gruppe vereinigt werden, und zwar zu einer mit $S$ isomorphen Gruppe.

Nach \Go{\Here-e-2-11-13}{(13)} ist nämlich jeder der $n$ Charaktere durch ein nach dem Modulsysteme $a_1, a_2 \ldots a_\nu$ genommenes Zahlensystem $\beta_1, \beta_2 \ldots \beta_\nu$ bestimmt, und dies Zahlensystem der $\beta$ ist zugleich das System der Indices eines bestimmten Elementes $B$ von $S$, nämlich von
\Weq{}{14}{B = A_1^{\beta_1}A_2^{\beta_2}\ldots A_\nu^{\beta_\nu},}
so dass jedem Elemente $B$ von $S$ ein bestimmter Charakter entspricht, den wir mit $\chi_B(A)$ oder, indem wir $A$ weglassen, mit $\chi_B$ bezeichnen. Diese Zuordnung der Charaktere $\chi$ zu den Elementen $B$ wird sich aber ändern, wenn eine andere Basis zu Grunde gelegt wird, oder wenn die Einheitswurzeln $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ anders angenommen werden.

Ist $B'$ ein zweites Element von $S$ mit den Indices $\beta_1',\Br  \beta_2' \ldots\Br  \beta_\nu'$, so erhalten wir in gleicher Weise den Charakter $\chi_{B'}$, und wenn wir nun unter $\chi_{BB'}$ den Charakter verstehen, der für jedes $A$ durch die Formel
\Weq{e-2-11-15}{15}{\chi_{BB'}(A) = \varepsilon_1^{\alpha_1(\beta_1+\beta_1')}\varepsilon_2^{\alpha_2(\beta_2+\beta_2')}\ldots\varepsilon_\nu^{\alpha_\nu(\beta_\nu+\beta_\nu')}}
bestimmt ist, so sind die Charaktere $\chi$ hierdurch zu einer mit $S$ isomorphen Gruppe verbunden. Das Einheitselement in dieser \emph{Charakterengruppe} ist der Einheitscharakter.

Es lässt sich hiernach auch die Gruppe der Charaktere durch eine Basis darstellen, die man erhält, wenn man
\Weq{}{16}{\chi_1(A) = \varepsilon_1^{\alpha_1},\ \chi_2(A) = \varepsilon_2^{\alpha_2} \ldots \chi_\nu(A) = \varepsilon_\nu^{\alpha_\nu}}
setzt. Dann ist jeder Charakter in der Form enthalten:
\Weq{e-2-11-17}{17}{\chi_B = \chi_1^{\beta_1}\chi_2^{\beta_2}\ldots\chi_\nu^{\beta_\nu},}
und es ist, wenn $B, B'$ zwei Elemente in $S$ sind:
\Weq{e-2-11-18}{18}{\chi_B\chi_{B'} = \chi_{BB'}.}

Sind $\chi_1, \chi_2$ irgend zwei der Charaktere und $\chi_1\chi_2$ der aus beiden zusammengesetzte, so ist nach \Go{\Here-e-2-11-15}{(15)} für jedes Element $A$
\Weq{}{19}{\chi_1(A)\chi_2(A) = \chi_1\chi_2(A).}

\NFolio{2}{47}Wir wollen das gewonnene Resultat noch als Satz aussprechen:

5. \emph{Die Charaktere einer Gruppe $S$ können zu einer mit $S$ isomorphen Gruppe verbunden werden.}

Es sei noch der Satz erwähnt, der sich aus der Definition von $\chi_B$ \emph{durch} die Formel \Go{\Here-e-2-11-13}{(13)} unmittelbar ergiebt:
\Weq{e-2-11-20}{20}{\chi_B(A) = \chi_A(B).}

Endlich gilt auch noch der folgende Satz:

6. \emph{Durchläuft $A$ alle Elemente der Gruppe $S$, so ist für einen feststehenden Charakter $\chi$:}
\Weq{e-2-11-21}{21}{\sum\limits^{A}\,\chi(A) = n \text{ oder } = 0,}
\emph{je nachdem $\chi$ der Einheitscharakter ist oder nicht. Ebenso ist, wenn das Element $A$ festgehalten wird und $\chi$ die Reihe der Charaktere durchläuft:}
\Weq{e-2-11-22}{22}{\sum\limits^{\chi}\,\chi(A) = n \text{ oder } = 0,}
\emph{je nachdem $A$ das Einheitselement ist oder nicht.}

Für den Fall, dass $\chi$ oder $A$ die Einheitselemente ihrer Gruppen sind, sind die Formeln \Go{\Here-e-2-11-21}{(21)} und \Go{\Here-e-2-11-22}{(22)} evident, da dann jedes der $n$ Glieder der Summe den Werth 1 hat. Ist aber $\chi$ nicht der Einheitscharakter, so giebt es ein Element $B$ in $S$, so dass $\chi(B)$ nicht $= 1$ ist. Setzen wir dann
\[\sum\limits^{A}\,\chi(A) = \sigma,\]
so folgt durch Multiplication mit $\chi(B)$:
\[\sum\limits^{A}\,\chi(AB) = \sigma\chi(B).\]

Da aber $AB$ zugleich mit $A$ die ganze Gruppe $S$ durchläuft, so ist auch $\sum\limits^{A}\,\chi(AB) = \sigma$, also $\sigma[1 - \chi(B)] = 0$ oder $\sigma = 0$, w.\,z.\,b.\,w.

Ebenso beweist man die Formel \Go{\Here-e-2-11-22}{(22)}, die übrigens auch nach \Go{\Here-e-2-11-20}{(20)} unmittelbar aus \Go{\Here-e-2-11-21}{(21)} folgt.

\NextFolio{2}{48}\WSec{2}{12}{Divisoren einer Abel'schen Gruppe. Reciproke Gruppen.}{Divisoren einer Abel’schen Gruppe. Reciproke Gruppen.}
Ein Theiler $T$ einer Abel'schen Gruppe $S$ ist, wie schon oben bemerkt, immer ein Normaltheiler, und daher giebt es nach \Go{\Here-s-2-4}{\S.\,4} eine zu $T$ complementäre Gruppe
\[S/T,\]
deren Elemente die Nebengruppen von $T$ sind, nämlich
\Weq{e-2-12-1}{1}{T,\ TA',\ TA''\ldots,}
worin $A', A'' \ldots$ gewisse Elemente aus $S$ bedeuten. Die Anzahl der Elemente \Go{\Here-e-2-12-1}{(1)}, also der Grad der Gruppe $S/T$ ist, wenn $t$ der Grad von $T$ ist, gleich dem Index des Theilers $T$ von $S$, also gleich
\[\frac{n}{t} = j.\]

Diese Gruppe $S/T$ ist aber selbst wieder eine Abel'sche; denn es ist
\[TA'\,TA'' = TA'A'',\ \ TA''\,TA' = TA''A',\]
also beides einander gleich.

Es sind nun die Charaktere der Gruppe $S/T$ zu bestimmen. Wir bezeichnen die Elemente dieser Gruppe mit
\Weq{}{2}{T,\ T_1,\ T_2 \ldots T_{j-1},}
und einen ihrer Charaktere mit $\xi(T_i)$.

Aus dieser Function $\xi(T)$ können wir nun eine Function $\xi(A)$ der Elemente von $S$ ableiten, indem wir
\Weq{}{3}{\xi(A_i) = \xi(T_i)}
setzen, wenn $A_i$ irgend ein in der Nebengruppe $T_i$ vorkommendes Element ist. Für die Elemente der Gruppe $T$ selbst ist dann $\xi(A) = 1$.

Diese Function $\xi(A_i)$ ist aber unter den Charakteren von $S$ enthalten. Denn wenn $A_i$ in $T_i$ und $A_k$ in $T_k$ vorkommt, so kommt $A_iA_k$ in $T_iT_k$ vor, und folglich ist
\Weq{e-2-12-4}{4}{\xi(A_i)\xi(A_k) = \xi(T_i)\xi(T_k) = \xi(T_iT_k) = \xi(A_iA_k).}
Dies aber ist nach \Go{\Here-e-2-11-4}{\S.\,11,(4)} die Definition für einen Charakter von $S$.

\NFolio{2}{49}Wenn umgekehrt einer der Charaktere $\chi = \xi$ der Gruppe $S$
für alle Elemente der Gruppe $T$ denselben Werth hat, so kann
dies nur der Werth 1 sein, da in $T$ sicher das Einheitselement
von $S$ vorkommt (\Go{\Here-s-2-11}{\S.\,11}, 2.). Wenn dann $A_i$ irgend ein Element
aus $T_i$ ist, und $A$ die ganze Gruppe $T$ durchläuft, so
durchläuft $AA_i$ die Nebengruppe $T_i$. Es ist dann aber
$\xi(A) = 1$ und folglich
\Weq{}{5}{\xi(AA_i) = \xi(A_i),}
d.\,h. $\xi(A)$ hat für alle Elemente einer Nebengruppe $T_i$ einen
und denselben Werth, und $\xi(A)$ kann also als Function von $T_i$
aufgefasst und mit $\xi(T_i)$ bezeichnet werden.

Da nun, wenn $A_i$ in $T_i$ und $A_k$ in $T_k$ vorkommt, $A_iA_k$
in $T_iT_k$ enthalten ist, so folgt
\Weq{}{6}{\xi(T_i)\xi(T_k) = \xi(T_iT_k),}
d.\,h. $\xi(T_i)$ ist unter den Charakteren der Gruppe $S/T$
enthalten. Es giebt also genau $j$ solche Charaktere $\xi(A)$, die
dadurch definirt sind, dass sie für jedes Element in $T$ den Werth
1 haben. Diese $j$ Charaktere $\xi$ bilden nach der Composition
der Charaktere eine Gruppe; denn ist $\xi_1(A) = 1$,
$\xi_2(A) = 1$, so ist auch $\xi_1\xi_2(A) = 1$ [\Go{\Here-e-2-11-18}{\S.\,11, (18)}].
Da die Functionen $\xi$ nach \Go{\Here-e-2-12-4}{(4)} auch als die Charaktere der
Gruppe $S/T$ aufgefasst werden können, so ist nach \Go{\Here-s-2-11}{\S.\,11}, 5. die
Gruppe der $\xi$ mit der Gruppe $S/T$ isomorph.

Damit ist also der folgende Satz bewiesen:

7. \emph{Hat eine Abel'sche Gruppe $S$ einen Theiler $T$ vom
Grade $t$ und vom Index $j$, so giebt es unter den Charakteren von
$S$ genau $j$ und nicht mehr, die für alle Elemente von $T$ den
Werth 1 haben, während für jedes nicht in $T$ enthaltene Element
von $S$ wenigstens einer von ihnen von 1 verschieden ist. Diese
Charaktere bilden eine mit $S/T$ isomorphe Gruppe.}

Wir wollen diese Charaktere \emph{zur Gruppe $T$ gehörig} nennen.

Da jeder Charakter $\chi_B$ einem bestimmten Elemente $B$ von $S$
entspricht, so wird auch, wenn $\chi_B$ die Gruppe der zu $T$
gehörigen Charaktere durchläuft, $B$ wegen der Formel \Go{\Here-e-2-11-18}{\S.\,11, (18)}
eine Gruppe durchlaufen, die vom Grade $j$ und mit der Gruppe der
$\chi_B$ und also auch mit der Gruppe $S/T$ isomorph ist. Diese
\NFolio{2}{50}Gruppe der $B$, die also auch ein Theiler von $S$ ist, wollen wir
mit $U$ bezeichnen und die \emph{zu $T$ reciproke Gruppe} nennen. Auch
hier ist aber zu bemerken, dass der Begriff der reciproken Gruppe
im Allgemeinen von der Wahl der Basis und der Einheitswurzeln
$\varepsilon$ abhängt, also nicht zu den Gruppen $S$ und $T$ als
solchen gehört.

Die zu $T$ reciproke Gruppe ist durch folgenden Satz charakterisirt:

8. \emph{Lässt man $A$ die Elemente eines Theilers $T$ von $S$
durchlaufen und sucht alle Elemente $B$ von $S$, die für jedes $A$
der Bedingung}
\Weq{}{7}{\chi_B(A) = 1}
\emph{genügen, so durchläuft $B$ die Elemente der zu $T$
reciproken Gruppe $U$, deren Grad gleich dem Index von $T$ ist}.

Nach dem Satze \Go{\Here-e-2-11-20}{\S.\,11, (20)} ist $T$ die reciproke Gruppe zu $U$,
die Beziehung dieser beiden Gruppen also eine gegenseitige.

Von diesen reciproken Gruppen gilt noch der Satz:

9. \emph{Ist $T'$ ein Theiler von $T$, so ist umgekehrt die
reciproke Gruppe $U$ von $T$ ein Theiler der zu $T'$ reciproken
Gruppe $U'$.}

Denn jedes Element $A'$ von $T'$ ist zugleich in $T$ enthalten,
und folglich ist, wenn $B$ die Gruppe $U$ durchläuft,
$\chi_B(A') = 1$. Es muss also $B$ in der Gruppe $U'$ vorkommen.

Wählt man aus der Gesammtheit der Charaktere $\chi$ eine beliebige
Anzahl $\xi_1, \xi_2 \dots \xi_\mu$ aus, gleichviel ob sie eine
Gruppe bilden oder nicht, so bilden alle Elemente $A$, die den
$\mu$ Bedingungen
\Weq{e-2-12-8}{8}{\xi_1(A) = 1,\ \xi_2(A) = 1, \dots \xi_\mu(A) = 1}
genügen, eine Gruppe, weil aus $\xi_i(A) = 1$, $\xi_i(A') = 1$
folgt, dass auch $\xi_i(AA') = 1$ ist. Wenn die
$\xi_1, \xi_2 \dots \xi_\mu$ keine Gruppen sind\Sic{2x178}, so folgen aus den
Gleichungen \Go{\Here-e-2-12-8}{(8)} noch so viele weitere $\xi_{\mu+1}(A) = 1 \dots$,
dass die $\xi_1, \xi_2 \dots \xi_\mu$ zu einer Gruppe ergänzt
werden.

10. \emph{Aus dem Theorem 7. folgt, dass man so alle
möglichen Theiler von $S$ erhalten kann.}

\NFolio{2}{51}Es ist vielleicht erwünscht, diese Sätze an einem einfachen
Beispiele zu erläutern. Es sei der Grad der Gruppe $S$ das Quadrat
einer Primzahl $n = p^2$. Dann hat $S$ entweder nur die eine
Invariante $p^2$ und ist dann cyklisch:
\[\text{a)}\quad S = 1, A, A^2 \dots A^{p^2-1},\]
oder es hat $S$ zwei Invarianten, die beide gleich $p$ sind; dann
besteht $S$ aus den Elementen:
\[\text{b)}\quad S = A_1^{\alpha_1}A_2^{\alpha_2}, \quad \alpha_1,
\alpha_2 = 0, 1 \dots p-1.\]

Im Falle a) erhalten wir die $p^2$ Charaktere
\[\chi_B(A^\alpha) = \varepsilon^{\beta\alpha},\]
wenn $\varepsilon$ eine primitive Wurzel der Gleichung
$\varepsilon^{pp} = 1$ ist.
Nehmen wir, um nach dem Satze 10. die
Theiler von $S$ zu bilden, einen der Charaktere $\chi_B$, in dem
$\beta$ nicht durch $p$ theilbar ist, so wird $\chi_B(A^\alpha)$
nur dann $= 1$ sein können, wenn $\alpha$ durch $p^2$ theilbar
oder also $= 0$ ist, d.\,h. wir bekommen nur den aus dem
Einheitselemente bestehenden Theiler von $S$. Nehmen wir aber
$\beta = p\beta'$ durch $p$, aber nicht durch $p^2$ theilbar an, so
wird $\chi_{p\beta'}(A^\alpha)$ dann und nur dann $= 1$, wenn
$\alpha = p\alpha'$ durch $p$ theilbar ist. Wir erhalten also den
Theiler
\[T = 1, A^p, A^{2p} \dots A^{(p-1)p},\]
und der zu $T$ reciproke Theiler $U$ ist hier mit $T$ identisch.

Im Falle b) müssen wir, um die Charaktere zu bilden, zwei
$p^{\text{te}}$ Einheitswurzeln $\varepsilon^{\beta_1},\Br 
\varepsilon^{\beta_2}$ annehmen, und erhalten, wenn
\[B = A_1^{\beta_1}A_2^{\beta_2}\]
gesetzt ist,
\[\chi_B(A_1^{\alpha_1}A_2^{\alpha_2}) = \varepsilon^{\alpha_1\beta_1 + \alpha_2\beta_2}.\]

Setzen wir zwei dieser Charaktere $= 1$, also
\[\alpha_1\beta_1 + \alpha_2\beta_2 \equiv 0, \quad
\alpha_1\beta_1' + \alpha_2\beta_2' \equiv 0,\]
so folgt, wenn die Determinante $\beta_1\beta_2' - \beta_2\beta_1'$
nicht durch $p$ theilbar ist, dass $\alpha_1$ und $\alpha_2$ durch
$p$ theilbar sein müssen. Ist aber die Determinante durch $p$
theilbar, so ist die eine dieser beiden Congruenzen eine Folge der
anderen. Im ersten Falle bekommen wir also eine Gruppe, die nur
aus dem Einheitselemente besteht. Wir erhalten daher alle von 1
und $S$ verschiedenen Theiler $T_{\beta_1,\beta_2}$, wenn wir für
ein feststehendes $\beta_1, \beta_2$ die $\alpha_1, \alpha_2$ auf
alle möglichen Arten der Congruenz
\Weq{e-2-12-9}{9}{\alpha_1\beta_1 + \alpha_2\beta_2 \equiv 0 \pmod{p}}
\NFolio{2}{52}gemäss bestimmen. Ist $\alpha_1, \alpha_2$ eine Lösung dieser
Congruenz, in der nicht beide Zahlen Null sind, so erhalten wir
alle Lösungen, wenn wir in $h\alpha_1, h\alpha_2$ den Factor $h$
die Reihe der Zahlen $0, 1 \dots p-1$ durchlaufen lassen, und die
Gruppe $T$ wird also, wenn $\alpha_1, \alpha_2$ ein festes, der
Bedingung \Go{\Here-e-2-12-9}{(9)} genügendes Werthpaar ist,
\[(A_1^{\alpha_1}A_2^{\alpha_2})^h, \quad h = 0, 1, \dots p-1.\]

Die reciproke Gruppe $U$ erhält man, wenn man alle Werthe der
$\beta$ sucht, die der Bedingung \Go{\Here-e-2-12-9}{(9)} genügen, und man findet also
die Gruppe $U$ in der Form
\[(A_1^{\beta_1}A_2^{\beta_2})^h, \quad h = 0, 1, \dots p-1,\]
worin $\alpha_1,\Br  \alpha_2,\Br  \beta_1,\Br  \beta_2$ jetzt vier feste, der
Bedingung \Go{\Here-e-2-12-9}{(9)} genügende Zahlen sind. Setzt man $\beta_1 = 0$,
$\beta_2 = 1$, $\alpha_1 = 1$, $\alpha_2 = 0$, so erhält man den
besonderen Fall der beiden reciproken Gruppen
\[A_1^h, \quad A_2^h, \quad h = 0, 1, \dots p-1.\]

\WSec{2}{13}{Die Geschlechter in einer Abel'schen Gruppe.}{Die Geschlechter in einer Abel’schen Gruppe.}
Ein Element einer Abel'schen Gruppe $S$, das mit seinem
entgegengesetzten identisch ist, dessen zweite Potenz also gleich
dem Einheitselemente ist, wird ein \emph{zweiseitiges
Element}\footnote{Vergl. Bd.~I, \Go{\Here-f-1-390}{S.~390}, Anmerkung.} genannt. Das
Einheitselement gehört also immer zu den zweiseitigen.

Stellen wir die Elemente von $S$ durch eine Basis
$A_1, A_2 \dots A_\nu$ dar, deren Elemente die Grade
$a_1, a_2 \dots a_\nu$ haben, so wird
\Weq{}{1}{A = A_1^{\alpha_1}A_2^{\alpha_2} \dots A_\nu^{\alpha_\nu}}
dann und nur dann ein zweiseitiges Element sein, wenn
\Weq{e-2-13-2}{2}{2\alpha_1 \equiv 0 \pmod{a_1}, \ 2\alpha_2 \equiv 0 \pmod{a_2}, \dots 2\alpha_\nu \equiv 0 \pmod{a_\nu}.}

Wenn nun unter den Invarianten der Gruppe $\lambda$ mal eine
Potenz von 2 vorkommt, so können wir die Basis von $S$ so
geordnet annehmen, dass $a_1, a_2 \dots a_\lambda$ gerade,
$a_{\lambda+1} \dots a_\nu$ ungerade Zahlen sind. Dann ergeben
sich die Lösungen von \Go{\Here-e-2-13-2}{(2)}:
\[\Folio{2}{53}\alpha_1 = \frac{\eta_1 a_1}{2},\ \alpha_2 = \frac{\eta_2 a_2}{2} \cdots \alpha_\lambda = \frac{\eta_\lambda a_\lambda}{2},\ \alpha_{\lambda+1}=0 \ldots \alpha_\nu = 0,\]
worin $\eta_1, \eta_2 \ldots \eta_\lambda$ gleich 0 oder gleich 1 sein können, und man erhält alle zweiseitigen Elemente in der Form
\[A_1^{\frac{\eta_1 a_1}{2}} A_2^{\frac{\eta_2 a_2}{2}} \ldots A_\lambda^{\frac{\eta_\lambda a_\lambda}{2}},\]
und ihre Anzahl ist, da alle Combinationen von 0 und 1 für die Exponenten $\eta$ zulässig sind, $= 2^\lambda$.

Ist $\chi$ ein beliebiger Charakter von $S$, so ist, wenn $A$ ein zweiseitiges Element ist, $\chi(A) = \pm 1$, da
\[\chi(A)^2 = \chi(1) = 1\]
ist.

Ebenso nennen wir einen zweiseitigen Charakter einen solchen, der in der Gruppe der Charaktere ein zweiseitiges Element ist. Da die Gruppe der Charaktere mit der Gruppe $S$ isomorph ist, so giebt es ebenso viele zweiseitige Charaktere als zweiseitige Elemente, nämlich $2^\lambda$. Sie werden nach \Go{\Here-e-2-11-17}{\S.\,11, (17)} dargestellt durch:
\[\chi_1^{\frac{\eta_1 a_1}{2}} \chi_2^{\frac{\eta_2 a_2}{2}} \ldots \chi_\lambda^{\frac{\eta_\lambda a_\lambda}{2}}.\]

\emph{Die zweiseitigen Charaktere haben für jedes Element den Werth $\pm 1$.}

Die zweiseitigen Elemente bilden für sich eine Gruppe $T$ vom Grade $2^\lambda$. Ebenso bilden die zweiseitigen Charaktere eine damit isomorphe Gruppe, und man erhält die zu $T$ reciproke Gruppe $U$, wenn man alle Elemente $A$ aufsucht, für die alle zweiseitigen Charaktere den Werth $+1$ haben. Diese Gruppe, die nach \Go{\Here-s-2-12}{\S.\,12}, 7. ein Theiler von $S$ vom Index $2^\lambda$ ist, ist nach der letzten Definition weder von der Wahl der Basis noch von den die Charaktere darstellenden Einheitswurzeln abhängig, und ist durch die Natur der Gruppe $S$ vollständig bestimmt. Bezeichnen wir sie mit $G$, so ist das System der Nebengruppen
\Weq{}{3}{G,\ G_1,\ G_2 \ldots G_{2^\lambda - 1}}
dadurch charakterisirt, dass für alle Elemente eines dieser Systeme die zweiseitigen Charaktere ein und dasselbe Werthsystem ergeben. Die Systeme $G, G_1, G_2 \ldots$ werden die in $S$ enthaltenen \emph{Geschlechter} (Genera) genannt. Die Gruppe $G$ speciell heisst das \emph{Hauptgeschlecht}.

\NFolio{2}{54}\emph{Die Anzahl der Geschlechter ist also so gross, wie die Anzahl der zweiseitigen Elemente}\footnote{Gauss hat in die Theorie der quadratischen Formen diese Begriffe zuerst eingeführt, und den Ausdruck „Genera“ gebraucht. Disqu. arithm. art.~228 f.}.

\WSec{2}{14}{Indices nach einer ungeraden Primzahlpotenz als Modul.}{Indices nach einer ungeraden Primzahlpotenz als Modul.}
Das wichtigste Beispiel einer commutativen Gruppe bieten die natürlichen Zahlen, wenn sie durch die gewöhnliche Multiplication mit einander verbunden werden.

Um daraus eine endliche Gruppe abzuleiten, nehmen wir eine beliebige ganze positive Zahl $m$ als Modul an und zerlegen $m$ in seine Primfactoren
\Weq{}{1}{m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \ldots,}
worin $q_1, q_2 \ldots$ verschiedene ungerade Primzahlen, $\lambda,\Br  \varkappa_1,\Br  \varkappa_2 \ldots$ positive Exponenten, $\lambda$ möglicherweise auch die Null, nämlich wenn $m$ ungerade ist, bedeuten.

Nun werden alle Zahlen, positive sowohl als negative, die nach dem Modul $m$ unter einander congruent sind, in eine \emph{Zahlclasse} vereinigt, und jede dieser Zahlclassen wird durch einen Repräsentanten, etwa durch den Rest der Division, also durch eine der Zahlen $0, 1, 2 \ldots m-1$, dargestellt.

Sind $a$ und $a'$ zwei Zahlen einer solchen Classe und $b$ und $b'$ zwei Zahlen einer zweiten Classe, so gehören auch die Producte $ab$ und $a'b'$ in dieselbe Classe. Denn ist $a \equiv a'$, $b \equiv b'$, so ist auch $ab \equiv a'b' \pmod{m}$. Durch die Multiplication werden also nicht bloss die Zahlen, sondern auch die Classen componirt.

Trotzdem bilden diese Zahlclassen in ihrer Gesammtheit noch keine Gruppe; denn aus einer Congruenz
\[ab \equiv ac \pmod{m}\]
folgt nur dann nothwendig $b \equiv c$, wenn $a$ relativ prim zu $m$ ist. Es ist also die Forderung \Go{\Here-s-2-1}{\S.\,1}, 3. hier im Allgemeinen nicht erfüllt.

Der grösste gemeinschaftliche Theiler, den eine Zahl $a$ mit $m$ hat, ist bei der ganzen durch $a$ repräsentirten Classe derselbe,
\NFolio{2}{55}und kann der Theiler der Classe genannt werden. Sind $d, d'$ die Theiler zweier Classen $a, a'$, so ist der grösste gemeinschaftliche Theiler von $m$ und $dd'$ der Theiler der Classe $aa'$. Daraus ergiebt sich, dass die Zahlclassen, deren Zahlen relativ prim zu $m$ sind, durch Composition immer wieder solche Zahlclassen ergeben, und für diese ist dann auch die Forderung \Go{\Here-s-2-1}{\S.\,1}, 3. erfüllt.

1. \emph{Die Zahlclassen, deren Individuen relativ prim zum Modul sind, bilden also bei der Composition durch Multiplication eine Abel'sche Gruppe.}

Diese Gruppe ist der Gegenstand unserer Betrachtungen, wobei unser Hauptziel die Bestimmung einer Basis sein soll.

Wir wollen jede Zahlclasse, die nur zu $m$ theilerfremde Zahlen enthält, mit $N$ bezeichnen, und die Gruppe der Zahlclassen $N$, deren Existenz wir jetzt nachgewiesen haben, mit $\mathfrak{N}$. Mit $n$ wollen wir jede zu $m$ theilerfremde Zahl bezeichnen.

Der Grad dieser Gruppe ist so gross, wie die Anzahl der relativen Primzahlen zu $m$, die zugleich positiv und nicht grösser als $m$ sind, und diese Zahl haben wir in \Go{\Here-s-1-132}{\S.\,132} des ersten Bandes bestimmt. Sie ist
\Weq{}{2}{\mu = \varphi(m) = 2^{\lambda-1} q_1^{\varkappa_1 - 1}(q_1 - 1)\, q_2^{\varkappa_2 - 1}(q_2 - 1) \ldots}
oder
\[= q_1^{\varkappa_1 - 1}(q_1 - 1)\, q_2^{\varkappa_2 - 1}(q_2 - 1) \ldots,\]
wenn $\lambda = 0$ ist.

Der Grad eines Elementes $N$ dieser Gruppe ist der kleinste positive Exponent $e$, zu dem man einen Repräsentanten $n$ von $N$ erheben muss, damit $n^e$ der Einheit congruent wird nach dem Modul $m$. Da jedes $e$ ein Theiler des Grades der Gruppe $\varphi(m)$ sein muss, so folgt der \emph{verallgemeinerte Fermat'sche Lehrsatz}:
\Weq{}{3}{n^{\varphi(m)} \equiv 1 \pmod{m},}
eine Formel, die für jede zu $m$ theilerfremde Zahl $n$ gilt.

Ist nun $q$ einer der ungeraden Primfactoren von $m$, und $q^\varkappa$ die höchste in $m$ aufgehende Potenz von $q$, so nehmen wir eine primitive Wurzel $g$ von $q$ an, die wir, wenn $\varkappa$ grösser als 1 ist, so wählen, dass $g^q - g$ nicht durch $q^2$ theilbar ist (Bd.~I, \Go{\Here-s-1-184}{\S.\,184}). Der Kürze wegen wollen wir eine dieser letzten Bedingung genügende Zahl $g$ eine \emph{primitive Wurzel von $q^2$} nennen.

\NFolio{2}{56}Ist nun $\varkappa = 1$, so sind nach der Definition von $g$ die Zahlen
\[1,\ g,\ g^2 \ldots g^{q-2}\]
nach dem Modul $q$ alle von einander verschieden, während $g^{q-1}$ wieder congruent mit 1 ist.

Ist aber $\varkappa > 1$, so ist:
\Weq{e-2-14-4}{4}{g^{q-1} = 1 + hq,}
und nach unserer Voraussetzung über $g$ ist $h$ nicht durch $q$ theilbar. Wenn wir die Gleichung \Go{\Here-e-2-14-4}{(4)} in die Potenz $q$ erheben, und rechts den binomischen Lehrsatz anwenden, so ergiebt sich
\[g^{q(q-1)} = 1 + hq^2 + h^2\, \frac{q^3(q-1)}{2} + \cdots,\]
also
\Weq{e-2-14-5}{5}{g^{q(q-1)} = 1 + h_1 q^2,}
worin
\[h_1 = h + h^2\, \frac{q(q-1)}{2} + \cdots\]
nicht durch $q$ theilbar ist. (Das wäre für $q = 2$ nicht mehr richtig und darum verlangt die Primzahl 2 eine andere Behandlung.)

Erheben wir \Go{\Here-e-2-14-5}{(5)} nochmals in die $q^{\text{te}}$ Potenz, so ergiebt sich
\[g^{q^2(q-1)} = 1 + h_2 q^3,\]
und so können wir fortfahren und erhalten für jeden beliebigen positiven Exponenten $\lambda$
\Weq{e-2-14-6}{6}{g^{q^{\lambda-1}(q-1)} = 1 + hq^\lambda,}
worin $h$ eine durch $q$ nicht theilbare ganze Zahl ist. Setzen wir zur Abkürzung:
\Weq{}{7}{q^{\varkappa-1}(q-1) = \varphi(q^\varkappa) = c,}
so ist also
\Weq{e-2-14-8}{8}{g^c \equiv 1 \pmod{q^\varkappa},}
und es ist noch nachzuweisen, dass $c$ der kleinste positive Exponent ist, für den die Congruenz \Go{\Here-e-2-14-8}{(8)} erfüllt ist. Nehmen wir an, es sei $e$ dieser kleinste Exponent, also
\Weq{e-2-14-9}{9}{g^e \equiv 1 \pmod{q^\varkappa},}
so muss $e$ ein Theiler von $c$ sein, weil sonst die Congruenz \Go{\Here-e-2-14-8}{(8)} auch erfüllt wäre, wenn $c$ durch den Rest der Division von $c$ durch $e$, der kleiner als $e$ ist, ersetzt wird.

Andererseits muss $e$ durch $q-1$ theilbar sein, weil die in \Go{\Here-e-2-14-9}{(9)} enthaltene Congruenz $g^e \equiv 1 \pmod{q}$ nur für solche Exponenten, die durch $q-1$ theilbar sind, besteht.

\NFolio{2}{57}Es ist also $e$ von der Form $q^{\lambda-1}(q-1)$ mit einem positiven $\lambda$. Dass aber $\lambda$ nicht kleiner als $\varkappa$ sein kann, folgt aus \Go{\Here-e-2-14-6}{(6)}, woraus zu sehen ist, dass $q^\lambda$ die höchste Potenz von $q$ ist, die in der Differenz
\[g^{q^{\lambda-1}(q-1)} - 1\]
aufgeht. Es ist also $c$ die kleinste positive Zahl, für die die Congruenz \Go{\Here-e-2-14-8}{(8)} erfüllt ist, und damit ist gleichbedeutend, dass die Zahlen
\Weq{e-2-14-10}{10}{1, g, g^2 \ldots g^{c-1}}
alle incongruent sind nach dem Modul $q^\varkappa$; $g$ kann also auch als \emph{primitive Wurzel} von $q^\varkappa$ bezeichnet werden.

Die Anzahl der Glieder dieser Reihe \Go{\Here-e-2-14-10}{(10)} ist gleich $c$. Ebenso gross ist aber auch die Anzahl der nach dem Modul $q^\varkappa$ incongruenten, durch $q$ nicht theilbaren Zahlen $n$, und damit ist bewiesen:

2. \emph{Wenn} $q$ \emph{eine ungerade Primzahl,} $n$ \emph{eine beliebige durch} $q$ \emph{nicht theilbare Zahl,} $g$ \emph{eine primitive Wurzel von} $q^2$ und $\varkappa$ \emph{ein positiver Exponent ist, so lässt sich eine und nur eine Zahl} $\gamma$ \emph{nach dem Modul} $c$ \emph{bestimmen, die der Congruenz}
\[n \equiv g^\gamma \pmod{q^\varkappa}\]
\emph{genügt.}

Die Zahl $c$ ist immer durch 2 theilbar, und wir heben also noch den besonderen Satz hervor, dass
\Weq{e-2-14-11}{11}{g^{\frac12 c} \equiv -1 \pmod{q^\varkappa}}
ist. Denn in dem durch $q^\varkappa$ theilbaren Producte
\[g^c - 1 = (g^{\frac12 c} - 1)(g^{\frac12 c} + 1)\]
ist der erste Factor nicht durch $q^\varkappa$ theilbar, und folglich muss der zweite Factor durch $q$ theilbar sein. Dann folgt aber, dass der erste Factor auch nicht durch $q$ theilbar sein kann, weil sonst auch die Summe der beiden Factoren, also auch $g$ selbst, durch $q$ theilbar sein müsste. Folglich muss der zweite Factor durch $q^\varkappa$ theilbar sein.

Hier besteht also vollständige Analogie mit den Sätzen über primitive Wurzeln und Indexsysteme, die wir im \Go{\Here-s-1-136}{\S.\,136} des ersten Bandes kennen gelernt haben, und man kann also auch hier $\gamma$ als den Index von $n$ für den Modul $q^\varkappa$ bezeichnen.

\NextFolio{2}{58}\WSec{2}{15}{Indices für eine Potenz von 2 als Modul.}{Indices für eine Potenz von 2 als Modul.}
Ein ähnlicher Satz muss nun für die Potenzen $2^\lambda$ der Primzahl 2 aufgestellt werden, die sich, wie schon vorhin bemerkt, anders verhält.

Ist $\lambda = 1$, so ist jede durch 2 nicht theilbare Zahl $n \equiv 1 \pmod{2}$. Ist $\lambda = 2$, so ist $-1$ als primitive Wurzel von 4 aufzufassen, denn jede ungerade Zahl $n$ genügt einer der Congruenzen
\[n \equiv (-1)^\alpha \pmod{4},\]
worin $\alpha = 0$ oder $= 1$ ist.

Aber schon für den Modul 8 existirt keine primitive Wurzel mehr, d.\,h. keine Zahl, durch deren Potenzen sich alle Zahlclassen ungerader Zahlen nach dem Modul 8 darstellen lassen. Denn ist $g$ irgend eine ungerade Zahl, so sind unter den Potenzen von $g$ höchstens die beiden $1, g$ nach dem Modul 8 verschieden, weil immer $g^2 \equiv 1 \pmod{8}$ ist. Nimmt man also $g$ nicht congruent 1 und nicht congruent $-1 \pmod{8}$, also $g = 3$ oder $= 5$, so ist jede ungerade Zahl einer der vier Zahlen
\[(-1)^\alpha g^\beta \qquad \alpha = 0, 1, \quad \beta = 0, 1\]
nach dem Modul 8 congruent.

Die Anzahl der Classen ungerader Zahlen nach dem Modul $2^\lambda$ ist $2^{\lambda-1}$. Nun ist aber für jede ungerade Zahl $g$, falls $\lambda > 2$ ist,
\Weq{e-2-15-1}{1}{g^{2^{\lambda-2}} \equiv 1 \pmod{2^\lambda}.}

Denn nehmen wir \Go{\Here-e-2-15-1}{(1)} als richtig an und setzen demgemäss
\[g^{2^{\lambda-2}} = 1 + h\, 2^\lambda,\]
und erheben ins Quadrat, so folgt:
\[g^{2^{\lambda-1}} \equiv 1 \pmod{2^{\lambda+1}}.\]

Ist also die Formel \Go{\Here-e-2-15-1}{(1)} für $\lambda$ richtig, so ist sie es auch für $\lambda + 1$, und da sie für $\lambda = 3$ gilt, so gilt sie allgemein. Daraus folgt, dass unter den Potenzen einer ungeraden Zahl $g$ höchstens $2^{\lambda-2}$ nach dem Modul $2^\lambda$ verschiedene vorkommen können.

Andererseits folgt aber leicht für $g = 5$, dass $5^{2^{\lambda-2}}$ die niedrigste Potenz ist, die nach dem Modul $2^\lambda$ mit der Einheit congruent wird. Denn ist $5^e$ die niedrigste Potenz, die der Einheit
\NFolio{2}{59}congruent ist, so ist $e$ nach \Go{\Here-e-2-15-1}{(1)} ein Theiler von $2^{\lambda-2}$, also eine Potenz von 2, und wenn $e < 2^{\lambda-2}$ wäre, so müsste
\[5^{2^{\lambda-3}} \equiv 1 \pmod{2^\lambda}\]
sein. Dies ist aber nicht möglich, denn es gilt für jedes $\lambda$, was grösser als 2 ist, die Formel
\[5^{2^{\lambda-3}} = 1 + 2^{\lambda-1} h\footnotemark{}\]
\footnotetext{Wollte man an Stelle der Zahl 5 die Zahl 3 als Basis nehmen, so würde diese Formel für $\lambda = 3$ noch nicht gültig sein, wohl aber für jedes grössere $\lambda$, und daher könnte 3 als Basis ebenso gut dienen, wie 5. Der Grund für die Bevorzugung der Basis 5 liegt darin, dass alle Potenzen dieser Basis $\equiv 1 \pmod{4}$ sind.}
mit ungeradem $h$, eine Formel, die sich ebenso wie die Formel \Go{\Here-e-2-15-1}{(1)} durch vollständige Induction beweisen lässt. Es sind also, wenn $\lambda \geqq 3$ ist,
die $2^{\lambda-2}$ Potenzen
\Weq{e-2-15-2}{2}{1, 5, 5^2 \ldots 5^{2^{\lambda-2}-1}}
nach dem Modul $2^\lambda$ alle von einander verschieden. Nun ist eine Relation von der Form $5^h \equiv -5^\varkappa$ für den Modul 4, also um so mehr für jede höhere Potenz von 2, unmöglich, und folglich sind die Grössen
\Weq{e-2-15-3}{3}{-1, -5, -5^2 \ldots -5^{2^{\lambda-2}-1}}
nach dem Modul $2^\lambda$ sowohl unter einander als von den Grössen \Go{\Here-e-2-15-2}{(2)} verschieden, und da ihre gesammte Anzahl $2^{\lambda-1}$ beträgt, so ist jede ungerade Zahl einer und nur einer der Grössen \Go{\Here-e-2-15-2}{(2)}, \Go{\Here-e-2-15-3}{(3)} nach dem Modul $2^\lambda$ congruent.

Setzen wir also
\Weq{}{4}{a = 2, \quad b = 2^{\lambda-2},}
so erhalten wir folgenden Satz für $\lambda \geqq 3$:

3. \emph{Für jede ungerade Zahl} $n$ \emph{lässt sich ein nach dem Modulpaar} $a, b$ \emph{völlig bestimmtes Zahlenpaar} $\alpha, \beta$ \emph{angeben, so dass}
\[n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}\]
\emph{wird.}

Der Fall $\lambda = 2$ kann hierunter mit subsumirt werden, weil dann $b = 1$ wird und $\beta = 0$ gesetzt werden kann. Um auch den Fall $\lambda = 1$ mit darunter zu begreifen, der aber kein besonderes Interesse bietet, müsste man $a = 1, b = 1$ setzen.

\NextFolio{2}{60}\WSec{2}{16}{Die Gruppen der Zahlclassen nach einem zusammengesetzten Modul.}{Die Gruppen der Zahlclassen nach einem zusammengesetzten Modul.}
Aus der Verbindung der beiden Sätze 2. und 3. der beiden vorangegangenen Paragraphen ergiebt sich nun folgendes Resultat, durch welches die Aufgabe, die wir am Anfang des \Go{\Here-s-2-14}{\S.\,14} gestellt haben, vollständig gelöst wird:

4. \emph{Wenn der Modul}
\[m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \ldots\]
\emph{ist, und} $g_1, g_2 \ldots$ \emph{primitive Wurzeln der Quadrate der Primzahlen} $q_1, q_2 \ldots$ \emph{sind, wenn ferner}
\[a = 2, \quad b = \tfrac12 \varphi(2^\lambda), \quad c_1 = \varphi(q_1^{\varkappa}), \quad c_2 = \varphi(q_2^{\varkappa}) \ldots
\Sic{2x179}\]
\emph{ist, so kann man für jede Zahl $n$, die zu $m$ relativ prim ist, ein System von Zahlen $\alpha,\Br  \beta,\Br  \gamma_1,\Br  \gamma_2 \ldots$ nach den Moduln $a, b, c_1, c_2 \ldots$ eindeutig bestimmen, die den Gleichungen}
\Weq{}{1}{\begin{aligned}
n &\equiv (-1)^\alpha 5^\beta \pmod{2^\lambda} \\
&\equiv g_1^{\gamma_1} \pmod{q_1^{\varkappa_1}} \\
&\equiv g_2^{\gamma_2} \pmod{q_2^{\varkappa_2}} \\
&\; \cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}}
\emph{genügen.}

\emph{Die Zahlen $\alpha,\Br  \beta,\Br  \gamma_1,\Br  \gamma_2 \ldots$ heissen das System der Indices von $n$ für den Modul $m$.}

Hier ist zunächst $\lambda \geqq 3$ vorausgesetzt. Der Satz gilt aber auch für die übrigen Werthe von $\lambda$, wenn
\[\text{für } \lambda = 0, 1, \quad a = 1, \quad b = 1\]
\[\Tight \text{\dito} \quad \lambda = 2, \qquad\quad a = 2, \quad b = 1\]
gesetzt wird. Für $\lambda = 0, 1$ sind die Indices $\alpha$ und $\beta = 0$ zu setzen oder auch ganz wegzulassen, für $\lambda = 2$ fällt $\beta$ weg, während $\alpha$ gleich 0 oder gleich 1 sein kann.

Um nun also die Gruppe $\mathfrak{N}$ der Zahlclassen $N$ nach dem Modul $m$ durch eine Basis darzustellen, bestimme man die Zahlclassen
\Weq{e-2-16-2}{2}{A, B, C_1, C_2 \ldots,}
oder wenigstens Repräsentanten dieser Classen, was immer möglich ist, aus den Congruenzen
\[\Folio{2}{61}\begin{aligned}
A &\equiv -1 \pmod{2^{\lambda}} &&\equiv 1 \pmod{q_1^{\varkappa_1}} &&\equiv 1 \pmod{q_2^{\varkappa_2}} \ldots\\
B &\equiv \phantom{-}5\;\dito{} &&\equiv 1\;\dito{} &&\equiv 1\;\dito{} \ldots\\
C_1 &\equiv \phantom{-}1\;\dito{} &&\equiv g_1\;\dito{} &&\equiv 1\;\dito{} \ldots\\
C_2 &\equiv \phantom{-}1\;\dito{} &&\equiv 1\;\dito{} &&\equiv g_2\;\dito{} \ldots\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}\]
und nach 4. erhält man dann für jede Zahl $n$ unserer Gruppe
\Weq{}{3}{n \equiv A^{\alpha} B^{\beta} C_1^{\gamma_1} C_2^{\gamma_2} \ldots \pmod{m}.}

Die $A, B, C_1, C_2 \ldots$ sind also die Elemente einer Basis der
Gruppe $\mathfrak{N}$ von den Graden $a, b, c_1, c_2 \ldots$

Wenn $m$ ungerade oder nur durch die erste Potenz von 2
theilbar ist, so fallen aus der Basis die beiden Elemente $A, B$
weg. Ist $m$ durch 4, aber nicht durch 8 theilbar, so fällt $B$ weg
und das Element $A$ vom zweiten Grade bleibt.

5. \emph{Zerlegt man die Zahlen $a, b, c_1, c_2 \ldots$ in Potenzen
von einander verschiedener Primzahlen, so erhält man die Invarianten der Gruppe $\mathfrak{N}$.}

Um die verschiedenen Fälle zusammenzufassen, bezeichnen
wir die Elemente der Basis \Go{\Here-e-2-16-2}{(2)} mit
\Weq{}{4}{C_{-1}, C_0, C_1 \ldots C_\mu.}

Hierin sollen $C_{-1}, C_0$ für $A$ und $B$ stehen und sind also
gleich 1 zu setzen, wenn $\lambda = 0$ oder $\lambda = 1$ ist. Wenn $\lambda = 2$
ist, so ist $B = C_{-1} = 1$, $A = C_0$, und wenn $\lambda > 1$ ist\Sic{2x180}, $A = C_{-1}$,
$B = C_0$ zu setzen.

Die Grade dieser Elemente seien mit
\Weq{e-2-16-5}{5}{c_{-1}, c_0, c_1 \ldots c_\mu}
bezeichnet, und die Indices einer Zahl aus $\mathfrak{N}$, die nach den
Grössen \Go{\Here-e-2-16-5}{(5)} als Moduln zu nehmen sind, mit
\Weq{}{6}{\nu_{-1}, \nu_0, \nu_1 \ldots \nu_\mu.}

Ist $\lambda = 0$ oder 1, so haben $\nu_{-1}$ und $\nu_0$ nur den Werth 0,
ist $\lambda = 2$, so hat $\nu_{-1}$ den Werth 0 und $\nu_0$ den Werth 0 oder 1.
Ist $\lambda \geqq 3$, so hat $\nu_{-1}$ einen der beiden Werthe 0, 1, und $\nu_0$
einen der Werthe $0, 1, 2, \ldots c_0 - 1$; $\mu$ ist immer gleich der
Anzahl der von einander verschiedenen ungeraden Primzahlen,
die in $m$ aufgehen. Wir wollen, indem wir $\nu_{-1}, c_{-1}$ bei Seite
lassen, $\nu_0, \nu_1 \ldots \nu_\mu$ die den Primzahlen $2, q_1 \ldots q_\mu$ entsprechenden
\emph{Indices} von $n$ und $c_0, c_1 \ldots c_\mu$ die denselben Primzahlen entsprechenden
\emph{Indexmoduln} nennen. Diese Indexmoduln sind
\[c_0 = \varphi(2^{\lambda-1}), \quad c_1 = \varphi(q_1^{\varkappa_1}), \ldots c_\mu = \varphi(q_\mu^{\varkappa_\mu}),\]
\NFolio{2}{62}und nur wenn $\lambda = 2$ ist, ist $c_0 = 2$ und nicht $= 1$ zu setzen.

Wenn wir dann mit $\varepsilon_{-1},\Br  \varepsilon_0,\Br  \varepsilon_1 \ldots\Br  \varepsilon_\mu$ ein System primitiver
Einheitswurzeln der Grade $c_{-1}, c_0, c_1 \ldots c_\mu$ bezeichnen, und mit
$\beta_{-1},\Br  \beta_0,\Br  \beta_1 \ldots\Br  \beta_\mu$ die Indices einer Zahl $b$, so erhalten wir die
Charaktere der Gruppe $\mathfrak{N}$ in der Form
\Weq{e-2-16-7}{7}{\chi_b(n) = \varepsilon_{-1}^{\beta_{-1}\nu_{-1}} \varepsilon_0^{\beta_0\nu_0} \varepsilon_1^{\beta_1\nu_1} \ldots \varepsilon_\mu^{\beta_\mu\nu_\mu}.}

Darin ist $\varepsilon_{-1} = 1$, wenn $\lambda = 0, 1, 2$ ist; in den anderen
Fällen ist $\varepsilon_{-1} = -1$, und $\varepsilon_1,\Br  \ldots\Br  \varepsilon_\mu$ sind primitive Einheitswurzeln
der Grade
\[c_1 = \varphi(q_1^{\varkappa_1}), \ldots c_\mu = \varphi(q_\mu^{\varkappa_\mu}).\]

\UnitStart{c-2-3}{2}{Abschnitt 3. Die Gruppe der Kreistheilungskörper.}{Band II, Abschnitt 3}
\NextFolio{2}{63}\ChapterHead{Dritter Abschnitt.}{Die Gruppe der Kreistheilungskörper.}
\WSec{2}{17}{Die Resolventen der Kreistheilungstheorie.}{Die Resolventen der Kreistheilungstheorie.}
Von den Sätzen über Abel'sche Gruppen machen wir eine
Anwendung auf die Kreistheilungstheorie für den Fall, dass der
Grad der Einheitswurzeln nicht eine Primzahl, sondern eine
höhere Potenz einer Primzahl ist. Ist $q$ eine ungerade Primzahl
und $m = q^{\varkappa}$, $\varkappa > 1$, so nehmen wir eine primitive Congruenzwurzel
$g$ von $m$ und setzen für jede durch $q$ nicht theilbare
Zahl $n$
\Weq{}{1}{n \equiv g^{\nu} \pmod{m}.}

Dann ist $\nu$ der \emph{Index} von $n$. Durchläuft $n$ die Gruppe $\mathfrak{N}$
der durch $q$ nicht theilbaren Zahlclassen nach dem Modul $m$
vom Grade
\Weq{}{2}{c = \varphi(q^{\varkappa}) = q^{\varkappa - 1}(q - 1),}
so durchläuft $\nu$ ein volles Restsystem nach dem Modul $c$. Wir
nehmen nun eine primitive $m^{\text{te}}$ Einheitswurzel $r$ und eine primitive
$c^{\text{te}}$ Einheitswurzel $\varepsilon$ und bilden die Lagrange'schen \emph{Resolventen}
\Weq{e-2-17-3}{3}{(\varepsilon^{\beta}, r) = \sum\limits^{n} \varepsilon^{\beta \nu} r^n,}
worin $\beta$ ein beliebiger Exponent ist. Es handelt sich um die
Frage, wann eine solche Resolvente verschwinden kann. Ist
$\varkappa = 1$, also $m$ eine Primzahl, so verschwindet sie, wie wir im
Bd.~I, \Go{\Here-s-1-169}{\S.\,169} gesehen haben, für keinen Werth von $\beta$. Im allgemeinen
Falle eines beliebigen $\varkappa$ bedeute $n'$ eine beliebige Zahl
aus $\mathfrak{N}$. Dann durchläuft $n n'$ zugleich mit $n$ die ganze Gruppe $\mathfrak{N}$.
Man kann also in \Go{\Here-e-2-17-3}{(3)} $n$ durch $n n'$ ersetzen, wenn man zugleich
\NFolio{2}{64}$\nu$ durch $\nu + \nu'$ ersetzt, wenn $\nu'$ den Index von $n'$ bedeutet.
Dadurch folgt aus \Go{\Here-e-2-17-3}{(3)}:
\[\varepsilon^{-\beta \nu'} (\varepsilon^{\beta}, r) = \sum\limits^{n} \varepsilon^{\beta \nu} r^{n n'},\]
und wenn man also mit $r^{n'}$ multiplicirt und die Summe über $n'$
nimmt:
\Weq{e-2-17-4}{4}{(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) = \sum\limits^{n, n'} \varepsilon^{\beta \nu} r^{n'(n+1)}.}

Es ist also zunächst die Summe
\Weq{}{5}{\sigma = \sum\limits^{n'} r^{n'(n+1)}}
zu bestimmen. Die Summe $\sigma$ verschwindet aber immer, wenn
$n + 1$ nicht durch $q^{\varkappa - 1}$ theilbar ist (nach Bd.~I, \Go{\Here-s-1-133}{\S.\,133}); denn
dann ist $r^{n+1}$ eine Einheitswurzel, deren Grad eine höhere als
die erste Potenz von $q$ ist. $\sigma$ kann also nur dann von Null verschieden
sein, wenn $n$ die Form hat
\Weq{e-2-17-6}{6}{n \equiv -1 + t q^{\varkappa - 1} \pmod{m},}
und dann wollen wir seinen Werth mit $\sigma_t$ bezeichnen. Wir erhalten
alle Werthe von $n$ nach dem Modul $m$, die in der Form
\Go{\Here-e-2-17-6}{(6)} enthalten sind, wenn wir $t$ ein volles Restsystem nach dem
Modul $q$ durchlaufen lassen, also etwa
\Weq{}{7}{t = 0, 1, 2 \ldots q - 1}
setzen. Die Summe $\sigma$ besteht aus $\varphi(m)$ Gliedern. Ist $t = 0$, so
wird jedes dieser Glieder $= 1$ und es folgt
\Weq{e-2-17-8}{8}{\sigma_0 = \varphi(m) = q^{\varkappa} - q^{\varkappa - 1};}
für jeden anderen Werth von $t$ ist $r^{n+1}$ eine primitive $q^{\text{te}}$ Einheitswurzel, und in $\sigma_t$ kommt dann jede solche Einheitswurzel
$\varphi(m) : (q - 1) = q^{\varkappa - 1}$ mal vor. Die Summe aller primitiven
$q^{\text{ten}}$ Einheitswurzeln ist aber gleich $-1$ und also folgt für
$t = 1, 2 \ldots q - 1$
\Weq{e-2-17-9}{9}{\sigma_t = -q^{\varkappa - 1}.}
Damit ist die Summe $\sigma$ bestimmt.

Um aber den Werth der Summe in \Go{\Here-e-2-17-4}{(4)} daraus abzuleiten,
ist es noch nöthig, den Index $\nu$ der Zahlen $n$ von der Form \Go{\Here-e-2-17-6}{(6)}
zu ermitteln.

Für diese Zahlen ist aber
\[g^{\nu} \equiv -1 \pmod{q^{\varkappa - 1}},\]
und da nach dem Fermat'schen Satze [\Go{\Here-e-2-14-11}{\S.\,14, (11)}]
\Weq{e-2-17-10}{10}{g^{\frac{1}{2}\varphi(q^{\varkappa})} \equiv -1 \pmod{q^{\varkappa}}}
\NFolio{2}{65}ist, so folgt
\[g^\nu \equiv g^{\frac{1}{2}\varphi(q^\varkappa)} \pmod{q^{\varkappa-1}};\]
also $\nu \equiv \tfrac{1}{2}\varphi(q^\varkappa)\ \bigl[\mathrm{mod}\ \varphi(q^{\varkappa-1})\bigr]$, da der Index einer Zahl für den Modul $q^{\varkappa-1}$ völlig bestimmt ist nach dem Modul $\varphi(q^{\varkappa-1})$. Es wird also
\Weq{e-2-17-11}{11}{\nu \equiv \tfrac{1}{2}\varphi(q^\varkappa) + \tau\varphi(q^{\varkappa-1})\ \bigl[\mathrm{mod}\ \varphi(q^\varkappa)\bigr],}
und hierin durchläuft nun, da $\varphi(q^\varkappa) = q\,\varphi(q^{\varkappa-1})$ ist, $\tau$ zugleich mit $t$ ein volles Restsystem nach dem Modul $q$. Dem Werthe $t=0$ entspricht der Werth $\tau=0$ wegen \Go{\Here-e-2-17-10}{(10)}.

Es ist aber
\[\varepsilon^{\frac{1}{2}\varphi(q^\varkappa)} = -1, \qquad \varepsilon^{\varphi(q^{\varkappa-1})} = \varrho,\]
wenn $\varrho$ eine primitive $q^{\text{te}}$ Einheitswurzel ist, also nach \Go{\Here-e-2-17-11}{(11)}
\[\varepsilon^\nu = -\varrho^\tau,\]
und danach ergiebt sich aus \Go{\Here-e-2-17-8}{(8)} und \Go{\Here-e-2-17-9}{(9)}:
\[(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) = \sum \varepsilon^{\beta\nu}\sigma_t\]
\[\Tight = (-1)^\beta (q^\varkappa - q^{\varkappa-1}) - (-1)^\beta q^{\varkappa-1} \sum\limits_{1,\,q-1}^{\tau} \varrho^{\tau\beta}.\]

Nun hat die Summe $\sum\limits_{1,\,q-1}^{\tau} \varrho^{\tau\beta}$, wenn $\beta$ nicht durch $q$ theilbar ist, den Werth $-1$, und wenn $\beta$ durch $q$ theilbar ist, den Werth $q-1$, so dass man folgendes Resultat erhält:
\Weq{}{12}{\begin{aligned}
(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) &= 0, & \beta &\equiv 0 \pmod{q} \\
&= (-1)^\beta q^\varkappa, & \beta\ \text{nicht} &\equiv 0 \pmod{q}.
\end{aligned}}

Wenn also $\beta$ nicht durch $q$ theilbar ist, so kann von den Factoren $(\varepsilon^{-\beta}, r),\Br  (\varepsilon^{\beta}, r)$ keiner verschwinden; wenn aber $\beta$ durch $q$ theilbar ist, so verschwindet wenigstens einer der beiden Factoren. Dass sie dann beide verschwinden, zeigt die folgende directe Betrachtung der Summe.

Wenn $\beta$ durch $q$ theilbar ist, so ist für jedes ganzzahlige $t$
\[\varepsilon^{\beta[\nu + t\varphi(q^{\varkappa-1})]} = \varepsilon^{\beta\nu}\]
\[\Tight g^{t\varphi(q^{\varkappa-1})} \equiv 1 + \tau q^{\varkappa-1} \pmod{q^\varkappa},\]
worin nun $\tau$ zugleich mit $t$ ein volles Restsystem nach dem Modul $q$ durchläuft. Wenn man also in \Go{\Here-e-2-17-3}{(3)} unter der Voraussetzung, dass $\beta$ durch $q$ theilbar sei, $\nu$ durch $\nu + t\varphi(q^{\varkappa-1})$, d.\,h. $n$ durch $n(1+\tau q^{\varkappa-1})$ ersetzt, so folgt
\[(\varepsilon^\beta, r) = \sum\limits^{n} \varepsilon^{\beta\nu} r^n r^{n q^{\varkappa-1}\tau}.\]

\NFolio{2}{66}Diese Summe ist also von dem willkürlich anzunehmenden $\tau$ unabhängig. Summirt man hier von $\tau=0$ bis $\tau=q-1$, so ergiebt sich, da $\sum r^{n q^{\varkappa-1}\tau}=0$ ist:
\Weq{}{13}{(\varepsilon^\beta, r) = 0.}

Wir haben also den Satz:

1. \emph{Ist der Grad der Einheitswurzel $r$ eine Potenz einer ungeraden Primzahl\Sic{2x181}, so verschwindet die Resolvente $(\varepsilon^\beta, r)$ dann und nur dann, wenn $\beta$ durch $q$ theilbar ist.}

Wir haben noch den Fall zu betrachten, dass der Grad der Einheitswurzel $r$ eine Potenz von 2 ist. Wir setzen also
\[m = 2^\lambda\]
und nehmen zunächst $\lambda \geqq 3$ an. Dann können wir für jede ungerade Zahl $n$ ein Indexpaar $\nu, \nu_1$ aus den Congruenzen
\[n \equiv (-1)^{\nu_1} 5^\nu \pmod{m}\]
bestimmen, und zwar ist $\nu_1$ nach dem Modul 2, $\nu$ nach dem Modul $2^{\lambda-2}$ bestimmt. Unter den Resolventen verstehen wir in diesem Falle die Summen
\Weq{e-2-17-14}{14}{\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^n,}
worin $\Theta$ eine primitive Einheitswurzel vom Grade $2^{\lambda-2}$ bedeutet. Nun verfahren wir ganz ähnlich wie vorher. Wenn wir in \Go{\Here-e-2-17-14}{(14)} $n$ durch $nn'$ ersetzen und mit $\nu_1', \nu'$ die Indices von $n'$ bezeichnen, so ergiebt sich
\Weq{e-2-17-15}{15}{(-1)^{-\beta_1 \nu_1'} \Theta^{-\beta \nu'} \bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^{n n'},}
und daraus durch Multiplication mit $r^{n'}$ und Summation nach $n'$
\Weq{e-2-17-16}{16}{\bigl((-1)^{-\beta_1}, \Theta^{-\beta}, r\bigr)\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n n'} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^{n'(n+1)}.}

Nun ist aber aus den oben angeführten Gründen
\[\begin{aligned}
\sum\limits^{n'} r^{n'(n+1)} &= 0, & &\text{wenn } n+1 \text{ nicht durch } 2^{\lambda-1} \text{ theilbar ist,} \\
&= 2^{\lambda-1} & &\text{für } n+1 \equiv 0 \pmod{2^\lambda},\ \nu=0,\ \nu_1=1, \\
&= -2^{\lambda-1} & &\text{für } n+1 \equiv 2^{\lambda-1} \pmod{2^\lambda},\ \nu=2^{\lambda-3},\ \nu_1=1,
\end{aligned}\]
und danach giebt \Go{\Here-e-2-17-16}{(16)}
\Weq{e-2-17-17}{17}{\begin{aligned}
\bigl((-1)^{-\beta_1}, \Theta^{-\beta}, r\bigr)\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) &= (-1)^{\beta_1} 2^\lambda, & \beta &\equiv 1 \pmod{2} \\
&= 0, & \beta &\equiv 0 \pmod{2}.
\end{aligned}}
\NFolio{2}{67}Dass im Falle eines geraden $\beta$ jeder der beiden Factoren verschwindet, sieht man, wenn man in \Go{\Here-e-2-17-15}{(15)}
\[n' = 1 + 2^{\lambda-1},\]
also
\[r^{n'} = -r, \qquad \nu_1' = 0, \qquad \nu' = 2^{\lambda-3}\]
setzt. Dann giebt diese Formel, da $n$ ungerade ist:
\[\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = -\Theta^{\beta 2^{\lambda-3}} \bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr).\]
Bei geradem $\beta$ ist aber $\Theta^{\beta 2^{\lambda-3}} = +1$ und folglich:
\Weq{}{18}{\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = 0;}
also:

2. \emph{Ist der Grad der Einheitswurzel $r$ eine Potenz von 2 und grösser als 4, so verschwindet die Resolvente $\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr)$ dann und nur dann, wenn $\beta$ gerade ist.}

Im Falle $m=4$, also $r=i$, hat man nur die zwei Resolventen $i+i^3, i-i^3$, die wir unter der Bezeichnung $((-1)^\beta, i)$, $\beta=0,1$ zusammenfassen können, und es ist $((-1)^\beta, i)$ dann und nur dann $=0$, wenn $\beta=0$ ist.

\WSec{2}{18}{Kreistheilungskörper.}{Kreistheilungskörper.}
Die Theorie der Abel'schen Gruppen eröffnet uns einen tieferen Einblick in die Theorie der Einheitswurzeln und der daraus entspringenden algebraischen Zahlen.

Es möge jetzt $m$ irgend eine ganze positive Zahl sein, die in ihre Primfactoren zerlegt sei:
\Weq{}{1}{m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \cdots,}
und es sei $r$ eine primitive $m^{\text{te}}$ Einheitswurzel. Den Fall $\lambda=1$ können wir ein- für allemal von unserer Betrachtung ausschliessen; denn wenn $m$ ungerade ist und $r$ die primitiven $m^{\text{ten}}$ Einheitswurzeln durchläuft, so kommen darunter keine zwei entgegengesetzte vor, und $-r$ durchläuft die primitiven $2m^{\text{ten}}$ Einheitswurzeln.

$r$ ist die Wurzel einer ganzzahligen irreduciblen Abel'schen Gleichung vom Grade
\Weq{}{2}{\nu = \varphi(m),}
wie wir im \Go{\Here-s-1-134}{\S.\,134} des ersten Bandes nachgewiesen haben.

\NFolio{2}{68}Der Inbegriff aller rationalen Functionen von $r$ mit rationalen Zahlen als Coëfficienten ist also ein Zahlkörper $\Omega(r)$ vom Grade $\nu$, den wir einen \Example{89}\emph{Kreistheilungskörper} nennen. Wir wollen aber den Begriff des Kreistheilungskörpers noch etwas allgemeiner fassen und darunter jeden Körper verstehen, dessen Zahlen lauter rationale Functionen irgend welcher Einheitswurzeln sind.

Den Körper $\nu^{\text{ten}}$ Grades $\Omega(r)$, der aus \emph{allen} rationalen Functionen einer $m^{\text{ten}}$ Einheitswurzel $r$ besteht, nennen wir zur genaueren Unterscheidung den \emph{vollen Kreistheilungskörper} der Ordnung $m$ und bezeichnen ihn mit $\Omega_m$.

Beliebige Einheitswurzeln $r, r', r'' \ldots$ beliebiger Grade $m, m', m'' \ldots$ kann man immer auffassen als Potenzen einer und derselben Einheitswurzel $\varrho$, deren Grad das kleinste gemeinschaftliche Vielfache von $m, m', m'' \ldots$ ist. Demnach ist ein Kreistheilungskörper, der nur rationale Functionen von $r, r', r'' \ldots$ enthält, ein Theiler des vollen Kreistheilungskörpers $\Omega(\varrho)$, und wir bekommen also alle überhaupt existirenden Kreistheilungskörper, wenn wir die sämmtlichen Divisoren aller vollen Kreistheilungskörper aufsuchen.

Die Galois'sche Gruppe des Körpers $\Omega_m$ besteht aus den sämmtlichen Substitutionen
\Weq{}{3}{(r, r^n),}
wenn $n$ jede nach dem Modul $m$ genommene relative Primzahl zu $m$ bedeutet. Denn die Kreistheilungsgleichung $\nu^{\text{ten}}$ Grades, deren Wurzeln die $r^n$ sind, ist eine Normalgleichung und also ihre eigene Galois'sche Resolvente. Da, wenn $a, b$ zwei dieser Zahlen $n$ sind,
\[(r, r^a)(r, r^b) = (r, r^{ab})\]
ist, so ist diese Gruppe isomorph mit der Gruppe $\mathfrak{N}$ aller Zahlclassen $N$ der zu $m$ theilerfremden Zahlen, die wir im vorigen Paragraphen betrachtet haben\Sic{2x182}.

Ist $\mathfrak{A}$ ein Theiler von $\mathfrak{N}$, und $\varrho$ eine zu $\mathfrak{A}$ gehörige Function aus $\Omega_m$, so ist der Inbegriff der rationalen Functionen von $\varrho$, $\Omega(\varrho)$, ein in $\Omega_m$ enthaltener Körper.

Ist umgekehrt $\Omega$ ein Theiler von $\Omega_m$ und $\varrho$ eine primitive Zahl des Körpers $\Omega$, also auch eine Zahl in $\Omega_m$, so kann $\Omega$ als der Inbegriff der rationalen Functionen von $\varrho$ dargestellt und mit $\Omega(\varrho)$ bezeichnet werden.

\NFolio{2}{69}Diese Function $\varrho$ gehört dann zu einer gewissen Gruppe $\mathfrak{A}$,
die ein Theiler von $\mathfrak{N}$ ist. Wir nennen auch die Gruppe $\mathfrak{A}$ und
den Körper $\Omega(\varrho)$ \emph{zusammengehörig} und ziehen daraus den
Satz:

1. \emph{Zu jedem Theiler $\mathfrak{A}$ von $\mathfrak{N}$ gehört ein gewisser
in $\Omega_m$ enthaltener Kreistheilungskörper $\Omega(\varrho)$, und
umgekehrt gehört zu jedem Theiler $\Omega(\varrho)$ von $\Omega_m$
ein gewisser Theiler $\mathfrak{A}$ von $\mathfrak{N}$ als Gruppe, in dem
Sinne, dass, wenn $a$ eine Zahl aus $\mathfrak{A}$ ist, alle
Zahlen des Körpers $\Omega(\varrho)$ die Permutationen $(r,r^a)$
gestatten, und dass umgekehrt jede Zahl in $\Omega_m$,
die diese Permutationen gestattet, in $\Omega(\varrho)$ enthalten ist.}

Die Galois'sche Gruppe eines solchen Körpers $\Omega(\varrho)$ erhalten wir nach Bd.~I, \Go{\Here-s-1-156}{\S.\,156}, wenn wir $\mathfrak{N}$ in das System der
Nebengruppen zerlegen:
\[\mathfrak{N} = \mathfrak{A} + \mathfrak{A}_1 + \mathfrak{A}_2 + \cdots,\]
und die unter den Nebengruppen $\mathfrak{A},\Br  \mathfrak{A}_1,\Br  \mathfrak{A}_2 \ldots$ durch Composition
mit den Elementen von $\mathfrak{N}$ hervorgerufenen Permutationen aufsuchen. Diese Gruppe ist aber nach \Go{\Here-s-2-4}{\S.\,4} isomorph mit der
Gruppe $\mathfrak{N}/\mathfrak{A}$, also auch isomorph mit der zu $\mathfrak{A}$ reciproken Gruppe
(\Go{\Here-s-2-12}{\S.\,12}), die wir mit $\mathfrak{B}$ bezeichnen wollen. Ist $a$ der Grad von $\mathfrak{A}$
und $b$ der von $\mathfrak{B}$, so ist $ab = \nu$, und $\varrho$ genügt einer irreduciblen
Abel'schen Gleichung vom Grade $b$.

2. \emph{Wir bekommen also alle Kreistheilungskörper,
wenn wir zu jedem Modul $m$ die sämmtlichen
Divisoren $\mathfrak{A}$ der Gruppe $\mathfrak{N}$ bilden, zu jeder dieser
Gruppen $\mathfrak{A}$ eine zugehörige Function $\varrho$ suchen
und daraus die Körper $\Omega(\varrho)$ ableiten.}

Es ist aber noch die Frage, ob bei diesem Processe ein und
derselbe Körper $\Omega$ mehrmals auftreten kann, wodurch wir auf
die Untersuchung der gemeinschaftlichen Theiler zweier Kreistheilungskörper geführt werden.

Nach der oben gegebenen Definition ist wohl zu unterscheiden zwischen der Gruppe, zu der ein Körper $\Omega$ \emph{gehört},
und der Galois'schen Gruppe des Körpers; beide Gruppen sind
zu einander reciprok. So gehört der Körper $\Omega_m$ selbst zur
Einheitsgruppe, während seine Galois'sche Gruppe $\mathfrak{N}$ ist,

\NFolio{2}{70}Es gilt nun der Satz:

3. \emph{Sind $\Omega'$ und $\Omega''$ zwei Theiler von $\Omega_m$, die zu den
Gruppen $\mathfrak{A}'$ und $\mathfrak{A}''$ gehören, so ist $\Omega''$ dann und
nur dann ein Theiler von $\Omega'$, wenn $\mathfrak{A}'$ ein Theiler
von $\mathfrak{A}''$ ist.}

Denn wenn $\Omega''$ ein Theiler von $\Omega'$ ist, so müssen alle Zahlen
von $\Omega''$ die Substitutionen der Gruppe $\mathfrak{A}'$, zu der $\Omega'$ gehört, gestatten, also muss $\mathfrak{A}'$ in $\mathfrak{A}''$ enthalten sein. Und wenn umgekehrt $\mathfrak{A}'$ in $\mathfrak{A}''$
enthalten ist, so gestatten alle Zahlen von $\Omega''$
die sämmtlichen Substitutionen von $\mathfrak{A}'$ und sind also rational
durch eine primitive Zahl des Körpers $\Omega'$ darstellbar; d.\,h. $\Omega''$
ist in $\Omega'$ enthalten (\Go{\Here-s-1-144}{\S.\,144} des ersten Bandes).

Der Körper $\Omega_m$ enthält als Theiler alle Körper $\Omega_{m_1}$, bei
denen $m_1$ ein Theiler von $m$ ist; denn $\Omega_{m_1}$ besteht aus allen
rationalen Functionen von $r^{\frac{m}{m_1}}$. Nun ist dann und nur dann
\[r^{a\frac{m}{m_1}} = r^{\frac{m}{m_1}},\]
wenn
\Weq{e-2-18-4}{4}{a \equiv 1 \pmod{m_1}.}

Die Zahlen $a$ aus $\mathfrak{N}$, die der Congruenz \Go{\Here-e-2-18-4}{(4)} genügen, bilden
also die Gruppe, zu der der Körper $\Omega_{m_1}$ gehört. Wir wollen
diese Gruppe mit $\mathfrak{A}_{m_1}$ bezeichnen und symbolisch
\Weq{e-2-18-5}{5}{\mathfrak{A}_{m_1} \equiv 1 \pmod{m_1}.}
setzen. Da der Grad des Körpers $\Omega_{m_1}$ gleich $\varphi(m_1)$ ist, was
zugleich der Index des Theilers $\mathfrak{A}_{m_1}$ von $\mathfrak{N}$ ist, so ist der Grad
von $\mathfrak{A}_{m_1}$ gleich $\varphi(m):\varphi(m_1)$.

Ist $m = m_1 m_2$ und $m_1$ relativ prim zu $m_2$, so erhält man
alle Zahlen von $\mathfrak{A}_{m_1}$ aus $a = 1 + x m_1$, wenn man $x$ so bestimmt,
dass $a$ nach dem Modul $m_2$ mit allen relativen Primzahlen zu
$m_2$ congruent wird. Daraus ergiebt sich in Uebereinstimmung
mit der obigen allgemeinen Bestimmung der Grad von $\mathfrak{A}_{m_1}$ für
diesen Fall $=\varphi(m_2)$.

Sind nun aber $m_1$ und $m_2$ irgend zwei Theiler von $m$, und
$\mu$ der grösste gemeinschaftliche Theiler von $m_1$ und $m_2$, so wird
der grösste gemeinschaftliche Theiler der beiden Körper $\Omega_{m_1}, \Omega_{m_2}$
zu der Gruppe gehören, die man als kleinstes gemeinschaftliches
Vielfaches der beiden Gruppen
\Weq{}{6}{\mathfrak{A}_{m_1} \equiv 1 \pmod{m_1},\quad \mathfrak{A}_{m_2} \equiv 1 \pmod{m_2}}
\NFolio{2}{71}erhält. Das ist aber die Gruppe
\Weq{}{7}{\mathfrak{A}_\mu \equiv 1 \pmod{\mu},}
d.\,h. die Gruppe, die aus allen den Zahlen von $\mathfrak{N}$ besteht, die
der Congruenz $a \equiv 1 \pmod{\mu}$ genügen. Denn zunächst ist klar,
dass $\mathfrak{A}_{m_1}$ und $\mathfrak{A}_{m_2}$ Divisoren von $\mathfrak{A}_\mu$ sind. Also ist auch das
kleinste gemeinschaftliche Vielfache von $\mathfrak{A}_{m_1}$ und $\mathfrak{A}_{m_2}$ in $\mathfrak{A}_\mu$
enthalten. Ist aber andererseits $\alpha = 1 + \xi\mu$ irgend eine Zahl in $\mathfrak{A}_\mu$, so
kann man die Zahlen $a_1 = 1 + x_1 m_1$ in $\mathfrak{A}_{m_1}$ und $a_2 = 1 + x_2 m_2$
in $\mathfrak{A}_{m_2}$ so bestimmen, dass $\alpha \equiv a_1 a_2 \pmod{m}$ wird. Man hat
nur $\xi\mu = x_1 m_1 + x_2 m_2$\Sic{2x183} zu setzen, was nach Bd.~I, \Go{\Here-s-1-118}{\S.\,118} immer
möglich ist. Es ist also auch $\mathfrak{A}_\mu$ in dem kleinsten gemeinschaftlichen Vielfachen von $\mathfrak{A}_{m_1}$ und $\mathfrak{A}_{m_2}$ enthalten, welches demnach
$\mathfrak{A}_\mu$ selbst ist. Daraus also der Satz:

4. \emph{Sind $m_1$ und $m_2$ irgend zwei natürliche Zahlen
und $\mu$ der grösste gemeinschaftliche Theiler von
$m_1$ und $m_2$, so ist der Körper $\Omega_\mu$ der grösste
gemeinschaftliche Theiler von $\Omega_{m_1}$ und $\Omega_{m_2}$ und
$\Omega_{\frac{m_1 m_2}{\mu}}$ ihr kleinstes gemeinsames Multiplum.}

Daraus folgt nun: wenn zwei volle Kreistheilungskörper $\Omega_m$
und $\Omega_{m'}$ einen gemeinsamen Theiler $\Omega$ haben, und $m'$ ist kleiner
als $m$, so muss es einen echten Theiler $d$ von $m$ geben, so dass
$\Omega$ auch ein Theiler von $\Omega_d$ ist.

Wir wollen einen Theiler von $\Omega_m$ \emph{primär} nennen, wenn er
nicht zugleich in einem vollen Kreistheilungskörper $\Omega_{m'}$ von
niedrigerem $m'$ enthalten ist. Dann folgt also, dass man alle
nicht primären Theiler von $\Omega_m$ erhält, wenn man in $\Omega_d$ den
Index $d$ alle echten Theiler von $m$ durchlaufen lässt und die
Theiler von $\Omega_d$ aufsucht.

Bezeichnen wir nun mit $q_1, q_2, \ldots q_\tau$ die sämmtlichen in $m$
aufgehenden verschiedenen Primzahlen (2 eingeschlossen) und
setzen
\Weq{}{8}{m = q_1 m_1 = q_2 m_2 = \cdots = q_\tau m_\tau,}
so ist jedes $d$ Theiler von einem der $m_1, m_2, \ldots m_\tau$, und wir erhalten die nicht primären Theiler von $\Omega_m$, wenn wir alle Theiler
der Körper
\Weq{}{9}{\Omega_{m_1},\ \Omega_{m_2},\ \ldots\ \Omega_{m_\tau}}
aufsuchen. Diese Körper gehören aber zu der Gruppe\Sic{2x184}
\Weq{}{10}{Q_1 \equiv 1 \pmod{m_1},\ \ Q_2 \equiv 1 \pmod{m_2},\ \ldots\ Q_\tau \equiv 1 \pmod{m_\tau},}
\NFolio{2}{72}und also wird nach 3. ein Theiler $\Omega$ von $\Omega_m$ dann und nur
dann nicht primär sein, wenn in der zu $\Omega$ gehörigen Gruppe $\mathfrak{A}$
eine der Gruppen $Q_1, Q_2, \ldots Q_\tau$ enthalten ist. Wenn wir also
solche Theiler der Gruppe $\mathfrak{N}$, die keine der Gruppen $Q_1, Q_2 \ldots Q_\tau$
als Theiler enthalten, \emph{primäre Theiler} nennen, so können wir
den Satz aussprechen:

5. \emph{Um alle primären Theiler von $\Omega_m$ zu erhalten,
hat man alle primären Theiler der Gruppe $\mathfrak{N}$
aufzusuchen und die zugehörigen Körper zu
bilden.}

6. \emph{Wenn man aber alle primären Theiler aller
vollen Kreistheilungskörper aufstellt, so erhält
man jeden Kreistheilungskörper, und jeden
nur einmal, und zwar jeden dargestellt durch
Einheitswurzeln möglichst niedrigen Grades.}

Der Körper $\Omega_{2m}$ hat, wenn $m$ ungerade ist, gar keinen primären Theiler und ist mit $\Omega_m$ identisch. In allen anderen Fällen
ist $\Omega_m$ wenigstens sein eigener primärer Theiler.

Es ist für das Folgende noch erforderlich, dass wir uns
über den Umfang und die Constitution der Gruppen $Q$ klar
werden.

\WSec{2}{19}{Primäre und nicht primäre Theiler der Gruppe $\mathfrak{N}$.}{Primäre und nicht primäre Theiler der Gruppe N.}
Wir bezeichnen mit $q$ irgend eine der in $m$ aufgehenden
Primzahlen und setzen $m = q m'$. Dann betrachten wir die
Gruppe
\[Q \equiv 1 \pmod{m'}.\]

Um die Bedingungen für eine Zahl in $Q$ zu ermitteln, wenden
wir die Darstellung der Gruppe $\mathfrak{N}$ durch eine Basis und die
Bezeichnungsweise der Indices an, wie wir sie im \Go{\Here-s-2-16}{\S.\,16} eingeführt
und erklärt haben, und bezeichnen danach die zu $Q$ reciproke
Gruppe mit $P$.

Die Indices einer Zahl in $Q$ bezeichnen wir mit
\[\gamma_{-1}, \gamma_0, \gamma_1, \ldots \gamma_\mu,\]
und einer Zahl in $P$ mit
\[\delta_{-1}, \delta_0, \delta_1, \ldots \delta_\mu.\]

\NFolio{2}{73}Dann müssen die $\gamma$ der Bedingung genügen:
\Weq{e-2-19-1}{1}{C_{-1}^{\gamma_{-1}} C_0^{\gamma_0} C_1^{\gamma_1} \dots C_\mu^{\gamma_\mu} \equiv 1 \pmod{m'}.}

Diese Bedingung fordert, dass alle Indices mit Ausnahme des der Primzahl $q$
entsprechenden, den wir mit $\gamma$ bezeichnen, Null sein müssen. In Bezug auf
$\gamma$ ist aber zu unterscheiden, ob $q$ noch in $m'$ aufgeht oder nicht, d.\,h.
ob $q$ ein mehrfacher oder nur ein einfacher Factor von $m$ ist. Ist $q$ nicht
mehr in $m'$ enthalten, so enthält die Congruenz \Go{\Here-e-2-19-1}{(1)} gar keine Beschränkung für
$\gamma$, und $\gamma$ kann jeden Werth nach dem Modul $c$, d.\,h. jeden Werth
$0, 1, \dots q - 2$ annehmen.

Ist aber $q$ noch in $m'$ enthalten, also $m$ durch $q^\varkappa$ theilbar, und $\varkappa > 1$,
so fordert die Bedingung \Go{\Here-e-2-19-1}{(1)}:
\[C^\gamma \equiv 1 \pmod{q^{\varkappa-1}},\]
also
\Weq{}{2}{\gamma \equiv 0 \, \left(\mathrm{mod}\ \dfrac{c}{q}\right),}
und $\gamma$ kann also jeden der Werthe
\[0, \dfrac{c}{q}, \dfrac{2c}{q}, \dots \dfrac{(q-1)c}{q}\]
erhalten. Im ersten Falle ist der Grad der Gruppe $Q$ gleich $q - 1$, im
zweiten gleich $q$.

Die Indices $\delta$ einer Zahl aus der Gruppe $P$ erhält man nach \Go{\Here-s-2-12}{\S.\,12}, 7.
und \Go{\Here-e-2-16-7}{\S.\,16, (7)} aus der Bedingung, dass für alle zulässigen $\gamma$
\Weq{e-2-19-3}{3}{\varepsilon_{-1}^{\gamma_{-1}\delta_{-1}} \varepsilon_0^{\gamma_0\delta_0} \varepsilon_1^{\gamma_1\delta_1} \dots \varepsilon_\mu^{\gamma_\mu\delta_\mu} = 1}
sein soll. Nach dem, was eben über die Indices $\gamma$ bewiesen ist, fordert
aber \Go{\Here-e-2-19-3}{(3)} nur das eine, dass der der Primzahl $q$ entsprechende Index $\delta$
durch $q$ oder durch $q - 1$ theilbar sein soll, je nachdem $q$ mehrmals oder
nur einmal in $m$ aufgeht. Wir heben also den Satz hervor:

7. \emph{Die zu $Q$ reciproke Gruppe $P$ ist dadurch charakterisirt, dass
der $q$ entsprechende Index $\delta$ aller seiner Zahlen durch $q$ oder durch
$q - 1$ theilbar ist, je nachdem $q$ mehrmals oder nur einmal in $m$ aufgeht.}

\noindent Und daraus:

8. \emph{Ein nicht primärer Theiler $\mathfrak{A}$ von $\mathfrak{N}$ ist
dadurch charakterisirt, dass in der reciproken Gruppe $\mathfrak{B}$}
\NFolio{2}{74}\emph{der einer Primzahl $q$ entsprechende Index $\beta$ aller Zahlen $b$ durch $q$ oder durch $q - 1$ theilbar ist, je nachdem $q$ mehrmals oder nur einmal unter den Primfactoren von $m$ vorkommt.}

\WSec{2}{20}{Die Kreistheilungsperioden.}{Die Kreistheilungsperioden.}
Als die einfachsten Functionen, durch die man die Kreistheilungskörper darzustellen versuchen kann, bieten sich die \emph{Kreistheilungsperioden} dar, die eine unmittelbare Verallgemeinerung der im \Go{\Here-s-1-167}{\S.\,167} des ersten Bandes betrachteten Gauss'schen Perioden sind. Wir verstehen darunter Folgendes.

Es bedeute $\mathfrak{A}$ einen Theiler der Gruppe $\mathfrak{N}$ vom Index $e$ und $a$ durchlaufe die Zahlen von $\mathfrak{A}$. Ist $r$ eine primitive $m^{\text{te}}$ Einheitswurzel, so heisst die Summe
\Weq{e-2-20-1}{1}{\eta = \sum\limits^{a}\, r^a}
\emph{eine zu der Gruppe $\mathfrak{A}$ gehörige Kreistheilungsperiode} vom Index $e$.

Machen wir in \Go{\Here-e-2-20-1}{(1)} eine der Substitutionen $(r, r^a)$, so bleibt $\eta$ ungeändert, wie unmittelbar aus der Gruppeneigenschaft der $a$ folgt.

Um $\mathfrak{N}$ in die zu $\mathfrak{A}$ gehörigen Nebengruppen zu zerlegen, müssen wir die Zahlen $1, n_1, n_2, \ldots n_{e-1}$ aus $\mathfrak{N}$ passend auswählen, dass man
\Weq{}{2}{\mathfrak{N} = \mathfrak{A} + \mathfrak{A} n_1 + \mathfrak{A} n_2 + \cdots + \mathfrak{A} n_{e-1}}
erhält. Machen wir dann in $\eta$ die Substitutionen
\Weq{}{3}{(r, r), (r, r^{n_1}), \ldots (r, r^{n_{e-1}}),}
so geht $\eta$ in die conjugirten Perioden
\Weq{e-2-20-4}{4}{\eta, \eta_1, \ldots \eta_{e-1}}
über, und wenn diese alle von einander verschieden sind, so \emph{gehört} $\eta$ zur Gruppe $\mathfrak{A}$. Der zu $\mathfrak{A}$ gehörige Körper $\Omega(\eta)$ besteht aus allen rationalen Functionen von $\eta$, und die Zahlen $\eta_1 \ldots \eta_{e-1}$ gehören alle zu derselben Gruppe $\mathfrak{A}$.

Wenn aber die Grössen \Go{\Here-e-2-20-4}{(4)} nicht alle von einander verschieden sind, so gehört die Zahl $\eta$ nicht zu der Gruppe $\mathfrak{A}$, sondern zu einer umfassenderen Gruppe $\mathfrak{A}'$, von der $\mathfrak{A}$ ein Theiler
\NFolio{2}{75}ist. Um die Bedingungen für diesen Fall zu ermitteln, erweitern
wir den Begriff der \emph{Resolventen}, wie wir ihn schon im \Go{\Here-s-2-17}{\S.\,17}
betrachtet haben, noch etwas.

Wir lassen $n$ die Reihe der Zahlen der Gruppe $\mathfrak{N}$ durchlaufen
und bezeichnen mit $\chi(n)$ einen der Charaktere dieser
Gruppe. Die erweiterten Resolventen sind dann, wenn $r$ eine
$m^{\text{te}}$ Einheitswurzel ist:
\Weq{e-2-20-5}{5}{(\chi, r) = \sum\limits^{n} \chi(n) r^n.}

Verstehen wir unter $\mathfrak{B}$ die zu $\mathfrak{A}$ reciproke Gruppe und lassen
$b$ die Zahlen von $\mathfrak{B}$ durchlaufen, so giebt es nach \Go{\Here-s-2-12}{\S.\,12}, 7. eine
dem Grade von $\mathfrak{B}$ gleiche Anzahl von Charakteren $\chi_b$, die dadurch
ausgezeichnet sind, dass
\[\chi_b(a) = 1\]
ist, für jede Zahl $a$ aus der Gruppe $\mathfrak{A}$. Daraus folgt dann nach
der Definition der Charaktere \Go{\Here-e-2-11-4}{\S.\,11, (4)} für jedes $n$:
\Weq{}{6}{\chi_b(a n) = \chi_b(n),}
d.\,h. der Charakter $\chi_b$ hat für alle Zahlen einer jeden Nebengruppe
$\mathfrak{A} n_1,\Br  \mathfrak{A} n_2 \ldots$ einen und denselben Werth. Demnach wird
die Resolvente $(\chi_b, r)$ nur von den Perioden $\eta$ abhängen, und
den Ausdruck erhalten:
\Weq{e-2-20-7}{7}{(\chi_b, r) = \eta + \chi_b(n_1) \eta_1 + \cdots + \chi_b(n_{e-1}) \eta_{e-1}.}

Wenn $\eta$ zu einer Gruppe $\mathfrak{A}'$ gehört, so gehören die conjugirten
Zahlen $\eta_1, \eta_2, \ldots \eta_{e-1}$ zu derselben Gruppe (weil $\mathfrak{A}'$ ein
Normaltheiler von $\mathfrak{N}$ ist, Bd.~I, \Go{\Here-s-1-154}{\S.\,154}). Wenn also $a'$ irgend
eine Zahl aus $\mathfrak{A}'$ ist, so bleiben die Grössen $\eta,\Br  \eta_1,\Br  \eta_2,\Br  \ldots\Br  \eta_{e-1}$
durch die Substitution $(r, r^{a'})$ ungeändert und nach \Go{\Here-e-2-20-7}{(7)} ist auch
\Weq{e-2-20-8}{8}{(\chi_b, r) = (\chi_b, r^{a'}).}

Andererseits erhält man aus \Go{\Here-e-2-20-5}{(5)}, wenn man bedenkt, dass
$a' n$ zugleich mit $n$ die ganze Gruppe $\mathfrak{N}$ durchläuft,
\[\begin{aligned}
(\chi_b, r) &= \sum\limits^{n} \chi_b(n a') r^{n a'} = \chi_b(a') \sum\limits^{n} \chi_b(n) r^{n a'}\\
&= \chi_b(a') (\chi_b, r^{a'}),
\end{aligned}\]
also nach \Go{\Here-e-2-20-8}{(8)}:
\Weq{e-2-20-9}{9}{(\chi_b, r) = \chi_b(a') (\chi_b, r).}

Ist $\mathfrak{A}$ nicht mit $\mathfrak{A}'$ identisch, sondern ein echter Theiler
von $\mathfrak{A}'$, so ist die zu $\mathfrak{A}'$ reciproke Gruppe $\mathfrak{B}'$ ein echter Theiler
von $\mathfrak{B}$ (nach \Go{\Here-s-2-12}{\S.\,12}, 8.)\Sic{2x185}; wenn also $b$ eine Zahl in $\mathfrak{B}$ ist, die nicht
\NFolio{2}{76}zugleich in $\mathfrak{B}'$ enthalten ist, so kann man $a'$ so wählen, dass $\chi_b(a')$ nicht $= 1$ ist. Dann folgt aber aus \Go{\Here-e-2-20-9}{(9)}
\Weq{}{10}{(\chi_b, r) = 0;}
also der Satz:

1. \emph{Wenn die Periode $\eta$ nicht zu $\mathfrak{A}$, sondern zu einer umfassenderen Gruppe $\mathfrak{A}'$ gehört, dann verschwindet jede Resolvente $(\chi_b, r)$, wenn $b$ eine Zahl aus $\mathfrak{B}$ ist, die nicht in $\mathfrak{B}'$ vorkommt.}

Um nun die Bedingungen für diesen Satz weiter zu verfolgen, müssen wir die Bildungsweise der Charaktere berücksichtigen.

Wir wählen die Bezeichnung so, wie wir sie am Schluss des \Go{\Here-s-2-16}{\S.\,16} eingeführt haben. Dann ist, wenn $\beta_{-1},\Br  \beta_0,\Br  \beta_1,\Br  \ldots\Br  \beta_\mu$ die Indices von $b$ und $\nu_{-1},\Br  \nu_0,\Br  \nu_1,\Br  \ldots\Br  \nu_\mu$ die von $n$ sind,
\Weq{}{11}{\chi_b(n) = \varepsilon_{-1}^{\beta_{-1}\,\nu_{-1}}\, \varepsilon_0^{\beta_0\nu_0}\, \varepsilon_1^{\beta_1\nu_1} \ldots \varepsilon_\mu^{\beta_\mu\nu_\mu}.}

Bezeichnen wir mit $r_0, r_1, \ldots r_\mu$ primitive Einheitswurzeln der Grade $2^\lambda,\Br  q_1^{\varkappa_1},\Br  q_2^{\varkappa_2},\Br  \ldots\Br  q_\mu^{\varkappa_\mu}$, so können wir jede primitive $m^{\text{te}}$ Einheitswurzel in der Form darstellen (Bd.~I, \Go{\Here-s-1-132}{\S.\,132})
\Weq{}{12}{r = r_0 r_1 \ldots r_\mu,}
und wenn wir $n_0, n_1, \ldots n_\mu$ aus den Congruenzen bestimmen
\Weq{}{13}{n \equiv n_0 \pmod{2^\lambda}, \quad n \equiv n_1 \pmod{q_1^{\varkappa_1}}, \ldots n \equiv n_\mu \pmod{q_\mu^{\varkappa_\mu}},}
so zerfällt $(\chi_b, r)$ nach \Go{\Here-e-2-20-5}{(5)} in das Product der folgenden Summen:
\Weq{}{14}{\sum\limits^{n_0}\, \varepsilon_{-1}^{\beta_{-1}\,\nu_{-1}}\, \varepsilon_0^{\beta_0\nu_0}\, r_0^{n_0}, \quad \sum\limits^{n_1}\, \varepsilon_1^{\beta_1\nu_1}\, r_1^{n_1}, \ldots \sum\limits^{n_\mu}\, \varepsilon_\mu^{\beta_\mu\nu_\mu}\, r_\mu^{n_\mu}.}

Wenn nun $b$ eine Zahl ist, die in $\mathfrak{B}$, aber nicht in $\mathfrak{B}'$ vorkommt, so muss nach dem Satze 1. eine von diesen Summen verschwinden.

Dafür ist aber nach \Go{\Here-s-2-17}{\S.\,17} die nothwendige und hinreichende Bedingung die, dass eine der Congruenzen
\Weq{e-2-20-15}{15}{\beta_0 \equiv 0 \pmod{2}, \quad \beta_1 \equiv 0 \pmod{q_1}, \ldots \beta_\mu \equiv 0 \pmod{q_\mu}}
befriedigt ist, und zwar eine solche, deren Modul mehrfach in $m$ aufgeht.

Diese Bedingung muss zunächst, wenn die Voraussetzung des Satzes 1. zutrifft, für jede Zahl $b$, die in $\mathfrak{B}$, aber nicht in $\mathfrak{B}'$ vorkommt, erfüllt sein. Ist aber $b'$ eine Zahl in $\mathfrak{B}'$, so ist für jeden ganzzahligen Exponenten $x$ das Product $b'^{x} b$ in $\mathfrak{B}$, aber
\NFolio{2}{77}nicht in $\mathfrak{B}'$ enthalten, und also muss, wenn $\beta_0',\Br  \beta_1',\Br  \dots\Br  \beta_\mu'$ die
Indices von $b'$ sind, für jedes $x$ eine der Congruenzen
\Weq{e-2-20-16}{16}{\begin{aligned}
x\beta_0' + \beta_0 &\equiv 0 \pmod{2} \\
x\beta_1' + \beta_1 &\equiv 0 \pmod{q_1} \\
&\cdots\cdots\cdots\cdots \\
x\beta_\mu' + \beta_\mu &\equiv 0 \pmod{q_\mu}
\end{aligned}}
befriedigt sein.

Sind nun zwei Zahlen $\beta', \beta$ nicht beide durch eine Primzahl $q$ theilbar, so kann man immer über $x$ so verfügen, dass $x\beta' + \beta$ nicht durch $q$ theilbar wird; man braucht nur, wenn $\beta$ durch $q$ theilbar ist, $x$ durch $q$ nicht theilbar, und wenn $\beta$ durch $q$ nicht theilbar ist, $x$ durch $q$ theilbar anzunehmen. Man kann also $x$ auch so bestimmen, dass es gleichzeitig mehreren solchen Forderungen genügt. Es folgt also aus \Go{\Here-e-2-20-16}{(16)}, dass entweder $\beta_0', \beta_0$ durch $2$ oder $\beta_1', \beta_1$ durch $q_1 \dots$ oder $\beta_\mu', \beta_\mu$ durch $q_\mu$ theilbar sein müssen; d.\,h. eine der Congruenzen \Go{\Here-e-2-20-15}{(15)} muss auch erfüllt sein, wenn $b$ irgend eine Zahl aus $\mathfrak{B}$ ist, gleichviel ob sie in $\mathfrak{B}'$ vorkommt oder nicht. Endlich folgt wieder aus \Go{\Here-e-2-20-16}{(16)}, indem wir unter $b, b'$ zwei beliebige Zahlen aus $\mathfrak{B}$ verstehen, dass von den Congruenzen \Go{\Here-e-2-20-15}{(15)} eine und dieselbe für alle Zahlen aus $\mathfrak{B}$ bestehen muss. Dies können wir nun so zusammenfassen:

2. \emph{Wenn die Periode $\eta$ nicht zu $\mathfrak{A}$ gehört, so muss es unter den Primzahlen (einschliesslich 2), die mehr als einmal in $m$ aufgehen, eine geben, $q$, so dass für jede Zahl $b$ aus $\mathfrak{B}$ der dem $q$ entsprechende Index $\beta$ durch $q$ theilbar ist.}

Wir betrachten jetzt die Gruppe $Q$, die nach der Bezeichnungsweise \Go{\Here-e-2-18-5}{(5) des \S.\,18} durch die Congruenz
\Weq{}{17}{Q \equiv 1 \pmod{\dfrac{m}{q}}}
definirt ist, und bezeichnen mit $P$ die dazu reciproke Gruppe.

Nach dem Satze 7., \Go{\Here-s-2-19}{\S.\,19} ist jede Gruppe, die wie $\mathfrak{B}$ die Eigenschaft hat, dass der dem $q$ entsprechende Index $\beta$ durch $q$ theilbar ist, ein Theiler der Gruppe $P$, und folglich ist nach \Go{\Here-s-2-12}{\S.\,12}, 8. $Q$ ein Theiler\Sic{2x186} von $\mathfrak{A}$, also $\mathfrak{A}$ nach \Go{\Here-s-2-19}{\S.\,19}, 8. ein nicht primärer Theiler von $\mathfrak{N}$, und damit sind wir zu dem Satze gelangt:

3. \emph{Ist $\mathfrak{A}$ ein primärer Theiler von $\mathfrak{N}$, so gehört die Periode $\eta$ zu der Gruppe $\mathfrak{A}$.}

\NFolio{2}{78}Alle primären Theiler des vollen Kreistheilungskörpers $\Omega_m$ sind demnach in der Form $\Omega(\eta)$ darstellbar, d.\,h. alle Zahlen eines solchen Theilers sind rational durch die Kreistheilungsperioden $\eta$ darstellbar, und da man die nicht primären Theiler von $\Omega_m$ als primäre Theiler von niedrigeren Kreistheilungskörpern wiederfindet, so folgt:

4. \emph{Alle Kreistheilungskörper sind in der Form $\Omega(\eta)$ darstellbar.}

\noindent Oder auch:

5. \emph{Jede rationale Function von Einheitswurzeln kann als rationale Function einer Kreistheilungsperiode dargestellt werden.}

\noindent Und dieser Satz lässt sich auch in der Form aussprechen:

6. \emph{Ist $\mathfrak{A}$ ein beliebiger primärer oder nicht primärer Theiler von $\mathfrak{N}$ vom Index $e$, so giebt es einen Theiler $m_1$ von $m$ und eine in $\Omega_{m_1}$ gelegene Kreistheilungsperiode $\eta$ vom Index $e$, so dass $\eta$, als Function von $r$ aufgefasst, eine zur Gruppe $\mathfrak{A}$ gehörige Function ist, also, wenn $a$ zu $\mathfrak{A}$ gehört, durch die Substitution $(r, r^a)$ ungeändert bleibt und für alle Substitutionen von $\mathfrak{N}$ $e$ verschiedene Werthe erhält.}

Durchläuft $a$ eine Gruppe $\mathfrak{A}$, die ein primärer Theiler von $\mathfrak{N}$ ist, und setzen wir
\[\eta_h = \sum\limits^{a} r^{ah},\]
auch wenn $h$ nicht relativ prim zu $m$ ist, so können wir diese Grössen $\eta_h$, die alle die Permutationen der Gruppe $\mathfrak{A}$ gestatten, rational durch $\eta = \sum r^a$ darstellen. Andererseits lässt sich aber auch jede rationale Function von $\eta$ linear durch die $\eta_h$ darstellen. Dies wird bewiesen sein, wenn gezeigt ist, dass man das Product zweier $\eta_h$ linear durch die $\eta_h$ ausdrücken kann. Es ist aber:
\[\eta_h \eta_k = \sum\limits^{a, a'} r^{ha + ka'};\]
nimmt man zuerst die Summe nach $a'$ bei feststehendem $a$, so kann man $a'$ durch $aa'$ ersetzen, da $aa'$ zugleich mit $a'$ die Gruppe $\mathfrak{A}$ durchläuft. Man erhält so
\[\eta_h \eta_k = \sum\limits^{a, a'} r^{a(h + ka')} = \sum\limits^{a'} \eta_{h + ka'}.\]

\NFolio{2}{79}Wenn die Primzahl $q$ nur einfach in $m$ aufgeht und $\mathfrak{A}$ durch $Q$ theilbar ist, so ist zwar $\mathfrak{A}$ nicht primär; es gehört aber trotzdem die Periode $\eta$ zu der Gruppe $\mathfrak{A}$.

Es kann aber in diesem Falle $\eta$ durch Einheitswurzeln von niedrigerem Grade dargestellt werden. In folgender Weise lässt sich diese Darstellung finden. Alle Zahlen von $Q$ sind von der Form $1 + hm'$, worin $h$ die Reihe der Zahlen $0, 1, \dots q - 1$ durchläuft, mit Ausnahme des einzigen Werthes, für den
\Weq{e-2-20-18}{18}{1 + hm' = kq}
durch $q$ theilbar wird. Setzt man also unter der Voraussetzung, dass $\mathfrak{A}$ durch $Q$ theilbar ist,
\[\mathfrak{A} = Q + Qa_1 + Qa_2 \dots,\]
so folgt, dass jede Zahl $a$ in $\mathfrak{A}$ von der Form ist:
\Weq{}{19}{a = a'(1 + hm'),}
worin $a'$ die Reihe der Zahlen $1, a_1, a_2 \dots$ durchläuft. Daraus ist noch zu schliessen, dass die Reste der Zahlen $1, a', a'' \dots$\Sic{2x187} nach dem Modul $m'$ eine Gruppe bilden. Nimmt man nun die Summe über alle Werthe $h = 0, 1, \dots q - 1$ und nimmt dann den einen durch \Go{\Here-e-2-20-18}{(18)} bestimmten Werth wieder weg, so folgt:
\[\eta = \sum\limits^{a} r^a = \sum\limits^{a'} \sum\limits^{h} r^{a'(1 + hm')} - \sum\limits^{a'} r^{a'kq},\]
oder, da $\sum\limits^{h} r^{a'm'h} = 0$ ist:
\[\eta = -\sum\limits^{a'} r^{a'kq}.\]

Nun ist $r^q$ eine $m'^{\text{te}}$ Einheitswurzel, und $\eta$ also, vom Vorzeichen abgesehen, gleich einer aus $m'^{\text{ten}}$ Einheitswurzeln gebildeten Periode\footnote{Hier ist die Abhandlung von Fuchs zu vergleichen: Ueber die Perioden, welche aus den Wurzeln der Gleichung $\omega^n = 1$ gebildet sind, wenn $n$ eine zusammengesetzte Zahl ist. Crelle's Journal, Bd.~61 (1863).}.

\WSec{2}{21}{Kreistheilungskörper mit gegebener Gruppe.}{Kreistheilungskörper mit gegebener Gruppe.}
Im Vorhergehenden hat sich also ergeben, dass jede Kreistheilungsperiode
\[\eta = \sum\limits^{a} r^a,\]
in der $r$ eine primitive $m^{\text{te}}$ Einheitswurzel ist und $a$ die Zahlen einer Gruppe $\mathfrak{A}$ durchläuft, wenn $\mathfrak{A}$ ein primärer Theiler von $\mathfrak{N}$
\NFolio{2}{80}ist, die Wurzel einer Abel'schen Gleichung ist, deren Gruppe mit der zu $\mathfrak{A}$ reciproken Gruppe $\mathfrak{B}$ isomorph ist.

Die Aufgabe, die wir jetzt stellen und lösen wollen, ist folgende:

I. \emph{Es soll der Modul $m$ und die Gruppe $\mathfrak{A}$ auf alle mögliche Arten so bestimmt werden, dass $\mathfrak{B}$ ein beliebig gegebenes System von Invarianten hat.}

\noindent Oder was dasselbe ist:

\emph{Es sollen alle Kreistheilungskörper von gegebener Gruppe bestimmt werden.}

Wir machen dabei immer die Voraussetzung, dass $\mathfrak{A}$ ein primärer Theiler von $\mathfrak{N}$ sein soll, weil wir sonst einen und denselben Körper mehrmals erhalten würden. Die Aufgabe zerfällt in zwei Theile, nämlich:

II. \emph{Welche Moduln $m$ sind geeignet, eine Gruppe $\mathfrak{B}$ von gegebenen Invarianten zu erzeugen}?

III. \emph{Wie findet man diese Gruppe $\mathfrak{B}$ und die zugehörige Gruppe} $\mathfrak{A}$?

Wir müssen bei dieser Untersuchung die Bezeichnung gegen das Frühere etwas ändern, damit die Uebersichtlichkeit nicht verloren geht. Die exceptionelle Stellung der Primzahl 2, die bei den bisherigen Betrachtungen immer berücksichtigt werden musste, machte eine etwas umständliche Bezeichnung nothwendig. Diese Unterscheidung ist im Folgenden nicht mehr in dem Maasse nothwendig, und darum lässt sich die Bezeichnung jetzt vereinfachen.

Wir bezeichnen die Indices einer Zahl $a$ aus der Gruppe $\mathfrak{A}$ mit
\[\alpha_1, \alpha_2, \dots \alpha_\mu \quad \text{(Indices von $a$)}\]
und die entsprechenden Indexmoduln mit
\[c_1, c_2, \dots c_\mu \quad \text{(Indexmoduln)},\]
so dass $\mu$ gleich der Anzahl der in $m$ aufgehenden Primzahlen, oder wenn $m$ durch 8 theilbar ist, um 1 grösser ist.

Es seien ferner
\[\omega_1, \omega_2, \dots \omega_\mu\]
primitive Einheitswurzeln der Grade $c_1, c_2, \dots c_\mu$. Sind nun die Indices einer Zahl $b$ in der zu $\mathfrak{A}$ reciproken Gruppe $\mathfrak{B}$
\[\beta_1, \beta_2, \dots \beta_\mu \quad \text{(Indices von $b$),}\]
\NFolio{2}{81}so ist die Beziehung zwischen den $\alpha$ und den $\beta$ durch die
Gleichung
\Weq{e-2-21-1}{1}{\omega_1^{\alpha_1\beta_1}\,\omega_2^{\alpha_2\beta_2}\,\dots\,\omega_\mu^{\alpha_\mu\beta_\mu}=1}
ausgedrückt.

Die Invarianten der Gruppe $\mathfrak{B}$, die nach \Go{\Here-s-2-10}{\S.\,10} lauter Primzahlpotenzen sind, wollen wir mit
\[i_1, i_2, \dots i_\nu \quad (\text{Invarianten von } \mathfrak{B})\]
bezeichnen. Wir nehmen diese Invarianten als beliebig gegebene
Primzahlpotenzen an und bezeichnen mit $J$ ihr kleinstes gemeinschaftliches Vielfache, so dass
\Weq{e-2-21-2}{2}{J=i_1i_1'=i_2i_2'=\dots=i_\nu i_\nu'}
gesetzt werden kann.

Ausserdem soll $\mathfrak{A}$ als primärer Theiler von $\mathfrak{N}$ vorausgesetzt werden, was nach \Go{\Here-s-2-19}{\S.\,19}, 8. mit der Bedingung gleichbedeutend ist:

IV. \emph{Keiner der Indices $\beta$ soll für alle Zahlen $b$, wenn die entsprechende Primzahl $q$ mehrmals in $m$ aufgeht, durch $q$, oder wenn $q$ nur einmal in $m$ aufgeht, durch $q-1$ theilbar sein}.

Nach der Definition der Invarianten muss die Gruppe $\mathfrak{B}$ eine Basis haben, deren Elemente
\[\begin{aligned}
&\phantom{\text{von den Graden}} \quad g_1, g_2, \dots g_\nu \quad (\text{Basis von } \mathfrak{B})\\
&\text{von den Graden} \quad i_1, i_2, \dots i_\nu
\end{aligned}\]
sind, so dass jede Zahl $b$ einmal und nur einmal in der Form
\Weq{e-2-21-3}{3}{b\equiv g_1^{x_1}g_2^{x_2}\dots g_\nu^{x_\nu} \pmod{m}}
enthalten ist, wenn die Exponenten $x_1, x_2, \dots x_\nu$ je ein volles Restsystem nach den Moduln $i_1, i_2, \dots i_\nu$ durchlaufen.

Alle Grössen von der Form \Go{\Here-e-2-21-3}{(3)} bilden, wenn $g_1, g_2, \dots g_\nu$ beliebige Zahlen sind, bei unbeschränkter Veränderlichkeit der ganzzahligen Exponenten $x$ gewiss eine Gruppe. Sollen aber die $g_h$ die Elemente einer Basis dieser Gruppe, und ihre Grade $i_h$ sein, so darf $1\equiv g_1^{x_1}g_2^{x_2}\dots\Br  g_\nu^{x_\nu} \pmod{m}$ nur dann erfüllt sein, wenn $x_h$ durch $i_h$ theilbar ist, also:

1. \emph{Die nothwendige und hinreichende Bedingung dafür, dass $g_1, g_2, \dots g_\nu$ die Elemente einer Basis einer Gruppe $\mathfrak{B}$ von den Graden $i_1, i_2, \dots i_\nu$ seien, ist die, dass die Congruenz}
\Weq{}{4}{g_1^{x_1}g_2^{x_2}\dots g_\nu^{x_\nu}\equiv 1 \pmod{m}}
\NFolio{2}{82}\emph{dann und nur dann besteht, wenn zugleich die
Congruenzen}
\Weq{}{5}{x_1\equiv 0 \pmod{i_1},\quad x_2\equiv 0 \pmod{i_2},\quad \dots\ x_\nu\equiv 0 \pmod{i_\nu}}
\emph{erfüllt sind.}

Hiernach ist also $J$ die kleinste positive Zahl, die für alle $b$ der Congruenz
\[b^J\equiv 1 \pmod{m}\]
genügt, oder die kleinste positive Zahl, für die für alle Systeme der $\beta$
\Weq{e-2-21-6}{6}{J\beta_1\equiv 0 \pmod{c_1},\quad J\beta_2\equiv 0 \pmod{c_2},\quad \dots\ J\beta_\mu\equiv 0 \pmod{c_\mu}.}

Daraus ergeben sich die ersten Schlüsse über die Zusammensetzung der Zahl $m$.

a) \emph{Eine ungerade Primzahl $q$, die nicht in $J$ enthalten ist, kann nur einfach in $m$ aufgehen.}

Denn ist $m$ durch $q^\varkappa$ theilbar, so ist eine der Grössen $c$, etwa $c_1=\varphi(q^\varkappa)=q^{\varkappa-1}(q-1)$, also wenn $\varkappa>1$ ist, so ist $c_1$ noch durch $q$ theilbar, und aus \Go{\Here-e-2-21-6}{(6)} folgt dann, dass alle $\beta_1$ durch $q$ theilbar sein müssten, was der Voraussetzung IV. widerspricht.

b) \emph{Eine ungerade Primzahl $q$, die in $J$ aufgeht, kann höchstens einmal mehr in $m$, als in $J$ enthalten sein.}

Denn man kann ebenso schliessen, dass, wenn $c_1=q^{\varkappa-1}(q-1)$, und $J$ nicht durch $q^{\varkappa-1}$ theilbar ist, alle $\beta_1$ durch $q$ theilbar sein müssten.

c) \emph{Ist $J$ ungerade, so muss auch $m$ ungerade sein.}

Denn ist $m$ durch eine Potenz von 2, also mindestens durch 4 theilbar, so ist der der Zahl 2 entsprechende Indexmodul gerade, und die entsprechenden $\beta$ müssten nach \Go{\Here-e-2-21-6}{(6)} alle gerade sein, entgegen der Forderung IV.

d) \emph{Ist $J$ durch eine Potenz von 2 theilbar, so kann $m$ den Factor 2 höchstens zweimal öfter enthalten, als $J$.}

Denn ist $m$ durch $2^\lambda$ theilbar und $\lambda>2$, so sind zwei der Indexmoduln
\[c_1=2,\quad c_2=2^{\lambda-2}.\]

\NFolio{2}{83}Wäre also $J$ nicht durch $2^{\lambda-2}$ theilbar, so müssten alle $\beta_2$ durch 2 theilbar sein, was wieder gegen die Forderung IV ist.

e) \emph{Wenn $q$ eine einfach in $m$ aufgehende Primzahl ist, so muss $q-1$ wenigstens durch eine der in $J$ aufgehenden Primzahlen theilbar sein.}

Denn wäre $c_1=q-1$ relativ prim zu $J$, so müssten alle $\beta_1$ durch $q-1$ theilbar sein, im Widerspruch mit IV. Die weiteren Bedingungen für $m$ ergeben sich später.

\emph{Bestimmung der Gruppe $\mathfrak{B}$:}

Die Gruppe $\mathfrak{B}$ ist bestimmt, wenn ihre Basis $g_1, g_2, \dots g_\nu$ gegeben ist. Die Elemente der Basis wollen wir durch ihre Indices bestimmen, und führen also folgende Bezeichnung ein. Es seien
\Weq{e-2-21-7}{7}{\begin{aligned}
&\gamma_{1,1}, \gamma_{1,2}, \dots \gamma_{1,\mu} \quad \text{die Indices von } g_1\\
&\gamma_{2,1}, \gamma_{2,2}, \dots \gamma_{2,\mu} \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad g_2\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
&\gamma_{\nu,1}, \gamma_{\nu,2}, \dots \gamma_{\nu,\mu} \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad g_\nu.
\end{aligned}}

Die Indices $\beta_1, \beta_2, \dots \beta_\mu$ eines beliebigen Elementes $b$ erhält man dann nach \Go{\Here-e-2-21-3}{(3)} in der Form:
\Weq{e-2-21-8}{8}{\begin{aligned}
\beta_1 &\equiv \gamma_{1,1}x_1+\gamma_{2,1}x_2+\dots+\gamma_{\nu,1}x_\nu \pmod{c_1}\\
\beta_2 &\equiv \gamma_{1,2}x_1+\gamma_{2,2}x_2+\dots+\gamma_{\nu,2}x_\nu \pmod{c_2}\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\beta_\mu &\equiv \gamma_{1,\mu}x_1+\gamma_{2,\mu}x_2+\dots+\gamma_{\nu,\mu}x_\nu \pmod{c_\mu},
\end{aligned}}
und wir fragen nun nach den nothwendigen und hinreichenden Bedingungen für die Zahlen $\gamma_{h,k}$, damit $g_1, g_2 \dots g_\nu$ die Basis einer Gruppe $\mathfrak{B}$ von den verlangten Eigenschaften ist. Nach 1. ist hierfür zuerst nothwendig:

2. \emph{Die Zahlen $\gamma_{h,k}$ müssen so beschaffen sein, dass die Congruenzen}
\Weq{e-2-21-9}{9}{\begin{aligned}
\gamma_{1,1}x_1+\gamma_{2,1}x_2+\dots+\gamma_{\nu,1}x_\nu &\equiv 0 \pmod{c_1}\\
\gamma_{1,2}x_1+\gamma_{2,2}x_2+\dots+\gamma_{\nu,2}x_\nu &\equiv 0 \pmod{c_2}\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\gamma_{1,\mu}x_1+\gamma_{2,\mu}x_2+\dots+\gamma_{\nu,\mu}x_\nu &\equiv 0 \pmod{c_\mu}
\end{aligned}}
\emph{dann und nur dann erfüllt sind. wenn zugleich die Congruenzen}
\Weq{}{10}{x_1\equiv 0 \pmod{i_1},\quad x_2\equiv 0 \pmod{i_2},\quad \dots\ x_\nu\equiv 0 \pmod{i_\nu}}
\emph{bestehen.}

\NFolio{2}{84}Ist diese Bedingung erfüllt, so ist gewiss $g_1, g_2, \dots g_\nu$ die Basis einer Gruppe mit den Invarianten $i_1, i_2, \dots i_\nu$. Wenn aber auch noch die in IV. aufgestellte Forderung erfüllt sein soll, dann folgt noch weiter:

3. \emph{Ist $q_h$ eine in $m$ aufgehende Primzahl, der der Index $\beta_h$ entspricht, so dürfen die $\nu$ Grössen}
\[\gamma_{1,h}, \gamma_{2,h}, \dots \gamma_{\nu,h},\]
\emph{wenn $q_h$ mehrfach in $m$ aufgeht, nicht alle durch $q_h$, und wenn $q_h$ nur einmal in $m$ aufgeht, nicht alle durch $q_h-1$ theilbar sein.}

Die Bedingungen 2., 3. sind dann also die nothwendigen und hinreichenden, und es kommt jetzt nur noch darauf an, sie in eine Form zu bringen, dass die Möglichkeit ihrer Erfüllung beurtheilt werden kann.

Wir bezeichnen mit $\delta_{k,h}$ \emph{den grössten gemeinschaftlichen Theiler von $i_k$ und} $c_h$ und setzen
\Weq{e-2-21-11}{11}{i_k=\delta_{k,h}\,i_{k,h}, \quad c_h=\delta_{k,h}\,c_{k,h}, \quad \begin{aligned}k&=1,2,\dots\nu,\\ h&=1,2,\dots\mu,\end{aligned}}
so dass $i_{k,h}$ und $c_{k,h}$ \emph{relativ prim} sind. Es ist dann zu bemerken, dass die Grössen
\[\delta_{k,h}, \quad i_{k,h}, \quad c_{k,h}\]
durch $m$ und die Invarianten $i_k$ völlig bestimmt sind. Nach der Definition der Invarianten müssen die $\delta_{k,h}$ und $i_{k,h}$ \emph{Primzahlpotenzen} sein.

Aus den Voraussetzungen, die wir in a) bis d) über die Zahl $m$ gemacht haben, ergiebt sich eine Folgerung für die $c_{k,h}$, die wir hervorheben müssen.

4. \emph{Ist $q_h^\varkappa$ einer der Factoren von $m$, der dem Index $\beta_h$ entspricht, ist also $c_h=q_h^{\varkappa-1}(q_h-1)$, oder wenn $q=2$ und $\varkappa>2$ ist, $c_h=2^{\varkappa-2}$, und wenn $\varkappa=2$ ist, $c_h=2$, so können, wenn $\varkappa>1$ ist, die Zahlen}
\Weq{e-2-21-12}{12}{c_{1,h}, c_{2,h}, \dots c_{\nu,h}}
\emph{nicht alle durch $q_h$, und wenn $\varkappa=1$ ist, nicht alle durch $q-1$\Sic{2x188} theilbar sein.}

Wenn nämlich die Grössen \Go{\Here-e-2-21-12}{(12)} alle durch $q_h$ theilbar sind, so sind nach \Go{\Here-e-2-21-11}{(11)} die Zahlen
\Weq{e-2-21-13}{13}{\delta_{1,h},\ \delta_{2,h}, \dots \delta_{\nu,h}}
\NFolio{2}{85}alle nicht durch $q_h^{\varkappa-1}$ theilbar, und die Zahlen
\Weq{}{14}{i_{1,h},\ i_{2,h},\ \dots\ i_{\nu,h}}
sind alle nicht durch $q_h$ theilbar, folglich ist nach \Go{\Here-e-2-21-11}{(11)} keine der
Zahlen $i_1, i_2, \dots i_\nu$, und also auch $J$ nicht durch $q_h^{\varkappa-1}$ theilbar,
was den Annahmen a) und b) widerspricht. Für $q_h = 2$ ist in
diesem Schlusse nur $\varkappa - 1$ oder $2$ (bei $\varkappa = 2$) an Stelle von $\varkappa$
zu setzen, um denselben Widerspruch gegen c) und d) zu erhalten.

    Ist aber $\varkappa = 1$ und sind die Zahlen \Go{\Here-e-2-21-12}{(12)} alle durch $q_h - 1$
theilbar, so müssen sie gleich $q_h - 1$ sein; die Zahlen \Go{\Here-e-2-21-13}{(13)} sind
alle $= 1$ und es würde also folgen, dass die Zahlen $i_k$ und
also auch $J$ relativ prim zu $q_h - 1$ wären, was der Voraussetzung e) widerspricht.

    Wenn wir jetzt zu der in 2. ausgesprochenen Forderung für
die Grössen $\gamma_{k,h}$ zurückkehren, so ergiebt sich zunächst, dass
die Congruenzen \Go{\Here-e-2-21-9}{(9)} erfüllt sein müssen, wenn $x_k = i_k$ und die
übrigen $x = 0$ gesetzt werden, also:
\[\gamma_{k,h}\, i_k \equiv 0 \pmod{c_h},\]
und daraus mit Berücksichtigung von \Go{\Here-e-2-21-11}{(11)}:
\[i_{k,h}\, \gamma_{k,h} \equiv 0 \pmod{c_{k,h}}.\]

    Weil aber $i_{k,h}$ und $c_{k,h}$ relativ prim sind, so folgt, dass $\gamma_{k,h}$
durch $c_{k,h}$ theilbar sein muss. Wir führen also ein neues System
von ganzen Zahlen $e_{k,h}$ ein durch die Gleichungen
\Weq{e-2-21-15}{15}{\gamma_{k,h} = c_{k,h}\, e_{k,h}}
und suchen nun für diese Zahlen die aus 2. folgenden Bedingungen. Da die Zahlen $\gamma_{k,h}$, wie aus ihrer Definition hervorgeht, nur nach dem Modul $c_h$ bestimmt sind, so ist $e_{k,h}$ nur nach
dem Modul $\delta_{k,h}$ zu bestimmen. Nehmen wir eine von den Congruenzen \Go{\Here-e-2-21-9}{(9)}:
\[\gamma_{1,h}x_1 + \gamma_{2,h}x_2 + \cdots + \gamma_{\nu,h}x_\nu \equiv 0 \pmod{c_h},\]
und führen darin \Go{\Here-e-2-21-15}{(15)} ein, so erhält sie die Form
\Weq{e-2-21-16}{16}{c_{1,h}e_{1,h}x_1 + c_{2,h}e_{2,h}x_2 + \cdots + c_{\nu,h}e_{\nu,h}x_\nu \equiv 0 \pmod{c_h}.}

Hierin setzen wir nun nach \Go{\Here-e-2-21-11}{(11)}:
\[c_{k,h} = \frac{c_h}{\delta_{k,h}} = \frac{c_h\, i_{k,h}}{i_k}\,.\]

Demnach sind die Congruenzen \Go{\Here-e-2-21-16}{(16)} gleichbedeutend mit
der Forderung, dass
\[\Folio{2}{86}\frac{e_{1,h}i_{1,h}x_1}{i_1} + \frac{e_{2,h}i_{2,h}x_2}{i_2} + \cdots \frac{e_{\nu,h}i_{\nu,h}x_\nu}{i_\nu}\]
ganze Zahlen sein müssen, oder, mit Rücksicht auf die Bezeichnung \Go{\Here-e-2-21-2}{(2)}, mit den Congruenzen:
\Weq{e-2-21-17}{17}{e_{1,h}i_{1,h}i'_1x_1 + e_{2,h}i_{2,h}i'_2x_2 + \cdots e_{\nu,h}i_{\nu,h}i'_\nu x_\nu \equiv 0 \pmod{J}.}

Diese Congruenzen sind, wie man sieht, immer erfüllt, wenn
$x_1$ durch $i_1$, $x_2$ durch $i_2 \dots$, $x_\nu$ durch $i_\nu$ theilbar ist, und die
Forderung 2. reducirt sich also jetzt darauf:

    5. \emph{dass die $e_{k,h}$ so zu bestimmen sind, dass die Congruenzen \Go{\Here-e-2-21-17}{(17)} für keine anderen als den Congruenzen $x_k \equiv 0 \pmod{i_k}$ genügende Werthe der $x$ befriedigt sein sollen.}

    Dazu kommt noch als Umformung der Forderung 3.:

    6. \emph{Die Zahlen}
\[c_{1,h}e_{1,h},\ c_{2,h}e_{2,h},\ \dots\ c_{\nu,h}e_{\nu,h}\]
\emph{dürfen nicht alle durch $q_h$, wenn $\varkappa > 1$, und
durch $(q_h - 1)$, wenn $\varkappa = 1$ ist, theilbar sein}.

    Die Forderung 6. enthält wegen 4. keine Unmöglichkeit.

    \emph{Durch 5. und 6. sind die nothwendigen und hinreichenden Bedingungen für die Zahlen $e_{h,k}$ ausgedrückt\Sic{2x189}.}

    Es handelt sich also jetzt noch um die Frage, ob und unter welchen Voraussetzungen diese Forderungen durch geeignete Wahl der $e_{h,k}$ befriedigt werden können.

    Diese Frage wird dadurch sehr vereinfacht, dass sich die
Congruenz \Go{\Here-e-2-21-17}{(17)} in mehrere spalten lässt. Die Invarianten $i_k$
sind, wie wir angenommen haben, Primzahlpotenzen. Es möge
eine von diesen Primzahlen mit $p$ bezeichnet sein, und es sei
\Weq{}{18}{i_1 = p^{\pi_1},\ i_2 = p^{\pi_2},\ \dots\ i_\varrho = p^{\pi_\varrho},}
während die übrigen $i_k$, wenn noch solche vorhanden sind, nicht
mehr durch $p$ theilbar sein sollen. Den grössten der Exponenten $\pi_1, \pi_2, \dots \pi_\varrho$ wollen wir mit $\pi$ bezeichnen.

    Dann ist
\[J = p^\pi J',\]
und $J'$ ist nicht mehr durch $p$ theilbar. Es ist ferner
\[i'_1 = p^{\pi-\pi_1}J',\ i'_2 = p^{\pi-\pi_2}J',\ \dots\ i'_\varrho = p^{\pi-\pi_\varrho}J',\]
während $i'_{\varrho+1}, \dots i'_\nu$ durch $p^\pi$ theilbar sind.

\NFolio{2}{87}Demnach hat die Congruenz \Go{\Here-e-2-21-17}{(17)} zur Folge:
\Weq{e-2-21-19}{19}{\begin{gathered}
e_{1,h}i_{1,h}p^{\pi-\pi_1}x_1 + e_{2,h}i_{2,h}p^{\pi-\pi_2}x_2 + \cdots e_{\varrho,h}i_{\varrho,h}p^{\pi-\pi_\varrho}x_\varrho\\
\equiv 0 \pmod{p^\pi} \qquad h = 1, 2, \dots \mu,
\end{gathered}}
und die übrigen in $J$ aufgehenden Primzahlen ergeben jede ein
eben solches System von Congruenzen, die in ihrer Gesammtheit
vollständig gleichbedeutend mit der Congruenz \Go{\Here-e-2-21-17}{(17)} sind. Diese
Congruenzen \Go{\Here-e-2-21-19}{(19)} dürfen nicht anders befriedigt werden können,
als dadurch, dass die Zahlen
\[p^{\pi-\pi_1}x_1,\ p^{\pi-\pi_2}x_2,\ \dots\ p^{\pi-\pi_\varrho}x_\varrho\]
durch $p^\pi$ theilbar sind.

    Setzen wir also zur Abkürzung:
\[p^{\pi-\pi_1}x_1 = y_1,\ p^{\pi-\pi_2}x_2 = y_2,\ \dots\ p^{\pi-\pi_\varrho}x_\varrho = y_\varrho,\]
so erhält \Go{\Here-e-2-21-19}{(19)} die Form:
\Weq{e-2-21-20}{20}{e_{1,h}i_{1,h}y_1 + e_{2,h}i_{2,h}y_2 + \cdots e_{\varrho,h}i_{\varrho,h}y_\varrho \equiv 0 \pmod{p^\pi},}
und diese Congruenzen sollen
\[y_1 \equiv 0,\ y_2 \equiv 0,\ \dots\ y_\varrho \equiv 0 \pmod{p^\pi}\]
zur nothwendigen Folge haben.

    Das System von linearen Congruenzen \Go{\Here-e-2-21-20}{(20)} kann nun mit
denselben Mitteln discutirt werden, wie ein System linearer Gleichungen, nämlich durch die Determinanten (vgl. den Abschnitt II
des ersten Bandes).

    Wir wollen zur besseren Uebersicht die Congruenzen \Go{\Here-e-2-21-20}{(20)}
für den Augenblick so schreiben:
\Weq{e-2-21-21}{21}{\begin{gathered}
a_{1,1}y_1 + a_{2,1}y_2 + \cdots + a_{\varrho,1}y_\varrho \equiv 0\\
a_{1,2}y_1 + a_{2,2}y_2 + \cdots + a_{\varrho,2}y_\varrho \equiv 0 \pmod{p^\pi}.\\
\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
a_{1,\mu}y_1 + a_{2,\mu}y_2 + \cdots + a_{\varrho,\mu}y_\varrho \equiv 0
\end{gathered}}

Wenn die Coëfficienten $a_{k,h}$ alle durch $p$ theilbar sind, dann
sind diese Congruenzen schon befriedigt, wenn die $y$ alle nur
durch $p^{\pi-1}$ theilbar sind, und dieser Fall darf also nicht eintreten.

    Wir wollen nun annehmen, es lasse sich aus der Matrix
\Weq{e-2-21-22}{22}{\begin{matrix}
a_{1,1}, & a_{2,1}, & \dots & a_{\varrho,1} \\
a_{1,2}, & a_{2,2}, & \dots & a_{\varrho,2} \\
\dots & \dots & \dots & \dots \\
a_{1,\mu}, & a_{2,\mu}, & \dots & a_{\varrho,\mu}
\end{matrix}}
\NFolio{2}{88}eine Determinante von $\tau$ Reihen bilden, die nicht durch $p$ theilbar ist, während alle Determinanten von mehr als $\tau$ Reihen,
wenn solche vorhanden sind, durch $p$ theilbar sind. Wir können
voraussetzen, dass die Indices so angeordnet sind, dass
\[\Delta = \sum \pm a_{1,1}a_{2,2} \dots a_{\tau,\tau}\]
nicht durch $p$ theilbar ist. Bezeichnen wir mit $\Delta_{k,h}$ die Unterdeterminanten von $\Delta$ und setzen
\[\Delta_{k,1}a_{s,1} + \Delta_{k,2}a_{s,2} + \cdots \Delta_{k,\tau}a_{s,\tau} = D_{k,s},\]
so ist $D_{k,s} = \Delta$, wenn $k = s$, und $= 0$, wenn $s \leqq \tau$ und von
$k$ verschieden ist, und ist, wenn $s > \tau$ ist, eine $\tau$-reihige Determinante der Matrix \Go{\Here-e-2-21-22}{(22)}. Mit Hülfe dieser Bezeichnung lassen
sich nun aus den $\tau$ ersten Congruenzen \Go{\Here-e-2-21-21}{(21)} die folgenden herleiten:
\Weq{e-2-21-23}{23}{\begin{gathered}
\Delta y_1 + D_{1,\tau+1}y_{\tau+1} + \cdots D_{1,\varrho}y_\varrho \equiv 0\\
\Delta y_2 + D_{2,\tau+1}y_{\tau+1} + \cdots D_{2,\varrho}y_\varrho \equiv 0 \pmod{p^\pi}\\
\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\Delta y_\tau + D_{\tau,\tau+1}y_{\tau+1} + \cdots D_{\tau,\varrho}y_\varrho \equiv 0.
\end{gathered}}

Setzen wir zur Abkürzung
\[A_{s,r} = \Delta a_{s,r} - \sum\limits_{1,\,\tau}^{k} a_{k,r}D_{k,s} = \Delta a_{s,r} - \sum\limits_{1,\,\tau}^{h}\sum\limits_{1,\,\tau}^{k} \Delta_{k,h}a_{s,h}a_{k,r},\]
so ist $A_{s,r}$ nach Bd.~I, \Go{\Here-s-1-23}{\S.\,23} eine $(\tau+1)$-reihige Determinante der
Matrix \Go{\Here-e-2-21-22}{(22)} und also nach Voraussetzung durch $p$ theilbar.

    Nach dieser Bezeichnungsweise erhalten wir aus \Go{\Here-e-2-21-23}{(23)}:
\[\Delta (a_{1,r}y_1 + a_{2,r}y_2 + \cdots + a_{\varrho,r}y_\varrho)
\equiv A_{\tau+1,r}y_{\tau+1} + \cdots + A_{\varrho,r}y_\varrho \pmod{p^\pi},\]
und es zeigt sich also, dass, wenn $\tau < \varrho$ ist, die Congruenzen \Go{\Here-e-2-21-20}{(20)}
schon befriedigt sind, wenn $y_{\tau+1}, \dots y_\varrho$ durch $p^{\pi-1}$ theilbar angenommen werden, weil alle $A_{s,r}$ durch $p$ theilbar sind. Dies
ist also nicht zulässig. Es muss also $\tau = \varrho$ sein, und dies genügt
auch, weil dann \Go{\Here-e-2-21-23}{(23)} sich auf
\[\Delta y_1 \equiv 0,\ \Delta y_2 \equiv 0 \dots \Delta y_\varrho \equiv 0 \pmod{p^\pi}\]
reducirt, und folglich, da $\Delta$ durch $p$ nicht theilbar ist, $y_1, y_2, \dots y_\varrho$
durch $p^\pi$ theilbar sein müssen.

    Hierdurch ist die Forderung 6.\Sic{2x190} in eine andere Form gebracht, die wir, indem wir zu unserer ursprünglichen Bezeichnung
in \Go{\Here-e-2-21-20}{(20)} zurückkehren, so aussprechen können:

\NFolio{2}{89}7. \emph{Es muss die Anzahl} $\varrho$ \emph{der durch eine Primzahl} $p$
\emph{theilbaren Invarianten gleich oder kleiner als die Anzahl} $\mu$
\emph{der Indexmoduln sein, und es muss sich aus der Matrix}
\Weq{e-2-21-24}{24}{\begin{gathered}
e_{1,1}\,i_{1,1}, \quad e_{2,1}\,i_{2,1}, \; \dots \; e_{\varrho,1}\,i_{\varrho,1} \\
e_{1,2}\,i_{1,2}, \quad e_{2,2}\,i_{2,2}, \; \dots \; e_{\varrho,2}\,i_{\varrho,2} \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
e_{1,\mu}\,i_{1,\mu}, \quad e_{2,\mu}\,i_{2,\mu}, \; \dots \; e_{\varrho,\mu}\,i_{\varrho,\mu}
\end{gathered}}
\emph{wenigstens eine durch} $p$ \emph{untheilbare Determinante von}
$\varrho$ \emph{Reihen bilden lassen.}

Dies involvirt zunächst eine Forderung für die $i_{k,h}$, d.\,h. also
in letzter Instanz eine Bedingung für die Zahl $m$.

Alle Glieder irgend einer $\varrho$-reihigen Determinante der Matrix \Go{\Here-e-2-21-24}{(24)}
enthalten einen Factor der Form
\[i_{1,h_1}\,i_{2,h_2}, \; \dots \; i_{\varrho,h_\varrho},\]
worin $h_1, h_2, \dots h_\varrho$ irgend eine Combination von $\varrho$
verschiedenen Zahlen der Reihe $1, 2, \dots \mu$ bedeuten. Wären nun alle
diese Producte durch $p$ theilbar, so wären sicher alle Determinanten der
Matrix \Go{\Here-e-2-21-24}{(24)} von $\varrho$ Reihen auch durch $p$ theilbar, und es muss also
wenigstens eine solche Combination geben, die nicht durch $p$ theilbar ist.
Weil aber die $i_{k,h}$ nur Potenzen von $p$ sein können, so muss
\[i_{1,h_1} = 1, \quad i_{2,h_2} = 1, \; \dots \; i_{\varrho,h_\varrho} = 1\]
sein. Geht man nun auf die Bedeutung der $i_{k,h}$ in \Go{\Here-e-2-21-11}{(11)} zurück, so
können wir die letzte Forderung für den Grad $m$ folgendermaassen
ausdrücken:

f) \emph{Wenn eine Primzahl} $p$ \emph{in} $\varrho$
\emph{Invarianten} $i_1, i_2, \dots i_\varrho$ \emph{aufgeht, so muss
die Anzahl} $\mu$ \emph{der Indexmoduln gleich oder grösser als}
$\varrho$ \emph{sein, und es müssen sich} $\varrho$ \emph{dieser
Indexmoduln} $c_{h_1},\Br  c_{h_2},\Br  \dots\Br  c_{h_\varrho}$ \emph{so
auswählen lassen, dass} $c_{h_1}$ \emph{durch} $i_1$, $c_{h_2}$
\emph{durch} $i_2 \dots$, $c_{h_\varrho}$ \emph{durch} $i_\varrho$
\emph{theilbar ist}\footnote{Der Nachweis der Thatsache, dass dieser Forderung immer auf
unendlich viele Arten entsprochen werden kann, stützt sich auf den Satz
der Zahlentheorie, dass unter den Zahlen einer arithmetischen Progression,
deren Anfangsglied und Differenz ohne gemeinsamen Theiler sind, unendlich
viele Primzahlen vorkommen, ein Satz, der bis jetzt nur von Dirichlet mit Anwendung der Integralrechnung bewiesen ist. (Abhandlungen
der Berliner Akademie 1837; Dirichlet's Werke, Bd.~I, Nr.~21;
Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, Supplement VI;
Bachmann, Analytische Zahlentheorie, Abschn.\,IV). Behalten wir die oben
benutzte Bezeichnung bei, so kann man, um für ein gegebenes $p$ der
Forderung f) zu genügen, $p^{\pi+1}$ als Factor in $m$\Sic{2x191} aufnehmen. Dann
aber müssen, wenn $\varrho > 1$ ist, noch $\varrho - 1$ Primfactoren
$q$ in $m$ vorkommen, die an Congruenzen von der Form $q \equiv 1
\pmod{i_1} \dots$ gebunden sind.}.

\NFolio{2}{90}Hiermit aber ist alles erschöpft, was wir von $m$ fordern müssen. Denn
wenn diese Bedingung f) befriedigt ist, so brauchen wir z.\,B. nur die
$e_{1,h_1},\Br  e_{2,h_2},\Br  \dots\Br  e_{\varrho,h_\varrho}$ durch $p$ untheilbar,
die übrigen $e$ durch $p$ theilbar anzunehmen; dann ist die Determinante
\[\begin{vmatrix}
e_{1,h_1}\,i_{1,h_1}, & \dots & e_{1,h_\varrho}\,i_{1,h_\varrho} \\
\cdot\ \cdot\ \cdot & \cdots & \cdot\ \cdot\ \cdot \\
e_{\varrho,h_1}\,i_{\varrho,h_1}, & \dots & e_{\varrho,h_\varrho}\,i_{\varrho,h_\varrho}
\end{vmatrix}
\equiv e_{1,h_1}\,e_{2,h_2} \dots e_{\varrho,h_\varrho} \pmod{p}\]
also sicher durch $p$ untheilbar.

Und bei dieser Annahme kann auch noch die Bedingung 6. befriedigt werden.
Um dies einzusehen, bezeichne man mit $p^\pi$ irgend eine der Invarianten,
etwa $i_1$, und mit $c_h$ den Indexmodul, der nach f) durch $p^\pi$
theilbar ist, so dass
\Weq{e-2-21-25}{25}{c_h = p^\pi c_{1,h}}
ist. Ist dann $q_h$ der zum Indexmodul $c_h$ gehörige Primtheiler von
$m$, so ist $p$ entweder gleich $q_h$ oder ein Theiler von $q_h - 1$. Nach
der zuletzt gemachten Annahme ist $e_{1,h}$ nicht durch $p$ theilbar,
während $e_{2,h}, e_{3,h}, \dots e_{\nu,h}$ durch $p$ theilbar sind. Es
sollen dann die Producte
\[c_{1,h}\,e_{1,h}, \quad c_{2,h}\,e_{2,h}, \; \dots \; c_{\nu,h}\,e_{\nu,h}\]
nicht alle durch $q_h$ oder durch $q_h - 1$ theilbar sein.

Ist zunächst $q_h$ ein einfacher Theiler von $m$, so ist $c_h = q_h -
1$, und wegen \Go{\Here-e-2-21-25}{(25)} ist $c_{1,h}$ nicht durch $q_h - 1$ theilbar. Man kann
also $e_{1,h}$ noch so annehmen, dass $c_{1,h}\,e_{1,h}$ nicht durch
$q_h - 1$ theilbar ist. Ist aber $q_h$ ein $\varkappa$-facher Theiler von
$m$ und $\varkappa > 1$, und ist $q_h = p$, so ist, wenn $p$ ungerade
ist, $c_h = p^{\varkappa - 1}(p-1)$, und nach der Voraussetzung b)
$\pi \geqq \varkappa - 1$. Wenn also $c_h$ durch $p^\pi$ theilbar sein
soll, so muss $\pi = \varkappa - 1$ sein, und \Go{\Here-e-2-21-25}{(25)} ergiebt $c_{1,h} =
p - 1$. Ist aber $p = 2$, so ist $c_h = 2$ oder $= 2^{\varkappa - 1}$\Sic{2x192},
und es muss also nach der Voraussetzung d) $\pi = 1$ oder $= \varkappa -
2$ sein, und es ist $c_{1,h} = 1$. Man kann also
\NFolio{2}{91}auch in diesen Fällen $e_{1,h}$ so annehmen, dass $c_{1,h}\,e_{1,h}$
durch $q_h$ nicht theilbar wird.

Die Forderungen, die hiermit für die $e_{k,h}$ gestellt sind, bestehen
also nur darin, dass sie durch gewisse Primzahlen theilbar, durch andere
nicht theilbar sein sollen, und sind also noch auf unendlich viele Arten
mit einander verträglich. Aber diese letzte Annahme über die $e_{k,h}$
hatte nur den Zweck, zu zeigen, dass die früheren allgemeineren
Forderungen immer befriedigt werden können. Es kann noch viele andere
Arten geben, ihnen zu genügen.

\Strich

\weberhead{Uebersicht der Resultate.}

Wenn es sich darum handelt, alle Kreistheilungskörper, und jeden nur
einmal, und zwar auf möglichst einfache Art, durch
Kreistheilungsperioden darzustellen, so verfahre man so:

Man nehme ein beliebiges System von Primzahlpotenzen als Invarianten
\[i_1, i_2, \dots i_\nu\]
an, und wähle dann eine Zahl $m$ nach folgenden Bedingungen.

Wenn $p^\pi$ die höchste Potenz einer Primzahl $p$ ist, die unter den
Invarianten vorkommt, so nehme man $p$ höchstens $(\pi+1)$-, oder,
wenn $p = 2$ ist, $(\pi+2)$ mal in $m$ auf.

Eine Primzahl $q$, die gar nicht in den Invarianten aufgeht, darf nur
einfach in $m$ aufgenommen werden; aber nur solche einfache Primfactoren
$q$ darf $m$ haben, bei denen $q - 1$ durch einen der Primfactoren $p$
der Invarianten theilbar ist. Also kann auch $p$ selbst nur dann einfach
in $m$ vorkommen, wenn $p - 1$ durch eines der anderen $p$ theilbar ist.

Ferner muss $m$ noch der Bedingung genügen, dass unter den
Indexmoduln
\[c_1, c_2, \dots c_\mu\]
$\varrho$ verschiedene, wie $c_1, c_2, \dots c_\varrho$, durch $i_1, i_2,
\dots i_\varrho$ theilbar sind, wenn $i_1, i_2, \dots i_\varrho$ Potenzen
von einer und derselben Primzahl sind. Dann bestimme man die Grössen
$i_{k,h}$ und $c_{k,h}$ nach den Formeln \Go{\Here-e-2-21-11}{(11)} und theile die gegebenen
Invarianten in Systeme ein, so dass alle Potenzen einer und derselben
Primzahl in einem Systeme vereinigt sind.

Für jedes dieser Systeme bilde man die Matrix \Go{\Here-e-2-21-24}{(24)} und wähle die
Zahlen $c_{k,h}$\Sic{2x193} so, dass aus jeder solchen Matrix eine
\NFolio{2}{92}Determinante von $\varrho$ Reihen gebildet werden kann, die durch die
betreffende Primzahl nicht theilbar ist, und dass nicht alle Producte
\[c_{1,h}\,e_{1,h}, \quad c_{2,h}\,e_{2,h}, \; \dots \; c_{\nu,h}\,e_{\nu,h}\]
durch $q_h$ oder durch $q_h - 1$ theilbar werden. Dann setze man
\[\gamma_{k,h} = c_{k,h}\,e_{k,h},\]
und hat so nach \Go{\Here-e-2-21-7}{(7)} die Indices einer Basis einer Abel'schen Gruppe
$\mathfrak{B}$, deren reciproke Gruppe $\mathfrak{A}$ ein primärer
Theiler der ganzen Gruppe $\mathfrak{N}$ ist.

\WSec{2}{22}{Bestimmung der Gruppe $\mathfrak{A}$.}{Bestimmung der Gruppe A.}
Das letzte Ziel dieser Untersuchung ist nicht sowohl die Bestimmung der
Gruppe $\mathfrak{B}$, als die der Gruppe $\mathfrak{A}$, aus der man
direct die Kreistheilungsperioden $\eta = \sum r^a$ bilden kann. Diese
Aufgabe kann man auf folgende Art lösen: Nach \Go{\Here-e-2-21-1}{(1)} sind die Indices
$\alpha$ der Zahlen in $\mathfrak{A}$ von den $\beta$ abhängig durch
die Gleichung
\Weq{e-2-22-1}{1}{\omega_1^{\alpha_1\beta_1}\,\omega_2^{\alpha_2\beta_2} \dots
\omega_\mu^{\alpha_\mu\beta_\mu} = 1,}
worin $\omega_1,\Br  \omega_2,\Br  \dots\Br  \omega_\mu$ feste primitive
Einheitswurzeln der Grade $c_1, c_2, \dots c_\mu$ bedeuten. Versteht man
aber unter $C$ das kleinste gemeinschaftliche Vielfache von $c_1, c_2,
\dots c_\mu$ und setzt
\Weq{}{2}{C = c_1 c_1' = c_2 c_2' = \dots = c_\mu c_\mu',}
und bezeichnet mit $\omega$ eine primitive $C^{\text{te}}$
Einheitswurzel, so kann man statt \Go{\Here-e-2-22-1}{(1)} auch setzen
\[\omega^{c_1'\alpha_1\beta_1 + c_2'\alpha_2\beta_2 + \dots +
c_\mu'\alpha_\mu\beta_\mu} = 1,\]
und bekommt daher für die $\alpha$ die Congruenz
\[c_1'\alpha_1\beta_1 + c_2'\alpha_2\beta_2 + \dots +
c_\mu'\alpha_\mu\beta_\mu \equiv 0 \pmod{C},\]
die gleichbedeutend ist mit der Bedingung, dass die Summen
\[\frac{\alpha_1\beta_1}{c_1} + \frac{\alpha_2\beta_2}{c_2} + \dots +
\frac{\alpha_\mu\beta_\mu}{c_\mu} = \sum\limits_{1,\,\mu}^{h} \frac{\alpha_h
\beta_h}{c_h}\]
ganze Zahlen sein müssen. Wenn man darin für $\beta_k$ die
Ausdrücke \Go{\Here-e-2-21-8}{\S.\,21, (8)} substituirt, so folgt, dass auch
\[\sum\limits^{k} x_k \sum\limits^{h} \frac{\alpha_h\,\gamma_{k,h}}{c_h},\]
\NFolio{2}{93}oder, da die ganzen Zahlen $x_k$ beliebig sind, die Summen
\[\sum\limits_{1,\,\mu}^{h}\frac{\alpha_h\,\gamma_{k,h}}{c_h}\qquad k=1,2,\ldots \nu\]
ganze Zahlen sein müssen. Setzt man dann nach \Go{\Here-e-2-21-15}{(15)} und \Go{\Here-e-2-21-11}{(11) \S.\,21}
\[\gamma_{k,h}=c_{k,h}\,e_{k,h},\quad c_h=\delta_{k,h}\,c_{k,h},\quad i_k=\delta_{k,h}\,i_{k,h},\]
so folgt, dass
\[\sum\limits^{h}\frac{\alpha_h\,e_{k,h}}{\delta_{k,h}}=\sum\limits^{h}\frac{\alpha_h\,i_{k,h}\,e_{k,h}}{i_k}\]
ganze Zahlen sein müssen, und diese Forderung ist gleichbedeutend mit dem System der Congruenzen
\[\sum\limits^{h} \alpha_h\,i_{k,h}\,e_{k,h}\equiv 0 \pmod{i_k},\]
oder, ausführlicher geschrieben
\Weq{e-2-22-3}{3}{\begin{aligned}
&e_{1,1}i_{1,1}\alpha_1+e_{1,2}i_{1,2}\alpha_2+\cdots+e_{1,\mu}i_{1,\mu}\alpha_\mu\equiv 0 \pmod{i_1}\\
&e_{2,1}i_{2,1}\alpha_1+e_{2,2}i_{2,2}\alpha_2+\cdots+e_{2,\mu}i_{2,\mu}\alpha_\mu\equiv 0 \pmod{i_2}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&e_{\nu,1}i_{\nu,1}\alpha_1+e_{\nu,2}i_{\nu,2}\alpha_2+\cdots+e_{\nu,\mu}i_{\nu,\mu}\alpha_\mu\equiv 0 \pmod{i_\mu}.
\end{aligned}\Sic{2x194}}

Durch diese Congruenzen sind, wie es sein muss, die Zahlen $\alpha_1,\Br  \alpha_2,\Br  \ldots\Br  \alpha_\mu$ nur nach den Moduln $c_1, c_2, \ldots c_\mu$ bestimmt, weil $i_{k,h}c_h=i_k c_{k,h}$ durch $i_k$ theilbar ist, und \emph{um die Indices aller Zahlen der Gruppe $\mathfrak{A}$ zu finden, hat man einfach alle Lösungen der Congruenzen \Go{\Here-e-2-22-3}{(3)} aufzusuchen.}

\UnitStart{c-2-4}{2}{Abschnitt 4. Cubische und biquadratische Abel’sche Körper.}{Band II, Abschnitt 4}
\NextFolio{2}{94}\ChapterHead{Vierter Abschnitt.}{Cubische und biquadratische Abel'sche Körper.}
\WSec{2}{23}{Cubische Kreistheilungskörper.}{Cubische Kreistheilungskörper.}
Die allgemeinen Untersuchungen, die in den letzten Paragraphen dargestellt sind, gestatten mannigfache Anwendungen auf specielle Fälle, von denen die einfachsten hier betrachtet werden sollen. Es ist dabei bemerkenswerth, dass schon die einfachsten Fälle, wenn man sie direct angreift, fast in dieselben Schwierigkeiten hineinführen, die wir durch die allgemeine Untersuchung überwunden haben.

Wir wollen zuerst die Aufgabe behandeln, alle \emph{cubischen Kreistheilungskörper, also alle Kreistheilungsperioden, die einer rationalen Gleichung $3^{\text{ten}}$ Grades genügen,} aufzufinden, und zwar so, dass von mehreren Ausdrücken, deren dieselbe Grösse fähig ist, der einfachste gesetzt wird.

Wir haben hier nur eine Invariante $i_1=3$, und nach den Vorschriften in der Zusammenstellung des \Go{\Here-s-2-21}{\S.\,21} dürfen in $m$ aufgenommen werden der Factor 9, nicht aber 3, ferner Primzahlen in beliebiger Menge von der Form $6N+1$, also die Primzahlen 7, 13, 19, 31, 37, 43, 61, 67, 73, 79, 97 . . ., und so bekommen wir also als geeignete Werthe von $m$ unter 200:
\[\begin{aligned}
m &= 7,\ 9,\ 13,\ 19,\ 31,\ 37,\ 43,\ 61,\ \mathbf{63},\ 67,\ 73,\ 79,\ \mathbf{91},\ 97,\ 103,\ 109,\\
&\quad \mathbf{117},\ 127,\ \mathbf{133},\ 139,\ 151,\ 157,\ 163,\ \mathbf{171},\ 181,\ 193,\ 199,
\end{aligned}\]
unter denen die Zahlen mit mehreren Primtheilern durch fetten Druck ausgezeichnet sind. Die kleinste Zahl $m$, in der mehr als zwei Primzahlen aufgehen, ist $7\cdot 9\cdot 13=819$.

\NFolio{2}{95}Verstehen wir also unter $q_1, q_2, q_3 \ldots$ Zahlen, die aus der Reihe der Zahlen 9 und der Primzahlen 7, 13, 19, 31 . . . genommen sind, so ist der allgemeine Ausdruck für $m$:
\Weq{}{1}{m = q_1\,q_2\,q_3\cdots q_\mu.}

Die Indexmoduln sind, wenn $q_1=9$ ist, $c_1=6$, $c_2=q_2-1$, $c_3=q_3-1 \ldots$ Wenn 9 und 7 unter den Factoren von $m$ nicht vorkommen, so fällt der Indexmodul 6 weg.

Die Grössen $\delta_{1,1},\Br  \delta_{1,2},\Br  \ldots \delta_{1,\mu}$ sind die grössten gemeinschaftlichen Theiler von $i_1=3$ mit den $c_1, c_2, \ldots c_\mu$; sie sind also alle $=3$, und es folgt nach \Go{\Here-e-2-21-11}{\S.\,21, (11)}:
\[i_{1,h}=1,\quad c_{1,h}=\tfrac{1}{3}\,c_1.
\Sic{2x195}\]

Die Matrix \Go{\Here-e-2-21-24}{\S.\,21, (24)} besteht hier nur aus der einen Verticalreihe $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$, und diese Grössen kann man beliebig wählen, wenn nur wenigstens eine darunter ist, die durch 3 untheilbar ist. Diese Zahlen $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$ sind übrigens nur nach dem Modul 3 bestimmt, und können also gleich 0, 1 oder 2 angenommen werden. Die Bedingung 6. des \Go{\Here-s-2-21}{\S.\,21} verlangt aber auch, dass, wenn $q_1=9$ ist, $c_{1,1}e_{1,1}=2e_{1,1}$ nicht durch 3 theilbar sein soll, und wenn $q_2$ eine Primzahl ist, dass
\[c_{1,2}\,e_{1,2}=\tfrac{1}{3}(q_2-1)\,e_{1,2}\]
nicht durch $q_2-1$ theilbar sei, d.\,h. also, es darf \emph{keine der Zahlen} $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$ durch 3 theilbar sein, und wir können für jede von ihnen $\pm 1$ wählen.

Um also die Indices $\alpha_1,\Br  \alpha_2,\Br  \ldots\Br  \alpha_\mu$ aller Zahlen $a$ zu finden, die in der Periode
\Weq{}{2}{\eta = \sum r^a}
vorkommen können, hat man nach \Go{\Here-e-2-22-3}{\S.\,22, (3)} alle Zahlen $\alpha$ (nach dem Modul 3) zu nehmen, die einer Congruenz
\Weq{e-2-23-3}{3}{\pm\alpha_1\pm\alpha_2\pm\alpha_3\cdots\pm\alpha_\mu\equiv 0 \pmod{3}}
genügen, wobei für \emph{eine bestimmte Gruppe eine Vorzeichen-Combination festgehalten werden muss}.

Die Anzahl der möglichen cubischen Körper hängt bei gegebenem $m$ nur von der Zahl $\mu$ der Indexmoduln ab und beträgt, da eines der Vorzeichen in \Go{\Here-e-2-23-3}{(3)} willkürlich angenommen werden kann, $2^{\mu-1}$.

Ganz ähnlich würde sich das Resultat gestalten, wenn man statt 3 eine andere Primzahl $p$ für $i_1$ setzen würde. Es würde dann nur in die Congruenz \Go{\Here-e-2-23-3}{(3)} an Stelle der doppelten Vorzeichen
\NFolio{2}{96}je ein volles Restsystem von $p$ (mit Ausschluss der 0) treten.

Wir wollen aber bei der Annahme $i_1=3$ stehen bleiben, und unter $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots\Br  \varepsilon_\mu$ irgend eine Combination der Zahlen $\pm 1$ verstehen. Dann können wir die Congruenz \Go{\Here-e-2-23-3}{(3)} auch so schreiben
\Weq{e-2-23-4}{4}{\varepsilon_1\alpha_1+\varepsilon_2\alpha_2+\cdots+\varepsilon_\mu\alpha_\mu\equiv 0 \pmod{3}.}

Die Zeichencombination $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots\Br  \varepsilon_\mu$, in der ein Zeichen willkürlich angenommen werden kann, da die gleichzeitige Aenderung aller Vorzeichen in \Go{\Here-e-2-23-4}{(4)} nichts ändert, bestimmt die einzelne Gruppe $\mathfrak{A}$, und offenbar sind diese Gruppen $\mathfrak{A}$ auch alle von einander verschieden. Denn ist z.\,B. in einer Gruppe $\varepsilon_1=\varepsilon_2=+1$, in einer anderen $\varepsilon_1=+1$, $\varepsilon_2=-1$, so enthält die erste die Zahlencombination:
\[\alpha_1\equiv 1,\quad \alpha_2\equiv -1,\quad \alpha_3\equiv 0,\quad \ldots\ \alpha_\mu\equiv 0 \pmod{3},\]
die in der zweiten nicht vorkommt.

Um die Gruppen $\mathfrak{A}$ definitiv zu finden, legt man ein System primitiver Wurzeln $g_1, g_2, \ldots g_\mu$ von $q_1, q_2, \ldots q_\mu$ zu Grunde und bestimmt $a$ nach dem Modul $m$ aus den Congruenzen:
\Weq{}{5}{\begin{aligned}
a &\equiv g_1^{\alpha_1} \pmod{q_1}\\
&\equiv g_2^{\alpha_2} \pmod{q_2}\\
&\cdots\cdots\cdots\cdots\cdots\\
&\equiv g_\mu^{\alpha_m} \pmod{q_\mu}.
\end{aligned}\Sic{2x196}}

Setzen wir, indem wir unter $\sigma$ einen der Reste 0, $\pm 1$ verstehen,
\Weq{e-2-23-6}{6}{\sigma \equiv \varepsilon_1\nu_1+\varepsilon_2\nu_2+\cdots+\varepsilon_\mu\nu_\mu \pmod{3},}
so besteht $\mathfrak{A}$ aus allen Zahlen $a$, deren Indices $\nu_1=\alpha_1,\Br  \nu_2=\alpha_2,\Br  \ldots\Br  \nu_\mu=\alpha_\mu$ der Bedingung $\sigma=0$ genügen. Die beiden anderen Werthe $\sigma=1$, $\sigma=-1$ bestimmen die beiden Nebengruppen
$\mathfrak{A}'$, $\mathfrak{A}''$ von $\mathfrak{A}$, so dass
\[\mathfrak{N} = \mathfrak{A} + \mathfrak{A}' + \mathfrak{A}''\]
ist. Ist $a'$ und $a''$ je eine Zahl aus $\mathfrak{A}'$ und $\mathfrak{A}''$, so ist $\mathfrak{A}'=\mathfrak{A}a'$, $\mathfrak{A}''=\mathfrak{A}a''$.

Wir bezeichnen nun mit $\eta$ die Kreistheilungsperiode, die zu $\mathfrak{A}$ gehört, und mit $\eta'$, $\eta''$ die conjugirten Perioden, also
\Weq{}{7}{\eta = \sum r^a,\quad \eta' = \sum r^{a'},\quad \eta'' = \sum r^{a''}.}

Wenn dann $\varrho$ eine imaginäre dritte Einheitswurzel ist, so erhalten wir die Resolvente
\[(\varrho, \eta) = \eta + \varrho\,\eta' + \varrho^2\,\eta'',\]
\NFolio{2}{97}und dafür können wir mit Benutzung der Bezeichnung \Go{\Here-e-2-23-6}{(6)} setzen
\Weq{e-2-23-8}{8}{(\varrho, \eta) = \sum\limits^{n}\, \varrho^{\sigma} r^n,}
worin $n$ alle Zahlen der Gruppe $\mathfrak{N}$ durchläuft, und in $\sigma$ für
$\nu_1, \nu_2 \ldots \nu_\mu$ jedesmal die Indices von $n$ zu setzen sind.

Es mögen nun mit $r_1, r_2, \ldots r_\mu$ primitive Einheitswurzeln der Grade
$q_1, q_2, \ldots q_\mu$ bezeichnet sein, und
\[r = r_1 r_2, \ldots r_\mu \Sic{2x199}\]
gesetzt werden. Dann lässt sich der Ausdruck \Go{\Here-e-2-23-8}{(8)} in ein Product zerlegen,
nämlich, wenn wir
\[n \equiv n_h \pmod{q_h}\]
setzen, in:
\Weq{e-2-23-9}{9}{(\varrho, \eta) = \sum\, \varrho^{\varepsilon_1 \nu_1} r_1^{n_1}\, \sum\, \varrho^{\varepsilon_2 \nu_2} r_2^{n_2} \ldots \sum\, r_\mu^{\varepsilon_\mu \nu_\mu} r_\mu^{n_\mu}.\Sic{2x197}}

Die Factoren dieses Productes sind nun genau die Resolventen, die wir in
\Go{\Here-s-1-172}{\S.\,172} des ersten Bandes untersucht haben, und wir erhalten, wenn wir
\Weq{}{10}{\sum\limits^{n_1}\, \varrho^{\nu_h} r^{n_h} = (\varrho, \eta_h), \quad h = 1, 2, \ldots \mu\Sic{2x198}}
setzen:
\Weq{e-2-23-11}{11}{(\varrho, \eta) = (\varrho^{\varepsilon_1}, \eta_1)(\varrho^{\varepsilon_2}, \eta_2) \ldots (\varrho^{\varepsilon_\mu}, \eta_\mu).}

Wenn wir hierauf die Formeln \Go{\Here-e-1-172-5}{(5)}, \Go{\Here-e-1-172-6}{(6)}, \Go{\Here-e-1-172-25}{(25)}, \Go{\Here-e-1-172-26}{(26) des eben angeführten
Paragraphen} anwenden, so erhalten wir:
\Weq{e-2-23-12}{12}{(\varrho, \eta)(\varrho^{-1}, \eta) = m,}
\Weq{e-2-23-13}{13}{\Tight (\varrho, \eta)^3 = m(a + b\varrho), \quad (\varrho^2, \eta)^3 = m(a + b\varrho^2),}
worin $a$ und $b$ gewisse ganze Zahlen sind, die sich aus den genannten
Formeln berechnen lassen, die aber nach der Wahl der $\varepsilon$
verschieden ausfallen.

Aus \Go{\Here-e-2-23-12}{(12)} und \Go{\Here-e-2-23-13}{(13)} folgt dann noch:
\Weq{e-2-23-14}{14}{m = a^2 - ab + b^2.}

Hiernach können wir die cubische Gleichung aufstellen, deren Wurzeln die
Grössen $\eta, \eta', \eta''$ sind. Sie möge lauten:
\Weq{e-2-23-15}{15}{\eta^3 - \alpha \eta^2 + \beta \eta - \gamma = 0,}
worin $\alpha, \beta, \gamma$ ganze Zahlen sind. Was zunächst $\alpha$
betrifft, so ist es gleich der Summe aller primitiven $m^{\text{ten}}$
Einheitswurzeln, also
\[\alpha = \sum\, r_1\, \sum\, r_2 \ldots \sum\, r_\mu,\]
und dieser Werth ist $= 0$ oder $= (-1)^{\mu}$,
je nachdem 9 unter den Factoren von $m$ vorkommt oder nicht. Die beiden
anderen Coëfficienten lassen sich ganz so berechnen, wie an der erwähnten
\NFolio{2}{98}Stelle gezeigt ist. Wir wollen hier die Rechnung in etwas
veränderter Form anordnen. Wir setzen:
\[\zeta = \eta - \frac{\alpha}{3},\]
was zur Folge hat, dass $(\varrho, \eta) = (\varrho, \zeta)$ ist, wegen
$1 + \varrho + \varrho^2 = 0$. Dann ergiebt sich für $\zeta$ die cubische
Gleichung:
\Weq{}{16}{\zeta^3 + P\zeta - Q = 0,}
worin
\Weq{}{17}{P = \beta - \frac{\alpha^2}{3}, \quad Q = \frac{2\alpha^3}{27} - \frac{\alpha\beta}{3} + \gamma.}

Nun ergiebt sich aus \Go{\Here-e-2-23-12}{(12)}:
\[\begin{aligned}
(\varrho, \zeta)(\varrho^{-1}, \zeta) = m &= \zeta^2 + \zeta'^2 + \zeta''^2 - \zeta\zeta' - \zeta\zeta'' - \zeta'\zeta'' \\
&= -3P
\end{aligned}\]
oder
\Weq{}{18}{P = -\frac{m}{3},}
und aus \Go{\Here-e-2-23-13}{(13)}, nach einigen einfachen Rechnungen, wenn
\[S = \zeta^2\zeta' + \zeta'^2\zeta'' + \zeta''^2\zeta, \quad S' = \zeta\zeta'^2 + \zeta'\zeta''^2 + \zeta''\zeta^2\]
gesetzt wird:
\[\begin{aligned}
m(a + b\varrho) &= 9Q + 3\varrho S + 3\varrho^2 S' \\
m(a + b\varrho^2) &= 9Q + 3\varrho^2 S + 3\varrho S' \\
0 &= 9Q + 3S + 3S',
\end{aligned}\]
woraus durch Addition:
\Weq{e-2-23-19}{19}{27Q = m(2a - b),}
und durch Subtraction der beiden ersten:
\Weq{}{20}{mb = 3(S - S') = 3(\zeta - \zeta')(\zeta'' - \zeta)(\zeta'' - \zeta').}

Wenn $m$ durch 9 theilbar ist, so ist $\alpha = 0$, und $P$ und $Q$ sind
\emph{ganze} Zahlen und $P$ durch 3 theilbar. Ist aber $m$ nicht durch 9 theilbar,
so sind erst $3P$ und $27Q$ ganze, nicht durch 3 theilbare Zahlen.

Ist $D$ die Discriminante der Gleichung \Go{\Here-e-2-23-15}{(15)}, also eine ganze Zahl, so ist
auch
\Weq{}{21}{\begin{aligned}
\sqrt{D} &= (\eta - \eta')(\eta'' - \eta)(\eta'' - \eta') = (\zeta - \zeta')(\zeta'' - \zeta)(\zeta'' - \zeta') \\
&= \frac{mb}{3}
\end{aligned}}
eine ganze Zahl, und also ist, wenn $m$ nicht durch 9 theilbar ist, $b$
durch 3 theilbar. Nun ist nach \Go{\Here-e-2-23-14}{(14)}
\Weq{e-2-23-22}{22}{\Folio{2}{99}4m = (2a - b)^2 + 3b^2,}
und wenn $m$ durch 9 theilbar ist, so ist $2a - b$ nach \Go{\Here-e-2-23-19}{(19)} durch 3
theilbar, und aus \Go{\Here-e-2-23-22}{(22)} folgt dann, dass auch in diesem Falle $b$ durch 3
theilbar ist. Wir können also in allen Fällen setzen
\[2a - b = A, \quad b = 3B,\]
so dass $A, B$ ganze Zahlen sind, die der Bedingung
\Weq{}{23}{4m = A^2 + 27B^2}
genügen, und die Gleichung für $\zeta$ wird dann
\Weq{}{24}{\zeta^3 - \frac{m}{3}\zeta - \frac{mA}{27} = 0,}
und für die Discriminante dieser Gleichung folgt
\Weq{}{25}{\sqrt{D} = mB.}

Um für die einfachsten Beispiele die Rechnung durchzuführen, nehmen wir für
$q_1 = 9, q_2 = 7, q_3 = 13$ aus \Go{\Here-s-1-172}{\S.\,172} des ersten Bandes die Werthe:
\[\begin{aligned}
q_1 &= 9, & a + b\varrho &= 3\varrho, \\
q_2 &= 7, & a + b\varrho &= -(1 + 3\varrho), \\
q_3 &= 13, & a + b\varrho &= -(4 + 3\varrho).
\end{aligned}\]

Daraus ergeben sich für $m = 63$ die beiden Werthe:
\[\begin{aligned}
m = 63:\quad a + b\varrho &= -3\varrho(1 + 3\varrho) = 9 + 6\varrho, \\
a + b\varrho &= -3\varrho(1 + 3\varrho^2) = -9 - 3\varrho,
\end{aligned}\]
für
\[\begin{aligned}
m = 91:\quad a + b\varrho &= (1 + 3\varrho)(4 + 3\varrho) = -5 + 6\varrho, \\
a + b\varrho &= (1 + 3\varrho)(4 + 3\varrho^2) = 10 + 9\varrho,
\end{aligned}\]
und für $m = 819$ die Werthe:
\[\begin{aligned}
a + b\varrho &= 3\varrho(1 + 3\varrho)(4 + 3\varrho) = -3(6 + 11\varrho), \\
&= 3\varrho(1 + 3\varrho)(4 + 3\varrho^2) = -3(9 - \varrho), \\
&= 3\varrho(1 + 3\varrho^2)(4 + 3\varrho) = 3(9 + 10\varrho), \\
&= 3\varrho(1 + 3\varrho^2)(4 + 3\varrho^2) = 3(6 - 5\varrho).
\end{aligned}\]

Daraus finden sich die cubischen Gleichungen für $\eta$ in diesen drei
Fällen:
\[\begin{aligned}
m = 63:\quad &\eta^3 - 21\eta - 28 = 0, & (\eta = \zeta) \\
&\eta^3 - 21\eta + 35 = 0, \\
m = 91:\quad &\eta^3 - \eta^2 - 30\eta + 64 = 0, & (\eta = \zeta + \tfrac{1}{3}) \\
&\eta^3 - \eta^2 - 30\eta - 27 = 0,
\end{aligned}\]
\[\Folio{2}{100}\begin{aligned}
m = 819:\quad &\eta^3 - 273\eta + 91 = 0, & (\eta = \zeta) \\
&\eta^3 - 273\eta + 91\cdot 19 = 0, \\
&\eta^3 - 273\eta + 91\cdot 8 = 0, \\
&\eta^3 - 273\eta + 91\cdot 17 = 0.
\end{aligned} \Sic{2x201}\]

Die Wurzeln dieser einzelnen Gleichungen findet man am besten aus der
Gleichung \Go{\Here-e-2-23-9}{(9)} oder \Go{\Here-e-2-23-11}{(11)}, indem man darin nach Potenzen von $\varrho$
ordnet, dabei aber nur $\varrho^3 = 1$, nicht $\varrho^2 + \varrho + 1 = 0$
benutzt.

So bekommt man z.\,B. für den Fall $m = 63$:
\[\begin{aligned}
(\varrho, \eta) &= (\eta_1 + \varrho\eta_1' + \varrho^2\eta_1'')(\eta_2 + \varrho\eta_2' + \varrho^2\eta_2'') \\
\text{oder} \\
&= (\eta_1 + \varrho\eta_1' + \varrho^2\eta_1'')(\eta_2 + \varrho\eta_2'' + \varrho^2\eta_2'),
\end{aligned}\]
worin
\[\begin{aligned}
\eta_1 &= r_1 + r_1^{-1}, & \eta_1' &= r_1^2 + r_1^{-2}, & \eta_1'' &= r_1^4 + r_1^{-4} \\
\eta_2 &= r_2 + r_2^{-1}, & \eta_2' &= r_2^3 + r_2^{-3}, & \eta_2'' &= r_2^2 + r_2^{-2}
\end{aligned}\]
zu setzen ist (Bd.~I, \Go{\Here-s-1-172}{\S.\,172}), und man findet so:
\[\begin{aligned}
\eta &= \eta_1\eta_2 + \eta_1'\eta_2'' + \eta_1''\eta_2' \\
\text{oder} \\
\eta &= \eta_1\eta_2 + \eta_1'\eta_2' + \eta_1''\eta_2''.
\end{aligned}\]

Um die Gruppen $\mathfrak{A}$ daraus zu finden, hat man zwei Zahlen $x, y$
so zu bestimmen, dass $7x + 9y = 1$ wird, und dann
\[r = r_1 r_2, \quad \text{also} \quad r_1 = r^{7x}, \ r_2 = r^{9y}\]
zu setzen. Nimmt man $x = 4, y = -3$ an, so erhält man für $x$ die beiden\Sic{2x200}
Werthe von $\eta$:
\[\begin{aligned}
\eta &= (r^{28} + r^{-28})(r^{27} + r^{-27}) + (r^7 + r^{-7})(r^9 + r^{-9}) \\
&\qquad + (r^{14} + r^{-14})(r^{18} + r^{-18}) \\
\eta &= (r^{28} + r^{-28})(r^{27} + r^{-27}) + (r^7 + r^{-7})(r^{18} + r^{-18}) \\
&\qquad + (r^{14} + r^{-14})(r^9 + r^{-9}),
\end{aligned}\]
also
\[\mathfrak{A} = \pm 1, \ \pm 8, \ \pm 2, \ \pm 16, \ \pm 4, \ \pm 32,\]
oder
\[\mathfrak{A} = \pm 1, \ \pm 8, \ \pm 11, \ \pm 25, \ \pm 5, \ \pm 23.\]

Die beiden Gruppen können durch die Potenzen von 2 und von 11 dargestellt\Sic{2x202}
werden.

Die cubischen Gleichungen, deren Bildungsgesetze wir jetzt kennen gelernt
haben, enthalten mit ihren Tschirnhausen-Transformationen \emph{alle
cubischen Kreistheilungsgleichungen}. Aber diese Gleichungen sind auch alle
von einander
\NFolio{2}{101}verschieden und können nicht durch Tschirnhausen-Transformation in einander übergeführt werden, weil sie zu primären Theilern von verschiedenen vollen Kreistheilungskörpern gehören, oder, wenn sie in demselben vollen Kreistheilungskörper enthalten sind, verschiedene Gruppen haben.

Man kann freilich noch aus anderen Einheitswurzeln Kreistheilungsperioden bilden, die zu cubischen Gleichungen führen. Diese Perioden können aber durch niedrigere Einheitswurzeln ausgedrückt werden, und sind nicht primär. So erhält man z.\,B., wenn $r$ eine $35^{\text{ste}}$ Einheitswurzel ist, eine Periode von 8 Gliedern, deren Exponenten aus den Potenzen von $-8$ gebildet sind:
\[\eta = r + r^{-1} + r^6 + r^{-6} + r^8 + r^{-8} + r^{13} + r^{-13},\]
die also auch einer cubischen Gleichung genügt.

Es ist aber
\[1 + r^7 + r^{-7} + r^{14} + r^{-14} = 0,\]
und wenn man diese Gleichung mit $(r^{15} + r^{-15})$ multiplicirt:
\[r^{15} + r^{-15} + r + r^{-1} + r^6 + r^{-6} + r^8 + r^{-8} + r^{13} + r^{-13} = 0,\]
also
\[\eta = -(r^{15} + r^{-15}),\]
was unter den Perioden der $7^{\text{ten}}$ Einheitswurzeln schon vorkommt. Diese Erscheinung erklärt sich daraus, dass $m = 35$ nicht die in \Go{\Here-s-2-21}{\S.\,21} verlangte Eigenschaft hat, dass $q - 1$ für alle in $m$ aufgehenden Primzahlen $q$ durch 3 theilbar ist.

\WSec{2}{24}{Biquadratische Kreistheilungskörper.}{Biquadratische Kreistheilungskörper.}
Bei den biquadratischen Kreistheilungsgleichungen hat man zwei Arten zu unterscheiden. Wir können zwei Invarianten $i_1 = i_2 = 2$ oder nur eine Invariante $i_1 = 4$ annehmen. Wir wollen den ersten Fall voranschicken.

Für $m$ haben wir in diesem Falle nach der Zusammenstellung \Go{\Here-s-2-21}{\S.\,21} folgende Bedingungen:

$m$ kann ungerade sein, durch 4 oder durch 8, aber durch keine höhere Potenz von 2 theilbar sein. Keine ungerade Primzahl kann mehr als einmal in $m$ aufgehen, und es müssen mindestens zwei Indexmoduln vorhanden sein; also müssen ausser in
\NFolio{2}{102}dem Falle $m = 8$ mindestens zwei verschiedene Primzahlen in $m$ enthalten sein.

Setzen wir:
\[m = q_1\, q_2 \cdots q_\mu,\]
wenn $m$ ungerade oder nur durch 4 theilbar ist,
\[m = q_2\, q_3 \cdots q_\mu,\]
wenn $m$ durch 8 theilbar ist, so dass $q_1 = 4$ sein kann und in der zweiten Formel $q_2 = 8$ ist, während die übrigen $q$ ungerade Primzahlen sind, so sind die Indexmoduln in den drei Fällen:
\[\begin{aligned}
& q_1 - 1,\quad q_2 - 1,\ \ldots,\ q_\mu - 1\\
& 2\phantom{{}_1 -{}1,}\ ,\quad q_2 - 1,\ \ldots,\ q_\mu - 1\\
& 2,\quad 2\phantom{{}_1 -{}1}\ ,\quad q_3 - 1,\ \ldots,\ q_\mu - 1.
\end{aligned}\]

Weil hiernach alle Indexmoduln durch 2 theilbar sind, so sind die Bedingungen für $m$ erschöpft.

Es ist [\Go{\Here-e-2-21-11}{\S.\,21, (11)}]:
\Weq{}{1}{\delta_{k,h} = 2,\ i_{k,h} = 1,\ c_{k,h} = \tfrac{1}{2} c_h,\ k = 1, 2,\ h = 1, 2, \ldots \mu.}

Nun hat man die Grössen $e_{k,h}$ so zu bestimmen, dass aus der Matrix
\Weq{e-2-24-2}{2}{\begin{array}{cccc}
e_{1,1}, & e_{1,2}, & \ldots & e_{1,\mu}\\
e_{2,1}, & e_{2,2}, & \ldots & e_{2,\mu}
\end{array}}
wenigstens eine ungerade zweireihige Determinante gebildet werden kann.

Damit $\mathfrak{A}$ primärer Theiler von $\mathfrak{N}$ sei, kommt noch die Bedingung \Go{\Here-s-2-21}{\S.\,21}, 6. hinzu, wo nun zu unterscheiden ist, ob $m$ durch 8 theilbar ist oder nicht. Ist $m$ durch 8 theilbar, so ist die Anzahl der Indexmoduln um eins grösser, als die Anzahl der Primfactoren von $m$, und es giebt einen Indexmodul, dem kein Primfactor von $m$ entspricht; im anderen Falle stimmen beide Zahlen überein. Nach \Go{\Here-s-2-21}{\S.\,21}, 6. hat man die $e_{k,h}$ so zu wählen, dass in keinem der Paare
\[e_{1,1}, e_{2,1};\ e_{1,2}, e_{2,2};\ \ldots\ e_{1,\mu}, e_{2,\mu},\]
denen ein Primfactor von $m$ entspricht, beide Zahlen gerade sind. Wenn $m$ durch 8 theilbar ist, so ist ein dem Indexmodul $c_k = 2$ entsprechendes Paar darunter, dem keine solche Beschränkung auferlegt ist.

Sind die Zahlen $e_{k,h}$ (nach dem Modul 2) so bestimmt, so
\NFolio{2}{103}erhält man nach \Go{\Here-s-2-22}{\S.\,22} für die Indices der Zahlen in $\mathfrak{A}$ die beiden Congruenzen:
\Weq{e-2-24-3}{3}{\begin{aligned}
e_{1,1}\alpha_1 + e_{1,2}\alpha_2 + \cdots + e_{1,\mu}\alpha_\mu &\equiv 0\\
e_{2,1}\alpha_1 + e_{2,2}\alpha_2 + \cdots + e_{2,\mu}\alpha_\mu &\equiv 0
\end{aligned} \pmod{2}.}

Um die Zahl der möglichen Gruppen $\mathfrak{A}$ zu ermitteln, bedenke man, dass man die Relationen \Go{\Here-e-2-24-3}{(3)}, ohne ihren Inhalt zu ändern, durch zwei von einander unabhängige lineare Combinationen ersetzen kann. Danach kann man eines der Zahlenpaare in der Matrix \Go{\Here-e-2-24-2}{(2)}, z.\,B. $e_{1,1}, e_{2,1} = 1, 0$ annehmen und so für \Go{\Here-e-2-24-2}{(2)} setzen:
\[\begin{array}{cccc}
1, & e_{1,2}, & \ldots & e_{1,\mu}\\
0, & e_{2,2}, & \ldots & e_{2,\mu}.
\end{array}\]

Jetzt kann man für die $e_{2,2} \ldots e_{2,\mu}$ irgend eine Combination der Zahlen 0, 1 setzen, mit Ausnahme der einen, bei der alle $e_{2,h} = 0$ werden. Zu jedem $e_{2,h} = 0$ muss das zugehörige $e_{1,h} = 1$ sein, während einem $e_{2,h} = 1$ ein $e_{1,h} = 0$ oder $= 1$ entsprechen kann. Die Anzahl der auf diese Weise entstandenen Combinationen ist:
\[1 + (\mu - 1)2 + \frac{(\mu - 1)(\mu - 2)}{1\cdot 2} 2^2 + \cdots + 2^{\mu - 1} - 1 = 3^{\mu - 1} - 1.\]

Nun kann man aber die zweite der Gleichungen \Go{\Here-e-2-24-3}{(3)}, ohne ihre Bedeutung zu ändern, zu der ersten noch addiren, so dass also je zwei der gewonnenen Combinationen dieselbe Gruppe ergeben. Es bleiben also
\Weq{}{4}{\frac{3^{\mu - 1} - 1}{2}}
verschiedene Combinationen der $e_{h,k}$\Sic{2x203}, die auch, wie leicht einzusehen ist, zu verschiedenen Gruppen $\mathfrak{A}$ führen. Denn angenommen, man habe das eine Mal $e_{1,2}, e_{2,2} = 1, 0$, das andere Mal $= 0, 1$ genommen, so genügt der ersten Annahme $\alpha_1 = 0,\Br  \alpha_2 = 1,\Br  \alpha_3 = 0,\Br  \ldots\Br  \alpha_\mu = 0$\Sic{2x204}, was der zweiten nicht genügt.

Die Zahl, die wir eben bestimmt haben, ist nur dann erschöpfend, wenn $m$ nicht durch 8 theilbar ist, weil dabei angenommen ist, dass dabei niemals $e_{1,h}, e_{2,h} = 0, 0$ sei. Wenn aber $m$ durch 8 theilbar ist, dann kann bei einem Paare diese Werthcombination vorkommen, und wir müssen also noch die Fälle hinzufügen, die durch
\[\begin{array}{ccccc}
1 & 0 & e_{1,3} & \ldots & e_{1,\mu}\\
0 & 0 & e_{2,3} & \ldots & e_{2,\mu}
\end{array}\]
\NFolio{2}{104}angedeutet sind, und deren Zahl man ebenso wie oben
\[= \frac{3^{\mu - 2} - 1}{2}\]
findet. Wenn also $m$ durch 8 theilbar ist, so ist die Gesammtzahl der Gruppen $\mathfrak{A}$
\Weq{e-2-24-5}{5}{\frac{3^{\mu - 1} - 1}{2} + \frac{3^{\mu - 2} - 1}{2} = 2\cdot 3^{\mu - 2} - 1.}

Die kleinsten Werthe, die $m$ in diesem Falle annehmen kann, sind
\[m = 8, 12, 15, 20, 21, 24, 28, 33, 35, 39, 40, 44 \ldots\]

Die kleinste Zahl, die zu mehr als einer solchen Gruppe Anlass giebt, ist $m = 24$, für die man $\mu = 3$ hat, und die also nach \Go{\Here-e-2-24-5}{(5)} fünf verschiedene Gruppen giebt. Man erhält nämlich folgende zulässige und von einander verschiedene Combinationen der $e_{h,k}$\Sic{2x205}:
\[\begin{array}{ccccc}
1\ 0\ 1 & 1\ 1\ 0 & 1\ 1\ 0 & 1\ 0\ 0 & 1\ 0\ 0\\
0\ 1\ 0, & 0\ 0\ 1, & 0\ 1\ 1, & 0\ 1\ 1, & 0\ 0\ 1,
\end{array}\]
was zu folgenden Bestimmungen über die Indices führt:
\[\begin{aligned}
& \alpha_1 \equiv \alpha_3,\quad \alpha_2 \equiv 0,\\
& \alpha_1 \equiv \alpha_2,\quad \alpha_3 \equiv 0,\\
& \alpha_1 \equiv \alpha_2 \equiv \alpha_3, \pmod{2}\\
& \alpha_1 \equiv 0,\quad \alpha_2 \equiv \alpha_3\\
& \alpha_1 \equiv 0,\quad \alpha_3 \equiv 0,
\end{aligned}\]
und wenn man also die Zahlen $a$ durch die Congruenzen
\[a \equiv (-1)^{\alpha_2} 5^{\alpha_1} \pmod{8}, \quad a \equiv 2^{\alpha_3} \pmod{3}\]
bestimmt, so ergeben sich folgende fünf zweigliedrige Gruppen:
\[\begin{aligned}
\mathfrak{A}_1 &= 1,\ 5\\
\mathfrak{A}_2 &= 1,\ 19\\
\mathfrak{A}_3 &= 1,\ 11\\
\mathfrak{A}_4 &= 1,\ 23\\
\mathfrak{A}_5 &= 1,\ 7.
\end{aligned}\]

Um die Perioden $\eta$ zu berechnen, können wir ähnlich verfahren, wie \Go{\Here-s-2-23}{im vorigen Paragraphen}. Wir bezeichnen mit $\nu_1, \nu_2, \ldots \nu_\mu$ die Indices einer Zahl $n$ und setzen
\[\begin{aligned}
e_{1,1} \nu_1 + e_{1,2} \nu_2 + \cdots + e_{1,\mu} \nu_\mu &= \sigma_1,\\
e_{2,1} \nu_1 + e_{2,2} \nu_2 + \cdots + e_{2,\mu} \nu_\mu &= \sigma_2,
\end{aligned}\]
\NFolio{2}{105}und erhalten, wenn $\varepsilon_1$, $\varepsilon_2$ den Werth 0 oder 1 haben, die Resolventen
\Weq{}{6}{\begin{aligned}
\Omega_{\varepsilon_1,\varepsilon_2} &= \sum\limits^{n} (-1)^{\varepsilon_1\sigma_1+\varepsilon_2\sigma_2}\, r^n\\
&= \eta + (-1)^{\varepsilon_1}\eta' + (-1)^{\varepsilon_2}\eta'' + (-1)^{\varepsilon_1+\varepsilon_2}\eta'''.
\end{aligned}}

Ist nun $m = q_1\, q_2 \ldots q_\mu$ nicht durch 8 theilbar, so können
wir, wenn $r_1, r_2, \ldots r_\mu$ primitive Wurzeln der Grade $q_1, q_2, \ldots q_\mu$
bedeuten,
\[r = r_1\, r_2 \ldots r_\mu\]
setzen, ferner
\[\begin{aligned}
n &\equiv n_1 \pmod{q_1}\\
&\equiv n_2 \pmod{q_2}\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
&\equiv n_\mu \pmod{q_\mu},
\end{aligned}\]
wodurch sich ergiebt:
\Weq{}{7}{\Omega_{\varepsilon_1,\varepsilon_2} = \prod\limits_{1,\,\mu}^{h} \sum\limits^{n_h} (-1)^{\nu_h(\varepsilon_1 e_{1,h}+\varepsilon_2 e_{2,h})}\, r_h^{n_h}.}

Die einzelnen Factoren dieses Productes sind die in \Go{\Here-s-2-171}{\S.\,171}
(Bd.~I) bestimmten Gauss'schen Summen, die dort durch
Quadratwurzeln ausgedrückt sind. Nur wenn $q_1 = 4$ ist und
$\varepsilon_1\, e_{1,1} + \varepsilon_2\, e_{1,2} = 0$\Sic{2x206}, ist $\Omega_{\varepsilon_1,\varepsilon_2} = 0$.

Ist aber $m$ durch 8 theilbar und
\[m = q_2\, q_3 \ldots q_\mu, \quad q_2 = 8,\]
so erhält man, wenn man $r = r_2\, r_3 \ldots r_\mu$ setzt:
\[\begin{aligned}
\Omega_{\varepsilon_1,\varepsilon_2} &= \sum\limits^{n_2} (-1)^{\varepsilon_1(e_{1,1}\nu_1+e_{1,2}\nu_2)}(-1)^{\varepsilon_2(e_{2,1}\nu_1+e_{2,2}\nu_2)}\, r_2^{n_2}\\
&\times \prod\limits_{3,\,\mu}^{h} \sum\limits^{n_h} (-1)^{\nu_h(\varepsilon_1 e_{1,h}+\varepsilon_2 e_{2,h})}\, r_h^{n_h}.
\end{aligned}\]

In den fünf oben aufgestellten Gruppen, die zu $m = 24$
gehören, kann man die Perioden aus dieser Formel oder auch
leicht direct berechnen, wenn man
\[r = e^{\frac{\pi i}{12}} = e^{\frac{\pi i}{3}}\, e^{-\frac{\pi i}{4}}\]
setzt. Man erhält dann für die fünf Grössen:
\[\mathfrak{A}_1)\quad \eta = \frac{(1+i)\sqrt{3}}{\sqrt{2}}\]
\[\Tight \mathfrak{A}_2)\quad \eta = \frac{\sqrt{3}-i}{\sqrt{2}}\]
\[\Folio{2}{106}\mathfrak{A}_3)\quad \eta = i\,\frac{\sqrt{3}-1}{\sqrt{2}}\]
\[\Tight \mathfrak{A}_4)\quad \eta = \frac{1+\sqrt{3}}{\sqrt{2}}\]
\[\Tight \mathfrak{A}_5)\quad \eta = \frac{1+i\sqrt{3}}{\sqrt{2}}.\]

Es soll nun zuletzt noch der Fall einer einzigen Invariante
$i_1 = 4$ betrachtet werden. Die Bedingungen für $m$ bestehen
dann einfach darin, dass $m$ durch 4, 8, 16, aber keine höhere
Potenz von 2 theilbar sein kann, dass ungerade Primzahlen nur
einfach in $m$ aufgehen können, und dass mindestens einer der
Indexmoduln durch 4 theilbar sein muss. Die ersten Werthe
sind also
\[m = 5,\ 13,\ 15,\ 16,\ 17,\ 20,\ 29,\ 33,\ 37,\ 39,\ 40\ \ldots \Sic{2x207}\]

Wir wollen annehmen, es seien von den Indexmoduln
$c_1, c_2, \ldots c_\varrho$ durch 4 theilbar, $c_{\varrho+1},\Br  c_{\varrho+2},\Br  \ldots\Br  c_\mu$ durch 2, aber
nicht durch 4 theilbar. Es muss dann $\varrho$ mindestens gleich 1
sein, und folglich ist
\[\begin{aligned}
&\delta_{1,1} = \delta_{1,2} = \cdots = \delta_{1,\varrho} = 4, \quad \delta_{1,\varrho+1} = \cdots = \delta_{1,\mu} = 2\\
&i_{1,1} = i_{1,2} = \cdots = i_{1,\varrho} = 1, \quad i_{1,\varrho+1} = \cdots = i_{1,\mu} = 2\\
&c_{1,1} = \frac{c_1}{4}, \cdots\cdots, c_{1,\varrho} = \frac{c_\varrho}{4}, \quad c_{1,\varrho+1} = \frac{c_{\varrho+1}}{2}, \cdots, c_{1,\mu} = \frac{c_\mu}{2}.
\end{aligned}\]

Nun sind die $e_{1,h}$ so zu bestimmen, dass von den Zahlen
\[e_{1,1}, e_{1,2}, \ldots e_{1,\varrho}\]
wenigstens eine ungerade ist, und dass (wegen \Go{\Here-s-2-21}{\S.\,21}, 6.) von den
Zahlen
\[e_{1,1}, e_{1,2}, \ldots e_{1,\varrho}\]
keine durch 4, und von den
\[e_{1,\varrho+1}, e_{1,\varrho+2}, \ldots e_{1,\mu}\]
keine durch 2 theilbar sei. Eine Ausnahme bildet hierbei wieder
im Falle, wo $m$ durch 8 oder durch 16 theilbar ist, die Zahl $e_{1,h}$,
der keiner der Primfactoren von $m$ entspricht, die auch gerade
sein kann.

Dann erhalten wir für die Indices $\alpha$ der Zahlen $a$ die Congruenz:
\[e_{1,1}\alpha_1 + \cdots + e_{1,\varrho}\alpha_\varrho + 2\,(e_{1,\varrho+1}\alpha_{\varrho+1} + \cdots + e_{1,\mu}\alpha_\mu) \equiv 0 \pmod{4}.\]

\NFolio{2}{107}Nehmen wir als Beispiel $m = 48$, so haben wir zwei Möglichkeiten, nämlich:
\[\begin{aligned}
e_{1,1} &= 1, & e_{1,2} &= 0, & e_{1,3} &= 1\\
e_{1,1} &= 1, & e_{1,2} &= 1, & e_{1,3} &= 1,
\end{aligned}\]
und man findet aus ihnen die beiden Gruppen:
\[\begin{aligned}
\mathfrak{A}_1 &= 1,\ 17,\ 31,\ 47\\
\mathfrak{A}_2 &= 1,\ \ 7,\ 41,\ 47.
\end{aligned} \Sic{2x208}\]

\WSec{2}{25}{Cubische Abel'sche Gleichungen.}{Cubische Abel’sche Gleichungen.}
Wir wollen diese Betrachtungen über die cubischen und
biquadratischen Kreistheilungsgleichungen mit dem Beweise eines
merkwürdigen Satzes abschliessen, der geeignet ist, diesen Gleichungen
ein weit höheres und allgemeineres Interesse zu verleihen
und der ein specieller Fall eines ganz allgemeinen Satzes
ist, den wir erst später kennen lernen werden.

Der Satz lautet so:

\emph{Alle cubischen und biquadratischen Abel'schen
Gleichungen im Körper der rationalen Zahlen sind
Kreistheilungsgleichungen.}

Dadurch gewinnen die Resultate der beiden letzten Paragraphen
einen höheren Werth. Es folgt dann nämlich, dass
durch die dort gebildeten Kreistheilungsperioden $\eta$ \emph{alle Abel'schen
Zahlkörper} dritten und vierten Grades dargestellt sind,
dass andere als die dort besprochenen Körper dieser Art nicht
existiren.

Die Möglichkeit, diesen Satz für die speciellen Fälle der
cubischen und biquadratischen Gleichungen einfach und ohne
weitere Vorbereitung zu beweisen, beruht darauf, dass in den
Körpern der dritten und vierten Einheitswurzeln $R(\varrho)$, $R(i)$ dieselben
Gesetze der Zerlegung der Zahlen in ihre Primfactoren
gelten, wie in den Körpern der rationalen Zahlen, wie in den
\Go{\Here-s-1-173}{\S\S.\,173}, 174 des ersten Bandes nachgewiesen ist. Es ist darum
auch von Interesse, diese besonderen Fälle genauer zu betrachten,
weil dadurch der Gang und das Ziel des später beizubringenden
allgemeinen Beweises deutlicher erkannt wird.

\NFolio{2}{108}Beginnen wir also mit den cubischen Gleichungen, und verstehen
unter $x_0, x_1, x_2$ die Wurzeln irgend einer Abel'schen Gleichung dritten Grades. Da 3 eine Primzahl ist, so muss die
Gleichung cyklisch sein, d.\,h. \emph{die cyklischen Functionen
der Grössen} $x_0, x_1, x_2$ \emph{sind rationale Zahlen.}

Bezeichnen wir mit $\varrho$ eine imaginäre dritte Einheitswurzel,
so haben wir die beiden Resolventen
\Weq{}{1}{\begin{aligned}
(\varrho, x_0) &= x_0 + \varrho\, x_1 + \varrho^2 x_2\\
(\varrho^2, x_0) &= x_0 + \varrho^2 x_1 + \varrho\, x_2,
\end{aligned}}
deren Cuben also Zahlen des Körpers $R(\varrho)$ und deren Product
eine rationale Zahl sein muss.

Wir setzen demnach, indem wir mit $a, b, c$ rationale (ganze
oder gebrochene) Zahlen bezeichnen,
\Weq{e-2-25-2}{2}{\begin{aligned}
(\varrho, x_0)^3 &= a + b\varrho\\
(\varrho^2, x_0)^3 &= a + b\varrho^2\\
(\varrho, x_0)(\varrho^2, x_0) &= c,
\end{aligned}}
also auch
\Weq{e-2-25-3}{3}{(a+b\varrho)(a+b\varrho^2) = c^3.}

Nun haben wir im Körper $R(\varrho)$ ausser den sechs Einheiten
\[\pm 1,\ \pm\varrho,\ \pm\varrho^2,\]
die alle als Potenzen von $-\varrho$ dargestellt werden können, die
Primzahlen $\sqrt{-3} = \varrho - \varrho^2$, die reellen Primzahlen $q$ von der
Form $3N+2$ und die beiden complexen Factoren der reellen
Primzahlen $p$ von der Form $3N+1$. Die Zerlegung dieser
Primzahlen in die beiden complexen Factoren $\pi, \pi'$:
\Weq{}{4}{p = \pi\pi'}
haben wir im \Go{\Here-s-1-172}{\S.\,172} des ersten Bandes dargestellt in der Form
\Weq{}{5}{p = \psi_1(\varrho)\,\psi_1(\varrho^2).}

Wir können also
\Weq{e-2-25-6}{6}{\pi = \psi_1(\varrho), \quad \pi' = \psi_1(\varrho^2),}
setzen und haben dadurch unter den verschiedenen zu $\pi$ associirten
Zahlen eine bestimmte ausgewählt, und diese Zahlen
$\pi, \pi'$ stehen in einer bestimmten Beziehung zu den Kreistheilungsperioden
der $p^{\text{ten}}$ Einheitswurzeln $\eta$:
\Weq{e-2-25-7}{7}{(\varrho, \eta)^3 = p\pi, \quad (\varrho^2, \eta)^3 = p\pi'}
[Bd.~I, \Go{\Here-e-1-172-5}{\S.\,172, (5)}].

\NFolio{2}{109}Nun ist $a + b\varrho$ eine ganze oder gebrochene Zahl des Körpers $R(\varrho)$.
Wenn wir Zähler und Nenner dieser Zahl in ihre Primfactoren zerlegen, gemeinsame
Factoren wegheben, und wenn wir unter $q_1, q_2, \ldots$ reelle Primzahlen der
Form $3N+2$, unter $\pi_1,\Br  \pi_1',\Br  \pi_2,\Br  \pi_2',\Br  \ldots$ conjugirte Paare
imaginärer Primzahlen der Form \Go{\Here-e-2-25-6}{(6)} verstehen, so erhalten wir
\Weq{e-2-25-8}{8}{\begin{aligned}
a + b\varrho &= (-\varrho)^\lambda (\sqrt{-3})^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1} \pi_1'^{t_1'} \pi_2^{t_2} \pi_2'^{t_2'} \ldots \\
a + b\varrho^2 &= (-\varrho^2)^\lambda (-\sqrt{-3})^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1'} \pi_1'^{t_1} \pi_2^{t_2'} \pi_2'^{t_2} \ldots
\end{aligned}}
worin
\[\lambda, \ n, \ s_1, \ s_2 \ldots t_1, \ t_1', \ t_2, \ t_2' \ldots\]
ganze positive oder negative Zahlen sind.

Nun ist aber nach \Go{\Here-e-2-25-3}{(3)} das Product der beiden Zahlen \Go{\Here-e-2-25-8}{(8)} der Cubus einer
rationalen Zahl, und dies giebt, da eine rationale Zahl nur auf eine Art in
Primfactoren zerlegbar ist, die folgenden Bedingungen:
\Weq{}{8}{\begin{aligned}
n &\equiv 0, \quad s_1 \equiv 0, \quad s_2 \equiv 0 \ldots \\
t_1+t_1' &\equiv 0, \quad t_2+t_2' \equiv 0 \ldots \pmod{3},
\end{aligned}}
und wir setzen also
\Weq{}{9}{\begin{aligned}
n &= 3\mu, \quad s_1 = 3\sigma_1, \quad s_2 = 3\sigma_2 \ldots \\
t_1+t_1' &= 3\tau_1, \quad t_2+t_2' = 3\tau_2 \ldots,
\end{aligned}}
so dass $n,\Br  \sigma_1,\Br  \sigma_2 \ldots \tau_1,\Br  \tau_2 \ldots$\Sic{2x209} ganze Zahlen sind.
Nun ist nach den Formeln \Go{\Here-e-2-25-7}{(7)}:
\Weq{}{10}{\begin{aligned}
\pi^t \pi'^{t'} &= p^{-(t+t')} (\varrho,\eta)^{3t} (\varrho^2,\eta)^{3t'} \\
\pi^{t'} \pi'^{t} &= p^{-(t+t')} (\varrho,\eta)^{3t'} (\varrho^2,\eta)^{3t}.
\end{aligned}}

Bezeichnen wir endlich noch mit $\varepsilon$ eine $9^{\text{te}}$
Einheitswurzel, so können wir
\[-\varrho = (-\varepsilon)^3\]
setzen, und stellen dadurch $a+b\varrho$ und $a+b\varrho^2$ als Cuben dar. Wir
erhalten also nach \Go{\Here-e-2-25-2}{(2)}:
\Weq{e-2-25-11}{11}{(\varrho, x_0)^3 = (-\varepsilon)^{3\lambda} (\sqrt{-3})^{3\mu} q_1^{3\sigma_1} q_2^{3\sigma_2} \ldots p_1^{-3\tau_1} p_2^{-3\tau_2} \ldots H_1^3,}
worin
\Weq{}{12}{H_1 = (\varrho,\eta_1)^{t_1} (\varrho^2,\eta_1)^{t_1'} (\varrho,\eta_2)^{t_2} (\varrho^2,\eta_2)^{t_2'} \ldots}
eine Kreistheilungszahl ist. Bezeichnen wir mit $H_2$ die aus $H_1$ durch
Vertauschung von $\varrho$ mit $\varrho^2$ hervorgehende Zahl, so ist $H_1 H_2$
eine rationale Zahl.

Wenn wir aus \Go{\Here-e-2-25-11}{(11)} die dritte Wurzel ziehen, so folgt, da hierbei noch eine
dritte Einheitswurzel $\varrho_1$ als Factor auftreten kann,
\Weq{e-2-25-13}{13}{(\varrho, x_0) = (-\varepsilon)^\lambda \varrho_1 (\sqrt{-3})^\mu q_1^{\sigma_1} q_2^{\sigma_2} \ldots p_1^{-\tau_1} p_2^{-\tau_2} \ldots H_1,}
\NFolio{2}{110}und ebenso erhalten wir
\Weq{e-2-25-14}{14}{(\varrho^2, x_0) = (-\varepsilon^2)^\lambda \varrho_2 (-\sqrt{-3})^\mu q_1^{\sigma_1} q_2^{\sigma_2} \ldots p_1^{-\tau_1} p_2^{-\tau_2} \ldots H_2.}

Weil das Product dieser beiden Ausdrücke rational sein muss, so ergiebt sich
noch zwischen den Einheitswurzeln $\varrho, \varrho_1, \varrho_2$ die Relation
\[\varrho^\lambda \varrho_1 \varrho_2 = 1.\]

Setzen wir
\Weq{e-2-25-15}{15}{x_0 + x_1 + x_2 = A,}
so ist auch $A$ eine rationale Zahl, und aus \Go{\Here-e-2-25-13}{(13)}, \Go{\Here-e-2-25-14}{(14)}, \Go{\Here-e-2-25-15}{(15)} folgt, dass
\Weq{}{16}{\begin{aligned}
x_0 &= \tfrac{1}{3}\left[A + (\varrho, x_0) + (\varrho^2, x_0)\right] \\
x_1 &= \tfrac{1}{3}\left[A + \varrho^2 (\varrho, x_0) + \varrho (\varrho^2, x_0)\right] \\
x_2 &= \tfrac{1}{3}\left[A + \varrho (\varrho, x_0) + \varrho^2 (\varrho^2, x_0)\right]
\end{aligned}}
Kreistheilungzahlen\Sic{2x210} sind.
Aus den Formeln \Go{\Here-e-2-25-13}{(13)}, \Go{\Here-e-2-25-14}{(14)} können wir die Zusammensetzung dieser Zahlen aus den
Perioden $\eta_1, \eta_2, \ldots$ ersehen. Ein näheres Eingehen auf diesen
Gegenstand ist aber nicht mehr erforderlich, weil wir schon im \Go{\Here-s-2-23}{\S.\,23} alle
Kreistheilungszahlen, die cubischen Gleichungen genügen, vollständig gebildet
haben.

\WSec{2}{26}{Biquadratische Abel'sche Gleichungen.}{Biquadratische Abel’sche Gleichungen.}
Ganz ähnlich kann der Beweis des entsprechenden Satzes für die biquadratischen
Abel'schen Gleichungen geführt werden. Nur sind hier zwei Fälle zu
unterscheiden, nämlich Gleichungen mit nicht cyklischer Gruppe, und
Gleichungen mit cyklischer Gruppe.

Für die nicht cyklischen Abel'schen Gleichungen mit den Wurzeln $x_0, x_1, x_2,
x_3$ ist die Gruppe:
\Weq{}{1}{1, \ \ (0,1)(2,3), \ \ (0,2)(1,3), \ \ (0,3)(1,2),}
und es sind also die drei Quadrate
\Weq{e-2-26-2}{2}{\begin{aligned}
(x_0+x_1-x_2-x_3)^2 &= a \\
(x_0-x_1+x_2-x_3)^2 &= b \\
(x_0-x_1-x_2+x_3)^2 &= c
\end{aligned}}
und das Product
\Weq{e-2-26-3}{3}{(x_0+x_1-x_2-x_3)(x_0-x_1+x_2-x_3)(x_0-x_1-x_2+x_3) = c,\Sic{2x211}}
\NFolio{2}{111}und ferner die Summe
\Weq{}{4}{x_0 + x_1 + x_2 + x_3 = 4A}
rationale Zahlen.

Wenn wir aus \Go{\Here-e-2-26-2}{(2)} die Quadratwurzeln ausziehen und berücksichtigen, dass sich
$\sqrt{a}$ nach \Go{\Here-e-2-26-3}{(3)} von $\sqrt{bc}$ nur durch einen rationalen Factor
unterscheidet, so folgt durch Addition:
\Weq{e-2-26-5}{5}{x_0 = A + B\sqrt{b} + C\sqrt{c} + D\sqrt{bc},}
worin $A, B, C, D$ rationale Zahlen sind; und daraus erhält man $x_1, x_2,
x_3$, wenn man die Vorzeichen von $\sqrt{b}, \sqrt{c}$ ändert.

Nach Band I, \Go{\Here-s-1-171}{\S.\,171} können aber alle Quadratwurzeln, nöthigenfalls unter
Zuziehung von $i$, was ja selbst eine Kreistheilungszahl ist, rational durch
die Kreistheilungsperioden (die Gauss'schen Summen) ausgedrückt
werden, so dass also in \Go{\Here-e-2-26-5}{(5)} schon der Beweis unseres Satzes liegt.

\Strich

Ist die Gruppe der biquadratischen Gleichung cyklisch, so können wir die
Wurzeln so anordnen, dass die Gruppe aus den Permutationen
\Weq{}{6}{1, \ \ (0,1,2,3), \ \ (0,2)(1,3), \ \ (0,3,2,1)}
besteht, und dann ist zu setzen:
\Weq{}{7}{\begin{aligned}
4A &= x_0+x_1+x_2+x_3 \\
(i,x_0) &= x_0+ix_1-x_2-ix_3 \\
(-1,x_0) &= x_0-x_1+x_2-x_3 \\
(-i,x_0) &= x_0-ix_1-x_2+ix_3;
\end{aligned}}
darin ist $A$ und $(-1,x_0)^2=m$ rational, und daher kann $(-1,x_0)$ durch
Kreistheilungszahlen ausgedrückt werden. Die vierten Potenzen
\Weq{e-2-26-8}{8}{(i,x_0)^4 = a+bi, \quad (-i,x_0)^4 = a-bi}
sind Zahlen des Körpers $R(i)$, und um dieselben Schlüsse wie bei den
cubischen Gleichungen ziehen zu können, kommt es also nur noch darauf an,
$a+bi$ und $a-bi$ als vierte Potenzen von Kreistheilungszahlen darzustellen.
Dazu dient noch der Satz, dass
\Weq{e-2-26-9}{9}{(i,x_0)(-i,x_0) = c}
eine rationale Zahl ist.

\NFolio{2}{112}Im Körper $R(i)$ haben wir (Bd.~I, \Go{\Here-s-1-173}{\S.\,173}) die Einheiten $\pm 1, \pm i$, ferner
als Primzahlen die associirten Factoren $1\pm i$ von 2, die reellen Primzahlen
$q$ der Form $4N+3$ und die beiden complexen Factoren $\pi, \pi'$ der reellen
Primzahlen $p$ von der Form $4N+1$.

In Band I, \Go{\Here-s-1-172}{\S.\,172} haben wir die Zerlegung
\[p = \psi_1(i)\,\psi_1(-i)\]
gefunden, die uns erlaubt,
\Weq{}{10}{\pi=\psi_1(i), \quad \pi'=\psi_1(-i)}
zu setzen, und, wenn $\eta$ eine $N$-gliedrige Periode von $p^{\text{ten}}$
Einheitswurzeln ist,
\[(i,\eta)^4 = p\,\psi_1(i)^2, \quad (-i,\eta)^4 = p\,\psi_1(-i)^2,\]
oder
\Weq{e-2-26-11}{11}{(i,\eta)^4=\pi^3\pi', \quad (-i,\eta)^4=\pi\pi'^3, \quad (i,\eta)(-i,\eta)=p.\Sic{2x212}}

Zerlegen wir nun, wie bei den cubischen Gleichungen, die Zahlen $a+bi$,
$a-bi$ in ihre Primfactoren in $R(i)$, so ergiebt sich unter Anwendung einer
entsprechenden Bezeichnung
\Weq{}{12}{\begin{aligned}
a+bi &= i^\lambda (1+i)^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1} \pi_1'^{t_1'} \pi_2^{t_2} \pi_2'^{t_2'} \ldots \\
a-bi &= i^{-\lambda}(1-i)^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1'} \pi_1'^{t_1} \pi_2^{t_2'} \pi_2'^{t_2} \ldots
\end{aligned}}

Das Product dieser beiden Zahlen muss aber die vierte Potenz einer rationalen
Zahl sein [nach \Go{\Here-e-2-26-8}{(8)} und \Go{\Here-e-2-26-9}{(9)}], und daraus folgt:
\Weq{e-2-26-13}{13}{\begin{aligned}
n &\equiv 0 & & \pmod{4} \\
s_1 &\equiv 0, \quad s_2 \equiv 0 \ldots & & \pmod{2} \\
t_1+t_1' &\equiv 0, \quad t_2+t_2' \equiv 0 \ldots & & \pmod{4} \\
t_1-t_1' &\equiv 0, \quad t_2-t_2' \equiv 0 \ldots & & \pmod{2}.
\end{aligned}}

Es folgt aber jetzt aus \Go{\Here-e-2-26-11}{(11)}:
\Weq{}{14}{\pi^t\pi'^{t'} = (\pi^3\pi')^{\frac{t-t'}{2}}(\pi\pi')^{\frac{-t+3t'}{2}} = (i,\eta)^{2(t-t')}\,p^{\frac{-t+3t'}{2}},}
und ferner
\Weq{}{15}{(1+i)^n = (-1)^{\frac{n}{4}}\,2^{\frac{n}{2}},}
und hiernach können wir also, mit Rücksicht auf \Go{\Here-e-2-26-13}{(13)}, wenn wir mit $H_1, H_2$
zwei Kreistheilungszahlen, nämlich das Product aller in der Zerlegung von
$a+bi$ vorkommenden Zahlen
\[(i,\eta)^{\frac{t-t'}{2}},\]
\NFolio{2}{113}und die durch die Vertauschung von $i$ mit $-i$ daraus hervorgehende
Zahl, ferner mit $c$ eine rationale Zahl bezeichnen, setzen
\[\begin{aligned}
a + b i &= i^{\lambda}\, c^2 H_1^4\\
a - b i &= i^{-\lambda} c^2 H_2^4.
\end{aligned}\]

Aus \Go{\Here-e-2-26-8}{(8)} folgt durch Ausziehen der $4^{\text{ten}}$ Wurzel, wodurch
eine Potenz von $i$ als Factor hinzukommen kann,
\Weq{e-2-26-15-2}{15}{\begin{aligned}
(i, x_0) &= i^h \sqrt[4]{i}^{\lambda} \sqrt{c}\, H_1\\
(-i, x_0) &= i^{-h} \sqrt[4]{-i}^{\lambda} \sqrt{c}\, H_2\\
(-1, x_0) &= \sqrt{m},
\end{aligned}}
und daraus ergiebt sich, da $\sqrt[4]{i}$, $\sqrt{c}$ und $\sqrt{m}$ Kreistheilungszahlen
sind, die Richtigkeit unseres Satzes auch in diesem Falle.

Auch hier kann die weitere Betrachtung des Baues der in
\Go{\Here-e-2-26-15-2}{(15)} vorkommenden Ausdrücke dazu dienen, die Zusammensetzung
der $x_0, x_1, x_2, x_3$ durch die Perioden $\eta$ näher zu erforschen,
was aber wieder zu keinen anderen Resultaten führen
kann, als zu den schon in \Go{\Here-s-2-24}{\S.\,24} abgeleiteten.

Wir haben also hiermit den Satz allgemein bewiesen, \emph{dass
alle Abel'schen Körper dritten und vierten Grades
Kreistheilungskörper sind, und dass alle diese Körper
rational durch die Kreistheilungsperioden dargestellt
werden können.}

\UnitStart{c-2-5}{2}{Abschnitt 5. Constitution der allgemeinen Gruppen.}{Band II, Abschnitt 5}
\NextFolio{2}{114}\ChapterHead{Fünfter Abschnitt.}{Constitution der allgemeinen Gruppen.}
\WSec{2}{27}{Bildung von Gruppen nach Cayley.}{Bildung von Gruppen nach Cayley.}
Die allgemeine Definition der Gruppe, die im \Go{\Here-s-2-1}{\S.\,1} gegeben ist, lässt über die Natur dieses Begriffes noch manches im Dunkel, und auch die verschiedenen einzelnen Gruppen, die wir im Verlauf unserer Betrachtungen kennen gelernt haben, geben nur Hinweise auf allgemeine Gesetze, und zeigen, dass der Gruppenbegriff an sich nichts Widersprechendes hat. In der Definition der Gruppe ist mehr enthalten, als es auf den ersten Blick den Anschein hat, und die Zahl der möglichen Gruppen, die aus einer gegebenen Anzahl von Elementen zusammengesetzt werden können, ist eine sehr beschränkte. Die allgemeinen Gesetze, die hier herrschen, sind erst zum kleinsten Theile erkannt, so dass jede neue specielle Gruppe, namentlich bei kleinerer Gliederzahl, ein neues Interesse bietet und zu eingehendem Studium auffordert.

\emph{Welche Gruppen sind zwischen einer gegebenen Zahl von Elementen, d.\,h. bei gegebenem Grade überhaupt möglich?} Das ist die allgemeine Frage, um die es sich handelt, von deren vollständiger Lösung wir aber noch weit entfernt sind. Cayley hat diese Aufgabe zuerst für die niedrigsten Gradzahlen in Angriff genommen\footnote{On the theory of groups, as depending on the symbolic equation $\Theta^n = 1$. Philosophical Magazine, Vol.~II, 1854. (Cayley's mathematical papers, Vol.~II, 125.) American Journal of mathematics, Vol.~I.}.

\NFolio{2}{115}Für jede beliebige Gradzahl $n$ haben wir immer eine, nämlich die cyklische Gruppe, die wir erhalten, wenn wir $a^n = 1$ und die $n$ Elemente
\[1, a, a^2 \ldots a^{n-1}\]
als verschieden annehmen.

Wenn $n$ eine Primzahl ist, so ist diese die einzige Gruppe vom Grade $n$ (wenn isomorphe Gruppen als identisch betrachtet werden). Denn der Grad eines jeden Elementes einer Gruppe ist ein Theiler des Grades der Gruppe, und also hat in einer Gruppe von Primzahlgrad jedes Element, mit Ausnahme des Einheitselementes, den Grad $n$.

Um eine Gruppe vom Grade $n$ vollständig darzustellen, müsste man eine quadratische Tafel construiren mit $n^2$ Feldern, die in $n$ Zeilen und $n$ Colonnen angeordnet sind. Man bezeichnet jede Zeile und jede Colonne durch eines der gegebenen Elemente, und setzt in das Feld, in dem diese beiden sich schneiden, das zusammengesetzte Element, wobei etwa der Zeilenzeiger die erste, der Colonnenzeiger die zweite Componente bedeutet:
\[\begin{array}{c!{\vrule width 0.8pt}c|c|c|c}
 & 1 & \alpha & \beta & \gamma \ldots \\
\noalign{\hrule height 0.8pt}
1 & 1 & \alpha & \beta & \gamma \ldots \\ \hline
\alpha & \alpha & \alpha^2 & \alpha\beta & \alpha\gamma \ldots \\ \hline
\beta & \beta & \beta\alpha & \beta^2 & \beta\gamma \ldots \\ \hline
\gamma & \gamma & \gamma\alpha & \gamma\beta & \gamma^2 \ldots \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}
\end{array}\]

Man kann aber die Felder einer solchen Tafel nicht ganz beliebig mit den Elementen ausfüllen, sondern man muss sich dabei an das associative Gesetz halten, so dass man, wenn man $\alpha\beta\gamma$ aufsucht, indem man zuerst in der Zeile $\alpha$ und in der Colonne $\beta$ das Element $(\alpha\beta)$, dann in der Zeile $(\alpha\beta)$ und der Colonne $\gamma$ das Element $(\alpha\beta)\gamma$ aufsucht, dasselbe Resultat findet, wie wenn man zuerst $(\beta\gamma)$ in der Zeile $\beta$ und der Colonne $\gamma$ und dann $\alpha(\beta\gamma)$ in der Zeile $\alpha$ und in der Colonne $(\beta\gamma)$ aufsucht.

Für $n = 4$ haben wir, wenn ein Element vom $4^{\text{ten}}$ Grade existirt, die cyklische Gruppe
\[1, \alpha, \alpha^2, \alpha^3,\]
\NFolio{2}{116}und wenn alle Elemente vom $1^{\text{sten}}$ oder $2^{\text{ten}}$ Grade sind, die Gruppen
\[1, \alpha, \beta, \alpha\beta\]
mit der Bedingung $\alpha\beta = \beta\alpha$. Es giebt also nur diese zwei Gruppen vom $4^{\text{ten}}$ Grade. Wenn die Elemente mit $1, \alpha, \beta, \gamma$ bezeichnet werden, so haben wir die beiden Tabellen:
\[\begin{array}{c|cccc}
 & 1 & \alpha & \beta & \gamma \\
\hline
1 & 1 & \alpha & \beta & \gamma \\
\alpha & \alpha & \beta & \gamma & 1 \\
\beta & \beta & \gamma & 1 & \alpha \\
\gamma & \gamma & 1 & \alpha & \beta
\end{array}
\qquad
\begin{array}{c|cccc}
 & 1 & \alpha & \beta & \gamma \\
\hline
1 & 1 & \alpha & \beta & \gamma \\
\alpha & \alpha & 1 & \gamma & \beta \\
\beta & \beta & \gamma & 1 & \alpha \\
\gamma & \gamma & \beta & \alpha & 1
\end{array}\]

Der Fall $n = 6$ lässt sich in folgender Weise vollständig erledigen: Wir bezeichnen die sechs Elemente mit $1,\Br  \alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$, so dass 1 die Einheit der Gruppe ist. Wenn darunter ein Element vom Grade 6 vorkommt, so ist die Gruppe cyklisch.

Wenn wir also von diesem Falle absehen, so können die Grade der Elemente $\alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$ nur 2 oder 3 sein. Sind $\alpha$ und $\beta$ vom $2^{\text{ten}}$ Grade, so kann $\alpha\beta$ nicht vom $2^{\text{ten}}$ Grade sein; denn sonst wäre
\[\alpha = \alpha^{-1}, \quad \beta = \beta^{-1}, \quad \alpha\beta = \beta^{-1}\alpha^{-1} = \beta\alpha,\]
und es wäre also $1, \alpha, \beta, \alpha\beta$ eine Gruppe $4^{\text{ten}}$ Grades; eine solche kann aber nicht Theiler einer Gruppe $6^{\text{ten}}$ Grades sein.

Es muss also mindestens ein Element $3^{\text{ten}}$ Grades vorkommen, und wenn wir ein solches mit $\alpha$ bezeichnen und $\gamma$ nicht in $1, \alpha, \alpha^2$ enthalten ist, so ordnet sich die Gruppe so:
\Weq{}{1}{S = 1, \alpha, \alpha^2, \gamma, \gamma\alpha, \gamma\alpha^2.}

Um die Bedingung zu ermitteln, dass dies eine Gruppe sei, bilden wir
\[\gamma S = \gamma, \gamma\alpha, \gamma\alpha^2, \gamma^2, \gamma^2\alpha, \gamma^2\alpha^2,\]
was mit $S$ identisch sein muss; und es muss also
\[\gamma^2 = 1 \text{ oder } = \alpha \text{ oder } = \alpha^2\]
sein. Ist aber $\gamma^2 = \alpha$ oder $= \alpha^2$, so ist $\gamma^3 = \alpha\gamma$ oder $= \alpha^2\gamma$, und $\gamma^6$, aber keine niedrigere Potenz von $\gamma = 1$, d.\,h. $S$ ist
\NFolio{2}{117}cyklisch ($S = 1,\Br  \gamma,\Br  \gamma^2,\Br  \gamma^3,\Br  \gamma^4,\Br  \gamma^5$). Es bleibt also nur die Annahme, dass $\gamma$ vom $2^{\text{ten}}$ Grade, also
\Weq{}{2}{\gamma^2 = 1}
ist. Da wir aber $\gamma$ durch $\gamma\alpha$ oder $\gamma\alpha^2$ ersetzen können, so müssen auch diese vom $2^{\text{ten}}$ Grade sein und es folgt:
\Weq{}{3}{\gamma\alpha = \alpha^2\gamma, \quad \gamma\alpha^2 = \alpha\gamma,}
mit deren Hülfe man jedes Compositum aus beliebig vielen Potenzen von $\alpha$ und $\gamma$ immer auf eines und nur eines der Elemente $S$ zurückführen kann. Und wenn man jetzt
\[1, \alpha, \alpha^2, \gamma, \gamma\alpha, \gamma\alpha^2\]
mit
\[1, \alpha, \beta, \gamma, \delta, \varepsilon\]
bezeichnet, so erhält man folgende Tabelle:
\[\begin{array}{c!{\vrule width 0.8pt}c|c|c|c|c|c}
 & 1 & \alpha & \beta & \gamma & \delta & \varepsilon \\
\noalign{\hrule height 0.8pt}
1 & 1 & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline
\alpha & \alpha & \beta & 1 & \varepsilon & \gamma & \delta \\ \hline
\beta & \beta & 1 & \alpha & \delta & \varepsilon & \gamma \\ \hline
\gamma & \gamma & \delta & \varepsilon & 1 & \alpha & \beta \\ \hline
\delta & \delta & \varepsilon & \gamma & \beta & 1 & \alpha \\ \hline
\varepsilon & \varepsilon & \gamma & \delta & \alpha & \beta & 1
\end{array}\]

Es kommen, wie es sein muss, in jeder Zeile und in jeder Colonne alle Elemente vor.

\WSec{2}{28}{Beziehung der allgemeinen Gruppen zu den Permutationsgruppen.}{Beziehung der allgemeinen Gruppen zu den Permutationsgruppen.}
Die Gruppen, die wir bisher am meisten angewandt haben, sind die Permutationsgruppen; diese Art von Gruppen gewinnen eine erhöhte Bedeutung auch für die allgemeine Gruppentheorie durch die folgenden Betrachtungen.

Es sei
\Weq{}{1}{P = a_0, a_1, a_2, \ldots, a_{n-1}}
eine beliebige Gruppe vom Grade $n$. Greifen wir aus $P$ irgend
\NFolio{2}{118}ein Element $b$ heraus, so ist der Complex $Pb$ mit $P$ völlig
identisch. Es können sich also die beiden Reihen
\[A = a_0,\ a_1,\ a_2,\ \ldots,\ a_{n-1}\]
\[\Tight Ab = a_0b,\ a_1b,\ a_2b,\ \ldots,\ a_{n-1}b\]
nur durch die Anordnung von einander unterscheiden. Der
Uebergang von $A$ zu $Ab$ ist also eine Permutation von $n$ Ziffern
$0, 1, 2 \ldots n - 1$, und jedem Elemente $b$ von $P$ entspricht eine
solche Permutation, die wir mit $\pi_b$ bezeichnen wollen. Zwei verschiedenen
Elementen $b, c$ entsprechen immer zwei verschiedene
Permutationen $\pi_b, \pi_c$, und dem Einheitselemente entspricht die
identische Permutation. Setzen wir
\[\pi_b = (A,\ Ab), \quad \pi_c = (A,\ Ac),\]
so können wir $\pi_c$ auch mit $(Ab, Abc)$ bezeichnen, und daraus
ergiebt sich
\Weq{}{2}{\pi_b \pi_c = \pi_{bc},}
d.\,h. die Permutationen $\pi$ bilden eine mit $P$ isomorphe Permutationsgruppe. Diese Permutationsgruppe ist transitiv, da z.\,B.
das Element $a_0$ in jedes beliebige andere Element von $P$ übergehen kann. Also haben wir den Satz:

1. \emph{Jede Gruppe vom Grade $n$ ist isomorph mit einer
transitiven Permutationsgruppe von $n$ Ziffern.}

Es giebt natürlich noch andere mit einer gegebenen Gruppe
isomorphe Permutationsgruppen, und es wäre von besonderem
Interesse, eine solche Gruppe mit möglichst geringer Ziffernzahl
zu bilden. Diese Aufgabe kann bis jetzt nicht allgemein gelöst
werden. Wir müssen uns hier mit wenigen Sätzen begnügen.

Wir nehmen an, es sei $R$ irgend ein Divisor von $P$ vom
Index $j$, und bezeichnen die Elemente von $R$ mit $c$, setzen ferner,
indem wir $P$ in ein System von Nebengruppen zerlegen,
\Weq{}{3}{P = R + Rb_1 + Rb_2 + \cdots + Rb_{j-1}.}

Ist dann $a$ irgend ein Element von $P$, so werden die beiden
Systeme
\Weq{e-2-28-4}{4}{\begin{aligned}
B &= R,\ Rb_1,\ Rb_2,\ \ldots,\ Rb_{j-1}\\
Ba &= Ra,\ Rb_1a,\ Rb_2a,\ \ldots,\ Rb_{j-1}a,
\end{aligned}}
von der Reihenfolge abgesehen, übereinstimmen, und es entspricht also jedem Element $a$ eine bestimmte Permutation $\pi_a$ der
$j$ Ziffern $0, 1 \ldots j - 1$, die wir mit
\Weq{e-2-28-5}{5}{\pi_a = (B,\ Ba)}
\NFolio{2}{119}bezeichnen können. Auch hier gilt das Gesetz
\Weq{e-2-28-6}{6}{\pi_a \pi_{a'} = \pi_{aa'},}
wenn $a'$ gleichfalls irgend ein Element aus $P$ ist. Es ist noch
die Frage, ob verschiedene Elemente $a$ dieselbe Permutation $\pi$
hervorrufen können. Wenn $\pi_a = \pi_{a'}$ ist, so folgt aus \Go{\Here-e-2-28-6}{(6)}:
\[\pi_{a'a^{-1}} = 1,\]
und wenn wir also mit $a_0$ alle der Bedingung
\Weq{e-2-28-7}{7}{\pi_{a_0} = 1}
genügenden Elemente bezeichnen, so ist $a' = a_0 a$, und es kommt
darauf an, die Gesammtheit der Elemente $a_0$ zu ermitteln. Wenn
aber
\Weq{e-2-28-8}{8}{Rba_0 = Rb}
sein soll, so muss
\[ba_0 = cb\]
oder
\[a_0 = b^{-1}cb\]
sein, d.\,h. $a_0$ muss der Gruppe $b^{-1}Rb$ angehören, und dies ist
auch hinreichend für das Bestehen von \Go{\Here-e-2-28-8}{(8)}.

Daraus ergiebt sich, dass die der Bedingung \Go{\Here-e-2-28-7}{(7)} genügenden
Elemente $a_0$ die ganze Gruppe $R_0$ erfüllen, die der Durchschnitt
aller mit $R$ conjugirten Theiler von $P$:
\[R,\ b_1^{-1}Rb_1,\ b_2^{-1}Rb_2,\ \ldots,\ b_{j-1}^{-1}Rb_{j-1},\]
und, wie wir früher nachgewiesen haben, ein Normaltheiler
von $P$ ist.

Daraus ergiebt sich für den Fall, dass $R_0 = 1$ ist, der Satz:

2. \emph{Hat eine Gruppe $P$ einen Theiler vom Index $j$,
der mit seinen conjugirten Theilern ausser
dem Einheitselemente kein Element gemein
hat, so ist $P$ (einstufig) isomorph mit einer
transitiven Permutationsgruppe von $j$ Ziffern.}

Dass die Permutationsgruppe transitiv ist, sieht man aus \Go{\Here-e-2-28-4}{(4)},
wo für $a$ jedes der Elemente $b_1, b_2, \ldots, b_{j-1}$ gesetzt werden kann.

Der Satz 2. findet immer statt, wenn $P$ eine \emph{einfache Gruppe}
und $R$ ein echter Theiler von $P$ ist, weil dann $R_0$, als Normaltheiler von $P$, sich auf die Einheitsgruppe reduciren muss\footnote{Hölder, Mathematische Annalen, Bd.~40, S.~57.}.

Es mögen jetzt $R$ und $Q$ irgend zwei Theiler der Gruppe $P$
bedeuten, $R$ vom Index $j$, $Q$ vom Grade $q$.

\NFolio{2}{120}Wir zerlegen $P$ wie in \Go{\Here-e-2-28-4}{(4)} in die $j$ Nebengruppen $B$, bezeichnen
mit $e$ alle Elemente von $Q$, und untersuchen nun die Permutation
\[\pi_e = (B,\ Be),\]
die durch die Elemente $e$ unter den $j$ Elementen \Go{\Here-e-2-28-4}{(4)} hervorgerufen
wird. Diese Permutationen bilden nach \Go{\Here-e-2-28-5}{(5)} und \Go{\Here-e-2-28-6}{(6)} gewiss eine
mit $Q$ ein- oder mehrstufig isomorphe Gruppe $\Pi$.

Ist $a_1$ irgend ein Element von $P$, so werden in dem nach
der Composition der Theile gebildeten Complex
\[P_1 = Ra_1Q\]
eine gewisse Anzahl der Nebengruppen $B$ enthalten sein. Diese
Anzahl finden wir, wenn wir die Bedingung aufsuchen, dass
$Ra_1 = Ra_1e$ sei, oder dass $a_1e$ in $Ra_1$ oder $e$ in $a_1^{-1}Ra_1$ enthalten
sei. Ist also
\[Q_1 \text{ der Durchschnitt von } Q \text{ und } a_1^{-1}Ra_1\]
vom Index $h_1$ in Bezug auf $Q$, so enthält $P_1$ genau $h_1$ und nicht
mehr von den Complexen $B$.

Ist $a_2$ ein zweites Element von $P$, so ist der Complex
\[P_2 = Ra_2Q\]
entweder völlig mit $P_1$ übereinstimmend, oder beide enthalten
gar kein gemeinsames Element. Denn wenn $P_1$ und $P_2$ ein
gemeinsames Element enthalten, so haben sie einen der Complexe $B$ gemein. Das ist aber nur möglich, wenn $a_2e$ in $Ra_1e'$,
also $a_2$ in $P_1$ enthalten ist, und dann ist $P_1$ und $P_2$ identisch.
Wir können also mit der Bildung der Complexe $P_1, P_2 \ldots$ fortfahren, bis die Gruppe $P$ erschöpft ist, und erhalten die Zerlegung der Gruppe $P$ nach den zwei Gruppen $Q$ und $R$:
\Weq{e-2-28-9}{9}{\begin{aligned}
P &= Ra_1Q + Ra_2Q + \cdots\\
&= P_1 \phantom{{}={}} + P_2 \phantom{{}={}} + \cdots
\end{aligned}}

Aus der Bemerkung, dass, wenn $a_2$ nicht in $Ra_1Q$ vorkommt,
$a_2^{-1}$ nicht in $Qa_1^{-1}R$ enthalten ist, ergiebt sich die zweite
Zerlegung:
\Weq{}{10}{P = Qa_1^{-1}R + Qa_2^{-1}R + \cdots\footnotemark{}.}
\footnotetext{Diese Zerlegungen verdanke ich einer Mittheilung von Dedekind.}

Die Bestandtheile $P_1, P_2, \ldots$ von \Go{\Here-e-2-28-9}{(9)} enthalten je $h_1, h_2, \ldots$
Elemente der Reihe $B$, wenn $h_1, h_2, \ldots$ die Indices der Durchschnitte von $Q$ mit $a_1^{-1}Ra_1, a_2^{-1}Ra_1, \ldots$\Sic{2x213} in Bezug auf $Q$, also
Theiler des Grades $q$ von $Q$ bedeuten.

\NFolio{2}{121}Wenn nun $e$ ein beliebiges Element aus $Q$ ist, so ist $Qe = Q$,
und folglich auch $Ra_iQe = Ra_iQ$. Daraus folgt, dass durch
Composition mit $e$ die Gesammtheit der $h_i$ Elemente, aus denen
$P_i$ zusammengesetzt ist, nicht geändert wird, und dass sie also
durch die Permutationsgruppe $\Pi$ nur unter einander vertauscht
werden. Man sieht aber auch unmittelbar, dass diese $h_i$ Elemente $B$ durch $\Pi$ \emph{transitiv} verbunden sind; denn $P_1$ besteht eben\Sic{2x214}
aus allen den Complexen $B$, die aus einem unter ihnen durch
Anwendung von Elementen aus $Q$ abgeleitet werden können, und
daher kann jeder dieser Complexe $B$ aus $P_i$ durch Permutationen
aus $\Pi$ in jeden anderen übergeführt werden.

Wir wollen das gewonnene Resultat in folgender Weise als
Theorem formuliren:

3. \emph{Ist $P$ eine Gruppe vom Grade $n$, $R$ ein Theiler
von $P$ vom Index $j$, $Q$ ein Theiler von $P$ vom
Grade $q$, so ist mit $Q$ eine Permutationsgruppe $\Pi$
von $j$ Ziffern ein- oder mehrstufig isomorph. Die
$j$ Ziffern zerfallen in Reihen von je $h_1, h_2, h_3, \ldots$
durch $\Pi$ transitiv verbundenen Ziffern, so dass}
\Weq{}{11}{j = h_1 + h_2 + h_3 + \cdots}
\emph{ist, und $h_1, h_2, h_3, \ldots$ Theiler von $q$ sind. Die
Zahlen $h_1, h_2, h_3, \ldots$ sind die Indices von Theilern
von $Q$, die sich als Durchschnitte von $Q$ mit
den conjugirten Gruppen $a^{-1}Ra$ ergeben.}

Haben die verschiedenen Gruppen $Q_1, Q_2, \ldots$ ausser dem
Einheitselemente keinen gemeinschaftlichen Theiler, was bei einfachen Gruppen $P$ immer eintritt, so ist der Isomorphismus einstufig.

\WSec{2}{29}{Der erste Sylow'sche Satz.}{Der erste Sylow’sche Satz.}
Es ist nicht leicht, auf dem von Cayley eingeschlagenen
directen Wege bei der Bildung von Gruppen über die niedrigsten
Gradzahlen hinauszugehen. Für weitergehende Untersuchungen
in dieser Richtung ist ein Satz von grossem Nutzen, der in beschränktem Umfange von Cauchy herrührt, allgemein aber
von Sylow bewiesen ist. Wir wollen diesen wichtigen Satz
\NFolio{2}{122}hier nach einem Verfahren von Frobenius beweisen, das sich
nur auf den allgemeinen Gruppenbegriff stützt\footnote{Cauchy, Exerc. d'analyse, Tom. III. Sylow, Mathem. Annalen, Bd.~5. Frobenius, Journ. für Mathematik, Bd.~100. Netto, Mathem. Annalen, Bd.~13; Substitutionentheorie. \S.\,48.}.

Der Satz lässt sich einfach so aussprechen:

I. \emph{Ist $P$ eine Gruppe von irgend welchen Elementen vom Grade $n$ und $p^{\varkappa}$ eine in $n$ aufgehende Primzahlpotenz, so hat die Gruppe $P$ einen Theiler vom Grade $p^{\varkappa}$.}

Cauchy hat diesen Satz für $\varkappa = 1$ bewiesen. Für den Fall, dass $n$ eine Primzahl ist, ist er evident; für $n = 4$ und $n = 6$ kann man ihn aus den Zusammenstellungen in \Go{\Here-s-2-27}{\S.\,27} leicht ablesen, so dass er also für die Fälle $n = 2, 3, 4, 5, 6, 7$ als erwiesen betrachtet werden kann. Auf Grund dieser Wahrnehmung lässt sich die vollständige Induction anwenden, und wir setzen also voraus, \emph{der Satz sei bewiesen für Gruppen, deren Grad niedriger ist als} $n$.

Wir wollen die Elemente der Gruppe $P$ durch die Buchstaben $a, b, c, \ldots$ bezeichnen und unter $x$ ein Zeichen für ein veränderliches Element in $P$ verstehen, das die ganze Gruppe $P$ durchläuft.

Wir fassen zunächst alle die Elemente $a$ zusammen, die der Bedingung
\Weq{e-2-29-1}{1}{x^{-1}ax = a \quad \text{oder} \quad ax = xa}
genügen, so dass $a$ jedes Element bedeutet, das mit allen Elementen von $P$ \emph{vertauschbar} ist. Dazu gehört jedenfalls das Einheitselement, und die Gesammtheit dieser Elemente $a$ bildet eine in $P$ enthaltene Gruppe $A$. Denn aus
\[x^{-1}ax = a,\quad x^{-1}a'x = a'\]
folgt
\[x^{-1}aa'x = aa'.\]

$A$ ist eine \emph{Abel'sche Gruppe} und ein \emph{Normaltheiler von} $P$; denn aus der Definition \Go{\Here-e-2-29-1}{(1)} folgt $x^{-1}Ax = A$, und für irgend zwei Elemente $a, a'$ von $A$:
\[aa' = a'a.\]
Wir bezeichnen mit $\nu$ und $j$ Grad und Index dieser Gruppe, so dass
\Weq{}{2}{n = \nu j}
\NFolio{2}{123}ist. Wenn nun $c$ ein nicht zu $A$ gehöriges Element von $P$ ist, so wird $x^{-1}cx$ nicht für alle Elemente $x$ gleich $c$ sein. Es werden sich aber gewisse Elemente $b, b', \ldots$ unter den $x$ finden, darunter gewiss das Einheitselement, die der Bedingung
\[x^{-1}cx = c\]
genügen, und diese Elemente bilden eine Gruppe, weil aus
\Weq{e-2-29-3}{3}{b^{-1}cb = c,\quad b'^{-1}cb' = c}
folgt, dass auch
\[(b'b)^{-1}c(b'b) = b^{-1}b'^{-1}cb'b = c\]
sein muss. Diese Gruppe bezeichnen wir mit $B$ und ihren Grad und Index mit $\mu, \varepsilon$, so dass
\Weq{}{4}{n = \mu\varepsilon}
wird; $B$ ist ein echter Theiler von $P$, und daher ist $\varepsilon$ jedenfalls grösser als 1, weil sonst $c$ in $A$ enthalten wäre, gegen die Annahme.

Ist $g$ ein Element von $P$, das nicht in $B$ vorkommt, und $b$ ein beliebiges Element von $B$, so ist nach \Go{\Here-e-2-29-3}{(3)}:
\Weq{}{5}{g^{-1}b^{-1}cbg = g^{-1}cg,}
was von $c$ verschieden ist, weil $g$ nicht in $B$ vorkommt. Wenn man also $P$ in die Nebengruppen zerlegt:
\Weq{}{6}{P = B + Bg_1 + Bg_2 + \cdots + Bg_{\varepsilon-1},}
so erhält man, wenn man in $x^{-1}cx$ für $x$ alle Elemente einer dieser Nebengruppen setzt, immer dasselbe Element $g^{-1}cg$, und man erhält also $\varepsilon$ und nicht mehr Elemente, und jedes gleich oft:
\Weq{}{7}{c,\ g_1^{-1}cg_1,\ g_2^{-1}cg_2,\ \ldots,\ g_{\varepsilon-1}^{-1}cg_{\varepsilon-1};}
alle diese Elemente, deren Gesammtheit wir mit $C$ bezeichnen wollen, sind unter einander und von den Elementen $a$ verschieden. $C$ ist aber keine Gruppe, da das Einheitselement darunter nicht vorkommt.

Ist nun mit $A$ und $C$ die Gesammtheit der Elemente von $P$ noch nicht erschöpft, so nehme man ein in $A$ und $C$ nicht vorkommendes Element $c'$ und bilde nach derselben Vorschrift die Gruppe $B'$ vom Grade $\mu'$ aller Elemente, die der Bedingung
\[b'^{-1}c'b' = c'\]
genügen, und das System $C'$:
\Weq{}{8}{c',\ g_1'^{-1}c'g_1',\ g_2'^{-1}c'g_2',\ \ldots,\ g_{\varepsilon'-1}^{-1}c'g_{\varepsilon'-1},\Sic{2x215}}
\NFolio{2}{124}und man sieht dann, dass diese Elemente alle von den Elementen $C$ verschieden sind, da, wenn $g'^{-1}c'g' = g^{-1}cg$ wäre, auch $c' = g'g^{-1}cgg'^{-1}$ wäre, und es würde also gegen die Voraussetzung $c'$ schon in $C$ vorkommen. Auf diese Weise fährt man mit der Bildung der Gruppen $B, B', B'', \ldots$ und der Systeme $C, C', C'', \ldots$ fort, bis alle Elemente von $P$ in den Systemen $A, C, C', C'', \ldots$ untergebracht sind. Man hat dann die Zahlengleichungen:
\Weq{}{9}{n = \nu j = \mu\varepsilon = \mu'\varepsilon' = \mu''\varepsilon''\ldots}
\Weq{e-2-29-10}{10}{\Tight n = \nu + \varepsilon + \varepsilon' + \varepsilon'' + \cdots}

Auf Grund dieser Formeln lässt sich nun der Sylow'sche Satz durch vollständige Induction beweisen, wobei zwei Fälle zu unterscheiden sind:

1) \emph{Der Grad $\nu$ von $A$ ist durch $p$ theilbar}. In diesem Falle giebt es, weil $A$ eine Abel'sche Gruppe ist, nach \Go{\Here-s-2-9}{\S.\,9}, 2. ein Element $a$ in $A$ vom Grade $p$, und die cyklische Gruppe $p^{\text{ten}}$ Grades
\[1,\ a,\ a^2,\ \ldots,\ a^{p-1},\]
die wir mit $Q$ bezeichnen, ist ein Normaltheiler von $P$, weil ja für ein Element $a$ von $A$ immer $x^{-1}ax = a$ sein sollte. Die complementäre Gruppe zu $Q$, $P/Q$ ist vom Grade $n:p$, und ihr Grad ist also kleiner als $n$ und durch $p^{\varkappa-1}$ theilbar. Nach unserer Voraussetzung giebt es also einen Theiler von $P/Q$ vom Grade $p^{\varkappa-1}$, und folglich giebt es nach \Go{\Here-s-2-6}{\S.\,6}, 2. einen Theiler von $P$ vom Grade $p^{\varkappa}$.

2) \emph{Der Grad} $\nu$ von $A$ \emph{ist nicht durch} $p$ \emph{theilbar.} Da $n$ durch $p$ theilbar ist, so können in diesem Falle nach \Go{\Here-e-2-29-10}{(10)} nicht alle Zahlen $\varepsilon,\Br  \varepsilon',\Br  \varepsilon'',\Br  \ldots$, die alle grösser als 1 sind, durch $p$ theilbar sein. Wenn nun $\varepsilon$ nicht durch $p$ theilbar ist, so ist $\mu$ durch $p^{\varkappa}$ theilbar. Der Grad der Gruppe $B$ ist kleiner als $n$ und durch $p^{\varkappa}$ theilbar, und also giebt es nach Voraussetzung einen Theiler von $B$, der also auch Theiler von $P$ ist, vom Grade $p^{\varkappa}$.

Hiermit ist der Satz I bewiesen.

Zu diesem Satze kommen aber noch wesentliche Ergänzungen.

\NextFolio{2}{125}\WSec{2}{30}{Der zweite Sylow'sche Satz.}{Der zweite Sylow’sche Satz.}
Es sei nun, wie oben, $P$ eine Gruppe vom Grade $n$ und $p^{\varkappa}$ die \emph{höchste} Potenz der Primzahl $p$, die in $n$ aufgeht; $Q$ sei ein Theiler von $P$ vom Grade $p^{\varkappa}$, der nach dem Satze I, \Go{\Here-s-2-29}{\S.\,29} existirt.

Der Inbegriff aller Elemente $c$ von $P$, die der Bedingung genügen:
\Weq{e-2-30-1}{1}{c^{-1}Qc = Q,}
unter denen gewiss alle Elemente von $Q$ enthalten sind, bildet eine Gruppe; denn aus
\[Qc = cQ,\quad Qc' = c'Q\]
folgt, dass auch $Qcc' = cc'Q$ ist. Diese Elemente $c$ können wir die \emph{mit der Gruppe $Q$ vertauschbaren Elemente von} $P$ nennen. Bezeichnen wir die Gruppe der $c$ mit $R$, so ist $R$ ein Theiler von $P$, und $Q$ ein Theiler von $R$, und zwar ein Normaltheiler. In besonderen Fällen kann $R$ sowohl mit $Q$, als mit $P$ identisch sein. Ist aber $b$ irgend ein nicht in $R$ enthaltenes Element von $P$, so giebt es unter den Elementen der Gruppe $b^{-1}Qb$ gewiss wenigstens eines, das nicht in $Q$ enthalten ist.

Bezeichnen wir mit $r$ den Index von $Q$ in Bezug auf $R$, mit $j$ den Index von $R$ in Bezug auf $P$, so ist
\Weq{}{2}{n = p^{\varkappa}rj,}
und $r$ und $j$ sind durch $p$ nicht theilbar.

Der Satz, den wir zu beweisen haben, lautet:

II. \emph{Der Index $j$ von $R$ ist von der Form $pk + 1$, worin $k$ irgend eine ganze Zahl ist $[j \equiv 1 \pmod{p}]$; es giebt $j$ und nicht mehr verschiedene Theiler von $P$ vom Grade $p^{\varkappa}$, die alle mit einander conjugirt sind. Jeder Theiler von $P$, dessen Grad eine Potenz von $p$ ist, ist in einer dieser conjugirten Gruppen enthalten}.

Ist $c$ ein Element aus $R$ vom Grade $\gamma$\Sic{2x216}, und $s$ der kleinste positive Exponent, für den $c^s$ in $Q$ enthalten ist, so muss jeder andere Exponent $t$, für den $c^t$ zu $Q$ gehört, durch $s$ theilbar
\NFolio{2}{126}sein. Denn setzen wir $t = m s + s_1$, worin $s_1 < s$ ist, so ist $c^{s_1}$
in $Q$ enthalten, und $s_1$ muss also $= 0$ sein. Demnach ist $s$ ein
Theiler von $\gamma$. Nun bilden aber die Elemente
\[Q + c\,Q + c^2\,Q + \cdots c^{s-1}\,Q\]
wegen \Go{\Here-e-2-30-1}{(1)} eine in $P$ enthaltene Gruppe, und zwar vom Grade $p^{\varkappa} s$,
und da also $p^{\varkappa} s$ ein Theiler von $n$ sein muss, so folgt, dass $s$
nicht durch $p$ theilbar sein kann. Wäre nun der Grad $\gamma$ von $c$
eine Potenz von $p$, so müsste auch $s$ eine Potenz von $p$ sein, was
hiernach nicht möglich ist.

Es kann also der Grad von $c$ gewiss nicht eine Potenz von
$p$ sein; d.\,h. \emph{ausser den Elementen $Q$ giebt es in $R$ keine
Elemente, deren Grad eine Potenz von $p$ ist.}

Bedeutet nun $b$ ein Element von $P$, das nicht zu $R$ gehört,
so giebt es nach der Definition von $R$ in der Gruppe
\[Q' = b^{-1}\,Q\,b\]
mindestens ein Element, das nicht in $Q$ vorkommt, und der
Grad dieses Elementes muss eine Potenz von $p$ sein, weil der
Grad von $Q'$ gleich $p^{\varkappa}$, also eine Potenz von $p$ ist. Dies Element
kann also nicht in $R$ vorkommen, \emph{und $Q'$ ist daher kein
Theiler von $R$.}

Wählen wir die Elemente $b_1, b_2, \ldots, b_{j-1}$ aus $P$ so aus,
dass wir
\Weq{e-2-30-10}{10}{P = R + R\,b_1 + R\,b_2 + \cdots + R\,b_{j-1}}
setzen können, so sind also die $j - 1$ Gruppen:
\[b_1^{-1}\,Q\,b_1,\ \ b_2^{-1}\,Q\,b_2,\ \ \ldots,\ \ b_{j-1}^{-1}\,Q\,b_{j-1},\]
die alle vom Grade $p^{\varkappa}$ sind, von $Q$ verschieden. Sie sind aber
auch von einander verschieden; denn wäre z.\,B.
\[b_1^{-1}\,Q\,b_1 = b_2^{-1}\,Q\,b_2,\]
so würde folgen:
\[b_2\,b_1^{-1}\,Q\,b_1\,b_2^{-1} = Q,\]
d.\,h. $b_2\,b_1^{-1} = c$ wäre in $R$ enthalten, also $b_2 = c\,b_1$ in $R\,b_1$, was
wegen \Go{\Here-e-2-30-10}{(10)} nicht möglich ist. Wir haben also gewiss $j$ verschiedene
conjugirte Gruppen $p^{\varkappa\,\text{ten}}$ Grades:
\Weq{e-2-30-11}{11}{Q,\ \ b_1^{-1}\,Q\,b_1,\ \ b_2^{-1}\,Q\,b_2,\ \ \ldots,\ \ b_{j-1}^{-1}\,Q\,b_{j-1}.}

Ist $Q' = b^{-1}\,Q\,b$ eine von ihnen, so enthält $R' = b^{-1}\,R\,b$
den Theiler $Q'$, aber ausser diesem kein Element, dessen Grad
\NFolio{2}{127}eine Potenz von $p$ ist. $R'$ ist der Inbegriff aller mit $Q'$ vertauschbaren Elemente von $P$.

Wir wenden nun weiter den Satz 3., \Go{\Here-s-2-28}{\S.\,28} an, indem wir unter $P$, $R$, $Q$ die Gruppen verstehen, die hier mit denselben Buchstaben bezeichnet sind. Da hier $Q$ ein Theiler von $R$ ist, so ist $h_1 = 1$. Von den conjugirten Gruppen $b^{-1}Rb$ ist aber keine ausser $R$ durch $Q$ theilbar, und also sind die übrigen $h_2, h_3, \ldots$ alle grösser als $1$. Sie sind aber, da sie Theiler des Grades von $Q$ sein müssen, Potenzen von $p$ und aus der Gleichung
\[j = h_1 + h_2 + h_3 + \cdots\]
folgt also $j \equiv 1 \pmod{p}$.

Ist aber $Q_1$ irgend ein Divisor von $P$, dessen Grad eine Potenz von $p$ ist, so wenden wir wieder die Zerlegung von $j$ nach dem Theorem 3., \Go{\Here-s-2-28}{\S.\,28} an, indem wir für die dort vorkommenden Gruppen $P$, $R$, $Q$ die Gruppen $P$, $R$, $Q_1$ setzen. Dann ist wieder
\[j = h_1 + h_2 + h_3 + \cdots,\]
worin jetzt $h_1, h_2, h_3, \ldots$ die Indices (in Bezug auf $Q$)\Sic{2x217} der Durchschnitte von $Q_1$ mit der Gruppe $R$ und seinen conjugirten bedeuten, die also auch Potenzen von $p$ sind.
Da aber $j \equiv 1 \pmod{p}$ ist, so muss mindestens eine von den Zahlen $h = 1$ sein, d.\,h. eine der Gruppen $b_\lambda^{-1}Rb_\lambda$ und folglich auch eine der Gruppen \Go{\Here-e-2-30-11}{(11)} ist durch $Q_1$ theilbar. Ist $Q_1$ vom Grade $p^\varkappa$, so ist es mit einer der Gruppen \Go{\Here-e-2-30-11}{(11)} identisch.

Damit ist also das Theorem II vollständig bewiesen.

\WSec{2}{31}{Gruppen vom Grade $p^\alpha$.}{Gruppen vom Grade pα.}
Sylow hat aus seinen Sätzen eine merkwürdige Eigenschaft der Gruppen abgeleitet, deren Grad eine Potenz einer Primzahl $p$, $p^\alpha$, ist. Es sei also $P$ eine solche Gruppe und $\beta$ eine positive Zahl, kleiner als $\alpha$. Dann enthält nach dem Satze I, \Go{\Here-s-2-29}{\S.\,29} die Gruppe $P$ einen Theiler $Q$ vom Grade $p^\beta$, deren Index $p^{\alpha-\beta}$ ist. Wir wenden den Satz 3., \Go{\Here-s-2-28}{\S.\,28} an, indem wir für $R$ und $Q$ diese Gruppe $Q$ vom Grade $p^\beta$ setzen, dann sind $h_1, h_2, h_3, \ldots$
\NFolio{2}{128}die Indices von $Q$ und den mit $Q$ conjugirten Theilern von $P$ in Bezug auf $Q$. Daher ist $h_1 = 1$ und
\[p^{\alpha-\beta} = h_1 + h_2 + h_3 \ldots\]

Die Summanden $h_1, h_2, h_3, \ldots$ können hier als Theiler des Grades von $Q$ nur Potenzen von $p$ sein, und da $h_1 = 1$ ist; so folgt, dass mindestens $p$ dieser Summanden $= 1$ sein müssen, da sonst ihre Summe nicht durch $p$ theilbar sein könnte. Das heisst aber nichts Anderes, als dass wenigstens $p - 1$ der conjugirten Gruppen $b^{-1}Qb$, wo $b$ nicht in $Q$ enthalten ist, durch $Q$ theilbar und also gleich $Q$ sein müssen. Wenn aber
\[b^{-1}Qb = Q\]
ist, so ist auch für jeden Exponenten $s$
\[b^{-s}Qb^s = Q.\]

Ist $b^r$ die niedrigste Potenz von $b$, die in $Q$ enthalten ist, so muss, da der Grad von $b$ eine Potenz von $p$ ist, auch $r$ eine Potenz von $p$ sein, und
\[b^{\frac{r}{p}} = c\]
ist ein Element von $P$, das selbst nicht in $Q$ vorkommt, dessen $p^{\text{te}}$ Potenz aber in $Q$ enthalten ist, und das zugleich der Bedingung
\[cQc^{-1} = Q\]
genügt. Daraus folgt, dass die Elemente
\[R = Q + Qc + Qc^2 + \cdots + Qc^{p-1}\]
eine Gruppe vom Grade $p^{\beta+1}$ bilden, von der $Q$ ein Normaltheiler ist. Wir haben also den Satz:

III. \emph{Ist $P$ eine Gruppe vom Grade $p^\alpha$ und $Q$ ein Theiler von $P$ vom Grade $p^\beta$ ($\beta < \alpha$), so giebt es einen Theiler $R$ von $P$ vom Grade $p^{\beta+1}$, von dem $Q$ Normaltheiler ist.}

Nimmt man in diesem Satze $\beta = \alpha - 1$ an, so fällt $R$ mit $P$ zusammen, und es ergiebt sich, dass $Q$ ein Normaltheiler von $P$ ist. Wendet man denselben Satz auf die Gruppe $Q$ an u.\,s.\,f., so erhält man:

IV. \emph{Jede Gruppe, deren Grad eine Primzahlpotenz ist, ist metacyklisch (\Go{\Here-s-2-8}{\S.\,8}).}

\NextFolio{2}{129}\WSec{2}{32}{Satz von Frobenius.}{Satz von Frobenius.}
Frobenius hat einen Satz aufgestellt, der als ein Gegenstück zum vierten Sylow'schen betrachtet werden kann, der sich so aussprechen lässt\footnote{Frobenius, Sitzungsberichte der Berl. Akademie, 4. Mai 1893.}:

V. \emph{Jede Gruppe, deren Grad ein Product von lauter verschiedenen Primzahlen ist, ist metacyklisch.}

Wir setzen also voraus, dass der Grad $n$ einer Gruppe $P$ \emph{durch keine Quadratzahl theilbar} sei. Ist $t$ der grösste Primtheiler von $n$, so giebt es nach dem Cauchy-Sylow'schen Satze (\Go{\Here-s-2-29}{\S.\,29}) einen Theiler $T$ vom Grade $t$ von $P$, der, weil $t$ eine Primzahl ist, eine cyklische Gruppe ist, also aus den Elementen
\[T = 1, \; a, \; a^2, \; \ldots \; a^{t-1}\]
besteht. Wenn sich nun nachweisen liesse, dass unter den gemachten Voraussetzungen $T$ ein Normaltheiler von $P$ ist, so könnte man dieselbe Schlussweise auf die Gruppe $P/T$, deren Grad $n:t$ ist, anwenden, und würde, wenn $t_1$ die zweitgrösste in $n$ aufgehende Primzahl ist, auf einen Normaltheiler $N$ der Gruppe $P/T$ vom Grade $t_1$ schliessen. Daraus würde dann aber folgen (\Go{\Here-s-2-6}{\S.\,6}, 2.), dass $P$ einen Normaltheiler $T_1$ vom Grade $t\,t_1$ hat, von dem $T$ selbst wieder Normaltheiler ist. Indem man in gleicher Weise die Gruppe $P/T_1$ betrachtet u.\,s.\,f., ergiebt sich eine Compositionsreihe von $P$:
\[P, \; T_k, \; T_{k-1}, \; \ldots \; T_1, \; T, \; 1,\]
in der die Indexreihe aus den der Grösse nach aufsteigend geordneten Primfactoren von $n$ besteht, und $P$ ergiebt sich als metacyklisch. Alles kommt also darauf an, nachzuweisen, dass $T$ ein \emph{Normaltheiler} von $P$ ist.

Dieser Satz ist leichter zu beweisen, wenn man ihn als speciellen Fall eines allgemeineren betrachtet, als wenn man ihn direct angreift. Dieser allgemeinere Satz lautet unter den über $P$ und $n$ gemachten Voraussetzungen:

$\alpha$) \emph{Ist $n = \mu\nu$ in zwei Factoren zerlegt und ist jeder Primtheiler von $\nu$ grösser als jeder Primtheiler}
\NFolio{2}{130}\emph{von $\mu$, so giebt es $\nu$ und nicht mehr Elemente in $P$, deren Grad in $\nu$ aufgeht.}

Wenden wir diesen Satz auf $\nu = t$ an, so folgt, dass es ausser $T$ keine Elemente in $P$ geben kann, deren Grad $= t$ ist. Wenn aber $c$ irgend ein Element von $P$ ist, so ist die mit $T$ conjugirte Gruppe $c^{-1}Tc$ gleichfalls vom Grade $t$, und muss also mit $T$ identisch sein. Damit ist dann bewiesen, dass $T$ ein Normaltheiler von $P$ ist.

Zum Beweis des Satzes $\alpha$) wendet man die vollständige Induction an. Derselbe ist offenbar richtig, wenn $\mu = 1$, $\nu = n$ ist, und wir setzen also als bewiesen voraus:

$\alpha'$) \emph{Ist $\mu'\nu'$ durch kein Quadrat theilbar, jeder Primtheiler von $\nu'$ grösser als jeder Primtheiler von $\mu'$, und die Anzahl der Primtheiler von $\mu'$ kleiner als die Anzahl der Primtheiler von $\mu$, so giebt es in jeder Gruppe vom Grade $\mu'\nu'$ genau $\nu'$ Elemente, deren Grad ein Theiler von $\nu'$ ist.}

Um daraus den Beweis des Satzes $\alpha$) abzuleiten, bezeichnen wir mit $p$ den grössten Primtheiler von $\mu$ und mit $Q$ eine in $P$ enthaltene Gruppe vom Grade $p$, deren Existenz nach dem Cauchy-Sylow'schen Theorem feststeht. Dann sind alle Primfactoren von $\nu$ grösser als $p$. Wie in \Go{\Here-s-2-30}{\S.\,30} bezeichnen wir mit $R$ die Gruppe, die aus allen der Bedingung
\[c^{-1}Qc = Q\]
genügenden Elementen $c$ von $P$ besteht, deren Grad wir, wie oben, mit $pr$ bezeichnen; $j$ bedeutet, wie früher, den Index des Theilers $R$ von $P$. Wir setzen $r = r_1 r_2$, und verstehen unter $r_1$ den grössten gemeinschaftlichen Theiler von $\mu$ und $r$, so dass $r_2$ der grösste gemeinschaftliche Theiler von $\nu$ und $r$ ist. Es ist dann
\[n = \mu\nu = r_1 p r_2 j.\]

Nach der Hypothese $\alpha'$) enthält nun $P$ genau $p\nu$ Elemente, deren Grad ein Theiler von $p\nu$ ist; es möge mit $U$ die Gesammtheit dieser Elemente bezeichnet sein. Die Gruppe $R$ enthält aber, gleichfalls nach $\alpha'$), genau $pr_2$ Elemente, deren Grad ein Theiler von $pr_2$, also ein Theiler von $p\nu$ ist. Dieses System wollen wir mit $V$ bezeichnen. Offenbar sind alle Elemente von $V$ zugleich in $U$ enthalten.

\NFolio{2}{131}Wenn wir nun noch beweisen können, dass es in $U$ \emph{genau $(p-1)\nu$ Elemente giebt, deren Grad durch $p$ theilbar ist,} so sind wir am Ziele; denn dann folgt, dass es unter den Elementen $U$ und also auch unter den Elementen von $P$ genau
\[p\nu - (p-1)\nu = \nu\]
giebt, deren Grad ein Theiler von $\nu$ ist.

Dies ergiebt sich aber aus Folgendem:

$\beta$) \emph{Ist $v$ ein Element aus $V$, so gehören alle Elemente $vQ$ (deren Anzahl $p$ beträgt) zu $V$. Es giebt darunter $p-1$, deren Grad durch $p$ theilbar ist, und eines, dessen Grad nicht durch $p$ theilbar ist. In $V$ giebt es $(p-1)r_2$ Elemente, deren Grad durch $p$ theilbar ist, und $r_2$ Elemente, deren Grad nicht durch $p$ theilbar ist.}

Denn ist $a$ ein von $1$ verschiedenes Element von $Q$, so ist, da $v$ zu $R$ gehört, also $v^{-1}av$ in $Q$ enthalten ist, und da $Q$ aus den Potenzen von $a$ besteht,
\Weq{e-2-32-1}{1}{v^{-1}av = a^s.}

Durch wiederholte Anwendung ergiebt sich daraus für jeden Exponenten $h$
\Weq{}{2}{v^{-h}av^h = a^{s^h}.}

Nehmen wir für $h$ den Grad des Elementes $v$, der nach der Voraussetzung ein Theiler von $p\nu$ ist, setzen also $v^h = 1$, so folgt
\Weq{}{3}{a = a^{s^h}, \quad s^h \equiv 1 \pmod{p}.}

In $h$ gehen aber keine anderen Primfactoren auf als solche, die gleich oder grösser als $p$ sind, und also ist $p-1$ relativ prim zu $h$ und man kann der Congruenz
\Weq{}{4}{xh \equiv 1 \pmod{p-1}}
genügen; demnach ergiebt sich aus dem Fermat'schen Lehrsatze:
\Weq{}{5}{s^{xh} \equiv s \equiv 1 \pmod{p},}
also nach \Go{\Here-e-2-32-1}{(1)}:
\Weq{}{6}{av = va,}
d.\,h. $a$ und $v$ sind vertauschbar. Daraus folgt für jeden Exponenten $\lambda$
\Weq{e-2-32-7}{7}{(va)^\lambda = v^\lambda a^\lambda.}

\NFolio{2}{132}Ist, wie vorhin, $h$ der Grad von $v$, und setzen wir, wenn $h$ durch $p$ theilbar ist, $\lambda = h$, und wenn $h$ nicht durch $p$ theilbar ist, $\lambda = hp$, so folgt aus \Go{\Here-e-2-32-7}{(7)} $(va)^\lambda = 1$, d.\,h. der Grad von $va$ ist ein Theiler von $h$ oder von $hp$, also jedenfalls ein Theiler von $p\nu$; d.\,h. $va$ \emph{ist in} $V$ \emph{enthalten}.

Ersetzen wir nun in \Go{\Here-e-2-32-7}{(7)} $a$ durch $a^x$ und lassen $x$ die Reihe der Zahlen $0, 1, \ldots p-1$ durchlaufen, so durchläuft $a^x$ die Gruppe $Q$ und $va^x$ das System $vQ$, und es ist für jedes $\lambda$
\Weq{}{8}{(va^x)^\lambda = v^\lambda a^{x\lambda}.}

Wenn nun der Grad $h$ von $v$ nicht durch $p$ theilbar ist, so ist
\[(va^x)^h = a^{xh},\]
also nur dann $= 1$, wenn $x = 0$ ist; dagegen ist
\[(va^x)^{ph} = 1,\]
d.\,h. der Grad von $va^x$ ist, wenn $x$ nicht $= 0$ ist, ein Theiler von $ph$, aber nicht von $h$, also durch $p$ theilbar; dagegen ist er $= h$, wenn $x = 0$ ist.

Ist aber der Grad $h$ von $v$ durch $p$ theilbar, so ist er von der Form $pg$, und $g$ ist durch $p$ nicht theilbar, weil $p$ nur einfach in $n$, also auch in $h$ aufgeht. Es ist also $v^g$ ein Element aus $R$ vom Grade $p$, und muss also nach \Go{\Here-s-2-30}{\S.\,30} in $Q$ enthalten sein. Setzen wir also hiernach
\[v^g = a^y,\]
so wird
\[(va^x)^g = a^{y+gx},\]
und dies ist dann und nur dann $= 1$, wenn $y + gx \equiv 0 \pmod{p}$ wird, was nur für \emph{einen} Werth von $x$ eintritt. Für diesen Werth von $x$ ist der Grad von $va^x$ ein Theiler von $g$; für die anderen Werthe von $x$ ist er Theiler von $pg$, aber nicht von $g$, also durch $p$ theilbar. Damit sind die beiden ersten Behauptungen des Satzes $\beta$) erwiesen.

Um auch den letzten Theil einzusehen, bemerke man, dass, wenn $v_1, v_2$ zwei Elemente aus $V$ bedeuten, die Systeme $v_1 Q, v_2 Q$ entweder ganz identisch sind, oder kein einziges gemeinschaftliches Element haben. Daraus folgt, dass man $V$ in der Weise darstellen kann:
\[V = v_1 Q + v_2 Q + \cdots + v_{r_2} Q\]
(obwohl $V$ im Allgemeinen keine Gruppe ist), und in jedem dieser $r_2$ Theilsysteme $vQ$ giebt es $p-1$ Elemente, deren Grad
\NFolio{2}{133}durch $p$ theilbar ist, und ein Element, dessen Grad nicht durch $p$ theilbar ist.

Nach dem Satze II, \Go{\Here-s-2-30}{\S.\,30} giebt es $j$ und nicht mehr von einander verschiedene conjugirte Gruppen $Q, Q', Q'', \ldots Q^{(j-1)}$ in $P$, und $j$ von einander verschiedene conjugirte Gruppen $R, R', R'', \ldots R^{(j-1)}$.

Es lässt sich hiernach der Satz beweisen:

$\gamma$) \emph{Jedes Element von $P$, dessen Grad durch $p$ theilbar ist, kommt in einer und nur in einer der Gruppen $R, R', R'' \ldots R^{(j-1)}$ vor.}

Die Gruppen $Q, Q', Q'' \ldots$ sind, da ihr Grad eine Primzahl ist, cyklisch, und je zwei enthalten, weil sie von einander verschieden sind, ausser dem Einheitselemente kein gemeinsames Element. Es sei
\[Q = 1, a, a^2, \ldots a^{p-1}.\]

Die Gruppe $R$, die aus allen der Bedingung
\[c^{-1}Qc = Q\]
genügenden Elementen besteht, enthält ausser den Potenzen von $a$ kein Element vom Grade $p$; und Entsprechendes gilt für die anderen Gruppen $Q', R', Q'', R'' \ldots$

Ist nun $b$ ein Element von $P$, dessen Grad durch $p$ theilbar ist und gleich $ps$ sein mag, so dass $s$ nicht durch $p$ theilbar ist, so ist $b^s$ ein Element, dessen Grad $p$ ist, und das also in einer und nur in einer der cyklischen Gruppen $Q, Q', Q'' \ldots$ vorkommt. Ist aber $b^s = a$ ein Element von $Q$, so ist
\[b^{-1}ab = a,\]
d.\,h. $b$ kommt in der Gruppe $R$ vor, und kann in keiner der anderen Gruppen, z.\,B. in $R'$, vorkommen, weil sonst $b^s$ auch in $Q'$ vorkäme, was nicht möglich ist, da $Q$ und $Q'$ nur das Einheitselement gemein haben. Damit ist $\gamma$) bewiesen.

$\delta$) \emph{In $U$ giebt es genau $jr_2(p-1)$ Elemente, deren Grad durch $p$ theilbar ist.}

Unter $U$ haben wir die Gesammtheit der Elemente von $P$ verstanden, deren Grad ein Theiler von $pr$\Sic{2x218} ist. Nun giebt es nach $\beta$) in $R$ genau $r_2(p-1)$ Elemente aus $U$, deren Grad durch $p$ theilbar ist, und da jede der $j$ Gruppen $R, R', R'', \ldots$ an Stelle von $R$ treten kann, so folgt $\delta$) aus $\gamma$). Um also noch zu zeigen, worauf nach dem Obigen alles ankommt, dass in $U$
\NFolio{2}{134}genau $(p-1)\nu$ Elemente vorkommen, deren Grad durch $p$ theilbar ist, ist also nur noch die Formel
\[\varepsilon)\quad \nu = j\,r_2\]
zu beweisen. Diese ergiebt sich aus folgender Ueberlegung. Nach $\alpha')$ ist die Anzahl der Elemente $U$ gleich $p\,\nu$. Unter diesen Elementen $U$ ist aber gewiss eines, das Einheitselement, dessen Grad nicht durch $p$ theilbar ist, und folglich ist nach $\delta)$
\[j\,r_2\,(p-1) < p\,\nu.\]

Andererseits ist $n = \mu\,\nu = p\,r_1 r_2 j$, und da $\nu$ relativ prim zu $p\,r_1$ ist, so ist $j\,r_2$ durch $\nu$ theilbar. Also ist $j\,r_2 : \nu$ eine ganze positive Zahl, die kleiner als $p : p-1$ und folglich auch kleiner als 2 ist, und die daher nur gleich 1 sein kann. Dadurch ist $\varepsilon)$ bewiesen und zugleich das ganze Theorem.

\WSec{2}{33}{Gruppen vom Grade $p^{\alpha} q$.}{Gruppen vom Grade pα q.}
Frobenius hat in der erwähnten Abhandlung den Satz ausgesprochen:

VI. \emph{Jede Gruppe vom Grade $p^{\alpha} q$ ist, wenn $p$ und $q$ von einander verschiedene Primzahlen sind und $\alpha$ einen beliebigen positiven Exponenten bedeutet, metacyklisch.}

Der folgende Beweis dieses Satzes entstammt einer brieflichen Mittheilung von Frobenius an den Verfasser.

Zunächst ist klar, dass es genügt, zu beweisen, dass keine Gruppe $P$ vom Grade $p^{\alpha} q$ einfach ist. Unser Satz ist nämlich bewiesen für $\alpha = 1$. Nehmen wir ihn also für jedes kleinere $\alpha$ schon als bewiesen an, und setzen voraus, dass $P$ einen echten Normaltheiler $Q$ habe, der mehr als das Einheitselement umfasst, so sind die beiden Gruppen $Q$, $P/Q$ nach der Voraussetzung oder nach dem Satze IV metacyklisch, und also ist auch $P$ metacyklisch.

Wir nehmen also jetzt an, es sei die Gruppe $P$ vom Grade $p^{\alpha} q$ einfach, und wir haben aus dieser Annahme einen Widerspruch abzuleiten, um ihre Unmöglichkeit nachzuweisen.

$\alpha)$ Zunächst haben wir nach dem Satze I., \Go{\Here-s-2-29}{\S.\,29} einen Theiler von $P$ vom Grade $q$. Wir wollen annehmen, es gebe einen
\NFolio{2}{135}Theiler von $P$ vom Grade $p^{\beta} q$, wobei $0 \leqq \beta < \alpha$ vorausgesetzt ist, und es sei $\beta$ so gross als möglich angenommen. Dann ist wegen der vorausgesetzten Einfachheit der Gruppe $P$ der Satz \Go{\Here-s-2-28}{\S.\,28}, 2. anwendbar, wonach $P$ isomorph ist mit einer Permutationsgruppe von $p^{\alpha-\beta}$ Ziffern. Unter den Permutationen dieser Gruppe giebt es auch solche, deren Grad durch $q$ theilbar ist, und die also, in ihre Cyklen zerlegt, einen Cyklus von $q$ Ziffern enthalten müssen, und daraus folgt:
\Weq{e-2-33-1}{1}{p^{\alpha-\beta} > q.}

$\beta)$ Es sei nun zweitens $Q$ ein Theiler von $P$ vom Grade $p^{\alpha}$ und Index $q$. Da nach der Voraussetzung $P$ einfach ist, so kann die in \Go{\Here-s-2-30}{\S.\,30} mit $R$ bezeichnete Gruppe, die aus den mit $Q$ vertauschbaren Elementen von $P$ besteht, nicht mit $P$ identisch sein, da sonst $Q$ ein Normaltheiler von $P$ wäre, was doch, da $P$ als einfache Gruppe vorausgesetzt ist, unmöglich ist. Da aber $Q$ ein Theiler von $R$ ist, und der Index von $Q$ in Bezug auf $P$ eine Primzahl, so muss $R = Q$ sein. Nach II, \Go{\Here-s-2-30}{\S.\,30} giebt es also $q$ und nicht mehr von einander verschiedene conjugirte Gruppen
\[Q,\ Q_1,\ Q_2,\ \dots\ Q_{q-1},\]
die alle vom Grade $p^{\alpha}$ sind. Unter diesen Gruppen nehmen wir zwei, etwa $Q$, $Q_1$, die einen grössten gemeinschaftlichen Theiler $Q_0$ vom Grade $p^{\gamma}$ haben, und wir nehmen diese beiden Gruppen so gewählt an, dass $\gamma$ \emph{so gross als möglich} wird. Es ist dann $0 \leqq \gamma < \alpha$. Wenden wir nun auf die Gruppe $P$ das Theorem \Go{\Here-s-2-28}{\S.\,28}, 3. an, indem wir für die beiden Gruppen $Q$, $R$ jenes Theorems die Gruppe $Q$ setzen, so ist
\[q = h_1 + h_2 + h_3 + \cdots,\]
und darin ist $h_1 = 1$, und die übrigen Summanden $h_2, h_3, \dots$ sind die Indices von grössten gemeinschaftlichen Theilern von $Q$ mit je einer der Gruppen $Q_1, Q_2, \dots$. Also sind $h_1, h_2, \dots$\Sic{2x219} durch $p^{\alpha-\gamma}$ theilbar,
und es folgt
\[q \equiv 1 \pmod{p^{\alpha-\gamma}},\]
also
\Weq{}{2}{q > p^{\alpha-\gamma},}
und folglich wegen \Go{\Here-e-2-33-1}{(1)}:
\Weq{e-2-33-3}{3}{\gamma > \beta,\quad \gamma > 0.}

$\gamma)$ Ist nun also $Q_0$ der Durchschnitt von $Q$ und $Q_1$ vom Grade $\gamma$\Sic{2x220},
so können wir nach \Go{\Here-s-2-31}{\S.\,31}, III. einen Theiler $R$ von $Q$ vom Grade $p^{\gamma+1}$ bestimmen, von dem $Q_0$ ein Normaltheiler ist, und $R$
\NFolio{2}{136}ist dann in keiner der Gruppen $Q_1, Q_2, \dots, Q_{q-1}$ enthalten, weil angenommen war, dass $Q$ mit keiner dieser Gruppen einen Theiler gemein hat, dessen Grad grösser als $p^{\gamma}$ ist. Ebenso können wir einen Theiler $R_1$ von $Q_1$ vom Grade $p^{\gamma+1}$ finden, von dem $Q_0$ Normaltheiler ist, und der in keiner der Gruppen $Q, Q_2, \dots, Q_{q-1}$ enthalten ist. Nun ist $R$ sowohl als $R_1$ in $P$ enthalten. Wir betrachten die kleinste Gruppe $S$, die $R$ und $R_1$ zugleich enthält, die jedenfalls in $P$ enthalten ist (das kleinste gemeinschaftliche Vielfache von $R$ und $R_1$). Der Grad dieser Gruppe $S$ kann nicht eine Potenz von $p$ sein, da sonst nach dem Satze II., \Go{\Here-s-2-30}{\S.\,30} $S$ und mithin $R$ und $R_1$ in einer der Gruppen $Q, Q_1, \dots, Q_{q-1}$ enthalten sein müssten. Es ist aber $R$ nur in $Q$, $R_1$ nur in $Q_1$ enthalten; also ist diese Annahme unzulässig. Der Grad von $S$ muss also von der Form $p^{\lambda} q$ sein.

Es kann aber $\lambda$ nicht kleiner als $\alpha$ sein; denn es ist, da eine Gruppe vom Grade $p^{\gamma+1}$ in $S$ enthalten ist, nämlich $R$,
\Weq{e-2-33-4}{4}{\lambda \geqq \gamma+1 > \beta.}

Nach der in $\alpha)$ gemachten Voraussetzung ist aber in $P$ kein Theiler vom Grade $p^{\lambda} q$ enthalten, in dem $\lambda$ zugleich grösser als $\beta$ und kleiner als $\alpha$ ist. Nach \Go{\Here-e-2-33-4}{(4)} ist also nothwendig $\lambda = \alpha$, d.\,h. $S$ ist mit $P$ identisch.

Nun ist $Q_0$ ein Normaltheiler von $R$ und $R_1$. Fassen wir also alle Elemente $c$ von $P$, die der Bedingung
\[c^{-1}\,Q_0\,c = Q_0\]
genügen, zu einer Gruppe zusammen, so enthält diese Gruppe sowohl $R$ als $R_1$, und ist also die ganze Gruppe $P$. Es ist also $Q_0$ auch Normaltheiler von $P$. Da nach \Go{\Here-e-2-33-3}{(3)} $\gamma$ grösser als Null ist, so ist der Grad von $Q_0$ grösser als 1, und wir stossen auf einen Widerspruch mit der Annahme, dass $P$ einfach sei.

\WSec{2}{34}{Einfache Gruppen.}{Einfache Gruppen.}
Die Sätze, die wir in den vorhergehenden Paragraphen kennen gelernt haben, gestatten ziemlich weitgehende Schlüsse über die Natur der Gruppen. Sie zeigen, dass wenigstens bei den niedrigeren Gradzahlen die metacyklischen (und cyklischen) Gruppen entschieden überwiegen. Um so höheres Interesse beanspruchen
\NFolio{2}{137}die wenigen darunter enthaltenen nicht metacyklischen und besonders die einfachen nicht cyklischen Gruppen.

Es ist bis jetzt nicht gelungen, die Gradzahlen der einfachen Gruppen in einem bestimmten Gesetze zusammenzufassen, und man hat sich begnügt, einerseits mit Hülfe der oben entwickelten Sätze, andererseits durch besondere Methoden alle einfachen Gruppen bis zu gewissen Grenzen der Gradzahlen zu ermitteln. Hölder hat diese Untersuchungen für die Gradzahlen bis 200 und Cole für die Gradzahlen bis 500 durchgeführt\footnote{Hölder, Mathematische Annalen, Bd.~40. Cole, American Journal, Vol.~14.}. Von einfachen nicht cyklischen Gruppen haben sich dabei nur die auch schon aus anderen Untersuchungen bekannten von den Graden 60, 168, 360 ergeben. Es ist ferner noch eine einfache Gruppe vom Grade 660 bekannt, und neuerdings haben Cole und Moore noch auf eine einfache Gruppe vom Grade 504 aufmerksam gemacht\footnote{Bulletin of the New York mathem. society, Oct.\,1893.}. Diese Untersuchungen werden mit dem Wachsen der Gradzahlen sehr mühsam. Wir wollen uns hier auf die Betrachtung der Gradzahlen des ersten Hunderts beschränken.

Hier erweist sich nach den drei allgemeinen Sätzen von Sylow und Frobenius die Mehrzahl der Gruppen als metacyklisch, und es bleiben nur die Gradzahlen
\[36,\ 60,\ 72,\ 84,\ 90,\ 100\]
übrig. Dass aber eine Gruppe $36^{\text{sten}}$ Grades nicht einfach sein kann, ergiebt sich nach dem Sylow'schen Satze. Denn eine solche Gruppe müsste einen Theiler $9^{\text{ten}}$ Grades haben und müsste also durch die Permutationen von vier Ziffern darstellbar sein. Das ist aber unmöglich, weil es nur 24 Permutationen von vier Ziffern giebt. Eine Gruppe vom Grade $72 = 8\cdot 9$ muss nach \Go{\Here-s-2-30}{\S.\,30}, II., da 8 nicht $\equiv 1 \pmod{3}$ ist, einen Theiler vom Grade 18 enthalten, und wäre also, wenn sie einfach wäre, ebenfalls durch die Permutationen von vier Ziffern darstellbar, was noch weniger möglich ist. Dass einfache Gruppen von den Graden 84 und 100 nicht existiren können, ergiebt sich gleichfalls sofort aus den Sylow'schen Sätzen, da, wenn wir die Gruppen $7^{\text{ten}}$ oder $25^{\text{sten}}$ Grades aussondern, kein Theiler übrig bleibt, der nach dem Modul 7 oder 5 mit 1 congruent ist. Dass alle diese Gradzahlen nur metacyklischen Gruppen angehören können, folgt dann nach \Go{\Here-s-2-6}{\S.\,6}, 2. ohne Weiteres daraus, dass die Gruppen, deren Grade
\NFolio{2}{138}echte Theiler dieser Zahlen sind, schon als metacyklisch erwiesen sind.

Es bleibt nur noch die Untersuchung der Zahlen 60 und 90 übrig. Dass eine einfache Gruppe vom $60^{\text{sten}}$ Grade existirt, wissen wir schon; nämlich die alternirende Gruppe der Permutationen von fünf Buchstaben (Bd.~I, \Go{\Here-s-1-177}{\S.\,177}). Es ist aber noch fraglich, ob dies die einzige ist.

Eine einfache Gruppe $P$ vom Grade 60 enthält nach \Go{\Here-s-2-29}{\S.\,29}, I. als Theiler eine Gruppe $5^{\text{ten}}$ Grades und eine Gruppe $3^{\text{ten}}$ Grades. Nimmt man in dem zweiten Sylow'schen Satze (\Go{\Here-s-2-30}{\S.\,30}) für $Q$ die Gruppe $5^{\text{ten}}$ Grades, so muss $R$ vom $10^{\text{ten}}$ Grade sein, weil der Index von $R$ congruent mit 1 nach dem Modul 5, also nur $= 6$ sein kann. Also kann die Gruppe $P$ vom $60^{\text{sten}}$ Grade nach \Go{\Here-s-2-28}{\S.\,28}, 2. als transitive Permutationsgruppe von sechs Ziffern dargestellt werden; sie kann aber keine cyklische Permutation von nur drei Ziffern enthalten, weil sie als einfache Gruppe (nach Bd.~I, \Go{\Here-s-1-158}{\S.\,158}, 2.) primitiv sein muss, und daher, wenn sie einen dreigliedrigen Cyklus enthielte, nach Bd.~I, \Go{\Here-s-1-153}{\S.\,153}, 10. die ganze alternirende Gruppe $360^{\text{sten}}$ Grades enthalten müsste. Wir können also eine der Permutationen $3^{\text{ten}}$ Grades in der Form annehmen:
\[a = (1, 2, 3) (4, 5, 6).\]

Hierzu wollen wir eine Permutation $5^{\text{ten}}$ Grades, $b$, fügen, die nur eine cyklische sein kann. Lassen wir darin die Ziffer 6 fehlen, so können wir statt $b$ eine solche Potenz von $b$ nehmen (die ja auch in $P$ vorkommen muss), dass etwa 1, 2 die beiden ersten Ziffern werden, und dann bleiben noch sechs Möglichkeiten für $b$ übrig:
\[(1, 2, 3, 4, 5), \quad (1, 2, 4, 3, 5), \quad (1, 2, 4, 5, 3),\]
\[\Tight (1, 2, 3, 5, 4), \quad (1, 2, 5, 3, 4), \quad (1, 2, 5, 4, 3);\]
von diesen sechs Annahmen sind aber wieder die drei in einer Reihe stehenden nicht wesentlich (d.\,h. nur durch die Bezeichnung) verschieden. Denn ersetzt man z.\,B. bei der zweiten Annahme $b = (1, 2, 4, 3, 5)$ das Element $a$ durch $a^2$ und $b$ durch $b^3$, so erhält man
\[(1, 3, 2) (4, 6, 5); \quad (1, 3, 2, 5, 4),\]
was durch Vertauschung der Ziffern 2 mit 3 und 4 mit 5 in die erste Annahme übergeht. Die dritte Annahme $b = (1, 2, 4, 5, 3)$ geht, wenn man $b$ durch $b^4$ und $a$ durch $a^2$ ersetzt und dann
\NFolio{2}{139}1 mit 2 und 4 mit 5 vertauscht, in die erste über, und ebenso lassen sich die drei anderen Annahmen über $b$ auf einander zurückführen. Es bleiben also nur zwei Möglichkeiten zu untersuchen:
\[\begin{gathered}
a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 4, 5) \\
a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 5, 4).
\end{gathered}\]

Davon ist aber die erste zu verwerfen, weil sie in
\[a^2 b = (1, 4, 6)\]
einen dreigliedrigen Cyklus ergeben würde, der nicht vorkommen kann. Es bleibt also nur die einzige Möglichkeit:
\[a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 5, 4),\]
und es giebt also, wenn man äquivalente Gruppen als nicht verschieden betrachtet, nur \emph{eine} einfache Gruppe $60^{\text{sten}}$ Grades.

Diese beiden Elemente $a, b$ kann man als erzeugende Elemente der ganzen Gruppe betrachten und man kann durch ihre wiederholte Zusammensetzung auf sehr mannigfaltige Art die ganze Gruppe vom $60^{\text{sten}}$ Grade herleiten. Wir bekommen ausser dem Einheitselemente die Permutationen $5^{\text{ten}}$ Grades:
\[\begin{gathered}
(2, 3, 6, 5, 4), \quad (1, 3, 5, 6, 4), \quad (1, 2, 5, 4, 6), \\
(1, 2, 6, 3, 5), \quad (1, 2, 4, 6, 3), \quad (1, 2, 3, 5, 4),
\end{gathered}\]
die mit ihren Potenzen 24 ergeben; ferner die Permutationen $3^{\text{ten}}$ Grades:
\[\begin{array}{ll}
(1, 2, 3) (4, 5, 6), & (1, 3, 5) (2, 4, 6), \\
(1, 2, 4) (3, 6, 5), & (1, 3, 6) (2, 4, 5), \\
(1, 2, 5) (3, 6, 4), & (1, 4, 5) (2, 3, 6), \\
(1, 2, 6) (3, 4, 5), & (1, 4, 6) (2, 3, 5), \\
(1, 3, 4) (2, 6, 5), & (1, 5, 6) (2, 3, 4),
\end{array}\]
die mit ihren Quadraten zusammen 20 ergeben. Endlich erhält man noch 15 Permutationen $2^{\text{ten}}$ Grades:
\[\begin{array}{lll}
(1, 2) (3, 4), & (1, 2) (5, 6), & (3, 4) (5, 6), \\
(1, 3) (4, 5), & (1, 3) (2, 6), & (2, 6) (4, 5), \\
(1, 4) (2, 5), & (1, 4) (3, 6), & (2, 5) (3, 6), \\
(1, 5) (2, 3), & (1, 5) (4, 6), & (2, 3) (4, 6), \\
(1, 6) (2, 4), & (1, 6) (3, 5), & (2, 4) (3, 5),
\end{array}\]
von denen je drei in einer Reihe stehenden mit dem Einheitselemente zusammen eine Gruppe $4^{\text{ten}}$ Grades bilden.

Dass diese Gruppe auch dargestellt werden kann durch die Permutationen von fünf Ziffern, ergiebt sich nun schon daraus,
\NFolio{2}{140}dass eine einfache Permutationsgruppe $60^{\text{sten}}$ Grades bei fünf Ziffern wirklich existirt, nämlich die alternirende Gruppe.

Man kann aber auch die Thatsache dadurch verificiren, dass man einen Theiler $12^{\text{ten}}$ Grades von $P$ nachweist (\Go{\Here-s-2-28}{\S.\,28}, 3.)\Sic{2x221}. Man erhält diesen Theiler $12^{\text{ten}}$ Grades z.\,B. daraus, dass die Gruppe $4^{\text{ten}}$ Grades:
\[Q = 1, (1, 2) (3, 4), (1, 2) (5, 6), (3, 4) (5, 6)\]
mit den Permutationen $3^{\text{ten}}$ Grades:
\[c = (1, 3, 5) (2, 4, 6)\]
vertauschbar ist, d.\,h. der Bedingung $c^{-1} Q c = Q$ genügt, und erhält also dann eine Gruppe $12^{\text{ten}}$ Grades:
\[Q, \; Q c, \; Q c^2.\]

Die einfache Gruppe $60^{\text{sten}}$ Grades wird auch die \emph{Ikosaëdergruppe} genannt aus einem Grunde, den wir später kennen lernen werden.

Dieselbe Betrachtung zeigt auch, dass eine einfache Gruppe $90^{\text{sten}}$ Grades nicht existirt. Denn diese Gruppe müsste ein Element $5^{\text{ten}}$ und ein Element $3^{\text{ten}}$ Grades enthalten. Da $90 = 5\cdot 18$ ist und 18 keinen anderen Theiler als 6 hat, der nach dem Modul 5 mit 1 congruent ist, so muss, wenn wir für $Q$ eine Gruppe $5^{\text{ten}}$ Grades wählen, $R$ vom Index 6 sein und die Gruppe $P$ wäre also als transitive Permutationsgruppe von sechs Ziffern darstellbar. Ganz wie oben schliesst man, dass sie die beiden Elemente $a, b$ enthalten müsste, was, wie wir gesehen haben, zur Ikosaëdergruppe führt, die nicht Theiler einer Gruppe $90^{\text{sten}}$ Grades sein kann.

\WSec{2}{35}{Gruppen vom Grade $pq$.}{Gruppen vom Grade pq.}
Es ist nun noch von Interesse, zu untersuchen, wie bei einer gegebenen Gradzahl die Gruppen constituirt sind. Dafür sind die Sätze, die in den vorangegangenen Paragraphen abgeleitet sind, die Grundlagen. Freilich sind wir bis jetzt nur bei den einfacheren Gradzahlen im Stande, die vorhandenen Gruppen vollständig zu übersehen. Am weitesten geht hierin eine Arbeit von Hölder\footnote{Hölder, Die Gruppen der Ordnungen $p^3, pq^2, pqr, p^4$. Mathematische Annalen, Bd.~43.}. Wir betrachten hier nur den einfachen Fall,
\NFolio{2}{141}dass der Grad $pq$ das Product zweier Primzahlen ist, die auch einander gleich sein können.

Eine solche Gruppe $P$ ist metacyklisch und hat einen Normaltheiler $Q$ vom Grade $p$, der also eine cyklische Gruppe ist, die wir so darstellen:
\Weq{}{1}{Q = 1, a, a^2, \dots a^{p-1} \quad (a^p = 1).}

Ist nun $b$ ein nicht in $Q$ enthaltenes Element von $P$, so ist
\[b^{-1} Q b = Q.\]

Wenn $b^h$ die niedrigste Potenz von $b$ ist, die in $Q$ vorkommt, so ist $Q + Qb + \cdots Qb^{h-1}$ eine Gruppe, die mit $P$ identisch sein muss, und folglich muss $h = q$ sein. Wir können also $P$ so darstellen:
\Weq{}{2}{P = Q + Qb + Qb^2 + \cdots + Qb^{q-1}.}

Ist nun $g$ eine primitive Wurzel der Primzahl $p$ und $\nu$ ein vorläufig noch unbestimmter Exponent, der nach dem Modul $p - 1$ zu nehmen ist, so folgt, da $b^{-1} a b$ in $Q$ enthalten ist,
\Weq{e-2-35-3}{3}{b^{-1} a b = a^{g^\nu},}
woraus sich für jeden Exponenten $\alpha$ ergiebt:
\Weq{}{4}{b^{-1} a^\alpha b = a^{\alpha g^\nu},}
und durch wiederholte Zusammensetzung mit $b$:
\Weq{e-2-35-5}{5}{b^{-\beta} a^\alpha b^\beta = a^{\alpha g^{\nu\beta}}.}

Nun ist jedenfalls $b^{pq} = 1$, und wenn wir also in \Go{\Here-e-2-35-5}{(5)} $\beta = pq$ setzen, so folgt, dass für jedes $\alpha$
\[a^{\alpha g^{\nu pq}} = a^\alpha,\]
also $g^{\nu pq} \equiv 1 \pmod{p}$ oder
\Weq{}{6}{\nu pq \equiv 0 \pmod{p - 1}}
sein muss. Hieraus schliesst man weiter, dass, wenn $p - 1$ nicht durch $q$ theilbar ist, was immer eintritt, wenn $p = q$ ist, $\nu$ durch $p - 1$ theilbar, also nach \Go{\Here-e-2-35-3}{(3)}
\[ab = ba,\]
und in Folge dessen auch für jedes $\alpha, \beta, \alpha', \beta'$:
\[a^\alpha b^\beta = b^\beta a^\alpha, \quad a^\alpha b^\beta a^{\alpha'} b^{\beta'} = a^{\alpha'} b^{\beta'} a^\alpha b^\beta,\]
d.\,h. dass die Gruppe eine Abel'sche sein muss. Diesen Fall haben wir aber schon im zweiten Abschnitte dieses Bandes untersucht und gefunden, dass es, wenn $p = q$ ist, zwei Gruppen (mit
\NFolio{2}{142}den beiden Invarianten $p, p$ oder mit einer Invariante $p^2$), und
wenn $p$ von $q$ verschieden ist, eine Gruppe (mit den beiden Invarianten
$p, q$) giebt.

Es bleibt uns also noch der Fall
\[p \equiv 1 \pmod{q}\]
zu untersuchen, in dem $\nu$ jeden der Bedingung
\[\nu \equiv 0\ \left(\mathrm{mod}\ \frac{p-1}{q}\right)\]
genügenden Werth haben kann, deren es $q$ nach dem Modul
$p - 1$ verschiedene giebt, nämlich:
\Weq{}{7}{\nu = 0,\quad \frac{p-1}{q},\quad 2\,\frac{p-1}{q},\quad \dots\ \frac{(q-1)(p-1)}{q}.}

Der Fall $\nu = 0$ führt auch hier auf eine Abel'sche Gruppe.
Es sind aber auch die anderen Werthe von $\nu$ zulässig, die zu
ebenso vielen nicht commutativen Gruppen führen. Diese nicht
commutativen Gruppen sind unter einander isomorph und werden
auf einander zurückgeführt, wenn man $b$ durch ein $b^\beta$ ersetzt,
wie die Formel \Go{\Here-e-2-35-5}{(5)} zeigt.

Wir können $b^q = 1$ annehmen, denn es ist gewiss $b^q$ in $Q$
enthalten und $b^{pq} = 1$. Wenn also $b^q$ nicht $= 1$ ist, so ersetzen
wir $b$ durch $b^p$.

Man erhält eine der nicht commutativen Gruppen, wenn
man in
\Weq{e-2-35-8}{8}{\Theta = a^\alpha b^\beta}
$\alpha$ die Reihe der Zahlen $0, 1, \dots p - 1$ und $\beta$ die Zahlen
$0, 1, \dots q - 1$ durchlaufen lässt. Die Zusammensetzung zweier
Elemente dieser Gruppe ergiebt sich nach \Go{\Here-e-2-35-5}{(5)} aus
\Weq{e-2-35-9}{9}{b^\beta a^\alpha = a^{\alpha g^{-\nu\beta}} b^\beta, \quad a^p = 1,\ b^q = 1,}
wodurch man jedes Compositum aus Elementen $\Theta$ auf die Form
$\Theta$ zurückführen kann.

Um zu zeigen, dass die Elemente \Go{\Here-e-2-35-8}{(8)} nach den Compositionsregeln
 \Go{\Here-e-2-35-9}{(9)} wirklich eine Gruppe bilden, hat man die Eigenschaften
der Gruppe, nämlich, dass aus $\Theta\Theta' = \Theta\Theta''$ und aus $\Theta'\Theta = \Theta''\Theta$
folgt, dass $\Theta' = \Theta''$ ist, und ferner das associative Gesetz
\[\Theta(\Theta'\Theta'') = (\Theta\Theta')\Theta''\]
nachzuweisen. Beides aber ergiebt sich sehr leicht aus der Zusammensetzung,
die aus \Go{\Here-e-2-35-9}{(9)} folgt:
\Weq{}{10}{a^\alpha b^\beta a^{\alpha'} b^{\beta'} = a^{\alpha+\alpha' g^{-\nu\beta}} b^{\beta+\beta'}.}

\NextFolio{2}{143}\WSec{2}{36}{Grenzen des Index eines Theilers der symmetrischen Permutationsgruppe.}{Grenzen des Index eines Theilers der symmetrischen Permutationsgruppe.}
Wir beschliessen diese Betrachtungen mit dem Beweise eines
Satzes über Permutationsgruppen, der durch die Schwierigkeit,
die sein Beweis anfangs bot, eine gewisse Berühmtheit erlangt
hat, und der für die Beurtheilung algebraischer Fragen von
Wichtigkeit ist\footnote{Bertrand, Journal de Mathématiques, Tome XV (1845). Serret,
Algèbre supér., Section IV, Chapitre III. C. Jordan, Traité des substitutions,
p.~67. Netto, Substitutionentheorie, Capitel VI. Crelle's Journ.,
Bd.~100.}.

Es handelt sich dabei um die symmetrische Permutationsgruppe
$P$ von $n$ Ziffern und um ihre Theiler von möglichst
kleinem Index. Wir wissen, dass die Gruppe $P$ immer einen
Theiler vom Index 2 hat, nämlich die alternirende Gruppe.
Ausserdem ist noch ein Theiler vom Index $n$ bekannt, der alle
Permutationen von $P$ umfasst, die eine Ziffer ungeändert lassen,
der also intransitiv ist.

Zunächst gilt der folgende Satz:

I. \emph{Der Index eines imprimitiven Theilers von $P$ ist
immer grösser als $n$\Sic{2x222}, und der Index eines intransitiven
Theilers ist gleich oder grösser
als $n$, und nur dann gleich $n$, wenn der Theiler
eine Ziffer in Ruhe lässt, und die übrigen
$n - 1$ Ziffern auf alle mögliche Arten permutirt.}

Nehmen wir an, es sei $Q$ ein imprimitiver Theiler von $P$
vom Index $j$, und es bestehen $r$ Systeme der Imprimitivität von
je $s$ Ziffern, so dass $n = rs$ ist. Eine Zahl, die der Grad der
Gruppe $Q$ sicher nicht übersteigen kann, erhalten wir, wenn wir
alle Permutationen in jedem einzelnen der $r$ Systeme und dann
noch sämmtliche Permutationen der Systeme abzählen. Der Grad
von $Q$ ist also kleiner oder gleich dem Producte $[\Pi(s)]^r\,\Pi(r)$,
wenn für jede ganze Zahl $n$
\[\Pi(n) = 1\cdot 2\cdot 3\dots n\]
\NFolio{2}{144}ist, und folglich ist
\Weq{}{1}{j \geqq \frac{\Pi(n)}{[\Pi(s)]^r\,\Pi(r)}.}

Es ist leicht einzusehen, dass diese Zahl, wenn keiner der
Factoren $r, s$ gleich 1 ist, grösser als $n$ ist. Dies ergiebt sich,
wenn wir den Quotienten so schreiben:
\[\frac{\Pi(n)}{[\Pi(s)]^r\,\Pi(r)} = \frac{(r+1)(r+2)\dots n}{(2\cdot 3\dots s)^r} =\]
\[\Tight \frac{n}{2}\cdot\left(\frac{r+1}{2}\cdot\frac{r+2}{2}\dots\frac{2r-1}{2}\right)\left(\frac{2r}{3}\cdot\frac{2r+1}{3}\dots\frac{3r-1}{3}\right)\dots\]
\[\Tight \left(\frac{(s-1)r}{s}\cdot\frac{(s-1)r+1}{s}\dots\frac{n-1}{s}\right).\]
Denn hiernach ist
\Weq{}{2}{j > \frac{n}{2}\left(\frac{r+1}{2}\right)^{r-1}\left(\frac{2r}{3}\right)^r \dots \left(\frac{(s-1)r}{s}\right)^r.}

Die Factoren $\dfrac{r+1}{2},\Br  \dfrac{2r}{3},\Br  \dots \dfrac{(s-1)r}{s}$ sind alle gleich oder
grösser als 1, denn es ist
\[\frac{(h-1)r}{h} - 1 = \frac{(h-1)(r-1)-1}{h},\]
also immer positiv, und der erste Factor
\[\left(\frac{r+1}{2}\right)^{r-1}\]
ist grösser als 2, wenn $r > 2$ ist. Ist aber $r = 2$, so ist das
Product der beiden Factoren:
\[\left(\frac{r+1}{2}\right)^{r-1}\left(\frac{2r}{3}\right)^r = \frac{3}{2}\left(\frac{4}{3}\right)^2 = \frac{8}{3} > 2,\]
und folglich ist unter allen Umständen $j > n$\Sic{2x223}.

Ist zweitens die Gruppe $Q$ intransitiv, und zerfällt das
System der $n$ Ziffern in zwei Systeme von je $a$ und $b$ Ziffern, so
dass die Ziffern dieser beiden Systeme durch $Q$ nur unter einander
vertauscht werden, und $n = a + b$ ist, so sind alle Permutationen
von $Q$ in der Gruppe enthalten, die aus allen Permutationen
der $a$ und der $b$ Ziffern besteht; d.\,h. der Grad
von $Q$ ist gleich oder kleiner als $\Pi(a)\Pi(b)$, und folglich der
Index $j$ von $Q$
\Weq{e-2-36-3}{3}{j \geqq \frac{\Pi(n)}{\Pi(a)\,\Pi(b)} = \frac{n}{1}\,\frac{n-1}{2}\dots\frac{b+1}{a}.}

\NFolio{2}{145}Nehmen wir, was freisteht, an, dass $b \geqq a$ sei, so ist der
Ausdruck auf der rechten Seite dieser Ungleichung grösser
als $n$, und nur dann gleich $n$, wenn $b = n - 1, a = 1$ ist. In
diesem speciellen Falle kann $j = n$ werden, aber nur dann,
wenn die $n - 1$ Elemente durch $Q$ auf alle möglichen Arten
permutirt werden, was in dem Satze I. ausgesprochen ist.

Die Ausdrücke \Go{\Here-e-2-36-3}{(3)} für die untere Grenze von $j$ sind nichts
Anderes, als die Binomialcoëfficienten $B_a^{(n)}$, deren Bildung
sofort zeigt, dass sie bis zur Mitte hin, d.\,h. so lange $2a \leqq n$,
eine \emph{wachsende Zahlenreihe} bilden.

Wir wollen für den weiteren Gebrauch hieraus den Schluss
ziehen:

$\alpha$) \emph{Ist $a = 1$, lässt also die Gruppe $Q$ eine Ziffer
ungeändert, so ist ihr Grad ein Theiler von
$\Pi(n-1)$, ist aber $a > 1$, so ist der Grad von $Q$
$\leqq \Pi(n-2)\,\Pi(2)$.}

Der Satz, den wir ferner noch beweisen wollen, lautet nun:

II. \emph{Ausser der alternirenden Gruppe giebt es keinen
transitiven und primitiven Theiler $Q$ von $P$,
dessen Index $\leqq n$ ist, ausgenommen in den
beiden Fällen $n = 4, n = 6$.}

Beim Beweise machen wir Gebrauch von den Sätzen (\Go{\Here-s-1-153}{\S.\,153},
9., 10. des ersten Bandes), dass ein transitiver und primitiver
Theiler von $P$, der nicht die ganze alternirende Gruppe enthält,
und daher nicht mit der alternirenden oder der symmetrischen
Gruppe selbst identisch ist, keine Transposition und keine
cyklische Permutation von nur drei Ziffern enthalten kann.

Es sei also $P$ die symmetrische Permutationsgruppe der
$n$ Ziffern $0, 1, 2 \dots n - 1$ und $Q$ ein primitiver und transitiver
Theiler von $P$ vom Index $j$, der nicht die alternirende Gruppe
enthält. Es sei ferner $P$ in die Nebengruppen zerlegt:
\Weq{}{4}{P = Q + Q\pi_1 + Q\pi_2 + \dots + Q\pi_{j-1}.}

Wir betrachten das System der Transpositionen:
\Weq{e-2-36-5}{5}{(0, 1), (0, 2), \dots (0, n-1),}
deren keine in $Q$ vorkommen kann. Ist nun $j < n$, so müssen
wenigstens zwei dieser Permutationen, etwa $(0,1), (0,2)$, in derselben
\NFolio{2}{146}Nebengruppe, etwa in $Q\pi_1$, vorkommen, und folglich giebt es zwei
Permutationen $\varkappa_1, \varkappa_2$ in $Q$, die der Bedingung
\[\varkappa_1 \pi_1 = (0, 1), \quad \varkappa_2 \pi_1 = (0, 2)\]
genügen. Es ist daher
\[\varkappa_1 \pi_1 \pi_1^{-1} \varkappa_2^{-1} = \varkappa_1 \varkappa_2^{-1} = (0,1)(0,2) = (0,1,2)\]
in $Q$ enthalten. Dies aber widerspricht unserer Voraussetzung, dass $Q$ keinen
dreigliedrigen Cyklus enthalten soll. Demnach kann $j$ nicht $< n$ sein. Ist aber
$j = n$, also der Grad von $Q$ gleich $\Pi(n-1)$, so müssen die $n-1$ Permutationen
\Go{\Here-e-2-36-5}{(5)} in $n-1$ verschiedenen Nebengruppen vorkommen, und $P$ lässt sich so darstellen:
\Weq{}{6}{P = Q + Q(0,1) + Q(0,2) + \cdots + Q(0, n-1).}

Betrachten wir irgend eine andere Transposition, z.\,B. $(2,3)$, so kann diese
nicht in $Q$ und nicht in $Q(0,2)$ oder in $Q(0,3)$ vorkommen, weil sonst
$(2,3)(0,2) = (0,2,3)$ oder $(2,3)(0,3) = (0,3,2)$ in $Q$ vorkäme. Wir können also,
ohne die Allgemeinheit zu beeinträchtigen, annehmen, dass $(2,3)$ in $Q(0,1)$
vorkommt, und daraus ergiebt sich:

$\beta$) \emph{Die Gruppe $Q$ enthält das Transpositionspaar}
\Weq{}{7}{(0,1)(2,3).}

Die Gruppe $Q$ hat einen Theiler $Q_0$, der aus allen den Permutationen besteht,
die die Ziffer 0 an ihrer Stelle lassen. Da $Q$ transitiv ist, so ist, wenn
$\varkappa_1,\Br  \varkappa_2,\Br  \ldots,\Br  \varkappa_{n-1}$ Elemente aus $Q$ sind, die die 0
in 1, in 2, \ldots, in $n-1$ überführen,
\Weq{e-2-36-8}{8}{Q = Q_0 + Q_0 \varkappa_1 + \cdots + Q_0 \varkappa_{n-1},}
und da $Q$ vom Grade $\Pi(n-1)$ ist, so folgt hieraus, dass $Q_0$ vom Grade
\Weq{e-2-36-9}{9}{g = \frac{\Pi(n-1)}{n}}
ist. Da $g$ eine ganze Zahl, also $\Pi(n-1)$ durch $n$ theilbar sein muss, so
schliessen wir zunächst, dass der Fall $j = n$ niemals eintreten kann, wenn $n$
eine Primzahl ist, und für diesen Fall ist also unser Theorem II. bewiesen.

Im Allgemeinen können wir aber schliessen:

$\gamma$) \emph{Ist $n$ nicht $= 4$, so sind die $n-1$ Ziffern
$1, 2, \ldots, n-1$ durch $Q_0$ noch transitiv verbunden.}

\NFolio{2}{147}Wäre nämlich $Q_0$ in diesen $n-1$ Ziffern intransitiv, so müsste nach $\alpha$)
\[\begin{aligned}
&\text{entweder } \Pi(n-2) \text{ theilbar durch } g,\\
&\text{oder } \Pi(n-3)\,\Pi(2) \geqq g
\end{aligned}\]
sein; also nach \Go{\Here-e-2-36-9}{(9)}:
\[\begin{aligned}
&\text{entweder } \frac{n}{n-1} \text{ eine ganze Zahl, also } n \geqq 2(n-1)\\
&\text{oder } n^2 - 5n + 2 \leqq 0.
\end{aligned}\]

Das Eine ist unmöglich, wenn $n > 2$ ist, das Andere, wenn $n > 4$ ist.

Wir sehen von dem Falle $n = 4$ ab und betrachten jetzt den Theiler $Q_{0,1}$ von
$Q$, der die beiden Ziffern 0, 1 ungeändert lässt.

Da $Q_{0,1}$, als Permutationsgruppe der $n-1$ Ziffern betrachtet, ein transitiver
Theiler von $Q_0$ ist\Sic{2x224}, so ist, wie man durch nochmalige Anwendung der Zerlegung \Go{\Here-e-2-36-8}{(8)}
schliesst, der Grad $g_1$ von $Q_{0,1}$ gleich $g : n-1$, also
\Weq{e-2-36-10}{10}{g_1 = \frac{\Pi(n-1)}{n(n-1)} = \frac{\Pi(n-2)}{n}.}

Daraus schliessen wir ähnlich wie oben:

$\delta$) \emph{Ist $n$ nicht $= 6$, so sind die $n-2$ Ziffern
$2, 3, \ldots, n-1$ durch $Q_{0,1}$ transitiv verbunden.}

Denn wären sie es nicht, so müsste nach $\alpha$):
\[\begin{aligned}
&\text{entweder } \Pi(n-3) \text{ theilbar durch } g_1,\\
&\text{oder } \Pi(n-4)\,\Pi(2) \geqq g_1
\end{aligned}\]
sein; also nach \Go{\Here-e-2-36-10}{(10)}:
\[\begin{aligned}
&\text{entweder } \frac{n}{n-2} \text{ eine ganze Zahl, also } n \geqq 2n - 4,\\
&\text{oder } n^2 - 7n + 6 \leqq 0.
\end{aligned}\]

Das Erste ist nicht möglich, wenn $n > 4$, das Zweite, wenn $n > 6$ ist.

Ist nun $n > 6$, so gilt noch Folgendes:

$\varepsilon$) \emph{Die Gruppe $Q_{0,1,2}$, die die drei Ziffern 0, 1, 2
ungeändert lässt, hat den Grad}
\[g_2 = \frac{g_1}{n-2} = \frac{\Pi(n-3)}{n},\]
\emph{und es ist nicht möglich, dass durch die ganze Gruppe $Q_{0,1,2}$ noch eine
vierte Ziffer 3 ungeändert bleibt.}

\NFolio{2}{148}Der Grad $g_2$ ergiebt sich genau wie der von $Q_0$ und $Q_{0,1}$. Wenn aber
durch $Q_{0,1,2}$ noch eine vierte Ziffer 3 ungeändert bliebe, so wäre $g_2$ ein
Theiler des Grades der symmetrischen Gruppe von $n-4$ Ziffern, also ein Theiler
von $\Pi(n-4)$. Es müsste also
\[\frac{n\,\Pi(n-4)}{\Pi(n-3)} = \frac{n}{n-3}\]
eine ganze Zahl sein, also $n \geqq 2n - 6$ oder $n \leqq 6$.

Aus $\varepsilon$) schliessen wir, dass es in $Q$ eine Permutation $\varkappa$
giebt, durch die $0, 1, 2, 3$ in $0, 1, 2, 4$ übergeht, worin 4 eine von 3
verschiedene Ziffer ist. Nach $\beta$) enthält also $Q$ auch die Permutation:
\[\varkappa^{-1}(0,1)(2,3)\varkappa = (0,1)(2,4),\]
folglich auch:
\[(0,1)(2,3)(0,1)(2,4) = (2,3,4),\]
also einen dreigliedrigen Cyklus, was der Voraussetzung widerspricht. Hiernach
ist das Theorem II. vollständig bewiesen.

Dass die Fälle $n = 4$ und $n = 6$ wirklich Ausnahmen bilden, geht aus Bd.~I,
\Go{\Here-s-1-160}{\S.\,160} und \Go{\Here-s-1-182}{\S.\,182} hervor, wo wir gesehen haben, \emph{dass die symmetrische
Permutationsgruppe von vier Ziffern einen transitiven Theiler vom Index 3 und
die von sechs Ziffern einen transitiven Theiler vom Index 6 besitzt.}

\UnitStart{c-2-6}{2}{Abschnitt 6. Gruppen linearer Substitutionen.}{Band II, Abschnitt 6}
\NextFolio{2}{149}\BookHead{Zweites Buch.}{Lineare Gruppen.}
\NextFolio{2}{151}\ChapterHead{Sechster Abschnitt.}{Gruppen linearer Substitutionen.}
\WSec{2}{37}{Lineare Substitutionen und ihre Zusammensetzung.}{Lineare Substitutionen und ihre Zusammensetzung.}
Eines der wirksamsten Mittel zur Bildung von Gruppen, auf welches zugleich viele Anwendungen führen, sind die linearen Substitutionen und ihre Zusammensetzung. Wir sind schon mehrfach solchen linearen Substitutionen begegnet und haben sie z.\,B. im zweiten Abschnitte des ersten Bandes bei Gelegenheit des Multiplicationsgesetzes der Determinanten, und sodann im elften Abschnitte bei den äquivalenten Zahlen betrachtet.

Unter einer \Example{92}\emph{linearen Substitution} von $n$ Variablen verstehen wir ein System von Gleichungen, durch das ein System von $n$ Veränderlichen $y_1, y_2, \dots y_n$ linear durch ein anderes System $x_1, x_2, \dots x_n$ ausgedrückt wird. Wir unterscheiden nach der Anzahl der Variablen \emph{unäre, binäre, ternäre, quaternäre} Substitutionen, und wollen im Allgemeinen die Zahl der Variablen die \emph{Dimension} der Substitution nennen. Wir beschränken uns fürs erste auf \emph{homogene Substitutionen}, so dass, wenn mit $a_i^{(\varkappa)}$ die Coëfficienten bezeichnet werden, die Substitution durch das Gleichungssystem
\Weq{e-2-37-1}{1}{y_\varkappa = \sum\limits_{1,\,n}^{i} a_i^{(\varkappa)} x_i \qquad \varkappa = 1, 2, \dots n}
dargestellt ist. Oft kommt es auf die Variablen selbst nicht an, so dass eine solche Substitution durch ihre Coëfficienten $a_i^{(\varkappa)}$ hinlänglich gekennzeichnet ist. Man benutzt zuweilen auch zur Bezeichnung
\NFolio{2}{152}einer Substitution einen einfachen Buchstaben, etwa $A$, und setzt dann
\Weq{e-2-37-2}{2}{A = \begin{pmatrix} a_1^{(1)}, & a_2^{(1)}, & \dots & a_n^{(1)} \\ a_1^{(2)}, & a_2^{(2)}, & \dots & a_n^{(2)} \\ \multicolumn{4}{c}{\cdots\cdots\cdots\cdots} \\ a_1^{(n)}, & a_2^{(n)}, & \dots & a_n^{(n)} \end{pmatrix}.}

Wir werden auch abkürzend $A = (a_i^{(\varkappa)})$ setzen und die Determinante der Substitutionscoëfficienten mit $|A|$ bezeichnen. Diese Determinante wird immer von Null verschieden vorausgesetzt. Das Gleichungssystem \Go{\Here-e-2-37-1}{(1)} stellen wir auch symbolisch so dar:
\Weq{}{3}{(y_1, y_2, \dots y_n) = A (x_1, x_2, \dots x_n),}
oder noch kürzer:
\Weq{e-2-37-4}{4}{(y) = A (x).}

Die Substitution:
\Weq{}{5}{y_1 = x_1, \quad y_2 = x_2, \quad \dots \quad y_n = x_n}
oder
\Weq{}{6}{J = \begin{pmatrix} 1, & 0, & \dots & 0 \\ 0, & 1, & \dots & 0 \\ \multicolumn{3}{c}{\cdots\cdots\cdots} \\ 0, & 0, & \dots & 1 \end{pmatrix}}
heisst die \emph{identische Substitution}. Eine Substitution der Form
\Weq{e-2-37-7}{7}{y_1 = \mu_1 x_1, \quad y_2 = \mu_2 x_2, \quad \dots, \quad y_n = \mu_n x_n}
oder
\Weq{}{8}{M = \begin{pmatrix} \mu_1, & 0, & \dots & 0 \\ 0, & \mu_2, & \dots & 0 \\ \multicolumn{3}{c}{\cdots\cdots\cdots} \\ 0, & 0, & \dots & \mu_n \end{pmatrix}}
soll eine \emph{multiplicative Substitution} oder kurz eine \emph{Multiplication} und die Elemente $\mu_1, \mu_2, \dots, \mu_n$ die \emph{Multiplicatoren} genannt werden, ein Ausdruck, der sich durch die Gleichungen \Go{\Here-e-2-37-7}{(7)} rechtfertigt.

Nehmen wir eine zweite lineare Substitution der Dimension $n$ an, durch die ein neues System von Variablen $z$ eingeführt wird:
\Weq{e-2-37-9}{9}{z_i = \sum\limits_{1,\,n}^{h} b_h^{(i)} y_h, \quad (z) = B (y),}
und führen für $y$ die Werthe aus \Go{\Here-e-2-37-1}{(1)} ein, so erhalten wir die $z$
\NFolio{2}{153}durch die $x$ ausgedrückt mittelst einer neuen linearen Substitution $E$, die wir so bezeichnen können:
\Weq{e-2-37-10}{10}{z = E (x) = B A (x),}
und die Substitution $E = BA$ heisst aus $B$ und $A$ \emph{zusammengesetzt} oder \emph{componirt}. Es ist dabei aber zwischen $AB$ und $BA$ zu unterscheiden. Zwei Substitutionen $A, B$ von der besonderen Eigenschaft, dass $AB = BA$ ist, heissen mit einander \emph{vertauschbar} oder \emph{commutativ}. Die Substitutionscoëfficienten von $E$ ergeben sich durch Einsetzen der Ausdrücke \Go{\Here-e-2-37-1}{(1)} in \Go{\Here-e-2-37-9}{(9)}:
\Weq{e-2-37-11}{11}{\begin{gathered} z_k = \sum\limits^{h} e_h^{(k)} x_h, \\ e_h^{(k)} = \sum\limits_{1,\,n}^{i} b_i^{(k)} a_h^{(i)}. \end{gathered}}

Diese Formeln sind ganz dieselben, die wir im \Go{\Here-s-1-27}{\S.\,27} des ersten Bandes benutzt haben\footnote{Nur war dort aus einem leicht ersichtlichen Grunde die Bezeichnung etwas anders.}, und wir können demnach das in \Go{\Here-e-2-37-11}{(11)} ausgedrückte Gesetz der Composition der Substitutionen so ausdrücken:

1. \emph{Um die aus zwei Substitutionen $B, A$ zusammengesetzte Substitution $BA$ zu bilden, verfährt man ganz so, als ob die beiden Determinanten $|B|, |A|$ nach der Multiplicationsregel mit einander multiplicirt werden sollten. Es sind dabei, um die Elemente einer Zeile zu bilden, die Elemente einer Zeile der ersten Componente mit den entsprechenden Elementen der Colonnen der zweiten Componente zu multipliciren und dann zu addiren. Man drückt dies auch kurz so aus, dass in der ersten Componente nach Zeilen, in der zweiten nach Colonnen summirt wird.}

Aus dieser Regel ergiebt sich die Folgerung:

2. \emph{Die Determinante einer zusammengesetzten Substitution ist gleich dem Producte aus den Determinanten der Componenten.}

\NFolio{2}{154}Um drei Substitutionen derselben Dimension, $C$, $B$, $A$, zusammenzusetzen, muss man die Ausdrücke \Go{\Here-e-2-37-10}{(10)} für $z$ in eine neue lineare Substitution
\Weq{e-2-37-12}{12}{(u) = C(z)}
einführen und die Variablen $u$ durch die $x$ ausdrücken:
\Weq{}{13}{(u) = CBA(x).}

Da es offenbar gleichgültig ist, ob man die Ausdrücke \Go{\Here-e-2-37-10}{(10)} in \Go{\Here-e-2-37-12}{(12)} einführt, oder ob man zuerst $z$ nach \Go{\Here-e-2-37-9}{(9)} durch $y$ und dann $y$ nach \Go{\Here-e-2-37-4}{(4)} durch $x$ ausdrückt, so gilt für diese Composition das \emph{associative Gesetz}:
\Weq{}{14}{C(BA) = (CB)A = CBA,}
was sich auch leicht durch Rechnung bestätigen lässt, wenn man nach \Go{\Here-e-2-37-11}{(11)} die Elemente von $C(BA)$ und $(CB)A$ bildet. Man findet für beide den Ausdruck:
\[\sum\limits^{i} \sum\limits^{h} c_i^{(k)}\, b_h^{(i)}\, a_l^{(h)}.\]

Wir sprechen also den Satz aus:

3. \emph{Bei der Zusammensetzung der linearen Substitutionen gilt das associative, aber nicht immer das commutative Gesetz.}

Eine Multiplication, bei der alle Multiplicatoren einander gleich sind, also
\[N = \begin{pmatrix} \nu, & 0, & \ldots & 0 \\ 0, & \nu, & \ldots & 0 \\ \cdot & \cdot & \cdot & \cdot \\ 0, & 0, & \ldots & \nu \end{pmatrix}\]
soll eine \emph{Aehnlichkeitssubstitution} genannt werden, und zwei Substitutionen, die, wie $A$ und $AN$ oder $A$ und $NA$, durch Zusammensetzung mit einer Aehnlichkeitssubstitution aus einander abgeleitet werden können, heissen \emph{ähnliche Substitutionen}. Aus dem Gesetze der Composition ergeben sich sofort die Sätze:

4. \emph{Eine Aehnlichkeitssubstitution ist mit jeder Substitution $A$ derselben Dimension vertauschbar; zwei Aehnlichkeitssubstitutionen, mit einander componirt, geben wieder eine Aehnlichkeitssubstitution, und zwei mit einer dritten ähnlichen Substitutionen sind auch unter einander ähnlich.}

\NFolio{2}{155}Ebenso leicht erhalten wir:

5. \emph{Durch Zusammensetzung mit der identischen Substitution $J$ wird keine Substitution geändert.}

Die Substitution $J$ wird also bei der Composition als \emph{Einheit} betrachtet, und kann, wo sie mit anderen Substitutionen componirt auftritt, weggelassen werden.

Nun gilt weiter der Satz:

6. \emph{Zu jeder Substitution $A$ giebt es eine und nur eine inverse Substitution $A^{-1}$, die der Bedingung}
\Weq{}{15}{AA^{-1} = A^{-1}A = J}
\emph{genügt.}

Dieser letzte Satz ergiebt sich aus den Grundformeln der Determinantentheorie, wenn man die Elemente $\alpha_h^{(k)}$ von $A^{-1}$ aus den linearen Gleichungen
\Weq{}{16}{\begin{aligned} \sum\limits^{i} a_i^{(h)}\alpha_k^{(i)} &{}= 0, & h \gtrless k\\ &{}= 1, & h = k \end{aligned}}
bestimmt, aus denen sich, wenn wir mit $A_h^{(k)}$ die Unterdeterminanten von $|A|$ bezeichnen,
\Weq{}{17}{|A|\,\alpha_h^{(k)} = A_k^{(h)}}
ergiebt, und die das andere System
\Weq{}{18}{\begin{aligned} \sum\limits^{i} \alpha_i^{(h)} a_k^{(i)} &{}= 0, & h \gtrless k\\ &{}= 1, & h = k \end{aligned}}
zur Folge haben. Die inverse Substitution zu $A$ ist nichts Anderes, als die Auflösung des Gleichungssystems \Go{\Here-e-2-37-1}{(1)} der directen Substitution $A$, so dass aus $(y) = A(x)$ folgt:
\Weq{}{19}{(x) = A^{-1}(y).}

Für die Composition der inversen Substitutionen ergiebt sich aus $ABB^{-1}A^{-1} = J$ der Satz:
\Weq{}{20}{(AB)^{-1} = B^{-1}A^{-1}.}

Sind $A$, $B$, $C$ drei Substitutionen, so ergiebt sich durch Zusammensetzung mit $A^{-1}$ aus jeder der beiden Gleichungen
\[AB = AC, \quad BA = CA,\]
dass $B = C$ sein muss. Demnach sind für die Zusammensetzung der Substitutionen die charakteristischen Merkmale für eine Gruppe erfüllt, und es ist also der Inbegriff aller Substitutionen
\NFolio{2}{156}von bestimmter Dimension eine (unendliche) \emph{Gruppe} (\Go{\Here-s-2-1}{\S.\,1}). Wenn wir aus dieser Gesammtheit irgend eine Menge herausheben, die so in sich abgeschlossen ist, dass irgend zwei ihrer Elemente durch Composition ein Element derselben Menge ergeben, so bildet diese Menge gleichfalls eine \emph{Gruppe}, die endlich oder unendlich sein kann.

Bedeutet $L$ eine feste Substitution, so kann man aus jeder Substitution $A$ von derselben Dimension eine Substitution
\Weq{e-2-37-21}{21}{A' = L^{-1}AL}
ableiten, die die \emph{Transformirte von $A$ durch $L$} heisst.

Setzen wir
\Weq{}{22}{(x) = L(x'), \quad (y) = L(y'),}
so folgt aus \Go{\Here-e-2-37-4}{(4)}:
\Weq{}{23}{(y') = A'(x'),}
so dass der Uebergang zu der transformirten Substitution gleichbedeutend ist mit der gleichzeitigen Transformation beider Reihen von Veränderlichen durch $L^{-1}$.

Ist
\[A' = L^{-1}AL, \quad B' = L^{-1}BL,\]
so folgt aus den Gesetzen der Composition:
\[A'B' = L^{-1}ABL,\]
und daraus also der Satz:

7. \emph{Durchläuft $A$ die Substitutionen einer Gruppe, so durchläuft bei feststehendem $L$ die Transformirte $L^{-1}AL$ die Substitutionen einer isomorphen Gruppe.}

Von den inversen Substitutionen sind wohl zu unterscheiden die \emph{transponirten Substitutionen}.

Man erhält nämlich aus jeder Substitution $A$ eine bestimmte andere, die die transponirte Substitution zu $A$ heisst, und die wir für den Augenblick mit $A_1$ bezeichnen wollen, wenn man in $A$ die Zeilen zu Colonnen macht, und umgekehrt, wenn man also in \Go{\Here-e-2-37-2}{(2)} die oberen mit den unteren Indices der $a$ vertauscht.

Wenn man in der Summe \Go{\Here-e-2-37-11}{(11)}, $\sum\limits^{i} b_i^{(k)} a_h^{(i)}$, die unteren mit den oberen Indices und gleichzeitig $a$ mit $b$ vertauscht, so erhält man einen Ausdruck, der nach \Go{\Here-e-2-37-11}{(11)} gleich $e_k^{(h)}$ ist.

\NFolio{2}{157}Diese Bemerkung giebt die Vorschrift, nach der die transponirten Substitutionen zusammengesetzt werden, die sich in dem Satze ausspricht:

8. \emph{Sind $A_1$, $B_1$ die Transponirten zu $A$, $B$, so ist $A_1 B_1$ die Transponirte zu $BA$. In Zeichen:}
\Weq{}{24}{(BA)_1 = A_1 B_1.}

Wenn wir die Substitutionsformeln \Go{\Here-e-2-37-1}{(1)} mit einem unbestimmten Factor $\eta_k$ multipliciren und dann die Summe in Bezug auf $k$ nehmen, so folgt:
\Weq{}{25}{\sum y_k \eta_k = \sum\limits^{i} \sum\limits^{k} x_i\, a_i^{(k)}\, \eta_k,}
oder wenn wir
\Weq{e-2-37-26}{26}{\sum\limits^{k} a_i^{(k)} \eta_k = \xi_i}
setzen,
\Weq{}{27}{\sum y_k \eta_k = \sum x_i \xi_i.}

Wenn wir also die Substitutionen \Go{\Here-e-2-37-1}{(1)} durch \Go{\Here-e-2-37-4}{(4)} darstellen, so sind die Formeln \Go{\Here-e-2-37-26}{(26)} der Ausdruck für die Substitution
\[(\xi) = A_1(\eta),\]
und wir können also noch den Satz aussprechen:

9. \emph{Sind $A$, $A_1$ transponirte Substitutionen von einander von der Dimension $n$, und sind $x$, $y$, $\xi$, $\eta$ vier Systeme von Variablen, die mit einander durch die Substitutionen}
\Weq{e-2-37-28}{28}{(y) = A(x), \quad (\xi) = A_1(\eta)}
\emph{zusammenhängen, so besteht die Identität}
\Weq{}{29}{y_1\eta_1 + y_2\eta_2 + \cdots y_n\eta_n = x_1\xi_1 + x_2\xi_2 + \cdots x_n\xi_n.}

Wenn zwei Reihen von Variablen mit
\[\begin{gathered} x_1, x_2, \ldots x_n \\ \xi_1, \xi_2, \ldots \xi_n \end{gathered}\]
gleichzeitig durch die Substitutionen \Go{\Here-e-2-37-28}{(28)} in zwei neue Reihen
\[\begin{gathered} y_1, y_2, \ldots y_n \\ \eta_1, \eta_2, \ldots \eta_n \end{gathered}\]
transformirt werden, so heissen die beiden Variablenreihen mit einander \emph{contragradient}, und die Formeln \Go{\Here-e-2-37-28}{(28)} stellen zwei mit einander \emph{contragradiente Transformationen} dar.

\NextFolio{2}{158}\WSec{2}{38}{Substitution der Verhältnisse.}{Substitution der Verhältnisse.}
Wir haben schon oben gesehen, dass zwei mit einer dritten ähnliche Substitutionen gleicher Dimension unter einander ähnlich sind. Demnach können wir alle mit einander ähnlichen Substitutionen $n^{\text{ter}}$ Dimension in eine Classe vereinigen, und jede Substitution kann in einer und nur in einer solchen Classe untergebracht werden. Die einzelnen Substitutionen einer Classe heissen die \emph{Repräsentanten} der Classe, und jede Classe ist durch irgend einen ihrer Repräsentanten völlig bestimmt.

Ist $A$ ähnlich mit $A'$, $B$ ähnlich mit $B'$, so ist auch $AB$ ähnlich mit $A'B'$.

Bezeichnen wir also mit $\mathfrak{A}, \mathfrak{B}$ die Classen, in die $A, A'$ und $B, B'$ gehören, so gelangt man immer in dieselbe Classe, welchen Repräsentanten aus $\mathfrak{A}$ und aus $\mathfrak{B}$ man auch zusammensetzen mag. Diese Classe, die durch $AB$ oder $A'B'$ repräsentirt wird, nennen wir daher aus $\mathfrak{A}$ und $\mathfrak{B}$ zusammengesetzt und bezeichnen sie mit $\mathfrak{A}\mathfrak{B}$. Bei dieser Zusammensetzung gelten dieselben Regeln, wie bei der Zusammensetzung der Substitutionen selbst, und die Gesammtheit der Classen bildet also auch eine Gruppe.

Diese Auffassung der Substitutionen und ihrer Zusammensetzung ist immer dann zweckmässig, wenn es, wie z.\,B. in der projectiven Geometrie, nur auf die Verhältnisse der Variablen ankommt, und wir bezeichnen daher die Substitutionsclassen als \emph{Substitutionen der Verhältnisse.}

Wir werden aber diese Substitutionen der Verhältnisse ebenso bezeichnen, wie die anderen Substitutionen, nämlich jede Classe durch einen Repräsentanten, wodurch nicht leicht ein Missverständniss entstehen wird. Den Repräsentanten kann man nach sehr verschiedenen Gesichtspunkten auswählen.

Oft empfiehlt es sich, ihn so anzunehmen, dass die Determinante $= 1$ ist. Dadurch ist aber bei einer Substitution $n^{\text{ter}}$ Dimension die multiplicative Substitution $(\mu)$ nur bis auf eine $n^{\text{te}}$ Einheitswurzel bestimmt. Sind die Repräsentanten so gewählt, so bleibt die Eigenschaft bei der Composition erhalten, und diese Repräsentanten der Classen bilden also auch unter sich eine Substitutionsgruppe.

\NFolio{2}{159}Im Gebiete der binären Substitutionen ist die Substitution $A$:
\[(y_1, y_2) = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} (x_1, x_2)\]
als Substitution der Verhältnisse aufgefasst, gleichbedeutend mit der \emph{linearen gebrochenen Substitution}:
\[\eta = \frac{a\,\xi + b}{c\,\xi + d},\]
wenn $\xi = x_1 : x_2$ und $\eta = y_1 : y_2$ gesetzt wird; kommt eine zweite Substitution $A'$:
\[(z_1, z_2) = \begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix} (y_1, y_2),\]
oder
\[\zeta = \frac{a'\eta + b'}{c'\eta + d'}\]
hinzu, so erhält man die zusammengesetzte Substitution
\[A'' = A'A,\]
durch welche $\zeta$ durch $\xi$ ausgedrückt wird:
\[\zeta = \frac{a''\xi + b''}{c''\xi + d''},\]
nach den Regeln der Composition in der Form
\[\begin{pmatrix} a'', & b'' \\ c'', & d'' \end{pmatrix} = \begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix} \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} = \begin{pmatrix} a'a + b'c, & a'b + b'd \\ c'a + d'c, & c'b + d'd \end{pmatrix}.\]

Ist eine solche Substitution multiplicativ, hat sie also die Form
\[\begin{pmatrix} a, & 0 \\ 0, & d \end{pmatrix},\]
so werden wir auch das Verhältniss $a : d$ den \emph{Multiplicator} nennen.

\WSec{2}{39}{Permutationen als lineare Substitutionen.}{Permutationen als lineare Substitutionen.}
Die Wichtigkeit der linearen Substitutionen und besonders der daraus gebildeten \emph{endlichen} Gruppen für die Algebra ergiebt sich daraus, dass die Permutationsgruppen von $n$ Elementen als specielle Fälle solcher Substitutionsgruppen aufgefasst werden können.

\NFolio{2}{160}Bezeichnen wir nämlich mit $x_1, x_2, \dots, x_n$ ein System von $n$ Veränderlichen, und mit $\alpha_1, \alpha_2, \dots \alpha_n$ irgend eine Anordnung der $n$ Ziffern $1, 2, \dots n$, so bestimmen die Gleichungen:
\Weq{}{1}{x_1 = x'_{\alpha_1}, \quad x_2 = x'_{\alpha_2}, \quad \dots \quad x_n = x'_{\alpha_n}}
eine lineare Substitution $n^{\text{ter}}$ Dimension:
\Weq{}{2}{A = \begin{pmatrix} a_1^{(1)}, & \dots & a_n^{(1)} \\ \cdot & \cdot & \cdot \\ a_1^{(n)}, & \dots & a_n^{(n)} \end{pmatrix}, \quad (x) = A(x'),}
bei der in jeder Zeile und in jeder Colonne nur ein Coëfficient von Null verschieden ist, und dieser eine den Werth 1 hat.

Die Determinante $|A|$ der Substitution ist also $= \pm 1$. Setzt man aber nach Ausführung der Substitution für $x'_i$ wieder $x_i$, so ist das Ergebniss nichts Anderes, als die Permutation
\[\begin{pmatrix} 1, & 2, & \dots & n \\ \alpha_1, & \alpha_2, & \dots & \alpha_n \end{pmatrix}\]
der Indices von $x$.

Ist $B$ eine zweite ebenso gebildete Substitution
\Weq{}{3}{(x') = B(x''),}
oder ausführlicher:
\Weq{}{4}{x'_1 = x''_{\beta_1}, \quad x'_2 = x''_{\beta_2}, \quad \dots, \quad x'_n = x''_{\beta_n},}
so ergiebt die Zusammensetzung nach den Regeln des \Go{\Here-s-2-37}{\S.\,37}:
\Weq{}{5}{x_1 = x''_{\beta_{\alpha_1}}, \quad x_2 = x''_{\beta_{\alpha_2}}, \quad \dots \quad x_n = x''_{\beta_{\alpha_n}},}
was abgekürzt durch
\Weq{}{6}{(x) = AB(x'')}
zu bezeichnen ist.

Nach Bd.~I, \Go{\Here-s-1-148}{\S.\,148} ist aber (nach der Zusammensetzung der Permutationen):
\Weq{}{7}{\begin{pmatrix} 1, & 2, & \dots & n \\ \alpha_1, & \alpha_2 & \dots & \alpha_n \end{pmatrix} \begin{pmatrix} 1, & 2, & \dots & n \\ \beta_1, & \beta_2 & \dots & \beta_n \end{pmatrix} = \begin{pmatrix} 1, & 2, & \dots & n \\ \beta_{\alpha_1}, & \beta_{\alpha_2} & \dots & \beta_{\alpha_n} \end{pmatrix}.}

Fassen wir also die Substitutionen $A, B$ als Permutationen der Indices auf, so ist die Substitution $AB$ gleichbedeutend mit der zusammengesetzten Permutation $AB$.

Die Permutationsgruppen von $n$ Ziffern sind hiernach nichts Anderes, als ein specieller Fall \emph{endlicher Gruppen} linearer Substitutionen $n^{\text{ter}}$ Dimension.

Die Permutationen der ersten Art entsprechen Substitutionen mit der Determinante $+1$, und die Permutationen der zweiten Art Substitutionen mit der Determinante $-1$.

\NFolio{2}{161}Dies ergiebt sich einfach daraus, dass eine Transposition, z.\,B. $(1, 2)$, der Substitution
\[\begin{pmatrix} 0, & 1, & 0, & \dots & 0 \\ 1, & 0, & 0, & \dots & 0 \\ 0, & 0, & 1, & \dots & 0 \\ \cdot & \cdot & \cdot & \cdot & \cdot \\ 0, & 0, & 0, & \dots & 1 \end{pmatrix},\]
deren Determinante $-1$ ist, entspricht, und dass man alle Permutationen der ersten Art aus einer geraden, und alle Permutationen der zweiten Art aus einer ungeraden Anzahl von Transpositionen zusammensetzen kann.

\WSec{2}{40}{Die Invarianten von endlichen Gruppen linearer Substitutionen.}{Die Invarianten von endlichen Gruppen linearer Substitutionen.}
Wir beschränken jetzt unsere Betrachtungen auf \emph{endliche Gruppen} linearer homogener Substitutionen. Das Beispiel der Permutationsgruppen zeigt, dass es solche Gruppen giebt. Andere werden wir später noch kennen lernen.

Wir bezeichnen eine solche Gruppe mit $S$, und ihre Substitutionen mit $A, B, C, \dots$ Werden in irgend einer Function der Variablen $x_1, x_2, \dots, x_n$ die Variablen $(x)$ durch $A(x)$ ersetzt, so sagen wir, die \emph{Substitution $A$ werde auf die Variablen $(x)$ angewandt}. Wir definiren nun zunächst folgenden Begriff:

1. \emph{Eine Form $\Phi(x_1, x_2, \dots, x_n)$ von $n$ Variablen heisst eine Invariante oder invariante Form der Gruppe $S$, wenn sie ungeändert bleibt, wenn auf die Variablen $(x)$ die sämmtlichen Substitutionen $A, B, C, \dots$ der Gruppe $S$ angewandt werden.}

Wie früher (Bd.~I, \Go{\Here-s-1-15}{\S.\,15}) ist hier unter einer Form eine ganze homogene Function der Variablen $x$ zu verstehen.

Wir können diese Definition auch durch die Formeln:
\Weq{}{1}{\Phi[A(x)] = \Phi[B(x)] = \Phi[C(x)] \dots}
ausdrücken.

Dass es für jede endliche Gruppe $S$ invariante Formen in beliebiger Menge giebt, ist leicht einzusehen. Man braucht nur
\NFolio{2}{162}eine beliebige Form $\varphi(x)$ der $n$ Veränderlichen $x$ zu nehmen,
die Functionen:
\Weq{e-2-40-2}{2}{\varphi[A(x)],\ \varphi[B(x)],\ \varphi[C(x)],\ \ldots}
für alle Substitutionen der Gruppe zu bilden, und irgend eine
symmetrische Function der Formen \Go{\Here-e-2-40-2}{(2)} für $\Phi$ zu nehmen.

Denn wendet man auf $(x)$ eine Substitution der Gruppe $S$
an, so ändert sich die Gesammtheit der Functionen \Go{\Here-e-2-40-2}{(2)} nicht; es
wird nur ihre Reihenfolge eine andere.

Man kann den Begriff der Invarianten noch allgemeiner
fassen, wie folgt:

2. \emph{Eine Form $\mathit\Psi(x_1,x_2,\ldots,x_n)$ heisst auch dann eine
Invariante der Gruppe $S$, wenn sie constante
Factoren annimmt, wenn auf die Variablen $(x)$
die Substitutionen $A,B,C \ldots$ der Gruppe $S$
angewandt werden.}

Durch Formeln wird diese Eigenschaft so ausgedrückt:
\Weq{e-2-40-3}{3}{\mathit\Psi[A(x)]=\alpha\,\mathit\Psi(x),\ \mathit\Psi[B(x)]=\beta\,\mathit\Psi(x),\ \mathit\Psi[C(x)]=\gamma\,\mathit\Psi(x)\ldots}
worin die Coëfficienten $\alpha,\beta,\gamma\ldots$ von den $x$ unabhängig sind.

Wenn eine Unterscheidung nöthig ist, wollen wir die in 1.
definirten Formen \emph{absolute Invarianten}, und die in 2. \emph{relative
Invarianten} der Gruppe $S$ nennen.

Aus den Formeln \Go{\Here-e-2-40-3}{(3)} ergiebt sich:
\Weq{}{4}{\mathit\Psi[AB(x)] = \alpha\beta\,\mathit\Psi(x),}
und daraus folgt, dass die Factoren $\alpha,\beta,\gamma,\ldots$ in ihrer Gesammtheit,
bei der Zusammensetzung durch Multiplication, eine Gruppe
bilden müssen.

Zwischen dieser (commutativen) Gruppe und der Gruppe $S$
besteht ein im Allgemeinen mehrstufiger Isomorphismus, da
verschiedene Substitutionen aus $S$ zu demselben Factor $\alpha$ führen
können.

Ist $\mu$ der Grad der Gruppe $S$, so ist der Grad eines jeden
Elementes $A, B \ldots$ von $S$ ein Theiler von $\mu$, und folglich ist
$A^\mu = B^\mu \cdots$ gleich der identischen Substitution.

Hieraus folgt, dass die Factoren $\alpha,\beta,\gamma\ldots$ \emph{$\mu^{\text{te}}$ Einheitswurzeln} sind.

Ist $e$ die kleinste positive, der Bedingung
\Weq{}{5}{\alpha^e = \beta^e = \gamma^e = \cdots = 1}
genügende Zahl, so sind die $\alpha, \beta, \gamma, \ldots$ zugleich $e^{\text{te}}$ Einheits
\NFolio{2}{163}wurzeln, und $e$ soll der \emph{Index der Invariante} $\mathit\Psi(x)$ heissen.
Ist $\varepsilon$ eine primitive $e^{\text{te}}$ Einheitswurzel, so können wir
\[\alpha=\varepsilon^a,\quad \beta=\varepsilon^b,\quad \gamma=\varepsilon^c \ldots\]
setzen, und die Exponenten $a,b,c\ldots$ können keinen gemeinschaftlichen
Theiler mit $e$ haben. Daraus folgt, dass man die
ganzen Zahlen $x,y,z,\ldots$ so bestimmen kann, dass
\[ax+by+cz+\cdots \equiv 1 \pmod{e}\]
wird (Bd.~I, \Go{\Here-s-1-118}{\S.\,118}). Da nun wegen der Gruppennatur unter
den Factoren $\alpha,\beta,\gamma,\ldots$ auch die Zahl
\[\alpha^x\,\beta^y\,\gamma^z \cdots = \varepsilon\]
vorkommt, so folgt, dass die Gesammtheit der Factoren $\alpha,\beta,\gamma\ldots$
mit den Potenzen von $\varepsilon$:
\[1,\ \varepsilon,\ \varepsilon^2,\ \ldots\ \varepsilon^{e-1}\]
zusammenfallen muss.

Suchen wir in $S$ alle Substitutionen $A$, die der Bedingung
\Weq{e-2-40-4-2}{4}{\mathit\Psi[A(x)] = \mathit\Psi(x)}
genügen, zu denen gewiss die identische Substitution gehört, so
erhalten wir eine neue Gruppe $T$, die ein Theiler von $S$ ist.
Bedeutet dann $E$ eine der Bedingung
\Weq{}{5}{\mathit\Psi[E(x)] = \varepsilon\,\mathit\Psi(x)}
genügende Substitution aus $S$, so haben alle Substitutionen $AE$
und $EA$ die gleiche Eigenschaft, und wir erhalten die Zerlegung
von $S$ in die Nebengruppen:
\Weq{}{6}{S = T + TE + TE^2 + \cdots + TE^{e-1};}
der Index des Theilers $T$ ist also $=\varepsilon$.\Sic{2x225}
Zugleich ergiebt sich
noch, da jede Substitution $E^{-1}AE$ der Bedingung \Go{\Here-e-2-40-4-2}{(4)} genügt,
\Weq{}{7}{E^{-1}TE = T,}
woraus hervorgeht, dass $T$ ein \emph{Normaltheiler} von $S$ ist. Wir
haben damit den Satz bewiesen:

3. \emph{Ist $\mathit\Psi(x)$ eine Invariante der Gruppe $S$ vom
Index $e$, so bilden alle Substitutionen von $S$,
durch die $\mathit\Psi(x)$ ungeändert bleibt, einen Normaltheiler
$T$ von $S$ vom Index $e$.}

Für die Gruppe $T$ ist $\mathit\Psi(x)$ absolute Invariante. Die Invarianten
vom Index 1 sind die absoluten Invarianten von $S$.
Die Gruppe $T$ heisst die zur \emph{Invariante $\mathit\Psi(x)$ gehörige
Gruppe}.

\NFolio{2}{164}Hat die Gruppe $S$ vom Grade $\mu$ eine Invariante vom Index
$\mu$, so wird $T$ die Einheitsgruppe und $S$ ist eine cyklische
Gruppe, die aus den Elementen $1, E, E^2 \ldots E^{\mu-1}$ besteht.

Betrachten wir als Beispiel die symmetrische Permutationsgruppe
$P$ von $n$ Elementen $x_1,x_2,\ldots,x_n$, die ja nach \Go{\Here-s-2-39}{\S.\,39} unter
den Gruppen linearer Substitutionen enthalten ist, so haben wir
als absolute Invarianten die \emph{symmetrischen Functionen} der
$n$ Variablen $x$. Das Differenzenproduct
\[\sqrt{\Delta} = (x_1-x_2)(x_1-x_3)\ldots(x_{n-1}-x_n)\]
ist eine relative Invariante vom Index 2, zu der die alternirende
Gruppe gehört. Da die Gruppe $P$ ausser der alternirenden
Gruppe keinen Normaltheiler hat\Sic{2x226} und auch nicht cyklisch ist, so
giebt es keine relativen Invarianten von höherem Index als 2.

Die absoluten Invarianten, d.\,h. die symmetrischen Functionen, sind hier durch eine endliche Anzahl solcher Formen
rational darstellbar, nämlich durch die symmetrischen Grundfunctionen, und die Invarianten vom Index 2 sind das Product
von $\sqrt{\Delta}$ mit absoluten Invarianten. Dass analoge Sätze auch
im allgemeinen Falle gelten, werden wir in der Folge beweisen.

Wir schliessen hier mit dem Beweise eines allgemeinen
Satzes, der bei allen Anwendungen für die Bildung der Invarianten
einer Gruppe $S$ von grossem Nutzen ist.

Im \Go{\Here-s-1-60}{\S.\,60} des ersten Bandes haben wir für irgend eine Form
der $n$ Variablen $F(x_1,x_2,\ldots x_n) = F(x)$ gewisse Formen derselben
Variablen $C(x_1,x_2,\ldots x_n) = C(x)$ als Covarianten
definirt, die dadurch charakterisirt waren, dass, wenn $F(x)$ durch
irgend eine lineare Substitution in eine neue Form $F'(y)$ transformirt
wird, die Form $C$ der Bedingung genügt
\[C'(y) = r^\lambda\,C(x),\]
wo $C'$ ebenso von den Coëfficienten von $F'$, wie $C$ von den
Coëfficienten von $F$ abhängt. Darin bedeutet $r$ die Substitutionsdeterminante, ist also eine Constante. Die Coëfficienten der
Form $F$ kommen in $C$ nur homogen vor. Als Beispiel einer Covariante
führen wir die Hesse'sche Determinante an.

Wenn nun $F(x)$ eine Invariante der Gruppe $S$ ist, und die
$y$ mit den $x$ gleichfalls durch eine Substitution aus $S$ zusammenhängen, so unterscheiden sich die Coëfficienten von $F$ nur durch
einen gemeinschaftlichen constanten Factor von den Coëfficienten
von $F'$, und Gleiches gilt also auch von den beiden Formen $C$
\NFolio{2}{165}und $C'$. Daraus schliessen wir, dass auch $C$ zu den Invarianten
der Gruppe $S$ gehört, und sprechen dies als Satz aus:

4. \emph{Bildet man aus einer invarianten Form der
Gruppe $S$ beliebige Covarianten, so erhält man
neue invariante Formen der Gruppe.}

\WSec{2}{41}{Der Satz von Hilbert.}{Der Satz von Hilbert.}
Der Beweis des Satzes von der Endlichkeit des Invariantensystems
einer linearen Substitutionsgruppe beruht auf einem sehr
allgemeinen Satze über Formensysteme irgend welcher Art, den
Hilbert entdeckt und in mannigfachen Untersuchungen über
die Endlichkeit von Invariantensystemen mit ausgezeichnetem
Erfolge angewandt hat, zu dessen Ableitung wir jetzt übergehen
wollen\footnote{Hilbert, „Ueber die Theorie der algebraischen Formen“. Mathematische
Annalen, Bd.~36 (1890).}.

I. \emph{Bedeutet $\mathfrak{S}$ irgend ein System von Formen der
$n$ Veränderlichen $x_1,x_2,\ldots x_n$ in endlicher oder
unendlicher Anzahl, so lässt sich aus $\mathfrak{S}$ eine
endliche Anzahl von Formen $F_1,F_2,\ldots,F_\mu$ so
auswählen, dass jede Form $F$ von $\mathfrak{S}$ durch einen
Ausdruck}
\Weq{}{1}{F = A_1F_1 + A_2F_2 + \cdots + A_\mu F_\mu}
\emph{dargestellt werden kann, worin $A_1,A_2,\ldots A_\mu$
Formen der Variablen $x_1,x_2,\ldots x_n$ sind.}

Die Definition des Formensystemes $\mathfrak{S}$ muss so vollständig
sein, dass von jeder einzelnen Form der Variablen $x$ entschieden
ist, ob sie zu $\mathfrak{S}$ gehört oder nicht, ist aber übrigens an keine
Voraussetzung gebunden.

Besteht $\mathfrak{S}$ nur aus einer endlichen Zahl von Formen, so ist
unser Satz selbstverständlich, denn man kann ja in diesem Falle
die sämmtlichen Formen von $\mathfrak{S}$ für $F_1,F_2,\ldots F_\mu$ nehmen. Der
Beweis wird sich also nur noch mit dem Falle eines unendlichen
Systemes $\mathfrak{S}$ zu befassen haben.

Zur Vereinfachung des Ausdruckes wollen wir das Formensystem
$F_1,F_2,\ldots F_\mu$ eine \emph{Basis des Systemes} $\mathfrak{S}$ nennen.
Die Functionen $A_1,A_2,\ldots A_\mu$ müssen so beschaffen sein, dass
\NFolio{2}{166}die $\mu$ Producte $A_1F_1, A_2F_2, \ldots, A_\mu F_\mu$ alle von gleichem Grade, dem Grade von $F$ sind. Natürlich aber wird im Allgemeinen nicht gefordert, dass umgekehrt alle Functionen von der Form $A_1F_1+A_2F_2+\cdots+A_\mu F_\mu$ bei beliebigen $A_i$ zu dem Systeme $\mathfrak S$ gehören\footnote{Dies findet nur bei besonderen Systemen $\mathfrak S$ statt, die man Moduln nennt.}.

Der Satz, den wir zu beweisen haben, ist evident, wenn es sich um Functionen einer einzigen Veränderlichen $x_1$ handelt. Denn dann sind alle Formen eines Systemes $\mathfrak S$ Potenzen der Variablen $x_1$ mit nicht negativen Exponenten und mit irgend welchen constanten Coëfficienten multiplicirt. Identisch verschwindende Functionen brauchen wir nicht zu berücksichtigen. Nehmen wir dann für $F_1$ eine dieser Functionen von \emph{möglichst niedrigem Grade}, so kann jede andere Function von $\mathfrak S$ in der Form eines Productes $A_1F_1$ dargestellt werden, worin $A_1$ ebenfalls eine Potenz von $x_1$ mit nicht negativem Exponenten und constantem Coëfficienten ist.

Um also durch Anwendung der vollständigen Induction zum allgemeinen Beweise zu gelangen, nehmen wir zunächst an, der Satz I. sei als richtig erwiesen für jedes System $\mathfrak S_0$ von Formen von $n$ Variablen $x$ und betrachten zunächst ein System $\mathfrak S_r$ von Formen $F$, die ausser den $x$ noch eine $(n+1)^{\text{te}}$ Variable $y$, aber nicht in höherer als der $r^{\text{ten}}$ Potenz enthalten, wenn $r$ irgend eine positive ganze Zahl ist. Jede Function $F$ lässt sich dann auf eine einzige Art in die Form setzen:
\Weq{e-2-41-2}{2}{F = y^r\varphi + \psi,}
worin die Variable $y$ in $\varphi$ gar nicht mehr und in $\psi$ höchstens bis zur $(r-1)^{\text{ten}}$ Potenz vorkommt.

Wenn $F$ das System $\mathfrak S_r$ durchläuft, so durchläuft $\varphi$ ein gewisses System $\mathfrak S_0$, das sich nach unserer Voraussetzung durch eine Basis darstellen lässt, nehmen wir an in der Form:
\Weq{e-2-41-3}{3}{\varphi = a_1\varphi_1 + a_2\varphi_2 + \cdots + a_\mu\varphi_\mu.}

Da nun $\varphi_1,\Br \varphi_2,\Br \ldots,\Br \varphi_\mu$ zu dem Systeme $\mathfrak S_0$ gehören, so giebt es Functionen $F_1, F_2,\ldots,F_\mu$ in $\mathfrak S_r$, so dass
\Weq{e-2-41-4}{4}{F_1=y^r\varphi_1+\psi_1,\ F_2=y^r\varphi_2+\psi_2,\ \ldots,\ F_\mu=y^r\varphi_\mu+\psi_\mu,}
und dass $y$ in $\psi_1,\psi_2,\ldots,\psi_\mu$ höchstens bis zur $(r-1)^{\text{ten}}$ Potenz vorkommt.

\NFolio{2}{167}Aus \Go{\Here-e-2-41-2}{(2)}, \Go{\Here-e-2-41-3}{(3)}, \Go{\Here-e-2-41-4}{(4)} ergiebt sich aber, wenn wir noch
\[\Psi = \psi - a_1\psi_1 - a_2\psi_2 \cdots - a_\mu\psi_\mu\]
setzen:
\Weq{e-2-41-5}{5}{F = a_1F_1+a_2F_2+\cdots+a_\mu F_\mu+\Psi,}
worin $\Psi$ die Variable $y$ höchstens bis zum Grade $r-1$ enthält. Alle Functionen $\Psi$, die der Bedingung \Go{\Here-e-2-41-5}{(5)} genügen, bilden ein System $\mathfrak S_{r-1}$.

Wir machen nun weiter die Annahme, das Theorem I. sei bewiesen für Functionen eines jeden Systemes $\mathfrak S_{r-1}$. Dann können wir also $\Psi$ durch eine Basis darstellen in der Form:
\Weq{e-2-41-6}{6}{\Psi = b_1\Psi_1+b_2\Psi_2+\cdots+b_\nu\Psi_\nu,}
worin $\Psi_1,\Psi_2,\ldots,\Psi_\nu$ specielle Functionen unseres Systemes $\mathfrak S_{r-1}$ sind. Man kann also über die Coëfficienten $a_{i,k}$ so verfügen, dass die Functionen
\Weq{}{7}{\begin{aligned}
F_1' &= a_{1,1}F_1+a_{2,1}F_2+\cdots+a_{\mu,1}F_\mu+\Psi_1\\
F_2' &= a_{1,2}F_1+a_{2,2}F_2+\cdots+a_{\mu,2}F_\mu+\Psi_2\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
F_\nu' &= a_{1,\nu}F_1+a_{2,\nu}F_2+\cdots+a_{\mu,\nu}F_\mu+\Psi_\nu
\end{aligned}}
in $\mathfrak S_r$ enthalten sind.

Multiplicirt man mit $b_1,b_2,\ldots b_\nu$ und setzt in der Summe nach \Go{\Here-e-2-41-5}{(5)} und \Go{\Here-e-2-41-6}{(6)}:
\[\begin{aligned}
b_1\Psi_1+b_2\Psi_2+\cdots+b_\nu\Psi_\nu &= \Psi\\
&= F - a_1F_1-a_2F_2-\cdots-a_\mu F_\mu,
\end{aligned}\]
so folgt
\Weq{}{8}{\begin{aligned}
F &= b_1F_1'+b_2F_2'+\cdots+b_\nu F_\nu'\\
&\quad+A_1F_1+A_2F_2+\cdots+A_\mu F_\mu,
\end{aligned}}
worin
\Weq{}{9}{\begin{aligned}
A_1 &= a_1 - a_{1,1}b_1 - \cdots - a_{1,\nu}b_\nu\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_\mu &= a_\mu - a_{\mu,1}b_1 - \cdots - a_{\mu,\nu}b_\nu.
\end{aligned}}

Die Formen $F_1',\Br \ldots\Br  F_\nu',\Br  F_1,\Br \ldots\Br  F_\mu$ gehören dem Systeme $\mathfrak S_r$ an und bilden eine Basis dieses Systemes, und das Theorem I. ist also unter der Voraussetzung, dass es für $\mathfrak S_0$ gilt, für jedes System $\mathfrak S_r$ bewiesen.

Es sei nun $\mathfrak S$ ein beliebiges System von Formen von $n+1$ Variablen. Wir greifen irgend eine Form $F_0$ vom Grade $r$ aus diesem Systeme heraus, und setzen für die Variablen, von denen das System abhängt,
\Weq{e-2-41-10}{10}{y,\ x_1+\lambda_1y,\ \ldots,\ x_n+\lambda_ny,}
\NFolio{2}{168}worin $\lambda_1,\ldots\lambda_n$ Constanten sind, über die wir so verfügen, dass der Coëfficient von $y^r$ in $F_0$ nicht verschwindet, d.\,h. dass $F_0(1,\lambda_1,\ldots\lambda_n)$ von Null verschieden wird. Dann geht das System $\mathfrak S$, wie überhaupt jede Form der Variablen \Go{\Here-e-2-41-10}{(10)}, in ein System von Formen der Variablen $y,x_1,\ldots x_n$ über, und umgekehrt kann jede Form, die von diesen Variablen abhängt, auch als Form von den linearen Verbindungen \Go{\Here-e-2-41-10}{(10)} dargestellt werden.

Irgend eine Form $F$ des Systemes $\mathfrak S$ wird nun nach Potenzen von $y$ geordnet und dann in Bezug auf $y$ die Division mit $F_0$ ausgeführt, wobei sich
\Weq{e-2-41-11}{11}{F = a_0F_0 + \Phi}
ergeben mag, so dass $a_0$ der Quotient und $\Phi$ der Rest der Division ist. $a_0$ und $\Phi$ sind \emph{ganze Functionen} der Variablen $x, y$, weil der Coëfficient der höchsten Potenz von $y$ im Divisor $F_0$ constant ist. $\Phi$ übersteigt in Bezug auf $y$ nicht den Grad $r-1$. Durchläuft nun $F$ das System $\mathfrak S$, so bildet die Gesammtheit der durch \Go{\Here-e-2-41-11}{(11)} definirten Functionen $\Phi$ ein System $\mathfrak S_{r-1}$, von dem wir die Darstellbarkeit durch eine Basis als schon erwiesen annehmen. Wir können also setzen:
\Weq{e-2-41-12}{12}{\Phi = A_1\Phi_1 + \cdots + A_\mu\Phi_\mu,}
so dass $\Phi_1,\ldots\Phi_\mu$ dem Systeme $\mathfrak S_{r-1}$ angehören, d.\,h. so, dass sich in dem Systeme $\mathfrak S$ die Formen
\Weq{e-2-41-13}{13}{F_1 = a_1F_0+\Phi_1,\ \ldots,\ F_\mu = a_\mu F_0+\Phi_\mu}
bestimmen lassen. Setzen wir also
\Weq{}{14}{A_0 = a_0 - a_1A_1 - \cdots - a_\mu A_\mu,}
so folgt aus \Go{\Here-e-2-41-11}{(11)}, \Go{\Here-e-2-41-12}{(12)} und \Go{\Here-e-2-41-13}{(13)}:
\Weq{}{15}{F = A_0F_0+A_1F_1+\cdots+A_\mu F_\mu,}
wodurch das Theorem I. allgemein bewiesen ist.

\WSec{2}{42}{Endlichkeit des Invariantensystemes einer endlichen linearen Substitutionsgruppe.}{Endlichkeit des Invariantensystemes einer endlichen linearen Substitutionsgruppe.}
Der im vorigen Paragraphen gegebene Beweis des Satzes I. ist an sich keinerlei Ausnahmen unterworfen. Wir verlieren aber nichts Wesentliches an seiner Allgemeinheit, wenn wir ein- für allemal identisch verschwindende Formen ausschliessen. Wenn
\NFolio{2}{169}ferner das System $\mathfrak{S}$ Formen $0^{\text{ten}}$ Grades, d.\,h. von Null verschiedene Constanten enthält, so ist, da wir für $F_1$ eine solche Constante nehmen können, unser Satz selbstverständlich, da, wenn $A_1 = F : F_1$ gesetzt wird, $F = A_1F_1$ ist. In dieser Form ist aber der Satz inhaltlos. Wenn wir aber von $\mathfrak{S}$ alle constanten Formen ausschliessen, so bleibt ein System $\mathfrak{S}'$, das keine Formen $0^{\text{ten}}$ Grades mehr enthält, für das unser Satz gleichfalls gilt. Die Basis $F_1, F_2, \ldots F_\mu$ enthält dann gleichfalls keine Formen $0^{\text{ten}}$ Grades, und wir können daher den Satz I. auch so ausdrücken:

II. \emph{Alle Formen des Systemes $\mathfrak{S}$ von positivem Grade lassen sich durch eine Basis $F_1, F_2, \ldots F_\mu$, deren Elemente von positivem Grade sind, in der Form ausdrücken}:
\Weq{e-2-42-1}{1}{F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_\mu F_\mu.}
\emph{Die Grade von $\Phi_1, \Phi_2, \ldots \Phi_\mu$ sind dann niedriger als der Grad von} $F$.

Die wichtigsten Anwendungen findet dieses Theorem bei Untersuchungen über die Möglichkeit, alle Formen eines gewissen Systemes $\mathfrak{S}$ als \emph{ganze rationale Functionen einer endlichen Anzahl} unter ihnen darzustellen. Man nennt ein solches Formensystem ein \emph{endliches} (nicht in dem Sinne, dass es nur aus einer endlichen Zahl von Formen besteht). Es gilt der folgende Satz:

III. \emph{Wenn sich die Coëfficienten $\Phi_1, \Phi_2, \ldots \Phi_\mu$ in der Darstellung \Go{\Here-e-2-42-1}{(1)} des Theorems II. für jede Form $F$ in $\mathfrak{S}$ so wählen lassen, dass sie, wenn sie nicht constant sind, selbst dem Systeme $\mathfrak{S}$ angehören, so ist das System $\mathfrak{S}$ endlich}.

Dies ergiebt sich unmittelbar daraus, dass die Grade der Formen $\Phi_1, \Phi_2, \ldots \Phi_\mu$ niedriger sind, als der Grad von $F$. Wendet man also die Darstellung \Go{\Here-e-2-42-1}{(1)} auf die nicht constanten unter den Functionen $\Phi$ an, so gelangt man zu Coëfficienten von noch niedrigerem Grade und muss also schliesslich bei wiederholter Anwendung dieses Verfahrens auf Constanten kommen.

Daraus folgt nun durch eine sehr einfache Schlussweise, die ich einer mündlichen Mittheilung von Hurwitz verdanke, die Endlichkeit des Invariantensystemes $\mathfrak{J}$ einer endlichen Gruppe linearer Substitutionen $S$.

\NFolio{2}{170}Es sei $F_1, F_2, \ldots, F_\mu$ eine nach II. bestimmte Basis des Systemes $\mathfrak{J}$, und $F$ irgend eine andere nicht constante Invariante von $S$. Dann lassen sich die Formen $A_1, A_2, \ldots, A_\mu$ so bebestimmen\Sic{2x227}, dass
\Weq{e-2-42-2}{2}{F = A_1F_1 + A_2F_2 + \cdots + A_\mu F_\mu}
wird. Wendet man auf diese identische Gleichung sämmtliche Substitutionen der Gruppe $S$ an, so bleiben nach Voraussetzung $F, F_1, F_2, \ldots F_\mu$ ungeändert, während $A_\varkappa$ in $A_\varkappa,\Br  A_\varkappa',\Br  A_\varkappa'' \ldots$ übergehen mag. Bildet man die Summe der so aus \Go{\Here-e-2-42-2}{(2)} abgeleiteten Gleichungen und setzt, wenn $m$ den Grad der Gruppe $S$ bedeutet,
\Weq{}{3}{m\Phi_\varkappa = A_\varkappa + A_\varkappa' + A_\varkappa'' + \cdots,}
so folgt:
\Weq{e-2-42-4}{4}{F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_\mu F_\mu.}

Die Functionen $\Phi_1, \Phi_2, \ldots \Phi_\mu$ sind aber nach \Go{\Here-s-2-40}{\S.\,40} Invarianten von $S$, und damit ist nach III. die Endlichkeit des Systemes $\mathfrak{J}$ bewiesen.

Derselbe Schluss lässt sich auch auf die relativen Invarianten anwenden, wie folgt:

Wir bezeichnen mit $F(x)$ das ganze System der Functionen, die den Bedingungen \Go{\Here-e-2-40-3}{\S.\,40, (3)}:
\[F[A(x)] = \alpha F(x), \quad F[B(x)] = \beta F(x) \ldots\]
bei feststehenden Factoren $\alpha, \beta, \ldots$, die, wie wir gesehen haben, Einheitswurzeln sind, genügen.

Nach dem Hilbert'schen Satze lässt sich ein speciëlles System solcher Functionen $F_1, F_2, \ldots, F_m$ derart auswählen, dass man
\Weq{}{5}{F = A_1F_1 + A_2F_2 + \cdots + A_mF_m}
setzen kann, worin $A_1, A_2, \ldots, A_m$ Formen der Variablen $(x)$ sind. Behandelt man diese Formel so wie die Formel \Go{\Here-e-2-42-2}{(2)}, indem man die Substitutionen der Gruppe $S$ darauf anwendet und dann die Summe bildet, so erhält man, entsprechend der Formel \Go{\Here-e-2-42-4}{(4)}:
\[F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_mF_m,\]
worin die Coëfficienten $\Phi_1, \Phi_2, \ldots, \Phi_m$ \emph{absolute Invarianten} sind.

Zur Vervollständigung ist noch hinzuzufügen, dass inhomogene Functionen der Variablen nur dann Invarianten sein können, wenn ihre einzelnen homogenen Bestandtheile Invarianten sind.

\NFolio{2}{171}Endlich können wir auch noch nach gebrochenen Invarianten fragen. Ist
\[\frac{F(x)}{F_1(x)}\]
eine solche gebrochene Invariante, so nehmen wir zunächst an, die beiden ganzen rationalen Functionen $F(x), F_1(x)$ von den $n$ Variablen $x$ seien von gemeinschaftlichen Theilern befreit (Bd.~I, \Go{\Here-s-1-51}{\S.\,51}).

Beschränken wir uns fürs Erste auf absolute Invarianten, und ist demnach
\[\frac{F(x)}{F_1(x)} = \frac{F[A(x)]}{F_1[A(x)]},\]
so haben, da die $x$ hier als unabhängige Variable angesehen werden, weder rechts noch links Zähler und Nenner einen gemeinschaftlichen Theiler, und es folgt:
\[F[A(x)] = \alpha F(x), \quad F_1[A(x)] = \alpha F_1(x),\]
worin $\alpha$ ein constanter Factor ist, der, wie wir früher gesehen haben, eine Einheitswurzel ist. Zähler und Nenner einer gebrochenen Invariante müssen daher selbst, wenn auch nur relative, Invarianten sein.

Wenn wir aber nicht gerade die einfachste Darstellung suchen, so können wir absolute gebrochene Invarianten auch als Quotienten von absoluten ganzen Invarianten darstellen. Wir brauchen den Bruch nur durch eine geeignete Potenz des Nenners zu erweitern, also wenn die $\alpha$ $e^{\text{te}}$ Einheitswurzeln sind,
\[\frac{F(x)}{F_1(x)} = \frac{F(x) F_1(x)^{e-1}}{[F_1(x)]^e}\]
zu setzen. Hiernach können wir auch alle relativen Invarianten mit einem bestimmten Factorensysteme $\alpha, \beta, \ldots$ darstellen als Product von einer von ihnen mit absoluten Invarianten, die aber gebrochen sein können.

\WSec{2}{43}{Das Formenproblem.}{Das Formenproblem.}
Im vorigen Paragraphen ist nachgewiesen, dass es zu einer endlichen Gruppe linearer Substitutionen eine endliche Anzahl unabhängiger Invarianten giebt. Ist $n$ die Dimension der linearen
\NFolio{2}{172}Substitution, so sind diese Formen homogene Functionen von
$n$ Variablen, und es können also nicht mehr als $n$ von einander
unabhängige existiren. Damit ist nicht gesagt, dass sich alle
diese Formen \emph{rational} durch $n$ unter ihnen ausdrücken lassen,
aber zwischen $n+1$ Invarianten muss immer eine rationale
Gleichung bestehen, die sich durch Elimination der $n$ Variablen
ergiebt.

Es ist aber noch die umgekehrte Frage zu untersuchen, ob
es wirklich für eine lineare Substitutionsgruppe von der Dimension
$n$ immer $n$ unabhängige Invarianten giebt.

Wenn wir für die Variablen feste Werthe setzen, so erhalten
dadurch die sämmtlichen Invarianten der Gruppe gleichfalls
bestimmte Werthe. Die Frage, die wir noch zu beantworten
haben, ist nun die, ob zu einem Werthsysteme der Invarianten
bestimmte Werthsysteme der Variablen, und zwar in endlicher
Anzahl, existiren. Wenn dies bewiesen ist, so können wir die
Variablen als (mehrwerthige) algebraische Functionen der Invarianten
auffassen, und die Anzahl der von einander unabhängigen
Invarianten kann nicht kleiner sein, als die Anzahl
der Variablen, weil sonst ein Theil der Variablen, wenn die
Werthe der Invarianten gegeben sind, noch willkürlich bleiben
würde.

Wenn $(x)$ ein einem bestimmten Werthsysteme der Invarianten
entsprechendes Werthsystem der Variablen ist, und $A$ eine Substitution
der Gruppe $S$, so entspricht nach der Natur der Invarianten
das System $A(x)$ demselben Werthsysteme der Invarianten,
und unser Problem hat also mindestens so viele
Lösungen, als der Grad der Gruppe beträgt. Dass dies aber die
genaue Anzahl der Lösungen ist, geht aus den folgenden Betrachtungen
hervor.

In besonderen Fällen, d.\,h. für besondere Werthe der Invarianten,
können von diesen Werthsystemen der Variablen
mehrere zusammenfallen. Dies kann aber nur für solche Werthsysteme
der $(x)$ geschehen, für die eine Relation von der Form
$(x) = A(x)$ besteht, denn aus $A(x) = B(x)$ würde $(x) = A^{-1}B(x)$
folgen, was in der Form $(x) = A(x)$ enthalten ist.

Wir nehmen eine lineare homogene Function $\Theta$ der Variablen
$x_1, x_2, \dots x_n$ an, die wir so bezeichnen:
\Weq{}{1}{\Theta = \Theta(x) = c_1 x_1 + c_2 x_2 + \cdots + c_n x_n.}

\NFolio{2}{173}Bedeutet $A$ eine Substitution der endlichen Gruppe $S$, so
können wir aus $\Theta(x)$ eine neue Function:
\Weq{}{2}{\Theta[A(x)] = c_1' x_1 + c_2' x_2 + \cdots + c_n x_n\Sic{2x228}}
ableiten, deren Coëfficienten $c_i'$ nach \Go{\Here-s-2-37}{\S.\,37}, 9. mit den ursprünglichen
Coëfficienten $c_i$ durch die zu $A$ \emph{transponirte Substitution}
\[(c') = A_1(c)\]
zusammenhängen.

Wenn nun $A, B, C, \dots$ die sämmtlichen Substitutionen der
Gruppe $S$ sind, so kann man in gleicher Weise die Functionen
\Weq{e-2-43-3}{3}{\Theta[A(x)],\ \Theta[B(x)],\ \Theta[C(x)],\ \dots}
bilden, die wir auch kürzer durch
\Weq{e-2-43-4}{4}{\Theta,\ \Theta_1,\ \Theta_2,\ \dots,\ \Theta_{\mu-1}}
bezeichnen, wenn $\mu$ der Grad der Gruppe $S$ ist.

Nun kann man über die Coëfficienten $c_i$, die bis jetzt noch
ganz willkürlich sind, so verfügen, dass keine zwei der Functionen
\Go{\Here-e-2-43-4}{(4)} mit einander identisch werden (Bd.~I, \Go{\Here-s-1-143}{\S.\,143}, 1.).
Aus \Go{\Here-e-2-43-3}{(3)} aber ergiebt sich:

1. \emph{Wenn man in den $\mu$ Functionen \Go{\Here-e-2-43-4}{(4)} gleichzeitig
irgend eine Substitution aus $S$ anwendet, so
ändert sich die Gesammtheit dieser Functionen
nicht, sondern sie erleiden nur eine Permutation.}

Daraus ergiebt sich ferner:

2. \emph{Jede symmetrische Function der Grössen \Go{\Here-e-2-43-4}{(4)} ist
eine absolute Invariante der Gruppe $S$.}

Wir bemerken noch, dass man an Stelle der Function $\Theta$
irgend eine andere auch nicht lineare, selbst eine gebrochene
oder inhomogene Function setzen könnte, wenn nur die $\mu$ Functionen
\Go{\Here-e-2-43-4}{(4)} von einander verschieden sind.

Bilden wir nun das Product:
\Weq{}{5}{\begin{aligned}
\Phi(t) &= (t-\Theta)(t-\Theta_1)\dots(t-\Theta_{\mu-1}) \\
&= t^\mu + A_1 t^{\mu-1} + A_2 t^{\mu-2} + \cdots + A_\mu,
\end{aligned}}
welches eine ganze rationale Function $\mu^{\text{ten}}$ Grades von $t$ ist, so
sind die Coëfficienten $A_1, A_2, \dots, A_\mu$ nach 2. Invarianten der
Gruppe $S$, und die Grössen $\Theta,\Br  \Theta_1,\Br  \dots,\Br  \Theta_{\mu-1}$ sind die Wurzeln
der Gleichung
\Weq{}{6}{\Phi(t) = 0.}

\NFolio{2}{174}Wir betrachten nun als Rationalitätsbereich $\Omega$ den Körper,
der aus den absoluten Invarianten der Gruppe $S$ und allen
Zahlen\footnote{Man kann sich auch auf einen besonderen Zahlkörper beschränken, wenn nur darin die Substitutionscoëfficienten der Gruppe $S$ enthalten sind.} besteht. Diesem Rationalitätsbereich gehören die Coëfficienten
von $\Phi(t)$ an, und wir beweisen zunächst den Satz:

3. \emph{Die Function $\Phi(t)$ ist in $\Omega$ irreducibel.}

Ist nämlich $\Psi(t)$ irgend eine Function in $\Omega$, die für $t = \Theta$
verschwindet, so können wir in der Gleichung $\Psi(\Theta) = 0$, da
die $x_1, x_2, \dots, x_n$ unabhängige Variable sind, das System $(x)$
dieser Variablen durch $A(x)$ ersetzen, wenn $A$ irgend eine Substitution
aus $S$ ist. Dadurch kann $\Theta$ in jede der Functionen
$\Theta_1,\Br  \Theta_2,\Br  \dots,\Br  \Theta_{\mu-1}$ übergeführt werden, während die Coëfficienten
von $\Psi$ ungeändert bleiben, und folglich ist $\Psi(\Theta_1) = 0$,
$\Psi(\Theta_2) = 0,\Br  \dots\Br  \Psi(\Theta_{\mu-1}) = 0$. Es muss also $\Psi(t)$ durch $\Phi(t)$
theilbar sein, wodurch die Irreducibilität erwiesen ist.

Es bedeute nun $\omega$ irgend eine Function der Variablen $x$ und
\[\omega,\ \omega_1,\ \omega_2,\ \dots,\ \omega_{\mu-1}\]
mögen die Functionen sein, die aus $\omega$ durch Anwendung der
Substitutionen von $S$ entstehen, von denen nun nicht vorausgesetzt
zu werden braucht, dass sie alle von einander verschieden
sind. Ist $t$ eine Variable, so ist
\Weq{}{7}{\Phi(t)\left(\frac{\omega}{t-\Theta} + \frac{\omega_1}{t-\Theta_1} + \cdots + \frac{\omega_{\mu-1}}{t-\Theta_{\mu-1}}\right) = \Psi(t)}
eine ganze rationale Function $(\mu-1)^{\text{ten}}$ Grades von $t$, und zugleich
ist es eine Invariante von $S$, also eine Function in $\Omega$.
Setzen wir darin $t = \Theta$, so folgt durch einen schon früher oft
angewandten Schluss (Bd.~I, \Go{\Here-s-1-143}{\S.\,143}, 155):
\Weq{e-2-43-8}{8}{\omega = \frac{\Psi(\Theta)}{\Phi'(\Theta)},}
worin der Satz enthalten ist:

4. \emph{Jede rationale Function der Variablen $(x)$ kann
rational durch $\Theta$ ausgedrückt werden, gehört
also dem Körper $\Omega(\Theta)$ an.}

Aus diesem Satze können wir einen zweiten Beweis dafür
ableiten, dass alle Invarianten der Gruppe $S$ rational durch eine
endliche Anzahl von ihnen, nämlich die Coëfficienten der Function
$\Phi(t)$, darstellbar sind. Denn wenn wir eine absolute Invariante
\NFolio{2}{175}$J$ nach dem Satze 4. als rationale Function von $\Theta$
darstellen, so kann sich diese nicht ändern, wenn eine der Substitutionen
$(\Theta, \Theta_1),\Br  (\Theta, \Theta_2),\Br  \dots$ ausgeführt wird, und diese Function
ist also rational durch die Coëfficienten von $\Phi(t)$ ausdrückbar.
Ob diese Darstellung freilich durch ganze Functionen
möglich ist, würde bei diesem Beweise unentschieden bleiben.

Unter den Functionen $\omega$ der Variablen $x$ sind auch die
Variablen $x$ selbst enthalten, und die Frage, von der wir ausgegangen
sind, ob die Variablen $x$ als algebraische Functionen
der Invarianten angesehen werden können, ist damit bejahend
entschieden.

Die Aufgabe, die Variablen $x$ als algebraische Functionen
der Invarianten der Gruppe $S$ darzustellen, also die Bestimmung
des Körpers $\Omega(\Theta)$ heisst nach F. Klein das \Example{44}\emph{Formenproblem
der Gruppe $S$}\footnote{Vorlesungen über das Ikosaëder, S.~123. (Leipzig 1884.)}. Ist die Anzahl der Variablen $n$, so nennen
wir das Formenproblem von der $n^{\text{ten}}$ Dimension.

Der Körper $\Omega(\Theta)$ ist ein durch die Gruppe $S$ völlig bestimmter
algebraischer Körper über $\Omega$. Er ist ein Normalkörper,
denn nach 4. sind die conjugirten Grössen $\Theta,\Br  \Theta_1,\Br  \Theta_2,\Br  \dots\Br  \Theta_{\mu-1}$
alle im Körper $\Omega(\Theta)$ selbst enthalten. Die Gleichung $\Phi(t) = 0$
ist eine Normalgleichung und ist die \emph{Galois'sche Resolvente
des Formenproblems} (Bd.~I, \Go{\Here-s-1-145}{\S.\,145}).

5. \emph{Die Galois'sche Gruppe des Formenproblems,
d.\,h. die Galois'sche Gruppe der Gleichung
$\Phi(t) = 0$, ist mit der Gruppe $S$ isomorph.}

Um dies nachzuweisen, bezeichnen wir mit $A, B$ zwei Substitutionen
aus $S$ und mit $AB = C$ die daraus zusammengesetzte
Substitution. Ist nun
\[\Theta_1 = \Theta[A(x)],\ \Theta_2 = \Theta[B(x)],\ \Theta_3 = \Theta[C(x)],\]
so ist die Substitution
\[(\Theta, \Theta_2) = (\Theta_1, \Theta_3),\]
und folglich
\[(\Theta, \Theta_1)(\Theta, \Theta_2) = (\Theta, \Theta_1)(\Theta_1, \Theta_3) = (\Theta, \Theta_3),\]
d.\,h. die Gruppe der Substitutionen $(\Theta, \Theta_1),\Br  (\Theta, \Theta_2),\Br  \dots$ ist mit
der Gruppe der $A, B, \dots$ isomorph.

Nehmen wir statt der Function $\Theta$ eine Function $\eta$, die nicht
lauter verschiedene Werthe hat, sondern die Substitutionen eines
\NFolio{2}{176}Theilers $S'$ von $S$ vom Index $j$, aber keine anderen gestattet, so
genügt $\eta$ einer Gleichung $j^{\text{ten}}$ Grades, die als eine Resolvente
des Formenproblems zu betrachten ist. Jede Function, die die
Permutationen von $S'$ gleichfalls gestattet, ist dann eine rationale
Function von $\eta$ und von den Invarianten der Gruppe $S$. Die
Resolvente der $\eta$ ist eine Partial- oder Totalresolvente, je
nachdem die Gruppe $S'$ mit den zu ihr conjugirten Theilern
von $S$ einen gemeinschaftlichen Theiler hat oder relativ prim
ist (Bd.~I, \Go{\Here-s-1-156}{\S.\,156}).

\WSec{2}{44}{Klein's Erweiterung des algebraischen Grundproblems.}{Klein’s Erweiterung des algebraischen Grundproblems.}
Die Betrachtungen, die im vorigen Paragraphen durchgeführt
sind, bilden eine directe Verallgemeinerung der Galois'schen
Theorie für eine allgemeine Gleichung $n^{\text{ten}}$ Grades; und diese
Theorie ist als Specialfall in der Theorie der linearen Substitutionsgruppen enthalten.

Es sind nämlich nach \Go{\Here-s-2-39}{\S.\,39} die symmetrischen Functionen
von $n$ unabhängigen Variablen $x_1, x_2, \ldots, x_n$ die Invarianten der
Gruppe $S$, die aus den Permutationen dieser $n$ Variablen besteht,
und die Gleichung $\Phi(t) = 0$ ist also für diesen Fall nach Bd.~I,
\Go{\Here-s-1-145}{\S.\,145} die Galois'sche Resolvente der Gleichung $n^{\text{ten}}$ Grades,
deren Wurzeln die Grössen $x_i$ sind. Wir können also die allgemeine Aufgabe der Algebra, eine Gleichung $n^{\text{ten}}$ Grades aufzulösen, als ein Formenproblem einer linearen Substitutionsgruppe
$n^{\text{ter}}$ Dimension auffassen. Nun giebt es aber specielle Gleichungen, die durch Formenprobleme von niedrigerer Dimension
gelöst werden können, so insbesondere die \emph{reinen Gleichungen}
die durch ein Formenproblem der ersten Dimension lösbar sind.

Lineare homogene Substitutionen von einer Dimension sind
nämlich nur von der Form
\Weq{e-2-44-1}{1}{x' = \alpha x,}
und wenn diese eine endliche Gruppe vom Grade $\mu$ bilden sollen,
so müssen die Coëfficienten $\alpha$ Einheitswurzeln vom Grade $\mu$ sein.
Lassen wir umgekehrt $\alpha$ in \Go{\Here-e-2-44-1}{(1)} sämmtliche $\mu^{\text{te}}$ Einheitswurzeln
durchlaufen, so haben wir eine Gruppe vom Grade $\mu$. Diese
Gruppe hat eine absolute Invariante $x^{\mu}$, und wenn diese gegeben
ist, so erhält man $x$ als $\mu^{\text{te}}$ Wurzel daraus.

\NFolio{2}{177}Die Auflösung der allgemeinen Gleichungen $2^{\text{ten}}$, $3^{\text{ten}}$ und
$4^{\text{ten}}$ Grades sind also auf Formenprobleme von nur einer Dimension zurückführbar. Wir werden in einem späteren Abschnitte
sehen, dass die allgemeine Gleichung $5^{\text{ten}}$ Grades auf ein binäres
Formenproblem zurückführbar ist, und man kann sich nun als
eine unmittelbare Erweiterung der Aufgabe, die Lösung einer
Gleichung auf reine Gleichungen zurückzuführen, die Frage
stellen: welches ist die geringste Dimensionenzahl eines Formenproblems, durch das sich eine gegebene Gleichung lösen lässt?
Die Aufgabe würde dann so formulirt werden müssen:

\emph{Es sollen aus den Wurzeln einer gegebenen Gleichung rationale Functionen in möglichst kleiner Zahl so gebildet werden, dass sie in homogene lineare Functionen ihrer selbst übergehen, wenn die Wurzeln den Permutationen der Galois'schen Gruppe der gegebenen Gleichung unterworfen werden.}

Auf diese Weise hat F. Klein die Aufgabe der algebraischen
Auflösung einer Gleichung erweitert. Er hat, um die Beantwortung der Frage anzubahnen, für die allgemeine Gleichung
$6^{\text{ten}}$ und $7^{\text{ten}}$ Grades bewiesen, dass sie auf quaternäre Formenprobleme zurückgeführt werden können.

Die allgemeine Gleichung $n^{\text{ten}}$ Grades ist, wie wir gesehen
haben, unmittelbar einem Formenproblem von $n$ Dimensionen
äquivalent. Die Frage aber, ob die allgemeine Gleichung $n^{\text{ten}}$
Grades, wenn $n$ grösser als 7 ist, einem Formenprobleme von
weniger als $n$ Dimensionen entspricht, ist noch nicht beantwortet; sie muss wahrscheinlich verneint werden\footnote{F. Klein, Zur Theorie der allgemeinen Gleichungen $6^{\text{ten}}$ und
$7^{\text{ten}}$ Grades; Mathematische Annalen, Bd.~XXVIII, S.~18. Vergl. auch „The
Evanston Colloquium, Lectures on Mathematics by Felix Klein“, Lecture IX, London und New York, Macmillan and Co. (1894).}.

\WSec{2}{45}{Einfluss relativer Invarianten.}{Einfluss relativer Invarianten.}
Bei der Definition des Formenproblems im \Go{\Here-s-2-43}{\S.\,43} haben wir
nur die absoluten Invarianten der Gruppe $S$ benutzt. Nun giebt
es, wie wir gesehen haben, auch Fälle, in denen ausser den absoluten
\NFolio{2}{178}auch relative Invarianten existiren, und diese können zur
Vereinfachung des Formenproblems benutzt werden.

Ist $r$ eine solche relative Invariante, so wird eine gewisse
Potenz von $r$, deren Grad $e$ ein Theiler des Grades $\mu$ von $S$
ist, eine absolute Invariante, und $r$ wird also durch eine \emph{reine
Gleichung} in $\Omega$ bestimmt.

Alle Substitutionen von $S$, durch die $r$ ungeändert bleibt,
bilden für sich eine Gruppe $T_r$, und die Gruppe $T_r$ ist, wie wir
in \Go{\Here-s-2-40}{\S.\,40} gesehen haben, ein Normaltheiler von $S$.

Ferner aber sehen wir, dass jede Function der Variablen $x$,
die durch die Substitutionen der Gruppe $T_r$ ungeändert bleibt,
rational durch $r$ ausgedrückt werden kann, d.\,h. in dem durch
Adjunction von $r$ aus $\Omega$ abgeleiteten Körper $\Omega_r$ enthalten ist.

Nach \Go{\Here-s-2-40}{\S.\,40} nämlich giebt es eine Substitution $E$ in $S$, und
eine primitive $e^{\text{te}}$ Einheitswurzel $\varepsilon$, so dass $r$ durch $E$ in $\varepsilon r$
übergeht, und alle Werthe, die $r$ annehmen kann:
\[r, \varepsilon r, \varepsilon^2 r, \ldots \varepsilon^{e-1} r,\]
erhält man durch Wiederholung der Substitution $E$. Bedeutet
ferner $\tau$ eine Function der $x$, die die Substitutionen der Gruppe
$T_r$ gestattet, und durch $E$ und seine Potenzen in
\[\tau, \tau_1, \tau_2, \ldots \tau_{e-1}\]
übergeht, so gestatten alle diese Functionen gleichfalls die
Substitutionen von $T_r$, weil $T_r$ ein Normaltheiler von $S$ ist. Die
Function
\Weq{e-2-45-1}{1}{(\varepsilon^{-h}, \tau) = \tau + \varepsilon^{-h}\tau_1 + \cdots + \varepsilon^{-h(e-1)}\tau_{e-1}, \qquad (h = 0, 1, 2, \ldots e-1),}
die nach Analogie der Lagrange'schen Resolventen (Bd.~I,
\Go{\Here-s-1-164}{\S.\,164}) gebildet ist, nimmt durch Anwendung der Substitution $E$
den Factor $\varepsilon^h$ an, und wenn wir also
\Weq{e-2-45-2}{2}{(\varepsilon^{-h}, \tau) = r^h \Psi_h}
setzen, so ist $\Psi_h$ eine absolute Invariante, also im Körper $\Omega$
enthalten.

Aus \Go{\Here-e-2-45-1}{(1)} und \Go{\Here-e-2-45-2}{(2)} ergiebt sich aber
\Weq{}{3}{e\tau = \Psi + r\Psi_1 + r^2\Psi_2 + \cdots + r^{e-1}\Psi_{e-1},}
wodurch die Behauptung erwiesen ist.

Setzen wir
\Weq{}{4}{\mu = e\nu,}
\NFolio{2}{179}so ist $\nu$ der Grad der Gruppe $T_r$, und wenn die Function $\Theta$, die
wir in \Go{\Here-s-2-43}{\S.\,43} zur Lösung des Formenproblems angewandt haben,
durch die Substitutionen von $T_r$ in
\[\Theta,\ \Theta_1,\ \ldots \Theta_{\nu-1}\]
übergeht, so ist
\[\Phi_r(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{\nu-1})\]
eine Function von $t$ in dem erweiterten Rationalitätsbereiche
$\Omega_r$; der Körper $\Omega(\Theta)$ ist identisch mit $\Omega_r(\Theta)$. Er ist also ein algebraischer Körper $\mu^{\text{ten}}$ Grades über $\Omega$ und $\nu^{\text{ten}}$ Grades über $\Omega_r$.
Das Formenproblem $\mu^{\text{ten}}$ Grades wird demnach durch Adjunction
eines Radicals auf ein Formenproblem $\nu^{\text{ten}}$ Grades zurückgeführt.

\WSec{2}{46}{Der erweiterte Invariantenbegriff.}{Der erweiterte Invariantenbegriff.}
Die relativen Invarianten sind im Grunde ein specieller Fall
eines allgemeineren Begriffes, den wir in ähnlicher Weise, wie
die relativen Invarianten, zur Reduction des Formenproblems
anwenden können.

Wir suchen nach Systemen von homogenen Formen gleichen
Grades der Variablen $x_1, x_2 \ldots x_n$:
\Weq{e-2-46-1}{1}{X_1, X_2, \ldots X_m,}
von der Beschaffenheit, dass durch die Anwendungen der Substitutionen der Gruppe $S$ die Functionen $X_1, X_2, \ldots X_m$ ein
System $\Sigma$ von \emph{linearen Substitutionen} erleiden; die Substitutionen $\Sigma$ bilden dann gleichfalls eine Gruppe, und zwar
eine Gruppe, die mit $S$ ein- oder mehrstufig isomorph ist. Ist
$m = 1$, so erhalten wir, wie man sieht, den Begriff der relativen
Invarianten. Wir suchen nun alle Substitutionen von $S$, die
jede einzelne der Functionen \Go{\Here-e-2-46-1}{(1)} ungeändert lassen. Diese Substitutionen bilden eine Gruppe, die wir mit $T$ bezeichnen, und
von der wir nachweisen wollen, dass sie ein Normaltheiler von
$S$ ist. Bezeichnen wir mit $s$ eine Substitution aus $S$, durch die
die $X$ die Substitution $\sigma$ erleiden, so erleiden die $X$ durch $s^{-1}$
die Substitution $\sigma^{-1}$. Ist dann ferner $\tau$ eine Substitution aus $T$,
so bleiben durch $\tau$ die $X$ ungeändert. Demnach erleiden durch
$s^{-1}\tau s$ die $X$ die Substitution $\sigma^{-1}\sigma = 1$, d.\,h. sie bleiben ungeändert.
\NFolio{2}{180}$s^{-1}\tau s$ ist also auch in $T$ enthalten, und $T$ ist folglich ein Normaltheiler von $S$.

Wir bezeichnen mit $\mu, \nu$ die Grade von $S$ und $T$ und setzen
\[\mu = e\nu;\]
dann ist $e$ der Index von $T$ und zugleich der Grad der Gruppe $\Sigma$.

Jede absolute Invariante der Gruppe $T$, d.\,h. jede Function von $x$, die die Substitutionen von $T$ gestattet, kann rational in $\Omega$ durch die $X$ ausgedrückt werden.

Dies folgt durch das schon oft angewandte Schlussverfahren: wenn wir mit $\varrho$ eine Function der $X$ bezeichnen, die $e$ verschiedene Werthe $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$ annimmt, und
\Weq{}{2}{\Phi(t) = (t-\varrho)(t-\varrho_1)\ldots(t-\varrho_{e-1})}
setzen, so ist $\Phi(t)$ eine rationale Function der Variablen $t$ in $\Omega$.

Eine absolute Invariante $r$ von $T$ nimmt höchstens $e$ verschiedene Werthe an, die den Werthen $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$ entsprechen, nämlich $r, r_1, \ldots r_{e-1}$, wobei unter Umständen auch gleiche Werthe vorkommen können. Die Function von $t$:
\[\frac{\Phi(t)\,r}{t-\varrho} + \frac{\Phi(t)\,r_1}{t-\varrho} + \cdots + \frac{\Phi(t)\,r_{e-1}}{t-\varrho_{e-1}} = \Psi(t)
\Sic{2x229}\]
ist dann in $\Omega$ enthalten, und für $t=\varrho$ ergiebt sich:
\Weq{}{3}{r = \frac{\Psi(\varrho)}{\Phi'(\varrho)},}
wodurch, da $\Phi'(\varrho)$ von Null verschieden ist, $r$ rational durch $\varrho$ ausgedrückt ist. Es ist also $r$ im Körper $\Omega(X_1, X_2, \ldots X_m)$ enthalten.

Die Invarianten der Gruppe $T$ sind zugleich Invarianten der Gruppe $S$\Sic{2x230}; durch die Lösung des Formenproblems für die Gruppe $\Sigma$ sind dann die $X_1, \ldots X_m$ bekannt, also auch die Invarianten der Gruppe $T$, und das Formenproblem der Gruppe $S$ ist also zurückgeführt auf die successive Lösung der beiden Formenprobleme der Gruppen $\Sigma$ und $T$, die von niedrigerem Grade als das Formenproblem für $S$ sind. Ein Formenproblem, was in dieser Weise in zwei Formenprobleme niedrigeren Grades zerlegbar ist, können wir ein \emph{imprimitives Formenproblem} nennen. Da es für eine solche Reduction nöthig ist, dass $T$ ein von $S$ und von der Einheit verschiedener Normaltheiler von $S$ sei, so ist, wenn $S$ eine einfache Gruppe ist, das entsprechende Formenproblem stets primitiv.

\NFolio{2}{181}Wir können aber auch umgekehrt schliessen, dass, wenn $S$ einen Normaltheiler vom Index $e$ besitzt, das Formenproblem imprimitiv ist. Wir brauchen nämlich nur, um ein System der Functionen $X_1, \ldots X_m$ zu erhalten, eine Invariante $\varrho$ der Gruppe $T$ zu nehmen, die $e$ verschiedene Werthe in $S$ enthält, und können für $X_1, \ldots X_m$ geradezu die Werthe $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$ nehmen. Die Gruppe $\Sigma$ ist dann die durch $S$ unter den $\varrho$ hervorgerufene Permutationsgruppe.

Im Sinne des \Go{\Here-s-2-44}{\S.\,44} wird es aber immer darauf ankommen, $m$ so klein als möglich zu machen, und eine Reduction des Problems in diesem Sinne wird nur dann erzielt sein, wenn $m < n$ ist.

\WSec{2}{47}{Normalformen.}{Normalformen.}
Noch eine allgemeine Betrachtung müssen wir anstellen, ehe wir zu speciellen Anwendungen übergehen. Wir haben schon in \Go{\Here-s-2-37}{\S.\,37} gesehen, dass wir aus jeder Gruppe $S$ von linearen Substitutionen unendlich viele isomorphe Gruppen ableiten können, indem wir mit einer willkürlichen Substitution $L$ von derselben Dimension transformiren, also die transformirte Gruppe
\Weq{}{1}{L^{-1} S L}
bilden; und dies ist gleichbedeutend mit der Einführung anderer Variablen $y$ an Stelle von $x$ durch die Substitution
\Weq{e-2-47-2}{2}{(x) = L(y).}

Diese Transformation können wir dazu verwenden, um die Gruppe $S$ in einer einfachen Normalform darzustellen, und dann erhalten auch die Invarianten gewisse feste Normalformen, die in manchen Fällen sehr einfache Gestalten annehmen können. Bilden wir für die Normalform die Resolvente des Formenproblems [\Go{\Here-e-2-43-8}{\S.\,43, (8)}]\Sic{2x231}, die wir jetzt in der Form schreiben wollen:
\Weq{e-2-47-3}{3}{\Phi(\Theta, A_1, A_2, \ldots) = 0,}
worin $A_1, A_2, \ldots$ Invarianten der Gruppe $S$ bedeuten, so wird auch diese, wenn wir die Normalform benutzen, eine einfache Gestalt erhalten. Die Variablen $x_i$ lassen sich, wie wir gesehen
\NFolio{2}{182}haben, rational durch $\Theta$ und die $A_k$ ausdrücken, und wir setzen
\Weq{e-2-47-4}{4}{x_i = \varphi_i(\Theta, A_1, A_2, \ldots).}

Auch diese Ausdrücke werden, wenn über die Function $\Theta$ verfügt ist, für die Normalform feste Gestalten annehmen.

Nun kann aber auch der Fall vorkommen, dass die Invarianten nicht in der Normalform, sondern in einer beliebigen anderen Form, die wir die allgemeine Form nennen wollen, gegeben sind. Dann wird es sich darum handeln, die Substitution $L$ zu finden, durch die die allgemeine Form in eine von vornherein als möglich erkannte Normalform transformirt wird. Diese Aufgabe ist, wie wir nun sehen wollen, keine andere, als das für die Normalform gestellte Formenproblem selbst.

Nehmen wir an, die Invarianten in der allgemeinen Form, als Functionen von $y$, seien $B_1, B_2, \ldots$, so dass durch die Substitution \Go{\Here-e-2-47-2}{(2)} die Identitäten
\Weq{e-2-47-5}{5}{A_1 = B_1, \ A_2 = B_2, \ldots}
hergestellt werden. Es ist die Aufgabe, wenn die Functionen $A_i, B_i$ der Form nach gegeben sind, die Substitution $L$ zu bestimmen, die die Gleichungen \Go{\Here-e-2-47-5}{(5)} zu identischen macht. Diese Aufgabe ist gelöst, wenn wir die Gleichung \Go{\Here-e-2-47-3}{(3)} für ein passend gewähltes specielles Werthsystem der $A_i$ als gelöst voraussetzen. Um dies nachzuweisen, bilden wir die vollständigen Differentiale der Gleichungen \Go{\Here-e-2-47-3}{(3)} und \Go{\Here-e-2-47-4}{(4)}:
\[0 = \Phi'(\Theta)\,d\Theta + \sum\limits^{s} \Phi'(A_s)\,dA_s\]
\[\Tight dx_i = \varphi_i'(\Theta)\,d\Theta + \sum\limits^{s} \varphi_i'(A_s)\,dA_s,\]
worin $\Phi'(\Theta)$, $\Phi'(A_s)$, $\varphi_i'(\Theta)$, $\varphi_i'(A_s)$ die partiellen Ableitungen bedeuten. Eliminiren wir $d\Theta$, so folgt:
\Weq{e-2-47-6}{6}{dx_i = \sum\limits^{s} \frac{\varphi_i'(A_s)\,\Phi'(\Theta) - \Phi'(A_s)\,\varphi_i'(\Theta)}{\Phi'(\Theta)}\, dA_s.}

Nun ist in Folge der Gleichungen \Go{\Here-e-2-47-5}{(5)}:
\Weq{}{7}{dA_s = \sum\limits^{k} B_s'(y_k)\, dy_k,}
und wenn wir also
\Weq{}{8}{x_i = \alpha_{1,i} y_1 + \cdots + \alpha_{n,i} y_n}
\Weq{e-2-47-9}{9}{\Tight dx_i = \alpha_{1,i}\, dy_1 + \cdots + \alpha_{n,i}\, dy_n}
\NFolio{2}{183}setzen, so ergiebt die Vergleichung von \Go{\Here-e-2-47-6}{(6)} mit \Go{\Here-e-2-47-9}{(9)}:
\Weq{e-2-47-10}{10}{\alpha_{k,i} = \sum\limits^{s} \frac{\varphi_i'(A_s)\,\Phi'(\Theta) - \Phi'(A_s)\,\varphi_i'(\Theta)}{\Phi'(\Theta)}\, B_s'(y_k).}

Die rechte Seite dieser Gleichungen muss sich also auf eine Constante reduciren, und wir können ihren Werth finden, wenn wir für die $y$ irgend ein specielles Werthsystem setzen, das nur an die eine Bedingung gebunden ist, dass $\Phi'(\Theta)$ nicht verschwindet. Für dieses specielle Werthsystem sind die Werthe der $A_i$ durch die Gleichungen \Go{\Here-e-2-47-5}{(5)} bestimmt, und $\Theta$ ist bekannt, wenn wir für dies specielle Werthsystem der $A_i$ das Formenproblem \Go{\Here-e-2-47-3}{(3)} als gelöst voraussetzen. Dann sind durch \Go{\Here-e-2-47-10}{(10)} die Coëfficienten $\alpha_{k,i}$ und damit die Substitution $L$ vollständig bestimmt.

\UnitStart{c-2-7}{2}{Abschnitt 7. Gruppen binärer linearer Substitutionen.}{Band II, Abschnitt 7}
\NextFolio{2}{184}\ChapterHead{Siebenter Abschnitt.}{Gruppen binärer linearer Substitutionen.}
\WSec{2}{48}{Ternäre orthogonale Substitutionen.}{Ternäre orthogonale Substitutionen.}
Es ist nun unsere Aufgabe, aus der Gesammtheit der linearen
Substitutionen engere Gruppen auszusondern und schliesslich
zu endlichen Gruppen zu gelangen. Solche engere Gruppen, die
immer noch unendlich sein können, erhält man, wenn man die
Forderung stellt, dass gegebene homogene Functionen der
Variablen invariant bleiben sollen. Wir wollen aber die Aufgabe
nicht in dieser Allgemeinheit weiter verfolgen, sondern gleich
zur Betrachtung des wichtigsten speciellen Falles übergehen. Wir
wollen uns auf ternäre Substitutionen beschränken und fordern,
dass eine quadratische Form von nicht verschwindender Determinante invariant bleiben soll. Da, wie wir früher gesehen
haben (Bd.~I, \Go{\Here-s-1-57}{\S.\,57}), jede solche quadratische Form durch lineare
Transformation in eine Summe von Quadraten verwandelt werden
kann, so beschränken wir das Problem nicht weiter, wenn wir
für diese quadratische Form die Summe der Quadrate annehmen.
Solche Substitutionen heissen \emph{orthogonal}.

Die Substitution
\Weq{e-2-48-1}{1}{(y_1, y_2, y_3) = A (x_1, x_2, x_3)}
ist also orthogonal, wenn die Substitutionscoëfficienten so bestimmt sind, dass die Identität besteht:
\Weq{e-2-48-2}{2}{y_1^2 + y_2^2 + y_3^2 = x_1^2 + x_2^2 + x_3^2.}

Wenn man die Ausdrücke \Go{\Here-e-2-48-1}{(1)} in \Go{\Here-e-2-48-2}{(2)} substituirt und die
Coëfficienten entsprechender Glieder einander gleich setzt, so
\NFolio{2}{185}erhält man sechs Relationen zwischen den neun Coëfficienten
von $A$.

Diese Relationen lauten, wenn
\Weq{}{3}{A = \begin{pmatrix} a_1, & a_2, & a_3\\ b_1, & b_2, & b_3\\ c_1, & c_2, & c_3 \end{pmatrix}}
angenommen wird:
\Weq{e-2-48-4}{4}{\begin{array}{r@{}c@{}l@{\qquad}r@{}c@{}l}
a_1^2+b_1^2+c_1^2 &{}={}& 1, & a_2a_3+b_2b_3+c_2c_3 &{}={}& 0\\
a_2^2+b_2^2+c_2^2 &{}={}& 1, & a_3a_1+b_3b_1+c_3c_1 &{}={}& 0\\
a_3^2+b_3^2+c_3^2 &{}={}& 1, & a_1a_2+b_1b_2+c_1c_2 &{}={}& 0,
\end{array}}
und sind aus der analytischen Geometrie wohl bekannt. Für das
Quadrat der Substitutionsdeterminante $|A|$ ergiebt sich aus diesen
Relationen nach der Multiplicationsregel der Determinanten der
Werth 1, und folglich hat $|A|$ den Werth $\pm 1$.

Aus den Formeln \Go{\Here-e-2-48-4}{(4)} ergiebt sich, dass die \emph{inverse Substitution} zu $A$
\[A^{-1} = \begin{pmatrix} a_1, & b_1, & c_1\\ a_2, & b_2, & c_2\\ a_3, & b_3, & c_3 \end{pmatrix}\]
mit der transponirten identisch ist, und diese Eigenschaft könnte
auch als Definition der orthogonalen Substitutionen dienen.

Die Gesammtheit der orthogonalen Substitutionen bildet
eine Gruppe. Darunter ist eine engere Gruppe enthalten, die
durch den Werth
\Weq{e-2-48-5}{5}{|A| = + 1}
ausgezeichnet ist, die wir als die Gruppe der \emph{eigentlichen
orthogonalen Substitutionen} bezeichnen wollen.

Man kann die lineare Substitution \Go{\Here-e-2-48-1}{(1)} als den Uebergang
von einem rechtwinkeligen Coordinatensysteme zu einem zweiten
mit demselben Anfangspunkte deuten, wenn man $x_1, x_2, x_3$ und
$y_1, y_2, y_3$ als rechtwinkelige Coordinaten eines und desselben
(veränderlichen) Punktes in dem ersten und dem zweiten Coordinatensysteme ansieht. Durch $A$ ist die gegenseitige Lage der
beiden Coordinatensysteme bestimmt und umgekehrt. Besteht
die Bedingung \Go{\Here-e-2-48-5}{(5)}, wie wir jetzt voraussetzen wollen, so kann
das erste Coordinatensystem mit dem zweiten zur Deckung gebracht werden durch Drehung um eine feste Axe mit einem
bestimmten Drehungswinkel.

\NFolio{2}{186}Denn setzen wir
\[D = \begin{vmatrix} a_1 - 1, & a_2, & a_3\\ b_1, & b_2 - 1, & b_3\\ c_1, & c_2, & c_3 - 1 \end{vmatrix},\]
so erhalten wir aus den Relationen \Go{\Here-e-2-48-4}{(4)}:
\[|A|\, D = - D,\]
also, wenn \Go{\Here-e-2-48-5}{(5)} besteht, $D = 0$. Demnach lassen sich drei
Grössen $\lambda, \mu, \nu$ aus den Gleichungen:
\Weq{}{6}{\begin{array}{l}
\lambda = a_1 \lambda + a_2 \mu + a_3 \nu\\
\mu = b_1 \lambda + b_2 \mu + b_3 \nu\\
\nu = c_1 \lambda + c_2 \mu + c_3 \nu\\
\lambda^2 + \mu^2 + \nu^2 = 1
\end{array}}
bestimmen, und diese drei Grössen $\lambda, \mu, \nu$ bestimmen die Richtung einer geraden Linie, die mit den Axen $y_1, y_2, y_3$ dieselben
Winkel einschliesst, wie mit den Axen $x_1, x_2, x_3$. Eine in dieser
Richtung durch den Coordinatenanfangspunkt gelegte Linie ist
die Drehungsaxe.

In dem Falle $|A| = - 1$ trifft dieser Schluss nicht mehr zu.

Daneben besteht noch eine andere Deutung der orthogonalen
Substitution $(y) = A (x)$, wonach $(x)$ und $(y)$ die Coordinaten
zweier verschiedener Punkte $x$ und $y$ sind, bezogen auf ein und
dasselbe Coordinatensystem. Wenn $x$ einen Raumtheil (Linie,
Fläche oder Körper) überstreicht, so erfüllt der entsprechende
Punkt $y$ einen congruenten Raumtheil (wenn $|A| = - 1$ ist, einen
spiegelbildlich gleichen). Dies wird durch die folgende Betrachtung dargethan.

Die Gruppe der \emph{eigentlichen} orthogonalen Substitutionen
ist äquivalent mit einer Gruppe, die man aus den verschiedenen
Stellungen eines um einen festen Punkt drehbaren Körpers bilden
kann. Diese Gruppe erhält man, wenn man eine beliebige Stellung $E$ als Einheit annimmt, aus der man in irgend eine andere
Stellung $A$ gelangt durch Drehung um eine bestimmte Axe mit
einem bestimmten Winkel. Ist $B$ eine dritte Stellung, so hat
man unter der zusammengesetzten Stellung $AB$ die Stellung zu
verstehen, die man erhält, wenn man die Drehung, die zu $A$
geführt hat, nicht von der Einheitsstellung, sondern von der
Stellung $B$ aus vollführt. Denn nimmt man ein mit dem Körper
in starrer Verbindung stehendes Axensystem an, z.\,B. das System
der Hauptträgheitsaxen, und bezeichnet mit $(x)$ die Coordinaten
\NFolio{2}{187}eines beliebigen, im Raume festen Punktes, bezogen auf dies
Axensystem in der Einheitsstellung $E$, so erhält man die Coordinaten desselben Punktes, bezogen auf das Axensystem in der
Stellung $A$ oder $B$ durch zwei orthogonale Substitutionen $A(x)$
und $B(x)$.

Demnach sind $AB(x)$ die auf das System $A$ bezogenen
Coordinaten eines Punktes $y$ mit den Coordinaten $(y) = B(x)$
im Systeme $E$. Der Punkt $y$ hat also im Systeme $E$ dieselben
Coordinaten, wie der Punkt $x$ im Systeme $B$, d.\,h. $y$ liegt zur
Einheitsstellung so wie $x$ zur Stellung $B$. Führen wir nun die
Drehung, die von $E$ zu $B$ führt, so aus, dass wir den Punkt $x$
festhalten, aber den Punkt $y$ und das Axensystem $A$ die Drehung
begleiten lassen, so gelangt der Punkt $y$ nach $x$, und die Coordinaten von $x$, bezogen auf die neue Lage des Systemes $A$, sind
dieselben, wie die des Punktes $y$ in Bezug auf die ursprüngliche
Lage von $A$, d.\,h. $AB(x)$. Diese neue Lage des Systemes $A$
kann man aber offenbar auch so erreichen, dass man die Drehung,
die zu der Stellung $A$ führt, nicht von der Einheitsstellung,
sondern von der Stellung $B$ aus vollzieht.

Aus der Gruppe der eigentlichen erhält man die Gesammtheit
aller orthogonalen Substitutionen durch Zusammensetzung mit
\emph{einer} uneigentlichen, etwa mit $(x_1, x_2, x_3) = (y_1, y_2, - y_3)$,
die, nach der zweiten geometrischen Auffassung, eine Spiegelung
an der Ebene $x_1, x_2$ ist, bei der der Punkt $y$ das Spiegelbild
des Punktes $x$ ist.

Von besonderem Interesse sind nun die in der Gesammtheit
der eigentlichen orthogonalen Substitutionen enthaltenen \emph{endlichen Gruppen}, auf die wir später noch näher eingehen werden.
Wir wollen hier nur noch über die geometrische Seite dieser
Frage Folgendes bemerken. Einer solchen endlichen Gruppe $G$
vom Grade $g$ von orthogonalen Substitutionen entspricht eine
endliche Gruppe von Stellungen eines Körpers. Denkt man sich
den Körper in diesen verschiedenen Stellungen gleichzeitig fixirt
und das Ganze zu einem neuen starren Körper vereinigt, so
erhält man ein Gebilde, das in einer endlichen Anzahl $g$ verschiedener Stellungen sich selbst decken kann. Man kann für
jede Gruppe Körper von unendlich vielen verschiedenen Gestalten
finden. Die anschaulichsten und bekanntesten Verhältnisse ergeben sich, wenn man den Körper von ebenen Flächen begrenzt
annimmt.

\NFolio{2}{188}Solche Gebilde sind die regulären Pyramiden, die Doppelpyramiden
und die regulären Körper (Tetraëder, Octaëder, Würfel,
Dodekaëder und Ikosaëder).

Die reguläre Pyramide von $g$ Seiten gelangt durch Drehung um die
Hauptaxe mit einem Winkel $2\pi:g$ und durch Wiederholung dieser
Drehung auf $g$ verschiedene Arten mit sich zur Deckung.

Ist $g$ gerade, so kann man eine reguläre Doppelpyramide von $g$
Seitenflächen ausser durch Drehung um ihre Hauptaxe mit dem Winkel
$4\pi:g$ noch (auf $\tfrac{1}{2}g$ verschiedene Arten) durch Drehung
um eine in der Aequatorialebene liegende Axe mit einem
Drehungswinkel von 180 Grad mit sich zur Deckung bringen.

Das Tetraëder gestattet 12 verschiedene Stellungen, in denen es
denselben Raum einnimmt.

Um sie zu erhalten, bezeichne man den Ort einer Ecke in der
Einheitsstellung mit 1. Dann erhält man drei Stellungen des
Tetraëders, bei denen die Ecke 1 fest bleibt. Man kann aber jede
Ecke an die Stelle von 1 bringen, wodurch die Zahl sich
vervierfacht.

Dieselbe Zahl findet man auch, wenn man die Ebene einer
Seitenfläche festhält, wobei man noch drei Stellungen des
Tetraëders findet, und jede Seitenfläche in die Ausgangsebene
bringt.

Endlich kann man auch so zählen, dass man jede Kante auf zwei
Arten mit einer festen Strecke zur Deckung bringt. Ebenso
verfährt man bei den übrigen regulären Körpern. Man findet so den
Grad der Gruppe

gleich dem Producte aus der Anzahl der Ecken mit der Anzahl der in
einer Ecke zusammenstossenden Kanten oder Seitenflächen, oder

gleich dem Producte aus der Anzahl der Seitenflächen mit der
Anzahl der Seiten oder Ecken einer Grenzfläche, oder

gleich der doppelten Anzahl der Kanten.

Jede dieser Zählungen ergiebt

\begin{quote}
für das Tetraëder 12 Stellungen,\\
für das Octaëder und den Würfel 24 Stellungen,\\
für das Dodekaëder und Ikosaëder 60 Stellungen.
\end{quote}

\NFolio{2}{189}Es sei schliesslich noch bemerkt, dass, anstatt der \emph{Stellungen} des
Körpers, auch die Drehungen selbst als Elemente der Gruppe
aufgefasst werden können.

\WSec{2}{49}{Lineare gebrochene Substitutionen.}{Lineare gebrochene Substitutionen.}
Die Gruppe der orthogonalen ternären Substitutionen ist, wie
jetzt nachgewiesen werden soll, isomorph mit der Gruppe der
linearen gebrochenen Substitutionen einer Veränderlichen, oder der
binären Substitutionen der Verhältnisse (\Go{\Here-s-2-38}{\S.\,38}).

Wir bezeichnen
eine ternäre orthogonale Substitution mit
\Weq{}{1}{(y_1,\ y_2,\ y_3) = A\,(x_1,\ x_2,\ x_3),}
\Weq{e-2-49-2}{2}{\Tight y_1^2 + y_2^2 + y_3^2 = x_1^2 + x_2^2 + x_3^2.}

Hierauf wenden wir zunächst nach \Go{\Here-e-2-37-21}{\S.\,37, (21)} die
Transformation durch die feste (nicht orthogonale) Substitution
\Weq{e-2-49-3}{3}{L = \left\{\begin{array}{ccc}
i, & 0, & 0 \\[4pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{1}{\sqrt{2}} \\[6pt]
0, & \dfrac{i}{\sqrt{2}}, & \dfrac{-i}{\sqrt{2}}
\end{array}\right\},\quad
L^{-1} = \left\{\begin{array}{ccc}
-i, & 0, & 0 \\[4pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{-i}{\sqrt{2}} \\[6pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{i}{\sqrt{2}}
\end{array}\right\}}
an, worin $i = \sqrt{-1}$ ist, deren Determinante den Werth 1 hat,
und setzen
\Weq{e-2-49-4}{4}{\begin{aligned}
(y_1,\ y_2,\ y_3) &= L\,(y_1',\ y_2',\ y_3')\\
(x_1,\ x_2,\ x_3) &= L\,(x_1',\ x_2',\ x_3'),
\end{aligned}}
\Weq{e-2-49-5}{5}{\Tight (y_1',\ y_2',\ y_3') = A'\,(x_1',\ x_2',\ x_3'),}
worin
\Weq{}{6}{A' = L^{-1} A L}
gleichfalls eine lineare Substitution bedeutet, deren
Determinante $|A'| = |A|$, also gleich $\pm 1$ ist. Die Relation
\Go{\Here-e-2-49-2}{(2)} geht durch die Substitutionen \Go{\Here-e-2-49-4}{(4)} in
\Weq{e-2-49-7}{7}{-y_1'^2 + 2\,y_2'\,y_3' = -x_1'^2 + 2\,x_2'\,x_3'}
über, woraus sich sechs Relationen zwischen den Coëfficienten
von $A'$ ergeben, die wir aber hier nicht aufstellen wollen, da
wir die Substitution $A'$ auf andere Weise einfacher finden
können.

\NFolio{2}{190}Wenn wir nämlich unter $\xi_1, \xi_2$ neue Variable verstehen und
\Weq{e-2-49-8}{8}{x_1' = \sqrt{2}\,\xi_1\,\xi_2,\quad x_2' = \xi_1^2,\quad x_3' = \xi_2^2}
setzen, so verschwindet $x_1'^2 - 2\,x_2'\,x_3'$ identisch und
$y_1', y_2', y_3'$ gehen durch \Go{\Here-e-2-49-5}{(5)} und \Go{\Here-e-2-49-8}{(8)} in binäre quadratische
Formen der Variablen $\xi_1, \xi_2$ über, die nach \Go{\Here-e-2-49-7}{(7)} der
Gleichung
\Weq{e-2-49-9}{9}{y_1'^2 - 2\,y_2'\,y_3' = 0}
identisch genügen müssen, d.\,h. $y_2' y_3'$ muss ein
vollständiges Quadrat werden. Die quadratischen Formen $y_1', y_2',
y_3'$ zerlegen wir nun in je zwei lineare Factoren. Dabei können
$y_2'$ und $y_3'$ keinen gemeinsamen Factor haben, da sonst auch
der andere Factor in beiden Functionen übereinstimmen und also
die drei Coëfficienten von $y_2'$ und $y_3'$ mit einander
proportional sein müssten. Dann würde aber $|A'|$ verschwinden,
was nicht möglich ist. Demnach ergiebt sich aus \Go{\Here-e-2-49-9}{(9)}, dass $y_2'$
und $y_3'$ Quadrate linearer Functionen sein müssen. Setzen wir
\Weq{e-2-49-10}{10}{\eta_1 = \alpha\,\xi_1 + \beta\,\xi_2,\quad \eta_2 = \gamma\,\xi_1 + \delta\,\xi_2,}
so können wir also hiernach mit Rücksicht auf \Go{\Here-e-2-49-9}{(9)}
\Weq{e-2-49-11}{11}{y_1' = \sqrt{2}\,\eta_1\,\eta_2,\quad y_2' = \eta_1^2,\quad y_3' = \eta_2^2}
setzen; wenn wir die Multiplicationen ausführen und dann die
Substitution \Go{\Here-e-2-49-8}{(8)} im umgekehrten Sinne ausführen, so erhalten wir
aus \Go{\Here-e-2-49-10}{(10)} und \Go{\Here-e-2-49-11}{(11)}:
\[\begin{aligned}
y_1' &= (\alpha\delta + \beta\gamma)\,x_1' + \sqrt{2}\,\alpha\gamma\,x_2' + \sqrt{2}\,\beta\delta\,x_3', \\
y_2' &= \sqrt{2}\,\alpha\beta\,x_1' + \alpha^2\,x_2' + \beta^2\,x_3', \\
y_3' &= \sqrt{2}\,\gamma\delta\,x_1' + \gamma^2\,x_2' + \delta^2\,x_3'.
\end{aligned}\]

Also lautet die Substitution $A'$:
\Weq{e-2-49-12}{12}{A' = \begin{pmatrix}
\alpha\delta + \beta\gamma, & \sqrt{2}\,\alpha\gamma, & \sqrt{2}\,\beta\delta \\
\sqrt{2}\,\alpha\beta, & \alpha^2, & \beta^2 \\
\sqrt{2}\,\gamma\delta, & \gamma^2, & \delta^2
\end{pmatrix}.}

Durch diese Substitution ist die Bedingung \Go{\Here-e-2-49-7}{(7)} noch nicht völlig
befriedigt, sondern es folgt nur, dass die rechte und linke Seite
sich durch einen constanten Factor unterscheiden, der von den
Coëfficienten $\alpha, \beta, \gamma, \delta$ abhängt. Nun ist
aber der Coëfficient von $x_1'^2$ in der Verbindung
$y_1'^2 - 2\,y_2'\,y_3'$:
\[(\alpha\delta + \beta\gamma)^2 - 4\,\alpha\delta\beta\gamma = (\alpha\delta - \beta\gamma)^2,\]
\NFolio{2}{191}und wir müssen also die Determinante $\alpha\delta - \beta\gamma = \pm 1$
setzen. Berechnet man die Determinante $|A'|$, so ergiebt sich
dafür $(\alpha\delta - \beta\gamma)^3$, so dass also, wenn wir nur
die eigentlichen orthogonalen Substitutionen berücksichtigen,
\Weq{e-2-49-13}{13}{\alpha\delta - \beta\gamma = 1}
setzen müssen, während
\Weq{e-2-49-14}{14}{\alpha\delta - \beta\gamma = -1}
den uneigentlichen orthogonalen Substitutionen entspricht.
Dadurch ist die Substitution $A'$ völlig bestimmt, und ist
zurückgeführt auf die binäre Substitution
\Weq{}{15}{(\eta_1, \eta_2) = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} (\xi_1, \xi_2),\quad \alpha\delta - \beta\gamma = \pm 1,}
oder, wenn $\eta_1 : \eta_2 = \eta$, $\xi_1 : \xi_2 = \xi$ gesetzt
wird, auf die lineare gebrochene Substitution
\Weq{e-2-49-16}{16}{\eta = \dfrac{\alpha\xi + \beta}{\gamma\xi + \delta}.}

Hierzu ist aber nun noch Folgendes zu bemerken. Die beiden
Substitutionen $A, A'$ sind Transformationen von einander, und
entsprechen sich also gegenseitig eindeutig.

Durch $A'$ sind aber die Zahlen $\alpha, \beta, \gamma, \delta$
nur bis auf das gemeinsame Vorzeichen bestimmt. Wenn wir also die
lineare Substitution
\Weq{e-2-49-17}{17}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
mit einer der beiden Bedingungen \Go{\Here-e-2-49-13}{(13)} und \Go{\Here-e-2-49-14}{(14)} betrachten, so ist
zwar hierdurch die Substitution $A'$ und daher auch $A$ eindeutig
bestimmt; aber umgekehrt entsprechen jedem $A'$ zwei
Substitutionen der Form \Go{\Here-e-2-49-17}{(17)}:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}
\quad\text{und}\quad
\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}.\]

Wir erhalten aber wieder ein eindeutiges Entsprechen, wenn wir
diese beiden Substitutionen zu einem gemeinsamen Begriffe, den
wir mit $A''$ bezeichnen, zusammenfassen.

Was nun endlich die Substitution \Go{\Here-e-2-49-16}{(16)} betrifft, die wir mit
\Weq{}{18}{A''' = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
bezeichnen, und nach \Go{\Here-s-2-38}{\S.\,38} als Substitution der Verhältnisse
auffassen, so können wir einen gemeinsamen Factor von
$\alpha, \beta, \gamma, \delta$
\NFolio{2}{192}so bestimmen, dass sowohl die Bedingung \Go{\Here-e-2-49-13}{(13)} als \Go{\Here-e-2-49-14}{(14)} befriedigt
wird.
Demnach bekommen wir aus jeder Substitution $A'''$ zwei
orthogonale Substitutionen $A$, von denen die eine eigentlich, die
andere uneigentlich ist.

Die drei Substitutionen
\Weq{e-2-49-19}{19}{A,\ A',\ A''}
entsprechen sich also hiernach gegenseitig eindeutig, die Substitutionen
\Weq{}{20}{A,\ A',\ A'''}
aber nur dann, wenn wir noch die Forderung stellen, dass $A$
eine eigentliche orthogonale Substitution sein soll.

Ist nun
\Weq{}{21}{B,\ B',\ B''}
ein zweites System von Substitutionen der Form \Go{\Here-e-2-49-19}{(19)}, so sind
auch $AB$, $A'B'$ zwei einander entsprechende Substitutionen, wie
unmittelbar aus der Bedeutung der $A'$ als transformirte Substitution
der $A$ hervorgeht. Es ist aber noch nachzuweisen,
dass auch
\Weq{}{22}{AB,\ A'B',\ A''B''}
ein zusammengehöriges System von der Form \Go{\Here-e-2-49-19}{(19)} ist, dass also
die Gruppen der $A, A', A''$ isomorph sind. Daraus ergiebt sich
dann von selbst aus der Beziehung, in der $A''$ und $A'''$ zu einander
stehen, dass (bei Beschränkung auf eigentlich orthogonale
Substitutionen $A$) auch die Gruppe der $A'''$ damit isomorph ist.

Setzen wir, um dies zu beweisen:
\Weq{}{23}{(\eta_1,\eta_2) = A''(\xi_1,\xi_2),\quad (\xi_1,\xi_2) = B''(\zeta_1,\zeta_2),}
so folgt
\Weq{}{24}{(\eta_1,\eta_2) = A''B''(\zeta_1,\zeta_2).}

Aus $A''$, $B''$, $A''B''$ leiten wir nun nach \Go{\Here-e-2-49-12}{(12)} drei ternäre
Substitutionen $A'$, $B'$, $C'$ her. So erhalten wir nach \Go{\Here-e-2-49-8}{(8)}:
\Weq{e-2-49-25}{25}{\begin{aligned}
(\sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2) &= A'(\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2)\\
(\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2) &= B'(\sqrt{2}\,\zeta_1\zeta_2,\ \zeta_1^2,\ \zeta_2^2)\\
(\sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2) &= C'(\sqrt{2}\,\zeta_1\zeta_2,\ \zeta_1^2,\ \zeta_2^2).
\end{aligned}}

Diese Formeln sind in Bezug auf $\zeta_1, \zeta_2$ identisch, und sie
müssen also richtig bleiben, wenn $\sqrt{2}\,\zeta_1\zeta_2,\Br  \zeta_1^2,\Br  \zeta_2^2$ durch drei
\NFolio{2}{193}unabhängige Variable $z_1', z_2', z_3'$ ersetzt werden. Bezeichnen wir
die Ausdrücke, die sich dadurch für
\[\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2;\quad \sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2\]
ergeben, mit
\[x_1', x_2', x_3';\quad y_1', y_2', y_3',\]
so ergeben die Formeln \Go{\Here-e-2-49-25}{(25)}:
\Weq{}{26}{\begin{aligned}
(y_1', y_2', y_3') &= A'(x_1', x_2', x_3')\\
(x_1', x_2', x_3') &= B'(z_1', z_2', z_3')\\
(y_1', y_2', y_3') &= C'(z_1', z_2', z_3'),
\end{aligned}}
d.\,h. es ist
\[C' = A'B',\]
w.\,z.\,b.\,w.

\WSec{2}{50}{Realitätsbedingungen.}{Realitätsbedingungen.}
Es bleibt uns noch eine Frage zu beantworten. Bisher haben
wir nirgends auf die Realität der Coëfficienten Rücksicht genommen.
Wenn aber irgend welche geometrische Anwendung
gemacht werden soll, so ist es nöthig, dass die orthogonale Substitution
$A$ reell sei. Es ist also noch zu untersuchen, welchen
Bedingungen die Substitutionscoëfficienten $\alpha, \beta, \gamma, \delta$ in $A''$ zu
unterwerfen sind, damit die Coëfficienten von $A$ reell werden.

Um diese Frage zu entscheiden, bilden wir nach \Go{\Here-e-2-49-3}{\S.\,49, (3)}, \Go{\Here-e-2-49-12}{(12)}
die Zusammensetzung
\[A = LA'L^{-1},\]
und erhalten:
\Weq{e-2-50-1}{1}{A = \left\{
\begin{array}{ccc}
\alpha\delta+\beta\gamma, & i(\alpha\gamma+\beta\delta), & \alpha\gamma-\beta\delta\\[4pt]
-i(\alpha\beta+\gamma\delta), & \dfrac{\alpha^2+\beta^2+\gamma^2+\delta^2}{2}, & i\,\dfrac{-\alpha^2+\beta^2-\gamma^2+\delta^2}{2}\\[8pt]
\alpha\beta-\gamma\delta, & i\,\dfrac{\alpha^2+\beta^2-\gamma^2-\delta^2}{2}, & \dfrac{\alpha^2-\beta^2-\gamma^2+\delta^2}{2}
\end{array}
\right\}.}

Die Coëfficienten dieser Substitution sollen also reell sein,
und ausserdem
\Weq{e-2-50-2}{2}{\alpha\delta - \beta\gamma = \pm 1.}

Wenn von den vier Coëfficienten $\alpha, \beta, \gamma, \delta$ einer verschwindet,
so muss auch noch ein zweiter verschwinden. Denn wenn z.\,B.
$\beta = 0$ ist, so muss $i\alpha\gamma$ und $\alpha\gamma$ reell sein. Dies ist aber mit \Go{\Here-e-2-50-2}{(2)}
\NFolio{2}{194}nur verträglich, wenn $\gamma = 0$ ist. Ebenso können $\alpha$ und $\delta$ nur
zugleich verschwinden.

Ist nun $\beta$ und $\gamma = 0$, so müssen $\alpha^2 + \delta^2$ und $i(\alpha^2 - \delta^2)$
reell sein, also $\alpha^2$ und $\delta^2$ conjugirt imaginär, und wegen \Go{\Here-e-2-50-2}{(2)} ihr
Product $= 1$. Je nachdem also in \Go{\Here-e-2-50-2}{(2)} das obere oder untere
Zeichen gilt, müssen $\alpha, \pm\delta$ conjugirt imaginär sein. Ebenso ergiebt
sich, dass, wenn $\alpha$ und $\delta = 0$ sind, $\beta$ und $\mp\gamma$ conjugirt
imaginär sein müssen.

Nehmen wir also jetzt an, dass keine der vier Zahlen $\alpha, \beta, \gamma, \delta$
verschwinde. Dann müssen, damit die Grössen
\[\begin{aligned}
&\alpha\delta+\beta\gamma,\quad i(\alpha\gamma+\beta\delta),\quad -i(\alpha\beta+\gamma\delta)\\
&\alpha\delta-\beta\gamma,\quad \alpha\gamma-\beta\delta,\quad \alpha\beta-\gamma\delta
\end{aligned}\]
reell sein können,
\[\begin{aligned}
&\alpha\delta \text{ und } \beta\gamma \text{ reell,}\\
&\alpha\gamma \text{ conjugirt imaginär mit } -\beta\delta,\\
&\alpha\beta \quad \text{\dito}\quad \text{\dito}\quad \text{\dito}\quad -\gamma\delta
\end{aligned}\]
sein, und danach ist auch
\[\alpha^2 = \frac{\alpha\gamma \cdot \alpha\beta}{\beta\gamma} \text{ conjugirt imaginär mit } \delta^2 = \frac{\beta\delta \cdot \gamma\delta}{\beta\gamma}\]
und
\[\beta^2 = \frac{\alpha\beta \cdot \delta\beta}{\alpha\delta} \quad \text{\dito}\quad \text{\dito}\quad \text{\dito}\quad \gamma^2 = \frac{\gamma\delta \cdot \alpha\gamma}{\alpha\delta};\]
also muss $\alpha$ conjugirt mit $\pm\delta$, $\beta$ conjugirt mit $\mp\gamma$ sein. Dass
beide Male das gleiche Zeichen stehe, widerspricht der Forderung,
dass $\alpha\gamma$ und $-\beta\delta$ conjugirt sein sollen. Da das Product
zweier conjugirt imaginärer Grössen stets positiv ist, so gelten
die oberen oder die unteren Zeichen, je nachdem in \Go{\Here-e-2-50-2}{(2)} das
obere oder das untere Zeichen steht, d.\,h. je nachdem $A$ eigentlich
oder uneigentlich orthogonal ist. Wir kommen also zu
folgendem allgemeinen Resultate, in dem auch die speciellen
Fälle von verschwindenden $\alpha, \beta, \gamma, \delta$ mit enthalten sind:

\emph{Die nothwendige und hinreichende Bedingung
dafür, dass die orthogonale Substitution \Go{\Here-e-2-50-1}{(1)}, \Go{\Here-e-2-50-2}{(2)} reell
sei, besteht darin, dass $\alpha, \pm\delta$ und $\beta, \mp\gamma$ zwei conjugirt
imaginäre Paare bilden, worin die oberen Zeichen bei
den eigentlich, die unteren bei den uneigentlich
orthogonalen Substitutionen gelten.}

\NextFolio{2}{195}\WSec{2}{51}{Endliche Gruppen linearer gebrochener Substitutionen. Pole der Gruppen.}{Endliche Gruppen linearer gebrochener Substitutionen. Pole der Gruppen.}
Aus den bisherigen Entwickelungen ergiebt sich, dass, wenn
alle endlichen Gruppen linearer gebrochener Substitutionen gefunden
sind, daraus ohne Weiteres alle endlichen Gruppen
eigentlich orthogonaler ternärer Substitutionen und alle endlichen
Gruppen binärer linearer Substitutionen mit der Determinante
 1 gefunden werden können.

Ausserdem giebt es noch endliche Gruppen, die neben den
eigentlichen auch uneigentlich orthogonale Substitutionen enthalten.

Diese Gruppen, auf die wir später zurückkommen, können
nicht aus den Gruppen linearer gebrochener Substitutionen allein
abgeleitet werden, weil sich bei den gebrochenen Substitutionen
der Unterschied zwischen eigentlich und uneigentlich orthogonalen
Substitutionen verwischt.

Wir suchen also jetzt zunächst \emph{alle endlichen Gruppen
linearer gebrochener Substitutionen} zu ermitteln\footnote{Ueber die Theorie dieser Gruppen ist besonders zu vergleichen:
Gordan, Ueber endliche Gruppen linearer Transformationen einer
Veränderlichen. Mathematische Annalen, Bd.~XII, S.~23 (1877);
Klein, Vorlesungen über das Ikosaëder (Leipzig 1884).}.

Wir bezeichnen mit $G$ eine solche Gruppe vom Grade $n$,
und mit
\Weq{e-2-51-1}{1}{x,\ \Theta_1(x),\ \Theta_2(x),\ \ldots,\ \Theta_{n-1}(x)}
ihre Elemente, worin die $\Theta$ Symbole für lineare Functionen
\Weq{e-2-51-2}{2}{\Theta(x) = \frac{\alpha x + \beta}{\gamma x + \delta}}
sind, die auch mit
\Weq{}{3}{\Theta = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}}
bezeichnet werden.

Aus jeder Gruppe von der Form \Go{\Here-e-2-51-1}{(1)} können wir nach \Go{\Here-s-2-37}{\S.\,37}
eine ganze Schaar isomorpher Gruppen ableiten, wenn wir mit
$L$ eine willkürliche lineare Substitution bezeichnen:
\Weq{e-2-51-4}{4}{1,\ L\Theta_1L^{-1},\ L\Theta_2L^{-1},\ \ldots,\ L\Theta_{n-1}L^{-1},}
\NFolio{2}{196}und wir betrachten unsere Aufgabe als gelöst, wenn von jeder
dieser Schaaren ein Repräsentant bestimmt ist.

Wir werden diese Freiheit später benutzen, um die gefundenen
Gruppen möglichst einfach darzustellen.

Die Determinante
\[\alpha\delta - \beta\gamma = \Delta\]
muss von Null verschieden sein, und wenn es die Einfachheit
verlangt, können wir sie immerhin $= 1$ annehmen, was wir bisweilen
thun werden.

Wir bezeichnen im Sinne der Gruppentheorie die Wiederholung
einer Substitution durch Exponenten: $\Theta, \Theta^2, \Theta^3, \ldots$,
worunter also nicht Potenzen, sondern immer wieder lineare
Substitutionen der Gruppe \Go{\Here-e-2-51-1}{(1)} zu verstehen sind. Die identische
Substitution $x = x$, die als die Einheit der Gruppe anzusehen
ist, wird auch mit $\Theta^0$ oder mit 1 bezeichnet.

Zwei inverse Substitutionen $\Theta, \Theta^{-1}$ können in der Form
dargestellt werden:
\[\Theta = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\Theta^{-1} = \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}.\]

Da die Gruppe nach der Voraussetzung endlich ist, so hat
jedes ihrer Elemente einen bestimmten \emph{Grad}, d.\,h. es giebt für
jedes $\Theta$ eine bestimmte kleinste positive Zahl $t$, für die $\Theta^t = 1$
ist. Diese Zahl $t$ muss ein Theiler von $n$ sein.

Für die Folge ist es von Wichtigkeit, für jede der Substitutionen
der Gruppe (ausgenommen die identische Substitution)
die Werthe der Variablen zu betrachten, die ihren Transformirten
gleich werden, also die Wurzeln der Gleichungen
\Weq{e-2-51-5}{5}{x = \Theta(x).}

Diese Werthe wollen wir die \Example{118}\emph{Pole} der Substitution $\Theta$
nennen.

Die Gleichung \Go{\Here-e-2-51-5}{(5)} ist quadratisch und nimmt, wenn man
für $\Theta$ den Ausdruck \Go{\Here-e-2-51-2}{(2)} einsetzt, die Form an:
\Weq{e-2-51-6}{6}{\gamma x^2 + (\delta - \alpha) x - \beta = 0.}

Diese Gleichung hat zwei Wurzeln, die nur dann einander
gleich sind, wenn
\Weq{e-2-51-7}{7}{(\delta - \alpha)^2 + 4\beta\gamma = 0}
oder
\Weq{e-2-51-8}{8}{(\alpha + \delta)^2 = 4\Delta}
\NFolio{2}{197}ist. Es ist leicht einzusehen, dass dieser Fall, wenn $\Theta$ einen
endlichen Grad hat, nicht vorkommen kann.

Denn ist zunächst $\beta$ oder $\gamma = 0$, so folgt aus \Go{\Here-e-2-51-7}{(7)}, dass
$\alpha = \delta$ sein muss, und beide können $= 1$ angenommen werden.

Wenn nun $\Theta$ eine der beiden Substitutionen
\[\begin{pmatrix} 1, & 0 \\ \gamma, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\]
ist, so ist für jedes $\lambda$:
\[\Theta^\lambda = \begin{pmatrix} 1, & 0 \\ \lambda\gamma, & 1 \end{pmatrix} \text{ oder } \begin{pmatrix} 1, & \lambda\beta \\ 0, & 1 \end{pmatrix},\]
wie man leicht durch vollständige Induction findet. Es kann
also, da $\beta$ und $\gamma$ nicht zugleich Null sein können, wenn $\Theta$ nicht
die identische Substitution ist, $\Theta^\lambda$ für kein positives $\lambda$ gleich 1
werden, wie es doch sein müsste, wenn $\lambda$ gleich dem Grade von
$\Theta$ wäre.

Ist aber $\beta$ von Null verschieden, so setzen wir, indem wir
jetzt $\Delta = 1$ und nach \Go{\Here-e-2-51-8}{(8)} $\alpha + \delta = 2$ annehmen,
\[L = \begin{pmatrix} \beta, & 0 \\ 1-\alpha, & \beta^{-1} \end{pmatrix},\]
und erhalten
\[\begin{aligned}
L^{-1}\Theta L &= \begin{pmatrix} \beta^{-1}, & 0 \\ \alpha-1, & \beta \end{pmatrix} \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \beta, & 0 \\ 1-\alpha, & \beta^{-1} \end{pmatrix} \\
&= \begin{pmatrix} 1, & \beta^{-1} \\ 0, & 1 \end{pmatrix},
\end{aligned}\]
also
\[\Theta = L \begin{pmatrix} 1, & \beta^{-1} \\ 0, & 1 \end{pmatrix} L^{-1},\]
und daraus
\[\Theta^\lambda = L \begin{pmatrix} 1, & \lambda\beta^{-1} \\ 0, & 1 \end{pmatrix} L^{-1},\]
was wieder für kein positives $\lambda$ gleich 1 werden kann. Wir
haben daher den Satz:

1. \emph{Jede der $n-1$ nicht identischen Substitutionen
einer Gruppe $n^{\text{ten}}$ Grades hat zwei von einander
verschiedene Pole.}

Jede nicht identische Substitution der Gruppe $G$ giebt uns
also zwei Pole. Es kann aber ein und derselbe Werth bei
mehreren verschiedenen Substitutionen als Pol auftreten. Zählen
wir einen dieser Werthe $h$ mal, wenn er in $h$ Substitutionen der
Gruppe als Pol vorkommt, so ergiebt sich die Anzahl der Pole
\NFolio{2}{198}gleich $2n-2$. Diese Werthe sollen die \emph{Pole der Gruppe}
heissen. Die genaue Abzählung dieser Pole giebt uns die
wichtigsten Aufschlüsse über Zahl und Beschaffenheit der
möglichen endlichen Gruppen.

Wenn die Substitutionscoëfficienten $\beta, \gamma$ gleich Null sind, so
ist $\Theta$ eine multiplicative Substitution
\[\begin{pmatrix} \alpha, & 0 \\ 0, & \delta \end{pmatrix}.\]

Damit diese Substitution von endlichem Grade sein kann,
muss der Quotient $\alpha : \delta = \varepsilon$ eine \emph{Einheitswurzel sein,
deren Grad ein Theiler von $n$ ist}. Als Pole dieser Substitution
hat man $x = 0$ und $x = \infty$ anzusehen, die der Bedingung
\[x = \varepsilon x\]
genügen.

Nach \Go{\Here-e-2-51-4}{(4)} kann man aus $G$ eine isomorphe Gruppe
\[L G L^{-1} = G'\]
ableiten, wenn für $L$ eine beliebige lineare Substitution
\[L = \begin{pmatrix} A, & B \\ C, & D \end{pmatrix}\]
genommen wird. Die Pole dieser Gruppe erhält man, wenn
man auf die Pole von $G$ die Substitution $L$ anwendet. Wenn also
$a$ einer der Pole von $G$ ist, so ist
\[a' = \frac{Aa + B}{Ca + D}\]
der entsprechende Pol von $G'$.

Man kann die Substitutionscoëfficienten $A, B, C, D$ so bestimmen,
dass drei der Pole von $G'$ vorgeschriebene Werthe erhalten.
Um z.\,B. den Polen $a, b, c$ von $G$ die Pole $0, \infty, 1$ von $G'$
entsprechen zu lassen, setze man
\[L(x) = \frac{c-b}{c-a} \, \frac{x-a}{x-b}.\]

Wenn $a$ und $b$ die Pole einer und derselben Substitution $\Theta$
von $G$ sind, so ist also die entsprechende Substitution von $G'$
multiplicativ.

Wir erhalten hieraus den Satz:

2. \emph{Zu jeder Gruppe linearer Substitutionen kann
man eine transformirte Gruppe finden, in der einer
beliebigen der gegebenen Substitutionen,}
\NFolio{2}{199}\emph{nur nicht gerade der identischen, eine Multiplication
entspricht. Die transformirende Substitution $L$ ist dadurch
selbst bis auf eine Multiplication bestimmt.}

\WSec{2}{52}{Die verschiedenen Arten möglicher Gruppen.}{Die verschiedenen Arten möglicher Gruppen.}
Es sei $a$ einer der Pole der Gruppe $G$, und wir wollen
annehmen, es gebe $\nu - 1$ und nicht mehr Elemente in $G$,
$\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_{\nu-1}$, so dass
\Weq{e-2-52-1}{1}{a = \Theta_1(a) = \Theta_2(a) \cdots = \Theta_{\nu-1}(a)}
ist. Ein solcher Pol soll ein $\nu$-\emph{zähliger Pol} heissen. Es ist
nun zunächst klar, dass die Elemente
\Weq{e-2-52-2}{2}{1, \Theta_1, \Theta_2, \ldots, \Theta_{\nu-1}}
für sich eine Gruppe, und zwar einen Theiler von $G$ bilden;
denn aus
\[a = \Theta_1(a), \quad a = \Theta_2(a)\]
folgt, wenn man auf der rechten Seite der zweiten Gleichung
$a$ durch das ihm gleiche $\Theta_1(a)$ ersetzt:
\[a = \Theta_2 \Theta_1(a).\]

\emph{Es muss also $\nu$ ein Theiler von $n$ sein}:
\Weq{}{3}{n = \nu\mu.}

Wir bezeichnen die Gruppe \Go{\Here-e-2-52-2}{(2)} mit $Q$.

Es lässt sich beweisen, dass diese Gruppe cyklisch sein
muss, also aus den Wiederholungen eines ihrer Elemente
besteht.

Denn wenn wir durch Transformation nach dem Satze 2.
$a$ nach unendlich werfen, so erhalten die Substitutionen \Go{\Here-e-2-52-2}{(2)} die
Form:
\[x, \; \varepsilon_1 x + c_1, \; \varepsilon_2 x + c_2, \ldots, \varepsilon_{\nu-1} x + c_{\nu-1},\]
und die Composition von zweien unter ihnen giebt:
\[\begin{aligned}
\Theta_1 \Theta_2 &= \varepsilon_1 \varepsilon_2 x + (c_2 \varepsilon_1 + c_1) \\
\Theta^\lambda &= \varepsilon^\lambda x + c(\varepsilon^{\lambda-1} + \varepsilon^{\lambda-2} + \cdots + 1) \\
\Theta^{-1} &= \varepsilon^{-1} x - c \varepsilon^{-1}.
\end{aligned}\]

Daraus schliesst man, dass alle $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ Einheitswurzeln
vom Grade $\nu$ sein müssen. Ausserdem können nicht zwei
der $\varepsilon$ einander gleich sein. Denn wäre z.\,B. $\varepsilon_1 = \varepsilon_2$, so wäre
\[\Theta_1 \Theta_2^{-1} = x + (c_1 - c_2).\]

\NFolio{2}{200}Diese Substitution muss in $G$ vorkommen und nach dem Satze 1. muss $c_1 = c_2$, also $\Theta_1$ mit $\Theta_2$ identisch sein. Die Zahlen $1,\Br  \varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ müssen also zusammen alle $\nu^{\text{ten}}$ Einheitswurzeln enthalten, und also mit den Potenzen einer primitiven unter ihnen übereinstimmen. Da andererseits alle Potenzen von einer der Grössen $\Theta$ in der Gruppe \Go{\Here-e-2-52-1}{(1)} vorkommen\Sic{2x232} müssen, so wird, wenn das in $\Theta$ vorkommende $\varepsilon$ eine primitive $\nu^{\text{te}}$ Einheitswurzel ist, die ganze Gruppe \Go{\Here-e-2-52-1}{(1)} durch die Potenzen von $\Theta$ erschöpft.
Also besteht diese Gruppe $Q$ aus den Elementen
\Weq{e-2-52-4}{4}{1, \Theta, \Theta^2, \ldots, \Theta^{\nu-1}.}

Nehmen wir (nach dem Satze 2.) $\Theta$ als multiplicative Substitution an, so ist 0 der zweite Pol von $\Theta$ und zugleich der zweite Pol der sämmtlichen Substitutionen \Go{\Here-e-2-52-4}{(4)}. Es ist daher dieser Pol gleichfalls ein mindestens \emph{$\nu$-zähliger}. Da aber beide Pole von $\Theta$ in dieser Betrachtung vertauscht werden können, so erhalten wir die Sätze:

3. \emph{Ein $\nu$-zähliger Pol bestimmt eine in $G$ enthaltene cyklische Gruppe $Q$ vom $\nu^{\text{ten}}$ Grade.}

4. \emph{Die beiden Pole irgend einer Substitution $\Theta$ der Gruppe $G$ sind gleichzählige Pole und sind die beiden einzigen Pole der Gruppe $Q$.}

Nach \Go{\Here-s-2-2}{\S.\,2} lassen sich $\mu - 1$ Elemente
\Weq{}{5}{\psi_1, \psi_2, \ldots, \psi_{\mu-1}}
in $G$ so auswählen, dass $\psi_1 Q,\Br  \psi_2 Q,\Br  \ldots,\Br  \psi_{\mu-1} Q$ die Nebengruppen zu $Q$ sind, und dass also
\Weq{e-2-52-6}{6}{G = Q + \psi_1 Q + \psi_2 Q + \cdots + \psi_{\mu-1} Q}
wird. Wir setzen nun
\Weq{}{7}{a_1 = \psi_1(a), a_2 = \psi_2(a), \ldots, a_{\mu-1} = \psi_{\mu-1}(a).}

Die Grössen $a_1, a_2, \ldots, a_{\mu-1}$ sind nicht nur alle von $a$, sondern auch unter einander verschieden. Denn wäre etwa
\[\psi_1(a) = \psi_2(a),\]
so würde folgen:
\[a = \psi_1^{-1}\psi_1(a) = \psi_1^{-1}\psi_2(a),\]
und $\psi_1^{-1}\psi_2$ wäre in $Q$ enthalten, also $\psi_2$ in $\psi_1 Q$, was gegen die Voraussetzung ist. Es ist nun leicht nachzuweisen, dass diese Werthe $a_1, a_2, \ldots, a_{\mu-1}$ sämmtlich $\nu$-zählige Pole der Gruppe sind. Es genügt, dies für $a_1$ zu zeigen.

\NFolio{2}{201}Wir nehmen irgend eine der Gleichungen \Go{\Here-e-2-52-1}{(1)}
\Weq{}{8}{a = \Theta(a)}
und setzen in der Gleichung
\Weq{e-2-52-9}{9}{a_1 = \psi_1(a)}
für $a$ den ihm gleichen Werth $\Theta(a)$. So erhalten wir
\Weq{e-2-52-10}{10}{a_1 = \psi_1 \Theta(a).}

Nach \Go{\Here-e-2-52-9}{(9)} ist aber $a = \psi_1^{-1}(a_1)$, und folglich ergiebt sich aus \Go{\Here-e-2-52-10}{(10)}:
\Weq{}{11}{a_1 = \psi_1 \Theta \psi_1^{-1}(a_1).}

Daraus ersieht man, da wir $\nu - 1$ verschiedene Substitutionen $\Theta$ haben, dass $a_1$ ein $\nu$-zähliger Pol ist und zwar zu der mit $Q$ conjugirten Gruppe $\psi_1 Q \psi_1^{-1}$ gehörig. Aus diesem Grunde nennen wir
\Weq{e-2-52-12}{12}{a, a_1, a_2, \ldots, a_{\mu-1}}
\emph{ein System conjugirter $\nu$-zähliger Pole von $G$.}

Eine beliebige Substitution $\chi$ von $G$ kann nach \Go{\Here-e-2-52-6}{(6)} immer in die Form $\psi_i \Theta$ gebracht werden, so dass $\Theta$ zu $Q$ gehört, und daraus folgt, dass $\chi(a) = \psi_i \Theta(a) = a_i$ ist, und ebenso, wenn man $\psi_i \Theta \psi_k = \psi_h \Theta'$ setzt, so dass auch $\Theta'$ zu $Q$ gehört:
\[\chi(a_k) = \psi_i \Theta \psi_k(a) = \psi_h \Theta'(a) = a_h.\]

Da ferner zwei Grössen $\chi(a_h), \chi(a_k)$ nur dann einander gleich sein können, wenn $a_h = a_k$ ist, so folgt der Satz:

5. \emph{Die beiden Reihen}
\[a, \quad a_1, \quad a_2, \quad \ldots, \quad a_{\mu-1}\]
\[\Tight \chi(a), \quad \chi(a_1), \quad \chi(a_2), \quad \ldots, \quad \chi(a_{\mu-1})\]
\emph{stimmen, welche Substitution aus $G$ auch für $\chi$ genommen werden mag, abgesehen von der Reihenfolge, mit einander überein}.

Ist dann $b$ ein in dem Systeme \Go{\Here-e-2-52-12}{(12)} nicht enthaltener Pol, so kann auch $\chi(b)$ nicht in \Go{\Here-e-2-52-12}{(12)} vorkommen, und daraus ergiebt sich, dass zwei Systeme conjugirter Pole, wenn sie nicht ganz identisch sind, keinen Pol gemein haben.

Hiernach können wir die sämmtlichen Pole der Gruppe $G$ in Systeme conjugirter Pole anordnen, und wir erhalten nach \Go{\Here-s-2-51}{\S.\,51} ihre Gesammtzahl $2n - 2$, wenn wir jeden $\nu$-zähligen Pol $(\nu - 1)$mal mitrechnen.

\NFolio{2}{202}Diese Bemerkung giebt uns eine wesentliche Begrenzung der Zahlen $\nu$. Es ist nämlich danach:
\Weq{e-2-52-13}{13}{2n - 2 = \mu(\nu - 1) + \mu'(\nu' - 1) + \mu''(\nu'' - 1) + \cdots}
oder, wenn wir mit $h$ die Anzahl der Systeme conjugirter Pole bezeichnen, und $n = \mu \nu = \mu' \nu' = \cdots$ setzen:
\Weq{e-2-52-14}{14}{2n - 2 = nh - \mu - \mu' - \mu'' - \cdots}

Die Zahlen $\nu, \nu', \nu'' \ldots$ sind mindestens gleich 2, also ist
\[1 \leqq \mu \leqq \frac{n}{2}, \quad 1 \leqq \mu' \leqq \frac{n}{2}, \cdots\]
und daher nach \Go{\Here-e-2-52-14}{(14)}
\[\frac{nh}{2} \leqq 2n - 2 \leqq (n-1)h,\]
oder
\[2 \leqq h \leqq 4 - \frac{4}{n}.\]

Es kann also $h$ nur einen der beiden Werthe 2 oder 3 haben, und wir finden fünf Arten, die Gleichung \Go{\Here-e-2-52-13}{(13)} zu befriedigen.

Wenn zunächst $h = 2$ ist, so folgt aus \Go{\Here-e-2-52-14}{(14)}
\[\mu + \mu' = 2, \quad \mu = \mu' = 1, \quad \nu = \nu' = n.\]
Wir haben also:

I. \emph{Kreistheilungsgruppe} oder \emph{cyklische Gruppe:}
\[\nu = \nu' = n, \quad n \text{ beliebig.}\]
\[\Tight \mu = \mu' = 1,\]

Ist ferner $h = 3$, so folgt aus \Go{\Here-e-2-52-14}{(14)}:
\Weq{e-2-52-15}{15}{\mu + \mu' + \mu'' = n + 2.}

Daraus ist zu schliessen, dass mindestens eine der Zahlen $\nu, \nu', \nu''$ gleich 2 sein muss. Denn wären sie alle $\geqq 3$, so wäre
\[\mu \leqq \frac{n}{3}, \quad \mu' \leqq \frac{n}{3}, \quad \mu'' \leqq \frac{n}{3},\]
also $\mu + \mu' + \mu'' \leqq n$, was mit \Go{\Here-e-2-52-15}{(15)} im Widerspruch steht.

Ist also $\nu = 2$, $\mu = \dfrac{n}{2}$, so folgt aus \Go{\Here-e-2-52-15}{(15)}:
\Weq{e-2-52-16}{16}{\mu' + \mu'' = \frac{n}{2} + 2.}

Wir nehmen zunächst an, dass auch noch $\nu' = 2$ sei. Setzen wir dann $\nu'' = m$, so folgt aus \Go{\Here-e-2-52-16}{(16)}:
\[\mu'' = 2, \quad n = 2m,\]
\NFolio{2}{203}und wir erhalten eine zweite Möglichkeit:

II. Diëdergruppe, $\nu = \nu' = 2,\Br  \nu'' = m,\Br  n = 2m,\Br  m \geqq 2$
\[\mu = \mu' = m, \quad \mu'' = 2.\]

Ist ferner keine der Zahlen $\nu', \nu''$ gleich 2, so muss eine von ihnen gleich 3 sein. Denn sind sie beide $\geqq 4$, so ist
\[\mu' + \mu'' \leqq \frac{n}{2},\]
was mit \Go{\Here-e-2-52-16}{(16)} im Widerspruche steht. Ist also $\nu' = 3$, $\mu' = \dfrac{n}{3}$, so folgt aus \Go{\Here-e-2-52-16}{(16)}:
\Weq{}{17}{\mu'' = \frac{n}{6} + 2, \quad \nu'' = \frac{6n}{n+12},}
woraus folgt, dass $\nu'' < 6$ sein muss, also nur einen der Werthe 3, 4, 5 haben kann.

Danach bekommen wir noch drei mögliche Fälle:

III. \emph{Tetraëdergruppe}: $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 3,\Br  n = 12$
\[\mu = 6, \quad \mu' = 4, \quad \mu'' = 4.\]

IV. \emph{Octaëdergruppe}: $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 4,\Br  n = 24$
\[\mu = 12, \quad \mu' = 8, \quad \mu'' = 6.\]

V. \emph{Ikosaëdergruppe:} $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 5,\Br  n = 60$
\[\mu = 30, \quad \mu' = 20, \quad \mu'' = 12.\]
Hiermit sind alle Möglichkeiten erschöpft.

Es ist freilich noch nicht bewiesen, dass diese Gruppen, die wir einstweilen mit den gebräuchlichen Namen aufgeführt haben, und die wir unter dem gemeinsamen Namen der \Example{119}\emph{Polyëdergruppen} zusammenfassen, wirklich existiren, noch wie gross ihre Mannigfaltigkeit ist. Zu diesem Beweise führen erst die folgenden Betrachtungen.

\WSec{2}{53}{Transformation der Substitutionen von $G$ auf einfache Formen.}{Transformation der Substitutionen von G auf einfache Formen.}
Ehe wir zur definitiven Aufstellung dieser Gruppen gehen, leiten wir einen Satz ab, der die Möglichkeit der vorkommenden Substitutionen noch weiter beschränkt.

\NFolio{2}{204}Ist $a$ ein $\nu$-zähliger Pol der Gruppe $G$ und
\Weq{e-2-53-1}{1}{a = \Theta(a) = \Theta^2(a)\cdots = \Theta^{\nu-1}(a),}
so ist der zweite Pol $a'$ von $\Theta$ nach \Go{\Here-s-2-52}{\S.\,52}, 4. gleichfalls $\nu$-zählig,
und es ist
\Weq{e-2-53-2}{2}{a' = \Theta(a') = \Theta^2(a')\cdots = \Theta^{\nu-1}(a').}

Giebt es nun in der Gruppe $G$ mehr als ein System conjugirter
$\nu$-zähliger Pole, so können $a, a'$ entweder in demselben
oder auch in verschiedenen dieser Systeme vorkommen.

Giebt es aber nur \emph{ein} System $\nu$-zähliger Pole, so muss $a$
und $a'$ in demselben Systeme vorkommen, und es muss also in $G$
eine nicht unter den Potenzen von $\Theta$ enthaltene Substitution $\psi$
existiren, so dass
\Weq{e-2-53-3}{3}{a' = \psi(a)}
ist. Daraus folgt mit Anwendung von \Go{\Here-e-2-53-1}{(1)} und \Go{\Here-e-2-53-2}{(2)}:
\[\psi(a) = \Theta\psi(a), \quad a = \psi^{-1}\Theta\psi(a),\]
woraus zu schliessen ist, dass $\psi^{-1}\Theta\psi$ unter den Potenzen von
$\Theta$ vorkommt, und dass daher nach \Go{\Here-e-2-53-2}{(2)} auch
\[a' = \psi^{-1}\Theta\psi(a'), \quad \psi(a') = \Theta\psi(a')\]
sein muss. Es ist also auch $\psi(a')$ ein Pol von $\Theta$, und weil $\psi(a')$
nicht $= a'$ sein kann, weil sonst $a'$ ein Pol von $\psi$ wäre, was
nicht sein kann, da $\psi$ nicht unter den Potenzen von $\Theta$ vorkommt,
so ist
\Weq{e-2-53-4}{4}{\psi(a') = a.}

Wenn man nun durch Transformation der Gruppe die Pole
$a$ und $a'$ nach $0$ und $\infty$ bringt, so erhält $\Theta$ die Form
\[\Theta(x) = \varepsilon x,\]
worin $\varepsilon$ eine primitive $\nu^{\text{te}}$ Einheitswurzel ist, und $\psi$ muss wegen
\Go{\Here-e-2-53-3}{(3)} und \Go{\Here-e-2-53-4}{(4)} die Form haben:
\[\psi(x) = \frac{c}{x},\]
worin $c$ eine Constante ist. Durch eine abermalige Transformation
der Gruppe kann man der Constanten $c$ jeden beliebigen Werth,
z.\,B. durch Transformation mit der Substitution $x\sqrt{c}$ für $x$, den
Werth $1$ geben. Wir erhalten also folgenden Satz:

1. \emph{Wenn in der Gruppe $G$ nur ein System conjugirter
$\nu$-zähliger Pole vorkommt, so kann man}
\NFolio{2}{205}\emph{die Gruppe so transformiren, dass sie die beiden
Substitutionen}
\[\Theta = \varepsilon x, \quad \psi = \frac{c}{x}\]
\emph{enthält, worin $\varepsilon$ eine primitive $\nu^{\text{te}}$ Einheitswurzel
bedeutet, und $c$ ein beliebig vorgeschriebener
Werth, z.\,B. auch $1$, sein kann.}

Die Voraussetzung dieses Satzes ist bei den in \Go{\Here-s-2-52}{\S.\,52} aufgezählten
Fällen immer für einen der verschiedenen Werthe $\nu$
erfüllt, ausgenommen bei der cyklischen Gruppe und bei der
Diëdergruppe mit $m = 2$.

Endlich beweisen wir noch den folgenden Satz:

2. \emph{Sind $a, a'$ die Pole einer Substitution $\Theta$ von $G$,
so sind die mit $a$ und $a'$ conjugirten Pole}
\[b = \chi(a), \quad b' = \chi(a'),\]
\emph{worin $\chi$ eine beliebige Substitution aus $G$ ist, die
beiden Pole einer und derselben Substitution,
nämlich der Substitution $\chi\Theta\chi^{-1}$.}

Die Richtigkeit ergiebt sich unmittelbar aus dem Anblick
der Gleichungen:
\[\begin{aligned}
a &= \Theta(a), & \chi\Theta\chi^{-1}\chi(a) &= \chi\Theta(a) = \chi(a) \\
a' &= \Theta(a'), & \chi\Theta\chi^{-1}\chi(a') &= \chi\Theta(a') = \chi(a').
\end{aligned}\]

\WSec{2}{54}{Die Grundformen.}{Die Grundformen.}
Um zu der endgültigen Aufstellung aller endlichen Gruppen
$G$ zu gelangen, ist es nothwendig, auf die Invarianten der entsprechenden
binären Substitutionsgruppen näher einzugehen.

Wir müssen daher neben den linearen gebrochenen Substitutionen
\Weq{e-2-54-1}{1}{y = \frac{\alpha x + \beta}{\gamma x + \delta},}
die wir im \Go{\Here-s-2-49}{\S.\,49} mit $A'''$ bezeichnet haben, noch die binären
Substitutionen
\Weq{e-2-54-2}{2}{(y_1, y_2) = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}(x_1, x_2)}
\NFolio{2}{206}betrachten, die dort mit $A''$ bezeichnet waren, und die, wenn man
$y_1 : y_2 = y$, $x_1 : x_2 = x$ setzt, wieder auf die Substitution \Go{\Here-e-2-54-1}{(1)}
führen. In \Go{\Here-e-2-54-2}{(2)} ist immer
\Weq{}{3}{\alpha\delta - \beta\gamma = 1}
vorausgesetzt, aber die beiden Substitutionen
\[\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}, \quad
\begin{pmatrix}-\alpha, & -\beta \\ -\gamma, & -\delta\end{pmatrix}\]
werden als identisch angesehen.

Es kann nicht zu einem Missverständniss führen, wenn wir
beide Arten von Substitutionen übereinstimmend durch ein
Symbol wie
\[\Theta = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}\]
bezeichnen, da ja dann in beiden die Compositionsregel genau
dieselbe ist.

Wenn nun
\Weq{}{4}{a, a_1, a_2, \ldots, a_{\mu-1}}
ein System conjugirter Pole der Gruppe $G$ ist, so ist
\Weq{e-2-54-5}{5}{f(x) = (x-a)(x-a_1)\cdots(x-a_{\mu-1})}
eine ganze Function $\mu^{\text{ten}}$ Grades, deren Wurzeln jene conjugirten
Pole sind. Diese Function $f(x)$ hat folgende Eigenschaft:

Nehmen wir irgend eine Substitution der Gruppe $G$
\[\psi(x) = \frac{\alpha x + \beta}{\gamma x + \delta},\]
so sind die Wurzeln der Function
\Weq{e-2-54-6}{6}{(\gamma x + \delta)^{\mu} f[\psi(x)]}
die Grössen $\psi^{-1}(a),\Br  \psi^{-1}(a_1),\Br  \ldots,\Br  \psi^{-1}(a_{\mu-1})$. Diese aber stimmen,
von der Reihenfolge abgesehen, nach \Go{\Here-s-2-52}{\S.\,52}, 5. mit den
Grössen $a, a_1, a_2, \ldots, a_{\mu-1}$ überein, und folglich können sich die
Gleichungen \Go{\Here-e-2-54-5}{(5)} und \Go{\Here-e-2-54-6}{(6)} nur durch einen constanten Factor
unterscheiden. Wenn wir also
\Weq{}{7}{x_2^{\mu} f\left(\frac{x_1}{x_2}\right) = f(x_1, x_2)}
setzen, so bleibt diese Form $f$, von einem constanten Factor abgesehen,
ungeändert, wenn auf $(x_1, x_2)$ irgend eine Substitution
der Gruppe $G$ angewandt wird.

Nach der Definition \Go{\Here-s-2-40}{\S.\,40}, 2. ist also $f(x_1, x_2)$ eine
\emph{Invariante der Gruppe} $G$, und wir haben den Satz:

\NFolio{2}{207}1. \emph{Jedem Systeme conjugirter Pole der Gruppe $G$
entspricht eine invariante Form, deren Grad
gleich der Anzahl der Pole des Systemes ist, und
deren Wurzeln eben diese Pole sind.}

Wir bezeichnen mit $f_1, f_2, \ldots$ die zu den verschiedenen
Systemen conjugirter Pole gehörigen invarianten Formen, die
von den Graden $\mu, \mu', \ldots$ sind und die wir die \Example{57}Grundformen
der Gruppe nennen wollen.

Ist dann $F(x_1, x_2)$ \emph{irgend} eine invariante Form der
Gruppe $G$ und $f(x, y)$ eine Grundform, und hat $F(x, 1) = 0$
mit $f(x, 1) = 0$ eine gemeinsame Wurzel, so müssen alle Wurzeln
von $f = 0$ zugleich Wurzeln von $F = 0$ sein. Denn
nach Voraussetzung haben die beiden Functionen $F(x, 1)$ und
$F[\psi(x), 1]$ dieselben Wurzeln. Wenn also $F(a, 1) = 0$ ist,
so ist auch $F[\psi(a), 1] = F(a_1, 1) = 0$. Wir haben also den
folgenden Satz:

2. \emph{Hat eine zu $G$ gehörige invariante Form $F(x_1, x_2)$
mit einer der Grundformen $f(x_1, x_2)$ einen Theiler
gemein, so ist $F(x_1, x_2)$ durch $f(x_1, x_2)$ theilbar.}

Ist $F(x_1, x_2)$ eine invariante Form der Gruppe $G$, und $\xi$
eine Wurzel der Gleichung $F(x, 1) = 0$, so sind auch, wenn
$\psi$ die Elemente der Gruppe $G$ durchläuft, die sämmtlichen
$n$ Grössen $\psi(\xi)$ Wurzeln derselben Gleichung. Wenn also der
Grad von $F$ niedriger ist, als der Grad der Gruppe, so können
diese Grössen nicht alle von einander verschieden sein, und es
folgt für irgend zwei von einander verschiedene Substitutionen
$\chi, \psi$ von $G$
\[\chi(\xi) = \psi(\xi)\]
oder
\[\xi = \chi^{-1}\psi(\xi),\]
d.\,h. $\xi$ muss unter den Polen der Gruppe $G$ vorkommen, und
es ist also $F$ nach dem Satze 2. durch eine der Grundformen
theilbar. Da wir auf den Quotienten der Division dieselbe Schlussweise
anwenden können, so folgt:

3. \emph{Eine invariante Form $F$ der Gruppe $G$, deren
Grad niedriger ist, als der Grad der Gruppe,
ist, von einem constanten Factor abgesehen, ein
Product von Potenzen der Grundformen.}

\NFolio{2}{208}Es ist hierbei immer angenommen, dass die Coëfficienten
von $F(x_1, x_2)$ nicht alle gleich Null sind. Wir können also,
wenn wir von dieser Voraussetzung absehen, den Satz 3. auch
so aussprechen:

4. \emph{Ist $F(x_1, x_2)$ eine invariante Form der Gruppe $G$
von niedrigerem Grade als $G$, die sich nicht als
Product aus den Grundformen darstellen lässt,
so muss $F(x_1, x_2)$ identisch verschwinden.}

\UnitStart{c-2-8}{2}{Abschnitt 8. Die Polyëdergruppen.}{Band II, Abschnitt 8}
\NextFolio{2}{209}\ChapterHead{Achter Abschnitt.}{Die Polyëdergruppen.}
\WSec{2}{55}{Die cyklischen Gruppen und die Diëdergruppen.}{Die cyklischen Gruppen und die Diëdergruppen.}
Wir gehen nun dazu über, die allgemeinen Principien zur
wirklichen Bildung der verschiedenen Polyëdergruppen anzuwenden,
zunächst also zu zeigen, dass die in \Go{\Here-s-2-52}{\S.\,52} als möglich
erkannten Arten dieser Gruppen alle existiren.

Bei den cyklischen Gruppen $n^{\text{ten}}$ Grades haben wir nur zwei
Systeme conjugirter Pole, deren jedes nur einen $(n-1)$fachen
Pol enthält. Diese beiden Pole müssen also die gemeinsamen
Pole aller Substitutionen der Gruppe sein und können nach
\Go{\Here-s-2-51}{\S.\,51}, 2. als $0$ und $\infty$ angenommen werden. Wir haben dann
nur die beiden linearen Grundformen
\Weq{}{1}{f_1 = x_1, \quad f_2 = x_2.}

Alle Substitutionen der Gruppe sind multiplicativ, und der
Multiplicator muss eine $n^{\text{te}}$ Einheitswurzel sein. Sie müssen also
die Form haben:
\Weq{}{2}{x, \varepsilon x, \varepsilon^2 x, \ldots, \varepsilon^{n-1} x,}
wenn $\varepsilon$ eine primitive $n^{\text{te}}$ Einheitswurzel ist.

Wir erhalten also in der That für jedes $n$ eine cyklische
Gruppe, die wir mit $C_n$ bezeichnen wollen:
\Weq{}{3}{C_n = \begin{pmatrix} \varepsilon^r, & 0 \\ 0, & 1 \end{pmatrix}, \quad r = 0, 1, \ldots, n-1,}
oder mit der Determinante $1$ geschrieben:
\Weq{}{4}{C_n = \begin{pmatrix} \varepsilon^{\frac{1}{2}r}, & 0 \\ 0, & \varepsilon^{-\frac{1}{2}r} \end{pmatrix}.}

\NFolio{2}{210}Bei der Diëdergruppe vom Grade $n = 2m$, die wir mit $D_m$
bezeichnen wollen, haben wir nach dem vorigen Paragraphen
zwei Systeme\Sic{2x233} von je $m$ conjugirten zweizähligen Polen und ein
System von zwei conjugirten $m$-zähligen Polen. Die letzteren
müssen also nach dem Satze \Go{\Here-s-2-53}{\S.\,53} die Pole einer Substitution
sein. Wenn wir sie mit $0$ und $\infty$ zusammenfallen lassen, so erhalten
wir die Grundform zweiten Grades:
\[f_1 = x_1 x_2.\]

Dies kann aber nur dann eine invariante Form der Gruppe
sein, wenn alle Substitutionen in einer der beiden Formen
\[\begin{pmatrix} \alpha, & 0 \\ 0, & \delta \end{pmatrix}, \quad \begin{pmatrix} 0, & \beta \\ \gamma, & 0 \end{pmatrix}\]
enthalten sind, und hierin müssen $\alpha:\delta$ und $-\beta:\gamma$\Sic{2x234} $m^{\text{te}}$ Einheitswurzeln
sein. Wir bekommen also die Substitutionen der Gruppe,
wenn $\varepsilon$ eine primitive $m^{\text{te}}$ Einheitswurzel ist:
\[x, \varepsilon x, \varepsilon^2 x, \ldots, \varepsilon^{m-1} x\]
\[\Tight \frac{1}{x}, \frac{\varepsilon}{x}, \frac{\varepsilon^2}{x}, \cdots, \frac{\varepsilon^{m-1}}{x},\]
d.\,h.
\Weq{}{5}{D_m = \begin{pmatrix} \varepsilon^r, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 0, & \varepsilon^r \\ 1, & 0 \end{pmatrix},}
oder, mit der Determinante $+1$ dargestellt:
\Weq{}{6}{D_m = \begin{pmatrix} \varepsilon^{\frac{1}{2}r}, & 0 \\ 0, & \varepsilon^{-\frac{1}{2}r} \end{pmatrix}, \begin{pmatrix} 0, & i\varepsilon^{\frac{1}{2}r} \\ i\varepsilon^{-\frac{1}{2}r}, & 0 \end{pmatrix}, \quad r = 0, 1, \ldots, m-1.}

Man sieht sofort, dass diese Substitutionen wirklich eine
Gruppe bilden.

Ausser $0$ und $\infty$ haben wir hier noch die aus den Gleichungen
\[x = \frac{\varepsilon^h}{x}\]
hervorgehenden Pole $\pm \varepsilon^{\frac{1}{2}h}$, aus denen man noch die beiden
Grundformen $m^{\text{ten}}$ Grades
\Weq{}{7}{f_2 = x_1^m + x_2^m, \quad f_3 = x_1^m - x_2^m}
erhält.

Hieraus ersieht man, dass die Diëdergruppen und die cyklischen
Gruppen ganz von einander verschieden sind, da ihre
Grundformen verschiedene Grade haben.

\NFolio{2}{211}Durch Transformation mittelst der Substitution
\[
\]
geht die Diëdergruppe $D_m$ in
\[%
\]
oder in
\[\begin{gathered}
x, \; \varepsilon x, \; \varepsilon^2 x, \; \ldots, \; \varepsilon^{m-1} x\\[4pt]
\dfrac{-1}{x}, \; \dfrac{-\varepsilon}{x}, \; \dfrac{-\varepsilon^2}{x}, \; \cdots, \; \dfrac{-\varepsilon^{m-1}}{x}
\end{gathered}\]
über, und die Grundformen für diese Darstellung sind:
\[f_1 = x_1 x_2, \quad f_2 = x_1^m + i^m x_2^m, \quad f_3 = x_1^m - i^m x_2^m.\]

Die Diëdergruppe $D_m$ enthält als Theiler die cyklische
Gruppe $C_m$, und zwar ist $C_m$ ein \emph{Normaltheiler} von $D_m$.

Durch Transformation mit irgend einer multiplicativen
Substitution
\[%
\]
ändert sich $C_m$ nicht, während die nicht in $C_m$ enthaltenen Substitutionen
von $D_m$ ihre Form ändern; denn es ist:
\[\begin{gathered}
%
.
\end{gathered}\]

Abgesehen von einer solchen multiplicativen Substitution ist
aber die Gruppe $D_m$ durch die darin enthaltene Gruppe $C_m$
vollkommen bestimmt. Denn setzen wir
\[D_m = C_m + \varphi C_m,\]
worin
\[\varphi = %
\]
gesetzt ist, so muss, da $C_m$ Normaltheiler von $D_m$ sein muss,
$\varphi C_m = C_m \varphi$ sein, d.\,h. es muss sich zu jedem Exponenten $r$
ein Exponent $s$, und umgekehrt, bestimmen lassen, so dass
\[%
.\]

Wären $\beta$ und $\gamma = 0$, so wäre $\varphi$ selbst von der Form $\varepsilon x$,
und $\varepsilon$ eine $2m^{\text{te}}$ Einheitswurzel, und $D_m$ wäre also eine cyklische
Gruppe und keine Diëdergruppe. Ist aber $\beta$ oder $\gamma$ von Null
verschieden, so folgt $\varepsilon^s = \varepsilon^{-r}$ und $\alpha = \delta = 0$, also
\[\varphi = %
,\]
was durch eine multiplicative Transformation auf die Form
$%
$ gebracht werden kann.

Unter den Diëdergruppen ist die Gruppe $D_2$ besonders
hervorzuheben, in der drei Systeme von je zwei zweizähligen
Polen vorhanden sind. Sie besteht aus den vier Substitutionen
\[%
\]
und wird die \Example{171}\emph{Vierergruppe} genannt.

\WSec{2}{56}{Die Tetraëdergruppe.}{Die Tetraëdergruppe.}
Bei der Tetraëdergruppe haben wir nach \Go{\Here-s-2-52}{\S.\,52}, III. ein
System von sechs conjugirten zweizähligen Polen. Wir können
also nach \Go{\Here-s-2-53}{\S.\,53} annehmen, dass in der Gruppe die beiden Substitutionen
\[\Theta(x) = -x, \quad \psi(x) = \frac{1}{x}\]
vorkommen, und folglich auch
\[\psi_1(x) = \psi\,\Theta(x) = -\frac{1}{x}.\]

Die beiden Substitutionen $\psi$ und $\psi_1$ geben die Pole $\pm 1$
und $\pm i$, und diese müssen, da $\psi$ und $\psi_1$ vom $2^{\text{ten}}$ Grade sind
und in $G$ überhaupt nur zwei- oder dreizählige Pole vorkommen,
zu den zweizähligen gehören (\Go{\Here-s-2-52}{\S.\,52}, 3.). Die Substitution $\Theta(x)$
giebt die zweizähligen Pole $0, \infty$. Demnach lautet die Gleichung,
von der die zweizähligen Pole abhängen, $x(x^4-1) = 0$ und wir
erhalten die erste Grundform $6^{\text{ten}}$ Grades:
\Weq{e-2-56-1}{1}{f(x_1, x_2) = x_1 x_2 (x_1^4 - x_2^4).}

\NFolio{2}{213}Um die übrigen Substitutionen der Gruppe zu finden, bemerken
wir, dass wir nach dem Theorem \Go{\Here-s-2-53}{\S.\,53}, 2., wenn wir $\pm 1$
für $a, a'$ und $0, \infty$ für $b, b'$ nehmen, auf die Existenz einer Substitution
$\chi$ in $G$ schliessen können, die den Bedingungen genügt
\[\chi(-1) = 0, \quad \chi(+1) = \infty,\]
und dass also $\chi$ die Form haben muss:
\Weq{e-2-56-2}{2}{\chi = \lambda\,\frac{x+1}{x-1},}
wo $\lambda$ ein constanter Factor ist.

Wenn wir in $\chi$ die sechs conjugirten Pole $0, \infty, +1, -1,$
$+i, -i$ einsetzen, so müssen wir dieselben Werthe in einer
anderen Reihenfolge erhalten (\Go{\Here-s-2-52}{\S.\,52}, 5.). Diese Werthe sind aber
\[-\lambda,\ \lambda,\ \infty,\ 0,\ -\lambda i,\ \lambda i.\]

Es muss also $\lambda = \pm 1$ oder $= \pm i$ sein. Der Werth $\pm 1$
ist nicht zulässig, weil sonst
\[\chi(i) = \mp i, \quad \Theta\chi(i) = \pm i,\]
und also $\pm i$ die Pole von $\chi$ oder von $\Theta\chi$ wären, während sie
doch nur zweizählig und die Pole von $\Theta\psi$ sind. Es muss also
$\lambda = \pm i$ sein, und wir können ohne Beschränkung der Allgemeinheit
das obere Zeichen nehmen, denn das untere Zeichen
entspricht dann der Substitution $\Theta\chi$. Es ist daher
\[\chi(x) = i\,\frac{x+1}{x-1}.\]

Daraus erhält man
\[\chi^2(x) = \frac{x+i}{x-i}, \quad \chi^3(x) = x,\]
und es ergeben sich die 12 Substitutionen:
\Weq{e-2-56-3}{3}{\begin{array}{cccc}
1, & \Theta, & \psi, & \Theta\psi \\
\chi, & \Theta\chi, & \psi\chi, & \Theta\psi\chi \\
\chi^2, & \Theta\chi^2, & \psi\chi^2, & \Theta\psi\chi^2,
\end{array}}
oder
\Weq{e-2-56-4}{4}{\pm x,\ \pm\frac{1}{x},\ \pm i\,\frac{x+1}{x-1},\ \pm i\,\frac{x-1}{x+1},\ \pm\frac{x+i}{x-i},\ \pm\frac{x-i}{x+i}.}

Dass diese Substitutionen wirklich eine Gruppe, die \emph{Tetraëdergruppe},
bilden, von der $\Theta, \psi, \chi$ die erzeugenden Elemente
sind, ergiebt sich aus
\Weq{e-2-56-5}{5}{\chi\Theta = \Theta\psi\chi,\ \chi^2\Theta = \psi\chi^2,\ \psi\Theta = \Theta\psi,\ \chi\psi = \Theta\chi,\ \chi^2\psi = \Theta\psi\chi^2,}
\NFolio{2}{214}die sich mit Rücksicht auf $\Theta^2 = \psi^2 = \chi^3 = 1$ aus den drei
Relationen
\[\psi\Theta = \Theta\psi, \quad \chi\Theta = \Theta\psi\chi, \quad \chi\psi = \Theta\chi\]
ableiten lassen.

Aus \Go{\Here-e-2-56-5}{(5)} geht noch hervor, dass die Vierergruppe
\Weq{}{6}{1,\ \Theta,\ \psi,\ \Theta\psi}
ein \emph{Normaltheiler} der Tetraëdergruppe ist.

Die Substitutionen der Tetraëdergruppe können in jeder der
beiden Formen
\[\chi^\lambda \psi^\mu \Theta^\nu, \quad \Theta^\nu \psi^\mu \chi^\lambda\]
\[\Tight \lambda = 0, 1, 2, \quad \mu = 0, 1, \quad \nu = 0, 1\]
dargestellt werden.

Um die zu den dreizähligen Polen gehörigen beiden Grundformen
vierter Ordnung $\Phi_1, \Phi_2$ zu erhalten, kann man entweder
aus \Go{\Here-e-2-56-5}{(5)} die noch fehlenden Pole\Sic{2x235} berechnen, oder man kann so
verfahren:

Da die Grundformen $\Phi_1, \Phi_2$ die Substitutionen $\Theta$ und $\psi$
gestatten müssen und nicht durch $x_1$ und $x_2$ theilbar sein können,
so können sie nur von folgender Form sein:
\[\begin{aligned}
\Phi_1 &= x_1^4 + m_1 x_1^2 x_2^2 + x_2^4 \\
\Phi_2 &= x_1^4 + m_2 x_1^2 x_2^2 + x_2^4,
\end{aligned}\]
worin $m_1, m_2$ noch zu bestimmende Constanten sind. Bildet man
aber die Hesse'sche Covariante von $\Phi_1$, so erhält man nach
\Go{\Here-s-2-40}{\S.\,40}, 4. eine Invariante der Gruppe:
\[\frac{1}{12}\left[\frac{\partial^2 \Phi_1}{\partial x_1^2}\,\frac{\partial^2 \Phi_1}{\partial x_2^2} - \left(\frac{\partial^2 \Phi_1}{\partial x_1\,\partial x_2}\right)^2\right] = 2m_1(x_1^4+x_2^4) + (12-m_1^2)\,x_1^2 x_2^2.\]

Diese Form kann, da keine anderen Grundformen vierter
Ordnung existiren, nur entweder mit $\Phi_1$ oder mit $\Phi_2$ übereinstimmen
 (von einem constanten Factor abgesehen). Es muss also
\[\frac{12-m_1^2}{2m_1} = m_1 \ \text{oder}\ m_2\]
sein. Die erste Annahme giebt aber $m_1 = \pm 2$. Dann wäre $\Phi_1$
ein Quadrat, was nicht sein kann. Es bleibt also nur:
\[m_1^2 + 2m_1 m_2 = 12,\]
und ebenso aus $\Phi_2$:
\[m_2^2 + 2m_1 m_2 = 12,\]
also
\[m_1 = -m_2 = \pm 2\sqrt{-3},\]
\NFolio{2}{215}und die beiden Grundformen werden:
\Weq{e-2-56-7}{7}{\begin{aligned}
\Phi_1 &= x_1^4 + 2\sqrt{-3}\,x_1^2 x_2^2 + x_2^4 \\
\Phi_2 &= x_1^4 - 2\sqrt{-3}\,x_1^2 x_2^2 + x_2^4.
\end{aligned}}

Zwischen den drei Grundformen $f, \Phi_1, \Phi_2$ kann man eine
Relation herleiten, wenn man $x_1, x_2$ eliminirt. Man findet aus \Go{\Here-e-2-56-7}{(7)}
\[2(x_1^4+x_2^4) = \Phi_1 + \Phi_2\]
\[\Tight 4\sqrt{-3}\,x_1^2 x_2^2 = \Phi_1 - \Phi_2,\]
und aus \Go{\Here-e-2-56-1}{(1)}
\[f^2 = x_1^2 x_2^2 (x_1^4+x_2^4)^2 - 4x_1^6 x_2^6,\]
woraus man leicht berechnet
\Weq{}{8}{12\sqrt{-3}\,f^2 = \Phi_1^3 - \Phi_2^3.}

Die Substitutionen $\Theta, \psi, \chi$ erhalten, wenn sie mit der Determinante
 1 dargestellt werden, den Ausdruck:
\Weq{e-2-56-9}{9}{\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad
\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix},\quad
\begin{pmatrix} \dfrac{1-i}{2}, & \dfrac{1-i}{2} \\[6pt] -\dfrac{1+i}{2}, & \dfrac{1+i}{2} \end{pmatrix},}
woraus nach den im \Go{\Here-s-2-50}{\S.\,50} aufgestellten Bedingungen folgt, dass
die entsprechende Gruppe orthogonaler ternärer Substitutionen
reell ist.

Wendet man die Substitutionen \Go{\Here-e-2-56-9}{(9)} mit der Determinante 1
auf die Grundform $f(x_1, x_2)$ an, so ergiebt eine sehr einfache
Rechnung, \emph{dass die Grundform $f$ eine absolute Invariante}
der binären Gruppe $G$ ist.

Dieselbe Eigenschaft hat auch die Hesse'sche Determinante
von $f$:
\[\begin{aligned}
H &= -\frac{1}{25}\left[f''(x_1,x_1)\,f''(x_2,x_2) - f''(x_1,x_2)^2\right] \\
&= (x_1^4+x_2^4)^2 + 12\,x_1^4 x_2^4,
\end{aligned}\]
die nichts Anderes ist, als das Product der beiden Functionen
$\Phi_1, \Phi_2$; während die Functionen $\Phi_1$ und $\Phi_2$ selbst bei der dritten
der Substitutionen \Go{\Here-e-2-56-9}{(9)} eine dritte Einheitswurzel als Factor
annehmen.

\NextFolio{2}{216}\WSec{2}{57}{Die Octaëdergruppe.}{Die Octaëdergruppe.}
Bei der Octaëdergruppe kommt ein System von sechs conjugirten
vierzähligen Polen vor. Wir haben demnach eine Substitution
$4^{\text{ten}}$ Grades, deren Periode
\[1, \ \Theta, \ \Theta^2, \ \Theta^3, \ \Theta^4 = 1\]
ein Paar dieser conjugirten vierzähligen Pole giebt. Nach \Go{\Here-s-2-53}{\S.\,53}, 1.
können wir in der Gruppe die Substitutionen annehmen:
\Weq{}{1}{\Theta(x) = ix, \quad \psi(x) = \frac{1}{x},}
und es ist
\Weq{e-2-57-2}{2}{\psi^2 = 1, \quad \Theta\psi = \psi\Theta^3, \quad \Theta^2\psi = \psi\Theta^2, \quad \Theta^3\psi = \psi\Theta.}

Die zu dem Systeme der vierzähligen Pole gehörige Grundform
$6^{\text{ten}}$ Grades muss bis auf einen constanten Factor
ungeändert bleiben durch die Substitutionen $\Theta$ und $\psi$, und
sie muss ausserdem den Factor $x_1x_2$ enthalten, also von einer der
beiden Formen sein
\[x_1x_2(x_1^4 - x_2^4), \quad x_1x_2(x_1^4 + x_2^4).\]

Es ist gleichgültig, welche der beiden Annahmen wir verfolgen, da
die eine durch die Substitution $ix_2$ für $x_2$\Sic{2x236}, was dem Uebergange
zu einer transformirten Gruppe entspricht, in die andere übergeht.
Nehmen wir
\Weq{e-2-57-3}{3}{f(x_1, x_2) = x_1x_2(x_1^4 - x_2^4)}
als Grundform $6^{\text{ten}}$ Grades an, so sind die sechs
vierzähligen Pole
\Weq{}{4}{0, \ \infty, \ 1, \ -1, \ i, \ -i.}

Es muss nun nach \Go{\Here-s-2-53}{\S.\,53}, 2. in $G$ eine Substitution $\chi$ geben,
so dass
\[\chi(-1) = 0, \quad \chi(+1) = \infty\]
ist, und wenn man den constanten Factor wie bei der Tetraëdergruppe
bestimmt [\Go{\Here-e-2-56-2}{\S.\,56, (2)}], so findet sich
\Weq{}{5}{\chi(x) = i\,\frac{x+1}{x-1}.}

Hieraus erhalten wir
\[\chi^2(x) = \frac{x+i}{x-i}, \quad \chi^3(x) = x,\]
\NFolio{2}{217}und die Relationen
\Weq{e-2-57-6}{6}{\begin{gathered}\Theta\chi = \chi^2\psi\Theta^3, \quad \Theta^2\chi = \chi\psi, \quad \Theta^3\chi = \chi^2\Theta \\
\psi\chi = \chi\psi\Theta^2, \quad \psi\chi^2 = \chi^2\Theta^2.\end{gathered}}

Diese Relationen in Verbindung mit \Go{\Here-e-2-57-2}{(2)} zeigen, dass die
Substitutionen
\Weq{e-2-57-7}{7}{\chi^{\lambda}\psi^{\mu}\Theta^{\nu}, \quad \lambda = 0, 1, 2; \quad \mu = 0, 1; \quad \nu = 0, 1, 2, 3}
in der That eine Gruppe bilden, weil man mit ihrer Hülfe jede
Substitution der Form
\[\chi^{\lambda}\psi^{\mu}\Theta^{\nu}\chi, \quad \chi^{\lambda}\psi^{\mu}\Theta^{\nu}\psi,\]
und folglich durch Wiederholung auch jede Substitution
\[\chi^{\lambda}\psi^{\mu}\Theta^{\nu}\,\chi^{\lambda'}\psi^{\mu'}\Theta^{\nu'}\]
in die Form \Go{\Here-e-2-57-7}{(7)} bringen kann. Die Gruppe kann explicite in
der Form
\Weq{e-2-57-8}{8}{i^{\nu}x, \quad \frac{i^{\nu}}{x}, \quad i^{\nu}\,\frac{x - i^{\nu'}}{x + i^{\nu'}}, \quad \nu, \nu' = 0, 1, 2, 3}
dargestellt werden und ist vom $24^{\text{sten}}$ Grade. Es ist die
\emph{Octaëdergruppe}.

Die Gruppe hat einen Normaltheiler $12^{\text{ten}}$ Grades, den man
in der Form $\chi^{\lambda}\psi^{\mu}\Theta^{2\nu}$ darstellen kann und der eine
Tetraëdergruppe ist.

Die Darstellung wird in gewisser Beziehung einfacher, wenn
man an Stelle von $\psi$ ein neues Element
\Weq{}{9}{\omega = \psi\Theta = \frac{-i}{x}}
einführt, was ebenso wie $\psi$ von der zweiten Ordnung ist. Dann
kann die Gruppe dargestellt werden durch
\[\chi^{\lambda}\omega^{\mu}\Theta^{\nu},\]
und an Stelle der Relationen \Go{\Here-e-2-57-2}{(2)} und \Go{\Here-e-2-57-6}{(6)} treten die folgenden:
\[\omega\chi = \chi^2\omega, \quad \omega\chi^2 = \chi\omega\]
\Weq{e-2-57-10}{10}{\Tight \begin{gathered}\Theta\chi = \chi^2\omega\Theta^2, \; \Theta^2\chi = \chi\omega\Theta^3, \; \Theta^3\chi = \chi^2\Theta, \; \Theta^2\chi^2 = \chi^2\omega\Theta \\
\Theta\omega = \omega\Theta^3, \quad \Theta^2\omega = \omega\Theta^2, \quad \Theta^3\omega = \omega\Theta.\end{gathered}}

Alle diese Relationen aber ergeben sich als Folgerungen
aus den vieren:
\Weq{e-2-57-11}{11}{\omega\chi = \chi^2\omega, \quad \Theta\omega = \omega\Theta^3, \quad \Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3,}
in Verbindung mit den die Grade ausdrückenden Formeln:
\Weq{}{12}{\chi^3 = 1, \quad \omega^2 = 1, \quad \Theta^4 = 1.}
\NFolio{2}{218}Es folgt nämlich zunächst aus der zweiten der Relationen \Go{\Here-e-2-57-11}{(11)}:
\[\Theta^2\omega = \Theta\omega\Theta^3 = \omega\Theta^2, \quad \Theta^3\omega = \Theta\omega\Theta^2 = \omega\Theta,\]
ferner aus der letzten \Go{\Here-e-2-57-11}{(11)}:
\[\Theta^3\chi = \Theta\chi\omega\Theta^3 = \chi^2\omega\Theta^2\omega\Theta^3 = \chi^2\Theta,\]
und weiter:
\[\omega\chi^2 = \chi^2\omega\chi = \chi\omega,\]
\[\Tight \Theta^2\chi^2 = \chi\omega\Theta^3\chi = \chi\omega\chi^2\Theta = \chi^2\omega\Theta.\]

Wenn wir nun irgend drei Elemente $\chi$, $\omega$, $\Theta$ haben, die
sich nach irgend einer Regel componiren lassen, wenn dabei $\chi$ vom
dritten, $\omega$ vom zweiten, $\Theta$ vom vierten Grade ist, so folgt aus
dem Bestehen der Relationen \Go{\Here-e-2-57-11}{(11)}, dass die Elemente
$\chi^{\lambda}\omega^{\mu}\Theta^{\nu}$ eine Gruppe $24^{\text{sten}}$ Grades bilden, die mit
der Octaëdergruppe isomorph ist. Dazu ist nur noch nachzuweisen,
dass aus diesen Voraussetzungen folgt, dass die 24 Elemente
$\chi^{\lambda}\omega^{\mu}\Theta^{\nu}$ alle von einander verschieden sind. Nehmen wir
an, es sei
\[\chi^{\lambda}\omega^{\mu}\Theta^{\nu} = \chi^{\lambda'}\omega^{\mu'}\Theta^{\nu'},\]
so würde folgen:
\[\chi^{\lambda - \lambda'} = \omega^{\mu'}\Theta^{\nu' - \nu}\omega^{-\mu},\]
und nach \Go{\Here-e-2-57-11}{(11)}:
\[\chi^{\lambda - \lambda'} = \omega^{\mu' - \mu}\Theta^{\pm(\nu - \nu')}.\]

Nun folgt aber aus \Go{\Here-e-2-57-11}{(11)}, dass $\omega\Theta$, $\omega\Theta^2$, $\omega\Theta^3$ vom
zweiten Grade sind, und da $\chi$ vom dritten Grade ist, so kann diese
Beziehung nur stattfinden, wenn $\lambda - \lambda'$ durch 3, $\mu - \mu'$ durch 2 und
$\nu - \nu'$ durch 4 theilbar, also $\chi^{\lambda} = \chi^{\lambda'}$, $\omega^{\mu} = \omega^{\mu'}$, $\Theta^{\nu} = \Theta^{\nu'}$ ist.

Nach der aus \Go{\Here-e-2-57-10}{(10)} folgenden Relation
\[\omega = \chi\Theta\chi\Theta^2\]
können wir $\omega$ aus $\chi$ und $\Theta$ zusammensetzen und daher $\chi$ und
$\Theta$ als \emph{erzeugende Substitutionen} der Gruppe ansehen.

Die noch fehlenden beiden Grundformen achten und zwölften
Grades findet man sehr leicht, wenn man zunächst die Hesse'sche
Covariante von $f$ bildet.

Man erhält so die Grundform achten Grades:
\Weq{}{13}{W = x_1^8 + 14\,x_1^4x_2^4 + x_2^8,}
und wenn man aus $f$ und $W$ die Functionaldeterminante bildet,
die ja wieder eine Covariante von $f$ ist (Bd.~I, \Go{\Here-s-1-59}{\S.\,59}, 60), so
ergiebt sich die Grundform zwölften Grades:
\Weq{}{14}{K = x_1^{12} - 33\,x_1^8x_2^4 - 33\,x_1^4x_2^8 + x_2^{12}.}

\NFolio{2}{219}Die Wurzeln von $f$ entsprechen den sechs Octaëderecken oder
den sechs Würfelflächen; die Wurzeln von $W$ den acht Octaëderflächen
oder Würfelecken, und die Wurzeln von $K$ sowohl beim Octaëder
als beim Würfel den 12 Kanten (vgl. \Go{\Here-s-2-48}{\S.\,48}).

Wenn man die Formen $W$, $K$ so darstellt:
\[W = (x_1^4 + x_2^4)^2 + 12\,x_1^4x_2^4, \quad K = (x_1^4 + x_2^4)^3 - 36\,x_1^4x_2^4(x_1^4 + x_2^4),\]
so lässt sich leicht die zwischen den drei Functionen $f$, $W$, $K$
bestehende identische Relation ableiten:
\Weq{}{15}{W^3 - K^2 = 108\,f^4.}

Die Octaëdergruppe enthält, wie man sieht, die Tetraëdergruppe
und entsteht aus ihr durch Hinzunahme der einen Substitution
$\Theta(x) = ix$. Die Grundformen des Octaëders sind also
zugleich invariante Formen des Tetraëders, und in der That
stimmen die Formen $f$ des Tetraëders und Octaëders mit einander
genau überein, und es ist $W = \Phi_1\Phi_2$,
\[K = \tfrac{1}{2}(\Phi_1^3 + \Phi_2^3), \quad (\S.\,56).\]

Mit der Determinante 1 geschrieben, lauten die beiden erzeugenden
Substitutionen der Octaëdergruppe so:
\[\Theta = \begin{pmatrix} \sqrt{i}, & 0 \\ 0, & \dfrac{1}{\sqrt{i}} \end{pmatrix}, \quad
\chi = \begin{pmatrix} \dfrac{1}{\sqrt{2i}}, & \dfrac{1}{\sqrt{2i}} \\[6pt] \dfrac{1}{i\sqrt{2i}}, & \dfrac{-1}{i\sqrt{2i}} \end{pmatrix},\]
worin $\sqrt{2i} = 1 + i$ zu setzen ist.

Durch die Substitution $\Theta$ \emph{ändert} nun die Form $f(x_1, x_2)$,
wie die Formel \Go{\Here-e-2-57-3}{(3)} unmittelbar zeigt, ihr \emph{Vorzeichen}. Durch
Anwendung von $\chi$ werden die linearen Factoren von $f$ folgendermaassen
verändert:
\[\begin{gathered}
x_1, \quad x_2, \quad x_1 + x_2, \quad x_1 - x_2, \quad x_1 + ix_2, \quad x_1 - ix_2 \\
\frac{x_1 + x_2}{\sqrt{2i}}, \quad \frac{x_1 - x_2}{i\sqrt{2i}}, \quad -i(x_1 + ix_2), \quad (x_1 - ix_2), \quad \frac{2x_1}{\sqrt{2i}}, \quad \frac{2x_2}{\sqrt{2i}},
\end{gathered}\]
und daraus geht hervor, dass $f(x_1, x_2)$ durch Anwendung der
Substitution $\chi$ \emph{ungeändert bleibt}, und dadurch sind die
Aenderungen der Form $f$ durch alle anderen Octaëdersubstitutionen
zugleich mit bestimmt.

Die Hesse'sche Covariante $W$ von $f$ bleibt ungeändert,
wenn $f$ in $-f$ verwandelt wird, und folglich bleibt $W$ bei den
\NFolio{2}{220}Octaëdersubstitutionen absolut ungeändert, während $K$ wieder
die gleichen Vorzeichenänderungen wie $f$ erleidet.

\WSec{2}{58}{Die Ikosaëdergruppe.}{Die Ikosaëdergruppe.}
Da wir bei der Ikosaëdergruppe nur ein System conjugirter
fünfzähliger Pole haben, so können wir (\Go{\Here-s-2-53}{\S.\,53}, 1.) in dieser Gruppe
die beiden Substitutionen
\Weq{e-2-58-1}{1}{\Theta(x) = \varepsilon x, \quad \psi(x) = \frac{-1}{x}}
annehmen, worin $\varepsilon$ eine primitive fünfte Einheitswurzel bedeutet.
Wir nehmen hier, was freisteht, die Substitutionen $\psi$ in der
Form $-1:x$ an, weil dadurch die Formeln einfacher werden.
Die zu dem Systeme der fünfzähligen Pole gehörige Grundform
$12^{\text{ten}}$ Grades muss, da sie die Substitutionen \Go{\Here-e-2-58-1}{(1)} gestattet, von
der Form sein:
\Weq{}{2}{f(x_1,x_2) = x_1x_2(x_1^{10} + m\,x_1^5x_2^5 - x_2^{10}),}
und es handelt sich noch um die Bestimmung des constanten
Factors $m$. Die beiden anderen Grundformen sind vom $20^{\text{sten}}$
und $30^{\text{sten}}$ Grade. Wir können nun $m$ nach dem Satze \Go{\Here-s-2-54}{\S.\,54}, 4.
bestimmen, wenn wir eine Covariante von $f(x)$ bilden können,
deren Grad niedriger als 60 ist, und die sich nicht als ein Product
aus Potenzen von drei Functionen $12^{\text{ten}}$, $20^{\text{sten}}$, $30^{\text{sten}}$
Grades darstellen lässt, die nach dem erwähnten Satze identisch
Null sein muss.

Nun lässt sich leicht eine Covariante $16^{\text{ten}}$ Grades von der
Form $f$ bilden, wenn wir nach Bd.~I, \Go{\Here-s-1-60}{\S.\,60} die vierte Polare der
Form $f(x_1,x_2)$ nehmen:
\[12\cdot 11\cdot 10\cdot 9\;P_4(x,\xi) = u_0\xi_1^4 + u_1\xi_1^3\xi_2 + u_2\xi_1^2\xi_2^2 + u_3\xi_1\xi_2^3 + u_4\xi_2^4,\]
worin
\[u_0 = \frac{\partial^4 f}{\partial x_1^4}, \quad u_1 = 4\,\frac{\partial^4 f}{\partial x_1^3\,\partial x_2}, \quad u_2 = 6\,\frac{\partial^4 f}{\partial x_1^2\,\partial x_2^2},\]
\[\Tight u_3 = 4\,\frac{\partial^4 f}{\partial x_1\,\partial x_2^3}, \quad u_4 = \frac{\partial^4 f}{\partial x_2^4}.\]
Daraus erhalten wir eine Covariante $16^{\text{ten}}$ Grades von $f$ als
\NFolio{2}{221}erste Invariante der in Bezug auf die Variablen $\xi_1, \xi_2$ biquadratischen
Form, nämlich (Bd.~I, \Go{\Here-s-1-64}{\S.\,64}):
\Weq{e-2-58-3}{3}{u_2^2 - 3\,u_1u_3 + 12\,u_0u_4.}

Da aber eine Form $16^{\text{ten}}$ Grades sich nicht als Product von
Formen $12^{\text{ten}}$, $20^{\text{sten}}$ und $30^{\text{sten}}$ Grades darstellen lassen kann, so
muss diese Covariante identisch verschwinden. Nun ist hier
\[u_0 = 11\cdot 10\cdot 9\cdot 8\,x_1^7x_2 + 6\cdot 5\cdot 4\cdot 3\,m\,x_1^2x_2^6,\]
\[\Tight u_1 = 4\cdot 11\cdot 10\cdot 9\,x_1^8 + 4\cdot 6\cdot 5\cdot 4\cdot 6\,m\,x_1^3x_2^5,\]
\[\Tight u_2 = 6^3\cdot 5^2\,m\,x_1^4x_2^4,\]
\[\Tight u_3 = -4\cdot 11\cdot 10\cdot 9\,x_2^8 + 4\cdot 6\cdot 5\cdot 4\cdot 6\,m\,x_2^3x_1^5,\]
\[\Tight u_4 = -11\cdot 10\cdot 9\cdot 8\,x_2^7x_1 + 6\cdot 5\cdot 4\cdot 3\,m\,x_2^2x_1^6,\]
und wenn wir daraus die Covariante \Go{\Here-e-2-58-3}{(3)} bilden und den Coëfficienten
von $x_1^8x_2^8$ gleich 0 setzen, so ergiebt sich $m = \pm 11$.
Beide Zahlen sind hier zulässig. Die eine Annahme wird auf
die andere zurückgeführt durch die Vertauschung von $x_1$ mit
$-x_1$, also durch eine Transformation der Gruppe. Wir setzen
demnach:
\Weq{}{4}{f(x_1,x_2) = x_1x_2(x_1^{10} + 11\,x_1^5x_2^5 - x_2^{10}).}

Die zehn noch fehlenden fünfzähligen Pole erhält man also
durch Auflösung der Gleichung
\[x^{10} + 11\,x^5 - 1 = 0,\]
aus der man
\[x^5 = \frac{-11 \pm 5\sqrt5}{2} = \left(\frac{-1 \pm \sqrt5}{2}\right)^5\]
findet. Setzen wir demnach
\Weq{e-2-58-5}{5}{\begin{aligned}
\omega &= \varepsilon + \varepsilon^4 = 2\cos\frac{2\pi}{5} = \frac{-1+\sqrt5}{2} \\
\omega' &= \varepsilon^2 + \varepsilon^3 = 2\cos\frac{4\pi}{5} = \frac{-1-\sqrt5}{2},
\end{aligned}}
so dass
\Weq{e-2-58-6}{6}{\omega^2 + \omega = 1, \quad \omega + \omega' = -1, \quad \omega\omega' = -1}
ist, so sind die fünfzähligen Pole ausser 0 und $\infty$:
\Weq{e-2-58-7}{7}{\xi = \varepsilon^\lambda\omega, \quad \varepsilon^\lambda\omega' = \frac{-\varepsilon^\lambda}{\omega}, \quad \lambda = 0, 1, 2, 3, 4.}

Nun wenden wir den Satz \Go{\Here-s-2-53}{\S.\,53}, 2.\ an, nach dem, wenn $a, a'$
zwei Pole einer Substitution $\Theta$ sind, und $b$ ein zu $a$ conjugirter
Pol ist, eine Substitution $\chi$ in der Gruppe existiren muss, so
\NFolio{2}{222}dass $b = \chi(a)$, $b' = \chi(a')$ die beiden Pole der Substitution
$\chi^{-1}\Theta\chi$ sind.
Darin können wir $\infty$ und 0 für $a$ und $a'$ nehmen.
und $\omega$ für $b$. Dann wird $b'$ ein noch näher zu bestimmender
Pol $\xi$ aus der Reihe \Go{\Here-e-2-58-7}{(7)}, und für $\chi$ erhalten wir die Form
\[\chi(x) = \frac{\alpha x + \beta}{\gamma x + \delta} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\]
worin
\Weq{e-2-58-8}{8}{\omega = \frac{\alpha}{\gamma}, \quad \xi = \frac{\beta}{\delta}}
zu setzen ist.

Nun können wir für $\Theta$ jede der Substitutionen $\varepsilon^h x$ nehmen,
wenn nur $h$ nicht durch 5 theilbar ist, und erhalten so die Substitution
\[\begin{aligned}
\chi^{-1}\Theta\chi &= \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}\begin{pmatrix} \varepsilon^h, & 0 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \\
&= \begin{pmatrix} \varepsilon^h\alpha\delta - \beta\gamma, & (\varepsilon^h-1)\beta\delta \\ -(\varepsilon^h-1)\alpha\gamma, & \alpha\delta - \varepsilon^h\beta\gamma \end{pmatrix},
\end{aligned}\]
deren Pole $\omega$ und $\xi$ sein müssen. Nach \Go{\Here-e-2-51-6}{\S.\,51, (6)} müssen also
$\omega$ und $\xi$ die Wurzeln der quadratischen Gleichung
\[\alpha\gamma x^2 + (\alpha\delta + \beta\gamma)x + \beta\delta = 0\]
sein, woraus
\[\frac{\beta\delta}{\alpha\gamma} = \omega\xi, \quad \frac{\delta}{\gamma} + \frac{\beta}{\alpha} = -\omega - \xi\]
folgt. Aus der zweiten dieser Gleichungen ergiebt sich mittelst \Go{\Here-e-2-58-8}{(8)}:
\[(\alpha + \delta)(\alpha\delta + \beta\gamma) = 0,\]
und da $\alpha\delta + \beta\gamma$ nicht verschwinden kann, weil sonst $\omega + \xi = 0$
sein müsste, was nach \Go{\Here-e-2-58-7}{(7)} nicht möglich ist, so ist $\alpha + \delta = 0$.
Danach erhalten wir für $\chi$, wenn wir der Einfachheit halber
$\gamma = 1$ annehmen:
\Weq{}{9}{\chi = \begin{pmatrix} \omega, & \beta \\ 1, & -\omega \end{pmatrix}.}

Hierin ist $\beta$, was nach \Go{\Here-e-2-58-8}{(8)} den Werth $-\omega\xi$ hat, noch zu
bestimmen.

Wenn wir die Substitution $\chi$ als bekannt annehmen, so
können wir die ganze Ikosaëdergruppe bilden.

Man hat nämlich, wenn man $r$ und $s$ die Zahlen 0, 1, 2, 3, 4
durchlaufen lässt, in dieser Gruppe die Substitutionen
\Weq{e-2-58-10}{10}{\Theta^r, \quad \psi\Theta^r, \quad \Theta^r\chi\Theta^s, \quad \Theta^r\chi\psi\Theta^s,}
\NFolio{2}{223}deren Zahl gerade 60 beträgt. Dass sie alle von einander verschieden
sind, sieht man, wenn man sie in der Form darstellt:
\Weq{e-2-58-11}{11}{\Theta^r = \begin{pmatrix} \varepsilon^r, & 0 \\ 0, & 1 \end{pmatrix},}
\Weq{e-2-58-12}{12}{\Tight \psi\Theta^r = \begin{pmatrix} 0, & 1 \\ -\varepsilon^r, & 0 \end{pmatrix},}
\Weq{e-2-58-13}{13}{\Tight \Theta^r\chi\Theta^s = \begin{pmatrix} \varepsilon^r\omega, & \varepsilon^{r-s}\beta \\ 1, & -\varepsilon^{-s}\omega \end{pmatrix},}
\Weq{e-2-58-14}{14}{\Tight \begin{aligned}
\Theta^r\chi\psi\Theta^s &= \begin{pmatrix} -\varepsilon^{r+s}\beta, & \varepsilon^r\omega \\ \varepsilon^s\omega, & 1 \end{pmatrix} \\
&= \begin{pmatrix} -\varepsilon^r\beta\omega^{-1}, & \varepsilon^{r-s} \\ 1, & \varepsilon^{-s}\omega^{-1} \end{pmatrix},
\end{aligned}}
von denen, da $-\omega^2$ keine Potenz von $\varepsilon$ ist, ersichtlich keine
zwei einander gleich sind.

Die Ikosaëdergruppe hat, wie wir gesehen haben, 12 fünfzählige Pole. Je zwei dieser Pole sind die Pole von vier Substitutionen
$5^{\text{ten}}$ Grades, die mit der Identität zusammen einen
fünfgliedrigen Cyklus bilden. Folglich giebt es in der Gruppe
24 Elemente $5^{\text{ten}}$ Grades. Ebenso giebt es 20 dreizählige Pole,
die zu 20 Substitutionen dritter Ordnung führen, und 30 zweizählige Pole, die zu zweien die Pole von je einer Substitution
zweiter Ordnung sind, so dass es 15 Substitutionen zweiter Ordnung
giebt. Dies giebt mit der Identität zusammen
\[24 + 20 + 15 + 1 = 60.\]

Die Bestimmung von $\beta$ in der Substitution $\chi$ ergiebt sich
nun durch Betrachtung der Grade von \Go{\Here-e-2-58-13}{(13)} und \Go{\Here-e-2-58-14}{(14)}. Wir bilden
dazu zunächst für eine beliebige lineare Substitution $S = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}$
die zweite und dritte Wiederholung:
\[\begin{aligned}
S^2 &= \begin{pmatrix} a^2 + bc, & b(a+d) \\ c(a+d), & bc + d^2 \end{pmatrix} \\
S^3 &= \begin{pmatrix} a^3 + 2abc + bcd, & b(a^2+bc+ad+d^2) \\ c(a^2+bc+ad+d^2), & d^3+abc+2bcd \end{pmatrix},
\end{aligned}\]
und wenn wir von dem Falle absehen, dass $b$ oder $c$ verschwindet, der hier nicht in Betracht kommt, so erhalten wir die
nothwendige und hinreichende Bedingung:

\NFolio{2}{224}für eine Substitution zweiter Ordnung
\Weq{e-2-58-15}{15}{a + d = 0,}
und für eine Substitution dritter Ordnung
\Weq{e-2-58-16}{16}{a^2 + bc + ad + d^2 = 0.}

Nun sind die Substitutionen \Go{\Here-e-2-58-11}{(11)}, abgesehen von der darunter enthaltenen identischen, von der fünften Ordnung. Die fünf Substitutionen \Go{\Here-e-2-58-12}{(12)} sind von der zweiten Ordnung. Von den Substitutionen \Go{\Here-e-2-58-13}{(13)} sind nach \Go{\Here-e-2-58-15}{(15)} die fünf in der Form $\Theta^r\chi\Theta^{-r}$ enthaltenen (und nur diese) von der zweiten Ordnung, und folglich müssen noch fünf von den Substitutionen \Go{\Here-e-2-58-14}{(14)} von der zweiten Ordnung sein. Dies ist aber nach \Go{\Here-e-2-58-15}{(15)} nur möglich, \emph{wenn $\beta$ eine Potenz von $\varepsilon$ ist}.

Die Substitutionen dritter Ordnung müssen sich nun auf die Formen \Go{\Here-e-2-58-13}{(13)} und \Go{\Here-e-2-58-14}{(14)} vertheilen. Für diese ergeben sich nach \Go{\Here-e-2-58-16}{(16)} die Bedingungen:

dass \Go{\Here-e-2-58-13}{(13)} von der dritten Ordnung sei
\Weq{e-2-58-17}{17}{\omega^2(\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1) = -\beta,}
und dass \Go{\Here-e-2-58-14}{(14)} von der dritten Ordnung sei
\Weq{e-2-58-18}{18}{\omega^2 = \beta - \varepsilon^{-(r+s)} - \beta^2\varepsilon^{r+s}.}

Soll aber auch nur eine der beiden Bedingungen \Go{\Here-e-2-58-17}{(17)} oder \Go{\Here-e-2-58-18}{(18)} befriedigt werden können, so muss
\[\beta = 1\]
sein. Denn $\omega^2$ ist reell und die ganze linke Seite von \Go{\Here-e-2-58-17}{(17)} ist also gleichfalls reell; folglich muss $\beta$ reell, und da es eine Potenz von $\varepsilon$ ist, gleich 1 sein.

Soll aber \Go{\Here-e-2-58-18}{(18)} befriedigt werden, so darf sich die linke Seite\Sic{2x237} nicht ändern, wenn man zu den conjugirt imaginären Grössen übergeht; d.\,h. es muss
\[\beta - \varepsilon^{-(r+s)} - \beta^2\varepsilon^{r+s} = \beta^{-1} - \varepsilon^{r+s} - \beta^{-2}\varepsilon^{-(r+s)}\]
oder
\[(\beta - \beta^{-1})(1 - \beta^{-1}\varepsilon^{-(r+s)} - \beta\varepsilon^{r+s}) = 0\]
sein, und dies ist, weil $\beta$ eine Potenz von $\varepsilon$ ist, nur möglich, wenn $\beta = \beta^{-1}$, also $\beta = 1$ ist.

Hiernach sind fünf von den Substitutionen \Go{\Here-e-2-58-14}{(14)} von der zweiten Ordnung, nämlich $\Theta^r\chi\psi\Theta^{-r}$, und es ergiebt sich, dass \Go{\Here-e-2-58-13}{(13)} von der dritten Ordnung ist, wenn
\[\omega^2(\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1) = -1,\]
\NFolio{2}{225}oder, wenn man mit $\omega'^2$ multiplicirt, nach \Go{\Here-e-2-58-5}{(5)} und \Go{\Here-e-2-58-6}{(6)}
\[\begin{aligned}
\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1 &= -\varepsilon - \varepsilon^{-1} - 2 \\
\varepsilon + \varepsilon^{-1} + \varepsilon^{r+s} + \varepsilon^{-(r+s)} + 1 &= 0,
\end{aligned}\]
eine Bedingung, die dann und nur dann erfüllt ist, wenn
$r + s \equiv \pm 2 \pmod{5}$ ist.

Wenn \Go{\Here-e-2-58-14}{(14)} von der dritten Ordnung sein soll, so muss
nach \Go{\Here-e-2-58-18}{(18)} und \Go{\Here-e-2-58-5}{(5)}
\[\begin{aligned}
\varepsilon^2 + \varepsilon^{-2} + 2 &= 1 - \varepsilon^{-(r+s)} - \varepsilon^{r+s} \\
\varepsilon^2 + \varepsilon^{-2} + \varepsilon^{r+s} + \varepsilon^{-(r+s)} + 1 &= 0
\end{aligned}\]
sein, und diese Bedingung ist dann und nur dann befriedigt,
wenn $r + s \equiv \pm 1 \pmod{5}$ ist.

Hiernach erhalten wir, wie es sein muss, in \Go{\Here-e-2-58-13}{(13)} und \Go{\Here-e-2-58-14}{(14)}
gerade 10 Substitutionen zweiter und 20 Substitutionen dritter
Ordnung, und die anderen Fälle bleiben also für die fünfte Ordnung
übrig.

Fassen wir das Resultat dieser Betrachtung zusammen, so
haben wir:

Die Substitution $\chi$ muss den Ausdruck haben:
\Weq{}{19}{\chi = \begin{pmatrix} \omega, & 1 \\ 1, & -\omega \end{pmatrix},}
und unter den 60 Substitutionen \Go{\Here-e-2-58-10}{(10)}:
\Weq{e-2-58-20}{20}{\Theta^r, \; \psi\Theta^r, \; \Theta^r\chi\Theta^s, \; \Theta^r\chi\psi\Theta^s}
kommen ausser der Identität vor:

15 \emph{Substitutionen} $2^{\text{ten}}$ \emph{Grades}:

$\psi\Theta^r,\Br  \; \Theta^r\chi\Theta^{-r},\Br  \; \Theta^r\chi\psi\Theta^{-r},\Br  \; r = 0,\Br  1,\Br  2,\Br  3,\Br  4,$
\Weq{}{21}{\begin{aligned}
&\text{20 }\text{\emph{Substitutionen}}\ 3^{\text{ten}}\ \text{\emph{Grades}:} \\
&\Theta^r\chi\Theta^s, \quad r+s \equiv \pm 2 \pmod{5} \\
&\Theta^r\chi\psi\Theta^s, \quad r+s \equiv \pm 1 \pmod{5}, \\
&\text{24 }\text{\emph{Substitutionen}}\ 5^{\text{ten}}\ \text{\emph{Grades}:} \\
&\Theta^r, \; \Theta^r\chi\Theta^s, \quad r+s \equiv \pm 1 \pmod{5} \\
&\Theta^r\chi\psi\Theta^s, \quad r+s \equiv \pm 2 \pmod{5}.
\end{aligned}}

In expliciter Form erhält man für die Substitutionen \Go{\Here-e-2-58-20}{(20)}
den Ausdruck:
\Weq{e-2-58-22}{22}{\begin{pmatrix} \varepsilon^r, & 0 \\ 0, & 1 \end{pmatrix}, \;
\begin{pmatrix} 0, & \varepsilon^r \\ -1, & 0 \end{pmatrix}, \;
\begin{pmatrix} \varepsilon^r\omega, & \varepsilon^{r-s} \\ 1, & -\varepsilon^{-s}\omega \end{pmatrix}, \;
\begin{pmatrix} -\varepsilon^{r+s}, & \varepsilon^r\omega \\ \varepsilon^s\omega, & 1 \end{pmatrix}}
oder
\[\varepsilon^r x, \quad \frac{-\varepsilon^r}{x}, \quad \frac{\varepsilon^r\omega x + \varepsilon^{r-s}}{x - \varepsilon^{-s}\omega}, \quad \frac{-\varepsilon^{r+s} x + \varepsilon^r\omega}{\varepsilon^s\omega x + 1}.\]

\NFolio{2}{226}Um also endlich die Existenz der Ikosaëdergruppe festzustellen, ist noch nachzuweisen, dass die Gesammtheit der Substitutionen \Go{\Here-e-2-58-20}{(20)} eine Gruppe bildet. Dies folgt aber aus den nun abzuleitenden Compositionsgesetzen.

Zunächst ergiebt sich sehr einfach aus der Bedeutung von $\Theta$, $\psi$, $\chi$:
\[\Theta = 
\]
\Weq{e-2-58-23}{23}{\Tight \psi\Theta = \Theta^{-1}\psi, \quad \chi\psi = \psi\chi.}

Ferner erhält man für jeden beliebigen Exponenten $\lambda$:
\[\chi\Theta^\lambda\chi = %
,\]
oder, indem man nach \Go{\Here-e-2-58-5}{(5)} und \Go{\Here-e-2-58-6}{(6)}
\Weq{e-2-58-24}{24}{\omega = \varepsilon+\varepsilon^{-1}, \quad \omega' = \varepsilon^2+\varepsilon^{-2}, \quad \omega\omega' = -1}
setzt:
\[\chi\Theta^\lambda\chi = %
.\]

Setzen wir darin zunächst $\lambda=1$, so folgt nach \Go{\Here-e-2-58-24}{(24)}, \Go{\Here-e-2-58-13}{(13)}, \Go{\Here-e-2-58-14}{(14)}:
\[\chi\Theta\chi = %
= \Theta\chi\psi\Theta,\]
woraus, wenn man beiderseits zur entgegengesetzten Substitution übergeht,
\[\chi\Theta^{-1}\chi = \Theta^{-1}\chi\psi\Theta^{-1}\]
folgt. Setzt man andererseits $\lambda=2$, so folgt:
\[\chi\Theta^2\chi = %
= \Theta^{-2}\chi\Theta^{-2},\]
worin wieder $\Theta$ durch $\Theta^{-1}$ ersetzt werden kann. Man hat daher die Compositionsformeln:
\Weq{e-2-58-25}{25}{\chi\Theta^{\pm1}\chi = \Theta^{\pm1}\chi\psi\Theta^{\pm1}, \quad \chi\Theta^{\pm2}\chi = \Theta^{\mp2}\chi\Theta^{\mp2}.}

Durch Anwendung der Formeln \Go{\Here-e-2-58-23}{(23)} und \Go{\Here-e-2-58-25}{(25)} kann man nun je zwei der Substitutionen \Go{\Here-e-2-58-20}{(20)} componiren und gelangt immer wieder auf eine Substitution von der Form \Go{\Here-e-2-58-20}{(20)}, wodurch
\NFolio{2}{227}die Gruppennatur nachgewiesen und die Ikosaëdergruppe gebildet ist.

Aus der ersten Formel \Go{\Here-e-2-58-25}{(25)} ergiebt sich noch
\[\psi = \chi\Theta^{\mp1}\chi\Theta^{\pm1}\chi\Theta^{\mp1},\]
woraus man schliesst, dass $\psi$ aus $\chi$ und $\Theta$ abgeleitet werden kann, dass also $\chi$ und $\Theta$ allein schon als \emph{erzeugende Substitutionen der Ikosaëdergruppe} betrachtet werden können.

Wollen wir die Substitution $\chi$ mit der Determinante 1 darstellen, so beachten wir die Relation
\[-\omega^2-1 = \omega-2 = (\varepsilon^2-\varepsilon^{-2})^2,\]
und erhalten, wenn wir noch $\varepsilon+\varepsilon^{-1}$ für $\omega$ einsetzen:
\Weq{e-2-58-26}{26}{\chi = \begin{pmatrix} \dfrac{1}{\varepsilon-\varepsilon^{-1}}, & \dfrac{1}{\varepsilon^2-\varepsilon^{-2}} \\[2mm] \dfrac{1}{\varepsilon^2-\varepsilon^{-2}}, & \dfrac{-1}{\varepsilon-\varepsilon^{-1}} \end{pmatrix}.}

\WSec{2}{59}{Die Theiler der Ikosaëdergruppe.}{Die Theiler der Ikosaëdergruppe.}
Die Theiler der Ikosaëdergruppe müssen unter den niedrigeren Polyëdergruppen gesucht werden. Darunter finden sich zunächst die cyklischen Gruppen $C_n$, deren jede aus der Periode einer der Ikosaëdersubstitutionen besteht. Die Abzählung der Anzahl dieser Gruppen ergiebt sich sofort aus der Zusammenstellung der Substitutionen nach ihren Graden, wie wir sie im vorigen Paragraphen gegeben haben; nämlich:
\[\begin{aligned}
&15 \text{ Gruppen } C_2, \\
&10 \quad \text{\dito} \quad C_3, \\
&\phantom{0}6 \quad \text{\dito} \quad C_5.
\end{aligned}\]

Es sind ferner in der Ikosaëdergruppe Diëdergruppen $D_2$, $D_3$, $D_5$ enthalten, als deren Repräsentanten wir folgende aufstellen:
\[\begin{aligned}
D_2 &: 1, \psi, \chi, \psi\chi, \\
D_3 &: 1, \chi\Theta^2, \Theta^{-2}\chi, \psi\chi, \psi\Theta^2, \Theta^{-2}\psi\chi\Theta^2, \\
D_5 &: \Theta^r, \psi\Theta^r, \quad r=0,1,2,3,4,5.
\end{aligned}
\Sic{2x238}\]

\NFolio{2}{228}Die Anzahl der Diëdergruppen erhalten wir daraus, dass die Diëdergruppe durch die in ihr enthaltene cyklische Gruppe vollständig bestimmt ist (\Go{\Here-s-2-55}{\S.\,55}). Bei der Vierergruppe ist aber noch zu beachten, dass man dieselbe Gruppe erhält, wenn man von $\psi$, von $\chi$ oder von $\psi\chi$ ausgeht, und dass also die direct erhaltene Zahl durch 3 zu dividiren ist. Die Anzahl der $D_2$ ist also 5, die der $D_3$ ist 10 und die der $D_5$ ist 6.

Von besonderer Wichtigkeit sind aber die in der Ikosaëdergruppe enthaltenen Tetraëdergruppen. Wir wollen eine von ihnen, die wir mit $Q$ bezeichnen, bestimmen.

Die Tetraëdergruppe muss (nach \Go{\Here-s-2-56}{\S.\,56}) eine Vierergruppe $D_2$ enthalten. Wir gehen von einer solchen Gruppe $D_2$ aus und wählen dazu
\[1, \psi, \chi, \psi\chi.\]

Es muss nun weiter in $Q$ eine Substitution dritter Ordnung vorkommen. Diese können wir in einer der beiden Formen $\Theta^r\chi\Theta^s$ oder $\Theta^r\chi\psi\Theta^s$ annehmen. Da beide Annahmen zu demselben Resultate führen, wählen wir als Substitution dritter Ordnung
\[\varphi = \Theta^r\chi\Theta^s, \quad r+s\equiv\pm2 \pmod{5} \quad [\S.\,58, (21)].\]

Von den Zahlen $r, s$ kann aber keine $\equiv0$ sein, weil sonst entweder $\chi\varphi$ oder $\varphi\chi$ eine Potenz von $\Theta$, also vom $5^{\text{ten}}$ Grade wäre, während doch in $Q$ kein Element $5^{\text{ten}}$ Grades vorkommen kann.

Wir bilden ferner nach \Go{\Here-e-2-58-23}{\S.\,58, (23)}, \Go{\Here-e-2-58-25}{(25)}:
\[\begin{aligned}
\chi\varphi &= \Theta^r\chi\psi\Theta^{r+s}, \quad r\equiv\pm1 \\
\chi\varphi &= \Theta^{-r}\chi\Theta^{-r+s}, \quad r\equiv\pm2,
\end{aligned}\]
wodurch aus dem oben angeführten Grunde im ersten Falle $r\equiv-s$, im zweiten $r\equiv s$ ausgeschlossen ist, und im ersten Falle $2r+s\equiv\pm1$, im zweiten $-2r+s\equiv\pm2$ gefordert wird. Danach bleiben die vier möglichen Fälle
\[r\equiv\pm1, \quad s\equiv\pm2, \quad r\equiv\pm2, \quad s\equiv\pm1 \pmod{5}\]
übrig.

Wenn von den so bestimmten vier Substitutionen dritter Ordnung eine in $Q$ vorkommt, so kommen auch die drei anderen vor. Denn setzen wir
\Weq{e-2-59-1}{1}{\varphi = \Theta\chi\Theta^2,}
so ergiebt sich nach \Go{\Here-e-2-58-23}{\S.\,58, (23)}, \Go{\Here-e-2-58-25}{(25)}:
\Weq{e-2-59-2}{2}{\varphi^{-1} = \Theta^{-2}\chi\Theta^{-1}, \quad \varphi\chi = \Theta^{-1}\chi\Theta^{-2}, \quad \chi\varphi^{-1} = \Theta^2\chi\Theta.}

\NFolio{2}{229}Bildet man ausserdem noch $\varphi\psi$, $\varphi^{-1}\psi$, $\varphi\chi\psi$, $\chi\varphi^{-1}\psi$, so folgt:
\[\begin{aligned}
\varphi\psi &= \Theta\chi\psi\Theta^{-2}, \quad \varphi^{-1}\psi = \Theta^{-2}\chi\psi\Theta, \quad \varphi\chi\psi = \Theta^{-1}\chi\psi\Theta^2, \\
&\chi\varphi^{-1}\psi = \Theta^2\chi\psi\Theta^{-1},
\end{aligned}\]
woraus man sieht, dass man zu keinem anderen Resultate kommen würde, wenn man die Substitution dritter Ordnung, von der man ausgeht, in der zweiten Form $\Theta^r\chi\psi\Theta^s$ annehmen wollte. Die ganze Gruppe $Q$ ist also durch die angenommene Vierergruppe $D_2$ völlig bestimmt, und man erhält sie in der Form
\Weq{}{3}{\begin{array}{ll}
1 & \psi \\
\varphi=\Theta\chi\Theta^2, & \varphi\psi=\Theta\chi\psi\Theta^{-2}, \\
\varphi^{-1}=\Theta^{-2}\chi\Theta^{-1}, & \varphi^{-1}\psi=\Theta^{-2}\chi\psi\Theta, \\
\chi & \chi\psi \\
\varphi\chi=\Theta^{-1}\chi\Theta^{-2}, & \varphi\chi\psi=\Theta^{-1}\chi\psi\Theta^2, \\
\varphi^{-1}\chi=\Theta^2\chi\psi\Theta^{-1}, & \varphi^{-1}\chi\psi=\Theta^2\chi\Theta.
\end{array}}

Man kann diese Gruppe aus den Substitutionen $\varphi, \psi, \chi$ als den Erzeugenden ableiten und sie in die Form setzen:
\Weq{}{4}{Q = \varphi^r\chi^s\psi^t, \qquad \begin{gathered}r=0,1,2,\\ s=0,1; \quad t=0,1.\end{gathered}}

Dass dadurch wirklich eine Tetraëdergruppe dargestellt ist, ergiebt sich aus den Zusammensetzungen, die man mittelst \Go{\Here-e-2-58-23}{\S.\,58, (23)}, \Go{\Here-e-2-58-25}{(25)} leicht aus \Go{\Here-e-2-59-1}{(1)} findet:
\Weq{}{5}{\begin{aligned}
\psi\varphi &= \varphi\chi\psi, \quad \chi\varphi = \varphi\psi, \\
\psi\varphi^2 &= \chi\varphi^2\psi, \quad \chi\varphi^2 = \varphi^2\chi\psi. \quad \psi\chi = \chi\psi.
\end{aligned}}

Da in der Tetraëdergruppe fünf\Sic{2x239} Vierergruppen $D_2$ enthalten sind, so hat die Ikosaëdergruppe fünf Tetraëdergruppen zu Theilern.
Diese können wir aus $Q$ durch Transformation mittelst der Potenzen von $\Theta$ ableiten und erhalten sie in der Form
\[\Theta^{-r}Q\Theta^r \quad r=0,1,2,3,4.\]

Diese Gruppen haben, ausser der Identität, keine Substitution mit einander gemein. Denn die beiden Gruppen $Q$ und $\Theta^{-1}Q\Theta$ haben ausser der Identität nur die beiden Elemente
\[\Theta^{-2}\chi\Theta^{-1}, \quad \Theta\chi\Theta^2\]
mit einander gemein, und von diesen kommt keines in $\Theta Q\Theta^{-1}$ vor.

Daraus ergiebt sich nun nach dem Satze 2. in \Go{\Here-s-2-28}{\S.\,28}, dass die Ikosaëdergruppe isomorph ist mit einer Permutationsgruppe
\NFolio{2}{230}$60^{\text{sten}}$ Grades von fünf Ziffern. Diese Permutationsgruppe ergiebt sich, wenn wir mit den Nebengruppen
\[Q, \quad Q\Theta, \quad Q\Theta^2, \quad Q\Theta^3, \quad Q\Theta^4\]
die sämmtlichen Elemente $\sigma$ der Ikosaëdergruppe verbinden, also
\[Q\sigma, \quad Q\Theta\sigma, \quad Q\Theta^2\sigma, \quad Q\Theta^3\sigma, \quad Q\Theta^4\sigma\]
bilden, und die dadurch bewirkte Permutation dieser Nebengruppen untersuchen. Für die erzeugenden Substitutionen der Ikosaëdergruppe $\sigma = \Theta, \psi, \chi$ erhalten wir so die Permutationen
\[(1, \ \Theta, \ \Theta^2, \ \Theta^3, \ \Theta^4) \qquad \sigma = \Theta\]
\[\Tight \begin{pmatrix} Q, & Q\Theta, & Q\Theta^2, & Q\Theta^3, & Q\Theta^4 \\ Q, & Q\Theta^4, & Q\Theta^3, & Q\Theta^2, & Q\Theta \end{pmatrix} \qquad \sigma = \psi\]
\[\Tight \begin{pmatrix} Q, & Q\Theta, & Q\Theta^2, & Q\Theta^3, & Q\Theta^4 \\ Q, & Q\Theta^3, & Q\Theta^4, & Q\Theta, & Q\Theta^2 \end{pmatrix} \qquad \sigma = \chi.\]
Letzteres findet man aus den Formeln \Go{\Here-e-2-59-1}{(1)} und \Go{\Here-e-2-59-2}{(2)}, wonach
\[\Theta\chi = \varphi\Theta^3, \quad \Theta^2\chi = \chi\varphi^2\Theta^4, \quad \Theta^3\chi = \varphi^2\Theta, \quad \Theta^4\chi = \varphi\chi\Theta^2.\]

Man sieht, dass diese Permutationen alle zur ersten Art gehören, und dass also die Permutationsgruppe, um die es sich handelt, keine andere als die alternirende Gruppe von fünf Ziffern (Bd.~I, \Go{\Here-s-1-177}{\S.\,177}) sein kann. Daraus ergiebt sich auch, dass die Ikosaëdergruppe einfach ist, und folglich mit der Gruppe übereinstimmt, die wir schon in \Go{\Here-s-2-34}{\S.\,34} vorläufig als Ikosaëdergruppe bezeichnet haben.

\WSec{2}{60}{Die Grundformen der Ikosaëdergruppe.}{Die Grundformen der Ikosaëdergruppe.}
Wir haben oben die eine der drei Grundformen der Ikosaëdergruppe $f$ gefunden:
\Weq{}{1}{f = x_1 x_2 (x_1^{10} + 11 x_1^5 x_2^5 - x_2^{10}).}

Es fehlen uns also noch zwei dieser Formen, eine vom $20^{\text{sten}}$ und eine vom $30^{\text{sten}}$ Grade.

Die Grundform $20^{\text{sten}}$ Grades ergiebt sich als die Hesse'sche Covariante von $f$. Wir setzen sie
\Weq{e-2-60-2}{2}{H = \frac{1}{121}\,[f''(x_1,x_1)\, f''(x_2,x_2) - f''(x_1,x_2)^2],}
\NFolio{2}{231}und finden durch einfache Rechnung:
\Weq{}{3}{H = -(x_1^{20} + x_2^{20}) + 228\,(x_1^{15}x_2^5 - x_2^{15}x_1^5) - 494\,x_1^{10}x_2^{10}.}

Die Grundform $30^{\text{sten}}$ Grades können wir als die Functionaldeterminante von $H$ und $f$ definiren. Setzen wir
\Weq{e-2-60-4}{4}{T = \frac{1}{20}\,[f'(x_1)\,H'(x_2) - f'(x_2)\,H'(x_1)],}
so findet sich
\Weq{}{5}{T = (x_1^{30} + x_2^{30}) + 522\,(x_1^{25}x_2^5 - x_1^5x_2^{25}) - 10005\,(x_1^{20}x_2^{10} + x_2^{20}x_1^{10}).}

Auch zwischen diesen drei Formen besteht eine identische Relation. Um sie zu finden, setzen wir
\[\lambda = x_1^{10} - x_2^{10}, \quad \mu = x_1^5 x_2^5,\]
und erhalten, wenn wir bei $T$ den Factor $x_1^{10} + x_2^{10}$ herausnehmen und dann $T^2$ bilden:
\[f^5 = \mu\,(\lambda + 11\mu)^5,\]
\[\Tight H = -\lambda^2 + 228\,\lambda\mu - 496\,\mu^2,\]
\[\Tight T^2 = (\lambda^2 + 4\mu^2)\,(\lambda^2 + 522\,\lambda\mu - 10004\,\mu^2)^2.\]

Daraus erhält man durch die numerische Berechnung
\Weq{e-2-60-6}{6}{T^2 + H^3 = 1728\,f^5,}
was die gesuchte Relation ist.

Da die Ikosaëdergruppe, wie wir gesehen haben, einfach ist, so kann sie nach \Go{\Here-s-2-40}{\S.\,40} keine relativen Invarianten haben. Daraus ergiebt sich, dass die Ikosaëderformen $f$, $H$, $T$ absolut ungeändert bleiben, wenn man sie den mit der Determinante $1$ dargestellten binären Ikosaëdersubstitutionen unterwirft. Dasselbe lässt sich aber auch, ohne jene allgemeinen Sätze zu benutzen, in folgender Weise direct nachweisen.

Die Relation \Go{\Here-e-2-60-6}{(6)} lässt sich in der Form darstellen:
\Weq{e-2-60-7}{7}{\frac{T^2}{f^5} + \frac{H^3}{f^5} = 1728,}
und die beiden Quotienten $T^2 : f^5$, $H^3 : f^5$ können wir als Functionen der einen Veränderlichen $x = x_1 : x_2$ auffassen. Wenden wir auf diese Variable eine Substitution der Ikosaëdergruppe an, so ändern sich diese beiden Quotienten nur um constante Factoren, d.\,h. wenn wir
\Weq{e-2-60-8}{8}{\frac{T^2}{f^5} = \Phi(x), \quad \frac{H^3}{f^5} = \Psi(x), \quad y = \frac{\alpha x + \beta}{\gamma x + \delta}}
\NFolio{2}{232}setzen und mit $h$, $k$ zwei Constanten bezeichnen, so ist
\[\Phi(y) = h\,\Phi(x), \quad \Psi(y) = k\,\Psi(x),\]
vorausgesetzt, dass $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ eine der Ikosaëdersubstitutionen ist. Da nun aber $y$ sowohl als $x$ eine unabhängige Variable ist, so besteht nach \Go{\Here-e-2-60-7}{(7)} die Identität
\[\Phi(x) + \Psi(x) = h\,\Phi(x) + k\,\Psi(x) = 1728,\]
und da $\Phi$ und $\Psi$ nicht in constantem Verhältnisse stehen, so muss $h = k = 1$ sein, d.\,h. die Quotienten $\Phi$ und $\Psi$ bleiben bei den Ikosaëdersubstitutionen absolut ungeändert.

Daraus ergiebt sich weiter, \emph{dass $f$, $H$, $T$ bei den homogenen Ikosaëdersubstitutionen mit der Determinante $1$ absolut ungeändert bleiben.}

Denn wenn $f$ durch eine solche Substitution in $cf$ übergeht, so gehen $H$ und $T$ in $c^2H$ und $c^3T$ über [nach \Go{\Here-e-2-60-2}{(2)} und \Go{\Here-e-2-60-4}{(4)}], und die Quotienten $\Phi$ und $\Psi$ in $c\Phi$ und $c\Psi$. Da andererseits $\Phi$ und $\Psi$ ungeändert bleiben, so ist $c = 1$.

Setzen wir $\Psi(x) = z$, so wird $\Phi(x) = 1728 - z$, und wir erhalten aus \Go{\Here-e-2-60-8}{(8)} die beiden Gleichungen:
\Weq{}{9}{H^3 - z f^5 = 0,}
\Weq{}{10}{\Tight T^2 - (1728 - z)\,f^5 = 0,}
von denen wegen der Identität \Go{\Here-e-2-60-6}{(6)} die eine aus der anderen folgt, so dass es eigentlich nur zwei verschiedene Formen für eine und dieselbe Gleichung sind. Betrachten wir nun darin $z$ als gegeben, so haben wir eine Gleichung $60^{\text{sten}}$ Grades für $x$, die die \emph{Ikosaëdergleichung} heisst.

Auf die Eigenschaften dieser Gleichung und ihre Beziehung zu der allgemeinen Gleichung $5^{\text{ten}}$ Grades kommen wir in einem späteren Abschnitte zurück.

\WSec{2}{61}{Die Invarianten des Ikosaëders.}{Die Invarianten des Ikosaëders.}
Durch die Grundformen der Polyëdergruppen, die wir bisher kennen gelernt haben, ist, wie wir jetzt beweisen können, das Gebiet der Invarianten der betreffenden Gruppen erschöpft. Wir
\NFolio{2}{233}beschränken uns bei diesem Beweise auf die Betrachtung der Ikosaëdergruppe, da für die anderen Gruppen ganz ähnliche Schlüsse zu machen sind, die wir dem Leser überlassen können. Der Umstand, dass bei der Tetraëder- und Octaëdergruppe neben den absoluten auch relative Invarianten vorkommen, während die Ikosaëdergruppe als einfache Gruppe nur absolute Invarianten hat, ist hierbei von keinem wesentlichen Einflusse.

Wir beweisen also, dass alle Invarianten der Ikosaëdergruppe sich als ganze rationale Functionen der drei Formen $f$, $H$, $T$ darstellen lassen.

Dazu führt uns folgende Schlusskette:

1. \emph{Keine zwei der Ikosaëderformen $f$, $H$, $T$ haben einen gemeinschaftlichen Theiler.}

Dies folgt unmittelbar aus der Definition dieser Functionen, wonach die Gleichungen $f = 0$, $H = 0$, $T = 0$ die fünfzähligen, dreizähligen und zweizähligen Pole liefern, die alle von einander verschieden sind.

2. \emph{Eine Doppelwurzel der Ikosaëdergleichung}
\Weq{e-2-61-1}{1}{H^3 - z f^5 = 0}
\emph{ist nothwendig eine Wurzel von $f$, $H$ oder $T$, und kann also nur für einen der Werthe $z = 0, \infty, 1728$ eintreten.}

Wenn nämlich \Go{\Here-e-2-61-1}{(1)} eine Doppelwurzel hat, so müssen mit der Function zugleich die erste Ableitung, oder, wenn man die homogene Form anwendet, nach der Euler'schen Theorie [Bd.~I, \Go{\Here-e-1-17-5}{\S.\,17, (5)}] die beiden Ableitungen nach $x_1$ und $x_2$ zugleich verschwinden, also
\[3H^2 H'(x_1) - 5z f^4 f'(x_1) = 0,\]
\[\Tight 3H^2 H'(x_2) - 5z f^4 f'(x_2) = 0;\]
folglich bleiben, da $H$ und $f$ nach 1. nicht zugleich verschwinden, nur drei Möglichkeiten: entweder $H = 0$, $z = 0$, oder $f = 0$, $z = \infty$, oder endlich
\[H'(x_1)\,f'(x_2) - H'(x_2)\,f'(x_1) = 0,\]
d.\,h. $T = 0$, $z = 1728$ [\Go{\Here-e-2-60-4}{\S.\,60, (4)}]. Hieran schliesst sich auch der evidente Satz:

\NFolio{2}{234}3. \emph{Wenn} $J(x_1, x_2)$ \emph{irgend eine invariante Form der Ikosaëdergruppe ist, und} $\xi$ \emph{eine ihrer Wurzeln, so dass} $J(\xi, 1) = 0$ \emph{ist, so sind auch alle die Grössen Wurzeln von} $J$, \emph{die aus} $\xi$ \emph{durch die gebrochenen Ikosaëdersubstitutionen hervorgehen.}

Wenn daher $J$ mit einer der Functionen $f$, $H$, $T$ einen Theiler gemein hat, so ist $J$ durch die betreffende Form theilbar.

Wir denken uns nun zunächst aus $J$ möglichst hohe Potenzen der drei Grundformen $f$, $H$, $T$ weggehoben, so dass $J$ zu diesen Functionen theilerfremd ist. Ist dann $\xi$ eine Wurzel von $J$, so können wir $\eta$ so bestimmen, dass $\xi$ eine Wurzel der Form
\[\Theta = H^3 - \eta f^5\]
ist, und $\xi$ ist dann nach 2. eine einfache Wurzel von $\Theta$. Es müssen dann auch nach 3. alle übrigen Wurzeln von $\Theta$ zugleich Wurzeln von $J$ sein, d.\,h. $J$ ist durch $\Theta$ theilbar. Der Quotient ist wieder eine invariante Form des Ikosaëders, und der Schluss lässt sich wiederholen. Wir kommen so zu dem Satze:

4. \emph{Jede Invariante des Ikosaëders lässt sich in der Form darstellen:}
\Weq{}{2}{J(x_1,x_2) = C f^\alpha H^\beta T^\gamma F(H^3, f^5),}
\emph{worin $\alpha$, $\beta$, $\gamma$ nicht negative ganze Zahlen, $C$ eine Constante und $F$ eine ganze homogene Function bedeuten.}

\WSec{2}{62}{Polyëdergruppen der zweiten Art. Krystallographische Gruppen.}{Polyëdergruppen der zweiten Art. Krystallographische Gruppen.}
Wir haben schon im \Go{\Here-s-2-51}{\S.\,51} auf Gruppen linearer ternärer Substitutionen aufmerksam gemacht, die ausser den eigentlichen auch uneigentlich orthogonale Substitutionen enthalten, und die wir \emph{Gruppen der zweiten Art} nennen.

Wir wollen die endlichen unter ihnen jetzt als \emph{Polyëdergruppen} der zweiten Art oder auch als \emph{erweiterte Polyëdergruppen}, und die darin enthaltenen Substitutionen mit der
\NFolio{2}{235}Determinante $-1$ als \emph{Substitutionen der zweiten Art} bezeichnen.

Nach den Resultaten des \Go{\Here-s-2-50}{\S.\,50} sind diese Gruppen isomorph mit den Gruppen binärer linearer Substitutionen mit der Determinante $+1$ und $-1$, während bei den gebrochenen Substitutionen, die uns auf die Polyëdergruppen geführt haben, die beiden Arten nicht unterscheidbar sind.

Die endlichen Gruppen der zweiten Art sind, abgesehen von ihrem allgemeinen gruppentheoretischen Interesse, wichtig wegen ihrer Anwendung in der Krystallographie. Ihre vollständige Bestimmung bietet jetzt keine wesentlichen Schwierigkeiten mehr. Wir verstehen unter Substitutionen schlechtweg binäre lineare Substitutionen mit der Determinante $\pm 1$, und erinnern daran, dass zwei solche Substitutionen, deren Coëfficienten sich nur durch das gemeinschaftliche Vorzeichen unterscheiden, wie
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix},\]
als nicht verschieden gelten (\Go{\Here-s-2-49}{\S.\,49}).

Da eine Gruppe linearer Substitutionen die identische Substitution enthält, die von der Determinante $+1$ ist, so müssen in jeder Gruppe $Q$ der zweiten Art neben den uneigentlichen auch eigentliche Substitutionen vorkommen, und diese eigentlichen Substitutionen bilden für sich eine Gruppe $P$. Ist $\varphi$ irgend eine in $Q$ vorkommende Substitution der zweiten Art, so kommt jede Composition von $\varphi$ mit einer Substitution aus $Q$ der zweiten Art in $P$ vor, und daher können wir $Q$ immer so zerlegen:
\Weq{}{1}{Q = P + P\varphi.}

Die Gruppe $P$ muss eine der früher betrachteten Polyëdergruppen sein. Es muss $\varphi^{-1}P\varphi = P$ sein, und $P$ ist also ein Normaltheiler von $Q$. Ist umgekehrt $P$ eine Polyëdergruppe und $\varphi$ eine Substitution zweiter Art, die der Bedingung $\varphi^{-1}P\varphi = P$ genügt\Sic{2x240}, so ist $Q = P + P\varphi$ eine \emph{Gruppe der zweiten Art}.

Auch hier betrachten wir zwei Gruppen, die durch Transformation aus einander hervorgehen, als nicht wesentlich verschieden. Wir haben, um alle $Q$ zu bilden, die verschiedenen Fälle durchzugehen.

I. Ist $P$ die Einheitsgruppe, die wir als cyklische Gruppe ersten Grades mit $C_1$ bezeichnen, besteht also $P$ nur aus der
\NFolio{2}{236}identischen Substitution, so muss $\varphi^2 = 1$ sein, und dies ist auch ausreichend. Wir können hier durch Transformation $\varphi$ auf die Form $
$ bringen und erhalten als Bedingung $\alpha^2 = \pm 1$, und demnach zwei Formen der Substitution $\varphi$:
\[\varphi' = %
,\]
von denen der erste die \emph{Inversion}, der zweite die \emph{Spiegelung} genannt wird. Ueberträgt man sie nach \Go{\Here-e-2-50-1}{\S.\,50, (1)} auf eine rechtwinkelige Coordinatentransformation, so bedeutet $\varphi'$ die gleichzeitige Vorzeichenänderung aller drei Coordinaten, $\varphi''$ die Vertauschung von $x$ mit $-x$. Es ergeben sich hieraus die beiden Gruppen der zweiten Art:
\Weq{}{2}{C_1' = %
, \quad h = 0, 1.}

II. Es sei $P$ eine cyklische Gruppe $C_n$, $n > 1$.

Setzen wir
\Weq{}{3}{c = %
, \quad \varepsilon = e^{\frac{\pi i}{n}},}
so ist nach \Go{\Here-s-2-55}{\S.\,55}:
\Weq{e-2-62-4}{4}{C_n = 1, c, c^2, \ldots, c^{n-1},}
worin
\[c^s = %
, \quad \alpha\delta - \beta\gamma = -1}
ist, so bilden wir zunächst
\Weq{}{6}{\varphi^{-1} c \varphi = %
.}

Diese beiden Substitutionen müssen in der Reihe \Go{\Here-e-2-62-4}{(4)} vorkommen, und es muss also $\beta\delta = 0$, $\alpha\gamma = 0$ sein; also müssen entweder $\beta$ und $\gamma$ oder $\alpha$ und $\delta = 0$ sein. Ist $\beta = \gamma = 0$, so folgt aus \Go{\Here-e-2-62-7}{(7)}, dass $\alpha$ von der Form $\varepsilon^{\frac{1}{2}r}$, also
\[\varphi = %
\]
\NFolio{2}{237}sein muss, worin $r$ eine ganze Zahl bedeutet. Je nachdem $r$ ungerade oder gerade angenommen wird, erhalten wir zwei verschiedene Gruppen, die sich nicht durch Transformation auf einander zurückführen lassen:
\[1)\quad C_n' = %
 \quad h = 0, 1, \ldots, n-1. \quad \text{(beide Vorzeichen)}\]

Wenn $n$ gerade ist, so kommen $C_1'$ und $C_1''$ beide unter $C_n''$ vor; ist aber $n$ ungerade, so kommt $C_1'$ in $C_n'$, $C_1''$ in $C_n''$ vor.

Ist sodann $\alpha = \delta = 0$, $\beta\gamma = 1$, so können wir $\varphi$ durch die Transformation
\[%
,\]
durch die die Gruppe $P$ ungeändert bleibt, umformen, und erhalten noch eine dritte Gruppe:
\[3)\quad C_n''' = %
 \qquad h = 0, 1, \ldots, n-1.\]

III. Es sei $P$ die Diëdergruppe $D_n$, die aus den Substitutionen
\Weq{}{8}{\begin{aligned} D_n = {}& 1, c, c^2, \ldots, c^{n-1} \\ & d, cd, c^2d, \ldots, c^{n-1}d, \\ = {}& C_n + C_n d \end{aligned} \qquad d = %
}
besteht. Die Substitution $c$ ist vom $n^{\text{ten}}$, die $c^\lambda d$ sind alle vom $2^{\text{ten}}$ Grade. Es ist aber $\varphi^{-1}c\varphi$ vom $n^{\text{ten}}$ Grade, und muss daher, wenn $n > 2$ ist, unter den Potenzen von $c$ enthalten sein. Folglich sind zur Bestimmung von $\varphi$ die vorigen Betrachtungen anwendbar, und in der Gruppe $Q$ muss eine der Gruppen $C_n'$, $C_n''$, $C_n'''$ enthalten sein. Da $d$ nicht in diesen Gruppen vorkommt, so ergeben sich für die Diëdergruppen zweiter Art die Formen
\Weq{e-2-62-9}{9}{C_n' + C_n'd, \quad C_n'' + C_n''d, \quad C_n''' + C_n'''d,}
\NFolio{2}{238}von denen die beiden ersten
\[1)\quad D_n' = 
\]
\[\Tight h = 0, 1, \ldots, n-1\]
sind, während die dritte Gruppe \Go{\Here-e-2-62-9}{(9)}
\[%
\]
\[\Tight h = 0, 1, \ldots, n-1\]
ergiebt, was bei geradem $n$ mit $D_n''$, bei ungeradem $n$ mit $D_n'$ übereinstimmt.

Der Fall $n=2$, wo $c = %
$ ist, bildet nur eine scheinbare Ausnahme, weil in diesem Falle
\Weq{}{10}{\varphi^{-1} c \varphi = d \quad \text{oder} \quad \varphi^{-1} c \varphi = c d}
sein kann. Verfolgt man diese Annahmen durch einfache Rechnung, so ergeben sich noch zwei Gruppen:
\Weq{e-2-62-11}{11}{\begin{aligned}
&1,\ c,\ d,\ cd,\ \varphi_1,\ \varphi_1 c,\ \varphi_1 d,\ \varphi_1 c d\\
&1,\ c,\ d,\ cd,\ \varphi_2,\ \varphi_2 c,\ \varphi_2 d,\ \varphi_2 c d,
\end{aligned}}
worin
\[\varphi_1 = %
.\]

\NFolio{2}{239}Es ist aber
\[\varphi_2^{-1} \varphi_1 \varphi_2 = %
,\]
\[\Tight \begin{aligned}
&c\varphi_1 = \varphi_1 d,\quad d\varphi_1 = \varphi_1 c,\quad cd\varphi_1 = \varphi_1 dc\\
&c\varphi_2 = \varphi_2 dc,\quad d\varphi_2 = \varphi_2 d,\quad cd\varphi_2 = \varphi_2 c,
\end{aligned}\]
und aus diesen Formeln folgt, dass die Gruppen \Go{\Here-e-2-62-11}{(11)} durch Transformation mit $\varphi_1$ und $\varphi_2$ in $D_2'$ transformirt werden.

Bei der Bestimmung der übrigen Polyëdergruppen zweiter Art sind die folgenden allgemeinen Bemerkungen von Nutzen.
Die Inversion $j = %
$ ist eine Aehnlichkeitssubstitution (\Go{\Here-s-2-37}{\S.\,37}) und daher mit jeder anderen Substitution vertauschbar, und folglich können wir aus jeder Polyëdergruppe erster Art wenigstens eine Gruppe zweiter Art herleiten:
\Weq{}{12}{P + Pj.}

Um die anderen etwa noch vorhandenen Gruppen dieser Art zu finden, erinnern wir uns, dass nach dem Sylow'schen Satze (\Go{\Here-s-2-29}{\S.\,29}, I.) in jeder Gruppe $G$ eine Gruppe enthalten sein muss, deren Grad die höchste Potenz von 2 ist, die im Grade von $G$ aufgeht. Die erweiterten Tetraëder-, Octaëder- und Ikosaëdergruppen haben aber die Grade 24, 48, 120, müssen also einen Theiler vom Grade 8, 16, 8 enthalten.

Es sei nun $T$ die Tetraëder-, $O$ die Octaëder- und $J$ die Ikosaëdergruppe. In $T$ und $J$ ist eine Vierergruppe $D_2$ enthalten, aber keine Substitution vierter Ordnung, in $O$ eine Diëdergruppe $D_4$ und keine Substitution achter Ordnung, und es muss daher unter den erweiterten Polyëdergruppen eine der unter III. betrachteten erweiterten Diëdergruppen enthalten sein.

Von den erweiterten Diëdergruppen entsteht aber $D_2''$ aus $D_2$ durch Inversion, während
\[\begin{aligned}
D_2' = &\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\ \begin{pmatrix}\sqrt{i}, & 0\\ 0, & +i\sqrt{i}\end{pmatrix},\ \begin{pmatrix}i, & 0\\ 0, & -i\end{pmatrix},\ \begin{pmatrix}i\sqrt{i}, & 0\\ 0, & +\sqrt{i}\end{pmatrix},\\
&\begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix},\ \begin{pmatrix}0, & -i\sqrt{i}\\ \sqrt{i}, & 0\end{pmatrix},\ \begin{pmatrix}0, & i\\ i, & 0\end{pmatrix},\ \begin{pmatrix}0, & -\sqrt{i}\\ i\sqrt{i}, & 0\end{pmatrix}
\end{aligned}\]
\NFolio{2}{240}durch Composition von $D_2$ mit
\[j_1 = \begin{pmatrix} 0, & -\sqrt{i} \\ i\sqrt{i}, & 0 \end{pmatrix}\]
entsteht, also
\[D_2' = D_2 + D_2 j_1\]
ergiebt. Nun ist allgemein:
\[j_1^{-1} \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} j_1 = \begin{pmatrix} \delta, & \gamma i \\ -\beta i, & \alpha \end{pmatrix},\]
und daraus schliesst man nach \Go{\Here-e-2-56-4}{\S.\,56, (4)}, dass $j_1^{-1} T j_1 = T$ ist, dass also aus der Tetraëdergruppe zwei erweiterte Gruppen $T' = T+Tj$ und $T'' = T+Tj_1$ abgeleitet werden können; aber auch nur zwei, weil nach \Go{\Here-s-2-56}{\S.\,56} die Tetraëdergruppe durch eine darin enthaltene Vierergruppe völlig bestimmt ist. Denn wenn wir statt der Erweiterung $D_2'$ die Erweiterung der Vierergruppe zu einer der Gruppen \Go{\Here-e-2-62-11}{(11)} wählen, so erhalten wir eine erweiterte Tetraëdergruppe $T'''$, die durch Transformation mit $\varphi_1$ oder $\varphi_2$ in $T''$ übergeht.

Da die Substitution
\[\begin{pmatrix} 0, & e^{\frac{\pi i}{8}} \\ e^{-\frac{\pi i}{8}}, & 0 \end{pmatrix}\]
mit der Octaëdergruppe \Go{\Here-e-2-57-8}{\S.\,57, (8)} nicht vertauschbar ist, so lässt sich aus der Octaëdergruppe ausser durch Inversion keine weitere Gruppe zweiter Art ableiten, und dasselbe gilt von der Ikosaëdergruppe. Man muss, um diese Schlussweise anzuwenden, die Ikosaëdergruppe so transformiren, dass eine der darin enthaltenen Vierergruppen die einfachste Gestalt annimmt, was etwas weitläufig, aber durchaus nicht schwierig ist, und hier nicht weiter ausgeführt werden soll.

Wir erhalten also noch folgende Gruppen zweiter Art:
\[\begin{aligned}
&\text{IV.}\quad 1)\ T' = T+Tj, \qquad 2)\ T'' = T+Tj_1.\\
&\text{V.}\qquad\qquad O' = O+Oj.\\
&\text{IV.}\qquad\qquad J' = J+Jj.
\end{aligned}
\Sic{2x241}\]

\NFolio{2}{241}Hierin sind die 32 Symmetriesysteme der Krystallographen enthalten. Es sind die Gruppen:
\[\begin{array}{ll}
C_1,\ C_1',\ C_1'' & D_2,\ D_2',\ D_2''\\
C_2,\ C_2',\ C_2'',\ C_3''' & D_3,\ D_3',\ D_3''\\
C_3,\ C_3',\ C_3'',\ C_3''' & D_4,\ D_4'\\
C_4,\ C_4',\ C_4'' & D_6,\ D_6'\\
C_6,\ C_6',\ C_6'' & T,\ T',\ T''\\
 & O,\ O'.
\end{array}
\Sic{2x243}\Sic{2x242}\]

Die übrigen Polyëdergruppen sind in der Krystallographie durch das krystallographische Gesetz der rationalen Indices ausgeschlossen\footnote{Vgl. Schönfliess, Krystallsysteme u. Krystallstructur. Leipzig 1891.}.

\UnitStart{c-2-9}{2}{Abschnitt 9. Congruenzgruppen.}{Band II, Abschnitt 9}
\NextFolio{2}{242}\ChapterHead{Neunter Abschnitt.}{Congruenzgruppen.}
\WSec{2}{63}{Functionen-Congruenzen.}{Functionen-Congruenzen.}
Aus den linearen Substitutionen, deren Bildung und Zusammensetzung wir in den früheren Abschnitten kennen gelernt haben, lassen sich noch eine ganz andere Art\Sic{2x244} endlicher Gruppen ableiten, die \Example{19}\emph{Congruenzgruppen}.

Diese Congruenzgruppen haben ein mannigfaches Interesse. Sie stammen zunächst aus der Theorie der elliptischen Functionen, wo sie sich als Galois'sche Gruppen der Modulargleichungen einstellen. Sie sind aber auch für die allgemeine Gruppentheorie von Wichtigkeit, weil sie uns ein Mittel geben, ganze Reihen von \emph{einfachen Gruppen} zu bilden. Dies ist um so bemerkenswerther, als, wie wir im vierten Abschnitte gesehen haben, die einfachen Gruppen, wenigstens unter den niedrigeren Gradzahlen, sehr selten sind.

Die Theorie dieser Congruenzgruppen wird nicht nur ausserordentlich verallgemeinert, sondern die herrschenden Gesetze treten weit schärfer hervor, wenn man sich auf eine von Gauss herrührende Erweiterung des Congruenzbegriffes stützt, die seitdem mehrfach für die Probleme der Gruppentheorie, besonders von Galois, ausgebildet und angewandt worden ist\footnote{Galois, „Sur la théorie des nombres“. Bulletin des sciences math. de Ferussac. 1830. (Vergl. die Note zu \Go{\Here-s-1-151}{\S.\,151} des ersten Bandes.) --- Schönemann, Grundzüge einer allgemeinen Theorie der höheren Congruenzen, deren Modulus eine reelle Primzahl ist. (Crelle's Journ. f. Mathematik, Bd.~31, 1846.) --- Dedekind, Abriss einer Theorie der höheren Congruenzen in Bezug auf einen reellen Primzahlmodulus. (Crelle's Journ. f. Mathematik, Bd.~54, 1856.)}.

\NFolio{2}{243}Um eine Grundlage für diese Theorie zu gewinnen, betrachten wir eine ganze Function einer veränderlichen Grösse $t$
\Weq{}{1}{f(t) = a_0 t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n,}
deren Coëfficienten ganze Zahlen sein sollen. Wir wählen ausserdem eine Primzahl $p$ als Modulus, und nehmen an, $a_0$ sei durch $p$ nicht theilbar.

Zwei ganze Functionen von $t$, in denen entsprechende Coëfficienten nach dem Modul $p$ congruent sind, sollen selbst \emph{nach dem Modul $p$ congruent} genannt werden.

Die Function $f(t)$ heisst \emph{nach dem Modul $p$ reducibel}, wenn es zwei ganze ganzzahlige Functionen $\varphi(t)$, $\psi(t)$ giebt, in deren jeder wenigstens ein von $t$ abhängiges Glied einen durch $p$ nicht theilbaren Coëfficienten hat, so dass
\Weq{}{2}{f(t) \equiv \varphi(t)\,\psi(t) \pmod{p}}
ist. In $\varphi(t)$ und $\psi(t)$ kann man alle Glieder, deren Coëfficienten durch $p$ theilbar sind, weglassen, und dann muss der Grad von $\varphi(t)\,\psi(t)$ mit dem Grade von $f(t)$ übereinstimmen. Es müssen also die Grade von $\varphi(t)$ und $\psi(t)$ niedriger als $n$ sein. Giebt es keine solche Functionen $\varphi(t)$, $\psi(t)$, so heisst $f(t)$ \emph{nach dem Modul $p$ irreducibel}.

Eine nach dem Modul $p$ irreducible Function ist gewiss immer im Körper der rationalen Zahlen absolut irreducibel. Das Umgekehrte ist aber nicht nothwendig.

So ist z.\,B. die Function $2^{\text{ten}}$ Grades $t^2 - R$ reducibel nach $p$, wenn $R$ quadratischer Rest von $p$ ist; denn ist $a^2 \equiv R \pmod{p}$, so ist
\[t^2 - R \equiv (t-a)(t+a) \pmod{p}.\]

Dagegen ist $t^2 - N$, wenn $N$ Nichtrest von $p$ ist, irreducibel, weil sonst $t^2 - N$ für ein rationales $t$ durch $p$ theilbar werden müsste.

Ein anderes Beispiel bieten die Functionen
\[t^2 + t + 1, \quad t^3 + t + 1,\]
die für den Modul $2$ irreducibel sind. Denn wären sie reducibel, so müsste einer der Factoren linear sein, und es müsste eine ganze Zahl geben, die, für $t$ eingesetzt, diese Functionen zu geraden Zahlen macht. Das aber ist offenbar unmöglich, da beide Functionen für $t = 0$ und $t = 1$ ungerade Zahlen sind.

\NFolio{2}{244}Bedeutet
\Weq{}{3}{P = t^n + p_1 t^{n-1} + p_2 t^{n-2} + \cdots + p_{n-1} t + p_n}
eine nach dem Modul $p$ irreducible Function $n^{\text{ten}}$ Grades, in der wir der Einfachheit halber den Coëfficienten der höchsten Potenz $t^n$ gleich $1$ annehmen, so lässt sich aus jeder anderen ganzen Function $F(t)$ mit ganzzahligen Coëfficienten ein Rest $\Phi(t)$ ableiten, dessen Grad niedriger als $n$ ist, indem man (nach \Go{\Here-s-1-3}{\S.\,3} des ersten Bandes)
\Weq{}{4}{F(t) = QP + \Phi(t)}
setzt. $\Phi(t)$ hat hierin ganzzahlige Coëfficienten, und wir bezeichnen ihre Beziehung zur Function $F(t)$ als eine Congruenz nach dem Modul $P$.

Es heissen also zwei Functionen $F(t)$, $F_1(t)$, \emph{die denselben Rest $\Phi(t)$ haben}, congruent nach dem Modul $P$, was durch die Formel
\[F(t) \equiv F_1(t) \pmod{P}\]
ausgedrückt wird. Damit ist gleichbedeutend, dass $F(t) - F_1(t)$ durch $P$ theilbar ist.

Wenn zwei Functionen $F(t)$ und $F_1(t)$ nicht gleichen Rest geben, sondern zwei Reste, die nach dem Modul $p$ congruent sind, so heissen die Functionen $F$, $F_1$ congruent nach dem Doppelmodul $P$, $p$, und man drückt dies durch eine Formel so aus:
\Weq{}{5}{F(t) \equiv F_1(t) \pmod{P, p}.}

Für diese Art der Congruenz gilt der Satz:

1. \emph{Das Product zweier Functionen $F(t)$, $F_1(t)$ kann nicht mit Null congruent sein, wenn nicht der eine Factor mit Null congruent ist.}

Der Beweis ergiebt sich aus dem Algorithmus des grössten gemeinschaftlichen Theilers. Ist nämlich $P_1$ eine ganze Function von niedrigerem Grade als $P$, die nicht nach dem Modul $p$ mit Null congruent ist, so kann man eine Reihe von eben solchen Functionen $P_2$, $P_3$, $\ldots$ von abnehmendem Grade, und die Quotienten $Q_1$, $Q_2$, $\ldots$ gleichfalls als ganze Functionen so bestimmen, dass
\Weq{e-2-63-6}{6}{P \equiv Q_1 P_1 + P_2,\quad P_1 \equiv Q_2 P_2 + P_3, \ldots,\quad P_{\nu-2} \equiv Q_{\nu-1} P_{\nu-1} + P_\nu \pmod{p}}
wird, und die Reihe dieser Gleichungen bricht ab, wenn $P_\nu$ eine Constante (ganze Zahl) geworden ist. Diese Constante $P_\nu$ kann
\NFolio{2}{245}aber nicht $\equiv 0 \pmod{p}$ sein; denn sonst liesse sich aus \Go{\Here-e-2-63-6}{(6)} eine Congruenz ableiten:
\[P \equiv T P_{\nu-1} \pmod{p},\]
in der $T$ eine nicht constante Function von $t$ ist, und $P$ wäre nicht irreducibel nach dem Modul $p$.

Ist nun $Q$ irgend eine ganze Function von $t$, die der Bedingung
\[Q P_1 \equiv 0 \pmod{P, p}\]
genügt, so folgt aus \Go{\Here-e-2-63-6}{(6)} durch Multiplication mit $Q$:
\[Q P_2 \equiv 0,\ Q P_3 \equiv 0,\ \ldots,\ Q P_\nu \equiv 0 \pmod{P, p},\]
also $Q \equiv 0$. Und wenn wir also für $P_1$, $Q$ die Reste der Functionen $F(t)$, $F_1(t)$ setzen, so ist hiermit der Satz 1. bewiesen.

Die Reste aller Functionen $F(t)$ nach dem Modul $P$ sind von der Form
\Weq{}{7}{X = X(t) = x_0 + x_1 t + \cdots + x_{n-1} t^{n-1},}
und wenn man nur die nach dem Modul $p$ incongruenten unter ihnen haben will, so genügt es, die Coëfficienten $x_0, x_1, \ldots x_{n-1}$ die Reihe der Zahlen $0, 1, 2, \ldots, p-1$ durchlaufen zu lassen.

\emph{Es giebt also $p^n$ und nicht mehr nach den Moduln $P$, $p$ incongruente Functionen.}

\WSec{2}{64}{Congruenzkörper.}{Congruenzkörper.}
Es ist nur eine andere Ausdrucksweise für die im vorigen Paragraphen durchgeführten Betrachtungen, wenn man mit Galois eine imaginäre Zahl $\varepsilon$ einführt, die der Congruenz
\Weq{}{1}{P(\varepsilon) \equiv 0 \pmod{p}}
genügt. Eine ganze rationale Zahl dieser Art giebt es nicht, sobald $n > 1$ ist, weil sonst $P(t) - P(\varepsilon) = (t-\varepsilon)Q$ durch $t-\varepsilon$ theilbar, mithin $P(t) \equiv (t-\varepsilon)Q$, und $P(t)$ nicht irreducibel wäre. Gleichwohl kann man, wie man in der gewöhnlichen Zahlenlehre die imaginäre Einheit $i = \sqrt{-1}$ einführt, ein solches Symbol $\varepsilon$ in der Rechnung benutzen. Man rechnet damit, sofern es sich um Addition, Subtraction und Multiplication handelt, nach den Regeln der Buchstabenrechnung, und kann dabei nach Belieben die Gleichung $P(\varepsilon) = 0$ benutzen. Man kann sogar unter $\varepsilon$ geradezu eine Wurzel der Gleichung $P(x) = 0$
\NFolio{2}{246}im gewöhnlichen Sinne verstehen. Alle Zahlen, auf die man hierbei kommt, lassen sich auf die Form
\Weq{e-2-64-2}{2}{\alpha = a_0 + a_1\varepsilon + \cdots + a_{n-1}\varepsilon^{n-1}}
bringen. Da bei der Rechnung mit solchen Zahlen der Modul $p$ immer festgehalten wird, so wollen wir zwei Zahlen, die nach dem Modul $p$ congruent sind, geradezu als \emph{gleich} bezeichnen. Objecte der Rechnung sind dann eigentlich nicht die einzelnen Zahlen selbst, sondern die aus allen unter einander congruenten Zahlen bestehenden \emph{Zahlclassen}. Diese Zahlen $\alpha$ werden die \emph{Galois'schen Imaginären} genannt. Das zu einem bestimmten $\varepsilon$ gehörige System solcher imaginärer Zahlen bezeichnen wir der Abkürzung wegen mit $\mathfrak{E}$.

Wir haben dann zunächst den Satz:

2. \emph{Es giebt $p^n$ und nicht mehr verschiedene Zahlen in $\mathfrak{E}$.}

Aus dem Satze 1. aber folgt noch:

3. \emph{Das Product von zwei oder mehr Zahlen aus $\mathfrak{E}$ ist dann und nur dann gleich Null, wenn wenigstens einer der Factoren gleich Null ist.}

Wir erhalten das vollständige Zahlensystem $\mathfrak{E}$, wenn man die rationalen Zahlen $a_0, a_1, \ldots, a_{n-1}$ in \Go{\Here-e-2-64-2}{(2)} je ein volles Restsystem nach dem Modul $p$ durchlaufen lässt. Jedes System $\mathfrak{E}$ enthält die Reste der natürlichen Zahlen $0, 1, \ldots, p-1$, und für $n = 1$ ist $\mathfrak{E}$ mit diesem Systeme identisch.

Ist $\alpha$ eine feste von Null verschiedene Zahl in $\mathfrak{E}$, so durchläuft $\alpha\xi$ zugleich mit $\xi$ das volle System $\mathfrak{E}$. Denn aus 3. folgt, dass $\alpha\xi$ nur dann gleich $\alpha\xi'$ sein kann, wenn $\xi = \xi'$ ist. Daraus folgt:

4. \emph{Sind $\alpha, \beta$ zwei gegebene Zahlen in $\mathfrak{E}$ und $\alpha$ von Null verschieden, so giebt es eine und nur eine Zahl $\gamma$ in $\mathfrak{E}$, die der Bedingung}
\[\alpha\gamma = \beta\]
\emph{genügt.}

Damit ist auch die Operation der Division in dem Systeme $\mathfrak{E}$ als erlaubt nachgewiesen. Wir bezeichnen die Zahl $\gamma$, deren Existenz in 4. ausgesprochen ist, mit
\[\beta : \alpha \quad \text{oder} \quad \frac{\beta}{\alpha}.\]

\NFolio{2}{247}Man kann das System $\mathfrak{E}$ einen \emph{endlichen Körper} nennen, da es nur eine endliche Anzahl von Zahlen enthält, die das charakteristische Merkmal eines Körpers, nämlich die unbeschränkte Ausführbarkeit der Rechenoperationen, ausgenommen die Division durch Null, aufweisen (Bd.~I, \Go{\Here-s-1-139}{\S.\,139})\footnote{Man sehe des Verfassers Abhandlung: Die allgemeinen Grundlagen der Galois'schen Gleichungstheorie. Mathematische Annalen, Bd.~43.}. Wir wollen daher $\mathfrak{E}$ einen \Example{20}\emph{Congruenzkörper} nennen.

Es soll $n$ der \emph{Grad} und $p$ der Modul des Körpers $\mathfrak{E}$ heissen.

Ist $\alpha$ eine von Null verschiedene Zahl in $\mathfrak{E}$, so durchläuft das Product $\alpha\xi = \eta$ zugleich mit $\xi$ das volle Zahlensystem $\mathfrak{E}$. Schliessen wir $\xi = 0$ aus, so kommt auch $\eta = 0$ nicht vor, und das Product $\Pi$ aller $\xi$ stimmt mit dem Producte aller $\eta$ überein und ist von Null verschieden. Durch Multiplication aller Gleichungen $\alpha\xi = \eta$ folgt aber
\[\alpha^{p^n-1}\Pi = \Pi,\]
und nach Abwerfung des gemeinsamen Factors $\Pi$ ergiebt sich

5. \emph{der Fermat'sche Satz:}
\Weq{e-2-64-3}{3}{\alpha^{p^n-1} = 1.}

Multiplicirt man mit $\alpha$, so erhält man diesen Satz in der Form
\Weq{e-2-64-4}{4}{\alpha^{p^n} = \alpha,}
in der er auch noch für $\alpha = 0$ besteht. Ist $\alpha$ von Null verschieden, so giebt es wegen \Go{\Here-e-2-64-3}{(3)} einen \emph{kleinsten} positiven Exponenten $e$, für den
\Weq{}{5}{\alpha^e = 1}
ist, und für den folglich die Potenzen $1,\Br  \alpha,\Br  \alpha^2,\Br  \ldots,\Br  \alpha^{e-1}$ von einander verschieden sind. Man sagt dann, $\alpha$ \emph{gehört zum Exponenten} $e$. Dieser Exponent $e$ muss ein Theiler von $p^n - 1$ sein. Denn ist $\alpha^m = 1$ für irgend einen Exponenten $m$, so setzen wir $m = qe + e'$, worin $q$ eine ganze Zahl und $e' < e$ ist. Dann ist auch $\alpha^{e'} = 1$, und folglich muss $e' = 0$, d.\,h. $m$ durch $e$ theilbar sein. Unter diesen Exponenten $m$ findet sich auch $p^n - 1$. Setzen wir also
\[p^n - 1 = ef,\]
so wird $\alpha^h$ immer dann zum Exponenten $e$ gehören, wenn $h$ relativ prim zu $e$ ist. Denn dann und nur dann ist $he$ das kleinste positive, durch $e$ theilbare Vielfache von $h$.

\NFolio{2}{248}Giebt es also überhaupt eine zum Exponenten $e$ gehörige Zahl $\alpha$, so giebt es so viele wie relative Primzahlen zu $e$, die positiv und kleiner als $e$ sind, eine Zahl, die wir schon früher mit $\varphi(e)$ bezeichnet haben, und die, wenn $e$ alle Divisoren von $p^n - 1$ durchläuft, der Relation
\Weq{e-2-64-6}{6}{\textstyle\sum \varphi(e) = p^n - 1}
genügt (Bd.~I, \Go{\Here-s-1-132}{\S.\,132}, 133).

Ist $\psi(e)$ die Anzahl der Zahlen $\alpha$, die zum Exponenten $e$ gehören, so ist $\psi(e) = \varphi(e)$ oder $= 0$, und da die Anzahl aller Zahlen $\alpha$ gleich $p^n - 1$ ist und jede Zahl $\alpha$ zu einem und nur zu einem Exponenten gehört, so ist auch
\Weq{e-2-64-7}{7}{\textstyle\sum \psi(e) = p^n - 1,}
und aus \Go{\Here-e-2-64-6}{(6)} und \Go{\Here-e-2-64-7}{(7)} folgt, dass $\psi(e)$ \emph{immer gleich} $\varphi(e)$ ist.

Es giebt also $\varphi(p^n - 1)$ Zahlen $\gamma$ in $\mathfrak{E}$, die zum Exponenten $p^n - 1$ gehören, und die folglich die Eigenschaft haben, dass die Potenzen
\Weq{e-2-64-8}{8}{1, \gamma, \gamma^2, \ldots, \gamma^{p^n-2}}
alle von einander verschieden sind. Durch diese Reihe ist daher die Gesammtheit der von Null verschiedenen Zahlen in $\mathfrak{E}$ erschöpft.

Solche Zahlen $\gamma$ heissen \emph{primitive Wurzeln von $\mathfrak{E}$}.

Unter den Zahlen in $\mathfrak{E}$ giebt es solche, die als Quadrat einer anderen Zahl in $\mathfrak{E}$ darstellbar sind, die wir \emph{Quadrate} nennen, und andere, bei denen dies nicht zutrifft, die wir \emph{Nichtquadrate} nennen.

Wenn $p = 2$ ist, so ist jede Zahl in $\mathfrak{E}$ ein Quadrat, wie die Formel \Go{\Here-e-2-64-4}{(4)} zeigt.

Wenn aber $p$ ungerade ist, so besteht die eine Hälfte der von Null verschiedenen Zahlen in $\mathfrak{E}$ aus Quadraten, die andere aus Nichtquadraten.

Denn zwei entgegengesetzte Zahlen, wie $+\alpha$ und $-\alpha$, sind bei ungeradem $p$ von einander verschieden, und geben trotzdem dasselbe Quadrat. Wenn man also die sämmtlichen Zahlen von $\mathfrak{E}$ zum Quadrat erhebt, so erhält man höchstens $\frac{1}{2}(p^n - 1)$ verschiedene Quadrate. Nun kann andererseits $\beta^2$ nur dann gleich $\alpha^2$ sein, wenn $\beta = \pm\alpha$ ist; denn aus $\beta^2 - \alpha^2 = (\beta - \alpha)(\beta + \alpha) = 0$ folgt, dass $\beta - \alpha$ oder $\beta + \alpha$ verschwinden muss. Es giebt also wirklich $\frac{1}{2}(p^n - 1)$ Quadrate und ebenso viele Nichtquadrate.
\NFolio{2}{249}Wenn man die Null mit zu den Quadraten zählt, so erhält man den Satz:

6. \emph{Wenn $p = 2$ ist, so sind alle Zahlen in $\mathfrak{E}$ Quadrate. Ist $p$ ungerade, so giebt es $\frac{1}{2}(p^n + 1)$ Quadrate, $\frac{1}{2}(p^n - 1)$ Nichtquadrate in $\mathfrak{E}$.}

Bei ungeradem $p$ muss eine primitive Wurzel immer ein Nichtquadrat sein und in der Reihe \Go{\Here-e-2-64-8}{(8)} sind die Zahlen mit geraden Exponenten die Quadrate, die mit ungeraden Exponenten die Nichtquadrate.

Das Product und der Quotient zweier Quadrate ist offenbar wieder ein Quadrat.

Daraus folgt, dass das Product aus einem Nichtquadrat und einem von Null verschiedenen Quadrate ein Nichtquadrat ist. Denn ist das Product $\alpha\beta$ ein Quadrat und der eine Factor $\alpha$ ein Quadrat, so muss auch $\beta = \alpha\beta : \alpha$ ein Quadrat sein.

Weiter schliesst man daraus, dass das Product von zwei Nichtquadraten ein Quadrat ist. Denn bedeutet $\beta$ irgend ein Nichtquadrat, so lasse man in dem Producte $\beta\xi$ den Factor $\xi$ die sämmtlichen von Null verschiedenen Zahlen von $\mathfrak{E}$ durchlaufen. Das Product durchläuft dann dieselbe Zahlenreihe, und da für alle quadratischen $\xi$ das Product $\beta\xi$ Nichtquadrat ist, so muss es für die nichtquadratischen $\xi$ Quadrat sein.

Alles dies ergiebt sich auch sehr einfach aus der Darstellung \Go{\Here-e-2-64-8}{(8)} der Zahlen von $\mathfrak{E}$ durch eine primitive Wurzel.

Wir schliessen diese allgemeinen Betrachtungen mit dem Satze, den wir später brauchen werden:

7. \emph{Jede nicht quadratische Zahl ist die Summe von zwei Quadraten.}

Hierbei ist $p$ als ungerade vorauszusetzen, da es nur dann nichtquadratische Zahlen giebt.

Es lässt sich dann zunächst jede Zahl $\beta$ als Differenz zweier Quadrate darstellen, wie die Identität
\[\left(\beta + \tfrac{1}{4}\right)^2 - \left(\beta - \tfrac{1}{4}\right)^2 = \beta\]
zeigt. Ist nun $-1$ ein Quadrat in $\mathfrak{E}$, so setze man
\[\left(\beta + \tfrac{1}{4}\right)^2 = \xi^2, \quad -\left(\beta - \tfrac{1}{4}\right)^2 = \eta^2,\]
und erhält
\[\beta = \xi^2 + \eta^2.\]

Ist aber $-1$ und also auch $p - 1$ Nichtquadrat, so suche man in der Reihe der natürlichen Zahlen $1, 2, \ldots, p - 1$, deren
\NFolio{2}{250}erstes Glied ein Quadrat und deren letztes ein Nichtquadrat ist, ein quadratisches Glied auf, auf welches ein Nichtquadrat folgt.

Ist dann also $a = \xi^2$ ein Quadrat und $\xi^2 + 1$ ein Nichtquadrat, so ist, wenn $\beta$ ein Nichtquadrat ist, $\beta : \xi^2 + 1 = \eta^2$ ein Quadrat, und daraus folgt:
\[\beta = \xi^2 \eta^2 + \eta^2\]
w.\,z.\,b.\,w.

\WSec{2}{65}{Congruenzgruppen im Körper $\mathfrak{E}$.}{Congruenzgruppen im Körper E.}
In jedem Congruenzkörper $\mathfrak{E}$ kann man eine endliche Gruppe von linearen Substitutionen bilden, wenn man in
\Weq{e-2-65-1}{1}{A = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
die Elemente $\alpha, \beta, \gamma, \delta$ alle Zahlen von $\mathfrak{E}$ durchlaufen lässt\Sic{2x245}, und wenn man je zwei dieser Substitutionen nach der Vorschrift
\Weq{e-2-65-2}{2}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = \begin{pmatrix} \alpha\alpha' + \beta\gamma', & \alpha\beta' + \beta\delta' \\ \gamma\alpha' + \delta\gamma', & \gamma\beta' + \delta\delta' \end{pmatrix}}
componirt. Der Grad dieser Gruppe ist $p^{4n}$, wenn $p$ der Modul und $n$ der Grad von $\mathfrak{E}$ ist.

Darin ist aber eine Gruppe niedrigeren Grades enthalten. Nennen wir $\alpha\delta - \beta\gamma$ die Determinante der Substitution \Go{\Here-e-2-65-1}{(1)}, so folgt aus \Go{\Here-e-2-65-2}{(2)}, dass die Determinante der aus $A$ und $A'$ componirten Substitution $AA'$ gleich dem Producte der Determinanten von $A$ und $A'$ ist. Wenn wir daher den Zahlen $\alpha, \beta, \gamma, \delta$ die Bedingung auferlegen, dass
\Weq{e-2-65-3}{3}{\alpha\delta - \beta\gamma = 1}
sein soll, so bilden auch diese Elemente $A$ eine Gruppe. Der Grad dieser Gruppe ist gleich der Anzahl der Lösungen von \Go{\Here-e-2-65-3}{(3)}. Um diese Anzahl zu finden, bemerken wir zunächst, dass wir für $\alpha, \beta$ irgend zwei Zahlen aus $\mathfrak{E}$ setzen können, die nicht beide gleich Null sind. Denn ist etwa $\alpha$ von Null verschieden, so kann man $\gamma = 0, \delta = 1 : \alpha$ setzen und hat so die Bedingung \Go{\Here-e-2-65-3}{(3)} erfüllt. Die Anzahl der brauchbaren Zahlenpaare $\alpha, \beta$ ist also $p^{2n} - 1$. Hat man aber zu einem Zahlenpaare $\alpha, \beta$ eine Lösung $\gamma_0, \delta_0$ von \Go{\Here-e-2-65-3}{(3)} gefunden, so müssen alle übrigen der Bedingung
\[\alpha (\delta - \delta_0) = \beta (\gamma - \gamma_0)\]
\NFolio{2}{251}genügen, und wenn man also $\gamma - \gamma_0 = \alpha\xi$ setzt (falls $\alpha$ von Null verschieden ist), so folgt $\delta - \delta_0 = \beta\xi$, also
\[\gamma = \gamma_0 + \alpha\xi, \quad \delta = \delta_0 + \beta\xi,\]
und umgekehrt genügt auch jedes in dieser Form enthaltene Zahlenpaar $\gamma, \delta$. Dies gilt offenbar auch noch in dem ausgenommenen Falle $\alpha = 0$. Da wir nun $p^n$ verschiedene Zahlen für $\xi$ setzen können, so ergiebt sich der Grad unserer Gruppe gleich
\Weq{e-2-65-4}{4}{p^n (p^{2n} - 1).}

Ist $p$ ungerade, so können wir eine noch kleinere Gruppe ableiten:

Ist nämlich $p = 2$, so ist eine Zahl $\alpha$ von $-\alpha$ nicht verschieden, es sind also auch die Elemente
\Weq{e-2-65-5}{5}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}}
mit einander identisch. Wenn aber $p$ ungerade ist, so sind die beiden Elemente \Go{\Here-e-2-65-5}{(5)} von einander verschieden, und das ganze System dieser Substitutionen zerfällt in Paare von der Form \Go{\Here-e-2-65-5}{(5)}.

Wenn wir zwei solche Paare nehmen und componiren je ein Element des einen Paares mit je einem Element des anderen nach der Regel \Go{\Here-e-2-65-2}{(2)}, so erhalten wir nur zwei verschiedene Elemente, die wieder ein solches Paar bilden. Diese Paare können also selbst als Elemente einer neuen Gruppe vom Grade
\Weq{e-2-65-6}{6}{\dfrac{p^n (p^{2n} - 1)}{2}}
aufgefasst werden. Wir können uns auch so ausdrücken, dass zwei Elemente $A$, deren entsprechende Zahlen nur durch das Vorzeichen unterschieden sind, als nicht verschieden anzusehen sind.

Die so definirte Gruppe, deren Grad für $p = 2$ durch \Go{\Here-e-2-65-4}{(4)} und für ein ungerades $p$ durch \Go{\Here-e-2-65-6}{(6)} ausgedrückt ist, wollen wir die \emph{zum Körper $\mathfrak{E}$ gehörige Congruenzgruppe nennen und mit $E$ bezeichnen}.

Für die genauere Untersuchung dieser Gruppe ist es von Wichtigkeit, ein System erzeugender Substitutionen zu kennen. Stellen wir nach \Go{\Here-e-2-64-2}{\S.\,64, (2)} die Zahlen von $\mathfrak{E}$ in der Form dar:
\Weq{}{7}{\xi = x_0 + x_1 \varepsilon_1 + \cdots + x_{n-1} \varepsilon^{n-1},\Sic{2x246}}
worin die $x_i$ rationale, nach dem Modul $p$ genommene Zahlen
\NFolio{2}{252}bedeuten, so erhalten wir ein System erzeugender Substitutionen in der Form:
\Weq{e-2-65-8}{8}{A_0 = 
, \quad h = 0, 1, \ldots, n-1.}

Um dies nachzuweisen, bemerken wir, dass
\[%
\]
ist; und durch wiederholte Anwendung hiervon folgt, wenn
\[\gamma = c_0 + c_1 \varepsilon + \cdots + c_{n-1} \varepsilon^{n-1}\]
mit ganzen rationalen Coëfficienten $c$ eine beliebige Zahl in $\mathfrak{E}$ ist,
\Weq{}{9}{%
 = B_0^{c_0} B_1^{c_1} \cdots B_{n-1}^{c_{n-1}}.}

Ferner folgt durch Zusammensetzung mit $A_0$:
\Weq{}{10}{\begin{gathered} %
. \end{gathered}}

Daraus geht hervor, dass man aus den Elementen \Go{\Here-e-2-65-8}{(8)} alle Substitutionen von der Form
\[%
\]
zusammensetzen kann, worin $\alpha, \beta, \gamma, \delta$ beliebige Zahlen in $\mathfrak{E}$ sind. Ferner ist
\Weq{e-2-65-11}{11}{%
.}

Nimmt man $\beta$ von Null verschieden an, so kann man $\alpha$ und $\gamma$ so wählen, dass $\alpha\beta + 1$, $-\beta\gamma - 1$ beliebige Zahlen werden, und nach \Go{\Here-e-2-65-11}{(11)} kann man also alle Substitutionen $%
$, worin $\delta$ von Null verschieden ist, aus $A_0, B_h$ zusammensetzen. Die Beschränkung, dass $\delta$ von Null verschieden sei, kann aber nach der Formel
\[%
\]
fallen gelassen werden.

\NFolio{2}{253}Die Gruppe $E$ enthält einen Theiler vom Index $p^n + 1$, der aus allen Substitutionen der Form
\[%
\]
besteht, worin $\beta$ jede beliebige, $\alpha$ jede von Null verschiedene Zahl in $\mathfrak{E}$ bedeutet, und $\delta = \alpha^{-1}$ ist.

Diesem Theiler entspricht eine der Gruppe $E$ isomorphe Permutationsgruppe von $p^n + 1$ Ziffern, die man so bilden kann:

Der lineare Ausdruck
\Weq{e-2-65-12}{12}{\eta = \dfrac{\alpha\xi + \beta}{\gamma\xi + \delta} \quad \text{oder} \quad \xi = \dfrac{\delta\eta - \beta}{-\gamma\eta + \alpha}}
giebt für jede Zahl $\xi$ aus $\mathfrak{E}$ eine entsprechende Zahl $\eta$, ausgenommen, wenn $\gamma\xi + \delta = 0$ ist. Ebenso giebt es zu jedem $\eta$ ein bestimmtes $\xi$, ausgenommen für $\gamma\eta - \alpha = 0$. Um diese Ausnahme zu beseitigen, genügt es, das System $\mathfrak{E}$ durch Hinzufügung \emph{eines} Elementes, das wir „Unendlich“ nennen und mit $\infty$ bezeichnen, zu erweitern. Mit diesem Zeichen wird nach den folgenden Regeln gerechnet, worin $\alpha$ irgend ein Element des erweiterten Systemes $E$\Sic{2x247} bedeutet:
\[\begin{array}{l@{\quad}l}
\alpha + \infty = \alpha - \infty = \infty, & \text{ausser für } \alpha = \infty \\
\alpha \cdot \infty = \infty & \text{\dito}\ \ \text{\dito}\ \ \alpha = 0 \\
\alpha : 0 = \infty & \text{\dito}\ \ \text{\dito}\ \ \alpha = 0 \\
\alpha : \infty = 0 & \text{\dito}\ \ \text{\dito}\ \ \alpha = \infty.
\end{array}\]

Dann führt das Ergebniss jeder Rechnung mit den vier Species immer zu einer bestimmten Zahl des Systems $E$ und nur die Verbindungen $\infty \pm \infty,\Br  0\cdot \infty,\Br  0 : 0,\Br  \infty : \infty$ bleiben ohne Bedeutung.

Nach \Go{\Here-e-2-65-12}{(12)} entspricht dann der Zahl $\xi = -\delta : \gamma$ die Zahl $\eta = \infty$, und der Zahl $\xi = \infty$ die Zahl $\eta = \alpha : \gamma$, und jeder Substitution $A$ in $E$ entspricht eine bestimmte Permutation der $p^n + 1$ Elemente des erweiterten Systemes $\mathfrak{E}$. Man sieht leicht, dass nur die identische Substitution alle diese Elemente ungeändert lässt, und dass folglich auch zwei verschiedene Substitutionen aus $E$ immer verschiedene Permutationen hervorrufen. Der Isomorphismus ist also einstufig.

\NextFolio{2}{254}\WSec{2}{66}{Einfachheit der Gruppe $E$.}{Einfachheit der Gruppe E.}
Die erste Frage bei einer eingehenderen Untersuchung der Gruppe $E$ ist die nach einem etwa vorhandenen Normaltheiler. Es lässt sich beweisen, dass ein solcher Normaltheiler, von zwei ganz einfachen Ausnahmen abgesehen, nicht vorhanden ist.

Nehmen wir an, es sei $G$ ein Normaltheiler von $E$, der wenigstens eine von der Identität verschiedene Substitution
\Weq{}{1}{A = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
enthält. Nach dem Begriffe des Normaltheilers ist dann, wenn $T$ ein beliebiges Element in $E$ ist,
\Weq{e-2-66-2}{2}{TAT^{-1}}
auch in $G$ enthalten, und es ist zu zeigen, dass man auf diese Weise und durch Zusammensetzung solcher Substitutionen alle Elemente von $E$ ableiten kann, woraus dann folgt, dass $G$ mit $E$ identisch sein muss. Es genügt aber dazu, das Vorkommen der erzeugenden Substitutionen $A_0$, $B_h$ [\Go{\Here-e-2-65-8}{\S.\,65, (8)}] in $G$ nachzuweisen.

Wir gehen dazu schrittweise vor.

1) In $G$ kommt eine Substitution von der Form
\Weq{}{3}{\begin{pmatrix} 0, & \beta \\ \gamma, & \delta \end{pmatrix}}
vor. Um dies zu zeigen, bilden wir nach \Go{\Here-e-2-66-2}{(2)}:
\Weq{e-2-66-4}{4}{\begin{pmatrix} \xi, & 1 \\ -1, & 0 \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} 0, & -1 \\ 1, & \xi \end{pmatrix} = \begin{pmatrix} \beta\xi+\delta, & \beta\xi^2+(\delta-\alpha)\xi-\gamma \\ -\beta, & -\beta\xi+\alpha \end{pmatrix}.}

Wenn nun $\beta$ von Null verschieden ist, so kann man $\xi$ aus $\beta\xi+\delta=0$ bestimmen und hat das Ziel erreicht. Ist aber $\beta=0$, so ist nicht gleichzeitig $\gamma=0$, $\delta-\alpha=0$, weil sonst $A$ die identische Substitution wäre; man kann daher $\xi$ so annehmen, dass $(\delta-\alpha)\xi-\gamma$ von Null verschieden ist. Dann hat man durch \Go{\Here-e-2-66-4}{(4)} eine Substitution $A$ in $G$ gebildet, in der $\beta$ nicht Null ist, und auf die man die Formel \Go{\Here-e-2-66-4}{(4)} nun nochmals anwenden kann, um $\alpha$ zu Null zu machen.

2) In $G$ kommt eine Substitution von der Form
\[\begin{pmatrix} 0, & 1 \\ -1, & \xi \end{pmatrix}\]
\NFolio{2}{255}vor. Um dies nachzuweisen, bilden wir nach \Go{\Here-e-2-66-2}{(2)}:
\Weq{}{5}{\begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}\begin{pmatrix} 0, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} \varrho, & -\mu \\ -\nu, & \lambda \end{pmatrix} = \begin{pmatrix} \mu\varrho\gamma-\lambda\nu\beta-\mu\nu\delta, & -\mu^2\gamma+\lambda^2\beta+\lambda\mu\delta \\ \varrho^2\gamma-\nu^2\beta-\varrho\nu\delta, & -\varrho\mu\gamma+\lambda\nu\beta+\lambda\varrho\delta \end{pmatrix},}
und es ist also nur zu zeigen, dass man $\lambda,\mu,\nu,\varrho$ so bestimmen kann, dass die drei Gleichungen:
\Weq{e-2-66-6}{6}{\begin{aligned}
\lambda\varrho-\mu\nu &= 1\\
\mu\varrho\gamma-\lambda\nu\beta-\mu\nu\delta &= 0\\
-\mu^2\gamma+\lambda^2\beta+\lambda\mu\delta &= 1
\end{aligned}}
befriedigt sind. Aus den beiden letzten Gleichungen folgt aber, wenn man sie zuerst mit $\mu,\varrho$, dann mit $\lambda,\nu$ multiplicirt und jedesmal addirt, mit Benutzung der ersten Gleichung:
\Weq{e-2-66-7}{7}{\lambda\beta+\mu\delta = \varrho, \quad \mu\gamma = \nu,}
und wenn man diese Werthe von $\varrho,\nu$ in die erste Gleichung \Go{\Here-e-2-66-6}{(6)} einsetzt:
\Weq{e-2-66-8}{8}{\lambda^2\beta+\lambda\mu\delta-\mu^2\gamma = 1.}

Diese Gleichung kann aber immer befriedigt werden. Denn wegen $\beta\gamma=-1$ kann keine der beiden Zahlen $\beta,\gamma$ verschwinden. Ist nun $\beta$ ein Quadrat, so können wir $\mu=0$ setzen und $\lambda$ aus $\lambda^2\beta=1$ bestimmen. Dies ist \emph{immer} möglich bei $p=2$. Ist aber $p$ ungerade, so erhalten wir, wenn $\beta$ ein Nichtquadrat ist, aus \Go{\Here-e-2-66-8}{(8)}:
\[(2\lambda\beta+\delta\mu)^2+\mu^2(4-\delta^2) = 4\beta.\]

Ist nun zunächst $4-\delta^2$ Nichtquadrat, so kann man $\mu$ aus $\mu^2(4-\delta^2)=4\beta$ und dann $\lambda$ aus $2\lambda\beta+\delta\mu=0$ bestimmen. Ist aber $4-\delta^2$ Quadrat\Sic{2x248}, so zerlege man $4\beta$ nach \Go{\Here-s-2-64}{\S.\,64}, 7. in die Summe aus zwei Quadraten $4\beta=\sigma^2+\tau^2$ und bestimme $\mu$ und $\lambda$ aus
\[\mu^2(4-\delta^2) = \sigma^2, \quad 2\lambda\beta+\delta\mu = \tau.\]

Hat man so $\lambda$ und $\mu$ ermittelt, so erhält man $\varrho$ und $\nu$ aus \Go{\Here-e-2-66-7}{(7)}, und dadurch sind die Gleichungen \Go{\Here-e-2-66-6}{(6)} thatsächlich befriedigt. Damit ist das Ziel erreicht.

3) Die Gruppe $G$ enthält die Substitution
\[A_0 = 
,\]
\NFolio{2}{256}mit alleiniger Ausnahme des Falles $n=1$, $p=2$. Zunächst haben wir in $G$ die Substitutionen
\[%
\]
für jede ungerade ganze Zahl $m$; wenn also $p$ ungerade ist, so können wir $m=p$ annehmen und erhalten $A_0$. Ist aber $p=2$, so haben wir, wenn wir mit $\varrho$ eine noch zu bestimmende Zahl in $\mathfrak{E}$ bezeichnen, folgende Substitutionen in $G$:
\[%
.\]

Da hier nun jede Zahl ein Quadrat ist, so kann man $\varrho^2$ auch durch $\varrho$ ersetzen, und findet also, dass in $G$ die Substitution
\[%
\]
für jedes beliebige von Null verschiedene $\varrho$, und folglich auch die entgegengesetzte Substitution
\[%
\]
vorkommen muss. Bedeuten also $\varrho,\sigma$ zwei von Null verschiedene Zahlen, so haben wir in $G$ auch
\Weq{e-2-66-9}{9}{%
.}

\NFolio{2}{257}Wenn nun $n$ grösser als 1 ist, so kann man $\varrho$ und $1+\varrho$ von Null verschieden annehmen und dann $\sigma=-1:(1+\varrho)$ setzen, wodurch die Substitution \Go{\Here-e-2-66-9}{(9)} in $A_0$ übergeht.

Ist aber $n=1$ und $p=2$, so tritt der \emph{erste Ausnahmefall} ein; denn dann ist immer eine der beiden Zahlen $\varrho$ und $1+\varrho$ gleich Null. Dieser Fall führt auf eine Gruppe $6^{\text{ten}}$ Grades
\[E = %
,\]
in der ein Normaltheiler $3^{\text{ten}}$ Grades enthalten ist:
\[G = %
.\]

Von diesem Ausnahmefalle sehen wir jetzt ab. Wir haben dann weiter:

4) Die Gruppe $G$ enthält jede Substitution von der Form
\Weq{e-2-66-10}{10}{%
,}
worin $\xi$ eine beliebige Zahl in $\mathfrak{E}$ ist, ausgenommen in dem Falle $n=1$, $p=3$.

Denn nach 3) enthält $G$ die Substitution
\[%
,\]
wenn $\varrho$ eine beliebige von Null verschiedene Zahl in $\mathfrak{E}$ ist. Daraus folgt, dass auch
\Weq{e-2-66-11}{11}{%
}
für jedes beliebige $\lambda$ in $G$ vorkommt. Kann man nun $\varrho$ von Null verschieden so annehmen, dass $\varrho^4-1$ nicht verschwindet, so kann man für jedes $\xi$ die Zahl $\lambda$ aus $\lambda(\varrho^4-1)=\xi$ bestimmen, und erhält also aus \Go{\Here-e-2-66-11}{(11)} jede Substitution der Form \Go{\Here-e-2-66-10}{(10)}. Um die Möglichkeit hiervon zu beurtheilen, nehmen wir eine primitive Wurzel $\gamma$ von $\mathfrak{E}$ an und setzen $\varrho=\gamma^h$.

Kann man den Exponenten $h$ so annehmen, dass $4h$ nicht durch $p^n-1$ theilbar ist, so genügt $\varrho$ unserer Forderung. Dies ist immer möglich, wenn $p=2$, $n>1$ ist, und wenn $p^n-1>4$ ist, und es bleiben also nur die beiden Fälle $n=1$, $p=3$ und $n=1$, $p=5$ noch zweifelhaft.

\NFolio{2}{258}In dem Falle $n=1$, $p=5$ haben wir aber in $G$ nach \Go{\Here-e-2-66-2}{(2)}
und 3) die Substitution
\[
,\]
und folglich auch
\Weq{}{12}{%
,}
also, da $\xi$ und folglich auch $-2\xi$ beliebig ist, wieder die Substitutionen \Go{\Here-e-2-66-10}{(10)} und damit also alle Erzeugenden der Gruppe $E$,
und also ist in allen diesen Fällen $G$ mit $E$ identisch und
folglich \emph{die Gruppe $E$ einfach}.

Der Fall $n=1$, $p=3$ bietet aber die zweite wirkliche
Ausnahme. In diesem Falle ist die Gruppe $E$ vom $12^{\text{ten}}$ Grade
und sie hat den Normaltheiler $4^{\text{ten}}$ Grades
\[G =
%
.\]

Um sich davon zu überzeugen, braucht man nur die beiden
Nebengruppen:
\[\begin{aligned}
%
$
zu vergleichen.

Damit ist also allgemein bewiesen, dass, von den beiden
Fällen $n=1$, $p=2$ und $n=1$, $p=3$ abgesehen, die Gruppe $E$
einfach ist. Für die ersten Fälle erhält man für die Grade $g$
dieser einfachen Gruppen:
\[\begin{array}{lll@{\qquad}lll}
n=1, & p=\ 5, & g=\ \ 60 & n=2, & p=2, & g=\ \ 60 \\
     & p=\ 7, & g=\ 168  &      & p=3, & g=\ 360 \\
     & p=11,  & g=\ 660  &      & p=5, & g=7800 \\
     & p=13,  & g=1092   & n=3, & p=2, & g=\ 504 \\
     &        &          &      & p=3, & g=9828 \\
     &        &          & n=4, & p=2, & g=4080\footnotemark{}.
\end{array}\]
\footnotetext{Siehe Bulletin of the New York math. Society. October 1893. In
dem Berichte über den mathematischen Congress in Chicago finden sich
zwei Notizen über diese Gruppen von Cole und Moore.}

\NextFolio{2}{259}\WSec{2}{67}{Congruenzkörper zweiten Grades.}{Congruenzkörper zweiten Grades.}
In jedem Congruenzkörper $\mathfrak{E}_{n,p}$ für den Modul $p$ vom $n^{\text{ten}}$
Grade ist der Congruenzkörper ersten Grades $\mathfrak{E}_{1,p}$, der aus den
nach dem Modul $p$ genommenen rationalen Zahlen besteht, als
Theiler enthalten. Daher ist auch in der Gruppe der linearen
Substitutionen $E_{n,p}$ eine Gruppe als Theiler enthalten, die aus
allen Substitutionen der Form
\Weq{}{1}{A = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \quad ab-cd=1
\Sic{2x249}}
besteht, worin $a, b, c, d$ nach dem Modul $p$ genommene ganze
rationale Zahlen sind.

Diese Gruppe, die als die Gruppe der Modulargleichungen
in der Theorie der elliptischen Functionen auftritt\footnote{Man vergleiche des Verfassers Buch: „Elliptische Functionen und
algebraische Zahlen“. Braunschweig 1891.}, ist das
eigentliche Ziel unserer Betrachtungen. Es bietet aber für die
Untersuchung dieser Gruppe, und besonders für die Aufsuchung
ihrer Theiler, den grössten Vortheil, diese Gruppe nicht selbstständig
für sich zu betrachten, sondern als Theiler einer
Gruppe $E_{2,p}$. Bezeichnen wir nämlich mit $N$ irgend einen feststehenden
quadratischen Nichtrest von $p$, so ist, wie schon oben
bemerkt, $t^2-N$ nach dem Modul $p$ irreducibel, und wir erhalten
einen Congruenzkörper $2^{\text{ten}}$ Grades, wenn wir eine
Galois'sche imaginäre Zahl durch die Gleichung
\Weq{e-2-67-2}{2}{\varepsilon^2 = N}
einführen.

Es soll der Deutlichkeit wegen für die nächsten Betrachtungen
festgesetzt sein, dass die kleinen lateinischen Buchstaben
ganze rationale Zahlen (nach dem Modul $p$ genommen), die wir
hier auch \emph{reelle Zahlen} nennen, die griechischen Buchstaben
Zahlen des Körpers $\mathfrak{E}_{2,p}$ bedeuten sollen.

Dieser Körper $\mathfrak{E}_{2,p}$ hat die für uns sehr wichtige Eigenschaft,
dass \emph{in ihm alle reellen Zahlen Quadrate sind}.

Wenn nämlich $a$ quadratischer Rest von $p$ ist, so können
wir $a=x^2$ setzen, und wenn $b$ quadratischer Nichtrest ist, so
kann $x^2=bN$ befriedigt werden, also $b=(x\varepsilon^{-1})^2$.

\NFolio{2}{260}Eine Zahl von der Form $a\varepsilon$ soll eine \emph{rein imaginäre Zahl} heissen, zwei Zahlen der Form $a+b\varepsilon$, $a-b\varepsilon$ \emph{conjugirt imaginäre Zahlen}. Die Uebertragung dieser Bezeichnungen
aus der Theorie der gewöhnlichen complexen Zahlen
auf die Zahlen des Körpers $\mathfrak{E}_{2,p}$ rechtfertigt sich durch die
Uebereinstimmung der Rechenregeln und kann zu keinem Missverständniss
führen, da in diesen Betrachtungen von den gewöhnlichen
complexen Zahlen nicht die Rede ist.

Weil immer, wenn $N$ ein quadratischer Nichtrest ist,
$N^{\frac{1}{2}(p-1)}=-1$ ist, so folgt aus \Go{\Here-e-2-67-2}{(2)}:
\Weq{e-2-67-3}{3}{\varepsilon^p = -\varepsilon.}

Wendet man den binomischen Satz auf die $p^{\text{te}}$ Potenz des
Binoms $\alpha=a+b\varepsilon$ an, und beachtet, dass alle Binomialcoëfficienten,
mit Ausnahme des ersten und des letzten, durch $p$
theilbar, also hier $=0$ sind, dass ferner nach dem Fermat'schen
Satze $a^p=a$, $b^p=b$ ist, so ergiebt sich nach \Go{\Here-e-2-67-3}{(3)}:
\Weq{e-2-67-4}{4}{\alpha = a+b\varepsilon, \quad \alpha^p = a-b\varepsilon,}
und folglich durch Multiplication:
\Weq{e-2-67-5}{5}{\alpha^{p+1} = a^2 - Nb^2,}
woraus folgt, dass $\alpha^{p+1}$ immer eine reelle Zahl ist.

\emph{Ist $\gamma$ eine primitive Wurzel des Körpers $\mathfrak{E}_{2,p}$ [\Go{\Here-e-2-64-8}{\S.\,64, (8)}],
so ist $\gamma^r$ dann und nur dann reell, wenn $r$ durch $p+1$
theilbar ist, und $\gamma^{p+1}$ ist eine primitive Wurzel der
Primzahl $p$ im gewöhnlichen Sinne}.

\emph{Die nothwendige und hinreichende Bedingung
dafür, dass eine Zahl $\alpha$ in $\mathfrak{E}_{2,p}$ reell ist, besteht in der
Gleichung $\alpha^p=\alpha$}.

\emph{Jede reelle Zahl ist als $(p+1)^{\text{te}}$ Potenz einer Zahl
in $\mathfrak{E}_{2,p}$ darstellbar}.

Denn dass $\gamma^r$ reell ist, wenn $r$ durch $p+1$ theilbar ist,
folgt aus \Go{\Here-e-2-67-5}{(5)}. Dass es aber nicht anders reell sein kann, ergiebt
sich daraus, dass nach dem Fermat'schen Satze jede reelle von
Null verschiedene Zahl der Bedingung $a^{p-1}=1$ genügt, dass
also, wenn $\gamma^r$ reell ist, $\gamma^{r(p-1)}=1$ sein muss, und es muss
daher $r(p-1)$ durch $p^2-1$ und folglich $r$ durch $p+1$ theilbar
sein. Da ferner $\gamma^{r(p+1)}$ nur dann $=1$ ist, wenn $r$ durch $p-1$
theilbar ist, so ist $\gamma^{p+1}$ primitive Wurzel von $p$.

\emph{Auch der Begriff der Einheitswurzeln lässt sich auf
die Zahlen des Körpers $\mathfrak{E}_{2,p}$ übertragen}.

\NFolio{2}{261}Ist $m$ ein Theiler von $p^2-1$, und
\[\varrho = \gamma^{\frac{p^2-1}{m}},\]
so ist $\varrho^m=1$ und es giebt keine niedrigere als die $m^{\text{te}}$
Potenz von $\varrho$, die gleich 1 wird. Daher nennen wir $\varrho$ eine
primitive $m^{\text{te}}$ Einheitswurzel (in $\mathfrak{E}_{2,p}$). Alle anderen $m^{\text{ten}}$
Einheitswurzeln sind dann Potenzen $\varrho^s$ von $\varrho$ und unter diesen
sind die und nur die primitiv, bei denen $s$ relativ prim zu $m$ ist.

Dies folgt daraus, dass jede von Null verschiedene Zahl $\xi$
in der Form $\xi=\gamma^r$ darstellbar ist, und dass $\xi^m=\gamma^{rm}$ dann
und nur dann $=1$ ist, wenn $rm$ durch $p^2-1$ theilbar ist.

Jede von Null verschiedene Zahl in $\mathfrak{E}_{2,p}$ ist eine Einheitswurzel
vom Grade $p^2-1$.

\WSec{2}{68}{Die reelle lineare Congruenzgruppe $L_p$.}{Die reelle lineare Congruenzgruppe Lp.}
Wir gehen nun, mit diesen Hülfsmitteln ausgestattet, an die
Untersuchung der reellen Congruenzgruppe $L_p$, die aus allen
Substitutionen der Form
\[A = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\]
besteht, worin $a, b, c, d$ reelle, nach dem Modul $p$ genommene
ganze Zahlen sind, die der Bedingung $ad-bc\equiv 1$ genügen.
Die Gruppe $L_p$ ist nach der früheren Bezeichnung mit $E_{1,p}$ zu
bezeichnen, und ihr Grad ist, wenn wir den Fall $p=2$ ausschliessen:
\[\frac{p(p^2-1)}{2}.\]

Sind $A, U$ irgend zwei Elemente aus einer Gruppe, so haben
wir schon früher
\[U^{-1}AU = A'\]
das durch $U$ aus $A$ transformirte Element genannt. $A'^2, A'^3, \ldots$
sind transformirt aus $A^2, A^3, \ldots$, woraus folgt, dass alle aus
einander durch Transformation gewonnenen Elemente denselben
Grad haben. Entnehmen wir die Elemente $A$ aus irgend einer
Gruppe $G$, so bilden die transformirten Elemente eine mit $G$
isomorphe Gruppe
\[U^{-1}GU = G',\]
die wir die transformirte Gruppe von $G$ nennen.

\NFolio{2}{262}Es möge nun $A$ irgend ein Element der Gruppe $L_p$ sein,
und $U = \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ ein Element aus $E_{2,p}$. Wir wollen aus $A$ durch
Transformation mit $U$ eine gewisse Normalform ableiten.

Es soll zunächst versucht werden, $A$ in die Normalform
\Weq{e-2-68-1}{1}{S = \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}}
zu transformiren. Aus der Gleichung
\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix} = \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix} \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}\]
erhält man
\Weq{e-2-68-2}{2}{\begin{aligned}
&(a-\sigma)\,\lambda + b\,\nu = 0, \quad (a-\sigma^{-1})\,\mu + b\,\varrho = 0,\\
&c\,\lambda + (d-\sigma)\,\nu = 0, \quad\ \ c\,\mu + (d-\sigma^{-1})\,\varrho = 0,
\end{aligned}}
und daraus ergiebt sich, dass $\sigma$ und $\sigma^{-1}$ die Wurzeln der quadratischen
Gleichung
\[(a-\sigma)\,(d-\sigma) - b\,c = 0\]
oder
\Weq{e-2-68-3}{3}{\sigma^2 - \sigma\,(a+d) + 1 = 0}
sein müssen. Hat man $\sigma$ und $\sigma^{-1}$ hieraus bestimmt, so findet
man aus \Go{\Here-e-2-68-2}{(2)} die Verhältnisse $\lambda : \nu$ und $\mu : \varrho$. Die Grössen $\lambda, \mu, \nu, \varrho$
selbst sind dann noch so zu bestimmen, dass $\lambda\varrho - \mu\nu = 1$ wird.
Dies ist immer möglich, wenn die aus \Go{\Here-e-2-68-2}{(2)} bestimmten Werthe
nicht die Gleichung $\lambda\varrho = \mu\nu$ erfüllen. Sind $b$ und $c$ beide $= 0$,
so hat $A$ schon die Form \Go{\Here-e-2-68-1}{(1)}. Ist aber eine der beiden Zahlen
$b, c$, etwa $b$, von Null verschieden, so ergiebt sich aus \Go{\Here-e-2-68-2}{(2)}:
\Weq{e-2-68-4}{4}{\frac{\nu}{\lambda} = -\frac{(a-\sigma)}{b}, \quad \frac{\varrho}{\mu} = -\frac{(a-\sigma^{-1})}{b},}
und es kann nur dann $\lambda\varrho = \mu\nu$ oder $\nu : \lambda = \varrho : \mu$ sein, wenn
$\sigma = \sigma^{-1}$, also $\sigma = \pm 1$ ist, d.\,h. nach \Go{\Here-e-2-68-3}{(3)}, wenn $a + d = \pm 2$ ist.

Die Gleichung \Go{\Here-e-2-68-3}{(3)} ist aber im Körper $\mathfrak{E}_{2,p}$ immer lösbar, weil
jede \emph{reelle} Zahl in diesem Körper ein Quadrat ist, und ergiebt
\Weq{e-2-68-5}{5}{\begin{aligned}
\sigma &= \frac{a+d}{2} + \sqrt{\left(\frac{a+d}{2}\right)^2 - 1}\\
\sigma^{-1} &= \frac{a+d}{2} - \sqrt{\left(\frac{a+d}{2}\right)^2 - 1}
\end{aligned}}

\NFolio{2}{263}Wir kommen also zu dem ersten Resultate:

1. \emph{Eine Substitution $A$ ist immer auf die Normalform $S$ transformirbar, wenn $a+d$ nicht $=\pm 2$
ist. $\sigma$ ist reell oder imaginär, je nachdem $(a+d)^2 - 4$ quadratischer Rest oder Nichtrest
von $p$ ist.}

In dem noch übrigen Falle, wo $a+d = \pm 2$ ist, lässt sich
die Normalform $S$ nicht herstellen; dagegen können wir $A$ in
diesem Falle auf eine andere Normalform, nämlich
\Weq{}{6}{T = \begin{pmatrix} 1, & t \\ 0, & 1 \end{pmatrix}}
bringen, in der $t$ reell ist.

Um dies zu beweisen, können wir zunächst
\Weq{e-2-68-7}{7}{a + d = +2}
annehmen, weil der andere Fall $a+d = -2$ durch Aenderung
aller Vorzeichen von $a, b, c, d$ auf diesen zurückgeführt wird.

Aus \Go{\Here-e-2-68-7}{(7)} aber folgt noch
\Weq{e-2-68-8}{8}{a - 1 = -(d-1), \quad (a-1)(d-1) = b\,c.}

Wenn also zunächst $b$ oder $c = 0$ ist, so ist $a = d = 1$
und wir haben entweder
\[A = \begin{pmatrix} 1, & b \\ 0, & 1 \end{pmatrix},\]
was schon die Normalform $T$ hat, oder
\[A = \begin{pmatrix} 1, & 0 \\ c, & 1 \end{pmatrix} = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 1, & -c \\ 0, & 1 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\]
so dass $\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix} A \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}$ die Normalform $T$ hat. Sind aber $b$ und $c$ von Null verschieden,
so erhalten wir aus \Go{\Here-e-2-68-8}{(8)} die Transformation
\[\begin{pmatrix} (d-1)\,b^{-1}, & 0, \\ -1, & (a-1)\,c^{-1} \end{pmatrix} \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \begin{pmatrix} (a-1)\,c^{-1}, & 0, \\ 1, & (d-1)\,b^{-1} \end{pmatrix} = \begin{pmatrix} 1, & -c \\ 0, & 1 \end{pmatrix},\]
was die Form $T$ hat. Damit ist also bewiesen:

2. \emph{Eine Substitution $A$, in der $a+d = \pm 2$ ist, kann immer durch
Transformation auf die Normalform $T$ gebracht werden.}

\NFolio{2}{264}Hiernach lassen sich leicht die Grade der Elemente unserer
Gruppe bestimmen. Wir haben dabei drei Fälle zu unterscheiden.

I. $a + d = \pm 2$. Jede Substitution dieser Art lässt sich
in die Normalform $T$ transformiren. Es ist aber für jeden
Exponenten $r$
\[T^r = \begin{pmatrix} 1, & r\,t \\ 0, & 1 \end{pmatrix},\]
und folglich ist der Grad dieser Substitution $p$, ausser
wenn $t = 0$, also $T$ die identische Substitution ist.

Die Anzahl der Elemente dieser Art ist leicht zu bestimmen.
Nehmen wir zunächst $c = 0$, so können wir $b$ beliebig wählen
und für $a, d$ erhalten wir aus $a + d = \pm 2$, $a\,d = 1$ die beiden
Bestimmungen $a = d = \pm 1$. Dies giebt $2p$ Formen, die identische
Substitution eingeschlossen. Nehmen wir sodann $a$ und $c$
beliebig, jedoch $c$ von Null verschieden, was $p\,(p-1)$ Möglichkeiten
giebt, so folgt aus $a\,d - b\,c = 1$
\[b = -c^{-1} + a\,d\,c^{-1},\]
und zu jedem $a$ kann $d$ auf zwei Arten bestimmt werden. Die
Gesammtzahl $2\,p^2$, die wir so erhalten, ist noch zu halbiren, weil
hier die Substitutionen als zwei verschiedene auftreten, in denen
alle Zeichen entgegengesetzt sind; und wir erhalten also $p^2$ Substitutionen
dieser Art (die identische eingeschlossen).

II. $(a+d)^2 - 4$ quadratischer Rest von $p$. Eine solche
Substitution lässt sich in die Normalform $S$ transformiren
mit reellem $\sigma$.

Verstehen wir unter $\gamma$ eine primitive Wurzel des Körpers
$\mathfrak{E}_{2,p}$, so ist
\[\gamma^{\frac{p^2-1}{2}} = -1,\]
und wir können $r$ so bestimmen, dass
\[\sigma = \gamma^{r(p+1)}, \quad \sigma^{\frac{p-1}{2}} = (-1)^r\]
wird (\Go{\Here-s-2-67}{\S.\,67}). Nach \Go{\Here-e-2-68-5}{(5)} erhalten wir dann
\Weq{e-2-68-9}{9}{a + d = \gamma^{r(p+1)} + \gamma^{-r(p+1)},}
und weil nach \Go{\Here-e-2-68-5}{(5)} die beiden Werthe $\sigma, \sigma^{-1}$, von der Reihenfolge
abgesehen, durch $a+d$ bestimmt sind, so werden zwei Werthe
des Ausdrucks \Go{\Here-e-2-68-9}{(9)} nur dann einander gleich oder entgegengesetzt,
wenn die entsprechenden Werthe, mit positivem oder
\NFolio{2}{265}negativem Zeichen genommen, von $r$ nach dem Modul $\frac{1}{2}(p-1)$
congruent sind. Man erhält daher alle von einander und von
$\pm 2$ verschiedenen Werthe dieses Ausdruckes, wenn man
\Weq{e-2-68-10}{10}{r = 1, 2, \cdots \frac{p-3}{2}}
setzt. Da hier für jeden Exponenten $k$
\[S^k = \begin{pmatrix} \sigma^k, & 0 \\ 0, & \sigma^{-k} \end{pmatrix}\]
ist, so ist der Grad von $S$, und also auch von jeder Substitution
der II$^{\text{ten}}$ Art entweder $\frac{1}{2}(p-1)$ oder ein Theiler davon, je
nachdem $r$ relativ prim zu $\frac{1}{2}(p-1)$ ist oder nicht.

Um die Anzahl dieser Substitutionen zu bestimmen, verfahren
wir wie oben. Ist zunächst $c = 0$, so ergiebt sich
\[a = \gamma^{\pm r(p+1)}, \quad d = \gamma^{\mp r(p+1)},\]
und $b$ kann $p$ Werthe haben. Die Zahl $r$ hat die Werthe \Go{\Here-e-2-68-10}{(10)},
und also ergeben sich hiernach $p\,(p-3)$ Substitutionen. Ist
dann $c$ von Null verschieden, so ist $p\,(p-1)$ die Anzahl der
verschiedenen Annahmen über $a, c$. Ist $a$ angenommen, so können
wir $d$ aus \Go{\Here-e-2-68-9}{(9)} bestimmen und
\[b = -c^{-1} + a\,d\,c^{-1},\]
setzen, woraus wir $\frac{1}{2}\,p\,(p-1)(p-3)$ Bestimmungen erhalten,
also mit den für $c = 0$ gezählten zusammen $\frac{1}{2}\,p\,(p-3)(p+1)$.
Auch diese Zahl ist noch zu halbiren, so dass wir
\[\frac{1}{4}\,p\,(p-3)(p+1)\]
Substitutionen der II$^{\text{ten}}$ Art erhalten.

III. $(a+d)^2 - 4$ quadratischer Nichtrest von $p$. In diesem
Falle ist $\sigma$ nicht reell, aber mit seinem reciproken Werth
conjugirt. Also ist nach \Go{\Here-e-2-67-4}{\S.\,67, (4)} $\sigma^p = \sigma^{-1}$, und folglich
\[\sigma^{\frac{p+1}{2}} = \pm 1.\]

Daraus ergiebt sich, dass der Grad einer solchen Substitution
$\frac{1}{2}(p+1)$ oder ein Theiler dieser Zahl ist.

In diesem dritten Falle setzen wir
\Weq{e-2-68-11}{11}{\begin{aligned}
&\sigma = \gamma^{r(p-1)}, \quad a+d = \gamma^{r(p-1)} + \gamma^{-r(p-1)}\\
&r = 1, 2, \ldots, \tfrac{1}{2}(p-1).
\end{aligned}}

Hier kann der Fall $c = 0$ oder $b = 0$ nicht vorkommen,
weil sich aus $a\,d = 1$ ergeben würde, dass $a = \sigma^{\pm 1}$, $d = \sigma^{\mp 1}$
\NFolio{2}{266}sein müsste, und es würden $a$ und $d$ nicht reell ausfallen. Also
nehmen wir für $a$ und $c$, wie oben, die $p\,(p-1)$ verschiedenen
Werthsysteme, und erhalten aus \Go{\Here-e-2-68-11}{(11)} für jedes von ihnen
$\tfrac{1}{2}(p-1)$ Bestimmungen von $b$ und $d$; auch diese Zahl ist zu
halbiren und es ergeben sich
\[\tfrac{1}{4}p\,(p-1)\,(p-1)\]
Substitutionen der III\textsuperscript{ten} Art. Die Gesammtzahl aller Substitutionen
der Gruppe $L_p$ ist hiernach, wie es sein muss,
\[p^2 + \tfrac{1}{4}p\,(p-3)\,(p+1) + \tfrac{1}{4}p\,(p-1)^2 = \tfrac{1}{2}p\,(p^2-1).\]

\WSec{2}{69}{Imaginäre Form der Gruppe $L_p$.}{Imaginäre Form der Gruppe Lp.}
Die Substitutionen der beiden ersten Arten der Gruppe $L_p$
haben die Eigenschaft, dass die ihnen entsprechende Normalform
$T$ oder $S$ gleichfalls in $L_p$ enthalten ist, und dass man sie
in diese Normalformen transformiren kann durch \emph{reelle} Substitutionen, d.\,h. durch Substitutionen, die selbst in $L_p$ vorkommen. Beides trifft bei den Substitutionen der dritten Art
nicht zu.

Man kann aber, wie wir jetzt beweisen werden, die ganze
Gruppe $L_p$ in eine andere Gruppe $\Lambda_p$ so transformiren, dass $\Lambda_p$ ein
mit $L_p$ \emph{isomorpher Theiler der Gruppe} $E_{2,p}$ ist, dass die
Normalformen der Transformationen dritter Art in $\Lambda_p$ enthalten
sind und dass jede Substitution dritter Art in $\Lambda_p$ in die
Normalform transformirt werden kann durch Substitutionen von
$\Lambda_p$ selbst.

Um eine solche Transformation von $L_p$ zu finden, betrachten
wir die Substitution
\Weq{e-2-69-1}{1}{S = 
}
unter der Voraussetzung, dass $\sigma$ und $\sigma^{-1}$ conjugirt imaginär
sind, und suchen die Substitution
\Weq{e-2-69-2}{2}{R = %
}
so zu bestimmen, dass
\Weq{e-2-69-3}{3}{R\,S\,R^{-1}}
\NFolio{2}{267}reell wird. Es ergiebt sich aber nach \Go{\Here-e-2-69-1}{(1)} und \Go{\Here-e-2-69-2}{(2)}
\[R\,S\,R^{-1} = %
,\]
und dies wird reell, wenn $\lambda\mu$ und $\varrho\nu$ rein imaginär, $\lambda\varrho$ und
$-\mu\nu$ conjugirt imaginär sind. Diesen Bedingungen kann man
auf mehrfache Art genügen: am einfachsten wohl, und zwar
zugleich so, dass die Determinante von $R = 1$ wird, wenn man
\Weq{e-2-69-4}{4}{R = %
}
setzt. Ist andererseits
\[A = %
\]
eine beliebige reelle Substitution aus $L_p$, so ergiebt sich nach \Go{\Here-e-2-69-4}{(4)}
wegen $\varepsilon^2 = N$:
\[R^{-1}\,A\,R =\]
\Weq{e-2-69-5}{5}{\Tight %
,}
wofür wir auch
\Weq{e-2-69-6}{6}{\mathrm{A} = %
, \quad \alpha\alpha'+N\beta\beta' = 1}
setzen, worin $\alpha,\alpha'$ und $\beta,\beta'$ zwei conjugirt imaginäre Paare
sind, so dass nach \Go{\Here-e-2-65-4}{\S.\,65, (4)} $\alpha' = \alpha^p$\Sic{2x250}, $\beta' = \beta^p$ gesetzt werden
kann.

Wenn wir umgekehrt irgend eine Substitution $\mathrm{A}$ von der
Form \Go{\Here-e-2-69-6}{(6)} nehmen, so ergiebt sich
\[A = R\,\mathrm{A}\,R^{-1} =\]
\Weq{e-2-69-7}{7}{\Tight %
}
als eine \emph{reelle} Substitution aus $L_p$.

\emph{Daraus geht hervor, dass, wenn $A$ die ganze Gruppe $L_p$
durchläuft, die durch \Go{\Here-e-2-69-5}{(5)} und \Go{\Here-e-2-69-6}{(6)} bestimmte Substitution $\mathrm{A}$ eine
mit $L_p$ isomorphe Gruppe durchläuft, die wir mit $\Lambda_p$ bezeichnen}.

\NFolio{2}{268}In der Gruppe $\Lambda_p$ ist die Normalform $S$ für die Substitutionen
dritter Art enthalten.

Nehmen wir nun eine Substitution $\mathrm{A}$ von der dritten Art in
der Gruppe $\Lambda_p$ an, so können wir sie, wie jetzt noch nachgewiesen
werden soll, durch Transformation mit einer Substitution
$U$, die selbst der Gruppe $\Lambda_p$ angehört, in die Normalform
transformiren. Denn setzen wir
\Weq{}{8}{\mathrm{A} = \begin{pmatrix} \alpha, & \beta \\ -N\beta', & \alpha' \end{pmatrix}, \quad U = \begin{pmatrix} \lambda, & \mu \\ -N\mu', & \lambda' \end{pmatrix},}
\Weq{}{9}{\Tight \alpha\alpha'+N\beta\beta' = 1, \qquad \lambda\lambda'+N\mu\mu' = 1,}
worin $\lambda,\lambda'$ und $\mu,\mu'$ conjugirte Paare sind, so erhalten die
Gleichungen \Go{\Here-e-2-68-3}{(3)}, \Go{\Here-e-2-68-4}{(4), \S.\,68} die Form:
\Weq{e-2-69-10}{10}{(\sigma-\alpha)(\sigma-\alpha')+N\beta\beta' = \sigma^2-\sigma(\alpha+\alpha')+1 = 0,}
\Weq{e-2-69-11}{11}{\Tight N\,\dfrac{\mu'}{\lambda} = \dfrac{\alpha-\sigma}{\beta}, \qquad \dfrac{\lambda'}{\mu} = -\dfrac{\alpha-\sigma^{-1}}{\beta},}
und die Gleichung \Go{\Here-e-2-69-10}{(10)} muss, da $\mathrm{A}$ von der dritten Art sein
soll, zwei zu einander reciproke, conjugirt imaginäre Wurzeln
haben.

Aus der zweiten Gleichung \Go{\Here-e-2-69-11}{(11)} folgt aber durch Uebergang
zu den conjugirt imaginären Zahlen
\[\dfrac{\lambda}{\mu'} = -\dfrac{\alpha'-\sigma}{\beta'},\]
und dies ist nach \Go{\Here-e-2-69-10}{(10)} eine Folge der ersten Gleichung \Go{\Here-e-2-69-11}{(11)}.
Setzen wir also
\[N\mu' = \varkappa\,(\alpha-\sigma), \qquad N\mu = \varkappa'\,(\alpha'-\sigma^{-1})\]
\[\Tight \lambda = \varkappa\beta, \qquad \lambda' = \varkappa'\beta',\]
worin $\varkappa,\varkappa'$ zwei conjugirt imaginäre Zahlen sind, so sind die
Gleichungen \Go{\Here-e-2-69-11}{(11)} befriedigt, und man kann dann $\varkappa\varkappa'$ noch so
bestimmen, dass $\lambda\lambda'+N\mu\mu' = 1$ wird.

Daraus ergiebt sich noch ein wichtiges Resultat. Bezeichnen
wir mit $\gamma$ eine primitive Wurzel des Körpers $\mathfrak{E}_{2,p}$, so können
wir für die Substitutionen der Normalform für die zweite und
dritte Art die Ausdrücke annehmen (\Go{\Here-s-2-68}{\S.\,68}):
\[S_2^r = \begin{pmatrix} \gamma^{(p+1)r}, & 0 \\ 0, & \gamma^{-(p+1)r} \end{pmatrix}, \qquad S_3^r = \begin{pmatrix} \gamma^{(p-1)r}, & 0 \\ 0, & \gamma^{-(p-1)r} \end{pmatrix}.\]

Ist nun $A$ eine Substitution zweiter Art aus $L_p$ und $\mathrm{A}$ eine
\NFolio{2}{269}Substitution dritter Art aus $\Lambda_p$, so können wir die Substitutionen
$U$, $V$ aus $L_p$ oder aus $\Lambda_p$ so bestimmen, dass
\[A = U\,S_2^r\,U^{-1}, \qquad \mathrm{A} = V\,S_3^r\,V^{-1}.\]
Setzen wir also, dem Werth $r=1$ entsprechend,
\[A_1 = U\,S_2\,U^{-1}, \qquad \mathrm{A}_1 = V\,S_3\,V^{-1},\]
so ergiebt sich
\[A = A_1^r, \qquad \mathrm{A} = \mathrm{A}_1^r,\]
und $A_1$ kommt in $L_p$, $\mathrm{A}_1$ in $\Lambda_p$ vor.

Ist ferner $B$ eine Substitution erster Art aus $L_p$, so kann
man wieder, wenn man
\[T_1 = \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\]
setzt, $U$ aus $L_p$ so bestimmen, dass
\[B = U\,T_1^r\,U^{-1} = B_1^r\]
wird. Hieraus ergiebt sich der Satz:

\emph{Man kann in der Gruppe $L_p$ (oder $\Lambda_p$) die Substitutionen
der ersten, zweiten und dritten Art mit Hinzuziehung
der Identität in Cyklen von $p$, $\dfrac{p-1}{2}$, $\dfrac{p+1}{2}$
Gliedern anordnen.}

Zwei solche Cyklen können ausser dem Einheitselemente
kein Glied gemein haben.

Dies ist zunächst evident bei den Substitutionen der ersten
Art, deren Grad gleich $p$ ist; denn bei diesen lässt sich der
ganze Cyklus durch Potenzirung aus einem beliebigen von der
Einheit verschiedenen Elemente ableiten.

Wenn aber in zwei Cyklen der zweiten oder dritten Art ein
gemeinsames Element vorkommt, so kann die Gruppe so transformirt
werden, dass die beiden Cyklen die Gestalt bekommen:
\Weq{e-2-69-12}{12}{\begin{aligned} &1, \quad U\,S\,U^{-1}, \quad U\,S^2\,U^{-1}, \ \ldots \\ &1, \quad S, \quad S^2, \ \ldots, \end{aligned}}
worin $S = \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}$ die Normalform hat.

Ist nun für irgend zwei von Null verschiedene Exponenten
$r,t$
\[S^r = U\,S^t\,U^{-1},\]
\NFolio{2}{270}so ergiebt sich, wenn $U = \begin{pmatrix}\lambda, & \mu\\ \nu, & \varrho\end{pmatrix}$ gesetzt wird, als Bedingung
\[\begin{aligned}
\sigma^r\lambda &= \pm\sigma^t\lambda, & \sigma^r\mu &= \pm\sigma^{-t}\mu\\
\sigma^{-r}\nu &= \pm\sigma^t\nu, & \sigma^{-r}\varrho &= \pm\sigma^{-t}\varrho,
\end{aligned}\]
wo überall dasselbe Zeichen gelten muss. Daraus folgt, dass entweder
\[\sigma^r = \pm\sigma^t, \quad \nu = 0, \quad \mu = 0, \quad \lambda\varrho = 1\]
oder
\[\sigma^r = \pm\sigma^{-t}, \quad \lambda = 0, \quad \varrho = 0, \quad \mu\nu = -1\]
sein muss, und dann ergiebt sich:
\[USU^{-1} = S \quad \text{oder} \quad = S^{-1},\]
und in beiden Fällen stimmen also die beiden Cyklen \Go{\Here-e-2-69-12}{(12)} vollständig mit einander überein.

Hiernach ergiebt sich aus den Zahlen am Schluss des \Go{\Here-s-2-68}{\S.\,68} für die Anzahl der Cyklen erster, zweiter und dritter Art:
\[p+1, \quad \frac{p(p+1)}{2}, \quad \frac{p(p-1)}{2}.\]

Es ist zweckmässig, neben den Gruppen $L_p$ und $\Lambda_p$ noch eine dritte Gruppe in $E_{2,p}$ zu betrachten, die mit diesen isomorph ist, wenn sie sich auch nicht durch Transformation darauf zurückführen lässt.

Da $N$ reell ist, so können wir nach \Go{\Here-s-2-67}{\S.\,67} eine Zahl $\nu$ in $\mathfrak{E}_{2,p}$ so bestimmen, dass $N = \nu^{p+1}$ ist. Wir lassen nun der Substitution
\[\mathrm{A} = \begin{pmatrix}\alpha, & \beta\\ -N\beta^p, & \alpha^p\end{pmatrix}\]
aus $\Lambda_p$ eine Substitution $B$ entsprechen, die so gebildet ist:
\Weq{e-2-69-13}{13}{B = \begin{pmatrix}\alpha, & \nu\beta\\ -\nu^p\beta^p, & \alpha^p\end{pmatrix}, \quad \alpha^{p+1} + N\beta^{p+1} = 1.}

Setzen wir zwei Substitutionen $B$, $B_1$ von der Form \Go{\Here-e-2-69-13}{(13)} zusammen, so erhalten wir
\[\begin{aligned}
BB_1 &= \begin{pmatrix}\alpha, & \nu\beta\\ -\nu^p\beta^p, & \alpha^p\end{pmatrix}\begin{pmatrix}\alpha_1, & \nu\beta_1\\ -\nu^p\beta_1^p, & \alpha_1^p\end{pmatrix}\\
&= \begin{pmatrix}\alpha\alpha_1 - N\beta\beta_1^p, & \nu(\alpha\beta_1+\beta\alpha_1^p)\\ -\nu^p(\beta^p\alpha_1+\alpha^p\beta_1^p), & \alpha^p\alpha_1^p - N\beta^p\beta_1\end{pmatrix};
\end{aligned}\]
darin sind
\[\alpha\alpha_1 - N\beta\beta_1^p, \quad \alpha^p\alpha_1^p - N\beta^p\beta_1 \quad \text{und} \quad \alpha\beta_1+\beta\alpha_1^p, \quad \beta^p\alpha_1+\alpha^p\beta_1^p\]
\NFolio{2}{271}zwei conjugirte Paare, und daher hat $BB_1$ auch die Form \Go{\Here-e-2-69-13}{(13)} und steht in derselben Beziehung zu $\mathrm{A}\mathrm{A}_1$, wie $B$ zu $\mathrm{A}$ und $B_1$ zu $\mathrm{A}_1$.

\emph{Daraus geht hervor, dass die Gesammtheit der Substitutionen $B$ eine mit $\Lambda_p$ isomorphe Gruppe bildet, und diese Gruppe wollen wir mit $\Gamma_p$ bezeichnen.}

Setzen wir $\beta$ an Stelle von $\nu\beta$ und bezeichnen mit $\alpha', \beta'$ die zu $\alpha, \beta$ conjugirten Grössen, so können wir die Substitutionen der Gruppe $\Gamma_p$ auch in der einfacheren Form annehmen:
\Weq{e-2-69-14}{14}{B = \begin{pmatrix}\alpha, & \beta\\ -\beta', & \alpha'\end{pmatrix}, \quad \alpha\alpha' + \beta\beta' = 1.}

Um von einer dieser Substitutionen $B$ zu der entsprechenden reellen Substitution $A$ überzugehen, leitet man zunächst aus \Go{\Here-e-2-69-14}{(14)} die entsprechende Substitution $\mathrm{A}$ her:
\Weq{}{15}{\mathrm{A} = \begin{pmatrix}\alpha, & \nu^{-1}\beta\\ -\nu\beta', & \alpha'\end{pmatrix},}
und bildet daraus nach \Go{\Here-e-2-69-3}{(3)} und \Go{\Here-e-2-69-7}{(7)}:
\Weq{}{16}{A = R\mathrm{A}R^{-1}.}

Trotz des Isomorphismus lässt sich die Gruppe $\Gamma_p$ nicht in $L_p$ oder $\Lambda_p$ transformiren, wenigstens nicht durch Substitutionen, deren Zahlen dem Körper $\mathfrak{E}_{2,p}$ angehören. Man müsste, um die Transformation auszuführen, in einen höheren Körper gehen, in dem \emph{alle} Zahlen von $\mathfrak{E}_{2,p}$ Quadrate sind.

\WSec{2}{70}{Divisoren der Gruppe $L_p$, deren Grad durch $p$ theilbar ist.}{Divisoren der Gruppe Lp, deren Grad durch p theilbar ist.}
Es ist ein Problem von grösstem Interesse, alle Divisoren der Gruppe $L_p$ zu bestimmen. Von der Lösung dieses Problems hängt es ab, in welcher Weise man die Gruppe $L_p$ durch Permutationen von Ziffern darstellen kann, bei welchen algebraischen Gleichungen also diese Gruppen auftreten können (\Go{\Here-s-2-28}{\S.\,28}, 2.).

Die cyklischen Gruppen, die in $L_p$ enthalten sind, haben wir in den vorangehenden Paragraphen schon betrachtet. Wir haben gesehen, dass der Grad einer cyklischen Gruppe entweder gleich $p$ oder ein Theiler von $\tfrac{1}{2}(p-1)$ oder von $\tfrac{1}{2}(p+1)$
\NFolio{2}{272}ist, und jeder Theiler dieser Zahlen tritt auch unter den Graden der cyklischen Gruppen auf. Der Index eines cyklischen Theilers kann niemals kleiner sein als $\tfrac{1}{2}(p^2-1)$, $p(p+1)$, $p(p-1)$.

Wenn der Grad eines Theilers $G$ von $L_p$ durch $p$ theilbar ist, so enthält er eine cyklische Gruppe vom Grade $p$, und wir können nach \Go{\Here-s-2-68}{\S.\,68} die Gruppe $G$ so transformiren, dass diese cyklische Gruppe aus den Substitutionen
\[T = \begin{pmatrix}1, & t\\ 0, & 1\end{pmatrix}, \quad t = 0, 1, 2, \ldots, p-1\]
besteht. Wenn nun $G$ noch eine Substitution
\[A = \begin{pmatrix}a, & b\\ c, & d\end{pmatrix}\]
enthält, in der $c$ von Null verschieden ist, so kommt darin auch
\Weq{e-2-70-1}{1}{\begin{pmatrix}1, & -ac^{-1}\\ 0, & 1\end{pmatrix}\begin{pmatrix}a, & b\\ c, & d\end{pmatrix}\begin{pmatrix}1, & -dc^{-1}\\ 0, & 1\end{pmatrix} = \begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix}}
vor. Daraus folgt weiter, dass auch
\[\begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix}\begin{pmatrix}1, & t\\ 0, & 1\end{pmatrix}\begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix} = \begin{pmatrix}1, & 0\\ -c^2 t, & 1\end{pmatrix},\]
und mithin jede Substitution
\[U = \begin{pmatrix}1, & 0\\ u, & 1\end{pmatrix}, \quad u = 0, 1, 2, \ldots, p-1\]
vorkommt. Setzt man $U$ für $u = -1$ an Stelle von $A$ in die Formel \Go{\Here-e-2-70-1}{(1)}, so folgt, dass $G$ auch die Substitution $\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}$ enthält, die mit $U$ zusammen ein System erzeugender Elemente von $L_p$ giebt (\Go{\Here-s-2-65}{\S.\,65}), so dass also $G$ mit $L_p$ identisch ist. Es folgt hieraus, dass $G$, wenn es nicht mit $L_p$ identisch sein soll, nur Substitutionen von der Form
\[A = \begin{pmatrix}a, & b\\ 0, & a^{-1}\end{pmatrix}\]
enthalten kann. Umgekehrt bilden alle diese Substitutionen eine Gruppe vom Grade $\tfrac{1}{2}p(p-1)$, also einen Theiler vom Index $p+1$.

Es sind darunter noch gewisse Theiler von grösserem Index enthalten, die man erhält, wenn man für $a$ nicht alle Werthe nimmt, sondern alle Werthe von der Form $a^s$, wenn $s$ ein Theiler von $\tfrac{1}{2}(p-1)$ ist. Der Grad einer solchen Gruppe ist $\tfrac{1}{2}p(p-1) : s$.

\NFolio{2}{273}Fassen wir die Gruppe $L_p$ als Gruppe der linearen Substitutionen
\[\eta = \frac{a\xi+b}{c\xi+d}\]
auf, und lassen darin $\xi, \eta$ nach \Go{\Here-s-2-65}{\S.\,65} die Zahlen $\infty, 0, 1, \ldots, p-1$ durchlaufen, so giebt uns $G$ die Gruppe der ganzen linearen Substitutionen
\[\eta = a^2\xi + ab.\]

Das sind die Substitutionen, die die Ziffer $\infty$ ungeändert lassen, und also eine Permutationsgruppe von nur $p$ Ziffern liefern. Es sind dies dieselben speciellen metacyklischen Gruppen, die wir im siebzehnten Abschnitte des ersten Bandes betrachtet haben.

Die verschiedenen aus $G$ transformirten Gruppen lassen irgend einen der übrigen $p+1$ Indices\Sic{2x251} ungeändert, und die Gesammtzahl dieser Gruppen ist $p+1$.

\WSec{2}{71}{Divisoren der Gruppe $L_p$, deren Grad nicht durch $p$ theilbar ist.}{Divisoren der Gruppe Lp, deren Grad nicht durch p theilbar ist.}
Um die übrigen Theiler von $L_p$ zu finden, deren Grad nicht durch $p$ theilbar ist, können wir Schritt für Schritt denselben Weg gehen, der uns im siebenten und achten Abschnitte zu der Bestimmung der Polyëdergruppen geführt hat. Wir können uns hier damit begnügen, die Hauptmomente der Ableitung hervorzuheben und wegen der Beweise auf die genannte Stelle zu verweisen, wo ganz dieselben Schlüsse zu machen waren.

Es ist hierzu erforderlich, die Gruppe $L_p$, wie im \Go{\Here-s-2-65}{\S.\,65} auseinander gesetzt, als Gruppe linearer gebrochener Substitutionen
\Weq{}{1}{\Theta(\xi) = \frac{a\xi+b}{c\xi+d}}
aufzufassen, und darin der Veränderlichen $\xi$ alle $p^2+1$ Zahlenwerthe des Congruenzkörpers $\mathfrak{E}_{2,p}$, einschliesslich $\infty$, beizulegen. Dadurch gewinnen wir den Vortheil, dass die Gleichung
\Weq{e-2-71-2}{2}{\xi = \frac{a\xi+b}{c\xi+d}}
\NFolio{2}{274}immer zwei Wurzeln hat. Diese beiden Wurzeln sind von einander
verschieden, wenn wir Substitutionen $p^{\text{ten}}$ Grades ausschliessen,
die ja in einer Gruppe, deren Grad nicht durch $p$ theilbar ist, nicht
vorkommen können, und die nach \Go{\Here-s-2-68}{\S.\,68}, 1.\ die einzigen sind, für welche
die beiden Wurzeln von \Go{\Here-e-2-71-2}{(2)} zusammenfallen.

Diese beiden Wurzeln nennen wir die Pole von $\Theta$.

Wir untersuchen eine Gruppe $G$, deren Grad $n$ nicht durch $p$
theilbar ist, die ein Theiler von $L_p$ sein soll. Wenn in $G$ die
Substitutionen
\[\Theta_1,\ \Theta_2,\ \ldots,\ \Theta_{\nu-1},\]
aber keine anderen vorkommen, die denselben Pol $\alpha$ haben, so
nennen wir $\alpha$ \emph{einen $\nu$-zähligen Pol} (\Go{\Here-s-2-52}{\S.\,52}).

Ist nun $S$ irgend eine Substitution der Gruppe $\mathfrak{E}_{2,p}$\Sic{2x252}, so
erhalten wir, wenn wir $L_p$ durch $S^{-1}$ transformiren, eine mit $L_p$
isomorphe Gruppe $S L_p S^{-1}$, und $G$ geht durch dieselbe
Transformation in eine isomorphe Gruppe $S G S^{-1}$ über.

Obwohl die Substitutionen dieser letzteren Gruppe keine reellen
Coëfficienten haben, so hat doch jede von ihnen zwei Pole, die man
erhält, wenn man die Substitution $S$ auf die Pole von $\Theta$
anwendet. Denn es ist, wenn $\alpha$ ein Pol von $\Theta$ ist:
\[S\,\Theta\,S^{-1}\,S(\alpha) = S\,\Theta(\alpha) = S(\alpha).\]
Wir haben also, wie in \Go{\Here-s-2-51}{\S.\,51}, 2.:

1. \emph{Die Gruppe $G$ lässt sich so transformiren, dass eine
beliebige ihrer Substitutionen die Pole 0 und $\infty$ erhält, dass
also diese Substitution multiplicativ wird.}

Wir führen nun der Reihe nach die Sätze des \Go{\Here-s-2-52}{\S.\,52} auf, soweit sie
hier in Frage kommen, und werden nur da, wo die veränderten
Voraussetzungen es erfordern, eine Ausführung hinzufügen:

2. \emph{Ist $\alpha$ ein $\nu$-zähliger Pol, so bilden die
Substitutionen 1, $\Theta_1$, $\Theta_2$, $\ldots$, $\Theta_{\nu-1}$ eine
cyklische Gruppe. Ihre Substitutionen können alle (durch
Transformation) in die Form gesetzt werden:}
\Weq{}{3}{\Theta(\xi) = \gamma^{h\frac{p^2-1}{\nu}}\,\xi, \quad h = 0, 1, \ldots, \nu-1 \quad (\S.\,52, 3.).}

\NFolio{2}{275}Hierin bedeutet $\gamma$ eine primitive Wurzel, also $\gamma^{\frac{p^2-1}{\nu}}$
eine primitive $\nu^{\text{te}}$ Einheitswurzel des Congruenzkörpers
$\mathfrak{E}_{2,p}$ (\Go{\Here-s-2-67}{\S.\,67}).

3. \emph{Beide Pole einer Substitution $\Theta$ sind gleichzählig}
(\Go{\Here-s-2-52}{\S.\,52}, 4.).

Ist $Q$ die cyklische Gruppe $\nu^{\text{ten}}$ Grades der Potenzen
von $\Theta$ und $n = \nu\mu$, so erhält man
\[G = Q + \psi_1 Q + \cdots + \psi_{\mu-1} Q,\]
worin $\psi_1, \ldots, \psi_{\mu-1}$ Substitutionen aus $G$ sind, und

4. \emph{die Zahlen}
\Weq{}{4}{\alpha,\ \psi_1(\alpha) = \alpha_1,\ \psi_2(\alpha) = \alpha_2,\ \ldots,\ \psi_{\mu-1}(\alpha) = \alpha_{\mu-1}}
\emph{bilden ein System gleichzähliger conjugirter Pole der Gruppe $G$.}

Die sämmtlichen Pole der Gruppe $G$ lassen sich also in Systeme
conjugirter Pole zusammenfassen, und wir bekommen so die unbestimmte
Gleichung
\Weq{e-2-71-5}{5}{\begin{aligned}
2n - 2 &= \mu(\nu-1) + \mu'(\nu'-1) + \mu''(\nu''-1) \ldots \\
&= nh - \mu - \mu' - \mu'' \ldots,
\end{aligned}}
wenn $h$ die Anzahl der Systeme conjugirter Pole ist, und von dieser
Gleichung haben wir in \Go{\Here-s-2-52}{\S.\,52} gesehen, dass sie nur eine beschränkte
Anzahl von Lösungen zulässt.

Um die diesen Lösungen entsprechenden Theiler der Congruenzgruppen zu
finden, können wir geradezu in den Formeln der Polyëdergruppen, die im
achten Abschnitte aufgestellt sind, für die darin vorkommenden
Einheitswurzeln die in \Go{\Here-s-2-67}{\S.\,67} definirten Einheitswurzeln des Körpers
$\mathfrak{E}_{2,p}$ setzen, mit denen ja nach denselben Regeln
gerechnet wird. Dabei können natürlich nur solche Einheitswurzeln
vorkommen, deren Grad ein Theiler von $p^2 - 1$ ist.

Es ist schliesslich bei jeder solchen Gruppe noch zu untersuchen, ob
ihre Substitutionen in $L_p$ oder in einer damit isomorphen Gruppe
enthalten sind. Wir haben dann folgende Fälle von Lösungen der
Gleichung \Go{\Here-e-2-71-5}{(5)}, wobei $\gamma$ stets eine primitive Wurzel des Körpers
$\mathfrak{E}_{2,p}$ bedeutet (\Go{\Here-s-2-55}{\S.\,55}).

I. \emph{Cyklische Gruppen vom Grade $n$,}\quad
$\begin{aligned} h &= 2,\ \nu = \nu' = n \\ \mu &= \mu' = 1 \end{aligned}$
\[C_n = \begin{pmatrix} \gamma^{\frac{p^2-1}{2n}\lambda}, & 0 \\[2pt] 0, & \gamma^{-\frac{(p^2-1)}{2n}\lambda} \end{pmatrix},
\quad \lambda = 0, 1, \ldots, n-1.\]

\NFolio{2}{276}Diese Gruppe ist reell, wenn $n$ ein Theiler von $\tfrac{1}{2}(p-1)$ ist, weil
dann und nur dann die Exponenten von $\gamma$ durch $p+1$ theilbar
sind. Die Gruppe ist in $\Gamma_p$ und zugleich in $\Lambda_p$ (\Go{\Here-s-2-69}{\S.\,69})
enthalten, wenn $\gamma^{\frac{p^2-1}{2n}}$, $\gamma^{-\frac{p^2-1}{2n}}$
conjugirt sind, wenn also
\[\gamma^{-\frac{p^2-1}{2n}} = \gamma^{p\frac{p^2-1}{2n}}
\quad \text{oder} \quad
\gamma^{(p+1)\frac{p^2-1}{2n}} = 1\]
ist, d.\,h. wenn $n$ ein Theiler von $\tfrac{1}{2}(p+1)$ ist. Dies stimmt mit
\Go{\Here-s-2-68}{\S.\,68} überein, wonach andere cyklische Gruppen, als solche, deren
Grad gleich $p$ oder ein Theiler von $\tfrac{1}{2}(p-1)$ oder $\tfrac{1}{2}(p+1)$
ist, nicht vorkommen. In den übrigen Polyëdergruppen ist $h = 3$, und
wir haben:

II. \emph{Diëdergruppen} vom Grade $2m$,\quad
$\begin{aligned} \nu &= \nu' = 2,\ \nu'' = m \\ \mu &= \mu' = m,\ \mu'' = 2 \end{aligned}$
\[D_m = \begin{pmatrix} \gamma^{\frac{p^2-1}{2m}\lambda}, & 0 \\[2pt] 0, & \gamma^{-\frac{p^2-1}{2m}\lambda} \end{pmatrix},
\begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{2m}\lambda} \\[2pt] -\gamma^{-\frac{p^2-1}{2m}\lambda}, & 0 \end{pmatrix},
\quad \lambda = 0, 1, \ldots, m-1.\]

Diese Gruppe ist in $L_p$ enthalten, wenn $p \equiv 1 \pmod{2m}$, und
in $\Gamma_p$, wenn $p \equiv -1 \pmod{2m}$, wie im Falle I.

Hier ist die in \Go{\Here-s-2-55}{\S.\,55} gegebene zweite Darstellung der Diëdergruppe
gewählt, in der die Unterscheidung der Fälle etwas einfacher wird, als
bei der ersten.

III. \emph{Tetraëdergruppe,}\quad
$\begin{aligned} \nu &= 2,\ \nu' = 3,\ \nu'' = 3,\ n = 12 \\ \mu &= 6,\ \mu' = 4,\ \mu'' = 4. \end{aligned}$

Um diese Gruppe darzustellen, bemerken wir, dass im Körper
$\mathfrak{E}_{2,p}$ immer eine $8^{\text{te}}$ Einheitswurzel
$\gamma^{\frac{p^2-1}{8}}$ existirt. Wir erhalten also nach \Go{\Here-s-2-56}{\S.\,56} die
drei erzeugenden Substitutionen
\[\Theta = \begin{pmatrix} \gamma^{\frac{p^2-1}{4}}, & 0 \\[2pt] 0, & \gamma^{-\frac{p^2-1}{4}} \end{pmatrix},
\quad
\psi = \begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{4}} \\[2pt] -\gamma^{-\frac{p^2-1}{4}}, & 0 \end{pmatrix},
\quad
\psi_1 = \psi\,\Theta = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
\[\Tight \chi = \begin{pmatrix} \dfrac{1}{\sqrt{-2}}\,\gamma^{\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{-2}}\,\gamma^{\frac{p^2-1}{8}} \\[8pt] \dfrac{1}{\sqrt{-2}}\,\gamma^{-\frac{p^2-1}{8}}, & -\dfrac{1}{\sqrt{-2}}\,\gamma^{-\frac{p^2-1}{8}} \end{pmatrix}.\]

1) Ist $p \equiv 1 \pmod{4}$, so ist $\gamma^{\frac{p^2-1}{4}}$ reell,
und $\gamma^{\frac{p^2-1}{8}}$ ist reell oder rein imaginär, je
nachdem $p \equiv 1$ oder $\equiv 5 \pmod{8}$ ist.
\NFolio{2}{277}Uebereinstimmend damit ist auch $\sqrt{-2}$ reell oder rein imaginär
(Bd.~I, \Go{\Here-s-1-138}{\S.\,138}, 4., 6.), und folglich ist in diesen Fällen $\Theta$,
$\psi$, $\chi$ und mithin die ganze Tetraëdergruppe reell.

2) Ist aber $p \equiv 3 \pmod{4}$, so sind $\gamma^{\frac{p^2-1}{4}}$,
$\gamma^{-\frac{p^2-1}{4}}$ conjugirt imaginär, weil
$\gamma^{(p+1)\frac{p^2-1}{4}} = 1$ ist.

Ist $p \equiv 3 \pmod{8}$, so ist $\sqrt{-2}$ reell und
$\gamma^{\frac{p^2-1}{8}(p+1)} = -1$, also $\gamma^{\frac{p^2-1}{8}}$
und $-\gamma^{\frac{p^2-1}{8}}$ conjugirt imaginär\Sic{2x253}, und ist $p \equiv 7
\pmod{8}$, so ist $\sqrt{-2}$ rein imaginär, $\gamma^{\frac{p^2-1}{8}}$
und $\gamma^{-\frac{p^2-1}{8}}$ conjugirt imaginär, und folglich gehört
$\Theta$, $\psi_1$, $\chi$ in diesen Fällen zur Gruppe $\Gamma_p$. Es
giebt also \emph{in allen Fällen in der Gruppe} $L_p$ eine Tetraëdergruppe.

Für $p = 5$ z.\,B. kann man, da $-2$ quadratischer Nichtrest von 5 ist,
$\varepsilon = \sqrt{-2}$, und, da $\pm 2$ die beiden primitiven
Wurzeln von 5 sind, etwa
\[\gamma^6 = -2, \quad \gamma^3 = \sqrt{-2}, \quad \gamma = 1 + \sqrt{-2}\]
setzen, dann folgt
\Weq{e-2-71-6}{6}{\begin{aligned}
&\Theta = \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix},\quad
\psi = \begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},\quad
\psi_1 = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \\
&\chi = \begin{pmatrix} 1, & 1 \\ 2, & -2 \end{pmatrix},\quad
\chi^2 = \begin{pmatrix} 2, & 1 \\ 2, & -1 \end{pmatrix},
\end{aligned}}
und daraus ergiebt sich die gesuchte Tetraëdergruppe für $p = 5$
[\Go{\Here-e-2-56-3}{\S.\,56, (3)}]:
\Weq{}{7}{\begin{aligned}
&\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},
\begin{pmatrix} 2, & 0 \\ 0, & -2 \end{pmatrix},
\begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},
\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \\
&\begin{pmatrix} 1, & 1 \\ 2, & -2 \end{pmatrix},
\begin{pmatrix} 2, & 2 \\ 1, & -1 \end{pmatrix},
\begin{pmatrix} -1, & 1 \\ 2, & 2 \end{pmatrix},
\begin{pmatrix} -2, & 2 \\ 1, & 1 \end{pmatrix} \\
&\begin{pmatrix} 2, & 1 \\ 2, & -1 \end{pmatrix},
\begin{pmatrix} -1, & 2 \\ 1, & 2 \end{pmatrix},
\begin{pmatrix} 1, & 2 \\ 1, & -2 \end{pmatrix},
\begin{pmatrix} -2, & 1 \\ 2, & 1 \end{pmatrix}.
\end{aligned}}
Diese Gruppe ist ein Theiler von $L_5$ vom Index 5.

IV. \emph{Octaëdergruppe.}

In der Octaëdergruppe ist eine cyklische Gruppe vom Grade 4 enthalten,
und eine solche Gruppe kann also nur existiren, wenn $\tfrac{1}{2}(p-1)$ oder
$\tfrac{1}{2}(p+1)$ durch 4 theilbar, d.\,h. wenn $p \equiv \pm 1 \pmod{8}$ ist.

\NFolio{2}{278}Unter dieser Voraussetzung führen die Formeln \Go{\Here-s-2-57}{\S.\,57} zur
Aufstellung einer Octaëdergruppe.

Die erzeugenden Substitutionen sind:
\[\Theta = \begin{pmatrix} \gamma^{\frac{p^2-1}{8}}, & 0 \\ 0, & \gamma^{-\frac{p^2-1}{8}} \end{pmatrix}, \quad
\psi = \begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{4}} \\ \gamma^{\frac{p^2-1}{4}}, & 0 \end{pmatrix}\]
\Weq{}{8}{\Tight \chi = \begin{pmatrix} \dfrac{1}{\sqrt{2}}\,\gamma^{-\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{2}}\,\gamma^{-\frac{p^2-1}{8}} \\[2mm] \dfrac{-1}{\sqrt{2}}\,\gamma^{\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{2}}\,\gamma^{\frac{p^2-1}{8}} \end{pmatrix}.}

Diese Gruppe ist reell, wenn $p\equiv 1 \pmod{8}$ ist, und imaginär, aber in $\Gamma_p$ enthalten, wenn $p\equiv -1 \pmod{8}$ ist.

Das erste Beispiel ist $p=7$. Hier ist $-1$ quadratischer Nichtrest, und man kann also $\varepsilon=\sqrt{-1}=i$ setzen. Nehmen wir $\gamma=2+i$, $\gamma^7=2-i$, $\gamma^6=2\,(1+i)$, $\gamma^8=5$, so ist $\gamma$ eine primitive Wurzel, da $\gamma,\gamma^2,\dots,\gamma^7$ von einander verschieden sind und $5$ reelle primitive Wurzel von $7$ ist, so dass jede nicht verschwindende Zahl des Körpers $\mathfrak{E}_{2,7}$ in der Form
\[5^{\mu}\gamma^{\nu} = \gamma^{8\mu+\nu}\]
dargestellt werden kann, wenn
\[\begin{gathered}
\mu = 0,\ 1,\ 2,\ 3,\ 4,\ 5,\\
\nu = 0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7
\end{gathered}\]
gesetzt wird.

Es ist dann ferner $\sqrt{2}=3$, und folglich sind die Substitutionen $\Theta,\psi,\chi$:
\Weq{e-2-71-9}{9}{\begin{pmatrix} 2\,(1+i), & 0 \\ 0, & 2\,(1-i) \end{pmatrix}, \
\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}, \
\begin{pmatrix} 4\,(1-i), & 4\,(1-i) \\ -4\,(1+i), & 4\,(1+i) \end{pmatrix}.}

Will man zur reellen Form übergehen, so muss man nach \Go{\Here-s-2-69}{\S.\,69} verfahren. Man geht von den Substitutionen $B$ zu den $\mathrm{A}$ über, indem man $\nu=\gamma^3=2-3i$ setzt, und erhält aus \Go{\Here-e-2-71-9}{(9)} für $\Theta,\psi,\chi$ in der Gruppe $\Lambda_p$:
\Weq{}{10}{\begin{pmatrix} 2+2i, & 0 \\ 0, & 2-2i \end{pmatrix}, \
\begin{pmatrix} 0, & 3-2i \\ 3+2i, & 0 \end{pmatrix}, \
\begin{pmatrix} 4-4i, & 1-4i \\ 1+4i, & 4+4i \end{pmatrix}.}

Hier ist ferner
\[R = \begin{pmatrix} 4, & 4i \\ i, & 1 \end{pmatrix}\]
\NFolio{2}{279}zu setzen, woraus sich durch Bildung von $R\,\mathrm{A}\,R^{-1}$ die erzeugenden Substitutionen der Octaëdergruppe in reeller Form ergeben:
\[\Theta = \begin{pmatrix} 2, & 1 \\ 3, & 2 \end{pmatrix}, \
\psi = \begin{pmatrix} 2, & 2 \\ 1, & -2 \end{pmatrix}, \
\omega = \psi\,\Theta = \begin{pmatrix} 3, & -1 \\ 3, & -3 \end{pmatrix}\]
\Weq{e-2-71-11}{11}{\Tight \chi = \begin{pmatrix} 0, & 2 \\ 3, & 1 \end{pmatrix}, \
\chi^2 = \begin{pmatrix} -1, & 2 \\ 3, & 0 \end{pmatrix}.}

Nun ist es leicht, nach \Go{\Here-s-2-57}{\S.\,57} die vollständige Gruppe zu bilden, was nicht nöthig ist, weiter auszuführen.

\emph{Die Octaëdergruppe für $p=7$ ist ein Theiler von $L_7$ vom Index 7.}

V. \emph{Ikosaëdergruppe}.

In dem Falle $p=5$ ist $L_p$ selbst eine Ikosaëdergruppe. Für andere Werthe von $p$ kann nur dann eine Ikosaëdergruppe in $L_p$ enthalten sein, wenn $p^2-1$ durch 5 theilbar, also $p\equiv\pm 1 \pmod{5}$ ist. Dann erhalten wir aus \Go{\Here-s-2-58}{\S.\,58} die erzeugenden Substitutionen einer solchen Gruppe.

Setzen wir zur Abkürzung
\[\gamma^{\frac{p^2-1}{10}} = \varrho,\]
so haben wir $\varrho^2$ für $\varepsilon$ in die Formeln des \Go{\Here-s-2-58}{\S.\,58} einzusetzen, und erhalten
\Weq{}{12}{\Theta = \begin{pmatrix} \varrho, & 0 \\ 0, & \varrho^{-1} \end{pmatrix}, \
\psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad
\chi = \begin{pmatrix} \dfrac{-1}{\varrho^2-\varrho^{-2}}, & \dfrac{1}{\varrho-\varrho^{-1}} \\[2mm] \dfrac{1}{\varrho-\varrho^{-1}}, & \dfrac{1}{\varrho^2-\varrho^{-2}} \end{pmatrix}\ [\S.\,58,\,(26)].
\Sic{2x254}}

Ist $p\equiv 1 \pmod{5}$, so ist $\varrho$, und damit die ganze Gruppe reell. Ist aber $p\equiv -1 \pmod{5}$, so sind $\varrho$ und $\varrho^{-1}$ conjugirt, und folglich ist die gefundene Gruppe in $\Gamma_p$ enthalten, und um die Ikosaëdergruppe in $L_p$ zu erhalten, müssen wir erst nach \Go{\Here-s-2-69}{\S.\,69} transformiren.

Für $p=11$ erhalten wir unmittelbar eine reelle Ikosaëdergruppe vom Index 11.

\NFolio{2}{280}Wir können für $\varrho=\gamma^{12}$ eine beliebige primitive Wurzel von 11, z.\,B. 8, wählen. Dann wird $\varrho^{-1}=7$ und
\[\varrho-\varrho^{-1}=1,\quad \varrho^2-\varrho^{-2}=4,\]
also
\Weq{e-2-71-13}{13}{\Theta = \begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix}, \
\psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \
\chi = \begin{pmatrix} -3, & 1 \\ 1, & 3 \end{pmatrix}.}

Damit ist also festgestellt, welche Arten von Theilern in der Gruppe $L_p$ vorkommen können, und es ist auch gezeigt, dass alle diese Theiler wirklich vorhanden sind. Die Frage, wie man für jeden Typus alle überhaupt möglichen Theiler erhält, haben wir hier bei Seite gelassen. Wir wollen darüber nur noch folgende Bemerkungen machen.

Wenn man eine gefundene Gruppe $G$ durch irgend eine Substitution der Gruppe $L_p$ transformirt, so erhält man einen conjugirten Theiler. Wenn man aber durch eine imaginäre Substitution der Gruppe $E_p$ transformirt, so kann es vorkommen, dass die transformirte Gruppe von $G$ trotzdem reell wird und nicht mit $G$ innerhalb $L_p$ conjugirt (wiewohl beide conjugirte Theiler von $E_p$ sind). So erhält man allgemein aus der Octaëder- und der Ikosaëdergruppe eine zweite nicht conjugirte, wenn man
mit $
$ transformirt. Bei der Tetraëdergruppe giebt dies nur dann eine neue Gruppe, wenn $p\equiv\pm 1 \pmod{8}$ ist. Die zweite Gruppe ergiebt sich nach der Formel:
\Weq{e-2-71-14}{14}{%
\quad (N=\varepsilon^2).}

Um diese Verhältnisse an den Beispielen $p=5,7,11$ aufzuweisen, ist es zweckmässig, die oben gefundene Gruppe \Go{\Here-e-2-71-6}{(6)} für\Sic{2x255} $p=7$ so zu transformiren, dass die Substitution $\chi$, die von der dritten Ordnung ist, die Normalform $S$ erhält. Man findet diese Transformation leicht, und erhält für diesen Fall:
\[%
= \psi',\]
\NFolio{2}{281}woraus man durch Zusammensetzung
\Weq{}{16}{\psi' \Theta' \chi' = %
}
erhält. Wir können demnach in den drei Fällen folgende erzeugende Substitutionen der Tetraëder-, Octaëder- und Ikosaëdergruppe [\Go{\Here-e-2-71-6}{(6)}, \Go{\Here-e-2-71-13}{(13)}, \Go{\Here-e-2-71-15}{(15)}] annehmen:
\[p = 5. \quad %
.\]

Durch wiederholte Zusammensetzung, die sich auf sehr verschiedene Arten anordnen lässt, ergeben sich hieraus leicht die vollständigen Gruppen:
\[\begin{gathered}
p = 5.\\[2pt]
%
\\[2pt]
x = 1, 2, 3; \quad z = 1, 2, 4\\
(z \text{ quadratischer Rest von } 7).
\end{gathered}\]
\[\Tight \begin{gathered}
p = 11.\\[2pt]
%
\\[2pt]
x = 1, 2, 3, 4, 5; \quad z = 1, 3, 4, 5, 9\\
(z \text{ quadratischer Rest von } 11).
\end{gathered}\]

Die Anwendung der Transformation \Go{\Here-e-2-71-14}{(14)} führt bei $p = 5$ zu keiner neuen Gruppe; bei $p = 7, 11$ erhält man je eine andere Gruppe, die aus diesen hervorgeht, wenn man für $z$ die Reihe der quadratischen Nichtreste statt der Reste setzt\footnote{Die Eigenschaft der Congruenzgruppen, einfach zu sein, hat schon Galois gekannt. Ebenso waren ihm die Theiler vom Index $p$ für $p = 5, 7, 11$ bekannt. Eingehender untersucht sind diese Gruppen von Serret (Cours d'algèbre supérieure) und von C. Jordan (Traité des Substitutions). Vergl. Weber, Elliptische Functionen etc., \S.\,84 f. Die vollständige Aufstellung aller Theiler rührt von Gierster her (Math. Ann., Bd.~XVIII). Ausführliche Behandlung der Congruenzgruppen in „Klein-Fricke, Vorlesungen über die Theorie der elliptischen Modulfunctionen“, Bd.~I, Leipzig 1890.}.

\NextFolio{2}{282}\WSec{2}{72}{Constitution der Gruppe $L_7$ vom Grade 168.}{Constitution der Gruppe L₇ vom Grade 168.}
Unter den hier gefundenen einfachen Gruppen ist die nächste nach der Ikosaëdergruppe, die hier als $L_5$ wiederkehrt, die Gruppe $L_7$ vom Grade 168, die, wie wir gesehen haben, eine Octaëdergruppe als Theiler enthält. Da uns diese merkwürdige Gruppe später noch mehrfach begegnen wird, so wollen wir hier noch etwas näher auf ihren Bau eingehen.

Im \Go{\Here-s-2-57}{\S.\,57} ist die Octaëdergruppe durch drei Elemente $\chi, \omega, \Theta$ in der Form dargestellt:
\Weq{e-2-72-1}{1}{\chi^\lambda \omega^\mu \Theta^\nu, \quad \lambda = 0, 1, 2; \ \mu = 0, 1; \ \nu = 0, 1, 2, 3.}

Zwischen diesen Elementen bestehen die Relationen
\Weq{e-2-72-2}{2}{\omega\chi = \chi^2\omega, \quad \Theta\omega = \omega\Theta^3, \quad \Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3,}
und diese Bedingungen haben wir, wenn noch die Grade 3, 2, 4 der Elemente $\chi, \omega, \Theta$ hinzukommen, als ausreichend nachgewiesen, um das System \Go{\Here-e-2-72-1}{(1)} als Octaëdergruppe zu charakterisiren.

Aus \Go{\Here-e-2-72-2}{(2)} haben wir im \Go{\Here-s-2-57}{\S.\,57} als Folgerungen die Formeln abgeleitet:
\Weq{e-2-72-3}{3}{\begin{gathered}
\omega\chi = \chi^2\omega, \quad \omega\chi^2 = \chi\omega, \quad \Theta^2\chi^2 = \chi^2\omega\Theta,\\
\Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3, \quad \Theta^3\chi = \chi^2\Theta,\\
\Theta\omega = \omega\Theta^3, \quad \Theta^2\omega = \omega\Theta^2, \quad \Theta^3\omega = \omega\Theta, \quad \Theta\chi^2 = \chi\Theta^3,
\end{gathered}}
die wir später mehrfach benutzen werden.

Im \Go{\Here-s-2-71}{\S.\,71} haben wir die Octaëdergruppe auch als Congruenzgruppe nach dem Modul 7 dargestellt und haben in den dortigen Formeln \Go{\Here-e-2-71-11}{(11)}
\Weq{e-2-72-4}{4}{\chi = 
}
gefunden. Für das Folgende ist es aber, im Interesse einer einfacheren Rechnung, zweckmässig, diese Gruppe noch zu transformiren.
\NFolio{2}{283}Es hat sich nämlich früher schon gezeigt, dass in der Gruppe $L_7$ Theiler vom Grade 21 enthalten sind, deren Index $= 8$ ist, und die gerade für unseren Zweck von besonderer Wichtigkeit sind. Unter den conjugirten Theilern des Index 8 ist aber der einfachste und für die Rechnung bequemste der aus allen Substitutionen
\Weq{e-2-72-5}{5}{%
 \pmod{7}}
bestehende, und wir wollen die Transformation also so einrichten, dass $\chi$ in dieser Form auftritt. Dies erreichen wir durch Transformation der Substitutionen \Go{\Here-e-2-72-4}{(4)} mittelst $%
$, und dadurch ergiebt sich aus \Go{\Here-e-2-72-4}{(4)}
\Weq{e-2-72-6}{6}{\chi = %
.}

Wir stellen hiernach noch zur besseren Uebersicht die ganze Octaëdergruppe in eine Tafel zusammen, deren sechs Zeilen die Elemente $\Theta^\lambda,\Br  \omega\Theta^\lambda,\Br  \chi\Theta^\lambda,\Br  \chi\omega\Theta^\lambda,\Br  \chi^2\Theta^\lambda,\Br  \chi^2\omega\Theta^\lambda$ für $\lambda = 0, 1, 2, 3$ enthalten:
\Weq{e-2-72-7}{7}{\begin{gathered}
%
.
\end{gathered}}

Um die ganze Gruppe $L_7$ zu erhalten, müssen wir noch ein Element $7^{\text{ten}}$ Grades hinzufügen, und dafür wählen wir
\Weq{}{8}{\tau = %
.}

\NFolio{2}{284}Dann ist die gesammte Gruppe $L_7$ so dargestellt:
\Weq{e-2-72-9}{9}{\tau^\varrho \chi^\lambda \omega^\mu \Theta^\nu, \quad \begin{aligned} \varrho &= 0, 1, 2, 3, 4, 5, 6\\ \lambda &= 0, 1, 2; \ \mu = 0, 1\\ \nu &= 0, 1, 2, 3. \end{aligned}}

Dass alle diese Elemente \Go{\Here-e-2-72-9}{(9)} von einander verschieden sind, ergiebt sich einfach daraus, dass keine Potenz von $\tau$, deren Exponent nicht durch 7 theilbar ist, in der Octaëdergruppe enthalten sein kann, weil die Octaëdergruppe kein Element vom $7^{\text{ten}}$ Grade hat.

Die in der Gruppe $L_7$ enthaltene Gruppe \Go{\Here-e-2-72-5}{(5)} vom $21^{\text{sten}}$ Grade ist dann in der Form $\tau^\varrho \chi^\lambda$ dargestellt.

Um die Composition der Elemente \Go{\Here-e-2-72-9}{(9)} zu charakterisiren, genügt es offenbar, wenn für jedes $\varrho$ die Elemente
\Weq{e-2-72-10}{10}{\Theta\tau^\varrho, \ \omega\tau^\varrho, \ \chi\tau^\varrho}
in der Form \Go{\Here-e-2-72-9}{(9)} dargestellt sind, weil dadurch, zusammen mit den Compositionen in der Octaëdergruppe, das symbolische Product je zweier Elemente der Form \Go{\Here-e-2-72-9}{(9)} wieder in der Form \Go{\Here-e-2-72-9}{(9)} dargestellt werden kann.

Da nun
\Weq{}{11}{\tau^\varrho = \begin{pmatrix} 1, & \varrho \\ 0, & 1 \end{pmatrix}.}
ist, so erhält man zunächst sehr einfach aus \Go{\Here-e-2-72-6}{(6)}
\Weq{e-2-72-12}{12}{\chi\tau^\varrho = \tau^{4\varrho}\chi,}
und daraus
\Weq{e-2-72-13}{13}{\chi^2\tau^\varrho = \tau^{2\varrho}\chi^2,}
und man sieht leicht, dass diese sechs Relationen eine Folge von der einen sind:
\Weq{}{14}{\chi\tau = \tau^4\chi.}

Die übrigen Compositionen \Go{\Here-e-2-72-10}{(10)} erhält man aber nur durch wirkliche Ausrechnung in den einzelnen Fällen, wobei die Tabelle \Go{\Here-e-2-72-7}{(7)} gute Dienste leistet. Man wendet sie in der Weise an, dass man für jeden Werth $\varrho$ die Elemente
\[\tau^{\varrho'} \omega \tau^\varrho, \quad \tau^{\varrho'} \Theta \tau^\varrho\]
bildet, und $\varrho'$ so bestimmt, dass sich diese Elemente in der Tabelle finden, was immer nur auf eine Art möglich ist.

\NFolio{2}{285}Man findet so durch leichte, wenn auch etwas umständliche
Rechnung
\Weq{e-2-72-15}{15}{\begin{array}{rl@{\qquad}rl}
\omega\tau &{}= \tau^2\chi^2\omega\Theta^2, & \Theta\tau &{}= \tau^3\omega\Theta\\
\omega\tau^2 &{}= \tau\chi^2\Theta^3, & \Theta\tau^2 &{}= \tau\chi\omega\Theta^3\\
\omega\tau^3 &{}= \tau^5\chi\Theta^2, & \Theta\tau^3 &{}= \tau^5\chi\omega\\
\omega\tau^4 &{}= \tau^4\chi^2\Theta, & \Theta\tau^4 &{}= \tau^6\omega\Theta^2\\
\omega\tau^5 &{}= \tau^3\chi^2\omega\Theta, & \Theta\tau^5 &{}= \tau^2\Theta^3\\
\omega\tau^6 &{}= \tau^6\omega\Theta^3, & \Theta\tau^6 &{}= \tau^4\chi^2\Theta^2.
\end{array}}

Diese zwölf Relationen lassen sich aber alle aus vieren von
ihnen, die man auf mannigfaltige Art auswählen kann, als Folgerungen
ableiten. Man kann z.\,B. für diese vier fundamentalen
Relationen die folgenden wählen:
\Weq{}{16}{\begin{array}{c}
\omega\tau = \tau^2\chi^2\omega\Theta^2, \quad \omega\tau^3 = \tau^5\chi\Theta^2, \quad \omega\tau^4 = \tau^4\chi^2\Theta,\\
\Theta\tau = \tau^3\omega\Theta,
\end{array}}
aus denen mit Benutzung der Formeln \Go{\Here-e-2-72-3}{(3)}, \Go{\Here-e-2-72-12}{(12)}, \Go{\Here-e-2-72-13}{(13)} alle anderen
leicht folgen, z.\,B.:
\[\omega\tau^5 = \tau^4\chi^2\Theta\tau = \tau^4\chi^2\tau^3\omega\Theta = \tau^3\chi^2\omega\Theta,\]
und so die übrigen.

Wie wir früher gesehen haben, dass wir als erzeugende
Elemente der Octaëdergruppe $\chi$ und $\Theta$ betrachten können, so
können wir jetzt als Erzeugende der Gruppe $L_7$ die zwei Elemente
$\omega, \tau$ ansehen, denn es ergiebt sich aus \Go{\Here-e-2-72-15}{(15)}:
\Weq{e-2-72-17}{17}{\Theta^3 = \omega\tau\omega\tau^6, \quad \chi = \tau^2\Theta\tau^3\omega.}

Fassen wir zusammen, so ergiebt sich folgendes Resultat:

I. \emph{Sind vier Elemente $\tau, \chi, \omega, \Theta$ der Grade 7, 3, 2, 4
gegeben, bei deren Zusammensetzung die Relationen
bestehen:}
\[\begin{array}{ccc}
\omega\chi = \chi^2\omega, & \Theta\omega = \omega\Theta^3, & \Theta\chi = \chi^2\omega\Theta^2,\\
\Theta^2\chi = \chi\omega\Theta^3, & \omega\tau = \tau^2\chi^2\omega\Theta^2, & \omega\tau^3 = \tau^5\chi\Theta^2,\\
\omega\tau^4 = \tau^4\chi^2\Theta, & \Theta\tau = \tau^3\omega\Theta, & \chi\tau = \tau^4\chi,
\end{array}\]
\emph{so bilden die 168 Elemente}
\[\sigma = \tau^\varrho \chi^\lambda \omega^\mu \Theta^\nu,\]
\emph{wenn $\varrho, \lambda, \mu, \nu$ volle Restsysteme nach den Moduln
 7, 3, 2, 4 durchlaufen, eine einfache Gruppe
$168^{\text{sten}}$ Grades, und $\omega$ und $\tau$ können als erzeugende
Elemente dieser Gruppe angesehen
werden.}

\NFolio{2}{286}Unter den Theilern dieser Gruppe sind hervorzuheben die
Octaëdergruppe
\[\chi^\lambda \omega^\mu \Theta^\nu\]
vom Index 7, sodann die Elemente
\[\tau^\varrho \chi^\lambda,\]
die nach den Relationen \Go{\Here-e-2-72-12}{(12)} und \Go{\Here-e-2-72-13}{(13)} eine Gruppe $21^{\text{sten}}$ Grades,
also einen Theiler der Gesammtgruppe vom Index 8 bilden;
ferner die Gruppe $8^{\text{ten}}$ Grades $\omega^\mu \Theta^\nu$. Die gesammte Gruppe
lässt sich auch in anderer Reihenfolge so darstellen:
\[\chi^\lambda \omega^\mu \Theta^\nu \tau^\varrho, \quad \omega^\mu \Theta^\nu \chi^\lambda \tau^\varrho, \quad \tau^\varrho \omega^\mu \Theta^\nu \chi^\lambda.\]

\UnitStart{c-2-10}{2}{Abschnitt 10. Allgemeine Theorie der metacyklischen Gleichungen.}{Band II, Abschnitt 10}
\NextFolio{2}{287}\BookHead{Drittes Buch.}{Anwendungen der Gruppentheorie.}
\NextFolio{2}{289}\ChapterHead{Zehnter Abschnitt.}{Allgemeine Theorie der metacyklischen Gleichungen.}
\WSec{2}{73}{Die Resolventen der Compositionsreihe.}{Die Resolventen der Compositionsreihe.}
Aus den Sätzen der allgemeinen Gruppentheorie, die im ersten Buche dieses Bandes
behandelt sind, ergeben sich wichtige algebraische Folgerungen, wenn man sie auf die
Galois'sche Gruppe einer Gleichung anwendet.

Es wird jetzt ein beliebiger Körper $\Omega$ als Rationalitätsbereich angenommen,
$f(x) = 0$ sei eine Gleichung in diesem Körper ohne mehrfache Wurzeln und $P$ ihre
Galois'sche Gruppe. Diese Gruppe $P$ habe einen Normaltheiler $Q$. Wir bezeichnen mit
$n$ den Grad von $P$ und mit $j$ den Index des Theilers $Q$, so dass $n : j$ der Grad
von $Q$ ist.

Wir haben im ersten Bande (\Go{\Here-s-1-156}{\S.\,156}) gesehen, dass die Gruppe von $f(x)$ durch
Adjunction einer Wurzel einer irreduciblen Normalgleichung $j^{\text{ten}}$ Grades
auf $Q$ reducirt wird und diese Hülfsgleichung $j^{\text{ten}}$ Grades haben wir
als \emph{Partialresolvente} bezeichnet.

Die Galois'sche Gruppe dieser Partialresolvente haben wir so erhalten: Bedeutet
$\psi$ eine zu der Gruppe $Q$ gehörige Function der Wurzeln von $f(x)$ und ist $P$
in die Nebengruppen
\[P = Q + Qa + Qb + Qc + \cdots\]
zerlegt, wo also $a, b, c, \ldots$ gewisse Permutationen aus $P$ sind, so geht $\psi$
durch die ganze Nebengruppe $Qa$ in ein und dieselbe Function $\psi_a$ über, und die
Galois'sche Gruppe der Resolvente besteht aus den Substitutionen
\[(\psi, \psi), (\psi, \psi_a), (\psi, \psi_b), (\psi, \psi_c), \ldots\]

\NFolio{2}{290}Setzt man zwei dieser Substitutionen zusammen, so hat man zu beachten, dass
\[(\psi, \psi_b) = (\psi_a, \psi_{ab})\]
ist, so dass man
\[(\psi, \psi_a)(\psi, \psi_b) = (\psi, \psi_{ab})\]
hat. Es setzen sich also diese Substitutionen ganz in derselben Weise zusammen, wie
nach \Go{\Here-s-2-4}{\S.\,4} dieses Bandes die Nebengruppen, und es ergiebt sich daraus:

1. \emph{Die Galois'sche Gruppe der zu $Q$ gehörigen Partialresolvente
ist isomorph mit der zu $Q$ complementären Gruppe $P/Q$.}

Nehmen wir jetzt irgend eine Compositionsreihe von $P$ mit der zugehörigen
Indexreihe (\Go{\Here-s-2-6}{\S.\,6}):
\Weq{e-2-73-1}{1}{\begin{gathered}
P,\ P_1,\ P_2,\ \ldots,\ P_{\mu-1},\ 1 \\
j_1,\ j_2,\ \ldots,\ j_{\mu-1},\ j_\mu,
\end{gathered}}
so wird nach dem soeben Gesagten die Gruppe der Gleichung $f = 0$ von $P$ auf $P_1$
reducirt durch Adjunction \emph{einer} Wurzel einer Normalgleichung vom Grade $j_1$. Dann
wird sie auf $P_2$ reducirt durch eine Wurzel einer Normalgleichung vom Grade $j_2$
u.\,s.\,f. und endlich wird die Gleichung vollständig gelöst durch eine Wurzel
einer Normalgleichung vom Grade $j_\mu$.

Auf dies Auflösungsverfahren fällt nun von dem Satze über die
Unveränderlichkeit der Indexreihe (\Go{\Here-s-2-6}{\S.\,6}, I.) ein neues Licht.

2. \emph{Um die Gleichung $f = 0$ zu lösen, hat man nach einander je
eine Wurzel einer Normalgleichung der Grade $j_1, j_2, \ldots, j_\mu$ zu adjungiren.
Die Grade dieser Resolventen können zwar in der Reihenfolge, nicht aber in der
Gesammtheit abgeändert werden.}

Die Zahlen $j_1, j_2, \ldots, j_\mu$ hängen also weit tiefer mit der Natur einer
Gleichung oder allgemeiner mit den durch die Gleichung definirten Körpern zusammen,
als etwa der Grad der Gleichung; denn während der Grad durch Transformation auf
mannigfache Weise verändert werden kann, wenn man Functionen der Wurzeln als neue
Unbekannte einführt, bleiben die Zahlen $j_1, j_2, \ldots, j_\mu$ immer erhalten und
sind als wahre \emph{Invarianten} des durch die Gleichung definirten
Normalkörpers zu betrachten.
\NFolio{2}{291}Zu diesen Invarianten gehört auch der Grad $n$ der Gruppe $P$ selbst, der durch
die $j$ so bestimmt ist:
\Weq{e-2-73-2}{2}{n = j_1 j_2 \cdots j_{\mu-1} j_\mu.}

Denn nach der Bedeutung der Indices ist $n : j_1$ der Grad von $P_1$, $n : j_1 j_2$
der Grad von $P_2$ u.\,s.\,f., und da der letzte der Grade gleich $1$ ist, so ergiebt
sich die Formel \Go{\Here-e-2-73-2}{(2)}.

Im Allgemeinen ist in einer Compositionsreihe von $P$ jedes Glied Normaltheiler nur
des nächst vorangehenden. Es können aber auch einzelne Glieder vorkommen, die
auch noch von weiter vorangehenden Gliedern Normaltheiler sind. Besonders wichtig
sind solche Glieder, die Normaltheiler von $P$ selbst und also auch von allen ihnen
vorangehenden Gliedern der Compositionsreihe sind. Wir wollen sehen, welche
algebraische Consequenzen aus diesem Umstande zu ziehen sind.

Es sei $P_\nu$ ein Glied der Reihe \Go{\Here-e-2-73-1}{(1)}, welches zugleich Normaltheiler von $P$ ist.
Der Index von $P_\nu$ in Bezug auf $P$ ist $j_1 j_2 \ldots j_\nu$, und dies Product
ist der Grad der Partialresolvente, durch die die Gruppe $P$ auf $P_\nu$ reducirt
wird, die wir mit $\chi(y) = 0$ bezeichnen wollen. Die Gruppe dieser Resolvente, die
eine Normalgleichung ist, erhalten wir nach dem Satze 1. in der Form $P/P_\nu$.

Wir können nun leicht eine Compositionsreihe für diese Gruppe nebst der
zugehörigen Indexreihe finden, nämlich:
\Weq{e-2-73-3}{3}{\begin{gathered}
P/P_\nu,\ P_1/P_\nu,\ P_2/P_\nu,\ \ldots,\ P_{\nu-1}/P_\nu,\ 1 \\
j_1,\quad j_2,\quad \ldots,\quad j_{\nu-1},\quad j_\nu.
\end{gathered}}

Denn nach dem Satze 1., \Go{\Here-s-2-6}{\S.\,6} ist $P_1/P_\nu$ ein Normaltheiler von $P/P_\nu$ vom
Index $j_1$, und es ist ein grösster Normaltheiler,
weil nach 2., \Go{\Here-s-2-6}{\S.\,6} über $P_1/P_\nu$ kein Normaltheiler von $P/P_\nu$ stehen
kann, wenn über $P_1$ kein Normaltheiler von $P$ steht. Und ebenso kann man in
Bezug auf die folgenden Glieder von \Go{\Here-e-2-73-3}{(3)} schliessen.

Daraus ziehen wir noch eine wichtige Folgerung. Wir haben schon im \Go{\Here-s-2-7}{\S.\,7} gezeigt,
dass sich, wenn $Q$ irgend ein Normaltheiler von $P$ ist, eine Compositionsreihe von
$P$ finden lässt, in der $Q$ vorkommt. Ist nun $R$ ein anderer Normaltheiler von
$P$ und zugleich ein Theiler von $Q$, so kann man die Compositionsreihe von $P$ so
einrichten, dass $Q$ und $R$ darin vorkommen.

Wir denken uns eine solche Compositionsreihe bestimmt:
\Weq{}{4}{P,\ Q',\ Q'',\ \ldots,\ Q,\ \ldots,\ R.}

\NFolio{2}{292}Nach \Go{\Here-e-2-73-3}{(3)} können wir die Compositionsreihen der beiden Gruppen $P/Q$ und $P/R$
daraus herleiten, die wir so andeuten wollen:
\Weq{}{5}{P/Q,\ Q'/Q,\ Q''/Q,\ \ldots,\ 1}
\Weq{}{6}{\Tight P/R,\ Q'/R,\ Q''/R,\ \ldots,\ Q/R \ldots}

Nun ist der Index des Theilers $Q'/Q$ von $P/Q$ gleich dem Index des Theilers $Q'$
von $P$, also auch gleich dem Index des Theilers $Q'/R$ von $P/R$ (\Go{\Here-s-2-6}{\S.\,6}, 1.), und
Gleiches gilt von den folgenden Gliedern. Wir sprechen also den Satz aus:

3. \emph{Sind $Q$ und $R$ Normaltheiler von $P$, und ist $R$ ein
Theiler von $Q$, so ist die Indexreihe von $P/Q$ ein Theil der Indexreihe von
$P/R$..}

Sind die Indices $j_1, j_2, \ldots, j_\nu$ lauter Primzahlen, so ist die Lösung
der Resolvente $\chi(y) = 0$ auf die Lösung einer Kette von cyklischen
Gleichungen der Grade $j_1, j_2, \ldots, j_\nu$ reducirbar; diese Resolvente ist
also metacyklisch in dem Sinne, wie wir diesen Begriff im siebzehnten Abschnitte
des ersten Bandes festgestellt haben, wonach die metacyklischen Gleichungen mit den
sonst algebraisch lösbar genannten identisch sind.

Eine irreducible Gleichung $f(x) = 0$ ist metacyklisch, wenn die Indexreihe ihrer
Gruppe aus lauter Primzahlen besteht. Wir haben an der erwähnten Stelle die
Bedingungen für metacyklische Gleichungen von Primzahlgrad untersucht, und
müssen jetzt diese Betrachtungen für den allgemeinen Fall durchführen, dass
der Grad der Gleichung beliebig zusammengesetzt ist.

\WSec{2}{74}{Metacyklische Gleichungen.}{Metacyklische Gleichungen.}
Wenn $f(x) = 0$ eine irreducible Gleichung $m^{\text{ten}}$ Grades und $P$ ihre
Galois'sche Gruppe ist, so ist $P$ transitiv. Eine Compositions- und Indexreihe
für $P$ sei
\Weq{e-2-74-1}{1}{\begin{gathered}
P,\ P_1,\ P_2,\ \ldots,\ P_{\mu-1},\ 1 \\
j_1,\ j_2,\ \ldots,\ j_{\mu-1},\ j_\mu.
\end{gathered}}

Es wird, da die letzte Gruppe $1$ intransitiv ist, in der Compositionsreihe einmal
eine intransitive Gruppe auftreten, und es sei also $P_\lambda$ die erste
intransitive Gruppe der Reihe \Go{\Here-e-2-74-1}{(1)}. Dann
\NFolio{2}{293}sind auch alle folgenden Gruppen $P_{\lambda+1},\Br  P_{\lambda+2},\Br  \ldots$, die ja alle
Theiler von $P_\lambda$ sind, intransitiv.

Es ist nun an die Sätze 1., 2., 3. im \Go{\Here-s-1-158}{\S.\,158} des ersten Bandes zu erinnern. Da
$P_\lambda$ ein Normaltheiler von $P_{\lambda-1}$ ist, so folgt aus jenen Sätzen,
dass $P_{\lambda-1}$ imprimitiv ist, und wenn durch die nöthigen Adjunctionen die
Gruppe von $f(x) = 0$ auf $P_{\lambda-1}$ reducirt ist, so wird durch weitere
Adjunction einer Wurzel einer Normalgleichung vom Grade $j_\lambda$ die Function
$f(x)$ in mehrere irreducible Factoren
\Weq{}{2}{f(x) = f_1(x)\, f_2(x) \ldots f_h(x)}
zerfallen, die alle von gleichem Grade sind und deren Anzahl $h$ ein Theiler von
$j_\lambda$ ist.

Bezeichnen wir mit $m$ den Grad von $f(x)$, mit $m_1$ den Grad von $f_1(x)$, so ist
\Weq{e-2-74-3}{3}{m = h\, m_1.}

Nach dem angeführten Satze 1. im \Go{\Here-s-1-158}{\S.\,158}, Bd.~I haben die Gleichungen
$f_1 = 0, f_2 = 0, \ldots, f_h = 0$ alle dieselbe Gruppe, die wir mit $Q$ bezeichnen
wollen. Sind $\alpha,\Br  \alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_{m_1-1}$ die Wurzeln von
$f_1 = 0$, so erhalten wir die Gruppe $Q$, wenn wir die Permutationen der $\alpha$
sammeln, die durch $P_\lambda$ hervorgerufen werden. Es handelt sich zunächst um
das Verhältniss der Grade $p_\lambda$ und $q$ der beiden Gruppen $P_\lambda$ und $Q$.

Es kann mehrere verschiedene Permutationen in $P_\lambda$ geben, die dasselbe
Element in $Q$ erzeugen, die also dieselbe Permutation der $\alpha$ enthalten.
Sind $\pi_1, \pi_2$ zwei verschiedene Permutationen aus $P_\lambda$, die unter den
$\alpha$ dieselbe Permutation hervorrufen, so wird $\pi_2 \pi_1^{-1} = \pi_0$ eine
Permutation sein, die die $\alpha$ in Ruhe lässt, und es ist also
$\pi_2 = \pi_0 \pi_1$. Wenn umgekehrt $\pi_0$ irgend eine Permutation aus
$P_\lambda$ ist, die die Wurzeln $\alpha$ nicht permutirt, so wird die Permutation
$\pi_2 = \pi_0 \pi_1$ dieselbe Aenderung unter den $\alpha$ bedingen, wie $\pi_1$.

Es folgt hieraus, dass jede Permutation der $\alpha$ gleich oft durch die
Permutationen von $P_\lambda$ erzeugt wird, nämlich ebenso oft, als die $\alpha$
durch Permutationen aus $P_\lambda$ ungeändert bleiben. Bezeichnen wir diese Zahl
mit $p_0$, so ist also
\Weq{e-2-74-4}{4}{p_\lambda = p_0\, q,}
\emph{oder der Grad $p_\lambda$ der Gruppe $P_\lambda$ ist ein Vielfaches des Grades $q$
von $Q$.}

\NFolio{2}{294}Wir haben nun im \Go{\Here-s-1-154}{\S.\,154}, 7. des ersten Bandes den Satz bewiesen, dass der Grad
einer transitiven Permutationsgruppe immer durch die Anzahl der permutirten
Ziffern theilbar ist. Hier ist aber $f_1(x)$ irreducibel und demnach die Gruppe
$Q$ transitiv. Es ist also $q$ durch den Grad von $f_1(x)$, d.\,h. durch $m_1$
theilbar, und folglich ist nach \Go{\Here-e-2-74-4}{(4)} auch $p_\lambda$ durch $m_1$ theilbar.

Den Grad $p_{\lambda-1}$ von $P_{\lambda-1}$ erhalten wir nach der Bedeutung von
$j_\lambda$ in der Form:
\Weq{}{5}{p_{\lambda-1} = j_\lambda\, p_\lambda.}

Nun ist $p_\lambda$ ein Vielfaches von $m_1$, $j_\lambda$ ein Vielfaches von $h$,
und $h\, m_1 = m$ gleich dem Grade von $f(x)$. Demnach ist
\Weq{}{6}{p_{\lambda-1} = k\, m}
ein Vielfaches von $m$.

Aus der Bedeutung der $j$ ergiebt sich aber [\Go{\Here-e-2-73-2}{\S.\,73, (2)}]
$p_{\lambda-1} = j_\lambda j_{\lambda-1} \ldots\Br  j_\mu$\Sic{2x256},
und folglich haben wir die
Relation
\Weq{e-2-74-7}{7}{j_\lambda j_{\lambda+1} j_{\lambda+2} \ldots j_\mu = k\, m,}
woraus sich eine sehr merkwürdige Folgerung ziehen lässt.

Angenommen, es werde die irreducible Function $f(x)$ durch successive Adjunction
von Wurzeln cyklischer Gleichungen reducibel, dann lässt sich nach \Go{\Here-s-1-176}{\S.\,176}, Bd.~I
die Compositionsreihe \Go{\Here-e-2-74-1}{(1)} so geordnet annehmen, dass die Indices
$j_1, j_2, \ldots, j_\lambda$ Primzahlen sind. Es ist also, da $h$ ein Theiler von
$j_\lambda$ ist, $j_\lambda = h$, und $j_\lambda$ ist nach \Go{\Here-e-2-74-3}{(3)} eine in $m$
aufgehende Primzahl.

Wenn nun in $m$ ausser $j_\lambda$ noch eine zweite Primzahl $p$ aufgeht, so muss
nach \Go{\Here-e-2-74-7}{(7)} einer der Factoren $j_\lambda,\Br  j_{\lambda+1},\Br  j_{\lambda+2},\Br  \ldots,\Br  j_\mu$
durch $p$ theilbar sein, und sie können also gewiss nicht alle gleich $j_\lambda$
sein.

Daraus aber folgt nach dem Satze III, \Go{\Here-s-2-7}{\S.\,7}, dass man eine Compositionsreihe von
$P_\lambda$:
\Weq{e-2-74-8}{8}{P_\lambda,\ P_{\lambda+1},\ \ldots,\ P_{\mu-1},\ 1}
so finden kann, dass unter den Gruppen $P_\lambda,\Br  P_{\lambda+1},\Br  \ldots,\Br 
P_{\mu-1}$ eine, etwa $P_\nu$, ein \emph{Normaltheiler von} $P$ ist.

Dieses $P_\nu$ ist aber als Theiler der intransitiven Gruppe $P_\lambda$ selbst
intransitiv, und daher muss $P$ selbst \emph{imprimitiv} sein (Bd.~I, \Go{\Here-s-1-158}{\S.\,158}, 2).

Wir sprechen dies in folgender Form als Satz aus:

1. \emph{Wenn im Grade einer irreduciblen Gleichung mehrere verschiedene
Primzahlen aufgehen, so}
\NFolio{2}{295}\emph{kann diese Gleichung nur dann durch successive Adjunction von Wurzeln
cyklischer Gleichungen reducibel werden, wenn sie imprimitiv ist.}

Wir können über die Art und Weise der Reduction, ihre Möglichkeit vorausgesetzt,
noch einiges Nähere anführen. Ist $P_\nu$ die erste Gruppe der Reihe \Go{\Here-e-2-74-8}{(8)}, die
Normaltheiler von $P$ ist, so ist nach dem eben angeführten Satze III, \Go{\Here-s-2-7}{\S.\,7} bei
richtiger Anordnung der Compositionsreihe:
\Weq{}{9}{j_\lambda = j_{\lambda+1} \cdots = j_{\nu+1},\Sic{2x257}}
also alle gleich derselben Primzahl, und die Resolvente $\chi = 0$, durch die die
Gruppe $P$ auf $P_\nu$ reducirt wird, hat folglich eine metacyklische Gruppe.

Bezeichnen wir mit $A, B, \ldots, S$ die Systeme der Intransitivität der Gruppe
$P_\nu$, deren Anzahl $s$ sei, und setzen
\Weq{}{10}{m = r\, s,}
so wird durch Adjunction einer Wurzel von $\chi = 0$ die Function $f(x)$ in $s$
Factoren $r^{\text{ten}}$ Grades zerfallen.

Die $A, B, \ldots, S$ sind Systeme der Imprimitivität von $P$ (Bd.~I, \Go{\Here-s-1-158}{\S.\,158}, 2.).

Bezeichnen wir mit $Q$ die Gesammtheit aller Permutationen von $P$, die die
einzelnen Systeme $A, B, \ldots, S$ an ihrer Stelle lassen und nur die Elemente
der Systeme unter sich vertauschen, so ist $Q$, wie wir im \Go{\Here-s-1-158}{\S.\,158} des ersten
Bandes gesehen haben, ein Normaltheiler von $P$, und durch Adjunction der Wurzeln
einer Hülfsgleichung $s^{\text{ten}}$ Grades $\varphi(y) = 0$ zerfällt $f(x)$ in
$s$ Factoren $r^{\text{ten}}$ Grades, denen die einzelnen Systeme
$A, B, \ldots, S$ als Wurzeln angehören:
\[f(x) = f(x, y_\alpha)\, f(x, y_\beta)\, f(x, y_\gamma) \ldots\]

Da durch die Hülfsgleichung $\varphi(y) = 0$ die Gruppe $P$ auf $Q$ reducirt wird,
so ist die Gruppe von $\varphi(y) = 0$ isomorph mit $P/Q$. Andererseits ist aber
auch die intransitive Gruppe $P_\nu$ ein Theiler von $Q$, da die Systeme
$A, B, \ldots, S$ durch $P_\nu$ nicht verschoben werden, und wir können also den
Satz \Go{\Here-s-2-73}{\S.\,73}, 3. auf die drei Gruppen $P, Q, P_\nu$ anwenden. Da die Indexreihe
von $P/P_\nu$ nach Voraussetzung aus lauter Primzahlen besteht, so gilt nach
jenem Satze dasselbe von $P/Q$. Diese Gruppe ist metacyklisch und also ist auch
die Hülfsgleichung $\varphi(y) = 0$ metacyklisch. Es folgt also der Satz:

\NFolio{2}{296}\emph{2. Wenn eine irreducible Gleichung, in deren Grad mehr als eine
Primzahl aufgeht, durch successive Adjunction von Radicalen in Factoren
zerfällt, so wird eine Zerfällung in $s$ Factoren $r^{\text{ten}}$ Grades
herbeigeführt durch Adjunction der Wurzeln einer metacyklischen Gleichung
$r^{\text{ten}}$ Grades.}\Sic{2x258}

Dieser Satz enthält als speciellen Fall den von Abel herrührenden
Satz, dass eine irreducible Gleichung, deren Grad $m$ nicht die Potenz einer
Primzahl ist, nur dann durch Radicale lösbar sein kann, wenn sie durch
Adjunction der Wurzeln einer lösbaren Gleichung niedrigeren Grades, deren Grad
ein Theiler von $m$ ist, in Factoren zerfällt\footnote{Abel giebt den Satz ohne Beweis in der
Abhandlung „Sur la rés. algébr. des équations“. Oeuvres complètes
1881, Bd.~II, S.~217. Vgl. auch die Abhandlung von Galois in Liouville's Journal, Bd.~11.}. Damit ist die
Frage nach der Auflösung einer Gleichung durch Radicale oder auch nur der
Reduction einer Gleichung durch Radicale ausserordentlich vereinfacht. Man kann
in der That die fernere Untersuchung auf Gleichungen beschränken, deren Grad
eine Primzahl oder eine Primzahlpotenz ist, weil darauf alle anderen Fälle durch
wiederholte Anwendung des Satzes 2. zurückgeführt sind.

So gestattet z.\,B. die Frage nach allen durch Radicale lösbaren irreduciblen
Gleichungen $6^{\text{ten}}$ Grades eine geradezu triviale Antwort:

\emph{Um alle metacyklischen Gleichungen $6^{\text{ten}}$ Grades in irgend einem
Körper $\Omega$ zu erhalten, adjungire man dem Körper $\Omega$ eine
Quadratwurzel und bilde in dem erweiterten Körper alle cubischen Gleichungen,
oder man adjungire die Wurzel einer cubischen Gleichung und bilde in dem
erweiterten Körper alle quadratischen Gleichungen.}

Als Beispiel einer solchen Gleichung führen wir die von Hesse
behandelte an, von der die Kreisschnitte einer nicht auf die Hauptaxen
bezogenen Fläche $2^{\text{ten}}$ Grades abhängen. Dies Problem wird durch
Quadratwurzeln gelöst, wenn vorher durch die Lösung einer cubischen Gleichung
die Hauptaxen bestimmt sind\footnote{Hesse, „Ueber die Auflösung derjenigen
Gleichungen $6^{\text{ten}}$ Grades etc.“ Crelle's Journal, Bd.~41
(1851).}.

\NextFolio{2}{297}\WSec{2}{75}{Metacyklische Gleichungen, deren Grad eine Primzahlpotenz ist.}{Metacyklische Gleichungen, deren Grad eine Primzahlpotenz ist.}
Nach den letzten Sätzen concentrirt sich das Interesse weiterer Untersuchungen über metacyklische Gleichungen hauptsächlich auf den Fall, dass der Grad der Gleichung eine Potenz $p^k$ einer Primzahl $p$ ist. Wir setzen die Gleichung als irreducibel voraus und beschränken uns auf die Betrachtung \emph{primitiver Gleichungen}; denn die Auflösung der imprimitiven reducirt sich auf die successive Lösung zweier (oder mehrerer) primitiver Gleichungen, deren Grade gleichfalls Potenzen von $p$ sind, und die, wenn die ursprüngliche Gleichung metacyklisch ist, auch metacyklisch sein müssen.

Wir nehmen also jetzt an, es sei $P$ die Gruppe einer irreduciblen primitiven metacyklischen Gleichung $f(x) = 0$ vom Grade $p^k$. Nach Bd.~I, \Go{\Here-s-1-158}{\S.\,158}, 2. muss nicht nur $P$ selbst, sondern alle seine Normaltheiler (mit Ausnahme der Einheitsgruppe) noch \emph{transitiv} sein. Nun wenden wir den in \Go{\Here-s-2-8}{\S.\,8} allgemein bewiesenen Satz IV. an, nach dem $P$ einen Normaltheiler $Q$ mit lauter commutativen Elementen besitzt, und wenn mehrere solche Theiler vorhanden sind, so verstehen wir unter $Q$ einen von ihnen, dessen Grad möglichst niedrig, aber noch grösser als 1 ist. Diese Gruppe $Q$ ist also gleichfalls noch transitiv. $Q$ kann aber keinen von der Einheit verschiedenen echten Theiler mehr haben, der zugleich Normaltheiler von $P$ ist, weil sonst dieser an die Stelle von $Q$ treten würde.

Wenn durch die gehörigen Adjunctionen die Gruppe unserer Gleichung von $P$ auf $Q$ reducirt ist, so ist $f(x) = 0$ in dem erweiterten Rationalitätsbereiche zu einer \emph{Abel'schen Gleichung} geworden, und da sie noch irreducibel geblieben ist, so ist nach Bd.~I, \Go{\Here-s-1-162}{\S.\,162} der Grad der Gleichung gleich dem Grade der Gruppe; d.\,h. $Q$ ist eine Abel'sche Gruppe vom Grade $p^k$. Die Grade aller Elemente von $Q$ sind also Potenzen von $p$. Wir wollen nachweisen, dass ausser dem Einheitselemente in $Q$ \emph{nur Elemente vom Grade $p$ selbst vorkommen}.

Nehmen wir an, es sei $p^\lambda$ der höchste Grad, der unter den Elementen von $Q$ vorkommt, und es sei $\lambda > 1$. Dann bilden alle Elemente von $Q$, deren Grad ein Theiler von $p^{\lambda-1}$ ist, einen
\NFolio{2}{298}Theiler $Q'$ von $Q$, der sowohl von $Q$ selbst als von der Einheitsgruppe verschieden ist. Dieser Theiler $Q'$ muss aber ein Normaltheiler von $P$ sein, weil, wenn $\pi$ in $Q$, $\gamma$ in $P$ enthalten ist, $\gamma^{-1}\pi\gamma$, was vom selben Grade wie $\pi$ ist, gleichfalls in $Q$ enthalten sein muss, und also zu $Q'$ gehört, wenn $\pi$ zu $Q'$ gehört. Da nun aber, wie oben bemerkt, $Q$ keinen echten Theiler haben kann, der grösser als die Einheitsgruppe und zugleich Normaltheiler von $P$ ist, so muss $\lambda = 1$ sein.

\WSec{2}{76}{Darstellung der Abel'schen Gruppe $Q$.}{Darstellung der Abel’schen Gruppe Q.}
Die Betrachtungen des vorigen Paragraphen haben gezeigt, dass in einer metacyklischen Gruppe $P$, die als Galois'sche Gruppe einer irreduciblen primitiven Gleichung $f(x) = 0$ des Grades $n = p^k$ auftreten kann, eine \emph{Abel'sche Gruppe} $Q$ als Normaltheiler enthalten sein muss, deren Grad $p^k$ ist, und die ausser dem Einheitselemente nur Elemente vom Grade $p$ enthält.

Nach \Go{\Here-s-2-9}{\S.\,9} lässt sich diese Gruppe $Q$ durch eine Basis darstellen, die aus $k$ Elementen $A_1, A_2, \ldots, A_k$ vom Grade $p$ besteht, so dass jedes Element von $Q$ die Form erhält:
\Weq{e-2-76-1}{1}{A_1^{z_1} A_2^{z_2} \ldots A_k^{z_k},}
und hierin durchlaufen $z_1, z_2, \ldots, z_k$ von einander unabhängig je ein volles Restsystem nach dem Modul $p$. Wir gehen nun, um die entsprechende Permutationsgruppe zu finden, von einer beliebigen Wurzel $x$ von $f(x)$ aus, bezeichnen die Wurzel, in die $x$ durch die Permutation \Go{\Here-e-2-76-1}{(1)} übergeht, mit
\Weq{e-2-76-2}{2}{[z_1, z_2, \ldots, z_k],}
und setzen fest, dass dies Zeichen seine Bedeutung nicht ändern soll, wenn die Zahlen $z_1, z_2, \ldots, z_k$ beliebig um Vielfache von $p$ verändert werden. Der Wurzel $x$, von der wir ausgingen, kommt dann das Zeichen $[0, 0, \ldots, 0]$ zu, und durch das Zeichen \Go{\Here-e-2-76-2}{(2)} ist jede Wurzel von $f(x)$ ein und nur einmal dargestellt.

Wenn $x$ durch eine Permutation $A'$ in $x'$ und $x'$ durch $A''$ in $x''$ übergeht, so geht $x$ durch die Permutation $A' A''$ in $x''$ über. Daraus folgt aber, dass $[z_1, z_2, \ldots, z_k]$ durch die Permutation
\Weq{}{3}{A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_k^{\alpha_k}}
\NFolio{2}{299}in $[z_1+\alpha_1, z_2+\alpha_2, \ldots, z_k+\alpha_k]$ übergeht. Demnach können wir die Permutation $A$ auch so bezeichnen:
\Weq{}{4}{\begin{pmatrix} z_1, & z_2, & \ldots, & z_k \\ z_1+\alpha_1, & z_2+\alpha_2, & \ldots, & z_k+\alpha_k \end{pmatrix},}
und man erhält die ganze Gruppe $Q$, wenn man $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_k$ je ein volles Restsystem nach dem Modul $p$ durchlaufen lässt.

Die Gruppe $Q$, deren Bildungsweise jetzt festgestellt ist, muss ein Normaltheiler von $P$ sein, und daraus lässt sich eine allgemeine Form herleiten, in der alle Permutationen von $P$ enthalten sein müssen.

Dazu bedürfen wir eines Hülfssatzes über die analytische Darstellung der Permutationen, den wir zunächst ableiten.

\WSec{2}{77}{Analytische Darstellung der Permutationen.}{Analytische Darstellung der Permutationen.}
{\itshape Hülfssatz. Wenn bei irgend einer Permutation der Grössen \Go{\Here-e-2-76-2}{(2), \S.\,76}, $z_1$ in $z_1'$, $z_2$ in $z_2'$, \ldots, $z_k$ in $z_k'$ übergeht, so kann man immer
\Weq{e-2-77-1}{1}{\begin{aligned}
z_1' &\equiv \varphi_1(z_1, z_2, \ldots, z_k)\\
z_2' &\equiv \varphi_2(z_1, z_2, \ldots, z_k)\\
&\;\cdots\cdots\cdots\cdots\\
z_k' &\equiv \varphi_k(z_1, z_2, \ldots, z_k)
\end{aligned} \pmod{p}.}
setzen, worin $\varphi_1,\Br  \varphi_2,\Br  \ldots,\Br  \varphi_k$ ganze rationale Functionen der Variablen $z_1, z_2, \ldots, z_k$ mit ganzzahligen Coëfficienten bedeuten, die in Bezug auf keine der Variablen den Grad $p - 1$ übersteigen.}

Der Satz ist eine Verallgemeinerung des entsprechenden Satzes im \Go{\Here-s-1-180}{\S.\,180} des ersten Bandes. Dort ist der Satz für $k = 1$ bewiesen. Dem allgemeinen Beweise, der auf der vollständigen Induction beruht, schicken wir folgende Erwägungen voraus.

Da wir in \Go{\Here-e-2-77-1}{(1)} für die Argumente $z_i$ alle Combinationen von $k$ Reihen nach dem Modul $p$ zu setzen haben, so ergeben sich $p^k$ solcher Systeme. Jede der Functionen $\varphi$ hat $p^k$ unbestimmte Coëfficienten, und wenn also die $z_k'$ gegeben sind, so erhalten wir $kp^k$ lineare Congruenzen für ebenso viele unbekannte Zahlen, nämlich die Coëfficienten der $\varphi_k$. Es ist nur noch nachzuweisen,
\NFolio{2}{300}dass diese Congruenzen von einander unabhängig sind. Hierbei können wir jede der Functionen $\varphi$ für sich betrachten. Setzen wir also
\Weq{}{2}{z' \equiv \varphi(z_1, z_2, \ldots, z_k) \pmod{p},}
so haben wir, wenn wir für jede Combination der $z_i$ den zugehörigen Werth von $z'$ kennen, $p^k$ lineare Congruenzen zur Bestimmung der Coëfficienten von $\varphi$. Es ist zu beweisen, dass diese Congruenzen immer lösbar sind, wobei wir voraussetzen können, dass diese Möglichkeit für Functionen von weniger Variablen schon erwiesen sei.

Wenn wir nun $\varphi$ nach Potenzen der Variablen $z_1$ ordnen, so erhalten wir
\Weq{e-2-77-3}{3}{z' \equiv \chi_0 z_1^{p-1} + \chi_1 z_1^{p-2} + \cdots + \chi_{p-1} \pmod{p},}
worin die Coëfficienten $\chi_0, \chi_1, \ldots, \chi_{p-1}$ ebensolche Functionen sind wie $\varphi$, nur dass sie von einer Variablen weniger abhängen.

Halten wir irgend eine der Combinationen der $z_2, \ldots, z_k$ fest, und setzen $z_1 = 0, 1, \ldots, p - 1$, so erhalten wir aus \Go{\Here-e-2-77-3}{(3)} ein System von $p$ linearen Congruenzen, dessen Determinante nicht durch $p$ theilbar ist, und wir können daraus, wie im \Go{\Here-s-1-180}{\S.\,180} des ersten Bandes, die Werthe von $\chi_0, \chi_1, \ldots, \chi_{p-1}$ für diese Combination der $z_2, \ldots, z_k$ bestimmen, und daher sind für jede Combination der Variablen die Werthe der Function $\chi_i$ (nach dem Modul $p$) bekannt. Der Voraussetzung nach können wir aber die Coëfficienten der Functionen $\chi_i$, die ja nur von $k - 1$ Variablen abhängen, daraus bestimmen, und damit ist der Hülfssatz bewiesen.

Hiernach können wir jede Permutation der Wurzeln $[z_1, \ldots, z_k]$ so darstellen:
\Weq{e-2-77-4}{4}{\begin{pmatrix} z_1, & z_2, & \ldots \\ \varphi_1(z_1, z_2, \ldots), & \varphi_2(z_1, z_2, \ldots), & \ldots \end{pmatrix},}
oder in noch abgekürzterer Schreibweise:
\Weq{e-2-77-5}{5}{\begin{pmatrix} z \\ \varphi(z) \end{pmatrix}.}

In dem Symbol \Go{\Here-e-2-77-4}{(4)} können wir, ohne seine Bedeutung zu ändern, $z_1, z_2, \ldots$ durch irgend eine andere Combination $z_1', z_2', \ldots$ ersetzen, und wenn also nach dem Hülfssatze
\[z_i' = \psi_i(z_1, z_2, \ldots)\]
\NFolio{2}{301}ist, so können wir \Go{\Here-e-2-77-4}{(4)} oder \Go{\Here-e-2-77-5}{(5)} auch so darstellen:
\Weq{}{6}{\begin{pmatrix} \psi_1(z_1, z_2, \dots), & \psi_2(z_1, z_2, \dots), \dots \\ \varphi_1(\psi_1, \psi_2, \dots), & \varphi_2(\psi_1, \psi_2, \dots), \dots \end{pmatrix} = \begin{pmatrix} \psi(z) \\ \varphi[\psi(z)] \end{pmatrix}.}

Dies führt zur Zusammensetzung der Permutationen:
\Weq{e-2-77-7}{7}{\begin{pmatrix} z \\ \psi(z) \end{pmatrix}\begin{pmatrix} z \\ \varphi(z) \end{pmatrix} = \begin{pmatrix} z \\ \varphi[\psi(z)] \end{pmatrix}.}

\WSec{2}{78}{Darstellung der metacyklischen Gruppe $P$.}{Darstellung der metacyklischen Gruppe P.}
Nun soll die Gruppe $Q$ ein Normaltheiler der Gruppe $P$ sein, d.\,h. wenn $A$ eine Permutation aus $Q$, $B$ eine Permutation aus $P$ ist, so soll sich eine zweite Permutation $A'$ aus $Q$ so
bestimmen lassen, dass
\Weq{}{1}{AB = BA'}
ist. Setzen wir in der abgekürzten Bezeichnung des vorigen Paragraphen
\[A = \begin{pmatrix} z \\ z+\alpha \end{pmatrix}, \quad A' = \begin{pmatrix} z \\ z+\alpha' \end{pmatrix}, \quad B = \begin{pmatrix} z \\ \varphi(z) \end{pmatrix},\]
so wird
\[AB = \begin{pmatrix} z \\ \varphi(z+\alpha) \end{pmatrix}, \quad BA' = \begin{pmatrix} z \\ \varphi(z)+\alpha' \end{pmatrix},\]
oder
\[\varphi(z+\alpha) \equiv \varphi(z) + \alpha'.\]

Diese Congruenz aber ist nur ein abgekürztes Symbol für das System der Congruenzen nach dem Modul $p$:
\Weq{e-2-78-2}{2}{\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_1' \\
\varphi_2(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \varphi_2(z_1, z_2, \dots) + \alpha_2' \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}}

Hierin kann das System der Zahlen $\alpha_1, \alpha_2, \dots$ nach dem Modul $p$ beliebig gegeben sein, $\alpha_1', \alpha_2', \dots$ sind dadurch bestimmt.

Setzen wir in der ersten der Formeln \Go{\Here-e-2-78-2}{(2)} je eine der Zahlen $\alpha_1, \alpha_2, \dots$ gleich 1, die übrigen gleich 0, so mag sich ergeben:
\Weq{}{3}{\begin{aligned}
\varphi_1(z_1+1, z_2 \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_{1,1} \\
\varphi_1(z_1, z_2+1, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_{1,2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}}

\NFolio{2}{302}Wenn man die erste dieser Formeln $\alpha_1$ mal, die zweite $\alpha_2$ mal
nach einander anwendet u.\,s.\,f., so folgt:
\[\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_1\alpha_{1,1} \\
\varphi_1(z_1, z_2+\alpha_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_2\alpha_{1,2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{aligned}\]
und wenn man in der ersten $z_2$ in $z_2+\alpha_2$ verwandelt, und die
zweite anwendet und so fortfährt, so ergiebt sich schliesslich:
\Weq{e-2-78-4}{4}{\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \\
\varphi_1(z_1, z_2, \dots) + \alpha_1\alpha_{1,1} + \alpha_2\alpha_{1,2} + \cdots
\end{aligned}}

Hierin setzen wir nun $z_1, z_2, \cdots = 0$ und schreiben dann an Stelle von
$\alpha_1, \alpha_2, \dots$ wieder $z_1, z_2, \dots$. Ferner bezeichnen
wir $\varphi_1(0, 0, \dots)$ durch $\alpha_1$ und erhalten so aus \Go{\Here-e-2-78-4}{(4)}:
\Weq{}{5}{\varphi_1(z_1, z_2, \dots) \equiv \alpha_1 + z_1\alpha_{1,1} + z_2\alpha_{1,2} + \cdots,}
d.\,h. $\varphi_1$ muss eine \emph{lineare Function} sein.

Genau auf dieselbe Weise verfahren wir mit sämmtlichen Congruenzen \Go{\Here-e-2-78-2}{(2)} und gelangen so zu folgendem Endresultate:

I. \emph{Alle Permutationen der Galois'schen Gruppe $P$ einer primitiven irreduciblen metacyklischen Gleichung vom Grade $p^k$}
\[\begin{pmatrix} z_1, z_2, \dots, z_k \\ z_1', z_2', \dots, z_k' \end{pmatrix}\]
\emph{sind von der Form}
\Weq{e-2-78-6}{6}{\begin{aligned}
z_1' &\equiv \alpha_{1,1}z_1 + \alpha_{1,2}z_2 + \cdots + \alpha_{1,k}z_k + \alpha_1 \\
z_2' &\equiv \alpha_{2,1}z_1 + \alpha_{2,2}z_2 + \cdots + \alpha_{2,k}z_k + \alpha_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
z_k' &\equiv \alpha_{k,1}z_1 + \alpha_{k,2}z_2 + \cdots + \alpha_{k,k}z_k + \alpha_k
\end{aligned} \pmod{p}.}

Das System der Congruenzen \Go{\Here-e-2-78-6}{(6)} stellt immer dann und nur dann eine Permutation dar, wenn die Determinante
\[\sum \pm \alpha_{1,1}\alpha_{2,2}\cdots\alpha_{k,k}\]
nicht durch $p$ theilbar ist, weil dann und nur dann auch umgekehrt zu jedem Systeme der $z'$ ein bestimmtes System der $z$ (nach dem Modul $p$) gehört.

Der Inbegriff aller Permutationen \Go{\Here-e-2-78-6}{(6)} ist in der That eine Gruppe, die die \emph{allgemeine lineare Congruenzgruppe} heisst, und in ihr müssen die metacyklischen Gruppen $P$ enthalten
\NFolio{2}{303}sein. Es sind aber nicht alle linearen Congruenzgruppen auch umgekehrt metacyklisch, und diese daraus auszusondern, ist noch ein weiteres Problem, das bis jetzt nur in besonderen Fällen gelöst ist\footnote{C. Jordan, Liouville's Journ. de Mathém. Sér. \Go{\Here-e-2-78-2}{(2)}, Bd.~XIII.}.

Um aber das Problem wenigstens genauer zu formuliren, fügen wir noch folgende Betrachtungen bei.

Wir bezeichnen die vollständige lineare Congruenzgruppe \Go{\Here-e-2-78-6}{(6)} mit $R$, und sondern daraus die darin enthaltene Gruppe der linearen homogenen Substitutionen
\Weq{e-2-78-7}{7}{\begin{aligned}
z_1' &\equiv \alpha_{1,1}z_1 + \alpha_{1,2}z_2 + \cdots + \alpha_{1,k}z_k \\
z_2' &\equiv \alpha_{2,1}z_1 + \alpha_{2,2}z_2 + \cdots + \alpha_{2,k}z_k \pmod{p} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
z_k' &\equiv \alpha_{k,1}z_1 + \alpha_{k,2}z_2 + \cdots + \alpha_{k,k}z_k
\end{aligned}}
mit nicht verschwindender Determinante ab, die \emph{lineare homogene Congruenzgruppe} genannt, die wir mit $S$ bezeichnen wollen. Ferner ist in \Go{\Here-e-2-78-6}{(6)} die $k$ fach cyklische Gruppe $Q$ enthalten, die aus den Substitutionen
\Weq{e-2-78-8}{8}{z_1' = z_1 + \alpha_1, \quad z_2' = z_2 + \alpha_2, \dots, \quad z_k' = z_k + \alpha_k}
besteht.

Bedeutet nun $\sigma$ ein Element aus $S$ und $\gamma$ ein Element aus $Q$, so ergiebt sich aus der Compositionsregel \Go{\Here-e-2-77-7}{\S.\,77, (7)} ohne Schwierigkeit, dass sich jede Substitution $\pi$ aus der Gruppe $R$ \emph{auf eine} und \emph{nur auf eine} Weise in jeder der beiden Formen
\Weq{e-2-78-9}{9}{\pi = \sigma\gamma = \gamma'\sigma}
darstellen lässt, worin, wenn $\sigma, \gamma$ durch \Go{\Here-e-2-78-7}{(7)}, \Go{\Here-e-2-78-8}{(8)} bestimmt sind, $\gamma'$ die Substitution
\Weq{}{10}{z_1' = z_1 + \alpha_1', \quad z_2' = z_2 + \alpha_2', \dots, \quad z_k' = z_k + \alpha_k'}
bedeutet, wenn die $\alpha_i'$ aus den $\alpha_i$ durch\Sic{2x259} die Substitution $\sigma$ abgeleitet sind.

$Q$ ist ein Normaltheiler von $R$; denn ist $\gamma_1$ ein beliebiges Element aus $Q$, so ist bei mehrmaliger Anwendung von \Go{\Here-e-2-78-9}{(9)}:
\[\sigma\gamma\gamma_1 = \gamma'\gamma_1'\sigma = \gamma'\gamma_1'\sigma\gamma^{-1}\gamma = \gamma'\gamma_1'\gamma'^{-1}\sigma\gamma,\]
also, wenn
\[\sigma\gamma = \pi, \quad \gamma'\gamma_1'\gamma'^{-1} = \gamma_1''\]
gesetzt wird,
\[\pi\gamma_1 = \gamma_1''\pi,\]
\NFolio{2}{304}und folglich
\Weq{e-2-78-11}{11}{\pi^{-1}Q\pi = Q.}

Wenn nun $\pi$ irgend einen Theiler $R_1$ von $R$ durchläuft, der seinerseits die Gruppe $Q$ enthält, so ist $Q$ Normaltheiler von $R_1$ und die in \Go{\Here-e-2-78-9}{(9)} vorkommende Substitution $\sigma$ muss einen Theiler $S_1$ von $S$ durchlaufen. Man kann setzen:
\[R_1 = S_1 Q = Q S_1,\]
und da die in der Form \Go{\Here-e-2-78-9}{(9)} enthaltenen Substitutionen alle von einander verschieden sind, so ist der Grad von $R_1$ gleich dem Producte der Grade von $S_1$ und $Q$. Ist $R_2$ ein Normaltheiler von $R_1$, der gleichfalls noch $Q$ (als Normaltheiler) enthält, so ist ebenso
\[R_2 = S_2 Q,\]
und $S_2$ ist ein Normaltheiler von $S_1$.

Denn nach Voraussetzung ist für jedes Element $\pi_1$ aus $R_1$
\[\pi_1^{-1}S_2 Q \pi_1 = S_2 Q,\]
also nach \Go{\Here-e-2-78-11}{(11)}:
\[\pi_1^{-1}S_2 Q \pi_1 = \pi_1^{-1}S_2\pi_1 Q = S_2 Q,\]
und folglich
\[\pi_1^{-1}S_2\pi_1 = S_2,\]
und da dies auch für $\pi_1 = \sigma_1$ gilt, wo $\sigma_1$ in $S_1$ enthalten ist, so ist $S_2$ Normaltheiler von $S_1$. Umgekehrt ist, wenn $S_2$ ein Normaltheiler von $S_1$ ist, $S_2 Q$ Normaltheiler von $S_1 Q$. Denn wenn $S_2\sigma_1 = \sigma_1 S_2$ ist, so folgt
\[\sigma_1 S_2 Q = S_2\sigma_1 Q = S_2 Q\sigma_1,\]
und daraus
\[\gamma\sigma_1 S_2 Q = \gamma S_2 Q\sigma_1 = S_2\gamma' Q\sigma_1 = S_2 Q\sigma_1 = S_2 Q\gamma^{-1}\gamma\sigma_1 = S_2 Q\gamma\sigma_1\]
(weil $\gamma' Q = Q\gamma^{-1} = Q$ ist); d.\,h.
\[\pi_1 S_2 Q = S_2 Q\pi_1,\]
w.\,z.\,b.\,w. Hieraus aber ergiebt sich Folgendes:

II. \emph{Ist $P$ die Galois'sche Gruppe einer primitiven irreduciblen metacyklischen Gleichung vom Grade $p^k$, so ist $P$ in der Form darstellbar:}
\[P = TQ,\]
\emph{worin $T$ eine in der Congruenzgruppe $S$ enthaltene metacyklische Gruppe ist.}

\NFolio{2}{305}Die Aufgabe der Auffindung aller dieser metacyklischen
Gleichungen ist also darauf zurückgeführt, alle metacyklischen
Theiler der homogenen Congruenzgruppe $S$ zu finden.

Nehmen wir als Beispiel den Fall $p = 3$, $k = 2$, fragen
also nach den metacyklischen Gleichungen $9^{\text{ten}}$ Grades, so handelt
es sich nach diesem Satze um die Gruppe $S$ der nach dem
Modul 3 genommenen linearen Substitutionen
\Weq{}{12}{\sigma = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix},}
mit denen wir uns, unter etwas anderem Gesichtspunkte, im \Go{\Here-s-2-66}{\S.\,66}
beschäftigt haben.

Wir haben dort zunächst einen Theiler $E$ von $S$ betrachtet,
der aus allen Substitutionen $\sigma$ mit der Bedingung $a\,d - b\,c$
$\equiv 1 \pmod{3}$ besteht, und haben ausserdem zwei Substitutionen
\Weq{e-2-78-13}{13}{\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \quad \begin{pmatrix} -a, & -b \\ -c, & -d \end{pmatrix}}
zu einem einzigen Elemente zusammengefasst. Die so specialisirte
Gruppe war vom Grade 12 und hatte einen Normaltheiler
vom Index 3:
\[G = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 1, & -1 \end{pmatrix},\]
aus dem $E$ so zusammengesetzt war:
\[E = G + \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} G + \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} G.\]

In der Gruppe $S$ gelten aber die beiden Substitutionen \Go{\Here-e-2-78-13}{(13)}
als verschieden, und ausserdem müssen noch die Substitutionen
$\sigma$, deren Determinante $a\,d - b\,c \equiv -1 \pmod{3}$ ist, dazu
genommen werden, wodurch sich der Grad der Gruppe auf 48
erhöht. $G$ erweitert sich durch die Aenderung der Vorzeichen
aller Elemente zu einer Gruppe $8^{\text{ten}}$ Grades und $E$ zu einer
Gruppe $24^{\text{sten}}$ Grades, von der das erweiterte $G$ Normaltheiler
ist. Hier ist nun die ganze Gruppe $S$ \emph{metacyklisch}, wie man
aus folgender Zusammensetzung sieht, in der die erweiterte
Gruppe $G$ mit $S_2$ und die erweiterte Gruppe $E$ mit $S_1$ bezeichnet
ist:
\[S_4 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\]
\[\Folio{2}{306}\begin{aligned}
S_3 &= S_4 + \begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix} S_4 \\
S_2 &= S_3 + \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} S_3 \\
S_1 &= S_2 + \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} S_2 + \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} S_2 \\
S &= S_1 + \begin{pmatrix} -1, & 0 \\ 0, & 1 \end{pmatrix} S_1.
\end{aligned}\]

Wir haben hiernach die Compositions- und Indexreihe von $S$
\[\begin{gathered}
S,\ S_1,\ S_2,\ S_3,\ S_4, \\
2 \quad 3 \quad 2 \quad 2
\end{gathered}\]
und wir kommen also hier zu dem Ergebniss, \emph{dass alle Gleichungen $9^{\text{ten}}$ Grades mit linearer Congruenzgruppe metacyklisch sind}.

\WSec{2}{79}{Ternäre lineare Congruenzgruppe für den Modul 2.}{Ternäre lineare Congruenzgruppe für den Modul 2.}
Mannigfache interessante Beziehungen ergeben sich, wenn
wir die ternäre lineare Congruenzgruppe $R$ für den Modul 2
betrachten, die als transitive Permutationsgruppe von acht Elementen
aufgefasst werden kann, und die Gruppe der metacyklischen
Gleichungen $8^{\text{ten}}$ Grades enthalten muss. Nach dem
oben Bewiesenen kommt es vor Allem darauf an, die homogene
Congruenzgruppe $S$ zu betrachten, die aus den Elementen
\Weq{}{1}{\sigma = \begin{pmatrix} a, & b, & c \\ a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \end{pmatrix}}
besteht, worin die Ziffern $a, b, c, \ldots$ nach dem Modul 2, also $= 0$
oder $= 1$, anzunehmen sind, und die nach der im \Go{\Here-s-2-37}{\S.\,37} gegebenen
Vorschrift componirt werden. Es kommen dabei nur solche
Systeme der Zahlen $a, b, c, \ldots$ in Betracht, deren Determinante
$= 1$, d.\,h. ungerade ist.

Um den Grad der Gruppe $S$ zu ermitteln, beachte man, dass
die erste Zeile von $\sigma$ sieben verschiedene Formen haben kann:
\[(1,0,0),\ (0,1,0),\ (0,0,1),\ (0,1,1),\ (1,0,1),\ (1,1,0),\ (1,1,1).\]

\NFolio{2}{307}Für die erste Annahme $(a, b, c) = (1, 0, 0)$ wird die Determinante
von $\sigma$ gleich $b_1 c_2 - c_1 b_2$, was auf sechs verschiedene
Arten $= 1$ werden kann, nämlich:
\[\begin{pmatrix} b_1, & c_1 \\ b_2, & c_2 \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ 1, & 0 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 1, & 0 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}.\]

Dann können noch $a_1, a_2$ auf vier verschiedene Arten angenommen
werden. Also hat man, wenn die erste Zeile $(1, 0, 0)$
ist, 24 verschiedene Formen von $\sigma$. Dieselbe Zahl ergiebt sich
für die Annahme der ersten Zeile in den Formen $(0, 1, 0), (0, 0, 1)$.
Das Gleiche erhält man aber auch für die anderen Annahmen
über die erste Zeile. Denn ist diese z.\,B. $(0, 1, 1)$, so muss
\[a_1 (b_2 - c_2) - a_2 (b_1 - c_1) \equiv 1 \pmod{2}\]
sein, was wieder sechs Möglichkeiten für $a_1, b_1 - c_1, a_2, b_2 - c_2$
ergiebt, und da man $c_1, c_2$ auf vier Arten annehmen kann, so
erhält man wieder 24 Möglichkeiten. Endlich muss, wenn die
erste Zeile $(1, 1, 1)$ ist,
\[(a_1 - c_1)(b_2 - c_2) - (a_2 - c_2)(b_1 - c_1) \equiv 1 \pmod{2}\]
sein, was zu derselben Zahl führt.

Die Gesammtzahl aller verschiedenen
Substitutionen $\sigma$, d.\,h. der Grad von $S$ ist also 168.
Die Zahl 168 als Gradzahl einer Gruppe ist uns schon einmal
begegnet, nämlich bei der Gruppe $L_7$ (\Go{\Here-s-2-66}{\S.\,66}, 72), und es liegt
daher die Vermuthung nahe, dass die Gruppen $S$ und $L_7$
isomorph sein möchten. Wenn sich diese Vermuthung bestätigt,
so würde die Untersuchung der Gruppe $S$ dadurch wesentlich
erleichtert sein, dass wir die Divisoren der
Gruppe $L_7$ schon kennen.

Diese Vermuthung zu prüfen, dient aber das Theorem I.
in \Go{\Here-s-2-72}{\S.\,72}.

Wir suchen zu diesem Zweck erzeugende Elemente $\chi, \omega, \Theta, \tau$
der Gruppe $S$ so auszuwählen, dass sie den charakteristischen
Bedingungen des Theorems I., \Go{\Here-s-2-72}{\S.\,72} genügen. Dies kann auf
mehrfache Weise geschehen. Es fehlt freilich an einem allgemeinen
Verfahren dazu, gelingt aber leicht durch einige Versuche.

Man wählt zunächst ein Element $7^{\text{ten}}$ Grades beliebig aus
und bildet daraus die Periode, etwa
\Weq{}{2}{\Folio{2}{308}\begin{aligned}
\tau &= \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}, &
\tau^2 &= \begin{pmatrix} 1, & 1, & 1 \\ 1, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix}, &
\tau^3 &= \begin{pmatrix} 0, & 1, & 1 \\ 1, & 1, & 1 \\ 1, & 0, & 1 \end{pmatrix}. \\
\tau^4 &= \begin{pmatrix} 1, & 1, & 0 \\ 0, & 1, & 1 \\ 1, & 1, & 1 \end{pmatrix}, &
\tau^5 &= \begin{pmatrix} 0, & 0, & 1 \\ 1, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}, &
\tau^6 &= \begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 1, & 0 \end{pmatrix}
\end{aligned}}

Hierauf sucht man unter den Elementen $2^{\text{ten}}$ Grades, deren
es 21 giebt, ein passendes für $\omega$ aus; es eignet sich z.\,B. dieses
\Weq{}{3}{\omega = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix};}
und dann sind nach den Formeln \Go{\Here-e-2-72-17}{\S.\,72, (17)} die Elemente $\Theta$
und $\chi$ bestimmt:
\Weq{}{4}{\Theta = \begin{pmatrix} 1, & 1, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}, \quad \Theta^2 = \begin{pmatrix} 1, & 1, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad \Theta^3 = \begin{pmatrix} 1, & 0, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}}
\Weq{}{5}{\Tight \chi = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 1 \end{pmatrix}, \quad \chi^2 = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 1 \\ 0, & 1, & 0 \end{pmatrix}.}

Hierauf ist es Sache einer einfachen Rechnung, die Formeln
des Theorems I., \Go{\Here-s-2-72}{\S.\,72} zu bestätigen, wodurch die Uebereinstimmung
der Gruppen $S$ und $L_7$ nachgewiesen ist.

Es folgt daraus, dass die Gruppe $S$ ebenso wie $L_7$ \emph{einfach}
ist.

\WSec{2}{80}{Resolventen der Gleichung $8^{\text{ten}}$ Grades.}{Resolventen der Gleichung 8 ten Grades.}
Um nun die Anwendung auf die Theorie der Gleichungen
$8^{\text{ten}}$ Grades zu machen, bezeichnen wir wie früher mit $Q$ die
cyklische Gruppe $8^{\text{ten}}$ Grades:
\[\begin{pmatrix} z_1, & z_2, & z_3 \\ z_1 + h_1, & z_2 + h_2, & z_3 + h_3 \end{pmatrix} \pmod{2},\]
oder kürzer
\[(z_i,\ z_i + h_i),\]
und mit $S$ die im \Go{\Here-s-2-79}{\S.\,79} betrachtete ternäre Congruenzgruppe,
und setzen
\[R = S\,Q,\]
\NFolio{2}{309}so dass $R$ die gesammte ternäre lineare Congruenzgruppe für den Modul 2 ist.

Wir betrachten ein System von acht unabhängigen Veränderlichen $X_{z_1,z_2,z_3}$, worin die Indices $z_1, z_2, z_3$ nach dem Modul 2 zu nehmen sind.

Hieraus bilden wir die sieben Functionen (Lagrange'sche Resolventen, Bd.~I, \Go{\Here-s-1-164}{\S.\,164}).
\Weq{e-2-80-1}{1}{\sum\limits^{z} (-1)^{\Sigma z\xi} X_{z_1,z_2,z_3} = \Psi_{\xi_1,\xi_2,\xi_3},}
worin zur Abkürzung
\[\sum z\xi = z_1\xi_1 + z_2\xi_2 + z_3\xi_3\]
gesetzt ist, und $\xi_1, \xi_2, \xi_3$ je ein volles Restsystem nach dem Modul 2, jedoch mit Ausschluss der Combination $0, 0, 0$ durchlaufen.

Wenden wir auf die Indices $z_i$ der Grössen $X$ die Substitutionen der Gruppe $Q$ an, so erleiden die $X$ die Permutationen einer Gruppe, die wir gleichfalls mit $Q$ bezeichnen. Die Aenderungen der $\Psi$, die diesen Permutationen entsprechen, ergeben sich aus \Go{\Here-e-2-80-1}{(1)}, wenn wir auf die Indices der $X$ die Substitution $(z_i, z_i+h)$ anwenden:
\Weq{e-2-80-2}{2}{\sum (-1)^{\Sigma z\xi} X_{z_1+h_1, z_2+h_2, z_3+h_3} = \sum\limits^{z} (-1)^{\Sigma(z+h)\xi} X_{z_1,z_2,z_3} = (-1)^{\Sigma h\xi} \Psi_{\xi_1,\xi_2,\xi_3}.}

1. \emph{Die Functionen $\Psi$ ändern also durch die Permutationen von $Q$ nur ihr Zeichen, und die Quadrate der $\Psi$ bleiben durch $Q$ ungeändert.}

Es ist ferner der Einfluss einer Substitution $\sigma$ aus $S$ auf die Functionen $\Psi$ festzustellen.

Bezeichnen wir zu diesem Zwecke mit $\varrho$ die \emph{transponirte Substitution} zu $\sigma$ und setzen
\Weq{}{3}{z' = \sigma(z), \quad \xi = \varrho(\xi'), \quad \xi' = \varrho^{-1}(\xi),}
so ist (\Go{\Here-s-2-37}{\S.\,37}, 9.):
\Weq{}{4}{\sum \xi z = \sum \xi' z'.}

Machen wir die Substitutionen $\sigma$ der Gruppe $S$ in den Indices von $X$, so erhalten wir eine mit $S$ zu bezeichnende Permutationsgruppe der $X$, und aus \Go{\Here-e-2-80-1}{(1)} ergiebt sich
\[\sum\limits^{z} (-1)^{\Sigma z\xi} X_{z_1', z_2', z_3'} = \sum\limits^{z} (-1)^{\Sigma \xi' z'} X_{z_1', z_2', z_3'},\]
\NFolio{2}{310}und da das System der $z_i'$ dieselbe Werthreihe durchläuft, wie das System der $z_i$, so ist diese Summe gleich $\Psi_{\xi_1',\xi_2',\xi_3'}$, und wir erhalten:

2. \emph{Die Anwendung der Permutation $\sigma$ auf die $X$ in den Functionen $\Psi$ ist gleichbedeutend mit der Anwendung von $\varrho^{-1}$ auf die Indices $\xi_1, \xi_2, \xi_3$.}

\WSec{2}{81}{Die Tripelsysteme der Resolventen.}{Die Tripelsysteme der Resolventen.}
Wir bezeichnen jetzt die Resolvente $\Psi_{\xi_1,\xi_2,\xi_3}$ kürzer durch $\Psi^\xi$\Sic{2x260} und bemerken, dass nach der Formel \Go{\Here-e-2-80-2}{(2), \S.\,80} ausser den Quadraten dieser Functionen auch noch gewisse Producte die Permutationen der Gruppe $Q$ gestatten. Zu diesen gehört zunächst das Product aller Grössen $\Psi$, das wir mit $A$ bezeichnen wollen:
\Weq{e-2-81-1}{1}{A = \prod\limits^{\xi} \Psi_\xi,}
sodann aber die Producte von dreien $\Psi_\xi \Psi_\eta \Psi_\zeta$, und folglich auch ihre reciproken Werthe
\Weq{}{2}{v = \frac{1}{\Psi_\xi \Psi_\eta \Psi_\zeta},}
wenn die Indices den Bedingungen genügen:
\Weq{e-2-81-3}{3}{\begin{aligned}
\xi_1 + \eta_1 + \zeta_1 &\equiv 0\\
\xi_2 + \eta_2 + \zeta_2 &\equiv 0 \pmod{2}.\\
\xi_3 + \eta_3 + \zeta_3 &\equiv 0
\end{aligned}}

Ein solches System von drei Functionen $\Psi$ nennen wir ein \emph{Tripel}. Ebenso wollen wir drei Indexsysteme $(\xi), (\eta), (\zeta)$, die den Bedingungen \Go{\Here-e-2-81-3}{(3)} genügen, ein Tripel nennen.

Es giebt im Ganzen sieben und nicht mehr solcher Tripel; denn unter den drei Systemen $(\xi), (\eta), (\zeta)$ können nicht zwei einander gleich sein, und durch zwei ist das dritte eindeutig bestimmt. Man kann also für $(\xi), (\eta)$ jedes Paar aus den sieben möglichen Systemen $(\xi)$ nehmen, erhält aber dann jedes Tripel sechsmal. Die Gesammtanzahl ist also $7\cdot 6 : 6 = 7$.

Um die einzelnen Tripelsysteme zu charakterisiren, führen wir drei nach dem Modul 2 zu nehmende Zahlen $\alpha_1, \alpha_2, \alpha_3$ ein, die nicht alle drei verschwinden, und bemerken, dass die Congruenz
\Weq{}{4}{\alpha_1 \xi_1 + \alpha_2 \xi_2 + \alpha_3 \xi_3 \equiv 0 \pmod{2}}
\NFolio{2}{311}für drei und nur für drei Systeme der Unbekannten $\xi_1, \xi_2, \xi_3$ befriedigt werden\Sic{2x261}, und dass diese drei ein Tripel bilden, so dass das Tripel durch die drei Congruenzen
\Weq{e-2-81-5}{5}{\sum \alpha\xi \equiv 0, \quad \sum \alpha\eta \equiv 0, \quad \sum \alpha\zeta \equiv 0 \pmod{2}}
bestimmt ist. Man erkennt dies ohne weitläufige allgemeine Betrachtungen, wenn man die Fälle, in denen nur ein $\alpha$ oder zwei oder alle drei $\alpha \equiv 1 \pmod{2}$ sind, einzeln betrachtet.

Da es sieben verschiedene Zahlensysteme $\alpha_1, \alpha_2, \alpha_3$ giebt, so ist durch die Relationen \Go{\Here-e-2-81-5}{(5)} aus jedem solchen Systeme der $\alpha$ ein Tripel völlig bestimmt, und wir können die Function $v$ eindeutig durch $v_{\alpha_1,\alpha_2,\alpha_3}$ oder kürzer durch $v_\alpha$ bezeichnen:
\Weq{e-2-81-6}{6}{v_\alpha = \frac{1}{\Psi_\xi \Psi_\eta \Psi_\zeta}.}

3. \emph{Die Functionen $v_\alpha$, als Functionen der $X$ aufgefasst, gestatten die Permutationen der Gruppe $Q$.}

Wenn wir auf die $z$ eine Substitution $\sigma$ aus $S$ anwenden, so erleiden nach 2.\ (\Go{\Here-s-2-80}{\S.\,80}) die $\xi, \eta, \zeta$ gleichzeitig die Substitution $\varrho^{-1}$; daraus aber ergiebt sich nach \Go{\Here-e-2-81-5}{(5)}, dass die $\alpha$ die Substitution $\sigma$ erleiden, und wir haben also:

4. \emph{Die Anwendung der Substitution $\sigma$ aus $S$ auf die Indices $z$ von $X$ hat die Anwendung derselben Substitution auf die Indices $\alpha$ von $v_\alpha$ zur Folge.}

Setzen wir in den Summen \Go{\Here-e-2-81-5}{(5)}, in denen $(\xi), (\eta), (\zeta)$ das zu $(\alpha)$ gehörige Tripel ist, für $(\alpha)$ ein anderes System $(\beta)$, so ist wegen \Go{\Here-e-2-81-3}{(3)}
\[\sum \beta\xi + \sum \beta\eta + \sum \beta\zeta \equiv 0.\]

Ist nun $\beta$ von $\alpha$ verschieden, so können diese drei Summen nicht alle drei congruent mit 0 sein, weil sonst zwei verschiedene Systeme $(\alpha), (\beta)$ zu demselben Tripel führen würden; folglich müssen von \emph{diesen Summen zwei ungerade und eine gerade sein}. Wir haben daher den Satz:

5. \emph{Durchläuft $(\xi)$ das zu $(\alpha)$ gehörige Tripel, und ist $(\beta)$ ein von $(\alpha)$ verschiedenes System, so sind unter den Summen $\sum \beta\xi$ zwei ungerade und eine gerade.}

\NFolio{2}{312}Wenn wir in der Summe $\sum \alpha\xi$ für das System $(\xi)$ alle sieben möglichen Annahmen machen, so erhält man dreimal den Werth 0 und folglich viermal den Werth 1.

Die Congruenz
\Weq{e-2-81-7}{7}{\sum \alpha\xi \equiv 1 \pmod{2}}
hat also vier und nur vier verschiedene Lösungen für $\xi$. Die Gesammtheit dieser vier Lösungen wollen wir ein \emph{Quadrupel} nennen. Jedes Tripel bestimmt eindeutig ein Quadrupel und umgekehrt, und es giebt also auch sieben verschiedene Quadrupel, die nach \Go{\Here-e-2-81-7}{(7)} durch das Zahlensystem $(\alpha)$ vollständig bestimmt sind. Wir beweisen nun den Satz:

6. \emph{Durchläuft $(\xi)$ das zu $(\alpha)$ gehörige Quadrupel und ist $(\beta)$ ein von $(\alpha)$ verschiedenes System, so sind unter den vier Summen $\sum \beta\xi$ zwei gerade und zwei ungerade.}

Denn wenn $(\xi)$ die Gesammtheit aller sieben Systeme durchläuft, so finden sich unter den Summen $\sum \beta\xi$ drei gerade und vier ungerade; von diesen liefert das zu $(\alpha)$ gehörige Tripel zwei ungerade und eine gerade; es bleiben also für das Quadrupel zwei gerade und zwei ungerade.

Wir ändern nun die Bezeichnung bei den Quadrupeln und nehmen für das System $(\alpha)$ ein anderes Zeichen $(h_1, h_2, h_3) = (h)$. Das zu $(h)$ gehörige Quadrupel bezeichnen wir mit $(\alpha),\Br  (\beta),\Br  (\gamma),\Br  (\delta)$, so dass die vier Congruenzen:
\Weq{}{8}{\sum h\alpha \equiv 1, \quad \sum h\beta \equiv 1, \quad \sum h\gamma \equiv 1, \quad \sum h\delta \equiv 1 \pmod{2}}
bestehen.

Im Nenner des Productes der vier Functionen
\[v_\alpha, \quad v_\beta, \quad v_\gamma, \quad v_\delta\]
kommen nach \Go{\Here-e-2-81-6}{(6)} im Ganzen 12 Factoren $\Psi_\xi$ vor, und zwar kommt jeder Factor $\Psi_\xi$ so oft darunter vor, als die Anzahl der geraden Zahlen unter den Summen
\[\sum \xi\alpha, \quad \sum \xi\beta, \quad \sum \xi\gamma, \quad \sum \xi\delta\]
beträgt, d.\,h.\ $\Psi_h$ kommt gar nicht vor, während jedes andere $\Psi_\xi$ zweimal vorkommt (nach 6.).

Wenn wir also noch die Relation \Go{\Here-e-2-81-1}{(1)} benutzen, so ergiebt sich:
\Weq{e-2-81-9}{9}{\Psi_h^2 = A^2 v_\alpha v_\beta v_\gamma v_\delta.}

\NFolio{2}{313}Wir stellen für die Anwendung die sieben Tripel zusammen, aus denen man die Quadrupel als die Ergänzung zu dem vollen Systeme ablesen kann. In der ersten Columne steht das Zeichen ($\alpha$), zu dem das Tripel gehört:
\[\begin{array}{c||ccc|}
1\,0\,0 & 0\,1\,0 & 0\,0\,1 & 0\,1\,1 \\
0\,1\,0 & 1\,0\,0 & 0\,0\,1 & 1\,0\,1 \\
0\,0\,1 & 1\,0\,0 & 0\,1\,0 & 1\,1\,0 \\
0\,1\,1 & 1\,0\,0 & 0\,1\,1 & 1\,1\,1 \\
1\,0\,1 & 0\,1\,0 & 1\,0\,1 & 1\,1\,1 \\
1\,1\,0 & 0\,0\,1 & 1\,1\,0 & 1\,1\,1 \\
1\,1\,1 & 0\,1\,1 & 1\,0\,1 & 1\,1\,0 \\
\end{array}\]

Bezeichnen wir die Symbole ($\alpha$) in der Reihenfolge, in der sie in der ersten Columne dieser Tabelle stehen, mit $1, 2, 3, 4, 5, 6, 7$, so können wir die Tabelle für die Tripel und Quadrupel einfacher so darstellen:
\[\begin{array}{c|ccc|cccc}
1 & 2 & 3 & 4 & 1 & 5 & 6 & 7 \\
2 & 1 & 3 & 5 & 2 & 4 & 6 & 7 \\
3 & 1 & 2 & 6 & 3 & 4 & 5 & 7 \\
4 & 1 & 4 & 7 & 2 & 3 & 5 & 6 \\
5 & 2 & 5 & 7 & 1 & 3 & 4 & 6 \\
6 & 3 & 6 & 7 & 1 & 2 & 4 & 5 \\
7 & 4 & 5 & 6 & 1 & 2 & 3 & 7 \\
\end{array}\]

\WSec{2}{82}{Anwendung auf Gleichungen $8^{\text{ten}}$ Grades.}{Anwendung auf Gleichungen 8 ten Grades.}
In den abgeleiteten Formeln setzen wir nun für die Variablen $X_{z_1,z_2,z_3}$ die Wurzeln einer Gleichung $8^{\text{ten}}$ Grades, von der wir annehmen, dass ihre Galois'sche Gruppe $P = TQ$ in dem festgesetzten Rationalitätsbereiche $\Omega$ in der linearen Congruenzgruppe $R = SQ$ enthalten sei, so dass $T$ ein Theiler von $S$ ist. Alle Functionen, die die Permutationen dieser Gruppe gestatten, sind rational.

Dazu gehört zunächst die Summe der $X$:
\Weq{e-2-82-1}{1}{\sum\limits^{z} X_{z_1, z_2, z_3} = B,}
\NFolio{2}{314}ferner die durch \Go{\Here-e-2-81-1}{(1) des vorigen Paragraphen} definirte Grösse $A$; sodann aber auch die symmetrischen Functionen der sieben Grössen $\Psi^2$, und ferner, wenn wir nun der Einfachheit halber die Annahme hinzufügen, auf die wir noch zurückkommen, dass von den Grössen $\Psi$ keine verschwinde, die symmetrischen Functionen der Grössen $v$; aber nicht nur die symmetrischen Functionen der $v$, sondern alle Functionen der $v$, die die Permutationen der Gruppe $T$ gestatten.

Die sieben Grössen
\Weq{e-2-82-2}{2}{\begin{aligned}
v_{1,0,0} &= v_1, & v_{0,1,0} &= v_2, & v_{0,0,1} &= v_3, \\
v_{0,1,1} &= v_4, & v_{1,0,1} &= v_5, & v_{1,1,0} &= v_6, & v_{1,1,1} &= v_7
\end{aligned}}
sind alsdann die Wurzeln einer rationalen Gleichung $7^{\text{ten}}$ Grades mit der Gruppe $T$, und durch Addition der Gleichung \Go{\Here-e-2-82-1}{(1)} und der Gleichungen [\Go{\Here-e-2-80-1}{\S.\,80, (1)}]:
\[\sum (-1)^{\Sigma z\xi} X_{z_1, z_2, z_3} = \Psi_{\xi_1, \xi_2, \xi_3}\]
ergiebt sich mit Rücksicht auf \Go{\Here-e-2-81-9}{(9) des vorigen Paragraphen}:
\Weq{e-2-82-3}{3}{8\,X_{0,0,0} = A\Bigl\{\begin{aligned}[t]
&\sqrt{v_1}\sqrt{v_5}\sqrt{v_6}\sqrt{v_7} + \sqrt{v_2}\sqrt{v_4}\sqrt{v_6}\sqrt{v_7} \\
&+ \sqrt{v_3}\sqrt{v_4}\sqrt{v_5}\sqrt{v_7} + \sqrt{v_2}\sqrt{v_3}\sqrt{v_5}\sqrt{v_6} \\
&+ \sqrt{v_1}\sqrt{v_3}\sqrt{v_4}\sqrt{v_6} + \sqrt{v_1}\sqrt{v_2}\sqrt{v_4}\sqrt{v_5} \\
&+ \sqrt{v_1}\sqrt{v_2}\sqrt{v_3}\sqrt{v_7}
\end{aligned}\Bigr\} + B.}

Es giebt 15 Vorzeichenänderungen der sieben Quadratwurzeln $\sqrt{v}$, bei denen dieser Ausdruck ungeändert bleibt, nämlich, wenn alle sieben Vorzeichen gleichzeitig geändert werden oder wenn die Vorzeichen eines Tripels oder eines Quadrupels geändert werden. \emph{Folglich erhält der Ausdruck \Go{\Here-e-2-82-3}{(3)} nur acht verschiedene Werthe, wie man auch die sieben darin vorkommenden Quadratwurzeln bestimmen mag.}

\WSec{2}{83}{Metacyklische Gleichungen $8^{\text{ten}}$ Grades.}{Metacyklische Gleichungen 8 ten Grades.}
Um nun nach diesen Vorbereitungen die primitiven metacyklischen Gleichungen $8^{\text{ten}}$ Grades zu finden, haben wir zunächst die metacyklischen Theiler der Gruppe $S$ zu ermitteln. Die Gruppe $S$ selbst ist, wie schon erwähnt, nicht metacyklisch. Ihre
\NFolio{2}{315}Theiler haben wir schon betrachtet (\Go{\Here-s-2-70}{\S.\,70} bis 72), und alle echten Theiler von $S$ sind metacyklisch. Darunter sind Theiler vom $21^{\text{sten}}$ und $7^{\text{ten}}$ Grade, die wir mit $T_{21}$, $T_7$ bezeichnen wollen, ferner Theiler vom $24^{\text{sten}}$ Grade, und noch andere Theiler, deren Gradzahlen in 24 aufgehen, die wir hier alle in dem Zeichen $T_{24}$ zusammenfassen wollen.

Diese Gruppen $T_{24}$ können nicht die sieben Grössen $(\xi) = (\xi_1, \xi_2, \xi_3)$ transitiv mit einander verbinden, weil der Grad einer transitiven Permutationsgruppe von sieben Elementen durch 7 theilbar sein muss (Bd.~I, \Go{\Here-s-1-154}{\S.\,154}, 7.). Wir wollen nachweisen, dass die den Gruppen $T_{24}\,Q$ entsprechenden Permutationsgruppen der $X$ imprimitiv sind.
und dass diese Gruppen daher von unserer Betrachtung ausscheiden\footnote{Aus der Literatur über die Gleichungen $8^{\text{ten}}$ Grades ist zu erwähnen: Nöther, Mathem. Annalen, Bd.~XV. Wilshaus, Ueber die algebraische Auflösbarkeit der Gleichungen $8^{\text{ten}}$ Grades. Dissertation. Marburg 1888.}.

Da alle Permutationen $\sigma$, die zwei der sieben Elemente $(\xi)$ ungeändert lassen oder nur unter einander permutiren, ein drittes Element, nämlich die Ergänzung zum Tripel, ungeändert lassen, so sind zwei Fälle möglich:

1) die Gruppe $T_{24}$ lässt ein Element in Ruhe, oder

2) die sieben Elemente werden in zwei Theile von drei und vier Elementen zerlegt, von denen jeder Theil nur unter sich permutirt wird.

Im letzten Falle können wir die drei Elemente als einem Tripel, und demnach die vier Elemente als einem Quadrupel angehörig betrachten. Denn werden drei Elemente, die nicht einem Tripel angehören, unter sich permutirt, so werden auch die drei Ergänzungen je zweier Elemente zum Tripel unter sich permutirt, und das eine übrig bleibende Element bleibt ungeändert. Wir kommen also auf den Fall 1) zurück.

Wir fügen nun zu den sieben Systemen $(\xi)$ noch das achte $(0,0,0) = (0)$ hinzu und bezeichnen die acht Grössen $X_{\xi_1, \xi_2, \xi_3}$ mit
\Weq{e-2-83-1}{1}{0, 1, 2, 3, 4, 5, 6, 7.}

Im Falle 1) bleiben dann durch die Substitutionen von $T_{24}$ zwei dieser acht Elemente, etwa 0, 1, ungeändert. Es giebt ferner in $Q$ eine und nur eine Substitution $\gamma_0$, durch die 0 mit 1 vertauscht wird.

\NFolio{2}{316}Die beiden Substitutionen $1, \gamma_0$ bilden eine Gruppe $Q_0$. Irgend eine Substitution $\gamma_1$ von $Q$, die nicht in $Q_0$ vorkommt, führt 0, 1 in zwei davon verschiedene Elemente, etwa 2, 3, über, und durch die zwei Substitutionen $Q_0\gamma_1$ geht 0, 1 in 2, 3 oder in 3, 2 über. Wenn ferner durch $\gamma_2$ das Paar 0, 1 in ein drittes Paar 4, 5 übergeht, so ist 4, 5 sowohl von 0, 1 als von 2, 3 verschieden, und so können wir $Q$ in die Nebengruppen zerlegen:
\[Q = Q_0 + Q_0\gamma_1 + Q_0\gamma_2 + Q_0\gamma_3,\]
wodurch die acht Elemente \Go{\Here-e-2-83-1}{(1)} in vier Paare
\Weq{e-2-83-2}{2}{0, 1;\quad 2, 3;\quad 4, 5;\quad 6, 7}
zerlegt sind, so dass durch die beiden Substitutionen einer der Nebengruppen $Q_0\gamma_i$ das Paar 0, 1 in eines dieser vier Paare übergeht.

Ist nun $k$ irgend eine Substitution aus der Gruppe
\[P = T_{24}\,Q,\]
so lassen sich die Elemente $\tau_0, \tau_1, \tau_2, \tau_3$ aus $T_{24}$ und $\gamma_0',\Br  \gamma_1',\Br  \gamma_2',\Br  \gamma_3'$ aus $Q$ so bestimmen, dass
\[k = \tau_0\gamma_0', \quad \gamma_1 k = \tau_1\gamma_1', \quad \gamma_2 k = \tau_2\gamma_2', \quad \gamma_3 k = \tau_3\gamma_3'\]
oder
\[k = \tau_0\gamma_0' = \gamma_1^{-1}\tau_1\gamma_1' = \gamma_2^{-1}\tau_2\gamma_2' = \gamma_3^{-1}\tau_3\gamma_3',\]
und diese Darstellung zeigt, dass durch $k$ irgend eines der Paare \Go{\Here-e-2-83-2}{(2)} in ein Paar desselben Systems übergeführt wird; denn z.\,B. durch $\gamma_1^{-1}$ wird 2, 3 in 0, 1 übergeführt, durch $\tau_1$ bleibt 0, 1 ungeändert und durch $\gamma_1'$, was zu $Q$ gehört, wird 0, 1 in eines der Paare \Go{\Here-e-2-83-2}{(2)} übergeführt.

Die Gruppe $T_{24}\,Q$ ist also imprimitiv, und zwar so, dass wir vier Systeme der Imprimitivität haben. Die Wurzeln 0, 1 genügen einer quadratischen Gleichung, deren Coëfficienten von den Wurzeln einer biquadratischen Gleichung abhängen.

Gehen wir nun zu dem Falle 2) über, in dem die Elemente je eines Tripels 1, 2, 3 und eines Quadrupels 4, 5, 6, 7 durch $T_{24}$ transitiv unter einander verbunden sind. Die acht Grössen \Go{\Here-e-2-83-1}{(1)} zerfallen hier in zwei Quadrupel:
\Weq{e-2-83-3}{3}{0, 1, 2, 3;\quad 4, 5, 6, 7,}
und durch die Substitutionen von $Q$ werden die Grössen eines dieser Quadrupel entweder nur unter sich vertauscht, oder sie werden in die Grössen des anderen Quadrupels übergeführt.

\NFolio{2}{317}Um dies einzusehen, bezeichnen wir in der früheren Bezeichnungsweise 1, 2, 3 mit $(\xi)$, $(\eta)$, $(\zeta)$; da diese drei Grössen ein Tripel bilden, so giebt es [nach \Go{\Here-e-2-81-5}{\S.\,81, (5)}] ein System $(\alpha)$, so dass
\Weq{e-2-83-4}{4}{\sum\alpha\xi \equiv 0, \quad \sum\alpha\eta \equiv 0, \quad \sum\alpha\zeta \equiv 0 \pmod{2}}
ist. Wenden wir nun eine Substitution aus $Q$ an:
\[\begin{pmatrix} \xi_1, & \xi_2, & \xi_3 \\ \xi_1', & \xi_2', & \xi_3' \end{pmatrix},\]
worin $\xi_i' = \xi_i + h_i$ sein mag, so folgt aus \Go{\Here-e-2-83-4}{(4)}:
\[\sum\alpha\xi' \equiv \sum\alpha\eta' \equiv \sum\alpha\zeta' \equiv \sum\alpha h,\]
d.\,h. die $(\xi')$, $(\eta')$, $(\zeta')$ bilden das zu $(\alpha)$ gehörige Tripel, wenn $(h)$ selbst\Sic{2x262} zu diesem Tripel gehört, oder im anderen Falle ist $(h)$, $(\xi')$, $(\eta')$, $(\zeta')$, das zu $(\alpha)$ gehörige Quadrupel.

Bezeichnet also nun wieder $k$ irgend eine Substitution aus $P$ und $\gamma$ eine Substitution aus $Q$, durch die das Quadrupel 0, 1, 2, 3 in 4, 5, 6, 7 übergeht, so können wir die Elemente $\tau'$, $\tau''$ aus $T_{24}$ und $\gamma'$, $\gamma''$ aus $Q$ so bestimmen, dass
\[k = \tau'\gamma' = \gamma^{-1}\tau''\gamma'',\]
wodurch, wie oben, bewiesen wird, dass die beiden Systeme \Go{\Here-e-2-83-3}{(3)} durch $k$ imprimitiv verbunden sind.

Nach Adjunction einer Quadratwurzel zum Rationalitätsbereiche sind dann die Grössen 0, 1, 2, 3 die Wurzeln einer biquadratischen Gleichung.

Durch diese Betrachtungen wird für primitive Gleichungen $8^{\text{ten}}$ Grades auch die Möglichkeit ausgeschlossen, dass eine der sieben Grössen $\Psi_{\xi_1,\xi_2,\xi_3}$ [\Go{\Here-e-2-80-1}{\S.\,80, (1)}] verschwinde. Diese Functionen sind nämlich rationale Functionen der Wurzeln $X$; wenn also eine von ihnen verschwindet, so kann auf die rationale Gleichung $\Psi = 0$ jede Permutation der Gruppe der Gleichung angewandt werden. Daraus ergiebt sich nach dem Theorem \Go{\Here-s-2-80}{\S.\,80}, 2., dass entweder alle sieben Functionen $\Psi$ verschwinden müssen, in welchem Falle die Wurzeln rational wären, oder dass die Substitutionen $\varrho^{-1}$, auf die $(\xi)$ angewandt, eine intransitive Gruppe bilden müssen. Der Grad der Gruppe könnte dann nicht durch 7 theilbar sein. Nun ist die Gruppe der $\varrho^{-1}$ isomorph mit der Gruppe $T$ der $\sigma$ (\Go{\Here-s-2-37}{\S.\,37}, 8.), und daher ist auch der Grad von $T$ nicht durch 7 theilbar, und folglich ist
\NFolio{2}{318}auch $T$ intransitiv. Daraus folgt, wie oben gezeigt, dass $TQ$
imprimitiv ist.

Als Gruppe für primitive metacyklische Gleichungen $8^{\text{ten}}$
Grades bleiben also nur die beiden Typen
\[T_7 Q, \quad T_{21} Q\]
übrig. Im ersten Falle sind die in der Formel [\Go{\Here-e-2-82-3}{\S.\,82, (3)}] vorkommenden
Grössen $v$ die Wurzeln einer cyklischen Gleichung $7^{\text{ten}}$
Grades mit der Gruppe $(z, z+b)$, im zweiten einer metacyklischen mit der
Gruppe $(z, az+b)$ (Bd.~I, \Go{\Here-s-1-180}{\S.\,180}), worin $z, a, b$ nach dem Modul 7
genommen sind und $a$ die Werthe 1, 2, 4 durchläuft.

Um eine Zuordnung der $v_i$, wie sie in der Formel \Go{\Here-e-2-82-3}{(3), \S.\,82} vorkommen,
zu den $v_z$, worin $z$ der in den Gruppen $(z, z+b)$ oder $(z, az+b)$
vorkommende Index ist, zu erhalten, können wir von einer beliebigen
Substitution siebenter Ordnung ausgehen, etwa von
\[\tau = \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}
\quad [\S.\,79, (2)].\]

Nehmen wir dann $v_{1,0,0}$ für $v_0$, so findet man durch wiederholte
Anwendung von $\tau$ auf $1, 0, 0$ folgende Anordnung:
\[(1,0,0)=0, \quad (1,1,0)=1, \quad (1,1,1)=2, \quad (0,1,1)=3, \quad (1,0,1)=4,\]
\[\Tight (0,1,0)=5, \quad (0,0,1)=6,\]
und nach \Go{\Here-e-2-82-2}{\S.\,82, (2)} hat man daher
\[v_1, v_2, v_3, v_4, v_5, v_6, v_7\]
durch
\[v_0, v_5, v_6, v_3, v_4, v_1, v_2\]
zu ersetzen. Dadurch ergiebt sich aus \Go{\Here-e-2-82-3}{\S.\,82, (3)}:
\[8X = A \sum\limits_{0,\,6}^{z} \sqrt{v_z}\,\sqrt{v_{z+1}}\,\sqrt{v_{z+2}}\,\sqrt{v_{z+4}} + B,\]
worin $A, B$ rationale Grössen, und $v_z$ die Wurzeln einer cyklischen oder
einer metacyklischen Gleichung von der Gruppe $(z, az+b)$ vom Grade 7 sind.

Umgekehrt ist es auch nicht schwer, nachzuweisen, dass die acht durch
Wechsel der Vorzeichen hieraus abgeleiteten Grössen immer die Wurzeln
einer primitiven metacyklischen Gleichung

\NFolio{2}{319}$8^{\text{ten}}$ Grades sind, worauf hier nicht näher eingegangen
werden soll (vgl. Bd.~I, \Go{\Here-s-1-185}{\S.\,185}).

\WSec{2}{84}{Biquadratische Gleichungen.}{Biquadratische Gleichungen.}
Wir haben uns auf die Betrachtung der primitiven metacyklischen
Gleichungen $8^{\text{ten}}$ Grades beschränkt, weil die imprimitiven
auf Gleichungen $4^{\text{ten}}$ Grades zurückkommen. Um also auch die
Wurzeln der letzteren in der Weise des vorigen Paragraphen darstellen zu
können, haben wir noch eine analoge Darstellung der Wurzeln biquadratischer
Gleichungen zu suchen. Hierbei sind dieselben Betrachtungen, wie im
\Go{\Here-s-2-82}{\S.\,82}, nur in wesentlich einfacherer Gestalt anwendbar.

Wir bezeichnen die Wurzeln der biquadratischen Gleichung mit
\Weq{}{1}{X_{0,0}, X_{1,0}, X_{0,1}, X_{1,1},}
und können dann die ganze Permutationsgruppe $24^{\text{sten}}$
Grades als binäre lineare Congruenzgruppe für den Modul 2 darstellen:
\Weq{}{2}{P = SQ.}

Die darin enthaltene homogene Gruppe $S$ ist vom $6^{\text{ten}}$
Grade und besteht aus den Substitutionen
\Weq{}{3}{\sigma = \begin{pmatrix}1, & 0\\0, & 1\end{pmatrix},
\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix},
\begin{pmatrix}0, & 1\\1, & 0\end{pmatrix},
\begin{pmatrix}0, & 1\\1, & 1\end{pmatrix},
\begin{pmatrix}1, & 1\\1, & 0\end{pmatrix},
\begin{pmatrix}1, & 1\\0, & 1\end{pmatrix},}
und man kann
\Weq{e-2-84-4}{4}{\sigma_1 = \begin{pmatrix}0, & 1\\1, & 0\end{pmatrix}, \quad
\sigma_2 = \begin{pmatrix}1, & 1\\0, & 1\end{pmatrix}}
als die erzeugenden Substitutionen der Gruppe $S$ ansehen.

Wir definiren nun wie im \Go{\Here-s-2-80}{\S.\,80} die drei Grössen:
\Weq{e-2-84-5}{5}{\begin{aligned}
\Psi_{1,0} &= X_{0,0} - X_{1,0} + X_{0,1} - X_{1,1}\\
\Psi_{0,1} &= X_{0,0} + X_{1,0} - X_{0,1} - X_{1,1}\\
\Psi_{1,1} &= X_{0,0} - X_{1,0} - X_{0,1} + X_{1,1},
\end{aligned}}
so dass $\Psi^2_{1,0},\Br  \Psi^2_{0,1},\Br  \Psi^2_{1,1}$, aber auch das Product
$\Psi_{1,0}\Psi_{0,1}\Psi_{1,1}$ durch die Substitutionen der cyklischen
Gruppe $Q$ ungeändert bleiben.

\NFolio{2}{320}Wendet man auf die Indices $\xi, \eta$ der $X$ die Substitution $\sigma$
an, so erleiden die Indices der $\Psi$ [wie im \Go{\Here-e-2-80-2}{\S.\,80, (2)}]\Sic{2x264} die
Substitution $\varrho^{-1}$, wenn $\varrho$ die transponirte Substitution
von $\sigma$ ist.

Es ist aber, den Substitutionen \Go{\Here-e-2-84-4}{(4)} entsprechend,
\Weq{e-2-84-6}{6}{\varrho_1^{-1} = \begin{pmatrix}0, & 1\\1, & 0\end{pmatrix}, \quad
\varrho_2^{-1} = \begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}.}

Indem wir nun der Einfachheit halber voraussetzen, dass die drei Grössen
\Go{\Here-e-2-84-5}{(5)} von Null verschieden sind, setzen wir
\Weq{e-2-84-7}{7}{\begin{aligned}
v_{1,0} &= \frac{\Psi_{0,1}\Psi_{1,1}}{\Psi_{1,0}}
= \frac{\Psi_{0,1}\Psi_{1,0}\Psi_{1,1}}{\Psi_{1,0}^2};\\
v_{0,1} &= \frac{\Psi_{1,0}\Psi_{1,1}}{\Psi_{0,1}}
= \frac{\Psi_{0,1}\Psi_{1,0}\Psi_{1,1}}{\Psi_{0,1}^2};\\
v_{1,1} &= \frac{\Psi_{1,0}\Psi_{0,1}}{\Psi_{1,1}}
= \frac{\Psi_{1,0}\Psi_{0,1}\Psi_{1,1}}{\Psi_{1,1}^2}.
\end{aligned}}

Die Grössen $v_{\xi,\eta}$ bleiben durch die Substitutionen von $Q$
ungeändert und erleiden durch $\sigma_1, \sigma_2$ die durch \Go{\Here-e-2-84-6}{(6)}
bestimmten Permutationen
\[\begin{array}{l l l l}
 & v_{1,0}, & v_{0,1}, & v_{1,1}\\
\sigma_1 & v_{0,1}, & v_{1,0}, & v_{1,1}\\
\sigma_2 & v_{1,1}, & v_{0,1}, & v_{1,0}.
\end{array}\]

Daraus ergiebt sich, dass die symmetrischen Functionen der drei Grössen
$v_{1,0}, v_{0,1}, v_{1,1}$ durch die Permutationen $P$ ungeändert
bleiben, und folglich in dem Rationalitätsbereiche der symmetrischen
Functionen der $X$ enthalten sind. Die drei Grössen $v$ sind also die
Wurzeln einer cubischen Gleichung, und es würde keine Schwierigkeit
haben, diese cubische Resolvente der allgemeinen biquadratischen
Gleichung zu bilden.

Aus \Go{\Here-e-2-84-7}{(7)} folgt aber ferner
\[v_{1,0}\,v_{0,1} = \psi_{1,1}^2, \quad v_{1,0}\,v_{1,1} = \psi_{0,1}^2,
\quad v_{0,1}\,v_{1,1} = \psi_{1,0}^2,
\Sic{2x263}\]
und demnach ergiebt sich aus \Go{\Here-e-2-84-5}{(5)}, wenn wir noch die rationale Grösse
\[X_{0,0} + X_{1,0} + X_{0,1} + X_{1,1} = a\]
setzen,
\Weq{e-2-84-8}{8}{4X_{0,0} = a + \sqrt{v_{1,0}}\,\sqrt{v_{0,1}}
+ \sqrt{v_{1,0}}\,\sqrt{v_{1,1}} + \sqrt{v_{0,1}}\,\sqrt{v_{1,1}}.}

Der Ausdruck \Go{\Here-e-2-84-8}{(8)} giebt nur vier verschiedene Werthe, wenn wir die
Vorzeichen der drei darin vorkommenden Quadratwurzeln auf alle mögliche
Arten bestimmen, und man kann auch umgekehrt
\NFolio{2}{321}leicht zeigen, dass die vier in der Form \Go{\Here-e-2-84-8}{(8)} enthaltenen
Grössen $X$, wenn die $v_{1,0}, v_{0,1}, v_{1,1}$ die Wurzeln irgend einer
cubischen Gleichung sind, einer biquadratischen Gleichung mit
rationalen Coëfficienten genügen\footnote{Diese Form der Lösung der biquadratischen Gleichung ist das
Analogon zu der Cayley'schen Form der Cardanischen Formel (Bd.~I,
\Go{\Here-s-1-36}{\S.\,36}). Ich weiss nicht, ob diese Form der Auflösung biquadratischer
Gleichungen in der elementaren Algebra sonst schon bekannt ist. Ich
habe sie zuerst in einer englischen Aufgaben-Sammlung „Mathematical
Tripos, Part I, June 1894“ gefunden, wo auch die cubische Resolvente
der $v$ gebildet ist.}.

\UnitStart{c-2-11}{2}{Abschnitt 11. Die Wendepunkte einer Curve dritter Ordnung.}{Band II, Abschnitt 11}
\NextFolio{2}{322}\ChapterHead{Elfter Abschnitt.}{Die Wendepunkte einer Curve dritter Ordnung.}
\WSec{2}{85}{Ternäre Formen und algebraische Curven.}{Ternäre Formen und algebraische Curven.}
Um im weiteren Verlauf unserer Darstellung dem Leser
einige von den mannigfaltigen und interessanten Anwendungen
der Algebra auf geometrische Probleme vorführen zu können,
ohne ihn auf andere Hülfsmittel zu verweisen, sollen hier die
nothwendigen geometrischen Grundlagen für diese Anwendungen
in der Kürze abgeleitet werden. Wir beschränken uns dabei
auf die Geometrie der Ebene und lassen auch da Alles bei Seite,
was für unsere Anwendungen nicht direct erforderlich ist\footnote{Ausführlicheres findet man in den Lehrbüchern der analytischen
Geometrie, unter denen das Werk von George Salmon, „Higher plane
curves“, deutsch von Fiedler, hervorzuheben ist.}.

Wir wenden die homogenen Dreieckscoordinaten an, die dadurch erklärt sind, dass die Lage eines Punktes $x$ durch seine
Abstände von den drei Seiten des Coordinatendreiecks, in drei
beliebigen Maasseinheiten gemessen (oder mit drei beliebigen
constanten Factoren multiplicirt), bestimmt sind. Diese drei
Grössen heissen die \emph{Coordinaten} des Punktes $x$, und werden
meist mit $x_1, x_2, x_3$ oder mit $y_1, y_2, y_3$ etc. bezeichnet.

Zwischen diesen drei Coordinaten des Punktes $x$ besteht
eine lineare, nicht homogene Relation, die man erhält, wenn man
den Flächeninhalt des Coordinatendreiecks $(1, 2, 3)$ gleich der
Summe der Inhalte der drei Dreiecke $(x, 2, 3)$, $(x, 3, 1)$, $(x, 1, 2)$
setzt. Eine Coordinate und also auch der Ausdruck für den
Flächeninhalt des entsprechenden der drei letztgenannten Dreiecke
\NFolio{2}{323}ändern ihr Vorzeichen, so oft der Punkt $x$ durch eine Seite
des Coordinatendreiecks hindurchgeht.

Mit Hülfe dieser nicht homogenen Relation kann die Einheit
linear und homogen durch $x_1, x_2, x_3$ dargestellt und dadurch
jede nicht homogene Function in eine homogene verwandelt
werden.

Die Coordinaten $x_1, x_2, x_3$ sind nach diesen Bestimmungen
zunächst nicht unabhängige Variable, sondern an die erwähnte
Relation gebunden. Wir erweitern ihre Bedeutung aber jetzt so,
dass wir sie als unabhängige Variable betrachten können, wenn
wir festsetzen, dass wir sie nur in homogenen Formen oder
Gleichungen benutzen wollen;
und dass nicht $x_1, x_2, x_3$ selbst,
sondern nur die Verhältnisse $x_1 : x_2 : x_3$ die Lage des Punktes $x$
bestimmen sollen. Dann können wir von der erwähnten Relation
zwischen den $x_1, x_2, x_3$ ganz absehen, und die $x_1, x_2, x_3$ als unabhängige Variable betrachten, für die nur die einzige Werthcombination $x_1 = 0, x_2 = 0, x_3 = 0$ ausgeschlossen ist. Die
Werthe $h x_1, h x_2, h x_3$ bestimmen dann für jedes von Null verschiedene $h$ einen und denselben Punkt $x$. Genau gesagt, sind
dann die Coordinaten $x_1, x_2, x_3$ des Punktes $x$ nicht die oben
beschriebenen Abstände von den Coordinatenaxen selbst, sondern irgend welche Grössen, die mit diesen Abständen proportional sind.

Jede lineare Substitution
\Weq{e-2-85-1}{1}{\begin{aligned}
x_1 &= \alpha_1^{(1)} y_1 + \alpha_1^{(2)} y_2 + \alpha_1^{(3)} y_3 \\
x_2 &= \alpha_2^{(1)} y_1 + \alpha_2^{(2)} y_2 + \alpha_2^{(3)} y_3 \\
x_3 &= \alpha_3^{(1)} y_1 + \alpha_3^{(2)} y_2 + \alpha_3^{(3)} y_3,
\end{aligned}}
deren Determinante
\Weq{}{2}{r = \sum \pm \alpha_1^{(1)} \alpha_2^{(2)} \alpha_3^{(3)}}
von Null verschieden ist, kann in doppelter Weise geometrisch
gedeutet werden, einmal als eine \emph{Abbildung}, indem wir $x_1, x_2, x_3$
und $y_1, y_2, y_3$ als Coordinaten zweier Punkte $x, y$ in demselben
Coordinatensysteme ansehen, so dass jedem Punkte $y$ ein Punkt $x$
entspricht und umgekehrt, sodann auch als \emph{Coordinatentransformation}, wenn wir $x_1, x_2, x_3$ und $y_1, y_2, y_3$ als Coordinaten eines und desselben Punktes, bezogen auf zwei verschiedene
Coordinatensysteme, betrachten. Für die nächsten Betrachtungen
werden wir an der letzteren Interpretation festhalten.

\NFolio{2}{324}Irgend eine ternäre Form $n^{\text{ten}}$ Grades $f(x_1, x_2, x_3)$ stellt,
gleich Null gesetzt, eine Curve $n^{\text{ter}}$ Ordnung dar, die mit einer
geraden Linie $n$ Schnittpunkte hat. Diese Curve bezeichnen wir
kurz als die Curve $f$.

Durch die Substitution \Go{\Here-e-2-85-1}{(1)} geht $f$ in eine andere Form desselben Grades in den Variablen $y_1, y_2, y_3$ über:
\Weq{e-2-85-3}{3}{f(x_1, x_2, x_3) = \varphi(y_1, y_2, y_3),}
und $\varphi = 0$ stellt dieselbe Curve dar, wie $f = 0$, bezogen auf
das Coordinatensystem $y_1, y_2, y_2$\Sic{2x265}.

Bilden wir die Ableitungen der Identität \Go{\Here-e-2-85-3}{(3)} nach den
Variablen $y_1, y_2, y_3$, so folgt mit Rücksicht auf \Go{\Here-e-2-85-1}{(1)}:
\Weq{e-2-85-4}{4}{\begin{aligned}
\varphi'(y_1) &= \alpha_1^{(1)} f'(x_1) + \alpha_2^{(1)} f'(x_2) + \alpha_3^{(1)} f'(x_3) \\
\varphi'(y_2) &= \alpha_1^{(2)} f'(x_1) + \alpha_2^{(2)} f'(x_2) + \alpha_3^{(2)} f'(x_3) \\
\varphi'(y_3) &= \alpha_1^{(3)} f'(x_1) + \alpha_2^{(3)} f'(x_2) + \alpha_3^{(3)} f'(x_3).
\end{aligned}}

\WSec{2}{86}{Singuläre Punkte. Wendepunkte. Doppeltangenten.}{Singuläre Punkte. Wendepunkte. Doppeltangenten.}
Wenn für einen Punkt $x$ die drei Gleichungen
\Weq{e-2-86-1}{1}{f'(x_1) = 0, \quad f'(x_2) = 0, \quad f'(x_3) = 0}
zugleich erfüllt sind, so liegt nach dem Euler'schen Theorem
\Weq{}{2}{n f = x_1 f'(x_1) + x_2 f'(x_2) + x_3 f'(x_3)}
(Bd.~I, \Go{\Here-s-1-17}{\S.\,17}) dieser Punkt auf der Curve $f$. Die Gleichungen \Go{\Here-e-2-85-4}{\S.\,85,(4)}
zeigen, dass in demselben Punkte auch $\varphi'(y_1),\Br  \varphi'(y_2),\Br  \varphi'(y_3)$
verschwinden müssen, dass also die durch die Gleichungen \Go{\Here-e-2-86-1}{(1)}
charakterisirte Eigenschaft eines Punktes bei linearer Transformation erhalten bleibt, also, wie wir uns auch ausdrücken, zu
den \emph{invarianten} Eigenschaften gehört.

Nicht auf jeder Curve $n^{\text{ter}}$ Ordnung kommen Punkte vor, die
den Bedingungen \Go{\Here-e-2-86-1}{(1)} genügen, wie z.\,B. die Annahme $f(x_1, x_2, x_3)$
$= x_1^n + x_2^n + x_3^n$ zeigt. Es wird vielmehr, wenn auch nur ein
solcher Punkt existiren soll, eine Gleichung zwischen den Coëfficienten von $f$ erfüllt sein müssen, die man durch Elimination
von $x_1, x_2, x_3$ aus den drei Gleichungen \Go{\Here-e-2-86-1}{(1)} erhält (Bd.~I, \Go{\Here-s-1-50}{\S.\,50}).
Man kann diese Relation in der Form darstellen, dass eine
gewisse ganze rationale und homogene Function der sämmtlichen
Coëfficienten von $f$ gleich Null sein muss, und diese Function
\NFolio{2}{325}heisst die \emph{Discriminante} von $f$. Sie ist durch diese Definition nur bis auf einen numerischen Factor bestimmt, und kann bis jetzt nur in den einfachsten Fällen berechnet werden.

Die Punkte der Curve $f$, deren Coordinaten den Bedingungen \Go{\Here-e-2-86-1}{(1)} genügen, heissen \emph{singuläre Punkte}.

Man kann auch die Frage aufwerfen, unter welcher Bedingung es möglich ist, dass auf einer Curve unendlich viele singuläre Punkte vorkommen. Damit dies eintritt, muss zunächst das Eliminationsresultat von einer der Unbekannten, etwa von $x_3$, aus den zwei Gleichungen $f'(x_1) = 0$, $f'(x_2) = 0$ identisch verschwinden, d.\,h. die beiden Functionen $f'(x_1)$ und $f'(x_2)$ müssen, als Functionen von $x_3$ betrachtet, einen gemeinschaftlichen Theiler haben, und nach Bd.~I, \Go{\Here-s-1-51}{\S.\,51} müssen sie daher auch einen (nicht constanten) gemeinsamen Theiler im Gebiete der Formen $x_1, x_2, x_3$ haben. Dieser Theiler muss dann wieder, wie aus denselben Erwägungen hervorgeht, einen gemeinschaftlichen Theiler mit $f$, oder, was dasselbe ist, mit $f'(x_3)$ haben, und es ergiebt sich also, dass nur dann unendlich viele singuläre Punkte vorhanden sein können, wenn die vier Formen $f, f'(x_1), f'(x_2), f'(x_3)$ einen gemeinschaftlichen Theiler haben.

Es sei nun $u$ ein solcher gemeinschaftlicher Theiler, den wir als \emph{irreducibel} voraussetzen.

Wir setzen
\[f(x_1, x_2, x_3) = uv\]
\[\Tight f'(x_1) = u\,\frac{\partial v}{\partial x_1} + v\,\frac{\partial u}{\partial x_1}\]
\[\Tight f'(x_2) = u\,\frac{\partial v}{\partial x_2} + v\,\frac{\partial u}{\partial x_2}\]
\[\Tight f'(x_3) = u\,\frac{\partial v}{\partial x_3} + v\,\frac{\partial u}{\partial x_3},\]
und diese Gleichungen zeigen, da $u$ irreducibel ist und daher
\[u, \quad \frac{\partial u}{\partial x_1}, \quad \frac{\partial u}{\partial x_2}, \quad \frac{\partial u}{\partial x_3}\]
keinen gemeinschaftlichen Theiler haben können, dass $v$ durch $u$ theilbar sein muss; d.\,h. es können nur dann unendlich viele singuläre Punkte vorkommen, wenn $f(x_1, x_2, x_3)$ einen \emph{quadratischen Theiler} hat. In diesem Falle sagen wir, dass die Curve $f$ einen doppelt zählenden Bestandtheil enthält.

\NFolio{2}{326}Um die geometrische Bedeutung der singulären Punkte zu erkennen, denken wir uns die Function $f$ nach Potenzen der einen Variablen $x_3$ geordnet:
\Weq{e-2-86-2-2}{2}{f(x_1, x_2, x_3) = x_3^n f_0 + x_3^{n-1} f_1 + x_3^{n-2} f_2 + \cdots,}
worin $f_0, f_1, f_2, \dots$ binäre Formen der Variablen $x_1, x_2$ sind, deren Grad durch den Index angegeben ist, so dass $f_0$ eine Constante, $f_1$ eine lineare, $f_2$ eine quadratische Form ist u.\,s.\,f.

Wenn nun ein singulärer Punkt vorhanden ist, so können wir wegen der Invarianz dieser Eigenschaft annehmen, dass dieser Punkt in die Ecke $x_1 = 0$, $x_2 = 0$ des Coordinatendreiecks, die wir mit $\xi_3$ bezeichnen wollen, falle. Dann müssen $f_0$ und $f_1$ verschwinden, und wenn wir dann $x_1 = 0$ setzen, so erhält die Gleichung $f = 0$ den Factor $x_2^2$. Dies besagt, dass zwei der Schnittpunkte der Linie $x_1 = 0$ in dem singulären Punkte zusammenfallen. Die Linie $x_2 = 0$\Sic{2x266} kann aber jede durch den singulären Punkt hindurchgehende Gerade sein, und so folgt, dass der singuläre Punkt die Eigenschaft hat, dass \emph{jede} durch ihn hindurchgehende Gerade die Curve dort in zwei zusammenfallenden Punkten schneidet.

Aus diesem Grunde nennt man die singulären Punkte auch \emph{Doppelpunkte}; womit aber nicht ausgeschlossen ist, dass auch mehr als zwei Schnittpunkte zusammenfallen können, wodurch die \emph{höheren Singularitäten} entstehen.

An die Form der Gleichung \Go{\Here-e-2-86-2-2}{(2)} knüpfen wir noch einige in der Folge wichtige einfache Betrachtungen.

Wenn der Punkt $\xi_3$ auf der Curve $f$ liegt, aber kein singulärer Punkt ist, so muss die Constante $f_0$ verschwinden und $f_1 = 0$ ist die Gleichung der \emph{Tangente} der Curve in diesem Punkte. Nehmen wir diese Tangente für die Linie $x_1 = 0$, so lautet die Gleichung der Curve, wenn wir einen constanten Factor gleich 1 annehmen:
\Weq{e-2-86-3}{3}{f = x_3^{n-1} x_1 + x_3^{n-2} f_2 + \cdots = 0.}

Wenn die quadratische Form $f_2$ durch $x_1$ theilbar ist, so erhält die Gleichung \Go{\Here-e-2-86-3}{(3)} für $x_1 = 0$ den Factor $x_2^3$ und der Punkt $\xi_3$ zählt als dreifacher Schnittpunkt von $x_1 = 0$ mit der Curve. Ein solcher Punkt heisst ein \Example{172}\emph{Wendepunkt} oder \emph{Inflexionspunkt} der Curve $f$, und $x_1 = 0$ heisst die \Example{173}\emph{Wendetangente}. Die Wendepunkte gehören nicht zu den singulären Punkten.

\NFolio{2}{327}Ist der Punkt $\xi_3$ ein Wendepunkt und $x_1 = 0$ die Wendetangente, so hat $f$ die Gestalt
\Weq{}{4}{f = x_1 \varphi + x_2^3 \psi,}
worin $\varphi$ eine Form $(n-1)^{\text{ten}}$, $\psi$ eine Form $(n-3)^{\text{ten}}$ Grades ist.

Umgekehrt ist, wenn $f$ diese Form hat, der Punkt $\xi_3$ ein Wendepunkt, und $x_1 = 0$ die Wendetangente.

Eine gerade Linie, die die Curve $f$ in zwei getrennten Punkten berührt, heisst eine \Example{32}\emph{Doppeltangente}. Nehmen wir eine solche Doppeltangente zur Linie $x_3 = 0$ und die Berührungspunkte als die auf $x_3 = 0$ gelegenen Ecken des Coordinatendreiecks, so muss, wenn $x_3 = 0$ in $f = 0$ eingesetzt wird, eine Gleichung entstehen, die sowohl $x_1$ als $x_2$ zum quadratischen Factor hat. Die Function $f$ muss also die Gestalt haben:
\Weq{}{4}{f = x_3 \varphi + x_1^2 x_2^2 \psi,}
worin $\varphi$ eine Form $(n-1)^{\text{ten}}$ Grades, $\psi$ eine Form $(n-4)^{\text{ten}}$ Grades ist.

Etwas allgemeiner können wir auch sagen: Wenn $x_3 = 0$ eine Doppeltangente ist, so kann $f$ so dargestellt werden:
\Weq{}{5}{f = x_3 \varphi + \chi^2 \psi,}
worin $\chi = 0$ die Gleichung eines Kegelschnittes ist. Die Berührungspunkte der Doppeltangente sind die Schnittpunkte von $x_3 = 0$ und $\chi = 0$.

\WSec{2}{87}{Fundamentale Covarianten einer ternären Form.}{Fundamentale Covarianten einer ternären Form.}
Im \Go{\Here-s-1-60}{\S.\,60} des ersten Bandes haben wir den Begriff der Invarianten und Covarianten einer Form kennen gelernt. Auch in der Geometrie spielen diese Formen eine grosse Rolle.

Wenn durch die lineare Substitution \Go{\Here-e-2-85-1}{\S.\,85, (1)} die ternäre Form $f(x_1, x_2, x_3)$, die wir abgekürzt auch mit $f(x)$ bezeichnen, in $\varphi(y)$ übergeht, und wenn wir mit $a$ die Coëfficienten von $f$, mit $b$ die Coëfficienten von $\varphi$ und mit $r$ die Substitutionsdeterminante bezeichnen, so heisst eine Form $\Phi(x, a)$, die sowohl in Bezug auf die $x$ wie in Bezug auf die $a$ homogen ist, eine \emph{Covariante} von $f(x)$, wenn sie der Bedingung
\Weq{}{1}{\Phi(y, b) = r^\lambda \Phi(x, a)}
\NFolio{2}{328}genügt. Wenn insbesondere die Form von den Variablen $x$ unabhängig und nur von den Coëfficienten $a$ abhängig ist, so wird sie zur \emph{Invariante}. Der Exponent $\lambda$, der das \emph{Gewicht} der Covariante heisst, ist eine ganze Zahl.

Wir haben im Bd.~I, \Go{\Here-s-1-59}{\S.\,59} eine bei allen Formen, deren Grad grösser als 1 ist, vorhandene Covariante vom Gewicht 2 kennen gelernt, nämlich die Hesse'sche Determinante:
\Weq{}{2}{H(x_1, x_2, x_3) = \begin{vmatrix} f''(x_1, x_1), & f''(x_1, x_2), & f''(x_1, x_3) \\ f''(x_2, x_1), & f''(x_2, x_2), & f''(x_2, x_3) \\ f''(x_3, x_1), & f''(x_3, x_2), & f''(x_3, x_3) \end{vmatrix}.}

Ausser dieser Covariante $H$ wollen wir noch zwei andere allgemeine Covarianten betrachten, die bei allen ternären Formen von höherem als dem $2^{\text{ten}}$ Grade existiren, und die sich leicht auch für Formen von beliebig vielen Variablen verallgemeinern lassen. Die erste dieser Formen ist, wenn $H$ wie oben die Hesse'sche Covariante bedeutet:
\Weq{e-2-87-3}{3}{C_1(x, a) = \begin{vmatrix} f''(x_1, x_1), & f''(x_1, x_2), & f''(x_1, x_3), & H'(x_1) \\ f''(x_2, x_1), & f''(x_2, x_2), & f''(x_2, x_3), & H'(x_2) \\ f''(x_3, x_1), & f''(x_3, x_2), & f''(x_3, x_3), & H'(x_3) \\ H'(x_1), & H'(x_2), & H'(x_3) & 0 \end{vmatrix}.}

Um die Invarianten-Eigenschaft für diese Form nachzuweisen, machen wir darin die Substitution \Go{\Here-e-2-85-1}{\S.\,85, (1)}. Dadurch geht $f(x, a)$ in $\varphi(y, b)$ und $r^2 H(x, a)$ in $H(y, b)$ über. Wenn wir dann unter $H'(y_1), H'(y_2), H'(y_3)$ die Derivirten von $H(y, b)$ verstehen, so haben wir die Formeln
\Weq{e-2-87-4}{4}{\begin{aligned}
\varphi''(y_\mu, y_\nu) &= \sum\limits^{i,k} f''(x_i, x_k)\, \alpha_i^{(\mu)} \alpha_k^{(\nu)} \\
H'(y_\nu) &= r^2 \sum\limits^{i} H'(x_i)\, \alpha_i^{(\nu)},
\end{aligned}}
in denen $\mu, \nu, i, k$ von 1 bis 3 laufen.

Multiplicirt man nun die Determinante $C_1(x, a)$ zweimal nach einander mit der in der Form
\[r = \begin{vmatrix} \alpha_1^{(1)}, & \alpha_1^{(2)}, & \alpha_1^{(3)}, & 0 \\ \alpha_2^{(1)}, & \alpha_2^{(2)}, & \alpha_2^{(3)}, & 0 \\ \alpha_3^{(1)}, & \alpha_3^{(2)}, & \alpha_3^{(3)}, & 0 \\ 0, & 0, & 0, & 1 \end{vmatrix}\]
geschriebenen Substitutionsdeterminante, indem man das eine
\NFolio{2}{329}Mal nach Zeilen, das andere Mal nach Columnen multiplicirt, so
folgt nach den Formeln \Go{\Here-e-2-87-4}{(4)}:
\Weq{}{5}{C_1\,(y,b) = r^6\,C_1\,(x,a),}
wodurch die Invarianten-Eigenschaft ausgedrückt und das Gewicht
$= 6$ bestimmt ist.

Die dritte Covariante $C_2$, die wir betrachten, ist die Functionaldeterminante
aus den drei Formen $f$, $H$, $C_1$, also
\Weq{e-2-87-6}{6}{C_2\,(x, a) = \begin{vmatrix} f'\,(x_1), & H'\,(x_1), & C_1'\,(x_1) \\ f'\,(x_2), & H'\,(x_2), & C_1'\,(x_2) \\ f'\,(x_3), & H'\,(x_3), & C_1'\,(x_3) \end{vmatrix},}
die, wie schon aus \Go{\Here-s-1-59}{\S.\,59} des ersten Bandes hervorgeht, die
Invarianten-Eigenschaft hat:
\Weq{}{7}{C_2\,(y,b) = r^9\,C_2\,(x,a),}
und die also das Gewicht 9 hat.

Bezeichnen wir mit $\lambda$ das Gewicht, mit $\nu$ den Grad in den
Variablen, mit $\mu$ den Grad in den Coëfficienten, so ergiebt sich
folgende Zusammenstellung:

\begin{center}
\begin{tabular}{lccc}
 & $\nu$, & $\mu$, & $\lambda$ \\
\hline
$f$ & $n$, & 1, & 0 \\
$H$ & $3n-6$, & 3, & 2 \\
$C_1$ & $8n-18$, & 8, & 6 \\
$C_2$ & $12n-27$, & 12, & 9.
\end{tabular}
\end{center}

\WSec{2}{88}{Die Hesse'sche Curve.}{Die Hesse’sche Curve.}
Die erste der eingeführten Covarianten $H$ hat eine einfache
geometrische Bedeutung, die wir jetzt kennen lernen wollen.
Diese Untersuchung wird dadurch wesentlich erleichtert, dass
wir, wegen der Invarianten-Eigenschaft der Form $H$, nichts an
Allgemeinheit verlieren, wenn wir dem Coordinatensysteme irgend
eine specielle Lage gegen die Curve $f$ geben.

Legen wir die Ecke $\xi_3$ des Coordinatendreiecks in einen
Punkt der Curve $f$, der nicht zu den singulären gehört, und
wählen die Tangente in diesem Punkte zur $x_1$-Axe, so erhält
nach \Go{\Here-e-2-86-3}{\S.\,86, (3)} die Form $f$ den Ausdruck:
\Weq{}{1}{f = h\,x_3^{n-1}x_1 + x_3^{n-2}(a\,x_1^2+2\,b\,x_1x_2+c\,x_2^2)+x_3^{n-3}f_3+\cdots,}
\NFolio{2}{330}worin $h$, $a$, $b$, $c$ Constanten sind, von denen $h$ von Null verschieden
ist, und $f_3$ eine binäre cubische Form von $x_1, x_2$.

Wenn wir hiernach die nach absteigenden Potenzen von $x_3$
geordnete Function $H$ berechnen:
\Weq{e-2-88-2}{2}{H = x_3^{3n-6}\,H_0 + x_3^{3n-7}\,H_1 + \cdots,}
so findet sich
\Weq{e-2-88-3}{3}{\begin{aligned} H_0 &= -\,2\,(n-1)^2\,h^2\,c \\ H_1 &= -(n-1)^2\,h^2\,f_3''\,(x_2,x_2) + 4\,(n-1)(n-2)\,h\,(b^2-a\,c)\,x_1. \end{aligned}}

Die durch die Gleichung $H=0$ dargestellte Curve heisst
die \emph{Hesse'sche Curve} der Curve $f$. Die Formeln \Go{\Here-e-2-88-2}{(2)} und \Go{\Here-e-2-88-3}{(3)}
zeigen, dass die Hesse'sche Curve dann und nur dann durch den
Punkt $\xi_3$ hindurchgeht, wenn $H_0=0$, also $c=0$, d.\,h. nach \Go{\Here-s-2-86}{\S.\,86},
wenn dieser Punkt ein Wendepunkt ist. Aus dem Ausdrucke
für $H_1$ kann man noch weiter schliessen, dass die Wendetangente
$x_1=0$ dann und nur dann zugleich Tangente der Curve $H=0$
ist, wenn $f_3''\,(x_2,x_2)$ und folglich auch $f_3$ selbst durch $x_1$ theilbar
ist. In diesem Falle wäre, wie aus \Go{\Here-e-2-88-3}{(3)} hervorgeht, $x_1=0$ eine
im Punkte $\xi_3$ \emph{vierpunktig berührende Tangente}. Dieser
Fall kann bei den Curven dritter Ordnung nur dann vorkommen,
wenn $f$ durch $x_1$ theilbar ist, also niemals bei einer irreduciblen
Curve dritter Ordnung.

Die Hesse'sche Curve geht ausser durch die Wendepunkte
noch durch die singulären Punkte der Curve $f$, was hier nicht
weiter untersucht werden soll.

Wenn wir also unsere Betrachtungen auf Curven $f$ ohne
singulären Punkt beschränken, so können wir sagen, dass jeder
Schnittpunkt der Curve $f$ mit ihrer Hesse'schen Curve einen
Wendepunkt der Curve $f$ giebt, und dass diese Curve $f$ keine
anderen Wendepunkte hat. Wenn Punkte mit vierpunktig berührender
Tangente vorkommen, so berühren sich die Curven $f$
und $H$, und wir können solche Punkte auffassen als durch das
Zusammenfallen von zwei Wendepunkten entstanden. Wenden
wir noch das Theorem von Bezout (Bd.~I, \Go{\Here-s-1-49}{\S.\,49}) an, so erhalten
wir das Ergebniss:

\emph{Eine Curve $n^{\text{ter}}$ Ordnung ohne singulären Punkt
hat $3\,n\,(n-2)$ Inflexionspunkte;}

\noindent und speciell:

\emph{Eine Curve dritter Ordnung ohne singulären Punkt
hat neun getrennt liegende Inflexionspunkte.}

\NextFolio{2}{331}\WSec{2}{89}{Inflexionspunkte einer Curve dritter Ordnung.}{Inflexionspunkte einer Curve dritter Ordnung.}
Es sei jetzt $f=0$ die Gleichung einer Curve dritter Ordnung
ohne singulären Punkt. Wir legen zwei der Ecken des
Coordinatendreiecks $\xi_1, \xi_2$ in zwei von den neun Inflexionspunkten
und nehmen die entsprechenden Inflexionstangenten für die
Seiten $x_2, x_1$. Dann muss sich $f$, wenn $x_1=0$ oder $x_2=0$ gesetzt
wird, auf das Glied $h\,x_3^3$ reduciren, worin $h$ eine Constante ist,
und folglich müssen alle Glieder, die in der cubischen Form
einen von Null verschiedenen Coëfficienten haben, ausgenommen
$h\,x_3^3$, durch $x_1\,x_2$ theilbar sein. Demnach erhält $f$ die Form
\Weq{e-2-89-1}{1}{f\,(x_1,x_2,x_3) = x_1\,x_2\,(a_1\,x_1+a_2\,x_2+a_3\,x_3) + h\,x_3^3,}
worin $a_1, a_2, a_3$ Constanten sind. Daraus aber geht hervor, dass
die gerade Linie
\[a_1\,x_1 + a_1\,x_2 + a_3\,x_3 = 0
\Sic{2x267}\]
gleichfalls Inflexionstangente der Curve $f$ ist, und dass ihr Schnittpunkt
mit der Linie $x_3=0$ ein dritter Inflexionspunkt ist.
Dieser Punkt ist von den beiden ersten $\xi_1, \xi_2$ verschieden, weil
weder $a_1$ noch $a_2=0$ sein kann, wenn die Curve keinen singulären
Punkt hat. Wir wollen dieses wichtige Resultat in Form
eines Satzes aussprechen:

1. \emph{Wenn man irgend zwei Inflexionspunkte einer
Curve dritter Ordnung ohne singulären Punkt
durch eine gerade Linie verbindet, so schneidet
diese gerade Linie die Curve in einem dritten
Inflexionspunkte.}

Da es neun Inflexionspunkte giebt, so gehen von jedem
dieser Punkte vier gerade Linien aus, deren jede noch zwei
weitere Inflexionspunkte enthält. Es giebt neun solcher \emph{Büschel}
von vier Geraden, und weil jede dieser Geraden in drei Büscheln
vorkommt, so ist die Anzahl der Geraden $9\cdot 4 : 3 = 12$. Wir
können demnach den Satz 1. so ergänzen:

2. \emph{Die neun Inflexionspunkte einer Curve dritter
Ordnung liegen zu je dreien auf zwölf geraden
Linien, und durch jeden Inflexionspunkt gehen
vier von diesen Geraden.}

\NFolio{2}{332}Aus dem Ausdruck \Go{\Here-e-2-89-1}{(1)} können wir eine \emph{canonische Darstellung}
für die cubische Form $f$ herleiten:

Wir bezeichnen mit $\varepsilon$ eine imaginäre dritte Einheitswurzel
und führen zwei Variable $z_1, z_2$ ein, die durch die Gleichungen
\Weq{e-2-89-2}{2}{\begin{aligned} a_1\,x_1 &= \varepsilon\,z_1 + \varepsilon^2\,z_2 - \tfrac{1}{3}\,a_3\,x_3 \\ a_2\,x_2 &= \varepsilon^2\,z_1 + \varepsilon\,z_2 - \tfrac{1}{3}\,a_3\,x_3 \end{aligned}}
definirt sind, woraus noch folgt:
\Weq{e-2-89-3}{3}{-\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3) = z_1 + z_2 - \tfrac{1}{3}\,a_3\,x_3.}

Die Variablen $z_1, z_2$ sind durch \Go{\Here-e-2-89-2}{(2)} als lineare Functionen
von $x_1, x_2, x_3$ bestimmt, und die linearen Functionen $z_1, z_2, x_3$
sind als Functionen von $x_1, x_2, x_3$ linear unabhängig. Wenn wir
\Go{\Here-e-2-89-2}{(2)} und \Go{\Here-e-2-89-3}{(3)} in \Go{\Here-e-2-89-1}{(1)} einführen, so ergiebt sich
\[-\,a_1\,a_2\,f = z_1^3 + z_2^3 - \left(a_1\,a_2\,h + \frac{a_3^3}{27}\right)x_3^3 + a_3\,z_1\,z_2\,x_3.\]

Diesem Ausdrucke giebt man eine mehr symmetrische Gestalt, indem man für $z_1, z_2, x_3$ drei neue lineare Functionen
$y_1, y_2, y_3$ einführt, die sich von diesen nur um constante Factoren
unterscheiden:
\[f = \varphi\,(y_1,y_2,y_3) = \alpha_1\,y_1^3 + \alpha_2\,y_2^3 + \alpha_3\,y_3^3 + 6\,m\,y_1\,y_2\,y_3,\]
worin $\alpha_1, \alpha_2, \alpha_3, m$ Constanten bedeuten.

Wenn kein singulärer Punkt vorhanden ist, so können die
Coëfficienten $\alpha_1, \alpha_2, \alpha_3$ nicht verschwinden, und man kann sie
ohne Beschränkung der Allgemeinheit einander gleich, etwa $=h$,
annehmen. Man könnte sie sogar $=1$ setzen, was aber, um die
Homogenëität aufrecht zu erhalten, zunächst besser nicht geschieht.
Wir haben also die \emph{canonische Form} für die ternäre
cubische Form:
\Weq{}{4}{\varphi\,(y_1,y_2,y_3) = h\,(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1\,y_2\,y_3.}

Nach unserem Ausgangspunkte war die Linie $x_3$, oder was
dasselbe ist, $y_3$ die Verbindungslinie dreier Inflexionspunkte.
Solcher Linien giebt es aber zwölf, und wir können daher die
Linie $y_3$ auf zwölf Arten wählen. Setzen wir aber $y_1$ oder $y_2$ an
Stelle von $y_3$, so bekommen wir dieselbe Darstellung in der
canonischen Form, und es giebt also nur vier wesentlich verschiedene
Arten dieser Darstellung (abgesehen von dem willkürlichen
$h$), d.\,h. vier Arten, die Linien $y_1, y_2, y_3$ zu bestimmen. Wir
haben daher den Satz:

\NFolio{2}{333}3. \emph{Eine ternäre cubische Form $f(x_1,x_2,x_3)$, deren Discriminante von Null verschieden ist, lässt sich auf vier verschiedene Arten in die canonische Form}
\[\varphi(y_1,y_2,y_3) = h(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1y_2y_3\]
\emph{transformiren.}

Da auf jeder der Linien $y_1=0$, $y_2=0$, $y_3=0$ drei Inflexionspunkte liegen, so ist das Problem der Inflexionspunkte wesentlich identisch mit dem der Transformation der cubischen Form $f$ auf die canonische Form, mit dem wir uns zunächst beschäftigen wollen\footnote{Aus der Literatur über die Wendepunkte der Curven dritter Ordnung und über die Theorie der ternären cubischen Formen erwähnen wir ausser den älteren Arbeiten von Newton und Mac Laurin: Hesse, „Ueber die Elimination etc.“ und „Ueber die Wendepunkte der Curven dritter Ordnung“, Crelle's Journal, Bd.~28 (1844). Aronhold, Theorie der homogenen Functionen $3^{\text{ten}}$ Grades von drei Veränderlichen, Crelle's Journal, Bd.~55 (1858). Salmon, Higher plane curves (deutsch von Fiedler).}.

\WSec{2}{90}{Transformation der cubischen Form auf die canonische Form.}{Transformation der cubischen Form auf die canonische Form.}
Um die Transformation der cubischen ternären Form auf die canonische Form durchzuführen, d.\,h. auf die Lösung gewisser algebraischer Gleichungen zurückzuführen, müssen wir zunächst die Covarianten für die canonische Form bilden.

Es sei also
\[\varphi(y) = h(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1y_2y_3,\]
wofür wir zur Abkürzung auch setzen:
\Weq{e-2-90-1}{1}{\varphi(y) = h\,\sum y_1^3 + 6\,m\,y_1y_2y_3,}
indem wir unter dem Zeichen $\sum$ eine Summe über drei durch cyklische Vertauschung der Variablen $y_1,y_2,y_3$ aus dem ersten gebildete Glieder verstehen.

Die Hesse'sche Covariante wollen wir zur Vereinfachung der Formeln mit einem geeigneten numerischen Factor multipliciren, und demnach
\Weq{}{2}{\Delta(x) = \frac{1}{6^3}\left|\begin{array}{ccc} f_{11}, & f_{12}, & f_{13} \\ f_{21}, & f_{22}, & f_{23} \\ f_{31}, & f_{32}, & f_{33} \end{array}\right|}
\NFolio{2}{334}setzen, worin $f_{ik}$ für $f''(x_i,x_k)$ steht. Für die canonische Form erhält man hieraus durch einfache Rechnung
\Weq{e-2-90-3}{3}{\Delta(y) = -h\,m^2\,\sum y_1^3 + (h^3+2m^3)\,y_1y_2y_3.}

Daraus leiten wir die zweite Covariante $C_1$ (\Go{\Here-s-2-87}{\S.\,87}) her, in der wir gleichfalls einen numerischen Factor einführen, und demnach
\Weq{}{4}{J(x) = \frac{1}{36}\left|\begin{array}{cccc} f_{11}, & f_{12}, & f_{13}, & \Delta_1 \\ f_{21}, & f_{22}, & f_{23}, & \Delta_2 \\ f_{31}, & f_{32}, & f_{33}, & \Delta_3 \\ \Delta_1, & \Delta_2, & \Delta_3, & 0 \end{array}\right|}
setzen, worin $\Delta_i$ für $\Delta'(x_i)$ steht. Auch diese Covariante muss in der canonischen Form dargestellt werden, was keine Schwierigkeit hat, wenn man die Determinante nach der Formel Bd.~I, \Go{\Here-e-1-23-12}{\S.\,23, (12)} bildet. Man findet so:
\Weq{e-2-90-5}{5}{\begin{aligned}
J(y) &= -h^2(h^3+8m^3)^2\,\sum y_2^3y_3^3\\
&\quad + 3m^2(5h^6+26h^3m^3-4m^6)\,y_1^2y_2^2y_3^2\\
&\quad + hm(2h^6+5h^3m^3+20m^6)\,y_1y_2y_3\,\sum y_1^3\\
&\quad + 9h^2m^6(\sum y_1^3)^2.
\end{aligned}}

Danach lassen sich die drei symmetrischen Functionen $y_1y_2y_3$, $\sum y_1^3$, $\sum y_2^3y_3^3$ durch die drei Formen $\varphi(y)$, $\Delta(y)$, $J(y)$, und also auch durch die entsprechenden Formen in den ursprünglichen Variablen $x$, die wir kurz durch $f,\Delta,J$ bezeichnen, nach den Invarianten-Relationen
\Weq{}{6}{\varphi(y) = f,\quad \Delta(y) = r^2\Delta,\quad J(y) = r^6 J}
ausdrücken. Man erhält zunächst aus \Go{\Here-e-2-90-1}{(1)} und \Go{\Here-e-2-90-3}{(3)}:
\Weq{e-2-90-7}{7}{(h^3+8m^3)\,y_1y_2y_3 = m^2 f + r^2\Delta,}
\Weq{e-2-90-8}{8}{\Tight h(h^3+8m^3)\,\sum y_1^3 = (h^3+2m^3)\,f - 6\,m\,r^2\Delta,}
und sodann aus \Go{\Here-e-2-90-5}{(5)}
\Weq{e-2-90-9}{9}{\begin{aligned}
h^2(h^3+8m^3)^2\,\sum y_2^3y_3^3 &= (2h^3+m^3)\,m^3 f^2 + m(2h^3-5m^3)\,r^2 f\Delta\\
&\quad + 3m^2 r^4 \Delta^2 - r^6 J.
\end{aligned}}

Sehr einfach ist nun die Berechnung der dritten Covariante $C_2$ (\Go{\Here-s-2-87}{\S.\,87}) für die canonische Form.

Wir führen auch hier einen vereinfachenden numerischen Factor ein, und setzen
\Weq{}{10}{K = K(x) = \frac{1}{9}\left|\begin{array}{ccc} f_1, & \Delta_1, & J_1 \\ f_2, & \Delta_2, & J_2 \\ f_3, & \Delta_3, & J_3 \end{array}\right|,}
\NFolio{2}{335}worin $f_k,\Delta_k,J_k$ die Ableitungen nach $x_k$ bedeuten. Für die canonische Form ist dann
\Weq{}{11}{K(y) = r^9 K.}

Um $K(y)$ zu finden, brauchen wir nur die Functionaldeterminante aus den linken Theilen der Formeln \Go{\Here-e-2-90-7}{(7)}, \Go{\Here-e-2-90-8}{(8)}, \Go{\Here-e-2-90-9}{(9)} zu bilden, woraus sich mit Anwendung einfacher Determinantensätze ergiebt (Bd.~I, \Go{\Here-s-1-22}{\S.\,22}, \Go{\Here-s-1-27}{\S.\,27}):
\[K(y) = -h^3(h^3+8m^3)^3 \left|\begin{array}{ccc} 1, & y_1^3, & y_1^6 \\ 1, & y_2^3, & y_2^6 \\ 1, & y_3^3, & y_3^6 \end{array}\right|,\]
und mithin ist
\Weq{}{12}{r^9 K = h^3(h^3+8m^3)^3\,(y_1^3-y_2^3)(y_1^3-y_3^3)(y_2^3-y_3^3).}

Zu bemerken ist noch zu diesen Formeln, dass der in ihnen auftretende Factor $h^3+8m^3$ nicht verschwinden kann, wenn die Curve $f$ keinen singulären Punkt hat. Denn ein singulärer Punkt wird bestimmt durch die drei Gleichungen:
\[h\,y_1^2 + 2m\,y_2y_3 = 0,\quad h\,y_2^2 + 2m\,y_3y_1 = 0,\quad h\,y_3^2 + 2m\,y_1y_2 = 0,\]
und diese drei Gleichungen sind mit einander verträglich, wenn $h^3+8m^3=0$. (Ist z.\,B. $h=-2m$, so sind sie befriedigt, wenn $y_1=y_2=y_3$ ist.)

Der Coëfficient $h$ kann für eine gegebene Form $f$ jeden vorgeschriebenen von Null verschiedenen Werth haben, und erst wenn dieser Werth gegeben ist, ist das Problem bestimmt. Wir wollen der Einfachheit halber jetzt $h=1$ setzen, und erhalten aus \Go{\Here-e-2-90-7}{(7)} bis \Go{\Here-e-2-90-9}{(9)} das Resultat:

Setzt man
\Weq{e-2-90-13}{13}{\begin{aligned}
P &= \frac{(2+m^3)m^3f^2+(2-5m^3)mr^2f\Delta+3m^2r^4\Delta^2-r^6J}{(1+8m^3)^2}, \\
Q &= \frac{(1+2m^3)f-6mr^2\Delta}{1+8m^3}, \\
R &= \frac{m^2f+r^2\Delta}{1+8m^3},
\end{aligned}}
so sind $y_1^3,y_2^3,y_3^3$ die Wurzeln der cubischen Gleichung
\Weq{e-2-90-14}{14}{u^3 - Qu^2 + Pu - R^3 = 0,}
und die Discriminante dieser cubischen Gleichung ist:
\Weq{e-2-90-15}{15}{D_1 = \frac{r^{18}K^2}{(1+8m^3)^6}.}

\NFolio{2}{336}Die Coëfficienten der cubischen Gleichung sind bekannt, sobald $m^3, mr^2, r^6$, oder auch, wenn $m$ und $r^2$ bekannt sind.

Ist dann die Gleichung \Go{\Here-e-2-90-14}{(14)} gelöst, so sind $y_1,y_2,y_3$ bis auf dritte Einheitswurzeln, die aber der Relation $y_1y_2y_3=R$ genügen müssen, bestimmt, und weiter können auch diese Grössen der Natur der Sache nach nicht bestimmt werden.

Wenn die Curve $f$ eine reelle Curve ist, so ergiebt sich aus den Formeln \Go{\Here-e-2-90-13}{(13)} und \Go{\Here-e-2-90-15}{(15)} noch der Satz, dass, \emph{wenn $m$ und $r$ reell sind, $D_1$ positiv ist, und folglich die Wurzeln der Gleichung \Go{\Here-e-2-90-14}{(14)} alle drei reell sind.}

Drückt man die Discriminante $D_1$ durch die Coëfficienten der Gleichung $P,Q,R$ aus, so fliesst aus der Formel \Go{\Here-e-2-90-15}{(15)} noch das Resultat, dass man das Quadrat der Covariante $K$ als ganze rationale Function der Covarianten $f,\Delta,J$ ausdrücken kann. Der Ausdruck wird ziemlich complicirt und soll hier nicht weiter verfolgt werden.

Um aber die biquadratische Gleichung zu bilden, von der $m$ und $r$ abhängen, ist es nöthig, auf die Invarianten dritter Ordnung näher einzugehen.

\WSec{2}{91}{Die Invarianten der Curve dritter Ordnung und die biquadratische Gleichung.}{Die Invarianten der Curve dritter Ordnung und die biquadratische Gleichung.}
Alle Curven dritter Ordnung, deren Gleichung in der canonischen Form durch dieselben Grössen $\sum y_1^3$, $y_1y_2y_3$ linear dargestellt werden kann, haben dieselben Punkte zu Wendepunkten, beispielsweise also die Curven $f=0$ und $\Delta=0$, und allgemeiner alle Curven der Schaar
\Weq{}{1}{F = \lambda f + 6\mu\Delta = 0,}
wo $\lambda,\mu$ beliebige Parameter sind. Alle Curven dieser Schaar schneiden sich in neun festen Punkten, und eine solche Schaar wird ein \emph{Curvenbüschel} genannt. Die neun festen Punkte, die für alle Curven des Büschels die Wendepunkte sind, heissen die \emph{Grundpunkte}. Bilden wir von der Form $F$ die Hesse'sche Determinante, so wird auch diese Form linear durch $\sum y_1^3$ und $y_1y_2y_3$ ausgedrückt und kann daher nach \Go{\Here-e-2-90-7}{\S.\,90, (7)} und \Go{\Here-e-2-90-8}{(8)} auch linear durch $f$ und $\Delta$ ausgedrückt werden, d.\,h. wir erhalten eine Form desselben Büschels.

\NFolio{2}{337}Wir setzen demnach diese Determinante
\Weq{e-2-91-2}{2}{\Delta_{\lambda,\mu}(x) = Lf + M\Delta,}
worin $L$ und $M$ binäre Formen $3^{\text{ten}}$ Grades von
$\lambda, \mu$ sind.

Wenn wir eine beliebige lineare Transformation auf die Variablen $x$
anwenden, so ist, wegen der Invarianten-Eigenschaft der Function $\Delta$
\Weq{}{3}{\Delta_{\lambda,\mu}(y,b) = r^2\Delta_{\lambda,\mu\,r^2}(x,a),}
und daraus folgt, dass die Coëfficienten der einzelnen Potenzen und
Producte von $\lambda, \mu$ Covarianten der ursprünglichen Form sind, und
die Coëfficienten $L, M$ von $f$ und $\Delta$ in diesen Ausdrücken, die
rational von den Coëfficienten $a$ der Form $f$ abhängen, sind daher
\emph{Invarianten} dieser Form. Wir haben darin ein Mittel, diese Invarianten
thatsächlich zu berechnen.

Bezeichnen wir nämlich mit $a_i, A_i, B_i$ die Coëfficienten der
einzelnen Potenzen und Producte der Variablen $x$ in $f, \Delta$ und
$\Delta_{\lambda,\mu}$, so ergiebt sich aus \Go{\Here-e-2-91-2}{(2)} ein System von zehn
Gleichungen:
\[L a_i + M A_i = B_i,\]
woraus $L$ und $M$ bestimmt werden können. Man erhält, wenn $i, k$ zwei
verschiedene Indices sind,
\Weq{e-2-91-4}{4}{\begin{aligned}
L\,(a_i A_k - a_k A_i) &= B_i A_k - B_k A_i\\
M\,(a_i A_k - a_k A_i) &= -B_i a_k + B_k a_i.
\end{aligned}}

Daraus schliesst man noch, dass $L, M$ \emph{ganze} Functionen der
Coëfficienten $a_i$ sind. Denn in \Go{\Here-e-2-91-4}{(4)} sind die rechten Seiten ganze
Functionen, und wenn also $L$ oder $M$, in der einfachsten Gestalt
dargestellt, noch einen Nenner hätten, so müssten die sämmtlichen
Determinanten $a_iA_k - a_kA_i$, welches ganze Functionen
$4^{\text{ten}}$ Grades der $a$ sind, einen gemeinschaftlichen
Theiler haben. Dass dies aber nicht möglich ist, kann man an irgend
einem speciellen Falle nachweisen, z.\,B. an der Form
\[f = 3x_3(\alpha x_1^2 + \beta x_2^2) + a x_1^3 + b x_2^3,\]
deren Hesse'sche Form:
\[-\beta^2(\alpha x_3 + a x_1)x_2^2 - \alpha^2(\beta x_3 + b x_2)x_1^2\]
ist. Hier kommen unter den $a_iA_k - a_kA_i$ z.\,B. die beiden
Functionen $a^2\beta^2, b^2\alpha^2$ vor, die keinen gemeinschaftlichen
Theiler haben.

\NFolio{2}{338}Um $\Delta_{\lambda,\mu}$ für die canonische Form zu berechnen, hat man
in \Go{\Here-e-2-90-3}{\S.\,90, (3)}:
\[h, \qquad m\]
durch
\[h(\lambda-6m^2\mu), \qquad m\lambda+(h^3+2m^3)\mu\]
zu ersetzen, und man findet so:
\[\Delta_{\lambda,\mu} = -\,h(\lambda-6m^2\mu)\,[m\lambda+(h^3+2m^3)\mu]^2\,\sum y_1^3
+ \{h^3(\lambda-6m^2\mu)^3+2[m\lambda+(h^3+2m^3)\mu]^3\}\,y_1y_2y_3,\]
woraus nach \Go{\Here-e-2-90-7}{\S.\,90, (7)}, \Go{\Here-e-2-90-8}{(8)} mit Rücksicht auf \Go{\Here-e-2-91-2}{(2)} nach einigen
einfachen Rechnungen folgt:
\Weq{e-2-91-5}{5}{\begin{gathered}
L = -2\lambda^2\mu(h^3-m^3)m - \lambda\mu^2(h^6-20h^3m^3-8m^6) \\
\qquad{}+ 8\mu^3m^2(h^3-m^3)^2, \\
M = \lambda^3+12\lambda\mu^2m(h^3-m^3)+2\mu^3(h^6-20h^3m^3-8m^6).
\end{gathered}}

Man bekommt also auf diese Weise nur zwei Invarianten vom
$4^{\text{ten}}$ und $6^{\text{ten}}$ Grade, nämlich in der canonischen Form:
\Weq{}{6}{m(h^3-m^3), \quad h^6-20h^3m^3-8m^6.}

Das Gewicht dieser Invarianten ist [nach Bd.~I, \Go{\Here-e-1-60-3}{\S.\,60, (3)}]
gleichfalls 4 und 6, und wenn wir sie also in der allgemeinen
Form mit $S$ und $T$ bezeichnen und $h=1$ setzen, so findet sich
\Weq{e-2-91-7}{7}{\begin{gathered}
m(1-m^3) = r^4S, \\
1-20m^3-8m^6 = r^6T.
\end{gathered}}

Für $L$ und $M$ erhält man aus \Go{\Here-e-2-91-5}{(5)} die Darstellung:
\Weq{}{8}{\begin{gathered}
L = -2S\lambda^2\mu - T\lambda\mu^2 + 8S^2\mu^3 \\
M = \lambda^3+12S\lambda\mu^2+2T\mu^3.
\end{gathered}}

Die Functionen $S$ und $T$ vom $4^{\text{ten}}$ und $6^{\text{ten}}$ Grade sind
zuerst von Aronhold berechnet worden. Wir wollen die langen
Ausdrücke nicht hierher setzen, betrachten aber diese beiden
Grössen jetzt als bekannt und gegeben.

Aus \Go{\Here-e-2-91-7}{(7)} lässt sich eine biquadratische Gleichung ableiten
für das Verhältniss $m^2:r^2$. Man findet nämlich daraus:
\Weq{}{9}{\begin{gathered}
m^5-m^8 = r^4m^4S \\
m^2-2m^5+m^8 = r^8S^2 \\
m^2-20m^5-8m^8 = r^6m^2T.
\end{gathered}}

Wenn man daraus $m^2$ und $m^5$ eliminirt, so findet man
\Weq{}{10}{27m^8+18Sm^4r^4+Tm^2r^6-S^2r^8=0.}

\NFolio{2}{339}Diese Gleichung erhält eine einfachere Gestalt durch die
Substitution
\Weq{e-2-91-11}{11}{z = \frac{3m^2}{r^2}.}

Sie wird dann
\Weq{e-2-91-12}{12}{z^4+6Sz^2+Tz-3S^2=0.}

Diese biquadratische Gleichung hat die Eigenschaft, dass
ihre erste Invariante $A=0$ ist, und dass ihre Discriminante
(Bd.~I, \Go{\Here-s-1-47}{\S.\,47}):
\Weq{e-2-91-13}{13}{D_2 = -27(T^2+64S^3)^2 = -27D^2,}
also stets negativ ist. Die Grösse $D=T^2+64S^3$ erhält für
die canonische Form \Go{\Here-e-2-91-5}{(5)} den Ausdruck\Sic{2x268}:
\Weq{}{14}{h^3(h^3+8m^3)^3,}
und kann also nicht verschwinden, so lange die Curve $f$ keinen
singulären Punkt hat. (Sie ist in der That nichts Anderes, als
die Discriminante der Form $f$.)

Aus \Go{\Here-e-2-91-13}{(13)} ergiebt sich nun, dass die biquadratische Gleichung
 \Go{\Here-e-2-91-12}{(12)} bei reellen Curven $f$ eine negative Discriminante, und
folglich (Bd.~I, \Go{\Here-s-1-78}{\S.\,78}) zwei reelle und zwei conjugirt imaginäre
Wurzeln hat, und weil das Product aller vier Wurzeln $-3S^2$
negativ ist, \emph{so ist von den reellen Wurzeln eine positiv},
eine negativ.

Aus $z$ kann man mit Hülfe von \Go{\Here-e-2-91-11}{(11)} und der ersten Gleichung
 \Go{\Here-e-2-91-7}{(7)} die beiden Grössen $m$ und $r$ berechnen. Man erhält so
\Weq{}{15}{m^3 = \frac{z^2}{9S+z^2}, \quad mr^2 = \frac{3z}{9S+z^2}, \quad r^6 = \frac{27z}{(9S+z^2)^2},}
und hier könnte, wie man aus \Go{\Here-e-2-91-12}{(12)} schliesst, wenn man
$z^2=-9S$ setzt, $9S+z^2$ nur dann verschwinden, wenn entweder
$S$ oder $D$ Null ist. Damit sind die Coëfficienten $P$, $Q$, $R^3$
der cubischen Gleichung \Go{\Here-e-2-90-14}{\S.\,90, (14)} eindeutig durch $z$ und durch
bekannte Grössen bestimmt, und für die reelle positive Wurzel $z$
wird $m$ und $r$ reell, und folglich auch $y_1$, $y_2$, $y_3$ reell.

Eine leichte Ausnahme bildet der Fall $S=0$, in dem eine
Wurzel der Gleichung \Go{\Here-e-2-91-12}{(12)} verschwindet, und die zweite reelle
Wurzel $-\sqrt[3]{T}$ wird, und für die zugehörigen Werthe von $m$
und $r^6$ erhält man aus \Go{\Here-e-2-91-7}{(7)} und \Go{\Here-e-2-91-11}{(11)}
\[m = 0, 1; \quad r^6 = \frac{1}{T}, \ \frac{-27}{T};\]
\NFolio{2}{340}je nachdem also $T$ positiv oder negativ ist, fällt der erste oder
der zweite Werth von $r$ reell aus, und im Wesentlichen bleibt
Alles wie vorher.

Es ergiebt sich hieraus der Satz:

\emph{Jede reelle ternäre cubische Form mit nicht verschwindender
Discriminante kann durch eine reelle
Transformation auf die reelle canonische Form gebracht
werden.}

Man kann jetzt leicht die Coordinaten der Wendepunkte in
dem canonischen Coordinatensysteme angeben. Man erhält sie,
wenn man in der Gleichung
\[y_1^3+y_2^3+y_3^3+6m\,y_1y_2y_3=0\]
je einmal $y_1$, $y_2$, $y_3=0$ setzt. Da eine der nicht verschwindenden
Coordinaten $=1$ gesetzt werden kann, so findet man, wenn $\varepsilon$
eine imaginäre dritte Einheitswurzel ist, die folgenden Werthe
der Coordinaten $(y_1, y_2, y_3)$:
\Weq{e-2-91-16}{16}{\begin{array}{ccc}
(0, 1, -1), & (0, 1, -\varepsilon), & (0, 1, -\varepsilon^2), \\
(-1, 0, 1), & (-\varepsilon, 0, 1), & (-\varepsilon^2, 0, 1), \\
(1, -1, 0), & (1, -\varepsilon, 0), & (1, -\varepsilon^2, 0),
\end{array}}
und es folgt daraus, dass \emph{immer drei der Inflexionspunkte
reell und sechs imaginär sind.}

In der Tabelle \Go{\Here-e-2-91-16}{(16)} liegen je drei in einer Zeile stehende
Punkte auf einer Geraden, nämlich auf den Geraden
\[y_1=0, \quad y_2=0, \quad y_3=0.\]

Es ist danach leicht, auch die übrigen Tripel von Punkten
zusammenzustellen, die auf einer geraden Linie liegen, und damit
diese zwölf Linien zu bestimmen. Man hat dabei nur immer
solche Punkte zusammenzustellen, deren Coordinaten eine verschwindende
Determinante geben. Man kann diese zwölf Linien
auf vier Arten in Tripel anordnen, so dass in jedem Tripel alle
neun Inflexionspunkte vorkommen. Das erste dieser Tripel wird
von den Zeilen von \Go{\Here-e-2-91-16}{(16)} gebildet. Die drei anderen lauten so:
\Weq{e-2-91-17}{17}{\begin{array}{ccc}
(0, 1, -1), & (-1, 0, 1), & (1, -1, 0), \\
(0, 1, -\varepsilon), & (-\varepsilon, 0, 1), & (1, -\varepsilon, 0), \\
(0, 1, -\varepsilon^2), & (-\varepsilon^2, 0, 1), & (1, -\varepsilon^2, 0),
\end{array}}
\Weq{e-2-91-18}{18}{\Folio{2}{341}\begin{array}{ccc}
(0, 1, -1), & (-\varepsilon, 0, 1), & (1, -\varepsilon^2, 0) \\
(-1, 0, 1), & (1, -\varepsilon, 0), & (0, 1, -\varepsilon^2) \\
(1, -1, 0), & (0, 1, -\varepsilon), & (-\varepsilon^2, 0, 1),
\end{array}}
\Weq{e-2-91-19}{19}{\Tight \begin{array}{ccc}
(0, 1, -1), & (-\varepsilon^2, 0, 1), & (1, -\varepsilon, 0) \\
(-1, 0, 1), & (1, -\varepsilon^2, 0), & (0, 1, -\varepsilon) \\
(1, -1, 0), & (0, 1, -\varepsilon^2), & (-\varepsilon, 0, 1).
\end{array}}

Von den geraden Linien \Go{\Here-e-2-91-16}{(16)} enthält jede einen reellen
und zwei conjugirt imaginäre Punkte, und alle drei Linien sind
reell. Von den Geraden \Go{\Here-e-2-91-17}{(17)} enthält die erste die drei reellen
Punkte und ist reell, während die beiden anderen conjugirt
imaginär sind. In \Go{\Here-e-2-91-18}{(18)} und \Go{\Here-e-2-91-19}{(19)} sind alle drei Linien imaginär,
und zwar sind die Linien von \Go{\Here-e-2-91-18}{(18)} conjugirt zu den Linien
von \Go{\Here-e-2-91-19}{(19)}.

Eine noch übersichtlichere Bezeichnung ist folgende. Wenn
$\xi$ und $\eta$ je ein volles Restsystem nach dem Modul 3 durchlaufen, etwa $0, 1, 2$, und zwei nach dem Modul 3 congruente
Zahlen als nicht verschieden angesehen werden, so giebt es neun
Combinationen $(\xi, \eta)$, die wir als Bezeichnung für die neun
Wendepunkte benutzen können. Setzen wir fest, dass $(\xi, \eta)$ und
$(\eta, \xi)$ conjugirt imaginäre Wendepunkte, also $(0, 0)$, $(1, 1)$, $(2, 2)$
die drei reellen bedeuten, so erhalten wir aus \Go{\Here-e-2-91-16}{(16)} bis \Go{\Here-e-2-91-19}{(19)} folgende
Tabelle, in der wieder die in einer Zeile stehenden Wendepunkte
auf einer geraden Linie liegen:
\Weq{e-2-91-20}{20}{\begin{array}{ccc@{\qquad}ccc}
(0,0) & (1,2) & (2,1) & (0,0) & (1,1) & (2,2) \\
(1,1) & (2,0) & (0,2) & (1,2) & (2,0) & (0,1) \\
(2,2) & (0,1) & (1,0) & (2,1) & (0,2) & (1,0) \\[4pt]
(0,0) & (2,0) & (1,0) & (0,0) & (0,2) & (0,1) \\
(1,1) & (0,1) & (2,1) & (1,1) & (1,0) & (1,2) \\
(2,2) & (1,2) & (0,2) & (2,2) & (2,1) & (2,0).
\end{array}}

Man sieht hieraus, dass drei Wendepunkte $(\xi_1, \eta_1)$, $(\xi_2, \eta_2)$,
$(\xi_3, \eta_3)$ dann und nur dann auf einer geraden Linie liegen, wenn
die beiden Congruenzen
\Weq{}{21}{\begin{aligned}
\xi_1+\xi_2+\xi_3 &\equiv 0 \\
\eta_1+\eta_2+\eta_3 &\equiv 0
\end{aligned} \pmod{3}}
erfüllt sind.

\NFolio{2}{342}Man kann die Bezeichnung der vier Systeme von geraden
Linien auch aus dem einen Schema:
\[\begin{array}{ccc}
(0,\,0) & (1,\,2) & (2,\,1)\\
(1,\,1) & (2,\,0) & (0,\,2)\\
(2,\,2) & (0,\,1) & (1,\,0)
\end{array}\]
ableiten, wenn man die Zeilen, die Colonnen und die je drei
den positiven und negativen Gliedern der Determinantenbildung
entsprechenden Combinationen aufstellt.

\WSec{2}{92}{Tripelgleichungen.}{Tripelgleichungen.}
Das System der neun Wendepunkte hat die Eigenschaft,
dass man aus zwei beliebigen von ihnen einen ganz bestimmten
dritten auf rationalem Wege ableiten kann. Dies drückt sich
als eine Eigenschaft der Gleichung $9^{\text{ten}}$ Grades aus, von der die
Bestimmung der Wendepunkte abhängt, die z.\,B. die Abscissen
dieser Punkte zu Wurzeln hat. Wir stellen folgende Definition
auf:

\emph{Eine Gleichung ohne gleiche Wurzeln heisst eine
Tripelgleichung, wenn je zwei ihrer Wurzeln eine
dritte bestimmen, so dass jede Wurzel eines solchen
Tripels rational durch die beiden anderen ausgedrückt
werden kann, und zwar so, dass man in einer Gleichung}
\Weq{e-2-92-1}{1}{x_3 = \Theta\,(x_1, x_2),}
\emph{in der $\Theta$ eine festgehaltene rationale Function bedeutet, für
$x_1, x_2, x_3$ die Wurzeln irgend eines Tripels
in beliebiger Reihenfolge setzen kann}\footnote{Die Tripelgleichungen $9^{\text{ten}}$ Grades sind zuerst behandelt von
Hesse in der Abhandlung: „Algebraische Auflösung derjenigen Gleichung
$9^{\text{ten}}$ Grades etc.“ in Crelle's Journal, Bd.~34 (1847).}.

Die Gleichung, von der die Wendepunkte abhängen, ist eine
Tripelgleichung $9^{\text{ten}}$ Grades. Es giebt aber auch Tripelgleichungen
von anderem, z.\,B. vom $7^{\text{ten}}$ Grade, zu denen die im vorigen
Abschnitte betrachteten gehören\footnote{Vgl. Nöther, Mathem. Annalen, Bd.~15 (1879): „Ueber die Gleichungen
$8^{\text{ten}}$ Grades und ihr Auftreten in der Theorie der Curven vierter
Ordnung.“}.

\NFolio{2}{343}Wir wollen hier also nur auf die Tripelgleichungen $9^{\text{ten}}$ Grades
eingehen, und zunächst zeigen, wie sich aus der Tripeleigenschaft
die Bezeichnung und Anordnung der Wurzeln ableiten lässt, die
wir im vorigen Paragraphen für die Wendepunkte kennen gelernt
haben.

Jede der neun Wurzeln kommt in vier Tripeln vor, und im
Ganzen existiren daher $4\cdot 9:3=12$ verschiedene Tripel. Nehmen
wir ein beliebiges von diesen Tripeln und bezeichnen dessen
Wurzeln mit
\[(0,\,0)\ (1,\,2)\ (2,\,1).\]

Dann sei $(1,\,1)$ eine beliebige vierte Wurzel. Diese bestimmt
mit den drei ersten zunächst drei Tripel, die wir mit
\[(1,\,1)\ (0,\,0)\ (2,\,2), \quad (1,\,1)\ (1,\,2)\ (1,\,0), \quad (1,\,1)\ (2,\,1)\ (0,\,1)\]
bezeichnen, und es bleiben noch zwei Wurzeln übrig, die das
vierte Tripel mit $(1,\,1)$ bilden, und das wir nun mit
\[(1,\,1)\ (2,\,0)\ (0,\,2)\]
bezeichnen.

Wir suchen nun das durch $(0,\,0), (2,\,0)$ bestimmte Tripel.
In diesem können keine Wurzeln vorkommen, die mit einer der
beiden Wurzeln $(0,\,0), (2,\,0)$ in einer der schon bestimmten Tripel\Sic{2x269}
vorkommen, also nicht
\[(1,\,2)\ (2,\,1)\ (1,\,1)\ (2,\,2)\ (0,\,2),\]
und es bleibt für die dritte Wurzel dieses Tripels nur $(0,\,1)$
oder $(1,\,0)$ übrig, und dieselben beiden Wurzeln bleiben auch nur
übrig für das durch $(0,\,0)\,(0,\,2)$ bestimmte Tripel. Da wir aber
noch $(0,\,2)$ mit $(2,\,0)$ vertauschen können, so beschränken wir
die Allgemeinheit nicht, wenn wir die zwei weiteren Tripel
\[(0,\,0)\ (2,\,0)\ (1,\,0), \quad (0,\,0)\ (0,\,2)\ (0,\,1)\]
annehmen. Nun bestimmen wir die Tripel, die $(1,\,0)$ enthalten,
von denen zwei schon bekannt sind. Die beiden anderen
müssen die Wurzeln $(2,\,2), (0,\,1), (0,\,2), (2,\,1)$ enthalten. Da aber
$(0,\,1)\,(1,\,0)\,(0,\,2)$ und $(0,\,1)\,(1,\,0)\,(2,\,1)$ keine Tripel sind [weil
$(0,\,1)\,(0,\,2)$ das Tripel $(0,\,0)\,(0,\,2)\,(0,\,1)$ und $(0,\,1)\,(2,\,1)$ das
Tripel $(1,\,1)\,(2,\,1)\,(0,\,1)$ bestimmt], so haben wir die weiteren
Tripel
\[(2,\,2)\ (0,\,1)\ (1,\,0), \quad (1,\,0)\ (0,\,2)\ (2,\,1).\]

Ebenso ergiebt sich
\[(0,\,1)\ (2,\,0)\ (1,\,2).\]

\NFolio{2}{344}Endlich bilden wir noch je ein $(0,\,2)$ und $(2,\,0)$ enthaltendes
Tripel
\[(0,\,2)\ (1,\,2)\ (2,\,2), \quad (2,\,0)\ (2,\,1)\ (2,\,2),\]
womit alle zwölf Tripel, und damit die Anordnung \Go{\Here-e-2-91-20}{\S.\,91, (20)}
bestimmt sind.

\WSec{2}{93}{Die Gruppe der Tripelgleichungen.}{Die Gruppe der Tripelgleichungen.}
Es soll nun die Galois'sche Gruppe $P$ der Tripelgleichungen
bestimmt werden. Zunächst ist klar, dass in dieser Gruppe nur
solche Permutationen vorkommen, bei denen jedes Tripel wieder
in ein Tripel übergeht. Denn nehmen wir an, die Wurzeln eines
Tripels $x_1, x_2, x_3$ gehen durch eine Permutation in $y_1, y_2, y_3$
über, so folgt, da diese Permutation auf die Gleichung \Go{\Here-e-2-92-1}{(1) (\S.\,92})
anwendbar ist,
\[y_1 = \Theta\,(y_2, y_3),\]
und folglich ist $y_1$ die dritte Wurzel des durch $y_2, y_3$ bestimmten
Tripels.

Gehen wir nun zu der Bezeichnung für die Wurzeln:
\Weq{}{1}{x = (\xi, \eta)}
über, so ergiebt sich aus der Zusammenstellung der Tripel in
den \Go{\Here-s-2-91}{\S\S.\,91} und 92, dass drei Wurzeln
\Weq{}{2}{x_1 = (\xi_1, \eta_1), \quad x_2 = (\xi_2, \eta_2), \quad x_3 = (\xi_3, \eta_3)}
immer dann und nur dann ein Tripel bilden, wenn
\Weq{e-2-93-3}{3}{\begin{array}{l}
\xi_1 + \xi_2 + \xi_3 \equiv 0\\
\eta_1 + \eta_2 + \eta_3 \equiv 0
\end{array} \pmod{3}.}

Nennen wir eine Permutationsgruppe der $(\xi, \eta)$, deren Substitutionen
alle der vollständigen linearen Congruenzgruppe für
den Modul 3 angehören (\Go{\Here-s-2-78}{\S.\,78}), eine \emph{lineare Gruppe}, so gilt
der Satz:

1. \emph{Die Gruppe $P$ einer Tripelgleichung ist immer
linear.}

Nach \Go{\Here-s-2-77}{\S.\,77} lässt sich jede Permutation der Grössen $(\xi, \eta)$
überhaupt in der Form darstellen:
\Weq{e-2-93-4}{4}{\xi' \equiv \varphi\,(\xi, \eta), \quad \eta' \equiv \psi\,(\xi, \eta) \pmod{3},}
\NFolio{2}{345}worin $\varphi, \psi$ ganze ganzzahlige Functionen der Variablen $\xi, \eta$
sind, deren Grad in Bezug auf keine der Variablen den Werth 2
übersteigt. Ordnen wir diese Functionen nach $\eta$, so können
wir setzen:
\Weq{e-2-93-5}{5}{\xi' = A\eta^2 + B\eta + C, \quad \eta' = A'\eta^2 + B'\eta + C',}
worin $A, B, C, A', B', C'$ ganze Functionen von $\xi$, höchstens
vom $2^{\text{ten}}$ Grade sind. Wir wollen in den Gleichungen \Go{\Here-e-2-93-4}{(4)} die
Variable $\xi$ festhalten und $\eta = 0, 1, 2$ setzen, d.\,h. wir wenden
\Go{\Here-e-2-93-5}{(5)} auf das Tripel $(\xi, 0)\,(\xi, 1)\,(\xi, 2)$ an. Die entsprechenden
$(\xi_1', \eta_1'),\Br  (\xi_2', \eta_2'),\Br  (\xi_3', \eta_3')$ müssen dann den Relationen \Go{\Here-e-2-93-3}{(3)}
genügen, also:
\[\begin{array}{ll}
\xi_1' \equiv C, & \eta_1' \equiv C',\\
\xi_2' \equiv A + B + C, & \eta_2' \equiv A' + B' + C',\\
\xi_3' \equiv A - B + C, & \eta_3' \equiv A' - B' + C',
\end{array}\]
und daraus folgt, dass $A$ und $A'$ für jedes $\xi$ congruent mit
Null sein müssen.

Ebenso kann man schliessen, dass in den Substitutionen \Go{\Here-e-2-93-4}{(4)}
kein Glied mit $\xi^2$ vorkommen kann, und dass daher diese Substitutionen
die Form haben müssen:
\[\begin{array}{l}
\xi' \equiv m\,\xi\,\eta + a\,\xi + b\,\eta + c\\
\eta' \equiv m'\,\xi\,\eta + a'\,\xi + b'\,\eta + c'
\end{array} \pmod{3}.\]
Wenn man aber diese Substitutionen auf das Tripel $(0,\,0)\,(1,\,1)\,(2,\,2)$
anwendet, und die Summe der entsprechenden $\xi'$ und $\eta'$ gleich
Null setzt, so folgt, dass $m = m' = 0$ sein muss, und dass also
jede Permutation der Gruppe $P$ in der Form
\Weq{e-2-93-6}{6}{\begin{array}{l}
\xi' \equiv a\,\xi + b\,\eta + c\\
\eta' \equiv a'\,\xi + b'\,\eta + c'
\end{array} \pmod{3}}
enthalten sein muss, wie behauptet war.

2. \emph{Umgekehrt gehen durch jede lineare Substitution
von der Form \Go{\Here-e-2-93-6}{(6)} drei Grössen $(\xi, \eta)$ eines Tripels
in drei $(\xi', \eta')$ über, die gleichfalls ein Tripel
bilden.}

Denn aus \Go{\Here-e-2-93-6}{(6)} folgt für irgend drei Zahlenpaare $(\xi_1, \eta_1)$,
$(\xi_2, \eta_2), (\xi_3, \eta_3)$:
\Weq{e-2-93-7}{7}{\begin{array}{l}
\xi_1' + \xi_2' + \xi_3' \equiv a\,(\xi_1 + \xi_2 + \xi_3) + b\,(\eta_1 + \eta_2 + \eta_3)\\
\eta_1' + \eta_2' + \eta_3' \equiv a'\,(\xi_1 + \xi_2 + \xi_3) + b'\,(\eta_1 + \eta_2 + \eta_3)
\end{array} \pmod{3};}
\NFolio{2}{346}also wenn $\xi_1 + \xi_2 + \xi_3$ und $\eta_1 + \eta_2 + \eta_3$ mit Null congruent
ist, so gilt dasselbe von den linken Seiten von \Go{\Here-e-2-93-7}{(7)}.

Nun gehen auch umgekehrt durch jede lineare Substitution der Form \Go{\Here-e-2-93-6}{(6)} immer drei
Grössen ($\xi, \eta$) eines Tripels in ein Tripel über, und daraus lässt sich beweisen,
dass jede Gleichung $9^{\text{ten}}$ Grades, deren Galois'sche Gruppe $P$ in der
vollständigen linearen Congruenzgruppe enthalten ist, eine Tripelgleichung ist, wenn
noch die weitere Bedingung hinzukommt, dass durch die Gruppe $P$ irgend zwei gegebene
Wurzeln in zwei andere gleichfalls beliebig gegebene Wurzeln übergehen, oder, was damit
gleichbedeutend ist, wenn $P$ \emph{zweifach transitiv} ist.

Denn wenn $P$ aus lauter linearen Substitutionen besteht, so reducirt sich $P$ durch
Adjunction zweier beliebiger Wurzeln $x_1 = (\xi_1, \eta_1)$, $x_2 = (\xi_2, \eta_2)$
auf eine Gruppe $P_1$, die nicht nur $x_1, x_2$, sondern auch die dritte Wurzel
$x_3 = (\xi_3, \eta_3)$ des durch $x_1, x_2$ bestimmten Tripels ungeändert lässt, und
folglich gehört $x_3$ dem neuen Rationalitätsbereiche an, und mithin ist $x_3$ rational
durch $x_1, x_2$ ausdrückbar in der Form
\Weq{e-2-93-8}{8}{x_3 = \Theta (x_1, x_2).}
Wenn nun die Gruppe $P$ zweifach transitiv ist, so giebt es eine Permutation in $P$,
durch die $x_1, x_2$ in zwei beliebige andere Wurzeln $y_1, y_2$ übergehen, und durch
die folglich auch $x_3$ in die dritte Wurzel des Tripels $y_1, y_2, y_3$ übergeht, und
diese Permutation ist auf \Go{\Here-e-2-93-8}{(8)} anwendbar. Also ist auch
\[y_3 = \Theta (y_1, y_2).\]
Wir sprechen dies als Satz aus:

3. \emph{Jede Gleichung $9^{\text{ten}}$ Grades, deren Gruppe linear
und zweifach transitiv ist, ist eine Tripelgleichung.}

Durch die Permutationen einer zweifach transitiven linearen Gruppe kann jedes Tripel
in jedes andere, und zwar in beliebiger Anordnung, übergeführt werden.

Die Voraussetzung der zweifachen Transitivität kann auch so ausgedrückt werden, dass
alle die Permutationen aus $P$, die eine Wurzel ungeändert lassen, die übrigen noch
transitiv mit einander verbinden. Bezeichnen wir mit $P_0$ die in $P$ enthaltene
Gruppe, durch deren Permutationen eine der Wurzeln $x_0$ ungeändert bleibt, so muss
$P_0$ in Bezug auf die anderen Wurzeln noch transitiv sein. Ist aber die Gruppe $P$
nur einfach transitiv,
\NFolio{2}{347}so ist $P_0$ nicht mehr transitiv, d.\,h. nach Adjunction von $x_0$
zerfällt die Gleichung für die übrigen acht Wurzeln in mehrere Factoren. Wenn die
Gruppe $P$ überhaupt transitiv ist, so kann hierbei $x_0$ jede beliebige der Wurzeln
sein; denn wenn $\pi$ eine Permutation von $P$ ist, durch die $x_0$ in $x_1$ übergeht,
so bleibt durch $P_1 = \pi^{-1} P_0 \pi$ die Wurzel $x_1$ ungeändert, und wenn $P_0$
für acht Wurzeln intransitiv ist, so muss auch $P_1$ für acht Wurzeln intransitiv sein,
da sich die Permutationen von $P_1$ von denen von $P_0$ nur durch die Bezeichnung der
Wurzeln unterscheiden (Bd.~I, \Go{\Here-s-1-154}{\S.\,154}, 6.).

Die einfach transitiven unter den linearen Gruppen haben einen specielleren Charakter
als die Gruppe der Tripelgleichungen.

Wir haben im \Go{\Here-s-2-78}{\S.\,78} eine Zerlegung der allgemeinen linearen Congruenzgruppe für den
Modul 3 kennen gelernt, an der wir diese Verhältnisse übersehen können.

Die Abel'sche Gruppe $Q$, die aus den Substitutionen
\Weq{e-2-93-9}{9}{\xi' \equiv \xi + \alpha, \quad \eta' \equiv \eta + \beta \pmod{3}}
besteht, ist gewiss nur einfach transitiv; denn wenn eine Wurzel durch \Go{\Here-e-2-93-9}{(9)} ungeändert
bleiben soll, so muss $\alpha \equiv 0$, $\beta \equiv 0$ sein und alle Wurzeln bleiben
ungeändert. Jede Wurzel ist rational durch jede andere ausdrückbar.

Suchen wir nun in der Gruppe $P$ die Gruppe $P_0$ der Substitutionen auf, durch die
$(0,0)$ ungeändert bleibt, so enthält $P_0$ nur homogene Substitutionen und ist also
der grösste gemeinschaftliche Theiler von $P$ und der homogenen Congruenzgruppe $S$,
und es ist $P = P_0 Q$.

Bilden wir für $S$ die Compositionsreihe (\Go{\Here-s-2-78}{\S.\,78}):
\[S,\ S_1,\ S_2,\ S_3,\ S_4,\]
so ist $S_4 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}$,
und durch $S_4$ gehen die Wurzeln $(1,1)$, $(2,2)$ nur in einander über. Durch $S_4 Q$
kann das Tripel $(0,0)$ $(1,1)$ $(2,2)$ zwar jede Anordnung seiner Wurzeln erfahren.
Es kann aber nur noch in die beiden anderen Tripel $(1,0)$ $(2,1)$ $(0,2)$;
$(0,1)$ $(1,2)$ $(2,0)$ übergehen. $S_4 Q$ ist also nur \emph{einfach transitiv} und
ist überdies \emph{imprimitiv}.

Durch die Gruppe $S_3$, die aus $S_4$ durch Hinzunahme der
Substitution
\[\begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix}\]
\NFolio{2}{348}entsteht, kann $(1,1)$, $(2,2)$ noch in $(0,2)$, $(0,1)$, aber nicht in
$(2,0)$, $(1,0)$ oder in $(1,2)$, $(2,1)$ übergehen. Also ist auch die Gruppe $S_3 Q$ noch nicht
zweifach transitiv, wohl aber ist sie primitiv. Nehmen wir aber, um $S_2$
zu bilden, noch die Substitution
\[\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
hinzu, so geht $(1,1)$, $(2,2)$ in $(0,2)$, $(0,1)$ und in $(1,2)$, $(2,1)$ und
$(2,0)$, $(1,0)$ über. Also ist die Gruppe $S_2 Q$ zweifach transitiv und folglich
auch $S_1 Q$ und $S Q$. Es fangen also erst bei $S_2 Q$ die Tripelgleichungen an.
Die Gleichungen mit engeren Gruppen sind noch keine eigentlichen Tripelgleichungen.

Wir können noch andere in $S Q$ enthaltene lineare Gruppen bilden, z.\,B. wenn wir
mit $S'$ die cyklische Gruppe $3^{\text{ten}}$ Grades:
\[S' = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix}\]
bezeichnen, die Gruppe $27^{\text{sten}}$ Grades $S' Q = Q S'$. Durch die Gruppe $S'$
geht $(1,1)$ $(2,2)$ in $(1,1)$ $(2,2)$, $(1,2)$ $(2,1)$, $(1,0)$ $(2,0)$ über, während
$(0,1)$ $(0,2)$ nicht daraus entsteht. Also ist auch dies nicht die Gruppe einer
Tripelgleichung.

Hier wäre noch ein Feld weitergehender Untersuchungen über diese speciellen
metacyklischen Gleichungen $9^{\text{ten}}$ Grades und die Darstellung ihrer
Wurzeln nach den Principien von Kronecker (Bd.~I, achtzehnter Abschnitt).

\WSec{2}{94}{Realitätsverhältnisse der Tripelgleichungen.}{Realitätsverhältnisse der Tripelgleichungen.}
Wenn der Rationalitätsbereich reell ist, so können wir über die Realität der Wurzeln
einer Tripelgleichung $9^{\text{ten}}$ Grades einige allgemeine Schlüsse machen.
Wenn in diesem Falle nämlich in einem Tripel zwei reelle Wurzeln vorkommen, so muss,
wie aus der Gleichung $x_3 = \Theta (x_1, x_2)$ folgt, auch die dritte Wurzel reell
sein. Wenn also überhaupt eine imaginäre Wurzel vorhanden ist, so muss in jedem der
vier Tripel, dem diese Wurzel angehört, mindestens noch eine zweite imaginäre Wurzel
vorkommen, und folglich ist die Anzahl der imaginären Wurzeln mindestens gleich 5,
oder, da die Zahl der imaginären Wurzeln
\NFolio{2}{349}gerade sein muss, gleich 6. Zwei reelle oder zwei conjugirt imaginäre Wurzeln
$x_1, x_2$ gehören immer einem Tripel an, dessen dritte Wurzel reell ist; dies
ergiebt sich aus der Gleichung:
\[x_3 = \Theta (x_1, x_2) = \Theta (x_2, x_1).\]

Wir wollen demnach ein Tripel, was zwei reelle oder zwei conjugirt imaginäre Wurzeln
enthält, ein \emph{reelles Tripel} nennen. Wenn in einem Tripel irgend imaginäre
Wurzeln vorkommen, so bilden auch die conjugirt imaginären Wurzeln ein Tripel, und
zwei solche Tripel sollen \emph{conjugirt imaginäre} Tripel heissen.

Es giebt dann drei Möglichkeiten:

1. \emph{Lauter reelle Wurzeln.}

2. \emph{Eine reelle und acht imaginäre Wurzeln.}

In diesem Falle müssen die vier Paare conjugirt imaginärer Wurzeln vier Tripel
bestimmen, die alle dieselbe reelle Wurzel als dritte enthalten. Bezeichnen wir
diese reelle Wurzel mit $(0,0)$, so müssen
\[(1,2)\ (2,1),\quad (1,1)\ (2,2),\quad (1,0)\ (2,0),\quad (0,1)\ (0,2)\]
die vier Paare conjugirter Wurzeln sein.

3. \emph{Drei reelle und sechs imaginäre Wurzeln.}

Die drei reellen Wurzeln müssen hier ein Tripel bilden. Nehmen wir für die reellen
Wurzeln
\Weq{e-2-94-1}{1}{(0,0)\ (1,1)\ (2,2),}
so können in den beiden Reihen
\Weq{}{2}{\begin{aligned} &(1,2)\ (0,2)\ (1,0) \\ &(2,1)\ (2,0)\ (0,1) \end{aligned}\Sic{2x270}}
conjugirt imaginäre Wurzeln nicht in derselben Reihe vorkommen, weil sonst die
dritte Wurzel der betreffenden Reihe reell wäre.

Es ist zu zeigen, dass die durch die conjugirten Paare bestimmten drei reellen
Tripel zusammen alle drei reellen Punkte enthalten müssen.

Nehmen wir nämlich an, unter den drei Tripeln
\[(0,0)\ (1,2)\ (2,1),\quad (0,0)\ (2,0)\ (1,0),\quad (0,0)\ (0,1)\ (0,2)\]
kommen zwei reelle vor, so muss auch das dritte reell sein, d.\,h. es müssen
\[(1,2)\ (2,1),\quad (2,0)\ (1,0),\quad (0,1)\ (0,2)\]
\NFolio{2}{350}conjugirte Paare sein. Dann aber bilden die drei Wurzeln $(1,1)$ $(2,0)$ $(0,2)$ ein Tripel, deren conjugirte $(1,1)$ $(1,0)$ $(0,1)$ kein Tripel bilden, was unmöglich ist. Jede der drei reellen Wurzeln $(0,0)$, $(1,1)$, $(2,2)$ kommt also ausser in \Go{\Here-e-2-94-1}{(1)} noch in einem und nur in einem reellen Tripel vor, dessen beide anderen Wurzeln conjugirt imaginär sind, und der dritte Fall führt also zu der Anordnung der reellen und imaginären Wurzeln, die wir bei den Wendepunkten der Curve dritter Ordnung kennen gelernt haben.

Dass aber auch die Fälle 1. und 2. vorkommen können, lehrt folgende Betrachtung: Aus einer allgemeinen Gleichung $9^{\text{ten}}$ Grades erhält man eine Tripelgleichung durch Adjunction einer zu der linearen Gruppe $SQ$ gehörigen Function. Eine solche Function ist z.\,B.:
\[\begin{aligned}
v &= (0,0)(1,1)(2,2) + (0,0)(1,2)(2,1) + (0,0)(1,0)(2,0) \\
&\quad + (0,0)(0,1)(0,2) + (1,1)(1,2)(1,0) + (1,1)(2,1)(0,1) \\
&\quad + (1,1)(0,2)(2,0) + (1,2)(0,1)(2,0) + (2,2)(2,1)(2,0) \\
&\quad + (2,2)(1,2)(0,2) + (2,2)(0,1)(1,0) + (2,1)(0,2)(1,0),
\end{aligned}\]
und diese Function ist reell in den Fällen 1., 2., 3. Also ist auch der erweiterte Rationalitätsbereich, in dem unsere Gleichung eine Tripelgleichung ist, reell.

\UnitStart{c-2-12}{2}{Abschnitt 12. Die Doppeltangenten einer Curve vierter Ordnung.}{Band II, Abschnitt 12}
\NextFolio{2}{351}\ChapterHead{Zwölfter Abschnitt.}{Die Doppeltangenten einer Curve vierter Ordnung.}
\WSec{2}{95}{Anzahl der Doppeltangenten einer Curve vierter Ordnung.}{Anzahl der Doppeltangenten einer Curve vierter Ordnung.}
Ein geometrisches Problem, das wegen seiner mannigfachen Beziehungen zu anderen Gebieten von besonderer Bedeutung ist, was zugleich in ähnlicher Weise, wie das Problem der Wendepunkte der Curven dritter Ordnung, merkwürdige algebraische Verhältnisse bietet, ist das der Doppeltangenten der Curven vierter Ordnung.

Unter einer \emph{Doppeltangente} einer Curve versteht man, wie schon im \Go{\Here-s-2-86}{\S.\,86} bemerkt ist, eine gerade Linie, die die Curve in zwei verschiedenen Punkten berührt. Bei Curven von niedrigerer als der vierten Ordnung können Doppeltangenten nicht auftreten.

Bei den Curven vierter Ordnung hat eine Doppeltangente ausser den Berührungspunkten keinen Punkt mit der Curve gemein. In besonderen Fällen können die beiden Berührungspunkte auch zusammenfallen. Dann haben wir Linien mit vierpunktiger Berührung.

Die Bestimmung der Doppeltangenten wird als algebraisches Problem von einer gewissen algebraischen Gleichung abhängen, deren Grad gleich der Anzahl der Doppeltangenten ist, und die erste Frage ist die nach dem Grade dieser Gleichung, also nach der Anzahl der Doppeltangenten. Wir beschränken uns hier auf die Betrachtung von Curven vierter Ordnung, obwohl der Weg, den wir gehen, auch auf Curven höherer Ordnung anwendbar
\NFolio{2}{352}ist. Wir setzen auch voraus, dass die Curve vierter Ordnung frei von singulären Punkten sei\footnote{Jacobi, „Ueber die Anzahl der Doppeltangenten ebener algebraischer Curven“, Crelle's Journal, Bd.~40 (1850). Clebsch, „Bemerkung zu Jacobi's Beweis für die Anzahl der Doppeltangenten“, ebend., Bd.~63 (1864). Aus der ziemlich umfassenden Literatur über die Theorie der Doppeltangenten einer Curve vierter Ordnung sind die folgenden Schriften hervorzuheben. Zunächst mehrere Arbeiten von Hesse in Crelle's Journal, Bd.~41, 49, 52. Ferner Steiner, Eigenschaften der Curven vierter Ordnung rücksichtlich ihrer Doppeltangenten, Crelle's Journal, Bd.~49. Aronhold, Monatsber. d. Berl. Akademie 1864. Geiser, „Ueber die Doppeltangenten einer ebenen Curve $4^{\text{ten}}$ Grades“, Math. Annalen, Bd.~1 (1868). Cayley, Crelle's Journal, Bd.~68 (1868). Auch das oben citirte Werk von Salmon ist hier hervorzuheben. In neuerer Zeit wurde die Theorie der Doppeltangenten im Zusammenhange mit der Theorie der Abel'schen Functionen weiter ausgebildet. Riemann, Gesammelte mathematische Werke (2.\,Aufl., 1892) XXXI, aus dem Nachlass. Weber, Theorie der Abel'schen Functionen vom Geschlecht 3, Berlin 1876. Frobenius, Crelle's Journal, Bd.~99 u.\,103. Die algebraische Seite der Frage ist in zwei Abhandlungen: Nöther, Math. Annalen, Bd.~15 und Weber, ebend., Bd.~23 behandelt.}. Es möge jetzt $f(x_1, x_2, x_3)$ oder kürzer $f(x)$ eine ternäre Form $4^{\text{ten}}$ Grades sein, die, gleich Null gesetzt, eine Curve vierter Ordnung ohne singulären Punkt darstellt, die wir die Curve $f$ nennen.

Setzen wir in dieser Gleichung
\Weq{}{1}{f(x_1, x_2, x_3) = 0}
an Stelle der Variablen $x_1, x_2, x_3$ Ausdrücke von der Form
\[x_1+t y_1, \quad x_2+t y_2, \quad x_3+t y_3,\]
so ergiebt sich eine Gleichung $4^{\text{ten}}$ Grades in Bezug auf $t$:
\Weq{e-2-95-2}{2}{f(x+ty) = 0,}
deren Wurzeln, wenn $(x)$ und $(y)$ zwei feste Punkte sind, in $x+ty$ eingesetzt, die Coordinaten der Schnittpunkte der Verbindungslinie der Punkte $(x), (y)$, die wir als die Linie $(x,y)$ bezeichnen wollen, mit der Curve $f$ geben.

Es werde nun die Function $f(x+ty)$ nach Potenzen von $t$ geordnet. Dies giebt (nach Bd.~I, \Go{\Here-s-1-60}{\S.\,60}):
\Weq{e-2-95-3}{3}{f(x+yt) = P_0(x,y)+4tP_1(x,y)+6t^2P_2(x,y)+4t^3P_3(x,y)+t^4P_4(x,y),}
worin die $P_\nu(x,y)$ die Polaren von $f(x)$ sind, also homogene
\NFolio{2}{353}Functionen $\nu^{\text{ter}}$ Ordnung in Bezug auf $y$, und $(4-\nu)^{\text{ter}}$ Ordnung in Bezug auf $x$. Es ist nämlich
\Weq{}{4}{\begin{aligned}
P_0(x,y) &= f(x) \\
P_1(x,y) &= \tfrac{1}{4}\sum\limits^{i} y_i f'(x_i) \\
P_2(x,y) &= \tfrac{1}{12}\sum y_i y_k f''(x_i x_k) \\
P_3(x,y) &= \tfrac{1}{4}\sum\limits^{i} x_i f'(y_i) \\
P_4(x,y) &= f(y).
\end{aligned}}

Wenn $x$ auf der Curve $f$ liegt, so wird $P_0=0$, und eine Wurzel der Gleichung \Go{\Here-e-2-95-2}{(2)} verschwindet. Nehmen wir ausserdem noch $(y)$ auf der Tangente im Punkte $(x)$ an, so ist auch $P_1(x,y)=0$, und es verschwinden zwei Wurzeln von \Go{\Here-e-2-95-2}{(2)}. Die beiden übrigen werden nach \Go{\Here-e-2-95-3}{(3)} durch die quadratische Gleichung
\Weq{e-2-95-5}{5}{6P_2+4tP_3+t^2P_4=0}
bestimmt. Wenn diese Gleichung zwei gleiche Wurzeln hat, so wird die Linie $(x,y)$ noch einen zweiten Berührungspunkt mit der Curve $f$ haben, d.\,h. sie wird Doppeltangente sein. Die Bedingung hierfür ist aber die, dass die Discriminante der Gleichung \Go{\Here-e-2-95-5}{(5)} verschwindet, oder dass
\Weq{e-2-95-6}{6}{R(x,y) = 2P_3^2 - 3P_4P_2}
gleich Null sei. Hierin ist $R(x,y)$ eine in Bezug auf jedes der beiden Systeme $(x)$ und $(y)$ homogene Function, und zwar für die $x$ vom $2^{\text{ten}}$, für die $y$ vom $6^{\text{ten}}$ Grade. Es ist aber noch zu bemerken, dass die Gleichung $R=0$ auch dann erfüllt ist, wenn $(x)$ ein beliebiger Punkt der Curve ist, und $(y)$ mit $(x)$ zusammenfällt, weil dann
\[P_2(x,x)=P_3(x,x)=P_4(x,x)=f(x)=0\]
wird. Sonst aber wird $R$ nur dann verschwinden, wenn die Linie $(x,y)$ eine Doppeltangente ist. Wir stellen also den Satz auf:

1. \emph{Die Gleichung $R(x,y)=0$ ist, wenn $(x)$ ein Punkt der Curve $f$ und $(y)$ ein von $(x)$ verschiedener Punkt der Tangente in $(x)$ ist, die nothwendige und hinreichende Bedingung dafür, dass $(x)$ ein Berührungspunkt einer Doppeltangente sei.}

Es kommt nun darauf an, aus dieser Bedingung eine andere herzuleiten, die nur die $x$ allein enthält, und die für keine
\NFolio{2}{354}anderen Punkte als die Berührungspunkte der Doppeltangenten
befriedigt ist.

Die Variablen $y$ genügen der Tangentengleichung
\Weq{e-2-95-7}{7}{y_1 f'(x_1) + y_2 f'(x_2) + y_3 f'(x_3) = 0.}

Bezeichnen wir mit $b_1, b_2, b_3$ irgend drei willkürliche Constanten, und setzen
\Weq{}{8}{b_x = b_1 x_1 + b_2 x_2 + b_3 x_3,}
so dass $b_x = 0$ die Gleichung einer willkürlichen geraden Linie ist, so können wir zu \Go{\Here-e-2-95-7}{(7)} noch die Gleichung
\Weq{}{9}{b_1 y_1 + b_2 y_2 + b_3 y_3 = 0}
hinzunehmen, also $(y)$ als den Schnittpunkt der Tangente in $(x)$ mit der beliebigen geraden Linie $b_x$ auffassen. Dann erhalten wir
\Weq{e-2-95-10}{10}{\begin{aligned}
y_1 &= b_2 f'(x_3) - b_3 f'(x_2),\\
y_2 &= b_3 f'(x_1) - b_1 f'(x_3),\\
y_3 &= b_1 f'(x_2) - b_2 f'(x_1),
\end{aligned}}
und hierdurch ist die Bedingung \Go{\Here-e-2-95-7}{(7)} identisch befriedigt. Durch diese Substitution geht $R(x,y)$ in eine homogene Function $20^{\text{sten}}$ Grades der $x$ und $6^{\text{ten}}$ Grades der $b$ über, die wir mit $D(x,b)$ bezeichnen wollen. Diese Function $D(x,b)$ verschwindet aber ausser in den Berührungspunkten der Doppeltangenten noch in den vier Schnittpunkten der Geraden $b_x$ mit der Curve $f$. Diese Bedingung muss nun noch so umgeformt werden, dass sie von den $b$ unabhängig wird.

Gehen wir von dem Punkte $(y)$ zu einem beliebigen anderen Punkte der Tangente über, so können wir dies dadurch erreichen, dass wir $y$ durch $\mu x + \lambda y$ ersetzen, worin $\lambda, \mu$ zwei willkürliche Parameter bedeuten. Dadurch geht $f(x+ty)$ in
\[f[(1+\mu t)x + \lambda t y] = (1+\mu t)^4 f\left(x + \frac{\lambda t}{1+\mu t}\, y\right)\]
über, und die Entwickelung \Go{\Here-e-2-95-3}{(3)} ergiebt, wenn wir
\[P_0(x,y),\ P_1(x,y),\ P_1(x,\mu x + \lambda y)\]
gleich Null setzen:
\[\begin{aligned}
&6t^2(1+\mu t)^2\lambda^2 P_2(x,y) + 4t^3(1+\mu t)\lambda^3 P_3(x,y) + t^4\lambda^4 P_4(x,y)\\
&= 6t^2 P_2(x,\mu x + \lambda y) + 4t^3 P_3(x,\mu x + \lambda y) + t^4 P_4(x,\mu x + \lambda y),
\end{aligned}\]
\NFolio{2}{355}also, wenn wir beiderseits nach Potenzen von $t$ ordnen:
\[\begin{aligned}
P_2(x,\mu x + \lambda y) &= \lambda^2 P_2(x,y)\\
P_3(x,\mu x + \lambda y) &= 3\lambda^2\mu\, P_2(x,y) + \lambda^3 P_3(x,y)\\
P_4(x,\mu x + \lambda y) &= 6\lambda^2\mu^2 P_2(x,y) + 4\lambda^3\mu\, P_3(x,y) + \lambda^4 P_4(x,y),
\end{aligned}\]
und hieraus erhält man nach \Go{\Here-e-2-95-6}{(6)}
\Weq{e-2-95-11}{11}{R(x,\mu x+\lambda y) = \lambda^6 R(x,y).}

Diese Formel gilt aber nicht identisch, sondern nur unter der Voraussetzung, dass $(x)$ ein Punkt der Curve sei, also dass $f(x) = 0$ ist.

Der Punkt $(\mu x+\lambda y)$ kann ein ganz beliebiger Punkt der Tangente in $(x)$ sein, und daher können wir, wenn $a_1, a_2, a_3$ drei willkürliche Grössen sind, über $\mu, \lambda$ so verfügen, dass
\Weq{e-2-95-12}{12}{\begin{aligned}
\mu x_1 + \lambda y_1 &= a_2 f'(x_3) - a_3 f'(x_2)\\
\mu x_2 + \lambda y_2 &= a_3 f'(x_1) - a_1 f'(x_3)\\
\mu x_3 + \lambda y_3 &= a_1 f'(x_2) - a_2 f'(x_1)
\end{aligned}}
wird. Dann ist $(\mu x+\lambda y)$ der Schnittpunkt der Tangente mit der Geraden $a_x = 0$, wenn
\Weq{}{13}{a_x = a_1 x_1 + a_2 x_2 + a_3 x_3}
gesetzt ist. Dadurch geht $R(x,\mu x+\lambda y)$ in $D(x,a)$ über.

Um nun $\lambda$ und $\mu$ zu bestimmen, multipliciren wir die Gleichungen \Go{\Here-e-2-95-10}{(10)} und \Go{\Here-e-2-95-12}{(12)} mit $a_1, a_2, a_3$, sodann \Go{\Here-e-2-95-12}{(12)} mit $b_1, b_2, b_3$ und addiren jedesmal. Dadurch erhalten wir mit Rücksicht auf $b_y = 0$:
\[\begin{aligned}
a_y &= -\mu b_x = \sum \pm a_1 b_2 f'(x_3)\\
\mu a_x + \lambda a_y &= 0,
\end{aligned}\]
und daraus
\[\lambda b_x = a_x.\]

Hiernach lässt sich die Gleichung \Go{\Here-e-2-95-11}{(11)} so darstellen:
\Weq{e-2-95-14}{14}{\frac{D(x,a)}{a_x^6} = \frac{D(x,b)}{b_x^6},}
und zeigt in dieser Form, dass der Quotient $D(x,a) : a_x^6$ von den willkürlichen Grössen $a$ unabhängig ist. Die Gleichung \Go{\Here-e-2-95-14}{(14)} ist aber keine Identität, sondern sie ist nur befriedigt, so lange $f(x) = 0$ ist. Wir können aber eine Identität daraus herleiten, wenn wir annehmen, dass $f(x)$ irreducibel sei (oder wenigstens keinen mehrfach zählenden Factor enthält). Es ist nämlich die Form $26^{\text{sten}}$ Grades
\[b_x^6\, D(x,a) - a_x^6\, D(x,b)\]
\NFolio{2}{356}gleich Null für alle der Gleichung $f(x)=0$ genügenden Werthe von $(x)$, und folglich muss sie durch $f(x)$ theilbar sein. Wir können also, wenn wir mit $\Phi(x,a,b)$ eine Form $22^{\text{sten}}$ Grades bezeichnen, setzen:
\Weq{e-2-95-15}{15}{b_x^6\, D(x,a) - a_x^6\, D(x,b) = f(x)\, \Phi(x,a,b).}

Denken wir uns in \Go{\Here-e-2-95-15}{(15)} für einen Augenblick ein neues Coordinatensystem eingeführt, in dem die Linien $a_x, b_x$ zwei Axen sind, von denen wir voraussetzen, dass sie sich nicht auf der Curve $f$ schneiden, so folgt aus der Vergleichung der rechten und linken Seite der identischen Gleichung \Go{\Here-e-2-95-15}{(15)}, dass in $\Phi$ kein Glied vorkommen kann, was nicht entweder mit $a_x^6$ oder mit $b_x^6$ multiplicirt ist, und folglich hat $\Phi(x)$ die Form
\[\Phi(x,a,b) = a_x^6\, \Phi_2(x) - b_x^6\, \Phi_1(x),\]
worin $\Phi_1, \Phi_2$ Formen $16^{\text{ter}}$ Ordnung sind. Demnach erhält die identische Gleichung \Go{\Here-e-2-95-15}{(15)} die Form
\[b_x^6\,[D(x,a) + f(x)\,\Phi_1(x)] = a_x^6\,[D(x,b) + f(x)\,\Phi_2(x)],\]
und sie zeigt, dass $D(x,a) + f(x)\,\Phi_1(x)$ durch $a_x^6$ theilbar ist. Es existirt also eine Form $14^{\text{ten}}$ Grades $\chi(x,a,b)$, so dass
\Weq{e-2-95-16}{16}{\frac{D(x,a)}{a_x^6} = \chi(x,a,b) - f(x)\,\frac{\Phi_1(x,a,b)}{a_x^6}.}

Setzen wir hierin für die $a$ und $b$ irgend specielle, z.\,B. rationale Werthe $c, d$, und bezeichnen $\chi(x,c,d)$, was dann nur noch von $x$ und von den Coëfficienten der Form $f(x)$ abhängig ist, mit $\chi(x)$, so folgt:
\[\frac{D(x,c)}{c_x^6} = \chi(x) - f(x)\,\frac{\Phi_1(x,c,d)}{c_x^6},\]
und wenn wir dies von \Go{\Here-e-2-95-16}{(16)} subtrahiren und die Relation \Go{\Here-e-2-95-15}{(15)} für $b=c$ benutzen:
\Weq{}{17}{\chi(x,a,b) - \chi(x) = f(x)\,\Psi(x),}
worin $\Psi(x)$ eine Function ist, die jedenfalls keinen anderen Nenner enthalten kann, als ein Product von Potenzen von $a_x$ und $c_x$. Da aber $f(x)$ nicht durch $a_x$ und $c_x$ theilbar ist, so muss $\Psi(x)$ eine ganze Function sein, und \Go{\Here-e-2-95-16}{(16)} ergiebt, wenn wir mit $\Theta(x)$ eine neue Form von $x$ (vom Grade 16) bezeichnen:
\Weq{}{18}{\frac{D(x,a) - f(x)\,\Theta(x)}{a_x^6} = \chi(x).}

\NFolio{2}{357}Diese Gleichung zeigt aber, dass die Curve $14^{\text{ten}}$ Grades:
\Weq{}{19}{\chi(x) = 0,}
die von den $a$ gänzlich unabhängig ist, durch die Berührungspunkte der Doppeltangenten, aber durch keinen anderen Punkt der Curve $f(x)$ hindurchgeht.

Die Function $\chi(x)$ ist rational von den Coëfficienten der Gleichung $f(x)$ abhängig. Es giebt unendlich viele verschiedene solcher Curven, unter denen sich auch Covarianten von $f(x)$ finden. Man kann sie, wie Hesse nachgewiesen hat, in einfacher Weise durch Determinanten ausdrücken.

Hier ziehen wir daraus den Schluss:

2. \emph{Eine Curve vierter Ordnung ohne singulären Punkt hat 28 Doppeltangenten.}

Einem Bedenken gegen diesen Schluss ist aber noch zu begegnen. Es wäre denkbar, dass die Curve $\chi$ die Curve $f$ berührt, oder dass die Curve $f$ durch singuläre Punkte der Curve $\chi$ hindurchgeht. Dann würde sich die Anzahl der Schnittpunkte und möglicherweise auch die Anzahl der Doppeltangenten vermindern, so dass unsere Schlussweise eigentlich nur lehrt, dass eine Curve vierter Ordnung nicht mehr als 28 Doppeltangenten haben kann. Dies Bedenken wird sich aber durch die folgenden Betrachtungen von selbst dadurch erledigen, dass wir Formen der Curvengleichung kennen lernen werden, bei denen die Existenz von 28 verschiedenen Doppeltangenten ersichtlich ist.

\WSec{2}{96}{Die Steiner'schen Complexe.}{Die Steiner’schen Complexe.}
Wenn $x_1 = 0$ die Gleichung irgend einer Doppeltangente der Curve vierter Ordnung $f = 0$ ist, die wir kurz die Doppeltangente $x_1$ nennen, so muss, wenn man $x_1 = 0$ setzt, $f$ in ein Quadrat übergehen. Daraus ergiebt sich, dass $f$ von der Form sein muss:
\Weq{e-2-96-1}{1}{f = x_1 V - u^2,}
worin $V$ eine cubische, $u$ eine quadratische Form ist. Der Function $f$ kann aber auf dreifach unendlich viele Arten die Gestalt \Go{\Here-e-2-96-1}{(1)} gegeben werden. Denn bedeutet $p$ eine beliebige
\NFolio{2}{358}lineare Function, die drei willkürliche Constanten enthält, so
folgt aus \Go{\Here-e-2-96-1}{(1)}:
\[f = x_1 (V + 2pu + x_1p^2) - (u + px_1)^2,\]
was wieder von der Form \Go{\Here-e-2-96-1}{(1)} ist.

Ist nun $y_1 = 0$ die Gleichung einer zweiten von $x_1$ verschiedenen Doppeltangente, so können wir die Constanten in $p$ (und zwar noch auf unendlich viele verschiedene Arten) so wählen, dass der Kegelschnitt $u + px_1 = 0$ durch die beiden Berührungspunkte von $y_1$ geht, und wir können daher annehmen, dass schon in der Form \Go{\Here-e-2-96-1}{(1)} die Function $u$ so gewählt sei. Dann muss in denselben Punkten auch die cubische Form $V$ verschwinden.

Aber noch mehr: Da die Linie $y_1 = 0$ Doppeltangente sein soll, so muss, wenn wir $x_1, y_1$ und irgend eine dritte davon unabhängige lineare Function $z$ als Variable einführen, in den Berührungspunkten
\[f'(x_1) = 0, \quad f'(z) = 0\]
sein, und daraus folgt nach \Go{\Here-e-2-96-1}{(1)}:
\[V'(x_1) = 0, \quad V'(z) = 0,\]
d.\,h. die Curve dritter Ordnung $V = 0$ wird von der Linie $y_1 = 0$ in den Berührungspunkten mit $f$ berührt, und dies ist nur möglich, wenn $V$ zerfällt und die Function $y_1$ als Theiler enthält. Hiernach erhalten wir eine neue Gestalt der Function $f$:
\Weq{e-2-96-2}{2}{f = x_1 y_1 v - u^2,}
worin $u, v$ Functionen zweiten Grades sind.

Sind $x_1, y_1$ irgend beliebige lineare, $u, v$ quadratische Formen von drei Variablen, so stellt die durch \Go{\Here-e-2-96-2}{(2)} bestimmte Function $f$, gleich Null gesetzt, eine Curve vierter Ordnung dar, von der $x_1$ und $y_1$ zwei Doppeltangenten sind.

Sind umgekehrt $x_1$ und $y_1$ zwei beliebige Doppeltangenten einer Curve vierter Ordnung $f = 0$, so kann $f$ auf die Form \Go{\Here-e-2-96-2}{(2)} gebracht werden.

Denken wir uns die Coëfficienten von $x_1$ und $y_1$ als variabel, und lassen diese Grössen so variiren, dass $x_1$ und $y_1$ sich auf der Curve $f$ schneiden, so wird ein Doppelpunkt eintreten.

Die Doppeltangenten arten aus in zwei von dem Doppelpunkte auslaufende Tangenten.

\NFolio{2}{359}Fallen die Doppeltangenten in eine Linie zusammen, so treten zwei Doppelpunkte auf.
Dagegen können sehr wohl, ohne dass singuläre Punkte entstehen, die beiden Berührungspunkte einer Doppeltangente zusammenfallen, und so die Doppeltangente in eine vierpunktig berührende Tangente übergehen. Dies tritt ein, wenn die Linie $x_1$ den Kegelschnitt $u$ berührt.

Auch die Form \Go{\Here-e-2-96-2}{(2)} ist noch mit Beibehaltung von $x_1, y_1$ auf unendlich viele Arten herzustellen.

Nehmen wir, um dies einzusehen, an, es sei
\[f = x_1 y_1 v - u^2 = x_1 y_1 v_1 - u_1^2,\]
so folgt die identische Gleichung:
\Weq{e-2-96-3}{3}{x_1 y_1 (v - v_1) = (u - u_1)(u + u_1).}

Wenn nun $u - u_1$ durch $x_1$, $u + u_1$ durch $y_1$ theilbar wäre, so würde im Schnittpunkte von $x_1$ und $y_1$ auch $u$ und folglich $f$ verschwinden. Dieser Schnittpunkt würde auf der Curve $f$ liegen, was, so lange die Curve keinen singulären Punkt hat, nicht möglich ist. Es muss also einer der beiden Factoren $u - u_1$, $u + u_1$ in \Go{\Here-e-2-96-3}{(3)} durch $x_1 y_1$ theilbar sein. Da das Vorzeichen von $u_1$ noch nicht bestimmt ist, so können wir annehmen, es sei $u - u_1$ durch $x_1 y_1$ theilbar, und also bis auf einen constanten Factor mit $x_1 y_1$ identisch. Es wird dann, wenn $\lambda$ ein solcher Factor ist,
\[u_1 = u + \lambda x_1 y_1,\]
und die Function $f$ erhält die Form:
\Weq{e-2-96-4}{4}{f = x_1 y_1 (v + 2\lambda u + \lambda^2 x_1 y_1) - (u + \lambda x_1 y_1)^2.}

Umgekehrt sind für jedes beliebige $\lambda$ die Formeln \Go{\Here-e-2-96-2}{(2)} und \Go{\Here-e-2-96-4}{(4)} mit einander identisch.

Wenn wir nun $\lambda$ so bestimmen können, dass die quadratische Function $v + 2\lambda u + \lambda^2 x_1 y_1$ in zwei lineare Factoren zerfällt, so erhält, wenn wir $u + \lambda x_1 y_1 = u_1$ setzen, $f$ nach \Go{\Here-e-2-96-4}{(4)} die Gestalt
\Weq{e-2-96-5}{5}{f = x_1 y_1 x_2 y_2 - u_1^2,}
und diese Form zeigt, dass $x_2, y_2$ \emph{zwei weitere Doppeltangenten sind}, und dass die acht Berührungspunkte der Doppeltangenten $x_1, y_1, x_2, y_2$ auf einem Kegelschnitte $u_1 = 0$ liegen.

\NFolio{2}{360}Nun ist die nothwendige und hinreichende Bedingung dafür, dass eine ternäre quadratische Form in zwei lineare Factoren zerfalle, die, dass die Determinante der quadratischen Form verschwinde (Bd.~I, \Go{\Here-s-1-56}{\S.\,56}).

Drücken wir die Formen $u, v$ durch $x_1, y_1$ und irgend eine dritte Variable $y$ aus, und bezeichnen die Coëfficienten in $v$ und $u$ mit $a_{ik}, b_{ik}$, so dass $2a_{23}, 2b_{23}$ die Coëfficienten von $x_1 y_1$ werden, so erhalten wir die Bedingung für das Zerfallen von $v + 2\lambda u + \lambda^2 x_1 y_1$ in der Form:
\Weq{e-2-96-6}{6}{\begin{vmatrix} a_{11}+2\lambda b_{11}, & a_{12}+2\lambda b_{12}, & a_{13}+2\lambda b_{13} \\ a_{21}+2\lambda b_{21}, & a_{22}+2\lambda b_{22}, & a_{23}+2\lambda b_{23}+\tfrac{1}{2}\lambda^2 \\ a_{31}+2\lambda b_{31}, & a_{32}+2\lambda b_{32}+\tfrac{1}{2}\lambda^2, & a_{33}+2\lambda b_{33} \end{vmatrix} = 0,}
und dies ist eine Gleichung $5^{\text{ten}}$ Grades in Bezug auf $\lambda$, die uns also fünf Zerlegungen giebt:
\[x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6.\]

Ueber die Coëfficienten in $f$ lässt sich, wie \Go{\Here-e-2-96-6}{(6)} zeigt, so verfügen, dass alle die so bestimmten Functionen $x_i y_i$ von einander verschieden sind, und daraus folgt, wie oben gezeigt, dass sie verschieden bleiben, so lange die Curve $f$ keine singulären Punkte hat. Es gilt also der folgende Satz:

1. \emph{Zu jedem Paare von Doppeltangenten $x_1 y_1$ gehören fünf weitere Paare $x_i y_i$ von der Art, dass die acht Berührungspunkte von $x_1 y_1 x_i y_i$ auf einem Kegelschnitte liegen.}

Die sechs Paare von Doppeltangenten, die auf diese Weise bestimmt sind:
\[x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\]
wollen wir einen \Example{147}\emph{Steiner'schen Complex} nennen\footnote{Es ist dafür bisher gewöhnlich der Ausdruck \emph{Steiner'sche Gruppe} gebraucht. Da aber das Wort „Gruppe“ in der Algebra eine ganz bestimmte andere Bedeutung hat, so ziehen wir es vor, diesen Ausdruck hier zu vermeiden.}.

Betrachten wir die Paare $x_1 y_1, x_2 y_2, x_3 y_3$ eines solchen Complexes, und setzen
\[f = x_1 y_1 x_2 y_2 - u_1^2 = x_1 y_1 x_3 y_3 - u_2^2,\]
\NFolio{2}{361}so folgt daraus die Identität
\[x_1 y_1 (x_2 y_2 - x_3 y_3) = (u_1 - u_2)(u_1 + u_2),\]
und daraus wie oben
\[\begin{aligned}
u_1 - u_2 &= h x_1 y_1\\
u_1 + u_2 &= \frac{x_2 y_2 - x_3 y_3}{h},
\end{aligned}\]
worin $h$ eine Constante bedeutet, also
\[2u_1 = h x_1 y_1 + \frac{x_2 y_2 - x_3 y_3}{h},\]
und danach wird
\Weq{e-2-96-7}{7}{4f = 4 x_1 y_1 x_2 y_2 - \left(h x_1 y_1 + \frac{x_2 y_2 - x_3 y_3}{h}\right)^2.}

Dieser Gleichungsform können wir eine elegantere Gestalt geben, wenn wir
\[h x_1,\quad \frac{x_2}{h},\quad \frac{x_3}{h}\]
durch
\[x_1,\quad x_2,\quad x_3\]
ersetzen. Dann bedeuten die neuen $x_1, x_2, x_3$, gleich Null gesetzt, dieselben Linien wie die ursprünglichen, da sich ja beide nur durch einen constanten Factor unterscheiden, und es ergiebt sich aus \Go{\Here-e-2-96-7}{(7)}:
\Weq{e-2-96-8}{8}{\begin{aligned}
-4f &= (x_1 y_1 + x_2 y_2 - x_3 y_3)^2 - 4 x_1 y_1 x_2 y_2\\
&= x_1^2 y_1^2 + x_2^2 y_2^2 + x_3^2 y_3^2\\
&\quad - 2 x_2 y_2 x_3 y_3 - 2 x_1 y_1 x_2 y_2 - 2 x_1 y_1 x_3 y_3,
\end{aligned}}
und die Gleichung $f = 0$ kann auch in der eleganten irrationalen Form
\[x_1 y_1 + x_2 y_2 - x_3 y_3 = -2\sqrt{x_1 y_1 x_2 y_2}\]
oder
\Weq{e-2-96-9}{9}{\sqrt{x_1 y_1} + \sqrt{x_2 y_2} + \sqrt{x_3 y_3} = 0}
dargestellt werden. Aus \Go{\Here-e-2-96-9}{(9)} können wir wieder rückwärts die Form \Go{\Here-e-2-96-8}{(8)} herleiten. Weil aber \Go{\Here-e-2-96-9}{(9)} ganz symmetrisch ist, so können wir die drei Paare vertauschen und erhalten z.\,B. auch
\[4 x_2 y_2 x_3 y_3 = (-x_1 y_1 + x_2 y_2 + x_3 y_3)^2,\]
woraus zu ersehen ist, dass auch die Berührungspunkte von $x_2 y_2 x_3 y_3$ auf einem Kegelschnitte liegen, und dass in dem Complex, den man aus $x_2 y_2$ erhält, nicht nur das Paar $x_1 y_1$, sondern
\NFolio{2}{362}auch das Paar $x_3 y_3$ und folglich alle Paare $x_i y_i$ vorkommen, dass also dieser Complex von dem aus $x_1 y_1$ abgeleiteten überhaupt nicht verschieden ist. Wir haben also den Satz:

2. \emph{Die Paare eines Steiner'schen Complexes haben die Eigenschaft, dass die acht Berührungspunkte von irgend zweien dieser Paare auf einem Kegelschnitte liegen, und dass man immer denselben Complex erhält, von welchem der sechs Paare man ausgehen mag.}

Hieraus ergiebt sich, dass drei Doppeltangenten eines Steiner'schen Complexes, wie $x_1, y_1, x_2$, von denen zwei ein Paar des Complexes bilden, ihre sechs Berührungspunkte auf einem Kegelschnitte haben. Dagegen giebt es wieder Systeme von drei Doppeltangenten (Tripel), deren sechs Berührungspunkte nicht auf einem Kegelschnitte liegen.

Nach einer von Frobenius eingeführten Bezeichnung bilden drei Doppeltangenten, wie $x_1, y_1, x_2$, deren Berührungspunkte auf einem Kegelschnitte liegen, ein \Example{153}\emph{syzygetisches Tripel}. Drei Doppeltangenten, deren sechs Berührungspunkte nicht auf einem Kegelschnitte liegen, bilden ein \emph{azygetisches Tripel}. Entsprechend wollen wir vier Doppeltangenten, deren acht Berührungspunkte auf einem Kegelschnitte liegen, ein \emph{syzygetisches Quadrupel}, und irgend ein System von Doppeltangenten, von denen je drei azygetisch sind, ein \emph{azygetisches System} nennen.

Hier gilt nun der folgende wichtige Satz:

3. \emph{Drei Doppeltangenten, die in einem Steiner'schen Complexe vorkommen, so dass keine zwei von ihnen ein Paar bilden}, wie $x_1, x_2, x_3$, \emph{sind immer azygetisch}.

Der Beweis dieses Satzes ergiebt sich einfach aus der Gleichungsform \Go{\Here-e-2-96-9}{(9)}. Aus ihr ersieht man zunächst, dass die drei Linien $x_1, x_2, x_3$ sich nicht in einem Punkte schneiden; denn ein solcher Schnittpunkt würde auf der Curve $f$ liegen und wäre daher ein singulärer Punkt. Wir können also $x_1, x_2, x_3$ als Coordinaten einführen und demnach
\[\begin{gathered}
y_1 = \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3\\
y_2 = \beta_1 x_1 + \beta_2 x_2 + \beta_3 x_3\\
y_3 = \gamma_1 x_1 + \gamma_2 x_2 + \gamma_3 x_3
\end{gathered}\]
\NFolio{2}{363}setzen. Hierin kann keine der drei Constanten $\alpha_1, \beta_2, \gamma_3$ verschwinden. Denn wenn z.\,B. $\alpha_1 = 0$ ist, so schneiden sich nach \Go{\Here-e-2-96-9}{(9)} die Linien $x_2, x_3, y_1$ auf der Curve $f$, und dieser Schnittpunkt müsste ein singulärer Punkt sein.

Nach der Gleichung \Go{\Here-e-2-96-9}{(9)} ergeben sich aber die Coordinaten der Berührungspunkte von $x_1, x_2, x_3$ aus den folgenden drei Paaren von Gleichungen, von denen jedes Paar zwei Berührungspunkte giebt:
\[\begin{gathered}
x_1 = 0,\quad x_2(\beta_2 x_2 + \beta_3 x_3) - x_3(\gamma_2 x_2 + \gamma_3 x_3) = 0\\
x_2 = 0,\quad x_3(\gamma_3 x_3 + \gamma_1 x_1) - x_1(\alpha_3 x_3 + \alpha_1 x_1) = 0\\
x_3 = 0,\quad x_1(\alpha_1 x_1 + \alpha_2 x_2) - x_2(\beta_1 x_1 + \beta_2 x_2) = 0.
\end{gathered}\]

Sollen nun diese sechs Punkte auf einem Kegelschnitte $\varphi = 0$ liegen, so muss $\varphi$, von einem constanten Factor $h$ abgesehen, für $x_1 = 0$ in den linken Theil der zweiten Gleichung des ersten Paares $x_2(\beta_2 x_2 + \beta_3 x_3) - x_3(\gamma_2 x_2 + \gamma_3 x_3)$ übergehen. Bezeichnen wir also mit $a_1, a_2, a_3$ die Coëfficienten von $x_1^2, x_2^2, x_3^2$ in $\varphi$, so muss
\Weq{e-2-96-10}{10}{\begin{gathered}
a_2 = h_1 \beta_2,\quad a_3 = -h_1 \gamma_3\\
a_3 = h_2 \gamma_3,\quad a_1 = -h_2 \alpha_1\\
a_1 = h_3 \alpha_1,\quad a_2 = -h_3 \beta_2
\end{gathered}}
sein, und hierin sind $h_1, h_2, h_3$ drei Constanten.

Aus \Go{\Here-e-2-96-10}{(10)} folgt aber:
\[h_2 = -h_3,\quad h_3 = -h_1,\quad h_1 = -h_2,\]
und dies wäre nur möglich, wenn $h_1 = h_2 = h_3 = 0$ wäre.

Dies ist aber nur dann der Fall, wenn $a_1, a_2, a_3$ verschwinden, wenn also der Kegelschnitt $\varphi$ durch die Schnittpunkte der drei Geraden $x_1, x_2, x_3$ geht. Er soll aber durch die Berührungspunkte dieser drei Doppeltangenten gehen, die sicher von ihren drei Schnittpunkten verschieden sind. Also ist unsere Annahme als unmöglich nachgewiesen und der Satz 3. bewiesen.

\WSec{2}{97}{Complexpaare und Complextripel.}{Complexpaare und Complextripel.}
Die Sätze des vorigen Paragraphen geben ein vorzügliches Hülfsmittel, um die mannigfachen geometrischen und algebraischen Beziehungen der Doppeltangenten zu erforschen und darzustellen.
\NFolio{2}{364}Wir beschränken uns hier auf das, was für die Erreichung unseres Hauptzieles, nämlich der Bestimmung der Galois'schen Gruppe des Problems, erforderlich ist.

Wir gehen von einem beliebig herausgegriffenen Steiner'schen Complexe aus:
\Weq{e-2-97-1}{1}{x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6.}

Die Form der Gleichung \Go{\Here-e-2-96-5}{\S.\,96, (5)} zeigt dann, dass in dem durch das Paar $x_1 x_2$ bestimmten Complexe das Paar $y_1 y_2$, und in dem durch $x_1 y_2$ bestimmten Complexe das Paar $x_2 y_1$ vorkommen muss.

Wir betrachten also neben \Go{\Here-e-2-97-1}{(1)} die zwei weiteren Complexe:
\Weq{e-2-97-2}{2}{x_1 x_2,\quad y_1 y_2,\quad \ldots}
\Weq{e-2-97-3}{3}{\Tight x_1 y_2,\quad x_2 y_1,\quad \ldots}

Jeder der beiden Complexe \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)} enthält ausser den schon bekannten noch acht weitere Doppeltangenten, und diese müssen alle von den $x_i, y_i$ verschieden sein, weil, wenn z.\,B. $x_3$ in \Go{\Here-e-2-97-2}{(2)} vorkäme, $x_1 x_2 x_3$ syzygetisch wäre, was dem Satze 3., (\Go{\Here-s-2-96}{\S.\,96}) widerspricht. Ebenso können die beiden Complexe \Go{\Here-e-2-97-2}{(2)} und \Go{\Here-e-2-97-3}{(3)} ausser $x_1, x_2, y_1, y_2$ keine gemeinsame Doppeltangente enthalten. Denn wenn etwa $z$ in beiden vorkäme, so wären $x_1 x_2 z$ nach \Go{\Here-e-2-97-2}{(2)} syzygetisch, nach \Go{\Here-e-2-97-3}{(3)} azygetisch, was ein Widerspruch ist. Daraus folgt:

4. \emph{In den drei Complexen \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)} zusammengenommen kommen alle 28 Doppeltangenten vor.}

Hieraus folgt, dass jede Doppeltangente, die mit irgend einem Paare $x_1 y_1$ ein syzygetisches Tripel bildet, in dem Complexe $x_1 y_1$ vorkommen muss, dass also jedes syzygetische Tripel durch eine bestimmte weitere Doppeltangente zu einem syzygetischen Quadrupel ergänzt wird, und dass folglich ein Kegelschnitt, der durch die Berührungspunkte von drei Doppeltangenten hindurchgeht, die Curve $f$ in den Berührungspunkten einer vierten Doppeltangente schneidet.

Zwei Paare eines Complexes bilden immer ein syzygetisches Quadrupel, und wie man ein solches Quadrupel auch in zwei Paare theilen mag, beide Paare gehören immer demselben Complexe an.

Da man aus 28 Dingen $14\cdot 27$ Paare bilden kann, da jedes Paar von Doppeltangenten einen Complex bestimmt und in jedem
\NFolio{2}{365}Complexe sechs Paare vorkommen, so ist die Gesammtzahl der Complexe $14\cdot 27 : 6 = 63$.

5. \emph{Es giebt 63 Steiner'sche Complexe.}

Wenn wir aus den Paaren des Complexes \Go{\Here-e-2-97-1}{(1)} statt $x_1 y_1, x_2 y_2$ irgend ein anderes Paar von Paaren herausgreifen, so können wir daraus nach dem Schema von \Go{\Here-e-2-97-2}{(2)} und \Go{\Here-e-2-97-3}{(3)} jedesmal zwei neue Complexe bilden. Da es 15 solcher Paare von Paaren giebt, so erhalten wir 30 neue Complexe vom Typus \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}, die alle in gleicher Weise aus dem Complexe \Go{\Here-e-2-97-1}{(1)} abgeleitet sind, und die alle unter einander verschieden sind.

Nehmen wir nun irgend eine von den in \Go{\Here-e-2-97-2}{(2)} und \Go{\Here-e-2-97-3}{(3)} neu hinzutretenden Doppeltangenten $z_1$, so erhalten wir zwei neue Complexe, wenn wir von den beiden Paaren $x_1 z_1, y_1 z_1$ ausgehen, und da wir $z_1$ auf 16 verschiedene Arten wählen können, so ergeben sich so 32 neue Complexe, womit die Gesammtzahl aller Complexe erschöpft ist. Es muss aber noch die Vertheilung der Doppeltangenten auf die Complexe $x_1 z_1, y_1 z_1$ genauer untersucht werden.

Wir können, ohne die Allgemeinheit zu beschränken, da wir nöthigenfalls $x_1$ mit $y_1$ vertauschen können, die Annahme machen, dass $z_1$ in dem Complexe \Go{\Here-e-2-97-2}{(2)} und darin in dem Paare $z_1 z_2$ vorkomme.

Dann erhalten wir die beiden Complexe:
\Weq{}{4}{x_1 z_1,\quad x_2 z_2,\quad \ldots}
\Weq{e-2-97-5}{5}{\Tight y_1 z_1,\quad y_2 z_2,\quad \ldots}

Wir betrachten jetzt die drei Complexe:
\Weq{e-2-97-4-2}{4}{x_1 z_1,\quad x_2 z_2,\quad \ldots}
\Weq{e-2-97-2-2}{2}{\Tight x_1 x_2,\quad z_1 z_2,\quad \ldots}
\Weq{e-2-97-4a}{4a}{\Tight x_1 z_2,\quad x_2 z_1,\quad \ldots,}
die nach dem Satze 4. alle Doppeltangenten enthalten müssen, darunter also auch $x_3, y_3$. Diese kommen aber nicht in \Go{\Here-e-2-97-2-2}{(2)} vor, und ebenso können nicht beide in \Go{\Here-e-2-97-4-2}{(4)} oder beide in \Go{\Here-e-2-97-4a}{(4a)} vorkommen, da sonst $x_1, x_3, y_3$ azygetisch sein müssten, während sie doch [nach \Go{\Here-e-2-97-1}{(1)}] syzygetisch sind. Da wir eventuell $x_3$ und $y_3$ in der Bezeichnung vertauschen dürfen, so können wir annehmen, dass $x_3$ in \Go{\Here-e-2-97-4-2}{(4)} vorkomme, und zwar in einem Paare $x_3 z_3$.

Dann kann, da $z_1 z_2 z_3$ azygetisch sind, $z_3$ nicht in dem Complexe \Go{\Here-e-2-97-2-2}{(2)} vorkommen und muss folglich in \Go{\Here-e-2-97-3}{(3)} enthalten sein.

\NFolio{2}{366}Nun haben wir die beiden Complexe:
\Weq{e-2-97-4-3}{4}{x_2 z_2,\ x_3 z_3,\ \dots}
\Weq{}{4\text{b}}{\Tight x_2 x_3,\ z_2 z_3,\ \dots{},}
und da $x_2 x_3 y_2 y_3$ ein syzygetisches Quadrupel sind, so enthält die Gruppe (4 b) auch das Paar $y_2 y_3$, und folglich sind auch $y_2 y_3 z_2 z_3$ ein syzygetisches Quadrupel. Daraus folgt weiter, dass $y_2 z_2$ und $y_3 z_3$ in denselben Complex gehören. Da man dieselbe Betrachtung wie für $x_3 y_3$ auch für die Paare $x_4 y_4, x_5 y_5, x_6 y_6$ durchführen kann, so lassen sich hiernach die Complexe \Go{\Here-e-2-97-4-3}{(4)}, \Go{\Here-e-2-97-5}{(5)} vollständig bilden, und sie erhalten den Ausdruck:
\Weq{e-2-97-4-4}{4}{x_1 z_1,\ x_2 z_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6}
\Weq{e-2-97-5-2}{5}{\Tight y_1 z_1,\ y_2 z_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6.}

Hierin bilden $z_1 z_2$ ein Paar des Complexes \Go{\Here-e-2-97-2-2}{(2)} und $z_3, z_4, z_5, z_6$, die ein azygetisches System bilden, kommen alle in dem Complex \Go{\Here-e-2-97-3}{(3)} vor, in dem keine zwei gepaart sind.

Da wir, wie vorhin gezeigt, nach dem Typus \Go{\Here-e-2-97-2-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}, \Go{\Here-e-2-97-4-4}{(4)}, \Go{\Here-e-2-97-5-2}{(5)} aus dem willkürlich angenommenen Complex \Go{\Here-e-2-97-1}{(1)} alle überhaupt existirenden Complexe ableiten können, so ergiebt sich der Satz:

6. \emph{Irgend zwei Complexe haben entweder ein syzygetisches Quadrupel oder ein azygetisches System von sechs Doppeltangenten gemein.}

Zwei Complexe, die ein syzygetisches Quadrupel gemein haben, wollen wir ein \emph{syzygetisches Complexpaar} nennen. Zu jedem solchen Paare giebt es einen dritten Complex, der dasselbe Quadrupel enthält. Drei solche Complexe nennen wir ein \emph{syzygetisches Complextripel} [z.\,B. \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-2-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}].

Ebenso nennen wir zwei Complexe der zweiten Art, d.\,h. solche, die sechs azygetische Elemente gemein haben, ein \emph{azygetisches Complexpaar}.

Jedes azygetische Complexpaar wird gleichfalls durch einen bestimmten Complex, der mit jedem der beiden Complexe ein azygetisches Paar bildet, zu einem Tripel ergänzt [wie \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-4-4}{(4)}, \Go{\Here-e-2-97-5-2}{(5)}]. Ein solches nennen wir ein \emph{azygetisches Complextripel}.

In einem syzygetischen Tripel kommen alle 28 Doppeltangenten vor, in einem azygetischen nur 18.

\NextFolio{2}{367}\WSec{2}{98}{Die Aronhold'schen Siebener-Systeme.}{Die Aronhold’schen Siebener-Systeme.}
Von besonderer Wichtigkeit sind die azygetischen Systeme von sieben Doppeltangenten, die zuerst von Aronhold betrachtet sind, und die daher \Example{9}\emph{Aronhold'sche Siebener-Systeme} heissen. Wir nennen sie auch \emph{vollständige Siebener-Systeme} oder kurz \emph{vollständige Systeme}.

Dass es solche Systeme giebt, zeigen die Zusammenstellungen des vorigen Paragraphen. Denn wenn
\Weq{e-2-98-1}{1}{\begin{aligned}
&x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6\\
&x_1 z_1,\ x_2 z_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6
\end{aligned}}
ein azygetisches Complexpaar ist, so ist
\[x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ y_6,\ z_6\]
ein vollständiges Siebener-System (weil in dem Complexe $y_6 z_6$ keines der $x$ vorkommt). Es wird sich zeigen, dass keine azygetischen Systeme von mehr als sieben Elementen bestehen. Es gilt zunächst der Satz:

7. \emph{Irgend sechs Elemente eines vollständigen Systemes kommen in einem und nur in einem Complexe vor.}

Wir beweisen zunächst den zweiten Theil der Behauptung, d.\,h. wir beweisen, dass, wenn
\Weq{}{2}{x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7}
ein vollständiges System ist, $x_1, x_2, x_3, x_4, x_5, x_6$ nicht in zwei verschiedenen Complexen vorkommen können. Nehmen wir an, es sei dies möglich, so müssen die beiden Complexe ein azygetisches Paar wie \Go{\Here-e-2-98-1}{(1)} bilden. In dem syzygetischen Tripel
\[\begin{aligned}
&y_1 z_1,\ y_2 z_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6\\
&y_1 y_2,\ z_1 z_2,\ x_1 x_2\\
&y_1 z_2,\ y_2 z_1
\end{aligned}\]
müssen die Doppeltangenten $x_3, x_4, x_5, x_6, x_7$ vorkommen, und da sie weder im ersten noch im zweiten dieser Complexe vorkommen, so müssen sie im dritten vorkommen. Da in diesem Complexe aber nur noch vier Paare übrig sind, so müssen mindestens
\NFolio{2}{368}zwei von den $x_3, \dots x_7$ ein Paar darin bilden. Das ist aber nicht möglich, da dieses Paar sonst mit einem der übrigen $x$ ein syzygetisches Tripel bilden würde.

Um nachzuweisen, dass die Doppeltangenten $x_1, x_2, x_3, x_4, x_5, x_6$ immer in einem Complexe vorkommen, nehmen wir zwei beliebige von ihnen, $x_1 x_2$, heraus und wählen ein in dem Complexe $x_1 x_2$ vorkommendes anderes Paar $y_1 y_2$, was auf fünf Arten möglich ist. Daraus bilden wir das syzygetische Complextripel
\Weq{}{2}{\begin{aligned}
\alpha)\ & x_1 x_2,\ y_1 y_2\\
\beta)\ & x_1 y_1,\ x_2 y_2\\
\gamma)\ & x_1 y_2,\ x_2 y_1,
\end{aligned}}
welches fünf verschiedene solcher Tripel repräsentirt. In $\beta$) und $\gamma$) müssen nun $x_3, x_4, x_5, x_6, x_7$ vorkommen, und zwar keine zwei von ihnen gepaart. Wir zeigen nun zunächst, dass sich diese fünf $x$ nicht zu zwei und drei auf die beiden Complexe $\beta$), $\gamma$) vertheilen können, sondern nur zu eins und vier. Nehmen wir nämlich an, die Complexe $\beta$), $\gamma$) seien so zusammengesetzt:
\Weq{}{2}{\begin{aligned}
\beta)\ & x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ \cdot\\
\gamma)\ & x_1 y_2,\ x_2 y_1,\ x_6 y_6,\ x_7 y_7,\ \cdot\quad\cdot\text{,}
\end{aligned}}
so können wir noch den Complex
\Weq{e-2-98-2-4}{2}{\delta)\quad x_6 x_7,\ y_6 y_7\ \cdots{},}
betrachten, der mit $\beta$) zusammen ein syzygetisches Paar bildet, weil weder $x_1$ noch $y_1$ in $\delta$) vorkommt, das Paar also nicht azygetisch sein kann. Es müssen also $\beta$) und $\delta$) ein syzygetisches Quadrupel gemein haben, und da in zwei Paaren von $\beta$) mindestens ein von $x_6, x_7$ verschiedenes $x$ vorkommt, so muss dieses $x$ auch in $\delta$) vorkommen, was unmöglich ist, weil kein $x$ mit $x_6, x_7$ syzygetisch ist. Es bleibt also für $\beta$), $\gamma$) nur eine Zusammensetzung übrig, wie die folgende:
\Weq{e-2-98-3}{3}{\begin{aligned}
\beta)\ & x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6\\
\gamma)\ & x_1 y_2,\ x_2 y_1,\ x_7 y_7,\ \cdot\quad\cdot\quad\cdot
\end{aligned}}

Dass wir gerade diese Annahme machen, und nicht die sechs $x$ in $\gamma$) aufnehmen, ist keine Beschränkung, da wir, wenn nöthig, $y_1$ mit $y_2$ vertauschen können.

Wenn wir nun unter Festhaltung von $x_1 x_2$ an Stelle von $y_1 y_2$ die anderen Paare von \Go{\Here-e-2-98-2-4}{(2)} $\alpha$) treten lassen, so bekommen
\NFolio{2}{369}wir fünf Complexbildungen vom Typus \Go{\Here-e-2-98-3}{(3)}. Zwei solche Complexbildungen können sich aber nur dadurch unterscheiden, dass an Stelle von $x_7$ jedesmal ein anderes der Elemente $x_3, x_4, x_5, x_6, x_7$ tritt, und alle diese Möglichkeiten müssen auch vorkommen, weil wir sonst zwei verschiedene Complexe erhalten würden, die dieselben sechs Elemente des vollständigen Systems der $x$ enthalten, was nicht möglich ist, wie wir bewiesen haben. Demnach können wir annehmen, dass die in dem Complexe \Go{\Here-e-2-98-3}{(3)} $\beta$) vorkommenden $x_1, x_2, x_3, x_4, x_5, x_6$ \emph{irgend welche} sechs Elemente des vollständigen Systemes seien, was bewiesen werden sollte.

\WSec{2}{99}{Der Hesse-Cayley'sche Algorithmus zur Bezeichnung der Doppeltangenten.}{Der Hesse-Cayley’sche Algorithmus zur Bezeichnung der Doppeltangenten.}
Der Satz 7. des vorigen Paragraphen führt zu einer Bezeichnungsweise für die Doppeltangenten, durch die eine sehr übersichtliche Darstellung aller dieser Verhältnisse möglich ist, die von Cayley (im Anschluss an Hesse) ausgebildet ist.

Wir legen ein vollständiges Siebener-System
\[x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7\]
zu Grunde, dessen Elemente wir einfach durch die Ziffern 1, 2, 3, 4, 5, 6, 7 bezeichnen. Wir sondern eine beliebige Doppeltangente, etwa $x_1$, dieses Systemes aus, und bilden den Complex, der die übrigen sechs enthält:
\Weq{e-2-99-1}{1}{x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\ x_7 y_7.}

Die Doppeltangente $y_2$ ist dann durch das gewählte $x_1$ und durch $x_2$ völlig bestimmt und kann daher durch $[1\,2]$ bezeichnet werden. Ebenso bezeichnen wir $y_3$ durch $[1\,3]$ u.\,s.\,f. Die Doppeltangenten $[1\,2], [1\,3], \dots, [1\,7]$ sind hierdurch vollständig bestimmt und von einander verschieden. Aus dieser Bestimmung geht auch hervor, was man allgemein unter $[\mu\,\nu]$ zu verstehen hat, wenn $\mu, \nu$ zwei verschiedene Ziffern aus der Reihe 1 bis 7 bedeuten.

Es ist nun zunächst zu zeigen, dass $[\mu\,\nu] = [\nu\,\mu]$ ist. Es genügt, wenn wir nachweisen, dass $[1\,2] = [2\,1]$ ist. Dazu brauchen wir nur den Complex zu bilden, der $x_1, x_3, x_4, x_5, x_6, x_7$
\NFolio{2}{370}enthält, und der mit \Go{\Here-e-2-99-1}{(1)} ein azygetisches Paar bildet. Er muss
also von der Gestalt sein:
\Weq{e-2-99-2}{2}{x_1 y_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6,\ x_7 z_7,}
und demnach ist $y_2$ auch durch $[2\,1]$ zu bezeichnen, w.\,z.\,b.\,w.

Die $z$ in \Go{\Here-e-2-99-2}{(2)} sind von den $y$ in \Go{\Here-e-2-99-1}{(1)} verschieden, und da z.\,B.
$z_3 = [2\,3]$ ist, so folgt, dass allgemein zwei $[\mu\,\nu]$, die nicht in
beiden Ziffern $\mu, \nu$ übereinstimmen, von einander verschieden
sind. Da man aus sieben Ziffern einundzwanzig Paare bilden
kann, so erhält man auf diese Weise alle Doppeltangenten und
jede nur einmal.

Aus dieser Darstellungsweise ergiebt sich auch, dass keine
azygetischen Systeme von mehr als sieben Doppeltangenten existiren; denn fügen wir zu den sieben $x$ noch eine beliebige
weitere Doppeltangente, für die wir bei der Gleichberechtigung
der Ziffern 1 bis 7 etwa $y_2 = [1\,2]$ wählen können, so ist $y_2 x_1 x_2$
ein syzygetisches Tripel.

Es ist zweckmässig, eine achte Ziffer 8 einzuführen, und die
Elemente des ursprünglichen Siebener-Systems nicht durch die
einfachen Ziffern, sondern durch die Paare
\[[1\,8],\ [2\,8],\ [3\,8],\ [4\,8],\ [5\,8],\ [6\,8],\ [7\,8]\]
zu bezeichnen, wobei dann auch gelten soll, dass $[1\,8] = [8\,1]$ u.\,s.\,f.
ist. Dann werden alle 28 Doppeltangenten übereinstimmend
durch die Paare $[\mu\,\nu]$ bezeichnet, in denen $\mu$ und $\nu$ zwei verschiedene
Ziffern der Reihe 1 bis 8 bedeuten.

Dabei ist es für die Uebersichtlichkeit sehr förderlich, wenn
man eine anschauliche Bezeichnung anwendet\footnote{Nach Cayley; vergl. Salmon, „Higher plane curves“.}. Man deutet
eine Doppeltangente $[\mu\,\nu]$ durch einen einfachen Strich $\mid$ an, an
dessen Enden man sich die beiden Ziffern $\mu, \nu$ gesetzt denkt.
Dann bedeuten zwei Striche ohne gemeinsamen Punkt $\mid\mid$ zwei
Doppeltangenten, in deren Bezeichnung $[\mu\,\nu]$ keine gemeinschaftliche
Ziffer vorkommt, und zwei von einem Punkte auslaufende
Striche, $\vee$, zwei Doppeltangenten, die in ihren Symbolen $[\mu\,\nu]$
eine gemeinschaftliche Ziffer haben. Hiernach sind die complicirteren
Zeichen, die wir nachher anwenden, von selbst verständlich.
Für ein Tripel von Doppeltangenten haben wir z.\,B. folgende
fünf Zeichen $\mid\mid\mid$, $\sqcap$, $\triangle$, $\weberthreeup$, $\vee\mid$.

\NFolio{2}{371}Es soll jetzt zunächst untersucht werden, wie sich in dieser
Bezeichnungsweise die azygetischen und die syzygetischen Tripel
unterscheiden.

Dabei ist zu beachten, dass nach der bis jetzt gegebenen
Erklärung die Ziffer 8 eine besondere Stelle einnimmt, während
die Ziffern 1 bis 7 vollständig gleichartig auftreten und beliebig
permutirt werden können.

Wir leiten aus den beiden Complexen \Go{\Here-e-2-99-1}{(1)}, \Go{\Here-e-2-99-2}{(2)} noch die Ergänzung
zu einem azygetischen Complextripel her, nämlich:
\Weq{e-2-99-3}{3}{\begin{aligned}
&x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\ x_7 y_7,\\
&x_1 y_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6,\ x_7 z_7,\\
&x_1 x_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6,\ y_7 z_7,
\end{aligned}}
und gehen nun die einzelnen Zeichen für die Doppeltangententripel
durch.

Wir beginnen mit dem Zeichen $\weberthreeup$, für welches wir mit
Rücksicht auf die Ausnahmestellung der Ziffer 8 drei Typen zu
betrachten haben:
\Weq{}{4}{\begin{aligned}
&[1\,8]\,[2\,8]\,[3\,8] = x_1 x_2 x_3\\
&[1\,5]\,[1\,6]\,[1\,7] = y_5 y_6 y_7\\
&[1\,6]\,[1\,7]\,[1\,8] = y_6 y_7 x_1,
\end{aligned}}
und der Anblick der drei Complexe \Go{\Here-e-2-99-3}{(3)} zeigt (nach dem Satze
\Go{\Here-s-2-96}{\S.\,96}, 3.), dass alle diese Tripel azygetisch sind.

Zweitens betrachten wir das Zeichen $\vee\mid$, für welches vier
Typen zu berücksichtigen sind:
\Weq{}{5}{\begin{aligned}
&[8\,3]\,[8\,4]\,[1\,2] = x_3 x_4 y_2\\
&[8\,4]\,[1\,4]\,[2\,3] = x_4 y_4 z_3\\
&[1\,2]\,[1\,3]\,[4\,8] = y_2 y_3 x_4\\
&[1\,4]\,[1\,5]\,[2\,3] = y_4 y_5 z_3,
\end{aligned}}
und auch diese Tripel sind azygetisch.

Für das Zeichen $\triangle$ ist zu betrachten:
\Weq{}{6}{\begin{aligned}
&[1\,8]\,[2\,8]\,[1\,2] = x_1 x_2 y_2\\
&[1\,2]\,[1\,3]\,[2\,3] = y_2 y_3 z_3,
\end{aligned}}
die sich gleichfalls als azygetisch erweisen, weil $y_2$ in dem Complexe
 \Go{\Here-e-2-99-3}{(3)}, der die Paare $x_1 x_2$, $y_3 z_3$ enthält, nicht vorkommt.

Für das Zeichen $\mid\mid\mid$ giebt es zwei Typen:
\Weq{e-2-99-7}{7}{\begin{aligned}
&[1\,3]\,[2\,4]\,[5\,8] = y_3 z_4 x_5\\
&[1\,3]\,[2\,4]\,[5\,6] = y_3 z_4 [5\,6].
\end{aligned}}

\NFolio{2}{372}Betrachten wir das syzygetische Complextripel
\Weq{e-2-99-8}{8}{\begin{aligned}
&y_3 z_4,\ y_4 z_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_3 y_4,\ z_3 z_4,\ x_3 x_4\ \cdot\ \cdot\\
&y_3 z_3,\ y_4 z_4,\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}}
in dem alle Doppeltangenten vorkommen müssen, so finden wir
$[5\,8]$ und $[5\,6]$ nicht in den beiden letzten Complexen von \Go{\Here-e-2-99-8}{(8)},
weil
\Weq{}{9}{\begin{aligned}
&y_3 z_3 [5\,8] = [1\,3]\,[2\,3]\,[5\,8],\quad y_3 y_4 [5\,8] = [1\,3]\,[1\,4]\,[5\,8]\\
&y_3 z_3 [5\,6] = [1\,3]\,[2\,3]\,[5\,6],\quad y_3 y_4 [5\,6] = [1\,3]\,[1\,4]\,[5\,6]
\end{aligned}}
das Zeichen $\vee\mid$ haben und daher azygetisch sind. Folglich kommen
$[5\,8]$ und $[5\,6]$ im ersten der Complexe \Go{\Here-e-2-99-8}{(8)} vor, und die
beiden Tripel \Go{\Here-e-2-99-7}{(7)} sind syzygetisch.

Endlich haben wir auch das Zeichen $\sqcap$ zu betrachten, das
wieder drei Typen giebt:
\Weq{}{10}{\begin{aligned}
&[1\,2]\,[2\,3]\,[3\,4] = y_2 z_3 [3\,4]\\
&[1\,2]\,[2\,3]\,[3\,8] = y_2 z_3 x_3\\
&[1\,8]\,[8\,2]\,[2\,3] = x_1 x_2 z_3.
\end{aligned}}
Auch diese Tripel sind syzygetisch, was für die beiden letzten
unmittelbar aus dem Complextripel \Go{\Here-e-2-99-3}{(3)} zu ersehen ist, und für
das erste aus dem syzygetischen Complextripel
\[\begin{aligned}
&y_2 z_3,\ x_1 x_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_2 x_1,\ z_3 x_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_2 x_3,\ z_3 x_1,\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}\]
folgt, von denen die beiden letzten $[3\,4]$ nicht enthalten, weil
$y_2 x_1 [3\,4]$ und $y_2 x_3 [3\,4]$ beide das Zeichen $\vee\mid$ haben.

Hier ist aber die Ausnahmestellung der Ziffer 8 gänzlich
verschwunden, und wir kommen zu dem Resultate:

\emph{Unter den Tripeln von Doppeltangenten sind die mit den
Zeichen}
\[\mid\mid\mid,\ \sqcap\]
\emph{syzygetisch, und die mit den Zeichen}
\[\weberthreeup,\ \triangle,\ \vee\mid\]
\emph{azygetisch.}

Hieraus erhält man sehr leicht die Zeichen für sämmtliche
syzygetische und azygetische Quadrupel:

\NFolio{2}{373}\emph{Die Quadrupel von Doppeltangenten mit den
Zeichen}
\[\mid\mid\mid\mid,\ \square\]
\emph{sind syzygetisch, und die mit den Zeichen}
\[\weberfourup,\ \triangle\mid,\ \weberthreeup\mid,\ \vee\vee\]
\emph{azygetisch.}

Alle übrigen Quadrupel sind weder syzygetisch noch azygetisch.

Hiernach ist es leicht, die Zeichen für sämmtliche vollständige
Siebener-Systeme zu bilden.

Ein solches Zeichen muss aus sieben Strichen bestehen, die
nicht mehr als acht Eckpunkte haben können und die eine Figur
bilden, aus der sich keine der beiden Figuren $\mid\mid\mid$, $\sqcap$ ablösen
lässt. Daraus folgt zunächst, dass diese Figur aus nicht mehr als
zwei getrennten Theilen bestehen kann, weil sonst die Figur $\mid\mid\mid$
darin enthalten wäre, und dass kein Theil mehr als ein Centrum
haben kann, von dem mehrere Striche auslaufen, ausser wenn
dieser Theil das Dreieck $\triangle$ ist, weil sonst die Figur $\sqcap$ vorkommen
würde.

Wenn nun die Figur eintheilig ist, so muss sie ein siebenstrahliger
Stern $\webersevenstar$ sein, und da man jede der acht Ziffern als
Mittelpunkt wählen kann, so sind dies acht Möglichkeiten, von
denen eine die oben betrachtete Annahme ist:
\[[1\,8]\,[2\,8]\,[3\,8]\,[4\,8]\,[5\,8]\,[6\,8]\,[7\,8].\]

Ist aber die Figur zweitheilig, so ist zunächst auszuschliessen,
dass der eine Theil aus einem oder aus zwei Strichen oder
einem dreistrahligen Sterne besteht; denn in diesen Fällen müsste
der andere Theil ein Stern mit sechs, fünf oder vier Strahlen
sein. Dazu aber bleiben von den acht Ziffern nicht mehr genug
übrig. Es bleibt also nur noch übrig, dass der eine Theil ein
Dreieck, der andere ein vierstrahliger Stern ist, $\triangle\,\weberfourup$, und diese
Annahme ist auch in der That immer zulässig. Ein Repräsentant
eines solchen Systems ist:
\[[1\,2]\,[1\,3]\,[2\,3]\,[4\,5]\,[4\,6]\,[4\,7]\,[4\,8].\]

Das Dreieck kann man auf $8\cdot 7\cdot 6 : 2\cdot 3 = 56$ verschiedene
Arten wählen, und zu jedem Dreieck giebt es noch fünf Möglichkeiten, den vierstrahligen Stern anzunehmen, da man jeden der
übrigen fünf Punkte zum Centrum machen kann. Die Anzahl
\NFolio{2}{374}dieser Bestimmungen ist daher 280, und wir kommen zu folgendem Resultate:

\emph{Es giebt im Ganzen 288 Aronhold'sche Systeme, deren Zeichen eine der beiden Gestalten hat}
\[\webersevenstar;\ \triangle\,\weberfourup.\]

Aus diesen Zeichen darf man aber nicht etwa schliessen, dass diese Siebener-Systeme in zwei verschiedene Arten zerfallen. Der Unterschied der beiden Figuren liegt nur in der Bezeichnung. In der That können wir ja von einem ganz beliebigen der vollständigen Siebener-Systeme ausgehen, um die Bezeichnung abzuleiten.

Hiernach findet man leicht die Bezeichnung für die Steiner'schen Complexe, die nach einem der beiden folgenden Typen zu bilden sind:
\[[1\,2][3\,4],\ [1\,3][2\,4],\ [1\,4][2\,3],\ [5\,6][7\,8],\ [5\,7][6\,8],\ [5\,8][6\,7],\]
\[\Tight [1\,7][1\,8],\ [2\,7][2\,8],\ [3\,7][3\,8],\ [4\,7][4\,8],\ [5\,7][5\,8],\ [6\,7][6\,8].\]

\WSec{2}{100}{Rationale Bestimmung der Curve aus einem vollständigen Siebener-Systeme.}{Rationale Bestimmung der Curve aus einem vollständigen Siebener-Systeme.}
Die grosse Bedeutung der Aronhold'schen Systeme für das Problem der Doppeltangenten spricht sich in folgenden beiden Sätzen aus:

I. \emph{Ist bei einer Curve vierter Ordnung ein vollständiges Siebener-System gegeben, so können daraus alle übrigen Doppeltangenten rational bestimmt werden.}

II. \emph{Sind sieben beliebige gerade Linien in einer Ebene gegeben, so kann man im Allgemeinen, d.\,h. wenn gewisse rationale Functionen von den Coëfficienten in den Gleichungen dieser Geraden nicht verschwinden, auf rationalem Wege die Gleichung einer Curve vierter Ordnung ohne singulären Punkt bestimmen, für die die gegebenen sieben Linien ein Aronhold'sches System bilden}.

Um den ersten Satz zu beweisen, würde es bei der vollkommenen Gleichberechtigung der Ziffern 1 bis 7 genügen, die
\NFolio{2}{375}Bestimmung von einer achten Doppeltangente aus einem gegebenen vollständigen Systeme durchzuführen. Wir bestimmen aber besser gleichzeitig drei. Es sei also jetzt
\Weq{e-2-100-1}{1}{x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7}
ein als bekannt vorausgesetztes vollständiges Siebener-System. Wir denken uns die drei Steiner'schen Complexe gebildet, in denen je sechs der Doppeltangenten \Go{\Here-e-2-100-1}{(1)}, mit Ausschluss zuerst von $x_1$, dann von $x_2$, zuletzt von $x_3$ enthalten sind.

Die darin neu hinzutretenden 15 Doppeltangenten bezeichnen wir mit dem Buchstaben $\xi$ und erhalten diese drei Complexe [nach \Go{\Here-e-2-99-1}{\S.\,99, (1)}, \Go{\Here-e-2-99-2}{(2)}] in der Gestalt:
\Weq{e-2-100-2}{2}{\begin{aligned}
x_2\xi_3 &,\ x_3\xi_2,\ x_4\xi_{41},\ x_5\xi_{51},\ x_6\xi_{61},\ x_7\xi_{71}\\
x_3\xi_1 &,\ x_1\xi_3,\ x_4\xi_{42},\ x_5\xi_{52},\ x_6\xi_{62},\ x_7\xi_{72}\\
x_1\xi_2 &,\ x_2\xi_1,\ x_4\xi_{43},\ x_5\xi_{53},\ x_6\xi_{63},\ x_7\xi_{73},
\end{aligned}}
und nach der Bezeichnung des \Go{\Here-s-2-99}{\S.\,99} ist
\[\xi_1 = [2\,3],\ \xi_2 = [3\,1],\ \xi_3 = [1\,2],\ \xi_{41} = [1\,4],\ \ldots\]

Aus \Go{\Here-e-2-100-2}{(2)} ergiebt sich noch ein Steiner'scher Complex, der mit jedem der Complexe \Go{\Here-e-2-100-2}{(2)} ein syzygetisches Paar bildet:
\Weq{}{3}{x_1\xi_1,\ x_2\xi_2,\ x_3\xi_3,\ \ldots}
und dieser Complex enthält keine der Doppeltangenten $x_4, x_5, x_6, x_7$.

Indem wir nun die gesuchten Functionen $\xi_1, \xi_2, \xi_3$ mit den geeigneten constanten Factoren multiplicirt annehmen, können wir die Gleichung der Curve vierter Ordnung nach \Go{\Here-e-2-96-9}{\S.\,96, (9)} in die Form
\Weq{e-2-100-4}{4}{\sqrt{x_1\xi_1} + \sqrt{x_2\xi_2} + \sqrt{x_3\xi_3} = 0}
setzen, und also die rationale Function $f$, die, gleich Null gesetzt, die Gleichung der Curve giebt, in jeder der drei mit einander identischen Formen
\Weq{e-2-100-5}{5}{f = 4x_2\xi_2x_3\xi_3 - u_1^2 = 4x_3\xi_3x_1\xi_1 - u_2^2 = 4x_1\xi_1x_2\xi_2 - u_3^2,}
annehmen, worin
\Weq{e-2-100-6}{6}{\begin{aligned}
u_1 &= -x_1\xi_1 + x_2\xi_2 + x_3\xi_3\\
u_2 &= x_1\xi_1 - x_2\xi_2 + x_3\xi_3\\
u_3 &= x_1\xi_1 + x_2\xi_2 - x_3\xi_3
\end{aligned}}
gesetzt ist. Nun bilden [nach \Go{\Here-e-2-100-2}{(2)}] auch $x_2\xi_3\, x_4\xi_{41}$ ein syzygetisches Quadrupel, und folglich können wir, wenn über einen
\NFolio{2}{376}constanten Factor in $\xi_{41}$ verfügt wird, $f$ auch in der Form darstellen:
\Weq{e-2-100-7}{7}{f = 4x_2\xi_3\,x_4\xi_{41} - v^2,}
worin $v$ eine quadratische Form ist. Hieraus und aus der ersten Darstellung in \Go{\Here-e-2-100-5}{(5)} ergiebt sich aber die Identität
\[4x_2\xi_3(x_3\xi_2 - x_4\xi_{41}) = (u_1 - v)(u_1 + v),\]
und daraus schliessen wir, dass einer der beiden Factoren rechts durch $x_2\xi_3$ theilbar sein muss [\Go{\Here-e-2-96-3}{\S.\,96, (3)}]. Nehmen wir an, es sei dies $u_1 - v$, was durch Verfügung über das Vorzeichen von $v$ erreicht werden kann, so folgt, dass ein von Null verschiedener constanter Factor $\lambda$\Sic{2x271} existiren muss, so dass
\[\begin{aligned}
u_1 - v &= 2\lambda_1 x_2\xi_3,\\
u_1 + v &= \frac{2(x_3\xi_2 - x_4\xi_{41})}{\lambda_1},
\end{aligned}\]
woraus
\[u_1 = \lambda_1 x_2\xi_3 + \frac{x_3\xi_2 - x_4\xi_{41}}{\lambda_1}\]
folgt. Ersetzen wir hierin $u_1$ durch seinen Ausdruck aus \Go{\Here-e-2-100-6}{(6)}, so ergiebt sich
\[x_4\xi_{41} = x_3\xi_2 - \lambda_1(-x_1\xi_1 + x_2\xi_2 + x_3\xi_3) + \lambda_1^2 x_2\xi_3.\]

Solcher Gleichungen erhalten wir zunächst drei, wenn wir die Indices 1, 2, 3 cyklisch vertauschen und an Stelle der unbekannten Constanten $\lambda_1$ drei Constanten $\lambda_1, \lambda_2, \lambda_3$ setzen:
\Weq{e-2-100-8}{8}{\begin{aligned}
x_4\xi_{41} &= x_3\xi_2 - \lambda_1(-x_1\xi_1 + x_2\xi_2 + x_3\xi_3) + \lambda_1^2 x_2\xi_3\\
x_4\xi_{42} &= x_1\xi_3 - \lambda_2(x_1\xi_1 - x_2\xi_2 + x_3\xi_3) + \lambda_2^2 x_3\xi_1\\
x_4\xi_{43} &= x_2\xi_1 - \lambda_3(x_1\xi_1 + x_2\xi_2 - x_3\xi_3) + \lambda_3^2 x_1\xi_2.
\end{aligned}}

Um die Constanten $\lambda_1, \lambda_2, \lambda_3$ zu bestimmen, dividiren wir die beiden letzten dieser Gleichungen mit $\lambda_2$ und $\lambda_3$ und addiren. Dadurch folgt die identische Gleichung
\Weq{e-2-100-9}{9}{\begin{aligned}
x_4\left(\frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3}\right) &=\\
x_1\left(-2\xi_1 + \lambda_3\xi_2 + \frac{\xi_3}{\lambda_2}\right) &+ \xi_1\left(\lambda_2 x_3 + \frac{x_2}{\lambda_3}\right).
\end{aligned}}

Da nun $x_4, x_1, \xi_1$ azygetisch sind, und folglich nicht durch einen Punkt gehen können, so muss die Linie
\[\lambda_2 x_3 + \frac{x_2}{\lambda_3} = 0\]
\NFolio{2}{377}durch den Schnitt von $x_1$ und $x_4$ gehen, und folglich ist $x_4$ aus $x_1$ und $\lambda_2 x_3 + \dfrac{x_2}{\lambda_3}$ linear zusammengesetzt. Nun aber können wir $x_4$ linear durch $x_1, x_2, x_3$ ausdrücken, etwa in der Form
\Weq{e-2-100-10}{10}{x_4 = a_1 x_1 + a_2 x_2 + a_3 x_3,}
und darin sind $a_1, a_2, a_3$ als bekannt zu betrachten, und keine dieser Constanten kann verschwinden. Es ist also $\lambda_2\lambda_3 = a_3 : a_2$, und wenn wir eine neue Constante $h_1$ einführen, so ist
\Weq{e-2-100-11}{11}{\lambda_2 = h_1 a_3,\quad \frac{1}{\lambda_3} = h_1 a_2,}
und die Gleichung \Go{\Here-e-2-100-9}{(9)} ergiebt die Identität:
\[h_1 x_4\left(\frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} - h_1\xi_1\right) = x_1\left(-h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\right).\]

Daraus schliesst man weiter, wenn $k_1$ eine neue Constante ist,
\[k_1 x_4 = -h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3},\]
\Weq{e-2-100-12}{12}{\Tight \frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} = h_1\xi_1 + \frac{k_1}{h_1} x_1.}

Wenn man hierin die Ziffern 1, 2, 3 cyklisch vertauscht, so ergeben sich aus \Go{\Here-e-2-100-8}{(8)} drei solche Systeme; zunächst:
\Weq{e-2-100-13}{13}{\begin{aligned}
k_1 x_4 &= -h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\\
k_2 x_4 &= \frac{\xi_1}{a_1} - h_2(2+a_2h_2)\xi_2 + \frac{\xi_3}{a_3}\\
k_3 x_4 &= \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} - h_3(2+a_3h_3)\xi_3.
\end{aligned}}

Da diese drei Ausdrücke für $x_4$ mit einander identisch sein müssen, so folgt:
\[-\frac{h_1(2+a_1h_1)}{k_1} = \frac{1}{k_2 a_1} = \frac{1}{k_3 a_1},\]
also $k_2 = k_3$ und ebenso $k_2 = k_1$. Es sind also $k_1, k_2, k_3$ einander gleich und wir setzen dafür $k$. Dann folgt weiter
\[a_1 h_1(2+a_1h_1) + 1 = (a_1h_1+1)^2 = 0,\]
also $h_1 a_1 = -1$, und ebenso
\[h_1 = \frac{-1}{a_1},\quad h_2 = \frac{-1}{a_2},\quad h_3 = \frac{-1}{a_3}.\]

\NFolio{2}{378}Demnach liefern die Formeln \Go{\Here-e-2-100-13}{(13)} übereinstimmend
\[k\,x_4 = \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\]
oder
\Weq{e-2-100-14}{14}{k\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3) = \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}.}

Aus \Go{\Here-e-2-100-11}{(11)} aber folgt noch
\Weq{}{15}{\lambda_1 = -\frac{a_2}{a_3}, \quad \lambda_2 = -\frac{a_3}{a_1}, \quad \lambda_3 = -\frac{a_1}{a_2}.}

Aus \Go{\Here-e-2-100-12}{(12)} ergeben sich dann ferner die drei Relationen
\[\begin{aligned}
-\frac{\xi_{42}}{\lambda_2} - \frac{\xi_{43}}{\lambda_3} &= \frac{\xi_1}{a_1} + k\,a_1\,x_1 \\
-\frac{\xi_{43}}{\lambda_3} - \frac{\xi_{41}}{\lambda_1} &= \frac{\xi_2}{a_2} + k\,a_2\,x_2 \\
-\frac{\xi_{41}}{\lambda_1} - \frac{\xi_{42}}{\lambda_2} &= \frac{\xi_3}{a_3} + k\,a_3\,x_3.
\end{aligned}\]

Daraus durch Addition mit Rücksicht auf \Go{\Here-e-2-100-14}{(14)}
\[\frac{\xi_{41}}{\lambda_1} + \frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} = -k\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3),\]
und folglich
\Weq{e-2-100-16}{16}{\begin{aligned}
\frac{\xi_{41}}{\lambda_1} &= \frac{\xi_1}{a_1} - k\,(a_2\,x_2 + a_3\,x_3) \\
\frac{\xi_{42}}{\lambda_2} &= \frac{\xi_2}{a_2} - k\,(a_3\,x_3 + a_1\,x_1) \\
\frac{\xi_{43}}{\lambda_3} &= \frac{\xi_3}{a_3} - k\,(a_1\,x_1 + a_2\,x_2).
\end{aligned}}

Unbekannt ist in diesen Formeln noch die Constante $k$. Diese bestimmen wir aus der Bemerkung, dass wir das ganze bisher betrachtete Formelsystem vervierfachen können, indem wir an Stelle von $x_4$ treten lassen $x_4$, $x_5$, $x_6$, $x_7$.

Der Formel \Go{\Here-e-2-100-10}{(10)} entsprechend wollen wir diese vier Functionen linear durch $x_1$, $x_2$, $x_3$ ausdrücken in der Weise:
\Weq{e-2-100-17}{17}{\begin{aligned}
x_4 &= a_{4,1}\,x_1 + a_{4,2}\,x_2 + a_{4,3}\,x_3 \\
x_5 &= a_{5,1}\,x_1 + a_{5,2}\,x_2 + a_{5,3}\,x_3 \\
x_6 &= a_{6,1}\,x_1 + a_{6,2}\,x_2 + a_{6,3}\,x_3 \\
x_7 &= a_{7,1}\,x_1 + a_{7,2}\,x_2 + a_{7,3}\,x_3,
\end{aligned}}
\NFolio{2}{379}worin die Coëfficienten $a$ als bekannt anzusehen sind. Dann bekommen wir aus \Go{\Here-e-2-100-14}{(14)} vier Relationen, wenn wir an Stelle von $k$ vier verschiedene Constanten $k_4$, $k_5$, $k_6$, $k_7$ treten lassen:
\Weq{e-2-100-18}{18}{\begin{aligned}
k_4\,(a_{4,1}\,x_1+a_{4,2}\,x_2+a_{4,3}\,x_3) &= \frac{\xi_1}{a_{4,1}}+\frac{\xi_2}{a_{4,2}}+\frac{\xi_3}{a_{4,3}} \\
k_5\,(a_{5,1}\,x_1+a_{5,2}\,x_2+a_{5,3}\,x_3) &= \frac{\xi_1}{a_{5,1}}+\frac{\xi_2}{a_{5,2}}+\frac{\xi_3}{a_{5,3}} \\
k_6\,(a_{6,1}\,x_1+a_{6,2}\,x_2+a_{6,3}\,x_3) &= \frac{\xi_1}{a_{6,1}}+\frac{\xi_2}{a_{6,2}}+\frac{\xi_3}{a_{6,3}} \\
k_7\,(a_{7,1}\,x_1+a_{7,2}\,x_2+a_{7,3}\,x_3) &= \frac{\xi_1}{a_{7,1}}+\frac{\xi_2}{a_{7,2}}+\frac{\xi_3}{a_{7,3}},
\end{aligned}}
und nun sind die Constanten $k$ so zu bestimmen, dass von diesen vier Gleichungen die eine aus den drei anderen folgt. Die Bedingungen dafür kann man in symmetrischer Weise dadurch bilden, dass man vier Factoren $l_4$, $l_5$, $l_6$, $l_7$ einführt, deren Verhältnisse man aus den Gleichungen bestimmt:
\Weq{e-2-100-19}{19}{\frac{l_4}{a_{4,i}} + \frac{l_5}{a_{5,i}} + \frac{l_6}{a_{6,i}} + \frac{l_7}{a_{7,i}} = 0, \quad i = 1, 2, 3,}
und die dann auch den drei Gleichungen
\Weq{e-2-100-20}{20}{k_4\,l_4\,a_{4,i} + k_5\,l_5\,a_{5,i} + k_6\,l_6\,a_{6,i} + k_7\,l_7\,a_{7,i} = 0, \quad i = 1, 2, 3}
genügen müssen, woraus die Verhältnisse der $k$ bestimmt sind. Ein gemeinschaftlicher Factor der vier Grössen $k$ bleibt der Natur der Sache nach unbestimmt und kann beliebig angenommen werden. Hiernach können aus den Gleichungen \Go{\Here-e-2-100-18}{(18)} die Functionen $\xi_1$, $\xi_2$, $\xi_3$ rational bestimmt werden, und durch \Go{\Here-e-2-100-16}{(16)} sind dann auch die Functionen $\xi_{4i}$, $\xi_{5i}$, $\xi_{6i}$, $\xi_{7i}$ bestimmt.

Es fehlen noch sechs Doppeltangenten, die man durch geeignete Permutationen unter den Functionen des Systemes \Go{\Here-e-2-100-1}{(1)} erhalten kann. Damit ist der an die Spitze gestellte Satz I. bewiesen.

\Strich

Um auch die Richtigkeit des Satzes II. einzusehen, braucht man nur unsere Analyse rückwärts zu verfolgen, indem man die Coëfficienten $a_{k,i}$ als unabhängige Variable ansieht. Dann sind durch die Gleichungen \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-19}{(19)}, \Go{\Here-e-2-100-20}{(20)} die Functionen $\xi_1$, $\xi_2$, $\xi_3$
\NFolio{2}{380}rational durch diese $a_{k,i}$ bestimmt, und aus \Go{\Here-e-2-100-16}{(16)} und \Go{\Here-e-2-100-17}{(17)} erhält man sodann $\xi_{4i}$, $\xi_{5i}$, $\xi_{6i}$, $\xi_{7i}$, $x_4$, $x_5$, $x_6$, $x_7$.

Durch Substitution der $\xi_1$, $\xi_2$, $\xi_3$ in die Gleichung \Go{\Here-e-2-100-4}{(4)} erhält man die Gleichung einer Curve vierter Ordnung, deren Coëfficienten rationale Functionen der $a_{k,i}$ sind, und die Discriminante dieser Gleichung kann nicht identisch verschwinden, weil man umgekehrt, wie wir gesehen haben, aus der Gleichung einer Curve vierter Ordnung ohne singulären Punkt ein Gleichungssystem \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-19}{(19)}, \Go{\Here-e-2-100-20}{(20)} ableiten kann.

Aus den Gleichungen \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-16}{(16)} folgen dann auch die Formeln \Go{\Here-e-2-100-7}{(7)}, und die daraus durch Vertauschung von 4 mit 5, 6, 7 hervorgehenden, woraus zu schliessen ist, dass $x_4$, $x_5$, $x_6$, $x_7$ zusammen mit $x_1$, $x_2$, $x_3$ ein vollständiges Siebener-System bilden.

\WSec{2}{101}{Die Galois'sche Gruppe des Doppeltangentenproblems.}{Die Galois’sche Gruppe des Doppeltangentenproblems.}
Die Sätze, die wir abgeleitet haben, sind ausreichend, um die Galois'sche Gruppe der algebraischen Gleichung zu bestimmen, von der die Doppeltangenten abhängen. Wir betrachten hierbei als \emph{Rationalitätsbereich den Körper, der aus allen rationalen Functionen der 14 Verhältnisse der Coëfficienten einer allgemeinen ternären Form $4^{\text{ten}}$ Grades} besteht, worin diese Coëfficienten als \emph{unabhängige Variable} gelten. Die Gleichung $28^{\text{sten}}$ Grades können wir uns dann etwa in der Weise gebildet denken, dass wir als Unbekannte die Abscissen der Schnittpunkte der Doppeltangenten mit einer beliebigen festen geraden Linie $L$ betrachten. Durch die Wurzeln $\xi$ dieser Gleichung, die wir die \emph{Doppeltangentengleichung} nennen, sind dann die Doppeltangenten rational darstellbar.

Benutzt man ein Cartesisches Coordinatensystem $x$, $y$, dessen $x$-Axe die Linie $L$ ist, so erhält die Gleichung einer Doppeltangente die Gestalt
\Weq{e-2-101-1}{1}{y = \Theta\,(x - \xi),}
und die Doppeltangentengleichung kann gebildet werden, wenn $F(x,y) = 0$ die Gleichung der Curve vierter Ordnung ist, indem man die Bedingungen aufsucht, dass die Function von $x$
\NFolio{2}{381}$4^{\text{ten}}$ Grades, $F[x, \Theta(x-\xi)]$ ein vollständiges Quadrat sei. Dies giebt zwei Gleichungen zwischen $\xi$ und $\Theta$, aus denen man durch Elimination von $\Theta$ die Doppeltangentengleichung erhält. Da zu jedem $\xi$ nur ein Werth von $\Theta$ gehört (so lange sich nicht zwei Doppeltangenten auf der Linie $L$ schneiden), so kann $\Theta$ rational durch $\xi$ ausgedrückt werden, und zwar in einer Form
\Weq{e-2-101-2}{2}{\Theta = \varphi\,(\xi),}
die für jedes zusammengehörige Paar $\xi$, $\Theta$ gilt.

Die Wurzeln der Doppeltangentengleichung ordnen sich ebenso, wie die entsprechenden Doppeltangenten in Complexe, Siebener-Systeme u.\,s.\,w. Wir bezeichnen diese Wurzeln ebenso wie die Doppeltangenten in \Go{\Here-s-2-99}{\S.\,99} durch das Symbol $[ik]$, worin $i$, $k$ die Paare der Ziffern 1 bis 8 durchlaufen und $[ik] = [ki]$ ist.

Betrachten wir irgend zwei von den Doppeltangenten, $p$, $q$, als bekannt, so können wir auf rationalem Wege die Gleichung $u = 0$ eines Kegelschnittes daraus ableiten, der durch die vier Berührungspunkte dieser Doppeltangenten geht, und wir können also die Gleichung \Go{\Here-e-2-96-2}{\S.\,96, (2)}
\[f = p\,q\,v - u^2\]
in rationaler Form aufstellen. Dann giebt es nach \Go{\Here-e-2-96-4}{\S.\,96, (4)} unter der Kegelschnittschaar
\[v + 2\,\lambda\,u + \lambda^2\,p\,q = 0\]
fünf, die in ein Linienpaar zerfallen, und wenn wir das Product
\[\prod\limits_{\lambda} (v + 2\,\lambda\,u + \lambda^2\,p\,q) = \Phi\]
bilden, über die fünf Wurzeln der Gleichung $5^{\text{ten}}$ Grades, von der $\lambda$ abhängt [\Go{\Here-e-2-96-6}{\S.\,96, (6)}], so ist dies Product gleichfalls rational durch die Coëfficienten von $f$ und von $p$, $q$ ausdrückbar. Dies Product ist aber eine Form $10^{\text{ten}}$ Grades, die in zehn lineare Factoren zerfällt, die mit $p\,q$ zusammen einen Steiner'schen Complex bilden.

Die Coëfficienten in $\Phi$ können nun auch rational durch die beiden den $p$, $q$ entsprechenden Wurzeln $\xi_1$, $\xi_2$ der Doppeltangentengleichung ausgedrückt werden, und wenn wir dann die Abscissen der Schnittpunkte der Linie $L$ mit $\Phi = 0$ aufsuchen, so erhalten wir eine Gleichung $10^{\text{ten}}$ Grades für $\xi$
\[X(\xi_1, \xi_2, \xi) = 0,\]
\NFolio{2}{382}deren Wurzeln die zehn mit $\xi_1\xi_2$ syzygetischen Wurzeln sind. Bedeutet $\xi_3$ eine von diesen, so ist also
\Weq{e-2-101-3}{3}{X(\xi_1,\xi_2,\xi_3) = 0,}
und es folgt daraus der Satz

1. \emph{Es giebt eine rationale Function von drei Variablen $X(\xi_1,\xi_2,\xi_3)$, die verschwindet, wenn $\xi_1\xi_2\xi_3$ irgend ein syzygetisches Tripel von Wurzeln der Doppeltangentengleichung ist, und die nicht verschwindet, wenn $\xi_1\xi_2\xi_3$ ein azygetisches Tripel ist.}

Nach \Go{\Here-s-2-100}{\S.\,100} können durch ein vollständiges Siebener-System dieser Wurzeln
\Weq{e-2-101-4}{4}{\xi_1,\ \xi_2,\ \xi_3,\ \xi_4,\ \xi_5,\ \xi_6,\ \xi_7}
alle Wurzeln rational ausgedrückt werden, und zwar in der Weise, dass z.\,B.
\Weq{e-2-101-5}{5}{\xi_{12} = \Psi(\xi_1,\xi_2 \mid \xi_3,\xi_4,\xi_5,\xi_6,\xi_7)}
eine Wurzel wird, wo $\Psi$ eine rationale Function bedeutet, die sich nicht ändert, wenn $\xi_1$ und $\xi_2$ vertauscht oder wenn $\xi_3,\xi_4,\xi_5,\xi_6,\xi_7$ beliebig permutirt werden. Wird aber in \Go{\Here-e-2-101-5}{(5)} bei festgehaltener Function $\Psi$ an Stelle von $\xi_1,\xi_2$ ein anderes Paar $\xi_i,\xi_k$ gesetzt, so erhält man eine andere Wurzel $\xi_{ik}$. Die Wurzeln \Go{\Here-e-2-101-4}{(4)} sind auch mit $[1\,8],\dots[7\,8]$ und $\xi_{ik}$ mit $[i\,k]$ zu bezeichnen.

Durch jede Permutation der Wurzeln \Go{\Here-e-2-101-1}{(1)} wird nach \Go{\Here-e-2-101-2}{(2)}\Sic{2x272} das ganze System der Wurzeln $[i\,k]$ eine gewisse Permutation erfahren.

Ersetzt man aber das vollständige Siebener-System \Go{\Here-e-2-101-4}{(4)} durch ein anderes, so ergiebt die Formel \Go{\Here-e-2-101-5}{(5)} eine bestimmte andere Wurzel, und das ganze System der Wurzeln $[i\,k]$ wird einer zweiten Permutation unterworfen.

Es ist dann zunächst leicht zu beweisen:

2. \emph{Die Permutationsgruppe $P$ der Wurzeln der Doppeltangentengleichung, die man erhält, wenn man in \Go{\Here-e-2-101-4}{(4)} und \Go{\Here-e-2-101-5}{(5)} an Stelle von $\xi_1,\xi_2,\dots\xi_7$ alle vollständigen Systeme, jedes in jeder beliebigen Ordnung, setzt, ist die Galois'sche Gruppe der Doppeltangentengleichung.}

Um dies nachzuweisen, haben wir Zweierlei zu zeigen:

\NFolio{2}{383}\emph{a) Jede Permutation $\pi$ der Wurzeln der Doppeltangentengleichung, die auf alle rationalen Gleichungen zwischen diesen Wurzeln anwendbar ist, gehört zu $P$.}

Dies ergiebt sich so: Wenn $\pi$ auf alle rationalen Gleichungen zwischen den Wurzeln anwendbar ist, so gilt dasselbe von den Potenzen von $\pi$. Nach 1. kann niemals durch $\pi$ ein syzygetisches Tripel in ein azygetisches oder umgekehrt übergeführt werden; denn $\pi$ ist, wenn $\xi_1\xi_2\xi_3$ ein syzygetisches Tripel ist, auf die Gleichung \Go{\Here-e-2-101-3}{(3)} anwendbar; also kann $\xi_1\xi_2\xi_3$ nicht in ein azygetisches Tripel übergehen. Und auch das Umgekehrte ist nicht möglich, weil sonst durch $\pi^{-1}$ ein syzygetisches in ein azygetisches Tripel übergeführt würde. Daher geht auch durch $\pi$ irgend ein vollständiges Siebener-System wieder in ein solches System in irgend welcher Anordnung über, und wenn man dann $\pi$ auf alle Gleichungen von der Form \Go{\Here-e-2-101-5}{(5)} anwendet, so ergiebt sich eine Permutation der $\xi_i, \xi_{ik}$, die zu $P$ gehört.

b) \emph{Jede rationale Gleichung zwischen den Wurzeln der Doppeltangentengleichung gestattet alle Permutationen der Gruppe $P$.}

Eine rationale Relation zwischen den Wurzeln hat die Form
\Weq{e-2-101-6}{6}{\Phi(\xi_1,\dots,\xi_7,\xi_{12},\dots,a\dots) = 0,}
worin $\Phi$ eine rationale Function ist, und $a\dots$ die Verhältnisse der Coëfficienten von $f$ bedeuten. Hierin kann man durch \Go{\Here-e-2-101-5}{(5)} die $\xi_{12},\xi_{13},\dots$ rational durch $\xi_1,\xi_2,\dots,\xi_7$ ausdrücken, und nach \Go{\Here-s-2-100}{\S.\,100}, II., nachdem die Curve $f$ durch ein vollständiges Siebener-System ihrer Doppeltangenten rational bestimmt ist, lassen sich dann die $a$ rational (mit nur numerischen Coëfficienten) durch die sieben Grössenpaare \Go{\Here-e-2-101-2}{(2)}
\[\xi_1, \Theta_1;\ \xi_2, \Theta_2;\ \dots;\ \xi_7, \Theta_7\]
ausdrücken. Da diese aber ganz beliebig gegeben sein können, so muss die Gleichung \Go{\Here-e-2-101-6}{(6)} durch diese Substitutionen in eine Identität übergehen. Die Gleichung \Go{\Here-e-2-101-6}{(6)} muss also auch richtig bleiben, wenn man darin die $\xi_1,\xi_2,\dots,\xi_7$ durch ein anderes Siebener-System oder auch durch dasselbe in anderer Ordnung ersetzt, und gleichzeitig unter den $\xi_{12},\dots$ die durch die Formel \Go{\Here-e-2-101-5}{(5)} vorgeschriebene Permutation vornimmt, d.\,h. wenn man unter den Wurzeln der Doppeltangentengleichung eine Permutation der Gruppe $P$ ausführt.

\NextFolio{2}{384}\WSec{2}{102}{Darstellung der Gruppe.}{Darstellung der Gruppe.}
Der Grad der Gruppe $P$ ist sofort anzugeben. Da es 288 vollständige Siebener-Systeme giebt, und da die Elemente eines solchen Systemes auf $\Pi(7)$ Arten permutirt werden können, so ist der Grad der Gruppe:
\[288\,\Pi(7) = 36\,\Pi(8) = 1\,451\,520.\]

Bei der Bildung der Permutationen der Wurzeln benutzen wir zweierlei Bezeichnung. Zunächst
\Weq{}{1}{\xi_1,\ \xi_2,\ \dots,\ \xi_7,\ \xi_{ik},}
worin $i,k$ von 1 bis 7 geht, und die einheitliche Bezeichnung $[i\,k]$, wobei $i,k$ von 1 bis 8 geht, und wobei $\xi_1,\xi_2\dots$ durch $[1\,8],[2\,8],\dots$ zu bezeichnen sind.

Wenn wir nun zwei Ziffern aus der Reihe $1,2,\dots,7$ permutiren, z.\,B. 1 mit 2, so geht $\xi_1$ in $\xi_2$ über, und nach der Definition \Go{\Here-s-2-99}{\S.\,99} bleibt $\xi_{12}$ ungeändert, $\xi_{13}$ geht in $\xi_{23}$ über u.\,s.\,f.

Wenn wir also in der Reihe der Wurzeln $[i\,k]$ die Ziffern 1 bis 7 beliebig permutiren, so erhalten wir lauter Permutationen der Gruppe $P$.

Nun haben wir im \Go{\Here-s-2-100}{\S.\,100} gesehen\Sic{2x273}, dass bei der Anordnung in syzygetische und azygetische Tripel und in Folge dessen auch in Complexe und vollständige Systeme die Ziffer 8 mit den übrigen Ziffern 1 bis 7 vollständig gleichberechtigt auftritt, und da die Zuordnung der Wurzel $\xi_{ik}$ zu dem Paare $\xi_i\xi_k$ [durch die Formel \Go{\Here-e-2-101-5}{\S.\,101, (5)}] nach \Go{\Here-s-2-99}{\S.\,99} nur von dieser Anordnung abhängt, so können wir auch die Ziffern $1,2,\dots,7,8$ permutiren, ohne dass wir aus der Gruppe $P$ herauskommen. Es ist also in $P$ ein Theiler enthalten, der mit der symmetrischen Gruppe der Permutationen von acht Elementen isomorph ist, der also den Index 36 hat und den wir mit $S$ bezeichnen wollen.

Um die noch fehlenden Permutationen von $P$ zu bestimmen, lassen wir an Stelle des Siebener-Systemes $\xi_1,\dots,\xi_7$ ein neues vom Typus $\triangle\,\weberfourup$ treten, etwa so:
\Weq{e-2-102-2}{2}{\begin{pmatrix} [1\,8], & [2\,8], & [3\,8], & [4\,8], & [5\,8], & [6\,8]. & [7\,8] \\ {}[2\,3], & [3\,1], & [1\,2], & [4\,8], & [5\,8], & [6\,8], & [7\,8] \end{pmatrix},}
\NFolio{2}{385}und bezeichnen die hierdurch bedingte Permutation in doppelter Weise mit
\Weq{}{3}{\Pi_{1,2,3,8} = \Pi_{4,5,6,7},}
indem wir festsetzen, dass $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ und $\Pi_{\beta_1\beta_2\beta_3\beta_4}$ dasselbe bedeuten sollen, wenn $\beta_1,\beta_2,\beta_3,\beta_4$ irgend eine Permutation von $\alpha_1,\alpha_2,\alpha_3,\alpha_4$ ist, oder wenn $\alpha_1,\Br \alpha_2,\Br \alpha_3,\Br \alpha_4,\Br \beta_1,\Br \beta_2,\Br \beta_3,\Br \beta_4$ zusammen alle acht Ziffern umfassen.

Durch dies Zeichen ist die Vertauschung \Go{\Here-e-2-102-2}{(2)} eindeutig bezeichnet, und die Anzahl der verschiedenen Permutationen dieser Art beträgt genau 35, so dass wir die ganze Gruppe $P$ durch die Nebengruppen so darstellen können:
\Weq{e-2-102-4}{4}{P = S + \sum\, S\, \Pi_{\alpha_1\alpha_2\alpha_3\alpha_4},}
worin $\alpha_1,\alpha_2,\alpha_3,\alpha_4$ alle Systeme von vier Ziffern aus der Reihe $1,2,\dots,8$ durchlaufen, wobei eine beliebige Ziffer, z.\,B. $\alpha_4 = 8$, festgehalten werden kann.

Um den Einfluss von $\Pi_{1,2,3,8}$ auf irgend eine Wurzel $[i\,k]$ zu erkennen, genügt es, die drei Wurzeln $[1\,2], [1\,4], [4\,5]$ zu betrachten, weil $1,2,3$ einerseits, $4,5,6,7$ andererseits ganz gleichartig in $\Pi_{1,2,3,8}$ vorkommen.

Diese Vertauschungen erhält man einfach aus der Bemerkung, dass $[1\,2], [1\,4]$ nach \Go{\Here-s-2-99}{\S.\,99} die in dem Complex
\Weq{e-2-102-5}{5}{[2\,8][1\,2],\ [3\,8][1\,3],\ [4\,8][1\,4],\ [5\,8][1\,5],\ [6\,8][1\,6],\ [7\,8][1\,7]}
mit $[2\,8]$ und $[4\,8]$ verbundenen Wurzeln sind, und dass ebenso $[4\,5]$ die mit $[5\,8]$ verbundene Wurzel in dem Complexe
\Weq{e-2-102-6}{6}{[1\,8][1\,4],\ [2\,8][2\,4],\ [3\,8][3\,4],\ [5\,8][5\,4],\ [6\,8][6\,4],\ [7\,8][7\,4]}
ist. Durch die Vertauschung \Go{\Here-e-2-102-2}{(2)} gehen aber die Complexe \Go{\Here-e-2-102-5}{(5)} und \Go{\Here-e-2-102-6}{(6)} in folgende über, wie man leicht aus der Darstellung der Complexe im \Go{\Here-s-2-99}{\S.\,99} findet [der Complex \Go{\Here-e-2-102-5}{(5)} bleibt als Ganzes ungeändert]:
\[[3\,1][3\,8],\ [2\,1][2\,8],\ [4\,8][1\,4],\ [5\,8][5\,1],\ [6\,8][6\,1],\ [7\,8][7\,1]\]
\[\Tight [2\,3][1\,4],\ [3\,1][2\,4],\ [1\,2][3\,4],\ [5\,8][6\,7],\ [6\,8][5\,7],\ [7\,8][5\,6],\]
woraus man folgende durch $\Pi_{1,2,3,8}$ bewirkte Vertauschungen erhält:
\Weq{e-2-102-7}{7}{\begin{array}{l} [1\,2],\ [1\,4],\ [4\,5] \\ {}[3\,8],\ [1\,4],\ [6\,7]. \end{array}}

Aus \Go{\Here-e-2-102-2}{(2)} und \Go{\Here-e-2-102-7}{(7)} lässt sich nun folgende allgemeine und einfache Regel ableiten.

\NFolio{2}{386}3. \emph{Bedeuten $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4,\Br  \beta_1,\Br  \beta_2,\Br  \beta_3,\Br  \beta_4$ zusammen alle acht Ziffern, so hat man, um den Einfluss von}
\[\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4} = \Pi_{\beta_1\beta_2\beta_3\beta_4}\]
\emph{auf irgend eine Wurzel $[\mu\,\nu]$ zu bestimmen, zu unterscheiden, ob $\mu, \nu$ beide unter den $\alpha$ oder beide unter den $\beta$, oder ob die Ziffer $\mu$ unter den $\alpha$, $\nu$ unter den $\beta$ vorkommt. In den ersten Fällen geht $[\mu\,\nu]$ in $[\mu'\,\nu']$ über, wenn $\mu, \nu, \mu', \nu'$ entweder alle $\alpha$ oder alle $\beta$ bedeuten; im dritten Falle bleibt $[\mu\,\nu]$ ungeändert.}

In allen Fällen sind die Permutationen $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ nur vom $2^{\text{ten}}$ \emph{Grade}, führen also bei einmaliger Wiederholung zur Identität zurück.

Damit ist die Gruppe $P$ vollständig bestimmt und dargestellt, und um die Gesetze der Composition in $P$ festzustellen, sind nur noch wenige Formeln nöthig, die sich aus der oben aufgestellten Regel leicht ergeben. Dabei ist zu bemerken, dass man zwei von einander verschiedene der Permutationen $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ immer so annehmen kann, dass sie im Index zwei oder drei Ziffern gemein haben, da man, wenn sie nur eine Ziffer gemein haben, für den Index der einen seine Ergänzung nehmen kann.

Es möge nun
\[\sigma = \begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\]
irgend eine Permutation der acht Ziffern sein und $(\alpha, \beta)$ die Transposition der beiden Ziffern $\alpha$ und $\beta$, also ein Element aus $S$, bedeuten. Dann ist
\Weq{e-2-102-8}{8}{\Pi_{1,2,3,4}\,\sigma = \sigma\,\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4},}
\Weq{e-2-102-9}{9}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,3,4} = 1,}
\Weq{e-2-102-10}{10}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,3,5} = (4,5)\,\Pi_{1,2,3,4},}
\Weq{}{11}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,5,6} = (1,2)(3,4)(5,6)(7,8)\,\Pi_{1,2,7,8}.}

Man beweist diese Formeln leicht nach der Regel 3., wenn man die einzelnen Fälle durchgeht, wobei natürlich nur eine ganz kleine Zahl von Typen zu betrachten sind; so geht z.\,B. $[1\,4]$ durch $\Pi_{1,2,3,4}$ in $[2\,3]$, dies durch $\Pi_{1,2,3,5}$ in $[1\,5]$ über, und $[1\,5]$ wird durch $\Pi_{1,2,3,4}$ nicht mehr geändert, folglich bewirkt
\Weq{e-2-102-12}{12}{\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\,\Pi_{1,2,3,4}}
\NFolio{2}{387}die Vertauschung von $[1\,4]$ mit $[1\,5]$ in Uebereinstimmung mit der Formel \Go{\Here-e-2-102-10}{(10)}. Ebenso leicht erkennt man, dass z.\,B. $[1\,2]$ durch \Go{\Here-e-2-102-12}{(12)} nicht geändert wird.

\WSec{2}{103}{Einfachheit der Gruppe des Doppeltangentenproblems.}{Einfachheit der Gruppe des Doppeltangentenproblems.}
Die Darstellung der Gruppe $P$, die wir im vorigen Paragraphen entwickelt haben, liefert uns nun einen ganz einfachen Beweis dafür, dass diese Gruppe \emph{keinen Normaltheiler} hat, also nach unserer früher gebrauchten Ausdrucksweise \emph{einfach} ist, woraus dann folgt, dass die Gruppe nicht durch Adjunction von Irrationalitäten mit kleinerer Gruppe, also beispielsweise nicht durch cyklische Gleichungen erniedrigt werden kann.

Wir stellen $P$ in der Form \Go{\Here-e-2-102-4}{(4), \S.\,102}, dar:
\Weq{e-2-103-1}{1}{P = S + \sum\, S\, \Pi_{\alpha_1, \alpha_2, \alpha_3, \alpha_4},}
worin $S$ die ganze Gruppe aller Permutationen von acht Ziffern ist. Die Gruppe $S$ hat einen Normaltheiler $S'$ vom Index 2, nämlich die alternirende Gruppe der acht Ziffern, die ihrerseits einfach ist, und jeder Normaltheiler von $S$, der nicht aus der einzigen identischen Permutation besteht, muss die ganze Gruppe $S'$ enthalten. Wir setzen
\Weq{}{2}{S = S' + S'',}
worin $S'' = S'\sigma$ ist, wenn $\sigma$ irgend eine Permutation der zweiten Art, z.\,B. eine Transposition bedeutet.

Wir nehmen jetzt an, es sei $Q$ ein Normaltheiler von $P$, der nicht aus der einzigen identischen Substitution besteht.

Der grösste gemeinschaftliche Theiler von $Q$ und $S$ ist dann ein Normaltheiler von $S$, und muss daher, wenn er nicht die identische Gruppe ist, die Gruppe $S'$ enthalten. Daraus folgt:

1. \emph{Wenn $Q$ eine nicht identische Permutation aus $S$ enthält, so enthält $Q$ die ganze Gruppe $S'$.}

Wir beweisen sodann, dass $Q$, wenn es die Gruppe $S'$ enthält, mit $P$ identisch sein muss.

Wenn nämlich $Q$ die ganze Gruppe $S'$ enthält, so enthält
\NFolio{2}{388}es als Normaltheiler von $P$ auch, wenn $(4,5,6)$ ein dreigliedriger Cyklus aus $S'$ ist [nach \Go{\Here-e-2-102-8}{\S.\,102, (8)}, \Go{\Here-e-2-102-10}{(10)}]:
\[\Pi_{1,2,3,5}\,(5,4,6)\,\Pi_{1,2,3,5} = (5,4,6)\,\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\]
\[\Tight = (5,4,6)(4,5)\,\Pi_{1,2,3,4},\]
und folglich auch
\[S'(4,5)\,\Pi_{1,2,3,4} = S''\,\Pi_{1,2,3,4}.\]

Ist nun
\[\sigma = \begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\]
eine Permutation aus $S$, in der $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4$ beliebig gegeben sind, so kann man die Anordnung der $\alpha_5,\Br  \alpha_6,\Br  \alpha_7,\Br  \alpha_8$ noch so wählen, dass $\sigma$ nach Belieben zu $S'$ oder zu $S''$ gehört. Wählt man $\sigma$ in $S'$ und beachtet, dass dann $S'' = S''\sigma^{-1}$ ist, so ergiebt sich, dass auch
\[S''\,\sigma^{-1}\,\Pi_{1,2,3,4}\,\sigma = S''\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\]
in $Q$ enthalten sein muss. Nun ist aber auch
\[\Pi_{1,2,3,4}\,(3,5)(4,6)\,\Pi_{1,2,3,4} = (3,5)(4,6)\,\Pi_{1,2,5,6}\,\Pi_{1,2,3,4}\]
\[\Tight = (3,5)(4,6)(1,2)(3,4)(5,6)(7,8)\,\Pi_{1,2,7,8}\]
\[\Tight = (1,2)(3,6)(4,5)(7,8)\,\Pi_{1,2,7,8},\]
und da $(1,2)(3,6)(4,5)(7,8)$ zu $S'$ gehört, so enthält $Q$ auch $S'\,\Pi_{1,2,7,8}$, und folglich, wie oben, alle $S'\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}$, also auch alle $S\,\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$, und mithin auch
\[S\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4} = S,\]
d.\,h. $Q$ umfasst die ganze Gruppe $P$. Daraus folgt in Verbindung mit 1.:

2. \emph{Wenn ein Normaltheiler $Q$ von $P$ ausser der identischen Permutation noch irgend eine Permutation mit $S$ gemein hat, so ist $Q$ mit $P$ identisch.}

Es kann nun ferner die Frage sein, ob $Q$ eine Permutation aus einer der Nebengruppen von \Go{\Here-e-2-103-1}{(1)}, also ein Element von der Form $\sigma\,\Pi_{1,2,3,4}$ enthalten kann, ohne mit $P$ identisch zu sein. Ist zunächst $\sigma = 1$, enthält also $Q$ das Element $\Pi_{1,2,3,4}$, so enthält es als Normaltheiler von $P$ auch alle anderen $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$, wie aus der Formel \Go{\Here-e-2-102-8}{\S.\,102, (8)} zu ersehen ist, und damit auch $\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\,\Pi_{1,2,3,4} = (4,5)$, und ist also nach 2. mit $P$ identisch.

\NFolio{2}{389}Ist aber $\sigma$ von 1 verschieden, so kann man ein Ziffernpaar $\alpha, \beta$, beide unter den $1,2,3,4$ oder beide unter den $5,6,7,8$, so wählen, dass die Transposition
\[\sigma\,(\alpha,\beta)\,\sigma^{-1} = (\alpha', \beta')\]
von $(\alpha, \beta)$ verschieden ist. Denn nimmt man zunächst für $\alpha$ eine durch $\sigma^{-1}$ veränderte Ziffer, so ist $\alpha'$ von $\alpha$ verschieden (Bd.~I, \Go{\Here-s-1-154}{\S.\,154}, 6.), wählt man dann für $\beta$ eine Ziffer, die durch $\sigma^{-1}$ nicht in $\alpha$ übergeht und die mit $\alpha$ zugleich in der ersten oder in der zweiten Hälfte der acht Ziffern vorkommt, die gewiss immer existirt, weil nur eine Ziffer durch $\sigma^{-1}$ in $\alpha$ übergeht, so ist $(\alpha', \beta')$ von $(\alpha, \beta)$ verschieden. Dann folgt aber, dass in der Gruppe $Q$ das Element $(\alpha,\beta)\,\sigma\,\Pi_{1,2,3,4}\,(\alpha,\beta)$, und folglich auch [nach \Go{\Here-e-2-102-8}{\S.\,102, (8)}, \Go{\Here-e-2-102-9}{(9)}]
\[(\alpha,\beta)\,\sigma\,\Pi_{1,2,3,4}\,(\alpha,\beta)\,\Pi_{1,2,3,4}\,\sigma^{-1} = (\alpha,\beta)\,\sigma\,(\alpha,\beta)\,\sigma^{-1} = (\alpha,\beta)(\alpha',\beta')\]
vorkommt, und dies ist eine von der Identität verschiedene Permutation aus $S$. Damit ist also bewiesen:

3. \emph{Die Gruppe $P$ der Doppeltangentengleichung ist einfach.}

Als specielle Anwendung können wir hervorheben, dass die Gruppe $P$ unter den 28 Wurzeln der Doppeltangentengleichung nur Permutationen der ersten Art bewirken kann, und dass folglich \emph{die Discriminante dieser Gleichung ein Quadrat} ist.

Bezeichnen wir nämlich für den Augenblick mit $G$ die Gruppe aller Permutationen der 28 Wurzeln und mit $A$ die darin als Normaltheiler enthaltene alternirende Gruppe, so ist der grösste gemeinschaftliche Theiler von $A$ und $P$ ein Normaltheiler von $P$ und muss also mit $P$ identisch sein; d.\,h. $P$ ist in $A$ enthalten.

Wenn man die Gruppe der Permutationen aufsucht, die eine der Wurzeln der Doppeltangentengleichung, etwa $[1\,2]$, ungeändert lassen, so findet man eine Gruppe, die für die übrigen 27 Wurzeln noch transitiv ist\footnote{Diese Gruppe ist nach einem geometrischen Satze von Geiser isomorph mit der Gruppe der Gleichung $27^{\text{sten}}$ Grades, von der die Lösung des Problems der 27 Geraden auf einer Fläche dritter Ordnung abhängt. (Mathem. Annalen, Bd.~I.).}.

\NFolio{2}{390}Um dies nachzuweisen, genügt es zu zeigen, dass durch die
Permutationen dieser Gruppe irgend eine Wurzel, etwa [1\ 3], in
jede andere (mit Ausnahme von [1\ 2]) übergehen kann. Nun
geht aber [1,\,3]
durch Permutationen der Gruppe $S$, durch die
1, 2 ungeändert bleiben, in [1\ 4], \dots, [1\ 8] über; ebenso [2\ 3] in
[2\ 4], \dots, [2\ 8]. Es bleibt also noch zu zeigen, dass man [1\ 3]
auch in [2\ 3] und in [4\ 5] überführen kann. Dies zeigt aber
der Anblick der drei folgenden vollständigen Siebener-Systeme:
\[\begin{aligned}
&[1\ 2]\ [1\ 3]\ [1\ 4]\ [1\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8]\\
&[1\ 2]\ [2\ 3]\ [2\ 4]\ [2\ 5]\ [2\ 6]\ [2\ 7]\ [2\ 8]\\
&[1\ 2]\ [4\ 5]\ [3\ 4]\ [3\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8].
\end{aligned}\]

Die Gruppe $P$ ist hiernach zweifach transitiv. Sie kann
aber nicht mehr als zweifach transitiv sein. Denn lässt man
zwei Wurzeln ungeändert, so kann eine mit diesen beiden syzygetische
Wurzel nicht in eine azygetische übergeführt werden.
Durch Adjunction von zwei Wurzeln wird die Doppeltangentengleichung
reducibel. Es löst sich ein Factor $10^{\text{ten}}$ Grades ab,
dessen Wurzeln mit den beiden gegebenen einen Steiner'schen
Complex bilden (die Function $X$ im Satze 1., \Go{\Here-s-2-101}{\S.\,101}).

Unter den Divisoren der Gruppe $P$ ist besonders die
Gruppe $S$ vom Index 36 bemerkenswerth. Diese Gruppe ist noch
transitiv, weil durch sie [1\ 2] in jede beliebige Wurzel $[\varkappa\ \lambda]$
übergeführt werden kann. Sie ist aber nur noch einfach transitiv,
weil bei festgehaltenem [1\ 2] die Wurzel [1\ 3] nicht mehr
in [4\ 5] übergehen kann.

Durch Adjunction \emph{einer} Wurzel einer Gleichung $36^{\text{sten}}$ Grades
wird also die Gruppe der Doppeltangentengleichung auf die
Gruppe einer allgemeinen Gleichung $8^{\text{ten}}$ Grades reducirt.

Setzt man z.\,B.
\[v_1 = [1\ 2]\ [1\ 3]\ [1\ 4]\ [1\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8],\]
und definirt entsprechend $v_2, v_3, \dots, v_8$, so ist jede symmetrische
Function dieser acht Grössen, z.\,B.
\[u = v_1 + v_2 + v_3 + v_4 + v_5 + v_6 + v_7 + v_8,\]
Wurzel einer Gleichung $36^{\text{sten}}$ Grades. Adjungirt man dem
Problem die Grösse $u$, so werden die $v_1, v_2, \dots, v_8$ die Wurzeln
einer Gleichung $8^{\text{ten}}$ Grades, die keinen Affect hat.

\NextFolio{2}{391}\WSec{2}{104}{Realität der Doppeltangenten.}{Realität der Doppeltangenten.}
Wir wollen noch die Frage erörtern, wie sich bei einer
reellen Curve vierter Ordnung ohne singulären Punkt die Doppeltangenten
in Bezug auf ihre Realität verhalten können. Wir
nehmen also jetzt die Coëfficienten der Gleichung der Curve
vierter Ordnung reell an, d.\,h. wir setzen einen reellen Rationalitätsbereich
voraus.

Wenn dann eine Doppeltangente $\xi$ imaginär ist, so muss
auch die conjugirte Gerade $\xi'$ Doppeltangente sein.

Wenn wir in einer rationalen Gleichung zwischen den Wurzeln
der Doppeltangentengleichung jede imaginäre Wurzel durch
die conjugirte ersetzen, so entsteht wieder eine richtige Gleichung.
Es folgt daraus, dass zu syzygetischen oder azygetischen
Systemen vom
Doppeltangenten\Sic{2x274} conjugirte Systeme desselben
Charakters gehören, die man erhält, wenn man überall $i$ durch
$-i$ ersetzt.

Ein Steiner'scher Complex $C$ geht daher durch Uebergang
von $i$ zu $-i$ in einen Steiner'schen Complex $C'$ über und wir
unterscheiden zwei Fälle:

Ist $C$ mit $C'$ identisch, so nennen wir $C = C'$ einen \emph{reellen
Complex}.

Ist aber $C$ von $C'$ verschieden, so bilden sie ein \emph{conjugirtes
Complexpaar}.

Die Paare eines reellen Complexes bestehen entweder aus
zwei reellen Doppeltangenten oder es sind conjugirte Paare $\xi, \xi'$,
oder sie enthalten zwei nicht conjugirte imaginäre Doppeltangenten
$\xi, \eta$. Im letzteren Falle muss dann im Complex auch
das aus den conjugirten Doppeltangenten $\xi', \eta'$ gebildete Paar
vorkommen. Zwei solche Paare $(\xi, \eta)$, $(\xi', \eta')$ wollen wir ein
\emph{conjugirtes Doppelpaar} nennen.

Niemals kommt in einem reellen Complexe eine reelle
Wurzel $x$ mit einer imaginären $\xi$ gepaart vor, weil sonst neben
dem Paare $(x, \xi)$ auch das conjugirte Paar $(x, \xi')$ in demselben
Complexe vorkommen müsste, was unmöglich ist, da diese beiden
Paare ein gemeinschaftliches Element $x$ enthalten würden.

Ein Aronhold'sches Siebener-System $S$ geht durch Vertauschung
aller seiner Elemente mit den conjugirten in ein ebensolches
\NFolio{2}{392}System $S'$ über, und wir nennen ein solches System
\emph{reell}, wenn $S$ mit $S'$ identisch ist. Ein reelles Siebener-System
enthält daher zu jeder in ihm vorkommenden Wurzel $\xi$ die conjugirte
$\xi'$, und muss folglich wenigstens eine, immer aber eine
ungerade Anzahl von reellen Doppeltangenten enthalten.

Wir leiten jetzt der Reihe nach die Hauptsätze ab:

1. \emph{Es können nicht alle Doppeltangenten imaginär sein.}

Es sei nämlich $\xi, \xi'$ ein conjugirtes Paar und $\eta$ eine dritte
imaginäre Doppeltangente, so dass die drei $\xi, \xi', \eta$ \emph{azygetisch}
sind. (Dies wäre sicher möglich, wenn alle Doppeltangenten
imaginär wären.) Ist $\eta'$ zu $\eta$ conjugirt, so haben wir die beiden
azygetischen Tripel:
\[\xi,\ \xi',\ \eta;\quad \xi,\ \xi',\ \eta'.\]

Da hiernach in dem durch das Paar $\xi\eta$ bestimmten Steiner'schen
Complexe $\xi'$ nicht vorkommt, so ist dieser Complex
imaginär.

Wir stellen ihn mit seinem conjugirten Complexe zusammen:
\Weq{}{1}{\begin{aligned}
&1)\quad \xi\eta,\ \xi_1\eta_1,\ \xi_2\eta_2,\ \xi_3\eta_3,\ \xi_4\eta_4,\ \xi_5\eta_5\\
&2)\quad \xi'\eta',\ \xi_1'\eta_1',\ \xi_2'\eta_2',\ \xi_3'\eta_3',\ \xi_4'\eta_4',\ \xi_5'\eta_5',
\end{aligned}}
indem wir unter $\xi_i', \eta_i'$ die zu $\xi_i, \eta_i$ conjugirten Elemente verstehen,
so dass, falls $\xi_i$ reell ist, $\xi_i = \xi_i'$ zu setzen ist, und umgekehrt
auch aus $\xi_i = \xi_i'$ folgt, dass $\xi_i$ reell ist.

Es sind nun zwei Möglichkeiten zu unterscheiden. Wenn
\emph{erstens} die Complexe 1), 2) ein syzygetisches Paar bilden (\Go{\Here-s-2-97}{\S.\,97}),
so haben sie vier syzygetische Elemente gemein. Darunter
können $\xi, \eta, \xi', \eta'$ nicht vorkommen, und wir beschränken daher
die Allgemeinheit nicht, wenn wir annehmen, es seien $\xi_1, \eta_1, \xi_2, \eta_2$
die gemeinschaftlichen Elemente. Diese können in ihrer Gesammtheit
aber nicht verschieden sein von $\xi_1', \eta_1', \xi_2', \eta_2'$, da der
Uebergang zu den accentuirten Buchstaben, d.\,h. zu den conjugirt
imaginären Grössen, wodurch 1) in 2) übergeht, überall
gestattet ist.

Nun ist die Annahme $\xi_1 = \eta_1'$ ausgeschlossen, weil daraus
$\xi_1' = \eta_1$ folgen würde und 1) von 2) nicht verschieden wäre.

Ist $\xi_1 = \xi_1'$, so ist $\xi_1$ \emph{reell}.

Ist aber $\xi_1 = \xi_2'$, $\xi_2 = \xi_1'$,
so ist $\eta_1 = \eta_1'$, also $\eta_1$ \emph{reell},
und davon ist die Annahme $\xi_1 = \eta_2'$, $\xi_1' = \eta_2$, $\xi_2 = \xi_2'$ nicht
wesentlich verschieden.

\NFolio{2}{393}Dieser Fall führt also immer auf eine reelle Doppeltangente.

Wenn aber \emph{zweitens} das Complexpaar 1), 2) \emph{azygetisch} ist, so
enthält jedes Paar des einen Complexes ein Element, was auch im
anderen Complexe vorkommt, und ein Element, was im anderen nicht
vorkommt. Kommt also etwa $\eta$ im Complexe 2) vor, so können wir,
ohne Beeinträchtigung der Allgemeinheit $\eta = \eta_1'$, $\eta' = \eta_1$
annehmen, und erhalten folgende Paare in 1) und 2)
\Weq{}{2}{\begin{array}{rl}
1) & \xi\eta,\ \xi_1\eta' \\
2) & \xi_1'\eta,\ \xi'\eta'.
\end{array}}

Wenn ferner $\eta_2$ in 1) und 2) vorkommt, so kann $\eta_2$ nicht gleich
$\xi_2'$ sein, weil sonst 1) das Paar $\xi_2\xi_2'$ enthielte und folglich
reell wäre.

Wenn $\eta_2 = \eta_2'$ ist, so ist $\eta_2$ \emph{reell}. Ist aber $\eta_2$ gleich
einem Element der drei letzten Paare von 2), so können wir es ohne
Beschränkung $= \eta_3'$ annehmen, also $\eta_2 = \eta_3'$, $\eta_3 = \eta_2'$.

Dann sind aber nach dem Satze \Go{\Here-s-2-96}{\S.\,96}, 3. sowohl $\eta, \eta_2, \eta_2'$ als
$\eta, \eta', \eta_2$ azygetisch. Die beiden Paare $\eta\eta_2$, $\eta'\eta_2'$
bestimmen zwei Complexe, deren zweiter weder $\eta$ noch $\eta_2$ enthält,
und die daher ein \emph{syzygetisches Paar} bilden. Damit sind wir auf
die erste Annahme zurückgeführt und unser Satz 1. ist bewiesen.

Es giebt also immer mindestens \emph{zwei reelle} Doppeltangenten.

2. \emph{Es giebt immer mindestens ein System von vier reellen
syzygetischen Doppeltangenten.}

Beim Beweise dieses Satzes gehen wir aus von einem nach 1. immer
existirenden reellen Paare $x\,y$, und betrachten den reellen Complex,
der durch dies Paar bestimmt ist. Da die conjugirten Doppelpaare je
zwei Paare sind, so muss unter den sechs Paaren dieses Complexes
entweder ein zweites reelles Paar vorkommen, und dann trifft der Satz
2. zu, oder er muss ein conjugirtes Paar $\xi\xi'$ enthalten.

Im letzteren Falle betrachten wir das durch diese beiden Paare
bestimmte syzygetische Complextripel, in dem alle 28 Doppeltangenten
vorkommen (\Go{\Here-s-2-97}{\S.\,97}, 4.):
\[\begin{array}{rl}
1) & x\,y,\ \xi\xi' \\
2) & x\xi,\ y\xi',\ \xi_1\eta_1 \\
3) & x\xi',\ y\xi,\ \xi_1'\eta_1',
\end{array}\]
\NFolio{2}{394}von denen die beiden letzten conjugirt imaginär sind, und folglich, da
sie ausser $x, y, \xi, \xi'$ kein gemeinschaftliches Element haben, nur
noch imaginäre Paare enthalten, von denen wir eins, $\xi_1\eta_1$, nebst
dem dazu conjugirten $\xi_1'\eta_1'$ mit aufgeführt haben.

Es genügt demnach, wenn wir die Existenz von einer weiteren reellen
Doppeltangente beweisen können. Denn diese muss dann in 1) vorkommen
und muss in diesem Complexe zu einem reellen Paare gehören.

Jetzt bilden wir noch die beiden conjugirten Complexe:
\[\begin{array}{rl}
4) & x\xi_1,\ \xi\eta_1 \\
5) & x\xi_1',\ \xi'\eta_1',
\end{array}\]
in denen $y$ gewiss nicht vorkommt, da sonst $x, \xi, y$ azygetisch wären
(\Go{\Here-s-2-96}{\S.\,96}, 3.). Aus demselben Grunde kommt $\xi$ nicht in 5) und $\xi'$
nicht in 4) vor.

Wenn nun \emph{zunächst} die Complexe 4) und 5) syzygetisch sind, so muss
$\xi_1$ in 5) und $\xi_1'$ in 4) vorkommen, und wenn 4) das Paar $p\xi_1'$
enthält, so muss in 5) das Paar $p\xi_1$ vorkommen. Es ist also $p$ mit
seinem conjugirten Elemente identisch, d.\,h. \emph{reell}.

Wenn \emph{zweitens} die Complexe 4) und 5) azygetisch sind, so kommen
$\xi_1, \xi$ nicht in 5) vor, und es muss $\eta_1$ in 5) enthalten sein.
Wenn $\eta_1$ in 5) mit einem imaginären Elemente $\xi_2'$ gepaart ist, und
wenn in 4) noch ein weiteres imaginäres Paar $\xi_3\eta_3$ vorkommt, so
setzen sich diese Complexe in folgender Weise fort:
\[\begin{array}{rl}
4) & x\xi_1,\ \xi\eta_1,\ \xi_2\eta_1',\ \xi_3\eta_3,\ \xi_3'\eta_4 \\
5) & x\xi_1',\ \xi'\eta_1',\ \xi_2'\eta_1,\ \xi_3'\eta_3',\ \xi_3\eta_4',
\end{array}\]
worin auch $\eta_4$ imaginär ist, und durch die accentuirten Buchstaben
immer die conjugirten Elemente zu den unaccentuirten verstanden sind.
Die beiden Complexe enthalten dann nur noch je ein Paar $\xi_5\eta_5$,
$\xi_5'\eta_5'$, die ein gemeinschaftliches Element enthalten müssen. Es
kann aber nicht $\xi_5 = \eta_5'$ sein, weil sonst auch $\xi_5' = \eta_5$, und
mithin beide Paare identisch wären. Also muss $\xi_5 = \xi_5'$ (oder
$\eta_5 = \eta_5'$) sein; d.\,h. eine dieser beiden Doppeltangenten
ist \emph{reell}, und damit ist unser Satz 2. bewiesen.

3. \emph{Wenn ausser den vier reellen Doppeltangenten $x, y, p, q$,
deren Existenz der Satz 2. behauptet, noch eine weitere vorhanden ist,
so existiren acht reelle Doppeltangenten, die in einem
Steiner'schen Complexe vier Paare bilden.}

\NFolio{2}{395}Wir bilden das reelle syzygetische Complextripel, in dem alle
Doppeltangenten vorkommen müssen:
\[\begin{array}{rl}
1) & x\,y,\ p\,q \\
2) & x\,p,\ y\,q \\
3) & x\,q,\ y\,p.
\end{array}\]

Ist eine fünfte reelle Doppeltangente $r$ vorhanden, so können wir
annehmen, sie komme im Complexe 1) vor. Dann muss aber dieser Complex
ein drittes reelles Paar $r\,s$ enthalten, und entweder ein viertes
reelles Paar, in welchem Falle der Satz 3. schon zutrifft, oder ein
conjugirtes Paar $\varrho\varrho'$.

Enthält der Complex 2) nicht lauter reelle Doppeltangenten, ein Fall,
in dem gleichfalls der Satz 3. zutreffen würde, so muss in 2) ein
imaginäres Paar $\xi\eta$ vorkommen, und danach betrachten wir also die
folgenden Complexe:
\[\begin{array}{rl}
1) & x\,y,\ p\,q,\ r\,s,\ \varrho\varrho' \\
2) & x\,p,\ y\,q,\ \xi\eta \\
4) & x\,r,\ y\,s.
\end{array}\]

Die beiden Complexe 2), 4) sind aber \emph{azygetisch}, da z.\,B. $r$ in 2)
nicht vorkommt [weil es in 1) vorkommt]. Folglich kann 4) auch nur
eine der beiden $\xi, \eta$ enthalten, und folglich können, da der Complex
4) reell ist, $\xi, \eta$ nicht conjugirt sein. Es ergiebt sich daraus für
2) und 4) je ein conjugirtes Doppelpaar, und wir haben:
\[\begin{array}{rl}
2) & x\,p,\ y\,q,\ \xi\eta,\ \xi'\eta' \\
4) & x\,r,\ y\,s,\ \xi\zeta,\ \xi'\zeta'.
\end{array}\]
worin $\zeta, \zeta'$ wieder ein Paar conjugirter Doppeltangenten bedeutet.

Nun bilden wir den sowohl mit 2) als mit 4) syzygetischen reellen
Complex
\[5)\quad \xi\xi',\ \eta\eta',\ \zeta\zeta',\]
der keines der Elemente $x, y, p, q, r, s$ enthalten kann, und ferner die
beiden conjugirt imaginären Complexe
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta \\
7) & x\xi',\ p\eta',\ r\zeta',
\end{array}\]
und 5), 6), 7) bilden ein \emph{azygetisches Tripel}. $y, q, s$ kommen in 6)
und 7) nicht vor, denn sonst müssten sie mit je zweien der $x, p, r$
azygetisch sein, was nach 2) und 4) unmöglich ist.
\NFolio{2}{396}Es ist also jeder der Complexe 6), 7) azygetisch mit dem Complexe 1),
und es muss also eine und nur eine der beiden Doppeltangenten
$\varrho, \varrho'$ in 6) vorkommen; ist dies $\varrho$, so ist $\varrho'$ in
7) enthalten. Ist $\varrho\sigma$ ein Paar von 6), so ist $\sigma$ von seinem
conjugirten $\sigma'$ verschieden, weil sonst $\sigma\varrho'$ in 7) und folglich
$\varrho\varrho'$ in 5) vorkommen müsste, was nicht der Fall ist. Also haben
wir, wenn $\tau, \tau'$ zwei weitere conjugirt imaginäre Doppeltangenten
sind, die Complexe:
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta,\ \varrho\sigma,\ \sigma'\tau \\
7) & x\xi',\ p\eta',\ r\zeta',\ \varrho'\sigma',\ \sigma\tau'.
\end{array}\]

Ist $t\lambda$ das letzte Paar des Complexes 6), so kommt das Paar
$t'\lambda'$ in 7) vor, und diese beiden Paare müssen ein gemeinsames
Element enthalten. Da aber $\lambda$ nicht gleich $t'$ sein kann, weil sonst
beide Paare identisch wären, so muss $t = t'$ (oder $\lambda = \lambda'$, was
nicht wesentlich verschieden ist) sein; es ist also $t$ reell, und es
wird:
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta,\ \varrho\sigma,\ \sigma'\tau,\ t\lambda \\
7) & x\xi',\ p\eta',\ r\zeta',\ \varrho'\sigma',\ \sigma\tau',\ t\lambda'.
\end{array}\]

Jetzt kehren wir zu dem syzygetischen Complextripel 1), 2), 3) zurück.
Da wir aus 6) schliessen, dass $x\,p\,t$ und $x\,r\,t$ azygetisch sind, so
kann $t$ weder in 2) noch in 3) vorkommen, und muss also in 1)
enthalten sein. Da aber 1) ein reeller Complex ist, so muss darin $t$
mit einer reellen Doppeltangente $u$ gepaart erscheinen, und der
Complex 1) wird
\[x\,y,\ p\,q,\ r\,s,\ t\,u,\]
wodurch unser Satz 3. bewiesen ist.

4. \emph{Wenn in einem Complexe fünf reelle Paare vorkommen, so
sind alle Doppeltangenten reell.}

Gehen wir aus von einem Complexe mit fünf reellen Paaren
\[1)\quad x_1y_1,\ x_2y_2,\ x_3y_3,\ x_4y_4,\ x_5y_5,\]
und nehmen zunächst an, dass ausser dem letzten Paare dieses
Complexes noch eine imaginäre Doppeltangente $\xi$ existire, dann ist
auch eine conjugirte Doppeltangente $\xi'$ vorhanden, und der durch das
Paar $\xi\xi'$ bestimmte reelle Complex 2) ist mit 1) syzygetisch [weil
$\xi$ und $\xi'$ nicht in 1) vorkommen]. Die vier gemeinschaftlichen
Elemente von 1) und 2) müssen aber reell
\NFolio{2}{397}sein, weil 2) als reeller Complex keine reelle Doppeltangente
mit einer imaginären gepaart enthalten kann.

Es sei also
\[2)\quad \xi\xi',\ x_1x_2,\ y_1y_2,\]
und daraus leiten wir die zwei Complexe her:
\[\begin{aligned}
3)&\quad x_1\xi,\ x_2\xi'\\
4)&\quad x_1\xi',\ x_2\xi,
\end{aligned}\]
die mit einander syzygetisch sind, und mithin ausser den vier
angegebenen kein Element gemein haben. Sie sind aber zugleich
conjugirt, und daher kann in 3) ausser $x_1, x_2$ keine reelle Doppeltangente
vorkommen. Nun sind aber 1) und 3) azygetisch, weil
$\xi$ in 1) nicht vorkommt; mithin muss aus jedem Paare von 1)
ein Element in 3) vorkommen. Also enthält 3) ausser $x_1, x_2$ noch
reelle Elemente, wodurch sich der Widerspruch ergiebt.

Wir schliessen daraus, dass die beiden Complexe, die durch
die Paare $x_1x_2$, $y_1y_2$ bestimmt sind und mit 1) ein syzygetisches
Complextripel ausmachen, \emph{nur reelle Elemente} enthalten.

Lassen wir einen dieser Complexe, etwa $x_1x_2$, an Stelle
von 1) treten und wiederholen dann unseren Schluss, so ergiebt
sich, dass überhaupt alle Doppeltangenten, also auch die des
letzten Paares von 1), reell sein müssen.

5. \emph{Wenn mehr als acht reelle Doppeltangenten
vorhanden sind, so giebt es sechzehn, die in
einem syzygetischen Complextripel je vier reelle
Paare bilden.}

Nehmen wir mehr als acht reelle Doppeltangenten an, so
können wir nach den Sätzen 3., 4. folgendes syzygetische Complextripel
zusammenstellen:
\[\begin{aligned}
1)&\quad x_1y_1,\ x_2y_2,\ x_3y_3,\ x_4y_4\\
2)&\quad x_1x_2,\ y_1y_2,\ z_1z_2\\
3)&\quad x_1y_2,\ x_2y_1,
\end{aligned}\]
worin die $x_i, y_i, z_i$ reell sind.

Damit verbinden wir den Complex
\[4)\quad x_1z_1,\ x_2z_2,\]
der mit 1) azygetisch ist, und daher aus den Paaren $x_3y_3, x_4y_4$
je ein und nur ein Element enthalten kann, etwa $x_3$ und $x_4$.
Da aber 4) ein reeller Complex ist, so muss es zwei weitere
\NFolio{2}{398}reelle Doppeltangenten $z_3, z_4$ geben, so dass der Complex 4) sich
so fortsetzt:
\[4)\quad x_1z_1,\ x_2z_2,\ x_3z_3,\ x_4z_4;\]
$z_3$ und $z_4$ kommen nicht in 2) und auch nicht in 1) vor, und
müssen also in 3) enthalten sein.

Sie können auch in 3) nicht gepaart vorkommen, weil
$x_1, z_3, z_4$ azygetisch sind. Hieraus schliessen wir, wenn $t_3, t_4$ zwei
weitere reelle Doppeltangenten sind, auf folgende Zusammensetzung
des Complexes 3):
\[3)\quad x_1y_2,\ x_2y_1,\ z_3t_3,\ z_4t_4.\]

Betrachtet man nun an Stelle des Complexes 4) den Complex
\[5)\quad x_1z_3,\ y_2t_3,\]
so kann man genau ebenso auf ein viertes reelles Paar $u_1u_2$ im
Complex 2) schliessen, und damit ist 5. bewiesen.

Fassen wir das Ergebniss zusammen, so erkennen wir, dass
in Bezug auf die Realität der Doppeltangenten einer reellen
Curve vierter Ordnung nur vier Fälle möglich sind:

1) \emph{Vier reelle syzygetische Doppeltangenten.}

2) \emph{Acht reelle Doppeltangenten}, und zwar vier Paare
eines Steiner'schen Complexes.

3) \emph{Sechzehn reelle Doppeltangenten}, die in einem
syzygetischen Complextripel je vier reelle Paare bilden.

4) \emph{Achtundzwanzig reelle Doppeltangenten.}

\WSec{2}{105}{Beweis der Existenz der vier Fälle.}{Beweis der Existenz der vier Fälle.}
Wir haben im vorigen Paragraphen zunächst nur bewiesen,
dass es keine anderen als die Fälle 1), 2), 3), 4) geben kann.
Dass diese vier Fälle aber wirklich alle möglich sind, ist jetzt
auch leicht zu zeigen, auf Grund des Satzes \Go{\Here-s-2-100}{\S.\,100}, nach dem
man aus sieben beliebig gegebenen geraden Linien auf \emph{rationalem
Wege} eine Curve vierter Ordnung ableiten kann, für
die die gegebenen Linien ein Aronhold'sches System bilden,
aus dem sich alle Doppeltangenten \emph{rational} ableiten lassen.

Unter den sieben gegebenen geraden Linien können auch
imaginäre vorkommen, und als Bedingung der Realität der Curve
\NFolio{2}{399}(d.\,h. der Coëfficienten in ihrer Gleichung) ergiebt sich die, dass
das System, was man erhält, wenn man jede imaginäre Gerade
durch ihre conjugirte ersetzt, wieder ein Aronhold'sches System
derselben Curve ist. Denn dann ändern sich die Coëfficienten
nicht, wenn $i$ durch $-i$ ersetzt wird.

Die Curve wird also gewiss reell, wenn in dem gegebenen
Siebener-Systeme zu jeder imaginären Geraden die conjugirte
vorkommt; dann bilden sie ein \emph{reelles Siebener-System}.

Ein solches reelles System kann nun enthalten:

1) eine reelle, drei Paar conjugirt imaginäre Geraden;

2) drei reelle und zwei Paar conjugirt imaginäre Geraden;

3) fünf reelle und ein Paar conjugirt imaginäre Geraden;

4) sieben reelle Geraden.

Wir werden sehen, dass diese vier Annahmen in derselben
Ordnung zu den im vorigen Paragraphen aufgezählten vier
Fällen führen.

Dieser Nachweis wird sehr einfach, wenn man sich der
Bezeichnungsweise der Doppeltangenten, die wir im \Go{\Here-s-2-99}{\S.\,99} dargelegt
haben, bedient, nach der wir die Steiner'schen Complexe
unmittelbar aus der Bezeichnung bilden können.

1) Im ersten Falle bezeichnen wir die gegebenen sieben
Geraden mit
\[0,\ 1,\ 1',\ 2,\ 2',\ 3,\ 3',\]
setzen $0$ als reell voraus, $1$ mit $1'$, $2$ mit $2'$, $3$ mit $3'$ conjugirt
imaginär. Die übrigen 21 Doppeltangenten werden dann durch
die Zeichen $[01], [01'], [11'], \dots$ bezeichnet.

Nach der Vorschrift des \Go{\Here-s-2-99}{\S.\,99} erhalten wir die beiden
folgenden Steiner'schen Complexe:
\[\EqTo{e-2-105-1}\begin{aligned}
(1)&\quad 0[01],\ 1'[11'],\ 2[12],\ 2'[12'],\ 3[13],\ 3'[13']\\
(1')&\quad 0[01'],\ 1[11'],\ 2[1'2],\ 2'[1'2'],\ 3[1'3],\ 3'[1'3'].
\end{aligned}\]

Der zu \Go{\Here-e-2-105-1}{(1)} conjugirte Complex muss die Elemente $0,1,2,2',3,3'$
enthalten, und ist also nach \Go{\Here-s-2-98}{\S.\,98}, 7. mit (1') identisch, der
diese sechs Elemente gleichfalls enthält.

Daraus folgt, dass $[11']$ reell ist, und dass
\[\begin{aligned}
&{}[01]\quad [01']\\
&{}[12]\quad [1'2']\\
&{}[12']\quad [1'2]
\end{aligned}\]
\NFolio{2}{400}conjugirte Paare sind. Da man in dieser Betrachtung 1 mit 2
und 3 vertauschen kann, so folgt, dass $0, [11'], [22'], [33']$
reell und alle übrigen Doppeltangenten imaginär sind.

Nach \Go{\Here-s-2-99}{\S.\,99} können wir leicht einen Steiner'schen Complex
bilden, der die vier reellen Doppeltangenten enthält:
\[0[11'],\ [22'][33'],\ 1[01'],\ 1'[01],\ [23][2'3'],\ [23'][2'3],\]
woraus noch zu sehen ist, dass dieser Complex ausser den reellen
Paaren zwei conjugirte Paare und ein conjugirtes Doppelpaar
enthält.

Dies ist also der Fall 1) des vorigen Paragraphen.

2) Es seien die sieben gegebenen Geraden:
\[0,\ 1,\ 2,\ 3,\ 3',\ 4,\ 4',\]
und darin $0, 1, 2$ reell, $3$ zu $3'$ und $4$ zu $4'$ conjugirt. Wir
bilden drei Complexe:
\[\EqTo{e-2-105-0}\EqTo{e-2-105-3}\begin{aligned}
(0)&\quad 1[01],\ 2[02],\ 3[03],\ 3'[03'],\ 4[04],\ 4'[04']\\
(3)&\quad 0[03],\ 1[13],\ 2[23],\ 3'[33'],\ 4[34],\ 4'[34']\\
(3')&\quad 0[03'],\ 1[13'],\ 2[23'],\ 3[33'],\ 4[3'4],\ 4'[3'4'].
\end{aligned}\]

Der zu \Go{\Here-e-2-105-0}{(0)} conjugirte Complex enthält $1, 2, 3, 3', 4, 4'$ und
ist folglich mit \Go{\Here-e-2-105-0}{(0)} identisch, d.\,h. der Complex \Go{\Here-e-2-105-0}{(0)} ist reell.
Daraus folgt, dass $[01], [02]$ reell, $[03]$ mit $[03']$ und $[04]$
mit $[04']$ conjugirt ist. Ferner ergiebt sich auf die gleiche
Weise, dass \Go{\Here-e-2-105-3}{(3)}, (3') conjugirte Complexe sind, und dass also
$[33']$ reell, $[34]$ mit $[3'4']$, $[34']$ mit $[3'4]$ conjugirt imaginär
sind. Da man 0, 1, 2 beliebig vertauschen darf, und ebenso 3
mit 4, so erhalten wir folgende Zusammenstellung:

\emph{Reelle Doppeltangenten:}
\[0,\ 1,\ 2,\ [12],\ [20],\ [01],\ [33'],\ [44'].\]

\emph{Conjugirte Paare:}
\[\begin{aligned}
3\ \ 4 &\quad [03][04][13][14][23][24][34][34']\\
3'\ 4' &\quad [03'][04'][13'][14'][23'][24'][3'4'][3'4].
\end{aligned}\]

Der Steiner'sche Complex, der vier reelle Paare enthält,
ist hier
\[0[12],\ 1[20],\ 2[01],\ [33'][44'],\ [34][3'4'],\ [34'][3'4],\]
und er enthält noch zwei conjugirte Paare. Dies ist also der
Fall 2) des \Go{\Here-s-2-104}{\S.\,104}.

\NFolio{2}{401}3) Es seien die gegebenen Linien:
\[0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 5',\]
und davon 0, 1, 2, 3, 4 reell, 5 und 5' conjugirt imaginär. Die
Betrachtung der drei Complexe:
\[\EqTo{e-2-105-0-2}\begin{aligned}
(0)\quad & 1\,[1\,0],\ 2\,[2\,0],\ 3\,[3\,0],\ 4\,[4\,0],\ 5\,[5\,0],\ 5'\,[5'\,0] \\
(5)\quad & 0\,[0\,5],\ 1\,[1\,5],\ 2\,[2\,5],\ 3\,[3\,5],\ 4\,[4\,5],\ 5'\,[5'\,5] \\
(5')\quad & 0\,[0\,5'],\ 1\,[1\,5'],\ 2\,[2\,5'],\ 3\,[3\,5'],\ 4\,[4\,5'],\ 5\ [5\,5'],
\end{aligned}\]
von denen der erste reell, die beiden anderen conjugirt imaginär
sind, und der durch Vertauschung von 0, 1, 2, 3, 4 aus \Go{\Here-e-2-105-0-2}{(0)} abgeleiteten
giebt, genau wie oben, folgendes Resultat:

\emph{Reelle Doppeltangenten:}
\[\begin{aligned}
&0,\quad 1,\quad 2,\quad 3,\quad 4,\quad [0\,1],\ [0\,2],\ [0\,3] \\
&[0\,4]\ [1\,2],\ [1\,3]\ [1\,4],\ [2\,3],\ [2\,4],\ [3\,4],\ [5\,5'].
\end{aligned}\]

\emph{Conjugirte Paare:}
\[\begin{aligned}
&5,\ [0\,5],\ [1\,5],\ [2\,5],\ [3\,5],\ [4\,5] \\
&5',\ [0\,5'],\ [1\,5'],\ [2\,5'];\ [3\,5'],\ [4\,5'],
\end{aligned}\]
und wir finden ein syzygetisches Complextripel:
\[\begin{aligned}
&0,\quad 1,\quad [0\,2][1\,2],\ [0\,3][1\,3],\ [0\,4][1\,4\,],\ [0\,5][1\,5\,],\ [0\,5'][1\,5'] \\
&2,\quad 3,\quad [0\,2][0\,3],\ [1\,2][1\,3],\ [4\,2][4\,3\,],\ [2\,5][3\,5\,],\ [2\,5'][3\,5'] \\
&[0\,1],\ [2\,3],\ [0\,2][1\,3],\ [0\,3][1\,2],\quad 4\ \ [5\,5'],\quad 5\ \ [4\,5'],\quad 5'\ \ [4\,5],
\end{aligned}\]
von denen jeder Complex noch vier reelle Paare und ein imaginäres Doppelpaar enthält. Solcher Tripel lassen sich aber noch
mehrere bilden, da man 0, 1, 2, 3, 4 beliebig vertauschen darf.
Dies ist der dritte Fall von \Go{\Here-s-2-104}{\S.\,104}.

4) Dass endlich, wenn wir alle Elemente des gegebenen
Siebener-Systemes reell voraussetzen, auch alle übrigen Doppeltangenten
reell ausfallen, ist eine unmittelbare Folge der rationalen
Darstellung (\Go{\Here-s-2-100}{\S.\,100}).

Hiermit ist gezeigt, dass die vier Fälle des vorigen Paragraphen
wirklich alle vorkommen können. Ob die hier besprochene
Erzeugungsweise die einzig mögliche ist, mit anderen
Worten, ob bei jeder reellen Curve vierter Ordnung ein reelles
Aronhold'sches System existirt, diese Frage müssen wir unentschieden
lassen.

\NFolio{2}{402}Auch ist hier noch darauf hinzuweisen, dass aus der Realität
einer Doppeltangente noch keineswegs die Realität der Berührungspunkte
folgt, weil diese Berührungspunkte wieder von einer
quadratischen Gleichung abhängen. Die reellen Doppeltangenten
zerfallen also wieder in zwei Arten, solche mit reellen und
solche mit imaginären Berührungspunkten. Was hier für mögliche
Fälle zu unterscheiden sind, diese Frage erörtern wir nicht
weiter\footnote{Vergl. über die ganze Frage von der Realität der Doppeltangenten
vom geometrischen Gesichtspunkte: Zeuthen, „Sur les différentes formes
des courbes planes du quatrième ordre“. Mathem. Ann., Bd.~VII (1873).}.

\UnitStart{c-2-13}{2}{Abschnitt 13. Allgemeine Theorie der Gleichung fünften Grades.}{Band II, Abschnitt 13}
\NextFolio{2}{403}\ChapterHead{Dreizehnter Abschnitt.}{Allgemeine Theorie der Gleichung fünften Grades.}
\WSec{2}{106}{Fragestellung.}{Fragestellung.}
Wir haben im \Go{\Here-s-2-44}{\S.\,44} gesehen, dass es über die Frage nach
der Galois'schen Gruppe einer algebraischen Gleichung noch
ein weiter gehendes Problem giebt, nämlich die Frage nach der
linearen Substitutionsgruppe von möglichst geringer Dimensionenzahl, auf deren Formenproblem die gegebene Gleichung zurückführbar ist. Bei den metacyklischen Gleichungen, insbesondere
also auch bei den allgemeinen Gleichungen $3^{\text{ten}}$ und $4^{\text{ten}}$ Grades,
ist diese Dimensionenzahl gleich 1, wodurch eben ausgedrückt
ist, dass diese Gleichungen durch Radicale lösbar sind. Die
zunächst zu untersuchenden Gleichungen sind dann die vom $5^{\text{ten}}$ Grade, und es wird sich zeigen, dass die Lösung der allgemeinen  Gleichung $5^{\text{ten}}$ Grades auf eine binäre lineare Substitutionsgruppe, nämlich auf das Ikosaëderproblem führt.

Damit im Zusammenhange steht aber noch eine andere Frage.

Die allgemeine Gleichung $5^{\text{ten}}$ Grades enthält fünf Coëfficienten, die als unabhängige Variable betrachtet werden können,
und folglich ist die Wurzel einer solchen Gleichung eine algebraische
Function von fünf Variablen. Nun kann man aber
schon durch die einfachen linearen Substitutionen die Zahl dieser
Variablen vermindern. Durch Tschirnhausen-Transformation,
z.\,B. auf die Jerrard'sche Form, kann man die Gleichung sogar
nur von einem variablen Coëfficienten (einem \emph{Parameter}) abhängig machen, und man kann also, durch Vermittelung von
Gleichungen, die den $5^{\text{ten}}$ Grad nicht erreichen, die Wurzel einer
allgemeinen Gleichung $5^{\text{ten}}$ Grades von einer algebraischen
Function von einer Variablen abhängig machen.

\NFolio{2}{404}Die Frage, auf die wir hier geführt werden, ist also die, wie
man die Lösung einer algebraischen Gleichung, deren Coëfficienten
von einer gewissen Anzahl von Variablen abhängen, auf
eine Gleichung mit einer möglichst geringen Anzahl von Parametern, und insbesondere, unter welchen Umständen und mit
welchem Hülfsmittel man sie auf Gleichungen mit nur einem
Parameter zurückführen kann.

Wir stellen uns demnach jetzt die Frage, unter welchen
Voraussetzungen bei einer \emph{allgemeinen Gleichung $n^{\text{ten}}$ Grades
Resolventen mit nur einem Parameter existiren.}

Es sei $x_0, x_1, \ldots, x_{n-1}$ ein System von $n$ unabhängigen Variablen,
\Weq{}{1}{u = \Phi(x_0, x_1, \ldots, x_{n-1})}
eine rationale Function dieser Variablen, die durch die Permutationen
der \emph{alternirenden Gruppe} der $n$ Buchstaben $x$ in die
von einander verschiedenen Functionen
\Weq{e-2-106-2}{2}{u,\ u_1, u_2, \ldots u_{\nu-1}}
übergeht, worin $\nu$ gleich oder kleiner als der Grad der alternirenden
Gruppe sein kann, und $z$ eine Function der Variablen $x$
ist, die durch die alternirende Gruppe ungeändert bleibt. Es
fragt sich, wann eine rationale Gleichung $\nu^{\text{ten}}$ Grades in Bezug
auf $u$ besteht,
\Weq{e-2-106-3}{3}{F(u, z) = 0,}
die durch die $\nu$ Functionen \Go{\Here-e-2-106-2}{(2)} identisch befriedigt wird? Die
Coëfficienten in \Go{\Here-e-2-106-3}{(3)} müssen von den $x$ unabhängig und also reine
Zahlen sein. Eine Beschränkung des Rationalitätsbereiches im
Gebiete der Zahlen lassen wir einstweilen nicht eintreten.

Die Gleichung \Go{\Here-e-2-106-3}{(3)} ist, wenn $\nu > 1$ ist, eine Resolvente der
Gleichung $n^{\text{ten}}$ Grades, deren Wurzeln die $x$ sind, die nur von dem
\emph{einen Parameter} $z$ abhängt. Den Fall $\nu = 1$ schliessen wir aus.

\WSec{2}{107}{Satz von Lüroth.}{Satz von Lüroth.}
Es ist zunächst folgender Hülfssatz zu beweisen\footnote{Lüroth, Mathematische Annalen, Bd.~IX.}:

1. \emph{Ist $u, u_1, u_2, \ldots, u_{\nu-1}$ ein System rationaler Functionen
einer Variablen $t$, so giebt es eine rationale
Function der $u, u_1, \ldots, u_{\nu-1}$:}
\[\vartheta = \chi(u, u_1, \ldots, u_{\nu-1})\]
\NFolio{2}{405}\emph{von der Art, dass $u, u_1, \ldots, u_{\nu-1}$ rational durch $\vartheta$
allein ausgedrückt werden können.}

Um ihn zu beweisen, setzen wir
\Weq{e-2-107-1}{1}{u = \dfrac{\varphi(t)}{\psi(t)}, \quad u_1 = \dfrac{\varphi_1(t)}{\psi_1(t)}, \quad \cdots, \quad u_{\nu-1} = \dfrac{\varphi_{\nu-1}(t)}{\psi_{\nu-1}(t)},}
und verstehen unter $\varphi(t)$, $\psi(t)$ ganze Functionen von $t$
ohne gemeinschaftlichen Theiler; ebenso unter $\varphi_1(t)$,
$\psi_1(t)$ u.\,s.\,f. Ausserdem dürfen wir noch voraussetzen, dass
von den Functionen $u, u_1, \ldots, u_{\nu-1}$ keine eine Constante sei.
Wir führen neben der Variablen $t$ eine zweite Variable $\tau$ ein und
setzen:
\Weq{e-2-107-2}{2}{v = \dfrac{\varphi(\tau)}{\psi(\tau)}, \quad v_1 = \dfrac{\varphi_1(\tau)}{\psi_1(\tau)}, \quad \cdots, \quad v_{\nu-1} = \dfrac{\varphi_{\nu-1}(\tau)}{\psi_{\nu-1}(\tau)}.}

Nun bilden wir die ganzen Functionen der beiden Variablen $t, \tau$,
deren keine identisch verschwindet:
\Weq{e-2-107-3}{3}{\begin{aligned}
\varphi(t)\,\psi(\tau) - \varphi(\tau)\,\psi(t) &= \Phi(t,\tau) = -\Phi(\tau,t)\\
\varphi_1(t)\,\psi_1(\tau) - \varphi_1(\tau)\,\psi_1(t) &= \Phi_1(t,\tau) = -\Phi_1(\tau,t)\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
\varphi_{\nu-1}(t)\,\psi_{\nu-1}(\tau) - \varphi_{\nu-1}(\tau)\,\psi_{\nu-1}(t) &= \Phi_{\nu-1}(t,\tau) = -\Phi_{\nu-1}(\tau,t).
\end{aligned}}

Betrachten wir sie als Functionen von $t$, so verschwinden sie alle,
wenn $t = \tau$ wird, und sie haben also einen grössten
gemeinschaftlichen Theiler, der in Bezug auf $t$ mindestens vom
ersten Grade ist, und vom $\mu^{\text{ten}}$ Grade sein möge:
\Weq{}{4}{R = R(t, \tau).}

Diese Function $R$ ist auch in Bezug auf $\tau$ rational, und wenn
man sie so einrichtet, dass $\tau$ nicht im Nenner und nicht in einem
überflüssigen Factor vorkommt, so kann $R(t, \tau)$ bei der
Vertauschung von $t$ und $\tau$ höchstens sein Vorzeichen ändern.
Denn die Functionen \Go{\Here-e-2-107-3}{(3)} sind, auch als Functionen der beiden
Variablen $t, \tau$ betrachet\Sic{2x275}, durch $R(t, \tau)$, und da sie
alternirend sind, durch $R(\tau, t)$ theilbar (Bd.~I, \Go{\Here-s-1-51}{\S.\,51}). Es
ist also $R(t, \tau)$ durch $R(\tau, t)$ theilbar, und umgekehrt, und
folglich unterscheiden sich beide nur durch einen constanten Factor,
der $= \pm 1$ sein muss, weil die nochmalige Vertauschung von $t$ mit
$\tau$ die ursprüngliche Function wieder herstellt.

Es lässt sich noch beweisen, dass keine der Functionen \Go{\Here-e-2-107-3}{(3)} (bei
unbestimmtem $\tau$) als Function von $t$ betrachtet, einen Factor
\NFolio{2}{406}mehrfach enthält, und dass in Folge dessen auch $R\,(t, \tau)$ durch
kein Quadrat theilbar ist. Angenommen nämlich, es hätten
\[\begin{aligned}
\Phi\,(t,\tau) &= \varphi\,(t)\,\psi\,(\tau) - \varphi\,(\tau)\,\psi\,(t) \\
\Phi'(t,\tau) &= \varphi'(t)\,\psi\,(\tau) - \varphi\,(\tau)\,\psi'(t)
\end{aligned}\]
als Functionen von $t$ einen gemeinsamen Theiler $P$, so müsste $P$
auch Theiler von
\[\psi'(t)\,\Phi - \psi(t)\,\Phi' = [\varphi\,(t)\,\psi'(t) - \psi\,(t)\,\varphi'(t)]\,\psi\,(\tau)\]
sein. Es wäre daher $P$ Theiler von $\varphi\,(t)\,\psi'(t) - \psi\,(t)\,\varphi'(t)$, und
könnte also von $\tau$ unabhängig angenommen werden.

Nehmen wir nun zwei Werthe $\tau_1, \tau_2$ von $\tau$ so an, dass
$\Phi\,(\tau_2, \tau_1)$ von Null verschieden wird, so ist nach \Go{\Here-e-2-107-3}{(3)}
\[\Phi\,(t,\tau_1)\,\varphi\,(\tau_2) - \Phi\,(t,\tau_2)\,\varphi\,(\tau_1) = \varphi\,(t)\,\Phi\,(\tau_2,\tau_1).\]

Darin ist die linke Seite durch $P$ theilbar, und also ist
auch $\varphi\,(t)$ und folglich $\psi\,(t)$ durch $P$ theilbar, was der Voraussetzung
widerspricht, dass diese beiden Functionen ohne gemeinschaftlichen
Theiler sein sollen.

Daraus folgt beiläufig, dass $R\,(t,\tau) = -R\,(\tau,t)$ sein muss,
da $R$ durch $t - \tau$, aber nicht durch $(t-\tau)^2$ theilbar ist.

Um die Function $R\,(t,\tau)$ zu bilden, kann man den grössten
gemeinschaftlichen Theiler der Functionen $\varphi_h(t) - v_h\,\psi_h(t)$ aufsuchen, woraus folgt, dass $R\,(t,\tau)$, abgesehen von einem von $t$
unabhängigen Factor, rational durch $v, v_1, \ldots, v_{\nu-1}$ dargestellt
werden kann. Sind also $a$ und $b$ irgend zwei feste numerische
Werthe, so ist
\Weq{e-2-107-5}{5}{\frac{R\,(a,\tau)}{R\,(b,\tau)} = \vartheta = \chi\,(v, v_1, \ldots, v_{\nu-1})}
eine rationale Function von $v, v_1, \ldots, v_{\nu-1}$. Dabei ist, wenn $\xi$
eine neue Variable bedeutet:
\Weq{e-2-107-6}{6}{R\,(a,\xi) - \vartheta\,R\,(b,\xi) = X}
in Bezug auf $\xi$ vom $\mu^{\text{ten}}$ Grade.

Ist $\tau$ ein willkürlicher Werth, so mögen die Wurzeln der
Gleichung $R\,(t,\tau) = 0$
\Weq{e-2-107-7}{7}{t = \tau, \tau', \tau'', \ldots}
sein, so dass für jeden Index $h$
\[\Phi_h\,(\tau, \tau), \quad \Phi_h\,(\tau', \tau), \quad \Phi_h\,(\tau'', \tau), \ldots\]
verschwinden.

\NFolio{2}{407}Sind $\tau', \tau''$ irgend zwei dieser Wurzeln, so folgt aus \Go{\Here-e-2-107-3}{(3)}:
\[\begin{aligned}
\varphi_h\,(\tau')\,\psi_h\,(\tau) - \varphi_h\,(\tau)\,\psi_h\,(\tau') &= 0\\
\varphi_h\,(\tau'')\,\psi_h\,(\tau) - \varphi_h\,(\tau)\,\psi_h\,(\tau'') &= 0,
\end{aligned}\]
und daraus, da $\psi_h\,(\tau)$ und $\varphi_h\,(\tau)$ nicht zugleich
verschwinden können,
\[\varphi_h\,(\tau')\,\psi_h\,(\tau'') - \varphi_h\,(\tau'')\,\psi_h\,(\tau') = 0,\]
d.\,h. es ist, wenn $\tau', \tau''$ irgend zwei der Grössen \Go{\Here-e-2-107-7}{(7)} sind,
\[\Phi_h\,(\tau', \tau'') = 0.\]

Daraus folgt, dass die $\nu$ Functionen $\Phi_h\,(t,\tau')$, von einem von
$t$ unabhängigen Factor abgesehen, den nämlichen grössten
gemeinschaftlichen Theiler haben, wie die Functionen $\Phi_h\,(t,\tau)$.
Das Gleiche gilt für die Functionen $\Phi_h\,(t,\tau'')$ u.\,s.\,f., oder
die Gleichungen
\[R\,(t,\tau) = 0, \quad R\,(t,\tau') = 0, \quad R\,(t,\tau'') = 0, \ldots\]
haben alle dieselben Wurzeln. Daraus folgt nach \Go{\Here-e-2-107-5}{(5)}:
\[\vartheta = \dfrac{R\,(a,\tau)}{R\,(b,\tau)} = \dfrac{R\,(a,\tau')}{R\,(b,\tau')} = \dfrac{R\,(a,\tau'')}{R\,(b,\tau'')} = \cdots,\]
und mithin sind nach \Go{\Here-e-2-107-6}{(6)} die $\mu$ Werthe
\[\xi = \tau, \tau', \tau'', \ldots\]
die Wurzeln der Gleichung $X = 0$. Andererseits folgt aus
$\Phi_h\,(\tau',\tau) = 0$, $\Phi_h\,(\tau'',\tau) = 0, \ldots$
\[v_h = \dfrac{\varphi_h\,(\tau)}{\psi_h\,(\tau)} = \dfrac{\varphi_h\,(\tau')}{\psi_h\,(\tau')} = \dfrac{\varphi_h\,(\tau'')}{\psi_h\,(\tau'')} \cdots = \dfrac{1}{\mu}\,\sum\,\dfrac{\varphi_h\,(\tau)}{\psi_h\,(\tau)},\]
und es kann folglich $v_h$ als symmetrische Function der Wurzeln von \Go{\Here-e-2-107-6}{(6)}
rational durch die Coëfficienten dieser Gleichung, d.\,h. rational durch
$\vartheta$ dargestellt werden. Vertauscht man wieder $t$ mit $\tau$, so
erhält man nach \Go{\Here-e-2-107-1}{(1)} und \Go{\Here-e-2-107-2}{(2)} Ausdrücke von der Form
\Weq{}{10}{\begin{aligned}
u &= f\,(\vartheta), \quad u_1 = f_1\,(\vartheta), \ldots, u_{\nu-1} = f_{\nu-1}(\vartheta)\\
\vartheta &= \chi\,(u, u_1, \ldots, u_{\nu-1}),
\end{aligned}}
worin $f, f_1, \ldots, f_{\nu-1}, \chi$ rationale Functionen bedeuten.

\WSec{2}{108}{Resolventen mit einem Parameter.}{Resolventen mit einem Parameter.}
Wir kehren jetzt zu unseren anfänglichen Voraussetzungen (\Go{\Here-s-2-106}{\S.\,106})
zurück, und bezeichnen mit $u, u_1, \ldots, u_{\nu-1}$ ein System
\NFolio{2}{408}rationaler Functionen von $x_0, x_1, \ldots, x_{n-1}$, die durch die
Permutationen der alternirenden Gruppe aus einer von ihnen hervorgehen und
Wurzeln der Gleichung
\Weq{e-2-108-1}{1}{F\,(u, z) = 0}
sind, worin $z$ eine rationale Function der $x$ ist, die durch die
Permutationen der alternirenden Gruppe ungeändert bleibt.

Wir beweisen folgenden zweiten Hülfssatz:

2. {\itshape Wenn die rationale Function $\Psi\,(u, u_1, \ldots, u_{\nu-1})$
identisch verschwindet, wenn für die
\[x_0, x_1, \ldots, x_{n-1}\]
gewisse rationale Functionen einer Variablen $t$}
\Weq{e-2-108-2}{2}{x_h = \varphi_h\,(t)}
\emph{gesetzt werden, und wenn durch diese Substitution $z$ nicht von
$t$ unabhängig wird, so verschwindet $\Psi$ identisch auch als Function der
unabhängigen Variablen $x_0, x_1, \ldots, x_{\nu-1}$\Sic{2x276}.}

Die Galois'sche Gruppe der Gleichung \Go{\Here-e-2-108-1}{(1)} in dem Körper der rationalen
Functionen von $z$ wird aus gewissen Permutationen der Wurzeln
$u, u_1, \ldots, u_{\nu-1}$ bestehen. Führen wir diese Permutationen in
der Function $\Psi$ aus, und bilden das Product
\Weq{e-2-108-3}{3}{\Pi\,\Psi\,(u, u_1, \ldots, u_{\nu-1}) = f\,(z)}
aller so erhaltenen Functionen, so ergiebt sich eine rationale Function
$f\,(z)$ von $z$. Wenn nun einer der Factoren des Productes \Go{\Here-e-2-108-3}{(3)} nach der
Substitution \Go{\Here-e-2-108-2}{(2)} identisch verschwindet, und $z$ ist nicht von $t$
unabhängig, so muss $f\,(z)$ identisch gleich Null sein, und folglich muss
einer der Factoren des Productes \Go{\Here-e-2-108-3}{(3)} auch als Function der $x$ identisch
verschwinden. Wenn aber einer dieser Factoren identisch gleich Null ist,
so verschwinden auch alle anderen Factoren, weil man in jeder rationalen
Gleichung zwischen den $u$ alle Permutationen der Galois'schen Gruppe
ausführen kann. Damit ist der Satz 2. bewiesen.

Dieser Satz giebt nun mit dem \Go{\Here-s-2-107}{im vorigen Paragraphen} bewiesenen Satze 1.
zusammengenommen das folgende Resultat:

3. \emph{Sind $u, u_1, \ldots, u_{\nu-1}$ die Wurzeln einer von einem
Parameter $z$ abhängigen Gleichung \Go{\Here-e-2-108-1}{(1)}, und sind $u, u_1, \ldots,
u_{\nu-1}, z$ rationale Functionen der}
\NFolio{2}{409}\emph{unabhängigen Variablen $x_0, x_1, \ldots, x_{n-1}$, so kann
man}
\Weq{e-2-108-4}{4}{u = f(\vartheta),\ u_1 = f_1(\vartheta), \ldots, u_{\nu-1} = f_{\nu-1}(\vartheta)}
\emph{setzen, worin $f, f_1, \ldots, f_{\nu-1}$ rationale Functionen
von $\vartheta$ sind und}
\Weq{e-2-108-5}{5}{\vartheta = \chi(u, u_1, \ldots, u_{\nu-1}) = \psi(x_0, x_1, \ldots, x_{n-1})}
\emph{eine rationale Function der $u$, oder auch der
$x$ ist.}

Nach dem Satze 1. nämlich können wir zunächst, wenn wir
$x_0, x_1, \ldots, x_{n-1}$ durch rationale Functionen einer Variablen $t$
ersetzen, so dass $z$ nicht von $t$ unabhängig wird, die Functionen
$u_h$ durch die Formeln \Go{\Here-e-2-108-4}{(4)}, \Go{\Here-e-2-108-5}{(5)} darstellen. Die Relationen
\[u_h = f_h(\vartheta) = f_h[\chi(u, u_1, \ldots, u_{\nu-1})]\]
sind dann in Bezug auf $t$ identisch befriedigt, und müssen also
nach dem Satze 2. auch in den Variablen $x$ identisch sein,
w.\,z.\,b.\,w.

4. \emph{Wenn von zwei Variablen $\vartheta, \vartheta_1$ jede eine rationale Function der anderen ist, so sind sie lineare
Functionen von einander.}

Zum Beweise nehmen wir an, es sei
\Weq{e-2-108-6}{6}{\vartheta = \frac{\varphi(\vartheta_1)}{\psi(\vartheta_1)},\ \vartheta_1 = \frac{\varphi_1(\vartheta)}{\psi_1(\vartheta)},}
und verstehen unter $\varphi, \psi$ zwei ganze Functionen ohne gemeinsamen
Theiler, ebenso unter $\varphi_1, \psi_1$. Ordnen wir die zweite der
Gleichungen \Go{\Here-e-2-108-6}{(6)} in der Form $\varphi_1(\vartheta) - \vartheta_1\psi_1(\vartheta) = 0$ nach Potenzen
von $\vartheta$, so mag sie die Gestalt annehmen:
\[a_0\vartheta^m + a_1\vartheta^{m-1} + \cdots + a_{m-1}\vartheta + a_m = 0,\]
worin die Coëfficienten $a_0, a_1, \ldots, a_m$ \emph{ganze lineare Functionen}
von $\vartheta_1$ sind. Substituiren wir darin für $\vartheta$ den Werth
aus der ersten Gleichung \Go{\Here-e-2-108-6}{(6)}, so folgt die in Bezug auf $\vartheta_1$ identische
Gleichung
\[a_0\varphi^m + a_1\varphi^{m-1}\psi + \cdots + a_{m-1}\varphi\psi^{m-1} + a_m\psi^m = 0.\]

Hiernach muss $a_0\varphi^m$ durch $\psi$ theilbar sein, und weil $\varphi$
und $\psi$ relativ prim vorausgesetzt sind, so muss $a_0$ durch $\psi$
theilbar, also $\psi$ constant oder linear sein. Ebenso schliessen
wir, dass $\varphi$ constant oder linear sein muss, und da nicht beide
\NFolio{2}{410}Functionen constant sein können, so ist nach \Go{\Here-e-2-108-6}{(6)} der Satz 4.
bewiesen.

Diesen Satz wenden wir auf die in 3. vorkommende Function
$\vartheta$ an. Wenn wir mit den Variablen $x$ irgend eine Permutation
der alternirenden Gruppe vornehmen, so erfahren die
Functionen $u, u_1, \ldots, u_{\nu-1}$ gleichfalls eine Permutation. Nach
\Go{\Here-e-2-108-5}{(5)} geht $\vartheta$ durch diese Permutation in eine andere Function $\vartheta_1$
über, die nach \Go{\Here-e-2-108-4}{(4)} rational durch $\vartheta$ darstellbar ist. Ebenso ist
aber auch $\vartheta$ rational durch $\vartheta_1$ darstellbar, da man in dem
Satze 3. $\vartheta$ durch $\vartheta_1$ ersetzen kann, und auch $\vartheta$ aus $\vartheta_1$ durch
eine Permutation der alternirenden Gruppe entsteht. Es sind
also nach 4. $\vartheta$ und $\vartheta_1$ \emph{lineare Functionen} von einander.
Daraus ergiebt sich das folgende Resultat:

5. \emph{Wenn bei einer allgemeinen Gleichung $n^{\text{ten}}$
Grades eine Resolvente mit einem Parameter
besteht, so giebt es eine rationale Function $\vartheta$
von $n$ Variablen $x$, die durch die Permutationen
der alternirenden Gruppe in eine lineare Function
von sich selbst}
\Weq{}{7}{\chi(\vartheta) = \frac{a\vartheta + b}{c\vartheta + d}}
\emph{übergeht, worin $a, b, c, d$ Constante, d.\,h. Zahlen
sind.}

\WSec{2}{109}{Gruppe der Resolventen mit einem Parameter.}{Gruppe der Resolventen mit einem Parameter.}
Die Function $\vartheta$, die im Satze 5. des vorigen Paragraphen
vorkommt, ist nach dem Satze 3. selbst die Wurzel einer Resolvente
mit \emph{einem Parameter} $\Phi(\vartheta, z) = 0$. Diese Gleichung
ist, da jede Wurzel rational durch jede andere ausdrückbar ist,
eine Normalgleichung, und ihre Galois'sche Gruppe ist isomorph
mit der Gruppe der linearen Substitutionen $\chi(\vartheta)$ des
Satzes 5. Da man nun in der identischen Gleichung $\Phi(\vartheta, z) = 0$
alle Permutationen der alternirenden Gruppe $A$ der Variablen $x$
ausführen kann, wodurch sich $z$ nicht ändert, während $\vartheta$ in jede
andere Wurzel von $\Phi$ übergeht, so ist die Gruppe der linearen
Substitutionen $\chi(\vartheta)$, d.\,h. die Galois'sche Gruppe der Gleichung
\NFolio{2}{411}$\Phi$, mit der alternirenden Permutationsgruppe von $n$ Ziffern
(ein- oder mehrstufig) isomorph. Die Gruppe der linearen Substitutionen
$\chi(\vartheta)$ möge mit $L$ bezeichnet sein. Sie muss, da sie
endlich ist, mit einer der im siebenten Abschnitte betrachteten
Polyëdergruppen identisch sein.

Zur Vereinfachung machen wir nun von dem in \Go{\Here-s-2-51}{\S.\,51}, 2.
bewiesenen Satze Gebrauch, nach dem sich die Gruppe $L$ so
transformiren lässt, dass eine beliebige der nicht identischen
Substitutionen von $L$ eine Multiplication wird. Eine Transformation
der Gruppe $L$ ist aber gleichbedeutend damit, dass für $\vartheta$
eine lineare Function von $\vartheta$ gesetzt wird, der dieselbe Eigenschaft
wie der ursprünglichen Function $\vartheta$ zukommt.

Bezeichnen wir also mit $\vartheta_\pi$ die Function der Variablen
$x_0, x_1, \ldots, x_{n-1}$, die aus $\vartheta$ durch Anwendung der Permutation $\pi$
hervorgeht, so können wir $\vartheta$ so wählen, dass für eine bestimmte,
aber beliebige Permutation $\pi$
\[\vartheta_\pi = \varepsilon\vartheta\]
wird. Wendet man $\pi$ wiederholt an, so folgt
\[\vartheta_{\pi^2} = \varepsilon^2\vartheta,\ \vartheta_{\pi^3} = \varepsilon^3\vartheta, \ldots,\]
und wenn also $p$ der Grad der Permutation $\pi$ ist, so ist $\varepsilon$ eine
$p^{\text{te}}$ Einheitswurzel.

Ist zunächst $n = 3$, so besteht die alternirende Gruppe aus
den Potenzen der cyklischen Permutation $\gamma = (0, 1, 2)$. Wir
können annehmen, dass die der Permutation entsprechende Substitution
$\chi(\vartheta)$ multiplicativ sei, dass also $\vartheta_\gamma = \varepsilon\vartheta$ sei, worin $\varepsilon$
eine dritte Einheitswurzel ist. $\vartheta^3$ ist daher eine alternirende
(oder symmetrische) Function. Als Resolvente mit einem Parameter
erhalten wir also die reine Gleichung
\[\vartheta^3 = z,\]
wo $z$ eine alternirende Function ist. Wir können etwa für $\vartheta$
die Lagrange'sche Resolvente $x_0 + \varepsilon x_1 + \varepsilon^2 x_2$ nehmen, und
erhalten die bekannte Reduction der cubischen Gleichung auf
eine reine Gleichung (Bd.~I, \Go{\Here-s-1-159}{\S.\,159}).

Wir gehen zu dem Falle $n = 4$ über, in dem die alternirende
Gruppe $A$ die Permutationen
\[1,\ \alpha_1 = (0, 1)(2, 3),\ \alpha_2 = (0, 2)(1, 3),\ \alpha_3 = (0, 3)(1, 2)\]
enthält, die eine Vierergruppe $B$ bilden; ausserdem kommen
\NFolio{2}{412}in $A$ noch acht cyklische Permutationen von je drei Ziffern
$\gamma = (0, 1, 2) \ldots$ vor, und $A$ kann so dargestellt werden:
\[A = B + B\gamma + B\gamma^2.\]

Je eine Permutation $\alpha$ und eine Permutation $\gamma$ können als
Erzeugende der Gruppe betrachtet werden. Denn ist etwa
\[\gamma = (0, 1, 2),\ \alpha_1 = (0, 1)(2, 3),\]
so ist
\Weq{}{1}{\alpha_1\gamma\alpha_1 = \gamma' = (0, 3, 1),}
und aus $(0, 1, 2), (0, 3, 1)$ kann die ganze Gruppe $A$ abgeleitet
werden (Bd.~I, \Go{\Here-s-1-153}{\S.\,153}, 7.).

Ebenso kann man $\gamma$ und $\gamma'$ als erzeugende Permutationen
von $A$ auffassen. Insbesondere ist
\Weq{}{2}{\gamma'\gamma\gamma' = \alpha_1.}

Wir wählen $\vartheta$ so, dass der Permutation $\gamma$ eine Multiplication
$\varepsilon\vartheta$ entspricht, in der, da $\gamma$ vom Grade 3 ist, $\varepsilon$ eine dritte Einheitswurzel
bedeutet. Wir setzen
\Weq{}{3}{\vartheta = \frac{\varphi(x_0, x_1, x_2, x_3)}{\psi(x_0, x_1, x_2, x_3)},}
und verstehen unter $\varphi, \psi$ zwei ganze Functionen der vier
Variablen $x$ ohne gemeinschaftlichen Theiler.

Aus der identischen Gleichung
\[\frac{\varphi_\gamma}{\psi_\gamma} = \varepsilon\,\frac{\varphi}{\psi}\]
folgt dann, dass
\Weq{e-2-109-4}{4}{\varphi_\gamma = \varepsilon_1\varphi,\ \psi_\gamma = \varepsilon_2\varphi\Sic{2x277}}
sein muss, worin $\varepsilon_1, \varepsilon_2$ gleichfalls dritte Einheitswurzeln sind.

Wir wenden eine der Permutationen $\alpha$ auf $\vartheta$ an, und erhalten
aus $\vartheta_\alpha = \chi(\vartheta)$:
\Weq{e-2-109-5}{5}{\frac{\varphi_\alpha}{\psi_\alpha} = \frac{a\varphi + b\psi}{c\varphi + d\psi}.}

Da nun $\varphi, \psi$, also auch $a\varphi + b\psi$ und $c\varphi + d\psi$, und
ebenso $\varphi_\alpha, \psi_\alpha$ ohne gemeinsamen Theiler sind, so muss in der
Identität \Go{\Here-e-2-109-5}{(5)} der Zähler dem Zähler und der Nenner dem
Nenner, wenigstens bis auf einen constanten Factor, gleich sein.
Diesen constanten Factor können wir in die Constanten $a, b, c, d$
einrechnen und erhalten
\Weq{}{6}{\varphi_\alpha = a\varphi + b\psi,\ \psi_\alpha = c\varphi + d\psi.}

\NFolio{2}{413}Nehmen wir hierin $\alpha=\alpha_1$ und $\alpha=\alpha_2$ an, und setzen zur
Abkürzung $\varphi_{\alpha_1}=\varphi_1$, $\varphi_{\alpha_2}=\varphi_2$, so
können wir aus den beiden Gleichungen
\[\varphi_1 = a_1\varphi + b_1\psi, \quad \varphi_2 = a_2\varphi + b_2\psi\]
$\psi$ eliminiren und erhalten eine Gleichung von der Form:
\Weq{e-2-109-7}{7}{h\varphi + h_1\varphi_1 + h_2\varphi_2 = 0,}
worin $h$, $h_1$, $h_2$ Constanten sind, unter denen wenigstens zwei von
Null verschieden sind. Auf die identische Gleichung \Go{\Here-e-2-109-7}{(7)} können wir nun die
Permutationen $\alpha_1$, $\alpha_2$ anwenden, und erhalten, da
$\alpha_1\alpha_2 = \alpha_2\alpha_1 = \alpha_3$, $\alpha_1\alpha_1 = 1$,
$\alpha_2\alpha_2 = 1$ ist,
\[\begin{array}{l|l}
h\varphi + h_1\varphi_1 + h_2\varphi_2 = 0 & h,\\
h\varphi_1 + h_1\varphi + h_2\varphi_3 = 0 & h_1,\\
h\varphi_2 + h_1\varphi_3 + h_2\varphi = 0 & -h_2,
\end{array}\]
woraus durch Multiplication mit den daneben stehenden Factoren und
Addition:
\Weq{}{8}{(h^2 + h_1^2 - h_2^2)\varphi + 2hh_1\varphi_1 = 0.}

Wenn also $h$ und $h_1$ von Null verschieden sind, so unterscheiden sich
$\varphi$ und $\varphi_1$ nur durch einen constanten Factor (der $=\pm 1$
sein muss, da $\alpha_1$ vom $2^{\text{ten}}$ Grade ist). Ist aber
$h$ oder $h_1=0$, so folgt aus \Go{\Here-e-2-109-7}{(7)} $\varphi_1=\pm\varphi_2$ oder
$\varphi=\pm\varphi_2$, und die Anwendung von $\alpha_1$ auf die erste
Gleichung giebt $\varphi=\pm\varphi_3$. Es findet also jedenfalls \emph{eine der
Relationen} statt:
\Weq{}{9}{\varphi = \pm\varphi_1, \quad \varphi = \pm\varphi_2, \quad \varphi = \pm\varphi_3.}

Da man nun ebensowohl $\gamma,\alpha_1$ als $\gamma,\alpha_2$, als auch
$\gamma,\alpha_3$ als erzeugende Elemente der Gruppe $A$ betrachten kann,
so ergiebt dies Resultat, zusammengenommen mit \Go{\Here-e-2-109-4}{(4)}, den Satz:

1. \emph{Die Function $\varphi$ hat die Eigenschaft, sich durch alle
Permutationen der alternirenden Gruppe nur um einen constanten Factor zu
ändern.}

Ganz derselbe Schluss ist aber auch auf $\psi$ anwendbar, und also auch
auf den Quotienten $\vartheta$ beider Functionen. Es ist sonach für jede
Permutation $\pi$ der alternirenden Gruppe
\Weq{e-2-109-10}{10}{\vartheta_\pi = \varepsilon\vartheta.}

Hierin ist, wenn $\pi$ zu den cyklischen Permutationen $\gamma$ gehört,
$\varepsilon$ eine dritte Einheitswurzel. Daraus ist aber ferner zu
schliessen, weil alle Permutationen $\pi$ aus $\gamma$, $\gamma'$
zusammengesetzt
\NFolio{2}{414}werden können, dass die in \Go{\Here-e-2-109-10}{(10)} vorkommende Constante $\varepsilon$ \emph{immer}
eine dritte Einheitswurzel ist. Wenn $\pi$ zu den $\alpha$ gehört, so ist
$\varepsilon$ zugleich eine zweite Einheitswurzel und muss also $=1$ sein.
Daraus folgern wir den Satz:

2. \emph{Die Function $\vartheta$ bleibt bei den Permutationen der
Vierergruppe $A$\Sic{2x278} ungeändert.}

Die dritte Potenz von $\vartheta$ gestattet die Permutationen der
alternirenden Gruppe und $\vartheta$ ist daher die Wurzel einer reinen
cubischen Gleichung $\vartheta^3 = z$. Dies ist also die Resolvente
$\Phi(\vartheta,z) = 0$, die in diesem Falle eine \emph{Partialresolvente} ist
(Bd.~I, \Go{\Here-s-1-161}{\S.\,161}).

Aus diesen Betrachtungen ergiebt sich nun ohne
Schwierigkeit der folgende Satz, dessen Beweis das Ziel dieser ganzen
Betrachtungen ist:

3. \emph{Eine allgemeine Gleichung von höherem als
$4^{\text{ten}}$ Grade hat keine Resolventen mit einem Parameter.}

Denn ist $n$ grösser als 4, so können wir, wenn wir $\vartheta$ als
Function von je vieren der Variablen $x$ betrachten, den Satz 2. anwenden.
Es folgt dann, dass $\vartheta$ ungeändert bleibt, wenn unter den
Variablen irgend ein Paar von Transpositionen vorgenommen wird. Da man
nun aus Transpositionspaaren die ganze alternirende Gruppe zusammensetzen
kann (Bd.~I, \Go{\Here-s-1-153}{\S.\,153}, 8.), so folgt, dass $\vartheta$ überhaupt durch
die alternirende Gruppe ungeändert bleibt, also eine alternirende oder
eine symmetrische Function ist. $\Phi(\vartheta,z) = 0$ reducirt sich auf
die Identität $\vartheta = z$ und ist keine Resolvente.

Es sei noch bemerkt, dass, wenn man an Stelle der alternirenden Gruppe
die symmetrische treten lässt, dieser Satz a fortiori gilt.

Den Satz, dessen Beweis wir hier entwickelt haben, hat zuerst
Kronecker ausgesprochen, ohne einen Beweis dafür zu
veröffentlichen. Der erste Beweis ist von F. Klein gegeben, der
dann von Gordan noch vereinfacht
ist\footnote{F. Klein, Vorlesungen über das Ikosaëder. Der
Beweis von Gordan, dem unsere Darstellung in den Grundzügen
folgt, findet sich in Bd.~29 der mathematischen Annalen (1887).}.

\NextFolio{2}{415}\WSec{2}{110}{Die Ikosaëdergleichung.}{Die Ikosaëdergleichung.}
Das Resultat dieser Betrachtungen ist zunächst, sofern es die allgemeinen
Gleichungen von höherem als dem $4^{\text{ten}}$ Grade betrifft,
ein negatives. Es gelingt nicht, durch rationale Resolventenbildung die
allgemeine Gleichung $5^{\text{ten}}$ Grades auf eine Gleichung mit
\emph{einem} Parameter zu reduciren. Wollen wir gleichwohl dies Ziel noch nicht
aufgeben, so bleibt nichts übrig, als dass wir die Variablen
$x_0, x_1, \ldots, x_{n-1}$ nicht mehr als völlig unabhängige Variable
auffassen, dass wir zwischen ihnen gewisse Gleichungen bestehen lassen.
Wir haben es freilich dann nicht mehr mit der allgemeinen Gleichung des
betreffenden Grades zu thun, sondern mit einer specielleren, bei der die
Coëfficienten nicht unabhängig von einander sind, und es stellt sich
die zweite Frage ein, wie und durch welche irrationale Functionen sich
die allgemeine Gleichung auf diese specielle zurückführen lässt. Gelingt
dies durch Gleichungen niedrigeren Grades, z.\,B. durch Quadratwurzeln, so
wird immerhin eine Reduction des Problems erreicht sein.

Wir nehmen also jetzt an, dass die Variablen $x_0, x_1, \ldots, x_{n-1}$
durch eine beliebige Anzahl von Relationen
\Weq{e-2-110-1}{1}{A(x_0, x_1, \ldots, x_{n-1}) = 0, \quad B(x_0, x_1, \ldots, x_{n-1}) = 0, \ldots}
mit einander verknüpft seien, worin die $A, B, \ldots$ rationale
Functionen der $x$ sind, die an Anzahl und gegenseitiger Abhängigkeit so
beschaffen sind, dass die Werthe der $x$ nicht numerisch festgelegt,
sondern noch variabel sind. Ausserdem legen wir eine Permutationsgruppe
$\mathfrak{A}$ der $x_0, x_1, \ldots, x_{n-1}$ zu Grunde, und betrachten
die Functionen der $x$, die die Permutationen von $\mathfrak{A}$
gestatten, und nur diese als rational, so dass $\mathfrak{A}$ die
Galois'sche Gruppe der Gleichung ist, deren Wurzeln die
$x_0, x_1, \ldots, x_{n-1}$ sind. \emph{Die Relationen \Go{\Here-e-2-110-1}{(1)} müssen dann so
beschaffen sein, dass auch sie die Permutationen $\mathfrak{A}$
gestatten}.

Wir fragen unter diesen Voraussetzungen nach der Möglichkeit, zwei
rationale Functionen $u, z$ von $x_0, x_1, \ldots, x_{n-1}$ so zu
bestimmen, dass zwischen ihnen eine Gleichung
\Weq{e-2-110-2}{2}{F(u, z) = 0}
\NFolio{2}{416}besteht, die für alle den Relationen \Go{\Here-e-2-110-1}{(1)} genügenden Werthe der $x$
befriedigt ist und worin $z$, immer mit Rücksicht auf die Relationen \Go{\Here-e-2-110-1}{(1)},
ungeändert bleibt, wenn die $x$ den Permutationen der Gruppe
$\mathfrak{A}$ unterworfen werden. Die Function $u$ soll dadurch in
$\nu$ verschiedene Functionen
\Weq{e-2-110-3}{3}{u, u_1, \ldots, u_{\nu-1}}
übergehen, so dass die Grössen \Go{\Here-e-2-110-3}{(3)} die Wurzeln der Gleichung \Go{\Here-e-2-110-2}{(2)} sind, und
wenn $\nu > 1$ ist, \Go{\Here-e-2-110-2}{(2)} eine Resolvente der Gleichung für die $x$ ist.

In dieser Allgemeinheit haben wir für die Lösung der Frage bis jetzt noch
keinen Angriffspunkt. Wir fügen daher eine weitere beschränkende
Voraussetzung hinzu, nämlich: \emph{Es soll möglich sein, für die $x_h$
rationale Functionen einer Variablen $t$}
\Weq{e-2-110-4}{4}{x_h = \varphi_h(t)}
\emph{zu setzen, so dass die Relationen \Go{\Here-e-2-110-1}{(1)} identisch befriedigt sind, und dass
zugleich $z$ nicht von $t$ unabhängig
wird}\footnote{Betrachtet man die $x$ und die $u$ als Coordinaten je eines
Punktes $X$ und $U$ in einem Raume von $n$ und $\nu$ Dimensionen, so
bestimmen die Relationen \Go{\Here-e-2-110-1}{(1)} für $x$ eine Mannigfaltigkeit von weniger
als $n$ Dimensionen. Jedem Punkte $X$ entspricht ein Punkt $U$, und der
Gesammtheit der $X$ nach \Go{\Here-e-2-110-2}{(2)} eine Mannigfaltigkeit der $U$ von einer
Dimension (einer Curve). Unsere Voraussetzung ist die, dass dies eine
sogenannte rationale oder unicursale Curve oder (in der Sprache der
Functionentheorie) eine Curve vom Geschlecht Null sei.}.

Um gleich hier ein Beispiel anzuführen, mit dem wir uns später noch
eingehend beschäftigen werden, erwähnen wir den Fall von fünf Variablen
$x_0, x_1, x_2, x_3, x_4$, die den Bedingungen
\Weq{e-2-110-5}{5}{\sum x = 0, \quad \sum x^2 = 0}
genügen, und die also die Wurzeln einer \emph{Hauptgleichung}
$5^{\text{ten}}$ Grades sind (Bd.~I, \Go{\Here-s-1-54}{\S.\,54}). Dass die
Voraussetzung, die wir gemacht haben, in diesem Falle zutrifft, zeigt die
Darstellung in Bd.~I, \Go{\Here-e-1-74-4}{\S.\,74, (4)}:
\[y = t_3 F_0 + t_2(\alpha_2 F_1 + \alpha_1 F_2 + \alpha_0 F_3),\]
was, wenn die dort angeführten Bestimmungen getroffen sind, für die $x$
gesetzt, den Bedingungen \Go{\Here-e-2-110-5}{(5)} für alle Werthe des Verhältnisses
$t = t_2 : t_3$ genügt.

\NFolio{2}{417}Auch wie die allgemeine Gleichung $5^{\text{ten}}$ Grades auf eine diesen Voraussetzungen entsprechende transformirt werden kann, ist dort gezeigt.

Unter der Voraussetzung \Go{\Here-e-2-110-4}{(4)} hat das Bestehen der Relationen \Go{\Here-e-2-110-1}{(1)} keinen Einfluss auf die Schlüsse des \Go{\Here-s-2-108}{\S.\,108}, und wir haben dann die folgenden Sätze.

Es sei $x_0, x_1, \ldots, x_{n-1}$ ein System von Variablen, das den Relationen $A=0$, $B=0$, \ldots\ unterworfen, aber sonst unabhängig ist, und es sei $\mathfrak{A}$ eine Permutationsgruppe der $x$, deren Permutationen die Functionen $A, B, \ldots$ ungeändert lassen.

\emph{Soll die Gleichung, deren Wurzeln die Grössen $x$ sind, eine Resolvente}
\Weq{e-2-110-6}{6}{F(u,z) = 0}
\emph{besitzen, die ausser numerischen Coëfficienten nur einen Parameter enthält, der eine durch die Gruppe $\mathfrak{A}$ ungeänderte Function der $x$ ist, so muss eine Function $\vartheta$ der Variablen $x_0, \ldots, x_{n-1}$ existiren, die durch die Permutationen $\alpha$ von $\mathfrak{A}$ (mit Rücksicht auf die Relationen $A=0$, $B=0$, \ldots) lineare Substitutionen erleidet}
\Weq{e-2-110-7}{7}{\vartheta_\alpha = \dfrac{a\vartheta+b}{c\vartheta+d},}
\emph{worin $a, b, c, d$ numerische Coëfficienten sind. Die Wurzeln der Gleichung \Go{\Here-e-2-110-6}{(6)} sind rational durch $\vartheta$ ausdrückbar, und folglich ist auch $\vartheta$ Wurzel einer Gleichung mit einem Parameter}
\Weq{e-2-110-8}{8}{\Phi(\vartheta, z) = 0.}

Ist \Go{\Here-e-2-110-6}{(6)} eine Totalresolvente, was immer eintritt, wenn die Gruppe $\mathfrak{A}$ einfach ist, so können auch die $x$ rational durch $\vartheta$ und die zur Gruppe $\mathfrak{A}$ gehörigen Functionen ausgedrückt werden.

Bis hierher findet also vollständige Uebereinstimmung mit den Resultaten des \Go{\Here-s-2-108}{\S.\,108} statt.

Die Beschränkung aber, auf die wir im \Go{\Here-s-2-109}{\S.\,109} gestossen sind, wird hier nicht mehr nothwendig eintreten, weil jetzt nicht mehr, wie im Falle völlig unabhängiger Variablen, aus der Gleichheit zweier gebrochener Functionen auf die Uebereinstimmung von Zähler und Nenner geschlossen werden kann.

Die linearen Substitutionen \Go{\Here-e-2-110-7}{(7)} bilden eine mit $\mathfrak{A}$ (ein- oder mehrstufig) isomorphe Gruppe $P$, die mit einer unserer
\NFolio{2}{418}\emph{Polyëdergruppen} identisch sein muss. Wir wollen hier nur den interessantesten Fall eingehender behandeln, dass $P$ die \emph{Ikosaëdergruppe} ist, die wir überdies ohne Beschränkung der Allgemeinheit in der Normalform (\Go{\Here-s-2-58}{\S.\,58}) annehmen können.

Für diese Gruppe haben wir in \Go{\Here-s-2-60}{\S.\,60} die drei Grundformen abgeleitet. Bezeichnen wir die Variablen dieser Grundformen mit $y_1, y_2$, so sind es die drei homogenen Functionen $12^{\text{ten}}$, $20^{\text{sten}}$ und $30^{\text{sten}}$ Grades:
\Weq{}{9}{\begin{aligned}
f(y) &= y_1 y_2 (y_1^{10} + 11 y_1^5 y_2^5 - y_2^{10}) \\
H(y) &= -y_1^{20} - y_2^{20} + 228 (y_1^{15} y_2^5 - y_2^{15} y_1^5) - 494 y_1^{10} y_2^{10} \\
T(y) &= y_1^{30} + y_2^{30} + 522 (y_1^{25} y_2^5 - y_1^5 y_2^{25}) - 10005 (y_1^{20} y_2^{10} + y_2^{20} y_1^{10}),
\end{aligned}}
zwischen denen noch die Relation
\Weq{e-2-110-10}{10}{T^2 + H^3 = 1728 f^5}
besteht.

Wenn wir in dem Quotienten $T^2 : f^5$ für das Verhältniss $y_1 : y_2$ einen der 60 Werthe $\vartheta_\alpha$ setzen, die aus $\vartheta$ durch die Ikosaëdersubstitutionen entstehen, so erhält dieser Quotient immer denselben Werth, der sich also rational durch die Coëfficienten der Gleichung \Go{\Here-e-2-110-8}{(8)}, d.\,h. rational durch $z$ ausdrücken lässt. Wir können ihn geradezu gleich $z$ setzen, und erhalten für die Resolvente \Go{\Here-e-2-110-8}{(8)} die Form
\Weq{e-2-110-11}{11}{T^2 - zf^5 = 0,}
was wegen \Go{\Here-e-2-110-10}{(10)} mit
\[H^3 - (1728 - z) f^5 = 0\]
gleichbedeutend ist. Diese Gleichung ist in Bezug auf $y_1, y_2$ homogen und vom $60^{\text{sten}}$ Grade, und wenn wir $y_2 = 1$ setzen, so sind ihre 60 Wurzeln $y_1 = \vartheta_\alpha$. Es ist die \emph{Ikosaëdergleichung}, die schon im \Go{\Here-s-2-60}{\S.\,60} definirt war, und die also ausführlich, in der Form \Go{\Here-e-2-110-11}{(11)} geschrieben, so lautet:
\[(\vartheta^{30} + 522 \vartheta^{25} - 10005 \vartheta^{20} - 10005 \vartheta^{10} - 522 \vartheta^5 + 1)^2 = z \vartheta^5 (\vartheta^{10} + 11 \vartheta^5 - 1)^5.\]

Das Problem, wie wir es also jetzt gefasst haben, kommt auf die Frage hinaus:

\emph{Welche Gleichungen lassen sich durch die Ikosaëdergleichung lösen?}

\NextFolio{2}{419}\WSec{2}{111}{Die Resolventen der Ikosaëdergleichung.}{Die Resolventen der Ikosaëdergleichung.}
Die Formulirung des Problems, die wir am Schluss des vorigen Paragraphen gegeben haben, führt uns auf die Frage nach den verschiedenen Resolventen der Ikosaëdergleichung. Jedem Theiler der Ikosaëdergruppe entspricht eine solche Resolvente, deren Grad gleich dem Index des Theilers, also immer ein Theiler von 60 ist. Nun enthält die Ikosaëdergruppe (\Go{\Here-s-2-59}{\S.\,59}):

\begin{center}\begin{tabular}{@{}ll c l@{}}
1) Tetraëdergruppen (\Go{\Here-s-2-56}{\S.\,56}): & Resolventen & $5^{\text{ten}}$ & Grades \\
2) Diëdergruppen $D_5$ (\Go{\Here-s-2-55}{\S.\,55}): & \dito{} & $6^{\text{ten}}$ & \dito{} \\
3) Diëdergruppen $D_3$: & \dito{} & $10^{\text{ten}}$ & \dito{} \\
4) Cyklische Gruppen $C_5$: & \dito{} & $12^{\text{ten}}$ & \dito{} \\
5) Vierergruppen $D_2$: & \dito{} & $15^{\text{ten}}$ & \dito{} \\
6) Cyklische Gruppen $C_3$: & \dito{} & $20^{\text{sten}}$ & \dito{} \\
7) Cyklische Gruppen $C_2$: & \dito{} & $30^{\text{sten}}$ & \dito{} \\
\end{tabular}\end{center}

Da die Ikosaëdergruppe einfach ist, sind alle diese Gleichungen \emph{Totalresolventen} von einander; wir beschränken uns hier auf die Betrachtung der wichtigsten unter ihnen.

Die Resolventen niedrigsten, nämlich $5^{\text{ten}}$ Grades sind die zu der Tetraëdergruppe gehörigen.

Um sie zu finden, müssen wir eine Function von $\vartheta$ suchen, die durch die Substitutionen der Tetraëdergruppe ungeändert bleibt, während sie in der Ikosaëdergruppe fünfwerthig ist.

Wir nehmen die Ikosaëdergruppe in der in \Go{\Here-e-2-58-22}{\S.\,58, (22)} aufgestellten Normalform, und nehmen die darin enthaltene Tetraëdergruppe $Q$ (\Go{\Here-s-2-59}{\S.\,59}) heraus, die wir über der Vierergruppe
\Weq{}{1}{1, \psi, \chi, \psi\chi}
construirt haben, worin, wenn $\varepsilon$ eine imaginäre fünfte Einheitswurzel ist, $\psi$ und $\chi$ die Bedeutung haben:
\Weq{}{2}{\psi(x) = \dfrac{-1}{x}, \quad \chi(x) = \dfrac{\omega x+1}{x-\omega}, \quad \omega = \varepsilon + \varepsilon^{-1}.}

Setzen wir $\Theta(x) = \varepsilon x$, so wird die ganze Ikosaëdergruppe
\Weq{}{3}{P = Q + Q\Theta + Q\Theta^2 + Q\Theta^3 + Q\Theta^4,}
und
\Weq{}{4}{Q_h = \Theta^{-h} Q \Theta^h}
sind die zu $Q$ conjugirten Tetraëdergruppen.

\NFolio{2}{420}Nun haben wir im \Go{\Here-s-2-56}{\S.\,56} zwei Formen $f$ und $H$ vom $6^{\text{ten}}$ und $8^{\text{ten}}$ Grade kennen gelernt, die durch die Tetraëdersubstitutionen, wenn sie homogen und mit der Determinante 1 genommen werden, absolut ungeändert bleiben. Diese Formen können wir freilich nicht geradezu in der Form anwenden, wie sie dort gegeben sind, weil dort die Tetraëdergruppe in anderer Gestalt vorausgesetzt war. Wir finden aber die erste dieser Formen sehr einfach, wenn wir uns erinnern, dass ihre Wurzeln die zweizähligen Pole der Tetraëdergruppe waren, also die Wurzeln der drei Gleichungen
\[x = \psi(x), \quad x = \chi(x), \quad x = \psi\chi(x)\]
oder
\[x^2 + 1 = 0, \quad x^2 - 2\omega x - 1 = 0, \quad \omega x^2 + 2x - \omega = 0,\]
und man erhält also mit Benutzung der Relation
\[\omega^2 + \omega = 1\]
die Gleichung für die zweizähligen Pole
\[(x^2+1)(x^4+2x^3-6x^2-2x+1) = 0.\]

Daher wird die gesuchte Tetraëderform $6^{\text{ten}}$ Grades in den homogenen Variablen $x_1, x_2$
\Weq{}{5}{t(x_1,x_2) = x_1^6 + 2x_1^5x_2 - 5x_1^4x_2^2 - 5x_1^2x_2^4 - 2x_1x_2^5 + x_2^6.}

Die zweite Tetraëderform, die wir suchen, ist die Hesse'sche Determinante hiervon.

Setzen wir
\[\tilde\omega(x_1,x_2) = \dfrac{1}{5^2 \cdot 4^2} \left\{ t''(x_1,x_1)\, t''(x_2,x_2) - [t''(x_1,x_2)]^2 \right\},\]
so ergiebt eine einfache Rechnung
\Weq{e-2-111-6}{6}{\tilde\omega(x_1,x_2) = -(x_1^8+x_2^8) + (x_1^7x_2 - x_1x_2^7) - 7(x_1^6x_2^2+x_1^2x_2^6) - 7(x_1^5x_2^3-x_1^3x_2^5).}

Wir führen noch die drei Ikosaëderformen $12^{\text{ten}}$, $20^{\text{sten}}$ und $30^{\text{sten}}$ Grades an, die ja auch durch die Tetraëdersubstitutionen ungeändert bleiben (\Go{\Here-s-2-60}{\S.\,60}):
\Weq{}{7}{f(x_1,x_2) = x_1x_2(x_1^{10}+11x_1^5x_2^5-x_2^{10})}
\Weq{e-2-111-8}{8}{\Tight H(x_1,x_2) = -(x_1^{20}+x_2^{20}) + 228(x_1^{15}x_2^5-x_1^5x_2^{15}) - 494x_1^{10}x_2^{10}}
\Weq{}{9}{\Tight T(x_1,x_2) = (x_1^{30}+x_2^{30}) + 522(x_1^{25}x_2^5-x_1^5x_2^{25}) - 10005(x_1^{20}x_2^{10}+x_2^{20}x_1^{10}).}

\NFolio{2}{421}Bilden wir aus diesen invarianten Formen des Tetraëders Functionen von $x_1:x_2$ und setzen $\vartheta = x_1:x_2$, so ergeben sich Functionen, die durch die linearen gebrochenen Tetraëdersubstitutionen ungeändert bleiben, und die daher Wurzeln von Resolventen $5^{\text{ten}}$ Grades der Ikosaëdergleichung sind. Die Ikosaëdergleichung selbst erhält man in zwei Formen, wenn man
\Weq{e-2-111-10}{10}{H^3 = zf^5,\quad T^2 = z_1f^5,\quad z + z_1 = 1728}
setzt, und die Resolventen hängen rational von $z$ ab.

Bezeichnen wir für den Augenblick mit $\varphi(x_1, x_2)$ irgend eine absolut invariante Form des Tetraëders, so geht diese Form durch irgend eine der Substitutionen $Q\Theta$ in
\Weq{e-2-111-11}{11}{\varphi_\varepsilon = \varphi(\varepsilon^{-2}x_1,\ \varepsilon^2x_2)}
über, und diese Function bleibt ungeändert durch die Substitutionen der Gruppe $\Theta^{-1}Q\Theta$.

\emph{Daraus ergiebt sich, dass jede symmetrische Function der fünf Formen $\varphi_\varepsilon$ eine Invariante der Ikosaëdergruppe ist, und daher nach dem Satze \Go{\Here-s-2-61}{\S.\,61} durch die Grundformen $f, H, T$ ausgedrückt werden kann.}

Dieser Satz gestattet eine verhältnissmässig leichte Berechnung der Resolventen.

Die einfachsten Functionen, die wir als Wurzeln von Resolventen verwenden können, sind
\Weq{e-2-111-12}{12}{r = \frac{t^2}{f},\quad u = \frac{f^2t}{T},\quad v = \frac{f\tilde\omega}{H}.}

Bemerken wir zunächst, dass die symmetrischen Grundfunctionen der fünf Functionen $t_\varepsilon$ Ikosaëderinvarianten der Grade $6, 12, 18, 30$\Sic{2x279} sind, so folgt aus den Sätzen in \Go{\Here-s-2-61}{\S.\,61}, da die Gradzahlen $6, 18$ unter diesen Invarianten nicht vorkommen, eine Gleichung von der Form
\Weq{}{13}{t^5 + aft^3 + bf^2t + cT = 0,}
worin $a, b, c$ Zahlencoëfficienten sind. Um sie zu bestimmen, bezeichnen wir mit $S(\varphi)$ die Summe der fünf Functionen $\varphi_\varepsilon$ in \Go{\Here-e-2-111-11}{(11)} und mit $\Pi(\varphi)$ ihr Product, und erhalten aus den Newton'schen Formeln (Bd.~I, \Go{\Here-s-1-42}{\S.\,42}):
\Weq{e-2-111-14}{14}{af = -\tfrac{1}{2}S(t^2),\quad bf^2 = \tfrac{1}{2}a^2f^2 - \tfrac{1}{4}S(t^4),\quad cT = -\Pi(t).}

In den Summen $S(\varphi)$ haben nur solche Glieder $x_1^h x_2^k$ einen von Null verschiedenen Coëfficienten, in denen $h - k$ durch 5 theilbar ist. Man erhält also $a, b, c$ durch Gleichsetzen der
\NFolio{2}{422}Coëfficienten von $x_1^{11}x_2,\Br \ x_1^{22}x_2^2,\Br \ x_1^{30}$ auf beiden Seiten der Gleichungen \Go{\Here-e-2-111-14}{(14)}, und findet so die Relation
\Weq{e-2-111-15}{15}{t^5 - 10ft^3 + 45f^2t - T = 0,}
oder auch
\Weq{e-2-111-16}{16}{t^2(t^4 - 10ft^2 + 45f^2)^2 - T^2 = 0.}

Aus \Go{\Here-e-2-111-16}{(16)} und \Go{\Here-e-2-111-15}{(15)} ergeben sich nun nach \Go{\Here-e-2-111-10}{(10)} und \Go{\Here-e-2-111-12}{(12)} die Gleichungen $5^{\text{ten}}$ Grades für $r$ und für $u$
\Weq{}{17}{r(r^2 - 10r + 45)^2 = z_1,}
\Weq{}{18}{\Tight u^5 - \frac{10u^3}{z_1} + \frac{45u}{z_1^2} - \frac{1}{z_1^2} = 0.}

Die letzte dieser Gleichungen geht durch die Substitution
\Weq{}{19}{y = -\frac{1}{3u},\quad z_1 = 27\gamma}
in die Form
\Weq{}{20}{y^5 + 15y^4 - 10\gamma y^2 + 3\gamma^2 = 0}
über, die wir bereits im \Go{\Here-s-1-75}{\S.\,75} des ersten Bandes als eine Normalform der Gleichung $5^{\text{ten}}$ Grades kennen gelernt haben.

\WSec{2}{112}{Die Hauptresolvente fünften Grades.}{Die Hauptresolvente fünften Grades.}
Wenn man die Functionen $u, v$ gleichzeitig benutzt, so kann man eine Schaar von Resolventen ableiten, die die Form der Hauptgleichung $5^{\text{ten}}$ Grades haben, und sich direct mit einer beliebig gegebenen Hauptgleichung $5^{\text{ten}}$ Grades in Uebereinstimmung bringen lassen\footnote{Kiepert, Göttinger Nachrichten 1878. Crelle's Journal, Bd.~87. Klein, Ikosaëder, S.~106.}.

Da es beim Ikosaëder keine Invarianten $8^{\text{ten}}$, $14^{\text{ten}}$, $16^{\text{ten}}$, $22^{\text{sten}}$ oder $28^{\text{sten}}$ Grades giebt, so müssen die Functionen $S(\tilde\omega)$, $S(t\tilde\omega)$, $S(\tilde\omega^2)$, $S(t\tilde\omega^2)$, $S(t^2\tilde\omega^2)$ verschwinden, und wenn wir also
\Weq{e-2-112-1}{1}{Y = \alpha\tilde\omega + \beta t\tilde\omega}
setzen, so werden auch die Functionen
\[S(Y),\quad S(Y^2)\]
für beliebige Werthe der Parameter $\alpha, \beta$ verschwinden, und daraus ergiebt sich eine identische Gleichung von der Form
\Weq{}{2}{\Folio{2}{423}Y^5 + 5aY^2 + 5bY + c = 0,}
worin $a, b, c$ homogene Functionen $3^{\text{ten}}$, $4^{\text{ten}}$, $5^{\text{ten}}$ Grades von $\alpha, \beta$ bedeuten, deren Coëfficienten Ikosaëderinvarianten sind.

Die Function $c$ können wir leicht aus der Formel bestimmen
\[c = -\Pi(\tilde\omega)\,\Pi(\alpha + \beta t).\]

Es ist nämlich nach \Go{\Here-e-2-111-15}{(15) des vorigen Paragraphen} für ein unbestimmtes $\lambda$
\[\lambda^5 - 10f\lambda^3 + 45f^2\lambda - T = \Pi(\lambda - t),\]
also, wenn man $\lambda = -\alpha : \beta$ setzt
\[\Pi(\alpha + \beta t) = \alpha^5 - 10f\alpha^3\beta^2 + 45f^2\alpha\beta^4 + T\beta^5,\]
und ferner ergiebt sich ohne Weiteres durch Vergleichung eines Gliedes [\Go{\Here-e-2-111-6}{\S.\,111, (6)}, \Go{\Here-e-2-111-8}{(8)}]
\[\Pi(\tilde\omega) = -H^2,\]
also
\Weq{e-2-112-3}{3}{c = H^2(\alpha^5 - 10f\alpha^3\beta^2 + 45f^2\alpha\beta^4 + T\beta^5).}

Die Coëfficienten $a, b$ berechnet man wohl am einfachsten mit Hülfe der Newton'schen Formeln (Bd.~I, \Go{\Here-s-1-42}{\S.\,42}):
\[\begin{aligned}
-15a &= S(\alpha\tilde\omega + \beta t\tilde\omega)^3\\
-20b &= S(\alpha\tilde\omega + \beta t\tilde\omega)^4,
\end{aligned}\]
indem man die Formeln anwendet, die sich nach kurzer Rechnung durch Vergleichung je eines Gliedes der rechten und linken Seite ergeben:
\[\begin{array}{ll}
S(\tilde\omega^3) = -3\cdot 5\cdot 8f^2, & S(t\tilde\omega^3) = -5T,\\
S(t^2\tilde\omega^3) = -5\cdot 72f^3, & S(t^3\tilde\omega^3) = -3\cdot 5fT,\\
S(\tilde\omega^4) = 4\cdot 5fH, & S(t^2\tilde\omega^4) = -5\cdot 12f^2H,\\
S(t^3\tilde\omega^4) = -5HT, & S(t^4\tilde\omega^4) = -4\cdot 5\cdot 27f^3H.
\end{array}\]

So findet sich
\Weq{e-2-112-4}{4}{a = 8f^2\alpha^3 + T\alpha^2\beta + 72f^3\alpha\beta^2 + fT\beta^3}
\Weq{e-2-112-5}{5}{\Tight b = -fH\alpha^4 + 18f^2H\alpha^2\beta^2 + HT\alpha\beta^3 + 27f^3H\beta^4.}

Um daraus die Resolvente der Ikosaëdergleichung zu erhalten, müssen wir statt $\tilde\omega$ und $t$ die Functionen $u, v$ [\Go{\Here-e-2-111-12}{\S.\,111, (12)}] einführen.

Setzen wir, indem wir mit $\lambda, \mu$ irgend zwei unbestimmte Grössen bezeichnen
\Weq{}{6}{\alpha = \frac{\lambda f}{H},\quad \beta = \frac{\mu f^3}{HT},}
\NFolio{2}{424}so folgt nach \Go{\Here-e-2-112-1}{(1)} und \Go{\Here-e-2-111-12}{\S.\,111, (12)}:
\Weq{}{7}{Y = \lambda v + \mu vu,}
und wenn wir, wie in \Go{\Here-s-2-111}{\S.\,111}
\Weq{e-2-112-8}{8}{\frac{H^3}{f^5} = z,\quad \frac{T^2}{f^5} = z_1,\quad z + z_1 = 1728}
setzen, so gehen die Ausdrücke \Go{\Here-e-2-112-3}{(3)}, \Go{\Here-e-2-112-4}{(4)}, \Go{\Here-e-2-112-5}{(5)} in folgende über:
\Weq{e-2-112-9}{9}{\begin{aligned}
az &= 8\lambda^3 + \lambda^2\mu + \frac{72\lambda\mu^2 + \mu^3}{z_1} \\
bz &= -\lambda^4 + \frac{18\lambda^2\mu^2 + \lambda\mu^3}{z_1} + 27\frac{\mu^4}{z_1^2} \\
cz &= \lambda^5 - 10\frac{\lambda^3\mu^2}{z_1} + \frac{45\lambda\mu^4 + \mu^5}{z_1^2},
\end{aligned}}
wenn $Y$ die Wurzel der Gleichung
\Weq{e-2-112-10}{10}{Y^5 + 5aY^2 + 5bY + c = 0}
ist. Diese Gleichung hat die Form einer Hauptgleichung $5^{\text{ten}}$ Grades, und sie kann jede Hauptgleichung darstellen, wenn wir $a, b, c$ beliebig annehmen können. Man hat also, wenn $a, b, c$ beliebig gegeben angenommen werden, aus \Go{\Here-e-2-112-9}{(9)} die drei Grössen $\lambda, \mu, z_1$ (und $z = 1728 - z_1$) zu bestimmen, und es ist eine sehr merkwürdige Eigenthümlichkeit dieses Gleichungssystemes, dass sich diese Unbekannten \emph{rational} durch die gegebenen Grössen $a, b, c$ und die Discriminante der Gleichung \Go{\Here-e-2-112-10}{(10)} ausdrücken lassen.

Um dies nachzuweisen, leiten wir aus \Go{\Here-e-2-112-9}{(9)} zunächst einfachere Gleichungen ab.

Wenn wir die zweite von ihnen mit $\lambda$ multipliciren und zur dritten addiren, so folgt
\Weq{e-2-112-11}{11}{z_1(\lambda b + c) = \mu^2a,}
und wenn wir die dritte mit $\lambda$, die zweite mit $\mu^2 : z_1$ multipliciren und subtrahiren
\Weq{e-2-112-12}{12}{z\left(\lambda c - \frac{\mu^2}{z_1}b\right) = \left(\lambda^2 - 3\frac{\mu^2}{z_1}\right)^3.}

Ebenso ergiebt sich aus der ersten und zweiten
\[z\,\frac{a\lambda + 8b}{\mu} = \lambda^3 + \frac{216\lambda^2\mu}{z_1} + 9\frac{\lambda\mu^2}{z_1} + \frac{216\mu^3}{z_1^2}.\]

\NFolio{2}{425}Diese Gleichung ergiebt, wenn man beiderseits zum Quadrat erhebt:
\[\begin{aligned}
z_1 z^2\left(\frac{a\lambda+8b}{\mu}\right)^2 &= \lambda^6 z_1 + 2\cdot 216\,\lambda^5\mu + \left(18+\frac{216^2}{z_1}\right)\lambda^4\mu^2 \\
&\quad + \frac{2\cdot 2160}{z_1}\,\lambda^3\mu^3 + \left(\frac{81}{z_1}+\frac{2\cdot 216^2}{z_1^2}\right)\lambda^2\mu^4 \\
&\quad + \frac{18\cdot 216}{z_1^2}\,\lambda\,\mu^5 + \frac{216^2\mu^6}{z_1^3},
\end{aligned}\]
und wenn man dies abzieht von der aus der ersten Gleichung \Go{\Here-e-2-112-9}{(9)} abgeleiteten Formel:
\[\begin{aligned}
27a^2z^2 &= 1728\,\lambda^6 + 2\cdot 216\,\lambda^5\mu + 27\left(1+\frac{16\cdot 72}{z_1}\right)\lambda^4\mu^2 \\
&\quad + \frac{2\cdot 2160}{z_1}\,\lambda^3\mu^3 + 27\left(\frac{2}{z_1}+\frac{72^2}{z_1^2}\right)\lambda^2\mu^4 \\
&\quad + \frac{18\cdot 216}{z_1^2}\,\lambda\,\mu^5 + \frac{27\mu^6}{z_1^2},
\end{aligned}\]
so folgt mit Rücksicht auf \Go{\Here-e-2-112-8}{(8)}:
\Weq{}{13}{z\left[27a^2 - z_1\left(\frac{a\lambda+8b}{\mu}\right)^2\right] = \left(\lambda^2-\frac{3\mu^2}{z_1}\right)^3.}

Daraus ergiebt sich weiter durch Vergleichung mit \Go{\Here-e-2-112-12}{(12)}
\Weq{}{14}{27a^2 - \frac{z_1}{\mu^2}(a\lambda+8b)^2 = \lambda c - \frac{\mu^2}{z_1}b,}
und wenn man hieraus durch \Go{\Here-e-2-112-11}{(11)} das Verhältniss $\mu^2:z_1$ eliminirt, so ergiebt sich die quadratische Gleichung für $\lambda$:
\Weq{e-2-112-15}{15}{\begin{aligned} \lambda^2(a^4+abc-b^3) - \lambda(11a^3b-ac^2+2b^2c) \\ - 27a^3c + 64a^2b^2 - bc^2 = 0. \end{aligned}}

Die Discriminante dieser quadratischen Gleichung ist
\[\begin{aligned}
\Delta &= (11a^3b - ac^2 + 2b^2c)^2 \\
&\quad + 4(a^4+abc-b^3)(27a^3c - 64a^2b^2 + bc^2) \\
&= a^2(108a^5c - 135a^4b^2 + 90a^2bc^2 \\
&\quad - 320ab^3c + 256b^5 + c^4).
\end{aligned}\]

Im \Go{\Here-s-1-74}{\S.\,74} des ersten Bandes ist die Discriminante $D$ der Hauptgleichung $5^{\text{ten}}$ Grades abgeleitet. Wenn man in der dort gefundenen Formel \Go{\Here-e-1-74-3}{(3)}
\[a_0=1,\quad a_3=5a,\quad a_4=5b,\quad a_5=c\]
\NFolio{2}{426}einsetzt, so findet sich
\[D = 5^5(108a^5c-135a^4b^2+90a^2bc^2 - 320ab^3c+256b^5+c^4),\]
so dass sich
\Weq{}{16}{5^5\Delta = a^2D}
ergiebt, und man aus \Go{\Here-e-2-112-15}{(15)} für $\lambda$ den Ausdruck
\[\lambda = \frac{11a^3b - ac^2 + 2b^2c + \frac{1}{25}a\sqrt{\frac{1}{5}D}}{2(a^4+abc-b^3)}\]
erhält, in dem die Quadratwurzel beide Vorzeichen haben kann.

Man sieht, dass ausser der Quadratwurzel aus der Discriminante, die rational durch die Wurzeln ausdrückbar ist, noch $\sqrt5$ darin vorkommt.

Hat man $\lambda$ berechnet, so erhält man aus \Go{\Here-e-2-112-11}{(11)} das Verhältniss $z_1:\mu^2$ und aus \Go{\Here-e-2-112-12}{(12)} die letzte Unbekannte $z$ \emph{rational} durch $\lambda$ dargestellt.

\WSec{2}{113}{Resolventen sechsten Grades.}{Resolventen sechsten Grades.}
Um die Resolventen $6^{\text{ten}}$ Grades der Ikosaëdergleichung zu finden, gehen wir von einer der in der Ikosaëdergruppe enthaltenen Diëdergruppen $D_5$ aus (\Go{\Here-s-2-111}{\S.\,111}, 2.). Die Darstellung der Ikosaëdergruppe [\Go{\Here-e-2-58-20}{\S.\,58, (20)}] giebt uns unmittelbar die Zerlegung in die Nebengruppen; ist
\Weq{}{1}{Q = \Theta^r,\ \Theta^r\psi,\ r=0,1,2,3,4}
die Diëdergruppe, von der wir ausgehen, so erhalten wir die volle Ikosaëdergruppe
\Weq{e-2-113-2}{2}{P = Q + Q\chi + Q\chi\Theta + Q\chi\Theta^2 + Q\chi\Theta^3 + Q\chi\Theta^4.}

Ist dann $U_\infty$ eine Function, die durch die Substitutionen von $Q$ ungeändert bleibt und durch
\[\chi,\ \chi\Theta,\ \chi\Theta^2,\ \chi\Theta^3,\ \chi\Theta^4\]
in
\[U_0,\ U_1,\ U_2,\ U_3,\ U_4\]
übergeht, so sind die $U_\infty, U_0, U_1, U_2, U_3, U_4$ die Wurzeln einer Resolvente $6^{\text{ten}}$ Grades. (Ueber die Bezeichnung $U_\infty$ vgl. \Go{\Here-s-2-65}{\S.\,65}.)

\NFolio{2}{427}Um die Galois'sche Gruppe dieser Gleichung $6^{\text{ten}}$ Grades zu erhalten, haben wir den Einfluss zu untersuchen, den die Anwendung der Ikosaëdersubstitutionen auf das System der Nebengruppen \Go{\Here-e-2-113-2}{(2)} hat. Es genügt dazu, die Substitutionen $\Theta$, $\psi$, $\chi$ zu betrachten. Es ist aber, wenn wir die Reihenfolge der Nebengruppen in \Go{\Here-e-2-113-2}{(2)} beachten, nach \Go{\Here-e-2-58-23}{\S.\,58, (23)}, \Go{\Here-e-2-58-25}{(25)}:
\[\begin{aligned}
P\Theta &= Q + Q\chi\Theta + Q\chi\Theta^2 + Q\chi\Theta^3 + Q\chi\Theta^4 + Q\chi \\
P\psi &= Q + Q\chi + Q\chi\Theta^4 + Q\chi\Theta^3 + Q\chi\Theta^2 + Q\chi\Theta \\
P\chi &= Q\chi + Q + Q\chi\Theta + Q\chi\Theta^3 + Q\chi\Theta^2 + Q\chi\Theta^4,
\end{aligned}\]
und daraus folgt, dass sich die Indices von $U$ folgendermaassen vertauschen:
\[\begin{array}{c@{\quad}cccccc}
 & \infty, & 0, & 1, & 2, & 3, & 4 \\
\cline{2-7}
\Theta) & \infty & 1 & 2 & 3 & 4 & 0 \\
\psi) & \infty & 0 & 4 & 3 & 2 & 1 \\
\chi) & 0 & \infty & 1 & 3 & 2 & 4.
\end{array}\]

Bezeichnen wir den Index allgemein mit $\xi$, und nehmen, wie im siebenten Abschnitte, $\xi$ nach dem Modul 5, so dass zwei nach dem Modul 5 congruente Zahlen als nicht verschieden gelten, so können wir diese Vertauschungen so darstellen:
\[\Theta = (\xi,\ \xi+1),\quad \psi = (\xi,\ -\xi),\quad \chi = \left(\xi,\ \frac{1}{\xi}\right)\!.\]

\emph{Daraus folgt aber, dass die Gruppe unserer Gleichung} $6^{\text{ten}}$ \emph{Grades mit der Congruenzgruppe} $L_5$ (\Go{\Here-s-2-68}{\S.\,68}) \emph{übereinstimmt.}

Um zur Bildung von Resolventen $6^{\text{ten}}$ Grades zu gelangen, müssen wir ähnlich wie bei den Resolventen $5^{\text{ten}}$ Grades verfahren.

Wir haben schon im \Go{\Here-s-2-55}{\S.\,55} die Grundformen der Diëdergruppen kennen gelernt. Wir stellen sie jetzt in der Form dar:
\[\varphi_1 = x_1x_2,\quad \varphi_2 = x_1^5+ix_2^5,\quad \varphi_3 = x_1^5-ix_2^5.\]

Nehmen wir $\Theta$ und $\psi$ mit der Determinante 1, also
\[\Theta = \begin{pmatrix} e^{\frac{\pi i}{5}}, & 0 \\ 0, & e^{-\frac{\pi i}{5}} \end{pmatrix},\quad \psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix};\]
so ändern sich die Grundformen $\varphi_1, \varphi_2, \varphi_3$ in folgender Weise:
\[\begin{array}{c@{\quad}ccc}
 & \varphi_1 & \varphi_2 & \varphi_3 \\
\cline{2-4}
\Theta) & \varphi_1 & -\varphi_2 & -\varphi_3 \\
\psi) & -\varphi_1 & -i\varphi_2 & i\varphi_3.
\end{array}\]

\NFolio{2}{428}Es sind also $\varphi_1^2,\Br  \varphi_2^4,\Br  \varphi_3^4,\Br  \varphi_2\varphi_3$ absolut invariant, und wenn wir daher, wie im \Go{\Here-s-2-111}{\S.\,111}, unter $f, H, T$ die Ikosaëderinvarianten verstehen, so können wir folgende Functionen als Wurzeln von Resolventen $6^{\text{ten}}$ Grades einführen:
\[\frac{\varphi_1^2H}{f^2},\quad \frac{\varphi_2^4}{H},\quad \frac{\varphi_3^4}{H},\quad \frac{\varphi_2\varphi_3H}{T}.\]

Um die Ausdrücke für die übrigen Wurzeln zu erhalten, muss der Einfluss der mit der Determinante 1 genommenen Substitutionen $\Theta^r\chi$ auf die Functionen $\varphi_1, \varphi_2, \varphi_3$ untersucht werden. Wir wollen dies nur für die Function $\varphi_1$ durchführen, die zu der einfachsten Resolvente $6^{\text{ten}}$ Grades führt.

Wenn wir in $\varphi_1$ die Substitution $\chi$ in der Form \Go{\Here-e-2-58-26}{\S.\,58, (26)} anwenden, also $x_1, x_2$ durch
\[\frac{x_1}{\varepsilon-\varepsilon^{-1}}+\frac{x_2}{\varepsilon^2-\varepsilon^{-2}},\quad \frac{x_1}{\varepsilon^2-\varepsilon^{-2}}-\frac{x_2}{\varepsilon-\varepsilon^{-1}}\]
ersetzen, so geht $\varphi_1$ in
\[\frac{-x_1^2+x_1x_2+x_2^2}{\sqrt5}
\Sic{2x281}\]
über. Wir setzen demnach
\Weq{e-2-113-3}{3}{w_\infty = 5\varphi_1^2 = 5x_1^2x_2^2,}
und erhalten durch Anwendung der Substitutionen $\chi\Theta^r$ daraus die fünf weiteren Formen
\Weq{e-2-113-4}{4}{w_r = (\varepsilon^rx_1^2+x_1x_2-\varepsilon^{-r}x_2^2)^2.}

Nun sind die symmetrischen Functionen der sechs Formen $w$ invariante Ikosaëderformen, und danach kann man leicht die Coëfficienten der Gleichung bilden, deren Wurzeln die $w$ sind.

Wir erhalten durch Vergleichung der Grade und je eines Coëfficienten für die Potenzsummen der $w$
\[S(w)=0,\ S(w^2)=0,\ S(w^3)=30f,\ S(w^4)=0,\ S(w^5)=-5H,\]
und so das Product aller sechs $w$
\[\Pi(w)=5f^2,\]
und demnach ergiebt sich nach den Newton'schen Formeln (Bd.~I, \Go{\Here-s-1-42}{\S.\,42}) für $w$ die Gleichung
\Weq{}{5}{w^6-10fw^3+Hw+5f^2=0.}

Setzen wir also
\Weq{}{6}{U=\frac{wH}{f^2},\ z=\frac{H^3}{f^2},\Sic{2x280}}
\NFolio{2}{429}so folgt hieraus die Gleichung $6^{\text{ten}}$ Grades für $U$:
\Weq{}{7}{U^6 - 10\,z\,U^3 + z^2\,U + 5\,z^2 = 0}
als \emph{Resolvente $6^{\text{ten}}$ Grades} der Ikosaëdergleichung.

Setzen wir nach \Go{\Here-e-2-113-3}{(3)} und \Go{\Here-e-2-113-4}{(4)}
\Weq{}{8}{\begin{aligned}
\sqrt{w_\infty} &= \sqrt{5}\,x_1\,x_2 \\
\sqrt{w_r} &= \varepsilon^r x_1^2 + x_1 x_2 - \varepsilon^{-r} x_2^2,
\end{aligned}}
so ergeben sich daraus die folgenden Relationen:
\Weq{e-2-113-9}{9}{\begin{aligned}
\sqrt{5\,w_\infty} &= \sqrt{w_0} + \sqrt{w_1} + \sqrt{w_2} + \sqrt{w_3} + \sqrt{w_4} \\
0 &= \sqrt{w_0} + \varepsilon^2\sqrt{w_1} + \varepsilon^4\sqrt{w_2} + \varepsilon\sqrt{w_3} + \varepsilon^3\sqrt{w_4} \\
0 &= \sqrt{w_0} + \varepsilon^3\sqrt{w_1} + \varepsilon\sqrt{w_2} + \varepsilon^4\sqrt{w_3} + \varepsilon^2\sqrt{w_4}
\end{aligned}}
\Weq{e-2-113-10}{10}{\Tight \frac{x_1\sqrt{5}}{x_2} = \frac{\sqrt{w_0} + \varepsilon^4\sqrt{w_1} + \varepsilon^3\sqrt{w_2} + \varepsilon^2\sqrt{w_3} + \varepsilon\sqrt{w_4}}{\sqrt{w_\infty}},}
und in den Gleichungen \Go{\Here-e-2-113-9}{(9)}, \Go{\Here-e-2-113-10}{(10)} können, da sie homogen sind, an Stelle der $w$ auch die $U$ gesetzt werden.

Auf die Gleichungen $6^{\text{ten}}$ Grades, deren Wurzeln den Relationen \Go{\Here-e-2-113-9}{(9)} genügen, hat zuerst Jacobi hingewiesen; man nennt sie daher Jacobi'sche Gleichungen $6^{\text{ten}}$ Grades\footnote{Suite des notices sur les fonctions elliptiques. Crelle's Journal, Bd.~III (1828); Werke, Bd.~I, S.~261.}.

\WSec{2}{114}{Ueber die Lösung der Ikosaëdergleichung durch transcendente Functionen.}{Ueber die Lösung der Ikosaëdergleichung durch transcendente Functionen.}
Wir wollen hier, ohne auf Beweise oder nähere Ausführungen einzugehen, kurz auf die Beziehungen hinweisen, die zwischen den durchgeführten Untersuchungen und der Theorie gewisser transcendenter Functionen, besonders der Theorie der elliptischen Functionen und der Theorie der hypergeometrischen Reihen bestehen, woraus sich die Auflösung der Ikosaëdergleichung und damit aller ihrer Resolventen durch transcendente Functionen ergiebt. Dies führt aus dem Gebiete der Algebra hinaus, steht aber zu ihr etwa in derselben Beziehung, wie wenn man bei der Berechnung von Wurzelgrössen Logarithmen, oder bei den cubischen Gleichungen die Winkeltheilung anwendet.

\NFolio{2}{430}Wir müssen uns hier auf eine kurze Angabe der Resultate beschränken, und werden in der Folge keine Anwendungen davon machen, so dass diese Ausführungen, die nur einem mit der Theorie der transcendenten Functionen einigermaassen vertrauten Leser ganz verständlich sein können, ohne Störung des Zusammenhanges auch übergangen werden können.

Es möge $\omega$ eine Variable bedeuten, deren imaginärer Theil positiv ist, so dass
\Weq{}{1}{q = e^{\pi i \omega}}
eine Grösse ist, deren absoluter Werth ein echter Bruch ist. Wir wollen die folgenden drei Functionen dieser Variablen $\omega$ betrachten:
\Weq{e-2-114-2}{2}{\eta(\omega) = q^{1/12}\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu}) = q^{1/12}\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu q^{3\nu^2+\nu} = \sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu q^{\frac{(6\nu+1)^2}{12}},}
\Weq{}{3}{\Tight f(\omega) = q^{-\frac{1}{24}}\prod(1 + q^{2\nu-1}),}
\Weq{}{4}{\Tight \gamma_2(\omega) = \frac{f(\omega)^{24} - 16}{f(\omega)^8}\footnotemark{}.}
\footnotetext{Man vergl.: Weber, „Elliptische Functionen und algebraische Zahlen“. Braunschweig 1891. S.~63, 86, 149.}

In der Transformationstheorie der elliptischen Functionen\footnote{Ebend., S.~263, 316.} wird eine Gleichung $6^{\text{ten}}$ Grades abgeleitet, deren Wurzeln die sechs Grössen
\Weq{e-2-114-5}{5}{v_\infty = 5\left(\frac{\eta(5\omega)}{\eta(\omega)}\right)^2, \qquad v_\xi = \left(\frac{\eta\left(\dfrac{-24\xi+\omega}{5}\right)}{\eta(\omega)}\right)^2}
sind, wenn $\xi$ ein volles Restsystem nach dem Modul 5 durchläuft. Diese Gleichung lautet
\Weq{e-2-114-6}{6}{v^6 + 10v^3 - \gamma_2(\omega)v + 5 = 0,}
und hat, wie man sieht, grosse Aehnlichkeit mit der im vorigen Paragraphen betrachteten Resolvente $6^{\text{ten}}$ Grades
\Weq{e-2-114-7}{7}{U^6 - 10zU^3 + z^2U + 5z^2 = 0.}

Diese beiden Gleichungen gehen geradezu in einander über, wenn man
\Weq{e-2-114-8}{8}{z = \gamma_2(\omega)^3}
\Weq{e-2-114-9}{9}{\Tight U = -\gamma_2(\omega)v}
\NFolio{2}{431}setzt. Die Gleichung \Go{\Here-e-2-114-6}{(6)} hat dieselbe Galois'sche Gruppe, wie \Go{\Here-e-2-114-7}{(7)}. Wir können nun eine beliebige unter den Wurzeln von \Go{\Here-e-2-114-7}{(7)} für $U_\infty$ setzen, und folglich können wir $U_\infty$ und $v_\infty$ in \Go{\Here-e-2-114-9}{(9)} einander entsprechen lassen. Dann können wir von den übrigen Wurzeln von \Go{\Here-e-2-114-7}{(7)} eine beliebige für $U_0$ nehmen, weil wir $x_1, x_2$ in \Go{\Here-e-2-113-4}{\S.\,113, (4)} durch $\varepsilon^r x_1$, $\varepsilon^{-r} x_2$ ersetzen können. Wir lassen also $U_0$ und $v_0$ einander entsprechen. Endlich können wir über die imaginäre fünfte Einheitswurzel $\varepsilon$ noch so verfügen, dass $U_1$ und $v_1$ sich entsprechen, und dann folgt aus der Uebereinstimmung der Gruppe, dass überhaupt $U_\xi$ und $v_\xi$ sich entsprechen, dass also
\Weq{e-2-114-10}{10}{U_\xi = -\gamma_2(\omega)v_\xi, \qquad \xi = \infty, 0, 1, 2, 3, 4}
ist. \emph{Wenn wir also $\omega$ bei gegebenem $z$ aus der transcendenten Gleichung \Go{\Here-e-2-114-8}{(8)} bestimmen, so geben uns \Go{\Here-e-2-114-10}{(10)} und \Go{\Here-e-2-114-5}{(5)} die vollständige Lösung der Ikosaëderresolvente $6^{\text{ten}}$ Grades.}

Nach \Go{\Here-e-2-114-2}{(2)} und \Go{\Here-e-2-114-5}{(5)} ergiebt sich für $\xi = 0, 1, 2, 3, 4$
\Weq{e-2-114-11}{11}{\eta(\omega)\sqrt{v_\xi} = \sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{\pi i}{60}(\omega - 24\xi)(6\nu+1)^2}.}

Der Exponent $(6\nu+1)^2$ kann nach dem Modul 5 nur den Rest $0, 1, -1$ geben. Lässt man also $\nu_1, \nu_2$ alle Zahlen durchlaufen, die den Bedingungen
\[\nu_1 \equiv 1, 2, \qquad \nu_2 \equiv 0, 3 \pmod{5}\]
genügen, so können wir den Ausdruck \Go{\Here-e-2-114-11}{(11)} so zerlegen:
\Weq{}{12}{\eta(\omega)\sqrt{v_\xi} = \eta(5\omega) + \varepsilon^\xi \sum\limits^{\nu_1}(-1)^{\nu_1} e^{\frac{\pi i}{60}\omega(6\nu_1+1)^2} + \varepsilon^{-\xi}\sum\limits^{\nu_2}(-1)^{\nu_2} e^{\frac{\pi i}{60}\omega(6\nu_2+1)^2},\Sic{2x282}}
wenn $\varepsilon = e^{\frac{2\pi i}{5}}$ gesetzt ist. Hieraus erkennt man, dass die Grössen $\sqrt{v_\xi}$ die Relationen \Go{\Here-e-2-113-9}{(9) des vorigen Paragraphen} befriedigen, und die Formel \Go{\Here-e-2-113-10}{(10), \S.\,113} ergiebt für die Wurzel $x = x_1 : x_2$ der Ikosaëdergleichung den Ausdruck:
\Weq{}{13}{\eta(5\omega)x = \sum\limits^{\nu_1}(-1)^{\nu_1} e^{\frac{\pi i}{60}\omega(6\nu_1+1)^2}.\Sic{2x283}}

Die übrigen Wurzeln erhält man, wenn man auf $x$ die Ikosaëdersubstitutionen anwendet. Man kann sie aber auch dadurch
\NFolio{2}{432}bilden, dass man die Variable $\omega$ durch einen äquivalenten Werth ersetzt (Bd.~I, \Go{\Here-s-1-120}{\S.\,120}).

\Strich

Wir wollen hier endlich auch noch die Lösung der Ikosaëdergleichung durch hypergeometrische Reihen kurz erwähnen. Nach Gauss verstehen wir unter
\[F(\alpha, \beta, \gamma, \xi)\]
die unendliche Reihe
\[1 + \frac{\alpha\beta}{1\cdot\gamma}\xi + \frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\,\gamma(\gamma+1)}\xi^2 + \frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\cdot 2\cdot 3\,\gamma(\gamma+1)(\gamma+2)}\xi^2 + \cdots
\Sic{2x284}\]

Setzen wir darin
\[z = 1728\,\xi,\]
so erhält die Wurzel der Ikosaëdergleichung
\[H^3 - zf^5 = 0\]
den Ausdruck
\[x = \xi^{\frac{1}{3}}\,\frac{F\left(\dfrac{11}{60}, \dfrac{19}{60}, \dfrac{4}{3}, \xi\right)}{F\left(\dfrac{11}{60}, \dfrac{-1}{60}, \dfrac{1}{3}, \xi\right)}.
\Sic{2x285}\]

Diese Reihen convergiren nur, so lange der absolute Werth von $\xi$ ein echter Bruch ist, können aber für andere Werthe von $\xi$ durch ähnliche Reihen ersetzt werden.\footnote{H. A. Schwarz, „Ueber diejenigen Fälle, in denen die Gauss'sche Reihe $F(\alpha,\beta,\gamma,x)$ eine algebraische Function ihres vierten Elementes ist“. Crelle's Journal, Bd.~75, 1872 (gesammelte mathematische Werke, Bd.~II). F. Klein, Vorlesungen über das Ikosaëder, Abschnitt I, Cap.~III.}

\UnitStart{c-2-14}{2}{Abschnitt 14. Gruppen linearer ternärer Substitutionen.}{Band II, Abschnitt 14}
\NextFolio{2}{433}\ChapterHead{Vierzehnter Abschnitt.}{Gruppen linearer ternärer Substitutionen.}
\WSec{2}{115}{Ternäre lineare Substitutionsgruppe vom $168^{\text{sten}}$ Grade.}{Ternäre lineare Substitutionsgruppe vom 168 sten Grade.}
Die Frage nach der Gesammtheit aller möglichen endlichen
Gruppen linearer Substitutionen von mehreren, insbesondere
derer von drei und vier Dimensionen, ist von C. Jordan behandelt,
der, ähnlich wie es für die binären Substitutionen geschehen,
eine endliche Anzahl von Typen solcher Gruppen aufgestellt hat\footnote{C. Jordan, Mémoire sur les équations différentielles linéaires à
intégrale algébrique. Crelle's Journal für Mathematik, Bd.~84 (1878). Sur
la détermination des groupes d'ordre fini etc. Atti della R. Accademia di
Napoli, Vol.~VIII (1879). Valentiner, Kjób.\Sic{2x286} Skrift (6) V (1889).}. Diese allgemeinen Untersuchungen können wir
hier nicht verfolgen, wir begnügen uns, ein Beispiel einer ternären
Gruppe ausführlicher zu betrachten.

In dem Abschnitte über die Congruenzgruppen (\Go{\Here-s-2-66}{\S.\,66}) haben
wir eine Reihe \emph{einfacher} Gruppen kennen gelernt, von denen
sich die erste, vom Grade 60, als isomorph mit der Ikosaëdergruppe
erwiesen hat. Wir wollen nun die nächste dieser einfachen
Gruppen vom Grade 168 betrachten, die wir mit $L_7$ bezeichnet
haben, und versuchen, eine mit dieser isomorphe, ternäre, lineare
Substitutionsgruppe zu construiren.

Dazu führt uns das Theorem \Go{\Here-s-2-72}{\S.\,72}, I., wenn wir vier Elemente
$\tau, \chi, \omega, \Theta$ aufsuchen, die bei der Composition den Bedingungen
dieses Theorems genügen.

Wir wollen zunächst eine Substitution $\tau$ in der Normalform
annehmen
\Weq{}{1}{\tau = \begin{pmatrix} \varepsilon_1, & 0, & 0 \\ 0, & \varepsilon_2, & 0 \\ 0, & 0, & \varepsilon_3 \end{pmatrix},}
\NFolio{2}{434}und darin müssen, da $\tau$ vom $7^{\text{ten}}$ Grade sein soll, die $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3$
siebente Einheitswurzeln sein, die der Bedingung
\Weq{e-2-115-2}{2}{\varepsilon_1 \varepsilon_2 \varepsilon_3 = 1}
genügen.

Nun wollen wir die Substitution $\chi$ so zu bestimmen suchen,
dass die Bedingung $\chi \tau = \tau^4 \chi$ oder
\Weq{e-2-115-3}{3}{\tau \chi = \chi \tau^2}
erfüllt ist. Nehmen wir $\chi$ in der Form
\[\chi = \begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{pmatrix}\]
an, so ergiebt die Bedingung \Go{\Here-e-2-115-3}{(3)}
\[\begin{pmatrix} \alpha_1 \varepsilon_1, & \alpha_2 \varepsilon_1, & \alpha_3 \varepsilon_1 \\ \beta_1 \varepsilon_2, & \beta_2 \varepsilon_2, & \beta_3 \varepsilon_2 \\ \gamma_1 \varepsilon_3, & \gamma_2 \varepsilon_3, & \gamma_3 \varepsilon_3 \end{pmatrix}
=
\begin{pmatrix} \alpha_1 \varepsilon_1^2, & \alpha_2 \varepsilon_2^2, & \alpha_3 \varepsilon_3^2 \\ \beta_1 \varepsilon_1^2, & \beta_2 \varepsilon_2^2, & \beta_3 \varepsilon_3^2 \\ \gamma_1 \varepsilon_1^2, & \gamma_2 \varepsilon_2^2, & \gamma_3 \varepsilon_3^2 \end{pmatrix}.\]

Da nun $\alpha_1, \beta_1, \gamma_1$ nicht alle drei verschwinden können, so
muss $\varepsilon_1^2$ mit einer der drei Grössen $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3$ übereinstimmen.
Wäre $\varepsilon_1 = \varepsilon_1^2$, also $\varepsilon_1 = 1$, und folglich $\varepsilon_3 = \varepsilon_2^{-1}$, so könnten
weder $\varepsilon_2$ noch $\varepsilon_3 = 1$ sein, weil sonst $\tau$ die identische Substitution
wäre. Es müsste also $\beta_1 = \gamma_1 = \alpha_2 = \alpha_3 = 0$ und $\varepsilon_2^2 = \varepsilon_3$,
$\varepsilon_2^3 = 1$ sein, was unmöglich ist. Es bleiben daher nach \Go{\Here-e-2-115-2}{(2)} noch
zwei mögliche Annahmen übrig:
\[\varepsilon_1 = \varepsilon, \quad \varepsilon_2 = \varepsilon^2, \quad \varepsilon_3 = \varepsilon^4,\]
\[\Tight \varepsilon_1 = \varepsilon, \quad \varepsilon_2 = \varepsilon^4, \quad \varepsilon_3 = \varepsilon^2,\]
worin $\varepsilon$ eine imaginäre siebente Einheitswurzel ist, und diese
beiden Annahmen führen zu zwei \emph{verschiedenen} Gruppen, die
ganz gleichartig gebaut, übrigens auch isomorph sind. Wir verfolgen hier die erste Annahme weiter, setzen also
\Weq{e-2-115-4}{4}{\tau = \begin{pmatrix} \varepsilon, & 0, & 0 \\ 0, & \varepsilon^2, & 0 \\ 0, & 0, & \varepsilon^4 \end{pmatrix}, \quad \chi = \begin{pmatrix} 0, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}, \quad \chi^2 = \begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix}, \quad \chi^3 = 1.}

Dass wir die nicht verschwindenden Grössen $\alpha_3, \beta_1, \gamma_2$ gleich 1
gesetzt haben, ist keine Beschränkung, da wir jede andere Annahme durch eine Transformation der ganzen Gruppe darauf
zurückführen können.

Die Bedeutung von $\chi$ in dieser Form ist die einer cyklischen
Permutation der Variablen. Die Substitutionen $\tau, \chi$ erzeugen
zusammen eine Gruppe $\tau^\varrho \chi^\lambda$ vom $21^{\text{sten}}$ Grade.

\NFolio{2}{435}Um nun $\omega$ zu bestimmen, bedienen wir uns der Relation
\[\omega \chi = \chi^2 \omega,\]
und erhalten, wenn
\[\omega = \begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{pmatrix}\]
gesetzt wird,
\[\begin{pmatrix} \alpha_2, & \alpha_3, & \alpha_1 \\ \beta_2, & \beta_3, & \beta_1 \\ \gamma_2, & \gamma_3, & \gamma_1 \end{pmatrix}
=
\begin{pmatrix} \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \\ \alpha_1, & \alpha_2, & \alpha_3 \end{pmatrix},\]
also
\[\begin{aligned}
\alpha_1 &= \beta_3 = \gamma_2 = \alpha, \\
\alpha_2 &= \beta_1 = \gamma_3 = \beta, \\
\alpha_3 &= \beta_2 = \gamma_1 = \gamma,
\end{aligned}\]
und $\omega$ erhält also die Form
\Weq{e-2-115-5}{5}{\omega = \begin{pmatrix} \alpha, & \beta, & \gamma \\ \beta, & \gamma, & \alpha \\ \gamma, & \alpha, & \beta \end{pmatrix}.}

Drücken wir die Bedingung aus, dass $\omega$ vom $2^{\text{ten}}$ Grade
sein soll, so ergeben sich die Relationen
\Weq{e-2-115-6}{6}{\begin{aligned} \alpha^2 + \beta^2 + \gamma^2 &= 1 \\ \beta\gamma + \gamma\alpha + \alpha\beta &= 0. \end{aligned}}

Aus \Go{\Here-e-2-115-6}{(6)} ergiebt sich $(\alpha + \beta + \gamma)^2 = 1$, und wenn man die
Determinante von $\omega$ gleich 1 setzt, so folgt mit Benutzung von \Go{\Here-e-2-115-6}{(6)}
$(\alpha + \beta + \gamma)^3 = -1$, folglich
\Weq{e-2-115-7}{7}{\alpha + \beta + \gamma = -1.}

Aus \Go{\Here-e-2-115-6}{(6)} und \Go{\Here-e-2-115-7}{(7)} folgern wir noch die Relationen:
\Weq{e-2-115-8}{8}{\alpha = \beta\gamma - \alpha^2, \quad \beta = \gamma\alpha - \beta^2, \quad \gamma = \alpha\beta - \gamma^2}
\Weq{e-2-115-9}{9}{\Tight \alpha^3 + \beta^3 + \gamma^3 - 3\alpha\beta\gamma = -1,}
von denen die letztere, die man aus
\[(\alpha + \beta + \gamma)^3 - 3(\beta\gamma + \gamma\alpha + \alpha\beta)(\alpha + \beta + \gamma) = -1\]
erhält, den negativen Werth der Determinante von $\omega$ darstellt.

Endlich bilden wir noch nach den Relationen [\Go{\Here-e-2-72-15}{\S.\,72, (15)}]
\[\Theta = \chi \tau^3 \omega \tau^4, \quad \Theta^3 = \chi \tau^6 \omega \tau^2 \text{:}\]
\Weq{e-2-115-10}{10}{\Tight \Theta = \begin{pmatrix} \gamma \varepsilon^2, & \alpha \varepsilon^6, & \beta \\ \alpha, & \beta \varepsilon^4, & \gamma \varepsilon^5 \\ \beta \varepsilon^3, & \gamma, & \alpha \varepsilon \end{pmatrix}, \quad \Theta^{-1} = \begin{pmatrix} \gamma \varepsilon^5, & \alpha, & \beta \varepsilon^4 \\ \alpha \varepsilon, & \beta \varepsilon^3, & \gamma \\ \beta, & \gamma \varepsilon^2, & \alpha \varepsilon^6 \end{pmatrix}.}

\NFolio{2}{436}Wenn wir nun die Bedingung aufsuchen, dass $\Theta^4 = 1$ wird,
so haben wir $\Theta^2 = \Theta^{-2}$ zu setzen. Bilden wir also $\Theta^2$ und $\Theta^{-2}$
nach \Go{\Here-e-2-115-10}{(10)}, so kann man zuerst versuchen, die Uebereinstimmung
herzustellen, indem man eine der drei Zahlen $\alpha, \beta, \gamma$, etwa $\gamma = 0$,
setzt; dann muss aber nach \Go{\Here-e-2-115-6}{(6)} und \Go{\Here-e-2-115-7}{(7)} noch eine zweite, etwa
$\beta = 0$, und die dritte $\alpha = -1$ sein. Dann wird aber $\Theta^2$ nicht
mit $\Theta^{-2}$ übereinstimmend. Also sind alle drei Grössen $\alpha, \beta, \gamma$
von Null verschieden. Setzen wir nun das zweite und dritte
Glied der ersten Zeile in den aus \Go{\Here-e-2-115-10}{(10)} abgeleiteten Substitutionen
$\Theta^2$ und $\Theta^{-2}$ einander gleich, so ergiebt sich, wenn die Factoren
$\gamma$ und $\alpha$ abgeworfen werden:
\[\alpha(\varepsilon - \varepsilon^{-2}) = \beta(\varepsilon^{-1} - 1), \quad \gamma(\varepsilon^4 - 1) = \beta(\varepsilon^3 - \varepsilon)\]
oder
\[\alpha(\varepsilon^2 - \varepsilon^{-2}) = \beta(\varepsilon^4 - \varepsilon^{-4}), \quad \gamma(\varepsilon^2 - \varepsilon^{-2}) = \beta(\varepsilon - \varepsilon^{-1}),\]
und hieraus, wenn $h$ einen unbestimmten Factor bedeutet:
\Weq{e-2-115-11}{11}{\begin{aligned} \alpha &= h(\varepsilon^4 - \varepsilon^{-4}) \\ \beta &= h(\varepsilon^2 - \varepsilon^{-2}) \\ \gamma &= h(\varepsilon - \varepsilon^{-1}). \end{aligned}}

Der Factor $h$ wird nach \Go{\Here-e-2-115-7}{(7)} aus der Gleichung
\Weq{e-2-115-12}{12}{-1 = h(\varepsilon + \varepsilon^2 + \varepsilon^4 - \varepsilon^{-1} - \varepsilon^{-2} - \varepsilon^{-4})}
bestimmt, und es ergiebt sich nach Bd.~I, \Go{\Here-s-1-171}{\S.\,171}
\Weq{e-2-115-13}{13}{h = \frac{i}{\sqrt{7}} = \frac{-1}{\sqrt{-7}}.}

Das Vorzeichen von $\sqrt{7}$ hängt von der Wahl von $\varepsilon$ ab und
ist positiv, wenn z.\,B.
\[\varepsilon = e^{\frac{2\pi i}{7}}\]
genommen wird. Dann erhält man für $\alpha, \beta, \gamma$
\[\alpha = \frac{-2\sin\dfrac{8\pi}{7}}{\sqrt{7}}, \quad \beta = \frac{-2\sin\dfrac{4\pi}{7}}{\sqrt{7}}, \quad \gamma = \frac{-2\sin\dfrac{2\pi}{7}}{\sqrt{7}}.\]

Aus \Go{\Here-e-2-115-11}{(11)} und \Go{\Here-e-2-115-12}{(12)} ergeben sich noch die Formeln
\Weq{e-2-115-14}{14}{\begin{aligned}
\alpha\varepsilon + \beta\varepsilon^4 + \gamma\varepsilon^2 &= 1 \\
\alpha\varepsilon^{-1} + \beta\varepsilon^{-4} + \gamma\varepsilon^{-2} &= 1, \\
\alpha + \beta\varepsilon^{-1} + \gamma\varepsilon^2 &= 0 \\
\alpha + \beta\varepsilon + \gamma\varepsilon^{-2} &= 0; \\
\alpha\beta\gamma &= \tfrac{1}{7},
\end{aligned}}
\NFolio{2}{437}und $\alpha$, $\beta$, $\gamma$ sind die Wurzeln der cubischen Gleichung
\[\alpha^3 + \alpha^2 - \frac{1}{7} = 0.\]

Man kann nun nach \Go{\Here-e-2-72-15}{\S.\,72, (15)}, \Go{\Here-e-2-72-12}{(12)}, \Go{\Here-e-2-72-13}{(13)}
\Weq{e-2-115-15}{15}{\Theta^2 = \tau^4\,\omega\,\tau^5\,\chi}
setzen, und daraus erhält man leicht nach \Go{\Here-e-2-115-4}{(4)} und \Go{\Here-e-2-115-5}{(5)}
\Weq{e-2-115-16}{16}{\Theta^2 = \begin{pmatrix} \beta, & \gamma\varepsilon^3, & \alpha\varepsilon^2 \\ \gamma\varepsilon^{-3}, & \alpha, & \beta\varepsilon^{-1} \\ \alpha\varepsilon^{-2}, & \beta\varepsilon, & \gamma \end{pmatrix}.}

Vergleicht man dies mit dem Resultate, was man erhält, wenn man aus \Go{\Here-e-2-115-10}{(10)} direct $\Theta^2$ bildet, so ergiebt sich:
\Weq{e-2-115-17}{17}{\begin{aligned}
\alpha &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon + \gamma^2\varepsilon^{-2}, & \alpha &= \beta\gamma + \gamma\alpha\varepsilon^2 + \alpha\beta\varepsilon^{-1} \\
\beta &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon^3 + \gamma^2\varepsilon^{-3}, & \beta &= \beta\gamma\varepsilon^3 + \gamma\alpha + \alpha\beta\varepsilon \\
\gamma &= \alpha^2\varepsilon^2 + \beta^2\varepsilon^3 + \gamma^2\varepsilon^{-2}, & \gamma &= \beta\gamma\varepsilon^{-3} + \gamma\alpha\varepsilon^{-2} + \alpha\beta,
\end{aligned}}
und die Vergleichung mit dem aus \Go{\Here-e-2-115-10}{(10)} gebildeten $\Theta^{-2}$ ergiebt ein ganz ähnliches Formelsystem, das aus \Go{\Here-e-2-115-17}{(17)} hervorgeht, wenn $\varepsilon$ mit $\varepsilon^{-1}$ vertauscht wird, nämlich:
\[\begin{aligned}
\alpha &= \alpha^2\varepsilon + \beta^2\varepsilon^{-1} + \gamma^2\varepsilon^2, & \alpha &= \beta\gamma + \gamma\alpha\varepsilon^{-2} + \alpha\beta\varepsilon \\
\beta &= \alpha^2\varepsilon + \beta^2\varepsilon^{-3} + \gamma^2\varepsilon^3, & \beta &= \beta\gamma\varepsilon^{-3} + \gamma\alpha + \alpha\beta\varepsilon^{-1} \\
\gamma &= \alpha^2\varepsilon^{-2} + \beta^2\varepsilon^{-3} + \gamma^2\varepsilon^2, & \gamma &= \beta\gamma\varepsilon^3 + \gamma\alpha\varepsilon^2 + \alpha\beta.
\end{aligned}\]

Damit aber hierin kein Cirkelschluss liege, ist zu zeigen, dass die Relationen \Go{\Here-e-2-115-17}{(17)} in Folge der Bestimmungen \Go{\Here-e-2-115-11}{(11)}, \Go{\Here-e-2-115-12}{(12)} wirklich erfüllt sind, denn dann erst ist das Bestehen der Relation \Go{\Here-e-2-115-15}{(15)} und die Gleichheit von $\Theta^2$ mit $\Theta^{-2}$ nachgewiesen. Es genügt dazu, zwei dieser Relationen, etwa
\[\begin{aligned}
\alpha &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon + \gamma^2\varepsilon^{-2} \\
\alpha &= \beta\gamma + \gamma\alpha\varepsilon^2 + \alpha\beta\varepsilon^{-1},
\end{aligned}\]
abzuleiten; denn hat man diese nachgewiesen, so kann man darin $\varepsilon$ mit $\varepsilon^{-1}$ vertauschen, wodurch $\alpha$, $\beta$, $\gamma$ nicht geändert werden, und sodann $\varepsilon$ mit $\varepsilon^2$ und $\varepsilon^4$, wodurch $\alpha$, $\beta$, $\gamma$ in $\gamma$, $\alpha$, $\beta$ und in $\beta$, $\gamma$, $\alpha$ übergehen; und daher erhält man das ganze Formelsystem \Go{\Here-e-2-115-17}{(17)}.

Diese beiden Relationen ergeben sich aber durch eine einfache Rechnung nach \Go{\Here-e-2-115-11}{(11)}, \Go{\Here-e-2-115-12}{(12)} in der Form:
\[\begin{aligned}
&-(\varepsilon + \varepsilon^2 + \varepsilon^4 - \varepsilon^{-1} - \varepsilon^{-2} - \varepsilon^{-4})(\varepsilon^4 - \varepsilon^{-4}) \\
&= \varepsilon^{-1}(\varepsilon^4 - \varepsilon^{-4})^2 + \varepsilon(\varepsilon^2 - \varepsilon^{-2})^2 + \varepsilon^{-2}(\varepsilon - \varepsilon^{-1})^2 \\
&= (\varepsilon - \varepsilon^{-1})(\varepsilon^2 - \varepsilon^{-2}) + \varepsilon^2(\varepsilon - \varepsilon^{-1})(\varepsilon^4 - \varepsilon^{-4}) \\
&\phantom{=} + \varepsilon^{-1}(\varepsilon^2 - \varepsilon^{-2})(\varepsilon^4 - \varepsilon^{-4}).
\end{aligned}\]

\NFolio{2}{438}Aus diesen Formeln ergiebt sich leicht nach \Go{\Here-e-2-115-5}{(5)}, \Go{\Here-e-2-115-8}{(8)}, \Go{\Here-e-2-115-14}{(14)}:
\Weq{e-2-115-18}{18}{\begin{aligned}
\omega\Theta &= \begin{pmatrix} \gamma, & \alpha\varepsilon^{-2}, & \beta\varepsilon \\ \alpha\varepsilon^2, & \beta, & \gamma\varepsilon^3 \\ \beta\varepsilon^{-1}, & \gamma\varepsilon^{-3}, & \alpha \end{pmatrix}, \quad
\omega\Theta^2 = \begin{pmatrix} \gamma, & \alpha\varepsilon, & \beta\varepsilon^3 \\ \alpha\varepsilon^{-1}, & \beta, & \gamma\varepsilon^2 \\ \beta\varepsilon^{-3}, & \gamma\varepsilon^{-2}, & \alpha \end{pmatrix}, \\
\Theta\omega &= \omega\Theta^3 = \begin{pmatrix} \alpha, & \beta\varepsilon^{-1}, & \gamma\varepsilon^{-3} \\ \beta\varepsilon, & \gamma, & \alpha\varepsilon^{-2} \\ \gamma\varepsilon^3, & \alpha\varepsilon^2, & \beta \end{pmatrix}.
\end{aligned}}

Hiernach ist es nun sehr einfach, die charakteristischen Relationen des Theorems I., \Go{\Here-s-2-72}{\S.\,72} für unsere Gruppe durch wirkliche Ausrechnung zu bestätigen, und damit ist also die ternäre Gruppe $168^{\text{sten}}$ Grades hergestellt\footnote{Vergl. F. Klein, „Ueber die Transformation siebenter Ordnung der elliptischen Functionen“. „Ueber die Auflösung gewisser Gleichungen vom $7^{\text{ten}}$ und $8^{\text{ten}}$ Grade“. Mathem. Annalen, Bd.~14 u. 15. Klein-Fricke, Vorlesungen über Modul-Functionen, Bd.~I, dritter Abschnitt, Capitel VII. Gordan, „Ueber Gleichungen $7^{\text{ten}}$ Grades mit einer Gruppe von 168 Substitutionen“. Mathem. Annalen, Bd.~20, 25.}.

\WSec{2}{116}{Pole und Axen der ternären Gruppen.}{Pole und Axen der ternären Gruppen.}
Wir wollen uns jetzt der Kürze halber einer geometrischen Ausdrucksweise bedienen, indem wir die Variablen $x_1, x_2, x_3$ als Dreieckscoordinaten eines Punktes $x$ in einer Ebene betrachten, obwohl auch imaginäre Werthe von $x_1, x_2, x_3$ zulässig sein sollen.

Bedeutet $A$ eine ternäre lineare Substitution mit der Determinante 1, und ist
\Weq{e-2-116-1}{1}{(y) = A(x),}
so sind $y_1, y_2, y_3$ die Coordinaten eines zweiten Punktes $(y)$, bezogen auf dasselbe Coordinatensystem, der aus $(x)$ durch die Substitution $A$ abgeleitet ist.

Wenn $x$ eine gerade Linie durchläuft, so durchläuft auch $y$ eine gerade Linie, und wenn die Gleichungen dieser beiden Linien
\Weq{e-2-116-2}{2}{u_1x_1 + u_2x_2 + u_3x_3 = 0, \quad v_1y_1 + v_2y_2 + v_3y_3 = 0}
sind, so ergiebt sich durch Einsetzen von \Go{\Here-e-2-116-1}{(1)} in \Go{\Here-e-2-116-2}{(2)}, dass $u_1, u_2, u_3$ mit $v_1, v_2, v_3$ durch die \emph{transponirte Substitution} von $A$:
\[(u) = A_1(v)\]
\NFolio{2}{439}zusammenhängen (\Go{\Here-s-2-37}{\S.\,37}, 9.). Es wird also durch $A$ nicht nur aus jedem Punkte ein Punkt, sondern auch aus jeder geraden Linie eine gerade Linie abgeleitet.

Die durch \Go{\Here-e-2-116-1}{(1)} ausgedrückte Beziehung der Punkte $y$ zu den Punkten $x$ kann als eine \emph{Abbildung der Ebene in sich selbst} bezeichnet werden, wobei jedem Punkte ein bestimmter anderer Punkt und jeder geraden Linie eine gerade Linie entspricht. Eine solche Abbildung heisst in der Geometrie auch eine Collineation. Der Punkt $y$ heisst das \emph{Bild} des Punktes $x$ und die gerade Linie $v$ das \emph{Bild} der geraden Linie $u$. Hat man die Bilder zweier Punkte, so ist die Verbindungslinie dieser Bilder das Bild der Verbindungslinie der beiden Originalpunkte.

Bedeutet $S$ eine zweite ternäre lineare Substitution und
\[A' = S^{-1}AS\]
die aus $A$ durch $S$ transformirte Substitution, so ist
\[(y') = A'(x')\]
gleichbedeutend mit
\[(y) = A(x),\]
wenn
\[(y) = S(y'), \quad (x) = S(x')\]
gesetzt wird. Statt nun durch $S$ eine Abbildung zu definiren, kann man auch eine \emph{Coordinatentransformation} darunter verstehen, indem man unter $x_1', x_2', x_3'$ die Coordinaten des Punktes $(x)$ in einem neuen, durch $S$ bestimmten Coordinatensysteme versteht. Dann wird der Zusammenhang zwischen den beiden Punkten $x$, $y$ ebenso wie durch $A$ auch durch die transformirte Substitution $A'$ ausgedrückt, und die Transformation der Substitutionen ist also gleichbedeutend mit der Transformation des Coordinatensystems. Die Composition der transformirten Substitutionen geschieht, wie wir schon früher gesehen haben, ebenso wie die der ursprünglichen, und es entsteht also durch Transformation aus jeder Gruppe eine isomorphe Gruppe.

Von grosser Wichtigkeit ist nun die Untersuchung der Punkte, die bei der Abbildung durch eine Substitution $A$ ungeändert bleiben.

Nehmen wir $A$ in der Form an:
\[A = \begin{pmatrix} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{pmatrix},\]
\NFolio{2}{440}so erhalten wir als Bedingung dafür, dass der Punkt $y$ mit dem Punkte $x$ zusammenfällt, da ein Punkt durch die \emph{Verhältnisse} seiner Coordinaten eindeutig bestimmt ist, die, dass für einen passend bestimmten Coëfficienten $\lambda$:
\Weq{e-2-116-3}{3}{\begin{aligned}
\lambda x_1 &= \alpha\,x_1 + \beta\,x_2 + \gamma\,x_3 \\
\lambda x_2 &= \alpha'x_1 + \beta'x_2 + \gamma'x_3 \\
\lambda x_3 &= \alpha''x_1 + \beta''x_2 + \gamma''x_3,
\end{aligned}}
woraus man durch Elimination von $x_1, x_2, x_3$ die \emph{cubische} Gleichung für $\lambda$ erhält:
\Weq{e-2-116-4}{4}{\Lambda = \begin{vmatrix} \alpha - \lambda, & \beta, & \gamma \\ \alpha', & \beta' - \lambda, & \gamma' \\ \alpha'', & \beta'', & \gamma'' - \lambda \end{vmatrix} = 0.}

Es giebt daher im Allgemeinen \emph{drei Punkte}, die ihre eigenen Bilder sind, und diese wollen wir (wie bei den binären Substitutionen) die \emph{Pole der Substitution $A$} nennen. Die drei Verbindungslinien dieser Pole sind dann gleichfalls ihre eigenen Bilder, jedoch so, dass auf jeder dieser drei Geraden nur zwei Punkte liegen, die auf sich selbst abgebildet sind. Die Bilder der übrigen Punkte sind in der Linie verschoben. Diese Linien wollen wir die \emph{Axen der Substitution $A$} nennen.

Es können nun aber besondere Fälle eintreten, die hervorzuheben sind. Es können zwei oder selbst alle drei Pole in einen Punkt zusammenfallen, wie das Beispiel
\[\begin{pmatrix} \alpha & 0 & 0 \\ \alpha' & \alpha & 0 \\ \alpha'' & \beta'' & \alpha^{-2} \end{pmatrix}\]
zeigt. Hier fallen, wenn $\alpha'$, $\alpha''$, $\beta''$ von Null verschieden sind, zwei, oder wenn $\alpha = 1$ ist, alle drei Pole in einen Punkt zusammen.

Wichtiger noch ist ein anderer besonderer Fall, nämlich der, dass unendlich viele Punkte ihre eigenen Bilder sind. Wenn wir von dem Falle absehen, dass alle Punkte ihre eigenen Bilder sind, der nur bei der Multiplication vorkommt, so müssen die Punkte, die ihre eigenen Bilder sind, wenn ihrer unendlich viele sind, auf einer geraden Linie liegen; denn es kann dieser Fall nur dann eintreten, wenn für eine Wurzel von \Go{\Here-e-2-116-4}{(4)} die drei Gleichungen \Go{\Here-e-2-116-3}{(3)} aus einer von ihnen folgen, oder, was dasselbe ist, wenn mit $\Lambda$ zugleich die sämmtlichen ersten Unterdeterminanten
\NFolio{2}{441}verschwinden. Eine solche gerade Linie wollen wir eine \emph{Hauptaxe der Substitution} $A$ nennen. Aber nur gewisse besondere Substitutionen besitzen Hauptaxen. Eine Substitution mit einer Hauptaxe hat ausser dieser noch \emph{einen Pol}, der in besonderen Fällen auch in die Hauptaxe hineinfallen kann.

Legen wir, um diese Verhältnisse zu übersehen, die Hauptaxe in die Linie $x_1=0$, so muss, wenn $x_1=0$ ist, $y_1=0$, $y_2:y_3=x_2:x_3$ sein. Daraus ergiebt sich
\[\begin{aligned}
y_1 &= \alpha\, x_1\\
y_2 &= \alpha'\, x_1 + \beta\, x_2\\
y_3 &= \alpha''\, x_1 + \beta\, x_3.
\end{aligned}\]

Den ausser der Hauptaxe existirenden Pol erhalten wir, wenn wir $y_1=\alpha\,x_1$, $y_2=\alpha\,x_2$, $y_3=\alpha\,x_3$ setzen; dann ergiebt sich
\[(\beta-\alpha)\,x_2+\alpha'\,x_1=0,\quad (\beta-\alpha)\,x_3+\alpha''\,x_1=0,\]
und dieser Punkt wird dann und nur dann in die Linie $x_1=0$ fallen, wenn $\beta=\alpha$ ist. Dieser Fall kann bei endlichen Gruppen nicht eintreten (ausser bei der Multiplication).

Wenn ein von der Hauptaxe verschiedener Pol existirt, so können wir diesen in die Ecke $x_2=0$, $x_3=0$ legen, und die Substitution erhält die Form
\[y_1=\alpha\,x_1,\quad y_2=\beta\,x_2,\quad y_3=\beta\,x_3,\]
wo $\alpha$ von $\beta$ verschieden ist.

Eine gerade Linie $u_1x_1+u_2x_2+u_3x_3=0$ ist dann und nur dann ihr eigenes Bild, wenn entweder $u_2=u_3=0$ oder $u_1=0$ ist.

\emph{Wenn also eine Substitution einen Pol und eine Hauptaxe hat, so bleiben ausser dieser alle geraden Linien und nur die ungeändert, die durch den Pol gehen.}

Es ist noch zu bemerken, dass, wenn drei getrennte Pole vorhanden sind, diese nicht in eine gerade Linie fallen können, ohne dass die Linie zur Hauptaxe wird. Denn wenn eine gerade Linie ihr eigenes Bild ist, so können, wenn sich die Linie nicht Punkt für Punkt selbst entspricht, nur zwei Punkte auf ihr liegen, die ihr eigenes Bild sind.

Fassen wir dies Alles zusammen, so finden wir folgende Arten von ternären linearen Substitutionen, wobei zusammenfallende Pole nur einmal mitgezählt sind:
\begin{center}\NFolio{2}{442}\begin{tabular}{@{}l l l l@{}}
1. & Substitutionen mit drei Polen, & & \\
2. & \dito{} & \dito{} & zwei Polen,\\
3. & \dito{} & \dito{} & einem Pol,\\
4. & \dito{} & \dito{} & einer Hauptaxe und einem Pol,\\
5. & \dito{} & \dito{} & einer Hauptaxe.\\
\end{tabular}\end{center}

Als letzter Fall würde noch die Multiplication aufzuzählen sein, für den jeder beliebige Punkt sein eigenes Bild ist.

Die Art der Substitution bleibt erhalten bei jeder Transformation.

Wenn ein Punkt ungeändert bleibt durch eine Substitution $A$, so bleibt er auch bei jeder Wiederholung von $A$, also bei $A^2, A^3,\dots$, ungeändert. Die Pole von $A$ finden sich daher immer unter den Punkten, die bei der Abbildung durch $A^2$ ihre eigenen Bilder sind. Es kann aber wohl der Fall eintreten, dass z.\,B. $A$ drei Pole hat, während eine Potenz, $A^k$, eine Hauptaxe besitzt. Dann müssen zwei der Pole von $A$ auf der Hauptaxe von $A^k$ liegen, und der dritte Pol von $A$ ist der einzelne Pol von $A^k$. Ist nämlich $A$ eine Substitution mit drei Polen, so können wir sie, indem wir die Pole in die Ecken des Coordinatendreiecks legen, in die Normalform
\[A=\begin{pmatrix}\alpha, & 0, & 0\\ 0, & \beta, & 0\\ 0, & 0, & \gamma\end{pmatrix}\]
setzen, worin $\alpha,\beta,\gamma$ von einander verschieden sind. Ist nun $\beta^k=\gamma^k$, also $\beta$ von $\gamma$ um eine $k^{\text{te}}$ Einheitswurzel als Factor unterschieden, so hat $A^k$ die Linie $x_1=0$ zur Axe, und die gegenüberliegende Ecke des Coordinatendreiecks zum Pol.

Ist $A$ von endlichem Grade $\mu$, so sind $\alpha,\beta,\gamma$ $\mu^{\text{te}}$ Einheitswurzeln. Ist $A^k$ die niedrigste Potenz von $A$, die eine Hauptaxe hat, so muss $\beta:\gamma$ primitive $k^{\text{te}}$ und zugleich $\mu^{\text{te}}$ Einheitswurzel sein, und folglich muss $k$ ein echter Theiler von $\mu$ sein; wenn $k$ relativ prim zu $\mu$ ist, so hat $A^k$ dieselben drei Pole wie $A$.

\WSec{2}{117}{Anwendung auf die Gruppe $G_{168}$. Siebenzählige Pole.}{Anwendung auf die Gruppe G₁₆₈. Siebenzählige Pole.}
Wir wollen nun die Pole und Axen der Substitutionen unserer Gruppe $G_{168}$ aufsuchen.

\NFolio{2}{443}Diese Arbeit wird wesentlich dadurch erleichtert, dass uns aus der Betrachtung der Congruenzgruppe $L_7$ die Grade und Cykeln der Gruppe schon bekannt sind (\Go{\Here-s-2-68}{\S.\,68}). Danach giebt es $p^2-1=48$ Elemente $7^{\text{ten}}$ Grades $A_7$, $\frac14 p(p-3)(p+1)=56$ Elemente $3^{\text{ten}}$ Grades $A_3$ und $\frac14 p(p-1)^2=63$ Elemente $4^{\text{ten}}$ oder $2^{\text{ten}}$ Grades $A_4, A_2$ in $G_{168}$.

Die Elemente $A_7$ ordnen sich (mit Zuziehung der identischen Substitution) in acht Cykeln von sieben Gliedern, die $A_3$ in 28 Cykeln von drei Elementen und die $A_4$ und $A_2$ in 21 Cykeln von vier Gliedern. Jeder dieser letzteren Cykeln enthält ein Element $A_2$ und zwei Elemente $A_4$, und wenn wir also zusammenfassen, so erhalten wir:
\[\begin{aligned}
&48 \text{ Elemente } 7^{\text{ten}} \text{ Grades}\\
&56 \text{ \dito} \quad 3^{\text{ten}} \text{ \dito}\\
&42 \text{ \dito} \quad 4^{\text{ten}} \text{ \dito}\\
&21 \text{ \dito} \quad 2^{\text{ten}} \text{ \dito}.
\end{aligned}\]

Wenn ein Punkt durch $\nu$ Substitutionen der Gruppe (die identische eingeschlossen) ungeändert bleibt, so wollen wir einen solchen Punkt einen \emph{$\nu$-zähligen Pol} nennen (\Go{\Here-s-2-52}{\S.\,52}).

Für die Feststellung der Pole und Axen genügt die Betrachtung je eines Cyklus, da aus diesem die anderen durch Transformation abgeleitet sind (\Go{\Here-s-2-69}{\S.\,69}).

Nehmen wir die Substitution $7^{\text{ten}}$ Grades $\tau$ [\Go{\Here-e-2-115-4}{\S.\,115, (4)}], so finden wir die Ecken des Coordinatendreiecks als drei getrennte Pole. Alle Potenzen von $\tau$, deren Exponenten nicht durch 7 theilbar sind, haben dieselben drei Pole.

Durch Anwendung der Substitutionen $\chi,\chi^2$ auf die Coordinaten dieser drei Pole gehen dieselben cyklisch in einander über; wendet man aber die Substitutionen $\Theta,\Br \Theta^2,\Br \Theta^3,\Br \omega,\Br \omega\Theta,\Br \omega\Theta^2,\Br \omega\Theta^3$ an, die in \Go{\Here-e-2-115-5}{\S.\,115, (5)}, \Go{\Here-e-2-115-10}{(10)}, \Go{\Here-e-2-115-16}{(16)}, \Go{\Here-e-2-115-18}{(18)} vollständig gebildet sind, so geht das ganze Coordinatendreieck in ein völlig davon verschiedenes über (z.\,B. durch $\omega$ in das Dreieck mit den Eckcoordinaten $\alpha,\beta,\gamma$; $\beta,\gamma,\alpha$; $\gamma,\alpha,\beta$), und daraus ist zu schliessen, dass diese Pole nicht mehr als siebenzählig sind. Es giebt acht Tripel solcher siebenzähliger Pole, die alle von einander verschieden sind, und jeder von ihnen kann in jeden anderen durch eine Substitution der Gruppe $G_{168}$ transformirt werden.

Wir haben also den Satz:

\NFolio{2}{444}\emph{1. Es giebt 24 siebenzählige Pole, die sich, den acht siebengliedrigen Cykeln entsprechend, in acht Tripel theilen. Jeder dieser 24 Punkte kann in jeden anderen durch Substitutionen der Gruppe $G_{168}$ transformirt werden.}

\WSec{2}{118}{Die Hauptaxen.}{Die Hauptaxen.}
Wir gehen zur Betrachtung der Substitutionen $4^{\text{ten}}$ und $2^{\text{ten}}$ Grades über, als deren Repräsentanten wir $\Theta$ und $\Theta^2$ wählen. Nach \Go{\Here-e-2-115-10}{\S.\,115, (10)} und \Go{\Here-s-2-116}{\S.\,116} haben wir für $\Theta$ die cubische Gleichung zu lösen:
\Weq{}{1}{\begin{vmatrix}
\gamma\varepsilon^2-\lambda, & \alpha\varepsilon^6, & \beta\\
\alpha, & \beta\varepsilon^4-\lambda, & \gamma\varepsilon^5\\
\beta\varepsilon^3, & \gamma, & \alpha\varepsilon-\lambda
\end{vmatrix} = 0,}
die entwickelt so lautet:
\Weq{}{2}{\begin{aligned}
&\lambda^3-\lambda^2(\alpha\varepsilon+\beta\varepsilon^4+\gamma\varepsilon^2)\\
&\quad -\lambda\left[\varepsilon^6(\alpha^2-\beta\gamma)+\varepsilon^3(\beta^2-\gamma\alpha)+\varepsilon^5(\gamma^2-\alpha\beta)\right]\\
&\quad +\alpha^3+\beta^3+\gamma^3-3\alpha\beta\gamma=0.
\end{aligned}}

Diese Gleichung reducirt sich aber mit Benutzung der Relationen \Go{\Here-e-2-115-8}{(8)}, \Go{\Here-e-2-115-9}{(9)}, \Go{\Here-e-2-115-14}{(14) des \S.\,115} auf
\Weq{}{3}{\lambda^3-\lambda^2+\lambda-1=0,}
und hat die Wurzeln
\[\lambda=1,\quad \lambda=\pm i,\]
und daraus lassen sich die Coordinaten der drei Pole berechnen, die sich als rationale Functionen von $\varepsilon$ und $i$ ergeben.

Für die Pole von $\Theta^2$ erhalten wir nach \Go{\Here-e-2-115-16}{\S.\,115, (16)} zunächst die cubische Gleichung
\[\begin{vmatrix}
\beta-\lambda, & \gamma\varepsilon^3, & \alpha\varepsilon^2\\
\gamma\varepsilon^{-3}, & \alpha-\lambda, & \beta\varepsilon^{-1}\\
\alpha\varepsilon^{-2}, & \beta\varepsilon, & \gamma-\lambda
\end{vmatrix} = 0,\]
die nach den Relationen zwischen $\alpha,\beta,\gamma$ leicht in die Form
\Weq{e-2-118-4}{4}{(\lambda+1)^2(\lambda-1)=0}
gebracht wird und daher eine Doppelwurzel $\lambda=-1$ und eine einfache Wurzel $\lambda=1$ hat. Setzen wir den Werth $\lambda=-1$
\NFolio{2}{445}in die Gleichungen ein, durch die der ungeänderte Punkt bestimmt wird [\Go{\Here-e-2-116-3}{\S.\,116, (3)}], so ergiebt sich:
\[\begin{array}{l}
(\beta+1)\,x_1 + \gamma\,\varepsilon^3 x_2 + \alpha\,\varepsilon^2 x_3 = 0,\\
\gamma\,\varepsilon^{-3} x_1 + (\alpha+1)\,x_2 + \beta\,\varepsilon^{-1} x_3 = 0,\\
\alpha\,\varepsilon^{-2} x_1 + \beta\,\varepsilon\, x_2 + (\gamma+1)\,x_3 = 0.
\end{array}\]

Diese drei Gleichungen reduciren sich alle auf die eine, die man z.\,B. aus der ersten durch Multiplication mit $\beta$ und Anwendung von \Go{\Here-e-2-115-8}{\S.\,115, (8)} ableitet:
\Weq{e-2-118-5}{5}{\alpha\,\gamma\,x_1 + \beta\,\gamma\,\varepsilon^3 x_2 + \alpha\,\beta\,\varepsilon^2 x_3 = 0,}
und die eine gerade Linie darstellt. Diese Linie ist also eine \emph{Hauptaxe}.

Solcher Hauptaxen erhalten wir 21, da wir 21 Substitutionen $2^{\text{ten}}$ Grades haben.

Man kann die Functionen, die, gleich Null gesetzt, die 21 Hauptaxen darstellen, aus \Go{\Here-e-2-118-5}{(5)} leicht bilden, wenn man die Function
\Weq{e-2-118-6}{6}{A = \alpha\,\gamma\,x_1 + \beta\,\gamma\,\varepsilon^3 x_2 + \alpha\,\beta\,\varepsilon^2 x_3}
durch die Substitutionen $\tau^r$, $\tau^r\chi$, $\tau^r\chi^2$ transformirt ($r = 0, 1, 2, 3, 4, 5, 6$). Man erhält so die 21 Functionen:
\Weq{e-2-118-7}{7}{\begin{array}{l}
A_{1,r} = \alpha\,\gamma\,\varepsilon^r x_1 + \gamma\,\beta\,\varepsilon^{2r+3} x_2 + \alpha\,\beta\,\varepsilon^{4r+2} x_3\\
A_{2,r} = \beta\,\gamma\,\varepsilon^{r+3} x_1 + \alpha\,\beta\,\varepsilon^{2r+2} x_2 + \alpha\,\gamma\,\varepsilon^{4r} x_3\\
A_{3,r} = \alpha\,\beta\,\varepsilon^{r+2} x_1 + \alpha\,\gamma\,\varepsilon^{2r} x_2 + \beta\,\gamma\,\varepsilon^{4r+3} x_3,
\end{array}}
aus denen leicht zu ersehen ist, dass die 21 Hauptaxen wirklich alle von einander verschieden sind.

Wir fassen dies so zusammen:

2. \emph{Es gehören 21 verschiedene Hauptaxen zu der Gruppe $G_{168}$, von denen jede in jede andere durch Substitutionen der Gruppe transformirt werden kann.}

Da es nur 21 Hauptaxen giebt, so muss jede von ihnen durch acht Substitutionen ungeändert bleiben, und diese acht Substitutionen bilden eine Gruppe. Um diese Gruppe zu ermitteln, wenden wir auf den in \Go{\Here-e-2-118-6}{(6)} dargestellten Ausdruck $A$ die Substitution $\omega$ [\Go{\Here-e-2-115-5}{\S.\,115, (5)}] an, und dadurch geht er über in
\Weq{e-2-118-8}{8}{\begin{array}{l}
\gamma\,(\alpha^2 + \beta^2\varepsilon^3 + \alpha\,\beta\,\varepsilon^2)\,x_1 + \beta\,(\alpha\,\gamma + \gamma^2\varepsilon^3 + \alpha^2\varepsilon^2)\,x_2\\
{}+ \alpha\,(\gamma^2 + \beta\,\gamma\,\varepsilon^3 + \beta^2\varepsilon^2)\,x_3.
\end{array}}

\NFolio{2}{446}Nach \Go{\Here-e-2-115-14}{\S.\,115, (14)} und \Go{\Here-e-2-115-8}{(8)} ist aber
\[\alpha^2 + \beta^2\varepsilon^3 + \alpha\,\beta\,\varepsilon^2 = \alpha^2 + \beta\,(\alpha\,\varepsilon^2 + \beta\,\varepsilon^3) = \alpha^2 - \beta\,\gamma = -\,\alpha,\]
und wenn man die drei Coëfficienten des Ausdrucks \Go{\Here-e-2-118-8}{(8)} in dieser Weise umformt, so ergiebt sich
\[-\,\alpha\,\gamma\,x_1 - \beta\,\gamma\,\varepsilon^3 x_2 - \alpha\,\beta\,\varepsilon^2 x_3,\]
d.\,h. $A$ ändert durch Anwendung der Substitution $\omega$ sein Vorzeichen, und die Hauptaxe $A$ bleibt also durch die Substitution $\omega$ ungeändert.

Da $A$ ausserdem durch die Substitution $\Theta$ ungeändert bleibt, weil zwei Pole von $\Theta$ auf $A$ liegen, so haben wir die ganze Gruppe $8^{\text{ten}}$ Grades, durch die $A$ ungeändert bleibt, die wir die \emph{Gruppe von} $A$ nennen und mit $G_a$ bezeichnen, in der Form
\Weq{}{9}{\omega^\mu\,\Theta^\nu.}

Unter diesen acht Substitutionen sind nur zwei, nämlich die identische und $\Theta^2$, die alle Punkte der Linie $A$ ungeändert lassen. Bei den anderen bleiben nur je zwei Punkte in Ruhe. Denn berechnet man auf dem hier eingeschlagenen Wege aus \Go{\Here-e-2-115-5}{\S.\,115, (5)}, \Go{\Here-e-2-115-16}{(16)} die Hauptaxen\Sic{2x288} von $\omega$, $\omega\Theta$, $\omega\Theta^2$, $\omega\Theta^3$, so erhält man, in der Bezeichnung \Go{\Here-e-2-118-7}{(7)},
\[A_{2,1},\ A_{3,0},\ A_{3,3},\ A_{2,0},\]
die alle von der Hauptaxe $A_{1,0}$ von $\Theta^2$ verschieden sind.

Die Substitution $\Theta^2$ hat ausser der Hauptaxe $A$ noch einen isolirten Pol, den wir erhalten, wenn wir die Wurzel $\lambda = 1$ der cubischen Gleichung \Go{\Here-e-2-118-4}{(4)} wählen. Dann ergeben sich für die Coordinaten dieses Poles die Gleichungen
\[\begin{array}{l}
(\beta-1)\,x_1 + \gamma\,\varepsilon^3 x_2 + \alpha\,\varepsilon^2 x_3 = 0,\\
\gamma\,\varepsilon^{-3} x_2 + (\alpha-1)\,x_2 + \beta\,\varepsilon^{-1} x_3 = 0,\\
\alpha\,\varepsilon^{-2} x_1 + \beta\,\varepsilon\, x_2 + (\gamma-1)\,x_3 = 0,
\end{array}
\Sic{2x287}\]
und daraus erhält man
\Weq{e-2-118-10}{10}{x_1 : x_2 : x_3 = \alpha\,\gamma\,\varepsilon^4 : \beta\,\gamma\,\varepsilon : \alpha\,\beta\,\varepsilon^2.}

Solcher Punkte giebt es 21. Den Punkt \Go{\Here-e-2-118-10}{(10)} bezeichnen wir für den Augenblick mit $a$. Der Punkt $a$ bleibt nun nicht nur durch $\Theta$, sondern auch, wie eine Rechnung auf Grund der Formeln \Go{\Here-e-2-115-17}{\S.\,115, (17)}, \Go{\Here-e-2-115-14}{(14)} zeigt, durch $\omega$, und folglich durch die ganze Gruppe $G_a$ ungeändert, und ist also ein mindestens achtzähliger Pol. Da er aber durch 21 Substitutionen in 21 verschiedene Lagen gebracht werden kann, so ist er auch nicht \emph{mehr} als
\NFolio{2}{447}achtzählig. Da er durch die Substitutionen $2^{\text{ten}}$ Grades $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$ ungeändert bleibt, und da die Pole dieser Substitutionen auf $A$ liegen (weil $A$ durch sie ungeändert bleibt), während $a$ nicht auf $A$ liegt, so müssen die Hauptaxen dieser vier Substitutionen $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$ durch den Punkt $a$ gehen.

Die Pole der vier Substitutionen $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$, die wir $a_1$, $a_2$, $a_3$, $a_4$ nennen wollen, sind als Bilder des Punktes $a$ gleichfalls achtzählige Pole, und müssen, wie $a$, Pole von Substitutionen vierter Ordnung sein, die jedenfalls alle von $\Theta$ und $\Theta^3$ verschieden sind, weil sonst $\Theta^2$ einer jener vier Substitutionen gleich sein müsste, was nicht der Fall ist. Durch $\omega$ bleiben nur zwei Punkte der Axe $A$, nämlich die Pole von $\omega$ und von $\Theta^2\omega$, ungeändert.

Betrachten wir nun die beiden anderen Pole $c_1$, $c_2$ der Substitution $\Theta$. Diese Punkte liegen gleichfalls auf der Hauptaxe $A$, sind aber von den Punkten $a_1$, $a_2$, $a_3$, $a_4$ verschieden, weil diese, wie schon bemerkt, nicht unter den Polen von $\Theta$ vorkommen. Nun ist $\omega\Theta\omega = \Theta$,\Sic{2x289} also
\[\omega\,\Theta(x) = \Theta\,\omega(x),\]
und wenn nun $(x) = \Theta(x)$ ist, so ist auch
\[\omega(x) = \Theta\,\omega(x);\]
d.\,h. wenn $(x)$ die Coordinaten eines Poles von $\Theta$ sind, so haben die $\omega(x)$ die gleiche Bedeutung. Durch die Transformation $\omega$ gehen also die Pole von $\Theta$ nur in einander über. Der Pol $a$ bleibt ungeändert durch $\omega$; $c_1$ und $c_2$ dagegen können nicht ungeändert bleiben, weil sie unter den Polen von $\omega$ nicht vorkommen, und müssen also in einander übergehen.

Wir haben also folgende Uebersicht:

\begin{center}
\begin{tabular}{@{}lllllll@{}}
Ungeändert durch & $\omega$ und $\Theta^2\omega$ & auf & $A$ & nur die Punkte & $a_1, a_3$ & \\
\dito\ \dito{} & $\Theta\omega$\ \dito\ $\Theta^3\omega$ & \dito{} & $A$ & \dito\ \dito\ \dito{} & $a_2, a_4$ & \\
\dito\ \dito{} & $\Theta$\ \dito\ $\Theta^3$ & \dito{} & $A$ & \dito\ \dito\ \dito{} & $c_1, c_2.$ &
\end{tabular}
\end{center}

Ein von diesen sechs verschiedener Punkt $x$ von $A$ geht nur durch die Substitutionen 1 und $\Theta^2$ in sich selbst über und kann daher ein \emph{zweizähliger Pol} genannt werden. Dann gilt der Satz:

3. \emph{Ein zweizähliger Pol geht durch die aus $\omega$ und $\Theta$ abgeleitete Gruppe $8^{\text{ten}}$ Grades in vier verschiedene Lagen über.}

\NFolio{2}{448}Ist nämlich $x$ ein zweizähliger Pol, und geht $x$ durch $\omega$ in $x'$, durch $\Theta$ in $x''$ über, so sind nicht nur $x'$ und $x''$ von $x$, sondern sie sind auch unter einander verschieden, weil, wenn sie identisch wären, $x$ durch $\omega\Theta^3$ ungeändert bliebe. Durch $\omega\Theta$ geht dann $x$ in eine vierte Lage $x'''$ über, und $x'''$ ist sowohl von $x'$ als von $x''$ verschieden, weil sonst $x$ durch $\omega\Theta\omega = \Theta$\Sic{2x290} oder durch $\omega\Theta\Theta^{-1} = \omega$ ungeändert bliebe. Da $x$ durch $\Theta^2$ ungeändert bleibt, so geht $x$ durch $\Theta^3$ in $x''$, durch $\Theta^2\omega = \omega\Theta^2$ in $x'$, durch $\omega\Theta^3$ in $x'''$ über.

Da wir auf jeder Hauptaxe zwei Punkte $c_1$, $c_2$ haben, so giebt es im Ganzen 42, und jeder von ihnen kann in jeden anderen durch Substitutionen der Gruppe übergeführt werden. Daraus folgt, dass diese Pole nicht mehr als vierzählig sind. Daher der Satz:

4. \emph{Es giebt 21 achtzählige und 42 vierzählige Pole. Auf jeder Hauptaxe liegen vier achtzählige und zwei vierzählige Pole. Durch jeden achtzähligen Pol gehen vier Hauptaxen. Jeder achtzählige Pol kann in jeden anderen achtzähligen und jeder vierzählige Pol in jeden anderen vierzähligen Pol übergeführt werden.}

\WSec{2}{119}{Die drei- und sechszähligen Pole.}{Die drei- und sechszähligen Pole.}
Wir wenden uns nun zur Betrachtung der Substitutionen dritter Ordnung und ihrer Pole, und wählen als Repräsentanten einer solchen Substitution
\[\chi = \begin{pmatrix} 0 & 0 & 1\\ 1 & 0 & 0\\ 0 & 1 & 0 \end{pmatrix},\]
deren Pole man aus
\[\lambda\,x_1 = x_3, \quad \lambda\,x_2 = x_1, \quad \lambda\,x_3 = x_2\]
erhält. Es folgt daraus $\lambda^3 = 1$; also ist $\lambda$ eine dritte Einheitswurzel, und wenn daher $\varrho$ eine imaginäre dritte Einheitswurzel bedeutet, so ergeben sich die drei Pole:
\Weq{e-2-119-1}{1}{\begin{array}{l}
x_1 = x_2 = x_3\\
x_1 = \varrho\,x_2 = \varrho^2 x_3\\
x_1 = \varrho^2 x_2 = \varrho\,x_3.
\end{array}}

\NFolio{2}{449}Zwischen diesen drei Polen besteht aber ein wesentlicher Unterschied. Wenden wir nämlich die Substitution $\omega$ darauf an, so bleibt der erste von ihnen ungeändert. Er ist also mindestens sechszählig und gehört zu den Substitutionen
\[1, \chi, \chi^2, \omega, \omega\chi, \omega\chi^2.\]

Die beiden anderen Pole, nämlich
\Weq{e-2-119-2}{2}{x_1 = \varrho x_2 = \varrho^2 x_3, \quad x_1 = \varrho^2 x_2 = \varrho x_3,}
gehen durch die Substitution $\omega$ in einander über, und wir müssen nachweisen, dass sie durch jede andere Substitution der Gruppe, ausser $\chi, \chi^2$, verändert werden, dass sie also nur dreizählig sind. Bezeichnen wir für den Augenblick die beiden Punkte \Go{\Here-e-2-119-2}{(2)} mit $\pi$ und $\pi'$, so können wir zunächst sagen, dass alle Substitutionen aus $G_{168}$, welche $\pi$ ungeändert lassen, eine Gruppe $G_\pi$ bilden
müssen, und zwar einen Theiler von $G_{168}$; die Gruppe $G_\pi$ enthält ihrerseits die cyklische Gruppe 1, $\chi$, $\chi^2$.

Ist $\sigma$ irgend eine Substitution von $G_\pi$, so kommt also $\pi$ unter den Polen von $\sigma$ vor. Daraus folgt, dass $\sigma$ weder vom $7^{\text{ten}}$ noch vom $4^{\text{ten}}$ Grade sein kann. Denn die Coordinaten der Pole von diesen zwei Graden sind rationale Functionen von $\varepsilon, i$, während die Coordinaten von $\pi$ die davon unabhängige Irrationalität $\varrho$ enthalten (Bd.~I, \Go{\Here-s-1-134}{\S.\,134}, vergl. den Nachtrag am Ende dieses Bandes). Dass aber $\sigma$ auch nicht vom $2^{\text{ten}}$ Grade sein kann, ergiebt sich daraus, dass $\pi$ auf keiner der Hauptaxen liegt. Denn läge es auf einer Hauptaxe, so müsste, weil $\varrho$ nicht rational durch $\varepsilon$ ausgedrückt werden kann, wie aus \Go{\Here-e-2-119-2}{(2)} mittelst der Gleichung
\[1 + \varrho + \varrho^2 = 0\]
abzuleiten ist, nach \Go{\Here-e-2-118-7}{\S.\,118, (7)} eine der 21 Relationen bestehen
\[\begin{aligned}
\alpha &= \beta\varepsilon^{r+3} &&= \gamma\varepsilon^{-2r+1}, \\
\alpha &= \beta\varepsilon^{-3r+3} &&= \gamma\varepsilon^{-r+1}, \\
\alpha &= \beta\varepsilon^{2r+3} &&= \gamma\varepsilon^{3r+1},
\end{aligned}\]
von denen offenbar keine möglich ist. Die Gruppe $G_\pi$ enthält also ausser der identischen nur Substitutionen $3^{\text{ten}}$ Grades, und der Grad von $G_\pi$ muss eine Potenz von 3 sein. Da aber 168 nicht durch 9 theilbar ist, so muss der Grad von $G_\pi$ gleich 3 sein. Hieraus folgt:

5. \emph{Es giebt 56 dreizählige Pole, die zu je zweien zu derselben Substitution gehören, und sich danach in 28 Paare ordnen. Jeder dieser Pole}
\NFolio{2}{450}\emph{kann durch Substitutionen der Gruppe} $G_{168}$ \emph{in jeden anderen transformirt werden.}

Setzen wir
\Weq{}{3}{T = x_1 + x_2 + x_3,}
so ist $T = 0$ die Gleichung der Verbindungslinie der Punkte $\pi, \pi'$. Die Function $T$ bleibt durch $\chi$ ungeändert und wechselt durch $\omega$ ihr Vorzeichen. Sie geht aber durch die 28 Substitutionen $\Theta^s\tau^r$ in 28 \emph{verschiedene} Functionen $T_{s,r}$ über, die wir mit Hülfe der Formeln des \Go{\Here-e-2-115-11}{\S.\,115, (11)}, \Go{\Here-e-2-115-14}{(14)} leicht so darstellen können:
\Weq{e-2-119-4}{4}{\begin{aligned}
T_{0,r} &= \varepsilon^r x_1 + \varepsilon^{2r} x_2 + \varepsilon^{4r} x_3 \\
h\,T_{1,r} &= \beta^2\varepsilon^{1+r} x_1 + \alpha^2\varepsilon^{2+2r} x_2 + \gamma^2\varepsilon^{4+4r} x_3 \\
-h\,T_{2,r} &= \alpha^2\varepsilon^{2+r} x_1 + \gamma^2\varepsilon^{4+2r} x_2 + \beta^2\varepsilon^{1+4r} x_3 \\
h\,T_{3,r} &= \gamma^2\varepsilon^{4+r} x_1 + \beta^2\varepsilon^{1+2r} x_2 + \alpha^2\varepsilon^{2+4r} x_3,
\end{aligned}}
und diese stellen, gleich Null gesetzt, 28 verschiedene gerade Linien dar, die alle aus einer von ihnen durch Substitutionen der Gruppe ableitbar sind.

Auf der Linie $T$ liegen die drei Punkte mit den Coordinaten
\[\begin{aligned}
\alpha\gamma &: \beta\gamma : \beta\alpha \\
\beta\alpha &: \alpha\gamma : \beta\gamma \\
\beta\gamma &: \beta\alpha : \alpha\gamma,
\end{aligned}\]
die aus \Go{\Here-e-2-118-10}{(10), \S.\,118} durch die Substitutionen $\tau^{-4},\Br  \tau^{-4}\chi,\Br  \tau^{-4}\chi^2$ hervorgehen und also zu den achtzähligen Polen gehören.

6. \emph{Auf jeder Linie $T$ liegen drei achtzählige und zwei dreizählige Pole.}

Es bleibt noch der dritte Pol $\pi_0$ der Substitution $\chi$ mit den Coordinaten
\[x_1 = x_2 = x_3\]
zu untersuchen, von dem wir schon nachgewiesen haben, dass er durch die sechs Substitutionen
\Weq{e-2-119-5}{5}{1, \chi, \chi^2; \omega, \omega\chi, \omega\chi^2}
ungeändert bleibt. Es fragt sich nun, ob dieser Pol nicht mehr als sechszählig ist.

Wenn es ausser \Go{\Here-e-2-119-5}{(5)} noch andere Substitutionen giebt, die den Pol $\pi_0$ unverändert lassen, so müssen diese nothwendig vom $2^{\text{ten}}$ Grade sein, da $\pi_0$ weder ein vierzähliger noch ein siebenzähliger Pol ist, und weil ferner der Grad der zu $\pi_0$ gehörigen Gruppe nicht durch 9 theilbar sein kann.

\NFolio{2}{451}Nun liegt der Punkt $\pi_0$ auf den drei Hauptaxen der Substitutionen $2^{\text{ten}}$ Grades $\omega, \omega\chi, \omega\chi^2$. Giebt es noch eine weitere Substitution $2^{\text{ten}}$ Grades, durch die $\pi_0$ ungeändert bleibt, so muss $\pi_0$ auf der Hauptaxe dieser Substitution liegen.

Setzen wir aber in den Gleichungen der Hauptaxen [\Go{\Here-e-2-118-7}{\S.\,118, (7)}] $x_1 = x_2 = x_3$, so ist jede dieser drei Gleichungen nur für einen Werth von $r$ befriedigt; also kann $\pi_0$ nicht auf mehr als dreien der Hauptaxen liegen, und $\pi_0$ ist sechszählig.

Daraus der Satz:

7. \emph{Es giebt 42 sechszählige\Sic{2x291} Pole, die alle aus einem von ihnen durch Substitutionen der Gruppe ableitbar sind. Durch jeden dieser Pole gehen drei Hauptaxen der Gruppe.}

Der Pol $\pi_0$ liegt auf keiner der Linien $T_{s,r}$. Dies lässt sich leicht zeigen, wenn man in den Ausdrücken \Go{\Here-e-2-119-4}{(4)} $x_1 = x_2 = x_3$, und dann für $\alpha^2, \beta^2, \gamma^2$ ihre Ausdrücke durch $\varepsilon$ setzt. Man sieht dann leicht (mit Anwendung der Irreducibilität der Kreistheilungsgleichung), dass von diesen Ausdrücken keiner verschwindet.

\WSec{2}{120}{Die Configuration der Gruppe $G_{168}$.}{Die Configuration der Gruppe G₁₆₈.}
Die Gesammtheit der geraden Linien und Punkte, die wir in den vorangegangenen Paragraphen betrachtet haben, wollen wir die \emph{Configuration der Gruppe} $G_{168}$ nennen. Das Wort hat hier dieselbe Bedeutung, in der es in neuerer Zeit in der Geometrie gebraucht wird\footnote{Der Ausdruck ist von Reye eingeführt: „Geometrie der Lage.“ Bd.~I, 2. Aufl. (1876).}.

Wir beschreiben diese Configuration im Folgenden etwas näher, ohne etwas Neues hinzuzufügen, nur um die Sätze der letzten Paragraphen anschaulicher und übersichtlicher hervortreten zu lassen.

Wir haben in dieser Configuration:
\[\begin{aligned}
&\text{21 Linien } A \text{ (die Hauptaxen)}, \\
&\text{21 Punkte } a \text{ (die achtzähligen Pole)}, \\
&\text{28 Linien } T, \\
&\text{28 Punkte } t \text{ (die sechszähligen Pole)}.
\end{aligned}\]

\NFolio{2}{452}Das ganze System geht durch 168 Substitutionen der Gruppe in sich selbst über.
\[\begin{aligned}
&\text{Auf jeder Linie } A \text{ liegen vier Punkte } a. \\
&\text{Durch jeden Punkt } a \text{ gehen vier Linien } A. \\
&\text{Auf jeder Linie } T \text{ liegen drei Punkte } a. \\
&\text{Durch jeden Punkt } t \text{ gehen drei Linien } A.
\end{aligned}\]

\emph{Die Punkte} $a$ und $t$ \emph{bilden zusammen das vollständige System aller Schnittpunkte der Linien} $A$.

Denn 21 gerade Linien schneiden sich in 210 Punkten, und von diesen fallen drei oder sechs zusammen, wenn drei oder vier dieser Linien durch einen Punkt gehen. Es ist aber
\[210 = 21\cdot 6 + 28\cdot 3.\]

\emph{Auf jeder Linie} $A$ \emph{liegen vier Punkte} $t$.

Denn da durch jeden Punkt $t$ drei Linien $A$ gehen, und auf jeder Linie $A$ gleich viele Punkte $t$ liegen müssen (weil jede Linie $A$ in jede andere transformirbar ist), so ist, wenn $x$ die Anzahl dieser Punkte ist, $x\cdot 21 : 3 = 28$, also $x = 4$. Ebenso schliesst man:

\emph{Durch jeden Punkt} $a$ \emph{gehen vier Linien} $T$.

Keiner der Punkte $t$ liegt auf einer Linie $T$.

Bezeichnen wir die $\nu$-zähligen Pole mit $P_\nu$, so haben wir also folgende Systeme von Polen:
\[\begin{aligned}
&21 \text{ achtzählige Pole } P_8, \\
&28 \text{ sechszählige} \;\text{\dito}\; P_6, \\
&42 \text{ vierzählige} \;\text{\dito}\; P_4, \\
&56 \text{ dreizählige} \;\text{\dito}\; P_3, \\
&24 \text{ siebenzählige} \;\text{\dito}\; P_7, \\
&\text{unendlich viele zweizählige Pole } P_2.
\end{aligned}\]

Die $P_2$ sind alle von $P_4, P_6, P_8$ verschiedene Punkte der Hauptaxen; von den Punkten $P_4$ liegen je zwei auf einer Linie $A$; von den Punkten $P_3$ liegen je zwei auf einer Linie $T$; die Punkte $P_7$ liegen nicht auf den Linien $A$ (dass sie auch nicht auf $T$ liegen, wird sich später ergeben).

Das System der Axen ist genau entsprechend dem System der Pole. Jede gerade Linie, die durch einen achtzähligen Pol geht, ist eine Axe (darunter die Hauptaxen, vier Linien $T$ und zwei Verbindungslinien des $P_8$ mit $P_4$). Demnach könnte
\NFolio{2}{453}man die $P_8$ passend die \emph{Hauptpole} nennen und die durch sie gehenden Axen mit $A_8, A_6, A_4, A_2$ bezeichnen.

Hervorzuheben sind ferner die 28 Paare von Verbindungslinien eines $P_6$ mit den beiden zugehörigen $P_3$, die wir mit $A_3$ bezeichnen können, und endlich die 24 Verbindungslinien je zweier zusammengehöriger $P_7$, als deren Repräsentanten die Seiten des Coordinatendreiecks zu betrachten sind, die mit $A_7$ bezeichnet werden können.

\WSec{2}{121}{Invariantencurven der Gruppe $G_{168}$.}{Invariantencurven der Gruppe G₁₆₈.}
Eine Form $\mu^{\text{ten}}$ Grades $\varphi\,(x_1, x_2, x_3)$ wird durch die Substitutionen der Gruppe im Allgemeinen in 168 verschiedene Formen übergehen. Bei besonderen Formen von $\varphi$ kann diese Zahl sich aber verringern, und dann bilden die Substitutionen, durch die $\varphi$ ungeändert bleibt, eine in $G_{168}$ enthaltene Gruppe $G'$, deren Grad ein Theiler von 168 sein muss. Die Anzahl der Formen, in die $\varphi$ übergeht, ist der Index des Theilers $G'$, und jede dieser verschiedenen Formen von $\varphi$ bleibt durch eine mit $G'$ conjugirte Gruppe ungeändert. Die Form $\varphi$ ist eine absolute Invariante der Gruppe $G'$.

Die Gleichung $\varphi = 0$ stellt eine auf das Coordinatendreieck $x_1, x_2, x_3$ bezogene Curve dar, und diese Curve wird eben durch die Substitutionen von $G_{168}$ auf andere Curven abgebildet. Sind die 168 Bildcurven nicht alle von einander verschieden, so bleibt die Curve $\varphi$ durch die Substitutionen einer Gruppe $G'$ ungeändert oder ändert sich nur um einen constanten Factor, ist also relative Invariante von $G'$. Eine gerade Linie bleibt nur dann durch andere als die identische Substitution ungeändert, wenn sie zu den im vorigen Paragraphen beschriebenen Axen gehört.

Alle Eigenschaften und Beziehungen zwischen Punkten, Linien und Curven, die durch lineare Transformation unzerstörbar sind (die sogenannten projectiven Eigenschaften der Geometrie), bleiben in den Bildern erhalten. Wenn also z.\,B. eine gerade Linie Tangente oder Wendetangente oder Doppeltangente einer Curve ist, so stehen alle Bilder der geraden Linie in derselben Beziehung zu den Bildern der Curve. Ebenso wenn ein Punkt
\NFolio{2}{454}Doppelpunkt, Wendepunkt, Rückkehrpunkt, Berührungspunkt einer Doppeltangente u.\,s.\,w. ist.

Unter den Formen $\varphi$ sind uns nun vor Allem die von Wichtigkeit, die bei der ganzen Gruppe ungeändert bleiben, die Invarianten, deren es hier, da die Gruppe einfach ist, nur absolute giebt (\Go{\Here-s-2-40}{\S.\,40}). Ist $\Phi\,(x_1, x_2, x_3)$ eine solche Form, so soll die durch die Gleichung $\Phi = 0$ dargestellte Curve eine invariante Curve der Gruppe heissen. Es giebt 168 Abbildungen der Ebene auf sich selbst, bei denen alle Punkte der Curve in Punkte derselben Curve übergehen. Liegt irgend ein Punkt auf dieser Curve, so liegen auch alle seine Bildpunkte darauf.

Im Allgemeinen ist die Zahl der so mit einander verbundenen Punkte der Curve 168, jedenfalls nicht grösser. Ist sie kleiner, so müssen die Punkte \emph{Pole} sein, und die Anzahl der Bildpunkte ist ein Theiler von 168 (nämlich 24 für die $P_7$, 21 für die $P_8$, 28 für die $P_6$, 42 für die $P_4$, 56 für die $P_3$ und 84 für ein System zusammengehöriger $P_2$). Wenn ein Pol von einer dieser Arten auf der Curve liegt, so liegen alle Pole von derselben Art darauf.

\WSec{2}{122}{Die erste Invariante der Gruppe $G_{168}$ und die Grundcurve.}{Die erste Invariante der Gruppe G₁₆₈ und die Grundcurve.}
Um nun die Invarianten unserer Gruppe zu bilden, suchen wir Formen der drei Variablen $x_1, x_2, x_3$ auf, die durch Anwendung der drei Substitutionen $\chi, \tau, \omega$ (\Go{\Here-s-2-115}{\S.\,115}) ungeändert bleiben. Dies genügt, da die ganze Gruppe sich aus diesen drei Substitutionen zusammensetzen lässt (\Go{\Here-s-2-72}{\S.\,72}). Nun ist $\chi$ eine cyklische Vertauschung der drei Variablen $x_1, x_2, x_3$, und $\tau$ bedeutet die Substitution
\[\begin{pmatrix} x_1, & x_2, & x_3 \\ \varepsilon x_1, & \varepsilon^2 x_2, & \varepsilon^4 x_3 \end{pmatrix}.\]

Wenn also in einer Invariante ein Glied $x_1^{h_1} x_2^{h_2} x_3^{h_3}$ vorkommt, worin $h_1, h_2, h_3$ ganze nicht negative Zahlen sind, so verlangt die Unveränderlichkeit durch $\tau$, dass
\Weq{e-2-122-1}{1}{h_1 + 2h_2 + 4h_3 \equiv 0 \pmod{7}}
\NFolio{2}{455}und die Unveränderlichkeit durch $\chi$, dass neben diesem einen Gliede noch die zwei entsprechenden
\[x_2^{h_1} x_3^{h_2} x_1^{h_3}, \quad x_3^{h_1} x_1^{h_2} x_2^{h_3}\]
in der Function vorkommen, wenn nicht $h_1 = h_2 = h_3$ ist. Dazu kommt noch die Bedingung der Unveränderlichkeit durch $\omega$. Wir wollen nun sehen, wie wir diesen Forderungen genügen können, und zwar zunächst so, dass der Grad $m$ der Invariante, d.\,h. die Summe $h_1 + h_2 + h_3$, möglichst klein wird.

Die Bedingung \Go{\Here-e-2-122-1}{(1)} kann offenbar nicht erfüllt sein, wenn $m < 3$ ist. Ist diese Summe $= 3$, so muss $h_1 = h_2 = h_3 = 1$ sein; aber das Product $x_1 x_2 x_3$ ist offenbar nicht unverändert durch $\omega$. Der kleinste Werth, der in Betracht kommt, ist also $m = 4$, und es sind also alle nicht negativen Lösungen von
\[\begin{aligned}
h_1 + h_2 + h_3 &= 4 \\
h_1 + 2h_2 + 4h_3 &\equiv 0 \pmod{7}
\end{aligned}\]
aufzusuchen. Eliminiren wir $h_1$, so folgt
\[h_2 + 3h_3 \equiv 3 \pmod{7},\]
und daraus ergeben sich die einzig möglichen Lösungen:
\[\begin{aligned}
h_3 &= 0, & h_2 &= 3, & h_1 &= 1 \\
h_3 &= 1, & h_2 &= 0, & h_1 &= 3 \\
h_3 &= 3, & h_2 &= 1, & h_1 &= 0,
\end{aligned}\]
und folglich die \emph{einzige}, durch $\chi$ und $\tau$ ungeänderte Form $4^{\text{ten}}$ Grades
\Weq{}{2}{f\,(x_1, x_2, x_3) = x_1^3 x_3 + x_2^3 x_1 + x_3^3 x_2.}

Um den Einfluss der Substitution $\omega$ auf die Function $f$ zu prüfen, setzen wir
\Weq{e-2-122-3}{3}{\begin{aligned}
x_1 &= \alpha y_1 + \beta y_2 + \gamma y_3 \\
x_2 &= \beta y_1 + \gamma y_2 + \alpha y_3 \\
x_3 &= \gamma y_1 + \alpha y_2 + \beta y_3,
\end{aligned}}
worin die Coëfficienten $\alpha, \beta, \gamma$ die in \Go{\Here-s-2-115}{\S.\,115} festgesetzte Bedeutung haben, und nehmen an, dass durch \Go{\Here-e-2-122-3}{(3)} die Transformation
\Weq{}{4}{F\,(y_1, y_2, y_3) = f\,(x_1, x_2, x_3)}
geleistet werde. Wir bilden die zweiten Ableitungen von $F$ nach $y_1, y_2, y_3$ mit Rücksicht auf \Go{\Here-e-2-122-3}{(3)} und auf die Formeln
\[\begin{aligned}
&\tfrac{1}{6} f''(x_1, x_1) = x_1 x_3, \quad \tfrac{1}{6} f''(x_2, x_2) = x_2 x_1, \quad \tfrac{1}{6} f''(x_3, x_3) = x_3 x_2 \\
&\tfrac{1}{3} f''(x_2, x_3) = x_3^2, \quad \tfrac{1}{3} f''(x_3, x_1) = x_1^2, \quad \tfrac{1}{3} f''(x_1, x_2) = x_2^2.
\end{aligned}\]

\NFolio{2}{456}Daraus ergiebt sich:
\[\begin{aligned}
\tfrac{1}{6} F''(y_1, y_1) &= x_1 x_3 \alpha^2 + x_2 x_1 \beta^2 + x_3 x_2 \gamma^2 \\
&\quad + x_3^2 \beta\gamma + x_1^2 \alpha\gamma + x_2^2 \alpha\beta, \\
\tfrac{1}{3} F''(y_2, y_3) &= 2x_1 x_3 \beta\gamma + 2x_2 x_1 \alpha\gamma + 2x_3 x_2 \alpha\beta \\
&\quad + x_3^2 (\beta\gamma + \alpha^2) + x_1^2 (\alpha\gamma + \beta^2) + x_2^2 (\alpha\beta + \gamma^2).
\end{aligned}\]

Da nun die Auflösungen des Systems \Go{\Here-e-2-122-3}{(3)} von derselben Form sind ($y_1 = \alpha x_1 + \beta x_2 + \gamma x_3,\Br  \dots$), so erhält man hieraus:
\[\begin{aligned}
\tfrac{1}{6} F''(y_1, y_1) - y_1 y_3 &= \\
x_1 x_3 (\alpha^2 - \alpha\beta - \gamma^2) + x_2 x_1 (\beta^2 - \beta\gamma - \alpha^2) &+ x_2 x_3 (\gamma^2 - \beta^2 - \alpha\gamma), \\
\tfrac{1}{3} F''(y_2, y_3) - y_3^2 &= \\
x_1^2 (\beta^2 + \alpha\gamma - \gamma^2) + x_2^2 (\gamma^2 + \alpha\beta - \alpha^2) &+ x_3^2 (\alpha^2 + \beta\gamma - \beta^2).
\end{aligned}\]

Die Coëfficienten auf der rechten Seite dieser Gleichungen $(\alpha^2 - \alpha\beta - \gamma^2) \dots$ ergeben sich aber aus den Werthen von $\alpha, \beta, \gamma$ [\Go{\Here-e-2-115-11}{\S.\,115, (11)}] als verschwindend, und wir erhalten also, wenn wir noch eine cyklische Vertauschung der $x$, die eine cyklische Vertauschung der $y$ zur Folge hat, anwenden:
\[\begin{aligned}
&\tfrac{1}{6} F''(y_1, y_1) = y_1 y_3, \quad \tfrac{1}{6} F''(y_2, y_2) = y_2 y_1, \quad \tfrac{1}{6} F''(y_3, y_3) = y_3 y_2, \\
&\tfrac{1}{3} F''(y_2, y_3) = y_3^2, \quad \tfrac{1}{3} F''(y_3, y_1) = y_1^2, \quad \tfrac{1}{3} F''(y_1, y_2) = y_2^2.
\end{aligned}\]

Demnach ergiebt sich nach dem Euler'schen Satze [Bd.~I, \Go{\Here-e-1-17-6}{\S.\,17, (6)}]:
\[F\,(y_1, y_2, y_3) = y_1^3 y_3 + y_2^3 y_1 + y_3^3 y_2,\]
und damit ist nachgewiesen, dass die Function $f\,(x_1, x_2, x_3)$ in der That eine Invariante unserer Gruppe $G_{168}$ ist. Es ist, abgesehen von einem willkürlich beizufügenden constanten Factor, die einzige Invariante $4^{\text{ten}}$ Grades.

Die Gleichung
\Weq{}{5}{f\,(x_1, x_2, x_3) = 0}
bedeutet, wenn $x_1, x_2, x_3$ Coordinaten in der Ebene sind, eine \emph{Curve vierter Ordnung}, die wir die \emph{Grundcurve} der Gruppe oder die Curve $f$ nennen wollen, und es giebt 168 Abbildungen der Ebene auf sich selbst, bei denen jedem Punkte dieser Curve ein Punkt der Curve entspricht. Wenn ein Punkt auf der Grundcurve liegt, so liegen auch alle seine Bildpunkte darauf. Die Anzahl der verschiedenen Bildpunkte eines Punktes kann nur dann auf eine kleinere Zahl als 168, und zwar immer auf einen Theiler von 168, heruntersinken, wenn der Punkt ein Pol ist.

\NFolio{2}{457}Die gerade Linie $x_1 = 0$ schneidet die Curve in drei zusammenfallenden
Punkten bei $x_3 = 0$ und in einem vierten davon getrennten Punkte
$x_2 = 0$. Die Eckpunkte des Coordinatendreiecks sind also \emph{Wendepunkte}
der Curve und die Seiten sind die Wendetangenten. Bezeichnen wir die
Seiten des Coordinatendreiecks mit 1, 2, 3 und die gegenüberliegenden
Ecken durch dieselben Ziffern, so ist die Seite 1 Wendetangente im
Punkt 2, die Seite 2 Wendetangente im Punkt 3 und die Seite 3
Wendetangente im Punkt 1.

Wir untersuchen nun die Lage der Pole und Axen in Bezug auf die
Grundcurve. Da die Eckpunkte des Coordinatendreiecks zu den
siebenzähligen Polen gehören, so schliessen wir zunächst,
\emph{dass alle siebenzähligen Pole $P_7$ auf der Grundcurve
liegen.}

Es sind, wie die Eckpunkte selbst, alles Wendepunkte der Curve, und
diese ordnen sich in acht Wendepunktsdreiecke.

\emph{Die dreizähligen Pole} $P_3$ \emph{liegen gleichfalls auf der Grundcurve;
denn setzt man}
\[x_2 = \varrho\,x_1, \quad x_3 = \varrho^2 x_1\]
oder
\[x_2 = \varrho^2 x_1, \quad x_3 = \varrho\,x_1,\]
worin $\varrho$ eine cubische Einheitswurzel ist, so reducirt sich
$f(x_1, x_2, x_3)$ auf
\[1 + \varrho + \varrho^2 = 0.\]

Um die Schnittpunkte ihrer Verbindungslinie
\[T = x_1 + x_2 + x_3 = 0\]
mit der Grundcurve zu finden, setzt man $x_3 = -x_1 - x_2$, wodurch
$f(x_1, x_2, x_3) = 0$ in
\[x_1^3(x_1+x_2) - x_2^3 x_1 + (x_1+x_2)^3 x_2 = (x_1^2+x_1x_2+x_2^2)^2 = 0\]
übergeht. Da die linke Seite ein Quadrat ist, so fallen die vier
Schnittpunkte zweimal zu zweien zusammen, und es folgt, dass die
Linie $T$ eine Doppeltangente der Grundcurve ist.

\emph{Die 28 Linien $T$ sind Doppeltangenten der Grundcurve; ihre
Berührungspunkte sind die 56 Pole $P_3$.}

Hieraus folgt beiläufig, dass die Punkte $P_7$ nicht auf den Linien
$T$ liegen, da eine Doppeltangente ausser den Berührungspunkten
keinen weiteren Schnittpunkt mit der Curve haben kann.

\emph{Die sechs- und achtzähligen Pole liegen nicht auf der
Grundcurve.}

\NFolio{2}{458}Für die Punkte $P_6$ ist dies unmittelbar einzusehen, wenn man
[nach \Go{\Here-e-2-119-1}{\S.\,119, (1)}] $x_1 = x_2 = x_3 = 1$ setzt, wodurch
$f(x_1, x_2, x_3) = 3$ wird, also nicht verschwindet. Um dasselbe für
die $P_8$ nachzuweisen, setzt man nach \Go{\Here-e-2-118-10}{\S.\,118 (10)}:
\[x_1 = \alpha\gamma\varepsilon^4, \quad x_2 = \beta\gamma\varepsilon,
\quad x_3 = \alpha\beta\varepsilon^2,\]
wodurch, da $\alpha\beta\gamma = \frac{1}{7}$ ist [\Go{\Here-e-2-115-14}{\S.\,115, (14)}],
\[f(x_1, x_2, x_3) = \frac{1}{7}(\alpha^3\gamma^2 + \beta^3\alpha^2 + \gamma^3\beta^2)\]
wird. Setzt man darin [nach \Go{\Here-e-2-115-8}{\S.\,115, (8)}]:
\[\alpha^3 = \alpha\beta\gamma - \alpha^2, \quad \beta^3 = \alpha\beta\gamma - \beta^2,
\quad \gamma^3 = \alpha\beta\gamma - \gamma^2,\]
so erhält man
\Weq{}{6}{f(x_1, x_2, x_3) = \tfrac{1}{7}\alpha\beta\gamma(\alpha^2+\beta^2+\gamma^2) - \tfrac{1}{7}(\alpha^2\gamma^2+\beta^2\alpha^2+\gamma^2\beta^2).}

Aus \Go{\Here-e-2-115-6}{\S.\,115, (6)}, \Go{\Here-e-2-115-7}{(7)} aber folgt
\[\alpha^2 + \beta^2 + \gamma^2 = 1,\]
\[\Tight \alpha^2\gamma^2 + \beta^2\alpha^2 + \gamma^2\beta^2 = -\alpha\beta\gamma(\alpha+\beta+\gamma) = \frac{1}{7},
\Sic{2x292}\]
und daher ist
\[f(x_1, x_2, x_3) = \frac{1}{42}
\Sic{2x293}\]
von Null verschieden.

Die sämmtlichen Schnittpunkte der 21 Hauptaxen unter einander sind
die Pole $P_6$ und $P_8$, und folglich schneiden sich niemals zwei
Hauptaxen auf der Grundcurve. Die Schnittpunkte der Hauptaxen mit der
Grundcurve können also nur vierzählige oder zweizählige Pole sein. Um
darüber zu entscheiden, stellen wir folgende Erwägung an. Wenn unter
den Schnittpunkten der Hauptaxe $A$ mit der Grundcurve ein $P_2$
vorkommt, so sind alle vier Schnittpunkte von einander verschieden und
sind alle zweizählige Pole. Wenn aber ein $P_4$ auf $A$ und $f$ liegt,
so liegt auch der zweite auf $A$ liegende $P_4$ auf $f$, und es kann
keinen anderen Schnittpunkt von $A$ und $f$ geben, weil ein solcher
ein $P_2$ wäre und vier weitere $P_2$ zur Folge hätte. Die vier
Schnittpunkte von $A$ und $f$ müssen also paarweise zusammenfallen und
$A$ ist eine Doppeltangente. Nun haben wir aber gesehen, dass die 28
Linien $T$ Doppeltangenten sind, und eine Curve vierter Ordnung kann
nicht mehr als 28 Doppeltangenten haben. Daher ist die Annahme
unzulässig, und es folgt, dass die Schnittpunkte der Grundcurve mit
den Hauptaxen zweizählige Pole sind.

Bezeichnen wir also die besonderen zweizähligen Pole, die auf der
Curve $f$ liegen, mit $\bar P_2$, so haben wir folgende ausgezeichnete
Punktsysteme:
\NFolio{2}{459}\[24\,P_7,\ 56\,P_3,\ 84\,\bar P_2 \ \text{auf der Curve } f.\]
\[\Tight 21\,P_8,\ 42\,P_4,\ 28\,P_6 \ \text{nicht auf der Curve } f.\]

Alle anderen Punkte der Curve $f$ gehen durch die Substitutionen der
Gruppe in 168 verschiedene Punkte über.

Daraus geht noch unmittelbar hervor, dass die Curve $f$ keinen
Doppelpunkt haben und also um so weniger in Curven niedrigeren Grades
zerfallen kann. Denn angenommen, sie hätte einen Doppelpunkt, so
müssten auch alle seine Bildpunkte Doppelpunkte sein, und weil eine
Curve vierter Ordnung, auch wenn sie zerfällt, nicht mehr als sechs
Doppelpunkte haben kann, wenn sie nicht unendlich viele Doppelpunkte,
d.\,h. doppelt gezählte Curventheile hat, so müsste $f$ das Quadrat
einer quadratischen Form sein. Die Wurzel aus $f$ müsste dann auch
eine Invariante sein, während es doch keine quadratischen Invarianten
giebt.

Man kann übrigens auch leicht direct zeigen, dass die Grundcurve
keinen Doppelpunkt hat; denn die Bedingungen für einen Doppelpunkt
sind:
\[f'(x_1) = 3x_1^2x_3 + x_2^3 = 0,\]
\[\Tight f'(x_2) = 3x_2^2x_1 + x_3^3 = 0,\]
\[\Tight f'(x_3) = 3x_3^2x_2 + x_1^3 = 0,\]
und diese Gleichungen können nicht anders erfüllt sein, als wenn
$x_1, x_2, x_3$ verschwinden (\Go{\Here-s-2-86}{\S.\,86}).

Der Kürze wegen wollen wir ein System von Punkten, deren jeder in
jeden anderen durch Substitutionen der Gruppe transformirbar ist, ein
\emph{System verbundener Punkte} nennen.

\WSec{2}{123}{Die höheren Invarianten.}{Die höheren Invarianten.}
Weitere Invarianten unserer Gruppe lassen sich nach dem Satze 4.,
\Go{\Here-s-2-40}{\S.\,40} ableiten, indem wir Covarianten der Form $f$ bilden. Wir
fassen die in \Go{\Here-s-2-87}{\S.\,87} allgemein besprochenen Covarianten ins Auge, und
bilden zunächst die Hesse'sche Covariante
\Weq{}{1}{\Delta = \frac{1}{54}
\begin{vmatrix}
f''(x_1,x_1), & f''(x_1,x_2), & f''(x_1,x_3) \\
f''(x_2,x_1), & f''(x_2,x_2), & f''(x_2,x_3) \\
f''(x_3,x_1), & f''(x_3,x_2), & f''(x_3,x_3)
\end{vmatrix},}
\NFolio{2}{460}die entwickelt die Form erhält
\Weq{}{2}{\Delta = 5x_1^2x_2^2x_3^2 - x_1x_3^5 - x_2x_1^5 - x_3x_2^5.}

Auf der Curve $\Delta$ liegen also die Ecken des Coordinatendreiecks,
und folglich liegen alle siebenzähligen Pole $P_7$ auf $\Delta$ und
bilden das vollständige System der Schnittpunkte von $f$ und $\Delta$.

Eine weitere Covariante, und zwar vom $14^{\text{ten}}$ Grade,
erhalten wir aus \Go{\Here-e-2-87-3}{\S.\,87, (3)}, nämlich die Determinante:
\Weq{e-2-123-3}{3}{C = \frac{1}{9}
\begin{vmatrix}
f''(x_1,x_1), & f''(x_1,x_2), & f''(x_1,x_3), & \Delta'(x_1) \\
f''(x_2,x_1), & f''(x_2,x_2), & f''(x_2,x_3), & \Delta'(x_2) \\
f''(x_3,x_1), & f''(x_3,x_2), & f''(x_3,x_3), & \Delta'(x_3) \\
\Delta'(x_1), & \Delta'(x_2), & \Delta'(x_3), & 0
\end{vmatrix}.}

Die Determinante $C$ lässt sich aus \Go{\Here-e-2-123-3}{(3)}, wenn auch etwas weitläufig,
berechnen, und erhält den Ausdruck:
\Weq{}{4}{\begin{aligned}C ={}& \sum x_1^{14} - 34x_1x_2x_3\,\sum x_1^{10}x_3 - 250x_1x_2x_3\,\sum x_1^8x_2^3\\ &+ 375x_1^2x_2^2x_3^2\,\sum x_1^6x_2^2 + 18\,\sum x_1^7x_2^7 - 126x_1^3x_2^3x_3^3\,\sum x_1^3x_2^2,\end{aligned}\Sic{2x294}}
worin das Zeichen $\sum$ bedeutet, dass die Summe der drei Glieder
genommen werden soll, die man aus dem ersten erhält, wenn man
$x_1, x_2, x_3$ cyklisch vertauscht. Es genügt schon die Berechnung
des ersten Gliedes $x_1^{14}$, um zu erkennen, dass die Curve $C = 0$
\emph{nicht} durch die Ecken des Coordinatendreiecks geht.

Eine vierte Invariante, und zwar vom $21^{\text{sten}}$ Grade,
erhalten wir nach \Go{\Here-e-2-87-6}{\S.\,87, (6)}, wenn wir die Functionaldeterminante
der drei Formen $f$, $\Delta$, $C$ bilden:
\Weq{}{5}{K = \frac{1}{14}
\begin{vmatrix}
f'(x_1), & \Delta'(x_1), & C'(x_1) \\
f'(x_2), & \Delta'(x_2), & C'(x_2) \\
f'(x_3), & \Delta'(x_3), & C'(x_3)
\end{vmatrix},}
die gleichfalls hieraus berechnet werden kann. Wir führen hier nur die
drei ersten Glieder an, aus denen man sieht, dass auch diese Curve
nicht durch die Ecken des Coordinatendreiecks geht
\Weq{}{6}{K = x_1^{21} + x_2^{21} + x_3^{21} + \cdots\footnotemark{}.}
\footnotetext{Die vollständig ausgerechneten Ausdrücke finden sich in der
Abhandlung von Gordan: „Ueber die typische Darstellung
der ternären biquadratischen Form $f = x_1^3x_2 + x_2^3x_3 + x_3^3x_1$“
[Mathem. Annalen, Bd.~XVII, S.~366 (1880)]. Auch in Klein-Fricke,
Modulfunctionen, Bd.~I, S.~734.}

\NextFolio{2}{461}\WSec{2}{124}{Das volle Invariantensystem.}{Das volle Invariantensystem.}
Wir können nun nachweisen, dass die Formen $f, \Delta, C, K$ ein
volles Invariantensystem der Gruppe sind, d.\,h. dass alle Invarianten
der Gruppe als ganze rationale Functionen von diesen vier dargestellt
werden können. Wir stützen uns dabei auf das Theorem von
Bezout (Bd.~I, \Go{\Here-s-1-49}{\S.\,49}), dass zwei Curven von der $m^{\text{ten}}$
und $n^{\text{ten}}$ Ordnung, die mehr als $mn$ Punkte gemeinsam haben,
einen gemeinsamen Curventheil haben müssen. Berührungspunkte sind
dabei als doppelt oder mehrfach zu zählen. Alle Schnittpunkte zweier
Invariantencurven bilden entweder ein verbundenes System, oder sie
zerfallen in Systeme verbundener Punkte, und alle Punkte eines
solchen Systemes sind gleich oft zu zählen.

Es sei $\Phi$ eine Invariante $m^{\text{ter}}$ Ordnung, die die Function
$f$ nicht als Factor enthält, und unter den Schnittpunkten der Curve
$\Phi$ und $f$ mögen $h_1$ mal die Pole $P_7$, $h_2$ mal die Pole $P_3$,
$h_3$ mal die Pole $\overline{P}_2$ vorkommen. Ausserdem sollen noch $h_4$
Systeme von je 168 verbundenen Punkten vorkommen, von denen auch
(bei Berührung) mehrere Systeme in ein mehrfach gezähltes zusammenfallen
können. Dann ist die Anzahl aller Schnittpunkte beider Curven
\[4m = 24h_1 + 56h_2 + 84h_3 + 168h_4,\]
und daher
\Weq{e-2-124-1}{1}{m = 6h_1 + 14h_2 + 21h_3 + 42h_4,}
worin $h_1, h_2, h_3, h_4$ nicht negative ganze Zahlen bedeuten, die
auch nicht alle verschwinden können. Der kleinste Werth, den $m$
haben kann, ist daher 6, und eine Invariantencurve $6^{\text{ter}}$
Ordnung muss durch die 24 Punkte $P_7$ gehen, wie wir es von $\Delta$
schon nachgewiesen haben. Ist $\Delta'$ eine zweite Invariante
$6^{\text{ter}}$ Ordnung, die also auch durch die Punkte $P_7$ gehen
muss, so können wir in $\Delta' - a\Delta$ die Constante $a$ so
bestimmen, dass die Invariantencurve $\Delta' - a\Delta = 0$ durch
irgend einen $25^{\text{sten}}$ Punkt von $f$ geht. Dann muss aber, wenn
$\Delta' - a\Delta$ nicht identisch verschwindet, nach dem
Bezout'schen Theorem $\Delta' - a\Delta$ durch $f$ theilbar
sein. Der Quotient wäre eine Invariante zweiter Ordnung, die nicht
existirt; folglich muss $\Delta' - a\Delta$ identisch Null sein.

\NFolio{2}{462}Ist $h_1 = 2$, $h_2 = h_3 = h_4 = 0$, so ist $m = 12$. Eine
Invariantencurve $12^{\text{ter}}$ Ordnung $\Phi$ muss die Curve $f$ in
den 24 Punkten $P_7$ berühren, und wenn wir in $\Phi - a\Delta^2$ die
Constante $a$ passend bestimmen, so ergiebt sich, dass diese Function
durch $f$ theilbar sein muss. Der Quotient kann, als Invariante
$8^{\text{ter}}$ Ordnung, nur von der Form $bf^2$ sein, und demnach ist
$\Phi$ von der Form $a\Delta^2 + bf^3$. Ebenso können wir schliessen,
dass eine Invariante $18^{\text{ter}}$ Ordnung die Form
$a\Delta^3 + b\Delta f^3$ haben muss.

\emph{Alle Invarianten $6^{\text{ter}}$, $12^{\text{ter}}$, $18^{\text{ter}}$ Ordnung sind also rationale Functionen von $\Delta$ und $f$.}

Der nächste Werth, den $m$ nach \Go{\Here-e-2-124-1}{(1)} haben kann, ist $m = 14$. In
diesem Falle ist $h_2 = 1$, während $h_1, h_3, h_4$ gleich Null sind.
Es gehen also alle Invarianten $14^{\text{ter}}$ Ordnung durch die 56
Punkte $P_3$, und diese bilden das vollständige Schnittpunktsystem
einer solchen Invariantencurve mit der Grundcurve. Dies gilt auch von
der Invariante $C$. Haben wir eine zweite Invariante $14^{\text{ter}}$
Ordnung $C'$, so können wir wieder, wie oben, die Constante $a$ so
bestimmen, dass $C' - aC$ durch $f$ theilbar ist. Der Quotient ist
eine Invariante $10^{\text{ter}}$ Ordnung, und daraus folgt, da es
ausser $f\Delta$ keine Invariante $10^{\text{ter}}$ Ordnung giebt:

\emph{Jede Invariante $14^{\text{ter}}$ Ordnung ist in der Form darstellbar:}
\[aC + bf^2\Delta,\]
\emph{worin $a, b$ Constanten sind. Umgekehrt ist jeder Ausdruck von dieser Form eine Invariante $14^{\text{ter}}$ Ordnung.}

Es kann sodann $m$ nach \Go{\Here-e-2-124-1}{(1)} den Werth 20 haben, nämlich für
$h_1 = h_2 = 1$. Eine Invariante $20^{\text{ster}}$ Ordnung muss also
durch die Punkte $P_7$ und $P_3$ gehen, d.\,h. durch die 80
Schnittpunkte von $f$ mit $\Delta C$. Daraus können wir ebenso wie
vorhin schliessen, dass eine Invariante $20^{\text{sten}}$ Grades in
der Form
\[f(a\Delta^2 + bf^3) + cC\Delta.
\Sic{2x295}\]
darstellbar ist, worin $a, b, c$ beliebige Constanten sind. Eine
unabhängige Invariante $20^{\text{ster}}$ Ordnung giebt es nicht.

Nehmen wir nun an, es seien $K'$ und $K$ zwei Invarianten
$21^{\text{ster}}$ Ordnung; beide müssen nach \Go{\Here-e-2-124-1}{(1)} durch die 84 Punkte
$\overline{P}_2$ gehen, und folglich kann man $a$ so bestimmen, dass
$K' - aK$ durch $f$ theilbar wird. Der Quotient wäre eine Invariante
\NFolio{2}{463}$17^{\text{ten}}$ Grades, die nicht existirt, und folglich ist $K'$ mit
$aK$ identisch.

\emph{Es giebt also, von einem constanten Factor abgesehen, nur eine Invariante $21^{\text{sten}}$ Grades.}

Nun ist aber das System der 21 Hauptaxen auch eine Invariante
$21^{\text{sten}}$ Grades, und daraus ist zu schliessen:

\emph{Die Invariante $K$ zerfällt in 21 lineare Factoren, die, gleich Null gesetzt, die Hauptaxen der Gruppe darstellen.}

Wir können sodann eine Invariante $42^{\text{sten}}$ Grades bilden,
nämlich
\Weq{e-2-124-2}{2}{\Delta^7 - kC^3 = Q,}
worin $k$ eine beliebige Constante ist, und diese Constante lässt
sich so bestimmen, dass die Curve $Q$ durch einen beliebig gegebenen
Punkt auf $f$ geht, und sie muss dann auch durch alle mit diesem
verbundenen Punkte hindurchgehen. Also können wir $k$ in $Q$ so
bestimmen, dass die Curve $Q$ aus der Curve $f$ ein beliebig
gegebenes System verbundener Punkte ausschneidet.

Ist nun $\Phi$ eine beliebige durch $f$ nicht theilbare Invariante,
die $h_1, h_2, h_3$ mal durch die Pole $P_7, P_3, \overline{P}_2$
geht, und ausserdem durch beliebige Systeme $S_1, S_2, \ldots$
verbundener Punkte auf $f$, die auch theilweise zusammenfallen
können, so bilden wir zunächst nach \Go{\Here-e-2-124-2}{(2)} die Formen
$Q_1, Q_2, \ldots$, die in den Systemen $S_1, S_2, \ldots$
verschwinden, und dann die Form
\[\Psi = \Phi - a\Delta^{h_1} C^{h_2} K^{h_3} Q_1 Q_2 \ldots\]

Die Curve $\Psi$ geht für jeden Werth der Constanten $a$ durch die
sämmtlichen Schnittpunkte von $\Phi$ mit $f$, und wenn wir also $a$ so
bestimmen, dass $\Psi$ durch irgend einen davon verschiedenen Punkt
von $f$ geht, so ist $\Psi$ durch $f$ theilbar, also
\[\Phi = a\Delta^{h_1} C^{h_2} K^{h_3} Q_1 Q_2 \cdots + f\Phi_1.\]

Darin ist nun $\Phi_1$ wieder eine Invariante, aber von niedrigerem
Grade als $\Phi$, und durch vollständige Induction ist hiermit der
Satz bewiesen:

\emph{Jede Invariante der Gruppe lässt sich als ganze rationale Function der vier fundamentalen Invarianten $f, \Delta, C, K$ darstellen.}

Bestimmt man in \Go{\Here-e-2-124-2}{(2)} die Constante $k$ so, dass die Curve $Q$ durch
einen der Pole $\overline{P}_2$ geht, so kann sie durch keinen nicht
\NFolio{2}{464}mit $\overline{P}_2$ verbundenen Punkt der Curve $f$ gehen; denn sie
kann nicht durch die Punkte $P_7, P_3$ gehen, weil in diesen entweder
$\Delta$ oder $C$ verschwindet, sie kann aber auch nicht durch einen
Punkt der Grundcurve gehen, der kein Pol ist, weil sie sonst durch
die 168 verbundenen Punkte gehen müsste, und nicht durch den Pol
$\overline{P}_2$ gehen könnte. Dann kann man aber die Constante $h$
so bestimmen, dass $K^2 - hQ$ durch $f$ theilbar wird.

Der Quotient ist eine Invariante von niedrigerem als dem
$42^{\text{sten}}$, jedenfalls aber von geradem Grade, und wenn wir
ihn also durch die fundamentalen Invarianten darstellen, so kann
darin $K$ nicht vorkommen. Daraus folgt:

\emph{Die Invariante $K^2$ kann rational durch $f, \Delta, C$ ausgedrückt werden.}

Stellen wir nach diesem Satze $K^2$ in der Form dar:
\Weq{e-2-124-3}{3}{K^2 = \sum\, af^{\nu}\Delta^{\nu_1}C^{\nu_2},}
so können in dieser Summe, in der die $a$ numerische
Coëfficienten sind, nur solche Glieder vorkommen, in denen
\[2\nu + 3\nu_1 + 7\nu_2 = 21,\]
und indem wir nun abzählen, welche Werthe von $\nu, \nu_1, \nu_2$
vorkommen können, erhalten wir das Resultat, dass zwischen den
Formen
\[\begin{gathered}
K^2,\quad \Delta^7,\quad C^3,\quad f\Delta^4 C,\quad f^2\Delta C^2,\quad f^3\Delta^5,\\
f^4\Delta^2 C,\quad f^6\Delta^3,\quad f^7 C,\quad f^9\Delta
\end{gathered}\]
eine lineare Relation mit numerischen Coëfficienten besteht.

Stellen wir diese Relation in der Form dar:
\Weq{}{4}{K^2 = \Phi\Delta + \Psi C,}
worin $\Phi, \Psi$ gleichfalls Invarianten sind, so können wir daraus
noch einen geometrischen Schluss ziehen.

Die Curven $\Delta$ und $C$ schneiden sich sicher nicht auf der Curve
$f$, weil die sämmtlichen Schnittpunkte von $\Delta$ mit $f$ die
$P_7$, die von $C$ mit $f$ die $P_3$ sind. Wenn aber $\Delta$ und
$C = 0$ sind, so ist auch $K = 0$, und folglich liegen
\emph{alle Schnittpunkte von $\Delta$ und $C$ auf den 21 Hauptaxen der
Gruppe}\footnote{Die Relation \Go{\Here-e-2-124-3}{(3)} ist von Gordan durch die
Methoden der Invariantentheorie vollständig berechnet (Mathem.\
Annalen, Bd.~XVII, S.~371).

Wir wollen die dort gegebene Formel in den von uns gebrauchten Zeichen hier angeben:
\[K^2 = C^3 - 88f^2\Delta C^2 + 16\cdot 63f\Delta^4 C + 17\cdot 64f^4\Delta^2 C
- 256f^7 C + 27\cdot 64\Delta^7 - 128\cdot 469f^3\Delta^5 + 43\cdot 512f^6\Delta^3
- 2048f^9\Delta.\]}.

\NFolio{2}{465}Die Relation \Go{\Here-e-2-124-3}{(3)} lässt sich benutzen, um aus einem Ausdrucke in den Invarianten alle Potenzen von $K$, mit Ausnahme der ersten, zu eliminiren, und daraus ergiebt sich noch:

\emph{Eine Invariante geraden Grades lässt sich rational durch $f, \Delta, C$, eine Invariante ungeraden Grades als Product von $K$ mit einer Invariante geraden Grades darstellen.}

\UnitStart{c-2-15}{2}{Abschnitt 15. Das Formenproblem der Gruppe G₁₆₈ und die Theorie der Gleichungen siebenten Grades.}{Band II, Abschnitt 15}
\NextFolio{2}{466}\ChapterHead{Fünfzehnter Abschnitt.}{Das Formenproblem der Gruppe $G_{168}$ und die Theorie der Gleichungen siebenten Grades.}
\WSec{2}{125}{Die Resolventen des Formenproblems.}{Die Resolventen des Formenproblems.}
Das Formenproblem für die Gruppe $G_{168}$ (\Go{\Here-s-2-43}{\S.\,43}) liefert nach der allgemeinen Theorie zunächst eine Gleichung $168^{\text{sten}}$ Grades, deren Coëfficienten Invarianten sind. Jeder Theiler der Gruppe führt aber zu einer Resolvente niedrigeren Grades, und zwar vom Grade des Index des Theilers.

Wir wollen hier nur die beiden interessantesten Fälle solcher Theiler, nämlich die Octaëdergruppe
\Weq{}{1}{G_{24} = \chi^\lambda \omega^\mu \Theta^\nu,}
und die Gruppe $21^{\text{sten}}$ Grades
\Weq{}{2}{G_{21} = \tau^\varrho \chi^\lambda \ (\S.\,72)}
betrachten, die uns zu Resolventen $7^{\text{ten}}$ und $8^{\text{ten}}$ Grades führen.

Was zunächst die Resolventen $7^{\text{ten}}$ Grades anlangt, so können wir bei ihrer Bildung von den Hauptaxen der Gruppe ausgehen. Eine Hauptaxe nämlich bleibt durch die Gruppe $\omega^\mu \Theta^\nu$ ungeändert, und geht durch die ganze Gruppe $G_{24}$ in drei verschiedene Linien über. Es muss also sieben Tripel von Hauptaxen geben, die durch eine Gleichung $7^{\text{ten}}$ Grades bestimmt werden.

Setzen wir nach \Go{\Here-e-2-118-7}{\S.\,118, (7)}:
\Weq{e-2-125-3}{3}{\begin{aligned}
A_1 &= \alpha\gamma x_1 + \gamma\beta\varepsilon^3 x_2 + \alpha\beta\varepsilon^2 x_3 \\
A_2 &= \beta\gamma\varepsilon^3 x_1 + \alpha\beta\varepsilon^2 x_2 + \alpha\gamma x_3 \\
A_3 &= \alpha\beta\varepsilon^2 x_1 + \alpha\gamma x_2 + \beta\gamma\varepsilon^3 x_3,
\end{aligned}}
\NFolio{2}{467}so sind $A_1=0$, $A_2=0$, $A_3=0$ die Gleichungen von dreien dieser Axen. Durch die Substitution $\chi$ gehen $A_1, A_2, A_3$ cyklisch in einander über. Durch die Substitution $\Theta$ erleiden die Functionen $A_1, A_2, A_3$ folgende Vertauschung:
\[\begin{pmatrix} A_1, & A_2, & A_3 \\ A_1, & -A_3, & A_2 \end{pmatrix},\]
wie eine einfache Rechnung zeigt, wenn man die Substitution $\Theta$ wirklich ausführt und die Formeln des \Go{\Here-s-2-115}{\S.\,115} benutzt.

Um den Gang der Rechnung wenigstens anzudeuten, sei bemerkt, dass $A_1$ durch die Substitution $\Theta$ [\Go{\Here-e-2-115-10}{\S.\,115, (10)}] in
\[\alpha(\gamma^2\varepsilon^2 + \beta\gamma\varepsilon^3 + \beta^2\varepsilon^5)x_1 + \gamma(\alpha^2\varepsilon^6 + \beta^2 + \alpha\beta\varepsilon^2)x_2 + \beta(\alpha\gamma + \gamma^2\varepsilon + \alpha^2\varepsilon^3)x_3\]
übergeht. Es ist aber nach \Go{\Here-e-2-115-8}{\S.\,115, (8)}, \Go{\Here-e-2-115-17}{(17)}, \Go{\Here-e-2-115-11}{(11)}:
\[\begin{aligned}
\gamma^2\varepsilon^2 + \beta\gamma\varepsilon^3 + \beta^2\varepsilon^5 &= \gamma^2\varepsilon^2 + \alpha^2\varepsilon^3 + \beta^2\varepsilon^5 + \alpha\varepsilon^3 \\
&= \alpha(\varepsilon^4+\varepsilon^{-4}) = h(\varepsilon-\varepsilon^{-1}) = \gamma,
\end{aligned}\]
und daher wird der Coëfficient von $x_1$ gleich $\alpha\gamma$, wie in $A_1$, und ebenso formt man die übrigen Ausdrücke um. Da sich nun $\omega$ aus $\Theta$ und $\chi$ zusammensetzen lässt (\Go{\Here-s-2-72}{\S.\,72}), so folgt, dass die Grössen $A_1^2, A_2^2, A_3^2$ durch die Gruppe $G_{24}$ nur unter einander permutirt werden, und dass demnach ihre symmetrischen Functionen Wurzeln von Resolventen $7^{\text{ten}}$ Grades sind.

Die einfachste symmetrische Function dieser Grössen ist die Summe
\Weq{e-2-125-4}{4}{A_1^2 + A_2^2 + A_3^2,}
und diese wollen wir, mit einem geeigneten numerischen Factor multiplicirt, als die Unbekannte der Resolvente einführen.

Ordnen wir die Summe \Go{\Here-e-2-125-4}{(4)} nach $x_1, x_2, x_3$, so erhalten wir dafür einen Ausdruck von der Form
\[\lambda(x_1^2+x_2^2+x_3^2) + \mu(x_2x_3+x_3x_1+x_1x_2),\]
worin nach \Go{\Here-e-2-125-3}{(3)}:
\[\begin{aligned}
\lambda &= (\alpha^2\gamma^2\varepsilon^{-1} + \beta^2\gamma^2\varepsilon^{-2} + \alpha^2\beta^2\varepsilon^3)\varepsilon \\
\mu &= 2\alpha\beta\gamma(\alpha\varepsilon+\beta\varepsilon^{-3}+\gamma\varepsilon^2)\varepsilon.
\end{aligned}\]

Hierbei ist der Factor $\varepsilon$ aus der Klammer gezogen, damit der andere Factor durch die Vertauschung von $\varepsilon$ und $\varepsilon^2$ ungeändert bleibt, und sich daher rational durch $\sqrt{-7}$ ausdrücken lässt (Bd.~I, \Go{\Here-s-1-171}{\S.\,171}).

\NFolio{2}{468}Nach den Formeln \Go{\Here-e-2-115-14}{\S.\,115, (14)} ergiebt sich zunächst sehr einfach:
\[\mu = \frac{2\varepsilon}{7},\]
und für $\lambda$ erhält man, wenn man die Werthe \Go{\Here-e-2-115-11}{\S.\,115, (11)} für $\alpha, \beta, \gamma$ einsetzt, und die Formeln \Go{\Here-e-2-115-12}{\S.\,115, (12)}, \Go{\Here-e-2-115-13}{(13)} benutzt:
\Weq{}{5}{\begin{aligned}
\lambda &= -\varepsilon\,\frac{1+\sqrt{-7}}{14} \\
\frac{\mu}{\lambda} &= -\frac{1-\sqrt{-7}}{2}.
\end{aligned}}

Setzt man daher
\[A_1^2+A_2^2+A_3^2 = \lambda z,\]
so ergiebt sich
\Weq{}{6}{z = x_1^2+x_2^2+x_3^2 - \frac{1-\sqrt{-7}}{2}(x_2x_3+x_3x_1+x_1x_2),}
und diese Function wollen wir als Wurzel der Resolvente $7^{\text{ten}}$ Grades einführen. Die übrigen Wurzeln erhält man daraus durch die Substitutionen $\tau^r$, so dass sie alle in der gemeinschaftlichen Form
\Weq{e-2-125-7}{7}{\begin{aligned}
z_r &= \varepsilon^{2r}x_1^2 + \varepsilon^{4r}x_2^2 + \varepsilon^{r}x_3^2 \\
&\quad - \frac{1-\sqrt{-7}}{2}(\varepsilon^{-r}x_2x_3+\varepsilon^{-2r}x_3x_1+\varepsilon^{-4r}x_1x_2) \\
&\qquad r=0, 1, 2, 3, 4, 5, 6
\end{aligned}}
enthalten sind.

Die Coëfficienten der Gleichung $7^{\text{ten}}$ Grades, deren Wurzeln die sieben Grössen $z_r$ sind, sind Invarianten unserer Gruppe, deren Grad sich leicht angeben lässt.

Wenn nämlich $a_\nu$ der Coëfficient von $z^{7-\nu}$ in dieser Gleichung ist, nachdem der Coëfficient der siebenten Potenz auf 1 gebracht ist, so ist $a_\nu$ eine Invariante $2\nu^{\text{ten}}$ Grades. Es muss also zunächst $a_1=0$ sein, weil es keine quadratische Invariante giebt. Die übrigen Coëfficienten sind durch folgende Invariantenverbindungen linear und homogen ausgedrückt:
\Weq{e-2-125-8}{8}{\begin{aligned}
a_2 &\text{ durch } f, \\
a_3 &\text{ \dito} \ \Delta, \\
a_4 &\text{ \dito} \ f^2, \\
a_5 &\text{ \dito} \ \Delta f, \\
a_6 &\text{ \dito} \ \Delta^2, f^3, \\
a_7 &\text{ \dito} \ C, \Delta f^2
\end{aligned}}
\NFolio{2}{469}und es sind also acht numerische Coëfficienten zu berechnen, die
sich durch Vergleichung einiger Glieder in den Ausdrücken der
$a_\nu$ durch die Wurzeln einerseits, durch die Invarianten (\Go{\Here-s-2-123}{\S.\,123})
andererseits finden lassen, und die ausser rationalen Zahlen nur
$\sqrt{-7}$ enthalten können.

Wir wollen diese Coëfficienten zunächst nur unter der
Voraussetzung berechnen, dass $f=0$ ist\footnote{Dieser Fall ist darum von besonderem Interesse, weil er, ähnlich
wie die Ikosaëdergleichung, auf die Transformationsgleichungen aus der
Theorie der elliptischen Functionen führt.}.

Man braucht dann nur die ersten Glieder (mit $x_1^5x_2$, $x_1^{10}x_2^2$)
in den Potenzsummen $\sum z_r^3$ und $\sum z_r^6$ zu berechnen und die
Newton'schen Formeln anzuwenden. Der letzte Coëfficient ergiebt
sich aus dem einem Gliede\Sic{2x296} $x_1^{14}$ in dem Producte der $z_r$. Man
findet zunächst
\[\sum z_r^3 = -3\cdot7\cdot\frac{1-\sqrt{-7}}{2}\,x_1^5x_2\dots\]
\[\Tight \sum z_r^6 = \left[6\cdot7 + 15\cdot7\left(\frac{1-\sqrt{-7}}{2}\right)^2\right]x_1^{10}x_2^2\dots\]
und daraus die gesuchte Resolvente
\Weq{e-2-125-9}{9}{z^7 - 7\cdot\frac{1-\sqrt{-7}}{2}\,\Delta z^4 - 7\cdot\frac{5+\sqrt{-7}}{2}\,\Delta^2 z - C = 0.}

Will man diese Gleichung auf eine andere zurückführen, die
nur von den Verhältnissen der $x_1, x_2, x_3$ abhängt, so setzt man
\Weq{}{10}{z = \frac{Cu}{\Delta^2}, \quad g = \frac{\Delta^7}{C^3},}
wodurch man aus \Go{\Here-e-2-125-9}{(9)} eine Gleichung erhält, in der nur noch der
eine Parameter $g$ vorkommt, nämlich
\Weq{}{11}{u^7 - 7\,\frac{1-\sqrt{-7}}{2}\,g\,u^4 - 7\,\frac{5+\sqrt{-7}}{2}\,g^2\,u - g^2 = 0.}

Macht man dieselbe Substitution in der allgemeinen Resolvente,
in der $f$ nicht $=0$ gesetzt ist, so hat man noch einen
weiteren Parameter
\Weq{}{12}{h = \frac{f\Delta^4}{C^2}}
einzuführen, und die Coëfficienten der Resolvente werden, von
\NFolio{2}{470}numerischen Factoren abgesehen, wie sich aus \Go{\Here-e-2-125-8}{(8)} leicht ergiebt,
der Reihe nach
\[h,\ g,\ h^2,\ hg,\ (g^2,h^3),\ (g^2,h^2g),\]
worin $(g^2,h^3)$, $(g^2,h^2g)$ lineare homogene Ausdrücke mit numerischen
Coëfficienten bedeuten.

Die Rechnung kann ebenso ausgeführt werden, wie in dem
obigen speciellen Falle. Zur Vereinfachung kann man $x_3=0$
setzen und erhält immer noch Gleichungen genug zur Bestimmung
aller Coëfficienten. Man findet so die Coëfficienten
der Reihe nach:
\[7\,\frac{1-\sqrt{-7}}{2}\,h,\]
\[\Tight -7\,\frac{1-\sqrt{-7}}{2}\,g,\]
\[\Tight -7\,(4+\sqrt{-7})\,h^2,\]
\[\Tight 14\,(2+\sqrt{-7})\,hg,\]
\[\Tight -7\,\frac{5+\sqrt{-7}}{2}\,g^2 - 7\cdot\frac{7+3\sqrt{-7}}{2}\,h^3,
\Sic{2x297}\]
\[\Tight -g^2 + \frac{167-7\sqrt{-7}}{2}\,gh^2.
\Sic{2x298}\]

Die Functionen $g, h$ sind gebrochene Invarianten, die nur
von den Verhältnissen $x_1:x_2:x_3$ abhängen, und wir können
jede andere Invariante von derselben Eigenschaft
\emph{rational} durch $g, h$ ausdrücken. Denn stellen wir eine
solche Invariante als Quotienten zweier Formen gleichen Grades
ohne gemeinsamen Theiler dar, so müssen Zähler und Nenner
ganze Invarianten gleichen Grades sein, weil nämlich zwei in
einfachster Form dargestellte gebrochene Functionen der
Variablen $x$ nur dann einander gleich sein können, wenn Zähler
und Nenner einzeln bis auf constante Factoren einander gleich
sind. Hier können nun Zähler und Nenner nicht von ungeradem
Grade sein, weil sie sonst den gemeinsamen Factor $K$ hätten
(\Go{\Here-s-2-126}{\S.\,126})\Sic{2x299}. Also sind Zähler und Nenner rational durch $f, C, \Delta$
darstellbar; und wenn ein im Zähler oder im Nenner vorkommendes
Glied
\Weq{e-2-125-13}{13}{f^a\,\Delta^b\,C^c,}
und $m$ der Grad von Zähler und Nenner ist, so ist
\Weq{e-2-125-14}{14}{4a + 6b + 14c = m.}

\NFolio{2}{471}Setzen wir nun in \Go{\Here-e-2-125-13}{(13)}
\[\Delta = (g\,C^3)^{\frac{1}{7}}, \quad f = h\,C^2\,(g\,C^3)^{-\frac{4}{7}},\]
so ergiebt sich für den Ausdruck \Go{\Here-e-2-125-13}{(13)} mit Benutzung von \Go{\Here-e-2-125-14}{(14)}
\[g^{b+2c}\,h^a\,C^{\frac{m}{14}}\,g^{-\frac{m}{7}},\]
und im Zähler und Nenner lässt sich der Factor $C^{\frac{m}{14}}
g^{-\frac{m}{7}}$ heben, so dass alles rational durch $g$ und $h$
ausgedrückt ist.

Ebenso wie $g, h$ hängt auch die Function $u$ nur von dem Verhältniss
der Variablen $x_1 : x_2 : x_3$ ab, und es folgt leicht, dass jede
andere Function von derselben Eigenschaft, die wie $u$ die
Substitutionen der Gruppe $G_{24}$ gestattet, rational durch $u, g,
h$ darstellbar ist. Denn eine solche Function lässt sich zunächst
nach den allgemeinen Sätzen des \Go{\Here-s-2-43}{\S.\,43} als rationale Function von
$u$ und den Invarianten darstellen, und zwar nur auf eine Weise als
ganze Function von $u$, die den $6^{\text{ten}}$ Grad nicht
übersteigt (Bd.~I, \Go{\Here-s-1-142}{\S.\,142}). Die Coëfficienten in dieser
Darstellung sind Invarianten, und da $u$ nur von den Verhältnissen
abhängt, so können auch die Coëfficienten nur von den
Verhältnissen abhängen, und sind daher rational durch $g, h$
darstellbar.

\WSec{2}{126}{Reduction der allgemeinen Resolvente siebenten Grades auf die specielle.}{Reduction der allgemeinen Resolvente siebenten Grades auf die specielle.}
Wir haben im vorigen Paragraphen zwei Formen der Resolvente
$7^{\text{ten}}$ Grades des Formenproblems kennen gelernt, von denen
die eine, die specielle, für den Fall gilt, dass $f = 0$ ist, d.\,h.
für den Fall, dass der gesuchte Punkt auf der Grundcurve liegt, die
allgemeine für den Fall, dass er eine beliebige Lage hat.

Die Grössen $u, g, h$ wollen wir, wenn sie sich auf den Punkt $(x)$
beziehen, mit
\Weq{}{1}{u_x = \dfrac{\Delta^2 z}{C}, \quad g_x = \dfrac{\Delta^7}{C^3}, \quad h_x = \dfrac{f\Delta^4}{C^2}}
bezeichnen. Die allgemeine Resolvente soll dann mit
\Weq{}{2}{R(u_x, g_x, h_x) = R_x = 0}
bezeichnet werden, und die specielle geht daraus hervor, wenn
\NFolio{2}{472}man $h_x = 0$ setzt. Die Grössen $u_x, g_x, h_x$ hängen nur von den
Variablen $x_1, x_2, x_3$ ab.

Nun lässt sich, wie Klein a.\,a.\,O.\footnote{Mathematische Annalen, Bd.~XV, S.~280.} bemerkt hat, die Lösung
der allgemeinen Resolvente auf die der speciellen zurückführen,
wenn man die Wurzel einer \emph{biquadratischen Gleichung}
adjungirt.

Um dies nachzuweisen, führen wir neben dem Punkte $(x)$
einen zweiten Punkt $(y)$ ein und bilden die Polare von $f$:
\Weq{e-2-126-3}{3}{f_1(x,y) = y_1f'(x_1) + y_2f'(x_2) + y_3f'(x_3).}

Wenn wir dann $(x)$ und $(y)$ gleichzeitig derselben Substitution
der Gruppe $G_{168}$ unterwerfen, so bleibt die Function $f_1(x,y)$
ungeändert (Bd.~I, \Go{\Here-s-1-60}{\S.\,60}). Wir nehmen nun den Punkt $(x)$ beliebig
an, verlangen aber von dem Punkte $(y)$, dass er gleichzeitig
auf der Grundcurve und auf der Polaren des Punktes $(x)$
liegen soll, dass also gleichzeitig
\Weq{}{4}{f(y_1,y_2,y_3) = 0, \quad f_1(x,y) = 0}
sein soll. Dann entsprechen jedem Punkte $x$ vier Punkte $y$, und
wenn wir für $(x)$ einen mit ihm verbundenen Punkt setzen, so
geht jeder dieser vier Punkte $(y)$ gleichfalls in einen verbundenen
Punkt über. Die Function $h_y$ ist jetzt $=0$ und $g_y$ ist eine vierwerthige
Function des Punktes $(x)$. Symmetrische Functionen
dieser vier Werthe bleiben ungeändert durch die Substitutionen
von $G_{168}$, und folglich ist $g_y$ \emph{Wurzel einer biquadratischen
Gleichung, deren Coëfficienten rational von den $g_x, h_x$
abhängen}. Die Wurzel dieser biquadratischen Gleichung muss
adjungirt werden.

Die Function $u_y$ ist Wurzel der speciellen Resolvente
\Weq{}{5}{R(u_y, g_y, 0) = R_y = 0.}

Wir bezeichnen nun die vier zu demselben $x$ gehörigen Punkte
$y$ mit $y, y', y'', y'''$ und bilden die symmetrische Function dieser
vier Punkte
\Weq{e-2-126-6}{6}{(t-u_y)(t-u_{y'})(t-u_{y''})(t-u_{y'''}) = \Phi(t)}
für ein unbestimmtes $t$. Diese Function bleibt ungeändert bei
allen Substitutionen der Gruppe $G_{24}$, und ist also rational durch
$u_x, g_x, h_x$ ausdrückbar.

\NFolio{2}{473}Da, wenn wir uns die Bestimmung von $x$ vorbehalten, die Gleichung \Go{\Here-e-2-126-3}{(3)} jede beliebige gerade Linie darstellen kann, so können wir $x$ so annehmen, dass unter den vier Punkten $y, y', y'', y'''$ keine zwei verbundenen Punkte vorkommen. Setzen wir dann $u_y$ für die unbestimmte Grösse $t$ in \Go{\Here-e-2-126-6}{(6)}, so erhalten wir eine rationale Gleichung
\Weq{e-2-126-7}{7}{\Psi (u_y, u_x, g, h) = 0,}
und diese Gleichung ist nicht mehr befriedigt, wenn wir für $(x)$ und $(y)$ eine Substitution aus $G_{168}$ machen, durch die $u_x$ geändert und folglich $u_y$ in einen von $u_y, u_{y'}, u_{y''}, u_{y'''}$ verschiedenen Werth übergeführt wird.

Die Gleichung \Go{\Here-e-2-126-7}{(7)} hat also, als Gleichung für $u_x$ betrachtet, nur eine Wurzel mit der allgemeinen Resolvente $R_x$ gemein, und wenn man den grössten gemeinschaftlichen Theiler von $R$ und $\Psi$ aufsucht, so erhält man $u_x$ rational durch $u_y, g, h$ ausgedrückt. Damit ist die allgemeine Resolvente auf die specielle zurückgeführt.

\Strich

Die Gruppe $G_{168}$ enthält noch einen Theiler $21^{\text{sten}}$ Grades $G_{21}$, der durch die Substitutionen $\chi, \tau$ erzeugt wird, und der zu einer Resolvente $8^{\text{ten}}$ Grades Anlass giebt. Als Wurzel dieser Resolvente kann man einfach das Product $x_1 x_2 x_3$ betrachten. Die Coëfficienten dieser Resolvente sind Invarianten, die bis zum $24^{\text{sten}}$ Grade ansteigen. Wir wollen hier auf diese Resolvente nicht näher eingehen.

\WSec{2}{127}{Permutationsgruppe von sieben Ziffern vom Grade 168.}{Permutationsgruppe von sieben Ziffern vom Grade 168.}
Da, wie wir gesehen haben, das Formenproblem der ternären Substitutionsgruppe $168^{\text{sten}}$ Grades eine Resolvente $7^{\text{ten}}$ Grades hat, und die Galois'sche Resolvente dieser Gleichung $7^{\text{ten}}$ Grades folglich vom Grade 168 ist, so ergiebt sich daraus, dass in der allgemeinen Permutationsgruppe von sieben Ziffern, deren Grad $1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7 = 5040 = 168\cdot 30$ ist, ein Theiler vom Grade 168 enthalten sein muss. Die Existenz dieses Theilers hat zuerst
\NFolio{2}{474}Kronecker erkannt\footnote{Kronecker, „Ueber Gleichungen $7^{\text{ten}}$ Grades“. Monatsberichte der Berliner Akademie 1858.}, und seine nähere Untersuchung ist für die allgemeine Theorie der Gleichung $7^{\text{ten}}$ Grades von grosser Wichtigkeit.

Wir können diese Permutationsgruppe dadurch erhalten, dass wir die Permutationen aufsuchen, die durch die Substitutionen der Gruppe $G_{168}$ unter den Grössen $z_0, z_1, z_2, z_3, z_4, z_5, z_6$ (\Go{\Here-s-2-125}{\S.\,125}) hervorgerufen werden. Hierbei ist dann in Bezug auf die Zusammensetzung zu beachten, dass, wenn die beiden linearen Substitutionen $\xi_1, \xi_2$ die Permutationen $\pi_1, \pi_2$ bewirken, die zusammengesetzte Permutation $\pi_1 \pi_2$ durch $\xi_2 \xi_1$ hervorgerufen wird. Denn nach der Definition erhält man $\xi_2 \xi_1 (x)$ dadurch, dass man auf die Variablen $(x)$ zunächst die Substitution $\xi_1$ und auf das Ergebniss die Substitution $\xi_2$ anwendet. Ebenso bedeutet $\pi_1 \pi_2$ die Permutation, die sich ergiebt, wenn man auf die sieben Ziffern zuerst $\pi_1$ und darauf $\pi_2$ anwendet. Wir erhalten so, der Gruppe $G_{168}$ entsprechend, eine Permutationsgruppe $168^{\text{sten}}$ Grades, die wir mit $P_{168}$ bezeichnen, und diese beiden Gruppen sind isomorph.

Da wir $\tau$ und $\omega$ als erzeugende Elemente der Gruppe $G_{168}$ erkannt haben (\Go{\Here-s-2-72}{\S.\,72}, I.), so genügt es, wenn wir die diesen beiden Substitutionen entsprechenden Permutationen bestimmen, um daraus die ganze Gruppe $P_{168}$ abzuleiten.

Nun geht aber aus der Substitution $\tau$ die cyklische Permutation der sieben Ziffern
\[(\tau) \qquad (0, 1, 2, 3, 4, 5, 6)\]
hervor, und der Einfluss von $\omega$ ergiebt sich aus der Bemerkung, dass $z_0$ durch die Substitutionen der Octaëdergruppe $\chi^\lambda \omega^\mu \Theta^\nu$ ungeändert bleibt. Um also die Aenderung von $z_r$ durch $\omega$ zu erhalten, haben wir nur den Einfluss von $\omega \tau^r$ auf $z_0$ zu ermitteln. Dieser Einfluss aber ergiebt sich unmittelbar aus den Formeln \Go{\Here-e-2-72-15}{\S.\,72, (15)}, wonach z.\,B. $\omega \tau = \tau^2 \chi^2 \omega \Theta^2$ ist, so dass also $z_1$ in $z_2$ übergeht u.\,s.\,f. Demnach entspricht der Substitution $\omega$ die Permutation
\[(\omega) \qquad \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6 \\ 0, & 2, & 1, & 5, & 4, & 3, & 6 \end{pmatrix} = (1, 2)\,(3, 5).\]

Man kann die Gruppe $P_{168}$ durch die Congruenzgruppe ternärer
\NFolio{2}{475}linearer Substitutionen für den Modul 2 darstellen, die wir im \Go{\Here-s-2-79}{\S.\,79} untersucht haben\footnote{Nach einer mündlichen Mittheilung ist dies der Weg, auf dem sie Kronecker gebildet hat.}.

Wir haben zu diesem Zweck die sieben Grössen durch drei Indices $(x_1, x_2, x_3)$ zu bezeichnen, die nach dem Modul 2 genommen sind und wobei die Combination $(0, 0, 0)$ ausgeschlossen ist. Man erhält so die sieben Grössen
\Weq{e-2-127-1}{1}{(1,0,0),\ (0,1,0),\ (0,0,1);\ (0,1,1),\ (1,0,1),\ (1,1,0),\ (1,1,1),}
und wenn man die $x_1, x_2, x_3$ durch die linearen Verbindungen
\Weq{}{2}{a x_1 + b x_2 + c x_3,\ a_1 x_1 + b_1 x_2 + c_1 x_3,\ a_2 x_1 + b_2 x_2 + c_2 x_3}
ersetzt, worin die Substitution
\Weq{}{3}{\begin{pmatrix} a, & b, & c \\ a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \end{pmatrix}}
nach dem Modul 2 zu nehmen ist, so erhält man die Permutationsgruppe $P_{168}$.

Wenn wir, wie im \Go{\Here-s-2-79}{\S.\,79}, für $\tau$ die Substitution der Congruenzgruppe
\Weq{}{4}{\tau = \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}}
wählen, so können wir die Grössen $z$ so bezeichnen, dass sie durch Anwendung von $\tau$ und seinen Wiederholungen cyklisch in einander übergehen, wobei wir eine beliebige der Grössen \Go{\Here-e-2-127-1}{(1)} für $z_0$ wählen können, etwa so:
\Weq{}{5}{z_0 = (1,0,0),\ z_1 = (1,1,0),\ z_2 = (1,1,1),\ z_3 = (0,1,1),\ z_4 = (1,0,1),\ z_5 = (0,1,0),\ z_6 = (0,0,1).}

Es ist dann $\omega$ so zu wählen, dass $z_0, z_4, z_6$ dadurch ungeändert bleiben und $z_1$ mit $z_2$, $z_3$ mit $z_5$ vertauscht werden. Dies giebt
\Weq{}{6}{\omega = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix},}
und daraus erhält man nach \Go{\Here-e-2-72-17}{\S.\,72, (17)}:
\Weq{e-2-127-7}{7}{\chi = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 1 \end{pmatrix}, \quad \Theta = \begin{pmatrix} 1, & 1, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}.}

\NFolio{2}{476}Die beiden erzeugenden Permutationen $\tau, \omega$ gehören zur ersten Art (Bd.~I, \Go{\Here-s-1-153}{\S.\,153}), und folglich ist $P_{168}$ ein Theiler der \emph{alternirenden Permutationsgruppe} von sieben Ziffern.

\WSec{2}{128}{Gleichungen siebenten Grades mit einer Gruppe $168^{\text{sten}}$ Grades.}{Gleichungen siebenten Grades mit einer Gruppe 168 sten Grades.}
Wir wenden uns jetzt zu der allgemeinen Theorie der speciellen Art von Gleichungen $7^{\text{ten}}$ Grades, deren Galois'sche Gruppe sich auf $P_{168}$ reducirt.

Es seien zunächst $\lambda_0,\Br  \lambda_1,\Br  \lambda_2,\Br  \lambda_3,\Br  \lambda_4,\Br  \lambda_5,\Br  \lambda_6$ beliebige Grössen, und
\Weq{}{1}{\tau = (\lambda_0, \lambda_1, \lambda_2, \lambda_3, \lambda_4, \lambda_5, \lambda_6)}
eine cyklische Permutation $7^{\text{ten}}$ Grades. Führen wir noch das Transpositionspaar
\Weq{}{2}{\omega = (\lambda_1, \lambda_2)\,(\lambda_3, \lambda_5)}
ein, so erzeugen diese beiden Permutationen durch ihre Zusammensetzungen und Wiederholungen die ganze Gruppe $P_{168}$.

Setzt man nach \Go{\Here-e-2-72-17}{\S.\,72, (17)} $\chi$ und $\Theta$ daraus zusammen, so erhält man (da, wie schon oben bemerkt, die Zusammensetzung der Permutationen in umgekehrter Reihenfolge, wie bei den Substitutionen, geschehen muss) die folgenden Permutationen der sieben Indices:
\[\begin{aligned}
\Theta^3 &= \tau^6 \omega \tau \omega = (1, 2, 5, 3)\,(4, 6),
\qquad \Theta = (1, 3, 5, 2)\,(4, 6) \\
\chi &= \omega \tau^3 \Theta \tau^2 = (1, 4, 2)\,(3, 5, 6),
\end{aligned}\]
Ausdrücke, die sich auch sehr leicht aus \Go{\Here-e-2-127-7}{\S.\,127, (7)} ableiten lassen. Man sieht, dass $\lambda_0$ durch $\omega, \Theta, \chi$ und folglich durch die ganze in $P_{168}$ enthaltene Octaëdergruppe $P_{24}$ ungeändert bleibt. Es ist leicht, eine Function der sieben Grössen $\lambda$ zu bilden, die zu der Gruppe $P_{168}$ gehört.

Man nehme z.\,B. das Product $\lambda_0 \lambda_4 \lambda_6$, das aus den durch $\omega$ unberührt bleibenden $\lambda$ besteht, und bilde die Summe der Producte, die sich daraus durch Anwendung der cyklischen Permutation $\tau$ und ihrer Wiederholungen ergeben:
\Weq{}{3}{v = \lambda_0 \lambda_4 \lambda_6 + \lambda_1 \lambda_5 \lambda_0 + \lambda_2 \lambda_6 \lambda_1 + \lambda_3 \lambda_0 \lambda_2 + \lambda_4 \lambda_1 \lambda_3 + \lambda_5 \lambda_2 \lambda_4 + \lambda_6 \lambda_3 \lambda_5.}

\NFolio{2}{477}Wendet man darauf die Substitutionen $\omega$ und $\tau$ an, so sieht man, dass $v$ ungeändert bleibt und daher alle Permutationen der Gruppe $P_{168}$ gestattet.

Nun ist $P_{168}$ Theiler der symmetrischen Permutationsgruppe von sieben Elementen vom Index 30 und Theiler der alternirenden Gruppe vom Index 15. Folglich ist $v$ Wurzel einer Gleichung $30^{\text{sten}}$ Grades, deren Coëfficienten symmetrische Functionen der $\lambda$ sind, und Wurzel einer Gleichung $15^{\text{ten}}$ Grades, deren Coëfficienten noch das Differenzenproduct der $\lambda$ enthalten. Sind die $\lambda$ die Wurzeln einer Gleichung $7^{\text{ten}}$ Grades ohne Affect, so ist $v$ die Wurzel einer Resolvente $30^{\text{sten}}$ Grades, die durch Adjunction der Quadratwurzel aus der Discriminante in zwei Factoren $15^{\text{ten}}$ Grades zerfällt.

Wenn ausser den symmetrischen Functionen der $\lambda$ die Grösse $v$ dem Rationalitätsbereiche angehört, sei es, dass sie von vornherein rational ist, oder dass der Rationalitätsbereich durch Adjunction von $v$ erweitert wird, so sind die $\lambda$ die Wurzeln einer speciellen Gleichung $7^{\text{ten}}$ Grades, deren Galois'sche Gruppe vom $168^{\text{sten}}$ Grade ist. Was wir nun noch zu beweisen haben, ist, dass sich diese specielle Art von Gleichungen $7^{\text{ten}}$ Grades auf das Formenproblem der Gruppe $G_{168}$ zurückführen lässt.

Um dies zu erreichen, müssen wir drei rationale Functionen $X_1$, $X_2$, $X_3$ der Wurzeln $\lambda$ zu bilden suchen, die, wenn die Permutationen der Gruppe $P_{168}$ ausgeführt werden, die entsprechenden linearen Substitutionen der Gruppe $G_{168}$ erfahren, d.\,h. die, wenn $\pi$ eine Permutation aus $P_{168}$ und $A$ die entsprechende Substitution aus $G_{168}$ ist, durch Ausführung der Permutation $\pi$ in $A(X_1, X_2, X_3)$ übergehen.

Setzen wir diese Functionen $X_1, X_2, X_3$ für die Variablen in die Invarianten der Gruppe $G_{168}$ ein, so gehen diese Invarianten in Functionen der $\lambda_5$\Sic{2x300} über, die durch die Permutationen der Gruppe $P_{168}$ ungeändert bleiben, und die folglich dem Rationalitätsbereiche angehören. Die Berechnung der Werthe der Functionen $X_1, X_2, X_3$ aus diesen Werthen der Invarianten ist dann das Formenproblem für die $G_{168}$. Irgend eine durch die Substitutionen von $G_{168}$ veränderte Function der $X_1, X_2, X_3$ ist Wurzel einer Resolvente der gegebenen Gleichung $7^{\text{ten}}$ Grades, und zwar, da die Gruppen $G_{168}$ und $P_{168}$ einfach sind, eine Totalresolvente.

\NFolio{2}{478}Hat man irgend ein System nicht verschwindender Functionen $X_1, X_2, X_3$, so kann man daher solche Resolventen immer bilden. Durch das Formenproblem der Gruppe $G_{168}$ ist also dann die Gleichung $7^{\text{ten}}$ Grades mit der Gruppe $P_{168}$ zugleich gelöst.

Um die Lösung dieser Gleichungen $7^{\text{ten}}$ Grades auf das specielle Formenproblem, wie es bei den elliptischen Functionen auftritt (mit $f = 0$), zurückzuführen, ist dann noch eine accessorische Gleichung $4^{\text{ten}}$ Grades zu lösen, so wie wir, um die allgemeine Gleichung $5^{\text{ten}}$ Grades auf die Ikosaëdergleichung zurückzuführen, eine accessorische Quadratwurzel nöthig fanden.

Alles kommt also jetzt noch darauf an, die Functionen $X_1, X_2, X_3$ der Wurzeln $\lambda$ diesen Forderungen gemäss zu bestimmen. Um dies zu ermöglichen, müssen wir einige einfache Sätze aus der allgemeinen Invariantentheorie benutzen, die wir im folgenden Paragraphen, soweit sie für unsere Aufgabe in Betracht kommen, ableiten wollen.

\WSec{2}{129}{Contragrediente Gruppen.}{Contragrediente Gruppen.}
Wir haben schon im \Go{\Here-s-2-37}{\S.\,37} den Begriff der contragredienten Transformation erläutert. Sind nämlich
\Weq{}{1}{A = \begin{pmatrix} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{pmatrix}, \quad A_1 = \begin{pmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{pmatrix}}
zwei zu einander transponirte Substitutionen, sind $x_1, x_2, x_3$ und $\xi_1, \xi_2, \xi_3$ zwei Reihen von Variablen, die durch die Substitutionen
\Weq{}{2}{(y) = A(x), \quad \xi = A_1(\eta)}
in zwei neue Reihen von Variablen $y_1, y_2, y_3$ und $\eta_1, \eta_2, \eta_3$ transformirt werden, so haben wir diese beiden Reihen von Variablen und ebenso ihre Transformationen \emph{contragredient} genannt.

Durch die Substitution $y = A(x)$ wird jede Function $\Phi(x_1, x_2, x_3)$ der $(x)$ in eine Function der $(y)$ transformirt, und die Bildung der Abgeleiteten ergiebt:
\Weq{e-2-129-3}{3}{\frac{\partial \Phi}{\partial x_1} = a_1 \frac{\partial \Phi}{\partial y_1} + a_2 \frac{\partial \Phi}{\partial y_2} + a_3 \frac{\partial \Phi}{\partial y_3}, \cdots}
\NFolio{2}{479}oder in unserer abgekürzten Schreibweise:
\[\left(\frac{\partial \Phi}{\partial x_1}, \frac{\partial \Phi}{\partial x_2}, \frac{\partial \Phi}{\partial x_3}\right) = A_1 \left(\frac{\partial \Phi}{\partial y_1}, \frac{\partial \Phi}{\partial y_2}, \frac{\partial \Phi}{\partial y_3}\right).\]

Dies beweist den Satz:

1. \emph{Die Variablenreihen}
\[(x_1, x_2, x_3) \quad \text{und} \quad \left(\frac{\partial \Phi}{\partial x_1}, \frac{\partial \Phi}{\partial x_2}, \frac{\partial \Phi}{\partial x_3}\right)\]
\emph{sind contragredient.}

Durch wiederholte Anwendung dieses Satzes lassen sich auch die höheren Differentialquotienten nach den $x$ durch die nach den $y$ bilden, wofür man folgende Regel erhält:

2. \emph{Um die $m^{\text{ten}}$ Ableitungen}
\[\frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma}, \quad \alpha + \beta + \gamma = m\]
\emph{durch die Ableitungen nach $y$ auszudrücken, ersetze man in dem entwickelten Ausdrucke}
\Weq{e-2-129-4}{4}{\xi_1^\alpha \xi_2^\beta \xi_3^\gamma = \sum\limits^{\varkappa, \lambda, \mu} C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} \eta_1^\varkappa \eta_2^\lambda \eta_3^\mu, \quad \varkappa + \lambda + \mu = m}
\emph{die Producte}
\[\begin{aligned}
&\xi_1^\alpha \xi_2^\beta \xi_3^\gamma \quad \text{durch} \quad \frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} \\
&\eta_1^\varkappa \eta_2^\lambda \eta_3^\mu \quad \text{durch} \quad \frac{\partial^m \Phi}{\partial y_1^\varkappa \partial y_2^\lambda \partial y_3^\mu},
\end{aligned}\]
\emph{also}
\Weq{e-2-129-5}{5}{\frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} = \sum C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} \frac{\partial^m \Phi}{\partial y_1^\varkappa \partial y_2^\lambda \partial y_3^\mu},}
\emph{wo unter dem Summenzeichen $\varkappa, \lambda, \mu$ alle nicht negativen der Bedingung $\varkappa + \lambda + \mu = m$ genügenden Werthe durchlaufen.}

Die Coëfficienten $C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu}$ sind ganze rationale Functionen der Substitutionscoëfficienten $a_1, a_2, \ldots$

Um diese Regel allgemein zu beweisen, braucht man nur die Formel \Go{\Here-e-2-129-5}{(5)} für $m - 1$ statt $m$ als bewiesen anzusehen, und mit Anwendung der Formel \Go{\Here-e-2-129-3}{(3)} die Ableitung nach einer der Variablen $x$ zu bilden, und dabei die aus der Definition \Go{\Here-e-2-129-4}{(4)} folgende Relation
\[C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} = C^{\alpha - 1, \beta, \gamma}_{\varkappa - 1, \lambda, \mu}\, a_1 + C^{\alpha - 1, \beta, \gamma}_{\varkappa, \lambda - 1, \mu}\, a_2 + C^{\alpha - 1, \beta, \gamma}_{\varkappa, \lambda, \mu - 1}\, a_3\]
zu berücksichtigen.
\NFolio{2}{480}Diesen Satz können wir nun auch in folgender Weise verallgemeinern:

3. \emph{Wenn durch die Substitution $y = A(x)$ irgend eine Form $\varphi(x)$ in $\Phi(y)$ übergeht, wenn irgend eine zweite Form $\psi(\xi)$ durch die transponirte Substitution $\xi = A_1(\eta)$ in $\Psi(\eta)$ übergeht, so erhält man eine neue Transformation durch $A$, wenn man in $\psi(\xi)$ und $\Psi(\eta)$ die Vertauschungen macht}
\[\begin{aligned}
&\xi_1^\alpha \xi_2^\beta \xi_3^\gamma \quad \text{mit} \quad \frac{\partial^{\alpha + \beta + \gamma} \varphi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} \\
&\eta_1^\alpha \eta_2^\beta \eta_3^\gamma \quad \text{mit} \quad \frac{\partial^{\alpha + \beta + \gamma} \Phi}{\partial y_1^\alpha \partial y_2^\beta \partial y_3^\gamma},
\end{aligned}\]
\emph{wenn man also, wie man sich auch ausdrücken kann, in $\psi$ und $\Psi$ die Potenzen und Producte der Variablen $\xi, \eta$ durch die entsprechenden Ableitungen von $\varphi, \Phi$ nach den Variablen $x, y$ setzt.}

Aus der Compositionsregel der linearen Substitutionen ergiebt sich nun sofort der folgende Satz:

4. \emph{Durchläuft $A$ eine Gruppe $G$, so durchläuft die transponirte Substitution $A_1$ eine Gruppe $G_1$. Sind $A, B$ zwei Elemente aus $G$ und $A_1, B_1$ die entsprechenden Elemente aus $G_1$, so sind $AB$ und $B_1 A_1$ entsprechende Elemente. Die Gruppen $G$ und $G_1$ werden zu einander contragredient genannt.}

Die beiden Gruppen $G$ und $G_1$ sind aber nur dann isomorph auf einander bezogen, wenn man dem $A_1$ nicht das Element $A$, sondern das Element $A^{-1}$ entsprechen lässt; denn dann entspricht $A_1 B_1$ dem Elemente $A^{-1} B^{-1} = (BA)^{-1}$.

Die Invarianten der Gruppe $G_1$ heissen \emph{Contravarianten} der Gruppe $G$. Demnach sind auch die Invarianten von $G$ die Contravarianten von $G_1$.

Aus \Go{\Here-e-2-129-3}{(3)} ergiebt sich dann der folgende Satz:

5. \emph{Wenn man in einer Contravariante von $G$ die Potenzen und Producte der Variablen durch die entsprechenden Ableitungen einer Invariante ersetzt, so erhält man wieder eine Invariante von $G$}

\NFolio{2}{481}Und ebenso:

6. \emph{Wenn man in einer Invariante von $G$ die Potenzen und Producte der Variablen durch die entsprechenden Ableitungen einer Contravariante ersetzt, so ergiebt sich wieder eine Contravariante.}

\WSec{2}{130}{Lösung der Gleichung siebenten Grades mit der Gruppe $P_{168}$ durch das Formenproblem der Gruppe $G_{168}$.}{Lösung der Gleichung siebenten Grades mit der Gruppe P₁₆₈ durch das Formenproblem der Gruppe G₁₆₈.}
Die lineare Substitutionsgruppe $G_{168}$ hat die bemerkenswerthe Eigenschaft, dass sie mit sich selbst contragredient ist. Denn die erzeugenden Substitutionen $\tau$, $\omega$ von $G_{168}$ (\Go{\Here-s-2-115}{\S.\,115}) bleiben durch Transposition ungeändert, und wenn man also irgend eine Substitution der Gruppe transponirt, so erhält man eine Substitution, die gleichfalls in der Gruppe vorkommt.

Die Contravarianten von $G_{168}$ sind also (von der Bezeichnung der Variablen abgesehen) mit ihren Invarianten identisch.

Die in der Gruppe $G_{168}$ enthaltene Octaëdergruppe $G_{24}$, die aus den Substitutionen $\chi^\lambda\omega^\mu\Theta^\nu$ besteht, ist aber von ihrer contragredienten Gruppe verschieden; denn es ist z.\,B. nach \Go{\Here-e-2-72-17}{\S.\,72, (17)}
\[\Theta^3 = \omega\tau\omega\tau^6,\]
und die dazu transponirte Substitution
\[\Theta_1^3 = \tau^6\omega\tau\omega\]
lässt sich nach \Go{\Here-e-2-72-15}{\S.\,72, (15)} in die Form $\tau\chi^2\Theta^2$ bringen und ist also nicht in $G_{24}$ enthalten.

Es sei nun $\eta_0$ irgend eine zu der Gruppe $P_{24}$ gehörige Function der Grössen $\lambda_0,\Br  \lambda_1,\Br  \ldots,\Br  \lambda_6$ (\Go{\Here-s-2-128}{\S.\,128}), z.\,B. die Wurzel $\lambda_0$ selbst. Durch die cyklischen Permutationen $\tau^\nu$ gehe $\eta_0$ in $\eta_0, \eta_1, \ldots, \eta_6$ über. In den Resolventen
\Weq{}{1}{\tilde\omega_r = \sum\limits_{0,\,6}^{\nu} \varepsilon^{\nu r}\eta_\nu \qquad r = 1, 2, \ldots, 6}
ist dann ein System von Functionen gegeben, die sich durch die Permutationen von $P_{168}$ zwar linear, aber nicht ternär substituiren; da man ja die $\eta_\nu$ selbst linear durch die $\tilde\omega_r$ ausdrücken kann.

\NFolio{2}{482}Ein System von drei Functionen, die sich ternär substituiren, kann man auf folgende Weise bilden\footnote{F.\ Klein, „Ueber die Auflösung gewisser Gleichungen vom $7^{\text{ten}}$ und $8^{\text{ten}}$ Grade“. Mathem. Annalen, Bd.~XV (1879).}.

Wir führen zunächst ein System von Hülfsvariablen $x_1, x_2, x_3$ ein, die wir den Substitutionen der Gruppe $G_{168}$ unterwerfen, und daraus bilden wir die zur Gruppe $G_{24}$ gehörige Function $z_0$ mit ihren conjugirten $z_r$ [\Go{\Here-e-2-125-7}{\S.\,125, (7)}]:
\Weq{e-2-130-2}{2}{z_r = \varepsilon^{2r}x_1^2 + \varepsilon^{4r}x_2^2 + \varepsilon^r x_3^2 - \frac{1-\sqrt{-7}}{2}(\varepsilon^{-r}x_2x_3 + \varepsilon^{-2r}x_3x_1 + \varepsilon^{-4r}x_1x_2).}

Hierzu nehmen wir nun eine Function $\eta_0$ der Wurzeln $\lambda_r$ unserer Gleichung $7^{\text{ten}}$ Grades, die zu der Gruppe $P_{24}$ gehört, z.\,B. eine rationale Function von $\lambda_0$, und die conjugirten Werthe $\eta_0, \eta_1, \ldots, \eta_6$, und bilden die Summe
\Weq{}{3}{\psi = \eta_0 z_0 + \eta_1 z_1 + \eta_2 z_2 + \eta_3 z_3 + \eta_4 z_4 + \eta_5 z_5 + \eta_6 z_6,}
die eine quadratische Function der $x$ ist, deren Coëfficienten von den Wurzeln $\lambda_r$ abhängen.

\emph{Diese Function $\psi$ ändert sich nicht, wenn die Variablen $(x)$ einer Substitution der Gruppe $G_{168}$ und die Wurzeln $\lambda_r$ gleichzeitig der entsprechenden Permutation aus $P_{168}$ unterworfen werden.} Denn durch diese gleichzeitige Operation werden in der Summe \Go{\Here-e-2-130-2}{(2)} nur\Sic{2x301} die Summanden unter einander vertauscht, also die Summe selbst nicht geändert.

Wir können daher $\psi$ als \emph{simultane Invariante} der Gruppen $G_{168}$ und $P_{168}$ bezeichnen.

Ordnen wir die Function $\psi$ nach den Variablen $x_1, x_2, x_3$, so ergiebt sich
\Weq{e-2-130-4}{4}{\psi = p_1x_1^2 + p_2x_2^2 + p_3x_3^2 + 2q_1x_2x_3 + 2q_2x_3x_1 + 2q_3x_1x_2,}
worin zur Abkürzung
\Weq{e-2-130-5}{5}{\begin{aligned}
p_1 &= \sum\limits^{r} \varepsilon^{2r}\eta_r, & q_1 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-r}\eta_r\\
p_2 &= \sum\limits^{r} \varepsilon^{4r}\eta_r, & q_2 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-2r}\eta_r\\
p_3 &= \sum\limits^{r} \varepsilon^{r}\eta_r, & q_3 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-4r}\eta_r
\end{aligned}}
\NFolio{2}{483}gesetzt ist, so dass also die $p, q$ Functionen der Wurzeln $\lambda_r$ sind.

Nun wählen wir drei verschiedene Functionen $\eta_0$, die den bisher ausgesprochenen Bedingungen genügen, und bezeichnen sie mit $\eta_0, \eta_0', \eta_0''$.

Die aus diesen drei Functionen abgeleiteten Formen $\psi$ seien $\psi, \psi', \psi''$, und deren Coëfficienten \Go{\Here-e-2-130-5}{(5)} $p_i, q_i$; $p_i', q_i'$; $p_i'', q_i''$. Dann ist nicht nur jede der drei Functionen $\psi, \psi', \psi''$ eine simultane Invariante der Gruppen $P_{168}, G_{168}$, sondern auch ihre Functionaldeterminante (Bd.~I, \Go{\Here-s-1-59}{\S.\,59}):
\Weq{e-2-130-6}{6}{\Psi = \frac{1}{8}\begin{vmatrix} \dfrac{\partial\psi}{\partial x_1}, & \dfrac{\partial\psi}{\partial x_2}, & \dfrac{\partial\psi}{\partial x_3}\\[2mm] \dfrac{\partial\psi'}{\partial x_1}, & \dfrac{\partial\psi'}{\partial x_2}, & \dfrac{\partial\psi'}{\partial x_3}\\[2mm] \dfrac{\partial\psi''}{\partial x_1}, & \dfrac{\partial\psi''}{\partial x_2}, & \dfrac{\partial\psi''}{\partial x_3} \end{vmatrix}.}

Die Determinante $\Psi$ ist eine Form $3^{\text{ten}}$ Grades in den Variablen $x$, die nach der Bezeichnungsweise Bd.~I, \Go{\Here-e-1-15-4}{\S.\,15, (4)} den Ausdruck haben mag:
\Weq{e-2-130-7}{7}{\Psi = \sum A_{h,i,k}\, x_h x_i x_k.}

Die Coëfficienten $A_{h,i,k}$ sind dann Functionen der Wurzeln $\lambda_r$, die linear und homogen von jedem der drei Systeme $\eta_r, \eta_r', \eta_r''$ abhängen. Solche Functionen nennt man \emph{trilinear}.

Es bedeute nun $\xi_1, \xi_2, \xi_3$ ein System zu $(x)$ contragredienter Variablen, so dass die biquadratische Form
\Weq{e-2-130-8}{8}{f(\xi_1, \xi_2, \xi_3) = \xi_1^3\xi_3 + \xi_2^3\xi_1 + \xi_3^3\xi_2}
eine Contravariante von $G_{168}$ ist. Wenn wir nun in \Go{\Here-e-2-130-7}{(7)}
\[x_h x_i x_k \quad \text{durch} \quad \frac{1}{6}\frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k}\]
ersetzen, so erhalten wir eine lineare Form
\Weq{e-2-130-9}{9}{L = \frac{1}{6}\sum A_{h,i,k}\,\frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k} = X_1\xi_1 + X_2\xi_2 + X_3\xi_3,}
in der die $X_1, X_2, X_3$ Functionen von $\lambda_r$ sind, und $L$ bleibt nach dem Satze \Go{\Here-s-2-129}{\S.\,129}, 3. ungeändert, wenn die Wurzeln $\lambda_r$ durch irgend einer Permutation\Sic{2x302} $\pi$ der Gruppe $P_{168}$ und gleichzeitig die Variablen $(\xi)$ mit den Variablen $(x)$ durch die entsprechende Substitution contragredient transformirt werden.

\NFolio{2}{484}Geht nämlich durch $\pi$ der Coëfficient $A_{h,i,k}$ in $A_{h,i,k}'$ über, so ist vermittelst der Transformation $(y) = A(x)$:
\[\sum A_{h,i,k}' \, y_h y_i y_k = \sum A_{h,i,k} \, x_h x_i x_k,\]
und vermittelst der Substitution $\xi = A_1(\eta)$ besteht die Identität $f(\xi_1, \xi_2, \xi_3) = f(\eta_1, \eta_2, \eta_3)$. Folglich ergiebt sich nach dem Satze \Go{\Here-s-2-129}{\S.\,129}, 3.:
\[\sum A_{h,i,k}' \, \frac{\partial^3 f}{\partial\eta_h\partial\eta_i\partial\eta_k} = \sum A_{h,i,k} \, \frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k}.\]

Bedeutet also $\pi$ irgend eine Permutation der Gruppe $P_{168}$, durch die $X_1, X_2, X_3$ in $Y_1, Y_2, Y_3$ übergeht\Sic{2x303}, und
\[A = \begin{pmatrix} a_1, & b_1, & c_1\\ a_2, & b_2, & c_2\\ a_3, & b_3, & c_3 \end{pmatrix}\]
die entsprechende Substitution aus der Gruppe $G_{168}$, so haben wir zu setzen:
\[\begin{aligned}
\xi_1 &= a_1\eta_1 + a_2\eta_2 + a_3\eta_3\\
\xi_2 &= b_1\eta_1 + b_2\eta_2 + b_3\eta_3\\
\xi_3 &= c_1\eta_1 + c_2\eta_2 + c_3\eta_3,
\end{aligned}\]
und die Invarianteneigenschaft von $L$ giebt die Relation
\Weq{}{10}{Y_1\eta_1 + Y_2\eta_2 + Y_3\eta_3 = X_1\xi_1 + X_2\xi_2 + X_3\xi_3,}
oder entwickelt
\Weq{}{11}{\begin{aligned} Y_1 &= a_1X_1 + b_1X_2 + c_1X_3\\ Y_2 &= a_2X_1 + b_2X_2 + c_2X_3\\ Y_3 &= a_3X_1 + b_3X_2 + c_3X_3, \end{aligned}}
d.\,h. die Permutation $\pi$, auf die Functionen $X_1, X_2, X_3$ angewandt, hat denselben Erfolg, wie die lineare Substitution $A(X_1, X_2, X_3)$, und demnach sind die $X_1, X_2, X_3$ solche Functionen, wie sie unser Problem verlangt (Schluss des \Go{\Here-s-2-128}{\S.\,128}).

\WSec{2}{131}{Möglichkeit der Bestimmung der Functionen $X_1, X_2, X_3$.}{Möglichkeit der Bestimmung der Functionen X₁, X₂, X₃.}
Um die Zurückführung der Gleichung $7^{\text{ten}}$ Grades mit der Gruppe $P_{168}$ auf das Formenproblem der Gruppe $G_{168}$ vollständig sicher zu stellen, bleibt noch Eines übrig:

\NFolio{2}{485}Es handelt sich nämlich noch um den Nachweis, dass man über $\eta_0, \eta_0', \eta_0''$ (\Go{\Here-s-2-130}{\S.\,130}) so verfügen kann, dass die Functionen $X_1, X_2, X_3$ nicht identisch verschwinden. Dazu müssen wir die Bildungsweise der Grössen $X$ etwas genauer betrachten.

Setzen wir in \Go{\Here-e-2-130-9}{(9)} zufolge \Go{\Here-e-2-130-8}{(8) (\S.\,130}):
\[\frac{\partial^3 f}{\partial \xi_1^3} = 6\,\xi_3, \quad \frac{\partial^3 f}{\partial \xi_1^2 \xi_2} = 0, \quad \frac{\partial^3 f}{\partial \xi_1^2 \partial \xi_3} = 6\,\xi_1, \quad \frac{\partial^3 f}{\partial \xi_1 \partial \xi_2 \partial \xi_3} = 0, \dots,
\Sic{2x304}\]
so ergiebt sich
\Weq{e-2-131-1}{1}{\begin{aligned}
X_1 &= A_{2,2,2} + 3\,A_{1,1,3}, \quad X_2 = A_{3,3,3} + 3\,A_{2,2,1}, \\
X_3 &= A_{1,1,1} + 3\,A_{3,3,2}.
\end{aligned}}

Nun ist aber ferner nach \Go{\Here-e-2-130-4}{(4)} und \Go{\Here-e-2-130-6}{(6) (\S.\,130}):
\Weq{}{2}{\Psi =
\begin{vmatrix}
p_1 x_1 + q_3 x_2 + q_2 x_3, & q_3 x_1 + p_2 x_2 + q_1 x_3, & q_2 x_1 + q_1 x_2 + p_3 x_3 \\
p_1' x_1 + q_3' x_2 + q_2' x_3, & q_3' x_1 + p_2' x_2 + q_1' x_3, & q_2' x_1 + q_1' x_2 + p_3' x_3 \\
p_1'' x_1 + q_3'' x_2 + q_2'' x_3, & q_3'' x_1 + p_2'' x_2 + q_1'' x_3, & q_2'' x_1 + q_1'' x_2 + p_3'' x_3
\end{vmatrix}.}

Dies lässt sich leicht nach Potenzen und Producten der $x$ ordnen, und wenn wir also die Bezeichnung gebrauchen
\[(p_1, q_3, q_2) =
\begin{vmatrix}
p_1, & q_3, & q_2 \\
p_1', & q_3', & q_2' \\
p_1'', & q_3'', & q_2''
\end{vmatrix} \cdots,\]
so erhält man
\[\begin{aligned}
A_{1,1,1} &= (p_1, q_3, q_2), & 3\,A_{3,3,2} &= (q_3, q_1, p_3) + (q_2, p_2, p_3) \\
A_{2,2,2} &= (q_3, p_2, q_1), & 3\,A_{1,1,3} &= (p_1, q_1, q_2) + (p_1, q_3, p_3) \\
A_{3,3,3} &= (q_2, q_1, p_3), & 3\,A_{2,2,1} &= (q_3, p_2, q_2) + (p_1, p_2, q_1),
\end{aligned}\]
und daraus nach \Go{\Here-e-2-131-1}{(1)}
\Weq{e-2-131-3}{3}{\begin{aligned}
X_1 &= (q_3, p_2, q_1) + (p_1, q_1, q_2) + (p_1, q_3, p_3) \\
X_2 &= (q_2, q_1, p_3) + (q_3, p_2, q_2) + (p_1, p_2, q_1) \\
X_3 &= (p_1, q_3, q_2) + (q_3, q_1, p_3) + (q_2, p_2, p_3).
\end{aligned}}

Diese Functionen $X_1, X_2, X_3$ sind, wie aus dem oben Bemerkten folgt [\Go{\Here-e-2-130-5}{\S.\,130, (5)}], trilineare Formen der drei Variablenreihen $\eta_r, \eta_r', \eta_r''$, deren Coëfficienten rational durch die siebente Einheitswurzel $\varepsilon$ ausgedrückt werden können. Die Coëfficienten dieser Formen sind aber gewiss nicht alle gleich Null. Denn nach \Go{\Here-e-2-131-3}{(3)} kann man die Grössen $p, q$ so annehmen, dass $X_1, X_2, X_3$ nicht gleich Null werden, und die 21 Grössen $\eta_r, \eta_r', \eta_r''$ lassen sich aus \Go{\Here-e-2-130-5}{\S.\,130, (5)} so bestimmen, dass die 18 Grössen $p, q$ (und ausserdem die drei Summen $\sum \eta_r$) beliebig vorgeschriebene Werthe
\NFolio{2}{486}bekommen. Machen wir dann für die sieben Variablen $\eta_r$ die Substitution
\Weq{}{4}{\eta_r = a_0 + a_1 \lambda_r + a_2 \lambda_r^2 + a_3 \lambda_r^3 + a_4 \lambda_r^4 + a_5 \lambda_r^5 + a_6 \lambda_r^6,}
deren Determinante als das Product aller Differenzen $\lambda_i - \lambda_k$ von Null verschieden ist, und substituiren entsprechend
\Weq{e-2-131-5}{5}{\eta_r = \sum\limits_{0,\,6}^{s} a_s \lambda_r^s, \quad \eta_r' = \sum\limits_{0,\,6}^{s} a_s' \lambda_r^s, \quad \eta_r'' = \sum\limits_{0,\,6}^{s} a_s'' \lambda_r^s,}
so geht dadurch $X_1$ in eine trilineare Form der drei Variablenreihen $a_s, a_s', a_s''$ über, die nicht identisch verschwinden kann, weil ja auch umgekehrt die $a_s, a_s', a_s''$ durch die $\eta_r, \eta_r', \eta_r''$ linear ausdrückbar sind. Nun kann man für die Variablen $a_s, a_s', a_s''$ solche rationale Zahlenwerthe annehmen (Bd.~I, \Go{\Here-s-1-143}{\S.\,143}), dass die Functionen $X_1, X_2, X_3$ von Null verschiedene Werthe annehmen, und dann stellt \Go{\Here-e-2-131-5}{(5)} eine geeignete Annahme für die Functionen $\eta_r, \eta_r', \eta_r''$ dar\footnote{Vergl. über die hiermit erledigte Frage: Burckhardt, „Ueber einen fundamentalen Satz der Lehre von den endlichen Gruppen linearer Substitutionen“. Mathem. Annalen, Bd.~42 (1892).}.

\UnitStart{c-2-16}{2}{Abschnitt 16. Zahlen und Functionale eines algebraischen Körpers.}{Band II, Abschnitt 16}
\NextFolio{2}{487}\BookHead{Viertes Buch.}{Algebraische Zahlen.}
\NextFolio{2}{489}\ChapterHead{Sechzehnter Abschnitt.}{Zahlen und Functionale eines algebraischen Körpers.}
\WSec{2}{132}{Definition der algebraischen Zahlen.}{Definition der algebraischen Zahlen.}
Eine algebraische Gleichung
\[F(x) = x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0,\]
deren Coëfficienten $a_1, a_2, \ldots, a_n$ rationale Zahlen sind, nennen wir der Kürze wegen eine rationale Gleichung. Sie hat, wie wir in früheren Abschnitten nachgewiesen haben, immer $n$ oder weniger, aber immer wenigstens eine Wurzel. Wie man jeder dieser Wurzeln durch rationale Zahlen, etwa durch Decimalbrüche oder durch Kettenbrüche, nöthigenfalls mit Zuziehung der imaginären Einheit $i = \sqrt{-1}$ bis auf jeden beliebigen Grad nahe kommen kann, d.\,h. wie man die Werthe der Wurzeln annähernd berechnen kann, ist im zweiten Buche des ersten Bandes gezeigt.

In den folgenden Betrachtungen soll es sich nun nicht um diese numerischen Werthe handeln, sondern um die arithmetischen Gesetze, denen diese Zahlen unterworfen sind, die sich aus der Definition selbst und nicht aus den numerischen Werthen ableiten lassen. Wir stellen also jetzt folgende Definition an die Spitze:

\emph{Eine Zahl $\Theta$, die einer rationalen Gleichung}
\Weq{}{1}{F(\Theta) = 0}
\emph{genügt, heisst eine algebraische Zahl.}

Jede algebraische Gleichung mit rationalen Coëfficienten liefert uns solche algebraische Zahlen, die sich also in beliebiger Menge angeben lassen. Die Frage, ob es auch nicht algebraische Zahlen giebt, wird uns später beschäftigen.

\NFolio{2}{490}Eine algebraische Zahl genügt nicht nur einer, sondern unendlich vielen rationalen Gleichungen; denn multiplicirt man zwei beliebige Functionen von der Form $F(x)$ mit einander, so erhält man eine Function derselben Form, die für $x = \Theta$ verschwindet, wenn einer der Factoren diese Eigenschaft hat.

Unter allen rationalen Gleichungen, denen eine algebraische Zahl genügt, ist eine von möglichst niedrigem Grade, $f(\Theta) = 0$, wenn $f(x)$ die Form hat:
\Weq{e-2-132-2}{2}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n,}
und es kann auch nur eine solche Gleichung geben, wenn wir, wie bisher immer, den Coëfficienten der höchsten Potenz von $x$ gleich 1 annehmen.

Denn sind $f(x), f_1(x)$ zwei Functionen von der Form \Go{\Here-e-2-132-2}{(2)} von gleichem Grade $n$, so ist $f(x) - f_1(x)$ von niedrigerem als dem $n^{\text{ten}}$ Grade, und wenn sowohl $f(\Theta)$ als $f_1(\Theta)$ verschwindet, so verschwindet auch $f(\Theta) - f_1(\Theta)$; wenn also diese Differenz nicht identisch verschwindet, so genügt $\Theta$ einer Gleichung von niedrigerem als dem $n^{\text{ten}}$ Grade, was gegen die Voraussetzung ist.

\emph{Die Function $f(x)$ ist im Körper der rationalen Zahlen irreducibel.}

Denn zerfällt $f(x)$ in zwei rationale Factoren $f_1(x)$ und $f_2(x)$, von denen jeder von niedrigerem Grade ist als $f(x)$, so genügt $\Theta$ einer der beiden Gleichungen $f_1(\Theta) = 0$, $f_2(\Theta) = 0$, was unserer Voraussetzung widerspricht.

\emph{Ist $n$ der Grad der rationalen Gleichung niedrigsten Grades, der die Zahl $\Theta$ genügt, so nennen wir $\Theta$ eine algebraische Zahl $n^{\text{ten}}$ Grades.}

\WSec{2}{133}{Ganze algebraische Zahlen.}{Ganze algebraische Zahlen.}
\emph{Eine algebraische Zahl $\Theta$ wird eine \Example{50}ganze algebraische Zahl genannt, wenn sie einer rationalen Gleichung}
\Weq{e-2-133-1}{1}{\Theta^m + A_1 \Theta^{m-1} + \cdots + A_{m-1} \Theta + A_m = 0}
\NFolio{2}{491}\emph{genügt, deren Coëfficienten $A_1, A_2, \ldots, A_m$ ganze Zahlen sind.}

Wir bemerken, dass es nach dieser Definition ausreicht, um eine algebraische Zahl $\Theta$ als ganz zu charakterisiren, wenn unter den unendlich vielen Gleichungen der Form \Go{\Here-e-2-133-1}{(1)}, denen $\Theta$ genügt, \emph{eine} ist, deren Coëfficienten ganze Zahlen sind.

Die ganzen algebraischen Zahlen umfassen als speciellen Fall die gewöhnlichen ganzen Zahlen, die wir zur Unterscheidung \emph{ganze rationale Zahlen} nennen. Die positiven ganzen rationalen Zahlen nennen wir auch, einem verbreiteten Sprachgebrauch folgend, \emph{natürliche Zahlen}.

Unter ganzen Zahlen schlechtweg verstehen wir dann ganze algebraische, rationale und irrationale Zahlen.

1. \emph{Eine ganze algebraische Zahl, die zugleich rational ist, ist nothwendig eine ganze rationale Zahl.}

Nehmen wir nämlich an, es sei $\Theta = P:Q$ ein rationaler Bruch, und $P, Q$ ganze rationale Zahlen ohne gemeinsamen Theiler, etwa $Q$ positiv, so ergiebt sich aus \Go{\Here-e-2-133-1}{(1)}
\[P^m + A_1 P^{m-1} Q + A_2 P^{m-2} Q^2 + \cdots + A_m Q^m = 0,\]
und daraus ist zu ersehen, dass jeder Primtheiler von $Q$ in $P$ enthalten sein müsste. Es muss also $Q = 1$ sein, und $\Theta = P$ ist eine ganze rationale Zahl.

2. \emph{Summe, Differenz und Product zweier ganzer Zahlen sind wieder ganze Zahlen.}

Um diesen Hauptsatz zu beweisen, nehmen wir an, es seien $\alpha, \beta$ zwei ganze Zahlen, die den Gleichungen
\Weq{e-2-133-2}{2}{\begin{array}{l}
\alpha^\mu + a_1 \alpha^{\mu-1} + \cdots + a_{\mu-1} \alpha + a_\mu = 0 \\
\beta^\nu + b_1 \beta^{\nu-1} + \cdots + b_{\nu-1} \beta + b_\nu = 0
\end{array}}
genügen, und machen eine der drei Annahmen
\[\omega = \alpha + \beta, \ \alpha - \beta, \ \alpha \beta.\]

Dann setzen wir $\mu \nu = m$ und bezeichnen die $m$ Grössen
\[\alpha^r \beta^s \quad \begin{array}{l} r = 0, 1, \ldots, \mu - 1 \\ s = 0, 1, \ldots, \nu - 1 \end{array}\]
in irgend einer Reihenfolge mit $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$.

\NFolio{2}{492}Dann können die Producte $\omega \omega_1,\Br  \omega \omega_2,\Br  \ldots,\Br  \omega \omega_m$ mit Hülfe der Gleichungen \Go{\Here-e-2-133-2}{(2)} in die Form gesetzt werden
\[\omega \omega_r = c_{r,1} \omega_1 + c_{r,2} \omega_2 + \cdots + c_{r,m} \omega_m \quad r = 1, 2, \ldots, m,\]
worin die Coëfficienten $c_{s,r}$ ganze rationale Zahlen sind. Wenn man aus diesen Gleichungen aber die $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ eliminirt, so folgt
\[\begin{vmatrix}
c_{1,1} - \omega, & c_{1,2}, & \ldots, & c_{1,m} \\
c_{2,1}, & c_{2,2} - \omega, & \ldots, & c_{2,m} \\
\cdots & \cdots & \cdots & \cdots \\
c_{m,1}, & c_{m,2}, & \ldots, & c_{m,m} - \omega
\end{vmatrix}
= 0,\]
was entwickelt die Form enthält\Sic{2x305}
\[\omega^m + C_1 \omega^{m-1} + \cdots + C_m = 0,\]
worin die $C_1, C_2, \ldots, C_m$ gleichfalls ganze rationale Zahlen sind. Dies aber zeigt, dass $\omega$ eine ganze Zahl ist, wie bewiesen werden sollte.

3. \emph{Ist $f(x)$ eine im Körper der rationalen Zahlen irreducible Function, und ist eine Wurzel $\Theta$ von $f(x) = 0$ eine ganze Zahl, so sind alle Wurzeln von $f(x)$ ganze Zahlen.}

Denn wenn eine rationale Function $F(x)$ für $x = \alpha$ verschwindet, so ist $F(x)$ durch $f(x)$ theilbar, und alle Wurzeln von $f(x)$ sind zugleich Wurzeln von $F(x)$ (Bd.~I, \Go{\Here-s-1-141}{\S.\,141}). Wenn nun $\alpha$ eine ganze Zahl ist, so giebt es eine Function
\[F(x) = x^m + A_1 x^{m-1} + \cdots + A_m\]
mit ganzzahligen Coëfficienten $A_1, \ldots, A_m$, die für $x = \alpha$ verschwindet, und $F(x)$ verschwindet also auch für alle anderen Wurzeln von $f(x)$, die sonach alle ganze Zahlen sind.

Ist
\[f(x) = x^n + a_1 x^{n-1} + \cdots + a_n,\]
so sind die $a_1, a_2, \ldots, a_n$ durch Multiplication und Addition aus den Wurzeln von $f(x)$ zusammengesetzt und sind also nach 2. ganze rationale Zahlen. Daraus folgt:

4. \emph{Ist $\Theta$ eine ganze algebraische Zahl, so hat die Gleichung niedrigsten Grades $f(\Theta) = 0$ [\Go{\Here-e-2-132-2}{\S.\,132, (2)}] ganzzahlige Coëfficienten.}

\NFolio{2}{493}Wir beweisen noch den Satz:

5. \emph{Jede algebraische Zahl $\Theta$ lässt sich durch Multiplication mit
einer natürlichen Zahl in eine ganze algebraische Zahl verwandeln.}

Denn ist
\[\Theta^m + A_1 \Theta^{m-1} + \cdots + A_m = 0,\]
und sind $A_1, \ldots, A_m$ rationale Zahlen mit dem gemeinsamen Nenner $a$, so
erhält man durch Multiplication mit $a^m$:
\[(a\Theta)^m + A_1 a (a\Theta)^{m-1} + A_2 a^2 (a\Theta)^{m-2} + \cdots + A_m a^m = 0,\]
woraus hervorgeht, dass $a\Theta$ eine \emph{ganze Zahl} ist.

\WSec{2}{134}{Algebraische Körper.}{Algebraische Körper.}
Im dreizehnten Abschnitte des ersten Bandes haben wir gesehen, wie man aus
jeder Wurzel $\Theta$ einer in irgend einem Körper $\Omega$ irreduciblen
Gleichung $n^{\text{ten}}$ Grades $f(\Theta) = 0$ einen algebraischen
Körper $\Omega(\Theta)$ über $\Omega$ ableitet. Die aus den $n$ Wurzeln
dieser Gleichung abgeleiteten $n$ Körper, die auch zum Theil oder alle
identisch sein können, haben wir \emph{conjugirte Körper} genannt.

Bezeichnen wir mit $R$ den Körper der rationalen Zahlen, so giebt also nach
unserer Definition jede algebraische Zahl $n^{\text{ten}}$ Grades, $\Theta$,
Anlass zu einem algebraischen Körper $R(\Theta)$ über $R$, den wir von
jetzt an kurz einen algebraischen Zahlkörper $n^{\text{ten}}$
Grades nennen. Wir haben auch schon früher nachgewiesen (Bd.~I,
\Go{\Here-s-1-143}{\S.\,143}), dass man immer einen \emph{algebraischen Zahlkörper bestimmen kann,
der eine endliche Anzahl beliebig gegebener algebraischer Zahlen enthält.}

Dieser Satz wird an dieser Stelle hervorgehoben, um darauf hinzuweisen, dass
die Allgemeinheit einer Betrachtung über irgend eine endliche Anzahl
algebraischer Zahlen dadurch nicht beeinträchtigt wird, dass man diese
Zahlen alle in \emph{einem} algebraischen Zahlkörper gelegen voraussetzt.

Jede Zahl $\omega$ eines solchen Körpers kann als ganze Function
$\varphi(\Theta)$ von $\Theta$ mit rationalen Coëfficienten dargestellt
werden, und jeder Zahl $\omega$ entspricht in jedem der $n$ conjugirten
Körper eine bestimmte Zahl. Diese \emph{conjugirten Zahlen} können zum Theil
einander gleich sein, und wir haben danach primitive und
\NFolio{2}{494}imprimitive Zahlen des Körpers unterschieden. Eine symmetrische Function
der conjugirten Zahlen ist eine rationale Zahl. Unter diesen symmetrischen
Functionen sind zwei von besonderer Wichtigkeit, die Summe und das Product,
von denen die erste die \emph{Spur}, die zweite die \emph{Norm} von
$\omega$ genannt wird. Man bezeichnet diese beiden Zahlen durch $S(\omega)$
und $N(\omega)$.

Hierbei werden, wenn unter den conjugirten Zahlen dieselben Zahlen mehrfach
vorkommen, diese gleichen Zahlen so oft in die Summe oder das Product
aufgenommen, als der Grad ihrer Häufigkeit angiebt.

Da sich in jedem solchen Zahlkörper die vier fundamentalen
Rechenoperationen ebenso wie im Körper der rationalen Zahlen ausführen
lassen, so kann man auch die Frage aufwerfen, inwieweit sich die aus der
Theorie der rationalen Zahlen bekannten arithmetischen Grundgesetze in einem
beliebigen algebraischen Zahlkörper bewähren. Es handelt sich hierbei in
erster Linie um die Zerlegung der ganzen Zahlen in ihre \emph{Primfactoren}.

Da diese Zerlegung mit den Zahlen des algebraischen Körpers selbst im
Allgemeinen \emph{nicht} gelingt, so ist eine Erweiterung des
Rechenmateriales nöthig, um die einfachen Gesetze wieder herzustellen, und
eine solche Erweiterung ist in verschiedenem Sinne möglich. Es müssen
sich aber diese verschiedenen Erweiterungen auf einander zurückführen,
oder, genauer gesagt, in eine eindeutige Beziehung zu einander setzen
lassen.

Kummer hat zuerst für die aus Einheitswurzeln gebildeten
algebraischen Zahlen (die Kreistheilungszahlen) das grosse Problem durch die
Schöpfung der \emph{idealen Zahlen}\footnote{Kummer, Theorie der idealen
Primfactoren der complexen Zahlen etc. Crelle's Journal, Bd.~35, 1846,
Bd.~40, 1850. Abhandlungen der Berliner Akademie 1856. Sur la théorie des
nombres complexes composés de racines de l'unité et de nombres entiers.
Liouville's Journal, Bd.~16, 1851.} gelöst. Eine
andere ganz allgemeine, keiner Ausnahme unterworfene Lösung hat die
Aufgabe durch Dedekind gefunden, der als die einfachsten Elemente
der Rechnung die von ihm so genannten \Example{69}\emph{Ideale}\footnote{Dedekind, in dem letzten Supplement
der 2., 3. und 4. Auflage von Dirichlet's Vorlesungen über
Zahlentheorie (Braunschweig 1871, 1879, 1894). Zu vergleichen ist auch: Sur
la théorie des nombres entiers algébriques im Bulletin von
Darboux und Hoüel (1\textsuperscript{re} sér. XI,
1877). Ueber den Zusammenhang zwischen der Theorie der Ideale und der
höheren Congruenzen (Abhandlungen der Ges. der Wissensch. in Göttingen,
Bd.~23,
1878). Ueber die Discriminanten endlicher Körper (ebend.,
Bd.~29, 1882). Ueber die Anzahl der Ideal-Classen in den verschiedenen
Ordnungen eines endlichen Körpers (Braunschweig 1877). Festschrift zur
Säcularfeier des Geburtstages von Gauss. „Zur Theorie der
Ideale“ und „Ueber die Begründung der Idealtheorie“.
Nachrichten d. Ges. d. Wissensch. in Göttingen 1894, 1895. Hierher
gehören auch die Abhandlungen von Hilbert, „Ueber die
Zerlegung der Ideale etc.“, Mathem. Annalen, Bd.~44, 1893. „Grundzüge einer Theorie der Galois'schen Zahlkörper“, Göttinger
Nachrichten 1894. Hurwitz, „Zur Theorie der Ideale“.
„Ueber einen Fundamentalsatz etc.“, Göttinger Nachrichten 1894,
1895.}
\NFolio{2}{495}betrachtet. Einen davon verschiedenen Weg hat
Kronecker\footnote{Kronecker, Grundzüge einer
arithmetischen Theorie der algebraischen Grössen. Festschrift zu Kummer's 50jährigem Doctor-Jubiläum. Berlin 1882. (Auch in
Bd.~92 von Crelle's Journal.) Zu erwähnen sind hier noch die Arbeiten von
Hensel in den Bänden 101, 103, 105, 111, 113 des Crelle'schen
Journals.} eingeschlagen.

Die Theorie von Dedekind ist von ihrem Begründer umfassend und
in stets wachsender Einfachheit und Vollkommenheit dargestellt in dem
letzten Supplement der drei neuesten Auflagen von Dirichlet's Vorlesungen über Zahlentheorie.

Die Theorie von Kronecker ist erst im Jahre 1882 durch die
Festschrift zu Kummer's Jubiläum dem weiteren Kreise der
Mathematiker bekannt geworden, und ist auch jetzt noch nicht ganz leicht
zugänglich\footnote{Vgl. die Vorrede zur 4. Auflage von Dirichlet-Dedekind's Vorlesungen über Zahlentheorie.}.

Bezüglich der Dedekind'schen Theorie können wir also den
Leser, der tiefer in diesen interessanten Gegenstand einzudringen
wünscht, auf die genannten Werke verweisen. Dagegen soll hier der Versuch
gemacht werden, den Zusammenhang zwischen den verschiedenen Theorieen
herzustellen und auf Grund der Kronecker'schen Voraussetzungen
und Hülfsmittel so viel daraus zu entwickeln, als für die folgenden
algebraischen Anwendungen nothwendig ist.

\WSec{2}{135}{Ganze Functionen in einem algebraischen Körper.}{Ganze Functionen in einem algebraischen Körper.}
Schon im ersten Bande haben wir mehrfach Gelegenheit gehabt, ganze
Functionen einer beliebigen Anzahl von unabhängigen Veränderlichen
einzuführen, und haben auch (in \Go{\Here-s-2-141}{\S.\,141} f.)
\NFolio{2}{496}den Fall erörtert, dass die Coëfficienten einem bestimmten Körper
$\Omega$ angehören. Wir machen jetzt die Annahme, dass dieser Körper
$\Omega$ ein \emph{algebraischer Zahlkörper} sei, und betrachten also
Ausdrücke $\varphi(x, y, z, \ldots)$, die als eine Summe von Gliedern der
Form
\[\alpha x^r y^s z^t \ldots\]
dargestellt sind, worin die Exponenten $r, s, t, \ldots$ positive oder
wenigstens nicht negative ganze Zahlen sind, während die Coëfficienten
$\alpha$ Zahlen in $\Omega$ bedeuten. Einen solchen Ausdruck
\Weq{e-2-135-1}{1}{\varphi(x, y, z, \ldots) = \sum \alpha x^r y^s z^t \ldots}
nennen wir eine \emph{ganze Function in $\Omega$}. Wir nehmen den
Ausdruck immer so geordnet und zusammengefasst an, dass dieselbe
Combination der Exponenten $r, s, t, \ldots$ nicht zweimal darin vorkommt,
und nennen zwei solche Ausdrücke nur dann einander gleich, wenn sie
dieselben Producte $x^r y^s z^t \ldots$, mit denselben Coëfficienten
behaftet, enthalten. \emph{Eine ganze Function wird dann und nur dann gleich Null
gesetzt, wenn alle ihre Coëfficienten Null sind.}

Mehrere ganze Functionen geben durch Addition, Subtraction und
Multiplication immer wieder ganze Functionen. Nach Bd.~I, \Go{\Here-s-1-143}{\S.\,143}, I. kann
man für die Variablen $x, y, z, \ldots$ solche rationale Zahlwerthe
setzen, dass eine oder eine beliebige Anzahl von gegebenen von Null
verschiedenen ganzen Functionen in $\Omega$ nicht verschwindende Zahlwerthe
(in $\Omega$) erhalten. Daraus ergiebt sich, \emph{dass ein Product mehrerer
ganzer Functionen nur dann verschwindet, wenn einer seiner Factoren
verschwindet.}

Die Summe $r + s + t + \cdots$ der Exponenten in einem Gliede des Ausdrucks
\Go{\Here-e-2-135-1}{(1)} heisst der \emph{Grad dieses Gliedes}, und der grösste Werth, den
der Grad eines Gliedes mit nicht verschwindendem Coëfficienten in $\varphi$
annimmt, heisst der \emph{Grad der Function $\varphi$}.

Der Grad eines Productes aus zweien oder mehreren ganzen Functionen ist
gleich der Summe der Grade der einzelnen Factoren.

Denn fasst man in jedem der Factoren die Summe der Glieder höchsten
Grades zu einer homogenen Function zusammen, so erhält man die Glieder
höchsten Grades des Productes, wenn man alle diese homogenen Functionen
mit einander multiplicirt.
\NFolio{2}{497}Das Product dieser homogenen Functionen kann nach dem oben Bewiesenen nicht verschwinden, wenn keiner der Factoren verschwindet, und sein Grad ist gleich der Summe der Grade der einzelnen Factoren.

Die \emph{Zahlen} des Körpers $\Omega$ sind unter den Functionen mit enthalten. Man erhält sie, wenn man entweder den Grad oder die Anzahl der Variablen auf Null heruntersinken lässt.

Ueber die ganzen Functionen in $\Omega$ haben wir im ersten Bande mehrere wichtige Sätze abgeleitet, von denen wir hier den Satz \Go{\Here-s-2-141}{\S.\,141}, IV hervorheben:

1. \emph{Unter den ganzen Functionen in $\Omega$ müssen reducible und irreducible unterschieden werden, von denen die ersten als Product aus mehreren ganzen Functionen in $\Omega$ darstellbar sind, die anderen nicht. Die reduciblen Functionen $\varphi$ lassen sich in eine endliche Anzahl von irreduciblen Factoren zerlegen, die selbst ganze Functionen in $\Omega$ sind, und die irreduciblen Factoren von $\varphi$ sind, von constanten Factoren, d.\,h. Zahlen in $\Omega$, abgesehen, eindeutig durch $\varphi$ selbst bestimmt.}

Als specielle Fälle sind unter den ganzen Functionen in $\Omega$ auch die \emph{ganzen Functionen im Körper der rationalen Zahlen} $R$ enthalten:
\Weq{e-2-135-2}{2}{\Phi(x,y,z,\ldots) = \sum a\,x^r y^s z^t \ldots,}
worin die Coëfficienten $a$ rationale Zahlen sind.

Wenn diese Coëfficienten \emph{ganze Zahlen ohne gemeinsamen Theiler} sind, so heisst diese Function eine \emph{ursprüngliche} oder \emph{primitive}, von denen wir im Bd.~I, \Go{\Here-s-1-2}{\S.\,2} den Satz nachgewiesen haben:

2. \emph{Das Product von zwei primitiven Functionen ist wieder eine primitive Function.}

Wenn die Coëfficienten der Function \Go{\Here-e-2-135-2}{(2)}, die wir für den Augenblick mit
\[a_0, a_1, a_2, \ldots\]
bezeichnen wollen, ganze Zahlen mit dem grössten gemeinschaftlichen Theiler $m$ sind, so ist, wenn $m>1$ ist, $\Phi$ eine imprimitive ganze ganzzahlige \emph{Function vom Theiler} $m$,
und der \emph{Theiler einer primitiven Function} ist $= 1$.

\NFolio{2}{498}Setzen wir
\Weq{}{3}{a_0 = m\,e_0,\quad a_1 = m\,e_1,\quad a_2 = m\,e_2 \ldots,}
so sind die $e_0, e_1, e_2, \ldots$ ganze Zahlen ohne gemeinsamen Theiler;
\Weq{}{4}{E(x,y,z,\ldots) = \sum e\,x^r y^s z^t \ldots}
ist eine primitive Function und es wird
\[\Phi = m\,E.\]

Diese Functionen $\Phi$ haben wir im \Go{\Here-s-1-2}{\S.\,2} des ersten Bandes betrachtet und haben dort von ihnen den Satz bewiesen:

3. \emph{Der Theiler eines Productes von zwei oder mehr ganzen Functionen $\Phi$ ist gleich dem Product der Theiler der einzelnen Factoren.}

Die ganzen Functionen in $\Omega$ hängen ausser von den Variablen von einer algebraischen Zahl $\Theta$ ab, enthalten aber sonst nur rationale Zahlencoëfficienten. Bezeichnen wir eine solche Function mit $\varphi(\Theta, x, y, z, \ldots)$, so erhalten wir die \emph{conjugirten Functionen} $\varphi,\Br  \varphi_1,\Br  \varphi_2,\Br  \ldots$ oder
\Weq{}{5}{\varphi(\Theta,x,y,z,\ldots),\quad \varphi(\Theta_1,x,y,z,\ldots),\quad \varphi(\Theta_2,x,y,z,\ldots),\ \ldots}
wenn wir für $\Theta$ die sämmtlichen Wurzeln der irreduciblen Gleichung $f(x)=0$ [\Go{\Here-e-2-132-2}{\S.\,132, (2)}] einsetzen. Diese conjugirten Functionen können auch zum Theil einander gleich sein.

Sie sind alle einander gleich, wenn $\varphi$ eine Function in $R$ ist, und es ist umgekehrt $\varphi$ eine Function in $R$, wenn die conjugirten Functionen alle einander gleich sind; denn es ist dann, wenn wir unter $S(\varphi)$ die Summe der conjugirten Functionen (die Spur) verstehen,
\[n\varphi = S(\varphi),\]
und $S(\varphi)$ ist eine ganze Function, deren Coëfficienten symmetrische Functionen der $n$ Wurzeln $\Theta$, d.\,h. rationale Zahlen, sind.

Zu den ganzen Functionen in $R$ gehört auch die \emph{Norm von} $\varphi$, d.\,h. das Product
\Weq{}{6}{N(\varphi) = \varphi\,\varphi_1\,\varphi_2 \ldots,}
denn alle Coëfficienten dieser Function sind symmetrische Functionen der $\Theta$. Diese Function ist theilbar durch $\varphi$, und wenn wir
\[N(\varphi) = \varphi\,\varphi'\]
setzen, so sind sowohl $\varphi$ als $\varphi'$ ganze Functionen in $\Omega$. Denn $\varphi'$ ist als Product $\varphi_1\varphi_2\ldots$ eine ganze Function, und die Coëfficienten
\NFolio{2}{499}von $\varphi'$ sind symmetrische Functionen der Wurzeln der Gleichung
\[\frac{f(x)}{x - \Theta} = 0,\]
die ihrerseits in $\Omega$ enthalten sind.

Aus der Definition ergiebt sich, dass die Norm eines Productes gleich dem Producte der Normen der Factoren ist, dass also, wenn $\varphi, \psi$ Functionen in $\Omega$ sind,
\Weq{}{7}{N(\varphi\psi) = N(\varphi)\,N(\psi)}
ist.

\WSec{2}{136}{Die Functionale eines algebraischen Körpers $\Omega$ und der erweiterte Körper $\overline{\Omega}$.}{Die Functionale eines algebraischen Körpers Ω und der erweiterte Körper Ω.}
Die Variablen, die in der Theorie der algebraischen Zahlen verwendet werden, haben nicht die Bedeutung von Zeichen für veränderliche Zahlenreihen, wie man es aus der Functionentheorie gewöhnt ist, sondern sie sind lediglich Rechnungssymbole ohne eine selbständige Bedeutung. Bei den Functionen dieser Variablen kommt es eigentlich nur auf die Coëfficientensysteme an, und die Variablen werden nur dazu benutzt, um die bekannten und geläufigen Regeln der Buchstabenrechnung auf diese Coëfficientensysteme anzuwenden. Es ist damit freilich nicht ausgeschlossen, dass gelegentlich auch die Zahlen betrachtet werden, die man erhält, wenn man die Variablen durch gewisse Zahlen, z.\,B. durch rationale Zahlen, ersetzt.

\emph{Demnach führen wir in unsere Betrachtungen sowohl ganze als gebrochene Functionen von beliebig vielen Veränderlichen ein, deren Coëfficienten Zahlen eines algebraischen Körpers $\Omega$ sind, und setzen fest, dass mit diesen Functionen so gerechnet wird, wie es die Buchstabenrechnung vorschreibt.}

Jede solche Function $\omega$ kann als Quotient zweier ganzer Functionen in $\Omega$,
\Weq{}{1}{\omega = \frac{\varphi}{\psi},}
dargestellt werden, wobei $\psi$ immer von Null verschieden angenommen werden muss. Zwei solche Functionen sind nur dann einander gleich:
\[\frac{\varphi}{\psi} = \frac{\varphi_1}{\psi_1},\]
\NFolio{2}{500}wenn $\varphi\psi_1 = \varphi_1\psi$ ist. Haben die beiden Functionen $\varphi, \psi$ keinen gemeinsamen Theiler, so heisst $\varphi:\psi$ ein \emph{irreducibler Bruch}. Unter den verschiedenen Darstellungen einer Function $\omega$ giebt es \emph{eine} durch einen irreduciblen Bruch, und diese wollen wir die \emph{einfachste Darstellung} nennen. In ihr sind Zähler und Nenner bis auf einen gemeinsamen Factor, der eine beliebige Zahl in $\Omega$ sein kann, durch $\omega$ selbst völlig bestimmt (Bd.~I, \Go{\Here-s-1-141}{\S.\,141}).

Eine solche Function $\omega$ wollen wir ein \Example{46}\emph{Functional des Körpers} $\Omega$ nennen. Als specielle Fälle sind darunter die ganzen Functionen und die Zahlen selbst enthalten. Bei den Zahlen ist \emph{jede} Darstellung als Quotient zweier Zahlen in $\Omega$ als einfachste Darstellung zu betrachten.

Auf die Functionale lassen sich die vier Grundrechnungsarten in demselben Umfange anwenden, wie auf die Zahlen, und der Inbegriff aller Functionale des Körpers $\Omega$ ist daher gleichfalls ein Körper, den wir mit $\overline{\Omega}$ bezeichnen und den \emph{Functionalkörper von} $\Omega$ nennen wollen.\footnote{Es liegt nahe, die Functionale des Körpers $\Omega$, mit denen wie mit den Zahlen in $\Omega$ gerechnet wird, geradezu als \emph{ideale Zahlen} des Körpers $\Omega$ zu bezeichnen. Diese Ausdrucksweise würde sich einerseits an die Idealfactoren von Kummer, andererseits an die von Dedekind eingeführten Ideale anschliessen, die zu den Functionalen in einer sehr nahen, später zu erörternden Beziehung stehen. So bestechend in mancher Hinsicht eine solche Terminologie wäre, so erweist sie sich doch in anderer Hinsicht nicht als zweckmässig, weil dadurch den Functionalen, die doch immerhin nur Mittel zum Zweck, nicht selbständig für sich Gegenstand unseres Interesses sind, anscheinend eine grössere Bedeutung beigelegt würde, als ihnen in Wirklichkeit zukommt. Mit der Einführung des Wortes „Functional“ folgen wir einem Vorschlage von Dedekind.}

Der Functionalkörper $\overline{\Omega}$ enthält den Zahlkörper $\Omega$ als Theiler.

Ein Functional, dessen Coëfficienten rationale Zahlen sind, heisst ein \emph{rationales Functional}. Der Inbegriff aller rationalen Functionale ist der Functionalkörper $\overline{R}$ des Körpers $R$ der rationalen Zahlen, und der Körper $\overline{R}$ ist in jedem algebraischen Functionalkörper $\overline{\Omega}$ enthalten.

Jedes rationale Functional $A$ kann als Quotient zweier ganzer Functionen in $R$ dargestellt werden, denen man auch ganzzahlige Coëfficienten geben kann, indem man Zähler und Nenner mit dem Hauptnenner aller Coëfficienten multiplicirt.
\NFolio{2}{501}Sind in dieser Darstellung Zähler und Nenner imprimitiv, so
kann man den Theiler herausnehmen und erhält eine Darstellung
in der Form
\Weq{e-2-136-2}{2}{A = a\,\frac{E_1(x,y,z,\ldots)}{E_2(x,y,z,\ldots)} = a\,\frac{E_1}{E_2} = aE,}
in der $a$ eine \emph{positive}, ganze oder gebrochene rationale Zahl
ist, während $E_1, E_2$ primitive Functionen in $R$ sind. Hieraus
folgt:

1. \emph{Man kann jedes rationale Functional durch
Multiplication mit einer primitiven Function in $R$ in eine
ganze Function in $R$ verwandeln, und mehrere rationale
Functionale lassen sich als Brüche darstellen, deren
gemeinsamer Nenner eine primitive Function ist.}

Die positive Zahl $a$ und der Quotient $E_1:E_2$ sind durch $A$
vollständig bestimmt. Denn setzen wir $a$ in die Form eines
rationalen Bruches $q_1:q_2$ und nehmen an, es sei
\[\frac{q_1}{q_2}\,\frac{E_1}{E_2} = \frac{q_1'}{q_2'}\,\frac{E_1'}{E_2'},\]
so folgt
\[q_1 q_2' E_1 E_2' = q_2 q_1' E_2 E_1'.\]

Hier haben wir also zwei ganze Functionen $R$\Sic{2x306} mit ganzzahligen
Coëfficienten, die einander gleich sind, und deren Theiler, da
$E_1 E_2'$ und $E_2 E_1'$ primitive Functionen sind, $q_1 q_2'$
oder $q_2 q_1'$ ist. Folglich ist $q_1 q_2' = q_2 q_1'$, und daher
auch
\[\frac{q_1}{q_2} = \frac{q_1'}{q_2'}, \quad \frac{E_1}{E_2} = \frac{E_1'}{E_2'}.\]

2. \emph{Wir nennen die positive rationale Zahl $a$ den
absoluten Werth des Functionales $A$.}

In dem Falle, dass $A$ selbst eine Zahl ist, ist $a$ der absolute
Werth von $A$ in dem gewöhnlichen Sinne dieses Wortes, und $E$
ist $= +1$ oder $= -1$ zu setzen, je nachdem $A$ positiv oder
negativ ist. Es ist also $E$ nichts weiter als das Vorzeichen von
$A$. In der weitgehenden Verallgemeinerung dieser elementaren
Begriffe liegt das Befremdende, was unsere Definition dem ersten
Blick bietet. Sie wird sich aber in der Folge als durchaus
sachgemäss und nützlich erweisen.

Aus \Go{\Here-s-2-135}{\S.\,135}, 3. ergiebt sich der Satz:

\NFolio{2}{502}3. \emph{Der absolute Werth eines Productes zweier oder
mehrerer rationaler Functionale ist gleich dem Producte der
absoluten Werthe der Factoren.}

Ist $\omega$ ein Functional des Körpers $\Omega$, so ist $N(\omega)$ ein rationales
Functional, und die \emph{Norm eines Productes oder eines Quotienten
zweier Functionale ist gleich dem Producte oder dem Quotienten
der Normen der Bestandtheile.}

4. \emph{Wir nennen den absoluten Werth des rationalen
Functionales $N(\omega)$ \Example{2}die absolute Norm $N_a(\omega)$ von
$\omega$ und setzen}
\Weq{}{3}{N(\omega) = N_a(\omega)\,E(\omega).}

$N_a(\omega)$ ist immer eine positive rationale Zahl, und $E(\omega)$
ist der Quotient zweier primitiver ganzer Functionen. Aus 3.
folgt, wenn $\alpha, \beta$ zwei Functionale in $\Omega$ sind, die Formel
\Weq{}{4}{N_a(\alpha\beta) = N_a(\alpha)\,N_a(\beta),}
oder der Satz:

5. \emph{Die absolute Norm eines Productes von Functionalen
in $\Omega$ ist gleich dem Producte der absoluten Normen der
Factoren.}

Wenn wir alle Coëfficienten eines Functionales in $\Omega$ durch
die entsprechenden Zahlen eines zu $\Omega$ conjugirten Körpers $\Omega_1$
ersetzen, so erhalten wir ein \emph{conjugirtes Functional}. Der
gesammte Functionalkörper $\overline{\Omega}$ geht dadurch in einen
\emph{conjugirten Functionalkörper} $\overline{\Omega}_1$ über. Da jede Gleichung
zwischen Functionalen des Körpers $\Omega$ im Grunde nur die
Zusammenfassung einer Reihe von Gleichungen zwischen Zahlen des
Körpers $\Omega$ ist, so haben wir den Satz (Bd.~I, \Go{\Here-s-1-141}{\S.\,141}):

6. \emph{Jede Gleichung zwischen Functionalen des Körpers
$\overline{\Omega}$ bleibt richtig, wenn für alle Functionale die
entsprechenden Elemente eines conjugirten Körpers $\overline{\Omega}_1$
gesetzt werden}.

Bedeutet $t$ eine in $\omega$ nicht vorkommende Variable, so hat
die Function $N(t-\omega)$ die Form
\Weq{}{5}{\Phi(t) = t^n + A_1 t^{n-1} + A_2 t^{n-2} + \cdots + A_n,}
worin die Coëfficienten $A_i$ rationale Functionale sind, und diese
Function $\Phi(t)$ verschwindet, wenn $\omega$ für $t$ gesetzt wird. Es giebt
aber nicht bloss eine solche Function $\Phi(t)$, die für $t = \omega$ verschwindet,
\NFolio{2}{503}sondern beliebig viele, da man jedes $\Phi(t)$ mit einer
beliebigen Function der gleichen Form multipliciren kann. Auch
kann es vorkommen, dass schon ein Product von weniger als
$n$ Factoren von $N(t-\omega)$ rationale Coëfficienten erhält, woraus
Functionen $\Phi(t)$ von niedrigerem als dem $n^{\text{ten}}$ Grade entspringen,
die für $t = \omega$ verschwinden. Daraus folgt:

7. \emph{Es giebt für jedes Functional $\omega$ des Körpers $\Omega$
unendlich viele Functionen $\Phi(t)$, die für $t = \omega$
verschwinden, in denen die höchste Potenz von $t$
den Coëfficienten 1 hat, und deren übrige Coëfficienten in $\overline{R}$ enthalten sind.}

Wir sagen dann, $\omega$ ist eine Wurzel der Gleichung
\[\Phi(t) = 0.\]

Unter den verschiedenen Functionen $\Phi(t)$, deren Existenz
im Satze 7. ausgesprochen ist, giebt es eine und nur eine $F(t)$
von möglichst niedrigem Grade. Denn existiren zwei solche
Functionen $F(t)$ und $F_1(t)$ von gleichem Grade $m$, so ist die
Differenz $F(t) - F_1(t)$ in Bezug auf $t$ höchstens vom Grade
$m - 1$ und verschwindet für $t = \omega$. Dividirt man durch den
Coëfficienten der höchsten Potenz von $t$, so erhält man eine
Function $\Phi(t)$ von niedrigerem Grade als $F(t)$, die nach der
Voraussetzung über $F(t)$ nicht existirt.

Die Function $F(t)$ kann im Körper $\overline{R}$ nicht in Factoren
zerlegt werden, die ganze Functionen von $t$ sind. Denn zerfiele
sie in mehrere Factoren derselben Form $F_1(t)$, $F_2(t)$, so müsste
einer dieser Factoren, die doch alle von niedrigerem Grade als
$F(t)$ selbst sind, für $t = \omega$ verschwinden, entgegen unserer
Voraussetzung.

Jede Function $\Phi(t)$ des Satzes 7. ist dann durch diese
irreducible Function $F(t)$ theilbar, so dass der Quotient
$\Phi(t):F(t)$ eine ganze Function von $t$ in $\overline{R}$ ist, in der die
höchste Potenz von $t$ den Coëfficienten 1 hat (vgl. Bd.~I,
\Go{\Here-s-1-141}{\S.\,141}, I.).

Unter den Functionen $\Phi(t)$ findet sich, wie schon bemerkt,
auch die Norm $N(t-\omega)$, und folglich ist $N(t-\omega)$ durch $F(t)$
theilbar. Sind beide Functionen von gleichem Grade, so ist
$N(t-\omega) = F(t)$. Ist aber der Grad von $F(t)$ niedriger als $n$,
so verschwindet der Quotient $N(t-\omega):F(t)$ wenigstens noch
für eines der mit $\omega$ conjugirten Functionale, und folglich für
alle; folglich auch für $t = \omega$, und daher ist dieser Quotient
\NFolio{2}{504}nochmals durch $F(t)$, d.\,h. $N(t-\omega)$ ist durch $F(t)^2$ theilbar.
Durch Fortsetzung dieses Schlussverfahrens erkennt man, dass
$N(t-\omega)$ eine Potenz von $F(t)$ sein muss, und dass folglich der
Grad von $F(t)$ ein Theiler von $n$ ist (Bd.~I, \Go{\Here-s-1-144}{\S.\,144}).

Wir fassen dies noch in dem Satz zusammen:

8. \emph{Jedes Functional in $\Omega$ ist die Wurzel einer und
nur einer irreduciblen Gleichung $F(t) = 0$ in $\overline{R}$
und $N(t-\omega)$ ist eine Potenz von $F(t)$.}

\WSec{2}{137}{Ganze Functionale.}{Ganze Functionale.}
1. \textbf{\emph{Definition}:} \emph{Ein rationales Functional soll ganz
genannt werden, wenn sein absoluter Werth eine ganze Zahl ist}.

Es ergiebt sich aus dieser Definition zunächst, dass die
Summe, die Differenz und das Product von zwei und folglich
auch von beliebig vielen ganzen rationalen Functionalen wieder
ganz sind. Für das Product ist dies eine unmittelbare Folge
des Satzes \Go{\Here-s-2-136}{\S.\,136}, 3. Um aber den Beweis für die Summe und
die Differenz zu führen, stellen wir zwei ganze rationale Functionale $A_1, A_2$ so durch gebrochene Functionen dar, dass sie eine
primitive Form als gemeinschaftlichen Nenner erhalten:
\[A_1 = a_1\,\frac{E_1}{E}, \quad A_2 = a_2\,\frac{E_2}{E}.\]
Dann ist
\[A_1 \pm A_2 = \frac{a_1 E_1 \pm a_2 E_2}{E},\]
da nun $a_1, a_2$ ganze Zahlen sind, so ist der Theiler der ganzen
Function $a_1 E_1 \pm a_2 E_2$ der absolute Werth von $A_1 \pm A_2$. Dieser
ist eine ganze Zahl, also $A_1 \pm A_2$ ein ganzes Functional.

Für constante rationale Functionale, d.\,h. für rationale
Zahlen, giebt die Definition 1. die \emph{ganzen rationalen Zahlen.}

Wir stellen ferner, ebenso wie im \Go{\Here-s-2-133}{\S.\,133} für die Zahlen,
folgende Definition der ganzen Functionale des Körpers $\Omega$ auf.

2. \textbf{\emph{Definition}:} \emph{Ein Functional $\omega$ aus $\Omega$ heisst
ganz, wenn es die Wurzel einer Gleichung}
\[\Phi(t) = t^m + A_1 t^{m-1} + A_2 t^{m-2} + \cdots + A_m = 0\]
\NFolio{2}{505}\emph{ist, in der die Coëfficienten $A_1, A_2, \ldots, A_m$ ganze rationale Functionale sind.}

Functionale, die nicht zu den ganzen gehören, werden wir gelegentlich auch der Kürze wegen als gebrochene Functionale bezeichnen.

Zur Rechtfertigung dieser Definition beweisen wir zunächst den Satz:

3. \emph{Ist $\omega$ ein ganzes Functional nach der Definition 2. und zugleich rational, so ist es ein ganzes rationales Functional (nach der Definition 1.).}

Angenommen, es sei $\omega$ ein gebrochenes rationales Functional, und daher der absolute Werth von $\omega$ ein rationaler Bruch $p:q$, worin $p$ und $q$ ganze rationale Zahlen ohne gemeinsamen Theiler sind; dann ist $q\omega$ ein ganzes rationales Functional, dessen absoluter Werth $=p$, also relativ prim zu $q$ ist. Wenn aber andererseits $\omega$ zugleich ganz im Sinne der Definition 2. ist, so können wir
\[\omega^m = -(A_1\omega^{m-1} + A_2\omega^{m-2} \ldots)\]
setzen, woraus
\[(q\omega)^m = -q[A_1(q\omega)^{m-1} + A_2\,q(q\omega)^{m-2} + \cdots)\]
folgt.

Hieraus aber ergiebt sich, dass der absolute Werth $p^m$ von $(q\omega)^m$ durch $q$ theilbar sein muss, was nur möglich ist, wenn $q=1$ ist. Die Definition 1. ist also in der Definition 2. als Specialfall enthalten.

Ist
\[\Phi(t) = t^m + A_1t^{m-1} + A_2t^{m-2} + \cdots + A_m\]
eine Function von $t$, in der die Coëfficienten $A_1, A_2, \ldots, A_m$ gebrochene rationale Functionale mit den Variablen $x, y, \ldots$, aber von der Variablen $t$ frei sind, so kann man eine Function $aE(x,y,\ldots)$ bestimmen, in der $a$ den Hauptnenner der absoluten Werthe von $A_1, A_2, \ldots$ und $E(x,y,\ldots)$ eine primitive ganze Function bedeutet, so dass
\Weq{e-2-137-1}{1}{aE(x\ y,\ldots)\,\Phi(t) = P(t,x,y,\ldots)}
selbst eine primitive ganze Function ist [\Go{\Here-s-2-136}{\S.\,136}, 2.]\Sic{2x307}.

Zerfällt $\Phi(t)$ in zwei Factoren $\Phi_1(t)$, $\Phi_2(t)$ in $R$, ist also\Sic{2x308}
\[\Phi(t) = \Phi_1(t)\,\Phi_2(t),\]
so bestimme man hiernach für die beiden Functionen $\Phi_1, \Phi_2$ die Factoren $a_1E_1, a_2E_2$, so dass
\NFolio{2}{506}\[a_1E_1\Phi_1 = P_1, \quad a_2E_2\Phi_2 = P_2\]
primitive Functionen werden, und dann ist auch
\Weq{e-2-137-2}{2}{a_1a_2E_1E_2\Phi = P_1P_2}
eine primitive Function. Aus \Go{\Here-e-2-137-1}{(1)} und \Go{\Here-e-2-137-2}{(2)} folgt
\Weq{}{3}{a_1a_2E_1E_2P = aEP_1P_2}
und mithin
\Weq{}{4}{a = a_1a_2.}
Wenn also $a=1$ ist, so müssen die natürlichen Zahlen $a_1, a_2$ auch $=1$ sein, und wir haben den Satz:

4. \emph{Ist $\omega$ ein ganzes Functional in $\Omega$ und $\Phi(t)$ eine Function von $t$ mit ganzen Coëfficienten in $\overline{R}$, die für $t=\omega$ verschwindet, so hat auch jeder rationale Theiler von $\Phi(t)$ ganze Coëfficienten in $\overline{R}$; insbesondere hat die irreducible Function $F(t)$, von der $\omega$ nach \Go{\Here-s-2-136}{\S.\,136}, 8. eine Wurzel ist, ganze rationale Functionale zu Coëfficienten.}

Dieser Satz ist deshalb von principieller Bedeutung, weil er lehrt, dass ein Functional $\omega$, das im Körper $\Omega$ zu den gebrochenen gehört, nicht etwa in einem höheren Körper als ganzes Functional erscheinen kann.

Wenn ein Functional $\omega$ nicht ganz ist, so genügt es einer Gleichung
\[\Phi(\omega) = \omega^m + A_1\omega^{m-1} + A_2\omega^{m-2} + \cdots + A_m = 0,\]
worin die Coëfficienten $A_1, A_2, \ldots, A_m$ zwar rationale, aber nicht ganze Functionale sind. Ist $a$ der Hauptnenner der absoluten Werthe von $A_1, A_2, \ldots, A_m$, so sind $aA_1, aA_2, \ldots, aA_m$ ganze Functionale. Nun ist
\[a^m\Phi(\omega) = (a\omega)^m + aA_1(a\omega)^{m-1} + a^2A_2(a\omega)^{m-2} + \cdots
+ a^mA_m = 0,\]
und $a\omega$ ist daher ein ganzes Functional. Daraus folgt:

5. \emph{Jedes Functional $\omega$ des Körpers $\Omega$ lässt sich durch Multiplication mit einer ganzen rationalen Zahl in ein ganzes Functional verwandeln, und daher kann man jedes Functional $\omega$ als Quotienten zweier ganzer Functionale darstellen. Diese Darstellung ist auf unendlich viele verschiedene Arten möglich, unter anderem so, dass der Nenner eine natürliche Zahl ist.}

\NFolio{2}{507}6. \emph{Ist $\omega$ ein Functional in $\Omega$ und giebt es $m$ Grössen $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$, die nicht alle verschwinden, von der Art, dass die $m$ Producte $\omega\omega_i$ für $i=1,2,\ldots,m$ in die Form gesetzt werden können:}
\Weq{e-2-137-5}{5}{\omega\,\omega_i = A_{1,i}\omega_1 + A_{2,i}\omega_2 + \cdots + A_{m,i}\omega_m,}
\emph{worin die $m^2$ Symbole $A_{k,i}$ ganze rationale Functionale sind, so ist $\omega$ ein ganzes Functional.}

Hierin ist $m$ irgend eine natürliche ganze Zahl. Die $\omega_i$ sind in der Anwendung immer Zahlen oder Functionale in $\Omega$, jedoch ist für die Gültigkeit des Satzes nur die Ausführbarkeit der in \Go{\Here-e-2-137-5}{(5)} angedeuteten Multiplication wesentlich.

Der Satz ist eine einfache Folge der Definition der ganzen Functionale; denn da die $\omega_i$ nicht alle verschwinden, so muss nach dem Determinantensatze (Bd.~I, \Go{\Here-s-1-24}{\S.\,24}, II.)
\Weq{}{6}{\begin{vmatrix}
A_{1,1}-\omega, & A_{2,1}, & \ldots, & A_{m,1} \\
A_{1,2}, & A_{2,2}-\omega, & \ldots, & A_{m,2} \\
\hdotsfor{4} \\
A_{1,m}, & A_{2,m}, & \ldots, & A_{m,m}-\omega
\end{vmatrix} = 0}
sein. Durch Ordnen nach Potenzen von $\omega$ ergiebt sich hieraus eine Gleichung
\Weq{e-2-137-7}{7}{\omega^m + A_1\omega^{m-1} + \cdots + A_m = 0,}
worin die Coëfficienten $A_1, A_2, \ldots$ durch Addition und Multiplication aus den $A_{i,k}$ zusammengesetzt sind und daher nach 1. ganze rationale Functionale sind; demnach ist auch $\omega$ ein ganzes Functional.

Für den letzten Coëfficienten $A_m$ in der Gleichung \Go{\Here-e-2-137-7}{(7)} erhalten wir den Ausdruck
\Weq{}{8}{(-1)^mA_m = \sum \pm A_{1,1}A_{2,2}\ldots A_{m,m},}
der also gleich dem Producte der sämmtlichen Wurzeln der Gleichung \Go{\Here-e-2-137-7}{(7)} ist.

Der Satz 4.\Sic{2x309} ist wichtig als Kennzeichen für ganze Functionale; er dient uns hier zum Beweise des folgenden Satzes:

7. \emph{Ist $\Psi(x,y,\ldots)$ eine ganze Function, deren Coëfficienten ganze rationale Zahlen oder Functionale, aber frei von den Variablen $x,y,\ldots$ sind, sind ferner $\alpha,\beta,\ldots$ ganze Functionale in $\Omega$, so ist}
\Weq{}{9}{\omega = \Psi(\alpha,\beta,\ldots)}
\emph{auch ein ganzes Functional.}

\NFolio{2}{508}Es seien nämlich $\mu, \nu, \ldots$ die Grade der ganzzahligen Gleichungen, denen (nach 2.) die Functionale $\alpha, \beta, \ldots$ genügen, und $m=\mu\nu\ldots$ Wir verstehen unter $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ die $m$ Grössen
\[\alpha^r\beta^s\ldots \qquad r=0,1,\ldots,\mu-1, \quad s=0,1,\ldots,\nu-1, \ldots\]

Dann können mit Hülfe der Gleichungen $\mu^{\text{ten}},\Br  \nu^{\text{ten}},\Br  \ldots$ Grades, denen die Zahlen $\alpha, \beta, \ldots$ genügen, alle Producte $\alpha^r\beta^s\ldots$, in denen einer der Exponenten $r, s, \ldots$ grösser als $\mu-1, \nu-1, \ldots$ ist, linear in der Form \Go{\Here-e-2-137-5}{(5)} durch $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ ausgedrückt werden, und dasselbe gilt daher auch von jedem Functional $\omega$ und folglich auch von den Producten $\omega\omega_1,\Br  \omega\omega_2,\Br  \ldots,\Br  \omega\omega_m$. Daraus folgt nach 6., dass $\omega$ ganz ist, wie wir beweisen wollten.

Als speciellen Fall des Satzes 7., aus dem übrigens der allgemeine Satz leicht wieder gefolgert werden kann, heben wir hervor:

8. \emph{Durch Addition, Subtraction und Multiplication ganzer Functionale entstehen immer wieder ganze Functionale.}

Wir haben schon früher (\Go{\Here-s-2-134}{\S.\,134}) bemerkt, dass man immer einen algebraischen Körper bestimmen kann, der beliebig gegebene algebraische Zahlen enthält. Daraus folgt, dass in dem Satze 7. die $\alpha, \beta, \ldots$ beliebige ganze algebraische Zahlen oder Functionale sein können, und Entsprechendes gilt von dem Satze 8.

Aus der Definition 2. folgt noch nach dem Satze \Go{\Here-s-2-136}{\S.\,136}, 8.:

9. \emph{Ist $\omega$ ein ganzes Functional des Körpers $\Omega$, so sind auch alle mit $\omega$ conjugirte Functionale ganz.}

Als besondere Folgerung dieses Satzes sei noch erwähnt:

10. \emph{Die absolute Norm eines ganzen Functionales ist eine natürliche ganze Zahl.}

Wir beweisen endlich noch den folgenden Satz:

11. \emph{Wenn ein Functional $\omega$ einer Gleichung von der Form}
\Weq{}{10}{\omega^m + \alpha_1\omega^{m-1} + \cdots + \alpha_m = 0}
\emph{genügt, in der $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ ganze Functionale in $\Omega$ sind, so ist auch $\omega$ ein ganzes Functional.}

\NFolio{2}{509}Um ihn zu beweisen, bezeichnen wir mit $t$ eine in den $\alpha$ und in $\omega$ nicht vorkommende Variable und setzen
\Weq{}{11}{\varphi(t) = t^m + \alpha_1 t^{m-1} + \cdots + \alpha_m.}

Dann ist, wenn $n$ der Grad des Körpers $\Omega$ ist,
\[\Phi(t) = N[\varphi(t)]\]
eine ganze Function $mn^{\text{ten}}$ Grades von $t$, deren Coëfficienten ganze rationale Functionale sind. Zugleich ist $\Phi(\omega) = 0$, und folglich $\omega$ eine ganze Zahl\Sic{2x311}.

\emph{Daraus folgt noch, dass der Satz 6. richtig bleibt, wenn die Coëfficienten $A_{k,i}$ nicht ganze Functionale in $R$, sondern in $\Omega$ sind.}

Ist ein ganzes Functional $\omega$ zugleich eine Zahl, so ist es eine ganze Zahl, weil in diesem Falle $N(t-\omega)$ ganze rationale Zahlen zu Coëfficienten hat. Die ganzen Zahlen, die wir im \Go{\Here-s-2-133}{\S.\,133} betrachtet haben, sind demnach als specielle Fälle unter den ganzen Functionalen enthalten.

\WSec{2}{138}{Theilbarkeit. Associirte Functionale. Einheiten.}{Theilbarkeit. Associirte Functionale. Einheiten.}
Die ganzen Functionale unterliegen ähnlichen Gesetzen der Theilbarkeit, wie die ganzen rationalen Zahlen. Um sie zu erkennen, stellen wir folgende Definition an die Spitze:

1. \emph{Ein ganzes Functional $\alpha$ heisst durch ein anderes, von Null verschiedenes ganzes Functional $\beta$ theilbar, wenn der Quotient $\alpha:\beta=\gamma$ ein ganzes Functional ist.}

Es ist dann $\alpha=\beta\gamma$ und $\beta$ und $\gamma$ heissen \emph{Theiler} von $\alpha$, und man sagt auch, \emph{$\beta$ und $\gamma$ gehen in $\alpha$ auf}. Die Zahl 0 ist durch \emph{jedes ganze} Functional theilbar.

Aus dieser Definition ergeben sich ohne Schwierigkeit die folgenden fundamentalen Sätze über Theilbarkeit:

2. \emph{Sind $\alpha$ und $\alpha_1$ theilbar durch $\beta$, so ist auch $\alpha\pm\alpha_1$ theilbar durch $\beta$.}

Denn ist $\alpha=\beta\gamma$, $\alpha_1=\beta\gamma_1$, so ist $\alpha\pm\alpha_1=\beta(\gamma\pm\gamma_1)$, nnd\Sic{2x310} wenn $\gamma$ und $\gamma_1$ ganz sind, so ist auch $\gamma\pm\gamma_1$ ganz.

\NFolio{2}{510}3. \emph{Ist $\alpha$ theilbar durch $\beta$, und $\beta$ theilbar durch $\gamma$,
so ist auch $\alpha$ theilbar durch $\gamma$.}

Denn nach der Voraussetzung giebt es zwei ganze Functionale $\varkappa$, $\lambda$, die
den Bedingungen $\alpha = \varkappa\beta$, $\beta = \lambda\gamma$ genügen. Demnach ist
auch $\alpha = \varkappa\lambda\gamma$, und da $\varkappa\lambda$ ganz ist, so ist
$\alpha$ durch $\gamma$ theilbar.

Ein Product $\beta\gamma$ zweier ganzer Functionale ist sowohl durch $\beta$ als durch
$\gamma$ theilbar, und folglich ist, wenn $\beta$ durch $\alpha$ theilbar ist, auch
$\beta\gamma$ durch $\alpha$ theilbar. Aus diesen Sätzen ergiebt sich:

4. \emph{Sind $\alpha$, $\beta$, \ldots\ durch $\delta$ theilbar, und sind $\xi$,
$\eta$, \ldots\ beliebige ganze Functionale, so ist $\xi\alpha + \eta\beta + \ldots$
durch $\delta$ theilbar.}

Selbstverständlich erstrecken sich diese Definitionen und Sätze auch auf den Fall, dass
Zahlen an die Stelle von Functionalen treten, und so erhalten wir die Theilbarkeit
ganzer Zahlen.

5. \emph{Zwei ganze Functionale $\alpha$, $\beta$, die gegenseitig durch einander
theilbar sind, heissen associirt.}

6. \emph{Ein mit der natürlichen Zahl 1 associirtes ganzes Functional $\varepsilon$,
d.\,h. jeder Theiler der Zahl 1, \Example{35}heisst eine Einheit.}

Je nachdem $\varepsilon$ ein Functional oder eine Zahl ist, ist $\varepsilon$ eine
\emph{functionale} oder eine \emph{numerische} Einheit.

Im Körper $R$ der rationalen Zahlen sind als functionale Einheiten die primitiven
ganzen Functionen und die Quotienten von zweien unter ihnen anzusehen. Numerische
Einheiten giebt es in $R$ nur zwei, nämlich $+\,1$ und $-\,1$.

Ueber die hierdurch eingeführten Begriffe, die in enger gegenseitiger Beziehung
stehen, leiten wir eine Reihe von Sätzen ab.

7. \emph{Sind $\alpha$, $\beta$ associirte Functionale, so sind die Quotienten
$\beta : \alpha$ und $\alpha : \beta$ Einheiten.}

Denn setzen wir $\beta = \alpha\varepsilon$, so ist $\varepsilon$ ein ganzes
Functional und $1 : \varepsilon = \alpha : \beta$ gleichfalls ganz; also ist
$\varepsilon$ ein Theiler der Zahl 1, d.\,h. $\varepsilon$ ist eine Einheit.

8. \emph{Ist $\alpha$ ein ganzes Functional und $\varepsilon$ eine Einheit, so
sind $\alpha$ und $\alpha\varepsilon$ associirt.}

Dies folgt unmittelbar aus der Definition; denn $\alpha : \alpha\varepsilon =
1 : \varepsilon$ und $\alpha\varepsilon : \alpha = \varepsilon$ sind beides ganze
Functionale.

\NFolio{2}{511}Eine Einheit ist ein ganzes Functional, dessen reciprokes gleichfalls ganz ist, und dieses reciproke Functional ist selbst eine Einheit. Durch eine Einheit ist jedes beliebige ganze Functional theilbar. Ueberhaupt gilt der Satz:

9. \emph{Das Product und der Quotient zweier Einheiten sind wieder Einheiten.}

Denn sind $\varepsilon_1, \varepsilon_2$ zwei Einheiten, so sind $\varepsilon_1\varepsilon_2$ und $1:\varepsilon_1\varepsilon_2$ ganze Functionale, also $\varepsilon_1\varepsilon_2$ eine Einheit, und ebenso sind $\varepsilon_1:\varepsilon_2$ und $\varepsilon_2:\varepsilon_1$ ganz.

10. \emph{Ist ein ganzes Functional $\mu$ theilbar durch ein anderes, $\alpha$, so ist jedes mit $\mu$ associirte Functional $\mu'$ auch durch jedes mit $\alpha$ associirte Functional $\alpha'$ theilbar.}

Denn wenn $\mu:\alpha$ ganz und $\varepsilon, \varepsilon_1$ Einheiten sind, so ist auch $\mu\varepsilon:\alpha\varepsilon_1$ ganz.

11. \emph{Ist $\alpha$ associirt mit $\beta$ und mit $\gamma$, so sind auch $\beta$ und $\gamma$ unter einander associirt.}

Denn ist $\beta=\alpha\varepsilon$, $\gamma=\alpha\varepsilon_1$, so ist $\beta=\gamma\varepsilon:\varepsilon_1$, und $\varepsilon:\varepsilon_1$ ist nach 8. eine Einheit\Sic{2x312}.

Ist $\alpha$ theilbar durch $\beta$, so ist die absolute Norm von $\alpha$ theilbar durch die absolute Norm von $\beta$, denn aus $\alpha=\beta\gamma$ folgt nach \Go{\Here-s-2-136}{\S.\,136}, 5.:
\Weq{e-2-138-1}{1}{N_a(\alpha) = N_a(\beta)\, N_a(\gamma).}

Daraus ergiebt sich weiter, dass die absolute Norm einer Einheit $=1$ sein muss. Es gilt aber auch das Umgekehrte:

12. \emph{Ein ganzes Functional, dessen absolute Norm $=1$ ist, ist eine Einheit.}

Denn ist $\varepsilon$ ein ganzes Functional mit der absoluten Norm 1, so ist $N(\varepsilon)$ ein ganzes rationales Functional mit dem absoluten Werthe 1, und daher ist auch $1:N(\varepsilon)$ ein ganzes Functional. Setzen wir dann
\[N(\varepsilon) = \varepsilon\varepsilon',\]
so ist $\varepsilon'$ als Product von ganzen Functionalen (den Conjugirten zu $\varepsilon$) selbst ganz, und folglich ist auch
\[\frac{1}{\varepsilon} = \frac{\varepsilon'}{N(\varepsilon)}\]
ein ganzes Functional, also $\varepsilon$ eine Einheit.

\NFolio{2}{512}Daraus schliessen wir noch nach der Formel \Go{\Here-e-2-138-1}{(1)}, dass \emph{associirte Functionale dieselbe absolute Norm haben}.

Ein ganzes rationales Functional ist hiernach immer mit seinem absoluten Werthe associirt. Ist also $\alpha$ irgend ein ganzes Functional des Körpers $\overline{\Omega}$, so sind auch $N(\alpha)$ und $N_a(\alpha)$ associirt. Da nun in $N(\alpha)=\alpha\alpha'$ der Factor $\alpha'$ als Product von ganzen Functionalen selbst ganz ist, so ist $N(\alpha)$ und folglich auch die natürliche Zahl $N_a(\alpha)$ durch $\alpha$ theilbar. Wir formuliren also noch den Satz:

13. \emph{Es giebt natürliche ganze Zahlen (in unendlicher Menge), darunter die absolute Norm von $\alpha$, die durch ein beliebiges ganzes Functional $\alpha$ theilbar sind. Ist $a$ die kleinste unter den durch $\alpha$ theilbaren natürlichen Zahlen, so ist jede durch $\alpha$ theilbare ganze rationale Zahl durch $a$ theilbar.}

Denn ist $m$ eine durch $\alpha$ theilbare ganze rationale Zahl, so ist auch der Rest der Division von $m$ durch $a$ eine durch $\alpha$ theilbare, ganze rationale Zahl. Da diese kleiner als $a$ ist, so muss sie $=0$ sein.

\WSec{2}{139}{Grösster gemeinschaftlicher Theiler.}{Grösster gemeinschaftlicher Theiler.}
Es mögen $\alpha, \beta, \ldots$ von Null verschiedene ganze Functionale in $\Omega$ in beliebiger aber endlicher Anzahl bedeuten, und $x, y, \ldots$ Variable, die in $\alpha, \beta, \ldots$ nicht vorkommen. Dann ist
\Weq{}{1}{\delta = \alpha x + \beta y + \cdots}
gleichfalls ein ganzes Functional in $\Omega$. Die Norm von $\delta$ ist eine ganze homogene Function $n^{\text{ten}}$ Grades der Variablen $x, y, \ldots$, deren Coëfficienten ganze rationale Functionale sind. Bezeichnen wir die absolute Norm von $\delta$ mit $D$, so ist
\Weq{e-2-139-2}{2}{N(\delta) = D\,E(x, y, \ldots) = D\,E,}
und darin ist $E(x, y, \ldots) = E$ eine ganze rationale Function der Variablen $x, y, \ldots$ und im Allgemeinen eine gebrochene Function der in $\alpha, \beta, \ldots$ vorkommenden Variablen, jedenfalls aber eine \emph{rationale Einheit} [\Go{\Here-e-2-136-2}{\S.\,136, (2)}].

\NFolio{2}{513}Wir wollen jetzt unter $x_0, y_0, \dots$ irgend welche ganze rationale Zahlen verstehen. Dann ist auch
\[\delta_0 = \alpha x_0 + \beta y_0 + \cdots\]
ein ganzes Functional, und wir wollen beweisen, \emph{dass $\delta_0$ durch $\delta$ theilbar ist.}

Wir brauchen zu diesem Zwecke nur das ganze Functional
\[\delta t - \delta_0 = \alpha (x t - x_0) + \beta (y t - y_0) \dots\]
zu betrachten, worin $t$ eine neue Variable bedeutet. Dann ist [nach \Go{\Here-e-2-139-2}{(2)}]:
\Weq{}{3}{N (\delta t - \delta_0) = D E (x t - x_0, y t - y_0, \dots),}
oder, indem wir nach absteigenden Potenzen von $t$ ordnen:
\Weq{e-2-139-4}{4}{N (\delta t - \delta_0) = D (t^n E + t^{n-1} E_1 + t^{n-2} E_2 + \cdots),}
worin $E_1, E_2, \dots$ nach \Go{\Here-s-2-137}{\S.\,137}, 7., 8. ganze rationale Functionale sind. Setzen wir nun
\[C_1 = \frac{E_1}{E}, \quad C_2 = \frac{E_2}{E}, \cdots,\]
so sind, da $E$ eine Einheit ist, auch $C_1, C_2, \dots$ ganze rationale Functionale, und es folgt, wenn wir noch
\[\frac{\delta_0}{\delta} = \eta\]
setzen, aus \Go{\Here-e-2-139-4}{(4)}
\[N (\delta) N (t - \eta) = D E (t^n + C_1 t^{n-1} + C_2 t^{n-2} + \cdots),\]
oder wegen \Go{\Here-e-2-139-2}{(2)}
\Weq{}{5}{N (t - \eta) = t^n + C_1 t^{n-1} + C_2 t^{n-2} + \cdots}

Da diese Function nun verschwindet, wenn $t = \eta$ gesetzt wird, so folgt, dass $\eta$ ein ganzes Functional ist (\Go{\Here-s-2-137}{\S.\,137}, 2.), und damit ist bewiesen, dass $\delta_0$ durch $\delta$ theilbar ist.

Da $x_0, y_0, \dots$ beliebige ganze rationale Zahlen bedeuten können, so schliessen wir daraus, dass die Functionale $\alpha, \beta, \dots$ selbst durch $\delta$ theilbar sind, dass also $\delta$ ein gemeinsamer Theiler der Functionale $\alpha, \beta, \dots$ ist.

Andererseits ist aber auch (nach \Go{\Here-s-2-138}{\S.\,138}, 4.) $\delta$ durch jeden gemeinsamen Theiler von $\alpha, \beta, \dots$ theilbar, und $\delta$ hat also die charakteristischen Eigenschaften des \emph{grössten gemeinschaftlichen Theilers} von $\alpha, \beta, \dots$ Dieselben Eigenschaften kommen aber nach \Go{\Here-s-2-138}{\S.\,138}, 7. jedem\Sic{2x313} mit $\delta$ associirten Functional zu, und ebenso sind auch zwei Functionale $\delta, \delta'$, die diese doppelte Eigenschaft
\NFolio{2}{514}haben, durch einander theilbar, also associirt, und wir stellen also die Definition auf:

1. \emph{Das Functional $\delta = \alpha x + \beta y + \cdots$ und jedes damit associirte Functional heisst grösster gemeinschaftlicher Theiler von $\alpha, \beta, \dots$}

Wenn $\delta$ eine Einheit ist, so sagen wir auch, $\alpha, \beta, \dots$ seien ohne gemeinsamen Theiler, denn dann giebt es ausser den Einheiten kein ganzes Functional, das in allen $\alpha, \beta, \dots$ aufgeht.

2. \emph{Zwei Functionale $\alpha, \beta$, die keinen gemeinsamen Theiler haben, für die also $\alpha x + \beta y$ eine Einheit ist, heissen relative \Example{125}Primfunctionale oder theilerfremd.}

Aus diesen Definitionen ergeben sich sehr einfach folgende Sätze:

3. \emph{Wenn ganze Functionale $\xi, \eta, \dots$ in $\Omega$ existiren, derart, dass}
\[\alpha \xi + \beta \eta + \cdots = \varepsilon\]
\emph{eine Einheit ist, so sind die ganzen Functionale $\alpha, \beta, \dots$ ohne gemeinsamen Theiler}.

Denn haben $\alpha, \beta, \dots$ einen gemeinsamen Theiler $\delta$, so ist (nach \Go{\Here-s-2-138}{\S.\,138}) $\delta$ auch Theiler von $\alpha \xi + \beta \eta + \cdots$, und $\delta$ muss also auch eine Einheit sein.

4. \emph{Sind $\alpha, \beta, \gamma$ drei ganze Functionale und ist $\alpha$ relativ prim zu $\beta$ und zu $\gamma$, so ist $\alpha$ auch relativ prim zu $\beta \gamma$.}

Denn nach Voraussetzung sind, wenn $x, y, u, v$ vier Variable sind,
\[\varepsilon = \alpha x + \beta y, \quad \varepsilon_1 = \alpha u + \gamma v\]
Einheiten. Demnach ist auch
\[\alpha (\alpha u x + \gamma v x + \beta u y) + \beta \gamma v y = \varepsilon \varepsilon_1\]
eine Einheit. Da aber $\alpha u x + \gamma v x + \beta u y$ und $v y$ ganz sind, so folgt nach dem Satze 3., dass $\alpha$ und $\beta \gamma$ relativ prim sind.

Hieran schliesst sich der Beweis des folgenden sehr wichtigen Satzes:

5. \emph{Sind $\alpha, \beta, \mu$ ganze Functionale, $\alpha$ relativ prim zu $\beta$ und $\alpha \mu$ durch $\beta$ theilbar, so ist $\mu$ durch $\beta$ theilbar.}

\NFolio{2}{515}Denn nach der Voraussetzung über $\alpha, \beta$ ist
\[\alpha x + \beta y = \varepsilon\]
eine Einheit. Durch Multiplication mit $\mu$ folgt daraus
\[\alpha \mu x + \beta \mu y = \varepsilon \mu,\]
und da $\alpha \mu$ und $\beta \mu$ nach Voraussetzung durch $\beta$ theilbar sind, so ist auch $\varepsilon \mu$ und folglich auch das mit $\varepsilon \mu$ associirte $\mu$ durch $\beta$ theilbar.

\WSec{2}{140}{Primfunctionale im Körper $\Omega$.}{Primfunctionale im Körper Ω.}
Durch die Sätze des vorigen Paragraphen haben wir die Hülfsmittel gewonnen, um die Gesetze der Theilbarkeit der ganzen Functionale im Körper $\Omega$ genau auf demselben Wege abzuleiten, den man in den Elementen der Arithmetik auf die natürlichen ganzen Zahlen anwendet. Wir definiren folgendermaassen:

1. \emph{Ein ganzes Functional $\pi$ des Körpers $\Omega$, welches keine Einheit ist, heisst ein Primfunctional, wenn es ausser durch die Einheiten nur noch durch die mit ihm selbst associirten Functionale theilbar ist. Jedes ganze Functional in $\Omega$, das ausser diesen noch andere Theiler hat, heisst zusammengesetzt.}

Der Begriff des Primfunctionales ist hiernach wesentlich von dem Körper $\Omega$ abhängig. Es können sehr wohl die Primfunctionale eines Körpers in einem anderen erweiterten Körper zusammengesetzt sein.

Wenn $\omega$ ein beliebiges ganzes und $\pi$ ein Primfunctional des Körpers $\Omega$ ist, so sind nur zwei Fälle möglich: entweder $\omega$ ist relativ prim zu $\pi$ oder $\omega$ ist durch $\pi$ theilbar; denn ein gemeinschaftlicher Theiler von $\omega$ und $\pi$ kann nur entweder eine Einheit oder mit $\pi$ associirt sein, und im letzteren Falle ist $\omega$ durch $\pi$ theilbar. Daraus ergiebt sich der Satz:

2. \emph{Wenn das Product $\alpha \beta$ zweier ganzer Functionale $\alpha, \beta$ in $\Omega$ durch ein Primfunctional $\pi$ theilbar ist, so muss einer der beiden Factoren durch $\pi$ theilbar sein.}

\NFolio{2}{516}Denn wenn $\alpha$ und $\beta$ beide nicht durch $\pi$ theilbar, also beide relativ prim zu $\pi$ sind, so ist nach \Go{\Here-s-2-139}{\S.\,139}, 4. auch $\alpha \beta$ relativ prim zu $\pi$.

Es ergiebt sich daraus durch wiederholte Anwendung, dass, wenn ein Product aus \emph{mehreren} Factoren durch $\pi$ theilbar ist, mindestens einer der Factoren durch $\pi$ theilbar sein muss.

3. \emph{Die kleinste natürliche ganze Zahl $p$, die durch ein Primfunctional $\pi$ in $\Omega$ theilbar ist, ist eine \Example{102}natürliche Primzahl, und die absolute Norm von $\pi$ ist eine Potenz von $p$. Jede durch $\pi$ theilbare ganze rationale Zahl ist auch durch $p$ theilbar.}

Nach \Go{\Here-s-2-138}{\S.\,138}, 13. giebt es natürliche Zahlen, die durch $\pi$ theilbar sind. Die kleinste unter ihnen, $p$, kann nicht in zwei natürliche Factoren, die grösser als 1 sind, zerlegbar sein; denn ist $p = p_1 p_2$, so muss entweder $p_1$ oder $p_2$ durch $\pi$ theilbar sein (nach 2.). Ist aber keiner der Factoren $p_1, p_2 = 1$, so sind sie beide kleiner als $p$, was der Voraussetzung über $p$ widerspricht. Folglich ist $p$ eine natürliche Primzahl. Dass jede durch $\pi$ theilbare natürliche Zahl $m$ durch $p$ theilbar ist, haben wir schon im \Go{\Here-s-2-138}{\S.\,138}, 13. bewiesen.

Setzen wir nun
\Weq{}{1}{p = \pi \omega,}
so ist $\omega$ ein ganzes Functional, und wenn wir beiderseits die absoluten Normen nehmen, so folgt, da die absolute Norm einer natürlichen Zahl die $n^{\text{te}}$ Potenz dieser Zahl ist:
\Weq{}{2}{p^n = N_a (\pi) N_a (\omega).}

Hieraus folgt der zweite Theil unseres Satzes, dass die natürliche ganze Zahl $N_a (\pi)$ eine Potenz von $p$ ist.

Setzen wir demnach
\Weq{e-2-140-3}{3}{N_a (\pi) = p^f,}
so ist $f$ eine Zahl, die nur einen der Werthe $1, 2, 3, \dots, n$ haben kann, wenn $n$ den Grad des Körpers $\Omega$ bedeutet.

Die Zahl $f$ heisst der \emph{Grad} des Primfunctionals $\pi$.

\WSec{2}{141}{Zerlegung der ganzen und gebrochenen Functionale in Primfactoren.}{Zerlegung der ganzen und gebrochenen Functionale in Primfactoren.}
1. \emph{Jedes von Null verschiedene ganze Functional $\omega$ des Körpers $\Omega$, das keine Einheit ist, ist durch ein Primfunctional theilbar.}

\NFolio{2}{517}Wenn $\omega$ prim ist, so ist der Satz evident, weil $\omega$ durch sich selbst theilbar ist. Wenn aber $\omega$ nicht prim ist, so ist es durch ein ganzes Functional $\omega_1$ theilbar, das weder eine Einheit, noch mit $\omega$ associirt ist. Ist also
\Weq{e-2-141-1}{1}{\omega = \omega_1 \alpha,}
so ist weder $\omega_1$ noch $\alpha$ eine Einheit. Aus \Go{\Here-e-2-141-1}{(1)} folgt aber
\[N_a(\omega) = N_a(\omega_1)\, N_a(\beta),
\Sic{2x314}\]
und da $N_a(\beta)$ grösser als 1 ist, so ist
\Weq{}{2}{N_a(\omega_1) < N_a(\omega).}

Wenn $\omega_1$ noch nicht prim ist, so kann man denselben Schluss auf $\omega_1$ anwenden und findet einen Theiler $\omega_2$ von $\omega_1$ derart, dass
\Weq{}{3}{N_a(\omega_2) < N_a(\omega_1) < N_a(\omega)}
ist. Da es aber nur eine endliche Anzahl natürlicher Zahlen giebt, die kleiner sind als $N_a(\omega)$, so muss die Reihe der Functionale $\omega, \omega_1, \omega_2, \ldots$ abbrechen, und dies ist nur möglich, wenn das letzte von ihnen ein Primfunctional ist, wodurch der Satz 1. bewiesen ist.

2. \emph{Jedes ganze von Null und von den Einheiten verschiedene Functional $\omega$ im Körper $\Omega$ kann in eine endliche Anzahl von Primfactoren zerlegt werden}.

Ist nämlich $\pi_1$ ein Primfactor von $\omega$ und
\Weq{}{4}{\omega = \pi_1 \omega_1,}
so ist, da $N_a(\pi_1) > 1$ ist,
\[N_a(\omega) > N_a(\omega_1).\]

Ist $\omega_1$ keine Einheit, so ist es durch ein Primfunctional $\pi_2$ theilbar, und aus
\[\omega_1 = \pi_2 \omega_2\]
folgt
\[N_a(\omega_1) > N_a(\omega_2).\]

Fährt man so fort, so erhält man eine Reihe ganzer Functionale $\omega_1, \omega_2, \ldots$, deren absolute Normen fortwährend abnehmen, und diese Reihe bricht also mit einer Einheit ab. Ist $\pi_\nu$ die letzte von ihnen, die keine Einheit ist, so ist $\pi_\nu$ selbst ein Primfunctional, und es folgt
\Weq{}{5}{\omega = \pi_1 \pi_2 \ldots \pi_\nu,}
w.\,z.\,b.\,w.

\NFolio{2}{518}3. \emph{Ein ganzes Functional $\omega$ im Körper $\Omega$ ist nur auf eine Weise in Primfactoren zerlegbar, wenn associirte Primfactoren als nicht verschieden betrachtet werden. Associirte Functionale enthalten dieselben Primfactoren.}

Nehmen wir nämlich an, es seien die beiden Producte von Primfactoren
\Weq{}{6}{\pi_1 \pi_2 \ldots \pi_\nu, \qquad \varkappa_1 \varkappa_2 \ldots \varkappa_\mu}
mit einander associirt, so ist das Product $\pi_1 \pi_2 \ldots \pi_\nu$ durch den Primfactor $\varkappa_1$ theilbar, und es muss daher, nach \Go{\Here-s-2-140}{\S.\,140}, 2., einer der Factoren, etwa $\pi_1$, durch $\varkappa_1$ theilbar und folglich mit $\varkappa_1$ associirt sein. Dann sind auch die Producte
\[\pi_2 \ldots \pi_\nu, \qquad \varkappa_2 \ldots \varkappa_\mu\]
associirt, und folglich ist einer der Factoren des ersten Productes, etwa $\pi_2$, durch $\varkappa_2$ theilbar und daher mit $\varkappa_2$ associirt. So kann man weiter schliessen, und es ergiebt sich, dass nicht nur die Anzahl der $\varkappa$ mit der Anzahl der $\pi$ übereinstimmen muss, sondern dass auch die $\varkappa$ einzeln den $\pi$ associirt sind.

Unter den Primfactoren eines ganzen Functionales $\omega$ kann derselbe mehrmals vorkommen, und diese einander gleichen (oder associirten) Factoren können zu einer Potenz zusammengefasst werden. Ist $\omega$ durch $\pi^h$ theilbar, so sagen wir, \emph{das Primfunctional $\pi$ geht $h$ mal in $\omega$ auf.}

Hiernach hat es einen ganz bestimmten Sinn, wenn von \emph{den Primfactoren} eines ganzen Functionales gesprochen wird. Wir folgern noch aus dem Bewiesenen:

4. \emph{Ein ganzes Functional $\alpha$ ist dann und nur dann durch ein anderes $\beta$ theilbar, wenn alle Primfactoren von $\beta$ unter den Primfactoren von $\alpha$ vorkommen, und jeder von ihnen mindestens so oft in $\alpha$ aufgeht, als in $\beta$.}

Denn ist $\alpha$ durch $\beta$ und $\beta$ durch $\pi^h$ theilbar, so ist auch $\alpha$ durch $\pi^h$ theilbar.

Sind $\alpha, \beta, \ldots$ ganze Functionale, $\pi_1, \pi_2, \ldots$ verschiedene Primfunctionale, $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ Einheiten, so können wir Exponenten $a_1, a_2, \ldots, b_1, b_2, \ldots$ so bestimmen, dass
\Weq{}{7}{\begin{aligned}
\varepsilon_1 \alpha &= \pi_1^{a_1} \pi_2^{a_2} \ldots \\
\varepsilon_2 \beta &= \pi_1^{b_1} \pi_2^{b_2} \ldots \\
&\ldots\ldots\ldots\ldots
\end{aligned}}
\NFolio{2}{519}wird, falls wir den Exponenten gleich Null setzen, wenn einer der Primfactoren in dem betreffenden Functionale nicht aufgeht. Ein gemeinsamer Theiler der Zahlen $\alpha, \beta, \ldots$ kann keine anderen Primfactoren als $\pi_1, \pi_2, \ldots$ enthalten, und jeder gemeinsame Theiler von $\alpha, \beta, \ldots$ hat die Form
\Weq{e-2-141-8}{8}{\varepsilon \delta = \pi_1^a \pi_2^b \ldots,}
worin $a$ nicht grösser als die kleinste der Zahlen $a_1, b_1, \ldots$ sein darf, $b$ nicht grösser als die kleinste der Zahlen $a_2, b_2, \ldots$ u.\,s.\,f.

Ist $a$ die kleinste unter den Zahlen $a_1, b_1, \ldots$, $b$ die kleinste unter den Zahlen $a_2, b_2, \ldots$, so ist die in \Go{\Here-e-2-141-8}{(8)} dargestellte Zahl $\delta$ der grösste gemeinschaftliche Theiler der Zahlen $\alpha, \beta, \ldots$ In Worten ausgedrückt:

Man erhält den grössten gemeinschaftlichen Theiler mehrerer ganzer Functionale $\alpha, \beta, \ldots$, wenn man ein Product aus Primfactoren bildet, in das man jeden Primfactor so oft aufnimmt, als er in jeder der Zahlen $\alpha, \beta, \ldots$ aufgeht.

Zwei Zahlen sind relativ prim, wenn sie keinen gemeinschaftlichen Primfactor enthalten.

Dem entsprechend definiren wir als das \emph{kleinste gemeinschaftliche Multiplum} $\mu$ der Functionale $\alpha, \beta, \ldots$ ein Product aus Primfactoren, in das wir einen Factor $\pi$ so oft aufnehmen, dass er in keinem der Functionale $\alpha, \beta, \ldots$ öfter als in $\mu$ aufgeht. Dieses Functional $\mu$ hat dann, ebenso wie jedes mit $\mu$ associirte Functional, die doppelte, und, wie wir hinzufügen können, charakteristische Eigenschaft, dass es durch jedes der Functionale $\alpha, \beta, \ldots$ theilbar ist, und dass jedes andere Functional, das durch $\alpha, \beta, \ldots$ theilbar ist, auch durch $\mu$ theilbar ist.

Das kleinste gemeinschaftliche Multiplum zweier relativer Primfunctionale ist ihr Product.

Man kann diese Sätze anwenden, um gebrochene Functionale in der \emph{einfachsten Gestalt} oder als \emph{reducirte Brüche} darzustellen, indem man Zähler und Nenner in ihre Primfactoren zerlegt und den grössten gemeinschaftlichen Theiler weghebt. Zähler und Nenner eines reducirten Bruches sind durch den Bruch selbst völlig bestimmt, abgesehen von einem gemeinschaftlichen Einheitsfactor, der unbestimmt bleibt.

Ebenso kann man eine beliebige Zahl gegebener Brüche auf gemeinsamen Nenner, den Hauptnenner, bringen, indem man ein gemeinsames Multiplum aller\Sic{2x315} gegebenen Nenner als gemeinschaftlichen Nenner wählt.

\NFolio{2}{520}Sind die gegebenen Functionale wirkliche Brüche, d.\,h. reduciren sie sich nicht alle auf ganze Functionale, so muss der gemeinsame Nenner wenigstens einen Primfactor enthalten, der nicht in allen Zählern vorkommt.

Alles das ist in vollkommener Uebereinstimmung mit den Regeln der elementaren Arithmetik, und auch die Beweismethoden, die wir hier angewandt haben, sind wesentlich dieselben, die dort gebraucht werden. Der Kernpunkt der Deduction ist einerseits die weitgehende Verallgemeinerung des Begriffes der Einheit, andererseits die darauf gegründete Definition des grössten gemeinschaftlichen Theilers im \Go{\Here-s-2-139}{\S.\,139}.

\WSec{2}{142}{Ganze Functionen im Körper $\overline{\Omega}$.}{Ganze Functionen im Körper Ω.}
Die Hülfsmittel, über die wir jetzt verfügen, reichen aus, um die Schlussweise, deren wir uns im \Go{\Here-s-1-2}{\S.\,2} des ersten Bandes zum Beweis des Gauss'schen Satzes bedient haben, auf die Functionale anzuwenden.

In der That ist ja der Satz, auf den sich jener Beweis wesentlich stützt, dass ein Product zweier ganzer Zahlen nur dann durch eine Primzahl theilbar ist, wenn diese Primzahl in einem der Factoren aufgeht, auch für die jetzt eingeführten Primfunctionale als gültig erwiesen.

Wir können demnach, indem wir dem erwähnten Beweise Schritt für Schritt folgen, den Satz als erwiesen ansehen:

1. \emph{Wenn zwei ganze Functionen einer Variablen $t$ der Grade $h$ und $k$:}
\[\varphi = \alpha_0 t^h + \alpha_1 t^{h-1} + \cdots + \alpha_h\]
\[\Tight \psi = \beta_0 t^k + \beta_1 t^{k-1} + \cdots + \beta_k,\]
\emph{deren Coëfficienten ganze Functionale sind, die die Variable $t$ nicht enthalten, ein Product}
\[\chi = \gamma_0 t^{h+k} + \gamma_1 t^{h+k-1} + \cdots + \gamma_{h+k}\]
\emph{haben, in dem die Coëfficienten $\gamma_0,\Br  \gamma_1,\Br  \ldots,\Br  \gamma_{h+k}$ einen gemeinschaftlichen Primtheiler $\pi$ haben, so muss $\pi$ entweder in allen Coëfficienten von $\varphi$ oder in allen Coëfficienten von $\psi$ aufgehen.}

\NFolio{2}{521}Aus diesem Satze ziehen wir hier eine wichtige Folgerung:

Die Functionen
\Weq{}{1}{\varphi = \varphi_0 t^h + \varphi_1 t^{h-1} + \cdots + \varphi_h,}
in denen die Coëfficienten $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ ganze oder gebrochene Functionale in $\Omega$ sind, aber von den Variablen $t$ frei\Sic{2x316} angenommen werden, gehören selbst zu den Functionalen im Körper $\Omega$. Von ihnen gilt der Satz:

2. \emph{Ein Functional $\varphi$ ist nur dann ganz, wenn die Coëfficienten $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ ganze Functionale sind.}

Um ihn zu beweisen, nehmen wir an, es seien $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ nicht alle zugleich ganz. Bestimmen wir ihren Hauptnenner $\mu$ und setzen
\[\mu\varphi_0 = \alpha_0, \quad \mu\varphi_1 = \alpha_1, \quad \ldots, \quad \mu\varphi_h = \alpha_h,\]
so sind $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ ganze Functionale, und $\mu$ enthält wenigstens einen Primfactor $\pi$, der nicht zugleich in allen Zählern $\alpha_0,\Br ,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ aufgeht
(vgl. den Schluss des vor. Paragraphen).

Dann ist die Function
\Weq{}{2}{\chi = \mu\varphi = \alpha_0 t^h + \alpha_1 t^{h-1} + \cdots + \alpha_h,}
deren Coëfficienten nun ganz sind, gewiss ein ganzes Functional.

Nehmen wir nun an, es sei $\varphi$ selbst ganz, so ist $\mu\varphi$ durch $\pi$ theilbar, während doch nicht sämmtliche Coëfficienten $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ durch $\pi$ theilbar sind. Wenn nun $\varphi$ ein ganzes Functional ist, so genügt es einer Gleichung von der Form
\Weq{e-2-142-3}{3}{\varphi^m = C_1 \varphi^{m-1} + C_2 \varphi^{m-2} + \cdots + C_m,}
in der die Coëfficienten $C_1, C_2, \ldots, C_m$ ganze rationale Functionale sind.

Diese Functionale setzen wir nach \Go{\Here-e-2-136-2}{\S.\,136, (2)} in die Form
\[C_1 = \frac{a_1 E_1}{E}, \quad C_2 = \frac{a_2 E_2}{E}, \quad \ldots, \quad C_m = \frac{a_m E_m}{E},\]
worin $a_1, a_2, \ldots, a_m$ die absoluten Werthe von $C_1, C_2, \ldots, C_m$, also natürliche ganze Zahlen (oder Null), und $E, E_1, \ldots, E_m$ primitive ganze Functionen, also Einheiten, sind.

Dann ergiebt die Gleichung \Go{\Here-e-2-142-3}{(3)}:
\[E\varphi^m = a_1 E_1 \varphi^{m-1} + a_2 E_2 \varphi^{m-2} + \cdots + a_m E_m,\]
und durch Multiplication mit $\mu^m$:
\Weq{e-2-142-4}{4}{E\chi^m = \mu\left(a_1 E_1 \chi^{m-1} + a_2 E_2 \mu \chi^{m-2} + \cdots + a_m E_m \mu^{m-1}\right).}

\NFolio{2}{522}Hier stehen nun rechter und linker Hand ganze Functionen von $t$, deren Coëfficienten ganze Functionale sind. Auf der rechten Seite haben alle diese Coëfficienten den Factor $\mu$, also auch den Factor $\pi$, während nach Voraussetzung nicht alle Coëfficienten von $\chi$ diesen Factor haben. Da $E$ eine Einheit ist, so enthalten auch die Coëfficienten von $E$ den Factor $\pi$ nicht, und folglich können nach dem Satze 1. auch die Coëfficienten von $E\chi^m$ nicht alle durch $\pi$ theilbar sein, was doch die Gleichung \Go{\Here-e-2-142-4}{(4)} verlangen würde. Daraus ergiebt sich, dass unsere Annahme, $\varphi$ sei ganz, $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ dagegen nicht alle ganz, unstatthaft ist, und der Satz 2. ist somit bewiesen.

Nehmen wir nun an, in $\varphi$ seien die Coëfficienten $\varphi_0, \varphi_1, \ldots$ selbst wieder ganze Functionen einer Variablen, und wenden den Satz 2. wiederholt darauf an, so gelangen wir zu dem Schlusse:

3. \emph{Eine ganze rationale Function beliebig vieler Veränderlicher, deren Coëfficienten Zahlen oder Functionale mit anderen Variablen sind, ist nur dann ein ganzes Functional, wenn die Coëfficienten ganz sind.}

Wir können jedes Functional $\omega$ als Quotienten zweier ganzer Functionen in der Weise darstellen, dass der Nenner eine primitive Function im Körper $R$ wird.

Denn sind $\varphi, \psi$ ganze Functionen in $\Omega$, und ist
\[\omega = \frac{\varphi}{\psi}, \quad N(\psi) = \psi\psi',\]
so können wir den Bruch $\omega$ durch $\psi'$ erweitern und erhalten im Nenner eine ganze Function mit rationalen Coëfficienten. Den Theiler dieser Function können wir dann zum Zähler von $\omega$ rechnen, und erhalten, wenn $E$ eine primitive Function, $\chi$ eine ganze Function in $\Omega$ bedeutet:
\[E\omega = \chi,\]
d.\,h. man kann jedes Functional $\omega$ in $\Omega$ durch Multiplication mit einer primitiven Function $E$ in eine ganze Function der Variablen verwandeln, deren Coëfficienten Zahlen in $\Omega$ sind.

Mit Zuziehung des Satzes 3. ergiebt sich hieraus:

4. \emph{Jedes ganze Functional $\omega$ im Körper $\Omega$ ist associirt mit einer ganzen Function $\chi$, deren Coëfficienten}
\NFolio{2}{523}\emph{ganze Zahlen in $\Omega$ sind, und geht durch Multiplication mit einem rationalen Functional, welches eine Einheit ist, in $\chi$ über.}

\WSec{2}{143}{Die Primfactoren der Zahlen des Körpers $\Omega$.}{Die Primfactoren der Zahlen des Körpers Ω.}
Da unter den Functionalen des Körpers $\Omega$ auch die Zahlen enthalten sind, so ergiebt sich aus den Resultaten des \Go{\Here-s-2-141}{\S.\,141}, dass sich auch die ganzen Zahlen des Körpers $\Omega$ in Primfactoren zerlegen lassen, aber in Primfactoren, die im Allgemeinen nicht Zahlen, sondern Functionale sind. Es ist aber nicht ausgeschlossen, dass in besonderen Fällen unter den Primfunctionalen auch Zahlen auftreten können, die dann \emph{Primzahlen} des Körpers $\Omega$ heissen.

Alle Gleichungen zwischen Functionalen sind in letzter Instanz identische Gleichungen zwischen ganzen rationalen Functionen und lösen sich in eine Reihe von Gleichungen zwischen Zahlen auf. Sie bleiben also richtig, wenn für die Variablen andere Zeichen gesetzt werden.

Es folgt daraus, dass ein ganzes Functional, eine Einheit, ein Primfunctional nicht aufhören, ganze Functionale, Einheiten, Primfunctionale zu sein, wenn für die Variablen andere Symbole gesetzt werden.

Zerlegen wir also eine Zahl in ihre Primfactoren, so können, wenn unter diesen Primfactoren Functionale vorkommen, in der diese Zerlegung darstellenden Gleichung die Variablen durch beliebige andere Variable ersetzt werden, und daraus folgt die Verallgemeinerung:

1. \emph{Man kann die Primfactoren eines ganzen Functionals $\omega$ so darstellen, dass sie die Variablen, von denen $\omega$ abhängt, nicht enthalten.}

Denn jedes ganze Functional $\omega$ ist Theiler von Zahlen, sogar von rationalen Zahlen, z.\,B. von der absoluten Norm von $\omega$. Die Primfactoren von $\omega$ sind daher unter den Primfactoren einer dieser Zahlen zu suchen und können also durch Variable dargestellt werden, die von den in $\omega$ vorkommenden verschieden sind.

\NFolio{2}{524}Nach \Go{\Here-s-2-142}{\S.\,142}, 4. können wir, wenn $\omega$ ein gegebenes ganzes Functional, $E$ eine Einheit, $\varphi$ eine ganze Function in $\Omega$ ist, setzen:
\Weq{}{1}{E\omega = \varphi(x, y, \ldots).}

Wenn wir andererseits $\omega$ in seine Primfactoren zerlegen, so können wir nach 1. diese Primfactoren von den Variablen $x, y, \ldots$ frei annehmen, und wenn wir wieder das Product dieser Primfactoren bilden, so erhalten wir eine mit $\omega$ associirte Zahl $\omega_1$\Sic{2x317}, die von den Variablen $x, y, \mathinner{.\,.}$ frei ist.

Ordnen wir den Quotienten $\varphi : \omega_1$, der eine ganze Zahl (sogar eine Einheit) ist\Sic{2x318}, nach den Variablen $x, y, \ldots$, so schliessen wir aus \Go{\Here-s-2-142}{\S.\,142}, 3., dass alle Coëfficienten der Function $\varphi$ durch $\omega_1$ und folglich auch durch $\omega$ und $\varphi$ theilbar sind.

Wenn andererseits alle Coëfficienten von $\varphi$ durch irgend einen Factor $\delta$ in $\Omega$ theilbar sind, so ist auch $\varphi$ durch $\delta$ theilbar, und daraus ergiebt sich:

2. \emph{Eine ganze Function $\varphi$ mit ganzen Zahlen als Coëfficienten ist der grösste gemeinschaftliche Theiler aller ihrer Coëfficienten.}

Die ganze Zahl $\varphi$ geht also\Sic{2x319} nach \Go{\Here-s-2-139}{\S.\,139} in eine associirte Zahl über, wenn die einzelnen Potenzen und Producte der Variablen durch je eine Variable ersetzt werden. Daraus ergiebt sich auch als Corollar, dass jedes Functional $\omega$ in ein associirtes übergeht, wenn die Variablen irgendwie anders bezeichnet werden.

Es ist nun der folgende wichtige Satz zu beweisen:

3. \emph{Ist $\omega$ ein beliebiges ganzes Functional, so kann man eine durch $\omega$ theilbare Zahl $\alpha$ so wählen, dass der Quotient $\alpha : \omega$ zu einem beliebig gegebenen Functionale $\mu$ relativ prim ist.}

Wir beweisen zunächst, dass es eine ganze Zahl $\alpha$ giebt, die durch $\omega$, aber nicht durch $\omega\pi$ theilbar ist, wenn $\pi$ ein beliebiges Primfunctional ist.

Bilden wir nämlich nach \Go{\Here-s-2-142}{\S.\,142}, 4. eine mit $\omega$ associirte ganze Function $\varphi$, so sind die Coëfficienten dieser Function zwar alle durch $\omega$, aber nicht alle durch $\omega\pi$ theilbar, weil sonst auch $\varphi$ und mithin $\omega$ selbst durch $\omega\pi$ theilbar wäre, was nicht möglich ist. Es giebt also unter den Coëfficienten von $\varphi$ wenigstens einen, der die verlangte Eigenschaft hat.

\NFolio{2}{525}Es sei jetzt $\pi_1, \pi_2, \pi_3, \ldots$ eine beliebige Anzahl von einander verschiedener gegebener Primfunctionale. Wir setzen
\[\omega_1 = \omega\pi_2\pi_3\ldots, \quad \omega_2 = \omega\pi_1\pi_3\ldots, \quad \omega_3 = \omega\pi_1\pi_2\ldots,\]
und bestimmen nach dem, was soeben bewiesen ist, die ganzen Zahlen $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \ldots$ in $\Omega$, so dass
\[\begin{array}{l}
\alpha_1 \text{ theilbar wird durch } \omega_1 \text{, aber nicht durch } \omega_1\pi_1\\
\alpha_2 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_2 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_2\pi_2\\
\alpha_3 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_3 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_3\pi_3\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{array}\]
und leiten daraus die ganze Zahl
\[\alpha = \alpha_1 + \alpha_2 + \alpha_3 + \cdots\]
ab. Diese Zahl ist offenbar theilbar durch $\omega$, da alle Summanden $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \ldots$ durch $\omega$ theilbar sind. Sie ist aber nicht theilbar durch $\omega\pi_1$, weil zwar $\alpha_2, \alpha_3, \ldots$, nicht aber $\alpha_1$ durch $\omega\pi_1$ theilbar ist; und ebenso ist sie nicht durch $\omega\pi_2, \omega\pi_3, \ldots$ theilbar. Wenn wir also
\[\alpha = \omega\eta\]
setzen, so ist $\eta$ ein ganzes Functional, das nicht durch $\pi_1, \pi_2, \pi_3, \ldots$ theilbar ist, und das daher, wenn $\pi_1, \pi_2, \pi_3, \ldots$ die von einander verschiedenen Primfactoren von $\mu$ sind, relativ prim zu $\mu$ ist.

Nehmen wir nun beliebig eine durch $\omega$ theilbare ganze Zahl $\beta$ in $\Omega$ an und setzen $\beta = \omega\mu$, dann können wir $\alpha = \omega\eta$ so bestimmen, dass $\eta$ relativ prim zu $\mu$ wird, und dann ist $\omega$ der grösste gemeinschaftliche Theiler von $\alpha$ und $\beta$. Daraus folgt:

4. \emph{Jedes ganze Functional $\omega$ des Körpers $\Omega$ ist der grösste gemeinschaftliche Theiler zweier ganzer Zahlen, und folglich ist $\omega$ associirt mit einer binären Linearform $\alpha x + \beta y$, in der $\alpha$ und $\beta$ ganze Zahlen sind.}

\Strich

Es mag hier noch eine allgemeine, auf ein anderes Gebiet hinübergreifende Bemerkung ihren Platz finden.

Es ist das Hauptergebniss dieses Abschnittes, dass sich die ganzen algebraischen Zahlen in einem bestimmten Körper in eindeutiger Weise in Primfactoren zerlegen lassen, genau in derselben Weise, wie dies bei den ganzen rationalen Zahlen bekannt ist; freilich aber nur dadurch, dass der Inhalt des Körpers
\NFolio{2}{526}(durch Adjunction von Variablen) vergrössert wird. Es entsteht so ein erweiterter Körper, in dem die Gesetze der Zerlegbarkeit rein gelten.

Den Ausgangspunkt der Definitionen bildete der Körper $R$ der rationalen Zahlen, und wenn wir uns Rechenschaft darüber geben wollen, auf welchen Eigenschaften des Körpers $R$ die Möglichkeit dieser Erweiterung beruht, so finden wir, dass es einerseits die Existenz der ganzen Zahlen in $R$, andererseits die eindeutige Zerlegbarkeit dieser ganzen Zahlen in Primfactoren ist, die allein bei der ganzen Deduction benutzt wurden. Wenn wir also an Stelle des Körpers $R$ irgend einen anderen Körper treten lassen, dem diese beiden Eigenschaften zukommen, so werden wir dieselben Folgerungen ziehen können. Nehmen wir für $R$ einen anderen algebraischen Zahlkörper, so bekommen wir freilich nichts Neues, wohl aber, wenn wir z.\,B. an Stelle des Körpers $R$ den Körper der rationalen Functionen einer Variablen setzen, dem ja die beiden fundamentalen Eigenschaften auch zukommen. So gewinnen wir einen Ausgangspunkt für die Theorie der algebraischen Functionen einer Variablen\footnote{Vergl. Dedekind-Weber, Theorie der algebraischen Functionen einer Veränderlichen. Crelle's Journal, Bd.~92.}.

\UnitStart{c-2-17}{2}{Abschnitt 17. Theorie der algebraischen Körper.}{Band II, Abschnitt 17}
\NextFolio{2}{527}\ChapterHead{Siebzehnter Abschnitt.}{Theorie der algebraischen Körper.}
\WSec{2}{144}{Basis eines algebraischen Zahlkörpers. Discriminanten.}{Basis eines algebraischen Zahlkörpers. Discriminanten.}
Es sei
\Weq{e-2-144-1}{1}{f(\Theta) = \Theta^n + a_1\Theta^{n-1} + \cdots + a_n = 0}
die irreducible Gleichung $n^{\text{ten}}$ Grades mit rationalen Coëfficienten $a_1, a_2, \ldots, a_n$, die uns einen algebraischen Körper $\Omega = R(\Theta)$ definirt. Der Körper $\Omega$ ist dann der Inbegriff aller Zahlen der Form
\Weq{e-2-144-2}{2}{\omega = h_1 + h_2\Theta + h_3\Theta^2 + \cdots + h_n\Theta^{n-1},}
worin $h_1, h_2, \ldots, h_n$ \emph{rationale Zahlen} sind. Setzen wir aber für $h_1, h_2, \ldots, h_n$ rationale Functionale, so erhalten wir aus \Go{\Here-e-2-144-2}{(2)} alle \emph{Functionale} des Körpers $\Omega$.

Betrachten wir ein beliebiges System von $n$ \emph{Zahlen}
\Weq{e-2-144-3}{3}{\omega_r = h_{1,r} + h_{2,r}\Theta + \ldots + h_{n,r}\Theta^{n-1}, \quad r = 1,2,\ldots,n}
unter der Voraussetzung, dass die Determinante
\Weq{}{4}{H = \sum \pm h_{1,1}h_{2,2}\ldots h_{n,n}}
von Null verschieden ist, so kann, wegen der Irreducibilität von $f$, eine Gleichung der Form
\Weq{e-2-144-5}{5}{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n = 0,}
in der $k_1, k_2, \ldots, k_n$ rationale Zahlen sind, nur dann bestehen, wenn diese Coëfficienten alle Null sind, und dies gilt auch dann noch, wenn in der Gleichung \Go{\Here-e-2-144-5}{(5)} für die Coëfficienten \emph{rationale Functionale} zugelassen werden.

\NFolio{2}{528}Eliminiren wir aber aus den Gleichungen \Go{\Here-e-2-144-2}{(2)} und \Go{\Here-e-2-144-3}{(3)} die Potenzen von $\Theta$, so ergiebt sich eine Relation von der Form
\Weq{e-2-144-6}{6}{\omega = k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n.}

Man kann also jede Zahl und jedes Functional des Körpers $\Omega$ in der Form \Go{\Here-e-2-144-6}{(6)} darstellen, wenn man für $k_1, k_2, \ldots, k_n$ rationale Zahlen oder Functionale setzt. Diese Darstellung ist für ein gegebenes $\omega$ [wegen \Go{\Here-e-2-144-5}{(5)}] nur auf eine Art möglich, und $\omega$ ist eine Zahl, wenn die $k_1, k_2, \ldots, k_n$ Zahlen sind, dagegen ein Functional, wenn unter den $k$ auch Functionale vorkommen.

Ein solches System von Zahlen, wie
\[\omega_1, \omega_2, \ldots, \omega_n,\]
nennen wir eine \emph{Basis des Körpers $\Omega$}. Eine solche Basis bilden auch die Potenzen von $\Theta$:
\[1, \Theta, \Theta^2, \ldots, \Theta^{n-1}.\]

Bezeichnen wir mit $\omega_{r,1},\Br  \omega_{r,2},\Br  \ldots,\Br  \omega_{r,n}$ die mit $\omega_r$ conjugirten Zahlen, so ist das Determinantenquadrat
\Weq{e-2-144-7}{7}{\Delta(\omega_1, \omega_2, \ldots, \omega_n) = (\sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n})^2}
eine symmetrische Function der conjugirten Werthe $\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_n$ und ist folglich eine \emph{rationale Zahl}.

Diese Zahl heisst die \emph{Discriminante} des Systemes $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$. Insbesondere ist
\Weq{}{8}{\Delta(1, \Theta, \Theta^2, \ldots, \Theta^{n-1}) = \begin{vmatrix} 1, & \Theta_1, & \ldots, & \Theta_1^{\,n-1}\\ 1, & \Theta_2, & \ldots, & \Theta_2^{\,n-1}\\ \multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots}\\ 1, & \Theta_n, & \ldots, & \Theta_n^{\,n-1} \end{vmatrix}^2}
die Discriminante der Gleichung \Go{\Here-e-2-144-1}{(1)} (Bd.~I, \Go{\Here-s-1-46}{\S.\,46}), für die man auch, wenn $N$ das Zeichen für die Norm ist,
\Weq{}{9}{(-1)^{\frac{n(n-1)}{2}} N f'(\Theta)}
setzen kann. Diese Zahl ist also sicher von Null verschieden. Nach dem Multiplicationssatze der Determinanten (Bd.~I, \Go{\Here-s-1-27}{\S.\,27}) ergiebt sich aus \Go{\Here-e-2-144-3}{(3)} und \Go{\Here-e-2-144-7}{(7)}:
\Weq{e-2-144-10}{10}{\Delta(\omega_1, \omega_2, \ldots, \omega_n) = H^2\Delta(1, \Theta, \Theta^2, \ldots, \Theta^{n-1}),}
woraus man schliesst, dass die Discriminante einer Basis von $\Omega$ immer von Null verschieden ist. Da $H$ eine rationale Zahl ist, so folgt, dass das Verhältniss der Discriminanten verschiedener Basen das Quadrat einer rationalen Zahl ist, und dass die
\NFolio{2}{529}Discriminanten aller Basen von $\Omega$ dasselbe Vorzeichen haben. Die Formel \Go{\Here-e-2-144-10}{(10)} zeigt auch, dass irgend ein System von $n$ Zahlen $\omega_r$ des Körpers $\Omega$ immer dann eine Basis von $\Omega$ ist, wenn das Determinantenquadrat \Go{\Here-e-2-144-7}{(7)} nicht verschwindet.

Ist $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis von $\Omega$, und bedeuten $c_{r,s}$ rationale Zahlen, so bilden auch die $n$ Zahlen
\[\omega_r' = c_{r,1}\omega_1 + c_{r,2}\omega_2 + \cdots + c_{r,n}\omega_n \qquad r = 1, 2, \ldots, n\]
eine Basis von $\Omega$, wenn die Determinante
\[C = \sum \pm c_{1,1}c_{2,2} \ldots c_{n,n}\]
nicht verschwindet, und es ist
\Weq{e-2-144-11}{11}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = C^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

Wenn wir z.\,B. die Elemente $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ einer Basis mit rationalen Coëfficienten $c_1, c_2, \ldots, c_n$ multipliciren, deren keiner verschwindet, so erhalten wir eine neue Basis
\[c_1\omega_1, c_2\omega_2, \ldots, c_n\omega_n.\]

\WSec{2}{145}{Die Minimalbasis und die Körperdiscriminante.}{Die Minimalbasis und die Körperdiscriminante.}
Nach der zuletzt gemachten Bemerkung verliert eine Basis von $\Omega$ die Eigenschaft, eine Basis zu sein, nicht, wenn man jede ihrer Zahlen mit einer von Null verschiedenen rationalen Zahl multiplicirt. Nun kann man nach \Go{\Here-s-2-133}{\S.\,133},5. jede Zahl durch Multiplication mit einer ganzen rationalen Zahl in eine ganze Zahl verwandeln, und daraus folgt, \emph{dass es Basen von $\Omega$ giebt, deren Elemente lauter ganze Zahlen sind. Die Discriminante einer solchen Basis ist eine ganze rationale Zahl.} Diese ganze rationale Zahl ist von Null verschieden. Sie ändert sich, wenn eine andere ganzzahlige Basis gewählt wird, behält aber für einen bestimmten Körper ein unverändertes Vorzeichen.

Unter all diesen ganzen Zahlen, die als Discriminanten einer ganzzahligen Basis auftreten können, und die alle in quadratischem Verhältniss zu einander stehen, muss nun eine dem absoluten Werthe nach die \emph{kleinste} sein. Diese kleinste Discriminante bezeichnen wir mit $\Delta$ und nennen sie die \Example{59}\emph{Grundzahl} oder auch die \emph{Discriminante des Körpers} $\Omega$.

\NFolio{2}{530}Dies $\Delta$ ist eine durch $\Omega$ völlig bestimmte positive oder negative, aber niemals verschwindende ganze rationale Zahl, und es giebt immer eine aus ganzen Zahlen $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ bestehende Basis von $\Omega$, deren Discriminante gleich $\Delta$ ist.

Eine solche Basis wollen wir kurz eine \Example{96}\emph{Minimalbasis von} $\Omega$ nennen.

Verstehen wir unter $k_1, k_2, \ldots, k_n$ irgend welche ganze rationale Zahlen, so ist jede Zahl von der Gestalt
\Weq{e-2-145-1}{1}{\omega = k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}
eine ganze algebraische Zahl, und wir beweisen jetzt den fundamentalen Satz:

1. \emph{Wenn $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis ist, so sind in der Form \Go{\Here-e-2-145-1}{(1)} alle ganzen Zahlen des Körpers $\Omega$ enthalten.}

Da $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis ist, so kann zunächst jede Zahl in $\Omega$ in der Form \Go{\Here-e-2-145-1}{(1)} dargestellt werden, wenn für $k_1, k_2, \ldots, k_n$ rationale Brüche zugelassen werden. Nehmen wir also an, es sei eine ganze Zahl $\omega$ in der Form
\Weq{e-2-145-2}{2}{\omega = \frac{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}{k}}
darstellbar, worin $k_1, k_2, \ldots, k_n, k$ ganze rationale Zahlen sind, so dass nicht alle $k_1, k_2, \ldots, k_n$ mit $k$ einen gemeinschaftlichen Theiler haben. Ist $p$ irgend eine in $k$ aufgehende natürliche Primzahl und $k = pk'$, so muss wenigstens einer der Coëfficienten $k_1, k_2, \ldots, k_n$ durch $p$ untheilbar sein. Es sei etwa $k_1$ durch $p$ nicht theilbar; dann lässt sich die ganze rationale Zahl $l$ so bestimmen, dass $l k_1 \equiv 1 \pmod{p}$, oder $(l k_1 - 1)$ durch $p$ theilbar wird. Es folgt dann aus \Go{\Here-e-2-145-2}{(2)}:
\Weq{}{3}{l k' \omega - \frac{l k_1 - 1}{p}\omega_1 = \frac{\omega_1 + l k_2\omega_2 + \cdots + l k_n\omega_n}{p} = \omega_1',}
und $\omega_1'$ ist gleichfalls eine ganze algebraische Zahl. Setzen wir
\Weq{}{4}{\omega_2' = \omega_2, \ldots, \omega_n' = \omega_n,}
so bilden die Zahlen $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ eine \emph{ganzzahlige Basis} von $\Omega$, weil sich die Zahlen $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ und folglich alle Zahlen $\omega$ linear durch $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ ausdrücken lassen, und die Formel \Go{\Here-e-2-144-11}{(11) des vorigen Paragraphen} ergiebt
\Weq{}{5}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = \frac{1}{p^2}\Delta(\omega_1, \omega_2, \ldots, \omega_n).}

\NFolio{2}{531}Die Discriminante $\Delta(\omega_1', \omega_2', \ldots, \omega_n')$ ist also kleiner als $\Delta(\omega_1, \omega_2, \ldots, \omega_n)$, und dies widerspricht der Annahme, dass $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis sei. Damit ist unser Satz erwiesen.

Bezeichnet man die Gesammtheit aller \emph{ganzen Zahlen} des Körpers $\Omega$ mit $\mathfrak{o}$, so erhält man alle Zahlen von $\mathfrak{o}$, und jede nur einmal, wenn man in
\Weq{}{6}{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}
die Coefficienten\Sic{2x320} $k_1, k_2, \ldots, k_n$ die sämmtlichen ganzen rationalen Zahlen durchlaufen lässt.

Aus diesem Grunde wird eine Minimalbasis von $\Omega$ auch eine \emph{Basis von $\mathfrak{o}$} genannt.

\emph{Die Discriminante einer Basis von $\mathfrak{o}$ ist gleich der Grundzahl des Körpers $\Omega$.}

Nach der Formel \Go{\Here-e-2-144-11}{(11) des vorigen Paragraphen} können wir aus einer Basis von $\mathfrak{o}$ beliebig viele andere durch lineare Substitution ableiten:
\Weq{}{7}{(\omega_1', \omega_2', \ldots, \omega_n') = C(\omega_1, \omega_2, \ldots, \omega_n),}
wenn $C$ (nach den Bezeichnungen des \Go{\Here-s-2-37}{\S.\,37}) eine lineare Substitution mit rationalen ganzzahligen Coëfficienten und der Determinante $\pm 1$ bedeutet.

Da nach der Bedeutung der Basis von $\mathfrak{o}$ alle ganzen Zahlen in $\Omega$, also auch die Elemente $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ einer zweiten Basis von $\mathfrak{o}$ linear mit ganzen rationalen Coëfficienten durch $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ darstellbar sind, so folgt auch umgekehrt, dass man durch solche lineare Substitutionen mit der Determinante $\pm 1$ aus einer Basis von $\mathfrak{o}$ alle anderen ableiten kann.

Denn ist
\[(\omega_1, \omega_2, \ldots, \omega_n) = C'(\omega_1', \omega_2', \ldots, \omega_n'),\]
so muss die zusammengesetzte Substitution $CC'$ die identische sein, und das Product beider Determinanten ist also 1, also jede von ihnen $= \pm 1$.

Da unter den Zahlen von $\mathfrak{o}$ immer die Zahl 1 enthalten ist, so kann man, wenn $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis von $\mathfrak{o}$ ist, die \emph{ganzen rationalen Zahlen} $c_1, c_2, \ldots, c_n$ so bestimmen, dass die Relation
\Weq{e-2-145-8}{8}{c_1\omega_1 + c_2\omega_2 + \cdots + c_n\omega_n = 1}
befriedigt ist.

\NFolio{2}{532}Es gilt aber auch in Bezug auf die \emph{Functionale} der Satz:

2. \emph{Wenn $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis von $\mathfrak{o}$ ist, so sind in der Form}
\Weq{e-2-145-9}{9}{\omega = u_1\omega_1 + u_2\omega_2 + \cdots + u_n\omega_n,}
\emph{in der $u_1, u_2, \ldots, u_n$ ganze rationale Functionale sind, alle ganzen Functionale in $\Omega$ enthalten.}

Denn wir haben schon oben gezeigt, dass alle Functionale überhaupt in der Form \Go{\Here-e-2-145-9}{(9)} enthalten sind, wenn die Coëfficienten $u_1, u_2, \ldots, u_n$ ganze oder gebrochene rationale Functionale sind. Wir können aber immer eine ganze primitive Function $e$ so bestimmen, dass
\[e u_1 = y_1, \; e u_2 = y_2, \; \ldots, \; e u_n = y_n\]
ganze Functionen der Variablen sind, und dann wird
\Weq{e-2-145-10}{10}{e\omega = y_1\omega_1 + y_2\omega_2 + \cdots + y_n\omega_n,}
und da $e$ eine Einheit ist, so ist $e\omega$ zugleich mit $\omega$ ganz. Da nun die Coëfficienten der Potenzen und Producte der Variablen in der Function \Go{\Here-e-2-145-10}{(10)} nach \Go{\Here-s-2-142}{\S.\,142}, 3. ganze Zahlen sein müssen, so folgt nach 1., dass die Coëfficienten in den Functionen $y_1, y_2, \ldots, y_n$ ganze rationale Zahlen sein müssen, und dass folglich $u_1, u_2, \ldots, u_n$ ganze rationale Functionale sind.

\WSec{2}{146}{Die Basen der Functionale.}{Die Basen der Functionale.}
\emph{Ist $\mu$ ein ganzes Functional des Körpers $\Omega$, so verstehen wir unter einer Basis von $\mu$ ein System von $n$ ganzen Zahlen in} $\Omega$:
\Weq{}{1}{\alpha_1, \alpha_2, \ldots, \alpha_n,}
\emph{das eine Basis des Körpers $\Omega$ ist, und dem die Eigenschaft zukommt, dass in der Form}
\Weq{e-2-146-2}{2}{\alpha = x_1\alpha_1 + x_2\alpha_2 + \cdots + x_n\alpha_n}
\emph{alle durch $\mu$ theilbaren ganzen Zahlen des Körpers $\Omega$ und keine anderen enthalten sind, wenn für $x_1, x_2, \ldots, x_n$ ganze rationale Zahlen gesetzt werden}.

Es soll jetzt bewiesen werden, dass jedes ganze Functional eine Basis hat.

\NFolio{2}{533}Zunächst ist klar, dass eine Basis eines Functionals $\mu$ zugleich Basis
aller mit $\mu$ associirten Functionale ist, ferner dass jedes Element
$\alpha_1, \alpha_2, \ldots$ einer solchen Basis durch $\mu$ theilbar sein
muss, endlich dass aus einer Basis von $\mu$ alle anderen abgeleitet werden
können, wenn man eine lineare Substitution mit ganzen rationalen
Coëfficienten und der Determinante $\pm 1$ anwendet.

Um nun eine Basis von $\mu$ zu bilden, gehen wir von einer Minimalbasis
(Basis von $\mathfrak{o}$) aus, die wir, wie oben, mit
\[\omega_1, \omega_2, \ldots, \omega_n\]
bezeichnen.

Da es positive ganze rationale Zahlen giebt, die durch $\mu$ theilbar sind,
so giebt es auch ganze rationale Zahlen $a$, für die das Product
$a\,\omega_1$ durch $\mu$ theilbar ist. Die \emph{kleinste} positive unter diesen
Zahlen wollen wir mit $a_{1,1}$ bezeichnen und
\[\alpha_1 = a_{1,1}\,\omega_1\]
setzen. Sodann bezeichnen wir mit $a_{2,2}$ die \emph{kleinste positive} ganze
rationale Zahl, für die sich ein ganzes rationales $a_{1,2}$ so bestimmen
lässt, dass
\[\alpha_2 = a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2\]
durch $\mu$ theilbar wird, und fahren so fort. Wir bilden auf diese Weise
das System
\Weq{e-2-146-3}{3}{\begin{aligned}
\alpha_1 &= a_{1,1}\,\omega_1 \\
\alpha_2 &= a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\alpha_n &= a_{1,n}\,\omega_1 + a_{2,n}\,\omega_2 + \cdots + a_{n,n}\,\omega_n,
\end{aligned}}
\emph{worin $a_{1,1}, a_{2,2}, \ldots, a_{n,n}$ die kleinsten positiven
ganzen rationalen Zahlen sind, die eine Bestimmung der ganzen rationalen
Zahlen $a_{1,2}, \ldots, a_{n-1,n}$ so ermöglichen, dass die ganzen Zahlen
$\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ durch $\mu$ theilbar werden.}

Jede Zahl $a_{r,r}$ ist hiernach unabhängig von den übrigen
dadurch definirt, dass sie die kleinste natürliche Zahl ist, für die sich
die zugehörigen ganzen rationalen Zahlen $a_{1,r}, a_{2,r}, \ldots,
a_{r-1,r}$ so bestimmen lassen, dass
\Weq{}{4}{\alpha_r = a_{1,r}\,\omega_1 + a_{2,r}\,\omega_2 + \cdots +
a_{r-1,r}\,\omega_{r-1} + a_{r,r}\,\omega_r}
durch $\mu$ theilbar wird. In dem besonderen Falle, wo
$\omega_r$ selbst durch $\mu$ theilbar ist, hat man demnach $a_{r,r} = 1$
zu setzen, und
\NFolio{2}{534}die $a_{1,r}, a_{2,r}, \ldots, a_{r-1,r}$ können alle gleich Null
angenommen werden.

Bezeichnen wir mit $\Delta$ die Grundzahl des Körpers $\Omega$, so
ergiebt sich die Discriminante des durch \Go{\Here-e-2-146-3}{(3)} bestimmten Systemes
$\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ nach der Formel \Go{\Here-e-2-144-11}{\S.\,144, (11)}:
\Weq{}{5}{\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n) = a_{1,1}^2\, a_{2,2}^2
\ldots a_{n,n}^2\, \Delta.}

Dies ist eine von Null verschiedene ganze rationale Zahl, und folglich
sind die Grössen $\alpha$ eine Basis von $\Omega$.

Um also zu zeigen, dass das so bestimmte System $\alpha_1,\Br  \alpha_2,\Br 
\ldots,\Br  \alpha_n$ eine Basis von $\mu$ ist, bleibt noch nachzuweisen,
dass jede durch $\mu$ theilbare ganze Zahl $\alpha$ in der Form \Go{\Here-e-2-146-2}{(2)}
dargestellt werden kann. Nehmen wir, um diesen Beweis zu führen, irgend
einen Index $r \leqq n$ an, und suchen die Bedingung dafür, dass eine
ganze Zahl von der Form
\Weq{e-2-146-6}{6}{\gamma_r = h_1\,\omega_1 + h_2\,\omega_2 + \cdots + h_r\,\omega_r}
durch $\mu$ theilbar ist, wenn $h_1, h_2, \ldots, h_r$ ganze rationale
Zahlen sind.

Zunächst folgt, dass $h_r$ durch $a_{r,r}$ theilbar sein muss. Denn
bezeichnen wir mit $q_r$ den Rest der Division von $h_r$ durch $a_{r,r}$,
und setzen
\[h_r = l_r\,a_{r,r} + q_r, \qquad 0 \leqq q_r < a_{r,r},\]
so ergiebt sich nach \Go{\Here-e-2-146-6}{(6)}
\[\gamma_r - l_r\,\alpha_r = (h_1 - l_r\,a_{1,r})\,\omega_1 +
(h_2 - l_r\,a_{2,r})\,\omega_2 + \cdots + q_r\,\omega_r,\]
und diese Zahl müsste auch durch $\mu$ theilbar sein. Dies ist aber nach
der Definition von $a_{r,r}$ nur möglich, wenn $q_r = 0$ ist. Dann aber
erhält $\gamma_r - l_r\,\alpha_r$ den Ausdruck:
\Weq{e-2-146-7}{7}{\gamma_r - l_r\,\alpha_r = h_1'\,\omega_1 + h_1'\,\omega_2 + \cdots +
h_{r-1}'\,\omega_{r-1},
\Sic{2x321}}
wird also von derselben Form, wie \Go{\Here-e-2-146-6}{(6)}, nur dass $r - 1$ an Stelle von $r$
tritt, und in \Go{\Here-e-2-146-7}{(7)} ist dieselbe Schlussweise zu wiederholen. Demnach
ergiebt sich durch vollständige Induction der Satz:

\emph{Eine in der Form $h_1\,\omega_1 + h_2\,\omega_2 + \cdots +
h_r\,\omega_r$ darstellbare ganze Zahl des Körpers $\Omega$ ist immer
dann und nur dann durch $\mu$ theilbar, wenn sie in der Form}
\[l_1\,\alpha_1 + l_2\,\alpha_2 + \cdots + l_r\,\alpha_r\]
\emph{darstellbar ist, in der die Coëfficienten $l_1, l_2, \ldots,
l_r$ ganze rationale Zahlen sind.}

Setzt man in diesem Satze $r = n$, so hat man den Beweis dafür, dass das
Zahlensystem \Go{\Here-e-2-146-3}{(3)} eine Basis von $\mu$ ist.

\NFolio{2}{535}Wie man aus der einen Basis von $\mu$ alle anderen ableiten kann, haben
wir schon oben gesehen.

Wir verstehen jetzt unter $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ eine
beliebige Basis von $\mu$ und stellen das Functional $\mu$ nach
\Go{\Here-s-2-142}{\S.\,142}, 4. als Quotienten zweier ganzer Functionen dar, dessen Nenner
eine rationale Einheit ist. Die Coëfficienten des Zählers sind dann
ganze durch $\mu$ theilbare Zahlen (\Go{\Here-s-2-143}{\S.\,143}, 2.) und können daher in
der Form \Go{\Here-e-2-146-2}{(2)} dargestellt werden.

Fassen wir diese Darstellung gehörig zusammen, so ergiebt sich also für
$\mu$ ein Ausdruck
\Weq{e-2-146-8}{8}{\mu = \alpha_1 u_1 + \alpha_2 u_2 + \cdots + \alpha_n u_n,}
worin die $u_1, u_2, \ldots, u_n$ \emph{ganze rationale Functionale}
sind.

Hiermit wollen wir die Linearform
\Weq{}{9}{\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n}
vergleichen, in der $t_1, t_2, \ldots, t_n$ Variable sind. Diese
Linearform ist (nach \Go{\Here-s-2-139}{\S.\,139}) der grösste gemeinschaftliche Theiler der
Zahlen $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ und ist durch $\mu$
theilbar, weil die Zahlen $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ durch
$\mu$ theilbar sind. Andererseits ist aber auch, wie die Darstellung \Go{\Here-e-2-146-8}{(8)}
zeigt, $\mu$ durch $\lambda$ theilbar, und folglich sind die beiden
Functionale $\mu$ und $\lambda$ mit einander associirt.

\emph{Das Functional $\lambda$ wollen wir eine Basisform des
Functionals $\mu$ nennen; es ist dann $\lambda$ zugleich Basisform von
allen mit $\mu$ associirten Functionalen.}

Eine Basisform $\lambda$ von $\mu$ hat die Eigenschaft, dass
man aus ihr alle durch $\mu$ (oder durch $\lambda$) theilbaren ganzen
Zahlen in $\Omega$ erhält, wenn man für die Variablen ganze rationale
Zahlen setzt.

Die Basis $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ steht zu dem
Functionale $\mu$ in einer ähnlichen Beziehung, wie die Basis $\omega_1,\Br 
\omega_2,\Br  \ldots,\Br  \omega_n$ des Systemes $\mathfrak{o}$ aller ganzen Zahlen in
$\Omega$ zu den Einheiten. In der That ist die Linearform
\Weq{}{10}{\tau = \omega_1 t_1 + \omega_2 t_2 + \cdots + \omega_n t_n}
eine Einheit; denn sie ist der grösste gemeinschaftliche Theiler von
$\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ und muss also, wie die Formel
\Go{\Here-e-2-145-8}{\S.\,145, (8)} zeigt, ein Theiler von 1, also eine Einheit sein.

\emph{Demnach wollen wir das Functional $\tau$ eine Basisform von $\mathfrak{o}$
nennen.}

\NFolio{2}{536}Aus einer solchen Basisform erhält man alle ganzen Zahlen des Körpers
$\Omega$, wenn man für die Variablen ganze rationale Zahlen setzt.

Die Grundform $\tau$\Sic{2x322} ist die Wurzel einer irreduciblen Gleichung
$n^{\text{ten}}$ Grades
\[F(t) = N(t - \tau) = 0,\]
in der die Coëfficienten der Potenzen von $t$ ganze rationale (und
homogene) Functionen der Variablen $t_1, t_2, \ldots, t_n$ sind.

\WSec{2}{147}{Die absoluten Normen der Functionale.}{Die absoluten Normen der Functionale.}
Die Elemente $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ einer Basis des
Functionals $\mu$ können als ganze Zahlen in $\Omega$ linear und
ganzzahlig ausgedrückt werden durch eine Basis $\omega_1,\Br  \omega_2,\Br 
\ldots,\Br  \omega_n$ von $\mathfrak{o}$ in der Form
\Weq{e-2-147-1}{1}{(\alpha_1, \alpha_2, \ldots, \alpha_n) = A(\omega_1, \omega_2, \ldots,
\omega_n),}
worin $A$ eine lineare Substitution mit ganzen rationalen
Coëfficienten bedeutet. Einen Specialfall hiervon bieten die Formeln
\Go{\Here-e-2-146-3}{(3) des vorigen Paragraphen}.

Eine Basisform $\lambda$ von $\mu$ wollen wir so darstellen:
\Weq{e-2-147-2}{2}{\lambda = \sum\limits^{\nu} \alpha_\nu t_\nu,}
und die Substitution \Go{\Here-e-2-147-1}{(1)} schreiben wir ausführlicher:
\Weq{e-2-147-3}{3}{\alpha_s = \sum\limits^{\nu} a_{s,\nu}\,\omega_\nu,}
worin $t_\nu$ Variable, $a_{s,\nu}$ die Substitutionscoëfficienten
sind, und der Summationsbuchstabe $\nu$ von 1 bis $n$ läuft.

Da die Producte $\alpha_s\,\omega_r$ alle durch $\mu$ theilbar sind, so
können sie nach der Bedeutung der Basis in der Form dargestellt werden
\Weq{}{4}{\alpha_\nu\,\omega_r = \sum\limits^{s} g^{(s)}_{\nu,r}\,\alpha_s,}
worin die $g^{(s)}_{\nu,r}$ ganze rationale Zahlen sind. Hieraus erhält
man dann nach \Go{\Here-e-2-147-2}{(2)}
\Weq{e-2-147-5}{5}{\lambda\,\omega_r = \sum\limits^{s} \alpha_s\,t_{s,r},}
wenn
\Weq{}{6}{t_{s,r} = \sum\limits^{\nu} g^{(s)}_{\nu,r}\,t_\nu}
ganze rationale Linearformen sind.

Substituirt man in \Go{\Here-e-2-147-5}{(5)} wieder die Ausdrücke \Go{\Here-e-2-147-3}{(3)}, so folgt
\Weq{}{7}{\lambda\,\omega_r = \sum\limits^{\nu} \omega_\nu \sum\limits^{s} a_{s,\nu}\,t_{s,r}.}

\NFolio{2}{537}Eliminiren wir aus diesen linearen Gleichungen die $\omega_\nu$, so
können wir die Gleichung $n^{\text{ten}}$ Grades für $\lambda$ in Determinantenform darstellen, und das Product der Wurzeln dieser Gleichung,
also die Norm von $\lambda$, erhalten wir als die Determinante aus
den $n^2$ Grössen
\[\sum\limits^{s} a_{s,\nu}\,t_{s,r}\]
(\Go{\Here-s-2-137}{\S.\,137}, 8.)\Sic{2x323}. Diese Determinante lässt sich aber nach dem Multiplicationssatze der Determinanten (s. Bd.~I, \Go{\Here-s-1-27}{\S.\,27}) zerlegen, und
giebt, wenn
\[A = \sum \pm a_{1,1}a_{2,2}\ldots a_{n,n}, \quad T = \sum \pm t_{1,1}t_{2,2}\ldots t_{n,n}\]
gesetzt wird,
\Weq{}{8}{N(\lambda) = A\,T.}

Hierin ist $T$ eine ganze Function der Variablen $t_\nu$ mit ganzen
rationalen Zahlencoëfficienten, von der wir nun noch nachweisen
werden, dass sie primitiv ist.

Nehmen wir an, im Theiler von $T$ gehe irgend eine natürliche Primzahl $p$ auf. Dann können wir $n$ ganze rationale
Formen $y_1, y_2, \ldots, y_n$ der Variablen $t$ so bestimmen, dass die
$n$ Summen
\Weq{}{9}{u_s = t_{s,1}y_1 + t_{s,2}y_2 + \cdots + t_{s,n}y_n}
alle durch $p$ theilbar sind, ohne dass alle $y_1, y_2, \ldots, y_n$ durch $p$
theilbar sind.

Die Richtigkeit dieser Behauptung folgt aus elementaren
Determinantensätzen (Bd.~I, zweiter Abschnitt).

Wenn nämlich die $t_{s,r}$ alle durch $p$ theilbar sind, so können
wir die $y_r$ ganz beliebig z.\,B. gleich 1 annehmen.

Andernfalls nehmen wir an, dass ausser der Determinante $T$
auch alle $m$-reihigen Unterdeterminanten durch $p$ theilbar seien
$(m \leqq n)$,
und dass unter den $(m-1)$-reihigen Unterdeterminanten wenigstens eine nicht durch $p$ theilbar sei. Ist dann
etwa unter den $(m-1)$-reihigen Determinanten der Matrix
\[\begin{array}{cccc}
t_{1,1}, & t_{1,2}, & \ldots, & t_{1,m} \\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots} \\
t_{m-1,1}, & t_{m-1,2}, & \ldots, & t_{m-1,m}
\end{array}\]
eine durch $p$ nicht theilbar, so setzen wir für $y_1, y_2, \ldots, y_m$ eben
diese $(m-1)$-reihigen Determinanten und nehmen $y_{m+1}, \ldots, y_n$
$= 0$ an. Diese $y$ genügen dann der gestellten Forderung.

\NFolio{2}{538}Sind die $y$ dann so bestimmt, so setzen wir
\Weq{}{10}{\omega = \omega_1 y_1 + \omega_2 y_2 + \cdots + \omega_n y_n,}
und leiten aus \Go{\Here-e-2-147-5}{(5)} die Gleichung ab
\Weq{}{11}{\lambda\,\omega = \sum\limits^{s} \alpha_s u_s.}

Da nun die $\alpha_s$ durch $\lambda$ und die $u_s$ durch $p$ theilbar sind,
so folgt, dass $\omega$ durch $p$ theilbar ist, und dass mithin, nach
\Go{\Here-s-2-145}{\S.\,145}, 2., $y_1, y_2, \ldots, y_n$ durch $p$ theilbar sein müssen, was
unserer Voraussetzung entgegen ist.

Damit ist bewiesen, dass $T$ eine primitive Function ist, \emph{und
dass also der absolute Werth der Determinante $A$
gleich der absoluten Norm von $\lambda$ und folglich auch
von $\mu$ ist} (\Go{\Here-s-2-138}{\S.\,138}).

Wenden wir das Ergebniss auf die specielle Basis \Go{\Here-e-2-146-3}{(3), \S.\,146}
an, so ergiebt sich die Formel:
\Weq{e-2-147-12}{12}{N_a(\mu) = a_{1,1}\,a_{2,2}\ldots a_{n,n}.}

Hieran knüpfen wir noch folgende Bemerkungen: Wenn
man in einer Basisform eines Functionales $\mu$
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n\]
auf die Variablen $t_1, t_2, \ldots, t_n$ eine ganzzahlige lineare Substitution mit der Determinante $\pm 1$ anwendet, so entsteht eine
neue Basisform von $\mu$. Denn allen ganzzahligen rationalen Werthen
der Variablen $t_1, t_2, \ldots, t_n$ entsprechen ganzzahlige rationale
Werthe der neuen Variablen und umgekehrt.

Die Anwendung einer linearen Substitution auf die Variablen $t$
ist aber gleichbedeutend mit der Anwendung der transponirten
Substitution auf die Coëfficienten $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ (\Go{\Here-s-2-37}{\S.\,37}), d.\,h. mit
dem Uebergange zu einer neuen Basis von $\mu$:
\Weq{e-2-147-13}{13}{(\beta_1, \beta_2, \ldots, \beta_n) = (B)\,(\alpha_1, \alpha_2, \ldots, \alpha_n),}
die dann durch Zusammensetzung mit \Go{\Here-e-2-147-1}{(1)} ergiebt:
\Weq{}{14}{(\beta_1, \beta_2, \ldots, \beta_n) = (B)\,(A)\,(\omega_1, \omega_2, \ldots, \omega_n).}

Wenn die Discriminante (\Go{\Here-s-2-144}{\S.\,144}) der durch eine Substitution \Go{\Here-e-2-147-13}{(13)} bestimmten Zahlen $\beta$ mit der Discriminante der $\alpha$
übereinstimmt, so muss die Substitutionsdeterminante $B = \pm 1$
sein; und wir kommen also zu den Sätzen:

1. \emph{Die Discriminante einer Basis von $\mu$ ist gleich
dem Quadrate der absoluten Norm von $\mu$, multiplicirt mit der Grundzahl des Körpers;}
\NFolio{2}{539}und umgekehrt:

2. \emph{Ist $\beta_1, \beta_2, \ldots, \beta_n$ ein System ganzer durch $\mu$
theilbarer Zahlen, dessen Discriminante gleich
ist dem Quadrate der absoluten Norm von $\mu$,
multiplicirt mit der Grundzahl des Körpers, so
ist $\beta_1, \beta_2, \ldots, \beta_n$ eine Basis von $\mu$.}

\WSec{2}{148}{Volles Restsystem nach einem Modul.}{Volles Restsystem nach einem Modul.}
1. \textbf{\emph{Definition}:} \emph{Zwei ganze algebraische Zahlen
$\xi, \eta$, deren Differenz $\xi - \eta$ durch ein ganzes
von Null verschiedenes Functional $\mu$ theilbar
ist, heissen mit einander congruent nach dem
Modul} $\mu$.

Der Begriff der Congruenz lässt sich auch auf Functionale
ausdehnen, was wir aber fürs Erste noch nicht thun. Dagegen
ist es wesentlich, als Moduln der Congruenz nicht bloss die
Zahlen, sondern auch die Functionale zu berücksichtigen. Jede
Congruenz bleibt bestehen, wenn der Modul durch ein associirtes
Functional ersetzt wird. Beim Modul können beliebige Einheitsfactoren hinzugefügt oder weggelassen werden.

Wir gebrauchen für die Congruenz das Gauss'sche Zeichen
(Bd.~I, \Go{\Here-s-1-115}{\S.\,115})
\Weq{}{1}{\xi \equiv \eta \pmod{\mu}.}

Eine solche Congruenz ist gleichbedeutend mit der Gleichung
\Weq{}{2}{\xi = \eta + \omega\mu,}
worin $\omega$ irgend ein ganzes Functional sein kann.

Aus dieser Darstellung erkennt man dann sofort, dass, ebenso
wie in Congruenzen zwischen rationalen Zahlen, wenn man in
einem durch \emph{Addition}, \emph{Subtraction} und \emph{Multiplication} von
ganzen Zahlen zusammengesetzten Ausdruck jede Zahl durch
eine nach dem Modul $\mu$ congruente Zahl ersetzt, eine nach demselben Modul congruente Zahl das Resultat ist; in Zeichen:

Sind $\xi_1,\Br  \eta_1,\Br  \xi_2,\Br  \eta_2,\Br  \ldots$ ganze Zahlen, die den Congruenzen
\[\xi_1 \equiv \eta_1, \ \xi_2 \equiv \eta_2, \ldots \pmod{\mu}\]
\NFolio{2}{540}genügen, und ist $\psi(x_1, x_2, \ldots)$ eine ganze Function mit ganzzahligen rationalen Coëfficienten, so ist auch
\Weq{}{3}{\psi(\xi_1, \xi_2, \ldots) \equiv \psi(\eta_1, \eta_2, \ldots) \pmod{\mu}.}

2. \emph{Ist $m$ die kleinste positive ganze rationale Zahl,
die durch $\mu$ theilbar ist, so sind zwei nach dem
Modul $\mu$ congruente ganze rationale Zahlen auch
nach dem Modul $m$ congruent} (\Go{\Here-s-2-138}{\S.\,138}, 13.).

Ein Hauptsatz über die Congruenzen, zu dessen Beweis wir
jetzt schreiten, ist der:

3. \emph{Die Anzahl der nach einem Modul $\mu$ incongruenten ganzen Zahlen eines Körpers $\Omega$ ist
endlich, und zwar gleich der absoluten Norm
von $\mu$.}

Um ihn zu beweisen, nehmen wir eine Basis des Functionals $\mu$ an, und zwar wählen wir gerade die im \Go{\Here-e-2-146-3}{\S.\,146, (3)}
bestimmte specielle Basis:
\Weq{e-2-148-4}{4}{\begin{array}{l}
\alpha_1 = a_{1,1}\,\omega_1 \\
\alpha_2 = a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2 \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\alpha_n = a_{1,n}\,\omega_1 + a_{2,n}\,\omega_2 + \cdots + a_{n,n}\,\omega_n,
\end{array}}
worin $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis von $\mathfrak{o}$ ist.

Jede ganze Zahl $\eta$ in $\Omega$ lässt sich dann in der Form darstellen:
\Weq{e-2-148-5}{5}{\eta = y_1\omega_1 + y_2\omega_2 + \cdots + y_n\omega_n,}
wenn die $y_1, y_2, \ldots, y_n$ ganze rationale Zahlen sind. Damit verbinden wir das Zahlensystem
\Weq{e-2-148-6}{6}{\xi = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n,}
in dem wir $x_1$ ein volles Restsystem nach dem Modul $a_{1,1}$,
$x_2$ nach dem Modul $a_{2,2} \ldots$, $x_n$ nach dem Modul $a_{n,n}$ durchlaufen lassen. Die Anzahl der so gebildeten Zahlen $\xi$ beträgt
$a_{1,1}a_{2,2}\ldots a_{n,n}$, eine Zahl, die nach \Go{\Here-e-2-147-12}{\S.\,147, (12)} gleich der
absoluten Norm von $\mu$ ist.

Wir wollen nachweisen, dass jede Zahl $\eta$ einer und nur
einer dieser Zahlen $\xi$ nach dem Modul $\mu$ congruent ist.

Wenn $\eta - \xi$ durch $\mu$ theilbar sein soll, so muss nach der
Bedeutung der Basis diese Differenz in der Form
\Weq{}{7}{\eta - \xi = h_1\alpha_1 + h_2\alpha_2 + \cdots + h_n\alpha_n}
\NFolio{2}{541}darstellbar sein, worin die $h_1, h_2, \ldots, h_n$ ganze rationale Zahlen
sind, und wenn diese Bedingung erfüllt ist, so ist auch umgekehrt $\eta$
mit $\xi$ nach dem Modul $\mu$ congruent. Ordnen wir die rechte Seite
mittelst \Go{\Here-e-2-148-4}{(4)} nach $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, so ergiebt sich
aus \Go{\Here-e-2-148-5}{(5)} und \Go{\Here-e-2-148-6}{(6)}:
\Weq{}{8}{\begin{array}{rclllll}
y_1 &=& x_1 &+ h_1a_{1,1} &+ h_2a_{1,2} &+ \cdots &+ h_na_{1,n} \\
y_2 &=& x_2 & &+ h_2a_{2,2} &+ \cdots &+ h_na_{2,n} \\
\multicolumn{7}{c}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.} \\
y_n &=& x_n & & & &+ h_na_{n,n}.
\end{array}}

Darin aber liegt der Beweis unserer Behauptung. Denn sind $y_1, y_2,
\ldots, y_n$ irgend welche gegebene ganze rationale Zahlen, so ist
zunächst aus
\[y_n = x_n + h_na_{n,n}\]
$x_n$ und $h_n$ vollständig bestimmt. Darauf erhalten wir aus der
vorletzten Gleichung
\[y_{n-1} - h_na_{n-1,n} = x_{n-1} + h_{n-1}a_{n-1,n-1},\]
wodurch $x_{n-1}$ und $h_{n-1}$ völlig bestimmt sind. Die nächst
vorhergehende Gleichung ergiebt
\[y_{n-2} - h_na_{n-2,n} - h_{n-1}a_{n-2,n-1} = x_{n-2} + h_{n-2}a_{n-2,n-2},\]
wodurch $x_{n-2}$ und $h_{n-2}$ völlig bestimmt sind, und so fahren wir
fort, bis alle $x_i$ und $h_i$ bestimmt sind.

Hiernach können wir zweckmässig die Gesammtheit der Zahlen $\xi$ oder
irgend ein System mit diesen congruenter Zahlen ein \emph{volles
Restsystem nach dem Modul $\mu$ nennen.}

Die Anzahl der Individuen eines vollen Restsystems für den Modul $\mu$
ist gleich der absoluten Norm von $\mu$.

\WSec{2}{149}{Congruenzen.}{Congruenzen.}
Aus der Existenz eines vollen Restsystems nach einem Modul $\mu$, die
wir im vorigen Paragraphen nachgewiesen haben, ergiebt sich eine Reihe
von Sätzen, die mit bekannten elementaren Sätzen der rationalen
Zahlentheorie analog sind.

Bedeutet $\alpha$ irgend eine ganze Zahl in $\Omega$ und $\mu$ ein als
Modul dienendes ganzes Functional, und ist $\alpha$ relativ prim zu
$\mu$, so sind zwei Zahlen $\alpha\xi$ und $\alpha\xi'$ nur dann
congruent nach dem
\NFolio{2}{542}Modul $\mu$, wenn die ganzen Zahlen $\xi, \xi'$ congruent sind. Hieraus
ergiebt sich, dass, wenn $\xi$ ein volles Restsystem nach dem Modul
$\mu$ durchläuft, dasselbe auch von dem Producte $\alpha\xi$ gilt,
wodurch der Satz bewiesen ist:

1. \emph{Ist $\alpha$ eine ganze Zahl in $\Omega$, relativ prim zu
dem Modul $\mu$, ferner $\gamma$ eine beliebige ganze Zahl in $\Omega$,
so ist die Congruenz:}
\Weq{}{1}{\alpha\xi \equiv \gamma \pmod{\mu}}
\emph{immer durch eine ganze Zahl $\xi$ lösbar, und auch nur durch
eine, wenn für $\xi$ ein volles Restsystem nach dem Modul $\mu$
vorgeschrieben ist.}

Wenn hierin $\mu$ selbst eine Zahl ist, die wir mit $\beta$ bezeichnen,
so ist auch der Quotient
\[\frac{\alpha\xi - \gamma}{\beta} = -\eta\]
eine ganze Zahl, und dann nimmt der vorstehende Satz die Form an:

2. \emph{Sind $\alpha, \beta, \gamma$ drei ganze Zahlen in $\Omega$
und $\alpha, \beta$ relativ prim, so kann man zwei andere ganze Zahlen
$\xi, \eta$ in $\Omega$ so bestimmen, dass}
\Weq{}{2}{\alpha\xi + \beta\eta = \gamma}
\emph{wird. Insbesondere kann man also auch für zwei beliebige
relative Primzahlen $\alpha, \beta$ die Gleichung}
\Weq{}{3}{\alpha\xi + \beta\eta = 1}
\emph{durch ganze Zahlen $\xi, \eta$ befriedigen}.

Dieser Satz lässt sich auf ein System von mehreren Zahlen übertragen.

Wenn die Zahlen $\alpha, \beta, \gamma, \ldots$ in $\mathfrak{o}$ keinen
gemeinsamen Theiler haben, so können wir zunächst Zahlen $\eta_1, \zeta_1,
\ldots$ in $\mathfrak{o}$ so bestimmen, dass
\[\beta_1 = \beta\eta_1 + \gamma\zeta_1 + \cdots\]
relativ prim zu $\alpha$ wird. Wir haben nämlich, wenn $\pi_1, \pi_2,
\ldots$ die verschiedenen Primfactoren von $\alpha$ sind, deren keiner
in allen $\beta, \gamma, \ldots$ aufgehen kann, und wenn etwa $\beta$
durch $\pi_1$ nicht theilbar ist, $\eta_1$ durch $\pi_1$ untheilbar, die
übrigen Zahlen $\zeta_1, \ldots$ durch $\pi_1$ theilbar u.\,s.\,f.
anzunehmen, und erhalten für jede der Zahlen $\eta_1, \zeta_1, \ldots$ die
Bedingung, dass sie durch einige der Primfactoren
\NFolio{2}{543}$\pi_i$ theilbar, durch andere nicht theilbar sein soll, und dieser
Forderung kann nach \Go{\Here-s-2-143}{\S.\,143}, 3. immer genügt werden. Dann können wir
nach 2. die ganze Zahl $\tau$ so bestimmen, dass
\[\alpha\xi + \beta_1\tau = 1\]
wird, und wenn wir $\tau\eta_1 = \eta$, $\tau\zeta_1 = \zeta, \ldots$
setzen, so erhalten wir den Satz:

3. \emph{Sind $\alpha, \beta, \gamma, \ldots$ Zahlen in
$\mathfrak{o}$ ohne gemeinschaftlichen Theiler, so lassen sich andere
Zahlen $\xi, \eta, \zeta, \ldots$ in $\mathfrak{o}$ so bestimmen, dass}
\Weq{}{4}{\alpha\xi + \beta\eta + \gamma\zeta + \cdots = 1}
\emph{wird.}

Daraus lässt sich weiter auf folgenden Satz schliessen:

4. \emph{Sind $\alpha, \beta, \gamma, \ldots$ beliebige Zahlen in
$\mathfrak{o}$, $\mu$ eine durch den grössten gemeinschaftlichen Theiler
aller dieser Zahlen theilbare Zahl in $\mathfrak{o}$, so kann man die
Zahlen $\xi, \eta, \zeta, \ldots$ in $\mathfrak{o}$ so bestimmen, dass}
\Weq{e-2-149-5}{5}{\mu = \alpha\xi + \beta\eta + \gamma\zeta + \cdots}
\emph{wird.}

Wenn wir nämlich den grössten gemeinschaftlichen Theiler der Zahlen
$\alpha, \beta, \gamma, \ldots$ nach \Go{\Here-s-2-139}{\S.\,139} in der Form
\[\delta = \alpha u + \beta v + \gamma w \ldots\]
annehmen, worin $u, v, w, \ldots$ Variable sind, so giebt es nach
Voraussetzung ein ganzes Functional $\omega$, so dass $\mu = \delta
\omega$ ist. Das Functional $\omega$ stellen wir als Quotienten zweier
ganzer Functionen $\varphi : \varepsilon$ dar, von denen $\varepsilon$
eine Einheit, und folglich $\varphi$ eine Function mit ganzzahligen
Coëfficienten ist, und erhalten so
\Weq{}{6}{\varepsilon\mu = (\alpha u + \beta v + \gamma w + \cdots)\varphi.}

Ordnet man beide Seiten dieser Gleichung nach den darin vorkommenden
Variablen, so erhält man, wenn $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$
die Coëfficienten in $\varepsilon$ sind, ein System von Gleichungen
von folgender Form:
\Weq{e-2-149-7}{7}{\begin{aligned}
\varepsilon_1\mu &= \alpha\xi_1 + \beta\eta_1 + \gamma\zeta_1 + \cdots \\
\varepsilon_2\mu &= \alpha\xi_2 + \beta\eta_2 + \gamma\zeta_2 + \cdots \\
& \text{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.,}
\end{aligned}}
worin die $\xi_i, \eta_i, \zeta_i, \ldots$ Zahlen in $\mathfrak{o}$ sind.
Nun haben aber die Zahlen $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ als
Coëfficienten einer Einheit, keinen gemein
\NFolio{2}{544}samen Theiler, und folglich kann man nach 3. die Zahlen $\tau_1,
\tau_2, \ldots$ in $\mathfrak{o}$ so bestimmen, dass
\Weq{e-2-149-8}{8}{\varepsilon_1\tau_1 + \varepsilon_2\tau_2 + \cdots = 1}
wird. Aus \Go{\Here-e-2-149-7}{(7)} folgt aber, wenn man mit $\tau_1, \tau_2, \ldots$
multiplicirt und addirt, und dann
\[\xi = \tau_1\xi_1 + \tau_2\xi_2 + \cdots, \quad
\eta = \tau_1\eta_1 + \tau_2\eta_2 + \cdots\]
setzt, mittelst \Go{\Here-e-2-149-8}{(8)} die zu beweisende Gleichung \Go{\Here-e-2-149-5}{(5)}.

\WSec{2}{150}{Der Fermat'sche Satz.}{Der Fermat’sche Satz.}
Aus der Theorie der Congruenzen lassen sich Folgerungen ziehen, die den
aus dem Fermat'schen Lehrsatze abgeleiteten Sätzen der
rationalen Zahlentheorie genau entsprechen, von denen hier die
wichtigsten, späterer Anwendung wegen, besprochen werden müssen.

Wir wollen unter $\pi$ ein Primfunctional $f^{\text{ten}}$ Grades
verstehen, also, wenn $p$ die durch $\pi$ theilbare natürliche
Primzahl ist,
\Weq{}{1}{N_a(\pi) = p^f}
setzen (\Go{\Here-s-2-140}{\S.\,140}). Ist dann $\alpha$ irgend eine durch $\pi$ nicht
theilbare Zahl in $\mathfrak{o}$, so wird, wie wir schon im vorigen
Paragraphen gesehen haben, das Product $\alpha\xi$ zugleich mit der
Zahl $\xi$ ein volles Restsystem nach dem Modul $\pi$ durchlaufen.
Lassen wir die durch $\pi$ theilbare Zahl weg, so bleiben $N_a(\pi) - 1$
Zahlen übrig, und wenn wir das Product bilden, so folgt
\Weq{e-2-150-2}{2}{\alpha^{p^f-1}\Pi(\xi) \equiv \Pi(\xi) \pmod{\pi},}
wenn $\Pi(\xi)$ das Product aller Zahlen eines vollen Restsystems (mit
Ausschluss der Null) bedeutet, und daher durch $\pi$ nicht theilbar
ist. Demnach folgt aus \Go{\Here-e-2-150-2}{(2)}
\Weq{e-2-150-3}{3}{\alpha^{p^f-1} \equiv 1 \pmod{\pi},}
oder, wenn man mit $\alpha$ multiplicirt,
\Weq{e-2-150-4}{4}{\alpha^{p^f} \equiv \alpha \pmod{\pi},}
und in der letzten Form gilt der Satz auch noch, wenn $\alpha$ durch
$\pi$ theilbar ist.

Die Formeln \Go{\Here-e-2-150-3}{(3)}, \Go{\Here-e-2-150-4}{(4)}, die genau dem Fermat'schen Lehrsatze
entsprechen (Bd.~I, \Go{\Here-s-1-136}{\S.\,136}), sollen auch hier als Fermat'scher
Lehrsatz bezeichnet werden.

\NFolio{2}{545}Wir sprechen ihn so aus:

1. \emph{Ist $\pi$ ein Primtheiler der natürlichen Primzahl $p$, so ist für jede ganze Zahl $\omega$ im Körper $\Omega$}
\[\omega^{N_a(\pi)} \equiv \omega \pmod{\pi}.\]
Hieran knüpfen sich nun wichtige Folgerungen:

2. \emph{Bezeichnet $f(t)$ eine ganze Function $m^{\text{ten}}$ Grades, deren Coëfficienten ganze Zahlen in $\Omega$ sind, und $\pi$ ein Primfunctional, so hat die Congruenz}
\Weq{e-2-150-5}{5}{f(t) \equiv 0 \pmod{\pi}}
\emph{höchstens $m$ Wurzeln, d.\,h. es giebt höchstens $m$ incongruente ganze Zahlen in $\Omega$, die, für $t$ gesetzt, die Congruenz befriedigen.}

Bedeutet nämlich $\alpha$ irgend eine Zahl in $\mathfrak{o}$, so können wir
\Weq{}{6}{f(t) = (t-\alpha)\,f_1(t) + f(\alpha)}
setzen, worin $f_1(t)$ eine ebensolche Function wie $f(t)$ ist, aber nur vom $(m-1)^{\text{ten}}$ Grade. Ist aber $f(\alpha) \equiv 0 \pmod{\pi}$, so muss jede Wurzel von \Go{\Here-e-2-150-5}{(5)} der Congruenz
\[(t-\alpha)\,f_1(t) \equiv 0 \pmod{\pi}\]
genügen. Sie muss also entweder mit $\alpha$ congruent oder eine Wurzel der Congruenz $(m-1)^{\text{ten}}$ Grades
\[f_1(t) \equiv 0 \pmod{\pi}\]
sein. Setzen wir unseren Satz als bewiesen voraus für Congruenzen $(m-1)^{\text{ten}}$ Grades, so gilt er demnach auch für Congruenzen $m^{\text{ten}}$ Grades; und da er für Congruenzen ersten Grades gilt, so ist er allgemein richtig.

Jede durch $\pi$ nicht theilbare Zahl in $\mathfrak{o}$ genügt, wie wir gesehen haben, der Congruenz
\Weq{}{7}{\omega^{p^f-1} \equiv 1 \pmod{\pi}.}

Ist nun $a$ die kleinste natürliche Zahl, für die die Congruenz
\Weq{e-2-150-8}{8}{\omega^a \equiv 1 \pmod{\pi}}
befriedigt ist, so lässt sich durch das schon oft angewandte Schlussverfahren zeigen, dass jeder andere Exponent $l$, für den $\omega^l \equiv 1$ ist, ein Vielfaches von $a$ sein muss. Denn wäre $l$ nicht durch $a$ theilbar, so wäre auch, wenn $a'$ der Rest der Division von $a$ durch $l$\Sic{2x324} ist, $\omega^{a'} \equiv 1$, was nach der Voraussetzung über $a$ nicht möglich ist.
Also ist $a$ ein Theiler von $p^f-1$, und wir nennen $\omega$ eine \emph{zum Exponenten $a$ gehörige Zahl}.

\NFolio{2}{546}Gehört $\omega$ zum Exponenten $a$, so sind die Potenzen
\Weq{e-2-150-9}{9}{1, \omega, \omega^2, \ldots, \omega^{a-1}}
alle incongruent und bilden also, da sie alle der Congruenz \Go{\Here-e-2-150-8}{(8)} genügen (nach 2.), die Gesammtheit der Wurzeln dieser Congruenz. Unter den Zahlen \Go{\Here-e-2-150-9}{(9)} müssen daher alle anderen zum Exponenten $a$ gehörigen Zahlen $\omega$ gesucht werden. Es wird aber $\omega^l$ nur dann zum Exponenten $a$ gehören, wenn $l$ relativ prim zu $a$ ist, und es folgt:

Wenn es überhaupt Zahlen $\omega$ giebt, die zum Exponenten $a$ gehören, so ist ihre Anzahl so gross, wie die Anzahl der relativen Primzahlen zu $a$ in der Reihe der Zahlen $0, 1, 2, \ldots, a-1$. Diese Zahl bezeichnen wir, wie schon früher (Bd.~I, \Go{\Here-s-1-132}{\S.\,132}), mit $\varphi(a)$. Dass aber zu jedem Theiler $a$ von $p^f-1$ immer wenigstens eine Zahl $\omega$ und folglich $\varphi(a)$ Zahlen gehören, kann man ganz so beweisen, wie der entsprechende Satz der rationalen Zahlentheorie im \Go{\Here-s-1-136}{\S.\,136} des ersten Bandes bewiesen ist.

Die Zahlen $\omega$, die zu dem Exponenten $p^f-1$ gehören, deren es hiernach immer $\varphi(p^f-1)$ giebt, heissen \emph{primitive Wurzeln} von $\pi$. Ist $\gamma$ eine solche primitive Wurzel, so bilden die Potenzen
\[1, \gamma, \gamma^2, \ldots, \gamma^{p^f-2}\]
ein volles Restsystem nach dem Modul $\pi$ mit Ausschluss der durch $\pi$ theilbaren Zahl.

Nach dem Fermat'schen Lehrsatze für rationale Zahlen ist $t^{p-1}-1$ für $t = 1, 2, \ldots, p-1$ durch $p$, und folglich auch durch $\pi$ theilbar. Die Congruenz
\Weq{e-2-150-10}{10}{t^{p-1} \equiv 1 \pmod{\pi}}
hat daher die Wurzeln
\[1, 2, \ldots, p-1,\]
und diese sind, da nach \Go{\Here-s-2-140}{\S.\,140},3. eine rationale Zahl nur dann durch $\pi$ theilbar ist, wenn sie durch $p$ theilbar ist, unter einander incongruent. Nach dem Satze 2. hat also die Congruenz \Go{\Here-e-2-150-10}{(10)} keine anderen Wurzeln als diese.

Multipliciren wir die Congruenz \Go{\Here-e-2-150-10}{(10)} noch mit $t$, so folgt, dass die Congruenz $p^{\text{ten}}$ Grades
\[t^p - t \equiv 0 \pmod{\pi}\]
die $p$ Wurzeln
\[0, 1, 2, \ldots, p-1,\]
\NFolio{2}{547}und keine anderen hat. Darin liegt der Beweis des folgenden Satzes:

3. \emph{Eine Zahl $\omega$ in $\mathfrak{o}$ ist dann und nur dann nach dem Modul $\pi$ mit einer rationalen Zahl congruent, wenn sie der Bedingung}
\[\omega^p \equiv \omega \pmod{\pi}\]
\emph{genügt.}

Beachtet man noch, dass die Polynomialcoëfficienten in der $p^{\text{ten}}$ Potenz eines Polynoms alle durch $p$ theilbar sind, mit Ausnahme derer, die zu den $p^{\text{ten}}$ Potenzen der einzelnen Glieder des Polynoms gehören, so ergiebt sich noch folgender Satz, der sich auf ganze Functionen in $\Omega$ von beliebigen Veränderlichen $x, y, \ldots$ bezieht:

4. \emph{Ist $\psi(x,y,\ldots)$ eine ganze Function der Variablen $x, y, \ldots$ mit ganzzahligen Coëfficienten aus $\Omega$, so ist das Bestehen der Congruenz}
\[[\psi(x,y,\ldots)]^p \equiv \psi(x^p, y^p, \ldots) \pmod{\pi}\]
\emph{die nothwendige und hinreichende Bedingung dafür, dass alle Coëfficienten von $\psi$ mit ganzen rationalen Zahlen nach dem Modul $\pi$ congruent sind.}

\WSec{2}{151}{Die Dedekind'schen Ideale.}{Die Dedekind’schen Ideale.}
Dedekind gründet in den schon oben erwähnten Arbeiten die Theorie der algebraischen Zahlen auf den Begriff des \emph{Ideals}.

Wir wollen jetzt nachweisen, dass die Theorie der Ideale im Wesen übereinstimmt mit der Theorie der Functionale, indem wir zeigen, wie der Uebergang von der einen zur anderen bewirkt werden kann.

Das System aller ganzen Zahlen eines algebraischen Zahlkörpers $\Omega$ soll, wie oben, mit $\mathfrak{o}$ bezeichnet werden\footnote{Vgl. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie im \S.\,167 der dritten, \S.\,177 der vierten Auflage.}. Ein in $\mathfrak{o}$ enthaltenes Zahlensystem $\mathfrak{a}$ wird ein \emph{Ideal} genannt, wenn es den beiden Forderungen genügt:

\NFolio{2}{548}I. \emph{Summe und Differenz irgend zweier Zahlen in $\mathfrak{a}$ geben immer wieder Zahlen in $\mathfrak{a}$.}

II. \emph{Das Product irgend einer Zahl in $\mathfrak{a}$ und einer Zahl in $\mathfrak{o}$ gehört dem System $\mathfrak{a}$ an.}

Dieser Forderung würde das aus der einzigen Zahl Null bestehende System genügen, was aber der Einfachheit halber nicht als ein Ideal bezeichnet wird.

Das System $\mathfrak{o}$ dagegen ist ein eigentliches Ideal. Ebenso ist das System aller durch eine bestimmte Zahl $\mu$ in $\mathfrak{o}$ theilbaren Zahlen $\mathfrak{o}\mu$ ein Ideal, und ein solches wird ein \Example{64}\emph{Hauptideal} genannt.

Unter dem Producte $\mathfrak{a}\mathfrak{b}$ zweier Ideale $\mathfrak{a}$ und $\mathfrak{b}$ versteht man den Inbegriff aller Zahlen, die man erhält, wenn man irgend eine Zahl $\alpha$ aus $\mathfrak{a}$ mit einer Zahl $\beta$ aus $\mathfrak{b}$ multiplicirt und eine beliebige Anzahl solcher Zahlenproducte addirt, also den Inbegriff aller Zahlen von der Form $\sum \alpha\beta$. Dass dieses Product $\mathfrak{a}\mathfrak{b}$ wieder ein Ideal ist, leuchtet unmittelbar ein. Nach dieser Definition ist z.\,B. $\mathfrak{o}\mathfrak{a} = \mathfrak{a}$, und das Ideal $\mathfrak{o}$ spielt bei dieser Multiplication die Rolle der Einheit.

Man kann nun die Ideale und Functionale in der Weise auf einander beziehen, dass dabei folgende Gesetze obwalten:

1. \emph{Jedem ganzen Functional entspricht ein bestimmtes Ideal, und associirten Functionalen entspricht dasselbe Ideal.}

2. \emph{Jedem Ideal entsprechen unendlich viele, aber nur associirte ganze Functionale.}

3. \emph{Dem Producte zweier oder mehrerer ganzer Functionale entsprechen die Producte der den Factoren entsprechenden Ideale.}

4. \emph{Einer ganzen Zahl entspricht ein Hauptideal.}

5. \emph{Den Einheiten entspricht das Ideal $\mathfrak{o}$.}

Um dieses Entsprechen zu definiren, ordnen wir zunächst dem Systeme aller Einheiten das Ideal $\mathfrak{o}$ zu. Ist dann ferner $\varphi$ irgend ein ganzes Functional, was keine Einheit ist, so genügt der Inbegriff aller durch $\varphi$ theilbaren ganzen Zahlen $\alpha$ des Körpers $\Omega$ nach \Go{\Here-s-2-138}{\S.\,138} den Forderungen I, II, und ist also ein Ideal, das wir mit $\mathfrak{a}$ bezeichnen\footnote{Zur Bezeichnung der Ideale gebrauchen wir mit Dedekind die kleinen \emph{deutschen Buchstaben}.} und dem Functional $\varphi$ zuordnen.
\NFolio{2}{549}Dasselbe Ideal $\mathfrak{a}$ ist dann auch sämmtlichen mit $\varphi$
associirten Functionalen zugeordnet. Diese Zuordnung hat die
Eigenschaften 1., 4., 5.

Sind $\varphi$ und $\varphi_1$ zwei nicht associirte Functionale, so ist
gewiss eines von ihnen, etwa $\varphi$, nicht durch das andere $\varphi_1$
theilbar, und folglich giebt es (nach \Go{\Here-s-2-143}{\S.\,143}, 3.) ganze Zahlen, die
durch $\varphi$, aber nicht durch $\varphi_1$ theilbar sind. Folglich sind nicht
associirten Functionalen immer \emph{verschiedene} Ideale $\mathfrak{a}$, $\mathfrak{a}_1$ zugeordnet.

Es ist aber nun auch zu zeigen, dass auf diese Weise \emph{alle}
Ideale des Körpers $\Omega$ erhalten werden können, mit anderen
Worten, dass jedes von $\mathfrak{o}$ verschiedene Ideal $\mathfrak{a}$ aus der Gesammtheit
der durch einen gewissen Functionalfactor theilbaren Zahlen
besteht.

Wir gehen also jetzt von irgend einem Ideal $\mathfrak{a}$ aus und
wählen eine beliebige endliche Menge von Zahlen daraus,
$\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_r$, deren grösster gemeinschaftlicher Theiler $\delta_r$ sein
mag. Dieses Functional $\delta_r$ hat eine endliche Anzahl von Primfactoren.

Giebt es nun eine Zahl $\alpha_{r+1}$ in $\mathfrak{a}$, die nicht durch $\delta_r$ theilbar
ist, so hat der grösste gemeinschaftliche Theiler $\delta_{r+1}$ von
$\delta_r$ und $\alpha_{r+1}$ weniger Primfactoren als $\delta_r$. Wenn wir mit dieser
Schlussweise fortfahren, so kommen wir zu dem Ergebniss, dass
sich aus $\mathfrak{a}$ eine endliche Zahl von Zahlen $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ so auswählen
lässt, dass der grösste gemeinschaftliche Theiler $\delta$ dieser
Zahlen in \emph{allen Zahlen von $\mathfrak{a}$ aufgeht.}

Andererseits gehört jede durch $\delta$ theilbare Zahl in $\mathfrak{o}$ zu $\mathfrak{a}$.
Denn nach \Go{\Here-s-2-149}{\S.\,149}, 4. kann jede durch $\delta$ theilbare Zahl $\alpha$ in die
Form gesetzt werden
\[\alpha = \alpha_1 \xi_1 + \alpha_2 \xi_2 + \cdots + \alpha_m \xi_m,\]
worin $\xi_1, \xi_2, \ldots, \xi_m$ Zahlen in $\mathfrak{o}$ sind, und folglich gehört nach
I. und II. $\alpha$ zum Ideal $\mathfrak{a}$.

Es ergiebt sich hieraus, dass, wenn $\delta$ eine Einheit ist, das
Ideal $\mathfrak{a}$ mit $\mathfrak{o}$ identisch ist. Jedes Ideal $\mathfrak{a}$ ist also dadurch
charakterisirt, dass alle seine Zahlen einen gewissen grössten
gemeinschaftlichen Theiler haben.

Es bleibt noch zu zeigen, dass, wenn die Functionale $\varphi, \psi$
den beiden Idealen $\mathfrak{a}, \mathfrak{b}$ entsprechen, das Product $\varphi\psi$ dem
Ideal $\mathfrak{a}\mathfrak{b}$ entspricht.

\NFolio{2}{550}Da alle Zahlen aus $\mathfrak{a}\mathfrak{b}$ von der Form $\sum\alpha\beta$ sind, so ist zunächst
klar, dass alle diese Zahlen durch $\varphi\psi$ theilbar sind.

Wenn wir aber nach \Go{\Here-s-2-143}{\S.\,143}, 4. das Functional $\varphi$ als grössten
gemeinschaftlichen Theiler zweier Zahlen $\alpha_1, \alpha_2$ darstellen, so
gehören diese Zahlen, als durch $\varphi$ theilbar, dem Ideal $\mathfrak{a}$ an,
und wir können, da es auf einen Einheitsfactor bei $\varphi$ nicht
ankommt,
\[\varphi = \alpha_1 x_1 + \alpha_2 x_2\]
setzen, wenn $x_1, x_2$ Variable sind. Ebenso können wir, wenn
$\beta_1, \beta_2$ zwei Zahlen aus $\mathfrak{b}$ und $y_1, y_2$ Variable bedeuten,
\[\psi = \beta_1 y_1 + \beta_2 y_2\]
setzen, und daraus ergiebt sich
\[\varphi\psi = \alpha_1 \beta_1 x_1 y_1 + \alpha_1 \beta_2 x_1 y_2 + \alpha_2 \beta_1 x_2 y_1 + \alpha_2 \beta_2 x_2 y_2.\]

Es ist also $\varphi\psi$ nach \Go{\Here-s-2-143}{\S.\,143}, 2. der grösste gemeinschaftliche
Theiler der vier Zahlen $\alpha_1\beta_1,\Br  \alpha_1\beta_2,\Br  \alpha_2\beta_1,\Br  \alpha_2\beta_2$, die dem Ideal
$\mathfrak{a}\mathfrak{b}$ angehören, und folglich ist $\varphi\psi$ der \emph{grösste gemeinschaftliche
Theiler} aller Zahlen des Ideals $\mathfrak{a}\mathfrak{b}$.

Damit ist die gegenseitige Zuordnung der Functionale und
Ideale den Forderungen 1. bis 5. gemäss bewerkstelligt.

Den \emph{Primfunctionalen} entsprechen bei dieser Zuordnung
\Example{126}\emph{Primideale}, und die Zerlegung der Ideale in Primfactoren und
überhaupt die Gesetze der Theilbarkeit der Ideale ergeben sich
in völliger Uebereinstimmung mit den entsprechenden Sätzen
aus der Theorie der Functionale.

Bei dieser völligen Uebereinstimmung kann es zu keiner
Unzuträglichkeit führen, wenn wir das ganze System aller unter
einander associirten Functionale zu einem Gemeinbegriffe zusammenfassen
und dafür den Namen \emph{Ideal} brauchen.

Das System aller mit einer ganzen Zahl associirten Functionale
ist dann ein \emph{Hauptideal}.

Wenn irgend eine Zahl oder ein Functional durch die
Functionale eines Ideals theilbar ist, so nennen wir es \emph{durch
das Ideal theilbar}, und wenn ein Functional $\varphi$ in Factoren
zerlegt ist, denen die Ideale $\mathfrak{a}, \mathfrak{b}, \ldots$ entsprechen, so setzen wir
auch, indem die Einheitsfactoren in der Bezeichnung weggelassen
werden:
\Weq{e-2-151-1}{1}{\varphi = \mathfrak{a}\mathfrak{b} \ldots}

Eine Basis des Functionals ist zugleich eine Basis des Ideals,
und die absolute Norm des repräsentirenden Functionals stimmt
\NFolio{2}{551}mit der Zahl überein, die bei Dedekind die \emph{Norm des Ideals}
heisst. Sie soll also auch hier so genannt werden, und wir setzen
demnach, wenn das Functional $\varphi$ zu dem Ideal $\mathfrak{a}$ gehört,
\Weq{}{2}{N_a(\varphi) = N(\mathfrak{a}).}

Die Norm eines Ideals ist also immer eine natürliche Zahl.

Ist $\mathfrak{p}$ ein Primideal und $p$ die durch $\mathfrak{p}$ theilbare natürliche
Primzahl, so ist
\Weq{e-2-151-3}{3}{N(\mathfrak{p}) = p^f,}
und $f$ heisst der \emph{Grad} des Primideals $\mathfrak{p}$.

In den Congruenzen (\Go{\Here-s-2-149}{\S.\,149}, 150) können nach diesen Festsetzungen
statt der Functionale auch die entsprechenden Ideale
als Moduln angesehen werden.

Es sei schliesslich noch ein Wort über die Kummer'sche Schöpfung der idealen Zahlen beigefügt\footnote{Vgl. Dirichlet-Dedekind, Zahlentheorie, \S.\,176.}.

Sind $\alpha, \beta$ irgend zwei Zahlen aus $\mathfrak{o}$, die den grössten
gemeinschaftlichen Theiler $\chi$ haben, und ist $\beta = \chi\varphi$, so wird
die Congruenz
\Weq{}{4}{\alpha\omega \equiv 0 \pmod{\beta}}
nur für solche Zahlen $\omega$ aus $\mathfrak{o}$ befriedigt sein, die durch $\varphi$
theilbar sind. Das Functional $\varphi$ wird aber im Allgemeinen
keiner Zahl associirt sein. Statt nun die Functionale zu benutzen,
kann man sich ein neues Begriffssystem schaffen, in dem
man die sämmtlichen Zahlen von $\mathfrak{o}$ zu Paaren zusammenfasst
$(\alpha, \beta)$, und kann diese Paare „\emph{ideale Zahlen}“ in $\mathfrak{o}$ nennen;
genau in derselben Weise, wie man durch Paarung der ganzen
rationalen Zahlen die Brüche, oder der reellen Zahlen die
complexen Zahlen gebildet hat.

Man nennt dann die Zahl $\omega$ durch die ideale Zahl $(\alpha, \beta)$
theilbar, wenn sie der Congruenz \Go{\Here-e-2-151-1}{(1)}\Sic{2x325} genügt.
Dies ist der Standpunkt
der Kummer'schen Theorie. Damit aber diese Definition
der Theilbarkeit fruchtbar sei, muss noch festgestellt werden,
unter welchen Voraussetzungen man zwei ideale Zahlen mit verschiedenen
Elementen, $(\alpha, \beta), (\alpha', \beta')$, als gleich zu betrachten
hat, wie sich die wirklichen Zahlen in $\mathfrak{o}$ unter die idealen Zahlen
einordnen, endlich was man unter dem Product zweier idealen
Zahlen zu verstehen hat, damit eine durch eine ideale Zahl
\NFolio{2}{552}theilbare Zahl sich als Product von idealen Zahlen darstellen
lasse. Alle diese Fragen werden beantwortet durch die Vermittelung
der Functionaltheorie (oder der Idealtheorie), wenn man
der idealen Zahl $(\alpha, \beta)$ das Functional $\varphi$ zuordnet, und können
wohl kaum auf einfachere Weise entschieden werden. Die Einführung
des Systemes der idealen Zahlen bietet dann auch keine
wesentlichen Vortheile mehr, und man kann ebenso gut die
Functionale selbst, oder die Ideale als Elemente der neu einzuführenden
Mannigfaltigkeit betrachten.

\WSec{2}{152}{Aequivalenz.}{Aequivalenz.}
Wir nennen jetzt zwei Functionale, die sich nur durch einen
Einheitsfactor unterscheiden, auch wenn sie gebrochen sind,
\emph{associirt}, und stellen folgende Definition auf:

1. \emph{Zwei ganze oder gebrochene Functionale $\varphi, \psi$
im Körper $\Omega$ heissen äquivalent, wenn ihr
Quotient $\varphi : \psi$ mit einer Zahl associirt ist.}

Es heissen also die beiden Functionale $\varphi$ und $\psi$ äquivalent,
wenn eine Einheit $\varepsilon$ und eine Zahl $\alpha$ in $\Omega$ existiren, so dass
\Weq{e-2-152-1}{1}{\frac{\varphi}{\psi} = \alpha\varepsilon}
ist. Ist $\varphi$ äquivalent mit $\psi$ und mit $\psi_1$, so folgt aus \Go{\Here-e-2-152-1}{(1)}
\[\frac{\varphi}{\psi} = \alpha\varepsilon, \qquad \frac{\varphi}{\psi_1} = \alpha_1\varepsilon_1,\]
folglich
\[\frac{\psi}{\psi_1} = \frac{\alpha_1}{\alpha} \frac{\varepsilon_1}{\varepsilon},\]
und da $\alpha_1 : \alpha$ eine Zahl, $\varepsilon_1 : \varepsilon$ eine Einheit ist, so folgt der
erste Satz:

2. \emph{Zwei Functionale, die mit einem dritten äquivalent
sind, sind auch unter einander äquivalent
.}

Theilt man hiernach alle Functionale des Körpers $\Omega$ in
\emph{Classen} ein, indem man zwei Functionale in dieselbe oder in
verschiedene Classen wirft, je nachdem sie äquivalent sind oder
nicht, so ergiebt sich, dass zwei dieser Classen, die ein einziges
\NFolio{2}{553}gemeinsames Element enthalten, vollständig identisch sein müssen, und die Classeneintheilung ist also durchaus eindeutig. Jede Classe ist durch ein beliebiges in ihr enthaltenes Functional, einen \emph{Repräsentanten}, völlig bestimmt.

3. \emph{Zwei mit einander associirte Functionale sind auch äquivalent und kommen daher in derselben Classe vor.}

Denn wenn $\varphi$ und $\psi$ associirt sind, so ist ihr Quotient $\varphi:\psi$ eine Einheit, und $\varphi$ und $\psi$ sind also auch äquivalent.

Eine Classe enthält aber nicht bloss die einzelnen Functionale $\varphi$, sondern alle durch diese Functionale bestimmten \emph{Ideale}, und wir nennen diese Classen daher, wenn eine genauere Bezeichnung nöthig ist, \emph{Functionalclassen} oder, häufiger noch, dem üblichen Sprachgebrauche gemäss, \Example{70}\emph{Idealclassen}.

4. \emph{Die Gesammtheit aller ganzen und gebrochenen Zahlen des Körpers $\Omega$, verbunden mit den sämmtlichen Einheiten und den Producten von Zahlen mit Einheiten, bilden unter sich eine Classe, die die Hauptclasse genannt wird.}

Als Repräsentanten der Hauptclasse kann man z.\,B. die Zahl 1 betrachten. Die Hauptclasse, als Idealclasse aufgefasst, enthält das Ideal $\mathfrak{o}$ und wird daher in der Folge durch den Buchstaben $O$ bezeichnet.

5. \emph{In jeder Idealclasse giebt es ganze Functionale.}

Denn nach der Definition ist, wenn $\varphi$ irgend ein Functional und $\alpha$ eine Zahl ist, $\varphi$ mit $\alpha\varphi$ äquivalent. Wir können aber nach \Go{\Here-s-2-137}{\S.\,137}, 5. die Zahl $\alpha$, sogar rational, so bestimmen, dass $\alpha\varphi$ ein ganzes Functional wird.

6. \emph{Aus jeder Idealclasse $C$ können wir einen Repräsentanten $\varphi$ auswählen, der nicht nur selbst ein ganzes Functional ist, sondern auch zu einem beliebig gegebenen ganzen Functional $\omega$ relativ prim ist.}

Nehmen wir, um diesen Satz zu beweisen, zunächst nach 5. einen beliebigen ganzen Repräsentanten $\varphi$ der Classe $C$ und eine durch $\varphi$ theilbare ganze Zahl $\alpha$, so ist
\Weq{}{2}{\varphi\chi = \alpha,}
\NFolio{2}{554}und $\chi$ ein ganzes Functional. Nun wählen wir (nach \Go{\Here-s-2-143}{\S.\,143}, 3.) eine durch $\chi$ theilbare Zahl $\beta$ so, dass $\beta:\chi$ relativ prim zu $\omega$ wird, und setzen
\Weq{}{3}{\psi\chi = \beta.}

Da jetzt $\varphi:\psi$ eine Zahl ist, so ist $\psi$ mit $\varphi$ äquivalent, und $\psi$ ist ein zu $\omega$ theilerfremder Repräsentant der Classe $C$\footnote{Wir wollen hier im Vorübergehen auf eine Analogie der Aequivalenz der Ideale hinweisen. Die ganze Theorie der algebraischen Zahlen lässt sich mit den nothwendigen Modificationen übertragen auf die Theorie der algebraischen Functionen, die wieder ihren geometrischen Ausdruck in der Theorie der algebraischen Curven findet. Den Idealen entsprechen dann Punktsysteme auf einer festen Grundcurve und den Hauptidealen volle Schnittpunktsysteme der Grundcurve mit einer anderen algebraischen Curve. Wenn sich zwei Punktsysteme zu einem vollen Schnittpunktsystem ergänzen, was in der obigen Formel $\varphi\chi = \alpha$ seinen Ausdruck finden würde, so wird von den beiden Punktsystemen $\varphi$, $\chi$ jedes der \emph{Rest} des anderen genannt. Zwei Punktsysteme, die, wie $\varphi$, $\psi$, denselben Rest haben, werden in der Geometrie corresidual genannt. Dieser Begriff entspricht also der Aequivalenz. (Vergl. Brill u. Nöther, Mathem. Annalen, Bd.~7. Salmon, „higher plane Curves“, deutsch von Fiedler.)}.

\WSec{2}{153}{Die Classenzahl des Körpers $\Omega$.}{Die Classenzahl des Körpers Ω.}
Wir kommen nun zum Beweise des wichtigen Satzes:

1. \emph{Die Anzahl der Idealclassen eines Körpers $\Omega$ ist endlich.}

Dieser Satz ist gleichbedeutend mit dem folgenden:

2. \emph{In jeder Classe giebt es ganze Functionale, deren absolute Norm eine bestimmte endliche, nur von der Natur des Körpers $\Omega$ abhängige Zahl nicht übersteigt.}

Denn weil jedes ganze Functional ein Factor seiner absoluten Norm ist, und jede ganze Zahl nur eine endliche Anzahl von nichtassociirten Factoren hat, so giebt es, von den associirten abgesehen, nur eine endliche Zahl von ganzen Functionalen, die eine gegebene Zahl zur absoluten Norm haben. Wenn nun bewiesen werden kann, dass in jeder Classe ein ganzes Functional vorkommt, dessen absolute Norm unter einer endlichen Zahl
\NFolio{2}{555}liegt, so ist die Endlichkeit der Anzahl der Classen nachgewiesen.

Lassen wir, wie bisher, $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis von $\Omega$ bedeuten, so werden alle ganzen Zahlen des Körpers aus
\Weq{e-2-153-1}{1}{\omega = \omega_1 x_1 + \omega_2 x_2 + \cdots + \omega_n x_n}
erhalten, wenn wir den $x_1, x_2, \ldots, x_n$ ganze rationale Zahlwerthe ertheilen. Wenn wir eine positive ganze Zahl $k$ annehmen und festsetzen, dass keine der Zahlen $x_i$ aus dem Intervall $\pm k$ heraustreten soll, so wird der \emph{absolute Werth} von $\omega$ nicht über der Grenze
\[(|\omega_1| + |\omega_2| + \cdots + |\omega_n|) k = rk\]
liegen, wenn unter $|\omega_1|, |\omega_2|, \ldots$ die absoluten Werthe (Einleitung, Bd.~I, \Go{\Here-f-1-18}{S.~18}) der (reellen oder complexen) Grössen $\omega_i$ verstanden sind, und $r$ die Summe $|\omega_1| + |\omega_2| + \cdots$ bedeutet. Bilden wir den Ausdruck \Go{\Here-e-2-153-1}{(1)} für die $n$ conjugirten Körper, und nehmen das Product, so erhalten wir, wenn wir mit $R$ eine positive reelle Zahl bezeichnen, die über dem Product der $n$ Werthe $r$ liegt,
\Weq{e-2-153-2}{2}{N_a(\omega) < R k^n.}

Diese Zahl $R$ ist nur von der Natur des Körpers $\Omega$, nicht aber von $k$ abhängig.

Jetzt sei $\mu$ irgend ein ganzes Functional in $\Omega$, und $N_a(\mu)$ seine absolute Norm. Wenn wir die ganze Zahl $k$ so bestimmen, dass
\Weq{e-2-153-3}{3}{k^n \leqq N_a(\mu) < (k+1)^n,}
und wenn wir ferner in \Go{\Here-e-2-153-1}{(1)} den Zahlen $x_i$ die Werthe $0, 1, 2, \ldots, k$ ertheilen, so ist die Anzahl der verschiedenen Werthe, die aus \Go{\Here-e-2-153-1}{(1)} hervorgehen, $(k+1)^n$, also grösser als $N_a(\mu)$. Nach \Go{\Here-s-2-148}{\S.\,148}, 3. ist aber die Zahl der nach dem Modul $\mu$ incongruenten Zahlen gleich $N_a(\mu)$, und folglich müssen unter den so bestimmten Zahlen $\omega$ mindestens zwei verschiedene nach dem Modul $\mu$ congruente Zahlen vorkommen. Ist also $\omega' \equiv \omega'' \pmod{\mu}$, so wird die Differenz
\Weq{}{4}{\alpha = \omega' - \omega'' = (x_1' - x_1'') \omega_1 + \cdots + (x_n' - x_n'') \omega_n}
durch $\mu$ theilbar sein, und zugleich sind die ganzen Zahlen
\[x_1' - x_1'' = a_1, \ldots, x_n' - x_n'' = a_n\]
\NFolio{2}{556}absolut genommen nicht grösser als $k$. Es giebt eine durch $\mu$ theilbare von Null verschiedene Zahl:
\Weq{}{5}{\alpha = a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n,}
in der die ganzzahligen Coëfficienten $a_1, a_2 \ldots a_n$ die Grenzen $\pm k$ nicht überschreiten, und folglich ist nach \Go{\Here-e-2-153-2}{(2)} und \Go{\Here-e-2-153-3}{(3)}
\Weq{e-2-153-6}{6}{N_a(\alpha) < R k^n < R N_a(\mu).\Sic{2x326}}

Da nun $\alpha$ durch $\mu$ theilbar ist, so setzen wir
\Weq{e-2-153-7}{7}{\alpha = \mu\varphi,\ N_a(\alpha) = N_a(\mu) N_a(\varphi),}
und erhalten aus \Go{\Here-e-2-153-6}{(6)}
\Weq{e-2-153-8}{8}{N_a(\varphi) < R.}

Wenn nun $\psi$ ein Repräsentant einer beliebig gegebenen Classe $C$ ist, so wählen wir $\mu$ so, dass
\[\beta = \mu\psi\]
eine Zahl ist, und wenn dann nach \Go{\Here-e-2-153-7}{(7)}
\[\alpha = \mu\varphi\]
ist, so ist
\[\frac{\varphi}{\psi} = \frac{\alpha}{\beta},\]
also $\varphi$ und $\psi$ äquivalent. $\varphi$ ist also gleichfalls ein Repräsentant der Classe $C$, und dieser genügt der Bedingung \Go{\Here-e-2-153-8}{(8)}. Es kommt also, wie bewiesen werden sollte, in jeder Classe ein Functional vor, dessen absolute Norm unter $R$ liegt.

Die Anzahl der Idealclassen, die wir mit $h$ bezeichnen wollen, ist hiernach eine dem Körper $\Omega$ eigenthümliche natürliche Zahl, die die \Example{17}\emph{Classenzahl} genannt wird.

In dem einfachsten Falle, wo die Classenzahl gleich 1 ist, ist jedes Functional mit einer Zahl associirt, d.\,h. es kann jedes (ganze oder gebrochene) Functional durch Absonderung eines Zahlenfactors in eine Einheit verwandelt werden. In diesem Falle lässt sich jede ganze Zahl des Körpers $\Omega$ in \emph{Primzahlfactoren} zerlegen, und diese Körper haben eine Theorie, die im Wesentlichen mit der rationalen Zahlentheorie übereinstimmt. Für solche Körper ist die Einführung der Functionale und Ideale nicht nothwendig.

Hierher gehören neben dem Körper der rationalen Zahlen unter anderen der Körper der Gauss'schen imaginären Zahlen und der aus dritten Einheitswurzeln gebildeten Zahlen (Bd.~I, \Go{\Here-s-1-173}{\S.\,173}, 174).

\NextFolio{2}{557}\WSec{2}{154}{Die Gruppe der Idealclassen.}{Die Gruppe der Idealclassen.}
Die Idealclassen können auf Grund des folgenden Satzes componirt werden:

1. \emph{Sind $\varphi$, $\psi$, $\varphi_1$, $\psi_1$ Functionale und $\varphi$ äquivalent mit $\varphi_1$, $\psi$ äquivalent mit $\psi_1$, so ist auch $\varphi\psi$ äquivalent mit $\varphi_1 \psi_1$.}

Die Richtigkeit hiervon ergiebt sich unmittelbar aus der Definition. Denn wenn $\varphi:\varphi_1$ und $\psi:\psi_1$ mit Zahlen associirt sind, so ist auch $\varphi\psi:\varphi_1\psi_1$ mit einer Zahl associirt.

Ebenso ergiebt sich auch der umgekehrte Satz:

2. \emph{Ist $\varphi$ äquivalent mit $\varphi_1$ und $\varphi\psi$ äquivalent mit $\varphi_1\psi_1$, so ist auch $\psi$ äquivalent mit $\psi_1$.}

Betrachten wir also zwei Idealclassen $A$, $B$, die auch identisch sein können, und bilden das Product $\varphi\psi$ irgend eines Functionals $\varphi$ aus $A$ und eines Functionals $\psi$ aus $B$, so ist die Classe $C$, in der das Product $\varphi\psi$ vorkommt, unabhängig von der Wahl von $\varphi$ und $\psi$, und die Classe $C$ ist durch die beiden Classen $A$, $B$ völlig bestimmt. Wir nennen $C$ \emph{aus $A$ und $B$ componirt} und schreiben symbolisch
\Weq{}{1}{C = AB = BA.}

Die Classe $C$ enthält alle Producte eines Elementes von $A$ mit einem Element von $B$, kann aber auch noch andere Functionale enthalten.

Da diese Composition aus der wahren Multiplication abgeleitet ist, so gelten auch die Gesetze der Multiplication für diese Composition, nämlich das commutative und das associative Gesetz.

Es folgt ferner aus dem Satze 2., dass, wenn $AB = AB_1$ ist, auch $B = B_1$ sein muss, und folglich erzeugen die Idealclassen bei dieser Composition eine \emph{endliche Abel'sche Gruppe vom Grade $h$}, auf die wir alle Sätze anwenden können, die wir im zweiten Abschnitt dieses Bandes über solche Gruppen kennen gelernt haben.

Die Einheit dieser Gruppe ist die schon im \Go{\Here-s-2-152}{\S.\,152} definirte Hauptclasse $O$, die ja, wie wir gesehen haben, den Repräsentanten
\NFolio{2}{558}1 hat. Um entgegengesetzte Classen zu definiren, nehmen wir einen Repräsentanten $\varphi$ einer Classe $A$ und eine durch $\varphi$ theilbare Zahl $\alpha$. Ist dann $\alpha = \varphi\chi$, so ist $\chi$ ein Repräsentant der Classe $A^{-1}$, und es ist $AA^{-1} = O$.

Ist $A$ eine beliebige Classe, und $h$ die Classenzahl, so ist immer
\[A^h = O,\]
und wenn $k$ die kleinste positive Zahl ist, die der Bedingung
\[A^k = O\]
genügt, so ist $k$ ein Theiler von $h$. Daraus ergiebt sich der Satz:

3. \emph{Jedes Functional $\varphi$ in $\Omega$ gehört zu einem bestimmten Exponenten $k$, der ein Theiler der Classenzahl $h$ ist, so dass $\varphi^k$ associirt ist mit einer Zahl in $\Omega$.}

\UnitStart{c-2-18}{2}{Abschnitt 18. Discriminanten.}{Band II, Abschnitt 18}
\NextFolio{2}{559}\ChapterHead{Achtzehnter Abschnitt.}{Discriminanten.}
\WSec{2}{155}{Minimum einer quadratischen Form.}{Minimum einer quadratischen Form.}
Auf einem ganz neuen Weg hat Minkowski die Endlichkeit der Anzahl der Classen bewiesen\footnote{Ueber die positiven quadratischen Formen etc. Crelle, Bd.~107, 1891. Eingehender noch in dem Buche von Minkowski, „Geometrie der Zahlen“, Leipzig 1896.}, der von eigenthümlichen, zahlreicher Anwendungen fähigen Betrachtungen ausgeht und dabei zu dem lange vergeblich gesuchten Beweis eines Satzes über die Körperdiscriminante führt. Wir wollen hier in der Kürze die Hauptmomente dieser Untersuchungen mittheilen.

Minkowski geht aus von der Betrachtung einer quadratischen Form von $n$ Variablen
\Weq{e-2-155-1}{1}{f(x_1, x_2, \ldots, x_n) = \sum\limits^{i,k} a_{i,k}\, x_i x_k}
mit reellen Coëfficienten $a_{i,k}$, von der vorausgesetzt wird, dass sie sich in $n$ und nicht weniger positive Quadrate linearer Functionen zerlegen lässt (einer positiven Form, Bd.~I, \Go{\Here-s-1-81}{\S.\,81} bis 83).

Es möge eine dieser Darstellungen sein
\Weq{e-2-155-2}{2}{f(x_1, x_2, \ldots, x_n) = \xi_1^2 + \xi_2^2 + \cdots + \xi_n^2,}
worin
\Weq{e-2-155-3}{3}{\xi_i = \alpha_{1,i} x_1 + \alpha_{2,i} x_2 + \cdots + \alpha_{n,i} x_n}
ein System linearer Functionen der $x_i$ mit nicht verschwindender Determinante ist. Setzen wir
\Weq{e-2-155-4}{4}{A = \sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n},}
\NFolio{2}{560}so ist die Determinante $D$ der quadratischen Form \Go{\Here-e-2-155-1}{(1)} (Bd.~I, \Go{\Here-s-1-59}{\S.\,59})
\Weq{e-2-155-5}{5}{D = \sum \pm a_{1,1}a_{2,2}\ldots a_{n,n} = A^2.}

Die $\alpha_{i,k}$ sind dann gleichfalls reelle Zahlen, die auf unendlich viele Arten bestimmt werden können. Wir nehmen eine beliebige, aber weiterhin unveränderliche Transformation \Go{\Here-e-2-155-2}{(2)}, \Go{\Here-e-2-155-3}{(3)} an.

Das Gleichungssystem \Go{\Here-e-2-155-3}{(3)} möge, nach den $x$ aufgelöst, ergeben:
\Weq{e-2-155-6}{6}{x_i = \beta_{1,i}\xi_1 + \cdots + \beta_{n,i}\xi_n.}

Wir wollen nun den Variablen $x_i$ nur ganze rationale Zahlwerthe beilegen. Dann ist klar, dass die Function $f$ nur verschwinden kann, wenn alle $x_i$ verschwinden, und dass ihr Werth, wenn wir diesen Fall ausschliessen, nicht unter einen gewissen endlichen Grenzwerth $M$ heruntersinken kann, den wir das \emph{Minimum der Form} $f$ nennen. Denn sinkt der Werth von $f$ unter einen Werth $\alpha^2$ herunter, so müssen nach \Go{\Here-e-2-155-2}{(2)} alle $\xi_i$ dem absoluten Werthe nach unter $\alpha$ herunter sinken, und nach \Go{\Here-e-2-155-6}{(6)} würden für ein hinlänglich kleines $\alpha$ sämmtliche $x_i$ unter 1 herabgedrückt werden und müssten dann, da es ganze Zahlen sind, alle gleich Null sein.

Es kommt vor Allem darauf an, nicht sowohl das Minimum genau zu bestimmen, als eine möglichst kleine obere Grenze dafür zu finden, über die es nicht hinausgehen kann.

Wir bedienen uns jetzt mit Minkowski einer Ausdrucksweise, die einer Geometrie im Raume von $n$ Dimensionen entnommen ist, die ausserordentlich einfach zu dem gewünschten Resultat führt. Für die Fälle $n=2$, $n=3$ sind die dabei gebrauchten Ausdrücke vollständig anschaulich und allereinfachster Art. Wir empfehlen dem Leser, sich die nun auszuführenden Schritte an diesen beiden speciellen Fällen anschaulich klar zu machen. Bei grösseren Werthen von $n$ geht freilich die eigentliche Anschauung verloren. Man hat dann diese Ausdrücke als kurze Bezeichnung gewisser analytischer Verhältnisse anzusehen, wobei noch die Analogie mit dem gewöhnlichen Raume die Auffassung erleichtert. Es hat nicht die geringste Schwierigkeit, alle diese Ausdrücke durch rein analytische Formeln zu ersetzen; es würde darunter aber sehr die Kürze des Ausdrucks und die Leichtigkeit der Auffassung leiden.

Wir bezeichnen also jetzt die Variablen $\xi_1, \ldots, \xi_n$ als Coordinaten
\NFolio{2}{561}eines Punktes $\xi$ in einem Raume von $n$ Dimensionen
$R_\xi$ und nennen den Ausdruck
\Weq{e-2-155-7}{7}{\varrho = \sqrt{(\xi_1' - \xi_1'')^2 + (\xi_2' - \xi_2'')^2 + \cdots + (\xi_n' - \xi_n'')^2},}
die \emph{Entfernung} der beiden Punkte $\xi'$, $\xi''$.

Wenn wir in \Go{\Here-e-2-155-3}{(3)} die Variablen $x_i$ alle ganzzahligen Werthe
durchlaufen lassen, so geben uns die zugehörigen Werthe der $\xi_i$
ein Punktsystem im Raume $R_\xi$. Der Punkt, der den Werthen $x_i =
0$ entspricht, ist der Coordinaten-Anfangspunkt oder der \emph{Nullpunkt}.
Die Gesammtheit dieser Punkte bleibt ungeändert, wenn wir $x_i$
durch $x_i + x_i^{(0)}$ ersetzen, wenn $x_1^{(0)},\Br  x_2^{(0)},\Br  \ldots,\Br 
x_n^{(0)}$ ein festes System ganzer Zahlen bedeutet. Wir können diese
Thatsache auch so ausdrücken, dass das Punktsystem der $\xi_i$ mit
sich selbst zur Deckung kommt, wenn es eine Parallelverschiebung
erfährt, bei dem der Nullpunkt an den Ort eines beliebig gegebenen
anderen Punktes des Systems gelangt; oder auch: Die Punkte des
Systems sind zu jedem seiner Punkte in derselben Weise gelagert, wie
zu jedem anderen.

Wir wollen dies System ein \Example{130}\emph{Punktgitter} nennen und seine
einzelnen Punkte die \emph{Gitterpunkte}.

Nach \Go{\Here-e-2-155-2}{(2)} und \Go{\Here-e-2-155-7}{(7)} ist der Werth von $f$ das Quadrat der Entfernung des
Punktes $\xi$ vom Nullpunkte und folglich ist $\sqrt{M}$ die
\emph{kleinste Entfernung zweier Gitterpunkte}, die in dem ganzen System
vorkommt.

Ausser den Entfernungen in dem Raume $R_n$\Sic{2x327} haben wir auch noch
Volumina zu betrachten, d.\,h. die Werthe des $n$-fachen Integrals
\Weq{e-2-155-8}{8}{V_\xi = \int\!\!\int \ldots \int d\xi_1\, d\xi_2 \ldots d\xi_n,}
worin die Variablen $\xi_1, \xi_2, \ldots, \xi_n$ irgend ein
endliches Gebiet $G_\xi$ erfüllen, was etwa durch eine oder mehrere
Ungleichungen bestimmt ist. So ist das durch die Bedingung
\Weq{}{9}{\xi_1^2 + \xi_2^2 + \cdots + \xi_n^2 \leqq 1 \text{ oder auch } \sum(\xi_i - \xi_i^0)^2 \leqq 1}
bei beliebigen Werthen $\xi_i^0$ begrenzte Gebiet eine
\emph{$n$-dimensionale Kugel} vom Radius 1, deren Volumen wir mit $K_n$
bezeichnen wollen. Aus jedem Gebiete $G_\xi$ können wir ein
\emph{ähnliches Gebiet} $G_\xi^{(t)}$ ableiten, indem wir die Coordinaten
alle im Verhältniss $t^{\frac{1}{n}} : 1$ vergrössern. Ist $V^{(t)}$
das Volumen des neuen Gebietes, so ist nach \Go{\Here-e-2-155-8}{(8)}
\Weq{e-2-155-10}{10}{V^{(t)} = t\,V.}

\NFolio{2}{562}Betrachten wir ausser dem Raume $R_\xi$ noch einen zweiten Raum $R_x$,
in dem die durch \Go{\Here-e-2-155-3}{(3)} oder \Go{\Here-e-2-155-6}{(6)} bestimmten Variablen $x$ die Coordinaten
sind, so entspricht jedem Punkte des einen Raumes ein und nur ein
Punkt des anderen Raumes. Einem endliche\Sic{2x328}
Gebiete $G_\xi$ entspricht ein endliches Gebiet $G_x$.

Um die Beziehung zwischen dem Volumen $V_\xi$ und $V_x$ zu ermitteln,
müssen wir das Integral \Go{\Here-e-2-155-8}{(8)} nach den Regeln über die Umformung
mehrfacher Integrale behandeln, wofür die allgemeine Formel gilt:
\Weq{e-2-155-11}{11}{\int\!\int\!\ldots\!\int d\xi_1\, d\xi_2 \ldots d\xi_n
= \int\!\int\!\cdots\!\int
\sqrt{\left(\sum\pm\frac{d\xi_1}{dx_1}\frac{d\xi_2}{dx_2}\cdots\frac{d\xi_n}{dx_n}\right)^{2}}\,
dx_1\, dx_2 \cdots dx_n\footnotemark{}.}
\footnotetext{Die allgemeine Formulirung dieser Umformung rührt von
Jacobi her (De determinantibus functionalibus; Crelle,
Bd.~22, 1891\Sic{2x329}, gesammelte Werke, Bd.~3). Die Ableitung findet sich in
den meisten ausführlicheren Lehrbüchern der Integralrechnung, z.\,B.
Serret-Harnack, Bd.~2; Lipschitz, Lehrbuch der
Analysis Bd.~2; auch Baltzer, Determinanten.}

Setzen wir darin für die Functionaldeterminante den Werth \Go{\Here-e-2-155-4}{(4)} oder
\Go{\Here-e-2-155-5}{(5)} ein, so ergiebt sich
\Weq{}{12}{V_\xi = \sqrt{D}\ V_x,}
worin nun das Integral
\Weq{}{13}{V_x = \int\!\int\!\cdots\!\int d x_1\, d x_2 \cdots d x_n}
sich auf das Gebiet $G_x$ bezieht.

Das Integral $V_x$ können wir als Grenzwerth einer Summe von
Elementen $\Delta x_1 \Delta x_2 \ldots \Delta x_n$ auffassen, und
wenn wir den Incrementen $\Delta x_i$ allen die Grösse $1 : t^{\frac1n}$
geben, so wird jedes dieser Elemente den Werth $1 : t$ haben.
Bedeutet $Z_t$ die Anzahl dieser Elemente, so ist $V_x$ der
Grenzwerth, dem sich das Verhältniss $Z_t : t$ bei unendlich
wachsendem $t$ nähert, also
\Weq{e-2-155-14}{14}{V_x = \Lim\limits_{t\,=\,\infty} \frac{Z_t}{t}.}

Nun ist die Anzahl der Elemente $Z_t$ ebenso gross, wie die Anzahl
der Punkte im Inneren von $G_x$, deren Coordinaten den Ausdruck
\[x_1 = h_1 t^{-\frac1n},\ x_2 = h_2 t^{-\frac1n},\ \ldots,\ x_n = h_n t^{-\frac1n}\]
mit ganzzahligen $h_1, h_2, \ldots, h_n$ haben, oder auch gleich der Anzahl
\NFolio{2}{563}der Punkte mit ganzzahligen Coordinaten, die in einem im
Verhältniss $t^{\frac1n} : 1$ vergrösserten Gebiet $G_x^{(t)}$
liegen, und diese Zahl ist ebenso gross wie die Anzahl der
Gitterpunkte, die in dem Gebiete $G_\xi^{(t)}$ liegen. Wir haben
also folgenden Satz:

\emph{Ist $G_\xi$ irgend ein endliches Gebiet im Raume $R_\xi$
und $G_\xi^{(t)}$ das aus $G_\xi$ durch Vergrösserung im
Linearverhältniss $t^{\frac1n} : 1$ abgeleitete Gebiet; ist $Z_t$
die Anzahl der im Inneren von $G_\xi^{(t)}$ liegenden Gitterpunkte,
so ist das durch $G_\xi$ bestimmte Volumen}
\Weq{e-2-155-15}{15}{V_\xi = \sqrt{D}\ \Lim\limits_{t\,=\,\infty} \frac{Z_t}{t}.}

Wir legen jetzt um jeden Gitterpunkt als Mittelpunkt eine
$n$-dimensionale Kugel vom Radius $\frac12\sqrt{M}$. Da $\sqrt{M}$
die kleinste Entfernung von irgend zwei Gitterpunkten ist, so können
je zwei dieser Kugeln kein Gebiet gemein haben; sie können sich
höchstens in einem Punkte berühren, und keine dieser Kugeln enthält
ausser ihrem Mittelpunkte einen weiteren Gitterpunkt. Eine solche
Kugel hat nach \Go{\Here-e-2-155-10}{(10)} das Volumen
\[K_n \left(\frac{\sqrt{M}}{2}\right)^{n},\]
und das Gesammtvolumen aller der Kugeln, deren Mittelpunkt im
Inneren von $G_\xi^{(t)}$ liegt, ist
\[V_1^{(t)} = Z_t\, K_n \left(\frac{\sqrt{M}}{2}\right)^{n}.\]

Dies Volumen $V_1^{(t)}$ ist aber offenbar kleiner als $V^{(t)}$,
wenigstens wenn wir von den Kugeln, die zum Theil aus dem Gebiete
$G^{(t)}$ herausragen, absehen, deren Gesammtvolumen, durch $t$
dividirt, mit unendlich wachsendem $t$ gegen Null convergirt, weil
sein Gebiet nur einen Theil von $G^{(t)}$ erfüllt, und folglich ist
auch $V$ grösser als der Grenzwerth von $V_1^{(t)} : t$, also
\[V > \Lim \frac{Z_t\, K_n}{t} \left(\frac{\sqrt{M}}{2}\right)^{n},\]
und daraus nach \Go{\Here-e-2-155-15}{(15)}
\Weq{e-2-155-16}{16}{\sqrt{D} > K_n \left(\frac{\sqrt{M}}{2}\right)^{n}.}

Da es nun leicht ist, das Volumen $K_n$ zu bestimmen, so ist
hierdurch die Aufgabe gelöst, und eine obere Grenze für $M$
gefunden.

\NFolio{2}{564}Wir wollen hier nicht den genauen Werth für $K_n$ einsetzen, sondern
einen einfacher auszudrückenden kleineren Werth, wodurch die
Ungleichung \Go{\Here-e-2-155-11}{(11)} um so\Sic{2x330} mehr richtig wird.

Nach der Definition ist
\Weq{e-2-155-17}{17}{K_n = \int\!\int\!\cdots\!\int d\xi_1\, d\xi_2 \ldots d\xi_n,}
mit der Begrenzung
\Weq{e-2-155-18}{18}{\xi_1^2 + \xi_2^2 + \cdots + \xi_n^2 \leqq 1.}

Die Grenzgleichung \Go{\Here-e-2-155-18}{(18)} ist sicher erfüllt, wenn wir die $\xi_i$
auf die Intervalle
\Weq{}{19}{-\frac{1}{\sqrt{n}} < \xi_i < \frac{1}{\sqrt{n}}}
beschränken, was geometrisch die Bedeutung hat, dass wir die Kugel
durch den eingeschriebenen Würfel ersetzen. Demnach ist
\[K_n > \int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
\int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
\cdots
\int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
d\xi_1\, d\xi_2 \cdots d\xi_n,\]
und wenn diese Integration ausgeführt wird,
\Weq{e-2-155-20}{20}{K_n > \left(\frac{2}{\sqrt{n}}\right)^{n}.}

Die hierdurch bestimmte obere Grenze\Sic{2x331} wird von $K_n$ niemals
erreicht, wenn wir von dem Falle $n = 1$ absehen.

Die Vergleichung von \Go{\Here-e-2-155-20}{(20)} mit \Go{\Here-e-2-155-16}{(16)} ergiebt einen sehr einfachen
Ausdruck für den oberen Grenzwerth von $M$, nämlich
\Weq{}{21}{M < n \sqrt[n]{D},}
und $M$ ist (von dem Falle $n = 1$ abgesehen) wirklich kleiner, und
nicht gleich dem Werthe $n \sqrt[n]{D}$.

Dies zeigt sich klar, wenn man eine noch etwas engere Grenze für
$M$ aufsucht.

Die Bedingung \Go{\Here-e-2-155-18}{(18)} ist sicher dann erfüllt, wenn wir
\Weq{e-2-155-22}{22}{-\alpha < \xi_n < \alpha,\qquad \xi_1^2 + \xi_2^2 + \cdots + \xi_{n-1}^2 < 1 - \alpha^2}
setzen, wo $\alpha$ ein beliebiger positiver echter Bruch sein kann.
(Die geometrische Bedeutung hiervon ist die, dass man die Kugel
durch einen eingeschriebenen Cylinder von der Höhe $2\alpha$
ersetzt). Es ist also
\[\begin{gathered}
K_n > 2\alpha \int\!\int\!\cdots\!\int d\xi_1\, d\xi_2 \ldots d\xi_{n-1}\\
\xi_1^2 + \xi_2^2 + \cdots + \xi_{n-1}^2 < 1 - \alpha^2.
\end{gathered}\]

\NFolio{2}{565}Wenn man in dem $(n-1)$fachen Integral $\xi_i$ durch
$\sqrt{1-\alpha^2}\,\xi_i$ ersetzt, so findet man dafür den Werth
$\sqrt{(1-\alpha^2)}^{\,n-1} K_{n-1}$, und es findet sich also die
Ungleichung
\[K_n > 2\alpha \sqrt{(1-\alpha^2)}^{\,n-1} K_{n-1}.\]

Nun wollen wir $\alpha$ so wählen, dass $2\alpha
\sqrt{(1-\alpha^2)}^{\,n-1}$ so gross als möglich wird, und dafür
findet man nach der gewöhnlichen Regel durch Nullsetzen des
Differentialquotienten
\[\alpha = \frac{1}{\sqrt{n}}.\]

Daraus
\[K_n > 2\, \frac{\sqrt{(n-1)}^{\,n-1}}{\sqrt{n}^{\,n}}\, K_{n-1}\]
\[\Tight \left(\frac{\sqrt{n}}{2}\right)^{n} K_n > \left(\frac{\sqrt{n-1}}{2}\right)^{n-1} K_{n-1}.\]

Setzt man also
\[K_n = \left(\frac{2}{\sqrt{\Theta_n\, n}}\right)^{n},\]
so ist
\Weq{e-2-155-23}{23}{\Theta_n^n < \Theta_{n-1}^{n-1},}
also $\Theta_n^n$ eine mit wachsenden $n$ abnehmende Zahl. Zugleich
ergiebt sich aus \Go{\Here-e-2-155-16}{(16)}
\Weq{e-2-155-24}{24}{M < \Theta_n\, n\, \sqrt[n]{D}.}

Für $n = 2$ ist $K_n$ gleich dem Flächeninhalt des Kreises mit dem
Radius 1, d.\,h. gleich der Ludolfischen Zahl $\pi$, und
daraus ergiebt sich
\[\Theta_2 = \frac{2}{\pi} < 0{,}636,\qquad \Theta_2^2 < 0{,}404,
\Sic{2x333}\]
und es gilt also nach \Go{\Here-e-2-155-22}{(22)} und \Go{\Here-e-2-155-23}{(23)}\Sic{2x332} die für alle Werthe von $n$,
die grösser als 1 sind, gültige Grenzbestimmung:
\Weq{e-2-155-25}{25}{M < n \sqrt[n]{0{,}404\, D}\footnotemark{}.}
\footnotetext{Für specielle Anwendungen ist es nützlich, die Grenze
so genau als möglich zu kennen. Dazu dient eine genaue Berechnung
des Integrals $K_n$ nach seiner Definition \Go{\Here-e-2-155-17}{(17)}, \Go{\Here-e-2-155-18}{(18)}, die sich
leicht nach verschiedenen Methoden der Integralrechnung, z.\,B.
mittelst des discontinuirlichen Factors von Dirichlet,
ausführen lässt:
\[K_n = \frac{\Gamma\left(\frac12\right)^{n}}{\Gamma\left(1+\frac{n}{2}\right)},\]
worin $\Gamma(x)$ die Gammafunction bedeutet, für die die Gleichungen
\[\Gamma(x) = (x-1)\,\Gamma(x-1), \quad \Gamma\left(\frac{1}{2}\right) = \sqrt{\pi}\]
bestehen, so dass $K_n$ durch rationale Zahlen und durch $\sqrt{\pi}$ ausgedrückt ist.

(Vergl. z.\,B. Vorlesungen über die Theorie der bestimmten Integrale
nach Lejeune-Dirichlet von G.\,F. Meyer herausgegeben, \S.\,175.
Leipzig 1871).

Daraus ergiebt sich
\[\Theta_n = \frac{4}{n\pi}\,\Gamma\left(1 + \frac{n}{2}\right)^{\frac{2}{n}},\]
was nach den Näherungsformeln für die $\Gamma$-Function für grosse
Werthe von $n$ nahe mit
\[\frac{2}{\pi e} = 0{,}234\ldots\]
übereinstimmt. (Minkowski, Crelle, Bd.~107, S.~292).}

\NextFolio{2}{566}\WSec{2}{156}{Anwendung auf algebraische Körper.}{Anwendung auf algebraische Körper.}
Aus dem Minimum für eine positive quadratische Form kann
man ein Minimum von Linearformen ableiten, indem man eine
positive quadratische Form als Summe von Quadraten von Linearformen
auffasst. Darauf beruhen die folgenden Anwendungen
auf die Theorie der algebraischen Körper, denen wir einen Hülfssatz
vorausschicken:

1. \emph{Sind $a_1, a_2, \ldots, a_n$ reelle positive Zahlwerthe, so ist}
\Weq{e-2-156-1}{1}{a_1 + a_2 + \cdots + a_n \geqq n \sqrt[n]{a_1 a_2 \ldots a_n}.}

Dieser Satz ist offenbar richtig für $n=2$, denn es ist
$a_1 + a_2 - 2\sqrt{a_1 a_2} = (\sqrt{a_1} - \sqrt{a_2})^2$, also nie negativ. Wir
wenden also die vollständige Induction an, indem wir die Formel
\Go{\Here-e-2-156-1}{(1)} für $n-1$ Glieder als schon erwiesen annehmen. Nehmen
wir dann an, dass $a_n$ von keinem der übrigen $a$ an Grösse übertroffen
wird, so ist
\[a_n \geqq \sqrt[n-1]{a_1 a_2 \ldots a_{n-1}} = b,\]
und
\[a_1 + a_2 + \cdots + a_{n-1} \geqq (n-1)\,b.\]
Also ist
\[a_1 + a_2 + \cdots + a_n \geqq a_n + (n-1)\,b,\]
und folglich
\[\frac{a_1 + a_2 + \cdots + a_n}{n} \geqq b + \frac{a_n - b}{n},\]
\NFolio{2}{567}und nach dem binomischen Satze, da $a_n - b$ nicht negativ ist,
\[\left(\frac{a_1 + a_2 + \cdots + a_n}{n}\right)^n \geqq b^n + b^{n-1}(a_n - b) = a_n b^{n-1},\]
dies aber fällt mit der zu beweisenden Ungleichung \Go{\Here-e-2-156-1}{(1)} zusammen.

Es sei nun $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis eines algebraischen  Körpers $\Omega$. Es sei ferner $\varphi$ ein beliebiges ganzes Functional.

Wir nehmen eine Basis von $\varphi$ an (\Go{\Here-s-2-146}{\S.\,146}): \Weq{}{2}{(\beta_1, \beta_2, \ldots, \beta_n) = \begin{pmatrix} b_{1,1} & \ldots & b_{1,n} \\ \cdot & \cdots & \cdot \\ b_{n,1} & \ldots & b_{n,n} \end{pmatrix} (\omega_1, \omega_2, \ldots, \omega_n),}
so dass
\Weq{}{3}{N_a(\varphi) = \pm \sum \pm b_{1,1} \ldots b_{n,n}}
wird. Aus der mit $\varphi$ associirten Linearform
\Weq{e-2-156-4}{4}{\eta = \beta_1 x_1 + \beta_2 x_2 + \cdots + \beta_n x_n}
erhalten wir dann alle durch $\varphi$ theilbaren ganzen Zahlen des
Körpers $\Omega$, wenn für die $x_1, x_2, \ldots, x_n$ alle möglichen Combinationen
ganzer Zahlen gesetzt werden.

Aus \Go{\Here-e-2-156-4}{(4)} ergeben sich $n$ verschiedene Formen $\eta_1, \eta_2, \ldots, \eta_n$,
wenn wir zu den $n$ conjugirten Körpern, $\Omega_1,\Br  \Omega_2,\Br  \ldots,\Br  \Omega_n$ übergehen. Das Quadrat der Determinante dieses Systems von
$n$ Formen ist nach \Go{\Here-s-2-147}{\S.\,147} gleich der Discriminante
\Weq{e-2-156-5}{5}{\Delta(\beta_1, \beta_2, \ldots, \beta_n) = \pm N_a(\varphi)^2 \Delta,\Sic{2x334}}
wenn $\Delta$ die Grundzahl des Körpers bedeutet.

Die conjugirten Körper $\Omega_1, \Omega_2 \ldots$ können theils reell, theils
paarweise conjugirt imaginär sein. Wir bezeichnen, wie früher
schon mehrfach, mit $|\omega|$ den \emph{absoluten Werth} einer reellen
oder complexen Grösse und betrachten, indem wir unter
$x_1, x_2, \ldots, x_n$ reelle Variable verstehen, die quadratische Form
\Weq{}{6}{f(x_1, x_2, \ldots, x_n) = |\eta_1|^2 + |\eta_2|^2 + \cdots + |\eta_n|^2 = S\,|\eta|^2.}

Ist $\Omega$ reell, so ist
\Weq{e-2-156-7}{7}{|\eta|^2 = \eta^2,}
also das Quadrat einer reellen linearen Form. Wenn aber $\Omega, \Omega'$
zwei conjugirt imaginäre unter den conjugirten Körpern sind, so
sind auch die entsprechenden Linearformen $\eta, \eta'$ conjugirt imaginär, und es ist
\Weq{e-2-156-8}{8}{|\eta|^2 = |\eta'|^2 = \eta \eta'}
\NFolio{2}{568}die Summe von zwei Quadraten reeller Linearformen. Das Product
$\eta \eta'$ tritt dann mit dem Factor 2 in der Function $f$ auf.
Daher ist $f$ unter allen Umständen eine positive Form.

Nach \Go{\Here-e-2-156-7}{(7)}, \Go{\Here-e-2-156-8}{(8)} lässt sich aber $f$ auch als quadratische Form
der Variablen $\eta_1, \eta_2, \ldots, \eta_n$
\Weq{}{9}{f = F(\eta_1, \eta_2, \ldots, \eta_n) = \sum\limits^{i,k} a_{i,k}\,\eta_i \eta_k}
auffassen, und hierin ist, wenn $\eta_i$ reell ist, $a_{i,i} = 1$, und wenn
$\eta_i, \eta_k$ ein conjugirt imaginäres Paar ist, $a_{i,k} = 1$. Alle übrigen
Coëfficienten sind $= 0$. Die Determinante von $F$ ist also $= \pm 1$,
weil in jeder Zeile und in jeder Colonne nur ein von Null verschiedenes
Element mit dem Werthe 1 vorkommt. Nach Bd.~I,
\Go{\Here-s-1-56}{\S.\,56} ist die Determinante der Form $f$ gleich dem Product der
Determinante von $F$ und dem Quadrate der Determinante der
linearen Formen $\eta$, also nach \Go{\Here-e-2-156-5}{(5)}
\Weq{}{10}{= \pm [N_a(\varphi)]^2 \Delta,}
wo das Zeichen so zu wählen ist, dass der Werth positiv ausfällt.

Nach \Go{\Here-e-2-155-24}{\S.\,155, (24)} kann man nun für die $x_i$ solche ganze
rationale Zahlen setzen, dass
\Weq{}{11}{f(x_1, x_2, \ldots, x_n) < \Theta_n\, n \sqrt[n]{\pm \Delta N_a(\varphi)^2}}
wird, worin $\Theta_n$, wenn $n$ grösser als 1 ist, ein echter Bruch und
immer kleiner als $\sqrt[n]{0{,}404}$\Sic{2x335} ist. Setzt man diese Werthe von $x_i$ in
\Go{\Here-e-2-156-4}{(4)} ein, so geht $\eta$ in eine ganze durch $\varphi$ theilbare Zahl $\beta$ über,
und wir haben also damit den Satz:

2. \emph{Ist $\varphi$ irgend ein ganzes Functional in $\Omega$, so giebt}
\emph{es eine durch $\varphi$ theilbare ganze Zahl $\beta$ in $\Omega$ von}
\emph{der Eigenschaft, dass}
\Weq{e-2-156-12}{12}{S\,|\eta|^2 < \Theta_n\, n \sqrt[n]{\pm \Delta [N_a(\varphi)]^2}\Sic{2x336}}
\emph{wird, worin $\Delta$ die Grundzahl des Körpers und}
\emph{$\pm \Delta$ positiv ist.}

Das Product der conjugirten Werthe $\eta$ ist gleich der Norm
von $\eta$, und daher ist nach dem Hülfssatze 1. [mit Rücksicht auf
\Go{\Here-e-2-156-7}{(7)} und \Go{\Here-e-2-156-8}{(8)}]
\Weq{}{13}{n \sqrt[n]{[N(\eta)]^2} \leqq S\,|\eta|^2,}
und also folgt nach \Go{\Here-e-2-156-12}{(12)} die auf die absoluten Werthe bezügliche
Ungleichung:
\Weq{e-2-156-14}{14}{N(\eta)^2 < \Theta_n^n\, [N_a(\varphi)]^2\, \Delta.}

Da nun $\eta$ durch $\varphi$ theilbar ist, so können wir
\[\varepsilon \eta = \varphi \psi, \quad \pm N(\eta) = N_a(\varphi)\, N_a(\psi)\]
\NFolio{2}{569}setzen, worin $\psi$ ein ganzes Functional, $\varepsilon$ eine Einheit ist, und
erhalten aus \Go{\Here-e-2-156-14}{(14)}
\Weq{e-2-156-15}{15}{N_a(\psi) < \sqrt{\pm 0{,}404\, \Delta}.\Sic{2x339}}

Da wir für $\varphi$ jedes ganze Functional setzen können, so kann
$\psi$ ein Repräsentant eines Ideals einer beliebigen Classe sein, und
wir haben damit den wichtigen Satz bewiesen:

3. \emph{In jeder Idealclasse können wir einen Repräsentanten finden, dessen Norm kleiner als die Quadratwurzel aus dem absoluten Werthe der Grundzahl des Körpers ist.}

Die im \Go{\Here-s-2-153}{\S.\,153} zum Beweise der Endlichkeit der Classenzahl
benutzte obere Grenze für die Norm eines Ideals einer Classe
wird hierdurch in viel schärferer Weise bestimmt.

Aber noch einen anderen sehr bemerkenswerthen Schluss
gestattet die Ungleichung \Go{\Here-e-2-156-15}{(15)}. Da nämlich $N_a(\psi)$ eine positive
ganze Zahl, also mindestens gleich 1 ist, so geht aus \Go{\Here-e-2-156-15}{(15)} hervor, dass, abgesehen von dem Falle $n=1$, $\Delta$ absolut grösser als
1 sein muss, \emph{dass es also ausser dem Körper der rationalen
Zahlen keinen Körper giebt, dessen Grundzahl $\pm 1$ wäre.} Dies
ist der von Minkowski zuerst erbrachte, früher lange vergeblich
gesuchte Beweis dieses wichtigen Satzes\footnote{In einem Briefe an Hermite (Comptes rendus d. Pariser Akademie,
26. Januar 1891) und auch in dem oben erwähnten Buche findet Minkowski eine weit engere Grenze, indem er nicht nur das Minimum
der quadratischen Formen, sondern noch anderer Functionen betrachtet,
wie $\eta_1^p + \eta_2^p + \cdots + \eta_n^p$, worin $p$ eine beliebige positive Zahl ist, die
nicht einmal ganz zu sein braucht. Für $p=1$ ergiebt sich, wenn $n-\nu$
die Anzahl der conjugirt imaginären Paare ist:
\[N_a(\psi) < \left(\frac{4}{\pi}\right)^{\mu-\nu} \frac{1\cdot 2\cdot 3\ldots n}{n^n}\, \sqrt{\pm \Delta}. \Sic{2x337}\]

Daraus lassen sich noch weitere Schlüsse ziehen, wie die: Die Grundzahl
eines quadratischen Körpers muss grösser als 4 oder keiner als\Sic{2x338}
$-2$ sein; die Grundzahl eines cubischen Körpers muss grösser als 20
oder kleiner als $-12$ sein etc.}.

\WSec{2}{157}{Primfactoren der natürlichen Primzahlen.}{Primfactoren der natürlichen Primzahlen.}
Eine genauere Untersuchung der im \Go{\Here-s-2-146}{\S.\,146} erklärten Basisform
$\tau$ von $\mathfrak{o}$ des Körpers $\Omega$ soll uns nun das Mittel geben,
\NFolio{2}{570}jede beliebig gegebene natürliche Primzahl $p$ in ihre Primfactoren
wirklich zu zerlegen, und damit alle Primideale des Körpers $\Omega$,
oder wenigstens Repräsentanten aller Primideale wirklich
darzustellen\footnote{Wir folgen hier einer Arbeit von Hensel: „Untersuchung der
Fundamentalgleichung einer Gattung für eine reelle Primzahl als Modul
und Bestimmung der Theiler der Discriminante“ (Crelle's Journ., Bd.~113).
Zu erwähnen sind auch die anderen Arbeiten von Hensel, Ebend.,
Bd.~101, 104, 105, 113.}.

Es sei $\mathfrak p$ ein beliebiges Primideal vom Grade $f$, so dass
\Weq{}{1}{N(\mathfrak p) = p^f}
ist, worin $p$ eine natürliche Primzahl bedeutet, die durch den
Primfactor $\mathfrak p$ theilbar ist. $f$ ist ein positiver Exponent
$\leqq n$. Die kleinste ganze rationale Zahl, die durch $\mathfrak p$
theilbar ist, ist $p$, und jede andere ganze rationale Zahl, die durch
$\mathfrak p$ theilbar ist, ist daher auch durch $p$ theilbar
(\Go{\Here-s-2-138}{\S.\,138}).

Wir müssen nun auch Congruenzen mit dem Modul $\mathfrak p$ zwischen
ganzen Functionen beliebiger Variablen mit Coëfficienten in
$\mathfrak o$ betrachten und bemerken, dass zwei solche Functionen
nach \Go{\Here-s-2-143}{\S.\,143}, 2. \emph{dann und nur dann congruent sind, wenn die
entsprechenden Coëfficienten congruent sind.}

Den Körper der rationalen Zahlen bezeichnen wir mit $R$ und nennen
demnach eine Function mit rationalen Coëfficienten auch eine \emph{Function
in} $R$.

Die Basisform von $\mathfrak o$
\Weq{}{2}{\tau = \omega_1 t_1 + \omega_2 t_2 + \cdots + \omega_n t_n}
genügt, wie wir im \Go{\Here-s-2-146}{\S.\,146} gesehen haben, einer Gleichung
$n^{\text{ten}}$ Grades $F(\tau) = 0$, deren Coëfficienten ganze
rationale Functionen von $t_1, t_2, \ldots, t_n$ sind. Es ist also
$F(\tau)$ jedenfalls durch $\mathfrak p$ theilbar, und daraus folgt,
dass es ganze Functionen $\Phi(t)$ in $R$ giebt, die ausser $t$
irgend welche Variable enthalten können, die durch die Substitution
$t = \tau$ in durch $\mathfrak p$ theilbare Functionale in
$\mathfrak o$ übergehen, die also der Congruenz
\Weq{e-2-157-3}{3}{\Phi(\tau) \equiv 0 \pmod{\mathfrak p}}
genügen, und wir werden also sagen können, $\tau$ \emph{ist eine Wurzel der
Congruenz}
\Weq{e-2-157-4}{4}{\Phi(t) \equiv 0 \pmod{\mathfrak p}.}

Die Function $\Phi$ wird gewiss die Variablen $t_1, t_2, \ldots, t_n$
enthalten müssen; sie kann aber auch noch andere Variable enthalten,
\NFolio{2}{571}und wenn wir also die Variablen von $\Phi$ mit $t, u_1, u_2,
\ldots$ bezeichnen, werden wir auch setzen
\Weq{}{5}{\Phi(t) = \Phi(t, u_1, u_2, \ldots),}
oder kürzer $\Phi(t, u)$, und diese Function enthält ganze rationale
Zahlencoëfficienten. Wenn wir die Function $\Phi(t)$ in die
$p^{\text{te}}$ Potenz erheben, und die Formel \Go{\Here-s-2-150}{\S.\,150}, 4. anwenden,
so folgt aus der Congruenz \Go{\Here-e-2-157-3}{(3)} eine neue Congruenz
\Weq{e-2-157-6}{6}{\Phi(\tau^p, u_1^p, u_2^p, \ldots) \equiv 0 \pmod{\mathfrak p}.}

Ebenso ist aber auch
\Weq{}{7}{\tau^p \equiv \omega_1^p t_1^p + \omega_2^p t_2^p + \cdots + \omega_n^p t_n^p.}

Wenn wir dies in die Congruenz \Go{\Here-e-2-157-6}{(6)} substituiren, so entsteht eine
durch $\mathfrak p$ theilbare Function, in der die Variablen
$u_1, u_2, \ldots$, unter denen ja die $t_1, t_2, \ldots, t_n$ mit
enthalten sind, nur in der $p^{\text{ten}}$ Potenz vorkommen. Die
Congruenz muss also richtig bleiben, wenn wir die $u_1^p, u_2^p,
\ldots$ und also auch die $t_1^p, t_2^p, \ldots, t_n^p$ durch
unabhängige Variable $u_1,\Br  u_2,\Br  \ldots\Br  t_1,\Br  t_2,\Br  \ldots,\Br  t_n$ ersetzen
(\Go{\Here-s-2-143}{\S.\,143}).

Setzen wir demnach
\Weq{}{8}{\tau_1 = \omega_1^p t_1 + \omega_2^p t_2 + \cdots + \omega_n^p t_n,}
so ergiebt sich aus \Go{\Here-e-2-157-6}{(6)}
\[\Phi(\tau_1, u_1, u_2, \ldots) \equiv 0 \pmod{\mathfrak p},\]
und folglich ist $\tau_1$ auch eine Wurzel der Congruenz \Go{\Here-e-2-157-4}{(4)}.

Dieses nämliche Verfahren lässt sich wiederholt anwenden, und wir
finden, dass auch
\[\tau_2 = \omega_1^{p^2} t_1 + \omega_2^{p^2} t_2 + \cdots + \omega_p^{p^2} t_n
\Sic{2x340}\]
Wurzel der Congruenz \Go{\Here-e-2-157-4}{(4)} ist, u.\,s.\,f.

Wenn wir also ein System von
Formen $\tau_r$ definiren durch
\Weq{e-2-157-9}{9}{\tau_r = \omega_1^{p^r} t_1 + \omega_2^{p^r} t_2 + \cdots + \omega_n^{p^r} t_n}
für beliebige positive Exponenten $r$, so sind alle diese Grössen
$\tau_r$ zugleich Wurzeln der Congruenz \Go{\Here-e-2-157-4}{(4)}. Es ist noch die Frage zu
beantworten, wie viele von diesen Formen $\tau_r$ von einander
verschieden sind.

Nach \Go{\Here-e-2-150-4}{\S.\,150, (4)} ist sicher
\[\tau_r \equiv \tau_{r'} \pmod{\mathfrak p},\]
wenn
\[r \equiv r' \pmod{f}\]
ist, und folglich giebt es unter den $\tau_r$ gewiss nicht mehr als
$f$ nach dem Modul $\mathfrak p$ verschiedene
\Weq{e-2-157-10}{10}{\tau, \tau_1, \tau_2, \ldots, \tau_{f-1}.}

\NFolio{2}{572}Dass diese Formen aber wirklich von einander verschieden sind,
ergiebt sich daraus, dass wir (nach \Go{\Here-s-2-145}{\S.\,145}, 150) für die Variablen
$t_1, t_2, \ldots, t_n$ solche ganze rationale Zahlen setzen können,
dass $\tau$ in eine primitive Wurzel $\gamma$ des Primideals
$\mathfrak p$ übergeht. Durch dieselbe Substitution werden die
Grössen \Go{\Here-e-2-157-10}{(10)}
\Weq{e-2-157-11}{11}{\equiv \gamma, \gamma^p, \gamma^{p^2}, \ldots, \gamma^{p^{f-1}} \pmod{\mathfrak p},}
die nach dem Modul $\mathfrak p$ alle von einander verschieden sind.
Es können also auch nicht zwei der Formen \Go{\Here-e-2-157-10}{(10)} nach dem Modul
$\mathfrak p$ congruent sein, weil sonst auch die beiden
entsprechenden Zahlen \Go{\Here-e-2-157-11}{(11)} congruent ausfallen würden.

Dies fassen wir als Satz so zusammen:

1. \emph{Jede Congruenz \Go{\Here-e-2-157-4}{(4)}, deren eine Wurzel $t = \tau$ ist,
hat die $f$ verschiedenen Wurzeln}
\[\tau, \tau_1, \tau_2, \ldots, \tau_{f-1}.\]

Hiernach können wir, indem wir $\Phi(t)$ durch $t - \tau$ algebraisch
dividiren,
\[\Phi(t) \equiv (t - \tau)\, \Phi_1(t) \pmod{\mathfrak p}\]
setzen, und $\tau_1, \tau_2, \ldots, \tau_{f-1}$ sind Wurzeln von
$\Phi_1(t) \equiv 0$, worin aber $\Phi_1(t)$ noch nicht rationale
Coëfficienten, sondern Coëfficienten in $\mathfrak o$ hat. Dividiren
wir $\Phi_1(t)$ wieder durch $t - \tau_1$, und fahren so fort, so
folgt endlich, wenn wir also nun die Function $f^{\text{ten}}$ Grades
\Weq{e-2-157-12}{12}{\Pi(t) = (t - \tau)(t - \tau_1) \ldots (t - \tau_{f-1})}
setzen,
\Weq{e-2-157-13}{13}{\Phi(t) \equiv \Pi(t)\, \Phi_0(t) \pmod{\mathfrak p},}
worin $\Phi_0(t)$ eine ganze Function mit Coëfficienten in
$\mathfrak o$ ist.

Die Function $\Pi(t)$ hängt von den Variablen $t, t_1, \ldots, t_n$
ab, und um dies auszudrücken, setzen wir
\[\Pi(t) = \Pi(t, t_1, \ldots, t_n).\]

Die Coëfficienten dieser Form sind Zahlen in $\mathfrak o$, und es
lässt sich noch nachweisen, dass sie mit ganzen rationalen Zahlen
nach dem Modul $\mathfrak p$ congruent sind. Dieser Beweis ergiebt
sich durch Erheben in die $p^{\text{te}}$ Potenz:
\[[\Pi(t)]^p \equiv (t^p - \tau^p)(t^p - \tau_1^p) \ldots (t^p - \tau_{f-1}^p).\]
Nun ist aber nach \Go{\Here-e-2-157-9}{(9)}
\[\tau_r^p \equiv \omega_1^{p^{r+1}} t_1^p + \omega_2^{p^{r+1}} t_2^p + \cdots + \omega_n^{p^{r+1}} t_n^p \pmod{\mathfrak p},\]
und wir erhalten also $\tau_r^p$ aus $\tau_{r+1}$, wenn wir $t_i$
durch $t_i^p$ ersetzen,
\NFolio{2}{573}und $\tau_f$ ist congruent mit $\tau$. Demnach erhalten wir die
Congruenz:
\[[\Pi(t, t_1, t_2, \ldots, t_n)]^p \equiv \Pi(t^p, t_1^p, t_2^p, \ldots, t_n^p) \pmod{\mathfrak p}.\]
Damit ist nach \Go{\Here-s-2-150}{\S.\,150}, 4. der Satz bewiesen:

2. \emph{Die Form}
\[\Pi(t) = (t - \tau)(t - \tau_1) \ldots (t - \tau_{f-1})\]
\emph{ist nach dem Modul $\mathfrak p$ mit einer ganzen und
homogenen Form $f^{\text{ten}}$ Grades in $R$ der Variablen
$t, t_1, t_2, \ldots, t_n$ congruent.}

Diese ganze rationale Form, deren Coëfficienten bis auf Vielfache der
Primzahl $p$ völlig bestimmt sind, wollen wir mit $P(t)$ bezeichnen.

Dann folgt aus \Go{\Here-e-2-157-13}{(13)}
\Weq{e-2-157-14}{14}{\Phi(t) \equiv P(t)\, \Phi_0(t) \pmod{\mathfrak p},}
und da nun $\Phi(t)$ eine ganze Function in $R$ ist, so ergiebt sich
durch Erheben zur Potenz $p$:
\[\begin{aligned}
\Phi(t^p, u^p) &\equiv P(t^p, u^p)\ \Phi_0(t^p, u^p) \\
[\Phi(t, u)]^p &\equiv [P(t, u)]^p\ [\Phi_0(t, u)]^p
\end{aligned} \pmod{\mathfrak p}.\]
Weil aber die linken Seiten nach dem Modul $\mathfrak p$ congruent
sind, so folgt
\[[P(t)]^p\ [\Phi_0(t, u)^p - \Phi_0(t^p, u^p)] \equiv 0 \pmod{\mathfrak p},\]
und daraus, da $P(t)$ nicht durch $\mathfrak p$ theilbar ist (weil
der Coëfficient von $t^f$ den Werth 1 hat):
\Weq{}{15}{[\Phi_0(t, u)]^p \equiv \Phi_0(t^p, u^p),}
woraus nach \Go{\Here-s-2-150}{\S.\,150}, 4. hervorgeht, dass auch $\Phi_0(t)$ mit einer
ganzen rationalen Form nach dem Modul $\mathfrak p$ congruent ist.

Demnach können wir in \Go{\Here-e-2-157-14}{(14)} auch $\Phi_0(t)$ als ganze Form in $R$
annehmen, und dann muss nach \Go{\Here-s-2-140}{\S.\,140}, 3. die Congruenz \Go{\Here-e-2-157-14}{(14)} nicht
nur für den Modul $\mathfrak p$, sondern für den Modul $p$ bestehen.
Daraus erhalten wir den Satz:

3. \emph{Unter den Formen $\Phi(t)$, die für $t = \tau$ in ein
durch $\mathfrak p$ theilbares Functional übergehen, ist $P(t)$ vom
Grade $f$ in Bezug auf $t$ die Form niedrigsten Grades, und wenn
$\Phi(t)$ eine beliebige unter ihnen ist, so lässt sich eine ganze
Function $\Phi_0(t)$ in $R$ so bestimmen, dass}
\Weq{}{15}{\Phi(t) \equiv P(t)\, \Phi_0(t) \pmod{p}}
\emph{wird.}

\NFolio{2}{574}Lassen wir in $\Phi(t)$ und $\Phi_0(t)$ Glieder weg, deren Coëfficienten durch $p$ theilbar sind, so ist der Grad von $\Phi(t)$ in Bezug auf $t$ um $f$ grösser als der Grad von $\Phi_0(t)$.

$P(t)$ ist eine ganze Function in $R$ der Variablen $t, t_1, t_2, \ldots, t_n$, die durch die Substitution $t=\tau$ in ein durch $\mathfrak p$ theilbares Functional übergeht, die natürlich nicht mehr in $R$ enthalten ist.

Die Bedeutung dieser Form $P(t)$ tritt nun noch deutlicher hervor, wenn wir den Satz beweisen:

4. \emph{Der Primfactor $\mathfrak p$ ist der grösste gemeinschaftliche Theiler von $p$ und $P(\tau)$.}

Dazu haben wir nur nachzuweisen, dass, wenn $p$ durch $\mathfrak p \mathfrak p_1$ theilbar ist, wo $\mathfrak p, \mathfrak p_1$ zwei gleiche oder verschiedene Primfactoren sind, $P(\tau)$ zwar durch $\mathfrak p$, nicht aber durch $\mathfrak p \mathfrak p_1$ theilbar ist.

Nach \Go{\Here-s-2-143}{\S.\,143}, 3. existirt immer eine \emph{Zahl} $\xi$ in $\mathfrak{o}$, die zwar durch $\mathfrak p$, aber nicht durch $\mathfrak p \mathfrak p_1$ theilbar ist. Diese Zahl wird die Form haben
\Weq{}{16}{\xi = a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n,}
worin die $a_1, a_2, \ldots, a_n$ ganze rationale Zahlen sind, und geht also aus der Form $\tau$ hervor durch die Substitution
\Weq{}{17}{(t_1, t_2, \ldots, t_n) = (a_1, a_2, \ldots, a_n).}

Wenn wir dieselbe Substitution in den in \Go{\Here-e-2-157-9}{(9)} definirten Formen $\tau_r$ machen, so geht $\tau_r$ in eine Zahl $\xi_r$ über, die nach dem Fermat'schen Satze der Congruenz
\[\xi^{p^r} \equiv \xi_r \pmod{\mathfrak p}\]
genügt und also sicher auch durch $\mathfrak p$ theilbar ist.

Wenn wir daher in der Form
\[\Pi(t) = (t-\tau)(t-\tau_1) \cdots (t - \tau_{f-1})\]
$\tau_r + \xi_r$ an Stelle von $\tau_r$ setzen, so bleibt diese Form mit sich selbst nach dem Modul $\mathfrak p$ congruent. Diese Substitution kommt aber darauf hinaus, dass wir $t_1+a_1, t_2+a_2, \ldots, t_n+a_n$ an Stelle von $t_1, t_2, \ldots, t_n$ substituiren, und wir erhalten demnach
\[\Pi(t, t_1+a_1, \ldots, t_n+a_n) \equiv \Pi(t, t_1, \ldots, t_n) \pmod{\mathfrak p},\]
nnd\Sic{2x341} wenn wir $\Pi$ durch die congruente Form $P$ ersetzen
\[P(t, t_1+a_1, \ldots, t_n+a_n) \equiv P(t, t_1, \ldots, t_n) \pmod{\mathfrak p}.\]
\NFolio{2}{575}Da aber die Form $P$ lauter \emph{rationale} Coëfficienten hat, so muss die letztere Congruenz auch nach dem Modul $p$ stattfinden, also
\Weq{e-2-157-18}{18}{P(t, t_1+a_1, \ldots, t_n+a_n) \equiv P(t, t_1, \ldots, t_n) \pmod{p}.}
Diese Congruenz besteht für variable $t, t_1, \ldots, t_n$.

Nehmen wir nun an, dass, entgegen dem zu beweisenden Satze, $P(\tau)$ durch $\mathfrak p \mathfrak p_1$ theilbar sei, so besteht die Congruenz
\Weq{e-2-157-19}{19}{P(\tau, t_1, \ldots, t_n) \equiv 0 \pmod{\mathfrak p \mathfrak p_1},}
und diese bleibt richtig, wenn für die unabhängigen Variablen $t_1, t_2, \ldots, t_n$ die Substitution $t_1+a_1, t_2+a_2, \ldots, t_n+a_n$ gemacht wird, und da hierdurch $\tau$ in $\tau+\xi$ übergeht, so folgt
\Weq{}{20}{P(\tau+\xi, t_1+a_1, \ldots, t_n+a_n) \equiv 0 \pmod{\mathfrak p \mathfrak p_1}.}

Machen wir andererseits in der Congruenz \Go{\Here-e-2-157-18}{(18)} die Substitution $t=\tau+\xi$, so folgt
\Weq{e-2-157-21}{21}{P(\tau+\xi, t_1, \ldots, t_n) = P(\tau+\xi) \equiv 0 \pmod{\mathfrak p \mathfrak p_1}.}

Nehmen wir nun zunächst an, $\mathfrak p_1$ sei von $\mathfrak p$ verschieden, dann können wir so schliessen.

Wir setzen in \Go{\Here-e-2-157-21}{(21)} $t_1=t_2=\cdots=t_n=0$, also auch $\tau=0$. Dadurch aber geht $P(t)$ in $t^f$ über (abgesehen von Vielfachen von $p$), und es ergiebt sich aus \Go{\Here-e-2-157-21}{(21)}
\[\xi^f \equiv 0 \pmod{\mathfrak p \mathfrak p_1},\]
was aber der Annahme widerspricht, dass $\xi$ nicht durch $\mathfrak p_1$ theilbar sein soll.

Ist aber $\mathfrak p_1 = \mathfrak p$, so ordnen wir \Go{\Here-e-2-157-21}{(21)} nach Potenzen von $\xi$ und erhalten
\Weq{e-2-157-22}{22}{P(\tau+\xi) = P(\tau) + \xi P'(\tau) + \frac{\xi^2}{2} P''(\tau) \ldots,}
wenn $P'(t), P''(t), \ldots$ die Derivirten von $P(t)$ sind, wobei zu beachten ist, dass die Formen
\[\frac{1}{2} P''(t), \ \frac{1}{2\cdot 3} P'''(\tau) \ldots \Sic{2x342}\]
trotz der scheinbaren Nenner ganze Formen in $R$ sind. Da nun nach \Go{\Here-e-2-157-19}{(19)} und \Go{\Here-e-2-157-21}{(21)} $P(\tau+\xi)$ und $P(\tau)$ durch $\mathfrak p^2$ theilbar sind, und ebenso nach Voraussetzung $\xi^2, \xi^3, \ldots$, während $\xi$ nicht durch $\mathfrak p^2$ theilbar ist, so folgt aus \Go{\Here-e-2-157-22}{(22)}
\[P'(\tau) \equiv 0 \pmod{\mathfrak p},\]
woraus wegen
\[P(t) \equiv \Pi(t) \pmod{\mathfrak p}\]
\NFolio{2}{576}nach der Bedeutung \Go{\Here-e-2-157-12}{(12)} von $\Pi(t)$ folgt:
\[\Pi'(\tau) \equiv (\tau-\tau_1)(\tau-\tau_2) \cdots (\tau-\tau_{f-1}) \equiv 0 \pmod{\mathfrak p}.\]

Dies ist aber unmöglich, weil die $\tau, \tau_1, \ldots \tau_{f-1}$, wie wir gesehen haben, nach dem Modul $\mathfrak p$ incongruent sind. Damit ist also unser Satz 4. vollständig bewiesen. Wir können hiernach, wenn $x, y$ zwei neue Variable bedeuten, ein Functional $\pi$ des Ideals $\mathfrak p$ bilden:
\Weq{}{23}{\pi = x p + y P(\tau).}

Wir betrachten nun ganze Formen $\Phi(t)$ in $R$, die durch die Substitution $t=\tau$ nicht nur durch $\mathfrak p$, sondern durch die natürliche Primzahl $p$ theilbar werden, also der Congruenz
\Weq{e-2-157-24}{24}{\Phi(\tau) \equiv 0 \pmod{p}}
genügen. Die Primzahl $p$ möge folgendermaassen in ihre Primfactoren in $\Omega$ zerlegt sein:
\Weq{e-2-157-25}{25}{p = \mathfrak p \mathfrak p_1 \mathfrak p_2 \cdots,}
worin
\[\mathfrak p, \mathfrak p_1, \mathfrak p_2, \ldots\]
gleiche oder verschiedene Primideale der Grade
\[f, f_1, f_2, \ldots\]
sind. Diesen Primfactoren entspricht (nach dem Satze 3.) eine Reihe ganzer rationaler Formen
\[P(t), P_1(t), P_2(t), \ldots\]
der Grade $f, f_1, f_2, \ldots$, und wenn etwa $\mathfrak p$ mit $\mathfrak p_1$ identisch ist, so ist auch $P(t)$ mit $P_1(t)$ identisch. Wenn man in \Go{\Here-e-2-157-25}{(25)} rechts und links die Norm nimmt, und die Formel $N(\mathfrak p) = p^f$ berücksichtigt [\Go{\Here-e-2-140-3}{\S.\,140, (3)}, \Go{\Here-e-2-151-3}{\S.\,151, (3)}], so folgt
\Weq{}{26}{n = f + f_1 + f_2 + \cdots}

Wenn nun $\Phi(t)$ eine der Bedingung \Go{\Here-e-2-157-24}{(24)} genügende ganze rationale Form ist, so folgt aus dem Satze 3.
\Weq{}{27}{\Phi(t) \equiv P(t) \Phi_1(t) \pmod{p},}
worin $\Phi_1(t)$ eine ganze Function in $R$ ist, die der Bedingung
\[P(\tau) \Phi_1(\tau) \equiv 0 \pmod{\mathfrak p \mathfrak p_1 \mathfrak p_2 \ldots}\]
genügt. Nach dem Satze 4. folgt hieraus
\Weq{}{28}{\Phi_1(\tau) \equiv 0 \pmod{\mathfrak p_1 \mathfrak p_2 \ldots},}
\NFolio{2}{577}und daraus schliesst man wieder nach Satz 3. (auf $\mathfrak p_1$ angewandt)
\[\Phi_1(t) \equiv P_1(t) \Phi_2(t) \pmod{p}.\]

Hierin lässt sich dieselbe Betrachtung wiederholen, die zu der Congruenz
\[\Phi_2(t) \equiv 0 \pmod{\mathfrak p_2 \ldots} \Sic{2x343}\]
führt, woraus wieder nach 3.
\[\Phi_2(t) \equiv P_2(t) \Phi_3(t) \pmod{p}\]
zu schliessen ist. Fährt man damit fort, bis alle Primfactoren von $p$ berücksichtigt sind, so ergiebt sich der folgende Satz:

5. \emph{Ist $\Phi(t)$ eine ganze Function in $R$, die durch die Substitution $t=\tau$ durch $p$ theilbar wird, so lässt sich eine andere ganze Function $\Phi_0(t)$ in $R$ so bestimmen, dass}
\Weq{}{29}{\Phi(t) \equiv \Phi_0(t) P(t) P_1(t) P_2(t) \ldots \pmod{p}}
\emph{wird.}

\emph{Das Product $P(t) P_1(t) P_2(t) \ldots$ ist vom Grade $n = f+f_1+f_2+\cdots$ und ist die ganze rationale Form niedrigsten Grades, die durch die Substitution $t=\tau$ durch $p$ theilbar wird.}

Zu den im Satze 5. vorkommenden Functionen $\Phi(t)$ gehört auch die ganze Function $n^{\text{ten}}$ Grades
\[F(t) = N(t-\tau),\]
die für $t=\tau$ verschwindet. Für diese Function wird $\Phi_0(t)$ von $t$ unabhängig, und da sowohl in $F(t)$ als in $P(t), P_1(t), P_2(t) \ldots$ die höchste Potenz von $t$ den Coëfficienten 1 hat, so wird $\Phi_0(t) = 1$. Es gilt also die Congruenz
\Weq{e-2-157-30}{30}{N(t-\tau) \equiv P(t) P_1(t) P_2(t) \ldots \pmod{p}.}

Fassen wir in der Zerlegung \Go{\Here-e-2-157-25}{(25)} der Primzahl $p$ die gleichen Primfactoren zu Potenzen zusammen, so können wir, wenn $\mathfrak p_1,\Br  \mathfrak p_2,\Br  \ldots$ verschiedene Primideale der Grade $f_1, f_2, \ldots$ sind, die positiven Exponenten $e_1, e_2, \ldots$ so annehmen, dass
\Weq{}{31}{p = \mathfrak p_1^{e_1} \mathfrak p_2^{e_2} \ldots,}
und
\Weq{}{32}{n = e_1 f_1 + e_2 f_2 + \cdots}
wird. Die Formel \Go{\Here-e-2-157-30}{(30)} nimmt dann die Gestalt an
\Weq{}{33}{N(t-\tau) \equiv [P_1(t)]^{e_1} [P_2(t)]^{e_2} \ldots \pmod{p}.}

\NextFolio{2}{578}\WSec{2}{158}{Dedekind's Satz über die Körperdiscriminante.}{Dedekind’s Satz über die Körperdiscriminante.}
Die in der Discriminante $\Delta$ des Körpers $\Omega$ aufgehenden natürlichen Primzahlen haben in Bezug auf ihre Zerlegung in Primfactoren einen besonderen Charakter, über den ein Satz von Dedekind die bündigste Auskunft giebt, zu dessen Ableitung wir jetzt schreiten\footnote{Dedekind, „Ueber die Discriminanten endlicher Körper“ im XXIX. Bande der Abhandlungen der Gesellschaft der Wissenschaften in Göttingen (1882).}.

Wir bilden nach \Go{\Here-s-2-145}{\S.\,145}, 2. die Potenzen der Basisform
\[\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_n\omega_n,\]
und erhalten die Ausdrücke:
\Weq{e-2-158-1}{1}{\tau^k = u_{1,k}\,\omega_1 + u_{2,k}\,\omega_2 + \cdots + u_{n,k}\,\omega_n,}
worin die $u_{i,k}$ ganze rationale Functionen der Variablen $t_1, t_2, \ldots, t_n$ sind. Wir setzen wie oben
\Weq{}{2}{F(t) = N(t-\tau),}
so dass $F(\tau)=0$ ist. Nun bilden wir nach \Go{\Here-s-2-144}{\S.\,144} die Discriminante
\Weq{e-2-158-3}{3}{\Delta(1,\tau,\tau^2,\ldots,\tau^{n-1}) = (-1)^{\frac{n(n-1)}{2}}\, N F'(\tau),}
wofür sich nach \Go{\Here-e-2-158-1}{(1)} der Werth $\Delta U^2$ ergiebt, wenn $\Delta$ die Körperdiscriminante und
\Weq{}{4}{U = \left|\begin{array}{cccc} u_{1,0}, & u_{2,0}, & \cdots, & u_{n,0} \\ u_{1,1}, & u_{2,1}, & \cdots, & u_{n,1} \\ \cdots & \cdots & \cdots & \cdots \\ u_{1,n-1}, & u_{2,n-1}, & \cdots, & u_{n,n-1} \end{array}\right|,}
also eine ganze Function in $R$ ist.

Wir müssen nachweisen, dass die Form $U$ eine Einheit ist. Angenommen, es gehe in $U$ irgend eine Primzahl $p$ auf, so können wir, wie schon im \Go{\Here-s-2-147}{\S.\,147} bewiesen ist, ein System ganzer Functionen $y_0, y_1, \ldots, y_{n-1}$ \emph{in $R$, die nicht alle durch $p$ theilbar sind}, so bestimmen, dass für $i=1,2,\ldots,n$
\[y_0\, u_{i,0} + y_1\, u_{i,1} + \cdots + y_{n-1}\, u_{i,n-1} \equiv 0 \pmod{p}\]
wird. Dann aber ergiebt sich aus \Go{\Here-e-2-158-1}{(1)}
\[y_0 + y_1\tau + \cdots + y_{n-1}\tau^{n-1} \equiv 0 \pmod{p}.\]

\NFolio{2}{579}Dies widerspricht aber dem Satze 5. \Go{\Here-s-2-157}{des vorigen Paragraphen}, nach dem $\tau$ nach einem Primzahlmodul $p$ keiner Congruenz von niedrigerem als $n^{\text{tem}}$ Grade genügen kann.

Demnach ergiebt sich aus \Go{\Here-e-2-158-3}{(3)}, dass die \emph{Grundzahl $\Delta$ des Körpers, vom Vorzeichen abgesehen, die absolute Norm der Function $F'(\tau)$ ist}, dass also
\Weq{}{5}{\pm \Delta = N_a[F'(\tau)]}
zu setzen ist.

Wenn nun statt der $\omega_i$ eine andere Basis $\omega_i'$ von $\mathfrak{o}$ zu Grunde gelegt wird, so tritt an Stelle von $\tau$ eine andere Form
\Weq{e-2-158-6}{6}{\tau' = \omega_1' t_1 + \omega_2' t_2 + \cdots + \omega_n' t_n,}
wofür wir auch setzen können
\Weq{e-2-158-7}{7}{\tau' = \omega_1 t_1' + \omega_2 t_2' + \cdots + \omega_n t_n',}
und darin sind die $\omega_i'$ mit den $\omega_i$ durch eine lineare Substitution mit der Determinante $\pm 1$ verbunden (\Go{\Here-s-2-145}{\S.\,145}):
\Weq{}{8}{(\omega_1', \omega_2', \ldots, \omega_n') = C(\omega_1, \omega_2, \ldots, \omega_n).}

Führt man diese Substitution in \Go{\Here-e-2-158-6}{(6)} aus, und ordnet nach $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, so ergiebt sich
\Weq{e-2-158-9}{9}{(t_1', t_2', \ldots, t_n') = C_1(t_1, t_2, \ldots, t_n),}
wenn $C_1$ die transponirte Substitution von $C$ ist (\Go{\Here-s-2-37}{\S.\,37}). Bildet man nun die Function $F(t)$ für die Function $\tau'$, so mag sich $F_1(t)$ ergeben; die Ableitung für $t=\tau'$ sei $F_1'(\tau')$. Setzen wir nun
\[F'(\tau) = \Psi(t_1, t_2, \ldots, t_n),\]
so ist $\Psi$ eine ganze Function in $R$\Sic{2x345}, und es ergiebt sich wegen \Go{\Here-e-2-158-7}{(7)}
\[F_1'(\tau') = \Psi(t_1', t_2', \ldots, t_n').\]

Da die Substitution \Go{\Here-e-2-158-9}{(9)} umkehrbar ist, so folgt hieraus, dass die beiden Functionale $F'(\tau')$\Sic{2x344} und $F_1'(\tau')$ gegenseitig durch einander theilbar sind (\Go{\Here-s-2-143}{\S.\,143}), und dass sie mithin associirt sind.

Die Function $F'(\tau)$, deren absolute Norm gleich dem absoluten Werthe der Grundzahl ist, nennen wir daher das \emph{Grundfunctional}, und das durch $F'(\tau)$ repräsentirte Ideal das \Example{58}\emph{Grundideal} des Körpers $\Omega$. Nun sei $\mathfrak{p}^e$ die höchste Potenz des Primideals $\mathfrak{p}$, die in $p$ aufgeht, und $e \geqq 1$, dann können wir nach 5. des vorigen Paragraphen
\Weq{e-2-158-10}{10}{F(t) \equiv P(t)^e\, \Phi(t) \pmod{p}}
setzen, worin $\Phi(t)$ eine ganze Function in $R$ von der Beschaffenheit ist, dass $\Phi(\tau)$ nicht durch $\mathfrak{p}$ theilbar ist. Aus \Go{\Here-e-2-158-10}{(10)} aber
\NFolio{2}{580}folgt, indem wir die Ableitung nach $t$ bilden, was offenbar gestattet ist:
\[F'(t) \equiv e\,[P(t)]^{e-1}\,P'(t)\,\Phi(t) + [P(t)]^e\,\Phi'(t) \pmod{p}.\]

Setzen wir hierin $t=\tau$, so geht $P'(t)$ in eine durch $\mathfrak{p}$ untheilbare Form $P'(\tau)$ über (was wir schon im Beweis von \Go{\Here-s-2-157}{\S.\,157}, 4. gezeigt und benutzt haben) und wir erhalten
\Weq{e-2-158-11}{11}{F'(\tau) \equiv e\, P(\tau)^{e-1}\, P'(\tau)\, F_1(\tau) \pmod{\mathfrak{p}^e}.\Sic{2x346}}

Nun ist (nach \Go{\Here-s-2-157}{\S.\,157}, 4.) $P(\tau)$ durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}^2$ theilbar, $P'(\tau)$ und $\Phi(\tau)$ sind durch $\mathfrak{p}$ nicht theilbar, und so giebt uns also die Formel \Go{\Here-e-2-158-11}{(11)} den Beweis des folgenden Satzes:

1. \emph{Ist $\mathfrak{p}$ ein beliebiges Primideal, $p$ die durch $\mathfrak{p}$ theilbare natürliche Primzahl, und $\mathfrak{p}^e$ die höchste in $p$ aufgehende Potenz von $\mathfrak{p}$, so ist die Grundform $F'(\tau)$\Sic{2x347} allemal theilbar durch $\mathfrak{p}^{e-1}$; ist ferner der Exponent $e$ nicht theilbar durch $p$, so ist $F'(\tau)$ nicht theilbar durch $\mathfrak{p}^e$; ist aber $e$ theilbar durch $p$, so ist $F'(\tau)$ theilbar durch $\mathfrak{p}^e$ und vielleicht durch noch höhere Potenzen von $\mathfrak{p}$.}

Wenn $e$ grösser als 1 ist, so ist hiernach $F'(\tau)$ durch $\mathfrak{p}$ theilbar, und folglich ist $N_a[F'(\tau)]$ und also auch die Grundzahl $\Delta$ durch $p$ theilbar.

Wenn aber alle Primideale $\mathfrak{p}$ nur in erster Potenz in $p$ aufgehen, so ist $F'(\tau)$ relativ prim zu $p$. Zerlegt man also $F'(\tau)$ in seine Primfactoren, so kommt darunter keiner vor, dessen Norm eine Potenz von $p$ ist, folglich ist auch $N_a[F'(\tau)]$ und $\Delta$ durch $p$ nicht theilbar. Daraus folgt dann der Satz:

2. \emph{Eine natürliche Primzahl $p$ ist dann und nur dann im Körper $\Omega$ durch das Quadrat eines Primfactors theilbar, wenn $p$ in der Grundzahl von $\Omega$ aufgeht.}

Aus diesen Betrachtungen können wir noch andere wichtige Schlüsse ziehen.

Wenn wir das System der linearen Gleichungen \Go{\Here-e-2-158-1}{(1)} in Bezug auf $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ auflösen, so erhalten wir Ausdrücke mit dem Nenner $U$, der, wie wir gesehen haben, eine Einheit ist. Substituirt man diese Ausdrücke in
\Weq{}{12}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n,}
\NFolio{2}{581}worin die $x_1, x_2, \ldots, x_n$ ganze rationale Zahlen oder ganze rationale Functionale sind, so erhält man einen Ausdruck von der Form
\Weq{}{13}{\omega = A_0 + A_1\tau + A_2\tau^2 + \cdots + A_{n-1}\tau^{n-1},}
worin die $A_0, A_1, \ldots, A_{n-1}$ gleichfalls \emph{ganze rationale Functionale} bedeuten. Nach \Go{\Here-s-2-145}{\S.\,145}, 2. wird aber in dieser Form jede ganze Zahl und jedes ganze Functional des Körpers $\Omega$ dargestellt, und wir können daher den Satz aussprechen:

3. \emph{Die Potenzen}
\[1, \tau, \tau^2, \ldots, \tau^{n-1}\]
\emph{bilden eine Basis der ganzen Functionale des Körpers $\Omega$.}

Statt der Potenzen von $\tau$ können auch die Functionen
\[F_0, F_1, F_2, \ldots, F_{n-1}\]
als Elemente der Basis eingeführt werden, die durch die Gleichung
\Weq{e-2-158-14}{14}{\frac{F(t)}{t-\tau} = t^{n-1}F_0(\tau) + t^{n-2}F_1(\tau) + \cdots + F_{n-1}(\tau)}
definirt sind, die, wie schon im \Go{\Here-s-1-4}{\S.\,4} des ersten Bandes gezeigt ist, wenn
\[F(t) = t^n + a_1t^{n-1} + \cdots + a_n\]
ist, den Ausdruck haben:
\Weq{e-2-158-15}{15}{\begin{aligned}
F_0(t) &= 1 \\
F_1(t) &= t + a_1 \\
F_2(t) &= t^2 + a_1 t + a_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
F_{n-1}(t) &= t^{n-1} + a_1 t^{n-2} + a_2 t^{n-3} + \cdots + a_{n-1},
\end{aligned}}
so dass die Potenzen $1, t, t^2, \ldots, t^{n-1}$ ohne Nenner durch $F_0, F_1, \ldots, F_{n-1}$ dargestellt werden können, und dass jede ganze Zahl oder jedes ganze Functional $\omega$ auch den Ausdruck erhält:
\Weq{e-2-158-16}{16}{\omega = B_0 F_0(\tau) + B_1 F_1(\tau) + \cdots + B_{n-1} F_{n-1}(\tau),}
dessen Coëfficienten $B_0, B_1, \ldots, B_{n-1}$ \emph{ganze rationale Functionale} sind.

Betrachten wir jetzt die ganze Function von $t$:
\[S\,\frac{F(t)}{(t-\tau)\,F'(\tau)},\]
worin $S$ das Zeichen für die in \Go{\Here-s-2-134}{\S.\,134} erklärte Spur ist, so, ergiebt sich, dass sie den Werth 1 erhält für $t=\tau_1,\tau_2,\ldots,\tau_n$
\NFolio{2}{582}und dass sie also, da sie nur vom $(n-1)^{\text{ten}}$ Grade ist, identisch $=1$ sein
muss. Daraus folgt nach \Go{\Here-e-2-158-14}{(14)}:
\[1 = t^{n-1} S\,\frac{F_0(\tau)}{F'(\tau)} + t^{n-2} S\,\frac{F_1(\tau)}{F'(\tau)} + \cdots + S\,\frac{F_{n-1}(\tau)}{F'(\tau)}\]
oder
\Weq{}{17}{\begin{aligned} S\,\frac{F_\nu(\tau)}{F'(\tau)} &= 0, \quad S\,\frac{F_{n-1}(\tau)}{F'(\tau)} = 1,\\ \nu &= 0, 1, \ldots, n-2. \end{aligned}}

Hieraus ergiebt sich mit Benutzung von \Go{\Here-e-2-158-16}{(16)}:
\Weq{}{18}{S\,\frac{\omega}{F'(\tau)} = B_{n-1},}
oder der Satz:

4. \emph{Ist $\omega$ eine ganze Zahl oder ein ganzes Functional des Körpers $\Omega$, so ist die Spur von $\dfrac{\omega}{F'(\tau)}$ ein ganzes rationales Functional.}

\UnitStart{c-2-19}{2}{Abschnitt 19. Beziehungen eines Körpers auf seine Theiler.}{Band II, Abschnitt 19}
\NextFolio{2}{583}\ChapterHead{Neunzehnter Abschnitt.}{Beziehungen eines Körpers auf seine Theiler.}
\WSec{2}{159}{Relativnormen.}{Relativnormen.}
Wir wollen in diesem Abschnitte die Modificationen betrachten, die in den Definitionen und Sätzen der Theorie der algebraischen Zahlen eintreten, wenn an Stelle des \emph{absoluten Rationalitätsbereiches}, d.\,h. des Körpers der rationalen Zahlen, ein beliebiger algebraischer Zahlkörper gesetzt wird. Es werden sich dabei einige wichtige Ergänzungen auch für die allgemeine Theorie der Primfactoren ergeben, die in einer Reihe von Dedekind und Hilbert aufgestellter Sätze ihren Ausdruck finden\footnote{Dedekind, „Ueber die Discriminanten endlicher Körper“, Abhandlungen der Göttinger Gesellschaft der Wissenschaften (1882). „Zur Theorie der Ideale“, Nachrichten der Gesellschaft der Wissenschaften zu Göttingen, 1894, Nr.~4. Hilbert, „Grundzüge einer Theorie des Galois'schen Zahlkörpers“. Ebend. 1894, Nr.~3.}.

Es sei also $R$ ein algebraischer Zahlkörper $m^{\text{ten}}$ Grades und
\Weq{e-2-159-1}{1}{f(\Theta) = \Theta^n + \alpha_1\Theta^{n-1} + \cdots + \alpha_n = 0}
eine in $R$ rationale und irreducible Gleichung $n^{\text{ten}}$ Grades. Der Körper $\Omega = R(\Theta)$ ist ein algebraischer Körper \emph{über} $R$, der in Bezug auf $R$ vom $n^{\text{ten}}$ Grade ist (Bd.~I, \Go{\Here-s-1-142}{\S.\,142}). Im absoluten Rationalitätsbereiche ist $\Omega$ vom Grade $mn$, und wenn $\varrho$ eine Primitivzahl des Körpers $R$ ist, so ist
\Weq{e-2-159-2}{2}{\Theta^s \varrho^t, \qquad \begin{aligned} s &= 0, 1, \ldots, n-1\\ t &= 0, 1, \ldots, m-1 \end{aligned}}
eine Basis des Körpers $\Omega$; denn wegen der Irreducibilität der
\NFolio{2}{584}Gleichung \Go{\Here-e-2-159-1}{(1)} kann zwischen den $mn$ Zahlen \Go{\Here-e-2-159-2}{(2)} keine lineare Relation mit rationalen Zahlencoëfficienten bestehen.

Jede Zahl $\omega$ des Körpers $\Omega$ kann als ganze Function $(n-1)^{\text{ten}}$ Grades von $\Theta$ mit Coëfficienten in $R$ dargestellt werden, und jede solche Zahl $\omega$ genügt einer in $R$ irreduciblen Gleichung höchstens vom $n^{\text{ten}}$ Grade; $\omega$ ist dann und nur dann eine ganze Zahl, wenn diese Gleichung, nachdem der Coëfficient der höchsten Potenz auf 1 gebracht ist, ganze Zahlen in $R$ zu Coëfficienten hat.

Den Inbegriff aller ganzen Zahlen in $\Omega$ bezeichnen wir, wie früher, mit $\mathfrak{o}$.

Wenn wir, ohne die Zahlen des Körpers $R$ zu verändern, für $\Theta$ die sämmtlichen Wurzeln $\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_n$ der Gleichung \Go{\Here-e-2-159-1}{(1)} nehmen, so erhalten wir $n$ Körper
\Weq{e-2-159-3}{3}{\Omega_1 = R(\Theta_1), \ \Omega_2 = R(\Theta_2), \ \ldots, \ \Omega_n = R(\Theta_n),}
die \emph{in Bezug auf den Körper} $R$ conjugirt sind.

Sind $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ entsprechende Zahlen dieser Körper, so heisst das Product
\Weq{}{4}{\mathfrak{N}_R(\omega) = \omega_1 \omega_2 \ldots \omega_n}
die \emph{in Bezug auf $R$ genommene Partialnorm (\Example{137}Relativnorm}) der Zahl $\omega$.

Eine Zahl $\eta$ des Körpers $R$ hat eine in diesem Körper genommene gewöhnliche Norm $N_R(\eta)$, die eine rationale Zahl ist. Die Relativnorm $\mathfrak{N}_R(\omega)$ ist nun eine solche Zahl $\eta$, und wenn wir ihre Norm im Körper $R$ nehmen, so erhalten wir die \emph{Totalnorm} der Zahl $\omega$ im Körper der rationalen Zahlen:
\Weq{e-2-159-5}{5}{N_\Omega(\omega) = N_R\,\mathfrak{N}_R(\omega).}

Dies ergiebt sich, wenn man $\omega$ durch die Potenzen \Go{\Here-e-2-159-2}{(2)} von $\Theta$ und $\varrho$ ausdrückt, sodann für $\varrho$ die $m$ conjugirten Werthe, und zu jedem dieser $\varrho$ die nach $R$ conjugirten Werthe $\Theta$ setzt.

In demselben Sinne haben nun auch die \emph{Functionale} des Körpers $\Omega$ und die durch diese repräsentirten \emph{Ideale ihre Partialnormen}. Die Partialnorm eines Functionals in $\Omega$ ist ein Functional in $R$, und demnach ist die Partialnorm eines Ideals in $\Omega$ ein Ideal in $R$.

Von den conjugirten Idealen können auch zwei oder mehrere einander gleich sein, und zwar kann dies auch dann eintreten, wenn die die Ideale repräsentirenden conjugirten Functionale nicht identisch sind, wenn sie nur associirt sind. Wenn man
\NFolio{2}{585}daher nur das Product aller von einander verschiedenen unter den conjugirten Idealen nimmt, so braucht dies keineswegs ein Ideal in $R$ zu sein.

Was hier von den Normen ausgeführt ist, gilt auch von den anderen symmetrischen Functionen, insbesondere von den Spuren. Wir nennen die Summe
\Weq{}{6}{\mathfrak{S}_R(\omega) = \omega_1 + \omega_2 + \cdots + \omega_n}
\emph{die Partialspur (oder Relativspur) von $\omega$ in Bezug auf} $R$. Sie ist eine Zahl oder ein Functional in $R$, und wir erhalten für die Totalspur
\Weq{e-2-159-7}{7}{S_\Omega(\omega) = S_R\,\mathfrak{S}_R(\omega),}
worin die Bedeutung der Zeichen unmittelbar verständlich ist.

Eine besonders wichtige Beziehung ergiebt sich aber durch die Betrachtung der Grundideale.

Es sei $\tau$ eine Basisform von $\Omega$ (also eine Linearform von $mn$ Variablen, \Go{\Here-s-2-146}{\S.\,146}) und
\[F(t) = N_\Omega(t - \tau)\]
die irreducible Function $mn^{\text{ten}}$ Grades (im absoluten Rationalitätsbereiche), deren Wurzel $\tau$ ist. Dann haben wir im \Go{\Here-s-2-158}{\S.\,158} das durch das Functional $F'(\tau)$ definirte Ideal als das \emph{Grundideal} des Körpers $\Omega$ bezeichnet.

Ist nun $\sigma$ eine Basisform von $R$ und
\[\psi(t) = N_R(t - \sigma),\]
so ist durch $\psi'(\sigma)$ das Grundideal des Körpers $R$ definirt.

Aus der Function $F(t)$ spaltet sich aber im Körper $R$ ein irreducibler Factor $n^{\text{ten}}$ Grades ab,
\[f(t) = \mathfrak{N}_R(t - \tau),\]
der für $t = \tau$ verschwindet. Wir definiren durch $f'(\tau)$ das \emph{Partial-Grundideal von $\Omega$ in Bezug auf} $R$, und beweisen nun den Satz:
\Weq{e-2-159-8}{8}{F'(\tau) = \varepsilon\, f'(\tau)\, \psi'(\sigma),}
worin $\varepsilon$ eine Einheit ist.

Um ihn zu beweisen, setzen wir nach der im \Go{\Here-s-2-158}{\S.\,158} angewandten Bezeichnung
\Weq{e-2-159-9}{9}{\frac{F(t)}{t - \tau} = t^{mn-1}F_0(\tau) + t^{mn-2}F_1(\tau) + \cdots + F_{mn-1}(\tau),}
\Weq{}{10}{\Tight \frac{f(t)}{t - \tau} = t^{n-1}f_0(\tau) + t^{n-2}f_1(\tau) + \cdots + f_{n-1}(\tau),}
\Weq{}{11}{\Tight \frac{\psi(t)}{t - \sigma} = t^{m-1}\psi_0(\sigma) + t^{m-2}\psi_1(\sigma) + \cdots + \psi_{m-1}(\sigma).}

\NFolio{2}{586}Hierin sind $F_\nu$, $\psi_\nu$ ganze Functionale des absoluten Rationalitätsbereiches,
während $f_\nu$ ganze Functionale in $R$ sind. Die Ausdrücke für $F_\nu, f_\nu, \psi_\nu$
ergeben sich aus den Formeln \Go{\Here-e-2-158-15}{\S.\,158, (15)}. Auf diese Functionale kann man dieselben
Schlüsse anwenden, die zu dem Theorem \Go{\Here-s-2-158}{\S.\,158}, 4. geführt haben, und es ergiebt sich:
\Weq{e-2-159-12}{12}{\begin{aligned}
\mathfrak{S}_R \frac{f_\nu(\tau)}{f'(\tau)} &= 0, & \nu &= 0, 1, \ldots, n-2.\\
\mathfrak{S}_R \frac{f_{n-1}(\tau)}{f'(\tau)} &= 1.
\end{aligned}}

Wenn man nun die Functionen $F_\nu(t)$, wenn sie von höherem als $(n-1)^{\text{ten}}$
Grade sind, durch $f(t)$ dividirt und den Rest der Division nimmt; dann in diesem Reste
die Potenzen von $t$ [nach \Go{\Here-e-2-158-15}{\S.\,158, (15)}, auf $f_\nu$ angewandt], durch die Functionen
$f_\nu(t)$ ausdrückt, so ergiebt sich die Darstellung
\Weq{}{13}{F_\nu(\tau) = \alpha_0 f_0 + \alpha_1 f_1 + \cdots + \alpha_{n-1} f_{n-1},}
worin die $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_{n-1}$ \emph{ganze Functionale} in $R$ sind. Diese
Darstellung gilt für jede Wurzel $\tau$ von $f(t) = 0$, d.\,h. für $\tau = \tau_1,\Br  \tau_2,\Br 
\ldots,\Br  \tau_n$. Hieraus ergiebt sich aber nach \Go{\Here-e-2-159-12}{(12)}:
\[\mathfrak{S}_R \left( \frac{F_\nu(\tau)}{f'(\tau)} \right) = \alpha_{n-1}.\]

Dividirt man hier durch $\psi'(\sigma)$ und bildet die Spur $S_R$, so erhält man aus \Go{\Here-e-2-159-7}{(7)}
mit Anwendung des Satzes 4., \Go{\Here-s-2-158}{\S.\,158}:
\Weq{e-2-159-14}{14}{S_\Omega \left( \frac{F_\nu(\tau)}{f'(\tau)\,\psi'(\sigma)} \right) = a_\nu,}
worin $a_\nu$ ein ganzes rationales Functional bedeutet.

Nach \Go{\Here-e-2-159-9}{(9)} ist nun für jede Wurzel $\tau_i$ von $F(t) = 0$ mit Ausnahme von $\tau_i = \tau$
\[\tau^{n\,m-1} F_0(\tau_i) + \tau^{n\,m-2} F_1(\tau_i) + \cdots + F_{n\,m-1}(\tau_i) = 0,\]
und
\[\tau^{n\,m-1} F_0(\tau) + \tau^{n\,m-2} F_1(\tau) + \cdots + F_{n\,m-1}(\tau) = F'(\tau),\]
so dass sich, wenn man \Go{\Here-e-2-159-14}{(14)} mit $\tau^{n\,m-\nu-1}$ multiplicirt und die Summe in Bezug
auf $\nu$ nimmt,
\Weq{}{15}{\frac{F'(\tau)}{f'(\tau)\,\psi'(\sigma)} = a_0 \tau^{n\,m-1} + a_1 \tau^{n\,m-2} + \cdots}
ergiebt. \emph{Es ist daher $F'(\tau)$ durch $f'(\tau)\,\psi'(\sigma)$ theilbar.}

\NFolio{2}{587}Andererseits ist $f_\nu(\tau)\,\psi_\mu(\sigma)$ ein ganzes Functional des Körpers
$\Omega$, und folglich nach dem vorhin schon angewandten Satze \Go{\Here-s-2-158}{\S.\,158}, 4.:
\Weq{}{16}{\begin{aligned}
S_\Omega \left( \frac{f_\nu(\tau)\,\psi_\mu(\sigma)}{F'(\tau)} \right) &= b_{\mu,\nu} &
\mu &= 0, 1, \ldots, m-1\\
& & \nu &= 0, 1, \ldots, n-1
\end{aligned}}
ein ganzes rationales Functional. Multiplicirt man diese Gleichung mit
$\tau^{n-\nu-1}\sigma^{m-\mu-1}$ und nimmt die Summe über alle $\mu$ und $\nu$, so folgt,
wie vorhin, da für zwei von $\sigma, \tau$ verschiedene Wurzeln $\sigma_k, \tau_i$ von
$\psi=0, f=0$
\[\begin{aligned}
\sigma^{m-1}\psi_0(\sigma_k) + \sigma^{m-2}\psi_1(\sigma_k) + \cdots + \psi_{m-1}(\sigma_k) &= 0,\\
\tau^{n-1} f_0(\tau_i) + \tau^{n-2} f_1(\tau_i) + \cdots + f_{n-1}(\tau_i) &= 0,
\end{aligned}\]
und
\[\begin{aligned}
\sigma^{m-1}\psi_0(\sigma) + \sigma^{m-2}\psi_1(\sigma) + \cdots + \psi_{m-1}(\sigma) &= \psi'(\sigma),\\
\tau^{n-1} f_0(\tau) + \tau^{n-2} f_1(\tau) + \cdots + f_{n-1}(\tau) &= f'(\tau)
\end{aligned}\]
ist, die Gleichung
\Weq{}{17}{\frac{f'(\tau)\,\psi'(\sigma)}{F'(\tau)} = \sum\limits^{\mu,\nu} b_{\mu,\nu}\, \tau^{n-\nu-1}\sigma^{m-\mu-1}.}

Also ist auch $f'(\tau)\,\psi'(\sigma)$ durch $F'(\tau)$ theilbar und unser Theorem \Go{\Here-e-2-159-8}{(8)}
daher bewiesen.

Bezeichnen wir mit $G_\Omega, G_R$ die Grundideale der Körper $\Omega, R$, mit
$\mathfrak{G}_R$ das relative Grundideal von $\Omega$ in Bezug auf $R$, so kann man dem
bewiesenen Theorem auch den Ausdruck geben:
\Weq{}{18}{G_\Omega = \mathfrak{G}_R\, G_R.}

Es ist klar, wie sich dieses Theorem verallgemeinern lässt: Es sei
\[\Omega_1, \Omega_2, \Omega_3, \ldots\]
eine Reihe von Körpern, deren jeder die folgenden als Theiler enthält. Es sei ferner
$\mathfrak{G}_{i,k}$ das Grundideal von $\Omega_i$ in Bezug auf $\Omega_k$ ($k > i$),
dann ist
\Weq{}{19}{\mathfrak{G}_{i,k} = \mathfrak{G}_{i,i+1}\,\mathfrak{G}_{i+1,i+2} \cdots \mathfrak{G}_{k-1,k}.}

Die tiefere Bedeutung dieser Grundideale wird sich in einem der nächsten Paragraphen noch
deutlicher herausstellen.

Wir wollen aber schon hier auf eine merkwürdige Erscheinung aufmerksam machen, dass es
nämlich vorkommen kann, dass $f'(\tau)$ eine Einheit ist, was nach dem
Minkowski'schen Satze nicht möglich ist, wenn $R$ der Körper der rationalen
Zahlen ist. In diesen Fällen, von denen die Theorie der complexen
\NFolio{2}{588}Multiplication der elliptischen Functionen Beispiele giebt, ist das
Partial-Grundideal $\mathfrak{G}_R$ gleich 1 zu setzen.

Wenn die $n$ Körper \Go{\Here-e-2-159-3}{(3)} mit einander identisch sind, so heisst $\Omega$ ein
\emph{Normalkörper in Bezug auf} $R$ (relativ normal, wenn $R$ nicht der absolute
Rationalitätsbereich ist). Die Gesammtheit der $n$ Substitutionen $(\Theta, \Theta_n)$,
die den Uebergang der Zahlen des Körpers $\Omega$ zu den conjugirten Zahlen vermitteln,
bilden eine Gruppe vom Grade $n$, wie wir schon im \Go{\Here-s-1-147}{\S.\,147} des ersten Bandes gesehen
haben, die nichts anderes ist, als die Galois'sche Gruppe der Gleichung \Go{\Here-e-2-159-1}{(1)} im
Rationalitätsbereiche $R$, die wir hier \emph{die Gruppe des Körpers $\Omega$ (in Bezug auf} $R$)
nennen.

Wenn insbesondere diese Gruppe commutativ ist, so ist $\Omega$ ein
\emph{Abel'scher Körper in Bezug auf} $R$ (ein relativ Abel'scher Körper). In diesem
Falle ist \Go{\Here-e-2-159-1}{(1)} eine Abel'sche Gleichung im Rationalitätsbereiche $R$.

\WSec{2}{160}{Primideale im relativ normalen Körper.}{Primideale im relativ normalen Körper.}
Wir nehmen jetzt an, dass der Körper $\Omega$ normal sei in Bezug auf den beliebigen
Körper $R$, und untersuchen unter dieser Voraussetzung die Primideale des Körpers
$\Omega$.

Die Gruppe von $\Omega$ in Bezug auf $R$ sei $\Phi$, und die Substitutionen von $\Phi$
mögen mit $\varphi, \varphi_1, \ldots$ bezeichnet sein. Wir bezeichnen ferner mit
\Weq{}{1}{\omega \mid \varphi}
\emph{die Zahl, die durch die Substitution $\varphi$ aus $\omega$ hervorgeht}, so dass $\omega$
und $\omega \mid \varphi$ in $\Omega$ enthalten sind.

Ebenso wie die Zahlen $\omega$ gehen auch alle Functionale und damit zugleich alle
Ideale $\mathfrak{a}$ des Körpers $\Omega$ durch eine Substitution $\varphi$ in bestimmte
Functionale und Ideale $\mathfrak{a} \mid \varphi$ über, und wenn $\omega$ eine durch
$\mathfrak{a}$ theilbare ganze Zahl ist, so ist $\omega \mid \varphi$ durch
$\mathfrak{a} \mid \varphi$ theilbar.

Wenn $\mathfrak{a}$ irgend ein Ideal in $\Omega$ ist, so giebt es gewisse Substitutionen
$\psi$ in $\Phi$, die der Bedingung
\Weq{}{2}{\mathfrak{a} \mid \psi = \mathfrak{a}}
genügen, darunter immer die identische Substitution, und diese Substitutionen $\psi$
bilden eine Gruppe $\Psi$, die ein Theiler von $\Phi$
\NFolio{2}{589}ist. Wir nennen $\Psi$ \emph{die zum Ideal $\mathfrak{a}$ gehörige Gruppe}, und wir sagen auch,
$\mathfrak{a}$ \emph{gehört zu der Gruppe} $\Psi$.

Da man in jeder Gleichung zwischen Zahlen und Functionalen in $\Omega$ alle
Substitutionen der Gruppe $\Phi$ ausführen darf, wobei die Grössen des Körpers $R$
ungeändert bleiben, ohne dass die Gleichung zu bestehen aufhört, so folgt, dass
Einheiten, ganze Functionale, associirte Functionale, durch einander theilbare
Functionale diese Eigenschaften nicht verlieren, wenn irgend eine der Substitutionen von
$\Phi$ ausgeführt wird. Wir heben den Satz hervor:

1. \emph{Ist $\mathfrak{p}$ ein Primideal, so sind auch alle mit $\mathfrak{p}$ in
Bezug auf $R$ conjugirten Ideale $\mathfrak{p} \mid \varphi$ Primideale. Ist $\mathfrak{a}$
durch irgend eine Potenz von $\mathfrak{p}$ theilbar so ist $\mathfrak{a} \mid \varphi$
durch die gleiche Potenz von $\mathfrak{p} \mid \varphi$, theilbar.}

Ist $\mathfrak{p}$ ein Primideal in $\Omega$, so giebt es eine und nur eine durch
$\mathfrak{p}$ theilbare natürliche Primzahl $p$.

Zerlegt man diese in ihre Primfactoren in $R$, so muss einer dieser Primfactoren, den
wir mit $\mathfrak{P}$ bezeichnen, durch $\mathfrak{p}$ theilbar sein.

Ist dann $\mathfrak{A}$ irgend ein Ideal in $R$ und zugleich durch $\mathfrak{p}$
theilbar, so ist der grösste gemeinschaftliche Theiler von $\mathfrak{P}$ und
$\mathfrak{A}$, der nach \Go{\Here-s-2-139}{\S.\,139} auch in $R$ enthalten ist, durch $\mathfrak{p}$
theilbar, und ist also gewiss keine Einheit. $\mathfrak{P}$ und $\mathfrak{A}$ sind also
nicht relativ prim, und $\mathfrak{A}$ ist folglich durch das Primideal $\mathfrak{P}$
theilbar. Ist $\mathfrak{A}$ auch ein Primideal, so müssen $\mathfrak{A}$ und
$\mathfrak{P}$ identisch sein. Damit ist, mit Rücksicht auf 1., bewiesen:

2. \emph{Ist $\mathfrak{p}$ ein Primideal in $\Omega$, so giebt es ein und nur ein
Primideal $\mathfrak{P}$ in $R$, das durch $\mathfrak{p}$ theilbar ist, und jedes durch
$\mathfrak{p}$ theilbare Ideal in $R$ ist zugleich durch $\mathfrak{P}$ theilbar. Das
Primideal $\mathfrak{P}$ ist zugleich durch die sämmtlichen zu $\mathfrak{p}$
conjugirten Primideale $\mathfrak{p} \mid \varphi$ theilbar.}

Die Partialnorm $\mathfrak{N}_R(\mathfrak{p})$ ist durch $\mathfrak{p}$, und folglich als
Ideal in $R$ durch $\mathfrak{P}$ theilbar. Sie kann aber auch nach dem Satze 1. durch
kein von $\mathfrak{P}$ verschiedenes Ideal in $R$\Sic{2x348} theilbar sein. Denn ist $\mathfrak{P}'$
irgend ein Primtheiler von $\mathfrak{N}_R(\mathfrak{p})$, so ist $\mathfrak{P}'$
wenigstens durch einen der Primfactoren $\mathfrak{p} \mid \varphi$ theilbar und mithin
gleich $\mathfrak{P}$. Folglich
\NFolio{2}{590}ist die Partialnorm von $\mathfrak{p}$ eine Potenz von $\mathfrak{P}$. Wir setzen
\Weq{e-2-160-3}{3}{\mathfrak{N}_R(\mathfrak{p}) = \mathfrak{P}^f,}
und nennen $f$ den \emph{Grad von $\mathfrak{p}$ in Bezug auf den Körper} $R$.

Die Norm von $\mathfrak{P}$ im Körper $R$ ist gleichfalls eine Potenz von $p$, die wir mit $P$ bezeichnen wollen, also
\Weq{e-2-160-4}{4}{N_R(\mathfrak{P}) = P.}

Es ergiebt sich dann für die Totalnorm von $\mathfrak{P}$\Sic{2x349} im Körper $\Omega$ nach \Go{\Here-e-2-159-5}{\S.\,159, (5)}
\Weq{e-2-160-5}{5}{N_\Omega(\mathfrak{p}) = P^f.}

Ist $\mathfrak{p}^g$ die höchste in $\mathfrak{P}$ aufgehende Potenz von $\mathfrak{p}$, so ist $\mathfrak{P}$ nach 1. auch durch die $g^{\text{te}}$ Potenz aller mit $\mathfrak{p}$ conjugirten Primfactoren und durch keine höhere Potenz theilbar. Wenn nun $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \ldots,\Br  \mathfrak{p}_e$ die \emph{von einander verschiedenen} unter den mit $\mathfrak{p}$ conjugirten Primidealen sind, so ist
\Weq{e-2-160-6}{6}{\mathfrak{P} = (\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^g,}
und wenn man die Partialnorm auf beiden Seiten nimmt, und wie früher mit $n$ den Grad des Körpers $\Omega$ in Bezug auf $R$ bezeichnet, so dass die Partialnorm von $\mathfrak{P}$ gleich $\mathfrak{P}^n$ wird, so folgt aus \Go{\Here-e-2-160-3}{(3)}:
\Weq{e-2-160-7}{7}{n = efg.}
Es sind also die natürlichen Zahlen $e, f, g$ Theiler von $n$.

Wenn $\mathfrak{p}$ durch $\varphi_1$ in $\mathfrak{p}_1$ übergeht, wenn also
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \varphi_1,\]
so ist $\mathfrak{p} = \mathfrak{p}_1 \,|\, \varphi_1^{-1}$, und wenn $\Psi$ die zu $\mathfrak{p}$ gehörige Gruppe ist, so ist auch für jede in $\Psi$ enthaltene Substitution $\psi$
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \psi \varphi_1, \quad \mathfrak{p}_1 = \mathfrak{p}_1 \,|\, \varphi_1^{-1} \psi \varphi_1.\]

Ist umgekehrt $\mathfrak{p}_1 \,|\, \varphi = \mathfrak{p}_1$, so folgt $\mathfrak{p} \,|\, \varphi_1 \varphi \varphi_1^{-1} = \mathfrak{p}$, d.\,h. $\varphi_1 \varphi \varphi_1^{-1} = \psi$ oder $\varphi = \varphi_1^{-1} \psi \varphi_1$.

Es gehört daher $\mathfrak{p}_1$ zur Gruppe $\varphi_1^{-1} \Psi \varphi_1$, und wenn
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \varphi_1, \quad \mathfrak{p}_2 = \mathfrak{p} \,|\, \varphi_2, \ldots, \mathfrak{p}_e = \mathfrak{p} \,|\, \varphi_e\]
ist, so ist
\Weq{}{8}{\Phi = \Psi\varphi_1 + \Psi\varphi_2 + \cdots + \Psi\varphi_e.}
$\Psi$ ist also ein Theiler von $\Phi$ vom Index $e$ und vom Grade $gf$.

\NextFolio{2}{591}\WSec{2}{161}{Primitivwurzeln der Primideale.}{Primitivwurzeln der Primideale.}
Aus den Formeln \Go{\Here-e-2-160-4}{(4)}, \Go{\Here-e-2-160-5}{(5) des vorigen Paragraphen} ergiebt sich, mit Rücksicht auf \Go{\Here-s-2-150}{\S.\,150}, für jede ganze Zahl $\eta$ des Körpers $R$
\[\eta^P \equiv \eta \pmod{\mathfrak{P}},\]
also auch
\Weq{e-2-161-1}{1}{\eta^P \equiv \eta \pmod{\mathfrak{p}},}
und für jede Zahl $\omega$ in $\mathfrak{o}$
\Weq{}{2}{\omega^{P^f} \equiv \omega \pmod{\mathfrak{p}}.}

Die Anzahl der nach $\mathfrak{P}$ incongruenten ganzen Zahlen in $R$ ist $P$, und die Anzahl der nach $\mathfrak{p}$ incongruenten Zahlen in $\Omega$ ist $P^f$.

Wir haben schon früher (\Go{\Here-s-2-150}{\S.\,150}) gezeigt, dass es zu jedem Primideal $\mathfrak{p}$ \emph{Primitivwurzeln} $\gamma$ giebt, d.\,h. Zahlen in $\Omega$, die der Congruenz
\Weq{}{3}{\gamma^{P^f-1} \equiv 1 \pmod{\mathfrak{p}}}
genügen, und zugleich die Eigenschaft haben, dass keine niedrigere Potenz mit positiven Exponenten der Einheit congruent wird. Dann ist jede durch $\mathfrak{p}$ nicht theilbare ganze Zahl in $\Omega$ mit einer und nur mit einer der Potenzen von $\gamma$
\Weq{e-2-161-4}{4}{1, \gamma, \gamma^2, \ldots, \gamma^{P^f-2}}
nach dem Modul $\mathfrak{p}$ congruent.

Jede ganze Zahl $\Theta$ in $\Omega$ genügt einer Gleichung höchstens vom $n^{\text{ten}}$ Grade, deren Coëfficienten ganze Zahlen in $R$ sind.

Diese Gleichung ist zugleich eine Congruenz nach dem Modul $\mathfrak{p}$, und unter allen solchen Congruenzen wird es eine von \emph{möglichst niedrigem Grade}
\[F(\Theta) \equiv 0 \pmod{\mathfrak{p}}\]
geben, in der wir überdies den Coëfficienten der höchsten Potenz von $\Theta$ gleich 1 annehmen können. Denn ist der höchste (durch $\mathfrak{p}$ und folglich durch $\mathfrak{P}$ untheilbare) Coëfficient $\eta_0$, so können wir immer der Congruenz
\[\eta_0 \eta \equiv 1 \pmod{\mathfrak{P}}\]
durch ein ganzzahliges $\eta$ in $R$ genügen, und haben dann nur die Function $F$ mit diesem $\eta$ zu multipliciren. Wir können
\NFolio{2}{592}also, wenn $t$ eine Variable ist, die Function $F$ in der Form annehmen:
\[F(t) = t^\nu + \alpha_1 t^{\nu-1} + \alpha_2 t^{\nu-2} + \cdots + \alpha_\nu,\]
deren Coëfficienten $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_\nu$ ganze Zahlen in $R$ sind. Durch Division können wir dann für jede andere ganze Function $F_1(t)$ den Quotienten $Q(t)$ und den Rest $\varphi(t)$ so bestimmen, dass
\Weq{e-2-161-5}{5}{F_1(t) = Q(t) F(t) + \varphi(t),}
worin
\Weq{e-2-161-6}{6}{\varphi(t) = \varrho_0 + \varrho_1 t + \cdots + \varrho_{\nu-1} t^{\nu-1}}
eine durch $F_1(t)$ eindeutig bestimmte Function $(\nu-1)^{\text{ten}}$ Grades ist, mit ganzzahligen Coëfficienten $\varrho$.

Setzen wir für $\Theta$ die Primitivwurzel $\gamma$ und für $F_1(t)$ eine Potenz von $t$, so ergiebt sich aus \Go{\Here-e-2-161-4}{(4)}, \Go{\Here-e-2-161-5}{(5)} und \Go{\Here-e-2-161-6}{(6)}, dass jede durch $\mathfrak{p}$ nicht theilbare Zahl $\omega$ einer Congruenz
\Weq{e-2-161-7}{7}{\omega \equiv \varrho_0 + \varrho_1 \gamma + \cdots + \varrho_{\nu-1} \gamma^{\nu-1} \pmod{\mathfrak{p}}}
genügt, und da die $\varrho$ auch $= 0$ sein können, so gilt dies auch noch für ein durch $\mathfrak{p}$ theilbares $\omega$.

Die Coëfficienten $\varrho$ in dem Ausdrucke \Go{\Here-e-2-161-7}{(7)} sind durch $\omega$ selbst nach dem Modul $\mathfrak{P}$ völlig bestimmt, da nach unserer Voraussetzung $\gamma$ keiner Congruenz in $R$ von niedrigerem als dem $\nu^{\text{ten}}$ Grade genügen soll, deren Coëfficienten nicht alle durch $\mathfrak{P}$ theilbar sind. Folglich giebt es, da jeder der Coëfficienten in \Go{\Here-e-2-161-7}{(7)} nur $P$ incongruente Werthe haben kann, $P^\nu$ und nicht mehr incongruente Zahlen $\omega$, und daraus folgt, dass $\nu = f$ sein muss.

Aus einer Congruenz $F(\gamma) \equiv 0 \pmod{\mathfrak{p}}$ folgt nun aber durch wiederholtes Potenziren mit Rücksicht auf \Go{\Here-e-2-161-1}{(1)}:
\[F(\gamma^P) \equiv 0, \ F(\gamma^{P^2}) \equiv 0, \ldots \pmod{\mathfrak{p}},\]
und wir haben also den Satz bewiesen (\Go{\Here-s-2-150}{\S.\,150}, 2.):

\emph{Eine Primitivwurzel $\gamma$ von $\mathfrak{p}$ genügt nach dem Modul $\mathfrak{p}$ einer Congruenz in $R$ vom $f^{\text{ten}}$ Grade, deren sämmtliche Wurzeln}
\[\gamma, \gamma^P, \gamma^{P^2}, \ldots, \gamma^{P^f-1}
\Sic{2x350}\]
\emph{sind.}

Diesem Satze kann man auch den Ausdruck geben:

\emph{Das Product}
\Weq{}{8}{(t-\gamma)(t-\gamma^P) \ldots (t-\gamma^{P^f-1})}
\emph{ist nach dem Modul $\mathfrak{p}$ mit einer ganzen Function $F(t)$ in $R$ congruent.}

\NextFolio{2}{593}\WSec{2}{162}{Das Partial-Grundideal.}{Das Partial-Grundideal.}
Es möge jetzt
\Weq{}{1}{\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_{mn}\omega_{mn}}
eine Basisform von $\mathfrak{o}$ sein. Dann wird es gewisse Substitutionen $\chi$ in $\Phi$ geben, und darunter immer die identische, die der Congruenz
\Weq{e-2-162-2}{2}{\tau \,|\, \chi \equiv \tau \pmod{\mathfrak{p}}}
genügen. Alle diese Substitutionen bilden eine in $\Phi$ enthaltene Gruppe $X$, die auch ein Theiler der Gruppe $\Psi$ ist, zu der $\mathfrak{p}$ gehört. Denn aus $\tau$ erhält man (nach \Go{\Here-s-2-146}{\S.\,146}) eine Basisform von $\mathfrak{p}$, wenn man für die Variablen $t$ gewisse lineare Functionen neuer Variablen mit ganzen rationalen Coëfficienten setzt; wenn also $\pi$ eine solche Basisform von $\mathfrak{p}$ ist, so folgt aus \Go{\Here-e-2-162-2}{(2)}, dass $\pi \,|\, \chi$ durch $\pi$ theilbar und daher auch $\mathfrak{p} \,|\, \chi = \mathfrak{p}$ ist.

Nun genügt $\tau$ einer Gleichung $n^{\text{ten}}$ Grades $f(t) = 0$, deren Coëfficienten ganze Functionen in $R$ mit den Variablen $t_1, t_2 \ldots$ sind, und es ist, wenn $t$ eine neue Variable bedeutet, und $\tau_1, \tau_2, \ldots, \tau_n$ die in Bezug auf $R$ zu $\tau$ conjugirten Formen sind,
\Weq{}{3}{f(t, t_1, t_2, \ldots) = f(t) = (t-\tau_1)(t-\tau_2) \ldots (t-\tau_n).}

Hieraus ergiebt sich nun, wenn wir wiederholt in die Potenz $p$ erheben, und auf die Zahlencoëfficienten von $f$ die Formel \Go{\Here-e-2-161-1}{\S.\,161, (1)} anwenden:
\Weq{e-2-162-4}{4}{f(t^P, t_1^P, t_2^P, \ldots) \equiv [f(t)]^P \equiv (t^P-\tau_1')(t^P-\tau_2') \ldots (t^P-\tau_n') \pmod{\mathfrak{p}},}
wenn $\tau_1', \tau_2', \ldots, \tau_n'$ dadurch aus $\tau_1, \tau_2, \ldots, \tau_n$ abgeleitet sind, dass die Variablen $t_1, t_2, \ldots$ durch $t_1^P, t_2^P, \ldots$ ersetzt sind.

Setzen wir nun $t = \tau$ in \Go{\Here-e-2-162-4}{(4)}, so verschwindet $f(t)$ und es folgt, dass einer der Factoren des letzten Productes durch $\mathfrak{p}$ theilbar sein muss. Dies aber kann so ausgedrückt werden, dass es in $\Phi$ eine Substitution $\psi_0$ giebt, die der Bedingung
\Weq{e-2-162-5}{5}{\tau^P \equiv \tau' \,|\, \psi_0 \pmod{\mathfrak{p}}}
genügt.

Aus $\tau$ entstehen alle ganzen Zahlen in $\Omega$, wenn man für die Variablen ganze rationale Zahlen setzt. Wendet man dann
\NFolio{2}{594}noch den Fermat'schen Lehrsatz für rationale Zahlen an, so erkennt man, dass die Congruenzen \Go{\Here-e-2-162-2}{(2)} und \Go{\Here-e-2-162-5}{(5)} \emph{gleichbedeutend} sind mit den für \emph{jede Zahl} $\omega$ in $\mathfrak{o}$ gültigen Formeln
\Weq{e-2-162-6}{6}{\omega\mkern1mu|\mkern1mu\chi \equiv \omega,\quad \omega^P \equiv \omega\mkern1mu|\mkern1mu\psi_0 \pmod{\mathfrak{p}}.}

Aus der zweiten Congruenz \Go{\Here-e-2-162-6}{(6)} folgt, dass, wenn $\omega$ durch $\mathfrak{p}$ theilbar ist, immer auch $\omega\mkern1mu|\mkern1mu\psi_0$ durch $\mathfrak{p}$ theilbar sein muss. Folglich ist $\mathfrak{p}$ durch $\mathfrak{p}\mkern1mu|\mkern1mu\psi_0$ theilbar, und als Primideal $= \mathfrak{p}\mkern1mu|\mkern1mu\psi_0$. Daraus folgt, dass $\psi_0$ in der Gruppe $\Psi$ enthalten ist.

Wir verstehen jetzt unter $\gamma$ eine Primitivwurzel von $\mathfrak{p}$ und wenden die am Schlusse des \Go{\Here-s-2-161}{\S.\,161} bewiesene Formel an:
\Weq{e-2-162-7}{7}{(t-\gamma)(t-\gamma^P)\ldots(t-\gamma^{P^f-1}) \equiv F(t) \pmod{\mathfrak{p}},\Sic{2x351}}
in der $F(t)$ eine ganze Function von $t$ in $R$ ist.

Daraus folgt
\[F(\gamma) \equiv 0 \pmod{\mathfrak{p}},\]
und wenn nun $\psi$ irgend eine Substitution aus $\Psi$ ist:
\[F(\gamma\mkern1mu|\mkern1mu\psi) \equiv 0 \pmod{\mathfrak{p}}.\]

Daraus ergiebt sich aber, dass $\gamma\mkern1mu|\mkern1mu\psi$ mit einer der in \Go{\Here-e-2-162-7}{(7)} vorkommenden Potenzen von $\gamma$ nach $\mathfrak{p}$ congruent sein muss, also etwa
\Weq{e-2-162-8}{8}{\gamma^{P^\nu} \equiv \gamma\mkern1mu|\mkern1mu\psi \pmod{\mathfrak{p}}.}

Nun ist jede durch $\mathfrak{p}$ nicht theilbare Zahl $\omega$ in $\mathfrak{o}$ mit einer Potenz von $\gamma$ congruent, und wenn man also \Go{\Here-e-2-162-8}{(8)} zu dieser Potenz erhebt, so folgt
\Weq{}{9}{\omega^{P^\nu} \equiv \omega\mkern1mu|\mkern1mu\psi \pmod{\mathfrak{p}},}
und diese Congruenz gilt offenbar auch noch, wenn $\omega$ durch $\mathfrak{p}$ theilbar ist, also für \emph{alle Zahlen} in $\mathfrak{o}$.

Wenn wir nun die zweite der Congruenzen \Go{\Here-e-2-162-6}{(6)} $\nu$ mal nach einander anwenden, so folgt
\Weq{e-2-162-10}{10}{\omega^{P^\nu} \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu \pmod{\mathfrak{p}},}
also
\Weq{e-2-162-11}{11}{\omega\mkern1mu|\mkern1mu\psi \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu \pmod{\mathfrak{p}},}
und wenn wir $\omega$ durch $\omega\mkern1mu|\mkern1mu\psi^{-1}$ ersetzen oder auf \Go{\Here-e-2-162-11}{(11)} die Substitution $\psi^{-1}$ anwenden:
\Weq{e-2-162-12}{12}{\omega \equiv \omega\mkern1mu|\mkern1mu\psi^{-1}\psi_0^\nu \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu\psi^{-1} \pmod{\mathfrak{p}}.}
Es sind also sowohl $\psi^{-1}\psi_0^\nu$ als auch $\psi_0^\nu\psi^{-1}$ in $X$ enthalten,
\NFolio{2}{595}woraus sich ergiebt, dass jede Substitution $\psi$ aus $\Psi$ in \emph{einem der Systeme} (Nebengruppen)
\[X,\ X\psi_0,\ X\psi_0^2,\ \ldots\]
\emph{enthalten ist}.

Wenn $\mathfrak{p}$ vom Grade $f$ (in Bezug auf $R$) ist, so ist
\[\omega^{P^f} \equiv \omega \pmod{\mathfrak{p}},\]
und $P^f$ ist die niedrigste Potenz von $P$ mit positiven Exponenten, die dieser Congruenz für alle $\omega$ genügt.

Setzt man also $\nu = f$ in \Go{\Here-e-2-162-10}{(10)}, so folgt, dass $\psi_0^f$ in $X$ enthalten ist, dass aber keine Potenz von $\psi_0$ mit niedrigerem positiven Exponenten diese Eigenschaft hat. Die Nebengruppen
\[X,\ X\psi_0,\ X\psi_0^2,\ \ldots,\ X\psi_0^{f-1}\]
sind also alle von einander verschieden, und es ergiebt sich:
\Weq{e-2-162-13}{13}{\Psi = X + X\psi_0 + X\psi_0^2 + \cdots + X\psi_0^{f-1}.}

Nach \Go{\Here-e-2-162-12}{(12)} ist aber die Gesammtheit der Substitutionen $\psi_0^\nu X$ mit $X\psi_0^\nu$ identisch (für jedes $\nu$), also
\Weq{}{14}{\psi_0^\nu X = X\psi_0^\nu,}
woraus folgt, \emph{dass $X$ ein Normaltheiler von $\Psi$ ist}.

\emph{Da, wie wir oben gesehen haben, $\Psi$ vom Grade $gf$ ist, so ist $X$ vom Grade $g$.}

In der Gruppe $X$ giebt es nun solche Substitutionen $\chi_1$, darunter immer die identische, für die die Congruenz
\Weq{e-2-162-15}{15}{\tau\mkern1mu|\mkern1mu\chi_1 \equiv \tau \pmod{\mathfrak{p}^2}}
erfüllt ist, und diese bilden eine Gruppe $X^{(1)}$, deren Grad mit $g_1$ bezeichnet sein mag.

\emph{Es ist zu beweisen, dass $g_1$ eine Potenz von $p$ ist.} Bezeichnen wir nämlich mit $\pi$ ein durch $\mathfrak{p}$ theilbares Primfunctional, mit $\alpha$ ein ganzes Functional, so folgt aus \Go{\Here-e-2-162-15}{(15)}:
\Weq{e-2-162-16}{16}{\tau\mkern1mu|\mkern1mu\chi_1 = \tau + \pi^2\alpha,}
und da ebenso nach \Go{\Here-e-2-162-15}{(15)}
\[\alpha\mkern1mu|\mkern1mu\chi_1 \equiv \alpha \pmod{\mathfrak{p}^2},\quad (\pi\mkern1mu|\mkern1mu\chi_1)^2 \equiv \pi^2 \pmod{\mathfrak{p}^3}\]
ist, so ergiebt sich aus \Go{\Here-e-2-162-16}{(16)}
\[\tau\mkern1mu|\mkern1mu\chi_1^2 \equiv \tau + 2\pi^2\alpha \pmod{\mathfrak{p}^3},\]
und allgemein für jeden positiven Exponenten $h$
\[\tau\mkern1mu|\mkern1mu\chi_1^h \equiv \tau + h\pi^2\alpha \pmod{\mathfrak{p}^3}.\]

\NFolio{2}{596}Setzt man $h = p$, so ergiebt sich hieraus
\[\tau\mkern1mu|\mkern1mu\chi_1^p \equiv \tau \pmod{\mathfrak{p}^3},\]
und auf die gleiche Weise schliesst man hieraus für jeden Exponenten $\nu$
\Weq{e-2-162-17}{17}{\tau\mkern1mu|\mkern1mu\chi_1^{p^\nu} \equiv \tau \pmod{\mathfrak{p}^{\nu+2}}.}

Um diese Formel allgemein zu beweisen, wendet man die vollständige Induction an. Man nimmt \Go{\Here-e-2-162-17}{(17)} als bewiesen an und setzt
\[\tau\mkern1mu|\mkern1mu\chi_1^{p^\nu} = \tau + \pi^{\nu+2}\alpha;\]
daraus durch wiederholte Anwendung
\[\begin{aligned}
\tau\mkern1mu|\mkern1mu\chi_1^{2p^\nu} &\equiv \tau + 2\pi^{\nu+2}\alpha \\
\tau\mkern1mu|\mkern1mu\chi_1^{3p^\nu} &\equiv \tau + 3\pi^{\nu+2}\alpha \pmod{\mathfrak{p}^{\nu+3}} \\
&\cdots\cdots\cdots\cdots \\
\tau\mkern1mu|\mkern1mu\chi_1^{p^{\nu+1}} &\equiv \tau + p\pi^{\nu+2}\alpha,
\end{aligned}\]
also die Formel \Go{\Here-e-2-162-17}{(17)} für $\nu + 1$.

Nun kann man $\nu$ immer so gross annehmen, dass von den Differenzen
\[\tau - \tau_1,\ \tau - \tau_2,\ \tau - \tau_3,\ \ldots,\]
wenn $\tau$ von $\tau_1, \tau_2, \tau_3, \ldots$ verschieden ist, keine durch $\mathfrak{p}^{\nu-2}$\Sic{2x352} theilbar ist, und dann folgt aus \Go{\Here-e-2-162-17}{(17)}, dass $\chi_1^{p^\nu}$ die identische Substitution sein muss. \emph{Es ist hiernach der Grad eines jeden Elementes $\chi_1$ eine Potenz von $p$, und folglich kann nach dem Cauchy-Sylow'schen Satze (\Go{\Here-s-2-29}{\S.\,29}, I.) im Grade von $X^{(1)}$ keine von $p$ verschiedene Primzahl aufgehen, wie bewiesen werden sollte.}

Wenn also $g$ nicht durch $p$ theilbar ist, dann ist sicher $X^{(1)}$ die Einheitsgruppe.

Man kann auf diese Weise fortfahren und eine Gruppe $X^{(2)}$ vom Grade $g_2$ bilden aus der Congruenz
\[\tau\mkern1mu|\mkern1mu\chi_2 \equiv \tau \pmod{\mathfrak{p}^3},\]
$X^{(2)}$ ist ein Theiler von $X^{(1)}$, also $g_2$ gleichfalls eine Potenz von $p$, und so muss man schliesslich zur Einheitsgruppe gelangen. Unter den auf einander folgenden Gruppen $X^{(1)}, X^{(2)}, \ldots$ können unter Umständen auch mehrere einander gleich sein\footnote{Hilbert nennt $\Psi$ die Zerlegungsgruppe, $X$ die Trägheitsgruppe, $X^{(1)}$ die Verzweigungsgruppe des Ideals $\mathfrak{p}$. In der oben erwähnten Abhandlung ist noch bewiesen, dass $g_1$ die höchste in $g$ aufgehende Potenz von $p$ ist, dass $X^{(1)}$ ein Normaltheiler von $X$ ist, und dass die ganze Gruppe $\Psi$ metacyklisch ist.}.

\NFolio{2}{597}Hiernach lässt sich die höchste Potenz des Primideals $\mathfrak{p}$ angeben, die in dem Partialgrundideal $\mathfrak{G}_R$ aufgeht. Nach \Go{\Here-s-2-159}{\S.\,159} nämlich ist dies Ideal definirt durch das Product
\[f'(\tau) = (\tau - \tau_1)(\tau - \tau_2)\ldots(\tau - \tau_{n-1}),\]
worin $\tau_1, \tau_2, \ldots, \tau_{n-1}$ die von $\tau$ verschiedenen unter den mit $\tau$ conjugirten Functionalen sind. Einer der Factoren dieses Productes, $\tau - \tau\mkern1mu|\mkern1mu\varphi$, ist dann und nur dann durch $\mathfrak{p}$ theilbar, wenn $\varphi$ zu $X$ gehört. Da nun die identische Substitution ausgeschlossen ist, so folgt, dass $\mathfrak{G}$ den Factor $\mathfrak{p}$ mindestens $g-1$ mal enthält.

Es ist aber $\tau - \tau\mkern1mu|\mkern1mu\chi$ dann und nur dann durch $\mathfrak{p}^2$ theilbar, wenn $\chi$ zu $X^{(1)}$ gehört, und folglich ist $\mathfrak{G}$ durch $\mathfrak{p}^{g-1+g_1-1}$ theilbar. Wir können so fortfahren und finden die genaue Potenz von $\mathfrak{p}$, die in $\mathfrak{G}$ enthalten ist. Sie hat den Exponenten
\[(g-1) + (g_1-1) + (g_2-1) + \cdots\]

Jede der Zahlen $g, g_1, g_2, \ldots$ ist Theiler der vorangehenden, und $g_1, g_2, \ldots$ sind Potenzen von $p$, und die Reihe setzt sich so lange fort, bis eine der Zahlen $g = 1$ geworden ist. Die Zusammensetzung des Grundideals $\mathfrak{G}$ ist also vollkommen durch die Zerlegung der Gruppe $X$ bestimmt.

Die Zahlen $g, g_1, g_2, \ldots$ sind überdies für alle conjugirten Primideale $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \ldots,\Br  \mathfrak{p}_e$ dieselben, und es folgt also
\[\mathfrak{G} = \prod(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{g-1+g_1-1+g_2-2\cdots}, \Sic{2x353}\]
wo sich das Productzeichen auf die Primfactoren aller Primzahlen $p$ des Körpers $\Omega$ bezieht. Es brauchen dabei aber selbstverständlich nur die in endlicher Anzahl vorhandenen Primzahlen $p$ berücksichtigt zu werden, für die $g > 1$ ist.

Die Partialnorm des Ideals $\mathfrak{G}$
\[\mathfrak{D} = \mathfrak{N}_R(\mathfrak{G}) = \prod\, \mathfrak{P}^{ef(g-1+g_1-1+g_2-1+\cdots)}\]
heisst die Partial-Discriminante des Körpers $\Omega$ in Bezug auf den Körper $R$. Sie ist ein im Körper $R$ gelegenes Ideal, die für den Fall, dass $R$ der Körper der rationalen Zahlen ist, von einem Einheitsfactor abgesehen, in die Grundzahl des Körpers $\Omega$ übergeht (\Go{\Here-s-2-158}{\S.\,158}).

\WSec{2}{163}{Die Ideale in den Theilern des Körpers $\Omega$.}{Die Ideale in den Theilern des Körpers Ω.}
Wenn die Gruppe $\Phi$ des Körpers $\Omega$ einen Theiler $\Phi'$ hat, so \emph{gehört} zu $\Phi'$ ein Körper $\Omega'$, der ein Theiler von $\Omega$ ist und
\NFolio{2}{598}seinerseits $R$ als Theiler enthält. Die Zahlen von $\Omega'$ bleiben
durch die Substitutionen $\Phi'$ ungeändert, und $\Phi'$ ist die Gruppe des
Körpers $\Omega$ in Bezug auf $\Omega'$ (vergl. Bd.~I, \Go{\Here-s-1-155}{\S.\,155}). Wir bezeichnen
den Grad von $\Phi'$, der ein Theiler von $n$ ist, mit $n'$ und setzen
\Weq{e-2-163-1}{1}{n = m'\,n'.}

Es ist dann $n'$ der Grad von $\Omega$ in Bezug auf $\Omega'$, und $m'$
der Grad von $\Omega'$ in Bezug auf $R$.

Es ist dabei zu beachten, dass zwar $\Omega$ ein Normalkörper
auch in Bezug auf $\Omega'$ ist, dass aber $\Omega'$ im Allgemeinen kein
Normalkörper in Bezug auf $R$ sein wird.

Die Primideale im Körper $\Omega'$ lassen sich nun vollständig aus
denen von $\Omega$ ableiten.

Wenn $\mathfrak{p}$ irgend ein Primideal in $\Omega$ ist, so giebt es \emph{ein} und
\emph{nur ein} durch $\mathfrak{p}$ theilbares Ideal $\mathfrak{p}'$ in $\Omega'$\Sic{2x355}, und $\mathfrak{p}'$ kann als
Theiler von $\mathfrak{P}$ durch keine anderen als die mit $\mathfrak{p}$ conjugirten Ideale
theilbar sein. Durchläuft $\varphi'$ die Substitutionen von $\Phi'$, so ist $\mathfrak{p}'$,
da es durch $\varphi'$ ungeändert bleibt, auch durch $\mathfrak{p}\,|\,\varphi'$ theilbar.

Wenn also $\mathfrak{p}_1'$ durch $\mathfrak{p}\,|\,\varphi_1$ theilbar ist, so ist es auch durch
$\mathfrak{p}\,|\,\psi\,\varphi_1\,\varphi'$ theilbar, wenn $\psi$ ein beliebiges Element der Gruppe
$\boldsymbol{\Psi}$ (\Go{\Here-s-2-162}{\S.\,162}) bedeutet.

Wenn daher $\varphi$ irgend ein Element des Systemes
\[\Phi_1 = \boldsymbol{\Psi}\,\varphi_1\,\Phi'\]
ist, so ist $\mathfrak{p}_1'$ durch $\mathfrak{p}\,|\,\varphi$ theilbar. Es kommt demnach jetzt die
Gruppenzerlegung in Betracht, die wir im \Go{\Here-s-2-28}{\S.\,28} dieses Bandes
auseinandergesetzt haben.

Wenn $\varphi_2$ ein nicht in $\Phi_1$ enthaltenes Element aus $\Phi$ ist, so
hat das System
\[\Phi_2 = \boldsymbol{\Psi}\,\varphi_2\,\Phi'\]
mit $\Phi_1$ gar kein Element gemein. Giebt es noch ein Element $\varphi_3$,
das weder in $\Phi_1$ noch in $\Phi_2$ vorkommt, so bildet man ebenso
\[\Phi_3 = \boldsymbol{\Psi}\,\varphi_3\,\Phi',\]
und fährt so fort, bis die ganze Gruppe $\Phi$ erschöpft ist. Man
erhält so die Zerlegung
\Weq{}{2}{\Phi = \Phi_1 + \Phi_2 + \Phi_3 + \cdots + \Phi_{e'}.}

Den Grad eines dieser Systeme $\Phi_r$ können wir nach \Go{\Here-s-2-28}{\S.\,28} bestimmen.
Er ist gleich dem Producte des Grades von $\Phi$ multiplicirt\Sic{2x354} mit
dem Index des Durchschnittes $\Psi_r'$ von $\Phi'$ mit $\Psi_r = \varphi_r^{-1}\boldsymbol{\Psi}\varphi_r$ in
Bezug auf $\Phi'$, oder was dasselbe ist, gleich dem Producte der
Grade von $\boldsymbol{\Psi}$ und $\Phi'$, getheilt durch den
\NFolio{2}{599}Grad $h_r$ des Durchschnittes von $\Phi'$ und $\Psi_r$. Der Grad von $\Phi_r$
ist also gleich $f g n' : h_r$.

Wenn wir jetzt mit $\varphi_r$ alle Elemente von $\Phi_r$ bezeichnen, so
führen alle Primideale $\mathfrak{p}\,|\,\varphi_r$ in $\Omega$ zu demselben Primideale
$\mathfrak{p}_r'$ in $\Omega'$. Es ist aber noch zu zeigen, dass zwei verschiedene
dieser Systeme $\Phi_1, \Phi_2$ zu \emph{verschiedenen} Primidealen $\mathfrak{p}_1', \mathfrak{p}_2'$
führen.

Zunächst ist ersichtlich, dass die sämmtlichen $\mathfrak{p}\,|\,\varphi_2$ von den
$\mathfrak{p}\,|\,\varphi_1$ verschieden sind. Denn wenn $\mathfrak{p}\,|\,\varphi_1 = \mathfrak{p}\,|\,\varphi_2$ ist, so ist
auch $\mathfrak{p} = \mathfrak{p}\,|\,\varphi_2\,\varphi_1^{-1}$, also $\varphi_2\,\varphi_1^{-1}$ in $\boldsymbol{\Psi}$ und folglich $\varphi_2$ in
$\boldsymbol{\Psi}\varphi_1$, d.\,h. in $\Phi_1$ enthalten, gegen die Voraussetzung. Wir
können also eine ganze Zahl $\alpha$ in $\Omega$ annehmen, die durch
$\mathfrak{p}\,|\,\varphi_1$, aber durch keines der Ideale $\mathfrak{p}\,|\,\varphi_2$ theilbar ist. Dann
ist auch keine der Zahlen $\alpha\,|\,\varphi'$ durch $\mathfrak{p}\,|\,\varphi_2$ theilbar, weil sonst
$\mathfrak{p}\,|\,\varphi_1\,\varphi' = \mathfrak{p}\,|\,\varphi_2$, also gegen die Voraussetzung $\varphi_2$ in $\Phi_1$
enthalten wäre. Das Product $\alpha'$ aller von einander verschiedener
$\alpha\,|\,\varphi'$, welches eine in $\Omega'$ enthaltene Zahl ist, ist zwar durch
$\mathfrak{p}_1'$, nicht aber durch $\mathfrak{p}_2'$ theilbar. Folglich ist $\mathfrak{p}_1'$ von $\mathfrak{p}_2'$
verschieden, und es ergiebt sich also, dass $e'$ und
nicht mehr \emph{verschiedene} Primideale $\mathfrak{p}'$ in $\mathfrak{P}$ aufgehen.
Wir setzen daher
\Weq{e-2-163-3}{3}{\mathfrak{P} = \mathfrak{p}_1'^{\,a_1}\,\mathfrak{p}_2'^{\,a_2}\cdots\mathfrak{p}_{e'}'^{\,a_{e'}},}
worin die Exponenten $a_1, a_2, \ldots, a_{e'}$ noch näher zu bestimmende
natürliche Zahlen sind.

Um nun die Primideale $\mathfrak{p}_r'$ im Körper $\Omega$ zu zerlegen, können
wir die Resultate der \Go{\Here-s-2-160}{\S.\,160}, 162 benutzen, indem wir einfach
$\Omega'$ an Stelle von $R$ treten lassen. Bedeutet dann $X_r'$ den Durchschnitt
von $\Phi'$ mit $X_r = \varphi_r^{-1}\,X\,\varphi_r$, so ist $X_r$ der Inbegriff\Sic{2x356} aller
Substitutionen des Körpers $\Phi'$\Sic{2x357}, die der Bedingung
\[\tau\,|\,\chi_r' \equiv \tau \pmod{\mathfrak{p}_r}\]
genügen. Bezeichnen wir daher den Grad von $X_r'$ mit $g_r$, so ist
$\mathfrak{p}_r'$ durch $\mathfrak{p}_r^{g_r}$, aber durch keine höhere Potenz von $\mathfrak{p}_r$ theilbar.

Der Durchschnitt $\Psi_r'$ von $\Psi_r$ mit $\Phi'$, dessen Grad wir schon
oben mit $h_r$ bezeichnet haben, ist der Inbegriff aller Substitutionen
$\psi_r'$ in $\Phi'$, die der Bedingung
\[\mathfrak{p}_r\,|\,\psi_r' = \mathfrak{p}_r\]
genügen, und wenn wir daher $\Phi'$ in die Nebengruppen
\Weq{}{4}{\Phi' = \Psi_r'\varphi_{r,1}' + \Psi_r'\varphi_{r,2}' + \cdots + \Psi_r'\varphi_{r,e_r}\Sic{2x358}}
zerlegen, so ist
\Weq{}{5}{n' = e_r\,h_r.}

\NFolio{2}{600}Wenn nun
\[\mathfrak{p}_{r,s} = \mathfrak{p}_r\,|\,\varphi_{r,s}
\Sic{2x359}\]
gesetzt wird, so ist nach \Go{\Here-e-2-160-6}{\S.\,160, (6)}
\Weq{e-2-163-6}{6}{\mathfrak{p}_r' = (\mathfrak{p}_{r,1}\,\mathfrak{p}_{r,2}\cdots\mathfrak{p}_{r,e_r})^{g_r},}
und die Substitution von \Go{\Here-e-2-163-6}{(6)} in \Go{\Here-e-2-163-3}{(3)} ergiebt durch Vergleichung
mit \Go{\Here-e-2-160-6}{\S.\,160, (6)}
\Weq{}{7}{g = a_r\,g_r, \quad e_1 + e_2 + \cdots + e_{e'} = e,}
wodurch die Exponenten $a_r$ definirt sind.

Die in Bezug auf den Körper $\Omega'$ genommene Partialnorm
von $\mathfrak{p}_{r,s}$ ist nach \Go{\Here-e-2-160-3}{\S.\,160, (3)}, \Go{\Here-e-2-160-7}{(7)}:
\Weq{}{8}{\mathfrak{N}_{\Omega'}(\mathfrak{p}_{r,s}) = \mathfrak{p}_r'^{\,f_r},}
wenn $f_r$ durch die Gleichung
\Weq{e-2-163-9}{9}{n' = e_r\,f_r\,g_r, \quad (h_r = f_r\,g_r)}
definirt wird.

Wir wollen nun die Gruppe $\Phi$ nach $\Phi'$ in Nebengruppen zerlegen,
und setzen, wenn $\vartheta_1,\Br  \vartheta_2,\Br  \ldots,\Br  \vartheta_{m'}$ passend ausgewählte
Substitutionen aus $\Phi$ sind:
\Weq{}{10}{\Phi = \Phi'\vartheta_1 + \Phi'\vartheta_2 + \cdots + \Phi'\vartheta_{m'},}
so dass durch die Substitutionen $\vartheta_1,\Br  \vartheta_2,\Br  \ldots,\Br  \vartheta_{m'}$ der Körper
$\Omega'$ in $m'$ conjugirte (gleiche oder verschiedene) Körper
\[\Omega_1', \ \Omega_2', \ \ldots, \ \Omega_{m'}'\]
übergeht. Der Körper $\Omega_t'$ gehört dann zu der Gruppe $\vartheta_t^{-1}\Phi'\vartheta_t$.

Wenn nun durch $\vartheta_t$ die Ideale $\mathfrak{p}_r'$ und $\mathfrak{p}_{r,s}$ in $\mathfrak{p}_{r,t}'$ und
$\mathfrak{p}_{r,s,t}$ übergehen, so ist nach \Go{\Here-e-2-160-6}{\S.\,160, (6)}
\Weq{e-2-163-11}{11}{\mathfrak{p}_{r,t}' = (\mathfrak{p}_{r,1,t}\,\mathfrak{p}_{r,2,t}\cdots\mathfrak{p}_{r,e_r,t})^{g_r},}
und das Product aller dieser Ideale für $t = 1, 2, \ldots, m'$ ist die
im Körper $\Omega'$ genommene Partialnorm von $\mathfrak{p}_r'$ in Bezug auf den
Körper $R$, die wir mit $\mathfrak{N}_R'(\mathfrak{p}_r')$ bezeichnen. Sie muss eine Potenz
von $\mathfrak{P}$ sein, und wir setzen
\Weq{e-2-163-12}{12}{\mathfrak{N}_R'(\mathfrak{p}_r') = \mathfrak{P}^{\,f_r'}.}

Um $f_r'$ zu finden, brauchen wir nur $\mathfrak{P}$ in \Go{\Here-e-2-163-12}{(12)} nach \Go{\Here-e-2-160-6}{\S.\,160, (6)}
in seine Primfactoren $\mathfrak{p}$ zu zerlegen, wodurch sich $e\,g\,f_r'$ Primfactoren
$\mathfrak{p}$ in $\mathfrak{P}^{\,f_r'}$ ergeben. Bilden wir andererseits das Product
der $m'$ Factoren \Go{\Here-e-2-163-11}{(11)}, so erhalten wir $g_r\,e_r\,m'$ solcher Primfactoren.
Es ist daher
\[e\,g\,f_r' = m'\,g_r\,e_r,\]
also nach \Go{\Here-e-2-163-1}{(1)}, \Go{\Here-e-2-163-9}{(9)} und \Go{\Here-e-2-160-7}{\S.\,160, (7)}:
\Weq{}{13}{f = f_r\,f_r'.}

\UnitStart{c-2-20}{2}{Abschnitt 20. Quadratische Körper.}{Band II, Abschnitt 20}
\NextFolio{2}{601}\ChapterHead{Zwanzigster Abschnitt.}{Quadratische Körper.}
\WSec{2}{164}{Basis eines quadratischen Körpers.}{Basis eines quadratischen Körpers.}
Wir wollen die Resultate der allgemeinen Theorie der algebraischen Zahlen auf den besonderen Fall der Körper vom
$2^{\text{ten}}$ Grade, die auch quadratische Körper heissen, anwenden.
Ein quadratischer Körper $\Omega$ entspringt aus einer ganzzahligen
quadratischen Gleichung, und wird also aus dem Körper der
rationalen Zahlen durch Adjunction einer Quadratwurzel $\sqrt{d}$ abgeleitet.
Hierin kann $d$ als positive oder negative ganze Zahl
ohne quadratischen Theiler angenommen werden, und der einzige
Werth $d = 1$ ist auszunehmen. Je nachdem $d$ positiv oder
negativ ist, erhalten wir einen reellen oder imaginären quadratischen
Körper.

Den conjugirten Körper erhalten wir, wenn wir in allen
Zahlen in $\Omega$ $\sqrt{d}$ in $-\sqrt{d}$ verwandeln. Dadurch bekommen wir
aber keinen neuen Körper. Der quadratische Körper ist also
ein (absoluter) Normalkörper (\Go{\Here-s-2-160}{\S.\,160}).

Die Zahlen des Körpers $\Omega$ sind keine anderen als die in
\Go{\Here-s-1-122}{\S.\,122} des ersten Bandes definirten quadratischen Irrationalzahlen,
die alle in der Form $x + y\sqrt{d}$ enthalten sind, worin
$x$ und $y$ ganze oder gebrochene rationale Zahlen bedeuten. Jede
irrationale Zahl $\omega$ dieses Körpers genügt einer quadratischen
Gleichung
\Weq{e-2-164-1}{1}{c\,\omega^2 = a + b\,\omega,}
in der $a, b, c$ ganze rationale Zahlen ohne gemeinsamen Theiler
sind, von denen $c$ als positiv angenommen werden kann, und
die Verbindung
\Weq{}{2}{D = b^2 + 4\,a\,c}
\NFolio{2}{602}haben wir die Discriminante der Zahl $\omega$ genannt. Das Verhältniss $D:d$ ist eine ganze rationale Quadratzahl. Die beiden Wurzeln von \Go{\Here-e-2-164-1}{(1)} erhalten den Ausdruck
\Weq{}{3}{\omega = \frac{b+\sqrt{D}}{2c}, \quad \omega' = \frac{b-\sqrt{D}}{2c}.}

Setzen wir
\Weq{e-2-164-4}{4}{D = e^2 d,}
so wird
\Weq{}{5}{\omega = \frac{b+e\sqrt{d}}{2c}, \quad \omega' = \frac{b-e\sqrt{d}}{2c},}
und wegen \Go{\Here-e-2-164-1}{(1)} sind dies dann und nur dann ganze Zahlen, wenn $c=1$ ist.

Nun ist $D\equiv 0$ oder $\equiv 1 \pmod{4}$, und wenn also $D$ gerade ist, so ist es durch 4 theilbar; $b$ ist in diesem Falle gerade, und weil $d$ nicht durch 4 theilbar sein kann, so muss auch $e$ gerade sein.

Ist aber $D$ ungerade, so sind auch $b$ und $e$ ungerade. Dieser Fall kann aber, wie \Go{\Here-e-2-164-4}{(4)} zeigt, nur dann eintreten, wenn $d\equiv 1 \pmod{4}$ ist.

Daraus erhalten wir folgendes Resultat:

1. \emph{Ist $d\equiv 2$ oder $\equiv 3 \pmod{4}$, so ist die Zahl}
\[\omega = x + y\sqrt{d}\]
\emph{dann und nur dann eine ganze Zahl, wenn die rationalen Zahlen $x, y$ ganze Zahlen sind.} (Quadratische Irrationalzahlen erster Art, nach Dirichlet.)

2. \emph{Ist $d\equiv 1 \pmod{4}$, so ist}
\[\omega = \frac{x+y\sqrt{d}}{2}\]
\emph{dann und nur dann eine ganze Zahl, wenn die rationalen Zahlen $x,y$ entweder zwei gerade oder zwei ungerade ganze Zahlen sind.} (Quadratische Irrationalzahlen erster oder zweiter Art, je nachdem $e$ gerade oder ungerade ist.)

Letzteres können wir auch so ausdrücken:

3. \emph{Ist $d\equiv 1 \pmod{4}$, so ist}
\[\omega = x + y\,\frac{1+\sqrt{d}}{2}\]
\emph{dann und nur dann eine ganze Zahl, wenn die rationalen Zahlen $x$ und $y$ ganze Zahlen sind.}

\NFolio{2}{603}Daraus ergiebt sich eine Basis von $\mathfrak{o}$:
\[\begin{aligned}
&\text{a)}\quad 1,\ \sqrt{d}, & d&\equiv 2 \text{ oder } \equiv 3 \pmod{4},\\
&\text{b)}\quad 1,\ \frac{1+\sqrt{d}}{2}, & d&\equiv 1 \pmod{4}.
\end{aligned}\]

Wenn wir also
\Weq{e-2-164-6}{6}{\begin{aligned}
\text{a)}\quad \Theta &= \sqrt{d}, & d &\equiv 2, 3 \pmod{4}\\
\text{b)}\quad \Theta &= \frac{1+\sqrt{d}}{2}, & d &\equiv 1 \pmod{4}
\end{aligned}}
setzen, so ist $1, \Theta$ eine Basis von $\mathfrak{o}$.

Für die Grundzahl erhalten wir demnach, wenn $\Theta'$ mit $\Theta$ conjugirt ist,
\[\Delta = \left|\begin{array}{cc} 1, & \Theta \\ 1, & \Theta' \end{array}\right|^2 = (\Theta'-\Theta)^2,\]
also
\Weq{}{7}{\begin{aligned}
\text{a)}\quad \Delta &= 4d, & d &\equiv 2, 3 \pmod{4}\\
\text{b)}\quad \Delta &= d, & d &\equiv 1 \pmod{4},
\end{aligned}}
\Weq{e-2-164-8}{8}{\Tight \Theta - \Theta' = \sqrt{\Delta}.}

Die Grundzahl ist also $\equiv 0$ oder $\equiv 1 \pmod{4}$, und muss, wenn sie durch 4 theilbar ist, $\equiv 8, 12 \pmod{16}$ sein\footnote{Eine ganze rationale Zahl $\Delta$, die nach dem Modul 4 mit 0 oder mit 1 congruent ist, hat Kronecker eine Zahl von Discriminantenform genannt. Hat $\Delta$ die Eigenschaft, dass sich kein quadratischer Factor so daraus absondern lässt, dass eine Zahl von Discriminantenform übrig bleibt, so heisst $\Delta$ eine \emph{Stammdiscriminante}. Die Grundzahl eines quadratischen Körpers ist also immer eine \emph{Stammdiscriminante}, und umgekehrt ist auch jede Stammdiscriminante Grundzahl eines quadratischen Körpers. Vergl. H. Weber, Zahlentheoretische Untersuchungen aus dem Gebiete der elliptischen Functionen. I, II, III. Nachrichten der Gesellschaft der Wissenschaften zu Göttingen. 1893.}. Sie kann daher (in Uebereinstimmung mit dem Satze von Minkowski) weder $=\pm 1$ noch $=\pm 2$ sein. Die Grundzahl vom absolut kleinsten Werthe ist $\Delta = -3.$

\WSec{2}{165}{Die Primideale in $\Omega$.}{Die Primideale in Ω.}
Es bedeute nun $\varphi$ ein beliebiges ganzes Functional in $\Omega$. Wir wollen nach \Go{\Here-s-2-146}{\S.\,146} eine Basis $\alpha_1, \alpha_2$ für $\varphi$, und damit die
\NFolio{2}{604}entsprechende Basisform $\alpha_1 t_1 + \alpha_2 t_2$, die mit $\varphi$ associirt ist, bestimmen. Wir haben nach \Go{\Here-e-2-146-3}{\S.\,146, (3)}, wenn $\omega_1, \omega_2$ eine Basis von $\mathfrak{o}$ ist, die ganzen Zahlen $a_{1,1}, a_{1,2}, a_{2,2}$ so zu bestimmen, dass $a_{1,1}, a_{2,2}$ positiv und möglichst klein sind, und dass
\[\alpha_1 = a_{1,1}\omega_1, \quad \alpha_2 = a_{1,2}\omega_1 + a_{2,2}\omega_2\]
durch $\varphi$ theilbar werden. Setzen wir also $(\omega_1, \omega_2) = (1, \Theta)$, so wird
\Weq{e-2-165-1}{1}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2} + a_{2,2}\Theta.}
Es ist also $a_{1,1}$ die kleinste positive durch $\varphi$ theilbare rationale Zahl, und $a_{2,2}$ ist die kleinste positive Zahl, für die $a_{2,2}\Theta$ nach dem Modul $\varphi$ mit einer rationalen Zahl congruent wird.

Wir wollen dies auf den Fall anwenden, dass $\varphi$ ein Primfunctional $\pi$ ist. Ein solches kann hier nur vom ersten oder vom zweiten Grade sein, je nachdem seine absolute Norm gleich $p$ oder $=p^2$ ist. Wir unterscheiden also die beiden Fälle:
\[\text{1)}\quad N_a(\pi) = p\]
oder
\[\text{2)}\quad N_a(\pi) = p^2.\]

Da hier $N(p) = p^2$ ist, so ist im ersten Falle $p$ in zwei Primfactoren zerlegbar, im zweiten Falle enthält $p$ nur einen Primfactor, d.\,h. $p$ ist im Körper $\Omega$ selbst noch als Primzahl zu betrachten.

Bestimmen wir nun für $\varphi = \pi$ die Basis \Go{\Here-e-2-165-1}{(1)}, so ergiebt sich zunächst $a_{1,1} = p$, und $a_{2,2}$ ist die kleinste positive ganze rationale Zahl, für die das Product $a_{2,2}\Theta$ modulo $\pi$ mit einer rationalen Zahl congruent wird. Dafür ist aber nach \Go{\Here-s-2-150}{\S.\,150}, 3 die nothwendige und hinreichende Bedingung
\[(a_{2,2}\Theta)^p \equiv a_{2,2}\Theta \pmod{\pi},\]
oder, da nach dem Fermat'schen Satze $a_{2,2}^p \equiv a_{2,2}$ ist,
\Weq{}{2}{a_{2,2}(\Theta^p - \Theta) \equiv 0 \pmod{\pi}.}

Es ist also entweder $\Theta^p - \Theta \equiv 0$, und dann ist $a_{2,2} = 1$, oder $\Theta^p - \Theta$ nicht $\equiv 0$, und dann ist $a_{2,2} = p$.

Im ersten Falle ist $\Theta$ und damit jede Zahl $\omega$ mit einer rationalen Zahl congruent. Es giebt also nicht mehr als $p$ nach dem Modul $\pi$ incongruente Zahlen, und folglich ist (\Go{\Here-s-2-148}{\S.\,148}, 3.) $p^f = p$, $f = 1$, d.\,h. $p$ in zwei Primfactoren ersten Grades zerlegbar.

\NFolio{2}{605}Umgekehrt bilden in diesem Falle 1) die $p$ rationalen Zahlen $0, 1, 2, \ldots, p-1$ ein volles Restsystem nach dem Modul $\pi$, und es ist folglich jede Zahl in $\mathfrak{o}$ und mithin auch $\Theta$ mit einer rationalen Zahl congruent. Also haben wir
\[\begin{aligned}
&\text{1)} & N_a(\pi) &= p, & a_{2,2} &= 1\\
&\text{2)} & N_a(\pi) &= p^2, & a_{2,2} &= p.
\end{aligned}\]

Im ersten Falle ist $a_{1,2}$ aus der Bedingung
\Weq{}{3}{a_{1,2} + \Theta \equiv 0 \pmod{\pi}}
zu bestimmen, im zweiten kann $a_{1,2} = 0$ genommen werden. Die Basisform von $\pi$ ergiebt sich also, wenn $u, v$ die Variablen sind,
\[\begin{aligned}
&\text{1)} & \pi &= pu + (a_{1,2}+\Theta)v\\
&\text{2)} & \pi &= p(u+\Theta v),
\end{aligned}\]
woraus man sieht, dass $\pi$ im Falle 2), wie zu erwarten war, ein \emph{Hauptfunctional} ist.

Um im Falle 1) die Zahl $a_{1,2}$ zu bestimmen, bilden wir die Norm von $a_{1,2}+\Theta$, die durch $p$ theilbar sein muss. Wenn $\Theta$ durch Aenderung des Vorzeichens von $\sqrt{d}$ in $\Theta'$ übergeht, so ist nach \Go{\Here-e-2-164-8}{\S.\,164, (8)} $\Theta - \Theta' = \sqrt{\Delta}$, und für die Norm von $a_{1,2}+\Theta$ ergiebt sich nach \Go{\Here-e-2-164-6}{\S.\,164 (6)}, a), b):
\Weq{}{4}{N(a_{1,2}+\Theta) = (a_{1,2}+\Theta)(a_{1,2}+\Theta')}
\[\Tight {} = a_{1,2}^2 - d, \quad d\equiv 2, 3 \pmod{4}\]
\[\Tight {} = a_{1,2}^2 + a_{1,2} + \frac{1-d}{4}, \quad d\equiv 1 \pmod{4}.\]

Wenn diese Zahl durch $p$ theilbar ist, so ist einer der beiden Factoren $a_{1,2}+\Theta$, $a_{1,2}+\Theta'$ durch $\pi$ theilbar. Da aber $\Theta' = -\Theta$ oder $=1-\Theta$ ist, also
\[\begin{aligned}
&\text{a)} & a_{1,2} + \Theta' &= -(-a_{1,2}+\Theta)\\
&\text{b)} & a_{1,2} + \Theta' &= -(-a_{1,2}-1+\Theta)
\end{aligned}\]
ist, so kann man $a_{1,2}$ immer so annehmen, dass gerade $a_{1,2}+\Theta$ durch $\pi$ theilbar wird, und $\Theta$ ist also wirklich mit einer rationalen Zahl congruent. Die nothwendige und hinreichende Bedingung dafür, dass $p$ zwei Primfactoren enthält, ist folglich die, dass $a_{1,2}^2 - d$ oder $a_{1,2}^2 + a_{1,2} + \frac14(1-d)$ durch geeignete Annahme über $a_{1,2}$ durch $p$ theilbar wird. Durch Multiplication mit 4 gehen diese beiden Bedingungen über in
\[4a_{1,2}^2 - 4d \equiv 0, \quad (2a_{1,2}+1)^2 - d \equiv 0 \pmod{4p},\]
\NFolio{2}{606}und wenn man bedenkt, dass die Grundzahl $\Delta$ im Falle a) gleich $4d$, im Falle b) gleich $d$ ist, so erhalten wir, wenn wir
\Weq{}{5}{x = 2a_{1,2} \text{ oder } {}= 2a_{1,2}+1}
setzen, folgendes Resultat:

1. \emph{Die nothwendige und hinreichende Bedingung dafür, dass $p$ zwei Primfactoren enthält, ist die, dass die Congruenz}
\Weq{}{6}{x^2 \equiv \Delta \pmod{4p}}
\emph{durch eine ganze rationale Zahl $x$ befriedigt werden kann, oder dass die Grundzahl $\Delta$ quadratischer Rest von $4p$ ist.}

Bezeichnen wir mit $\pi, \pi'$ die beiden conjugirten Formen
\Weq{e-2-165-7}{7}{\pi = pu + (a_{1,2}+\Theta)v,\quad \pi' = pu + (a_{1,2}+\Theta')v,}
so ergiebt sich durch Multiplication
\Weq{}{8}{\pi\pi' = p\left(pu^2 + xuv + \frac{x^2-\Delta}{4p}v^2\right).}

Hierin ist nun
\[pu^2 + xuv + \frac{x^2-\Delta}{4p}v^2\]
eine Einheit, weil, wenn $p$ in $\Delta$ nicht aufgeht, $x$ durch $p$ nicht theilbar ist, und wenn $p$ in $\Delta$ aufgeht, zwar $x$, aber nicht $(x^2-\Delta:4p)$\Sic{2x360} durch $p$ theilbar ist. Denn ist $p$ ungerade, so kann $p^2$ nicht in $\Delta$ aufgehen, und ist $p=2$ und $\Delta$ durch 2 theilbar, so ist $\Delta = 4d$, $d \equiv 2, 3 \pmod{4}$. Wäre aber
\[x^2 - \Delta \equiv 0 \pmod{16},\]
so würde folgen
\[d \equiv \left(\frac{x}{2}\right)^2 \pmod{4},\]
während doch $\left(\dfrac{x}{2}\right)^2$ als Quadrat nicht mit 2 oder 3 congruent sein kann. Demnach ist $p$ in die beiden Primfactoren $\pi$ und $\pi'$ zerlegt.

Die beiden Factoren $\pi$ und $\pi'$ von $p$ können auch mit einander associirt sein. Dies tritt nur dann ein, wenn $\pi'$ und folglich auch $\pi - \pi'$ durch $\pi$ theilbar ist. Nun ist aber nach \Go{\Here-e-2-165-7}{(7)}
\[\pi - \pi' = (\Theta - \Theta')v,\]
und folglich muss
\[(\Theta - \Theta')^2 = \Delta\]
\NFolio{2}{607}durch $p$ theilbar sein, und dies ist auch die hinreichende Bedingung.

2. \emph{Es ist also $p$ nur dann mit dem Quadrat eines Primfunctionals associirt, wenn $p$ in der Grundzahl $\Delta$ aufgeht, in Uebereinstimmung mit dem allgemeinen Satze (\Go{\Here-s-2-158}{\S.\,158}).}

\WSec{2}{166}{Functionale im quadratischen Körper und quadratische Irrationalzahlen.}{Functionale im quadratischen Körper und quadratische Irrationalzahlen.}
Wir betrachten nun in unserem quadratischen Körper ein beliebiges ganzes Functional und bilden seine Basisform
\[\varphi = \alpha_1 t_1 + \alpha_2 t_2,\]
indem wir $\alpha_1, \alpha_2$ nach \Go{\Here-s-2-165}{\S.\,165} bestimmen:
\Weq{e-2-166-1}{1}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2} + a_{2,2}\Theta.}

Nach \Go{\Here-s-2-146}{\S.\,146} ist dann
\Weq{e-2-166-2}{2}{N_a(\varphi) = a_{1,1}a_{2,2}.}

Geben wir der Form $\varphi$ den Ausdruck
\Weq{}{3}{\varphi = a_{1,1}t_1 + (a_{1,2}+a_{2,2}\Theta)t_2,}
und bilden die Norm, so ergiebt sich
\Weq{}{4}{N(\varphi) = a_{1,1}^2 t_1^2 + [2a_{1,1}a_{1,2} + a_{1,1}a_{2,2}(\Theta+\Theta')]t_1 t_2 + t_2^2 N(\alpha_2)}
und der Theiler dieser Form ist also nach \Go{\Here-e-2-166-2}{(2)} gleich $a_{1,1}a_{2,2}$.

Wenn wir also
\Weq{e-2-166-5}{5}{\begin{aligned}
a_{1,1}^2 &= c\,a_{1,1}a_{2,2}\\
2a_{1,1}a_{1,2}+a_{1,1}a_{2,2}(\Theta+\Theta') &= b\,a_{1,1}a_{2,2}\\
N(\alpha_2) &= -a\,a_{1,1}a_{2,2}
\end{aligned}}
setzen, so sind $a, b, c$ ganze rationale Zahlen ohne gemeinschaftlichen Theiler, und der Quotient
\Weq{e-2-166-6}{6}{\frac{\alpha_2}{\alpha_1} = \omega}
ist eine Wurzel der quadratischen Gleichung
\Weq{e-2-166-7}{7}{c\omega^2 = a + b\omega.}
Wenn wir in den Ausdrücken \Go{\Here-e-2-166-1}{(1)} die Werthe von $a_{1,1}$ und $a_{1,}$\Sic{2x361} aus \Go{\Here-e-2-166-5}{(5)} substituiren, so folgt
\Weq{e-2-166-8}{8}{\begin{aligned}
2\alpha_2 &= a_{2,2}(b+\Theta-\Theta')\\
\alpha_1 &= c\,a_{2,2}.
\end{aligned}}

\NFolio{2}{608}Nun ist nach \Go{\Here-e-2-164-8}{\S.\,164, (8)} die Differenz $\Theta - \Theta'$ gleich der Quadratwurzel aus der Grundzahl von $\Omega$, so dass wir aus \Go{\Here-e-2-166-6}{(6)} und \Go{\Here-e-2-166-8}{(8)} erhalten:
\Weq{}{9}{\omega = \frac{b+\sqrt{\Delta}}{2c}, \quad \Delta = b^2 + 4ac,}
worin das Vorzeichen von $\sqrt{\Delta}$ durch die in \Go{\Here-e-2-164-6}{\S.\,164, (6)} gemachte Annahme über das Vorzeichen von $\sqrt{d}$ bestimmt ist.

Es ist also $\omega$ eine zur Discriminante $\Delta$ gehörige \emph{quadratische Irrationalzahl}, wie wir sie im \Go{\Here-s-1-122}{\S.\,122} des ersten Bandes betrachtet haben, und die Form $\varphi$ kann, wenn wir $a_{2,2}=e$ setzen, so ausgedrückt werden:
\Weq{e-2-166-10}{10}{\varphi = ec(t_1+\omega t_2).}

Hierin ist $c$ die kleinste positive ganze rationale Zahl, für die das Product $c\omega$ eine ganze Zahl wird, und jede andere ganze rationale Zahl $k$, durch die das Product $k\omega$ eine ganze Zahl wird, muss durch $c$ theilbar sein.

Man erkennt dies am einfachsten, wenn man $\omega$ nach \Go{\Here-s-2-164}{\S.\,164}, je nachdem $b$ gerade oder ungerade ist, in eine der beiden Formen setzt:
\Weq{e-2-166-11}{11}{\omega = \frac{1}{c}\left(\frac{b}{2}+\Theta\right), \quad \frac{1}{c}\left(\frac{b-1}{2}+\Theta\right),}
woraus, da $1, \Theta$ eine Basis von $\mathfrak{o}$ ist, das Gesagte hervorgeht.

Darauf gründet sich nun der Beweis, dass, wenn $\omega$ irgend eine zur Discriminante $\Delta$ gehörige quadratische Irrationalzahl bedeutet, $c$ die kleinste positive ganze rationale Zahl, die $c\omega$ zu einer ganzen Zahl macht, und $e$ eine beliebige positive ganze rationale Zahl, auch umgekehrt durch
\Weq{e-2-166-12}{12}{\varphi = ec(t_1+\omega t_2)}
immer eine Basisform dargestellt ist.

Dazu haben wir nur zu zeigen, dass
\[\alpha_1 = ec, \quad \alpha_2 = ec\omega\]
eine Basis des durch \Go{\Here-e-2-166-12}{(12)} definirten Functionals $\varphi$ ist.

Bilden wir zu diesem Zwecke zunächst die Norm von $\varphi$, so erhalten wir nach \Go{\Here-e-2-166-7}{(7)}
\Weq{e-2-166-13}{13}{N(\varphi) = e^2 c(ct_1^2 + bt_1t_2 - at_2^2),}
und folglich die absolute Norm
\Weq{e-2-166-14}{14}{N_a(\varphi) = e^2 c.}

\NFolio{2}{609}Ist nun
\Weq{e-2-166-15}{15}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2}+a_{2,2}\Theta}
eine Basis von $\varphi$, so ist andererseits (nach \Go{\Here-s-2-146}{\S.\,146})
\Weq{e-2-166-16}{16}{N_a(\varphi) = a_{1,1}a_{2,2},}
und $a_{1,1}$ ist die kleinste positive ganze rationale Zahl, die durch $\varphi$ theilbar ist.

Nun können wir andererseits zeigen, dass diese Zahl $= ec$ ist, woraus $ec = a_{1,1}$, und nach \Go{\Here-e-2-166-14}{(14)} und \Go{\Here-e-2-166-16}{(16)} $e = a_{2,2}$ folgt.

Wenn nämlich eine ganze rationale Zahl $m$ durch $\varphi$ theilbar sein soll, so muss, wenn $\omega'$ zu $\omega$ conjugirt ist, da
\[ct_1^2 + bt_1t_2 - at_2^2\]
ein Einheitsfunctional ist,
\[\frac{m(ct_1^2+bt_1t_2-at_2^2)}{\varphi} = \frac{m}{e}(t_1+\omega' t_2)\]
ein ganzes Functional sein. Folglich müssen
\[\frac{m}{e} \quad \text{und} \quad \frac{m}{e}\omega'\]
ganze Zahlen sein, woraus folgt, dass $m : e$ eine durch $c$ theilbare, also $m$ eine durch $ec$ theilbare ganze rationale Zahl ist. Da andererseits $ec$ durch $\varphi$ theilbar ist, so folgt, dass $ec$ die kleinste diesen Forderungen genügende Zahl ist. Ausserdem ergiebt sich noch, dass die ganze Zahl $ec\omega$ durch $\varphi$ theilbar ist. Denn $ec\omega$ ist in der Darstellung \Go{\Here-e-2-166-12}{(12)} ein Coëfficient der ganzen Function $\varphi$ und daher durch $\varphi$ theilbar (\Go{\Here-s-2-142}{\S.\,142}).

Drücken wir $\Theta$ in \Go{\Here-e-2-166-15}{(15)} durch $\omega$ aus, so ergiebt sich nach \Go{\Here-e-2-166-11}{(11)}
\[\begin{aligned}
\alpha_2 &= a_{1,2} - \frac{eb}{2} + ec\omega, \quad b \text{ gerade}\\
&= a_{1,2} - \frac{e(b-1)}{2} + ec\omega, \quad b \text{ ungerade,}
\end{aligned}\]
und es ist also
\[a_{1,2} \equiv \frac{eb}{2} \quad \text{oder} \quad \equiv \frac{e(b-1)}{2}\]
nach dem Modul $\varphi$, und folglich, da beide Seiten rational sind, auch nach dem Modul $a_{1,1}=ec$. Demnach kann $a_{1,2}$ dem Werthe $\frac{1}{2}eb$ oder $\frac{1}{2}e(b-1)$ gleich gesetzt werden, und wir erhalten $\alpha_2 = ec\omega$, was zu beweisen war.

Um das hierdurch Bewiesene übersichtlich zusammenzufassen, können wir folgende Sätze aussprechen:

\NFolio{2}{610}1. \emph{Ist $\Omega$ ein quadratischer Körper mit der Grundzahl $\Delta$, und $\varphi$ ein ganzes Functional in diesem Körper, so lässt sich eine zur Discriminante $\Delta$ gehörige quadratische Irrationalzahl}
\Weq{}{17}{\omega = \frac{b + \sqrt{\Delta}}{2c}}
\emph{und eine positive ganze rationale Zahl $e$ so bestimmen, dass}
\Weq{e-2-166-18}{18}{ec(t_1 + \omega t_2)}
\emph{eine Basisform von $\varphi$ wird. Umgekehrt ist, wenn $\omega$ eine beliebige zur Discriminante $\Delta$ gehörige quadratische Irrationalzahl ist, die Form \Go{\Here-e-2-166-18}{(18)} immer eine Basisform eines Functionals $\varphi$.}

\WSec{2}{167}{Aequivalente Functionale und äquivalente Zahlen.}{Aequivalente Functionale und äquivalente Zahlen.}
Wenn nun $\omega, \omega_1$ irgend zwei zu der Discriminante $\Delta$ gehörige quadratische Irrationalzahlen sind, so erhalten wir zwei Basisformen
\Weq{}{1}{\begin{aligned} \varphi &= ec(t_1+\omega t_2)\\ \varphi_1 &= e_1c_1(t_1+\omega_1 t_2). \end{aligned}}

Wenn nun die beiden Zahlen $\omega, \omega_1$ in dem Sinne äquivalent sind, wie wir diesen Begriff im \Go{\Here-s-1-120}{\S.\,120} des ersten Bandes festgesetzt haben, so ist
\Weq{e-2-167-2}{2}{\omega_1 = \frac{p\omega+q}{r\omega+s},}
worin $p,q,r,s$ ganze rationale Zahlen sind, die der Bedingung
\Weq{}{3}{ps - qr = \pm 1}
genügen. Machen wir dann die Substitution \Go{\Here-e-2-167-2}{(2)} in $\varphi_1$, so folgt
\[(r\omega+s)\varphi_1 = e_1c_1[st_1+qt_2+\omega(rt_1+pt_2)],\]
oder wenn wir
\Weq{e-2-167-4}{4}{u_1 = st_1+qt_2,\quad u_2 = rt_1+pt_2}
setzen,
\[(r\omega+s)\varphi_1 = e_1c_1(u_1+\omega u_2).\]

Nun ist $ec(u_1+\omega u_2)$ mit $\varphi$ associirt, weil \Go{\Here-e-2-167-4}{(4)} eine ganzzahlige
\NFolio{2}{611}lineare Substitution mit der Determinante $\pm 1$ ist (\Go{\Here-s-2-147}{\S.\,147}), und folglich sind die beiden Formen
\[(r\omega+s)\,ec\,\varphi_1,\quad e_1c_1\varphi\]
mit einander associirt, und dies hat zur Folge, dass die beiden Formen $\varphi,\varphi_1$ in dem in \Go{\Here-s-2-152}{\S.\,152} definirten Sinne äquivalent sind. Damit haben wir bewiesen:

2. \emph{Wenn die quadratischen Irrationalzahlen $\omega,\omega_1$ äquivalent sind, so sind auch die entsprechenden Functionale $\varphi,\varphi_1$ äquivalent.}

Es lässt sich aber auch der umgekehrte Satz beweisen:

3. \emph{Wenn die Functionale $\varphi,\varphi_1$ äquivalent sind, so sind auch die quadratischen Irrationalzahlen $\omega$ und $\omega_1$ äquivalent.}

Um diesen Beweis zu führen, bezeichnen wir mit $\psi$ ein Functional der Classe, die zu der Classe von $\varphi$ reciprok ist, so dass $\varphi\psi$ mit einer Zahl äquivalent ist. Dann können wir setzen:
\Weq{e-2-167-5}{5}{\varphi\psi = \varepsilon\xi,}
worin $\varepsilon$ eine Einheit, $\xi$ eine \emph{Zahl} in $\mathfrak{o}$ ist. Hierin können wir $\varphi$ und $\psi$ beide als Basisformen annehmen und demnach
\Weq{e-2-167-6}{6}{\varphi = ec(t_1+t_2\omega),\quad \psi = e'c'(t_1+t_2\eta)}
setzen, worin $e', c', \eta$ dieselbe Bedeutung für $\psi$ haben, wie $e,c,\omega$ für $\varphi$. Wir setzen zur Abkürzung [\Go{\Here-e-2-166-13}{\S.\,166, (13)}]\Sic{2x362}:
\Weq{e-2-167-7}{7}{N_a(\varphi) = e^2c = P,\quad N_a(\psi) = e'^2c' = Q.}

Wenn wir mit $\psi'$ die zu $\psi$ conjugirte Form bezeichnen, und für den Augenblick die Einheitsform
\[c't_1^2 + b't_1t_2 - a't_2^2 = \varepsilon_1\]
setzen, so folgt aus \Go{\Here-e-2-167-5}{(5)} durch Multiplication mit $\psi'$:
\[Q\varepsilon_1\varphi = \varepsilon\xi\psi',\]
und folglich
\Weq{}{8}{\frac{Q\varphi}{\xi} = \frac{\varepsilon}{\varepsilon_1}\psi' = \chi,}
worin $\chi$ und $\psi'$ associirt sind. Setzen wir
\Weq{e-2-167-9}{9}{\frac{Qec}{\xi} = \beta_1,\quad \frac{Qec\omega}{\xi} = \beta_2,}
\NFolio{2}{612}so wird
\[\chi = \frac{Q\varphi}{\xi} = \beta_1t_1+\beta_2t_2,\]
und folglich sind $\beta_1,\beta_2$ ganze durch $\psi'$ theilbare Zahlen.

Bilden wir aus \Go{\Here-e-2-167-9}{(9)} die Discriminante $\Delta(\beta_1,\beta_2)$, so erhalten wir
\Weq{}{10}{\Delta(\beta_1,\beta_2) = \begin{vmatrix}\beta_1, & \beta_2\\ \beta_1', & \beta_2'\end{vmatrix}^2 = \frac{e^4c^4Q^4}{(\xi\xi')^2}(\omega-\omega')^2.}

Aus \Go{\Here-e-2-167-5}{(5)} und \Go{\Here-e-2-167-7}{(7)} folgt aber
\[\xi\xi' = N(\xi) = PQ = e^2cQ,\]
und wenn wir noch $\omega-\omega' = \dfrac{\sqrt{\Delta}}{c}$ setzen, so findet sich
\Weq{}{11}{\Delta(\beta_1,\beta_2) = Q^2\Delta.}

Hieraus folgt aber nach dem Satze \Go{\Here-s-2-147}{\S.\,147}, 2., dass $\beta_1,\beta_2$ eine Basis von $\psi'$ ist.

Andererseits ist nach \Go{\Here-e-2-167-6}{(6)} auch $e'c', e'c'\eta'$ eine Basis von $\psi'$, und folglich lassen sich die ganzen rationalen Zahlen $p,q,r,s$ so bestimmen, dass
\Weq{e-2-167-12}{12}{\begin{aligned}
\beta_1 &= \frac{Qec}{\xi} = e'c'(r\eta'+s)\\
\beta_2 &= \frac{Qec}{\xi}\,\omega = e'c'(p\eta'+q),
\end{aligned}}
und zugleich
\Weq{}{13}{ps-qr = \pm 1.}

Aus \Go{\Here-e-2-167-12}{(12)} folgt aber durch Division:
\Weq{}{14}{\omega = \frac{p\eta'+q}{r\eta'+s},}
d.\,h. $\omega$ ist mit $\eta'$ äquivalent.

Ersetzen wir nun $\varphi$ durch die äquivalente Form $\varphi_1$, so besteht eine Gleichung wie \Go{\Here-e-2-167-5}{(5)}:
\[\varphi_1\psi = \varepsilon_1\xi_1,\]
worin $\psi$ ungeändert geblieben ist. Folglich ist auch $\omega_1$ mit $\eta$\Sic{2x363} äquivalent, und mithin sind $\omega$ und $\omega_1$ unter einander äquivalent.
Das ist aber die in unserem Satze 3. ausgesprochene Behauptung, die also hiermit erwiesen ist.

Hiernach entspricht also jeder Idealclasse des Körpers $\Omega$ eine Classe äquivalenter Zahlen $\omega$ und umgekehrt, und wir können daher noch den Satz hinzufügen:

\NFolio{2}{613}4. \emph{Die Anzahl der nicht äquivalenten Irrationalzahlen der Discriminante $\Delta$ ist gleich der Anzahl der Formenclassen des Körpers $\Omega$}\footnote{Nach der am Schlusse des \Go{\Here-s-1-128}{\S.\,128} des ersten Bandes gemachten Bemerkung über die Gauss'sche Theorie der quadratischen Formen stimmt die Classenzahl der quadratischen Formen nach der Gauss'schen Definition nicht immer überein mit der Anzahl der Idealclassen des Körpers $\Omega$. Um die Uebereinstimmung herzustellen, muss man in manchen Fällen die Idealclassen noch weiter in je zwei Classen theilen. Bei unserer Theorie der Aequivalenz der Zahlen $\omega$, wo die eigentliche nicht von der uneigentlichen Aequivalenz unterschieden wird, ist diese weitere Eintheilung nicht erforderlich. Vergl. Dirichlet-Dedekind, Zahlentheorie. 4. Auflage, S.~578, 584.}\emph{.}

\WSec{2}{168}{Composition der quadratischen Irrationalzahlen.}{Composition der quadratischen Irrationalzahlen.}
Wir haben im \Go{\Here-s-2-166}{\S.\,166} gesehen, dass zu jedem ganzen Functional $\varphi$ im Körper $\Omega$ eine gewisse quadratische Irrationalzahl $\omega$ von der Discriminante $\Delta$ gefunden werden kann.

Wir müssen aber jetzt noch untersuchen, inwiefern diese Zahl $\omega$ durch den Körper $\Omega$ und durch das Functional $\varphi$ bestimmt ist.

Nach \Go{\Here-e-2-166-1}{\S.\,166, (1)} ist die Basis von $\varphi$
\Weq{e-2-168-1}{1}{\alpha_1 = a_{1,1},\quad \alpha_2 = a_{1,2}+a_{2,2}\Theta}
dadurch definirt, dass $a_{1,1}$ die kleinste positive ganze rationale Zahl ist, die durch $\varphi$ theilbar ist, und $a_{2,2}$ ist dann durch
\Weq{}{2}{N_a(\varphi) = a_{1,1}a_{2,2}}
bestimmt, also sind die beiden Zahlen $a_{1,1},a_{2,2}$ durch $\varphi$ eindeutig bestimmt. Es fragt sich noch, inwiefern auch $a_{1,2}$ bestimmt ist. Die Zahl $a_{1,2}$ ist aber nach dem Modul $\varphi$ durch die Congruenz $a_{1,2}+a_{2,2}\Theta\equiv 0$ gegeben, und da $a_{1,2}$ auch eine ganze rationale Zahl sein muss, so ist $a_{1,2}$ bis auf ein Vielfaches von $a_{1,1}$ bestimmt. Dieses Vielfache von $a_{1,1}$ bleibt aber in der That willkürlich, da, wenn $\alpha_1,\alpha_2$ eine Basis von $\varphi$ ist, dasselbe für jedes ganze rationale $k$ auch von $\alpha_1,\alpha_2+k\alpha_1$ gilt.

Da nun $\alpha_2:\alpha_1=\omega$ die gesuchte quadratische Irrationalzahl ist, so erhalten wir den Satz:

\NFolio{2}{614}5. \emph{Zu jedem ganzen Functional des Körpers $\Omega$ gehört eine und nur eine Reihe von quadratischen Irrationalzahlen der Discriminante $\Delta$, und die Zahlen dieser Reihe unterscheiden sich um beliebige ganze rationale Zahlen und sind folglich unter einander äquivalent. Associirte Formen führen auf dieselbe Reihe.}

Wenn $\varphi_1$, $\varphi_2$ zwei ganze Functionale in $\Omega$ bedeuten, und
\[\varphi_1 \varphi_2 = \varphi_3\]
gesetzt wird, so können wir zu jeder dieser drei Formen eine quadratische Irrationalzahl $\omega_1$, $\omega_2$, $\omega_3$ bestimmen, und $\omega_3$ ist durch $\omega_1$, $\omega_2$ bis auf eine additive ganze rationale Zahl bestimmt. Man nennt dann $\omega_3$ aus $\omega_1$ und $\omega_2$ \emph{componirt} oder zusammengesetzt, und setzt in symbolischer Bezeichnung
\Weq{}{3}{\omega_1 \omega_2 = \omega_3.}

Ist $\psi_1$ äquivalent mit $\varphi_1$, $\psi_2$ mit $\varphi_2$, so ist nach \Go{\Here-s-2-152}{\S.\,152} auch $\psi_1 \psi_2 = \psi_3$ mit $\varphi_3$ äquivalent.

Wenn nun $\eta_1$, $\eta_2$, $\eta_3$ die durch den Satz 5. zu den Formen $\psi_1$, $\psi_2$, $\psi_3$ gehörigen Irrationalzahlen sind, so bilden nach 3., \Go{\Here-s-2-167}{\S.\,167} die Zahlen $\eta_1$, $\omega_1$; $\eta_2$, $\omega_2$; $\eta_3$, $\omega_3$ drei Paare äquivalenter Zahlen und wir können daher folgenden Satz aussprechen:

6. \emph{Ersetzt man in einer Composition von quadratischen Irrationalzahlen jedes Element durch eine äquivalente Zahl, so geht auch die componirte Zahl in eine äquivalente über.}

Dadurch sind die Classen der quadratischen Irrationalzahlen einer Discriminante $\Delta$ zu einer mit der Gruppe der Idealclassen isomorphen Abel'schen Gruppe verbunden.

Um die aus zwei gegebenen Zahlen componirte Zahl wirklich zu finden, hat man so zu verfahren.

Wir wollen die nach \Go{\Here-e-2-168-1}{(1)} gebildeten Basen der Formen $\varphi_1$, $\varphi_2$, $\varphi_3$ so bezeichnen:
\[\begin{array}{lll}
\varphi_1) & \alpha_1 = a_{1,1} & \alpha_2 = a_{1,2} + a_{2,2}\,\Theta \\
\varphi_2) & \beta_1 = b_{1,1} & \beta_2 = b_{1,2} + b_{2,2}\,\Theta \\
\varphi_3) & \gamma_1 = c_{1,1} & \gamma_2 = c_{1,2} + c_{2,2}\,\Theta,
\end{array}\]
so dass
\[\omega_1 = \frac{\alpha_2}{\alpha_1}, \quad \omega_2 = \frac{\beta_2}{\beta_1}, \quad \omega_3 = \frac{\gamma_2}{\gamma_1}\]
\NFolio{2}{615}wird. Es ist dann $c_{1,1}$ die kleinste positive ganze rationale Zahl, die durch $\varphi_1 \varphi_2$ theilbar ist, und diese muss jedenfalls ein Theiler von $a_{1,1} b_{1,1}$ sein. Hat man
\[a_{1,1} b_{1,1} = k\, c_{1,1},\]
wo $k$ eine positive ganze rationale Zahl ist, so ist, weil $N_a(\varphi_1)\, N_a(\varphi_2) = N_a(\varphi_3)$ sein muss,
\[k\, a_{2,2} b_{2,2} = c_{2,2}.\]

Die letzte Zahl $c_{1,2}$ ist dann aus der Congruenz
\Weq{e-2-168-4}{4}{c_{1,2} + c_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1 \varphi_2}}
zu bestimmen.

Wenn es nur darauf ankommt, einen Repräsentanten der zusammengesetzten Classe zu finden, so verfährt man am einfachsten so.

Ist $\varphi_1$ beliebig angenommen, so kann man (nach \Go{\Here-s-2-152}{\S.\,152}, 6.) $\varphi_2$ in seiner Classe so wählen, dass es relativ prim zu $a_{1,1}$ wird. Dann ist auch $\varphi_1$ relativ prim zu $\varphi_2$ und $b_{1,1}$ relativ prim zu $a_{1,1}$.

Denn haben $a_{1,1}$ und $b_{1,1}$ einen grössten gemeinschaftlichen Theiler $d$, so ist dieser auch relativ prim zu $\varphi_2$, und also ist $b_{1,1} : d$ durch $\varphi_2$ theilbar; dies aber widerspricht, wenn $d > 1$ ist, der Definition von $b_{1,1}$. Ebenso folgt auch umgekehrt, dass, wenn $a_{1,1}$ und $b_{1,1}$ relativ prim sind, $\varphi_2$ zu $a_{1,1}$ relativ prim ist. Denn wenn keiner der rationalen Primfactoren von $b_{1,1}$ in $a_{1,1}$ aufgeht, so kann auch keiner der in $\varphi_2$ aufgehenden Primfactoren in $a_{1,1}$ aufgehen.

In diesem Falle ist nun:
\Weq{}{5}{a_{1,1} b_{1,1} = c_{1,1}, \quad a_{2,2} b_{2,2} = c_{2,2}.}

Die Congruenz \Go{\Here-e-2-168-4}{(4)} wird dann
\Weq{e-2-168-6}{6}{c_{1,2} + a_{2,2} b_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1 \varphi_2},}
und da
\[a_{1,2} + a_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1}, \quad b_{1,2} + b_{2,2}\,\Theta \equiv 0 \pmod{\varphi_2}\]
ist, so zerfällt \Go{\Here-e-2-168-6}{(6)} in die beiden Congruenzen:
\[\begin{aligned}
c_{1,2} &\equiv b_{2,2} a_{1,2} \pmod{\varphi_1} \\
&\equiv a_{2,2} b_{1,2} \pmod{\varphi_2}.
\end{aligned}\]

Diese Congruenzen sind aber nach \Go{\Here-s-2-138}{\S.\,138}, 13. gleichwerthig mit den gewöhnlichen Zahlencongruenzen
\Weq{}{7}{\begin{aligned}
c_{1,2} &\equiv b_{2,2} a_{1,2} \pmod{a_{1,1}} \\
&\equiv a_{2,2} b_{1,2} \pmod{b_{1,1}},
\end{aligned}}
wodurch $c_{1,2}$ nach dem Modul $c_{1,1}$ bestimmt ist.

\NFolio{2}{616}Es bleibt nur noch übrig, zu zeigen, wie man $\varphi_2$ der hier gestellten Forderung gemäss bestimmen kann. Da zwei Formen, die sich nur durch einen Zahlenfactor von einander unterscheiden, äquivalent sind, so ist $\varphi_2$ äquivalent mit
\[c_2\, (t_1 + \omega_2 t_2),\]
[\Go{\Here-e-2-166-10}{\S.\,166, (10)}] und nehmen wir diese Form für $\varphi_2$, so ist $b_{1,1} = c_2$. Die Zahl $\omega_2$ kann man aber unter den mit ihr äquivalenten immer so wählen, dass $c_2$ zu $a_{1,1}$ relativ prim wird, und dann ist auch $a_{1,1}$ zu $\varphi_2$ relativ prim.

Ersetzt man nämlich $\omega_2$ durch
\[\frac{p\, \omega_2 + q}{r\, \omega_2 + s}, \quad p s - q r = \pm 1,\]
so geht $c_2$ nach Bd.~I, \Go{\Here-e-1-122-13}{\S.\,122, (13)} in
\[c_2' = -a_2 r^2 + b_2 r s + c_2 s^2\]
über, und nun kann man über die ganzen rationalen Zahlen $r, s$ so verfügen, dass sie unter einander theilerfremd sind und dass $c_2'$ durch irgend welche gegebene Primzahlen nicht theilbar ist.

Denn ist $n$ eine solche Primzahl, so nehme man, wenn $n$ in $a_2$ und $c_2$, also nicht in $b_2$ aufgeht, $r$ und $s$ durch $n$ untheilbar, wenn $n$ in $a_2$ nicht aufgeht, $s$ durch $n$ theilbar und $r$ durch $n$ untheilbar, und wenn $n$ in $c_2$ nicht aufgeht, $r$ durch $n$ theilbar, $s$ durch $n$ untheilbar. (Sind $a_2$ und $c_2$ beide nicht durch $n$ theilbar, so hat man zwischen den beiden letzteren Annahmen die Wahl.) Diese Forderungen sind für verschiedene beliebig gegebene Primzahlen $n$ mit einander verträglich, und dann lässt sich $p, q$ aus der Bedingung $p s - q r = \pm 1$ bestimmen.

Diese Gesetze der Composition der quadratischen Irrationalzahlen haben wir hier nur unter der Voraussetzung abgeleitet, dass die Discriminante zugleich die Grundzahl eines quadratischen Körpers ist, d.\,h. dass $\Delta$ Stammdiscriminante ist. Dieselben Gesetze gelten aber auch, mit geringen Modificationen, allgemein\footnote{Gauss, Disquisitiones arithm., Art.~234 ff. Dirichlet-Dedekind, Zahlentheorie. 4. Auflage, \S.\,187.}.

\UnitStart{c-2-21}{2}{Abschnitt 21. Kreistheilungskörper.}{Band II, Abschnitt 21}
\NextFolio{2}{617}\ChapterHead{Einundzwanzigster Abschnitt.}{Kreistheilungskörper.}
\WSec{2}{169}{Zerlegung der Primzahl $q$ in Primfactoren im Kreistheilungskörper $\Omega_{q^{\varkappa}}$.}{Zerlegung der Primzahl q in Primfactoren im Kreistheilungskörper Ωqκ.}
Wir machen eine zweite Anwendung der allgemeinen Theorie der algebraischen Zahlen auf die Kreistheilungskörper, und gewinnen dadurch das Mittel, die Theorie der Abel'schen Zahlkörper überhaupt zu einem schönen Abschlusse zu bringen.

Die Betrachtungen, die wir zunächst anzustellen haben, lassen sich mit kleinen Modificationen auf jeden vollen Kreistheilungskörper (\Go{\Here-s-2-18}{\S.\,18}) anwenden. Der Einfachheit halber beschränken wir uns hier aber auf den Fall, dass der Grad der Einheitswurzel eine Primzahlpotenz ist, der für die beabsichtigte Anwendung ausreicht.

Es sei $q$ eine natürliche Primzahl (mit Einschluss von 2) und
\Weq{}{1}{m = q^{\varkappa}}
eine Potenz von $q$, deren positiver Exponent $\varkappa$ für $q=2$ grösser als 1 vorausgesetzt wird.

Es sei ferner $r$ eine primitive $m^{\text{te}}$ Einheitswurzel und $\Omega_m$ der volle Kreistheilungskörper für den Exponenten $m$, dessen Grad
\Weq{}{2}{\mu = \varphi(m) = q^{\varkappa-1}(q-1)}
ist (Bd.~I, \Go{\Here-s-1-134}{\S.\,134}).

Wir bezeichnen durchweg mit $n$ die $\mu$ Zahlen eines vollen Restsystems für den Modul $m$ mit Ausschluss der durch $q$ theilbaren Zahlen, und es sind dann die $\mu$ Zahlen $r^n$ die Wurzeln der irreduciblen Gleichung $\mu^{\text{ten}}$ Grades $f(x)=0$, worin
\Weq{e-2-169-3}{3}{f(x) = \dfrac{x^m-1}{x^{\frac{m}{q}}-1} = x^{q^{\varkappa-1}(q-1)} + x^{q^{\varkappa-1}(q-2)} + \cdots + 1}
\NFolio{2}{618}zu setzen ist. $r$ ist daher eine \emph{ganze Zahl} in $\Omega_m$, und ihre Norm ist $=+1$; folglich ist $r$ eine Einheit.

$\Omega_m$ ist ein Normalkörper, der durch die $\mu$ Substitutionen
\[s_n = (r, r^n)\]
in sich selber übergeht.

Diese $\mu$ Substitutionen $s_n$ bilden eine Abel'sche Gruppe $\mathfrak{N}$, welche die Galois'sche Gruppe des Körpers $\Omega_m$ ist. Sie ist isomorph mit der gleichfalls durch $\mathfrak{N}$ zu bezeichnenden Gruppe der nach dem Modul $m$ genommenen Zahlclassen $n$ (\Go{\Here-s-2-16}{\S.\,16}).

Die Function $f(x)$ lässt sich in die $\mu$ Factoren $x - r^n$ zerlegen, und wir setzen daher
\Weq{}{4}{f(x) = \prod\limits^{n} (x - r^n).}

Setzen wir darin $x=1$, und beachten, dass [nach \Go{\Here-e-2-169-3}{(3)}] $f(1) = q$ ist, so folgt
\Weq{e-2-169-5}{5}{q = \prod\limits^{n} (1 - r^n).}

Die Zahlen
\Weq{e-2-169-6}{6}{\sigma_n = 1 - r^n, \quad \sigma = 1 - r}
sind aber ganze Zahlen des Körpers $\Omega_m$, und die Formel \Go{\Here-e-2-169-5}{(5)} zeigt zunächst, \emph{dass $q$ im Körper $\Omega_m$ in $\mu$ Factoren $\sigma_n$ zerlegbar ist.}

Wir beweisen zunächst, dass die $\mu$ Zahlen $\sigma_n$ mit einander associirt sind. Bedeuten $n, n'$ zwei durch $q$ nicht theilbare Zahlen, so können wir eine natürliche Zahl $a$ so bestimmen, dass
\[n' \equiv a n \pmod{m}\]
wird. Dann ist aber
\[\frac{\sigma_{n'}}{\sigma_n} = \frac{1 - r^{an}}{1 - r^n} = 1 + r^n + r^{2n} + \cdots + r^{(a-1)n}\]
eine ganze Zahl, also $\sigma_{n'}$ durch $\sigma_n$ theilbar. Da hierin $n$ mit $n'$ vertauscht werden kann, so ist auch $\sigma_n$ durch $\sigma_{n'}$ theilbar, also sind beide Zahlen associirt (\Go{\Here-s-2-138}{\S.\,138}). Wenn daher $\varepsilon$ eine Einheit bedeutet, so ist nach \Go{\Here-e-2-169-5}{(5)}:
\Weq{e-2-169-7}{7}{q = \varepsilon \sigma^{\mu}, \quad N(\sigma) = q.}

Es ist also die natürliche Primzahl $q$ associirt mit der $\mu^{\text{ten}}$ Potenz einer ganzen Zahl $\sigma$ im Körper $\Omega_m$. Diese Zahl $\sigma$ ist aber auch im Körper $\Omega_m$ noch Primzahl, und zwar vom ersten Grade. Denn hat $\sigma$ irgend einen Theiler $\sigma'$, so muss die Norm von $\sigma'$ ein Theiler der Norm von $\sigma$ sein, also, wenn $\sigma'$ keine
\NFolio{2}{619}Einheit ist, so ist $N(\sigma') = q$. Folglich ist die Norm von $\sigma : \sigma'$ gleich 1, d.\,h. $\sigma : \sigma'$ ist eine Einheit und $\sigma$ mit $\sigma'$ associirt. Wir haben also den ersten Satz:

I. \emph{Die natürliche Primzahl $q$ ist in dem vollen Kreistheilungskörper $\Omega_m$ mit der $\mu^{\text{ten}}$ Potenz eines Primfactors ersten Grades associirt.}

Wenn wir mit $m_1$ einen Theiler von $m$ bezeichnen, kleiner als $m$ und grösser als 1, und
\Weq{}{8}{m = m_1 m_2}
setzen, so dass $m_1$ und $m_2$ selbst Potenzen von $q$ sind, so ergiebt sich die Zerlegung:
\[x^{m_1} - 1 = (x-1)(xr^{m_2}-1)(xr^{2m_2}-1)\ldots(xr^{(m_1-1)m_2}-1),
\Sic{2x364}\]
und wenn wir darin $x = r$ setzen, nach \Go{\Here-e-2-169-6}{(6)}:
\Weq{e-2-169-9}{9}{r^{m_1} - 1 = (-1)^{m_1}\prod\limits_{0,\,m_1-1}^{s}\sigma_{1+sm_2},\Sic{2x365}}
und daraus, da $\mu$ immer gerade ist,
\Weq{e-2-169-10}{10}{N(r^{m_1}-1) = q^{m_1}.}

Hiernach lässt sich leicht die Discriminante $\Delta$ der Gleichung \Go{\Here-e-2-169-3}{(3)} bilden, die nach Bd.~I, \Go{\Here-s-1-47}{\S.\,47} den Ausdruck hat:
\[\Delta = (-1)^{\frac{\mu(\mu-1)}{2}} N f'(r).\]

Es ist nämlich nach \Go{\Here-e-2-169-3}{(3)}:
\[f'(r) = \dfrac{m\,r^{m-1}}{r^{\frac{m}{q}} - 1},\]
also, da die Norm von $r$ gleich 1 ist:
\[N f'(r) = \dfrac{m^{\mu}}{q^{\frac{m}{q}}},\]
und folglich (da $\mu$ immer gerade ist):
\Weq{}{11}{\Delta = (-1)^{\frac{\mu}{2}} q^{q^{\varkappa-1}[\varkappa(q-1)-1]}.}

Die Discriminante $\Delta$ ist also, vom Vorzeichen abgesehen, eine Potenz von $q$.

\NextFolio{2}{620}\WSec{2}{170}{Minimalbasis des Körpers $\Omega_m$.}{Minimalbasis des Körpers Ωm.}
Die Sätze, die im vorigen Paragraphen bewiesen sind, führen uns zu dem folgenden Theorem:

II. \emph{Die Zahlen}
\Weq{e-2-170-1}{1}{1, r, r^2, \ldots, r^{\mu-1}}
\emph{bilden eine Basis des Systemes $\mathfrak{o}$ der ganzen Zahlen in $\Omega_m$.}

Um dies zu zeigen, genügt nach \Go{\Here-s-2-145}{\S.\,145} der Nachweis, dass die ganze Zahl in $\Omega_m$
\Weq{e-2-170-2}{2}{\omega = x_0 + x_1 r + x_2 r^2 + \cdots + x_{\mu-1} r^{\mu-1},}
worin $x_0, x_1, \ldots, x_{\mu-1}$ ganze rationale Zahlen sind, nur dann durch eine rationale Primzahl $p$ theilbar sein kann, wenn die Zahlen $x_0, x_1, \ldots, x_{\mu-1}$ alle durch $p$ theilbar sind.

Nehmen wir also an, es sei $\omega$ durch $p$ theilbar; dann sind auch alle Zahlen $\omega_n$, die aus $\omega$ durch eine der $\mu$ Substitutionen $(r, r^n)$ entstehen, durch $p$ theilbar, und wir erhalten also aus \Go{\Here-e-2-170-2}{(2)} ein System von $\mu$ Gleichungen, die in Bezug auf die $x_i$ linear sind:
\Weq{e-2-170-3}{3}{\omega_n = x_0 + x_1 r^n + x_2 r^{2n} + \cdots + x_{\mu-1} r^{(\mu-1)n}.}

Die Determinante dieses Systemes, d.\,h. die aus den $\mu$ Reihen
\[1, r^n, r^{2n}, \ldots, r^{(\mu-1)n}\]
gebildete Determinante ist aber nach Bd.~I, \Go{\Here-s-1-46}{\S.\,46} gleich der Quadratwurzel $\sqrt{\Delta}$, und wenn wir also das System der Gleichungen \Go{\Here-e-2-170-3}{(3)} auflösen, so folgt, dass die sämmtlichen rationalen Zahlen $\Delta x_i$ durch $p$ theilbar sein müssen.

Ist nun $p$ nicht $=q$, so ist $\Delta$ nicht durch $p$ theilbar, und sämmtliche $x_i$ müssen durch $p$ theilbar sein.

Ist aber $p = q$, so setzen wir
\[f(t) = x_0 + x_1 t + x_2 t^2 + \cdots + x_{\mu-1} t^{\mu-1},\]
so dass $\omega_n = f(r^n)$ wird, und setzen darin $r = 1 - \sigma$ [\Go{\Here-e-2-169-6}{\S.\,169, (6)}]. Dann ist nach der Taylor'schen Entwickelung:
\Weq{e-2-170-4}{4}{\begin{aligned}
\omega &= f(1-\sigma) = f(1) - \sigma f'(1) + \dfrac{\sigma^2}{1\cdot 2} f''(1) - \cdots\\
&\qquad - \dfrac{\sigma^{\mu-1}}{\Pi(\mu-1)} f^{(\mu-1)}(1);
\end{aligned}}
\NFolio{2}{621}und hierin sind die Coëfficienten
\[f(1), f'(1), \tfrac12 f''(1), \cdots, \dfrac{1}{\Pi(\mu-1)} f^{(\mu-1)}(1)\]
ganze rationale Zahlen, nämlich
\Weq{e-2-170-5}{5}{\begin{aligned}
\dfrac{1}{\Pi(\mu-1)} f^{(\mu-1)}(1) &= x_{\mu-1} \\[6pt]
\dfrac{1}{\Pi(\mu-2)} f^{(\mu-2)}(1) &= x_{\mu-2}+(\mu-1)x_{\mu-1} \\[6pt]
\dfrac{1}{\Pi(\mu-3)} f^{(\mu-3)}(1) &= x_{\mu-3}+(\mu-2)x_{\mu-2}+\dfrac{(\mu-1)(\mu-2)}{1\cdot 2}x_{\mu-1}\\[6pt]
\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\[6pt]
f(1) &= x_0+x_1+\cdots\cdots\cdots\cdots+x_{\mu-1}.
\end{aligned}}

Da nun $\omega$ durch $q$ und folglich durch $\sigma^\mu$ theilbar ist, so
muss $f(1)$ nach \Go{\Here-e-2-170-4}{(4)} durch $q$ theilbar sein. Da aber $\mu>1$ und
folglich $q:\sigma$ noch durch $\sigma$ theilbar ist, so folgt, dass auch
\[f'(1) - \dfrac{\sigma}{1\cdot 2} f''(1) \ldots\]
durch $\sigma$, folglich $f'(1)$ durch $q$ theilbar ist, und wenn man so
weiter schliesst, ergiebt sich, dass die sämmtlichen rationalen
Zahlen \Go{\Here-e-2-170-5}{(5)} durch $q$ theilbar sind, und folglich sind auch die
$x_{\mu-1}, x_{\mu-2}, \ldots, x_0$ durch $q$ theilbar. Damit ist der Satz II. vollständig bewiesen.

Anstatt der Reihe \Go{\Here-e-2-170-1}{(1)} kann man auch eine beliebige Reihe von
$\mu$ auf einander folgenden Potenzen von $r$ als Basis von $\mathfrak{o}$ nehmen:
\Weq{}{6}{r^a, r^{a+1}, r^{a+2}, \ldots, r^{a+\mu-1},}
die sich ergiebt, wenn man alle Glieder der Reihe \Go{\Here-e-2-170-1}{(1)} mit $r^a$
multiplicirt.

Die Richtigkeit dieser Bemerkung ergiebt sich daraus, dass
die $r^{\pm a}$ ganze Zahlen sind, und dass also $\omega$ und $r^a\omega$ stets gleichzeitig ganze oder gebrochene Zahlen sind.

Beispielsweise bilden die Zahlen
\Weq{e-2-170-7}{7}{r^{-\frac12\mu+1}, r^{-\frac12\mu+2}, \ldots, r^{-1}, 1, r, r^2, \ldots, r^{\frac12\mu}}
eine Basis von $\mathfrak{o}$.

Damit ist auch die Grundzahl $\Delta$ des Körpers $\Omega_m$ bestimmt.
Sie ist nach der allgemeinen Definition (\Go{\Here-s-2-145}{\S.\,145}) gleich der Discirminante\Sic{2x366}
\[\Delta(1, r, r^2, \ldots, r^{\mu-1}),\]
d.\,h. gleich der in \Go{\Here-s-2-169}{\S.\,169} bestimmten Discriminante der Kreistheilungsgleichung.

\NextFolio{2}{622}\WSec{2}{171}{Die Primideale im Körper $\Omega_m$.}{Die Primideale im Körper Ωm.}
Wir haben im \Go{\Here-s-2-164}{\S.\,164}\Sic{2x367} gesehen, dass die natürliche Primzahl $q$
die $\mu^{\text{te}}$ Potenz einer Primzahl $\sigma$ im Körper $\Omega_m$ ist.

Um alle Primideale, die im Körper $\Omega_m$ existiren, zu ermitteln, sind also noch sämmtliche von $q$ verschiedene natürliche
Primzahlen $p$ in Primfactoren zu zerlegen, und es sind darunter
die nicht associirten auszusuchen.

Die Grundlage für diese Untersuchung bilden die Sätze des
\Go{\Here-s-2-162}{\S.\,162}, wenn der dort mit $R$ bezeichnete Körper durch den
Körper der rationalen Zahlen ersetzt wird.

Jede Zahl $\omega$ des Körpers $\Omega_m$ geht durch eine der $\mu$ Substitutionen
\[s_n = (r, r^n)\]
in eine bestimmte andere Zahl $\omega_n$ über, die gleichfalls in $\Omega_m$
enthalten ist. Ist
\Weq{}{1}{\omega = \omega_1 = a_0 + a_1 r + a_2 r^2 + \cdots + a_{\mu-1} r^{\mu-1},}
so ist
\Weq{e-2-171-2}{2}{\omega_n = a_0 + a_1 r^n + a_2 r^{2n} + \cdots + a_{\mu-1} r^{(\mu-1)n}.}

Wenn eine dieser Zahlen $\omega_n$ eine ganze Zahl ist, wie wir
jetzt annehmen wollen, so sind es auch alle anderen, und dies
tritt immer dann und nur dann ein, wenn die rationalen Zahlen
$a_0, a_1, \ldots, a_{\mu-1}$ ganz sind.

Sind $h, k$ irgend zwei Exponenten, so ist
\[r^h - r^k = r^k(r^{h-k} - 1),\]
und dies ist nach \Go{\Here-e-2-169-9}{\S.\,169, (9)} mit einer Potenz von $\sigma$ associirt,
also, wenn $\mathfrak{p}$ ein in $p$ aufgehendes Primideal bedeutet, durch $\mathfrak{p}$
nicht theilbar, ausser wenn $h \equiv k \pmod{m}$ ist. Daraus ergiebt
sich, dass zwei Zahlen $\omega_h, \omega_k$, nur dann nach dem Modul $\mathfrak{p}$ congruent sein können, wenn $h \equiv k \pmod{m}$ ist, und dass also die
Gruppe $X$ des \Go{\Here-s-2-162}{\S.\,162}, die der Bedingung
\[\omega\,|\,\chi \equiv \omega \pmod{\mathfrak{p}}\]
genügt, nur die \emph{identische Substitution} enthält. Daraus folgt
aber, dass $g = 1$, d.\,h. \emph{dass $p$ nicht durch das Quadrat
eines Primideales theilbar ist}.

\NFolio{2}{623}Bilden wir aus \Go{\Here-e-2-171-2}{(2)} die $p^{\text{te}}$ Potenz von $\omega$, und beachten den Fermat'schen Lehrsatz für rationale Zahlen $[a_0^p \equiv a_0 \pmod{p}]$,
so ergiebt sich
\[\omega^p \equiv a_0 + a_1 r^p + a_2 r^{2p} + \cdots + a_{\mu-1} r^{(\mu-1)p} \pmod{p},\]
oder nach \Go{\Here-e-2-171-2}{(2)}
\Weq{e-2-171-3}{3}{\omega^p \equiv \omega_p \pmod{p}.}

Dadurch ist die Gruppe $\Psi$ bestimmt, zu der das Ideal $\mathfrak{p}$
gehört. Es ist nämlich nach \Go{\Here-e-2-171-3}{(3)} auch
\[\omega^p \equiv \omega_p \pmod{\mathfrak{p}},\]
daher ist $\psi_0 = (r, r^p)$ und die Gruppe $\Psi$ besteht nach \Go{\Here-e-2-162-13}{\S.\,162, (13)}
aus den Potenzen dieser Substitution, soweit sie von einander
verschieden sind.

Ist daher $f$ der kleinste positive Exponent, für den
\Weq{}{4}{p^f \equiv 1 \pmod{m}}
ist, d.\,h. gehört $p$ zu dem Exponenten $f$ für den Modul $m$, so ist
\Weq{}{5}{\Psi = (r,r), (r,r^p), (r,r^{p^2}), \ldots (r,r^{p^{f-1}})}
und ist vom $f^{\text{ten}}$ Grade. Demnach ist auch $\mathfrak{p}$ ein Primideal
$f^{\text{ten}}$ Grades und
\Weq{}{6}{N(\mathfrak{p}) = p^f.}

Die Anzahl $e$ der von einander verschiedenen conjugirten
Primfactoren von $f$\Sic{2x368} ist $\mu : f$, und wir haben also den Satz:

III. \emph{Ist $p$ eine von $q$ verschiedene Primzahl, die für den Modul $m$ zum Exponenten $f$ gehört, ist ferner $\mu = \varphi(m) = ef$, so zerfällt $p$ in $\Omega_m$ in $e$ von einander verschiedene conjugirte Primfactoren $f^{\text{ten}}$ Grades.}

\WSec{2}{172}{Die conjugirten Primideale.}{Die conjugirten Primideale.}
Wir müssen noch etwas genauer auf die Bildung der conjugirten Primfactoren $\mathfrak{p}_n$ einer von $q$ verschiedenen Primzahl $p$
eingehen, die nach dem zuletzt bewiesenen Satze in $\Omega_m$ in $e$
von einander verschiedene Primfactoren zerfällt, wenn
\Weq{e-2-172-1}{1}{\varphi(m) = ef}
ist, und $f$ der kleinste positive Exponent, für den
\Weq{e-2-172-2}{2}{p^f \equiv 1 \pmod{m}.}

\NFolio{2}{624}Die Gruppe $\Psi$ ist isomorph mit einer in $\mathfrak{N}$ (\Go{\Here-s-2-169}{\S.\,169}) enthaltenen Gruppe nach dem Modul $m$ genommener ganzer
rationaler Zahlen, die wir mit $\mathfrak{A}$ bezeichnen, die aus allen, einer
Congruenz
\Weq{}{3}{a \equiv p^h \pmod{m}}
genügenden Zahlen $a$ besteht, und die wir daher symbolisch durch
\Weq{}{4}{\mathfrak{A} \equiv p^h \pmod{m}}
darstellen können, wenn $h$ einen beliebigen ganzzahligen Exponenten bedeutet (vergl. \Go{\Here-s-2-18}{\S.\,18}).

Wir können also, wenn wir die Zahlen $\xi_1, \xi_2, \ldots, \xi_e$ aus $\mathfrak{N}$
passend auswählen:
\Weq{e-2-172-5}{5}{\mathfrak{N} = \mathfrak{A}\xi_1 + \mathfrak{A}\xi_2 + \mathfrak{A}\xi_3 + \cdots + \mathfrak{A}\xi\Sic{2x369}}
setzen, und jeder dieser Nebengruppen entspricht eines der conjugirten Functionale $\mathfrak{p}_{\xi_1},\Br  \mathfrak{p}_{\xi_2},\Br  \ldots,\Br  \mathfrak{p}_{\xi_e}$, die alle von einander verschieden sind und deren Product mit $p$ associirt ist.

Wir setzen also
\Weq{}{6}{p = \mathfrak{p}_{\xi_1} \mathfrak{p}_{\xi_2} \ldots \mathfrak{p}_{\xi_e}.}

Um aber das Zahlensystem
\Weq{}{7}{\xi_1, \xi_2, \ldots, \xi_e,}
auf das es hauptsächlich ankommt, genauer zu charakterisiren,
bemerken wir, dass wir dazu jedes System von $e$ Zahlen der
Gruppe $\mathfrak{N}$ nehmen können, wenn nur keine zwei unter ihnen,
$\xi, \xi'$, eine Congruenz
\[\xi'\xi^{-1} \equiv p^h \pmod{m}\]
erfüllen.

Um ein solches Zahlensystem zu finden, ist es gut, den Fall
eines ungeraden $m$ von dem anderen zu trennen, in dem $m$ eine
Potenz von 2 ist.

1. Ist zunächst $m = q^{\varkappa}$ ungerade, so nehmen wir eine
primitive Wurzel $g$ von $m$ (\Go{\Here-s-2-14}{\S.\,14}) und setzen
\Weq{e-2-172-8}{8}{p \equiv g^{\gamma} \pmod{m}.}

Denn $f$ ist [nach \Go{\Here-e-2-172-1}{(1)}, \Go{\Here-e-2-172-2}{(2)}] die kleinste positive Zahl, die der
Bedingung
\[\gamma f \equiv 0 \pmod{\mu}\]
genügt, und folglich ist $e$ der grösste gemeinschaftliche Theiler
von $\mu$ und $\gamma$, und irgend eine Zahl $n \equiv g^{\lambda}$ ist nur dann mit
\NFolio{2}{625}einer Potenz von $p$ congruent, wenn $\lambda$ durch $e$ theilbar ist. Denn nur dann kann die Congruenz
\[\lambda \equiv \gamma x \pmod{\mu}\]
befriedigt werden. Setzen wir
\[\gamma = e \nu,\]
so ist $\nu$ relativ prim zu $f$. Daraus folgt, dass die Reihe der Zahlen
\Weq{e-2-172-9}{9}{1, g, g^2, \ldots, g^{e-1}}
für die $\xi$ genommen werden kann. Denn sind $h, h'$ zwei verschiedene Zahlen der Reihe $0, 1, 2, \ldots, e-1$, so ist $h'-h$ niemals durch $e$ theilbar, und folglich
\[\xi' \xi^{-1} = g^{h'-h}\]
niemals mit einer Potenz von $p$ congruent.

Wir wollen ferner noch die beiden Fälle unterscheiden, dass $p-1$ durch $q$ theilbar ist oder nicht.

a) Ist $p \equiv 1 \pmod{q}$, so ist $\gamma \equiv 0 \pmod{q-1}$, und folglich $e$ theilbar durch $q-1$. Wir können daher
\[e = \varphi(q^{\varkappa_1}) = q^{\varkappa_1 - 1}(q-1)\]
setzen, worin $0 < \varkappa_1 \leqq \varkappa$ ist.

Wenn $\varkappa_1 = \varkappa$, also $e = \varphi(m)$, $f=1$, und daher $p-1$ durch $m$ theilbar ist, so durchläuft $\xi$ die ganze Gruppe $\mathfrak{N}$, und alle Primfunctionale $\mathfrak{p}_n$ sind von einander verschieden.

Ist $\varkappa_1 < \varkappa$, so ist $\nu$ durch $q$ nicht theilbar, weil sonst $e$ nicht der grösste gemeinschaftliche Theiler von $\mu$ und $\gamma$ wäre, und
\[p - 1 \equiv g^{\nu\varphi(q^{\varkappa_1})} - 1 \pmod{m}\]
ist durch $q^{\varkappa_1}$ theilbar, aber durch keine höhere Potenz von $q$. Setzen wir also $q^{\varkappa_1} = m_1$ und
\Weq{}{10}{m = m_1 m_2,}
so ist $m_1$ der \emph{grösste gemeinschaftliche Theiler von $p-1$ und $m$}. Die Primzahl $p$ zerfällt im Körper $\Omega_m$ in $\varphi(m_1)$ verschiedene Primfactoren. In ebenso viele Primfactoren zerfällt aber $p$ auch im Körper $\Omega_{m_1}$, der ein Theiler des Körpers $\Omega_m$ ist und aus allen rationalen Functionen der $m_1{}^{\text{ten}}$ Einheitswurzel $r_1 = r^{m_2}$ besteht. Daraus folgt, dass die Primfactoren von $p$ in $\Omega_{m_1}$ auch im Körper $\Omega_m$ nicht weiter zerlegbar sind, und dass wir daher die Primfactoren $p$ in\Sic{2x370} $\Omega_m$ als Functionale des Körpers $\Omega_{m_1}$ darstellen können.

Es durchläuft $\xi$ ein volles System durch $q$ nicht theilbarer Reste nach dem Modul $m_1$, und die $\mathfrak{p}_\xi$ sind Ideale in $\Omega_{m_1}$.

\NFolio{2}{626}b) Ist umgekehrt $\gamma$ durch $q-1$ theilbar, so folgt aus \Go{\Here-e-2-172-8}{(8)}, dass $p-1$ durch $q$ theilbar ist. Nehmen wir also $p-1$ nicht durch $q$ theilbar an, so ist auch $e$ nicht durch $q-1$ theilbar, und $\xi$ durchläuft die Reihe der Zahlen \Go{\Here-e-2-172-9}{(9)}.

Bilden wir die Summe dieser Zahlen $\xi$, so folgt:
\[(g-1) \sum \xi \equiv g^e - 1 \pmod{m},\]
und diese Zahl ist durch $q$ theilbar oder nicht theilbar, je nachdem $e$ durch $q-1$ theilbar oder nicht theilbar ist. Da ausserdem $g-1$ nicht durch $q$ theilbar ist, so ist $\sum\xi$ durch $q$ theilbar oder nicht theilbar, je nachdem $p-1$ durch $q$ theilbar oder nicht theilbar ist.

2. Wir wenden uns zu dem Falle, dass $m = 2^\varkappa$ eine Potenz von 2 ist, und hier haben wir wieder zu unterscheiden, ob $p-1$ durch 4 oder nur durch 2 theilbar ist.

a) Ist $p-1$ durch 4 theilbar, so ist (\Go{\Here-s-2-15}{\S.\,15}):
\[p \equiv 5^\beta \pmod{m},\]
und $f$ ist die kleinste positive Zahl, die der Bedingung
\[\beta f \equiv 0 \, [\mathrm{mod}\ \tfrac{1}{2}\varphi(m)]\]
genügt. Ist $f=1$, also $\beta$ durch $\tfrac{1}{2}\varphi(m) = 2^{\varkappa-2}$ theilbar, so ist $e = \varphi(m)$, und $\xi$ durchläuft die ganze Gruppe $\mathfrak{N}$, d.\,h. alle ungeraden Zahlen zwischen 0 und $m$. Dies ist der Fall, wo $p-1$ durch $m$ theilbar ist.

Ist $2^{\varkappa_1-2}$ die höchste Potenz von 2, die in $\beta$ aufgeht, und $2 \leqq \varkappa_1 < \varkappa$, so ist, wenn wir $m_1 = 2^{\varkappa_1}$ und $m = m_1 m_2$ setzen,
\[f = 2^{\varkappa - \varkappa_1}, \quad e = 2^{\varkappa_1 - 1} = \varphi(m_1),\]
und es ist, wenn $s$ eine ungerade Zahl ist,
\[p - 1 \equiv 5^{s\tfrac{1}{2}\varphi(m_1)} - 1 \ldots \pmod{m}.\]

Nach \Go{\Here-s-2-15}{\S.\,15} ist $5^{\tfrac{1}{2}\varphi(m_1)} - 1$ durch $m_1$, aber durch keine höhere Potenz von 2 theilbar. Da man ausserdem nach denselben Sätzen
\[5^{s\tfrac{1}{2}\varphi(m_1)} \equiv 5^{\tfrac{1}{2}\varphi(m_1)} \pmod{2m_1}\]
hat, so folgt, dass $m_1$ der grösste gemeinschaftliche Theiler von $p-1$ und $m$ ist.

Wenn wir also, wie oben, den Körper $\Omega_{m_1}$ zuziehen, so ergiebt sich, dass, wenn $m_1 \geqq 4$ der grösste gemeinschaftliche Theiler von $p-1$ und $m$ ist, $\xi$ ein volles System ungerader Reste von $m_1$ durchläuft, und dass $\mathfrak{p}_\xi$ zugleich die Primfactoren von $p$ im Körper $\Omega_{m_1}$ sind.

\NFolio{2}{627}b) Ist $p-1$ nicht durch 4 theilbar, also
\Weq{e-2-172-11}{11}{p \equiv -5^\beta \pmod{m},}
so ist $f$ die kleinste positive Zahl, die den Congruenzen
\[f \equiv 0 \pmod{2}, \quad 2\beta f \equiv 0 \, [\mathrm{mod}\ \varphi(m)]\]
genügt, und folglich ist $e$ der grösste gemeinschaftliche Theiler von $\varphi(m)$ und $2\beta$, oder, wenn $2\beta$ durch $\varphi(m)$ theilbar ist, gleich $\tfrac{1}{2}\varphi(m)$. (Eine Ausnahme bildet hier der Fall $m=4$, in dem $e=1$ ist. Diesen Fall, der ja schon in früheren Abschnitten vollständig erledigt ist, lassen wir daher jetzt bei Seite.)

Es ergiebt sich dann aus \Go{\Here-e-2-172-11}{(11)}, dass eine Zahl von der Form $5^\lambda$ nur dann einer Potenz von $p$ congruent sein kann, wenn $\lambda$ ein Vielfaches von $2\beta$, also ein Vielfaches von $e$ ist.

Hier kann nun in jeder der Nebengruppen $\mathfrak{A}\xi$ eine Zahl gefunden werden, die $\equiv 1 \pmod{4}$ ist, da $p \equiv -1 \pmod{4}$ eine Zahl in $\mathfrak{A}$ ist, und wir erhalten demnach ein vollständiges System der $\xi$ in der Form:
\[1, 5, 5^2, \ldots, 5^{e-1},\]
und darin ist $e$ höchstens $= \tfrac{1}{2}\varphi(m) = 2^{\varkappa-2}$.

Wir fassen das Bewiesene im folgenden Theorem zusammen:

III. \emph{Zerlegt man die von $q$ verschiedene Primzahl $p$ im Körper $\Omega_m$ in ihre Primfactoren:}
\[p = \mathfrak{p}_{\xi_1} \mathfrak{p}_{\xi_2} \cdots \mathfrak{p}_{\xi_e},\]
\emph{so kann man, wenn $p-1$ durch $q$, oder im Falle eines geraden $m$ durch 4 theilbar ist, die $\xi$ ein volles System durch $q$ nicht theilbarer Reste nach dem Modul $m_1$ durchlaufen lassen, und die $\mathfrak{p}_\xi$ als Primfunctionale im Körper $\Omega_{m_1}$ annehmen, wenn $m_1$ der grösste gemeinschaftliche Theiler von $p-1$ und $m$ ist.}

\emph{Ist aber $p-1$ nicht durch $q$ oder für ein gerades $m$ nicht durch 4 theilbar, und bedeutet $g$ im ersten Falle eine Primitivwurzel von $m$, im zweiten Falle die Zahl 5, so durchläuft $\xi$ die Reihe der Zahlen}
\[1, g, g^2, \ldots, g^{e-1},\]
\emph{und $e$ ist bei einem ungeraden $m$ nicht durch $q-1$ theilbar, und bei geradem $m$ mindestens $=2$ und höchstens $=\tfrac{1}{2}\varphi(m)$. Ausgeschlossen ist hierbei der Fall $m=4$.}

\NextFolio{2}{628}\WSec{2}{173}{Darstellung der Primfactoren von $p$.}{Darstellung der Primfactoren von p.}
Zur Darstellung der Primfunctionale des Körpers $\Omega_m$ können wir ein Verfahren anwenden, was wir im \Go{\Here-s-2-157}{\S.\,157} kennen gelernt haben, welches sich hier in Folge des Umstandes, dass
\[1, r, r^2, \ldots, r^{\mu-1}\]
eine Basis von $\mathfrak{o}$ ist, wesentlich vereinfacht.

Die natürliche Primzahl $q$ ist, wie wir schon gesehen haben, die $m^{\text{te}}$ Potenz einer\Sic{2x371} im Körper $\Omega_m$ existirenden Primzahl $\sigma$; mit dieser brauchen wir uns nicht weiter zu beschäftigen, und betrachten daher hier nur die von $q$ verschiedenen Primzahlen $p$.
Es sei $\mathfrak{p}$ ein Primfactor von $p$, und $\mathfrak{A}$ habe dieselbe Bedeutung wie oben. Wenn $p$ zum Exponenten $f$ gehört und
\[ef = \varphi(m) = \mu\]
ist, so besteht die Gruppe $\mathfrak{A}$ aus den Zahlen
\[1, p, p^2, \ldots, p^{f-1}.\]

Wenn nun
\[f(t) = N(t-r) = \prod\limits^{n} (t - r^n)\]
das Polynom von $t$ vom Grade $\mu$ bedeutet, dessen Wurzeln die $\mu$ Grössen $r^n$ sind, so können wir dies so in Factoren zerlegen, dass jeder Factor einer der Nebengruppen von $\mathfrak{A}$ entspricht. Setzen wir nämlich
\Weq{e-2-173-1}{1}{F_1(t) = \prod\limits_{0,\,f-1}^{h} (t - r^{p^h}),}
und allgemein für jedes durch $q$ nicht theilbare $n$
\Weq{}{2}{F_n(t) = \prod\limits_{0,\,f-1}^{h} (t - r^{np^h}),}
so ist $F_n(t)$ mit $F_{n'}(t)$ identisch, wenn $n$ und $n'$ in dieselbe Nebengruppe $\mathfrak{A}\xi_i$ gehören. Wenn wir also mit $\xi_1, \xi_2, \ldots, \xi_e$ das im \Go{\Here-e-2-172-5}{\S.\,172, (5)} angewandte Zahlensystem verstehen, so ist
\Weq{e-2-173-3}{3}{f(t) = F_{\xi_1}(t)\, F_{\xi_2}(t) \ldots F_{\xi_e}(t).}

Nun ist aber nach dem binomischen Lehrsatze:
\[(t - r^{p^h})^p \equiv (t^p - r^{p^{h+1}}) \pmod{p},\]
\NFolio{2}{629}und wenn wir dies auf jeden Factor von $F_n(t)$ anwenden, und
beachten, dass $p^{h+1}$ nach dem Modul $m$ dieselbe Zahlenreihe
durchläuft, wie $p^h$, so folgt:
\[[F_n(t)]^p \equiv F_n(t^p) \pmod{p},\]
und diese Congruenz gilt dann natürlich auch für den Modul $\mathfrak p$.

Dies ist aber das Kennzeichen dafür, dass $F_n(t)$ mit einem
Polynom $P_n(t)$ mit ganzen rationalen Zahlencoëfficienten nach
dem Modul $\mathfrak p$ congruent ist (\Go{\Here-s-2-150}{\S.\,150}, 4.), also
\Weq{e-2-173-4}{4}{F_n(t) \equiv P_n(t) \pmod{\mathfrak p}.}

Setzen wir dies in \Go{\Here-e-2-173-3}{(3)} ein, so ergiebt sich zunächst eine
Congruenz nach dem Modul $\mathfrak p$, die aber, da es eine Congruenz
zwischen \emph{rationalen} Functionen ist, auch für den Modul $p$
bestehen muss, also
\Weq{}{5}{f(t) \equiv P_{\xi_1}(t)\ P_{\xi_2}(t)\ \ldots\ P_{\xi_e}(t) \pmod{p}.}

Nach der Definition \Go{\Here-e-2-173-1}{(1)}, \Go{\Here-e-2-173-4}{(4)} ist
\Weq{}{6}{P_1(r) \equiv 0 \pmod{\mathfrak p},}
und die sämmtlichen Wurzeln dieser Congruenz sind
\Weq{}{7}{r,\ r^p,\ \ldots,\ r^{p^{f-1}}.}

Ebenso hat die Congruenz
\[P_n(t) \equiv 0 \pmod{\mathfrak p}\]
die Wurzeln
\[r^n,\ r^{np},\ \ldots,\ r^{np^{f-1}},\]
und diese Wurzeln sind, wenn man $n$ das System der Zahlen
$\xi_1, \xi_2, \ldots, \xi_e$ durchlaufen lässt, alle incongruent nach dem
Modul $\mathfrak p$.

Macht man in der Congruenz
\[F_1(t) \equiv P_1(t) \pmod{\mathfrak p}\]
die Substitution $(r, r^n)$, so geht $F_1(t)$ in $F_n(t)$, $\mathfrak p$ in das
conjugirte Ideal $\mathfrak p_n$ über, und $P_1(t)$ bleibt als rationale Form
ungeändert. Wir haben also
\Weq{}{8}{F_n(t) \equiv P_1(t) \pmod{\mathfrak p_n},}
und wenn wir hierin $t=r$ setzen, so folgt:
\Weq{e-2-173-9}{9}{F_n(r) \equiv P_1(r) \pmod{\mathfrak p_n},}
$F_n(r)$ ist aber, wenn $n$ nicht in $\mathfrak A$ enthalten ist, relativ prim
zu $p$, also nicht durch $\mathfrak p_n$ theilbar.

Es ist also $P_1(r)$ nach \Go{\Here-e-2-173-9}{(9)} durch $\mathfrak p_1$, aber durch keinen der
\NFolio{2}{630}mit $\mathfrak p_1$ conjugirten Primfactoren theilbar, und es folgt, da $p$ nicht
durch $\mathfrak p^2$ theilbar ist:

1. \emph{Der Primfactor $\mathfrak p_1$ ist der grösste gemeinschaftliche
Theiler von $p$ und $P_1(r)$; in gleicher Weise ergiebt sich, dass
$\mathfrak p_n$ der grösste gemeinschaftliche Theiler von $p$ und $P_1(r^n)$
ist, oder auch der grösste gemeinschaftliche Theiler von $p$ und
$P_{n'}(r)$, wenn $n n' \equiv 1 \pmod{m}$ ist.}

Das letztere ergiebt sich aus der aus \Go{\Here-e-2-173-4}{(4)} durch die Substitution
$(r, r^{n'})$ folgenden Congruenz
\[F_1(t) \equiv P_n(t) \pmod{\mathfrak p_{n'}}.\]

Man erhält also die sämmtlichen Primfactoren von $p$, wenn
man die grössten gemeinschaftlichen Theiler von $p$ mit jeder
der rationalen Functionen
\Weq{}{10}{P_{\xi_1}(r),\ P_{\xi_2}(r),\ \ldots,\ P_{\xi_e}(r)}
aufsucht, und zwar ist $\mathfrak p_{\xi_i}$ der grösste gemeinschaftliche Theiler
von $p$ und $P_{\xi_i^{-1}}$.\Sic{2x372}

Wir wollen den Fall noch etwas näher betrachten, wo $f=1$
ist, also
\Weq{}{11}{p \equiv 1 \pmod{m}.}

In diesem Falle ist $e = \varphi(m)$; die Gruppe $\mathfrak A$ reducirt sich
auf die Einheit, und die sämmtlichen $\mu$ conjugirten Factoren $\mathfrak p$
von $p$ sind von einander verschieden. Die Formen
\[P_{\xi_1}(t),\ P_{\xi_2}(t),\ \ldots,\ P_{\xi_e}(t)\]
werden alle linear, d.\,h. $r$ ist einer rationalen Zahl nach jedem
der Moduln $\mathfrak p_i$ congruent.

Dies ergiebt sich auch daraus, dass hier die Anzahl der
nach dem Modul $\mathfrak p$ incongruenten Zahlen gleich $N(\mathfrak p) = p$ ist, und
dass also $0, 1, 2, \ldots, p-1$ ein volles Restsystem ist.

Ist hiernach etwa $r \equiv c \pmod{\mathfrak p}$, so muss, da $r^m = 1$ ist,
$c^m \equiv 1 \pmod{\mathfrak p}$ also auch $ \pmod{p}$ sein, und wenn also $g$ eine
primitive Wurzel der Primzahl $p$ ist, so muss
\Weq{e-2-173-12}{12}{c \equiv g^{-n\frac{p-1}{m}} \pmod{p}}
sein, worin $n$ relativ prim zu $m$ ist. Lassen wir $\mathfrak p$ das System
der conjugirten Ideale durchlaufen, so muss $n$ in \Go{\Here-e-2-173-12}{(12)} die
Gruppe $\mathfrak N$ durchlaufen, und es ist also nur Sache der Bezeichnung,
wenn wir festsetzen:
\Weq{}{13}{r \equiv g^{-\frac{p-1}{m}} \pmod{\mathfrak p}.}

\NFolio{2}{631}Machen wir darin die Substitution $(r, r^n)$, so wird
\Weq{}{14}{r^n \equiv g^{-\frac{p-1}{m}} \pmod{\mathfrak p_n},}
oder wenn wir $n'$ durch die Congruenz
\Weq{}{15}{n n' \equiv 1 \pmod{m}}
definiren:
\Weq{}{16}{r \equiv g^{-n'\frac{p-1}{m}} \pmod{\mathfrak p_n}.}

Es ist also in diesem Falle, übereinstimmend mit der allgemeinen
Regel, $\mathfrak p_n$ der grösste gemeinschaftliche Theiler von
\[p \ \text{und} \ \left(r - g^{-n'\frac{p-1}{m}}\right).\]

Durch diese Bestimmung sind die einzelnen Primformen $\mathfrak p_n$
genau charakterisirt. Wir erhalten also den Satz:

2. \emph{Eine Primzahl $p$, die nach dem Modul $m$ mit 1
congruent ist, zerfällt im Körper $\Omega_m$ in $\varphi(m)$ von
einander verschiedene Primfactoren $\mathfrak p_n$ vom
ersten Grade, die man als grösste gemeinschaftliche
Theiler von $p$ mit den verschiedenen
Zahlen $r - g^{-n'\frac{p-1}{m}}$ erhält, wenn $g$ eine primitive
Wurzel von $p$ ist und $n'$ durch die Congruenz
$n n' \equiv 1 \pmod{m}$ bestimmt ist.}

Nach \Go{\Here-s-2-141}{\S.\,141} können wir jede ganze oder gebrochene Zahl $\omega$
und jedes Functional des Körpers $\Omega_m$ in der Weise in Primfactoren
zerlegen, dass Zähler und Nenner keinen gemeinschaftlichen
Primfactor enthalten, und diese Zerlegung ist, von
Einheitsfactoren abgesehen, völlig bestimmt, so dass, wenn
$\mathfrak p$ ein Primideal ist, ein ganz bestimmter positiver oder negativer
Exponent $k$ existirt, so dass das Functional $\omega \mathfrak p^{-k}$ den Primfactor
$k$\Sic{2x373} weder im Zähler noch im Nenner enthält.
Wir sagen
dann der Kürze halber, es sei $\mathfrak p^k$ \emph{die in $\omega$ enthaltene Potenz
von $\mathfrak p$.}

Ist $k=0$, so sagen wir, $\mathfrak p$ \emph{ist in $\omega$ nicht enthalten}.

Zwei Zahlen (oder auch Functionale) $\omega, \omega'$ eines Körpers, in
denen ein und dasselbe Primfunctional $\mathfrak p$ enthalten ist, \emph{wollen
wir theilerverwandt oder kurz verwandt} nennen; wenn dagegen
kein Primfunctional zugleich in $\omega$ und in $\omega'$ enthalten ist, so
heissen $\omega$ und $\omega'$ \emph{theilerfremd oder fremd}. Besonders nützlich
wird uns dieser Ausdruck in der Folge sein, wenn an
\NFolio{2}{632}Stelle von $\omega'$ die natürliche Primzahl $p$ tritt, die durch $\mathfrak p$ theilbar
ist, und wir reden danach von den \emph{mit einer Zahl $\omega$
verwandten oder zu ihr fremden Primzahlen}.

\emph{Eine Zahl $\omega$, die gar keine verwandten Primzahlen hat, ist
eine Einheit.}

Im Körper $\Omega_m$ (wie überhaupt in jedem Normalkörper) sind
alle conjugirten Zahlen $\omega_n$ mit denselben Primzahlen verwandt.

\WSec{2}{174}{Das Kummer'sche Theorem.}{Das Kummer’sche Theorem.}
Wir haben schon in der Kreistheilungstheorie (Bd.~I, \Go{\Here-s-1-169}{\S.\,169})
gewisse Zerlegungen der natürlichen Primzahlen in Factoren, die
aus Einheitswurzeln zusammengesetzt waren, kennen gelernt,
und es ist nun von Wichtigkeit, zu untersuchen, wie sich diese
Factoren zu den Primfactoren im Körper $\Omega_m$ verhalten.

Wir betrachten eine Primzahl $p$, die zum Exponenten 1
gehört, so dass also $m$ ein Theiler von $p-1$ ist, und setzen
\[p - 1 = m m'.\]

Aus den $p^{\text{ten}}$ Einheitswurzeln $\varrho$ lassen sich nach Bd.~I, \Go{\Here-s-1-167}{\S.\,167}
Perioden von je $m'$ Gliedern bilden, die, wenn $g$ eine primitive
Wurzel von $p$ (nicht, wie oben, von $m$) ist, den Ausdruck haben:
\Weq{}{1}{\begin{aligned}
\eta &= \varrho \phantom{^g} + \varrho^{g^m} + \varrho^{g^{2m}} + \cdots + \varrho^{g^{(m'-1)m}} \\
\eta_1 &= \varrho^g + \varrho^{g^{m+1}} + \varrho^{g^{2m+1}} + \cdots + \varrho^{g^{(m'-1)m+1}} \\
&\ \, \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{m-1} &= \varrho^{g^{m-1}} + \varrho^{g^{2m-1}} + \varrho^{g^{3m-1}} + \cdots + \varrho^{g^{p-2}}.
\end{aligned}}

Bezeichnen wir, wie im \Go{\Here-s-1-169}{\S.\,169} des ersten Bandes, mit $\varepsilon$ eine
primitive $(p-1)^{\text{te}}$ Einheitswurzel, so dass
\Weq{}{2}{\varepsilon^{m'} = r,}
wie bisher, eine primitive $m^{\text{te}}$ Einheitswurzel ist, so sind die
Resolventen
\Weq{}{3}{(\varepsilon^\lambda, \varrho) = \varrho + \varepsilon^\lambda \varrho^g + \varepsilon^{2\lambda}\varrho^{g^2} + \cdots + \varepsilon^{(p-2)\lambda}\varrho^{g^{p-2}},}
worin $\lambda$ jede ganze rationale Zahl sein kann, und speciell für
$\lambda = m'$:
\Weq{e-2-174-4}{4}{(r, \eta) = \eta + r\eta_1 + r^2\eta_2 + \cdots + r^{m-1}\eta_{m-1}.}

\NFolio{2}{633}Diese Resolventen sind ganze algebraische Zahlen in gewissen
Kreistheilungskörpern, und wir haben, wenn $\varepsilon^\lambda$ nicht $=1$ ist,
\[(\varepsilon^\lambda,\varrho)\,(\varepsilon^{-\lambda},\varrho) = (-1)^\lambda p,\]
und für $\lambda = m'n$
\Weq{e-2-174-5}{5}{(r^n,\eta)\,(r^{-n},\eta) = \pm\, p.}

Es sind also alle diese Resolventen Theiler der natürlichen
Primzahl $p$.

Ausser diesen Resolventen haben wir an der angeführten
Stelle noch andere ganze Zahlen der Kreistheilungskörper abgeleitet, nämlich
\Weq{e-2-174-6}{6}{\psi_{\lambda,\mu}(\varepsilon) = \sum\limits_{1,\,p-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind (t+1)},}
(worin sich die Indices auf die Basis $g$ beziehen), die im Allgemeinen dem Körper $\Omega_{p-1}$ angehören, in dem besonderen Falle, wo $\lambda$ und $\mu$ durch $m'$ theilbar sind, dem Körper $\Omega_m$. Von besonderer Wichtigkeit sind darunter die Zahlen des Körpers $\Omega_m$:
\Weq{e-2-174-7}{7}{\psi_{sm',\,m'}(\varepsilon) = \psi_s(r) = \sum\limits_{1,\,p-2}^{t} r^{\ind t - (s+1)\,\ind (t+1)}.}

Auch diese Zahlen $\psi_{\lambda,\mu}(\varepsilon)$ sind, wenn keine der Zahlen $\lambda$, $\mu$, $\lambda+\mu$ durch $p-1$ theilbar ist, Theiler von $p$ nach der Formel
\[\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1}) = p,\]
aus der sich wieder nach \Go{\Here-e-2-174-7}{(7)} ergiebt:
\Weq{}{8}{\psi_s(r)\,\psi_s(r^{-1}) = p,}
vorausgesetzt, dass weder $s$ noch $s+1$ durch $m$ theilbar ist. Gewisse Verbindungen der Resolventen \Go{\Here-e-2-174-4}{(4)}, darunter die $m^{\text{te}}$ Potenz, haben wir durch die Functionen $\psi$ ausgedrückt [Bd.~I, \Go{\Here-e-1-169-14}{\S.\,169, (14)}, \Go{\Here-e-1-169-15}{(15)}]:
\Weq{e-2-174-9}{9}{(r,\eta)^n\,(r^n,\eta)^{-1} = \psi_1(r)\,\psi_2(r)\cdots\psi_{n-1}(r),}
so lange $n<m$ ist, und
\Weq{}{10}{(r,\eta)\,(r^{-1},\eta) = \pm\,p}
\Weq{e-2-174-11}{11}{\Tight (r,\eta)^m = (-1)^{\frac{p-1}{m}}\, p\, \psi_1(r)\,\psi_2(r)\cdots\psi_{m-2}(r),}
woraus hervorgeht, dass diese $m^{\text{ten}}$ Potenzen dem Körper $\Omega_m$ angehören.

Wir bezeichnen nun, wie früher, mit $\mathfrak{p}_n$ die verschiedenen Primtheiler von $p$ im Körper $\Omega_m$. Die Zahlen $\psi_s(r)$, die gleichfalls diesem Körper angehören und Factoren von $p$ sind, müssen
\NFolio{2}{634}daher durch einige dieser Primfactoren theilbar sein, und sie können, so wenig wie $p$ selbst, durch das Quadrat eines $\mathfrak{p}_n$ theilbar sein. Wir müssen feststellen, durch welche Primtheiler $\mathfrak{p}_n$ jede dieser Zahlen $\psi_s(r)$ theilbar ist.

Dazu aber führen einerseits die Congruenzen \Go{\Here-s-2-173}{des vorigen Paragraphen}:
\Weq{e-2-174-12}{12}{r \equiv g^{-n\frac{p-1}{m}} \pmod{\mathfrak{p}_{n'}}, \qquad n n' \equiv 1 \pmod{m},}
andererseits die im \Go{\Here-s-1-170}{\S.\,170} des ersten Bandes abgeleiteten Congruenzen \Go{\Here-e-1-170-17}{(17)}:
\Weq{e-2-174-13}{13}{\begin{aligned}
&\psi_{\lambda,\mu}(g) \equiv 0, && \lambda+\mu<p-1\\[4pt]
&\psi_{\lambda,\mu}(g) \equiv -\dfrac{\Pi(2p-\lambda-\mu-2)}{\Pi(p-\lambda-1)\,\Pi(p-\mu-1)}, && \pmod{p}\\
&&& p-1<\lambda+\mu<2p-2,
\end{aligned}}
worin $\lambda$ und $\mu$ zwischen $0$ und $p-1$ genommen sind, so dass der Binominalcoëfficient\Sic{2x374}
\[\frac{\Pi(2p-\lambda-\mu-2)}{\Pi(p-\lambda-1)\,\Pi(p-\mu-1)}\]
eine durch $p$ nicht theilbare ganze Zahl ist.

Nach der Congruenz \Go{\Here-e-2-174-12}{(12)} ist
\[\psi_s(r) \equiv \psi_s(g^{-nm'}) \equiv \sum\limits^{t} g^{-nm'\,[\ind t - (s+1)\,\ind (t+1)]},\]
oder nach \Go{\Here-e-2-174-6}{(6)}:
\[\psi_s(r) \equiv \psi_{\lambda,\mu}(g) \pmod{\mathfrak{p}_{n'}},\]
wenn
\Weq{e-2-174-14}{14}{\begin{aligned}
\lambda &\ \text{den kleinsten positiven Rest von } {-}nm's\\
\mu &\ \text{\dito\ \dito\ \dito\ \dito\ \dito}\ {-}nm'
\end{aligned} \pmod{p-1}}
bedeutet, und die Congruenzen \Go{\Here-e-2-174-13}{(13)} zeigen dann, dass $\psi_s(r)$ durch $\mathfrak{p}_{n'}$ theilbar ist, wenn $\lambda+\mu<p-1$, und nicht theilbar, wenn $\lambda+\mu>p-1$ ist.

Da die zu $m$ theilerfremde Zahl $n$ nur nach dem Modul $m$ bestimmt ist, so nehmen wir sie jetzt \emph{positiv und kleiner als $m$ an}. Dann ist
\[\mu = m'(m-n).\]

Die aus \Go{\Here-e-2-174-14}{(14)} bestimmte Zahl $\lambda$ ist ein Vielfaches von $m'$ und wenn wir $\lambda = m'\varkappa$ setzen, so ist
\Weq{e-2-174-15}{15}{\varkappa \ \text{der kleinste positive Rest von } {-}ns \pmod{m}.}

Hiernach wird $\psi_s(r)$ durch $\mathfrak{p}_{\varkappa'}$\Sic{2x375} theilbar sein, wenn
\[m'(\varkappa+m-n) < m m'\]
oder $\varkappa < n$, und nicht theilbar, wenn $\varkappa > n$ ist.

\NFolio{2}{635}Da wir jetzt im Stande sind, für jedes $s$ die Primfactoren von $\psi_s(r)$ zu ermitteln, gehen wir dazu über, die Zahl $(r,\eta)^m$ nach der Formel \Go{\Here-e-2-174-11}{(11)} in ihre Primfactoren zu zerlegen.

Wir bilden zu diesem Zwecke nach \Go{\Here-e-2-174-15}{(15)} die kleinsten positiven Reste $\varkappa$ der Zahlen, $-n, -2n, \cdots -(m-2)n$ nach dem Modul $m$, und finden, von der Ordnung abgesehen, die Zahlen
\[\varkappa = 1, 2, \ldots, n-1, n+1, \ldots, m-1;\]
die Reste $0$ und $n$ kommen darunter nicht vor, weil $s$ keinen Werth erhält, für den $s$ oder $s+1$ durch $m$ theilbar wird. Von diesen Zahlen sind aber gerade $n-1$ kleiner als $n$, und so oft kommt also der Factor $\mathfrak{p}_{n'}$ in dem Producte $\psi_1\psi_2\ldots\psi_{m-2}$ vor. Dann enthält $p$ diesen Factor noch einmal und folglich kommt er nach \Go{\Here-e-2-174-11}{(11)} genau $n$ mal in $(r,\eta)^m$ vor. Da keine anderen als die Primfactoren $\mathfrak{p}_{n'}$ in $(r,\eta)^m$ aufgehen können, so ist hierdurch die Zerlegung vollständig ausgeführt:
\Weq{e-2-174-16}{16}{(r,\eta)^m = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n};}
hierin durchläuft $n$ die Reihe der positiven Zahlen, die kleiner als $m$ und relativ prim zu $m$ sind, und $n'$ ist jedesmal aus der Congruenz
\Weq{}{17}{n n' \equiv 1 \pmod{m}}
zu bestimmen\footnote{Dieser Satz rührt von Kummer her. Vgl. Theorie der idealen Primfactoren der complexen Zahlen etc. Abhandlungen der Berliner Akademie, 1856.}.

Die Formel \Go{\Here-e-2-174-16}{(16)} gilt für ein gerades wie für ein ungerades $m$ und ist auch noch für den Fall $m=2$ gültig, für den sie ein schon bekanntes Resultat giebt, da dann $(r,\eta) = (-1,\eta)$ mit einer Gauss'schen Summe übereinstimmt (Bd.~I, \Go{\Here-s-1-171}{\S.\,171}).

Wir wollen aber nun, indem wir den Fall $m=2$ jetzt ausschliessen, der Formel \Go{\Here-e-2-174-16}{(16)} eine etwas allgemeinere Gestalt geben.

Es sei $m=q^{\varkappa}$ eine beliebige Primzahlpotenz, nur grösser als $2$, und $p$ eine von $q$ verschiedene Primzahl von der Eigenschaft, dass $p-1$ durch $q$ oder, wenn $q=2$ ist, durch $4$ theilbar ist.

Es sei ferner $m_1$ der grösste gemeinschaftliche Theiler von $p-1$ und $m$, und
\[m = m_1 m_2,\]
\NFolio{2}{636}dann ist nach \Go{\Here-s-2-172}{\S.\,172}, III. die Zerlegung von $p$ in Primfactoren im Körper $\Omega_m$ dieselbe, wie im Körper $\Omega_{m_1}$, und es ist
\[\mathfrak{p}_n = \mathfrak{p}_{n+sm_1},\]
wenn $s$ eine beliebige ganze Zahl ist. Wir setzen jetzt
\Weq{e-2-174-18}{18}{t = n + s m_1}
und lassen $n$ die Reihe der durch $q$ nicht theilbaren positiven ganzen Zahlen $<m_1$, und $s$ die Zahlenreihe $0,1,2,\ldots,m_2-1$ durchlaufen, dann durchläuft $t$ ein volles System durch $q$ nicht theilbarer Reste von $m$, und zwar das ganz bestimmte System, dessen Elemente alle $<m$ sind. Es ist dann nach \Go{\Here-s-2-172}{\S.\,172}
\Weq{e-2-174-19}{19}{p = \prod\limits^{n} \mathfrak{p}_n.}

Ist ferner $t'$ eine Zahl, die der Congruenz
\Weq{}{20}{t\,t' \equiv 1 \pmod{m}}
genügt, so ist, wenn $n'$ durch die Bedingung $n n' \equiv 1 \pmod{m_1}$ bestimmt ist,
\Weq{e-2-174-21}{21}{t' \equiv n' \pmod{m_1}.}

Danach lässt sich das Product
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t}\]
nach der Formel \Go{\Here-e-2-174-16}{(16)} bestimmen, die, auf den Körper $\Omega_{m_1}$ angewandt, der aus allen rationalen Functionen der $m_1^{\text{ten}}$ Einheitswurzel $r_1 = r^{m_2}$ besteht, die Formel ergiebt:
\Weq{}{22}{(r_1,\eta)^{m_1} = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n}.}

Es ist aber nach \Go{\Here-e-2-174-18}{(18)} und \Go{\Here-e-2-174-21}{(21)}
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t} = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n m_2} \prod\limits^{n'}\prod\limits^{s} \mathfrak{p}_{n'}^{\,s m_1},\]
und da $n'$ nach dem Modul $m_1$ dieselbe Zahlenreihe durchläuft wie $n$, so ist nach \Go{\Here-e-2-174-19}{(19)}:
\[\prod\limits^{s}\prod\limits^{n'} \mathfrak{p}_{n'}^{\,s m_1} = p^{m_1 \Sigma s} = p^{\frac{1}{2}m(m_2-1)},\]
und es ergiebt sich:
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t} = \left[p^{\frac{1}{2}(m_2-1)}\,(r^{m_2},\eta)\right]^m.\]

Setzen wir
\Weq{}{23}{\varrho = p^{\frac{1}{2}(m_2-1)}\,(r_1,\eta), \qquad \varrho_n = p^{\frac{1}{2}(m_2-1)}\,(r_1^{\,n},\eta),}
so ist $\varrho$ eine \emph{Kreistheilungszahl}, weil ja auch $\sqrt{p}$ als Werth
\NFolio{2}{637}einer Gauss'schen Summe zu den Kreistheilungszahlen gehört,
und es ist
\Weq{e-2-174-24}{24}{\varrho^m = \prod\limits^{t}\, \mathfrak{p}^t_{t'}.}

Nach \Go{\Here-e-2-174-9}{(9)} und \Go{\Here-e-2-174-11}{(11)} ist aber, wenn darin $m$ durch $m_1$ ersetzt wird,
\Weq{e-2-174-25}{25}{\varrho_n^{m_1} = \pm\, p^{\frac{1}{2}\,m_1(m_2-1)+1}\, \psi_1(r_1^n)\,\dots\,\psi_{m_1-2}(r_1^n),}
\Weq{e-2-174-26}{26}{\Tight \varrho^n \varrho_n^{-1} = p^{\frac{1}{2}(n-1)(m_2-1)}\, \psi_1(r_1)\,\psi_2(r_1)\,\dots\,\psi_{n-1}(r_1)}
und es sind also $\varrho^n \varrho_n^{-1}$, $\varrho_n^{m_1}$ und folglich auch $\varrho_n^m$ Zahlen des
Körpers $\Omega_m$, und nach \Go{\Here-e-2-174-25}{(25)} bleibt die in \Go{\Here-e-2-174-26}{(26)} vorkommende
Verbindung $\varrho^n \varrho_n^{-1}$ in $\Omega_m$ enthalten, wenn $n$ um ein Vielfaches
von $m_1$ vermehrt wird. Es ist demnach $\varrho^n \varrho_n^{-1}$ auch dann noch
eine Zahl in $\Omega_m$, wenn $n$ nicht gerade die beschränkte Bedeutung
hat wie bisher, sondern eine beliebige durch $q$ nicht theilbare
Zahl bedeutet.

Diese Betrachtung hat den Zweck, das Kummer'sche
Theorem \Go{\Here-e-2-174-16}{(16)} gleichzeitig auf mehrere verschiedene Primzahlen
anwendbar zu machen, die zu verschiedenen Werthen von $m_1$
gehören, und das Resultat spricht sich dann in folgendem
Theorem aus:

3. \emph{Es sei $\varphi_n$ ein System conjugirter Functionale des
Körpers $\Omega_m$, das mit keinen anderen natürlichen
Primzahlen verwandt ist, als solchen, die nach
dem Modul $q$ (oder bei $q = 2$ nach dem Modul 4)
mit 1 congruent sind; es durchlaufe ferner $t$
die durch $q$ nicht theilbaren Zahlen der Reihe
$1, 2, \dots, m - 1$, und $t'$ sei aus der Congruenz
$t\,t' \equiv 1 \pmod{m}$ bestimmt.}

\emph{Dann ist das Functional des Körpers $\Omega_m$:}
\[\text{a)}\qquad \Phi_n = \prod\limits^{t}\, \varphi^t_{nt'} = \varepsilon\,\vartheta_n^m\]
\emph{mit der $m^{\text{ten}}$ Potenz einer Kreistheilungszahl $\vartheta_n$
associirt, die zwar selbst in einem höheren
Körper enthalten ist, deren $m^{\text{te}}$ Potenz aber dem
Körper $\Omega_m$ angehört, und es ist}
\[\text{b)}\qquad \vartheta_n^{-1}\vartheta_1^n = \alpha\]
\emph{eine Zahl des Körpers $\Omega_m$.}

Der Beweis ist in den vorangegangenen Ausführungen enthalten
und ergiebt sich aus den Formeln \Go{\Here-e-2-174-25}{(25)}, \Go{\Here-e-2-174-26}{(26)}, wenn man
\NFolio{2}{638}unter $\vartheta$ ein Product aus Potenzen der Zahlen $\varrho$ versteht, die
nach den Formeln \Go{\Here-e-2-174-24}{(24)} aus den in $\varphi$ enthaltenen Primfactoren $\mathfrak{p}$
abgeleitet sind.

\WSec{2}{175}{Die Einheitswurzeln im Körper $\Omega_m$.}{Die Einheitswurzeln im Körper Ωm.}
Für die weiter zu machenden Anwendungen ist eine genauere
Kenntniss der Einheiten des Körpers $\Omega_m$ erforderlich, die ja
auch an sich von grossem Interesse ist. Wir beschäftigen uns
hier nicht mit den functionalen, sondern nur mit den numerischen
Einheiten, worunter, wie wir uns erinnern, \emph{ganze Zahlen des
Körpers $\Omega_m$ zu verstehen sind, deren Norm $\pm 1$ ist,
oder eine ganze Zahl, deren reciproker Werth gleichfalls ganz ist.}

Zu den Einheiten gehören sicher alle in $\Omega_m$ enthaltenen
Einheitswurzeln; wir können aber leicht beweisen, dass diese
Einheitswurzeln nur Potenzen von $r$ sein können, mit positivem
und negativem Vorzeichen.

Es sei nämlich $\varrho$ eine in $\Omega_m$ enthaltene Einheitswurzel, und
\Weq{e-2-175-1}{1}{\varrho = \varphi(r).}

Ist $q^h$ die höchste im Grade von $\varrho$ aufgehende Potenz von $q$,
so ist $\varrho^{q^h}$ eine Einheitswurzel, deren Grad nicht durch $q$ theilbar
ist, und
\Weq{e-2-175-2}{2}{\varrho^{q^h} = [\varphi(r)]^{q^h}.}

Wegen der Irreducibilität der Kreistheilungsgleichung im
weiteren Sinne\footnote{Vgl. Bd.~I, \Go{\Here-s-1-134}{\S.\,134} und den Nachtrag zu diesem Bande.} können daher in \Go{\Here-e-2-175-2}{(2)} die sämmtlichen Substitutionen
$(r, r^n)$ gemacht werden, ohne dass die linke Seite sich
ändert, und folglich ist $\varrho^{q^h}$ eine rationale Zahl, und da es eine
Einheit ist, muss es $= \pm 1$ sein. Mithin ist $\varrho$, vom Vorzeichen
abgesehen, einer Einheitswurzel vom Grade $q^h$ oder, wenn $q = 2$
ist, vom Grade $q^{h+1}$ gleich. Es ist nachzuweisen, dass $q^h$ oder
$q^{h+1}$ nicht grösser als $m$ sein kann. Dies ergiebt sich aber
aus \Go{\Here-e-2-175-1}{(1)}. Denn wäre $\varrho$ eine Einheitswurzel höheren als $m^{\text{ten}}$
Grades, so wäre $r$ eine Potenz von $\varrho$, und $\varrho$ müsste einer irreduciblen
Gleichung höheren Grades als $r$, also auch höheren
Grades als $\varphi(r)$ genügen, was nach \Go{\Here-e-2-175-1}{(1)} ein Widerspruch ist. Also
haben wir den Satz:

\NFolio{2}{639}1. \emph{Die einzigen in $\Omega_m$ enthaltenen Einheitswurzeln
sind die mit positivem und negativem Zeichen
genommenen Potenzen von $r$.}

Hieran schliesst sich ein ganz allgemeiner, d.\,h. in jedem
algebraischen Zahlkörper gültiger Satz über die Einheitswurzeln,
den wir jetzt beweisen wollen.

Der Satz lautet:

2. \emph{Ist $\alpha$ eine ganze Zahl eines algebraischen Zahlkörpers
$n^{\text{ten}}$ Grades, und haben alle mit $\alpha$ conjugirten
Zahlen $\alpha_1, \alpha_2, \dots, \alpha_n$ den absoluten
Werth 1, so ist $\alpha$ eine Einheitswurzel}\footnote{Kronecker, „Zwei Sätze über Gleichungen mit ganzzahligen
Coëfficienten“. Crelle's Journal, Bd.~53 (1857). Minkowski, „Geometrie
der Zahlen“, Art.~43.}.

Zum Beweis ist zunächst zu bemerken, dass der absolute
Werth der Norm einer ganzen Zahl $\omega$ dem Product der absoluten
Werthe der conjugirten Zahlen $\omega_1, \omega_2, \dots, \omega_n$ gleich, und als
ganze rationale Zahl jedenfalls grösser oder gleich 1 ist. Es ist
daher nicht möglich, dass alle diese absoluten Werthe kleiner
als 1 sind. Sind sie aber alle gleich 1, wie bei der in unserem
Satze angenommenen Zahl $\alpha$, so muss die Norm $= \pm 1$ sein,
und $\alpha$ ist eine Einheit. Ist $\beta$ eine zweite Einheit, die mit ihren
conjugirten zugleich den absoluten Werth 1 hat, so hat der
Quotient $\alpha : \beta$ dieselbe Eigenschaft. Wenn daher unter den zu
diesem Quotienten conjugirten Zahlen auch nur eine reell ist,
so muss
\[\frac{\alpha}{\beta} = \pm 1\]
oder $\alpha = \pm \beta$ sein, und dies gilt dann auch noch, wenn $\alpha, \beta$
durch die entsprechenden Zahlen eines conjugirten Körpers
ersetzt werden.

Wenn also $\alpha$ und $\beta$ weder gleich noch entgegengesetzt sind,
so ist ihr Verhältniss nicht reell, und es besteht daher zwischen
den absoluten Werthen die Ungleichung:
\[|\alpha \pm \beta| < |\alpha| + |\beta|.\]
(Vergl. die Einleitung zum ersten Bande, \Go{\Here-f-1-19}{S.~19}.)

Es ist also
\[|\alpha \pm \beta| < 2,\]
\NFolio{2}{640}und folglich kann $\frac{1}{2}(\alpha \pm \beta)$ keine ganze Zahl sein, weil der
absolute Werth der Norm dieser Zahl kleiner als 1 ist. Wenn
nun $\omega_1, \omega_2, \dots, \omega_n$ eine Basis von $\mathfrak{o}$ ist, und
\[\begin{aligned}
\alpha &= a_1\omega_1 + a_2\omega_2 + \dots + a_n\omega_n \\
\beta &= b_1\omega_1 + b_2\omega_2 + \dots + b_n\omega_n,
\end{aligned}\]
so können die ganzen rationalen Zahlen $a, b$ nicht den Congruenzen
\[a_1 \equiv b_1,\ a_2 \equiv b_2,\ \dots,\ a_n \equiv b_n \pmod{2}\]
genügen, weil sonst $\frac{1}{2}(\alpha - \beta)$ eine ganze Zahl wäre.

Wenn wir also die sämmtlichen Zahlen $\alpha$ in $2^n$ Fächer vertheilen,
indem wir alle Zahlen in ein Fach werfen, in denen
$a_1, a_2, \dots, a_n$ dieselben Reste (0 oder 1) nach dem Modul 2
lassen, so können in jedem dieser Fächer höchstens 2 Zahlen,
nämlich $\alpha$ und $-\alpha$, vorkommen, und wenn wir $\alpha = 0$ noch
ausschliessen, so giebt es sogar in einem dieser Fächer, in dem
die $a_1, a_2, \dots, a_n$ alle gerade sind, gar keine Zahl $\alpha$. Die Anzahl
aller möglichen Zahlen $\alpha$ ist also endlich und höchstens
$= 2^{n+1} - 2$.

Wenn nun der absolute Werth von $\alpha = 1$ ist, so gilt dasselbe
von allen Potenzen von $\alpha$. Folglich muss in der unbegrenzten
Reihe
\[1,\ \alpha,\ \alpha^2,\ \alpha^3,\ \dots\]
nothwendig dieselbe Zahl zum zweiten Male wiederkehren, also
$\alpha^h = \alpha^k$ und $k > h$ sein. Dann ist aber
\[\alpha^{k-h} = 1,\]
d.\,h. $\alpha$ ist eine Einheitswurzel, wie bewiesen werden sollte.

Wir fügen noch die Bemerkung bei, dass, wenn eine Zahl $\alpha$
eines Körpers $\Omega$ eine Einheitswurzel $m^{\text{ten}}$ Grades ist, auch alle
mit $\alpha$ conjugirten Zahlen Einheitswurzeln desselben Grades sind.
Denn in der rationalen Gleichung $\alpha^m - 1 = 0$ kann $\alpha$ durch
jeden der conjugirten Werthe ersetzt werden.

Die Anzahl der Einheitswurzeln, die in einem Körper $\Omega$
enthalten sind, kann immer nur eine endliche sein, weil jede
Zahl in $\Omega$ einer rationalen Gleichung genügt, deren Grad dem
Körpergrad höchstens gleich ist. Der Grad der Einheitswurzeln
in $\Omega$ kann daher einen endlichen Werth nicht übersteigen.

\NextFolio{2}{641}\WSec{2}{176}{Der in $\Omega_m$ enthaltene reelle Körper $H_m$.}{Der in Ωm enthaltene reelle Körper Hm.}
Jede Zahl des Körpers $\Omega_m$ geht durch die Substitution $(r, r^{-1})$ in die conjugirt imaginäre Zahl über, die auch durch die Vertauschung $(i, -i)$ erhalten wird. Das Product zweier solcher conjugirt imaginärer Zahlen ist das \emph{Quadrat des absoluten Werthes} einer jeden von ihnen.

Eine Zahl in $\Omega_m$ ist reell, wenn sie durch die Vertauschung $(r, r^{-1})$ ungeändert bleibt, und nur unter dieser Voraussetzung. Jede solche Zahl lässt sich rational durch die \emph{zweigliedrige Periode} $r + r^{-1}$ ausdrücken, und gehört also einem reellen Körper vom Grade $\frac12\varphi(m)$ an, der ein Theiler von $\Omega_m$ ist. Diesen wollen wir den in $\Omega_m$ \emph{enthaltenen reellen Körper} nennen und mit $H_m$ bezeichnen (obwohl auch noch andere reelle Körper, nämlich alle Theiler von $H_m$, in $\Omega_m$ enthalten sind).

Die $\frac12\varphi(m) = \frac12\mu$ Zahlen
\Weq{e-2-176-1}{1}{1,\ r+r^{-1},\ r^2+r^{-2},\ \dots,\ r^{\frac12\mu-1}+r^{-\frac12\mu+1}}
bilden eine Basis der ganzen Zahlen des Körpers $H_m$. Denn nach \Go{\Here-e-2-170-7}{\S.\,170, (7)} ist
\Weq{}{2}{\omega = x_0+x_1r+x_2r^2+\cdots+x_{\frac12\mu-1}r^{\frac12\mu-1}+x_{\frac12\mu}r^{\frac12\mu} +x_{-1}r^{-1}+x_{-2}r^{-2}+\cdots+x_{-\frac12\mu+1}r^{-\frac12\mu+1}}
dann und nur dann eine ganze Zahl des Körpers $\Omega_m$, wenn die Coëfficienten $x_0, x_1, \dots$ ganze rationale Zahlen sind.

Die Bedingung dafür, dass diese Zahl dem Körper $H_m$ angehört, erhält man, wenn man die Substitution $(r, r^{-1})$ ausführt und die Differenz $=0$ setzt. Dividirt man noch durch $r-r^{-1}$, so ergiebt sich so:
\[(x_1-x_{-1})+(x_2-x_{-2})(r+r^{-1})+\cdots
+(x_{\frac12\mu-1}-x_{-\frac12\mu+1})\frac{r^{\frac12\mu-1}-r^{-\frac12\mu+1}}{r-r^{-1}}
+x_{\frac12\mu}\frac{r^{\frac12\mu}-r^{-\frac12\mu}}{r-r^{-1}}=0.\]

Die Divisionen lassen sich hier ausführen, und wenn man dann mit $r^{\frac12\mu-1}$ multiplicirt, so ergiebt sich für $r$ eine rationale Gleichung von niedrigerem als $\mu^{\text{ten}}$ Grade, die nur dann befriedigt
\NFolio{2}{642}sein kann, wenn alle ihre Coëfficienten verschwinden. Dies führt zu den Gleichungen
\[x_{\frac12\mu}=0,\ x_{\frac12\mu-1}=x_{-\frac12\mu+1},\ \dots,\ x_1=x_{-1},\]
und es ist also jede ganze Zahl $\omega$ des Körpers $H_m$ in der Form enthalten:
\[\omega = x_0+x_1(r+r^{-1})+x_2(r^2+r^{-2})+\cdots
+x_{\frac12\mu-1}(r^{\frac12\mu-1}+r^{-\frac12\mu+1}).\]

Statt der Basis \Go{\Here-e-2-176-1}{(1)} kann man auch, wenn man
\[\varrho = r+r^{-1}\]
setzt, die Potenzen von $\varrho$:
\Weq{e-2-176-3}{3}{1,\ \varrho,\ \varrho^2,\ \dots,\ \varrho^{\frac12\mu-1}}
als Basis der ganzen Zahlen von $H_m$ wählen. Denn die Grössen \Go{\Here-e-2-176-3}{(3)} lassen sich ganzzahlig durch die \Go{\Here-e-2-176-1}{(1)} ausdrücken und umgekehrt.

Die Zahl $\varrho$ ist die Wurzel einer irreduciblen Gleichung vom Grade $\frac12\mu$, die wir mit $\psi(\varrho)=0$ bezeichnen wollen. Ist $f(r)=0$ die Gleichung für $r$ (\Go{\Here-s-2-169}{\S.\,169}), so besteht die identische Relation
\Weq{}{4}{f(x) = x^{\frac12\mu}\,\psi\Bigl(x+\frac1x\Bigr),}
woraus durch Bildung der Ableitung
\Weq{e-2-176-5}{5}{f'(r) = r^{\frac12\mu}\,\psi'(\varrho)\,(1-r^{-2}).}

Hieraus können wir die Grundzahl $\Delta_1$ des Körpers $H_m$ bilden, die, da $H_m$ nur reelle Zahlen enthält, positiv sein muss. Diese Grundzahl ist, wenn wir die Norm in Bezug auf $H_m$ mit $N_1$ bezeichnen:
\[\Delta_1 = \pm\,N_1\,\psi'(\varrho).\]

Ist aber $N$ die in Bezug auf $\Omega_m$ gebildete Norm, so ist
\[N\,\psi'(\varrho) = [N_1\,\psi'(\varrho)]^2 = \Delta_1^2,\]
und demnach ergiebt die Formel \Go{\Here-e-2-176-5}{(5)} mit Rücksicht auf \Go{\Here-s-2-169}{\S.\,169}:
\[\Delta = N(1-r^{-2})\,\Delta_1^2.\]

Nach \Go{\Here-e-2-169-7}{\S.\,169, (7)} und \Go{\Here-e-2-169-10}{(10)} ist:
\Weq{}{6}{\begin{array}{rll}
N(1-r^{-2}) &{}=q & \text{bei ungeradem } q\\
&{}=4 & \text{für } q=2,\\[4pt]
\pm\,\Delta &{}=q\,\Delta_1^2 & \text{bei ungeradem } q\\
&{}=4\,\Delta_1^2 & \text{für } q=2.
\end{array}}

\NFolio{2}{643}Setzt man darin
\[\Delta = \pm\,q^{\,q^{\varkappa-1}[\varkappa(q-1)-1]}\]
so folgt
\Weq{e-2-176-7}{7}{\begin{array}{rl}
\Delta_1 = q^{\varkappa\, q^{\varkappa-1}\frac{q-1}{2} - \frac{q^{\varkappa-1}+1}{2}} & \text{bei ungeradem } q\\
= 2^{(\varkappa-1)2^{\varkappa-2}-1} & \text{für } q=2,
\end{array}}
so dass $\Delta_1$ immer eine Potenz von $q$ ist.

\WSec{2}{177}{Die Primideale im Körper $H_m$.}{Die Primideale im Körper Hm.}
Es ist jetzt die Frage zu untersuchen, in welcher Beziehung die Primideale des Körpers $H_m$ zu denen des Körpers $\Omega_m$ stehen.

Wenn $\mathfrak{P}$ irgend ein Primideal in $H_m$ vom Grade $f_1$ bedeutet, so muss $\mathfrak{P}$ Theiler einer natürlichen Primzahl $p$ sein, und $\mathfrak{P}$ kann also (nach \Go{\Here-s-2-171}{\S.\,171}) nur dann durch die zweite oder eine höhere Potenz eines Primfactors $\mathfrak{p}$ in $\Omega_m$ theilbar sein, wenn $p=q$ ist.

Ist aber $\mathfrak{P}$ ein Theiler von $q$, so muss es eine Potenz von $\sigma=1-r$ sein. Wir setzen etwa
\[\mathfrak{P}=\sigma^\lambda.\]

Nehmen wir hiervon die Norm in Bezug auf $\Omega_m$, die das Quadrat der Norm in Bezug auf $H_m$ ist, so folgt (nach \Go{\Here-s-2-169}{\S.\,169})
\[q^{2f_1}=q^\lambda,\]
also $f_1=\frac12\lambda$. Da $f_1$ eine ganze Zahl ist, so muss $\lambda$ mindestens $=2$ sein. Es kann aber $\lambda$ auch nicht grösser als $2$ sein, da $\sigma^2$ mit der in $H_m$ enthaltenen ganzen Zahl $(1-r)(1-r^{-1})$ associirt ist, also $\sigma^2$ durch $\mathfrak{P}$ theilbar sein muss. Demnach ist $f_1=1$, und wir erhalten den Satz:

1. \emph{Die Primzahl $q$ ist die $\frac12\mu^{\text{te}}$ Potenz einer in $H_m$ existirenden Primzahl ersten Grades.}

Es sei nun $p$ von $q$ verschieden, und $\mathfrak{p}$ ein Primfactor von $\mathfrak{P}$ im Körper $\Omega_m$ vom Grade $f$, der durch die Substitution $(r,r^{-1})$ in $\mathfrak{p}'$ übergeht. Dann ist $\mathfrak{P}$ sowohl durch $\mathfrak{p}$ als durch $\mathfrak{p}'$ theilbar, und andererseits ist $\mathfrak{p}\mathfrak{p}'$ in $H_m$ enthalten und also durch $\mathfrak{P}$ theilbar, und wir haben zu unterscheiden, ob $\mathfrak{p}, \mathfrak{p}'$ verschieden sind oder nicht.

Ist $\mathfrak{p}$ von $\mathfrak{p}'$ verschieden, so ist $\mathfrak{P}$ durch $\mathfrak{p}\mathfrak{p}'$ theilbar, und es folgt $\mathfrak{P}=\mathfrak{p}\mathfrak{p}'$, und durch Normbildung $f_1=f$.

\NFolio{2}{644}Ist aber $\mathfrak{p}=\mathfrak{p}'$, so ist $\mathfrak{P}=\mathfrak{p}$, und die Normbildung ergiebt $2f_1=f$.

Welcher dieser beiden Fälle eintritt, das hängt also davon ab, ob das Primideal $\mathfrak{p}$ die Substitution $(r,r^{-1})$ gestattet oder nicht, d.\,h. ob $(r,r^{-1})$ in der Gruppe, zu der das Primideal gehört, enthalten ist oder nicht. Nach \Go{\Here-s-2-172}{\S.\,172} ist dieser Unterschied dadurch bedingt, ob es irgend einen Exponenten $h$ giebt, für den die Congruenz
\[p^h \equiv -1 \pmod{m}\]
erfüllt ist, oder ob es keinen solchen Exponenten giebt.

Wir fassen das Ergebniss folgendermaassen zusammen:

2. \emph{Die von $q$ verschiedenen natürlichen Primzahlen $p$ zerfallen in zwei Arten $p_1, p_2$.}

\emph{Die erste Art $p_1$ ist dadurch charakterisirt, dass für irgend einen Exponenten $h$}
\[p_1^h \equiv -1 \pmod{m},\]
\emph{und diese Primzahlen zerfallen, wenn sie für den Modul $m$ zum Exponenten $f$ gehören und $\mu=ef$ gesetzt wird, im Körper $H_m$ in $e$ Primfactoren $\frac12 f^{\text{ten}}$ Grades.}

\emph{Ihre Primfactoren sind auch in $\Omega_m$ nicht weiter zerlegbar.}

\emph{Die Primzahlen der zweiten Art $p_2$ sind dadurch bestimmt, dass keine ihrer Potenzen nach dem Modul $m$ mit $-1$ congruent wird, und sie zerfallen im Körper $H_m$ in $\frac12 e$ Primfactoren $f^{\text{ten}}$ Grades. Ihre Primfactoren sind in $\Omega_m$ noch in je zwei Factoren zerlegbar.}

Bei den Primzahlen der ersten Art muss $f$ sicher eine gerade Zahl sein. Wenn $m$ ungerade ist, so genügt es auch, damit $p$ eine Primzahl von der ersten Art sei, dass sie zu einem geraden Exponenten gehöre; denn dann ist
\[(p^{\frac12 f}-1)(p^{\frac12 f}+1)\equiv 0 \pmod{m}.\]

Der erste dieser Factoren $p^{\frac12 f}-1$ ist aber nicht durch $m$ theilbar, weil sonst $p$ zum Exponenten $\frac12 f$ gehören würde. Folglich muss $p^{\frac12 f}+1$ durch $q$ theilbar sein. Hier können aber nicht beide Factoren $p^{\frac12 f}-1$ und $p^{\frac12 f}+1$ durch $q$ theilbar sein, weil sonst auch ihre Differenz, die $=2$ ist, durch $q$ theilbar wäre, und folglich ist $p^{\frac12 f}+1$ durch $m$ theilbar.

\NFolio{2}{645}Ist aber $m$ eine Potenz von 2, so ist die Congruenz
\[p^h \equiv -1 \pmod{m}\]
nur dann möglich, wenn $p \equiv -1 \pmod{m}$ ist. Denn jede gerade Potenz einer ungeraden Zahl ist $\equiv + 1 \pmod{8}$ und kann also nicht $\equiv -1 \pmod{m}$ sein. Ist aber $h$ ungerade, so ist
\[\frac{p^h + 1}{p + 1} = p^{h-1} - p^{h-2} + \cdots + 1\]
selbst ungerade, und folglich ist $p^h + 1$ durch keine höhere Potenz von 2 theilbar, als $p + 1$. Demnach können wir dem Satze 2. noch folgende nähere Bestimmung hinzufügen:

3. \emph{Wenn $m$ ungerade ist, so gehören die Primzahlen $p_1$ zu einem geraden, die Primzahlen $p_2$ zu einem ungeraden Exponenten.}

\emph{Ist $m$ gerade, so gehören die Primzahlen der Form $km - 1$ zur ersten und alle anderen ungeraden Primzahlen zur zweiten Art.}

\WSec{2}{178}{Die Einheiten des Körpers $H_m$.}{Die Einheiten des Körpers Hm.}
Die dem Körper $H_m$ angehörigen Einheiten sind von besonderer Wichtigkeit für die Anwendungen. Auf sie lassen sich auch die Einheiten des Körpers $\Omega_m$ zurückführen nach folgendem Satze:

1. \emph{Jede Einheit des Körpers $\Omega_m$ ist das Product einer Einheitswurzel und einer reellen Einheit des Körpers $\Omega_m$.}

Bezeichnen wir irgend eine Einheit des Körpers $\Omega_m$ mit $\mathcal{E}(r)$, so ist $\mathcal{E}(r^{-1})$ der conjugirt imaginäre Werth, der gleichfalls eine Einheit darstellt, und der Quotient $\mathcal{E}(r) : \mathcal{E}(r^{-1})$ ist wieder eine Einheit, deren absoluter Werth
\Weq{}{1}{\sqrt{\dfrac{\mathcal{E}(r)}{\mathcal{E}(r^{-1})}\ \dfrac{\mathcal{E}(r^{-1})}{\mathcal{E}(r)}}}
gleich 1 ist, und folglich ist dieser Quotient eine Einheitswurzel und mithin $= \pm r^h$, worin $h$ irgend ein ganzzahliger Exponent ist (\Go{\Here-s-2-175}{\S.\,175}, Satz 1., 2.). Wir haben also
\Weq{e-2-178-2}{2}{\mathcal{E}(r) = \pm r^h \mathcal{E}(r^{-1}).}

\NFolio{2}{646}Es ist nun im weiteren Beweise ein kleiner Unterschied zu machen, je nachdem $m$ ungerade oder gerade ist.

Ist $m$ zunächst \emph{ungerade}, so können wir in \Go{\Here-e-2-178-2}{(2)} den Exponenten $h$ gerade annehmen, da wir ihn nöthigenfalls durch $h + m$ ersetzen können. Ferner ist in der Formel \Go{\Here-e-2-178-2}{(2)} nur das obere Zeichen zulässig. Denn wenn das untere Zeichen stände, so würde folgen:
\[\mathcal{E}(r) \equiv \mathcal{E}(1) \equiv -\mathcal{E}(1), \quad 2\,\mathcal{E}(1) \equiv 0\ [\mathrm{mod}\ (1 - r)].\]

Nach \Go{\Here-s-2-169}{\S.\,169} ist aber $1 - r$ ein Theiler von $q$, also relativ prim zu 2, und daher ist $\mathcal{E}(1)$ und folglich auch $\mathcal{E}(r)$ durch $(1 - r)$ theilbar. Dies aber widerspricht der Voraussetzung, dass $\mathcal{E}(r)$ eine Einheit sein soll.

Demnach ergiebt sich aus \Go{\Here-e-2-178-2}{(2)}:
\[r^{-\frac{1}{2}h}\, \mathcal{E}(r) = r^{\frac{1}{2}h}\, \mathcal{E}(r^{-1}),\]
woraus folgt, dass $r^{-\frac{1}{2}h}\, \mathcal{E}(r)$ eine reelle Einheit ist. Bezeichnen wir sie mit $e(r)$, so ist also
\Weq{}{3}{\mathcal{E}(r) = r^{\frac{1}{2}h}\, e(r),}
woraus für diesen Fall das Theorem 1. bewiesen ist.

Wenn aber zweitens $m$ \emph{eine Potenz von 2 ist}, so ist $\mu = \tfrac{1}{2} m$ und $r^\mu = -1$, und zugleich mit $r$ ist $-r$ eine $m^{\text{te}}$ Einheitswurzel. Wenn wir nöthigenfalls $h$ durch $h + \tfrac{1}{2} m$ ersetzen, so können wir in \Go{\Here-e-2-178-2}{(2)} das obere Zeichen annehmen und setzen:
\Weq{e-2-178-4}{4}{\mathcal{E}(r) = r^h\, \mathcal{E}(r^{-1}).}

Es kommt jetzt darauf an, nachzuweisen, dass $h$ gerade sein muss.

Wenn wir $\mathcal{E}(r)$ durch die Basis $1, r, r^2, \ldots r^{\mu-1}$ darstellen, so ergiebt sich
\Weq{e-2-178-5}{5}{\mathcal{E}(r) = \sum\limits_{0,\,\mu-1}^{s} x_s\, r^s,}
worin die $x_s$ ganze rationale Zahlen sind. Nach \Go{\Here-e-2-178-4}{(4)} ist aber dann
\[\sum\limits_{0,\,\mu-1}^{s} x_s\, r^s = \sum\limits_{1,\,\mu-1}^{s} x_s\, r^{h-s},
\Sic{2x376}\]
und daraus folgt, dass $x_s = \pm x_{s'}$ ist, wenn $s + s' \equiv h \pmod{\mu}$. Ist nun $h$ \emph{ungerade}, so ist aus zwei so verbundenen Zahlen die eine gerade, die andere ungerade (da $\mu$ eine Potenz von 2 ist). Der Ausdruck \Go{\Here-e-2-178-5}{(5)} ergiebt also für $\mathcal{E}(r)$ ein Aggregat von Gliedern der Form
\[x_s\,(r^s \pm r^{s'}).\]

\NFolio{2}{647}Es ist aber $r^s \pm r^{s'} = r^s (1 \pm r^{h-2s}) = r^s (1 \mp r^{\mu+h-2s})$ immer durch $1 - r$ theilbar, und daraus würde folgen, dass $\mathcal{E}(r)$ durch $1 - r$, was keine Einheit ist, theilbar wäre, was dem Begriffe der Einheit widerspricht. Also ist die Annahme unzulässig, dass in der Formel \Go{\Here-e-2-178-4}{(4)} der Exponent $h$ ungerade sei, und wir können wie oben
\[\mathcal{E}(r) = r^{\tfrac12 h}\, e(r)\]
setzen, worin $e(r)$ eine reelle Einheit ist. Damit ist der Satz 1. bewiesen.

Wir wollen ein System von reellen Einheiten hervorheben: Nach \Go{\Here-s-2-169}{\S.\,169} sind die $\mu$ Grössen $1 - r^n$ alle unter einander associirt. Demnach ist der Quotient
\[\frac{1 - r^n}{1 - r^{n'}},\]
worin $n, n'$ zwei relative Primzahlen zu $m$ bedeuten, eine Einheit. Daraus leitet man aber, wenn
\[r = e^{\frac{2\pi i}{m}}\]
gesetzt wird, die reelle Einheit
\Weq{}{6}{\dfrac{\sin \dfrac{n\pi}{m}}{\sin \dfrac{n'\pi}{m}} = \dfrac{r^{\frac{n}{2}} - r^{-\frac{n}{2}}}{r^{\frac{n'}{2}} - r^{-\frac{n'}{2}}} = r^{\frac{n'-n}{2}}\, \dfrac{1 - r^n}{1 - r^{n'}}}
her. Ist $m$ gerade, so kann man $n' = n + \dfrac{m}{2}$ setzen, und erhält für diesen Fall die reellen Einheiten
\Weq{}{7}{\tau_n = \tang \dfrac{n\pi}{m},}
worin $n$ jede ungerade Zahl bedeuten kann.

Ersetzt man $n$ durch $\tfrac{1}{2} m - n$, so geht $\tau_n$ in den reciproken Werth über. Lässt man $n$ die Reihe der Zahlen
\[1,\ 3,\ 5,\ \cdots,\ \frac{m}{4} - 1\]
durchlaufen, so erhält $\tau_n$ lauter positive echt gebrochene Werthe.

\UnitStart{c-2-22}{2}{Abschnitt 22. Abel’sche Körper und Kreistheilungskörper.}{Band II, Abschnitt 22}
\NextFolio{2}{648}\ChapterHead{Zweiundzwanzigster Abschnitt.}{Abel'sche Körper und Kreistheilungskörper.}
\WSec{2}{179}{Einfache Abel'sche Körper.}{Einfache Abel’sche Körper.}
Wir wenden uns nun zu einer der interessantesten Anwendungen der Theorie der algebraischen Zahlen.

Es handelt sich um den Beweis des allgemeinen Satzes\footnote{Kronecker hat diesen Satz zuerst ausgesprochen, aber keinen vollständigen Beweis dafür veröffentlicht. Den ersten Beweis hat der Verfasser des vorliegenden Werkes in Bd.~8 der Acta Mathematica bekannt gemacht (1886). In neuester Zeit ist ein zweiter Beweis von Hilbert veröffentlicht, der sich auf die im neunzehnten Abschnitte entwickelten Sätze stützt (Nachrichten d. Gesellschaft d. Wissenschaften zu Göttingen, 1896, Heft 1).}:

I. \emph{Alle im absoluten Rationalitätsbereich Abel'schen Zahlkörper sind Kreistheilungskörper.}

Haben wir diesen Satz bewiesen, so gewinnen die Untersuchungen des dritten Abschnittes über Kreistheilungskörper ein erhöhtes Interesse, weil damit gezeigt ist, dass auf dem dort angegebenen Wege nicht nur alle Kreistheilungskörper, sondern alle Abel'schen Körper überhaupt gefunden werden.

Es sei $\Omega = R(x)$ ein Abel'scher Körper $m^{\text{ten}}$ Grades, d.\,h. ein Körper, der aus allen rationalen Functionen einer Wurzel $x$ einer irreduciblen Abel'schen Gleichung $m^{\text{ten}}$ Grades besteht, wenn als Rationalitätsbereich der Körper $R$ der rationalen Zahlen betrachtet wird. Die Galois'sche Gruppe $\mathfrak{G}$ dieser Gleichung, die also eine Abel'sche Gruppe ist und denselben Grad $m$ hat, wie der Körper $\Omega$, ist auch die Gruppe des Körpers $\Omega$.

Ist $x_1$ eine nicht primitive Zahl aus $\Omega$, so ist $\Omega_1 = R(x_1)$ gleichfalls ein Abel'scher Körper, den wir einen echten Theiler von $\Omega$ nennen und dessen Grad ein echter Theiler des Grades von $\Omega$ ist. Denn ist $\mathfrak{A}$ die Gruppe, zu der die Zahl $x_1$ \emph{gehört},
\NFolio{2}{649}so ist $\mathfrak{G}\,|\,\mathfrak{A}$ (\Go{\Here-s-2-4}{\S.\,4} dieses Bandes) die Gruppe des Körpers $\Omega_1$ und
dies ist zugleich mit $\mathfrak{G}$ eine Abel'sche Gruppe. Ein Theiler
von $\Omega$, der mit $\Omega$ von gleichem Grade ist, ist mit $\Omega$ identisch
(vgl. Bd.~I, \Go{\Here-s-1-144}{\S.\,144}, 149, 156).

Giebt es nun zwei nicht primitive Zahlen $x_1, x_2$ in $\Omega$ von
der Art, dass
\[\Omega = R(x_1, x_2)\]
gesetzt werden kann, so sind die Körper $\Omega_1 = R(x_1)$, $\Omega_2 = R(x_2)$
echte Theiler von $\Omega$, und $\Omega$ heisst aus den beiden Körpern
$\Omega_1, \Omega_2$ \emph{zusammengesetzt}.

Gestattet der Körper $\Omega$ keine solche Darstellung, so heisst
er \emph{einfach}.

Wenn also als bewiesen vorausgesetzt wird, dass $\Omega_1, \Omega_2$
Kreistheilungskörper sind, d.\,h. dass alle ihre Zahlen rational
durch Einheitswurzeln darstellbar sind, so folgt dasselbe für $\Omega$.

Wenn einer der Körper $\Omega_1, \Omega_2$ zerlegbar ist, so können
wir die Zerlegung wiederholen, und müssen, da die Grade abnehmende
ganze positive Zahlen sind, endlich zu einfachen Körpern
gelangen.

\emph{Das Theorem I. braucht also nur für einfache Abel'sche
Körper bewiesen zu werden}.

Es ist aber daran zu erinnern, dass die Zerlegbarkeit eines
Körpers $\Omega$ keineswegs schon aus der Existenz eines Theilers
folgt, und dass bei einem zerlegbaren Körper die Zerlegung in
einfache Körper auf ganz verschiedene Arten geschehen kann, so
dass bei den Körpern nicht die Gesetze der Theilbarkeit gelten,
wie im Gebiete der Zahlen.

Ein Kennzeichen für die Einfachheit eines Körpers können
wir aus seiner Gruppe ableiten.

Wenn die Gruppe $\mathfrak{G}$ zwei echte Theiler $\mathfrak{A}$ und $\mathfrak{B}$ von der
Art hat, dass jedes Element ein- und nur einmal aus einem Element
von $\mathfrak{A}$ und einem Element von $\mathfrak{B}$ zusammengesetzt werden
kann, so nennen wir die Gruppe $\mathfrak{G}$ zerlegbar in die beiden
Componenten $\mathfrak{A}, \mathfrak{B}$; $\mathfrak{G}$ ist also zerlegbar, wenn in dem nach der
Composition der Theile (\Go{\Here-s-2-4}{\S.\,4}) gebildeten Producte
\Weq{e-2-179-1}{1}{\mathfrak{G} = \mathfrak{A}\mathfrak{B}}
jedes Element von $\mathfrak{G}$ ein- und nur einmal erscheint. Der Grad
von $\mathfrak{G}$ ist dann gleich dem Producte der Grade von $\mathfrak{A}$ und $\mathfrak{B}$.

Giebt es solche Theiler nicht, so heisst die Gruppe $\mathfrak{G}$
unzerlegbar.

\NFolio{2}{650}Dann können wir den Satz beweisen:

1. \emph{Ist die Gruppe eines Abel'schen Körpers zerlegbar,
so ist auch der Körper zusammengesetzt.}

Nehmen wir, um dies zu beweisen, an, die Gruppe $\mathfrak{G}$ des
Körpers $\Omega$ sei nach der Formel \Go{\Here-e-2-179-1}{(1)} zerlegbar und $m, a, b$
seien die Grade von $\mathfrak{G},\Br  \mathfrak{A},\Br  \mathfrak{B}$. Wir nehmen eine zur Gruppe $\mathfrak{B}$
\emph{gehörige} Zahl $\xi$ des Körpers $\Omega$, die also durch die Substitutionen
von $\mathfrak{G}$ in $a$ verschiedene conjugirte Werthe übergeht und
ebenso eine zu $\mathfrak{A}$ gehörige $b$-werthige Zahl $\eta$. Wir können
dann eine Zahl
\[x = \alpha \xi + \beta \eta\]
mit \emph{rationalen} Zahlencoëfficienten $\alpha, \beta$ bilden, die $m$ verschiedene
conjugirte Werthe hat, und dann ist $\Omega = R(x)$. Also
ist $\Omega$ aus $R(\xi)$ und $R(\eta)$ zusammengesetzt (Bd.~I, \Go{\Here-s-1-143}{\S.\,143}).

Erinnern wir uns nun an die in \Go{\Here-s-2-9}{\S.\,9}, 10 dieses Bandes abgeleitete
Darstellung einer Abel'schen Gruppe durch eine Basis, so
ergiebt sich durch wiederholte Anwendung des eben Bewiesenen:

2. \emph{Jeder Abel'sche Körper $\Omega$ lässt sich aus solchen
zusammensetzen, deren Grad eine Primzahlpotenz
und deren Gruppe cyklisch ist. Die Grade
dieser zusammensetzenden Körper sind die Invarianten
der Gruppe von $\Omega$.}

Diese Sätze werden durch den folgenden ergänzt:

3. \emph{Ein Abel'scher Körper von Primzahlpotenzgrad
mit cyklischer Gruppe ist einfach.}

Wenn die Gruppe $\mathfrak{G}$ cyklisch ist, so lassen sich ihre Elemente
durch die Potenzen einer Basis, $G^\gamma$, darstellen, wenn $\gamma$
ein volles Restsystem nach dem Modul $m$ durchläuft. Wir erhalten
alle Theiler $\mathfrak{A}$ von $\mathfrak{G}$ dargestellt durch
\[\mathfrak{A} = G^{b\gamma},\]
wenn $b$ ein Theiler von $m$ ist und $\gamma$ ein volles Restsystem nach
dem Modul $a = m : b$ durchläuft.

Ist
\[\mathfrak{A}' = G^{b'\gamma}\]
ein zweiter Theiler von $\mathfrak{G}$ vom Grade $a'$ und ist
\[b' \leqq b, \quad a' \geqq a,\]
so ist, wenn wir jetzt annehmen, dass $m$ und mithin auch
$a, b, a', b'$ Potenzen einer Primzahl $q$ sind, $b'$ ein Theiler von $b$
und folglich $\mathfrak{A}$ ein Theiler von $\mathfrak{A}'$.

\NFolio{2}{651}Wenn also $\xi$ eine Zahl des Körpers $\Omega$ ist, die zu der
Gruppe $\mathfrak{A}$ gehört, so ist $\xi$ eine primitive Zahl des Körpers $b^{\text{ten}}$
Grades $R(\xi)$, und in diesem Körper ist auch jede Zahl $\xi'$ enthalten,
die die Substitutionen der Gruppe $\mathfrak{A}'$ gestattet. Sind
also $\mathfrak{A}, \mathfrak{B}$ und $\mathfrak{A}', \mathfrak{B}'$\Sic{2x377} echte Theiler von $\mathfrak{G}$, so ist $R(\xi)$ von $\Omega$
verschieden, und $R(\xi)$ wird durch Adjunction von $\xi'$ nicht erweitert.
Es kann also auch nicht $\Omega$ aus $R(\xi)$ und $R(\xi')$ zusammengesetzt
werden, wodurch 3. bewiesen ist.

\WSec{2}{180}{Die Resolventen.}{Die Resolventen.}
Nach dem, was jetzt bewiesen ist, können wir uns in den
weiteren Betrachtungen, die den Beweis des Satzes I. zum Ziele
haben, auf solche Abel'sche Körper beschränken, deren Grad
eine Primzahlpotenz und deren Gruppe cyklisch ist. Aus diesem
Grunde genügte es auch für die beabsichtigte Anwendung, dass
wir im vorigen Abschnitte uns auf die Betrachtung der Kreistheilungskörper
$\Omega_m$ beschränkt haben, in denen $m$ eine Primzahlpotenz
war. Wir behalten so viel als möglich die dort
gebrauchte Bezeichnung bei und setzen
\Weq{}{1}{m = q^{\varkappa},}
worin $q$ eine Primzahl, $\varkappa$ ein positiver Exponent ist, und in dem
Falle, dass $q = 2$ ist, nehmen wir $\varkappa > 1$ an. Mit $n$ bezeichnen
wir jede durch $q$ nicht theilbare Zahl. Es ist $r$ eine primitive
$m^{\text{te}}$ Einheitswurzel und $\Omega_m$ der Körper der rationalen Functionen
von $r$.

Es sei nun $\Omega = R(x)$ ein einfacher Abel'scher Körper $m^{\text{ten}}$
Grades, so dass $x$ Wurzel einer rationalen irreduciblen cyklischen
Gleichung $m^{\text{ten}}$ Grades ist. Bezeichnen wir die Wurzeln dieser
Gleichung in geeigneter Reihenfolge mit
\Weq{e-2-180-2}{2}{x_0, x_1, x_2, \ldots, x_{m-1},}
und nehmen $x_m = x_0$, $x_{m+1} = x_1, \ldots$ an, so ist
\[x_1 = \Phi(x_0), \quad x_2 = \Phi(x_1), \quad \ldots, \quad x_0 = \Phi(x_{m-1}),\]
worin $\Phi$ eine ganze Function mit rationalen Coëfficienten bedeutet,
und die Gruppe des Körpers $\Omega$ besteht aus den Potenzen
der Substitution $(x_0, x_1)$ oder aus den cyklischen Permutationen
\NFolio{2}{652}der Wurzeln \Go{\Here-e-2-180-2}{(2)}. Jede cyklische Function dieser Grössen ist
eine rationale Zahl. Was wir zu beweisen haben, ist, dass sich
die $x$ rational durch Einheitswurzeln ausdrücken lassen. Adjungiren
wir dem Körper $\Omega$ noch die $m^{\text{te}}$ Einheitswurzel $r$, so entsteht
ein Körper $R(x, r)$, der die beiden Körper $\Omega = R(x)$ und
$R(r) = \Omega_m$ als Theiler enthält.

\emph{Wenn eine Zahl} $\omega = \Phi(x, r)$ des Körpers $R(x, r)$ die
sämmtlichen Substitutionen $(x_0, x_1),\Br  (x_0, x_2),\Br  \ldots,\Br  (x_0, x_{m-1})$ gestattet,
so ist sie im Körper $\Omega_m$ enthalten; denn dann ist
\[m\,\omega = \Phi(x_0, r) + \Phi(x_1, r) + \cdots + \Phi(x_{m-1}, r),\]
und darin sind die Coëfficienten der Potenzen von $r$ nicht nur
cyklische, sondern sogar symmetrische Functionen der Wurzeln
\Go{\Here-e-2-180-2}{(2)}, also rationale Zahlen. Dies gilt selbst noch in dem
Falle, dass die Gleichung für $x$ durch Adjunction von $r$ reducirt
wird.

Dies wenden wir an auf die \emph{Resolventen}
\Weq{}{3}{(r, x_0) = x_0 + r x_1 + r^2 x_2 + \cdots + r^{m-1} x_{m-1},}
und allgemeiner, wenn $s$ einen beliebigen ganzzahligen Exponenten
bedeutet:
\Weq{}{4}{(r^s, x_0) = x_0 + r^s x_1 + r^{2s} x_2 + \cdots + r^{(m-1)s} x_{m-1}.}

Durch diese Resolventen lässt sich $x_0$ selbst wieder rational
ausdrücken, nämlich:
\Weq{}{5}{m x_0 = \sum\limits_{0,\,m-1}^{s} (r^s, x_0),}
und wenn wir also nachweisen können, dass alle diese Resolventen
$(r^s, x_0)$ Kreistheilungszahlen sind, so haben wir unser
Ziel erreicht. Wenn wir
\Weq{}{6}{(r^s, x_{\varkappa}) = x_{\varkappa} + r^s x_{\varkappa+1} + r^{2s} x_{\varkappa+2} + \cdots + r^{(m-1)s} x_{\varkappa+m-1}}
setzen, so geht $(r^s, x_{\varkappa})$ aus $(r^s, x_0)$ durch die Substitution
$(x_0, x_{\varkappa})$ hervor, und es besteht die fundamentale Relation
\Weq{e-2-180-7}{7}{r^{\varkappa s} (r^s, x_{\varkappa}) = (r^s, x_0).}

Alle diese Resolventen sind Zahlen des Körpers $R(x, r)$;
wir betrachten vorzugsweise die beiden folgenden Verbindungen:
\Weq{}{8}{(r^s, x_0)^m = \omega_s,}
\Weq{e-2-180-9}{9}{\Tight (r^s, x_0)^{-1} (r, x_0)^s = \alpha.}

\NFolio{2}{653}Diese beiden Zahlen gestatten, wie aus \Go{\Here-e-2-180-7}{(7)} unmittelbar hervorgeht, die Substitutionen $(x_0, x_\varkappa)$, und sind also Zahlen des Körpers $\Omega_m$.

Ist $n$ durch $q$ nicht theilbar, so kann wegen der Irreducibilität der Kreistheilungsgleichung keine von den Resolventen $(r^n, x_0)$ verschwinden, wenn sie nicht alle verschwinden; denn die Gleichung
\[(r, x_0)^m = 0\]
wäre eine Gleichung für $r$ mit rationalen Coëfficienten, die alle Substitutionen $(r, r^n)$ gestattet.

Ebenso kann keine der Resolventen $(r^s, x_0)$ verschwinden, wenn nicht die ganze Schaar verschwindet, in der $s$ einen bestimmten grössten gemeinschaftlichen Theiler mit $m$ hat.

Wenn alle $(r, x_0)$ verschwinden, so ist die Formel \Go{\Here-e-2-180-9}{(9)} nicht anwendbar. Dann können wir aber die Resolventen $(r^q, x_0)$ direct betrachten, die zu einem Körper vom Grade $m q^{-1}$ gehören, der aus
\[y_0 = x_0 + x_q + x_{2q} + \cdots + x_{m-q}
\Sic{2x378}\]
hervorgeht, und wenn auch diese Grössen verschwinden, so gehen wir zu den Resolventen $(r^{q^2}, x_0)$ über u.\,s.\,f.

Wenn aber $(r, x_0)$ nicht verschwindet, so lassen sich durch die Formel \Go{\Here-e-2-180-9}{(9)} alle $(r^s, x_0)$ rational durch $(r, x_0)$ und durch Kreistheilungszahlen darstellen.

Demnach ist es für unseren Zweck ausreichend, wenn wir beweisen können, dass die \emph{nicht verschwindenden Resolventen} $(r, x_0)$ \emph{Kreistheilungszahlen sind}.

Lassen wir $n$ ein volles System incongruenter, durch $q$ nicht theilbarer Zahlen durchlaufen, so ist
\[\sum n \equiv 0 \pmod{m},\]
denn die Zahlen $n$ zerfallen in Paare einander zu $m$ ergänzender Zahlen. Daraus folgt nach \Go{\Here-e-2-180-7}{(7)}, dass das Product
\Weq{e-2-180-10}{10}{\prod\limits^{n} (r^n, x_0) = a}
eine Zahl in $\Omega_m$ ist. Da aber diese Zahl sich überdies nicht ändert, wenn irgend eine der Substitutionen $(r, r^n)$ darin ausgeführt wird, so ist $a$ eine \emph{rationale Zahl}.

\NextFolio{2}{654}\WSec{2}{181}{Vorbereitung zum Beweis.}{Vorbereitung zum Beweis.}
Nach den Ausführungen des vorigen Paragraphen ist zum Beweis des grossen Theorems I nur noch der Nachweis erforderlich, dass die in $\Omega_m$ enthaltene Zahl
\[\omega = (r, x_0)^m\]
die $m^{\text{te}}$ Potenz einer Kreistheilungszahl ist.

1. \emph{Die wesentliche Eigenschaft der zu $\omega$ conjugirten Zahlen $\omega_n$, auf die sich der Beweis stützt, ist die, dass}
\Weq{e-2-181-1}{1}{\omega_n^{-1} \omega_1^n = \alpha^m}
\emph{die $m^{\text{te}}$ Potenz einer Zahl in $\Omega_m$ ist.}

Hierin kann $n$ jede durch $q$ nicht theilbare Zahl sein. Bilden wir von der rechten und linken Seite von \Go{\Here-e-2-181-1}{(1)} die Normen im Körper $\Omega_m$, so ergiebt sich, wenn wir die Norm der Zahl $\alpha$, die eine rationale Zahl ist, mit $a$ bezeichnen, da jedes $\omega_n$ dieselbe Norm wie $\omega$ hat,
\[N(\omega)^{n-1} = a^m.\]

Wenn nun $m$ ungerade ist, so können wir hierin $n = 2$ annehmen, und erhalten als \emph{Folgerung aus 1.}:

2. \emph{Die Norm von $\omega$ ist die $m^{\text{te}}$ Potenz einer rationalen Zahl}
\Weq{}{2}{N(\omega) = a^m.}

Ist $m$ eine Potenz von 2., so ist diese Folgerung nicht mehr zulässig. Es ergiebt sich dann aus 1. nur, dass $N(\omega)^2$ die $m^{\text{te}}$ Potenz einer rationalen Zahl ist. Gleichwohl müssen die Zahlen $\omega$, wie aus \Go{\Here-e-2-180-10}{(10) des vorigen Paragraphen} zu sehen ist, auch in diesem Falle noch der Bedingung 2. genügen, die dann aber nicht mehr von selbst schon in 1. enthalten ist, sondern als neue Eigenschaft hinzukommt.

\emph{Was wir zu beweisen haben, ist, dass aus 1. und 2. folgt, dass auch $\omega$ selbst die $m^{\text{te}}$ Potenz einer Kreistheilungszahl, wenn auch in einem höheren Körper, ist.}

Dazu ist aber erforderlich, die Zerlegung der Zahlen $\omega$ in ihre Primfactoren im Körper $\Omega_m$ zu untersuchen.

Die Primzahl $q$ ist, wie im \Go{\Here-s-2-169}{\S.\,169} nachgewiesen, mit der $\varphi(m)^{\text{ten}}$ Potenz einer in $\Omega_m$ existirenden Primzahl $\sigma = 1 - r$
\NFolio{2}{655}associirt. Ist also $\sigma^k$ die in $\omega$ enthaltene Potenz von $\sigma$, so setzen wir
\[\omega = \sigma^k \omega',\]
worin $\omega'$ mit der Primzahl $q$ theilerfremd ist. Die Bildung der Norm ergiebt nach 2.
\[a^m = q^k b,\]
worin $b$ eine rationale Zahl ist, die in einfachster Gestalt die Primzahl $q$ weder im Zähler noch im Nenner enthält. Daraus ergiebt sich aber, dass $k$ durch $m$ theilbar sein muss, und daraus das erste Resultat:

3. \emph{Der Exponent der in $\omega$ enthaltenen Primzahl $\sigma$ ist immer durch $m$ theilbar.}

Es sei nun ferner $p$ eine von $q$ verschiedene Primzahl und $\mathfrak{p}_\xi$ ein Primfactor von $p$ im Körper $\Omega_m$. Wir lassen $\xi$ die im \Go{\Here-s-2-172}{\S.\,172} in den verschiedenen Fällen näher bestimmte Zahlenreihe $\xi_1, \xi_2, \ldots, \xi_e$ durchlaufen, so dass
\Weq{e-2-181-3}{3}{p = \mathfrak{p}_{\xi_1}\mathfrak{p}_{\xi_2}\ldots\mathfrak{p}_{\xi_e}}
wird, und nehmen an, es sei $\mathfrak{p}_\xi^{k_\xi}$ die in $\omega$ enthaltene Potenz von $\mathfrak{p}_\xi$. Die in $\omega_n$ enthaltene Potenz von $\mathfrak{p}_{n\xi}$ ist dann $\mathfrak{p}_{n\xi}^{k_\xi}$, und wenn wir $n'$ aus der Congruenz
\Weq{}{4}{n n' \equiv 1 \pmod{m}}
bestimmen, so ist $\mathfrak{p}_\xi^{k_{n'\xi}}$ die in $\omega_n$ enthaltene Potenz von $\mathfrak{p}_\xi$. Demnach ist in
\Weq{}{5}{\omega_n^{-1} \omega_1^n \text{ die Potenz } \mathfrak{p}_\xi^{n k_\xi - k_{n'\xi}}}
enthalten, und wegen 1. muss der Exponent dieser Potenz durch $m$ theilbar sein.

Wir erhalten also für jedes durch $q$ nicht theilbare $n$ die Congruenz
\Weq{}{6}{n k_\xi \equiv k_{n'\xi} \pmod{m},}
in der wir nun auch $\xi$ durch $n\xi$ ersetzen können, wodurch sich
\Weq{e-2-181-7}{7}{n k_{n\xi} \equiv k_\xi \pmod{m}}
ergiebt. Nehmen wir hierin $\xi = 1$ und setzen dann $\xi, \xi'$ für $n, n'$ und $k$ für $k_1$, so folgt aus \Go{\Here-e-2-181-7}{(7)}
\Weq{e-2-181-8}{8}{k_\xi \equiv \xi' k \pmod{m},}
worin nun $k$ für alle $\xi$ denselben Werth hat und $\xi, \xi'$ durch die Congruenz
\[\xi \xi' \equiv 1 \pmod{m}\]
zusammenhängen.

\NFolio{2}{656}Nehmen wir $n = p$ an, so wird $\mathfrak{p}_{p\xi} = \mathfrak{p}_\xi$ (\Go{\Here-s-2-172}{\S.\,172}), also ist auch $k_{p\xi} = k_\xi$, und aus \Go{\Here-e-2-181-7}{(7)} und \Go{\Here-e-2-181-8}{(8)} folgt:
\Weq{e-2-181-9}{9}{k(p-1) \equiv 0 \pmod{m}.}

Hieraus ergeben sich nun wichtige Folgerungen: Wenn zunächst $p - 1$ nicht durch $q$ theilbar ist, so folgt, dass $k$ durch $m$ theilbar sein muss, und wir haben also den Satz:

4. \emph{Die Primfactoren einer Primzahl $p$, die nach dem Modul $q$ nicht mit 1 congruent ist, sind in $\omega$ nur in solchen Potenzen enthalten, deren Exponenten durch $m$ theilbar sind.}

Wenn in dem Falle, wo $m$ eine Potenz von 2 ist, $p - 1$ durch 2, aber nicht durch 4 theilbar ist, wenn also $p \equiv -1 \pmod{4}$ ist, so folgt aus \Go{\Here-e-2-181-9}{(9)} nur, dass $k$ durch $\tfrac{1}{2} m$, nicht aber, dass $k$ durch $m$ theilbar ist. Der Exponent der in $\omega$ enthaltenen Potenz von $\mathfrak{p}_\xi$ ist, von Vielfachen von $m$ abgesehen, gleich $k$, und wenn $k$ durch $m$ theilbar ist, so ist alles wie im Falle 4. Ist aber $k$ nur durch $\tfrac{1}{2} m$, nicht durch $m$ theilbar, also
\[k \equiv \tfrac{1}{2} m \pmod{m},\]
so ist $k - \tfrac{1}{2} m$ durch $m$ theilbar, und wir können mit Rücksicht auf die Zerlegung \Go{\Here-e-2-181-3}{(3)} den Satz so formuliren:

5. \emph{Ist $m$ eine Potenz von 2 und $p$ eine Primzahl congruent mit $-1$ nach dem Modul 4, so lässt sich der Exponent $h$ so bestimmen, dass alle Primfactoren von $p$ in}
\[\omega \sqrt{p}^{-hm}\]
\emph{nur zu solchen Potenzen enthalten sind, deren Exponent durch $m$ theilbar ist.}

Es sei endlich $p - 1$ durch $q$, oder, falls $m$ gerade ist, durch 4 theilbar. Ist $m_1$ der grösste gemeinschaftliche Theiler von $m$ und $p - 1$, und ist
\[m = m_1 m_2,\]
so muss $k$ nach \Go{\Here-e-2-181-9}{(9)} durch $m_2$ theilbar sein, und wenn wir
\[k = h m_2\]
setzen, so ist in $\omega$ nach \Go{\Here-e-2-181-8}{(8)} das Product enthalten:
\Weq{e-2-181-10}{10}{\left(\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'}\right)^{h m_2}.}
Ausserdem kommen in $\omega$ die Primfactoren $\mathfrak{p}_\xi$ nur noch in solchen Potenzen vor, deren Exponenten durch $m$ theilbar sind.

\NFolio{2}{657}In diesem Falle durchläuft nun $\xi$ nach \Go{\Here-s-2-172}{\S.\,172}, III ein volles
System durch $q$ nicht theilbarer Reste nach dem Modul $m_1$, und
wir können in \Go{\Here-e-2-181-10}{(10)} unter $\xi'$ die kleinste positive Lösung der
Congruenz
\[\xi\xi' \equiv 1 \pmod{m_1}\]
verstehen, weil, wenn wir die Exponenten $\xi'$ in \Go{\Here-e-2-181-10}{(10)} nach dem
Modul $m_1$ verändern, nur $m^{\text{te}}$ Potenzen der
Primfactoren $\mathfrak{p}$ hinzutreten.

Dann können wir auf das Product \Go{\Here-e-2-181-10}{(10)} das Kummer'sche
Theorem [\Go{\Here-e-2-174-16}{\S.\,174, (16)}] anwenden, indem wir dort $m$ durch $m_1$
ersetzen, und erhalten, wenn wir unter $r_1 = r^{m_2}$ eine
$m_1^{\text{te}}$ Einheitswurzel, unter den $\eta$ gewisse Perioden
der $p^{\text{ten}}$ Einheitswurzeln verstehen:
\[\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'} = (r_1, \eta)^{m_1},\]
und folglich
\Weq{}{11}{(\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'})^{hm_2} = (r_1, \eta)^{hm}.}

Demnach haben wir das Theorem:

6. \emph{Ist $p$ eine Primzahl und $p-1$ durch $q$, oder,
wenn $q=2$ ist, durch 4 theilbar, so lässt sich der positive
Exponent $h$ so bestimmen, dass die in $\Omega_m$ enthaltene Zahl}
\[\omega (r_1, \eta)^{-hm}\]
\emph{die Primfactoren von $p$ nur zu solchen Potenzen
enthält, deren Exponent durch $m$ theilbar ist.}

Es ist jetzt auch nicht mehr nöthig, den Satz 5. von dem
Satze 6. zu unterscheiden; denn für $m_1 = 2$ geht 6. in 5.
über, weil dann $r_1 = -1$ wird, und nach Bd.~I, \Go{\Here-s-1-171}{\S.\,171}
\[(r_1, \eta)^m = (-1, \eta)^m = \sqrt{p}^{\,m}\]
ist\footnote{In des Verfassers Abhandlung in Bd.~8 der Acta mathematica ist
es versäumt, den Fall des Satzes 5. besonders hervorzuheben.}.

Fassen wir das Ergebniss der Sätze 3. bis 6. in eine Formel
zusammen, so ergiebt sich, wenn $\varepsilon$ ein
Einheitsfunctional, $\varphi$ irgend ein Functional des Körpers
$\Omega_m$ bedeutet, und $p$ eine Reihe von Primzahlen durchläuft,
die congruent mit 1 nach dem Modul $q$ sind, worunter dieselbe
Primzahl $p$ auch mehrmals vorkommen kann,
\Weq{e-2-181-12}{12}{\omega = (r, x_0)^m = \varepsilon \varphi^m \prod\limits^{p} (r^{m_2}, \eta)^m.}

\NFolio{2}{658}Die in diesen Formeln vorkommenden Resolventen der Kreistheilung
$(r^{m_2}, \eta)$ sind Kreistheilungszahlen in einem höheren
Körper. Ihre $m^{\text{ten}}$ Potenzen sind aber im Körper
$\Omega_m$ enthaltene Zahlen, die durch die Substitution $(r, r^n)$
in
\[(r^{n m_2}, \eta)^m\]
übergehen. Ebenso sind die Verbindungen
\Weq{e-2-181-13}{13}{(r^{n m_2}, \eta)^{-1} (r^{m_2}, \eta)^n}
im Körper $\Omega_m$ enthalten [\Go{\Here-e-2-174-9}{\S.\,174, (9)}, \Go{\Here-e-2-174-11}{(11)}]. Diese
Resolventen sind specielle Fälle der allgemeinen Resolvente
$(r, x_0)$. Aus \Go{\Here-e-2-181-12}{(12)} erhalten wir, wenn wir mit $\varphi_n,
\varepsilon_n$ die conjugirten Functionale zu $\varphi$ und
$\varepsilon$ bezeichnen
\Weq{e-2-181-14}{14}{\omega_n = \varepsilon_n \varphi_n^m \prod\limits^{p} (r^{m_2 n}, \eta)^m.}

Diese Formel lehrt uns die wichtigsten Eigenschaften der
Functionale $\varphi_n$ und $\varepsilon_n$ kennen, zunächst:

7. \emph{Die Functionale $\varphi_n^m$ sind mit Zahlen des
Körpers $\Omega_m$ associirt, gehören also der Hauptclasse an
(\Go{\Here-s-2-152}{\S.\,152}).}

Nach 1. ist $\omega_n^{-1} \omega_1^n = \alpha^m$ die
$m^{\text{te}}$ Potenz einer Zahl $\Omega_m$\Sic{2x379}. Da auch die
Verbindungen \Go{\Here-e-2-181-13}{(13)} Zahlen in $\Omega_m$ sind, so können wir
\[\prod\limits^{p} (r^{m_2 n}, \eta)^{-1} (r^{m_2}, \eta)^n = \frac{\alpha}{\beta}\]
setzen, und erhalten aus \Go{\Here-e-2-181-14}{(14)}
\[\varepsilon_n^{-1} \varepsilon_1^n (\varphi_n^{-1} \varphi_1^n)^m = \beta^m,\]
worin $\beta$ eine Zahl in $\Omega_m$ ist.

Daraus geht hervor, dass das Product
\[\beta \varphi_n \varphi_1^{-n} = \varepsilon\]
ein Einheitsfunctional des Körpers $\Omega_m$ ist, und daraus
ergeben sich für die Functionale $\varphi_n$ und die
Einheitsfunctionale $\varepsilon_n$ die folgenden beiden Sätze:

8. \emph{Die conjugirten Functionale $\varphi_n$ haben die
Eigenschaft, dass alle Producte}
\[\varphi_n \varphi_1^{-n}\]
\emph{der Hauptclasse angehören.}

9. \emph{Die Einheitsfunctionale $\varepsilon_n$ haben die
Eigenschaft, dass die Producte}
\[\varepsilon_n \varepsilon_1^{-n} = \varepsilon^m\]
\emph{$m^{\text{te}}$ Potenzen von Einheitsfunctionalen sind.}

\NFolio{2}{659}Es kommt nun für den Beweis des Haupttheorems I. alles auf den
Beweis der beiden Sätze an, die aus den Eigenschaften der
Functionale $\varphi$ und $\varepsilon$ zu folgern sind:

A. \emph{Die Functionale $\varphi_n$ gehören der Hauptclasse an.}

Können wir dieses Lemma voraussetzen, so ist $\varphi_n$ mit
einer Zahl $\alpha_n$ associirt, und wir können die Formel \Go{\Here-e-2-181-14}{(14)}
mit etwas veränderter Bedeutung von $\varepsilon_n$ so
darstellen:
\Weq{e-2-181-15}{15}{\omega_n = \varepsilon_n \alpha_n^m \prod\limits^{p} (r^{m_2 n}, \eta)^m.}

In dieser Formel ist aber $\varepsilon_n$ eine \emph{numerische Einheit}
des Körpers $\Omega_m$, die dem Satze 9. genügt.

Können wir also aus dem Satze 9. noch das zweite Lemma
beweisen:

B. \emph{Eine numerische Einheit $\varepsilon_n$ des Körpers $\Omega_m$, die dem Satze 9. genügt, ist die $m^{\text{te}}$ Potenz einer Einheit in $\Omega_m$, multiplicirt mit einer Potenz von $r$;}

\noindent so können wir in \Go{\Here-e-2-181-15}{(15)} die $m^{\text{te}}$ Wurzel ziehen, und
erhalten, wenn mit $\varrho$ eine Einheitswurzel von
möglicherweise höherem Grade als $m$ und mit $\alpha$ eine
Zahl des Körpers $\Omega_m$ bezeichnet wird:
\Weq{}{16}{(r, x_0) = \varrho \alpha \prod\limits^{p} (r^{m_2}, \eta),}
wo nun rechts lauter Kreistheilungszahlen stehen und wodurch
daher das Theorem I. erwiesen ist.

\WSec{2}{182}{Beweis des ersten Hülfssatzes für ein ungerades $m$.}{Beweis des ersten Hülfssatzes für ein ungerades m.}
Wir haben im vorigen Paragraphen den Beweis des Theorems I. von
zwei Hülfssätzen abhängig gemacht, deren Beweis nun ferner
zu suchen ist.

Wir formuliren den ersten dieser Hülfssätze so:

a) \emph{Ist $\varphi_n$ ein System von Null verschiedener
conjugirter Functionale des Körpers $\Omega_m$, von denen
bekannt ist, dass}
\[\varphi_n^m \text{ und } \varphi_n^{-1} \varphi_1^n\]
\emph{der Hauptclasse angehören, so gehören die
Functionale $\varphi$ selbst der Hauptclasse an.}

\NFolio{2}{660}Der Satz wird bewiesen sein, wenn von irgend einer Potenz
$\varphi^k$ von $\varphi$, deren Exponent nicht durch $q$ theilbar
ist, bewiesen werden kann, dass sie der Hauptclasse angehört.
Denn sind $\alpha, \beta$ Zahlen in $\Omega_m$ und ist
\[\varphi^m = \varepsilon' \alpha, \quad \varphi^k = \varepsilon'' \beta,\]
so können wir die ganzen rationalen Zahlen $x, y$ so bestimmen,
dass
\[mx + ky = 1\]
wird, und dann wird
\[\varphi = \varphi^{mx} \varphi^{ky} = \varepsilon''' \alpha^x \beta^y,\]
also ist auch, wenn $\varepsilon',\Br  \varepsilon'',\Br  \varepsilon'''$
Einheiten sind, $\varphi$ selbst mit einer Zahl associirt.

Nach dem heutigen Stande der Sache ist der Beweis für ein
gerades $m$ auf einem ganz anderen Wege zu führen, als für
ein ungerades, und wir beschäftigen uns also zunächst mit dem
leichteren Falle des ungeraden $m$\footnote{Vgl. übrigens den neuen Beweis von Hilbert, bei
dem der Unterschied zwischen geradem und ungeradem $m$ weit mehr
zurücktritt (\Go{\Here-f-2-648}{S.~648}).}.

Die in a) über $\varphi_n$ gemachten Voraussetzungen können
wir, wenn $\alpha, \beta$ wieder irgend welche Zahlen des
Körpers $\Omega_m$ und $\varepsilon$ Einheitsfunctionale
bedeuten, durch die beiden Formeln ausdrücken:
\Weq{e-2-182-1}{1}{\varphi_n^m = \varepsilon \beta,}
\Weq{e-2-182-2}{2}{\Tight \varphi_n = \varepsilon \alpha \varphi_1^n.}

Wir werden nun die Aufgabe schrittweise lösen.

Ist zunächst, wie früher, $\sigma$ der in $q$ enthaltene
Primfactor, der eine in $\Omega_m$ existirende Zahl ist, und
$\sigma^k$ die in $\varphi$ enthaltene Potenz von $\sigma$, so
setzen wir
\Weq{}{3}{\varphi = \sigma^k \psi,}
worin $\psi$ ein zu $q$ theilerfremdes Functional bedeutet, das
denselben Bedingungen \Go{\Here-e-2-182-1}{(1)}, \Go{\Here-e-2-182-2}{(2)} wie $\varphi$ genügt, und wenn
eines von beiden in die Hauptclasse gehört, so gilt das auch
vom anderen. Der Satz a) braucht also nur noch unter der
Voraussetzung bewiesen zu werden, dass $\varphi$ theilerfremd zu
$q$ ist.

Es sei nun $p$ eine von $q$ verschiedene Primzahl, die in
Primfactoren zerlegt den Ausdruck hat:
\Weq{e-2-182-4}{4}{p = \prod\limits^{\xi} \mathfrak{p}_\xi,}
\NFolio{2}{661}worin $\xi$ die in \Go{\Here-s-2-172}{\S.\,172} näher bestimmte Zahlenreihe durchläuft.
Es möge $\mathfrak{p}_\xi^{k_\xi}$ die in $\varphi$ enthaltene Potenz von
$\mathfrak{p}_\xi$ sein, so dass, wenn wir
\[\varphi = \chi \prod\limits^{\xi} \mathfrak{p}_\xi^{k_\xi}\]
setzen, $\chi$ theilerfremd zu $p$ und mit keinen anderen Primzahlen verwandt
ist (s. den Schluss von \Go{\Here-s-2-173}{\S.\,173}), als $\varphi$ selbst. Daraus ergiebt sich
\Weq{e-2-182-5}{5}{\varphi_n = \chi_n \prod\limits^{\xi} \mathfrak{p}_{n\xi}^{k_\xi},}
und hierin lassen wir $n$ abermals die Reihe der Zahlen $\xi$ durchlaufen.
Setzen wir noch
\[\psi = \prod\limits^{\xi} \chi_\xi,\]
so ist auch $\psi$ theilerfremd zu $p$ und mit keinen anderen Primzahlen
verwandt als $\varphi$, und wir erhalten aus \Go{\Here-e-2-182-5}{(5)} mit Benutzung von \Go{\Here-e-2-182-4}{(4)}:
\Weq{}{6}{\prod\limits^{\xi} \varphi_\xi = \psi\, p^{\Sigma k_\xi},}
und daraus ergiebt sich, dass das Functional $\psi$ denselben beiden
Bedingungen \Go{\Here-e-2-182-1}{(1)}, \Go{\Here-e-2-182-2}{(2)} genügt, wie $\varphi$.

Es zeigt sich ferner, dass, wenn die $\varphi_\xi$ in der Hauptclasse
liegen, auch $\psi$ in der Hauptclasse enthalten ist.

Wenn aber $p-1$ nicht durch $q$ theilbar ist, so können wir
auch das Umgekehrte schliessen.

Denn nach \Go{\Here-e-2-182-2}{(2)} ist $\varphi_\xi$ äquivalent mit $\varphi^\xi$ und folglich ist:
\[\begin{gathered}
\prod\limits^{\xi} \varphi_\xi \ \text{äquivalent}\ \varphi^{\Sigma\xi}, \\
\text{äquivalent}\ \psi,
\end{gathered}\]
und wenn $\psi$ mit einer Zahl associirt ist, so gilt dasselbe
von $\varphi^{\Sigma\xi}$. Nach dem Satze \Go{\Here-s-2-172}{\S.\,172} ist aber, wenn $p-1$ nicht
durch $q$ theilbar ist, $\sum \xi$ auch nicht durch $q$ theilbar, und folglich
ist auch $\varphi$ selbst in der Hauptclasse enthalten.

Diese Betrachtung können wir nun, wenn $\psi$ noch mit
weiteren Primzahlen, die nach dem Modul $q$ nicht mit 1 congruent
sind, verwandt ist, wiederholen, und kommen so zu dem
Satze:

\emph{Der Satz a) ist allgemein bewiesen, wenn er
unter der Voraussetzung bewiesen werden kann,
dass $\varphi$ nur mit solchen Primzahlen verwandt ist,
die nach dem Modul $q$ mit 1 congruent sind.}

\NFolio{2}{662}Machen wir diese Voraussetzung über die Functionale $\varphi_n$, so
können wir das Kummer'sche Theorem in der Fassung des
\Go{\Here-s-2-174}{\S.\,174}, 3. anwenden.

Wir bezeichnen in der Folge mit $\varepsilon$ Einheitsfunctionale, auf
deren genauere Kenntniss nichts ankommt, und setzen
\Weq{e-2-182-7}{7}{\Phi_n = \prod\limits^{t} \varphi_{nt'}^{t} = \varepsilon\, \vartheta_n^m,}
wenn $t$ die durch $q$ nicht theilbaren Reste von $m$, die kleiner
als $m$ sind, durchläuft, und $t'$ durch $t\,t' \equiv 1 \pmod{m}$ bestimmt
ist. Dann ist $\vartheta_n$ eine Kreistheilungszahl in einem höheren
Körper, deren $m^{\text{te}}$ Potenz in $\Omega_m$ enthalten ist und die der zweiten
Bedingung genügt, dass
\Weq{e-2-182-8}{8}{\vartheta_n^{-1} \vartheta_1^n = \alpha}
eine Zahl des Körpers $\Omega_m$ ist.

Wir führen nun ein vielfach gebrauchtes Zeichen ein, indem
wir unter $E(x)$ die grösste ganze Zahl verstehen, die in der
reellen Zahl $x$ enthalten ist, und unter $(x)$ den Rest, der stets
ein echter Bruch ist, und, wenn $x$ selbst eine ganze Zahl sein
sollte, gleich Null zu setzen ist. Dann ist
\Weq{e-2-182-9}{9}{x = E(x) + (x).}

Ist $x$ eine ganze Zahl, so ist nach dieser Bezeichnungsweise
\[m \left(\frac{x}{m}\right)\]
auch eine ganze Zahl, und zwar der kleinste positive Rest der
Theilung von $x$ durch $m$.

In der Formel \Go{\Here-e-2-182-7}{(7)} ist der Index der Functionale $\varphi$ nur
nach dem Modul $m$ bestimmt. Der Exponent aber ist auf seinen
kleinsten Rest nach dem Modul $m$ reducirt. Ersetzen wir also
in \Go{\Here-e-2-182-7}{(7)} den Index $t'$ durch $n' t'$, so muss $t$ durch den Rest der
Division von $n t$ durch $m$, d.\,h. [nach \Go{\Here-e-2-182-9}{(9)}] durch
\[m \left(\frac{n t}{m}\right) = n t - m E\left(\frac{n t}{m}\right)\]
ersetzt werden, und wir können setzen
\[\Phi_n = \prod\limits^{t} \varphi_{t'}^{\,n t - m E\left(\frac{n t}{m}\right)} = \varepsilon\, \vartheta_n^m,\]
andererseits ist
\[\Phi_1 = \prod\limits^{t} \varphi_{t'}^{t} = \varepsilon\, \vartheta_1^m,\]
\NFolio{2}{663}also nach \Go{\Here-e-2-182-8}{(8)}
\Weq{}{10}{\Phi_1^n \Phi_n^{-1} = \prod\limits^{t} \varphi_{t'}^{\,m E\left(\frac{n t}{m}\right)} = \varepsilon\, \alpha^m.}
Hiernach ist der Quotient
\[\left(\frac{\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)}}{\alpha}\right)^m\]
ein Einheitsfunctional, und da er zugleich die $m^{\text{te}}$ Potenz eines
Functionals in $\Omega_m$ ist, so ist die Basis dieser Potenz auch eine
Einheit, d.\,h. es ist
\[\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)} = \varepsilon \alpha,\]
und es gehört dies Product der Hauptclasse an. Nun ist aber
nach unserer Voraussetzung
\[\varphi_{t'}\ \text{äquivalent mit}\ \varphi^{t'},\]
und daher ist
\[\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)}\ \text{äquivalent mit}\ \varphi^{\sum\limits^{t} t' E\left(\frac{n t}{m}\right)},\]
und dies gilt für jedes beliebige durch $q$ nicht theilbare $n$.

Können wir also nachweisen, dass sich $n$ so bestimmen
lässt, dass auch die Summe
\[S_n = \sum\limits^{t} t' E\left(\frac{n t}{m}\right)\]
durch $q$ nicht theilbar ist, so haben wir das Theorem a) bewiesen.

Wir wollen zunächst eine Umformung der Summe $S_n$ vornehmen,
durch die die Frage auf den weit einfacheren Fall
zurückgeführt wird, in dem $m$ eine Primzahl ist.

Wir setzen, wenn $m$ eine höhere als die erste Potenz von
$q$ ist,
\[m = q m', \quad t = t_1 + q t_2, \quad
\begin{aligned}
t_1 &= 1, 2, \dots, q-1 \\
t_2 &= 0, 1, \dots, m'-1.
\end{aligned}\]

Darin ist $m'$ noch eine Potenz von $q$, der Summationsbuchstabe
$t_1$ durchläuft die Zahlenreihe $1, 2, \dots, q-1$, und $t_2$
die Zahlenreihe $0, 1, 2, \dots, m'-1$. Wir bestimmen $t_1'$ aus der
Congruenz
\[t_1 t_1' \equiv 1 \pmod{q}\]
und erhalten
\[t' \equiv t_1' \pmod{q}.\]

\NFolio{2}{664}Es ist dann
\Weq{}{11}{S_n = \sum\limits^{t} t' E\left(\frac{t n}{m}\right) \equiv \sum\limits^{t_1} t_1' \sum\limits^{t_2} E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right) \pmod{q}.}

Wir nehmen jetzt $n < q$ an, also auch $n t_1 < m$, so dass
$n t_1 : m$ ein echter Bruch ist. Dann ist
\[\begin{aligned}
\text{a)} \quad E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right)
  &\quad \text{entweder}\quad = E\left(\frac{n t_2}{m'}\right) \\
\text{b)} \quad
  &\quad \text{oder}\quad = E\left(\frac{n t_2}{m'}\right) + 1,
\end{aligned}\]
und zwar tritt der Fall b) nur dann ein, wenn zwischen
\[\frac{n t_2}{m'}\ \text{und}\ \frac{n t_2}{m'} + \frac{n t_1}{m}\]
eine ganze Zahl liegt. Dies ist aber nur dann der Fall, wenn
der Unterschied zwischen $n t_2 : m'$ und der nächst grösseren
ganzen Zahl kleiner als $n t_1 : m$ ist, also wenn
\Weq{e-2-182-12}{12}{E\left(\frac{n t_2}{m'}\right) + 1 - \frac{n t_2}{m'} < \frac{n t_1}{m}.}

Lassen wir in dem Ausdrucke auf der linken Seite von \Go{\Here-e-2-182-12}{(12)}
\Weq{e-2-182-13}{13}{E\left(\frac{n t_2}{m'}\right) + 1 - \frac{n t_2}{m'}}
$t_2$ alle seine Werthe durchlaufen, so erhalten wir lauter positive,
die Einheit nicht übersteigende rationale Brüche mit dem
Nenner $m'$, von denen keine zwei einander gleich sind. Denn
wären zwei der Werthe, die aus \Go{\Here-e-2-182-13}{(13)} durch Substitution von
$t_2', t_2''$ für $t_2$ entstehen, einander gleich, so müsste $\dfrac{n(t_2' - t_2'')}{m'}$ eine
ganze Zahl sein, was, da $n$ relativ prim zu $m'$ und $t_2' - t_2''$ kleiner
als $m'$ ist, nicht sein kann. Die Ausdrücke \Go{\Here-e-2-182-13}{(13)} durchlaufen
daher in irgend einer Reihenfolge die Zahlenwerthe
\Weq{e-2-182-14}{14}{\frac{1}{m'}, \frac{2}{m'}, \dots, \frac{m'-1}{m'}, 1,}
und wenn $a$ einen beliebigen positiven Bruch bedeutet, so ist
$E(m' a)$ die Anzahl der Zahlen der Reihe \Go{\Here-e-2-182-14}{(14)}, die nicht grösser
als $a$ sind. Nach \Go{\Here-e-2-182-12}{(12)} ist daher die Anzahl der Werthe von $t_2$,
für die der Fall b) eintritt, gleich $E\left(\dfrac{n t_1}{q}\right)$, und es ergiebt sich
\[\sum\limits^{t_2} E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right) = \sum\limits^{t_2} E\left(\frac{n t_2}{m}\right) + E\left(\frac{n t_1}{q}\right).
\Sic{2x380}\]

\NFolio{2}{665}Um $S_n$ zu bilden, multipliciren wir diese Gleichung mit $t_1'$ und
summiren. Dadurch ergiebt sich
\[S_n \equiv \sum\limits^{t_1'} t_1' \sum\limits^{t_2} E\left(\frac{n t_2}{m}\right)
+ \sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right) \pmod{q}.
\Sic{2x381}\]

Darin ist nun $\sum t_1' = \sum t_1 \equiv 0 \pmod{q}$, weil die $t_1$
paarweise die Summe $q$ ergeben, und es folgt:
\Weq{e-2-182-15}{15}{S_n \equiv \sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right) \pmod{q}.}

Die Summe, die hier auf der rechten Seite steht, ist ebenso gebildet,
wie $S_n$ selbst in dem Falle, wo $m$ eine Primzahl ist. Für diesen
Fall ergiebt sich aber
\[\frac{n t_1}{q} = E\left(\frac{n t_1}{q}\right) + \left(\frac{n t_1}{q}\right)\]
\[\Tight \frac{(q-n) t_1}{q} = E\left(\frac{(q-n) t_1}{q}\right) + \left(\frac{(q-n) t_1}{q}\right),\]
und daraus durch Addition
\[t_1 = E\left(\frac{n t_1}{q}\right) + E\left(\frac{(q-n) t_1}{q}\right)
+ \left(\frac{n t_1}{q}\right) + \left(\frac{(q-n) t_1}{q}\right),\]
und dabei kann die Summe der beiden positiven echten Brüche, die
doch eine ganze Zahl sein muss, nur den Werth 1 haben. Es folgt also
\[E\left(\frac{n t_1}{q}\right) + E\left(\frac{(q-n) t_1}{q}\right) = t_1 - 1,\]
und daraus durch Multiplication mit $t_1'$ und Summation über alle
Werthe von $t_1$ von 1 bis $q - 1$
\[\sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right)
+ \sum\limits^{t_1} t_1' E\left(\frac{(q-n) t_1}{q}\right) \equiv -1 \pmod{q}.\]

Folglich können sicher nicht beide Summen auf der linken Seite durch
$q$ theilbar sein. Dann zeigt der Ausdruck \Go{\Here-e-2-182-15}{(15)}, dass von den beiden
Summen $S_n$ und $S_{q-n}$ gewiss eine durch $q$ untheilbar ist.

Dies aber war zu beweisen.

\NextFolio{2}{666}\WSec{2}{183}{Beweis des zweiten Hülfssatzes für ein ungerades $m$.}{Beweis des zweiten Hülfssatzes für ein ungerades m.}
Das zweite Lemma, was nach \Go{\Here-s-2-181}{\S.\,181} noch zu beweisen ist, ist
folgendes:

2. \emph{Ist $\varepsilon_n$ ein System conjugirter numerischer
Einheiten des Körpers $\Omega_m$, das der Bedingung genügt, dass}
\Weq{e-2-183-1}{1}{\varepsilon_n \varepsilon_1^{-n} = \mathcal{E}^m}
\emph{die $m^{\text{te}}$ Potenz einer Einheit in $\Omega_m$ ist,
so sind die $\varepsilon_n$ selbst $m^{\text{te}}$ Potenzen von
Einheiten in $\Omega_m$, multiplicirt mit einer Einheitswurzel der
Form $r^{nk}$.}

Auch dieser Beweis ist für den Fall eines ungeraden $m$ ganz
elementar. Wir betrachten daher hier zunächst diesen Fall.

Nach \Go{\Here-s-2-178}{\S.\,178}, 1. können wir jede Einheit des Körpers $\Omega_m$
in der Form darstellen:
\Weq{e-2-183-2}{2}{\varepsilon = \pm r^k \mathcal{E}(r), \quad \varepsilon_n = \pm r^{nk} \mathcal{E}(r^n),}
worin $\mathcal{E}(r)$ eine \emph{reelle Einheit des Körpers} $\Omega_m$
ist. Es genügt also $\mathcal{E}(r)$ der Bedingung
\Weq{}{3}{\mathcal{E}(r) = \mathcal{E}(r^{-1}),}
woraus sich nach \Go{\Here-e-2-183-2}{(2)} ergiebt:
\Weq{e-2-183-4}{4}{\varepsilon_1 \varepsilon_{-1} = \mathcal{E}(r)^2;}
aus \Go{\Here-e-2-183-1}{(1)} aber findet sich, wenn man $n = -1$ setzt,
\[\varepsilon_1 \varepsilon_{-1} = \mathcal{E}^m,\]
d.\,h. die linke Seite von \Go{\Here-e-2-183-4}{(4)} ist die $m^{\text{te}}$ Potenz einer
Einheit in $\Omega_m$, und es ist also auch
\Weq{e-2-183-5}{5}{\mathcal{E}(r)^2 = \mathcal{E}^m}
die $m^{\text{te}}$ Potenz einer solchen Einheit.

Da nun $m$ ungerade ist, so lässt sich die ganze rationale Zahl $x$
so bestimmen, dass
\Weq{e-2-183-6}{6}{2 x + m = 1}
wird, und daraus folgt
\[\mathcal{E}(r) = \mathcal{E}(r)^{2x} \mathcal{E}(r)^m.\]
\NFolio{2}{667}Wenn wir also nach \Go{\Here-e-2-183-5}{(5)}
\[\mathcal{E}^x \mathcal{E}(r) = e(r)\]
setzen, so folgt
\Weq{e-2-183-7}{7}{\mathcal{E}(r) = e(r)^m.}

Durch \Go{\Here-e-2-183-7}{(7)} ist aber der Satz 2. bewiesen und damit zugleich für \emph{ein
ungerades $m$ das ganze Theorem I}.

Auch dieser Schluss versagt für ein gerades $m$, weil dann die
Gleichung \Go{\Here-e-2-183-6}{(6)} nicht mehr lösbar ist.

\WSec{2}{184}{Vorläufiges über den Fall eines geraden $m$.}{Vorläufiges über den Fall eines geraden m.}
Für den Fall, dass $m$ eine Potenz von 2 ist, schlagen wir einen
ganz anderen Weg ein, über den hier zunächst einige vorläufige
Bemerkungen Platz finden mögen.

Wir haben schon im \Go{\Here-s-2-182}{\S.\,182} gesehen, dass das erste Lemma bewiesen
ist, wenn wir nachweisen können, dass irgend eine Potenz von
$\varphi$, deren Exponent nicht durch $q$ theilbar ist, zur
Hauptclasse gehört. Dabei ist von den beiden Eigenschaften des
Functionals $\varphi$ nur die erste benutzt, dass die $m^{\text{te}}$
Potenz von $\varphi$ in der Hauptclasse enthalten ist.

Nun kennen wir nach den allgemeinen Sätzen in \Go{\Here-s-2-154}{\S.\,154} in jedem
Körper einen Exponenten $h$, nämlich die Anzahl der
Idealclassen, für den $\varphi^h$ zur Hauptclasse gehört, wenn
$\varphi$ ein beliebiges Functional in diesem Körper ist.

Wenn wir also beweisen können, dass die \emph{Classenzahl $h$ im Körper
$\Omega_m$, wenn $m$ eine Potenz von 2 ist, eine ungerade Zahl ist,}
so ist damit ohne alles Weitere das Lemma 1. bewiesen.

Dies soll das Ziel unserer Betrachtungen in den nächsten
Abschnitten sein.

In Bezug auf das zweite Lemma liegt die Sache ähnlich. Hier kann
man aus den Voraussetzungen in \Go{\Here-s-2-183}{\S.\,183}, 2. ganz wie oben die Formel
\Go{\Here-e-2-183-5}{\S.\,183, (5)} herleiten, aus der aber nur zu schliessen ist, dass
$\mathcal{E}(r)$ die $\frac{1}{2} m^{\text{te}}$ Potenz einer
reellen Einheit $e(r)$ ist.

Nehmen wir also das erste Lemma als bewiesen an, so ergiebt die
Formel \Go{\Here-e-2-181-14}{\S.\,181, (14)}:
\Weq{e-2-184-1}{1}{(r^n, x_0) = \varrho_n \sqrt{e(r^n)}\ \alpha_n\ \prod(r^{m_2 n}, \eta),}
\NFolio{2}{668}worin $\varrho_n$ eine Einheitswurzel vom Grade $m^2$, und $\alpha_n$
eine Zahl in $\Omega_m$ ist, und es wäre noch zu beweisen, dass
$e(r^n)$ das \emph{Quadrat einer Einheit} in $\Omega_m$ ist.

Da $e(r)$ eine reelle Einheit ist, so ist
\Weq{}{2}{e(r^n) = e(r^{-n}),}
und wir wollen noch festsetzen, dass das Vorzeichen der Wurzel so
bestimmt sei (was wir bei passender Annahme über $\varrho_n$ immer
annehmen können), dass
\Weq{}{3}{\sqrt{e(r^n)} = \sqrt{e(r^{-n})}.}

Das Product $(r^n, x_0)\,(r^{-n}, x_0)$ ist nach der Voraussetzung
eine Zahl des Körpers $\Omega_m$, die sich durch die Substitution
$(r, r^{-1})$ nicht ändert, d.\,h. eine reelle Zahl. Ferner ist
nach \Go{\Here-e-2-174-5}{\S.\,174, (5)}
\[(r^{m_2 n}, \eta)\,(r^{-m_2 n}, \eta) = \pm p,\]
also gleichfalls reell. Ebenso ist $\alpha_n \alpha_{-n}$ reell, und
daraus ergiebt sich nach \Go{\Here-e-2-184-1}{(1)}, dass
\[\varrho_n \varrho_{-n} = \frac{(r^n, x_0)\,(r^{-n}, x_0)}
{e(r^n)\ \alpha_n \alpha_{-n}\ \prod(r^{m_2 n}, \eta)\,(r^{-m_2 n}, \eta)}\]
eine reelle Zahl ist, die, weil sie eine Einheitswurzel ist, nur $=
\pm 1$ sein kann.

Nun können wir in der hieraus für $n = 1$ sich ergebenden
Gleichung
\[(r, x_0)\,(r^{-1}, x_0) = \pm\ e(r)\ \alpha_1 \alpha_{-1}\ \prod(\pm p)\]
jede Substitution $(r, r^n)$ ausführen, woraus hervorgeht, dass das
Zeichen von $\varrho_n \varrho_{-n}$ von $n$ unabhängig ist, dass
also
\Weq{e-2-184-4}{4}{\varrho_n \varrho_{-n} = \varrho_1 \varrho_{-1} = \pm 1}
ist. Nun leiten wir aus \Go{\Here-e-2-184-1}{(1)} weiter her:
\Weq{e-2-184-5}{5}{\varrho_n \varrho_1^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n}
= \frac{(r^n, x_0)\,(r, x_0)^{-n}}
{\alpha_n \alpha_1^{-1}\ \prod(r^{m_2 n}, \eta)\,(r^{m_2}, \eta)^{-n}},}
und die rechte Seite ist eine Zahl des Körpers $\Omega_m$. Die
linke Seite zeigt aber, dass es eine Einheit ist, und wir können
demnach, wenn $\mathcal{E}(r)$ eine reelle Einheit bedeutet,
\Weq{e-2-184-6}{6}{\varrho_n \varrho_1^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n} = r^k \mathcal{E}(r)}
setzen. Substituiren wir diesen Werth in die Formel \Go{\Here-e-2-184-5}{(5)} und machen
die Substitution $(r, r^{-1})$, so ergiebt sich
\Weq{e-2-184-7}{7}{\varrho_{-n} \varrho_{-1}^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n} = r^{-k} \mathcal{E}(r),}
\NFolio{2}{669}und durch Multiplication von \Go{\Here-e-2-184-6}{(6)} und \Go{\Here-e-2-184-7}{(7)} mit Rücksicht auf \Go{\Here-e-2-184-4}{(4)}
\Weq{e-2-184-8}{8}{e(r^n)\, e(r)^{-n} = \mathcal{E}(r)^2.}

In unseren Betrachtungen über die Classenzahl wird sich noch der Satz ergeben:

\emph{Eine Einheit $e(r)$ des reellen Körpers $H_m$, die mit allen ihren Conjugirten positiv ist, ist das Quadrat einer Einheit im Körper $H_m$.}

Die Formel \Go{\Here-e-2-184-8}{(8)} zeigt aber, dass der Einheit $\pm e(r)$ diese Eigenschaft zukommt, und dass daher $e(r)$ (da auch $-1 = i^2$ das Quadrat einer Einheit ist) das Quadrat einer Einheit des Körpers $\Omega_m$ ist.

Damit ist die Frage auf den Beweis der beiden erwähnten Sätze zurückgeführt, der sich als Schlussstein einer langen, aber an interessanten Beziehungen äusserst reichen Kette von Betrachtungen ergiebt, denen die nächsten Abschnitte gewidmet sein sollen.

\UnitStart{c-2-23}{2}{Abschnitt 23. Classenzahl.}{Band II, Abschnitt 23}
\NextFolio{2}{670}\ChapterHead{Dreiundzwanzigster Abschnitt.}{Classenzahl.}
\WSec{2}{185}{Der Dirichlet'sche Satz über die Einheiten.}{Der Dirichlet’sche Satz über die Einheiten.}
Die Untersuchungen über die Anzahl der Idealclassen in einem algebraischen Körper, die uns nun die nothwendigen Ergänzungen der Beweise des vorigen Abschnittes geben sollen, bedienen sich der Methoden, die Dirichlet in die Zahlentheorie eingeführt hat\footnote{Dirichlet, Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres. Crelle's Journal, Bd.~19, 21. Dirichlet's Werke, Bd.~I (1839, 1840). (Hierher gehören übrigens auch die nachgelassenen Abhandlungen von Gauss, „De nexu inter multitudinem classium etc.“ Gauss' Werke, Bd.~II.) Die Anwendung dieser Principien auf die Kreistheilungszahlen hat zuerst Kummer gemacht [Crelle's Journal, Bd.~35, 40 (1847, 1850); Liouville's Journal, Bd.~16 (1851)]. Die allgemeine Theorie der Einheiten ist gleichfalls von Dirichlet begründet [Dirichlet's Werke, Bd.~I, S.~622, 633, 639 (1840, 1842, 1846)]. Die allgemeine Theorie der Einheiten und die Bestimmung der Classenzahlen hat Dedekind gegeben: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4. Auflage, \S.\,183 f. Minkowski, Geometrie der Zahlen.}.

Sie sind nicht mehr rein algebraisch, insofern dabei auch transcendente Functionen und Zahlen, wie der natürliche Logarithmus und die Zahl $\pi$ vorkommen. Auch wird von Grenzübergängen, wie in der Integralrechnung, Gebrauch gemacht, aus denen wir schon in \Go{\Here-s-2-156}{\S.\,156} ein schönes Resultat gezogen haben.

Die Untersuchungen, von denen wir zunächst zu handeln haben, sind ganz allgemein, d.\,h. sie gelten für jeden algebraischen Zahlkörper, und es bietet keinen Vortheil der Einfachheit, sie auf specielle Körper, wie etwa die Kreistheilungskörper, zu beschränken.

\NFolio{2}{671}Es sei also $\Omega$ ein Körper $n^{\text{ten}}$ Grades, und
\Weq{e-2-185-1}{1}{\Omega_1,\ \Omega_2,\ \ldots,\ \Omega_n}
die conjugirten Körper. Die irreducible Gleichung $n^{\text{ten}}$ Grades, deren Wurzeln uns diese conjugirten Körper bestimmen, wird im Allgemeinen sowohl reelle als imaginäre Wurzeln haben, von denen aber die letzteren immer paarweise vorkommen, so dass zu jedem imaginären Körper $\Omega^{(i)}$ ein anderer gehört, dessen Zahlen mit denen von $\Omega^{(i)}$ conjugirt imaginär sind, der also aus $\Omega^{(i)}$ durch die Substitution $(i, -i)$ hervorgeht.

Solche imaginäre Paare fassen wir zu einer Einheit zusammen und bezeichnen die \emph{Anzahl der reellen Körper und der Paare imaginärer Körper der Reihe \Go{\Here-e-2-185-1}{(1)} mit} $\nu$. Sind alle conjugirten Körper reell, so ist $n = \nu$; sind sie alle imaginär, so ist $n = 2\nu$.

Ausser im Falle des rationalen Körpers ist $\nu$ nur noch in dem Falle eines imaginären quadratischen Körpers $= 1$. Sonst ist $\nu$ immer grösser als 1.

Die Anzahl der imaginären Paare ist $n - \nu$, und die Anzahl der reellen Körper $2\nu - n$.

In der Determinante, durch die in \Go{\Here-s-2-145}{\S.\,145} die Quadratwurzel aus der Grundzahl, $\sqrt{\Delta}$, definirt ist, vertauschen sich durch die Substitution $(i, -i)$ je zwei conjugirt imaginäre Reihen, und $\sqrt{\Delta}$ wechselt also sein Zeichen dann, wenn diese Zahl ungerade ist, sonst nicht. Im ersten Falle ist $\sqrt{\Delta}$ imaginär, im zweiten reell. Daraus ergiebt sich also, dass die \emph{Grundzahl $\Delta$ des Körpers $\Omega$ positiv oder negativ ist, je nachdem $n - \nu$ gerade oder ungerade ist.}

Behalten wir von zwei conjugirt imaginären Körpern nur den einen bei, so ergiebt sich die Reihe der conjugirten Körper
\[\Omega_1,\ \Omega_2,\ \ldots,\ \Omega_\nu,\]
denen wir ein Zeichensystem
\[\delta_1,\ \delta_2,\ \ldots,\ \delta_\nu\]
mit der Bestimmung zuordnen, dass $\delta_s = 1$ sein soll, wenn $\Omega_s$ reell, und $= 2$, wenn $\Omega_s$ imaginär ist, also $\sum \delta_s = n$.

Es möge $\eta$ eine von Null verschiedene Zahl des Körpers $\Omega$ bedeuten und
\[\eta_1,\ \eta_2,\ \ldots,\ \eta_n\]
die conjugirten Zahlen. Diesem Zahlensysteme ordnen wir ein anderes Zahlensystem zu
\[\lambda_1,\ \lambda_2,\ \ldots,\ \lambda_n,\]
\NFolio{2}{672}das wir durch die Gleichung
\Weq{}{2}{\lambda_s = \delta_s \log|\eta_s|}
definiren, worin $|\eta_s|$ den absoluten Werth von $\eta_s$ und $\log|\eta_s|$ den reellen natürlichen Logarithmus der positiven Zahl $|\eta_s|$ bedeutet. Ist $\Omega_s$ reell und das Zeichen $\pm$ so gewählt, dass $\pm \eta_s$ positiv ist, so ist
\[\lambda_s = \log(\pm \eta_s).\]

Ist aber $\eta_s, \eta_s'$ ein imaginäres Paar, so ist
\[\lambda_s = \log \eta_s \eta_s',\]
und zu $\eta_s$ und $\eta_s'$ gehört dasselbe $\lambda_s$, so dass die Anzahl der verschiedenen $\lambda_s$ gleich $\nu$ ist. Aus dieser Bestimmung ergiebt sich noch
\Weq{e-2-185-3}{3}{\lambda_1 + \lambda_2 + \cdots + \lambda_\nu = \log N_a(\eta),}
wenn, wie früher, $N_a$ die absolute Norm bedeutet.

Die Zahlen $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_\nu$ wollen wir die \emph{conjugirten Logarithmen} der Zahl $\eta$ nennen.

Wenn $\eta$ eine \emph{ganze} Zahl des Körpers $\Omega$ ist, so ist die absolute Norm eine \emph{natürliche} Zahl, die nur dann $= 1$ ist, wenn $\eta$ eine Einheit ist, und daraus folgt nach \Go{\Here-e-2-185-3}{(3)}:

1. \emph{Die Summe der conjugirten Logarithmen einer ganzen Zahl $\eta$ ist positiv, und nur dann gleich Null, wenn $\eta$ eine Einheit ist.}

Bedeutet $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Basis der ganzen Zahlen in $\Omega$ (eine Minimalbasis von $\Omega$, \Go{\Here-s-2-145}{\S.\,145}), und $\omega_{1,s},\Br  \omega_{2,s},\Br  \ldots,\Br  \omega_{n,s}$ für $s = 1, 2, \ldots, n$ die conjugirten Zahlen, so lassen sich alle ganzen Zahlen des Körpers $\Omega_s$ in der Form darstellen:
\Weq{e-2-185-4}{4}{\eta_s = x_1 \omega_{1,s} + x_2 \omega_{2,s} + \cdots + x_n \omega_{n,s},}
mit ganzen rationalen Coëfficienten $x_1, x_2, \ldots, x_n$. Die Determinante dieses Systemes
\[\sum \pm \omega_{1,1} \omega_{2,2} \ldots \omega_{n,n} = \sqrt{\Delta}\]
ist die Quadratwurzel aus der Discriminante $\Delta$ des Körpers, und demnach immer von Null verschieden. Demnach lässt sich das System \Go{\Here-e-2-185-4}{(4)} nach den Unbekannten $x_1, x_2, \ldots, x_n$ auflösen, und wenn wir nun festsetzen, dass die absoluten Werthe der Zahlen $\eta_s$ nicht über eine gewisse Grenze hinausgehen sollen, so ergeben sich aus diesen Auflösungen Grenzen für die ganzen rationalen Zahlen $x_i$.

\NFolio{2}{673}Diese einfache Bemerkung liefert uns den folgenden wichtigen Satz:

2. \emph{Es giebt in einem algebraischen Körper $\Omega$ nur eine endliche Anzahl ganzer Zahlen $\eta$ von der Beschaffenheit, dass die absoluten Werthe der conjugirten Zahlen $\eta_s$ unter einer gegebenen Grenze liegen.}

Wir machen jetzt von dem allgemeinen Satze \Go{\Here-e-2-155-25}{\S.\,155, (25)} Gebrauch, nach dem, wenn $f(x_1,x_2,\dots,x_n)$ irgend eine \emph{positive quadratische Form} von $n$ Variablen mit der Determinante $D$ ist, die Variablen $x_i$ sich als ganze rationale Zahlen, nicht alle verschwindend, so bestimmen lassen, dass
\[f(x_1,x_2,\dots,x_n) < n\sqrt[n]{0{,}404\,D},
\Sic{2x382}\]
d.\,h. kleiner als eine von der Determinante $D$ allein abhängige Zahl wird.

Diesen Satz wenden wir, wie im \Go{\Here-s-2-156}{\S.\,156}, auf die Form an:
\[f(x_1,x_2,\dots,x_n) = \frac{|\eta_1|^2}{c_1^2} + \frac{|\eta_2|^2}{c_2^2} + \cdots + \frac{|\eta_n|^2}{c_n^2},\]
worin die $\eta_s$ die Linearformen \Go{\Here-e-2-185-4}{(4)} sind, und im Falle eines reellen $\eta_s$
\[|\eta_s|^2 = (\eta_s)^2,\]
im Falle eines imaginären Paares $\eta_s, \eta_s'$
\[|\eta_s|^2 = |\eta_s'|^2 = \eta_s\eta_s'.\]

Im letzteren Falle ist $\eta_s\eta_s'$ die Summe zweier reeller Quadrate, und demnach ist, wenn die $c_s$ reell angenommen werden, $f$ eine positive Form. Wir wollen über die bis jetzt willkürlichen reellen Grössen $c_s$ noch festsetzen, dass, wenn $\eta_s, \eta_s'$ ein conjugirt imaginäres Paar bilden,
\Weq{e-2-185-5}{5}{c_s = c_s'}
sein soll; ausserdem wollen wir die $c_s$ noch der Bedingung unterwerfen:
\Weq{e-2-185-6}{6}{c_1 c_2 \dots c_n = 1.}

Die Determinante der Function $f$ bilden wir, wie im \Go{\Here-s-2-156}{\S.\,156}, dadurch, dass wir sie zunächst als Form der Variablen $\eta_1, \eta_2, \dots, \eta_n$ auffassen, und die Determinante dieser Form ist wegen \Go{\Here-e-2-185-6}{(6)} gleich $\pm 1$. Die Determinante von $f$ in Bezug auf die Variablen $x_i$ ist also (Bd.~I, \Go{\Here-s-1-56}{\S.\,56}), vom Vorzeichen abgesehen, gleich dem
\NFolio{2}{674}Quadrate der Determinante der Linearformen $\eta_s$, d.\,h. der Grundzahl des Körpers $\Omega$.

Daraus folgt, dass man eine von den $c_s$ unabhängige, nur durch den Körper $\Omega$ bestimmte Zahl $A$ finden kann, von der Art, dass, was auch die $c_s$ sein mögen, $f(x_1,x_2,\dots,x_n)$ für ganzzahlige nicht verschwindende $x$ unter $A$ heruntersinkt. Da $f$ die Summe von positiven Summanden ist, so gilt dasselbe von jedem dieser Summanden, und damit ist der folgende Satz bewiesen:

3. \emph{Ist $c_s$ ein beliebiges, den Bedingungen \Go{\Here-e-2-185-5}{(5)}, \Go{\Here-e-2-185-6}{(6)} genügendes System reeller positiver Zahlen, so giebt es eine durch den Körper $\Omega$ allein bestimmte reelle Zahl $A$ von der Art, dass man immer eine ganze Zahl $\eta$ des Körpers $\Omega$ bestimmen kann, die mit ihren conjugirten Zahlen $\eta_s$ den Bedingungen genügt}
\Weq{e-2-185-7}{7}{|\eta_s| < c_s A.}

Beiläufig folgt hieraus, dass man in jedem algebraischen Körper $\Omega$, ausgenommen dem rationalen und dem imaginären quadratischen, von Null verschiedene ganze Zahlen finden kann, deren absoluter Werth unter jede gegebene Grenze heruntersinkt.

Wir wollen den Ausdruck des Satzes 3. durch Einführung der conjugirten Logarithmen von $\eta$ etwas umformen. Wir setzen $\log A = k$, so dass $k$ eine durch $\Omega$ bestimmte reelle Zahl ist, ferner
\Weq{e-2-185-8}{8}{c_s = e^{\frac{\gamma_s u}{\delta_s}},}
worin $u$ eine beliebige reelle Grösse sein kann, und die Zahlen $\gamma_s$ wegen \Go{\Here-e-2-185-5}{(5)} und \Go{\Here-e-2-185-6}{(6)} der Bedingung genügen:
\Weq{e-2-185-9}{9}{\gamma_1 + \gamma_2 + \cdots + \gamma_\nu = \sum\limits_{1,\,\nu}^{i} \gamma_i = 0.}

Da überdies
\[|\eta_s| = e^{\frac{\lambda_s}{\delta_s}}\]
ist, so folgt aus \Go{\Here-e-2-185-7}{(7)} und \Go{\Here-e-2-185-8}{(8)}:
\Weq{e-2-185-10}{10}{\lambda_s - \gamma_s u < k\delta_s.}

Die Summe der $\nu$ Ausdrücke auf der linken Seite dieser Ungleichung ist wegen \Go{\Here-e-2-185-9}{(9)} gleich $\sum\lambda_s$, also nach dem Satze 1. nicht negativ, und wir finden
\[0 \leqq \sum\limits^{s} (\lambda_s - \gamma_s u) < k n.\]

\NFolio{2}{675}Daraus ergiebt sich wegen \Go{\Here-e-2-185-10}{(10)}, dass ein Glied dieser Summe, $\lambda_s - \gamma_s u$, nicht kleiner sein kann, als $-(n - \delta_s) k$, weil sonst die Gesammtsumme negativ wäre, und wenn wir der Einfachheit halber die untere Grenze noch etwas kleiner nehmen
\Weq{e-2-185-11}{11}{-n k \delta_s < \lambda_s - \gamma_s u < k \delta_s.}

Damit ist bewiesen, dass es für jedes gegebene System der Zahlen $u, \gamma_s$, wenn nur die Bedingung \Go{\Here-e-2-185-9}{(9)} erfüllt ist, eine ganze Zahl $\eta$ des Körpers $\Omega$ giebt, die mit ihren conjugirten Zahlen den Grenzbedingungen \Go{\Here-e-2-185-11}{(11)} genügt.

Es sei nun ferner $g_s$ ein System reeller Grössen, von dem wir nur verlangen, dass
\[\gamma_1 g_1 + \gamma_2 g_2 + \cdots + \gamma_\nu g_\nu = \alpha\]
von Null verschieden sei. Damit ist [nach \Go{\Here-e-2-185-9}{(9)}] ausgeschlossen, dass alle $g_s$ einander gleich sind; wenn sie aber das nicht sind, so werden sich zu jedem gegebenen Systeme der $g_s$ unendlich viele Systeme $\gamma_s$ bestimmen lassen, die der Forderung \Go{\Here-e-2-185-9}{(9)} genügen.

Wird nun $k \sum \delta_s g_s = g$ gesetzt, so ergiebt sich aus \Go{\Here-e-2-185-11}{(11)} durch Multiplication mit $g_s$ und Summation
\Weq{e-2-185-12}{12}{-n g + \alpha u < \sum g_s \lambda_s < g + \alpha u.}

Nach dieser Grenzbedingung bestimmen wir nun, bei festgehaltenen $g_s$ und $\alpha$, eine Reihe von ganzen Zahlen
\Weq{e-2-185-13}{13}{\eta, \eta', \eta'', \eta''', \dots,}
indem wir für $u$ eine Reihe von Annahmen machen:
\[u, u', u'', u''', \dots,\]
die folgendermaassen näher bestimmt sind:

Wir wählen $u$ zunächst so, dass
\[-n g + \alpha u = a, \quad g + \alpha u = a'\]
positiv werden; dann setzen wir
\[\delta = \frac{a' - a}{\alpha} = \frac{(n+1)g}{\alpha},\]
und setzen
\[\begin{gathered}
u' = u + \delta, \quad u'' = u' + \delta, \quad u''' = u'' + \delta, \dots,\\
a + \alpha\delta = a', \quad a' + \alpha\delta = a'', \quad a'' + \alpha\delta = a''', \dots,
\end{gathered}\]
\NFolio{2}{676}und erhalten so aus \Go{\Here-e-2-185-12}{(12)}, wenn $\lambda_s', \lambda_s'', \dots$ die conjugirten Logarithmen von $\eta', \eta'', \dots$ sind:
\Weq{e-2-185-14}{14}{\begin{aligned}
a &< \sum g_s \lambda_s < a'\\
a' &< \sum g_s \lambda_s' < a''\\
a'' &< \sum g_s \lambda_s'' < a'''\\
&\cdots\cdots\cdots\cdots,
\end{aligned}}
und die Reihe dieser Ungleichungen lässt sich unbegrenzt fortsetzen.

Alle diese Zahlen $\eta, \eta' \eta'', \dots$ haben überdies nach \Go{\Here-e-2-185-6}{(6)} und \Go{\Here-e-2-185-7}{(7)} die Eigenschaft, dass ihre absoluten Normen $N, N', N'', \dots$ unter einer bestimmten endlichen Grenze $e^{nk}$ bleiben.

Die Anzahl der möglichen Werthe von $N, N', N'', \dots$ ist also endlich, nämlich gewiss nicht grösser, als die grösste in $e^{nk}$ enthaltene ganze Zahl. Ebenso ist die Anzahl aller möglichen Reste der Zahlen $x_1, x_2, \dots, x_n$ [in \Go{\Here-e-2-185-4}{(4)}] nach allen Moduln $N, N', N'', \dots$ nur eine endliche, und daraus folgt, dass, wenn wir die Reihe der Zahlen \Go{\Here-e-2-185-13}{(13)} nur weit genug fortsetzen, in der Reihe \emph{zwei verschiedene Zahlen $\eta^{(h)}, \eta^{(k)}$ auftreten müssen, in denen $N^{(h)} = N^{(k)}$ und die Reste von $x_1, x_2, \dots, x_n$ nach dem Modul $N^{(h)}$ genau dieselben sind.}

Aus \Go{\Here-e-2-185-14}{(14)} aber folgt, wenn $h > k$ vorausgesetzt wird:
\Weq{e-2-185-15}{15}{\sum g_s (\lambda_s^{(h)} - \lambda_s^{(k)}) > 0.}

Ist $N$ die absolute Norm dieser beiden Zahlen $\eta^{(h)}, \eta^{(k)}$, so ist wegen der Uebereinstimmung der Reste der $x$ die Differenz $\eta^{(h)} - \eta^{(k)}$ durch $N$ theilbar. Andererseits ist nach \Go{\Here-s-2-138}{\S.\,138}\,(13) die Zahl $N$ durch $\eta^{(h)}$ theilbar, und folglich ist auch $\eta^{(h)} - \eta^{(k)}$ durch $\eta^{(h)}$ theilbar. Daraus ergiebt sich, dass auch $\eta^{(k)}$ durch $\eta^{(h)}$ und ebenso $\eta^{(h)}$ durch $\eta^{(k)}$ theilbar ist. Beide Zahlen sind also associirt, und wenn wir
\[\frac{\eta^{(h)}}{\eta^{(k)}} = \varepsilon\]
setzen, so ist $\varepsilon$ eine \emph{Einheit} des Körpers $\Omega$.

Setzen wir ausserdem, indem wir mit $|\varepsilon_s|$ den absoluten Werth von $\varepsilon_s$ bezeichnen,
\Weq{}{16}{\delta_s \log|\varepsilon_s| = l_s,}
so ergiebt sich aus \Go{\Here-e-2-185-15}{(15)}:
\Weq{}{17}{g_1 l_1 + g_2 l_2 + \cdots + g_\nu l_\nu > 0.}

\NFolio{2}{677}Dies beweist nun der Satz:

4. \emph{Ist $g_1, g_2, \ldots, g_\nu$ ein beliebiges System reeller Zahlen, die nicht alle einander gleich sind, so lässt sich in jedem algebraischen Körper $\Omega$ eine Einheit $\varepsilon$ so bestimmen, dass die Summe}
\[g_1 l_1 + g_2 l_2 + \cdots + g_\nu l_\nu\]
\emph{von Null verschieden ist, wenn $l_s$ das System der conjugirten Logarithmen von $\varepsilon$ ist.}

Dieser wichtige Satz, der das Fundament für das Folgende ist, rührt, wenn auch in etwas veränderter Fassung, von Dirichlet her. Diese Formulirung ist von Minkowski gegeben.

\WSec{2}{186}{Systeme unabhängiger Einheiten und Exponentensysteme der Einheiten.}{Systeme unabhängiger Einheiten und Exponentensysteme der Einheiten.}
Wenn wir in dem zuletzt bewiesenen Satze $g_1 = 1, g_2 = 0, \ldots, g_\nu = 0$ setzen, was, wenn wir von jetzt an $\nu > 1$ voraussetzen, gestattet ist, so folgt, dass es in $\Omega$ eine Einheit $\varepsilon$ giebt, für die einer der conjugirten Logarithmen, $l_1$, von Null verschieden ist. Da jede Potenz von $\varepsilon$ dieselbe Eigenschaft hat, so giebt es auch unendlich viele solche Einheiten.

Dieser Satz gestattet nun eine sehr wichtige Verallgemeinerung:

5. \emph{Ist $s \leqq \nu - 1$, so lässt sich im Körper $\Omega$ ein System von Einheiten mit den zugehörigen conjugirten Logarithmen}
\Weq{}{1}{\begin{array}{l}
\varepsilon_1 : l_{1,1}, l_{1,2}, \ldots, l_{1,\nu} \\
\varepsilon_2 : l_{2,1}, l_{2,2}, \ldots, l_{2,\nu} \\
\cdots\cdots\cdots\cdots\cdots\cdots \\
\varepsilon_s : l_{s,1}, l_{s,2}, \ldots, l_{s,\nu}
\end{array}}
\emph{derart bestimmen, dass eine beliebige der $s$-reihigen Determinanten der Matrix der $l_{h,k}$, etwa}
\[L_s = \sum \pm l_{1,1} l_{2,2} \ldots l_{s,s}\]
\emph{von Null verschieden ist.}

Für $s = 1$ ist der ausgesprochene Satz nach der am Eingange gemachten Bemerkung richtig. Wir nehmen also an, er
\NFolio{2}{678}sei bewiesen für $s - 1$ und leiten ihn durch vollständige Induction allgemein her. Dazu ordnen wir die Determinante $L_s$ nach den Elementen der letzten Zeile, und schreiben sie so:
\Weq{}{2}{L_s = g_1 l_{s,1} + g_2 l_{s,2} + \cdots + g_s l_{s,s},}
worin $g_s = L_{s-1}$ ist, und daher nach der gemachten Voraussetzung von Null verschieden angenommen werden kann. Substituiren wir diese Werthe von $g$ in die Formel des Satzes 4., \Go{\Here-s-2-185}{\S.\,185}, indem wir $g_{s+1} = 0, \ldots, g_\nu = 0$ annehmen, während $g_s$ nicht $= 0$ ist, so sind, so lange $s < \nu$ ist, gewiss nicht alle $g_1, g_2, \ldots, g_\nu$ einander gleich, und es ergiebt sich, dass sich $\varepsilon_s$ so annehmen lässt, dass $L_s$ von Null verschieden ist, wie bewiesen werden sollte.

Auf $s = \nu$ ist diese Schlussweise nicht auszudehnen, und die Determinante $L_\nu$ muss auch in der That immer Null sein, weil für jede Einheit $\sum\limits_{1,\,\nu}^{s} l_s$ verschwindet.

Wir wollen jetzt für den Fall, dass $s = \nu - 1$ ist, die Determinante $L_s$ so bezeichnen:
\Weq{e-2-186-3}{3}{L_{\nu-1} = L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),}
und ein System von Einheiten $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$, für welches diese Determinante von Null verschieden ist, ein \Example{152}\emph{System unabhängiger Einheiten} nennen.

Der absolute Werth $L$ der Determinante $L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$ heisst der \Example{135}\emph{Regulator} des Systems $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$\footnote{Dirichlet-Dedekind, Vorlesungen über Zahlentheorie 4. Auflage, \S.\,183.}.

Wenn wir in der Determinante
\Weq{e-2-186-4}{4}{\begin{vmatrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,\nu} \\
\cdots & \cdots & \cdots & \cdots \\
l_{\nu-1,1}, & l_{\nu-1,2}, & \ldots, & l_{\nu-1,\nu} \\
x_1, & x_2, & \ldots, & x_\nu
\end{vmatrix},}
in der die $x_1, x_2, \ldots, x_\nu$ willkürliche Grössen sind, alle Colonnen zu der letzten addiren, so erhalten wir mit Rücksicht auf die Relationen $\sum\limits^{i} l_{s,i} = 0$
ihren Werth gleich
\[\pm (x_1 + x_2 + \cdots + x_\nu) L.\]

Wenn wir also alle $x$ mit Ausnahme von einem beliebigen
\NFolio{2}{679}$= 0$, das eine $= 1$ annehmen, so ergiebt sich aus \Go{\Here-e-2-186-3}{(3)}\Sic{2x383} irgend eine der $(\nu-1)$-reihigen Determinanten der Matrix
\[\begin{matrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,\nu} \\
\cdots & \cdots & \cdots & \cdots \\
l_{\nu-1,1}, & l_{\nu-1,2}, & \ldots, & l_{\nu-1,\nu}
\end{matrix}\]
und alle diese Determinanten haben also (vom Vorzeichen abgesehen) denselben Werth. Es ist daher gleichgültig, welcher unter den $\nu$ conjugirten Werthen bei der Bildung des Regulators $L$ weggelassen wird.

Ist $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ ein unabhängiges System von Einheiten, und sind $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_\nu$ die conjugirten Logarithmen irgend einer Einheit $\varepsilon$ in $\Omega$, so kann man die Zahlen $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ immer und nur auf eine Weise so bestimmen, dass
\Weq{e-2-186-5}{5}{\begin{array}{l}
\xi_1 l_{1,1} + \xi_2 l_{2,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} = \lambda_1, \\
\xi_1 l_{1,2} + \xi_2 l_{2,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} = \lambda_2, \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\xi_1 l_{1,\nu} + \xi_2 l_{2,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} = \lambda_\nu
\end{array}}
wird. Denn von diesen Gleichungen sind die ersten $\nu - 1$ ein System linearer Gleichungen mit nicht verschwindender Determinante, und die $\nu^{\text{te}}$ Gleichung folgt aus den übrigen, weil die Summe der conjugirten Logarithmen einer jeden Einheit verschwindet.

Das System der Zahlen $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ nennen wir das \Example{43}\emph{Exponentensystem} der Einheit $\varepsilon$ in Bezug auf das System $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$, und es ist nun zu beweisen:

6. \emph{Dass die Exponenten jeder Einheit $\varepsilon$ rationale Zahlen sind, deren Nenner eine gewisse endliche Grenze nicht übersteigt, und die daher alle mit einem gemeinschaftlichen, nur von dem Systeme $\varepsilon_i$ abhängigen Nenner behaftet angenommen werden können.}

Um dies einzusehen, hat man Folgendes zu erwägen:

1) Wenn wir die Grössen $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ wie Variable betrachten, und jede von ihnen, von den anderen unabhängig, von 0 bis 1 gehen lassen, so bleiben die linken Seiten von \Go{\Here-e-2-186-5}{(5)} in endlichen, nur von den Einheiten $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ abhängigen Grenzen eingeschlossen. In diesen Grenzen müssen also auch die conjugirten Logarithmen $\lambda$ der Einheit $\varepsilon$ bleiben, so lange
\NFolio{2}{680}die Exponenten $\xi_i$ auf nicht negative echte gebrochene Werthe beschränkt bleiben, und daraus ergiebt sich nach der Definition der conjugirten Logarithmen eine obere Grenze für $\varepsilon$ und seine Conjugirten.

Nach dem Satze 2., \Go{\Here-s-2-185}{\S.\,185} giebt es aber in $\Omega$ nur eine endliche Anzahl ganzer Zahlen, also um so mehr nur eine endliche Anzahl von Einheiten, die dem absoluten Werthe nach mit allen ihren Conjugirten unter einer endlichen Grenze liegen.

Wenn wir nun eine Einheit, deren Exponenten in den Grenzen 0 und 1 liegen, mit Einschluss der unteren und mit Ausschluss der oberen Grenze eine \emph{in Bezug auf das System $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ reducirte Einheit nennen}, so haben wir den Satz:

\emph{Es giebt nur eine endliche Anzahl von Einheiten in $\Omega$, die in Bezug auf ein unabhängiges System $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ reducirt sind.}

2) Die Einheiten reproduciren sich durch Multiplication und Division. Sind
\[\begin{array}{l}
\xi_1', \xi_2', \ldots, \xi_{\nu-1}' \\
\xi_1'', \xi_2'', \ldots, \xi_{\nu-1}''
\end{array}\]
die Exponenten von zwei Einheiten $\varepsilon', \varepsilon''$, so sind die Summen und die Differenzen
\[\xi_1' \pm \xi_1'', \xi_2' \pm \xi_2'', \ldots, \xi_{\nu-1}' \pm \xi_{\nu-1}''\]
die Exponenten der Einheiten $\varepsilon' \varepsilon''$ und $\varepsilon' : \varepsilon''$.

Dies ergiebt sich unmittelbar aus dem Satze, dass der Logarithmus eines Productes oder eines Quotienten gleich der Summe oder der Differenz der Logarithmen der beiden Bestandtheile ist.

3) Die Einheiten $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ selbst haben die Exponenten $1,\Br  0,\Br  \ldots,\Br  0; 0,\Br  1,\Br  \ldots,\Br  0; \ldots$, und daraus folgt nach 2), dass jedes System von ganzen Zahlen, für $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ gesetzt, das Exponentensystem einer Einheit giebt, die sich durch Multiplication von Potenzen der $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ bilden lässt.

4) Aus 2) und 3) ergiebt sich, dass ein Exponentensystem $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ einer Einheit ein Exponentensystem bleibt, wenn alle seine Elemente mit einer und derselben ganzen Zahl multiplicirt werden, und dass es auch dann noch diesen Charakter behält, wenn seine Elemente $\xi_i$ um beliebige ganze Zahlen vermehrt oder vermindert werden. Gebrauchen wir also das Zeichen $(x)$ in dem Sinne, wie im \Go{\Here-s-2-182}{\S.\,182}, dass es den Ueberschuss
\NFolio{2}{681}der Zahl $x$ über die grösste in $x$ enthaltene ganze Zahl
bedeutet, so ergiebt sich Folgendes:

Ist $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ das Exponentensystem einer Einheit, und
$m$ eine ganze Zahl, so ist auch
\Weq{e-2-186-6}{6}{(m\,\xi_1), (m\,\xi_2), \ldots, (m\,\xi_{\nu-1})}
das Exponentensystem einer Einheit.

Nun sind die Grössen $(m\,\xi_i)$, wenn sie nicht Null sind,
positive echte Brüche, und nach 1) muss es sich also, wenn die
Reihe der ganzen Zahlen hinlänglich weit fortgesetzt wird, ereignen,
dass für zwei verschiedene Werthe $m'$, $m''$ von $m$ die
Zahlenreihe \Go{\Here-e-2-186-6}{(6)} übereinstimmt. Da hiernach $m'\xi_i$, $m''\xi_i$ denselben
Ueberschuss über eine ganze Zahl haben, so ist $(m' - m'')\,\xi_i$
selbst eine ganze Zahl, und es giebt also eine ganze rationale
Zahl $m$, die höchstens gleich der Anzahl der Exponentensysteme
reducirter Einheiten ist, von der Eigenschaft, dass
\[m\,\xi_1, m\,\xi_2, \ldots, m\,\xi_{\nu-1}\]
ganze rationale Zahlen werden.

Diese Zahl $m$ kann sich ändern, wenn die Einheit $\varepsilon$ geändert
wird. Da aber alle möglichen Werthe dieser Zahl unter einer
endlichen Grenze liegen, so giebt es eine endliche Zahl, in der
alle diese Werthe von $m$ enthalten sind und die selbst für $m$
genommen werden kann. Es giebt daher eine gewisse positive
ganze Zahl $m$, die als Nenner aller der rationalen Zahlen genommen
werden kann, die als Exponenten von Einheiten auftreten
können. Damit ist der Satz 6. bewiesen.

\WSec{2}{187}{Fundamentalsysteme von Einheiten.}{Fundamentalsysteme von Einheiten.}
Wir wählen jetzt an Stelle des Systemes unabhängiger Einheiten
$\varepsilon_i$ ein anderes, dessen conjugirte Logarithmen
\Weq{}{1}{\lambda_{i,1}, \lambda_{i,2}, \ldots, \lambda_{i,\nu} \qquad i = 1, 2, \ldots, \nu-1}
sein mögen. Nach \Go{\Here-e-2-186-5}{\S.\,186, (5)} ist
\Weq{}{2}{\begin{aligned}
&\lambda_{i,k} = \xi_{1,i}\, l_{1,k} + \xi_{2,i}\, l_{2,k} + \cdots + \xi_{\nu-1,i}\, l_{\nu-1,k} \\
&i = 1, 2, \ldots, \nu-1; \quad k = 1, 2, \ldots, \nu,
\end{aligned}}
wenn $\xi_{1,i},\Br  \xi_{2,i},\Br  \ldots,\Br  \xi_{\nu-1,i}$ die Exponenten einer der neuen Einheiten
in Bezug auf das System $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ bedeuten, die
wir als rationale Zahlen mit dem gemeinsamen Nenner $m$ annehmen
können.

\NFolio{2}{682}Es ist aber nach dem Multiplicationssatze der Determinanten
\Weq{e-2-187-3}{3}{\begin{vmatrix} \lambda_{1,1}, & \cdots, & \lambda_{\nu-1,1} \\ \cdot & \cdot & \cdot \\ \lambda_{1,\nu-1}, & \cdots, & \lambda_{\nu-1,\nu-1} \end{vmatrix}
=
\begin{vmatrix} \xi_{1,1}, & \cdots, & \xi_{1,\nu-1} \\ \cdot & \cdot & \cdot \\ \xi_{\nu-1,1}, & \cdots, & \xi_{\nu-1,\nu-1} \end{vmatrix}
\begin{vmatrix} l_{1,1}, & \cdots, & l_{\nu-1,1} \\ \cdot & \cdot & \cdot \\ l_{1,\nu-1}, & \cdots, & l_{\nu-1,\nu-1} \end{vmatrix},}
oder, wenn wir
\[\Lambda_{\nu-1} = \sum \pm \lambda_{1,1}\lambda_{2,2} \cdots \lambda_{\nu-1,\nu-1}\]
setzen, und beachten, dass die Determinante
\[\sum \pm \xi_{1,1}\xi_{2,2} \cdots \xi_{\nu-1,\nu-1}\]
eine rationale Zahl mit dem Nenner $m^{\nu-1}$ ist:
\Weq{e-2-187-4}{4}{\Lambda_{\nu-1} = \frac{a}{m^{\nu-1}} \, L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),}
worin $a$ eine ganze rationale Zahl ist.

Daraus ergiebt sich, dass die neu eingeführten Einheiten
immer und nur dann ein unabhängiges System bilden, wenn die
Determinante der $\xi_{i,k}$, d.\,h. die Zahl $a$, von Null verschieden ist.

Nun giebt es unter einer endlichen oder unendlichen Anzahl
nicht verschwindender rationaler Brüche mit demselben Nenner
immer einen dem absoluten Werthe nach kleinsten, und folglich
können wir nach \Go{\Here-e-2-187-4}{(4)} das neue System unabhängiger Einheiten
so wählen, dass sein Regulator $\pm \Lambda_{\nu-1}$ \emph{so klein als möglich}
wird. Ein solches System nennen wir ein \emph{Fundamentalsystem
von Einheiten}, und den Minimalwerth des Regulators selbst,
also den Regulator eines Fundamentalsystemes, nennen wir den
\emph{Regulator des Körpers}. Wir nehmen jetzt an, dass unser
System $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ selbst ein Fundamentalsystem sei.

Unter dieser Voraussetzung lässt sich beweisen, dass
alle Exponenten von Einheiten \emph{ganze Zahlen} sein müssen.

Wenn wir nämlich annehmen, es existire eine Einheit $\varepsilon$,
deren nach den Formeln \Go{\Here-e-2-186-5}{\S.\,186, (5)} bestimmte Exponenten nicht
alle ganze Zahlen sind, so giebt es nach \Go{\Here-s-2-186}{\S.\,186}, 4) auch eine
Einheit $\varepsilon_0$, deren Exponenten echte Brüche sind, die nicht alle
verschwinden.

Verstehen wir unter $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_{\nu-1}$ in den Formeln \Go{\Here-e-2-186-5}{(5),
\S.\,186} das System der conjugirten Logarithmen von $\varepsilon_0$, so ergiebt
sich
\[L(\varepsilon_0, \varepsilon_2, \ldots, \varepsilon_{\nu-1}) = \xi_1\, L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),\]
\NFolio{2}{683}und wenn wir also annehmen, was offenbar keine Beschränkung
der Allgemeinheit ist, dass $\xi_1$ ein nicht verschwindender echter
Bruch sei, so widerspricht diese Formel der Annahme, dass
\[\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}\]
ein Fundamentalsystem sei, weil die Determinante $L_{\nu-1}$ verkleinert
würde, wenn $\varepsilon_1$ durch $\varepsilon_0$ ersetzt wird.

Haben wir ein Fundamentalsystem, so können wir ein beliebiges
System ganzer rationaler Zahlen $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ als
Exponentensystem annehmen und eine Einheit $\varepsilon$ mit diesen Exponenten
bilden:
\[\varepsilon = \varepsilon_1^{\xi_1} \varepsilon_2^{\xi_2} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1}}.\]

Es bleibt also noch die Frage zu beantworten, inwieweit
eine Einheit durch das Exponentensystem bestimmt ist.

Nehmen wir an, es seien $\varepsilon', \varepsilon''$ zwei Einheiten mit demselben
Exponentensysteme, dann besteht das Exponentensystem der
Einheit $\varepsilon' : \varepsilon'' = \varrho$ aus lauter Nullen, und folglich sind die conjugirten
Logarithmen von $\varrho$ alle gleich Null; $\varrho$ ist daher eine
ganze Zahl von der Eigenschaft, dass die absoluten Werthe aller
mit $\varrho$ conjugirten Zahlen gleich 1 sind, und daher, wie im
\Go{\Here-s-2-175}{\S.\,175}, 2. bewiesen ist, eine \emph{Einheitswurzel}. Damit ist das
folgende Theorem bewiesen:

I. \emph{Es giebt im Körper $\Omega$ ein System von $\nu - 1$ fundamentalen
Einheiten}
\Weq{}{5}{\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1},}
\emph{welches die Eigenschaft hat, dass in der Form}
\Weq{e-2-187-6}{6}{\varepsilon = \varrho\, \varepsilon_1^{\xi_1} \varepsilon_2^{\xi_2} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1}}}
\emph{alle Einheiten des Körpers, jede nur einmal, enthalten sind,
wenn $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ alle ganzen rationalen Zahlen und $\varrho$ alle
in $\Omega$ vorhandenen Einheitswurzeln durchläuft.}

Es ist nun leicht, aus einem Fundamentalsysteme alle anderen
abzuleiten, indem man in \Go{\Here-e-2-187-6}{(6)} für die Exponenten $\nu - 1$ verschiedene
Systeme ganzer Zahlen $\xi_{i,k}$ setzt, deren Determinante
$= \pm 1$ ist. Denn setzt man
\[\varepsilon_i' = \varrho_i\, \varepsilon_1^{\xi_{1,i}} \varepsilon_2^{\xi_{2,i}} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1,i}},\]
so folgt aus \Go{\Here-e-2-187-3}{(3)}:
\[L(\varepsilon_1', \varepsilon_2', \ldots, \varepsilon_{\nu-1}') = \pm L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}).\]

\NFolio{2}{684}Beide Determinanten haben also den Minimalwerth, und
beide Systeme sind Fundamentalsysteme.

Der Fall $\nu = 1$, den wir oben ausgeschlossen haben, tritt
ausser im Falle des rationalen Körpers, in dem nur die beiden
Einheiten $\pm 1$ existiren, im Falle des \emph{imaginären quadratischen
Körpers} ein. In diesem Falle haben wir im zwanzigsten
Abschnitte die ganzen Zahlen des Körpers in der Form
\[\frac{x + y\sqrt{-m}}{2}\]
dargestellt, worin $-m$ eine Stammdiscriminante bedeutet, so
dass $m \equiv 0$ oder $\equiv 3 \pmod{4}$ ist, und $x, y$ beide gerade oder
beide ungerade sind\Sic{2x384}. Die Einheiten erhalten wir, wenn wir die
Gleichung
\[x^2 + m y^2 = 4\]
auf alle mögliche Arten in ganzen rationalen Zahlen lösen. Diese
Gleichung hat aber, wenn $m > 4$ ist, nur die zwei Lösungen
$x = \pm 2$, $y = 0$, und es giebt also in diesen Fällen, wie im
Körper der rationalen Zahlen, nur die zwei Einheiten $\pm 1$. Ist
$m = 4$, so findet man die vier Einheiten $\pm 1, \pm i$, und ist endlich
$m = 3$, die sechs Einheiten
\[\pm 1, \; \pm \frac{-1 + i\sqrt{3}}{2}, \; \pm \frac{-1 - i\sqrt{3}}{2}.\]

In dem nächst einfachen Falle, $n = 2$, $\nu = 2$, d.\,h. im
reellen quadratischen Körper, fällt die Theorie der Einheiten
zusammen mit der im \Go{\Here-s-1-127}{\S.\,127} des ersten Bandes behandelten
Theorie der Pell'schen Gleichung.

\WSec{2}{188}{Reducirte Zahlen.}{Reducirte Zahlen.}
Ist $\alpha$ irgend eine von Null verschiedene ganze oder gebrochene
Zahl des Körpers $\Omega$, so betrachten wir, wie bei den
Einheiten, das System \emph{der conjugirten Logarithmen} von $\alpha$,
worunter wir, wie im \Go{\Here-s-2-185}{\S.\,185}, die \emph{reellen} Zahlen
\Weq{}{1}{\lambda_1 = \delta_1 \log|\alpha_1|, \; \lambda_2 = \delta_2 \log|\alpha_2|, \; \ldots, \; \lambda_\nu = \delta_\nu \log|\alpha_\nu|}
verstehen, die wir auch mit $\lambda_s(\alpha)$ bezeichnen. Ziehen wir das
Fundamentalsystem $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ von Einheiten zu Rathe, so
\NFolio{2}{685}können wir die linearen Gleichungen, analog wie im \Go{\Here-e-2-186-5}{\S.\,186, (5)}
bilden:
\Weq{e-2-188-2}{2}{\begin{aligned}
\xi_1 l_{1,1} + \xi_2 l_{2,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} + \delta_1 \xi_\nu &= \lambda_1, \\
\xi_1 l_{1,2} + \xi_2 l_{2,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} + \delta_2 \xi_\nu &= \lambda_2, \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
\xi_1 l_{1,\nu} + \xi_2 l_{2,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} + \delta_\nu \xi_\nu &= \lambda_\nu,
\end{aligned}}
dessen Determinante [\Go{\Here-e-2-186-4}{\S.\,186, (4)}] den von Null verschiedenen
Werth hat:
\Weq{e-2-188-3}{3}{\left|
\begin{array}{ccccc}
l_{1,1}, & l_{2,1}, & \ldots, & l_{\nu-1,1}, & \delta_1\\
l_{1,2}, & l_{2,2}, & \ldots, & l_{\nu-1,2}, & \delta_2\\
\cdot & \cdot & \cdot & \cdot & \cdot\\
l_{1,\nu}, & l_{2,\nu}, & \ldots, & l_{\nu-1,\nu}, & \delta_\nu
\end{array}
\right| = n\,L\,(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})}

Demnach sind die Unbekannten $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_{\nu-1},\Br  \xi_\nu$ aus \Go{\Here-e-2-188-2}{(2)}
\emph{eindeutig} bestimmt.

Durch Addition der Gleichungen \Go{\Here-e-2-188-2}{(2)} findet man zunächst
sehr einfach
\Weq{}{4}{n\,\xi_\nu = \log N_a(\alpha),}
und $\xi_\nu$ bleibt also dasselbe für alle \emph{Zahlen $\alpha$, die unter einander
associirt sind.}

Die Zahlen $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ heissen die Exponenten der
Zahl $\alpha$ [in Bezug auf das Fundamentalsystem $(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$].

Aus dieser Definition ergiebt sich ohne Weiteres, dass die
Exponenten eines Productes oder eines Quotienten gleich der
Summe oder der Differenz der entsprechenden Exponenten der
einzelnen Bestandtheile sind. Die Exponenten einer Einheit sind
ganze rationale Zahlen, und jedes System ganzer rationaler Zahlen
$\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ ist auch das Exponentensystem einer Einheit.

Die Exponenten associirter Zahlen unterscheiden sich also
um ganze Zahlen von einander, und man kann zu jeder Zahl $\alpha$
eine associirte Zahl $\alpha_0$ finden, deren Exponenten zwischen 0
und 1 liegen. Solche Zahlen heissen \emph{reducirte Zahlen} (in
Bezug auf das Fundamentalsystem $\varepsilon_1,\Br  \ldots,\Br  \varepsilon_{\nu-1}$). Reducirte Einheiten
sind alle und nur die in $\Omega$ verhandenen\Sic{2x385} \emph{Einheitswurzeln,
deren Zahl wir mit $w$ bezeichnen wollen.} Da
die beiden Einheitswurzeln $\pm 1$ in jedem Körper enthalten sind,
so ist $w$ mindestens $= 2$ und immer eine gerade Zahl.

Wenn zwei associirte Zahlen dasselbe Exponentensystem
haben, so unterscheiden sie sich nur durch einen Factor, der
\NFolio{2}{686}eine Einheitswurzel ist. Das Exponentensystem der aus $\alpha$ abgeleiteten
reducirten Zahl $\alpha_0$ ist durch $\alpha$ selbst völlig bestimmt.
Hierdurch ist der Satz bewiesen:

II. \emph{Zu jeder (von Null verschiedenen) Zahl $\alpha$ des
Körpers $\Omega$ giebt es $w$ und nicht mehr reducirte
Zahlen $\varrho\,\alpha_0$.}

Wenn statt des Fundamentalsystemes $(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$ ein
anderes angewendet wird, so erleiden die Exponenten $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$
eine ganzzahlige lineare Substitution von der Determinante $\pm 1$.
Eine reducirte Zahl kann dann aufhören, für das neue Fundamentalsystem
reducirt zu sein. Der Begriff der reducirten Zahl
ist also von der Wahl des Fundamentalsystemes abhängig. Die
Anzahl der aus einer gegebenen Zahl abgeleiteten reducirten
Zahlen ist aber immer dieselbe.

Durch diesen Satz haben wir den Zweck erreicht, aus
dem ganzen unendlichen Systeme der unter einander associirten
Zahlen eine bestimmte endliche Anzahl von Repräsentanten
herausgehoben zu haben.

\WSec{2}{189}{Grenzen der Anzahl der durch ein Ideal theilbaren ganzen Zahlen des Körpers $\Omega$.}{Grenzen der Anzahl der durch ein Ideal theilbaren ganzen Zahlen des Körpers Ω.}
Unsere früheren Betrachtungen haben ergeben, dass jede
ganze Zahl eines Körpers $\Omega$ nur eine endliche Anzahl von Idealen
zu Theilern hat. Da jedes ganze Ideal ein Theiler seiner Norm
ist, so giebt es also auch nur eine endliche Anzahl von ganzen
Zahlen in $\Omega$\Sic{2x386}, deren absolute Norm eine gegebene Grenze nicht
übersteigt.

Aus diesen Zahlen greifen wir jetzt wieder einen Theil
heraus, und fragen nach der Anzahl $T$ aller \emph{ganzen Zahlen}
des Körpers $\Omega$, deren absolute Norm eine positive Grösse $t$
nicht überschreitet, und die durch ein gegebenes Ideal $\mathfrak{a}$ theilbar
sind.

Nehmen wir als vorläufiges Beispiel den rationalen Körper,
so ist dort $T$ die Anzahl der natürlichen Zahlen, die kleiner als
$t$ und durch eine gegebene ganze Zahl $m$ theilbar sind, also, in
der früher (\Go{\Here-s-2-182}{\S.\,182}) gebrauchten Bezeichnung $T = E\left(\frac{t}{m}\right)$.

\NFolio{2}{687}Die Zahl $T$ ist eine im Allgemeinen nicht genauer zu bestimmende
Function von $t$, die mit $t$ zugleich ins Unendliche
wächst, die sich aber, da sie nur ganzzahlige Werthe hat, nur
stufenweise, also unstetig ändert. Worauf es hier ankommt, ist
der \emph{Grenzwerth, dem sich das Verhältniss $T:t$ mit
unendlich wachsendem $t$ nähert} (der in dem oben angeführten
Beispiele $1:m$ ist).

Dieser Grenzwerth lässt sich durch Betrachtungen, wie wir
sie schon im \Go{\Here-s-2-155}{\S.\,155} benutzt haben, finden.

Wir bilden uns zunächst eine Basisform des gegebenen Ideals $\mathfrak{a}$:
\Weq{e-2-189-1}{1}{\alpha = \alpha_1 x_1 + \alpha_2 x_2 + \cdots + \alpha_n x_n,}
d.\,h. eine lineare Function der $n$ Variablen $x_i$, von der Eigenschaft,
dass durch Substitution aller ganzen rationalen Zahlen für
$x_i$ aus $\alpha$ alle durch $\mathfrak{a}$ theilbare ganze Zahlen des Körpers $\Omega$ entstehen
 (\Go{\Here-s-2-146}{\S.\,146}). Mit $\alpha_{i,1},\Br  \alpha_{i,2},\Br  \ldots,\Br  \alpha_{i,n}$ bezeichnen wir die mit $\alpha_i$
conjugirten Werthe und bilden die lineare Substitution für $x_i$:
\Weq{e-2-189-2}{2}{\begin{aligned}
y_1 &= \alpha_{1,1} x_1 + \alpha_{2,1} x_2 + \cdots + \alpha_{n,1} x_n\\
y_2 &= \alpha_{1,2} x_1 + \alpha_{2,2} x_2 + \cdots + \alpha_{n,2} x_n\\
&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
y_n &= \alpha_{1,n} x_1 + \alpha_{2,n} x_2 + \cdots + \alpha_{n,n} x_n.
\end{aligned}}

Ist $A$ die Determinante dieses Gleichungssystems
\[A = \sum \pm \alpha_{1,1} \alpha_{2,2} \ldots \alpha_{n,n},\]
so ist $A^2$ die Discriminante des Functionensystems $(\alpha_1, \alpha_2, \ldots, \alpha_n)$,
und daher nach \Go{\Here-s-2-147}{\S.\,147} gleich dem Producte aus dem Quadrate
der absoluten Norm von $\alpha$ und der Körperdiscriminante $\Delta$.
Da die absolute Norm von $\alpha$ zugleich die Norm des Ideals $\mathfrak{a}$
ist (\Go{\Here-s-2-151}{\S.\,151}), so setzen wir
\Weq{e-2-189-3}{3}{A^2 = N(\mathfrak{a})^2 \, \Delta.}

Nun können wir, wie im \Go{\Here-s-2-155}{\S.\,155}, die $x_1, x_2, \ldots, x_n$ als
Coordinaten eines Punktes $(x)$ in einem Raume von $n$ Dimensionen
deuten, und wir lassen jedem Punkt $(x)$ einen Punkt $(x')$
entsprechen, dessen Coordinaten durch
\Weq{e-2-189-4}{4}{x_1' = t^{\frac{1}{n}} x_1, \quad x_2' = t^{\frac{1}{n}} x_2, \quad \ldots, \quad x_n' = t^{\frac{1}{n}} x_n}
bestimmt sind, worin $t$ eine beliebige positive Grösse bedeutet.
Jedem Gebiete $S$ von Punkten $(x)$ entspricht ein Gebiet $S'$ von
Punkten $(x')$. Alle Figuren in $S$ sind den entsprechenden Figuren
in $S'$ ähnlich, und die Lineardimensionen in $S$ verhalten sich
zu denen in $S'$ wie $1 : t^{\frac{1}{n}}$.

\NFolio{2}{688}Denken wir uns das Gebiet $S$ gegeben, so wird das entsprechende
Gebiet $S'$ von $t$ abhängig sein und sich mit $t$ vergrössern.
Die Punkte mit \emph{ganzzahligen} Coordinaten $x_i$ nennen
wir, wie früher, die \emph{Gitterpunkte}. Die Anzahl der in einem
endlichen Gebiete $S'$ liegenden Gitterpunkte ist immer endlich,
wächst aber mit $t$ und soll mit $Z_t$ bezeichnet werden. Dann ist
nach den Sätzen \Go{\Here-e-2-155-14}{\S.\,155, (14)} das Volumen des Gebietes $S$, d.\,h. das
über alle Punkte von $S$ erstreckte $n$-fache Integral
\[V = \int\!\!\int \ldots \int dx_1\, dx_2 \ldots dx_n\]
gleich dem Grenzwerthe des Verhältnisses $Z_t : t$ für unendlich
wachsendes $t$:
\Weq{e-2-189-5}{5}{V = \Lim\limits_{t=\infty} \frac{Z_t}{t}.}

Hierin liegt zugleich die genauere Präcisirung, die wir über
das Gebiet $S$ machen müssen, wenn unsere Betrachtung anwendbar
sein soll. Es muss $S$ so beschaffen sein, dass das
$n$-fache Integral $V$ eine bestimmte Bedeutung hat. Jeder Gitterpunkt
ist nun durch \Go{\Here-e-2-189-1}{(1)} das Bild einer ganzen durch $\mathfrak{a}$ theilbaren
Zahl des Körpers $\Omega$, und wir können also auch sagen,
dass $Z_t$ die Anzahl der durch $\mathfrak{a}$ theilbaren ganzen Zahlen in $\Omega$
ist, deren Bilder in dem Gebiete $S'$ liegen.

Um das Gebiet $S'$ in geeigneter Weise abzugrenzen, wählen
wir ein System fundamentaler Einheiten des Körpers $\Omega$
\[\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}\]
mit dem System der conjugirten Logarithmen
\[l_{i,1}, l_{i,2}, \ldots, l_{i,\nu}\]
und dem Regulator
\Weq{}{6}{\pm L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}) = \pm \sum \pm l_{1,1} l_{2,2} \ldots l_{\nu-1,\nu-1},}
der mit $L$ bezeichnet werden mag.

Wir definiren jetzt ein System von Functionen $\xi_1, \xi_2, \ldots, \xi_\nu$
der Variablen $x_i$ durch folgende Bedingungen:

Es sei, wenn die $y_i$ die Bedeutung \Go{\Here-e-2-189-2}{(2)} haben,
\Weq{e-2-189-7}{7}{z_i = \delta_i \log |y_i|,}
so dass, wenn für die $x_i$ ein System ganzer rationaler Zahlen
gesetzt wird, $z_i$ nach \Go{\Here-s-2-185}{\S.\,185} in das System der conjugirten
Logarithmen der Zahl $\alpha$ übergeht.

Es ist dann, wenn $y_k$ zu einem reellen Körper gehört,
\Weq{e-2-189-8}{8}{z_k = \tfrac{1}{2} \log y_k^2,}
\NFolio{2}{689}und wenn $y_k, y_k'$ einem imaginären Paare angehören,
\Weq{e-2-189-9}{9}{z_k = \log y_k y_k',}
wodurch die Definition völlig eindeutig ist.

Nun bestimmen wir die Variablen $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_{\nu-1},\Br  \xi_\nu$ aus den linearen Gleichungen
\Weq{e-2-189-10}{10}{\begin{array}{l}
\xi_1 l_{1,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} + \delta_1 \xi_\nu = z_1\\
\xi_1 l_{1,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} + \delta_2 \xi_\nu = z_2\\
. \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; .\\
\xi_1 l_{1,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} + \delta_\nu \xi_\nu = z_\nu,
\end{array}}
deren Determinante nicht verschwindet.

Giebt man den Variablen $x_i$ ganzzahlige Werthe, so gehen nach \Go{\Here-e-2-188-2}{\S.\,188, (2)}, \Go{\Here-e-2-188-3}{(3)} die $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ in das Exponentensystem der Zahl $\alpha$ über, und es ergiebt sich durch Addition der Gleichungen \Go{\Here-e-2-189-10}{(10)} [\Go{\Here-e-2-185-3}{\S.\,185, (3)}]:
\Weq{}{11}{\xi_\nu = \frac{1}{n} \log N_a(\alpha).}

Wir gehen jetzt von dem Punkte $(x)$ zu dem Punkte $(x')$ über, indem wir $x_i' = t^{\frac{1}{n}} x_i$ setzen. Dadurch geht $y_i$ in
\[y_i' = t^{\frac{1}{n}} y_i\]
über, und $z_i$ in
\[z_i' = z_i + \frac{1}{n} \delta_i \log t.\]

Wenn wir also $z_i'$ an Stelle von $z_i$ setzen, und die dann aus \Go{\Here-e-2-189-10}{(10)} sich ergebenden Werthe der $\xi_1, \xi_2, \ldots, \xi_\nu$ mit $\xi_1', \xi_2', \ldots, \xi_\nu'$ bezeichnen, so ist
\Weq{e-2-189-12}{12}{\xi_1' = \xi_1, \xi_2' = \xi_2, \ldots, \xi_{\nu-1}' = \xi_{\nu-1}, \xi_\nu' = \xi_\nu + \frac{1}{n} \log t.}

Nunmehr wollen wir das Gebiet $S'$ dadurch abgrenzen, dass
\Weq{e-2-189-13}{13}{\begin{array}{c}
0 \leqq \xi_1' < 1, \ldots, 0 \leqq \xi_{\nu-1}' < 1, \\
\xi_\nu' < \frac{1}{n} \log t
\end{array}}
sein soll. Dadurch erreichen wir, dass die in dem Gebiete $S'$ liegenden Gitterpunkte $(x')$ nur reducirte ganze Zahlen $\alpha$ darstellen, und alle und nur solche, deren absolute Norm kleiner als $t$ ist.

Unter den reducirten Zahlen sind aber immer je $w$ mit einander associirt, wenn $w$ die Anzahl der in $\Omega$ enthaltenen
\NFolio{2}{690}Einheitswurzeln bedeutet, und wenn wir also diese $w$ associirten Zahlen zu einem Complex zusammenfassen, so ist die Anzahl dieser Complexe gleich der Anzahl $T$ aller nicht associirten, durch $\mathfrak{a}$ theilbaren ganzen Zahlen in $\Omega$, deren absolute Norm kleiner als $t$ ist. Demnach ist die Anzahl der in $S'$ liegenden Gitterpunkte
\Weq{}{14}{Z_t = w T.}

Für die Begrenzung des Gebietes $S$ erhält man aus \Go{\Here-e-2-189-12}{(12)} und \Go{\Here-e-2-189-13}{(13)}:
\Weq{e-2-189-15}{15}{0 \leqq \xi_1 < 1, \ldots, 0 \leqq \xi_{\nu-1} < 1, \xi_\nu < 0,}
und nach \Go{\Here-e-2-189-5}{(5)} erhalten wir
\Weq{e-2-189-16}{16}{\Lim \frac{T}{t} = \frac{1}{w} \int\!\int \ldots \int dx_1\, dx_2 \ldots dx_n = \frac{1}{w} V,}
worin das $n$-fache Integral über das durch \Go{\Here-e-2-189-15}{(15)} bestimmte Gebiet $S$ auszudehnen ist.

\WSec{2}{190}{Bestimmung des Volumens.}{Bestimmung des Volumens.}
Das Volumen $V$ lässt sich bestimmen nach der schon im \Go{\Here-s-2-155}{\S.\,155} angeführten Transformationsformel für mehrfache Integrale, nach der, wenn $x_1, x_2, \ldots, x_n$ Functionen der Variablen $u_1, u_2, \ldots, u_n$ sind,
\Weq{e-2-190-1}{1}{\begin{aligned}
V &= \int\!\int \ldots \int dx_1\, dx_2 \ldots dx_n\\
&= \int\!\int \ldots \int \left( \sum \pm \frac{\partial x_1}{\partial u_1} \frac{\partial x_2}{\partial u_2} \cdots \frac{\partial x_n}{\partial u_n} \right) du_1\, du_2 \ldots du_n
\end{aligned}}
ist, wobei die Functionaldeterminante in dem nach den Variablen $u$ genommenen Integrale mit ihrem absoluten Werthe zu nehmen ist.

Diese Functionaldeterminante ist auch gleich dem reciproken Werthe der Determinante
\[\sum \pm \frac{\partial u_1}{\partial x_1} \frac{\partial u_2}{\partial x_2} \cdots \frac{\partial u_n}{\partial x_n}.\]

Wir führen zunächst die Variablen $u$ durch eine lineare Substitution ein, und bemerken, dass unter den mit $\Omega$ conjugirten Körpern nach unserer Annahme $n - \nu$ conjugirt imaginäre Paare
\NFolio{2}{691}und $2\nu - n$ reelle vorkommen. Demnach sind von den $n$ Functionen $y$ [\Go{\Here-e-2-189-2}{\S.\,189, (2)}]
\Weq{}{2}{y_k = \alpha_{1,k}x_1 + \alpha_{2,k}x_2 + \cdots + \alpha_{n,k}x_n.}
$2\nu - n$ reell, $2n-2\nu$ paarweise conjugirt. Wir wollen unter den $n$ Variablen $u$ reelle lineare Verbindungen der $x$ verstehen, nämlich die $2\nu-n$ reellen $y$ und die $2n-2\nu$ Bestandtheile der conjugirt imaginären Paare der $y$, so dass, wenn $y, y'$ ein imaginäres Paar ist,
\[2u_1 = y+y', \quad 2iu_2 = y-y'\]
oder
\Weq{e-2-190-3}{3}{y = u_1+iu_2, \quad y' = u_1-iu_2}
gesetzt wird. Wenn man in der Functionaldeterminante der $y$ auf jedes Paar conjugirt imaginärer Zeilen zweimal den elementaren Determinantensatz von der Addition der Zeilen anwendet (Bd.~I, \Go{\Here-s-1-22}{\S.\,22}), so ergiebt sich
\[\begin{aligned}
\sum \pm \frac{\partial u_1}{\partial x_1}\frac{\partial u_2}{\partial x_2}\cdots\frac{\partial u_n}{\partial x_n}
&= \frac{1}{(-2i)^{n-\nu}}\sum\pm\frac{\partial y_1}{\partial x_1}\frac{\partial y_2}{\partial x_2}\cdots\frac{\partial y_n}{\partial x_n} \\
&= \frac{A}{(-2i)^{n-\nu}},
\end{aligned}\]
worin $A$ die in \Go{\Here-e-2-189-3}{\S.\,189, (3)} festgesetzte Bedeutung hat.

Die Körperdiscriminante ist positiv oder negativ, je nachdem die Anzahl der conjugirt imaginären Paare, also $n-\nu$, gerade oder ungerade ist, und demnach erhält man, wenn mit $\pm\Delta$ der absolute Werth der Körperdiscriminante bezeichnet wird, nach \Go{\Here-e-2-189-4}{\S.\,189, (4)}, \Go{\Here-e-2-189-16}{(16)}\Sic{2x387}:
\Weq{e-2-190-4}{4}{\Lim \frac{T}{t} = \frac{2^{n-\nu}}{w\,N(\mathfrak{a})\sqrt{\pm\Delta}}\int\int\cdots\int du_1\,du_2\ldots du_n.}

Es ist also weiter noch das Integral
\[U = \int\int\cdots\int du_1\,du_2\ldots du_n\]
zu behandeln.

Aus den Gleichungen \Go{\Here-e-2-189-10}{\S.\,189, (10)} erhält man zu jedem den Bedingungen \Go{\Here-e-2-189-15}{(15)} genügenden Werthsysteme der Variablen $\xi_1, \xi_2, \ldots, \xi_\nu$ ein bestimmtes endliches System der Werthe für $z_1, z_2, \ldots, z_\nu$, und daraus nach \Go{\Here-e-2-189-7}{\S.\,189, (7)} für jedes $y$ einen von Null verschiedenen absoluten Werth. Setzt man im Falle eines imaginären Paares \Go{\Here-e-2-190-3}{(3)}
\Weq{e-2-190-5}{5}{u_1 = e^{\frac{1}{2}z}\cos\vartheta, \quad u_2 = e^{\frac{1}{2}z}\sin\vartheta,}
\Weq{e-2-190-6}{6}{\Tight y_1y_1' = u_1^2+u_2^2 = e^z,}
\NFolio{2}{692}so ergiebt sich, wenn $\vartheta$ in den Grenzen
\[0 \leqq \vartheta < 2\pi\]
genommen wird, bei feststehendem $z$ zu jedem Werthe von $\vartheta$ ein zugehöriges Werthepaar $u_1, u_2$. Ein solcher Winkel $\vartheta$ gehört zu jedem imaginären Paare.

Es gehört dann zu jedem Punkte des Gebietes $S$ ein und nur ein Werthsystem der Variablen $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_\nu,\Br  \vartheta \ldots$ in der Begrenzung
\Weq{e-2-190-7}{7}{\begin{aligned}
&0 \leqq \xi_1 < 1, \ldots, 0 \leqq \xi_{\nu-1} < 1 \\
&\xi_\nu < 0, \qquad 0 \leqq \vartheta < 2\pi, \ldots
\end{aligned}}

Wenn umgekehrt irgend ein Werthsystem der Variablen $\xi, \vartheta$ in den Grenzen \Go{\Here-e-2-190-7}{(7)} gegeben ist, so erhält man hieraus die entsprechenden Bestandtheile $u_1, u_2$ eines imaginären $y$ eindeutig, von den reellen $y$ aber nur die absoluten Werthe, und es kann also jedem der reellen $y$ noch jedes der beiden Vorzeichen gegeben werden. Die Anzahl dieser möglichen Bestimmungen ist $2^{2\nu-n}$. Ist eine dieser Bestimmungen herausgegriffen, so sind die Variablen $x$ eindeutig bestimmt und sind für jedes endliche Werthsystem der $\xi, \vartheta$ endlich. Für ein gegen $-\infty$ abnehmendes $\xi_\nu$ werden die Werthe der $y$ zum Theil gegen Null convergiren.

Das Gebiet $S$ zerfällt demnach in $2^{2\nu-n}$ Theilgebiete $S_1, S_2, \ldots$, deren jedes durch eine bestimmte Vorzeichen-Combination der reellen $y_1, y_2, \ldots$ charakterisirt ist, und demnach zerfällt das Integral $U$ in ebenso viele Theilintegrale $U_1, U_2, \ldots$
\[U = U_1+U_2+\cdots\]

Bei der Ausführung der Integration in einem dieser Bestandtheile, die sich alle als von gleichem Werthe ergeben, fangen wir mit einem imaginären Paare an, wenn ein solches vorhanden ist.

Betrachten wir $u_1, u_2$ als rechtwinkelige Coordinaten in einer Ebene, so können wir $e^{\frac{1}{2}z}, \vartheta$ nach \Go{\Here-e-2-190-5}{(5)} als Polarcoordinaten auffassen, und erhalten
\[\int\int du_1\,du_2 = \frac12\int\int e^z\,dz\,d\vartheta,\]
worin die Integration in Bezug auf $\vartheta$, die sich von $0$ bis $2\pi$ erstreckt, ausgeführt werden kann. Man findet so
\[\int\int du_1\,du_2 = \pi\int e^z\,dz.\]

\NFolio{2}{693}Nun ändert man die Reihenfolge der Integration, und stellt ein etwa noch vorhandenes zweites imaginäres Paar voran, das man wieder in derselben Weise behandelt.

Die verschiedenen Bestandtheile $U_1, U_2, \ldots$ unterscheiden sich durch die Vorzeichen der den reellen $y$ entsprechenden $u$. Nehmen wir das Zeichen so, dass $\pm u$ positiv wird, und setzen
\Weq{e-2-190-8}{8}{z = \log(\pm u), \quad \pm du = e^z\,dz,}
so erhalten wir für die verschiedenen $U_1, U_2, \ldots$ denselben Ausdruck durch ein $\nu$-faches Integral
\Weq{e-2-190-9}{9}{U_1 = \pi^{n-\nu}\int\int\cdots\int e^{z_1+z_2+\cdots+z_\nu}\,dz_1\,dz_2\ldots dz_\nu,}
wenn wir $dz_1, dz_2, \ldots, dz_\nu$ positiv annehmen.

Die Variablen $z_k$ sind aber nach \Go{\Here-e-2-190-6}{(6)} und \Go{\Here-e-2-190-8}{(8)} hier keine anderen, als in \Go{\Here-e-2-189-8}{\S.\,189, (8)}, \Go{\Here-e-2-189-9}{(9)}, \Go{\Here-e-2-189-10}{(10)}, und danach ist
\[z_1+z_2+\cdots+z_\nu = n\xi_\nu.\]

Wenn wir nun die Transformationsformel \Go{\Here-e-2-190-1}{(1)} auf das $\nu$-fache Integral \Go{\Here-e-2-190-9}{(9)} anwenden, um die Variablen $\xi_1, \xi_2, \ldots, \xi_\nu$ einzuführen, so haben wir die Determinante
\[\sum\pm\frac{\partial z_1}{\partial\xi_1}\frac{\partial z_2}{\partial\xi_2}\cdots\frac{\partial z_\nu}{\partial\xi_\nu}\]
zu bilden, die nach \Go{\Here-e-2-188-3}{\S.\,188, (3)} dem absoluten Werthe nach mit $nL$, d.\,h. mit dem $n$fachen Werthe des \emph{Körperregulators} $L$ übereinstimmt, und danach ist
\[U_1 = \pi^{n-\nu}nL\int\limits_0^1 d\xi_1\ldots\int\limits_0^1 d\xi_{\nu-1}\int\limits_{-\infty}^0 e^{n\xi_\nu}\,d\xi_\nu = \pi^{n-\nu}L\]
und
\[U = 2^{2\nu-n}\pi^{n-\nu}L.\]
Daraus ergiebt sich also endlich nach \Go{\Here-e-2-190-4}{(4)} der Satz:

1. \emph{Bedeutet $T$ die Anzahl der durch $\mathfrak{a}$ theilbaren nicht associirten ganzen Zahlen, deren absolute Norm kleiner als $t$ ist, so ist}
\Weq{}{10}{\Lim\limits_{t=\infty}\frac{T}{t} = \frac{2^\nu\pi^{n-\nu}L}{w\,N(\mathfrak{a})\sqrt{\pm\Delta}} = \frac{g}{N(\mathfrak{a})},}
\emph{worin $g$ eine durch die Natur des Körpers $\Omega$ völlig bestimmte positive Zahl ist, nämlich:}
\Weq{e-2-190-11}{11}{g = \frac{2^\nu\pi^{n-\nu}L}{w\sqrt{\pm\Delta}}.}

\NextFolio{2}{694}\WSec{2}{191}{Sätze aus der Reihenlehre.}{Sätze aus der Reihenlehre.}
Bei den weiteren Anwendungen der bisherigen Resultate sind einige Sätze aus der Lehre von den unendlichen Reihen erforderlich, die zunächst hier abgeleitet werden sollen.

1. \emph{Ist $a_1, a_2, a_3, \ldots, a_n\ldots$ ein unbegrenztes System reeller (positiver, negativer oder auch verschwindender) Grössen, von dem wir voraussetzen, dass die Summe}
\Weq{e-2-191-1}{1}{\sigma_n = a_1+a_2+\cdots+a_n}
\emph{für jedes beliebige $n$ dem absoluten Werthe nach unter einer endlichen Grenze $C$ bleibt, so ist die Reihe}
\Weq{}{2}{S = \frac{a_1}{1^s}+\frac{a_2}{2^s}+\frac{a_3}{3^s}+\cdots}
\emph{für jedes positive $s$ nicht nur convergent, sondern auch eine stetige Function von $s$.}

Um diesen Satz zu beweisen, zerlegen wir $S$ in der Weise:
\[S = S_m+R_m,\]
worin
\[S_m = \frac{a_1}{1^s}+\frac{a_2}{2^s}+\cdots+\frac{a_{m-1}}{(m-1)^s},\]
\[\Tight R_m = \frac{a_m}{m^s}+\frac{a_{m+1}}{(m+1)^s}+\frac{a_{m+2}}{(m+2)^s}+\cdots\]

Nun ist nach \Go{\Here-e-2-191-1}{(1)}:
\[a_m = \sigma_m-\sigma_{m-1}, \quad a_{m+1}=\sigma_{m+1}-\sigma_m, \quad a_{m+2}=\sigma_{m+2}-\sigma_{m+1}, \ldots\]
und daher
\[\begin{aligned}
R_m+\frac{\sigma_{m-1}}{m^s}
&= \sigma_m\left(\frac{1}{m^s}-\frac{1}{(m+1)^s}\right) \\
&\quad +\sigma_{m+1}\left(\frac{1}{(m+1)^s}-\frac{1}{(m+2)^s}\right)+\cdots
\end{aligned}\]

Da nun nach der Voraussetzung $\sigma_{m-1},\Br  \sigma_m,\Br  \sigma_{m+1},\Br  \ldots$ zwischen endlichen Grenzen $\pm C$ eingeschlossen sind, so ist hiernach $R_m+\dfrac{\sigma_{m-1}}{m^s}$ zwischen den beiden Grenzen
\[\pm C\left(\frac{1}{m^s}-\frac{1}{(m+1)^s}+\frac{1}{(m+1)^s}-\frac{1}{(m+2)^s}+\cdots\right) = \pm\frac{C}{m^s}\]
\NFolio{2}{695}eingeschlossen, und es ist dem absoluten Werthe nach
\[R_m < \frac{2\,C}{m^s},\]
oder, wenn $s > c$ ist,
\[R_m < \frac{2\,C}{m^c}.\]

Diese obere Grenze für $R_m$, \emph{die von $s$ unabhängig ist}, kann aber, wenn $c$ positiv ist, dadurch, dass man $m$ hinlänglich gross annimmt, unter jeden noch so kleinen Werth herabgedrückt werden.

Daraus folgt aber nicht nur die Convergenz, sondern auch die Stetigkeit von $S$. Denn nimmt man $m$ hinlänglich gross, so wird nicht nur $R_m$, sondern es werden auch die Schwankung von $R_m$\Sic{2x388} bei veränderlichem $s$ unendlich klein, und $S_m$ ist für ein feststehendes $m$ eine stetige Function von $s$. Also ist auch $S$ stetig.

Es ist dabei noch zu bemerken, dass die Voraussetzung über $\sigma_m$ keineswegs die Convergenz der unendlichen Reihe $\sum a_k$ voraussetzt. Es ist nicht einmal erforderlich, dass die $a_k$ reell seien; denn wenn sie imaginär sind, so braucht man nur den Satz auf den reellen und den imaginären Bestandtheil anzuwenden. Endlich ist es auch nicht nothwendig, die $a_1, a_2, a_3, \dots$ als Constanten vorauszusetzen. Alles bleibt gültig, wenn es \emph{stetige Functionen} von $s$ sind.

2. \emph{Bedeutet $\mu_1, \mu_2, \dots, \mu_n, \dots$ eine unendliche Menge positiver Zahlen von der Beschaffenheit, dass zwei endliche Zahlen $\alpha, \beta$ so angegeben werden können, dass für jedes noch so grosse $n$}
\Weq{e-2-191-3}{3}{\alpha < \dfrac{n}{\mu_n} < \beta,}
\emph{so ist die unendliche Reihe}
\[S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \frac{1}{\mu_3^s} + \cdots\]
\emph{convergent, so lange der Exponent $s$ grösser als 1 ist, und das Product $(s-1)\,S$ bleibt bei hinlänglicher Annäherung von $s$ an den Werth 1 gleichfalls zwischen den Grenzen $\alpha$ und $\beta$ oder nähert sich wenigstens einem dieser Werthe unbegrenzt an}.

\NFolio{2}{696}Der Beweis ist durch Zurückführung auf ein Integral sehr einfach zu führen. Offenbar ist nämlich
\[\frac{1}{(n+1)^s} < \int\limits_n^{n+1} \frac{dx}{x^s} < \frac{1}{n^s},\]
weil sich der erste oder der zweite Werth, $(n+1)^{-s}$ oder $n^{-s}$, ergiebt, wenn unter dem Integralzeichen für $x^{-s}$ der zu kleine oder der zu grosse Werth $(n+1)^{-s}$ oder $n^{-s}$ gesetzt wird.

Demnach ergiebt sich aus \Go{\Here-e-2-191-3}{(3)} für jedes positive $s$
\[\alpha^s \int\limits_n^{n+1} \frac{dx}{x^s} < \frac{1}{\mu_n^s} < \beta^s \int\limits_{n-1}^n \frac{dx}{x^s}.\]

Setzen wir
\[R_m = \frac{1}{\mu_{m+1}^s} + \frac{1}{\mu_{m+2}^s} + \frac{1}{\mu_{m+3}^s} + \cdots,\]
so ergiebt sich hieraus
\[\alpha^s \int\limits_{m+1}^{\infty} \frac{dx}{x^s} < R_m < \beta^s \int\limits_m^{\infty} \frac{dx}{x^s}\]
oder
\Weq{e-2-191-4}{4}{\dfrac{\alpha^s}{(s-1)(m+1)^{s-1}} < R_m < \dfrac{\beta^s}{(s-1)\,m^{s-1}}.}

Es bleibt also $R_m$, wie viele Glieder auch summirt werden mögen, wenn $s > 1$ ist, endlich, und dies ist bei Reihen mit positiven Gliedern eine ausreichende Bedingung für die Convergenz.

Setzt man ferner \Go{\Here-e-2-191-4}{(4)} in die Form
\[\frac{\alpha^s}{(m+1)^{s-1}} < (s-1)\,R_m < \frac{\beta^s}{m^{s-1}},\]
so sieht man, dass die beiden Grenzen beliebig nahe an $\alpha, \beta$ gebracht werden können, wenn man $s-1$ klein genug annimmt, und daraus ergiebt sich, dass $(s-1)\,R_m$ bei hinlänglich kleinem $s-1$ nicht mehr ausserhalb der Grenzen $\alpha, \beta$ liegen kann, wenn es sich nicht mit abnehmendem $s-1$ einem dieser Werthe unbegrenzt annähert. Da sich nun $R_m$ von $S$ nur durch einen Bestandtheil unterscheidet, der für jedes positive $s$ endlich ist, so ist der Satz hiermit bewiesen.

Es gilt der Satz aber auch dann noch, wenn die Ungleichheit \Go{\Here-e-2-191-3}{(3)} nicht für alle $n$ gilt, sondern wenn sie nur besteht, sobald $n$ eine beliebig gegebene Grenze $m$ überschritten hat. Auf
\NFolio{2}{697}Grund dieser Bemerkung kann man, wenn sich $n : \mu_n$ einem endlichen Grenzwerthe $\gamma$ nähert, $\alpha$ und $\beta$ diesem Grenzwerthe beliebig nahe annehmen, und erhält so die etwas präcisere Fassung des Theorems:

3. \emph{Sind die positiven Zahlen $\mu_1, \mu_2, \mu_3, \dots$ so beschaffen, dass}
\[\Lim\limits_{n=\infty} \frac{n}{\mu_n} = \gamma\]
\emph{ein endlicher Grenzwerth ist, so ist die unendliche Reihe}
\[S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \frac{1}{\mu_3^s} + \cdots\]
\emph{für jedes $s$, was grösser als 1 ist, convergent, und es ist}
\[\Lim\limits_{s=1} (s-1)\,S = \gamma.\]

Es sei jetzt irgend ein System $M$ von \emph{unendlich vielen} positiven Zahlen $\mu_n$ gegeben, die wir so ordnen
\Weq{e-2-191-5}{5}{\mu_1 \leqq \mu_2 \leqq \mu_3 \leqq \dots \qquad (M),}
so dass in der Reihe \Go{\Here-e-2-191-5}{(5)} niemals ein kleineres Glied auf ein grösseres folgt, und es bedeute $T$ die Anzahl von Gliedern in $M$, die nicht grösser als eine beliebig gegebene positive Grösse $t$ sind. Es gilt dann folgender Satz:

4. \emph{Wenn einer der beiden Grenzwerthe}
\Weq{}{6}{\Lim\limits_{n=\infty} \frac{n}{\mu_n}, \quad \Lim\limits_{t=\infty} \frac{T}{t}}
\emph{endlich ist, so hat der andere denselben endlichen Werth.}

Es sei zunächst
\Weq{e-2-191-7}{7}{\Lim\limits_{n=\infty} \frac{n}{\mu_n} = \gamma}
ein endlicher Grenzwerth. Dann werden die $\mu_n$ mit unendlich wachsendem $n$ nothwendig ins Unendliche wachsen müssen, und es giebt für jedes positive $t$ einen Werth $m$, so dass
\Weq{e-2-191-8}{8}{\mu_m \leqq t < \mu_{m+1};}
$m$ wächst zugleich mit $t$ ins Unendliche und es ist $T = m$ [wegen \Go{\Here-e-2-191-5}{(5)}]. Daher nach \Go{\Here-e-2-191-8}{(8)}
\Weq{e-2-191-9}{9}{\frac{m}{\mu_m} \geqq \frac{T}{t} > \frac{m}{\mu_{m+1}}.}

\NFolio{2}{698}Wenn nun $\gamma = 0$ ist, so folgt hieraus, indem man $t$ und $m$ ins Unendliche wachsen lässt, dass auch $T : t$ den Grenzwerth 0 hat. Ist aber $\gamma$ von 0 verschieden, so ist nach \Go{\Here-e-2-191-7}{(7)}
\[\Lim \frac{\mu_m}{\mu_{m+1}} = \Lim \frac{m}{m+1} = 1,\]
und daher nähern sich die beiden Grenzwerthe in \Go{\Here-e-2-191-9}{(9)} dem Werthe $\gamma$, und es folgt also:
\Weq{e-2-191-10}{10}{\Lim\limits_{t=\infty} \frac{T}{t} = \gamma.}

Setzen wir zweitens umgekehrt die Grenzgleichung \Go{\Here-e-2-191-10}{(10)} voraus, so wird auch jetzt $\mu_n$ mit $n$ ins Unendliche wachsen müssen, denn sonst würde, da die Gesammtzahl aller $\mu$ unendlich ist, $T$ schon für ein endliches $t$ unendlich, und $\gamma$ könnte nicht endlich sein.

Nehmen wir nun einen Werth $\mu_n$, der in der Reihe der unter einander gleichen
\[\mu_{m+1}, \; \mu_{m+2}, \; \dots, \; \mu_{m+l}\]
vorkommt, so dass
\[m + 1 \leqq n \leqq m + l,\]
so wird $T$, wenn $t$ durch den Werth $\mu_n$ geht, plötzlich um $l$ Einheiten wachsen, und das Verhältniss $T : t$ wächst um $l : \mu_n$. Da aber $T : t$ einen endlichen Grenzwerth haben soll, so muss
\Weq{e-2-191-11}{11}{\Lim \frac{l}{\mu_n} = 0}
sein. Wenn nun $t = \mu_n$ ist, so ist $T = m + l$, und folglich ist
\Weq{e-2-191-12}{12}{\frac{T}{t} = \frac{m+l}{\mu_n}, \quad \Lim \frac{m+l}{\mu_n} = \gamma.}

Ferner
\[\frac{m}{\mu_n} < \frac{n}{\mu_n} \leqq \frac{m+l}{\mu_n},\]
und folglich ist wegen \Go{\Here-e-2-191-11}{(11)} und \Go{\Here-e-2-191-12}{(12)}
\[\Lim \frac{n}{\mu_n} = \Lim \frac{m}{\mu_n} = \gamma.\]
Also ist aus der Gleichung \Go{\Here-e-2-191-10}{(10)} die Gleichung \Go{\Here-e-2-191-7}{(7)} gefolgert\footnote{Dieser Satz ist im Wesentlichen auf dieselbe Weise bewiesen bei Dirichlet-Dedekind, Supplement II. Vgl. auch Riemann's mathematische Werke, 2. Auflage, Nr.~XXX.}.

Mit Benutzung des Satzes 4. können wir nun dem Satze 3. auch die Form geben:

\NFolio{2}{699}5. \emph{Ist $T$ die Anzahl der Grössen $\mu_n$, die nicht grösser als $t$ sind, so ist}
\Weq{}{13}{\Lim\limits_{s=1}\sum\limits_{1,\,\infty}^{n}\frac{s-1}{\mu_n^{s-1}} = \Lim\limits_{t=\infty}\frac{T}{t},\Sic{2x389}}
\emph{wenn der Grenzwerth von $T:t$ endlich ist.}

Nehmen wir an, dass die Grössen $\mu_1, \mu_2, \mu_3, \ldots$ nicht nur den Bedingungen des Satzes 3., sondern noch den weiteren genügen, dass, wenn
\Weq{e-2-191-14}{14}{\mu_n = \frac{n+c_n}{\gamma}}
gesetzt wird, die $c_n$ mit unendlich wachsendem $n$ nicht unendlich werden (d.\,h. für jedes noch so grosse $n$ zwischen endlichen Grenzen eingeschlossen sind), so können wir den Satz 3. durch den noch schärferen ersetzen:

6. \emph{Haben die Zahlen $\mu_n$ die Eigenschaft, dass sich ein endliches $\gamma$ so bestimmen lässt, dass}
\Weq{}{15}{\gamma \mu_n - n = c_n}
\emph{mit unendlich wachsendem $n$ nicht unendlich wird, so hat die für jedes $s>1$ definirte Function von $s$}
\Weq{e-2-191-16}{16}{S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \cdots}
\emph{die Eigenschaft, dass die Differenz}
\Weq{}{17}{S - \frac{\gamma}{s-1} = C_s}
\emph{sich mit unendlich abnehmendem $s-1$ einer endlichen Grenze nähert}.

Um dies zu beweisen, setzen wir nach \Go{\Here-e-2-191-14}{(14)} und \Go{\Here-e-2-191-16}{(16)}:
\Weq{e-2-191-18}{18}{\sum\limits^{n} \frac{\gamma^s}{n^s} - S = \gamma^s \sum\limits^{n} \frac{1}{n^s}\left[1-\left(1+\frac{c_n}{n}\right)^{-s}\right].}

Wenn nun $\varepsilon$ ein positiver echter Bruch ist, so ist, wenn wir
\[a_n = \frac{1}{n^\varepsilon}\left[1-\left(1+\frac{c_n}{n}\right)^{-s}\right]\]
setzen, $a_n n^{1+\varepsilon}$ für ein unendlich wachsendes $n$ nicht unendlich, und folglich ist nach einem bekannten elementaren Satze der Reihenlehre $a_1 + a_2 + \cdots$ eine unbedingt convergente Reihe.

\NFolio{2}{700}Setzen wir nun
\[s = s_1 + \varepsilon,\]
so ergiebt sich aus \Go{\Here-e-2-191-18}{(18)}:
\[\sum \frac{\gamma^s}{n^s} - S = \gamma^s \sum \frac{a_s}{n^{s_1}},
\Sic{2x390}\]
und dies ist nach 1. eine für positive $s_1$ endliche und stetige Function von $s_1$. Für $s_1 = 1-\varepsilon$ wird aber $s=1$, und folglich ist
\Weq{e-2-191-19}{19}{\sum \frac{\gamma^s}{n^s} - S = D_s}
für $s=1$ endlich, nämlich gleich
\[D_1 = \sum \frac{\gamma c_n}{n(n+c_n)}.\]

Mit Anwendung einfacher Sätze aus der Theorie der $\Gamma$-Functionen lässt sich aber die Summe $\sum \dfrac{1}{n^s}$ durch ein bestimmtes Integral ausdrücken. Es ist
\[\frac{1}{n^s} = \frac{1}{\Gamma(s)}\int_0^{\infty} e^{-nx} x^{s-1}\, dx,\]
und folglich
\[\sum \frac{1}{n^s} = \frac{1}{\Gamma(s)}\int_0^{\infty} \frac{x^{s-1}e^{-x}\,dx}{1-e^{-x}}.\]

Ferner ist [nach dem Satze $(s-1)\Gamma(s-1) = \Gamma(s)$]:
\[\frac{1}{s-1} = \frac{1}{\Gamma(s)}\int_0^{\infty} e^{-x} x^{s-2}\, dx,\]
und daraus
\[\sum \frac{1}{n^s} - \frac{1}{s-1} = \frac{1}{\Gamma(s)}\int_0^{\infty} x^{s-1}e^{-x}\left(\frac{1}{1-e^{-x}} - \frac{1}{x}\right)dx.\]

Hierin ist die rechte Seite eine für alle positiven Werthe von $s$ stetige Function, die für $s=1$ in die Euler'sche Constante
\[\int_0^{\infty} e^{-x}\left(\frac{1}{1-e^{-x}} - \frac{1}{x}\right)dx = -\Gamma'(1) = 0{,}57721566\ldots\]
übergeht. Nun ist nach \Go{\Here-e-2-191-19}{(19)}:
\[D_s = \gamma^s\left(\sum \frac{1}{n^s} - \frac{1}{s-1}\right) - \left(S - \frac{\gamma_s}{s-1}\right),
\Sic{2x391}\]
\NFolio{2}{701}und daher
\Weq{e-2-191-20}{20}{\Lim\limits_{s=1}\left(S - \frac{\gamma_s}{s-1}\right) = -\gamma\,\Gamma'(1) + D_1 = C_1,\Sic{2x393}\Sic{2x392}}
wie zu beweisen war, endlich\footnote{Die hier gebrauchten Sätze über $\Gamma$-Functionen finden sich in den ausführlicheren Lehrbüchern der Integralrechnung, z.\,B. Serret-Harnack, Lehrbuch der Differential- und Integralrechnung, Bd.~II, S.~170\,f. (Leipzig 1885).}.

\WSec{2}{192}{Anwendung auf die Bestimmung der Classenzahl.}{Anwendung auf die Bestimmung der Classenzahl.}
Wir machen von diesen Sätzen jetzt die Anwendung auf die Theorie des Körpers $\Omega$. Wir verstehen unter den Zahlen $\mu_n$ des Theorems 5. die Normen der sämmtlichen Ideale des Körpers $\Omega$, also unter $T$ die Anzahl der Ideale in $\Omega$, deren Norm nicht grösser als eine gegebene positive Grösse $t$ ist, und erhalten
\Weq{e-2-192-1}{1}{\Lim\limits_{s=1}\sum \frac{s-1}{N(\mathfrak{a})^s} = \Lim\limits_{t=\infty}\frac{T}{t},}
und darin erstreckt sich die Summe der linken Seite auf \emph{alle} Ideale $\mathfrak{a}$ des Körpers. Die Ideale zerfallen nun nach \Go{\Here-s-2-153}{\S.\,153} in eine endliche Anzahl von Classen
\[A_1, A_2, \ldots, A_h,\]
und das grosse Ziel ist die Bestimmung dieser Zahl $h$, der \emph{Classenzahl}.

Die Ideale $\mathfrak{a}_1$ einer dieser Classen $A_1$ sind dadurch charakterisirt, dass ihre Producte mit einem und demselben ganzen Functionale $\varphi_1$, das der Classe $A_1^{-1}$ angehört, \emph{Hauptideale} sind, dass also
\[\varphi_1 \mathfrak{a}_1 = \alpha\]
eine ganze Zahl des Körpers $\Omega$ ist.

Ist die Norm von $\mathfrak{a}_1$ nicht grösser als $t$, so ist
\[N_a(\alpha) \leqq N_a(\varphi_1)\, t = t_1.\]

Ist $T_1$ die Anzahl der Ideale der Classe $A_1$, deren Normen nicht grösser als $t$ sind, so ist $T_1$ zugleich die Anzahl der nicht
\NFolio{2}{702}associirten durch $\varphi_1$ theilbaren ganzen Zahlen, deren Normen nicht grösser als $t_1$ sind, und nach dem Satze \Go{\Here-s-2-190}{\S.\,190},\,1. ist
\Weq{e-2-192-2}{2}{\Lim\limits_{t_1=\infty}\frac{T_1}{t_1} = \frac{g}{N_a(\varphi_1)},}
wenn $g$ die an der erwähnten Stelle angegebene Bedeutung hat, also eine \emph{von Null verschiedene}, durch die Natur des Körpers $\Omega$ bestimmte Zahl ist.

Wenn jetzt $T_2, t_2, \ldots, T_h, t_h$ die entsprechende Bedeutung für die Classen $A_2, \ldots, A_h$ haben, wie $T_1, t_1$ für $A_1$, so ist
\[T = T_1 + T_2 + \cdots + T_h,\]
\[\Tight \frac{T}{t} = \frac{T_1}{t_1}\, N_a(\varphi_1) + \frac{T_2}{t_2}\, N_a(\varphi_2) + \cdots + \frac{T_h}{t_h}\, N_a(\varphi_h),\]
und aus \Go{\Here-e-2-192-1}{(1)} und \Go{\Here-e-2-192-2}{(2)} ergiebt sich die fundamentale Formel:
\Weq{e-2-192-3}{3}{\Lim\limits_{s=1}\sum \frac{s-1}{N(\mathfrak{a})^s} = gh.}

Die Zahl $g$ können wir nach \Go{\Here-e-2-185-11}{\S.\,185,\,(11)}\Sic{2x394} als bekannt betrachten, wenn auch ihre wirkliche Berechnung noch auf der Voraussetzung beruht, dass ein Fundamentalsystem von Einheiten bekannt sei, und wenn auch die Ermittelung eines solchen Systemes in höheren Körpern immer als eine der grössten Schwierigkeiten betrachtet worden ist. Dann hängt die Berechnung der Classenzahl noch von der Bestimmung des Grenzwerthes auf der linken Seite von \Go{\Here-e-2-192-3}{(3)} ab, die natürlich auch nur in besonderen Fällen gelingt, doch aber oft wichtige Schlüsse über die Natur der Classenzahl gestattet. Wir wollen noch eine die Berechnung vorbereitende Umformung der Summe
\Weq{e-2-192-4}{4}{\sum \frac{1}{N(\mathfrak{a})^s} = \Phi(s)}
in ein unendliches Product entwickeln.

Es sei $\mathfrak{p}$ irgend ein Primideal $f^{\text{ten}}$ Grades im Körper $\Omega$, also
\[N(\mathfrak{p}) = p^f.\]
Dann ist die unendliche geometrische Reihe
\[1 + \frac{1}{N(\mathfrak{p})^s} + \frac{1}{N(\mathfrak{p})^{2s}} + \cdots = \frac{1}{1-p^{-sf}};\]
wenn man diese Reihen für alle verschiedenen Primideale $\mathfrak{p}$ mit einander multiplicirt, so erhält man nach bekannten Sätzen aus
\NFolio{2}{703}der Lehre von den unendlichen Reihen eine Summe von Gliedern
der Form
\[\left(\frac{1}{N(\mathfrak{p})^k}\,\frac{1}{N(\mathfrak{p}')^{k'}}\,\frac{1}{N(\mathfrak{p}'')^{k''}}\cdots\right)^s = \left(\frac{1}{N(\mathfrak{p}^k\mathfrak{p}'^{k'}\mathfrak{p}''^{k''}\dots)}\right)^s,\]
die alle in der Form $N(\mathfrak{a})^{-s}$ enthalten sind, und jedes solche
Glied ergiebt sich ein- und nur einmal. Danach ist also
\Weq{}{5}{\Phi(s) = \prod \frac{1}{1-N(\mathfrak{p})^{-s}}.}

Sind daher $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \dots,\Br  \mathfrak{p}_e$ die von einander verschiedenen
Primfactoren von $p$, und $f_1, f_2, \dots, f_e$ ihre Grade (\Go{\Here-s-2-143}{\S.\,143}), so
ergiebt sich
\Weq{e-2-192-6}{6}{\Phi(s) = \prod\limits^{p} \frac{1}{(1-p^{-sf_1})(1-p^{-sf_2})\dots(1-p^{-sf_e})},}
worin das unendliche Product $\prod$ über alle natürlichen Primzahlen
$p$ auszudehnen ist, und nach \Go{\Here-e-2-192-3}{(3)}, \Go{\Here-e-2-192-4}{(4)}
\Weq{e-2-192-7}{7}{gh = \Lim\limits_{s=1} (s-1)\Phi(s).}

Hieraus lässt sich ein für mannigfache Anwendungen wichtiger
Schluss ziehen:

Wenn wir aus der Entwickelung
\[1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots = \frac{1}{1-p^{-s}}\]
das Product für alle Primzahlen $p$ bilden, so ergiebt sich:
\Weq{e-2-192-8}{8}{\prod\limits^{p}\frac{1}{1-p^{-s}} = \sum\limits^{n}\frac{1}{n^s},}
worin sich die Summe auf der rechten Seite auf alle natürlichen
Zahlen $n$ erstreckt, und es hat also dies Product für alle Werthe
von $s$, die grösser als 1 sind, einen endlichen Werth. Der reciproke
Werth, nämlich das Product
\Weq{}{9}{P = \prod\limits^{p}(1-p^{-s}),}
dessen Factoren sämmtlich kleiner als 1 sind, hat daher, so
lange $s>1$ ist, einen von Null verschiedenen Werth. Diese
Eigenschaft bleibt nun erhalten, wenn wir bei der Bildung des
Productes $P$ nur einen Theil aller Primzahlen $p$ berücksichtigen,
weil das Product durch Weglassen beliebiger Factoren nur
vergrössert wird, ohne die Einheit je zu übersteigen.

\NFolio{2}{704}Daraus ergiebt sich, dass in dem Producte \Go{\Here-e-2-192-6}{(6)} die Theilproducte
\[\prod \frac{1}{1-p^{-sf}},\]
die sich über alle Primzahlen $p$ erstrecken, für die $f>1$ ist, auch
für $s=1$ noch endlich bleiben. Da andererseits $g, h$ bestimmte
von Null verschiedene Werthe haben, so ergiebt sich aus \Go{\Here-e-2-192-7}{(7)} der
wichtige Satz:

I. \emph{Durchläuft $\mathfrak{p}$ die Gesammtheit der Primideale
ersten Grades irgend eines algebraischen Körpers $\Omega$, so hat das Product}
\Weq{e-2-192-10}{10}{(s-1)\prod\frac{1}{1-N(\mathfrak{p})^{-s}}}
\emph{für $s=1$ einen endlichen von Null verschiedenen
Grenzwerth}.

Diese Eigenschaft bleibt auch dann noch erhalten, wenn bei
der Bildung des Productes eine beliebige \emph{endliche} Anzahl von
Primidealen ersten Grades ausgelassen wird.

Die Normen $N(\mathfrak{p})$ sind in der Formel \Go{\Here-e-2-192-10}{(10)} gleich natürlichen
Primzahlen $p$. Eine Primzahl $p$ kommt aber darin so oft
vor, als sie Primfactoren ersten Grades in $\Omega$ enthält, also höchstens
$n$ mal. Ist $\Omega$ ein \emph{Normalkörper}, so kommt auch wirklich
jede Primzahl $p$, die in Primfactoren ersten Grades zerlegbar
ist, genau $n$ mal\Sic{2x395} darin vor, und wir können für das Product \Go{\Here-e-2-192-10}{(10)}
auch setzen:
\[(s-1)\prod\frac{1}{(1-p^{-s})^n},\]
worin sich das Product $\prod$ auf alle in \emph{Primfactoren ersten
Grades zerlegbaren Primzahlen} $p$ erstreckt (\Go{\Here-s-2-160}{\S.\,160}).

Eine unmittelbare Folgerung des Satzes I. ist die:

\emph{In jedem algebraischen Körper giebt es unendlich
viele Primideale ersten Grades.}

\UnitStart{c-2-24}{2}{Abschnitt 24. Classenzahl der Kreistheilungskörper.}{Band II, Abschnitt 24}
\NextFolio{2}{705}\ChapterHead{Vierundzwanzigster Abschnitt.}{Classenzahl der Kreistheilungskörper.}
\WSec{2}{193}{Classenzahldarstellung im Kreistheilungskörper $\Omega_m$.}{Classenzahldarstellung im Kreistheilungskörper Ωm.}
Die allgemeinen Resultate über die Classenzahl $h$ sollen
nun angewandt werden auf den vollen Kreistheilungskörper $\Omega_m$
unter der bisherigen Voraussetzung, dass $m$ eine Potenz einer
Primzahl $q$ sei, und dass also
\Weq{}{1}{m = q^{\varkappa}, \quad \varphi(m) = q^{\varkappa-1}(q-1) = \mu}
gesetzt sei.

Im einundzwanzigsten Abschnitte (\Go{\Here-s-2-169}{\S.\,169}, 171) haben wir
gesehen, dass in $q$ nur ein Primideal $1^{\text{sten}}$ Grades aufgeht, und
dass eine zum Exponenten $f$ \emph{gehörige}, von $q$ verschiedene
Primzahl $p$ in $e$ verschiedene Primideale $f^{\text{ten}}$ Grades zerfällt.
Darin bedeutet $f$ den kleinsten positiven Exponenten, für den
\Weq{}{2}{p^f \equiv 1 \pmod{m}}
ist, und $e$ ist durch die Gleichung
\Weq{}{3}{\mu = ef}
bestimmt.

Die am Ende des vorigen Paragraphen durch die Formel \Go{\Here-e-2-192-6}{(6)}
bestimmte Function $\Phi(s)$ erhält daher hier den Ausdruck:
\Weq{e-2-193-4}{4}{\Phi(s) = \frac{1}{1-q^{-s}}\prod\frac{1}{(1-p^{-sf})^e},}
und darin erstreckt sich das Productzeichen $\prod$ auf alle Primzahlen
$p$, die von $q$ verschieden sind. Darin ist $s$ eine Variable,
die immer grösser als 1 ist, die sich schliesslich der Grenze 1
nähern soll.

\NFolio{2}{706}Um nun diesen Ausdruck für die Function $\Phi$ weiter umzuformen
und zur Berechnung vorzubereiten, hat man die Sätze
über die Abel'schen Gruppen und Gruppencharaktere zu benutzen,
die wir in den Paragraphen 14 bis 16 dieses Bandes
kennen gelernt haben.

Die Gesammtheit der durch $q$ nicht theilbaren Zahlen $n$
bildet, nach dem Modul $m$ genommen, eine Abel'sche Gruppe $\mathfrak{N}$
vom Grade $\mu$, deren Charaktere $\chi(n)$ im \Go{\Here-s-2-16}{\S.\,16} bestimmt sind. Es
war dabei ein kleiner Unterschied, je nachdem $q$ ungerade oder
$q=2$ ist.

1) Ist $q$ ungerade, so giebt es eine primitive Wurzel $c$ von $m$,
und für jede Zahl $n$ giebt es einen Index $\gamma$, so dass
\Weq{}{5}{n \equiv c^{\gamma} \pmod{m}.}
Ist dann $\Theta$ eine $\mu^{\text{te}}$ Einheitswurzel, so ist
\Weq{e-2-193-6}{6}{\chi(n) = \Theta^{\gamma},}
und die sämmtlichen $\mu$ Charaktere erhält man, wenn man für $\Theta$
die verschiedenen $\mu^{\text{ten}}$ Einheitswurzeln setzt.

Gehört $n$ zum Exponenten $f$, so ist $e$ der grösste gemeinschaftliche
Theiler von $\gamma$ und $\mu$, und $\chi(n)$ ist $f^{\text{te}}$ Einheitswurzel.

2) Für $q=2$, $m>4$ (den Fall $m=4$ berücksichtigen wir
hier nicht) hat jede ungerade Zahl $n$ zwei Indices $\alpha, \beta$, die nach
den Moduln $2, \frac{1}{2}\mu$ bestimmt sind, für die
\Weq{}{7}{n \equiv (-1)^{\alpha}\,5^{\beta} \pmod{m}}
ist. Als Charaktere erhält man, wenn $\varepsilon = \pm 1$ und $\Theta$ gleich
einer $\frac{1}{2}\mu^{\text{ten}}$ Einheitswurzel gesetzt wird:
\Weq{e-2-193-8}{8}{\chi(n) = \varepsilon^{\alpha}\Theta^{\beta};}
$f$ ist die kleinste positive Lösung der beiden Congruenzen:
\[\alpha f \equiv 0 \pmod{2}, \quad \beta f \equiv 0 \pmod{\tfrac{1}{2}\mu},\]
und $\chi(n)$ ist auch hier $f^{\text{te}}$ Einheitswurzel.

Für beide Fälle gilt aber die Bemerkung:

3) Gehört $n$ zum Exponenten $f$, so erhält man, wenn man $\chi$
die gesammte Gruppe der $\mu$ Charaktere durchlaufen lässt, aus
$\chi(n)$ jede $f^{\text{te}}$ Einheitswurzel $e$ mal.

Denn da die $\chi$ eine Abel'sche Gruppe bilden, so erhält
man zunächst jede $f^{\text{te}}$ Einheitswurzel, die überhaupt vorkommt,
gleich oft, nämlich so oft als den Werth 1, weil, wenn $\chi_1(n)=\chi_2(n)$
ist, $\chi_1\chi_2^{-1}(n) = \chi_0(n) = 1$ ist. Andererseits erhält man aber
\NFolio{2}{707}jede $f^{\text{te}}$ Einheitswurzel; denn wenn man im Falle 1) für $\Theta$ eine
primitive $\mu^{\text{te}}$, im Falle 2) eine primitive $\frac{1}{2}\mu^{\text{te}}$
Einheitswurzel, und im letzten Falle zugleich $\varepsilon = -1$ setzt\Sic{2x396}, so ist
$\chi(n)$ eine primitive $f^{\text{te}}$ Einheitswurzel, und aus deren Potenzen
kann man alle $f^{\text{ten}}$ Einheitswurzeln herleiten.

Bedeutet daher jetzt $x$ eine Variable, so ist, wenn $n$ zum Exponenten $f$
gehört, das über sämmtliche Charaktere $\chi$ erstreckte Product
\Weq{e-2-193-9}{9}{\prod\limits^{\chi} [1 - \chi(n)\,x] = (1-x^f)^e,}
und wenn man daher $x = p^{-s}$ setzt, so ergiebt sich aus \Go{\Here-e-2-193-4}{(4)}:
\Weq{}{10}{\Phi(s) = \frac{1}{1-q^{-s}} \prod\limits^{\chi} \prod\limits^{p} \frac{1}{1-\chi(p)\,p^{-s}},}
wenn sich das erste Productzeichen auf alle Charaktere $\chi$, das zweite auf
alle Primzahlen $p$ erstreckt. Es ist also $\Phi(s)$ ein Product aus einer
endlichen Zahl, $\mu$, von Factoren, deren jeder ein unendliches Product ist.

Jetzt wollen wir jeden Factor eines dieser unendlichen Producte nach
steigenden Potenzen von $p^{-s}$ entwickeln. Dadurch ergiebt sich
\[\frac{1}{1-\chi(p)\,p^{-s}} = 1 + \chi(p)\,p^{-s} + \chi(p^2)\,p^{-2s} + \chi(p^3)\,p^{-3s} + \cdots\]

Das Product aus allen Factoren, die man hieraus erhält, wenn $\chi$
festgehalten wird, während $p$ alle von $q$ verschiedenen Primzahlen
durchläuft, ist ein Aggregat von Gliedern der Form
\[\chi(p^k)\,\chi(p'^{k'})\,\chi(p''^{k''}) \cdots p^{-sk}\,p'^{-sk'}\,p''^{-sk''} \cdots = \chi(n)\,n^{-s},\]
und jedes Glied dieser Form kommt in dem Producte ein- und nur einmal vor
[vgl. \Go{\Here-e-2-192-8}{\S.\,192, (8)}]. Danach ergiebt sich die Umformung von $\Phi(s)$ in ein
endliches Product von unendlichen Reihen:
\Weq{e-2-193-11}{11}{\Phi(s) = \frac{1}{1-q^{-s}} \prod\limits^{\chi} \sum\limits^{n} \frac{\chi(n)}{n^s},}
worin sich die Summe auf alle durch $q$ nicht theilbaren Zahlen $n$ erstreckt
und das Product auf alle $\mu$ Charaktere $\chi$.

Dieser Ausdruck ist geeignet, um den Grenzwerth von $(s-1)\,\Phi(s)$ für
$s=1$ zu bestimmen.

Betrachten wir zunächst die dem Hauptcharakter $\chi = 1$ entsprechende
Summe
\[\sum\limits^{n} \frac{1}{n^s}.\]

\NFolio{2}{708}Man erhält die Zahlen $n$, wenn man von der Gesammtheit aller natürlichen
Zahlen $k$ die Vielfachen von $q$, d.\,h. die Gesammtheit der Zahlen $qk$
wegnimmt. Hiernach ist
\[\sum \frac{1}{n^s} = \sum \frac{1}{k^s} - \sum \frac{1}{q^s k^s} = (1-q^{-s}) \sum \frac{1}{k^s}.\]

Wenn man aber in dem Satze 3., \Go{\Here-s-2-191}{\S.\,191}, für die $\mu_n$ die Reihe der
natürlichen Zahlen $k$ setzt, so folgt:
\[\Lim\limits_{s=1} (s-1) \sum \frac{1}{k^s} = 1,\]
und wir erhalten daher
\Weq{}{12}{\Lim\limits_{s=1} \frac{s-1}{1-q^{-s}} \sum \frac{1}{n^s} = 1.}

Die anderen Factoren des Productes $\Phi(s)$ aber sind, wenn die
unendlichen Reihen nach steigenden Werthen von $n$ geordnet werden, nach
dem Satze 1., \Go{\Here-s-2-191}{\S.\,191}, stetige Functionen von $s$.

Denn die nach steigenden Werthen von $n$ geordnete Summe
\Weq{e-2-193-13}{13}{\sum \chi(n)}
ist zwar nicht convergent, kann aber doch dem absoluten Werthe nach nicht
über eine endliche Grenze hinausgehen. Denn so oft $n$ ein volles
Restsystem nach dem Modul $m$ durchläuft, kommt zu der Summe \Go{\Here-e-2-193-13}{(13)} ein
Beitrag hinzu, der nach \Go{\Here-s-2-11}{\S.\,11}, 6. den Werth 0 hat. Demnach ist, wenn $\chi$
nicht der Hauptcharakter ist,
\Weq{}{14}{\Lim\limits_{s=1} \sum\limits^{n} \frac{\chi(n)}{n^s} = \sum\limits^{n} \frac{\chi(n)}{n},}
und demnach erhalten wir für die Classenzahl $h$ im Kreistheilungskörper
$\Omega_m$ jetzt den Ausdruck
\Weq{e-2-193-15}{15}{g\,h = \prod\limits^{\chi} \sum\limits^{n} \frac{\chi(n)}{n},}
in dem sich das Productzeichen $\prod$ nur noch auf die \emph{vom Hauptcharakter
verschiedenen} Charaktere $\chi$ bezieht.

\WSec{2}{194}{Bestimmung der Summen $X$.}{Bestimmung der Summen X.}
Die unendlichen Reihen
\Weq{}{1}{X = \sum\limits^{n} \frac{\chi(n)}{n},}
\NFolio{2}{709}von denen hiernach die Bestimmung der Classenzahl noch abhängt, lassen
sich durch endliche Ausdrücke darstellen. Es ist nämlich
\[\frac{1}{n} = \int_0^1 x^{n-1}\,dx,\]
und demnach
\[X = \int_0^1 \sum \chi(n)\,x^{n-1}\,dx.\]

Nun bleibt $\chi(n)$ ungeändert, wenn $n$ um ein Vielfaches von $m$ wächst.
Versteht man aber unter $t$ den kleinsten positiven Rest von $n$ und setzt
\[n = t + ml,\]
so ist $\chi(n) = \chi(t)$, und es folgt:
\[X = \int_0^1 \sum\limits^{t} \chi(t)\,x^{t-1} \sum\limits_{0,\,\infty}^{l} x^{ml}\,dx.\]

Setzt man jetzt
\Weq{e-2-194-2}{2}{f(x) = \sum\limits^{t} \chi(t)\,x^t,}
so ist $f(x)$ eine ganze Function von $x$ vom Grade $m-1$, und zugleich ist
wegen der Relation $\sum \chi(t) = 0$:
\Weq{e-2-194-3}{3}{f(0) = 0,\quad f(1) = 0,}
also $f(x)$ durch $x(1-x)$ theilbar. Für $X$ ergiebt sich dann nach der
Summenformel für die geometrische Reihe $\sum x^{ml}$:
\Weq{e-2-194-4}{4}{X = \int_0^1 \frac{f(x)\,dx}{x(1-x^m)}.}

Um ein solches Integral zu finden, schreibt die Integralrechnung vor, den
rationalen Bruch unter dem Integralzeichen in Partialbrüche zu zerlegen.
Diese Partialbruch-Zerlegung ergiebt aber, wegen \Go{\Here-e-2-194-3}{(3)}, wenn
\[r = e^{\frac{2\pi i}{m}}\]
gesetzt wird:
\[\frac{f(x)}{x(1-x^m)} = -\frac{1}{m} \sum\limits_{1,\,m-1}^{s} \frac{f(r^s)}{x-r^s}\]
[Bd.~I, \Go{\Here-e-1-29-11}{\S.\,29, (11)}], und nun haben wir weiter nach bekannten
\NFolio{2}{710}elementaren Sätzen der Integralrechnung, \emph{wenn $\alpha$ irgend einen Winkel
zwischen 0 und $2\pi$ bedeutet,}
\[\int_0^1 \frac{dx}{x-e^{i\alpha}} = \tfrac{1}{2}\log\left(4\sin^2\frac{\alpha}{2}\right) + i\,\frac{\pi-\alpha}{2}.\]
Hieraus ergiebt sich nach \Go{\Here-e-2-194-4}{(4)}:
\Weq{e-2-194-5}{5}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^s)\left[\tfrac{1}{2}\log 4\left(\sin\frac{s\pi}{m}\right)^2 - \frac{i\pi(m-2s)}{2m}\right].\Sic{2x397}}

Hierin ist nach \Go{\Here-e-2-194-2}{(2)}
\Weq{e-2-194-6}{6}{f(r^s) = \sum\limits^{t}\chi(t)\,r^{ts},}
und daraus ergiebt sich [wegen \Go{\Here-e-2-194-3}{(3)}]:
\Weq{e-2-194-7}{7}{\sum\limits_{1,\,m-1}^{s} f(r^s) = \sum\limits_{0,\,m-1}^{s} f(r^s) = 0,}
da
\[\sum\limits_{0,\,m-1}^{s} r^{st} = 0\]
ist. Hiernach vereinfacht sich die Formel \Go{\Here-e-2-194-5}{(5)} noch etwas und ergiebt
\Weq{e-2-194-8}{8}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^s)\left[\tfrac{1}{2}\log\left(\sin\frac{s\pi}{m}\right)^2 + \frac{i\pi s}{m}\right],\Sic{2x398}}
wofür man auch, wenn man $s$ durch $m-s$ ersetzt und wieder \Go{\Here-e-2-194-7}{(7)} benutzt,
\Weq{e-2-194-9}{9}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^{-s})\left[\tfrac{1}{2}\log\left(\sin\frac{s\pi}{m}\right)^2 - \frac{i\pi s}{m}\right]\Sic{2x399}}
setzen kann.

Aus \Go{\Here-e-2-194-6}{(6)} folgt aber
\[f(r^{-s}) = \sum\limits^{t}\chi(t)\,r^{-ts},\]
und die nach $t$ genommene Summe ändert sich nicht, wenn $t$ durch $m-t$
ersetzt wird. Daraus folgt:
\[f(r^{-s}) = \chi(-1)\,f(r^s).\]

Der Factor $\chi(-1)$ hat den Werth $+1$ oder $-1$, da sein Quadrat $=+1$
ist. Wir unterscheiden daher jetzt zwei Arten von Charakteren $\chi_1(n)$,
$\chi_2(n)$, so dass
\Weq{}{10}{\chi_1(-1) = 1,\quad \chi_2(-1) = -1}
\NFolio{2}{711}ist, und danach sind auch die Functionen $f$ in $f_1$ und $f_2$ zu
unterscheiden, so dass
\Weq{e-2-194-11}{11}{f_1(r^{-s}) = f_1(r^s), \quad f_2(r^{-s}) = -\,f_2(r^s)}
wird. Ebenso unterscheiden wir die Ausdrücke \Go{\Here-e-2-194-8}{(8)}, \Go{\Here-e-2-194-9}{(9)} als $X_1$
und $X_2$, und es ergiebt sich, wenn man beide Ausdrücke addirt,
nach \Go{\Here-e-2-194-11}{(11)}:
\Weq{e-2-194-12}{12}{\begin{aligned}
X_1 &= -\frac{1}{2m}\sum\limits_{1,\,m-1}^{s} f_1(r^s)\,\log\left(\sin\frac{s\pi}{m}\right)^{2}, \\
X_2 &= -\frac{i\pi}{m^2}\sum\limits_{1,\,m-1}^{s} s\,f_2(r^s).
\end{aligned}\Sic{2x400}}

\WSec{2}{195}{Ueber die Classenzahl in dem in $\Omega_m$ enthaltenen reellen Körper.}{Ueber die Classenzahl in dem in Ωm enthaltenen reellen Körper.}
Unsere allgemeinen Principien können auch angewandt werden, um die
Classenzahlen in den Theilern des Körpers $\Omega_m$ zu bestimmen.

Insbesondere sind die Formeln \Go{\Here-e-2-192-6}{(6)}, \Go{\Here-e-2-192-7}{(7), \S.\,192} anwendbar, wenn
wir die Grade der Primideale in einem solchen Theiler kennen. Die
Frage nach dem Verhältniss der Classenzahlen in den Theilern eines
Körpers $\Omega_m$ zu der Classenzahl in $\Omega_m$ selbst ist von
grossem Interesse und soll hier für den Fall behandelt werden, dass
es sich um den in $\Omega_m$ enthaltenen reellen Körper $H_m$
handelt, den wir ja schon im \Go{\Here-s-2-176}{\S.\,176} f. untersucht haben\footnote{Vgl.
Kummer, „Bestimmung der Anzahl u.\,s.\,f.“. Crelle's Journ., Bd.~40 (1849).}. Es hat sich dort ergeben, dass
$q$ im Körper $H_m$ die $\tfrac12\mu^{\text{te}}$ Potenz einer
Primzahl ersten Grades ist, dass die anderen Primzahlen $p$ in $e_1$
Primfactoren $f_1^{\text{ten}}$ Grades zerfallen, so dass
\Weq{}{1}{f_1 e_1 = \tfrac{1}{2}\mu,}
und dass zwei Arten von Primzahlen $p_1$, $p_2$ zu unterscheiden
sind, so dass bei den Primzahlen erster Art $f_1 = \tfrac12 f$,
$e_1 = e$, bei denen der zweiten Art $f_1 = f$, $e_1 = \tfrac12 e$
ist.

Für den Körper $H_m$ erhalten wir demnach aus \Go{\Here-e-2-192-6}{\S.\,192, (6)}, \Go{\Here-e-2-192-7}{(7)}
die Classenzahl $h_1$ nach der Formel:
\Weq{}{2}{\Folio{2}{712}g_1 h_1 = \Lim\limits_{s=1} (s-1)\,\Phi_1(s),}
\Weq{}{3}{\Tight \Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{p_1}\frac{1}{(1-p_1^{-\frac{1}{2}sf})^{e}}\;\prod\limits^{p_2}\frac{1}{(1-p_2^{-sf})^{\frac{1}{2}e}},}
worin sich die beiden Productzeichen auf alle Primzahlen $p_1$ und
$p_2$ beziehen. Mit Benutzung der oben erklärten Zeichen $f_1$,
$e_1$ kann man dafür auch setzen:
\Weq{}{4}{\Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{p}\frac{1}{(1-p^{-sf_1})^{e_1}},}
und das Productzeichen auf \emph{alle} Primzahlen $p$ erstrecken.

Die Bedeutung von $g_1$ ergiebt sich aus \Go{\Here-e-2-190-11}{\S.\,190, (11)}.

Nun wollen wir aus der Gruppe $C$ der Charaktere $\chi$ einen
Theiler $C_1$ aussondern, der aus allen den Charakteren $\chi_1$
bestehen soll, für die
\Weq{e-2-195-5}{5}{\chi_1(-1) = +1}
ist. Zunächst ist klar, dass diese Charaktere $\chi_1$ eine Gruppe
$C_1$ bilden. Diese Gruppe ist aber nicht mit $C$ identisch, weil
es gewiss einen Charakter $\chi_0$ giebt, für den $\chi_0(-1) = -1$
ist. Wir brauchen, um einen solchen zu erhalten, nur in \Go{\Here-e-2-193-6}{\S.\,193,
(6)} für $\Theta$ eine primitive $\mu^{\text{te}}$ Einheitswurzel,
oder in \Go{\Here-e-2-193-8}{\S.\,193, (8)} $\varepsilon = -1$ zu setzen. Dann bildet die
Gesammtheit der Charaktere $\chi_0\chi_1$, die alle nicht zu $C_1$
gehören, eine Nebengruppe $C_2$, deren Elemente mit $\chi_2$
bezeichnet werden mögen. Jeder Charakter $\chi$ ist also dann
entweder in $C_1$ oder in $C_2$ enthalten, denn wenn $\chi$ nicht
in $C_1$ vorkommt, so kommt $\chi_0^{-1}\chi$ darin vor, und
folglich $\chi$ in $C_2$. Es ist daher $C_1$ ein Theiler von $C$
vom Index 2.

Die Charaktere $\chi_1$ kann man auf folgende Art bilden:

1) Ist $m$ ungerade, so setzen wir, wie in \Go{\Here-s-2-193}{\S.\,193},
\[n \equiv c^{\gamma} \pmod{m},\]
und lassen in
\Weq{e-2-195-6}{6}{\chi_1(n) = \Theta^{\gamma}}
$\Theta$ die Gesammtheit der $\tfrac12\mu^{\text{ten}}$
Einheitswurzeln durchlaufen.

2) Ist $m$ gerade, so setzen wir
\[n \equiv (-1)^{\alpha}5^{\beta},\]
und erhalten
\Weq{e-2-195-7}{7}{\chi_1(n) = \Theta^{\beta},}
worin $\Theta$ wieder die sämmtlichen $\tfrac12\mu^{\text{ten}}$
Einheitswurzeln durchläuft.

\NFolio{2}{713}Beides ergiebt sich leicht dadurch, dass für $n = -1$ im ersten
Falle $\gamma = \tfrac12\mu$, im zweiten $\alpha=1$, $\beta=0$ ist,
also beide Male $\chi_1(-1)=1$ ist, und dass jede der Formeln \Go{\Here-e-2-195-6}{(6)},
\Go{\Here-e-2-195-7}{(7)} genau $\tfrac12\mu$ verschiedene Charaktere darstellt.

Worauf es nun wesentlich ankommt, ist Folgendes:

\emph{Ist $p$ irgend eine von $q$ verschiedene Primzahl, so
erhält man in der Form $\chi_1(p)$, wenn $\chi_1$ die Gruppe $C_1$
durchläuft, jede $f_1^{\text{te}}$ Einheitswurzel, und jede gleich
oft, also $e_1$ mal.}

Dass alle $\chi_1(p)$ Einheitswurzeln vom Grade $f_1$ sind, ist
klar, denn es ist immer (vgl. \Go{\Here-s-2-177}{\S.\,177}) $p^{f_1}\equiv\pm1\pmod{m}$,
und daher
\[[\chi_1(p)]^{f_1} = \chi_1(\pm1) = 1.\]

Wenn aber unter den $\chi_1(p)$ eine primitive $f_1^{\text{te}}$
Einheitswurzel vorkommt, so kommen alle anderen $f_1^{\text{ten}}$
Einheitswurzeln auch darunter vor, und gleich oft, nämlich so oft
wie die Einheitswurzel 1.

Dies folgt unmittelbar aus der Gruppennatur der $\chi_1$. Es ist
also nun noch zu zeigen, dass unter den $\chi_1(p)$ \emph{eine primitive}
$f_1^{\text{te}}$ Einheitswurzel vorkommt.

Diese Möglichkeit ergiebt sich aber aus der Bestimmung von $\chi_1$
sehr einfach. Ist zunächst $\Theta$ in \Go{\Here-e-2-195-6}{(6)} bei \emph{ungeradem} $m$ eine
\emph{primitive} Einheitswurzel vom Grade $\tfrac12\mu$, und ist $\gamma$
der Index von $p$, so ist eine Potenz von $\Theta^{\gamma}$,
$\Theta^{\gamma\lambda}$ dann und nur dann $=1$, wenn
\[2\gamma\lambda \equiv 0 \pmod{\mu}.\]

Nun ist $\mu=ef$ und $e$ der grösste gemeinschaftliche Theiler von
$\gamma$ und $\mu$; und daher wird diese Bedingung
$2\lambda\equiv0\pmod{f}$. Es ist aber nach \Go{\Here-s-2-177}{\S.\,177}, 3. $f_1=f$
oder $=\tfrac12 f$, je nachdem $f$ ungerade oder gerade ist, und
folglich muss $\lambda\equiv0\pmod{f_1}$ sein. Also ist
$\Theta^{\gamma}$ primitive $f_1^{\text{te}}$ Einheitswurzel.

Ist aber $m$ \emph{gerade}, so nehmen wir in \Go{\Here-e-2-195-7}{(7)} gleichfalls für $\Theta$
eine primitive $\tfrac12\mu^{\text{te}}$ Einheitswurzel und setzen
\[p \equiv (-1)^{\alpha}5^{\beta} \pmod{m},\]
so dass $f$ die kleinste positive Zahl ist, die den Congruenzen
\[\alpha f \equiv 0 \pmod{2}, \quad \beta f \equiv 0 \pmod{\tfrac12\mu}\]
genügt. Es ist nun $\Theta^{\beta\lambda}$ nur dann $=1$, wenn
$\beta\lambda\equiv0\pmod{\tfrac12\mu}$ ist. Wenn nicht $\lambda=1$,
also $\beta=0$ ist, so ist der kleinste Werth, den $\lambda$ haben
kann, gerade, und daher ist dieser kleinste Werth von $\lambda=f$.

\NFolio{2}{714}Wenn aber $\lambda=1$ ist, so muss $\beta=0$ sein, und es sind
noch zwei Fälle möglich:
\[\begin{aligned}
&\text{entweder}\quad f=1,\ \alpha=0,\ p\equiv\phantom{-}1\pmod{m},\ \lambda=f\\
&\text{oder}\qquad\quad\, f=2,\ \alpha=1,\ p\equiv -1\pmod{m},\ \lambda=\tfrac12 f.
\end{aligned}\]

Nur in diesem letzten Falle gehört $p$ zur ersten Art, und es
folgt also, dass auch hier allgemein $\Theta^{\beta}$ eine
primitive $f_1^{\text{te}}$ Einheitswurzel ist. Hiermit ist dann
der Satz bewiesen.

Dieser Satz gestattet uns die Anwendung der Formel \Go{\Here-e-2-193-9}{\S.\,193, (9)},
die hier ergiebt:
\Weq{}{8}{(1-p^{-sf_1})^{e_1} = \prod\limits^{\chi_1}\bigl[1-\chi_1(p)p^{-s}\bigr],}
worin sich das Product auf alle Charaktere $\chi_1$ der Gruppe
$C_1$ erstreckt, und nun lässt sich die Function $\Phi_1(s)$
ebenso wie $\Phi(s)$ im \Go{\Here-s-2-193}{\S.\,193} weiter entwickeln. Man erhält auf
demselben Wege, wie dort, die Formel \Go{\Here-e-2-193-11}{(11)}:
\Weq{}{9}{\Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{\chi_1}\sum\limits^{n}\frac{\chi_1(n)}{n^s},}
und wenn man zur Grenze $s=1$ übergeht,
\Weq{e-2-195-10}{10}{g_1 h_1 = \prod\limits^{\chi_1}\sum\limits^{n}\frac{\chi_1(n)}{n},}
worin aber jetzt das Product auf alle Charaktere der Gruppe $C_1$
\emph{mit Ausnahme des Hauptcharakters} zu erstrecken ist. Dieses Product
ist also ein Theil des Productes, durch welches im \Go{\Here-s-2-193}{\S.\,193} die
Zahl $gh$ ausgedrückt ist.

Die Zahlen $g$, $g_1$ ergeben sich aus dem im \Go{\Here-e-2-190-11}{\S.\,190, (11)}
angegebenen allgemeinen Ausdrucke:
\Weq{e-2-195-11}{11}{\frac{2^{\nu}\pi^{n-\nu}L}{w\sqrt{\pm\Delta}}.}

Da, wie im \Go{\Here-s-2-178}{\S.\,178} nachgewiesen ist, die Einheiten in $\Omega_m$
und $H_m$, von den Einheitswurzeln abgesehen, dieselben sind, so
ist auch ein Fundamentalsystem von Einheiten in $H_m$ zugleich ein
Fundamentalsystem in $\Omega_m$.

Bedeutet $\varepsilon_1,\Br \varepsilon_2,\Br \dots,\Br \varepsilon_{\nu-1}$
daher ein Fundamentalsystem reeller Einheiten, und sind
$\varepsilon_{i,1},\Br \varepsilon_{i,2},\Br \dots,\Br \varepsilon_{i,\nu}$ die
conjugirten Einheiten zu $\varepsilon_i$, so sind die conjugirten
Logarithmen im Körper $H_m$:
\[\log|\varepsilon_{i,1}|,\ \log|\varepsilon_{i,2}|,\ \dots,\ \log|\varepsilon_{i,\nu}|,\]
dagegen im Körper $\Omega_m$, in dem nur conjugirt imaginäre Paare
vorkommen (\Go{\Here-s-2-185}{\S.\,185}),
\[2\log|\varepsilon_{i,1}|,\ 2\log|\varepsilon_{i,2}|,\ \dots,\ 2\log|\varepsilon_{i,\nu}|.\]

\NFolio{2}{715}Bezeichnen wir daher mit
\Weq{e-2-195-12}{12}{E = \pm \begin{vmatrix} \log|\varepsilon_{1,1}|, & \log|\varepsilon_{1,2}|, & \ldots, & \log|\varepsilon_{1,\nu-1}| \\ \log|\varepsilon_{2,1}|, & \log|\varepsilon_{2,2}|, & \ldots, & \log|\varepsilon_{2,\nu-1}| \\ \cdots & \cdots & \cdots & \cdots \\ \log|\varepsilon_{\nu-1,1}|, & \log|\varepsilon_{\nu-1,2}|, & \ldots, & \log|\varepsilon_{\nu-1,\nu-1}| \end{vmatrix}}
den Regulator des Körpers $H_m$ (\Go{\Here-s-2-187}{\S.\,187}), so ist bei der Anwendung des Ausdruckes \Go{\Here-e-2-195-11}{(11)} im Körper $\Omega_m$
\[L = 2^{\nu-1} E,\]
und im Körper $H_m$
\[L = E\]
zu setzen. Es ist ferner
\[\begin{aligned}
\text{in } \Omega_m: & \quad n = \mu, \quad \nu = \tfrac{1}{2}\mu, \\
\text{in } H_m: & \quad n = \tfrac{1}{2}\mu, \quad \nu = \tfrac{1}{2}\mu.
\end{aligned}\]

Im Körper $H_m$ sind nur die zwei Einheitswurzeln $\pm 1$ enthalten. In $\Omega_m$ sind die mit positivem und negativem Zeichen genommenen Potenzen von $r$, sonst aber keine Einheitswurzeln enthalten (\Go{\Here-s-2-175}{\S.\,175}), und bei der Zählung ist noch zu beachten, dass bei geradem $m$ unter den Potenzen von $r$ auch $-1$ enthalten ist, bei ungeradem $m$ nicht. Daher haben wir
\[\begin{aligned}
\text{in } \Omega_m: & \quad w = 2m, \quad m \text{ ungerade} \\
& \quad = m, \quad m \text{ gerade,} \\
\text{in } H_m: & \quad w = 2.
\end{aligned}\]

Endlich haben wir noch, wenn $\Delta$, $\Delta_1$ die Grundzahlen der Körper $\Omega_m$, $H_m$ sind (\Go{\Here-s-2-176}{\S.\,176}):
\[\begin{aligned}
\pm \Delta & = q\Delta_1^2 \quad m \text{ ungerade} \\
& = 4\Delta_1^2 \quad m \text{ gerade,}
\end{aligned}\]
und es folgt, wenn wir der Einfachheit wegen $\nu$ für $\tfrac{1}{2}\mu$ setzen:
\[\begin{aligned}
g & = \frac{2^{2(\nu-1)}\pi^\nu E}{m\sqrt{q}\,\Delta_1} \quad m \text{ ungerade} \\
g & = \frac{2^{2(\nu-1)}\pi^\nu E}{m\Delta_1} \quad m \text{ gerade,}
\end{aligned}\]
\Weq{e-2-195-13}{13}{\Tight g_1 = \frac{2^{\nu-1}E}{\sqrt{\Delta_1}},}
woraus
\Weq{e-2-195-14}{14}{\begin{aligned}
g & = \frac{2^{\nu-1}\pi^\nu g_1}{m\sqrt{q\Delta_1}} \quad m \text{ ungerade} \\
& = \frac{2^{\nu-1}\pi^\nu g_1}{m\sqrt{\Delta_1}} \quad m \text{ gerade.}
\end{aligned}}

\NFolio{2}{716}Wenn wir die Formel \Go{\Here-e-2-195-10}{(10)} mit der Formel \Go{\Here-e-2-193-15}{\S.\,193, (15)} verbinden und die im \Go{\Here-s-2-194}{\S.\,194} eingeführte Bezeichnung
\[X_1 = \sum\limits^{n} \frac{\chi_1(n)}{n}, \quad X_2 = \sum\limits^{n} \frac{\chi_2(n)}{n}\]
gebrauchen, so ergiebt sich
\[g\,h = g_1 h_1 \prod X_2.\]

Ersetzt man $g$ durch seinen Werth \Go{\Here-e-2-195-14}{(14)}, so folgt für die Classenzahl
\Weq{e-2-195-15}{15}{h = k h_1,}
wenn
\Weq{e-2-195-16}{16}{\begin{aligned}
k & = \frac{m\sqrt{q\Delta_1}}{2^{\nu-1}\pi^\nu} \prod X_2 \quad \text{bei ungeradem } m \\
& = \frac{m\sqrt{\Delta_1}}{2^{\nu-1}\pi^\nu} \prod X_2 \quad \text{bei geradem } m,
\end{aligned}}
und worin [nach \Go{\Here-e-2-195-10}{(10)}, \Go{\Here-e-2-195-13}{(13)}]:
\Weq{e-2-195-17}{17}{h_1 = \frac{\sqrt{\Delta_1}}{2^{\nu-1}E} \prod X_1}
die Classenzahl des Körpers $H_m$ ist. Im letzteren Ausdrucke erstreckt sich das Product auf alle Charaktere $\chi_1$ der Gruppe $C_1$ \emph{mit Ausnahme des Hauptcharakters}.

Dass $k$ eine ganze Zahl ist, und daher $h$ ein Vielfaches von $h_1$, wird sich bald zeigen. Die Zahlen $k$ und $h_1$ heissen der \emph{erste und zweite Factor der Classenzahl}.

In dem Falle, dass
\[m = 2^\varkappa\]
eine Potenz von 2 ist, haben wir nach \Go{\Here-e-2-176-7}{\S.\,176, (7)}:
\[\Delta_1 = 2^{(\varkappa-1)2^{\varkappa-2}-1},\]
und wenn wir diesen Werth einsetzen, so können wir für die vorstehenden Formeln in diesem Falle schreiben:
\Weq{e-2-195-18}{18}{\begin{aligned}
k & = \frac{\sqrt{2}\,2^{2^{\varkappa-3}(\varkappa-3)}\,2^\varkappa}{\pi^\nu} \prod X_2 \\
h_1 & = \frac{\sqrt{2}\,2^{2^{\varkappa-3}(\varkappa-3)}}{E} \prod X_1.
\end{aligned}}

\NextFolio{2}{717}\WSec{2}{196}{Classenzahl im Körper der achten Einheitswurzeln.}{Classenzahl im Körper der achten Einheitswurzeln.}
Wir wollen, einerseits zur Veranschaulichung der bisherigen Resultate, andererseits um für die später anzuwendende vollständige Induction eine Basis zu gewinnen, den Fall $m = 8$, $\mu = 4$, $\nu = 2$ zunächst behandeln.

Hier haben wir ausser dem Hauptcharakter nur drei Charaktere, nämlich, wenn
\[n \equiv (-1)^\alpha 5^\beta \pmod{8}\]
ist,
\[\begin{aligned}
\chi_1(n) & = (-1)^\beta \\
\chi_2(n) & = (-1)^\alpha \\
\chi_3(n) & = (-1)^{\alpha+\beta}.
\end{aligned}\]

Für $n = -1$ ist $\alpha = 1$, $\beta = 0$, und folglich gehört $\chi_1$ zur ersten, $\chi_2$, $\chi_3$ zur zweiten Art [\Go{\Here-e-2-195-5}{\S.\,195, (5)}], und es ergeben sich für die vier Zahlen $n = 1, 3, 5, 7$ folgende Werthe dieser Charaktere:
\[\begin{aligned}
\chi_1: & \quad +1, \; -1, \; -1, \; +1 \\
\chi_2: & \quad +1, \; -1, \; +1, \; -1 \\
\chi_3: & \quad +1, \; +1, \; -1, \; -1.
\end{aligned}\]

Daraus erhält man die drei Functionen $f_1, f_2, f_3$ [\Go{\Here-e-2-194-2}{\S.\,194, (2)}]:
\[\begin{aligned}
f_1(x) & = x - x^3 - x^5 + x^7 = x(1-x^2)(1-x^4) \\
f_2(x) & = x - x^3 + x^5 - x^7 = x(1-x^2)(1+x^4) \\
f_3(x) & = x + x^3 - x^5 - x^7 = x(1+x^2)(1-x^4).
\end{aligned}\]

Für $r$ können wir setzen:
\[r = \frac{1+i}{\sqrt{2}}, \quad r^2 = i, \quad r^3 = -\frac{1-i}{\sqrt{2}}, \quad r^4 = -1,\]
und danach ergiebt sich:
\[\begin{aligned}
f_1(r) & = 2\sqrt{2}, & f_2(r) & = 0, & f_3(r) & = 2\sqrt{2}\,i, \\
f_1(r^2) & = 0, & f_2(r^2) & = 4i, & f_3(r^2) & = 0, \\
f_1(r^3) & = -2\sqrt{2}, & f_2(r^3) & = 0, & f_3(r^3) & = 2\sqrt{2}\,i.
\end{aligned}\]

Für $x = r^4$ verschwinden alle drei Functionen $f(x)$, und für $x = r^5, r^6, r^7$ erhält $f_1(x)$ dieselben, $f_2(x)$ und $f_3(x)$ die entgegengesetzten Werthe, wie für $x = r^3, r^2, r$.

\NFolio{2}{718}Demnach ergiebt sich aus \Go{\Here-e-2-194-12}{\S.\,194, (12)} mit Rücksicht auf die trigonometrische Formel
\[\sin\frac{3\pi}{8} = \cos\frac{\pi}{8}\]
\[\Tight X_1 = -\frac{1}{\sqrt{2}} \log \tg\frac{\pi}{8}, \quad X_2 = \frac{-\pi}{4}, \quad X_3 = \frac{-\pi}{2\sqrt{2}}.
\Sic{2x401}\]

Nun ist
\[\tau = \frac{r-1}{r^2(r+1)} = \tg\frac{\pi}{8} = \sqrt{2} - 1\]
eine Einheit des Körpers $H_8$, der hier nichts Anderes ist, als der aus $\sqrt{2}$ entspringende quadratische Körper, und die Einheiten darin erhält man also aus den Lösungen der Pell'schen Gleichung
\[u^2 - 2v^2 = \pm 1\]
in der Form $u + v\sqrt{2}$.

Die kleinste positive Lösung dieser Pell'schen Gleichung ist aber $u = 1$, $v = 1$, und folglich findet man nach Bd.~I, \Go{\Here-s-1-128}{\S.\,128} alle Einheiten in $H_8$ in der Form $\pm(1+\sqrt{2})^a$, worin $a$ ein positiver oder negativer ganzzahliger Exponent ist; $\tau$ ergiebt sich hieraus für $a = -1$, und daher sind alle Einheiten auch in der Form
\[\pm \tau^a\]
enthalten. Es ist also $\tau$ eine \emph{fundamentale Einheit}, und die in den Formeln des vorigen Paragraphen vorkommende Determinante $E$ [\Go{\Here-e-2-195-12}{\S.\,195, (12)}] wird hier (da $\tau$ ein echter Bruch ist):
\[E = -\log \tau.\]

Man erhält also aus \Go{\Here-e-2-195-15}{\S.\,195, (15)}, \Go{\Here-e-2-195-18}{(18)}:
\[h_1 = 1, \quad k = 1, \quad h = 1.\]

Der Körper $\Omega_8$ ist also ein \emph{einclassiger}, d.\,h. ein solcher, in dem die Zerlegung der ganzen Zahlen in Primfactoren nach denselben Gesetzen, wie im Körper der rationalen Zahlen, möglich ist.

Es hat sich dabei zugleich ergeben, dass alle Einheiten im Körper $H_8$ in der Form $\pm \tau^a$ darstellbar sind. Die conjugirten Werthe der Einheit $\tau$ sind aber
\[\tau_1 = \tg\frac{\pi}{8}, \quad \tau_3 = -\tg\frac{3\pi}{8} = -\tau_1^{-1},\]
und haben also verschiedene Zeichen. Wir schliessen daraus für diesen Fall auf den Satz:

\NFolio{2}{719}\emph{Eine Einheit in $H_8$, die mit ihren Conjugirten von einerlei Zeichen ist,
ist, vom Zeichen abgesehen, das Quadrat einer Einheit.}

\WSec{2}{197}{Recurrente Berechnung der Classenzahl im Körper $\Omega_m$, wenn $m$ eine Potenz von 2 ist.}{Recurrente Berechnung der Classenzahl im Körper Ωm, wenn m eine Potenz von 2 ist.}
Zur allgemeinen Bestimmung der Classenzahl im Körper $\Omega_m$ unter
der Voraussetzung, dass $m$ irgend eine Potenz von 2 und grösser als 8
ist, wenden wir ein recurrirendes Verfahren an. Es sei also
\Weq{}{1}{m = 2^\varkappa, \quad \mu = 2^{\varkappa-1}, \quad
\nu = 2^{\varkappa-2}, \quad \nu' = 2^{\varkappa-3}.}

Neben dem Körper $\Omega_m$ betrachten wir den Körper $\Omega_\mu$,
der ein Theiler von $\Omega_m$ ist, und den wir hier auch mit $\Omega_m'$
bezeichnen wollen. Es sei $h'$ die Classenzahl im Körper $\Omega_m'$,
d.\,h. die Zahl, die sich aus $h$ ergiebt, wenn $\varkappa$ in
$\varkappa - 1$ verwandelt wird, und wir setzen
\Weq{}{2}{h = h' H.}

Setzen wir $h'$ als schon bekannt voraus, so kommt es nur noch auf die
Berechnung von $H$ an, was, wie sich zeigen wird, eine ganze Zahl ist.
Indem wir $h$ und $h'$ wie im \Go{\Here-s-2-195}{\S.\,195} zerlegen, setzen wir
\Weq{}{3}{h = k\,h_1, \qquad h' = k'\,h_1',}
\Weq{e-2-197-4}{4}{\Tight k = k'A, \qquad h_1 = h_1'B, \qquad H = AB,}
worin $k'$ aus $k$ und $h_1'$ aus $h_1$ durch die Vertauschung von
$\varkappa$ mit $\varkappa - 1$ hervorgeht. Wir wollen überhaupt jetzt
durch Accente an den Buchstaben andeuten, dass $\varkappa - 1$ statt
$\varkappa$ gesetzt sein soll.

Nach \Go{\Here-e-2-176-7}{\S.\,176, (7)} ist dann
\[\begin{aligned}
\Delta_1 &= 2^{(\varkappa-1)2^{\varkappa-2}-1}, \\
\Delta_1' &= 2^{(\varkappa-2)2^{\varkappa-3}-1},
\end{aligned}\]
und folglich
\Weq{}{5}{\Delta_1 = 2^{\varkappa\,2^{\varkappa-3}} \Delta_1'.}

Hat $E$ die Bedeutung \Go{\Here-e-2-195-12}{\S.\,195, (12)}, und geht $E'$ aus $E$ hervor, wenn
$\varkappa$ durch $\varkappa - 1$ ersetzt wird, so setzen wir noch
\Weq{e-2-197-6}{6}{E = E'D,}
\NFolio{2}{720}wodurch $D$ als eine von Null verschiedene positive Zahl definirt ist.
Was die Summen
\[X = \sum\, \frac{\chi(n)}{n}\]
betrifft, so ist daran zu erinnern, dass $\chi(n)$ [nach \Go{\Here-e-2-193-8}{\S.\,193, (8)}]
definirt ist durch
\Weq{e-2-197-7}{7}{n \equiv (-1)^\alpha 5^\beta \pmod{m}, \qquad
\chi(n) = (\pm 1)^\alpha \Theta^\beta,}
worin $\Theta$ eine $\nu^{\text{te}}$ Einheitswurzel bedeutet.

Unter den $\nu^{\text{ten}}$ Einheitswurzeln sind aber auch die
$\nu'^{\text{ten}}$ Einheitswurzeln enthalten, und unter den
Charakteren $\chi$ auch die Charaktere für den Körper $\Omega_m'$.
Wir unterscheiden demnach \emph{primitive} und \emph{imprimitive} Charaktere des
Körpers $\Omega_m$, indem wir die \emph{dem Körper $\Omega_m$
eigenthümlichen Charaktere $\chi$,} d.\,h. die, in denen $\Theta$ eine
\emph{primitive} $\nu^{\text{te}}$ Einheitswurzel ist, als primitiv
bezeichnen.

Unter den Summen $X$ kommen auch alle zu dem Körper $\Omega_m'$
gehörigen Summen vor:
\[X' = \sum\, \frac{\chi'(n)}{n}.\]

Wenn man nun in \Go{\Here-e-2-197-4}{(4)} für $k, k'$ und $h_1, h_1'$ die im \Go{\Here-e-2-195-16}{\S.\,195, (16)},
\Go{\Here-e-2-195-17}{(17)} gebildeten Ausdrücke einsetzt, und dann die Summen $X'$
weghebt, so ergiebt sich:
\Weq{e-2-197-8}{8}{\begin{aligned}
\pi^{\nu'} A &= 2 \cdot 2^{2^{\varkappa-4}(\varkappa-2)} \prod X_2 \\
D B &= 2^{2^{\varkappa-4}(\varkappa-2)} \prod X_1,
\end{aligned}}
\emph{worin sich jetzt aber die Producte $\prod$ nur noch auf die mit den
primitiven Charakteren $\chi_1, \chi_2$ gebildeten Summen $X_1, X_2$
erstrecken.}

In den im \Go{\Here-e-2-194-12}{\S.\,194, (12)} gegebenen Ausdrücken für die $X$:
\Weq{e-2-197-9}{9}{\begin{aligned}
X_1 &= -\frac{1}{2m} \sum\limits_{1,\,m-1}^{s} f_1(r^s)
\log\left(\sin \frac{s\pi}{m}\right)^2 \\
X_2 &= -\frac{i\pi}{m^2} \sum\limits_{1,\,m-1}^{s} s\, f_2(r^s)
\end{aligned}\Sic{2x402}}
treten nun, unter der Voraussetzung, dass $m$ eine Potenz von 2 und
dass $\chi_1, \chi_2$ primitive Charaktere sind, bedeutende
Vereinfachungen ein.

\NFolio{2}{721}Die Zahl $1 + \mu$ hat die Indices $\alpha = 0$, $\beta = \nu'$, und
folglich ist nach \Go{\Here-e-2-197-7}{(7)}
\[\chi(1+\mu) = \Theta^{\nu'} = -1,\]
wenn $\chi$ ein primitiver Charakter ist.

Ferner ist für ein ungerades $n$:
\[n(1+\mu) \equiv n + \mu \pmod{m},\]
und folglich
\[\chi(n+\mu) = -\chi(n).\]

Wenn wir nun die Function $f(r^s)$ betrachten:
\Weq{e-2-197-10}{10}{f(r^s) = \sum\limits^{n} \chi(n)\, r^{sn},}
worin $n$ die ungeraden Zahlen eines vollen Restsystems für den Modul
$m$ durchläuft, so erhalten wir, da wir in \Go{\Here-e-2-197-10}{(10)} unter dem
Summenzeichen $n$ durch $n+\mu$ ersetzen dürfen:
\[f(r^s) = -r^{\mu s} \sum \chi(n)\, r^{sn},\]
und da $r^\mu = -1$ ist:
\[f(r^s) = -(-1)^s f(r^s).\]

Es ist also
\Weq{}{11}{f(r^s) = 0, \quad \text{wenn $s$ gerade ist,}}
und demnach können wir in den Formeln \Go{\Here-e-2-197-9}{(9)} \emph{den Summationsbuchstaben $s$
auf die ungeraden Zahlen beschränken, die kleiner als $m$ sind}.

Es ist aber nach \Go{\Here-e-2-197-10}{(10)}:
\[f(r^s) = \chi(s)^{-1} \sum\limits^{n} \chi(ns)\, r^{sn},\]
und wenn man $sn$ durch $n$ ersetzt, was bei ungeradem $s$ gestattet
ist:
\Weq{e-2-197-12}{12}{f(r^s) = \chi(s)^{-1} f(r), \quad \text{wenn $s$ ungerade ist.}}

Die Function $f(r)$ hat, wenn $\alpha, \beta$ die Indices von $n$ sind,
den Ausdruck
\Weq{e-2-197-13}{13}{f(r) = \sum\limits^{n} (\pm 1)^\alpha \Theta^\beta r^n,}
und ist also mit der im \Go{\Here-s-2-17}{\S.\,17} dieses Bandes betrachteten
Kreistheilungsresolvente
\[(\pm 1, \Theta, r)\]
gleichbedeutend, für die im \Go{\Here-e-2-17-17}{\S.\,17, (17)} die Relation aufgestellt
war:
\Weq{e-2-197-14}{14}{(\pm 1, \Theta, r)(\pm 1, \Theta^{-1}, r) = \pm m.}

Hier gelten durchweg die oberen Zeichen für die Summen $X_1$, die
unteren für die Summen $X_2$ [\Go{\Here-e-2-195-7}{\S.\,195, (7)}].

Wir theilen jetzt die Reihe der in \Go{\Here-e-2-197-9}{(9)} vorkommenden Zahlen $s$ in vier
Theile. Es soll $t$ ein Zeichen sein, welches die
\NFolio{2}{722}Reihe der positiven ungeraden Zahlen von 1 bis $\nu - 1$ durchläuft;
dann durchläuft das ungerade $s$ die vier Zahlenreihen:
\[t, \quad t+\mu, \quad m-t, \quad m-t-\mu,\]
und es ist:
\[\begin{aligned}
\chi(t+\mu) &= -\chi(t), \\
\chi_1(m-t) &= \chi_1(t), \qquad \chi_1(m-\mu-t) = -\chi_1(t), \\
\chi_2(m-t) &= -\chi_2(t), \qquad \chi_2(m-\mu-t) = \chi_2(t).
\end{aligned}\]

Nach \Go{\Here-e-2-197-12}{(12)} ergiebt sich hieraus:
\[\begin{aligned}
f(r^{t+\mu}) &= -f(r^t), \\
f_1(r^{m-t}) &= f_1(r^t), \qquad f_1(r^{m-\mu-t}) = -f_1(r^t), \\
f_2(r^{m-t}) &= -f_2(r^t), \qquad f_2(r^{m-\mu-t}) = f_2(r^t).
\end{aligned}\]

Theilt man demnach die Summen \Go{\Here-e-2-197-9}{(9)} in je vier Theile und benutzt noch
die trigonometrische Gleichung
\[\sin \frac{(t+\mu)\pi}{m} = \cos \frac{t\pi}{m},\]
so ergiebt sich
\[\begin{aligned}
X_1 &= \frac{-1}{m} \sum\limits^{t} f_1(r^t)
\log\left(\tg \frac{t\pi}{m}\right)^2, \\
X_2 &= \frac{i\pi}{m} \sum\limits^{t} f_2(r^t).
\end{aligned}
\Sic{2x403}\]

In dieser Summe ist
\[\frac{t\pi}{m} < \frac{\pi}{4}, \qquad
\tg \frac{t\pi}{m} > 0,\]
und folglich erhalten wir mit Rücksicht auf \Go{\Here-e-2-197-12}{(12)}, \Go{\Here-e-2-197-13}{(13)}, wenn wir
$\Theta^{-1}$ für $\Theta$ setzen, wodurch $\chi(t)^{-1}$ in $\chi(t)$
übergeht:
\Weq{e-2-197-15}{15}{X_1 = -\frac{2}{m} (+1, \Theta^{-1}, r) \sum\limits^{t} \chi_1(t)
\log\left(\tg \frac{t\pi}{m}\right),}
\Weq{e-2-197-16}{16}{\Tight X_2 = \frac{i\pi}{m} (-1, \Theta^{-1}, r) \sum\limits^{t} \chi_2(t),
\qquad 1 \leqq t \leqq \nu - 1.\Sic{2x404}}

\WSec{2}{198}{Der Classenzahlfactor $A$.}{Der Classenzahlfactor A.}
Um nun zunächst $A$ zu berechnen, haben wir den Ausdruck \Go{\Here-e-2-197-16}{(16)} für
$X_2$ in die erste Formel \Go{\Here-e-2-197-8}{(8) des vorigen Paragraphen} einzusetzen.
Diese Formel können wir auch so darstellen:
\Weq{}{1}{\pi^{\nu'} A = 2\, m^{\frac{1}{4}\nu} 2^{-\nu'} \prod X_2.}

\NFolio{2}{723}Bezeichnen wir mit $\alpha$, $\beta$ die Indices von $t$, so ist $\chi_2(t) = (-1)^\alpha\Theta^\beta;$
\Weq{e-2-198-2}{2}{\sum\limits^{t}\,\chi_2(t) = \sum\,(-1)^\alpha\Theta^\beta = \varphi(\Theta)}
ist eine \emph{ganze Zahl des Körpers} $\Omega_\nu$, und es wird:
\[X_2 = \frac{i\pi}{m}\,(-1,\Theta^{-1},r)\,\varphi(\Theta).
\Sic{2x406}\]

Nun hat man für $\Theta$ alle Wurzeln der Gleichung
\Weq{e-2-198-3}{3}{\Theta^{\nu'} + 1 = 0}
zu setzen, und erhält für $A$, mit Rücksicht auf \Go{\Here-e-2-197-14}{\S.\,197, (14)}:
\Weq{e-2-198-4}{4}{A = 2^{1-\nu'}\prod\limits^{\Theta}\,\varphi(\Theta).}

Die Summe, durch die in \Go{\Here-e-2-198-2}{(2)} die Zahl $\varphi(\Theta)$ definirt ist,
enthält $\nu'$ Glieder von der Form $(-1)^\alpha\Theta^\beta$, worin $\alpha$, $\beta$ so zu
bestimmen sind, dass
\Weq{e-2-198-5}{5}{(-1)^\alpha\,5^\beta \equiv t \pmod{m}}
und $t$ zwischen 0 und $\nu$ liegt. Nun ist zunächst ersichtlich, dass
unter den Exponenten $\beta$ nicht zwei nach dem Modul $\nu'$ congruente vorkommen können. Denn ist $\beta \equiv \beta' \pmod{\nu'}$, so ist
$5^\beta \equiv 5^{\beta'} \pmod{\mu}$, und aus
\[(-1)^\alpha\,5^\beta \equiv t, \quad (-1)^{\alpha'}\,5^{\beta'} \equiv t' \pmod{m}\]
folgt:
\[(-1)^\alpha\,t - (-1)^{\alpha'}\,t' \equiv 0 \pmod{\mu}.\]

Da aber $t$ und $t'$ absolut kleiner als $\nu = \tfrac{1}{2}\mu$ sind, so ist
dies nur möglich, wenn $t = t'$, $\alpha = \alpha'$ ist. Demnach durchläuft
$\beta$ in \Go{\Here-e-2-198-2}{(2)} ein volles Restsystem nach dem Modul $\nu'$.

Da aber $\beta$ nach dem Modul $\nu$ zu nehmen ist, so werden die
nach \Go{\Here-e-2-198-5}{(5)} bestimmten $\beta$ theils kleiner, theils grösser als $\nu'$ ausfallen, und wenn wir also $\beta_1$ die Reihe der Zahlen $0, 1, \dots, \nu' - 1$
durchlaufen lassen, so erhalten wir in \Go{\Here-e-2-198-2}{(2)} zweierlei Arten von
Gliedern:
\Weq{e-2-198-6}{6}{\begin{aligned}
1.\ &(-1)^\alpha\Theta^\beta = (-1)^\alpha\Theta^{\beta_1}, & \beta = \beta_1 < \nu', \\
2.\ &(-1)^\nu\Theta^\beta = -(-1)^\alpha\Theta^{\beta_1}, & \beta = \beta_1 + \nu' \geqq \nu'.
\end{aligned}\Sic{2x405}}

Nun ist nach \Go{\Here-e-2-198-5}{(5)} der absolut kleinste Rest von $(-1)^\alpha\,5^\beta$
nach dem Modul $m$ positiv, und wenn wir daher eine Zahl
$c_\beta = \pm 1$ so bestimmen, dass der absolut kleinste Rest von $c_\beta\,5^\beta$
positiv wird, so ist in dem Falle \Go{\Here-e-2-198-6}{(6)}, 1.
\[c_{\beta_1} = (-1)^\alpha.\]

\NFolio{2}{724}Ferner ist $5^{\nu'} \equiv 1 \pmod{\mu}$, und da $5^{\nu'}$ nicht auch nach dem
Modul $m$ mit 1 congruent ist, so folgt:
\Weq{e-2-198-7}{7}{5^{\nu'} \equiv 1 + \mu \pmod{m}.}

Demnach ist im Falle \Go{\Here-e-2-198-6}{(6)}, 2.
\[(-1)^\alpha\,5^\beta = (-1)^\alpha\,5^{\beta_1}\,5^{\nu'} \equiv (-1)^\alpha\,5^{\beta_1} + \mu \pmod{m},\]
und folglich ist hier der absolut kleinste Rest von $(-1)^\alpha\,5^{\beta_1}$
nach dem Modul $m$ negativ. Es ist also im Falle \Go{\Here-e-2-198-6}{(6)}, 2.
\[c_{\beta_1} = -(-1)^\alpha\]
zu setzen.

Daraus ergiebt sich nach \Go{\Here-e-2-198-2}{(2)} (wenn wir wieder $\beta$ für $\beta_1$
schreiben):
\Weq{}{8}{\varphi(\Theta) = \sum\limits_{0,\,\nu'-1}^{\beta} c_\beta\,\Theta^\beta = c_0 + c_1\Theta + c_2\Theta^2 + \cdots + c_{\nu'-1}\Theta^{\nu'-1},}
und hierin ist
\Weq{}{9}{c_\beta = +1 \ \text{oder} \ = -1,}
je nachdem der absolut kleinste Rest von $5^\beta$ positiv oder
negativ ist. Hiernach ist also $\varphi(\Theta)$ eine \emph{ganze Zahl des
Körpers} $\Omega_\nu$.

Es kommt noch darauf an, das Verhalten dieser Zahl zu
der Zahl 2, oder vielmehr zu dem in $\Omega_\nu$ enthaltenen Primfactor
$(1 - \Theta)$ von 2 zu ermitteln. Bilden wir zu diesem Zwecke
\Weq{e-2-198-10}{10}{(1 - \Theta)\,\varphi(\Theta) = 2\,\psi(\Theta),}
so ergiebt sich
\Weq{}{11}{\psi(\Theta) = \frac{c_0 + c_{\nu'-1}}{2} + \frac{c_1 - c_0}{2}\,\Theta + \frac{c_2 - c_1}{2}\,\Theta^2 + \cdots + \frac{c_{\nu'-1} - c_{\nu'-2}}{2}\,\Theta^{\nu'-1}.}

Die Coëfficienten in diesem Ausdrucke sind alle $= 0$ oder
$= 1$\Sic{2x407}, und daher ist auch $\psi(\Theta)$ eine ganze Zahl des Körpers $\Omega_\nu$.
Für diese Zahl ergiebt sich aber, wenn man $\Theta \equiv 1$ setzt:
\Weq{e-2-198-12}{12}{\psi(\Theta) \equiv c_{\nu'-1} \equiv \pm 1\ [\mathrm{mod}\ (1-\Theta)],}
und folglich ist $\psi(\Theta)$ relativ prim zu 2.

Das in \Go{\Here-e-2-198-4}{(4)} vorkommende Product ist nichts Anderes, als die
in Bezug auf den Körper $\Omega_\nu$ genommene Norm der Zahl $\varphi(\Theta)$,
und wenn wir diese Norm mit $N$ bezeichnen, so ist nach \Go{\Here-s-2-169}{\S.\,169}
\[N(1-\Theta) = 2,\]
\NFolio{2}{725}und folglich nach \Go{\Here-e-2-198-10}{(10)}
\[N\varphi(\Theta) = 2^{\nu'-1}\,N\psi(\Theta).\]

Daraus ergiebt sich
\Weq{}{13}{A = N\psi(\Theta),}
und hieraus folgt mit Rücksicht auf \Go{\Here-e-2-198-12}{(12)}, dass $A$ eine \emph{ungerade
ganze Zahl ist.}

Bezeichnen wir die zu $m = 2^\varkappa$ gehörige Zahl $A$ mit $A_\varkappa$, so
ergiebt sich aus \Go{\Here-e-2-197-4}{\S.\,197, (4)} durch vollständige Induction der
Ausdruck für den ersten Factor der Classenzahl:
\Weq{}{14}{k = A_4\,A_5\,\dots\,A_\varkappa,}
und daraus der Satz:

1. \emph{Der erste Factor der Classenzahl ist eine ungerade ganze Zahl.}

Die Zahl $A_\varkappa$ ist nach der Formel \Go{\Here-e-2-198-10}{(10)} für die ersten Werthe
von $\varkappa$ nicht schwer zu berechnen.

Für $m = 16$ findet man $\nu' = 2$, $\beta = 0, 1$, $c_0 = c_1 = 1$
folglich
\[\psi(\Theta) = 1, \quad A_4 = 1.\]

Für $m = 32$, $\nu' = 4$, $\beta = 0, 1, 2, 3$.
\[c_0 = 1, \quad c_1 = 1, \quad c_2 = -1, \quad c_3 = -1,\]
\[\Tight \psi(\Theta) = -\Theta^2,\]
also auch $A_5 = 1$.

Für $m = 64$, $\nu' = 8$, $\beta = 0, 1, 2, 3, 4, 5, 6, 7$ sind die
absolut kleinsten Reste von $5^\beta$
\[1,\ 5,\ 25,\ -3,\ -15,\ -11,\ 9,\ -19;\]
also sind die $c_\beta$:
\[+1, +1, +1, -1, -1, -1, +1, -1\]
und
\[\psi(\Theta) = -\Theta^3 + \Theta^6 - \Theta^7, \quad \psi(\Theta)\,\psi(-\Theta) = \Theta^6(\Theta^6 - 2i),\]
woraus sich leicht ergiebt:
\[A_6 = 17.\]

Eine etwas längere Rechnung ergiebt noch
\[A_7 = 21121.\]

\NextFolio{2}{726}\WSec{2}{199}{Der Classenzahlfactor $B$.}{Der Classenzahlfactor B.}
Auf ganz andere Weise muss der Classenzahlfactor $B$ berechnet werden. Hier ist, wenn $\Theta$ wieder eine Primitivwurzel
der Gleichung \Go{\Here-e-2-198-3}{\S.\,198, (3)} ist ($\Theta^{\nu'} + 1 = 0$), und
\Weq{e-2-199-1}{1}{t \equiv (-1)^\alpha\,5^\beta \pmod{m},}
\Weq{}{2}{\Tight \chi_1(t) = \Theta^\beta}
zu setzen, und die Formel \Go{\Here-e-2-197-15}{\S.\,197, (15)} ergiebt:
\Weq{e-2-199-3}{3}{X_1 = -\frac{2}{m}\,(1, \Theta^{-1}, r)\,\sum\limits^{t}\,\Theta^\beta\,\log \tg \frac{t\pi}{m}.}

Nun ist für jedes ungerade $t$, wenn [mit Rücksicht auf \Go{\Here-e-2-199-1}{(1)}]
\[r = e^{\frac{2\pi i}{m}}, \quad r^\nu = i, \quad r^{\nu t} = (-1)^\alpha i\]
gesetzt wird,
\Weq{}{4}{\tg \frac{t\pi}{m} = (-1)^\alpha\,r^{t\nu}\,\frac{1 - r^t}{1 + r^t},}
und dies ist, wie wir schon im \Go{\Here-s-2-178}{\S.\,178} gesehen haben, eine Einheit des reellen Körpers $H_m$. Man erhält die conjugirten Werthe
dieser Einheit in Bezug auf diesen Körper, wenn man $t \equiv 5^\beta \pmod{m}$ setzt, und $\beta$ ein volles Restsystem nach dem Modul $\mu$\Sic{2x408}
durchlaufen lässt. Wir setzen demnach:
\Weq{e-2-199-5}{5}{\tau_\beta = \tg \frac{5^\beta\pi}{m}.}

Nach \Go{\Here-e-2-198-7}{\S.\,198, (7)} ist $5^{\beta+\nu'} \equiv 5^\beta + \mu \pmod{m}$, und daraus
ergiebt sich nach einer bekannten trigonometrischen Formel:
\Weq{e-2-199-6}{6}{\tau_{\beta+\nu'} = \frac{-1}{\tau_\beta}.}

Setzen wir also nun
\Weq{}{7}{\lambda_\beta = \tfrac{1}{2}\,\log \tau_\beta^2,}
so ist nach \Go{\Here-e-2-199-6}{(6)}
\Weq{}{8}{\lambda_{\beta+\nu'} = -\lambda_\beta,}
und demnach
\Weq{e-2-199-9}{9}{\Theta^{\beta+\nu'}\,\lambda_{\beta+\nu'} = \Theta^\beta\,\lambda_\beta;}
unter den in der Summe \Go{\Here-e-2-199-3}{(3)} vorkommenden Werthen von $\beta$
sind, wie wir schon \Go{\Here-s-2-198}{im vorigen Paragraphen} gesehen haben, nicht
zwei nach dem Modul $\nu'$ congruent, und wenn wir daher mittelst
\NFolio{2}{727}der Formel \Go{\Here-e-2-199-9}{(9)} alle Werthe von $\beta$ auf das Intervall von $0$ bis
$\nu' - 1$ reduciren, so bekommen wir \emph{alle Zahlen} dieses Intervalles.

Demnach lässt sich die Formel \Go{\Here-e-2-199-3}{(3)} so darstellen:
\Weq{}{10}{X_1 = -\frac{2}{m}\,(1,\,\Theta^{-1},\,r)\sum\limits_{0,\,\nu'-1}^{\beta}\Theta^\beta\lambda_\beta.}

Dies haben wir in dem im \Go{\Here-e-2-197-8}{\S.\,197, (8)} angegebenen Ausdrucke
\[D B = 2^{2^{\varkappa-4}(\varkappa-2)}\prod X_1 = m^{\nu''}2^{-\nu'}\prod X_1\]
einzusetzen, und dann ergiebt sich, wenn wir
\Weq{}{11}{U_\Theta = \sum\limits_{0,\,\nu'-1}^{\beta}\Theta^\beta\lambda_\beta}
setzen, mit Rücksicht auf \Go{\Here-e-2-197-14}{\S.\,197, (14)}:
\Weq{e-2-199-12}{12}{D B = \prod\limits^{\Theta} U_\Theta.}

Dies Product lässt sich nun auf folgende Weise durch eine
Determinante darstellen, die nur die conjugirten Logarithmen
der Einheiten $\tau$ enthält.

Lassen wir den Index $\Theta$ bei $U$ weg, so können wir das
Gleichungssystem ansetzen:
\[\begin{array}{l}
U \;=\; \lambda_0 \;+\; \lambda_1\Theta \;+\; \lambda_2\Theta^2 \;+\; \cdots \;+\; \lambda_{\nu'-1}\Theta^{\nu'-1} \\[4pt]
\Theta U \;=\; -\lambda_{\nu'-1} \;+\; \lambda_0\Theta \;+\; \lambda_1\Theta^2 \;+\; \cdots \;+\; \lambda_{\nu'-2}\Theta^{\nu'-1} \\[4pt]
\text{\normalfont .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.} \\[4pt]
\Theta^{\nu'-1} U \;=\; -\lambda_1 \;-\; \lambda_2\Theta \;-\; \lambda_3\Theta^2 \;+\; \cdots \;+\; \lambda_0\Theta^{\nu'-1},
\end{array}\]
woraus durch Elimination der Potenzen von $\Theta$ folgt:
\Weq{e-2-199-13}{13}{\begin{vmatrix}
\lambda_0 - U, & \lambda_1, & \lambda_2, & \ldots, & \lambda_{\nu'-1} \\
-\lambda_{\nu'-1}, & \lambda_0 - U, & \lambda_1, & \ldots, & \lambda_{\nu'-2} \\
\multicolumn{5}{c}{\text{\normalfont .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.}} \\
-\lambda_1, & -\lambda_2, & -\lambda_3, & \ldots, & \lambda_0 - U
\end{vmatrix} = 0.}

Dies ist für $U$ eine Gleichung $\nu'^{\text{ten}}$ Grades, deren Wurzeln
die Grössen $U_\Theta$ sind. Ordnet man nach Potenzen von $U$, so
erhält, da $\nu'$ gerade ist, die höchste Potenz $U^{\nu'}$ von $U$ den
Coëfficienten $1$, und man findet also das in \Go{\Here-e-2-199-12}{(12)} vorkommende
Product der Wurzeln, wenn man $U = 0$ setzt, aus der Determinante \Go{\Here-e-2-199-13}{(13)}.

Die so gewonnene Determinante wollen wir etwas anders anordnen,
indem wir die erste Zeile an ihrer Stelle lassen, die
\NFolio{2}{728}übrigen aber in umgekehrter Ordnung und mit verändertem Vorzeichen schreiben.
Dabei sind $\frac{1}{2}\nu'$ Vorzeichenänderungen nöthig,
und wir erhalten daher für das Product \Go{\Here-e-2-199-12}{(12)} die durch folgende
Gleichung definirte Determinante, deren absoluten Werth wir
mit $T$ bezeichnen:
\Weq{e-2-199-14}{14}{(-1)^{\frac{1}{2}\nu'}
\begin{vmatrix}
\lambda_0, & \lambda_1, & \ldots, & \lambda_{\nu'-2}, & \lambda_{\nu'-1}\\
\lambda_1, & \lambda_2, & \ldots, & \lambda_{\nu'-1}, & -\lambda_0\\
\lambda_2, & \lambda_3, & \ldots, & -\lambda_0, & -\lambda_1\\
\cdots & \cdots & \cdots & \cdots & \cdots\\
\lambda_{\nu'-1}, & -\lambda_0, & \ldots, & -\lambda_{\nu'-3}, & -\lambda_{\nu'-2}
\end{vmatrix} = \pm T,}
worin rechts von der von links unten nach rechts oben laufenden
Diagonalreihe die negativen Zeichen stehen.

Die Determinante $T$ ist hier so geordnet, dass jede Zeile
aus der vorangehenden durch die Substitution $(r, r^{5^\beta})$ entsteht\Sic{2x409}.
Jede Colonne enthält also ein System conjugirter Logarithmen.

Nach \Go{\Here-e-2-199-12}{(12)} ist jetzt
\Weq{e-2-199-15}{15}{B = \frac{T}{D}.}

Um über die Natur dieses Resultates Klarheit zu bekommen,
ist es nöthig, die Zahl $D$ etwas genauer zu betrachten, die durch
\Go{\Here-e-2-195-12}{\S.\,195, (12)}, \Go{\Here-e-2-197-6}{\S.\,197, (6)} definirt war; und dies erfordert ein Eingehen
auf die Theorie der Einheiten des Körpers $H_m$.

\WSec{2}{200}{Normaleinheiten in $H_m$.}{Normaleinheiten in Hm.}
Wir führen jetzt eine vereinfachende Bezeichnung ein, indem wir
\Weq{}{1}{r^{5^\beta} = r_\beta}
setzen, und $\beta$ ein volles Restsystem nach dem Modul $\nu$ durchlaufen
lassen. Es folgt hieraus
\Weq{}{2}{r_{\beta+\nu'} = -r_\beta,}
und in der Form $(r, r_\beta)$ sind dann zwar nicht alle Substitutionen
der Gruppe des Körpers $\Omega_m$ enthalten, sondern es müssen noch
die Substitutionen $(r, r_\beta^{-1})$ hinzukommen; wohl aber liefert uns
$(r, r_\beta)$ alle Substitutionen der Gruppe von $H_m$.

Wir bezeichnen jetzt mit $\mathcal{E}(r)$ eine Einheit des Körpers $H_m$.
Unter diesen sind auch die Einheiten des Körpers $H_\mu$ (als
\NFolio{2}{729}imprimitive Zahlen) enthalten und durch die Gleichung $\mathcal{E}(r)
= \mathcal{E}(-r)$ charakterisirt.

Wir wollen nun unter einer \emph{Normaleinheit} des Körpers $H_m$
eine Einheit verstehen, die nicht $= \pm 1$ ist, aber der Gleichung
\Weq{e-2-200-3}{3}{\mathcal{E}(r)\mathcal{E}(-r) = \pm 1}
genügt.

Es ist klar, dass eine Einheit des Körpers $H_\mu$ dieser Bedingung
jedenfalls nicht genügen kann. Aber nicht jede Einheit
in $H_m$, die dem Körper $H_\mu$ nicht angehört, wird Normaleinheit
sein\footnote{Der Verfasser hat in der oben erwähnten Arbeit (Acta
mathematica, Bd.~8) die Normaleinheiten als „primitive
Einheiten“ bezeichnet. Dieser Name ist hier verworfen, weil er
zu dem Irrthum Veranlassung geben könnte, als ob jede Einheit
des Körpers $H_m$, die nicht zugleich dem Körper $H_\mu$ angehört,
dazu zu rechnen sei.}.

Die Einheiten $\tau_\beta$ [\Go{\Here-e-2-199-5}{\S.\,199, (5)}] gehören aber zu den Normaleinheiten. Es ist nämlich
\Weq{}{4}{\tau_\beta = \tg \frac{5^\beta\pi}{m} = \frac{1-r_\beta}{1+r_\beta}r_\beta^{\nu},}
und wenn darin die Substitution $(r,-r) = (r_\beta, r_{\beta+\nu'})$ gemacht
wird, so geht $\tau_\beta$ in
\Weq{}{5}{\tau_{\beta+\nu'} = -\frac{1}{\tau_\beta}}
über, was der Relation \Go{\Here-e-2-200-3}{(3)} entspricht.

Ein System von $\nu'$ Normaleinheiten
\[\mathcal{E}_0(r), \mathcal{E}_1(r), \ldots, \mathcal{E}_{\nu'-1}(r)\]
soll ein \emph{unabhängiges System} heissen, wenn die Determinante
\Weq{}{6}{\pm\sum\pm\log|\mathcal{E}_0(r_0)|\log|\mathcal{E}_1(r_1)|\ldots\log|\mathcal{E}_{\nu'-1}(r_{\nu'-1})|
= L(\mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1})}
einen von Null verschiedenen Werth hat.

Den absoluten Werth dieser Determinante, $L$, nennen wir
auch hier den \emph{Regulator} des Systems $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$.

Die Einheiten $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ bilden ein unabhängiges System
normaler Einheiten, denn ihr Regulator
\[L(\tau_0, \tau_1, \ldots, \tau_{\nu'-1})\]
ist eben die \Go{\Here-s-2-199}{im vorigen Paragraphen} definirte Determinante $T$
[\Go{\Here-e-2-199-14}{\S.\,199, (14)}, \Go{\Here-e-2-199-15}{(15)}]. Und dass diese nicht Null sein kann, ergiebt
sich unmittelbar daraus, dass sie in dem Ausdrucke für die
\NFolio{2}{730}Classenzahl als Factor vorkommt. Die Classenzahl ist aber, da
gewiss immer wenigstens eine Classe, die Hauptclasse, existirt,
von Null verschieden, und also kann auch $T$ nicht gleich Null
sein. Wir haben daher den Satz:

1. \emph{Die Zahlen $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ sind ein unabhängiges
System von Normaleinheiten des Körpers $H_m$.}

Ist $\mathcal{E}(r)$ eine Normaleinheit, so ist, wenn wir
\Weq{}{7}{L_\beta = \log|\mathcal{E}(r_\beta)|}
setzen, wegen \Go{\Here-e-2-200-3}{(3)}
\Weq{e-2-200-8}{8}{L_\beta = -L_{\beta+\nu'}.}

Ist nun $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ irgend ein System unabhängiger
Normaleinheiten, so setzen wir:
\Weq{e-2-200-9}{9}{L_{i,k} = \log|\mathcal{E}_i(r_k)|, \quad L_{i,k+\nu'} = -L_{i,k},}
so dass der Regulator des Systems der $\mathcal{E}_i$ den Ausdruck erhält:
\Weq{e-2-200-10}{10}{\pm\sum\pm L_{0,0}L_{1,1}\cdots L_{\nu'-1,\nu'-1} = L(\mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1}),}
und eine von Null verschiedene Zahl ist, die wir mit $T_0$ bezeichnen.

Bedeutet $\mathcal{E}(r)$ irgend eine andere Normaleinheit, so können
wir die Unbekannten $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ aus den $\nu'$ linearen Gleichungen
bestimmen, die wir erhalten, wenn wir in
\Weq{e-2-200-11}{11}{L_\beta = \xi_0 L_{0,\beta} + \xi_1 L_{1,\beta} + \cdots + \xi_{\nu'-1}L_{\nu'-1,\beta}}
den Index $\beta$ von 0 bis $\nu'-1$ gehen lassen, und wegen \Go{\Here-e-2-200-8}{(8)} und \Go{\Here-e-2-200-9}{(9)}
ist diese Gleichung auch für die übrigen Werthe von $\beta$ richtig,
so dass man daraus die für alle $r$ gültige Formel ableiten kann:
\Weq{e-2-200-12}{12}{\mathcal{E}(r) = \pm\mathcal{E}_0(r)^{\xi_0}\mathcal{E}_1(r)^{\xi_1}\cdots\mathcal{E}_{\nu'-1}(r)^{\xi_{\nu'-1}}.}

Bedeuten andererseits $m_0, m_1, \ldots, m_{\nu'-1}$ irgend welche ganze
rationale Zahlen, so sind alle in der Form
\[\pm\mathcal{E}_0(r)^{m_0}\mathcal{E}_1(r)^{m_1}\cdots\mathcal{E}_{\nu'-1}(r)^{m_{\nu'-1}}\]
enthaltenen Zahlen Normaleinheiten des Körpers $H_m$. Demnach
lassen sich auf das Gleichungssystem \Go{\Here-e-2-200-10}{(10)}\Sic{2x410} die Betrachtungen
anwenden, die wir im \Go{\Here-s-2-186}{\S.\,186} ausführlich durchgeführt haben,
woraus sich ergiebt:

2. \emph{Die aus \Go{\Here-e-2-200-10}{(10)} oder \Go{\Here-e-2-200-11}{(11)} bestimmten\Sic{2x411} Exponenten
$\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ sind rationale Zahlen.}

\NFolio{2}{731}Hieraus kann, wie im \Go{\Here-s-2-187}{\S.\,187}, gefolgert werden, dass es Systeme von $\nu'$ unabhängigen Normaleinheiten giebt, deren Regulator $T_0$ \emph{so klein als möglich} wird, und solche Systeme heissen \emph{Fundamentalsysteme von Normaleinheiten}.

Ist $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ ein solches Fundamentalsystem, so ergeben sich die Exponenten $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ in \Go{\Here-e-2-200-10}{(10)} und \Go{\Here-e-2-200-11}{(11)} als \emph{ganze\Sic{2x412} rationale Zahlen}. Auch dies kann ebenso bewiesen werden, wie im \Go{\Here-s-2-187}{\S.\,187}.

Stellen wir unter dieser Voraussetzung über die $\mathcal{E}_i$ die Gleichungen \Go{\Here-e-2-200-11}{(11)} für irgend ein anderes System unabhängiger Einheiten $\mathcal{E}_0^{(1)},\Br  \mathcal{E}_1^{(1)},\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}^{(1)}$ auf, so erhalten wir Ausdrücke von der Form:
\[L_{i,k}^{(1)} = \xi_{i,0} L_{0,k} + \xi_{i,1} L_{1,k} + \cdots + \xi_{i,\nu'-1} L_{\nu'-1,k}.\]

Ist also $T_1$ der Regulator des Systems der $\mathcal{E}_i^{(1)}$, so ergiebt sich nach dem Multiplicationssatze der Determinanten, wenn mit $C$ der absolute Werth der Determinante der ganzzahligen Exponenten $\xi_{i,k}$, also eine \emph{ganze rationale positive} Zahl bezeichnet wird:
\Weq{e-2-200-13}{13}{T_1 = C\,T_0.}

Es kann nicht bewiesen werden und trifft für die höheren Werthe von $m$ wahrscheinlich auch nicht zu, dass $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ ein Fundamentalsystem bilden\footnote{Es ist hier, wie bei allen Fragen, die die Einheiten betreffen, sehr schwierig, zu bestimmten numerischen Resultaten zu gelangen. Nach den Resultaten, die in dem reichhaltigen Werke von Reuschle, „Tafeln complexer Primzahlen, welche aus Wurzeln der Einheiten gebildet sind\Sic{2x413}“ (Berlin 1875), enthalten sind, bilden für $m=16$ die $\tau$ noch ein Fundamentalsystem. Denn hier ist die Grundzahl des Körpers $H_m$ gleich $2^{11}$, der Grad des Körpers gleich 4, und daher giebt es nach der Anmerkung zu \Go{\Here-s-2-156}{\S.\,156} in jeder Idealclasse ein Ideal, dessen Norm kleiner als 6 ist. Nach den Tafeln von Reuschle kann aber jede natürliche Primzahl unter 100 im Körper $H_m$ in wirklich existirende Primfactoren zerlegt werden. Folglich gehen gewiss in allen Zahlen unter 6 nur Hauptideale auf, und folglich giebt es hier nur die eine Classe, die Hauptclasse. Da, wie wir gesehen haben, auch der erste Classenzahlfactor $=1$ ist, so ist der Kreistheilungskörper $\Omega_{16}$ einclassig. Es gelten in ihm dieselben Gesetze der Primzahlen, wie im Körper der rationalen Zahlen. Zweifelhaft ist dies für den Körper $\Omega_{32}$ und sicher nicht mehr zutreffend im Körper $\Omega_{64}$, in dem die Classenzahl ein Vielfaches von 17 ist.}.

Für unseren Zweck ist es aber von Wichtigkeit, dass sich diese Einheiten in Bezug auf den Nenner 2 in den Exponenten
\NFolio{2}{732}gewissermaassen wie ein Fundamentalsystem verhalten, was durch
folgenden Satz bestimmter ausgedrückt wird:

2. \emph{Wenn eine Normaleinheit des Körpers $H_m$
von der Form}
\[\mathcal{E}(r) = \tau_0^{e_0}\tau_1^{e_1}\ldots\tau_{\nu'-1}^{e_{\nu'-1}},\]
\emph{in der die Exponenten $e_0, e_1, \ldots, e_{\nu'-1}$ ganze rationale
Zahlen sind, mit allen ihren conjugirten
Werthen einerlei Vorzeichen hat, so müssen die
sämmtlichen $e_0, e_1, \ldots, e_{\nu'-1}$ gerade Zahlen sein,
und $\mathcal{E}(r)$ ist das Quadrat einer Normaleinheit.}

Den Beweis können wir wieder durch vollständige Induction
führen, wollen aber zunächst den Ausdruck für $\tau_\beta$ etwas umformen.

Die conjugirten Werthe zu der Einheit $\mathcal{E}(r)$ erhalten wir
in der Form
\[\mathcal{E}(r_\beta) = \tau_\beta^{e_0}\tau_{\beta+1}^{e_1}\ldots\tau_{\beta+\nu'-1}^{e_{\nu'-1}},\]
und diese Ausdrücke sollen also für alle Werthe von $\beta$ dasselbe
Vorzeichen haben.

Es ist nach \Go{\Here-e-2-199-5}{\S.\,199, (5)}
\[\tau_\beta = \tg \frac{5^\beta\pi}{m} = \frac{1}{2}\frac{\sin\left(\dfrac{2\pi}{m}5^\beta\right)}{\left[\cos\left(\dfrac{5^\beta\pi}{m}\right)\right]^2}.\]

Hierin setzen wir zur Abkürzung
\Weq{}{14}{\sigma_\beta = \sin\left(\frac{2\pi}{m}5^\beta\right),}
so dass $\sigma_\beta$ immer dasselbe Vorzeichen hat, wie $\tau_\beta$.

Daraus bilden wir das Product
\Weq{e-2-200-15}{15}{S_\beta = \sigma_\beta^{e_0}\sigma_{\beta+1}^{e_1}\ldots\sigma_{\beta+\nu'-1}^{e_{\nu'-1}},}
und unsere Voraussetzung ist also die, dass $S_\beta$ für alle Werthe
von $\beta$ dasselbe Vorzeichen hat.

Es soll nachgewiesen werden, dass die ganzen Zahlen
$e_0, e_1, \ldots, e_{\nu'-1}$ alle gerade sein müssen.

Der Satz ist
richtig für $m=8$; denn in diesem Falle ist
\[\sigma_0 = \sin\frac{2\pi}{8}, \sigma_1 = \sin\frac{10\pi}{8} = -\sin\frac{6\pi}{8},\]
\NFolio{2}{733}also $\sigma_0$ positiv, $\sigma_1$ negativ. Hier ist nun $S_\beta = \sigma_\beta^{e_0}$,
und es kann also $S_0$ und $S_1$ nur dann gleiches Vorzeichen haben, wenn $e_0$
gerade ist.

Hiernach wenden wir die vollständige Induction an. Wir
setzen zur Vereinfachung $\nu' = 2\nu''$ und erinnern an die Bezeichnung
\Weq{}{16}{m = 2^{\varkappa}, \quad \mu = \tfrac{1}{2}m, \quad \nu = \tfrac{1}{2}\mu, \quad \nu' = \tfrac{1}{2}\nu, \quad \nu'' = \tfrac{1}{2}\nu',}
und setzen voraus, dass unser Satz als richtig erwiesen sei, wenn
$\mu$ an die Stelle von $m$ tritt.

Es ist dann
\[\begin{gathered}
5^{\nu} \equiv 1 \pmod{m}, \quad 5^{\nu'} \equiv 1+\mu \pmod{m}, \quad 5^{\nu''} \equiv 1+\nu \pmod{\mu} \\
5^{\nu''} \equiv 1+\nu+\mu \pmod{m}
\end{gathered}
\Sic{2x415}\]
und daraus ergiebt sich
\[\sigma_{\beta+\nu'} = -\sigma_\beta,\]
\[\Tight \sigma_{\beta+\nu''} = -\cos\left(\frac{2\pi}{m}5^\beta\right),\]
\Weq{e-2-200-17}{17}{\Tight \sigma_\beta \sigma_{\beta+\nu''} = -\tfrac{1}{2}\sin\left(\frac{2\pi}{\mu}5^\beta\right) = -\tfrac{1}{2}\sigma'_\beta,}
\Weq{e-2-200-18}{18}{\Tight \sigma'_{\beta+\nu''} = -\sigma'_\beta,}
wenn die $\sigma'_\beta$ aus den $\sigma_\beta$ durch den Uebergang von $\varkappa$ zu
$\varkappa - 1$ hervorgehen. Nun bilden wir nach \Go{\Here-e-2-200-17}{(17)}, \Go{\Here-e-2-200-18}{(18)} das Product
$S_\beta S_{\beta+\nu''}$, und erhalten, wenn noch zur Abkürzung
\[e' = e_0 + e_1 + \cdots + e_{\nu'-1}, \quad e'' = e_0 + e_1 + \cdots + e_{\nu''-1}\]
gesetzt wird,
\[S_\beta S_{\beta+\nu''} = (-1)^{e''}\left(\tfrac{1}{2}\right)^{e'}\sigma_\beta'^{\,e_0+e_{\nu''}}\sigma_{\beta+1}'^{\,e_1+e_{\nu''+1}}\cdots\sigma_{\beta+\nu''-1}'^{\,e_{\nu''-1}+e_{\nu'-1}}.\]

Dies ist aber ein Product von derselben Form wie $S_\beta$, in
dem $\mu$ an Stelle von $m$ getreten ist, was gleichfalls mit allen
seinen Conjugirten einerlei Vorzeichen hat. Es ist daher nach
der gemachten Voraussetzung
\Weq{e-2-200-19}{19}{e_0 \equiv e_{\nu''+1}, \; e_1 \equiv e_{\nu''+1}, \; \ldots, \; e_{\nu''-1} \equiv e_{\nu'-1} \pmod{2}.\Sic{2x414}}

Setzen wir also
\[S'_\beta = \sigma_\beta'^{\,e_0}\sigma_{\beta+1}'^{\,e_1}\cdots\sigma_{\beta+\nu''-1}'^{\,e_{\nu''-1}},\]
\[\Tight R_\beta = \sigma_{\beta+\nu''}^{\frac{1}{2}(e_0-e_{\nu''})}\sigma_{\beta+\nu''+1}^{\frac{1}{2}(e_1-e_{\nu''+1})}\cdots\sigma_{\beta+\nu'-1}^{\frac{1}{2}(e_{\nu''-1}-e_{\nu'-1})},\]
so folgt aus \Go{\Here-e-2-200-15}{(15)} und \Go{\Here-e-2-200-17}{(17)}
\[S_\beta R_\beta^2 = \left(-\tfrac{1}{2}\right)^{e''}S'_\beta,\]
\NFolio{2}{734}und hieraus ergiebt sich, dass $S'_\beta$ ebenso wie $S_\beta$ mit allen seinen conjugirten Werthen dasselbe Zeichen hat. $S'_\beta$ entsteht aber aus $S_\beta$ dadurch, dass $\mu$ an Stelle von $m$ gesetzt wird, und nach unserer Voraussetzung ist daher
\[e_0 \equiv 0,\ e_1 \equiv 0,\ \ldots,\ e_{\nu''-1} \equiv 0 \pmod{2},\]
und mit Hülfe von \Go{\Here-e-2-200-19}{(19)}
\[e_{\nu''} \equiv 0,\ e_{\nu''+1} \equiv 0,\ \ldots,\ e_{\nu'-1} \equiv 0 \pmod{2},\]
wodurch der Beweis des Satzes 2. geführt ist.

Wenn wir nun in der Formel \Go{\Here-e-2-200-12}{(12)} für $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ das System $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ wählen und die Exponenten $\xi$ in die Form setzen:
\[\xi_0 = \frac{e_0}{e},\ \xi_1 = \frac{e_1}{e},\ \cdots,\ \xi_{\nu'-1} = \frac{e_{\nu'-1}}{e},\]
worin $e, e_0, e_1, \ldots, e_{\nu'-1}$ ganze rationale Zahlen ohne gemeinsamen Theiler sind, so erhalten wir
\[\mathcal{E}(r)^e = \pm\, \tau_0^{e_0}\tau_1^{e_1} \cdots \tau_{\nu'-1}^{e_{\nu'-1}},\]
und es folgt aus unserem Satze, dass $e$ \emph{ungerade} sein muss; denn wäre es gerade, so wäre $\mathcal{E}(r)^e$ ein Quadrat einer reellen Grösse, und folglich hätte $\pm\, \mathcal{E}(r)^e$ mit seinen Conjugirten dasselbe Vorzeichen. Dann aber müssten nach unserem Satze alle $e_0, e_1, \ldots, e_{\nu'-1}$ durch 2 theilbar sein, was wieder gegen die Voraussetzung ist, dass die Exponenten $e, e_0, \ldots, e_{\nu'-1}$ keinen gemeinsamen Theiler haben sollen. Wir haben daher den Satz:

3. \emph{Ist $\mathcal{E}(r)$ irgend eine Normaleinheit des Körpers $H_m$, so lassen sich die ungerade Zahl $e$ und die ganzen Zahlen $e_0, e_1, \ldots, e_{\nu'-1}$ so bestimmen, dass}
\Weq{e-2-200-20}{20}{\mathcal{E}(r_\beta)^e = \pm\, \tau_\beta^{e_0}\tau_{\beta+1}^{e_1} \cdots \tau_{\beta+\nu'-1}^{e_{\nu'-1}}}
\emph{wird.}

Dies Ergebniss führt zu einigen wichtigen Consequenzen:

4. \emph{Ist $T$ der Regulator des Systems der $\tau_\beta$, und $T_0$ der Regulator eines Fundamentalsystems normaler Einheiten in $H_m$, d.\,h. der Minimalwerth, den der Regulator irgend eines Systems unabhängiger Normaleinheiten annehmen kann, so ist}
\Weq{e-2-200-21}{21}{T = C\,T_0, \quad C \equiv 1 \pmod{2},}
\emph{worin $C$ eine ungerade natürliche Zahl bedeutet.}

\NFolio{2}{735}Dass nämlich $T:T_0 = C$ eine ganze Zahl ist, folgt aus der Formel \Go{\Here-e-2-200-13}{(13)}.

Wenn wir aber den Satz 3. auf alle Elemente des Fundamentalsystems $\mathcal{E}_i(r)$ anwenden, so ergiebt sich ein System ganzer Zahlen $e_{i,k}$ und eine ungerade Zahl $e$, so dass
\[\mathcal{E}_i(r)^e = \pm\, \tau_0^{e_{i,0}}\tau_1^{e_{i,1}} \cdots \tau_{\nu'-1}^{e_{i,\nu'-1}}.\]

Nehmen wir hiervon die Logarithmen, und bilden dann den Regulator $T_0$, so ergiebt sich
\[e^{\nu'} T_0 = \pm\, \sum \pm e_{0,0}\, e_{1,1} \cdots e_{\nu'-1,\nu'-1}\, T,\]
folglich
\[e^{\nu'} = \pm\, C\, \sum \pm e_{0,0}\, e_{1,1} \cdots e_{\nu'-1,\nu'-1},\]
und da hierin die linke Seite ungerade ist, so kann $C$ nicht gerade sein, w.\,z.\,b.\,w.

Wenn alle conjugirten Werthe der Normaleinheit $\mathcal{E}(r_\beta)$ einerlei Zeichen haben, so gilt dasselbe auch von $\mathcal{E}(r_\beta)^e$, und folglich müssen in diesem Falle in der Formel \Go{\Here-e-2-200-20}{(20)} die Exponenten $e_0, e_1, \ldots, e_{\nu'-1}$ nach 2. gerade Zahlen sein. Schreibt man dann die Formel \Go{\Here-e-2-200-20}{(20)} so:
\[\mathcal{E}(r) = \pm\, \tau_0^{e_0}\tau_1^{e_1} \cdots \tau_{\nu'-1}^{e_{\nu'-1}}\, \mathcal{E}(r)^{1-e},\]
so erhält man daraus den Satz:

5. \emph{Eine Normaleinheit des Körpers $H_m$, die mit ihren Conjugirten gleiches Vorzeichen hat, ist, vom Vorzeichen abgesehen, ein Quadrat einer Normaleinheit.}

\WSec{2}{201}{Fundamentalsystem von Einheiten des Körpers $H_m$.}{Fundamentalsystem von Einheiten des Körpers Hm.}
Es bleibt noch übrig, den Nenner $D$ in der Formel für $B$ [\Go{\Here-e-2-197-6}{\S.\,197, (6)}] zu bestimmen, der durch die Gleichung
\[E = E'\, D\]
definirt war, worin $E$ und $E'$ die Regulatoren der Körper $H_m, H_\mu$ bedeuteten.

Hier handelt es sich also nicht mehr um die Normaleinheiten, sondern um die Einheiten des Körpers $H_m$ überhaupt.

\NFolio{2}{736}Wir nehmen ein Fundamentalsystem von Einheiten im Körper $H_m$ an:
\Weq{e-2-201-1}{1}{\varepsilon_1(r_i),\ \varepsilon_2(r_i),\ \ldots,\ \varepsilon_{\nu-1}(r_i),}
und die conjugirten Logarithmen dieses Systems seien:
\Weq{}{2}{l_{1,k},\ l_{2,k},\ \ldots,\ l_{\nu-1,k} \quad k=0,1,2,\ldots,\nu-1.}

Daneben betrachten wir ein Fundamentalsystem im Körper $H_\mu$
\Weq{e-2-201-3}{3}{\varepsilon_1',\ \varepsilon_2',\ \ldots,\ \varepsilon_{\nu'-1}'}
mit den conjugirten Logarithmen
\Weq{}{4}{l_{1,k}',\ l_{2,k}',\ \ldots,\ l_{\nu'-1,k}' \quad k=0,1,2,\ldots,\nu'-1.}

Bei der Bildung der Regulatoren wird einer der conjugirten Werthe, etwa $k=0$, weggelassen (vgl. \Go{\Here-s-2-186}{\S.\,186}), und wir erhalten daher
\Weq{}{5}{\begin{aligned} E &= \pm\, \sum \pm l_{1,1} l_{2,2} \ldots l_{\nu-1,\nu-1} \\ E' &= \pm\, \sum \pm l_{1,1}' l_{2,2}' \ldots l_{\nu'-1,\nu'-1}'. \end{aligned}}

Nun fügen wir zu dem Systeme \Go{\Here-e-2-201-3}{(3)} ein Fundamentalsystem von Normaleinheiten des Körpers $H_m$
\Weq{e-2-201-6}{6}{\mathcal{E}_0,\ \mathcal{E}_1,\ \ldots,\ \mathcal{E}_{\nu'-1},}
und wir behaupten, dass das System
\Weq{e-2-201-7}{7}{\varepsilon_1',\ \varepsilon_2',\ \ldots,\ \varepsilon_{\nu'-1}',\ \mathcal{E}_0,\ \mathcal{E}_1,\ \ldots,\ \mathcal{E}_{\nu'-1}}
ein unabhängiges System von Einheiten des Körpers $H_m$ ist (wenn auch nicht ein Fundamentalsystem).

Bezeichnen wir mit
\Weq{}{8}{L_{0,k},\ L_{1,k},\ \ldots,\ L_{\nu'-1,k} \quad k=0,1,\ldots,\nu'-1}
die conjugirten Logarithmen des Systems \Go{\Here-e-2-201-6}{(6)}, so ist nach dem vorigen Paragraphen
\Weq{}{9}{\pm\, \sum \pm L_{0,0} L_{1,1} \ldots L_{\nu'-1,\nu'-1} = T_0}
der Regulator dieses Systems, und wir haben mit Rücksicht auf die Definition der Normaleinheiten [\Go{\Here-e-2-200-9}{\S.\,200, (9)}]:
\Weq{e-2-201-10}{10}{L_{i,k+\nu'} = -L_{i,k},}
und weil die $\varepsilon_i'$ als Zahlen des Körpers $H_\mu$ durch die Substitution $(r,-r)$ ungeändert bleiben:
\Weq{e-2-201-11}{11}{l_{i,k+\nu'}' = l_{i,k}'.}

\NFolio{2}{737}Hiernach ergiebt sich der Regulator $R$ des Systems \Go{\Here-e-2-201-7}{(7)} aus
der Determinante:
\[\left|
\begin{array}{cccccccc}
l'_{1,1}, & l'_{2,1}, & \ldots, & l'_{\nu'-1,1}, & L_{0,1}, & L_{1,1}, & \ldots, & L_{\nu'-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots \\
l'_{1,\nu'-1}, & l'_{2,\nu'-1}, & \ldots, & l'_{\nu'-1,\nu'-1}, & L_{0,\nu'-1}, & L_{1,\nu'-1}, & \ldots, & L_{\nu'-1,\nu'-1} \\
l'_{1,0}, & l'_{2,0}, & \ldots, & l'_{\nu'-1,0}, & -L_{0,0}, & -L_{1,0}, & \ldots, & -L_{\nu'-1,0} \\
l'_{1,1}, & l'_{2,1}, & \ldots, & l'_{\nu'-1,1}, & -L_{0,1}, & -L_{1,1}, & \ldots, & -L_{\nu'-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots \\
l'_{1,\nu'-1}, & l'_{2,\nu'-1}, & \ldots, & l'_{\nu'-1,\nu'-1}, & -L_{0,\nu'-1}, & -L_{1,\nu'-1}, & \ldots, & -L_{\nu'-1,\nu'-1}
\end{array}
\right|.\]

Diese Determinante hat $\nu-1$ Zeilen; wir addiren die erste
zur $(\nu'+1)^{\text{ten}}$, die zweite zur $(\nu'+2)^{\text{ten}}$ u.\,s.\,f., die $(\nu'-1)^{\text{te}}$ zur
letzten. Dadurch heben sich in den letzten $(\nu'-1)$ Zeilen die
$L$ heraus und die $l$ bekommen den Factor 2 [nach \Go{\Here-e-2-201-10}{(10)}, \Go{\Here-e-2-201-11}{(11)}],
und hieraus ergiebt sich nach einem Determinantensatze (Bd.~I,
\Go{\Here-s-1-23}{\S.\,23}, V.):
\Weq{e-2-201-12}{12}{R = 2^{\nu'-1} E' T_0.}

Da hiernach $R$ nicht verschwindet und daher in \Go{\Here-e-2-201-7}{(7)} ein
System von $\nu-1$ unabhängigen Einheiten des Körpers $H_m$ vorliegt,
so können wir [nach \Go{\Here-e-2-186-5}{\S.\,186, (5)}] die rationalen (ganzen
oder gebrochenen) Zahlen $m_{i,k}$, $M_{i,k}$ aus den Gleichungen
\Weq{e-2-201-13}{13}{\begin{aligned}
2\, l_{i,k} & = m_{1,i}\, l'_{1,k} + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1,k} \\
& \quad + M_{0,i}\, L_{0,k} + M_{1,i}\, L_{1,k} + \cdots + M_{\nu'-1,i}\, L_{\nu'-1,k}
\end{aligned}}
bestimmen. Es lässt sich aber leicht durch die Relationen \Go{\Here-e-2-201-10}{(10)}, \Go{\Here-e-2-201-11}{(11)}
nachweisen, dass die Zahlen $m_{i,k}$, $M_{i,k}$ hier \emph{ganze} sein müssen.
Denn es ist
\[\begin{aligned}
l_{i,k} + l_{i,k+\nu'} & = \log \lvert \varepsilon_i(r_k)\, \varepsilon_i(-r_k) \rvert = \\
& \quad m_{1,i}\, l'_{1,k} + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1,k} \\
l_{i,k} - l_{i,k+\nu'} & = \log \lvert \varepsilon_i(r_k)\, \varepsilon_i(-r_k)^{-1} \rvert = \\
& \quad M_{0,i}\, L_{0,k} + M_{1,i}\, L_{1,k} + \cdots + M_{\nu'-1,i}\, L_{\nu'-1,k}.
\end{aligned}\]

Die Einheiten $\varepsilon_i(r)\, \varepsilon_i(-r)$ gehören aber dem Körper $H_\mu$
an, und da die $\varepsilon'_i$ nach Voraussetzung ein Fundamentalsystem
dieses Körpers sind, so müssen die $m_{i,k}$ nach \Go{\Here-s-2-187}{\S.\,187} ganze rationale
Zahlen sein.

Die Einheiten $\varepsilon_i(r)\, \varepsilon_i(-r)^{-1}$ sind Normaleinheiten des Körpers
$H_m$, und weil die $\mathcal{E}_i$ ein Fundamentalsystem von Normaleinheiten
sein sollten, so sind nach \Go{\Here-s-2-200}{\S.\,200} die $M_{i,k}$ ganze Zahlen.

\NFolio{2}{738}Zur besseren Uebersicht setzen wir die Gleichungen \Go{\Here-e-2-201-13}{(13)}
noch einmal ohne den Index $k$, der die conjugirten Werthe von
einander unterscheidet, hierher:
\Weq{e-2-201-14}{14}{\begin{aligned}
2\, l_i & = m_{1,i}\, l'_1 + m_{2,i}\, l'_2 + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1} \\
& \quad + M_{0,i}\, L_0 + M_{1,i}\, L_1 + M_{2,i}\, L_2 + \cdots + M_{\nu'-1,i}\, L_{\nu'-1}.
\end{aligned}}

Bilden wir nun nach \Go{\Here-e-2-201-13}{(13)} den Regulator $E$ und bezeichnen
mit $M$ den absoluten Werth der Determinante der $\nu-1$ Reihen
der Zahlen $m_{k,i}$, $M_{k,i}$:
\[M = \pm \sum \pm m_{1,1} \ldots m_{\nu'-1,\nu'-1}\, M_{0,0}\, M_{1,1} \ldots M_{\nu'-1,\nu'-1},\]
so folgt:
\Weq{e-2-201-15}{15}{2^{\nu-1} E = M R,}
und daraus mit Rücksicht auf \Go{\Here-e-2-201-12}{(12)}:
\Weq{e-2-201-16}{16}{E = 2^{-\nu'} M E' T_0.}

Es lässt sich nun weiter nachweisen, dass $M$ eine Potenz
von 2 und durch $2^{\nu'}$ theilbar ist.

Da nämlich das System \Go{\Here-e-2-201-1}{(1)} als Fundamentalsystem in $H_m$
vorausgesetzt war, so giebt es \emph{ganze rationale Zahlen}
$n_{k,i}$, $N_{k,i}$, die den Gleichungen genügen:
\Weq{}{17}{\begin{aligned}
l'_i & = n_{1,i}\, l_1 + n_{2,i}\, l_2 + \cdots + n_{\nu-1,i}\, l_{\nu-1}, \quad i = 1, 2, \ldots, \nu'-1 \\
L_i & = N_{1,i}\, l_1 + N_{2,i}\, l_2 + \cdots + N_{\nu-1,i}\, l_{\nu-1}, \quad i = 0, 1, 2, \ldots, \nu'-1.
\end{aligned}}

Bilden wir daraus die Determinante $R$ und bezeichnen mit $N$
den absoluten Werth der Determinante der $n_{k,i}$, $N_{k,i}$, so folgt:
\[R = N E,\]
und daraus nach \Go{\Here-e-2-201-15}{(15)}:
\[M N = 2^{\nu-1};\]
daraus folgt, dass jede der beiden ganzen Zahlen $M$, $N$ eine
Potenz von 2 sein muss.

Um zu entscheiden, durch welche Potenz von 2 die Determinante
$M$ theilbar ist, bestimmen wir zunächst ein System
ganzer rationaler Zahlen $a_i$ ohne gemeinschaftlichen Theiler, das
den linearen Gleichungen
\Weq{e-2-201-18}{18}{\sum\limits_{1,\,\nu-1}^{i} a_i\, m_{k,i} = 0 \quad (k = 1, 2, \ldots, \nu'-1)}
genügt. Setzen wir dann
\[\sum\limits_{1,\,\nu-1}^{i} a_i\, M_{k,i} = \xi_k,\]
\NFolio{2}{739}so erhalten wir aus den Gleichungen \Go{\Here-e-2-201-13}{(13)}
\[2 \sum\limits_{1,\,\nu-1}^{i} a_i\, l_{i,k} = \xi_0 L_{0,k} + \xi_1 L_{1,k} + \cdots + \xi_{\nu'-1} L_{\nu'-1,k}.\]

Daraus ergiebt sich nach \Go{\Here-e-2-201-10}{(10)}
\[\sum\limits^{i} a_i\, l_{i,k+\nu'} = -\sum a_i\, l_{i,k},\]
und dies bedeutet, dass
\[\delta = \varepsilon_1^{a_1}\, \varepsilon_2^{a_2} \ldots \varepsilon_{\nu-1}^{a_{\nu-1}}\]
eine Normaleinheit des Körpers $H_m$ ist. Daraus folgt dann weiter,
weil $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ ein Fundamentalsystem von Normaleinheiten
ist, dass die Zahlen $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ gerade sein
müssen. Daraus ergiebt sich:

1. \emph{Das System der Gleichungen \Go{\Here-e-2-201-18}{(18)} hat die Congruenzen}
\Weq{}{19}{\begin{gathered}
\sum\limits_{1,\,\nu-1}^{i} a_i\, M_{k,i} \equiv 0 \pmod{2} \\
k = 0, 1, \ldots, \nu'-1
\end{gathered}}
\emph{zur Folge.}

In den Gleichungen \Go{\Here-e-2-201-18}{(18)}, deren Anzahl nur $\nu'-1$ beträgt,
sind aber $\nu-1$ Unbekannte $a_i$ enthalten. Daher giebt es mehrere
Systeme von einander unabhängiger Lösungen, was wir etwas
genauer dahin präcisiren können:

2. \emph{Es giebt $\nu'$ ganzzahlige Lösungen des Systems
\Go{\Here-e-2-201-18}{(18)}:}
\Weq{e-2-201-20}{20}{\begin{aligned}
& a_{1,1}, a_{2,1}, \ldots, a_{\nu-1,1} \\
& a_{1,2}, a_{2,2}, \ldots, a_{\nu-1,2} \\
& \ldots\ldots\ldots\ldots \\
& a_{1,\nu'}, a_{2,\nu'}, \ldots, a_{\nu-1,\nu'}
\end{aligned}}
\emph{von der Art, dass aus der Matrix \Go{\Here-e-2-201-20}{(20)} eine
Determinante von $\nu'$ Reihen gebildet werden
kann, die eine ungerade Zahl ist.}

Denn es giebt zunächst eine Lösung von \Go{\Here-e-2-201-18}{(18)}:
\[a_{1,1}, a_{2,1}, a_{3,1}, \ldots, a_{\nu-1,1},\]
in der eine ungerade Zahl vorkommt. Nehmen wir an, was
gestattet ist, da hier auf die Anordnung der Indices nichts ankommt,
\NFolio{2}{740}es sei $a_{1,1}$ diese ungerade Zahl, dann bestimmen wir
eine zweite Lösung:
\[0, a_{2,2}, a_{3,2}, \ldots, a_{\nu-1,2},\]
in der wieder eine ungerade Zahl, etwa $a_{2,2}$, vorkommt. Dann
bestimmen wir eine dritte Lösung:
\[0, 0, a_{3,3}, \ldots, a_{\nu-1,3},\]
und fahren mit Nullsetzen so lange fort, als die Anzahl der
übrig bleibenden Unbekannten noch grösser ist, als die Anzahl
der Gleichungen.

Im letzten Systeme werden also $\nu'-1$ Nullen vorkommen,
damit $\nu'$ Unbekannte übrigbleiben.

Diese Zahlenreihen $a_{\nu,k}$\Sic{2x416} können wir für das System \Go{\Here-e-2-201-20}{(20)}
setzen, denn darin reducirt sich die Determinante
\Weq{e-2-201-21}{21}{\sum \pm a_{1,1}\, a_{2,2} \ldots a_{\nu',\nu'}}
auf das Diagonalglied $a_{1,1}\, a_{2,2} \ldots\Br  a_{\nu',\nu'}$, dessen Factoren alle ungerade
sind.

Ist nun die Forderung des Satzes 2. erfüllt, so lässt sich
die Matrix \Go{\Here-e-2-201-20}{(20)} durch Hinzufügung von $\nu'-1$ Zeilen zu einer
Determinante von $\nu-1$ Reihen ergänzen, die gleichfalls einen
ungeraden ganzzahligen Werth hat:
\Weq{}{22}{a = \sum \pm a_{1,1}\, a_{2,2} \ldots a_{\nu',\nu'}\, a_{\nu'+1,\nu'+1} \ldots a_{\nu-1,\nu-1}.}

Man braucht nur, wenn die Determinante \Go{\Here-e-2-201-21}{(21)} als ungerade
vorausgesetzt wird, in den hinzugefügten Zeilen für die Elemente
lauter Nullen zu setzen, ausgenommen die in der Diagonalreihe
stehenden, $a_{\nu'+1,\nu'+1} \ldots\Br  a_{\nu-1,\nu-1}$, die gleich 1 genommen
werden können. Dann erhält $a$ denselben Werth wie die Determinante
 \Go{\Here-e-2-201-21}{(21)}.

Wenn wir aber jetzt nach dem Multiplicationssatze der
Determinanten das Product $a M$ bilden, so ergiebt sich eine
Determinante, in der die $\nu-1$ Summen
\[\begin{aligned}
& \sum\limits_{1,\,\nu-1}^{i} a_{i,s}\, m_{k,i}, \qquad \sum\limits_{1,\,\nu-1}^{i} a_{i,s}\, M_{k,i} \\
& k = 1, 2, \ldots \nu'-1, \qquad k = 0, 1, 2 \ldots \nu'-1
\end{aligned}\]
für jeden Werth $s = 1, 2, \ldots, \nu'$ eine Reihe bilden, und in der
also $\nu'$ Reihen vorkommen, deren Elemente alle durch 2 theilbar
sind.

\NFolio{2}{741}Demnach ist $aM$ und folglich auch $M$ durch $2^{\nu'}$ theilbar,
und wenn wir
\Weq{}{23}{M = 2^{\nu'+\sigma}, \quad N = 2^{\nu'-\sigma-1}}
setzen, so ist $\sigma$ eine nicht negative ganze rationale Zahl.

Setzen wir dies in \Go{\Here-e-2-201-16}{(16)} ein, so folgt:
\[E = 2^\sigma E' T_0.\]

Nun war in \Go{\Here-e-2-197-6}{\S.\,197, (6)}
\[E = E' D\]
gesetzt, und es ergiebt sich also:
\[D = 2^\sigma T_0.\]

Hieraus folgt für den Classenzahlfactor $B$ nach \Go{\Here-e-2-199-15}{\S.\,199, (15)}
und \Go{\Here-e-2-200-21}{\S.\,200, (21)}:
\Weq{}{24}{B = 2^{-\sigma} \frac{T}{T_0} = 2^{-\sigma} C,}
worin $C$ eine ungerade ganze Zahl ist.

Demnach ergiebt sich nach \Go{\Here-e-2-197-4}{\S.\,197, (4)} für den zweiten Factor
der Classenzahl $h_1$, der, wie wir gesehen haben, eine \emph{ganze
Zahl} ist:
\Weq{}{25}{h_1 = 2^{-\sigma} h_1' C.}

Nehmen wir nun als bewiesen an, dass $h_1'$ ungerade ist, so
folgt, da auch $C$ ungerade ist, dass $\sigma = 0$ und $h_1$
ungerade ist, und beides ist also damit durch vollständige
Induction bewiesen.

Damit werden die abgeleiteten Resultate folgendermaassen
vereinfacht:

3. \emph{Es ist}
\Weq{}{26}{M = 2^{\nu'}, \quad D = T_0, \quad B = \frac{T}{T_0};}
\emph{der Classenzahlfactor $B$ ist gleich dem Verhältniss
des Regulators $T$ der Einheiten $\tau$ zum Regulator $T_0$
eines Fundamentalsystems von Normaleinheiten, und ist eine
ungerade ganze Zahl.}

Bezeichnen wir die zu $m = 2^\varkappa$ gehörige Zahl $B$ mit
$B_\varkappa$, so ist die Classenzahl $h_1$, wie durch
vollständige Induction folgt,
\Weq{}{27}{h_1 = B_4 B_5 \ldots B_\varkappa,}
und ist also auch eine ungerade Zahl. Damit ist dann, mit
Rücksicht auf \Go{\Here-s-2-198}{\S.\,198}, 1., das Haupttheorem bewiesen:

A. \emph{Die Classenzahl im Körper $\Omega_m$ ist, wenn
$m$ eine Potenz von 2 ist, ungerade.}

\NextFolio{2}{742}\WSec{2}{202}{Positive Einheiten.}{Positive Einheiten.}
Die zuletzt gefundenen Resultate zeigen, dass das System
unabhängiger Einheiten \Go{\Here-e-2-201-7}{\S.\,201, (7)}
\[\varepsilon'_1, \varepsilon'_2, \ldots, \varepsilon'_{\nu'-1}, \; \mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1}\]
im Körper $H_m$ \emph{kein Fundamentalsystem} bildet. Denn sonst
müssten in den Formeln \Go{\Here-e-2-201-13}{\S.\,201, (13)} die Zahlen
$m_{k,i} M_{k,i}$ sämmtlich durch 2 theilbar sein, und es wäre
die Determinante $M$, deren Werth wir $= 2^{\nu'}$ gefunden
haben, durch $2^{\nu-1}$ theilbar.

Wir betrachten nun an Stelle des Systems der Gleichungen \Go{\Here-e-2-201-18}{(18),
\S.\,201} die folgenden Congruenzen:
\Weq{e-2-202-1}{1}{\begin{aligned}
\sum\limits_{1,\,\nu-1}^{i} b_i m_{1,i} &\equiv 1 \\
\sum\limits_{1,\,\nu-1}^{i} b_i m_{2,i} &\equiv 0 \pmod{2}, \\
& \cdots\cdots\cdots\cdots \\
\sum\limits_{1,\,\nu-1}^{i} b_i m_{\nu'-1,i} &\equiv 0
\end{aligned}}
und beweisen, dass es möglich ist, ihnen durch ganzzahlige
Werthe der $b_i$ zu genügen.

Wäre es nicht möglich, so müsste sich aus den $\nu'-2$
Congruenzen
\[\sum\limits_{1,\,\nu-1}^{i} b_i m_{k,i} \equiv 0 \pmod{2} \quad k = 2, 3, \ldots, \nu'-1\]
die letzte
\[\sum\limits_{1,\,\nu-1}^{i} b_i m_{1,i} \equiv 0 \pmod{2}\]
als \emph{Folgerung} ergeben, und dann würde, wie im vorigen
Paragraphen, weiter folgen:
\[\sum\limits_{1,\,\nu-1}^{i} b_i M_{k,i} \equiv 0 \pmod{2} \quad k = 0, 1, \ldots, \nu'-1.\]

\NFolio{2}{743}Man könnte dann an Stelle der Matrix \Go{\Here-e-2-201-20}{\S.\,201, (20)} eine Matrix
der $b_{k,i}$ von $\nu'+1$ Reihen setzen, und es würde sich auf
dem \Go{\Here-s-2-201}{im vorigen Paragraphen} eingeschlagenen Wege schliessen
lassen, dass $M$ durch $2^{\nu'+1}$ theilbar sein müsste, was
nicht der Fall ist.

Wenden wir aber das System der Multiplicatoren $b_i$, das den
Bedingungen \Go{\Here-e-2-202-1}{(1)} genügt, auf die Gleichungen \Go{\Here-e-2-201-14}{(14) des vorigen
Paragraphen} an, indem wir mit $b_i$ multipliciren und dann
summiren, so ergiebt sich, wenn wir Vielfache von 2 weglassen
und dies auch hier (wo irrationale Zahlen, nämlich die
Logarithmen, auftreten) durch das Zeichen der Congruenz
ausdrücken:
\Weq{e-2-202-2}{2}{\begin{aligned}
l'_1 \equiv{} & L_0 \sum M_{0,i} b_i + L_1 \sum M_{1,i} b_i + \cdots \\
& + L_{\nu'-1} \sum M_{\nu'-1,i} b_i \pmod{2}.
\end{aligned}}

Wollen wir die Congruenz in eine Gleichung verwandeln, so kommt
eine Summe von Grössen
\[l_1, l_2, \ldots, l_{\nu-1}, \quad l'_1, l'_2, \ldots, l'_{\nu'-1}\]
mit \emph{geraden ganzen Zahlen als Coëfficienten} hinzu.

Dieselbe Betrachtung lässt sich aber auf $l'_2, l'_3, \ldots,
l'_{\nu'-1}$ anwenden, und danach kann man, wenn man von den
Logarithmen wieder zu den Zahlen übergeht, die Formel \Go{\Here-e-2-202-2}{(2)} so
in Worte fassen:

1. \emph{Jede Einheit des Körpers $H_\mu$ ist als Product
einer Normaleinheit des Körpers $H_m$ und eines Quadrates
einer Einheit in $H_m$ darstellbar.}

Wenn wir darauf den Satz 2., \Go{\Here-s-2-200}{\S.\,200}\Sic{2x417} anwenden, so ergiebt
sich, dass jede Einheit $\mathcal{E}(r)$ des Körpers $H_\mu$,
die mit allen ihren Conjugirten dasselbe Zeichen hat, vom
Vorzeichen abgesehen, das Quadrat einer Einheit in $H_m$ sein
muss. Ist aber
\[\pm\, \mathcal{E}(r) = \Delta(r)^2,\]
worin $\mathcal{E}(r)$ eine Einheit in $H_\mu$ und $\Delta(r)$
eine Einheit in $H_m$ ist, so muss auch $\Delta(r)$ in $H_\mu$
enthalten sein.

Denn setzen wir
\[\Delta(r) = \Delta_1(r^2) + r \Delta_2(r^2),\]
so kann das Quadrat davon nur dann in $H_\mu$ enthalten sein,
also durch die Vorzeichenänderung von $r$ ungeändert bleiben,
wenn entweder $\Delta_1$ oder $\Delta_2 = 0$ ist. Es kann aber
nicht $\Delta(r) = r \Delta_2(r^2)$ sein, denn sonst wäre
$\Delta_2(r^2)$ eine Einheit in $\Omega_\mu$ und müsste
\NFolio{2}{744}nach \Go{\Here-s-2-178}{\S.\,178}, 1. das Product einer reellen Einheit und einer
Einheitswurzel $r^{2\lambda}$ sein, und da auch $\Delta(r)$
reell ist, so müsste $r^{2\lambda+1}$ reell sein, was nicht
möglich ist. Demnach ist $\Delta(r)$ in $H_\mu$ enthalten.

Da nun $\mu$ ebenso wie $m$ jede beliebige Potenz von 2 sein
kann, so ergiebt sich hieraus das zweite Haupttheorem:

B. \emph{Eine Einheit des Körpers $H_m$, die mit allen
ihren Conjugirten positiv ist, ist das Quadrat einer Einheit
desselben Körpers.}

Von den beiden Theoremen A. und B. haben wir aber im \Go{\Here-s-2-184}{\S.\,184}
den Beweis des Hauptsatzes von den Abel'schen Zahlkörpern
(\Go{\Here-s-2-179}{\S.\,179}, I.) abhängig gemacht.

\UnitStart{c-2-25}{2}{Abschnitt 25. Transcendente Zahlen.}{Band II, Abschnitt 25}
\NextFolio{2}{745}\ChapterHead{Fünfundzwanzigster Abschnitt.}{Transcendente Zahlen.}
\WSec{2}{203}{Abzählbare Mengen.}{Abzählbare Mengen.}
In der Einleitung zu unserem Werke ist der allgemeine Begriff der Zahlen definirt worden, und mit diesem allgemeinen Zahlbegriffe haben wir zunächst, z.\,B. bei dem Beweise der Wurzelexistenz, operirt. Im weiteren Verlaufe unserer Betrachtungen haben wir uns dann nur mit \emph{algebraischen Zahlen} beschäftigt, ohne uns darüber Rechenschaft zu geben, ob damit der Umfang des Zahlenbereiches erschöpft sei, oder ob es auch nichtalgebraische Zahlen giebt. Die Existenz von nichtalgebraischen Zahlen, die man auch transcendente Zahlen nennt, ist zuerst von Liouville bewiesen. Andere Beweise für diesen Satz rühren von G. Cantor her\footnote{G. Cantor, Crelle's Journal, Bd.~77 (1873). Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen.}.

Wir knüpfen hier an den schon in der Einleitung aus einander gesetzten Begriff einer \emph{Menge} oder \emph{Mannigfaltigkeit} an, worunter ein System von Elementen irgend welcher Art zu verstehen ist, was so genau abgegrenzt ist, dass von jedem beliebigen Objecte völlig entschieden ist, ob es zu dem Systeme gehört oder nicht.

Wir unterscheiden endliche und unendliche Mengen, und führen als erstes und wichtigstes Beispiel einer unendlichen Menge die Gesammtheit der \emph{natürlichen Zahlen} $1, 2, 3, \ldots$ an. Dann gilt folgende Definition:

1. \textbf{\emph{Definition}.} \emph{Eine Menge \Example{3}heisst abzählbar, wenn ihre Elemente mit der natürlichen Zahlenreihe}
\NFolio{2}{746}\emph{oder einem Theil derselben in eine gegenseitig eindeutige Beziehung gesetzt werden kann}\footnote{Cantor, l.\,c. Der Begriff der abzählbaren Mengen deckt sich mit dem von \emph{Dedekind ohne die Voraussetzung des Zahlensystems} definirten Begriffe der \emph{einfach unendlichen Systeme. (Dedekind}, Was sind und was sollen die Zahlen? \S.\,6. Braunschweig 1887. Zweite unveränderte Auflage 1893.)}.

Jede endliche Menge ist hiernach abzählbar, und bei der Abzählung wird die natürliche Zahlenreihe nur bis zu einer gewissen höchsten Zahl verwendet. Im Weiteren betrachten wir vorzugsweise unendliche Mengen.

Wir können der Definition für eine unendliche abzählbare Menge auch den Ausdruck geben, dass es eine solche Menge ist, bei der jedem Elemente eine bestimmte Zahl der natürlichen Zahlenreihe als Name beigelegt werden kann, so dass auch jede Zahl der Zahlenreihe dabei verwandt wird, also eine Menge, in der es ein erstes, zweites, drittes \ldots{} hundertstes \ldots{} Element giebt.

Endlich können wir auch sagen, dass eine unendliche abzählbare Menge eine solche ist, die sich derart in eine Reihe ordnen lässt, dass ein \emph{erstes} Element vorhanden ist, und dass auf jedes Element ein \emph{bestimmtes anderes der Menge} folgt, und jedem Elemente, mit Ausnahme des ersten, ein \emph{bestimmtes anderes Element vorangeht}. Eine solche Reihe können wir eine zählbare Anordnung nennen.

Es ist klar, dass eine abzählbare Menge nicht nur auf eine, sondern auf unendlich viele verschiedene Arten abzählbar ist.

Ausser der natürlichen Zahlenreihe selbst, die sicher abzählbar ist, können wir als zweites Beispiel das System der rationalen positiven echten Brüche anführen, die unter Anderem in folgender Weise abgezählt werden können:
\[\frac{1}{2}, \frac{1}{3}, \frac{2}{3}, \frac{1}{4}, \frac{3}{4}, \frac{1}{5}, \frac{2}{5}, \frac{3}{5}, \frac{4}{5}, \frac{1}{6}, \frac{5}{6}, \ldots\]
d.\,h. so, dass jeder grössere Nenner dem kleineren Nenner folgt, und dass die Brüche von gleichem Nenner nach der Grösse des Zählers geordnet sind. Wollte man aber die Brüche nach der Grösse ihres numerischen Werthes ordnen, so würde man keine zählbare Anordnung bekommen.

2. \emph{Die Gesammtheit aller algebraischen Zahlen ist eine abzählbare Menge.}

\NFolio{2}{747}Um diesen wichtigen Satz nachzuweisen, erinnern wir uns daran, dass jede algebraische Zahl $\Theta$ die Wurzel einer und nur einer irreduciblen Gleichung
\Weq{e-2-203-1}{1}{f(\Theta) = a_0 \Theta^n + a_1 \Theta^{n-1} + \cdots + a_n = 0}
ist, in der $a_0, a_1, \ldots, a_n$ ganze rationale Zahlen ohne gemeinsamen Theiler sind, und $a_0$ von Null verschieden und positiv ist. Der Grad $n$ der Gleichung \Go{\Here-e-2-203-1}{(1)} ist eine positive ganze Zahl, also mindestens $=1$. Die Zahlen $a_1, \ldots, a_{n-1}$ können zum Theil Null sein.

Wir wollen nun die Vorzeichen $\pm$ so bestimmen, dass $\pm a_1,\Br  \pm a_2,\Br  \pm a_3,\Br  \ldots,\Br  \pm a_n$ nicht negativ sind, und nennen die Summe
\Weq{e-2-203-2}{2}{N = (n-1) + a_0 \pm a_1 \pm a_2 \cdots \pm a_n}
die \emph{Höhe} der algebraischen Zahl $\Theta$. Die Höhe ist dann immer eine \emph{positive} ganze Zahl.

Nun ist leicht zu sehen, dass es für einen gegebenen Werth der Höhe $N$ immer nur eine endliche Anzahl von algebraischen Zahlen geben kann. Denn zunächst kann $n$ nach \Go{\Here-e-2-203-2}{(2)} niemals grösser als $N$ sein, und zu jedem gegebenen $N$ und $n$ können die Zahlen $a_0, a_1, \ldots, a_n$ nur auf eine endliche Anzahl von Arten bestimmt werden. Man hat dann unter den so bestimmten Functionen $f(\Theta)$ nur die irreduciblen beizubehalten. Wenn man nun die algebraischen Zahlen in der Weise ordnet, dass man die Zahlen von geringerer Höhe denen von grösserer Höhe voranstellt, dass man unter Zahlen gleicher Höhe die voranstellt, deren reeller Theil kleiner ist, und unter Zahlen von gleicher Höhe und gleichem reellen Theile die von kleinerem imaginären Theile vorangehen lässt, so haben wir eine zählbare Anordnung der algebraischen Zahlen, und es ist erwiesen, dass die Gesammtheit aller algebraischen Zahlen eine abzählbare Menge ist.

Wir erhalten beispielsweise:
\[\begin{array}{llll}
N=1, & n=1, & a_0=1, & a_1=0\\
N=2, & n=1, & a_0=1, & a_1=\pm 1\\
N=3, & n=1, & a_0=1, & a_1=\pm 2\\
     &      & a_0=2, & a_1=\pm 1\\
     & n=2, & a_0=1, & a_1=0, \quad a_2=1,
\end{array}\]
und der Anfang der geordneten Reihe der algebraischen Zahlen wird also:
\[0, -1, +1, -2, -\tfrac{1}{2}, -\sqrt{-1}, \sqrt{-1}, \tfrac{1}{2}, 2, \ldots\]

\NFolio{2}{748}Jeder Theil der natürlichen Zahlenreihe ist eine abzählbare Menge; denn man braucht ja die Zahlen eines solchen Theiles nur nach ihrer Grösse zu ordnen, um eine zählbare Anordnung zu erhalten.

Daraus aber ergiebt sich, dass jeder Theil einer abzählbaren Menge selbst eine abzählbare Menge ist. Es folgt daraus unter Anderem, dass auch die Menge der \emph{reellen algebraischen} Zahlen abzählbar ist.

\WSec{2}{204}{Unzählbare Mengen.}{Unzählbare Mengen.}
Wir kommen nun zweitens zu dem Beweise des Satzes, dass es unter den Zahlenmengen auch nicht abzählbare giebt, und wir werden speciell nachweisen:

\emph{Dass die Gesammtheit aller reellen Zahlen, selbst wenn wir uns auf ein endliches Intervall beschränken, nicht abzählbar ist.}

Wir betrachten zu diesem Zwecke irgend eine abzählbare Menge reeller von einander verschiedener Zahlen, die wir, in eine zählbare Anordnung $\Omega$ gesetzt, so bezeichnen wollen:
\Weq{}{$\Omega$}{\omega_1, \omega_2, \omega_3, \omega_4, \ldots}
(wobei daran zu erinnern ist, dass dies nicht etwa eine Aufeinanderfolge nach der Grösse bedeuten soll).

Der Kürze wegen wollen wir von zwei Elementen der Reihe $\Omega$ das mit kleinerem Index das \emph{frühere}, das mit grösserem das \emph{spätere} nennen.

Wir nehmen nun irgend zwei reelle Zahlen $\alpha, \beta$ an, so dass $\alpha < \beta$ ist, und zeigen, dass es in dem Intervalle $\delta = (\alpha, \beta)$ mindestens eine Zahl giebt, die nicht in der Reihe $\Omega$ vorkommt. Haben wir eine solche Zahl für jedes Intervall nachgewiesen, so giebt es auch deren unendlich viele, da man ja dieselbe Schlussweise auf jeden Theil des Intervalles $(\alpha, \beta)$ anwenden kann.

Zunächst ist klar, dass unsere Behauptung richtig ist, wenn in irgend einem endlichen Theile des Intervalles $\delta$ nur eine endliche Anzahl von Zahlen der Reihe $\Omega$ enthalten ist, und wir können also ohne Weiteres zu dem Falle übergehen, dass in jedem noch so kleinen Theile des Intervalles $\delta$ eine unendliche Menge von Zahlen der Reihe $\Omega$ liegt.

\NFolio{2}{749}Wir bezeichnen mit $\alpha_1$, $\beta_1$ die beiden \emph{frühesten} Zahlen der Reihe $\Omega$, die in dem Intervalle $\delta$ liegen, nehmen $\alpha_1 < \beta_1$ an, und setzen $\delta_1 = \beta_1 - \alpha_1$, so dass $\delta_1 = (\alpha_1, \beta_1)$ ein Theil des Intervalles $\delta$ ist.

Nun bezeichnen wir ebenso mit $\alpha_2$, $\beta_2$ die beiden frühesten Zahlen von $\Omega$, die \emph{im Inneren} des Intervalles $\delta_1$ (mit Ausschluss der Grenzen) liegen, setzen $\alpha_2 < \beta_2$ voraus, und setzen $\delta_2 = \beta_2 - \alpha_2$.

Auf diese Weise können wir fortfahren und erhalten eine unbegrenzte Reihe von Intervallen:
\[\delta,\ \delta_1,\ \delta_2,\ \delta_3,\ \dots,\]
deren jedes alle folgenden einschliesst, und zwei Reihen von Zahlen:
\[\begin{gathered}
\alpha,\ \alpha_1,\ \alpha_2,\ \dots \\
\beta,\ \beta_1,\ \beta_2,\ \dots
\end{gathered}\]
die, mit etwaiger Ausnahme der ersten, $\alpha$ und $\beta$, alle der Reihe $\Omega$ angehören. Die $\alpha, \alpha_1, \alpha_2, \dots$ bilden eine wachsende, die $\beta, \beta_1, \beta_2, \dots$ eine fallende Zahlenreihe, und zugleich ist jedes $\alpha$ kleiner als jedes $\beta$.

1. \emph{Daraus ergiebt sich, dass die Zahlen $\alpha_\nu$ eine obere Grenze $a$, die Zahlen $\beta_\nu$ eine untere Grenze $b$ haben, und dass $a$ jedenfalls nicht grösser als $b$ ist.} (Vgl. Bd.~I, \Go{\Here-s-1-38}{\S.\,38}, 1.)

Es kann aber möglicherweise $a = b$ sein.

Aus der Bildungsweise der Intervalle $\delta, \delta_1, \delta_2, \dots$ geht noch Folgendes hervor:

2. \emph{Wenn irgend eine Zahl $\omega$ der Reihe $\Omega$ in dem Intervalle $\delta_\nu$, mit Ausschluss seiner Grenzen $\alpha_\nu, \beta_\nu$, liegt, so ist $\omega$ in der Reihe $\Omega$ später als das derselben Reihe angehörige Zahlenpaar $\alpha_\nu, \beta_\nu$.}

Denn $\alpha_\nu, \beta_\nu$ waren ja die beiden \emph{frühesten} im Intervalle $\delta_{\nu-1}$ gelegenen Zahlen von $\Omega$. Daraus folgt:

3. \emph{Die der Reihe $\Omega$ angehörigen Zahlenpaare $\alpha_\nu, \beta_\nu$ sind um so spätere Glieder der Reihe $\Omega$, je grösser der Index $\nu$ ist, und da wir angenommen haben, die Reihe der Intervalle $\delta_\nu$ breche nicht ab, so können wir $\alpha_\nu, \beta_\nu$ für ein hinlänglich grosses $\nu$ beliebig weit in der Reihe $\Omega$ hinausrücken lassen.}

\NFolio{2}{750}Nun ergiebt sich sehr einfach, dass keine Zahl $g$, die mit einer der Zahlen $a, b$ zusammenfällt, oder auch, wenn $a$ und $b$ verschieden sind, zwischen ihnen liegt, zu der Reihe $\Omega$ gehören kann.

Denn die Zahl $g$ liegt im Inneren eines jeden der Intervalle $\delta_\nu$. Nehmen wir an, es komme $g$ in $\Omega$ vor, und gehen nach 3. mit $\nu$ so weit, dass $\alpha_\nu, \beta_\nu$ in $\Omega$ später als $g$ kommt, so kann $g$ nach 2. nicht im Intervall $\delta_\nu$ liegen, und damit ist die Unmöglichkeit unserer Annahme erwiesen.

\emph{Daraus folgt also, dass die Gesammtheit der Zahlen eines Intervalles $\alpha, \beta$ keine abzählbare Menge bildet.}

\Strich

Diese Thatsache lässt sich noch auf einem anderen Wege beweisen, der in gewisser Beziehung noch einfacher ist und den wir mit wenig Worten darlegen wollen. Wir beschränken die Allgemeinheit nicht, wenn wir das Intervall von 0 bis 1 zu Grunde legen. Alle Zahlen dieses Intervalles denken wir uns durch unendliche Decimalbrüche dargestellt. Darunter sind auch die endlichen Decimalbrüche enthalten, wenn wir alle Ziffern, von einer gewissen an, gleich Null setzen. Um die Darstellung durch Decimalbrüche zu einer eindeutigen zu machen, mag noch festgesetzt sein, dass für einen endlichen Decimalbruch \emph{immer} diese Darstellung gewählt, also z.\,B. nicht 0,4999\dots\ für 0,5000\dots\ gesetzt werden soll.

Wir wollen nun annehmen, diese Decimalbrüche bilden eine abzählbare Menge; sie lassen sich also in eine zählbare Reihe anordnen, die wir so darstellen:
\Weq{}{$\Omega$}{\begin{aligned}
\omega_1 &= 0,\ \alpha_1^{(1)}\, \alpha_2^{(1)}\, \alpha_3^{(1)}\, \dots\\
\omega_2 &= 0,\ \alpha_1^{(2)}\, \alpha_2^{(2)}\, \alpha_3^{(2)}\, \dots\\
\omega_3 &= 0,\ \alpha_1^{(3)}\, \alpha_2^{(3)}\, \alpha_3^{(3)}\, \dots\\
&\quad\cdots\cdots\cdots\cdots\cdots
\end{aligned}}
worin die $\alpha_\mu^{(\nu)}$ Ziffern des dekadischen Systems bedeuten.

Es ist nun aber sehr leicht, einen Decimalbruch (oder auch beliebig viele) nachzuweisen, die in der Reihe $\Omega$ nicht enthalten sind. Wir brauchen nur
\[\eta = 0,\ \beta_1\ \beta_2\ \beta_3\ \dots\]
zu bilden, wobei die $\beta_\nu$ Ziffern des dekadischen Systems sind, die der einen Bedingung genügen\Sic{2x418}, dass $\beta_\nu$ für jedes $\nu$ von $\alpha_\nu^{(\nu)}$ verschieden
\NFolio{2}{751}ist. Diese Zahl $\eta$, die doch auch dem Intervalle $(0, 1)$ angehört, kann mit keiner Zahl der Reihe $\Omega$ übereinstimmen.

Man kann die Bildung von $\eta$ noch dadurch verallgemeinern, dass man die ersten $\beta$ bis zu einem beliebig weit entfernten willkürlich annimmt, und erst von da an das Gesetz: $\beta_\nu$ verschieden von $\alpha_\nu^{(\nu)}$, gelten lässt.

Da nun bewiesen ist, dass die reellen algebraischen Zahlen eine abzählbare Menge bilden, und dass es in jedem Intervalle Zahlen giebt, die einer gegebenen abzählbaren Menge nicht angehören, so folgt hieraus ganz unmittelbar:

\emph{Es giebt in jedem reellen Intervalle \Example{163}transcendente Zahlen.}

\WSec{2}{205}{Transcendenz der Zahl $e$.}{Transcendenz der Zahl e.}
Eine weit schwierigere Aufgabe ist es nun, von einer bestimmt vorgelegten Zahl zu entscheiden, ob sie algebraisch oder transcendent ist. Hier hat sich das Interesse hauptsächlich auf die beiden in der Analysis so häufig vorkommenden Zahlen $e$, d.\,h. die Basis des natürlichen Logarithmensystems, und die Ludolph'sche Zahl $\pi$, das Verhältniss des Kreisumfanges zum Durchmesser, concentrirt.

Für die Zahl $e$ ist die Frage von Hermite in einer berühmten Abhandlung entschieden, die für die späteren Untersuchungen über die Zahl $\pi$ die Grundlage geworden ist\footnote{Hermite, Sur la fonction exponentielle. Comptes rendus, T.\,LXXVII, 1873.}. Die Entscheidung für die Zahl $\pi$, die wegen ihrer Beziehung zu dem altberühmten Problem der Quadratur des Kreises ganz besonders interessant war, bot aber noch lange Zeit unüberwindliche Schwierigkeiten. Endlich ist von Lindemann der Nachweis geführt, dass auch $\pi$ zu den transcendenten Zahlen gehört. Der von Lindemann gegebene Beweis bot aber dem Verständniss zunächst noch grosse Schwierigkeiten, die durch spätere Untersuchungen von Weierstrass, Hilbert, Hurwitz und Gordan\footnote{Lindemann, Ueber die Zahl $\pi$. Mathem. Annalen, Bd.~20, 1882. Weierstrass, Zu Lindemann's Abhandlung „Ueber die Ludolph'sche Zahl“. Sitzungsbericht der Berliner Akademie, 3. December 1885. Die Arbeiten von Hilbert, Hurwitz und Gordan finden sich alle drei in Band 43 der Mathematischen Annalen (1893), die beiden ersten auch in den Göttinger Nachrichten von 1893.}
\NFolio{2}{752}allmählich so völlig beseitigt sind, dass sich der Beweis jetzt mit ganz elementaren Mitteln und auf die einfachste Weise führen lässt.

Wenn wir, wie schon früher, mit $\Pi(n)$ das Product
\[\Pi(n) = 1\cdot 2\cdot 3\dots n\]
bezeichnen, so wird, wenn $x$ eine beliebige Grösse ist,
\Weq{}{1}{\frac{x^n}{\Pi(n)}}
mit unendlich wachsendem $n$ sich der Grenze Null nähern, und zwar stärker, als die Glieder einer fallenden geometrischen Reihe.

Denn ist $k$ eine ganze Zahl, die grösser ist als der absolute Werth von $x$, so ist der absolute Werth von $x : h$ immer dann ein echter Bruch, wenn $h$ gleich oder grösser als $k$ ist. Folglich ist
\[\left|\frac{x^n}{\Pi(n)}\right| = \left|\frac{x^k}{\Pi(k)}\, \frac{x}{k+1}\, \frac{x}{k+2} \cdots \frac{x}{n}\right| < \left|\frac{x^k}{\Pi(k)}\right| \left|\frac{x}{k}\right|^{n-k}.\]

Hieraus folgt, dass die unendliche Reihe
\Weq{e-2-205-2}{2}{e^x = 1 + x + \frac{x^2}{\Pi(2)} + \frac{x^3}{\Pi(3)} + \cdots}
für alle Werthe von $x$ convergirt, und durch sie definiren wir die Exponentialfunction $e^x$, deren einfachste Eigenschaften wir hier aus der Analysis voraussetzen. Insbesondere gilt für zwei beliebige Werthe $x, y$ die Relation
\[e^{x+y} = e^x e^y,\]
aus der dann folgt, dass $e^n$ für ein ganzes positives $n$ die $n^{\text{te}}$ Potenz der Zahl
\Weq{}{3}{e = 2 + \frac{1}{\Pi(2)} + \frac{1}{\Pi(3)} + \frac{1}{\Pi(4)} + \cdots = 2{,}718281828459\cdots}
ist.

Wenn nun $r$ irgend eine ganze positive Zahl bedeutet, so können wir die Formel \Go{\Here-e-2-205-2}{(2)} so darstellen:
\Weq{e-2-205-4}{4}{\Pi(r)\, e^x = \Pi(r) + \frac{\Pi(r)}{\Pi(1)} x + \frac{\Pi(r)}{\Pi(2)} x^2 + \cdots + x^r + x^r\, U_r,}
\NFolio{2}{753}worin
\Weq{}{5}{U_r = \frac{x}{r+1}+\frac{x^2}{(r+1)(r+2)}+\frac{x^3}{(r+1)(r+2)(r+3)}+\cdots,}
und diese Formel gilt auch für $r=0$, wenn man $\Pi(0)=1$ annimmt.

Bezeichnen wir den absoluten Werth von $x$ mit $\xi$, so ist nach dem in der Einleitung bewiesenen Satze, dass der absolute Werth einer Summe niemals grösser ist als die Summe der absoluten Werthe ihrer Theile, der absolute Werth von $U_r$ gewiss nicht grösser als
\[\frac{\xi}{r+1}+\frac{\xi^2}{(r+1)(r+2)}+\frac{\xi^3}{(r+1)(r+2)(r+3)}+\cdots,\]
also kleiner als
\[1+\frac{\xi}{1}+\frac{\xi^2}{1\cdot 2}+\frac{\xi^3}{1\cdot 2\cdot 3}+\cdots=e^{\xi}.\]

Wenn wir daher
\[U_r = q_r\,e^{\xi}\]
setzen, so ist $q_r$ eine Function von $x$, von der wir nur so viel feststellen, dass ihr absoluter Werth kleiner als 1 ist.

Hiernach stellen wir die Formel \Go{\Here-e-2-205-4}{(4)} für $r=0,1,\ldots,n$ auf, und schreiben die Glieder, in umgekehrter Reihenfolge geordnet, übersichtlich so:
\Weq{e-2-205-6}{6}{\begin{aligned}
\Pi(n)\,e^x &= q_n\,x^n e^{\xi} + x^n + n\,x^{n-1} + n(n-1)x^{n-2}+\cdots\\
&\qquad{}+\Pi(n)\\[4pt]
\Pi(n-1)\,e^x &= q_{n-1}\,x^{n-1}e^{\xi}+x^{n-1}+(n-1)x^{n-2}\\
&\qquad{}+(n-1)(n-2)x^{n-3}+\cdots\\[4pt]
&\hphantom{\Pi(n)\,e^x{}}\;\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\[4pt]
e^x &= q_0\,e^{\xi}+1.
\end{aligned}}

Nun nehmen wir eine beliebige ganze Function $n^{\text{ten}}$ Grades von $x$ an:
\Weq{}{7}{f(x) = c_n x^n + c_{n-1}x^{n-1} + c_{n-2}x^{n-2}+\cdots+c_0,}
und ihre Derivirten
\Weq{}{8}{\begin{aligned}
f'(x) &= n\,c_n x^{n-1} + (n-1)c_{n-1}x^{n-2}+\cdots\\[4pt]
f''(x) &= n(n-1)c_n x^{n-2}+(n-1)(n-2)c_{n-1}x^{n-3}+\cdots\\[4pt]
&\hphantom{f''(x){}}\;\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\[4pt]
f^{(n)}(x) &= \Pi(n)\,c_n,
\end{aligned}}
und setzen noch zur Abkürzung
\Weq{}{9}{F(x) = f(x)+f'(x)+f''(x)+\cdots+f^{(n)}(x).}

\NFolio{2}{754}Es ist dann $F(x)$ eine ganze Function von $x$ vom Grade $n$. Setzen wir endlich noch
\Weq{e-2-205-10}{10}{Q(x) = c_n q_n x^n + c_{n-1}q_{n-1}x^{n-1}+\cdots+c_0 q_0,}
\Weq{}{11}{\Tight P = c_n\Pi(n)+c_{n-1}\Pi(n-1)+\cdots+c_0,}
so ist $Q(x)$ von $x$ abhängig, wenn auch nicht rational durch $x$ ausdrückbar; $P$ aber ist von $x$ unabhängig.

Wenn wir nun die Gleichungen \Go{\Here-e-2-205-6}{(6)} der Reihe nach mit $c_n, c_{n-1},\ldots, c_0$ multipliciren und addiren, so folgt
\Weq{e-2-205-12}{12}{e^x P = F(x) + e^{\xi}Q(x).}

Diese Formel ist nun der Ausgangspunkt der weiteren Schlüsse.

Nehmen wir an, es sei $e$ eine algebraische Zahl, so muss eine Gleichung, deren Grad $m$ sei, bestehen:
\Weq{e-2-205-13}{13}{C_0 + C_1 e + C_2 e^2 + \cdots + C_m e^m = 0,}
deren Coëfficienten $C_0, C_1, \ldots, C_m$ \emph{ganze rationale Zahlen} sind, von denen $C_0$ und $C_m$ von Null verschieden sind. Es handelt sich darum, die Unmöglichkeit dieser Annahme darzuthun.

Zu diesem Zwecke setzen wir in der Gleichung \Go{\Here-e-2-205-12}{(12)} für $x$ der Reihe nach die ganzen Zahlen $0,1,2,\ldots,m$, so dass $\xi$ mit $x$ identisch wird, multipliciren mit $C_0, C_1, \ldots, C_m$ und addiren. Dann ergiebt sich nach \Go{\Here-e-2-205-13}{(13)}, da $P$ von $x$ unabhängig ist:
\Weq{e-2-205-14}{14}{0 = C_0 F(0) + C_1 F(1) + \cdots + C_m F(m) + C_0 Q(0) + C_1 e\,Q(1) + \cdots + C_m e^m Q(m),}
und nun soll aus einer passenden Annahme über die noch willkürliche Function $f(x)$ nachgewiesen werden, dass die Gleichung \Go{\Here-e-2-205-14}{(14)} unmöglich ist.

Wir wählen eine Primzahl $p$, die grösser ist als $m$\,\footnote{Dass es immer eine Primzahl $p$ giebt, die grösser ist, als eine beliebige Zahl $\mu$, ist schon bei Euklid bewiesen (Elemente, Buch IX, Nr.~XX, Bd.~2 der Heiberg'schen Ausgabe). Der Beweis ist einfach der, dass die ganze Zahl $\Pi(\mu)+1$, die offenbar grösser als $\mu$ ist, durch keine Primzahl theilbar ist, die nicht grösser als $\mu$ ist, weil diese Zahl bei der Theilung durch jede der Zahlen $2,3,\ldots,\mu$ den Rest 1 ergiebt. Es ist also unmöglich, dass keine Primzahl über $\mu$ liegt.}, und setzen
\Weq{e-2-205-15}{15}{f(x) = \frac{x^{p-1}(1-x)^p(2-x)^p\ldots(m-x)^p}{\Pi(p-1)},}
\NFolio{2}{755}so dass der Grad $n$ von $f(x)$ gleich $(m+1)p-1$ ist, und wir beweisen nun zweierlei:

1) $C_0 F(0) + C_1 F(1) + \cdots + C_m F(m)$ ist eine von Null verschiedene ganze Zahl, also, vom Zeichen abgesehen, mindestens gleich 1,

2) $C_0 Q(0) + C_1 e\,Q(1) + \cdots + C_m e^m Q(m)$ ist kleiner als 1,
beides unter der Voraussetzung, dass über $p$ passend verfügt wird. Ist dies beides bewiesen, so erkennt man die Unmöglichkeit der Gleichung \Go{\Here-e-2-205-14}{(14)} und also die der Gleichung \Go{\Here-e-2-205-13}{(13)}, aus der \Go{\Here-e-2-205-14}{(14)} gefolgert war.

Ordnen wir den Zähler von $f(x)$ nach Potenzen von $x$, so ergiebt sich ein Ausdruck der Form:
\Weq{e-2-205-16}{16}{f(x) = \frac{A_{p-1}x^{p-1}+A_p x^p + A_{p+1}x^{p+1}+\cdots}{\Pi(p-1)},}
worin $A_{p-1}, A_p, A_{p+1}, \ldots$ ganze Zahlen sind, und $A_{p-1}=[\Pi(m)]^p$, also gewiss nicht durch $p$ theilbar. Es ist daher, wenn man \Go{\Here-e-2-205-16}{(16)} mit der Taylor'schen Entwickelung
\[f(x) = f(0) + xf'(0) + \frac{x^2}{\Pi(2)}f''(0)+\cdots\]
vergleicht,
\[f(0)=f'(0)=f''(0)=\cdots=f^{(p-2)}(0)=0,\]
\[\Tight f^{(p-1)}(0)=A_{p-1},\quad f^{(p)}(0)=pA_p,\quad f^{(p+1)}(0)=p(p+1)A_{p+1}\cdots,\]
also
\[F(0) = A_{p-1}+pA_{p+1}+p(p+1)A_{p+1}+\cdots,
\Sic{2x419}\]
eine durch $p$ \emph{nicht theilbare ganze Zahl}. Ordnen wir aber $f(x)$ nach Potenzen von $x-1$, so folgt:
\[f(x) = \frac{B_p(x-1)^p+B_{p+1}(x-1)^{p+1}+\cdots}{\Pi(p-1)},\]
worin die $B_p, B_{p+1}, \ldots$ wieder ganze Zahlen sind. Daraus folgt, wie oben, durch Vergleichung mit
\[f(x) = f(1) + (x-1)f'(1) + \frac{(x-1)^2}{\Pi(2)}f''(1)+\cdots\]
\[\Tight F(1) = pB_p + p(p+1)B_{p+1}+\cdots,\]
folglich ist $F(1)$ eine \emph{durch $p$ theilbare ganze Zahl}, und genau auf demselben Wege ergiebt sich, dass $F(2), F(3), \ldots, F(m)$ durch $p$ theilbare ganze Zahlen sind. Da man nun auch $p$ so gross wählen kann, dass $C_0$ nicht durch $p$ theilbar ist, so folgt
\NFolio{2}{756}dass $C_0 F(0) + C_1 F(1) + \cdots + C_m F(m)$ eine nicht durch $p$ theilbare, also auch nicht verschwindende ganze Zahl ist, und damit ist 1) bewiesen.

Wenn wir nun noch nachweisen können, dass $Q(x)$ für jedes positive $x$ durch Vergrösserung von $p$ beliebig klein gemacht werden kann, so folgt, dass bei hinlänglich grossem $p$ der Ausdruck 2) gewiss kleiner als 1 ist, und unser Beweis ist vollendet.

Gehen wir aber zu dem Ausdrucke \Go{\Here-e-2-205-10}{(10)} für $Q(x)$ zurück und bezeichnen mit $\gamma_n,\Br  \gamma_{n-1},\Br  \ldots,\Br  \gamma_0$ die absoluten Werthe der Coëfficienten $c_n, c_{n-1}, \ldots, c_0$ von $f(x)$, so sehen wir, da die $q_n, q_{n-1}, \ldots$ dem absoluten Werthe nach kleiner als 1 sind, dass für jedes positive $x$ der absolute Werth von $Q(x)$ kleiner ist als
\Weq{}{17}{\psi(x) = \gamma_n x^n + \gamma_{n-1}x^{n-1}+\cdots+\gamma_0.}

Die Coëfficienten $c_n, c_{n-1}, \ldots, c_0$ der Function $f(x)$ in \Go{\Here-e-2-205-15}{(15)} unterscheiden sich aber von den $\gamma_n,\Br  \gamma_{n-1},\Br  \ldots,\Br  \gamma_0$ nur durch das Vorzeichen. Ersetzen wir daher $x$ durch $-x$, bilden also die Function
\[f(-x) = \frac{x^{p-1}(1+x)^p(2+x)^p\ldots(m+x)^p}{\Pi(p-1)},\]
so hat diese Function dieselben Coëfficienten, wie $f(x)$, aber alle mit positiven Vorzeichen. Sie ist also keine andere, als die Function $\psi(x)$.

Setzen wir also noch
\[X = x(1+x)(2+x)\ldots(m+x),\]
so wird
\Weq{}{18}{\psi(x) = \frac{X}{x}\cdot\frac{X^{p-1}}{\Pi(p-1)},}
und dies nähert sich, wie am Anfange dieses Paragraphen nachgewiesen ist, mit unendlich wachsendem $p$ der Grenze \emph{Null}.

\emph{Es ist also $e$ eine transcendente Zahl.}

\WSec{2}{206}{Transcendenz der Zahl $\pi$.}{Transcendenz der Zahl π.}
Mit denselben Hülfsmitteln lässt sich nun auch die Transcendenz der Zahl $\pi$ beweisen. Als Definition dieser Zahl dient uns dabei, dass es die kleinste positive Zahl ist, die der Gleichung
\Weq{e-2-206-1}{1}{e^{i\pi} = -1}
genügt, wenn $e^x$ durch die Formel \Go{\Here-e-2-205-2}{\S.\,205, (2)} definirt wird.

\NFolio{2}{757}Nehmen wir also an, es sei $\pi$ und folglich auch $i\pi$ eine algebraische Zahl, so ist $i\pi$ eine der Wurzeln einer irreduciblen rationalen Gleichung $\chi(x)=0$, deren Coëfficienten ganze rationale Zahlen sind.

Bezeichnen wir die sämmtlichen Wurzeln dieser algebraischen Gleichung mit $\beta_1,\beta_2,\ldots,\beta_\nu$, und bezeichnen den Coëfficienten von $x^\nu$ in $\chi$ mit $a$, so ist
\Weq{}{2}{\chi(x) = a(x-\beta_1)(x-\beta_2)\ldots(x-\beta_\nu),}
und die Producte $a\beta_1,a\beta_2,\ldots,a\beta_\nu$ sind \emph{ganze} algebraische Zahlen, ihre ganzen symmetrischen Functionen also \emph{ganze rationale Zahlen} (\Go{\Here-s-2-133}{\S.\,133}).

Da nun die Zahl $i\pi$ unter den $\beta$ vorkommen soll, so ist nach \Go{\Here-e-2-206-1}{(1)}:
\[(1+e^{\beta_1})(1+e^{\beta_2})\ldots(1+e^{\beta_\nu}) = 0,\]
und wenn wir die Multiplication ausführen, so ergiebt sich eine Gleichung:
\[1 + \sum e^{\beta_i} + \sum e^{\beta_i+\beta_h} + \sum e^{\beta_i+\beta_h+\beta_k} + \cdots = 0.\]

Unter den Exponenten in dieser Summe kann mehrmals die Zahl Null vorkommen; wir wollen annehmen $(C-1)$mal, so dass $C$ eine positive ganze Zahl, mindestens $=1$, ist. Die übrigen Exponenten $\beta_i,\Br \beta_i+\beta_h,\Br \beta_i+\beta_h+\beta_k,\Br \ldots$, die zum Theil auch unter einander gleich sein können, wollen wir mit $\alpha_1,\alpha_2,\ldots,\alpha_\mu$ bezeichnen, so dass die Gleichung besteht:
\Weq{e-2-206-3}{3}{C + e^{\alpha_1} + e^{\alpha_2} + \cdots + e^{\alpha_\mu} = 0.}

Hierin sind nun die $\alpha_1,\alpha_2,\ldots,\alpha_\mu$ algebraische Zahlen, die, mit der ganzen rationalen Zahl $a$ multiplicirt, in ganze algebraische Zahlen übergehen.

Die symmetrischen Functionen der sämmtlichen Summen $\beta_i,\Br \beta_i+\beta_h,\Br \beta_i+\beta_h+\beta_k,\Br \ldots$ sind aber zugleich symmetrische Functionen der $\beta_1,\ldots,\beta_\nu$, und folglich rationale Zahlen. Diese Summen sind folglich auch die Wurzeln einer rationalen Gleichung, und da man die Wurzel $0$, so oft sie vorhanden ist, absondern kann, so sind auch die $\alpha_1,\alpha_2,\ldots,\alpha_\mu$ die Wurzeln einer rationalen Gleichung; die symmetrischen Grundfunctionen der $a\alpha_1,\Br a\alpha_2,\Br \ldots,\Br a\alpha_\mu$ sind \emph{ganze rationale Zahlen}.

Die absoluten Werthe der Zahlen
\[\alpha_1,\alpha_2,\ldots,\alpha_\mu\]
sollen jetzt mit
\[a_1,a_2,\ldots,a_\mu\]
bezeichnet werden.

\NFolio{2}{758}Wenn wir nun in der Gleichung \Go{\Here-e-2-205-12}{(12) des vorigen Paragraphen} $x=0,\Br \alpha_1,\Br \alpha_2,\Br \ldots,\Br \alpha_\mu$ setzen und die Gleichung \Go{\Here-e-2-206-3}{(3)} anwenden, so ergiebt sich:
\Weq{e-2-206-4}{4}{0 = CF(0) + F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu) + CQ(0) + e^{a_1}Q(\alpha_1) + e^{a_2}Q(\alpha_2) + \cdots + e^{a_\mu}Q(\alpha_\mu),\Sic{2x420}}
und wir haben die Unmöglichkeit einer solchen Gleichung bei einer geeigneten Wahl von $f(x)$ darzuthun.

Es sei wieder $p$ eine zu unbegrenztem Wachsen bestimmte Primzahl, und
\Weq{}{5}{f(x) = \dfrac{a^{\mu p+p-1}x^{p-1}(x-\alpha_1)^p(x-\alpha_2)^p\ldots(x-\alpha_\mu)^p}{\Pi(p-1)},}
so dass $f(x)$ eine Function mit rationalen Coëfficienten ist.

Wir bilden nun, wie \Go{\Here-s-2-205}{im vorigen Paragraphen}, durch Ordnen nach Potenzen von $x$:
\[f(x) = \dfrac{A_{p-1}x^{p-1} + A_px^p + A_{p+1}x^{p+1}\ldots}{\Pi(p-1)},\]
worin die $A_{p-1},A_p,\ldots$ ganze rationale Zahlen sind, und
\[A_{p-1} = (-1)^\mu a^{\mu p+p-1}\alpha_1^p\alpha_2^p\ldots\alpha_\mu^p.\]

Wenn wir also $p$ grösser als jede der ganzen Zahlen
\[a, a^\mu\alpha_1\alpha_2\ldots\alpha_\mu\]
annehmen, so ist $A_{p-1}$ durch $p$ nicht theilbar, und es wird
\[F(0) = A_{p-1} + pA_p + p(p+1)A_{p+1} + \cdots,\]
d.\,h. eine durch $p$ nicht theilbare ganze Zahl. Ebenso ist, wenn $p$ gross genug genommen wird, $C$ durch $p$ nicht theilbar.

Andererseits ordnen wir den Zähler von $f(x)$ nach Potenzen von $a(x-\alpha_1)$ und erhalten
\[f(x) = \dfrac{B_pa^p(x-\alpha_1)^p + B_{p+1}a^{p+1}(x-\alpha_1)^{p+1} + \cdots}{\Pi(p-1)},\]
worin die $B_p,B_{p+1},\ldots$ zwar nicht mehr rationale, wohl aber \emph{ganze algebraische Zahlen} sind, da der Zähler von $f(x)$ eine ganzzahlige Function von $ax,a\alpha_1,\ldots,a\alpha_\mu$ ist.

Hieraus folgt nun, wie im vorigen Paragraphen:
\[F(\alpha_1) = pB_pa^p + p(p+1)B_{p+1}a^{p+1} + \cdots\]

Bildet man auf die gleiche Weise $F(\alpha_2),\ldots,F(\alpha_\mu)$, und beachtet, dass die Summe $B_p(\alpha_1)+B_p(\alpha_2)+\cdots+B_p(\alpha_\mu)$ eine ganze rationale Zahl ist, so folgt, dass
\[F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu)\]
\NFolio{2}{759}eine durch $p$ theilbare ganze rationale Zahl ist. Daraus ergiebt sich endlich, dass
\[CF(0) + F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu)\]
eine nicht durch $p$ theilbare, also auch nicht verschwindende, ganze rationale Zahl ist, die daher, vom Vorzeichen abgesehen, mindestens $=1$ ist.

Können wir nun endlich noch beweisen, dass auch bei der jetzigen Annahme über $f$ die Function $Q(x)$ für jedes endliche $x$ bei hinlänglicher Vergrösserung von $p$ beliebig klein gemacht werden kann, so ergiebt sich, genau wie oben, die Unmöglichkeit der Gleichung \Go{\Here-e-2-206-4}{(4)}.

Dies lässt sich aber folgendermaassen einsehen: Wir betrachten statt der Function
\Weq{}{6}{f(x) = c_nx^n + c_{n-1}x^{n-1} + \cdots + c_0}
die Function
\[\begin{aligned}
\psi(x) &= \dfrac{a^{\mu p+p-1}x^{p-1}(x+a_1)^p(x+a_2)^p\ldots(x+a_\mu)^p}{\Pi(p-1)} \\
&= \gamma_nx^n + \gamma_{n-1}x^{n-1} + \cdots + \gamma_0,
\end{aligned}\]
die nun lauter positive (aber nicht nothwendig rationale) Coëfficienten hat. Die Coëfficienten $c_n,c_{n-1}\ldots$ sind durch Multiplication und Addition aus den Zahlen $a,\Br -\alpha_1,\Br -\alpha_2,\Br \ldots,\Br -\alpha_\mu$ gebildet, und die entsprechenden Coëfficienten $\gamma_n,\gamma_{n-1}\ldots$ erhält man daraus, wenn man die $-\alpha_1,\Br -\alpha_2,\Br \ldots,\Br -\alpha_\mu$ durch ihre absoluten Werthe $a_1,a_2,\ldots,a_\mu$ ersetzt, woraus nach dem schon oben erwähnten Satze der Einleitung folgt, dass die Coëfficienten $\gamma_n,\gamma_{n-1},\ldots$ gewiss nicht kleiner sind, als die absoluten Werthe der entsprechenden $c_n,c_{n-1}\ldots$

Nun ist für jedes endliche $x$, dessen absoluter Werth $\xi$ ist, der absolute Werth von $Q(x)$ nach \Go{\Here-e-2-205-10}{\S.\,205, (10)} kleiner, oder wenigstens nicht grösser als
\[\gamma_n\xi^n + \gamma_{n-1}\xi^{n-1} + \cdots + \gamma_0 = \psi(\xi),\]
und dass $\psi(\xi)$ unter jede Grenze heruntersinkt, wenn $p$ gross genug wird, schliesst man aus der Darstellung:
\[\psi(x) = \dfrac{X}{ax}\dfrac{X^{p-1}}{\Pi(p-1)},\]
wenn
\[X = a^{\mu+1}x(x+a_1)(x+a_2)\ldots(x+a_\mu)\]
gesetzt ist.

\NFolio{2}{760}Damit ist bewiesen:

\emph{Die Zahl $\pi$ ist eine transcendente Zahl. Die „Quadratur des Kreises“ kann nicht durch geometrische Construction, bei der nur algebraische Curven und Flächen angewandt werden, gelöst werden.}

\WSec{2}{207}{Der allgemeine Satz von Lindemann über die Exponentialfunction.}{Der allgemeine Satz von Lindemann über die Exponentialfunction.}
Die Transcendenz der Zahlen $e$ und $\pi$, die hierdurch bewiesen ist, ist als specieller Fall in einem sehr allgemeinen Theoreme über die Exponentialfunction enthalten, das Lindemann in der oben erwähnten Abhandlung angekündigt hat, von dem ein ausgeführter Beweis in der citirten Abhandlung von Weierstrass enthalten ist. Wir wollen diesen Satz hier zum Schluss noch beweisen mit Anwendung derselben Hülfsmittel, die wir für die beiden speciellen Fälle benutzt haben. Der Satz lautet so:

I. \emph{Es besteht keine Gleichung von der Form} \Weq{e-2-207-1}{1}{C_1e^{z_1} + C_2e^{z_2} + \cdots + C_me^{z_m} = 0,} \emph{in der die Coëfficienten $C_1,C_2,\ldots,C_m$ algebraische Zahlen und die Exponenten $z_1,z_2,\ldots,z_m$ von einander verschiedene algebraische Zahlen sind, es sei denn, dass alle Coëfficienten $C_1,C_2,\ldots,C_m$ gleich Null sind.}

Um ihn zu beweisen, leiten wir zunächst einen Hülfssatz ab:

Es seien
\[\alpha_1,\alpha_2,\ldots,\alpha_r\]
beliebige reelle oder imaginäre, jedoch \emph{von einander verschiedene} Grössen, und
\[A_1,A_2,\ldots,A_r\]
ebenfalls beliebige Grössen, die \emph{nicht alle verschwinden}.

Dasselbe soll von den zwei Grössenreihen
\[\begin{gathered}
\beta_1,\beta_2,\ldots,\beta_s \\
B_1,B_2,\ldots,B_s
\end{gathered}\]
gelten. Wir bezeichnen mit
\[\gamma_1,\gamma_2,\ldots,\gamma_t\]
\NFolio{2}{761}die \emph{von einander verschiedenen} unter den $rs$ Summen
$\alpha_i+\beta_k$, und setzen
\Weq{e-2-207-2}{2}{\begin{aligned} A &= A_1e^{\alpha_1}+A_2e^{\alpha_2}+\cdots+A_re^{\alpha_r}\\ B &= B_1e^{\beta_1}+B_2e^{\beta_2}+\cdots+B_se^{\beta_s}, \end{aligned}}
\Weq{}{3}{\Tight AB = C_1e^{\gamma_1}+C_2e^{\gamma_2}+\cdots+C_te^{\gamma_r}.\Sic{2x421}}

Der zu beweisende Hülfssatz lautet dann:

1. \emph{Die Coëfficienten $C_1, C_2, \ldots, C_t$ können nicht alle verschwinden.}

Beim Beweise dieses Satzes können wir offenbar annehmen, dass von den Coëfficienten $A_1,\Br  A_2,\Br  \ldots,\Br  A_r,\Br  B_1,\Br  B_2,\Br  \ldots,\Br  B_s$ \emph{keiner} verschwindet (da wir die etwa verschwindenden einfach weglassen können).

Des kürzeren Ausdrucks wegen nennen wir für den Augenblick, wenn $a, b$ zwei verschiedene complexe Zahlen sind, $a$ kleiner als $b$, $(a<b)$, wenn der reelle Theil von $a$ kleiner ist als der reelle Theil von $b$, oder wenn die reellen Theile gleich und der imaginäre Theil von $a$ kleiner ist, als der imaginäre Theil von $b$.

Ist dann in diesem Sinne $a<b$, $b<c$, so ist auch $a<c$, und ist $a<b$, $c<d$, so ist $a+c<b+d$.

Unter jeder endlichen Reihe von einander verschiedener complexer Zahlen giebt es dann eine bestimmte kleinste, und wenn also $\alpha_1$ die kleinste unter den Zahlen $\alpha$, $\beta_1$ die kleinste unter den Zahlen $\beta$ ist, so ist $\alpha_1+\beta_1$ die kleinste unter den Zahlen $\gamma$, und diese Summe ist keiner der anderen Summen $\alpha_i+\beta_k$ gleich. Es ist also $C_1=A_1B_1$ und $C_1$ von Null verschieden, w.\,z.\,b.\,w.

Dieser Satz lässt sich nun durch vollständige Induction sofort verallgemeinern.

2. \emph{Sind}
\[\begin{aligned}
A' &= A_1'e^{\alpha_1'}+A_2'e^{\alpha_2'}+\cdots\\
A'' &= A_1''e^{\alpha_1''}+A_2''e^{\alpha_2''}+\cdots\\
A''' &= A_1'''e^{\alpha_1'''}+A_2'''e^{\alpha_2'''}+\cdots\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}\]
\emph{Summen von der Form \Go{\Here-e-2-207-2}{(2)} in beliebiger Anzahl, und $\gamma_1,\gamma_2,\ldots$ die von einander verschiedenen unter den Summen $\alpha_h'+\alpha_i''+\alpha_k'''+\cdots$, so sind in dem Producte}
\Weq{}{4}{A'A''A'''\cdots = C_1e^{\gamma_1}+C_2e^{\gamma_2}+\cdots}
\emph{nicht alle Coëfficienten $C_1, C_2, \ldots$ gleich Null.}

\NFolio{2}{762}Dieser Hülfssatz gestattet uns zunächst, beim Beweise des Theorems \Go{\Here-e-2-207-1}{(1)}\Sic{2x422} die vereinfachende Voraussetzung zu machen, die Coëfficienten $C_1, C_2, \ldots, C_m$ seien ganze rationale Zahlen.

Angenommen nämlich, es bestehe eine Gleichung
\Weq{e-2-207-5}{5}{X_1e^{x_1}+X_2e^{x_2}+\cdots = 0}
mit algebraischen Coëfficienten $X_1, X_2, \ldots$ und von einander verschiedenen Exponenten $x_1, x_2, \ldots$, so können wir immer annehmen, die $X_1, X_2, \ldots$ gehören einem und demselben algebraischen Körper $\Omega$ an.

Wir bezeichnen mit $u_1, u_2, \ldots$ Variable und bilden die Norm der Linearform $X_1u_1+X_2u_2+\cdots$
\Weq{e-2-207-6}{6}{N(X_1u_1+X_2u_2+\cdots) = \Phi(u_1,u_2,\ldots),}
die eine ganze homogene Function der Variablen $u$ mit \emph{rationalen Coëfficienten ist}, deren Grad gleich dem Grade des Körpers $\Omega$ ist. Setzen wir in \Go{\Here-e-2-207-6}{(6)}
\[u_1 = e^{x_1},\ u_2 = e^{x_2},\ \ldots,\]
so geht jedes Product von Variablen $u$ in eine Grösse von der Form $e^z$ über, worin $z$ eine Summe von Zahlen $x$ ist, und $\Phi(u_1,u_2,\ldots)$ wird ein Ausdruck von der Form $C_1e^{z_1}+C_2e^{z_2}+\cdots$, dessen Coëfficienten rationale Zahlen sind, die, wenn die $X_1, X_2, \ldots$ nicht alle verschwinden, nach 2. auch dann nicht alle Null sein können, wenn die unter einander gleichen unter den Gliedern der Function $\Phi(e^{x_1},e^{x_2},\ldots)$ in ein einziges Glied $Ce^z$ zusammengefasst werden. Wenn nun aber die Gleichung \Go{\Here-e-2-207-5}{(5)} besteht, so ist auch $\Phi(e^{x_1},e^{x_2},\ldots)=0$, und folglich
\[C_1e^{z_1}+C_2e^{z_2}+\cdots = 0.\]

Sind unter den $C_1, C_2, \ldots$ gebrochene Zahlen, so können wir sie durch Multiplication der ganzen Gleichung mit dem Hauptnenner in ganze Zahlen verwandeln.

3. \emph{Es braucht also jetzt nur noch bewiesen zu werden, dass die Gleichung \Go{\Here-e-2-207-1}{(1)} für kein System ganzer rationaler Zahlen $C_1, C_2, \ldots, C_m$, die nicht alle verschwinden, bestehen kann.}

Demnach nehmen wir jetzt an, es bestehe eine Gleichung
\Weq{e-2-207-7}{7}{A_1e^{x_1}+A_2e^{x_2}+\cdots = 0,}
deren Coëfficienten $A_1, A_2, \ldots$ \emph{ganze rationale Zahlen} sind,
\NFolio{2}{763}die nicht alle $=0$ sind, worin die Exponenten $x_1, x_2, \ldots$ von einander verschiedene algebraische Zahlen sind. Wir bezeichnen mit $\Omega$ einen \emph{Normalkörper}, dem alle diese Zahlen $x_1, x_2, \ldots$ angehören, und mit $\Theta$ eine primitive Zahl dieses Körpers, ferner mit
\[\sigma' = (\Theta,\Theta'),\ \sigma'' = (\Theta,\Theta''),\ \ldots\]
die Substitutionen des Körpers $\Omega$. Wenn durch eine dieser Substitutionen, $\sigma'$, die Zahlen $x_1, x_2, \ldots$ in $x_1', x_2', \ldots$ übergehen, so müssen auch diese von einander verschieden sein.

Es sei jetzt $u$ eine Variable und
\Weq{}{8}{U = A_1e^{ux_1}+A_2e^{ux_2}+\cdots}

Hierin machen wir die sämmtlichen Substitutionen $\sigma', \sigma'', \ldots$ und bezeichnen die so entstehenden Functionen mit $U', U'', \ldots$ Das Product aller dieser Functionen können wir, obwohl es sich nicht bloss um algebraische Zahlen handelt, die \emph{Norm} von $U$ nennen. Dieses Product hat die Form
\Weq{e-2-207-9}{9}{N(U) = C_1e^{uz_1}+C_2e^{uz_2}+\cdots,}
worin die $C_1, C_2, \ldots$ gleichfalls ganze rationale Zahlen sind. Die $z_1, z_2, \ldots$ sind Zahlen des Körpers $\Omega$, die wir, wenn wir die Glieder mit gleichen Exponenten in ein einziges Glied zusammenfassen, als \emph{von einander verschieden} voraussetzen dürfen. Zugleich ist wegen \Go{\Here-e-2-207-7}{(7)}
\Weq{}{10}{C_1e^{z_1}+C_2e^{z_2}+\cdots = 0.}

Der Ausdruck auf der rechten Seite von \Go{\Here-e-2-207-9}{(9)} hat aber noch, wie seine Entstehung als Norm zeigt, die Eigenschaft, ungeändert zu bleiben, wenn irgend eine der Substitutionen $\sigma', \sigma'', \ldots$ gemacht wird. Entwickelt man aber \Go{\Here-e-2-207-9}{(9)} nach Potenzen von $u$, so muss diese Unveränderlichkeit von jedem Gliede dieser Reihenentwickelung gelten, also wenn $h$ ein beliebiger ganzer positiver Exponent ist, für
\[C_1z_1^h+C_2z_2^h+\cdots;\]
diese Summe ist aber eine Zahl des Körpers $\Omega$, und daher eine \emph{rationale Zahl}. Dies können wir dahin zusammenfassen:

Bedeutet $g(z)$ irgend eine ganze Function von $z$ mit rationalen Coëfficienten, so ist
\[C_1g(z_1)+C_2g(z_2)+\cdots\]
eine \emph{rationale Zahl}.

\NFolio{2}{764}4. \emph{Der Beweis des Theorems I. ist hierdurch auf den Beweis des folgenden speciellen Falles zurückgeführt: Besteht eine Gleichung}
\Weq{e-2-207-11}{11}{C_1e^{z_1}+C_2e^{z_2}+\cdots+C_me^{z_m} = 0,}
\emph{in der die $z_1, z_2, \ldots, z_m$ von einander verschiedene algebraische Zahlen sind, in der $C_1, C_2, \ldots, C_m$ und die Verbindungen}
\Weq{e-2-207-12}{12}{C_1g(z_1)+C_2g(z_2)+\cdots+C_mg(z_m)}
\emph{rationale Zahlen sind, wenn $g(z)$ irgend eine ganze Function mit rationalen Coëfficienten ist, so müssen die $C_1, C_2, \ldots, C_m$ alle verschwinden.}

Um diesen Satz zu beweisen, bestimmen wir zunächst eine positive ganze rationale Zahl $c$ so, dass
\Weq{e-2-207-13}{13}{x_1 = cz_1,\ x_2 = cz_2,\ \ldots,\ x_m = cz_m}
ganze algebraische Zahlen werden (\Go{\Here-s-2-133}{\S.\,133}, 5.). Wir nehmen die Coëfficienten $C_1, C_2, \ldots, C_m$ als \emph{ganze} rationale Zahlen an, und bilden eine ganze Function
\Weq{}{14}{\varphi(x) = ax^r+a_1x^{r-1}+\cdots+a_r}
mit ganzen rationalen Zahlencoëfficienten, die folgende Eigenschaften hat:

1) Die Zahlen $x_1, x_2, \ldots, x_m$ kommen unter den Wurzeln von $\varphi(x)=0$ vor.

2) Die Summe
\[C_1\varphi'(x_1)+C_2\varphi'(x_2)+\cdots+C_m\varphi'(x_m) = k,\]
die nach den Voraussetzungen \Go{\Here-e-2-207-12}{(12)}, \Go{\Here-e-2-207-13}{(13)} eine ganze rationale Zahl ist, ist von Null verschieden.

Um einzusehen, dass eine solche Function $\varphi(x)$ immer existirt, nehme man zunächst eine Function $\chi(x)$, die nur der Bedingung 1) genügt, und der zweiten, dass keine der Zahlen $x_1, x_2, \ldots, x_m$ eine Doppelwurzel von $\chi(x)$ ist, eine solche Function existirt offenbar [man kann z.\,B., um eine Function $\chi$ zu bilden, die Norm des Productes $(x-x_1)(x-x_2)\cdots(x-x_m)$ von gemeinsamen Theilern mit ihren Derivirten befreien]. Setzt man dann
\[\varphi(x) = x^h\chi(x),\ \varphi'(x_1) = x_1^h\chi'(x_1),\ \varphi'(x_2) = x_2^h\chi'(x_2)\ldots,\]
\NFolio{2}{765}so kann die Summe
\[C_1\,\varphi'(x_1)+\cdots+C_m\,\varphi'(x_m) = C_1\,\chi'(x_1)\,x_1^h+\cdots+C_m\,\chi'(x_m)\,x_m^h\]
gewiss nicht für jeden Exponenten $h$ verschwinden, da sonst gegen die Voraussetzung $C_1\,\chi'(x_1)\ldots\Br  C_m\,\chi'(x_m)$ alle gleich Null sein müssten.

Nachdem so die Existenz einer Function $\varphi(x)$, wie sie verlangt war, festgestellt ist, wenden wir die Formel \Go{\Here-e-2-205-12}{\S.\,205, (12)} an:
\[e^x\,P(x) = F(x) + e^{\xi}\,Q(x).
\Sic{2x423}\]

Wir setzen darin $x=z_1, z_2, \ldots, z_m$, und bezeichnen die absoluten Werthe von $z_1, z_2, \ldots, z_m$ mit $\xi_1, \xi_2, \ldots, \xi_m$.

Dann ergiebt sich nach \Go{\Here-e-2-207-11}{(11)}:
\Weq{e-2-207-15}{15}{0 = C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)+C_1\,e^{\xi_1}\,Q(z_1)+C_2\,e^{\xi_2}\,Q(z_2)+\cdots+C_m\,e^{\xi_m}\,Q(z_m),}
und es ist, wenn $f(x)$ eine beliebige ganze Function $n^{\text{ten}}$ Grades ist
\Weq{}{16}{F(z) = f(z)+f'(z)+\cdots+f^{(n)}(z).}

Wir setzen, indem wir mit $p$ eine natürliche Primzahl bezeichnen, die beliebig gross genommen werden kann, $x=cz$ [nach \Go{\Here-e-2-207-13}{(13)}] und
\Weq{e-2-207-17}{17}{f(z) = \dfrac{\varphi(x)^{p-1}\,\varphi'(x)}{\Pi(p-1)},}
wenn $\varphi(x)$ die den Bedingungen 1), 2) genügende Function ist.

Durch Ordnen nach Potenzen von $(x-x_1)$ mag sich ergeben:
\[\varphi(x)^{p-1}\,\varphi'(x) = \varphi'(x_1)^p\,(x-x_1)^{p-1}+A_p(x_1)\,(x-x_1)^p+A_{p+1}(x_1)\,(x-x_1)^{p+1}+\cdots,\]
und darin sind die $A_p(x_1), A_{p+1}(x_1), \ldots$ ganze algebraische Zahlen, und zwar rationale Functionen von $x_1$. Andererseits ist nach dem Taylor'schen Lehrsatze:
\[f(z) = f(z_1)+(z-z_1)\,f'(z_1)+\dfrac{(z-z_1)^2}{1\cdot 2}\,f''(z_1)+\cdots\]
und $c(z-z_1)=x-x_1$. Die Vergleichung ergiebt alsdann
\[f(z_1)=0,\ f'(z_1)=0,\ \ldots,\ f^{(p-2)}(z_1)=0,\ f^{(p-1)}(z_1)=c^{p-1}\,\varphi'(x_1)^p,\]
\[\Tight f^{(p)}(z_1)=p\,c^p\,A_p(x_1),\ f^{(p+1)}(z_1)=p(p+1)\,c^{p+1}\,A_{p+1}(x_1),\ \ldots,\]
und folglich
\[F(z_1) = c^{p-1}\,\varphi'(x_1)^p+p\,c^p\,A_p(x_1)+p(p+1)\,c^{p+1}\,A_{p+1}(x_1)+\cdots;\]
hierin kann $x_1, z_1$ durch $x_2, z_2$ oder durch $x_3, z_3$ u.\,s.\,f. ersetzt werden.

\NFolio{2}{766}Danach ist die ganze rationale Zahl
\[C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)\]
nach dem Modul $p$ mit
\[c^{p-1}\left[C_1\,\varphi'(x_1)^p+C_2\,\varphi'(x_2)^p+\cdots+C_m\,\varphi'(x_m)^p\right]\]
congruent. Da nun $C_1, C_2, \ldots, C_p$\Sic{2x424} ganze rationale Zahlen sind,
so ist $C_1^p\equiv C_1,\Br  C_2^p\equiv C_2,\Br  \ldots \pmod{p}$, und es ergiebt sich durch Anwendung des polynomischen Lehrsatzes:
\[\begin{aligned}
C_1\,\varphi'(x_1)^p+C_2\,\varphi'(x_2)^p+\cdots+C_m\,\varphi'(x_m)^p &\equiv \\
\left[C_1\,\varphi'(x_1)+C_2\,\varphi'(x_2)+\cdots+C_m\,\varphi'(x_m)\right]^p &\equiv k^p \pmod{p}.
\end{aligned}\]

Danach erhalten wir also die Congruenz
\Weq{}{18}{C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m) \equiv c^{p-1}\,k^p \pmod{p}.}

Nun sind die Zahlen $c, k$ von $p$ unabhängig, und wir können daher $p$ so gross annehmen, dass es nicht in $c$ und in $k$ aufgeht.

5. \emph{Dann ist die Summe $C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)$ eine von Null verschiedene ganze rationale Zahl, also dem absoluten Werthe nach mindestens gleich 1.}

Wir bezeichnen nun mit $\varphi_1(x)$ die ganze Function, die sich aus $\varphi(x)$ ergiebt, wenn die negativen unter den Coëfficienten $a, a_1, a_2, \ldots$ durch ihre positiven Werthe ersetzt werden. Die Function
\[f_1(z) = \dfrac{\varphi_1(x)^{p-1}\,\varphi_1'(x)}{\Pi(p-1)},\]
die sich nach \Go{\Here-e-2-207-17}{(17)} ergiebt, hat dann nur positive Coëfficienten, und diese Coëfficienten sind dem absoluten Werthe nach \emph{gewiss nicht kleiner, als die entsprechenden Coëfficienten von} $f(z)$, weil die Coëfficienten von $f_1(z)$ aus denselben Zahlen durch Addition entstehen, die bei der Bildung der Coëfficienten von $f(z)$ theils addirt, theils subtrahirt werden.

Hieraus aber ergiebt sich nach der Formel \Go{\Here-e-2-205-10}{\S.\,205, (10)}, wenn wir mit $\xi$ den absoluten Werth von $x$ bezeichnen, für den absoluten Werth von $Q(z)$:
\[|Q(z)| \leqq \dfrac{\varphi_1(\xi)^{p-1}\,\varphi_1'(\xi)}{\Pi(p-1)},\]

6. \emph{und es kann also $Q(z)$ für jedes endliche $z$ durch hinlängliche Vergrösserung von $p$ beliebig klein gemacht werden}.

\NFolio{2}{767}Durch 5. und 6. ist aber nachgewiesen, dass, wenn $p$ gross genug ist, die Gleichung \Go{\Here-e-2-207-15}{(15)} nicht bestehen kann. Dadurch ist 4. und damit das ganze Theorem I. bewiesen.

Dieser Satz gestattet nun mannigfaltige Anwendungen. Er giebt uns zunächst die Transcendenz von $e$, wenn wir $C_1, C_2, \ldots, z_1, z_2, \ldots$ als ganze rationale Zahlen annehmen. Er giebt ferner die Transcendenz von $\pi$. Denn aus der Gleichung $1+e^{i\pi}=0$ folgt nach I., dass $i\pi$ und folglich auch $\pi$ nicht algebraisch sein kann.

Es folgt ferner daraus:

\emph{Für jede algebraische Zahl $x$, mit Ausnahme von $x=0$, ist $X=e^x$ eine transcendente Zahl.}

\emph{Für jedes algebraische $X$, mit Ausnahme von $X=1$, ist jeder natürliche Logarithmus $x=\log X$ eine transcendente Zahl.}

\emph{Für jeden Bogen, der zum Radius in einem algebraisch ausdrückbaren Verhältnisse $x$ steht, mit Ausnahme von $x=0$, ist $X=\sin x$ eine transcendente Zahl.}

Dies folgt nach I. aus $2i\,X=e^{ix}-e^{-ix}$.

Dasselbe gilt für die anderen trigonometrischen Linien, $\cos x$, $\tg x$ und für die Sehne $\dfrac{1}{2}\sin\dfrac{x}{2}$\Sic{2x425}. Um noch eins anzuführen: Die transcendente Gleichung $\tg x=\alpha x$ hat für ein algebraisches $\alpha$ ausser 0 nur transcendente Zahlen zu Wurzeln.

\UnitStart{u-2-sup1}{2}{Nachtrag I. Irreducibilität der Kreistheilungsgleichung}{Band II, Nachträge I}
\NextFolio{2}{768}\PlainHead{Nachträge.}
\SupHead{I.}{Irreducibilität der Kreistheilungsgleichung.}
Der \Go{\Here-s-1-134}{\S.\,134} des ersten Bandes bedarf in seinem letzten Theile, der von der Irreducibilität der Kreistheilungsgleichung in dem allgemeinen Falle handelt, in dem der Grad der Einheitswurzel eine aus mehreren verschiedenen Primzahlen zusammengesetzte Zahl ist, einer Berichtigung, die hier nachgetragen werden soll, und wir bitten den Leser, die genannte Stelle nach dem, was hier ausgeführt wird, zu ergänzen.

Wenn $n=ab$ gesetzt wird, $a$ und $b$ relativ prim sind, und $\varrho, \alpha, \beta$ primitive $n^{\text{te}},\Br  a^{\text{te}},\Br  b^{\text{te}}$ Einheitswurzeln sind, so ist $\varrho=\alpha\beta$, und es ist an der angeführten Stelle bewiesen, dass, wenn $\varrho$ Wurzel einer rationalen Gleichung $\Phi(x)=0$ ist, unter den Wurzeln dieser Gleichung $\varrho=\alpha\beta$ alle primitiven $a^{\text{ten}}$ Einheitswurzeln $\alpha$ und alle primitiven $b^{\text{ten}}$ Einheitswurzeln $\beta$ vorkommen müssen. Daraus folgt aber nicht, wie dort irrthümlich angenommen ist, dass darunter \emph{alle} primitiven $n^{\text{ten}}$ Einheitswurzeln vorkommen, weil nicht gezeigt ist, dass jedes $\alpha$ mit jedem $\beta$ combinirt vorkommt.

Zur Ausfüllung dieser Lücke möge hier zunächst ein ganz elementarer Beweis Platz finden.\footnote{Arndt, Crelle's Journ., Bd.~56, S.~178 (1859). Lebesgue, Liouville's Journ., 2. Ser., Bd.~4, S.~105 (1859).}

Ist $p$ eine Primzahl, so sind alle Binomialcoëfficienten für die $p^{\text{te}}$ Potenz
\[B_h^{(p)} = \dfrac{p(p-1)\ldots(p-h+1)}{1\cdot 2\ldots h},\]
mit Ausnahme von $B_0^{(p)}$ und $B_p^{(p)}$, durch $p$ theilbare ganze Zahlen,
\NFolio{2}{769}und folglich ist, wenn $u$, $v$ unbestimmte Grössen sind und die
\emph{Congruenz nur auf die Coëfficienten bezogen wird},
\[(u+v)^p \equiv u^p+v^p \pmod{p}.\]

Ersetzen wir darin $v$ wieder durch eine Summe $v+w+\cdots$,
so erhalten wir durch vollständige Induction (oder auch aus
dem polynomischen Lehrsatze):
\[(u+v+w+\cdots)^p \equiv u^p+v^p+w^p+\cdots \pmod{p},\]
und wenn wir diese Formel wiederholt anwenden, und unter $k$
einen beliebigen positiven Exponenten verstehen,
\Weq{e-2-sup1-1}{1}{(u+v+w+\cdots)^{p^k} \equiv u^{p^k}+v^{p^k}+w^{p^k}+\cdots \pmod{p}.}

Es sei jetzt $x$ eine Variable, $a_1, a_2, \dots, a_\nu$ ganze rationale
Zahlen,
\[f(x) = x^\nu + a_1 x^{\nu-1} + a_2 x^{\nu-2} + \cdots + a_\nu\]
eine ganze Function von $x$, deren Wurzeln $\alpha, \beta, \gamma, \dots$ sein
mögen, so dass
\[-a_1 = \sum\alpha, \quad a_2 = \sum\alpha\beta, \quad -a_3 = \sum\alpha\beta\gamma \dots\]
die symmetrischen Grundfunctionen der $\alpha, \beta, \gamma, \dots$ sind.

Wir bilden die Function
\[F(x) = x^\nu + A_1 x^{\nu-1} + A_2 x^{\nu-2} + \cdots + A_\nu,\]
deren Wurzeln die $p^{k\,\text{ten}}$ Potenzen der Wurzeln von $f$, also
\[\alpha^{p^k}, \ \beta^{p^k}, \ \gamma^{p^k}, \dots\]
sind. Die Coëfficienten von $F$:
\[A_1 = -\sum\alpha^{p^k}, \quad A_2 = \sum\alpha^{p^k}\beta^{p^k}, \quad A_3 = -\sum\alpha^{p^k}\beta^{p^k}\gamma^{p^k} \dots\]
sind als ganzzahlige symmetrische Functionen der $\alpha, \beta, \gamma, \dots$
rational und ganzzahlig durch die $a_1, a_2, \dots$ darstellbar, und sind
daher ganze Zahlen. Die Quotienten
\[\frac{A_1 - a_1^{p^k}}{p}, \quad \frac{A_2 - a_2^{p^k}}{p}, \quad \frac{A_3 - a_3^{p^k}}{p}, \dots\]
sind aber nach der Formel \Go{\Here-e-2-sup1-1}{(1)} gleichfalls ganze Zahlen, und es
ist also nach dem Fermat'schen Satze
\Weq{e-2-sup1-2}{2}{F(x) \equiv f(x) \pmod{p}.}

Diese Sätze sollen nun auf die Function $f_n(x)$ angewandt
werden, deren Wurzeln die sämmtlichen \emph{primitiven} $n^{\text{ten}}$ Einheitswurzeln $\alpha, \beta, \gamma, \dots$ sind, und die, wie im \Go{\Here-s-1-133}{\S.\,133} des ersten
Bandes bewiesen ist, ganzzahlige Coëfficienten $a_1, a_2, \dots$ hat.

\NFolio{2}{770}Ist $p$ eine in $n$ aufgehende Primzahl, so ist
\Weq{e-2-sup1-3}{3}{\frac{x^n-1}{x^{\frac{n}{p}}-1} = x^{\frac{n}{p}(p-1)} + x^{\frac{n}{p}(p-2)} + \cdots + x^{\frac{n}{p}} + 1,}
und diese Function verschwindet für $x=\alpha, \beta, \gamma, \dots$ und ist
daher durch $f_n(x)$ theilbar. Wir wollen sie $= f_n(x)\, g(x)$ setzen,
worin dann $g(x)$ (nach Bd.~I, \Go{\Here-s-1-2}{\S.\,2}) eine ganze Function von $x$
mit ganzzahligen Coëfficienten ist.

Ist nun
\[n = p^k n',\]
$n'$ nicht mehr durch $p$ theilbar, und $\alpha'$ eine primitive $n'^{\text{te}}$ Einheitswurzel, so ist
\[\alpha'^{\frac{n}{p}} = 1,\]
und folglich, wenn man $x = \alpha'$ setzt [nach \Go{\Here-e-2-sup1-3}{(3)}]:
\Weq{e-2-sup1-4}{4}{f_n(\alpha')\, g(\alpha') = p.}

Wir leiten hieraus zunächst einen Beweis für die Irreducibilität von $f_n(x)$ unter der Voraussetzung ab, dass $n$ eine
\emph{Primzahlpotenz} ist, wenn auch für diesen Fall der in Bd.~I,
\Go{\Here-s-1-134}{\S.\,134} gegebene Beweis einwandsfrei ist.

Angenommen, es zerfalle $f_n(x)$ in zwei rationale Factoren:
\Weq{e-2-sup1-5}{5}{f_n(x) = \varphi(x)\, \psi(x).}

Dann sind alle Wurzeln, sowohl von $\varphi(x)$ als von $\psi(x)$,
$n^{\text{te}}$ Einheitswurzeln, und ihre $n^{\text{ten}}$ Potenzen also gleich 1. Wenn
nun $n = p^k$ ist, so können wir aus $\varphi(x)$ und $\psi(x)$ zwei ganze
Functionen $\Phi(x)$, $\Psi(x)$ ableiten, deren Wurzeln die $n^{\text{ten}}$ Potenzen der Wurzeln von $\varphi(x)$ und $\psi(x)$ sind und die daher alle
gleich 1 sind, und aus \Go{\Here-e-2-sup1-2}{(2)} ergiebt sich:
\[\varphi(x) \equiv \Phi(x), \quad \psi(x) \equiv \Psi(x) \pmod{p},\]
woraus für $x = 1$ folgt:
\[\varphi(1) \equiv 0, \quad \psi(1) \equiv 0 \pmod{p}.\]
Hiernach ergiebt sich aus \Go{\Here-e-2-sup1-5}{(5)}:
\Weq{e-2-sup1-6}{6}{f_n(1) \equiv 0 \pmod{p^2}.}

Nun ist aber in diesem Falle $f_n(1) = p$ (Bd.~I, \Go{\Here-s-1-133}{\S.\,133}, V.),
was der Formel \Go{\Here-e-2-sup1-6}{(6)} widerspricht. Unsere Annahme war also
unzulässig und $f_n(x)$ ist irreducibel.

\NFolio{2}{771}Um die Irreducibilität für ein beliebig zusammengesetztes $n$
nachzuweisen, wenden wir die vollständige Induction an. Wir
setzen
\[n = p^k n',\]
und verstehen unter $p$ eine Primzahl, die in $n$, aber nicht in $n'$
aufgeht, und setzen die \emph{Irreducibilität von} $f_{n'}(x)$ \emph{schon als
bewiesen voraus}. Ist dann $f_n(x)$ in zwei rationale Factoren
$\varphi(x)$, $\psi(x)$ zerlegbar, deren keiner constant ist:
\Weq{e-2-sup1-7}{7}{f_n(x) = \varphi(x)\, \psi(x),}
so leiten wir aus $\varphi(x)$ die Function $\Phi(x)$ ab, deren Wurzeln
die $p^{k\,\text{ten}}$ Potenzen der Wurzeln von $\varphi(x)$ sind, die der Bedingung
\[\varphi(x) \equiv \Phi(x) \pmod{p}\]
genügt, oder auch, indem wir mit $\chi(x)$ eine zweite ganzzahlige
Function von $x$ bezeichnen:
\[\varphi(x) = \Phi(x) + p\, \chi(x).\]

Die Wurzeln von $\Phi(x)$ sind aber primitive Einheitswurzeln
vom Grade $n'$, und daher muss unter diesen wenigstens eine
sein, $\alpha'$, für die $\Phi(\alpha')$ verschwindet, also
\[\varphi(\alpha') = p\, \chi(\alpha')\]
ist. Wegen der vorausgesetzten Irreducibilität von $f_{n'}(x)$ muss
aber diese Gleichung für \emph{alle} Einheitswurzeln $\alpha'$ bestehen, und
aus dem gleichen Grunde ist, wenn $\vartheta(x)$ eine ganzzahlige
Function ist, für alle $\alpha'$:
\[\psi(\alpha') = p\, \vartheta(\alpha').\]

Hiernach folgt aus \Go{\Here-e-2-sup1-7}{(7)}:
\[f_n(\alpha') = p^2\, \chi(\alpha')\, \vartheta(\alpha'),\]
und nach \Go{\Here-e-2-sup1-4}{(4)}:
\[1 = p\, \chi(\alpha')\, \vartheta(\alpha')\, g(\alpha').\]

Das Product $\chi(x)\, \vartheta(x)\, g(x)$ ist aber eine ganze ganzzahlige
Function von $x$, deren Rest bei der Division mit $f_{n'}(x)$ gleichfalls ganzzahlige Coëfficienten hat und mit $\Theta(x)$ bezeichnet sein
mag. Dieser Rest ist von niedrigerem Grade, als $f_{n'}(x)$, und die
Function
\[p\, \Theta(x) - 1\]
verschwindet für \emph{alle Wurzeln} von $f_{n'}(x)$. Folglich muss die
Gleichung
\[p\, \Theta(x) = 1\]
identisch sein, was aber offenbar unmöglich ist, da $\Theta(x)$ für ein
\NFolio{2}{772}ganzzahliges $x$ in eine ganze Zahl übergeht, die, mit $p$ multiplicirt, nicht $= 1$ sein kann.

Hiermit ist die Irreducibilität von $f_n(x)$ allgemein bewiesen.

\Strich

Nachdem so die Irreducibilität der Kreistheilungsgleichung
$f_n(x) = 0$ allgemein nachgewiesen ist, folgt, wie im \Go{\Here-s-1-134}{\S.\,134} des
ersten Bandes, dass sie auch irreducibel bleibt, wenn eine beliebige Einheitswurzel adjungirt wird, deren Grad zu $n$ relativ
prim ist.

Kronecker geht gewissermaassen den umgekehrten Weg\footnote{Mém. sur les facteurs irréd. de l'expression $(x^n-1)$. Liouville's
Journal, Bd.~19 (1854). Einen auf der Theorie der höheren Congruenzen
beruhenden einfachen Beweis der Irreducibilität der allgemeinen Kreistheilungsgleichung hat Dedekind gegeben [Crelle's Journal für Mathematik, Bd.~58 (1859)].}.

Er beweist zunächst unter der Voraussetzung, dass $n$ eine
Potenz einer Primzahl $p$ ist, die Irreducibilität von $f_n(x)$ nach
Adjunction einer Einheitswurzel, deren Grad nicht durch $p$
theilbar ist, und leitet daraus den allgemeinen Irreducibilitätsbeweis ab, wie wir jetzt noch kurz zeigen wollen.

\Strich

Es sei jetzt
\[n = p^k\]
eine Potenz einer Primzahl $p$ und
\Weq{e-2-sup1-8}{8}{f_n(x) = x^{p^{k-1}(p-1)} + x^{p^{k-1}(p-2)} + \cdots + x^{p^{k-1}} + 1}
die Function, deren Wurzeln die primitiven $n^{\text{ten}}$ Einheitswurzeln
sind. Es sei ferner $\alpha$ irgend eine Einheitswurzel, deren Grad $m$
durch $p$ nicht theilbar ist, und $\nu$ der Grad des Körpers $R(\alpha)$.
Es soll bewiesen werden, \emph{dass $f_n(x)$ im Körper $R(\alpha)$ irreducibel ist}.

Jede Zahl des Körpers $R(\alpha)$ lässt sich auf eine und nur
auf eine Weise in der Form darstellen:
\Weq{e-2-sup1-9}{9}{\varphi(\alpha) = m_0 + m_1 \alpha + \cdots + m_{\nu-1} \alpha^{\nu-1},}
worin $m_0, m_1, \dots, m_{\nu-1}$ rationale Zahlencoëfficienten sind.

Ist $\chi(x) = 0$ die rationale Gleichung niedrigsten Grades,
deren Wurzel $\alpha$ ist, und
\Weq{}{10}{\chi(x) = x^\nu + c_1 x^{\nu-1} + \cdots + c_{\nu-1} x + c_\nu,}
\NFolio{2}{773}so sind die $c_1, c_2, \ldots$ \emph{ganze Zahlen}, weil $\chi(x)$ ein Theiler von $x^m - 1$ sein muss (nach dem Gauss'schen Satze, Bd.~I, \Go{\Here-s-1-2}{\S.\,2}).

Daraus ergiebt sich, dass, wenn $\varphi(x)$ eine ganze Function von $x$ mit ganzzahligen rationalen Coëfficienten bedeutet, auch wenn der Grad von $\varphi(x)$ ursprünglich höher als $\nu$ ist, die Coëfficienten $m_0, m_1, \ldots, m_{\nu-1}$ in \Go{\Here-e-2-sup1-9}{(9)} ganze Zahlen werden; denn diese Coëfficienten erhält man, wenn man den Rest der Division von $\varphi(x)$ durch $\chi(x)$ aufsucht.

Wir nehmen nun an, $f_n(x)$ sei im Körper $R(\alpha)$ zerlegbar, und es sei demnach:
\Weq{e-2-sup1-11}{11}{f_n(x) = \varphi(x,\alpha)\ \psi(x,\alpha),}
worin $\varphi(x,\alpha)$ und $\psi(x,\alpha)$ zwei ganze Functionen von $x$ sind, deren keine constant ist, deren Coëfficienten in $R(\alpha)$ enthalten sind. Aus \Go{\Here-e-2-sup1-8}{(8)} und \Go{\Here-e-2-sup1-11}{(11)} ergiebt sich, wenn wir $x=1$ setzen,
\Weq{e-2-sup1-12}{12}{p = \varphi(1,\alpha)\ \psi(1,\alpha),}
worin $\varphi(1,\alpha)$, $\psi(1,\alpha)$ als Zahlen des Körpers $R(\alpha)$ in der Form \Go{\Here-e-2-sup1-9}{(9)} darstellbar sind. Bezeichnen wir die kleinsten gemeinschaftlichen Nenner dieser beiden Darstellungen mit $a$ und $b$, so erhalten wir:
\Weq{e-2-sup1-13}{13}{\begin{aligned}
a\,\varphi(1,\alpha) &= a_0 + a_1\alpha + a_2\alpha^2 + \cdots + a_{\nu-1}\alpha^{\nu-1} = A(\alpha)\\
b\,\psi(1,\alpha) &= b_0 + b_1\alpha + b_2\alpha^2 + \cdots + b_{\nu-1}\alpha^{\nu-1} = B(\alpha),
\end{aligned}}
worin $a, a_0, a_1, \ldots, a_{\nu-1}$ ganze Zahlen ohne gemeinsamen Theiler und $A$ ein Functionszeichen ist. Gleiches gilt für $b, b_0, b_1, \ldots, b_{\nu-1}$ und $B$.

Die Wurzeln der Gleichung $\varphi(x,\alpha) = 0$ finden sich unter den primitiven $n^{\text{ten}}$ Einheitswurzeln, und diese sind sämmtlich Potenzen von einer unter ihnen, $r$. Demnach giebt es gewisse Potenzen $r^h, r^{h'}, r^{h''}, \ldots$, so dass
\[\varphi(x,\alpha) = (x - r^h)(x - r^{h'})(x - r^{h''}) \ldots\]
wird, und folglich nach \Go{\Here-e-2-sup1-13}{(13)}:
\[A(\alpha) = a(1 - r^h)(1 - r^{h'})(1 - r^{h''}) \ldots\]

Nehmen wir hiervon die $n^{\text{te}}$ Potenz, so ergiebt sich nach \Go{\Here-e-2-sup1-1}{(1)}, mit Rücksicht auf die Gleichung $r^n = 1$:
\[[A(\alpha)]^n = p\,\chi(r),\]
worin $\chi(x)$ eine ganze Function der Variablen $x$ mit ganzzahligen Coëfficienten bedeutet.

\NFolio{2}{774}Nun setzen wir, indem wir unter $t$ eine Variable verstehen:
\[\begin{aligned}
{}[t - \chi(1)][t - \chi(r)] \ldots [t - \chi(r^{n-1})] &= \\
t^n + A_1t^{n-1} + A_2t^{n-2} + \cdots + A_n, &
\end{aligned}\]
worin die Coëfficienten $A_1, A_2, \ldots, A_n$ als ganze symmetrische Functionen der $n$ Grössen $\chi(1),\Br  \chi(r),\Br  \ldots,\Br  \chi(r^{n-1})$ ganze rationale Zahlen sind. Wenn wir aber darin
\[t = \chi(r) = \dfrac{[A(\alpha)]^n}{p}\]
setzen, so verschwindet die linke Seite, und es ergiebt sich durch Multiplication mit $p^n$:
\Weq{e-2-sup1-14}{14}{[A(\alpha)]^{n^2} = p\,C(\alpha),}
wenn $C(\alpha)$ eine Zahl von der Form \Go{\Here-e-2-sup1-9}{(9)} mit \emph{ganzzahligen Coëfficienten} bedeutet.

Wenn man die Formel \Go{\Here-e-2-sup1-14}{(14)} wiederholt in die $p^{\text{te}}$ Potenz erhebt und den Satz \Go{\Here-e-2-sup1-1}{(1)} anwendet, so ergiebt sich daraus für jede Potenz, die nicht kleiner als $n^2$ ist:
\Weq{}{15}{A(\alpha^{p^\lambda}) = p\,\xi(\alpha),}
worin die ganze Function $\xi(\alpha)$ gleichfalls ganzzahlige Coëfficienten hat.

Hierin können wir $\lambda$ durch $\varphi(m)$ theilbar annehmen, und dann ist, da $m$ durch $p$ nicht theilbar ist, nach dem verallgemeinerten Fermat'schen Satze (Bd.~II, \Go{\Here-s-2-14}{\S.\,14}):
\[p^\lambda \equiv 1 \pmod{m}, \quad \alpha^{p^\lambda} = \alpha,\]
so dass aus \Go{\Here-e-2-sup1-14}{(14)} folgt\Sic{2x426}:
\Weq{}{16}{A(\alpha) = p\,\xi(\alpha).}

Es sind daher in \Go{\Here-e-2-sup1-13}{(13)} die Coëfficienten $a_0, a_1, \ldots, a_{\nu-1}$ alle durch $p$ theilbar und $a$ ist folglich nicht durch $p$ theilbar. Ebenso wird gezeigt, dass $b_0, b_1, \ldots, b_{\nu-1}$ durch $p$ theilbar sind, während $b$ durch $p$ untheilbar ist.

Demnach ergiebt sich aus \Go{\Here-e-2-sup1-12}{(12)}, wenn $A(\alpha)B(\alpha) = p^2\Theta(\alpha)$ gesetzt wird:
\Weq{e-2-sup1-17}{17}{ab = p\,\Theta(\alpha),}
worin $\Theta(\alpha)$ eine Function von $\alpha$ von der Form \Go{\Here-e-2-sup1-9}{(9)} mit ganzzahligen Coëfficienten bedeutet. Die Gleichung \Go{\Here-e-2-sup1-17}{(17)} müsste aber, da sie höchstens vom $(\nu-1)^{\text{ten}}$ Grade ist, in Bezug auf $\alpha$ identisch sein, und es müsste $ab$ durch $p$ theilbar sein, was nicht möglich ist.

\NFolio{2}{775}Hieraus folgt die Unzulässigkeit unserer Annahme, dass $f_n(x)$ nach der Formel \Go{\Here-e-2-sup1-11}{(11)} im Körper $R(\alpha)$ in zwei Factoren zerlegbar ist.

\Strich

Damit lässt sich nun aufs Neue allgemein beweisen, dass die Gleichung, deren Wurzeln die sämmtlichen primitiven $m^{\text{ten}}$ Einheitswurzeln sind, deren Grad $\varphi(m)$ ist, auch wenn $m$ eine beliebige zusammengesetzte Zahl ist, irreducibel ist. Dies ist mit folgendem Satze gleichbedeutend:

\emph{Wenn eine ganze Function $\varphi(x)$ mit rationalen Coëfficienten verschwindet, wenn für $x$ eine primitive $m^{\text{te}}$ Einheitswurzel gesetzt wird, so verschwindet $\varphi(x)$ auch, wenn für $x$ irgend eine andere primitive $m^{\text{te}}$ Einheitswurzel gesetzt wird}.

Wenn $m$ eine Primzahlpotenz ist, so ist der Satz in dem Vorhergehenden schon bewiesen. Wir wenden daher die vollständige Induction an, nehmen ihn für $m^{\text{te}}$ Einheitswurzeln als erwiesen an und leiten ihn für $mn^{\text{te}}$ Einheitswurzeln her, wenn $n = p^k$ und $p$ eine in $m$ nicht aufgehende Primzahl ist.

Jede $mn^{\text{te}}$ Einheitswurzel $\beta$ kann in der Form
\[\beta = \alpha r\]
dargestellt werden, worin $\alpha$ eine $m^{\text{te}}$, $r$ eine $n^{\text{te}}$ Einheitswurzel ist. Was zu beweisen ist, lässt sich so aussprechen, dass, wenn $\beta$ die Wurzel einer rationalen Gleichung $\Phi(x) = 1$\Sic{2x427} ist,
auch alle anderen primitiven Einheitswurzeln vom Grade $mn$ Wurzeln dieser Gleichung sein müssen.

Ist, wie oben, $f_n(x) = 0$ die Gleichung, deren Wurzeln die Grössen $r$ sind, so ist, wie wir bewiesen haben, $f_n(x)$ nicht in rationale Factoren zerlegbar, auch nicht in solche, die rational von $\alpha$ abhängen. Die Function $f_n(\alpha^{-1}x)$, die für $x = \beta$ verschwindet, kann also auch nicht in rationale Factoren zerlegt werden, weil aus einer Zerlegung der Form
\[f_n(\alpha^{-1}x) = \varphi(x,\alpha)\ \psi(x,\alpha)\]
folgen würde:
\[f_n(x) = \varphi(\alpha x,\alpha)\ \psi(\alpha x,\alpha),\]
was nicht bestehen kann. Da hiernach $f_n(\alpha^{-1}x)$ eine Wurzel
\NFolio{2}{776}mit $\Phi(x)$ gemein hat, so muss $\Phi(x)$ durch $f_n(\alpha^{-1}x)$ theilbar sein, und wir können demnach für ein unbestimmtes $x$
\Weq{e-2-sup1-18}{18}{\Phi(x) = f_n(\alpha^{-1}x)\ \Psi(x,\alpha)}
setzen, worin $\Psi(x,\alpha)$ eine ganze rationale Function von $x$ ist.

Sind $\alpha, \alpha_1, \alpha_2, \ldots$ die sämmtlichen primitiven $m^{\text{ten}}$ Einheitswurzeln, die, wie wir angenommen haben, Wurzeln einer \emph{irreduciblen} rationalen Gleichung
\[F_m(x) = 0\]
sind, so kann $\alpha$ nach dieser Voraussetzung in der Identität \Go{\Here-e-2-sup1-18}{(18)} durch jedes andere $\alpha_1, \alpha_2, \ldots$ ersetzt werden, und es folgt, dass $\Phi(x)$ durch jeden der Factoren
\[f_n(\alpha^{-1}x),\ f_n(\alpha_1^{-1}x),\ f_n(\alpha_2^{-1}x) \ldots\]
theilbar ist. Zwei dieser Factoren können aber keinen gemeinschaftlichen Theiler haben, denn wenn etwa
\[f_n(\alpha^{-1}x) = 0,\ f_n(\alpha_1^{-1}x) = 0\]
eine gemeinsame Wurzel $x$ hätten, so müssten zwei primitive $n^{\text{te}}$ Einheitswurzeln $r, r_1$ existiren, so dass
\[x = \alpha r = \alpha_1 r_1\]
wäre; es müsste also $\alpha^n = \alpha_1^n$, und folglich, da $n$ relativ prim zu $m$ ist, $\alpha = \alpha_1$ sein.

Demnach ist $\Phi(x)$ theilbar durch das Product
\[F_{mn}(x) = f_n(\alpha^{-1}x)\ f_n(\alpha_1^{-1}x)\ f_n(\alpha_2^{-1}x) \ldots,\]
dessen Wurzeln die sämmtlichen $\beta$ sind, und diese Function ist daher auch unzerlegbar, wie bewiesen werden sollte.

\UnitStart{u-2-sup2}{2}{Nachtrag II. Die Irreducibilität der Kreistheilungsgleichung und der Satz über die in einer Linearform enthaltenen Primzahlen}{Band II, Nachträge II}
\NextFolio{2}{777}\SupHead{II.}{Die Irreducibilität der Kreistheilungsgleichung und der Satz über die in einer Linearform enthaltenen Primzahlen.}
Während im ersten Nachtrage, der als Ergänzung zum ersten Bande zu betrachten
ist, absichtlich kein Gebrauch von der Theorie der ganzen algebraischen Zahlen
gemacht ist, geben wir zum Schluss noch einen auf anderen Grundlagen, nämlich
auf den Sätzen über die Classenzahl (\Go{\Here-s-2-192}{\S.\,192}) beruhenden Beweis für die
Irreducibilität der Kreistheilungsgleichung, der wegen der Verallgemeinerungen,
die er zulässt, merkwürdig ist.

Es sei $m$ eine beliebige natürliche Zahl, und $n$ sei das System der zu $m$
theilerfremden positiven Zahlen; unter diesen giebt es
\Weq{}{1}{\varphi(m) = \mu,}
die kleiner als $m$ sind, die wir mit $a$ bezeichnen.

Wenn wir alle nach dem Modul $m$ mit einem $a$ congruenten Zahlen $n$ in eine
Classe $A$ vereinigen, so erhalten wir $\mu$ Zahlclassen:
\Weq{e-2-sup2-2}{2}{A_1, A_2, \ldots, A_\mu,}
die bei der Composition durch Multiplication eine Abel'sche Gruppe
$\mu^{\text{ten}}$ Grades, $\mathfrak{N}$, bilden. Diese Gruppe ist schon im
\Go{\Here-s-2-16}{\S.\,16} dieses Bandes betrachtet.

Die $\mu$ Charaktere dieser Gruppe bezeichnen wir mit
\Weq{}{3}{\chi_1, \chi_2, \ldots, \chi_\mu,}
und setzen, wenn $\chi$ einer dieser Charaktere ist, und $n$ eine Zahl aus der
Classe $A$ bedeutet,
\Weq{}{4}{\chi(A) = \chi(n).}

Diese Charaktere, die im \Go{\Here-s-2-16}{\S.\,16} näher bestimmt sind, sind sämmtlich
$\mu^{\text{te}}$ Einheitswurzeln.

\NFolio{2}{778}Wir haben aber hier nicht nöthig, von den speciellen Ausdrücken dieser
Charaktere Gebrauch zu machen. Dahingegen stützen wir uns auf folgenden
Lehrsatz, der für alle Abel'schen Gruppen gilt:

1. \emph{Ist $A$ ein Element $f^{\text{ten}}$ Grades einer Abel'schen Gruppe $\mu^{\text{ten}}$ Grades, und ist $\mu = ef$, so sind alle $\chi_i(A)$ $f^{\text{te}}$ Einheitswurzeln, und darunter kommt jede $f^{\text{te}}$ Einheitswurzel genau $e$ mal vor.}

Der Satz ist implicite in dem Satze 7., \Go{\Here-s-2-12}{\S.\,12} dieses Bandes enthalten. Denn
wenden wir diesen Satz auf die Gruppe
\[T = 1, A, A^2, \ldots, A^{f-1}\]
an, deren Index in Bezug auf $\mathfrak{N}$ gleich $e$ ist, so folgt, dass es
eine Gruppe $\Xi$ von $e$ Charakteren $\xi$ giebt, die den
Bedingungen
\[\xi(A) = 1\]
genügen.

Zerlegt man also die Gruppe $X$ der Charaktere $\chi$ in die Nebengruppen
\[\Xi_1, \Xi_2, \ldots, \Xi_f,\]
so sind $\chi_1(A)$ und $\chi_2(A)$ einander gleich oder von einander
verschieden, je nachdem $\chi_1$ und $\chi_2$ in derselben oder in
verschiedenen dieser Nebengruppen vorkommen. Da ausserdem wegen
$\chi(A)^f = \chi(A^f) = 1$ alle $\chi(A)$ Einheitswurzeln vom Grade $f$
sind, und es nur $f$ verschiedene solche giebt, so ist damit unser Theorem
bewiesen.

Ist $n$ in der Classe $A$ enthalten, so ist der Grad $f$ von $A$ der
Exponent, zu dem $n$ nach dem Modul $m$ \emph{gehört}, d.\,h. der kleinste positive
Exponent, für den
\Weq{}{5}{n^f \equiv 1 \pmod{m}}
ist. Wenn also $n$ zum Exponenten $f$ gehört, so sind alle $\chi_i(n)$
$f^{\text{te}}$ Einheitswurzeln, und jede $f^{\text{te}}$ Einheitswurzel
kommt darunter $e$ mal vor.

Bedeutet $a$ irgend einen der $\varphi(m)$ Reste der Zahlen $n$, so ist in der
Form
\Weq{}{6}{\mu_x = mx + a - m}
jede Zahl aus der durch $a$ repräsentirten Zahlclasse \Go{\Here-e-2-sup2-2}{(2)} enthalten;
verstehen wir unter $a$ den kleinsten positiven Rest, so erhalten wir die
Gesammtheit der Zahlen dieser Classe, wenn wir $x$ alle positiven
ganzzahligen Werthe durchlaufen lassen.

\NFolio{2}{779}Nun ist
\[\frac{\mu_x}{m} - x = \frac{a-m}{m},\]
und folglich können wir auf die Grössen $\mu_x$ den Satz \Go{\Here-s-2-191}{\S.\,191}, 6.
anwenden, in dem wir $n = x$, $\gamma = 1:m$, $c_n = (a-m):m$ zu setzen
haben. Es ist also
\Weq{}{7}{A(s) = \sum\limits_{0,\,\infty}^{x} \frac{1}{(mx+a)^s}
= \sum\limits_{1,\,\infty}^{x} \frac{1}{(mx+a-m)^s},}
so lange $s > 1$ ist, eine stetige Function von $s$, und es ist
\Weq{e-2-sup2-8}{8}{A(s) = \frac{1}{m(s-1)} + C(s),}
worin $C(s)$ für $s=1$ endlich bleibt\footnote{Durch Benutzung bekannter
Sätze über $\Gamma$-Functionen findet man nach \Go{\Here-e-2-191-20}{\S.\,191, (20)}:
\[C(1) = \frac{1}{m} \frac{\Gamma'\left(\frac{a}{m}\right)}{\Gamma\left(\frac{a}{m}\right)}.
\Sic{2x428}\]}.

Wir lassen nun $A$ die sämmtlichen Classen \Go{\Here-e-2-sup2-2}{(2)} durchlaufen, bezeichnen mit
$\chi$ irgend einen der Charaktere der Gruppe $\mathfrak{N}$ und setzen
\Weq{}{9}{Q(s) = \sum\limits^{A} \chi(A)\, A(s),}
oder, was dasselbe ist,
\Weq{}{10}{Q(s) = \sum\limits^{n} \frac{\chi(n)}{n^s},}
worin sich die Summe auf alle Zahlen $n$ erstreckt. Die Anzahl dieser Summen
$Q$ ist so gross, als die Anzahl der Charaktere, d.\,h. $= \varphi(m)$. Wir
bezeichnen sie, wenn eine Unterscheidung nöthig ist, mit
\[Q_1, Q_2, \ldots, Q_\mu.\]

Eine von ihnen, $Q_1$, entspricht dem Hauptcharakter und hat den Ausdruck
\[Q_1(s) = \sum\limits^{n} \frac{1}{n^s}.\]

Nun ist [\Go{\Here-e-2-11-21}{\S.\,11, (21)}]:
\[\sum\limits^{A} \chi(A) = \mu \ \text{oder} = 0,\]
je nachdem $\chi$ der Hauptcharakter ist oder nicht. Ferner ergiebt sich aus
\Go{\Here-e-2-sup2-8}{(8)}
\NFolio{2}{780}\[Q(s) = \frac{1}{m(s-1)} \sum\limits^{A} \chi(A) + \sum\limits^{A} \chi(A)\, C(s),\]
und daraus der Satz:

2. \emph{Die Summen $Q_2, \ldots, Q_\mu$ erhalten für $s=1$ endliche
Werthe,} $Q_1$ \emph{wird unendlich, und zwar wird}
\[\Lim\limits_{s=1} (s-1)\, Q_1(s) = \frac{\mu}{m}.\]

Um die Summen $Q(s)$ umzuformen, bezeichnen wir mit $p$ jede in $m$ nicht
aufgehende Primzahl und multipliciren alle die unendlichen Reihen von der
Form
\[1 + \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} + \cdots
= \frac{1}{1 - \chi(p)\, p^{-s}}\]
mit einander. Dadurch erhalten wir [vgl. \Go{\Here-e-2-192-8}{\S.\,192, (8)}]:
\Weq{e-2-sup2-11}{11}{Q(s) = \prod\limits^{p} \frac{1}{1 - \chi(p)\, p^{-s}}.}

Wenn nun $p$ zum Exponenten $f$ gehört, wenn also $f$ die kleinste positive,
der Congruenz
\Weq{}{12}{p^f \equiv 1 \pmod{m}}
genügende Zahl, und $\mu = ef$ ist, so kommt unter den $\chi(p)$ jede
$f^{\text{te}}$ Einheitswurzel genau $e$ mal vor, und es ist also (für ein
variables $x$):
\[\prod\limits^{\chi} [1 - \chi(p)\, x] = (1 - x^f)^e,\]
demnach ergiebt sich aus \Go{\Here-e-2-sup2-11}{(11)}:
\Weq{e-2-sup2-13}{13}{Q_1 Q_2 \ldots Q_\mu = \prod\limits^{p} \frac{1}{(1-p^{-fs})^e}.}

Wir führen nun, ohne die Irreducibilität der Kreistheilungsgleichung
vorauszusetzen, den Kreistheilungskörper $\Omega_m$ ein, dessen noch
unbekannten Grad wir mit $\nu$ bezeichnen wollen. Da aber die primitive
$m^{\text{te}}$ Einheitswurzel $r$ einer rationalen Gleichung
$\mu^{\text{ten}}$ Grades genügt, so ist
\Weq{e-2-sup2-14}{14}{\nu \leqq \mu.}

Die Zahlen $\omega$ des Körpers $\Omega_m$ sind alle in der Form
\Weq{e-2-sup2-15}{15}{a\omega = a_0 + a_1 r + \cdots + a_{\nu-1} r^{\nu-1}}
mit ganzen rationalen Coëfficienten $a, a_0, a_1, \ldots, u_{\nu-1}$\Sic{2x429}
darstellbar, und wenn $\omega$ eine \emph{ganze Zahl} ist, so können wir
für $a$ eine feste ganze Zahl setzen, deren nähere Kenntniss nicht erforderlich
\NFolio{2}{781}ist. Ihr Werth ist gleich der Quadratwurzel aus dem
Quotienten der Discriminanten
\[\Delta (1, r, r^2, \ldots, r^{\nu-1}) : \Delta (\omega_1, \omega_2, \ldots, \omega_\nu),\]
worin $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_\nu$ eine Minimalbasis ist (\Go{\Here-s-2-144}{\S.\,144}, 145).

Wir schliessen alle in der Discriminante der Kreistheilungsgleichung und alle in $m$ und in $a$ aufgehenden Primzahlen, deren Anzahl jedenfalls endlich ist, von dem Systeme der $p$ aus, und bezeichnen mit $\mathfrak{p}$ ein in $p$ aufgehendes Primideal. Dann ist die Congruenz
\[r^p \equiv r \pmod{\mathfrak{p}}\]
immer dann, aber auch nur dann, erfüllt, wenn
\Weq{}{16}{p \equiv 1 \pmod{m}}
ist, d.\,h. wenn $p$ zum Exponenten 1 gehört, wenn also $r^p = r$ ist, und unter derselben Bedingung ist daher auch nach \Go{\Here-e-2-sup2-15}{(15)} für jede ganze Zahl $\omega$ in $\Omega_m$:
\[\omega^p \equiv \omega \pmod{\mathfrak{p}}.\]

Dies ist aber nach \Go{\Here-s-2-162}{\S.\,162} die nothwendige und hinreichende Bedingung dafür, dass die in der Körperdiscriminante von $\Omega_m$ nicht aufgehende Primzahl $p$ in lauter Primideale ersten Grades zerfällt.

Bezeichnen wir also mit
\[P_f(s) = \prod (1 - p^{-sf})\]
das über alle zum Exponenten $f$ gehörigen Primzahlen $p$ erstreckte Product, so ergiebt sich aus \Go{\Here-s-2-192}{\S.\,192}, dass, wenn $f>1$ ist, $P_f(1)$ endlich und von Null verschieden ist, und dass
\Weq{e-2-sup2-17}{17}{\dfrac{s-1}{P_1(s)^{\nu}}}
\emph{für} $s=1$ \emph{endlich und von Null verschieden ist.}

Nun ist nach \Go{\Here-e-2-sup2-13}{(13)}, wenn mit $S$ das über die \emph{ausgeschlossenen} Primzahlen $p$ erstreckte \emph{endliche} Product $\prod(1-p^{-sf})^{-e}$ bezeichnet wird,
\[Q_1 Q_2 \ldots Q_\mu = S \prod\limits^{f} \frac{1}{P_f(s)^{e}},\]
und da $e = \mu$ für $f = 1$, so ergiebt sich aus \Go{\Here-e-2-sup2-17}{(17)}:
\Weq{e-2-sup2-18}{18}{(s-1)^{\frac{\mu}{\nu}} Q_1 Q_2 \ldots Q_\mu}
\emph{für} $s = 1$ \emph{endlich und von Null verschieden.}

\NFolio{2}{782}Andererseits ist aber nach 2.:
\Weq{e-2-sup2-19}{19}{(s-1) Q_1 Q_2 \ldots Q_\mu}
für $s = 1$ endlich, und wenn wir also \Go{\Here-e-2-sup2-19}{(19)} durch \Go{\Here-e-2-sup2-18}{(18)} dividiren, so folgt:
\[(s-1)^{1-\frac{\mu}{\nu}} \text{ für } s = 1 \text{ endlich,}\]
d.\,h.
\Weq{}{20}{\nu \geqq \mu.}

Dies mit \Go{\Here-e-2-sup2-14}{(14)} zusammen ergiebt aber $\nu = \mu$, wodurch der folgende Satz bewiesen ist:

3. \emph{Der Grad des Kreistheilungskörpers $\Omega_m$ ist gleich $\varphi(m)$, also die Kreistheilungsgleichung $\varphi(m)^{\text{ten}}$ Grades, deren Wurzeln die primitiven $m^{\text{ten}}$ Einheitswurzeln sind, irreducibel.}

Diese Betrachtung leistet uns aber noch einen anderen wichtigen Dienst, indem sie uns den Beweis des berühmten Satzes liefert, \emph{dass in jeder arithmetischen Progression, deren Differenz und Anfangsglied natürliche Zahlen ohne gemeinsamen Theiler sind, unendlich viele Primzahlen enthalten sind}\footnote{Der erste vollständige und allgemeine Beweis dieses Satzes ist von Dirichlet gegeben (Abhandlungen der Berl. Akademie vom Jahre 1837. Gesammelte Werke Nr.~XXI). Auf die wesentliche Vereinfachung dieses Beweises durch Benutzung der Kummer'schen Formeln für die Classenzahl in den Kreistheilungskörpern hat Dedekind aufmerksam gemacht (Vorlesungen über Zahlentheorie, 3. Auflage, S.~596).}.

Es folgt nämlich jetzt aus \Go{\Here-e-2-sup2-18}{(18)}, dass das Product
\[(s-1) Q_1 Q_2 \ldots Q_\mu\]
für $s = 1$ einen endlichen und von Null verschiedenen Werth hat, und da nach 2. keiner der Factoren unendlich ist, so folgt:

4. \emph{Die Summen}
\[(s-1) Q_1(s), Q_2(s), \ldots, Q_\mu(s)\]
\emph{haben für $s = 1$ endliche und von Null verschiedene Werthe.}

Wenden wir auf alle Factoren von \Go{\Here-e-2-sup2-11}{(11)} die Formel an:
\[\log \left[1 - \chi(p) p^{-s}\right] = \frac{\chi(p)}{p^s} + \frac{1}{2} \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3} \frac{\chi(p^3)}{p^{3s}} + \cdots
\Sic{2x430}\]
\NFolio{2}{783}(worin der imaginäre Theil des Logarithmus zwischen $\pm \pi i$ zu nehmen ist), so folgt, wenn der imaginäre Theil von $\log Q(s)$ passend bestimmt wird,
\Weq{e-2-sup2-21}{21}{\log Q(s) = \sum \frac{\chi(p)}{p^s} + \frac{1}{2}\sum \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3}\sum \frac{\chi(p^3)}{p^{3s}} + \cdots}

Wenn nun $A$ irgend eine der Classen \Go{\Here-e-2-sup2-2}{(2)} und $a$ eine Zahl aus $A$ bedeutet, so ist nach \Go{\Here-e-2-11-6}{\S.\,11, (6)} dieses Bandes
\Weq{}{22}{\sum\limits^{\chi} \chi(A) \chi(n) = \sum \chi(an) = \mu \text{ oder } = 0,}
je nachdem $an \equiv 1$ oder nicht $\equiv 1$ nach dem Modul $m$ ist, d.\,h. je nachdem $n$ in der Classe $A^{-1}$ enthalten ist oder nicht enthalten ist. Wenn wir also die Formel \Go{\Here-e-2-sup2-21}{(21)} mit $\chi(A)$ multipliciren und in Bezug auf $\chi$ summiren, so folgt
\Weq{e-2-sup2-23}{23}{\frac{1}{\mu} \sum\limits^{\chi} \chi(A) \log Q(s) = \sum \frac{1}{p^s} + \frac{1}{2}\sum \frac{1}{p^{2s}} + \frac{1}{3}\sum \frac{1}{p^{3s}} + \cdots,}
wo sich rechts die erste, zweite, dritte, \ldots\ Summe auf alle Primzahlen $p$ bezieht, deren erste, zweite, dritte, \ldots\ Potenz in $A^{-1}$ enthalten ist.

Der zweite Theil dieser Summe
\[R(s) = \frac{1}{2}\sum \frac{1}{p^{2s}} + \frac{1}{3}\sum \frac{1}{p^{3s}} + \cdots\]
wird vergrössert, wenn man jede seiner Theilsummen auf \emph{alle} Primzahlen $p$ erstreckt, und demnach ist
\[R(s) < \frac{1}{2}\sum \left(\frac{1}{p^{2s}} + \frac{1}{p^{3s}} + \cdots\right) = \frac{1}{2}\sum \frac{1}{p^s (p^s - 1)},\]
also um so mehr:
\[R(s) < \frac{1}{2} \sum\limits_{2,\,\infty}^{n} \frac{1}{n^{2s} (1 - n^{-s})},\]
oder, da $1 - n^{-s} > \frac{1}{2}$ ist:
\[R(s) < \sum\limits_{2,\,\infty}^{n} \frac{1}{n^{2s}},\]
und hieraus schliesst man, dass $R$ für $s = 1$ endlich bleibt (\Go{\Here-s-2-191}{\S.\,191}, 2.).

Wenn wir nun in der Formel \Go{\Here-e-2-sup2-23}{(23)},
\[\frac{1}{\mu} \sum\limits^{\chi} \chi(A) \log Q(s) = \sum \frac{1}{p^s} + R(s),\]
\NFolio{2}{784}$s$ in 1 übergehen lassen, so wird $\log Q_1(s)$ nach 4. unendlich, während die übrigen Glieder der linken Seite, $\log Q_2(s), \ldots \log Q_\mu(s)$, endlich bleiben. Da $R(s)$ gleichfalls endlich bleibt, so muss die Summe $\sum p^{-s}$ unendlich werden, und dies ist sicher nur dann möglich, wenn die Summe aus unendlich vielen Gliedern besteht. Hiermit ist bewiesen:

5. \emph{In jeder der Zahlclassen $A$ (nach dem Modul $m$) sind unendlich viele Primzahlen enthalten.}

Man kann dies auch so ausdrücken, dass die Linearform $mx + a$, in der $m$ und $a$ ganze Zahlen ohne gemeinsamen Theiler sind, für unendlich viele ganzzahlige Werthe von $x$ eine Primzahl darstellt.

\UnitStart{u-2-index}{2}{Register}{Band II, Register}
\PlainHead{Register.}
\IndexNote{(Die römischen Ziffern bezeichnen den Band, die arabischen Ziffern die Seite.)}
\IndexPages{\FolioSpan{2}{785}{794}\FolioTarget{2}{785}\FolioTarget{2}{786}\FolioTarget{2}{787}\FolioTarget{2}{788}\FolioTarget{2}{789}\FolioTarget{2}{790}\FolioTarget{2}{791}\FolioTarget{2}{792}\FolioTarget{2}{793}\FolioTarget{2}{794}}
\begin{IndexColumns}
\IndexLetter{A}
\IndexLine{0}{Abel'sche Gleichungen I, \Go{\Here-f-1-533}{533}.}
\IndexLine{2}{---~--- cubische II, \Go{\Here-f-2-107}{107}.}
\IndexLine{2}{---~--- biquadratische II, \Go{\Here-f-2-110}{110}.}
\IndexLine{1}{--- Gruppen I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-536}{536}; II, \Go{\Here-f-2-6}{6}, \Go{\Here-f-2-32}{32}.}
\IndexLine{1}{--- Körper II, \Go{\Here-f-2-588}{588}, \Go{\Here-f-2-648}{648}.}
\IndexLine{0}{Abgeleitete Functionen I, \Go{\Here-f-1-52}{52}.}
\IndexLine{0}{Absolute Norm II, \Go{\Here-f-2-502}{502}, \Go{\Here-f-2-536}{536}.}
\IndexLine{0}{Absoluter Werth einer imaginären Zahl I, \Go{\Here-f-1-18}{18}.}
\IndexLine{2}{---~--- eines Functionals II, \Go{\Here-f-2-501}{501}.}
\IndexLine{0}{Abzählbare Mengen II, \Go{\Here-f-2-745}{745}.}
\IndexLine{0}{Addition I, \Go{\Here-f-1-14}{14}.}
\IndexLine{0}{Adjunction I, \Go{\Here-f-1-451}{451}.}
\IndexLine{0}{Aehnliche Substitutionen II, \Go{\Here-f-2-154}{154}.}
\IndexLine{0}{Aequivalente Functionale II, \Go{\Here-f-2-552}{552}.}
\IndexLine{1}{--- Zahlen I, \Go{\Here-f-1-371}{371}.}
\IndexLine{2}{---~--- und Functionale im quadratischen Körper II, \Go{\Here-f-2-610}{610}.}
\IndexLine{0}{Affect I, \Go{\Here-f-1-480}{480}.}
\IndexLine{0}{Algebraische Functionen II, \Go{\Here-f-2-526}{526}.}
\IndexLine{1}{--- Körper I, \Go{\Here-f-1-455}{455}; II, \Go{\Here-f-2-527}{527}.}
\IndexLine{1}{--- Zahlen II, \Go{\Here-f-2-489}{489}.}
\IndexLine{0}{Algorithmus des grössten gemeinschaftlichen Theilers bei Zahlen I, \Go{\Here-f-1-2}{2}.}
\IndexLine{1}{--- bei ganzen Functionen I, \Go{\Here-f-1-34}{34}.}
\IndexLine{0}{Alternirende Gruppe I, \Go{\Here-f-1-496}{496}, \Go{\Here-f-1-600}{600}.}
\IndexLine{2}{---~--- von fünf Ziffern II, \Go{\Here-f-2-138}{138}, \Go{\Here-f-2-230}{230}.}
\IndexLine{1}{--- Function I, \Go{\Here-f-1-496}{496}.}
\IndexLine{0}{Arithmetische Reihen I, \Go{\Here-f-1-47}{47}.}
\IndexLine{0}{Aronhold'sche Systeme von Doppeltangenten II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Associirte Functionale II, \Go{\Here-f-2-510}{510}.}
\IndexLine{0}{Associirte Zahlen I, \Go{\Here-f-1-586}{586}.}
\IndexLine{0}{Auflösung von Gleichungen durch Wurzelzeichen I, \Go{\Here-f-1-595}{595}.}
\IndexLine{0}{Axen einer ternären Substitutionsgruppe II, \Go{\Here-f-2-438}{438}.}
\IndexLetter{B}
\IndexLine{0}{Basen der Functionale II, \Go{\Here-f-2-532}{532}, \Go{\Here-f-2-581}{581}.}
\IndexLine{1}{--- der Ideale II, \Go{\Here-f-2-550}{550}.}
\IndexLine{0}{Basis einer Abel'schen Gruppe II, \Go{\Here-f-2-33}{33}.}
\IndexLine{1}{--- eines algebraischen Körpers II, \Go{\Here-f-2-528}{528}.}
\IndexLine{1}{--- des natürl. Logarithmensystems II, \Go{\Here-f-2-752}{752}.}
\IndexLine{0}{Basisform eines Functionals II, \Go{\Here-f-2-535}{535}.}
\IndexLine{3}{---~---~--- von $\mathfrak{o}$ II, \Go{\Here-f-2-535}{535}.}
\IndexLine{3}{---~---~--- im quadratischen Körper II, \Go{\Here-f-2-604}{604}, \Go{\Here-f-2-608}{608}.}
\IndexLine{0}{Befreiung einer Gleichung vom zweiten Gliede I, \Go{\Here-f-1-114}{114}.}
\IndexLine{0}{Bernoulli'sche Näherungsmethode der Auflösung von Gleichungen I, \Go{\Here-f-1-341}{341}.}
\IndexLine{0}{Bertrand'scher Satz über die Grenzen des Index von Permutationsgruppen II, \Go{\Here-f-2-143}{143}.}
\IndexLine{0}{Bezout'sches Theorem I, \Go{\Here-f-1-161}{161}.}
\IndexLine{0}{Bezoutiante I, \Go{\Here-f-1-225}{225}, \Go{\Here-f-1-265}{265}.}
\IndexLine{1}{--- und Wurzelrealität I, \Go{\Here-f-1-252}{252}.}
\IndexLine{0}{Binomischer Lehrsatz I, \Go{\Here-f-1-42}{42}.}
\IndexLine{0}{Binomial-Coëfficienten I, \Go{\Here-f-1-42}{42}.}
\IndexLine{0}{Binäre Formen I, \Go{\Here-f-1-189}{189}.}
\IndexLine{1}{--- lineare Substitution II, \Go{\Here-f-2-191}{191}.}
\IndexLine{0}{Biquadratische Abel'sche Gleichungen II, \Go{\Here-f-2-110}{110}.}
\IndexLine{0}{Biquadratische Formen I, \Go{\Here-f-1-199}{199}.}
\IndexLine{1}{--- Gleichungen I, \Go{\Here-f-1-119}{119}, \Go{\Here-f-1-201}{201}, \Go{\Here-f-1-528}{528}; II, \Go{\Here-f-2-319}{319}.}
\IndexLine{1}{--- Kreistheilungskörper II, \Go{\Here-f-2-101}{101}.}
\IndexLine{0}{Bring-Jerrard'sche Form der Gleichung fünften Grades I, \Go{\Here-f-1-176}{176}, \Go{\Here-f-1-233}{233}.}
\IndexLine{0}{Brioschi'sche Normalform der Gleichung fünften Grades I, \Go{\Here-f-1-236}{236}.}
\IndexLine{0}{Brüche I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Buchstabenrechnung I, \Go{\Here-f-1-20}{20}.}
\IndexLine{0}{Budan-Fourier'sches Theorem I, \Go{\Here-f-1-299}{299}.}
\IndexLetter{C}
\IndexLine{0}{Canonische Form der ternären cubischen Form II, \Go{\Here-f-2-332}{332}.}
\IndexLine{0}{Cardanische Formel I, \Go{\Here-f-1-116}{116}.}
\IndexLine{0}{Cartesischer (Harriot'scher) Lehrsatz über die Zahl der reellen Wurzeln I, \Go{\Here-f-1-308}{308}.}
\IndexLine{0}{Casus irreducibilis der cubischen Gleichungen I, \Go{\Here-f-1-608}{608}.}
\IndexLine{0}{Cayley'scher Ausdruck der Cardanischen Formel I, \Go{\Here-f-1-118}{118}.}
\IndexLine{0}{Charaktere einer Abel'schen Gruppe II, \Go{\Here-f-2-44}{44}.}
\IndexLine{0}{Charakteristik eines Functionensystems I, \Go{\Here-f-1-285}{285}.}
\IndexLine{0}{Classen von Functionalen II, \Go{\Here-f-2-553}{553}.}
\IndexLine{2}{---~--- Idealen II, \Go{\Here-f-2-553}{553}.}
\IndexLine{2}{---~--- quadratischen Formen I, \Go{\Here-f-1-400}{400}.}
\IndexLine{2}{---~--- quadratischen Irrationalzahlen I, \Go{\Here-f-1-383}{383}.}
\IndexLine{0}{Classenzahl eines algebraischen Körpers II, \Go{\Here-f-2-554}{554}.}
\IndexLine{1}{--- im Körper der achten Einheitswurzeln II, \Go{\Here-f-2-717}{717}.}
\IndexLine{0}{Classenzahlformel II, \Go{\Here-f-2-702}{702}.}
\IndexLine{1}{--- im Kreistheilungskörper II, \Go{\Here-f-2-705}{705}.}
\IndexLine{1}{--- im reellen Kreistheilungskörper II, \Go{\Here-f-2-711}{711}.}
\IndexLine{1}{--- im Körper der $2^{\varkappa\text{ten}}$ Einheitswurzeln II, \Go{\Here-f-2-719}{719}.}
\IndexLine{0}{Classenzahlfactoren II, \Go{\Here-f-2-716}{716}.}
\IndexLine{0}{Classenzahlfactor $A$ II, \Go{\Here-f-2-722}{722}.}
\IndexLine{1}{--- $B$ II, \Go{\Here-f-2-726}{726}.}
\IndexLine{0}{Commutative Gruppen I, \Go{\Here-f-1-476}{476}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{0}{Commutative Normaltheiler einer metacyklischen Gruppe II, \Go{\Here-f-2-27}{27}.}
\IndexLine{0}{Complexe von Doppeltangenten II, \Go{\Here-f-2-357}{357}.}
\IndexLine{0}{Complexe Wurzeln (ihre Eingrenzung) I, \Go{\Here-f-1-292}{292}.}
\IndexLine{1}{--- Zahlen I, \Go{\Here-f-1-18}{18}.}
\IndexLine{2}{---~--- von Gauss I, \Go{\Here-f-1-585}{585}.}
\IndexLine{0}{Complexpaare, Complextripel II, \Go{\Here-f-2-363}{363}.}
\IndexLine{0}{Composition in einer Gruppe II, \Go{\Here-f-2-3}{3}.}
\IndexLine{1}{--- der Theile II, \Go{\Here-f-2-12}{12}.}
\IndexLine{1}{--- quadratischer Irrationalzahlen II, \Go{\Here-f-2-613}{613}.}
\IndexLine{1}{--- von Permutationen I, \Go{\Here-f-1-474}{474}.}
\IndexLine{1}{--- von Substitutionen I, \Go{\Here-f-1-470}{470}.}
\IndexLine{1}{--- linearer Substitutionen II, \Go{\Here-f-2-153}{153}.}
\IndexLine{0}{Compositionsreihe einer Gruppe II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Configuration der ternären Substitutionsgruppe $168^{\text{sten}}$ Grades II, \Go{\Here-f-2-451}{451}.}
\IndexLine{0}{Congruenz der Zahlen I, \Go{\Here-f-1-358}{358}, \Go{\Here-f-1-368}{368}; II, \Go{\Here-f-2-539}{539}.}
\IndexLine{0}{Congruenzen ersten Grades I, \Go{\Here-f-1-368}{368}.}
\IndexLine{3}{---~---~--- in algebraischen Körpern II, \Go{\Here-f-2-542}{542}.}
\IndexLine{0}{Congruenzgruppe II, \Go{\Here-f-2-250}{250}.}
\IndexLine{0}{Congruenzkörper II, \Go{\Here-f-2-245}{245}.}
\IndexLine{1}{--- zweiten Grades II, \Go{\Here-f-2-259}{259}.}
\IndexLine{0}{Congruenzwurzeln I, \Go{\Here-f-1-426}{426}.}
\IndexLine{0}{Conjugirte Functionen I, \Go{\Here-f-1-505}{505}.}
\IndexLine{1}{--- Gruppen I, \Go{\Here-f-1-506}{506}; II. 10.}
\IndexLine{1}{--- Körper I, \Go{\Here-f-1-460}{460}; II, \Go{\Here-f-2-493}{493}.}
\IndexLine{1}{--- Logarithmen II, \Go{\Here-f-2-672}{672}.}
\IndexLine{1}{--- Pole einer linearen Substitutionsgruppe II, \Go{\Here-f-2-201}{201}.}
\IndexLine{0}{Constanz der Indexreihe II, \Go{\Here-f-2-18}{18}.}
\IndexLine{0}{Contragradiente Gruppen II, \Go{\Here-f-2-480}{480}.}
\IndexLine{1}{--- Transformationen II, \Go{\Here-f-2-157}{157}, \Go{\Here-f-2-478}{478}.}
\IndexLine{0}{Contravarianten II, \Go{\Here-f-2-480}{480}.}
\IndexLine{0}{Covarianten I, \Go{\Here-f-1-187}{187}.}
\IndexLine{1}{--- der ternären Formen II, \Go{\Here-f-2-327}{327}.}
\IndexLine{1}{--- der ternären cubischen Formen II, \Go{\Here-f-2-333}{333}.}
\IndexLine{0}{Cubische Abel'sche Gleichungen I, \Go{\Here-f-1-107}{107}.}
\IndexLine{1}{--- Formen, binäre I, \Go{\Here-f-1-192}{192}.}
\IndexLine{2}{---~--- ternäre II, \Go{\Here-f-2-331}{331}.}
\IndexLine{1}{--- Gleichungen I, \Go{\Here-f-1-116}{116}, \Go{\Here-f-1-522}{522}.}
\IndexLine{2}{---~--- trigonometrische Lösung I, \Go{\Here-f-1-349}{349}.}
\IndexLine{1}{--- Kreistheilungskörper II, \Go{\Here-f-2-93}{93}.}
\IndexLine{0}{Curven, algebraische II, \Go{\Here-f-2-324}{324}.}
\IndexLine{0}{Cyklische Functionen I, \Go{\Here-f-1-531}{531}, \Go{\Here-f-1-538}{538}.}
\IndexLine{1}{--- Gleichungen I, \Go{\Here-f-1-538}{538}.}
\IndexLine{1}{--- Gruppen I, \Go{\Here-f-1-476}{476}.}
\IndexLine{2}{---~--- linearer Substitutionen II, \Go{\Here-f-2-209}{209}.}
\IndexLine{0}{Cyklische Gruppen im Congruenzkörper II, \Go{\Here-f-2-269}{269}, \Go{\Here-f-2-275}{275}.}
\IndexLine{1}{--- Permutationen I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-493}{493}.}
\IndexLetter{D}
\IndexLine{0}{Dedekind'sche Ideale II, \Go{\Here-f-2-547}{547}.}
\IndexLine{0}{Dedekind'scher Satz über die Körperdiscriminante II, \Go{\Here-f-2-578}{578}.}
\IndexLine{0}{Derivirte Functionen I, \Go{\Here-f-1-51}{51}.}
\IndexLine{0}{Derivirte eines Productes I, \Go{\Here-f-1-54}{54}.}
\IndexLine{1}{--- von Functionen mehrerer Veränderlichen I, \Go{\Here-f-1-59}{59}.}
\IndexLine{0}{Determinanten I, \Go{\Here-f-1-68}{68}.}
\IndexLine{1}{--- geränderte I, \Go{\Here-f-1-81}{81}.}
\IndexLine{1}{--- aus Unterdeterminanten I, \Go{\Here-f-1-97}{97}.}
\IndexLine{0}{Determinante eines Systems linearer Gleichungen I, \Go{\Here-f-1-84}{84}.}
\IndexLine{1}{--- einer quadratischen Form I, \Go{\Here-f-1-180}{180}.}
\IndexLine{0}{Dichte Mengen I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Diëdergruppe II, \Go{\Here-f-2-210}{210}.}
\IndexLine{1}{--- im Congruenzkörper II, \Go{\Here-f-2-276}{276}.}
\IndexLine{0}{Differentialquotienten I, \Go{\Here-f-1-54}{54}, \Go{\Here-f-1-60}{60}.}
\IndexLine{0}{Differenzen I, \Go{\Here-f-1-46}{46}.}
\IndexLine{0}{Differenzenproduct der $m^{\text{ten}}$ Einheitswurzeln I, \Go{\Here-f-1-423}{423}.}
\IndexLine{0}{Dirichlet'scher Satz über die Einheiten II, \Go{\Here-f-2-670}{670}.}
\IndexLine{0}{Discrete Mengen I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Discriminante I, \Go{\Here-f-1-150}{150}.}
\IndexLine{1}{--- der cubischen Form I, \Go{\Here-f-1-37}{37}, \Go{\Here-f-1-153}{153}, \Go{\Here-f-1-193}{193}.}
\IndexLine{1}{--- der biquadratischen Form I, \Go{\Here-f-1-155}{155}, \Go{\Here-f-1-200}{200}.}
\IndexLine{1}{--- der quadratischen Irrationalzahlen I, \Go{\Here-f-1-378}{378}; II, \Go{\Here-f-2-602}{602}.}
\IndexLine{1}{--- der Kreistheilungsgleichung für einen Primzahlgrad I, \Go{\Here-f-1-421}{421}.}
\IndexLine{1}{--- einer algebraischen Curve II, \Go{\Here-f-2-325}{325}.}
\IndexLine{1}{--- eines algebraischen Körpers II, \Go{\Here-f-2-529}{529}.}
\IndexLine{1}{--- des Kreistheilungskörpers II, \Go{\Here-f-2-619}{619}. 643.}
\IndexLine{0}{Discriminanten in einem algebraischen Körper II, \Go{\Here-f-2-528}{528}.}
\IndexLine{0}{Discriminantenfläche I, \Go{\Here-f-1-249}{249}.}
\IndexLine{0}{Division von Zahlen I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- ganzer Functionen I, \Go{\Here-f-1-28}{28}.}
\IndexLine{0}{Divisoren einer Abel'schen Gruppe II, \Go{\Here-f-2-48}{48}.}
\IndexLine{1}{--- einer Gruppe I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-501}{501}; II, \Go{\Here-f-2-7}{7}.}
\IndexLine{0}{Drehungen II, \Go{\Here-f-2-186}{186}.}
\IndexLine{0}{Drehungsgruppe II, \Go{\Here-f-2-189}{189}.}
\IndexLine{0}{Dreieckscoordinaten II, \Go{\Here-f-2-322}{322}.}
\IndexLine{0}{Doppelpunkte einer Curve II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Doppeltangenten II, \Go{\Here-f-2-327}{327}.}
\IndexLine{1}{--- einer Curve vierter Ordnung II, \Go{\Here-f-2-351}{351}.}
\IndexLine{0}{Durchschnitt von Gruppen I, \Go{\Here-f-1-510}{510}; II, \Go{\Here-f-2-9}{9}.}
\IndexLetter{E}
\IndexLine{0}{Eigentliche und uneigentliche Aequivalenz I, \Go{\Here-f-1-371}{371}.}
\IndexLine{0}{Eigentliche und uneigentliche orthogonale Substitutionen II, \Go{\Here-f-2-195}{195}.}
\IndexLine{0}{Einfache Gruppen I, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-136}{136}.}
\IndexLine{2}{---~--- $60^{\text{sten}}$ Grades II, \Go{\Here-f-2-138}{138}.}
\IndexLine{1}{--- Abel'sche Körper II, \Go{\Here-f-2-649}{649}.}
\IndexLine{0}{Einfachheit der alternirenden Gruppe I, \Go{\Here-f-1-600}{600}.}
\IndexLine{2}{---~--- Congruenzgruppen II, \Go{\Here-f-2-254}{254}.}
\IndexLine{0}{Einheit einer Gruppe II, \Go{\Here-f-2-5}{5}.}
\IndexLine{0}{Einheiten I, \Go{\Here-f-1-399}{399}.}
\IndexLine{1}{--- im Körper $R(i)$ I, \Go{\Here-f-1-586}{586}.}
\IndexLine{1}{--- in algebraischen Körpern II, \Go{\Here-f-2-510}{510}.}
\IndexLine{1}{--- im reellen Kreistheilungskörper II, \Go{\Here-f-2-645}{645}.}
\IndexLine{1}{--- im Körper der achten Einheitswurzeln II, \Go{\Here-f-2-718}{718}.}
\IndexLine{1}{--- unabhängige II, \Go{\Here-f-2-677}{677}.}
\IndexLine{1}{--- Fundamentalsystem II, \Go{\Here-f-2-682}{682}.}
\IndexLine{0}{Einheitswurzeln I, \Go{\Here-f-1-114}{114}, \Go{\Here-f-1-408}{408}.}
\IndexLine{1}{--- dritte I, \Go{\Here-f-1-118}{118}.}
\IndexLine{1}{--- primitive I, \Go{\Here-f-1-411}{411}.}
\IndexLine{1}{--- in den Kreistheilungskörpern II, \Go{\Here-f-2-638}{638}.}
\IndexLine{1}{--- im Congruenzkörper II, \Go{\Here-f-2-260}{260}.}
\IndexLine{0}{Elimination aus linearen Gleichungen I, \Go{\Here-f-1-87}{87}.}
\IndexLine{1}{--- aus höheren Gleichungen I, \Go{\Here-f-1-157}{157}, \Go{\Here-f-1-159}{159}.}
\IndexLine{1}{--- aus mehreren Gleichungen I, \Go{\Here-f-1-161}{161}.}
\IndexLine{0}{Endgleichung I, \Go{\Here-f-1-157}{157}.}
\IndexLine{0}{Endliche Gruppen II, \Go{\Here-f-2-4}{4}.}
\IndexLine{2}{---~--- linearer Substitutionen II, \Go{\Here-f-2-195}{195}.}
\IndexLine{0}{Endlichkeit des Invariantensystems einer linearen Gruppe II, \Go{\Here-f-2-169}{169}.}
\IndexLine{0}{Entgegengesetzte Elemente einer Gruppe II, \Go{\Here-f-2-5}{5}.}
\IndexLine{0}{Euler's Theorem über homogene Functionen I, \Go{\Here-f-1-62}{62}.}
\IndexLine{0}{Exponentensystem von Einheiten II, \Go{\Here-f-2-679}{679}.}
\IndexLine{0}{Exponentensystem von Zahlen II, \Go{\Here-f-2-685}{685}.}
\IndexLine{0}{Exponentialfunctionen II, \Go{\Here-f-2-752}{752}.}
\IndexLetter{F}
\IndexLine{0}{Factoren ganzer Functionen I, \Go{\Here-f-1-39}{39}, \Go{\Here-f-1-103}{103}.}
\IndexLine{1}{--- der natürlichen Primzahlen in algebraischen Körpern II, \Go{\Here-f-2-576}{576}.}
\IndexLine{0}{Fermat'scher Lehrsatz I, \Go{\Here-f-1-427}{427}; II, \Go{\Here-f-2-55}{55}.}
\IndexLine{2}{---~--- im Congruenzkörper II, \Go{\Here-f-2-247}{247}.}
\IndexLine{2}{---~--- in algebraischen Körpern II, \Go{\Here-f-2-544}{544}.}
\IndexLine{0}{Formen I, \Go{\Here-f-1-58}{58}.}
\IndexLine{0}{Formenproblem der linearen Substitutionsgruppe II, \Go{\Here-f-2-175}{175}.}
\IndexLine{0}{Formensystem der cubischen Form I, \Go{\Here-f-1-196}{196}.}
\IndexLine{1}{--- der biquadratischen Form I, \Go{\Here-f-1-203}{203}, \Go{\Here-f-1-206}{206}.}
\IndexLine{0}{Functionen, ganze I, \Go{\Here-f-1-23}{23}.}
\IndexLine{2}{---~--- Zerlegung in lineare Factoren I, \Go{\Here-f-1-103}{103}.}
\IndexLine{2}{---~--- Zerlegung in Primfunctionen I, \Go{\Here-f-1-164}{164}, \Go{\Here-f-1-452}{452}; II, \Go{\Here-f-2-495}{495}.}
\IndexLine{1}{--- homogene I, \Go{\Here-f-1-56}{56}.}
\IndexLine{1}{--- in einem Körper I, \Go{\Here-f-1-452}{452}; II, \Go{\Here-f-2-520}{520}.}
\IndexLine{0}{Functionencongruenzen II, \Go{\Here-f-2-243}{243}.}
\IndexLine{0}{Functionaldeterminanten I, \Go{\Here-f-1-185}{185}.}
\IndexLine{0}{Functionale II, \Go{\Here-f-2-499}{499}.}
\IndexLine{0}{Functionalclassen II, \Go{\Here-f-2-552}{552}.}
\IndexLine{0}{Frobenius'sche Sätze über Gruppen II, \Go{\Here-f-2-129}{129}, \Go{\Here-f-2-134}{134}.}
\IndexLine{0}{Fundamentalsatz der Algebra I, \Go{\Here-f-1-121}{121}, \Go{\Here-f-1-127}{127}, \Go{\Here-f-1-296}{296}.}
\IndexLine{0}{Fundamentalsysteme von Einheiten II, \Go{\Here-f-2-681}{681}.}
\IndexLine{1}{--- von Normaleinheiten II, \Go{\Here-f-2-731}{731}.}
\IndexLetter{G}
\IndexLine{0}{Galois'sche Gruppe I, \Go{\Here-f-1-477}{477}, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- Resolventen I, \Go{\Here-f-1-467}{467}.}
\IndexLine{1}{--- Körper I, \Go{\Here-f-1-465}{465}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Ganze Functionen von einer Veränderlichen I, \Go{\Here-f-1-23}{23}.}
\IndexLine{2}{---~--- von mehreren Veränderlichen I, \Go{\Here-f-1-24}{24}.}
\IndexLine{2}{---~--- in einem Körper II, \Go{\Here-f-2-520}{520}.}
\IndexLine{1}{--- algebraische Zahlen, II, \Go{\Here-f-2-491}{491}.}
\IndexLine{1}{--- Functionale II, \Go{\Here-f-2-504}{504}.}
\IndexLine{0}{Gauss'sche Summen I, \Go{\Here-f-1-575}{575}.}
\IndexLine{0}{Gebrochene Functionen I, \Go{\Here-f-1-32}{32}.}
\IndexLine{0}{Geordnete Mengen I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Gewicht einer Invariante I, \Go{\Here-f-1-187}{187}.}
\IndexLine{0}{Gitter II, \Go{\Here-f-2-561}{561}.}
\IndexLine{0}{Gleichungen I, \Go{\Here-f-1-101}{101}.}
\IndexLine{1}{--- lineare homogene I, \Go{\Here-f-1-81}{81}.}
\IndexLine{2}{---~--- unhomogene I, \Go{\Here-f-1-89}{89}.}
\IndexLine{1}{--- dritten Grades I, \Go{\Here-f-1-116}{116}, \Go{\Here-f-1-118}{118}, \Go{\Here-f-1-522}{522}.}
\IndexLine{1}{--- vierten Grades I, \Go{\Here-f-1-119}{119}, \Go{\Here-f-1-201}{201}, \Go{\Here-f-1-528}{528}.}
\IndexLine{1}{--- fünften Grades I, \Go{\Here-f-1-233}{233}, \Go{\Here-f-1-621}{621}; II, \Go{\Here-f-2-404}{404}.}
\IndexLine{1}{--- siebenten Grades II, \Go{\Here-f-2-476}{476}, \Go{\Here-f-2-481}{481}.}
\IndexLine{0}{Grad einer Gruppe I, \Go{\Here-f-1-472}{472}, \Go{\Here-f-1-475}{475}; II, \Go{\Here-f-2-4}{4}.}
\IndexLine{1}{--- eines Elementes einer Gruppe II, \Go{\Here-f-2-10}{10}.}
\IndexLine{1}{--- einer Permutation I, \Go{\Here-f-1-500}{500}.}
\IndexLine{1}{--- eines Primideals und Primfunctionals II, \Go{\Here-f-2-516}{516}.}
\IndexLine{0}{Gräffe'sche Methode der genäherten Auflösung einer Gleichung I, \Go{\Here-f-1-344}{344}.}
\IndexLine{0}{Grenzen I, \Go{\Here-f-1-121}{121}.}
\IndexLine{0}{Grösster gemeinschaftlicher Theiler von Zahlen I, \Go{\Here-f-1-2}{2}.}
\IndexLine{3}{---~---~--- von ganzen Functionen I, \Go{\Here-f-1-34}{34}.}
\IndexLine{3}{---~---~--- von Gruppen I, \Go{\Here-f-1-510}{510}.}
\IndexLine{3}{---~---~--- von Functionalen II, \Go{\Here-f-2-512}{512}, \Go{\Here-f-2-519}{519}.}
\IndexLine{0}{Grösster Normaltheiler einer Gruppe II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Grundcurve der Gruppe $G_{168}$ II, \Go{\Here-f-2-456}{456}.}
\IndexLine{0}{Grundformen der Polyëdergruppen II, \Go{\Here-f-2-205}{205}.}
\IndexLine{2}{---~--- cyklischen Gruppen II, \Go{\Here-f-2-210}{210}.}
\IndexLine{2}{---~--- Diëdergruppen II, \Go{\Here-f-2-210}{210}.}
\IndexLine{2}{---~--- Tetraëdergruppe II, \Go{\Here-f-2-214}{214}.}
\IndexLine{2}{---~--- Octaëdergruppe II, \Go{\Here-f-2-216}{216}, \Go{\Here-f-2-218}{218}.}
\IndexLine{2}{---~--- Ikosaëdergruppe II, \Go{\Here-f-2-221}{221}, \Go{\Here-f-2-230}{230}.}
\IndexLine{0}{Grundideal II, \Go{\Here-f-2-579}{579}, \Go{\Here-f-2-593}{593}.}
\IndexLine{0}{Grundzahl eines Körpers II, \Go{\Here-f-2-529}{529}.}
\IndexLine{0}{Gruppe (allgemein) II, \Go{\Here-f-2-3}{3}.}
\IndexLine{1}{--- der Doppeltangentengleichung II, \Go{\Here-f-2-380}{380}.}
\IndexLine{1}{--- der Tripelgleichungen II, \Go{\Here-f-2-344}{344}.}
\IndexLine{1}{--- des Tetraëders II, \Go{\Here-f-2-212}{212}.}
\IndexLine{1}{--- des Octaëders II, \Go{\Here-f-2-216}{216}.}
\IndexLine{1}{--- des Ikosaëders II, \Go{\Here-f-2-220}{220}.}
\IndexLine{1}{--- einer Gleichung I, \Go{\Here-f-1-477}{477}.}
\IndexLine{1}{--- eines Normalkörpers II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- der Kreistheilungskörper II, \Go{\Here-f-2-68}{68}.}
\IndexLine{1}{--- eines Ideals im Normalkörper II, \Go{\Here-f-2-589}{589}.}
\IndexLine{1}{--- der Idealclassen II, \Go{\Here-f-2-557}{557}.}
\IndexLine{1}{--- $168^{\text{sten}}$ Grades II, \Go{\Here-f-2-282}{282}, \Go{\Here-f-2-433}{433}.}
\IndexLine{0}{Gruppen, Abel'sche I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-536}{536}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{1}{--- endliche II, \Go{\Here-f-2-4}{4}.}
\IndexLine{1}{--- von Permutationen I, \Go{\Here-f-1-475}{475}.}
\IndexLine{1}{--- von Substitutionen I, \Go{\Here-f-1-472}{472}.}
\IndexLine{1}{--- vom Grade $p^{\alpha}$ II, \Go{\Here-f-2-127}{127}.}
\IndexLine{1}{--- vom Grade $p\,q$ II, \Go{\Here-f-2-141}{141}.}
\IndexLine{1}{--- linearer Substitutionen II, \Go{\Here-f-2-152}{152}.}
\IndexLine{1}{--- orthogon. Substitutionen II, \Go{\Here-f-2-184}{184}.}
\IndexLine{1}{--- linearer gebrochener Substitutionen II, \Go{\Here-f-2-189}{189}, \Go{\Here-f-2-195}{195}.}
\IndexLine{0}{Gruppencharaktere II, \Go{\Here-f-2-44}{44}.}
\IndexLine{0}{Gruppentafel II, \Go{\Here-f-2-115}{115}.}
\IndexLetter{H}
\IndexLine{0}{Halbmetacyklische Gruppen I, \Go{\Here-f-1-616}{616}.}
\IndexLine{0}{Hauptaxen einer ternären linearen Substitution II, \Go{\Here-f-2-441}{441}.}
\IndexLine{1}{--- der Gruppe $G_{168}$ II, \Go{\Here-f-2-444}{444}.}
\IndexLine{0}{Hauptgleichung fünften Grades I, \Go{\Here-f-1-175}{175}, \Go{\Here-f-1-230}{230}.}
\IndexLine{0}{Hauptreihe II, \Go{\Here-f-2-24}{24}.}
\IndexLine{0}{Hauptunterdeterminanten I, \Go{\Here-f-1-256}{256}.}
\IndexLine{0}{Hermite's Lösung des Sturm'schen Problems I, \Go{\Here-f-1-280}{280}.}
\IndexLine{0}{Hesse'sche Curve II, \Go{\Here-f-2-330}{330}.}
\IndexLine{1}{--- Determinante I, \Go{\Here-f-1-186}{186}.}
\IndexLine{0}{Hesse-Cayley'sche Bezeichnung der Doppeltangenten II, \Go{\Here-f-2-369}{369}.}
\IndexLine{0}{Hilbert'scher Satz II, \Go{\Here-f-2-165}{165}.}
\IndexLine{0}{Homogene Functionen I, \Go{\Here-f-1-56}{56}.}
\IndexLetter{I}
\IndexLine{0}{Ideale II, \Go{\Here-f-2-547}{547}.}
\IndexLine{0}{Ideale Zahlen nach Kummer II, \Go{\Here-f-2-551}{551}.}
\IndexLine{0}{Identische Gruppe I, \Go{\Here-f-1-496}{496}.}
\IndexLine{1}{--- Substitution II, \Go{\Here-f-2-152}{152}.}
\IndexLine{0}{Ikosaëdergleichung II, \Go{\Here-f-2-232}{232}, \Go{\Here-f-2-418}{418}.}
\IndexLine{0}{Ikosaëdergruppe II, \Go{\Here-f-2-220}{220}, \Go{\Here-f-2-279}{279}.}
\IndexLine{0}{Ikosaëderinvarianten II, \Go{\Here-f-2-232}{232}.}
\IndexLine{0}{Ikosaëderresolventen II, \Go{\Here-f-2-422}{422}, \Go{\Here-f-2-426}{426}.}
\IndexLine{0}{Imaginäre Zahlen I, \Go{\Here-f-1-17}{17}.}
\IndexLine{0}{Imaginäre Form der linearen Congruenzgruppe II, \Go{\Here-f-2-266}{266}.}
\IndexLine{0}{Imaginärer Congruenzkörper zweiten Grades II, \Go{\Here-f-2-259}{259}.}
\IndexLine{0}{Imaginäre quadratische Irrationalzahlen I, \Go{\Here-f-1-379}{379}.}
\IndexLine{0}{Imprimitive Gruppen I, \Go{\Here-f-1-483}{483}, \Go{\Here-f-1-516}{516}.}
\IndexLine{1}{--- Körper I, \Go{\Here-f-1-460}{460}, \Go{\Here-f-1-483}{483}.}
\IndexLine{0}{Index einer Invariante II, \Go{\Here-f-2-163}{163}.}
\IndexLine{1}{--- eines Theilers einer Gruppe I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{0}{Indexmoduln II, \Go{\Here-f-2-61}{61}.}
\IndexLine{0}{Indexreihe einer Gruppe II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Indices I, \Go{\Here-f-1-431}{431}.}
\IndexLine{1}{--- der Elemente einer Gruppe II, \Go{\Here-f-2-44}{44}.}
\IndexLine{1}{--- nach einer ungeraden Primzahlpotenz II, \Go{\Here-f-2-54}{54}.}
\IndexLine{1}{--- nach einer Potenz von 2 II, \Go{\Here-f-2-58}{58}.}
\IndexLine{1}{--- nach einem zusammengesetzten Modul II, \Go{\Here-f-2-60}{60}.}
\IndexLine{0}{Inflexionspunkte II, \Go{\Here-f-2-326}{326}.}
\IndexLine{1}{--- einer Curve dritter Ordnung II, \Go{\Here-f-2-331}{331}.}
\IndexLine{0}{Interpolation I, \Go{\Here-f-1-44}{44}, \Go{\Here-f-1-98}{98}, \Go{\Here-f-1-331}{331}.}
\IndexLine{0}{Intransitive Gruppen I, \Go{\Here-f-1-482}{482}.}
\IndexLine{1}{--- Normaltheiler I, \Go{\Here-f-1-520}{520}.}
\IndexLine{0}{Invarianten I, \Go{\Here-f-1-186}{186}.}
\IndexLine{1}{--- der binären cubischen Form I, \Go{\Here-f-1-193}{193}.}
\IndexLine{3}{---~---~--- biquadratischen Form I, \Go{\Here-f-1-200}{200}, \Go{\Here-f-1-206}{206}.}
\IndexLine{1}{--- einer Abel'schen Gruppe II, \Go{\Here-f-2-42}{42}.}
\IndexLine{1}{--- endlicher Gruppen linearer Substitutionen II, \Go{\Here-f-2-161}{161}.}
\IndexLine{1}{--- absolute und relative II, \Go{\Here-f-2-162}{162}, \Go{\Here-f-2-177}{177}.}
\IndexLine{1}{--- im weiteren Sinne II, \Go{\Here-f-2-179}{179}.}
\IndexLine{1}{--- der ternären Formen II, \Go{\Here-f-2-328}{328}.}
\IndexLine{1}{--- der Curven dritter Ordnung II, \Go{\Here-f-2-337}{337}.}
\IndexLine{1}{--- der Gruppe $G_{168}$ II, \Go{\Here-f-2-453}{453}, \Go{\Here-f-2-461}{461}.}
\IndexLine{0}{Invariantencurven II, \Go{\Here-f-2-454}{454}.}
\IndexLine{0}{Inverse Substitution II, \Go{\Here-f-2-155}{155}.}
\IndexLine{0}{Irrationale Verhältnisse I, \Go{\Here-f-1-10}{10}.}
\IndexLine{1}{--- Zahlen I, \Go{\Here-f-1-12}{12}, \Go{\Here-f-1-370}{370}.}
\IndexLine{0}{Irreducibilität I, \Go{\Here-f-1-453}{453}.}
\IndexLine{1}{--- reiner Gleichungen I, \Go{\Here-f-1-607}{607}.}
\IndexLine{1}{--- der Kreistheilungsgleichung I, \Go{\Here-f-1-417}{417}; II, \Go{\Here-f-2-768}{768}.}
\IndexLine{0}{Isomorphe Gruppen I, \Go{\Here-f-1-477}{477}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{0}{Isomorphismus (mehrstufiger) II, \Go{\Here-f-2-15}{15}.}
\IndexLetter{J}
\IndexLine{0}{Jacobi's Abschätzung der Zahl der Wurzeln zwischen zwei Grenzen I, \Go{\Here-f-1-311}{311}.}
\IndexLine{0}{Jordan'scher Satz über zusammengesetzte Gruppen II, \Go{\Here-f-2-18}{18}.}
\IndexLetter{K}
\IndexLine{0}{Kettenbrüche I, \Go{\Here-f-1-358}{358}.}
\IndexLine{1}{--- für äquivalente Zahlen I, \Go{\Here-f-1-374}{374}.}
\IndexLine{0}{Ketten von Hauptunterdeterminanten I, \Go{\Here-f-1-257}{257}.}
\IndexLine{1}{--- Sturm'sche I, \Go{\Here-f-1-272}{272}.}
\IndexLine{0}{Kleinstes gemeinschaftliches Vielfaches von Zahlen I, \Go{\Here-f-1-3}{3}.}
\IndexLine{3}{---~---~--- von Functionalen II, \Go{\Here-f-2-519}{519}.}
\IndexLine{3}{---~---~--- von Gruppen II, \Go{\Here-f-2-29}{29}.}
\IndexLine{0}{Körper I, \Go{\Here-f-1-449}{449}; II, \Go{\Here-f-2-493}{493}.}
\IndexLine{0}{Kugelfunctionen I, \Go{\Here-f-1-273}{273}.}
\IndexLine{0}{Kummer'sches Theorem über die Resolventen II, \Go{\Here-f-2-632}{632}.}
\IndexLine{0}{Kreistheilungsgleichung I, \Go{\Here-f-1-422}{422}, \Go{\Here-f-1-554}{554}.}
\IndexLine{0}{Kreistheilungskörper II, \Go{\Here-f-2-67}{67}.}
\IndexLine{1}{--- von gegebener Gruppe II, \Go{\Here-f-2-79}{79}.}
\IndexLine{1}{--- vom Primzahlpotenzgrad II, \Go{\Here-f-2-617}{617}.}
\IndexLine{0}{Kreistheilungstheorie I, \Go{\Here-f-1-408}{408}, \Go{\Here-f-1-554}{554}.}
\IndexLine{0}{Krystallographische Gruppen II, \Go{\Here-f-2-241}{241}.}
\IndexLetter{L}
\IndexLine{0}{Lagrange'scher Satz über Functionen, die die Permutationen einer Gruppe gestatten I, \Go{\Here-f-1-508}{508}.}
\IndexLine{0}{Laguerre'sche Sätze über Gleichungen mit nur reellen Wurzeln I, \Go{\Here-f-1-322}{322}.}
\IndexLine{0}{Legendre'sches Symbol I, \Go{\Here-f-1-441}{441}.}
\IndexLine{0}{Lineare Congruenzgruppen I, \Go{\Here-f-1-611}{611}; II, \Go{\Here-f-2-250}{250}, \Go{\Here-f-2-302}{302}.}
\IndexLine{2}{---~--- homogene II, \Go{\Here-f-2-303}{303}.}
\IndexLine{2}{---~--- reelle II, \Go{\Here-f-2-261}{261}.}
\IndexLine{2}{---~--- imaginäre Form II, \Go{\Here-f-2-266}{266}.}
\IndexLine{2}{---~--- vom Grade 168 II, \Go{\Here-f-2-282}{282}.}
\IndexLine{2}{---~--- binäre für den Modul 3 II, \Go{\Here-f-2-305}{305}.}
\IndexLine{2}{---~--- ternäre für den Modul 2 II, \Go{\Here-f-2-306}{306}.}
\IndexLine{1}{--- gebrochene Substitutionen II, \Go{\Here-f-2-189}{189}.}
\IndexLine{1}{--- Functionen I, \Go{\Here-f-1-30}{30}.}
\IndexLine{1}{--- Gleichungen I, \Go{\Here-f-1-81}{81}.}
\IndexLine{1}{--- Transformation I, \Go{\Here-f-1-178}{178}.}
\IndexLine{1}{--- Substitutionen I, \Go{\Here-f-1-178}{178}, \Go{\Here-f-1-371}{371}; II, \Go{\Here-f-2-151}{151}.}
\IndexLine{0}{Lüroth'scher Satz II, \Go{\Here-f-2-404}{404}.}
\IndexLetter{M}
\IndexLine{0}{Mannigfaltigkeit I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Matrix I, \Go{\Here-f-1-82}{82}.}
\IndexLine{0}{Menge I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Messbare Menge I, \Go{\Here-f-1-8}{8}.}
\IndexLine{0}{Metacyklische Gleichungen I, \Go{\Here-f-1-597}{597}; II, \Go{\Here-f-2-292}{292}.}
\IndexLine{2}{---~--- vom Primzahlgrad I, \Go{\Here-f-1-609}{609}.}
\IndexLine{2}{---~--- fünften Grades I, \Go{\Here-f-1-621}{621}, \Go{\Here-f-1-648}{648}.}
\IndexLine{2}{---~--- sechsten Grades II, \Go{\Here-f-2-296}{296}.}
\IndexLine{2}{---~--- achten Grades II, \Go{\Here-f-2-314}{314}.}
\IndexLine{2}{---~--- neunten Grades II, \Go{\Here-f-2-305}{305}.}
\IndexLine{0}{Metacyklische Gruppen I, \Go{\Here-f-1-598}{598}; II, \Go{\Here-f-2-27}{27}.}
\IndexLine{1}{--- Functionen I, \Go{\Here-f-1-617}{617}, \Go{\Here-f-1-635}{635}.}
\IndexLine{0}{Minimalbasis eines Körpers II, \Go{\Here-f-2-529}{529}.}
\IndexLine{1}{--- des Kreistheilungskörpers II, \Go{\Here-f-2-620}{620}.}
\IndexLine{1}{--- eines quadratischen Körpers II, \Go{\Here-f-2-603}{603}.}
\IndexLine{0}{Minimum I, \Go{\Here-f-1-122}{122}.}
\IndexLine{1}{--- einer quadratischen Form II, \Go{\Here-f-2-559}{559}.}
\IndexLine{1}{--- der Grundzahl eines Körpers II, \Go{\Here-f-2-569}{569}.}
\IndexLine{0}{Modul I, \Go{\Here-f-1-358}{358}.}
\IndexLine{0}{Multiplicative Substitutionen II, \Go{\Here-f-2-152}{152}.}
\IndexLine{0}{Multiplication von Zahlen I, \Go{\Here-f-1-14}{14}.}
\IndexLine{1}{--- von Determinanten I, \Go{\Here-f-1-92}{92}.}
\IndexLine{1}{--- trigonometrischer Functionen I, \Go{\Here-f-1-433}{433}.}
\IndexLetter{N}
\IndexLine{0}{Näherungsbrüche eines Kettenbruches I, \Go{\Here-f-1-362}{362}.}
\IndexLine{0}{Näherungsmethode zur Berechnung von Gleichungswurzeln durch die regula falsi I, \Go{\Here-f-1-331}{331}.}
\IndexLine{1}{--- zur Berechnung von Gleichungswurzeln von Daniell Bernoulli I, \Go{\Here-f-1-341}{341}.}
\IndexLine{1}{--- Gräffe I, \Go{\Here-f-1-344}{344}.}
\IndexLine{1}{--- Newton I, \Go{\Here-f-1-335}{335}.}
\IndexLine{1}{--- durch Kettenbrüche I, \Go{\Here-f-1-401}{401}.}
\IndexLine{0}{Näherungsmethode zur Auflösung trinomischer Gleichungen I, \Go{\Here-f-1-352}{352}.}
\IndexLine{0}{Natürliche Irrationalitäten I, \Go{\Here-f-1-516}{516}.}
\IndexLine{0}{Nebengruppen I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{0}{Negative Zahlen I, \Go{\Here-f-1-16}{16}.}
\IndexLine{0}{Neunte Einheitswurzeln I, \Go{\Here-f-1-582}{582}.}
\IndexLine{0}{Newton'sche Formeln für die Potenzsummen I, \Go{\Here-f-1-142}{142}.}
\IndexLine{0}{Newton'sche Regel für die Wurzelabschätzung I, \Go{\Here-f-1-305}{305}.}
\IndexLine{0}{Nichtmetacyklische Gleichungen I, \Go{\Here-f-1-603}{603}.}
\IndexLine{0}{Norm I, \Go{\Here-f-1-461}{461}; II, \Go{\Here-f-2-494}{494}, \Go{\Here-f-2-498}{498}.}
\IndexLine{1}{--- absolute II, \Go{\Here-f-2-502}{502}, \Go{\Here-f-2-538}{538}.}
\IndexLine{1}{--- der Gauss'schen complexen Zahlen I, \Go{\Here-f-1-586}{586}.}
\IndexLine{1}{--- eines Ideals II, \Go{\Here-f-2-551}{551}.}
\IndexLine{1}{--- eines Körpers I, \Go{\Here-f-1-465}{465}.}
\IndexLine{1}{--- einer quadratischen Irrationalzahl I, \Go{\Here-f-1-377}{377}.}
\IndexLine{0}{Normaleinheiten im Kreistheilungskörper II, \Go{\Here-f-2-729}{729}.}
\IndexLine{0}{Normalformen der linearen Substitutionsgruppen II, \Go{\Here-f-2-181}{181}.}
\IndexLine{0}{Normalgleichung I, \Go{\Here-f-1-465}{465}.}
\IndexLine{0}{Normalkörper I, \Go{\Here-f-1-464}{464}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Normaltheiler einer Gruppe I, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-11}{11}.}
\IndexLine{0}{Null I, \Go{\Here-f-1-16}{16}.}
\IndexLetter{O}
\IndexLine{0}{Obere Grenze für die Wurzeln I, \Go{\Here-f-1-316}{316}.}
\IndexLine{0}{Octaëdergruppe II. 216.}
\IndexLine{1}{--- im Congruenzkörper II, \Go{\Here-f-2-277}{277}.}
\IndexLine{0}{Orthogonale Substitution II, \Go{\Here-f-2-184}{184}.}
\IndexLetter{P}
\IndexLine{0}{Partialdiscriminante II, \Go{\Here-f-2-597}{597}.}
\IndexLine{0}{Partialgrundideal II, \Go{\Here-f-2-585}{585}, \Go{\Here-f-2-597}{597}.}
\IndexLine{0}{Partialnorm II, \Go{\Here-f-2-584}{584}.}
\IndexLine{0}{Partialspur II, \Go{\Here-f-2-585}{585}.}
\IndexLine{0}{Partialresolventen I, \Go{\Here-f-1-512}{512}.}
\IndexLine{0}{Pell'sche Gleichung I, \Go{\Here-f-1-395}{395}.}
\IndexLine{0}{Periode einer Permutation I, \Go{\Here-f-1-500}{500}.}
\IndexLine{0}{Perioden der Kreistheilung I, \Go{\Here-f-1-557}{557}, \Go{\Here-f-1-579}{579}; II, \Go{\Here-f-2-74}{74}.}
\IndexLine{1}{--- der Wurzeln einer cyklischen Gleichung I, \Go{\Here-f-1-545}{545}.}
\IndexLine{1}{--- der reducirten Zahlen I, \Go{\Here-f-1-388}{388}.}
\IndexLine{0}{Periodische Kettenbrüche I, \Go{\Here-f-1-387}{387}.}
\IndexLine{0}{Permutationen I, \Go{\Here-f-1-64}{64}, \Go{\Here-f-1-473}{473}, \Go{\Here-f-1-500}{500}.}
\IndexLine{1}{--- ihre analytische Darstellung I, \Go{\Here-f-1-613}{613}; II, \Go{\Here-f-2-299}{299}.}
\IndexLine{1}{--- erster und zweiter Art I, \Go{\Here-f-1-65}{65}, \Go{\Here-f-1-496}{496}.}
\IndexLine{0}{Permutationsgruppen I, \Go{\Here-f-1-475}{475}, \Go{\Here-f-1-489}{489}; II, \Go{\Here-f-2-117}{117}.}
\IndexLine{1}{--- $168^{\text{sten}}$ Grades von sieben Ziffern II, \Go{\Here-f-2-473}{473}.}
\IndexLine{0}{Polaren I, \Go{\Here-f-1-188}{188}.}
\IndexLine{0}{Pole linearer gebrochener Substitutionen II, \Go{\Here-f-2-196}{196}.}
\IndexLine{1}{--- einer Gruppe II, \Go{\Here-f-2-198}{198}.}
\IndexLine{3}{---~---~--- im Congruenzkörper II, \Go{\Here-f-2-274}{274}.}
\IndexLine{1}{--- einer ternären Gruppe II, \Go{\Here-f-2-438}{438}.}
\IndexLine{0}{Polyëdergruppen II, \Go{\Here-f-2-202}{202}.}
\IndexLine{1}{--- der zweiten Art II, \Go{\Here-f-2-234}{234}.}
\IndexLine{1}{--- im Congruenzkörper II, \Go{\Here-f-2-273}{273}.}
\IndexLine{0}{Polynomialcoëfficienten I, \Go{\Here-f-1-51}{51}.}
\IndexLine{0}{Polynomischer Lehrsatz I, \Go{\Here-f-1-50}{50}.}
\IndexLine{0}{Positive Einheiten im Kreistheilungskörper II, \Go{\Here-f-2-742}{742}.}
\IndexLine{0}{Potenzreste I, \Go{\Here-f-1-430}{430}.}
\IndexLine{0}{Potenzsummen I, \Go{\Here-f-1-140}{140}.}
\IndexLine{0}{Primäre Theiler eines Kreistheilungskörpers II, \Go{\Here-f-2-71}{71}.}
\IndexLine{2}{---~--- einer Abel'schen Gruppe II, \Go{\Here-f-2-72}{72}.}
\IndexLine{0}{Primfactoren der Zahlen eines algebraischen Körpers II, \Go{\Here-f-2-523}{523}.}
\IndexLine{1}{--- der natürlichen Primzahlen II, \Go{\Here-f-2-576}{576}.}
\IndexLine{1}{--- der Kreistheilungsresolventen II, \Go{\Here-f-2-635}{635}.}
\IndexLine{0}{Primfunctionale II, \Go{\Here-f-2-515}{515}, \Go{\Here-f-2-576}{576}.}
\IndexLine{1}{--- relative II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Primideale II, \Go{\Here-f-2-550}{550}.}
\IndexLine{1}{--- im quadratischen Körper II, \Go{\Here-f-2-604}{604}.}
\IndexLine{1}{--- im relativ normalen Körper II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- in den Theilern eines Normalkörpers II, \Go{\Here-f-2-599}{599}.}
\IndexLine{1}{--- in den Kreistheilungskörpern II, \Go{\Here-f-2-619}{619}, \Go{\Here-f-2-622}{622}.}
\IndexLine{1}{--- im reellen Kreistheilungskörper II, \Go{\Here-f-2-643}{643}.}
\IndexLine{0}{Primitive Congruenzwurzeln I, \Go{\Here-f-1-428}{428}; II, \Go{\Here-f-2-546}{546}.}
\IndexLine{1}{--- Einheitswurzeln I, \Go{\Here-f-1-410}{410}.}
\IndexLine{1}{--- Functionen I, \Go{\Here-f-1-25}{25}; II, \Go{\Here-f-2-497}{497}.}
\IndexLine{1}{--- Wurzeln von Primzahlen I, \Go{\Here-f-1-429}{429}.}
\IndexLine{2}{---~--- von Primzahlquadraten II, \Go{\Here-f-2-57}{57}.}
\IndexLine{2}{---~--- von Primfunctionalen II, \Go{\Here-f-2-546}{546}.}
\IndexLine{2}{---~--- von Primidealen II, \Go{\Here-f-2-591}{591}.}
\IndexLine{2}{---~--- eines Congruenzkörpers II, \Go{\Here-f-2-248}{248}.}
\IndexLine{1}{--- und imprimitive Charaktere in Kreistheilungskörpern II, \Go{\Here-f-2-720}{720}.}
\IndexLine{3}{---~---~--- Gruppen I, \Go{\Here-f-1-484}{484}.}
\IndexLine{3}{---~---~--- Körper I, \Go{\Here-f-1-463}{463}.}
\IndexLine{3}{---~---~--- Formenprobleme II, \Go{\Here-f-2-180}{180}.}
\IndexLine{0}{Primzahlen I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- relative I, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- im Körper $R(i)$ I, \Go{\Here-f-1-587}{587}.}
\IndexLine{1}{--- im Körper der dritten Einheitswurzeln I, \Go{\Here-f-1-593}{593}.}
\IndexLetter{Q}
\IndexLine{0}{Quadrate im Congruenzkörper II, \Go{\Here-f-2-248}{248}.}
\IndexLine{0}{Quadratische Formen I, \Go{\Here-f-1-179}{179}.}
\IndexLine{1}{--- Gleichungen I, \Go{\Here-f-1-116}{116}.}
\IndexLine{1}{--- Irrationalzahlen I, \Go{\Here-f-1-377}{377}.}
\IndexLine{1}{--- Reste I, \Go{\Here-f-1-444}{444}.}
\IndexLine{1}{--- Körper II, \Go{\Here-f-2-601}{601}.}
\IndexLine{0}{Quadratur des Kreises II, \Go{\Here-f-2-760}{760}.}
\IndexLetter{R}
\IndexLine{0}{Rationale Wurzeln einer Gleichung I, \Go{\Here-f-1-403}{403}.}
\IndexLine{0}{Rationale Zahlen I, \Go{\Here-f-1-12}{12}.}
\IndexLine{0}{Rationales Verhältniss I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Rationalitätsbereich I, \Go{\Here-f-1-452}{452}.}
\IndexLine{0}{Raum von $n$ Dimensionen II, \Go{\Here-f-2-560}{560}.}
\IndexLine{0}{Realität der Wurzeln I, \Go{\Here-f-1-241}{241}.}
\IndexLine{3}{---~---~--- bei quadratischen und cubischen Gleichungen I, \Go{\Here-f-1-243}{243}.}
\IndexLine{3}{---~---~--- bei biquadratischen Gleichungen I, \Go{\Here-f-1-246}{246}.}
\IndexLine{3}{---~---~--- bei cyklischen Gleichungen I, \Go{\Here-f-1-551}{551}.}
\IndexLine{3}{---~---~--- bei metacykl. Gleichungen I, \Go{\Here-f-1-647}{647}.}
\IndexLine{3}{---~---~--- der Doppeltangenten einer Curve vierter Ordnung II, \Go{\Here-f-2-391}{391}.}
\IndexLine{0}{Realitätsbedingungen der orthogonalen Gruppe II, \Go{\Here-f-2-193}{193}.}
\IndexLine{0}{Realitätsverhältnisse der Wendepunkte einer Curve dritter Ordnung II, \Go{\Here-f-2-340}{340}.}
\IndexLine{1}{--- bei Tripelgleichungen II, \Go{\Here-f-2-348}{348}.}
\IndexLine{0}{Rechenoperationen I, \Go{\Here-f-1-1}{1}.}
\IndexLine{0}{Rechnen mit ganzen Functionen I, \Go{\Here-f-1-24}{24}.}
\IndexLine{1}{--- mit Zahlen I, \Go{\Here-f-1-14}{14}.}
\IndexLine{0}{Reciprocitätsgesetz der quadratischen Reste I, \Go{\Here-f-1-443}{443}.}
\IndexLine{0}{Reducible und irreducible Functionen I, \Go{\Here-f-1-453}{453}.}
\IndexLine{3}{---~---~--- nach einem Primzahlmodul II, \Go{\Here-f-2-243}{243}.}
\IndexLine{3}{---~---~--- Gleichungen I, \Go{\Here-f-1-404}{404}, \Go{\Here-f-1-482}{482}.}
\IndexLine{0}{Reducirte Zahlen I, \Go{\Here-f-1-380}{380}, \Go{\Here-f-1-384}{384}.}
\IndexLine{1}{--- Einheiten II, \Go{\Here-f-2-680}{680}.}
\IndexLine{0}{Reelle Kreistheilungskörper II, \Go{\Here-f-2-641}{641}.}
\IndexLine{1}{--- Radicale I, \Go{\Here-f-1-606}{606}.}
\IndexLine{0}{Regula falsi I, \Go{\Here-f-1-334}{334}.}
\IndexLine{0}{Reguläre Körper II, \Go{\Here-f-2-188}{188}.}
\IndexLine{0}{Regulator eines Systemes von Einheiten II, \Go{\Here-f-2-678}{678}, \Go{\Here-f-2-729}{729}.}
\IndexLine{1}{--- des Körpers II, \Go{\Here-f-2-682}{682}.}
\IndexLine{0}{Reine Gleichungen I, \Go{\Here-f-1-109}{109}.}
\IndexLine{0}{Reihen II, \Go{\Here-f-2-694}{694}.}
\IndexLine{0}{Relative Primzahlen I, \Go{\Here-f-1-2}{2}.}
\IndexLine{1}{--- Primfunctionale II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Relativnorm II, \Go{\Here-f-2-584}{584}.}
\IndexLine{0}{Relativspur II, \Go{\Here-f-2-585}{585}.}
\IndexLine{0}{Resolventen I, \Go{\Here-f-1-511}{511}.}
\IndexLine{1}{--- der biquadratischen Gleichung I, \Go{\Here-f-1-120}{120}.}
\IndexLine{0}{Resolventen der Compositionsreihe II, \Go{\Here-f-2-289}{289}.}
\IndexLine{1}{--- der Gleichungen siebenten Grades II, \Go{\Here-f-2-476}{476}.}
\IndexLine{1}{--- der Gleichungen achten Grades II, \Go{\Here-f-2-308}{308}.}
\IndexLine{1}{--- der Gruppe $G_{168}$ II, \Go{\Here-f-2-466}{466}, \Go{\Here-f-2-473}{473}.}
\IndexLine{1}{--- der Ikosaëdergleichung II, \Go{\Here-f-2-419}{419}.}
\IndexLine{1}{--- in der Kreistheilung I, \Go{\Here-f-1-564}{564}; II, \Go{\Here-f-2-63}{63}, \Go{\Here-f-2-651}{651}.}
\IndexLine{1}{--- von Lagrange I, \Go{\Here-f-1-542}{542}.}
\IndexLine{2}{---~--- bei metacyklisch. Gleichungen I, \Go{\Here-f-1-631}{631}.}
\IndexLine{1}{--- mit einem Parameter II, \Go{\Here-f-2-404}{404}.}
\IndexLine{0}{Rest der Division von ganzen Functionen I, \Go{\Here-f-1-28}{28}.}
\IndexLine{0}{Restsystem I, \Go{\Here-f-1-359}{359}; II, \Go{\Here-f-2-541}{541}.}
\IndexLine{0}{Resultanten I, \Go{\Here-f-1-156}{156}.}
\IndexLine{0}{Resultante zweier quadratischer Functionen I, \Go{\Here-f-1-36}{36}, \Go{\Here-f-1-158}{158}.}
\IndexLine{0}{Rolle's Theorem über die Anzahl der reellen Wurzeln I, \Go{\Here-f-1-319}{319}.}
\IndexLetter{S}
\IndexLine{0}{Säculargleichung I, \Go{\Here-f-1-276}{276}.}
\IndexLine{0}{Schlusszahlen eines Kettenbruches I, \Go{\Here-f-1-361}{361}.}
\IndexLine{0}{Schnitt I, \Go{\Here-f-1-5}{5}.}
\IndexLine{0}{Siebener-Systeme von Doppeltangenten II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Siebenzehneck I, \Go{\Here-f-1-568}{568}.}
\IndexLine{0}{Singuläre Punkte einer Curve II, \Go{\Here-f-2-325}{325}.}
\IndexLine{0}{Spur I, \Go{\Here-f-1-461}{461}; II, \Go{\Here-f-2-494}{494}.}
\IndexLine{0}{Steiner'sche Complexe von Doppeltangenten II, \Go{\Here-f-2-357}{357}.}
\IndexLine{0}{Stetigkeit I, \Go{\Here-f-1-5}{5}.}
\IndexLine{1}{--- ganzer Functionen I, \Go{\Here-f-1-105}{105}.}
\IndexLine{1}{--- der Wurzeln I, \Go{\Here-f-1-132}{132}.}
\IndexLine{0}{Sturm'sche Functionen I, \Go{\Here-f-1-279}{279}.}
\IndexLine{1}{--- Ketten I, \Go{\Here-f-1-271}{271}.}
\IndexLine{0}{Sturm'sches Problem I, \Go{\Here-f-1-270}{270}.}
\IndexLine{0}{Substitution, lineare I, \Go{\Here-f-1-92}{92}, \Go{\Here-f-1-372}{372}; II, \Go{\Here-f-2-151}{151}.}
\IndexLine{1}{--- der Verhältnisse II, \Go{\Here-f-2-158}{158}.}
\IndexLine{0}{Substitutionen eines Normalkörpers I, \Go{\Here-f-1-468}{468}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Substitutionsdeterminante I, \Go{\Here-f-1-92}{92}, \Go{\Here-f-1-178}{178}.}
\IndexLine{0}{Sylow'sche Sätze II, \Go{\Here-f-2-121}{121}, \Go{\Here-f-2-125}{125}.}
\IndexLine{0}{Symmetrische Determinanten I, \Go{\Here-f-1-69}{69}.}
\IndexLine{1}{--- Functionen I, \Go{\Here-f-1-138}{138}, \Go{\Here-f-1-144}{144}, \Go{\Here-f-1-147}{147}.}
\IndexLine{1}{--- Grundfunctionen I, \Go{\Here-f-1-139}{139}.}
\IndexLine{1}{--- Gruppe I, \Go{\Here-f-1-492}{492}.}
\IndexLine{0}{Symmetrische Gruppe, ihre Normaltheiler I, \Go{\Here-f-1-602}{602}.}
\IndexLine{0}{Syzygetische und azygetische Systeme von Doppeltangenten II, \Go{\Here-f-2-362}{362}.}
\IndexLine{3}{---~---~--- Complexe von Doppeltangenten II, \Go{\Here-f-2-366}{366}.}
\IndexLetter{T}
\IndexLine{0}{Tangenten einer Curve II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Taylor'sche Entwickelung I, \Go{\Here-f-1-59}{59}.}
\IndexLine{0}{Ternäre Formen II, \Go{\Here-f-2-322}{322}.}
\IndexLine{1}{--- lineare Gruppen vom Grade 168 II, \Go{\Here-f-2-433}{433}.}
\IndexLine{2}{---~--- Congruenzgruppe v. Grade 168 II, \Go{\Here-f-2-475}{475}.}
\IndexLine{0}{Tetraëdergruppe II, \Go{\Here-f-2-212}{212}.}
\IndexLine{1}{--- im Congruenzkörper II, \Go{\Here-f-2-276}{276}.}
\IndexLine{0}{Theilbarkeit ganzer Functionen I, \Go{\Here-f-1-32}{32}.}
\IndexLine{1}{--- ganzer Functionale II, \Go{\Here-f-2-509}{509}.}
\IndexLine{1}{--- ganzer Zahlen II, \Go{\Here-f-2-510}{510}.}
\IndexLine{0}{Theiler von ganzen Zahlen I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- von ganzen Zahlen, grösster gemeinschaftlicher I, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- ganzer Functionen I, \Go{\Here-f-1-27}{27}; II, \Go{\Here-f-2-497}{497}.}
\IndexLine{1}{--- ganzer Functionen, grösster gemeinschaftlicher I, \Go{\Here-f-1-34}{34}.}
\IndexLine{1}{--- einer Gruppe I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-501}{501}; II, \Go{\Here-f-2-7}{7}.}
\IndexLine{1}{--- der Ikosaëdergruppe II, \Go{\Here-f-2-227}{227}.}
\IndexLine{1}{--- eines Körpers I, \Go{\Here-f-1-450}{450}.}
\IndexLine{1}{--- der linearen Congruenzgruppe II, \Go{\Here-f-2-271}{271}.}
\IndexLine{0}{Theilerfremde Zahlen I, \Go{\Here-f-1-2}{2}, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- Functionen I, \Go{\Here-f-1-35}{35}.}
\IndexLine{1}{--- Functionale II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Theilnenner eines Kettenbruches I, \Go{\Here-f-1-361}{361}.}
\IndexLine{0}{Theilung des Winkels I, \Go{\Here-f-1-435}{435}.}
\IndexLine{0}{Totalresolventen I, \Go{\Here-f-1-512}{512}.}
\IndexLine{0}{Trägheitsgesetz quadratischer Formen I, \Go{\Here-f-1-183}{183}, \Go{\Here-f-1-255}{255}.}
\IndexLine{0}{Transcendente Functionen zur Lösung der Ikosaëdergleichung II, \Go{\Here-f-2-429}{429}.}
\IndexLine{1}{--- Zahlen II, \Go{\Here-f-2-745}{745}.}
\IndexLine{0}{Transcendenz der Zahl $e$ II, \Go{\Here-f-2-751}{751}.}
\IndexLine{1}{--- der Zahl $\pi$ II, \Go{\Here-f-2-756}{756}.}
\IndexLine{0}{Transformation einer Gruppe I, \Go{\Here-f-1-506}{506}.}
\IndexLine{1}{--- der quadratischen Form in eine Summe von Quadraten I, \Go{\Here-f-1-181}{181}.}
\IndexLine{1}{--- von Formen $n^{\text{ten}}$ Grades I, \Go{\Here-f-1-185}{185}.}
\IndexLine{1}{--- der cubischen Gleichung I, \Go{\Here-f-1-219}{219}.}
\IndexLine{0}{Transformation der Gleichung fünften Grades I, \Go{\Here-f-1-230}{230}.}
\IndexLine{0}{Transformirte Substitutionen II, \Go{\Here-f-2-156}{156}.}
\IndexLine{0}{Transitive und intransitive Gruppen I, \Go{\Here-f-1-482}{482}, \Go{\Here-f-1-506}{506}.}
\IndexLine{1}{--- Permutationsgruppe vom Index 6 von sechs Ziffern I, \Go{\Here-f-1-628}{628}.}
\IndexLine{0}{Transponirte Substitutionen II, \Go{\Here-f-2-156}{156}.}
\IndexLine{0}{Transpositionen I, \Go{\Here-f-1-65}{65}, \Go{\Here-f-1-492}{492}.}
\IndexLine{0}{Trigonometrische Lösung reiner Gleichungen I, \Go{\Here-f-1-111}{111}.}
\IndexLine{2}{---~--- cubischer Gleichungen I, \Go{\Here-f-1-349}{349}.}
\IndexLine{0}{Trinomische Gleichungen I, \Go{\Here-f-1-352}{352}.}
\IndexLine{0}{Tripelgleichungen II, \Go{\Here-f-2-342}{342}.}
\IndexLine{0}{Tripelsysteme II, \Go{\Here-f-2-310}{310}.}
\IndexLine{0}{Tschirnhausen-Transformation I, \Go{\Here-f-1-170}{170}, \Go{\Here-f-1-210}{210}.}
\IndexLine{2}{---~--- der cubischen Gleichung I, \Go{\Here-f-1-219}{219}.}
\IndexLetter{U}
\IndexLine{0}{Umkehrbare Perioden I, \Go{\Here-f-1-391}{391}.}
\IndexLine{0}{Unbekannte I, \Go{\Here-f-1-20}{20}.}
\IndexLine{0}{Unbestimmte Gleichungen I, \Go{\Here-f-1-365}{365}.}
\IndexLine{0}{Unendliche Wurzeln einer Gleichung I, \Go{\Here-f-1-136}{136}.}
\IndexLine{0}{Unendlichkeit ganzer rationaler Functionen I, \Go{\Here-f-1-104}{104}.}
\IndexLine{0}{Unicursalcurven II, \Go{\Here-f-2-416}{416}.}
\IndexLine{0}{Unterdeterminanten I, \Go{\Here-f-1-72}{72}.}
\IndexLine{1}{--- höhere I, \Go{\Here-f-1-77}{77}.}
\IndexLine{1}{--- complementäre I, \Go{\Here-f-1-79}{79}.}
\IndexLine{0}{Unzählbare Mengen II, \Go{\Here-f-2-748}{748}.}
\IndexLine{0}{Ursprüngliche Functionen I, \Go{\Here-f-1-25}{25}.}
\IndexLetter{V}
\IndexLine{0}{Variable in der Körpertheorie II, \Go{\Here-f-2-499}{499}.}
\IndexLine{0}{Verhältnisse I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Verwandte Zahlen und Functionale II, \Go{\Here-f-2-631}{631}.}
\IndexLine{0}{Volles Restsystem I, \Go{\Here-f-1-359}{359}; II, \Go{\Here-f-2-541}{541}.}
\IndexLine{0}{Vollständige Systeme von Doppeltangenten II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Volumen II, \Go{\Here-f-2-561}{561}, \Go{\Here-f-2-690}{690}.}
\IndexLine{0}{Vorzeichenwechsel ganzer Functionen I, \Go{\Here-f-1-107}{107}.}
\IndexLetter{W}
\IndexLine{0}{Wendepunkte II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Wendetangenten II, \Go{\Here-f-2-326}{326}.}
\IndexLine{1}{--- einer Curve dritter Ordnung II, \Go{\Here-f-2-331}{331}.}
\IndexLine{0}{Wilson'scher Lehrsatz I, \Go{\Here-f-1-428}{428}.}
\IndexLine{0}{Winkeltheilung I, \Go{\Here-f-1-551}{551}, \Go{\Here-f-1-609}{609}.}
\IndexLine{0}{Würfelverdoppelung I, \Go{\Here-f-1-609}{609}.}
\IndexLine{0}{Wurzeln von Gleichungen I, \Go{\Here-f-1-101}{101}.}
\IndexLine{1}{--- von Gleichungen ungeraden Grades I, \Go{\Here-f-1-109}{109}.}
\IndexLine{1}{--- von reinen Gleichnngen I, \Go{\Here-f-1-109}{109}.}
\IndexLine{1}{--- von metacyklischen Gleichungen I, \Go{\Here-f-1-638}{638}.}
\IndexLine{1}{--- rationale I, \Go{\Here-f-1-403}{403}.}
\IndexLetter{Z}
\IndexLine{0}{Zahl I, \Go{\Here-f-1-1}{1}, \Go{\Here-f-1-12}{12}.}
\IndexLine{1}{--- der Glieder einer homogenen Function I, \Go{\Here-f-1-58}{58}.}
\IndexLine{1}{--- der Permutationen I, \Go{\Here-f-1-64}{64}.}
\IndexLine{0}{Zahlclassen nach einem zusammengesetzten Modul II, \Go{\Here-f-2-60}{60}.}
\IndexLine{0}{Zahlenreihen I, \Go{\Here-f-1-15}{15}.}
\IndexLine{0}{Zahlkörper I, \Go{\Here-f-1-449}{449}; II, \Go{\Here-f-2-527}{527}.}
\IndexLine{0}{Zeichenwechsel und Zeichenfolge I, \Go{\Here-f-1-262}{262}.}
\IndexLine{0}{Zerlegbare und unzerlegbare Functionen mehrerer Variablen I, \Go{\Here-f-1-164}{164}.}
\IndexLine{0}{Zerlegung ganzer Functioaen in lineare Factoren I, \Go{\Here-f-1-102}{102}.}
\IndexLine{1}{--- von Gruppen in Nebengruppen I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{3}{---~---~--- nach zwei Theilern II, \Go{\Here-f-2-120}{120}.}
\IndexLine{0}{Zusammengesetzte Abel'sche Körper II, \Go{\Here-f-2-649}{649}.}
\IndexLine{0}{Zusammensetzung linearer Substitutionen I, \Go{\Here-f-1-372}{372}; II, \Go{\Here-f-2-153}{153}.}
\IndexLine{1}{--- von Substitutionen eines Normalkörpers I, \Go{\Here-f-1-470}{470}.}
\IndexLine{1}{--- von Permutationen I, \Go{\Here-f-1-473}{473}.}
\IndexLine{0}{Zweiseitige Zahlen I, \Go{\Here-f-1-390}{390}.}
\end{IndexColumns}

\UnitStart{u-2-corr}{2}{Berichtigungen}{Band II, Berichtigungen}
\begingroup\Corrections
\NextFolio{2}{795}
\CorrHead{Berichtigungen zum ersten Bande.}
\Errat{Seite \Go{\Here-f-1-93}{93}, Zeile 6 v.\,u. lies $B_h^{(i)}$ statt $B^{(i)}$.}
\Errat{Seite \Go{\Here-f-1-117}{117}, Formel (10) lies $\sqrt[3]{\dfrac{-b}{2}+\sqrt{R}}$ statt $\sqrt{\dfrac{-b}{2}+\sqrt{R}}$.}
\Errat{Seite \Go{\Here-f-1-158}{158}, Formeln (14) rechts $m$ und $n$ zu vertauschen.}
\Errat{Seite \Go{\Here-f-1-172}{172}, Formel (14) lies $n-1$ statt $n+1$.}
\Errat{Seite \Go{\Here-f-1-185}{185}, Zeile 9 v.\,o. lies $\Phi'$ statt $\Phi$.}
\Errat{Seite \Go{\Here-f-1-190}{190}, Zeile 11 v.\,u. lies $a_1'$ statt $(n-1)a_1'$.}
\Errat{Seite \Go{\Here-f-1-194}{194}, Zeile 7 v.\,u. lies $+9$ statt $-9$.}
\Errat{Seite \Go{\Here-f-1-200}{200}, Zeile 7 v.\,u. lies \S.\,61 statt \S.\,67.}
\Errat{Seite \Go{\Here-f-1-202}{202}, Zeile 3 v.\,u. lies $u$ statt $v_1$ (in beiden Formeln).}
\Errat{Seite \Go{\Here-f-1-213}{213}, Zeile 6 v.\,u. lies $\Phi(\tau,\xi)$ statt $\Phi(\tau,k)$.}
\Errat{Seite \Go{\Here-f-1-221}{221}, Zeile 12 v.\,u. lies $\dfrac{2}{9}$ statt $\dfrac{2}{3}$.}
\Errat{Seite \Go{\Here-f-1-222}{222}, Zeile 4, 5 v.\,u. lies $+q_0, -q_0$ statt $-q_0, +q_0$.}
\Errat{Seite \Go{\Here-f-1-233}{233}, Zeile 4, 7 v.\,o. lies $\tfrac{1}{5}D$ statt $5D$.}
\Errat{Seite \Go{\Here-f-1-236}{236}, Zeile 12 v.\,o. lies $5c^2$ statt $-5c^2$.}
\Errat{Seite \Go{\Here-f-1-251}{251}, Zeile 10 v.\,o. lies $-\psi_3$ statt $\psi_3$.}
\Errat{Seite \Go{\Here-f-1-268}{268}, Zeile 5 v.\,u. lies $\tfrac{1}{5}D$ statt $D$.}
\Errat{Seite \Go{\Here-f-1-282}{282}, Formel (2) lies $f_s$ statt $f^s$.}
\Errat{Seite \Go{\Here-f-1-318}{318}, Zeile 2 v.\,u. lies $F(z)$ statt $F(x)$.}
\Errat{Seite \Go{\Here-f-1-332}{332}, Formel (5) lies $f(\beta)-$ statt $f(\beta)+$.}
\Errat{Seite \Go{\Here-f-1-334}{334}, Zeile 6 v.\,u. lies $0{,}00164$ statt $0{,}0164$.}
\Errat{Seite \Go{\Here-f-1-344}{344}, Zeile 6 v.\,u., Formel, lies $\alpha_n\varphi(\alpha_n)$ und $\varphi(\alpha_n)$ statt $\alpha_m\varphi(\alpha_m)$ in $\varphi(\alpha_m)$\Sic{2x437}.}
\Errat{Seite \Go{\Here-f-1-357}{357}, Zeile 3 v.\,u. lies 6 statt 5.}
\Errat{Seite \Go{\Here-f-1-378}{378}, 379, Formel (13), (14) ist $a_1, b_1, c_1$ durch $\pm a_1, \pm b_1, \pm c_1$ zu ersetzen, und das Zeichen so zu bestimmen, dass $c_1$ positiv wird.}
\Errat{Seite \Go{\Here-f-1-402}{402}, Zeile 6, 7 v.\,u. ist $a_4=1$ und $a_3=2$ zu vertauschen.}
\Errat{Seite \Go{\Here-f-1-402}{402}, Zeile 4 v.\,u. lies 9083 statt 9183.}
\Errat{Seite \Go{\Here-f-1-419}{419}, Hierzu vergleiche man den I. Nachtrag zum zweiten Bande.}
\Errat{Seite \Go{\Here-f-1-423}{423}, Zeile 15 v.\,o. lies $\dfrac{(n-1)(n-2)}{2}$ statt $\dfrac{n\cdot n-1}{2}$.}
\Errat{Seite \Go{\Here-f-1-423}{423}, Zeile 24 v.\,o. ist zu lesen $\dfrac{1}{2}\left(\dfrac{(n-1)(n-2)}{2}-\dfrac{n-1}{2}\right) =\dfrac{(n-1)(n-3)}{4}\equiv 0 \pmod{2}$.}

\NFolio{2}{796}\Errat{Seite \Go{\Here-f-1-423}{423}, Zeile 3 v.\,u. lies $(-1)^{\frac{(n-1)(n-3)}{4}}=+1$ statt $(-1)^{\frac{n-1}{2}}$.}
\Errat{Seite \Go{\Here-f-1-424}{424}, Formel (14) lies $P=i^{\frac{n-1}{2}}n^{\frac{n-3}{2}}\sqrt{n}$.}
\Errat{Seite \Go{\Here-f-1-436}{436}, Zeile 3, 22 v.\,o. lies $\dfrac{\pi}{n}$ statt $\pi$.}
\Errat{Seite \Go{\Here-f-1-482}{482}, Zeile 8 v.\,u. ist transitiv und intransitiv zu vertauschen.}
\Errat{Seite \Go{\Here-f-1-502}{502}, Zeile 18 v.\,o. lies $\pi_1$ statt $\pi$.}
\Errat{Seite \Go{\Here-f-1-504}{504}, Zeile 9 v.\,u. lies $k_{q-1}$ statt $k_{\nu-1}$.}
\Errat{Seite \Go{\Here-f-1-514}{514}, Zeile 5 v.\,u. lies $\Theta_1$ statt $\Theta_i$.}
\Errat{Seite \Go{\Here-f-1-531}{531}, Zeile 11 v.\,o. lies $y_1^2$ statt $y^2$.}
\Errat{Seite \Go{\Here-f-1-540}{540}, Formel (10) lies $\gamma_{e-1}$ statt $\gamma_{c-1}$.}
\Errat{Seite \Go{\Here-f-1-544}{544}, Zeile 15 v.\,o. lies $mB_k=\sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon,\alpha)^\nu (\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\ldots$}
\Errat{Seite \Go{\Here-f-1-544}{544}, Zeile 23 v.\,o. lies $\varepsilon^{\lambda_2}$ statt $\varepsilon^2$.}
\Errat{Seite \Go{\Here-f-1-551}{551}, Zeile 15 v.\,o. lies $\alpha_k$ statt $\alpha^k$.}
\Errat{Seite \Go{\Here-f-1-592}{592}, Zeile 8 v.\,u. lies: die nur erfüllt ist für $b=0$, $a=\pm 1$ oder $a=0$, $b=\pm 1$ oder $a=b=\pm 1$.}
\Errat{Seite \Go{\Here-f-1-612}{612}, Zeile 12 v.\,o. lies $1-a$ statt $a-b$.}
\Errat{Seite \Go{\Here-f-1-618}{618}, Zeile 1 v.\,u. lies $c_1^h$ statt $c_1$.}
\Errat{Seite \Go{\Here-f-1-623}{623}, Zeile 6 v.\,u. lies $a_6$ statt $\alpha_6$.}
\Errat{Seite \Go{\Here-f-1-636}{636}, Zeile 18, 21 v.\,o. lies $-g^{n-1}+1$ statt $g^{n-1}-1$.}
\Errat{Seite \Go{\Here-f-1-639}{639}, Zeile 10, 27 v.\,o. lies $n-2$, $n-3$ statt $n-1$, $n-2$.}
\Errat{Seite \Go{\Here-f-1-641}{641}, Zeile 1 v.\,o. lies (6) statt (5).}
\Errat{Seite \Go{\Here-f-1-646}{646}, Zeile 11 v.\,o. lies rational in $\mathfrak{K}(\mathfrak{f}_0)$ statt rational.}
\Errat{Seite \Go{\Here-f-1-646}{646}, Zeile 14, 19, 22, 26 v.\,o. lies $\mathfrak{K}(\mathfrak{f}_0)$ statt $\mathfrak{K}$.}
\Errat{Seite \Go{\Here-f-1-646}{646}, Zeile 17, 18 v.\,o. von „Alle Grössen“ an zu streichen.}
\Errat{Seite \Go{\Here-f-1-646}{646}, Zeile 1, 2 v.\,u. von „die anderen“ an zu streichen.}
\Errat{Seite \Go{\Here-f-1-653}{653}, Zeile 4 v.\,o. lies $-A_4 r\varrho$ statt $+A_4 r\varrho$.}
\Errat{Seite \Go{\Here-f-1-653}{653}, Zeile 5 v.\,o. lies $+A_2\varrho'$ statt $-A_2\varrho'$.}
\CorrHead{Berichtigungen zum zweiten Bande.}
\Errat{Seite \Go{\Here-f-2-15}{15}, Zeile 19 v.\,o. lies $N$ statt $P$.}
\Errat{Seite \Go{\Here-f-2-16}{16}, Zeile 12, 13 v.\,o. sind $P$ und $Q$ zu vertauschen.}
\Errat{Seite \Go{\Here-f-2-21}{21}, Zeile 19 v.\,o. lies (17) statt (13).}
\Errat{Seite \Go{\Here-f-2-26}{26}, Zeile 17 v.\,o. lies \S.\,6, 4 statt \S.\,6, 2.}
\Errat{Seite \Go{\Here-f-2-569}{569}, Zeile 5 v.\,u. im Exponenten lies $n-\nu$ statt $\mu-\nu$.}
\Errat{Seite \Go{\Here-f-2-592}{592}, Zeile 6, 3 v.\,u. lies $\gamma^{P^{f-1}}$ statt $\gamma^{P^f-1}$.}
\par\endgroup

\bookmark[dest=de-u-3-front,level=1]{Band III (1908)}%
\UnitStart{u-3-front}{3}{Titel und Vorwort}{Band III, Titel und Vorwort}
\TitleLeaf{page}{\begin{center}\NFolio{3}{II}{\Huge LEHRBUCH}\\[9pt]
{\small \Wide{DER}}\\[9pt]
{\Huge \Wide{ALGEBRA}}\\[18pt]
{\small \Wide{VON}}\\[9pt]
{\LARGE HEINRICH WEBER}\\[1pt]
{\small PROFESSOR DER MATHEMATIK AN DER UNIVERSITÄT STRASSBURG}\\[12pt]
\rule{2cm}{0.4pt}\\[18pt]
{\Large \textbf{\Wide{ZWEITE AUFLAGE}}}\\[18pt]
\rule{2cm}{0.4pt}\\[18pt]
{\Large \Wide{DRITTER BAND}}\\[6pt]
\rule{1.5cm}{0.4pt}\\[6pt]
{\small \Wide{MIT ZWEI ABBILDUNGEN IM TEXT}}\\[30pt]
\rule{.62\linewidth}{.6pt}\\[12pt]
{\large \Wide{BRAUNSCHWEIG}}\\[3pt]
{\small \Wide{DRUCK UND VERLAG VON FRIEDRICH VIEWEG UND SOHN}}\\[3pt]
{\large \Wide{1908}}
\end{center}}
\TitleLeaf{page}{\begin{center}\NFolio{3}{III}{\Large ELLIPTISCHE}\\[21pt]
{\Large \Wide{FUNKTIONEN}}\\[14pt]
{\small \Wide{UND}}\\[12pt]
{\Large ALGEBRAISCHE ZAHLEN}\\[35pt]
{\small \Wide{VON}}\\[14pt]
{\Large HEINRICH WEBER}\\[4pt]
{\small PROFESSOR DER MATHEMATIK AN DER UNIVERSITÄT STRASSBURG}\\[35pt]
{\large ZWEITE AUFLAGE}\\[21pt]
{\small \Wide{MIT ZWEI ABBILDUNGEN IM TEXT}}\\[39pt]
{\large \Wide{BRAUNSCHWEIG}}\\[4pt]
\Wide{DRUCK UND VERLAG VON FRIEDRICH VIEWEG UND SOHN}\\[4pt]
{\large \Wide{1908}}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{3}{IV}\rule{.62\linewidth}{.6pt}

\vskip 7pt Alle Rechte,\\
namentlich dasjenige der Übersetzung in fremde Sprachen, vorbehalten.

\vskip 7pt \rule{3cm}{0.4pt}

\vskip 7pt Published May 24, 1908.\\
Privilege of Copyright in the United States reserved under the Act\\
approved March 3, 1905 by \Wide{Friedr. Vieweg \& Sohn}, Braunschweig,\\
Germany.

\vskip 7pt \rule{.62\linewidth}{.6pt}
\end{center}}
\PrefaceHead{VORWORT.}
\NFolio{3}{VII}Es ist mir vergönnt, den Plan einer Weiterführung meines Lehrbuches der Algebra, den ich vor zwölf Jahren in der Vorrede zur ersten Auflage des zweiten Bandes angekündigt habe, nach mannigfaltigen Abhaltungen noch auszuführen. Durch das Entgegenkommen der Verlagsfirma erscheint dieser dritte Band der Algebra zugleich als zweite Auflage der im Jahre 1891 zum erstenmal gedruckten „Elliptischen Funktionen und algebraischen Zahlen“.

Er beschäftigt sich hauptsächlich mit dem weiteren Ausbau der mannigfaltigen Anwendungen der Algebra und besonders der Theorie der quadratischen Körper auf die aus den elliptischen Funktionen hervorgegangenen Probleme, die uns das erste über die Kreisteilung hinausgehende Beispiel von algebraischen Zahlen liefern, deren Gesetze einigermaßen bekannt sind. Als Grundlage dazu dient eine eingehendere Behandlung der quadratischen Körper mit negativer Diskriminante. Freilich ist auch hier nicht alles erreicht, was ich mir als letztes Ziel gesteckt hatte. So mußte die Ausführung der Theorie der relativ zyklischen Körper noch zurückgestellt werden --- hoffentlich nur einstweilen.

Dagegen habe ich, einem mehrfach an mich herangetretenen Wunsche entsprechend, einen Abriß der Theorie der algebraischen Funktionen auf arithmetischer Grundlage beigefügt, der
\NFolio{3}{VIII}sich im wesentlichen an die Abhandlung von Dedekind und mir im 92. Bande von Crelles Journal anschließt, aber durch Anwendung der Theorie der Funktionale, auf die ich im zweiten Bande die Theorie der algebraischen Zahlen gegründet habe, wie mir scheint, eine Vereinfachung erreicht.

\smallskip
Straßburg, im Mai 1908.

\Signed{H. Weber.}

\UnitStart{u-3-toc}{3}{Inhaltsverzeichnis des Buches}{Band III, Inhalt}
\TocHead{\NFolio{3}{IX}Inhaltsverzeichnis.}
\TocBook{Erstes Buch.}{Analytischer Teil.}
\TocChap{Erster Abschnitt.}{Die elliptischen Integrale.}{c-3-1}
\TocSec{3}{1}{Definition der elliptischen Integrale}{3}
\TocSec{3}{2}{Doppelverhältnisse}{5}
\TocSec{3}{3}{Lineare Transformation des elliptischen Differentials}{8}
\TocSec{3}{4}{Die Legendresche Normalform}{11}
\TocSec{3}{5}{Die Weierstrasssche Normalform}{13}
\TocSec{3}{6}{Elliptische Kurven}{18}
\TocSec{3}{7}{Elliptische Raumkurven vierter Ordnung}{23}
\TocSec{3}{8}{Das Jacobische Transformationsprinzip}{30}
\TocSec{3}{9}{Die Transformation zweiten Grades}{32}
\TocSec{3}{10}{Die Transformation dritten Grades}{35}
\TocSec{3}{11}{Die drei Gattungen elliptischer Integrale}{38}
\TocSec{3}{12}{Darstellung der elliptischen Integrale durch die einfachsten Grundintegrale}{40}
\TocSec{3}{13}{Das Additionstheorem}{43}
\TocSec{3}{14}{Ursprung der elliptischen Funktionen}{49}
\TocChap{Zweiter Abschnitt.}{Theta-Funktionen.}{c-3-2}
\TocSec{3}{15}{Voraussetzungen aus der Funktionentheorie}{53}
\TocSec{3}{16}{Periodizität}{56}
\TocSec{3}{17}{Die Funktionen $T$}{60}
\TocSec{3}{18}{Relationen zwischen verwandten $T$-Funktionen}{65}
\TocSec{3}{19}{$T$-Funktionen erster Ordnung}{67}
\TocSec{3}{20}{Die $\vartheta$-Funktion}{69}
\TocSec{3}{21}{Die Theta-Funktionen verschiedener Charakteristiken. Hauptcharakteristiken}{71}
\TocSec{3}{22}{Das Additionstheorem}{76}
\TocSec{3}{23}{Die Derivierten der $\vartheta$-Funktionen}{81}
\TocSec{3}{24}{Darstellung der $\vartheta$-Funktionen durch unendliche Produkte}{83}
\TocSec{3}{25}{\NFolio{3}{X}Darstellung der $\vartheta$-Funktionen durch unendliche Reihen}{86}
\TocSec{3}{26}{Entwickelung von $\vartheta$-Quotienten}{88}
\TocChap{Dritter Abschnitt.}{Transformation der Theta-Funktionen.}{c-3-3}
\TocSec{3}{27}{Das Transformationsprinzip}{93}
\TocSec{3}{28}{Zusammensetzung der Transformationen}{96}
\TocSec{3}{29}{Zusammensetzung der Transformationen aus einfacheren}{99}
\TocSec{3}{30}{Die linearen Fundamentaltransformationen}{101}
\TocSec{3}{31}{Die linearen Fundamentaltransformationen der $\vartheta$-Funktionen}{103}
\TocSec{3}{32}{Die Haupttransformationen zweiter Ordnung der $\vartheta$-Funktionen}{105}
\TocSec{3}{33}{Die Haupttransformationen ungerader Ordnung}{110}
\TocSec{3}{34}{Die Funktionen $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$}{112}
\TocSec{3}{35}{Die Weierstrasssche $\sigma$-Funktion}{116}
\TocSec{3}{36}{Die Funktionen $\sigma_{00}, \sigma_{01}, \sigma_{10}$}{119}
\TocSec{3}{37}{Darstellung der $\sigma$-Funktionen durch $\vartheta$-Funktionen}{122}
\TocSec{3}{38}{Lineare Transformationen der Funktion $\eta(\omega)$}{124}
\TocSec{3}{39}{Lineare Transformation der $\vartheta$-Funktionen}{130}
\TocSec{3}{40}{Lineare Transformation der Funktionen $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$}{132}
\TocChap{Vierter Abschnitt.}{Die elliptischen Funktionen.}{c-3-4}
\TocSec{3}{41}{Zusammenhang der $\vartheta$-Funktionen mit den elliptischen Integralen}{135}
\TocSec{3}{42}{Jacobis elliptische Funktionen}{137}
\TocSec{3}{43}{Die Jacobischen Funktionen $\Theta(v)$, $H(v)$}{141}
\TocSec{3}{44}{Additionstheorem der elliptischen Funktionen}{142}
\TocSec{3}{45}{Die lineare Transformation der elliptischen Funktionen}{147}
\TocSec{3}{46}{Die Weierstrasssche $\wp$-Funktion}{150}
\TocSec{3}{47}{Die elliptischen Transzendenten zweiter Gattung}{153}
\TocSec{3}{48}{Die elliptischen Transzendenten dritter Gattung}{156}
\TocSec{3}{49}{Die Transzendenten zweiter und dritter Gattung von Weierstrass}{160}
\TocSec{3}{50}{Entwickelungen der elliptischen Funktionen}{162}
\TocChap{Fünfter Abschnitt.}{Die Modulfunktionen.}{c-3-5}
\TocSec{3}{51}{Die elliptischen Differentialgleichungen}{166}
\TocSec{3}{52}{Die unabhängige Variable $\varkappa^2$. Lineare Differentialgleichung für $K$}{167}
\TocSec{3}{53}{Die Lösungen der Gleichung $j(\omega) = j(\omega')$}{174}
\TocSec{3}{54}{Die Modulfunktionen}{176}
\TocSec{3}{55}{Darstellung der elliptischen Funktionen durch $v$ und $\varkappa^2$}{181}
\TocSec{3}{56}{Potenzreihen für die Weierstrassschen Funktionen $\wp(u)$, $\sigma(u)$}{185}
\TocChap{Sechster Abschnitt.}{Multiplikation und Teilung der elliptischen Funktionen.}{c-3-6}
\TocSec{3}{57}{Multiplikation der elliptischen Funktionen}{190}
\TocSec{3}{58}{Multiplikation der Funktion $\wp(u)$}{196}
\TocSec{3}{59}{\NFolio{3}{XI}Die Teilung durch 2}{200}
\TocSec{3}{60}{Die Teilung durch eine ungerade Zahl}{202}
\TocSec{3}{61}{Die Teilung der Perioden}{204}
\TocSec{3}{62}{Die Abelschen Relationen}{205}
\TocSec{3}{63}{Die Galoissche Gruppe der Teilungsgleichung}{208}
\TocSec{3}{64}{Die irreduzibeln Faktoren der Teilungsgleichung}{216}
\TocSec{3}{65}{Zurückführung der Teilungsgleichung auf Transformationsgleichungen}{217}
\TocChap{Siebenter Abschnitt.}{Theorie der Transformationsgleichungen.}{c-3-7}
\TocSec{3}{66}{Bildung von Transformationsgleichungen}{225}
\TocSec{3}{67}{Besondere Transformationsgleichungen}{228}
\TocSec{3}{68}{Zweite Darstellung der Wurzeln der Transformationsgleichungen}{231}
\TocSec{3}{69}{Die Invariantengleichung}{237}
\TocSec{3}{70}{Transformationsgleichungen erster Stufe}{245}
\TocSec{3}{71}{Die Transformationsgleichungen für $\gamma_2$ und $\gamma_3$}{247}
\TocSec{3}{72}{Multiplikatorgleichungen erster Stufe}{248}
\TocSec{3}{73}{Die Schlaeflischen Modulargleichungen}{256}
\TocSec{3}{74}{Die Form der Schlaeflischen Modulargleichungen}{265}
\TocSec{3}{75}{Die irrationalen Formen der Modulargleichungen}{269}
\TocSec{3}{76}{Zusammengesetzte Transformationsgrade}{274}
\TocSec{3}{77}{Geometrische Deutung der irrationalen Modulargleichungen als Korrespondenzen}{280}
\TocChap{Achter Abschnitt.}{Die Gruppe der Transformationsgleichungen und die Gleichung 5ten Grades.}{c-3-8}
\TocSec{3}{78}{Die Galoissche Gruppe der Transformationsgleichungen für einen Primzahlgrad}{284}
\TocSec{3}{79}{Untersuchung der Gruppe $\mathfrak{L}_0$}{290}
\TocSec{3}{80}{Normalteiler der Gruppe $\mathfrak{L}_0$}{294}
\TocSec{3}{81}{Nichtnormale Teiler von $\mathfrak{L}_0$}{299}
\TocSec{3}{82}{Teiler von $\mathfrak{L}_0$ vom Index $p$ für $p = 5, 7, 11$}{305}
\TocSec{3}{83}{Verschiedene Resolventen 5ten Grades für den 5ten Transformationsgrad}{309}
\TocBook{Zweites Buch.}{Quadratische Körper.}
\TocChap{Neunter Abschnitt.}{Diskriminante.}{c-3-9}
\TocSec{3}{84}{Definition der Diskriminanten}{321}
\TocSec{3}{85}{Das erweiterte Legendre-Jacobische Symbol}{322}
\TocSec{3}{86}{Die Gaussschen Summen}{328}
\TocChap{\NFolio{3}{XII}Zehnter Abschnitt.}{Algebraische Zahlen und Formen.}{c-3-10}
\TocSec{3}{87}{Ideale und Formen in algebraischen Körpern}{330}
\TocSec{3}{88}{Idealklassen und Formenklassen}{333}
\TocSec{3}{89}{Komposition der Formen und Multiplikation der Ideale}{335}
\TocChap{Elfter Abschnitt.}{Ideale in quadratischen Körpern.}{c-3-11}
\TocSec{3}{90}{Diskriminante des quadratischen Körpers}{338}
\TocSec{3}{91}{Ideale und Formen in quadratischen Körpern}{340}
\TocSec{3}{92}{Primideale im quadratischen Körper}{342}
\TocSec{3}{93}{Darstellung von Zahlen als Idealnormen}{344}
\TocSec{3}{94}{Das quadratische Reziprozitätsgesetz}{345}
\TocSec{3}{95}{Äquivalente Formen und Ideale im quadratischen Körper}{347}
\TocChap{Zwölfter Abschnitt.}{Ordnungen im quadratischen Körper.}{c-3-12}
\TocSec{3}{96}{Diskriminanten der Ordnungen}{351}
\TocSec{3}{97}{Ordnungen und Ideale}{353}
\TocChap{Dreizehnter Abschnitt.}{Äquivalenz nach Zahlgruppen.}{c-3-13}
\TocSec{3}{98}{Zahlgruppen in den Ordnungen}{358}
\TocSec{3}{99}{Äquivalenz in den Ordnungen}{361}
\TocSec{3}{100}{Idealklassen nach den Ordnungen}{362}
\TocChap{Vierzehnter Abschnitt.}{Komposition der Formen und Ideale.}{c-3-14}
\TocSec{3}{101}{Komposition in den Ordnungen}{368}
\TocSec{3}{102}{Komposition der Ordnungen}{373}
\TocChap{Fünfzehnter Abschnitt.}{Geschlechter der quadratischen Formen.}{c-3-15}
\TocSec{3}{103}{Darstellung von Zahlen durch quadratische Formen}{376}
\TocSec{3}{104}{Charaktere und Geschlechter der quadratischen Formen}{380}
\TocSec{3}{105}{Anwendung des Legendreschen Symbols}{385}
\TocSec{3}{106}{Die Geschlechter der Idealklassen}{388}
\TocSec{3}{107}{Zusammensetzung der Normenrestgruppen}{389}
\TocSec{3}{108}{Normenreste der Primzahlpotenzen}{390}
\TocSec{3}{109}{Die Geschlechter der Ideale}{395}
\TocChap{\NFolio{3}{XIII}Sechzehnter Abschnitt.}{Klassenzahl in quadratischen Körpern.}{c-3-16}
\TocSec{3}{110}{Fundamentale Einheiten in den Ordnungen}{398}
\TocSec{3}{111}{Die Dirichletsche Grenzformel}{402}
\TocSec{3}{112}{Klassenzahl}{405}
\TocSec{3}{113}{Die Anzahl der Geschlechter}{409}
\TocBook{Drittes Buch.}{Komplexe Multiplikation.}
\TocChap{Siebzehnter Abschnitt.}{Elliptische Funktionen und quadratische Formen.}{c-3-17}
\TocSec{3}{114}{Singuläre Perioden der doppelt periodischen Funktionen}{413}
\TocSec{3}{115}{Die singulären Werte der Invariante $j(\omega)$}{418}
\TocSec{3}{116}{Klassenzahlrelationen}{423}
\TocSec{3}{117}{Arithmetische Natur der Klassenfunktion $H_m(u)$}{426}
\TocSec{3}{118}{Komposition der quadratischen Formen}{428}
\TocSec{3}{119}{Die Diskriminante der Invariantengleichung}{431}
\TocChap{Achtzehnter Abschnitt.}{Galoissche Gruppe der Klassengleichung.}{c-3-18}
\TocSec{3}{120}{Relationen zwischen den Klasseninvarianten derselben Diskriminante}{435}
\TocSec{3}{121}{Trennung der entgegengesetzten Klassen}{437}
\TocSec{3}{122}{Irreducibilität}{442}
\TocSec{3}{123}{Beziehungen zwischen den Klasseninvarianten in den verschiedenen Ordnungen}{450}
\TocSec{3}{124}{Klassenkörper und Ordnungskörper}{455}
\TocChap{Neunzehnter Abschnitt.}{Berechnung der Klasseninvarianten.}{c-3-19}
\TocSec{3}{125}{Die Klasseninvariante $\gamma_2$}{457}
\TocSec{3}{126}{Die Klasseninvarianten $f(\omega)^{24}$}{462}
\TocSec{3}{127}{Die Potenzen von $f(\omega)$ als Klasseninvarianten}{467}
\TocSec{3}{128}{Die ersten Fälle der Berechnung von $f(\sqrt{-m})$}{474}
\TocSec{3}{129}{Anwendung der Transformation zweiter Ordnung zur Berechnung von Klasseninvarianten}{476}
\TocSec{3}{130}{Berechnung von Klasseninvarianten aus den Schlaeflischen Modulargleichungen}{477}
\TocSec{3}{131}{Berechnung von Klasseninvarianten aus den irrationalen Formen der Modulargleichungen}{485}
\TocSec{3}{132}{\NFolio{3}{XIV}Die Schlaeflische Modulargleichung für den 23sten Transformationsgrad}{489}
\TocSec{3}{133}{Die Resolventen 7ten und 11ten Grades für den 7ten und 11ten Transformationsgrad}{491}
\TocChap{Zwanzigster Abschnitt.}{Die Multiplikatorgleichung in der komplexen Multiplikation.}{c-3-20}
\TocSec{3}{134}{Die Klasseninvariante $\gamma_3(\omega)$}{500}
\TocSec{3}{135}{Die Klasseninvarianten $\varkappa^2$ und $\varkappa$}{505}
\TocSec{3}{136}{Quadratische Transformationsgrade}{507}
\TocSec{3}{137}{Zurückführung ungerader Diskriminanten auf gerade}{512}
\TocSec{3}{138}{Zerfällung der Klassengleichung nach den Geschlechtern}{513}
\TocSec{3}{139}{Beispiele}{521}
\TocChap{Einundzwanzigster Abschnitt.}{Die Normen der Klasseninvarianten $f(\omega)$.}{c-3-21}
\TocSec{3}{140}{Konvergenz einer unendlichen Reihe}{525}
\TocSec{3}{141}{Die Kroneckersche Grenzformel}{526}
\TocSec{3}{142}{Die Normen der Klasseninvarianten $f(\omega)$}{533}
\TocSec{3}{143}{Partialnormen von $f(\omega)$}{541}
\TocSec{3}{144}{Berechnung einiger weiterer Klasseninvarianten}{545}
\TocChap{Zweiundzwanzigster Abschnitt.}{Cayleys Entwickelung der Modulfunktionen.}{c-3-22}
\TocSec{3}{145}{Grenzwerte für $s = 1$}{548}
\TocSec{3}{146}{Ein Satz über Reihenkonvergenz}{551}
\TocSec{3}{147}{Entwickelung von $f$, $f_1$, $f_2$}{553}
\TocSec{3}{148}{Elementare Ableitung der Entwickelungen}{557}
\TocSec{3}{149}{Entwickelungen für die Funktion $\log\eta(\omega)$}{559}
\TocBook{Viertes Buch.}{Klassenkörper.}
\TocChap{Dreiundzwanzigser Abschnitt.}{Der Teilungskörper.}{c-3-23}
\TocSec{3}{150}{Die homogenen Weierstrassschen Funktionen}{563}
\TocSec{3}{151}{Die komplexe Multiplikation der Funktion $\wp(u)$}{566}
\TocSec{3}{152}{Die Pole der Funktion $\wp(\mu u)$}{568}
\TocSec{3}{153}{Die Funktion $\tau(u)$}{571}
\TocSec{3}{154}{Der Teilungskörper}{573}
\TocSec{3}{155}{Multiplikation der elliptischen Funktionen für einen ungeraden Multiplikator}{576}
\TocSec{3}{156}{Übergang zu den singulären Moduln}{581}
\TocSec{3}{157}{\NFolio{3}{XV}Komplexe Multiplikatoren}{583}
\TocSec{3}{158}{Zerlegung der Funktion $A(x)$}{590}
\TocSec{3}{159}{Primideale}{592}
\TocSec{3}{160}{Primideale ersten Grades in $\mathfrak{T}_\mathfrak{m}$}{594}
\TocSec{3}{161}{Zahlgruppen und Idealgruppen}{596}
\TocSec{3}{162}{Die durch ein Ideal teilbaren Ideale der Hauptklassen}{599}
\TocSec{3}{163}{Die Dirichletschen Summen}{602}
\TocSec{3}{164}{Der Klassenkörper}{607}
\TocSec{3}{165}{Primideale in den Klassen}{611}
\TocSec{3}{166}{Primideale in den Idealklassen}{612}
\TocSec{3}{167}{Primzahlen in Linearformen}{613}
\TocSec{3}{168}{Reduktion der Klassengleichung in den Kreisteilungskörpern}{616}
\TocSec{3}{169}{Beziehung der Teilungskörper zu dem Klassenkörper}{619}
\TocBook{Fünftes Buch.}{Algebraische Funktionen.}
\TocChap{Vierundzwanzigster Abschnitt.}{Algebraische Funktionen einer Variablen.}{c-3-24}
\TocSec{3}{170}{Einleitendes}{623}
\TocSec{3}{171}{Definition der algebraischen Funktionen}{624}
\TocSec{3}{172}{Normen und Spuren}{627}
\TocSec{3}{173}{Diskriminanten}{631}
\TocSec{3}{174}{Die Potenzsummen}{632}
\TocSec{3}{175}{Ganze Funktionen von $z$}{635}
\TocSec{3}{176}{Minimalbasis und Körperdiskriminante}{637}
\TocChap{Fünfundzwanzigster Abschnitt.}{Funktionale.}{c-3-25}
\TocSec{3}{177}{Rationale Funktionale}{640}
\TocSec{3}{178}{Funktionale des Körpers $\overline{\Omega}$}{642}
\TocSec{3}{179}{Ganze Funktionale des Körpers $\overline{\Omega}$}{643}
\TocSec{3}{180}{Teilbarkeit von Funktionalen. Einheiten}{644}
\TocSec{3}{181}{Größter gemeinschaftlicher Teiler}{645}
\TocSec{3}{182}{Primfunktionale in $\overline{\Omega}$}{646}
\TocSec{3}{183}{Basen und Basisformen der Funktionale}{651}
\TocSec{3}{184}{Basisform und Verzweigungsfunktional}{654}
\TocSec{3}{185}{Die gebrochenen Funktionen in $\Omega$ und die Taylorsche Entwickelung}{658}
\TocSec{3}{186}{Birationale Transformation}{660}
\TocChap{Sechsundzwanzigster Abschnitt.}{Zahlenwerte der algebraischen Funktionen.}{c-3-26}
\TocSec{3}{187}{Der Punkt}{663}
\TocSec{3}{188}{Ordnungszahlen}{666}
\TocSec{3}{189}{\NFolio{3}{XVI}Polygone}{667}
\TocSec{3}{190}{Verzweigungspunkte und Verzweigungszahlen}{669}
\TocSec{3}{191}{Polygonquotienten und Polygonklassen}{670}
\TocSec{3}{192}{Polygonscharen}{672}
\TocSec{3}{193}{Normalbasen}{676}
\TocSec{3}{194}{Differentialquotienten}{679}
\TocSec{3}{195}{Darstellung der Differentialquotienten durch Polygonquotienten}{682}
\TocSec{3}{196}{Geschlecht des Körpers $\Omega$}{685}
\TocChap{Siebenundzwanzigster Abschnitt.}{Algebraische und Abelsche Differentiale.}{c-3-27}
\TocSec{3}{197}{Differentiale in $\Omega$}{688}
\TocSec{3}{198}{Die Polygonschar erster Gattung}{690}
\TocSec{3}{199}{Der Riemann-Rochsche Satz}{695}
\TocSec{3}{200}{Differentiale zweiter und dritter Gattung}{699}
\TocSec{3}{201}{Die Residuen}{702}
\TocBook{}{Tabellen.}
\TocLine{3}{I. Entwickelungen der sechzehn $\vartheta$-Quotienten (\Go{\Here-f-3-88}{S.~88})}{711}
\TocLine{3}{II. Zweite Form der Entwickelung der sechzehn $\vartheta$-Quotienten (\Go{\Here-f-3-91}{S.~91})}{713}
\TocLine{3}{III. Entwickelung der $\vartheta$-Quotienten in trigonometrischen Reihen (\Go{\Here-f-3-92}{S.~92})}{716}
\TocLine{3}{IV. Entwickelungen der elliptischen Funktionen (\Go{\Here-f-3-163}{S.~163})}{718}
\TocLine{3}{V. Entwickelung der Transzendenten zweiter Gattung (\Go{\Here-f-3-164}{S.~164})}{720}
\TocLine{3}{VI. Verzeichnis von Klasseninvarianten (zum neunzehnten Abschnitt)}{721}
\TocLine{3}{Alphabetisches Register}{727}

\UnitStart{c-3-1}{3}{Abschnitt 1. Die elliptischen Integrale.}{Band III, Abschnitt 1}
\NextFolio{3}{1}\BookHead{Erstes Buch.}{Analytischer Teil.}
\NextFolio{3}{3}\ChapterHead{Erster Abschnitt.}{Die elliptischen Integrale.}
\WSec{3}{1}{Definition der elliptischen Integrale.}{Definition der elliptischen Integrale.}
Wenn die systematische Darstellung der Integralrechnung bis zu dem Punkte gelangt ist, wo algebraische Integrale mit der Quadratwurzel aus einer Funktion ersten oder zweiten Grades auf Integrale rationaler Funktionen zurückgeführt werden, so tritt an dieser Stelle dem Lernenden eine Schranke entgegen, die er mit den ihm bis dahin zu Gebote stehenden Hilfsmitteln nicht zu übersteigen imstande ist. Das Streben nach einer Erweiterung der Hilfsmittel, um auch noch die nächste Klasse von Integralen der Forschung zugänglich zu machen, ist, wie es historisch der Anlaß gewesen, zu einem eingehenderen Studium der elliptischen Integrale und zur Einführung der elliptischen Funktionen, auch der naturgemäßeste und verständlichste Ausgangspunkt für den, der in die Theorie dieser Funktionen zuerst eingeführt werden soll. Es soll daher auch unsere nächste Aufgabe sein, uns mit den elliptischen Integralen und ihren wichtigsten Eigenschaften bekannt zu machen.

Die Definition eines elliptischen Integrals, von der wir ausgehen wollen, ist die folgende: Es bedeute $f(x)$ eine ganze rationale Funktion dritten oder vierten Grades mit vier verschiedenen Wurzeln
\Weq{}{1}{f(x) = a_0 x^4 + 4 a_1 x^3 + 6 a_2 x^2 + 4 a_3 x + a_4,}
worin $a_0$ und $a_1$ nicht beide zugleich verschwinden; es sei ferner $\Phi(x, y)$ eine beliebige ganze oder gebrochene rationale Funktion der beiden Argumente $x, y$. Dann ist
\[\int \Phi(x, \sqrt{f(x)})\, dx\]
das allgemeine \emph{elliptische Integral} und
\[\Phi(x, \sqrt{f(x)})\, dx\]
\NFolio{3}{4}das allgemeine \emph{elliptische Differential}. Es läßt sich nun aber dies allgemeine Integral und Differential auf wesentlich einfachere zurückführen. Zunächst läßt sich $\Phi$ in die Form setzen:
\[\frac{A + B\sqrt{f(x)}}{C + D\sqrt{f(x)}},\]
worin $A$, $B$, $C$, $D$ ganze rationale Funktionen von $x$ sind, und indem man diesen Bruch mit $C - D\sqrt{f(x)}$ erweitert, in die Form
\[\Psi(x) + \frac{\Phi(x)}{\sqrt{f(x)}},\]
worin $\Psi(x)$ und $\Phi(x)$ ganze oder gebrochene rationale Funktionen von $x$ sind, nämlich
\[\Psi(x) = \frac{AC - BDf(x)}{C^2 - D^2f(x)},\]
\[\Tight \Phi(x) = \frac{(BC - AD)f(x)}{C^2 - D^2f(x)}.\]

Wir lassen nun das rationale Integral
\[\int \Psi(x)\, dx,\]
das auf Logarithmen und algebraische Funktionen führt, außer Betracht, und befassen uns nur noch mit dem elliptischen Integral
\Weq{}{2}{\int \frac{\Phi(x)\, dx}{\sqrt{f(x)}}}
oder dem entsprechenden elliptischen Differential
\Weq{e-3-1-3}{3}{\Phi(x) \frac{dx}{\sqrt{f(x)}}.}

Es ist bisweilen nützlich, dies Differential in der homogenen Form zu betrachten; zu diesem Ende setzen wir für $x$ das Verhältnis zweier Variablen $x:y$, und demnach für $dx$
\[\frac{y\, dx - x\, dy}{y^2}.\]
Ist dann
\[f(x, y) = a_0 x^4 + 4 a_1 x^3 y + 6 a_2 x^2 y^2 + 4 a_3 x y^3 + a_4 y^4,\]
und $\Phi(x, y)$ eine homogene Funktion 0ter Ordnung, so erhält unser elliptisches Differential die Gestalt
\Weq{e-3-1-4}{4}{\Phi(x, y) \frac{y\, dx - x\, dy}{\sqrt{f(x, y)}}.}

\NFolio{3}{5}Die Aufgabe, die uns nun zunächst beschäftigen wird, ist eine doppelte: Es soll durch Einführung neuer Veränderlicher das Differential
\Weq{e-3-1-5}{5}{\frac{dx}{\sqrt{f(x)}} \quad \text{oder} \quad \frac{y\,dx-x\,dy}{\sqrt{f(x,y)}}}
in ein anderes von derselben Form transformiert werden, worin aber die Funktion unter dem Quadratwurzelzeichen möglichst vereinfacht und besonders von einer möglichst kleinen Zahl von Parametern abhängig gemacht wird (\Go{\Here-s-3-3}{\S\,3}, 4, 5). Es soll zweitens das allgemeine Differential \Go{\Here-e-3-1-3}{(3)} oder \Go{\Here-e-3-1-4}{(4)} in andere ähnliche zerlegt werden, in welchen die Funktion $\Phi(x)$ oder $\Phi(x,y)$ möglichst einfach ist (\Go{\Here-s-3-12}{\S\,12}).

Die Funktion $f(x)$ läßt sich in lineare Faktoren zerlegen (Bd.~I, \Go{\Here-s-1-30}{\S\,33}). Wir setzen demnach auch
\[f(x) = a_0(x-x_1)(x-x_2)(x-x_3)(x-x_4).\]

Denken wir uns die Größen $x, x_1, x_2, \ldots$ als Abszissen von Punkten auf eine gerade Linie von einem beliebigen Nullpunkte aus aufgetragen, die positiven nach der einen, die negativen nach der anderen Seite (z.\,B. positiv nach rechts, negativ nach links), so stellen die Differenzen $x-x_1, x-x_2, x-x_3, x-x_4$ die Entfernungen des Punktes $x$ von $x_1, x_2, x_3, x_4$ dar, und zwar positiv gerechnet, wenn $x$ nach der positiven Seite von $x_1, x_2, \ldots$ liegt. In demselben Sinne ist $x_2-x_1$ die Entfernung des Punktes $x_2$ von $x_1$ usf.

Wir bezeichnen die Differenzen auch kürzer durch $(xx_1),\Br  (xx_2),\Br  \ldots\Br  (x_2x_1),\Br  \ldots$ Wir benutzen diese Darstellungsweise aber nur zur leichteren Übersicht und schließen auch imaginäre Punkte der Geraden nicht aus.

\WSec{3}{2}{Doppelverhältnisse.}{Doppelverhältnisse.}
Das einfachste Mittel zur Vereinfachung des elliptischen Differentials stützt sich auf die lineare Transformation der Funktion $f(x)$ (Bd.~I, \Go{\Here-s-1-61}{\S\,67}). Es mögen $\alpha, \beta, \gamma, \delta$ vier beliebige Konstanten bedeuten, deren Determinante
\Weq{}{1}{\alpha\delta - \beta\gamma = r}
von Null verschieden ist. Wir setzen
\Weq{e-3-2-2}{2}{x = \frac{\alpha x' + \beta}{\gamma x' + \delta},}
\NFolio{3}{6}und nennen dies eine \emph{lineare Substitution}. Deuten wir $x$ und $x'$ wie im \Go{\Here-s-3-1}{\S\,1} als Punkte auf zwei geraden Linien $L$ und $L'$, so ist durch \Go{\Here-e-3-2-2}{(2)} eine \emph{gegenseitig eindeutige Beziehung} der Punkte von $L$ und $L'$, eine \emph{Abbildung}, festgelegt. Den Werten $x=\infty$ und $x'=\infty$ entsprechen die unendlich fernen Teile der Geraden, die wir ebenfalls als bestimmte Punkte betrachten. Es entspricht dann der Punkt $x'=\infty$ dem Punkt $x=\alpha:\gamma$ und der Punkt $x=\infty$ dem Punkt $x'=-\delta:\gamma$, und nur wenn $\gamma=0$, die Substitution \Go{\Here-e-3-2-2}{(2)} also \emph{ganz} ist, entsprechen sich die unendlich fernen Punkte auf $L$ und $L'$ gegenseitig.

Die Substitution \Go{\Here-e-3-2-2}{(2)} ändert sich nicht, wenn die vier Transformationszahlen mit demselben Faktor multipliziert werden. Die Determinante $r$ vervielfältigt sich mit dem Quadrate dieses Faktors, und man kann daher diesen Faktor so bestimmen, daß die Determinante einen beliebig gegebenen Wert, z.\,B. den Wert 1 erhält.

Wendet man die Substitution \Go{\Here-e-3-2-2}{(2)} auf irgend zwei Punkte $x_1, x_2$ und die zugehörigen $x_1', x_2'$ an, so ergibt sich
\[(x_1x_2) = \frac{r\,(x_1'x_2')}{(\gamma x_1'+\delta)(\gamma x_2'+\delta)},\]
und wenn man ein zweites Punktepaar $x_3, x_4$ und das entsprechende $x_3', x_4'$ hinzunimmt:
\[(x_1x_2)(x_3x_4) = \frac{r^2(x_1'x_2')(x_3'x_4')}{(\gamma x_1'+\delta)(\gamma x_2'+\delta)(\gamma x_3'+\delta)(\gamma x_4'+\delta)}.\]

Vertauscht man hierin $x_2$ mit $x_3$ und bildet den Quotienten, so folgt
\Weq{e-3-2-3}{3}{\frac{(x_1x_2)(x_3x_4)}{(x_1x_3)(x_2x_4)} = \frac{(x_1'x_2')(x_3'x_4')}{(x_1'x_3')(x_2'x_4')}.}

Der Ausdruck auf der linken Seite wird das \emph{Doppelverhältnis} des Punktepaares $x_1x_4$ zu dem Punktepaar $x_2x_3$ genannt, und es ist also in dieser Formel der Satz enthalten:

\emph{Das Doppelverhältnis zweier Punktepaare ist bei gleichzeitiger linearer Transformation der vier Punkte invariant.}

Vier Punkte lassen sich auf sechs Arten in zwei Paare zerlegen. Setzen wir aber
\[\begin{aligned}
a &= (x_2x_3)(x_1x_4) \\
b &= (x_3x_1)(x_2x_4), \\
c &= (x_1x_2)(x_3x_4)
\end{aligned}\]
\NFolio{3}{7}so besteht die Identität:
\Weq{e-3-2-4}{4}{a+b+c=0}
und wir erhalten die sechs Doppelverhältnisse
\Weq{}{5}{\begin{aligned}
&-\frac{c}{b},\quad -\frac{a}{c},\quad -\frac{b}{a},\\
&-\frac{b}{c},\quad -\frac{c}{a},\quad -\frac{a}{b};
\end{aligned}}
setzen wir das erste von ihnen $-c:b=\varkappa^2$, so erhält man nach \Go{\Here-e-3-2-4}{(4)} die sechs:
\Weq{e-3-2-6}{6}{\varkappa^2,\quad 1-\frac{1}{\varkappa^2},\quad \frac{1}{1-\varkappa^2},\quad \frac{1}{\varkappa^2},\quad \frac{\varkappa^2}{\varkappa^2-1},\quad 1-\varkappa^2.}

Es sind also die sechs Doppelverhältnisse aus den vier Punkten \emph{linear} durch eines unter ihnen ausgedrückt.

Wenn die $x_1, x_2, x_3, x_4$ untereinander permutiert werden, so werden die $a, b, c$ untereinander permutiert und ändern ihre Vorzeichen, jedoch so, daß entweder alle drei Vorzeichen gleichzeitig geändert werden oder ungeändert bleiben. Beispielsweise geben die Transpositionen
\[\begin{aligned}
(14)\ \text{und}\ (23) & \begin{pmatrix} a & b & c \\ -a & -c & -b \end{pmatrix} \\
(24)\ \text{und}\ (31) & \begin{pmatrix} a & b & c \\ -c & -b & -a \end{pmatrix} \\
(34)\ \text{und}\ (12) & \begin{pmatrix} a & b & c \\ -b & -a & -c \end{pmatrix}
\end{aligned}\]

Wenn $x_1, x_2, x_3, x_4$, reell sind, so wird $\varkappa^2$ dann und nur dann ein positiver echter Bruch, wenn $\varkappa^2$ und $1-\varkappa^2$ positiv, also entweder $a$ und $c$ positiv und $b$ negativ oder $a$ und $c$ negativ, $b$ positiv ist. Dies findet statt, wenn $x_1, x_2, x_3, x_4$ in dieser Reihenfolge der Größe nach aufsteigend einander folgen und bei allen den Anordnungen, die daraus durch solche Permutationen entstehen, die $b$ ungeändert lassen. Dies sind die folgenden acht:
\[\begin{array}{cccc}
1 & 2 & 3 & 4 \\
2 & 3 & 4 & 1 \\
3 & 4 & 1 & 2 \\
4 & 1 & 2 & 3 \\
1 & 4 & 3 & 2 \\
4 & 3 & 2 & 1 \\
3 & 2 & 1 & 4 \\
2 & 1 & 4 & 3
\end{array}\]

\NFolio{3}{8}Denkt man sich also $x_1, x_2, x_3, x_4$ in dieser Reihenfolge auf eine Kreisperipherie gesetzt, so erhält man immer dann ein positives echt gebrochenes $\varkappa^2$, wenn die $x_i$ so der Größe nach aufeinander folgen, daß man mit einem beliebigen als kleinstem anfängt und dann auf dem Kreise entweder nach rechts oder nach links weiter zählt. Wir drücken dies so aus:

\emph{Damit $\varkappa^2$ ein positiver echter Bruch sei, müssen die Größen $x_1, x_2, x_3, x_4$ der Größe nach zyklisch aufeinander folgen.}

\WSec{3}{3}{Lineare Transformation des elliptischen Differentials.}{Lineare Transformation des elliptischen Differentials.}
Wenn sich die beiden Punkte $x_3$ und $x_4$ einem und demselben Punkte $x$ annähern, so nähern sich $x_3'$ und $x_4'$ dem entsprechenden Punkte $x'$ an. Wir setzen dann $(x_3x_4):(x_3'x_4') = dx:dx'$ und erhalten aus \Go{\Here-e-3-2-3}{(3), \S\,2}, die Beziehung zwischen den Differentialen $dx, dx'$:
\Weq{e-3-3-1}{1}{\frac{(x_1x_2)\,dx}{(x_1x)(x_2x)} = \frac{(x_1'x_2')\,dx'}{(x_1'x')(x_2'x')}.}

Ebenso ergibt sich, wenn man an Stelle von $x_1, x_2$ zwei andere Punkte $x_3, x_4$ setzt:
\Weq{}{2}{\frac{(x_3x_4)\,dx}{(x_3x)(x_4x)} = \frac{(x_3'x_4')\,dx'}{(x_3'x')(x_4'x')},}
und wenn man multipliziert und die Wurzel zieht:
\Weq{e-3-3-3}{3}{\frac{\sqrt{(x_1x_2)(x_3x_4)}\,dx}{\sqrt{(x_1x)(x_2x)(x_3x)(x_4x)}} = \frac{\sqrt{(x_1'x_2')(x_3'x_4')}\,dx'}{\sqrt{(x_1'x')(x_2'x')(x_3'x')(x_4'x')}},}
\emph{also eine Transformation des elliptischen Differentials durch eine lineare Substitution:}
\[x = \frac{\alpha x' + \beta}{\gamma x' + \delta}.\]

Diese Substitution ist vollkommen bestimmt, wenn zu drei beliebigen Punkten $x_1, x_2, x_3$ die zugehörigen Werte $x_1', x_2', x_3'$ willkürlich gegeben sind, und man erhält sie aus der Gleichheit des Doppelverhältnisses:
\Weq{}{4}{\frac{(x_1x_2)(x_3x)}{(x_1x_3)(x_2x)} = \frac{(x_1'x_2')(x_3'x')}{(x_1'x_3')(x_2'x')},}
durch Auflösung nach $x$, und den vierten zu $x_4$ gehörigen Wert $x_4'$ erhält man aus
\Weq{}{5}{\Folio{3}{9}\dfrac{(x_1x_2)(x_3x_4)}{(x_1x_3)(x_2x_4)} = \dfrac{(x_1'x_2')(x_3'x_4')}{(x_1'x_3')(x_2'x_4')}.}

Wenn die Funktion $f(x)$ in dem elliptischen Differential
\[du = \dfrac{dx}{\sqrt{f(x)}}\]
gegeben ist, so sind damit auch die $x_1$, $x_2$, $x_3$, $x_4$ gegeben, und durch die lineare Transformation \Go{\Here-e-3-3-3}{(3)} kann man das Differential auf eine andere Form bringen, bei der drei der Größe $x_1'$\Sic{3x438}, $x_2'$, $x_3'$, $x_4'$ beliebig gegebene Werte haben.
Man erhält die \Example{105}\emph{Normalform}, wenn man
\[x' = z, \quad x_1' = 0, \quad x_2' = 1, \quad x_3' = \dfrac{1}{\varkappa^2}, \quad x_4' = \infty\]
annimmt. Die Größe $\varkappa$ heißt bei Legendre der Modul des elliptischen Differentials und $\sqrt{1-\varkappa^2} = \varkappa'$ das \Example{97}\emph{Komplement des Moduls}. Ordnet man also die Punkte in folgender Weise einander zu:
\[\begin{array}{ccccc}
z, & 0, & 1, & \dfrac{1}{\varkappa^2}, & \infty, \\[6pt]
x, & x_1, & x_2, & x_3, & x_4,
\end{array}\]
so ergeben sich aus der Gleichheit der Doppelverhältnisse leicht die Relationen:
\Weq{e-3-3-6}{6}{\begin{gathered}
z = \dfrac{(xx_1)(x_2x_4)}{(xx_4)(x_2x_1)}, \\
1 - z = \dfrac{(xx_2)(x_1x_4)}{(xx_4)(x_1x_2)}, \\
1 - \varkappa^2 z = \dfrac{(xx_3)(x_1x_4)}{(xx_4)(x_1x_3)},
\end{gathered}}
\Weq{}{7}{\Tight dz = \dfrac{(x_4x_1)(x_4x_2)}{(x_2x_1)}\,\dfrac{dx}{(xx_4)^2},}
\Weq{e-3-3-8}{8}{\Tight \varkappa^2 = \dfrac{(x_3x_4)(x_1x_2)}{(x_1x_3)(x_2x_4)}, \quad \varkappa'^2 = \dfrac{(x_2x_3)(x_1x_4)}{(x_2x_4)(x_1x_3)}}
und aus \Go{\Here-e-3-3-3}{(3)}:
\Weq{e-3-3-9}{9}{\dfrac{\sqrt{(x_3x_1)(x_4x_2)}\,dx}{\sqrt{-(x_1x)(x_2x)(x_3x)(x_4x)}} = \dfrac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}}.}

Nach \Go{\Here-s-3-2}{\S\,2} wird $\varkappa^2$ ein positiver echter Bruch, wenn die $x_1$, $x_2$, $x_3$, $x_4$, reell sind und der Größe nach zyklisch aufeinander folgen. Dies gibt also acht verschiedene solche Transformationen,
\NFolio{3}{10}und man kann darunter je zwei auswählen, bei denen das Intervall $z = 0$ bis $z = 1$ einem gegebenen der Intervalle $(x_1x_2)$, $(x_2x_3)$, $(x_3x_4)$, $(x_4x_1)$ entspricht; dem wachsenden $z$ entsprechen bei der einen dieser Transformationen die wachsenden $x$, bei der anderen die abnehmenden $x$ (mit dem Durchgange von $+\infty$ zu $-\infty$). Im ersten Falle haben die Quadratwurzeln in \Go{\Here-e-3-3-9}{(9)} beiderseits das gleiche, im zweiten das entgegengesetzte Zeichen.

Wenn man nicht darauf besteht, daß $\varkappa^2$ ein positiver echter Bruch ist, so kann man die Punkte $x_1$, $x_2$, $x_3$, $x_4$ auf alle Arten permutieren und erhält 24 verschiedene lineare Transformationen in die Normalform, von denen je vier dasselbe $\varkappa^2$ ergeben; man erhält im ganzen sechs verschiedene Modulen, die nach \Go{\Here-e-3-2-6}{\S\,2, (6)} auseinander abgeleitet werden.

Man übersieht am leichtesten die Gesamtheit dieser Transformationen, wenn man annimmt, das zu transformierende Integral habe bereits die Normalform:
\[\dfrac{dx}{\sqrt{x(1-x)(1-\lambda^2x)}};\]
man hat dann in den Formeln \Go{\Here-e-3-3-6}{(6)} bis \Go{\Here-e-3-3-9}{(9)} die $x_1$, $x_2$, $x_3$, $x_4$ auf alle möglichen Arten durch $0$, $1$, $1:\lambda^2$, $\infty$ zu ersetzen. Wir nehmen als Beispiel die folgenden Zuordnungen:
\[\begin{array}{ccccc}
 & x_1, & x_2, & x_3, & x_4, \\\hline
1) & 0, & \infty, & \dfrac{1}{\lambda^2}, & 1, \\[10pt]
2) & 0, & \dfrac{1}{\lambda^2}, & 1, & \infty, \\[10pt]
3) & 1, & 0, & \infty, & \dfrac{1}{\lambda^2}.
\end{array}\]

Man erhält dann aus \Go{\Here-e-3-3-6}{(6)} und \Go{\Here-e-3-3-8}{(8)}
\[\begin{array}{c@{\quad}ll}
1) & z = \dfrac{-x}{1-x}, & \varkappa^2 = 1-\lambda^2 = \lambda'^2, \\[10pt]
2) & z = \lambda^2x, & \varkappa^2 = \dfrac{1}{\lambda^2}, \\[10pt]
3) & z = \dfrac{1-x}{1-\lambda^2x}, & \varkappa^2 = \lambda^2
\end{array}\]
und für das Differential
\[\dfrac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}}\]
\NFolio{3}{11}ergibt sich in den drei Fällen:
\[\begin{array}{ll}
1) & \dfrac{dx}{\sqrt{-x(1-x)(1-\lambda^2x)}}, \\[10pt]
2) & \dfrac{\lambda\,dx}{\sqrt{x(1-x)(1-\lambda^2x)}}, \\[10pt]
3) & \dfrac{dx}{\sqrt{x(1-x)(1-\lambda^2x)}}.
\end{array}\]

\WSec{3}{4}{Die Legendresche Normalform.}{Die Legendresche Normalform.}
Wenn die Funktion $f(x)$, die in dem elliptischen Differential unter dem Wurzelzeichen steht, reelle Koeffizienten hat, so sind drei Fälle möglich:

1. $f(x)$ hat vier reelle Wurzeln $x_1$, $x_2$, $x_3$, $x_4$;

2. $f(x)$ hat zwei reelle Wurzeln $x_1$, $x_2$ und ein paar konjugiert imaginäre Wurzeln $x_3$, $x_4$;

3. $f(x)$ hat zwei Paare konjugiert imaginärer Wurzeln $x_1$, $x_2$ und $x_3$, $x_4$.

In allen drei Fällen läßt sich das elliptische Differential durch eine reelle lineare Transformation auf die Form bringen:
\Weq{}{1}{\dfrac{dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}},}
worin $\alpha$ und $\beta$ reelle (positive oder negative) Konstanten sind.

Wir bestimmen die lineare Abhängigkeit zwischen den Variablen $x$ und $z$ so, daß sich folgende Werte entsprechen:
\Weq{}{2}{\begin{array}{ccccc}
x, & x_1, & x_2, & x_3, & x_4, \\
z, & \sqrt{\alpha}, & -\sqrt{\alpha}, & \sqrt{\beta}, & -\sqrt{\beta},
\end{array}}
und erhalten eine Substitution der Form:
\Weq{e-3-4-3}{3}{h\,\dfrac{x-x_1}{x-x_2} = \dfrac{z-\sqrt{\alpha}}{z+\sqrt{\alpha}}.}

Um $h$ zu bestimmen, setzen wir $x = x_3$, $x = x_4$ und entsprechend $z = \sqrt{\beta}$, $z = -\sqrt{\beta}$, und erhalten
\[h\,\dfrac{(x_3x_1)}{(x_3x_2)} = \dfrac{\sqrt{\beta}-\sqrt{\alpha}}{\sqrt{\beta}+\sqrt{\alpha}}, \quad h\,\dfrac{(x_4x_1)}{(x_4x_2)} = \dfrac{\sqrt{\beta}+\sqrt{\alpha}}{\sqrt{\beta}-\sqrt{\alpha}}.\]
Daraus durch Multiplikation und Division
\Weq{e-3-4-4}{4}{h = \sqrt{\dfrac{(x_3x_2)(x_4x_2)}{(x_3x_1)(x_4x_1)}}, \quad \dfrac{\sqrt{\alpha}-\sqrt{\beta}}{\sqrt{\alpha}+\sqrt{\beta}} = \sqrt{\dfrac{(x_3x_1)(x_4x_2)}{(x_3x_2)(x_4x_1)}}.}

\NFolio{3}{12}Setzen wir, wie in \Go{\Here-s-3-2}{\S\,2}
\Weq{e-3-4-5}{5}{\begin{gathered}
a = (x_2x_3)(x_1x_4), \\
b = (x_3x_1)(x_2x_4), \\
c = (x_1x_2)(x_3x_4), \\
a + b + c = 0,
\end{gathered}}
so könnnen\Sic{3x439} wir, da es nur auf das Verhältnis von $\alpha$ zu $\beta$ ankommt, die letzte der Gleichungen \Go{\Here-e-3-4-4}{(4)} dadurch befriedigen, daß wir setzen:
\Weq{e-3-4-6}{6}{\sqrt{\alpha} = \sqrt{\pm a} + \sqrt{\mp b}, \quad \sqrt{\beta} = \sqrt{\pm a} - \sqrt{\mp b},}
und aus \Go{\Here-e-3-4-3}{(3)} ergibt sich für $z$ der Ausdruck
\Weq{e-3-4-7}{7}{z = \sqrt{\alpha}\,\dfrac{(xx_2)\sqrt{(x_3x_1)(x_4x_1)} + (xx_1)\sqrt{(x_3x_2)(x_4x_2)}}{(xx_2)\sqrt{(x_3x_1)(x_4x_1)} - (xx_1)\sqrt{(x_3x_2)(x_4x_2)}}.}

Stellt man neben \Go{\Here-e-3-4-3}{(3)} noch die daraus folgende Gleichung:
\[h'\,\dfrac{x-x_3}{x-x_4} = \dfrac{z-\sqrt{\beta}}{z+\sqrt{\beta}}\]
auf, so ergibt sich durch logarithmische Differentiation:
\[\dfrac{(x_1x_2)\,dx}{(xx_1)(xx_2)} = \dfrac{2\sqrt{\alpha}\,dz}{z^2-\alpha}, \quad \dfrac{(x_3x_4)\,dx}{(xx_3)(xx_4)} = \dfrac{2\sqrt{\beta}\,dz}{z^2-\beta},\]
und daraus durch Multiplikation mit Rücksicht auf \Go{\Here-e-3-4-5}{(5)} und \Go{\Here-e-3-4-6}{(6)}:
\Weq{}{8}{\dfrac{dx}{\sqrt{\pm(xx_1)(xx_2)(xx_3)(xx_4)}} = \dfrac{2\,dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}}.\Sic{3x440}}

Wenn nun die vier Wurzeln von $f(x)$ reell sind, so gibt es, wie wir im \Go{\Here-s-3-2}{\S\,2} gesehen haben, acht Arten, diese Wurzeln den Zeichen $x_1$, $x_2$, $x_3$, $x_4$ so zuzuordnen, daß $a$ und $b$ entgegengesetzte Zeichen haben, und wenn also $\pm a$, $\mp b$ positiv sind, so werden $\sqrt{\alpha}$, $\sqrt{\beta}$ reell, also $\alpha$, $\beta$ positiv, und nach \Go{\Here-e-3-4-7}{(7)} wird dann auch $z$ reell.

Sind zweitens $x_1$, $x_2$ reell, $x_3$, $x_4$ konjugiert imaginär, so sind $a$ und $-b$ konjugiert imaginär, also wird, wenn die Vorzeichen der Quadratwurzeln $\sqrt{\pm a}$, $\sqrt{\mp b}$ passend bestimmt werden, $\sqrt{\alpha}$ reell, $\sqrt{\beta}$ rein imaginär, also $\alpha$ positiv, $\beta$ negativ und $z$ reell [weil $(x_3x_1)(x_4x_1)$ und $(x_3x_2)(x_4x_2)$ als Produkte konjugiert imaginärer Größen positiv sind].

Sind endlich $x_1$, $x_2$ und $x_3$, $x_4$ zwei konjugiert imaginäre Paare, so sind $a$ und $-b$ beide positiv. Nehmen wir also in \Go{\Here-e-3-4-6}{(6)} die unteren Zeichen, so werden $\sqrt{\alpha}$, $\sqrt{\beta}$ rein imaginär, also $\alpha$ und $\beta$ negativ, und aus \Go{\Here-e-3-4-7}{(7)} ergibt sich für $z$ ein reeller Ausdruck.

\NFolio{3}{13}Setzt man dann
\Weq{e-3-4-9}{9}{z^2 = y,}
so ergibt sich
\Weq{}{10}{\frac{2\,dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}} = \frac{dy}{\sqrt{y(y-\alpha)(y-\beta)}}}
und man hat also durch die \emph{quadratische Substitution} \Go{\Here-e-3-4-9}{(9)} ein elliptisches Differential erhalten, bei dem unter dem Wurzelzeichen eine Funktion dritten Grades mit reellen Wurzeln steht, das man nach \Go{\Here-s-3-3}{\S\,3} durch lineare Substitution auf die Normalform
\[\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}\]
bringen kann, \emph{und darin können $\zeta$ und $\varkappa$ als positive echte Brüche angenommen werden}.

Die Legendresche Normalform ergibt sich daraus, wenn man
\[\zeta = \sin^2\varphi, \qquad d\zeta = 2\sin\varphi\cos\varphi\,d\varphi\]
setzt:
\Weq{}{11}{\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{2\,d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}}.}

\WSec{3}{5}{Die Weierstrasssche Normalform.}{Die Weierstrasssche Normalform.}
Eine andere Normalform des elliptischen Differentials hat Weierstrass seinen Untersuchungen zugrunde gelegt, nämlich die Form
\Weq{}{1}{du = \frac{dz}{\sqrt{4z^3 - g_2 z - g_3}},}
in der $g_2$, $g_3$ Konstanten sind, die die \emph{erste und zweite Invariante} des Differentials genannt werden. Das allgemeine elliptische Differential
\Weq{}{2}{\frac{dx}{\sqrt{f(x)}},}
worin
\Weq{}{3}{f(x) = a_0 x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4}
ist, kann durch eine \emph{lineare} Transformation auf die Weierstrasssche Normalform gebracht werden, wenn die Wurzeln $x_1$, $x_2$, $x_3$, $x_4$ von $f(x)$ bekannt sind. Am einfachsten geschieht dies auf folgende Weise.

\NFolio{3}{14}Die Wurzeln der kubischen Funktion
\[\varphi(z) = 4z^3 - g_2 z - y_3
\Sic{3x441}\]
mögen mit $e_1$, $e_2$, $e_3$ bezeichnet sein. Dann ist
\[\varphi(z) = 4(z-e_1)(z-e_2)(z-e_3)\]
und $e_1 + e_2 + e_3 = 0$.

Wir lassen die Werte von $x$ und $z$ einander folgendermaßen entsprechen:
\[\begin{array}{ccccc}
x, & x_1, & x_2, & x_3, & x_4, \\
z, & \infty, & e_1, & e_2, & e_3,
\end{array}\]
und es ergibt sich, wenn wir mit $m$ einen konstanten Faktor bezeichnen, der willkürlich angenommen werden kann:
\Weq{e-3-5-4}{4}{\begin{aligned}
z - e_1 &= \frac{m(xx_2)}{(x_1x_2)(xx_1)} = m\left(\frac{1}{(x_1x_2)} - \frac{1}{(x_1x)}\right)\\
z - e_2 &= \frac{m(xx_3)}{(x_1x_3)(xx_1)} = m\left(\frac{1}{(x_1x_3)} - \frac{1}{(x_1x)}\right).\\
z - e_3 &= \frac{m(xx_4)}{(x_1x_4)(xx_1)} = m\left(\frac{1}{(x_1x_4)} - \frac{1}{(x_1x)}\right)
\end{aligned}}

Der Faktor $m$ muß in allen drei Gleichungen derselbe sein, damit die Differenzen $(z-e_3)-(z-e_2)=e_2-e_3$ usw. von $x$ unabhängig werden.

Bildet man diese Differenzen und setzt wie in Algebra Bd.~1, \Go{\Here-s-1-64}{\S\,70}
\[\begin{aligned}
(x_1x_2)(x_3x_4) &= U,\\
(x_1x_3)(x_4x_2) &= V,\\
(x_1x_4)(x_2x_3) &= W,
\end{aligned}\]
so folgt
\[e_2 - e_3 = \frac{-mU}{(x_1x_2)(x_1x_3)(x_1x_4)}.\]

Führt man einen neuen willkürlichen Faktor $\mu$ ein, indem man
\Weq{e-3-5-5}{5}{m = 3\mu a_0 (x_1x_2)(x_1x_3)(x_1x_4)}
setzt, so folgt
\[e_2 - e_3 = -3\mu a_0 U, \quad e_3 - e_1 = -3\mu a_0 V, \quad e_1 - e_2 = -3\mu a_0 W\]
und daraus wegen $e_1+e_2+e_3=0$,
\[\begin{aligned}
e_1 &= \mu a_0 (V-W),\\
e_2 &= \mu a_0 (W-U),\\
e_3 &= \mu a_0 (U-V).
\end{aligned}\]

\NFolio{3}{15}Die in Algebra I, \Go{\Here-s-1-64}{\S\,70} eingeführten Größen $y_1$, $y_2$, $y_3$ sind also gleich $e_1{:}\mu$, $e_2{:}\mu$, $e_3{:}\mu$, und man erhält nach der dortigen Formel (11) für die $e_1$, $e_2$, $e_3$ die kubische Gleichung:
\[z^3 - 3A\mu^2 z + \mu^3 B = 0.\]
Es wird also, wenn $\varphi(z) = z^3 - g_2 z - g_3$\Sic{3x442},
\[\varphi(z) = 4(z-e_1)(z-e_2)(z-e_3) = 4z^3 - g_2 z - g_3\]
sein soll,
\Weq{e-3-5-6}{6}{g_2 = 12\mu^2 A, \qquad g_3 = -4\mu^3 B.}

Hierin sind
\Weq{e-3-5-7}{7}{\begin{aligned}
A &= a_2^2 - 3a_1a_3 + 12a_0a_4\\
B &= 27a_1^2a_4 + 27a_0a_3^2 + 2a_2^3 - 72a_0a_2a_4 - 9a_1a_2a_3
\end{aligned}}
die erste und zweite Invariante der biquadratischen Form $f(x)$.

Die logarithmische Differentiation der beiden ersten Gleichungen \Go{\Here-e-3-5-4}{(4)} ergibt
\[\frac{dz^2}{(z-e_1)(z-e_2)} = \frac{dx^2(x_1x_2)(x_1x_3)}{(xx_1)^2(xx_2)(xx_3)},\]
und mit Hilfe der letzten Gleichung \Go{\Here-e-3-5-4}{(4)} nach \Go{\Here-e-3-5-5}{(5)}:
\Weq{}{8}{\frac{dz}{\sqrt{4z^3-g_2z-g_3}} = \frac{dx}{\sqrt{12\mu f(x)}}.}

Wollen wir diese Resultate auf den Fall anwenden, wo $f(x)$ die Normalform
\[f(x) = x(1-x)(1-\varkappa^2x) = x - x^2(1+\varkappa^2) + \varkappa^2x^3\]
hat, und der Punkt $z=\infty$ dem Punkte $x=0$ entspricht, so lassen wir $a_0$ in Null, $x_4$ in Unendlich übergehen, aber das Produkt $a_0x_4$ in einen endlichen Wert, den wir $=1$ annehmen können\Sic{3x444}.

Es wird dann
\[\begin{gathered}
a_0x_4 = 1, \qquad a_0 = 0, \qquad a_1 = \varkappa^2,\\
a_2 = -(1+\varkappa^2), \qquad a_3 = 1, \qquad a_4 = 0
\end{gathered}\]
und folglich
\[\begin{aligned}
A &= (1+\varkappa^2)^2 - 3\varkappa^2 = 1 - \varkappa^2 - \varkappa^4 = 1 - \varkappa^2\varkappa'^2
\\
B &= -(1+\varkappa^2)[2(1+\varkappa^2)^2 - 9\varkappa^2]\\
&= -(1+\varkappa^2)(2-\varkappa^2)(1-2\varkappa^2)\\
&= (1+\varkappa^2)(1+\varkappa'^2)(\varkappa^2-\varkappa'^2)\\
&= (2+\varkappa^2\varkappa'^2)(\varkappa^2-\varkappa'^2),
\end{aligned}
\Sic{3x443}\]
wenn $\varkappa'^2 = 1 - \varkappa^2$ gesetzt ist.

\NFolio{3}{16}Es wird also, wenn wir noch die Diskriminante
\[\Delta = 16\cdot 27\,\mu^6(4A^3 - B^2)\]
beifügen
\Weq{}{9}{\begin{aligned}
g_2 &= 12\mu^2(1-\varkappa^2\varkappa'^2),\\
g_3 &= -4\mu^3(2+\varkappa^2\varkappa'^2)(\varkappa^2-\varkappa'^2),\\
\Delta &= g_2^3 - 27g_3^2 = 27^2\cdot 16\,\mu^6\varkappa^4\varkappa'^4,
\end{aligned}}
und man erhält aus \Go{\Here-e-3-5-6}{(6)}\Sic{3x445} die Transformation
\Weq{}{10}{\frac{dz}{\sqrt{4z^3-g_2z-g_3}} = \frac{dx}{\sqrt{12\mu\,x(1-x)(1-\varkappa^2x)}};}
um die Substitution zu finden, setzen wir $x_1=0$, $x_2=1$, $x_3=1{:}\varkappa^2$, $x_4=\infty$,
$a_0z_4=1$\Sic{3x446} und erhalten
\[a_0U = 1, \qquad a_0V = \frac{-1}{\varkappa^2}, \qquad a_0W = \frac{\varkappa'^2}{\varkappa^2},
\Sic{3x448}\]
folglich
\[e_1 = \mu\,\frac{\varkappa^2-2}{\varkappa^2}, \qquad e_2 = \mu\,\frac{1-2\varkappa^2}{\varkappa^2}, \qquad e_3 = \mu\,\frac{1+\varkappa^2}{\varkappa^2}
\Sic{3x449}\]
\Weq{}{11}{\Tight z = \frac{3\mu}{\varkappa^2}\left(\frac{\varkappa^2+1}{3} - \frac{1}{x}\right).\Sic{3x450}}

\Strich

Bei dieser Transformation des elliptischen Differentials in der Weierstrassschen Normalform wird die Zerlegung der Funktion $f(x)$ in ihre linearen Faktoren, also die Auflösung der biquadratischen Gleichung $f(x)=0$, vorausgesetzt. Eine andere, freilich nicht lineare Transformation, die ohne diese Voraussetzung den gleichen Zweck erreicht, hat Hermite gegeben (Crelles Journal, Bd.~52). Um sie darzustellen, benutzen wir die homogene Form des elliptischen Differentials
\Weq{}{12}{\frac{y\,dx - x\,dy}{\sqrt{f(x,y)}},}
worin
\Weq{}{13}{f(xy) = a_0x^4 + a_1x^3y + a_2x^2y^2 + a_3xy^3 + a_4y^4.\Sic{3x447}}

Diese biquadratische Form hat außer den beiden Invarianten $A$, $B$ noch zwei Kovarianten:
\Weq{e-3-5-14}{14}{\begin{aligned}
H &= \frac{1}{3}\left[\frac{\partial^2 f}{\partial x^2}\frac{\partial^2 f}{\partial y^2} - \left(\frac{\partial^2 f}{\partial x\partial y}\right)^2\right]\\
T &= \frac{1}{12}\left(\frac{\partial f}{\partial x}\frac{\partial H}{\partial y} - \frac{\partial f}{\partial y}\frac{\partial H}{\partial x}\right),
\end{aligned}}
\NFolio{3}{17}wo $H$ und $T$ Formen vierten und sechsten Grades sind, deren
Koeffizienten sich rational und mit ganzzahligen Zahlenkoeffizienten
aus den Koeffizienten von $f$ zusammensetzen. Zwischen diesen
Formen besteht dann noch die Relation
\Weq{e-3-5-15}{15}{H^3 - 48\,AHf^2 - 64\,Bf^3 = -27\,T^2}
(Bd.~I, \Go{\Here-s-1-64}{\S\,70}, 72).

Es ist aber nach dem Eulerschen Satz über homogene
Funktionen
\[\begin{aligned}
4f&=\frac{\partial f}{\partial x}x+\frac{\partial f}{\partial y}y,
&df&=\frac{\partial f}{\partial x}dx+\frac{\partial f}{\partial y}dy,\\
4H&=\frac{\partial H}{\partial x}x+\frac{\partial H}{\partial y}y,
&dH&=\frac{\partial H}{\partial x}dx+\frac{\partial H}{\partial y}dy,
\end{aligned}\]
woraus
\[f\,dH-H\,df=-3\,T(y\,dx-x\,dy),\]
und wenn also nach \Go{\Here-e-3-5-15}{(15)}
\Weq{e-3-5-16}{16}{3\sqrt{3}\,T = \sqrt{-H^3+48\,Af^2H+64\,Bf^3}}
gesetzt wird:
\[\frac{y\,dx-x\,dy}{\sqrt{f}} = \frac{-\sqrt{3}\,(f\,dH-H\,df)}{\sqrt{-(H^3-48\,Af^2H-64\,Bf^3)f}}.\]

Macht man nun die Substitution
\Weq{e-3-5-17}{17}{z = -\frac{\mu H}{4f}}
mit einem unbestimmten Faktor $\mu$, so ergibt sich
\Weq{e-3-5-18}{18}{\frac{y\,dx-x\,dy}{\sqrt{3\mu f}} = \frac{dz}{\sqrt{4z^3-g_2z-g_3}},}
wenn wie früher
\Weq{e-3-5-19}{19}{g_2 = 12\,\mu^2A,\qquad g_3=-4\,\mu^3B.}

Man kann diese Transformation auf ein Differential anwenden,
das schon die Normalform hat. Setzt man
\[f(x,y) = 4x^3y - g_2xy^3 - g_3y^4,\]
so hat man
\[a_0\quad a_1\quad a_2\quad a_3\quad a_4\]
durch
\[0\quad 4\quad 0\quad -g_2\quad -g_3\]
zu ersetzen, und es ergibt sich aus \Go{\Here-e-3-5-7}{(7)}
\[A = 12\,g_2, \qquad B = -27\cdot 16\,g_3.\]

\NFolio{3}{18}Wenn man also $\mu = \frac{1}{12}$ setzt, so gehen die Gleichungen \Go{\Here-e-3-5-19}{(19)}
in die Identitäten $g_2=g_2$, $g_3=g_3$ über.

Wenn man dann $y=1$ setzt, so ergibt die Transformation \Go{\Here-e-3-5-18}{(18)}
\Weq{e-3-5-20}{20}{\dfrac{2\,dx}{\sqrt{4\,x^3-g_2\,x-g_3}} = \dfrac{dz}{\sqrt{4\,z^3-g_2\,z-g_3}}\,.}

Diese Transformation wird nach \Go{\Here-e-3-5-16}{(16)}\Sic{3x451} durch
\[z = \dfrac{-H}{48\,f}\]
vermittelt. Es ergibt sich aber aus \Go{\Here-e-3-5-14}{(14)}:
\[H = -48\left[(x^2+\tfrac{1}{4}g_2)^2 + 2\,g_3\,x\right],\]
und folglich erhalten wir
\Weq{e-3-5-21}{21}{z = \dfrac{(x^2+\tfrac{1}{4}g_2)^2+2\,g_3\,x}{4\,x^3-g_2\,x-g_3}\,.}

Weiter ergibt sich noch aus \Go{\Here-e-3-5-14}{(14)}
\[T = 64\,x^6 - 80\,g_2\,x^4 - 320\,g_3\,x^3 - 20\,g_2^2\,x^2 - 16\,g_2\,g_3\,x + g_2^3 - 32\,g_3^2\]
und dann nach \Go{\Here-e-3-5-16}{(16)}
\Weq{e-3-5-22}{22}{4\sqrt{4\,x^3-g_2\,x-g_3}^{\,3}\ \sqrt{4\,z^3-g_2\,z-g_3} = T\,.\Sic{3x452}}

Durch \Go{\Here-e-3-5-20}{(20)}, \Go{\Here-e-3-5-21}{(21)}, \Go{\Here-e-3-5-22}{(22)} ist \emph{die Multiplikation des elliptischen
Differentials mit} 2 geleistet. Es ist dadurch nicht nur
$z$ als eindeutige (rationale) Funktion von $x$ dargestellt,
sondern auch die eine Quadratwurzel eindeutig durch die andere,
d.\,h. es ist einem \emph{Punkte} $x$ eindeutig ein \emph{Punkt} $z$ zugeordnet.

\WSec{3}{6}{Elliptische Kurven.}{Elliptische Kurven.}
Jede algebraische Abhängigkeit zwischen zwei Veränderlichen
$x$, $y$ wird ausgedrückt durch eine Gleichung der Form
\Weq{e-3-6-1}{1}{F(x,y) = 0\,,}
worin $F(x,y)$ eine ganze Funktion der beiden Veränderlichen $x$, $y$
bezeichnet. Betrachtet man $x$ und $y$ als Cartesische Koordinaten
eines Punktes in der Ebene, so ist \Go{\Here-e-3-6-1}{(1)} die Gleichung einer Kurve
$n$ten Grades, wenn $F$ in bezug auf $x$ und $y$ zusammengenommen
von der $n$ten Dimension ist. Diese Kurve ist dann das geometrische
Bild der algebraischen Abhängigkeit, wobei indessen auch
imaginäre Punkte mit berücksichtigt werden müssen.

\NFolio{3}{19}Ist dann $\Phi(x,y)$ eine ganze oder gebrochene rationale Funktion
von $x$ und $y$, und $y$ von $x$ durch die Gleichung \Go{\Here-e-3-6-1}{(1)} abhängig,
so sind
\Weq{}{2}{\Phi(x,y)\,dx, \qquad \int \Phi(x,y)\,dx}
die zu der Kurve $F$ gehörigen \emph{algebraischen Differentiale und
Integrale.}

Beispielsweise ist, wenn $f(x)$ eine Funktion dritten oder
vierten Grades von $x$ ist,
\[y^2 - f(x) = 0\]
die Gleichung einer Kurve dritten oder vierten Grades, zu der
die mit der Irrationalität $\sqrt{f(x)}$ behafteten \emph{elliptischen
Differentiale und Integrale} gehören.

Wir wollen hier alle Kurven, deren Differentiale und Integrale
auf elliptische reduzierbar sind, \emph{elliptische Kurven}
nennen. Wie das Beispiel zeigt, kommen darunter Kurven dritten
und vierten Grades vor.

Kegelschnitte gehören nicht zu den elliptischen Kurven, weil,
wenn zwischen $x$ und $y$ eine Gleichung zweiten Grades besteht,
$x$ und $y$ als rationale Funktionen eines Parameters $t$
dargestellt werden können, wodurch das algebraische Differential
auf ein rationales nach $t$ zurückgeführt werden kann. Solche
Kurven heißen \emph{rationale Kurven}.

Wir werden sehen, daß alle Kurven dritten Grades ohne Doppel-
oder Rückkehrpunkt zu den elliptischen gehören. Kurven höheren
Grades können nur dann dazu gehören, wenn sie eine gewisse
Anzahl singulärer Punkte haben. Dies ist ein fundamentales
Kapitel in der allgemeinen Theorie der algebraischen Funktionen,
das nicht in den Plan dieses Werkes gehört\footnote{Die
wichtigsten diesen Gegenstand betreffenden Arbeiten sind:

Riemann, Theorie der Abelschen Funktionen [Crelles
Journal, Bd.~54 (1857)]. Mathematische Werke, 2.\ Aufl., S.~88,
487. Nachträge, herausgegeben von Noether und Wirtinger (1902).

Aronhold, Monatsberichte der Berliner Akademie vom
25.\ April 1861.

Clebsch, Über die Anwendung der Abelschen Funktionen
in der Geometrie (Crelles Journal, Bd.~63).

Clebsch, Über diejenigen ebenen Kurven, deren
Koordinaten rationale Funktionen eines Parameters sind (ibid.,
Bd.~64).

Clebsch, Über diejenigen Kurven, deren Koordinaten
sich als elliptische Funktionen eines Parameters darstellen
lassen (ibid., Bd.~64).

Brill, Über diejenigen Kurven, deren Koordinaten sich als hyperelliptische Funktionen eines Parameters darstellen lassen (ibid., Bd.~65).

Clebsch und Gordan, Theorie der Abelschen Funktionen (Teubner, Leipzig 1866).}.

\NFolio{3}{20}Für die Untersuchung algebraischer Differentiale von diesem
Gesichtspunkte ist die Einführung \emph{homogener Variablen} zweckmäßig.
Wir setzen $x = x_1{:}x_3$, $y = x_2{:}x_3$, $x_3^n F(x,y) = f(x_1,x_2,x_3)$;
dann ist $f(x_1,x_2,x_3)$ eine \emph{homogene Funktion} $n^{\text{ter}}$ Ordnung
der drei Veränderlichen $x_1, x_2, x_3$ und
\Weq{}{3}{f(x_1,x_2,x_3) = 0}
die Gleichung einer Kurve $n^{\text{ter}}$ Ordnung in homogenen Koordinaten.
Es wird
\[dx = \frac{x_3\,dx_1 - x_1\,dx_3}{x_3^2}\]
und
\Weq{e-3-6-4}{4}{d\Omega = \Phi(x,y)\,dx = \frac{1}{x_3^2}\,\Phi\!\left(\frac{x_1}{x_3},\frac{x_2}{x_3}\right)(x_3\,dx_1 - x_1\,dx_3).}

Nun ist aber nach dem Eulerschen Satz über homogene
Funktionen, wenn wir mit $f_1, f_2, f_3$ die partiellen Ableitungen
von $f$ nach $x_1, x_2, x_3$ bezeichnen,
\[\begin{aligned}
f_1x_1 + f_2x_2 + f_3x_3 &= 0,\\
f_1\,dx_1 + f_2\,dx_2 + f_3\,dx_3 &= 0,
\end{aligned}\]
daher, wenn $\varrho$ einen Proportionalitätsfaktor bedeutet,
\[\begin{aligned}
f_1 &= \varrho(x_2\,dx_3 - x_3\,dx_2),\\
f_2 &= \varrho(x_3\,dx_1 - x_1\,dx_3),\\
f_3 &= \varrho(x_1\,dx_2 - x_2\,dx_1),
\end{aligned}\]
und wenn man mit $c_1, c_2, c_3$ ganz willkürliche Größen, z.\,B. Konstanten,
bezeichnet:
\[c_1f_1 + c_2f_2 + c_3f_3 = \varrho\,\sum \pm c_1x_2\,dx_3,\]
wenn $\sum \pm c_1x_2\,dx_3$ in üblicher Weise die Determinante
\[\begin{vmatrix} c_1 & c_2 & c_3 \\ x_1 & x_2 & x_3 \\ dx_1 & dx_2 & dx_3 \end{vmatrix}\]
bedeutet. Es folgt also:
\[x_3\,dx_1 - x_1\,dx_3 = \frac{f_2\,\sum \pm c_1x_2\,dx_3}{c_1f_1 + c_2f_2 + c_3f_3},\]
und wenn man
\[\frac{f_2}{x_3^2}\,\Phi\!\left(\frac{x_1}{x_4}, \frac{x_2}{x_3}\right) = \Psi
\Sic{3x453}\]
\NFolio{3}{21}setzt, so ergibt sich aus \Go{\Here-e-3-6-4}{(4)} der Ausdruck für das allgemeinste
zu der Kurve $f$ gehörige algebraische Differential:
\Weq{e-3-6-5}{5}{d\Omega = \frac{\Psi\sum \pm c_1x_2dx_3}{c_1f_1+c_2f_2+c_3f_3},}
worin $\Psi$ eine ganze oder gebrochene homogene Funktion der
$(n-3)$ten Ordnung ist. Die willkürlichen Größen $c_1$, $c_2$, $c_3$
kommen nur scheinbar in diesem Ausdruck vor. In Wirklichkeit
ist er davon ganz unabhängig.

Wir betrachten wieder den Fall $n=3$. Dann ist der einfachste
Fall der, daß $\Psi$ eine Konstante ist, und \Go{\Here-e-3-6-5}{(5)} geht dann
in das elliptische Differential \Example{40}erster Gattung über:
\Weq{}{6}{du = \frac{\sum \pm c_1x_2dx_3}{c_1f_1+c_2f_2+c_3f_3}.}

\emph{Dieses} wollen wir nun mit Hilfe der Kovarianten der ternären
Form dritten Grades auf die Weierstrasssche Form transformieren.

Wir haben Bd.~II, \Go{\Here-s-2-90}{\S\,107} die fundamentalen Kovarianten der
kubischen Form kennen gelernt. Es waren dies außer $f$ selbst:
\[\Delta = \frac{1}{6^3}\begin{vmatrix} f_{11}, & f_{12}, & f_{13} \\ f_{21}, & f_{22}, & f_{23} \\ f_{31}, & f_{32}, & f_{33} \end{vmatrix}, \quad
J = \frac{1}{36}\begin{vmatrix} f_{11}, & f_{12}, & f_{13}, & \Delta_1 \\ f_{21}, & f_{22}, & f_{23}, & \Delta_2 \\ f_{31}, & f_{32}, & f_{33}, & \Delta_3 \\ \Delta_1, & \Delta_2, & \Delta_3, & 0 \end{vmatrix},\]
\[\Tight K = \frac{1}{9}\begin{vmatrix} f_1, & \Delta_1, & J_1 \\ f_2, & \Delta_2, & J_2 \\ f_3, & \Delta_3, & J_3 \end{vmatrix},\]
wobei die Indizes 1, 2, 3 die Differentiation nach den Variablen
$x_1$, $x_2$, $x_3$ bedeuten.

Es folgt aus dem Multiplikationssatz der Determinanten, da
$f$ und $df=0$ sind:
\[\begin{vmatrix} c_1, & c_2, & c_3 \\ x_1, & x_2, & x_3 \\ dx_1, & dx_2, & dx_3 \end{vmatrix}
\begin{vmatrix} f_1, & f_2, & f_3 \\ \Delta_1, & \Delta_2, & \Delta_3 \\ J_1, & J_2, & J_3 \end{vmatrix}
=
\begin{vmatrix} \sum x_i\Delta_i, & d\Delta \\ \sum x_iJ_i, & dJ \end{vmatrix}
\sum c_if_i\]
\[\Tight = 3\sum c_if_i(\Delta dJ - 2Jd\Delta),\]
und daraus
\Weq{e-3-6-7}{7}{du = 3\frac{\Delta dJ-2Jd\Delta}{K}.\Sic{3x454}}

\NFolio{3}{22}Mit Hilfe der Kovarianten haben wir die Form $f(x)$ auf die
\emph{kanonische Form}
\[\varphi(y) = y_1^3+y_2^3+y_3^3+6my_1y_2y_3\]
reduziert.

Wir haben, wenn $r$ die Substitutionsdeterminante bedeutet:
\[\begin{aligned}
P &= \frac{(2+m^3)m^3f^2+(2-5m^3)mr^2f\Delta+3m^2r^4\Delta^4-r^6J}{(1+8m^3)^2},
\\
Q &= \frac{(1+2m^3)f-6mr^2\Delta}{1+8m^3}, \\
R &= \frac{m^2f+r^2\Delta}{1+8m^3}
\end{aligned}
\Sic{3x455}\]
gesetzt und erhielten $y_1^3$, $y_2^3$, $y_3^3$ als Wurzeln der kubischen
Gleichung
\[u^3-Qu^2+Pu-R^3=0,\]
und die Diskriminante dieser kubischen Gleichung ist
\[D_1 = \frac{r^{18}K^2}{(1+8m^3)^6}.\]

Drückt man diese Diskriminante durch $P$, $Q$, $R$ aus, so erhält
man $K^2$ rational durch $f$, $\Delta$, $J$ dargestellt. Wir haben an der
erwähnten Stelle der Algebra diesen Ausdruck nicht explizite angegeben. Jetzt müssen wir ihn aber bilden, wenn auch nur unter
der Voraussetzung $f=0$, d.\,h. nur für die Punkte der Kurve.
Es ist aber [nach Bd.~I, \Go{\Here-s-1-46}{\S\,50}, (10)]
\[D_1 = P^2Q^2+18PQR^3-4P^3-4Q^3R^3-27R^6.\]

Darin hat man zu setzen:
\[P = \frac{3m^2r^4\Delta^2-r^6J}{(1+8m^3)^2}, \quad Q = \frac{-6mr^2\Delta}{1+8m^3}, \quad R = \frac{r^2\Delta}{1+8m^3},\]
und man erhält durch eine nicht schwierige Rechnung, wenn man
mit $S$ und $T$ die beiden \emph{Invarianten} der Kurve dritter Ordnung
bezeichnet (Bd.~II, \Go{\Here-s-2-91}{\S\,108}),
\[(1+8m^3)^6D_1 = r^{18}(4J^3+108SJ\Delta^4-27T\Delta^6),\]
und folglich
\Weq{e-3-6-8}{8}{K^2 = 4J^3+108SJ\Delta^4-27T\Delta^6.}

Diese Gleichung ist aber nicht identisch, sondern nur unter
der Voraussetzung $f=0$ befriedigt. Der vollständige Ausdruck
von $K^2$ durch $J$, $\Delta$, $f$ wird sehr viel komplizierter.

\NFolio{3}{23}Setzt man
\Weq{}{9}{\frac{J}{\Delta^2} = 3z, \quad dz = \frac{1}{3}\frac{\Delta dJ-2Jd\Delta}{\Delta^3},}
so ergibt sich aus \Go{\Here-e-3-6-8}{(8)}
\[K^2 = 27\Delta^6(4z^3+12Sz-T)\]
und aus \Go{\Here-e-3-6-7}{(7)}
\Weq{}{10}{du = \frac{1}{\sqrt3}\frac{dz}{\sqrt{4z^3+12Sz-T}},\Sic{3x456}}
und dies ist die Weierstrasssche Normalform für $g_2=-12S$,
$g_3=T$.

\WSec{3}{7}{Elliptische Raumkurven vierter Ordnung.}{Elliptische Raumkurven vierter Ordnung.}
Man kann algebraische Funktionen einer Veränderlichen auch
durch Gleichungen zwischen mehreren Variablen darstellen, wenn
man die Anzahl der Gleichungen entsprechend vergrößert. Nimmt
man z.\,B. drei Variable $x$, $y$, $z$ und läßt zwischen ihnen zwei
Gleichungen
\Weq{e-3-7-1}{1}{\varphi(x,y,z) = 0, \qquad \psi(x,y,z) = 0}
bestehen, so kann man aus diesen beiden Gleichungen z.\,B. $x$
eliminieren und erhält eine Gleichung zwischen $y$ und $z$, durch
die $y$ als algebraische Funktion von $z$ definiert ist. Es kann
dann, wenn man gewisse Ausnahmefälle ausschließt, $x$ und jede
rationale Funktion von $x$, $y$, $z$ rational durch $y$ und $z$ dargestellt
werden. Die Integrale der Form
\Weq{e-3-7-2}{2}{\int F(x,y,z)\,dz,}
in denen $F$ eine rationale Funktion bedeutet, gehören dann zu
dem durch \Go{\Here-e-3-7-1}{(1)} dargestellten algebraischen Gebilde. Nimmt man
$x$, $y$, $z$ als Cartesische Koordinaten im Raume an, so stellt \Go{\Here-e-3-7-1}{(1)}
eine Raumkurve als den Durchschnitt zweier Flächen $\varphi=0$,
$\psi=0$ dar, und die Integrale \Go{\Here-e-3-7-2}{(2)} gehören zu dieser Raumkurve.
Die Kurve heißt wieder \emph{elliptisch}, wenn diese Integrale elliptisch sind.

Wir wollen diese Betrachtungen auf die \emph{Raumkurven vierter
Ordnung erster Spezies} anwenden, d.\,h. auf die Kurven vierter
Ordnung, die sich als vollständiger Durchschnitt zweier Flächen
zweiten Grades darstellen lassen.

\NFolio{3}{24}Wir führen wieder homogene Koordinaten $x_1$, $x_2$, $x_3$, $x_4$ ein
und nehmen die Gleichungen zweier gegebenen Flächen zweiten
Grades in der Form an:
\Weq{}{3}{\begin{aligned} \varphi(x_1,x_2,x_3,x_4) &= \sum a_{ik}x_ix_k, \\ \psi(x_1,x_2,x_3,x_4) &= \sum b_{ik}x_ix_k. \end{aligned}}

Die beiden Flächen bestimmen ein \emph{Flächenbüschel} zweiter
Ordnung $\xi\varphi=\eta\psi$. Alle Flächen des Büschels schneiden sich
in einer Raumkurve vierter Ordnung, die wir die \emph{Grundkurve}
nennen. Man erhält dieselbe Kurve und dasselbe Büschel, wenn
man die Funktionen $\varphi$ und $\psi$ durch $\varphi'$, $\psi'$ ersetzt, die aus $\varphi$, $\psi$
mittels der linearen Substitution $\begin{pmatrix} m & n \\ p & q \end{pmatrix}$, also durch
\Weq{e-3-7-4}{4}{\begin{aligned} \varphi' &= m\varphi+n\psi, \\ \psi' &= p\varphi+q\psi \end{aligned}}
abgeleitet wird, deren Determinante $r=mq-np$ von Null
verschieden ist. Dadurch ergibt sich die Identität
\Weq{e-3-7-5}{5}{\xi\varphi+\eta\psi = \xi'\varphi'+\eta'\psi',}
worin
\Weq{e-3-7-6}{6}{\begin{aligned} \xi &= m\xi'+p\eta', \\ \eta &= n\xi'+q\eta' \end{aligned}}
eine lineare Transformation der Variablen $\xi$, $\eta$ darstellt. Außer
dieser \emph{binären Substitution} kommt noch eine lineare quaternäre Substitution der Variablen $x_1$, $x_2$, $x_3$, $x_4$ (Koordinatentransformation) in Betracht, deren Determinante wir $=1$ annehmen
können.

Jede quadratische Form besitzt diesen letzteren Transformationen gegenüber eine \emph{Invariante}, nämlich die Hessesche
Determinante (Bd.~I, \Go{\Here-s-1-56}{\S\,62}, 63, 66), und wir erhalten also als
Invariante der Form \Go{\Here-e-3-7-5}{(5)}:
\Weq{}{7}{f(\xi,\eta) = \sum \pm(\xi a_{11}+\eta b_{11})(\xi a_{22}+\eta b_{22})(\xi a_{33}+\eta b_{33})(\xi a_{44}+\eta b_{44}).}

Dies ist eine binäre biquadratische Form der Variablen $\xi$, $\eta$,
die wir, entwickelt, so darstellen:
\Weq{e-3-7-8}{8}{f(\xi,\eta) = a_0\xi^4+a_1\xi^3\eta+a_2\xi^2\eta^2+a_3\xi\eta^3+a_4\eta^4.}

Die Koeffizienten dieser biquadratischen Form $a_0$, $a_1$, $a_2$, $a_3$, $a_4$
ändern sich nicht bei einer Koordinatentransformation. Sie heißen
daher \emph{simultane Invarianten} des Formenpaares $\varphi$, $\psi$ ($a_0$ und
$a_4$ sind die Determinanten von $\varphi$ und von $\psi$).

\NFolio{3}{25}Die $a_i$ ändern sich, wenn man die $\xi$, $\eta$ einer Substitution \Go{\Here-e-3-7-6}{(6)}
unterwirft. Bildet man aber die Invarianten der Form \Go{\Here-e-3-7-8}{(8)} (nach
Algebra, Bd.~I, \Go{\Here-s-1-64}{\S\,70}), so erhält man Funktionen der Koeffizienten,
die auch diesen Substitutionen gegenüber invariant sind, die also
nicht zu den individuellen Formen $\varphi$, $\psi$, sondern zu dem
ganzen Büschel und also auch zu ihrem Durchschnitt, der Grundkurve,
gehören. Wir nennen sie \emph{Invarianten der Grundkurve}. In bezug auf das
Formensystem $\varphi$, $\psi$ werden sie auch \emph{Kombinanten} genannt.
Die Grundkurve hat also zwei Invarianten:
\Weq{}{9}{\begin{aligned}
A &= a_2^2 - 3\,a_1a_3 + 12\,a_0a_4,\\
B &= 27\,a_1^2a_4 + 27\,a_0a_3^2 + 2\,a_2^3 - 72\,a_0a_2a_4 - 9\,a_1a_2a_3,
\end{aligned}}
aus denen man die \emph{Diskriminante} $D$ nach der Formel
\Weq{}{10}{27\,D = 4\,A^3 - B^2}
ableitet. In bezug auf die Koeffizienten von $\varphi$ und $\psi$ sind die
Invarianten $A$, $B$, $D$ von den Graden 8, 12, 24.

Das Formensystem $\varphi$, $\psi$ hat \emph{zwei simultane quadratische
Kovarianten}, die man ebenso wie die Kovariante $C$ (in Algebra I,
\Go{\Here-s-1-59}{\S\,65}) ableitet. Die erste von ihnen ist, wenn wir
$\psi_1 = \dfrac{1}{2}\dfrac{\partial \psi}{\partial x_1},\Br  \dots$
setzen:
\Weq{}{11}{\Phi = \begin{vmatrix}
a_{11}, & a_{12}, & a_{13}, & a_{14}, & \psi_1\\
a_{21}, & a_{22}, & a_{23}, & a_{24}, & \psi_2\\
a_{31}, & a_{32}, & a_{33}, & a_{34}, & \psi_3\\
a_{41}, & a_{42}, & a_{43}, & a_{44}, & \psi_4\\
\psi_1, & \psi_2, & \psi_3, & \psi_4, & 0
\end{vmatrix}\Sic{3x457}}
und die zweite $\Psi$ erhält man daraus, indem man $a_{ik}$ mit $b_{ik}$
und $\psi$ mit $\varphi$ vertauscht.

Die Gleichung $\Phi = 0$ drückt eine Fläche zweiten Grades aus (die
nicht zum Büschel gehört), die der geometrische Ort der Punkte $x$
ist, deren Polaren in bezug auf $\psi$ die Fläche $\varphi$ berühren.

Wir nehmen jetzt an, daß die Diskriminante $D$ von Null verschieden
ist. Dann lassen sich die beiden Funktionen $\varphi$, $\psi$
simultan in die Summe von vier Quadraten transformieren:
\Weq{e-3-7-12}{12}{\begin{aligned}
\varphi &= \alpha_1y_1^2 + \alpha_2y_2^2 + \alpha_3y_3^2 + \alpha_4y_4^2,\\
\psi &= \beta_1y_1^2 + \beta_2y_2^2 + \beta_3y_3^2 + \beta_4y_4^2,
\end{aligned}}
worin die $y_i$ lineare Funktionen der $x_i$ sind. Dies ist die
\emph{kanonische Form} des Funktionenpaares. Es wird dann:
\Weq{e-3-7-13}{13}{f(\xi,\eta) = (\xi\alpha_1+\eta\beta_1)(\xi\alpha_2+\eta\beta_2)(\xi\alpha_3+\eta\beta_3)(\xi\alpha_4+\eta\beta_4),}
\NFolio{3}{26}und die Funktionen $\Phi$, $\Psi$ erhalten die kanonische Form:
\Weq{e-3-7-14}{14}{\begin{aligned}
\Phi &= \sum\,\beta_1^2\alpha_2\alpha_3\alpha_4\,y_1^2,\\
\Psi &= \sum\,\alpha_1^2\beta_2\beta_3\beta_4\,y_1^2.
\end{aligned}}

Die Determinante des Systems \Go{\Here-e-3-7-12}{(12)}, \Go{\Here-e-3-7-14}{(14)}, als lineare Gleichungen für
$y_1^2$, $y_2^2$, $y_3^2$, $y_4^2$ betrachtet, ist
\Weq{e-3-7-15}{15}{\begin{vmatrix}
\alpha_1^2\beta_2\beta_3\beta_4, & \alpha_2^2\beta_1\beta_3\beta_4, & \alpha_3^2\beta_1\beta_2\beta_4, & \alpha_4^2\beta_1\beta_2\beta_3\\
\beta_1^2\alpha_2\alpha_3\alpha_4, & \beta_2^2\alpha_1\alpha_3\alpha_4, & \beta_3^2\alpha_1\alpha_2\alpha_4, & \beta_4^2\alpha_1\alpha_2\alpha_3\\
\alpha_1, & \alpha_2, & \alpha_3, & \alpha_4\\
\beta_1, & \beta_2, & \beta_3, & \beta_4
\end{vmatrix}.}

Sie verschwindet, wenn $\alpha_1:\alpha_2 = \beta_1:\beta_2$ wird, weil
dann die beiden ersten Kolonnen miteinander proportional werden, und
ebenso wenn $\alpha_i:\alpha_k = \beta_i:\beta_k$ wird. Es ist daher
\Go{\Here-e-3-7-15}{(15)} als ganze Funktion der $\alpha$, $\beta$ betrachtet, teilbar durch
\Weq{}{16}{\alpha_i\beta_k - \alpha_k\beta_i = (\alpha_i\beta_k),}
und folglich auch durch das Produkt aller dieser Faktoren
\Weq{e-3-7-17}{17}{(\alpha_1\beta_2)(\alpha_1\beta_3)(\alpha_1\beta_4)(\alpha_2\beta_3)(\alpha_2\beta_4)(\alpha_3\beta_4) = \Delta.}
Aus der Vergleichung der Grade ergibt sich, daß sich die beiden
Funktionen \Go{\Here-e-3-7-15}{(15)}, \Go{\Here-e-3-7-17}{(17)} nur durch einen Zahlenfaktor unterscheiden
können, und dieser ergibt sich aus der Annahme $\beta_1 = 0$,
$\alpha_2 = 0$, $\alpha_4 = 0$\Sic{3x458} gleich 1. Die Determinante \Go{\Here-e-3-7-15}{(15)} ist
also dem Produkt $\Delta$ gleich, und das Quadrat von $\Delta$ ist die
Diskriminante $D$ der Funktion $f(\xi,\eta)$, also gleich der
Funktion $D$, von der wir angenommen haben, daß sie von Null
verschieden sei. Es lassen sich also die $y_1^2$, $y_2^2$, $y_3^2$,
$y_4^2$ linear durch $\varphi$, $\psi$, $\Phi$, $\Psi$ darstellen.

\Strich

Die Kovarianten $\Phi$, $\Psi$ ändern sich, wenn $\varphi$ und $\psi$
nach \Go{\Here-e-3-7-4}{(4)} durch $\varphi'$, $\psi'$ ersetzt werden. Sie gehören also
nicht zu der Grundkurve, sondern zu dem Formenpaar $\varphi$, $\psi$.
Aber es gehen bei dieser Substitution $\Phi$ und $\Psi$ als lineare
Funktionen von $y_1^2$, $y_2^2$, $y_3^2$, $y_4^2$ in lineare
Funktionen von $\varphi$, $\psi$, $\Phi$, $\Psi$ über. Diese Ausdrücke
sind ziemlich kompliziert. Wir brauchen sie hier aber nur für die
Punkte der Grundkurve, also für $\varphi = 0$, $\psi = 0$, und unter
dieser Voraussetzung werden sie sehr einfach. Es ist da nämlich
\Weq{e-3-7-18}{18}{\begin{aligned}
\Phi' &= \sum\,(p\alpha_1+q\beta_1)^2(m\alpha_2+n\beta_2)(m\alpha_3+n\beta_3)(m\alpha_4+n\beta_4)\,y_1^2,\\
\Psi' &= \sum\,(m\alpha_1+n\beta_1)^2(p\alpha_2+q\beta_2)(p\alpha_3+q\beta_3)(p\alpha_4+q\beta_4)\,y_1^2,
\end{aligned}}
\NFolio{3}{27}und daraus ist nach \Go{\Here-e-3-7-12}{(12)} und \Go{\Here-e-3-7-14}{(14)} abzuleiten:
\[\begin{aligned}
\Phi' &= M\Phi + N\Psi,\\
\Psi' &= P\Phi + Q\Psi,
\end{aligned}\]
worin die Koeffizienten $M$, $N$, $P$, $Q$ noch zu bestimmen sind.
Wir können dies durch Rechnung ausführen. Ohne Rechnung ergibt sich
das Resultat auf folgendem Wege:

Die $M$, $N$ sind ganze Funktionen zweiten Grades von $p$, $q$ und
dritten Grades von $m$, $n$. Nimmt man $p:q = m:n$, also
$r = mq - np = 0$, so gehen $\Phi'$ und $\dfrac{\partial \Phi'}{\partial p}$
nach \Go{\Here-e-3-7-18}{(18)} in lineare Verbindungen von $\varphi$ und $\psi$ über und
verschwinden also. Daraus folgt, daß $M$ und $N$ durch $r^2$ teilbar
sind, und die Quotienten sind lineare Funktionen von $m$ und $n$. Da
aber für die beiden Fälle $\begin{pmatrix} m & n\\ p & q \end{pmatrix} = \begin{pmatrix} 1 & 0\\ 0 & 1 \end{pmatrix},\ \begin{pmatrix} 0 & 1\\ 1 & 0 \end{pmatrix}$
$\Phi'$ in $\Phi$ und in $\Psi$ übergehen muß, und da man dieselbe
Betrachtung auf $\Psi'$ anwenden kann, so folgt:
\Weq{e-3-7-19}{19}{\begin{aligned}\Phi' &= r^2(m\Phi+n\Psi),\\ \Psi' &= r^2(p\Phi+q\Psi).\end{aligned}}

Es werden also (von dem Faktor $r^2$ abgesehen) die Funktionen
$\Phi$, $\Psi$ mit den $\varphi$, $\psi$ \emph{kongredient} transformiert.
(Über die strenge Begründung dieser Schlüsse sehe man Bd.~I, \Go{\Here-s-1-51}{\S\,20}.)

Aus diesen Ergebnissen können wir auf einfache Weise, immer unter der
Voraussetzung $\varphi = 0$, $\psi = 0$, die $y_i^2$ durch $\Phi$ und
$\Psi$ ausdrücken, also die linearen Gleichungen \Go{\Here-e-3-7-12}{(12)}, \Go{\Here-e-3-7-14}{(14)} auflösen.
Wenn wir nämlich die Formeln \Go{\Here-e-3-7-19}{(19)} auf die Substitution
\[\begin{pmatrix} m, & n\\ p, & q \end{pmatrix} = \begin{pmatrix} \beta_1, & -\alpha_1\\ 0, & 1 \end{pmatrix}\]
anwenden, so ist $r = \beta_1$, die Funktion $\psi'$ bleibt
ungeändert $= \psi$ und $\varphi'$ geht aus $\varphi$ hervor, wenn
\[\alpha_1,\quad \alpha_2,\quad \alpha_3,\quad \alpha_4\]
durch
\[0,\quad (\alpha_2\beta_1),\quad (\alpha_3\beta_1),\quad (\alpha_4\beta_1)\]
ersetzt werden. Es wird also nach \Go{\Here-e-3-7-14}{(14)}
\[\Phi' = \beta_1^2(\alpha_2\beta_1)(\alpha_3\beta_1)(\alpha_4\beta_1)\,y_1^2\]
und folglich nach \Go{\Here-e-3-7-19}{(19)}:
\Weq{}{20}{\begin{aligned}
(\alpha_2\beta_1)(\alpha_3\beta_1)(\alpha_4\beta_1)\,y_1^2 &= \alpha_1\Phi - \beta_1\Psi,\\
(\alpha_1\beta_2)(\alpha_3\beta_2)(\alpha_4\beta_2)\,y_2^2 &= \alpha_2\Phi - \beta_2\Psi,\\
(\alpha_1\beta_3)(\alpha_2\beta_3)(\alpha_4\beta_3)\,y_3^2 &= \alpha_3\Phi - \beta_3\Psi,\\
(\alpha_1\beta_4)(\alpha_2\beta_4)(\alpha_3\beta_4)\,y_4^2 &= \alpha_4\Phi - \beta_4\Psi.
\end{aligned}\Sic{3x459}}

\NFolio{3}{28}Das Produkt des konstanten Faktors auf der linken Seite ist die
Diskriminante $D$, und man erhält also nach \Go{\Here-e-3-7-13}{(13)}
\Weq{e-3-7-21}{21}{\begin{aligned}
D\,y_1^2y_2^2y_3^2y_4^2 &= f(\Phi, -\Psi)\\
&= a_0\Phi^4 - a_1\Phi^3\Psi + a_2\Phi^2\Psi^2 - a_3\Phi\Psi^3 + a_4\Psi^4,
\end{aligned}\Sic{3x461}}
und die $y_i^2$ sind also die linearen Faktoren dieser biquadratischen
Form.

\Strich

Es gibt noch eine weitere simultane Kovariante der Form $\varphi$,
$\psi$, nämlich die Jacobische Funktionaldeterminante der vier
Funktionen $\varphi$, $\psi$, $\Phi$, $\Psi$. Wir bezeichnen sie so:
\Weq{}{22}{K = \begin{vmatrix}
\varphi_1, & \varphi_2, & \varphi_3, & \varphi_4\\
\psi_1, & \psi_2, & \psi_3, & \psi_4\\
\Phi_1, & \Phi_2, & \Phi_3, & \Phi_4\\
\Psi_1, & \Psi_2, & \Psi_3, & \Psi_4
\end{vmatrix}.}

Bildet man sie für die kanonische Form, so ergibt sich nach \Go{\Here-e-3-7-12}{(12)},
\Go{\Here-e-3-7-14}{(14)}, \Go{\Here-e-3-7-15}{(15)}
\[K = -\Delta\,y_1y_2y_3y_4,\]
und da $\Delta^2 = D$ ist:
\[K^2 = D\,y_1^2y_2^2y_3^2y_4^2,\]
also haben wir nach \Go{\Here-e-3-7-21}{(21)}
\Weq{e-3-7-23}{23}{K_2 = f(\Phi, -\Psi).\Sic{3x460}}

\Strich

Die biquadratische Form $f(\Phi, -\Psi)$ hat zwei Kovarianten, die
wir wie in Bd.~I, \Go{\Here-s-1-64}{\S\,70} so bezeichnen:
\Weq{}{24}{\begin{aligned}
H &= \frac{1}{3}\begin{vmatrix}
\dfrac{\partial^2 f}{\partial \Phi^2}, & -\dfrac{\partial^2 f}{\partial \Phi\,\partial \Psi}\\
\dfrac{\partial^2 f}{\partial \Psi\,\partial \Phi}, & -\dfrac{\partial^2 f}{\partial \Psi^2}
\end{vmatrix},\\
T &= \frac{1}{12}\begin{vmatrix}
f'(\Phi), & f'(-\Psi)\\
H'(\Phi), & H'(-\Psi)
\end{vmatrix}.
\end{aligned}\Sic{3x462}}

Sie sind vom vierten und sechsten Grade in der $\Phi$, $\Psi$, also
vom achten und zwölften Grade in den $x_i$. Es sind \emph{Kovarianten der
Grundkurve} (Kombinanten von $\varphi$ und $\psi$), und es besteht
zwischen ihnen die Relation:
\Weq{}{25}{H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = -27\,T^2.}

\Strich

\NFolio{3}{29}Das allgemeinste zu der Grundkurve gehörige Integral \Go{\Here-e-3-7-2}{(2)} geht durch
Einführung homogener Variabler $z = x_3 : x_4$ in folgende Form über:
\[\int F(x,y,z)\,\frac{x_3\,dx_4 - x_4\,dx_3}{x_4^2},
\Sic{3x464}\]
oder wenn man
\[F(x,y,z) = x_4^2\,\frac{F(x_1,x_2,x_3,x_4)}{\varphi_1\psi_2 - \varphi_2\psi_1}\]
setzt, in
\[\int F(x_1,x_2,x_3,x_4)\,\frac{x_3\,dx_4 - x_4\,dx_3}{\varphi_1\psi_2 - \varphi_2\psi_1},\]
worin $F$ eine homogene Funktion 0ten Grades ist. Der einfachste Fall ist
$F=1$, und wir betrachten also das Integral erster Gattung:
\Weq{e-3-7-26}{26}{u = \int \frac{x_3\,dx_4 - x_4\,dx_3}{\varphi_1\psi_2 - \varphi_2\psi_1}\,.}

Nun bilden wir nach dem Multiplikationssatze der Determinanten das
Produkt $K(x_3\,dx_4 - x_2\,dx_4)$\Sic{3x463},
also wegen $\varphi=0$, $\psi=0$:
\[\begin{vmatrix}
\varphi_1, & \varphi_2, & \varphi_3, & \varphi_4 \\
\psi_1, & \psi_2, & \psi_3, & \psi_4 \\
\Phi_1, & \Phi_2, & \Phi_3, & \Phi_4 \\
\Psi_1, & \Psi_2, & \Psi_3, & \Psi_4
\end{vmatrix}
\begin{vmatrix}
1, & 0, & 0, & 0 \\
0, & 1, & 0, & 0 \\
x_1, & x_2, & x_3, & x_4 \\
dx_1, & dx_2, & dx_3, & dx_4
\end{vmatrix}
=
\begin{vmatrix}
\varphi_1, & \varphi_2, & 0, & 0 \\
\psi_1, & \psi_2, & 0, & 0 \\
\Phi_1, & \Phi_2, & \Phi, & d\Phi \\
\Psi_1, & \Psi_2, & \Psi, & d\Psi
\end{vmatrix}\]
\[\Tight = (\varphi_1\psi_2 - \varphi_2\psi_1)(\Phi\,d\Psi - \Psi\,d\Phi),\]
und folglich ergibt sich aus \Go{\Here-e-3-7-26}{(26)} und \Go{\Here-e-3-7-23}{(23)}
\Weq{}{27}{u = \int \frac{\Phi\,d\Psi - \Psi\,d\Phi}{K} = \int \frac{\Phi\,d\Psi - \Psi\,d\Phi}{\sqrt{f(\Phi,-\Psi)}}\,.\Sic{3x465}}

Wendet man hierauf die Transformation des \Go{\Here-s-3-5}{\S\,5} an, indem man $x,y$
durch $\Phi, -\Psi$ ersetzt, so folgt
\[u = \sqrt{3}\int \frac{f\,dH - H\,df}{\sqrt{-(H^3 - 48\,Af^2H - 64\,Bf^3)f}},\]
und wenn man in \Go{\Here-e-3-5-17}{\S\,5, (17)} $\mu = 3$, also
\[z = -\frac{3H}{4f}\]
setzt:
\[u = 3\int \frac{dz}{\sqrt{4z^3 - g_2 z - g_3}},\]
\[\Tight g_2 = 12\cdot 9\,A, \qquad g_3 = -4\cdot 27\,B.\]

\NextFolio{3}{30}\WSec{3}{8}{Das Jacobische Transformationsprinzip.}{Das Jacobische Transformationsprinzip.}
Die Jacobische Transformationstheorie stellt sich im allgemeinen die
Aufgabe, ein elliptisches Differential durch eine algebraische
Substitution auf ein anderes elliptisches Differential zurückzuführen.
Indem wir hier die Grundlagen dieser Theorie auseinandersetzen, bedienen
wir uns der Darstellung des elliptischen Differentials in homogenen
Variablen [\Go{\Here-e-3-1-4}{\S\,1, (4)}]:
\Weq{e-3-8-1}{1}{\frac{x\,dy - y\,dx}{\sqrt{f(x,y)}}\,,}
und substituieren darin für $x,y$ zwei teilerfremde ganze homogene
Funktionen gleichen, aber beliebigen Grades $n$ zweier neuer Variablen
$\xi,\eta$:
\Weq{}{2}{x = U(\xi,\eta), \qquad y = V(\xi,\eta).}

Aus den Gleichungen
\[\begin{aligned}
nU &= \xi\,\frac{\partial U}{\partial \xi} + \eta\,\frac{\partial U}{\partial \eta}, &
dU &= d\xi\,\frac{\partial U}{\partial \xi} + d\eta\,\frac{\partial U}{\partial \eta},\\
nV &= \xi\,\frac{\partial V}{\partial \xi} + \eta\,\frac{\partial V}{\partial \eta}, &
dV &= d\xi\,\frac{\partial V}{\partial \xi} + d\xi\,\frac{\partial V}{\partial \eta}
\end{aligned}
\Sic{3x466}\]
folgt sodann
\Weq{}{3}{U\,dV - V\,dU = H(\xi\,d\eta - \eta\,d\xi),}
wenn $H$ die Funktionaldeterminante
\Weq{}{4}{H = \frac{1}{n}\left(\frac{\partial U}{\partial \xi}\frac{\partial V}{\partial \eta} - \frac{\partial V}{\partial \xi}\frac{\partial U}{\partial \eta}\right)}
bedeutet.

Danach geht das elliptische Differential \Go{\Here-e-3-8-1}{(1)} in das folgende über:
\Weq{e-3-8-5}{5}{H\,\frac{\xi\,d\eta - \eta\,d\xi}{\sqrt{f(U,V)}}\,.}

Damit nun dieses Differential wieder die Form eines elliptischen erhält,
ist erforderlich, daß von der Funktion $f(U,V)$, deren Grad der $4n$te
ist, sich ein quadratischer Faktor $T^2$ vom Grade $4n-4$ absondern
lasse, also, wenn $\varphi(\xi,\eta)$ eine Funktion vierten Grades
bedeutet, daß
\Weq{e-3-8-6}{6}{f(U,V) = T^2\,\varphi(\xi,\eta)}
werde, wodurch, wenn
\Weq{}{7}{\frac{T}{H} = M}
\NFolio{3}{31}gesetzt wird, das Differential \Go{\Here-e-3-8-5}{(5)} in
\Weq{e-3-8-8}{8}{\frac{1}{M}\,\frac{\xi\,d\eta - \eta\,d\xi}{\sqrt{\varphi(\xi,\eta)}}}
übergeht. Es läßt sich nun nachweisen, daß, sobald die Bedingung \Go{\Here-e-3-8-6}{(6)}
erfüllt ist, $H$ durch $T$ teilbar, und also, da der Grad beider
Funktionen derselbe ist, $M$ eine Konstante wird. Diese Konstante heißt
der \Example{100}\emph{Multiplikator} der Transformation.

Bemerken wir nämlich, daß, da $f(x,y)$ keinen quadratischen Faktor
enthält, die beiden Funktionen
\[\frac{\partial f}{\partial x}, \quad \frac{\partial f}{\partial y}\]
keinen gemeinschaftlichen Teiler haben, und daß infolgedessen, weil $U$
und $V$ teilerfremd sind, auch
\[\frac{\partial f}{\partial U}, \quad \frac{\partial f}{\partial V}\]
keinen gemeinschaftlichen Teiler (in Beziehung auf $\xi,\eta$) haben, so
lassen sich zwei Funktionen $\alpha,\beta$ von $\xi,\eta$ so bestimmen,
daß
\[\alpha\,\frac{\partial f}{\partial U} + \beta\,\frac{\partial f}{\partial V}\]
zu einer beliebig gegebenen Funktion $T$ teilerfremd ist. Man kann z.\,B.
$\alpha$ teilerfremd zu $T$ und $\beta$ durch die in $\partial f/\partial U$
nicht aufgehenden Teiler von $T$ teilbar, dagegen durch die
gemeinschaftlichen Teiler von $T$ und $\partial f/\partial U$ unteilbar
annehmen. Wenn wir nun die Gleichung \Go{\Here-e-3-8-6}{(6)}, die wir als erfüllt
voraussetzen, nach $\xi,\eta$ differentiieren, so folgt:
\[\begin{aligned}
\frac{\partial f}{\partial U}\frac{\partial U}{\partial \xi} + \frac{\partial f}{\partial V}\frac{\partial V}{\partial \xi} &= TX,\\
\frac{\partial f}{\partial U}\frac{\partial U}{\partial \eta} + \frac{\partial f}{\partial V}\frac{\partial V}{\partial \eta} &= TY,
\end{aligned}\]
und daraus durch Auflösung in bezug auf $\partial f/\partial U$,
$\partial f/\partial V$:
\[H\left(\alpha\,\frac{\partial f}{\partial U} + \beta\,\frac{\partial f}{\partial V}\right) = TZ,\]
worin $X,Y,Z$ ganze homogene Funktionen von $\xi,\eta$ sind. Aus der
letzten Gleichung aber schließt man, daß $H$ durch $T$ teilbar sein muß.

\NFolio{3}{32}Demnach ist unser ganzes Problem enthalten in der Gleichung \Go{\Here-e-3-8-6}{(6)}, die
nichts anderes besagt, als daß die Funktion $4n$ten Grades $f(U,V)$,
$2n-2$ quadratische Faktoren enthalten soll. Zur Befriedigung der
hieraus folgenden $(2n-2)$ Bedingungen hat man die $2n+2$ in $U,V$
enthaltenen Koeffizienten zur Verfügung, so daß vier von diesen
unbestimmt bleiben. Dies war vorauszusehen, da für $\xi,\eta$ beliebige
homogene lineare Funktionen von $\xi,\eta$ eingeführt werden können. Man
kann diese vier überzähligen Konstanten dazu verwenden, um das
Differential \Go{\Here-e-3-8-8}{(8)} in eine Normalform zu bringen. Da aber die
Bedingungsgleichungen für die Koeffizienten von $U,V$ nicht linear sind,
so gibt es für einen gegebenen Transformationsgrad mehrere
Transformationen.

Wir werden diesem Transformationsproblem später von einer ganz anderen
Seite her wieder begegnen und weit tiefer darauf eingehen müssen. Es
soll daher auf die Einzelheiten des algebraischen Problems hier nicht
näher eingegangen werden; dagegen wollen wir durch zwei Beispiele das
Gesagte veranschaulichen.

\WSec{3}{9}{Die Transformation zweiten Grades.}{Die Transformation zweiten Grades.}
Wir setzen, um die elliptischen Differentiale in der Normalform zu
erhalten:
\[\begin{aligned}
f(x,y) &= xy(x-y)(x-\lambda^2 y),\\
\varphi(\xi,\eta) &= \xi\eta(\xi-\eta)(\xi-\varkappa^2\eta),
\end{aligned}\]
und es seien $U, V$ vom zweiten Grade.

Die Gleichung \Go{\Here-e-3-8-6}{(6), \S\,8}, wird jetzt, da $T$ vom zweiten Grade ist
\Weq{}{1}{UV(U-V)(U-\lambda^2 V) = (a\xi+b\eta)^2(a'\xi+b'\eta)^2\,\xi\eta(\xi-\eta)(\xi-\varkappa^2\eta),}
und es müssen zwei der vier Faktoren zweiten Grades auf der linken Seite
dieser Gleichung Quadrate sein. Die große Zahl der hierin liegenden
Möglichkeiten wollen wir dadurch noch beschränken, daß wir voraussetzen,
$\eta$ und $y$ sollen gleichzeitig verschwinden, also $V$ durch $\eta$
teilbar sein. Dies gibt (von einem konstanten Faktor abgesehen) für $V$
die folgenden drei Möglichkeiten:
\[1.\ V = \xi\eta, \qquad 2.\ V = \eta(\xi-\eta), \qquad 3.\ V = \eta(\xi-\varkappa^2\eta).\]
Jeder dieser drei Fälle umfaßt nun wieder drei Unterfälle, indem von den
drei übrigen Faktoren $U$, $U-V$, $U-\lambda^2 V$ irgend zwei als
Quadrate angenommen werden können. Von diesen letzteren
\NFolio{3}{33}drei Fällen gehen zwei ineinander über durch Vertauschung von
$V$, $\lambda^2$ mit $V:\lambda^2$, $1:\lambda^2$\Sic{3x467}.

Wir wollen zwei für die Folge besonders wichtige unter diesen
Transformationen vollständig durchführen.

\weberhead{1. Die Gausssche Transformation.}
\[V = \xi\eta, \qquad U = (a\xi+b\eta)^2.\]

Wenn nun noch $U - \lambda^2 V$ ein Quadrat sein soll, so ist
\[\lambda^2 = 4ab\]
zu setzen, und es wird
\[U - \lambda^2 V = (a\xi - b\eta)^2.\]
Da $U-V$ sodann durch $\xi-\eta$ und durch $\xi-\varkappa^2\eta$ teilbar sein
muß, so ergeben sich, wenn man $\xi=\eta$, $\xi=\varkappa^2\eta$ setzt, aus
$U=V$ die Bedingungen
\[a+b=\pm 1, \qquad a\varkappa^2+b=\pm\varkappa,\]
woraus, wenn die oberen Zeichen genommen werden,
\[a=\frac{1}{1+\varkappa}, \qquad b=\frac{\varkappa}{1+\varkappa}, \qquad
\lambda=\frac{2\sqrt{\varkappa}}{1+\varkappa},\]
\[\Tight V=\xi\eta, \qquad U=\left(\frac{\xi+\varkappa\eta}{1+\varkappa}\right)^2,
\qquad U-\lambda^2V=\left(\frac{\xi-\varkappa\eta}{1+\varkappa}\right)^2,\]
\[\Tight U-V=\frac{(\xi-\eta)(\xi-\varkappa^2\eta)}{(1+\varkappa)^2},\]
\[\Tight T=\frac{\xi^2-\varkappa^2\eta^2}{(1+\varkappa)^3}, \qquad
H=\frac{\xi^2-\varkappa^2\eta^2}{(1+\varkappa)^2},\]
\[\Tight M=\frac{1}{1+\varkappa}.\]

Setzt man also wieder
\[\frac{y}{x}=z, \qquad \frac{\eta}{\xi}=\zeta,\]
so haben wir das Resultat, daß durch die Substitution
\Weq{e-3-9-2}{2}{z=\frac{(1+\varkappa)^2\zeta}{(1+\varkappa\zeta)^2}, \qquad
\lambda^2=\frac{4\varkappa}{(1+\varkappa)^2}}
die Transformation
\Weq{e-3-9-3}{3}{\frac{dz}{\sqrt{z(1-z)(1-\lambda^2z)}} =
\frac{(1+\varkappa)\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}}
geleistet wird.

\NFolio{3}{34}\weberhead{2. Die Landensche Transformation.}
\[V = a\eta(\xi-\eta), \qquad U = \xi(\xi-\varkappa^2\eta).\]

Die Bedingungen, daß $U-V$, $U-\lambda^2V$ Quadrate sind, lauten
\[4a = (\varkappa^2+a)^2, \qquad 4a\lambda^2 = (\varkappa^2+a\lambda^2)^2,\]
woraus
\[\lambda(\varkappa^2+a) = \varkappa^2+a\lambda^2,\]
oder durch $\lambda-1$ dividiert
\[a\lambda = \varkappa^2;\]
dies in eine der obigen Gleichungen eingesetzt, gibt
\[4\lambda = \varkappa^2(1+\lambda)^2,\]
und durch Auflösung dieser quadratischen Gleichung, wenn
$\varkappa'=\sqrt{1-\varkappa^2}$ gesetzt ist:
\[\lambda = \frac{1-\varkappa'}{1+\varkappa'}, \qquad a=(1+\varkappa')^2,\]
\[\Tight \begin{aligned}
U-V &= [\xi-(1+\varkappa')\eta]^2,\\
U-\lambda^2V &= [\xi-(1-\varkappa')\eta]^2,\\
H &= (1+\varkappa')^2[\xi-(1+\varkappa')\eta][\xi-(1-\varkappa')\eta],\\
T &= (1+\varkappa')[(\xi-\eta)^2-\varkappa'^2\eta^2],\\
M &= \frac{1}{1+\varkappa'},
\end{aligned}\]
also durch die Substitution
\Weq{e-3-9-4}{4}{z=\frac{(1+\varkappa')^2\zeta(1-\zeta)}{1-\varkappa^2\zeta}, \qquad
\lambda=\frac{1-\varkappa'}{1+\varkappa'}}
die Umformung:
\Weq{e-3-9-5}{5}{\frac{dz}{\sqrt{z(1-z)(1-\lambda^2z)}} =
\frac{(1+\varkappa')\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}.}

Wendet man auf die linke Seite dieser Gleichung wieder die
Gausssche Transformation an, indem man in den Formeln \Go{\Here-e-3-9-2}{(2)}, \Go{\Here-e-3-9-3}{(3)}
$\zeta,\varkappa$ durch $z,\lambda$ und $z$ durch eine Variable $\eta$
ersetzt, so ist, wie aus \Go{\Here-e-3-9-2}{(2)} und \Go{\Here-e-3-9-4}{(4)} folgt, $\lambda$ in \Go{\Here-e-3-9-3}{(3)} durch
$\varkappa$ zu ersetzen, und durch Kombination von \Go{\Here-e-3-9-5}{(5)} und \Go{\Here-e-3-9-3}{(3)} findet man:
\Weq{}{6}{\frac{d\eta}{\sqrt{\eta(1-\eta)(1-\varkappa^2\eta)}} =
\frac{2\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
und die Verbindung von \Go{\Here-e-3-9-2}{(2)} und \Go{\Here-e-3-9-4}{(4)} ergibt zwischen den Variablen $\eta$
und $\zeta$ den Zusammenhang:
\Weq{}{7}{\eta = \frac{4\zeta(1-\zeta)(1-\varkappa^2\zeta)}{(1-\varkappa^2\zeta^2)^2}.}

\NFolio{3}{35}Die Kombination der beiden Transformationen zweiten Grades gibt also die
Multiplikation mit 2.

\WSec{3}{10}{Die Transformation dritten Grades.}{Die Transformation dritten Grades.}
Als zweites Beispiel betrachten wir die Transformation dritten Grades.
Die Gleichung
\Weq{e-3-10-1}{1}{UV(U-V)(U-\lambda^2V) = T^2\xi\eta(\xi-\eta)(\xi-\varkappa^2\eta)}
fordert, daß jeder der vier Faktoren dritten Grades $U$, $V$, $U-V$,
$U-\lambda^2V$ durch einen der Linearfaktoren $\xi$, $\eta$, $\xi-\eta$,
$\xi-\varkappa^2\eta$ teilbar und daß der Quotient ein Quadrat sei. Wir
setzen also
\Weq{e-3-10-2}{2}{U = \xi(a\xi+b\eta)^2, \qquad V = \eta(a'\xi+b'\eta)^2,}
und verlangen noch, daß
\Weq{e-3-10-3}{3}{\frac{U-V}{\xi-\eta}, \qquad \frac{U-\lambda^2V}{\xi-\varkappa^2\eta}}
die Quadrate linearer Funktionen werden.

Von den beiden letzten Forderungen folgt die eine aus der anderen, wenn
wir $U$, $V$ so einrichten, daß, von konstanten Faktoren abgesehen, $U$
und $V$ ineinander übergehen durch die Vertauschung von $\xi$, $\eta$ mit
$\varkappa^2\eta$, $\xi$. Durch diese Vertauschung geht aber
\[\xi(a\xi+b\eta)^2, \qquad \eta(a'\xi+b'\eta)^2\]
über in
\[\varkappa^2\eta(b\xi+a\varkappa^2\eta)^2, \qquad \xi(b'\xi+a'\varkappa^2\eta)^2,\]
und unsere Forderung ist erfüllt, wenn
\Weq{e-3-10-4}{4}{\varkappa^2 = \frac{bb'}{aa'}}
ist. Wenn dann
\Weq{e-3-10-5}{5}{\lambda^2 = \varkappa^2\left(\frac{ab}{a'b'}\right)^2}
ist, so geht durch diese Vertauschung
\Weq{}{6}{\frac{U-V}{\xi-\eta} \ \text{in} \ \frac{b'^2}{a^2}\,\frac{U-\lambda^2V}{\xi-\varkappa^2\eta}}
über. Nachdem dies festgesetzt, ist nur noch die Bedingung zu erfüllen,
daß die erste der beiden Größen \Go{\Here-e-3-10-3}{(3)} das Quadrat einer linearen Funktion
wird, die wir mit $(\alpha^2\xi-\beta^2\eta)$ bezeichnen, also:
\Weq{}{7}{U-V = (\xi-\eta)(\alpha^2\xi-\beta^2\eta)^2}
oder
\[U-\xi(\alpha^2\xi-\beta^2\eta)^2 = V-\eta(\alpha^2\xi-\beta^2\eta)^2,\]
\NFolio{3}{36}und da $U$ durch $\xi$, $V$ durch $\eta$ teilbar ist, so muß diese
Funktion durch $\xi\eta$ teilbar sein; setzen wir sie
$=\xi\eta(m\xi+n\eta)$, so ergibt sich aus \Go{\Here-e-3-10-2}{(2)}
\[(a\xi+b\eta)^2=(\alpha^2\xi-\beta^2\eta)^2+\eta(m\xi+n\eta),\]
\[\Tight (a'\xi+b'\eta)^2=(\alpha^2\xi-\beta^2\eta)^2+\xi(m\xi+n\eta).\]

Die Vergleichung der Koeffizienten ergibt
\[a=\alpha^2, \qquad b=-\beta^2+\frac{m}{2\alpha^2}, \qquad b^2=\beta^4+n,\]
\[\Tight b'=\beta^2, \qquad a'=-\alpha^2+\frac{n}{2\beta^2}, \qquad a'^2=\alpha^4+m,\]
und aus den beiden letzten Gleichungen jeder Reihe:
\[m^2=4\alpha^2(n\alpha^2+m\beta^2),\]
\[\Tight n^2=4\beta^2(n\alpha^2+m\beta^2).\]

Wenn man also
\[m=h\alpha, \qquad n=h\beta\]
setzt, so wird
\[h=4\alpha\beta(\alpha+\beta).\]

Hiernach lassen sich $a,b,a',b'$ durch die beiden Größen $\alpha,\beta$
ausdrücken in der Weise:
\Weq{e-3-10-8}{8}{\begin{aligned}
a&=\alpha^2, & b&=\beta^2+2\alpha\beta,\\
a'&=\alpha^2+2\alpha\beta, & b'&=\beta^2,
\end{aligned}}
und danach aus \Go{\Here-e-3-10-4}{(4)}, \Go{\Here-e-3-10-5}{(5)}
\Weq{e-3-10-9}{9}{\varkappa^2=\frac{\beta^3}{\alpha^3}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{\lambda}{\varkappa}=\frac{\alpha}{\beta}\,\frac{\beta+2\alpha}{\alpha+2\beta},}
oder durch Multiplikation und Division dieser beiden Gleichungen:
\Weq{e-3-10-10}{10}{\sqrt{\lambda\varkappa}=\frac{\beta}{\alpha}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{\varkappa^3}{\lambda}=\frac{\beta^4}{\alpha^4}.}

Durch Elimination von $\beta:\alpha$ erhält man eine Gleichung zwischen
$\varkappa,\lambda$, die man die \Example{98}\emph{Modulargleichung} nennt, deren Grad die
Anzahl der verschiedenen Transformationen dritten Grades angibt. Sie
nimmt die einfachste Gestalt an, wenn man setzt:
\Weq{}{11}{\sqrt[4]{\varkappa}=u, \qquad \sqrt[4]{\lambda}=v.}

Dann werden die Gleichungen \Go{\Here-e-3-10-10}{(10)}
\[u^2v^2=\frac{\beta}{\alpha}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{u^3}{v}=\frac{\beta}{\alpha},\]
also durch Einsetzen des Wertes von $\beta:\alpha$ in die erste
Gleichung und Beseitigung des Faktors $u^2$:
\Weq{e-3-10-12}{12}{v^4-u^4+2u^3v^3-2uv=0,}
eine Gleichung vom vierten Grade.

\NFolio{3}{37}Man erhält ferner [ohne weitläufige Rechnung durch Vergleichung der Koeffizienten der höchsten Potenz von $\xi$ in \Go{\Here-e-3-10-1}{(1)}]
\[\begin{aligned}
T &= \frac{a}{b'}(a\xi+b\eta)(a'\xi+b'\xi)(\alpha^2\xi-\beta^2\eta)(\beta^2\xi-\varkappa^2\alpha^2\eta),
\\
H &= \frac{1}{3}\left(\frac{\partial U}{\partial \xi}\frac{\partial V}{\partial \eta}-\frac{\partial V}{\partial \xi}\frac{\partial U}{\partial \eta}\right) = \frac{a'}{a}T,
\end{aligned}
\Sic{3x468}\]
woraus man leicht nach \Go{\Here-e-3-10-8}{(8)} findet:
\Weq{e-3-10-13}{13}{M = \frac{a}{a'} = \frac{\alpha}{\alpha+2\beta} = \frac{v}{v+2u^3}.}

Setzt man den hieraus sich ergebenden Ausdruck
\[v = \frac{2u^3M}{1-M}\]
in die Gleichung \Go{\Here-e-3-10-12}{(12)} ein, so ergibt sich für $M$ eine Gleichung vierten Grades, die \emph{Multiplikatorgleichung}, die die Modulargleichung ersetzen kann. Man erhält aber diese Gleichung einfacher auf folgendem Wege. Nach \Go{\Here-e-3-10-13}{(13)} ist
\[\frac{1}{M}-1 = 2\frac{\beta}{\alpha}, \quad \frac{1}{M}+3 = \frac{2(\beta+2\alpha)}{\alpha},\]
also nach \Go{\Here-e-3-10-9}{(9)}:
\[\left(\frac{1}{M}-1\right)^3\left(\frac{1}{M}+3\right) = 16\varkappa^2\frac{\alpha+2\beta}{\alpha},\]
und folglich nach \Go{\Here-e-3-10-13}{(13)}
\[\frac{16\varkappa^2}{M} = \left(\frac{1}{M}-1\right)^3\left(\frac{1}{M}+3\right),\]
oder geordnet
\Weq{}{14}{\frac{1}{M^4} - \frac{6}{M^2} + \frac{8(1-2\varkappa^2)}{M} - 3 = 0.}
Drücken wir also unsere Formeln durch $u, v$ aus, so ist das Ergebnis dieser Betrachtung das folgende:

Durch die Substitution
\[z = -\frac{\zeta[(v^2+2vu^3)+u^6\zeta]^2}{[v^2+(u^6+2vu^3)\zeta]^2}
\Sic{3x469}\]
wird die Transformation bewirkt
\[\frac{dz}{\sqrt{z(1-z)(1-v^8z)}} = \frac{v+2u^3}{v}\,\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-u^8\zeta)}},\]
falls zwischen $u, v$ die Modulargleichung \Go{\Here-e-3-10-12}{(12)} besteht.

Zu einem gegebenen $u$ ergibt die Modulargleichung vier Werte von $v$, also vier verschiedene Transformationen dritten Grades.

\NextFolio{3}{38}\WSec{3}{11}{Die drei Gattungen elliptischer Integrale.}{Die drei Gattungen elliptischer Integrale.}
Es sei jetzt
\Weq{}{1}{f(x) = a_0x^4 + a_1x^3 + a_2x^2 + a_3x + a_4}
eine ganze Funktion dritten oder vierten Grades, und
\Weq{e-3-11-2}{2}{\Omega(x) = \int \frac{\Phi(x)\,dx}{\sqrt{f(x)}} = \int R(x)\,dx,}
wenn zur Abkürzung
\Weq{}{3}{R(x) = \frac{\Phi(x)}{\sqrt{f(x)}}}
gesetzt ist, ein elliptisches Integral. Es bedeutet darin $x$ eine unbeschränkt veränderliche (auch komplexe) Größe, und $\sqrt{f(x)}$ hat für jeden Wert von $x$, für den $f(x)$ nicht verschwindet, zwei entgegengesetzte Werte. Wir verstehen unter einem Punkt nicht einen Wert von $x$ allein, sondern ein zusammengehöriges Wertepaar von $x$ und $\sqrt{f(x)}$, also einen Wert von $x$ mit einem bestimmten Vorzeichen von $\sqrt{f(x)}$. Ist daher $x_0$ irgend ein Wert von $x$, so gibt es zwei Punkte $x_0$, wenn $f(x_0)$ von Null verschieden ist, aber nur einen, wenn $f(x_0) = 0$ ist. Für $x = \infty$ bestimmen wir die Punkte nach dem Vorzeichen von $\sqrt{f(x)}:x^2$, und wir haben also zwei Punkte $x = \infty$, wenn $f(x)$ vom vierten, und nur einen, wenn $f(x)$ vom dritten Grade ist.

Nach bekannten Sätzen der Funktionentheorie gibt es, wenn $f(x_0)$ von Null verschieden ist, eine in einem gewissen Bereich konvergente Entwickelung nach dem Taylorschen Lehrsatz:
\Weq{e-3-11-4}{4}{R(x) = A_m(x-x_0)^m + A_{m+1}(x-x_0)^{m+1} + A_{m+2}(x-x_0)^{m+2} + \cdots.}
worin $m$ eine positive oder negative ganze Zahl oder auch Null ist, während $A_m, A_{m+1}, A_{m+2}, \dots$ Konstanten bedeuten, von denen $A_m$ nicht verschwindet. Dies ist eine Entwickelung nach steigenden Potenzen. Ergänzend tritt hinzu, falls $f(x)$ vom vierten (nicht vom dritten) Grade ist, die Entwickelung nach \emph{fallenden} Potenzen
\Weq{e-3-11-5}{5}{R(x) = C_m x^{-m-2} + C_{m+1}x^{-m-3} + C_{m+2}x^{-m-4} + \cdots,}
von der wir sagen, daß sie in der Umgebung eines unendlich fernen Punktes gilt.

\NFolio{3}{39}Wenn aber $f(x_0)$ verschwindet, so erhält die Entwickelung von $R(x)$ die Form:
\Weq{e-3-11-6}{6}{R(x) = A_m(x-x_0)^{m-1/2} + A_{m+1}(x-x_0)^{m-1/2+1} + A_{m+2}(x-x_0)^{m-1/2+2} + \cdots,}
und wenn $f(x)$ vom dritten Grade ist, so gilt in der Umgebung des unendlich fernen Punktes die Entwickelung
\Weq{e-3-11-7}{7}{R(x) = C_m x^{-m-3/2} + C_{m+1} x^{-m-5/2} + C_{m+2} x^{-m-7/2} + \cdots}

Aus den Entwickelungen \Go{\Here-e-3-11-4}{(4)} bis \Go{\Here-e-3-11-7}{(7)} können wir die Entwickelungen von $\Omega$ ableiten, wobei eine additive Konstante unbestimmt bleibt.

Die Entwickelung von $\Omega$ ist dann ebenfalls eine Potenzreihe, wozu, wenn $m$ negativ ist, in den Fällen \Go{\Here-e-3-11-4}{(4)} oder \Go{\Here-e-3-11-5}{(5)} noch ein Glied $A_{-1}\log(x-x_0)$, $C_{-1}\log x$ tritt.

\emph{Wir nennen nun $x_0$ einen Punkt erster Gattung von $\Omega$}, wenn $m$ in diesen Entwickelungen nicht negativ ist.

Dann ist $\Omega$ im Punkte $x_0$ endlich (auch im Falle $x_0 = \infty$).

\emph{Der Punkt $x_0$ heißt ein Punkt zweiter Gattung von $\Omega$,} wenn in den Entwickelungen \Go{\Here-e-3-11-4}{(4)}, \Go{\Here-e-3-11-5}{(5)} $m$ negativ und $A_{-1} = 0$, $C_{-1} = 0$ ist, und in dem Falle der Entwickelung \Go{\Here-e-3-11-6}{(6)}, \Go{\Here-e-3-11-7}{(7)} mit negativem $m$.

\emph{Endlich heißt $x_0$ ein Punkt dritter Gattung,} wenn in den Entwickelungen \Go{\Here-e-3-11-4}{(4)} oder \Go{\Here-e-3-11-5}{(5)} $A_{-1}$ oder $C_{-1}$ von Null verschieden ist, wenn also in der Entwickelung von $\Omega$ ein logarithmisches Glied vorkommt.

Die Nullpunkte von $f(x)$ können bei dem Integral \Go{\Here-e-3-11-2}{(2)} nicht von der dritten Gattung sein; sie können aber von der dritten Gattung werden, wenn wir das elliptische Integral in der allgemeinen Form $\int \Phi(x, \sqrt{f(x)})\,dx$ betrachten.

Das Integral $\Omega$ heißt ein \emph{Integral erster Gattung}, wenn es nur Punkte erster Gattung hat. Ein solches Integral hat dann für alle endlichen und unendlichen Werte von $x$ einen endlichen Wert.

$\Omega$ heißt ein \emph{Integral zweiter Gattung}, wenn es nur Punkte erster und zweiter Gattung hat, und

$\Omega$ heißt ein \emph{Integral dritter Gattung}, wenn es neben Punkten erster und zweiter Gattung auch Punkte dritter Gattung hat.

\NextFolio{3}{40}\WSec{3}{12}{Darstellung der elliptischen Integrale durch die einfachsten Grundintegrale.}{Darstellung der elliptischen Integrale durch die einfachsten Grundintegrale.}
Um das Integral $\Omega(x)$ durch Integrale von möglichst einfachem Typus darzustellen, zerlegen wir die rationale Funktion $\Phi(x)$ in eine ganze Funktion und in eine Summe von Partialbrüchen, d.\,h. wir stellen $\Phi(x)$ dar als eine Summe von Ausdrücken der Form
\[x^n, \quad \frac{1}{(x-\alpha)^n}\]
mit konstanten Koeffizienten, worin $n$ eine ganze positive Zahl (auch Null) und $\alpha$ einen konstanten Wert bedeutet, für den $\Phi(x)$ unendlich wird.

Setzen wir dann für positive und für negative oder verschwindende $n$
\Weq{}{1}{S_n(\alpha) = \int \frac{(x-\alpha)^n\,dx}{\sqrt{f(x)}},}
so wird $\Omega(x)$ eine Summe der Form
\[\Omega(x) = \sum M S_n(\alpha),\]
wo sich die Summe auf mehrere verschiedene Werte von $n$ und von $\alpha$ erstrecken kann und die $M$ Konstanten sind.

Die Funktionen $S_n$ lassen sich durch Vermittelung algebraischer Funktionen auf eine geringe Anzahl zurückführen. Zu dem Ende bilden wir
\[d(x-\alpha)^n\sqrt{f(x)} = \frac{n(x-\alpha)^{n-1}f(x) + (x-\alpha)^n\frac{1}{2}f'(x)}{\sqrt{f(x)}},\]
und wenn wir darin setzen
\[f(x) = f(\alpha) + (x-\alpha)f'(\alpha) + \frac{(x-\alpha)^2}{2}f''(\alpha) + \frac{(x-\alpha)^3}{6}f'''(\alpha) + \frac{(x-\alpha)^4}{24}f''''(\alpha),\]
\[\Tight f'(x) = f'(\alpha) + (x-\alpha)f''(\alpha) + \frac{(x-\alpha)^2}{2}f'''(\alpha) + \frac{(x-\alpha)^3}{6}f''''(\alpha),\]
so folgt
\Weq{e-3-12-2}{2}{\begin{aligned}
(x-\alpha)^n\sqrt{f(x)}
  &= nf(\alpha)S_{n-1} + \left(n+\frac{1}{2}\right)f'(\alpha)S_n \\
  &\quad + \frac{n+1}{2}f''(\alpha)S_{n+1} + \left(\frac{n}{6}+\frac{1}{4}\right)f'''(\alpha)S_{n+2} \\
  &\quad + \left(\frac{n}{24}+\frac{1}{12}\right)f''''(\alpha)S_{n+3}.
\end{aligned}}

\NFolio{3}{41}Wir unterscheiden vier Fälle:

1. $f''''(\alpha)$ und $f(\alpha)$ nicht $=0$ [d.\,h. $f(x)$ vom vierten Grade und $\alpha$ keine Wurzel von $f(x)$].

In diesem Falle läßt sich durch die Formel \Go{\Here-e-3-12-2}{(2)} für $n=0$ $S_3$ durch $S_0, S_1, S_2$ ausdrücken, und daher $S_n$ für jedes positive $n$ durch $S_0, S_1, S_2$. Setzt man aber $n=-1,-2,\ldots$, so erhält man $S_{-2}, S_{-3}, \ldots$ ausgedrückt durch $S_{-1}, S_0, S_1, S_2$. Also bleiben in diesem Falle die vier Grundintegrale
\[S_{-1}, \quad S_0, \quad S_1, \quad S_2.\]

2. $f''''(\alpha)$ nicht $=0$, $f(\alpha)=0$. In diesem Falle kann man noch $S_{-1}$ durch $S_0, S_1, S_2$ ausdrücken und erhält als Grundintegrale
\[S_0, \quad S_1, \quad S_2.\]

3. $f''''(\alpha)=0$, $f(\alpha)$ nicht $=0$. Hier sind die Grundintegrale
\[S_{-1}, \quad S_0, \quad S_1.\]

4. $f''''(\alpha)=0$, $f(\alpha)=0$. Hier sind die Grundintegrale
\[S_0, \quad S_1.\]
Das Resultat hiervon ist also:

I. Ist $f(x)$ vom vierten Grade ($a_0=1$), so lassen sich alle Integrale $\Omega(x)$ ausdrücken durch Integrale der Form
\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_1 = \int \frac{x\,dx}{\sqrt{f(x)}}, \quad S_2 = \int \frac{x^2\,dx}{\sqrt{f(x)}},\]
\[\Tight S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}},\]
worin $S_{-1}$ noch von dem Parameter $\alpha$ abhängig ist.

II. Ist aber $f(x)$ vom dritten Grade, so genügen die drei Integrale
\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_1 = \int \frac{x\,dx}{\sqrt{f(x)}}, \quad S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}}.\]

In beiden Fällen ist $S_0$ von \emph{der ersten Gattung}. Ist $f(x)$ vom dritten Grade, so ist $S_1$ von der zweiten und $S_{-1}$ von der dritten Gattung. Ist dagegen $f(x)$ vom vierten Grade, so sind $S_1$, $S_2$ und $S_{-1}$ von der dritten Gattung. Man kann aber aus $S_1$ und $S_2$ ein Integral zweiter Gattung zusammensetzen. Denn es ist
\[\Folio{3}{42}\frac{1}{\sqrt{f(x)}} = (x^4 + a_1 x^3 + a_2 x^2 + a_3 x^2 + a_4)^{-1/2}
\Sic{3x470}\]
\[\Tight = x^{-2} - \frac{a_1}{2}x^{-3} + \cdots,\]
und in der Entwickelung von $\left(x^2 + \dfrac{a_1}{2}x\right):\sqrt{f(x)}$ nach fallenden Potenzen kommt kein Glied mit $x^{-1}$ vor. Folglich ist $S_2 + \dfrac{a_2}{2}S_1$\Sic{3x471} ein Integral \emph{zweiter Gattung}.

Durch Vermittelung einer logarithmischen Funktion kann man aber auch noch die vier Integrale des Falles I auf drei reduzieren. Zu dem Ende bringe man $f(x)$ auf die Form
\[x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4 = P^2 + ax + b,\]
worin $P = x^2 + px + q$ eine quadratische Funktion und $a$ und $b$ Konstanten sind. Es ergibt sich:
\[p = \frac{a_1}{2}, \quad q = \frac{a_2}{2} - \frac{a_1^2}{8},\]
\[\Tight a = a_3 - \frac{a_1 a_2}{2} + \frac{a_1^3}{8}, \quad b = a_4 - \left(\frac{a_2}{2} - \frac{a_1^2}{8}\right)^2.\]

Nun ist:
\Weq{e-3-12-3}{3}{d\log\frac{\sqrt{f}-P}{\sqrt{f}+P} = \frac{f'(x)P - 2f(x)P'(x)}{f - P^2}\,\frac{dx}{\sqrt{f(x)}},}
\[\Tight f - P^2 = ax + b,\]
\[\Tight f'(x) = 2PP' + a\]
und folglich
\[f'(x)P - 2f(x)P'(x) = a(P - 2xP') - 2bP' = Q\]
eine quadratische Funktion von $x$, und demnach ergibt sich aus \Go{\Here-e-3-12-3}{(3)}
\Weq{}{4}{\log\frac{\sqrt{f}-P}{\sqrt{f}+P} = \int \frac{Q}{ax+b}\,\frac{dx}{\sqrt{f(x)}}.}

Die rechte Seite ist aber eine lineare Funktion von $S_0$, $S_1$ und $S_{-1}$ (für $\alpha = -b/a$). In dem besonderen Falle, wo $a = 0$ ist, wird $Q$ vom ersten Grade, und man kann eine lineare Verbindung von $S_0$ und $S_{-1}$ durch eine logarithmische\Sic{3x472} Funktion ausdrücken.

Nehmen wir $a_1$ und $a_3 = 0$ an, worauf wir den allgemeinen Fall nach \Go{\Here-s-3-4}{\S\,4} durch lineare Transformation zurückführen können, so erhalten wir als die Grundintegrale
\NFolio{3}{43}\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_2 = \int \frac{x^2\,dx}{\sqrt{f(x)}}, \quad S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}},\]
während $S_1 = \displaystyle\int \frac{x\,dx}{\sqrt{f(x)}}$ durch die Substitution $x^2 = y$ auf das nicht elliptische Integral
\[\frac{1}{2}\int \frac{dy}{\sqrt{y^2 + a_2 y + a_4}}\]
zurückgeführt wird. Hier ist $S_0$ von der ersten, $S_2$ von der zweiten, $S_{-1}$ von der dritten Gattung. Für die Legendresche Normalform setzen wir $f(x) = (1-x^2)(1-\varkappa^2 x^2)$ und nehmen als Normalintegral der zweiten Gattung nicht $S_2$ selbst, sondern $S_0 - \varkappa^2 S_2$. Dadurch ergeben sich die Normalintegrale der drei Gattungen:
\[\int \frac{dx}{\sqrt{(1-x^2)(1-\varkappa^2 x^2)}}, \quad \int \sqrt{\frac{1-\varkappa^2 x^2}{1-x^2}}\,dx, \quad \int \frac{dx}{(x-\alpha)\sqrt{(1-x^2)(1-\varkappa^2 x^2)}}\]
und wenn man $x = \sin\varphi$ setzt:
\[\int \frac{d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}}, \quad \int \sqrt{1-\varkappa^2\sin^2\varphi}\,d\varphi, \quad \int \frac{d\varphi}{(\sin\varphi - \alpha)\sqrt{1-\varkappa^2\sin^2\varphi}}.\]

Dasselbe erhält man, wenn man das elliptische Differential in der Normalform
\[\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}}\]
annimmt und nach dem Falle II verfährt.

\WSec{3}{13}{Das Additionstheorem.}{Das Additionstheorem.}
Das von Euler entdeckte \Example{4}\emph{Additionstheorem} der elliptischen Integrale besteht in dem Satze, der für die ganze weitere Theorie von fundamentaler Bedeutung ist, daß, wenn von den drei Wertpaaren
\[x_1, \sqrt{f(x_1)}; \quad x_2, \sqrt{f(x_2)}; \quad x_3, \sqrt{f(x_3)}\]
zwei als gegeben vorausgesetzt werden, man auf \emph{algebraischem Wege} das dritte so bestimmen kann, daß die Differentialgleichung
\Weq{e-3-13-1}{1}{\frac{dx_1}{\sqrt{f(x_1)}} + \frac{dx_2}{\sqrt{f(x_2)}} + \frac{dx_3}{\sqrt{f(x_3)}} = 0}
befriedigt ist. Darin ist $f(x)$ eine gegebene Funktion vom dritten oder vierten Grade. Es ist dies ein spezieller Fall des großen
\NFolio{3}{44}\emph{Abelschen Theorems} und soll auch in dieser Weise hier aufgefaßt und abgeleitet werden\footnote{Dieses weitumfassende Theorem findet sich in großartiger Einfachheit abgeleitet in einem kaum zwei Seiten umfassenden Aufsatze im vierten Bande von Crelles Journal „Démonstration d'une propriété générale d'une certaine classe de fonctions transcendentes“; Oeuvres complètes de N. H. Abel. Nouvelle édition, T.\,I, p.~515. Ausführliche Darstellung und Anwendungen in der nachgelassenen großen Abhandlung: „Mémoire sur une propriété générale d'une classe très étendue de fonctions transcendentes“.}. Dem Beweise schicken wir folgenden elementaren algebraischen Satz voraus:

\emph{Ist $F(x)$ eine ganze rationale Funktion $n$ten Grades ohne mehrfache Faktoren, $F'(x)$ ihre Derivierte, sind ferner $x_1, x_2, \ldots, x_n$ die Wurzeln der Gleichung $F(x) = 0$ und $\varphi(x)$ eine ganze Funktion von $x$, deren Grad höchstens $= n-2$, so ist}
\Weq{e-3-13-2}{2}{\frac{\varphi(x_1)}{F'(x_1)} + \frac{\varphi(x_2)}{F'(x_2)} + \cdots \frac{\varphi(x_n)}{F'(x_n)} = 0.}

Der Beweis dieses Satzes ergibt sich unmittelbar aus der Zerlegung des rationalen Bruches
\[\frac{x\,\varphi(x)}{F(x)}\]
in Partialbrüche
\[\frac{x_1\varphi(x_1)}{F'(x_1)(x-x_1)} + \frac{x_2\varphi(x_2)}{F'(x_2)(x-x_2)} + \cdots + \frac{x_n\varphi(x_n)}{F'(x_n)(x-x_n)},\]
wenn darin $x = 0$ gesetzt wird [Bd.~I, \Go{\Here-s-1-29}{\S\,15} (9)].

Es sollen nun $P$, $Q$ ganze Funktionen von $x$ von den Graden $m$ und $m-2$ bedeuten, und wir fragen nach den Werten von $x$, $\sqrt{f(x)}$, für die die Funktion
\Weq{}{3}{P + Q\sqrt{f(x)}}
verschwindet. Solcher Wertpaare (Punkte) gibt es $2m$, und zwar findet man die Werte von $x$ als Wurzeln der Gleichung $2m$ten Grades:
\Weq{e-3-13-4}{4}{F(x) = P^2 - Q^2 f(x) = 0,}
und die zugehörigen Werte von $\sqrt{f(x)}$ aus
\Weq{e-3-13-5}{5}{P + Q\sqrt{f(x)} = 0.}

Wir nehmen nun an, die Koeffizienten in den Funktionen $P$, $Q$ seien veränderlich, entweder unabhängige Veränderliche oder in irgend einer Weise von anderen Veränderlichen abhängig.
\NFolio{3}{45}Es werden dann auch die durch \Go{\Here-e-3-13-4}{(4)}, \Go{\Here-e-3-13-5}{(5)} bestimmten Werte $x$
und $\sqrt{f(x)}$ Funktionen dieser Veränderlichen, und \Go{\Here-e-3-13-5}{(5)} läßt sich
differentiieren.

Bezeichnen wir mit $\delta$ die Differentiation nach den in den
Koeffizienten von $P$, $Q$ vorkommenden Veränderlichen, wobei $x$
als konstant gilt, mit $dx$ das entsprechende Differential von $x$,
wenn $x$ durch \Go{\Here-e-3-13-4}{(4)} oder \Go{\Here-e-3-13-5}{(5)} als Funktion dieser Koeffizienten
bestimmt ist, so ergibt die Differentiation von \Go{\Here-e-3-13-4}{(4)}
\[2P\delta P - 2Q\delta Qf(x) + F'(x)\,dx = 0,\]
woraus mit Benutzung von \Go{\Here-e-3-13-5}{(5)}:
\Weq{}{6}{\dfrac{Q\,\delta P - P\,\delta Q}{F'(x)} = \dfrac{dx}{2\sqrt{f(x)}},}
und da der Zähler auf der linken Seite vom Grade $2m-2$,
$F(x)$ vom Grade $2m$ ist, so läßt sich die Formel \Go{\Here-e-3-13-2}{(2)} anwenden,
und es folgt
\Weq{}{7}{\sum \dfrac{dx}{\sqrt{f(x)}} = 0,}
wenn die Summe auf sämtliche Wurzeln der Gleichung \Go{\Here-e-3-13-5}{(5)} erstreckt
ist.

Wir wenden dieses Theorem auf den einfachsten Fall, nämlich
$m=2$, an und erhalten dann folgenden Satz:

\emph{Wenn}
\Weq{}{8}{x_1, \sqrt{f(x_1)}; \quad x_2, \sqrt{f(x_2)}; \quad x_3, \sqrt{f(x_3)}; \quad x_4, \sqrt{f(x_4)}}
\emph{vier Wertepaare sind, für die irgend eine Funktion der
Form}
\Weq{e-3-13-9}{9}{a + bx + cx^2 + \sqrt{f(x)}}
\emph{verschwindet, so sind diese Wertepaare nicht gänzlich
voneinander unabhängig, sondern es besteht zwischen
ihnen die Differentialgleichung}
\Weq{e-3-13-10}{10}{\dfrac{dx_1}{\sqrt{f(x_1)}} + \dfrac{dx_2}{\sqrt{f(x_2)}} + \dfrac{dx_3}{\sqrt{f(x_3)}} + \dfrac{dx_4}{\sqrt{f(x_4)}} = 0.}

Die Abhängigkeit dieser vier Wertepaare, also eine Integration
der Differentialgleichung \Go{\Here-e-3-13-10}{(10)}, kann aber auch in algebraischer
Weise ausgedrückt werden, indem man die Funktion
\Go{\Here-e-3-13-9}{(9)} für $x = x_1, x_2, x_3, x_4$ gleich Null setzt und dann $a, b, c$
eliminiert. Man erhält so die Determinantengleichung:
\Weq{e-3-13-11}{11}{\Folio{3}{46}\begin{vmatrix} 1, & x_1, & x_1^2, & \sqrt{f(x_1)} \\ 1, & x_2, & x_2^2, & \sqrt{f(x_2)} \\ 1, & x_3, & x_3^2, & \sqrt{f(x_3)} \\ 1, & x_4, & x_4^2, & \sqrt{f(x_4)} \end{vmatrix} = 0.}

Aus dieser Gleichung kann man $x_1$ und $\sqrt{f(x_1)}$ \emph{rational}
durch $x_2, \sqrt{f(x_2)}$; $x_3, \sqrt{f(x_3)}$; $x_4, \sqrt{f(x_4)}$ ausdrücken; denn
$x_1$ ist die Wurzel einer biquadratischen Gleichung, deren drei
andere Wurzeln $x_2, x_3, x_4$ sind, und deren Koeffizienten rational
von $x_2, \sqrt{f(x_2)}$; $x_3, \sqrt{f(x_3)}$; $x_4, \sqrt{f(x_4)}$ abhängen, und $\sqrt{f(x_1)}$ ist
mittels \Go{\Here-e-3-13-11}{(11)} rational durch $x_1$ darstellbar. Setzt man $x_4$ einer
beliebigen Konstanten gleich, so geht die Differentialgleichung
\Go{\Here-e-3-13-10}{(10)} in \Go{\Here-e-3-13-1}{(1)} über und \Go{\Here-e-3-13-11}{(11)} ergibt ihr Integral.

Wir wenden dies Theorem zunächst auf die Normalform an
und setzen
\[f(x) = x(1-x)(1-\varkappa^2 x).\]

Nehmen wir in \Go{\Here-e-3-13-11}{(11)} $x_4 = 0$ an, so reduziert sich diese
Gleichung durch Division mit $\sqrt{x_1 x_2 x_3}$ auf:
\Weq{}{12}{\begin{vmatrix} \sqrt{x_1}, & x_1\sqrt{x_1}, & \sqrt{(1-x_1)(1-\varkappa^2 x_1)} \\ \sqrt{x_2}, & x_2\sqrt{x_2}, & \sqrt{(1-x_2)(1-\varkappa^2 x_2)} \\ \sqrt{x_3}, & x_3\sqrt{x_3}, & \sqrt{(1-x_3)(1-\varkappa^2 x_3)} \end{vmatrix} = 0,}
oder wenn wir die Determinante nach den Elementen der ersten
Zeile entwickeln:
\Weq{e-3-13-13}{13}{\sqrt{x_1}\,(a + bx_1) + c\sqrt{(1-x_1)(1-\varkappa^2 x_1)} = 0,}
worin zur Abkürzung gesetzt ist:
\Weq{e-3-13-14}{14}{\begin{aligned}
a &= x_2\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2 x_3)} - x_3\sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2 x_2)}, \\
b &= -\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2 x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2 x_2)}, \\
c &= -(x_2-x_3)\sqrt{x_2}\sqrt{x_3}.
\end{aligned}}

Wenn wir \Go{\Here-e-3-13-13}{(13)} rational machen, so erhalten wir die kubische
Gleichung:
\[x(a+bx)^2 - c^2(1-x)(1-\varkappa^2 x) = 0,\]
deren drei Wurzeln $x_1, x_2, x_3$ sind. Es ist demnach identisch
\Weq{e-3-13-15}{15}{b^2(x-x_1)(x-x_2)(x-x_3) = x(a+bx)^2 - c^2(1-x)(1-\varkappa^2 x),}
\NFolio{3}{47}und indem wir in dieser identischen Gleichung $x = 0, 1, 1:\varkappa^2$
setzen, so folgt:
\Weq{e-3-13-16}{16}{\begin{aligned}
\sqrt{x_1x_2x_3} &= -\dfrac{c}{b} \\
\sqrt{(1-x_1)(1-x_2)(1-x_3)} &= \dfrac{b+a}{b} \\
\sqrt{(1-\varkappa^2x_1)(1-\varkappa^2x_2)(1-\varkappa^2x_3)} &= \dfrac{b+\varkappa^2a}{b}.
\end{aligned}}

Zur Bestimmung der Vorzeichen in diesen Gleichungen erhalten
wir noch aus \Go{\Here-e-3-13-13}{(13)}, wenn wir $x_1$ durch $x_2$ und $x_3$ ersetzen
und die Ergebnisse multiplizieren:
\[x_1x_2x_3(a+bx_1)(a+bx_2)(a+bx_3) = -c^3\sqrt{f(x_1)}\sqrt{f(x_2)}\sqrt{f(x_3)}\]
und \Go{\Here-e-3-13-15}{(15)} ergibt für $x = -a:b$
\[(a+bx_1)(a+bx_2)(a+bx_3) = \dfrac{c^2}{b}(b+a)(b+\varkappa^2a).\]

Benutzt man noch das Quadrat der ersten Gleichung \Go{\Here-e-3-13-16}{(16)},
so folgt hieraus
\[\sqrt{f(x_1)}\sqrt{f(x_2)}\sqrt{f(x_3)} = -\dfrac{c}{b^3}(b+a)(b+\varkappa^2a).\]

Dasselbe Resultat ergibt aber die Multiplikation der drei
Gleichungen \Go{\Here-e-3-13-16}{(16)}, und die Vorzeichen sind also in diesen Formeln
so gewählt, daß das Produkt der linken Seiten den durch die
Differentialgleichung \Go{\Here-e-3-13-1}{(1)} geforderten Wert von $\sqrt{f(x_1)}$ ergibt.
Eine weitere Bestimmung der Vorzeichen ist in \Go{\Here-e-3-13-16}{(16)} der Natur
der Sache nach nicht möglich, und diese Gleichungen dienen zur
eindeutigen Definition von $\sqrt{x_1},\Br  \sqrt{1-x_1},\Br  \sqrt{1-\varkappa^2x_1}$, wenn die
$\sqrt{x_2},\Br  \sqrt{1-x_2},\Br  \sqrt{1-\varkappa^2x_2},\Br  \sqrt{x_3},\Br  \sqrt{1-x_3},\Br  \sqrt{1-\varkappa^2x_3}$ als gegeben
vorausgesetzt werden.

Um die Gleichungen \Go{\Here-e-3-13-16}{(16)} in die gebräuchliche Form zu
bringen, machen wir zunächst in \Go{\Here-e-3-13-14}{(14)} den Zähler von $b$ rational
und erhalten
\[b = -\dfrac{(x_2-x_3)(1-\varkappa^2x_2x_3)}{\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2x_2)}},\]
ferner nach \Go{\Here-e-3-13-14}{(14)}:
\[\begin{aligned}
b+a &= -\sqrt{(1-x_2)(1-x_3)}\left\{\sqrt{x_2(1-x_2)}\sqrt{1-\varkappa^2x_3} - \sqrt{x_3(1-x_3)}\sqrt{1-\varkappa^2x_2}\right\} \\
b+\varkappa^2a &= -\sqrt{(1-\varkappa^2x_2)(1-\varkappa^2x_3)}\left\{\sqrt{x_2(1-\varkappa^2x_2)}\sqrt{1-x_3} - \sqrt{x_3(1-\varkappa^2x_3)}\sqrt{1-x_2}\right\},
\end{aligned}\]
\NFolio{3}{48}wodurch die Gleichungen \Go{\Here-e-3-13-16}{(16)} leicht in die Form gebracht werden:
\Weq{e-3-13-17}{17}{\begin{aligned}
\sqrt{x_1} &= -\dfrac{\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2x_2)}}{1-\varkappa^2x_2x_3}, \\
\sqrt{1-x_1} &= \dfrac{\sqrt{1-x_2}\sqrt{1-x_3} - \sqrt{x_2x_3}\sqrt{(1-\varkappa^2x_2)(1-\varkappa^2x_3)}}{1-\varkappa^2x_2x_3}, \\
\sqrt{1-\varkappa^2x_1} &= \dfrac{\sqrt{1-\varkappa^2x_2}\sqrt{1-\varkappa^2x_3} - \varkappa^2\sqrt{x_2x_3}\sqrt{(1-x_2)(1-x_3)}}{1-\varkappa^2x_2x_3},
\end{aligned}}
und unsere Betrachtung lehrt, daß, wenn $x_1$ und die Wurzeln
$\sqrt{x_1},\Br  \sqrt{1-x_2},\Br  \sqrt{1-\varkappa^2x_1}$\Sic{3x473}
durch diese Gleichungen als Funktionen
von $x_2, x_3$ bestimmt werden, die Differentialgleichung \Go{\Here-e-3-13-1}{(1)} identisch
befriedigt ist.

\Strich

Um auch für die Weierstrasssche Normalform das Additionstheorem
in möglichst einfacher Gestalt zu erhalten, setze man
\[f(x) = 4x^3 - g_2x - g_3,\]
und lasse in der Gleichung \Go{\Here-e-3-13-11}{(11)} (nach Division mit $x_4^2$) $x_4$ unendlich
groß werden. Es ergibt sich alsdann das Integral der
Differentialgleichung \Go{\Here-e-3-13-1}{(1)}
\[\dfrac{dx_1}{\sqrt{f(x_1)}} + \dfrac{dx_2}{\sqrt{f(x_2)}} + \dfrac{dx_3}{\sqrt{f(x_3)}} = 0\]
in der Form
\Weq{}{18}{\begin{vmatrix} 1, & x_1, & \sqrt{f(x_1)} \\ 1, & x_2, & \sqrt{f(x_2)} \\ 1, & x_3, & \sqrt{f(x_3)} \end{vmatrix} = 0,}
oder
\Weq{e-3-13-19}{19}{a + bx_1 + c\sqrt{f(x_1)} = 0,}
wenn
\Weq{}{20}{\begin{aligned}
a &= x_2\sqrt{f(x_3)} - x_3\sqrt{f(x_2)} \\
b &= \sqrt{f(x_2)} - \sqrt{f(x_3)} \\
c &= x_3 - x_2.
\end{aligned}}

Es werden dann $x_1, x_2, x_3$ die Wurzeln der kubischen
Gleichung
\[(a+bx)^2 - c^2f(x) = 0,\]
und wenn man hierin den Koeffizienten von $x^2$, geteilt durch
den von $x^3$ gleich der negativen Summe der Wurzeln setzt, so
erhält man
\Weq{e-3-13-21}{21}{\Folio{3}{49}x_1 + x_2 + x_3 = \frac{1}{4}\left(\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3}\right)^2,}
und aus \Go{\Here-e-3-13-19}{(19)}
\Weq{}{22}{\sqrt{f(x_1)} = \frac{1}{4}\left(\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3}\right)^3 - (x_2+x_3)\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3} - \frac{x_3\sqrt{f(x_2)} - x_2\sqrt{f(x_3)}}{x_2 - x_3}.}

\WSec{3}{14}{Ursprung der elliptischen Funktionen.}{Ursprung der elliptischen Funktionen.}
Wenn in dem elliptischen Differential erster Gattung in der Legendreschen Normalform
\[\frac{1}{2}\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}}\]
die Substitution
\Weq{e-3-14-1}{1}{z = \sin^2\varphi}
gemacht und sodann die Integration von $\varphi = 0$ an ausgeführt wird, so entsteht das elliptische Integral erster Gattung
\Weq{}{2}{\int_0^\varphi \frac{d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}} = u.}

Jacobi nennt die obere Grenze $\varphi$ dieses Integrals seine \emph{Amplitude} und schreibt
\Weq{}{3}{\varphi = \am u.}

Die trigonometrischen Funktionen dieses Bogens
\Weq{}{4}{\sin\varphi,\ \cos\varphi,\ \sqrt{1-\varkappa^2\sin^2\varphi} = \Delta\varphi}
sind es nun, die, als Funktionen von $u$ betrachtet, \emph{elliptische Funktionen} genannt und von Jacobi mit
\[\sinam u,\quad \cosam u,\quad \Delta\,\am u,\]
oder, nach Gudermann, kürzer mit
\Weq{}{5}{\sn u,\quad \cn u,\quad \dn u}
bezeichnet werden. Diese Funktionen hängen von den zwei Argumenten $u$ und $\varkappa^2$ ab, und wenn eine genauere Bezeichnung notwendig ist, wird dafür auch
\[\sn (u,\varkappa^2),\quad \cn (u,\varkappa^2),\quad \dn (u,\varkappa^2)\]
gesetzt.

\NFolio{3}{50}Wenn in der Formel \Go{\Here-e-3-14-1}{(1)} $\varphi$ in $-\varphi$\Sic{3x475} verwandelt wird, so geht $u$ in $-u$ über, es ist also $\am (-u) = -\am u$ und folglich
\[\sn (-u) = -\sn u,\quad \cn (-u) = \cn u,\quad \dn (-u) = \dn u,\]
d.\,h. es ist $\sn u$ eine ungerade, $\cn u$, $\dn u$ sin gerade\Sic{3x474} Funktionen.

Setzt man also
\[\frac{d\varphi_2}{\Delta\varphi_2} = du,\quad \frac{d\varphi_3}{\Delta\varphi_3} = dv,\quad \frac{d\varphi_1}{\Delta\varphi_1} = -d(u+v),\]
so lassen sich die Formeln \Go{\Here-e-3-13-17}{(17), \S\,13} anwenden, und man erhält die \emph{Additionstheoreme}:
\Weq{e-3-14-6}{6}{\begin{gathered}
\sn (u+v) = \dfrac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\cn (u+v) = \dfrac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\dn (u+v) = \dfrac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v}.
\end{gathered}}
Man kann daraus die drei elliptischen Funktionen für beliebige Werte des Arguments \emph{eindeutig} berechnen, wenn sie für irgend ein noch so kleines Gebiet um den Nullpunkt bestimmt sind. Diesen Satz nimmt Weierstrass zum Ausgangspunkt der Theorie der elliptischen Funktionen.

Setzt man
\[\int_0^{\frac{\pi}{2}} \frac{d\varphi}{\Delta\varphi} = K,\]
so ist $\sn K = 1$, $\cn K = 0$, $\dn K = \sqrt{1-\varkappa^2} = \varkappa'$, und es ergeben also die Formeln \Go{\Here-e-3-14-6}{(6)}, indem man $v = K$ setzt:
\Weq{}{7}{\begin{gathered}
\sn (u+K) = \dfrac{\cn u}{\dn u},\\
\cn (u+K) = \dfrac{-\varkappa'\,\sn u}{\dn u},\\
\dn (u+K) = \dfrac{\varkappa'}{\dn u},
\end{gathered}}
und wenn man diese Formel noch einmal anwendet:
\Weq{e-3-14-8}{8}{\begin{gathered}
\sn (u+2K) = -\sn u,\\
\cn (u+2K) = -\cn u,\\
\dn (u+2K) = \dn u,
\end{gathered}}
\NFolio{3}{51}und abermals angewandt:
\Weq{}{9}{\begin{gathered}
\sn (u+4K) = \sn u,\\
\cn (n+4K) = \cn u,
\\
\dn (u+4K) = \dn u.
\end{gathered}\Sic{3x476}}

Es haben also die elliptischen Funktionen die Eigenschaft der \emph{Periodizität} mit den trigonometrischen Funktionen gemein. Sie haben die Periode $4K$ ($\dn u$ auch die Periode $2K$).

In \Go{\Here-s-3-3}{\S\,3} haben wir als Beispiel die Transformation, die Formel \Go{\Here-e-3-3-1}{(1)}, abgeleitet:
\Weq{e-3-14-10}{10}{\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}} = \frac{dx}{i\sqrt{x(1-x)(1-\varkappa'^2 x)}},}
wenn
\Weq{e-3-14-11}{11}{z = \frac{-x}{1-x}}
war. Setzt man also
\[\frac{dx}{\sqrt{x(1-x)(1-\varkappa'^2x)}} = i\,du,
\Sic{3x478}\]
so ist, wenn $x$ und $u$ zugleich verschwinden, $x = \sn^2(iu,\varkappa')$, $1-x = \cn^2(iu,\varkappa')$, und aus \Go{\Here-e-3-14-10}{(10)} folgt:
\[\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}} = du,\]
also
\[z = \sn^2(u,\varkappa).\]

Demnach ergibt \Go{\Here-e-3-14-11}{(11)}
\Weq{e-3-14-12}{12}{\sn (u,\varkappa) = \frac{-i\,\sn (iu,\varkappa')}{\cn (iu,\varkappa')}}
(worin das Vorzeichen aus dem speziellen Wert $u=0$ zu bestimmen ist).

Setzt man nun
\[\int_0^{\frac{\pi}{2}} \frac{d\varphi}{\sqrt{1-\varkappa'^2\sn^2\varphi}} = K',
\Sic{3x477}\]
so ergibt sich aus \Go{\Here-e-3-14-8}{(8)}
\[\begin{aligned}
\sn (iu+2K',\varkappa') &= -\sn (iu,\varkappa'),\\
\cn (iu+2K',\varkappa') &= -\cn (iu,\varkappa'),
\end{aligned}\]
und folglich aus \Go{\Here-e-3-14-12}{(12)}
\[\sn (u-2iK',\varkappa) = \sn (u,\varkappa)\]
\NFolio{3}{52}oder auch, indem man $u$ in $u+2iK'$ verwandelt und die Bezeichnung $\varkappa$ wieder wegläßt:
\Weq{}{13}{\sn (u+2iK') = \sn u.}

Es hat also die Funktion $\sn u$ eine \emph{doppelte Periodizität}. Die eine dieser Perioden, $4K$, ist reell die andere, $2iK$\Sic{3x479}, rein imaginär
 (wenigstens wenn der Modul $\varkappa$ ein positiver echter Bruch ist). Diese doppelte Periodizität ist eine Eigenschaft, die in dem Gebiete der elementaren Funktionen nirgends vorkommt, und so am deutlichsten zeigte, daß man es hier mit einer neuen Funktionenart zu tun hat. Die aus der doppelten Periodizität abgeleiteten Folgerungen sind es zugleich, die, wie die Erfahrung gezeigt hat, weitaus am schnellsten mit befriedigender Strenge in das Innere der Theorie einführen, so daß hier der zweckmäßigste Ausgangspunkt für eine methodische Entwickelung zu suchen ist. Unsere nächsten Betrachtungen werden daher den doppelt periodischen Funktionen im allgemeinen gewidmet sein.

\UnitStart{c-3-2}{3}{Abschnitt 2. Theta-Funktionen.}{Band III, Abschnitt 2}
\NextFolio{3}{53}\ChapterHead{Zweiter Abschnitt.}{\Example{160}Theta-Funktionen.}
\WSec{3}{15}{Voraussetzungen aus der Funktionentheorie.}{Voraussetzungen aus der Funktionentheorie.}
Der Begriff der doppelt periodischen Funktionen kann nur dann richtig aufgefaßt werden, wenn man sie als Funktionen eines komplexen Arguments $u = v + iw$ betrachtet, worin $i$ wie gewöhnlich die Bedeutung von $\sqrt{-1}$ hat. Die Variable $u$ gilt uns als unabhängige und unbeschränkt veränderliche Größe, die nach dem Vorgange von Gauss durch die Punkte einer Ebene in der Weise geometrisch veranschaulicht wird, daß der Punkt, dessen Koordinaten in einem rechtwinkeligen System $v, w$ sind, als Träger des Wertes $u = v + iw$ angesehen und kurz als der Punkt $u$ bezeichnet wird.

Wir beschränken unsere Betrachtung hier auf eindeutige analytische Funktionen $\varphi(u)$, die im Endlichen keine \Example{174}\emph{wesentlich singulären} Stellen haben. Was im Unendlichen geschieht, lassen wir dahingestellt. Wir setzen also von den betrachteten Funktionen folgendes voraus:

1. In jedem endlichen Flächenstück liegt eine endliche Anzahl von Punkten, in denen die Funktion $\varphi(u)$ unendlich wird; diese Punkte heißen \emph{Unstetigkeitspunkte}.

Die Anzahl der Unstetigkeitspunkte überhaupt, d.\,h. in der ganzen unendlichen Ebene, kann natürlich auch unendlich groß sein.

2. Ist $u_0$ ein nicht zu den Unstetigkeitspunkten gehöriger Punkt, so ist die Funktion entwickelbar in eine nach ganzen aufsteigenden positiven Potenzen von $u - u_0$ fortschreitende Reihe, die konvergent ist in einem Kreise, der den Punkt $u_0$ zum Mittelpunkte hat und bis zum nächstgelegenen Unstetigkeitspunkte reicht. Man sagt, die Funktion habe in der Umgebung des Punktes $u_0$ den \emph{Charakter einer ganzen Funktion}.

\NFolio{3}{54}3. Ist $u_0$ ein Unstetigkeitspunkt, so gibt es eine \emph{ganze positive} Zahl $m$ von der Art, daß $(u-u_0)^m\varphi(u)$ in dem Punkte $u_0$ endlich, stetig und von Null verschieden bleibt und daher nach ganzen positiven Potenzen von $u - u_0$ entwickelbar ist. Der Unstetigkeitspunkt wird in diesem Falle \emph{von der $m$ten Ordnung} genannt. Es ergibt sich daraus eine Entwickelung von $\varphi(u)$ nach steigenden Potenzen von $u - u_0$, die mit $(u-u_0)^{-m}$ anfängt und in einem um $u_0$ beschriebenen Kreise, der bis zum nächstgelegenen Unstetigkeitspunkte reicht, konvergiert. Der Koeffizient von $(u-u_0)^{-1}$ in dieser Entwickelung heißt das \Example{138}\emph{Residuum} dieser Funktion für den Punkt $u_0$.

4. \emph{Der Cauchysche Satz.} Das Integral
\[\frac{1}{2\pi i}\int \varphi(u)\,du,\]
in positivem Sinne über die Begrenzung eines endlichen Flächenstückes erstreckt, das auf der Randlinie keine Unstetigkeitspunkte enthält, ist gleich der Summe der Residuen für die im Inneren des Flächenstückes liegenden Unstetigkeitspunkte. Als positive Integrationsrichtung ist dabei diejenige anzusehen, die gegen das Innere des Flächenstückes so liegt, wie die $v$-Achse zur $w$-Achse, so daß bei der üblichen Bestimmungsweise dieser Achsen beim positiven Durchlaufen des Randes das Innere der Fläche zur Linken bleibt.

5. Die Funktion
\[\psi(u) = \frac{d\log\varphi(u)}{du} = \frac{1}{\varphi(u)}\frac{d\varphi(u)}{du}\]
hat nur Unstetigkeitspunkte erster Ordnung, und wenn in einem Punkte $u_0$ das Produkt $(u-u_0)^{-m}\varphi(u)$ endlich und von Null verschieden ist, so ist $m$ das Residuum von $\psi(u)$ für diesen Punkt. Ist $m$ positiv, so heißt $u_0$ ein Nullpunkt $m$ter Ordnung von $\varphi(u)$.

Hiernach ist eine unmittelbare Folgerung des Cauchyschen Theorems:

6. Das Integral
\[\frac{1}{2\pi i}\int d\log\varphi(u),\]
ausgedehnt in positiver Richtung über die Begrenzung eines Flächenstückes, ist gleich der Anzahl der Nullpunkte, vermindert um die Anzahl der Unstetigkeitspunkte, die im Inneren dieses
\NFolio{3}{55}Flächenstückes liegen, wobei Nullpunkte und Unstetigkeitspunkte $m$ter Ordnung wie $m$ solche Punkte erster Ordnung zu zählen sind.
Hieraus folgt, daß im Inneren eines endlichen Flächenstückes auch nur eine endliche Anzahl von Nullpunkten liegt.

In gleichem Sinne ergibt sich

7. Das Integral
\[\frac{1}{2\pi i}\int u\,d\log\varphi(u)\]
ist gleich der Summe der Werte von $u$, für die $\varphi(u)$ verschwindet, vermindert um die Summe der Werte von $u$, für die $\varphi(u)$ unendlich wird.

8. Eine Funktion, die im Endlichen gar keine Unstetigkeitspunkte besitzt, heißt eine \emph{ganze Funktion}. \emph{Eine ganze Funktion, die auch im Unendlichen endlich bleibt, ist eine Konstante.} Eine ganze Funktion, die auch im Unendlichen keine wesentlich singuläre Stelle hat, für die es also einen Exponenten $m$ derart gibt, daß $u^{-m}\varphi(u)$ für $u = \infty$ nicht unendlich wird, ist eine rationale Funktion.

9. Eine ganze Funktion, deren Reziproke gleichfalls ganz ist, heißt eine \emph{Einheitsfunktion}. Eine solche Funktion wird im Endlichen weder Unendlich noch Null. Ihr Logarithmus ist daher ebenfalls eine ganze Funktion, und es folgt daraus, daß jede Einheitsfunktion in der Form $e^{g(u)}$ dargestellt werden kann, worin $g(u)$ eine ganze Funktion ist. Umgekehrt ist jeder Ausdruck von dieser Form eine Einheitsfunktion.

10. Nach den grundlegenden Untersuchungen von Weierstrass über die eindeutigen analytischen Funktionen (Abhandlungen der Berliner Akademie von 1876) gibt es immer eine ganze Funktion $G(u)$, die in den Unstetigkeitspunkten einer Funktion $\varphi(u)$ und nur in diesen verschwindet, und diese Funktion $G(u)$ ist durch die Unstetigkeitspunkte von $\varphi(u)$ bis auf eine Einheitsfunktion als Faktor bestimmt. Es ist dann $\varphi(u)G(u) = G_1(u)$ gleichfalls eine ganze Funktion, und man kann also jede Funktion $\varphi(u)$ als Quotienten zweier ganzen Funktionen
\[\varphi(u) = \frac{G_1(u)}{G(u)}\]
darstellen, worin $G(u)$ und $G_1(u)$ keine gemeinschaftlichen Nullpunkte haben.

\NFolio{3}{56}11. \emph{Zähler und Nenner dieser Darstellung sind durch $\varphi(u)$ selbst, abgesehen von Einheitsfaktoren, eindeutig bestimmt.}

Die Funktionen $G(u)$, $G_1(u)$ können in Primfaktoren, d.\,h. in Faktoren zerlegt werden, die nur in \emph{einem} Punkte Null werden. Verfolgt man diesen Weg bei den doppelt periodischen Funktionen, so gelangt man zu den Weierstrassschen $\sigma$-Funktionen. Wir werden aber einen anderen Weg gehen, auf dem wir den $\sigma$-Funktionen erst an einer späteren Stelle begegnen.

\WSec{3}{16}{Periodizität.}{Periodizität.}
Eine Funktion $\varphi(u)$ von $u$, welche die Eigenschaft hat, daß für ein konstantes $\omega$ und für jeden Wert von $u$
\Weq{e-3-16-1}{1}{\varphi(u+\omega) = \varphi(u)}
ist, heißt \emph{periodisch} und $\omega$ heißt die \emph{Periode}.

Der Gegenstand unserer Untersuchung sind Funktionen $\varphi(u)$ mit zwei Perioden $\omega_1, \omega_2$, von denen wir ein für allemal voraussetzen wollen, daß ihr Verhältnis $\omega_2:\omega_1$ nicht reell und daß der imaginäre Teil dieses Verhältnisses \emph{positiv} sei. In der letzteren Annahme liegt nur eine Festsetzung über die \emph{Bezeichnung} $\omega_1, \omega_2$. Denn wenn $\omega_2:\omega_1$ einen negativen imaginären Teil hat, so ist der von $\omega_1:\omega_2$ positiv.

Jede Kombination $m_1\omega_1 + m_2\omega_2$ ist, wenn $m_1, m_2$ ganze Zahlen sind, gleichfalls eine Periode.

Wir nehmen in der Ebene $u$ einen beliebigen Punkt $u_0$ an und bezeichnen die vier Punkte
\[u_0, \quad u_0 + \omega_1, \quad u_0 + \omega_1 + \omega_2, \quad u_0 + \omega_2;\]
verbinden wir diese vier Punkte der Reihe nach durch gerade Linien, indem wir vom letzten zum ersten zurückkehren, so erhalten wir ein Parallelogramm, welches das \Example{116}\emph{Periodenparallelogramm} genannt wird. Es können die geradlinigen Seiten des Periodenparallelogramms auch durch krummlinige Züge ersetzt werden, wenn nur die gegenüberliegenden durch Parallelverschiebung zur Deckung gelangen und die einzelnen Züge keine Schleifen bilden.

Ist $\omega_1 = \alpha_1 + \beta_1 i$, $\omega_2 = \alpha_2 + \beta_3 i$\Sic{3x480} und $\alpha_1,\Br  \alpha_2,\Br  \beta_1,\Br  \beta_3$ reell,
so ist nach der Voraussetzung $(\alpha_1\beta_2 - \alpha_2\beta_1)$ positiv, und die geometrische Bedeutung dieser Größe ist (nach bekannten Sätzen
\NFolio{3}{57}der analytischen Geometrie) der \emph{Flächeninhalt des Periodenparallelogramms}.

Durch Aneinanderreihen kongruenter Periodenparallelogramme
läßt sich die ganze $u$-Ebene einfach und lückenlos überdecken.
Entsprechende Punkte zweier verschiedener dieser Parallelogramme
sind die Repräsentanten von $u$-Werten, die sich um ganzzahlige
Vielfache der Perioden unterscheiden, und die nach dem Modul
$(\omega_1,\omega_2)$ \emph{kongruent} oder, wenn kein Zweifel möglich ist, kurzweg
\emph{kongruent} genannt werden. Das Zeichen der Kongruenz ist
\[u \equiv u' \pmod{\omega_1,\ \omega_2}\,,\]
und besagt, daß $u'$ die Form $u+m_1\omega_1+m_2\omega_2$ hat, wenn $m_1$, $m_2$
ganze Zahlen sind.

\FigLine{\Fig{III1}}

So stellt die Fig.~1 vier aneinander gelagerte Periodenparallelogramme
dar; die Punkte $u_1$, $u_2$, $u_3$, $u_4$ sind kongruent:
\[u_2 = u_1+\omega_1\,,\quad u_3 = u_1+\omega_1+\omega_2\,,\quad u_4 = u_1+\omega_2\,,\]
und $u_1$, $u_2$, $u_3$, $u_4$ bilden ebenfalls die Ecken eines Periodenparallelogramms.

\emph{Die \Example{31}doppelt periodische Funktion $\varphi(u)$ hat in allen
kongruenten Punkten denselben Wert}, und der ganze Wertvorrat
dieser Funktion erschöpft sich also \emph{in einem} Periodenparallelogramm, wenn von zwei gegenüberliegenden Seiten nur
\emph{die eine} mit zum Parallelogramm gerechnet wird.

Wir ziehen aus unseren allgemeinen Voraussetzungen die
Folgerung:

1. \emph{Es existiert} (außer der Konstanten) \emph{keine doppelt
periodische Funktion, die im Periodenparallelogramm
frei von Unstetigkeitspunkten ist}; denn eine solche Funktion
\NFolio{3}{58}wäre in der ganzen $u$-Ebene endlich und müßte also nach
\Go{\Here-s-3-15}{\S\,15}, 8 eine Konstante sein.

Ist $\varphi(u)$ eine doppeltperiodische Funktion mit den Perioden
$\omega_1$, $\omega_2$, so ist das über die Begrenzung des Periodenparallelogramms
genommene Integral [wegen \Go{\Here-e-3-16-1}{(1)}]
\[\int d\log\varphi(u) = \int\limits_{u_0}^{u_0+\omega_1} [d\log\varphi(u) - d\log\varphi(u+\omega_2)]\]
\[\Tight {}-\int\limits_{u_0}^{u_0+\omega_2} [d\log\varphi(u) - d\log\varphi(u+\omega_1)] = 0\,.\]
Daraus folgt nach \Go{\Here-s-3-15}{\S\,15}, 6. der Satz:

2. \emph{Eine doppeltperiodische Funktion wird in einem
Periodenparallelogramm in ebenso vielen Punkten Null
wie unendlich}. Ist $m$ diese Zahl, so heißt $m$ die \emph{Ordnung
der doppeltperiodischen Funktion}. Nach 1. gibt es keine
doppeltperiodischen Funktionen von der Ordnung Null.

Ersetzt man in dem Beweise die Funktion $\varphi(u)$ durch $\varphi(u)-c$,
so folgt, daß eine doppeltperiodische Funktion $m$ter Ordnung
jeden beliebigen Wert $c$ in gleich vielen Punkten annimmt.

Wenn wir das Integral der Formel in 7., \Go{\Here-s-3-15}{\S\,15} über die Begrenzung
des Periodenparallelogramms nehmen, so ergibt sich:
\[\int u\, d\log\varphi(u) = \int\limits_{u_0}^{u_0+\omega_1} [u\,d\log\varphi(u) - (u+\omega_2)\,d\log\varphi(u+\omega_2)]\]
\[\Tight {}-\int\limits_{u_0}^{u_0+\omega_2} [u\,d\log\varphi(u) - (u+\omega_1)\,d\log\varphi(u+\omega_1)]\]
\[\Tight {}=\omega_1\int\limits_{u_0}^{u_0+\omega_2} d\log\varphi(u) - \omega_2\int\limits_{u_0}^{u_0+\omega_1} d\log\varphi(u)\,.\]
Nun ist wegen der Mehrdeutigkeit des Logarithmus
\[\int\limits_{u_0}^{u_0+\omega_2} d\log\varphi(u) = \log\varphi(u+\omega_2) - \log\varphi(u) = 2\pi i\, m_1\]
\[\Tight \int\limits_{u_0}^{u_0+\omega_1} d\log\varphi(u) = \log\varphi(u+\omega_1) - \log\varphi(u) = -2\pi i\, m_2\,,\]
worin $m_1$ und $m_2$ unbestimmte ganze Zahlen sind.

Wenn daher die Funktion $\varphi(u)$ in den Punkten $\alpha_1$, $\alpha_2$, $\dots$, $\alpha_m$
unendlich, in den Punkten $\beta_1$, $\beta_2$, $\dots$, $\beta_m$ Null wird, so ist nach
\Go{\Here-s-3-15}{\S\,15}, 7.:
\[\sum\alpha_i \equiv \sum\beta_i \pmod{\omega_1,\ \omega_2}\,.\]

\NFolio{3}{59}Ersetzt man $\varphi(u)$ durch $\varphi(u)-c$, worin $c$ einen beliebigen
Wert bedeutet, so folgt der wichtige Satz:

3. \emph{Die Summe der Argumentwerte, in denen eine
doppeltperiodische Funktion im Inneren eines Periodenparallelogramms
einen und denselben Wert $c$ annimmt,
ist von $c$ unabhängig oder ändert sich bei stetiger Veränderung
von $c$ höchstens sprungweise um eine Periode.}

4. \emph{Hieraus folgt, daß es auch keine doppeltperiodische
Funktion erster Ordnung gibt.}

Denn eine solche Funktion müßte jeden Wert $c$ in einem
Punkte $u$ annehmen. Ist sie also gleich $c'$ in einem Punkte $u'$
und gleich $c''$ in einem davon verschiedenen Punkte $u''$, so würde
aus 3. $u'\equiv u''$ folgen, gegen die Voraussetzung.

Unter einer \emph{doppeltperiodischen Funktion der zweiten
Art} versteht man nach Hermite eine Funktion $\psi(u)$, die den
Perioden $\omega_1$, $\omega_2$ gegenüber sich den Gleichungen gemäß verhält:
\[\psi(u+\omega_1) = a_1\,\psi(u)\,, \quad \psi(u+\omega_2) = a_2\,\psi(u)\,,\]
worin $a_1$, $a_2$ Konstanten sind.

5. \emph{Auch für eine doppeltperiodische Funktion der
zweiten Art gilt der Satz, daß sie in gleich vielen
Punkten des Periodenparallelogramms Null und unendlich
wird.} Ist die Zahl dieser Punkte $m$, so heißt auch hier die
Funktion von der $m$ten Ordnung.

Der Beweis ist derselbe wie der des Satzes 2. Es gilt aber
hier nicht mehr die Erweiterung, daß die Funktion $\psi(u)$ \emph{jeden}
Wert gleich oft annimmt, weil $\psi(u)-c$ jetzt nicht mehr périodisch\Sic{3x481}
ist.

6. \emph{Eine doppeltperiodische Funktion $\psi(u)$ von der
zweiten Art und der Ordnung Null ist notwendig eine
Konstante oder eine Exponentialfunktion.} Denn wenn $\psi(u)$
nicht Null wird, so ist
\[\varphi(u) = \dfrac{\psi'(u)}{\psi(u)}\]
eine doppeltperiodische Funktion von der ersten Art, die nicht
unendlich wird, also nach 1. eine Konstante $a$. Daraus folgt:
\[\psi(u) = A\,e^{a\,u}\,,\]
worin $A$ eine neue Konstante ist.

\NextFolio{3}{60}\WSec{3}{17}{Die Funktionen $T$.}{Die Funktionen T.}
Wenn doppeltperiodische Funktionen $\varphi(u)$ von der $m$ten Ordnung existieren, so müssen es gebrochene Funktionen sein. Setzen wir sie also nach \Go{\Here-s-3-15}{\S\,15}, 10. in der Form
\Weq{e-3-17-1}{1}{\varphi(u) = \frac{G_1(u)}{G(u)},}
wenn $G_1(u)$ und $G(u)$ ganze Funktionen ohne gemeinsamen Nullpunkt sind, so ist
\[\frac{G_1(u+\omega_1)}{G(u+\omega_1)} = \frac{G_1(u+\omega_2)}{G(u+\omega_2)} = \frac{G_1(u)}{G(u)},\]
und darin haben die drei Funktionen $G(u)$, $G(u+\omega_1)$, $G(u+\omega_2)$ dieselben $m$ Nullpunkte, nämlich die Unstetigkeitspunkte von $\varphi(u)$. Ihre Quotienten sind also Einheitsfunktionen, und nach \Go{\Here-s-3-15}{\S\,15}, 9. ist also, wenn $g_1(u)$, $g_2(u)$ \emph{ganze Funktionen} sind:
\Weq{e-3-17-2}{2}{\begin{aligned}
G(u+\omega_1) &= e^{g_1(u)}\,G(u),\\
G(u+\omega_2) &= e^{g_2(u)}\,G(u),
\end{aligned}}
und die Funktion $G_1(u)$ genügt den nämlichen Gleichungen.

Ist
\Weq{}{3}{\varphi(u) = \frac{T_1(u)}{T(u)}}
eine zweite Darstellung von $\varphi(u)$ von der Form \Go{\Here-e-3-17-1}{(1)}, so ist
\Weq{e-3-17-4}{4}{T(u) = e^{g(u)}\,G(u),}
worin $g(u)$ wieder eine ganze Funktion ist, und wenn also nach \Go{\Here-e-3-17-2}{(2)}
\Weq{e-3-17-5}{5}{\begin{aligned}
T(u+\omega_1) &= e^{l_1(u)}\,T(u),\\
T(u+\omega_2) &= e^{l_2(u)}\,T(u)
\end{aligned}}
ist, so ist
\[\begin{aligned}
g_1(u) &= l_1(u) + g(u) - g(u+\omega_1),\\
g_2(u) &= l_2(u) + g(u) - g(u+\omega_2).
\end{aligned}\]

Es kommt also alles darauf an, daß wir unter irgend einer passenden Annahme über die ganzen Funktionen $l_1(u)$, $l_2(u)$ ganze Funktionen $T(u)$ bilden können, die den Bedingungen \Go{\Here-e-3-17-5}{(5)} genügen und in $m$ beliebig gegebenen Punkten des Periodenparallelogramms verschwinden. Durch die Quotienten zweier solcher Funktionen mit denselben $l_1(u)$, $l_2(u)$ können wir dann alle doppeltperiodischen Funktionen $\varphi(u)$ darstellen, und die allgemeineren Funktionen $G(u)$, die dasselbe leisten, erhält man nach \Go{\Here-e-3-17-4}{(4)} durch Hinzufügung eines \emph{willkürlichen Einheitsfaktors}.

\NFolio{3}{61}Wollten wir $l_1(u)$, $l_2(u)$ als Konstanten annehmen, so wäre $T(u)$ eine ganze doppeltperiodische Funktion der zweiten Art und folglich nach \Go{\Here-s-3-16}{\S\,16}, 6. eine Exponentialfunktion, aus der sich keine doppeltperiodischen Funktionen bilden lassen. Die einfachste Annahme, die uns hiernach bleibt, ist die, daß $l_1(u)$, $l_2(u)$ \emph{lineare Funktionen} von $u$ sind, worunter als Spezialfall auch der enthalten ist, daß eine der beiden Funktionen $l_1$, $l_2$ konstant ist.

Wir stellen also die folgende Definition auf:

1. \emph{Eine $T$-Funktion, $T(u)$, ist eine ganze Funktion von $u$, die den folgenden beiden Gleichungen genügt:}
\Weq{e-3-17-6}{6}{\begin{aligned}
T(u+\omega_1) &= e^{-\pi i [a_1(2u+\omega_1)+b_1]}\,T(u),\\
T(u+\omega_2) &= e^{-\pi i [a_2(2u+\omega_2)+b_2]}\,T(u).
\end{aligned}}

Hierin sind $a_1$, $b_1$, $a_2$, $b_2$ Konstanten, d.\,h. von $u$ unabhängige Größen. Die Perioden $\omega_1$, $\omega_2$ gelten hier durchweg als ein für allemal gegebene Konstanten, deren Verhältnis $\omega_2:\omega_1$ einen positiven imaginären Teil hat.

Die Faktoren
\[\begin{aligned}
e_1 &= e_1(u) = e^{-\pi i [a_1(2u+\omega_1)+b_1]},\\
e_2 &= e_2(u) = e^{-\pi i [a_2(2a+\omega_2)+b_2]}
\end{aligned}
\Sic{3x482}\]
heißen die beiden \emph{Periodizitätsfaktoren} der Funktion $T$.

Die Periodizitätsfaktoren ändern sich nicht, wenn $b_1$, $b_2$ um \emph{gerade ganze Zahlen} verändert werden. Daß es Funktionen dieser Art wirklich gibt, wird sich erst im weiteren Verlaufe der Untersuchung ergeben.

2. \emph{Wenn die Funktion $T(u)$ in irgend einem Punkte verschwindet, so verschwindet sie auch in allen kongruenten Punkten. Verschwindet sie in $m$ Punkten des Periodenparallelogramms, so heißt sie von der $m$ten Ordnung.}

Aus dieser Definition ergibt sich sofort:

3. \emph{Durch Multiplikation zweier $T$-Funktionen $T$, $T'$ der Ordnung $m$, $m'$ erhält man eine $T$-Funktion der Ordnung $m+m'$. Die Periodizitätsfaktoren des Produktes $T$, $T'$ sind die Produkte der Periodizitätsfaktoren von $T$ und $T'$.}

\NFolio{3}{62}Wir fragen zunächst nach der Möglichkeit von $T$-Funktionen nullter Ordnung: Ist $L(u)$ eine solche und $L'(u)$ ihre Ableitung, so folgt durch zweimalige Differentiation von \Go{\Here-e-3-17-6}{(6)}
\[\frac{d}{du}\,\frac{L'(u+\omega_1)}{L(u+\omega_1)} = \frac{d}{du}\,\frac{L'(u)}{L(u)},\]
und entsprechend aus der zweiten Gleichung \Go{\Here-e-3-17-6}{(6)}. Danach ist $d^2\log L(u)/du^2$ als ganze doppeltperiodische Funktion eine Konstante, und folglich $\log L(u)$ eine ganze Funktion zweiten Grades von $u$. Wir erhalten also:

4. \emph{Eine $T$-Funktion nullter Ordnung ist von der Form}
\Weq{}{7}{L(u) = C\,e^{-\pi i (\lambda u^2 + \mu u)},}
\emph{worin $\lambda$, $\mu$, $C$ Konstanten sind}.

Daß jede Funktion dieser Form eine $T$-Funktion nullter Ordnung ist, ersieht man ohne weiteres.

Das Produkt
\Weq{}{8}{T'(u) = L(u)\,T(u)}
ist ebenso wie $T(u)$ eine $T$-Funktion $m$ter Ordnung und verschwindet in denselben Punkten.

Die Periodizitätsfaktoren von $T'$ erhält man aus denen von $T$, wenn man die Exponenten $a_1$, $a_2$, $b_1$, $b_2$ durch
\Weq{e-3-17-9}{9}{\begin{aligned}
a_1' &= a_1 + \lambda\omega_1, & b_1' &= b_1 + \mu\omega_1\\
a_2' &= a_2 + \lambda\omega_2, & b_2' &= b_2 + \mu\omega_2
\end{aligned}}
ersetzt, worin die $b$, $b'$ jedoch nur bis auf additive gerade ganze Zahlen bestimmt sind.

5. \emph{Nach \Go{\Here-e-3-17-9}{(9)} kann man $\mu$ immer und nur auf eine Weise so bestimmen, daß $b_1'$, $b_2'$ reell werden.}

Denn setzt man die imaginären Teile von $b_1'$, $b_2'$ gleich Null, so erhält man für den imaginären und reellen Teil von $\mu$ zwei lineare Gleichungen, deren Determinante nach \Go{\Here-s-3-16}{\S\,16} der Flächeninhalt des Periodenparallelogramms, also von Null verschieden ist.

Die Periodizitätsfaktoren und die Nullpunkte einer $T$-Funktion $m$ter Ordnung stehen in einer gewissen Abhängigkeit voneinander, die wir leicht aus den Sätzen des \Go{\Here-s-3-15}{\S\,15} erhalten. Zunächst ergibt sich die Ordnung $m$, wenn man das Integral
\[\frac{1}{2\pi i}\int d\log T(u) = m\]
\NFolio{3}{63}über die Begrenzung des Periodenparallelogramms ausdehnt. Legt man der Einfachheit halber die Ecke $u_0$ (Fig.~1) in den Koordinatenanfangspunkt, so kann man dieses Integral so zerlegen:
\[\begin{aligned}
2\pi i m &= \int_0^{\omega_1} d\bigl[\log T(u) - \log T(u+\omega_2)\bigr]\\
&\quad - \int_0^{\omega_2} d\bigl[\log T(u) - \log T(u+\omega_1)\bigr]
\end{aligned}\]
und nach \Go{\Here-e-3-17-6}{(6)} ist
\[\begin{aligned}
d\bigl[\log T(u) - \log T(u+\omega_2)\bigr] &= 2\pi i\,a_2,\\
d\bigl[\log T(u) - \log T(u+\omega_1)\bigr] &= 2\pi i\,a_1.
\end{aligned}
\Sic{3x483}\]

Daraus ergibt sich
\Weq{e-3-17-10}{10}{a_2\omega_1 - a_1\omega_2 = m.}

Bezeichnen wir weiter mit $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_m$ die Nullpunkte einer $T$-Funktion im Innern eines Periodenparallelogramms, so erhalten wir aus \Go{\Here-s-3-15}{\S\,15}, 7.
\[2\pi i \sum\alpha = \int u\,d\log Tu,\]
wenn das Integral wieder über die Begrenzung des Parallelogramms erstreckt wird. Es ist aber
\[\begin{aligned}
\int u\,d\log Tu &= \int_0^{\omega_1} \bigl[u\,d\log Tu - (u+\omega_2)\,d\log T(u+\omega_2)\bigr]\\
&\quad - \int_0^{\omega_2} \bigl[u\,d\log Tu - (u+\omega_1)\,d\log T(u+\omega_1)\bigr],
\end{aligned}\]
und das erste dieser beiden Integrale ist nach \Go{\Here-e-3-17-6}{(6)}
\[\begin{aligned}
&-\omega_2\int_0^{\omega_1} d\log T(u) + 2\pi i\,a_2\int_0^{\omega_1} (u+\omega_2)\,du\\
&= -\omega_2\bigl[\log T(\omega_1) - \log T(0)\bigr] + \pi i\,a_2\omega_1(\omega_1+2\omega_2)\\
&= \pi i\,\omega_2(a_1\omega_1+b_1) + \pi i\,a_2(\omega_1^2+2\omega_1\omega_2) + 2\pi i\,N_2\omega_2,
\end{aligned}\]
worin $N_2$ (wegen der Vieldeutigkeit des Logarithmus) eine nicht näher bestimmte ganze Zahl ist. Ebenso ergibt sich für das zweite der Integrale:
\[-\pi i\,\omega_1(a_2\omega_2+b_2) - \pi i\,a_1(\omega_2^2+2\omega_1\omega_2) + 2\pi i\,N_1\omega_1,\]
und folglich (als Kongruenz geschrieben)
\Weq{e-3-17-11}{11}{\sum\alpha \equiv \frac{1}{2}(b_1\omega_2 - b_2\omega_1) + \frac{m}{2}(\omega_1+\omega_2).}

\NFolio{3}{64}Diese Summe oder vielmehr die Gesamtheit der damit nach dem Modul $(\omega_1, \omega_2)$ kongruenten Zahlen heißt der \emph{Charakter} der $T$-Funktion.

Der Charakter der Funktion $T$ ändert sich nicht, wenn man $T$ durch eine der Funktionen $LT$ ersetzt (nach 8.). Man kann also nach 5. den Charakter auch in der Form darstellen:
\Weq{e-3-17-12}{12}{\sum\alpha \equiv \frac{1}{2}(g_1\omega_2 - g_2\omega_1) + \frac{m}{2}(\omega_1+\omega_2),}
worin $g_1$, $g_2$ \emph{reell} sind. Diese reellen Zahlen sind durch den Charakter bis auf Vielfache von 2 bestimmt und können jeden Wert zwischen 0 und 2 haben. Das Symbol $(g_1, g_2)$ heißt die \emph{Charakteristik} der $T$-Funktion. Aus der Charakteristik wird der Charakter der $T$-Funktion nach \Go{\Here-e-3-17-12}{(12)} bestimmt.

Ist $\gamma$ der Charakter einer Funktion $T(u)$ von der Ordnung $m$ und $\nu$ eine beliebige Konstante, so hat $T(u+\nu)$ den Charakter
\[\gamma' \equiv \gamma - \nu m.\]

\emph{Hiernach lassen sich, wenn $m > 0$ ist, die verschiedenen Charaktere aufeinander zurückführen.}

\noindent Mit Hilfe der Gleichung \Go{\Here-e-3-17-10}{(10)} kann man die beiden Gleichungen \Go{\Here-e-3-17-6}{(6)} in eine allgemeine zusammenfassen:

Wenn man in der ersten Gleichung \Go{\Here-e-3-17-6}{(6)} wiederholt $u$ in $u + \omega_1$ verwandelt, so erhält man das System:
\[\begin{aligned}
T(u+\omega_1) &= e^{-\pi i[a_1(2u+\omega_1)+b_1]}T(u),\\
T(u+2\omega_1) &= e^{-\pi i[a_1(2u+3\omega_1)+b_1]}T(u+\omega_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
T(u+n_1\omega_1) &= e^{-\pi i[a_1(2u+(2n_1-1)\omega_1)+b_1]}T[u+(n_1-1)\omega_1],
\end{aligned}\]
und durch Multiplikation aller dieser Formeln:
\Weq{e-3-17-13}{13}{T(u+n_1\omega_1) = e^{-\pi i[a_1(2n_1u+n_1^2\omega_1)+n_1b_1]}T(u).}

Diese Formel ist zunächst für ein positives ganzzahliges $n_1$ abgeleitet. Ersetzt man aber darin $u$ durch $u - n_1\omega_1$, so ergibt sich ihre Richtigkeit auch für negative $n_1$.

Ebenso ergibt sich:
\Weq{}{14}{T(u+n_2\omega_2) = e^{-\pi i[a_2(2n_2u+n_2^2\omega_2)+n_2b_2]}T(u),}
und wenn man in dieser Formel $u$ in $u + n_1\omega_1$ verwandelt und wieder \Go{\Here-e-3-17-13}{(13)} anwendet:
\Weq{}{15}{\begin{aligned}
&T(u+n_1\omega_1+n_2\omega_2)\\
&= e^{-\pi i[2(a_1n_1+a_2n_2)u+2a_2n_1n_2\omega_1+a_1n_1^2\omega_1+a_2n_2^2\omega_2+n_1b_1+n_2b_2]}T(u).
\end{aligned}}

\NFolio{3}{65}Es ist aber nach \Go{\Here-e-3-17-10}{(10)}
\[2a_2n_1n_2\omega_1 = a_1n_1n_2\omega_1 + a_2n_1n_2\omega_2 + mn_1n_2,
\Sic{3x485}\]
und demnach wird diese letzte Formel:
\Weq{e-3-17-16}{16}{\begin{aligned}
&T(u+n_1\omega_1+n_2\omega_2)\\
&= e^{-\pi i[(n_1a_1+n_2a_2)(2u+n_1\omega_1+n_2\omega_2)+\pi i(b_1n_1+b_2n_2+mn_1n_2)]}T(u).
\end{aligned}\Sic{3x484}}

Und hierin sind $n_1$ und $n_2$ beliebige ganze positive oder negative Zahlen.

Wenn man zwei $T$-Funktionen der Ordnung $m$ und $m'$ von den Charakteren $\gamma$, $\gamma'$ miteinander multipliziert, so entsteht eine neue $T$-Funktion, deren Ordnung $m+m'$ und deren Charakter $\gamma+\gamma'$ ist. Sind $(g_1, g_2)$ und $(g_1', g_2')$ die Charakteristiken der beiden Faktoren, so ist $(g_1+g_1', g_2+g_2')$ die Charakteristik des Produktes.

\WSec{3}{18}{Relationen zwischen verwandten $T$-Funktionen.}{Relationen zwischen verwandten T-Funktionen.}
Zwei $T$-Funktionen von den gleichen Perioden, derselben Ordnung und demselben Charakter wollen wir \emph{verwandt} nennen. Ist $T'(u)$ eine mit $T(u)$ verwandte $T$-Funktion und haben $a_1'$, $a_2'$, $b_1'$, $b_2'$ dieselbe Bedeutung für $T'$, wie $a_1$, $a_2$, $b_1$, $b_2$ für $T$, so ist infolge der vorausgesetzten Verwandtschaft [\Go{\Here-e-3-17-10}{\S\,17, (10)}, \Go{\Here-e-3-17-11}{(11)}]:
\Weq{}{1}{a_1'\omega_2 - a_2'\omega_1 = a_1\omega_2 - a_2\omega_1,}
\Weq{}{2}{\Tight b_1'\omega_2 - b_2'\omega_1 = b_1\omega_2 - b_2\omega_1 + 2n_1\omega_2 - 2n_2\omega_1,}
worin $n_1$, $n_2$ ganze Zahlen sind.

Daher lassen sich $\lambda$ und $\mu$ nach \Go{\Here-e-3-17-9}{\S\,17, (9)} so bestimmen, daß die Periodizitätsfaktoren der Funktion
\[e^{-\pi i(\lambda u^2+\mu u)}T(u)\]
dieselben werden wie die der Funktion $T'(u)$, und daher haben wir den Satz:

1. \emph{Verwandten $T$-Funktionen können durch Hinzufügung einer $T$-Funktion nullter Ordnung:}
\[L = Ce^{-\pi i(\lambda u^2+\mu u)}\]
\emph{als Faktor dieselben Periodizitätsfaktoren gegeben werden.}

Ferner folgt unmittelbar aus der Gleichheit der Charaktere:

2. \emph{Wenn verwandte $T$-Funktionen $m$ter Ordnung $m-1$ gemeinsame Nullpunkte im Periodenparallelogramm haben, so haben sie auch den $m$ten gemeinsam;} und hieraus:

\NFolio{3}{66}3. \emph{Zwischen höchstens $m+1$ verwandten $T$-Funktionen $m$ter Ordnung $T, T_1, \ldots, T_m$ besteht eine identische Gleichung von der Form}
\[LT + L_1T_1 + \cdots + L_mT_m = 0.\]
Denn besteht diese Relation nicht bereits für $L=0$, so kann man von den in $L_1, L_2, \ldots, L_m$ verfügbaren Konstanten zunächst $\lambda_1,\Br  \lambda_2 \ldots,\Br  \lambda_m,\Br  \mu_1,\Br  \mu_2 \ldots,\Br  \mu_m$ so bestimmen, daß die sämtlichen Produkte $L_1T_1, L_2T_2, \ldots, L_mT_m$ dieselben Periodizitätsfaktoren erhalten, und dann die $C_1, C_2, \ldots, C_m$ so, daß $m-1$ und folglich alle Nullpunkte der Funktion $L_1T_1+L_2T_2+\cdots+L_mT_m$ mit den Nullpunkten der Funktion $T$ zusammenfallen. Daraus aber folgt, daß das Verhältnis von $L_1T_1+L_2T_2+\cdots+L_mT_m$ zu $T$ gleich einer $T^0$-Funktion $-L$ ist, was zu beweisen ist.

4. \emph{Die Quotienten verwandter $T$-Funktionen können durch Hinzufügung eines Faktors $L$ in doppeltperiodische Funktionen verwandelt werden.}

5. \emph{Setzen wir die Existenz einer $T$-Funktion erster Ordnung $t(u)$ voraus, so läßt sich daraus jede $T$-Funktion $m$ter Ordnung ableiten.}

Es sei nämlich $\gamma$ der Charakter von $t(u)$ und $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ beliebig gegebene Werte. Es verschwindet dann die Funktion
\[t(u-\alpha_i+\gamma) = t_i(u), \qquad i = 1, 2 \ldots m\]
in dem Punkte $\alpha_i$ und allen mit $\alpha_i$ kongruenten Punkten, aber in keinem anderen.

Das Produkt
\[T(u) = t_1(u)t_2(u) \ldots t_m(u)\]
ist also eine $T$-Funktion $m$ter Ordnung mit den \emph{beliebig gegebenen} Nullpunkten $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$.

6. \emph{Hieraus läßt sich leicht beweisen, daß jede doppeltperiodische Funktion, die in einem Periodenparallelogramm nur eine endliche Anzahl von Unstetigkeitspunkten hat, als Quotient zweier $T$-Funktionen darstellbar ist.}

Es sei nämlich $\varphi(u)$ eine doppeltperiodische Funktion mit den Perioden $\omega_1, \omega_2$ und den Unstetigkeitspunkten $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$, die auch teilweise in Unstetigkeitspunkte höherer Ordnung zusammenfallen können.

\NFolio{3}{67}Bestimmt man nach 5. eine Funktion $T(u)$ mit den Nullpunkten $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$, so ist:
\[T(u)\varphi(u) = T_1(u)\]
eine $T$-Funktion $m$ter Ordnung, und
\[\varphi(u) = \frac{T_1(u)}{T(u)} \qquad \text{w.\,z.\,b.\,w.}\]

Die Funktionen $T(u)$, $T_1(u)$ sind \emph{verwandt}, da sie dieselben Periodizitätsfaktoren und also auch dieselbe Charakteristik haben.

Die Nullpunkte von $T_1(u)$ sind zugleich die Nullpunkte von $\varphi(u)$, und die Summe dieser \emph{Nullwerte} ist also kongruent mit der \emph{Summe der Unstetigkeitswerte}.

\WSec{3}{19}{$T$-Funktionen erster Ordnung.}{T-Funktionen erster Ordnung.}
Wir gehen nun dazu über, die $T$-Funktionen erster Ordnung, die wir mit $t(u)$ bezeichnen, aus denen sich die übrigen $T$-Funktionen, wie wir gesehen haben, ableiten lassen, näher zu bestimmen.

Aus 3. des vorigen Paragraphen folgt, daß zwei $t$-Funktionen derselben Charakteristik sich nur durch einen Faktor von der Form
\[Ce^{-\pi i(\lambda u^2+\mu u)}\]
voneinander unterscheiden, und wir wollen nun durch eine Erweiterung der Definition diesen Faktor noch näher bestimmen.

Dies soll, was nach \Go{\Here-e-3-17-9}{\S\,17, (9)} ohne Beschränkung der Allgemeinheit möglich ist, so geschehen, daß in den Periodizitätsfaktoren
\[a_1 = 0, \quad b_1 = g_1, \quad b_2 = g_2\]
wird, wenn $(g_1, g_2)$ die Charakteristik ist; wegen der Relation
\[a_2\omega_1 - a_1\omega_2 = 1\]
ist dann
\[a_2 = \frac{1}{\omega_1},\]
und die Bedingungen für diese $t$-Funktion lauten alsdann (\Go{\Here-s-3-17}{\S\,17}, 1.):
\Weq{e-3-19-1}{1}{\begin{aligned}
t(u+\omega_1) &= e^{-\pi i g_1}t(u),\\
t(u+\omega_2) &= e^{-\pi i \frac{2u+\omega_2}{\omega_1}}e^{-\pi i g_2}t(u),
\end{aligned}}
und hierdurch ist die Funktion $t(u)$ bis auf einen von $u$ unabhängigen Faktor bestimmt. Um diesen Faktor noch näher zu
\NFolio{3}{68}bestimmen, fassen wir die Abhängigkeit der Funktion $t$ auch
von $\omega_1, \omega_2$ ins Auge und bezeichnen sie, indem wir $g_1, g_2$ als
gegebene von $\omega_1, \omega_2$ unabhängige Zahlen betrachten, mit
$t(u, \omega_1, \omega_2)$. Es zeigt sich dann, daß, wenn $h$ ein willkürlicher
Faktor ist,
\[t(h\,u,\ h\,\omega_1,\ h\,\omega_2)\]
gleichfalls den Bedingungen \Go{\Here-e-3-19-1}{(1)} genügt, und daß demnach
\Weq{}{2}{\frac{t(hu,\ h\omega_1,\ h\omega_2)}{t(u,\ \omega_1,\ \omega_2)} = f(\omega_1,\ \omega_2)}
von $u$ unabhängig ist.

Die Funktion $f(\omega_1, \omega_2)$ kann aber immer in die Form gesetzt
werden:
\[f(\omega_1,\ \omega_2) = \frac{\varphi(h\omega_1,\ h\omega_2)}{\varphi(\omega_1,\ \omega_2)};\]
man hat nur, wenn $t(u)$ für $u = 0$ nicht verschwindet:
\[\varphi(\omega_1,\ \omega_2) = t(0,\ \omega_1,\ \omega_2),\]
und wenn $t(0) = 0$ ist, etwa
\[\varphi(\omega_1,\ \omega_2) = \omega_1\, t'(0,\ \omega_1,\ \omega_2)\]
zu setzen, wenn $t'$ die Derivierte von $t$ nach $u$ bezeichnet. Indem
man also jetzt
\Weq{}{3}{\frac{t(u,\ \omega_1,\ \omega_2)}{\varphi(\omega_1,\ \omega_2)}}
wieder mit $t(u, \omega_1, \omega_2)$ bezeichnet, kann man den Bedingungen \Go{\Here-e-3-19-1}{(1)}
noch die hinzufügen, daß für ein beliebiges $h$
\Weq{e-3-19-4}{4}{t(u,\ \omega_1,\ \omega_2) = t(hu,\ h\omega_1\ h\omega_2).}

Die Funktion $t$ hängt also jetzt nur noch von zwei Veränderlichen, nämlich den Verhältnissen $u : \omega_1 : \omega_2$, ab. Wir setzen in \Go{\Here-e-3-19-4}{(4)}
\[h = \frac{1}{\omega_1},\quad \frac{u}{\omega_1} = v,\quad \frac{\omega_2}{\omega_1} = \omega,\]
und erhalten
\Weq{}{5}{t(u,\ \omega_1,\ \omega_2) = t\left(\frac{u}{\omega_1},\ 1,\ \frac{\omega_2}{\omega_1}\right) = \vartheta(v, \omega),}
worin $\vartheta$ ein neues Funktionszeichen ist.

Hierdurch ist also eine neue Funktion $\vartheta(v)$ definiert von nur
zwei Variablen $v, \omega$, deren erste unbeschränkt veränderlich ist,
während $\omega$ nach der im \Go{\Here-s-3-16}{\S\,16} gemachten Voraussetzung einen
\emph{positiven imaginären} Bestandteil hat; $v$ heißt das Argument,
$\omega$ der \emph{Modul} der $\vartheta$-Funktion.

\NextFolio{3}{69}\WSec{3}{20}{Die $\vartheta$-Funktion.}{Die ϑ-Funktion.}
Die Funktion $\vartheta(v)$ ist eine \emph{ganze} Funktion von $v$, die den
Bedingungen genügt:
\Weq{e-3-20-1}{1}{\begin{aligned}
\vartheta(v + 1) &= e^{-\pi i g_1}\vartheta(v),\\
\vartheta(v + \omega) &= e^{-\pi i(2v+\omega)} e^{-\pi i g_2}\vartheta(v),
\end{aligned}}
\emph{und ist dadurch bis auf einen von $v$ unabhängigen Faktor
bestimmt.} Sie ist also unter den $t$-Funktionen als Spezialfall
enthalten, während andererseits die allgemeine $t$-Funktion durch
die $\vartheta$-Funktion ausgedrückt werden kann in der Weise:
\[t(u) = C\, e^{-\pi i(\lambda u^2 + \mu u)}\, \vartheta\!\left(\frac{u}{\omega_1},\ \frac{\omega_2}{\omega_1}\right),\]
worin $C, \lambda, \mu$ beliebige konstante oder von $\omega_1, \omega_2$ abhängige
Größen sind.

Die Funktion $\vartheta$ ist noch von den in der Charakteristik vorkommenden
Zahlen $g_1, g_2$ abhängig, und wenn eine Bezeichnung
dieser Abhängigkeit erforderlich ist, so soll für $\vartheta(v, \omega)$:
\[\vartheta_{g_1,\, g_2}(v, \omega)\]
gesetzt werden, es können dabei $g_1, g_2$ beliebige Zahlen sein.
Nach dem früheren genügt es, wenn wir sie reell und zwischen 0
und 2 annehmen.

Entsprechend den $T$-Funktionen höherer Ordnung werden
wir auch $\Theta$-Funktionen $m$ter Ordnung einführen und verstehen
darunter eine ganze Funktion von $v$, die den Bedingungen genügt:
\Weq{}{2}{\begin{aligned}
\Theta(v + 1) &= e^{-\pi i g_1}\Theta(v)\\
\Theta(v + \omega) &= e^{-m\pi i(2v+\omega)} e^{-\pi i g_2}\Theta(v).
\end{aligned}}

Auch hierbei kann die Charakteristik $g_1, g_2$ in die Bezeichnung
mit aufgenommen werden:
\[\Theta_{g_1,\, g_2}(v, \omega).\]

Diese Funktionen sind als spezielle Fälle unter den $T$-Funktionen
enthalten, und man kann allgemeine $T$-Funktionen in der
Weise bilden:
\Weq{e-3-20-3}{3}{C\, e^{-\pi i(\lambda u^2 + \mu u)}\, \Theta\!\left(\frac{u}{\omega_1},\ \frac{\omega_2}{\omega_1}\right).}

Es ergibt sich also aus \Go{\Here-s-3-18}{\S\,18}, 3. der \emph{Fundamentalsatz} für
die $\Theta$-Funktionen, den wir folgendermaßen aussprechen:

\NFolio{3}{70}Nennen wir $\Theta$-Funktionen mit denselben Perioden gleicher
Ordnung und gleicher Charakteristik \emph{verwandt}, und bezeichnen
wir ferner ein System von Funktionen als \emph{linear abhängig}
oder \emph{unabhängig}, je nachdem eine homogene lineare Relation
mit konstanten (nicht sämtlich verschwindenden) Koeffizienten
zwischen diesen Funktionen besteht oder nicht besteht, so gilt
der Satz:

\emph{$m + 1$ verwandte $\Theta$-Funktionen $m$ter Ordnung sind
immer linear abhängig;}

\noindent \emph{oder}:

\emph{Aus $m$ linear unabhängigen verwandten $\Theta$-Funktionen
$m$ter Ordnung läßt sich jede andere verwandte
$\Theta$-Funktion linear (mit konstanten Koeffizienten)
zusammensetzen.}

Dieser Satz ist für unsere folgenden Betrachtungen von der
fundamentalsten Bedeutung; es ergibt sich daraus nach \Go{\Here-s-3-18}{\S\,18}, 3.,
daß jede $T$-Funktion $m$ter Ordnung mit Anwendung der Formel \Go{\Here-e-3-20-3}{(3)}
aus $m$ linear unabhängigen $\Theta$-Funktionen zusammengesetzt
werden kann.

Nach \Go{\Here-e-3-17-11}{\S\,17, (11)} ist die Summe der $m$ Argumentwerte, für
welche die Funktion $\Theta_{g_1,\, g_2}(v)$ im Periodenparallelogramm verschwindet, nach dem Modul $(1, \omega)$ kongruent mit
\[m\,\frac{1+\omega}{2} + \frac{g_1\omega - g_2}{2}.\]

Die bis jetzt gegebene Definition der Funktion $\vartheta$ läßt einen
Faktor, der eine Funktion von $\omega$ sein kann, unbestimmt. Wir
können aber durch einen Zusatz zur Definition diesen Faktor
noch näher bestimmen.

Wenn man die Definitionsgleichungen \Go{\Here-e-3-20-1}{(1)} zweimal nach $v$
und einmal nach $\omega$ differentiiert, indem man $g_1, g_2$ als konstant
ansieht, so ergibt sich nach einfacher Rechnung, daß die Funktion
\[\frac{\partial^2 \vartheta(v,\omega)}{\partial v^2} - 4\pi i\,\frac{\partial \vartheta(v,\omega)}{\partial \omega}\]
selbst den Bedingungen \Go{\Here-e-3-20-1}{(1)} genügt und also die Form
\[\varphi(\omega)\,\vartheta(v,\omega)\]
hat, worin $\varphi(\omega)$ in bezug auf $v$ konstant, also eine Funktion von $\omega$
allein ist. Wenn man jetzt
\[e^{-\frac{1}{4\pi i}\int \varphi(\omega)\,d\omega}\ \vartheta(v,\omega)
\Sic{3x486}\]
\NFolio{3}{71}gleich einem neuen $\vartheta$ setzt, so ergibt sich für dieses die partielle
Differentialgleichung
\Weq{e-3-20-4}{4}{\frac{\partial^2 \vartheta(v,\omega)}{\partial v^2} - 4\pi i\,\frac{\partial \vartheta(v,\omega)}{\partial \omega} = 0,}
\emph{und durch \Go{\Here-e-3-20-1}{(1)} und \Go{\Here-e-3-20-4}{(4)} ist jetzt die Funktion $\vartheta$ bis auf
einen von $v$ und $\omega$ unabhängigen, also nur noch von $g_1, g_2$
abhängigen Faktor} definiert.

\WSec{3}{21}{Die Theta-Funktionen verschiedener Charakteristiken. Hauptcharakteristiken.}{Die Theta-Funktionen verschiedener Charakteristiken. Hauptcharakteristiken.}
Wir wollen jetzt, ehe wir an die Bestimmung des noch
übrigen von $v$ und $\omega$ unabhängigen Faktors in den $\vartheta$-Funktionen
gehen, die verschiedenen Charakteristiken aufeinander zurückführen, was nach \Go{\Here-s-3-17}{\S\,17} immer möglich ist. Bezeichnet man mit
$\vartheta(v)$ die zur Charakteristik $(0, 0)$ gehörige $\vartheta$-Funktion, so ist
\[\Phi(v,\omega) = e^{-\pi i g_1 v}\, \vartheta\!\left(v - \frac{g_1\omega - g_2}{2}\right)\]
eine den Bedingungen \Go{\Here-e-3-20-1}{(1) \S\,20} genügende Funktion. Es ist aber
nun mit Rücksicht auf die Differentialgleichung \Go{\Here-e-3-20-4}{(4)}:
\[\frac{\partial^2 \Phi}{\partial v^2} - 4\pi i\,\frac{\partial \Phi}{\partial \omega} = -\pi^2 g_1^2\,\Phi,\]
und wenn wir also
\Weq{e-3-21-1}{1}{\vartheta_{g_1,\, g_2}(v) = e^{\frac{\pi i \omega g_1^2}{4} - \pi i g_1 v + \frac{g_1 g_2 \pi i}{2}}\ \vartheta\!\left(v - \frac{g_1\omega - g_2}{2}\right)}
setzen, \emph{so ist die Differentialgleichung \Go{\Here-e-3-20-4}{(4) \S\,20} durch alle
diese Funktionen befriedigt}. Hierdurch also sind die Funktionen
$\vartheta_{g_1,\, g_2}$ bis auf einen allen gemeinschaftlichen numerischen
Faktor bestimmt.

Aus der Formel \Go{\Here-e-3-21-1}{(1)} läßt sich eine allgemeinere ableiten,
indem man $v$ durch $v - \dfrac{g_1'\omega - g_2'}{2}$ ersetzt. Man erhält so
\Weq{e-3-21-2}{2}{\vartheta_{g_1,\, g_2}\!\left(v - \frac{g_1'\omega - g_2'}{2}\right)
= e^{-\frac{\pi i \omega}{4}g_1'^2 + \pi i g_1' v - \pi i g_1 g_2' - \frac{\pi i}{2}g_1'(g_2+g_2')}\ \vartheta_{g_1+g_1',\, g_2+g_2'}(v).}

\NFolio{3}{72}Aus \Go{\Here-e-3-21-2}{(2)} ergibt sich noch, mit Benutzung von \Go{\Here-e-3-20-1}{(1) \S\,20}, wenn
man $g_1' = 2$, $g_2' = 0$, oder $g_1' = 0$, $g_2' = 2$ setzt:
\Weq{e-3-21-3}{3}{\begin{aligned}
\vartheta_{g_1+2,\,g_2}(v) &= e^{2\pi i g_2}\,\vartheta_{g_1,g_2}(v),\\
\vartheta_{g_1,\,g_2+2}(v) &= e^{\pi i g_1}\,\vartheta_{g_1,g_2}(v),
\end{aligned}}
und durch \Go{\Here-e-3-21-2}{(2)} ist also zugleich die Periodizität der Funktionen
$\vartheta_{g_1,g_2}(v)$ vollständig ausgedrückt. Beispielsweise ergibt sich, wenn
$\mu$ und $\nu$ ganze Zahlen sind:
\Weq{e-3-21-4}{4}{\vartheta_{00}\!\left(v - \frac{(2\nu-1)\,\omega + 2\mu - 1}{2}\right)
= (-1)^{\nu+1}\, i\, e^{\frac{-\pi i \omega}{4}(2\nu-1)^2}\, e^{\pi i (2\nu-1) v}\, \vartheta_{11}(v).
\Sic{3x487}}
\Weq{}{5}{\Tight \vartheta_{11}(v - \nu\omega - \mu) = (-1)^{\mu+\nu}\, e^{-\pi i \omega \nu^2}\, e^{2\pi i \nu v}\, \vartheta_{11}(v).}

Die Formel \Go{\Here-e-3-21-2}{(2)} ist gültig für ganz beliebige, selbst komplexe
Werte von $g_1, g_2$.

Wenn man in den Definitionsformeln der $\vartheta$-Funktionen
[\Go{\Here-e-3-20-1}{\S\,20, (1)}] $v$ durch $-v-1$, und durch $-v-\omega$, ferner $g_1, g_2$ durch
$-g_1, -g_2$ ersetzt, so zeigt sich, daß $\vartheta_{-g_1,-g_2}(-v)$ denselben Bedingungen
genügt, wie $\vartheta_{g_1,g_2}(v)$, und daß sonach
\[\vartheta_{g_1,g_2}(v),\quad \vartheta_{-g_1,-g_2}(-v)\]
bis auf einen konstanten Faktor identisch sind; es ist also insbesondere, wie aus $v = 0$ hervorgeht:
\[\vartheta_{0,0}(v) = \vartheta_{0,0}(-v),\]
und danach ergibt die Formel \Go{\Here-e-3-21-1}{(1)}, wenn man $v, g_1, g_2$ durch
$-v, -g_1, -g_2$ ersetzt:
\Weq{}{6}{\vartheta_{g_1,g_2}(v) = \vartheta_{-g_1,-g_2}(-v).}

Sind die Elemente $g_1, g_2$ ganze Zahlen, so heißt $(g_1, g_2)$
eine \emph{Hauptcharakteristik}. Es gibt deren vier wesentlich
verschiedene, nämlich:
\[(0,0),\quad (0,1),\quad (1,0),\quad (1,1),\]
und demnach auch vier wesentlich verschiedene Haupt-$\vartheta$-Funktionen:
\Weq{e-3-21-7}{7}{\vartheta_{00}(v),\quad \vartheta_{01}(v),\quad \vartheta_{10}(v),\quad \vartheta_{11}(v),}
von denen die erste auch mit $\vartheta(v)$ bezeichnet wird.

\emph{In der Folge werden unter Charakteristiken und
$\vartheta$-Funktionen nur noch Hauptcharakteristiken und
Hauptfunktionen verstanden.}

\NFolio{3}{73}Die Formel \Go{\Here-e-3-21-2}{(2)}, auf dies Funktionensystem angewandt, ergibt
die folgende, häufig benutzte Tabelle:
\Weq{e-3-21-8}{8}{\begin{aligned}
\vartheta_{00}(v) &= \vartheta_{01}\!\left(v+\tfrac{1}{2}\right) = \varepsilon\,\vartheta_{10}\!\left(v+\tfrac{\omega}{2}\right) = \varepsilon\,\vartheta_{11}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{01}(v) &= \vartheta_{00}\!\left(v+\tfrac{1}{2}\right) = -i\varepsilon\,\vartheta_{11}\!\left(v+\tfrac{\omega}{2}\right) = i\varepsilon\,\vartheta_{10}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{10}(v) &= \vartheta_{11}\!\left(v+\tfrac{1}{2}\right) = \varepsilon\,\vartheta_{00}\!\left(v+\tfrac{\omega}{2}\right) = \varepsilon\,\vartheta_{01}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{11}(v) &= -\vartheta_{10}\!\left(v+\tfrac{1}{2}\right) = -i\varepsilon\,\vartheta_{01}\!\left(v+\tfrac{\omega}{2}\right) = -i\varepsilon\,\vartheta_{11}\!\left(v+\tfrac{1+\omega}{2}\right),
\end{aligned}
\Sic{3x488}}
worin zur Abkürzung
\[\varepsilon = e^{\frac{\pi i \omega}{4} + \pi i v}\]
gesetzt ist.

Nach \Go{\Here-e-3-21-3}{(3)}, \Go{\Here-e-3-21-4}{(4)} ist\Sic{3x489}
\Weq{}{9}{\begin{aligned}
\vartheta_{00}(-v) &= \vartheta_{00}(v), & \vartheta_{01}(-v) &= \vartheta_{01}(v),\\
\vartheta_{10}(-v) &= \vartheta_{10}(v), & \vartheta_{11}(-v) &= -\vartheta_{11}(v),
\end{aligned}}
d.\,h. \emph{es sind $\vartheta_{00}(v)$, $\vartheta_{01}(v)$, $\vartheta_{10}(v)$ gerade Funktionen,
$\vartheta_{11}(v)$ ist eine ungerade Funktion.}

Nach \Go{\Here-e-3-17-12}{\S\,17 (12)} verschwinden die vier Funktionen \Go{\Here-e-3-21-7}{(7)}, bzw.
für die folgenden Werte des Arguments
\[\frac{1+\omega}{2},\quad \frac{\omega}{2},\quad \frac{1}{2},\quad 0,\]
also für gewisse halbe Perioden. Von Wichtigkeit sind die Werte,
welche die sämtlichen Funktionen \Go{\Here-e-3-21-7}{(7)} für diese Argumentwerte annehmen, und diese lassen sich mittels der Tabelle \Go{\Here-e-3-21-8}{(8)} auf die drei
\[\vartheta_{00}(0) = \vartheta_{00},\quad \vartheta_{01}(0) = \vartheta_{01},\quad \vartheta_{10}(0) = \vartheta_{10}\]
zurückführen. Man erhält so aus \Go{\Here-e-3-21-8}{(8)} das folgende System von
Formeln:
\Weq{e-3-21-10}{10}{\begin{aligned}
\vartheta_{00} &= \vartheta_{01}\!\left(\tfrac{1}{2}\right) = \varepsilon_0\,\vartheta_{10}\!\left(\tfrac{\omega}{2}\right) = \varepsilon_0\,\vartheta_{11}\!\left(\tfrac{1+\omega}{2}\right),\\
\vartheta_{01} &= \vartheta_{00}\!\left(\tfrac{1}{2}\right) = -i\varepsilon_0\,\vartheta_{11}\!\left(\tfrac{\omega}{2}\right) = i\varepsilon_0\,\vartheta_{10}\!\left(\tfrac{1+\omega}{2}\right),\\
\vartheta_{10} &= \vartheta_{11}\!\left(\tfrac{1}{2}\right) = \varepsilon_0\,\vartheta_{00}\!\left(\tfrac{\omega}{2}\right) = \varepsilon_0\,\vartheta_{01}\!\left(\tfrac{1+\omega}{2}\right),
\end{aligned}}
\NFolio{3}{74}worin
\[\varepsilon_0 = e^{\frac{\pi i \omega}{4}}\]
und
\Weq{e-3-21-11}{11}{\vartheta_{11}(0) = 0,\quad \vartheta_{10}\!\left(\tfrac{1}{2}\right) = 0,\quad \vartheta_{01}\!\left(\tfrac{\omega}{2}\right) = 0,\quad \vartheta_{00}\!\left(\tfrac{1+\omega}{2}\right) = 0.}

Die Quadrate der Funktionen \Go{\Here-e-3-21-7}{(7)}:
\Weq{e-3-21-12}{12}{\vartheta_{00}^2(v),\quad \vartheta_{01}^2(v),\quad \vartheta_{10}^2(v),\quad \vartheta_{11}^2(v)}
sind $\Theta_{00}$-Funktionen zweiter Ordnung, und folglich bestehen
zwischen ihnen zwei lineare Relationen. Nehmen wir diese Relationen
in der Form an:
\[\begin{aligned}
\vartheta_{10}^2(v) &= A\,\vartheta_{01}^2(v) + B\,\vartheta_{11}^2(v),\\
\vartheta_{00}^2(v) &= A'\vartheta_{01}^2(v) + B'\vartheta_{11}^2(v),
\end{aligned}\]
so kann man die Koeffizienten auf Grund der Formeln \Go{\Here-e-3-21-10}{(10)}, \Go{\Here-e-3-21-11}{(11)}
leicht bestimmen, wenn man $v = 0$ und $v = \dfrac{\omega}{2}$ setzt. Man
erhält so
\Weq{e-3-21-13}{13}{\begin{aligned}
\vartheta_{01}^2\,\vartheta_{10}^2(v) &= \vartheta_{10}^2\,\vartheta_{01}^2(v) - \vartheta_{00}^2\,\vartheta_{11}^2(v),\\
\vartheta_{01}^2\,\vartheta_{00}^2(v) &= \vartheta_{00}^2\,\vartheta_{01}^2(v) - \vartheta_{10}^2\,\vartheta_{11}^2(v),
\end{aligned}}
und daraus noch, indem man $v = \tfrac{1}{2}$ setzt:
\Weq{e-3-21-14}{14}{\vartheta_{00}^4 = \vartheta_{01}^4 + \vartheta_{10}^4.}

Durch zwei beliebige von den Quadraten \Go{\Here-e-3-21-12}{(12)} können alle
Funktionen $\Theta_{00}$ der zweiten Ordnung linear dargestellt werden;
aber auch die übrigen $\Theta$-Funktionen zweiter Ordnung lassen sich
aus den Funktionen $\vartheta_{g_1,g_2}$ zusammensetzen, denn man erhält für
jede Charakteristik zwei linear unabhängige Produkte, von denen
das eine eine gerade, das andere eine ungerade Funktion ist,
nämlich:
\Weq{e-3-21-15}{15}{\begin{aligned}
\vartheta_{00}(v)\,\vartheta_{01}(v), &\quad \vartheta_{10}(v)\,\vartheta_{11}(v) & &\text{Charakteristik } (0,1)\\
\vartheta_{00}(v)\,\vartheta_{10}(v), &\quad \vartheta_{01}(v)\,\vartheta_{11}(v) & &\text{\dito}\quad (1,0)\\
\vartheta_{10}(v)\,\vartheta_{01}(v), &\quad \vartheta_{00}(v)\,\vartheta_{11}(v) & &\text{\dito}\quad (1,1)
\end{aligned}}

Nach demselben Prinzip lassen sich nun alle $\Theta$-Funktionen
beliebiger Ordnung und beliebiger Hauptcharakteristik aus den
Funktionen $\vartheta$ bilden. Um dies nachzuweisen, bezeichnen wir mit
$\Theta_0, \Theta_1$ irgend zwei der $\vartheta$-Quadrate \Go{\Here-e-3-21-12}{(12)} und mit $F^{(n)}(\Theta_0,\Theta_1)$ eine
ganze rationale und homogene Funktion $n$ter Ordnung der beiden
Argumente $\Theta_0, \Theta_1$. Man erhält hiernach für die $\Theta$-Funktionen
$m$ter Ordnung $\Theta^{(m)}(v)$ folgende Ausdrücke:
\NFolio{3}{75}$m$ gerade \qquad gerade Funktionen
\[\begin{aligned}
\Theta_{00}^{(m)}(v) &= F^{\left(\frac{m}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{10}(v)\,\vartheta_{01}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)
\end{aligned}\]
\Weq{e-3-21-16}{16}{\Tight \begin{aligned}
&\text{ungerade Funktionen}\\
\Theta_{00}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,\vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-4}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)
\end{aligned}}

$m$ ungerade \qquad gerade Funktionen
\[\begin{aligned}
\Theta_{00}^{(m)}(v) &= \vartheta_{00}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{01}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{10}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,\vartheta_{10}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)
\end{aligned}\]
\Weq{e-3-21-17}{17}{\Tight \begin{aligned}
&\text{ungerade Funktionen}\\
\Theta_{00}^{(m)}(v) &= \vartheta_{01}(v)\,\vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{11}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1).
\end{aligned}}

Daß in dieser Form \emph{alle} $\Theta$-Funktionen darstellbar sind,
ergibt sich auf Grund von \Go{\Here-s-3-20}{\S\,20} aus folgenden drei Erwägungen.

1. Zwischen geraden und ungeraden Funktionen kann keine
lineare Abhängigkeit bestehen, wenn nicht schon zwischen den
geraden Funktionen für sich oder den ungeraden für sich eine
lineare Abhängigkeit \emph{besteht}.

\NFolio{3}{76}2. Da zwei der $\vartheta$-Quadrate \Go{\Here-e-3-21-12}{(12)} nicht in konstantem Verhältnis stehen, so besteht auch keine Gleichung von der Form $F^{(n)}(\Theta_0,\Theta_1) = 0$.

3. Die Gesamtzahl der Konstanten, die nach \Go{\Here-e-3-21-16}{(16)}, \Go{\Here-e-3-21-17}{(17)} in den zu einer und derselben Charakteristik gehörenden geraden und ungeraden Funktionen auftreten, ist genau gleich der Ordnung $m$.

\WSec{3}{22}{Das Additionstheorem.}{Das Additionstheorem.}
Sind $u$, $v$ zwei Veränderliche, so gehören die Produkte
\[\vartheta_{g_1,g_2}(u+v)\,\vartheta_{g'_1,g'_2}(u-v)\]
zu den $\Theta$-Funktionen zweiter Ordnung, mit der Charakteristik
\[(g_1+g'_1,\,g_2+g'_2),\]
und zwar für jede der beiden Variablen $u$, $v$; sie sind also als Funktionen von $v$ linear darstellbar durch die Funktionen \Go{\Here-e-3-21-12}{(12)} und \Go{\Here-e-3-21-15}{(15) in \S\,21}, so daß die Variable $u$ in den Koeffizienten vorkommt. Diese Darstellung ist, wenn die Charakteristik $(0,0)$ ist, auf mehrfache Art möglich, da man zwei beliebige der Funktionen \Go{\Here-e-3-21-12}{(12)} wählen kann, in den anderen Fällen nur auf eine Art. Man erhält so 16 Formeln, von denen aber 6 durch bloße Vertauschung von $v$ mit $-v$ aus den anderen herzuleiten sind, so daß nur 10 wesentlich verschiedene bleiben. Man leitet diese Formeln sehr leicht ab, indem man sie zunächst mit unbestimmten Koeffizienten ansetzt und diese dann dadurch bestimmt, daß man für $v$ solche spezielle Werte setzt, für die je eine der Funktionen $\vartheta(v)$ verschwindet. So ist z.\,B.:
\[\vartheta_{00}(u+v)\,\vartheta_{00}(u-v) = A\,\vartheta_{00}^2(v) + B\,\vartheta_{11}^2(v),\]
und wenn man $v=0$ und $v=\dfrac{1+\omega}{2}$ setzt, so erhält man mit Benutzung der Formeln des \Go{\Here-s-3-21}{\S\,21}:
\[A\,\vartheta_{00}^2 = \vartheta_{00}^2(u), \quad B\,\vartheta_{00}^2 = \vartheta_{11}^2(u),\]
also
\Weq{e-3-22-1}{1}{\vartheta_{00}^2\,\vartheta_{00}(u+v)\,\vartheta_{00}(u-v) = \vartheta_{00}^2(u)\,\vartheta_{00}^2(v) + \vartheta_{11}^2(u)\,\vartheta_{11}^2(v),}
und wenn man hierin $u$ durch
\[u+\frac{1}{2}, \quad u+\frac{\omega}{2}, \quad u+\frac{1+\omega}{2}\]
ersetzt, so bildet man drei weitere Relationen, die man auf demselben Wege wie \Go{\Here-e-3-22-1}{(1)} auch direkt hätte ableiten können:
\Weq{e-3-22-2}{2}{\Folio{3}{77}\vartheta_{01}^2\,\vartheta_{01}(u+v)\,\vartheta_{01}(u-v) = \vartheta_{01}^2(u)\,\vartheta_{01}^2(v) - \vartheta_{11}^2(u)\,\vartheta_{11}^2(v).}
\Weq{e-3-22-3}{3}{\Tight \vartheta_{10}^2\,\vartheta_{10}(u+v)\,\vartheta_{10}(u-v) = \vartheta_{10}^2(u)\,\vartheta_{10}^2(v) - \vartheta_{11}^2(u)\,\vartheta_{11}^2(v).}
\Weq{e-3-22-4}{4}{\Tight \vartheta_{01}^2\,\vartheta_{11}(u+v)\,\vartheta_{11}(u-v) = \vartheta_{11}^2(u)\,\vartheta_{01}^2(v) - \vartheta_{01}^2(u)\,\vartheta_{11}^2(v).}

Diese vier Gleichungen können, wie schon erwähnt, durch Anwendung der Formeln \Go{\Here-e-3-21-13}{(13) des vorigen Paragraphen} in mannigfacher Weise umgeformt werden. Die folgenden sechs Formeln haben nur \emph{eine} Form. Es ist, um wieder mit einem beliebigen Beispiel zu beginnen:
\[\vartheta_{00}(u+v)\,\vartheta_{11}(u-v) = A\,\vartheta_{01}(v)\,\vartheta_{10}(v) + B\,\vartheta_{00}(v)\,\vartheta_{11}(v),\]
und wenn man $v=0$ setzt:
\[A\,\vartheta_{01}\vartheta_{10} = \vartheta_{00}(u)\,\vartheta_{11}(u),\]
daraus erhält man $B$ durch Vertauschung von $u$ mit $v$. So sind die drei folgenden Formeln abgeleitet:
\Weq{e-3-22-5}{5}{\begin{aligned}\vartheta_{01}\vartheta_{10}\,\vartheta_{00}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) - \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v),\end{aligned}}
\Weq{e-3-22-6}{6}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{01}\,\vartheta_{10}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{10}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{01}(v) - \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{10}(v)\vartheta_{11}(v),\end{aligned}}
\Weq{e-3-22-7}{7}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{10}\,\vartheta_{01}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{01}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{10}(v) - \vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{01}(v)\vartheta_{11}(v),\end{aligned}}
die sich unmittelbar verifizieren lassen, indem man erst $u$, dann $v=0$ setzt. Hieraus folgen die drei anderen durch Vermehrung von $u$ um
\[\frac{1}{2}, \quad \frac{\omega}{2}, \quad \frac{1}{2}:
\Sic{3x490}\]
\Weq{e-3-22-8}{8}{\Tight \begin{aligned}\vartheta_{01}\vartheta_{10}\,\vartheta_{01}(u+v)\,\vartheta_{10}(u-v)\\ {}= \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{01}(v)\vartheta_{10}(v) + \vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{11}(v),\end{aligned}}
\Weq{e-3-22-9}{9}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{01}\,\vartheta_{00}(u+v)\,\vartheta_{01}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{00}(v)\vartheta_{01}(v) - \vartheta_{10}(u)\vartheta_{11}(u)\vartheta_{10}(v)\vartheta_{11}(v),\end{aligned}}
\Weq{e-3-22-10}{10}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{10}\,\vartheta_{00}(u+v)\,\vartheta_{10}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{10}(v) + \vartheta_{01}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{11}(v).\end{aligned}}

Es lassen sich diese Formeln, deren Gesamtheit mit dem Namen des Additionstheorems bezeichnet wird, in mannigfacher Weise verallgemeinern, wovon das folgende als Beispiel dienen möge.

Sind $u$, $v$ zwei Variable, so sind die vier Produkte
\[\begin{array}{ll}
\vartheta_{00}(u)\,\vartheta_{00}(u+v), & \vartheta_{01}(u)\,\vartheta_{01}(u+v), \\
\vartheta_{10}(u)\,\vartheta_{10}(u+v), & \vartheta_{11}(u)\,\vartheta_{11}(u+v),
\end{array}\]
\NFolio{3}{78}als Funktionen von $u$ betrachtet, verwandte $T$-Funktionen zweiter Ordnung mit den gleichen Periodizitätsfaktoren, und daher sind je drei von ihnen linear abhängig. Es ist also
\[A\,\vartheta_{00}(u)\,\vartheta_{00}(u+v) + B\,\vartheta_{10}(u)\,\vartheta_{10}(u+v) + C\,\vartheta_{11}(u)\,\vartheta_{11}(u+v) = 0,\]
woraus für $u=0$, $u=\dfrac{1}{2}$:
\[\begin{aligned}
A\,\vartheta_{00}\vartheta_{00}(v) + B\,\vartheta_{10}\vartheta_{10}(v) &= 0\\
A\,\vartheta_{01}\vartheta_{01}(v) + C\,\vartheta_{10}\vartheta_{10}(v) &= 0
\end{aligned}\]
und daraus:
\Weq{}{11}{\begin{aligned}\vartheta_{10}\vartheta_{10}(v)\,\vartheta_{00}(u)\,\vartheta_{00}(u+v) - \vartheta_{00}\vartheta_{00}(v)\,\vartheta_{10}(u)\,\vartheta_{10}(u+v)\\ {}- \vartheta_{01}\vartheta_{01}(v)\,\vartheta_{11}(u)\,\vartheta_{11}(u+v) = 0.\end{aligned}}

Ebenso sind nun auch, wenn $w$ eine dritte Variable ist, die in der Form
\[\vartheta_{g_1,g_2}(u+v)\,\vartheta_{g_1,g_2}(u+w), \quad \vartheta_{g_1,g_2}(u)\,\vartheta_{g_1,g_2}(u+v+w)\]
enthaltenen Produkte, als Funktionen von $u$ betrachtet, verwandte $T$-Funktionen zweiter Ordnung mit den gleichen Periodizitätsfaktoren, so daß zwischen je dreien unter ihnen eine lineare Abhängigkeit besteht. Die Koeffizienten bestimmt man wie oben durch spezielle Werte von $u$. So folgt das Formelsystem:
\Weq{e-3-22-12}{12}{\begin{aligned}\vartheta_{00}\vartheta_{00}(v+w)\,\vartheta_{00}(u+v)\,\vartheta_{00}(u+w)\\ {}= \vartheta_{00}(u)\vartheta_{00}(v)\vartheta_{00}(w)\vartheta_{00}(u+v+w)\\ {}- \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w).\end{aligned}}
\Weq{e-3-22-13}{13}{\Tight \begin{aligned}\vartheta_{01}\vartheta_{01}(v+w)\,\vartheta_{01}(u+v)\,\vartheta_{01}(u+w)\\ {}= \vartheta_{01}(u)\vartheta_{01}(v)\vartheta_{01}(w)\vartheta_{01}(u+v+w)\\ {}+ \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w).\end{aligned}}
\Weq{e-3-22-14}{14}{\Tight \begin{aligned}\vartheta_{10}\vartheta_{10}(v+w)\,\vartheta_{10}(u+v)\,\vartheta_{10}(u+w)\\ {}= \vartheta_{10}(u)\vartheta_{10}(v)\vartheta_{10}(w)\vartheta_{10}(u+v+w)\\ {}+ \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w).\end{aligned}}

Alle diese Formeln können als spezielle Fälle einer allgemeinen Formel aufgefaßt werden, die Jacobi aus den Reihenentwickelungen abgeleitet und zur Begründung der Theorie der elliptischen Funktionen verwandt hat\footnote{Theorie der elliptischen Funktionen, aus den Eigenschaften der Thetareihen abgeleitet. Jacobis gesammelte Werke, Bd.~I, S.~497.}. Diese Formel läßt sich auch folgendermaßen aus dem Begriffe der Thetafunktionen gewinnen.

\NFolio{3}{79}Die vier Funktionen
\Weq{}{15}{\vartheta_{00}(2v), \quad \vartheta_{01}(2v), \quad \vartheta_{10}(2v), \quad \vartheta_{11}(2v),}
sind $\Theta_{00}$-Funktionen vierter Ordnung von $v$, und da sie linear unabhängig sind, so lassen sich \emph{alle} $\Theta_{00}$-Funktionen vierter Ordnung linear durch sie ausdrücken. Eine solche Funktion ist aber auch das Produkt
\Weq{}{16}{\vartheta(v+a_1)\,\vartheta(v+a_2)\,\vartheta(v+a_3)\,\vartheta(v+a_4),}
vorausgesetzt, daß die Größen $a$ der Bedingung
\Weq{e-3-22-17}{17}{a_1+a_2+a_3+a_4 = 0}
genügen. Wir erhalten also, wenn wir mit $A_1$, $A_2$, $A_3$, $A_4$ Konstanten (in bezug auf $v$) bezeichnen:
\[\begin{aligned}
&\vartheta(v+a_1)\,\vartheta(v+a_2)\,\vartheta(v+a_3)\,\vartheta(v+a_4) \\
&{}= A_1\,\vartheta_{00}(2v) + A_2\,\vartheta_{01}(2v) + A_3\,\vartheta_{10}(2v) + A_4\,\vartheta_{11}(2v),
\end{aligned}\]
und daraus erhält man durch Vermehrung von $v$ um $\frac{1}{2}(g_1\omega+g_2)$ vier Formeln:
\[\begin{aligned}
&\vartheta_{g_1,g_2}(v+a_1)\,\vartheta_{g_1,g_2}(v+a_2)\,\vartheta_{g_1,g_2}(v+a_3)\,\vartheta_{g_1,g_2}(v+a_4) \\
&{}= A_1\,\vartheta_{00}(2v) + (-1)^{g_2}A_2\,\vartheta_{01}(2v) + (-1)^{g_1}A_3\,\vartheta_{10}(2v) \\
&\quad{}+ (-1)^{g_1+g_2}A_4\,\vartheta_{11}(2v).
\end{aligned}
\Sic{3x491}\]

Wenn man diese vier Formeln addiert, so folgt:
\Weq{e-3-22-18}{18}{\begin{aligned}4A_1\,\vartheta_{00}(2v)\\ {}= \sum\limits^{g_1,g_2}\vartheta_{g_1,g_2}(v+a_1)\,\vartheta_{g_1,g_2}(v+a_2)\,\vartheta_{g_1,g_2}(v+a_3)\,\vartheta_{g_1,g_2}(v+a_4),\end{aligned}}
wo in der Summe für $g_1$ und $g_2$ alle Kombinationen von 0 und 1 zu setzen sind.

Wir führen jetzt eine etwas andere Bezeichnung ein, indem wir setzen:
\[v+a_1 = v'_1, \quad v+a_2 = v'_2, \quad v+a_3 = v'_3, \quad v+a_4 = v'_4,\]
also wegen \Go{\Here-e-3-22-17}{(17)}
\[4v = v'_1 + v'_2 + v'_3 + v'_4,\]
und definieren jetzt die vier Größen $v_1$, $v_2$, $v_3$, $v_4$ durch die Gleichungen
\Weq{}{19}{\begin{aligned}
v_1 &= \tfrac{1}{2}(v'_1+v'_2+v'_3+v'_4), \\
v_2 &= \tfrac{1}{2}(v'_1+v'_2-v'_3-v'_4), \\
v_3 &= \tfrac{1}{2}(v'_1-v'_2+v'_3-v'_4), \\
v_4 &= \tfrac{1}{2}(v'_1-v'_2-v'_3+v'_4).
\end{aligned}}

\NFolio{3}{80}Hieraus erhält man aber:
\Weq{}{20}{\begin{aligned}
v_1' &= \tfrac{1}{2}(v_1+v_2+v_3+v_4), & a_1 &= \tfrac{1}{2}(\phantom{-}v_2+v_3+v_4),\\
v_2' &= \tfrac{1}{2}(v_1+v_2-v_3-v_4), & a_2 &= \tfrac{1}{2}(\phantom{-}v_2-v_3-v_4),\\
v_3' &= \tfrac{1}{2}(v_1-v_2+v_3-v_4), & a_3 &= \tfrac{1}{2}(-v_2+v_3-v_4),\\
v_4' &= \tfrac{1}{2}(v_1-v_2-v_3+v_4), & a_4 &= \tfrac{1}{2}(-v_2-v_3+v_4),
\end{aligned}}
und danach ergibt die Formel \Go{\Here-e-3-22-18}{(18)}:
\[4\,A_1\,\vartheta_{00}(v_1) = \sum \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4'),\]
worin nun entweder die $v_i$ oder die $v_i'$ als unabhängige Variable angesehen werden können.

Betrachtet man die $v_i$ als unabhängige Variable, so ist in dieser Formel $A_1$ von $v_1$ unabhängig, wohl aber noch von $v_2$, $v_3$, $v_4$ abhängig. Setzen wir daher $4\,A_1 = c\,\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)$, so ergibt sich
\[c\,\vartheta_{00}(v_1)\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)
= \sum \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4'),\]
und darin ist $c$ jedenfalls von $v_1$ unabhängig. Da nun aber die rechte Seite dieser Formel bei beliebigen Vertauschungen von $v_1, v_2, v_3, v_4$ ungeändert bleibt, so ist $c$ von allen $v_i$ unabhängig, und man erhält seinen Wert, wenn man alle $v_i = 0$ setzt:
\[c\,\vartheta_{00}^4 = \vartheta_{00}^4 + \vartheta_{01}^4 + \vartheta_{10}^4,\]
woraus nach \Go{\Here-e-3-21-14}{\S\,21, (14)} $c=2$ folgt.

Wir haben also die Formel:
\[2\,\vartheta_{00}(v_1)\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)
= \sum\limits^{g_1,g_2} \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4').\]

Wenn man darin jede der Variablen $v_1, v_2, v_3, v_4$ um eine halbe Periode $-\tfrac{1}{2}(g_1'\omega_1 - g_2')$\Sic{3x492} vermehrt, so wird $v_1'$ um eine ganze Periode $-(g_1'\omega_1 - g_2')$ vermehrt, während $v_2', v_3', v_4'$ ungeändert bleiben, und demnach erhält man mit Hilfe von \Go{\Here-e-3-21-2}{\S\,21, (2)} und \Go{\Here-e-3-21-3}{(3)} ein System von vier Formeln:
\Weq{e-3-22-21}{21}{\begin{aligned}
&2\,\vartheta_{g_1',g_2'}(v_1)\vartheta_{g_1',g_2'}(v_2)\vartheta_{g_1',g_2'}(v_3)\vartheta_{g_1',g_2'}(v_4)\\
&=\sum\limits^{g_1,g_2} (-1)^{g_1g_2'+g_2g_1'+g_1'g_2'}\,\vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4').
\end{aligned}
\Sic{3x493}}
Dies sind die Jacobischen Formeln.

Setzt man z.\,B.
\[\begin{aligned}
v_1 &= 0, & v_2 &= v+w, & v_3 &= u+v, & v_4 &= u+w,\\
v_1' &= u+v+w, & v_2' &= -u, & v_3' &= -w, & v_4' &= -v,
\end{aligned}\]
\NFolio{3}{81}so ergibt sich aus \Go{\Here-e-3-22-21}{(21)} für $g_1', g_2' = 1,1$:
\[0 = \sum\limits^{g_1,g_2} (-1)^{g_1+g_2}\,\vartheta_{g_1,g_2}(u)\vartheta_{g_1,g_2}(v)\vartheta_{g_1,g_2}(w)\vartheta_{g_1,g_2}(u+v+w),
\Sic{3x495}\]
und hieraus erhält man dann, wenn man in \Go{\Here-e-3-22-21}{(21)} für $g_1', g_2'$ die drei anderen Charakteristiken setzt, die Formeln \Go{\Here-e-3-22-12}{(12)}, \Go{\Here-e-3-22-13}{(13)}, \Go{\Here-e-3-22-14}{(14)}.

\WSec{3}{23}{Die Derivierten der $\vartheta$-Funktionen.}{Die Derivierten der ϑ-Funktionen.}
Wir bezeichnen im folgenden durch $\vartheta'_{g_1,g_2}(v)$, $\vartheta''_{g_1,g_1}(v)$\Sic{3x494}
die nach $v$ genommenen Derivierten der Funktion $\vartheta_{g_1,g_2}(v)$, und mit $\vartheta'_{g_1,g_2}$, $\vartheta''_{g_1,g_2}$ die Werte dieser Funktion für $v=0$\Sic{3x496}. Es verschwinden dann $\vartheta'_{01}$, $\vartheta'_{10}$, $\vartheta'_{00}$, weil $\vartheta_{01}(v)$, $\vartheta_{10}(v)$, $\vartheta_{00}(v)$ \emph{gerade} Funktionen von $v$ sind, und ebenso verschwindet $\vartheta''_{11}$.

Die sechs Funktionen
\[\vartheta_{g_1,g_2}(v)\vartheta'_{g_1',g_2'}(v) - \vartheta_{g_1',g_2'}(v)\vartheta'_{g_1,g_2}(v)\]
sind, wie aus den Fundamentalgleichungen \Go{\Here-e-3-20-1}{\S\,20, (1)} hervorgeht, $\vartheta$-Funktionen zweiter Ordnung mit der Charakteristik
\[(g_1+g_1', g_2+g_2'),\]
und zugleich entweder gerade oder ungerade Funktionen, wonach sie sich nach \Go{\Here-s-3-21}{\S\,21} durch $\vartheta$-Funktionen darstellen lassen. Ein konstanter Faktor wird durch einen speziellen Wert von $v$ ($v=0$) bestimmt. So ist
\Weq{e-3-23-1}{1}{\vartheta_{11}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{11}(v) = A\,\vartheta_{10}(v)\vartheta_{00}(v).}
\Weq{e-3-23-2}{2}{\Tight A = \frac{\vartheta_{11}'\,\vartheta_{01}}{\vartheta_{10}\,\vartheta_{00}}.}

Dieser Ausdruck für $A$ läßt sich aber noch vereinfachen.

Differentiieren wir \Go{\Here-e-3-23-1}{(1)} zweimal nach $v$ und setzen dann $v=0$, so folgt
\[\vartheta_{11}'''\vartheta_{01} - \vartheta_{01}''\vartheta_{11}' = A(\vartheta_{10}''\vartheta_{00} + \vartheta_{10}\vartheta_{00}''),\]
und wenn man für $A$ den Wert \Go{\Here-e-3-23-2}{(2)} einführt:
\Weq{e-3-23-3}{3}{\frac{\vartheta_{11}'''}{\vartheta_{11}'} = \frac{\vartheta_{01}''}{\vartheta_{01}} + \frac{\vartheta_{10}''}{\vartheta_{10}} + \frac{\vartheta_{00}''}{\vartheta_{00}}.}

Nun genügen aber [nach \Go{\Here-e-3-20-4}{\S\,20, (4)}] die vier Funktionen $\vartheta_{11}'$, $\vartheta_{01}$, $\vartheta_{10}$, $\vartheta_{00}$ der Differentialgleichung
\Weq{e-3-23-4}{4}{\vartheta'' = 4\pi i\,\frac{\partial \vartheta}{\partial \omega},}
und danach läßt sich \Go{\Here-e-3-23-3}{(3)} so schreiben:
\[\frac{d\log \vartheta_{11}'}{d\omega} = \frac{d\log \vartheta_{00}\vartheta_{10}\vartheta_{01}}{d\omega},\]
\NFolio{3}{82}oder durch Integration:
\[\vartheta_{11}' = c\,\vartheta_{00}\vartheta_{10}\vartheta_{01},\]
worin $c$ von $\omega$ unabhängig ist. Durch \Go{\Here-s-3-20}{\S\,20}, 21 waren die $\vartheta$-Funktionen bestimmt bis auf einen von $v$, $\omega$ unabhängigen, allen gemeinschaftlichen Faktor. \emph{Über diesen Faktor soll nun so verfügt werden, daß die Konstante $c$ den Wert $\pi$ erhält,} also die Formel besteht:
\Weq{e-3-23-5}{5}{\vartheta_{11}' = \pi\,\vartheta_{00}\vartheta_{10}\vartheta_{01},}
\emph{und dadurch sind jetzt die $\vartheta$-Funktionen bis auf das gemeinschaftliche Vorzeichen $\pm$ vollständig definiert.} Durch Anwendung von \Go{\Here-e-3-23-5}{(5)} läßt sich der Formel \Go{\Here-e-3-23-1}{(1)} die Gestalt geben:
\Weq{e-3-23-6}{6}{\vartheta_{11}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{01}^2\,\vartheta_{10}(v)\vartheta_{00}(v),}
und ebenso erhält man mit Benutzung von \Go{\Here-e-3-21-8}{\S\,21, (8)}:
\Weq{}{7}{\vartheta_{11}'(v)\vartheta_{00}(v) - \vartheta_{00}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{00}^2\,\vartheta_{10}(v)\vartheta_{01}(v),}
\Weq{}{8}{\Tight \vartheta_{11}'(v)\vartheta_{10}(v) - \vartheta_{10}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{10}^2\,\vartheta_{01}(v)\vartheta_{00}(v),}
\Weq{e-3-23-9}{9}{\Tight \vartheta_{10}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{10}(v) = -\pi\,\vartheta_{00}^2\,\vartheta_{00}(v)\vartheta_{11}(v),}
\Weq{e-3-23-10}{10}{\Tight \vartheta_{00}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{00}(v) = -\pi\,\vartheta_{10}^2\,\vartheta_{10}(v)\vartheta_{11}(v),}
\Weq{e-3-23-11}{11}{\Tight \vartheta_{00}'(v)\vartheta_{10}(v) - \vartheta_{10}'(v)\vartheta_{00}(v) = \pi\,\vartheta_{01}^2\,\vartheta_{01}(v)\vartheta_{11}(v).}

Differentiieren wir die Gleichungen \Go{\Here-e-3-23-9}{(9)}, \Go{\Here-e-3-23-10}{(10)}, \Go{\Here-e-3-23-11}{(11)} nach $v$ und setzen $v=0$, so erhalten wir mittels \Go{\Here-e-3-23-4}{(4)} und \Go{\Here-e-3-23-5}{(5)} die Relationen
\Weq{}{12}{4\,\frac{d}{d\omega}\log\frac{\vartheta_{10}}{\vartheta_{01}} = i\pi\,\vartheta_{00}^4,}
\Weq{}{13}{\Tight 4\,\frac{d}{d\omega}\log\frac{\vartheta_{00}}{\vartheta_{01}} = i\pi\,\vartheta_{10}^4,}
\Weq{e-3-23-14}{14}{\Tight 4\,\frac{d}{d\omega}\log\frac{\vartheta_{10}}{\vartheta_{00}} = i\pi\,\vartheta_{01}^4.}

Wenn man die Fundamentformeln\Sic{3x497}
für die $\vartheta$-Funktionen zweimal logarithmisch differentiiert, so erkennt man, daß die Funktionen
\[\vartheta^2(v)\,\frac{d^2\log\vartheta(v)}{dv^2} = \vartheta''(v)\vartheta(v) - \vartheta'(v)\vartheta'(v)\]
$\Theta$-Funktionen zweiter Ordnung mit der Charakteristik $(0,0)$ sind, und man kann sie daher durch die Funktionen $\vartheta^2(v)$ linear ausdrücken. Auf diese Weise ergibt sich
\Weq{e-3-23-15}{15}{\Folio{3}{83}\vartheta_{00}^2\,\vartheta_{00}^2(v)\,\frac{d^2\log\vartheta_{00}(v)}{dv^2} = \vartheta_{00}\vartheta_{00}''\vartheta_{00}^2(v) + \vartheta_{11}'^2\vartheta_{11}^2(v),}
\Weq{e-3-23-16}{16}{\Tight \vartheta_{01}^2\,\vartheta_{01}^2(v)\,\frac{d^2\log\vartheta_{01}(v)}{dv^2} = \vartheta_{01}\vartheta_{01}''\vartheta_{01}^2(v) - \vartheta_{11}'^2\vartheta_{11}^2(v),}
\Weq{e-3-23-17}{17}{\Tight \vartheta_{10}^2\,\vartheta_{10}^2(v)\,\frac{d^2\log\vartheta_{10}(v)}{dv^2} = \vartheta_{10}\vartheta_{10}''\vartheta_{10}^2(v) - \vartheta_{11}'^2\vartheta_{11}^2(v),}
\Weq{e-3-23-18}{18}{\Tight \vartheta_{00}^2\,\vartheta_{11}^2(v)\,\frac{d^2\log\vartheta_{11}(v)}{dv^2} = \vartheta_{00}\vartheta_{00}''\vartheta_{11}^2(v) - \vartheta_{11}'^2\vartheta_{00}^2(v).}

Hieraus lassen sich noch weitere Relationen herleiten durch fortgesetzte Differentiation. Wir führen noch eine dieser Formeln an, die sich ergibt, wenn man \Go{\Here-e-3-23-15}{(15)} noch zweimal nach $v$ differentiiert und dann $v=0$ setzt. Drückt man die Differentiationen nach $v$ durch solche nach $\omega$ aus mittels der partiellen Differentialgleichung \Go{\Here-e-3-23-4}{(4)}, so folgt:
\[\frac{d^2\log\vartheta_{00}}{d\omega^2} - 2\left(\frac{d\log\vartheta_{00}}{d\omega}\right)^2 = -\frac{\pi^2}{8}\,\vartheta_{10}^4\vartheta_{01}^4,\]
oder
\Weq{e-3-23-19}{19}{\frac{d}{d\omega}\left(\frac{1}{\vartheta_{00}^4}\,\frac{d\vartheta_{00}^2}{d\omega}\right) = -\frac{\pi^2}{4}\,\frac{\vartheta_{10}^4\vartheta_{01}^4}{\vartheta_{00}^2}.}

\WSec{3}{24}{Darstellung der $\vartheta$-Funktionen durch unendliche Produkte.}{Darstellung der ϑ-Funktionen durch unendliche Produkte.}
Die Theorie der $\vartheta$-Funktionen ist nun so weit gefördert, daß sich ihre Darstellung sehr leicht ergibt. Damit wird dann die Existenz dieser Funktionen nachgewiesen und die bisherigen Betrachtungen erhalten erst ihren sicheren Boden. Zwei Wege zu diesem Ziele stehen uns offen. Der erste geht aus von den uns schon bekannten Nullpunkten der $\vartheta$-Funktionen und setzt daraus unendliche Produkte zusammen.

Die Funktion $\vartheta_{00}(v)$ verschwindet nach \Go{\Here-s-3-21}{\S\,21}, wenn
\[2v = (2\nu-1)\omega + (2\mu-1)\]
ist, worin $\nu, \mu$ ganze Zahlen sind, oder wenn
\[e^{\pm 2\pi i v} = -e^{\pi i \omega(2\nu-1)},\]
worin wir nun $\nu$ auf \emph{positive} Zahlen beschränken können. Setzen wir also zur Abkürzung
\[e^{\pi i \omega} = q,\]
\NFolio{3}{84}so ist $q$ eine Größe, deren absoluter Wert ein echter Bruch ist. Das \emph{konvergente}
unendliche Produkt
\[P(v) = \prod\limits_{1,\,\infty}^{\nu} (1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v})\]
verschwindet also in \emph{allen und nur} in den Punkten, in denen $\vartheta_{00}(v)$
verschwindet, und es ist überdies
\[\begin{gathered}
P(v+1) = P(v)\\
P(v+\omega) = \frac{1+q^{-1}e^{-2\pi i v}}{1+qe^{2\pi i v}}P(v) = q^{-1}e^{-2\pi i v}P(v).
\end{gathered}\]

Dies ist aber nach \Go{\Here-e-3-20-1}{\S\,20, (1)} die Periodeneigenschaft der Funktion $\vartheta_{00}(v)$, und
wir haben daher:
\Weq{e-3-24-1}{1}{\vartheta_{00}(v) = Q\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v}),}
worin $Q$ ein von $v$ unabhängiger Faktor ist. Nach den Formeln \Go{\Here-e-3-21-8}{(8) des \S\,21} erhält man
hieraus, indem man $v$ durch
\[v + \frac{1}{2}, \qquad v + \frac{\omega}{2}, \qquad v + \frac{1+\omega}{2}\]
ersetzt:
\Weq{e-3-24-2}{2}{\vartheta_{01}(v) = Q\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu-1}e^{2\pi i v})(1 - q^{2\nu-1}e^{-2\pi i v}),}
\Weq{e-3-24-3}{3}{\Tight \vartheta_{10}(v) = Qq^{\frac{1}{4}}(e^{\pi i v} + e^{-\pi i v})\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu}e^{2\pi i v})(1 + q^{2\nu}e^{-2\pi i v}),}
\Weq{e-3-24-4}{4}{\Tight \vartheta_{11}(v) = -iQq^{\frac{1}{4}}(e^{\pi i v} - e^{-\pi i v})\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu}e^{2\pi i v})(1 - q^{2\nu}e^{-2\pi i v}).}

Setzt man in diesen Formeln $v = 0$, in der letzten nach einmaliger Differentiation, so
folgt
\Weq{e-3-24-5}{5}{\begin{gathered}
\vartheta_{00} = Q\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu-1})^2,\\
\vartheta_{01} = Q\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu-1})^2,\\
\vartheta_{10} = 2Qq^{\frac{1}{4}}\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu})^2,\\
\vartheta_{11}' = 2\pi Qq^{\frac{1}{4}}\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})^2.
\end{gathered}}

Hiernach läßt sich mittels \Go{\Here-e-3-23-5}{(5), \S\,23}:
\[\vartheta_{11}' = \pi\vartheta_{00}\vartheta_{01}\vartheta_{10}\]
\NFolio{3}{85}der Faktor $Q$ bestimmen. Man erhält zunächst
\[1 = Q^2\prod\limits^{\nu}\frac{(1-q^{2\nu-1})^2(1+q^{2\nu-1})^2(1+q^{2\nu})^2}{(1-q^{2\nu})^2},\]
oder, indem man über das noch unbestimmte Vorzeichen von $Q$ und damit über die
\emph{Vorzeichen der $\vartheta$-Funktionen} verfügt:
\[Q = \prod\limits_{1,\,\infty}^{\nu}\frac{(1-q^{2\nu})}{(1+q^{2\nu})(1+q^{2\nu-1})(1-q^{2\nu-1})}.\]

Im Nenner kann man für $\prod(1+q^{2\nu})(1+q^{2\nu-1})$ setzen $\prod(1+q^{\nu})$, und
der Zähler $\prod(1-q^{2\nu})$ läßt sich zerlegen in
\[\prod(1-q^{\nu})(1+q^{\nu}) = \prod(1-q^{2\nu})(1-q^{2\nu-1})(1+q^{\nu}).\]
Dadurch ergibt sich endlich
\Weq{e-3-24-6}{6}{Q = \prod\limits^{\nu}(1 - q^{2\nu}).}

Die Ausdrücke \Go{\Here-e-3-24-1}{(1)}, \Go{\Here-e-3-24-2}{(2)}, \Go{\Here-e-3-24-3}{(3)}, \Go{\Here-e-3-24-4}{(4)} lassen sich in reeller Form darstellen, wenn man die
Multiplikation der konjugiert imaginären Faktoren ausführt. Man erhält so:
\Weq{e-3-24-7}{7}{\begin{gathered}
\vartheta_{00}(v) = \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + 2q^{2\nu-1}\cos 2\pi v + q^{4\nu-2}),\\
\vartheta_{01}(v) = \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 - 2q^{2\nu-1}\cos 2\pi v + q^{4\nu-1}),\\
\vartheta_{10}(v) = 2q^{\frac{1}{4}}\cos\pi v\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + 2q^{2\nu}\cos 2\pi v + q^{4\nu}),\\
\vartheta_{11}(v) = 2q^{\frac{1}{4}}\sin\pi v\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 - 2q^{2\nu}\cos 2\pi v + q^{4\nu}).
\end{gathered}\Sic{3x498}}

Führen wir den Ausdruck \Go{\Here-e-3-24-6}{(6)} in die letzte Gleichung \Go{\Here-e-3-24-5}{(5)} ein, so ergibt sich
\[\vartheta_{11}' = 2\pi q^{\frac{1}{4}}\prod(1 - q^{2\nu})^3,\]
und wenn wir also
\Weq{e-3-24-8}{8}{\eta(\omega) = q^{\frac{1}{12}}\prod(1 - q^{2\nu})}
setzen, so wird
\Weq{e-3-24-9}{9}{\vartheta_{11}' = 2\pi\eta(\omega)^3.}

Indem wir $Q$ mit Hilfe der Relation
\[Q = q^{-\frac{1}{12}}\eta(\omega)\]
aus \Go{\Here-e-3-24-5}{(5)} eliminieren, setzen wir
\Weq{e-3-24-10}{10}{\begin{gathered}
\vartheta_{00} = \eta(\omega)f(\omega)^2,\\
\vartheta_{01} = \eta(\omega)f_1(\omega)^2,\\
\vartheta_{10} = \eta(\omega)f_2(\omega)^2,
\end{gathered}}
\NFolio{3}{86}worin die Funktionen $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$
folgendermaßen definiert sind:
\Weq{e-3-24-11}{11}{\begin{aligned}
f(\omega) &= q^{-\frac{1}{24}}\prod\limits_{1,\,\infty}^{\nu}(1+q^{2\nu-1}),\\
f_1(\omega) &= q^{-\frac{1}{24}}\prod\limits_{1,\,\infty}^{\nu}(1-q^{2\nu-1}),\\
f_2(\omega) &= \sqrt{2}\,q^{\frac{1}{12}}\prod\limits_{1,\,\infty}^{\nu}(1+q^{2\nu}).
\end{aligned}}

Die Funktionen $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$,
$f_2(\omega)$ werden in unseren späteren Betrachtungen eine
wichtige Rolle spielen. Aus \Go{\Here-e-3-21-14}{\S\,21, (14)} ergibt sich nach \Go{\Here-e-3-24-10}{(10)}
die Relation
\Weq{}{12}{f(\omega)^8 = f_1(\omega)^8 + f_2(\omega)^8,}
und aus \Go{\Here-e-3-23-5}{\S\,23 (5)} nach \Go{\Here-e-3-24-9}{(9)}
\Weq{}{13}{f(\omega)f_1(\omega)f_2(\omega) = \sqrt{2}.}

Die letzte Formel ergibt sich auch aus \Go{\Here-e-3-24-11}{(11)} mit Benutzung der
identischen Relation:
\[\prod (1+q^\nu)(1-q^{2\nu-1}) = \prod \frac{(1+q^\nu)(1-q^\nu)}{1-q^{2\nu}} = 1.\]

\WSec{3}{25}{Darstellung der $\vartheta$-Funktionen durch unendliche Reihen.}{Darstellung der ϑ-Funktionen durch unendliche Reihen.}
Der zweite Weg, um zur Darstellung der $\vartheta$-Funktionen zu
gelangen, besteht darin, daß man eine den Fundamentalgleichungen
genügende konvergente unendliche Reihe zu bilden sucht.

Bemerken wir zunächst, daß wegen der Bedingung
\[\vartheta_{00}(v+1) = \vartheta_{00}(v)\]
die Funktion $\vartheta_{00}(v)$ als eindeutige Funktion von
$e^{2\pi i v}$ angesehen werden kann, und setzen demgemäß
\[\vartheta_{00}(v) = \sum\limits_{-\infty,\,\infty}^{\nu} A_\nu e^{2\pi i v \nu},\]
so ergibt die Differentialgleichung \Go{\Here-e-3-20-4}{\S\,20, (4)}:
\[\frac{\partial^2 \vartheta}{\partial v^2} - 4\pi i \frac{\partial \vartheta}{\partial \omega} = 0\]
für $A_\nu$ die Bedingung
\[\frac{dA_\nu}{d\omega} = \pi i \nu^2 A_\nu, \qquad A_\nu = c_\nu e^{\pi i \omega \nu^2} = c_\nu q^{\nu^2},\]
worin $c_\nu$ in bezug auf $\omega$ konstant ist. Es wird also
\[\vartheta_{00}(v) = \sum c_\nu q^{\nu^2} c^{2\pi i v \nu}, \Sic{3x499}\]
\NFolio{3}{87}und daraus:
\[\begin{aligned}
\vartheta_{00}(v+\omega) &= \sum c_\nu q^{\nu^2+2\nu} e^{2\pi i v \nu}\\
&=q^{-1}e^{-2\pi i v}\sum c_\nu q^{(\nu+1)^2}e^{2\pi i v(\nu+1)}.
\end{aligned}\]

Da $\nu$ von $-\infty$ bis $+\infty$ geht, so ist es gestattet, in dieser Formel $\nu - 1$
an Stelle von $\nu$ zu setzen, und wenn man dies tut, so ergibt sich
\[\vartheta_{00}(v+\omega) = q^{-1}e^{-2\pi i v}\sum c_{\nu-1} q^{\nu^2}e^{2\pi i v \nu}.\]

Nach der zweiten der Fundamentalgleichungen [\Go{\Here-e-3-20-1}{\S\,20, (1)}] müssen also die beiden Reihen
\[\sum c_\nu q^{\nu^2}e^{2\pi i v \nu} \quad \text{und} \quad \sum c_{\nu-1} q^{\nu^2}e^{2\pi i v \nu}\]
miteinander übereinstimmen, d.\,h. es muß
\[c_{\nu-1} = c_\nu\]
sein. Die $c_\nu$ sind also alle einander gleich; daß sie den Wert 1 haben, ergibt die
Vergleichung der beiden Entwickelungen
\[\sum\limits_{-\infty,\,\infty}^{\nu} q^{\nu^2}e^{2\pi i v \nu}, \qquad \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v})\]
für den Wert $q = 0$.

Der hiermit für $\vartheta_{00}(v)$ gefundenen Entwickelung kann man auch die beiden
Formeln geben:
\Weq{}{1}{\begin{aligned}
\vartheta_{00}(v) &= \sum q^{\nu^2} e^{2\nu \pi i v}\\
&= 1 + 2q\cos 2\pi v + 2q^4\cos 4\pi v + 2q^9\cos 6\pi v + \cdots,
\end{aligned}}
und daraus erhält man nach \Go{\Here-e-3-21-8}{\S\,21, (8)} durch Vermehrung von $v$ um $\frac{1}{2}$,
$\frac{\omega}{2}$, $\frac{1+\omega}{2}$ die Entwickelungen für die drei übrigen
$\vartheta$-Funktionen:
\Weq{}{2}{\begin{aligned}
\vartheta_{01}(v) &= \sum(-1)^\nu q^{\nu^2} e^{2\nu \pi i v}\\
&= 1 - 2q\cos 2\pi v + 2q^4\cos 4\pi v - 2q^9\cos 6\pi v + \cdots
\end{aligned}}
\Weq{}{3}{\Tight \begin{aligned}
\vartheta_{10}(v) &= \sum q^{\frac{(2\nu+1)^2}{4}} e^{(2\nu+1)\pi i v}\\
&= 2q^{\frac{1}{4}}\cos\pi v + 2q^{\frac{9}{4}}\cos 3\pi v + 2q^{\frac{25}{4}}\cos 5\pi v + \cdots
\end{aligned}}
\Weq{e-3-25-4}{4}{\Tight \begin{aligned}
\vartheta_{11}(v) &= -i\sum(-1)^\nu q^{\frac{(2\nu+1)^2}{4}} e^{(2\nu+1)\pi i v}\\
&= 2q^{\frac{1}{4}}\sin\pi v - 2q^{\frac{9}{4}}\sin 3\pi v + 2q^{\frac{25}{4}}\sin 5\pi v + \cdots
\end{aligned}}

Wir ziehen für spätere Anwendungen aus diesen Entwickelungen die Schlüsse:

\NFolio{3}{88}Wenn der imaginäre Teil von $\omega$ ins Unendliche wächst, so
daß der absolute Wert von $q$ verschwindet, so wird
\[\vartheta_{00}(v) = 1, \quad \vartheta_{01}(v) = 1, \quad q^{-\frac{1}{4}}\vartheta_{10}(v) = 2\cos\pi v,\]
\[\Tight q^{-\frac{1}{4}}\vartheta_{11}(v) = 2\sin\pi v.\]

Nehmen wir $\omega$ rein imaginär, also $q$ reell, positiv und echt
gebrochen an, so sind für ein reelles $v$:

1. $\vartheta_{00}(v)$, $\vartheta_{01}(v)$, $\vartheta_{10}(v)$, $\vartheta_{11}(v)$ reell, und wenn $v$ zwischen 0
und $\frac{1}{2}$ liegt, positiv [nach \Go{\Here-e-3-24-7}{\S\,24 (7)}], folglich auch $\vartheta_{00}$, $\vartheta_{01}$, $\vartheta_{10}$, $\vartheta'_{11}$
positiv;

2. $\vartheta_{00}(iv)$, $\vartheta_{01}(iv)$, $\vartheta_{10}(iv)$, $-i\vartheta_{11}(iv)$ reell, und solange $v$
zwischen 0 und $\dfrac{-i\omega}{2}$ liegt, positiv; ferner mit Zuziehung der
Formeln \Go{\Here-e-3-21-8}{\S\,21, (8)}

3. $\vartheta_{00}(\frac{1}{2}+iv)$, $\vartheta_{01}(\frac{1}{2}+iv)$, $i\vartheta_{10}(\frac{1}{2}+iv)$, $\vartheta_{11}(\frac{1}{2}+iv)$
reell, und solange $v$ zwischen 0 und $\dfrac{-i\omega}{2}$ liegt, positiv;
\[4. \quad q^{\frac{1}{4}}e^{\pi iv}\vartheta_{00}\left(\frac{\omega}{2}+v\right), \quad -iq^{\frac{1}{4}}e^{\pi iv}\vartheta_{01}\left(\frac{\omega}{2}+v\right),\]
\[\Tight q^{\frac{1}{4}}e^{\pi iv}\vartheta_{10}\left(\frac{\omega}{2}+v\right), \quad -iq^{\frac{1}{4}}e^{\pi iv}\vartheta_{11}\left(\frac{\omega}{2}+v\right)\]
reell, und solange $v$ zwischen 0 und $\frac{1}{2}$ liegt, positiv.

\WSec{3}{26}{Entwickelung von $\vartheta$-Quotienten.}{Entwickelung von ϑ-Quotienten.}
Bedeutet $v$ eine Variable und $a$ eine beliebige Konstante, so
sind die Quotienten
\[\frac{\vartheta_{g_1,g_2}(v+a)}{\vartheta_{g'_1,g'_2}(v)}\]
doppeltperiodische Funktionen zweiter Art und erster Ordnung
mit den Periodizitätsfaktoren $(-1)^{g_1+g'_1}$, $(-1)^{g_2+g'_2}e^{-2\pi ia}$, und
wenn man einen Exponentialfaktor $e^{\lambda v}$ hinzufügt, so kann man $\lambda$
und $a$ so bestimmen, daß die Periodizitätsfaktoren beliebig gegebene Größen werden. Indem man die Hauptcharakteristiken
$(g_1,g_2), (g'_1,g'_2)$ auf alle mögliche Arten wählt, erhält man 16 solcher
Funktionen. Wir gehen aus von einer unter ihnen, für die wir
unter Hinzufügung eines konstanten Faktors
\Weq{}{1}{F = \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{2i\pi\vartheta_{11}(v)\vartheta_{11}(a)}}
\NFolio{3}{89}wählen. Dies ist eine eindeutige Funktion $F(z)$ der Variablen
\[z = e^{2\pi iv},\]
und wenn wie früher $q = e^{\pi i\omega}$ ist, so hat sie die Periodeneigenschaft:
\Weq{e-3-26-2}{2}{F(q^2z) = e^{-2\pi ia}F(z),}
woraus für jedes ganzzahlige $\nu$ folgt:
\[F(q^{2\nu}z) = e^{-2\pi ia\nu}F(z).\]

Die Funktion $F(z)$ wird für ein endliches $z$ nur dann unendlich,
wenn einer der Faktoren $q^{2\nu}z - 1$ verschwindet, und es
ist insbesondere
\Weq{e-3-26-3}{3}{(z-1)F(z) = 1 \quad (\text{für } z = 1).}

Nach \Go{\Here-e-3-26-2}{(2)} ist aber
\[(q^{2\nu}z - 1)F(q^{2\nu}z) = e^{-2\pi ia\nu}F(z)(q^{2\nu}z - 1)\]
und folglich ist nach \Go{\Here-e-3-26-3}{(3)}
\Weq{e-3-26-4}{4}{F(z)(q^{2\nu}z - 1) = e^{2\pi ia\nu} \quad (\text{für } z = q^{-2\nu}).}

Setzen wir unter der gleich noch näher zu prüfenden Voraussetzung
der Konvergenz
\Weq{}{5}{S(z) = \sum\limits_{-\infty,\,\infty}^{\nu} \frac{e^{2\pi ia\nu}}{q^{2\nu}z - 1},}
so ergibt sich, indem wir $z$ durch $q^2z$ und $\nu$ durch $\nu - 1$ ersetzen:
\Weq{e-3-26-6}{6}{S(q^2z) = e^{-2\pi ia}S(z),}
und die Differenz $F(z) - S(z)$ wäre also, als Funktion von $v$
betrachtet, nach \Go{\Here-e-3-26-3}{(3)} und \Go{\Here-e-3-26-4}{(4)} eine ganze doppeltperiodische Funktion
zweiter Art. Eine solche muß aber nach \Go{\Here-s-3-16}{\S\,16}, 6. eine Exponentialfunktion
sein, und es ist also
\[F(z) = S(z) + Ce^{-2\pi imv},\]
worin $m$ eine ganze Zahl und $C$ eine Konstante ist. Aus \Go{\Here-e-3-26-2}{(2)} und
\Go{\Here-e-3-26-6}{(6)} aber ergibt sich, wenn nicht $C = 0$ ist:
\[e^{-2\pi im\omega} = e^{-2\pi ia};\]
also $a = m\omega + n$, worin $m, n$ ganze Zahlen sind. Ist aber $a$
eine Periode, so reduziert sich $F(z)$ auf eine Konstante oder eine
Exponentialfunktion. Anderenfalls muß $C = 0$ sein, und es folgt
die Entwickelung:
\Weq{e-3-26-7}{7}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{2i\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \sum\limits_{-\infty,\,+\infty}^{\nu} \frac{e^{2\pi i\nu a}}{q^{2\nu}e^{2\pi iv} - 1}.}

\NFolio{3}{90}Wir haben die Konvergenz dieser Reihe für alle Werte von $v$
vorausgesetzt; um diese zu beurteilen, bemerken wir, daß das allgemeine
Glied dieser Reihe
\[\begin{array}{lccl}
\text{für} & \nu = +\infty & \text{gleich} & -e^{2\pi i\nu a}\\
\text{\dito} & \nu = -\infty & \text{\dito} & e^{-2\pi iv}e^{-2\pi i\nu(\omega-a)}
\end{array}\]
wird. Es wird also Konvergenz stattfinden, wenn der imaginäre
Teil von $a$ und von $\omega - a$ positiv ist. Setzen wir daher
$\omega = \omega' + i\omega''$, $a = a' + ia''$, so ist die Bedingung der Konvergenz
\Weq{}{8}{0 < a'' < \omega''.}

Wenn man in \Go{\Here-e-3-26-7}{(7)} $a$ durch $a + \frac{1}{2}$ ersetzt, so ergibt sich die
Entwickelung für eine zweite der 16 Funktionen:
\Weq{e-3-26-9}{9}{\frac{\vartheta'_{11}\vartheta_{10}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{10}(a)} = \sum\limits^{\nu} \frac{(-1)^\nu e^{2\pi ia\nu}}{q^{2\nu}e^{2\pi iv} - 1},}
und wenn man in \Go{\Here-e-3-26-7}{(7)} und \Go{\Here-e-3-26-9}{(9)} $a$ in $a + \frac{1}{2}\omega$ verwandelt:
\Weq{}{10}{\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{01}(a)} = \sum\limits^{\nu} \frac{e^{2\pi ia\nu}q^\nu e^{\pi iv}}{q^{2\nu}e^{2\pi iv} - 1},}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{00}(a)} = \sum\limits^{\nu} \frac{(-1)^\nu e^{2\pi ia\nu}q^\nu e^{\pi iv}}{q^{2\nu}e^{2\pi iv} - 1},}
wobei jedoch zu bemerken ist, daß in den letzten beiden Formeln
die Konvergenzbedingung geändert ist, nämlich:
\[-\frac{\omega''}{2} < a'' < \frac{\omega''}{2}.\]

Aus den vier Formeln ergeben sich die übrigen zwölf, wenn
wir $v$ durch $v + \frac{1}{2}$, $v + \frac{1}{2}\omega$, $v + \frac{1}{2}(1+\omega)$ ersetzen, wobei die
Konvergenzbereiche nicht weiter geändert werden. Auf diese Weise
sind die Formeln der \Go{\Here-u-3-tabI}{Tabelle I} am Schlusse des Bandes abgeleitet.

Die so gewonnenen Reihen konvergieren für reelle Werte
von $a$ nicht alle, z.\,B. tut es nicht die Reihe \Go{\Here-e-3-26-7}{(7)}, worin der nach
der Seite der positiven $\nu$ verlaufende Teil
\Weq{e-3-26-12}{12}{\sum\limits_{1,\,\infty}^{\nu} \frac{e^{2\pi i\nu a}}{q^{2\nu}e^{2\pi iv} - 1}}
aufhört zu konvergieren, wenn der imaginäre Teil von $a$ gleich
Null wird, während der andere Teil auch da noch konvergent
\NFolio{3}{91}bleibt. Man erhält aber aus \Go{\Here-e-3-26-12}{(12)} einen Ausdruck, der auch für
ein reelles $a$ noch konvergiert, wenn man die Summe
\Weq{}{13}{\sum\limits_{1,\,\infty}^{\nu} e^{2\pi i\nu a} = -\frac{e^{2\pi ia}}{e^{2\pi ia} - 1}}
hinzufügt. Dadurch geht er nämlich über in
\[\sum\limits_{1,\,\infty}^{\nu} \frac{e^{2\pi i\nu a}q^{2\nu}e^{2\pi iv}}{q^{2\nu}e^{2\pi iv} - 1},\]
und diese Reihe bleibt konvergent, solange der imaginäre Teil $a''$
von $a$ zwischen $-\omega''$ und $+\omega''$ liegt.

Demnach ergibt sich aus \Go{\Here-e-3-26-7}{(7)}, wenn wir das dem Werte $\nu = 0$
entsprechende Glied absondern und die negativen $\nu$ durch $-\nu$
ersetzen:
\[\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \frac{2i}{e^{2\pi iv} - 1} + \frac{2ie^{2\pi ia}}{e^{2\pi ia} - 1}\]
\[\Tight + 2i\sum\limits_{1,\,\infty}^{\nu} \frac{e^{-2\pi i\nu a}}{q^{-2\nu}e^{2\pi iv} - 1} + 2i\sum\limits_{1,\,\infty}^{\nu} \frac{q^{2\nu}e^{2\pi i\nu a}e^{2\pi iv}}{q^{2\nu}e^{2\pi iv} - 1}.\]

Es ist aber
\[\frac{2i}{e^{2\pi iv} - 1} = \frac{e^{-\pi iv}}{\sin\pi v} = \cotg \pi v - i,\]
\[\Tight \frac{2ie^{2\pi ia}}{e^{2\pi ia} - 1} = \frac{e^{\pi ia}}{\sin\pi a} = \cotg \pi a + i,\]
und demnach läßt sich diese Entwickelung auch so darstellen:
\Weq{e-3-26-14}{14}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \cotg \pi v + \cotg \pi a
-2i\sum \left(\frac{q^m e^{m\pi ia}}{e^{-2\pi iv} - q^m} - \frac{q^m e^{-m\pi ia}}{e^{2\pi iv} - q^m}\right),}
worin $m$ die Reihe der \emph{geraden Zahlen}
\[m = 2, 4, 6, 8, \dots\]
durchläuft. Der Gültigkeitsbereich dieser Entwickelung ist
\[-\omega'' < a'' < \omega''.\]

In der \Go{\Here-u-3-tabII}{Tabelle II} sind diese 16 Entwickelungen zusammengestellt.

Aus diesen Formeln sind drei andere ableitbar, indem man
$v$ oder $a$ oder beide um $\frac{1}{2}$ vermehrt. Drei andere aber, die der
Vermehrung von $v$ und $a$ um $\frac{1}{2}\omega$ entsprechen, müssen direkt abgeleitet
werden. Sie zeigen reelle Form, wenn $q$, $a$, $v$ reell sind.

\NFolio{3}{92}Eine dritte Art der Entwickelung, in der die Symmetrie der
Funktionen in bezug auf die beiden Variablen $v$, $a$ zum Ausdruck
kommt, ergibt sich, wenn man die Brüche, die in den vorigen
Entwickelungen auftraten, nach Potenzen von $q$ entwickelt. So
erhält man
\[\begin{gathered}
\frac{q^m}{e^{-2\pi i v}-q^m} = \sum\, q^{m\nu} e^{2\pi i \nu v}, \\
\frac{q^m}{e^{+2\pi i v}-q^m} = \sum\, q^{m\nu} e^{-2\pi i \nu v}, \\
\nu = 1,\, 2,\, 3,\, \ldots
\end{gathered}\]
und diese Entwickelungen gelten, solange der absolute Wert
von $q\, e^{2\pi i v}$\Sic{3x501} ein echter Bruch ist, also, wenn $v = v' + i v''$ gesetzt
wird, solange
\[-\omega'' < v < \omega''
\Sic{3x500}\]
ist. Hiernach ergibt sich aus \Go{\Here-e-3-26-14}{(14)}
\[\begin{gathered}
\frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{11}(a)} = \cotg \pi v + \cotg \pi a \\
{}+ 4\sum\, q^{\frac{mm'}{2}} \sin(m a + m' v)\pi,
\end{gathered}\]
worin $m$, $m'$ voneinander unabhängig die \emph{geraden} Zahlen
2, 4, 6, 8, \ldots\ durchlaufen. Diese Formel ist gültig für \emph{reelle}
$a$ und $v$ und gilt darüber hinaus noch, solange der imaginäre
Teil, sowohl von $v$ als von $a$, absolut kleiner ist als $\omega''$.

In der \Go{\Here-u-3-tabIII}{Tabelle III} sind die 16 Formeln dieser Art zusammengestellt\footnote{Solche Entwickelungen sind von Jacobi (sur la rotation d'un corps)
(ges. Werke Bd.~II), hierauf von Hermite (Annales de l'école normale 1885)
und von Kronecker (Berliner Akademie 1885) betrachtet. Vgl.\ auch die
Straßburger Dissertation von L.\ Vockerodt (1905).}.

\UnitStart{c-3-3}{3}{Abschnitt 3. Transformation der Theta-Funktionen.}{Band III, Abschnitt 3}
\NextFolio{3}{93}\ChapterHead{Dritter Abschnitt.}{Transformation der Theta-Funktionen.}
\WSec{3}{27}{Das Transformationsprinzip.}{Das Transformationsprinzip.}
Wir kehren zurück zu den in \Go{\Here-s-3-17}{\S\,17} gegebenen Definitionsgleichungen
der $T$-Funktionen $m$ter Ordnung und versehen darin
aus einem gleich ersichtlichen Grunde die Buchstaben $\omega$, $a$, $b$, $m$
mit Akzenten, so daß diese Gleichungen lauten:
\Weq{e-3-27-1}{1}{\begin{gathered}
T(u+\omega'_1) = e^{-\pi i [a'_1(2u+\omega'_1)+b'_1]} T(u), \\
T(u+\omega'_2) = e^{-\pi i a'_2 (2u+\omega'_2)+b'_2} T(u).
\end{gathered}\Sic{3x502}}
\Weq{}{2}{\Tight a'_2\omega'_1 - a'_1\omega'_2 = m'.}

Sind $a$, $c$ irgend welche ganze (positive oder negative) Zahlen,
so ergibt sich, wenn man in \Go{\Here-e-3-17-16}{\S\,17, (16)} $n_1$, $n_2$ durch $-c$, $a$ ersetzt:
\Weq{e-3-27-3}{3}{\begin{gathered}
T(u - c\omega'_1 + a\omega'_2) \\
= e^{-\pi i(-ca'_1+aa'_2)(2u-c\omega'_1+a\omega'_2) - \pi i(-cb'_1+ab'_2-m'ac)} T(u),
\end{gathered}}
eine Gleichung, die auch aus einer der Gleichungen \Go{\Here-e-3-27-1}{(1)} hervorgeht,
wenn man darin $a'$, $b'$, $\omega'$ durch
\[-ca'_1+aa'_2,\quad -cb'_1+ab'_2-m'ac,\quad -c\omega'_1+a\omega'_2\]
ersetzt.

Hierin ist das Prinzip der Transformation der $T$-Funktionen
enthalten.

Es seien $b$, $\partial$ zwei andere ganze Zahlen, für welche die
Determinante
\Weq{}{4}{n = a\partial - bc}
einen \emph{positiven} Wert hat. Wir setzen
\Weq{e-3-27-5}{5}{\begin{gathered}
\omega_1 = +\partial\omega'_1 - b\omega'_2, \\
\omega_2 = -c\omega'_1 + a\omega'_2,
\end{gathered}}
und folglich
\Weq{e-3-27-6}{6}{\begin{gathered}
n\omega'_1 = a\omega_1 + b\omega_2 \\
n\omega'_2 = c\omega_1 + \partial\omega_2.
\end{gathered}}

\NFolio{3}{94}Es hat dann, wie man aus
\[\frac{\omega'_2}{\omega'_1} = \frac{c\omega_1+\partial\omega_2}{a\omega_1+b\omega_2}\]
durch Trennung des reellen vom imaginären Teil erkennt, der
imaginäre Teil von $\omega_2:\omega_1$ dasselbe Vorzeichen, wie der von
$\omega'_2:\omega'_1$ (das positive).

Setzen wir
\Weq{e-3-27-7}{7}{\begin{gathered}
a_1 = \partial a'_1 - b a'_2 \\
a_2 = -c a'_1 + a a'_2
\end{gathered}}
\Weq{e-3-27-8}{8}{\Tight \begin{gathered}
b_1 = \partial b'_1 - b b'_2 - m'b\partial \\
b_2 = -cb'_1 + ab'_2 - m'ac,
\end{gathered}}
so schließt man aus \Go{\Here-e-3-27-3}{(3)}, daß die Funktion $T(u)$ nicht nur den
Bedingungen \Go{\Here-e-3-27-1}{(1)}, sondern auch den aus \Go{\Here-e-3-27-1}{(1)} durch Vertauschung
von $\omega'_1$, $\omega'_2$, $a'_1$, $a'_2$, $b'_1$, $b'_2$ mit $\omega_1$, $\omega_2$, $a_1$, $a_2$, $b_1$, $b_2$ hervorgehenden
Gleichungen, d.\,h. den Gleichungen \Go{\Here-e-3-17-1}{(1), \S\,17}, genügt. Sie ist
also gleichzeitig eine $T$-Funktion der Perioden $\omega'_1$, $\omega'_2$ und der
Perioden $\omega_1$, $\omega_2$, was wir durch folgende Gleichung andeuten:
\Weq{e-3-27-9}{9}{T'(u,\,\omega'_1\,\omega'_2) = T(u,\,\omega_1,\,\omega_2).}

Es ist aber nach \Go{\Here-e-3-27-5}{(5)} und \Go{\Here-e-3-27-7}{(7)}
\[a_2\omega_1 - a_1\omega_2 = (a'_2\omega'_1 - a'_1\omega'_2)(a\partial - bc),\]
also, wenn $m$ die Ordnung von $T$ ist,
\Weq{e-3-27-10}{10}{m = m'n.}

Nach \Go{\Here-e-3-27-8}{(8)} ist die Charakteristik $(g_1, g_2)$ von $T$, wenn $(g'_1, g'_2)$
die von $T'$ ist (\Go{\Here-s-3-17}{\S\,17}),
\Weq{e-3-27-11}{11}{(g_1, g_2) = (\partial g'_1 - b g'_2 - m'b\partial,\ -c g'_1 + a g'_2 - m'ac).}

\emph{Unter der Transformation der $T$-Funktionen versteht
man die Darstellung der Funktionen $T'$ mit den Perioden
$\omega'_1$, $\omega'_2$ durch $T$-Funktionen mit den Perioden $\omega_1$, $\omega_2$.}

Die Zahlen $a$, $b$, $c$, $\partial$ heißen die \emph{Transformationszahlen}
und $n = a\partial - bc$ der \Example{164}\emph{Transformationsgrad}.

Um die Form dieser Darstellung deutlicher zu übersehen,
wollen wir die Bedingungen aufsuchen, unter denen $T'(u, \omega_1, \omega_2)$
eine\Sic{3x503} $\Theta$-Funktion der $m$ten Ordnung $\Theta(u,\omega)$ wird (\Go{\Here-s-3-20}{\S\,20}). Wir
nehmen $b'_1$, $b'_2$ und folglich auch $b_1$, $b_2$ als ganze Zahlen, so daß
$b_1$, $b_2$, $b'_1$, $b'_2$ durch $g_1$, $g_2$, $g'_1$, $g'_2$ ersetzt werden können. Es
ist dann
\[\omega_1 = 1, \quad \omega_2 = \omega, \quad a_1 = 0, \quad a_2 = m\]
\NFolio{3}{95}zu setzen, und demnach wird [nach \Go{\Here-e-3-27-6}{(6)}, \Go{\Here-e-3-27-7}{(7)}, \Go{\Here-e-3-27-10}{(10)}]
\[\begin{gathered}
\omega'_1 = \frac{a+b\omega}{n}, \quad \omega'_2 = \frac{c+\partial\omega}{n}, \\
a'_1 = m'b, \quad a'_2 = m'\partial.
\end{gathered}\]

Die Funktion $T'(u, \omega'_1, \omega'_2)$ genügt also den Bedingungen \Go{\Here-e-3-27-1}{(1)}:
\[\begin{gathered}
T(u+\omega'_1) = (-1)^{g'_1} e^{-\pi i m'b(2u+\omega'_1)} T(u), \\
T(u+\omega'_2) = (-1)^{g'_2} e^{-\pi i m'\partial(2u+\omega'_2)} T(u),
\end{gathered}\]
und daraus ergibt sich, daß das Produkt
\[e^{\frac{\pi i m'bu^2}{\omega'_1}} T'(u, \omega'_1, \omega'_2)\]
eine $\Theta$-Funktion der Ordnung $m'$ ist, mit den Argumenten
\[\frac{u}{\omega'_1}, \quad \frac{\omega'_2}{\omega'_1}\]
und der Charakteristik $(g'_1, g'_2)$. Wir können dies in der
Gleichung ausdrücken:
\Weq{e-3-27-12}{12}{e^{-\frac{\pi i m' n b u^2}{a+b\omega}} \Theta^{(m')}_{g'_1,g'_2}\left(\frac{nu}{a+b\omega},\ \frac{c+\partial\omega}{a+b\omega}\right) = \Theta^{(m'n)}_{g_1,g_2}(u,\omega),}
worin die Charakteristiken durch \Go{\Here-e-3-27-11}{(11)} bestimmt sind. Die Mittel
zur Darstellung dieser Funktionen sind in \Go{\Here-s-3-21}{\S\,21} enthalten.

Wir bezeichnen die Transformation von $T$ und $T'$ durch
einen einzelnen Buchstaben $S$ oder durch $(T', T)$, also:
\[S = (T', T).\]

Bedeutet $S'$ eine zweite Transformation, durch die $T'$ in $T''$
übergeht, also
\[S' = (T'', T'),\]
so können wir daraus eine neue Transformation $S''$ ableiten,
durch die $T$ in $T''$ übergeht. Diese heißt aus $S$ und $S'$ zusammengesetzt
und wird so bezeichnet:
\[S'' = S'S\]
oder
\[(T'', T) = (T'', T')(T', T).\]

Bei dieser Zusammensetzung gilt im allgemeinen nicht das
kommutative Gesetz; es ist also $SS'$ von $S'S$ verschieden. Es
gilt aber das assoziative Gesetz, das sich in der Formel ausspricht:
\[(T''', T'')\big[(T'', T')(T', T)\big] = \big[(T''', T'')(T'', T')\big](T', T) = (T''', T).\]

\NextFolio{3}{96}\WSec{3}{28}{Zusammensetzung der Transformationen.}{Zusammensetzung der Transformationen.}
Eine Transformation [\Go{\Here-e-3-27-9}{\S\,27, (9)}] ist vollständig bestimmt durch die Transformationszahlen $a, b, c, \partial$, und diese vier ganzen Zahlen können beliebig gegeben sein, wenn nur ihre Determinante $n = a\partial - bc$ \emph{positiv} ist. Gibt man diesen vier Zahlen das entgegengesetzte Zeichen, so gehen $\omega_1', \omega_2'$ nach \Go{\Here-e-3-27-6}{\S\,27, (6)} in $-\omega_1', -\omega_2'$ über, und ersetzt man $a, b, c, d$\Sic{3x504} durch $ma, mb, mc, m\partial$,
worin $m$ eine beliebige natürliche Zahl ist, so gehen $\omega_1', \omega_2'$ in $\omega_1'/m$, $\omega_2'/m$ und $n$ in $m^2n$ über. Das Periodenverhältnis $\omega' = \omega_2'/\omega_1'$ bleibt in diesen beiden Fällen ungeändert. Einstweilen wollen wir aber zwei Transformationen immer als verschieden betrachten, wenn die Transformationszahlen verschieden sind. Nach dieser Festsetzung können wir eine Transformation unzweideutig durch eine Matrix
\Weq{}{1}{S = \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}}
darstellen. Die Determinante
\Weq{}{2}{n = a\partial - bc}
ist der Transformationsgrad.

Nach dieser Bezeichnung stellen wir die Relationen \Go{\Here-e-3-27-6}{(6), \S\,27} auch so dar:
\Weq{e-3-28-3}{3}{n(\omega_1', \omega_2') = \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}(\omega_1, \omega_2).}

Setzt man
\[S' = \begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix}, \quad a'\partial' - b'c' = n',\]
so ist
\Weq{e-3-28-4}{4}{n'(\omega_1'', \omega_2'') = \begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix}(\omega_1', \omega_2'),}
und wenn man in \Go{\Here-e-3-28-4}{(4)} $\omega_1', \omega_2'$ nach \Go{\Here-e-3-28-3}{(3)} durch $\omega_1, \omega_2$ ausdrückt, so erhält man
\Weq{}{5}{nn'(\omega_1'', \omega_2'') = \begin{pmatrix} a'a+b'c, & a'b+b'\partial \\ c'a+\partial'c, & c'b+\partial'\partial \end{pmatrix}(\omega_1, \omega_2).}

Setzen wir also
\Weq{e-3-28-6}{6}{S'' = S'S,}
so ist
\[S'' = \begin{pmatrix} a'a+b'c, & a'b+b'\partial \\ c'a+\partial'c, & c'b+\partial'\partial \end{pmatrix} = \begin{pmatrix} a'', & b'' \\ c'', & \partial'' \end{pmatrix}, \quad a''\partial'' - b''c'' = n'' = nn'.\]

\NFolio{3}{97}Die Transformationen $S$ setzen sich also nach derselben Regel zusammen wie die linearen Substitutionen und Matrizes, die wir im sechsten Abschnitte des zweiten Bandes betrachtet haben. Der Grad einer zusammengesetzten Transformation ist gleich dem Produkte der Grade der Komponenten. Diese Matrizes sind hier an die Voraussetzung gebunden, daß ihre Elemente ganze Zahlen und ihre Determinante positiv ist.

Diese Eigenschaften bleiben bei der Zusammensetzung der Transformationen erhalten. Trotzdem bildet die Gesamtheit $\mathfrak{S}$ der Transformationen $S$ keine Gruppe, so wenig wie die Gesamtheit der natürlichen Zahlen bei der Komposition durch Multiplikation eine Gruppe ist; denn es läßt sich bei gegebenem $S'$, $S''$ nicht immer ein $S$ bestimmen, das der Bedingung \Go{\Here-e-3-28-6}{(6)} genügt, was doch (nach Bd.~II, \Go{\Here-s-2-1}{\S\,1}, 4.) für eine Gruppe erforderlich wäre.

Durch die spezielle Transformation vom Grade $m^2$:
\[M = \begin{pmatrix} \pm m, & 0 \\ 0, & \pm m \end{pmatrix}\]
gehen die Perioden $\omega_1, \omega_2$ in $\omega_1' = \omega_1/m$, $\omega_2' = \omega_2/m$ über, und das Periodenverhältnis $\omega = \omega_2/\omega_1$ bleibt ungeändert. Diese Transformationen heißen \emph{Multiplikationen} (Ähnlichkeits-Transformationen, Bd.~II, \Go{\Here-s-2-37}{\S\,41}). Es ist darunter die identische Substitution
\[1 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\]
enthalten, die alles ungeändert läßt und bei der Komposition die Rolle der Einheit spielt.

\emph{Die Multiplikationen sind bei der Zusammensetzung mit jeder Transformation $S$ vertauschbar:}
\Weq{}{7}{SM = MS.}

Hält man in $SM$ oder $MS$ die Transformation $S$ fest und läßt $M$ die Gesamtheit $\mathfrak{M}$ der Multiplikationen durchlaufen, so erhält man ein System $\mathfrak{M}S$, das man nach Bd.~II, \Go{\Here-s-2-38}{\S\,46} als eine Kollineation zu bezeichnen hätte. Gehören $S_1$ und $S_2$ einer Kollineation $C$ an und $S_1'$ und $S_2'$ einer Kollineation $C'$, so gehören auch $S_1'S_1$ und $S_2'S_2$ derselben Kollineation $C''$ an. Man kann so, indem man $C'' = C'C$ setzt, die Kollineationen zusammensetzen. Bei dieser Zusammensetzung spielt die Kollineation
\NFolio{3}{98}$\mathfrak{M}$ die Rolle der Einheit. Ist $S = 
$ eine beliebige Transformation, so ist
\[%
\]
eine Multiplikation. Die beiden Kollineationen
\[C = \mathfrak{M}%
\]
geben also bei der Komposition $CC^{-1} = C^{-1}C = \mathfrak{M}$ und sind also zueinander reziprok.

\emph{Demnach bildet die Gesamtheit der Kollineationen eine Gruppe.}

Die Transformationen vom Grade 1 heißen \emph{lineare Transformationen}. Wir bezeichnen bei diesen die Transformationszahlen zum Unterschiede mit den griechischen Buchstaben $\alpha, \beta, \gamma, \delta$, so daß
\[L = %
, \quad \alpha\delta - \beta\gamma = 1\]
eine lineare Transformation bedeutet. Das System $\mathfrak{L}$ der linearen Transformationen ist eine in $\mathfrak{S}$ enthaltene Gruppe, denn sind
\[L = %
\]
gleichfalls linear, und man kann $L$ bei gegebenem $L'$, $L''$ aus den Gleichungen
\[\begin{aligned}
\alpha'\alpha+\beta'\gamma &= \alpha'', & \alpha'\beta+\beta'\delta &= \beta'', \\
\gamma'\alpha+\delta'\gamma &= \gamma'', & \gamma'\beta+\delta'\delta &= \delta''
\end{aligned}\]
eindeutig bestimmen. Die Einheit der Gruppe $\mathfrak{L}$ ist die identische Substitution $%
$ und jede Substitution $L$ hat ihre Reziproke $L^{-1}$, wie aus der Zusammensetzung
\[LL^{-1} = %
\]
hervorgeht. Die Gruppe $\mathfrak{L}$ ist unendlich und ist \emph{nicht kommutativ}.

\NFolio{3}{99}Aus der Gleichung
\Weq{e-3-28-8}{8}{\alpha\delta - \beta\gamma = 1}
folgt, daß weder $\alpha, \beta$ noch $\alpha, \gamma$, noch $\delta, \beta$, noch $\delta, \gamma$ einen gemeinschaftlichen Faktor haben können. Hat man aber $\alpha, \beta$ beliebig ohne gemeinschaftlichen Teiler angenommen, so kann man $\gamma, \delta$ noch auf unendlich viele Arten aus \Go{\Here-e-3-28-8}{(8)} bestimmen. Ist $\gamma, \delta$ eine dieser Bestimmungen, so sind sie alle in der Form
\Weq{}{9}{\gamma + \lambda\alpha, \quad \delta + \lambda\beta}
enthalten, worin $\lambda$ eine beliebige ganze Zahl ist (Bd.~I, \Go{\Here-s-1-118}{\S\,126}).

\WSec{3}{29}{Zusammensetzung der Transformationen aus einfacheren.}{Zusammensetzung der Transformationen aus einfacheren.}
In dem System $\mathfrak{S}$ aller Transformationen $S$ ist ein System $\mathfrak{S}_0$ enthalten, das aus allen den Transformationen $S_0$ besteht, deren zweite Transformationszahl $b = 0$ ist, während $a$ und $\partial$ \emph{positiv} sind:
\Weq{}{1}{S_0 = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}.}

Bei der Zusammensetzung zweier $S_0$ entsteht wieder ein $S_0$, aber doch ist $\mathfrak{S}_0$ so wenig eine Gruppe wie $\mathfrak{S}$.

Man kann jede beliebige Transformation
\[S = \begin{pmatrix} p, & q \\ r, & s \end{pmatrix}\]
durch eine Zusammensetzung $LS$ auf ein $S_0$ zurückführen. Soll nämlich
\Weq{e-3-29-2}{2}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} p, & q \\ r, & s \end{pmatrix} = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}}
sein, so muß $\alpha, \beta$ der Bedingung genügen:
\[\alpha q + \beta s = 0,\]
und wenn also $\partial$ der größte gemeinschaftliche Teiler von $q$ und $s$ ist, so setze man
\[\partial\alpha = s, \quad \partial\beta = -q,\]
und bestimme, nachdem $\alpha$ und $\beta$ hierdurch als relative Primzahlen ermittelt sind, $\gamma$ und $\delta$ aus der Formel \Go{\Here-e-3-28-8}{(8), \S\,28}. Dann ist \Go{\Here-e-3-29-2}{(2)} erfüllt, wenn
\[a\partial = n, \quad c = \gamma p + \delta r\]
gesetzt wird; $a$ und $\partial$ sind hierdurch eindeutig bestimmt, $c$ kann aber bei anderer Wahl von $\gamma$ und $\delta$ durch $c+\lambda a$ ersetzt werden. Man kann daher über $\lambda$ so verfügen, daß $c$ in der Reihe
\NFolio{3}{100}der Zahlen 0, 1, 2 \dots{} $a - 1$ enthalten ist, und dadurch ist dann
die Substitution $S_0$ \emph{vollständig bestimmt}.

Wenn die vier Transformationszahlen einen gemeinsamen
Faktor haben, so läßt sich dieser mittels der Formel
\[\begin{pmatrix}m, & 0\\0, & m\end{pmatrix}\begin{pmatrix}a, & b\\c, & \partial\end{pmatrix} = \begin{pmatrix}ma, & mb\\mc, & m\partial\end{pmatrix}\]
durch Zusammensetzung mit der Multiplikation absondern, und
wir setzen demnach jetzt voraus, daß $a, b, c, \partial$ \emph{keinen gemeinschaftlichen
Teiler haben}. Man kann dann immer die zwei
ganzen Zahlen $\xi, \eta$ so bestimmen, daß
\Weq{e-3-29-3}{3}{\begin{gathered} a\eta - c\xi = \alpha\\ b\eta - \partial\xi = \beta \end{gathered}}
ohne gemeinsamen Teiler sind.

Um dies einzusehen, setzen wir zunächst $\xi, \eta$ relativ prim
voraus. Dann ist jeder gemeinsame Teiler von $\alpha, \beta$ notwendig
Teiler von $n$, wie man aus den Auflösungen von \Go{\Here-e-3-29-3}{(3)}
\Weq{e-3-29-4}{4}{\begin{gathered} n\xi = b\alpha - a\beta\\ n\eta = \partial\alpha - c\beta \end{gathered}}
erkennt. Nimmt man also $\xi$ \emph{nicht teilbar} durch alle in $a$
und $b$ zugleich aufgehenden Primzahlen, dagegen $\xi$ \emph{teilbar},
$\eta$ \emph{unteilbar} durch alle anderen in $n$ aufgehenden Primzahlen,
und überdies $\xi, \eta$ relativ prim, was stets möglich ist, so haben
$\alpha$ und $\beta$ keinen gemeinsamen Teiler. Hierauf bestimmt man $\gamma, \delta$
so, daß
\[\alpha\delta - \beta\gamma = 1.\]

Es ist dann nach \Go{\Here-e-3-29-3}{(3)} auch
\[(a\delta - b\gamma)\eta - (c\delta - \partial\gamma)\xi = 1,\]
und es ergibt sich die folgende Zusammensetzung, wie leicht mit
Benutzung von \Go{\Here-e-3-29-4}{(4)} erkannt wird:
\Weq{e-3-29-5}{5}{
.}

Nennen wir also
\Weq{}{6}{%
}
die \Example{67}\emph{Haupttransformation} vom Grade $n$, so ist damit bewiesen,
\emph{daß sich alle Transformationen vom Grade $n$ aus einer
Multiplikation, einer Haupttransformation und linearen
Transformationen zusammensetzen lassen.}

\NFolio{3}{101}Aus der Zusammensetzung
\Weq{}{7}{%
}
können wir noch weiter schließen, daß sich \emph{jede Transformation
vom Grade $n$ aus solchen zusammensetzen läßt, deren
Grad eine Primzahl ist.} Zerlegt man $n = pq$ in zwei Faktoren
$p$ und $q$, die zueinander relativ prim sind, so ergibt sich,
indem man die Zahlen $\beta, \delta$ aus
\[p\delta - q\beta = 1\]
bestimmt, die Zusammensetzung
\[%
,\]
woraus zu ersehen ist, daß man statt der Haupttransformation
auch jede dieser Transformationen $%
$ zur Ableitung aller
anderen benutzen kann.

\WSec{3}{30}{Die linearen Fundamentaltransformationen.}{Die linearen Fundamentaltransformationen.}
Die ganze Gruppe $\mathfrak{L}$ der linearen Transformationen läßt sich
durch Wiederholung von zweien unter ihnen, die wir die \emph{linearen
Fundamentaltransformationen} nennen, ableiten.

Ist
\[L = %
, \quad \alpha\delta - \beta\gamma = 1\]
eine beliebige lineare Transformation, so ist
\Weq{}{1}{%
,}
und da die identische Transformation die Einheit in der Gruppe $L$\Sic{3x505}
ist,
so ist
\[L^{-1} = %
\]
die \emph{zu $L$ reziproke Transformation}.

Wir bezeichnen durch die Potenz $L^{\pm m}$ das, was durch $m$ malige
Wiederholung von $L$ oder $L^{-1}$ entsteht, und wollen nun nachweisen,
daß sich durch die Potenzen der \emph{Fundamentaltransformationen}
\Weq{}{2}{A = %
}
\NFolio{3}{102}jede Substitution $L$ der Gruppe $\mathfrak{L}$ zusammensetzen läßt. Es ist
zunächst
\Weq{}{3}{A^{-1} = %
}
(für jedes ganzzahlige positive oder negative $\lambda$)
\Weq{}{4}{B^{-1} = %
, \quad B^3 = B^{-1}.}

Wir setzen noch
\Weq{}{5}{C = %
,}
$C$ ist also aus $A$ und $B$ ableitbar.

Nun sei $L = %
$ eine beliebige lineare Transformation.
Wir leiten daraus die Reihe ab:
\[L' = LA^\lambda, \quad L'' = L'C^{\lambda'}, \quad L''' = L''A^{\lambda''}, \quad L'''' = L'''C^{\lambda'''},\]
deren erste und zweite Elemente so gebildet sind:
\[\begin{gathered}
\alpha' = \alpha + \lambda\beta, \quad \beta'' = \beta' - \lambda'\alpha', \quad \alpha''' = \alpha'' + \lambda''\beta'',\\
\beta'''' = \beta''' - \lambda'''\alpha''', \dots,
\end{gathered}\]
und man kann über $\lambda,\Br  \lambda',\Br  \lambda'',\Br  \lambda''',\Br  \dots$ so verfügen, daß, dem
absoluten Werte nach
\[\alpha' \leqq \tfrac{1}{2}\beta, \quad \beta'' \leqq \tfrac{1}{2}\alpha', \quad \alpha''' \leqq \tfrac{1}{2}\beta'', \quad \beta'''' \leqq \tfrac{1}{2}\alpha''' \dots,\]
solange keine dieser Zahlen verschwindet. Die Zahlen
\[\beta, \alpha', \beta'', \alpha''', \beta'''', \dots\]
bilden daher eine dem absoluten Werte nach abnehmende Zahlenreihe, und nach einer endlichen Anzahl von Zusammensetzungen
dieser Art muß eine Zahl dieser Reihe verschwinden.

Ist $\beta^{(\nu)} = 0$, so ist
\[L^{(\nu)} = \begin{pmatrix}\pm 1, & 0\\\gamma^{(\nu)}, & \pm 1\end{pmatrix} = \begin{pmatrix}\pm 1, & 0\\0, & \pm 1\end{pmatrix} A^{\pm\gamma^{(\nu)}}\]
und ist $\alpha^{(\nu)} = 0$, so ist
\[L^{(\nu)} = \begin{pmatrix}0, & \pm 1\\\mp 1, & \delta^{(\nu)}\end{pmatrix} = A^{\pm\delta^\nu} B^{\pm 1},
\Sic{3x506}\]
und da
\[\begin{gathered}
L = L'A^{-\lambda} = L''C^{-\lambda'}A^{-\lambda}\\
= L'''A^{-\lambda''}C^{-\lambda'}A^{-\lambda} = L''''C^{-\lambda'''}A^{-\lambda''}C^{-\lambda'}A^{-\lambda}, \dots
\end{gathered}\]
ist, so ist der Satz bewiesen.

\NextFolio{3}{103}\WSec{3}{31}{Die linearen Fundamentaltransformationen der $\vartheta$-Funktionen.}{Die linearen Fundamentaltransformationen der ϑ-Funktionen.}
Bei der Anwendung auf die Transformation der $\Theta$-Funktionen
[\Go{\Here-e-3-27-12}{\S\,27, (12)}] kommt zunächst der transformierte Modul
\[\omega' = \dfrac{c + \partial\omega}{a + b\omega}\]
in Betracht. Dieser ändert sich nicht, wenn die vier Transformationszahlen
einen gemeinsamen Faktor $m$ bekommen. Die
Transformation heißt eine \emph{eigentliche}, wenn $a, b, c, \partial$ keinen
gemeinsamen Faktor haben.

Das transformierte Argument
\[u' = \dfrac{nu}{a + b\omega}\]
geht über in $mu'$, wenn $a, b, c, \partial$ durch $ma, mb, mc, m\partial$, also $n$
durch $m^2n$ ersetzt wird. Die Multiplikation $\begin{pmatrix}m, & 0\\0, & m\end{pmatrix}$ läßt den
Modul $\omega$ ungeändert und verwandelt $u$ in $mu$.

Nach den Resultaten der beiden vorigen Paragraphen läßt
sich das ganze System der eigentlichen Transformationen herleiten
durch wiederholte Anwendung der drei Transformationen
\[\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}, \quad \begin{pmatrix}0, & 1\\-1, & 0\end{pmatrix}, \quad \begin{pmatrix}n, & 0\\0, & 1\end{pmatrix},\]
und wir betrachten also zunächst die linearen Fundamentaltransformationen
der $\vartheta$-Funktionen.

I. $\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}$ oder $(\omega, \omega + 1)$.

Nach \Go{\Here-e-3-27-11}{\S\,27, (11)}, \Go{\Here-e-3-27-12}{(12)} ist
\Weq{e-3-31-1}{1}{\vartheta_{11}(u, \omega + 1) = A\vartheta_{11}(u, \omega),}
worin $A$ von $u$ unabhängig ist. Ersetzt man $u$ durch
\[u + \tfrac{1}{2}, \quad u + \tfrac{\omega}{2}, \quad u + \tfrac{1+\omega}{2},\]
so ergeben die Formeln \Go{\Here-e-3-21-8}{\S\,21, (8)}
\Weq{}{2}{\vartheta_{10}(u, \omega + 1) = A\vartheta_{10}(u, \omega)}
\Weq{e-3-31-3}{3}{\Tight e^{\frac{\pi i}{4}}\vartheta_{00}(u, \omega + 1) = A\vartheta_{01}(u, \omega)}
\Weq{e-3-31-4}{4}{\Tight e^{\frac{\pi i}{4}}\vartheta_{01}(u, \omega + 1) = A\vartheta_{00}(u, \omega).}

\NFolio{3}{104}Zur Bestimmung der Konstanten $A$ wenden wir, wie in der Folge häufig, das Mittel an, daß wir $u = 0$ setzen, in \Go{\Here-e-3-31-1}{(1)} nach der Differentiation, und dann rechts und links von der Formel \Go{\Here-e-3-23-5}{(5), \S\,23}
\Weq{}{5}{\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{10}\,\vartheta_{01}}
Gebrauch machen; so folgt
\[A^2 = e^{\frac{\pi i}{2}}, \quad A = e^{\frac{\pi i}{4}};\]
daß bei $A$ das positive Zeichen steht, ergibt sich aus einer der Formeln \Go{\Here-e-3-31-3}{(3)}, \Go{\Here-e-3-31-4}{(4)} nach der Schlußbemerkung von \Go{\Here-s-3-25}{\S\,25}, wenn man $\omega$ unendlich werden läßt.

Sonach erhält man
\Weq{e-3-31-6}{6}{\begin{aligned}
\vartheta_{11}(u, \omega+1) &= e^{\frac{\pi i}{4}}\vartheta_{11}(u) \\
\vartheta_{10}(u, \omega+1) &= e^{\frac{\pi i}{4}}\vartheta_{10}(u) \\
\vartheta_{01}(u, \omega+1) &= \vartheta_{00}(u) \\
\vartheta_{00}(u, \omega+1) &= \vartheta_{01}(u).
\end{aligned}}
II. $\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}$ oder $\left(\omega, \dfrac{-1}{\omega}\right)$.

Es ist wieder nach \Go{\Here-e-3-27-12}{\S\,27, (12)}
\Weq{}{7}{e^{-\frac{\pi i u^2}{\omega}}\vartheta_{11}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = A\vartheta_{11}(u, \omega),}
und durch Vermehrung von $u$ um $\dfrac{1}{2}$, $\dfrac{\omega}{2}$, $\dfrac{1+\omega}{2}$
\Weq{}{8}{e^{-\frac{\pi i u^2}{\omega}}\vartheta_{01}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{10}(u, \omega),}
\Weq{}{9}{\Tight e^{-\frac{\pi i u^2}{\omega}}\vartheta_{10}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{01}(u, \omega),}
\Weq{}{10}{\Tight e^{-\frac{\pi i u^2}{\omega}}\vartheta_{00}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{00}(u, \omega),}
woraus man wie oben erhält:
\[A = \pm i\sqrt{-i\omega}.\]

Aus $u = 0$ und einem rein imaginären $\omega$ schließt man, daß, wenn $\sqrt{-i\omega}$ so genommen wird, daß der \emph{reelle Teil positiv ist}, das untere Zeichen stehen muß, und es ergibt sich daher:
\Weq{e-3-31-11}{11}{\Folio{3}{105}\begin{aligned}
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{11}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= -i\sqrt{-i\omega}\,\vartheta_{11}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{01}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{10}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{10}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{01}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{00}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{00}(u).
\end{aligned}}

\WSec{3}{32}{Die Haupttransformationen zweiter Ordnung der $\vartheta$-Funktionen.}{Die Haupttransformationen zweiter Ordnung der ϑ-Funktionen.}
Die beiden Haupttransformationen $n$ter Ordnung
\[\begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}, \quad \begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\]
verwandeln nach \Go{\Here-e-3-27-11}{\S\,27, (11)} die Charakteristik $(g_1, g_2)$ in
\[(ng_1, g_2), \quad (g_1, ng_2),\]
d.\,h. bei ungeradem $n$ bleibt die Charakteristik ungeändert, bei geradem $n$ geht sie über in
\Weq{}{1}{(0, g_2) \text{ oder } (g_1, 0).}

Da sich hiernach die Transformation geraden Grades wesentlich anders verhält als die ungeraden Grades, so betrachten wir zunächst den Fall $n = 2$. Die erste und zweite Haupttransformation zweiten Grades werden die Landensche und die Gausssche Transformation genannt.

Nach \Go{\Here-e-3-27-12}{\S\,27, (12)} sind
\Weq{}{2}{\begin{aligned}
\vartheta_{g_1, g_2}\left(u, \frac{\omega}{2}\right) &= \Theta_{g_1, 0}(u, \omega) \\
\vartheta_{g_1, g_2}(2u, 2\omega) &= \Theta_{0, g_2}(u, \omega)
\end{aligned}}
$\Theta$-Funktionen zweiter Ordnung von $u, \omega$, die sich nach \Go{\Here-s-3-21}{\S\,21} darstellen lassen.

Wir erhalten zunächst die zwei Formelpaare, in denen $A, B$ von $u$ unabhängig sind:
\Weq{}{3}{\begin{aligned}
A\vartheta_{11}\left(u, \frac{\omega}{2}\right) &= \vartheta_{01}(u, \omega)\vartheta_{11}(u, \omega), \\
A\vartheta_{10}\left(u, \frac{\omega}{2}\right) &= \vartheta_{00}(u, \omega)\vartheta_{10}(u, \omega),
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
B\vartheta_{11}(2u, 2\omega) &= \vartheta_{10}(u, \omega)\vartheta_{11}(u, \omega), \\
B\vartheta_{01}(2u, 2\omega) &= \vartheta_{00}(u, \omega)\vartheta_{01}(u, \omega),
\end{aligned}}
\NFolio{3}{106}wovon jedesmal die zweite aus der ersten abgeleitet werden kann durch Vermehrung des Arguments um eine halbe Periode.

Setzt man in diesen Gleichungen $u = 0$, so folgt
\Weq{e-3-32-5}{5}{\begin{aligned}
A\vartheta'_{11}\left(0, \frac{\omega}{2}\right) &= \vartheta_{01}\vartheta'_{11}, & 2B\vartheta'_{11}(0, 2\omega) &= \vartheta_{10}\vartheta'_{11}, \\
A\vartheta_{10}\left(0, \frac{\omega}{2}\right) &= \vartheta_{00}\vartheta_{10}, & B\vartheta_{01}(0, 2\omega) &= \vartheta_{00}\vartheta_{01},
\end{aligned}}
woraus durch Division, mit Benutzung der Relation
\[\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{11}\,\vartheta_{01},
\Sic{3x507}\]
\Weq{e-3-32-6}{6}{\Tight \vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{01}\left(0, \frac{\omega}{2}\right) = \vartheta_{01}^2,}
\Weq{e-3-32-7}{7}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{10}(0, 2\omega) = \vartheta_{10}^2,}
und wenn man in \Go{\Here-e-3-32-6}{(6)} $\omega$ durch $2\omega$, in \Go{\Here-e-3-32-7}{(7)} $\omega$ durch $\omega{:}2$ ersetzt:
\Weq{e-3-32-8}{8}{\vartheta_{01}(0, 2\omega)^2 = \vartheta_{00}\vartheta_{01},}
\Weq{e-3-32-9}{9}{\Tight \vartheta_{10}\left(0, \frac{\omega}{2}\right)^2 = 2\vartheta_{00}\vartheta_{10}.}

Nach \Go{\Here-e-3-32-8}{(8)} und \Go{\Here-e-3-32-9}{(9)} ergibt sich aus den zweiten Gleichungen \Go{\Here-e-3-32-5}{(5)}:
\[2A = \vartheta_{10}\left(0, \frac{\omega}{2}\right), \quad B = \vartheta_{01}(0, 2\omega),\]
und man erhält also für die \emph{Gausssche Transformation}:
\Weq{e-3-32-10}{10}{\begin{aligned}
\vartheta_{10}\left(0, \frac{\omega}{2}\right)\vartheta_{11}\left(u, \frac{\omega}{2}\right) &= 2\vartheta_{01}(u, \omega)\vartheta_{11}(u, \omega), \\
\vartheta_{10}\left(0, \frac{\omega}{2}\right)\vartheta_{10}\left(u, \frac{\omega}{2}\right) &= 2\vartheta_{00}(u, \omega)\vartheta_{10}(u, \omega),
\end{aligned}}
und für die \emph{Landensche Transformation}:
\Weq{e-3-32-11}{11}{\begin{aligned}
\vartheta_{01}(0, 2\omega)\vartheta_{11}(2u, 2\omega) &= \vartheta_{10}(u, \omega)\vartheta_{11}(u, \omega), \\
\vartheta_{01}(0, 2\omega)\vartheta_{01}(2u, 2\omega) &= \vartheta_{00}(u, \omega)\vartheta_{01}(u, \omega).
\end{aligned}}

Es bleiben für jede der beiden Transformationen noch zwei $\vartheta$-Funktionen auszudrücken. Man kann diese Ausdrücke aus \Go{\Here-e-3-32-10}{(10)}, \Go{\Here-e-3-32-11}{(11)} herleiten nach \Go{\Here-e-3-21-13}{\S\,21, (13)}, gelangt aber auch direkt dazu auf folgende Weise. Die Funktionen
\Weq{e-3-32-12}{12}{\vartheta_{01}\left(u, \frac{\omega}{2}\right), \quad \vartheta_{10}(2u, 2\omega)}
verschwinden für
\[u = \frac{\omega}{4}, \quad u = \frac{1}{4}.\]

\NFolio{3}{107}Andererseits ergibt sich aus den Formeln \Go{\Here-e-3-21-8}{(8) des \S\,21}, wenn dort $v = -\dfrac{\omega}{4}$ und $= -\dfrac{1}{4}$ gesetzt wird,
\[\begin{aligned}
\vartheta_{11}\left(\frac{\omega}{4}\right) &= i\vartheta_{01}\left(\frac{\omega}{4}\right) \\
\vartheta_{11}\left(\frac{1}{4}\right) &= \vartheta_{10}\left(\frac{1}{4}\right)
\end{aligned}\]
und demnach sind die beiden Funktionen \Go{\Here-e-3-32-12}{(12)}, die linear durch zwei $\vartheta$-Quadrate ausdrückbar sind, von konstanten Faktoren abgesehen, übereinstimmend mit
\[\vartheta_{01}^2(u) + \vartheta_{11}^2(u), \quad \vartheta_{10}^2(u) - \vartheta_{11}^2(u).\]

Die konstanten Faktoren ergeben sich unmittelbar durch $u = 0$ aus den Relationen \Go{\Here-e-3-32-6}{(6)}, \Go{\Here-e-3-32-7}{(7)}:
\Weq{e-3-32-13}{13}{\vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{01}\left(u, \frac{\omega}{2}\right) = \vartheta_{01}^2(u) + \vartheta_{11}^2(u),}
\Weq{e-3-32-14}{14}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{10}(2u, 2\omega) = \vartheta_{10}^2(u) - \vartheta_{11}^2(u).}

Daraus erhält man die beiden letzten Formeln, wenn man $u$ in $u + \dfrac{1}{2}$ und $u + \dfrac{\omega}{2}$ verwandelt [oder auch auf demselben Wege wie \Go{\Here-e-3-32-13}{(13)}, \Go{\Here-e-3-32-14}{(14)}]:
\Weq{}{15}{\vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{00}\left(u, \frac{\omega}{2}\right) = \vartheta_{00}^2(u) + \vartheta_{10}^2(u),}
\Weq{}{16}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{00}(2u, 2\omega) = \vartheta_{00}^2(u) + \vartheta_{01}^2(u).}

Hieraus lassen sich mannigfache Relationen zwischen den Nullwerten der $\vartheta$-Funktionen herleiten, von denen wir nur die drei folgenden anführen, deren beide ersten aus \Go{\Here-e-3-32-8}{(8)}, \Go{\Here-e-3-32-9}{(9)} fließen, während sich die letzte aus der ersten Gleichung \Go{\Here-e-3-32-11}{(11)} ergibt, wenn man $\omega$ durch $\omega{:}2$ ersetzt und $u = 1/4$ annimmt und berücksichtigt, daß $\vartheta_{11}(1/4) = \vartheta_{10}(1/4)$ ist.
\Weq{e-3-32-17}{17}{\begin{aligned}
\sqrt{\vartheta_{00}\vartheta_{01}} &= \vartheta_{01}(0, 2\omega), \\
\sqrt{\vartheta_{00}\vartheta_{10}} &= \frac{1}{\sqrt{2}}\vartheta_{10}\left(0, \frac{\omega}{2}\right), \\
\sqrt{\vartheta_{01}\vartheta_{10}} &= \vartheta_{10}\left(\frac{1}{4}, \frac{\omega}{2}\right).
\end{aligned}}

Diese Formeln sind darum von Interesse, weil sie die Quadratwurzeln als eindeutige Funktionen von $\omega$ darstellen.

\NFolio{3}{108}Wir machen von der Transformation zweiter Ordnung noch eine Anwendung auf den Beweis einer Formel, die für die Transformation ungerader Ordnung notwendig ist.

Wir ersetzen in der zweiten Gleichung \Go{\Here-e-3-32-10}{(10)} $\omega$ durch $2\omega$, also:
\[2\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega) = \vartheta_{10}\vartheta_{10}(u).\]

Hiermit multiplizieren wir die zweite Gleichung \Go{\Here-e-3-32-11}{(11)}, so daß wir erhalten
\[2\vartheta_{01}(0,\,2\omega)\vartheta_{01}(2u,\,2\omega)\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega)
= \vartheta_{10}\vartheta_{10}(u)\vartheta_{00}(u)\vartheta_{01}(u).\]

Dies dividieren wir durch das Produkt der beiden Gleichungen \Go{\Here-e-3-32-7}{(7)}, \Go{\Here-e-3-32-8}{(8)}:
\[2\vartheta_{00}(0,\,2\omega)\vartheta_{10}(0,\,2\omega)\vartheta_{01}(0,\,2\omega)^2 = \vartheta_{10}^2\vartheta_{00}\vartheta_{01}\]
und erhalten
\Weq{e-3-32-18}{18}{\dfrac{\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega)\vartheta_{01}(2u,\,2\omega)}{\vartheta_{00}(0,\,2\omega)\vartheta_{10}(0,\,2\omega)\vartheta_{01}(0,\,2\omega)} = \dfrac{\vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{01}(u)}{\vartheta_{00}\vartheta_{10}\vartheta_{01}}.}

Wenn nun $n$ irgend eine \emph{ungerade} ganze Zahl bedeutet, so bleibt die Funktion
\[\vartheta_{01}\left(\frac{\nu}{n}\right),\]
wenn $\nu$ um ein Vielfaches von $n$ wächst, ungeändert, und folglich ist das Produkt
\[\prod\limits^{\nu}\ \vartheta_{01}\left(\frac{\nu}{n}\right),\]
wenn es über ein volles Restsystem nach dem Modul $n$ genommen wird, unabhängig von der besonderen Wahl dieses Restsystems. Daher ist, da $2\nu$ zugleich mit $\nu$ ein solches Restsystem durchläuft,
\Weq{e-3-32-19}{19}{\prod\limits_{1,\,n-1}^{\nu} \vartheta_{01}\left(\frac{\nu}{n}\right) = \prod\limits_{1,\,n-1}^{\nu} \vartheta_{01}\left(\frac{2\nu}{n}\right).}

Wenn wir also in \Go{\Here-e-3-32-18}{(18)} $u = \nu:n$ setzen, das Produkt bilden und im letzten Faktor der linken Seite von der Formel \Go{\Here-e-3-32-19}{(19)} Gebrauch machen, so ergibt sich, daß das Produkt
\Weq{e-3-32-20}{20}{\dfrac{\displaystyle\prod\limits_{1,\,n-1}^{\nu} \vartheta_{00}\left(\dfrac{\nu}{n}\right)\vartheta_{10}\left(\dfrac{\nu}{n}\right)\vartheta_{01}\left(\dfrac{\nu}{n}\right)}{\vartheta_{00}^{n-1}\vartheta_{10}^{n-1}\vartheta_{01}^{n-1}}}
ungeändert bleibt, wenn $\omega$ durch $2\omega$ ersetzt wird.

\NFolio{3}{109}Die in \Go{\Here-e-3-32-20}{(20)} vorkommenden Werte von $\nu$ lassen sich in Paare anordnen derart:
\[\nu,\ n-\nu, \qquad \nu = 1,\ 2,\ \cdots\ \frac{n-1}{2},\]
und da
\[\begin{aligned}
\vartheta_{00}\left(\frac{\nu}{n}\right) &= \vartheta_{00}\left(\frac{n-\nu}{n}\right), \quad \vartheta_{10}\left(\frac{\nu}{n}\right) = -\vartheta_{10}\left(\frac{n-\nu}{n}\right), \\
\vartheta_{01}\left(\frac{\nu}{n}\right) &= \vartheta_{01}\left(\frac{n-\nu}{n}\right),
\end{aligned}\]
so stimmt \Go{\Here-e-3-32-20}{(20)} bis auf das Vorzeichen überein mit dem Quadrat von
\Weq{e-3-32-21}{21}{\dfrac{\displaystyle\prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\dfrac{\nu}{n}\right)\vartheta_{10}\left(\dfrac{\nu}{n}\right)\vartheta_{01}\left(\dfrac{\nu}{n}\right)}{\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}}.}

Der letzte Quotient, der eine stetige, von Null verschiedene Funktion von $\omega$ ist, solange der imaginäre Teil von $\omega$ positiv ist, bleibt also gleichfalls ungeändert, wenn $\omega$ durch $2\omega$, also auch durch $4\omega$, $8\omega$, $\ldots$ ersetzt wird. Man kann den Wert dieses Ausdruckes dadurch bestimmen, daß man den imaginären Teil von $\omega$ unendlich, also $q=0$ annimmt. Für $q=0$ ist aber (nach \Go{\Here-s-3-25}{\S\,25}):
\[\vartheta_{00}(v) = 1, \quad \vartheta_{01}(v) = 1, \quad \frac{\vartheta_{10}(v)}{\vartheta_{10}} = \cos\pi v,\]
und daher der Wert von \Go{\Here-e-3-32-21}{(21)}:
\Weq{}{22}{\prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{\nu\pi}{n}.}

Da hierin $\nu\pi/n$ kleiner als $\frac{1}{2}\pi$ ist, so hat dieses Produkt einen \emph{positiven Wert}. Es ist aber
\[\cos\frac{\nu\pi}{n} = -\cos\frac{(n-\nu)\pi}{n}\]
und nach Bd.~I, \Go{\Here-s-1-137}{\S\,144} ist
\[2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{\nu\pi}{n} = 1.\]

Dadurch ist die Formel bewiesen:
\Weq{e-3-32-23}{23}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n}\right)\vartheta_{10}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}\right) = \vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

\NFolio{3}{110}Mit Rücksicht auf die Formel Bd.~I, \Go{\Here-s-1-138}{\S\,145}, (3) kann man dieser Relation noch die Form geben:
\Weq{e-3-32-24}{24}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{2\nu}{n}\right)\vartheta_{10}\left(\frac{2\nu}{n}\right)\vartheta_{01}\left(\frac{2\nu}{n}\right) = (-1)^{\frac{n^2-1}{8}} \vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

\WSec{3}{33}{Die Haupttransformationen ungerader Ordnung.}{Die Haupttransformationen ungerader Ordnung.}
Die zuletzt bewiesene Formel ist uns von Nutzen bei der Durchführung der Transformation ungerader Ordnung $n$. Wir betrachten zunächst die \emph{erste Haupttransformation}. Nach \Go{\Here-e-3-27-12}{\S\,27, (12)} ist
\Weq{e-3-33-1}{1}{\vartheta_{11}(nu,\,n\omega)}
eine $\Theta_{11}$-Funktion $n$ter Ordnung von $u$ und $\omega$, und diese läßt sich aus ihren Nullpunkten leicht bilden, deren es im Periodenparallelogramm $n$ gibt. Die Nullpunkte von \Go{\Here-e-3-33-1}{(1)} sind die Werte
\[u = \frac{\nu + \mu n\omega}{n} = \frac{\nu}{n} + \mu\omega,\]
wenn $\nu$ und $\mu$ ganze Zahlen sind, und man erhält alle inkongruenten unter diesen Werten, wenn man $\mu$ festhält und $\nu$ ein volles Restsystem nach dem Modul $n$ durchlaufen läßt. Wir wählen das Restsystem
\[0,\ \pm 1,\ \pm 2,\ \ldots,\ \pm\frac{(n-1)}{2},\]
und erhalten demnach, wenn $C$ einen von $u$ unabhängigen Faktor bedeutet,
\Weq{e-3-33-2}{2}{C\vartheta_{11}(nu,\,n\omega) = \vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n} + u\right)\vartheta_{11}\left(\frac{\nu}{n} - u\right),}
eine Formel, die sich nach \Go{\Here-e-3-22-4}{\S\,22, (4)} in folgender Weise auch durch die Funktionen $\vartheta_{11}(u)$, $\vartheta_{01}(u)$ ausdrücken läßt:
\[C\vartheta_{01}^{n-1}\vartheta_{11}(nu,\,n\omega) = \vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left[\vartheta_{11}^2\left(\frac{\nu}{n}\right)\vartheta_{01}^2(u) - \vartheta_{01}^2\left(\frac{\nu}{n}\right)\vartheta_{11}^2(u)\right].\]

Wir ersetzen $u$ durch
\[u + \frac{1}{2}, \quad u + \frac{\omega}{2}, \quad u + \frac{1+\omega}{2}\]
\NFolio{3}{111}und erhalten aus \Go{\Here-e-3-21-8}{(8) (\S\,21}):
\[C\vartheta_{10}(nu,\,n\omega) = \vartheta_{10}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{10}\left(\frac{\nu}{n} + u\right)\vartheta_{10}\left(\frac{\nu}{n} - u\right),\]
\Weq{e-3-33-3}{3}{\Tight C\vartheta_{01}(nu,\,n\omega) = \vartheta_{01}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{01}\left(\frac{\nu}{n} + u\right)\vartheta_{01}\left(\frac{\nu}{n} - u\right),}
\[\Tight C\vartheta_{00}(nu,\,n\omega) = \vartheta_{00}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n} + u\right)\vartheta_{00}\left(\frac{\nu}{n} - u\right).\]

Daraus aber ergibt sich für $u = 0$ nach der Formel $\vartheta_{11}' = \pi\vartheta_{00}\vartheta_{01}\vartheta_{10}$:
\Weq{}{4}{C \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right) = \sqrt{n}\ \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}\right),\Sic{3x508}}
oder mit Benutzung von \Go{\Here-e-3-32-23}{(23) des vorigen Paragraphen}:
\Weq{}{5}{C\,2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right) = \sqrt{n}\,\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

Das Vorzeichen ergibt sich aus dem Umstande, der aus einer der Formeln \Go{\Here-e-3-33-3}{(3)} folgt, daß $C = 1$ wird für $q = 0$.

Nach dieser Bestimmung von $C$ lassen sich die Formeln \Go{\Here-e-3-33-2}{(2)}, \Go{\Here-e-3-33-3}{(3)} so schreiben:
\Weq{e-3-33-6}{6}{\sqrt{n}\,\vartheta_{11}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{11}\left(\frac{\nu}{n}+u\right)\vartheta_{11}\left(\frac{\nu}{n}-u\right).}
\Weq{e-3-33-7}{7}{\Tight \sqrt{n}\,\vartheta_{10}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{10}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}+u\right)\vartheta_{01}\left(\frac{\nu}{n}-u\right).}
\Weq{e-3-33-8}{8}{\Tight \sqrt{n}\,\vartheta_{01}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{01}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}+u\right)\vartheta_{01}\left(\frac{\nu}{n}-u\right).\Sic{3x509}}
\Weq{e-3-33-9}{9}{\Tight \sqrt{n}\,\vartheta_{00}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{00}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{00}\left(\frac{\nu}{n}+u\right)\vartheta_{00}\left(\frac{\nu}{n}-u\right).}

\NextFolio{3}{112}\WSec{3}{34}{Die Funktionen $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$.}{Die Funktionen η(ω), f(ω), f₁(ω), f₂(ω).}
Es sind bereits im \Go{\Here-s-3-24}{\S\,24} die Funktionen $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$,
$f_2(\omega)$ erwähnt, die sich dort als einwertige Funktionen von $\omega$ bei der
Darstellung der $\vartheta$-Funktionen durch unendliche Produkte fast von selbst
einstellten, die sich aber nicht ergaben bei der zweiten Darstellung durch unendliche
Reihen. Damit im Zusammenhange steht ein bemerkenswerter Umstand, daß viele unserer
Formeln, z.\,B. die zur Transformation zweiter Ordnung gehörigen \Go{\Here-e-3-32-17}{(17), \S\,32} oder die
Formel \Go{\Here-e-3-32-23}{(23), \S\,32}, leicht verifiziert werden können durch die unendlichen Produkte,
dagegen schwer oder gar nicht durch die unendlichen Reihen. Darum war es für uns von
Interesse, diese Resultate ohne die Benutzung des einen oder anderen dieser Ausdrücke
aus der Transformationstheorie herzuleiten, und ebenso sollen nun auch aus dieser
Quelle die Funktionen $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ und
ihre Grundeigenschaften gewonnen werden.

Die Formel \Go{\Here-e-3-33-6}{(6) des vorigen Paragraphen} ergibt für $n=3$:
\[\sqrt{3}\,\vartheta_{11}(3u,\,3\omega)\,\vartheta_{00}\,\vartheta_{10}\,\vartheta_{01}
= 2\,\vartheta_{11}\!\left(\tfrac{1}{3}\right)\vartheta_{11}(u)\,
\vartheta_{11}\!\left(\tfrac{1}{3}+u\right)\vartheta_{11}\!\left(\tfrac{1}{3}-u\right),\]
und wenn man differentiiert und dann $u=0$ setzt nach (4):
\[3\sqrt{3}\,\vartheta'_{11}(0,\,3\omega) = 2\pi\,\vartheta_{11}\!\left(\tfrac{1}{3}\right)^3,\]
oder indem man $\omega$ durch $\dfrac{\omega}{3}$ ersetzt,
\[3\sqrt{3}\,\vartheta'_{11} = 2\pi\left[\vartheta_{11}\!\left(\tfrac{1}{3},\,\tfrac{\omega}{3}\right)\right]^3.\]

Setzt man also
\Weq{e-3-34-1}{1}{\eta(\omega) = \frac{1}{\sqrt{3}}\,\vartheta_{11}\!\left(\frac{1}{3},\,\frac{\omega}{3}\right),}
so folgt in der Bezeichnung übereinstimmend mit \Go{\Here-e-3-24-9}{\S\,24 (9)}:
\Weq{e-3-34-2}{2}{\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{01}\,\vartheta_{10} = 2\pi\,\eta(\omega)^3}
und aus \Go{\Here-e-3-25-4}{\S\,25, (4)} erhält man für $\eta(\omega)$ die Reihenentwickelung
\Weq{e-3-34-3}{3}{\eta(\omega) = q^{\frac{1}{12}} \sum\limits_{-\infty,\,\infty}^{\nu} (-1)^{\nu}\, q^{3\nu^2+\nu}.}

Die Funktion $\eta(\omega)$ ist für ein rein imaginäres $\omega$ (reelles $q$) \emph{reell},
und für ein unendlich großes $\omega$ (d.\,h. verschwindendes $q$) ist
\[q^{-\frac{1}{12}}\,\eta(\omega) = 1.\]

\NFolio{3}{113}Hiernach findet man, wenn man in \Go{\Here-e-3-34-2}{(2)} die Formeln \Go{\Here-e-3-31-6}{\S\,31, (6)}, \Go{\Here-e-3-31-11}{(11)}
anwendet, für die linearen Fundamentaltransformationen von
$\eta(\omega)$
\Weq{e-3-34-4}{4}{\eta(\omega+1) = e^{\frac{\pi i}{12}}\eta(\omega),}
\Weq{e-3-34-5}{5}{\Tight \eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\,\eta(\omega),}
von denen die erste auch unmittelbar aus der Reihendarstellung
\Go{\Here-e-3-34-3}{(3)} folgt, während die zweite nicht so leicht durch direkte
Umformung der Reihen bewiesen werden kann.

Wir gehen über zur Betrachtung der beiden Haupttransformationen
zweiter Ordnung der $\eta$-Funktion.

Aus \Go{\Here-e-3-32-11}{\S\,32, (11)} erhält man durch Differentiation und Nullsetzen
von $u$
\[2\vartheta_{01}(0, 2\omega)\eta(2\omega)^3 = \vartheta_{10}\eta(\omega)^3,\]
also wenn man ins Quadrat erhebt und \Go{\Here-e-3-32-8}{\S\,32, (8)} anwendet:
\[4\vartheta_{00}\vartheta_{10}\vartheta_{01}\eta(2\omega)^6 = \vartheta_{10}^3\eta(\omega)^6,\]
und mit Anwendung von \Go{\Here-e-3-34-2}{(2)} und Ausziehen der Kubikwurzel:
\Weq{e-3-34-6}{6}{2\eta(2\omega)^2 = \vartheta_{10}\eta(\omega).}

Ersetzt man in \Go{\Here-e-3-34-6}{(6)} $\omega$ durch $\dfrac{\omega}{2}$, so folgt
\[2\eta(\omega)^2 = \vartheta_{10}\left(0, \frac{\omega}{2}\right)\eta\left(\frac{\omega}{2}\right),\]
und wenn man quadriert und die Formel \Go{\Here-e-3-32-9}{\S\,32 (9)} anwendet:
\[2\eta(\omega)^4 = \eta\left(\frac{\omega}{2}\right)^2\vartheta_{00}\vartheta_{10}.\]

Multipliziert man beiderseits mit $\vartheta_{01}$, so folgt
nach \Go{\Here-e-3-34-2}{(2)}:
\Weq{e-3-34-7}{7}{\eta\left(\frac{\omega}{2}\right)^2 = \vartheta_{01}\eta(\omega)}
und durch Verwandlung von $\omega$ in $\omega+1$ [\Go{\Here-e-3-34-4}{(4)} und \Go{\Here-e-3-31-6}{\S\,31,
(6)}]:
\Weq{e-3-34-8}{8}{e^{-\frac{\pi i}{12}}\eta\left(\frac{\omega+1}{2}\right)^2 = \vartheta_{00}\eta(\omega).}

\NFolio{3}{114}Hiernach führen wir die drei Funktionen ein:
\Weq{e-3-34-9}{9}{\begin{aligned}
f(\omega) &= \frac{e^{-\frac{\pi i}{24}}\eta\left(\dfrac{\omega+1}{2}\right)}{\eta(\omega)},\\
f_1(\omega) &= \frac{\eta\left(\dfrac{\omega}{2}\right)}{\eta(\omega)},\\
f_2(\omega) &= \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)}.
\end{aligned}}

Dann ist nach \Go{\Here-e-3-34-6}{(6)}, \Go{\Here-e-3-34-7}{(7)}, \Go{\Here-e-3-34-8}{(8)}
\Weq{e-3-34-10}{10}{\begin{aligned}
\vartheta_{00} &= \eta(\omega)f(\omega)^2,\\
\vartheta_{01} &= \eta(\omega)f_1(\omega)^2,\\
\vartheta_{10} &= \eta(\omega)f_2(\omega)^2,
\end{aligned}}
und aus \Go{\Here-e-3-34-8}{(8)} und \Go{\Here-e-3-34-9}{(9)} folgt, daß $f(\omega)$, $f_1(\omega)$,
$f_2(\omega)$ für ein rein imaginäres $\omega$ reell und positiv
sind. \Go{\Here-e-3-34-10}{(10)} stimmt überein mit \Go{\Here-e-3-24-10}{\S\,24, (10)}, und die dort
eingeführten Funktionen $f$, $f_1$, $f_2$ sind dieselben wie
diese. Aus \Go{\Here-e-3-34-10}{(10)} folgen aber leicht die Relationen [\Go{\Here-e-3-34-2}{(2)} und
\Go{\Here-e-3-21-14}{\S\,21 (14)}]:
\Weq{e-3-34-11}{11}{\begin{aligned}
f(\omega)^8 &= f_1(\omega)^8 + f_2(\omega)^8,\\
\sqrt{2} &= f(\omega)f_1(\omega)f_2(\omega).
\end{aligned}}

Mit Hilfe dieser Formeln kann man durch Quadratwurzeln jede der
drei Funktionen $f(\omega)^8$, $f_1(\omega)^8$, $f_2(\omega)^8$
durch jede andere ausdrücken. Dazu führt die aus \Go{\Here-e-3-34-11}{(11)} fließende
Formel:
\Weq{e-3-34-12}{12}{\begin{aligned}
{[f_1(\omega)^8 - f_2(\omega)^8]^2} &= f(\omega)^{16} - \frac{64}{f(\omega)^8},\\
{[f(\omega)^8+f_2(\omega)^8]^2} &= f_1(\omega)^{16} + \frac{64}{f_1(\omega)^8},\\
{[f(\omega)^8+f_1(\omega)^8]^2} &= f_2(\omega)^{16} + \frac{64}{f_2(\omega)^8}.
\end{aligned}}

Für die \emph{linearen Fundamentaltransformationen} der Funktionen $f$
erhält man zunächst aus \Go{\Here-e-3-34-4}{(4)} und \Go{\Here-e-3-34-9}{(9)}:
\Weq{e-3-34-13}{13}{\begin{aligned}
f(\omega+1) &= e^{-\frac{\pi i}{24}}f_1(\omega),\\
f_1(\omega+1) &= e^{-\frac{\pi i}{24}}f(\omega),\\
f_2(\omega+1) &= e^{\frac{\pi i}{12}}f_2(\omega).
\end{aligned}}

\NFolio{3}{115}Ferner ergibt sich aus \Go{\Here-e-3-34-5}{(5)} und den beiden letzten Gleichungen \Go{\Here-e-3-34-9}{(9)}:
\Weq{e-3-34-14}{14}{f_1\!\left(-\frac{1}{\omega}\right) = f_2(\omega), \qquad f_2\!\left(-\frac{1}{\omega}\right) = f_1(\omega),}
und wenn man hiervon in der zweiten Gleichung \Go{\Here-e-3-34-11}{(11)} Gebrauch macht:
\Weq{e-3-34-15}{15}{f\!\left(-\frac{1}{\omega}\right) = f(\omega).}

Für die Transformation \emph{zweiter Ordnung} folgt unmittelbar aus den beiden letzten Gleichungen \Go{\Here-e-3-34-9}{(9)}:
\Weq{e-3-34-16}{16}{f_1(2\,\omega) f_2(\omega) = \sqrt{2},}
woraus sich noch durch Anwendung von \Go{\Here-e-3-34-12}{(12)} ergibt:
\Weq{e-3-34-17}{17}{f_2(\omega)^4\left[f(2\,\omega)^8 + f_2(2\,\omega)^8\right] = 2\left[f(\omega)^8 + f_1(\omega)^8\right].}

Setzt man in \Go{\Here-e-3-34-16}{(16)} nach \Go{\Here-e-3-34-13}{(13)}, \Go{\Here-e-3-34-14}{(14)}
\[\begin{aligned}
f_1(2\,\omega) &= e^{-\frac{\pi i}{24}} f(2\,\omega - 1),\\
f_2(\omega) &= e^{\frac{\pi i}{24}} f\!\left(1 - \frac{1}{\omega}\right),
\end{aligned}\]
so ergibt sich:
\[f\!\left(1 - \frac{1}{\omega}\right) f(2\,\omega - 1) = \sqrt{2},\]
und indem man $2\,\omega - 1$ gleich einem neuen $\omega$ setzt:
\Weq{e-3-34-18}{18}{f(\omega) f\!\left(\frac{\omega - 1}{\omega + 1}\right) = \sqrt{2}.}

Ersetzt man in \Go{\Here-e-3-34-16}{(16)} $\omega$ durch $\dfrac{\omega}{2}$ und $\dfrac{\omega+1}{2}$, so folgt:
\Weq{e-3-34-19}{19}{\begin{aligned}
f_1(\omega) f_2\!\left(\frac{\omega}{2}\right) &= \sqrt{2}, \\
f(\omega) f_2\!\left(\frac{\omega + 1}{2}\right) &= e^{\frac{\pi i}{24}} \sqrt{2}.
\end{aligned}}

Wir stellen endlich noch für ein ungerades $n$ die Formeln für die Haupttransformation $n$ter Ordnung der Funktionen $\eta$, $f$ auf. Für $\eta(n\,\omega)$ ergibt sich leicht, wenn man in den Formeln \Go{\Here-e-3-33-6}{(6), \S\,33} nach der Differentiation $u = 0$ setzt, und die dritte Wurzel zieht:
\Weq{e-3-34-20}{20}{\sqrt{n}\,\eta(n\,\omega)\,\eta(\omega)^{\frac{n-3}{2}} = \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\!\left(\frac{\nu}{n}\right).}

\NFolio{3}{116}Setzt man ferner $u = 0$ in \Go{\Here-e-3-33-7}{(7)}, \Go{\Here-e-3-33-8}{(8)}, \Go{\Here-e-3-33-9}{(9), \S\,33}, benutzt alsdann die Relationen \Go{\Here-e-3-34-10}{(10)} und \Go{\Here-e-3-34-20}{(20)} und zieht die Quadratwurzel, so findet sich
\Weq{e-3-34-21}{21}{\begin{aligned}
f(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\!\left(\frac{\nu}{n}\right), \\
f_1(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f_1(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{01}\!\left(\frac{\nu}{n}\right), \\
f_2(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f_2(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{10}\!\left(\frac{\nu}{n}\right).
\end{aligned}}

Die Vorzeichen ergeben sich hier aus der Annahme eines unendlich kleinen $q$.

\WSec{3}{35}{Die Weierstrasssche $\sigma$-Funktion.}{Die Weierstrasssche σ-Funktion.}
Durch die allgemeine lineare Substitution
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \alpha\delta - \beta\gamma = 1,\]
angewandt auf die Variablen $\omega_1$, $\omega_2$, geht jede $t$-Funktion wieder in eine $t$-Funktion über, wobei die Charakteristik sich geändert hat. Ist $(g_1, g_2)$ die Charakteristik der ursprünglichen, $(g_1', g_2')$ die der transformierten Funktion, so ist nach \Go{\Here-e-3-27-11}{\S\,27, (11)}
\[(g_1, g_2) = (\delta g_1' - \beta g_2' - \beta\delta,\ -\gamma g_1' + \alpha g_2' - \alpha\gamma).\]

Löst man die beiden darin enthaltenen linearen Gleichungen für $g_1'$, $g_2'$ auf und beachtet, daß $\alpha\beta(\gamma+\delta+1)$, $\gamma\delta(\alpha+\beta+1)$ notwendig gerade Zahlen sind, und daß eine Charakteristik sich nicht ändert, wenn sich ihre Elemente um Vielfache von 2 ändern, so kann man dafür auch setzen:
\Weq{e-3-35-1}{1}{(g_1', g_2') = (\alpha g_1 + \beta g_2 + \alpha\beta,\ \gamma g_1 + \delta g_2 + \gamma\delta).}

Die $\vartheta$-Funktionen gehen also, abgesehen von Exponentialfaktoren, ineinander über. Von Wichtigkeit ist es aber, eine Funktion zu bilden, die den linearen Transformationen gegenüber \emph{absolut invariant} ist, und eine solche Funktion ist die von Weierstrass in die Theorie eingeführte $\sigma$-Funktion, zu deren Definition wir jetzt übergehen.

Wenn wir die Formel \Go{\Here-e-3-35-1}{(1)} auf die vier Hauptcharakteristiken. $(0, 0)$, $(0, 1)$, $(1, 0)$, $(1, 1)$ anwenden, so gehen diese der Reihe
\NFolio{3}{117}nach über in $(\alpha\beta, \gamma\delta)$, $[(\alpha+1)\beta, (\gamma+1)\delta]$, $[\alpha(\beta+1), \gamma(\delta+1)]$, $[(\alpha+1)(\beta+1)-1,\ (\gamma+1)(\delta+1)-1)=(1,1)]$\Sic{3x510}.
Es bleibt also nur die letzte Charakteristik $(1,1)$ bei allen linearen Transformationen ungeändert, da weder $\alpha$ und $\beta$ noch $\gamma$ und $\delta$ zugleich gerade Zahlen sein können. Es sei also $t(u, \omega_1, \omega_2)$ eine $t$-Funktion von der Charakteristik $(1,1)$, die nach \Go{\Here-e-3-17-12}{\S\,17, (12)} für $u = 0$ verschwinden muß.

Ist
\[(\omega_1', \omega_2') = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} (\omega_1, \omega_2),\]
so sind nach unserem Transformationsprinzip
\[t(u, \omega_1, \omega_2) \quad \text{und} \quad t(u, \omega_1', \omega_2')\]
verwandte $T$-Funktionen erster Ordnung, und folglich ist, wenn $C$, $\lambda$, $\mu$ von $u$ unabhängige Größen sind,
\Weq{e-3-35-2}{2}{t(u,\omega_1',\omega_2') = C e^{\lambda u^2 + \mu u} t(u,\omega_1.\omega_2).}

Es ergibt sich hieraus durch logarithmische Differentiation
\Weq{e-3-35-3}{3}{2\lambda u + \mu = \frac{d\log t(u,\omega_1',\omega_2')}{du} - \frac{d\log t(u,\omega_1,\omega_2)}{du}.}
Nun ist, wenn wir nach Potenzen von $u$ nach dem Taylorschen Lehrsatz entwickeln und mit $t'$, $t''$, $t'''$ die erste, zweite, dritte Derivierte von $t$ nach $u$ für $u = 0$ bezeichnen,
\[\frac{d\log t(u,\omega_1,\omega_2)}{du} = \frac{1}{u} + \frac{t''}{2t'} + u\left(\frac{t'''}{3t'} - \frac{t''^2}{4t'^2}\right) + \cdots,\]
woraus sich durch Vergleichung mit \Go{\Here-e-3-35-3}{(3)} ergibt, daß $\lambda$ und $\mu$ in die Form gesetzt werden können:
\[\begin{aligned}
\lambda &= \varphi(\omega_1',\omega_2') - \varphi(\omega_1,\omega_2),\\
\mu &= \psi(\omega_1',\omega_2') - \psi(\omega_1,\omega_2),
\end{aligned}\]
worin
\Weq{}{4}{\varphi(\omega_1,\omega_2) = \frac{t'''}{6t'} - \frac{t''^2}{8t'^2}, \qquad \psi(\omega_1,\omega_2) = \frac{t''}{2t'}.}

Bestimmt man ferner noch den Faktor $C$ in \Go{\Here-e-3-35-2}{(2)} durch den speziellen Wert $u = 0$, so folgt
\Weq{}{5}{C = \frac{t'(\omega_1',\omega_2')}{t'(\omega_1,\omega_2)}.}

Hiernach läßt sich die Formel \Go{\Here-e-3-35-2}{(2)} in folgendem Lehrsatz aussprechen:

\emph{Die Funktion}
\Weq{e-3-35-6}{6}{\sigma(u,\omega_1,\omega_2) = e^{-u^2\left(\frac{t'''}{6t'} - \frac{t''^2}{8t'^2}\right) - u\,\frac{t''}{2t'}} \frac{t(u,\omega_1,\omega_2)}{t'}}
\NFolio{3}{118}\emph{bleibt ungeändert, wenn man $\omega_1$, $\omega_2$ durch $\omega_1'$, $\omega_2'$ ersetzt, d.\,h. wenn man irgend eine lineare Transformation anwendet, oder:}
\Weq{e-3-35-7}{7}{\sigma(u,\omega_1',\omega_2') = \sigma(u,\omega_1,\omega_2).}

Die durch \Go{\Here-e-3-35-6}{(6)} definierte Funktion bleibt, wie eine einfache Rechnung zeigt, ungeändert, wenn man $t$ durch irgend eine verwandte $t$-Funktion ersetzt.

Die Funktion $t(u)$ hat nach Voraussetzung die Charakteristik $(1,1)$ und ihre Nullpunkte sind also kongruent mit 0. Demnach hat $t(-u)$ dieselben Nullpunkte und daher auch denselben Charakter wie $t(u)$. Beide Funktionen unterscheiden sich also nur durch einen Exponentialfaktor voneinander, und es ergibt sich leicht, wenn man einen konstanten Faktor aus $u = 0$ bestimmt:
\[t(-u) = -e^{2\pi i \mu u} t(u),\]
worin $\mu$ eine Konstante ist.

Differentiiert man diese Gleichung zweimal nach $u$ und setzt dann $u = 0$, so folgt
\[2\pi i \mu = -\frac{t''}{t'},\]
und daraus ergibt sich nach \Go{\Here-e-3-35-6}{(6)}, daß die Funktion $\sigma(u)$ der Bedingung
\Weq{e-3-35-8}{8}{\sigma(-u) = -\sigma(u)}
genügt, also eine \emph{ungerade} Funktion von $u$ ist.

Da $\sigma(u)$ eine $t$-Funktion erster Ordnung ist, so genügt es den beiden Bedingungen:
\[\begin{aligned}
\sigma(u+\omega_1) &= c_1 e^{\eta_1(2u+\omega_1)} \sigma(u),\\
\sigma(u+\omega_2) &= c_2 e^{\eta_2(2u+\omega_2)} \sigma(u),
\end{aligned}\]
worin $c_1$, $c_2$, $\eta_1$, $\eta_2$ Konstanten sind. Die Funktion $\sigma(u)$ verschwindet für $u = 0$, aber nicht für $u = \frac{1}{2}\omega_1$, $u = \frac{1}{2}\omega_2$, und wenn man also in den vorstehenden Formeln $u = -\frac{1}{2}\omega_1$, $-\frac{1}{2}\omega_2$ setzt, so ergibt sich nach \Go{\Here-e-3-35-8}{(8)} $c_1 = -1$, $c_2 = -1$, also die Formeln:
\Weq{e-3-35-9}{9}{\begin{aligned}
\sigma(u+\omega_1) &= -e^{\eta_1(2u+\omega_1)} \sigma(u), \\
\sigma(u+\omega_2) &= -e^{\eta_2(2u+\omega_2)} \sigma(u).
\end{aligned}}
Die hierdurch eingeführten $\eta_1$, $\eta_2$ sind Funktionen von $\omega_1$, $\omega_2$, die nach der Relation \Go{\Here-e-3-17-10}{\S\,17, (10)} (worin $\pi i a_1$, $\pi i a_2$, $m$ durch $-\eta_1$, $-\eta_2$, $1$ zu ersetzen ist) die Gleichung befriedigen:
\Weq{e-3-35-10}{10}{\eta_1 \omega_2 - \eta_2 \omega_1 = \pi i.}

\NFolio{3}{119}Durch wiederholte Anwendung von \Go{\Here-e-3-35-9}{(9)} ergibt sich, wenn $a$, $b$ ganze Zahlen sind [vgl. \Go{\Here-e-3-17-16}{\S\,17, (16)}]:
\Weq{e-3-35-11}{11}{\sigma(u+a\omega_1+b\omega_2) = (-1)^{a+b+ab}\,e^{(a\eta_1+b\eta_2)(2u+a\omega_1+b\omega_2)}\,\sigma(u).}

Wenn man die Funktion $\sigma(u)$, wie sie durch die Formel \Go{\Here-e-3-35-6}{(6)} gegeben ist, nach Potenzen von $u$ entwickelt, so findet sich, daß nicht nur die zweite, sondern auch die dritte Potenz von $u$ in der Entwickelung nicht vorkommt, und man hat also:
\Weq{e-3-35-12}{12}{\sigma(0)=0,\quad \sigma'(0)=1,\quad \sigma''(0)=0,\quad \sigma'''(0)=0.}

Wenn auf $\omega_1, \omega_2$ eine lineare Substitution
\Weq{e-3-35-13}{13}{(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2)}
angewendet wird, so erfahren die Größen $\eta_1, \eta_2$ die entsprechende Substitution
\Weq{e-3-35-14}{14}{(\eta_1', \eta_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\eta_1, \eta_2),}
wie man unmittelbar aus den Relationen \Go{\Here-e-3-35-7}{(7)} und \Go{\Here-e-3-35-11}{(11)} folgert.

Differentiiert man die Formeln \Go{\Here-e-3-35-9}{(9)} logarithmisch nach $u$, so folgt
\Weq{}{15}{\begin{aligned}
\frac{\sigma'(u+\omega_1)}{\sigma(u+\omega_1)} &= \frac{\sigma'(u)}{\sigma(u)} + 2\eta_1,\\
\frac{\sigma'(u+\omega_2)}{\sigma(u+\omega_2)} &= \frac{\sigma'(u)}{\sigma(u)} + 2\eta_2,
\end{aligned}}
und indem man in der ersten $u=-\dfrac{\omega_1}{2}$, in der zweiten $u=-\dfrac{\omega_2}{2}$ setzt, und beachtet, daß $\sigma(u)$ eine ungerade und folglich $\sigma'(u)$ eine gerade Funktion von $u$ ist:
\Weq{e-3-35-16}{16}{\eta_1 = \frac{\sigma'\left(\dfrac{\omega_1}{2}\right)}{\sigma\left(\dfrac{\omega_1}{2}\right)}.\quad \eta_2 = \frac{\sigma'\left(\dfrac{\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_2}{2}\right)}.\Sic{3x511}}

\WSec{3}{36}{Die Funktionen $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$.}{Die Funktionen σ₀₀, σ₀₁, σ₁₀.}
Es bleibt uns noch übrig, die analogen Resultate für die übrigen Charakteristiken zu gewinnen. Wir gehen aus von der folgenden Bemerkung: Sind $x_1, x_2$; $y_1, y_2$ irgend zwei Paare von Größen, welche durch dieselbe lineare Substitution $S$ in $x_1', x_2'$; $y_1', y_2'$ transformiert werden, ist also:
\[\Folio{3}{120}(x_1', x_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(x_1, x_2); \quad (y_1', y_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(y_1, y_2),\]
so ist auch
\[x_1 y_2 - x_2 y_1 = x_1' y_2' - x_2' y_1',\]
wie aus der Multiplikation der Determinanten hervorgeht. Demnach ist, was auch $x_1, x_2$ sei, nach \Go{\Here-e-3-35-7}{(7), \S\,35}:
\Weq{}{1}{\sigma(u + x_2\omega_1 - x_1\omega_2,\ \omega_1, \omega_2) = \sigma(u + x_2'\omega_1' - x_1'\omega_2',\ \omega_1', \omega_2').}

Diese Funktion ändert sich der Formel \Go{\Here-e-3-35-11}{(11) des vorigen Paragraphen} gemäß, wenn $x_1, x_2$ um ganze Zahlen geändert werden. Diese Änderung kann man aber vermeiden, wenn man statt dessen die Funktion
\[e^{-2(\eta_1 x_2 - \eta_2 x_1)u}\, \frac{\sigma(u + x_2\omega_1 - x_1\omega_2)}{\sigma(x_2\omega_1 - x_1\omega_2)}\]
betrachtet, die wir (für den Augenblick) mit $\sigma(u, x_1, x_2, \omega_1, \omega_2)$ bezeichnen wollen. Diese Funktion genügt den Bedingungen:
\Weq{e-3-36-2}{2}{\sigma(u, x_1', x_2', \omega_1', \omega_2') = \sigma(u, x_1, x_2, \omega_1, \omega_2),}
\Weq{}{3}{\Tight \begin{aligned}
\sigma(u, x_1+1, x_2, \omega_1, \omega_2) &= \sigma(u, x_1, x_2, \omega_1, \omega_2),\\
\sigma(u, x_1, x_2+1, \omega_1, \omega_2) &= \sigma(u, x_1, x_2, \omega_1, \omega_2),
\end{aligned}}
\Weq{e-3-36-4}{4}{\Tight \begin{aligned}
\sigma(u+\omega_1) &= -e^{-2\pi i x_1}\,e^{\eta_1(2u+\omega_1)}\,\sigma(u),\\
\sigma(u+\omega_2) &= -e^{-2\pi i x_2}\,e^{\eta_2(2u+\omega_2)}\,\sigma(u),
\end{aligned}}
\emph{und bleibt also ungeändert, wenn $x_1$ und $x_2$ um ganze Zahlen geändert werden.}

Indem wir uns nun wieder auf die Hauptcharakteristiken beschränken, setzen wir $(x_1, x_2) = \left(-\dfrac{1}{2}, \dfrac{1}{2}\right), \left(0, \dfrac{1}{2}\right), \left(-\dfrac{1}{2}, 0\right)$ und erhalten so die folgenden drei Funktionen:
\Weq{e-3-36-5}{5}{\begin{aligned}
\sigma_{00}(u) &= \sigma\left(u, -\frac{1}{2}, \frac{1}{2}, \omega_1, \omega_2\right) = e^{-(\eta_1+\eta_2)u}\,\frac{\sigma\left(u+\dfrac{\omega_1+\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_1+\omega_2}{2}\right)},\\
\sigma_{10}(u) &= \sigma\left(u, 0, \frac{1}{2}, \omega_1, \omega_2\right) = e^{-\eta_1 u}\,\frac{\sigma\left(u+\dfrac{\omega_1}{2}\right)}{\sigma\left(\dfrac{\omega_1}{2}\right)},\\
\sigma_{01}(u) &= \sigma\left(u, -\frac{1}{2}, 0, \omega_1, \omega_2\right) = e^{-\eta_2 u}\,\frac{\sigma\left(u+\dfrac{\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_2}{2}\right)},
\end{aligned}}
\NFolio{3}{121}und die Funktion $\sigma(u)$ selbst kann entsprechend auch mit $\sigma_{11}(u)$ bezeichnet werden.

Für diese Funktionen ergeben sich nach \Go{\Here-e-3-36-4}{(4)} die charakteristischen Periodengleichungen
\Weq{}{6}{\begin{aligned}
\sigma_{g_1,g_2}(u+\omega_1) &= (-1)^{g_1}\,e^{\eta_1(2u+\omega_1)}\,\sigma_{g_1,g_2}(u),\\
\sigma_{g_1,g_2}(u+\omega_2) &= (-1)^{g_2}\,e^{\eta_2(2u+\omega_2)}\,\sigma_{g_1,g_2}(u),\\
\sigma_{g_1,g_2}(u+a\omega_1+b\omega_2) &= (-1)^{g_1 a+g_2 b+ab}\,e^{(a\eta_1+b\eta_2)(2u+a\omega_1+b\omega_2)}\,\sigma_{g_1,g_2}(u).
\end{aligned}}

Durch Anwendung einer linearen Transformation werden die drei Funktionen $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ untereinander permutiert, wie die Formel \Go{\Here-e-3-36-2}{(2)} lehrt [oder \Go{\Here-e-3-35-1}{\S\,35, (1)}]. Je nach dieser Permutation zerfallen die linearen Transformationen in sechs \emph{Klassen}, deren erste alle die Transformationen umfaßt, die die Funktionen $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ ungeändert lassen. Diese sind dadurch charakterisiert, daß $\alpha, \delta$ ungerade, $\beta, \gamma$ gerade Zahlen sind, was wir kurz so schreiben:
\[\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{2}.\]

Hiernach sind die sechs Klassen der linearen Transformationen folgendermaßen zu charakterisieren:
\Weq{e-3-36-7}{7}{\begin{aligned}
&\text{I.}\quad \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{2}\quad (00, 01, 10),\\
&\text{II.}\quad \text{\dito} \equiv \begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix} \quad \text{\dito}\quad (00, 10, 01),\\
&\text{III.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 1\\ -1, & 0\end{pmatrix} \quad \text{\dito}\quad (10, 00, 01),\\
&\text{IV.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix} \quad \text{\dito}\quad (10, 01, 00),\\
&\text{V.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix} \quad \text{\dito}\quad (01, 00, 10),\\
&\text{VI.}\quad \text{\dito} \equiv \begin{pmatrix}0, & 1\\ -1, & 1\end{pmatrix} \quad \text{\dito}\quad (01, 10, 00),
\end{aligned}}
wo in der letzten Kolumne die jedesmalige Permutation der Charakteristiken 00, 01, 10 aufgeführt ist.

Die Transformationen der ersten Klasse bilden eine in der Gruppe \emph{aller} linearen Substitutionen enthaltene Gruppe $\mathfrak{A}$, also einen Teiler der Gruppe $\mathfrak{L}$ (\Go{\Here-s-3-28}{\S\,28}). Setzen wir
\[\Folio{3}{122}\alpha_1 = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}, \quad \alpha_2 = \begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}, \quad \alpha_3 = \begin{pmatrix}1, & 1\\ -1, & 0\end{pmatrix},\]
\[\Tight \alpha_4 = \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix}, \quad \alpha_5 = \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix}, \quad \alpha_6 = \begin{pmatrix}0, & 1\\ -1, & 1\end{pmatrix},\]
so sind $\alpha_1\mathfrak{A},\Br  \alpha_2\mathfrak{A},\Br  \alpha_3\mathfrak{A},\Br  \alpha_4\mathfrak{A},\Br  \alpha_5\mathfrak{A},\Br  \alpha_6\mathfrak{A}$ die Nebengruppen zu $\mathfrak{A}$ und es ist
\[\mathfrak{L} = \alpha_1\mathfrak{A} + \alpha_2\mathfrak{A} + \alpha_3\mathfrak{A} + \alpha_4\mathfrak{A} + \alpha_5\mathfrak{A} + \alpha_6\mathfrak{A}\]
und $\mathfrak{A}$ ist ein Teiler von $\mathfrak{L}$ vom endlichen Index 6:
\[(\mathfrak{L}, \mathfrak{A}) = 6 \quad (\text{Bd.~II}, \ \S\,2).\]

Die Gesamtheit $\alpha_1\mathfrak{A} + \alpha_2\mathfrak{A}$ ist ebenfalls eine Gruppe $\mathfrak{A}'$, und es ist
\[\mathfrak{L} = \alpha_1\mathfrak{A}' + \alpha_3\mathfrak{A}' + \alpha_4\mathfrak{A}'
\Sic{3x512}\]
und $(\mathfrak{L}, \mathfrak{A}') = 3$.

\emph{So wie sämtliche lineare Transformationen aus den beiden Fundamentaltransformationen, so lassen sich die Transformationen der ersten Klasse aus wiederholter Anwendung von}
\[\begin{pmatrix}1, & 0\\ 2, & 1\end{pmatrix}, \quad \begin{pmatrix}1, & 2\\ 0, & 1\end{pmatrix}, \quad \begin{pmatrix}-1, & 0\\ 0, & -1\end{pmatrix}\]
\emph{ableiten, was sich auf dem Wege des \Go{\Here-s-3-30}{\S\,30} beweisen läßt.}

\WSec{3}{37}{Darstellung der $\sigma$-Funktionen durch $\vartheta$-Funktionen.}{Darstellung der σ-Funktionen durch ϑ-Funktionen.}
Um die Funktion $\sigma(u)$ als $\vartheta$-Funktion darzustellen, kann man einfach die Formel \Go{\Here-e-3-35-6}{(6) des \S\,35} auf die Funktion
\[t(u) = \vartheta_{11}\left(\frac{u}{\omega_1}, \frac{\omega_2}{\omega_1}\right)\]
anwenden, also
\Weq{e-3-37-1}{1}{\sigma(u, \omega_1, \omega_2) = \omega_1\, e^{-\dfrac{u^2}{6\omega_1^2}\,\dfrac{\vartheta_{11}'''}{\vartheta_{11}'}}\; \frac{\vartheta_{11}\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{11}'}}
setzen. Es ist aber infolge der Differentialgleichung \Go{\Here-e-3-20-4}{\S\,20, (4)}:
\[\vartheta_{11}''' = 4\pi i\, \frac{d\vartheta_{11}'}{d\omega}\]
und also nach der Definition der Funktion $\eta(\omega)$ in \Go{\Here-e-3-34-2}{\S\,34, (2)}:
\Weq{e-3-37-2}{2}{\frac{\vartheta_{11}'''}{\vartheta_{11}'} = 4\pi i\, \frac{d\log \vartheta_{11}'}{d\omega} = 12\pi i\, \frac{d\log \eta(\omega)}{d\omega}.}

\NFolio{3}{123}Durch logarithmische Differentiation von \Go{\Here-e-3-37-1}{(1)} erhält man mittels \Go{\Here-e-3-37-2}{(2)}:
\[\frac{d\log\sigma(u)}{du} = -\frac{4\pi i u}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} + \frac{d\log\vartheta_{11}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{du},\]
und wenn man hierin $u = \dfrac{\omega_1}{2},\Br  \dfrac{\omega_2}{2}$ setzt und die Formeln \Go{\Here-e-3-21-8}{(8) des \S\,21} anwendet nach \Go{\Here-e-3-35-16}{\S\,35, (16)}:
\Weq{e-3-37-3}{3}{\begin{aligned}
\eta_1 &= -\frac{2\pi i}{\omega_1}\,\frac{d\log\eta(\omega)}{d\omega}, \\
\eta_2 &= -\frac{2\pi i \omega_2}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i}{\omega_1}.
\end{aligned}}

Hiernach kann man für $\sigma$ setzen:
\Weq{e-3-37-4}{4}{\sigma(u) = \omega_1\, e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{11}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{11}'},}
und für die drei Funktionen $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ erhält man nach \Go{\Here-e-3-36-5}{\S\,36, (5)}, wenn man einen konstanten Faktor aus
\Weq{e-3-37-5}{5}{\sigma_{00}(0) = 1, \quad \sigma_{01}(0) = 1, \quad \sigma_{10}(0) = 1}
bestimmt:
\Weq{e-3-37-6}{6}{\begin{aligned}
\sigma_{00}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{00}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{00}}, \\
\sigma_{01}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{01}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{01}}, \\
\sigma_{10}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{10}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{10}}.
\end{aligned}}

Die Funktionen $\sigma_{00}(u)$, $\sigma_{01}(u)$, $\sigma_{10}(u)$ sind \emph{gerade} Funktionen von $u$, und durch zweimalige Differentiation der Logarithmen von \Go{\Here-e-3-37-6}{(6)} ergibt sich noch [nach \Go{\Here-e-3-37-3}{(3)} und \Go{\Here-e-3-34-2}{\S\,34, (2)}]:
\Weq{e-3-37-7}{7}{\sigma_{00}''(0) + \sigma_{01}''(0) + \sigma_{10}''(0) = 0.}

Die Ausdrücke \Go{\Here-e-3-37-4}{(4)}, \Go{\Here-e-3-37-6}{(6)} lassen auf den ersten Blick eine wichtige Eigenschaft der $\sigma$-Funktionen erkennen, daß nämlich $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ nur von den \emph{Verhältnissen} $u:\omega_1:\omega_2$ abhängen, während bei $\sigma$ dasselbe, abgesehen von dem Faktor $\omega_1$, gilt. Es sind also $\sigma$, $\sigma_{00}$, $\sigma_{01}$, $\sigma_{10}$ \emph{homogene Funktionen} der \emph{drei}
\NFolio{3}{124}Variablen $u$, $\omega_1$, $\omega_2$ erstere von der ersten, die drei anderen von der nullten Ordnung, oder, in Zeichen, wenn $\lambda$ einen willkürlichen Faktor bedeutet:
\Weq{e-3-37-8}{8}{\begin{aligned}
\sigma(\lambda u_1, \lambda \omega_1, \lambda \omega_2) &= \lambda \sigma(u, \omega_1, \omega_2), \\
\sigma_{00}(\lambda u_1, \lambda \omega_1, \lambda \omega_2) &= \sigma_{00}(u, \omega_1, \omega_2), \\
\sigma_{01}(\lambda u_1, \lambda \omega_1, \lambda \omega_2) &= \sigma_{01}(u, \omega_1, \omega_2), \\
\sigma_{10}(\lambda u_1, \lambda \omega_1, \lambda \omega_2) &= \sigma_{10}(u, \omega_1, \omega_2).
\end{aligned}\Sic{3x513}}

\WSec{3}{38}{Lineare Transformationen der Funktion $\eta(\omega)$.}{Lineare Transformationen der Funktion η(ω).}
Die Formeln \Go{\Here-e-3-37-3}{(3), \S\,37} führen zur linearen Transformation der Funktion $\eta(\omega)$. Wird nämlich
\Weq{}{1}{(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2)}
gesetzt, so geht $(\eta_1, \eta_2)$ über in
\Weq{e-3-38-2}{2}{(\eta_1', \eta_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\eta_1, \eta_2)}
[\Go{\Here-e-3-35-14}{\S\,35, (14)}] und $\omega = \omega_2 : \omega_1$ in
\Weq{e-3-38-3}{3}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}.}

Nun folgt aus \Go{\Here-e-3-38-2}{(2)} mit Rücksicht auf \Go{\Here-e-3-37-3}{(3) des vorigen Paragraphen}:
\[\begin{aligned}
\eta_1' &= -\frac{2\pi i}{\omega_1'}\,\frac{d\log\eta(\omega')}{d\omega'} = -\frac{2\pi i \omega_1'}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i \beta}{\omega_1}, \\
\eta_2' &= -\frac{2\pi i \omega_2'}{{\omega_1'}^2}\,\frac{d\log\eta(\omega')}{d\omega'} - \frac{\pi i}{\omega_1'} = -\frac{2\pi i \omega_2'}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i \delta}{\omega_1},
\end{aligned}\]
und diese beiden Relationen geben übereinstimmend
\[\frac{d\log\eta(\omega')}{{\omega_1'}^2\,d\omega'} = \frac{d\log\eta(\omega)}{\omega_1^2\,d\omega} + \frac{\beta}{2\omega_1\omega_1'},\]
oder endlich, da nach \Go{\Here-e-3-38-3}{(3)}
\[d\omega' = \frac{d\omega}{(\alpha+\beta\omega)^2}, \quad {\omega_1'}^2\,d\omega' = \omega_1^2\,d\omega,\]
\[\Tight \frac{d\log\eta(\omega')}{d\omega} = \frac{d\log\eta(\omega)}{d\omega} + \frac{\beta}{2(\alpha+\beta\omega)}.\]

Hieraus folgt durch Integration:
\Weq{e-3-38-4}{4}{\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varepsilon\sqrt{\alpha+\beta\omega}\ \eta(\omega),}
worin $\varepsilon$ eine von $\omega$ unabhängige, also nur von den Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ abhängige Größe ist.

\NFolio{3}{125}Die genaue Bestimmung dieser Konstanten $\varepsilon$, namentlich auch mit Rücksicht auf das Vorzeichen ist ein bekanntes wichtiges Problem, das eigentümliche Schwierigkeiten bietet, dessen Lösung aber für uns unerläßlich ist. Lösungen haben auf verschiedenen Wegen Hermite\footnote{Liouvilles Journal, Ser.\,II, T.\,III, 1858. Oeuvres de Charles Hermite, p.~487.} und Dedekind\footnote{Erläuterungen zu Nr.~XXVIII von Riemanns Werken, zweite Auflage und „Über die elliptischen Modulfunktionen“, Crelles Journal, Bd.~83, S.~265. Vgl. auch des Verfassers Abhandlung „Zur Theorie der elliptischen Funktionen“, Acta Mathematica, Bd.~6, S.~341\,ff.}, neuerdings auch Mertens und Scheibner\footnote{Mertens, Zur linearen Transformation der $\vartheta$-Reihen, Transactions of the American mathematical society. July 1901. --- Scheibner, Zur linearen Transformation der Theta-Funktionen und elliptischen Modulfunktionen, Berichte der Sächs. Gesellschaft der Wissenschaften. Oktober 1906.} gegeben. Wir wollen hier einen Weg gehen, der den Vorzug großer Einfachheit hat, dafür freilich nicht eine Ableitung, sondern nur einen Beweis der fertigen Formel enthält.

Für zwei spezielle Fälle haben wir schon früher [\Go{\Here-e-3-34-4}{\S\,34, (4)}, \Go{\Here-e-3-34-5}{(5)}] diese Bestimmung ausgeführt und auf dies Ergebnis werden wir uns hier stützen. Es sind die Formeln:
\Weq{e-3-38-5}{5}{\eta(\omega \pm 1) = e^{\pm\frac{\pi i}{12}}\,\eta(\omega)}
und
\Weq{e-3-38-6}{6}{\eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\ \eta(\omega),}
worin $\sqrt{-i\omega}$ mit \emph{positivem reellem} Teil zu nehmen ist.

Wir setzen nun
\Weq{e-3-38-7}{7}{\frac{\eta\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)}{\eta(\omega)} = E\left(
, \omega\right),}
und haben den Wert dieses Symbols zu bestimmen. Nach \Go{\Here-e-3-38-5}{(5)}, \Go{\Here-e-3-38-6}{(6)}, \Go{\Here-e-3-38-7}{(7)} haben wir:
\Weq{e-3-38-8}{8}{E\left(%
, \omega\right) = \sqrt{-i\omega}.}

\NFolio{3}{126}Wir betrachten jetzt zwei Substitutionen und die aus beiden zusammengesetzte, also:
\[%
.\]

Ist dann
\[\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},\]
so ergibt sich aus der Definition \Go{\Here-e-3-38-7}{(7)}:
\Weq{e-3-38-12}{12}{E\left(%
, \omega\right),}
und davon zwei besondere Fälle, indem man
\[%
\]
setzt und an Stelle von $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ wieder $\alpha$, $\beta$, $\gamma$, $\delta$ schreibt, also
\[%
, \frac{-1}{\omega}\right).}

Es hat sich nun in \Go{\Here-s-3-30}{\S\,30} gezeigt, daß sich \emph{alle} linearen Transformationen durch wiederholte Anwendung der beiden Fundamentaltransformationen
\[%
\]
und ihrer inversen Transformationen zusammensetzen lassen, und daraus folgt auf Grund von \Go{\Here-e-3-38-12}{(12)}, daß durch \emph{die Formeln \Go{\Here-e-3-38-8}{(8)} bis \Go{\Here-e-3-38-14}{(14)} das Symbol $E$ vollständig definiert ist.}

Wenn wir also einen diesen Bedingungen genügenden Ausdruck kennen, so muß dieser mit $E$ übereinstimmen. Um einen solchen aufzustellen, unterscheiden wir zwei Fälle. Da $\alpha$, $\beta$ relative Primzahlen sind, so ist eine von ihnen sicher ungerade. Wir setzen:

1. $\alpha$ \emph{ungerade und positiv}:
\Weq{e-3-38-15}{15}{\begin{aligned}
E\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right) &= \left(\frac{\beta}{\alpha}\right) i^{\frac{\alpha-1}{2}} e^{\frac{\pi i}{12}[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta]}\,\sqrt{(\alpha+\beta\omega)};
\end{aligned}}
2. $\beta$ \emph{ungerade und positiv}:
\[E\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right) = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{\pi i}{12}[\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma]}\,\sqrt{-i(\alpha+\beta\omega)},\]
\NFolio{3}{127}wozu noch folgendes zu bemerken ist: Die Wurzeln $\sqrt{\alpha+\beta\omega}$,
$\sqrt{-i(\alpha+\beta\omega)}$ sind mit positivem reellem Teil zu nehmen.
Daß eine von ihnen rein imaginär sei, ist durch die Annahme, daß $\omega$
einen positiven imaginären Teil hat und $\alpha$ bzw. $\beta$ positiv sei,
ausgeschlossen, denn danach kann $\alpha+\beta\omega$ oder $-i(\alpha+\beta\omega)$
nicht reell und negativ sein; $\left(\dfrac{\beta}{\alpha}\right)$ und
$\left(\dfrac{\alpha}{\beta}\right)$ ist das Legendre-Jacobische Symbol
aus der Theorie der quadratischen Reste, mit der Erweiterung, daß
$\left(\dfrac{\beta}{1}\right)$ und $\left(\dfrac{0}{1}\right)=1$ sein soll. Wenn
im ersten Falle $\alpha$ oder im zweiten $\beta$ negativ ist, so müssen rechts
die sämtlichen Vorzeichen von $\alpha, \beta, \gamma, \delta$ umgekehrt werden.
Wenn sowohl $\alpha$ als $\beta$ ungerade sind, so kann sowohl \Go{\Here-e-3-38-15}{(15)}, 1. als \Go{\Here-e-3-38-15}{(15)}, 2.
angewandt werden, und beides ergibt, wie man leicht auf Grund
des Reziprozitätsgesetzes der quadratischen Reste nachweist, dasselbe
Resultat. Es ist nämlich, wenn $\alpha$ und $\beta$ ungerade sind,
$\alpha$ positiv angenommen wird, und das obere oder untere Zeichen
gilt, je nachdem $\beta$ positiv oder negativ ist:
\[\left(\frac{\beta}{\alpha}\right)\left(\frac{\pm\alpha}{\pm\beta}\right)
= \pm\, e^{-\frac{\pi i}{4}(\alpha\mp1)(\beta-1)},\]
\[\Tight \sqrt{\mp i(\alpha+\beta\omega)} = e^{\mp\frac{\pi i}{4}}\sqrt{\alpha+\beta\omega}\]
und die Identität von \Go{\Here-e-3-38-15}{(15)}, 1., 2. ergibt sich dann aus den Kongruenzen
\[\begin{gathered}
-3\alpha\beta+\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma \equiv \alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta \pmod{24}, \\
\alpha\gamma+\alpha\beta \equiv \beta\delta \pmod{8},
\end{gathered}\]
von denen die zweite, wenn $\alpha$ und $\beta$ beide nicht durch 3 teilbar,
also $\alpha^2\equiv\beta^2\equiv1 \pmod{3}$ sind, auch für den Modul 24 besteht.

Daß durch \Go{\Here-e-3-38-15}{(15)} die Formeln \Go{\Here-e-3-38-8}{(8)} bis \Go{\Here-e-3-38-11}{(11)} befriedigt sind, ist
unmittelbar einzusehen, und es bleibt noch zu zeigen, daß \Go{\Here-e-3-38-13}{(13)}
und \Go{\Here-e-3-38-14}{(14)} erfüllt sind. Wir beginnen mit \Go{\Here-e-3-38-14}{(14)}, wobei angenommen
werden kann, daß $\alpha$ ungerade (und positiv) sei; denn vertauscht
man in \Go{\Here-e-3-38-14}{(14)} $\omega$ mit $-1:\omega$, so vertauschen sich $\alpha$ und $-\beta$, und
diese können nicht beide gerade sein.

Es ist
\[\sqrt{-i\omega}\ \sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{-i(-\beta+\alpha\omega)};\]
denn setzen wir für den Augenblick
\[\Folio{3}{128}-i\omega = r\,e^{i\varphi}, \qquad \alpha-\frac{\beta}{\omega} = \varrho\,e^{i\psi}\]
\[\Tight -i(-\beta+\alpha\omega) = r\varrho\,e^{i(\varphi+\psi)},\]
so ist, da die reellen Teile von $-i\omega$, $-i(-\beta+\alpha\omega)$ positiv sind,
\[-\frac{\pi}{2} < \varphi < \frac{\pi}{2}, \quad -\pi < \psi < \pi, \quad
-\frac{\pi}{2} < \varphi+\psi < \frac{\pi}{2},\]
\[\Tight \sqrt{-i\omega} = \sqrt{r}\,e^{\frac{i\varphi}{2}}, \qquad
\sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{\varrho}\,e^{\frac{i\psi}{2}},\]
und der reelle Teil von
\[\sqrt{-i\omega}\ \sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{-i(-\beta+\alpha\omega)}
= \sqrt{r\varrho}\,e^{\frac{i(\varphi+\psi)}{2}}\]
positiv. Demnach ergibt sich aus \Go{\Here-e-3-38-15}{(15)}, 1:
\[\sqrt{-i\omega}\, E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \frac{-1}{\omega}\right)
= \left(\frac{\beta}{\alpha}\right) i^{\frac{\alpha-1}{2}}
e^{\frac{\pi i}{12}\left[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}
\sqrt{-i(-\beta+\alpha\omega)}.\]

Dieselbe Formel aber erhält man, da $\left(\dfrac{-\beta}{\alpha}\right)=i^{(\alpha-1)}\left(\dfrac{\beta}{\alpha}\right)$,
aus \Go{\Here-e-3-38-15}{(15)}, 2. für
\[E\!\left(\begin{matrix}-\beta, & \alpha \\ -\delta, & \gamma\end{matrix}, \omega\right),\]
und damit ist \Go{\Here-e-3-38-14}{(14)} bewiesen.

Es bleibt noch die Formel \Go{\Here-e-3-38-13}{(13)}. Es genügt, die oberen
Zeichen allein zu berücksichtigen, also die Formel
\[E\!\left(\begin{matrix}\alpha+\beta, & \beta \\ \gamma+\delta, & \delta\end{matrix}, \omega\right)
= e^{\frac{\pi i}{12}} E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega+1\right)\]
zu beweisen, da der andere Fall durch Vertauschung von $\alpha, \gamma, \omega$
mit $\alpha+\beta,\Br  \gamma+\delta,\Br  \omega+1$ auf diesen zurückkommt. Ist zunächst
$\beta$ ungerade (und positiv), so ergibt sich \Go{\Here-e-3-38-13}{(13)} aus \Go{\Here-e-3-38-15}{(15)}, 2. auf
Grund der Kongruenz
\[(\beta^2-1)(1-\beta\gamma-\alpha\delta-\beta\delta) \equiv -\beta(\beta^2-1)(2\gamma+\delta) \equiv 0 \pmod{24}.\]

Ist $\beta$ gerade, so ist $\alpha$ ungerade. Nehmen wir $\alpha$ positiv, so
kann $\alpha+\beta$ positiv oder negativ sein. Gelten im ersten Falle die
oberen, im zweiten die unteren Zeichen, so ergibt uns \Go{\Here-e-3-38-15}{(15)}, 1:
\Weq{e-3-38-16}{16}{e^{\frac{i\pi}{12}} E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega+1\right)
= \left(\frac{\beta}{\alpha}\right) i^{-\frac{1-\alpha}{2}}
e^{\frac{\pi i}{12}\left[1+\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}
\sqrt{\alpha+\beta+\beta\omega},}
\Weq{e-3-38-17}{17}{\Folio{3}{129}E\!\left(\begin{matrix}\alpha+\beta, & \beta \\ \gamma+\delta, & \delta\end{matrix}, \omega\right)
= \left(\frac{\pm\beta}{\pm(\alpha+\beta)}\right)
i^{-\frac{1\mp(\alpha+\beta)}{2}}
e^{\frac{\pi i}{12}\left\{(\alpha+\beta)(\gamma+\delta-\beta)-[(\alpha+\beta)^2-1]\beta\delta\right\}}
\sqrt{\pm(\alpha+\beta+\beta\omega)}.}

Nun ist, wenn die unteren Zeichen gelten, $\beta$ negativ, und
wenn also
\[-(\alpha+\beta+\beta\omega) = r\,e^{i\varphi}\]
\[\Tight i(\alpha+\beta+\beta\omega) = r\,e^{i\left(\varphi-\frac{\pi}{2}\right)}\]
gesetzt wird, so liegt $\dfrac{\varphi}{2}$ und $\dfrac{\varphi}{2}-\dfrac{\pi}{4}$ zwischen $-\dfrac{\pi}{2}$
und $+\dfrac{\pi}{2}$, und daraus folgt, daß wir zu setzen haben:
\[\sqrt{-(\alpha+\beta+\beta\omega)} = i\sqrt{\alpha+\beta+\beta\omega},\]
ferner nach dem Reziprozitätsgesetz der quadratischen Reste:
\[\left(\frac{\beta}{\alpha+\beta}\right) = (-1)^{\frac{\beta(\alpha+1)}{4}}\left(\frac{\beta}{\alpha}\right),\]
\[\Tight \left(\frac{-\beta}{-(\alpha+\beta)}\right) = (-1)^{\frac{\alpha-1}{2}}(-1)^{\frac{\beta(\alpha-1)}{4}}\left(\frac{\beta}{\alpha}\right)\footnotemark{},\]
\footnotetext{Nach dem Reziprozitätsgesetz ist, wenn $\beta=\pm2^\lambda\beta'$ gesetzt und $\beta'$
ungerade und positiv angenommen wird, wenn $\alpha+\beta$ positiv ist
\[\left(\frac{\beta}{\alpha+\beta}\right) = \left(\frac{\pm2^\lambda}{\alpha+\beta}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha+\beta-1)(\beta'-1)}{4}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{\pm2^\lambda}{\alpha}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha-1)(\beta'-1)}{4}}.\]
Ist $\lambda\geqq2$, so sind diese beiden Werte einander gleich, ist $\lambda=1$, so
unterscheiden sie sich durch den Faktor $(-1)^{\frac{\alpha+1}{2}}$, in Übereinstimmung
mit der ersten der obigen Formeln. Die Richtigkeit der zweiten Formel
ergibt sich, wenn $\alpha+\beta$ negativ ist, aus
\[\left(\frac{-\beta}{-(\alpha+\beta)}\right) = \left(\frac{2^\lambda}{-(\alpha+\beta)}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha+\beta-1)(\beta'-1)}{4}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{2^\lambda}{\alpha}\right)\left(\frac{\alpha}{\beta'}\right)(-1)^{\frac{\alpha-1}{2}}
(-1)^{\frac{(\alpha-1)(\beta'-1)}{4}}.\]}
und daraus folgt die Übereinstimmung der beiden Ausdrücke
\Go{\Here-e-3-38-16}{(16)}, \Go{\Here-e-3-38-17}{(17)} und mithin die Richtigkeit der Formel \Go{\Here-e-3-38-13}{(13)} nach der
Kongruenz
\[\beta(3\alpha-2\gamma+\beta-\delta+\beta^2\delta+2\alpha\beta\delta) \equiv 0 \pmod{24},\]
die sich, da $\beta$ gerade vorausgesetzt ist, aus $\alpha\delta-\beta\gamma=1$ ergibt.

Somit sind also die Formeln \Go{\Here-e-3-38-15}{(15)} als richtig erwiesen.

\NFolio{3}{130}Setzen wir
\Weq{e-3-38-18}{18}{E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega\right) = \varepsilon\sqrt{\alpha+\beta\omega},}
so ist $\varepsilon$ eine 24ste Einheitswurzel, deren Produkt mit $\sqrt{\alpha+\beta\omega}$
durch \Go{\Here-e-3-38-15}{(15)} vollständig bestimmt ist, und es ergibt sich die Transformation
der $\eta$-Funktion
\Weq{e-3-38-19}{19}{\eta\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varepsilon\sqrt{\alpha+\beta\omega}\ \eta(\omega).}

Für $\varepsilon^{12}$ findet man
\Weq{}{20}{\varepsilon^{12} = (-1)^{\alpha\beta+\gamma\delta+\beta\gamma}.}

\WSec{3}{39}{Lineare Transformation der $\vartheta$-Funktionen.}{Lineare Transformation der ϑ-Funktionen.}
Die Transformationsformeln der $\vartheta$-Funktionen sind Folgen
der Grundeigenschaften der $\sigma$-Funktion, durch die Substitution
\[(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2)\]
ungeändert zu bleiben. Aus \Go{\Here-e-3-37-4}{\S\,37, (4)} ergibt sich hiernach, wenn
man $\omega_1, \omega_2, \eta_1$ durch $\omega_1', \omega_2', \eta_1'$ ersetzt:
\[\frac{\omega_1\, e^{\frac{\eta_1 u^2}{\omega_1}}\, \vartheta_{11}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta'_{11}\!\left(0, \dfrac{\omega_2}{\omega_1}\right)}
=
\frac{\omega_1'\, e^{\frac{\eta_1' u^2}{\omega_1'}}\, \vartheta_{11}\!\left(\dfrac{u}{\omega_1'}, \dfrac{\omega_2'}{\omega_1'}\right)}{\vartheta'_{11}\!\left(0, \dfrac{\omega_2'}{\omega_1'}\right)},\]
oder, weil nach \Go{\Here-e-3-35-10}{\S\,35, (10)}, \Go{\Here-e-3-35-13}{(13)}, \Go{\Here-e-3-35-14}{(14)}
\Weq{}{1}{\frac{\eta_1}{\omega_1} - \frac{\eta_1'}{\omega_1'}
= \frac{\omega_1'\eta_1 - \eta_1'\omega_1}{\omega_1\omega_1'}
= \beta\,\frac{\omega_2\eta_1 - \omega_1\eta_2}{\omega_1\omega_1'}
= \frac{\pi i\beta}{\omega_1\omega_1'}}
ist, wenn wir:
\Weq{e-3-39-2}{2}{\begin{aligned}
v &= \frac{u}{\omega_1}, & \omega &= \frac{\omega_2}{\omega_1},\\
v' &= \frac{u}{\omega_1'} = \frac{v}{\alpha+\beta\omega}, &
\omega' &= \frac{\omega_2'}{\omega_1'} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}
\end{aligned}}
setzen:
\[\frac{\vartheta_{11}(v', \omega')}{\vartheta'_{11}(0, \omega')}
= \frac{e^{\pi i\beta v v'}}{\alpha+\beta\omega}\ \frac{\vartheta_{11}(v, \omega)}{\vartheta'_{11}(0, \omega)}.\]

Es ist ferner
\[\vartheta'_{11}(0, \omega) = 2\pi\,\eta(\omega)^3, \qquad
\vartheta'_{11}(0, \omega') = 2\pi\,\eta(\omega')^3,\]
woraus nach \Go{\Here-e-3-38-19}{\S\,38, (19)}:
\[\vartheta'_{11}(0, \omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}^{\,3}\ \vartheta'_{11}(0, \omega),\]
\NFolio{3}{131}und daraus endlich:
\Weq{e-3-39-3}{3}{e^{-\pi i \beta v v'}\vartheta_{11}(v',\omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}\,\vartheta_{11}(v,\omega).}

Die Transformationsformeln der drei übrigen Funktionen $\vartheta_{00},\Br  \vartheta_{01},\Br  \vartheta_{10}$ sind verschieden in den sechs Klassen des \Go{\Here-s-3-36}{\S\,36} und können aus den Formeln \Go{\Here-e-3-36-5}{(5), \S\,36} in derselben Weise hergeleitet werden. Man kann die sechs Fälle aber auch in ein einziges Formelsystem zusammenfassen, das man aus \Go{\Here-e-3-39-3}{(3)} erhält, wenn man $v$ ersetzt durch
\[v+\frac{\alpha+\beta\omega}{2}, \quad v+\frac{\gamma+\delta\omega}{2}, \quad v+\frac{\alpha+\gamma+(\beta+\delta)\omega}{2},\]
also $v'$ durch
\[v'+\frac{1}{2}, \quad v'+\frac{\omega'}{2}, \quad v' = \frac{1+\omega'}{2},
\Sic{3x514}\]
und dann auf der rechten und linken Seite von \Go{\Here-e-3-39-3}{(3)} die Formeln \Go{\Here-e-3-21-2}{(2)}, \Go{\Here-e-3-21-3}{(3)}, \Go{\Here-e-3-21-8}{(8) des \S\,21} anwendet. So kommt:
\Weq{e-3-39-4}{4}{\begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{10}(v',\omega') \\
&= i^{\beta} e^{-\frac{\pi i \alpha\beta}{4}} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\beta,\,1-\alpha}(v,\omega),
\end{aligned}}
\Weq{e-3-39-5}{5}{\Tight \begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{01}(v',\omega') \\
&= i^{\delta-1} e^{-\frac{\pi i \gamma\delta}{4}} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\delta,\,1-\gamma}(v,\omega),
\end{aligned}}
\Weq{e-3-39-6}{6}{\Tight \begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{00}(v',\omega') \\
&= i^{\delta+\beta-\alpha\delta} e^{-\frac{\pi i}{4}(\alpha\beta+\gamma\delta)} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\beta+\delta,\,1-\alpha-\gamma}(v,\omega).
\end{aligned}}

Die vierten Potenzen dieser Funktionen lassen sich einfacher ausdrücken durch
\Weq{}{7}{e^{-4\pi i \beta v v'}\vartheta^4_{g_1,g_2}(v',\omega') = (-1)^{g_2\alpha\beta+g_1\gamma\delta+\beta\gamma}(\alpha+\beta\omega)^2\,\vartheta^4_{g_1',g_2'}(v),}
worin in den sechs Klassen die zu den Charakteristiken $(g_1,g_2)=(00),(01),(10)$ gehörigen Charakteristiken $(g_1',g_2')$\Sic{3x515} aus der letzten Kolumne der Tabelle in \Go{\Here-s-3-36}{\S\,36} zu entnehmen sind.

Eine einfachere Transformationsformel erhält man aus den $\sigma$-Funktionen für das Produkt der drei $\vartheta$-Funktionen \Go{\Here-e-3-39-4}{(4)}, \Go{\Here-e-3-39-5}{(5)}, \Go{\Here-e-3-39-6}{(6)}. Es ist nämlich, wenn man das Produkt der drei Funktionen \Go{\Here-e-3-37-6}{\S\,37, (6)} bildet:
\[\sigma_{00}(u)\,\sigma_{01}(u)\,\sigma_{10}(u)
= e^{\frac{3\eta_1 u^2}{\omega_1}}\; \frac{\vartheta_{00}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)\vartheta_{01}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)\vartheta_{10}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{00}\,\vartheta_{01}\,\vartheta_{10}}\]
\NFolio{3}{132}eine Funktion, die nach \Go{\Here-s-3-36}{\S\,36} bei linearer Transformation völlig ungeändert bleibt. Macht man noch Gebrauch von der Relation \Go{\Here-e-3-39-2}{(2)}:
\[\eta_1'\omega_1 - \eta_1\omega_1' = -\pi i \beta,\]
so folgt
\Weq{e-3-39-8}{8}{\frac{\vartheta_{00}(v,\omega)\vartheta_{01}(v,\omega)\vartheta_{10}(v,\omega)}{\vartheta_{00}\vartheta_{01}\vartheta_{10}}
= e^{-3\pi i \beta v v'}\, \frac{\vartheta_{00}(v',\omega')\vartheta_{01}(v',\omega')\vartheta_{10}(v',\omega')}{\vartheta_{00}(0,\omega')\vartheta_{01}(0,\omega')\vartheta_{10}(0,\omega')},}
worin man noch nach \Go{\Here-e-3-38-19}{(19) des vorigen Paragraphen}
\[\vartheta_{00}(0,\omega')\vartheta_{01}(0,\omega')\vartheta_{10}(0,\omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}^{\,3}\,\vartheta_{00}\vartheta_{01}\vartheta_{10}\]
setzen kann.

Wir ziehen aber aus \Go{\Here-e-3-39-8}{(8)} einen anderen Schluß: Setzt man nämlich
\[v' = \frac{h}{n}, \quad v = \frac{h(\alpha+\beta\omega)}{n},\]
und nimmt das Produkt für $h=1,2,\cdots,\dfrac{n-1}{2}$, so ergibt sich mittels der bekannten Relation (Bd.~I, \Go{\Here-s-1-11}{\S\,11})
\[\sum\limits_{1,\,\frac{n-1}{2}}^{h} h^2 = n\,\frac{n^2-1}{24},\]
wenn man auf der rechten Seite von \Go{\Here-e-3-39-8}{(8)} die Formel \Go{\Here-e-3-32-23}{(23), \S\,32} anwendet:
\Weq{e-3-39-9}{9}{\begin{aligned}
&2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right)\vartheta_{01}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right)\vartheta_{10}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right) \\
&= e^{-\frac{\pi i}{8}\frac{n^2-1}{n}\beta(\alpha+\beta\omega)}\ \vartheta_{00}^{\frac{n-1}{2}}\,\vartheta_{01}^{\frac{n-1}{2}}\,\vartheta_{01}^{\frac{n-1}{2}},
\end{aligned}
\Sic{3x516}}
worin nun $\alpha, \beta$ irgend ein Paar relativer Primzahlen sein kann.

\WSec{3}{40}{Lineare Transformation der Funktionen $f(\omega), f_1(\omega), f_2(\omega)$.}{Lineare Transformation der Funktionen f(ω), f₁(ω), f₂(ω).}
Die Formeln für die lineare Transformation der $f$-Funktionen sind nach \Go{\Here-e-3-34-9}{\S\,34, (9)} eine einfache Folge der Transformation der $\eta$-Funktion.

Setzen wir in der linearen Transformation
\[\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\]
\NFolio{3}{133}zunächst $\beta$ als \emph{gerade} und folglich $\alpha, \delta$ als ungerade voraus, so ist
\Weq{}{1}{\begin{pmatrix}1, & 0\\ 0, & 2\end{pmatrix}\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}
= \begin{pmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{pmatrix}\begin{pmatrix}1, & 0\\ 0, & 2\end{pmatrix},}
d.\,h.
\[2\,\frac{\gamma+\delta\omega}{\alpha+\beta\omega} = \frac{2\gamma+\delta\cdot 2\omega}{\alpha+\frac{1}{2}\beta\cdot 2\omega}.\]

Es ist aber nach \Go{\Here-e-3-34-9}{\S\,34, (9)}:
\[f_2(\omega) = \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)},\]
und wenn wir also die Substitution
\[\omega,\ \frac{\gamma+\delta\omega}{\alpha+\beta\omega}\]
machen, so ergibt sich, mit Benutzung der Bezeichnung des \Go{\Here-s-3-38}{\S\,38}
\Weq{e-3-40-2}{2}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)
= \frac{E\!\left(\begin{smallmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{smallmatrix}, 2\omega\right)}{E\!\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right)}\, f_2(\omega).}

Hier sind die $E$-Funktionen nach \Go{\Here-e-3-38-15}{\S\,38, (15)}, 1. zu bestimmen, woraus sich ergibt:
\[\frac{E\!\left(\begin{smallmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{smallmatrix}, 2\omega\right)}{E\!\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right)}
= \left(\frac{2}{\alpha}\right) e^{\frac{\pi i}{12}\left(\alpha\gamma + \frac{\alpha\beta}{2} + (\alpha^2-1)\frac{\beta\delta}{2}\right)}.\]

Es ist aber $\dfrac{1}{24} = \dfrac{3}{8} - \dfrac{1}{3}$ und
\[\alpha\gamma + \frac{\alpha\beta}{2} + (\alpha^2-1)\frac{\beta\delta}{2} \equiv \frac{\alpha(2\gamma+\beta)}{2} \pmod{8}\]
\[\Tight \equiv \alpha(\gamma-\beta) - (\alpha^2-1)\beta\delta \pmod{3},\]
und wenn wir also zur Abkürzung
\Weq{e-3-40-3}{3}{\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta) - (\alpha^2-1)\beta\delta\right]}}
setzen, so ergibt sich aus \Go{\Here-e-3-40-2}{(2)}:
\Weq{e-3-40-4}{4}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\alpha}\right)\varrho\, e^{\frac{3\pi i}{8}\alpha(2\gamma+\beta)}\, f_2(\omega), \qquad \beta \equiv 0 \pmod{2}.}

In derselben Weise lassen sich alle anderen Formeln dieser Art herleiten; man erhält sie aber einfacher aus \Go{\Here-e-3-40-4}{(4)} selbst mit Benutzung der Fundamentaltransformationen \Go{\Here-e-3-34-13}{\S\,34, (13)}, \Go{\Here-e-3-34-14}{(14)}, \Go{\Here-e-3-34-15}{(15)}. So ergibt sich, wenn man in \Go{\Here-e-3-40-4}{(4)} $\omega$ durch $-1:\omega$ ersetzt und dann $\alpha, \beta, \gamma, \delta$ mit $\beta, -\alpha, \delta, -\gamma$ vertauscht (wodurch $\varrho$ ungeändert bleibt):
\Weq{e-3-40-5}{5}{\Folio{3}{134}f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\beta}\right)\varrho\, e^{\frac{3\pi i}{8}\beta(2\delta-\alpha)}\, f_1(\omega), \qquad \alpha \equiv 0 \pmod{2},}
und ersetzt man hierin $\omega$ durch $\omega+3$ und $\gamma, \alpha$ durch $\gamma-3\delta, \alpha-3\beta$, so folgt
\Weq{e-3-40-6}{6}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{\frac{3\pi i}{8}\beta(2\delta-\alpha)}\, f(\omega), \qquad \alpha-\beta \equiv 0 \pmod{2}.}

Setzt man in \Go{\Here-e-3-40-4}{(4)}, \Go{\Here-e-3-40-5}{(5)}, \Go{\Here-e-3-40-6}{(6)}
\[f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = f_1\!\left(-\frac{\alpha+\beta\omega}{\gamma+\delta\omega}\right),\]
und vertauscht dann $\alpha, \beta, \gamma, \delta$ mit $-\gamma, -\delta, \alpha, \beta$, so ergibt sich
\Weq{e-3-40-7}{7}{f_1\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\gamma}\right)\varrho\, e^{-\frac{3\pi i}{8}\gamma(2\alpha-\delta)}\, f_2(\omega), \qquad \delta \equiv 0 \pmod{2},}
\Weq{e-3-40-8}{8}{\Tight {}= \left(\frac{2}{\delta}\right)\varrho\, e^{-\frac{3\pi i}{8}\delta(2\beta+\gamma)}\, f_1(\omega), \qquad \gamma \equiv 0 \pmod{2},}
\Weq{e-3-40-9}{9}{\Tight {}= -\varrho\, e^{-\frac{3\pi i}{8}\delta(2\beta+\gamma)}\, f(\omega), \qquad \gamma-\delta \equiv 0 \pmod{2}.}

Aus \Go{\Here-e-3-40-9}{(9)} und \Go{\Here-e-3-40-6}{(6)} erhält man, indem man $\omega$ durch $\dfrac{-\gamma+\alpha\omega}{\delta-\beta\omega}$ und dann $\alpha, \beta, \gamma, \delta$ durch $\delta, -\beta, -\gamma, \alpha$ ersetzt:
\Weq{e-3-40-10}{10}{f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{-\frac{3\pi i}{8}\alpha(2\beta+\gamma)}\, f_1(\omega), \qquad \alpha-\gamma \equiv 0 \pmod{2},}
\Weq{e-3-40-11}{11}{\Tight f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{\frac{3\pi i}{8}\beta(2\alpha-\delta)}\, f_2(\omega), \qquad \beta-\delta \equiv 0 \pmod{2},}
und wenn man endlich in \Go{\Here-e-3-40-10}{(10)} $\omega$ durch $\omega+9$ und $\gamma, \alpha$ durch $\gamma-9\delta, \alpha-9\beta$ ersetzt:
\Weq{e-3-40-12}{12}{f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varrho\left(\frac{2}{\alpha-\beta}\right) e^{-\frac{3\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)}\, f(\omega),}
\[\Tight \alpha+\beta+\gamma-\delta \equiv 0 \pmod{2}.\]
\footnote{Die von Hermite (Sur la théorie des équations modulaires, Paris 1859) eingeführten Funktionen $\varphi(\omega),\Br  \psi(\omega),\Br  \chi(\omega)$ hängen mit den Funktionen $f(\omega), f_1(\omega), f_2(\omega)$ durch die Gleichungen
\[f(\omega) = \frac{\sqrt[6]{2}}{\chi(\omega)}, \quad f_1(\omega) = \sqrt[6]{2}\,\frac{\psi(\omega)}{\chi(\omega)}, \quad f_2(\omega) = \sqrt[6]{2}\,\frac{\varphi(\omega)}{\chi(\omega)}\]
zusammen. Die Transformationsformeln der $f$-Funktionen lassen sich mit Benutzung der Relation $\alpha\delta-\beta\gamma=1$ auf mannigfaltige Weise umgestalten. So sind die von Hermite a.\,a.\,O.\ angegebenen Formeln nicht ohne weiteres mit den unserigen als identisch zu erkennen. Eine einfache Rechnung zeigt aber ihre Übereinstimmung. Die oben gegebenen Formeln haben den Vorzug, daß sie, ohne an Einfachheit zu verlieren, je zwei der sechs Transformationsklassen in einen Ausdruck zusammenfassen.}

\UnitStart{c-3-4}{3}{Abschnitt 4. Die elliptischen Funktionen.}{Band III, Abschnitt 4}
\NextFolio{3}{135}\ChapterHead{Vierter Abschnitt.}{Die elliptischen Funktionen.}
\WSec{3}{41}{Zusammenhang der $\vartheta$-Funktionen mit den elliptischen Integralen.}{Zusammenhang der ϑ-Funktionen mit den elliptischen Integralen.}
Nach \Go{\Here-s-3-21}{\S\,21} bestehen zwischen den Quadraten der vier $\vartheta$-Funktionen
zwei voneinander unabhängige lineare Gleichungen, und man kann also zwei
von diesen Quadraten durch die beiden anderen oder auch alle vier durch
zwei unabhängige Variable $\xi$, $\eta$ ausdrücken. Indem wir das letztere tun,
bezeichnen wir mit $\xi_1$, $\eta_1$; $\xi_2$, $\eta_2$; $\xi_3$, $\eta_3$; $\xi_4$, $\eta_4$
Konstanten und setzen, indem wir an die Bezeichnungsweise Bd.~I, \Go{\Here-s-1-61}{\S\,67}
anknüpfen:
\Weq{e-3-41-1}{1}{\begin{aligned}
\vartheta^2_{01}(u) &= \xi\eta_1 - \eta\xi_1 = (\xi\eta_1),\\
\vartheta^2_{11}(u) &= \xi\eta_2 - \eta\xi_2 = (\xi\eta_2),\\
\vartheta^2_{10}(u) &= \xi\eta_3 - \eta\xi_3 = (\xi\eta_3),\\
\vartheta^2_{00}(u) &= \xi\eta_4 - \eta\xi_4 = (\xi\eta_4).
\end{aligned}}

Zwischen den Konstanten $\xi_i$, $\eta_i$ und den Werten $\vartheta_{01}$, $\vartheta_{10}$,
$\vartheta_{00}$ bestehen vier Relationen, die sich aus den Gleichungen \Go{\Here-e-3-21-13}{(13) des
\S\,21} herleiten lassen. Diese Gleichungen können wir nach der Bezeichnung
\Go{\Here-e-3-41-1}{(1)} in der Form schreiben:
\Weq{e-3-41-2}{2}{\begin{aligned}
(\xi\eta_3)\vartheta^2_{01} &= (\xi\eta_1)\vartheta^2_{10} - (\xi\eta_2)\vartheta^2_{00},\\
(\xi\eta_4)\vartheta^2_{01} &= (\xi\eta_1)\vartheta^2_{00} - (\xi\eta_2)\vartheta^2_{10}.
\end{aligned}}
Man kann diesen Relationen, indem man in \Go{\Here-e-3-41-2}{(2)} $\xi$, $\eta = \xi_1$, $\eta_1$
und $= \xi_2$, $\eta_2$ setzt, die Form geben:
\Weq{e-3-41-3}{3}{\begin{aligned}
(\xi_1\eta_3)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{00},\\
(\xi_2\eta_3)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{10},\\
(\xi_1\eta_4)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{10},\\
(\xi_2\eta_4)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{00},
\end{aligned}}
wozu man noch fügen kann, indem man in \Go{\Here-e-3-41-2}{(2)} $\xi$, $\eta = \xi_4$, $\eta_4$ setzt
und \Go{\Here-e-3-41-3}{(3)} und \Go{\Here-e-3-21-14}{\S\,21, (14)} benutzt:
\Weq{e-3-41-4}{4}{(\xi_4\eta_3) = (\xi_2\eta_1).}

\NFolio{3}{136}Aus \Go{\Here-e-3-41-3}{(3)} und \Go{\Here-e-3-41-4}{(4)} folgt für die Doppelverhältnisse:
\Weq{e-3-41-5}{5}{\frac{(\xi_2\eta_3)(\xi_1\eta_4)}{(\xi_1\eta_3)(\xi_2\eta_4)} = \frac{\vartheta^4_{10}}{\vartheta^4_{00}},}
\Weq{e-3-41-6}{6}{\Tight \frac{(\xi_1\eta_2)(\xi_3\eta_4)}{(\xi_1\eta_3)(\xi_2\eta_4)} = \frac{\vartheta^4_{01}}{\vartheta^4_{00}}.}

Wenn wir nun zwei der Gleichungen \Go{\Here-e-3-41-1}{(1)}, etwa die beiden ersten,
differentiieren, so folgt:
\[\begin{aligned}
2\vartheta_{01}(u)\vartheta'_{01}(u)\,du &= \eta_1\,d\xi - \xi_1\,d\eta = (\eta_1\,d\xi),\\
2\vartheta_{11}(u)\vartheta'_{11}(u)\,du &= \eta_2\,d\xi - \xi_2\,d\eta = (\eta_2\,d\xi),
\end{aligned}\]
und daraus mit Benutzung von \Go{\Here-e-3-41-1}{(1)}
\[\begin{aligned}
2\vartheta_{01}(u)\vartheta_{11}(u)\bigl[\vartheta'_{01}(u)\vartheta_{11}(u) - \vartheta'_{11}(u)\vartheta_{01}(u)\bigr]\,du \\
= (\eta_1\,d\xi)\vartheta^2_{11}(u) - (\eta_2\,d\xi)\vartheta^2_{01}(u) \\
= (\eta_1\,d\xi)(\xi\eta_2) - (\eta_2\,d\xi)(\xi\eta_1) = (\xi_2\eta_1)(\xi\,d\eta).
\end{aligned}\]

Den letzten Ausdruck kann man ohne Rechnung dadurch ableiten, daß man
den vorletzten als lineare Funktion von $d\xi$, $d\eta$ betrachtet, die für
$d\xi : d\eta = \xi : \eta$ verschwindet und daher durch $(\xi\,d\eta)$ teilbar ist. Den
Quotienten $(\xi_2\eta_1)$ erhält man, wenn man $d\xi : d\eta = \xi_2 : \eta_2$ setzt. Mit
Benutzung von \Go{\Here-e-3-23-6}{\S\,23, (6)} erhält man dann
\Weq{}{7}{2\pi\vartheta^2_{01}\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{10}(u)\vartheta_{01}(u)\,du = (\xi_1\eta_2)(\xi\,d\eta).}

Führt man hierin nach \Go{\Here-e-3-41-3}{(3)} (erste und letzte Formel)
\Weq{e-3-41-8}{8}{(\xi_1\eta_2)\vartheta^2_{00} = \sqrt{(\xi_1\eta_3)(\xi_2\eta_4)}\ \vartheta^2_{01}}
ein, und setzt für die $\vartheta$-Funktionen die Ausdrücke \Go{\Here-e-3-41-1}{(1)}, so folgt
schließlich
\Weq{e-3-41-9}{9}{2\pi\vartheta^2_{00}\,du = \frac{\sqrt{(\xi_1\eta_3)(\xi_2\eta_4)}\,(\xi\,d\eta)}{\sqrt{(\xi\eta_1)(\xi\eta_2)(\xi\eta_3)(\xi\eta_4)}},}
wodurch $du$ als \emph{elliptisches Differential erster Gattung} in homogenen
Variablen [\Go{\Here-e-3-1-5}{\S\,1, (5)}] dargestellt ist.

Es ist durch \Go{\Here-e-3-41-1}{(1)} das Verhältnis $\xi : \eta$ als \emph{doppeltperiodische Funktion}
von $u$ bestimmt. Desgleichen sind aber auch die Verhältnisse der
Quadratwurzeln
\Weq{}{10}{\sqrt{(\xi\eta_1)},\qquad \sqrt{(\xi\eta_2)},\qquad \sqrt{(\xi\eta_3)},\qquad \sqrt{(\xi\eta_4)}}
als eindeutige doppeltperiodische Funktionen erklärt, und das Vorzeichen
der Quadratwurzeln in \Go{\Here-e-3-41-9}{(9)} ist hierdurch und durch \Go{\Here-e-3-41-8}{(8)} ebenfalls eindeutig
bestimmt.

\NFolio{3}{137}Ist $\omega$ der Modul der $\vartheta$-Funktionen, so gehören, wie sich nach \Go{\Here-e-3-41-1}{(1)} aus
dem Verschwinden der vier $\vartheta$-Funktionen ergibt, die folgenden Werte
zusammen:
\Weq{}{11}{\begin{aligned}
u &= \tfrac{1}{2}\omega, & \xi : \eta &= \xi_1 : \eta_1,\\
u &= 0, & \xi : \eta &= \xi_2 : \eta_2,\\
u &= \tfrac{1}{2}, & \xi : \eta &= \xi_3 : \eta_3,\\
u &= \frac{1+\omega}{2}, & \xi : \eta &= \xi_4 : \eta_4.
\end{aligned}}

\WSec{3}{42}{Jacobis elliptische Funktionen.}{Jacobis elliptische Funktionen.}
Da man die Variablen $\xi$, $\eta$ mittels einer linearen Substitution, in der
vier Koeffizienten disponibel sind, durch zwei neue Variable ersetzen
kann, so kann man vier von der Größe $\xi_i$\Sic{3x517}, $\eta_i$ oder drei von ihren
Verhältnissen beliebige Werte erteilen, ohne die Allgemeinheit zu
beeinträchtigen.

Wir wollen setzen
\Weq{}{1}{\xi_1 = 0,\qquad \eta_2 = 0,\qquad \xi_3 = \eta_3,}
und führen noch $\varkappa^2$, $\varkappa'^2$, $\zeta$ durch die Gleichungen an:
\Weq{}{2}{\xi_4 = \varkappa^2\eta_4,\qquad \varkappa'^2 = 1 - \varkappa^2,\qquad \frac{\eta}{\xi} = \zeta.}

Aus \Go{\Here-e-3-41-3}{\S\,41, (3)}, \Go{\Here-e-3-41-5}{(5)}, \Go{\Here-e-3-41-6}{(6)} ergibt sich dann
\Weq{e-3-42-3}{3}{\begin{aligned}
\frac{\xi_2}{\eta_1} &= -\frac{\vartheta^2_{10}}{\vartheta^2_{00}}, &
\frac{\eta_3}{\eta_1} &= \frac{\vartheta^2_{10}}{\vartheta^2_{01}}, &
\frac{\eta_4}{\eta_1} &= \frac{\vartheta^2_{00}}{\vartheta^2_{01}},\\
\sqrt{\varkappa} &= \frac{\vartheta_{10}}{\vartheta_{00}}, &
\sqrt{\varkappa'} &= \frac{\vartheta_{01}}{\vartheta_{00}}, & &
\end{aligned}}
und aus \Go{\Here-e-3-41-1}{(1)}, \Go{\Here-e-3-41-9}{(9), \S\,41} findet sich:
\Weq{e-3-42-4}{4}{\begin{aligned}
\frac{\vartheta_{00}}{\vartheta_{10}}\,\frac{\vartheta_{11}(u)}{\vartheta_{01}(u)} &= \sqrt{\zeta},\\
\frac{\vartheta_{01}}{\vartheta_{10}}\,\frac{\vartheta_{10}(u)}{\vartheta_{01}(u)} &= \sqrt{1-\zeta},\\
\frac{\vartheta_{01}}{\vartheta_{00}}\,\frac{\vartheta_{00}(u)}{\vartheta_{01}(u)} &= \sqrt{1-\varkappa^2\zeta}.
\end{aligned}}
\Weq{e-3-42-5}{5}{\Tight 2\pi\vartheta^2_{00}u = \int_0^{\zeta} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
worin der Integrationsweg und die Bedeutung der Wurzelzeichen durch
die Formeln \Go{\Here-e-3-42-4}{(4)} selbst bestimmt ist, wenn der Übergang
\NFolio{3}{138}von 0 zu $u$ in der $u$-Ebene gegeben ist. Es darf aber dann auch der
Integrationsweg in \Go{\Here-e-3-42-5}{(5)} geändert werden, wenn dabei nur keiner der
singulären Punkte $\infty$, $1$, $\dfrac{1}{\varkappa^2}$ überschritten wird.

Die Gleichung \Go{\Here-e-3-42-5}{(5)} läßt sich in folgenden drei Formen schreiben:
\Weq{e-3-42-6}{6}{\begin{aligned}
d\sqrt{\zeta} &= \pi\vartheta^2_{00}\sqrt{(1-\zeta)(1-\varkappa^2\zeta)}\,du,\\
d\sqrt{1-\zeta} &= -\pi\vartheta^2_{00}\sqrt{\zeta(1-\varkappa^2\zeta)}\,du,\\
d\sqrt{1-\varkappa^2\zeta} &= -\pi\vartheta^2_{00}\varkappa^2\sqrt{\zeta(1-\zeta)}\,du.
\end{aligned}}

Führen wir eine neue Variable $v$ ein durch die Gleichung
\Weq{e-3-42-7}{7}{\pi\vartheta^2_{00}u = v,}
so werden die Gleichungen \Go{\Here-e-3-42-5}{(5)}, \Go{\Here-e-3-42-6}{(6)}:
\Weq{e-3-42-8}{8}{v = \frac{1}{2}\int_0^{\zeta} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{e-3-42-9}{9}{\Tight \begin{aligned}
d\sqrt{\zeta} &= \sqrt{(1-\zeta)(1-\varkappa^2\zeta)}\,dv,\\
d\sqrt{1-\zeta} &= -\sqrt{\zeta(1-\varkappa^2\zeta)}\,dv,\\
d\sqrt{1-\varkappa^2\zeta} &= -\varkappa^2\sqrt{\zeta(1-\zeta)}\,dv,
\end{aligned}}
und nun betrachten wir die drei Größen $\sqrt{\zeta} = x$, $\sqrt{1-\zeta} = y$,
$\sqrt{1-\varkappa^2\zeta} = z$ durch \Go{\Here-e-3-42-4}{(4)} und \Go{\Here-e-3-42-7}{(7)} als Funktionen der Variablen $v$
definiert. Nach \Go{\Here-e-3-42-4}{(4)} sind es \emph{eindeutige, doppeltperiodische} und, abgesehen
von einzelnen Punkten, in denen sie unendlich werden, \emph{stetige} Funktionen
von $v$. Sie werden nach Jacobi sinus amplitudinis, cosinus
amplitudinis, $\Delta$ amplitudinis von $v$ genannt und mit $\sinam v$,
$\cosam v$, $\Delta\,\am v$ bezeichnet. Wir wollen uns hier der schon in
\Go{\Here-s-3-14}{\S\,14} erwähnten kürzeren Gudermannschen Bezeichnung
$\sn v$, $\cn v$, $\dn v$ bedienen, wonach
\Weq{e-3-42-10}{10}{\begin{aligned}
\frac{\vartheta_{11}(u)}{\vartheta_{01}(u)} &= \sqrt{\varkappa}\,\sn v,\\
\frac{\vartheta_{10}(u)}{\vartheta_{01}(u)} &= \sqrt{\frac{\varkappa}{\varkappa'}}\,\cn v,\\
\frac{\vartheta_{00}(u)}{\vartheta_{01}(u)} &= \frac{1}{\sqrt{\varkappa'}}\,\dn v.
\end{aligned}}

\NFolio{3}{139}Diese Funktionen genügen nach \Go{\Here-e-3-42-9}{(9)} den Differentialgleichungen
\Weq{e-3-42-11}{11}{\begin{aligned}
\frac{dx}{dv} &= yz,\\
\frac{dy}{dv} &= -zx,\\
\frac{dz}{dv} &= -\varkappa^2xy,
\end{aligned}}
und den Nebenbedingungen:
\Weq{}{12}{\sn 0 = 0, \qquad \cn 0 = 1, \qquad \dn 0 = 1.}

Es bestehen zwischen ihnen die Relationen
\Weq{}{13}{y^2 = 1 - x^2, \qquad z^2 = 1 - \varkappa^2x^2.}

Aus den Fundamentaleigenschaften der $\vartheta$-Funktionen ergeben
sich die ersten Eigenschaften der elliptischen Funktionen:
\[\sn v = -\sn(-v), \qquad \cn v = \cn(-v), \qquad \dn v = \dn(-v),\]
d.\,h. $\sn v$ ist eine ungerade, $\cn v$, $\dn v$ sind gerade Funktionen.

Setzen wir noch
\Weq{}{14}{\pi\vartheta_{00}^2 = 2K, \qquad \pi\vartheta_{00}^2\omega = 2iK',}
und folglich
\Weq{e-3-42-15}{15}{\pi\vartheta_{01}^2 = 2\varkappa'K, \qquad \pi\vartheta_{10}^2 = 2\varkappa K, \qquad \omega = \frac{iK'}{K},}
so erhält $v$ die Werte $K$, $iK'$, $K+iK'$, wenn $u = \frac{1}{2},\Br  \frac{\omega}{2},\Br  \frac{1+\omega}{2}$ wird, und es folgt aus \Go{\Here-e-3-42-4}{(4)} mit Rücksicht auf \Go{\Here-e-3-42-3}{(3)} und \Go{\Here-e-3-21-10}{\S\,21, (10)}:
\Weq{e-3-42-16}{16}{\begin{aligned}
&\sn K = 1, \quad \sn(K+iK') = \frac{1}{\varkappa},\\
&\cn K = 0, \quad \cn(K+iK') = -\frac{i\varkappa'}{\varkappa},\\
&\dn K = \varkappa', \quad \dn(K+iK') = 0,\\
&\sn iK', \quad \cn iK', \quad \dn iK' = \infty.
\end{aligned}}

Nun lassen sich $K$, $K'$ vermittelst \Go{\Here-e-3-42-8}{(8)} durch bestimmte Integrale
ausdrücken, und man erhält, wenn man $v$ von einem Eckpunkte des
Parallelogramms $0, K, K+iK', iK'$ bis zum folgenden längs der
Peripherie verschiebt, also $u$ längs
\[0, \qquad \frac{1}{2}, \qquad \frac{1+\omega}{2}, \qquad \frac{\omega}{2}.\]
\Weq{e-3-42-17}{17}{\Folio{3}{140}K = \frac{1}{2}\int_0^1 \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{18}{\Tight iK' = \frac{1}{2}\int_1^{\frac{1}{\varkappa^2}} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{19}{\Tight -K = \frac{1}{2}\int_{\frac{1}{\varkappa^2}}^{\infty} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{20}{\Tight -iK' = \frac{1}{2}\int_{\infty}^{0} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}.}

Die Werte von $\sqrt{\zeta}$, $\sqrt{1-\zeta}$, $\sqrt{1-\varkappa^2\zeta}$ sind bei diesen Integrationen
durch die Formeln \Go{\Here-e-3-42-4}{(4)} bestimmt. Wenn aber $\omega$ rein
imaginär und infolgedessen $\varkappa^2$ ein positiver echter Bruch und
$K$, $K'$ reell und positiv sind, so sind die Wege für $v$ der reellen
und imaginären Achse parallel, und mit Rücksicht auf die Bemerkungen
am Schluß des \Go{\Here-s-3-25}{\S\,25} zeigen die Formeln \Go{\Here-e-3-42-4}{(4)} folgendes:
\[\begin{array}{lcccl}
\text{In (17) sind} & \sqrt{\zeta}, & \sqrt{1-\zeta}, & \sqrt{1-\varkappa^2\zeta} & \text{reell und positiv,}\\
\text{\dito{} (18) \dito} & \sqrt{\zeta}, & i\sqrt{1-\zeta}, & \sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito}\\
\text{\dito{} (19) \dito} & \sqrt{\zeta}, & i\sqrt{1-\zeta}, & i\sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito}\\
\text{\dito{} (20) \dito} & -i\sqrt{\zeta}, & \sqrt{1-\xi}, & \sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito}
\end{array}
\Sic{3x518}\]
und $\sqrt{\zeta}$ hat auf keinem der Integrationswege ein Maximum oder
Minimum. Es können daher $K$, $K'$ durch die vier folgenden
\emph{reellen Integrale} mit positiver Quadratwurzel erklärt werden:
\[K = \frac{1}{2}\int_0^1 \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{1}{2}\int_{\frac{1}{\varkappa^2}}^{\infty} \frac{d\zeta}{\sqrt{\zeta(\zeta-1)(\varkappa^2\zeta-1)}},\]
\[\Tight K' = \frac{1}{2}\int_{-\infty}^{0} \frac{d\zeta}{\sqrt{-\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{1}{2}\int_1^{\frac{1}{\varkappa^2}} \frac{d\zeta}{\sqrt{\zeta(\zeta-1)(1-\varkappa^2\zeta)}}.\]

\NextFolio{3}{141}\WSec{3}{43}{Die Jacobischen Funktionen $\Theta(v)$, $H(v)$.}{Die Jacobischen Funktionen Θ(v), H(v).}
Wenn man die $\vartheta$-Funktionen der Variablen $u$ als Funktionen
von $v$ betrachtet, so erhält man die Jacobischen $\Theta$-Funktionen.
Wir setzen
\Weq{e-3-43-1}{1}{\begin{aligned}
\vartheta_{01}\left(\frac{v}{2K}, \omega\right) &= \Theta(v),\\
\vartheta_{11}\left(\frac{v}{2K}, \omega\right) &= H(v).
\end{aligned}}
Es sind dann $\Theta(v)$, $H(v)$ als Funktionen $t(v, 2K, 2K')$\Sic{3x519} zu bezeichnen, und nach \Go{\Here-s-3-25}{\S\,25} ist
\Weq{}{2}{\begin{aligned}
\Theta(v) &= 1 - 2q\cos\frac{\pi v}{K} + 2q^4\cos\frac{2\pi v}{K} - 2q^9\cos\frac{3\pi v}{K} + \cdots\\
H(v) &= 2q^{\frac{1}{4}}\sin\frac{\pi v}{2K} - 2q^{\frac{9}{4}}\sin\frac{3\pi v}{2K} + 2q^{\frac{25}{4}}\sin\frac{5\pi v}{2K} - \cdots\\
q &= e^{-\frac{\pi K'}{K}}.
\end{aligned}}

Nach \Go{\Here-e-3-21-8}{\S\,21 (8)} ist
\Weq{e-3-43-3}{3}{\begin{aligned}
H(v) &= -ie^{-\frac{\pi K'}{4K}+\frac{\pi iv}{2K}}\Theta(v+iK'),\\
\Theta(v) &= -ie^{-\frac{\pi K'}{4K}+\frac{\pi iv}{2K}}H(v+iK').
\end{aligned}}
Ferner:
\Weq{e-3-43-4}{4}{\begin{aligned}
\vartheta_{00}\left(\frac{v}{2K}, \omega\right) &= \Theta(v+K),\\
\vartheta_{10}\left(\frac{v}{2K}, \omega\right) &= H(v+K),
\end{aligned}}
wonach, mittels der Formeln \Go{\Here-e-3-42-3}{(3)}, \Go{\Here-e-3-42-10}{(10)}, \Go{\Here-e-3-42-15}{(15) des vorigen Paragraphen} und \Go{\Here-e-3-23-5}{(5), \S\,23}:
\[\sqrt{\varkappa} = \frac{H(K)}{\Theta(K)}, \qquad \sqrt{\varkappa'} = \frac{\Theta(0)}{\Theta(K)},\]
\Weq{}{5}{\Tight \begin{aligned}
&\Theta(K) = \sqrt{\frac{2K}{\pi}}, \quad \Theta(0) = \sqrt{\frac{2\varkappa'K}{\pi}}, \quad H(K) = \sqrt{\frac{2\varkappa K}{\pi}},\\
&H'(0) = \frac{\Theta(0)H(K)}{\Theta(K)} = \sqrt{\frac{2\varkappa\varkappa'K}{\pi}};
\end{aligned}}
endlich die Darstellung der elliptischen Funktionen:
\Weq{e-3-43-6}{6}{\Folio{3}{142}\begin{aligned}
\frac{H(v)}{\Theta(v)} &= \sqrt{\varkappa}\sn v,\\
\frac{H(v+K)}{\Theta(v)} &= \sqrt{\frac{\varkappa}{\varkappa'}}\cn v,\\
\frac{\Theta(v+K)}{\Theta(v)} &= \frac{1}{\sqrt{\varkappa'}}\dn v.
\end{aligned}}

Die Funktionen $\Theta$, $H$ haben, wie aus \Go{\Here-e-3-43-3}{(3)} leicht folgt, die
durch die folgenden Gleichungen ausgedrückte Periodizität:
\Weq{e-3-43-7}{7}{\begin{aligned}
\Theta(v+2nK) &= \Theta(v),\\
\Theta(v+2niK') &= (-1)^n e^{\frac{n^2\pi K'}{K}-\frac{\pi inv}{K}}\Theta(v),
\end{aligned}}
\Weq{e-3-43-8}{8}{\Tight \begin{aligned}
H(v+2nK) &= (-1)^n H(v),\\
H(v+2niK') &= (-1)^n e^{\frac{n^2\pi K'}{K}-\frac{\pi inv}{K}}H(v).
\end{aligned}}

Es ist bisweilen nützlich, die Gleichungen \Go{\Here-e-3-43-3}{(3)}, \Go{\Here-e-3-43-7}{(7)}, \Go{\Here-e-3-43-8}{(8)}
folgendermaßen zusammenzufassen:
\Weq{}{9}{\Phi(v+niK') = i^n e^{\frac{n^2\pi i}{4}\frac{K'}{K}-\frac{\pi inv}{2K}}\Psi(v),\Sic{3x520}}
worin, wenn $n$ \emph{gerade}, $\Phi$ und $\Psi$ beide gleich $\Theta$ oder beide
gleich $H$, wenn $n$ ungerade, $\Phi=\Theta$, $\Psi=H$ oder $\Phi=H$,
$\Psi=\Theta$ zu setzen ist.

Aus \Go{\Here-e-3-22-2}{\S\,22 (2)}, \Go{\Here-e-3-22-4}{(4)} ergeben sich die Additionsformeln:
\Weq{}{10}{\begin{aligned}
\Theta^2(0)\Theta(u+v)\Theta(u-v) &= \Theta^2(u)\Theta^2(v) - H^2(u)H^2(v),\\
\Theta^2(0)H(u+v)H(u-v) &= H^2(u)\Theta^2(v) - \Theta^2(u)H^2(v),
\end{aligned}}
wofür man auch schreiben kann:
\Weq{e-3-43-11}{11}{\begin{aligned}
\Theta^2(0)\Theta(u+v)\Theta(u-v) &= \Theta^2(u)\Theta^2(v)(1-\varkappa^2\sn^2u\sn^2v),\\
\Theta^2(0)H(u+v)H(u-v) &= \Theta^2(u)\Theta^2(v)\varkappa(\sn^2u-\sn^2v).
\end{aligned}}

Wir gehen nun dazu über, die Sätze über die $\vartheta$-Funktionen
auf die elliptischen Funktionen zu übertragen und beginnen mit
dem Additionstheorem.

\WSec{3}{44}{Additionstheorem der elliptischen Funktionen.}{Additionstheorem der elliptischen Funktionen.}
Aus den vier $\vartheta$-Funktionen lassen sich im ganzen zwölf
Quotienten bilden, die nach \Go{\Here-s-3-42}{\S\,42} durch elliptische Funktionen
ausdrückbar sind. Bildet man diese Quotienten für das Argument
$u+v$, so kann man diese nach \Go{\Here-s-3-22}{\S\,22} durch $\vartheta$-Funktionen von $u$
und von $v$ einzeln, also auch durch die entsprechenden elliptischen
Funktionen darstellen, und zwar immer so, daß der Nenner
\NFolio{3}{143}nur Quadrate von $\vartheta$ enthält, also rational durch $\sn^2 u$, $\sn^2 v$ ausgedrückt wird. Nehmen wir, um ein Beispiel durchzuführen, die Formel \Go{\Here-e-3-22-5}{(5), \S\,22}, und dividieren sie einmal durch \Go{\Here-e-3-22-1}{(1)} und dann durch \Go{\Here-e-3-22-4}{(4)} (indem wir das erste Mal in \Go{\Here-e-3-22-5}{(5)} $v$ in $-v$ verwandeln), so folgt:
\[\begin{aligned}
\frac{\vartheta_{01}\vartheta_{10}}{\vartheta_{00}^2}\,\frac{\vartheta_{11}(u+v)}{\vartheta_{00}(u+v)} &= \frac{\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) + \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v)}{\vartheta_{00}^2(u)\vartheta_{00}^2(v) + \vartheta_{11}^2(u)\vartheta_{11}^2(v)},\\
\frac{\vartheta_{10}}{\vartheta_{01}}\,\frac{\vartheta_{00}(u+v)}{\vartheta_{11}(u+v)} &= \frac{\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) - \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v)}{\vartheta_{11}^2(u)\vartheta_{01}^2(v) - \vartheta_{01}^2(u)\vartheta_{11}^2(v)},
\end{aligned}\]
und wenn man $u$, $v$ ersetzt durch $u:2K$, $v:2K$, so kann man nach \Go{\Here-e-3-42-10}{\S\,42 (10)} alles durch elliptische Funktionen ausdrücken. Man erhält so
\Weq{e-3-44-1}{1}{\frac{\sn(u+v)}{\dn(u+v)} = \frac{\dn u\,\sn u\,\cn v + \dn v\,\sn v\,\cn u}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-2}{2}{\Tight \frac{\dn(u+v)}{\sn(u+v)} = \frac{\dn u\,\sn u\,\cn v - \dn v\,\sn v\,\cn u}{\sn^2u - \sn^2v}.}

Auf demselben Wege erhält man aus den Formeln \Go{\Here-e-3-22-6}{(6)}, \Go{\Here-e-3-22-3}{(3)}, \Go{\Here-e-3-22-4}{(4)}; \Go{\Here-e-3-22-7}{(7)}, \Go{\Here-e-3-22-2}{(2)}, \Go{\Here-e-3-22-4}{(4)}; \Go{\Here-e-3-22-8}{(8)}, \Go{\Here-e-3-22-2}{(2)}, \Go{\Here-e-3-22-3}{(3)}; \Go{\Here-e-3-22-9}{(9)}, \Go{\Here-e-3-22-1}{(1)}, \Go{\Here-e-3-22-2}{(2)}; \Go{\Here-e-3-22-10}{(10)}, \Go{\Here-e-3-22-1}{(1)}, \Go{\Here-e-3-22-3}{(3) des \S\,22}:
\Weq{}{3}{\frac{\sn(u+v)}{\cn(u+v)} = \frac{\cn u\,\sn u\,\dn v + \cn v\,\sn v\,\dn u}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{}{4}{\Tight \frac{\cn(u+v)}{\sn(u+v)} = \frac{\cn u\,\sn u\,\dn v - \cn v\,\sn v\,\dn u}{\sn^2u - \sn^2v},}
\Weq{e-3-44-5}{5}{\Tight \sn(u+v) = \frac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{6}{\Tight \frac{1}{\sn(u+v)} = \frac{\sn u\,\cn v\,\dn v - \sn v\,\cn u\,\dn u}{\sn^2u - \sn^2v},}
\Weq{e-3-44-7}{7}{\Tight \cn(u+v) = \frac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{8}{\Tight \frac{1}{\cn(u+v)} = \frac{\cn u\,\cn v + \sn u\,\sn v\,\dn u\,\dn v}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-9}{9}{\Tight \dn(u+v) = \frac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{10}{\Folio{3}{144}\frac{1}{\dn(u+v)} = \frac{\dn u\,\dn v + \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v},}
\Weq{}{11}{\Tight \frac{\dn(u+v)}{\cn(u+v)} = \frac{\dn u\,\dn v\,\cn u\,\cn v + \varkappa'^2\sn u\,\sn v}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-12}{12}{\Tight \frac{\cn(u+v)}{\dn(u+v)} = \frac{\dn u\,\dn v\,\cn u\,\cn v - \varkappa'^2\sn u\,\sn v}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v}.}

Man kann noch mannigfache andere Formeln auf dieselbe Weise herleiten, unter denen wir die folgenden drei anführen, die sich durch Division von \Go{\Here-e-3-22-4}{\S\,22 (4)}, \Go{\Here-e-3-22-3}{(3)}, \Go{\Here-e-3-22-1}{(1)} durch \Go{\Here-e-3-44-2}{(2)} ergeben.
\Weq{e-3-44-13}{13}{\sn(u+v)\,\sn(u-v) = \frac{\sn^2u - \sn^2v}{1 - \varkappa^2\ns^2u\,\sn^2v},\Sic{3x521}}
\Weq{}{14}{\Tight \cn(u+v)\,\cn(u-v) = \frac{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{15}{\Tight \dn(u+v)\,\dn(u-v) = \frac{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v}{1 - \varkappa^2\sn^2u\,\sn^2v}.}

Die wichtigsten unter diesen Formeln sind \Go{\Here-e-3-44-5}{(5)}, \Go{\Here-e-3-44-7}{(7)}, \Go{\Here-e-3-44-9}{(9)}, aus denen sich, wenn auch durch weitläufige Rechnungen, die übrigen alle herleiten lassen. Der Übersicht halber setzen wir sie noch einmal her:
\Weq{e-3-44-16}{16}{\begin{aligned}
\sn(u+v) &= \frac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\cn(u+v) &= \frac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\dn(u+v) &= \frac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v}.
\end{aligned}}

Indem man je zwei dieser Gleichungen kombiniert, kann man ihnen unter anderen die Formen geben:
\Weq{}{17}{\begin{aligned}
\cn(u+v)\,\dn u\,\dn v - \dn(u+v)\,\cn u\,\cn v &= -\varkappa'^2\sn u\,\sn v\\
\dn(u+v)\,\sn u\,\cn v - \sn(u+v)\,\dn u &= -\cn u\,\sn v,\\
\sn(u+v)\,\cn u - \cn(u+v)\,\sn u\,\dn v &= \dn u\,\sn v,\\
\cn(u+v)\,\cn u + \sn(u+v)\,\sn u\,\dn v &= \cn v.
\end{aligned}}

Wir wenden die Formeln \Go{\Here-e-3-44-16}{(16)} zunächst an zur Feststellung der Periodizität der elliptischen Funktionen, die sich natürlich auch aus \Go{\Here-s-3-21}{\S\,21} herleiten läßt. Setzt man in \Go{\Here-e-3-44-16}{(16)} $v = \pm K$, $v = K + iK'$, so folgt aus \Go{\Here-e-3-42-16}{\S\,42 (16)}:
\Weq{e-3-44-18}{18}{\Folio{3}{145}\begin{aligned}
\sn(u \pm K) &= \pm\frac{\cn u}{\dn u},\\
\cn(u \pm K) &= \mp\frac{\varkappa'\,\sn u}{\dn u},\\
\dn(u \pm K) &= \frac{\varkappa'}{\dn u},
\end{aligned}}
\Weq{e-3-44-19}{19}{\Tight \begin{aligned}
\sn(u + K + iK') &= \frac{1}{\varkappa}\,\frac{\dn u}{\cn u},\\
\cn(u + K + iK') &= \frac{i\varkappa'}{\varkappa}\,\frac{1}{\cn u},\\
\dn(u + K + iK') &= \frac{i\varkappa'\,\sn u}{\cn u},
\end{aligned}\Sic{3x523}}
und wenn man in \Go{\Here-e-3-44-19}{(19)} $u$ in $u - K$ verwandelt:
\Weq{e-3-44-20}{20}{\begin{aligned}
\sn(u + iK') &= \frac{1}{\varkappa}\,\frac{1}{\sn u},\\
\cn(u + iK') &= -\frac{i}{\varkappa}\,\frac{\dn u}{\sn u},\\
\dn(u + iK') &= -i\,\frac{\cn u}{\sn u}.
\end{aligned}}

Die Formeln \Go{\Here-e-3-44-20}{(20)} zeigen, daß die drei Funktionen $\sn u$, $\cn u$, $\dn u$ für $u = iK'$ unendlich werden. Bildet man die Quotienten je zweier von ihnen, so folgt:
\Weq{e-3-44-21}{21}{\begin{aligned}
\lim \frac{\sn u}{\cn u} &= i\\
\lim \frac{\sn u}{\dn u} &= i
\end{aligned}\qquad \text{für } u = iK'.\Sic{3x522}}

Mit Hilfe der Relationen \Go{\Here-e-3-44-18}{(18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)} kann man aus jeder Additionsformel drei andere ableiten, indem man $u$ durch $u + K$, $u + K + iK'$, $u + iK'$ ersetzt, also die Vertauschungen macht, die in folgender Tabelle zusammengestellt sind:
\[\begin{array}{ccc}
\sn u, & \cn u, & \dn u, \\ \hline
\dfrac{\cn u}{\dn u}, & \dfrac{-\varkappa'\,\sn u}{\dn u}, & \dfrac{\varkappa'}{\dn u}, \\[2ex]
\dfrac{1}{\varkappa}\dfrac{\dn u}{\cn u}, & \dfrac{i\varkappa'}{\varkappa\,\cn u}, & \dfrac{i\varkappa'\,\sn u}{\cn u}, \\[2ex]
\dfrac{1}{\varkappa\,\sn u}, & \dfrac{-i\,\dn u}{\varkappa\,\sn u}, & \dfrac{-i\,\cn u}{\sn u},
\end{array}\]
\NFolio{3}{146}und dieselben Vertauschungen auch auf $\sn(u \pm v)$, $\cn(u \pm v)$, $\dn(u \pm v)$ anwendet. So ergeben sich z.\,B. die zwölf Formeln \Go{\Here-e-3-44-1}{(1)} bis \Go{\Here-e-3-44-12}{(12)} aus den drei Formeln \Go{\Here-e-3-44-16}{(16)}.

Wendet man diese Vertauschungen auf die Relationen \Go{\Here-e-3-44-18}{(18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)} selber an, so ergibt sich:
\Weq{}{22}{\begin{aligned}
\sn(u+2K) &= -\sn u, & \sn(u+2iK') &= \sn u,\\
\cn(u+2K) &= -\cn u, & \cn(u+2iK') &= -\cn u,\\
\dn(u+2K) &= \dn u, & \dn(u+2iK') &= -\dn u.
\end{aligned}}

Die gemeinschaftlichen Perioden dieser drei Funktionen sind also $4K$, $4iK'$; außerdem hat aber $\sn u$ die Periode $2iK'$, $\dn u$ die Periode $2K$, $\cn u$ die Periode $2K + 2iK'$.

Wir geben nur dem Satz über $\Theta$-Funktionen (\Go{\Here-s-3-21}{\S\,21}) einen anderen Ausdruck, indem wir den folgenden Satz aussprechen:

\emph{Jede doppelt periodische Funktion von $v$ mit den Perioden $2K$, $2iK'$ (die überall den Charakter einer rationalen Funktion hat) ist, wenn sie eine gerade Funktion ist, eine rationale Funktion von $\sn^2v$, und wenn sie eine ungerade Funktion ist, das Produkt von $\sn v\,\cn v\,\dn v$ mit einer rationalen Funktion von $\sn^2v$.}

So kann man jeden Satz, der sich auf homogene Funktionen nullter Ordnung von $\vartheta$-Funktionen bezieht, in einen Satz über elliptische Funktionen verwandeln, und erhält daraus wieder entsprechende Sätze über elliptische Integrale. Man erkennt sofort, daß die Additionsformeln \Go{\Here-e-3-44-16}{(16)} keine anderen sind, als die Formeln \Go{\Here-e-3-13-17}{(17) des \S\,13} im ersten Abschnitt. In derselben Weise liefert uns die Transformationstheorie der $\vartheta$-Funktionen eine Lösung des Jacobischen Transformationsproblems der elliptischen Integrale, wie wir es im \Go{\Here-s-3-8}{\S\,8} dargelegt haben.

Wir wollen dies an den beiden Haupttransformationen zweiter Ordnung nachweisen, die wir im \Go{\Here-s-3-32}{\S\,32} ebenso wie im \Go{\Here-s-3-9}{\S\,9} als Gausssche und Landensche Transformation bezeichnet haben. Nach \Go{\Here-s-3-32}{\S\,32} ist für die Gausssche Transformation
\Weq{e-3-44-23}{23}{\frac{\vartheta_{10}\left(0,\dfrac{\omega}{2}\right)\vartheta_{11}\left(u,\dfrac{\omega}{2}\right)}{\vartheta_{00}\left(0,\dfrac{\omega}{2}\right)\vartheta_{01}\left(u,\dfrac{\omega}{2}\right)} = \frac{2\,\vartheta_{01}(u)\,\vartheta_{11}(u)}{\vartheta_{01}^2(u) + \vartheta_{11}^2(u)},}
\Weq{e-3-44-24}{24}{\Tight \frac{\vartheta_{10}\left(0,\dfrac{\omega}{2}\right)^2}{\vartheta_{00}\left(0,\dfrac{\omega}{2}\right)^2} = \frac{2\,\vartheta_{10}\,\vartheta_{00}}{\vartheta_{00}^2 + \vartheta_{10}^2} = \frac{2\sqrt{\varkappa}}{1+\varkappa},}
\Weq{e-3-44-25}{25}{\Folio{3}{147}\vartheta_{00}\left(0,\frac{\omega}{2}\right)^{2}=\vartheta_{00}^{2}+\vartheta_{10}^{2}=(1+\varkappa)\,\vartheta_{00}^{2}.}

Nach \Go{\Here-s-3-42}{\S\,42} erhalten wir also eine Beziehung zwischen elliptischen Funktionen mit zwei verschiedenen Moduln, und es ist, wenn $\lambda$, $L$, $L'$ aus $\varkappa$, $K$, $K'$ durch die Vertauschung $\left(\omega,\dfrac{\omega}{2}\right)$ hervorgehen, nach \Go{\Here-e-3-44-23}{(23)}, \Go{\Here-e-3-44-24}{(24)}, \Go{\Here-e-3-44-25}{(25)}
\Weq{e-3-44-26}{26}{\lambda=\frac{2\sqrt{\varkappa}}{1+\varkappa},\quad L=(1+\varkappa)\,K,\quad L'=(1+\varkappa)\,K'\Sic{3x524}}
\Weq{}{27}{\Tight \sn\bigl[(1+\varkappa)\,v,\ \lambda\bigr]=\frac{(1+\varkappa)\sn v}{1+\varkappa\sn^{2}v},}
wenn der Deutlichkeit halber der Modul unter dem Funktionszeichen sn als zweites Argument mit aufgeführt ist.

Für die Landensche Transformation ist
\[\begin{aligned}
\frac{\vartheta_{11}(2u,\,2\omega)}{\vartheta_{01}(2u,\,2\omega)}&=\frac{\vartheta_{10}(u)\,\vartheta_{11}(u)}{\vartheta_{00}(u)\,\vartheta_{01}(u)},\\[4pt]
\frac{\vartheta_{01}(0,\,2\omega)^{2}}{\vartheta_{00}(0,\,2\omega)^{2}}&=\frac{2\,\vartheta_{00}\vartheta_{01}}{\vartheta_{00}^{2}+\vartheta_{01}^{2}}=\frac{2\sqrt{\varkappa'}}{1+\varkappa'},\\[4pt]
2\,\vartheta_{00}^{2}(0,\,2\omega)&=(1+\varkappa')\,\vartheta_{00}^{2},
\end{aligned}\]
daraus, wenn $\lambda$, $\lambda'$, $L$, $L'$ durch die Vertauschung $(\omega,2\omega)$ aus $\varkappa$, $\varkappa'$, $K$, $K'$ entstehen:
\Weq{e-3-44-28}{28}{\begin{aligned}
\lambda'&=\frac{2\sqrt{\varkappa'}}{1+\varkappa'}, \qquad \sqrt{\lambda}=\frac{\varkappa}{1+\varkappa'}, \qquad \lambda=\frac{1-\varkappa'}{1+\varkappa'},\\[4pt]
2L&=(1+\varkappa')\,K, \qquad\qquad\qquad L'=(1+\varkappa')\,K',
\end{aligned}}
\Weq{e-3-44-29}{29}{\Tight \sn\bigl[(1+\varkappa')\,v,\ \lambda\bigr]=\frac{(1+\varkappa')\sn v\cn v}{\dn v},}
und in \Go{\Here-e-3-44-26}{(26)} bis \Go{\Here-e-3-44-29}{(29)} erkennt man nach \Go{\Here-s-3-42}{\S\,42} die Formeln \Go{\Here-e-3-9-2}{(2)} und \Go{\Here-e-3-9-4}{(4) des \S\,9}.

\WSec{3}{45}{Die lineare Transformation der elliptischen Funktionen.}{Die lineare Transformation der elliptischen Funktionen.}
Die Einwirkung der linearen Transformation auf die elliptischen Funktionen übersieht man am besten aus der Darstellung durch die $\sigma$-Funktionen. Man erhält aus \Go{\Here-e-3-42-4}{(4)} oder \Go{\Here-e-3-42-10}{(10), \S\,42} und den Formeln \Go{\Here-e-3-37-4}{(4)}, \Go{\Here-e-3-37-6}{(6) des \S\,37}:
\Weq{e-3-45-1}{1}{\Folio{3}{148}\begin{aligned}
\frac{\omega_{1}}{2K}\sn\frac{2Ku}{\omega_{1}}&=\frac{\sigma(u)}{\sigma_{01}(u)},\\
\cn\frac{2Ku}{\omega_{1}}&=\frac{\sigma_{10}(u)}{\sigma_{01}(u)},\\
\dn\frac{2Ku}{\omega_{1}}&=\frac{\sigma_{00}(u)}{\sigma_{01}(u)},
\end{aligned}}
oder auch, indem man von der Homogeneität der $\sigma$-Funktion Gebrauch macht [\Go{\Here-e-3-37-8}{\S\,37\,(8)}]:
\Weq{e-3-45-2}{2}{\begin{aligned}
\sn v&=\frac{\sigma(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')},\\
\cn v&=\frac{\sigma_{10}(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')},\\
\dn v&=\frac{\sigma_{00}(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')}.
\end{aligned}}

Die auf der rechten Seite von \Go{\Here-e-3-45-2}{(2)} vorkommenden $\sigma$-Funktionen hängen nur von den beiden Variablen $v$, $\omega$ ab und es kommt zunächst darauf an, die Änderung dieser Funktionen bei Anwendung der Fundamentaltransformationen
\[(\omega,\ \omega+1), \qquad \left(\omega,\ -\frac{1}{\omega}\right)\]
zu bestimmen. Wegen
\[\pi\,\vartheta_{00}^{2}=2K, \qquad 2iK'=2\omega K\]
erhält man aus \Go{\Here-e-3-31-6}{\S\,31\,(6)} und \Go{\Here-e-3-31-11}{(11)} die entsprechenden Änderungen:
\[\begin{aligned}
&\omega, && 2K, && 2iK', && \varkappa, && \varkappa',\\
&\omega+1, && 2\varkappa'K, && 2\varkappa'(K+iK'), && \frac{i\varkappa}{\varkappa'}, && \frac{1}{\varkappa'},\\
&-\frac{1}{\omega}, && 2K', && 2iK, && \varkappa', && \varkappa.
\end{aligned}\]

Setzt man für den Augenblick:
\[f(v,\omega)=\sigma(v,\,2K,\,2iK'),\]
so ergibt sich:
\[\begin{aligned}
f(v,\omega+1)&=\sigma\bigl[v,\,2\varkappa'K,\,2\varkappa'(K+iK')\bigr]\\
&=\sigma(v,\,2\varkappa'K,\,2\varkappa'iK')\ \text{[nach \S\,35\,(7)]}\\
&=\varkappa'\,\sigma\!\left(\frac{v}{\varkappa'},\,2K,\,2iK'\right)\ \text{[nach \S\,37\,(8)]},\\
f\!\left(v,-\frac{1}{\omega}\right)&=\sigma(v,\,2K',\,2iK)\\
&=\sigma(v,\,-2iK,\,2K')\ \text{[nach \S\,35\,(7)]}\\
&=-i\,\sigma(iv,\,2K,\,2iK')\ \text{[nach \S\,37\,(8)]},
\end{aligned}\]
\NFolio{3}{149}und wenn man für die drei übrigen $\sigma$-Funktionen das entsprechende macht und \Go{\Here-e-3-36-7}{\S\,36\,(7)} berücksichtigt, so erhält man die folgenden zusammengehörigen Vertauschungen:
\Weq{e-3-45-3}{3}{\begin{aligned}
&\omega, && \sigma(v), && \sigma_{00}(v), && \sigma_{01}(v), && \sigma_{10}(v),\\
&\omega+1, && \varkappa'\sigma\!\left(\frac{v}{\varkappa'}\right), && \sigma_{01}\!\left(\frac{v}{\varkappa'}\right), && \sigma_{00}\!\left(\frac{v}{\varkappa'}\right), && \sigma_{10}\!\left(\frac{v}{\varkappa'}\right),\\
&-\frac{1}{\omega}, && -i\,\sigma(iv), && \sigma_{00}(iv), && \sigma_{10}(iv), && \sigma_{01}(iv),
\end{aligned}}
worin die Perioden $2K$, $2iK'$ sind. Daraus folgen nach \Go{\Here-e-3-45-2}{(2)} die beiden ersten linearen Transformationen der elliptischen Funktionen:
\Weq{e-3-45-4}{4}{\begin{aligned}
\sn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\varkappa'\,\frac{\sn v}{\dn v},\\
\cn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\frac{\cn v}{\dn v},\\
\dn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\frac{1}{\dn v}.
\end{aligned}}
\Weq{e-3-45-5}{5}{\Tight \begin{aligned}
\sn(iv,\varkappa')&=i\,\frac{\sn v}{\cn v},\\
\cn(iv,\varkappa')&=\frac{1}{\cn v},\\
\dn(iv,\varkappa')&=\frac{\dn v}{\cn v}.
\end{aligned}}

Die erste Formel \Go{\Here-e-3-45-5}{(5)} zeigt nach \Go{\Here-e-3-44-21}{\S\,44\,(21)}, daß $\sn(v,\varkappa')=1$ wird, wenn $v=K'$ wird. Daraus ergibt sich nach \Go{\Here-e-3-42-17}{\S\,42\,(17)} die zweite häufig gebrauchte Darstellung für $K'$:
\Weq{}{6}{K'=\frac{1}{2}\int\limits_{0}^{1}\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa'^{2}\zeta)}}.}

Aus \Go{\Here-e-3-45-4}{(4)}, \Go{\Here-e-3-45-5}{(5)} erhält man die übrigen Fälle der linearen Transformation durch wiederholte Anwendung. Setzt man in \Go{\Here-e-3-45-4}{(4)} $iv$, $\varkappa'$ an Stelle von $v$, $\varkappa$ und wendet \Go{\Here-e-3-45-5}{(5)} an, so folgt:
\Weq{}{7}{\begin{aligned}
\sn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=i\varkappa\,\frac{\sn v}{\dn v},\\
\cn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=\frac{1}{\dn v},\\
\dn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=\frac{\cn v}{\dn v}.
\end{aligned}}

\NFolio{3}{150}Ersetzt man umgekehrt in \Go{\Here-e-3-45-5}{(5)} $v$, $\varkappa$, $\varkappa'$ durch $\varkappa'v$, $\dfrac{i\varkappa}{\varkappa'}$, $\dfrac{1}{\varkappa'}$ und wendet \Go{\Here-e-3-45-4}{(4)} an, so folgt:
\Weq{}{8}{\begin{aligned}
\sn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=i\varkappa'\,\frac{\sn v}{\cn v},\\
\cn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=\frac{\dn v}{\cn v},\\
\dn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=\frac{1}{\cn v}.
\end{aligned}}

Ersetzt man hierin wieder $v$ durch $iv$ und $\varkappa$, $\varkappa'$ durch $\varkappa'$, $\varkappa$ und wendet \Go{\Here-e-3-45-5}{(5)} an, so findet man:
\Weq{e-3-45-9}{9}{\begin{aligned}
\sn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\varkappa\sn v,\\
\cn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\dn v,\\
\dn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\cn v,
\end{aligned}}
womit die sechs Klassen der linearen Transformationen erschöpft sind, da eine noch häufigere Wiederholung zu keinen neuen Formeln Anlaß gibt.

\WSec{3}{46}{Die Weierstrasssche $\wp$-Funktion.}{Die Weierstrasssche ℘-Funktion.}
Die linearen Transformationen der elliptischen Funktionen legen es nahe, eine elliptische Funktion zu suchen, die, wie die $\sigma$-Funktion selbst, den linearen Transformationen gegenüber unveränderlich ist. Um eine solche Funktion zu bilden, setzen wir zunächst die Gleichungen \Go{\Here-e-3-45-1}{(1) des vorigen Paragraphen} in folgende Form:
\Weq{e-3-46-1}{1}{\begin{aligned}
\frac{\sigma_{10}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{\cn v}{\sn v},\\
\frac{\sigma_{00}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{\dn v}{\sn v},\\
\frac{\sigma_{01}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{1}{\sn v},
\end{aligned}}
worin zur Abkürzung
\Weq{}{2}{v=\frac{2Ku}{\omega_{1}}}
gesetzt ist. Hieraus schließt man mit Hilfe der Relationen
\[\Folio{3}{151}\cn^2v = 1-\sn^2v, \qquad \dn^2v = 1-\varkappa^2\sn^2v,\]
\[\Tight \begin{aligned}
\frac{\sigma_{01}^2(u)}{\sigma^2(u)}-\frac{\sigma_{10}^2(u)}{\sigma^2(u)} &= \frac{4K^2}{\omega_1^2}, \\
\frac{\sigma_{01}^2(u)}{\sigma^2(u)}-\frac{\sigma_{00}^2(u)}{\sigma^2(u)} &= \frac{4K^2}{\omega_1^2}\varkappa^2.
\end{aligned}\]

Es lassen sich daher drei von $u$ unabhängige (also nur von $\omega_1$, $\omega_2$ abhängige)
Größen $e_1$, $e_2$, $e_3$ so bestimmen, daß
\Weq{e-3-46-3}{3}{\frac{\sigma_{10}^2(u)}{\sigma^2(u)}+e_1 = \frac{\sigma_{00}^2(u)}{\sigma^2(u)}+e_2 = \frac{\sigma_{01}^2(u)}{\sigma^2(u)}+e_3 = \wp(u),}
worin $\wp(u)$ eine durch \Go{\Here-e-3-46-3}{(3)} neu definierte, doppelt periodische Funktion ist. Die
Größen $e_1$, $e_2$, $e_3$ können irgend welche sein, wenn sie nur den Bedingungen
\Weq{}{4}{e_1-e_3 = \frac{4K^2}{\omega_1^2}, \quad e_2-e_3 = \frac{4K^2}{\omega_1^2}\varkappa^2}
genügen. Es steht uns also frei, zur völligen Bestimmung derselben noch die Bedingung
\Weq{}{5}{e_1+e_2+e_3 = 0}
hinzuzufügen. Dann ergeben sich für $e_1$, $e_2$, $e_3$ folgende Ausdrücke:
\Weq{}{6}{\begin{aligned}
e_1 &= \frac{4K^2}{\omega_1^2}\frac{1+\varkappa'^2}{3}, \\
e_2 &= -\frac{4K^2}{\omega_1^2}\frac{\varkappa'^2-\varkappa^2}{3}, \\
e_3 &= -\frac{4K^2}{\omega_1^2}\frac{1+\varkappa^2}{3}.
\end{aligned}}

Die Funktion $\wp(u)$, welche die Perioden $\omega_1$, $\omega_2$ besitzt, wird hiernach durch \Go{\Here-e-3-46-1}{(1)}
ausgedrückt:
\Weq{e-3-46-7}{7}{\wp(u) = \frac{4K^2}{\omega_1^2}\left(\frac{1}{\sn^2v}-\frac{1+\varkappa^2}{3}\right).}

Die Funktion $\wp(u)$ hat die gewünschte Eigenschaft der Unveränderlichkeit bei linearen
Transformationen, wie man aus dem Ausdruck
\Weq{e-3-46-8}{8}{\wp(u) = \frac{1}{3}\frac{\sigma_{00}^2(u)+\sigma_{01}^2(u)+\sigma_{10}^2(u)}{\sigma^2(u)}}
erkennt.

Infolge von \Go{\Here-e-3-46-3}{(3)} vertauschen sich die $e_1$, $e_2$, $e_3$ bei einer linearen Transformation
in derselben Weise wie die $\sigma_{10}$, $\sigma_{00}$, $\sigma_{01}$; eine symmetrische Funktion
derselben ist daher bei einer linearen Transformation
\NFolio{3}{152}ungeändert und wird eine \emph{Invariante} genannt. Es gibt deren zwei fundamentale,
die wir mit $g_2$, $g_3$ bezeichnen:
\Weq{e-3-46-9}{9}{\begin{aligned}
g_2 &= -4(e_2e_3+e_3e_1+e_1e_2) = 2(e_1^2+e_2^2+e_3^2) \\
&= \frac{64}{3}\frac{K^4}{\omega_1^4}(1-\varkappa^2\varkappa'^2),
\end{aligned}}
\Weq{e-3-46-10}{10}{\Tight g_3 = 4e_1e_2e_3 = \frac{2^8}{27}\frac{K^6}{\omega_1^6}(2+\varkappa^2\varkappa'^2)(\varkappa'^2-\varkappa^2),}
und wir fügen noch die unter dem Namen der \emph{Diskriminante} bekannte Funktion bei:
\Weq{e-3-46-11}{11}{\begin{aligned}
G &= (e_2-e_3)^2(e_3-e_1)^2(e_1-e_2)^2 = \frac{1}{16}(g_2^3-27g_3^2) \\
&= \frac{(2K)^{12}}{\omega_1^{12}}\varkappa^4\varkappa'^4,
\end{aligned}}
wofür nach \Go{\Here-e-3-43-3}{\S\,43 (3)}, (15)\Sic{3x525} und \Go{\Here-e-3-34-2}{\S\,34 (2)} auch gesetzt werden kann:
\Weq{e-3-46-12}{12}{G = \frac{2^8\pi^{12}\eta(\omega)^{24}}{\omega_1^{12}}.}
$\wp(u)$, $g_2$, $g_3$, $G$ sind homogene Funktionen, wie folgende Relationen zeigen, worin
$\lambda$ ein willkürlicher Faktor ist.
\Weq{e-3-46-13}{13}{\begin{aligned}
\wp(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-2}\wp(u, \omega_1, \omega_2), \\
\wp'(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-3}\wp'(u, \omega_1, \omega_2), \\
g_2(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-4}g_2(\omega_1, \omega_2), \\
g_3(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-6}g_3(\omega_1, \omega_2), \\
G(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-12}G(\omega_1, \omega_2).
\end{aligned}}

Setzen wir, wie in \Go{\Here-e-3-45-2}{\S\,45 (2)}
\[\omega_1 = 2K, \qquad \omega_2 = 2iK',\]
so wird
\Weq{}{14}{\begin{aligned}
e_1 &= \frac{1+\varkappa'^2}{3}, \quad e_2 = -\frac{\varkappa'^2-\varkappa^2}{3}, \quad e_3 = -\frac{1+\varkappa^2}{3}, \\
g_2 &= \frac{4}{3}(1-\varkappa^2\varkappa'^2), \quad g_3 = \frac{4}{27}(\varkappa'^2-\varkappa^2)(2+\varkappa^2\varkappa'^2), \\
G &= \varkappa^4\varkappa'^4.
\end{aligned}}

Wenn wir $\omega_1$ aus den allgemeinen Ausdrücken \Go{\Here-e-3-46-9}{(9)}, \Go{\Here-e-3-46-10}{(10)}, \Go{\Here-e-3-46-11}{(11)} für $g_2$, $g_3$, $G$
eliminieren, so erhalten wir homogene Funktionen nullter Ordnung, also Funktionen von
$\omega$ allein, die bei \emph{linearen Transformationen ungeändert} bleiben. Solche Funktionen
sind $g_2^3:G$, $g_3^2:G$. Wir heben unter diesen Funktionen, die sich alle aufeinander
zurückführen lassen, eine hervor, die wir mit
\NFolio{3}{153}$j(\omega)$ bezeichnen und schlechtweg die \emph{Invariante} nennen und so definieren:
\Weq{e-3-46-15}{15}{j(\omega) = 2^8\frac{(1-\varkappa^2\varkappa'^2)^3}{\varkappa^4\varkappa'^4},}
woraus wir erhalten:
\Weq{e-3-46-16}{16}{\begin{aligned}
\frac{4\cdot 27g_2^3}{G} &= j(\omega), \\
\frac{4\cdot 27\cdot 27g_3^2}{G} &= j(\omega)-27\cdot 64 = \frac{64\cdot (2+\varkappa^2\varkappa'^2)^2(\varkappa'^2-\varkappa^2)^2}{\varkappa^4\varkappa'^4}.
\end{aligned}}

Als Funktion von $\varkappa^2$ betrachtet, hat die Funktion $j(\omega)$ die Eigenschaft,
ungeändert zu bleiben, wenn $\varkappa^2$ durch einen der sechs Werte
\[\varkappa^2, \quad \varkappa'^2, \quad \frac{1}{\varkappa^2}, \quad \frac{1}{\varkappa'^2}, \quad -\frac{\varkappa^2}{\varkappa'^2}, \quad -\frac{\varkappa'^2}{\varkappa^2}\]
ersetzt wird.

Wenn wir nach \Go{\Here-e-3-46-7}{(7)} den Differentialquotienten der Funktion $\wp(u)$ bilden, so erhalten wir
\Weq{}{17}{\wp'(u) = -\frac{16K^3}{\omega_1^3}\frac{\cn v\,\dn v}{\sn^3v} = -2\frac{\sigma_{00}(u)\sigma_{10}(u)\sigma_{01}(u)}{\sigma(u)^3}}
und daraus nach \Go{\Here-e-3-46-3}{(3)}:
\Weq{e-3-46-18}{18}{\begin{aligned}
\wp'(u)^2 &= 4[\wp(u)-e_1][\wp(u)-e_2][\wp(u)-e_3] \\
&= 4\wp(u)^3-g_2\wp(u)-g_3,
\end{aligned}}
oder endlich
\Weq{}{19}{du = \frac{d\wp}{\sqrt{4\wp^3-g_2\wp-g_3}},}
woraus man ersieht, daß die Funktion $\wp(u)$ in derselben Beziehung zur
Weierstrassschen Normalform des elliptischen Differentials steht, wie die
Funktion $\sn v$ zu der Legendreschen.

\WSec{3}{47}{Die elliptischen Transzendenten zweiter Gattung.}{Die elliptischen Transzendenten zweiter Gattung.}
Jacobi hat als Transzendente zweiter Gattung die Funktion
\Weq{}{1}{Z(v) = \frac{\Theta'(v)}{\Theta(v)} = \frac{d\log\Theta(v)}{dv}}
eingeführt. Die Beziehung dieser Funktion zu den elliptischen Integralen zweiter Gattung
ergibt sich aus der Formel \Go{\Here-e-3-23-16}{(16) des \S\,23}, wobei gleich bemerkt sei, daß ganz ähnliche
Betrachtungen an die dortigen Formeln \Go{\Here-e-3-23-15}{(15)}, \Go{\Here-e-3-23-17}{(17)}, \Go{\Here-e-3-23-18}{(18)} anzuknüpfen wären, die aber nicht
zu wesentlich neuen Resultaten führen.

\NFolio{3}{154}Setzen wir dort $v:2K$ an Stelle von $v$, so ergibt sich aus \Go{\Here-s-3-42}{\S\,42} und 43:
\Weq{e-3-47-2}{2}{\begin{aligned}
\frac{d^2\log\Theta(v)}{dv^2} &= \frac{1}{4K^2}\frac{\vartheta_{01}''}{\vartheta_{01}}-\varkappa^2\sn^2v \\
&= \frac{1}{4K^2}\frac{\vartheta_{01}''}{\vartheta_{01}}-1+\dn^2v.
\end{aligned}}
Wir setzen
\Weq{}{3}{1-\frac{\vartheta_{01}''}{4K^2\vartheta_{01}} = \frac{E}{K},}
und erhalten durch Integration von \Go{\Here-e-3-47-2}{(2)}
\[\frac{d\log\Theta(v)}{dv} = Z(v) = -\frac{E}{K}v+\int_0^v \dn^2v\,dv,\]
oder indem wir
\Weq{}{4}{E(v) = \int_0^v \dn^2v\,dv}
setzen:
\Weq{e-3-47-5}{5}{Z(v) = E(v)-\frac{E}{K}v, \qquad \frac{dZ(v)}{dv} = \dn^2v-\frac{E}{K}.}

Die Funktionen $\Theta(v)$ und $\Theta(v+K)$ sind gerade Funktionen und daher ist $\Theta'(0)$
und $\Theta'(K) = 0$. Wenn wir also in \Go{\Here-e-3-47-5}{(5)} $v=K$ setzen, so folgt:
\Weq{}{6}{E = \int_0^K \dn^2v\,dv.}

Führt man noch für $dv$ das Differential
\[\frac{1}{2}\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}\]
ein [\Go{\Here-e-3-42-8}{\S\,42 (8)}], so erhält man für $E(v)$ ein elliptisches Integral \emph{zweiter Gattung} (\Go{\Here-s-3-11}{\S\,11}):
\Weq{}{7}{E(v) = \frac{1}{2}\int_0^{\zeta} \frac{d\zeta(1-\varkappa^2\zeta)}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{8}{\Tight E = \frac{1}{2}\int_0^1 \frac{d\zeta(1-\varkappa^2\zeta)}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
wo letzteres Integral in demselben Sinne zu nehmen ist, wie \Go{\Here-e-3-42-17}{\S\,42 (17)}.

\NFolio{3}{155}$E(v)$ und $Z(v)$ sind \emph{ungerade Funktionen} des Arguments.

Aus dem Additionstheorem der $\Theta$-Funktion [\Go{\Here-e-3-43-11}{\S\,43 (11)}] ergibt
sich durch logarithmische Differentiation:
\Weq{}{9}{Z(u+v)+Z(u-v) = 2\,Z(u) - \dfrac{2\,\varkappa^2\,\sn^2v\,\sn u\,\cn u\,\dn u}{1-\varkappa^2\,\sn^2u\,\sn^2v},}
\Weq{e-3-47-10}{10}{\Tight Z(u+v)-Z(u-v) = 2\,Z(v) - \dfrac{2\,\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}.}

Hierin kann $Z$ auch durch $E$ ersetzt werden und durch
Addition ergibt sich [\Go{\Here-e-3-44-16}{\S\,44 (16)}]:
\Weq{}{11}{E(u)+E(v)-E(u+v) = \varkappa^2\,\sn u\,\sn v\,\sn(u+v).}

Hieraus erhält man die Periodeneigenschaften der Funktion
$E(u)$, wenn man $v=\pm K$, $K+iK'$ setzt. Man kommt aber
auch auf folgendem Wege dazu.

Aus der ersten Gleichung \Go{\Here-e-3-43-3}{\S\,43 (3)} folgt:
\[\dfrac{d\log H(v)}{dv} = Z(v+iK') + \dfrac{i\pi}{2K},\]
und demnach aus \Go{\Here-e-3-43-6}{\S\,43 (6)} und \Go{\Here-e-3-42-11}{\S\,42 (11)}:
\Weq{e-3-47-12}{12}{\begin{aligned}
Z(v+iK') &= Z(v)+\dfrac{\cn v\,\dn v}{\sn v}-\dfrac{i\pi}{2K},\\
Z(v+K) &= Z(v)-\dfrac{\varkappa^2\,\sn v\,\cn v}{\dn v},
\end{aligned}}
und wenn man in der ersten dieser Formeln $v=K$ setzt:
\Weq{}{13}{Z(K+iK') = -\dfrac{i\pi}{2K}.}

Durch zweimalige Anwendung der Formeln \Go{\Here-e-3-47-12}{(12)} [mit Rücksicht
auf \Go{\Here-e-3-44-18}{\S\,44 (18)}, \Go{\Here-e-3-44-20}{(20)}]:
\Weq{}{14}{\begin{aligned}
Z(v+2\,iK') &= Z(v)-\dfrac{i\pi}{K},\\
Z(v+2K) &= Z(v).
\end{aligned}}

Überträgt man diese Gleichungen auf die Funktion $E(v)$, so
folgt:
\Weq{e-3-47-15}{15}{\begin{aligned}
E(v+iK') &= E(v)+\dfrac{\cn v\,\dn v}{\sn v}+\dfrac{i\,E\,K'}{K}-\dfrac{i\pi}{2K},\\
E(v+K) &= E(v)+E-\dfrac{\varkappa^2\,\sn v\,\cn v}{\dn v}.
\end{aligned}}
\Weq{}{16}{\Tight \begin{aligned}
E(v+2\,iK') &= E(v)+\dfrac{2\,i\,E\,K'}{K}-\dfrac{i\pi}{K},\\
E(v+2K) &= E(v)+2\,E.
\end{aligned}}

\NFolio{3}{156}Wenn wir in \Go{\Here-e-3-47-15}{(15)} $v=K$ setzen und eine Größe $E'$ durch
die Gleichung definieren:
\Weq{}{17}{E(K+iK') = E + i(K'-E'),}
so erhält man die unter dem Namen der \emph{Legendreschen Relation} bekannte Formel
\Weq{e-3-47-18}{18}{EK' + KE' - KK' = \frac{\pi}{2}\,.}

Die Bedeutung der hier eingeführten Größe $E'$ erkennt man,
wenn man die Legendresche Relation auf einem zweiten Wege
ableitet, mit Benutzung einer der linearen Transformationen.

Es ergibt sich, wenn man in \Go{\Here-e-3-31-11}{\S\,31 (11)} setzt:
\[u = \frac{v}{2K}, \qquad \omega = \frac{iK'}{K}, \qquad \frac{u}{\omega} = \frac{v}{2iK'},\]
nach \Go{\Here-e-3-43-1}{\S\,43 (1)}, \Go{\Here-e-3-43-4}{(4)}:
\Weq{}{19}{\sqrt{K}\, e^{-\frac{\pi v^2}{4KK'}} \,\Theta(iv,\varkappa') = \sqrt{K'}\, H(v+K),}
und daraus durch logarithmische Differentiation
\Weq{}{20}{iZ(iv,\varkappa') = \frac{\pi v}{2KK'} + \frac{H'(v+K)}{H(v+K)}}
oder nach \Go{\Here-e-3-43-6}{\S\,43 (6)}
\Weq{e-3-47-21}{21}{iZ(iv,\varkappa') = \frac{\pi v}{2KK'} + Z(v) + \frac{d\log \cn v}{dv}\,.}

Es ist aber nach \Go{\Here-e-3-47-5}{(5)}
\[i\,\frac{dZ(iv,\varkappa')}{dv} = -\,\dn^2(iv,\varkappa') + \frac{E'}{K'},\]
wenn jetzt $E'$ die Bedeutung hat:
\Weq{}{22}{E' = \int\limits_v^{K'} \dn^2(v,\varkappa')\, dv,\Sic{3x526}}
also aus $E$ durch Vertauschung von $\varkappa$ mit $\varkappa'$ hervorgeht. Setzt man aber
in \Go{\Here-e-3-47-21}{(21)} $v=0$, nachdem man zuvor differentiiert hat, so ergibt
sich wiederum die Relation \Go{\Here-e-3-47-18}{(18)}, woraus folgt, daß $E'$ beide
Male dieselbe Größe ist.

\WSec{3}{48}{Die elliptischen Transzendenten dritter Gattung.}{Die elliptischen Transzendenten dritter Gattung.}
Wenn wir die Formel \Go{\Here-e-3-47-10}{(10) des vorigen Paragraphen}:
\[\frac{\Theta'(u+v)}{\Theta(u+v)} - \frac{\Theta'(u-v)}{\Theta(u-v)} = 2Z(v) - \frac{2\varkappa^2\,\sn^2 u\,\sn v\,\cn v\,\dn v}{1 - \varkappa^2\,\sn^2 u\,\sn^2 v}\]
\NFolio{3}{157}in bezug auf $u$ integrieren, so folgt:
\Weq{e-3-48-1}{1}{\dfrac{1}{2}\log\dfrac{\Theta(u-v)}{\Theta(u+v)}+u\,Z(v) = \int_0^u \dfrac{\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}\,du,}
und wir können noch die auf gleiche Weise [aus \Go{\Here-e-3-43-11}{\S\,43 (11)}]
herzuleitende Formel:
\Weq{e-3-48-2}{2}{\dfrac{1}{2}\log\dfrac{H(v-u)}{H(v+u)}+u\,Z(v) = \int_0^u \dfrac{\sn v\,\cn v\,\dn v\,du}{\sn^2u-\sn^2v}}
hinzufügen, die übrigens auch aus \Go{\Here-e-3-48-1}{(1)} abgeleitet werden kann.
Wir setzen nun mit Jacobi
\Weq{}{3}{\Pi(u,v) = \int_0^u \dfrac{\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}\,du,}
und nennen $\Pi(u,v)$ die Transzendente \emph{dritter
Gattung} mit dem Argument $u$ und dem Parameter $v$. Ersetzt
man $du$ durch den Ausdruck:
\[\dfrac{d\zeta}{2\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}\]
und $\sn^2u$ durch $\zeta$, so ergibt sowohl \Go{\Here-e-3-48-1}{(1)} als \Go{\Here-e-3-48-2}{(2)}
ein elliptisches Integral dritter Gattung, wie wir es in \Go{\Here-s-3-11}{\S\,11}
kennen gelernt haben.

Aus \Go{\Here-e-3-48-1}{(1)} folgt zunächst
\Weq{e-3-48-4}{4}{\Pi(u,v)-u\,Z(v) = \Pi(v,u)-v\,Z(u),}
oder der Jacobische Satz über die \emph{Vertauschung von
Argument und Parameter}.

Die Funktion $\Pi(u,v)$ verschwindet, wenn $v=K$ oder
$v=K+iK'$ ist, weil für den ersteren Wert $\cn v$, für
den zweiten $\dn v$ gleich Null ist. Setzen wir daher
diese Werte für $u$ in \Go{\Here-e-3-48-4}{(4)} ein, so folgt
\Weq{}{5}{\begin{aligned}
\Pi(K,v) &= K\,Z(v)\\
\Pi(K+iK',v) &= (K+iK')\,Z(v)+\dfrac{i\pi v}{2K}\ [\text{\S\,47, (13)}],
\end{aligned}}
wodurch die vollständigen Integrale dritter Gattung auf die
zweite Gattung zurückgeführt sind.

Wir wollen noch das Additionstheorem der $\Pi$-Funktion
ableiten, das Jacobi in den Fund. nova art.~53--55\footnote{C.\,G.\,J.\ Jacobis gesammelte Werke, Berlin 1881, Bd.~I, S.~204.} in verschiedenen
\NFolio{3}{158}Formen gibt, die nur mühsam aufeinander zurückführbar
sind. Zunächst erhalten wir aus der Definition \Go{\Here-e-3-48-1}{(1)},
wenn wir den Parameter jetzt mit $a$ bezeichnen:
\Weq{e-3-48-6}{6}{\begin{aligned}
&\Pi(u+v,a)-\Pi(u,a)-\Pi(v,a)\\
&\qquad = \dfrac{1}{2}\log\dfrac{\Theta(u+v-a)}{\Theta(u+v+a)}\,\dfrac{\Theta(u+a)\,\Theta(v+a)}{\Theta(u-a)\,\Theta(v-a)},
\end{aligned}}
und es handelt sich noch darum, den unter dem Logarithmus
stehenden Ausdruck durch elliptische Funktionen darzustellen.

Dies geschieht zunächst leicht, wie an der erwähnten Stelle
der Fundamenta, mittels der Formel [\Go{\Here-e-3-43-11}{\S\,43, (11)}]:
\[\Theta^2(0)\,\Theta(u+v)\,\Theta(u-v) = \Theta^2(u)\,\Theta^2(v)\,[1-\varkappa^2\,\sn^2u\,\sn^2v],\]
wenn man darin für $u,v$ setzt $u\pm a$, $v\pm a$, dann $\pm a$,
$u+v\pm a$. Man erhält so:
\[\begin{aligned}
\Theta^2(0)\,\Theta(u+v\pm 2a)\,\Theta(u-v) &= \Theta^2(u\pm a)\,\Theta^2(v\pm a)\,[1-\varkappa^2\,\sn^2(u\pm a)\,\sn^2(v\pm a)],\\
\Theta^2(0)\,\Theta(u+v\pm 2a)\,\Theta(u+v) &= \Theta^2(a)\,\Theta^2(u+v\pm a)\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v\pm a)],
\end{aligned}\]
woraus folgt:
\Weq{e-3-48-7}{7}{\dfrac{\Theta(u+v-a)\,\Theta(u+a)\,\Theta(v+a)}{\Theta(u+v+a)\,\Theta(u-a)\,\Theta(v-a)} = \sqrt{\dfrac{[1-\varkappa^2\,\sn^2(u-a)\,\sn^2(v-a)]\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v+a)]}{[1-\varkappa^2\,\sn^2(u+a)\,\sn^2(v+a)]\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v-a)]}}.}

Einen zweiten Ausdruck erhält man aus der Additionsformel
\Go{\Here-e-3-22-13}{(13), \S\,22}, die man so darstellen kann:
\[\Theta(0)\,\Theta(u\pm a)\,\Theta(v\pm a)\,\Theta(u+v) = \Theta(u)\,\Theta(v)\,\Theta(a)\,\Theta(u+v\pm a)\,[1\pm\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v\pm a)],\]
woraus durch Division:
\Weq{e-3-48-8}{8}{\dfrac{\Theta(u+v-a)\,\Theta(u+a)\,\Theta(v+a)}{\Theta(u+v+a)\,\Theta(u-a)\,\Theta(v-a)} = \dfrac{1+\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v+a)}{1-\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v-a)}.}

Jacobi gibt noch einen dritten Ausdruck für die
$\Theta$-Quotienten in \Go{\Here-e-3-48-6}{(6)}:
\Weq{e-3-48-9}{9}{\dfrac{\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u-v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}+a\right)\right\}\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u+v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}-a\right)\right\}}{\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u-v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}-a\right)\right\}\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u+v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}+a\right)\right\}}.}

\NFolio{3}{159}Die direkte Überführung der drei Ausdrücke \Go{\Here-e-3-48-7}{(7)}, \Go{\Here-e-3-48-8}{(8)}, \Go{\Here-e-3-48-9}{(9)} ineinander
gelingt am einfachsten, wenn man von der von
Jacobi zuletzt gegebenen Formel ausgeht:
\Weq{e-3-48-10}{10}{1 - \varkappa^2 \sn(a+u)\sn(a-u)\sn(a+v)\sn(a-v) = \dfrac{(1-\varkappa^2\sn^4 a)(1-\varkappa^2\sn^2u\sn^2v)}{(1-\varkappa^2\sn^2a\sn^2u)(1-\varkappa^2\sn^2a\sn^2v)}.}

Die Verifikation dieser Formel ist darum leicht, weil man
mit Hilfe von \Go{\Here-e-3-44-13}{\S\,44, (13)} rechts und links \emph{rationale Funktionen}
von $\sn^2u$, $\sn^2v$ erhält, deren Identität unmittelbar ersichtlich ist.

Ersetzt man in dieser Formel
\[\begin{array}{ccc}
u, & v, & a
\end{array}\]
durch
\[\begin{array}{ccc}
\dfrac{u-v}{2}, & \dfrac{u+v}{2}\pm a, & \dfrac{u+v}{2},
\end{array}\]
so ergibt sich
\[\begin{gathered}
1 \pm \varkappa^2 \sn u\sn v\sn a\sn(u+v\pm a) \\
= \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\right)\right]\left[1-\varkappa^2\sn^2\left(\dfrac{u-v}{2}\right)\sn^2\left(\dfrac{u+v}{2}\pm a\right)\right]}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\right)\sn^2\dfrac{u-v}{2}\right]\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\right)\sn^2\left(\dfrac{u+v}{2}\pm a\right)\right]},
\end{gathered}\]
und wenn man die beiden hierin enthaltenen Formeln durcheinander
dividiert, so ergibt sich die Übereinstimmung von \Go{\Here-e-3-48-8}{(8)}
und \Go{\Here-e-3-48-9}{(9)}.

Setzt man in \Go{\Here-e-3-48-10}{(10)} $v=u$, so ergibt sich:
\Weq{}{11}{1 - \varkappa^2 \sn^2(a+u)\sn^2(a-u) = \dfrac{(1-\varkappa^2\sn^4a)(1-\varkappa^2\sn^4u)}{(1-\varkappa^2\sn^2a\sn^2u)^2}.}

Ersetzt man hierin
\[\begin{array}{cc}
a & u
\end{array}\]
zuerst durch
\[\begin{array}{cc}
\dfrac{u+v}{2}\pm a, & -\dfrac{u+v}{2},
\end{array}\]
sodann durch
\[\begin{array}{cc}
\dfrac{u+v}{2}\pm a, & \dfrac{u-v}{2},
\end{array}\]
so ergeben sich vier Formeln:
\[1 - \varkappa^2\sn^2a\sn^2(u+v\pm a) = \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\pm a\right)\right]\left(1-\varkappa^2\sn^4\dfrac{u+v}{2}\right)}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\pm a\right)\sn^2\dfrac{u+v}{2}\right]^2},\]
\NFolio{3}{160}\[1 - \varkappa^2\sn^2(u\pm a)\sn^2(v\pm a) = \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\pm a\right)\right]\left(1-\varkappa^2\sn^4\dfrac{u-v}{2}\right)}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\pm a\right)\sn^2\!\left(\dfrac{u-v}{2}\right)\right]^2},\]
woraus sich die Übereinstimmung von \Go{\Here-e-3-48-9}{(9)} mit \Go{\Here-e-3-48-7}{(7)} ergibt.

\WSec{3}{49}{Die Transzendenten zweiter und dritter Gattung von Weierstrass.}{Die Transzendenten zweiter und dritter Gattung von Weierstrass.}
Es sind nun noch die Transzendenten zweiter und dritter
Gattung in der Weierstrassschen Form aufzustellen. Zu der
ersteren gelangen wir ähnlich wie in \Go{\Here-s-3-47}{\S\,47} durch zweimalige
Differentiation von $\log \sigma(u)$. Es ergibt sich so aus
\Weq{e-3-49-1}{1}{\sigma(u) = \omega_1 e^{\frac{\eta_1 u^2}{\omega_1}} \dfrac{\vartheta_{11}\left(\dfrac{u}{\omega_1}\right)}{\vartheta_{11}'} \ [\S\,37,\,(4)],}
\[\Tight \begin{aligned}
\frac{d^2 \log \sigma(u)}{du^2} &= \frac{2\eta_1}{\omega_1} + \frac{d^2\log \vartheta_{11}\left(\dfrac{u}{\omega_1}\right)}{du^2},\\
&= \frac{2\eta_1}{\omega_1} + \frac{1}{\omega_1^2}\frac{\vartheta_{00}''}{\vartheta_{00}} - \frac{1}{\omega_1^2}\frac{\vartheta_{11}'^2}{\vartheta_{00}^2}\frac{\vartheta_{00}^2\left(\dfrac{u}{\omega_1}\right)}{\vartheta_{11}^2\left(\dfrac{u}{\omega_1}\right)} \ [\S\,23,\,(18)]
\end{aligned}\]
und also, wenn man den $\vartheta$-Quotienten nach \Go{\Here-s-3-42}{\S\,42} durch elliptische
Funktionen und diese nach \Go{\Here-s-3-46}{\S\,46} durch die $\wp$-Funktion ausdrückt:
\[\frac{d^2\log\sigma(u)}{du^2} = A - \wp(u),\]
worin $A$ eine Konstante ist. Diese findet man aber, wenn man
die Gleichung nach \Go{\Here-e-3-46-8}{\S\,46, (8)} so schreibt:
\[\sigma''(u)\sigma(u) - \sigma'(u)\sigma'(u) = A\sigma^2(u) - \tfrac{1}{3}\left[\sigma_{00}^2(u) + \sigma_{01}^2(u) + \sigma_{10}^2(u)\right].\]

Wenn man hierin zweimal differentiiert und dann $u=0$
setzt, so ergibt sich $A=0$ [\Go{\Here-e-3-35-12}{\S\,35, (12)}, \Go{\Here-e-3-37-5}{\S\,37, (5)}, \Go{\Here-e-3-37-7}{(7)}], und wir
erhalten:
\Weq{}{2}{\frac{d^2\log\sigma(u)}{du^2} = -\wp(u),}
eine Formel, die bei Weierstrass zur Definition der $\wp$-Funktion
dient.

\NFolio{3}{161}Wird also
\Weq{}{3}{\dfrac{\sigma'(u)}{\sigma(u)} = \zeta(u)}
gesetzt, so ist $\zeta(u)$ eine eindeutige Funktion von $u$, und zwar
ein elliptisches Integral zweiter Gattung:
\Weq{}{4}{\zeta(u) = -\int \wp(u)\,du = -\int \dfrac{\wp\,d\wp}{\sqrt{4\wp^3 - g_2\wp - g_3}} \ [\S\,46,\,(19)],}
worin die additive Konstante dadurch bestimmt ist, daß $\zeta(u)$
eine \emph{ungerade} Funktion sein muß. Die Periodizität der $\zeta$-Funktion
ergibt sich aus den Periodengleichungen der $\sigma$-Funktion
[\Go{\Here-e-3-35-9}{\S\,35, (9)}]:
\Weq{}{5}{\begin{aligned} \zeta(u+\omega_1) - \zeta(u) &= 2\eta_1, \\ \zeta(u+\omega_2) - \zeta(u) &= 2\eta_2. \end{aligned}}
Es sind also $2\eta_1$ und $2\eta_2$ als vollständige Integrale zweiter
Gattung (analog den $E$, $E'$) dargestellt:
\Weq{}{6}{2\eta_1 = -\int\limits_u^{u+\omega_1} \wp(u)\,du, \quad 2\eta_2 = -\int\limits_u^{u+\omega_2} \wp(u)\,du}
mit der der Legendreschen Relation entsprechenden Gleichung
\Weq{}{7}{\eta_1\omega_2 - \eta_2\omega_1 = \pi i \ [\S\,35,\,(10)].}

Um die Additionstheoreme für die Weierstrassschen
Transzendenten zu bilden, gehen wir von der $\sigma$-Funktion aus.
Für diese erhalten wir aus \Go{\Here-e-3-49-1}{(1)} mit Benutzung der Additionsformel
für $\vartheta_{11}$, \Go{\Here-e-3-22-4}{\S\,22, (4)}:
\Weq{}{8}{\dfrac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2} = \wp(v) - \wp(u),}
daraus durch logarithmische Differentiation:
\Weq{e-3-49-9}{9}{\begin{aligned} \zeta(u+v) + \zeta(u-v) - 2\zeta(u) &= \dfrac{\wp'(u)}{\wp(u) - \wp(v)}, \\ \zeta(u+v) - \zeta(u-v) - 2\zeta(v) &= \dfrac{-\wp'(v)}{\wp(u) - \wp(v)}, \end{aligned}}
\Weq{e-3-49-10}{10}{\Tight \zeta(u+v) = \zeta(u) + \zeta(v) + \dfrac{1}{2}\dfrac{\wp'(u) - \wp'(v)}{\wp(u) - \wp(v)}.}

Hieraus leitet man durch abermalige Differentiation das
Additionstheorem für die $\wp$-Funktion her. Man erhält aus \Go{\Here-e-3-49-9}{(9)}
durch Differentiation nach $u$ und $v$:
\[\Folio{3}{162}\wp(u+v) + \wp(u-v) - 2\wp(u) = -\dfrac{\wp''(u)}{\wp(u)-\wp(v)} + \dfrac{\wp'(u)^2}{[\wp(u)-\wp(v)]^2},\]
\[\Tight 2\wp(u+v) - 2\wp(u-v) = -\dfrac{2\wp'(u)\wp'(v)}{[\wp(u)-\wp(v)]^2},\]
\[\Tight \wp(u+v) + \wp(u-v) - 2\wp(v) = \dfrac{\wp''(v)}{\wp(u)-\wp(v)} + \dfrac{\wp'(v)^2}{[\wp(u)-\wp(v)]^2},\]
und indem man addiert:
\[4\wp(u+v) - 2\wp(u) - 2\wp(v) = \left(\dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2 - \dfrac{\wp''(u)-\wp''(v)}{\wp(u)-\wp(v)}.\]

Es ist aber
\[\begin{aligned}
\wp'(u)^2 &= 4\wp(u)^3 - g_2\wp(u) - g_3, \\
\wp''(u) &= 6\wp(u)^2 - \tfrac{1}{2}g_2, \\
\wp''(u) - \wp''(v) &= 6\left[\wp^2(u) - \wp^2(v)\right],
\end{aligned}\]
woraus man erhält:
\Weq{e-3-49-11}{11}{\wp(u+v) + \wp(u) + \wp(v) = \dfrac{1}{4}\left(\dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2,}
in Übereinstimmung mit der Formel \Go{\Here-e-3-13-21}{(21), \S\,13}.

Endlich erhält man noch durch Integration der zweiten
Gleichung \Go{\Here-e-3-49-9}{(9)} in bezug auf $u$:
\Weq{}{12}{\dfrac{1}{2}\log\dfrac{\sigma(v-u)}{\sigma(v+u)} + u\,\zeta(v) = \dfrac{1}{2}\int\limits_0^u \dfrac{\wp'(v)\,du}{\wp(u)-\wp(v)},}
wodurch ein \emph{Integral dritter Gattung} vom Argument $u$
und dem Parameter $v$ durch die $\sigma$-Funktion ausgedrückt ist.

Eine andere Form des Integrals dritter Gattung erhält man
durch Integration von \Go{\Here-e-3-49-10}{(10)}:
\Weq{}{13}{\log\dfrac{\sigma(u+v)}{\sigma(u)\sigma(v)} - u\,\zeta(v) = \dfrac{1}{2}\int \dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\,du.}

\WSec{3}{50}{Entwickelungen der elliptischen Funktionen.}{Entwickelungen der elliptischen Funktionen.}
Setzt man in den Entwickelungen der Theta-Quotienten, die
in \Go{\Here-s-3-26}{\S\,26} abgeleitet und in der \Go{\Here-u-3-tabII}{Tabelle II} zusammengestellt sind,
$a=0$, so erhält man, wenn man zunächst die Formeln, die
$\vartheta_{11}(a)$ im Nenner enthalten, wegläßt, die Partialbruchentwickelungen
von zwölf elliptischen Funktionen:
\[\Folio{3}{163}\begin{array}{lll}
\sn 2Ku, & \cn 2Ku, & \dn 2Ku, \\[2mm]
\dfrac{1}{\sn 2Ku}, & \dfrac{\cn 2Ku}{\sn 2Ku}, & \dfrac{\dn 2Ku}{\sn 2Ku}, \\[2mm]
\dfrac{1}{\cn 2Ku}, & \dfrac{\sn 2Ku}{\cn 2Ku}, & \dfrac{\dn 2Ku}{\cn 2Ku}, \\[2mm]
\dfrac{1}{\dn 2Ku}, & \dfrac{\sn 2Ku}{\dn 2Ku}, & \dfrac{\cn 2Ku}{\dn 2Ku}.
\end{array}\]

So ergibt sich aus der Formel \Go{\Here-e-3-TII-2}{(2)}, \Go{\Here-u-3-tabII}{Tabelle II}:
\[\frac{\vartheta'_{11}\vartheta_{10}(u)}{\pi\vartheta_{11}(u)\vartheta_{10}} = \cotg\pi u - 2i\sum(-1)^{\frac{m}{2}}q^m\left(\frac{1}{e^{-2\pi iu}-q^m} - \frac{1}{e^{2\pi iu}-q^m}\right)\]
\[\Tight = \cotg\pi u + 4\sin 2\pi u\sum\frac{(-1)^{\frac{m}{2}}q^m}{1-2q^m\cos 2\pi u+q^{2m}},\]
worin $m$ die Reihe der positiven geraden Zahlen 2, 4, 6, 8, \dots{} durchläuft.

Es ist aber nach \Go{\Here-e-3-42-4}{\S\,42, (4)}
\[\frac{\vartheta_{10}(u)}{\vartheta_{11}(u)} = \frac{\vartheta_{00}}{\vartheta_{01}}\frac{\cn 2Ku}{\sn 2Ku},\]
und daraus ergibt sich
\Weq{}{1}{\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u + 4\sin 2\pi u\sum\frac{(-1)^{\frac{m}{2}}q^m}{1-2q^m\cos\pi u+q^{2m}}.\Sic{3x527}}

Wenn man in der Formel \Go{\Here-e-3-TIII-2}{(2)} der \Go{\Here-u-3-tabIII}{Tabelle III} das gleiche Verfahren anwendet, so erhält man:
\[\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u + 4\sum(-1)^{\frac{m'}{2}}q^{\frac{mm'}{2}}\sin\pi mu.\]

Hierin durchlaufen $m$ und $m'$ voneinander unabhängig die Reihen der positiven geraden Zahlen, und es läßt sich die Summation in bezug auf $m'$ noch ausführen:
\[\sum(-1)^{\frac{m'}{2}}q^{\frac{mm'}{2}} = -\frac{q^m}{1+q^m},\]
also:
\Weq{}{2}{\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u - 4\sum\frac{q^m}{1+q^m}\sin\pi mu.}

Während aber die beiden ersten Formeln für alle Werte von $u$ konvergieren, ist die Konvergenz der dritten auf das Gebiet beschränkt, in dem der imaginäre Teil von $u$ absolut kleiner ist als der imaginäre Teil von $\omega$. Die Formel ist also für reelle $u$ jedenfalls gültig.

\NFolio{3}{164}In der \Go{\Here-u-3-tabIV}{Tabelle IV} sind die Entwickelungen für die 12 Funktionen zusammengestellt.

Unter den 16 Formeln der Tabellen II, III finden sich vier, die den Faktor $\vartheta_{11}(a)$ im Nenner enthalten, in denen man also nicht ohne weiteres $a=0$ setzen kann. Es sind dies die Formeln \Go{\Here-e-3-TII-1}{(1)}, \Go{\Here-e-3-TII-5}{(5)}, \Go{\Here-e-3-TII-9}{(9)}, \Go{\Here-e-3-TII-13}{(13)}. Entwickelt man in diesen Formeln nach steigenden Potenzen von $a$, so fangen die Entwickelungen rechts und links mit $a^{-1}$ an, und wenn man die von $a$ unabhängigen Glieder beiderseits einander gleich setzt, so ergeben sich die gesuchten Entwickelungen.

Man kann etwa so verfahren, daß man in der Formel \Go{\Here-e-3-TII-1}{(1)} $a$ in $-a$ verwandelt und das arithmetrische\Sic{3x533} Mittel aus beiden Formeln nimmt. Dann hebt sich rechts das unendliche Glied $1:\cotg\pi a$\Sic{3x528} heraus und links erhält man:
\[\frac{\vartheta'_{11}[\vartheta_{11}(v+a)-\vartheta_{11}(v-a)]}{2\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \frac{\vartheta'_{11}(v)}{\pi\vartheta_{11}(v)} \text{ für } a=0,\]
auf der rechten Seite von \Go{\Here-e-3-TII-1}{(1)} in \Go{\Here-u-3-tabII}{Tabelle II} ergibt sich:
\[\cotg\pi v - 4i\sum\left(\frac{q^m}{e^{-2\pi iv}-q^m} - \frac{q^m}{e^{2\pi iv}-q^m}\right)
\Sic{3x529}\]
\[\Tight = \cotg\pi v + 4\sum\frac{q^m\sin 2\pi v}{1-2q^m\cos 2\pi v+q^{2m}},\]
und auf der rechten Seite der Formel \Go{\Here-e-3-TIII-1}{(1)} der \Go{\Here-u-3-tabIII}{Tabelle III} erhält man
\[\cotg\pi v + 4\sum\frac{q^{\frac{m}{2}}}{1-q^m}\sin m\pi v,
\Sic{3x530}\]
und wenn man noch die Jacobische $H$-Funktion einführt, und $u$ für $v$ schreibt, erhält man
\Weq{e-3-50-3}{3}{\frac{2K}{\pi}\frac{d\log H(2Ku)}{d\,2Ku} = \cotg\pi u + 4\sin 2\pi u\sum\frac{q^m}{1-2q^m\cos 2\pi u+q^m}
\Sic{3x531}}
\[\Tight = \cotg\pi u + 4\sum\frac{q^m}{1-q^m}\sin m\pi u.\]

Auf der linken Seite steht eine Transzendente zweiter Gattung, die sich nach \Go{\Here-e-3-47-12}{\S\,47, (12)} durch die $Z$-Funktion ausdrücken läßt:
\[\frac{2K}{\pi}Z(2Ku) + \frac{2K}{\pi}\frac{\cn 2Ku\,\dn 2Ku}{\sin 2Ku},
\Sic{3x532}\]
wofür man auch setzen kann:
\[\frac{2K}{\pi}Z(2Ku) + \frac{d\log\sin 2Ku}{\pi\,du}.\]

\NFolio{3}{165}In der \Go{\Here-u-3-tabV}{Tabelle V} sind die vier Formeln, die sich auf diese Weise ergeben, zusammengestellt. Subtrahiert man die Formel \Go{\Here-e-3-50-3}{(3)} dieser Tabelle von den drei übrigen, so ergeben sich Entwickelungen für die logarithmischen Ableitungen der drei elliptischen Grundfunktionen, von denen wir die eine anführen wollen:
\Weq{}{4}{\frac{d\log\sn 2Ku}{\pi\,du} = \frac{d\log\sin\pi u}{\pi\,du} + 4\sin 2\pi u\sum\limits_{h=1}^{\infty}\frac{(-1)^h q^h}{1-2q^h\cos 2\pi u+q^{2h}}}
\[\Tight = \frac{d\log\sin\pi u}{\pi\,du} - 4\sum\limits_{h=1}^{\infty}\frac{q^h\sin 2h\pi u}{1+q^h}.\]

Entwickelungen für die Transzendenten \emph{dritter Gattung} ergeben sich, wenn man die Formeln der fünften Tabelle zwischen den Grenzen $u+v$, $u-v$ integriert. Man erhält so z.\,B. aus der Formel \Go{\Here-e-3-50-3}{(3)} dieser Tabelle:
\Weq{}{5}{\frac{1}{2}\log\frac{\theta[2K(u-v)]}{\theta[2K(u+v)]} = -4\sum\frac{q^{\frac{m}{2}}}{m(1-q^m)}\sin m\pi u\sin m\pi v.\Sic{3x534}}

\Strich

Setzt man in den Formeln der \Go{\Here-u-3-tabIV}{Tabelle IV} und V $u=0$, so ergeben sich die folgenden Entwickelungen:
\[\begin{aligned}
\frac{2K}{\pi} &= 1+4\sum\frac{q^{\frac{m}{2}}}{1+q^m} \phantom{,} = 1+4\sum\frac{(-1)^{\frac{n-1}{2}}q^n}{1-q^n}, \\
\frac{2\varkappa K}{\pi} &= \phantom{1+{}} 4\sum\frac{q^{\frac{n}{2}}}{1+q^n} \phantom{,} = \phantom{1+{}} 4\sum\frac{(-1)^{\frac{n-1}{2}}q^{\frac{n}{2}}}{1-q^n}, \\
\frac{2\varkappa'K}{\pi} &= 1+4\sum\frac{(-1)^{\frac{m}{2}}q^{\frac{m}{2}}}{1+q^m} = 1-4\sum\frac{(-1)^{\frac{n-1}{2}}q^n}{1+q^n}.
\end{aligned}\]

Endlich erhält man eine Entwickelung für das vollständige Integral zweiter Gattung $E$ aus der Formel
\[Z(v) = E(v) - \frac{E}{K}v.\]

Setzt man hierin nach der Differentiation $v=0$, so folgt:
\[Z'(0) = \frac{K-E}{K},\]
und mithin nach der \Go{\Here-u-3-tabV}{Tabelle V}, Formel \Go{\Here-e-3-TV-3}{(3)}:
\[K-E = \frac{2\pi^2}{K}\sum\frac{q^n}{(1-q^n)^2} = \frac{\pi^2}{K}\sum\frac{mq^{\frac{m}{2}}}{1-q^m}.\]

\UnitStart{c-3-5}{3}{Abschnitt 5. Die Modulfunktionen.}{Band III, Abschnitt 5}
\NextFolio{3}{166}\ChapterHead{Fünfter Abschnitt.}{Die Modulfunktionen.}
\WSec{3}{51}{Die elliptischen Differentialgleichungen.}{Die elliptischen Differentialgleichungen.}
Die bisher definierten elliptischen Funktionen sind Funktionen der beiden Variablen $v$, $\omega$, und die Moduln $\varkappa$, $\varkappa'$, ferner $j(\omega)$, $K$, $K'$ sind von dem Periodenverhältnis $\omega$, das einen positiv imaginären Bestandteil haben muß, abhängig. Ebenso ist die Funktion $\wp(u)$ eine Funktion der drei Variablen $u$, $\omega_1$, $\omega_2$ und die Invarianten $g_2$, $g_3$ sind von $\omega_1$, $\omega_2$ abhängig. Die Aufgabe der \emph{Umkehrung der elliptischen Integrale}, wie wir sie in \Go{\Here-s-3-14}{\S\,14} formuliert haben, setzt aber voraus, daß in den elliptischen Funktionen $\varkappa^2$ (oder bei der Weierstrassschen Normalform $g_2, g_3$) beliebig gegebene Werte haben, und die vollständige Lösung dieser Aufgabe verlangt also, daß nicht $\omega$, sondern $\varkappa^2$ (bzw. $g_2, g_3$) als zweite unabhängige Variable auftritt, und daß $\omega$ durch diese ausgedrückt werde. Dieser Aufgabe werden die nächsten Betrachtungen gewidmet sein.

Wir gehen aus von der Aufgabe, ein System von Differentialgleichungen, welches wir das der \emph{elliptischen Differentialgleichungen} nennen, zu integrieren:
\Weq{e-3-51-1}{1}{\begin{aligned}
\frac{dx}{dv} &= yz, \\
\frac{dy}{dv} &= -zx, \\
\frac{dz}{dv} &= -\varkappa^2xy,
\end{aligned}}
unter den Nebenbedingungen:
\Weq{}{2}{\text{für } v=0 \text{ soll } x=0,\ y=1,\ z=1 \text{ sein.}}

\NFolio{3}{167}Wir haben im vorigen Abschnitt gesehen, daß, wenn
\Weq{e-3-51-3}{3}{\varkappa^2 = \dfrac{\vartheta_{10}^4}{\vartheta_{00}^4}}
ist, diese Aufgabe durch die elliptischen Funktionen gelöst wird, und zwar in der Weise, daß $x$, $y$, $z$ in der ganzen $v$-Ebene eindeutige und, außer wo sie unendlich sind, stetige Funktionen von $v$ werden. Ist nun aber $\varkappa^2$ gegeben, so entsteht die Frage, ob es zu jedem Wert von $\varkappa^2$ einen der Bedingung \Go{\Here-e-3-51-3}{(3)} genügenden Wert von $\omega$ gibt und ob es mehrere solche gibt.

Wir beweisen zunächst, daß durch die Differentialgleichungen \Go{\Here-e-3-51-1}{(1)} mit den Nebenbedingungen die Funktionen $x$, $y$, $z$ \emph{eindeutig} bestimmt sind.

Es ergibt sich zunächst aus \Go{\Here-e-3-51-1}{(1)}, daß $x^2+y^2$, $\varkappa^2x^2+z^2$ konstant sind, und aus den Nebenbedingungen folgt:
\Weq{}{4}{y^2 = 1-x^2, \qquad z^2 = 1-\varkappa^2x^2.}

Angenommen, es existiere ein zweites System denselben Bedingungen genügender Funktionen $x_1$, $y_1$, $z_1$, so ist zunächst
\[y_1^2 = 1-x_1^2, \qquad z_1^2 = 1-\varkappa^2x_1^2,\]
und eine einfache Differentiation ergibt, daß
\[\frac{x\,y_1z_1 - x_1\,yz}{1-\varkappa^2x^2x_1^2}\]
konstant ist. (Das Additionstheorem der elliptischen Integrale, aus dem man die Form dieses Ausdruckes erhält, wird unmittelbar durch Differentiation bestätigt.) Aus den Nebenbedingungen folgt aber, daß diese Konstante verschwindet, also:
\[x\,y_1z_1 = x_1\,yz,\]
woraus man leicht schließt, indem man beiderseits quadriert:
\[x = x_1, \qquad y=y_1, \qquad z=z_1.\]

\WSec{3}{52}{Die unabhängige Variable $\varkappa^2$. Lineare Differentialgleichung für $K$.}{Die unabhängige Variable κ². Lineare Differentialgleichung für K.}
Wir zeigen nun zunächst, daß und wie man zu einem beliebig gegebenen Wert von $\varkappa^2$ wenigstens \emph{einen} der Bedingung
\Weq{e-3-52-1}{1}{\varkappa^2 = \dfrac{\vartheta_{10}^4}{\vartheta_{00}^4}}
genügenden Wert von $\omega$ finden kann. Diese Frage wird am vollständigsten beantwortet durch Zurückführung auf eine lineare Differentialgleichung zweiter Ordnung.

\NFolio{3}{168}Eine solche Differentialgleichung ist aber in den Formeln des \Go{\Here-s-3-23}{\S\,23} bereits enthalten.

Es folgt zunächst aus \Go{\Here-e-3-23-14}{\S\,23, (14)}:
\[d\log \varkappa^2 = i\pi\vartheta_{01}^4\,d\omega,\]
oder mit Rücksicht auf
\Weq{}{2}{\pi\vartheta_{00}^2 = 2K, \quad \pi\vartheta_{10}^2 = 2\varkappa K, \quad \pi\vartheta_{01}^2 = 2\varkappa'K\ [\S\,42,\ (3),\ (15)]:}
\Weq{e-3-52-3}{3}{\Tight \pi\,d(\varkappa^2) = 4i\varkappa^2\varkappa'^2K^2\,d\omega,}
und aus \Go{\Here-e-3-23-19}{\S\,23, (19)}:
\[\frac{d}{d\omega}\frac{dK}{K^2d\omega} = -\frac{4}{\pi^2}\varkappa^2\varkappa'^2K^3.\]

Führt man vermittelst \Go{\Here-e-3-52-3}{(3)} für $\omega$ die Variable $\varkappa^2$ ein, so folgt
\Weq{e-3-52-4}{4}{\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK}{d(\varkappa^2)}\right) = \frac14 K,}
und dies ist die gesuchte Differentialgleichung.

Setzen wir weiter
\Weq{}{5}{-i\omega = \frac{K'}{K},}
\Weq{}{6}{\Tight -iK^2d\omega = K\,dK' - K'\,dK,}
so ergibt sich nach \Go{\Here-e-3-52-3}{(3)}:
\Weq{}{7}{\varkappa^2\varkappa'^2\left(K\frac{dK'}{d(\varkappa^2)} - K'\frac{dK}{d(\varkappa^2)}\right) = -\frac{\pi}{4},}
also durch abermalige Differentiation:
\[\frac1K\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK}{d(\varkappa^2)}\right) = \frac{1}{K'}\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK'}{d(\varkappa^2)}\right),\]
woraus zu ersehen, daß $K'$ das zweite partikulare Integral der Differentialgleichung \Go{\Here-e-3-52-4}{(4)} ist.

Diese Differentialgleichung läßt sich durch hypergeometrische Reihen integrieren (Gauss, Disq. circa seriem infinitum\Sic{3x535} Werke, Bd.~III, S.~125).

Setzen wir für den Augenblick $\varkappa^2 = x$, $K = y$, so lautet die Differentialgleichung \Go{\Here-e-3-52-4}{(4)}
\Weq{e-3-52-8}{8}{x(1-x)\frac{d^2y}{dx^2} + (1-2x)\frac{dy}{dx} - \frac14 y = 0,}
und sie geht aus der allgemeinen Gaussschen Differentialgleichung
\Weq{e-3-52-9}{9}{(x-x^2)\frac{d^2y}{dx^2} + [\gamma-(\alpha+\beta+1)x]\frac{dy}{dx} - \alpha\beta y = 0}
\NFolio{3}{169}hervor, wenn man $\alpha=\beta=\frac12$, $\gamma=1$ setzt. Das eine ihrer
partikularen Integrale ist also
\Weq{e-3-52-10}{10}{F(\tfrac12,\tfrac12,1,x) = 1 + \sum\limits_{\nu=1}^{\infty} \Bigl(\frac{1\cdot 3\cdot 5\ldots 2\nu-1}{2\cdot 4\ldots 2\nu}\Bigr)^2 x^\nu}
\[\Tight {}= \sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu,\]
und diese Reihe ist konvergent, so lange der absolute Wert von
$x$ kleiner als 1 ist. Als das zweite partikulare Integral kann man
wählen
\Weq{e-3-52-11}{11}{F(\tfrac12,\tfrac12,1,1-x),}
das aber einen anderen Konvergenzbereich hat. Denken wir uns
$x$ als komplexe Variable in einer Ebene dargestellt, so konvergiert
\Go{\Here-e-3-52-10}{(10)} in einem mit dem Radius 1 um den Nullpunkt beschriebenen
Kreise, \Go{\Here-e-3-52-11}{(11)} in einem gleichen Kreise um den Punkt 1 beschrieben,
so daß der gemeinsame Konvergenzbereich aus einem Zweieck
besteht, das den zwischen 0 und 1 gelegenen Teil der reellen
Achse enthält. Man kann aber auch, was für uns wichtig ist,
das zweite partikulare Integral in einer Form aufstellen, die in
demselben Kreise wie die Reihe \Go{\Here-e-3-52-10}{(10)} konvergiert. Dabei ist zu
beachten, daß das zweite partikulare Integral für $x=0$ unendlich
wird.

Dieses zweite partikulare Integral erhält man durch den
folgenden Grenzübergang: Bezeichnen wir die hypergeometrische
Reihe nach Gauss mit
\[F(\alpha,\beta,\gamma,x) = 1 + \frac{\alpha\cdot\beta}{1\cdot\gamma}x + \frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot\gamma(\gamma+1)}x^2 + \cdots\]
\[\Tight {}= \frac{\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)} \sum\limits_{\nu=0}^{\infty} \frac{\Pi(\alpha+\nu-1)\Pi(\beta+\nu-1)}{\Pi(\gamma+\nu-1)\Pi(\nu)} x^\nu,\]
so erhält man im allgemeinen die beiden partikularen Integrale
von \Go{\Here-e-3-52-9}{(9)}:
\[\begin{aligned}
y_1 &= F_1(x) = F(\alpha,\beta,\gamma,x), \\
y_2 &= F_2(x) = x^{1-\gamma}(1-x)^{\gamma-\alpha-\beta} F(1-\alpha,1-\beta,2-\gamma,x).
\end{aligned}\]

Da diese aber für $\alpha=\beta=\frac12$, $\gamma=1$ miteinander identisch
werden, so setze man zunächst $\alpha=\beta=\frac12$, $\gamma=1+\varepsilon$, also
\[\begin{aligned}
y_1 &= F(\tfrac12,\tfrac12,1+\varepsilon,x), \\
y_2 &= \Bigl(\frac{1-x}{x}\Bigr)^\varepsilon F(\tfrac12,\tfrac12,1-\varepsilon,x).
\end{aligned}\]

\NFolio{3}{170}Es ist aber
\[F(\tfrac12,\tfrac12,1\pm\varepsilon,x) = \frac{\Pi(\pm\varepsilon)}{[\Pi(-\tfrac12)]^2} \sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu\pm\varepsilon)\Pi(\nu)} x^\nu,\]
und man kann unter Hinzufügung eines konstanten Faktors als
zweites partikulares Integral auch folgendes annehmen:
\[\frac{1}{2\varepsilon}\cdot\sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu)}\Bigl[\frac{-1}{\Pi(\nu+\varepsilon)} + \Bigl(\frac{x}{1-x}\Bigr)^{-\varepsilon}\frac{1}{\Pi(\nu-\varepsilon)}\Bigr]x^\nu.\]

Entwickelt man hier nach Potenzen von $\varepsilon$ und setzt dann
$\varepsilon=0$, so folgt:
\[\sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu)^2} x^\nu \Bigl[\frac{\Pi'(\nu)}{\Pi(\nu)} - \frac12 \log\frac{x}{1-x}\Bigr],\]
wofür man mit Benutzung der Gaussschen Formel
\[\frac{\Pi(\nu-\tfrac12)\Pi(\nu)}{\Pi(2\nu)} = \sqrt{\pi}\,2^{-2\nu}\]
mit Abwerfung eines konstanten Faktors auch setzen kann:
\Weq{e-3-52-12}{12}{\sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu \Bigl[\frac{\Pi'(\nu)}{\Pi(\nu)} - \frac12 \log\frac{x}{1-x}\Bigr].}

Es ist aber für ein ganzzahliges positives $\nu$:
\[\frac{\Pi'(\nu)}{\Pi(\nu)} = \Pi'(0) + 1 + \frac12 + \frac13 + \cdots + \frac1\nu,\]
und wenn wir also zur Abkürzung setzen:
\Weq{}{13}{\begin{aligned}
F(x) &= \sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu, \\
G(x) &= 2\sum\limits_{\nu=1}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(1+\frac12+\frac13+\cdots\frac1\nu\Bigr)\Bigl(\frac{x}{16}\Bigr)^\nu,
\end{aligned}}
so ergeben sich die beiden partikularen Lösungen der Differentialgleichung
 \Go{\Here-e-3-52-8}{(8)}, wenn man für das zweite eine lineare Kombination
von \Go{\Here-e-3-52-10}{(10)} und \Go{\Here-e-3-52-12}{(12)} nimmt:
\Weq{}{14}{y_1 = F(x), \qquad y_2 = \frac12 G(x) - \frac12 \log\frac{x}{16(1-x)}F(x).}

Um nun aber die partikularen Integrale $K$ und $K'$ durch
diese Funktionen darzustellen, müssen wir das Verhalten von $K,K'$
für $q=0$ untersuchen, wofür zugleich $\varkappa^2=0$ wird.

Es ist aber für $q=0$ nach \Go{\Here-s-3-25}{\S\,25} und \Go{\Here-s-3-42}{\S\,42}:
\[q^{-1}\varkappa^2 = 16, \qquad 2K = \pi,\]
\NFolio{3}{171}also:
\[\Lim\Bigl(\log\frac{\varkappa^2}{16} - i\pi\omega\Bigr) = 0,\]
andererseits ist $2iK' = \pi\vartheta_{00}^2\,\omega$ (\Go{\Here-s-3-42}{\S\,42}) oder:
\[2K' + \log\frac{\varkappa^2}{16} = \Bigl(\log\frac{\varkappa^2}{16} - i\pi\omega\Bigr) + i\pi\omega(1-\vartheta_{00}^2),\]
woraus:
\Weq{e-3-52-15}{15}{\Lim\limits_{\varkappa^2=0}\Bigl(K' + \frac12\log\frac{\varkappa^2}{16}\Bigr) = 0.}

Da nun $K$ und $K'$ partikulare Integrale von \Go{\Here-e-3-52-8}{(8)} sind (für
$x=\varkappa^2$), so haben beide die Form:
\[K = a_1 y_1 + a_2 y_2, \qquad K' = a_1' y_1 + a_2' y_2,\]
worin $a_1, a_2, a_1', a_2'$ konstant sind. Da $K$ für $x=0$ endlich
bleibt und den Wert $\frac12\pi$ erhält, so ist $a_2=0$, $a_1=\frac12\pi$, und
damit $K'+\frac12\log x$ endlich bleibe und [nach \Go{\Here-e-3-52-15}{(15)}] den Wert $\log 4$
erhalte, muß $a_2'=1$ und $a_1'=0$ sein. Also ergibt sich, wenn
man $x=\varkappa^2$, $1-x=\varkappa'^2$ setzt:
\Weq{}{16}{K = \frac{\pi}{2}F(\varkappa^2), \qquad K' = \frac12 G(\varkappa^2) - \frac12\log\frac{\varkappa^2}{16\varkappa'^2}F(\varkappa^2)}
und
\Weq{e-3-52-17}{17}{q = e^{-\frac{\pi K'}{K}} = \frac{\varkappa^2}{16\varkappa'^2}\,e^{-\frac{G(\varkappa^2)}{F(\varkappa^2)}},}
worin, wie schon bemerkt, die Reihen $G(\varkappa^2)$, $F(\varkappa^2)$ konvergent
sind, so lange der absolute Wert von $\varkappa^2$ ein echter Bruch ist.
In
der Differentialgleichung \Go{\Here-e-3-52-4}{(4)} liegen nun freilich die Mittel, die
gefundenen Ausdrücke für $K,K',q$ über dies Konvergenzbereich\Sic{3x536}
hinaus fortzusetzen. Einfacher gelangt man dazu aber durch die
Anwendung der Landenschen \emph{Transformation}.

Wir begrenzen die Ebene der komplexen Werte $\varkappa^2$, indem
wir längs der reellen Achse zwei Schnitte von 0 bis $-\infty$ und
von 1 bis $\infty$ legen. In der so begrenzten Ebene sind dann alle
Wurzeln aus $\varkappa^2, \varkappa'^2$ eindeutig dadurch bestimmt, daß sie für
positive echt gebrochene $\varkappa^2$ \emph{reell und positiv} sein sollen. Es
ist nun nach den Formeln der Landenschen Transformation
[\Go{\Here-e-3-44-28}{\S\,44, (28)}], wenn wir mit $\varkappa_1,\varkappa_1',K_1,K_1'$ die Funktionen von $\omega$
bezeichnen, die sich aus $\varkappa,\varkappa',K,K'$ ergeben, wenn $\omega$ durch $2\omega$
ersetzt wird:
\Weq{e-3-52-18}{18}{\begin{aligned}
\varkappa_1 &= \frac{1-\varkappa'}{1+\varkappa'}, \qquad \varkappa_1' = \frac{2\sqrt{\varkappa'}}{1+\varkappa'}, \\
2K_1 &= (1+\varkappa')K, \qquad K_1' = (1+\varkappa')K'.
\end{aligned}}

\NFolio{3}{172}Wenn wir also in \Go{\Here-e-3-52-17}{(17)} $\omega$ durch $2\omega$ ersetzen und die Quadratwurzel ziehen, so folgt:
\Weq{}{19}{q = \frac{1}{4}\frac{\varkappa_1}{\varkappa_1'}\, e^{-\frac{1}{2}\frac{G(\varkappa_1{}^2)}{F(\varkappa_1{}^2)}}.}

Hierin erstreckt sich nun der Konvergenzbereich über den in der Ebene $\varkappa_1{}^2$ gelegenen Einheitskreis und dieser entspricht der ganzen Ebene $\varkappa^2$. Denn der reelle Teil vom $\varkappa'$ ist in der \emph{ganzen Ebene} der $\varkappa^2$ positiv mit Ausnahme der beiden Ufer des von $+1$ nach $+\infty$ verlaufenden Schnittes, an denen $\varkappa'$ rein imaginär ist. Daraus ergibt sich, daß der absolute Wert von $\varkappa_1$ kleiner als 1 ist, und daß die Peripherie des Einheitskreises in der Ebene $\varkappa_1$ den beiden Ufern dieses Schnittes entspricht.

Man kann aber die Konvergenz dieser Ausdrücke noch verbessern durch eine abermalige Anwendung der Landenschen Transformation. Bezeichnen wir das Resultat einer nochmaligen Verdoppelung von $\omega$ durch den Index 2, so folgt:
\Weq{e-3-52-20}{20}{\begin{aligned}
\sqrt{\varkappa_2} &= \frac{1-\sqrt{\varkappa'}}{1+\sqrt{\varkappa'}}, \\
4K_2 &= (1+\sqrt{\varkappa'})^2 K, \quad K_2' = (1+\sqrt{\varkappa'})^2 K', \\
q &= \sqrt{\frac{\varkappa_2}{4\varkappa_2'}}\, e^{-\frac{1}{4}\frac{G(\varkappa_2{}^2)}{F(\varkappa_2{}^2)}}.
\end{aligned}}
worin nun der Konvergenzbereich die Ebene der $\varkappa^2$ \emph{zweimal} (mit einer Verzweigung im Punkte $\varkappa^2=1$) bedeckt.

Diese Operation kann man fortsetzen, indem man nach der Formel \Go{\Here-e-3-52-17}{(17)}\Sic{3x537} aus $\varkappa_2$ durch Verdoppelung von $\omega$ eine neue Größe $\varkappa_3$, daraus ebenso $\varkappa_4$ usf. herleitet. Man bekommt dann eine Reihe von Ausdrücken für $q$, deren Konvergenz eine immer bessere wird. Für ein beliebiges $\nu$ ist:
\Weq{e-3-52-21}{21}{q = \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4\varkappa_\nu'}}\, e^{-\frac{G(\varkappa_\nu{}^2)}{2^\nu F(\varkappa_\nu{}^2)}}.}

Die erste Gleichung \Go{\Here-e-3-52-18}{(18)}
\[\varkappa_1 = \frac{\varkappa^2}{(1+\varkappa')^2}\]
zeigt, daß, so lange der absolute Wert von $\varkappa^2$ kleiner als 1 ist, und folglich der absolute Wert von $1+\varkappa'$ größer als 1, der absolute Wert von $\varkappa_1$ kleiner ist als der von $\varkappa^2$, und folglich
\NFolio{3}{173}nähert sich $\varkappa_\nu$ mit unendlich wachsendem $\nu$ der Grenze Null. Daraus erhält man für $q$ die Darstellung:
\Weq{}{22}{q = \Lim\limits_{\nu=\infty} \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4\varkappa_\nu'}} = \Lim \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4}},}
die bei reellen Werten von $\varkappa$ zur Berechnung geeignet ist.

Aus jeder der Formeln \Go{\Here-e-3-52-21}{(21)} kann man eine Reihenentwickelung von $q$ nach den steigenden Potenzen von $\varkappa_\nu$ herleiten, deren Konvergenz mit wachsendem $\nu$ zunimmt. Wendet man insbesondere die Formel \Go{\Here-e-3-52-20}{(20)} an, so erhält man eine Entwickelung, die von Weierstrass in den Monatsberichten der Berliner Akademie vom Jahre 1883 mitgeteilt ist, deren Konvergenzbereich die Ebene $\varkappa^2$ zweimal ausfüllt.

Die Koeffizienten dieser Entwickelung berechnet man am einfachsten aus:
\Weq{e-3-52-23}{23}{\sqrt{\varkappa_2} = \frac{\vartheta_{10}(0,4\omega)}{\vartheta_{00}(0,4\omega)} = \frac{2q+2q^9+2q^{25}+\cdots}{1+2q^4+2q^{16}+\cdots},}
und erhält so nach der Methode der unbestimmten Koeffizienten:
\Weq{e-3-52-24}{24}{q = \frac{\sqrt{\varkappa_2}}{2} + 2\left(\frac{\sqrt{\varkappa_2}}{2}\right)^5 + 15\left(\frac{\sqrt{\varkappa_2}}{2}\right)^9 + 150\left(\frac{\sqrt{\varkappa_2}}{2}\right)^{13} + 1707\left(\frac{\sqrt{\varkappa_2}}{2}\right)^{17} + \cdots}

Ebenso läßt sich nach \Go{\Here-e-3-52-23}{(23)} auch umgekehrt $\sqrt{\varkappa_2}$ in eine nach Potenzen von $q$ fortschreitende Reihe entwickeln:
\Weq{}{25}{\tfrac{1}{2}\sqrt{\varkappa_2} = q - 2q^5 + 5q^9 - 10q^{13} + 18q^{17}\cdots,}
die man auch durch Umkehrung der Reihe \Go{\Here-e-3-52-24}{(24)} erhält.

Damit ist die am Anfang dieses Paragraphen gestellte Frage vollständig beantwortet.

Bezüglich der Anwendung der hier entwickelten Formeln zu numerischer Berechnung von $q$ sei noch bemerkt, daß, wenn $\varkappa^2$ näher an 1 liegt, man ein besser konvergentes Verfahren erhält, wenn man $\varkappa^2$ mit $\varkappa'^2$ vertauscht. Die Rechnung ergibt dann zunächst nicht $q$, sondern
\[q' = e^{-\frac{\pi i}{\omega}},\]
woraus man aber $q$ aus der Formel erhält:
\[\log q \log q' = \pi^2.\]

\NextFolio{3}{174}\WSec{3}{53}{Die Lösungen der Gleichung $j(\omega) = j(\omega')$.}{Die Lösungen der Gleichung j(ω) = j(ω’).}
Die Resultate von \Go{\Here-s-3-51}{\S\,51} genügen zunächst, um die Beziehungen der verschiedenen Werte von $\omega$ festzustellen, die zu demselben Wert von $\varkappa^2$ führen. Sei also:
\Weq{}{1}{\frac{\vartheta_{10}^4(0,\omega')}{\vartheta_{00}^4(0,\omega')} = \frac{\vartheta_{10}^4(0,\omega)}{\vartheta_{00}^4(0,\omega)} = \varkappa^2.}

Setzen wir
\Weq{e-3-53-2}{2}{v = \pi\vartheta_{00}^2(0,\omega)\,u = \pi\vartheta_{00}^2(0,\omega')\,u',}
so genügen (nach \Go{\Here-s-3-42}{\S\,42}) sowohl die Funktionen
\Weq{}{3}{\frac{\vartheta_{00}(0,\omega)\vartheta_{11}(u,\omega)}{\vartheta_{10}(0,\omega)\vartheta_{01}(u,\omega)}, \quad \frac{\vartheta_{01}(0,\omega)\vartheta_{10}(u,\omega)}{\vartheta_{10}(0,\omega)\vartheta_{01}(u,\omega)}, \quad \frac{\vartheta_{01}(0,\omega)\vartheta_{00}(u,\omega)}{\vartheta_{00}(0,\omega)\vartheta_{01}(u,\omega)},}
als auch
\Weq{}{4}{\frac{\vartheta_{00}(0,\omega')\vartheta_{11}(u',\omega')}{\vartheta_{10}(0,\omega')\vartheta_{01}(u',\omega')}, \quad \frac{\vartheta_{01}(0,\omega')\vartheta_{10}(u',\omega')}{\vartheta_{10}(0,\omega')\vartheta_{01}(u',\omega')}, \quad \frac{\vartheta_{01}(0,\omega')\vartheta_{00}(u',\omega')}{\vartheta_{00}(0,\omega')\vartheta_{01}(u',\omega')},}
für $x,y,z$ gesetzt, den Differentialgleichungen \Go{\Here-e-3-52-1}{(1) des vorigen Paragraphen}\Sic{3x538}, und die entsprechenden dieser Funktionen sind also identisch. Wenn nun $u'=\frac{1}{2}$ ist, so verschwindet $\vartheta_{10}(u',\omega')$ und es muß dann auch $\vartheta_{10}(u,\omega)$ verschwinden. Demnach folgt aus \Go{\Here-e-3-53-2}{(2)} mit Rücksicht auf \Go{\Here-s-3-21}{\S\,21}:
\Weq{e-3-53-5}{5}{\vartheta_{00}^2(0,\omega') = \vartheta_{00}^2(0,\omega)(\alpha+\beta\omega),}
worin $\alpha,\beta$ ganze Zahlen sind, die der Bedingung
\Weq{e-3-53-6}{6}{\alpha \equiv 1, \quad \beta \equiv 0 \pmod{2}}
genügen. Ist $u'=\omega':2$, so verschwinden $\vartheta_{01}(u',\omega')$ und $\vartheta_{01}(u,\omega)$, und daher ist wie oben
\Weq{}{7}{\vartheta_{00}^2(0,\omega')\,\omega' = \vartheta_{00}^2(0,\omega)(\gamma+\delta\omega),}
worin
\Weq{e-3-53-8}{8}{\gamma \equiv 0, \quad \delta \equiv 1 \pmod{2}.}

Daraus folgt:
\Weq{e-3-53-9}{9}{\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}.}

Da aber in gleicher Weise geschlossen werden kann:
\[\begin{aligned}
\vartheta_{00}^2(0,\omega) &= \vartheta_{00}^2(0,\omega')(\alpha'+\beta'\omega'),\\
\vartheta_{00}^2(0,\omega)\,\omega &= \vartheta_{00}^2(0,\omega')(\gamma'+\delta'\omega'),
\end{aligned}\]
worin $\alpha',\beta',\gamma',\delta'$ gleichfalls ganze Zahlen sind, so ergibt die Substitution \Go{\Here-e-3-53-5}{(5)} in diesen Gleichungen:
\[\begin{aligned}
1 &= (\alpha+\beta\omega)(\alpha'+\beta'\omega'),\\
\omega &= (\alpha+\beta\omega)(\gamma'+\delta'\omega').
\end{aligned}\]

\NFolio{3}{175}Drückt man in diesen Gleichungen $\omega'$ nach \Go{\Here-e-3-53-9}{(9)} durch $\omega$ aus, so erhält man
\[\begin{aligned}
1 &= \alpha'(\alpha+\beta\omega) + \beta'(\gamma+\delta\omega),\\
\omega &= \gamma'(\alpha+\beta\omega) + \delta'(\gamma+\delta\omega),
\end{aligned}\]
und da $\omega$ nicht reell ist, so zerfällt jede dieser Gleichungen in zwei andere:
\[\begin{aligned}
\alpha\alpha' + \gamma\beta' &= 1, & \beta\alpha' + \delta\beta' &= 0,\\
\alpha\gamma' + \gamma\delta' &= 0, & \beta\gamma' + \delta\delta' &= 1.
\end{aligned}\]
Mithin ist
\[(\alpha\delta - \beta\gamma)(\alpha'\delta' - \beta'\gamma') = 1,\]
und daher, da $\omega,\omega'$ beide einen positiven imaginären Teil haben müssen, also nach \Go{\Here-e-3-53-9}{(9)} die Determinante $\alpha\delta-\beta\gamma$ positiv sein muß:
\[\alpha\delta - \beta\gamma = 1,\]
\[\Tight \alpha = \delta', \quad \delta = \alpha', \quad \gamma = -\gamma', \quad \beta = -\beta'.\]

1. \emph{Es hängen also $\omega, \omega'$ durch eine lineare Transformation, und zwar [nach \Go{\Here-e-3-53-6}{(6)}, \Go{\Here-e-3-53-8}{(8)}] durch eine der ersten Klasse (\Go{\Here-s-3-36}{\S\,36}) miteinander zusammen. Daß auch umgekehrt zwei solche Werte $\omega, \omega'$ denselben Wert $\varkappa^2$ ergeben, ist bereits oben nachgewiesen.}

Ein ähnlicher Satz ergibt sich als unmittelbare Konsequenz hieraus, für die Invariante $j(\omega)$ (\Go{\Here-s-3-46}{\S\,46}).

2. \emph{Die Gleichung:}
\Weq{e-3-53-10}{10}{j(\omega') = j(\omega)}
\emph{ist dann und} \textbf{\emph{nur}} \emph{dann befriedigt, wenn $\omega'$ mit $\omega$ durch irgend eine lineare Transformation}
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\]
\emph{zusammenhängt, wenn also}
\Weq{e-3-53-11}{11}{\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}, \quad \alpha\delta-\beta\gamma = 1}
\emph{ist.}

Denn bezeichnen wir die zu $\omega'$ gehörigen Werte von $\varkappa^2,\varkappa'^2$ mit $\lambda^2,\lambda'^2$, so kann die Gleichung \Go{\Here-e-3-53-10}{(10)} so geschrieben werden:
\[\frac{(1-\lambda^2\lambda'^2)^3}{\lambda^4\lambda'^4} = \frac{(1-\varkappa^2\varkappa'^2)^3}{\varkappa^4\varkappa'^4},\]
und ist in bezug auf $\lambda^2$ eine Gleichung sechsten Grades, deren Wurzeln
\[\varkappa^2, \quad \varkappa'^2, \quad \frac{1}{\varkappa^2}, \quad \frac{1}{\varkappa'^2}, \quad -\frac{\varkappa'^2}{\varkappa^2}, \quad -\frac{\varkappa^2}{\varkappa'^2}\]
\NFolio{3}{176}sind. Es findet daher (mit Rücksicht auf \Go{\Here-s-3-45}{\S\,45}) eine der folgenden
Beziehungen statt:
\[\lambda^2 = \varkappa^2(\omega), \quad \varkappa^2\!\left(-\frac{1}{\omega}\right), \quad \varkappa^2(\omega+1), \quad \varkappa^2\!\left(\frac{\omega-1}{\omega}\right),\]
\[\Tight \varkappa^2\!\left(-\frac{1}{\omega+1}\right), \quad \varkappa^2\!\left(\frac{\omega}{1-\omega}\right),\]
wonach aus dem ersten Satze die Richtigkeit des zweiten folgt.

Die Variable $\omega$ ist hier immer auf einen positiven imaginären
Teil beschränkt, und wenn wir zwei durch eine Gleichung \Go{\Here-e-3-53-11}{(11)}
zusammenhängende Zahlen $\omega$, $\omega'$ \emph{äquivalent} nennen, so haben
alle mit $\omega$ äquivalenten Zahlen einen positiven imaginären Teil.
Wir können unseren Satz 2. auch so aussprechen:

3. \emph{Die Funktion $j(\omega)$ hat für alle äquivalenten Werte $\omega$
und nur für diese einen und denselben Wert}\footnote{Dieser Satz ist zuerst von Dedekind bewiesen (Crelle, Bd.~83).
Dedekind nennt danach die Funktion $\mathrm{val}(\omega) = 3^{-3}2^{-6}j(\omega)$ die \emph{Valenz}
von $\omega$.}.

Zu jedem Wert von $\omega$ gehört ein bestimmter Wert von $j(\omega)$,
und zu jedem Wert von $j(\omega)$ ein Wert von $\omega$ und die Gesamtheit
der äquivalenten Werte $\omega'$. Wenn also eine einwertige
Funktion $\Phi(\omega)$ von $\omega$ der Bedingung genügt:
\[\Phi\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \Phi(\omega),\]
so ist $\Phi(\omega)$ eine einwertige Funktion von $j(\omega)$, und wenn wir
also annehmen, daß $\Phi(\omega)$ nur für eine endliche Anzahl von
Werten $j(\omega)$ unendlich und nur in endlicher Ordnung unendlich
werde, so folgt, daß $\Phi(\omega)$ eine \emph{rationale Funktion} von $j(\omega)$ ist.

Die Voraussetzung trifft z.\,B. immer dann zu, wenn $\Phi(\omega)$
mit $j(\omega)$ in einem \emph{algebraischen Zusammenhange} steht.

\WSec{3}{54}{Die Modulfunktionen.}{Die Modulfunktionen.}
Es sei $\psi(\omega)$ eine eindeutige Funktion von $\omega$. Wendet man
auf $\omega$ eine lineare Transformation $S = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ an, so geht $\psi(\omega)$
in eine andere Funktion
\Weq{}{1}{\psi\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)}
über, die wir mit $\psi\,|\,S$ bezeichnen wollen.

\NFolio{3}{177}Die Funktion $\psi(\omega)$ kann möglicherweise bei gewissen Transformationen
$S$ ungeändert bleiben (z.\,B. immer bei der identischen
Transformation). Alle Transformationen, die eine Funktion
$\psi(\omega)$ ungeändert lassen, bilden eine \emph{Gruppe} $\mathfrak{G}$. Denn ist
\[\psi\,|\,S = \psi, \qquad \psi\,|\,S_1 = \psi,\]
so ist auch
\[\psi\,|\,SS_1 = \psi\,|\,S_1 = \psi.\]

Die Gruppe $\mathfrak{G}$ ist ein Teiler der Gruppe $\mathfrak{L}$ aller linearen
Transformationen.

\emph{Ist $\mathfrak{G}$ ein Teiler von $\mathfrak{L}$ von endlichem Index $(\mathfrak{L}, \mathfrak{G})$, und
$\psi(\omega)$ eine Funktion von $\omega$ von der Eigenschaft, daß auch
umgekehrt}
\[\psi(\omega') = \psi(\omega)\]
\emph{einen linearen Zusammenhang}
\[\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}\]
{\itshape zur Folge hat, in dem $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ eine zu $\mathfrak{G}$ gehörige Transformation
ist, so heißt $\psi(\omega)$ eine zur Gruppe $\mathfrak{G}$ \Example{99}gehörige
Modulfunktion}.

Wir beschränken uns auf die Betrachtung solcher Modulfunktionen,
die mit dem Modul $\varkappa^2$, also auch mit $j(\omega)$, in einem
\emph{algebraischen Zusammenhange} stehen.

Unter dieser Voraussetzung läßt sich der folgende allgemeine
Satz aussprechen:

\emph{Wenn $\psi(\omega)$ zur Gruppe $\mathfrak{G}$ gehört und $\chi(\omega)$ durch die
Transformationen von $\mathfrak{G}$ ungeändert bleibt, so ist $\chi(\omega)$}
\textbf{rational} \emph{durch $\psi(\omega)$ ausdrückbar.}

Denn zunächst ist $\chi(\omega)$ eine algebraische Funktion von $\psi(\omega)$,
und $\psi(\omega)$ kann als algebraische Funktion von $j(\omega)$ jeden Wert
annehmen. Zu jedem Wert von $\psi(\omega)$ gehört aber nach \emph{Voraussetzung
nur ein Wert} von $\chi(\omega)$, und daher ist $\chi(\omega)$ als \emph{einwertige
algebraische} Funktion von $\psi(\omega)$ \emph{rational}.

Das Studium der in $\mathfrak{L}$ enthaltenen Gruppen und der zu ihnen
gehörigen Modulfunktionen bildet den Hauptgegenstand des großen
Werkes von Klein und Fricke: „Vorlesungen über die Theorie
der elliptischen Modulfunktionen“ (2 Bde., Leipzig, Teubner,
1890, 1892). Wir betrachten hier nur einige ganz spezielle Fälle
dieser Gruppen und Funktionen, auf die wir im Verlauf unserer
Untersuchungen gestoßen sind.

\NFolio{3}{178}Eine große Klasse von Teilern der Gruppe $\mathfrak{L}$ mit endlichem
Index bilden die sogenannten \emph{Kongruenzgruppen}, die, wenn
$m$ irgend eine ganze Zahl ist, durch die vier Kongruenzen
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{m}\]
charakterisiert sind. Die zu diesen Gruppen gehörigen Modulfunktionen
heißen \emph{Kongruenzmoduln} $m$ter Stufe. Für $m = 2$
ist dies die Gruppe $\mathfrak{A}$ (\Go{\Here-s-3-36}{\S\,36}). Wir werden von den folgenden
Sätzen Gebrauch machen:

1. \emph{Der Modul} $\varkappa^2$ ist nach \Go{\Here-s-3-52}{\S\,52} eine zu dieser Gruppe\Sic{3x539} \emph{gehörige}
Modulfunktion; da nach \Go{\Here-s-3-36}{\S\,36} alle diese Transformationen
aus den beiden
\[\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}\]
zusammensetzbar sind, so können wir den Satz aussprechen:

\emph{Jede Modulfunktion, die durch die beiden Vertauschungen
}
\[(\omega,\ \omega+2), \qquad \left(\omega,\ \frac{\omega}{1+2\omega}\right)\]
\emph{ungeändert bleibt, ist eine rationale Funktion von $\varkappa^2$.}

2. Die Funktion $\varkappa^2\varkappa'^2$ \emph{gehört} zu der aus der ersten und
zweiten Klasse des \Go{\Here-s-3-36}{\S\,36} gemeinschaftlich gebildeten Gruppe $\mathfrak{A}'$.
Diese Gruppe läßt sich durch Wiederholung der beiden Transformationen
\[\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
ableiten, und wir können daher den Satz aussprechen:

\emph{Jede Modulfunktion, die durch die beiden Vertauschungen
}
\[(\omega,\ \omega+2), \qquad \left(\omega,\ -\frac{1}{\omega}\right)\]
\emph{ungeändert bleibt, ist eine rationale Funktion von $\varkappa^2\varkappa'^2$.}
Hieraus folgt noch:

3. \emph{Jede Modulfunktion, die durch $(\omega,\omega+2)$ ungeändert
bleibt und durch $\left(\omega, -\dfrac{1}{\omega}\right)$ ihr Zeichen ändert, ist das
Produkt von $(\varkappa'^2 - \varkappa^2)$ mit einer rationalen Funktion
von $\varkappa^2\varkappa'^2$.}

\NFolio{3}{179}4. Die Invariante $j(\omega)$ gehört zur Gruppe $\mathfrak{L}$ (\Go{\Here-s-3-53}{\S\,53}) und
daher der Satz:

\emph{Jede Modulfunktion, die durch die beiden Vertauschungen
}
\[(\omega,\ \omega+1), \qquad \left(\omega,\ -\frac{1}{\omega}\right)\]
\emph{ungeändert bleibt, ist eine rationale Funktion von $j(\omega)$.}

Außer diesen führen wir noch zwei andere Modulfunktionen
ein.

Aus der Definition der Funktionen $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ [\Go{\Here-e-3-34-1}{\S\,34,
(1)}, \Go{\Here-e-3-34-10}{(10)}] ergibt sich, wenn man die beiden Gleichungen \Go{\Here-e-3-42-3}{\S\,42, (3)}
miteinander multipliziert:
\Weq{e-3-54-2}{2}{f(\omega) = \frac{\sqrt[6]{2}}{\sqrt[12]{\varkappa\varkappa'}}, \qquad f_1(\omega) = \sqrt[6]{2}\ \sqrt[12]{\frac{\varkappa'^2}{\varkappa}}, \qquad f_2(\omega) = \sqrt[6]{2}\ \sqrt[12]{\frac{\varkappa^2}{\varkappa'}},}
\Weq{e-3-54-3}{3}{\Tight \frac{f_1(\omega)}{f(\omega)} = \sqrt[4]{\varkappa'}, \qquad \frac{f_2(\omega)}{f(\omega)} = \sqrt[4]{\varkappa}.}

Auf Grund von \Go{\Here-e-3-46-15}{\S\,46, (15)}, \Go{\Here-e-3-46-16}{(16)} definieren wir zwei Funktionen
$\gamma_2(\omega)$, $\gamma_3(\omega)$:
\Weq{e-3-54-4}{4}{\begin{aligned}
\gamma_2(\omega) &= \sqrt[3]{j(\omega)} = \sqrt[3]{2^8}\ \frac{1 - \varkappa^2\varkappa'^2}{\sqrt[3]{\varkappa^4\varkappa'^4}},\\
\gamma_3(\omega) &= \sqrt{j(\omega) - 27\cdot 64} = \frac{8(2+\varkappa^2\varkappa'^2)(\varkappa'^2 - \varkappa^2)}{\varkappa^2\varkappa'^2},
\end{aligned}}
die nach \Go{\Here-e-3-54-2}{(2)} und \Go{\Here-e-3-54-3}{(3)} als eindeutige Funktionen von $\omega$ folgendermaßen
darstellbar sind:
\Weq{e-3-54-5}{5}{\begin{aligned}
\gamma_2(\omega) &= \frac{f(\omega)^{24} - 16}{f(\omega)^8},\\
\gamma_3(\omega) &= \frac{[f(\omega)^{24} + 8][f_1(\omega)^8 - f_2(\omega)^8]}{f(\omega)^8},
\end{aligned}}
wofür man nach den Grundformeln für die $f$-Funktionen [\Go{\Here-e-3-34-11}{\S\,34,
(11)}, \Go{\Here-e-3-34-12}{(12)}] auch setzen kann:
\Weq{e-3-54-6}{6}{\gamma_2(\omega) = f(\omega)^8 f_1(\omega)^8 + f(\omega)^8 f_2(\omega)^8 - f_1(\omega)^8 f_2(\omega)^8,}
\Weq{}{7}{\Tight \gamma_3(\omega) = \tfrac{1}{2}[f(\omega)^8 + f_1(\omega)^8][f(\omega)^8 + f_2(\omega)^8][f_1(\omega)^8 - f_2(\omega)^8].}

Es sind also $x = f^8,\ -f_1^8,\ -f_2^8$ die Wurzeln der kubischen
Gleichung
\Weq{e-3-54-8}{8}{x^3 - \gamma_2 x - 16 = 0,}
und $4\gamma_3^2$ ist die Diskriminante dieser Gleichung.

\NFolio{3}{180}Bemerkenswert sind auch die Differentialgleichungen:
\Weq{}{9}{d\varkappa^2 = -d\varkappa'^2 = \pi i\,\vartheta_{00}^4\,\varkappa^2\varkappa'^2\,d\omega\ [\S\,52,\,(3)],}
\Weq{}{10}{\Tight d\varkappa^2\varkappa'^2 = -\pi i\,\vartheta_{00}^4(\varkappa^2-\varkappa'^2)\varkappa^2\varkappa'^2\,d\omega,}
\Weq{e-3-54-11}{11}{\Tight df(\omega)^8 = \dfrac{\pi i}{3}\vartheta_{00}^4[f_2(\omega)^8 - f_1(\omega)^8]\,d\omega,}
\Weq{}{12}{\Tight d\gamma_2(\omega) = -\dfrac{2\pi i}{3}\gamma_3(\omega)\eta(\omega)^4\,d\omega\ [\text{nach}\ (5)\ \text{und}\ \S\,34,\,(10)],}
\Weq{}{13}{\Tight dj(\omega) = -2\pi i\,\gamma_2(\omega)^2\gamma_3(\omega)\eta(\omega)^4\,d\omega.}

Man erhält sodann für die linearen Fundamentaltransformationen aus \Go{\Here-e-3-34-13}{\S\,34, (13)}, \Go{\Here-e-3-34-14}{(14)}, \Go{\Here-e-3-34-15}{(15)}:
\Weq{e-3-54-14}{14}{\begin{array}{ll}
\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), & \gamma_2\left(-\dfrac{1}{\omega}\right) = \gamma_2(\omega),\\[6pt]
\gamma_3(\omega+1) = -\gamma_3(\omega), & \gamma_3\left(-\dfrac{1}{\omega}\right) = -\gamma_3(\omega),
\end{array}}
und aus \Go{\Here-s-3-40}{\S\,40} findet man allgemein:
\Weq{e-3-54-15}{15}{\begin{array}{l}
\gamma_2\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varrho\,\gamma_2(\omega),\\[6pt]
\gamma_3\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = (-1)^{\alpha\gamma+\beta\gamma+\beta\delta}\gamma_3(\omega),
\end{array}}
worin $\varrho$ wie in \Go{\Here-e-3-40-3}{\S\,40, (3)} die Bedeutung hat:
\[\varrho = e^{-\frac{2\pi i}{3}(\alpha\gamma+\beta\delta-\alpha\beta-\alpha^2\beta\delta)}.\]

Es sind dies also Modulfunktionen, und die Gruppen, zu denen sie gehören, sind durch die beiden Kongruenzen charakterisiert:
\[\begin{array}{ll}
-\alpha\beta+\alpha\gamma+\beta\delta-\alpha^2\beta\gamma &\equiv 0 \pmod{3},\\
\alpha\gamma+\beta\gamma+\beta\delta &\equiv 0 \pmod{2}.
\end{array}
\Sic{3x540}\]

Wir geben hiernach unserem Satz 4. die folgende Ergänzung, die sich aus den Formeln \Go{\Here-e-3-54-14}{(14)} ergibt.

5. \emph{Eine Modulfunktion, die durch die beiden Substitutionen}
\[(\omega, \omega+1), \qquad \left(\omega, -\dfrac{1}{\omega}\right)\]
\emph{das Zeichen ändert, ist das Produkt von $\gamma_3(\omega)$ mit einer rationalen Funktion von $j(\omega)$.}

\NFolio{3}{181}6. \emph{Eine Modulfunktion, die durch die Substitution $\left(\omega, -\dfrac{1}{\omega}\right)$ ungeändert bleibt und durch $(\omega, \omega+1)$ den Faktor $e^{\mp\frac{2\pi i}{3}}$ annimmt, ist das Produkt von $\gamma_3(\omega)^{\pm 1}$\Sic{3x541} mit einer rationalen Funktion $j(\omega)$\Sic{3x542}.}

7. \emph{Eine Modulfunktion, die durch die Substitutionen $\left(\omega, -\dfrac{1}{\omega}\right)$ das Zeichen ändert und durch $(\omega, \omega+1)$ den Faktor $-e^{\mp\frac{2\pi i}{3}}$ annimmt, ist das Produkt von $\gamma_2(\omega)\gamma_3(\omega)^{\pm 1}$\Sic{3x543} mit einer rationalen Funktion von $j(\omega)$.}

Eingehender werden wir uns mit den Modulfunktionen im zweiten Teil beschäftigen.

\WSec{3}{55}{Darstellung der elliptischen Funktionen durch $v$ und $\varkappa^2$.}{Darstellung der elliptischen Funktionen durch v und κ².}
Wenn wir das Umkehrproblem der elliptischen Integrale so wie in \Go{\Here-s-3-51}{\S\,51} als die Aufgabe der Integration der \emph{elliptischen Differentialgleichungen} fassen, so verlangt es die Darstellung der drei Funktionen $\sn v$, $\cn v$, $\dn v$ durch die beiden unabhängigen Variablen $v$, $\varkappa^2$. Diese Aufgabe ist durch \Go{\Here-s-3-42}{\S\,42} gelöst, aber bezüglich der Variablen $\varkappa^2$ nur implizite. Man kann aber auch Darstellungen finden, in denen $\varkappa^2$ explizite vorkommt, und zwar durch Reihen, die nach Potenzen von $v$ fortschreiten, deren Koeffizienten \emph{rationale Funktionen von $\varkappa^2$ sind}. Die Koeffizienten dieser Reihen können freilich nicht durch ein allgemeines Gesetz dargestellt, sondern nur sukzessive berechnet werden. Diese Darstellungen verdankt man hauptsächlich Weierstrass\footnote{Über die Weierstrasssche Theorie der elliptischen Funktionen vgl. man besonders die von H.\,A. Schwarz herausgegebenen „Formeln und Lehrsätze zum Gebrauch der elliptischen Funktionen“. Über die Reihenentwickelungen vgl. man auch Königsberger, „Vorlesungen über die Theorie der elliptischen Funktionen“, 25. Vorlesung.}.

Die $\sigma$-Funktionen können, da sie durchaus endliche und stetige Funktionen von $u$ sind, in unbedingt konvergente Potenzreihen nach $u$ entwickelt werden, und wenn wir daher die in \Go{\Here-e-3-45-2}{\S\,45, (2)} vorkommenden $\sigma$-Funktionen in dieser Weise entwickeln, so bekommen wir eine Lösung unserer Aufgabe. Wir setzen daher
\Weq{}{1}{\Folio{3}{182}\begin{array}{l}
\sigma(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} A_\nu\,\dfrac{v^{2\nu+1}}{(2\nu+1)!},\\[8pt]
\sigma_{00}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} B_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
\sigma_{01}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} C_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
\sigma_{10}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} D_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},
\end{array}}
und die $A_\nu$, $B_\nu$, $C_\nu$, $D_\nu$ sind die zu bestimmenden Funktionen von $\varkappa^2$ oder von $\omega$. Fassen wir sie zunächst als Funktionen von $\omega$ auf, so ergeben die linearen Transformationen [\Go{\Here-e-3-45-3}{\S\,45, (3)}]:
\Weq{e-3-55-2}{2}{\begin{array}{l}
A_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu A_\nu(\omega),\\[6pt]
B_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu B_\nu(\omega),\\[6pt]
C_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu D_\nu(\omega),\\[6pt]
D_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu C_\nu(\omega).
\end{array}}
\Weq{e-3-55-3}{3}{\Tight \begin{array}{l}
\varkappa'^{2\nu} A_\nu(\omega+1) = A_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} B_\nu(\omega+1) = C_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} C_\nu(\omega+1) = B_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} D_\nu(\omega+1) = D_\nu(\omega).
\end{array}}
\Weq{}{4}{\Tight \begin{array}{l}
A_\nu(\omega+2) = A_\nu(\omega),\\[4pt]
B_\nu(\omega+2) = B_\nu(\omega),\\[4pt]
C_\nu(\omega+2) = C_\nu(\omega),\\[4pt]
D_\nu(\omega+2) = D_\nu(\omega).
\end{array}}

Hieraus schließen wir auf die charakteristischen Eigenschaften dieser Koeffizienten als Funktionen von $\varkappa^2$. Zunächst erhellt aus der Bedeutung der Koeffizienten, daß für jeden Wert von $\varkappa^2$ mit etwaiger Ausnahme von $\varkappa^2 = 0, 1, \infty$ die Koeffizienten $A_\nu(\varkappa^2)$, $B_\nu(\varkappa^2)$, $C_\nu(\varkappa^2)$, $D_\nu(\varkappa^2)$ endliche und stetige Funktionen von $\varkappa^2$ sind.

Aber auch für $\varkappa^2 = 0$ bleiben diese Funktionen endlich und man kann ihre Werte leicht finden, wenn man in den Darstellungen des \Go{\Here-s-3-37}{\S\,37} $q$ und mithin $\varkappa^2$ in Null übergehen läßt.
\NFolio{3}{183}Man erhält dann aus den Entwickelungen in \Go{\Here-s-3-25}{\S\,25} mit Rücksicht darauf, daß nach \Go{\Here-s-3-34}{\S\,34} und \Go{\Here-s-3-42}{\S\,42} für ein verschwindendes $q$
\[\eta(\omega) = q^{\frac{1}{12}}, \qquad 2K = \pi\]
wird:
\Weq{e-3-55-5}{5}{\begin{array}{r@{}l@{\;}l}
e^{\frac{v^2}{6}} & \sin v & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} A_\nu(0)\,\dfrac{v^{2\nu+1}}{(2\nu+1)!},\\[8pt]
e^{\frac{v^2}{6}} & & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} B_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
e^{\frac{v^2}{6}} & & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} C_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
e^{\frac{v^2}{6}} & \cos v & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} D_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!}.
\end{array}}

Die Formeln \Go{\Here-e-3-55-2}{(2)} ergeben nun:
\Weq{e-3-55-6}{6}{\begin{array}{l}
A_\nu(\varkappa'^2) = (-1)^\nu A_\nu(\varkappa^2),\\[4pt]
B_\nu(\varkappa'^2) = (-1)^\nu B_\nu(\varkappa^2),\\[4pt]
C_\nu(\varkappa'^2) = (-1)^\nu D_\nu(\varkappa^2),\\[4pt]
D_\nu(\varkappa'^2) = (-1)^\nu C_\nu(\varkappa^2),
\end{array}}
woraus folgt, daß auch für $\varkappa^2 = 1$ diese Funktionen endlich bleiben, nämlich:
\Weq{}{7}{\begin{array}{l}
A_\nu(1) = (-1)^\nu A_\nu(0),\\[4pt]
B_\nu(1) = (-1)^\nu B_\nu(0),\\[4pt]
C_\nu(1) = (-1)^\nu D_\nu(0),\\[4pt]
D_\nu(1) = (-1)^\nu C_\nu(0).
\end{array}}

Das System \Go{\Here-e-3-55-3}{(3)} läßt sich ferner so schreiben:
\Weq{e-3-55-8}{8}{\begin{array}{l}
\varkappa'^{2\nu} A_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = A_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} B_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = C_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} C_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = B_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} D_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = D_\nu(\varkappa^2),
\end{array}}
woraus für ein unendliches $\varkappa^2$:
\Weq{}{9}{\begin{array}{l}
A_\nu(\varkappa^2) = \varkappa^{2\nu} A_\nu(0),\\[4pt]
B_\nu(\varkappa^2) = \varkappa^{2\nu} D_\nu(0),\\[4pt]
C_\nu(\varkappa^2) = \varkappa^{2\nu} B_\nu(0),\\[4pt]
D_\nu(\varkappa^2) = \varkappa^{2\nu} C_\nu(0),
\end{array}}
\NFolio{3}{184}und hieraus wird geschlossen, daß die Koeffizienten $A_\nu, B_\nu, C_\nu, D_\nu$
\emph{ganze rationale Funktionen von $\varkappa^2$ vom Grade} $\nu$ sind, und
aus \Go{\Here-s-3-54}{\S\,54}, 2, 3, folgt überdies noch, daß $A_\nu, B_\nu$ bei geradem $\nu$
rational durch $\varkappa^2\varkappa'^2$ ausgedrückt sind, während sie bei ungeradem
$\nu$ gleich dem Produkt von $(\varkappa'^2-\varkappa^2)$ mit einer rationalen Funktion
von $\varkappa^2\varkappa'^2$ sind.

Aus $B_\nu$ findet man $C_\nu$ mittels der Formel:
\Weq{}{10}{C_\nu(\varkappa^2) = \varkappa'^{2\nu}B_\nu\left(\frac{-\varkappa^2}{\varkappa'^2}\right)}
und $D_\nu$ durch Anwendung von \Go{\Here-e-3-55-6}{(6)} und \Go{\Here-e-3-55-8}{(8)}:
\Weq{}{11}{D_\nu(\varkappa^2) = (-1)^\nu C_\nu(\varkappa'^2) = (-1)^\nu \varkappa^{2\nu}B_\nu\left(\frac{-\varkappa'^2}{\varkappa^2}\right).}

Da man aus \Go{\Here-e-3-55-5}{(5)} die Koeffizienten $A_\nu(0),\Br  B_\nu(0),\Br  C_\nu(0),\Br  D_\nu(0)$
leicht bestimmen kann, so ergeben sich aus dem hier entwickelten
Formelsystem die Koeffizienten $A_\nu, B_\nu, C_\nu, D_\nu$ ohne
weitere Rechnung bis $\nu=3$ einschließlich.

Man findet:
\[\begin{aligned}
&A_0=1, \quad A_1=0, \qquad A_2=-\frac{2}{3}(1-\varkappa^2\varkappa'^2),\\
&B_0=1, \quad B_1=\frac{1}{3}(\varkappa'^2-\varkappa^2), \quad B_2=\frac{1}{3}(1+2\varkappa^2\varkappa'^2),\\
&C_0=1, \quad C_1=\frac{1}{3}(1+\varkappa^2), \quad C_2=\frac{1}{3}(\varkappa'^4-2\varkappa^2),\\
&D_0=1, \quad D_1=-\frac{1}{3}(1+\varkappa'^2), \quad D_2=\frac{1}{3}(\varkappa^4-2\varkappa'^2).\\
&A_3=-\frac{8}{9}(\varkappa'^2-\varkappa^2)(2+\varkappa^2\varkappa'^2),\\
&B_3=\frac{1}{9}(\varkappa'^2-\varkappa^2)(5-2\varkappa^2\varkappa'^2),\\
&C_3=\frac{1}{9}(1+\varkappa^2)(5\varkappa'^4+2\varkappa^2),\\
&D_3=-\frac{1}{9}(1+\varkappa'^2)(5\varkappa^4+2\varkappa'^2).
\end{aligned}\]

Weitere Koeffizienten lassen sich auf demselben Wege, wenn
auch weitläufiger berechnen, indem man die Ausdrücke für die
$\sigma$-Funktionen in \Go{\Here-s-3-32}{\S\,32} nach Potenzen\Sic{3x544} von $q$ entwickelt und, wie
hier die niedrigste Potenz von $q$, so die höheren benutzt. Weierstrass
bedient sich zur rekurrenten Berechnung der Koeffizienten
gewisser partieller Differentialgleichungen, ähnlich der, die wir im
nächsten Paragraphen für die Funktion $\sigma$ ableiten werden.

\NextFolio{3}{185}\WSec{3}{56}{Potenzreihen für die Weierstrassschen Funktionen $\wp(u), \sigma(u)$.}{Potenzreihen für die Weierstrassschen Funktionen ℘(u), σ(u).}
Die Funktion $\sigma(u)$, als Funktion von $u$ betrachtet, läßt sich,
wie schon bemerkt, in eine in der ganzen $u$-Ebene konvergierende
Reihe nach Potenzen von $u$ entwickeln, und nach \Go{\Here-e-3-35-8}{\S\,35, (8)}, \Go{\Here-e-3-35-12}{(12)}
hat diese Entwickelung die folgende Form:
\Weq{}{1}{\sigma(u) = u + \alpha u^3 + \alpha_1 u^5 + \alpha_2 u^7 + \alpha_3 u^9 + \cdots}

Die Funktion
\Weq{e-3-56-2}{2}{\wp(u) = -\frac{d^2\log\sigma(u)}{du^2} = \frac{\sigma'(u)^2 - \sigma\sigma''(u)}{\sigma(u)^2}}
läßt sich ebenfalls nach steigenden Potenzen von $u$ entwickeln,
aber nicht mehr in eine immer konvergente Reihe, sondern diese
Reihe hat einen Konvergenzkreis. Sie hat die Form:
\Weq{}{3}{\wp(u) = \frac{1}{u^2} + a + a_1 u^2 + a_2 u^4 + a_3 u^6 + \cdots}
und man kann die Koeffizienten $a, a_1, a_2, a_3, \ldots$ der Reihe nach
aus der Differentialgleichung [\Go{\Here-e-3-46-18}{\S\,46, (18)}]
\Weq{e-3-56-4}{4}{\wp'(u)^2 = 4\wp(u)^3 - g_2\wp(u) - g_3}
als Funktionen von $g_2, g_3$ bestimmen.

Es ist zunächst
\[\wp'(u) = -\frac{2}{u^3} + 2a_1 u + 4a_2 u^3 + 6a_3 u^5 + \cdots,\]
\[\Tight \wp'(u)^2 = \frac{4}{u^6} - \frac{8a_1}{u^2} - 16a_2 + (4a_1^2 - 24a_3)u^2 + \cdots,\]
und da $\wp'(u)^2$ kein Glied mit $u^{-4}$ enthält, während in $\wp(u)^3$
das Glied $3au^{-4}$ vorkommt, so muß $a=0$ sein. Danach ergibt
sich:
\[\begin{aligned}
\wp(u)^3 &= \frac{1}{u^6} + \frac{3a_1}{u^2} + 3a_2 + 3(a_3+a_1^2)u^2 + \cdots,\\
\wp(u) &= \frac{1}{u^2} \phantom{{}+ \frac{3a_1}{u^2} + 3a_2{}} + a_1 u^2 + \cdots
\end{aligned}\]

Und wenn man dies in die Gleichung \Go{\Here-e-3-56-4}{(4)} einsetzt, so folgt
\Weq{}{5}{a_1 = \frac{g_2}{20}, \quad a_2 = \frac{g_3}{28}, \quad a_3 = \frac{g_3^2}{1200}.\Sic{3x545}}

\NFolio{3}{186}Durch Integration von \Go{\Here-e-3-56-2}{(2)} findet man:
\[\sigma'(u) = \left(\frac{1}{u} - \frac{a_1 u^3}{3} - \frac{a_2 u^5}{5} - \frac{a_3 u^7}{7}\cdots\right)\sigma(u),\]
und aus dieser Gleichung folgt:
\Weq{}{6}{\alpha = 0, \quad \alpha_1 = \frac{-g_2}{240}, \quad \alpha_2 = \frac{-g_3}{840}, \quad \alpha_3 = \frac{-g_3^2}{161\,280}.\Sic{3x546}}

Daß $\alpha=0$ ist, folgt auch aus dem in \Go{\Here-s-3-35}{\S\,35} bewiesenen
$\sigma'''(u) = 0$\Sic{3x547}; indessen war dies dort auf ziemlich umständlichem
Wege bewiesen. Wir haben sonach folgenden Anfang der Entwickelung
von $\sigma(u)$, wobei der Übersicht halber die numerischen
Nenner in ihre Primfaktoren zerlegt sind:
\Weq{e-3-56-7}{7}{\sigma(u) = u - \frac{g_2}{2^4\cdot 3\cdot 5}u^5 - \frac{g_3}{2^3\cdot 3\cdot 5\cdot 7}u^7 - \frac{g_3^2}{2^9\cdot 3^2\cdot 5\cdot 7}u^9 - \cdots}

Zur rekurrenten Berechnung der Koeffizienten in der Potenzreihe
für $\sigma(u)$ dient eine partielle Differentialgleichung, die als
eine Umformung der partiellen Differentialgleichung für die
$\vartheta$-Funktionen betrachtet werden kann. Wir leiten sie auf folgendem
Wege her.

Die Funktion $\sigma(u)$ war durch die beiden Periodengleichungen
\Go{\Here-e-3-35-9}{\S\,35, (9)}
\Weq{e-3-56-8}{8}{\begin{aligned}
&\sigma(u+\omega_1) = -e^{\eta_1(2u+\omega_1)}\sigma(u),\\
&\sigma(u+\omega_2) = -e^{\eta_2(2u+\omega_2)}\sigma(u),\\
&\eta_1\omega_2 - \eta_2\omega_1 = \pi i
\end{aligned}}
bis auf einen von $u$ unabhängigen Faktor bestimmt. Es ergibt
sich aber durch Differentiation der letzten Gleichung \Go{\Here-e-3-56-8}{(8)}:
\[\begin{aligned}
\frac{\partial \eta_1}{\partial \omega_1}\omega_2 - \frac{\partial \eta_2}{\partial \omega_1}\omega_1 - \eta_2 &= 0,\\
\frac{\partial \eta_1}{\partial \omega_2}\omega_2 - \frac{\partial \eta_2}{\partial \omega_2}\omega_1 + \eta_1 &= 0,
\end{aligned}\]
also:
\[\omega_2\left(\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_2}\right) = \omega_1\left(\eta_1\frac{\partial \eta_2}{\partial \omega_1} + \eta_2\frac{\partial \eta_2}{\partial \omega_2}\right),\]
und wir führen also eine Größe $r$ ein, die wir so definieren:
\Weq{e-3-56-9}{9}{\begin{aligned}
&\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_1} = -r\omega_1, \\
&\eta_1\frac{\partial \eta_1}{\partial \omega_2} + \eta_2\frac{\partial \eta_2}{\partial \omega_2} = -r\omega_2.
\end{aligned}
\Sic{3x548}}

\NFolio{3}{187}Nun weist man durch Differentiation der Periodengleichungen
\Go{\Here-e-3-56-8}{(8)} nach, daß die Funktion
\[S(u) = \frac{\partial^2 \sigma}{\partial u^2} + 4\eta_1\frac{\partial \sigma}{\partial \omega_1} + 4\eta_2\frac{\partial \sigma}{\partial \omega_2} + 4ru^2\sigma\]
den Periodengleichungen \Go{\Here-e-3-56-8}{(8)} genügt, und also gleich $C\sigma(u)$ ist,
worin $C$ von $u$ unabhängig ist. Die Entwickelung von $\sigma(u)$ nach\Sic{3x549}
Potenzen von $u$ fängt aber mit $u^3$ an, während $\sigma(u)$ mit $u$ anfängt,
und folglich muß $C=0$ sein.

Nach \Go{\Here-e-3-56-7}{(7)} beginnt die Entwickelung von $\partial\sigma/\partial\omega_1$ und $\partial\sigma/\partial\omega_2$
erst mit $u^5$, und die ersten Glieder von $\partial^2\sigma/\partial u^2$ und $4ru^2\sigma$ sind
$-g_2u^3/12$, $4ru^3$, woraus $4r=g_2/12$ folgt, und demnach erhält
die Differentialgleichung für $\sigma$ die Form:
\Weq{e-3-56-10}{10}{\frac{\partial^2 \sigma}{\partial u^2} + 4\eta_1\frac{\partial \sigma}{\partial \omega_1} + 4\eta_2\frac{\partial \sigma}{\partial \omega_2} + \frac{g_2}{12}u^2\sigma = 0,}
und nebenbei ergeben sich aus \Go{\Here-e-3-56-9}{(9)} die Relationen:
\Weq{}{11}{\begin{aligned}
&\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_1} = -\frac{g_2}{48}\omega_1, \\
&\eta_1\frac{\partial \eta_1}{\partial \omega_2} + \eta_2\frac{\partial \eta_2}{\partial \omega_2} = -\frac{g_2}{48}\omega_2.
\end{aligned}
\Sic{3x550}}

Nun sollen in der Differentialgleichung \Go{\Here-e-3-56-10}{(10)} statt der Variablen
$\omega_1, \omega_2$ die Variablen $g_2, g_3$ eingeführt werden, und wenn wir also
\[\begin{aligned}
&\frac{\partial \sigma}{\partial \omega_1} = \frac{\partial \sigma}{\partial g_2}\frac{\partial g_2}{\partial \omega_1} + \frac{\partial \sigma}{\partial g_3}\frac{\partial g_3}{\partial \omega_1}, \\
&\frac{\partial \sigma}{\partial \omega_2} = \frac{\partial \sigma}{\partial g_2}\frac{\partial g_2}{\partial \omega_2} + \frac{\partial \sigma}{\partial g_3}\frac{\partial g_3}{\partial \omega_2}
\end{aligned}\]
setzen, so erhält \Go{\Here-e-3-56-10}{(10)} die Form:
\Weq{e-3-56-12}{12}{\frac{\partial^2 \sigma}{\partial u^2} + h_2\frac{\partial \sigma}{\partial g_2} + h_3\frac{\partial \sigma}{\partial g_3} + \frac{g_2}{12}u^2\sigma = 0,}
worin
\[\begin{aligned}
h_2 &= 4\left(\eta_1\frac{\partial g_2}{\partial \omega_1} + \eta_2\frac{\partial g_2}{\partial \omega_2}\right), \\
h_3 &= 4\left(\eta_1\frac{\partial g_3}{\partial \omega_1} + \eta_2\frac{\partial g_3}{\partial \omega_2}\right).
\end{aligned}\]

Die Größen $h_2, h_3$, durch $g_2, g_3$ ausgedrückt, ergeben sich nun
aus der Differentialgleichung selbst, wenn man für $\sigma$ die Entwickelung
 \Go{\Here-e-3-56-7}{(7)} einsetzt. Danach ist bis zur 7ten Potenz von $u$:
\[\Folio{3}{188}\begin{array}{r@{}c@{}r@{}r@{}r}
\displaystyle\frac{\partial^2\sigma}{\partial u^2} &{}={}& -\dfrac{g_2}{12}u^3 &{}- 12\,g_3\dfrac{u^5}{2^4\cdot3\cdot5} &{}- \dfrac{3}{8}g_2^2\dfrac{u^7}{2^3\cdot3\cdot5\cdot7},\\[2mm]
\displaystyle\frac{\partial\sigma}{\partial g_2} &{}={}& &{}- \dfrac{u^5}{2^4\cdot3\cdot5} &\\[2mm]
\displaystyle\frac{\partial\sigma}{\partial g_3} &{}={}& & &{}- \dfrac{u^7}{2^3\cdot3\cdot5\cdot7},\\[2mm]
\displaystyle\frac{g_2}{12}u^2\sigma &{}={}& \dfrac{g_2}{12}u^3 & &{}-\dfrac{7}{24}g_2^2\dfrac{u^7}{2^3\cdot3\cdot5\cdot7},
\end{array}\]
und wenn man dies in \Go{\Here-e-3-56-12}{(12)} einsetzt und die Koeffizienten von $u^5$
und $u^7$ gleich Null setzt, so ergibt sich:
\[h_2 = -12\,g_3, \qquad h_3 = -\tfrac{2}{3}g_2^2,\]
und wir erhalten die Differentialgleichung:
\Weq{e-3-56-13}{13}{\dfrac{\partial^2\sigma}{\partial u^2} - 12\,g_3\dfrac{\partial\sigma}{\partial g_2} - \dfrac{2}{3}g_2^2\dfrac{\partial\sigma}{\partial g_3} + \dfrac{g_2}{12}u^2\sigma = 0.}

Setzt man die Reihenentwickelung für $\sigma$ mit unbestimmten
Koeffizienten an:
\Weq{e-3-56-14}{14}{\sigma = \sum A_\nu\dfrac{u^{2\nu+1}}{(2\nu+1)!},}
so erhält man aus \Go{\Here-e-3-56-13}{(13)} die Rekursionsformel:
\Weq{e-3-56-15}{15}{A_\nu = 12\,g_3\dfrac{\partial A_{\nu-1}}{\partial g_2} + \dfrac{2}{3}g_2^2\dfrac{\partial A_{\nu-1}}{\partial g_3} - \dfrac{(2\nu-1)(2\nu-2)}{12}g_2^2A_{\nu-2},\Sic{3x551}}
woraus zu schließen ist, daß die $A_\nu$ \emph{ganze rationale Funktionen}
von $g_2$ und $g_3$ sind, deren Koeffizienten rationale Zahlen sind,
die nur Potenzen von 2 und von 3 im Nenner haben können. Die Reihe
\Go{\Here-e-3-56-14}{(14)} besteht daher aus Gliedern von der Form
\[a_{m,n}\left(\tfrac12 g_2\right)^m(2g_3)^n\dfrac{u^{2\nu+1}}{(2\nu+1)!},\]
und aus der Homogenität der Funktion $\sigma$ [\Go{\Here-e-3-37-8}{\S\,37, (8)}, \Go{\Here-e-3-46-13}{\S\,46,
(13)}] folgt:
\Weq{}{16}{2m+3n=\nu,}
für die Koeffizienten $a_{m,n}$ ergibt sich dann aus \Go{\Here-e-3-56-15}{(15)}:
\Weq{}{17}{\begin{aligned}
a_{m,n} &= 3(m+1)a_{m+1,\,n-1} + \dfrac{16}{3}(n+1)a_{m-2,\,n+1}\\
&\quad{}- \dfrac{1}{3}(2m+3n-1)(4m+6n-1)a_{m-1,\,n},
\end{aligned}}
worin $a_{00}=1$ und die $a$, bei denen einer der beiden Indizes
negativ ist, gleich Null zu setzen sind.

\NFolio{3}{189}Daraus läßt sich $a_{m,n}$ finden, wenn die früheren $a_{m,n}$,
d.\,h. die in dem\Sic{3x552} $2m+3n$ kleiner als $\nu$ ist, schon berechnet
sind.

Man sieht daraus, daß die $a_{m,n}$ nur Potenzen von 3 im Nenner
enthalten. In den von H. A. Schwarz herausgegebenen
„Formeln und Lehrsätzen zum Gebrauch der elliptischen
Funktionen“, nach Vorlesungen von Weierstrass
(2. Ausgabe 1893), sind die $a_{m,n}$ bis zu $\nu=17$ berechnet. Es
zeigt sich dabei, daß diese Koeffizienten nicht nur ganze Zahlen
sind, sondern daß sie auch mit $\nu$ wachsende Potenzen von 3 als
Faktoren enthalten. Einen Beweis hierfür vermag ich nicht zu geben.

\UnitStart{c-3-6}{3}{Abschnitt 6. Multiplikation und Teilung der elliptischen Funktionen.}{Band III, Abschnitt 6}
\NextFolio{3}{190}\ChapterHead{Sechster Abschnitt.}{Multiplikation und Teilung der elliptischen Funktionen.}
\WSec{3}{57}{Multiplikation der elliptischen Funktionen.}{Multiplikation der elliptischen Funktionen.}
Unter der Multiplikation der elliptischen Funktionen versteht man
die Darstellung der Funktionen $\sn nv$, $\cn nv$,
$\dn nv$ für ein ganzzahliges $n$ als rationale Funktionen
von $\sn v$, $\cn v$, $\dn v$, eine
Aufgabe, die, wie aus dem Additionstheorem ersichtlich ist, immer
gelöst werden kann.

Die Form der Lösung ergibt sich leicht aus der Betrachtung der
$\vartheta$-Funktionen.

Es sind, wie aus \Go{\Here-s-3-21}{\S\,21} unmittelbar zu ersehen, die Funktionen
$\vartheta_{g_1,g_2}(nu)$ $\Theta$-Funktionen der Ordnung $n^2$,
deren Charakteristik bei geradem $n$ gleich $(0,0)$, bei ungeradem
$n$ gleich $(g_1,g_2)$ ist. Überdies ist $\vartheta_{11}(nu)$ eine
ungerade, $\vartheta_{00}(nu)$, $\vartheta_{10}(nu)$,
$\vartheta_{01}(nu)$ sind gerade Funktionen von $u$. Es lassen sich
also diese Funktionen rational durch die $\vartheta$-Funktionen
darstellen und die Sätze des \Go{\Here-s-3-21}{\S\,21} ergeben die Form dieser
Ausdrücke. Es wird, wenn wir wieder mit $F^{(\nu)}(x,y)$ eine
ganze, rationale, homogene Funktion $\nu$ter Ordnung bezeichnen:

\emph{bei geradem $n$:}
\Weq{e-3-57-1}{1}{\begin{aligned}
\vartheta_{11}(nu) &= \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{11}(u)\,F^{\frac{n^2-4}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr],\\
\vartheta_{g_1,g_2}(nu) &= F^{\frac{n^2}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr], \quad (g_1,g_2)=(10),(01),(00),
\end{aligned}}
\emph{bei ungeradem $n$:}
\Weq{e-3-57-2}{2}{\vartheta_{g_1,g_2}(nu) = \vartheta_{g_1,g_2}(u)\,F^{\frac{n^2-1}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr].}

\NFolio{3}{191}Wenn wir diese Formeln durch $\vartheta_{01}(u)^{n^2}$ dividieren,
so lassen sich die rechten Seiten als ganze rationale Funktionen
von den elliptischen Funktionen $\sn v$, $\cn v$,
$\dn v$ darstellen (\Go{\Here-s-3-42}{\S\,42}). Wenn wir also
\Weq{}{3}{v = \pi\vartheta_{00}^2u, \quad \sn v=x, \quad \cn v=y, \quad \dn v=z}
setzen, so können wir die Formeln \Go{\Here-e-3-57-1}{(1)}, \Go{\Here-e-3-57-2}{(2)}, indem wir einen
konstanten Faktor passend bestimmen, so schreiben:

I. bei geradem $n$:
\[\begin{array}{ll}
\dfrac{\vartheta_{01}^{n^2}\vartheta_{00}}{\vartheta_{10}}\,\dfrac{\vartheta_{11}(nu)}{\vartheta_{01}(u)^{n^2}} = xyz\,A(x^2), & A(0)=n,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{10}}\,\dfrac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}} = B(x^2), & B(0)=1,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{00}}\,\dfrac{\vartheta_{00}(nu)}{\vartheta_{01}(u)^{n^2}} = C(x^2), & C(0)=1,\\[3mm]
\vartheta_{01}^{n^2-1}\,\dfrac{\vartheta_{01}(nu)}{\vartheta_{01}(u)^{n^2}} = D(x^2), & D(0)=1.
\end{array}
\Sic{3x555}\]

II. bei ungeradem $n$:
\[\begin{array}{ll}
\dfrac{\vartheta_{00}\vartheta_{01}^{n^2-1}}{\vartheta_{10}}\,\dfrac{\vartheta_{11}(nu)}{\vartheta_{01}(u)^{n^2}} = x\,A(x^2), & A(0)=n,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{10}}\,\dfrac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}} = y\,B(x^2), & B(0)=1,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{00}}\,\dfrac{\vartheta_{00}(nu)}{\vartheta_{01}(u)^{n^2}} = z\,C(x^2), & C(0)=1,\\[3mm]
\vartheta_{01}^{n^2-1}\,\dfrac{\vartheta_{01}(nu)}{\vartheta_{01}(u)^{n^2}} = D(x^2), & D(0)=1,
\end{array}\]
worin $A$, $B$, $C$, $D$ ganze rationale Funktionen von $x^2$ sind,
deren Grade sich aus den Formeln \Go{\Here-e-3-57-1}{(1)}, \Go{\Here-e-3-57-2}{(2)} folgendermaßen ergeben:
\[\begin{array}{c@{\quad}cccc@{\qquad}l}
 & A(x^2), & B(x^2), & C(x^2), & D(x^2), & \\[3mm]
\text{Grad:} & \dfrac{n^2}{2}-2, & \dfrac{n^2}{2}, & \dfrac{n^2}{2}, & \dfrac{n^2}{2} & n \text{ gerade,}\\[3mm]
 & \dfrac{n^2-1}{2}, & \dfrac{n^2-1}{2}, & \dfrac{n^2-1}{2}, & \dfrac{n^2-2}{2} & n \text{ ungerade.}
\end{array}
\Sic{3x553}\]

Aus den Definitionen I., II. erhält man unmittelbar die Werte von
$A(0)$, $B(0)$, $C(0)$, $D(0)$, d.\,h. die von $n$ unabhängigen\Sic{3x554}
Glieder, wie sie beigefügt sind.

Mannigfache Beziehungen zwischen diesen Funktionen ergeben sich noch
auf folgendem Wege:

\NFolio{3}{192}Ersetzt man, um ein Beispiel hier ausführlicher durchzuführen,
$v$ durch $v + K$, also $u$ durch $u + \frac{1}{2}$, so gehen $x, y, z$ nach
\Go{\Here-e-3-44-18}{\S\,44, (18)} in $y/z$, $-\varkappa' x/z$, $\varkappa'/z$ über, und man erhält nach
\Go{\Here-e-3-21-8}{\S\,21, (8)} aus der ersten Formel II für ein ungerades $n$:
\[\frac{\vartheta_{00}\,\vartheta_{01}^{\,n^2-1}}{\vartheta_{10}}\,
\frac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}}
\left(\frac{\vartheta_{01}(u)}{\vartheta_{00}(u)}\right)^{n^2}
= (-1)^{\frac{n-1}{2}}\,\frac{y}{z}\,A\!\left(\frac{y^2}{z^2}\right).\]
Andererseits ist die linke Seite nach der zweiten Gleichung II
und nach \Go{\Here-s-3-42}{\S\,42} gleich
\[\frac{y}{z}\left(\frac{\sqrt{\varkappa'}}{z}\right)^{n^2-1} B(x^2),\]
und folglich:
\[B(x^2) = (-1)^{\frac{n-1}{2}}\left(\frac{z}{\sqrt{\varkappa'}}\right)^{n^2-1} A\!\left(\frac{y^2}{z^2}\right).\]
Setzt man darin $x = 1$, $y = 0$, $z = \varkappa'$ oder $x = 0$, $y = 1$,
$z = 1$, so folgt:
\[B(1) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa'}^{\,n^2-1}, \qquad
A(1) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa'}^{\,n^2-1}.\]

Man kann ein ganzes System solcher Formeln ableiten, indem
man in I und II folgende Substitutionen macht:
\[
\begin{array}{cccc}
u, & x, & y, & z, \\[6pt]
u+\dfrac{1}{2}, & \dfrac{y}{z}, & \dfrac{-\varkappa' x}{z}, & \dfrac{\varkappa'}{z}, \\[10pt]
u+\dfrac{\omega}{2}, & \dfrac{1}{\varkappa x}, & \dfrac{-iz}{\varkappa x}, & \dfrac{-iy}{x}, \\[10pt]
u+\dfrac{1+\omega}{2}, & \dfrac{z}{\varkappa y}, & \dfrac{i\varkappa'}{\varkappa}\,\dfrac{1}{y}, & \dfrac{i\varkappa' x}{y}.
\end{array}
\Sic{3x556}\]
So erhält man:
\Weq{e-3-57-4}{4}{\begin{array}{ll}
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-4}\! A\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n}{2}-1} A(x^2), & A(1) = (-1)^{\frac{n}{2}-1}\, n\, \sqrt{\varkappa'}^{\,n^2-4}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! B\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n}{2}} B(x^2), & B(1) = (-1)^{\frac{n}{2}}\, \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! C\!\left(\dfrac{y^2}{z^2}\right) = C(x^2), & C(1) = \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! D\!\left(\dfrac{y^2}{z^2}\right) = D(x^2), & D(1) = \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
& n \text{ gerade.}
\end{array}}
\Weq{e-3-57-5}{5}{\Folio{3}{193}\begin{array}{ll}
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! A\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n-1}{2}} B(x^2), & A(1) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! B\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & B(1) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! C\!\left(\dfrac{y^2}{z^2}\right) = D(x^2), & C(1) = \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! D\!\left(\dfrac{y^2}{z^2}\right) = C(x^2), & D(1) = \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
& n \text{ ungerade.}
\end{array}}
\Weq{e-3-57-6}{6}{\Tight \begin{array}{ll}
(\sqrt{\varkappa}\,x)^{n^2-4}\, A\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n}{2}-1} A(x^2), & A(\infty) = (-1)^{\frac{n}{2}-1}\, n\, (\sqrt{\varkappa})^{n^2-4}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, B\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = B(x^2), & B(\infty) = \sqrt{\varkappa}^{\,n^2}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, C\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = C(x^2), & C(\infty) = \sqrt{\varkappa}^{\,n^2}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, D\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n}{2}} D(x^2), & D(\infty) = (-1)^{\frac{n}{2}}\, \sqrt{\varkappa}^{\,n^2}, \\[8pt]
& n \text{ gerade.}
\end{array}}
\Weq{e-3-57-7}{7}{\Tight \begin{array}{ll}
(\sqrt{\varkappa}\,x)^{n^2-1}\, A\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n-1}{2}} D(x^2), & A(\infty) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, B\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = C(x^2), & B(\infty) = \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, C\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = B(x^2), & C(\infty) = \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, D\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & D(\infty) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
& n \text{ ungerade.}
\end{array}}

Hier sind unter $A(\infty)$, $B(\infty)$, $C(\infty)$, $D(\infty)$ jedesmal die
\emph{Koeffizienten der höchsten Potenz} von $x$ in diesen Funktionen zu verstehen. In
\Go{\Here-e-3-57-7}{(7)} können die beiden letzten Formeln aus der ersten durch Vertauschung von $x$
mit\Sic{3x557} $1/\varkappa x$ hergeleitet werden.

Das dritte System von Formeln kann man entweder auf demselben Wege oder
auch dadurch erhalten, daß man in den Formeln \Go{\Here-e-3-57-4}{(4)}, \Go{\Here-e-3-57-5}{(5)} $x$ durch $1/\varkappa x$
ersetzt und \Go{\Here-e-3-57-6}{(6)}, \Go{\Here-e-3-57-7}{(7)} anwendet.
\Weq{}{8}{\Folio{3}{194}
\begin{array}{ll}
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-4}\! A\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = A(x^2), & A\!\left(\dfrac{1}{\varkappa^2}\right) = n\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-4}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2}\! B\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n}{2}} B(x^2), & B\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-4}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2}\! C\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = C(x^2), & C\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-4}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{2}\! D\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n}{2}} D(x^2), & D\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-4}, \\[8pt]
& n \text{ gerade.}
\end{array}
\Sic{3x559}\Sic{3x558}}
\Weq{}{9}{\Tight \begin{array}{ll}
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! A\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n-1}{2}} C(x^2), & A\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n-1}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! B\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = D(x^2), & B\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! C\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & C\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! D\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = B(x^2), & D\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
& n \text{ ungerade.}
\end{array}}

Nach diesen Formeln kann man für den Fall eines ungeraden $n$ die vier
Polynome $A(x^2)$, $B(x^2)$, $C(x^2)$, $D(x^2)$ auf eines von ihnen, z.\,B. auf
$A(x^2)$, zurückführen.

Wenn man von den Formeln I, II je die drei ersten durch die letzte
dividiert, so erhält man die Multiplikationsformeln für die elliptischen
Funktionen (\Go{\Here-s-3-42}{\S\,42}).
\[\begin{array}{ll}
\text{III. Bei geradem $n$:} & \text{IV. Bei ungeradem $n$:}\\[6pt]
\sn nv = \dfrac{xyzA(x^2)}{D(x^2)}, & \sn nv = \dfrac{xA(x^2)}{D(x^2)}, \\[10pt]
\cn nv = \dfrac{B(x^2)}{D(x^2)}, & \cn nv = \dfrac{yB(x^2)}{D(x^2)}, \\[10pt]
\dn nv = \dfrac{C(x^2)}{D(x^2)}, & \dn nv = \dfrac{zC(x^2)}{D(x^2)}.
\end{array}\]

Die Koeffizienten von $A$, $B$, $C$, $D$ hängen noch von $\omega$ oder von
$\varkappa^2$ ab. Über die Art dieser Abhängigkeit geben die Rekursionsformeln
Aufschluß, die man zur sukzessiven Berechnung von
\NFolio{3}{195}$A, B, C, D$ aus dem Additionstheorem folgert. Wenn wir den Wert des
Multiplikators $n$, zu dem diese Funktionen gehören, durch einen Index
andeuten, so haben wir zunächst
\Weq{e-3-57-10}{10}{A_1 = 1, \quad B_1 = 1, \quad C_1 = 1, \quad D_1 = 1;}
ferner aus den Additionsformeln [\Go{\Here-e-3-44-16}{\S\,44, (16)}, für $u = v$]:
\Weq{e-3-57-11}{11}{\begin{aligned}
\sn 2v &= \dfrac{2\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^4 v}, \\
\cn 2v &= \dfrac{\cn^2 v - \sn^2 v\,\dn^2 v}{1-\varkappa^2\,\sn^4 v}, \\
\dn 2v &= \dfrac{\dn^2 v - \varkappa^2\,\sn^2 v\,\cn^2 v}{1-\varkappa^2\,\sn^4 v}.
\end{aligned}}
\Weq{e-3-57-12}{12}{\Tight \begin{aligned}
A_2 &= 2, \\
B_2 &= 1 - 2x^2 + \varkappa^2x^4, \\
C_2 &= 1 - 2\varkappa^2x^2 + \varkappa^2x^4, \\
D_2 &= 1 - \varkappa^2x^4.
\end{aligned}}

Wenn wir in \Go{\Here-e-3-57-11}{(11)} $v$ durch $nv$ ersetzen, so folgt:
\Weq{e-3-57-13}{13}{\begin{aligned}
A_{2n} &= 2A_nB_nC_nD_n, \\
B_{2n} &= B_n^2D_n^2 - x^2y^2z^2A_n^2C_n^2, & n \text{ gerade,} \\
&= y^2B_n^2D_n^2 - x^2z^2A_n^2C_n^2, & n \text{ ungerade,} \\
C_{2n} &= C_n^2D_n^2 - \varkappa^2x^2y^2z^2A_n^2B_n^2, & n \text{ gerade,} \\
&= z^2C_n^2D_n^2 - \varkappa^2x^2y^2A_n^2B_n^2, & n \text{ ungerade,} \\
D_{2n} &= D_n^4 - \varkappa^2x^4y^4z^4A_n^4, & n \text{ gerade,} \\
&= D_n^4 - \varkappa^2x^4A_n^4, & n \text{ ungerade,}
\end{aligned}}
und wenn man in den Additionsformeln des \Go{\Here-s-3-44}{\S\,44} $u = nv$, $v = (n+1)v$ setzt:
\Weq{e-3-57-14}{14}{\begin{aligned}
A_{2n+1} &= y^2z^2A_nD_nB_{n+1}C_{n+1} + A_{n+1}D_{n+1}C_nB_n, & n \text{ gerade,} \\
&= A_nD_nB_{n+1}C_{n+1} + y^2z^2A_{n+1}D_{n+1}C_nB_n, & n \text{ ungerade,} \\
B_{2n+1} &= B_nB_{n+1}D_nD_{n+1} - x^2z^2A_nA_{n+1}C_nC_{n+1}, \\
C_{2n+1} &= C_nC_{n+1}D_nD_{n+1} - \varkappa^2x^2y^2A_nA_{n+1}B_nB_{n+1}, \\
D_{2n+1} &= D_n^2D_{n+1}^2 - \varkappa^2x^4y^2z^2A_n^2A_{n+1}^2.
\end{aligned}}

Aus diesen Formeln schließt man, \emph{daß die $A$, $B$, $C$, $D$ ganze rationale
Funktionen von $\varkappa^2$ sind, und daß die Zahlenkoeffizienten ganze rationale
Zahlen sind.}

Denn nach \Go{\Here-e-3-57-10}{(10)}, \Go{\Here-e-3-57-12}{(12)} hat diese Eigenschaft für $n = 1, 2$ statt und folglich
nach \Go{\Here-e-3-57-13}{(13)}, \Go{\Here-e-3-57-14}{(14)} allgemein.

\NFolio{3}{196}Über den Grad in bezug auf $\varkappa^2$ läßt sich noch schließen, daß die
Koeffizienten von $x^{2\nu}$ den Grad $\nu$ in bezug auf $\varkappa^2$ nicht
übersteigen. Denn ist diese Regel richtig für $n$ und $n+1$, so folgt ihre
Richtigkeit für $2n$ und $2n+1$, und für $n=1$, $n=2$ trifft sie zu.

Aus den Grundgleichungen zwischen den drei elliptischen Funktionen:
\[1 = \cn^2 v + \sn^2 v = \dn^2 v + \varkappa^2\,\sn^2 x
\Sic{3x560}\]
ergeben sich noch die Relationen:
\Weq{}{15}{\begin{array}{l}
D^2 = B^2 + x^2y^2z^2A^2 = C^2 + \varkappa^2x^2y^2z^2A^2,\quad n\text{ gerade,}\\
D^2 = y^2B^2 + x^2A^2 = z^2C^2 + \varkappa^2x^2A^2,\quad n\text{ ungerade,}
\end{array}}
mit deren Hilfe man nach \Go{\Here-e-3-57-14}{(14)} $B_{2n}$\Sic{3x561} und $C_{2n}$ durch $A_n$ und $D_n$
allein so ausdrücken kann:
\Weq{}{16}{\begin{array}{r@{\;}c@{\;}l@{\qquad}l}
B_{2n} &=& D_n^4 - 2x^2y^2z^2A_n^2D_n^2 + \varkappa^2x^4y^4z^4A_n^4 & \\
C_{2n} &=& D_n^4 - 2\varkappa^2x^2y^2z^2A_n^2D_n^2 + \varkappa^2x^4y^4z^4A_n^4 & \left.\right\}\ n\text{ gerade,}\\[2mm]
B_{2n} &=& D_n^4 - 2x^2A_n^2D_n^2 + \varkappa^2x^4A_n^4 & \\
C_{2n} &=& D_n^4 - 2\varkappa^2x^2A_n^2D_n^2 + \varkappa^2x^4A_n^4 & \left.\right\}\ n\text{ ungerade.}
\end{array}}

\WSec{3}{58}{Multiplikation der Funktion $\wp(u)$.}{Multiplikation der Funktion ℘(u).}
Eine sehr elegante Form erhält die Multiplikationstheorie für die
Weierstrasssche Funktion $\wp(u)$ mit den beiden Perioden $\omega_1,
\omega_2$.

Betrachten wir die doppelt periodische Funktion
\Weq{e-3-58-1}{1}{\wp(nu) - \wp(u),}
worin $n$ eine beliebige positive ganze Zahl sein mag. Diese Funktion wird
unendlich für $u=0$, und zwar so, daß
\Weq{}{2}{\wp(nu) - \wp(u) + \frac{n^2-1}{n^2}\,\frac{1}{u^2}}
für $u=0$ endlich bleibt. Außerdem wird sie aber unendlich für alle Werte
$u^*$ von $u$, die der Bedingung
\[n\,u^* \equiv 0 \pmod{\omega_1,\omega_2}\]
genügen, also von der Form sind:
\Weq{e-3-58-3}{3}{u^* = \frac{\nu_1\omega_1 + \nu_2\omega_2}{n},}
worin $\nu_1, \nu_2$ beliebige ganze Zahlen bedeuten. Wir erhalten alle in
\Go{\Here-e-3-58-3}{(3)} enthaltenen inkongruenten Werte, wenn wir $\nu_1$ und $\nu_2$ je ein
vollständiges Restsystem nach dem Modul $n$ durchlaufen lassen.

\NFolio{3}{197}Die Funktion \Go{\Here-e-3-58-1}{(1)} verschwindet für alle von Null verschiedenen Werte $u^0$
von $u$, die der Bedingung
\[\pm n\,u^0 \equiv u^0 \pmod{\omega_1,\omega_2}\]
genügen, also für
\Weq{}{4}{u^0 = \frac{\nu_1\omega_1 + \nu_2\omega_2}{n\pm 1},}
wenn wieder $\nu_1, \nu_2$ beliebige ganze Zahlen sind. Die Nullpunkte sind
von der ersten, die Unendlichkeitspunkte von der zweiten Ordnung.

Wir führen daher jetzt eine Funktion $\psi_n(u)$ ein, die wir
folgendermaßen erklären:
\Weq{e-3-58-5}{5}{\psi_n(u)^2 = n^2 \prod\limits^{\nu_1,\nu_2}\left[\wp(u) - \wp\left(\frac{\nu_1\omega_1+\nu_2\omega_2}{n}\right)\right],}
wobei $\nu_1, \nu_2$ je ein vollständiges Restsystem nach dem Modul $n$,
mit alleinigem Ausschluß des Wertepaares $0,0$ durchlaufen, und fügen noch
die Bestimmung hinzu, daß $\psi_1 = 1$ sein soll.

Wenn $n$ ungerade ist, so kommt in dem Produkt \Go{\Here-e-3-58-5}{(5)} jeder Linearfaktor
zweimal vor, da die beiden inkongruenten Werte
\[u = \pm\frac{\nu_1\omega_1 + \nu_2\omega_2}{n}\]
den gleichen Wert von $\wp(u)$ ergeben. Ist aber $n$ gerade, so kommen
wieder in \Go{\Here-e-3-58-5}{(5)} alle Linearfaktoren zweimal vor, mit Ausnahme der drei
\[\wp(u) - \wp\left(\frac{\omega_1}{2}\right),\quad
\wp(u) - \wp\left(\frac{\omega_2}{2}\right),\quad
\wp(u) - \wp\left(\frac{\omega_1+\omega_2}{2}\right),\]
die nur einfach vorkommen. Beachtet man nun, daß nach \Go{\Here-s-3-41}{\S\,41}\Sic{3x562}
\[\wp'(u)^2 = 4\left[\wp(u)-\wp\left(\frac{\omega_1}{2}\right)\right]\left[\wp(u)-\wp\left(\frac{\omega_2}{2}\right)\right]\left[\wp(u)-\wp\left(\frac{\omega_1+\omega_2}{2}\right)\right]\]
ist, so ergibt sich das Resultat:
\Weq{e-3-58-6}{6}{\begin{array}{ll}
n\text{ ungerade:} & \psi_n = P_n,\\
n\text{ gerade:} & \psi_n = \wp'(u)\,P_n,
\end{array}}
wenn $P_n$ eine ganze rationale Funktion von $\wp(u)$ bedeutet, die bei
ungeradem $n$ vom Grade $\frac12(n^2-1)$ und bei geradem $n$ vom Grade
$\frac12(n^2-4)$ ist, und in der das Glied höchster Ordnung bzw. gleich
\[n\,\wp(u)^{\frac{n^2-1}{2}},\qquad -\frac{n}{2}\,\wp(u)^{\frac{n^2-4}{2}}\]
\NFolio{3}{198}ist, wodurch zugleich das nach \Go{\Here-e-3-58-5}{(5)} noch unbestimmte Vorzeichen bestimmt
ist. Bei dieser Bestimmung der Vorzeichen ist das Anfangsglied in der
Entwickelung von $\psi_n(u)$ nach steigenden Potenzen von $u$ in beiden
Fällen (\Go{\Here-s-3-56}{\S\,56}):
\Weq{e-3-58-7}{7}{\frac{n}{u^{n^2-1}}.}

Erwägt man nun, daß die Unendlichkeitspunkte der Funktion \Go{\Here-e-3-58-1}{(1)} mit den
Nullpunkten von $\psi_n(u)$ zusammenfallen und die Nullpunkte von \Go{\Here-e-3-58-1}{(1)} mit
den Nullpunkten von $\psi_{n\pm1}(u)$, daß also
\Weq{}{8}{\frac{\psi_n(u)^2\left[\wp(nu) - \wp(u)\right]}{\psi_{n+1}(u)\,\psi_{n-1}(u)}}
eine überall endliche doppelt periodische Funktion und daher eine
Konstante ist, deren Wert sich aus $u=0$ gleich $-1$ ergibt, so folgt:
\Weq{e-3-58-9}{9}{\wp(nu) = \wp(u) - \frac{\psi_{n+1}(u)\,\psi_{n-1}(u)}{\psi_n(u)^2},}
woraus sich die beiden folgenden Formeln ergeben:
\Weq{}{10}{\begin{array}{ll}
\wp(nu) = \wp(u) - \dfrac{P_{n+1}\,P_{n-1}}{\wp'(u)^2\,P_n^2}, & n\text{ gerade,}\\[3mm]
\phantom{\wp(nu)}{}= \wp(u) - \dfrac{\wp'(u)^2\,P_{n+1}\,P_{n-1}}{P_n^2}, & n\text{ ungerade.}
\end{array}}

Wir bestimmen zunächst die Funktion $P_n$ in den ersten Fällen $n=1, 2, 3,
4$. Dazu bilden wir nach dem Additionstheorem der $\wp$-Funktion
[\Go{\Here-e-3-49-11}{\S\,49, (11)}]:
\[4\big[\wp(u) + \wp(v) + \wp(u+v)\big] = \left(\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2,\]
indem wir $u=v$ setzen und den Grenzwert rechts durch Differentiation
bestimmen:
\[\wp(2u) + 2\wp(u) = \frac14\left(\frac{\wp''(u)}{\wp'(u)}\right)^2
= \frac{\frac14\left(6\wp(u)^2 - \frac12 g_2\right)^2}{4\wp(u)^3 - g_2\wp(u) - g_3},\]
oder
\Weq{e-3-58-11}{11}{\wp(2u) = \wp(u) - \frac{3\wp(u)^4 - \frac32 g_2\wp(u)^2 - 3g_3\wp(u) - \frac{g_2^2}{16}}{\wp'(u)^2},}
so daß
\[\psi_1 = 1,\quad \psi_2 = -\wp'(u),\quad \psi_3 = P_3,\]
\Weq{}{12}{\Folio{3}{199}P_1 = 1,\quad P_2 = -1,\quad P_3 = 3\wp(u)^4 - \frac32 g_2\wp(u)^2 - 3g_3\wp(u) - \frac{g_2^2}{16}}
wird. Wir erhalten ferner aus der Additionsformel (\Go{\Here-s-3-49}{\S\,49}):
\[\wp(v+u) - \wp(v-u) = -\frac{\wp'(u)\,\wp'(v)}{\left[\wp(v)-\wp(u)\right]^2},\]
indem wir $v=2u$ setzen, nach \Go{\Here-e-3-58-9}{(9)}:
\[\wp(3u) - \wp(u) = -\frac{\wp'(u)\,\wp'(2u)}{\left[\wp(2u)-\wp(u)\right]^2}
= -\frac{\wp'(u)^5\,\wp'(2u)}{\psi_3(u)^2} = -\frac{\psi_2(u)\,\psi_4(u)}{\psi_3(u)^2},\]
also:
\[\psi_4(u) = \wp'(u)\,P_4 = -\wp'(u)^4\,\wp'(2u),\]
und wenn man aus \Go{\Here-e-3-58-11}{(11)} den Wert $\wp'(2u)$ bildet:
\Weq{}{13}{P_4 = -2\wp(u)^6 + \frac52 g_2\wp(u)^4 + 10g_3\,p(u)^3
+ \frac58 g_2^2\wp(u)^2 + \frac12 g_2g_3\wp(u) + g_3^2 - \frac{g_2^3}{32}.\Sic{3x563}}

Für größere Werte von $n$ leiten wir Rekursionsformeln ab. Zu diesem Zweck
wenden wir die Formel \Go{\Here-e-3-58-9}{(9)} auf zwei verschiedene Zahlen $m, n$ an und
erhalten:
\[\wp(u) - \wp(mu) = \frac{\psi_{m+1}(u)\,\psi_{m-1}(u)}{\psi_m(u)^2},\]
\[\Tight \wp(u) - \wp(nu) = \frac{\psi_{n+1}(u)\,\psi_{n-1}(u)}{\psi_n(u)^2},\]
woraus zu ersehen ist, daß die rechten Seiten einander gleich werden für
solche Werte $u^0$ von $u$, die von Null verschieden sind und der
Bedingung genügen
\[m\,u^0 \equiv \pm n\,u^0 \pmod{\omega_1,\omega_2},\]
oder
\[(m\pm n)\,u^0 \equiv 0 \pmod{\omega_1,\omega_2};\]
für dieselben Werte $u^0$ verschwinden aber auch die Funktionen
\[\psi_{m\pm n}(u),\]
so daß die beiden Funktionen:
\[\psi_{m+1}(u)\,\psi_{m-1}(u)\,\psi_n(u)^2 - \psi_{n+1}(u)\,\psi_{n-1}(u)\,\psi_m(u)^2,\]
\[\Tight \psi_{m+n}(u)\,\psi_{m-n}(u),\]
die nach \Go{\Here-e-3-58-6}{(6)} ganze rationale Funktionen von $\wp(u)$ sind, für die
nämlichen endlichen Werte von $\wp(u)$ verschwinden. Sie unterscheiden
\NFolio{3}{200}sich also nur durch einen konstanten Faktor voneinander,
der sich aus \Go{\Here-e-3-58-7}{(7)} gleich 1 ergibt. Wir haben daher
\Weq{}{14}{\begin{aligned}
&\psi_{m+n}(u)\,\psi_{m+n}(u)\\
={}&\psi_{m+1}(u)\,\psi_{m-1}(u)\,\psi_n(u)^2 - \psi_{n+1}(u)\,\psi_{n-1}(u)\,\psi_m(u)^2.
\end{aligned}\Sic{3x564}}

Diese Formel wenden wir auf zwei spezielle Fälle an, indem
wir $n+1$, $n$ oder $n+1$, $n-1$ an Stelle von $m$, $n$ setzen, und
erhalten so:
\[\begin{aligned}
\psi_{2n+1}(u) &= \psi_{n+2}(u)\,\psi_n(u)^3 - \psi_{n+1}(u)^3\,\psi_{n-1}(u)\\
\wp'(u)\,\psi_{2n}(u) &= -\,\psi_n(u)\,[\psi_{n+2}(u)\,\psi_{n-1}(u)^2 - \psi_{n+1}(u)^2\,\psi_{n-2}(u)],
\end{aligned}\]
und daraus erhält man nach \Go{\Here-e-3-58-6}{(6)} die Rekursionsformeln für $P_n$:
\Weq{}{15}{\begin{aligned}
P_{2n+1} &= \wp'(u)^4\,P_{n+2}\,P_n^3 - P_{n+1}^3\,P_{n-1}, &&\text{$n$ gerade,}\\
&= P_{n+2}\,P_n^3 - \wp'(u)^4\,P_{n+1}^3\,P_{n-1}, &&\text{$n$ ungerade.}
\end{aligned}}
\Weq{}{16}{\Tight P_{2n} = -\,P_n\,(P_{n+2}\,P_{n-1}^2 - P_{n+1}^2\,P_{n-2}).}

Da sich die Funktionen $P_n$ alle hiernach aus $P_1$, $P_2$, $P_3$, $P_4$
berechnen lassen, so folgt, \emph{daß die Koeffizienten von}
$P_n$ \emph{rational aus} $g_2$, $g_3$ \emph{und rationalen
Zahlen zusammengesetzt sind}.

Unsere ferneren Betrachtungen über die Teilung knüpfen
wir aber an die Multiplikationsformeln der Funktionen $\sn u$, $\cn u$,
$\dn u$, deren Vorzüge erst im vierten Teil vollständig zur Geltung
kommen werden.

\WSec{3}{59}{Die Teilung durch 2.}{Die Teilung durch 2.}
Indem wir uns zunächst zur Betrachtung des einfachsten
Falles wenden, setzen wir in den Gleichungen (5) des\Sic{3x565} \Go{\Here-s-3-57}{\S\,57} $v$ an
Stelle von $2v$. Dann ist, wenn wir
\Weq{}{1}{x = \sn\frac{v}{2}, \qquad y = \cn\frac{v}{2}, \qquad z = \dn\frac{v}{2}}
setzen:
\Weq{e-3-59-2}{2}{\begin{aligned}
\sn v &= \frac{2\,x\,y\,z}{1 - \varkappa^2\,x^4},\\
\cn v &= \frac{y^2 - x^2\,z^2}{1 - \varkappa^2\,x^4},\\
\dn v &= \frac{z^2 - \varkappa^2\,x^2\,y^2}{1 - \varkappa^2\,x^4}.
\end{aligned}}

Die beiden letzten dieser Gleichungen sind quadratisch in
bezug auf $x^2$, sie haben aber nur \emph{eine gemeinschaftliche}
Wurzel, denn die Wurzeln der zweiten der Gleichungen \Go{\Here-e-3-59-2}{(2)} sind
\[\Folio{3}{201}\sn^2\frac{v}{2}, \quad \sn^2\left(\frac{v}{2}+K+iK'\right),\]
und die der dritten
\[\sn^2\frac{v}{2}, \quad \sn^2\left(\frac{v}{2}+K\right).\]

Man findet nun leicht aus \Go{\Here-e-3-59-2}{(2)}:
\[1+\cn v = \frac{2y^2}{1-\varkappa^2x^4}, \qquad 1+\dn v = \frac{2z^2}{1-\varkappa^2x^4},\]
\[\Tight 1-\cn v = \frac{2x^2z^2}{1-\varkappa^2x^4}, \qquad 1-\dn v = \frac{2\varkappa^2x^2y^2}{1-\varkappa^2x^4},\]
\[\Tight \dn v+\cn v = \frac{2y^2z^2}{1-\varkappa^2x^4},\]
also
\Weq{e-3-59-3}{3}{\begin{aligned}
x &= \sqrt{\frac{1-\cn v}{1+\dn v}} = \frac{1}{\varkappa}\sqrt{\frac{1-\dn v}{1+\cn v}},\\[4pt]
y &= \sqrt{\frac{\dn v+\cn v}{1+\dn v}}, \qquad z = \sqrt{\frac{\dn v+\cn v}{1+\cn v}};
\end{aligned}}
zwischen den Vorzeichen dieser drei Größen besteht nach der
ersten Gleichung \Go{\Here-e-3-59-2}{(2)} noch eine Relation, so daß man nur vier
verschiedene Wertsysteme erhält, welche folgende Bedeutung haben:
\[\begin{array}{ccc}
\sn\left(\frac{v}{2}\right), & \cn\left(\frac{v}{2}\right), & \dn\left(\frac{v}{2}\right),\\
\sn\left(\frac{v}{2}+2K\right), & \cn\left(\frac{v}{2}+2K\right), & \dn\left(\frac{v}{2}+2K\right),\\
\sn\left(\frac{v}{2}+2iK'\right), & \cn\left(\frac{v}{2}+2iK'\right), & \dn\left(\frac{v}{2}+2iK'\right),\\
\sn\left(\frac{v}{2}+2K+2iK'\right), & \cn\left(\frac{v}{2}+2K+2iK'\right), & \dn\left(\frac{v}{2}+2K+2iK'\right).
\end{array}\]

Wir führen noch die aus \Go{\Here-e-3-59-3}{(3)} sich ergebenden speziellen
Fälle an:
\[\sn \frac{K}{2} = \frac{1}{\sqrt{1+\varkappa'}}, \qquad
\sn \frac{iK'}{2} = \frac{i}{\sqrt{\varkappa}}, \qquad
\sn \frac{K+iK'}{2} = \sqrt{\frac{\varkappa+i\varkappa'}{\varkappa}},\]
\[\Tight \cn \frac{K}{2} = \sqrt{\frac{\varkappa'}{1+\varkappa'}}, \qquad
\cn \frac{iK'}{2} = \sqrt{\frac{1+\varkappa}{\varkappa}}, \qquad
\cn \frac{K+iK'}{2} = \sqrt{\frac{-i\varkappa'}{\varkappa}},\]
\[\Tight \dn \frac{K}{2} = \sqrt{\varkappa'}, \qquad
\dn \frac{iK'}{2} = \sqrt{1+\varkappa}, \qquad
\dn \frac{K+iK'}{2} = \sqrt{\frac{\varkappa}{\varkappa+i\varkappa'}}.
\Sic{3x566}\]

\NFolio{3}{202}Hieraus folgt nun, daß man die Teilung durch 2 und mithin
auch durch jede Potenz von 2 durch eine Kette von Quadratwurzeln ausführen kann. Setzt man daher die Aufgabe der Teilung durch eine ungerade Zahl als gelöst voraus, so ist die
Teilung durch eine gerade Zahl auf Quadratwurzeln zurückgeführt. Im
folgenden beschäftigen wir uns ausschließlich mit der Teilung
durch \emph{ungerade Zahlen}.

\WSec{3}{60}{Die Teilung durch eine ungerade Zahl.}{Die Teilung durch eine ungerade Zahl.}
Setzt man, wenn $n$ eine ungerade Zahl ist,
\Weq{}{1}{x = \sn \frac{v}{n}, \qquad y = \cn \frac{v}{n}, \qquad z = \dn \frac{v}{n},}
so erhält man aus den Gleichungen IV, \Go{\Here-s-3-57}{\S\,57}\Sic{3x567}:
\Weq{e-3-60-2}{2}{\begin{aligned}
D(x^2)\,\sn v - x\,A(x^2) &= 0,\\
D(x^2)\,\cn v - y\,B(x^2) &= 0,\\
D(x^2)\,\dn v - z\,C(x^2) &= 0.
\end{aligned}}

Die erste dieser Gleichungen ist in bezug auf die Unbekannte
$x$ vom Grade $n^2$; durch die zweite und dritte werden $y$ und $z$
\emph{rational} durch $x$ (und durch $\cn v$, $\dn v$) ausgedrückt. Es ergeben
sich also $n^2$ Wertsysteme für die drei Unbekannten $x, y, z$, deren
Bedeutung ist:
\Weq{}{3}{\begin{aligned}
x_{\mu,\mu'} &= \sn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),\\
y_{\mu,\mu'} &= \cn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),\\
z_{\mu,\mu'} &= \dn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),
\end{aligned}}
worin $\mu, \mu'$ je ein vollständiges Restsystem $ \pmod{n}$
durchlaufen.

Die erste Gleichung \Go{\Here-e-3-60-2}{(2)}:
\Weq{e-3-60-4}{4}{D(x^2)\,\sn v - x\,A(x^2) = 0,}
vom Grade $n^2$ heißt die \Example{154}\emph{allgemeine Teilungsgleichung}. Sie
ist in dem Sinne irreducibel, daß sie nicht in Faktoren zerlegbar
ist, die in bezug auf $\sn v$, $\cn v$, $\dn v$ rational sind und beliebige
von $v$ unabhängige Koeffizienten haben.

Denn zunächst sind die $n^2$ Werte $x_{\mu,\mu'}$ alle voneinander verschieden, und wenn irgend eine rationale Gleichung:
\[F\left(\sn \frac{v}{n},\ \sn v,\ \cn v,\ \dn v\right) = 0\]
\NFolio{3}{203}besteht, so kann darin die Variable $v$ durch $v + 4\mu K + 4\mu' iK'$
ersetzt werden. Wegen der Periodizität von $\sn v$, $\cn v$, $\dn v$ folgt
aber daraus, daß die Gleichung
\[F(x,\ \sn v,\ \cn v,\ \dn v) = 0\]
für \emph{alle} Wurzeln der Gleichung \Go{\Here-e-3-60-4}{(4)} erfüllt ist. Um ihre Galoissche Gruppe zu ermitteln, setzen wir zunächst den \emph{Rationalitätsbereich} fest. Er soll folgende Größen umfassen:

1. rationale Zahlen,

2. rationale Funktionen von $\varkappa^2$,

3. die drei Funktionen $\sn v$, $\cn v$, $\dn v$,

4. die Größen $\sn\left(\dfrac{4\mu K' + 4\mu' iK'}{n}\right)$\Sic{3x568}.

Aus \Go{\Here-e-3-60-2}{(2)} folgt dann, daß auch
\[\cn\left(\frac{4\mu K + 4\mu' iK'}{n}\right), \qquad \dn\left(\frac{4\mu K + 4\mu' iK'}{n}\right)\]
zum Rationalitätsbereich gehören.

Wir bemerken nun, daß nach dem Additionstheorem jede der
Größen $x_{\mu,\mu'}$ durch jede andere unter ihnen rational ausdrückbar
ist. Wenn insbesondere
\Weq{e-3-60-5}{5}{x_{\mu,\mu'} = F_{\mu,\mu'}(x_{0,0})}
ist, so ist
\Weq{e-3-60-6}{6}{x_{\mu+\nu,\mu'+\nu'} = F_{\mu,\mu'}(x_{\nu,\nu'}) = F_{\mu+\nu,\mu'+\nu'}(x_{0,0}).}

Daraus folgt, daß die Galoissche Gruppe unserer Gleichung
aus den $n^2$ Vertauschungen $S_{\nu,\nu'}$ besteht, die man erhält, wenn
man in den Wurzeln $x_{\mu,\mu'}$ die Indizes $\mu, \mu'$ alle um dasselbe
Zahlenpaar $\nu, \nu'$ vermehrt (wobei jeder Index nach dem Modul $n$
zu nehmen ist).

Denn nach \Go{\Here-e-3-60-5}{(5)} kann jede rationale Funktion der Wurzeln
$x_{\mu,\mu'}$ rational durch $x_{0,0}$ in der Form
\[\Phi(x_{0,0})\]
ausgedrückt werden und geht also nach \Go{\Here-e-3-60-6}{(6)} durch die Substitution
$S_{\nu,\nu'}$ in $\Phi(x_{\nu,\nu'})$ über; bleibt sie also durch diese Substitution
ungeändert, so ist \emph{sie rational}. Umgekehrt folgt aus der
Irreduzibilität, daß jede rationale Gleichung zwischen den Wurzeln,
da sie in die Form gesetzt werden kann:
\[\psi(x_{0,0}) = 0,\]
und also
\[\psi(x_{\nu,\nu'}) = 0\]
\NFolio{3}{204}zur Folge hat, \emph{die Substitution $S_{\nu,\nu'}$ gestattet.} Die Gruppe
der $S_{\nu,\nu'}$ ist aber wegen
\[S_{\nu,\nu'} S_{\mu,\mu'} = S_{\nu+\mu,\nu'+\mu'}\]
eine Abelsche, welche nach der Formel
\[S_{\nu,\nu'} = S_{1,0}^{\nu} S_{0,1}^{\nu'}\]
durch die Basis $S_{1,0}$, $S_{0,1}$ darstellbar ist, und also ist \emph{die allgemeine Teilungsgleichung eine Abelsche Gleichung und mithin algebraisch lösbar} (Bd.~I, \Go{\Here-s-1-162}{\S\,169}\,f.).

\WSec{3}{61}{Die Teilung der Perioden.}{Die Teilung der Perioden.}
Die weiter noch zu lösende Aufgabe besteht nun darin, auf
algebraischem Wege die Größen
\Weq{e-3-61-1}{1}{x_{\mu,\mu'} = \sn\left(\frac{4\mu K + 4\mu' iK'}{n}\right)}
zu bestimmen. Man erhält alle Werte dieser Größe, wenn man
$\mu$, $\mu'$, voneinander unabhängig, je ein vollständiges Restsystem
nach dem Modul $n$ durchlaufen läßt. Diese Werte sind aber
auch alle \emph{voneinander verschieden}, denn $\sn v$ kann nur dann
$= \sn v'$ sein, wenn $v'$ kongruent $v$ oder kongruent $2K - v$
modulo $4K$, $2iK'$, und beides kann für zwei verschiedene der
Argumente von \Go{\Here-e-3-61-1}{(1)} nicht eintreten.

Die $n^2$ Größen \Go{\Here-e-3-61-1}{(1)} sind die Wurzeln der Gleichung
\Weq{}{2}{xA(x^2) = 0,}
und nach den Formeln
\Weq{}{3}{y = \frac{D(x^2)}{B(x^2)}, \qquad z = \frac{D(x^2)}{C(x^2)}}
können auch
\[\begin{aligned}
y_{\mu,\mu'} &= \cn\left(\frac{4\mu K + 4\mu' iK'}{n}\right),\\
z_{\mu,\mu'} &= \dn\left(\frac{4\mu K + 4\mu' iK'}{n}\right)
\end{aligned}\]
rational durch $x_{\mu,\mu'}$ ausgedrückt werden, wenn \emph{der Rationalitätsbereich aus rationalen Zahlen und rationalen
Funktionen von $\varkappa^2$ besteht}.

Aus den Wurzeln $x^2$ der Gleichung $A = 0$ lassen sich nach
\Go{\Here-e-3-60-2}{\S\,60, (2)} und \Go{\Here-e-3-44-18}{\S\,44, (18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)} die Wurzeln von $B = 0$,
$C = 0$, $D = 0$ rational ableiten; wenn nämlich $x^2$ eine Wurzel
von $A = 0$ ist, so sind
\[\Folio{3}{205}\frac{1-x^2}{1-\varkappa^2 x^2}, \qquad \frac{1-\varkappa^2 x^2}{\varkappa^2(1-x^2)}, \qquad \frac{1}{\varkappa^2 x^2}\]
die Wurzeln von $B = 0$, $C = 0$, $D = 0$. Die Bedeutung dieser
letzteren Wurzel ist\Sic{3x569} aber
\[\sn\left(\frac{(4\mu+1)K + 4\mu' iK'}{n}\right)^2,\]
\[\Tight \sn\left(\frac{(4\mu+1)K + (4\mu'+1)iK'}{n}\right)^2,\]
\[\Tight \sn\left(\frac{4\mu K + (4\mu'+1)iK'}{n}\right)^2,\]
und hiernach sind durch Auflösung der Gleichung $A = 0$ alle
Größen von der Form
\[\sn\left(\frac{\mu K + \mu' iK'}{n}\right)^2,\]
worin $\mu$, $\mu'$ beliebige ganze Zahlen sind, \emph{rational bestimmt}.

\WSec{3}{62}{Die Abelschen Relationen.}{Die Abelschen Relationen.}
Für eine nähere Untersuchung der algebraischen Natur der
Periodenteilungsgleichung ist ein System von Relationen zwischen
ihren Wurzeln von großer Wichtigkeit, zu dessen Ableitung wir
jetzt übergehen\footnote{Diese Relationen rühren von Abel her (Oeuvres complètes, Bd.~I,
S.~523; Bd.~II, S.~251 der neuen Ausgabe). Der oben gegebene Beweis
dieser Relationen schließt sich an Hermite an (Crelles Journal, Bd.~32,
S.~283). Zu erwähnen ist noch Sylow, Christiania Videnskabsselskabs
Forhandlinger 1864 und 1871. Kronecker, Berichte der Berliner Akademie,
19. Juli 1875. Engel, Berichte der Sächsischen Gesellschaft der Wissenschaften, 31. Juli 1884.}.

Wir betrachten die Summe:
\Weq{e-3-62-1}{1}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(u + \frac{2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right)},}
genommen nach $\nu$ über ein volles Restsystem für den (ungeraden)
Modul $n$. $\nu'$ ist eine beliebige ganze Zahl und $g_1$, $g_2$ eine der
drei geraden Charakteristiken $(0,0)$, $(0,1)$, $(1,0)$. Diese Summe
ist unabhängig von dem besonderen Restsystem, das man für $\nu$
genommen hat.

\NFolio{3}{206}Der Hauptnenner der in \Go{\Here-e-3-62-1}{(1)} vorkommenden Brüche:
\[\prod\limits^{\nu} \vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right) = \pm \prod\limits^{\nu} \vartheta_{g_1,g_2}\left(u + \frac{\nu}{n}\right)\]
ist nach den letzten Formeln des \Go{\Here-s-3-33}{\S\,33}, von einem konstanten
Faktor abgesehen, gleich
\[\vartheta_{g_1,g_2}(nu, n\omega),\]
und wenn wir also die Summe \Go{\Here-e-3-62-1}{(1)} gleich
\Weq{e-3-62-2}{2}{\frac{\Phi(u)}{\vartheta_{g_1,g_2}(nu, n\omega)}}
setzen, so ist $\Phi(u)$ eine \emph{ganze} transzendente Funktion von $u$.
Nun ist
\[\frac{\vartheta_{11}\left(u + \frac{2\nu+1}{u}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu+1}{u}\right)} = (-1)^{g_1+1} \frac{\vartheta_{11}\left(u + \frac{2\nu+n+1}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu+n+1}{n}\right)}
\Sic{3x570}\]
und $\nu$ durchläuft gleichzeitig mit $\nu + \frac{1}{2}(n+1)$ ein volles Restsystem nach $n$. Daraus ergibt sich nach \Go{\Here-e-3-62-1}{(1)} und \Go{\Here-e-3-62-2}{(2)}
\Weq{e-3-62-3}{3}{\Phi\left(u + \frac{1}{n}\right) = -e^{-\frac{4\nu'\pi i}{n}} \Phi(u)}
und ähnlich
\Weq{e-3-62-4}{4}{\Phi(u + \omega) = -e^{-n\pi i(2u+\omega)} \Phi(u).}

Daraus ergibt sich, daß die Funktion $\Phi(u)$ eine $t$-Funktion ist mit den Perioden $1/n$, $\omega$, die durch die Bedingungen \Go{\Here-e-3-62-3}{(3)}, \Go{\Here-e-3-62-4}{(4)}
bis auf einen von $u$ unabhängigen Faktor bestimmt und durch
eine $\vartheta$-Funktion ausdrückbar ist (\Go{\Here-s-3-19}{\S\,19}). Man sieht leicht, daß
die Bedingungen \Go{\Here-e-3-62-3}{(3)}, \Go{\Here-e-3-62-4}{(4)} durch die Funktion
\[e^{-4\pi i\nu' u} \vartheta_{11}(nu - 4\nu'\omega, n\omega)
\Sic{3x571}\]
befriedigt sind, so daß sich ergibt:
\Weq{e-3-62-5}{5}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(u + \frac{2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right)} = Ce^{-4\pi i\nu' u} \frac{\vartheta_{11}(nu - 2\nu'\omega, n\omega)}{\vartheta_{g_1,g_2}(nu, n\omega)}.}

Die Bestimmung der Konstanten $C$ kann man leicht ausführen, wenn man rechts und links mit
\[\vartheta_{g_1,g_2}(u)\]
multipliziert und dann
\[u = \frac{(1-g_2) + (1-g_1)\omega}{2}\]
\NFolio{3}{207}setzt. Die Formel \Go{\Here-e-3-21-2}{(2) des \S\,21} ergibt dann:
\Weq{e-3-62-6}{6}{C = (-1)^{(g_1+1)(g_2+1)\frac{n-1}{2}} n \frac{\vartheta_{g_1,g_2}(0,\omega)}{\vartheta_{g_1,g_2}(2\nu'\omega, n\omega)} \frac{\vartheta_{11}'(0, n\omega)}{\vartheta_{11}'(0, \omega)}.}

Die Abelschen Relationen erhält man einfach, indem man
in \Go{\Here-e-3-62-5}{(5)} $nu = 2\nu'\omega$ setzt, wodurch die rechte Seite verschwindet:
\Weq{}{7}{\sum\limits^{\nu} e^{\frac{2\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(\frac{2\nu'\omega + 2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(\frac{2\nu'\omega + 2\nu}{n}\right)} = 0.\Sic{3x572}}

Wendet man auf die hier vorkommenden $\vartheta$-Funktionen eine
lineare Transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \alpha\delta - \beta\gamma = 1\]
an, so erhält man nach \Go{\Here-s-3-39}{\S\,39} die allgemeine Formel:
\Weq{}{8}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(\frac{2(\nu\alpha+\nu'\gamma) + 2(\nu\beta+\nu'\delta)\omega}{n}\right)}{\vartheta_{g_1,g_2}\left(\frac{2(\nu\alpha+\nu'\gamma) + 2(\nu\beta+\nu'\delta)\omega}{n}\right)} = 0.}

Diese Gleichungen gehen nun, wenn man $g_1, g_2 = 0, 1$ setzt
und die Bezeichnungen des \Go{\Here-s-3-42}{\S\,42} einführt, unmittelbar in Relationen zwischen den Wurzeln $x_{\nu,\nu'}$ (\Go{\Here-s-3-61}{\S\,61}) über:
\Weq{}{9}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu\alpha+\nu'\gamma,\ \nu\beta+\nu'\delta} = 0,}
und den beiden speziellen Fällen:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
entsprechend:
\Weq{}{10}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0,}
\Weq{}{11}{\Tight \sum\limits^{\nu'} e^{-\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0.}

Nach \Go{\Here-e-3-62-5}{(5)}, \Go{\Here-e-3-62-6}{(6)} kann man auch den Wert dieser Summen bestimmen, wenn darin die $n^{\text{te}}$ Einheitswurzel
\[e^{\frac{8\pi i}{n}}\]
\NFolio{3}{208}durch eine andere ersetzt wird, indem man in \Go{\Here-e-3-62-5}{(5)} $\nu'$ durch ein anderes Zeichen, $m$, ersetzt und dann $nu = 2\nu'\omega$ setzt. Beschränken wir uns auf den Fall $(g_1, g_2) = (0, 1)$ und multipliziert \Go{\Here-e-3-62-5}{(5)}\Sic{3x573} noch mit $\vartheta_{00} : \vartheta_{10}$, so folgt:
\Weq{e-3-62-12}{12}{\begin{gathered}
\sum\limits^{\nu} e^{\frac{8m\nu\pi i}{n}} x_{\nu,\nu'} = \\
(-1)^{\frac{n-1}{2}} n\, e^{\frac{-4\pi i m\nu'\omega}{n}} \frac{\vartheta_{00}\,\vartheta_{01}\,\vartheta'_{11}(0, n\omega)\,\vartheta_{11}[2(\nu'-m)\omega, n\omega]}{\vartheta_{10}\,\vartheta'_{11}\,\vartheta_{01}(2m\omega, n\omega)\,\vartheta_{01}(2\nu'\omega, n\omega)},
\end{gathered}\Sic{3x574}}
wo die linke Seite \emph{dann}, aber auch \emph{nur} dann verschwindet, wenn $m \equiv \nu' \pmod{n}$ ist.

\WSec{3}{63}{Die Galoissche Gruppe der Teilungsgleichung.}{Die Galoissche Gruppe der Teilungsgleichung.}
Im dreizehnten Abschnitt des ersten Bandes ist gezeigt, wie die algebraische Natur einer Gleichung ihren einfachsten Ausdruck in der \emph{Galoisschen Gruppe} der Gleichung findet.

Es sei hier kurz an die Definition der Galoisschen Gruppe erinnert.

Nachdem der Rationalitätsbereich $\Omega$ festgesetzt war, ist die Galoissche Gruppe einer Gleichung $F(x) = 0$, von der nur vorausgesetzt wird, daß sie keine gleichen Wurzeln habe, definiert als die Gruppe $G$ der Permutationen unter den Wurzeln dieser Gleichung, der die doppelte Eigenschaft zukommt:

a) Jede rationale Gleichung in $\Omega$, die zwischen den Wurzeln von $F(x)$ besteht, bleibt richtig, wenn die Wurzeln irgend einer Permutation dieser Gruppe unterworfen werden.

b) Jede rationale Funktion in $\Omega$ von den Wurzeln von $F(x)$, die sämtliche Permutationen der Gruppe gestattet, ist in $\Omega$ enthalten.

Indem wir nun die Gruppe $G$ der Teilungsgleichung zu bestimmen suchen, setzen wir als Rationalitätsbereich zunächst den \emph{Inbegriff aller rationalen Zahlen und rationalen Funktionen von} $\varkappa^2$ voraus.

Nach dem Additions- und Multiplikationstheorem (vgl. \Go{\Here-s-3-57}{\S\,57}, 61) ist, wenn $f$ und $\varphi_m$ rationale Funktionen bedeuten, die von $\mu, \mu' \nu, \nu'$ unabhängig sind,
\Weq{e-3-63-1}{1}{x_{\mu+\nu,\,\mu'+\nu'} = f(x_{\mu,\mu'}, x_{\nu,\nu'}),}
\Weq{e-3-63-2}{2}{\Tight x_{m\mu,\,m\mu'} = \varphi_m(x_{\mu,\mu'}).}

\NFolio{3}{209}Ist nun $S$ irgend eine Substitution der Gruppe $\mathfrak{G}$, durch die, wenn $a, b, c, \partial$ ganze Zahlen bedeuten, die nach dem Modul $n$ genommen sind,
\[x_{1,0}, x_{0,1} \quad \text{in} \quad x_{\partial,-c}, x_{-b,a}\]
übergeht, so können wir $S$ auf jede der Formeln \Go{\Here-e-3-63-1}{(1)}, \Go{\Here-e-3-63-2}{(2)} anwenden. Es ist aber nach \Go{\Here-e-3-63-2}{(2)}:
\[x_{\mu,0} = \varphi_\mu(x_{1,0}),\]
woraus zu schließen, daß durch die Substitution $S$
\[x_{\mu,0} \quad \text{in} \quad \varphi_\mu(x_{\partial,-c}) = x_{\partial\mu,\,-c\mu}\]
übergeht. Ebenso findet man, daß durch $S$
\[x_{0,\mu'} \quad \text{in} \quad \varphi_{\mu'}(x_{-b,a}) = x_{-b\mu',\,a\mu'}\]
übergeht.

Wenden wir dies auf die aus \Go{\Here-e-3-63-1}{(1)} hervorgehende Gleichung
\[x_{\mu,\mu'} = f(x_{\mu,0}, x_{0,\mu'})\]
an, so folgt, daß durch $S$
\Weq{e-3-63-3}{3}{x_{\mu,\mu'} \quad \text{in} \quad x_{\partial\mu - b\mu',\,-c\mu + a\mu'}}
übergeht.

Hieraus schließen wir zunächst, daß die Zahlen $a, b, c, \partial$ so beschaffen sein müssen, daß ihre Determinante
\Weq{}{4}{m = a\partial - bc}
mit $n$ keinen Teiler gemein hat. Denn wäre ein solcher Teiler vorhanden, so würden $\mu, \mu'$, ohne daß beide durch $n$ teilbar sind, so bestimmt werden können, daß
\[\partial\mu - b\mu' \equiv 0, \quad -c\mu + a\mu' \equiv 0 \pmod{n},\]
und es würden mehrere voneinander verschiedene Wurzeln $x_{\mu,\mu'}$ durch $S$ in ein und dieselbe Wurzel übergehen, was unmöglich ist. Denn zunächst können weder $a$ und $b$ noch $c$ und $\partial$ einen Teiler mit $n$ gemein haben, weil sonst, wenn $a\mu'$, $b\mu'$ oder $c\mu$, $\partial\mu$ durch $n$ teilbar genommen werden, alle $x_{\mu',0}$ oder alle\Sic{3x575} $x_{0,\mu}$ in $x_{0,0}$ übergehen würden. Setzt man dann $m\mu = n(ha + h'b)$, $m\mu' = n(hc + h'\partial)$, und bestimmt $h$ und $h'$ so, daß $ha + h'b$ keine Teiler mit $n$ gemein hat, so brauchen, wenn $n$ und $m$ einen gemeinsamen Teiler haben, $\mu, \mu'$ nicht beide durch $n$ teilbar zu sein, und es geht nicht nur $x_{0,0}$, sondern auch $x_{\mu,\mu'}$ nach \Go{\Here-e-3-63-3}{(3)} in $x_{0,0}$ über.

Bezeichnen wir abgekürzt die Vertauschung \Go{\Here-e-3-63-3}{(3)} mit
\[(x_{\mu,\mu'}, x_{\nu,\nu'}),\]
so ist
\[\begin{aligned}
\nu &\equiv \partial\mu - b\mu' \\
\nu' &\equiv -c\mu + a\mu'
\end{aligned}
\pmod{n},\]
\NFolio{3}{210}und daraus, durch Auflösung, mit Benutzung der Bezeichnung \Go{\Here-e-3-28-4}{\S\,28, (4)}:
\Weq{e-3-63-5}{5}{m(\mu, \mu') \equiv 
 (\nu, \nu').}
Es ist daher
\Weq{e-3-63-6}{6}{%
}
ein zweckmäßiges Zeichen für die Vertauschung $S$, und aus \Go{\Here-e-3-63-5}{(5)} ersieht man, daß sich zwei solche Vertauschungen:
\[S = %
\]
genau nach der in \Go{\Here-s-3-28}{\S\,28} gegebenen Regel:
\Weq{}{7}{S S' = S'' = %
}
zusammensetzen, so daß die Vertauschung $S''$ der Wurzeln entsteht, wenn \emph{zuerst} die Vertauschung $S$, \emph{sodann} die Vertauschung $S'$ unter den Wurzeln der Teilungsgleichung vorgenommen wird. Zu beachten ist aber immer, daß hier nur die nach dem Modul $n$ genommenen Reste der Zahlen $a, b, c, \partial$ in Betracht kommen, so daß die Anzahl der Vertauschungen $S$ stets endlich ist\footnote{Wollte man, was auf den ersten Blick näher zu liegen scheint, die Bezeichnung $S = %
$ wählen, so würde die Komposition nach der Formel $S'S = S''$, also umgekehrt wie bei der üblichen Komposition der Permentationen\Sic{3x576}, zu bezeichnen sein.}.

1. {\itshape Der Inbegriff aller Substitutionen $%
$ bildet eine Gruppe, die wir mit $\mathfrak{A}$ bezeichnen, und in ihr ist, wie wir bewiesen haben, die Gruppe $\mathfrak{G}$ der Teilungsgleichung enthalten.}

In $\mathfrak{A}$ ist als Teiler eine Gruppe $\mathfrak{B}$ enthalten, die aus allen Substitutionen \Go{\Here-e-3-63-5}{(5)}
\Weq{}{8}{T = %
}
besteht, die der Bedingung
\Weq{}{9}{\alpha\delta - \beta\gamma \equiv 1 \pmod{n}}
genügen.

\NFolio{3}{211}Jede Substitution $S$ läßt sich durch Zusammensetzung von
\[%
\]
mit einer Substitution $T$ herleiten; man hat, damit
\[S = %
 T\]
sei, $\alpha, \beta, \gamma, \delta$ einfach aus den Kongruenzen
\[a \equiv \alpha m, \quad b \equiv \beta m, \quad c \equiv \gamma, \quad d \equiv \delta \pmod{n}
\Sic{3x577}\]
zu bestimmen.

Wir betrachten nun
\Weq{e-3-63-10}{10}{x_{\mu,\mu'} = \sn\left(\frac{4\mu K + 4\mu' i K'}{n}\right) = \frac{\vartheta_{00}\,\vartheta_{11}\left(\dfrac{2\mu + 2\mu'\omega}{n}\right)}{\vartheta_{10}\,\vartheta_{01}\left(\dfrac{2\mu + 2\mu'\omega}{n}\right)},}
\[\Tight \varkappa^2 = \frac{\vartheta_{10}^4}{\vartheta_{00}^4}\]
als Funktionen von $\omega$, und wenden darauf eine lineare Transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{8}\]
an, indem wir $\omega$ durch
\Weq{}{11}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}}
ersetzen; dann ergibt sich nach den Formeln \Go{\Here-e-3-39-3}{(3)}, \Go{\Here-e-3-39-5}{(5)} und \Go{\Here-e-3-39-6}{(6), \S\,39}, daß
\[x_{\mu,\mu'} \quad \text{in} \quad x_{\alpha\mu + \gamma\mu',\,\beta\mu + \delta\mu'}\]
übergeht, d.\,h. es erleiden die $x_{\mu,\mu'}$ eine Substitution, die nach \Go{\Here-e-3-63-3}{(3)}, \Go{\Here-e-3-63-6}{(6)} mit
\[T = \begin{pmatrix} \delta, & -\gamma \\ -\beta, & \alpha \end{pmatrix}\]
zu bezeichnen ist, während $\varkappa^2$ ungeändert bleibt.

Auf diese Weise kann auch umgekehrt jede der Substitutionen $T$ entstehen; denn wenn irgend eine Substitution $T$ gegeben ist, so kann man durch Hinzufügen passender Vielfachen der (ungeraden) Zahl $n$ zu den Zahlen $\alpha, \beta, \gamma, \delta$ den Bedingungen
\[\alpha \equiv 1, \quad \delta \equiv 1, \quad \beta \equiv 0, \quad \gamma \equiv 0 \pmod{8}\]
immer genügen.

\NFolio{3}{212}Irgend eine rationale Gleichung zwischen den Wurzeln $x_{\mu,\mu'}$ und $\varkappa^2$ geht, auch wenn beliebige konstante, d.\,h. von $\omega$ unabhängige Zahlenkoeffizienten darin vorkommen, durch \Go{\Here-e-3-63-10}{(10)} in eine Identität über, und man kann daher für $\omega$
\[\frac{\gamma + \delta\omega}{\alpha + \beta\omega}\]
substituieren, d.\,h. man kann jede Substitution $T$ auf die rationale Gleichung zwischen den $x_{\mu,\mu'}$ anwenden. Daraus folgt, \emph{daß die ganze Gruppe $\mathfrak{B}$ in $\mathfrak{G}$ enthalten ist} (Bd.~I, \S\,156) \emph{und sogar in der Gruppe $\mathfrak{G}'$, die aus der Gruppe $\mathfrak{G}$ der Teilungsgleichung durch Adjunktion beliebiger Zahlen entsteht}.

Wenn wir den Rationalitätsbereich der rationalen Zahlen durch Adjunktion von $n$ten Einheitswurzeln erweitern, so gehören zu den rationalen Gleichungen auch die Abelschen Relationen des vorigen Paragraphen. Auf diese Relationen, etwa auf
\[\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0\]
ist aber \emph{keine} der Substitutionen
\[M = \begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix},\]
in der $m$ von 1 verschwindet\Sic{3x578},
anwendbar; denn durch diese Substitution geht, wenn $mm' \equiv 1 \pmod{n}$ ist,
\[\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} \ \text{in} \ \sum\limits^{\nu} e^{\frac{8\nu m'\nu'\pi i}{n}} x_{\nu,\nu'}\]
über, was nach \Go{\Here-e-3-62-12}{(12), \S\,62} von Null verschieden ist, wenn nicht $m'$ und also auch $m \equiv 1 \pmod{n}$ ist. Daraus folgt der Satz:

2. \emph{Nach Adjunktion der $n$ten Einheitswurzeln} (und beliebiger anderer Konstanten) \emph{ist $\mathfrak{B}$ die Galoissche Gruppe der Teilungsgleichung. Es wird $\mathfrak{B}$ auch die Monodromiegruppe der Teilungsgleichung genannt}.

3. Wir beweisen jetzt noch, daß in dem ursprünglichen Rationalitätsbereich, also ohne Adjunktion der $n$ten Einheitswurzeln oder anderer irrationaler Zahlen, \emph{die Gruppe der Teilungsgleichung mit der Gruppe $\mathfrak{A}$ identisch ist.}

Es ist in Bd.~I, \Go{\Here-s-1-134}{\S\,174} gezeigt, daß die primitiven $n$ten Einheitswurzeln $\varrho$ Wurzeln einer irreduziblen Gleichung
\Weq{e-3-63-12}{12}{\Phi(\varrho) = 0}
\NFolio{3}{213}sind, und diese Gleichung kann auch nicht zerfallen, wenn der unabhängigen Veränderlichen $\varkappa^2$ durch Adjunktion der Rationalitätsbereich\Sic{3x579} der rationalen Zahlen erweitert wird.

Der Grad dieser Gleichung ist $\varphi(n)$, d.\,h. gleich der Anzahl der Modulo $n$ inkongruenten Zahlen $m$, die relativ prim zu $n$ sind.

Es sei nun
\Weq{e-3-63-13}{13}{F(r) = 0}
eine Galoissche Resolvente vom Grade $\mu$ der Teilungsgleichung im ursprünglichen Rationalitätsbereich (so daß alle Wurzeln $x_{\nu,\nu'}$ rational durch $r$ darstellbar sind, Bd.~I, \Go{\Here-s-1-145}{\S\,152}). Diese Gleichung muß nach Adjunktion einer Wurzel von \Go{\Here-e-3-63-12}{(12)} \emph{zerfallen}; denn wäre dies nicht, so würde jede rationale Relation
\Weq{e-3-63-14}{14}{\psi(r,\varrho) = 0}
für \emph{alle} Wurzeln von \Go{\Here-e-3-63-13}{(13)} befriedigt sein, und $\psi(t,\varrho)$ wäre durch $F(t)$ (für ein variables $t$) teilbar. Es würde also \Go{\Here-e-3-63-14}{(14)} noch bestehen bleiben, wenn $\varrho$ durch eine andere Wurzel $\varrho^m$ von \Go{\Here-e-3-63-12}{(12)} ersetzt wird. Dies ist aber nach \Go{\Here-e-3-62-12}{\S\,62, (12)} nicht zutreffend, wenn man an Stelle von \Go{\Here-e-3-63-14}{(14)} eine der Abelschen Relationen setzt.

Es sei nun \emph{nach Adjunktion von} $\varrho$
\Weq{}{15}{F(r,\varrho) = 0}
die Galoissche Resolvente vom Grade $\nu$ der Teilungsgleichung, so daß $\nu$ nach 2. gleich dem Grade der Gruppe $\mathfrak{B}$ ist. Es ist dann $F(t)$ durch $F(t,\varrho)$ algebraisch teilbar und also wegen der Irreduzibilität von \Go{\Here-e-3-63-12}{(12)} auch durch jede der Funktionen $F(t,\varrho^m)$. Da die Funktionen $F(t,\varrho^m)$ irreduzibel sind, so können nur dann zwei von ihnen einen gemeinsamen Teiler haben, wenn sie ganz identisch sind. Wenn aber
\[F(t,\varrho) = F(t,\varrho^m)\]
wäre, dann würde aus jeder Gleichung der Form \Go{\Here-e-3-63-14}{(14)} folgen, daß $\psi(t,\varrho)$ durch $F(t,\varrho) = F(t,\varrho^m)$ teilbar wäre, und es würde folgen, daß in \Go{\Here-e-3-63-14}{(14)} die Vertauschung $(\varrho,\varrho^m)$ gestattet ist, was wieder bei den Abelschen Relationen nicht zutrifft. Mithin sind die $\varphi(n)$ Funktionen $F(t,\varrho^m)$ alle voneinander verschieden, und $F(t)$ ist durch ihr Produkt teilbar. Der Grad $\mu$ von $F(t)$ ist also wenigstens $= \nu\varphi(n)$. Er kann aber auch nicht höher als $\nu\varphi(n)$ sein, da $\nu\varphi(n)$ der Grad der Gruppe $\mathfrak{A}$ ist, und die
\NFolio{3}{214}Gruppe $\mathfrak{G}$ vom Grade $\mu$ gewiß in $\mathfrak{A}$ enthalten ist. Es ergibt sich hieraus
\Weq{}{16}{\mu = \nu\varphi(n)}
und zugleich die Identität von $\mathfrak{G}$ mit $\mathfrak{A}$.

Daraus folgt aber auch, daß $F(t)$ dem Produkt der sämtlichen Faktoren $F(t,\varrho^m)$ gleich ist, also
\Weq{}{17}{F(t) = \prod\limits^{m} F(t, \varrho^m),}
und da $F(t) = 0$ keine gleichen Wurzeln hat, daß zwar $F(r,\varrho)$, aber keiner von den anderen Faktoren $F(r,\varrho^m)$ verschwindet. Die Gleichungen
\Weq{}{18}{F(r,t) = 0, \quad \Phi(t) = 0}
haben daher \emph{nur die eine} Wurzel $t = \varrho$ miteinander gemein, und durch Aufsuchen ihres größten gemeinschaftlichen Teilers findet \emph{man $\varrho$ rational ausgedrückt durch $r$, d.\,h. durch die Wurzeln der Teilungsgleichung}.

Diese Ausdrücke für $\varrho$ ändern ihren Wert nicht, wenn auf $r$ eine Substitution der Gruppe $\mathfrak{B}$ angewandt wird, während [nach \Go{\Here-e-3-63-12}{(12)}] $\varrho$ durch eine Substitution der Gruppe $\mathfrak{A}$ in eine Potenz von $\varrho$ übergeht.

Die Abelschen Relationen zeigen, daß durch die in $\mathfrak{A}$ enthaltene Substitution
\Weq{e-3-63-19}{19}{\begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix}}
$\varrho$ in $\varrho^m$ übergeht; denn setzen wir
\[e^{\frac{8\pi i}{n}} = \varrho^\lambda,\]
so lautet eine der Abelschen Relationen
\Weq{e-3-63-20}{20}{\sum\limits^{\nu} \varrho^{\lambda\nu\nu'} x_{\nu,\nu'} = 0,}
worauf, wenn für $\varrho$ der Ausdruck durch $r$ gesetzt wird, \emph{alle} Substitutionen von $\mathfrak{A}$, also auch \Go{\Here-e-3-63-19}{(19)}, anwendbar sind. Nach \Go{\Here-e-3-62-12}{\S\,62, (12)} bleibt aber \Go{\Here-e-3-63-20}{(20)} bei dieser Substitution \emph{nur} richtig, wenn $\varrho$ in $\varrho^m$ übergeht.

Da $\varrho$ durch die Substitutionen in $\mathfrak{B}$ nicht geändert wird, und da die Gruppe $\mathfrak{A}$ aus $\mathfrak{B}$ durch Zusammensetzung mit \Go{\Here-e-3-63-19}{(19)} entsteht, so folgt, daß durch irgend eine Substitution in $\mathfrak{A}$
\[\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}\]
\NFolio{3}{215}$\varrho$ in $\varrho^m$ übergeht, wenn $m$ der Determinante $(a\partial - bc)$ nach dem Modul $n$ kongruent ist.

4. Wir wollen schließlich noch die Zahl $\nu$, d.\,h. den Grad der Gruppe $\mathfrak{B}$ bestimmen.

$\varphi(n)$ hat, wie bekannt, den Ausdruck (Bd.~I, \Go{\Here-s-1-132}{\S\,140})
\Weq{}{21}{\varphi(n) = n\prod\left(1 - \frac{1}{p}\right),}
wenn das Produktzeichen $\prod$ sich auf alle in $n$ aufgehenden, voneinander verschiedenen Primzahlen $p$ erstreckt.

Die Zahl $\nu$ ist gleich der Anzahl der nach $n$ inkongruenten Zahlensysteme $\alpha, \beta, \gamma, \delta$, die der Bedingung
\Weq{}{22}{\alpha\delta - \beta\gamma \equiv 1 \pmod{n}}
genügen. Wir fragen zunächst nach der Anzahl der Paare $\alpha, \beta$, die mit $n$ keinen gemeinschaftlichen Teiler haben, und bezeichnen diese mit $\chi(n)$.

Ist $n = n'n''$ und $n'$ relativ prim zu $n''$, so kann man aus jeder Kombination eines zu $n'$ gehörigen Zahlenpaares $\alpha', \beta'$ mit einem zu $n''$ gehörigen Zahlenpaar $\alpha'', \beta''$ ein zu $n$ gehöriges
\[\alpha = n''\alpha' + n'\alpha'', \quad \beta = n''\beta' + n'\beta''\]
herleiten, und man erhält auf diese Weise alle Zahlenpaare $\alpha, \beta$ und jedes nur einmal. Daraus folgt:
\Weq{e-3-63-23}{23}{\chi(n) = \chi(n')\chi(n'').}

Es ist also noch $\chi(p^\pi)$, d.\,h. $\chi(n)$ für eine Primzahlpotenz $n = p^\pi$ zu bestimmen.

Setzen wir zunächst für $\alpha, \beta$ alle modulo $p^\pi$ verschiedenen Zahlen, so ist diese Anzahl $p^{2\pi}$. Hiervon sind aber alle die Paare wegzulassen, bei denen $\alpha$ und $\beta$ durch $p$ teilbar sind, deren Anzahl $p^{2\pi-2}$ beträgt, so daß
\[\chi(p^\pi) = p^{2\pi} - p^{2\pi-2},\]
und folglich nach \Go{\Here-e-3-63-23}{(23)} allgemein
\Weq{}{24}{\chi(n) = n^2\prod\left(1 - \frac{1}{p^2}\right)}
folgt, wenn $p$ die in $n$ aufgehenden Primzahlen durchläuft.

Jedes Zahlenpaar $\alpha, \beta$ läßt sich durch Vermehrung um Vielfache von $n$ in ein solches verwandeln, deren Zahlen unter sich relativ prim sind, und dann läßt sich $\gamma, \delta$ so bestimmen, daß
\[\alpha\delta - \beta\gamma = 1\]
\NFolio{3}{216}wird, darin kann $\gamma, \delta$ durch $\gamma + h\alpha$, $\delta + h\beta$ ersetzt werden,
und indem man $h$ ein volles Restsystem modulo $n$ durchlaufen
läßt, erkennt man, daß zu jedem Zahlenpaar $\alpha, \beta$ $n$ der Bedingung
\Go{\Here-e-3-63-23}{(23)} genügende\Sic{3x580} Zahlenpaare $\gamma, \delta$ gehören. Demnach ist die Ordnung der
Gruppe $\mathfrak{B}$:
\[\nu = n^3 \prod\left(1 - \frac{1}{p^2}\right),\]
oder, wenn wir noch die numerische Funktion
\Weq{}{25}{\psi(n) = n\prod\left(1 + \frac{1}{p}\right)}
einführen:
\Weq{}{26}{\nu = n\varphi(n)\psi(n)}
und die Ordnung der Gruppe $\mathfrak{A}$:
\Weq{}{27}{\mu = n\varphi(n)^2\psi(n).}

\WSec{3}{64}{Die irreduzibeln Faktoren der Teilungsgleichung.}{Die irreduzibeln Faktoren der Teilungsgleichung.}
Ist
\[\begin{aligned}
\nu &= \partial\mu - b\mu'\\
\nu' &= -c\mu + a\mu'
\end{aligned}\]
und $a\partial - bc$ relativ prim zu $n$, so ist der größte gemeinschaftliche
Teiler von $\mu, \mu', n$ zugleich der größte gemeinschaftliche
Teiler von $\nu, \nu', n$. Die Wurzeln $x_{\mu,\mu'}$ der Teilungsgleichung
zerfallen also nach dem größten gemeinschaftlichen Teiler von
$\mu, \mu', n$ in Systeme, die durch die Substitutionen der Gruppe $\mathfrak{A}$
immer nur ineinander übergehen, d.\,h. die Gruppe $\mathfrak{G}$ ist \emph{intransitiv},
und die Systeme der \emph{Intransitivität} sind die
Systeme $x_{\mu,\mu'}$, in denen $\mu, \mu', n$ einen und denselben größten
gemeinschaftlichen Teiler haben. Die Teilungsgleichung ist also
reduzibel (außer wenn $n$ eine Primzahl ist) und die Wurzeln
eines dieser Systeme der Imprimitivität\Sic{3x581}
genügen einer rationalen
Gleichung (Bd.~I, \Go{\Here-s-1-150}{\S\,157}).

Nach dem vorhergehenden Paragraphen gibt es $\varphi(n)\psi(n)$
Zahlenpaare $\mu, \mu'$, deren größter gemeinschaftlicher Teiler mit $n$
gleich 1 ist, und die diesen Zahlenpaaren entsprechenden Wurzeln
$x_{\mu,\mu'}$ genügen daher einer rationalen Gleichung des Grades $\varphi(n)\psi(n)$.
Diese Gleichung nennen wir die \emph{eigentliche Teilungsgleichung}
für den Divisor $n$, weil nur dann, wenn $\mu, \mu', n$ ohne gemeinsamen
Teiler sind, $x_{\mu,\mu'}$ nicht zugleich Wurzel einer Teilungsgleichung
\NFolio{3}{217}für einen kleineren Divisor ist. Im Gegensatz hierzu
nennen wir die Gleichung, deren Wurzeln die \emph{sämtichen\Sic{3x582}} $x_{\mu,\mu'}$
sind, die \emph{allgemeine Teilungsgleichung} für den Divisor $n$.

Durch irgend eine Substitution der Gruppe $\mathfrak{A}$
\[S = \begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix}\]
geht $(1,0)$, $(0,1)$ in $(\partial, -c)$, $(-b, a)$ über, und wenn also $S$ nicht
die identische Substitution ist, so wird gewiß wenigstens eine der
beiden Wurzeln $x_{1,0}$, $x_{0,1}$ durch $S$ verändert. Daraus ergibt sich,
\emph{daß die Galoissche Gruppe der eigentlichen Teilungsgleichung
genau dieselbe ist, wie die der allgemeinen,}
nur angewandt auf den Fall, daß $\mu, \mu', n$ keinen gemeinsamen
Teiler haben, nämlich, je nachdem die $n$ten Einheitswurzeln
adjungiert sind oder nicht, $\mathfrak{B}$ oder $\mathfrak{A}$.

\emph{Daraus folgt noch, daß die eigentliche Teilungsgleichung
irreduzibel ist, selbst nach Adjunktion beliebiger Konstanten}.

Denn sind $\gamma, \delta$ irgend zwei Zahlen ohne gemeinsamen Teiler
mit $n$, so kann man $\alpha, \beta$ der Kongruenz
\[\alpha\delta - \beta\gamma \equiv 1 \pmod{n}\]
gemäß bestimmen und die in $\mathfrak{B}$ enthaltene Substitution
\[T = \begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}\]
auf jede rationale Gleichung zwischen den Wurzeln $x_{\mu,\mu'}$ anwenden.
Wenn also $x_{1,0}$ einer rationalen Gleichung (mit beliebigen konstanten
Koeffizienten)
\[\Phi(x_{1,0}) = 0\]
genügt, so genügt derselben Gleichung jede andere Wurzel $x_{\delta,-\gamma}$
der eigentlichen Teilungsgleichung, woraus die Irreduzibilität der
letzteren folgt.

\WSec{3}{65}{Zurückführung der Teilungsgleichung auf Transformationsgleichungen.}{Zurückführung der Teilungsgleichung auf Transformationsgleichungen.}
Die Wurzeln der eigentlichen Teilungsgleichung lassen sich
in folgender Weise in \emph{Reihen} anordnen. Man wähle nach Belieben
eine der Wurzeln:
\[x_{\mu_1,\mu'_1} = \sn\left(\frac{4\mu_1 K + 4\mu'_1 iK'}{n}\right) = \sn \Omega_1.\]

\NFolio{3}{218}Unter den Wurzeln der Teilungsgleichung kommen auch die
$\varphi(n)$ Größen
\Weq{}{$R_1$}{\sn h\,\Omega_1}
vor, die, wenn $h$ ein vollständiges System inkongruenter zu
$n$ teilerfremder Zahlen durchläuft, alle voneinander verschieden
sind. Das System $(R_1)$ wollen wir die \emph{erste Reihe der Wurzeln}
nennen.

Ist nun $\sn \Omega_2$ eine in $(R_1)$ nicht enthaltene Wurzel, so bilden
die $\varphi(n)$ Größen
\Weq{}{$R_2$}{\sn h\,\Omega_2,}
die sowohl untereinander als von den Wurzeln $(R_1)$ verschieden
sind, eine zweite Reihe; und auf diese Weise kann man fortfahren,
bis sämtliche $\varphi(n)\psi(n)$ Wurzeln der eigentlichen Teilungsgleichung
in $\psi(n)$ Reihen von je $\varphi(n)$ Gliedern verteilt sind.

Nach dem Multiplikationstheorem läßt sich durch eine Wurzel
jede andere Wurzel derselben Reihe \emph{rational} ausdrücken in der
Form:
\Weq{e-3-65-1}{1}{\sn h\,\Omega = f_h(\sn \Omega),}
worin $f_h$ eine nur von dem Multiplikator $h$, nicht von der Wahl
von $\Omega$ abhängige rationale Funktion ist.

Wenn die beiden Wurzeln $x_{\mu,\mu'}$, $x_{\nu,\nu'}$ in dieselbe Reihe gehören, so muß sich die Zahl $h$ so bestimmen lassen, daß
\Weq{e-3-65-2}{2}{h\mu \equiv \nu, \quad h\mu' \equiv \nu' \pmod{n},}
und umgekehrt, wenn dies der Fall ist, so gehören die beiden
Wurzeln in dieselbe Reihe. Aus \Go{\Here-e-3-65-2}{(2)} aber folgt die Kongruenz
\Weq{e-3-65-3}{3}{\mu\nu' - \nu\mu' \equiv 0 \pmod{n},}
und aus dieser lassen sich auch umgekehrt die Kongruenzen \Go{\Here-e-3-65-2}{(2)}
wieder herleiten.

Denn da $\mu, \mu', n$ relativ prim sind, so kann man die Zahlen
$\alpha, \beta$ so bestimmen, daß
\[\alpha\mu - \beta\mu' \equiv 1 \pmod{n}\]
wird, und daraus folgt mittels \Go{\Here-e-3-65-3}{(3)}:
\[\nu \equiv (\alpha\nu - \beta\nu')\mu, \quad \nu' \equiv (\alpha\nu - \beta\nu')\mu' \pmod{n},\]
also, wenn $\alpha\nu - \beta\nu' = h$ gesetzt wird, die Kongruenzen \Go{\Here-e-3-65-2}{(2)}.

\emph{Die Kongruenz \Go{\Here-e-3-65-3}{(3)} ist also die notwendige und hinreichende
Bedingung dafür, daß die beiden Wurzeln der
eigentlichen Teilungsgleichung $x_{\mu,\mu'}$, $x_{\nu,\nu'}$ derselben Reihe
angehören.}

\NFolio{3}{219}Hieraus folgt, daß die Einteilung in Reihen gänzlich unabhängig
ist von der Willkürlichkeit in der Annahme über die
Wurzeln $\sn \Omega_1, \sn \Omega_2 \ldots$

Es folgt aber noch weiter daraus, \emph{daß durch die
Substitutionen der Gruppe $\mathfrak{A}$ die Reihen nicht auseinandergerissen,
sondern nur untereinander vertauscht werden}.
Die Gruppe der Teilungsgleichung ist also imprimitiv, und die
einzelnen Reihen sind die Systeme der Imprimitivität (Bd.~I, \Go{\Here-s-1-151}{\S\,158}).

Denn wendet man auf $(\mu,\mu')$ und $(\nu,\nu')$ gleichzeitig die
Substitution
\[\begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix}\]
an, so bleibt die Kongruenz \Go{\Here-e-3-65-3}{(3)} erhalten.

Sucht man unter den Substitutionen der Gruppe $\mathfrak{A}$ die Substitutionen
aus, welche die Wurzeln einer Reihe nur untereinander
vertauschen, so erhält man eine Gruppe, und zwar einen Teiler
von $\mathfrak{A}$. Zu jeder Reihe gehört also ein solcher Teiler von $\mathfrak{A}$.
Bezeichnen wir mit $R_{\mu,\mu'}$ die Reihe, in der die Wurzel $x_{\mu,\mu'}$ vorkommt,
und mit $\mathfrak{A}_{\mu,\mu'}$ den zu dieser Reihe gehörigen Divisor von $\mathfrak{A}$,
so sind nach \Go{\Here-e-3-65-3}{(3)} [vgl. \Go{\Here-e-3-63-3}{\S\,63, (3)}] die Substitutionen
\[\begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix}\]
von $\mathfrak{A}_{\mu,\mu'}$ durch die Kongruenz
\Weq{e-3-65-4}{4}{(\partial\mu - b\mu')\mu' + (c\mu - a\mu')\mu \equiv 0 \pmod{n}}
charakterisiert.

Ebenso erhält man eine Gruppe $\mathfrak{B}_{\mu,\mu'}$, wenn man die Substitutionen
in $\mathfrak{B}$ aufsucht, die die Wurzeln der Reihe $R_{\mu,\mu'}$ nur
unter sich vertauschen, deren Substitutionen:
\[\begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}\]
durch die beiden Kongruenzen:
\Weq{e-3-65-5}{5}{\begin{aligned}
(\delta\mu - \beta\mu')\mu' + (\gamma\mu - \alpha\mu')\mu &\equiv 0\\
\alpha\delta - \beta\gamma &\equiv 1
\end{aligned} \pmod{n}}
charakterisiert sind.

Beispielsweise bestehen die Gruppen $\mathfrak{A}_{1,0}$, $\mathfrak{B}_{1,0}$ aus den Substitutionen
\[\begin{pmatrix} a, & b\\ 0, & \partial \end{pmatrix}, \quad
\begin{pmatrix} \alpha, & \beta\\ 0, & \delta \end{pmatrix}, \quad \alpha\delta \equiv 1 \pmod{n}.\]

\NFolio{3}{220}Die Gruppen $\mathfrak{A}_{\mu,\mu'}$ sind \emph{konjugierte Divisoren} von $\mathfrak{A}$
(Bd.~II, \Go{\Here-s-2-3}{\S\,3}), denn wenn $x_{1,0}$ durch $S$ in $x_{\mu,\mu'}$, also $R_{1,0}$ in $R_{\mu,\mu'}$
übergeht, so werden durch die Gruppe
\[S^{-1}\mathfrak{A}_{1,0}S\]
die Wurzeln von $R_{\mu,\mu'}$ nur unter sich vertauscht, und es ist also
\Weq{}{6}{S^{-1}\mathfrak{A}_{1,0}S = \mathfrak{A}_{\mu,\mu'}.}

Ebenso ist, wenn $T$ eine Substitution in $\mathfrak{B}$ ist, durch die
$x_{1,0}$ in $x_{\mu,\mu'}$ übergeht:
\Weq{}{7}{T^{-1}\mathfrak{B}_{1,0}T = \mathfrak{B}_{\mu,\mu'}.}

Der größte gemeinschaftliche Teiler $\mathfrak{A}_0$ aller Gruppen $\mathfrak{A}_{\mu,\mu'}$
wird nach \Go{\Here-e-3-65-4}{(4)} bestimmt durch
\[b \equiv 0, \quad c \equiv 0, \quad a \equiv \partial \pmod{n}\]
und besteht also aus den Substitutionen:
\[\begin{pmatrix} a, & 0 \\ 0, & a \end{pmatrix},\]
worin $a$ eine beliebige, zu $n$ teilerfremde Zahl ist. $\mathfrak{A}_0$ ist identisch
mit dem größten gemeinschaftlichen Teiler dreier der Gruppen $\mathfrak{A}_{\mu,\mu'}$,
die verschiedenen Reihen angehören. Denn $\mathfrak{A}_0$ ist dann
der größte gemeinschaftliche Teiler von $\mathfrak{A}_{\mu,\mu'}$, $\mathfrak{A}_{\nu,\nu'}$, $\mathfrak{A}_{\varrho,\varrho'}$, wenn
die drei Kongruenzen
\[\begin{aligned}
c\mu^2 - (\partial - a)\mu\mu' - b\mu'^2 &\equiv 0 \\
c\nu^2 - (\partial - a)\nu\nu' - b\nu'^2 &\equiv 0 \pmod{n} \\
c\varrho^2 - (\partial - a)\varrho\varrho' - b\varrho'^2 &\equiv 0
\end{aligned}
\Sic{3x583}\]
\emph{nur} unter der Voraussetzung
\[\partial \equiv a, \quad b \equiv 0, \quad c \equiv 0 \pmod{n}\]
erfüllt sind. Dies findet statt, wenn die Determinante
\[\begin{vmatrix} \mu^2, & \mu\mu', & \mu'^2 \\ \nu^2, & \nu\nu', & \nu'^2 \\ \varrho^2, & \varrho\varrho', & \varrho'^2 \end{vmatrix}
= -(\nu\varrho' - \varrho\nu')(\varrho\mu' - \mu\varrho')(\mu\nu' - \nu\mu')\]
relativ prim zu $n$ ist.

Ebenso ist nach \Go{\Here-e-3-65-5}{(5)} der größte gemeinschaftliche Teiler $\mathfrak{B}_0$
aller $\mathfrak{B}_{\mu,\mu'}$ der Inbegriff der Substitutionen:
\Weq{}{8}{\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha \end{pmatrix}}
mit der Bedingung:
\Weq{e-3-65-9}{9}{\alpha^2 \equiv 1 \pmod{n}.}

\NFolio{3}{221}Die Kongruenz \Go{\Here-e-3-65-9}{(9)} besitzt, wenn $k$ die Anzahl der in $n$ aufgehenden, voneinander
verschiedenen Primzahlen ist, $2^k$ inkongruente Lösungen, und dies ist also der Grad
der Gruppe $\mathfrak{B}_0$\footnote{Vgl. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4.\ Aufl., \S\,37.}.

Eine rationale Funktion $\xi$ der Wurzeln \emph{einer Reihe}, etwa der Reihe $R_{1,0}$,
läßt sich nach \Go{\Here-e-3-65-1}{(1)} rational durch \emph{eine} dieser Wurzeln darstellen. Wenn diese Funktion
die Eigenschaft hat, ungeändert zu bleiben, falls diese eine Wurzel durch eine andere
derselben Reihe ersetzt wird, wenn also beispielsweise $\xi$ eine \emph{symmetrische Funktion
der Wurzeln einer Reihe} ist, dann erhält $\xi$ durch Anwendung der Substitutionen von
$\mathfrak{A}$ (oder auch von $\mathfrak{B}$) nur
\Weq{}{10}{\nu = \psi(n)}
verschiedene Werte
\Weq{e-3-65-11}{11}{\xi_1, \xi_2, \ldots, \xi_\nu,}
\emph{und wenn diese Werte alle voneinander verschieden sind, so gehört $\xi$ zu der Gruppe
$\mathfrak{A}_{1,0}$ und alle anderen symmetrischen Funktionen der Wurzeln von $R_{1,0}$
sind rational durch $\xi$ darstellbar} (Bd.~I, \Go{\Here-s-1-155}{\S\,162}).

Die $\nu$ Größen \Go{\Here-e-3-65-11}{(11)} sind die Wurzeln einer irreduzibeln rationalen Gleichung $\nu$ten
Grades, die wir eine \emph{Transformationsgleichung} nennen.

Die Transformationsgleichung hat, wenn in $\xi$ nur rationale Zahlkoeffizienten
vorkommen, selbst rationale Zahlkoeffizienten. \emph{Sie bleibt aber irreduzibel, wenn auch
$n$te Einheitswurzeln oder überhaupt irgend welche Konstanten adjungiert werden}, wie
sich daraus ergibt, daß durch Substitutionen der Gruppe $\mathfrak{B}$ jede Wurzel der
Teilungsgleichung in jede andere, also auch jede Reihe in jede andere Reihe übergeführt
werden kann.

Durch die Adjunktion einer Wurzel $\xi$ der Transformationsgleichung, etwa der zur
Gruppe $\mathfrak{A}_{1,0}$ gehörigen, reduziert sich die Gruppe der Teilungsgleichung
auf $\mathfrak{A}_{1,0}$, die letztere Gruppe ist aber nicht mehr transitiv, sondern
vertauscht die $\varphi(n)$ Wurzeln $x_{h,0}$, worin $h$ ein vollständiges System
inkongruenter, zu $n$ teilerfremder Zahlen durchläuft, untereinander. Die
Teilungsgleichung wird also reduzibel und hat einen Faktor $\varphi(n)$ten Grades,
\NFolio{3}{222}dessen Wurzeln die $x_{h,0}$ sind. Der Einfluß einer Substitution der Gruppe
$\mathfrak{A}_{1,0}$
\[\begin{pmatrix} a, & b \\ 0, & \partial \end{pmatrix}\]
auf $x_{h,0}$ besteht darin, daß $x_{h,0}$ in $x_{\partial h,0}$ übergeht, und die
Gruppe dieser Gleichung $\varphi(n)$ten Grades besteht daher aus den Vertauschungen
\[(x_{h,0},\ x_{\partial h,0}),\]
worin $\partial$ jede beliebige zu $n$ teilerfremde Zahl sein kann. Diese Gruppe ist
eine Abelsche und daher sind \emph{die Wurzeln $x_{h,0}$ nach Adjunktion von $\xi$
algebraisch durch Radikale zu bestimmen}.

Wenn wir aber nicht nur eine, sondern sämtliche Wurzeln $\xi$ der
Transformationsgleichung adjungieren, oder, was auf dasselbe hinauskommt, die drei zu
$R_{1,0}$, $R_{0,1}$, $R_{1,1}$ gehörigen, so reduziert sich die Gruppe der
Teilungsgleichung auf $\mathfrak{A}_0$, und wenn wir noch $n$te Einheitswurzeln
adjungieren, auf $\mathfrak{B}_0$. Die Gruppe $\mathfrak{B}_0$ ist eine Abelsche vom
Grade $2^k$, die nur solche Elemente enthält, deren Grad $= 2$ ist. Infolgedessen ist die
\emph{Teilungsgleichung durch Quadratwurzeln lösbar.}

Um die Form dieser Lösung zu finden, setze man
\[n = p^\pi p'^{\pi'} \ldots,\]
worin $p, p', \ldots$ voneinander verschiedene Primzahlen, $\pi, \pi', \ldots$
positive Exponenten sind. Man bestimme die Zahlen $c, c', \ldots$ aus den Kongruenzen
\[\begin{aligned}
c &\equiv -1 \pmod{p^\pi}, & c' &\equiv -1 \pmod{p'^{\pi'}} \ldots \\
c &\equiv +1 \pmod{np^{-\pi}}, & c' &\equiv +1 \pmod{np'^{-\pi'}} \ldots
\end{aligned}\]
dann erhält man jede Lösung $\alpha$ der Kongruenz
\[\alpha^2 \equiv 1 \pmod{n},\]
und jede nur einmal, in der Form
\Weq{e-3-65-12}{12}{\alpha \equiv c^\varepsilon c'^{\varepsilon'} \ldots \pmod{n},}
wenn $\varepsilon, \varepsilon', \ldots$ die Werte 0, 1 annehmen.

Ist nun $\Omega$ irgend einer der Werte
\[\frac{4\mu K + 4\mu' i K'}{n},\]
\NFolio{3}{223}also $\sn \Omega$ irgend eine Wurzel der eigentlichen Teilungsgleichung, so
hat die auf alle $\alpha$ auszudehnende Summe
\Weq{e-3-65-13}{13}{\sum(\pm 1)^\varepsilon(\pm 1)^{\varepsilon'}\ldots\, \sn \alpha\Omega = \psi(\Omega),}
worin die $k$ Vorzeichen von $\pm 1$ beliebig gewählt werden können, die Eigenschaft,
daß für jedes nach \Go{\Here-e-3-65-12}{(12)} bestimmte $\alpha$
\Weq{e-3-65-14}{14}{\psi(\alpha\Omega) = (\pm 1)^\varepsilon(\pm 1)^{\varepsilon'}\ldots \psi(\Omega)}
ist, und das Quadrat von $\psi(\Omega)$ bleibt durch die Substitutionen der Gruppe
$\mathfrak{B}_0$ ungeändert, ist also durch $n$te Einheitswurzeln und die Wurzeln
einer Transformationsgleichung rational ausdrückbar. $\psi(\Omega)$ ist also die
Quadratwurzel $\sqrt{A}$ aus einem solchen Ausdruck $A$. Die Anzahl der Ausdrücke \Go{\Here-e-3-65-13}{(13)}
beträgt aber $2^k$, und es ergibt sich durch Addition aller so gebildeter Gleichungen
\Weq{}{15}{2^k\,\sn \Omega = \sum\sqrt{A}.}

Es ist noch zu bemerken, daß von den Größen $\psi$, also auch von den $A$, die Hälfte
verschwindet. Denn es ist
\[-1 \equiv cc' \ldots \pmod{n},\]
und wenn man also in \Go{\Here-e-3-65-14}{(14)} $\alpha \equiv -1$ setzt, so folgt:
\[\psi(-\Omega) = (\pm 1)(\pm 1)\ldots\psi(\Omega);\]
andererseits ist aber
\[\psi(-\Omega) = -\psi(\Omega),\]
und folglich verschwindet $\psi(\Omega)$ immer dann, wenn unter den in \Go{\Here-e-3-65-14}{(14)}
vorkommenden $k$ Größen $\pm 1$ eine gerade Anzahl von negativen Einheiten enthalten
ist.

Die Wurzeln $x_{\mu,\mu'}$ können also linear durch $2^{k-1}$ Quadratwurzeln
ausgedrückt werden.

\emph{Wenn $n$ eine Primzahl oder eine Potenz einer Primzahl ist, so sind die Quadrate der
Wurzeln der Teilungsgleichung rational durch die Wurzeln der Transformationsgleichung
ausdrückbar}\footnote{Vgl. über diesen Satz Kronecker, Monatsbericht der Berliner
Akademie, 19.\ Juli 1875. Kronecker macht dort auf ein Versehen aufmerksam, das sich
in einer diesen Gegenstand betreffenden Abhandlung von Jacobi (Crelle, Bd.~47 und
Bd.~50) findet.}.

Ist $n$ eine zusammengesetzte Zahl, so läßt sich die Einteilung der Wurzeln
$x_{\mu,\mu'}$ in Reihen noch weiter treiben. Ist $p$ eine in
\NFolio{3}{224}$n$ aufgehende Primzahl, so nehme man zwei Wurzeln $x_{\mu,\mu'}$, $x_{\nu,\nu'}$
in dieselbe oder in verschiedene Reihen auf, je nachdem
\[\mu\nu' - \nu\mu' \equiv 0 \pmod{p}\]
oder nicht; gehören hiernach $x_{\nu,\nu'}$ und $x_{\nu_1,\nu_1'}$ in eine Reihe mit
$x_{\mu,\mu'}$, so gehören sie auch untereinander in dieselbe Reihe. Die
Anzahl der so gebildeten Reihen ist, wie leicht nachzuweisen,
$p + 1$ und man erhält auf diese Weise als erste Resolvente der
Teilungsgleichung eine zum Divisor $p$ gehörige Transformationsgleichung.
Wir werden später auf anderem Wege zeigen, wie die
Transformationsgleichungen für zusammengesetzte Divisoren auf
solche für Primzahldivisoren zurückgeführt werden können.

\UnitStart{c-3-7}{3}{Abschnitt 7. Theorie der Transformationsgleichungen.}{Band III, Abschnitt 7}
\NextFolio{3}{225}\ChapterHead{Siebenter Abschnitt.}{Theorie der Transformationsgleichungen.}
\WSec{3}{66}{Bildung von Transformationsgleichungen.}{Bildung von Transformationsgleichungen.}
Nachdem nun die Teilungsgleichungen auf Transformationsgleichungen zurückgeführt sind, gehen wir an ein genaueres Studium dieser letzteren Gleichungen.

Wir nehmen $n$ ungerade an, verstehen unter $p$ die in $n$ aufgehenden Primzahlen, setzen
\Weq{}{1}{\nu = \psi(n) = n\,\prod\left(1+\frac{1}{p}\right),}
und bezeichnen die $\nu$ Reihen der Wurzeln der Teilungsgleichung mit $R_1, R_2, \ldots, R_\nu$.

Aus jeder dieser Reihen nehmen wir für
\Weq{}{2}{\Omega_{\mu,\mu'} = \frac{4\mu K + 4\mu' i K'}{n}}
einen Repräsentanten $\Omega_1,\Br  \Omega_2,\Br  \ldots,\Br  \Omega_\nu$ und erhalten die $\varphi(n)$ Wurzeln einer Reihe, wenn wir in
\[\sn m\,\Omega\]
$m$ ein vollständiges System inkongruenter zu $n$ teilerfremder Zahlen durchlaufen lassen.

Die einfachsten Ausdrücke, die als Wurzeln von Transformationsgleichungen eingeführt werden können, sind die Produkte
\Weq{e-3-66-3}{3}{\prod\limits_{1,\,n-1}^{n} \Phi(\sn h\,\Omega),\Sic{3x584}}
wenn $\Phi$ eine beliebige rationale Funktion ist, und $h$ die Reihe der Zahlen $1, 2, \ldots, n-1$ durchläuft.

Jede solche Funktion ist rational ausdrückbar durch $\sn \Omega$ und bleibt offenbar ungeändert, wenn $\Omega$ durch irgend ein $m\,\Omega$
\NFolio{3}{226}ersetzt wird; man hat also nur noch dafür zu sorgen, daß die $\nu$ Werte von \Go{\Here-e-3-66-3}{(3)}, die den $\nu$ Reihen entsprechen, voneinander verschieden sind, \emph{um \Go{\Here-e-3-66-3}{(3)} zur Wurzel einer (irreduzibeln) Transformationsgleichung zu machen}\footnote{Ausdrücke wie \Go{\Here-e-3-66-3}{(3)} sind auch dann noch Wurzeln von Transformationsgleichungen, wenn $h$ nur zu $n$ teilerfremde Werte annimmt. Solche Transformationsgleichung\Sic{3x585}
hat man bisher noch wenig benutzt. Wir werden weiterhin ein Beispiel kennen lernen.}.

Wir nehmen an, die Funktion $\Phi(x)$ sei entweder eine \emph{gerade} oder eine \emph{ungerade} Funktion von $x$, und machen danach folgende Unterscheidung.

Ist $\Phi(x)$ eine gerade Funktion, so sind unter den Faktoren des Produktes \Go{\Here-e-3-66-3}{(3)} je zwei, nämlich
\Weq{e-3-66-4}{4}{\Phi(\sn h\,\Omega), \quad \Phi[\sn (n-h)\,\Omega]}
einander gleich. Setzen wir also
\Weq{e-3-66-5}{5}{\Pi(\Omega) = \prod\limits_{1,\,\frac{n-1}{2}}^{h} \Phi(\sn h\,\Omega),}
so ist, wenn $m$ eine beliebige zu $n$ teilerfremde Zahl ist,
\Weq{e-3-66-6}{6}{\Pi(m\,\Omega) = \Pi(\Omega)}
[weil unter den $\frac{1}{2}(n-1)$ Zahlen $h\,m$ nicht zwei eine durch $n$ teilbare Summe oder Differenz haben, also, vom Vorzeichen abgesehen, die $\sn h\,\Omega$ dieselben sind, wie die $\sn h\,m\,\Omega$]. Es ist also $\Pi(\Omega)$ die Wurzel einer Transformationsgleichung. Diese Klasse von Transformationsgleichungen nennen wir \emph{Modulargleichungen}.

Ist $\Phi(x)$ eine ungerade Funktion, so sind die beiden Größen \Go{\Here-e-3-66-4}{(4)} entgegengesetzt und \Go{\Here-e-3-66-6}{(6)} ist nicht mehr allgemein richtig, sondern es ist
\Weq{e-3-66-7}{7}{\Pi(m\,\Omega) = \pm\,\Pi(\Omega).}

Daher ist, wenigstens im allgemeinen, nicht mehr $\Pi(\Omega)$, sondern erst $\Pi(\Omega)^2$ Wurzel einer Transformationsgleichung. Diese Art von Transformationsgleichungen nennen wir \emph{Multiplikatorgleichungen}. Um die Fälle kennen zu lernen, in denen $\Pi(\Omega)$ selbst Wurzel einer Transformation ist\Sic{3x586}, muß das Vorzeichen in \Go{\Here-e-3-66-7}{(7)} bestimmt werden.

Dies gelingt auf Grund eines Satzes der Zahlentheorie, der im Bd.~I, \Go{\Here-s-1-138}{\S\,145} abgeleitet ist.

Der Satz lautet:

\NFolio{3}{227}Sind $m, n$ irgend zwei teilerfremde Zahlen, letztere ungerade, bedeutet ferner $\mu$ die Anzahl derjenigen unter den Zahlen
\[m,\ 2m,\ 3m \cdots \frac{n-1}{2}\,m,\]
deren absolut kleinste Reste $ \pmod{n}$ negativ sind, so ist
\Weq{}{8}{(-1)^\mu = \left(\frac{m}{n}\right),}
worin $\left(\dfrac{m}{n}\right)$ das Legendre-Jacobische Symbol aus der Theorie der quadratischen Reste ist\footnote{Vgl.\ über diesen Satz: Schering und Kronecker im Monatsbericht der Berliner Akademie vom 22.\,Juni 1876. Schering, Acta mathematica I.}.

Dieser Satz führt nun unmittelbar zur Bestimmung des Vorzeichens in \Go{\Here-e-3-66-7}{(7)}. Denn wenn in \Go{\Here-e-3-66-5}{(5)} die Funktion $\Phi(x)$ ungerade ist, so ändern beim Übergang von $\Omega$ zu $m\,\Omega$ genau $\mu$ Faktoren in \Go{\Here-e-3-66-5}{(5)} ihr Vorzeichen und wir schließen
\Weq{}{9}{\Pi(m\,\Omega) = \left(\frac{m}{n}\right) \Pi(\Omega).}

Ist $n$ keine Quadratzahl, so kann man $m$ immer so annehmen, daß $\left(\dfrac{m}{n}\right) = -1$ ist. Ist nämlich $n = p^\lambda n'$, $\lambda$ ungerade, $n'$ nicht durch $p$ teilbar, $\beta$ ein quadratischer Nichtrest von $p$, so braucht man $m$ nur aus den Kongruenzen
\[m \equiv \beta \pmod{p^\lambda}, \quad m \equiv 1 \pmod{n'}\]
zu bestimmen, um eine solche Zahl $m$ zu finden. Und dann ist $\Pi(m\,\Omega) = -\Pi(\Omega)$ und nicht $\Pi(\Omega)$, sondern erst $\Pi(\Omega)^2$ Wurzel einer Transformationsgleichung. Ist aber $n$ eine Quadratzahl, so ist $\Pi(m\,\Omega) = \Pi(\Omega)$ für jedes $m$ und folglich $\Pi(\Omega)$ selbst Wurzel einer Transformationsgleichung. Es folgt also der Satz:

\emph{Bei ungerader Funktion $\Phi$ ist $\Pi(\Omega)^2$, und nur wenn $n$ eine Quadratzahl ist, $\Pi(\Omega)$ selbst, Wurzel einer Transformationsgleichung}\footnote{Diese Vereinfachung der Multiplikatorgleichung in dem Fall, wo $n$ ein Quadrat ist, hat Joubert entdeckt, aber auf einem von dem unserigen ganz verschiedenen Wege nachgewiesen. „Sur les équations, qui se rencontrent dans la théorie de la transformation des fonctions elliptiques.“ Paris 1876.}.

\NextFolio{3}{228}\WSec{3}{67}{Besondere Transformationsgleichungen.}{Besondere Transformationsgleichungen.}
Es sollen nun die Wurzeln der Transformationsgleichungen durch $\vartheta$-Funktionen dargestellt werden. Wir setzen zu diesem Zweck:
\Weq{}{1}{\begin{aligned}
\Omega &= \frac{4\mu K + 4\mu' i K'}{n}, \quad iK' = K\omega,\\
\varpi &= \frac{\mu+\mu'\omega}{n}, \quad \Omega = 4K\varpi
\end{aligned}}
und betrachten die Produkte
\[\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{01}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{10}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{11}(2h\varpi).\]

Es empfiehlt sich folgende Bezeichnung:
\Weq{e-3-67-2}{2}{\begin{aligned}
P_{00}\,\vartheta_{00}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}(2h\varpi),\\
P_{10}\,\vartheta_{10}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{10}(2h\varpi),\\
P_{01}\,\vartheta_{01}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{01}(2h\varpi).
\end{aligned}}

Es ist jetzt die Formel \Go{\Here-e-3-39-9}{\S\,39, (9)} anzuwenden, die man aber für den gegenwärtigen Zweck etwas anders darstellt.

Setzt man in \Go{\Here-e-3-39-8}{\S\,39, (8)} $v' = 2h/n$, $v = 2h(\alpha+\beta\omega)/n$ und nimmt abermals das Produkt über $h = 1, 2, \ldots (n-1)/2$, so folgt mit Anwendung von \Go{\Here-e-3-32-24}{\S\,32, (24)}:
\[\begin{aligned}
&2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right) \vartheta_{01}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right) \vartheta_{10}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right)\\
&= (-1)^{\frac{n^2-1}{8}} e^{-\frac{\pi i}{2}\frac{n^2-1}{n}\beta(\alpha+\beta\omega)} \vartheta_{00}^{\frac{n-1}{2}} \vartheta_{10}^{\frac{n-1}{2}} \vartheta_{01}^{\frac{n-1}{2}}\footnotemark{}.
\end{aligned}\]
\footnotetext{In \S\,34, (9) der ersten Auflage ist die betreffende Formel gleich in dieser Form angegeben, die sich auch, wenn auch etwas umständlicher, aus \Go{\Here-e-3-39-9}{\S\,39, (9)} ableiten läßt.}

Demnach erhält man durch Multiplikation der drei Gleichungen \Go{\Here-e-3-67-2}{(2)}:
\Weq{e-3-67-3}{3}{(-1)^{\frac{n^2-1}{8}} 2^{\frac{n-1}{2}} P_{00} P_{10} P_{01} = 1.}

\NFolio{3}{229}Außerdem setzen wir noch:
\Weq{e-3-67-4}{4}{P_{11}\,\eta(\omega)^{\frac{n-1}{2}} = e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}}\;\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{11}(2h\varpi).}

Diese Größen $P$ lassen sich durch die Wurzeln der Teilungsgleichung ausdrücken, wenn man unter Anwendung von \Go{\Here-e-3-67-3}{(3)} die Quotienten
\[\frac{P_{00}^2}{P_{01}P_{10}},\quad \frac{P_{10}^2}{P_{01}P_{00}},\quad \frac{P_{01}^2}{P_{10}P_{00}},\quad \frac{P_{11}^3}{P_{00}P_{01}P_{10}}\]
bildet und vermittelst der Formeln des \Go{\Here-s-3-42}{\S\,42} elliptische Funktionen einführt.

Man erhält so
\Weq{e-3-67-5}{5}{\begin{aligned}
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{00}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\dn^2h\Omega}{\cn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{10}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\cn^2h\Omega}{\dn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{01}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{\cn h\Omega\,\dn h\Omega},
\end{aligned}}
\Weq{}{6}{\Tight (-1)^{\frac{n^2-1}{8}}P_{11}^3 = (\varkappa\varkappa')^{\frac{n-1}{2}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn^3h\Omega}{\cn h\Omega\,\dn h\Omega}.}

Diese Ausdrücke zeigen nun, daß $P_{00}^3$, $P_{10}^3$, $P_{01}^3$ die \emph{Wurzeln von Transformationsgleichungen} (Modulargleichungen) sind. $P_{11}^6$ ist die Wurzel einer Multiplikatorgleichung, und wenn $n$ eine Quadratzahl ist, so ist auch $P_{11}^3$ die \emph{Wurzel einer Multiplikatorgleichung}.

Man kann in mannigfaltiger Weise die Funktionen $P$ miteinander kombinieren, um neue Transformationsgleichungen zu erhalten. Wir führen folgende an:
\Weq{e-3-67-7}{7}{\begin{aligned}
\frac{P_{10}}{P_{00}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\cn h\Omega}{\dn h\Omega},\\
\frac{P_{01}}{P_{00}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{\dn h\Omega},
\end{aligned}}
\Weq{e-3-67-8}{8}{\Folio{3}{230}\begin{aligned}
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{00}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,\dn h\Omega}{\cn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{10}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,\cn h\Omega}{\dn k\Omega},\\
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{01}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega}{\cn h\Omega\,\dn h\Omega}.
\end{aligned}\Sic{3x587}}

Ein wichtiges Resultat ergibt sich aber noch durch Anwendung des Multiplikationstheorems. Wenn man in der letzten Formel II des \Go{\Here-s-3-57}{\S\,57} $u = 2h\varpi$ setzt, so findet man
\Weq{}{9}{e^{4\pi i\omega h^2\mu'^2}\vartheta_{01}(2h\varpi)^{n^2} = \frac{\vartheta_{01}^{n^2}}{D(\sn^2h\Omega)},}
worin, wie wir uns erinnern, $D$ eine ganze rationale Funktion ist, deren Koeffizienten rational aus $\varkappa^2$ und ganzen Zahlen gebildet sind.

Nehmen wir das Produkt aus diesen Ausdrücken, für $h = 1, 2, \ldots, \frac{n-1}{2}$, so folgt aus der letzten Gleichung \Go{\Here-e-3-67-2}{(2)} (weil bekanntlich $\sum h^2 = \frac{n(n^2-1)}{24}$):
\Weq{e-3-67-10}{10}{P_{01}^{n^2} = \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{D(\sn^2h\Omega)}.}

Wir schließen hieraus, daß auch $P_{01}^{n^2}$ die Wurzel einer Transformationsgleichung ist. Dies ist nichts Neues, wenn $n$ durch 3 teilbar ist, wohl aber, wenn $n$ nicht durch 3, also $n^2 - 1$ durch 3 teilbar ist. Wir erhalten dann nämlich aus \Go{\Here-e-3-67-10}{(10)} mit Benutzung von \Go{\Here-e-3-67-5}{(5)}, \Go{\Here-e-3-67-7}{(7)}, \Go{\Here-e-3-67-8}{(8)}:
\Weq{}{11}{\begin{aligned}
P_{01} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2-1}{3}}(\dn h\Omega)^{\frac{n^2-1}{3}}}{D(\sn^2h\Omega)},\\
P_{00} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2-1}{3}}(\dn h\Omega)^{\frac{n^2+2}{3}}}{D(\sn^2h\Omega)},\\
P_{10} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2+2}{3}}(\dn h\Omega)^{\frac{n^2-1}{3}}}{D(\sn^2h\Omega)},
\end{aligned}}
\Weq{}{12}{\Folio{3}{231}(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n^2(n-1)}{3}}P_{11} = \sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,D(\sn^2h\Omega)^2}{(\cn h\Omega)^{\frac{2n^2+1}{3}}(\dn h\Omega)^{\frac{2n^2+1}{3}}}.}

Soll als Rationalitätsbereich der der rationalen Zahlen und rationalen Funktionen von $\varkappa^2$ aufrecht erhalten werden, so schreibt man die letzte Gleichung besser in der Form [vgl. \Go{\Here-e-3-54-4}{\S\,54, (4)}]:
\Weq{}{13}{\begin{aligned}
P_{11}\gamma_2(\omega)^{\frac{n-1}{2}} &= (-1)^{\frac{n^2-1}{8}}\,2^{-\frac{(n^2-4)(n-1)}{3}}(\varkappa\varkappa')^{-\frac{n-1}{2}}(1-\varkappa^2\varkappa'^2)^{\frac{n-1}{2}}\\
&\quad\times \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,D(\sn^2h\Omega)^2}{(\cn h\Omega)^{\frac{2n^2+1}{3}}(\dn h\Omega)^{\frac{2n^2+1}{3}}},
\end{aligned}}
und schließt daraus auf den folgenden Satz:

\emph{Wenn $n$ nicht durch 3 teilbar ist, so sind $P_{00}$, $P_{01}$, $P_{10}$, $P_{11}^2\gamma_2(\omega)^{n-1}$, und wenn $n$ ein Quadrat ist, auch $P_{11}\gamma_2(\omega)^{\frac{n-1}{2}}$ Wurzeln von Transformationsgleichungen.}

\WSec{3}{68}{Zweite Darstellung der Wurzeln der Transformationsgleichungen.}{Zweite Darstellung der Wurzeln der Transformationsgleichungen.}
Wenn wir zunächst eine der Reihen ins Auge fassen, nämlich die, zu der die Wurzel $x_{1,0}$ gehört, also $\mu = 1$, $\mu' = 0$ setzen, so können wir auf \Go{\Here-e-3-67-2}{(2)}, \Go{\Here-e-3-67-3}{(3) des vorigen Paragraphen}\Sic{3x588} die Formeln \Go{\Here-e-3-34-20}{(20)}, \Go{\Here-e-3-34-21}{(21)}, \Go{\Here-e-3-34-10}{(10), \S\,34} anwenden. Setzt man dort, wenn $\nu$ ungerade ist, $n - \nu$ an Stelle von $\nu$ und benutzt die Formel
\[\vartheta_{g_1g_2}\left(\frac{n-\nu}{n}\right) = (-1)^{g_1(g_2+1)}\vartheta_{g_1g_2}\left(\frac{\nu}{n}\right),\]
dann kommen in diesen Formeln nur die geraden $\nu$ vor, und wenn man also $\nu = 2h$ setzt, so kann man die dortigen Formeln \Go{\Here-e-3-34-20}{(20)}, \Go{\Here-e-3-34-21}{(21)} auch so schreiben:
\[\begin{aligned}
\sqrt{n}\,\eta(n\omega)\eta(\omega)^{\frac{n-3}{2}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{11}\!\left(\frac{2h}{n}\right),\\
f(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= f(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{00}\!\left(\frac{2h}{n}\right),\\
f_1(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= f_1(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{01}\!\left(\frac{2h}{n}\right),\\
f_2(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= \left(\frac{2}{n}\right)f_2(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{10}\!\left(\frac{2h}{n}\right),
\end{aligned}\]
\NFolio{3}{232}worin $\left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}$, und wenn wir also die dem Falle $\mu = 1$, $\mu' = 0$ entsprechenden Funktionen $P$ mit $P^0$ bezeichnen, so folgt aus \Go{\Here-e-3-67-2}{\S\,67, (2)} und \Go{\Here-e-3-67-4}{(4)} mit Rücksicht auf \Go{\Here-e-3-34-10}{\S\,34, (10)}:
\Weq{e-3-68-1}{1}{\begin{aligned}
P_{00}^0 &= \frac{f(n\omega)}{f(\omega)^n},\\
P_{01}^0 &= \frac{f_1(n\omega)}{f_1(\omega)^n},\\
P_{10}^0 &= \left(\frac{2}{n}\right)\frac{f_2(n\omega)}{f_2(\omega)^n},
\end{aligned}}
\Weq{e-3-68-2}{2}{\Tight P_{11}^0 = \sqrt{n}\,\frac{\eta(n\omega)}{\eta(\omega)}.}

Um durch solche Formeln die sämtlichen Wurzeln der Transformationsgleichungen darzustellen, bestimmen wir eine lineare Transformation folgendermaßen:
\Weq{e-3-68-3}{3}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{16},}
\Weq{e-3-68-4}{4}{\Tight \alpha \equiv \mu, \qquad \beta \equiv \mu' \pmod{n},}
und ersetzen $\omega$ in \Go{\Here-e-3-68-1}{(1)}, \Go{\Here-e-3-68-2}{(2)} durch
\Weq{}{5}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega};}
auf die linke Seite lassen sich dann die Formeln \Go{\Here-e-3-39-3}{(3)} bis \Go{\Here-e-3-39-6}{(6) \S\,39} und \Go{\Here-e-3-38-19}{(19), \S\,38} anwenden und ergeben:
\Weq{e-3-68-6}{6}{\begin{aligned}
P_{00} &= \frac{f(n\omega')}{f(\omega')^n},\\
P_{01} &= \frac{f_1(n\omega')}{f_1(\omega')^n},\\
P_{10} &= \left(\frac{2}{n}\right)\frac{f_2(n\omega')}{f_2(\omega')^n},\\
P_{11} &= \varepsilon^{1-n}\sqrt{n}\,\frac{\eta(n\omega')}{\eta(\omega')},
\end{aligned}}
worin $\varepsilon$ die in \Go{\Here-s-3-33}{\S\,33}, (15), (18)\Sic{3x589} genau definierte 24ste Einheitswurzel ist.

Nun lassen sich zwei Transformationen
\[\begin{pmatrix}\alpha'; & \beta'\\ \gamma', & \delta'\end{pmatrix}, \quad \begin{pmatrix}a, & 0\\ c, & \partial\end{pmatrix}, \quad a\partial = n,\]
\NFolio{3}{233}von denen die erste linear, die andere von der $n$ten Ordnung ist,
so bestimmen, daß
\Weq{e-3-68-7}{7}{\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.}

Denn schreiben wir die Relation \Go{\Here-e-3-68-7}{(7)} so:
\[\begin{pmatrix} \delta', & -\beta' \\ -\gamma', & \alpha' \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix} = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix},\]
so leitet man daraus einfach her:
\Weq{e-3-68-8}{8}{\begin{aligned}
\delta' &= a\delta, & \gamma' &= \partial\gamma - c\delta,\\
\partial\beta' &= \beta, & n\alpha' &= \partial\alpha - c\beta, & a\alpha' &= \alpha - c\beta'.
\end{aligned}}

Hierdurch ist zunächst $\partial$ bestimmt als der \emph{größte gemeinschaftliche
Teiler} von $\beta$ und $n$ oder [wegen \Go{\Here-e-3-68-4}{(4)}] von $\mu'$ und $n$. Denn wäre
$\partial$ nicht der größte gemeinschaftliche Teiler von $n=\partial a$ und
$\beta=\partial\beta'$, so müßten $a$ und $\beta'$ einen gemeinsamen Teiler
haben und folglich auch $\beta$ und $\alpha=\alpha a'+c\beta$\Sic{3x590}, was nicht sein
kann. Dadurch ist zugleich $a=n/\partial$ bestimmt, und $c$ muß der Kongruenz
\Weq{}{9}{\partial\alpha - c\beta \equiv 0 \pmod{n}}
genügen, wodurch jedoch $c$ nicht absolut, sondern nur nach dem Modul $a$
bestimmt ist. Man kann also $c$ z.\,B. noch an die Bedingung knüpfen, daß es
durch irgend eine Potenz von 2, oder wenn $a$ nicht durch 3 teilbar ist,
durch irgend eine Potenz von 3 teilbar sein soll, was wir später bisweilen
tun werden.

Die drei Zahlen $a$, $\partial$, $c$ können keinen gemeinsamen Teiler haben,
denn ein solcher wäre [nach \Go{\Here-e-3-68-8}{(8)}] auch Teiler von $\alpha$ und $\beta$, was
unmöglich ist. Bezeichnen wir also den größten gemeinsamen Teiler von $a$
und $\partial$ mit $e$, so muß $c$ \emph{relativ prim zu} $e$ sein.

Die Zahlen $a$, $\partial$, $c$, letztere modulo $a$, sind wegen \Go{\Here-e-3-68-4}{(4)} und \Go{\Here-e-3-68-8}{(8)}
durch die beiden Zahlen $\mu$, $\mu'$ völlig bestimmt und ändern sich nicht,
wenn $\mu$, $\mu'$ mit einem gemeinsamen, zu $n$ teilerfremden Faktor
multipliziert, d.\,h. durch ein anderes Paar derselben \emph{Reihe} ersetzt werden.
Zerlegt man $n$ irgendwie in zwei Faktoren $a$, $\partial$, so kann man für
$c$ noch
\[\frac{a}{e}\varphi(e)\]
nach dem Modul $a$ verschiedene zu $e$ teilerfremde Werte annehmen. Jede
dieser Annahmen führt zu einem Zahlenpaar $\mu$, $\mu'$ durch die
Kongruenzen
\Weq{e-3-68-10}{10}{\Folio{3}{234}\begin{aligned}
\mu &\equiv \alpha = a\alpha' + c\beta'\\
\mu' &\equiv \beta = \partial\beta'
\end{aligned} \pmod{n},}
worin $\beta'$ eine beliebige, zu $a$ teilerfremde Zahl bedeutet und
$\alpha'$ so bestimmt wird, daß $\alpha$, $\beta$ relativ prim werden, und
es ist auch leicht [nach \Go{\Here-e-3-65-3}{\S\,65, (3)}] einzusehen, daß, so lange $a$,
$\partial$, $c$ dieselben bleiben, die nach \Go{\Here-e-3-68-10}{(10)} bestimmten Zahlenpaare
$\mu$, $\mu'$ derselben Reihe angehören.

Wir nennen die Zahlen $a$, $c$, $\partial$ (wie in \Go{\Here-s-3-27}{\S\,27}) die
\emph{Transformationszahlen} und $n$ den \emph{Transformationsgrad}.

\emph{Das Zahlensystem $a$, $c$, $\partial$ ist also vollständig charakteristisch
für eine Reihe}, und die Anzahl der Reihen ist gleich der Anzahl dieser
Zahlensysteme, woraus für die Zahl $\psi(n)$, (\Go{\Here-s-3-63}{\S\,63}) folgt:
\Weq{e-3-68-11}{11}{\psi(n) = \sum \frac{a}{e}\varphi(e),}
wenn die Summe auf alle Divisoren $a$ von $n$ erstreckt wird.

Es ist von Interesse, diese Relation auch direkt zu beweisen, wobei die
Beschränkung auf ein ungerades $n$ wegfallen kann. Betrachten wir $\psi(n)$
jetzt als Zeichen für die Summe \Go{\Here-e-3-68-11}{(11)}, so ergibt sich, wenn $n'$, $n''$
relativ prim sind, zunächst
\[\psi(n')\psi(n'') = \psi(n'n''),\]
und es bleibt also nur übrig, die Summe $\psi(n)$ für den Fall zu
bestimmen, daß $n=p^\pi$ eine Primzahlpotenz ist. In diesem Falle ist nun
$e$ gleich dem kleineren der beiden Divisoren $a$, $\partial$, und wenn
$a=\partial$ ist, $e=a$. Wenn wir also das erste und letzte Glied der Summe
$\psi(n)$ absondern, so erhalten wir
\[\psi(p^\pi) = 1 + p^\pi + \sum\limits_{1<a\leqq\sqrt{n}}\varphi(a) + \sum\limits_{\sqrt{n}<a<n}\frac{a}{\partial}\varphi(\partial).\]

Es ist aber
\[\varphi(a) = a\frac{p-1}{p}, \qquad \varphi(\partial) = \partial\frac{p-1}{p},\]
also
\[\begin{aligned}
\psi(p^\pi) &= 1 + p^\pi + \frac{p-1}{p}\sum\limits_{1<a<n} a\\
&= 1 + p^\pi + (p-1)(1+p+p^2+\cdots p^{\pi-2}) = p^\pi\Bigl(1+\frac{1}{p}\Bigr),
\end{aligned}\]
\NFolio{3}{235}woraus sich für $\psi(n)$ der Ausdruck
\[\psi(n) = n\,\prod\Bigl(1+\frac{1}{p}\Bigr)\]
ergibt, wie in \Go{\Here-s-3-63}{\S\,63}\footnote{Vgl. Dedekind: Über die
elliptischen Modulfunktionen. Journal f. Mathematik, Bd.~83.}.

Nach \Go{\Here-e-3-68-7}{(7)} ist nun in den Formeln \Go{\Here-e-3-68-6}{(6)} für $n\omega'$ zu setzen:
\[\frac{\displaystyle \gamma' + \delta'\frac{c+\partial\omega}{a}}{\displaystyle \alpha' + \beta'\frac{c+\partial\omega}{a}},\]
und es lassen sich die linearen Transformationen der $f$-Funktionen
[\Go{\Here-e-3-40-4}{\S\,40, (4)}, \Go{\Here-e-3-40-8}{(8)}, \Go{\Here-e-3-40-11}{(11)}] anwenden. Wir nehmen dabei
\Weq{}{12}{c \equiv 0 \pmod{16},}
so daß nach \Go{\Here-e-3-68-3}{(3)} und \Go{\Here-e-3-68-8}{(8)}:
\[\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} \equiv \begin{pmatrix} a^3, & 0 \\ 0, & a \end{pmatrix} \pmod{16}.\]

Bezeichnen wir mit $\varrho$ die dritte Einheitswurzel
\Weq{}{13}{\varrho = e^{-\frac{2\pi i}{3}[\alpha'(\gamma'-\beta')-(\alpha'^2-1)\beta'\delta']}\, e^{\frac{2n\pi i}{3}[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta]},}
so erhalten wir
\Weq{}{14}{\begin{aligned}
P_{00} &= \varrho\,\frac{f\left(\dfrac{c+\partial\omega}{a}\right)}{f(\omega)^n},\\
P_{01} &= \varrho\left(\frac{2}{a}\right)\frac{f_1\!\left(\dfrac{c+\partial\omega}{a}\right)}{f_1(\omega)^n},\\
P_{10} &= \varrho\left(\frac{2}{\partial}\right)\frac{f_2\!\left(\dfrac{c+\partial\omega}{a}\right)}{f_2(\omega)^n}.
\end{aligned}}

Der Quotient
\Weq{}{15}{\frac{P_{10}}{P_{00}} = \left(\frac{2}{\partial}\right)\frac{f_2\left(\dfrac{c+\partial\omega}{a}\right)}{f\left(\dfrac{c+\partial\omega}{a}\right)}\left(\frac{f\omega}{f_2\omega}\right)^n}
gibt nach \Go{\Here-e-3-54-3}{\S\,54, (3)}, wenn man
\[u(\omega) = \sqrt[4]{k}\]
setzt, die Größen
\Weq{e-3-68-16}{16}{\Folio{3}{236}\left(\frac{2}{\partial}\right)\frac{u\left(\dfrac{c+\partial\omega}{a}\right)}{u(\omega)^n}}
als Wurzeln einer Modulargleichung, und dies ist die Jacobische
Modulargleichung\footnote{Ist $M$ der Jacobische Multiplikator, so ist
\[\frac{(kk')^{\frac{n-1}{3}}}{M} = 4^{\frac{n-1}{3}} P_{11}^2 P_{00}^4.\]}.

Ist $n$ nicht durch 3 teilbar, so nehmen wir
\Weq{}{17}{c \equiv 0 \pmod{3}}
an, wodurch $\varrho$ den Wert 1 erhält.

In gleicher Weise kann man die Transformation der $\eta$-Funktion
[\Go{\Here-e-3-38-15}{\S\,38, (15)}, \Go{\Here-e-3-38-18}{(18)}, \Go{\Here-e-3-38-19}{(19)}] auf die letzte der Gleichungen \Go{\Here-e-3-68-6}{(6)} anwenden und
erhält:
\Weq{e-3-68-18}{18}{P_{11} = \left(\frac{\beta}{\alpha}\right)\left(\frac{\beta'}{\alpha'}\right)\varrho\, i^{\frac{a-1}{2}}\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}}
(wobei es schon genügen würde, wenn $c$ durch 8 teilbar ist). Ist $n$ durch
3 nicht teilbar und $c$ durch 3 teilbar, so ist auch hierin $\varrho=1$ zu
setzen.

Die Bestimmung des Vorzeichens in \Go{\Here-e-3-68-18}{(18)} hat für uns nur in dem Falle
Interesse, wo $n$ ein Quadrat ist. Es ist aber [nach \Go{\Here-e-3-68-8}{(8)}]
\[\left(\frac{\beta}{\alpha}\right)\left(\frac{\beta'}{\alpha'}\right) = \left(\frac{\partial}{\alpha}\right)\left(\frac{\beta'}{\alpha\alpha'}\right) = \left(\frac{\partial}{\alpha}\right)\left(\frac{\beta'}{a}\right) = \left(\frac{\alpha}{\partial}\right)\left(\frac{\beta'}{a}\right)\]
[letzteres nach dem Reziprozitätsgesetz der quadratischen Reste, weil
$\alpha \equiv 1 \pmod{4}$]. Wenn nun $n$ ein Quadrat ist, so sind
auch $a\!:\!e$, $\partial\!:\!e$ Quadrate und es ergibt sich:
\[\left(\frac{\alpha}{\partial}\right)\left(\frac{\beta'}{a}\right) = \left(\frac{\alpha\beta'}{e}\right) = \left(\frac{c}{e}\right),\]
also wird in diesem Falle
\[P_{11} = \varrho\, i^{\frac{a-1}{2}}\left(\frac{c}{e}\right)\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}.\]

Die zur Charakterisierung einer Reihe aufgestellten Formeln \Go{\Here-e-3-68-10}{(10)} sind ein
spezieller Fall eines allgemeineren Systems, das man erhält, indem man auf
$\alpha'$, $\beta'$ in \Go{\Here-e-3-68-10}{(10)} eine lineare Transformation anwendet. Man
erhält dann folgendes:

\NFolio{3}{237}Sind $a$, $b$, $c$, $\partial$ vier der Bedingung:
\[a\partial - bc = n\]
genügende ganze Zahlen ohne gemeinsamen Teiler, so erhält man
die einer Reihe entsprechenden Zahlenpaare $\mu$, $\mu'$, wenn man in
\Weq{e-3-68-19}{19}{\begin{gathered}
\mu \equiv a\alpha' + c\beta' \\
\mu' \equiv b\alpha' + \partial\beta' \pmod{n}
\end{gathered}}
$\alpha'$, $\beta'$ alle und nur solche Werte durchlaufen läßt, bei denen
$\mu$, $\mu'$ ohne gemeinsamen Teiler mit $n$ sind.

Daß zwei den Kongruenzen \Go{\Here-e-3-68-19}{(19)} entsprechende Wertpaare $\mu$, $\mu'$
wirklich derselben Reihe angehören, ergibt sich unmittelbar
aus \Go{\Here-e-3-65-3}{\S\,65 (3)}, und ebenso ist selbstverständlich, daß \emph{alle} Zahlenpaare
einer Reihe in dieser Form enthalten sind, da man $\alpha'$, $\beta'$
durch $h\alpha'$, $h\beta'$ ersetzen kann, wenn $h$ relativ prim zu $n$ ist. Daß
man \emph{sämtliche Reihen} auf diesem Wege bekommt, zeigen
die Formeln \Go{\Here-e-3-68-10}{(10)}.

\WSec{3}{69}{\Example{76}Die Invariantengleichung.}{Die Invariantengleichung.}
Unter den Transformationsgleichungen verdient eine ein besonderes
Interesse, nämlich die, deren Wurzeln die $\psi(n)$ Größen
\Weq{e-3-69-1}{1}{j\left(\frac{c+\partial\omega}{a}\right)}
oder nach der Bestimmung \Go{\Here-e-3-68-19}{(19), \S\,68} die damit identischen
Größen
\Weq{}{2}{j\left(\frac{c+\partial\omega}{a+b\omega}\right)}
sind, wenn $j(\omega)$ die in \Go{\Here-s-3-46}{\S\,46} definierte Invariante ist.

Diese Gleichung heißt die \emph{Invariantengleichung.}

Die Funktion $j(\omega)$ läßt sich nach \Go{\Here-s-3-54}{\S\,54} rational durch $f(\omega)^{24}$
darstellen, nämlich
\Weq{e-3-69-3}{3}{j(\omega) = \frac{[f(\omega)^{24} - 16]^3}{f(\omega)^{24}},}
so daß also nach den Resultaten des vorigen Paragraphen die
Größen \Go{\Here-e-3-69-1}{(1)} die Wurzeln einer Gleichung sind, deren Koeffizienten
rationale Funktionen von $\varkappa^2$ sind.

Setzt man aber für $f(\omega)$ in \Go{\Here-e-3-69-3}{(3)} eine der früher gefundenen
Entwickelungen, z.\,B. \Go{\Here-e-3-24-11}{\S\,24, (11)}:
\[f(\omega) = q^{-\frac{1}{24}} \prod\limits_{1,\,}^{\nu} (1+q^{2\nu-1}),\]
\NFolio{3}{238}so erkennt man, daß $j(\omega)$ sich in eine nach Potenzen von $q^2$
fortschreitende Reihe entwickeln läßt, welche die Form hat
\Weq{e-3-69-4}{4}{j(\omega) = q^{-2} + a_1 + a_2 q^2 + a_3 q^4 + \cdots,}
worin die $a_1$, $a_2$, $a_3 \ldots$ \emph{ganze rationale Zahlen} sind, die sich
successive berechnen lassen (es ergibt sich z.\,B. $a_1 = 744$,
$a_2 = 196\,884$). Die Entwickelungen der Größen \Go{\Here-e-3-69-1}{(1)} beginnen
also mit
\Weq{}{5}{e^{-\frac{2\pi i c}{a}} e^{-\frac{2\pi i \partial}{a}\omega}}
\emph{und sind daher alle voneinander verschieden. Die
Invariantengleichung ist also nach \Go{\Here-s-3-65}{\S\,65} irreducibel.}

Es gibt aber einen zweiten Weg, um zu dieser wie überhaupt
zu den Transformationsgleichungen zu gelangen, den wir jetzt
zunächst bei der Invariantengleichung kennen lernen wollen.
Diese Ableitung stützt sich auf die Sätze des \Go{\Here-s-3-54}{\S\,54} über Modulfunktionen
und gilt auch für ein \emph{gerades} $n$. Hier ist es der
Satz 4, \Go{\Here-s-3-54}{\S\,54}, der zur Anwendung kommt:

I. \emph{Jede Modulfunktion, die durch die beiden Transformationen}
\Weq{e-3-69-6}{6}{\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},}
\Weq{e-3-69-7}{7}{\Tight \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}}
\emph{ungeändert bleibt, ist eine rationale Funktion von $j(\omega)$.}

Wir weisen zunächst nach, daß durch Anwendung der Substitutionen
\Go{\Here-e-3-69-6}{(6)}, \Go{\Here-e-3-69-7}{(7)} die $\nu$ Größen \Go{\Here-e-3-69-1}{(1)} untereinander vertauscht
werden. Wir haben die Zusammensetzung
\Weq{e-3-69-8}{8}{\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ \lambda, & 1 \end{pmatrix}\begin{pmatrix} a, & 0 \\ c_1, & \partial \end{pmatrix},}
wenn
\Weq{e-3-69-9}{9}{c_1 = c + \partial - \lambda a}
gesetzt wird, und es geht durch die Transformation \Go{\Here-e-3-69-6}{(6)}, da $j(\omega)$
durch jede lineare Transformation ungeändert bleibt,
\[j\left(\frac{c+\partial\omega}{a}\right) \text{ in } j\left(\frac{c_1+\partial\omega}{a}\right)\]
über.

Ferner bestimmen wir $a_2$, $\partial_2$, $c_2$, so daß
\Weq{e-3-69-10}{10}{\begin{gathered}
\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_2, & 0 \\ c_2, & \partial_2 \end{pmatrix}, \\
\alpha\delta - \beta\gamma = 1.
\end{gathered}}

\NFolio{3}{239}Dazu ist erforderlich
\Weq{e-3-69-11}{11}{\begin{gathered}
\alpha a_2 + \beta c_2 = 0 \\
\gamma a_2 + \delta c_2 = -\partial,
\end{gathered}}
\Weq{e-3-69-12}{12}{\Tight \begin{gathered}
\beta \partial_2 = a \\
\delta \partial_2 = c.
\end{gathered}}

Es ist also $\partial_2$ bestimmt als der größte gemeinschaftliche
Teiler von $a$ und $c$, und damit zugleich, wegen $a_2\partial_2 = n$, auch $a_2$.

Nach den beiden Gleichungen \Go{\Here-e-3-69-12}{(12)} kennt man jetzt $\beta$, $\delta$
als relative Primzahlen und kann $\alpha$, $\gamma$ aus der diophantischen
Gleichung
\[\alpha\delta - \beta\gamma = 1\]
bestimmen. Ist dies geschehen, so folgt aus den beiden
Gleichungen \Go{\Here-e-3-69-11}{(11)}
\Weq{e-3-69-13}{13}{\begin{gathered}
a_2 = \partial\beta, \\
c_2 = -\partial\alpha,
\end{gathered}}
wodurch auch $c_2$ bestimmt ist, und es zeigt sich zugleich, daß $\partial$
der größte gemeinschaftliche Teiler von $a_2$, $c_2$ ist. Ersetzt man
$\alpha$, $\gamma$ durch eine andere Lösung $\alpha + h\beta$, $\gamma + h\delta$, so ändert sich
nur $c_2$ um ein Vielfaches von $a_2$.

Durch die Transformation \Go{\Here-e-3-69-7}{(7)} geht also
\[j\left(\frac{c+\partial\omega}{a}\right) \text{ in } j\left(\frac{c_2+\partial_2\omega}{a_2}\right)\]
über.

Bilden wir nun eine \emph{symmetrische} Funktion der sämtlichen
Größen \Go{\Here-e-3-69-1}{(1)}, etwa für ein unbestimmtes $x$ das Produkt
\[\prod\left[x - j\left(\frac{c+\partial\omega}{a}\right)\right],\]
so ändert sich diese Funktion nicht durch die Transformationen
\Go{\Here-e-3-69-6}{(6)}, \Go{\Here-e-3-69-7}{(7)} und ist also nach dem oben erwähnten Satz eine \emph{rationale
Funktion} von $j(\omega)$. Außerdem ist sie eine ganze rationale
Funktion $\nu$ten Grades von $x$ mit dem Anfangsglied $x^{\nu}$, und
wir bezeichnen sie mit $F_n[x, j(\omega)]$. Die Gleichung
\Weq{e-3-69-14}{14}{F_n[x, j(\omega)] = 0}
hat die Größen $j\left(\dfrac{c+\partial\omega}{a}\right)$ zu Wurzeln und ist die \emph{Invariantengleichung},
deren wichtigste Eigenschaften wir nun ableiten wollen.

1. Die Invariantengleichung ist \emph{irreducibel}, wenn als Rationalitätsbereich der Inbegriff aller rationalen Funktionen von
\NFolio{3}{240}$j(\omega)$ mit beliebigen Zahlenkoeffizienten betrachtet wird. Denn
besteht irgend eine rationale Gleichung
\Weq{}{15}{\Phi[j(n\omega),\ j(\omega)] = 0,}
so darf darauf jede beliebige lineare Transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\]
angewandt werden, und nach \Go{\Here-e-3-29-5}{\S\,29, (5)} lassen sich, wenn
\[\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}\]
eine beliebige Transformation $n$ter Ordnung ist, die linearen
Transformationen
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
immer so bestimmen, daß
\Weq{}{16}{\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.}

Daraus folgt aber, daß die Gleichung \Go{\Here-e-3-69-9}{(9)}\Sic{3x591} durch \emph{jede} der
Größen
\[j\left(\frac{c+\partial\omega}{a+b\omega}\right)\]
und mithin auch durch jede der Größen \Go{\Here-e-3-69-1}{(1)} befriedigt ist, woraus
[wegen der Verschiedenheit der Größen \Go{\Here-e-3-69-1}{(1)}] die Irreducibilität
von \Go{\Here-e-3-69-14}{(14)} folgt.

2. Die Funktion
\Weq{e-3-69-17}{17}{F_n[x, j(\omega)] = \prod\left[x - j\left(\frac{c+\partial\omega}{a}\right)\right]}
hat für jeden endlichen Wert von $\omega$ mit positiv imaginärem Bestandteil, also auch für jeden \emph{endlichen Wert} von $j(\omega)$, einen endlichen Wert und ist sonach eine \emph{ganze} rationale Funktion von $j(\omega)$.

Suchen wir ferner nach \Go{\Here-e-3-69-3}{(3)} das Anfangsglied\Sic{3x592} der Entwickelung
der Funktion \Go{\Here-e-3-69-17}{(17)} nach Potenzen von $q$, so ergibt sich
\[(-1)^{\nu} e^{-2\pi i \Sigma \frac{c}{a}} e^{-2\pi i \omega \Sigma \frac{\partial}{e}\varphi(e)} = C q^{-2\nu},\]
wenn $C$ eine endliche Konstante ist. Es ist daher
\[j(\omega)^{-\nu} F_n[x, j(\omega)]\]
für ein unendliches $j(\omega)$ endlich, d.\,h. der Grad von $F_n[x, j(\omega)]$
in bezug auf $j(\omega)$ ist ebenfalls der $\nu$te.

\NFolio{3}{241}3. Es ist
\[F_n[j(n\omega), j(\omega)] = 0\]
und wenn wir $n\omega$ durch $\omega$ ersetzen:
\[F_n\Bigl[j(\omega), j\Bigl(\frac{\omega}{n}\Bigr)\Bigr] = 0.\]

Da nun $j\left(\dfrac{\omega}{n}\right)$ gleichfalls eine Wurzel der Invariantengleichung ist, so folgt, daß die beiden Gleichungen $\nu$ten Grades
\[F_n[x, j(\omega)] = 0, \quad F_n[j(\omega), x] = 0\]
eine Wurzel gemeinsam haben, und folglich, wegen der Irreducibilität der ersteren und der Gleichheit des Grades, alle. Es ist daher
\[F_n(x, y) = C F_n(y, x)\]
für unbestimmte Werte der Variablen $x$, $y$ und ein konstantes $C$.
Daher auch, durch Vertauschung von $x$ mit $y$:
\[F_n(y, x) = C F_n(x, y),\]
also $C^2 = 1$ oder
\[F_n(x, y) = \pm F_n(y, x).\]

Wenn wir nun $x = y$ setzen, so folgt:
\[F_n(y, y) = \pm F_n(y, y),\]
also, wenn das untere Zeichen gilt,
\[F_n(y, y) = 0.\]

Dies ist aber nur möglich, wenn $n = 1$ ist [wo $F_1(x, y) = x - y$ wird], da sonst $F_n(x, y)$ durch $x - y$ teilbar sein müßte, was der Irreducibilität widerspricht. Daher ist immer, sobald $n > 1$ ist:
\Weq{}{18}{F_n(x, y) = F_n(y, x).}

4. Es sei
\[n = n' n'', \quad \nu' = \psi(n'), \quad \nu'' = \psi(n''),\]
und $n'$, $n''$ \emph{ohne gemeinsamen Teiler}, und $x_1, x_2, \dots x_{\nu''}$ seien die Wurzeln der Gleichung
\Weq{e-3-69-19}{19}{F_{n''}[x, j(\omega)] = 0.}

Das Produkt
\Weq{}{20}{F_{n'}(x, x_1)\, F_{n'}(x, x_2) \dots F_{n'}(x, x_{\nu''}),}
dessen Grad in bezug auf $x$ gleich
\[\nu = \psi(n) = \psi(n') \psi(n'')\]
ist, hängt als symmetrische Funktion der Wurzeln von \Go{\Here-e-3-69-19}{(19)}, rational von $j(\omega)$ ab und verschwindet für
\[x = j\left(\frac{\omega}{n' n''}\right),\]
\NFolio{3}{242}d.\,h. für eine Wurzel der Gleichung $F_n[x, j(\omega)] = 0$. Wegen der Irreducibilität der letzteren Gleichung, der Gleichheit des Grades und des Koeffizienten von $x^{\nu}$ ist also
\Weq{}{21}{F_n[x, j(\omega)] = F_{n'}(x, x_1)\, F_{n'}(x, x_2) \dots F_{n'}(x, x_{\nu''}).}

5. Ist $n = p^{\pi}$ eine Primzahlpotenz, so ist der Grad der Funktion $F_n[x, j(\omega)]$ gleich $p^{\pi-1}(p+1)$, und die Gleichung
\Weq{e-3-69-22}{22}{F_{p^{\pi-1}}[x, j(\omega)] = 0}
ist vom Grade
\[\nu' = p^{\pi-2}(p+1).\]
Wir bezeichnen ihre Wurzeln mit $x_1, x_2, \dots x_{\nu'}$.

Das Produkt
\[P = F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{\nu'})\]
ist in bezug auf $x$ vom Grade $\nu'(p+1) = p^{\pi-2}(p+1)^2$; es hängt symmetrisch von den Wurzeln von \Go{\Here-e-3-69-22}{(22)}, also rational von $j(\omega)$ ab und verschwindet für
\[x = j\left(\frac{\omega}{p^{\pi}}\right).\]
Daher ist $P$ durch $F_n[x, j(\omega)]$ teilbar.

Aber der Grad von $P$ ist höher als der von $F_n$. Nehmen wir
\[x_1 = j\left(\frac{p^{\pi-2}c + \omega}{p^{\pi-1}}\right),\]
wo $c$ jeden der Werte $0, 1, 2, \dots p-1$ haben kann, so verschwindet $F_p(x, x_1)$ für
\[x = j\left(\frac{\omega}{p^{\pi-2}}\right),\]
d.\,h. es haben $p$ von den Faktoren von $P$ einen bestimmten Faktor mit $F_{p^{\pi-2}}[x, j(\omega)]$ gemein; daraus folgt, daß $P$ durch
\[\{F_{p^{\pi-2}}[x, j(\omega)]\}^p\]
teilbar ist, und mithin, wie die Vergleichung der Grade und höchsten Glieder lehrt:
\Weq{e-3-69-23}{23}{F_{p^{\pi}}[x, j(\omega)] = \dfrac{F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{\nu'})}{\{F_{p^{\pi-2}}[x, j(\omega)]\}^p}.}

Diese Formel ist einer Ausnahme unterworfen für $\pi = 2$, weil in diesem Falle der Grad der Funktion auf der rechten Seite noch zu hoch ist. Für diesen Fall hat aber \emph{jeder} der $p+1$ Faktoren des Produktes $P$ den Teiler $x - j(\omega)$, weil eben jedes $x_i$ Wurzel der Gleichung $F_p[x, j(\omega)]$ ist\Sic{3x593}, und es tritt an Stelle von \Go{\Here-e-3-69-23}{(23)} die Formel
\Weq{}{24}{F_{p^2}[x, j(\omega)] = \dfrac{F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{p+1})}{[x - j(\omega)]^{p+1}}.}

\NFolio{3}{243}Hierdurch ist die Lösung der Invariantengleichung $F_n = 0$ auf die successive Lösung solcher Fälle zurückgeführt, in denen $n$ eine \emph{Primzahl} ist.

6. Während bei der Ableitung der Transformationsgleichungen aus den Teilungsgleichungen von Haus aus feststeht, daß die numerischen Koeffizienten in diesen Gleichungen rationale Zahlen sind, so lehrt uns die zweite Ableitung zunächst nichts über die Zahlenkoeffizienten. Wir können aber nachträglich beweisen, daß diese Koeffizienten nicht nur \emph{rationale}, sondern auch \emph{ganze} Zahlen sind und gelangen zugleich zu einem wichtigen Satz über die Teilbarkeit dieser Koeffizienten.

Wenn wir beweisen können, daß, wenn $p$ eine Primzahl ist, die Koeffizienten in $F_p(x, y)$ ganze Zahlen sind, so folgt das Gleiche aus 4. und 5. für jedes zusammengesetzte $n$.

Nach \Go{\Here-e-3-69-4}{(4)} ist $j(\omega)$ in eine Reihe von der Form entwickelbar
\Weq{e-3-69-25}{25}{j(\omega) = q^{-2} \sum\limits_{0,\,\infty}^{h} a_h q^{2h},}
deren Koeffizienten $a_h$ ganze Zahlen sind, und zwar $a_0 = 1$.

Bilden wir hiervon, wenn $p$ eine Primzahl ist, die $p$te Potenz, und beachten den für jede ganze Zahl gültigen Fermatschen Satz:
\[a^p \equiv a \pmod{p},\]
so folgt
\Weq{}{26}{j(\omega)^p = q^{-2p} \sum\limits_{0,\,\infty}^{h} a_h q^{2hp} + p\, q^{-2(p-1)} \sum\limits_{0,\,\infty}^{h} b_h q^{2h},}
worin $b_h$ ebenfalls ganze Zahlen sind. Andererseits ist, wenn man in \Go{\Here-e-3-69-25}{(25)} $\omega$ durch $p\omega$ ersetzt:
\Weq{e-3-69-27}{27}{j(p\omega) = q^{-2p} \sum\limits_{0,\,\infty}^{h} a_h q^{2hp}}
und daraus, wenn man
\[j(\omega) = u, \quad j(p\omega) = v\]
setzt:
\[u^p - v = p\, q^{-2(p-1)} \sum\limits_{0,\,\infty}^{h} b_h q^{2h},\]
wofür wir auch schreiben können:
\Weq{e-3-69-28}{28}{(u^p - v)(u - v^p) = p\, q^{-2(p^2+p-1)} \sum\limits_{0,\,\infty}^{h} c_h q^{2h},}
wenn $c_h$ ein drittes System ganzer Zahlen bedeutet.

Nun kommen in $F_p(x, y)$ die in bezug auf $x, y$ höchsten Glieder $x^{p+1} + y^{p+1}$ vor, und wir setzen demnach
\Weq{e-3-69-29}{29}{F_p(x, y) = (x^p - y)(x - y^p) - \sum\limits_{0,\,p}^{h,k} c_{h,k} x^h y^k,}
\NFolio{3}{244}worin $c_{h,k}$ die zu bestimmenden Koeffizienten sind, die nach 3. der Bedingung
\[c_{h,k} = c_{k,h}\]
genügen. Um sie zu bestimmen, setzen wir in \Go{\Here-e-3-69-29}{(29)}
\[x = u, \quad y = v,\]
wodurch $F_p$ verschwindet, und erhalten
\Weq{}{30}{(u^p - v)(u - v^p) = \sum\limits^{h,k} c_{h,k} u^h v^k.}

Hieraus folgt zunächst, daß
\[c_{p,p} = 0\]
sein muß, da nach \Go{\Here-e-3-69-28}{(28)} bei der Entwickelung (der linken Seite) nach Potenzen von $q$ die Potenz $q^{-2(p^2+p)}$ nicht vorkommen kann, und wir können \Go{\Here-e-3-69-29}{(29)} jetzt in die Form setzen\Sic{3x594}:
\Weq{e-3-69-31}{31}{(u^p - v)(u - v^p) = \sum\limits_{0,\,p}^{h} \sum\limits_{0,\,h-1}^{k} c_{h,k}(u^h v^k + u^k v^h) + \sum\limits_{0,\,p-1}^{h} c_{h,h} u^h v^h.}

Hierin sind die aus \Go{\Here-e-3-69-25}{(25)} und \Go{\Here-e-3-69-27}{(27)} sich ergebenden Entwickelungen von
\[u^h v^k + u^k v^h, \quad u^h v^h\]
nach Potenzen von $q$ einzusetzen, deren Anfangsglieder
\[q^{-2(hp+k)}, \quad q^{-2h(p+1)}\]
die Koeffizienten 1 haben.

Auf der rechten Seite von \Go{\Here-e-3-69-31}{(31)} kommen nicht zwei Glieder vor, deren Entwickelung mit derselben Potenz von $q$ beginnt, denn aus
\[hp + k = h'p + k'\]
folgt $k \equiv k' \pmod{p}$ und mithin, da $k$ und $k' < p$ sind, $k = k'$, $h = h'$.
Ordnet man daher die Reihen, welche die beiden Seiten von \Go{\Here-e-3-69-31}{(31)} darstellen, nach aufsteigenden Potenzen von $q$, und setzt dann die Koeffizienten gleich hoher Potenzen einander gleich, so erhält man eine Reihe linearer Gleichungen für die Unbekannten $c_{h,k}$, von denen jede folgende nur \emph{eine} neue Unbekannte enthält, und diese mit dem Koeffizienten 1. Die aus der linken Seite sich ergebenden bekannten Glieder dieser Gleichungen sind nach \Go{\Here-e-3-69-28}{(28)} lauter \emph{durch $p$ teilbare ganze Zahlen}, und es ergeben sich also für die $c_{h,k}$ ebenfalls ganzzahlige, durch $p$ teilbare Zahlwerte. Demnach haben wir
\Weq{e-3-69-32}{32}{F_p(x, y) = (x^p - y)(x - y^p) - p \sum\limits_{0,\,p}^{h,k} a_{h,k} x^h y^k,}
\NFolio{3}{245}worin $a_{h,k}$ ganze Zahlen sind, die den Bedingungen
\[a_{h,k} = a_{k,h}, \quad a_{p,p} = 0\]
genügen.

\WSec{3}{70}{Transformationsgleichungen erster Stufe.}{Transformationsgleichungen erster Stufe.}
Die Invariantengleichung ist von großer theoretischer Wichtigkeit teils
wegen ihrer allgemeinen Gültigkeit (auch für gerade $n$), teils wegen der
Leichtigkeit, mit der die linearen Transformationen auf $j(\omega)$
angewandt werden können. Die wirkliche Berechnung dieser Gleichung
aber zeigt sich so kompliziert, und die Zahlenkoeffizienten sind so
groß, daß die Berechnung bis jetzt nur in dem einfachsten Falle $p=2$
durchgeführt ist. Dagegen kann man, indem man andere Modulfunktionen
benutzt, weit einfachere Transformationsgleichungen erhalten.

Über das hierbei anzuwendende Prinzip bemerken wir folgendes:

Wenn irgend ein System von $\nu$ Funktionen von $\omega$ vorliegt,
entsprechend den $\nu$ Systemen von Transformationszahlen $a$, $c$,
$\partial$, die wir mit
\Weq{e-3-70-1}{1}{\Phi_{a,c,\partial}}
bezeichnen wollen und die \emph{isomorph} mit den Funktionen
\Weq{e-3-70-2}{2}{j\left(\frac{c+\partial\omega}{a}\right)}
durch die Substitutionen
\Weq{e-3-70-3}{3}{\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+1)}
untereinander permutiert werden, so ist \Go{\Here-e-3-70-1}{(1)} \emph{rational} durch \Go{\Here-e-3-70-2}{(2)} und
durch $j(\omega)$ ausdrückbar, denn die Funktion
\Weq{e-3-70-4}{4}{F_n[x,j(\omega)] \sum\limits^{a,c,\partial} \frac{\Phi_{a,c,\partial}}{x-j\left(\frac{c+\partial\omega}{a}\right)} = \Psi[x,j(\omega)]}
bleibt durch die Substitutionen \Go{\Here-e-3-70-3}{(3)} ungeändert, und ist daher (für ein
unbestimmtes $x$) eine \emph{rationale Funktion} von $j(\omega)$ und überdies
eine ganze rationale Funktion von $x$, höchstens vom Grade $\nu-1$;
$F_n[x,j(\omega)]$ hat dieselbe Bedeutung, wie in \Go{\Here-e-3-69-17}{(17) des vorigen
Paragraphen}, und $\nu=\psi(n)$ ist der Grad dieser Funktion in bezug
auf $x$. Aus \Go{\Here-e-3-70-4}{(4)} aber erhält man, indem man
\[x = j\left(\frac{c+\partial\omega}{a}\right)\]
setzt:
\Weq{e-3-70-5}{5}{\Folio{3}{246}\Phi_{a,c,\partial} = \frac{\Psi\left[j\left(\frac{c+\partial\omega}{a}\right), j(\omega)\right]}{F'\left[j\left(\frac{c+\partial\omega}{a}\right)\right]}.}

Es gehört also $\Phi_{a,c,\partial}$ dem algebraischen Körper an, der
aus den rationalen Funktionen von $j\left(\frac{c+\partial\omega}{a}\right)$
und $j(\omega)$ besteht, und wir können die Sätze von Bd.~I, \Go{\Here-s-1-144}{\S\,151}
anwenden. Aus diesen folgt, daß die $\nu$ Größen $\Phi_{a,c,\partial}$
die Wurzeln einer Gleichung $\nu$ten Grades sind, deren Koeffizienten
rational von $j(\omega)$ abhängen. Wenn die $\nu$ Größen
$\Phi_{a,c,\partial}$ voneinander verschieden sind, so ist diese
Gleichung \emph{irreducibel}. Eine solche Gleichung nennen wir eine zum
\emph{Transformationsgrad $n$ gehörige Transformationsgleichung} erster
\Example{149}Stufe\footnote{In der ersten Auflage habe ich diese Gleichungen
„\emph{invariante Transformationsgleichungen}“ genannt.
Dieser Ausdruck ist von Klein beanstandet worden
(Vorlesungen über ausgewählte Kapitel der Zahlentheorie,
autographiertes Heft, Göttingen 1897). Ich schließe mich
Kleins Vorschlag an, indem ich diese Gleichungen jetzt
„\emph{Transformationsgleichungen erster Stufe}“ nenne,
ohne hier näher auf die Begründung dieses Ausdruckes einzugehen.}.
Jede andere Größe des Körpers kann durch ein solches
$\Phi_{a,c,\partial}$ und durch $j(\omega)$ rational ausgedrückt
werden.

Haben die Funktionen $\Phi_{a,c,\partial}$ die Eigenschaft, für jeden
endlichen Wert von $\omega$ mit positivem, imaginärem Teil, also für
jedes endliche $j(\omega)$ endlich zu bleiben, so ist die Funktion
$\Psi[x,j(\omega)]$ in \Go{\Here-e-3-70-4}{(4)} auch in bezug auf $j(\omega)$ eine
\emph{ganze Funktion}. Die Formel \Go{\Here-e-3-70-5}{(5)} könnte daher nur für solche
\emph{besondere Werte} von $\omega$ versagen, für die zwei Wurzeln der
Invariantengleichung einander gleich werden.

Wenn die $\nu$ Größen $\Phi_{a,c,\partial}$ nicht alle voneinander
verschieden sind, so zerfallen sie in Reihen von gleich vielen
untereinander gleichen, und die aus \Go{\Here-e-3-70-5}{(5)} abzuleitende Gleichung
$\nu$ten Grades ist eine Potenz einer irreducibeln Gleichung, die wir
gelegentlich wohl auch als Transformationsgleichung bezeichnen werden
(Bd.~I, \Go{\Here-s-1-144}{\S\,151}, 2).

Sind die Größen $\Phi_{a,c,\partial}$ so gewählt, daß sie für kein
endliches $\omega$ mit positiv imaginärem Bestandteil unendlich
werden, so bleiben sie für jedes endliche $j(\omega)$ endlich, woraus
folgt, daß die Koeffizienten in der Funktion des $\nu$ten Grades
\Weq{e-3-70-6}{6}{\prod(x-\Phi_{a,c,\partial})}
\emph{ganze rationale Funktionen} von $j(\omega)$ sind, d.\,h. die
$\Phi_{a,c,\partial}$ sind \emph{ganze algebraische Funktionen} von
$j(\omega)$.

\NFolio{3}{247}Richtet man die Funktionen $\Phi_{a,c,\partial}$, etwa durch
geeignete Bestimmung von Konstanten, die darin noch verfügbar sind,
so ein, daß sie auch für ein unendliches imaginäres $\omega$, d.\,h.
für $q=0$ endlich bleiben, so sind diese Funktionen auch für ein
unendliches $j(\omega)$ endlich, und die Koeffizienten in \Go{\Here-e-3-70-6}{(6)} sind
konstant. Dies ist aber nur dadurch möglich, daß die
$\Phi_{a,c,\partial}$ \emph{alle einer und derselben Konstanten $C$ gleich}
sind. Kennt man $\Phi_{a,c,\partial}$ als rationale Funktion einer
anderen Größe $\Psi_{a,c,\partial}$, so ist $\Phi_{a,c,\partial} = C$
entweder eine \emph{Identität} oder eine \emph{Transformationsgleichung} für
$\Psi_{a,c,\partial}$.

\WSec{3}{71}{Die Transformationsgleichungen für $\gamma_2$ und $\gamma_3$.}{Die Transformationsgleichungen für γ₂ und γ₃.}
Transformationsgleichungen erster Stufe erhält man zunächst aus der
Betrachtung der Funktionen \Go{\Here-e-3-54-4}{\S\,54, (4)}, \Go{\Here-e-3-54-5}{(5)}:
\[\gamma_2(\omega) = \sqrt[3]{j(\omega)}, \quad \gamma_3(\omega) = \sqrt{j(\omega)-1728}.\]

Wenn $n$ nicht durch 3 teilbar ist, so können wir die Zahlen $a$,
$c$, $\partial$ so wählen, daß \emph{immer $c$ durch 3 teilbar
wird}.

Nun übt nach \Go{\Here-e-3-54-15}{\S\,54, (15)} eine lineare Transformation
$\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$
auf die Funktion $\gamma_2(\omega)$ den Einfluß:
\[\gamma_2\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = e^{-\frac{2\pi i}{3}(\alpha\gamma+\beta\delta-\alpha\beta-\alpha^2\beta\delta)} \gamma_2(\omega).\]

In den Zusammensetzungen \Go{\Here-e-3-69-8}{(8)}, \Go{\Here-e-3-69-10}{(10) des \S\,69} wird
\[\lambda \equiv n, \quad \delta \equiv 0 \pmod{3},\]
und dann kann man $\alpha$ noch so bestimmen, daß auch $\alpha$ und
folglich $c_2$ durch 3 teilbar werden.

Daraus ergibt sich, daß durch die beiden Substitutionen
\[(\omega, \omega+1), \quad \left(\omega, -\frac{1}{\omega}\right)\]
die $\nu$ Funktionen
\Weq{}{1}{\gamma_2\left(\frac{c+\partial\omega}{a}\right) \gamma_2(\omega)^{-n}}
nur untereinander vertauscht werden und also die Wurzeln einer
Transformationsgleichung erster Stufe sind.

Ist zweitens $n$ eine \emph{ungerade} Zahl, so nehme man $c$
\emph{gerade} an.

\NFolio{3}{248}Für die Funktion $\gamma_3(\omega)$ ist [nach \Go{\Here-e-3-54-15}{\S\,54, (15)}]:
\[\gamma_3\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = (-1)^{\alpha\gamma+\beta\gamma+\beta\delta} \gamma_3(\omega),\]
und in den Zusammensetzungen \Go{\Here-e-3-69-8}{(8)}, \Go{\Here-e-3-69-10}{(10), \S\,69} ist
\[\lambda \equiv 1, \quad \alpha \equiv \delta \equiv 0 \pmod{2}.\]

Die $\nu$ Größen
\Weq{}{2}{\gamma_3\left(\frac{c+\partial\omega}{a}\right) \gamma_3(\omega)}
vertauschen sich daher untereinander und sind also gleichfalls die
Wurzeln einer Transformationsgleichung erster Stufe.

Um für den einfachsten Fall $n=2$ die erstere dieser Gleichungen zu
bilden, beachte man die Relation [\Go{\Here-e-3-54-5}{\S\,54, (5)}]:
\Weq{}{3}{\gamma_2(\omega) = \frac{f(\omega)^{24}-16}{f(\omega)^8} = \frac{f_1(\omega)^{24}+16}{f_1(\omega)^8} = \frac{f_2(\omega)^{24}+16}{f_2(\omega)^8},}
woraus wegen
\[f_1(2\omega) f_2(\omega) = \sqrt{2} \qquad [\S\,34, (16)]\]
folgt:
\Weq{}{4}{\begin{gathered}
\gamma_2(2\omega) = \frac{2^8+f_2(\omega)^{24}}{f_2(\omega)^{16}} \\[4pt]
\gamma_2\left(\frac{\omega}{2}\right) = \frac{2^8+f_1(\omega)^{24}}{f_1(\omega)^{16}} \\[4pt]
\gamma_2\left(\frac{\omega+3}{2}\right) = \frac{2^8-f(\omega)^{24}}{f(\omega)^{16}}. \qquad [\S\,34, (13)]
\end{gathered}}

Bezeichnen wir diese drei Größen mit $x$, $x_0$, $x_1$, so ergibt
sich aus den Relationen \Go{\Here-e-3-54-6}{(6)}, \Go{\Here-e-3-54-8}{(8), \S\,54}:
\[\begin{aligned}
x + x_0 + x_1 &= \gamma_2(\omega)^2 \\
xx_0 + xx_1 + x_0x_1 &= 495\,\gamma_2(\omega) \\
xx_0x_1 &= -j(\omega) + 2^4\cdot3^3\cdot5^3,
\end{aligned}\]
so daß $x$, $x_0$, $x_1$ die Wurzeln der Gleichung sind
\Weq{e-3-71-5}{5}{x^3 - \gamma_2(\omega)^2 x^2 + 5\cdot9\cdot11\cdot\gamma_2(\omega) x + j(\omega) - 2^4\cdot3^3\cdot5^3 = 0.}

Die Gleichung, deren Wurzeln die Kuben der Wurzeln von \Go{\Here-e-3-71-5}{(5)} sind, ist
die Invariantengleichung für $n=2$, und läßt sich daraus ohne
Schwierigkeit berechnen.

\WSec{3}{72}{Multiplikatorgleichungen erster Stufe.}{Multiplikatorgleichungen erster Stufe.}
Unter den Multiplikatorgleichungen sollen hier die betrachtet werden,
deren Wurzeln die verschiedenen Potenzen von $P_{11}$ sind,
multipliziert mit Potenzen von $\gamma_2(\omega)$, $\gamma_3(\omega)$,
deren Koeffizienten
\NFolio{3}{249}rational von $j(\omega)$ abhängen. Diese Gleichungen nennen wir
\emph{Multiplikatorgleichungen erster Stufe}\footnote{Diese Gleichungen sind besonders eingehend von Kiepert untersucht worden, zuerst in mehreren Abhandlungen in Crelles Journal, Bd.~87, 88, 95, am ausführlichsten in den Abhandlungen in den Mathematischen Annalen, Bd.~26, 33. Vgl. auch F. Klein, Mathematische Annalen, Bd.~14, 15 und die oben erwähnten autographierten Vorlesungen.}.

Wir betrachten die Größen [\Go{\Here-e-3-68-16}{\S\,68, (16)}]\Sic{3x595}:
\Weq{}{1}{P_{c,\partial,a} = i^{\frac{a-1}{2}}\left(\frac{c}{e}\right)\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\,\omega}{a}\right)}{\eta(\omega)},}
und den Einfluß, den die Transformationen
\[\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
auf sie ausüben. Dieser Einfluß bestimmt sich nach den Formeln
\Go{\Here-e-3-69-8}{(8)} bis \Go{\Here-e-3-69-13}{(13), \S\,69}, wonach [weil $c_1 \equiv c \pmod{e}$]
\[P_{c,\partial,a} \text{ durch } (\omega, \omega+1) \text{ in } e^{\frac{\pi i(\lambda-1)}{12}} P_{c_1,\partial,a}\]
\Weq{e-3-72-2}{2}{\Tight \text{durch } \left(\omega, -\frac{1}{\omega}\right) \text{ in } \sqrt{\frac{\partial}{\partial_2}}\,\frac{i^{\frac{a-a_2}{2}}}{\sqrt{-i\omega}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right) E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta, \end{matrix}\ \frac{c_2+\partial_2\,\omega}{a_2}\right) P_{c_2,\partial_2,a_2}}
übergeht, worin $E$ die in \Go{\Here-e-3-38-15}{\S\,38, (15)} angegebene Bedeutung hat.
Es ist aber [\Go{\Here-e-3-69-11}{\S\,69, (11)}, \Go{\Here-e-3-69-12}{(12)}]
\[\sqrt{\partial}\,\sqrt{\alpha+\beta\,\frac{c_2+\partial_2\,\omega}{a_2}} = \sqrt{\partial_2\,\omega},\]
und mithin, wenn wir
\[E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta, \end{matrix}\ \frac{c_2+\partial_2\,\omega}{a_2}\right) = r\,\sqrt{-i\omega}\,\sqrt{\frac{\partial_2}{\partial}}\]
setzen,
\[r = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{\pi i}{12}\left[\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma\right]}\]
\emph{eine 24ste Einheitswurzel}, und durch die Vertauschung
\[\left(\omega, -\frac{1}{\omega}\right)\]
geht
\[P_{c,\partial,a} \text{ in } r\,i^{\frac{a-a_2}{2}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right) P_{c_2,\partial_2,a_2}\]
über.

\NFolio{3}{250}Daraus ergibt sich wie oben der Schluß:

1. \emph{Für jedes beliebige $n$ sind die Größen}
\[P^{24}_{c,\partial,a}\]
\emph{die Wurzeln einer Transformationsgleichung.}

Ist $n$ durch 3 nicht teilbar, so kann man die $c, c_2, c_1$ durch
3 teilbar voraussetzen. Dann wird
\[\lambda \equiv n, \quad \alpha \equiv 0, \quad \delta \equiv 0 \pmod{3}.\]

Es ist also, wie aus \Go{\Here-e-3-38-15}{\S\,38, (15)} hervorgeht, $r$ eine \emph{achte
Einheitswurzel}, beachtet man daher noch
\[\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), \quad
\gamma_2\left(-\frac{1}{\omega}\right) = \gamma_2(\omega), \quad \text{[\S\,54, (14)]}\]
so haben wir den Satz:

2. \emph{Ist $n$ nicht durch 3 teilbar und $c$ durch 3 teilbar,
so sind die Größen}
\[P^{8}_{c,\partial,a}\,\gamma_2(\omega)^{n-1}\]
\emph{Wurzeln einer Transformationsgleichung.}

Um die Anwendung auf den einfachsten Fall $n=2$ zu machen, setzen wir
\Weq{}{3}{x = 16\,\frac{\eta(2\omega)^8}{\eta(\omega)^8}, \quad
x_0 = \frac{\eta\left(\dfrac{\omega}{2}\right)^8}{\eta(\omega)^8}, \quad
x_1 = \frac{\eta\left(\dfrac{\omega+3}{2}\right)^8}{\eta(\omega)^8},}
und dann sind $x, x_0, x_1$ nichts anderes als unsere Funktionen
\[f_2(\omega)^8, \quad f_1(\omega)^8, \quad -f(\omega)^8. \qquad \text{[\S\,34, (9)]}\]
Diese sind, wie wir schon früher gesehen haben [\Go{\Here-e-3-54-8}{\S\,54, (8)}], die
Wurzeln der kubischen Gleichung
\Weq{}{4}{x^3 - x\,\gamma_2(\omega) + 16 = 0.}

Der Umstand, daß $f_2^8, f_1^8, -f^8$ selbst Wurzeln einer Transformationsgleichung für den Transformationsgrad 2 sind, erklärt die
Erscheinung, daß bei Adjunktion dieser Größen, also auch bei
Adjunktion von $\varkappa^2$, die zu einem geraden $n$ gehörigen Transformationsgleichungen reducibel werden.

Wenn $n$ eine ungerade Zahl ist, so nehme man $c$ \emph{durch 4 teilbar}
an, dann ist [\Go{\Here-e-3-69-9}{\S\,69, (9)}, \Go{\Here-e-3-69-11}{(11)}, \Go{\Here-e-3-69-12}{(12)}]
\[\lambda \equiv n \pmod{4},\]
\[\Tight \alpha \equiv 0, \quad \delta \equiv 0, \quad \beta \equiv a\,\partial_2, \quad \gamma \equiv -\partial\,a_2 \pmod{4},\]
also ergibt sich
\[r^6 = (-1)^{\frac{\beta-1}{2}} = (-1)^{\frac{n-1}{2}}(-1)^{\frac{a-a_2}{2}}\]
\NFolio{3}{251}und daraus folgt mit Rücksicht auf
\[\gamma_3(\omega+1) = -\gamma_3(\omega), \quad
\gamma_3\left(-\frac{1}{\omega}\right) = -\gamma_3(\omega): \qquad \text{[\S\,54, (14)]}\]

3. \emph{Ist $n$ ungerade, $c$ durch 4 teilbar, so sind die
Größen}
\[P^{6}_{c,\partial,a}\,\gamma_3(\omega)^{\frac{n-1}{2}}\]
\emph{Wurzeln einer Multiplikatorgleichung. Ist $n \equiv 1 \pmod{4}$, so gilt dasselbe von} $P^{6}_{c,\partial,a}$.

Als Beispiel wählen wir $n=3$ und setzen
\Weq{e-3-72-5}{5}{x = 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6, \quad
x_0 = -\left(\frac{\eta\left(\dfrac{\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad
x_1 = -\left(\frac{\eta\left(\dfrac{4+\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad
x_2 = -\left(\frac{\eta\left(\dfrac{8+\omega}{3}\right)}{\eta(\omega)}\right)^6.}

Die Koeffizienten der Gleichung, die diese Größen zu Wurzeln hat,
sind rationale Funktionen von $\gamma_3(\omega)$, und da keine der
Größen \Go{\Here-e-3-72-5}{(5)} für einen endlichen Wert von $\gamma_3$ unendlich wird,
so sind es \emph{ganze} Funktionen von $\gamma_3$. Nach 3. können wir
diese Gleichung also in der Form ansetzen:
\[x^4 + A_1\gamma_3 x^3 + A_2 x^2 + A_3 \gamma_3 x + A_4 = 0,\]
worin $A_1, A_2, A_3, A_4$ ganze rationale Funktionen von $j(\omega)$
sind. Zunächst erhält man $A_4$ als das Produkt $x x_0 x_1 x_2$,
welches für keinen Wert von $j(\omega)$ verschwinden kann und daher
konstant sein muß. Aus den Anfängen der Entwickelung [\Go{\Here-s-3-24}{\S\,24}]
\Weq{e-3-72-6}{6}{\begin{aligned}
x &= 27\,q\dots,\\
x_0 &= -q^{-\frac{1}{3}}\dots,\\
x_1 &= -e^{\frac{2\pi i}{3}}q^{-\frac{1}{3}}\dots,\\
x_2 &= -e^{-\frac{2\pi i}{3}}q^{-\frac{1}{3}}\dots,\\
\gamma_3 &= q^{-1}\dots
\end{aligned}}
findet man daher
\[A_4 = -27.\]

Es ist ferner
\[-A_1\gamma_3 = x + x_0 + x_1 + x_2.\]

Da die rechte Seite für ein unendliches $\gamma_3$, d.\,h. für $q=0$,
nicht einmal in der ersten Ordnung unendlich wird, so muß $A_1$
verschwinden.

\NFolio{3}{252}Aus
\[-A_3\gamma_3 = x x_0 x_1 x_2\left(\frac{1}{x}+\frac{1}{x_0}+\frac{1}{x_1}+\frac{1}{x_2}\right)\]
ergibt sich nach \Go{\Here-e-3-72-6}{(6)} für $A_3$ der konstante Wert 1. Um aber $A_2$
zu bestimmen, müssen wir in der Entwickelung noch um ein Glied
weiter gehen. Wir setzen in
\[x_0^4 + \gamma_3 x_0 - 27 = -A_2 x_0^2\]
für $x_0$ die Entwickelung
\[x_0 = -q^{-\frac{1}{3}} + 6\,q^{\frac{1}{3}} + \cdots,\]
und finden $A_2 = 18$, so daß also die gesuchte Gleichung lautet:
\Weq{e-3-72-7}{7}{x^4 + 18\,x^2 + \gamma_3\,x - 27 = 0.}

Ist $n$ ungerade und nicht durch 3 teilbar, so nehme man $c$ \emph{durch
12 teilbar an.}

Es ist alsdann
\[\lambda \equiv n, \quad \alpha \equiv 0, \quad \delta \equiv 0, \quad
\beta \equiv a\,\partial_2, \quad \gamma \equiv -\partial\,a_2 \pmod{12}\]
und es wird
\[r^2 = (-1)^{\frac{\beta-1}{2}} = (-1)^{\frac{n-1}{2}}(-1)^{\frac{a-a'}{2}},
\Sic{3x596}\]
also der Satz

4. \emph{Ist $n$ relativ prim zu 6, $c$ durch 12 teilbar, so
sind die Größen}
\[P^{2}_{c,\partial,a}\,\gamma_2(\omega)^{n-1}\,\gamma_3(\omega)^{\frac{n-1}{2}}\]
\emph{Wurzeln einer Multiplikatorgleichung erster Stufe.}

Da die Funktionen $P^2$ für keinen endlichen Wert von $j(\omega)$
unendlich oder Null werden, so schließen wir, daß die Koeffizienten
der Gleichung, deren Wurzeln die $P^2$ sind, \emph{ganze rationale
Funktionen von} $\gamma_2, \gamma_3$ sind und \emph{daß der letzte
Koeffizient eine Konstante} ist.

Ist $n$ eine Primzahl $p$, so sind die Wurzeln dieser Gleichung
\[x = p\left(\frac{\eta(p\omega)}{\eta(\omega)}\right)^2, \quad
x_h = (-1)^{\frac{p-1}{2}}\left(\frac{\eta\left(\dfrac{12h+\omega}{p}\right)}{\eta(\omega)}\right)^2
\quad h=0,1,\dots,p-1\]
und die Anfangsglieder der Entwickelungen sind folgende:
\[x = p\,q^{\frac{p-1}{6}}\dots, \quad
x_h = (-1)^{\frac{p-1}{2}}e^{\frac{2\pi i h}{p}}q^{-\frac{p-1}{6p}}\dots,\]
wodurch sich für den letzten Koeffizienten der Wert $(-1)^{\frac{p-1}{2}}p$
ergibt. Daraus, daß das erste Glied in der Entwickelung von
\NFolio{3}{253}$j(\omega)$ nach Potenzen von $q$ den Koeffizienten 1 hat, schließt man
leicht, daß die numerischen Koeffizienten in diesen Gleichungen
\emph{rationale ganze Zahlen} sind.

Für $p=5$ hat die fragliche Gleichung die Form:
\[x^6 + A_1\gamma_2^2x^5 + A_2\gamma_2x^4 + A_3x^3 + A_4\gamma_2x + 5 = 0,\]
worin die $A_1$, $A_2$, $A_3$, $A_4$ ganze rationale Funktionen von
$j(\omega)$ und, wie leicht zu sehen, Konstante sind.

Aus den Anfangsgliedern ergibt sich sofort
\[A_1 = 0, \quad A_2 = 0, \quad A_4 = -1.\]

Um aber $A_3$ zu bestimmen, geht man in der Entwickelung von $x_0$ bis
zum nächstfolgenden Gliede:
\[x_0 = q^{-\frac{7}{15}}\Bigl(1 - 2q^{\frac{2}{5}}\dots\Bigr),
\Sic{3x597}\]
woraus man $A_3 = 10$ erhält; also lautet für $n=5$ die
Multiplikatorgleichung
\Weq{e-3-72-8}{8}{x^6 + 10x^3 - \gamma_2x + 5 = 0.}

In gleicher Weise berechnet man die Gleichungen für $p=7$, $p=11$,
indem man die Entwickelungen von $x_0$ benutzt:
\[p=7:\ x_0 = -q^{-\frac{1}{7}}\Bigl(1 - 2q^{\frac{2}{7}} - q^{\frac{4}{7}} + 2q^{\frac{6}{7}}\dots\Bigr),\]
\[\Tight p=11:\ x_0 = -q^{-\frac{5}{33}}\Bigl(1 - 2q^{\frac{2}{11}} - q^{\frac{4}{11}} + 2q^{\frac{6}{11}} + q^{\frac{8}{11}} + 2q^{\frac{10}{11}} + \dots\Bigr),\]
während von $\gamma_2(\omega)$, $\gamma_3(\omega)$ immer nur die ersten
Glieder gebraucht werden. So findet sich
\Weq{}{9}{p=7:\quad x^8 + 7\cdot2x^6 + 7\cdot9x^4 + 7\cdot10x^2 + \gamma_3x - 7 = 0,}
\Weq{}{10}{\Tight p=11:\quad x^{12} - 11\cdot90x^6 + 11\cdot40\gamma_2x^4 + 11\cdot15\gamma_3x^3 + 11\cdot2\gamma_2^2x^2 + \gamma_2\gamma_3x - 11 = 0.}

Wenn $n$ eine ungerade Quadratzahl ist, so nehmen wir $c$ \emph{durch 8
teilbar} an. Es sind dann $a:e$ und $\partial:e$ ebenfalls
Quadratzahlen. Es ist ferner
\Weq{}{11}{\alpha \equiv \delta \equiv 0 \pmod{8}, \quad \lambda \equiv 1 \pmod{8}}
\Weq{e-3-72-12}{12}{\Tight \left.
\begin{aligned}
a &= \beta\partial_2, & a_2 &= \beta\partial, & a &\equiv \partial \equiv e \equiv 1\\
c &= \delta\partial_2, & c_2 &= -\alpha\partial, & a_2 &\equiv \partial_2 \equiv e_2 \equiv 1
\end{aligned}
\right\} \pmod{8}.\Sic{3x598}}

Die Einheitswurzel $r$ in \Go{\Here-e-3-72-2}{(2)} erhält den Wert
\Weq{}{13}{r = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{2\pi i}{3}\frac{\beta(\alpha+\delta) - (\beta^2-1)\alpha\gamma}{8}}.}

\NFolio{3}{254}Es ist aber nach \Go{\Here-e-3-72-12}{(12)} $\beta$ sowohl durch $e$ als auch durch $e_2$
teilbar und $\beta e e_2$ ein Quadrat; also
\[\left(\frac{\alpha}{\beta}\right) = \left(\frac{\alpha}{ee_2}\right) = \left(\frac{\alpha}{e}\right)\left(\frac{\alpha}{e_2}\right) = \left(\frac{\delta}{e}\right)\left(\frac{\alpha}{e_2}\right) \ (\text{wegen}\ \alpha\delta \equiv 1\ \mathrm{mod}\ e);\]
ferner ist nach \Go{\Here-e-3-72-12}{(12)}
\[\left(\frac{\delta}{e}\right) = \left(\frac{c}{e}\right)\left(\frac{\partial_2}{e}\right), \quad \left(\frac{\alpha}{e_2}\right) = \left(\frac{c_2}{e_2}\right)\left(\frac{-\partial}{e_2}\right),\]
und
\[\left(\frac{\partial_2}{e}\right) = \left(\frac{e_2}{e}\right), \quad \left(\frac{-\partial}{e_2}\right) = \left(\frac{-e}{e_2}\right), \quad \left(\frac{e_2}{e}\right)\left(\frac{-e}{e_2}\right) = (-1)^{\frac{(e+1)(e_2-1)}{4}},\]
also
\[\left(\frac{\alpha}{\beta}\right) = (-1)^{\frac{(e+1)(e_2-1)}{4}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right)\]
\[\Tight i^{\frac{1-\beta}{2}} = i^{\frac{1-ee_2}{2}}; \quad i^{\frac{a-a_2}{2}} = i^{\frac{e-e_2}{2}}.\]

Durch die Vertauschungen \Go{\Here-e-3-72-2}{(2)} geht also
\Weq{e-3-72-14}{14}{P_{c,\partial,a}\ \text{in}\ e^{\frac{2\pi i}{3}\frac{\lambda-1}{8}}P_{c_1,\partial,a}\ \text{und in}\ e^{\frac{2\pi i}{3}\frac{\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma}{8}}P_{c_2,\partial_2,a_2}\ \text{über}.}

Ist $n$ noch durch 3 unteilbar, so nehme man $c$ durch 3 teilbar an,
wodurch
\[\lambda \equiv 1, \quad \alpha \equiv \delta \equiv 0 \pmod{3}\]
werden und die in \Go{\Here-e-3-72-14}{(14)} vorkommenden dritten Einheitswurzeln den Wert
1 erhalten.

Hieraus ergeben sich die Sätze:

5. \emph{Ist $n$ eine ungerade Quadratzahl, $c$ durch 8 teilbar,
so sind die Größen}
\[P^3_{c,\partial,a},\]
\emph{und ist $n$ eine durch 3 nicht teilbare ungerade
Quadratzahl, $c$ durch 24 teilbar, so sind die Größen}
\[P_{c,\partial,a}\]
\emph{Wurzeln von Multiplikatorgleichungen erster Stufe}.

Die ersten Beispiele sind $n=9$, $n=25$.

Zur Bildung dieser Gleichungen kann man auf verschiedene Arten
gelangen. Wir wollen hier [nach Kiepert\footnote{Zur Transformationstheorie der elliptischen
Funktionen. Crelles Journal, Bd.~87, 88, 95.}] den Weg
gehen, daß wir nach \Go{\Here-s-3-69}{\S\,69} die Wurzeln einer zum Grade $p$ gehörenden
\NFolio{3}{255}Transformationsgleichung durch die für den Grad $p^2$
rational ausdrücken und diesen Ausdruck in die zu $p$ gehörige
Transformationsgleichung einsetzen.

Nach 3., Formel \Go{\Here-e-3-72-7}{(7)} wird die Gleichung
\Weq{e-3-72-15}{15}{x^4 + 18x^2 + \gamma_3(\omega)x - 27 = 0}
von den beiden Funktionen
\Weq{}{16}{-\left(\frac{\eta\left(\frac{\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6}
befriedigt. Bezeichnen wir den ersten dieser Werte mit $x$, so geht
der zweite durch die Substitution $\left(\omega,\frac{\omega}{3}\right)$
in $\dfrac{-27}{x}$ über, und folglich wird durch $x$ auch die
Gleichung
\Weq{e-3-72-17}{17}{27^3 + 18\cdot27x^2 - \gamma_3\left(\frac{\omega}{3}\right)x^3 - x^4 = 0}
befriedigt. Setzen wir nun
\Weq{}{18}{y = \left(\frac{\eta\left(\frac{\omega}{9}\right)}{\eta(\omega)}\right)^3,}
so geht $x$ durch die Substitution $\left(\omega,\frac{\omega}{3}\right)$
in $\dfrac{y^2}{x}$ über, so daß man auch die Gleichung erhält:
\Weq{e-3-72-19}{19}{y^8 + 18y^4x^2 + \gamma_3\left(\frac{\omega}{3}\right)y^2x^3 - 27x^4 = 0,}
und durch Elimination von $\gamma_3\left(\frac{\omega}{3}\right)$ aus
\Go{\Here-e-3-72-17}{(17)} und \Go{\Here-e-3-72-19}{(19)} erhält man nach Weghebung des Faktors $y^2+27$
\Weq{}{20}{x^4 - 18x^2y^2 - y^2(y^4 - 27y^2 + 27^2) = 0.}

Löst man diese quadratische Gleichung nach $x^2$ auf, so folgt:
\Weq{e-3-72-21}{21}{x^2 = y^3 + 9y^2 + 27y = (y+3)^3 - 27,}
wo über das Zeichen durch Einsetzen der Anfangsglieder der
Entwickelungen entschieden wird, am einfachsten wohl, da diese
Gleichung (nach \Go{\Here-s-3-69}{\S\,69}) auch für
\[x = 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6, \quad y = 27\left(\frac{\eta(9\omega)}{\eta(\omega)}\right)^3\]
erfüllt wird, indem man
\[x = 27q + \cdots, \quad y = 27q^2 + \cdots\]
setzt.

\NFolio{3}{256}Sondert man in \Go{\Here-e-3-72-15}{(15)} die erste Potenz von $x$ ab und erhebt ins
Quadrat, so erhält man durch Einsetzen von \Go{\Here-e-3-72-21}{(21)} die gesuchte
Multiplikatorgleichung für den 9ten Transformationsgrad. Sie erhält
eine einfachere Gestalt, wenn man
\Weq{}{22}{(y+3)^3 = t}
setzt:
\Weq{}{23}{[j(\omega) - 27\cdot64](t-27) = (t^2 - 36t + 27\cdot8)^2}
oder
\Weq{}{24}{j(\omega)(t-27) = t(t-24)^3.}

Ganz ähnlich kann man beim 25sten Transformationsgrad verfahren.

Wenn wir
\Weq{}{25}{x = \left(\frac{\eta\left(\frac{\omega}{5}\right)}{\eta(\omega)}\right)^2, \quad y = \frac{\eta\left(\frac{\omega}{25}\right)}{\eta(\omega)}}
setzen, so haben wir zunächst nach 4. \Go{\Here-e-3-72-8}{(8)}:
\Weq{e-3-72-26}{26}{x^6 + 10x^3 - \gamma_2(\omega)x + 5 = 0,}
woraus, wie oben, die beiden Gleichungen
\[5^5 + 10\cdot5^2x^3 - \gamma_2\left(\frac{\omega}{5}\right)x^5 + x^6 = 0,\]
\[\Tight y^{12} + 10y^6x^3 - \gamma_2\left(\frac{\omega}{5}\right)y^2x^5 + 5x^6 = 0,\]
und durch Elimination von $\gamma_2\left(\frac{\omega}{5}\right)$
\[x^6 - 10x^3y^2(5+y^2) = y^2(y^8 + 5y^6 + 5^2y^4 + 5^3y^2 + 5^4).\]

Diese Gleichung nach $x^3$ aufgelöst, ergibt:
\Weq{e-3-72-27}{27}{x^3 = y^5 + 5y^4 + 15y^3 + 25y^2 + 25y,}
und wenn wir zur Abkürzung die rechte Seite dieser Gleichung mit
$\chi(y)$ bezeichnen, nach \Go{\Here-e-3-72-26}{(26)}
\Weq{e-3-72-28}{28}{j(\omega)\chi(y) = [\chi(y)^2 + 10\chi(y) + 5]^3.}
Dies ist die gesuchte Gleichung 30sten Grades für $y$.

\WSec{3}{73}{Die Schlaeflischen Modulargleichungen.}{Die Schlaeflischen Modulargleichungen.}
Zu einfacheren Transformationsgleichungen gelangt man, wenn man dem
Rationalitätsbereich, der bis jetzt aus den rationalen Funktionen von
$j(\omega)$ bestand, die Größe $f(\omega)^{24}$ adjungiert. Diesem
\NFolio{3}{257}Rationalitätsbereich gehören die Funktionen von $\omega$ an, die durch
die beiden Substitutionen
\Weq{e-3-73-1}{1}{\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+2)}
ungeändert bleiben (\Go{\Here-s-3-54}{\S\,54}, 2). Wenn also ein System von $\nu$
Funktionen $\Phi_{a,c,\partial}$ durch die Substitutionen \Go{\Here-e-3-73-1}{(1)} nur unter sich
permutiert wird, so sind diese Funktionen die Wurzeln einer
Transformationsgleichung, deren Koeffizienten rational von
$f(\omega)^{24}$ abhängen. Hierzu gehören (wie wir früher schon auf anderem
Wege nachgewiesen haben) für ein \emph{ungerades} $n$, das wir jetzt
immer voraussetzen, gewisse Potenzen der Größen
\[f\left(\frac{c+\partial\omega}{a}\right),\]
worin, wie ein- für allemal bemerkt sei, $c$ durch 16, und wenn $n$
nicht durch 3 teilbar ist, durch 48 teilbar angenommen wird.

Die etwas erweiterten Grundsätze des \Go{\Here-s-3-70}{\S\,70} führen verhältnismäßig
einfach zur Berechnung dieser Gleichungen.

Eine Erweiterung ist aber notwendig aus folgendem Grunde:

Bei den bisherigen Betrachtungen konnten wir den Schluß
machen: wenn eine \emph{rationale} Funktion von $j(\omega)$ für jedes endliche
$\omega$ mit positiv imaginärem Teil endlich bleibt, so ist sie
eine \emph{ganze} Funktion von $j(\omega)$, weil zu jedem \emph{endlichen} $j(\omega)$
auch ein endliches, nicht reelles $\omega$ gehört (\Go{\Here-s-3-52}{\S\,52}). Bei den rationalen
Funktionen von $f(\omega)$ können wir aber aus der Endlichkeit
für jedes endliche imaginäre $\omega$ nur schließen, daß sie ganze
Funktionen von $f(\omega)$ und $1:f(\omega)$ sind, weil nur zu jedem endlichen
$f(\omega)$ mit Ausnahme von $f(\omega) = 0$ ein endliches imaginäres
$\omega$ gehört.

Es entspricht aber der Substitution
\Weq{e-3-73-2}{2}{\left(\omega, \frac{\omega-1}{\omega+1}\right)}
die Vertauschung
\[\left(f(\omega), \frac{\sqrt{2}}{f(\omega)}\right), \qquad [\S\,34, (18)]\]
und wenn also die Funktionen $\Phi_{a,c,\partial}$ so gewählt sind, daß sie
auch durch die Substitution \Go{\Here-e-3-73-2}{(2)} nur untereinander permutiert
werden, so werden die Koeffizienten der Gleichung, deren Wurzeln
sie sind, rational von
\NFolio{3}{258}\[f(\omega) + \frac{\sqrt{2}}{f(\omega)}\]
abhängen. Sie sind \emph{ganze} Funktionen dieser Verbindungen,
wenn die $\Phi_{a,c,\partial}$ für jedes endliche, nicht reelle $\omega$ endlich bleiben,
und sie sind \emph{konstant}, wenn alle $\Phi_{a,c,\partial}$ auch für $q = 0$, d.\,h.
für $f(\omega) = 0$ und $f(\omega) = \infty$, endlich bleiben. In diesem Falle
sind \emph{sämtliche $\Phi_{a,c,\partial}$ einer und derselben Konstanten
gleich} (\Go{\Here-s-3-70}{\S\,70}).

Daraus ergibt sich der Satz:

\emph{Bildet man ganze rationale Funktionen $\Phi_{a,c,\partial}$ aus}
\[f\left(\frac{c+\partial\omega}{a}\right), \quad f(\omega), \quad \frac{1}{f\left(\dfrac{c+\partial\omega}{a}\right)}, \quad \frac{1}{f(\omega)},\]
\emph{welche die Eigenschaft haben:}

1. \emph{durch die Substitutionen}
\[\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+2), \quad \left(\omega, \frac{\omega-1}{\omega+1}\right)\]
\emph{nur untereinander vertauscht zu werden,}

2. \emph{für $q = 0$ nicht unendlich zu werden, so ist}
\[\Phi_{a,c,\partial} = \text{constans}\]
\emph{eine Transformationsgleichung.}

Um diese Bedingungen zu befriedigen, ist zunächst der Einfluß
der Substitutionen \Go{\Here-e-3-73-1}{(1)} auf die Funktionen $f$ zu untersuchen.
Dieser ergibt sich aus den Zusammensetzungen \Go{\Here-e-3-69-8}{\S\,69, (8)} bis \Go{\Here-e-3-69-13}{(13)}
und aus den Transformationsformeln für die $f$-Funktionen \Go{\Here-s-3-40}{\S\,40}.

Zur Abkürzung führen wir die Bezeichnung ein:
\Weq{e-3-73-3}{3}{\begin{aligned}
f(\omega) &= u, & f\left(\frac{c+\partial\omega}{a}\right) &= v, \\[4pt]
f_1(\omega) &= u_1, & \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right) &= v_1, \\[4pt]
f_2(\omega) &= u_2, & \left(\frac{2}{\partial}\right) f_2\left(\frac{c+\partial\omega}{a}\right) &= v_2.
\end{aligned}}

Es ergeben sich dann folgende zusammengehörige Änderungen,
wenn in der Bezeichnung auf die Verwandlung der
Zahlen $a, c, \partial$ in $a, c_1, \partial$ oder $a_2, c_2, \partial_2$, wie sie eben durch die
angeführten Formeln des \Go{\Here-s-3-69}{\S\,69} charakterisiert ist, keine Rücksicht
genommen wird:
\Weq{e-3-73-4}{4}{\Folio{3}{259}\begin{array}{cccc}
\omega, & u, & u_1, & u_2, \\
-\dfrac{1}{\omega}, & u, & u_2, & u_1, \\
\omega+1, & e^{-\frac{\pi i}{24}}u_1, & e^{-\frac{\pi i}{24}}u, & e^{\frac{\pi i}{12}}u_2, \\
\omega+2, & e^{-\frac{\pi i}{12}}u, & e^{-\frac{\pi i}{12}}u_1, & e^{\frac{\pi i}{6}}u_2, \\
\hline
\omega, & v, & v_1, & v_2, \\
-\dfrac{1}{\omega}, & \varrho v, & \varrho v_2, & \varrho v_1, \\
\omega+1, & \sigma e^{-\frac{n\pi i}{24}}v_1, & \sigma e^{-\frac{n\pi i}{24}}v, & \sigma e^{\frac{n\pi i}{12}}v_2, \\
\omega+2, & \sigma^2 e^{-\frac{n\pi i}{12}}v, & \sigma^2 e^{-\frac{n\pi i}{12}}v_1, & \sigma^2 e^{\frac{n\pi i}{6}}v_2,
\end{array}}
worin
\[\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta)+(\alpha^2-1)\beta\delta\right]}, \qquad \sigma = \left(\frac{2}{a}\right) e^{\frac{(n-\lambda)\pi i}{24}}
\Sic{3x600}\]
zwei dritte Einheitswurzeln sind, die, falls $n$ nicht durch 3 teilbar
ist, den Wert 1 haben.

Um ferner die Wirkung der Substitution \Go{\Here-e-3-73-2}{(2)}, die aus der
Transformation zweiten Grades
\[\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix}\]
hervorgeht, auf die Funktionen $u$, $v$ zu ermitteln, müssen wir die
Transformationen erster und $n$\,ter Ordnung
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} a', & 0 \\ c', & \partial' \end{pmatrix}\]
so bestimmen, daß
\Weq{e-3-73-5}{5}{\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix}\begin{pmatrix} a', & 0 \\ c', & \partial' \end{pmatrix}}
wird. Dieser Ansatz führt zu den Gleichungen
\Weq{e-3-73-6}{6}{\begin{aligned}
a &= a'(\alpha-\beta)+c'(\alpha+\beta), & a &= \partial'(\alpha+\beta), \\
c-\partial &= a'(\gamma-\delta)+c'(\gamma+\delta), & c+\partial &= \partial'(\gamma+\delta).
\end{aligned}}

Hiermit ist zunächst, da $\alpha+\beta$ und $\gamma+\delta$ zufolge $\alpha\delta-\beta\gamma$
$= 1$ relativ prim sind, $\partial'$ bestimmt als der größte gemeinschaftliche
Teiler von $a$ und $c+\partial$, und aus $n = a'\partial'$ ergibt sich $a'$.
Dann ist nach den Gleichungen \Go{\Here-e-3-73-6}{(6)}:
\[\alpha+\beta = \frac{a}{\partial'}, \qquad \gamma+\delta = \frac{c+\partial}{\beta'},
\Sic{3x599}\]
\NFolio{3}{260}und $\delta$ und $\beta$ lassen sich so bestimmen, daß
\Weq{e-3-73-7}{7}{\delta(\alpha+\beta) - \beta(\gamma+\delta) = \alpha\delta - \beta\gamma = 1.}

Aus den Gleichungen \Go{\Here-e-3-73-6}{(6)} für $a$ und $c-\partial$ findet sich dann
\Weq{e-3-73-8}{8}{c'+a' = a\delta - (c-\partial)\beta.}
$\delta$ und $\beta$ können, da $\alpha+\beta$ und $\gamma+\delta$ beide ungerade sind,
nach \Go{\Here-e-3-73-7}{(7)} nicht beide ungerade sein; folglich fällt $c'$ nach \Go{\Here-e-3-73-8}{(8)}
gerade aus. Ersetzt man, was nach \Go{\Here-e-3-73-7}{(7)} gestattet ist, $\delta$, $\beta$ durch
$\delta+h(\gamma+\delta)$, $\beta+h(\alpha+\beta)$, für ein beliebiges $h$, so ändert
sich $c'$ nach \Go{\Here-e-3-73-6}{(6)} und \Go{\Here-e-3-73-8}{(8)} um $2ha'$, und über $h$ kann so verfügt
werden, daß $c'$ durch 16 oder 48 teilbar wird.

Es ist dann nach \Go{\Here-e-3-73-6}{(6)} $\alpha+\beta+\gamma-\delta$ gerade und daher
die Formel \Go{\Here-e-3-40-12}{(12), \S\,40} anzuwenden. Darin ist nun zu berücksichtigen
\[\begin{aligned}
a'(\alpha-\beta) &\equiv a, & \partial(\alpha-\beta) &\equiv \partial' \\
\partial'(\alpha+\beta) &\equiv a, & a'(\gamma-\delta) &\equiv -\partial
\end{aligned} \pmod{16},\]
woraus folgt:
\[n(\alpha-\beta)(\alpha+\beta+\gamma-\delta) \equiv a^2 - \partial'^2 \pmod{16},\]
also
\[\left(\frac{2}{\alpha-\beta}\right) e^{-\frac{3\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)} = \left(\frac{2}{a}\right)\left(\frac{2}{a'}\right)\left(\frac{2}{a}\right)\left(\frac{2}{\partial'}\right) = \left(\frac{2}{n}\right)\]
und
\[\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}.\]

Ist $n$ nicht durch 3 teilbar, so ist
\[\begin{aligned}
2\alpha &\equiv a(a'+\partial'), & 2\delta &\equiv \partial(a'+\partial'), \\
2\beta &\equiv a(\partial'-a'), & 2\gamma &\equiv \partial(\partial'-a')
\end{aligned} \pmod{3},\]
also entweder $\alpha$ und $\delta$ oder $\beta$ und $\gamma$ durch 3 teilbar und also
$\varrho = 1$.

Hieraus ergeben sich folgende zusammengehörige Vertauschungen
 (wobei die Änderung von $a, c, \partial$ in $a', c', \partial'$ durch \Go{\Here-e-3-73-6}{(6)}
bestimmt ist):
\Weq{e-3-73-9}{9}{\begin{array}{ccc}
\omega, & u, & v \\[4pt]
\dfrac{\omega-1}{\omega+1}, & \dfrac{\sqrt{2}}{u}, & \varrho\left(\dfrac{2}{n}\right)\dfrac{\sqrt{2}}{v}.
\end{array}}

Wir wenden die Vertauschungen \Go{\Here-e-3-73-4}{(4)}, \Go{\Here-e-3-73-5}{(5)}, \Go{\Here-e-3-73-9}{(9)} auf folgende
Funktionen an:
\Weq{e-3-73-10}{10}{\Folio{3}{261}\begin{aligned} A &= \left(\frac{u}{v}\right)^r + \left(\frac{v}{u}\right)^r \\ B &= (uv)^s + \left(\frac{2}{n}\right)^{r+s} \frac{2^s}{(uv)^s} , \end{aligned}}
worin $r$, $s$ zwei ganze Zahlen sind, die den Bedingungen
\Weq{e-3-73-11}{11}{(n-1)r \equiv 0, \quad (n+1)s \equiv 0 \pmod{12}}
genügen, die also, wenn $n$ durch 3 teilbar ist, beide durch 3
teilbar sind und
\[\left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}\]
ist.

Es ergeben sich dann folgende zusammengehörige Vertauschungen:
\Weq{e-3-73-12}{12}{\begin{aligned}
&\omega, & & A, & & B, \\
&-\frac{1}{\omega}, & & A, & & B, \\
&\omega+2, & & (-1)^{\frac{(n-1)r}{12}} A, & & (-1)^{\frac{(n+1)s}{12}} B, \\
&\frac{\omega-1}{\omega+1}, & & \left(\frac{2}{n}\right)^r A, & & \left(\frac{2}{n}\right)^r B.
\end{aligned}}

Bilden wir nun aus $A$, $B$ eine ganze rationale Funktion mit
numerischen Koeffizienten
\Weq{e-3-73-13}{13}{\Phi_{a,c,\partial} = \sum\, M_{h,k}\, A^h B^k,}
worin, falls in \Go{\Here-e-3-73-12}{(12)} Vorzeichenänderungen auftreten, die Exponenten
$h$, $k$ so einzurichten sind, daß in allen Gliedern von \Go{\Here-e-3-73-13}{(13)}
die gleichen Vorzeichenveränderungen stattfinden, so wird das
Funktionensystem $\Phi_{a,c,\partial}$ oder wenigstens $\Phi^2_{a,c,\partial}$ der Forderung 1.
des oben aufgestellten Satzes genügen und wir haben, um auch
die Forderung 2. zu befriedigen und so eine Transformationsgleichung zu erhalten, die Koeffizienten $M_{h,k}$ so zu bestimmen,
daß die sämtlichen $\nu$ Werte von $\Phi_{a,c,\partial}$ für $q=0$ endlich bleiben.
Diese Aufgabe vereinfacht sich wesentlich, wenn $n$ keinen quadratischen Teiler hat, und noch mehr, wenn $n$ eine Primzahl ist.

Hat nämlich $n$ keinen quadratischen Teiler, so kann man aus
$\Phi_{a,0,\partial}$ die sämtlichen Werte $\Phi_{a,c,\partial}$ herleiten, durch Vermehrung
von $\omega$ um gewisse ganze Zahlen; wenn also, was unsere Forderung ist, in der Entwickelung von $\Phi_{a,0,\partial}$
nach steigenden Potenzen
von $q$ keine negativen Potenzen vorkommen, so gilt das Gleiche
von sämtlichen $\Phi_{a,c,\partial}$.

\NFolio{3}{262}Ist aber $n$ eine Primzahl, so genügt der Nachweis, daß $\Phi_{1,0,n}$
keine negativen Potenzen von $q$ enthält, da das Gleiche durch
Vertauschung von $\omega$ mit $\omega:n$ für $\Phi_{n,0,1}$ folgt.

Der konstante Wert, den die Funktion $\Phi_{a,c,\partial}$ erhält, bestimmt
sich aus einem Gliede der Entwickelung.

Bei der Ausführung dieser Rechnungen dienen die Entwickelungen \Go{\Here-e-3-24-11}{\S\,24, (11)},
\Weq{e-3-73-14}{14}{\begin{aligned}
A &= q^{-\frac{n-1}{24}r} \prod\limits_{1,\,\infty}^{h} \left(\frac{1+q^{n(2h-1)}}{1+q^{2h-1}}\right)^r \\
&\quad + q^{\frac{n-1}{24}r} \prod\limits_{1,\,\infty}^{h} \left(\frac{1+q^{2h-1}}{1+q^{n(2h-1)}}\right)^r \\
B &= q^{-\frac{n+1}{24}s} \prod\limits_{1,\,\infty}^{h} (1+q^{2h-1})^s (1+q^{n(2h-1)})^s \\
&\quad + \left(\frac{2}{n}\right)^{r+s} q^{\frac{n+1}{24}s} 2^s \prod\limits_{1,\,\infty}^{h} \frac{1}{(1+q^{2h-1})^s (1+q^{n(2h-1)})^s} .
\end{aligned}}

Die Formeln werden nicht immer am einfachsten, wenn $r$, $s$
möglichst klein angenommen werden, sondern es erweist sich am
zweckmäßigsten, noch die Bedingung
\Weq{e-3-73-15}{15}{\frac{(n-1)r}{12} \equiv \frac{(n+1)s}{12} \pmod{2}}
hinzuzufügen.

Wir erhalten so für die sieben ersten ungeraden Primzahlen
folgende Bestimmung von $A$ und $B$:
\[\begin{aligned}
n &= 3, & A &= \left(\frac{u}{v}\right)^6 + \left(\frac{v}{u}\right)^6, & B &= (uv)^3 - \frac{8}{(uv)^3}, \\
n &= 5, & A &= \left(\frac{u}{v}\right)^3 + \left(\frac{v}{u}\right)^3, & B &= (uv)^2 - \frac{4}{(uv)^2}, \\
n &= 7, & A &= \left(\frac{u}{v}\right)^4 + \left(\frac{v}{u}\right)^4, & B &= (uv)^3 + \frac{8}{(uv)^3}, \\
n &= 11, & A &= \left(\frac{u}{v}\right)^6 + \left(\frac{v}{u}\right)^6, & B &= uv - \frac{2}{vu}, \\
n &= 13, & A &= \frac{u}{v} + \frac{v}{u}, & B &= (uv)^6 - \frac{64}{(uv)^6}, \\
n &= 17, & A &= \left(\frac{u}{v}\right)^3 + \left(\frac{v}{u}\right)^3, & B &= (uv)^4 + \frac{16}{(uv)^4}, \\
n &= 19, & A &= \left(\frac{u}{v}\right)^2 + \left(\frac{v}{u}\right)^2, & B &= (uv)^3 - \frac{8}{(uv)^3}.
\end{aligned}\]
\NFolio{3}{263}Die Entwickelungen nach Potenzen von $q$ für $A$ und $B$ ergeben
sich aus \Go{\Here-e-3-73-14}{(14)}, soweit sie zur Rechnung gebraucht werden,
folgendermaßen:
\[\begin{aligned}
n &= 3, & A &= q^{-\frac{1}{2}}(1 - 5q \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - 5q \dots), \\
n &= 5, & A &= q^{-\frac{1}{2}}(1 - 2q \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - 2q \dots), \\
n &= 7, & A &= q^{-1}(1 - 4q \dots), \\
& & B &= q^{-1}(1 + 3q \dots), \\
n &= 11, & A &= q^{-\frac{5}{2}}(1 - 6q + 21q^2 \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - q + 2q^2 \dots), \\
n &= 13, & A &= q^{-\frac{1}{2}}(1 + 2q^2 - 2q^3 \dots), \\
& & B &= q^{-\frac{7}{2}}(1 + 6q + 15q^2 + 26q^3 \dots), \\
n &= 17, & A &= q^{-2}(1 - 3q + 6q^2 - 13q^3 + 25q^4 - 39q^5 + 76q^6 \dots), \\
& & B &= q^{-3}(1 + 4q + 6q^2 + 8q^3 + 17q^4 + 28q^5 + 54q^6 \dots), \\
n &= 19, & A &= q^{-\frac{3}{2}}(1 - 2q + 3q^2 - 5q^3 + 11q^4 - 13q^5 + 24q^6 - 28q^7 \dots), \\
& & B &= q^{-\frac{5}{2}}(1 + 3q + 3q^2 + 4q^3 + 9q^4 + 4q^5 + 39q^6 - 27q^7 \dots),
\end{aligned}\]
und daraus erhält man durch Elimination der negativen Potenzen
die gesuchten Gleichungen zwischen $A$ und $B$:
\[\begin{array}{@{}l@{\enspace}l@{\quad}l@{\quad}l@{}}
\text{I.} & n = 3, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 5, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 7, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B + 7 = 0,} \\\noalign{\vskip 5pt}
 & n = 11, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B^5 + B^3 + 2B = 0,} \\\noalign{\vskip 5pt}
 & n = 13, & \multicolumn{2}{@{}l@{}}{\displaystyle A^7 + 6A^5 + A^3 - 20A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 17, & \multicolumn{2}{@{}l@{}}{\displaystyle A^3 - B^2 + 17AB - 34A^2 + 34B + 116A} \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\qquad{}\displaystyle + 440 = 0,} \\\noalign{\vskip 5pt}
 & n = 19, & \multicolumn{2}{@{}l@{}}{\displaystyle A^5 - B^3 + 19AB^2 - 95A^2B + 109A^3} \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\qquad{}\displaystyle + 128B - 128A = 0\footnotemark{}.}
\end{array}\]
\footnotetext{Diese Gleichungen sind zuerst von Schlaefli aufgestellt (Journal für
Mathematik, Bd.~72).}

\NFolio{3}{264}Aus diesem System von Gleichungen leitet man ein zweites
und drittes her für die Funktionen $f_1$, $f_2$, indem man $\omega$ durch
$\omega + 1$ und darauf $\omega$ durch $-1:\omega$ ersetzt. Diese beiden Systeme
haben die gleiche Form, nur ist das eine Mal
\[u_1 = f_1(\omega), \qquad v_1 = \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right),\]
das andere Mal
\[u_1 = f_2(\omega), \qquad v_1 = \left(\frac{2}{\partial}\right) f_2\left(\frac{c+\partial\omega}{a}\right)\]
zu setzen. Aus den Vertauschungen \Go{\Here-e-3-73-4}{(4)} ergibt sich so:
\[
\begin{array}{@{}l@{\enspace}l@{\quad}l@{\quad}l@{}}
\text{II.} & n = 3, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^6 - \left(\frac{v_1}{u_1}\right)^6, & \displaystyle B_1 = (u_1v_1)^3 + \frac{8}{(u_1v_1)^3}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1 = 0,} \\\noalign{\vskip 5pt}
 & n = 5, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^3 - \left(\frac{v_1}{u_1}\right)^3, & \displaystyle B_1 = (u_1v_1)^2 + \frac{4}{(u_1v_1)^2}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1 = 0,} \\\noalign{\vskip 5pt}
 & n = 7, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^4 + \left(\frac{v_1}{u_1}\right)^4, & \displaystyle B_1 = (u_1v_1)^3 + \frac{8}{(u_1v_1)^3}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 - B_1 - 7 = 0,} \\\noalign{\vskip 5pt}
 & n = 11, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^6 - \left(\frac{v_1}{u_1}\right)^6, & \displaystyle B_1 = u_1v_1 + \frac{2}{u_1v_1}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1^5 + B_1^3 - 2B_1 = 0,} \\
\end{array}\]

\NextFolio{3}{265}\WSec{3}{74}{Die Form der Schlaeflischen Modulargleichungen für einen Primzahlgrad.}{Die Form der Schlaeflischen Modulargleichungen für einen Primzahlgrad.}
Die Form, die wir im vorigen Paragraphen für die zwischen
\Weq{}{1}{u=f(\omega),\qquad v=f\Bigl(\frac{c+\partial\omega}{a}\Bigr)}
bestehenden Relationen gefunden haben, läßt sich, wenigstens
wenn der Transformationsgrad eine Primzahl $p$ ist, leicht unter
ein allgemeines Gesetz bringen. Da für die Folge viel auf diese
Form ankommt, gehen wir hier noch etwas genauer darauf ein.

Die Bestimmung der Zahlen $r, s$ nach \Go{\Here-e-3-73-11}{(11)} und \Go{\Here-e-3-73-15}{(15) des
vorigen Paragraphen} hängt von dem Verhalten von $p$ gegen den
Modul 24 ab, und da wir den Fall $p=3$ ausschließen können,
so haben wir folgende Fälle:
\Weq{e-3-74-2}{2}{\begin{array}{lll}
p\equiv 1 \pmod{24} & r=1 & s=12\\
p\equiv 5 & r=3 & s=2\\
p\equiv 7 & r=4 & s=3\\
p\equiv 11 & r=6 & s=1\\
p\equiv 13 & r=1 & s=6\\
p\equiv 17 & r=3 & s=4\\
p\equiv 19 & r=2 & s=3\\
p\equiv 23 & r=12 & s=1,
\end{array}}
so daß $r+s$ stets ungerade ist und $p+1$ durch $2r$, $p-1$
durch $2s$ teilbar ist. Hiernach wird
\Weq{}{3}{\begin{aligned}
A &= \Bigl(\frac{u}{v}\Bigr)^r+\Bigl(\frac{v}{u}\Bigr)^r,\\
B &= (uv)^s+\Bigl(\frac{2}{p}\Bigr)\frac{2^s}{(uv)^s}.
\end{aligned}}

Nun wissen wir, daß die $p+1$ Größen $v$ die Wurzeln einer
irreducibeln Transformationsgleichung
\Weq{e-3-74-4}{4}{\Phi_p(v,u)=v^{p+1}+U_1v^p+\cdots U_{p+1}=0}
sind, in der die Koeffizienten $U_1\ldots, U_{p+1}$ rationale
Funktionen von $u$ sind.

Wir schließen sofort, daß es \emph{ganze} rationale Funktionen
von $u$ sind. Denn \emph{erstens} werden für $u=\infty$ die sämtlichen
Wurzeln von \Go{\Here-e-3-74-4}{(4)} unendlich, wie man erkennt, wenn man $\omega=i\infty$,
also $q=0$ werden läßt. Zweitens geht nach \Go{\Here-e-3-74-9}{(9)} des vorigen
\NFolio{3}{266}Paragraphen durch die Vertauschung $\Bigl(u,\dfrac{\sqrt2}{u}\Bigr)$ die
Gesamtheit der Wurzeln $v$ in
\[\Bigl(\frac{2}{p}\Bigr)\frac{\sqrt2}{v}\]
über. Hieraus folgt, daß für $u=0$ die sämtlichen Wurzeln $v$
in Null übergehen, also keine von ihnen unendlich wird, woraus
zu schließen ist, daß nicht nur die $U_1, U_2, \ldots U_{p+1}$
\emph{ganze} Funktionen von $u$ sind, sondern daß auch jede
von ihnen den Faktor $u$ enthalten muß.

Wir schließen nun zunächst, genau wie bei der Invariantengleichung
(\Go{\Here-s-3-69}{\S\,69}, 2., 3. und 6.), daß
\Weq{}{5}{\Phi_p(v,u)=\Phi_p(u,v),}
und daß
\Weq{}{6}{\Phi_p(v,u)=(v^p-u)(v-u^p)+p\sum\limits_{1,\,p-1}^{h,k}c_{h,k}u^hv^k,}
worin $c_{h,k}=c_{k,h}$ \emph{ganze Zahlen} sind.

Wir wollen diese Funktion in der Weise darstellen
\Weq{e-3-74-7}{7}{\Phi_p(v,u)=v^{p+1}+u^{p+1}+\sum\limits_{1,\,p}^{h,k}a_{h,k}u^hv^k,}
worin also $a_{h,k}=a_{k,h}$ ebenfalls ganze Zahlen sind, auf deren
Teilbarkeit durch $p$ es nun weiter nicht ankommt, und es ist
insbesondere $a_{p,p}=-1$. Wenn wir in der Gleichung
\[\Phi_p[f(p\,\omega), f(\omega)]=0\]
$\omega$ durch $\omega+2$ ersetzen, so ergibt sich wegen der
Irreducibilität auf Grund der Relation
\[f(\omega+2)=e^{-\frac{\pi i}{12}}f(\omega),\]
daß in \Go{\Here-e-3-74-7}{(7)} nicht \emph{alle} Glieder, sondern nur solche vorkommen,
in denen die Exponenten $h, k$ der Kongruenz
\Weq{e-3-74-8}{8}{hp+k\equiv p+1 \pmod{24}}
genügen.

Nun kennen wir noch eine weitere Eigenschaft der Funktionen
$\Phi_p(v,u)$, die sich aus der schon benutzten Vertauschung \Go{\Here-e-3-73-9}{(9)
des vorigen Paragraphen} ergibt, wo $\varrho=1$ zu setzen ist, und
die, wenn wir zur Abkürzung
\[\varepsilon=\Bigl(\frac{2}{p}\Bigr)=(-1)^{\frac{p^2-1}{8}}\]
\NFolio{3}{267}setzen, so dargestellt werden kann:
\Weq{e-3-74-9}{9}{\Phi_p(v,u)=\Bigl(\frac{uv}{\sqrt2}\Bigr)^{p+1}\Phi_p\Bigl(\frac{\varepsilon\sqrt2}{v},\frac{\sqrt2}{u}\Bigr).}

Hieraus schließt man auf die Relationen
\Weq{}{10}{\varepsilon^h2^{\frac{h+k-p-1}{2}}a_{p+1-h,\,p+1-k}=a_{h,k}, \qquad a_{h,k}=a_{k,h}.\Sic{3x601}}

Wenn wir also in \Go{\Here-e-3-74-7}{(7)} die Glieder mit gleichen Koeffizienten
$a_{h,k}$ zusammenfassen, so können wir uns auf die Annahme
beschränken, daß $h\geqq k$, $h+k\geqq p+1$ sei, und es ergibt
sich $\Phi_p$, von den beiden Gliedern $v^{p+1}, u^{p+1}$ abgesehen,
als ein Aggregat von Gliedern von den folgenden beiden Formen
(wenn noch berücksichtigt wird, daß wegen \Go{\Here-e-3-74-8}{(8)} $\varepsilon^h=\varepsilon^k$ ist):
\Weq{e-3-74-11}{11}{\begin{aligned}
&v^hu^k+v^ku^h+\varepsilon^h2^{\frac{h+k-p-1}{2}}\bigl(u^{p+1-h}v^{p+1-k}+u^{p+1-k}v^{p+1-h}\bigr)=\\
&\underset{h>k}{(uv)^{\frac{p+1}{2}}}\left[\Bigl(\frac{v}{u}\Bigr)^{\frac{h-k}{2}}+\Bigl(\frac{u}{v}\Bigr)^{\frac{h-k}{2}}\right]\left[(uv)^{\frac{h+k-p-1}{2}}+\frac{\varepsilon^h2^{\frac{h+k-p-1}{2}}}{(uv)^{\frac{h+k-p-1}{2}}}\right].
\end{aligned}}
\Weq{e-3-74-12}{12}{\Tight \begin{aligned}
&v^hu^h+\varepsilon^h2^{h-\frac{p+1}{2}}(uv)^{p+1-h}\\
&=(uv)^{\frac{p+1}{2}}\left[(uv)^{h-\frac{p+1}{2}}+\frac{\varepsilon^h2^{h-\frac{p+1}{2}}}{(uv)^{h-\frac{p+1}{2}}}\right].
\end{aligned}}
Die Koeffizienten dieser Glieder in $\Phi_p$ sind ganze Zahlen.

Nun ergibt sich aus \Go{\Here-e-3-74-8}{(8)}:
\[\begin{aligned}
(h-k)&\equiv (h-1)(p+1)\\
h+k-p-1&\equiv -h(p-1)
\end{aligned} \pmod{24},\]
und daher ist $h-k$ durch $2r$, $h+k-p-1$ (worin $h$ auch
$=k$ sein kann) durch $2s$ teilbar [\Go{\Here-e-3-74-2}{\S\,74, (2)}].

Setzen wir daher
\[\frac{h-k}{2}=r\alpha, \qquad \frac{h+k-p-1}{2}=s\beta,\]
so sind $\alpha$ und $\beta$ positive ganze Zahlen, die zwischen
den Grenzen
\Weq{}{13}{0\leqq\alpha<\frac{p+1}{2r}, \qquad 0\leqq\beta\leqq\frac{p+1}{2s},\Sic{3x602}}
liegen, und überdies ergibt die aus \Go{\Here-e-3-74-8}{(8)} folgende Kongruenz
$-h(p-1)\equiv 2s\beta \pmod{24}$, daß wenigstens in den
Fällen, wo $\varepsilon=-1$ ist, $h\equiv\beta \pmod{2}$
[\Go{\Here-e-3-74-2}{\S\,74, (2)}], also stets $\varepsilon^h=\varepsilon^\beta$.

\NFolio{3}{268}Demnach wird \Go{\Here-e-3-74-11}{(11)}
\[(uv)^{\frac{p+1}{2}}\left[\Bigl(\frac{v}{u}\Bigr)^{r\alpha}+\Bigl(\frac{u}{v}\Bigr)^{r\alpha}\right]\left[(uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\right],\]
und \Go{\Here-e-3-74-12}{(12)}
\[(uv)^{\frac{p+1}{2}}\left[(uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\right].\]

Nun gelten die bekannten Formeln, wenn $x, \gamma$ beliebige
Größen sind und
\[x+\frac{\gamma}{x}=y\]
gesetzt wird,
\[x^2+\frac{\gamma^2}{x^2}=y^2-2\gamma, \qquad x^3+\frac{\gamma^3}{x^3}=y^3-3\gamma y,\ \ldots,\]
\[\Tight \Bigl(x^n+\frac{\gamma^n}{x^n}\Bigr)\Bigl(x+\frac{\gamma}{x}\Bigr)=x^{n+1}+\frac{\gamma^{n+1}}{x^{n+1}}+\gamma\Bigl(x^{n-1}+\frac{\gamma^{n-1}}{x^{n-1}}\Bigr),\]
woraus man durch den Schluß\ von $n$ auf $n+1$ erkennt, daß
\[x^n+\frac{\gamma^n}{x^n}\]
sich für jedes beliebige $n$ als ganze rationale Funktion $n$ten
Grades von $y$ darstellen läßt, die, wenn $\gamma$ eine ganze
Zahl ist, ganzzahlige Koeffizienten hat, deren höchster $=1$ ist.

Die beiden Größen
\[\Bigl(\frac{v}{u}\Bigr)^{r\alpha}+\Bigl(\frac{u}{v}\Bigr)^{r\alpha} \qquad \text{und} \qquad (uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\]
können also in dieser Weise als ganze rationale Funktionen von
$A$ und $B$ der Grade $\alpha$ und $\beta$ dargestellt werden, und
wir finden, wenn wir noch das dem Werte $\beta=\dfrac{p-1}{2s}$
entsprechende Glied, das den Koeffizienten $-1$ hat, absondern und
mit $c_{\alpha,\beta}$ ganzzahlige Koeffizienten bezeichnen:
\Weq{e-3-74-14}{14}{\frac{\Phi_p(u,v)}{(uv)^{\frac{p+1}{2}}}=A^{\frac{p+1}{2r}}-B^{\frac{p-1}{2s}}+\sum\limits^{\alpha,\beta}c_{\alpha,\beta}A^\alpha B^\beta,}
worin $\alpha$ und $\beta$ an die Grenzen
\[0\leqq\alpha<\frac{p+1}{2r}, \qquad 0\leqq\beta<\frac{p-1}{2s}\]
gebunden sind. Dies ist die Form, die wir \Go{\Here-s-3-73}{im vorigen Paragraphen}
den Modulargleichungen bis $p=19$ gegeben haben.
\NFolio{3}{269}Es ist noch zu erwähnen, daß die in \Go{\Here-s-3-69}{\S\,69}, 4., 5. für die Invariantengleichung bei zusammengesetztem Transformationsgrade durchgeführte Betrachtung unverändert auch für die Schlaeflischen Modulargleichungen gilt, woraus wir schließen können, daß alle diese Gleichungen rationale Zahlenkoeffizienten haben.

\WSec{3}{75}{Die irrationalen Formen der Modulargleichungen.}{Die irrationalen Formen der Modulargleichungen.}
Den Transformationsgleichungen lassen sich durch Anwendung desselben Verfahrens weit einfachere Formen geben. Die Gleichungsformen, mit denen wir uns jetzt beschäftigen werden, enthalten die drei Funktionen $f$, $f_1$, $f_2$ zugleich; da man aber nach \Go{\Here-e-3-34-11}{\S\,34, (11)}, \Go{\Here-e-3-34-12}{(12)} zwei dieser Funktionen durch die dritte ausdrücken kann, so lassen sich zwei von ihnen eliminieren, und man kann so zu den Gleichungen \Go{\Here-s-3-74}{des vorigen Paragraphen} gelangen. Wenn man für $f_1$, $f_2$ die Ausdrücke durch $f$, oder für die drei Funktionen $f$, $f_1$, $f_2$ die Ausdrücke durch $k^2$ einsetzt, so kommen Wurzelzeichen vor, woraus sich der Name dieser Gleichungen erklärt.

Wir setzen wie oben
\Weq{e-3-75-1}{1}{\begin{aligned}
u &= f(\omega), & v &= f\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u_1 &= f_1(\omega), & v_1 &= \Bigl(\frac{2}{a}\Bigr) f_1\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u_2 &= f_2(\omega), & v_2 &= \Bigl(\frac{2}{\partial}\Bigr) f_2\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u\,u_1\,u_2 &= \sqrt{2}, & v\,v_1\,v_2 &= \Bigl(\frac{2}{n}\Bigr)\sqrt{2},
\end{aligned}}
und erhalten folgende zusammengehörige Vertauschungen:
\Weq{e-3-75-2}{2}{\begin{array}{llll}
\omega, & uv, & u_1v_1, & u_2v_2,\\
-\dfrac{1}{\omega}, & \varrho\,uv, & \varrho\,u_2v_2, & \varrho\,u_1v_1,\\
\omega+1, & e^{-\frac{(n+1)\pi i}{24}}\sigma\,u_1v_1, & e^{-\frac{(n+1)\pi i}{24}}\sigma\,uv, & e^{\frac{(n+1)\pi i}{12}}\sigma\,u_2v_2,
\end{array}}
worin $\varrho$, $\sigma$ die oben [\Go{\Here-e-3-73-4}{\S\,73, (4)}] definierten dritten Einheitswurzeln sind.

Wir unterscheiden drei verschiedene Fälle nach dem Verhalten von $n$ zum Modul 8.

1. $n+1\equiv 0$, (mod 8).

\NFolio{3}{270}Wir setzen
\Weq{e-3-75-3}{3}{\begin{aligned}
2A &= uv + (-1)^{\frac{n+1}{8}}(u_1v_1+u_2v_2),\\
B &= uvu_1v_1 + uvu_2v_2 + (-1)^{\frac{n+1}{8}}u_1v_1u_2v_2\\
&= \frac{2}{u_1v_1} + \frac{2}{u_2v_2} + (-1)^{\frac{n+1}{8}}\frac{2}{uv},
\end{aligned}}
so daß sich die zusammengehörigen Vertauschungen ergeben
\Weq{}{4}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho\,A, & \varrho^2 B,\\
\omega+1, & e^{\frac{\pi i(n+1)}{12}}\sigma\,A, & e^{-\frac{\pi i(n+1)}{12}}\sigma^2 B.
\end{array}}

Ein Produkt von der Form $A^h B^k$ nimmt also durch die beiden Vertauschungen
\[\Bigl(\omega, -\frac{1}{\omega}\Bigr), \quad (\omega, \omega+1)\]
die Faktoren an
\[\varrho^{h-k}, \quad e^{(h-k)\frac{(n+1)\pi i}{12}}\sigma^{h-k},\]
die $=1$ sind, wenn $n+1$ durch 3 teilbar ist. Wir bilden also jetzt mit numerischen Koeffizienten $M_{h,k}$ Funktionen der Form
\Weq{e-3-75-5}{5}{\Phi_{a,c,\partial} = \sum\,M_{h,k}A^h B^k,}
worin, wenn $n \equiv 0$ oder $\equiv 1 \pmod{3}$ ist, $h$ und $k$ nur solche (ganzzahlige) Werte annehmen dürfen, deren Differenzen $h-k$ bei der Teilung mit 3 denselben Rest lassen, wenn aber $n \equiv -1 \pmod{3}$ dieser Beschränkung nicht unterworfen sind. Eine solche Funktion selbst, oder wenigstens ihre dritte Potenz genügt also einer Transformationsgleichung erster Stufe. Sie bleibt außerdem für alle endlichen Werte von $j(\omega)$ endlich und ist folglich eine \emph{ganze} algebraische Funktion von $j(\omega)$. [Die Transformation zweiter Ordnung $\begin{pmatrix} 1, & 1\\ -1, & 1 \end{pmatrix}$ braucht hier nicht zugezogen zu werden, da der Inbegriff der $\Phi_{a,c,\partial}$ schon bei der Substitution $(\omega, \omega+1)$, nicht erst bei $(\omega, \omega+2)$ ungeändert bleibt. Vgl. die Bemerkung am Anfang des \Go{\Here-s-3-73}{\S\,73}.]

Wenn wir also die Konstanten in $\Phi_{a,c,\partial}$ so bestimmen, daß in den Entwickelungen dieser Funktionen keine negativen Potenzen von $q$ vorkommen, so müssen die sämtlichen $\Phi_{a,c,\partial}$ einer und derselben Konstanten gleich sein.

\NFolio{3}{271}Zur Erreichung dieses Zieles genügt es auch hier, wenn $n$ keinen quadratischen Teiler hat, daß $\Phi_{a,0,\partial}$, und wenn $n$ eine Primzahl ist, wenn $\Phi_{1,0,n}$ für $q=0$ endlich bleibt.

Bei diesen Rechnungen machen wir Gebrauch von den Entwickelungen:
\Weq{}{6}{\begin{aligned}
uv &= q^{-\frac{n+1}{24}}\prod(1+q^{n(2h+1)})(1+q^{2h+1}),\\
u_1v_1 &= q^{-\frac{n+1}{24}}\prod(1-q^{n(2h+1)})(1-q^{2h+1}),\\
u_2v_2 &= 2q^{\frac{n+1}{12}}\prod(1+q^{2hn})(1+q^{2h}),
\end{aligned}}
woraus durch Entwickelung nach Potenzen $q$\Sic{3x603}:
\Weq{}{7}{\begin{aligned}
uv &= q^{-\frac{n+1}{24}}(1+q+q^3+q^4+q^5+q^6+q^7+2q^8\dots),\\
u_1v_1 &= q^{-\frac{n+1}{24}}(1-q-q^3+q^4-q^5+q^6-q^7+2q^8\dots),\\
u_2v_2 &= 2q^{\frac{n+1}{12}}(1+q^2+q^4+2q^6+2q^8+\cdots).
\end{aligned}}

Die letzteren Formeln sind richtig für $n>7$ (für $n=3,5,7$ sind die Glieder von $q^3, q^5, q^7$ an zu modifizieren). Für $n=7$, $n=23$ zeigen diese Ausdrücke, daß $A$ selbst für $q=0$ endlich bleibt, woraus für diese Fälle die Gleichungen folgen:
\Weq{e-3-75-8}{8}{\begin{aligned}
n&=7, & A&=0,\\
n&=23, & A&=1.
\end{aligned}}

Durch einfache Rechnung findet man ferner noch:
\Weq{e-3-75-9}{9}{\begin{aligned}
n&=31, & (A^2-B)^2-A&=0,\\
n&=47, & A^2-A-B&=2,\\
n&=71, & A^3-4A^2+2A-B&=1.
\end{aligned}}

Nicht ganz so einfach gestaltet sich die Rechnung für ein zusammengesetztes $n$. So muß man z.\,B. für $n=15$ die Bedingung der Endlichkeit für $q=0$ nicht nur für $\Phi_{1,0,15}$, sondern auch für $\Phi_{3,0,5}$ berücksichtigen. Diese beiden aber genügen. Man erhält so:
\Weq{e-3-75-10}{10}{n=15, \quad A^3-AB+1=0.}

2. Ist $n \equiv 3 \pmod{8}$, so sind dieselben Schlüsse zu ziehen, wenn wir setzen:
\Weq{}{11}{\begin{aligned}
4A &= u^2v^2 - u_1^2v_1^2 - u_2^2v_2^2,\\
B &= u^2v^2u_1^2v_1^2 + u^2v^2u_2^2v_2^2 - u_1^2v_1^2u_2^2v_2^2,
\end{aligned}}
\NFolio{3}{272}für die man aus \Go{\Here-e-3-75-2}{(2)} die zusammengehörigen Vertauschungen erhält:
\Weq{}{12}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho^2 A, & \varrho B,\\
\omega+1, & e^{\frac{(n+1)\pi i}{6}}\sigma^2 A, & e^{-\frac{(n+1)\pi i}{6}}\sigma B,
\end{array}}
und hieraus leitet man in der gleichen Weise die Gleichungen ab:
\Weq{e-3-75-13}{13}{\begin{aligned}
n&=3, & A&=0,\\
n&=11, & A&=1,\\
n&=19, & A^5-7A^2-B&=0.
\end{aligned}}

3. Ist $n \equiv 1 \pmod{4}$, so kann man ebenso verfahren mit den Funktionen
\Weq{}{14}{\begin{aligned}
8A &= u^4v^4 - u_1^4v_1^4 - u_2^4v_2^4,\\
B &= u^4v^4u_1^4v_1^4 + u^4v^4u_2^4v_2^4 - u_1^4v_1^4u_2^4v_2^4,
\end{aligned}}
für die man die zusammengehörigen Vertauschungen erhält:
\Weq{}{15}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho\,A, & \varrho^2 B,\\
\omega+1, & e^{\frac{(n+1)\pi i}{3}}\sigma\,A, & e^{-\frac{(n+1)\pi i}{3}}\sigma^2 B.
\end{array}}

Nur der erste Fall $n=5$ führt hier zu einem einfachen Resultat:
\Weq{}{16}{n=5, \quad A=1.}

Für $n=5$ läßt sich noch eine einfachere Form der Transformationsgleichung gewinnen.

Wenn wir nämlich auf die drei Funktionen
\Weq{}{17}{w = \frac{u_1^2v_2^2+u_2^2v_1^2}{uv}, \quad w_1 = \frac{u_2^2v^2-v_2^2u^2}{u_1v_1}, \quad w_2 = \frac{u_1^2v^2-v_1^2u}{u_2v_2}\Sic{3x604}}
die Substitutionen $\bigl(\omega, -\frac{1}{\omega}\bigr)$, $(\omega, \omega+1)$ anwenden, so ergeben sich unter der Voraussetzung $n \equiv 5 \pmod{8}$ die zusammengehörigen Vertauschungen:
\[\begin{array}{llll}
\omega, & w, & w_1, & w_2,\\
-\dfrac{1}{\omega}, & w, & w_2, & w_1,\\
\omega+1, & e^{-\frac{\pi i}{24}(n-5)}w_1, & e^{-\frac{\pi i}{24}(n-5)}w, & e^{\frac{\pi i}{12}(n-5)}w_2.
\end{array}\]

\NFolio{3}{273}Setzt man also
\[\begin{aligned}
A &= w^2 + w_1^2 + w_2^2,\\
B &= w^2w_1^2 + w^2w_2^2 + w_1^2w_2^2,\\
C &= w\,w_1\,w_2,
\end{aligned}\]
so erhält man
\[\begin{array}{cccc}
\omega, & A, & B, & C, \\
-\dfrac{1}{\omega}, & A, & B, & C, \\
\omega+1, & e^{-\frac{\pi i}{12}(n-5)}A, & e^{-\frac{\pi i}{6}(n-5)}B, & C,
\end{array}\]
so daß zwei dieser Funktionen ebenso wie oben $A$ und $B$ benutzt
werden können. Für $n=5$ zeigt sich aber, daß in den Entwickelungen
von $w$, $w_1$, $w_2$ nach Potenzen von $q$ keine negativen
Potenzen vorkommen und daß also $A$, $B$, $C$ und mithin auch
$w$, $w_1$, $w_2$ selbst konstant sind.

Es läßt sich also die Modulargleichung für $n=5$ in jeder
der drei Formen aufstellen:
\Weq{e-3-75-18}{18}{\begin{aligned}
u_1^2v_2^2 + u_2^2v_1^2 &= 2uv,\\
u_2^2v^2 - v_2^2u^2 &= 2u_1v_1,\\
u_1^2v^2 - v_1^2u^2 &= 2u_2v_2.
\end{aligned}}

Diese Gleichungen lassen sich auch aus der von Jacobi
(Fund. art.~30, gesammelte Werke, Bd.~1, S.~123) gegebenen herleiten.

Wir schließen diese Betrachtungen, indem wir in den einfachsten
Fällen die \emph{Jacobischen Modulargleichungen} aus diesen irrationalen
Formen ableiten.

Wir setzen [vgl. \Go{\Here-e-3-54-3}{\S\,54, (3)}]:
\[\begin{aligned}
\frac{u_2}{u} = x = \sqrt[4]{\varkappa}, &\qquad \frac{u_1}{u} = x' = \sqrt[4]{\varkappa'},\\[6pt]
\frac{v_2}{v} = y = \sqrt[4]{\lambda}, &\qquad \frac{v_1}{v} = y' = \sqrt[4]{\lambda'},
\end{aligned}\]
und eliminieren mittels der Relationen
\Weq{e-3-75-19}{19}{\begin{aligned}
x^8 + x'^8 &= 1, & xx' &= \frac{\sqrt{2}}{u^3}\\
y^8 + y'^8 &= 1, & yy' &= \frac{\sqrt{2}}{v^3}
\end{aligned}
\Sic{3x605}}
die Größen $u$ und $v$.

\NFolio{3}{274}Für $n=3$ erhält man aus \Go{\Here-e-3-75-13}{(13)}:
\Weq{}{20}{x^2y^2 + x'^2y'^2 = 1,}
eine Form der Modulargleichung, die von Legendre herrührt.

Daraus, indem man für $x'$, $y'$ aus \Go{\Here-e-3-75-19}{(19)} die Werte setzt,
\[x^8 + y^8 = 4x^2y^2 - 6x^4y^4 + 4x^6y^6,\]
oder
\[(x^4 - y^4)^2 = 4(xy - x^3y^3)^2\]
und indem man hieraus die Wurzel zieht und das Vorzeichen
durch $q=0$ bestimmt, findet man:
\Weq{}{21}{x^4 - y^4 = 2xy - 2x^3y^3, \qquad (n=3),
\Sic{3x606}}
was, abgesehen von dem dort nicht näher erklärten Vorzeichen
von $\sqrt[4]{\lambda}$, mit \Go{\Here-e-3-10-12}{\S\,10, (12)} übereinstimmt.

Für $n=5$ folgt aus der zweiten Gleichung \Go{\Here-e-3-75-18}{(18)}:
\[(x^2 - y^2)^3 = 4xy\,x'^4y'^4,
\Sic{3x607}\]
und daraus durch Quadrieren
\[(x^2 - y^2)^6 = 16x^2y^2(1 - x^8 - y^8 + x^8y^8),\]
was leicht in die Form gebracht wird
\[(x^2 - y^2)^2\bigl[(x^2 - y^2)^2 + 8x^2y^2\bigr]^2 = 16x^2y^2(1 - x^4y^4)^2.\]

Zieht man hieraus die Wurzel, so folgt, wie oben:
\Weq{}{22}{x^6 - y^6 - 4xy(1 - x^4y^4) + 5x^2y^2(x^2 - y^2) = 0 \quad (n=5).
\Sic{3x608}}

Für $n=7$ erhält man, ohne Wurzelziehen, aus \Go{\Here-e-3-75-8}{(8)}:
\Weq{}{23}{xy + x'y' = 1,}
und daraus:
\Weq{}{24}{\begin{aligned}
x^8 + y^8 - 8xy(1 + x^6y^6) &+ 28x^2y^2(1 + x^4y^4)\\
- 56x^3y^3(1 + x^2y^2) &+ 70x^4y^4 = 0 \qquad (n=7).
\end{aligned}}

\WSec{3}{76}{Zusammengesetzte Transformationsgrade.}{Zusammengesetzte Transformationsgrade.}
Ist der Transformationsgrad eine zusammengesetzte Zahl, so
kann man noch einfachere Transformationsgleichungen aufstellen
als die, die man auf dem Wege des vorigen Paragraphen gewinnt.

Wir führen diese Betrachtungen hier nur in den einfachsten
Fällen durch.

Der ungerade Transformationsgrad $n$ sei in zwei Faktoren
zerlegt
\Weq{}{1}{n = n'n'',}
die zueinander relativ prim sind.

\NFolio{3}{275}Es lassen sich dann jeder Transformation $n$ten Grades von
der Form
\Weq{e-3-76-2}{2}{\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}}
je eine und nur eine Transformation der Grade $n'$, $n''$:
\Weq{e-3-76-3}{3}{\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}, \quad
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}}
zuordnen, die durch folgende Bedingungen bestimmt sind:
\Weq{e-3-76-4}{4}{\begin{aligned}
a &= a'a'', & \partial &= \partial'\partial'',\\
\partial''c' &\equiv c \pmod{a'}, & \partial'c'' &\equiv c \pmod{a''},
\end{aligned}}
und umgekehrt folgt aus jedem Paar Transformationen von der
Form \Go{\Here-e-3-76-3}{(3)} nach \Go{\Here-e-3-76-4}{(4)} eine und nur eine Transformation \Go{\Here-e-3-76-2}{(2)}. Nach
\Go{\Here-e-3-76-4}{(4)} sind nämlich zunächst $\partial'$, $\partial''$ bestimmt als die größten gemeinschaftlichen
Teiler von $\partial$ mit $n'$ und $n''$, und darauf wird $c'$ nach
dem Modul $a'$, $c''$ nach dem Modul $a''$ bestimmt aus den beiden
letzten Kongruenzen \Go{\Here-e-3-76-4}{(4)}.

Es kommt nun vor allem darauf an, zu zeigen, daß die
Kongruenzen \Go{\Here-e-3-76-4}{(4)} erhalten bleiben, wenn die Transformationen \Go{\Here-e-3-76-2}{(2)}
und \Go{\Here-e-3-76-3}{(3)} nach \Go{\Here-e-3-69-8}{\S\,69, (8)} bis \Go{\Here-e-3-69-12}{(12)} durch die beiden linearen Transformationen
\[(\omega, \omega+1), \quad \left(\omega, -\frac{1}{\omega}\right)\]
umgeformt werden.

Wir setzen nach den erwähnten Formeln:
\Weq{}{5}{\begin{aligned}
\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda, & 1 \end{pmatrix}
\begin{pmatrix} a, & 0\\ c_1, & \partial \end{pmatrix}\\
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda', & 1 \end{pmatrix}
\begin{pmatrix} a', & 0\\ c_1', & \partial' \end{pmatrix}\\
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda'', & 1 \end{pmatrix}
\begin{pmatrix} a'', & 0\\ c_2'', & \partial'' \end{pmatrix}.
\end{aligned}
\Sic{3x609}}
\Weq{e-3-76-6}{6}{\Tight \begin{aligned}
\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}
\begin{pmatrix} a_2, & 0\\ c_2, & \partial_2 \end{pmatrix}\\
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha', & \beta'\\ \gamma', & \delta' \end{pmatrix}
\begin{pmatrix} a_2', & 0\\ c_2', & \partial_2' \end{pmatrix}\\
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha'', & \beta''\\ \gamma'', & \delta'' \end{pmatrix}
\begin{pmatrix} a_2'', & 0\\ c_2'', & \partial_2'' \end{pmatrix}.
\end{aligned}}

\NFolio{3}{276}Es folgt zunächst aus \Go{\Here-e-3-69-9}{\S\,69, (9)}:
\[c_1 \equiv c+\partial \pmod{a}, \quad c_1' \equiv c'+\partial' \pmod{a'}, \quad c_1'' \equiv c''+\partial'' \pmod{a''},\]
woraus, nach \Go{\Here-e-3-76-4}{(4)}
\[\begin{aligned}
\partial''c_1' &\equiv \partial''c' + \partial \equiv c_1 \pmod{a'}\\
\partial'c_1'' &\equiv \partial'c'' + \partial \equiv c_1 \pmod{a''}
\end{aligned}\]
in Übereinstimmung mit den Kongruenzen \Go{\Here-e-3-76-4}{(4)}.

Für die Zusammensetzung \Go{\Here-e-3-76-6}{(6)} ergibt sich nach \Go{\Here-e-3-69-12}{\S\,69, (12)}, daß
$\partial_2$, $\partial_2'$, $\partial_2''$ die größten gemeinschaftlichen Teiler von $a,c$;
$a',c'$; $a'',c''$ sind; weil aber $\partial''$ relativ prim zu $a'$, und
$\partial''c' \equiv c \pmod{a'}$ ist, so ist auch $\partial_2'$ der größte gemeinschaftliche
Teiler von $a'$ und $c$ und aus den gleichen Gründen $\partial_2''$ der größte
gemeinschaftliche Teiler von $a''$ und $c$, woraus man schließt, da
$a'$, $a''$ relativ prim sind:
\[\partial_2 = \partial_2'\partial_2'', \qquad a_2 = a_2'a_2''.\]

Ferner ist nach \Go{\Here-e-3-69-11}{\S\,69, (11)}, \Go{\Here-e-3-69-12}{(12)}, \Go{\Here-e-3-69-13}{(13)}:
\[\begin{aligned}
\partial_2 &= \alpha c - \gamma a, & c_2 &= -\partial\alpha,\\
\partial_2' &= \alpha'c' - \gamma'a', & c_2' &= -\partial'\alpha',
\end{aligned}\]
also nach \Go{\Here-e-3-76-4}{(4)}:
\[\partial_2c_2' - c_2\partial_2' \equiv \alpha\alpha'(\partial c' - c\partial') \equiv 0 \pmod{n'},\]
folglich auch
\[\partial_2''c_2' - c_2 \equiv 0 \pmod{a_2'},\]
in Übereinstimmung mit \Go{\Here-e-3-76-4}{(4)}, und ebenso folgt:
\[\partial_2'c_2'' - c_2 \equiv 0 \pmod{a_2''},\]
wodurch also der Beweis geführt ist, daß die durch \Go{\Here-e-3-76-4}{(4)} ausgedrückte
Zusammengehörigkeit der Transformationen
\[\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}, \quad
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}, \quad
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}\]
durch Anwendung irgend einer \emph{linearen} Transformation auf $\omega$
nicht gestört wird. Da wir hier $n$ als ungerade voraussetzen, so
können wir immer $c$, $c'$, $c''$ durch 16 teilbar annehmen; und wenn $n$
und folglich auch $n'$, $n''$ durch 3 unteilbar sind, so können $c$, $c'$, $c''$
auch durch 3 teilbar angenommen werden. Ist aber $n$ durch 3
teilbar, so wird von den beiden Faktoren $n'$, $n''$ der eine, etwa $n''$,
durch 3 teilbar sein, der andere, $n'$, nicht. Es kann dann $c'$
noch durch 3 teilbar vorausgesetzt werden, nicht aber $c$ und $c''$.
In diesem Falle soll die Abhängigkeit des $c''$ von $c$ noch näher
bestimmt werden durch die Kongruenz
\Weq{e-3-76-7}{7}{\partial'c'' \equiv c \pmod{3a''}.}

\NFolio{3}{277}Eine Lösung dieser Kongruenz kann man immer aus einer Lösung der
Kongruenz \Go{\Here-e-3-76-4}{(4)} $\partial' c'' \equiv c \pmod{a''}$ herleiten, indem
man zu $c''$ ein Vielfaches von $a''$ hinzufügt.

Die Kongruenz \Go{\Here-e-3-76-7}{(7)} hat dann nach \Go{\Here-e-3-69-9}{\S\,69, (9)} bis \Go{\Here-e-3-69-13}{(13)} zur Folge:
\Weq{e-3-76-8}{8}{\lambda \equiv n'\lambda'' \pmod{3},}
\Weq{e-3-76-9}{9}{\Tight 
\begin{array}{ll}
\alpha \equiv \alpha''\partial'\partial_2', & \beta \equiv \beta''a'\partial_2' \\
\gamma \equiv \gamma''a'\partial_2', & \delta \equiv \delta''\partial'\partial_2'
\end{array} \pmod{3}.}

Es mögen nun $v', v_1', v_2'; v'', v_1'', v_2''$ dieselbe Bedeutung für die
Zahlen $n', n''$ haben, welche den $v, v_1, v_2$ in \Go{\Here-e-3-73-3}{\S\,73, (3)} für die Zahl
$n$ gegeben war, nämlich:
\[v' = f\left(\frac{c' + \partial'\omega}{a'}\right), \qquad
v'' = f\left(\frac{c'' + \partial''\omega}{a''}\right),\]
\Weq{}{10}{\Tight \begin{array}{ll}
v_1' = \left(\dfrac{2}{a'}\right) f_1\left(\dfrac{c' + \partial'\omega}{a'}\right), &
v_1'' = \left(\dfrac{2}{a''}\right) f_1\left(\dfrac{c'' + \partial''\omega}{a''}\right), \\[2ex]
v_2' = \left(\dfrac{2}{\partial'}\right) f_2\left(\dfrac{c' + \partial'\omega}{a'}\right), &
v_2'' = \left(\dfrac{2}{\partial''}\right) f_2\left(\dfrac{c'' + \partial''\omega}{a''}\right).
\end{array}}

Wir wenden die Vertauschungstabelle \Go{\Here-e-3-73-4}{(4), \S\,73} auf diese Funktionen an.
Da $n'$ unter allen Umständen durch 3 unteilbar ist, so sind die
kubischen Einheitswurzeln $\varrho', \sigma' = 1$ zu setzen, während
infolge der Kongruenzen \Go{\Here-e-3-76-8}{(8)}, \Go{\Here-e-3-76-9}{(9)}:
\Weq{}{11}{\varrho'' = \varrho^{n'}, \quad \sigma'' = \sigma^{n'}}
wird. Wir erhalten hiernach folgende zusammengehörige Vertauschungen:
\Weq{e-3-76-12}{12}{\begin{array}{llll}
\omega, & v', & v_1', & v_2', \\
-\dfrac{1}{\omega}, & v', & v_2', & v_1', \\
\omega+1, & e^{-\frac{n'\pi i}{24}}v_1', & e^{-\frac{n'\pi i}{24}}v', & e^{\frac{n'\pi i}{12}}v_2', \\
\hline
\omega, & v'', & v_1'', & v_2'', \\
-\dfrac{1}{\omega}, & \varrho^{n'}v'', & \varrho^{n'}v_2'', & \varrho^{n'}v_1'', \\
\omega+1, & \sigma^{n'}e^{-\frac{n''\pi i}{24}}v_1'', & \sigma^{n'}e^{-\frac{n''\pi i}{24}}v'', & \sigma^{n'}e^{\frac{n''\pi i}{12}}v_2'',
\end{array}}
die zusammen mit den Vertauschungen \Go{\Here-e-3-73-4}{(4), \S\,73} gelten.

Wir unterscheiden jetzt zwei Fälle.

1. Wenn
\Weq{}{13}{(n'+1)(n''+1) = 8\mu \equiv 0 \pmod{8}}
\NFolio{3}{278}ist, so setzen wir
\Weq{}{14}{U = uvv'v'', \quad U_1 = u_1v_1v_1'v_1'', \quad U_2 = u_2v_2v_2'v_2'',}
\Weq{}{15}{\Tight \begin{array}{rl}
2A & = U + (-1)^\mu(U_1+U_2), \\
B & = UU_1 + UU_2 + (-1)^\mu U_1U_2, \\
& = \dfrac{4}{U_1} + \dfrac{4}{U_2} + (-1)^\mu\dfrac{4}{U}.
\end{array}}

Aus \Go{\Here-e-3-76-12}{(12)} und \Go{\Here-e-3-73-4}{\S\,73, (4)} erhalten wir dann folgende zusammengehörige
Vertauschungen:
\Weq{e-3-76-16}{16}{\begin{array}{lll}
\omega, & A, & B, \\
-\dfrac{1}{\omega}, & \varrho^{n'+1}A, & \varrho^{-(n'+1)}B, \\
\omega+1, & \sigma^{n'+1}e^{\frac{2\mu\pi i}{3}}A, & \sigma^{-(n'+1)}e^{-\frac{2\mu\pi i}{3}}B.
\end{array}}

Wir wenden unser Prinzip zur Herleitung von Modulargleichungen auf
diese Funktionen an und bemerken dazu noch folgendes:

Die in \Go{\Here-e-3-76-16}{(16)} vorkommenden dritten Einheitswurzeln sind $=1$, wenn
entweder $n$ durch 3 unteilbar und $\mu$ durch 3 teilbar ist, oder $n''$
durch 3 teilbar ist und $n'$ den Rest 2 läßt. In diesen Fällen ist jede
rationale Funktion von $A$ und $B$ Wurzel einer Transformationsgleichung.
In den anderen Fällen kommt diese Eigenschaft dem Kubus einer solchen
rationalen Funktion von $A$ und $B$ zu, bei denen die Differenzen der
Exponenten sämtlicher Glieder einander nach dem Modul 3 kongruent sind.

Sind diese rationalen Funktionen \emph{ganze} Funktionen und sind
außerdem ihre sämtlichen Werte für $q = 0$ endlich, so müssen sie einer
Konstanten gleich sein, und dadurch gewinnen wir Transformationsgleichungen.

Sind $n', n''$ Primzahlen, so genügt es auch hier (vgl. \Go{\Here-s-3-72}{\S\,72})\Sic{3x610}, wenn die
negativen Potenzen von $q$ in der Entwickelung einer solchen Funktion
nach steigenden Potenzen von $q$ in dem einen Hauptfall wegfallen,
nämlich in dem, wo
\[
,\]
also
\[U = f(\omega)f(n'\omega)f(n''\omega)f(n'n''\omega);\]
\NFolio{3}{279}denn aus der Entwickelung für diesen einen Fall kann man die
Entwickelungen für die übrigen Fälle herleiten, indem man $\omega$
ersetzt durch
\Weq{e-3-76-17}{17}{\dfrac{\omega}{n}, \quad \dfrac{\omega}{n'}, \quad \dfrac{\omega}{n''}}
und dann noch $\omega$ um ganze Zahlen vermehrt, wodurch keine negativen
Potenzen von $q$ neu eingeführt werden können.

Für die Durchführung der Rechnung bedient man sich der Entwickelungen
\Weq{}{18}{\begin{array}{l}
U = q^{-\frac{(n'+1)(n''+1)}{24}} \times
\prod(1+q^{2h-1})(1+q^{(2h-1)n'})(1+q^{(2h-1)n''})(1+q^{(2h-1)n}) \\
U_1 = q^{-\frac{(n'+1)(n''+1)}{24}} \times
\prod(1-q^{2h-1})(1-q^{(2h-1)n'})(1-q^{(2h-1)n''})(1-q^{(2h-1)n}) \\
U_2 = 4q^{\frac{(n'+1)(n''+1)}{12}} \times
\prod(1+q^{2h})(1+q^{2hn'})(1+q^{2hn''})(1+q^{2hn}),
\end{array}}
die in den einzelnen Fällen die Potenzentwickelungen von $A$, $B$
liefern, woraus die negativen Potenzen von $q$ zu eliminieren sind. Man
berechnet auf diese Weise sehr einfach die folgenden Gleichungen:
\Weq{}{19}{\begin{array}{l}
n = 15, \quad A = 1, \\
n = 21, \quad (A^2-B)^2-A = 0, \\
n = 33, \quad A^2-B-A = 4, \\
n = 35, \quad A^2-B-A = 2, \\
n = 55, \quad A^3-B-4A^2-A+4 = 0.
\end{array}}

2. Wenn
\[(n'-1)(n''-1) = 8\mu \equiv 0 \pmod{8},\]
so setzen wir
\Weq{}{20}{\begin{array}{l}
A = \dfrac{uv}{v'v''} + (-1)^\mu\left(\dfrac{u_1v_1}{v_1'v_1''} + \dfrac{u_2v_2}{v_2'v_2''}\right), \\[2ex]
B = \dfrac{v'v''}{uv} + (-1)^\mu\left(\dfrac{v_1'v_1''}{u_1v_1} + \dfrac{v_2'v_2''}{u_2v_2}\right),
\end{array}}
und erhalten nach \Go{\Here-e-3-76-12}{(12)} die zusammengehörigen Vertauschungen:
\Weq{}{21}{\begin{array}{lll}
\omega, & A, & B, \\
-\dfrac{1}{\omega}, & \varrho^{1-n'}A, & \varrho^{n'-1}B, \\
\omega+1, & \sigma^{1-n'}e^{\frac{2\mu\pi i}{3}}A, & \sigma^{n'-1}e^{-\frac{2\mu\pi i}{3}}B.
\end{array}}
\NFolio{3}{280}Wir können daher dasselbe Verfahren anwenden wie oben, wenn wir noch
die Beschränkung hinzufügen, daß nur \emph{symmetrische} Funktionen
von $A$ und $B$, d.\,h. rationale Funktionen von $AB$, $A+B$ benutzt
werden, weil \emph{nur} unter dieser Voraussetzung aus einem der Werte einer
solchen Funktion durch die Vertauschungen \Go{\Here-e-3-76-17}{(17)} alle übrigen folgen. Man
berechnet leicht die folgenden Beispiele:
\Weq{e-3-76-22}{22}{\begin{array}{l}
n = 15, \quad AB+1 = 0, \\
n = 35, \quad 2(A+B)-AB = 5 \\
n = 39, \quad 2(A+B)-AB = 3.
\end{array}}

Die Rechnung bietet auch in noch komplizierteren Fällen keine
unüberwindlichen Schwierigkeiten. So habe ich in der Abhandlung Acta
mathematica Bd.~II, S.~359 für den Fall $n = 105$ folgende Formel
mitgeteilt:
\[\begin{array}{l}
A = \sum \dfrac{f(3\omega)f(5\omega)f(7\omega)f(105\omega)}{f(\omega)f(15\omega)f(21\omega)f(35\omega)}, \\[2ex]
B = \sum \dfrac{f(\omega)f(15\omega)f(21\omega)f(35\omega)}{f(3\omega)f(5\omega)f(7\omega)f(105\omega)}, \\[2ex]
A^2+B^2-4(A+B)^3+10AB(A+B) \\
\quad{}+4(A+B)^2+10AB+14(A+B)+5 = 0,
\end{array}
\Sic{3x611}\]
wenn sich die Summen $\sum$ in $A$ und $B$ auf die drei Funktionen
$f, f_1, f_2$ beziehen.

\WSec{3}{77}{Geometrische Deutung der irrationalen Modulargleichungen als Modularkorrespondenzen.}{Geometrische Deutung der irrationalen Modulargleichungen als Modularkorrespondenzen.}
Den Inhalt der irrationalen Formen der Modulargleichungen machen wir
durch eine geometrische Deutung anschaulicher. Betrachten wir zunächst
den Fall $n \equiv -1 \pmod{8}$ und setzen
\Weq{e-3-77-1}{1}{x = f(\omega), \quad y = f_1(\omega), \quad z = f_2(\omega),}
so wird hierdurch, wenn wir $x, y, z$ als Cartesische Koordinaten eines
Punktes $P$ ansehen, eine Raumkurve dargestellt, die wir auch durch die
beiden Gleichungen:
\Weq{e-3-77-2}{2}{\begin{array}{c}
x^8 - y^8 - z^8 = 0 \\
xyz = \sqrt{2}
\end{array}}
ausdrücken können, und die wir die \emph{Grundkurve} nennen wollen.
Diese Kurve ist also von der 24. Ordnung. Man kann sie auf
\NFolio{3}{281}eine ebene Kurve 3. Ordnung abbilden, wenn man $x^8=X$,
$y^8=Y$ setzt:
\Weq{}{3}{X\,Y(X-Y)=16.}

Setzen wir [\Go{\Here-e-3-75-1}{\S\,75, (1)}]
\Weq{e-3-77-4}{4}{\xi=f\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=\left(\dfrac{2}{a}\right)f_1\left(\dfrac{c+\partial\omega}{a}\right),\ \zeta=\left(\dfrac{2}{\partial}\right)f_2\left(\dfrac{c+\partial\omega}{a}\right),}
so genüge die Größe\Sic{3x612} $\xi, \eta, \zeta$ ebenfalls den Gleichungen \Go{\Here-e-3-77-2}{(2)}, da
\[\left(\dfrac{2}{a}\right)\left(\dfrac{2}{\partial}\right)=\left(\dfrac{2}{n}\right)=+1\]
ist, und der Punkt $\Pi$, dessen Koordinaten $\xi, \eta, \zeta$ sind, liegt also auch
auf der Grundkurve.

Eine Gleichung
\[\Phi\,(x,\,y,\,z,\,\xi,\,\eta,\,\zeta)=0\]
bedeutet, wenn der Punkt $P$ festgehalten wird, eine \emph{Fläche}, auf
der $\Pi$ liegen soll, und der Schnittpunkt dieser Fläche mit der
Grundkurve gibt eine gewisse Anzahl von Punkten $\Pi$, die dem
Punkt $P$ entsprechen. Ebenso entspricht einem festen Punkt $\Pi$
eine gewisse Anzahl von Punkten $P$, und diese Zuordnung heißt
eine \emph{Korrespondenz auf der Grundkurve.} Fällt der Punkt $P$
mit einem der ihm entsprechenden Punkte $\Pi$ zusammen, so erhalten wir einen \emph{Doppelpunkt oder Koinzidenz der Korrespondenz.}

Wenn die Gleichung (5) bei Vertauschung von $P$ mit $\Pi$ sich
nicht ändert, so ist die Korrespondenz eine \emph{wechselseitige}.
Solche Korrespondenzen sind durch die Gleichungen \Go{\Here-e-3-75-8}{(8)}, \Go{\Here-e-3-75-9}{(9)},
\Go{\Here-e-3-75-10}{(10), \S\,75} gegeben.

Es ist dann nach \Go{\Here-e-3-75-3}{\S\,75, (3)}
\Weq{e-3-77-5}{5}{\begin{aligned} 2A &= x\xi+(-1)^{\frac{n+1}{8}}(y\eta+z\zeta)\\ B &= x\xi y\eta+x\xi z\zeta+(-1)^{\frac{n+1}{8}}y\eta z\zeta \end{aligned}}
zu setzen. $A$ ist vom ersten, $B$ vom zweiten Grad in bezug auf
die Koordinaten eines jeden der beiden Punkte $P$ und $\Pi$.

Wir wollen den Grad von diesen Korrespondenzen, d.\,h. die
Anzahl der einem Punkte $P$ entsprechenden Punkte $\Pi$, feststellen. Dabei haben wir den Grad der Gleichung $\Phi=0$ in
bezug auf $\xi, \eta, \zeta$ mit dem Grad der Grundkurve, d.\,h. mit 24,
zu multiplizieren und es ergibt sich:
\[\Folio{3}{282}\begin{array}{ll}
\text{für } n=7, & m=24,\\
\dito\quad n=23, & m=24,\\
\dito\quad n=31, & m=96,\\
\dito\quad n=47, & m=48,\\
\dito\quad n=71, & m=72,\\
\dito\quad n=15, & m=72.
\end{array}\]

In den Fällen 23, 47, 71 ist also der Grad der Korrespondenz
gleich dem Grad der entsprechenden Modulargleichung, d.\,h. gleich
der Anzahl der betreffenden Transformationen; in den Fällen
$n=7, 31, 15$ ist der Grad das \emph{Dreifache} des Grades der
Modulargleichungen.

Was haben diese überzähligen Punkte zu bedeuten? Sie
erklären sich dadurch, daß in diesen Fällen, in denen $n\equiv 0, 1 \pmod{3}$ ist, in der Funktion $\Phi_{a,c,\partial}$ [\Go{\Here-e-3-75-5}{\S\,75, (5)}], die nach der obigen
Gleichung \Go{\Here-e-3-77-5}{(5)} einer Konstanten gleich ist, die Exponenten $h+2k$
in allen Gliedern denselben Rest nach dem Modul 3 lassen, und
daß also die Gleichung $\Phi=0$ und ebenso die Gleichungen \Go{\Here-e-3-77-2}{(2)}
erfüllt bleiben, wenn $\xi, \eta, \zeta$ mit einer beliebigen dritten Einheitswurzel multipliziert werden. Es geben also je drei Punkte der
Korrespondenz dieselbe Transformation.

Wir hätten auch, wenn $x, y, z$ durch \Go{\Here-e-3-77-1}{(1)} bestimmt sind,
statt \Go{\Here-e-3-77-4}{(4)}
\Weq{}{6}{\xi=f\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=\left(\dfrac{2}{\partial}\right)f_2\left(\dfrac{c+\partial\omega}{a}\right),\ \zeta=\left(\dfrac{2}{a}\right)f_1\left(\dfrac{c+\partial\omega}{a}\right)}
und folglich für $A, B$:
\Weq{}{7}{\begin{aligned} 2A &= x\xi+(-1)^{\frac{n+1}{8}}(y\zeta+z\xi),\\ B &= x\xi y\zeta+x\xi z\eta+(-1)^{\frac{n+1}{8}}y\eta z\zeta \end{aligned}\Sic{3x613}}
setzen können. Die Grundkurve und der Grad der Korrespondenz
wären dann dieselben geblieben, aber die Koinzidenzen hätten
eine andere, und zwar einfachere, Bedeutung bekommen. In
beiden Fällen gehören die Koinzidenzen zu den singulären Werten
der Modulfunktionen, in denen $\omega$ eine imaginäre quadratische
Irrationalität ist, wie wir in der Folge noch genauer sehen
werden.

Im Falle $n\equiv 3 \pmod{8}$ setzen wir
\[x=f^2(\omega),\ y=f_1^2(\omega),\ z=f_2^2(\omega),\]
\Weq{}{8}{\Tight \xi=f^2\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=f_1^2\left(\dfrac{c+\partial\omega}{a}\right),\ \varrho=f_2^2\left(\dfrac{c+\partial\omega}{a}\right),\Sic{3x614}}
\NFolio{3}{283}und erhalten eine Grundkurve
\Weq{}{9}{\begin{aligned} x^4-y^4-z^4 &= 0,\\ x\,y\,z &= 2, \end{aligned}}
die nur vom 12. Grade ist. Wir haben dann weiter nach \Go{\Here-s-3-75}{\S\,75}:
\Weq{}{10}{\begin{aligned} 4A &= x\xi-y\eta-z\varrho,\\ B &= x\xi y\eta+x\xi z\varrho-y\eta z\varrho, \end{aligned}\Sic{3x615}}
und man erhält für den Grad $m$ der Korrespondenz nach
\Go{\Here-e-3-75-13}{\S\,75 (13)}:
\[\begin{array}{ll}
n=3, & m=12,\\
n=11, & m=12,\\
n=19, & m=60,
\end{array}\]
also wieder wie im vorigen Falle, wenn $n\equiv 0, 1 \pmod{3}$ ist,
eine dreifach zu große Zahl.

Ist endlich $n\equiv 1 \pmod{4}$, so setze man
\[x=f^4(\omega),\ y=f_1^4(\omega),\ z=f_2^4(\omega)\]
und erhält eine Grundkurve vom sechsten Grade.

Für $n=5$ ergibt sich die richtige Zahl $m=6$.

\UnitStart{c-3-8}{3}{Abschnitt 8. Die Gruppe der Transformationsgleichungen und die Gleichung 5ten Grades.}{Band III, Abschnitt 8}
\NextFolio{3}{284}\ChapterHead{Achter Abschnitt.}{Die Gruppe der Transformationsgleichungen und die Gleichung 5ten Grades.}
\WSec{3}{78}{Die Galoissche Gruppe der Transformationsgleichungen für einen Primzahlgrad.}{Die Galoissche Gruppe der Transformationsgleichungen für einen Primzahlgrad.}
Ein eingehenderes algebraisches Studium der Transformationsgleichungen erfordert die Kenntnis ihrer Galoisschen Gruppe. Da
wir die Transformationsgleichungen aus den Teilungsgleichungen
hergeleitet haben, deren Gruppe uns bekannt ist (\Go{\Here-s-3-63}{\S\,63}), so können
wir die Gruppe der Transformationsgleichungen gleichfalls bilden.

Die Transformationsgleichungen ergaben sich (\Go{\Here-s-3-65}{\S\,65}) dadurch,
daß die Wurzeln der Teilungsgleichungen sich in Reihen einteilen ließen, die durch die Vertauschungen der Gruppe der
Teilungsgleichung nicht auseinandergerissen, sondern nur untereinander vertauscht werden.

Jeder dieser Reihen ordnet sich eine bestimmte Wurzel einer
Transformationsgleichung zu, und die \emph{Gruppe der letzteren
besteht daher aus dem Inbegriff der Vertauschungen, die durch die Gruppe der Teilungsgleichung unter den Reihen hervorgerufen werden.}

Ist der Transformationsgrad $n$ \emph{eine ungerade Primzahl $p$},
so gestattet diese Gruppe eine sehr elegante Darstellung, die zu
weiteren Untersuchungen geeignet ist, und wir halten jetzt diese
Voraussetzung fest.

Es wurde im \Go{\Here-e-3-65-3}{\S\,65, (3)} bereits die notwendige und hinreichende
Bedingung ermittelt, daß zwei Wurzeln der Teilungsgleichung
\Weq{}{1}{x_{\mu,\mu'},\quad x_{\nu,\nu'}}
in dieselbe Reihe $R$ gehören, nämlich die Kongruenz
\Weq{e-3-78-2}{2}{\mu\,\nu'-\nu\,\mu' \equiv 0 \pmod{p}.}

\NFolio{3}{285}Wenn wir nun, wie es in der Zahlentheorie üblich ist (Gauss, Disquisitiones arithmeticae, art.~31), durch das Symbol
\[\frac{a}{b} \pmod{p}\]
eine \emph{ganze} Zahl [oder Zahlklasse (mod $p$)] verstehen, die, mit $b$ multipliziert, bei der Teilung durch $p$ den Rest $a$ läßt, so können wir, vorausgesetzt, daß $\mu'$, $\nu'$ nicht durch $p$ teilbar sind, die eine Reihe definierende Kongruenz \Go{\Here-e-3-78-2}{(2)} auch so schreiben:
\Weq{}{3}{\frac{\mu}{\mu'} \equiv \frac{\nu}{\nu'} \pmod{p},}
und wir werden also naturgemäß darauf geführt, durch den Wert des Verhältnisses
\Weq{e-3-78-4}{4}{\frac{\mu}{\mu'} \equiv z \pmod{p},}
das jeder der Zahlen $0, 1, \ldots, p-1$ kongruent sein kann, und das für eine ganze Reihe unveränderlich ist, diese Reihe $R$ zu bezeichnen. Es bleibt dabei zunächst die eine Reihe unbezeichnet, in der $\mu'$ und folglich alle $\nu'$ durch $p$ teilbar sind, aber auch diese Reihe ordnet sich der allgemeinen Bezeichnung sehr gut unter, wenn wir, falls $\mu' \equiv 0 \pmod{p}$
\Weq{e-3-78-5}{5}{\frac{\mu}{\mu'} \equiv \infty \pmod{p}}
setzen, so daß wir also noch eine $(p+1)$te Reihe $R_\infty$ erhalten. Die Gesamtheit der Reihen, deren Anzahl $p+1$ beträgt, ist hiernach zu bezeichnen durch
\Weq{}{6}{R_\infty, R_0, R_1, \ldots, R_{p-1}.}

Entsprechend werden die zugehörigen Wurzeln einer Transformationsgleichung mit
\Weq{e-3-78-7}{7}{v_\infty, v_0, v_1, \ldots, v_{p-1}}
zu bezeichnen sein.

Wenn wir beispielsweise die Invariantengleichung (\Go{\Here-s-3-69}{\S\,69}) zugrunde legen, so ist [nach den Bestimmungen des \Go{\Here-e-3-68-10}{\S\,68, (10)} über die Zahlen $a$, $c$, $\partial$]
\Weq{}{8}{v_\infty = j(p\,\omega), \quad v_z = j\left(\frac{z+\omega}{p}\right)}
zu setzen, und ebenso, wenn irgend eine andere Transformationsgleichung gewählt wird.

\NFolio{3}{286}Nach dieser Bezeichnungsweise sind wir imstande, die Gruppe der Transformationsgleichung aus der der Teilungsgleichung sofort abzuleiten.

Wir setzen zunächst als Rationalitätsbereich den Inbegriff der rationalen Funktionen von $\varkappa^2$ mit \emph{rationalen} Zahlenkoeffizienten fest.

Nach \Go{\Here-s-3-63}{\S\,63}, 3. besteht in diesem Rationalitätsbereich die Gruppe der Teilungsgleichung aus allen Substitutionen, durch die $\mu$, $\mu'$ in
\[\begin{array}{c} \partial \mu - b \mu' \\ -c \mu + a \mu' \end{array}\]
übergeführt werden, worin $a$, $b$, $c$, $\partial$ beliebige, nach dem Modul $p$ genommene ganze Zahlen sind, deren Determinante
\Weq{}{9}{\Delta = a\partial - bc}
durch $p$ nicht teilbar ist, und die Anzahl aller dieser Substitutionen beträgt
\Weq{e-3-78-10}{10}{p(p-1)(p^2-1) \qquad [\S\,63,\,(27)]}

Daraus ergibt sich aber nach der Bezeichnungsweise \Go{\Here-e-3-78-4}{(4)}, \Go{\Here-e-3-78-5}{(5)} \emph{die Gruppe der Transformationsgleichung als bestehend aus allen} durch das Symbol
\Weq{e-3-78-11}{11}{\left(z, \frac{\partial z - b}{-cz+a}\right) \pmod{p}}
\emph{ausgedrückten Vertauschungen.}

Wir bezeichnen eine Substitution $(z, z')$, wenn
\Weq{e-3-78-12}{12}{z \equiv \frac{c+\partial z'}{a+bz'} \pmod{p}}
ist, ähnlich wie früher durch
\Weq{e-3-78-13}{13}{\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix},}
und erhalten für die Zusammensetzung zweier solcher Substitutionen, wenn
\[z' \equiv \frac{c'+\partial' z''}{a'+b'z''} \pmod{p}\]
ist, die Regel:
\Weq{e-3-78-14}{14}{(z,z')(z'z'') \equiv \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}\begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix} \equiv \begin{pmatrix} aa'+bc', & ab'+b\partial' \\ ca'+\partial c', & cb'+\partial\partial' \end{pmatrix} \pmod{p},\Sic{3x616}}
\NFolio{3}{287}in Übereinstimmung mit der Regel für die Zusammensetzung zweier Transformationen in \Go{\Here-s-3-28}{\S\,28}. Die Substitution \Go{\Here-e-3-78-11}{(11)} ist hiernach zu bezeichnen mit
\[\begin{pmatrix} \partial, & c \\ b, & a \end{pmatrix}.\]

Die durch alle Substitutionen dieser Form [nach \Go{\Here-e-3-78-14}{(14)}] gebildete Gruppe bezeichnen wir mit $\mathfrak{L}$ (Gruppe der linearen Substitutionen).

Die Funktionen \Go{\Here-e-3-78-12}{(12)} von $z'$ und also auch die Substitutionen \Go{\Here-e-3-78-13}{(13)} bleiben ungeändert, wenn die vier Zahlen $a$, $b$, $c$, $\partial$ mit einem und demselben durch $p$ nicht teilbaren Faktor multipliziert werden, und daraus ergibt sich nach \Go{\Here-e-3-78-10}{(10)} die Anzahl dieser Funktionen oder der Grad der Gruppe $\mathfrak{L}$
\Weq{}{15}{p(p^2-1),}
den man auch leicht durch direkte Abzählung findet.

Werden in einer der Substitutionen \Go{\Here-e-3-78-13}{(13)} die vier Zahlen $a$, $b$, $c$, $\partial$ mit einem gemeinsamen, durch $p$ unteilbaren Faktor multipliziert, so wird die Determinante $\Delta$ mit dem \emph{Quadrat} dieses Faktors multipliziert. Es bleibt daher nicht die Determinante $\Delta$, wohl aber ihr quadratischer Charakter, d.\,h. der Wert des Symbols
\[\left(\frac{\Delta}{p}\right)\]
durch diese Multiplikation erhalten.

Setzen wir zwei der Substitutionen \Go{\Here-e-3-78-13}{(13)} zusammen, so multiplizieren sich ihre Determinanten und hieraus folgt, daß \emph{alle Substitutionen der Gruppe $\mathfrak{L}$, in denen $\Delta$ quadratischer Rest von $p$ ist, eine Gruppe unter sich bilden, die wir mit $\mathfrak{L}_0$ bezeichnen wollen.}

Die Gruppe $\mathfrak{L}_0$ ist ein (eigentlicher) Divisor der Gruppe $\mathfrak{L}$ vom Index 2.

Setzt man die Substitutionen von $\mathfrak{L}_0$ zusammen mit irgend einer Substitution $(z, \beta z) = \begin{pmatrix} 1, & 0 \\ 0, & \beta^{-1} \end{pmatrix}$, wo $\beta$ und also auch $\beta^{-1}$ ein quadratischer Nichtrest von $p$ ist, so erhält man die ganze Gruppe $\mathfrak{L}$.

Ist $\Delta$ quadratischer Rest von $p$, so kann man einen zu $a$, $b$, $c$, $\partial$ hinzuzufügenden gemeinsamen Faktor so wählen, daß $\Delta \equiv 1 \pmod{p}$ wird, so daß wir die Gruppe $\mathfrak{L}_0$ auch darstellen können durch
\Weq{e-3-78-16}{16}{\Folio{3}{288}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \alpha\delta - \beta\gamma \equiv 1 \pmod{p}.}

In einer dieser Substitutionen sind die Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ nach dem Modul $p$ bis auf das gemeinsame Vorzeichen bestimmt. Der Grad der Gruppe $\mathfrak{L}_0$ ist
\Weq{}{17}{\frac{1}{2}p(p^2-1).}

Auf die Form \Go{\Here-e-3-78-16}{(16)} kommt man aber direkt, wenn man als die Gruppe der Teilungsgleichung nicht die Gruppe $\mathfrak{A}$, sondern die Gruppe $\mathfrak{B}$ des \Go{\Here-s-3-63}{\S\,63} betrachtet, d.\,h. wenn man \emph{$p$te Einheitswurzeln dem Rationalitätsbereich adjungiert}, woraus der Satz fließt:

\emph{Die Gruppe $\mathfrak{L}_0$ ist die Gruppe der Transformationsgleichung, wenn $p$te Einheitswurzeln dem Rationalitätsbereich adjungiert sind.}

Zur Reduktion der Gruppe $\mathfrak{L}$ auf die Gruppe $\mathfrak{L}_0$ genügt aber schon die Adjunktion einer zweiwertigen Funktion und daher ist mit der Adjunktion der $p$ten Einheitswurzeln zu viel geschehen. Um zu erkennen, welche Irrationalität \emph{notwendig} zu adjungieren ist, dienen die Sätze der \Go{\Here-s-3-63}{\S\S\,63}, 65.

Im \Go{\Here-s-3-63}{\S\,63}, 3. haben wir gesehen, daß die $p$te Einheitswurzel $\varrho$ rational darstellbar ist durch die Wurzeln der Teilungsgleichung und daß durch eine Substitution der Gruppe $\mathfrak{A}$, deren Determinante mit $m$ kongruent ist, $\varrho$ in $\varrho^m$ übergeht; ferner haben wir im \Go{\Here-s-3-65}{\S\,65} nachgewiesen, daß durch Adjunktion sämtlicher Wurzeln einer Transformationsgleichung die Gruppe der Teilungsgleichung auf die Gruppe $\mathfrak{A}_0$ reduziert wird, die aus sämtlichen Substitutionen der Form
\Weq{}{18}{\begin{pmatrix} a, & 0 \\ 0, & a \end{pmatrix}}
besteht, wo $a$ eine beliebige, durch $p$ nicht teilbare Zahl ist. Die Determinanten der Substitutionen von $\mathfrak{A}_0$ sind also Quadrate und sind daher nach dem Modul $p$ kongruent mit je einem der $\frac{1}{2}(p-1)$ \emph{quadratischen Reste} von $p$.

Die Summe
\Weq{}{19}{A = \sum\limits^{a}\varrho^a,}
worin für $a$ die sämtlichen \emph{quadratischen Reste} von $p$ zu setzen sind, bleibt daher ungeändert durch die Substitutionen
\NFolio{3}{289}von $\mathfrak{A}_0$ und ist infolgedessen \emph{rational durch die Wurzeln der
Transformationsgleichung} ausdrückbar. Die Summe $A$ bleibt
ungeändert durch die Substitutionen der Gruppe $\mathfrak{B}$ und \emph{also
auch durch} $\mathfrak{L}_0$, während sie durch die Substitutionen von $\mathfrak{A}$ und
daher auch von $\mathfrak{L}$ \emph{zwei verschiedene} Werte erhält, nämlich,
wenn $b$ die Reihe der \emph{Nichtreste} durchläuft,
\[A = \sum\limits^{a}\varrho^a, \qquad B = \sum\limits^{b}\varrho^b.\]

$A$ ist daher eine zur Gruppe $\mathfrak{L}_0$ gehörige Funktion und
durch ihre Adjunktion wird $\mathfrak{L}$ auf $\mathfrak{L}_0$ reduziert.

Die Werte der Summen $A$, $B$ sind aber bekannt (Bd.~I, \Go{\Here-s-1-171}{\S\,179}):
\[A = \frac{-1 \pm \sqrt{(-1)^{\frac{p-1}{2}}\,p}}{2}, \qquad
B = \frac{-1 \mp \sqrt{(-1)^{\frac{p-1}{2}}\,p}}{2}.\]

Das Vorzeichen der Wurzel hängt von der Wahl der Wurzel $\varrho$
ab und läßt sich bestimmen, kommt aber hier nicht in Betracht.
Wir haben daher den Satz:

\emph{Die Gruppe der Transformationsgleichung ist $\mathfrak{L}_0$,
wenn $\sqrt{(-1)^{\frac{p-1}{2}}\,p}$ dem Rationalitätsbereich adjungiert
wird.}

Die Gruppe der Invariantengleichung läßt sich auch ohne
die \emph{Teilung} der elliptischen Funktionen in folgender einfachen
Weise ableiten, wobei man jedoch nur die \emph{Monodromiegruppe}
erhält, d.\,h. die Gruppe in dem Körper der \emph{rationalen
Funktionen} von $j(\omega)$, ohne Rücksicht auf die zu adjungierenden
Konstanten. Wir beschränken uns auf den Fall eines Primzahlgrades
$p$ der Transformation, und setzen
\Weq{}{20}{v_c = j\!\left(\frac{c+\omega}{p}\right), \qquad v_\infty = j(p\omega), \qquad u = j(\omega),}
wobei $c$ nach dem Modul $p$ zu nehmen ist.

Wendet man auf $\omega$ eine lineare Substitution $S = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$
an, so bleibt $j(\omega)$ ungeändert, und $v_c$ geht in $v_{c'}$ über. Um
$c'$ zu finden, hat man eine zweite lineare Substitution
$S' = \begin{pmatrix}\alpha', & \beta' \\ \gamma', & \delta'\end{pmatrix}$ zu suchen, so daß
\[\begin{pmatrix}\alpha', & \beta' \\ \gamma', & \delta'\end{pmatrix}
\begin{pmatrix}p, & 0 \\ c', & 1\end{pmatrix}
=
\begin{pmatrix}p, & 0 \\ c, & 1\end{pmatrix}
\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}\]
\NFolio{3}{290}oder
\[\begin{aligned}
p\alpha' + c'\beta' &= p\alpha, & \beta' &= p\beta\\
p\gamma' + c'\delta' &= c\alpha+\gamma, & \delta' &= c\beta+\delta.
\end{aligned}\]
Hieraus ergibt sich nach der dritten Gleichung: $c'\delta' \equiv
c\alpha+\gamma$, und mit Hilfe der vierten:
\[c' \equiv \frac{c\alpha+\gamma}{c\beta+\delta} \pmod{p}.\]

Ist $c\beta+\delta \equiv 0$, so ergibt sich $c' \equiv \infty$, und ist
$c \equiv \infty$, so folgt $c' \equiv \alpha/\beta$.

Bei der Anwendung auf die Bestimmung von $c$, $c'$ kann man
die $\alpha$, $\beta$, $\gamma$, $\delta$ durch kongruente Zahlen $a$, $b$, $c$, $d$
ersetzen, deren Determinante $ad-bc$ quadratischer Rest von $c$
ist\Sic{3x617}, und es läßt sich auch zeigen, daß man auf diese Weise jede
Substitution der Gruppe $\mathfrak{L}_0$ erhalten kann. Jede Funktion von
$v_c$ also, die durch die Substitutionen der Gruppe $\mathfrak{L}_0$ ungeändert
bleibt, bleibt daher auch ungeändert, wenn auf $\omega$ eine lineare
Substitution angewandt wird, und ist folglich eine rationale
Funktion von $j(\omega)$. Wie aber die Koeffizienten in dieser Funktion
beschaffen sind, darüber lehrt uns diese Betrachtung nichts, und
es ist daher $\mathfrak{L}_0$ nur als die Monodromiegruppe der Invariantengleichung
erkannt.

\WSec{3}{79}{Untersuchung der Gruppe $\mathfrak{L}_0$.\footnote{Über die Gruppe der linearen Substitutionen $\mathfrak{L}_0$ ist zu
vergleichen: Galois, Liouvilles Journal, Bd.~XI. Serret,
Algèbre supérieure, Section IV, Chapitre IV. C. Jordan, Traité des
Substitutions. Gierster, Gruppe der Modulargleichungen.
Mathematische Annalen, Bd.~18.}}{Untersuchung der Gruppe L₀.}
Wir haben im 10. Abschnitt des II. Bandes die Kongruenzgruppe
und ihre Teiler ganz allgemein untersucht. Wir führen
hier diese Untersuchung, soweit sie auf das Transformationsproblem
Bezug hat, in spezieller Form noch einmal durch.

Die in $\mathfrak{L}_0$ enthaltenen Substitutionen
\Weq{}{1}{\begin{pmatrix}a, & b \\ c, & \partial\end{pmatrix} = \left(z, \frac{-c+az}{\partial-bz}\right),}
in denen
\Weq{}{2}{\Delta = a\partial - bc}
quadratischer Rest von $p$ ist, können, wie schon oben bemerkt,
auf die Form gebracht werden:
\Weq{e-3-79-3}{3}{\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix} = \left(z, \frac{-\gamma+\alpha z}{\delta-\beta z}\right),}
\NFolio{3}{291}worin
\Weq{e-3-79-4}{4}{\alpha\delta - \beta\gamma \equiv 1 \pmod{p},}
wir haben nur, wenn wir unter $\sqrt{\Delta} \pmod{p}$ eine ganze
Zahl verstehen, deren Quadrat nach dem Modul $p$ kongruent
mit $\Delta$ ist:
\[\begin{aligned}
a &\equiv \alpha\sqrt{\Delta}, & b &\equiv \beta\sqrt{\Delta}\\
c &\equiv \gamma\sqrt{\Delta}, & \partial &\equiv \delta\sqrt{\Delta}
\end{aligned} \pmod{p}\]
zu setzen. In der Form \Go{\Here-e-3-79-3}{(3)} können noch die Vorzeichen von
$\alpha$, $\beta$, $\gamma$, $\delta$ gleichzeitig geändert werden.

Wir fragen nach solchen Elementen $z$, die durch eine Substitution
von der Form \Go{\Here-e-3-79-3}{(3)} ungeändert bleiben. Diese werden
bestimmt durch die Kongruenz
\[z \equiv \frac{\gamma+\delta z}{\alpha+\beta z} \pmod{p},\]
oder
\Weq{e-3-79-5}{5}{\beta z^2 + (\alpha-\delta) z - \gamma \equiv 0 \pmod{p},}
eine Kongruenz, die, wenn sie nicht identisch ist, höchstens zwei
inkongruente Wurzeln hat. Um diese zu erhalten, schreiben wir,
zunächst unter der Voraussetzung, daß $\beta$ nicht durch $p$ teilbar
ist, die Kongruenz \Go{\Here-e-3-79-5}{(5)} so:
\[\left(\beta z + \frac{\alpha-\delta}{2}\right)^2 \equiv \left(\frac{\alpha-\delta}{2}\right)^2 + \beta\gamma \pmod{p},\]
oder mit Hilfe von \Go{\Here-e-3-79-4}{(4)}:
\Weq{}{6}{\left(\beta z + \frac{\alpha-\delta}{2}\right)^2 \equiv \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \pmod{p}.}
Demnach sind drei verschiedene Fälle zu unterscheiden:
\[\mathrm{I.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \equiv 0 \pmod{p};\]
dann hat die Kongruenz \Go{\Here-e-3-79-5}{(5)} eine Wurzel; \emph{es gibt ein und
nur ein Element $z$, das ungeändert bleibt}.
\[\mathrm{II.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \ \text{quadratischer Rest von $p$};\]
die Kongruenz \Go{\Here-e-3-79-5}{(5)} hat zwei verschiedene Wurzeln, es gibt zwei
Elemente $z$, die ungeändert bleiben.
\[\mathrm{III.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \ \text{quadratischer Nichtrest von $p$};\]
die Kongruenz \Go{\Here-e-3-79-5}{(5)} hat gar keine Wurzel \emph{und alle Elemente $z$
werden umgesetzt}.

\NFolio{3}{292}Ist $\beta \equiv 0$, so hat \Go{\Here-e-3-79-5}{(5)} immer die eine Wurzel $z = \infty$; ist
dann $\delta \equiv \alpha$, und $\gamma$ nicht $\equiv 0 \pmod{p}$, so gibt es nur diese
eine; in diesem Falle ist aber
\[\alpha\delta \equiv 1, \qquad \alpha \equiv \delta, \qquad \left(\frac{\alpha+\delta}{2}\right)^2 \equiv 1 \pmod{p},\]
und die Bedingung I. erfüllt. Ist aber gleichzeitig $\gamma \equiv 0 \pmod{p}$,
so ist die Substitution die \emph{identische}.

Ist $\beta \equiv 0$, aber $\alpha-\delta$ nicht $\equiv 0 \pmod{p}$, so hat \Go{\Here-e-3-79-5}{(5)} noch
eine zweite Wurzel; da jetzt $\alpha\delta \equiv 1 \pmod{p}$, so ist:
\[\left(\frac{\alpha+\delta}{2}\right)^2 - 1 \equiv \left(\frac{\alpha-\delta}{2}\right)^2 \pmod{p},\]
also quadratischer Rest, und die Bedingung II. erfüllt. Wir
fassen diese Sätze so zusammen:

\emph{Im Falle I. bleibt ein Element oder alle Elemente
ungeändert, im Falle II. bleiben zwei Elemente ungeändert
und im Falle III. werden alle Elemente
geändert.}

Wenn wir eine und dieselbe Substitution
\Weq{}{7}{A = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}}
mehrmals wiederholen, so entstehen die Substitutionen
\[A, \ A^2, \ A^3 \dots,\]
in deren Reihe einmal die identische Substitution $\begin{pmatrix}1, & 0 \\ 0, & 1\end{pmatrix}$
auftreten muß. Ist $n$ die kleinste positive Zahl, für die
\[A^n = \begin{pmatrix}1, & 0 \\ 0, & 1\end{pmatrix}\]
ist, so heißt $n$ der Grad von $A$ (Bd.~II, \Go{\Here-s-2-2}{\S\,2}).

Setzen wir für ein beliebiges $m$
\[A^m = \begin{pmatrix}\alpha_m, & \beta_m \\ \gamma_m, & \delta_m\end{pmatrix},\]
so erhalten wir zur Berechnung der Zahlen $\alpha_m$, $\beta_m$, $\gamma_m$,
$\delta_m$ folgendes System rekurrenter Formeln:
\Weq{e-3-79-8}{8}{\begin{aligned}
\alpha_{m+1} &= \alpha\alpha_m+\beta\gamma_m, & \beta_{m+1} &= \alpha\beta_m+\beta\delta_m,\\
\gamma_{m+1} &= \gamma\alpha_m+\delta\gamma_m, & \delta_{m+1} &= \gamma\beta_m+\delta\delta_m.
\end{aligned}}

Besonders einfach lassen sich hieraus die Zahlen $\alpha_m$, $\beta_m$,
$\gamma_m$, $\delta_m$ im Falle I. berechnen.

\NFolio{3}{293}In diesem Falle können wir, da die Vorzeichen von $\alpha$, $\beta$,
$\gamma$, $\delta$ alle gleichzeitig umgekehrt werden dürfen, annehmen:
\[\alpha+\delta\equiv 2, \quad \alpha\delta-\beta\gamma\equiv 1 \pmod{p},\]
und so erhalten wir aus \Go{\Here-e-3-79-8}{(8)}:
\[\begin{aligned}
\alpha_2 &\equiv -1+2\alpha, & \beta_2 &\equiv 2\beta\\
\delta_2 &\equiv -1+2\delta, & \gamma_2 &\equiv 2\gamma\\
\alpha_3 &\equiv -2+3\alpha, & \beta_3 &\equiv 3\beta\\
\delta_3 &\equiv -2+3\delta, & \gamma_3 &\equiv 3\gamma
\end{aligned} \pmod{p},\]
woraus durch den Schluß von $m$ auf $m+1$ gefolgert wird:
\Weq{e-3-79-9}{9}{\begin{aligned}
\alpha_m &\equiv -(m-1)+m\alpha, & \beta_m &\equiv m\beta\\
\delta_m &\equiv -(m-1)+m\delta, & \gamma_m &\equiv m\gamma
\end{aligned} \pmod{p}.}

\emph{Hieraus ersieht man, daß die sämtlichen $A^m$ wieder
zum Falle I. gehören, und daß $p$ der Grad von} $A$ ist.

Die analoge Betrachtung der beiden anderen Fälle ist von
Serret durchgeführt, erscheint aber für unseren Zweck entbehrlich.

Dagegen wollen wir hier noch den Satz hinzufügen, \emph{daß
die ganze Gruppe $\mathfrak{L}_0$ sich zusammensetzen läßt aus den
beiden folgenden speziellen Substitutionen}
\Weq{e-3-79-10}{10}{A=\begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix}, \quad B=\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}.}

Der Beweis ergibt sich aus \Go{\Here-s-3-30}{\S\,30}, wenn man beachtet, daß
zu jedem der Bedingung $\alpha\delta-\beta\gamma\equiv 1 \pmod{p}$ genügenden
Zahlensystem $\alpha$, $\beta$, $\gamma$, $\delta$ sich das Zahlensystem $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ so
wählen läßt, daß
\[\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix} \equiv \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \pmod{p} \ \text{und}\ \alpha'\delta'-\beta'\gamma'=1\]
wird. Es sind also alle Substitutionen von $\mathfrak{L}_0$ unter den in \Go{\Here-s-3-30}{\S\,30}
betrachteten enthalten. Wir können hier aber auch leicht die
Zusammensetzung einer beliebigen Substitution in $\mathfrak{L}_0$ aus $A$ und
$B$ wirklich darstellen, und so unabhängig von \Go{\Here-s-3-30}{\S\,30} den Beweis
führen.

Denn wenn zunächst $c$ eine beliebige, durch $p$ nicht teilbare
Zahl ist, so ergibt sich durch wirkliche Ausrechnung leicht
\Weq{}{11}{A^c=\begin{pmatrix}1, & 0\\ c, & 1\end{pmatrix}, \quad C=\begin{pmatrix}c, & 0\\ 0, & c^{-1}\end{pmatrix}=A^{-c^{-1}}BA^{-c}BA^{-c^{-1}}B,}
\NFolio{3}{294}und sodann, wenn $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ eine beliebige Substitution in $\mathfrak{L}_0$ und
$\beta$ von $0$ verschieden ist:
\Weq{}{12}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}=\begin{pmatrix}1, & 0\\ \delta\beta^{-1}, & 1\end{pmatrix}\begin{pmatrix}\beta, & 0\\ 0, & \beta^{-1}\end{pmatrix}\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\begin{pmatrix}1, & 0\\ \alpha\beta^{-1}, & 1\end{pmatrix},}
und wenn $\beta=0$ ist:
\Weq{}{13}{\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix}=\begin{pmatrix}\alpha, & 0\\ 0, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}1, & 0\\ \gamma\alpha, & 1\end{pmatrix}.}

Es ist aus diesem Satz zu schließen, \emph{daß eine in $\mathfrak{L}_0$ enthaltene
Gruppe, die die zwei Substitutionen $A, B$ enthält,
notwendig mit $\mathfrak{L}_0$ identisch sein} muß.

\WSec{3}{80}{Normalteiler der Gruppe $\mathfrak{L}_0$.}{Normalteiler der Gruppe L₀.}
Um die etwa möglichen Reduktionen der Transformationsgleichung
kennen zu lernen, ist vor allem erforderlich, die Divisoren
der Gruppe $\mathfrak{L}_0$ zu untersuchen. Wir fragen zuerst nach
der Existenz eines \emph{Normalteilers} $\mathfrak{K}$ von $\mathfrak{L}_0$ (Bd.~II, \Go{\Here-s-2-3}{\S\,3})\footnote{Nach Galois: „Eigentliche Teiler“.}.

Ist
\Weq{}{1}{S=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}}
irgend eine von der identischen Substitution verschiedene Substitution
in $\mathfrak{K}$, so ist, nach dem Wesen des Normalteilers, jede
Substitution
\Weq{e-3-80-2}{2}{U=TST^{-1}}
gleichfalls in $\mathfrak{K}$ enthalten, wenn
\Weq{}{3}{T=\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix}}
eine \emph{beliebige} Substitution in $\mathfrak{L}_0$ ist.

Wir stellen uns die Aufgabe, $T$ und $\xi$ so zu bestimmen, daß
\Weq{e-3-80-4}{4}{U=\begin{pmatrix}0, & 1\\ -1, & \xi\end{pmatrix}}
wird. Diese Bedingung kann auch so geschrieben werden:
\[\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix}\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}=\begin{pmatrix}0, & 1\\ -1, & \xi\end{pmatrix}\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix},\]
\NFolio{3}{295}und führt zu den Kongruenzen:
\Weq{e-3-80-5}{5}{\begin{aligned}
1.&\quad \alpha'\alpha+\beta'\gamma \equiv \gamma'\\
2.&\quad \alpha'\beta+\beta'\delta \equiv \delta'\\
3.&\quad \gamma'\alpha+\delta'\gamma \equiv -\alpha'+\gamma'\xi\\
4.&\quad \gamma'\beta+\delta'\delta \equiv -\beta'+\delta'\xi
\end{aligned} \pmod{p},}
und aus 1. und 2. folgt noch:
\Weq{}{6}{\begin{aligned}
5.&\quad \alpha' \equiv \gamma'\delta-\delta'\gamma\\
6.&\quad \beta' \equiv -\gamma'\beta+\delta'\alpha
\end{aligned} \pmod{p}.}

Setzt man diese Werte in \Go{\Here-e-3-80-5}{(5)} 3. und 4. ein, so folgt:
\[\begin{aligned}
\gamma'(\alpha+\delta-\xi) &\equiv 0\\
\delta'(\alpha+\delta-\xi) &\equiv 0
\end{aligned} \pmod{p},\]
woraus, da $\gamma'$, $\delta'$ nicht beide durch $p$ teilbar sein können, folgt:
\Weq{}{7}{\xi \equiv \alpha+\delta \pmod{p};}
ist $\xi$ so bestimmt, so folgen in \Go{\Here-e-3-80-5}{(5)} die Kongruenzen 3., 4. aus
1., 2. Setzt man aber $\gamma'$, $\delta'$ aus 1., 2. in
\Weq{}{8}{\alpha'\delta'-\beta'\gamma' \equiv 1 \pmod{p}}
ein, so erhält man
\Weq{e-3-80-9}{9}{\alpha'^2\beta+\alpha'\beta'(\delta-\alpha)-\beta'^2\gamma \equiv 1 \pmod{p}.}

Ist hieraus $\alpha'$, $\beta'$ bestimmt, so sind alle in \Go{\Here-e-3-80-5}{(5)}, und also
auch in \Go{\Here-e-3-80-2}{(2)}, \Go{\Here-e-3-80-4}{(4)} ausgesprochenen Forderungen befriedigt.

Es handelt sich also noch darum, nachzuweisen, daß die
Kongruenz \Go{\Here-e-3-80-9}{(9)} immer lösbar ist.

Diese Möglichkeit ist evident, wenn $\beta$ oder $-\gamma$ quadratischer
Rest von $p$ ist; denn dann genügt
\[\begin{aligned}
\alpha' &\equiv \sqrt{\beta^{-1}}, & \beta' &\equiv 0\\
\text{oder}\quad \alpha' &\equiv 0, & \beta' &\equiv \sqrt{-\gamma^{-1}}
\end{aligned} \pmod{p}\]
der gestellten Forderung.

Im weiteren ist nun zu unterscheiden, ob die Substitution $S$
zu Klasse I, II, III \Go{\Here-s-3-79}{des vorigen Paragraphen} gehört.

Ist zunächst
\[\text{I.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 \equiv 1 \pmod{p},\]
so geht, wenn wir $S^m$ an Stelle von $S$ setzen, nach \Go{\Here-e-3-79-9}{\S\,79, (9)},
$\beta$ in $m\beta$, $\gamma$ in $m\gamma$ über, und es läßt sich $m$ immer so bestimmen,
daß $m\beta$ oder $-m\gamma$ quadratischer Rest von $p$ wird.

Hierher gehört auch der Fall, daß $\beta \equiv 0$ oder $\gamma \equiv 0$ und
$\alpha \equiv \delta \pmod{p}$ ist.

\NFolio{3}{296}Ist dagegen $\beta \equiv 0$ und $\alpha-\delta$ nicht durch $p$ teilbar, so
kann man in \Go{\Here-e-3-80-9}{(9)} $\beta'$ beliebig wählen und dann $\alpha'$ aus einer Kongruenz
ersten Grades bestimmen.

Ist $\beta$ nicht durch $p$ teilbar, so setze man \Go{\Here-e-3-80-9}{(9)} in die Form
\Weq{e-3-80-10}{10}{\left[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right)\right]^2 \equiv \beta+\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \pmod{p},}
und wenn nun
\[\text{II.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2-1 \ \text{quadratischer Rest von}\ p \ \text{ist, so bestimme}\]
man $\beta'$ aus der Kongruenz:
\[\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \equiv \left(\frac{\beta-1}{2}\right)^2,\]
wodurch \Go{\Here-e-3-80-10}{(10)} übergeht in
\[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right) \equiv \pm \frac{\beta+1}{2} \pmod{p},\]
und woraus $\alpha'$ bestimmt werden kann, welches Zeichen auch
gewählt wird.

Ist
\[\text{III.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2-1 \ \text{quadratischer Nichtrest von}\ p \ \text{und zu-}\]
gleich $\beta$ quadratischer Nichtrest, so läßt sich immer ein Nichtrest
$\nu$ so bestimmen, daß $\beta+\nu$ quadratischer Rest wird; denn
läßt man $\nu$ in $\beta+\nu$ die Reihe der Nichtreste durchlaufen, so
können nicht \emph{lauter} Nichtreste entstehen, weil unter diesen
auch $\beta$ sein müßte.

Dann kann man $\beta'$ so bestimmen, daß
\[\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \equiv \nu \pmod{p},\]
und dann $\alpha'$ aus
\[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right) \equiv \pm\sqrt{\beta+\nu} \pmod{p}.\]
Hieraus folgt:

\emph{In einem Normalteiler $\mathfrak{K}$ der Gruppe $\mathfrak{L}_0$ muß gewiß eine
Substitution $U$ von der Form}
\Weq{e-3-80-11}{11}{
}
\emph{vorkommen.}

\emph{Es sei zunächst $\xi$ von Null verschieden $ \pmod{p}$.}

\NFolio{3}{297}Nach dem Begriff des Normalteilers enthält $\mathfrak{K}$ auch die Substitution
\Weq{}{12}{%
}
und folglich auch
\Weq{}{13}{%
 \equiv A^{2\xi}\ [\S\,79,\ (11)],}
also auch $A$ und alle seine Potenzen. Daher enthält $\mathfrak{K}$ auch
\Weq{}{14}{%
}
für ein beliebiges $\eta$, d.\,h. die Substitution \Go{\Here-e-3-80-11}{(11)} für \emph{jedes beliebige} $\xi$ und mithin auch
\[B = %
.\]

Demnach ist nach dem Satze \Go{\Here-s-3-79}{des vorigen Paragraphen} die Gruppe $\mathfrak{K}$ mit $\mathfrak{L}_0$ identisch.

Es bleibt noch die Möglichkeit zu erörtern, daß in \Go{\Here-e-3-80-11}{(11)} $\xi \equiv 0$ ist.

In diesem Falle enthält die Gruppe $\mathfrak{K}$ also die Substitution
\[B = %
,\]
und folglich auch für ein beliebiges, durch $p$ nicht teilbares $\alpha$
\[V = %
.\]

Daraus leitet man, als in $\mathfrak{K}$ enthalten, noch weiter ab:
\[W = %
.\]

Wenn nun $p$ größer ist als 5, so kann man $\alpha$ so annehmen, daß $\alpha^4 - 1$ nicht durch $p$ teilbar ist; dann enthält also $\mathfrak{K}$ auch die Substitution $A$ und ihre Potenzen und mithin ist $\mathfrak{K}$ mit $\mathfrak{L}_0$ identisch.

Ist $p = 5$, so ist $\alpha^4 - 1$ immer durch $p$ teilbar, also dieser Schluß nicht anwendbar.

In diesem Falle folgt aber aus dem Begriff des Normalteilers als in $\mathfrak{K}$ enthalten:
\[\Folio{3}{298}%
,\]
d.\,h. $A^2$ und mithin alle Potenzen von $A$, woraus wie oben zu schließen, daß $\mathfrak{K}$ mit $\mathfrak{L}_0$ identisch ist. Wir haben also den Satz:

\emph{Ist $p > 3$, so hat die Gruppe $\mathfrak{L}_0$ keinen Normalteiler.}

Im Falle $p = 3$ enthält $\mathfrak{K}$ gleichfalls
\[%
,\]
und es bilden auch in der Tat die vier Substitutionen
\Weq{e-3-80-15}{15}{%
}
einen Normalteiler von $\mathfrak{L}_0$ im Index 3.

Im Falle $p = 3$ ist die Gruppe $\mathfrak{L}_0$ isomorph mit der alternierenden Gruppe der Vertauschungen von vier Elementen. Es ist dies die Gruppe einer \emph{beliebigen} Gleichung vierten Grades, wenn die Quadratwurzel aus der Diskriminante dem Rationalitätsbereich adjungiert wird. Der Divisor \Go{\Here-e-3-80-15}{(15)} dieser Gruppe vom Index 3 liefert dann die in der Algebra bekannte kubische Resolvente der biquadratischen Gleichung.

Eine zur Gruppe \Go{\Here-e-3-80-15}{(15)} \emph{gehörige} Funktion der Wurzeln $v_\infty, v_0, v_1, v_2$ der Transformationsgleichung für den dritten Transformationsgrad ist z.\,B.
\[v_\infty v_0 + v_1 v_2\]
oder
\[(v_\infty - v_0)(v_1 - v_2).\]

Der Unterschied zwischen diesen beiden Funktionen ist der, daß die erstere durch die Substitution der Determinante $-1$
\[\begin{pmatrix} -1, & 0 \\ 0, & 1 \end{pmatrix}\]
ungeändert bleibt, während die zweite dabei ihr Zeichen ändert. Die erstere wird daher zu einer Gleichung dritten Grades mit \emph{rationalen} Koeffizienten führen, während in der kubischen Gleichung für die zweite noch $\sqrt{-3}$ auftritt (\Go{\Here-s-3-78}{\S\,78}).

\NextFolio{3}{299}\WSec{3}{81}{Nichtnormale Teiler von $\mathfrak{L}_0$.}{Nichtnormale Teiler von L₀.}
Wir fragen nun, indem wir den Fall $p = 3$ beiseite lassen, nach den nichtnormalen Teilern der Gruppe $\mathfrak{L}_0$, deren Index kleiner als $p+1$ ist; von der Existenz solcher Teiler hängt die Möglichkeit der Bildung von Resolventen der Transformationsgleichung ab, \emph{deren Grad niedriger ist als $p+1$.}

Zunächst läßt sich zeigen, daß der Index eines Teilers $\mathfrak{K}$ von $\mathfrak{L}_0$ niemals kleiner als $p$ sein kann.

Es sei
\Weq{}{1}{\mathfrak{K} = S_0,\ S_1,\ \ldots,\ S_{\nu-1}}
irgend ein Teiler von $\mathfrak{L}_0$ vom Grade $\nu$, und, wenn es möglich ist,
\Weq{}{2}{T = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
eine Substitution $p$ten Grades, die in $\mathfrak{L}_0$, aber nicht in $\mathfrak{K}$ vorkommt. Es kann dann auch, da $p$ Primzahl ist, keine niedrigere Potenz von $T$ als die $p$te in $\mathfrak{K}$ vorkommen. Die Nebengruppen
\Weq{}{3}{\mathfrak{K},\ T\mathfrak{K},\ T^2\mathfrak{K},\ \ldots,\ T^{p-1}\mathfrak{K}}
enthalten lauter \emph{voneinander verschiedene Elemente} $T^i S_k$, und demnach ist $\nu p$ höchstens gleich dem Grade der Gruppe $\mathfrak{L}_0$, d.\,h.:
\[\nu p \leqq p\,\frac{p^2-1}{2}.\]

Also ist der Index von $\mathfrak{K}$, d.\,h. der Quotient
\[p\,\frac{p^2-1}{2} : \nu\]
\emph{gleich $p$ oder größer als $p$.}

Ein Teiler $\mathfrak{K}$ von $\mathfrak{L}_0$, dessen Index kleiner als $p$ ist, muß daher \emph{sämtliche} Substitutionen $p$ten Grades enthalten, also auch (\Go{\Here-s-3-79}{\S\,79}, I.) alle Substitutionen $T$, in denen
\Weq{}{4}{\alpha + \delta \equiv 2 \pmod{p}}
ist.

Demnach enthält eine solche Gruppe $\mathfrak{K}$ zunächst die Substitution
\Weq{}{5}{A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}}
\NFolio{3}{300}und ihre Potenzen; ebenso die Substitutionen
\[\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 2, & 1 \\ -1, & 0 \end{pmatrix},\]
und folglich auch
\Weq{}{6}{B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} 2, & 1 \\ -1, & 0 \end{pmatrix}.}

Wenn aber die Substitutionen $A$, $B$ in $\mathfrak{K}$ enthalten sind, so muß $\mathfrak{K}$ nach \Go{\Here-s-3-79}{\S\,79} mit $\mathfrak{L}_0$ identisch sein. Wir haben also den Satz:

\emph{Der Index eines Teilers von $\mathfrak{L}_0$ kann nicht kleiner als $p$ sein.}

Unser Problem beschränkt sich also auf die Frage nach den Teilern von $\mathfrak{L}_0$ vom Index $p$ oder vom Grade $\dfrac{p^2-1}{2}$.

Es sei $\mathfrak{K}$ ein solcher Teiler und $S_0, S_1, \ldots, S_{\nu-1}$ seien seine Elemente, so daß die Zahl $\nu$ den Wert
\Weq{}{7}{\nu = \frac{p^2-1}{2}}
hat.

Da der Grad eines jeden Elementes einer Gruppe immer ein Teiler des Grades der Gruppe ist, so kann, da $\nu$ durch $p$ nicht teilbar ist, in $\mathfrak{K}$ \emph{kein} Element vom Grade $p$ vorkommen; nehmen wir also für $T$ die Substitution vom Grade $p$:
\Weq{}{8}{A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},}
so läßt sich die Gruppe $\mathfrak{L}_0$ in die $p$ Nebengruppen zerlegen:
\Weq{e-3-81-9}{9}{\mathfrak{L}_0 = \mathfrak{K},\ A\mathfrak{K},\ A^2\mathfrak{K}\ \ldots,\ A^{p-1}\mathfrak{K}.}

Mit $\mathfrak{K}$ sind von demselben Grade, also auch von demselben Index alle seine konjugierten Teiler
\[T\mathfrak{K}T^{-1}.\]

Es sei nun $g$ eine primitive Wurzel der Primzahl $p$, und
\Weq{}{10}{C = \begin{pmatrix} g, & 0 \\ 0, & g^{-1} \end{pmatrix},}
eine Substitution, die offenbar vom Grade $\dfrac{p-1}{2}$ ist. Diese muß, wie jede Substitution von $\mathfrak{L}_0$, in einer der Reihen \Go{\Here-e-3-81-9}{(9)} vorkommen; d.\,h. es gibt eine Substitution $S$ in $\mathfrak{K}$ und einen Exponenten $\lambda$, für den
\Weq{e-3-81-11}{11}{C = A^\lambda S,\quad S = A^{-\lambda} C.}

\NFolio{3}{301}Es läßt sich aber $\gamma$ weiter so bestimmen, daß
\Weq{}{12}{A^{\gamma-\lambda}CA^{-\gamma}=C,}
man erhält dafür die Bedingung
\[\gamma(g-g^{-1})\equiv\lambda g \pmod{p},\]
die, da $p>3$ ist, immer befriedigt werden kann; danach ist aber wegen \Go{\Here-e-3-81-11}{(11)}
\[C=A^{\gamma}SA^{-\gamma}.\]

Es kommt also $C$ in dem mit $\mathfrak{K}$ konjugierten Teiler $A^{\gamma}\mathfrak{K} A^{-\gamma}$ vor, und wir können also, indem diese Gruppe an Stelle von $\mathfrak{K}$ gesetzt wird, unbeschadet der Allgemeinheit annehmen, $\mathfrak{K}$ enthalte selbst die Substitution $C$.

Es kann nun in $\mathfrak{K}$ die Substitution
\[B=\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\]
entweder vorkommen oder nicht vorkommen. Im ersten Fall enthält $\mathfrak{K}$ auch alle aus $B$ und $C$ zusammengesetzten Substitutionen, die sämtlich von einer der beiden Formen sind:
\Weq{e-3-81-13}{13}{\begin{pmatrix}g^{r}, & 0\\ 0, & g^{-r}\end{pmatrix},\qquad r=0,1,\dots\frac{p-3}{2},}
\Weq{e-3-81-14}{14}{\Tight \begin{pmatrix}0, & g^{-r}\\ -g^{r}, & 0\end{pmatrix},}
und deren Anzahl $p-1$ beträgt. Im ersten Fall enthält also $\mathfrak{K}$ alle Substitutionen von der Form \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, im zweiten alle Substitutionen der Form \Go{\Here-e-3-81-13}{(13)} und \emph{keine} der Form \Go{\Here-e-3-81-14}{(14)}.

Es sei nun
\Weq{}{15}{V=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}}
eine in $\mathfrak{K}$ enthaltene Substitution, die weder in der Form \Go{\Here-e-3-81-13}{(13)}, noch in der Form \Go{\Here-e-3-81-14}{(14)} enthalten ist, bei der also weder $\alpha$ und $\delta$, noch $\beta$ und $\gamma$ zugleich kongruent mit $0$ sind. Dann sind die sämtlichen Substitutionen der Form
\Weq{e-3-81-16}{16}{C^{r}VC^{s}=\begin{pmatrix}\alpha g^{r+s}, & \beta g^{r-s}\\ \gamma g^{-r+s}, & \delta g^{-r-s}\end{pmatrix},}
wenn $r,s$ beide die Reihe der Zahlen durchlaufen:
\[0,1,2,\dots\frac{p-3}{2}\]
in $\mathfrak{K}$ enthalten und \emph{alle voneinander verschieden}. Denn sind zwei unter den Substitutionen \Go{\Here-e-3-81-16}{(16)} einander gleich, so muß
\NFolio{3}{302}es auch eine unter ihnen geben, die, ohne daß $r, s$ verschwinden, mit $V$ identisch wird. Dies verlangt aber
\[\begin{aligned}
\alpha\equiv\pm\alpha g^{r+s}, &\qquad \beta\equiv\pm\beta g^{r-s}\\
\gamma\equiv\pm\gamma g^{-r+s}, &\qquad \delta\equiv\pm\delta g^{-r-s} \pmod{p},
\end{aligned}\]
wo in allen vier Formeln die oberen oder die unteren Zeichen gelten, also, da weder $\alpha$ und $\delta$, noch $\beta$ und $\gamma$ gleichzeitig verschwinden,
\[r+s\equiv 0,\qquad r-s\equiv 0 \pmod{p-1},\]
oder
\[r+s\equiv\frac{p-1}{2},\qquad r-s\equiv\frac{p-1}{2} \pmod{p-1},\]
also in beiden Fällen
\[r\equiv 0,\qquad s\equiv 0\ \left(\mathrm{mod}\ \frac{p-1}{2}\right),\qquad\text{w.\,z.\,b.\,w.}\]

In der Form \Go{\Here-e-3-81-16}{(16)} sind also $\left(\dfrac{p-1}{2}\right)^2$ \emph{verschiedene Substitutionen enthalten}. Ist damit die Gruppe $\mathfrak{K}$ noch nicht erschöpft, so wähle man eine nicht in \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)} enthaltene Substitution $V'$ und bilde in gleicher Weise die Reihe
\Weq{e-3-81-17}{17}{C^{r}V'C^{s},}
deren Substitutionen sowohl unter sich als auch von den in \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)} enthaltenen verschieden sind, und fahre auf diese Weise fort, bis die ganze Gruppe $\mathfrak{K}$ erschöpft ist.

Bezeichnen wir die Anzahl der so gebildeten Reihen \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)}, $\dots$ mit $q$, so ergibt sich also der Grad der Gruppe $\mathfrak{K}$:

1. wenn $B$ in $\mathfrak{K}$ nicht vorkommt:
\[=\frac{p-1}{2}+q\left(\frac{p-1}{2}\right)^2;\]

2. wenn $B$ in $\mathfrak{K}$ vorkommt:
\[=p-1+q\left(\frac{p-1}{2}\right)^2,\]
und diese Zahl soll also nach der Forderung unserer Aufgabe
\[=\frac{(p-1)(p+1)}{2}\]
sein. Hieraus aber ergibt sich, daß der Fall 1. unmöglich ist, denn es müßte in diesem Falle
\[q\left(\frac{p-1}{2}\right)=p,\]
\NFolio{3}{303}also
\[q=p,\qquad p=3\]
sein, was wir ausgeschlossen haben.

Im Falle 2. aber folgt für jedes beliebige $p$:
\[q=2.\]

Daher muß in $\mathfrak{K}$ jedenfalls die Substitution $B$ vorkommen, und die gesuchte Gruppe ist durch \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)} erschöpft.

Wir zeigen zunächst, daß in den beiden Substitutionen $V, V'$ der Gruppe $\mathfrak{K}$ keine der Zahlen $\alpha,\Br \beta,\Br \gamma,\Br \delta,\Br \alpha',\Br \beta',\Br \gamma',\Br \delta'$ kongruent $0$ sein kann.

Es kommt nämlich, wie wir schon gesehen haben, in $\mathfrak{K}$ nicht vor
\[\begin{pmatrix}1, & 0\\ \gamma, & 1\end{pmatrix},\]
wenn $\gamma$ von $0$ verschieden ist, also auch nicht
\[\begin{pmatrix}\alpha, & 0\\ 0, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}1, & 0\\ \alpha\gamma, & 1\end{pmatrix}=\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix},\]
wenn $\alpha$ beliebig ist; und folglich auch nicht
\[\begin{aligned}
\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix} &=\begin{pmatrix}0, & \alpha\\ -\alpha^{-1}, & \gamma\end{pmatrix}\\
\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix} &=\begin{pmatrix}\gamma, & \alpha^{-1}\\ -\alpha, & 0\end{pmatrix}\\
\begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix}\begin{pmatrix}0, & \alpha\\ -\alpha^{-1}, & -\gamma\end{pmatrix} &=\begin{pmatrix}\alpha^{-1}, & \gamma\\ 0, & \alpha\end{pmatrix},
\end{aligned}\]
worin alle Substitutionen $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ enthalten sind, in denen eine der vier Zahlen $\alpha,\beta,\gamma,\delta$ kongruent mit $0$ ist.

Die Substitutionen des Systems \Go{\Here-e-3-81-16}{(16)} bezeichnen wir jetzt mit
\[W=\begin{pmatrix}\alpha g^{r+s}, & \beta g^{r-s}\\ \gamma g^{-r+s}, & \delta g^{-r-s}\end{pmatrix},\]
und setzen
\Weq{e-3-81-18}{18}{\xi\equiv\alpha g^{r+s},\qquad \varrho\equiv\alpha^{-1}\beta g^{-2s}}
\Weq{e-3-81-19}{19}{\Tight \alpha\delta\equiv m,\qquad \beta\gamma\equiv m-1 \pmod{p}.}
$m$ ändert sich nicht, wenn $V$ durch eine beliebige Substitution des Systems \Go{\Here-e-3-81-16}{(16)} ersetzt wird. Die Zahl $m'$ soll die entsprechende Bedeutung für das System \Go{\Here-e-3-81-17}{(17)} haben; $\xi$ kann in jedem dieser beiden Systeme jeden der Werte
\Weq{e-3-81-20}{20}{1,2,\dots p-1}
\NFolio{3}{304}annehmen, \emph{und $\varrho$ durchläuft, je nachdem $\alpha^{-1}\beta$ quadratischer Rest oder Nichtrest ist, in einem System die Reihe der Reste oder der Nichtreste}. Die Änderung des Vorzeichens von $\xi$ gibt keine neue Substitution $W$. Hiernach können wir $W$ so darstellen:
\Weq{e-3-81-21}{21}{W=\begin{pmatrix}\xi, & \xi\varrho\\ \xi^{-1}\varrho^{-1}(m-1), & \xi^{-1}m\end{pmatrix}.}

Da nun das Quadrat von $W$
\[W^2=\begin{pmatrix}\xi^2+m-1, & (\xi^2+m)\varrho\\ \xi^{-2}\varrho^{-1}(m-1)(\xi^2+m), & [(m-1)\xi^2+m^2]\xi^{-2}\end{pmatrix}\]
zu $\mathfrak{K}$ gehören muß, so ist es unter einem der Systeme \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)} enthalten, woraus sich folgende vier Möglichkeiten ergeben:
\Weq{e-3-81-22}{22}{\begin{aligned}
1.&\quad \xi^2+m\equiv 0,\\
2.&\quad \xi^2+m-1\equiv 0,\quad (m-1)\xi^2+m^2\equiv 0,\\
3.&\quad (\xi^2+m-1)[(m-1)\xi^2+m^2]\equiv m\xi^2,\\
4.&\quad (\xi^2+m-1)[(m-1)\xi^2+m^2]\equiv m'\xi^2,
\end{aligned}}
und jeder der $p-1$ Werte \Go{\Here-e-3-81-20}{(20)}, für $\xi$ gesetzt, muß einem dieser vier Fälle genügen. Wenn eine der Kongruenzen \Go{\Here-e-3-81-22}{(22)}, 2. erfüllt ist, so muß die andere daraus folgen, was nur möglich ist, wenn
\Weq{e-3-81-23}{23}{2m\equiv 1,\qquad \xi^2\equiv m \pmod{p}.}

Nun hat eine Kongruenz in bezug auf einen Primzahlmodul \emph{höchstens} so viele inkongruente Wurzeln, als der Grad der Kongruenz beträgt; 1. und 2. können also höchstens für je zwei, 3. und 4. höchstens für je vier Werte von $\xi$ befriedigt sein; also gibt es im ganzen höchstens zwölf Werte von $\xi$, die \emph{einer} der vier Kongruenzen \Go{\Here-e-3-81-22}{(22)} genügen.

Daraus folgt:
\[p-1\leqq 12,\qquad p\leqq 13.\]

Ist aber $p=13$, so muß \emph{jede} der Kongruenzen \Go{\Here-e-3-81-22}{(22)} die Maximalzahl von Wurzeln haben; es muß also auch 2. für zwei Werte von $\xi$ befriedigt sein; dann müßte nach \Go{\Here-e-3-81-23}{(23)} $m\equiv 7$, $\xi^2\equiv 7 \pmod{13}$ sein, was unmöglich ist, da $7$ quadratischer Nichtrest von $13$ ist.

\emph{Ein Teiler von $\mathfrak{L}_0$ vom Index $p$ existiert also nicht, wenn $p>11$ ist.}

\NextFolio{3}{305}\WSec{3}{82}{Teiler von $\mathfrak{L}_0$ vom Index $p$ für $p = 5, 7, 11$.}{Teiler von L₀ vom Index p für p = 5, 7, 11.}
Es bleibt die Möglichkeit übrig, daß für $p = 5, 7, 11$ Teiler von $\mathfrak{L}_0$ vom Index $p$ existieren.

1. $p = 5$. Wir untersuchen zunächst den Fall $p = 5$. Da $m$ und $m - 1$ nicht kongruent 0 sein können, so bleiben für $m$ die Annahmen
\[m \equiv 2, 3, 4 \pmod{p}.\]

Ersetzen wir aber die Substitution $W$ \Go{\Here-e-3-81-21}{\S\,81, (21)} durch
\Weq{e-3-82-1}{1}{WB = \begin{pmatrix} -\xi\varrho, & \xi \\ -\xi^{-1}m, & \xi^{-1}\varrho^{-1}(m-1) \end{pmatrix},}
wodurch $m$ in $1 - m$ übergeht, so kommt der Fall $m \equiv 4$ auf den Fall $m \equiv 2$ zurück.

Für $m \equiv 2$ ist aber \Go{\Here-e-3-81-23}{(23), \S\,81} nicht erfüllt, und von den Kongruenzen \Go{\Here-e-3-81-22}{(22)} ist keine möglich, da $\pm 2$ Nichtreste von 5 sind und die linken Seiten von \Go{\Here-e-3-81-22}{(22)}, 3., 4. sich für $m = 2$ auf $\xi^4 - 1$ reduzieren, was für jedes von Null verschiedene $\xi$ durch 5 teilbar ist. Es bleibt also nur übrig, daß
\Weq{}{2}{m \equiv 3, \quad m' \equiv 3 \pmod{5}}
und die beiden Systeme $W, W'$ [\Go{\Here-e-3-81-16}{\S\,81, (16)}, \Go{\Here-e-3-81-17}{(17)}] können sich nur dadurch voneinander unterscheiden, daß $\alpha^{-1}\beta$ und also auch $\varrho$ in dem einen quadratischer Rest, in dem anderen quadratischer Nichtrest von 5 ist. Die gesuchte Gruppe besteht also, falls sie existiert, aus den 12 in den drei Formen
\Weq{e-3-82-3}{3}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \quad \begin{pmatrix} 0, & \xi \\ -\xi^{-1}, & 0 \end{pmatrix}, \quad \begin{pmatrix} \xi, & \eta \\ 2\eta^{-1}, & 3\xi^{-1} \end{pmatrix}}
enthaltenen Substitutionen, worin
\[\xi \equiv 1, 2, \quad \eta \equiv \pm 1, \pm 2 \pmod{5}\]
zu setzen ist.

2. $p = 7, 11$.

Da $-1$ für $p = 7, 11$ unter den quadratischen Nichtresten zu finden ist, so gehört die zusammengesetzte Substitution $WB$, \Go{\Here-e-3-82-1}{(1)}, zu den $W'$ [weil der quadratische Charakter der in \Go{\Here-e-3-81-18}{(18), \S\,81} mit $\varrho$ bezeichneten Größe in $W$ und $WB$ der entgegengesetzte ist]. Demnach ist nach \Go{\Here-e-3-82-1}{(1)} und \Go{\Here-e-3-81-19}{\S\,81, (19)}, \Go{\Here-e-3-81-21}{(21)} $\beta'\gamma' \equiv -m \equiv m' - 1$, also:
\Weq{e-3-82-4}{4}{m + m' \equiv 1 \pmod{p}.}

\NFolio{3}{306}Für $p = 7$ bleiben also, da die Vertauschung von $m$ mit $m'$ nichts Neues liefert, die drei folgenden Möglichkeiten: 1. $m \equiv 2$, $m' \equiv 6$. 2. $m \equiv 3$, $m' \equiv 5$. 3. $m \equiv 4$, $m' \equiv 4$.

Im Falle 1. ist von den Kongruenzen \Go{\Here-e-3-81-22}{\S\,81, (22)}, 1. und 2. unmöglich; also müßte für jedes $\xi$ eine der beiden Kongruenzen 3., 4. erfüllt sein, die hier lauten:
\[(\xi^2 + 1)(\xi^2 + 4) \equiv 2\xi^2, 6\xi^2 \pmod{7},\]
\emph{deren keine für $\xi \equiv 1$ erfüllt ist.}

Im Falle 3. ist \Go{\Here-e-3-81-22}{(22)}, 1. nicht erfüllbar und \Go{\Here-e-3-81-22}{(22)}, 2. ist für $\xi^2 \equiv 4$ erfüllt; daher muß für $\xi^2 \equiv 1, 2$ die Kongruenz \Go{\Here-e-3-81-22}{(22)} 3. oder 4.:
\[(\xi^2 + 3)(3\xi^2 + 2) \equiv 4\xi^2 \pmod{7}\]
erfüllt sein, was wieder nicht der Fall ist. Es bleibt also für $p = 7$ allein übrig:
\Weq{}{5}{m \equiv 3, \quad m' \equiv 5 \pmod{7}.}

Für $p = 11$ ist von vornherein die Möglichkeit auszuschließen, daß die Kongruenzen \Go{\Here-e-3-81-22}{(22)}, 2. erfüllt seien, weil in diesem Falle infolge von \Go{\Here-e-3-82-4}{(4)} und \Go{\Here-e-3-81-23}{\S\,81, (23)}:
\[m \equiv m'\]
sein müßte; dann wären \Go{\Here-e-3-81-22}{(22)}, 3., 4. nicht verschieden und die Kongruenzen \Go{\Here-e-3-81-22}{(22)} könnten zusammen höchstens acht Wurzeln haben und nicht zehn, wie es doch sein müßte.

Es müssen also die Kongruenzen \Go{\Here-e-3-81-22}{(22)}, 1., 3., 4 jede die Maximalzahl von Wurzeln haben, und es muß, damit 1. erfüllt sei, $m$, und aus gleichen Gründen $m'$ quadratischer Nichtrest von 11 sein. Dieser Bedingung und gleichzeitig der Bedingung \Go{\Here-e-3-82-4}{(4)} genügen aber nur die beiden Zahlen
\Weq{}{6}{m, m' \equiv 2, -1 \pmod{11}.}

Die gesuchten Gruppen bestehen also in diesen beiden Fällen, falls sie existieren, aus folgenden Substitutionen:

$p = 7$
\Weq{e-3-82-7}{7}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \ \begin{pmatrix} 0, & \xi \\ \xi^{-1}, & 0 \end{pmatrix}, \ \begin{pmatrix} \xi & \xi\varrho \\ 2\xi^{-1}\varrho^{-1}, & 3\xi^{-1} \end{pmatrix}, \ \begin{pmatrix} -\xi\varrho, & \xi \\ -3\xi^{-1}, & 2\xi^{-1}\varrho^{-1} \end{pmatrix}\Sic{3x618}}
\[\Tight \xi \equiv 1, 2, 3 \pmod{7},\]

$p = 11$
\Weq{e-3-82-8}{8}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \ \begin{pmatrix} 0, & \xi \\ -\xi^{-1}, & 0 \end{pmatrix}, \ \begin{pmatrix} \xi, & \xi\varrho \\ \xi^{-1}\varrho^{-1}, & 2\xi^{-1} \end{pmatrix}, \ \begin{pmatrix} -\xi\varrho, & \xi \\ -2\xi^{-1}, & \xi^{-1}\varrho^{-1} \end{pmatrix}}
\[\Tight \xi \equiv 1, 2, 3, 4, 5 \pmod{11};\]
\NFolio{3}{307}$\varrho$ durchläuft in \Go{\Here-e-3-82-7}{(7)} und \Go{\Here-e-3-82-8}{(8)} entweder die Reihe der quadratischen Reste oder die der Nichtreste, so daß man für $p = 7$ oder 11 \emph{je zwei Gruppen vom Index $p$ erhält.}

Daß die in \Go{\Here-e-3-82-3}{(3)}, \Go{\Here-e-3-82-7}{(7)}, \Go{\Here-e-3-82-8}{(8)} zusammengestellten Substitutionssysteme wirklich Gruppen konstituieren, läßt sich durch direkte Zusammensetzung auf verschiedene Arten nachweisen. Einfacher gelangt man zu diesem Beweise aber dadurch, daß man Funktionen der $v_z$, \Go{\Here-e-3-78-7}{\S\,78, (7)}, bildet, die durch die Substitutionen dieser Systeme ungeändert bleiben, und durch die Substitutionen von $\mathfrak{L}_0$ überhaupt nur $p$ verschiedene Werte erhalten.

Die Systeme \Go{\Here-e-3-82-3}{(3)}, \Go{\Here-e-3-82-7}{(7)}, \Go{\Here-e-3-82-8}{(8)} lassen sich, wie aus ihrer Entstehungsweise hervorgeht, durch wiederholte Anwendung von $B, C, U, U'$ zusammensetzen, wenn $U, U'$ irgend zwei spezielle Substitutionen $W, W'$ sind. Für $p = 5$ gehört $U^2$ und für $p = 7, 11$ gehört $UB$ zu den $W'$, so daß $U'$ noch weggelassen werden kann. Wählen wir $U$ irgendwie beliebig, und nehmen für die primitive Wurzel $g$ in $C$ für $p = 5, 7, 11$ bzw. $2, -2, 2$, so können wir die Gruppe \Go{\Here-e-3-82-3}{(3)} zusammensetzen aus:
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & 1 \\ 2, & 3 \end{pmatrix} \quad (p = 5),\]
die Gruppe \Go{\Here-e-3-82-7}{(7)} aus:
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 4 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & \pm 1 \\ \pm 2, & 3 \end{pmatrix} \quad (p = 7),\]
die Gruppe \Go{\Here-e-3-82-8}{(8)} aus:
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 6 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & \pm 1 \\ \pm 1, & 2 \end{pmatrix} \quad (p = 11),\]
wo in den beiden letzten Fällen aus den doppelten Vorzeichen die oben erwähnten zwei verschiedenen Gruppen entspringen.

Wir stellen nun die diesen Substitutionen entsprechenden Vertauschungen der Indizes $z$ zusammen [\Go{\Here-e-3-79-3}{\S\,79, (3)}].

$p = 5$:
\[\begin{array}{ccccccl}
z = \infty, & 0, & 1, & 2, & 3, & 4 & \\
0, & \infty, & 4, & 2, & 3, & 1 & (B)\\
\infty, & 0, & 4, & 3, & 2, & 1 & (C)\\
4, & 1, & 2, & 0, & \infty, & 3 & (U).
\end{array}\]

Es werden also durch $B, C, U$ die Indexpaare
\[(\infty, 0), \quad (1, 4), \quad (2, 3)\]
\NFolio{3}{308}nicht auseinandergerissen, sondern nur untereinander vertauscht. Überdies werden jedesmal in zweien dieser Paare die Elemente vertauscht. Bilden wir daher eine Funktion wie
\Weq{e-3-82-9}{9}{V = (v_\infty - v_0)(v_1 - v_4)(v_2 - v_3),}
so bleibt diese durch $B, C, U$ und also durch das ganze System \Go{\Here-e-3-82-3}{(3)} ungeändert, während sie durch wiederholte Anwendung der zyklischen Vertauschung $(0, 1, 2, 3, 4)$, d.\,h. der Substitution
\[A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}\]
\emph{fünf} verschiedene Werte erhält. Aus $A$ und $B$ läßt sich aber [\Go{\Here-e-3-79-10}{\S\,79, (10)}] die ganze Gruppe $\mathfrak{L}_0$ zusammensetzen, und $V$ erhält daher durch Anwendung von $\mathfrak{L}_0$ nicht mehr als fünf Werte.

Die fünf Werte von $V$ sind die Wurzeln einer Gleichung fünften Grades.

Für $p = 7$ ist
\[B = \left(z, -\frac{1}{z}\right), \quad C = (z, 4z), \quad U = \left(z, \frac{\mp 2 + z}{3 \mp z}\right).\]

Zur besseren Übersicht stellen wir noch $B, C, U$ durch die \emph{zyklischen Vertauschungen} dar, die durch sie in den acht Werten von $z$ hervorgerufen werden:
\[\begin{aligned}
B &= (0, \infty)(1, -1)(2, 3)(-2, -3), \\
C &= (1, -3, 2)(-1, 3, -2), \\
U &= (\infty, \mp 1, \pm 1, \pm 3)(0, \mp 3, \mp 2, \pm 2),
\end{aligned}\]
und daraus erhält man die \emph{siebenwertige Funktion}
\Weq{e-3-82-10}{10}{V = (v_\infty - v_0)(v_{\mp 1} - v_{\mp 3})(v_{\pm 1} - v_{\mp 2})(v_{\pm 3} - v_{\pm 2}),}
worin das eine oder das andere Zeichen genommen werden kann.

Für $p = 11$ ist
\[B = \left(z, -\frac{1}{z}\right), \quad C = (z, 4z), \quad U = \left(z, \frac{\mp 1 + z}{2 \mp z}\right),\]
oder durch die Zyklen dargestellt:
\[\begin{aligned}
B &= (0, \infty)(1, -1)(2, 5)(-2, -5)(3, -4)(-3, 4), \\
C &= (1, 4, 5, -2, 3)(-1, -4, -5, 2, -3), \\
U &= (\infty, \mp 1, \pm 3, \mp 2, \pm 2)(0, \pm 5, \mp 5, \mp 4, \pm 1),
\end{aligned}\]
woraus die beiden 11wertigen Funktionen
\Weq{e-3-82-11}{11}{V = (v_\infty - v_0)(v_{\mp 1} - v_{\pm 5})(v_{\pm 3} - v_{\mp 5})(v_{\mp 2} - v_{\mp 4})(v_{\pm 2} - v_{\pm 1})(v_{\pm 4} - v_{\mp 3}).}

\NFolio{3}{309}Hierbei ist noch folgende Bemerkung von Interesse. Die Resolventen $p$ten Grades, deren Wurzeln die Größen \Go{\Here-e-3-82-9}{(9)}, \Go{\Here-e-3-82-10}{(10)}, \Go{\Here-e-3-82-11}{(11)} sind, enthalten nach \Go{\Here-s-3-78}{\S\,78} in ihren Koeffizienten noch $\sqrt{\pm p}$.

Die Gruppe $\mathfrak{L}_0$ wird aber zur Gruppe $\mathfrak{L}$ erweitert, wenn wir \emph{eine} lineare Substitution von der Form \Go{\Here-e-3-78-13}{\S\,78, (13)} hinzufügen, in der $a\partial - bc$ quadratischer Nichtrest ist, also etwa:
\[\begin{aligned}
\text{für } p&=5 & &(z,\,2z)\\
\text{für } p&=7,\,11 & &(z,\,-z).
\end{aligned}\]

Durch Anwendung dieser Substitution geht aber der Wert \Go{\Here-e-3-82-9}{(9)}
\[V = (v_\infty - v_0)(v_1 - v_4)(v_2 - v_3)\]
in den entgegengesetzten über, und daraus folgt, daß, wenn $p=5$ ist, $V^2$ einer Gleichung 5ten Grades mit \emph{rationalen} Zahlenkoeffizienten genügt. Daraus schließt man, daß in der Gleichung für $V$ die Koeffizienten der ungeraden Potenzen den Faktor $\sqrt5$ haben, während die anderen rational sind, oder daß man für die Unbekannte $\sqrt5\,V$ eine Gleichung mit \emph{rationalen Koeffizienten} erhält.

Für $p=7,\,11$ gehen die den beiden Vorzeichen in \Go{\Here-e-3-82-10}{(10)} oder \Go{\Here-e-3-82-11}{(11)} entsprechenden Ausdrücke durch die Vertauschung $(z,-z)$ ineinander über. Die Resolventen 7ten oder 11ten Grades, denen einer der beiden Ausdrücke \Go{\Here-e-3-82-10}{(10)} bzw. \Go{\Here-e-3-82-11}{(11)} genügt, gehen also durch Änderung des Vorzeichens von $\sqrt{-7}$, $\sqrt{-11}$ ineinander über.

\WSec{3}{83}{Verschiedene Resolventen 5ten Grades für den 5ten Transformationsgrad.}{Verschiedene Resolventen 5ten Grades für den 5ten Transformationsgrad.}
Bei der Bildung der Resolventen $p$ten Grades beschränken wir uns hier auf den Fall $p=5$.

Diesen Resolventen kann man sehr mannigfaltige Formen geben, indem man nicht nur in der Funktion $V$, \Go{\Here-e-3-82-9}{(9) des vorigen Paragraphen} für die Größen $v$ die Wurzeln einer \emph{beliebigen} Transformationsgleichung wählen, sondern auch $V$ durch mancherlei andere Funktionen ersetzen kann, etwa durch
\[(v_\infty + v_0)(v_1+v_4)(v_2+v_3),\]
oder durch
\[v_\infty v_0 + v_1 v_4 + v_2 v_3.\]

\NFolio{3}{310}Wir wollen zunächst die Transformationsgleichung \Go{\Here-e-3-72-8}{\S\,72, (8)}'
in der jetzt in Übereinstimmung mit dem vorigen Paragraphen
$v$ für $x$ gesetzt ist:
\Weq{e-3-83-1}{1}{v^6 + 10\,v^3 - \gamma_2 v + 5 = 0}
anwenden. Hierin ist, wenn
\[c \equiv 0 \pmod{12}, \quad z \equiv c \pmod{5}\]
ist,
\Weq{e-3-83-2}{2}{v_\infty = 5\left(\frac{\eta(5\omega)}{\eta\,\omega}\right)^2, \quad v_z = \left(\frac{\eta\left(\dfrac{\omega+c}{5}\right)}{\eta(\omega)}\right)^2.}

Nehmen wir dann
\Weq{e-3-83-3}{3}{\begin{aligned}
\sqrt{5}\,w_z &= (v_\infty - v_z)(v_{z+1} - v_{z-1})(v_{z-2} - v_{z+2}) \\
&= (v_\infty - v_c)(v_{c+12} - v_{c-12})(v_{c+24} - v_{c-24}), \\
z &= 0, 1, 2, 3, 4, \quad c = 0, \pm 12, \pm 24,
\end{aligned}}
so sind nach der Schlußbemerkung \Go{\Here-s-3-82}{des vorigen Paragraphen} die
$w_0$, $w_1$, $w_2$, $w_3$, $w_4$ die Wurzeln einer Gleichung 5ten Grades,
deren Koeffizienten rational aus $\gamma_2$ und rationalen Zahlen gebildet
sind.

Beachtet man aber die Relationen [\Go{\Here-e-3-54-14}{\S\,54, (14)}]:
\[\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}} \gamma_2(\omega), \quad \gamma_2\left(-\frac{1}{\omega}\right) = \gamma_2(\omega),\]
so folgt aus der Form von \Go{\Here-e-3-83-1}{(1)}, daß durch die Vertauschung
$(\omega, \omega+1)$ die Wurzeln $v$, abgesehen von einer Umstellung, den
Faktor $e^{\frac{2\pi i}{3}}$ annehmen, während sie durch $\left(\omega, -\dfrac{1}{\omega}\right)$ ungeändert
bleiben.

Die $w_z$ vertauschen sich also nur untereinander, und
ihre symmetrischen Funktionen bleiben \emph{ungeändert} und hängen
daher rational nur von der Invariante $j(\omega)$ ab. Die Koeffizienten
in der Gleichung für $w$ können überdies für kein endliches $j(\omega)$
unendlich werden und sind demnach \emph{ganze Funktionen}
von $j(\omega)$.

Ein weiterer Aufschluß über diese Koeffizienten ergibt sich
durch die Entwickelung nach steigenden Potenzen von $q$. Die
Entwickelungen der $v$ haben nach \Go{\Here-e-3-83-2}{(2)} die Anfänge
\[v_\infty = 5\,q^{\frac{2}{3}} + \cdots, \quad v_z = e^{\frac{c}{12}\frac{2\pi i}{5}} q^{-\frac{2}{15}} + \cdots,\]
und daraus folgt mit Benutzung der bekannten Gleichung
\[4\sin\frac{2\pi}{5}\cdot\sin\frac{4\pi}{5} = \sqrt{5}\]
\NFolio{3}{311}der Anfang der Entwickelung für $w_z$:
\Weq{e-3-83-4}{4}{w_z = q^{-\frac{2}{5}} e^{\frac{c}{2}\frac{\pi i}{5}} + \cdots}

Hieraus folgt, daß die Potenzsummen der $w_z$ bis zur vierten einschließlich Konstanten sind, da sie nicht einmal die erste Potenz von $j(\omega)$ enthalten können, und daß das Produkt der $w_z$ eine \emph{lineare} Funktion von $j(w)$\Sic{3x619} sein muß,
in der $j(\omega)$ den Koeffizienten 1 hat.

Die Gleichung der $w$ hat daher die Form:
\Weq{e-3-83-5}{5}{w^5 + b_1 w^4 + b_2 w^3 + b_3 w^2 + b_4 w + b_5 = j(\omega),}
wenn die $b$ rationale Zahlen sind. Diese Koeffizienten lassen sich dadurch berechnen, daß man die Entwickelung \Go{\Here-e-3-83-4}{(4)} weiter fortsetzt. Wir schlagen hier einen anderen Weg ein, der, streng genommen, zu der im nächsten Teil behandelten komplexen Multiplikation gehört, bei seiner Einfachheit aber trotzdem ganz wohl hier seine Stelle finden kann.

Setzen wir $\omega = i = \sqrt{-1}$, so ist
\[\omega = -\frac{1}{\omega}\]
und infolgedessen ist [\Go{\Here-e-3-34-11}{\S\,34, (11)}, \Go{\Here-e-3-34-12}{(12)}, \Go{\Here-e-3-34-14}{(14)}]:
\[f_1(i) = f_2(i) = \sqrt[8]{2}, \quad f(i) = \sqrt[4]{2},\]
also [\Go{\Here-e-3-54-5}{\S\,54, (5)}]:
\Weq{e-3-83-6}{6}{\gamma_3(i) = 0, \quad \gamma_2(i) = 12, \quad j(i) = 12^3.}

Man findet aber ferner aus den Transformationsformeln für $\eta(\omega)$ [\Go{\Here-e-3-34-4}{\S\,34, (4)}, \Go{\Here-e-3-34-5}{(5)}]:
\[\eta(\omega+1) = e^{\frac{\pi i}{12}} \eta(\omega), \quad \eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\,\eta(\omega),\]
wenn man auf die Zerlegung
\[5 = (2+i)(2-i)\]
Rücksicht nimmt:
\[\eta\left(\frac{12+i}{5}\right) = e^{\frac{\pi i}{6}} \eta\left(\frac{2+i}{5}\right) = e^{\frac{\pi i}{6}} \eta\left(\frac{1}{2-i}\right) = \sqrt{1+2i}\,\eta(i),\]
also
\[v_2 = 1+2i, \quad v_3 = 1-2i,\]
und man kann jetzt, da für $\gamma_2 = 12$ zwei Wurzeln der Gleichung \Go{\Here-e-3-83-1}{(1)} bekannt sind, für diesen besonderen Wert von $\gamma_2$ den linken Teil dieser Gleichung leicht in Faktoren zerlegen:
\[v^6 + 10v^3 - 12v + 5 = (v^2+2v+5)(v^2+v-1)^2, \Sic{3x620}\]
\NFolio{3}{312}woraus zu schließen:
\Weq{e-3-83-7}{7}{\begin{aligned} v_\infty &= v_0 = \frac{-1+\sqrt5}{2}, \\ v_1 &= v_4 = \frac{-1-\sqrt5}{2}. \end{aligned}}
($v_0$, $v_\infty$ müssen, da in ihnen $q$ reell ist, positiv sein.)

Aus \Go{\Here-e-3-83-3}{(3)} ergibt sich sodann:
\Weq{}{8}{\begin{aligned} w_0 &= 0, \quad w_1 = w_3 = -5-2i\sqrt5, \\ w_2 &= w_4 = -5+2i\sqrt5. \end{aligned}\Sic{3x621}}

Dies müssen die Wurzeln von \Go{\Here-e-3-83-5}{(5)} sein für $j=12^3$ und daraus erhält man die gesuchte Resolvente in der Form:
\Weq{e-3-83-9}{9}{w(w^2+10w+45)^2 = j(\omega) - 12^3 = \gamma_3^2.}

Diese Gleichung läßt sich auch in die Form bringen:
\Weq{e-3-83-10}{10}{(w+3)^3(w^2+11w+64) = j(\omega) = \gamma_2^3,}
auf die man auch direkt kommt, wenn man, anstatt $\omega=i$ zu setzen,
\[\omega = \frac{-1+i\sqrt3}{2}\]
annimmt.

Die gefundene Resolvente vereinfacht sich noch, wenn man [nach \Go{\Here-e-3-83-9}{(9)}]:
\[z = \sqrt{w} = \frac{\gamma_3}{w^2+10w+45}\]
setzt:
\Weq{}{11}{z^5+10z^3+45z = \gamma_3,}
oder wenn man [nach \Go{\Here-e-3-83-10}{(10)}]
\Weq{}{12}{w^2+11w+64 = y^3, \quad y = \frac{\gamma_2}{w+3}}
setzt:
\Weq{e-3-83-13}{13}{y^5 - 40y^2 - 5\gamma_2 y - \gamma_2^2 = 0,}
eine Gleichung, die sich auch ergibt, wenn man von vornherein die Annahme macht:
\[2y = v_\infty v_0 + v_1 v_4 + v_2 v_3.\]

In der Gleichung \Go{\Here-e-3-83-13}{(13)} fehlen, wie man sieht, die dritte und die vierte Potenz der Unbekannten. Dieselbe Eigenschaft kommt auch, wie leicht nachzuweisen ist, der Gleichung zu, deren Wurzeln
\Weq{}{14}{\Folio{3}{313}x = y(\lambda+\mu z) = \frac{(\lambda+\mu z)\gamma_2}{z^2+3}}
\footnote{Vgl. Kiepert, Auflösung der Gleichung 5ten Grades. Crelles Journal, Bd.~87, S.~114.}
sind, wenn $\lambda, \mu$ beliebige Parameter bedeuten, die für alle fünf
Werte $x$ die gleichen sind.

Setzt man diese Gleichung in die Form
\Weq{e-3-83-15}{15}{x^5 - 5ax^3 - 5b\gamma_2 x - bc\gamma_2^2 = 0,\Sic{3x624}\Sic{3x623}}
so ergeben sich nach einigen Rechnungen mit Benutzung der besonderen
Werte von $x$ für $\gamma_3=0$ und $\gamma_3=\infty$ für $a, b, c$ die
folgenden Ausdrücke:
\Weq{e-3-83-16}{16}{\begin{aligned}
a &= 8\lambda^3 - 72\lambda\mu^2 + \gamma_3(\lambda^2\mu - \mu^3),\\
b &= \lambda^4 + 18\lambda^2\mu^2 - 27\mu^4 + \gamma_3\lambda\mu^3,\\
c &= \lambda^5 + 10\lambda^3\mu^2 + 45\lambda\mu^3 + \gamma_3\mu^5.
\end{aligned}\Sic{3x622}}

\Strich

Es soll noch eine Resolvente 5ten Grades mit Benutzung der Funktion
$f(\omega)$ gebildet werden.

Wir setzen:
\Weq{}{17}{\begin{gathered}
u = f(\omega), \quad v_\infty = f(5\omega), \quad v_z = f\left(\frac{\omega+c}{5}\right)\\
c \equiv 0 \pmod{48}, \quad z \equiv c \pmod{5},
\end{gathered}}
und haben nach \Go{\Here-s-3-73}{\S\,73} zwischen $u$ und $v$ die Gleichung 6ten Grades:
\Weq{e-3-83-18}{18}{u^6 + v^6 - u^5v^5 + 4uv = 0.}

Wir untersuchen den Einfluß, den die drei Vertauschungen
\[(\omega, \omega+2), \quad \left(\omega, -\frac{1}{\omega}\right), \quad
\left(\omega, \frac{\omega-1}{\omega+1}\right)\]
auf die Größen $v_z$ haben. Durch diese Vertauschungen geht $c$ über in
$c_1, c_2, c'$, die nach \Go{\Here-e-3-69-9}{\S\,69, (9)}, \Go{\Here-e-3-69-11}{(11)} und \Go{\Here-e-3-73-6}{\S\,73, (6)} durch die
Kongruenzen
\Weq{}{19}{c_1 \equiv c+2, \quad c_2 \equiv -\frac{1}{c}, \quad c' \equiv \frac{c-1}{c+1} \pmod{5}}
bestimmt sind. Abgesehen von dieser Änderung des Index gehen nach \Go{\Here-e-3-73-4}{\S\,73,
(4)} und \Go{\Here-e-3-73-9}{(9)} die $v$ über in
\Weq{}{20}{e^{-\frac{5\pi i}{12}}v, \quad v, \quad -\frac{\sqrt{2}}{v}.}

\NFolio{3}{314}Man hat also, wenn zur Abkürzung $e^{-\frac{5\pi i}{12}} = \varepsilon$
gesetzt wird, folgende zusammengehörige Vertauschungen:
\Weq{e-3-83-21}{21}{\begin{array}{cccccccc}
\omega, & u, & v_\infty, & v_0, & v_1, & v_2, & v_3, & v_4,\\
\omega+2, & e^{-\frac{\pi i}{12}}u, & \varepsilon v_\infty, & \varepsilon v_2, & \varepsilon v_3, & \varepsilon v_4, & \varepsilon v_0, & \varepsilon v_1,\\
-\dfrac{1}{\omega}, & u, & v_0, & v_\infty, & v_4, & v_2, & v_3, & v_1,\\
\dfrac{\omega-1}{\omega+1}, & \dfrac{\sqrt{2}}{u}, & -\dfrac{\sqrt{2}}{v_1}, & -\dfrac{\sqrt{2}}{v_4}, & -\dfrac{\sqrt{2}}{v_0}, & -\dfrac{\sqrt{2}}{v_2}, & -\dfrac{\sqrt{2}}{v_3}, & -\dfrac{\sqrt{2}}{v_\infty}.
\end{array}}

Wir führen nun die fünf Größen $w_z$ durch die Gleichung ein:
\Weq{e-3-83-22}{22}{w_z = \frac{(v_\infty - v_z)(v_{z+1}-v_{z-1})(v_{z+2}-v_{z-2})}{\sqrt{5}\,u^3},}
also:
\[\begin{aligned}
w_0 &= \frac{(v_\infty - v_0)(v_1-v_4)(v_2-v_3)}{\sqrt{5}\,u^3},\\
w_1 &= \frac{(v_\infty - v_1)(v_2-v_0)(v_3-v_4)}{\sqrt{5}\,u^3},\\
w_2 &= \frac{(v_\infty - v_2)(v_3-v_1)(v_4-v_0)}{\sqrt{5}\,u^3},\\
w_3 &= \frac{(v_\infty - v_3)(v_4-v_2)(v_0-v_1)}{\sqrt{5}\,u^3},\\
w_4 &= \frac{(v_\infty - v_4)(v_0-v_3)(v_1-v_2)}{\sqrt{5}\,u^3},
\end{aligned}\]
so daß, wenn man in der letzten Reihe davon Gebrauch macht, daß nach
\Go{\Here-e-3-83-18}{(18)} das Produkt der sechs Größen $v_z$ den Wert $u^6$ hat, sich aus
\Go{\Here-e-3-83-21}{(21)} folgende zusammengehörige Vertauschungen der $w$ ergeben:
\Weq{}{23}{\begin{array}{cccccc}
\omega, & w_0, & w_1, & w_2, & w_3, & w_4,\\
\omega+2, & -w_2, & -w_3, & -w_4, & -w_0, & -w_1,\\
-\dfrac{1}{\omega}, & w_0, & w_2, & w_1, & w_4, & w_3,\\
\dfrac{\omega-1}{\omega+1}, & -w_0, & -w_3, & -w_4, & -w_2, & -w_1.
\end{array}}

Die Funktionen $w$ können für keinen von 0 und $\infty$ verschiedenen
Wert von $u$ unendlich werden. Nehmen wir daher die Gleichung, deren
Wurzeln die fünf Größen $w_z$ sind, in der Form an:
\[w^5 + A_1w^4 + A_2w^3 + A_3w^2 + A_4w + A_5 = 0,\]
\NFolio{3}{315}so sind $A_1^2, A_2, A_3^2, A_4, A_5^2$ nach den Grundsätzen des \Go{\Here-s-3-73}{\S\,73}
\emph{ganze rationale Funktionen} von
\Weq{e-3-83-24}{24}{u^{24} + \frac{2^{12}}{u^{24}}.}

Die Entwickelung von \Go{\Here-e-3-83-24}{(24)} nach steigenden Potenzen von $q$ fängt an mit
$q^{-1}$, während der Anfang der Entwickelung von $w_z$
\[q^{-\frac{1}{10}}e^{-\frac{c\pi i}{60}}\]
ist. Die Größen $A_1^2, A_2, A_3^3, A_4$\Sic{3x625} können
daher nicht einmal die
erste Potenz von \Go{\Here-e-3-83-24}{(24)} enthalten und sind also konstant, während $A_5^2$
die Form hat:
\[A_5^2 = u^{24} + \frac{2^{12}}{u_{24}} + C,
\Sic{3x626}\]
worin $C$ eine Konstante ist. Die Werte der Konstanten kann man
bestimmen, wenn man die Werte der $w_z$ für $\omega = i$ kennt. Es ist
aber für $\omega = i$ [vgl. oben \Go{\Here-e-3-83-6}{(6)}, \Go{\Here-e-3-83-7}{(7)}]:
\[\begin{aligned}
u &= f(i) = \sqrt[4]{2},\\
v_3 &= f\left(\frac{i+48}{5}\right) = f\left(\frac{i-2}{5}+10\right) = e^{-\frac{10\pi i}{24}}f\left(\frac{i-2}{5}\right),\\
&= e^{-\frac{10\pi i}{24}}f(i+2) = -i\sqrt[4]{2},\\
v_2 &= i\sqrt[4]{2}
\end{aligned}\]
und folglich nach \Go{\Here-e-3-83-18}{(18)}:
\[\begin{aligned}
v_\infty &= v_0 = \sqrt[4]{2}\,\frac{1+\sqrt{5}}{2},\\
v_1 &= v_4 = \sqrt[4]{2}\,\frac{1+\sqrt{5}}{2}.
\end{aligned}
\Sic{3x627}\]

Folglich wird:
\[w_0 = 0, \quad w_1 = w_2 = i\sqrt{5}, \quad w_3 = w_4 = -i\sqrt{5}.\]

Danach wird zunächst $C = -2^7$, also
\[A_5^2 = \left(u^{12} - \frac{64}{u^{12}}\right)^2,\]
und daraus durch Vergleichung der Anfänge der Entwickelung
\[A_5 = -u^{12} + \frac{64}{u^{12}},\]
und die Gleichung für $w$ bekommt die Form:
\Weq{}{25}{w(w^2+5)^2 = u^{12} - \frac{64}{u^{12}}.}

\NFolio{3}{316}Man kann ihr aber noch eine andere, sehr bemerkenswerte Form geben.

Nach den zwischen den Funktionen $f(\omega), f_1(\omega), f_2(\omega)$
bestehenden Relationen [\Go{\Here-e-3-34-11}{\S\,34, (11)}, \Go{\Here-e-3-34-12}{(12)}] ist:
\[\frac{f(\omega)^{24} - 64}{f(\omega)^{12}} = \frac{[f_1(\omega)^8 - f_2(\omega)^8]^2}{f(\omega)^4}.\]

Führen wir also für $w$ die neue Unbekannte
\Weq{e-3-83-26}{26}{y = \sqrt{w} = \frac{f_1(\omega)^8 - f_2(\omega)^8}{f(\omega)^2(w^2+5)}}
ein, so erhalten wir die Form:
\Weq{e-3-83-27}{27}{y^5 + 5y = \frac{f_1(\omega)^8 - f_2(\omega)^8}{f(\omega)^2}.}

Auf diese Formeln gründet sich die von Hermite und
Kronecker geschaffene Auflösung der Gleichung fünften Grades
durch elliptische Funktionen, auf die wir im 14. Abschnitt des II.
Bandes hingewiesen haben.

Nach Bd.~I, \Go{\Here-s-1-54}{\S\,60} kann die allgemeine Gleichung fünften Grades auf die
Form reduziert werden:
\Weq{e-3-83-28}{28}{z^5 + 5z = a,}
und diese Gleichung wird mit \Go{\Here-e-3-83-27}{(27)} identisch, wenn man setzt:
\[f_1(\omega)^8 - f_2(\omega)^8 = af^2(\omega).\]

Nimmt man hierzu die Gleichungen:
\[f_1^8 = f_2^8 = f^8, \quad ff_1f_2 = \sqrt{2},
\Sic{3x628}\]
so erhält man
\Weq{e-3-83-29}{29}{f^{24} - a^2f^{12} - 64 = 0.}

Durch diese quadratische Gleichung ist $f^{12}$ als Funktion von $a$
bestimmt.

Dann sind die Wurzeln der Gleichung \Go{\Here-e-3-83-28}{(28)} durch die Quadratwurzeln aus
den Ausdrücken \Go{\Here-e-3-83-22}{(22)} dargestellt. Das doppelte Vorzeichen dieser
Quadratwurzeln erklärt sich daraus, daß zwei entgegengesetzte Werte von
$a$ zu derselben Gleichung \Go{\Here-e-3-83-29}{(29)} führen. Man kann aber auch die Wurzeln
eindeutig bestimmen nach der Formel \Go{\Here-e-3-83-26}{(26)}:
\Weq{}{30}{z = \frac{a}{w^2+5}.}

\NFolio{3}{317}In der oben erwähnten Arbeit von Kiepert wird die allgemeine Gleichung fünften Grades auf die Form \Go{\Here-e-3-83-15}{(15)} transformiert, wozu nur die Auflösung einer quadratischen Gleichung erforderlich ist. Sieht man darin $a, b, c$ als beliebig gegeben an, so dienen die Gleichungen \Go{\Here-e-3-83-16}{(16)} zur Bestimmung von $\lambda, \mu, \gamma_3$. Dies geschieht ebenfalls mit Hilfe einer quadratischen Gleichung, was allerdings nicht auf den ersten Blick zu ersehen ist. (Vgl. F. Klein, Vorlesungen über das Ikosaëder, S.~191 f.)

Auf die Resolventenbildung für den siebenten Transformationsgrad werden wir weiter unten zurückkommen, wenn wir über die Hilfsmittel verfügen, die uns die komplexe Multiplikation bietet.

\UnitStart{c-3-9}{3}{Abschnitt 9. Diskriminante.}{Band III, Abschnitt 9}
\NextFolio{3}{319}\BookHead{Zweites Buch.}{Quadratische Körper.}
\NextFolio{3}{321}\ChapterHead{Neunter Abschnitt.}{Diskriminante.}
\WSec{3}{84}{Definition der Diskriminanten.}{Definition der Diskriminanten.}
In der Theorie der quadratischen Körper treten als Diskriminanten gewisse ganze rationale (positive oder negative) Zahlen auf, die, wenn sie gerade sind, durch 4 teilbar sind, und wenn sie ungerade sind, bei der Teilung durch 4 den Rest 1 lassen.

Kronecker hat solche Zahlen „\emph{Zahlen von Diskriminantenform}“ genannt. Wir wollen sie hier kurz \emph{Diskriminanten} nennen, und uns nicht daran stoßen, daß dieses Wort in der Algebra noch mannigfache andere Bedeutungen hat. Wir definieren daher:

1. \emph{Eine positive oder negative, von Null verschiedene ganze Zahl, die einer der beiden Kongruenzen}
\Weq{}{1}{D\equiv 0,\quad D\equiv 1 \pmod{4}}
\emph{genügt, heißt eine Diskriminante.}

Jede Quadratzahl ist nach dieser Definition eine Diskriminante. Da diese aber eine gewisse Ausnahmestellung einnehmen, wollen wir sie, wenn die Unterscheidung nötig ist, \emph{uneigentliche Diskriminanten nennen.}

2. \emph{Das Produkt zweier und folglich beliebig vieler Diskriminanten ist wieder eine Diskriminante.}

3. \emph{Eine Diskriminante, die (außer 1) keinen quadratischen Teiler enthält, nach dessen Absonderung eine Diskriminante übrig bleibt, \Example{146}heißt Stammdiskriminante.}

Stammdiskriminanten sollen in der Folge zum Unterschied von anderen mit $\Delta$ bezeichnet sein. Ist $D$ keine Stammdiskriminante, so gibt es eine und nur eine Quadratzahl $Q^2$ und eine Stammdiskriminante $\Delta$, so daß
\Weq{}{2}{D = \Delta Q^2}
ist; $\Delta$ heißt dann der \emph{Stamm von} $D$.

\NFolio{3}{322}Eine Stammdiskriminante ist durch keine ungerade Quadratzahl teilbar. Ist aber $\Delta$ durch 4 teilbar, so muß
\Weq{}{3}{\Delta \equiv 8,\ 12 \pmod{16}}
sein. Denn wäre $\Delta \equiv 0, 4 \pmod{16}$, so würde nach Forthebung des Faktors 4 eine Diskriminante übrig bleiben.

Um also zu einem gegebenen $D$ den Stamm zu finden, hat man zunächst die größte ungerade Quadratzahl und dann noch eine so hohe Potenz von 4 abzusondern, daß $\Delta$ entweder ungerade und $\equiv 1 \pmod{4}$ oder $\equiv 8$, oder $\equiv 12 \pmod{16}$ wird.

4. \emph{Eine eigentliche Diskriminante, die nicht in Faktoren zerlegbar ist, die selbst wieder Diskriminanten sind, heißt Primdiskriminante.}

Ist $p$ eine natürliche ungerade Primzahl, und wird das Zeichen $\pm$ so bestimmt, daß $\pm p \equiv 1 \pmod{4}$ ist, so gibt es folgende Primdiskriminanten:
\Weq{}{4}{\pm p,\quad -4,\quad +8,\quad -8.}

5. \emph{Jede Stammdiskriminante läßt sich auf eine und nur auf eine Weise in Primdiskriminanten zerlegen.}

Denn sondert man von $\Delta$ zuerst alle Faktoren $\pm p$ ab, so bleibt nur eine der Zahlen 1, $-4$, $+8$, $-8$ übrig.

\WSec{3}{85}{Das erweiterte Legendre-Jacobische Symbol.}{Das erweiterte Legendre-Jacobische Symbol.}
Das \emph{Legendresche Symbol} $\left(\dfrac{m}{p}\right)$ hat, wenn $m$ eine beliebige positive oder negative von Null verschiedene Zahl, $p$ eine in $m$ nicht aufgehende natürliche Primzahl ist, den Wert $+1$, wenn $m$ quadratischer Rest, und den Wert $-1$, wenn $m$ quadratischer Nichtrest von $p$ ist (Bd.~I, \Go{\Here-s-1-138}{\S\,145}).

Die Bedeutung des Symbols ist von Jacobi so erweitert worden, daß für $p$ auch eine zusammengesetzte Zahl gesetzt werden kann. Wenn aber $m$ eine Diskriminante ist, so empfiehlt sich bisweilen eine noch weitergehende Verallgemeinerung, die wir jetzt darlegen müssen\footnote{Kronecker, Berliner Sitzungsberichte, 30. Juli 1885. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4. Aufl., \S\,186. H.\ Weber, Göttinger Nachrichten, Januar 1893.}.

\NFolio{3}{323}Wenn $D$ eine Diskriminante und $n$ eine ganze rationale Zahl ist, so definieren wir ein Symbol $(D,n)$ durch folgende Bestimmungen:
\Weq{e-3-85-1}{1}{(D,0)=0.}
\Weq{}{2}{\Tight (D,1)=1.}
\Weq{e-3-85-3}{3}{\Tight \begin{aligned} (D,-1) &= +1, & D>0.\\ &= -1, & D<0. \end{aligned}}
\Weq{}{4}{\Tight (D,p)=0,}
wenn $p$ ein Primteiler von $D$ ist.
\Weq{e-3-85-5}{5}{(D,2)=(-1)^{\frac{D^2-1}{8}},\quad D\ \text{ungerade}.}
\Weq{e-3-85-6}{6}{\Tight (D,p)=\left(\dfrac{D}{p}\right),}
wenn $p$ eine nicht in $D$ aufgehende ungerade Primzahl ist.

Zerlegt man $\pm n$ in seine Primfaktoren
\[n = \pm p,\ p',\ p'',\ \dots,
\Sic{3x629}\]
so ist
\Weq{e-3-85-7}{7}{(D,n) = (D,\pm 1)(D,p)(D,p')(D,p'')\dots}

Durch \Go{\Here-e-3-85-1}{(1)} bis \Go{\Here-e-3-85-7}{(7)} ist offenbar das Symbol $(D,n)$ widerspruchslos für alle Zahlen $n$ definiert, und kann nur einen der Werte $-1$, $0$, $+1$ haben. Es ist immer dann und nur dann $=0$, wenn $D$ und $n$ nicht relativ prim zueinander sind. Aus \Go{\Here-e-3-85-7}{(7)} ergibt sich noch:
\Weq{e-3-85-8}{8}{(D,n)(D,n') = (D,nn'),}
und wenn $Q^2$ eine Quadratzahl ist, die mit $n$ keinen gemeinsamen Teiler hat,
\Weq{e-3-85-9}{9}{(Q^2D,n) = (D,n).}

Die auf das Reziprozitätsgesetz bezüglichen Formeln nehmen in dieser Bezeichnungsweise eine besondere Form an. Wir betrachten zunächst die \emph{Primdiskriminanten}.

Ist $\pm p \equiv 1 \pmod{4}$, so ist nach \Go{\Here-e-3-85-3}{(3)}, \Go{\Here-e-3-85-5}{(5)}, \Go{\Here-e-3-85-6}{(6)}:
\[(\pm p, -1) = (-1)^{\frac{p-1}{4}} = \left(\dfrac{-1}{p}\right),
\Sic{3x630}\]
\[\Tight (\pm p, 2) = (-1)^{\frac{p^2-1}{8}} = \left(\dfrac{2}{p}\right),\]
\[\Tight (\pm p, n) = \left(\dfrac{\pm p}{n}\right) = \left(\dfrac{n}{p}\right),\]
\NFolio{3}{324}wenn $n$ eine ungerade Primzahl ist (nach dem Reziprozitätsgesetz und seinen Ergänzungssätzen [Bd.~I, \Go{\Here-s-1-138}{\S\,145}, 9.]), und diese Formeln lassen sich zusammenfassen in
\Weq{e-3-85-10}{10}{(\pm p, n) = \left(\dfrac{n}{p}\right).}
Diese Formel gilt aber wegen \Go{\Here-e-3-85-7}{(7)} für \emph{jedes beliebige $n$, das durch $p$ nicht teilbar ist.}

In gleicher Weise findet man für ein ungerades $n$:
\Weq{e-3-85-11}{11}{\begin{aligned} (-4,n) &= (-1)^{\frac{n-1}{2}},\\ (8,n) &= (-1)^{\frac{n^2-1}{8}},\\ (-8,n) &= (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}}. \end{aligned}}

Weiter ist allgemein, wenn $D$, $D'$ zwei Diskriminanten sind:
\Weq{e-3-85-12}{12}{(D,n)(D',n) = (DD',n).}

Diese Formel gilt zunächst, wenn $DD'$ und $n$ nicht relativ prim sind, weil dann beide Seiten $=0$ sind. Sie gilt ferner für $n=-1$ [nach \Go{\Here-e-3-85-3}{(3)}], für $n=2$ [nach \Go{\Here-e-3-85-5}{(5)} und der Kongruenz $\dfrac{D^2-1}{8}+\dfrac{D'^2-1}{8} \equiv \dfrac{D^2D'^2-1}{8} \pmod{2}$] und für eine ungerade Primzahl $n$ [nach \Go{\Here-e-3-85-6}{(6)}]. Also gilt sie wegen \Go{\Here-e-3-85-7}{(7)} allgemein.

Wir können nun das Reziprozitätsgesetz mit seinen Ergänzungssätzen für Diskriminanten in folgender Weise zusammenfassen:
\Weq{e-3-85-13}{13}{(D,D') = \pm(D',D),}
\emph{worin das obere Zeichen gilt, wenn von den beiden Diskriminanten $D$, $D'$ wenigstens eine positiv ist, das untere, wenn beide negativ sind.}

Um diese Formel aus der gewöhnlichen Form des Reziprozitätsgesetzes abzuleiten, nehmen wir zunächst an, es gelten die beiden Formeln:
\[(D,D') = \pm(D',D),\]
\[\Tight (D_1,D') = \pm(D',D_1).\]

Dann folgt aus \Go{\Here-e-3-85-8}{(8)} und \Go{\Here-e-3-85-12}{(12)}
\[(DD_1,D') = \pm(D',DD_1),\]
worin wieder das untere Zeichen nur dann gilt, wenn $D'$ und $DD_1$ beide negativ sind. Durch nochmalige Anwendung ergibt sich
\[(DD_1,D'D_1') = \pm(D'D_1',DD_1)\]
\NFolio{3}{325}und folglich ist die Formel \Go{\Here-e-3-85-12}{(12)} erwiesen\Sic{3x633}, wenn sie für irgend zwei Primdiskriminanten gilt.

Es ist aber nach \Go{\Here-e-3-85-10}{(10)}, wenn $p$ und $p'$ ungerade Primzahlen sind:
\[(\pm p, \pm p') = \pm\left(\frac{p'}{p}\right), \quad (\pm p', \pm p) = \pm\left(\frac{p'}{p}\right),
\Sic{3x631}\]
worin rechts das negative Zeichen nur dann steht, wenn links \emph{beide} Zeichen negativ, also $p$ sowohl als $p' \equiv 3 \pmod{4}$ sind. In diesem und nur in diesem Falle ist aber $\left(\dfrac{p'}{p}\right) = -\left(\dfrac{p}{p'}\right)$, sonst $\left(\dfrac{p'}{p}\right) = \left(\dfrac{p}{p'}\right)$. Also ergibt sich für diesen Fall die Formel \Go{\Here-e-3-85-13}{(13)} als richtig.

Ferner ist nach \Go{\Here-e-3-85-11}{(11)} und \Go{\Here-e-3-85-3}{(3)}, \Go{\Here-e-3-85-5}{(5)}
\[(-4, \pm p) = +1, \quad (\pm p, -4) = \pm 1,\]
\[\Tight (p, \pm 8) = (p, \pm 2) = (p, 2) = (-1)^{\frac{p^2-1}{8}},\]
\[\Tight (\pm 8, p) = \left(\frac{\pm 8}{p}\right) = (-1)^{\frac{p^2-1}{8}},\]
\[\Tight [p \equiv 1 \pmod{4}],\]
\[\Tight (-p, \pm 8) = (-p, \pm 2) = \pm(-p, 2) = -1,
\Sic{3x632}\]
\[\Tight (\pm 8, -p) = \pm\left(\frac{\pm 8}{p}\right) = -1,\]
\[\Tight [p \equiv 3 \pmod{8}],\]
woraus für diese Fälle die Formel \Go{\Here-e-3-85-13}{(13)} folgt, die damit allgemein erwiesen ist.

Aus \Go{\Here-e-3-85-13}{(13)} folgt weiter, da jede Quadratzahl eine positive Diskriminante ist, \emph{falls $m$ zu $D$ relativ prim} ist,
\Weq{e-3-85-14}{14}{(D, m^2) = 1}
und folglich nach \Go{\Here-e-3-85-8}{(8)}:
\Weq{e-3-85-15}{15}{(D, m^2 n) = (D, n),}
wenn $m$ und $D$ keinen gemeinschaftlichen Teiler haben.

Wir haben ferner den Satz:
\Weq{e-3-85-16}{16}{(D, n) = (D, n'),}
wenn $n \equiv n' \pmod{D}$.

Der Satz ist richtig, wenn $n$ und $D$ einen gemeinschaftlichen Teiler haben, und nach \Go{\Here-e-3-85-12}{(12)} ist er allgemein erwiesen, wenn er für jede Primdiskriminante $D$ gilt. Für diese ergibt er sich aber sofort aus \Go{\Here-e-3-85-10}{(10)}, \Go{\Here-e-3-85-11}{(11)}.

\NFolio{3}{326}Nehmen wir an, in \Go{\Here-e-3-85-16}{(16)} seien $n$, $n'$ selbst Diskriminanten:
\[n = D_1, \quad n' = D_2, \quad D_1 \equiv D_2 \pmod{D},\]
so ist
\[(D, D_1) = (D, D_2)\]
und es folgt aus \Go{\Here-e-3-85-13}{(13)}:
\[\begin{aligned}
(D, D_1) &= \pm(D_1, D) \\
(D, D_2) &= \pm(D_2, D),
\end{aligned}\]
worin die oberen Zeichen gelten, wenn $D$ positiv ist, die unteren, wenn $D$, $D_1$, $D_2$ alle drei negativ sind, und verschiedene Zeichen, wenn $D$ negativ und $D_1$, $D_2$ von verschiedenen Vorzeichen sind. Es ist also nach \Go{\Here-e-3-85-16}{(16)}:
\Weq{e-3-85-17}{17}{(D_1, D) = \pm(D_2, D),}
worin das untere Zeichen nur dann gilt, wenn die \emph{beiden Zahlen} $D$ und $D_1 D_2$ beide negativ sind.

Sind $D_1$, $D_2$ ungerade, so können wir $D = 4m$ setzen, worin $m$ eine beliebige ganze Zahl ist, und wir erhalten aus \Go{\Here-e-3-85-17}{(17)}
\Weq{e-3-85-18}{18}{(D_1, m) = \pm(D_2, m),}
wenn
\Weq{e-3-85-19}{19}{D_1 \equiv D_2 \pmod{4m}}
ist, und \emph{das untere Zeichen nur dann gilt, wenn $m$ und $D_1 D_2$ beide negativ sind.}

Dieser Satz ist zunächst bewiesen unter der Voraussetzung, daß $D_1$ und $D_2$ ungerade sind. Er gilt aber allgemein. Denn die Kongruenz \Go{\Here-e-3-85-19}{(19)} verlangt zunächst, daß $D_1$ und $D_2$ zugleich gerade oder zugleich ungerade seien. Sind sie beide gerade und ist dann $m$ gerade, so ist \Go{\Here-e-3-85-18}{(18)} richtig, weil beide Seiten verschwinden. Ist aber $m$ ungerade, $D_1$, $D_2$ gerade, so setze man in \Go{\Here-e-3-85-17}{(17)} $D = \pm m \equiv 1 \pmod{4}$, worin $m$ eine positive ungerade Zahl ist. Dann folgt aus $D_1 \equiv D_2 \pmod{D}$ die Kongruenz \Go{\Here-e-3-85-19}{(19)} und nach \Go{\Here-e-3-85-17}{(17)} ist
\Weq{e-3-85-20}{20}{\begin{aligned}
(D_1, m) &= (D_2, m),\\
(D_1, -m) &= \pm(D_2, -m), \\
(D_1, -1) &= \pm(D_2, -1),
\end{aligned}}
und folglich wieder
\[(D_1, m) = (D_2, m).\]

Also gilt diese Formel für jedes positive ungerade $m$, und nach \Go{\Here-e-3-85-20}{(20)} ist dann \Go{\Here-e-3-85-18}{(18)} auch für ein negatives $m$ erwiesen. Die Formeln \Go{\Here-e-3-85-16}{(16)} und \Go{\Here-e-3-85-18}{(18)} können zur Berechnung des Symbols $(D, n)$
\NFolio{3}{327}nach dem Algorithmus des größten gemeinschaftlichen Teilers dienen. Denn man kann aus den Kongruenzen
\[\begin{aligned}
D &\equiv D' \pmod{4n}, \\
n &\equiv n' \pmod{D'}, \\
D' &\equiv D'' \pmod{4n'}, \\
n' &\equiv n'' \pmod{D''}, \\
&\cdots\cdots\cdots\cdots
\end{aligned}\]
die Reihe der Zahlen
\[D', \quad 2n', \quad D'', \quad 2n'', \quad \dots\]
so bestimmen, daß jede folgende dem absoluten Werte nach kleiner ist als die vorhergehende, solange keine der Zahlen $n'$, $n''$, $n'''$, $\dots$ gleich $\pm 1$ geworden ist.

Ist $D$ keine Quadratzahl, so läßt sich immer eine Zahl $\beta$ so bestimmen, daß
\Weq{}{21}{(D, \beta) = -1.}

Ist nämlich $\Delta$ der Stamm von $D$ und ist $\beta$ relativ prim zu $D$, so ist (nach 9)
\[(D, \beta) = (\Delta, \beta).\]

Ist $\Delta = \delta \Delta'$ und $\delta$ eine Primdiskriminante, also relativ prim zu $\Delta'$, so kann man $\beta_0$ so annehmen, daß
\[(\delta, \beta_0) = -1\]
wird [nach \Go{\Here-e-3-85-10}{(10)} und \Go{\Here-e-3-85-11}{(11)}] und man kann $\beta$ aus den beiden Kongruenzen
\[\begin{aligned}
\beta &\equiv \beta_0 \pmod{\delta}, \\
&\equiv 1 \pmod{\Delta'}
\end{aligned}\]
bestimmen. Dann erhält man nach \Go{\Here-e-3-85-12}{(12)}
\[(D, \beta) = (\delta, \beta_0) = -1.\]

Läßt man $s$ ein volles Restsystem nach dem Modul $D$ durchlaufen und setzt
\[S = \sum\limits^{s}(D, s),\]
so folgt durch Multiplikation mit $(D, \beta)$
\[-S = \sum\limits^{s}(D, \beta s),\]
und da $\beta s$ zugleich mit $s$ ein Restsystem durchläuft, so folgt
\Weq{e-3-85-22}{22}{S = 0.}

Es folgt hieraus:

\NFolio{3}{328}In einem vollständigen System inkongruenter, zu $D$ teilerfremder Zahlen $s$ gibt es ebensoviele Zahlen $\alpha$, für die $(D, \alpha) = +1$ ist, wie Zahlen $\beta$, für die $(D, \beta) = -1$ ist, und es ist
\[\begin{aligned}
(D,n) &= +1, \quad \text{wenn } n \equiv \alpha \\
&= -1, \quad \text{\dito} \quad n \equiv \beta \pmod{D}.
\end{aligned}\]

\WSec{3}{86}{Die Gaussschen Summen.}{Die Gaussschen Summen.}
Wir haben im ersten Bande die Gaussschen Summen aus der Theorie der Kreisteilung kennen gelernt. Diese Ausdrücke lassen sich verallgemeinern und nehmen durch Anwendung des Symbols $(D, n)$ eine einfache Gestalt an.

Es war [Bd.~I, \Go{\Here-s-1-171}{\S\,179}, (16)], wenn $n$ eine ungerade Primzahl, $s$ eine durch $n$ nicht teilbare Zahl bedeutet und $k$ ein Restsystem nach dem Modul $n$ durchläuft:
\Weq{e-3-86-1}{1}{\sum \left(\frac{k}{n}\right) e^{\frac{2\pi i s k}{n}} = \left(\frac{s}{n}\right) i^{\left(\frac{n-1}{2}\right)^2} \sqrt{n}.}

Setzen wir $\pm n = \Delta \equiv 1 \pmod{4}$, so ist $\Delta$ eine Primdiskriminante, und es ist nach \Go{\Here-e-3-85-10}{\S\,85, (10)}
\[\left(\frac{k}{n}\right) = (\Delta, k), \quad \left(\frac{\mp s}{n}\right) = (\Delta, \mp s) = (\Delta, s)\]
[letzteres nach \Go{\Here-e-3-85-3}{\S\,85, (3)}, da die oberen Zeichen bei positiven, die unteren bei negativen $\Delta$ gelten], ferner:
\[i^{\left(\frac{n-1}{2}\right)^2} \sqrt{n} = \sqrt{\Delta},\]
wenn $\sqrt{\Delta}$ positiv reell oder positiv imaginär ist, je nachdem $n \equiv 1$ oder $\equiv 3 \pmod{4}$ ist, und wir können \Go{\Here-e-3-86-1}{(1)} in der Form schreiben:
\Weq{e-3-86-2}{2}{\sum\limits^{k}(\Delta, k) e^{-\frac{2\pi i k s}{\Delta}} = (\Delta, s) \sqrt{\Delta},}
wenn wir im Falle, wo $\Delta$ positiv ist, $s$ durch $-s$ ersetzen. Diese Formel ist zunächst nur für eine ungerade Primdiskriminante erwiesen. Sie gilt aber auch, wie die direkte Rechnung zeigt, für
\[\Delta = -4, \quad 8, \quad -8,\]
also für jede Primdiskriminante.

Setzen wir die Richtigkeit der Formel \Go{\Here-e-3-86-2}{(2)} für $\Delta = \Delta'$, $\Delta = \Delta''$ voraus, so folgt, wenn $\Delta'$ und $\Delta''$ keinen gemeinschaftlichen Teiler haben, ihre Richtigkeit für $\Delta = \Delta' \Delta''$.

Es ist nämlich
\Weq{e-3-86-3}{3}{\sqrt{\Delta'}\sqrt{\Delta''} = \pm\sqrt{\Delta' \Delta''},}
\NFolio{3}{329}wenn das obere Zeichen gilt, falls von den beiden Stammdiskriminanten $\Delta'$, $\Delta''$ wenigstens eine positiv ist, das untere, wenn beide negativ sind.

Setzen wir
\[k = k'\Delta'' + k''\Delta',\]
und lassen $k'$, $k''$ Restsysteme nach $\Delta'$, $\Delta''$ durchlaufen, so durchläuft $k$ ein Restsystem nach $\Delta = \Delta'\Delta''$.

Die Multiplikation der beiden Summen
\Weq{e-3-86-4}{4}{\sum\limits^{k'}(\Delta',k')\,e^{-\frac{2s\pi ik'}{\Delta'}}, \quad \sum\limits^{k''}(\Delta'',k'')\,e^{-\frac{2s\pi ik''}{\Delta''}}}
ergibt
\Weq{e-3-86-5}{5}{\sum\limits^{k'k''}(\Delta',k')(\Delta'',k'')\,e^{-\frac{2s\pi ik}{\Delta}}.}

Es ist aber nach \Go{\Here-e-3-85-16}{\S\,85, (16)}
\[(\Delta',k) = (\Delta',\Delta'')(\Delta',k'),\]
\[\Tight (\Delta'',k) = (\Delta'',\Delta')(\Delta'',k''),\]
und folglich nach \Go{\Here-e-3-85-13}{\S\,85, (13)}
\[(\Delta,k) = \pm(\Delta',k')(\Delta'',k''),\]
und demnach ergibt sich aus \Go{\Here-e-3-86-3}{(3)}, \Go{\Here-e-3-86-4}{(4)} und \Go{\Here-e-3-86-5}{(5)} die allgemeine Gültigkeit der Formel \Go{\Here-e-3-86-2}{(2)} für jede Stammdiskriminante $\Delta$.

\UnitStart{c-3-10}{3}{Abschnitt 10. Algebraische Zahlen und Formen.}{Band III, Abschnitt 10}
\NextFolio{3}{330}\ChapterHead{Zehnter Abschnitt.}{Algebraische Zahlen und Formen.}
\WSec{3}{87}{Ideale und Formen in algebraischen Körpern.}{Ideale und Formen in algebraischen Körpern.}
Das Interesse, das die Theorie der elliptischen Funktionen für den Algebraiker hat, entspringt aus ihrer Anwendung auf die Theorie der quadratischen Irrationalzahlen, zu denen sie in einer analogen Beziehung stehen, wie die Einheitswurzeln zu den rationalen Zahlen. Sie bieten uns das erste und bisher einzige in seinen Gesetzen genauer bekannte Beispiel eines Gebietes algebraischer Zahlen, die über die Kreisteilungszahlen hinausgehen. Um die Theorie dieser Zahlen eingehender darstellen zu können, müssen wir einige Sätze aus der Theorie der Formen und algebraischen Körper und speziell der quadratischen Formen vorausschicken.

In Bd.~II, \Go{\Here-s-2-146}{\S\,163}, 169 hat sich ein Zusammenhang ergeben zwischen den Idealen eines algebraischen Körpers $\Omega$ vom $n$ten Grade und gewissen homogenen Funktionen $n$ten Grades von $n$ Variablen. Ehe wir dies auf quadratische Körper anwenden, sei kurz an die allgemeinen Sätze erinnert.

Es sei $\mathfrak{a}$ ein Ideal eines Körpers $\Omega$ und $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ eine Basis dieses Ideals. Ferner sei $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis von $\Omega$. Dann ist
\Weq{e-3-87-1}{1}{(\alpha_1, \alpha_2, \ldots, \alpha_n) = (A)(\omega_1, \omega_2, \ldots, \omega_n),}
wenn $(A)$ eine \emph{lineare Substitution} mit ganzzahligen Koeffizienten bedeutet. Um zu einer anderen Basis $\alpha_1',\Br  \alpha_2',\Br  \ldots,\Br  \alpha_n'$ von $\mathfrak{a}$ überzugehen, mache man eine lineare Substitution $L$ mit der Determinante $\pm 1$,
\Weq{e-3-87-2}{2}{(\alpha_1', \alpha_2', \ldots, \alpha_n') = (L)(\alpha_1, \alpha_2, \ldots, \alpha_n),}
woraus sich ergibt
\Weq{e-3-87-3}{3}{(\alpha_1', \alpha_2', \ldots, \alpha_n') = (L)(A)(\omega_1, \omega, \ldots, \omega_n)\footnotemark{}.\Sic{3x634}}
\footnotetext{Über lineare Substitutionen und ihre Zusammensetzung vergleiche man den sechsten Abschnitt des zweiten Bandes.}

\NFolio{3}{331}Unter \emph{der Norm} $N(\mathfrak{a})$ des Ideals $\mathfrak{a}$ versteht man den
\emph{absoluten Wert} der Determinante $A$ der Substitution $(A)$:
\[A = \sum \pm a_{1,1}\,a_{2,2}\ldots a_{n,n},\]
und nach \Go{\Here-e-3-87-3}{(3)} ist die Norm unabhängig von der Wahl der Basis.

1. \emph{Wir wollen die Basis $(\alpha_\nu)$ positiv nennen, wenn
die Determinante $A$ positiv, also der Norm von $\mathfrak{a}$ gleich ist.
Ist $(\alpha_\nu)$ positiv, so ist $(\alpha'_\nu)$ immer dann
positiv, wenn die Substitutionsdeterminante $L = +1$ ist.}

Man kann aus jeder Basis durch eine Substitution mit der
Determinante $-1$, also z.\,B. durch Vertauschung zweier $\alpha_\nu$, eine
positive Basis ableiten, und wir werden in der Folge meist nur
positive Basen verwenden.

Die in Bd.~II, \Go{\Here-s-2-146}{\S\,163}, (3) bestimmte Basis ist \emph{positiv}.

Bedeutet nun $t_1, t_2, \ldots, t_n$ ein System unabhängiger Variablen und
\Weq{e-3-87-4}{4}{\lambda = \sum\limits_{\nu} \alpha_\nu t_\nu}
eine Basisform mit positiver Basis, so ergibt sich (Bd.~II, \Go{\Here-s-2-147}{\S\,164})
\Weq{e-3-87-5}{5}{N(\lambda) = N(\mathfrak{a})\,T,}
worin
\Weq{}{6}{T = \sum \pm t_{1,1}\,t_{2,2}\ldots t_{n,n}}
eine \emph{primitive} ganzzahlige homogene Form $n$ten Grades der
Variablen $t_\nu$ ist. Die $t_{r,s}$ sind \emph{lineare Funktionen} der $t_\nu$.

Wendet man auf \Go{\Here-e-3-87-4}{(4)} die Substitution \Go{\Here-e-3-87-2}{(2)} an, so ergibt sich
\Weq{}{7}{\lambda = \lambda' = \sum \alpha'_\nu t'_\nu,}
wenn
\Weq{e-3-87-8}{8}{(t_1, t_2, \ldots, t_n) = L'(t'_1, t'_2, \ldots, t'_n),}
worin $L'$ die \emph{transponierte Substitution} von $L$ ist, und wenn
$(\alpha'_\nu)$ gleichfalls eine positive Basis ist, so hat $L'$ die
Determinante $+1$ und die Formel \Go{\Here-e-3-87-5}{(5)} ergibt
\Weq{e-3-87-9}{9}{N(\lambda) = N(\mathfrak{a})\,T',}
worin $T'$ eine homogene Funktion $n$ten Grades der Variablen $t'$
ist, die durch die Substitution \Go{\Here-e-3-87-8}{(8)} aus $T$ hervorgeht.

Zwei Formen, die durch ganzzahlige lineare Substitution mit
der Determinante $+1$ auseinander hervorgehen, heißen \emph{äquivalent}. Bisweilen werden die Formen auch dann äquivalent
genannt, wenn die Substitutionsdeterminante $-1$ ist, dann aber
mit dem Zusatze „\emph{uneigentlich}“. Es ist dann durch \Go{\Here-e-3-87-8}{(8)} bewiesen:

\NFolio{3}{332}2. \emph{Nennen wir die Form $T$ die zu der Basis $(\alpha_\nu)$ von $\mathfrak{a}$ gehörige Form, so sind die zu verschiedenen positiven Basen desselben Ideals gehörigen Formen äquivalent.}

Bezeichnen wir die konjugierten Werte von $\alpha_s, \omega_s$ mit
\[\alpha_{s,1},\ \alpha_{s,2},\ \dots,\ \alpha_{s,n};\quad \omega_{s,1},\ \omega_{s,2},\ \dots,\ \omega_{s,n}\]
und setzen
\Weq{e-3-87-10}{10}{\alpha_{s,r} = \sum\limits^{\nu}\, a_{s,\nu}\,\omega_{\nu,r},}
so ergibt sich
\Weq{}{11}{(\sum \pm \alpha_{1,1}\,\alpha_{2,2}\,\dots\,\alpha_{n,n})^2 = N(\mathfrak{a})^2 \Delta,}
wenn $\Delta$ die Grundzahl des Körpers $\Omega$, nämlich das Determinantenquadrat:
\[\Delta = (\sum \pm \omega_{1,1}\,\omega_{2,2}\,\dots\,\omega_{n,n})^2\]
ist (Bd.~II, \Go{\Here-s-2-145}{\S\,162}).

Sind $\lambda_1,\Br  \lambda_2,\Br  \dots,\Br  \lambda_n$ die konjugierten Werte von $\lambda$, so ist nach \Go{\Here-e-3-87-4}{(4)}
\Weq{}{12}{\lambda_r = \sum\limits^{\nu}\, \alpha_{\nu,r}\, t_\nu}
eine lineare Substitution für die Variablen $t_\nu$ mit der Substitutionsdeterminante
\Weq{e-3-87-13}{13}{r = N(\mathfrak{a})\,\sqrt{\Delta},}
und durch diese geht nach \Go{\Here-e-3-87-5}{(5)} die Form $T$ in das Produkt
\Weq{e-3-87-14}{14}{T' = [N(\mathfrak{a})]^{-1}\,\lambda_1\,\lambda_2\,\dots\,\lambda_n}
über, weil $N(\lambda)$ das Produkt der konjugierten Werte von $\lambda$ ist (Bd.~II, \Go{\Here-s-2-135}{\S\,151}). Wir können hierauf die Invariantentheorie (Bd.~I, \Go{\Here-s-1-59}{\S\,65}) anwenden, und wenn wir die Hessesche Determinante bilden:
\Weq{}{15}{H = \sum \pm \frac{\partial^2 T}{\partial t_1 \partial t_1}\,\frac{\partial^2 T}{\partial t_2 \partial t_2}\cdots\frac{\partial^2 T}{\partial t_n \partial t_n},}
so ist
\Weq{e-3-87-16}{16}{H' = r^{-2}\,H.}

Wenn wir aber $H'$ nach \Go{\Here-e-3-87-14}{(14)} in den Variablen $\lambda_\nu$ bilden, und beachten, daß eine $n$-reihige Determinante, in der die Diagonalglieder $=0$ und alle anderen Glieder $=1$ sind, den Wert $(-1)^{n-1}(n-1)$ hat\footnote{Man kann diesen Satz leicht beweisen, wenn man die Determinante durch Zufügung einer $(n+1)$ten Zeile und einer $(n+1)$ten Spalte erweitert, bei der in der hinzugefügten Zeile nur Einer, in der Spalte mit Ausnahme des letzten Elementes Nullen stehen.}, so folgt:
\[\Folio{3}{333}\begin{aligned}
H' &= (-1)^{n-1}(n-1)\,N(\mathfrak{a})^{-n}(\lambda_1\lambda_2\ldots\lambda_n)^{n-2}, \\
&= (-1)^{n-1}(n-1)\,N(\mathfrak{a})^{-2}\,T^{n-2}
\end{aligned}\]
und folglich nach \Go{\Here-e-3-87-13}{(13)} und \Go{\Here-e-3-87-16}{(16)}
\Weq{}{17}{H = (-1)^{n-1}(n-1)\,T^{n-2}\Delta.}

\WSec{3}{88}{Idealklassen und Formenklassen.}{Idealklassen und Formenklassen.}
Wir haben in Bd.~II, \Go{\Here-s-2-152}{\S\,170} die \emph{Äquivalenz} der Ideale und die \emph{Idealklassen} erklärt. Danach waren zwei Ideale $\mathfrak{a}$, $\mathfrak{b}$ äquivalent. Wenn es\Sic{3x635} eine ganze oder gebrochene \emph{Zahl} des Körpers $\Omega$ gibt, die der Quotient von $\mathfrak{b}$ und $\mathfrak{a}$ ist, also:
\Weq{e-3-88-1}{1}{\eta\,\mathfrak{a} = \mathfrak{b},}
und es hat sich gezeigt, daß danach die Ideale in Klassen eingeteilt werden, und daß die \emph{Zahl dieser Klassen endlich ist}. In manchen Fällen ist es zweckmäßig, den Äquivalenzbegriff etwas enger zu fassen und $\mathfrak{a}$ und $\mathfrak{b}$ nur dann äquivalent zu nennen, wenn es eine der Bedingung \Go{\Here-e-3-88-1}{(1)} genügende Zahl $\eta$ mit \emph{positiver Norm gibt}. Dieser Unterschied kommt natürlich nicht in Betracht, wenn die Normen aller Zahlen positiv sind, wie z.\,B. im imaginären quadratischen Körper. Auch dann kommt er nicht in Betracht, wenn es \emph{Einheiten} mit der Norm $-1$ gibt, weil, wenn $\varepsilon$ eine solche Einheit ist, entweder $N(\eta)$ oder $N(\varepsilon\eta)$ positiv ist und $\varepsilon$ und $\varepsilon\eta$ gleichzeitig der Bedingung \Go{\Here-e-3-88-1}{(1)}\Sic{3x636} genügen.

Gibt es aber keine Einheiten, deren Norm $=-1$ ist, wohl aber andere Zahlen in $\Omega$ mit negativer Norm, so teilt sich bei der engeren Definition der Äquivalenz jede Idealklasse noch einmal in zwei Klassen. Wir wollen hier den engeren Äquivalenzbegriff festhalten, der z.\,B. bei manchen \emph{reellen quadratischen Körpern} in Kraft tritt\footnote{Wenn nämlich die Pellsche Gleichung $t^2 - D\,u^2 = -4$ keine Lösung hat.}.

In \Go{\Here-e-3-88-1}{(1)} kann $\eta$ gebrochen sein. Ist aber $\alpha$ eine durch $\mathfrak{a}$ teilbare ganze Zahl, so ist $\eta\alpha$ eine durch $\mathfrak{b}$ teilbare \emph{ganze Zahl}, und daraus ergibt sich: Wenn
\Weq{e-3-88-2}{2}{(\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n)}
eine Basis von $\mathfrak{a}$ ist, so ist
\[(\beta_1,\ \beta_2,\ \ldots,\ \beta_n) = (\alpha_1\eta,\ \alpha_2\eta,\ \ldots,\ \alpha_n\eta)\]
eine Basis von $\mathfrak{b}$, und wenn die erste Basis positiv ist, so ist es (bei dem engeren Äquivalenzbegriff) auch die zweite.

\NFolio{3}{334}Denn die notwendige und hinreichende Bedingung, daß \Go{\Here-e-3-88-2}{(2)} Basis von $\mathfrak{a}$ sei, besteht darin, daß jede durch $\mathfrak{a}$ teilbare ganze Zahl $\alpha$ und nur solche in der Form:
\Weq{e-3-88-3}{3}{\alpha = x_1\alpha_1 + x_2\alpha_2 + \cdots + x_n\alpha_n}
mit ganzzahligen $x_1, x_2, \ldots, x_n$ enthalten ist. Folglich sind alle Zahlen
\Weq{e-3-88-4}{4}{\beta = x_1\alpha_1\eta + x_2\alpha_2\eta + \cdots + x_n\alpha_n\eta}
durch $\mathfrak{b}$ teilbar. Ist umgekehrt $\beta$ eine durch $\mathfrak{b}$ teilbare ganze Zahl, so ist $\beta/\eta$ durch $\mathfrak{a}$ teilbar und folglich in der Form \Go{\Here-e-3-88-3}{(3)} darstellbar. Mithin ist $\beta$ durch \Go{\Here-e-3-88-4}{(4)} darstellbar.

Ferner ist nach der Bezeichnung von \Go{\Here-e-3-87-9}{(9)} und \Go{\Here-e-3-87-10}{(10), \S\,87}\Sic{3x637}, wenn $\alpha$ eine positive Basis ist:
\[\begin{aligned}
\sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n} &= N(\mathfrak{a})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n}, \\
\sum \pm \beta_{1,1}\beta_{2,2}\ldots\beta_{n,n} &= N(\eta)\, \sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n}, \\
&= N(\eta)N(\mathfrak{a})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n}, \\
&= \pm N(\mathfrak{b})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n},
\end{aligned}\]
und da nach \Go{\Here-e-3-88-1}{(1)}
\Weq{}{5}{N(\mathfrak{b}) = N(\eta)N(\mathfrak{a})}
ist, so muß bei $\pm N(\mathfrak{b})$ das positive Zeichen stehen.

Ist $\lambda$ eine Basisform von $\mathfrak{a}$, so ist $\eta\lambda$ eine Basisform von $\mathfrak{b}$, und
\Weq{}{6}{\begin{aligned} N(\lambda) &= N(\mathfrak{a})T, \\ N(\eta\lambda) &= N(\mathfrak{b})T, \end{aligned}}
und zu den beiden Idealen $\mathfrak{a}$, $\mathfrak{b}$ gehört also dieselbe Form $T$. Vereinigen wir äquivalente Formen $T$ in eine Klasse, so können wir nach 2. sagen:

3. \emph{Zu jeder Idealklasse gehört eine bestimmte Formenklasse.}

Bei der Beantwortung der Frage, ob zu einer und derselben Formenklasse verschiedene Idealklassen gehören können, machen wir die Voraussetzung, daß $\Omega$ ein \emph{Normalkörper} sei: Nehmen wir also an, zu zwei Idealen $\mathfrak{a}$ und $\mathfrak{a}'$ gehören äquivalente Formen $T$ und $T'$, so ist, wenn $\lambda$ eine Basisform von $\mathfrak{a}$ ist,
\Weq{}{7}{N(\lambda) = N(\mathfrak{a})T,}
und wenn wir $T'$ durch eine lineare Substitution in $T$ überführen, und unter $\lambda'$ eine Basisform von $\mathfrak{a}'$ (mit denselben Variablen $t$ wie $\lambda$) verstehen, so ist
\Weq{}{8}{N(\lambda') = N(\mathfrak{a}')T.}

\NFolio{3}{335}Die linearen Faktoren von $N(\lambda)$ und $N(\lambda')$ müssen also, von einem konstanten Faktor abgesehen, miteinander übereinstimmen, weil man eine ganze Funktion beliebiger Variablen nur auf eine Weise in irreducible (hier lineare) Faktoren zerlegen kann (Bd.~I, \Go{\Here-s-1-51}{\S\,20}, Bd.~II, \Go{\Here-s-2-135}{\S\,152}), und da alle diese Faktoren demselben Körper $\Omega$ angehören, so gibt es unter den konjugierten Faktoren $\lambda'$ einen, der der Bedingung genügt:
\[\lambda = \eta\lambda',\]
worin $\eta$ eine Zahl in $\Omega$ ist. Die Funktionale $\lambda$ und $\lambda'$ und demnach die entsprechenden Ideale sind also äquivalent.

4. \emph{Gehört in einem Normalkörper zu den zwei Idealen $\mathfrak{a}$ und $\mathfrak{a}'$ dieselbe Formenklasse, so gibt es unter den mit $\mathfrak{a}'$ konjugierten Idealen eines, das mit $\mathfrak{a}$ äquivalent ist.}

\WSec{3}{89}{Komposition der Formen und Multiplikation der Ideale.}{Komposition der Formen und Multiplikation der Ideale.}
Es seien jetzt $\mathfrak{a}$ und $\mathfrak{b}$ zwei Ideale in $\Omega$ und
\Weq{}{1}{\mathfrak{c} = \mathfrak{a}\mathfrak{b}}
das aus beiden gebildete Produkt. Es seien ferner
\Weq{}{2}{\begin{aligned}
\mathfrak{a} &= (\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n), \\
\mathfrak{b} &= (\beta_1,\ \beta_2,\ \ldots,\ \beta_n), \\
\mathfrak{c} &= (\gamma_1,\ \gamma_2,\ \ldots,\ \gamma_n)
\end{aligned}}
Basen dieser Ideale. Da jede Zahl $\alpha_h\beta_k$ zu $\mathfrak{c}$ gehört, so gibt es ein System ganzer rationaler Zahlen $c^{(r)}_{hk}$, so daß
\Weq{e-3-89-3}{3}{\alpha_h\beta_k = \sum\limits^{r}\, c^{(r)}_{h,k}\,\gamma_r}
wird, und da jede Zahl in $\mathfrak{c}$ durch Multiplikation je einer Zahl aus $\mathfrak{a}$ und aus $\mathfrak{b}$ und Addition dieser Produkte entsteht (Bd.~II, \Go{\Here-s-2-151}{\S\,169}), so ist auch umgekehrt
\Weq{e-3-89-4}{4}{\gamma_s = \sum\limits^{h,k}\, a^{(s)}_{h,k}\,\alpha_h\beta_k,}
worin die $a^{(s)}_{h,k}$ gleichfalls ganze rationale Zahlen sind.

Setzt man \Go{\Here-e-3-89-3}{(3)} in \Go{\Here-e-3-89-4}{(4)} ein, so folgt
\Weq{}{5}{\gamma_s = \sum\limits^{r}\,\gamma_r \sum\limits^{h,k}\, a^{(s)}_{h,k}\,c^{(r)}_{h,k},}
und daraus
\Weq{e-3-89-6}{6}{\sum\limits^{h,k}\, a^{(s)}_{h,k}\,c^{(r)}_{h,k} = (r,s),}
worin
\[(r,r) = 1, \quad (r,s) = 0, \quad r \neq s.\]

\NFolio{3}{336}Bezeichnen wir also mit $x_r$ Variable und setzen
\Weq{e-3-89-7}{7}{\sum\limits^{r}\, x_r\, c^{(r)}_{h,k} = y_{h,k},}
so folgt:
\Weq{}{8}{x_s = \sum\limits^{h,k}\, a^{(s)}_{h,k}\, y_{h,k}.}

Jetzt bedeuten $u_r$, $v_r$, $t_r$ drei Systeme von Variablen und
\Weq{e-3-89-9}{9}{\begin{aligned}
\mu &= \sum\, \alpha_r\, u_r, \\
\nu &= \sum\, \beta_r\, v_r, \\
\lambda &= \sum\, \gamma_r\, t_r
\end{aligned}}
Basisformen von $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, ferner $U$, $V$, $T$ die zu $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ gehörigen Formen, in den Variablen $u,v,t$ geschrieben. Es ist dann
\Weq{e-3-89-10}{10}{\begin{aligned}
N(\mu) &= N(\mathfrak{a})\,U, \\
N(\nu) &= N(\mathfrak{b})\,V, \\
N(\lambda) &= N(\mathfrak{c})\,T.
\end{aligned}}

Es ergibt sich also aus \Go{\Here-e-3-89-3}{(3)} durch Multiplikation mit $u_h v_k$ und Summation nach \Go{\Here-e-3-89-9}{(9)}:
\Weq{}{11}{\mu\nu = \sum\limits^{r}\, \gamma_r \sum\limits^{h,k}\, c^{(r)}_{h,k}\, u_h v_k,}
also, wenn man
\Weq{e-3-89-12}{12}{t_r = \sum\limits^{h,k}\, c^{(r)}_{h,k}\, u_h v_k}
setzt:
\Weq{}{13}{\mu\nu = \lambda,}
und daraus, da $N(\mathfrak{a})N(\mathfrak{b}) = N(\mathfrak{c})$, ist nach \Go{\Here-e-3-89-10}{(10)}
\Weq{}{14}{T = UV.}

Darin sind aber die $t_r$ nicht mehr unabhängige Variable, sondern sie gehen durch die \emph{bilineare Substitution} \Go{\Here-e-3-89-12}{(12)} aus $u_h$, $v_k$ hervor.

5. \emph{Die Form $T$ geht durch die bilineare Substitution \Go{\Here-e-3-89-12}{(12)} in das Produkt der beiden Formen $U, V$ über.}

Diese Substitution hat aber noch eine wesentliche Eigentümlichkeit. Wir nennen die durch \Go{\Here-e-3-89-12}{(12)} bestimmten Funktionen $t_r$ \emph{nach einem Primzahlmodul $p$ linear unabhängig}, wenn aus der Kongruenz
\Weq{e-3-89-15}{15}{\sum\, x_r t_r \equiv 0 \pmod{p},}
in dem die $x_r$ ganze rationale Zahlen sind, folgt, daß diese Zahlen alle durch $p$ teilbar sind. Findet dies für jede beliebige Primzahl $p$ statt, so heißen die $t_r$ \emph{schlechthin linear unabhängig}.

\NFolio{3}{337}Die Kongruenz \Go{\Here-e-3-89-15}{(15)} ist nach \Go{\Here-e-3-89-12}{(12)} und \Go{\Here-e-3-89-7}{(7)} gleichbedeutend
mit den $n^2$-Kongruenzen
\[y_{h,k}=\sum\limits^{r}\,x_{r}\,c_{h,k}^{(r)}\equiv 0\pmod{p}\]
und aus \Go{\Here-e-3-89-6}{(6)} folgt alsdann:
\[x_s\equiv 0\pmod{p},\]
und dies besagt, daß die Substitutionen (17)\Sic{3x638} für jeden Modul $p$
linear unabhängig sind.

\emph{Nach Gauss (Disq. aritm. art.~235) heißt eine Form $T$
aus den beiden Formen $U, V$ komponiert oder zusammengesetzt, wenn $T$ durch eine bilineare Substitution für
die Variable $t$, deren Gleichungen für jeden Modul linear
unabhängig sind, in das Produkt $UV$ übergeht}.

Danach haben wir den Satz:

6. \emph{Die Form, die zu dem Produkt zweier Ideale $\mathfrak{a}, \mathfrak{b}$
gehört, ist aus den Formen der Ideale $\mathfrak{a}$ und $\mathfrak{b}$
komponiert}\footnote{Die Sätze, die Gauss an der erwähnten Stelle durch sehr weitläufige
Rechnung für binäre quadratische Formen beweist, sind hier in größter
Allgemeinheit durch einfache Betrachtungen abgeleitet. Vgl. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, \S\,182. Für binäre quadratische
Formen: Dedekind, Crelles Journal, Bd.~129; H. Weber, Göttinger Nachrichten 1907.}.

\UnitStart{c-3-11}{3}{Abschnitt 11. Ideale in quadratischen Körpern.}{Band III, Abschnitt 11}
\NextFolio{3}{338}\ChapterHead{Elfter Abschnitt.}{Ideale in quadratischen Körpern.}
\WSec{3}{90}{Diskriminante des quadratischen Körpers.}{Diskriminante des quadratischen Körpers.}
Ein quadratischer Körper entsteht, wenn man dem Körper
der rationalen Zahlen eine Quadratwurzel $\sqrt{d}$ \emph{adjungiert}, hier
kann $d$ als \emph{ganze Zahl ohne quadratischen Teiler} angenommen werden. Der Körper ist reell oder imaginär, je nachdem $d$ positiv oder negativ ist. Bezeichnet man den Körper der
rationalen Zahlen, den absoluten Rationalitätsbereich, mit $\mathfrak{R}$ und
mit $\mathfrak{R}(x,x',\dots)$ den Körper, der durch Adjunktion von $x,x',\dots$
zu $\mathfrak{R}$ entsteht, so ist der quadratische Körper $\Omega$ so zu bezeichnen:
\Weq{e-3-90-1}{1}{\Omega=\mathfrak{R}(\sqrt{d}).}

Jede Zahl des Körpers $\Omega$ kann in die Form gesetzt werden:
\Weq{e-3-90-2}{2}{\omega=\frac{x+y\sqrt{d}}{2},}
worin $x, y$ rationale ganze oder gebrochene Zahlen sind.

Die zu $\omega$ \emph{konjugierte} Zahl
\Weq{e-3-90-3}{3}{\omega'=\frac{x-y\sqrt{d}}{2}}
ist gleichfalls in dem Körper $\Omega$ enthalten, und folglich ist $\Omega$ ein
\emph{Normalkörper.}

Damit $\omega$ eine \emph{ganze Zahl} sei, ist notwendig, daß
\[\omega+\omega'=x,\quad(\omega-\omega')^2=y^2 d\]
ganze rationale Zahlen sind, und da $d$ keinen quadratischen Teiler
haben soll, so müssen $x$ und $y$ ganze Zahlen sein. Damit aber
auch $\omega$ wirklich eine ganze Zahl sei, muß auch noch die Norm
$\frac{1}{4}(x^2-y^2 d)$ eine ganze rationale Zahl sein, d.\,h. es muß
\Weq{}{4}{x^2-y^2 d\equiv 0\pmod{4}}
sein. Ist $d\equiv 2$ oder $\equiv 3\pmod{4}$, so kann diese Bedingung
nur erfüllt sein, wenn $x$ und $y$ gerade Zahlen sind, und wenn
wir also $x, y$ durch $2x, 2y$ ersetzen, folgt:

\NFolio{3}{339}1. \emph{Ist $d\equiv 2, 3\pmod{4}$, so sind alle und nur die
Zahlen des Körpers $\Omega$ ganz, die in der Form}
\[x+y\sqrt{d}\]
\emph{mit ganzem rationalen\Sic{3x639} $x, y$ enthalten sind.}

Ist aber $d\equiv 1\pmod{4}$, so ist \Go{\Here-e-3-90-3}{(3)} befriedigt\Sic{3x640}, wenn $x$ und $y$
beide gerade oder beide ungerade sind, also wenn $x$ die Form
$2x_1-y$ hat. Ersetzt man dann wieder $x_1$ durch $x$, so folgt:

2. \emph{Ist $d\equiv 1\pmod{4}$, so sind alle und nur die Zahlen
in $\Omega$ ganz, die in der Form}
\[x+y\,\frac{-1+\sqrt{d}}{2}\]
\emph{mit ganzen rationalen $x, y$ enthalten sind.}

Es ist also im Falle 1. $(1,\sqrt{d})$, im Falle 2. $\left(1,\dfrac{-1+\sqrt{d}}{2}\right)$
eine \emph{Minimalbasis} des Körpers $\Omega$. Die \emph{Grundzahl} oder \emph{Diskriminante} des Körpers $\Omega$ ist also im Falle 1.:
\Weq{}{5}{\Delta=\begin{vmatrix}1, & \sqrt{d}\\ 1, & -\sqrt{d}\end{vmatrix}^{2}=4d,}
im Falle 2.:
\Weq{}{6}{\Delta=\begin{vmatrix}1, & \dfrac{-1+\sqrt{d}}{2}\\[6pt] 1, & \dfrac{-1-\sqrt{d}}{2}\end{vmatrix}^{2}=d.}

In beiden Fällen kann man also die ganze Zahl $\omega$ in die
Form setzen:
\Weq{}{7}{\omega=\frac{x+y\sqrt{\Delta}}{2},}
mit der Bedingung, daß
\Weq{}{8}{4N(\omega)=x^2-\Delta y^2\equiv 0\pmod{4}}
sei.

Die beiden Formen der Minimalbasis, die wir erhalten haben,
nämlich $(1,\sqrt{d})$ und $\left(1,\dfrac{-1+\sqrt{d}}{2}\right)$, sind also:
\Weq{e-3-90-9}{9}{\begin{aligned}(1,\theta)&=\left(1,\tfrac{1}{2}\sqrt{\Delta}\right), & \Delta&\equiv 0,\\ &=\left(1,\frac{-1+\sqrt{\Delta}}{2}\right), & \Delta&\equiv 1.\end{aligned} \pmod{4}.}

Hierin kann das Vorzeichen von $\sqrt{\Delta}$ in beliebiger Weise bestimmt werden, soll aber dann in derselben Betrachtung festgehalten werden. Wir wollen ein für allemal annehmen:

\NFolio{3}{340}3. \emph{Wenn $\Delta$ positiv ist, soll $\sqrt{\Delta}$ gleichfalls positiv
sein, und wenn $\Delta$ negativ ist, soll $-i\sqrt{\Delta}$ positiv, oder
$\sqrt{\Delta}$ positiv imaginär sein.}

Aus \Go{\Here-e-3-90-1}{(1)}, \Go{\Here-e-3-90-2}{(2)} ergibt sich noch:\Sic{3x642}

4. \emph{Die Grundzahl eines quadratischen Körpers ist
immer $\equiv 0$ oder $\equiv 1$ nach dem Modul 4 und hat, außer 4,
keinen quadratischen Teiler. Sie ist also Diskriminante
und zwar Stammdiskriminante.}

\WSec{3}{91}{Ideale und Formen in quadratischen Körpern.}{Ideale und Formen in quadratischen Körpern.}
Ist $\mathfrak{a}$ ein Ideal des quadratischen Körpers $\Omega$, $\alpha_1, \alpha_2$ eine
positive Basis, und
\Weq{}{1}{\lambda=\alpha_1 t_1+\alpha_2 t_2}
eine Basisform von $\mathfrak{a}$, so ist
\Weq{}{2}{N(\lambda)=(\alpha_1 t_1+\alpha_2 t_2)(\alpha_1' t_1+\alpha_2' t_2)=N(\mathfrak{a})\,T,}
und $N(\mathfrak{a})$ ist der größte gemeinschaftliche Teiler der drei ganzen
rationalen Zahlen
\[\alpha_1\alpha_1', \quad \alpha_1\alpha_2'+\alpha_2\alpha_1', \quad \alpha_2\alpha_2'.\]

Setzen wir also
\Weq{e-3-91-3}{3}{\begin{aligned}
\alpha_1\alpha_1' &= a\,N(\mathfrak{a}),\\
\alpha_1\alpha_2'+\alpha_2\alpha_1' &= b\,N(\mathfrak{a}),\\
\alpha_2\alpha_2' &= c\,N(\mathfrak{a}),
\end{aligned}}
so ist
\Weq{}{4}{T=a t_1^2+b t_1 t_2+c t_2^2}
die zur Basis $\alpha_1, \alpha_2$ gehörige Form. Wir bezeichnen sie, wenn
es auf die Bezeichnung der Variablen nicht ankommt, mit
\Weq{}{5}{\varphi=(a, b, c).}

Es ist eine primitive quadratische Form, deren Diskriminante
\Weq{}{6}{\Delta=b^2-4ac}
gleich der Grundzahl des Körpers $\Omega$ ist (\Go{\Here-s-3-87}{\S\,87}). Um die Basis
$\alpha_1, \alpha_2$ nach Bd.~II, \Go{\Here-s-2-146}{\S\,163} zu bilden, suche man zunächst die kleinste
durch $\mathfrak{a}$ teilbare natürliche Zahl $a_{11}$ und hierauf die kleinste
natürliche Zahl $a_{12}$\Sic{3x641}, für die sich eine rationale, der Bedingung
\Weq{e-3-91-7}{7}{a_{12}+a_{22}\theta\equiv 0\pmod{\mathfrak{a}}}
genügende Zahl $a_{12}$ bestimmen
läßt. Da die Kongruenz \Go{\Here-e-3-91-7}{(7)} für
$a_{22}=a_{11}$ befriedigt werden kann, nämlich durch $a_{12}=0$, so
\NFolio{3}{341}folgt, daß $a_{11}$ durch $a_{22}$ teilbar ist, und wir setzen $a_{11} = a_{22}a$.
Dann haben wir die Basis von $\mathfrak{a}$:
\Weq{e-3-91-8}{8}{\begin{aligned} \alpha_1 &= a_{22}a,\\ \alpha_2 &= a_{12} + a_{22}\theta. \end{aligned}}

Es ist dann nach Bd.~II, \Go{\Here-s-2-147}{\S\,164}, (12):
\Weq{e-3-91-9}{9}{N(\mathfrak{a}) = a_{22}^2\,a,}
und wenn wir für $(1, \theta)$ die Basis \Go{\Here-e-3-90-9}{\S\,90, (9)} nehmen, so ist
\[\theta + \theta' = 0 \text{ oder } = -1,\]
\Weq{}{10}{\Tight \theta\theta' = -\tfrac14\Delta \text{ oder } = \frac{1-\Delta}{4}.}

Je nachdem $\Delta \equiv 0$, oder $\equiv 1 \pmod{4}$ ist, und
\[(\theta - \theta')^2 = \Delta.\]

Es wird dann in diesen beiden Fällen, wenn man \Go{\Here-e-3-91-8}{(8)} in \Go{\Here-e-3-91-3}{(3)}
substituiert und \Go{\Here-e-3-91-9}{(9)} berücksichtigt:
\[a_{22}b = 2a_{12} \text{ oder } = 2a_{12} - a_{22},\]
und folglich in beiden Fällen:
\Weq{e-3-91-11}{11}{\alpha_1 = a_{22}a, \quad \alpha_2 = a_{22}\,\frac{b+\sqrt{\Delta}}{2},}
und die Form
\[T = (a,\,b,\,c)\]
hat hier einen \emph{positiven ersten Koeffizienten}.

Setzen wir
\Weq{e-3-91-12}{12}{\omega = -\frac{\alpha_2}{\alpha_1} = -\frac{b+\sqrt{\Delta}}{2a},}
so ist $\omega$ Wurzel der quadratischen Gleichung:
\Weq{}{13}{a\omega^2 + b\omega + c = 0}
und
\Weq{}{14}{\lambda = a_{22}a(x-\omega y)}
ist ein dem Ideal $\mathfrak{a}$ entsprechendes Funktional und zugleich eine
Basisform von $\mathfrak{a}$. $a$ ist die kleinste positive ganze Zahl, für die
$a\omega$ eine ganze Zahl wird.

Die notwendige und hinreichende Bedingung dafür, daß zwei
ganze Zahlen $\alpha_1, \alpha_2$ des Körpers $\Omega$ die Basis eines Ideals bilden,
besteht darin, daß zunächst $\alpha_1, \alpha_2$ eine Basis des Körpers $\Omega$ ist,
und daß, wenn $\omega_1, \omega_2$ eine Minimalbasis dieses Körpers ist,
\[\alpha_1\omega_1,\quad \alpha_2\omega_1,\quad \alpha_1\omega_2,\quad \alpha_2\omega_2\]
durch die Linearform
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2\]
\NFolio{3}{342}mit ganzzahligen $t_1, t_2$ darstellbar sind (Bd.~II, \Go{\Here-s-2-146}{\S\,163}, 164). Denn
dann ist, wenn $\alpha$ durch $\lambda$ darstellbar ist, auch jedes Produkt $\omega\alpha$
durch $\lambda$ darstellbar. Für unseren Fall reduziert sich diese Bedingung darauf, daß $\alpha_1\theta, \alpha_2\theta$ durch $\lambda$ darstellbar sein müssen. Ist
aber $(a, b, c)$ irgend eine quadratische Form der Diskriminanten\Sic{3x643} $\Delta$
mit \emph{positivem ersten} Koeffizienten $a$, so können wir für $\theta$ auch
$\tfrac12(b+\sqrt{\Delta})$ nehmen und da
\[\left(\frac{b+\sqrt{\Delta}}{2}\right)^2 = -ac + b\,\frac{b+\sqrt{\Delta}}{2}\]
ist, so ist \Go{\Here-e-3-91-11}{(11)} immer die Basis eines Ideals in $\Omega$. Dabei kann
die positive Zahl $a_{22}$ willkürlich angenommen werden. Setzen wir
$a_{22} = 1$, so ist
\Weq{}{15}{\lambda = a(x-\omega y)}
Basisform eines durch $(a, b, c)$ völlig bestimmten Ideals $\mathfrak{a}$, dessen
Norm gleich $a$ ist, und eine Basis dieses Ideals ist
\Weq{e-3-91-16}{16}{(a,\ a\omega).}

\WSec{3}{92}{Primideale im quadratischen Körper.}{Primideale im quadratischen Körper.}
Eine Primzahl $p$ ist im quadratischen Körper $\Omega$ entweder
selbst noch unzerlegbar und ist dann ein Primideal zweiten
Grades oder es zerfällt $p$ in zwei Primideale ersten Grades $\mathfrak{p}, \mathfrak{p}'$.
Wir haben hiernach zwei Fälle zu unterscheiden:
\[\text{a)}\quad p = \mathfrak{p} \text{ in } \Omega \text{ unzerlegbar:}\quad N(\mathfrak{p}) = p^2,\]
\[\Tight \text{b)}\quad p = \mathfrak{p}\mathfrak{p}' \qquad\qquad N(\mathfrak{p}) = N(\mathfrak{p}') = p,\]
und im letzten Falle können die beiden Primideale $\mathfrak{p}, \mathfrak{p}'$ entweder
voneinander verschieden oder auch gleich sein, so daß wir noch
einen dritten Fall unterscheiden können:
\[\text{c)}\quad p = \mathfrak{p}^2,\quad N(\mathfrak{p}) = p.\]

Es handelt sich nun darum, die Bedingungen zu ermitteln,
unter denen der eine oder der andere dieser Fälle eintritt.

Wenn $N(\mathfrak{p}) = p$ ist, so ist $p$ die Anzahl der inkongruenten
Zahlen $ \pmod{\mathfrak{p}}$ in $\Omega$ und folglich ist in diesem Fall \emph{jede Zahl}
in $\Omega$ einer der rationalen Zahlen $r$:
\Weq{}{1}{0,\ 1,\ 2,\ \ldots,\ p-1}
kongruent.

Ist dagegen $N(\mathfrak{p}) = p^2$, so gibt es auch Zahlen, die nach $\mathfrak{p}$
nicht mit einer rationalen Zahl kongruent sind.

\NFolio{3}{343}Wenn aber $(1, \theta)$ eine Basis von $\Omega$ ist und, um beide Fälle
von \Go{\Here-e-3-90-9}{\S\,90, (9)} zu umfassen,
\Weq{}{2}{\theta = \frac{-\Delta+\sqrt{\Delta}}{2}}
angenommen wird, so ist im Falle a)
\[\theta \text{ nicht kongruent mit einer Zahl } r,\]
im Falle b) oder c)
\[\theta \equiv r \pmod{\mathfrak{p}},\]
wenn man also $-x = 2r + \Delta$ setzt, so folgt:

1. \emph{Die notwendige und hinreichende Bedingung für
das Eintreten eines der Fälle b), c) ist die, daß es
eine rationale ganze Zahl gibt, die mit $\Delta$ zugleich\Sic{3x644}
gerade oder ungerade ist, für die}
\Weq{e-3-92-3}{3}{\frac{x+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}}.}

Ist $\mathfrak{p}'$ das mit $\mathfrak{p}$ konjugierte Ideal, so ist
\Weq{e-3-92-4}{4}{\frac{-x+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}'},}
und daraus folgt
\Weq{e-3-92-5}{5}{x^2 \equiv \Delta \pmod{4p}.}

Ist umgekehrt die Kongruenz \Go{\Here-e-3-92-5}{(5)} durch $x = r$ befriedigt, so ist
\[\frac{r+\sqrt{\Delta}}{2}\cdot\frac{-r+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}},\]
und folglich genügt entweder $x = r$ oder $x = -r$ der Bedingung \Go{\Here-e-3-92-3}{(3)}.

Die beiden Ideale $\mathfrak{p}, \mathfrak{p}'$ werden dann miteinander identisch
sein, wenn die beiden Zahlen \Go{\Here-e-3-92-3}{(3)} und \Go{\Here-e-3-92-4}{(4)} und folglich auch ihre
Summe $\sqrt{\Delta}$ durch $\mathfrak{p}$ und mithin $\Delta$ durch $p$ teilbar ist. Dann ist
$x \equiv 0$ oder $x \equiv p \pmod{2p}$ die einzige \emph{Wurzel} von \Go{\Here-e-3-92-5}{(5)}.

Wir haben also das Resultat:

2. \emph{Der Primfaktor $\mathfrak{p}$ der natürlichen Primzahl $p$ ist
vom zweiten Grad, wenn die Kongruenz \Go{\Here-e-3-92-5}{(5)} keine
Lösung hat, vom ersten Grad, wenn \Go{\Here-e-3-92-5}{(5)} eine Lösung
hat, und $p$ ist das Quadrat von $\mathfrak{p}$, wenn \Go{\Here-e-3-92-5}{(5)} nur
eine Lösung hat, wenn also $p$ in $\Delta$ aufgeht.}

Das letztere ist in Übereinstimmung mit dem allgemeinen
Satze Bd.~II, \Go{\Here-s-2-158}{\S\,174}.

\NFolio{3}{344}Mit Benutzung des Symbols $(\Delta, p)$, das wir in \Go{\Here-s-3-85}{\S\,85} eingeführt haben, können wir diesen Sätzen auch die Form geben:

3. \emph{Ist $(\Delta, p) = -1$, so ist $p$ unzerlegbar in $\Omega$.}

\emph{\dito{} $(\Delta, p) = +1$, so zerfällt $p$ in zwei verschiedene konjugierte Primideale.}

\emph{\dito{} $(\Delta, p) = 0$, so ist $p$ das Quadrat eines Primideals.}

\WSec{3}{93}{Darstellung von Zahlen als Idealnormen.}{Darstellung von Zahlen als Idealnormen.}
Eine Primzahl $p$ ist nur dann die Norm eines Ideals, wenn
$(\Delta, p) = +1$ oder $= 0$ ist, nicht aber, wenn $(\Delta, p) = -1$ ist.
Im letzten Falle ist erst $p^2$ eine Norm, nämlich die von $p$. Im
allgemeinen kann eine positive ganze rationale Zahl $m$ auf \emph{mehrfache Art als Norm} dargestellt werden. Wir wollen die Anzahl
dieser Darstellungen für den Augenblick mit $\psi(m)$ bezeichnen
und näher bestimmen.

Wir nehmen zunächst $m$ als Primzahlpotenz $p^k$ an. Ist dann
$(\Delta, p) = +1$ und $p = \mathfrak{p}\mathfrak{p}'$, so kann man $p^k$ in folgender Weise
darstellen:
\Weq{}{1}{p^k = N(\mathfrak{p}^k),\ N(\mathfrak{p}^{k-1}\mathfrak{p}'),\ N(\mathfrak{p}^{k-2}\mathfrak{p}'^2),\ \ldots,\ N(\mathfrak{p}'^k),}
und es ist daher
\Weq{e-3-93-2}{2}{(\Delta, p) = +1:\quad \psi(p^k) = k+1.}

Ist aber $(\Delta, p) = -1$, so ist, wenn $k$ gerade ist, $p^k = N(p^{\frac{1}{2}k})$,
wenn $k$ ungerade ist, $p$ nicht\Sic{3x645} als Norm darstellbar. Es ist also
\Weq{e-3-93-3}{3}{(\Delta, p) = -1:\quad \psi(p^k) = 0 \text{ oder } = 1,}
je nachdem $k$ ungerade oder gerade ist.

Ist endlich $(\Delta, p) = 0$, also $p$ in $\Delta$ enthalten, so ist $p = \mathfrak{p}^2$
und $p^k = N(\mathfrak{p}^k)$; also:
\Weq{e-3-93-4}{4}{(\Delta, p) = 0:\quad \psi(p^k) = 1.}

Man kann diese drei Fälle in eine Formel zusammenfassen:
Die Zahl $p^k$ hat nämlich die folgenden $k+1$ Teiler:
\Weq{}{5}{1,\ p,\ p^2,\ \ldots,\ p^k.}

Und daher geben die Formeln \Go{\Here-e-3-93-2}{(2)}, \Go{\Here-e-3-93-3}{(3)}, \Go{\Here-e-3-93-4}{(4)}, wenn $m = p^k$ ist,
und $n$ die Teiler von $m$ durchläuft,
\Weq{e-3-93-6}{6}{\psi(m) = \sum\limits^{n}(\Delta, n).}

\NFolio{3}{345}Dieser Ausdruck gilt aber allgemein. Denn sind $m_1$ und $m_2$
relativ prim und ist
\[m_1 = N(\mathfrak{m}_1), \quad m_2 = N(\mathfrak{m}_2),\]
so ist
\[m = m_1 m_2 = N(\mathfrak{m}_1 \mathfrak{m}_2).\]

Man kann also aus einer Darstellung von $m_1$, $m_2$ als Normen
eine Darstellung von $m$ als Norm ableiten.

Ist umgekehrt
\[m_1 m_2 = N(\mathfrak{m}) = \mathfrak{m}\,\mathfrak{m}',\]
wo $\mathfrak{m}$, $\mathfrak{m}'$ konjugierte Ideale sind, so muß, wenn $m_1$ und $m$ durch\Sic{3x646}
ein Primideal $\mathfrak{p}$ teilbar sind, $m_1$ auch durch $\mathfrak{p}\,\mathfrak{p}'$ teilbar sein, also
ist auch $m_1 = N(\mathfrak{m}_1)$ und ebenso $m_2 = N(\mathfrak{m}_2)$.

Demnach gilt, wenn $m_1$ und $m_2$ relativ prim sind:
\Weq{}{7}{\psi(m_1)\,\psi(m_2) = \psi(m_1 m_2).}

Andererseits ist, wenn $n_1$ und $n_2$ die Teiler von $m_1$ und $m_2$
durchlaufen,
\[\sum(\Delta,\, n_1)\, \sum(\Delta,\, n_2) = \sum(\Delta,\, n_1 n_2),\]
und damit ist die Formel \Go{\Here-e-3-93-6}{(6)} allgemein nachgewiesen. Wir
sprechen dies als Satz aus:

4. \emph{Eine natürliche Zahl $m$ kann in dem quadratischen
Körper $\Omega$ mit der Grundzahl $\Delta$ auf}
\[\sum(\Delta,\, n)\]
\emph{verschiedene Arten als Norm eines Ideals dargestellt werden,
wenn $n$ die sämtlichen Teiler von $m$ durchläuft}.

\WSec{3}{94}{Das quadratische Reziprozitätsgesetz.}{Das quadratische Reziprozitätsgesetz.}
Aus der Zerlegung der Primzahlen im quadratischen Körper
leitet Dedekind einen neuen Beweis des Reziprozitätsgesetzes
der quadratischen Reste her\footnote{Dirichlet-Dedekind, Zahlentheorie, 4. Aufl. (S.~636, Anm.).}.

Nach Bd.~II, \Go{\Here-s-2-150}{\S\,167}, 3. ist die notwendige und hinreichende
Bedingung dafür, daß das in der Primzahl $p$ aufgehende Primideal
$\mathfrak{p}$ (in irgend einem Körper $\Omega$) vom ersten Grade sei, die,
daß für \emph{jede} ganze Zahl $\omega$ des Körpers $\Omega$
\Weq{}{1}{\omega^p \equiv \omega \pmod{\mathfrak{p}},}
\NFolio{3}{346}und dies reduziert sich in unserem Falle des quadratischen
Körpers darauf, daß
\Weq{e-3-94-2}{2}{\theta^p \equiv \theta \pmod{\mathfrak{p}}}
sein muß.

Nehmen wir $\Delta = -4$, so ist $\theta = i = \sqrt{-1}$ und die Kongruenz
 \Go{\Here-e-3-94-2}{(2)} wird
\[i^{p-1} \equiv 1 \pmod{\mathfrak{p}}.\]

Da nun $(1+i)(1-i) = 2$, also weder 2 noch $(1 \pm i)$ für
ein ungerades $p$ durch $\mathfrak{p}$ teilbar sein kann, so muß $i^{p-1} = 1$,
also $p - 1$ durch 4 teilbar sein.

Demnach folgt aus \Go{\Here-s-3-92}{\S\,92}, 2.:

1) \emph{Die Kongruenz}
\[x^2 \equiv -4 \pmod{4p},\]
\emph{oder, was dasselbe ist,}
\[x^2 \equiv -1 \pmod{p}\]
\emph{hat dann und nur dann Lösungen, wenn $p \equiv 1 \pmod{4}$ ist.}

Nehmen wir \emph{zweitens} $\Delta = 8$, so ist $\theta = \sqrt{2}$, oder, wenn
$r = \sqrt{i}$ eine 8te Einheitswurzel ist,
\[\theta = r + r^{-1},\]
und die Bedingung \Go{\Here-e-3-94-2}{(2)} läßt sich nach dem binomischen Satze
so darstellen:
\[r^p + r^{-p} \equiv r + r^{-1} \pmod{\mathfrak{p}}.\]

Dies fordert:
\[(r^p - r)(r^p - r^{-1})\, r^{-p} \equiv 0 \pmod{\mathfrak{p}},\]
also:
\[r^p \equiv r \ \text{oder} \ r^p \equiv r^{-1} \pmod{\mathfrak{p}},\]
\[\Tight r^{p \pm 1} \equiv 1, \quad i^{\frac{p \pm 1}{2}} - 1 \equiv 0 \pmod{\mathfrak{p}},\]
und daraus folgt wie oben für ein ungerades $p$:
\[p \equiv \pm 1 \pmod{8}.\]

2) \emph{Die Kongruenz}
\[x^2 \equiv 2 \pmod{p}\]
\emph{ist also dann und nur dann lösbar, wenn $p \equiv 1$ oder
$p \equiv -1 \pmod{8}$ ist.}

Endlich setzen wir, wenn $q$ eine ungerade Primzahl ist,
\Weq{}{3}{\Delta = \pm q}
\NFolio{3}{347}und bestimmen das Vorzeichen so, daß $\pm q \equiv 1 \pmod{4}$ wird.
Es ist in diesem Falle
\[\theta = \frac{-1 + \sqrt{\pm q}}{2},\]
und diesen Ausdruck können wir durch $q$te Einheitswurzeln darstellen. Es bedeute $r$ eine imaginäre $q$te Einheitswurzel und es
durchlaufe $a$ die quadratischen Reste, $b$ die Nichtreste von $q$.
Wir setzen, wie in Bd.~I, \Go{\Here-s-1-171}{\S\,179}
\Weq{}{4}{A = \sum\limits^{a}\, r^a, \quad B = \sum\limits^{b}\, r^b}
und haben nach den dortigen Formeln (3), die ohne Benutzung
des Reziprozitätsgesetzes abgeleitet sind:
\Weq{}{5}{\theta = A, \quad \theta' = B.}

Das Vorzeichen von $\sqrt{\pm q}$ hängt von der Wahl von $r$ ab,
kommt aber hier nicht in Betracht. Nun ist nach dem polynomischen
Lehrsatz:
\[A^p \equiv \sum r^{pa}, \quad B^p \equiv \sum r^{pb},\]
also
\[A^p \equiv A, \quad B^p \equiv B, \quad \text{wenn} \ \left(\frac{p}{q}\right) = +1,\]
und
\[A^p \equiv B, \quad B^p \equiv A, \quad \text{wenn} \ \left(\frac{p}{q}\right) = -1.\]

Da $A$ nicht kongruent $B$ ist, wenn $p$ von $q$ verschieden ist,
so folgt hieraus und aus 2. \Go{\Here-s-3-93}{des vorigen Paragraphen}:

3) \emph{Die Kongruenz}
\[x^2 \equiv \pm q \pmod{p}\]
\emph{hat dann und nur dann Lösungen, wenn $p$ quadratischer Rest von $q$ ist.}

Und dies ist das Reziprozitätsgesetz mit seinen Ergänzungssätzen.

\WSec{3}{95}{Äquivalente Formen und Ideale im quadratischen Körper.}{Äquivalente Formen und Ideale im quadratischen Körper.}
Wenn die beiden Ideale [\Go{\Here-e-3-91-16}{\S\,91, (16)}]
\Weq{}{1}{\mathfrak{a} = (a,\, a\,\omega), \quad \mathfrak{a}' = (a',\, a'\,\omega')}
äquivalent sind, so gibt es eine (ganze oder nicht ganze) Zahl $\eta$
in $\Omega$, für die $\eta\, \mathfrak{a}' = \mathfrak{a}$ ist, und diese Zahl $\eta$ ist durch die Ideale
$\mathfrak{a}$, $\mathfrak{a}'$ selbst bis auf einen Faktor, der eine \emph{numerische Einheit}
\NFolio{3}{348}ist, \emph{bestimmt}. Es muß also vier \emph{ganze rationale Zahlen}
$\alpha$, $\beta$, $\gamma$, $\delta$ geben, die der Bedingung
\Weq{e-3-95-2}{2}{\begin{aligned}\eta\, a' &= a\,(\alpha - \gamma\,\omega),\\ \eta\, a'\,\omega' &= a\,(-\beta + \delta\,\omega)\end{aligned}}
genügen. Bezeichnen wir für den Augenblick mit $\eta_1$, $\omega_1$, $\omega_1'$ die
zu $\eta$, $\omega$, $\omega'$ konjugierten Zahlen, so ist hiernach
\[a'^2\, \eta\, \eta_1
\begin{vmatrix} 1, & \omega' \\ 1, & \omega_1' \end{vmatrix}
= a^2
\begin{vmatrix} \alpha, & -\gamma \\ -\beta, & \delta \end{vmatrix}
\begin{vmatrix} 1, & \omega \\ 1, & \omega_1 \end{vmatrix},\]
also:
\[a'^2\, \eta\, \eta_1\,(\omega' - \omega_1') = a^2\,(\alpha\delta - \beta\gamma)\,(\omega - \omega_1),\]
und da nach \Go{\Here-e-3-91-12}{\S\,91, (12)}:
\[a\,(\omega - \omega_1) = a'\,(\omega' - \omega_1') = -\sqrt{\Delta}\]
ist, so folgt hieraus, wenn
\[\varepsilon = \alpha\delta - \beta\gamma\]
gesetzt wird,
\Weq{}{3}{a\,\varepsilon = a'\,\eta\,\eta_1;}
wenn also, wie wir schon angenommen haben, $a$ und $a'$ positiv
sind und (nach dem verschärften Äquivalenzbegriff) $\eta\eta_1$ positiv
ist, so ist auch $\varepsilon$ positiv.

Vertauschen wir aber $\mathfrak{a}$ mit $\mathfrak{a}'$, so geht $\eta$ in $1 : \eta$ über und
$\varepsilon$ mag in $\varepsilon'$ übergehen. Demnach folgt auch
\Weq{}{4}{a'\,\varepsilon' = \frac{a}{\eta\,\eta_1},}
und folglich $\varepsilon \varepsilon' = 1$. Da aber $\varepsilon$ und $\varepsilon'$ positive ganze rationale
Zahlen sind, so folgt hieraus $\varepsilon = \varepsilon' = 1$. Also nach \Go{\Here-e-3-95-2}{(2)}
\Weq{e-3-95-5}{5}{\omega' = \frac{-\beta - \delta\,\omega}{\alpha - \gamma\,\omega}, \qquad \omega = \frac{\alpha\,\omega' + \beta}{\gamma\,\omega' + \delta},\Sic{3x647}}
\[\Tight \alpha\delta - \beta\gamma = 1.\]

Nun sind $\omega$ und $\omega'$ die Wurzeln der beiden Formen
\[(a,\, b,\, c), \quad (a',\, b',\, c') \qquad [\S\,91,\ (13)],\]
und durch \Go{\Here-e-3-95-5}{(5)} ist die Äquivalenz dieser Formen ausgedrückt.
Wir haben daher, übereinstimmend mit der allgemeinen Theorie
(\Go{\Here-s-3-88}{\S\,88}) den Satz:

5. \emph{Die zu äquivalenten Idealen gehörigen quadratischen Formen sind äquivalent.}

Man erkennt hieraus die Bedeutung des verschärften Äquivalenzbegriffes: Wollte man nämlich auch negative Werte von
$N(\eta)$ zulassen, so könnten auch $\varepsilon = -1$ und die entsprechenden
Formen \Example{33}\emph{uneigentlich} äquivalent sein.

\NFolio{3}{349}Es seien nun umgekehrt $\varphi = (a, b, c)$, $\varphi' = (a', b', c')$ zwei
äquivalente Formen \emph{mit positiven ersten Koeffizienten} $a, a'$, und
\Weq{}{6}{\omega = -\frac{b+\sqrt{\Delta}}{2a}, \quad \omega' = -\frac{b'+\sqrt{\Delta}}{2a'}\,.}
Dann gibt es eine lineare Substitution $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ mit der Determinante $+1$, durch die $(a, b, c)$ in $(a', b', c')$ übergeht.

Es ist dann
\Weq{}{7}{\begin{aligned}
a' &= a\alpha^2 + b\alpha\gamma + c\gamma^2,\\
b' &= 2a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta,\\
c' &= a\beta^2 + b\beta\delta + c\delta^2,
\end{aligned}
\Sic{3x648}}
\Weq{e-3-95-8}{8}{\Tight \omega = \frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}, \quad \omega' = \frac{\delta\omega - \beta}{-\gamma\omega + \alpha}\,,}
und eine kleine Rechnung zeigt, daß $\omega$ und $\omega'$ entsprechende Wurzeln, d.\,h. Wurzeln mit dem gleichen Vorzeichen von $\sqrt{\Delta}$ sind.

Demnach erhalten wir für die zu $\varphi$ und $\varphi'$ gehörigen Ideale $\mathfrak{a}, \mathfrak{a}'$ zwei Basisformen:
\[\begin{aligned}
\lambda &= a(x - \omega y),\\
\lambda' &= a'(x' - \omega'y'),
\end{aligned}\]
und nach \Go{\Here-e-3-95-8}{(8)} ist
\[\lambda = \frac{a[(\delta x - \beta y) + (\gamma x - \alpha y)\omega']}{\gamma\omega' + \delta}\,.\]

Setzt man also
\[x' = \delta x - \beta y, \quad y' = -\gamma x + \alpha y,\]
so folgt
\[\lambda = \frac{a}{a'(\gamma\omega' + \delta)}\,\lambda',\]
da $a : a'(\gamma\omega' + \delta)$ eine Zahl in $\Omega$ ist, so folgt, daß $\mathfrak{a}$ und $\mathfrak{a}'$ äquivalent sind.

Wir haben also wieder in Übereinstimmung mit dem allgemeinen Satz \Go{\Here-s-3-88}{\S\,88}, 4. und zugleich in näherer Bestimmung:

6. \emph{Sind $(a, b, c)$ $(a', b', c')$ zwei äquivalente Formen mit positiven ersten Koeffizienten, und sind $\omega, \omega'$ entsprechende Wurzeln dieser Formen, so sind die Ideale $(a, a\omega)$ und $(a', a'\omega')$ äquivalent.}

Bei negativer Diskriminante haben die ersten Koeffizienten äquivalenter Formen immer dasselbe Vorzeichen, und man berücksichtigt nur die Formen, in denen dieses Vorzeichen positiv ist.
\NFolio{3}{350}Bei positiver Diskriminante gibt es in jeder Formklasse Formen mit positiven ersten Koeffizienten, und daher entsprechen sich Formenklassen und Idealklassen in eindeutiger Weise.

Eine Basis des Hauptideals $\eta$ ist $(\eta, \eta\theta)$ und
\[\left.\begin{aligned}
\theta &= \frac{\sqrt{\Delta}}{2}, & \theta^2 &= \frac{\Delta}{4}, & \Delta &\equiv 0\\
\theta &= \frac{-1+\sqrt{\Delta}}{2}, & \theta^2 &= \frac{\Delta-1}{4} - \theta, & \Delta &\equiv 1
\end{aligned}\right\} \pmod{4}.\]

Sind $x, y$ ganze rationale Zahlen und
\[\eta = x + y\theta,\]
so ist diese Basis in den beiden Fällen:
\[\begin{aligned}
(\alpha_1, \alpha_2) &= \left(x + y\theta,\ \frac{\Delta y}{4} + \theta x\right),\\
&= \left(x + y\theta,\ y\,\frac{\Delta-1}{4} + (x-y)\theta\right)
\end{aligned}\]
und die Substitutionsdeterminante $A$ [\Go{\Here-e-3-87-1}{\S\,87, (1)}] ist
\[x^2 - \frac{\Delta}{4}y^2, \quad x^2 - xy + \frac{1-\Delta}{4}y^2 = N(\eta).\]

Die Basis $(\alpha_1, \alpha_2)$ ist also positiv, wenn die Norm von $\eta$ positiv ist (sonst müßte $\alpha_1$ mit $\alpha_2$ vertauscht werden). Aus der Basisform
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2 = \eta(t_1 + \theta t_2)\]
erhält man
\[N(\lambda) = N(\eta)\,T,\]
und danach wird $T$ die \Example{61}\emph{Hauptform}
\Weq{e-3-95-9}{9}{(1,\,0,\,\tfrac{\Delta}{4}), \quad \left(1,\,-1,\,\frac{+1-\Delta}{4}\right).
\Sic{3x649}}

Wäre $N(\eta)$ negativ, so würde man für $T$ die Formen
\[\left(-1,\,0,\,\frac{-\Delta}{4}\right), \quad \left(-1,\,+1\ \frac{-1-\Delta}{4}\right)
\Sic{3x650}\]
erhalten haben, und diese sind mit \Go{\Here-e-3-95-9}{(9)} nur dann äquivalent, wenn die Pellsche Gleichung $t^2 - \Delta u^2 = -4$ lösbar ist.

\UnitStart{c-3-12}{3}{Abschnitt 12. Ordnungen im quadratischen Körper.}{Band III, Abschnitt 12}
\NextFolio{3}{351}\ChapterHead{Zwölfter Abschnitt.}{Ordnungen im quadratischen Körper.\footnote{Dedekind hat den Ausdruck Ordnung in der allgemeinen Theorie der algebraischen Zahlen eingeführt, weil sie in dem besonderen Fall des quadratischen Körpers den Gaussschen Ordnungen der quadratischen Formen entsprechen. Hilbert gebraucht dafür den Ausdruck „Ring“ oder „Zahlring“. Vgl. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie (\S\,172 der dritten, \S\,170 der vierten Auflage). Dedekind: Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers, Festschrift zur Säkularfeier von Gauss' Geburtstag, Braunschweig 1877. Hilbert: Die Theorie der algebraischen Zahlen, Bericht der Deutschen Mathematischen Vereinigung von 1894/95, Kap. IX.}}
\WSec{3}{96}{Diskriminanten der Ordnungen.}{Diskriminanten der Ordnungen.}
1. \emph{Definition. Ist $Q$ eine natürliche Zahl, so heißt die Gesamtheit der ganzen Zahlen des quadratischen Körpers $\Omega$, die nach dem Modul $Q$ mit einer rationalen Zahl kongruent sind, eine Ordnung, und $Q$ \Example{45}heißt der Führer dieser Ordnung.}

Die Ordnung mit dem Führer $Q$ wird mit $[Q]$ bezeichnet. Es ergibt sich aus dieser Definition:

1. \emph{Alle rationalen ganzen Zahlen gehören jeder Ordnung an;}

2. \emph{Summe, Differenz und Produkt zweier Zahlen der Ordnung gehören derselben Ordnung an;}

\noindent d.\,h. man kann innerhalb der Ordnung Addition, Subtraktion und Multiplikation unbedingt ausführen, nicht aber allgemein die Division.

Die Gesamtheit aller \emph{ganzen Zahlen} des Körpers $\Omega$ bilde gleichfalls eine Ordnung (vom Führer 1), die \Example{112}\emph{Hauptordnung}, die also mit $[1]$ zu bezeichnen wäre.

\NFolio{3}{352}Wir setzen, wenn $\Delta$ die Grundzahl des Körpers $\Omega$ ist, je nachdem $\Delta$ gerade oder ungerade ist:
\Weq{e-3-96-1}{1}{\begin{aligned}
\theta_0 &= \tfrac{1}{2}\sqrt{\Delta}, & &\text{oder}\\
\theta_0 &= \frac{-1+\sqrt{\Delta}}{2}\,.
\end{aligned}}

Dann ist nach \Go{\Here-s-3-90}{\S\,90} jede ganze Zahl des Körpers $\Omega$ in der Form
\Weq{}{2}{\omega = x + y\theta_0}
darstellbar, worin $x$ und $y$ ganze Zahlen sind, und diese Zahl ist dann und nur dann nach dem Modul $Q$ mit einer rationalen Zahl $a$ kongruent, wenn $y$ durch $Q$ teilbar ist, weil dann
\[\frac{x - a + y\theta_0}{Q}\]
eine ganze Zahl sein muß. Demnach sind alle Zahlen der Ordnung $[Q]$ in der Form enthalten:
\[\omega = x + yQ\theta_0,\]
oder in den beiden in \Go{\Here-e-3-96-1}{(1)} unterschiedenen Fällen, wenn
\Weq{}{3}{D = Q^2\Delta}
gesetzt wird:
\Weq{e-3-96-4}{4}{\begin{aligned}
&x - y\,\frac{\sqrt{D}}{2}, & &\Delta \text{ gerade},\\
&x - \frac{Q}{2}y + y\,\frac{\sqrt{D}}{2}, & &\Delta \text{ ungerade}, D \text{ gerade},\\
&x - \frac{Q-1}{2}y + y\,\frac{-1+\sqrt{D}}{2}, & &D \text{ ungerade}.
\end{aligned}
\Sic{3x652}}

Setzen wir also
\Weq{e-3-96-5}{5}{\begin{aligned}
\theta &= \frac{\sqrt{D}}{2}, & D &\equiv 0 \pmod{4}\\
\theta &= \frac{-1+\sqrt{D}}{2}, & D &\equiv 1 \pmod{4}
\end{aligned}}
und ersetzen in den beiden letzten Formeln \Go{\Here-e-3-96-4}{(4)} die willkürlich ganzen\Sic{3x651} Zahlen
\[x - \frac{Q}{2}y, \quad x - \frac{Q-1}{2}y\]
durch $x$, so erhalten wir das Resultat:

\NFolio{3}{353}2. \emph{Satz. Jede Zahl der Ordnung $[Q]$ und nur diese sind in der Form enthalten}
\Weq{e-3-96-6}{6}{\omega = x + y\theta,}
\emph{worin $x, y$ beliebige ganze rationale Zahlen sind}.

Wir nennen das System
\Weq{}{7}{(1, \theta)}
eine \emph{Basis} der Ordnung $[Q]$.

Durch Einsetzen von \Go{\Here-e-3-96-5}{(5)} kann man die Zahlen \Go{\Here-e-3-96-6}{(6)} auch in der Form darstellen:
\Weq{}{8}{\omega = \dfrac{x + y\sqrt{D}}{2},}
wobei die $x, y$ ganze Zahlen sind, die der Bedingung genügen
\Weq{}{9}{x^2 - y^2 D \equiv 0 \pmod{4}.}

Die Zahl $D$ ist eine Diskriminante, deren Stamm $\Delta$ ist. Wir nennen sie die \emph{Diskriminante der Ordnung $[Q]$}.

\WSec{3}{97}{Ordnungen und Ideale.}{Ordnungen und Ideale.}
Es sei $\mathfrak{m}$ ein Ideal\Sic{3x653} des quadratischen Körpers $\Omega$. Wenn alle durch $\mathfrak{a}$ teilbaren ganzen Zahlen durch eine rationale Zahl $m$ teilbar sind, so ist das Ideal $\mathfrak{a} = m\mathfrak{m}$ durch $m$ teilbar; es ist
\[N(\mathfrak{a}) = m^2 N(\mathfrak{m}),\]
und die rationale Zahl $m N(\mathfrak{m})$, die kleiner ist als $N(\mathfrak{a})$, ist durch $\mathfrak{a}$ teilbar.

Ist $m$ die größte natürliche Zahl, durch die $\mathfrak{a}$ teilbar ist, so wollen wir $m$ \emph{den Teiler} von $\mathfrak{a}$ nennen. Ist der Teiler $= 1$, so heißt das Ideal \emph{primär}, sonst \emph{abgeleitet}. Man erhält alle aus einem primären Ideal $\mathfrak{m}$ abgeleiteten Ideale, indem man $\mathfrak{m}$ mit beliebigen natürlichen Zahlen multipliziert, und alle aus einem primären Ideal abgeleiteten Ideale sind untereinander \emph{äquivalent}.

3. \emph{Satz. Ist $\mathfrak{a}$ ein primäres Ideal, so ist die Norm von $\mathfrak{a}$ zugleich die kleinste durch $\mathfrak{a}$ teilbare natürliche Zahl}.

Bezeichnen wir nämlich die kleinste durch $\mathfrak{a}$ teilbare natürliche Zahl mit $a$, so ist die Norm von $\mathfrak{a}$ jedenfalls durch $a$ teilbar. Wir setzen
\[N(\mathfrak{a}) = ma,\]
und wenn $\mathfrak{a}'$ das zu $\mathfrak{a}$ konjugierte Ideal ist, so ergibt sich, da nach Bd.~II, \Go{\Here-s-2-147}{\S\,164} die Norm eines Ideals gleich dem Produkt der konjugierten Ideale ist,
\Weq{e-3-97-1}{1}{N(\mathfrak{a}) = \mathfrak{a}\mathfrak{a}' = ma.}

\NFolio{3}{354}Da $a$ durch $\mathfrak{a}$ teilbar sein soll, so setzen wir
\[a = \mathfrak{a}\mathfrak{m}' = \mathfrak{a}'\mathfrak{m}\]
und erhalten aus \Go{\Here-e-3-97-1}{(1)}:
\Weq{}{2}{\mathfrak{a} = m\mathfrak{m}.}
Also geht $m$ im Teiler des Ideals $\mathfrak{a}$ auf, und damit ist der Satz 3. bewiesen, da, wenn $\mathfrak{a}$ primär ist, sein Teiler $= 1$ sein muß.

4. \emph{Satz. Ist $\mathfrak{m}$ ein primäres Ideal des Körpers $\Omega$, so ist jede ganze Zahl in $\Omega$ nach dem Modul $\mathfrak{m}$ mit einer rationalen Zahl kongruent.}

Nach Bd.~II, \Go{\Here-s-2-148}{\S\,165} ist nämlich allgemein $N(\mathfrak{m})$ die Anzahl der nach $\mathfrak{m}$ inkongruenten Zahlen in $\Omega$. Ist nun $N(\mathfrak{m}) = a$ zugleich die kleinste durch $\mathfrak{m}$ teilbare natürliche Zahl, so sind die $a$ Zahlen
\[0, 1, 2, \ldots, a - 1\]
alle inkongruent, und darunter sind alle Zahlklassen modulo $\mathfrak{m}$ vertreten.

Es sei jetzt $[Q]$ eine Ordnung mit dem Führer $Q$ und der Diskriminante $D$ und $(1, \theta)$ die Basis dieser Ordnung. Ferner sei $\mathfrak{m}$ ein \emph{primäres} zu $Q$ teilerfremdes Ideal. Nach dem Satz 4. gibt es dann eine ganze rationale Zahl $t$, die der Bedingung
\[\theta + t \equiv 0 \pmod{\mathfrak{m}}\]
genügt. Wir setzen
\Weq{e-3-97-3}{3}{\begin{aligned}
t &= \frac{b}{2}, && \text{wenn } D \equiv 0 \\
t &= \frac{1+b}{2}, && \text{\dito} \quad D \equiv 1
\end{aligned} \pmod{4}}
ist, und erhalten nach \Go{\Here-e-3-96-5}{\S\,96, (5)}:
\Weq{e-3-97-4}{4}{\theta + t = \frac{b + \sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}},}
worin $b$ eine ganze rationale Zahl ist, die nach \Go{\Here-e-3-97-3}{(3)} der Bedingung
\[b \equiv D \pmod{2}\]
genügt. Außerdem sei
\Weq{}{5}{N(\mathfrak{m}) = a,}
also $a$ die kleinste durch $\mathfrak{m}$ teilbare \emph{natürliche} Zahl.

Durch die Kongruenz \Go{\Here-e-3-97-4}{(4)} ist die Zahl $b$ nur nach dem Modul $2a$ bestimmt. Denn sind $b, b'$ zwei Zahlen, die der Bedingung \Go{\Here-e-3-97-4}{(4)} genügen, so ist $\frac{1}{2}(b' - b)$ durch $a$ teilbar.

Da ferner
\[N\left(\frac{b + \sqrt{D}}{2}\right) = \frac{b^2 - D}{4}\]
\NFolio{3}{355}eine durch $\mathfrak{m}$ teilbare ganze rationale Zahl ist, so muß sie durch $a$ teilbar sein; setzen wir sie $= ac$, so ist $c$ eine ganze rationale Zahl und
\Weq{}{6}{D = b^2 - 4ac,}
\Weq{e-3-97-7}{7}{\Tight b^2 \equiv D \pmod{4a},}
und wenn die Kongruenz \Go{\Here-e-3-97-7}{(7)} erfüllt ist, so genügt auch jede mit $b$ nach dem Modul $2a$ kongruente Zahl $b'$ derselben Kongruenz.

Wir schließen hieraus:

5. \emph{Satz. Jedes primäre zu $Q$ teilerfremde Ideal $\mathfrak{m}$, dessen Norm $= a$ ist, liefert uns durch \Go{\Here-e-3-97-4}{(4)} eine und nur eine Wurzel $b$ der Kongruenz \Go{\Here-e-3-97-7}{(7)}, wenn als Wurzeln nicht einzelne Zahlen, sondern Zahlklassen nach dem Modul $2a$ betrachtet werden.}

Die beiden Zahlen
\Weq{e-3-97-8}{8}{a, \quad \frac{b + \sqrt{D}}{2}}
können, wenn $a$ relativ prim zu $Q$ ist, nicht beide durch eine und dieselbe rationale Primzahl teilbar sein; denn sonst müßte
\[\frac{b + \sqrt{D}}{2} - \frac{b - \sqrt{D}}{2} = \sqrt{D}\]
durch $p$ teilbar sein; also wäre $D$ durch $p^2$ teilbar und $p$ müßte ein Teiler von $Q$ sein, gegen die Voraussetzung.

Für ein ungerades $p$ ist dies evident, für $p = 2$ aber würde folgen:
\[b \equiv 0 \pmod{2}, \quad b^2 - D \equiv 0 \pmod{16},\]
und mithin
\[D \equiv 0, 4 \pmod{16}.\]
Es wäre also $D/4$ noch Diskriminante und 2 müßte in $Q$ aufgehen. Damit ist bewiesen:

6. \emph{Satz. Ist $a$ eine zu $Q$ teilerfremde natürliche Zahl und $b$ eine Wurzel von \Go{\Here-e-3-97-7}{(7)}, so erhält man ein bestimmtes primäres Ideal $\mathfrak{m}$ als größten gemeinschaftlichen Teiler der beiden Zahlen} \Go{\Here-e-3-97-8}{(8)}.

Jetzt beweisen wir:

7. \emph{Satz. Jede durch das primäre Ideal $\mathfrak{m}$ teilbare, zu $Q$ teilerfremde Zahl $\mu$ der Ordnung $[Q]$ ist in der Form}
\Weq{e-3-97-9}{9}{\mu = ax + \frac{b + \sqrt{D}}{2} y}
\emph{einmal und nur einmal darstellbar, wenn $x, y$ ganze rationale Zahlen sind. Werden $x, y$ als Variable betrachtet,}
\NFolio{3}{356}\emph{so heißt $\mu$ eine Basisform des Ideals $\mathfrak{m}$ in der Ordnung $[Q]$.}

Zum Beweis bemerken wir, daß jede Zahl der Ordnung $[Q]$ wegen \Go{\Here-e-3-97-4}{(4)} in der Form enthalten ist
\Weq{e-3-97-10}{10}{\omega = z + \frac{b + \sqrt{D}}{2} y,}
wenn $y$ und $z$ ganze rationale Zahlen sind. Ist nun $\mathfrak{m}$ primär, so ist
\Weq{e-3-97-11}{11}{N(\mathfrak{m}) = a}
die kleinste durch $\mathfrak{m}$ teilbare natürliche Zahl, und wenn also $\omega$ durch $\mathfrak{m}$ teilbar sein soll, so muß $z$ durch $a$ teilbar sein. Wenn wir also $z = ax$ setzen, so erhalten wir die Form \Go{\Here-e-3-97-9}{(9)}. Umgekehrt ist evident, daß jede Zahl dieser Form durch $\mathfrak{m}$ teilbar ist.

Daß die Darstellung einer Zahl $\mu$ nur auf eine Art in dieser Form möglich ist, folgt daraus, daß $\sqrt{D}$ irrational ist.

Die Form $\mu$ heißt daher eine \emph{Basisform des Ideals $\mathfrak{m}$ in der Ordnung $Q$}. Man erhält daraus eine Basisform desselben Ideals im Körper $\Omega$:
\[\lambda = ax + \frac{b' + \sqrt{\Delta}}{2} y,\]
wenn $b'$ aus der Kongruenz
\[b'Q \equiv b \pmod{2a}\]
bestimmt wird, die immer lösbar ist, da $Q$ relativ prim zu $a$, und bei geradem $Q$ auch $b$ gerade ist.

Aus \Go{\Here-e-3-97-9}{(9)} ergibt sich
\Weq{}{12}{N(\mu) = a(ax^2 + bxy + cy^2).}
Die Zahl $\mu$, die man erhält, wenn man in \Go{\Here-e-3-97-9}{(9)} für $x, y$ bestimmte Zahlen setzt, können wir in Idealfaktoren zerlegen:
\[\mu = \mathfrak{a}\mathfrak{m},\]
wenn
\Weq{}{13}{N(\mathfrak{a}) = ax^2 + bxy + cy^2}
ist, und es gilt der Satz:

8. \emph{Satz. Ist $\mu$ relativ prim zu $Q$, und haben $x, y$ keine gemeinschaftlichen Teiler, so ist das Ideal $\mathfrak{a}$ primär}.

Wir beweisen ihn so: Es sei $p$ eine in $\mathfrak{a}$ aufgehende rationale Primzahl; dann ist $\mu$ durch $p$ teilbar und daraus folgt zunächst, daß $y$ durch $p$ teilbar sein muß; denn eine Zahl $\omega$ von der Form \Go{\Here-e-3-97-10}{(10)} kann nur dann durch eine in $Q$ nicht aufgehende Primzahl $p$ teilbar sein, wenn sowohl $y$ als $z = ax$ durch $p$ teilbar sind. Demnach kann, da nach Voraussetzung $x$ und $y$
\NFolio{3}{357}relativ prim sind, $x$ nicht durch $p$ teilbar sein, und es muß $a$ durch $p$ teilbar sein.

Setzen wir $a = p^k a_1$, wo $a_1$ nicht mehr durch $p$ teilbar ist,
und bezeichnen mit $\mathfrak{p}$ ein in $p$ aufgehendes Primideal, so muß
wegen \Go{\Here-e-3-97-11}{(11)} $\mathfrak{p}$ in $\mathfrak{m}$ oder in $\mathfrak{m}'$ aufgehen, und da $\mathfrak{m}$ primär vorausgesetzt war, kann $\mathfrak{p}$ nicht $= p$ sein. Es ist daher $N(\mathfrak{p}) = p = \mathfrak{p}\mathfrak{p}'$,
und wenn $\mathfrak{m}$ durch $\mathfrak{p}$ teilbar ist, kann es nicht zugleich durch $\mathfrak{p}'$
teilbar sein. Folglich ist $\mathfrak{m}$ durch $\mathfrak{p}^k$ teilbar. Es ist also nach
der Definition von $\mathfrak{m}$ (Satz 6) auch $\dfrac{b+\sqrt D}{2}$ durch $\mathfrak{p}^k$ teilbar,
folglich $\dfrac{b+\sqrt D}{2} y$ mindestens durch $\mathfrak{p}^{k+1}$, und $ax$ und folglich $\mu$
genau durch $\mathfrak{p}^k$, während andererseits $\mathfrak{a}\mathfrak{m} = \mu$ gleichfalls mindestens durch $\mathfrak{p}^{k+1}$ teilbar ist, worin ein Widerspruch liegt. Ähnliches gilt auch, wenn $p = \mathfrak{p}^2$ ist, also in $\Delta$ (aber nicht in $Q$)
aufgeht. Folglich kann in $\mathfrak{a}$ keine rationale Primzahl enthalten
sein und $\mathfrak{a}$ ist primär.

Nach dem, was bisher bewiesen ist, können wir noch folgenden
Satz formulieren:

9. \emph{Satz. Sind}
\[\mu = ax + \frac{b+\sqrt D}{2} y = \mathfrak{m}\mathfrak{a},\]
\[\Tight \mu' = ax' + \frac{b+\sqrt D}{2} y' = \mathfrak{m}\mathfrak{a}'\]
\emph{zwei zu $Q$ teilerfremde Zahlen, haben weder $x$ und $y$
noch $x'$ und $y'$ einen gemeinschaftlichen Teiler, ist}
\[N(\mathfrak{a}) = N(\mathfrak{a}') = A,\]
\emph{und für eine und dieselbe Zahl $B$}
\[\begin{aligned}
\frac{B+\sqrt D}{2}&\equiv 0 \pmod{\mathfrak{a}}\\
&\equiv 0 \pmod{\mathfrak{a}'},
\end{aligned}\]
\emph{so sind die beiden Ideale $\mathfrak{a}$ und $\mathfrak{a}'$ identisch, und die
Zahlen $\mu$, $\mu'$ unterscheiden sich nur durch einen Einheitsfaktor.}

Denn $\mathfrak{a}$ sowohl als $\mathfrak{a}'$ sind nach 8. primär und sind nach 6.
definiert als größter gemeinschaftlicher Teiler von
\[A \text{ und } \frac{B+\sqrt D}{2}.\]

\UnitStart{c-3-13}{3}{Abschnitt 13. Äquivalenz nach Zahlgruppen.}{Band III, Abschnitt 13}
\NextFolio{3}{358}\ChapterHead{Dreizehnter Abschnitt.}{Äquivalenz nach Zahlgruppen.}
\WSec{3}{98}{Zahlgruppen in den Ordnungen.}{Zahlgruppen in den Ordnungen.}
Um die Beziehungen der quadratischen Irrationalzahlen zu
den Ordnungen der quadratischen Formen genauer zu erforschen,
leiten wir aus den Zahlen des Körpers $\Omega$ \emph{Zahlgruppen} nach
folgenden Gesichtspunkten ab.

1. Wir nehmen eine beliebige natürliche Zahl $Q$ und schließen
von den ganzen Zahlen in $\Omega$ zunächst alle die aus, die nicht
teilerfremd zu $Q$ sind. Von den übrigen nehmen wir auch noch
beliebige Quotienten.

Die so erhaltenen ganzen und gebrochenen Zahlen $\eta$ nennen
wir \emph{fremd gegen $Q$}. Ihre Gesamtheit sei mit $O$ bezeichnet. Sie
bilden insofern eine \emph{Gruppe}, als Multiplikation und Division
zweier dieser Zahlen immer Zahlen desselben Systems liefern.

2. Wir verfahren nun ebenso mit den Zahlen der Ordnung $[Q]$,
d.\,h. wir schließen alle Zahlen dieser Ordnung, die mit $Q$ nicht
relativ prim sind, aus und bilden auch noch die Quotienten
beliebiger zweier der übrig gebliebenen Zahlen. Wir bezeichnen
diese Zahlen in $\eta'$\Sic{3x654} und ihre Gesamtheit mit $O'$, und nennen sie
ganze und gebrochene Zahlen der Ordnung $[Q]$. Die Zahlen $O'$
sind alle in $O$ enthalten und bilden gleichfalls der Multiplikation
und Division gegenüber eine \emph{Gruppe}. Wir nennen sie die
\emph{Gruppe der Ordnung $[Q]$} oder kurz eine \emph{Ordnungsgruppe}.

Jede Zahl $\eta$ in $O$ kann durch Multiplikation mit einer ganzen
rationalen zu $Q$ \emph{teilerfremden Zahl} $n$ in eine ganze Zahl $\omega$
verwandelt werden.

Wenn $\eta'$ eine Zahl in $O'$ ist, so kann man den Nenner
rational machen und findet, daß $n\eta'$ eine ganze Zahl der Ordnung
$[Q]$ und folglich mit einer rationalen Zahl nach dem Modul $Q$
kongruent ist.

\NFolio{3}{359}Da $n$ teilerfremd zu $Q$ ist, so kann man diese Zahl $= nr$
setzen, worin $r$ eine zu $Q$ teilerfremde rationale Zahl ist. Demnach hat jede Zahl $\eta'$ die Eigenschaft
\Weq{e-3-98-1}{1}{\eta' \equiv r \pmod{Q},}
worin $r$ eine ganze rationale Zahl und die Kongruenz in dem
Sinne $n\eta' \equiv nr$ zu verstehen ist.

Die Kongruenzen \Go{\Here-e-3-98-1}{(1)} lassen sich multiplizieren und dividieren,
wenn man unter $r^{-1}$ die der Bedingung $r \cdot r^{-1} \equiv 1 \pmod{Q}$
genügende ganze Zahl versteht.

Umgekehrt gehört eine ganze oder gebrochene Zahl $\eta'$, die
einer Bedingung \Go{\Here-e-3-98-1}{(1)} genügt, der Gruppe $O'$ an. Denn ist
$n\eta' = \omega \equiv nr$ eine Zahl in $[Q]$, so ist $\eta' = \omega : n$ ein Quotient
zweier solcher Zahlen.

3. In $O'$ ist nun wieder eine Gruppe $O_0$ enthalten, die aus
allen Zahlen $\eta_0$ besteht, die der Bedingung
\Weq{}{2}{\eta_0 \equiv 1 \pmod{Q}}
genügen, und die Zahlen von $O_0$ ergeben durch Multiplikation
und Division gleichfalls wieder Zahlen von $O_0$.

Wir haben also dreierlei Zahlgruppen, deren jede in der
vorangehenden enthalten ist:

1. $O$ \emph{enthält alle gegen $Q$ fremden Zahlen in $\Omega$.}

2. $O'$ \emph{enthält die gegen $Q$ fremden ganzen und gebrochenen Zahlen der Ordnung $[Q]$.}

3. $O_0$ \emph{enthält die Zahlklassen in $O'$, die nach dem Modul $Q$ mit der Einheit kongruent sind.}

Die Gruppen $O$, $O'$, $O_0$ sind unendliche Abelsche Gruppen.
Nimmt man aber ein volles Restsystem rationaler, zu $Q$ teilerfremder
Zahlen $r_1, r_2, \ldots, r_\mu$, so kann jede Zahl in $O'$ als Produkt
eines dieser $r_i$ mit einer Zahl in $O_0$ dargestellt werden, und man
kann daher nach der in Bd.~II, \Go{\Here-s-2-2}{\S\,2} gebrauchten Ausdrucksweise
setzen:
\Weq{}{3}{O' = r_1 O_0 + r_2 O_0 + \cdots + r_\mu O_0,}
und $\mu$ ist der \emph{Index} des Teilers $O_0$ von $O$\Sic{3x655}:
\Weq{}{4}{\mu = (O', O_0),}
also eine endliche Zahl, nämlich:
\Weq{}{5}{\mu = \varphi(Q) = Q\, \prod\left(1 - \frac{1}{q}\right),}
worin $\varphi(Q)$ das in der Zahlentheorie gebräuchliche Zeichen für
die Anzahl der Zahlklassen nach dem Modul $Q$ mit zu $Q$ teilerfremden
\NFolio{3}{360}Zahlen bedeutet und $q$ in dem Produkt $\prod$ die voneinander
verschieden in $Q$ aufgehenden Primzahlen durchläuft.

Bezeichnen wir mit
\[\varrho_1, \varrho_2, \ldots, \varrho_\nu\]
ein volles Repräsentantensystem der zu $Q$ teilerfremden Zahlen
in $\Omega$, nach dem Modul $Q$ genommen, so ist in gleicher Weise
\Weq{}{6}{O = \varrho_1 O_0 + \varrho_2 O_0 \cdots + \varrho_\nu O_0\Sic{3x657}}
und
\Weq{}{7}{\nu = \psi(Q) = (O, O_0)}
ist der Index des Teilers $O_0$ in bezug auf $O$.

Die Zahl $\psi(Q)$ haben wir in \S\,168, (3) des II. Bandes allgemein
bestimmt, auch für den Fall, daß an Stelle von $Q$ ein
Ideal tritt. Da nun hier $N(Q) = Q^2$ ist, so haben wir:
\Weq{e-3-98-8}{8}{\psi(Q) = Q^2\, \prod\left(1 - \frac{1}{N(\mathfrak{q})}\right),}
wenn $\mathfrak{q}$ die voneinander verschiedenen idealen Primteiler von $Q$
durchläuft.

Nun ist (\Go{\Here-s-3-92}{\S\,92})
\[\begin{aligned}
&\text{1. } N(\mathfrak{q}) = q, \quad \text{wenn } (\Delta,q) = 0,\\
&\text{2. } N(\mathfrak{q}) = q, \quad \text{wenn } (\Delta,q) = +1,\\
&\text{3. } N(\mathfrak{q}) = q^2, \quad \text{wenn } (\Delta,q) = -1.
\end{aligned}\]

Wir wollen diese dreierlei Primzahlen mit $q_1$, $q_2$, $q_3$ bezeichnen
und bemerken, daß jede Primzahl $q_2$ die Norm von
zwei verschiedenen Primidealen $q$\Sic{3x656} ist. Demnach ergibt sich aus \Go{\Here-e-3-98-8}{(8)}
\Weq{}{9}{\psi(Q) = Q^2\, \prod\left(1 - \frac{1}{q_1}\right) \prod\left(1 - \frac{1}{q_2}\right)^2 \prod\left(1 - \frac{1}{q_3^2}\right).}

Nun ist der Index von $O'$ in bezug auf $O$ nach Bd.~II, \Go{\Here-s-2-2}{\S\,2} (4):
\[j = \frac{\nu}{\mu} = (O, O') = \frac{(O, O_0)}{(O', O_0)} = \frac{\psi(Q)}{\varphi(Q)}\]
und
\[\varphi(Q) = Q\, \prod\left(1 - \frac{1}{q_1}\right) \prod\left(1 - \frac{1}{q_2}\right) \prod\left(1 - \frac{1}{q_3}\right);\]
folglich ergibt sich:
\[(O, O') = Q\, \prod\left(1 - \frac{1}{q_2}\right) \prod\left(1 + \frac{1}{q_3}\right),\]
wofür dann auch gesetzt werden kann (nach 1., 2., 3.):
\Weq{e-3-98-10}{10}{j = (O, O') = Q\, \prod\left(1 - \frac{(\Delta,q)}{q}\right).}

\NFolio{3}{361}Darin bezieht sich das Produkt $\prod$ auf alle in $Q$ aufgehenden Primzahlen $q$.

Wir können also ein Repräsentantensystem
\[\sigma_1,\ \sigma_2,\ \dots,\ \sigma_j\]
in $O$ so auswählen, daß
\Weq{}{11}{O = \sigma_1 O' + \sigma_2 O' + \cdots \sigma_j O'\Sic{3x658}}
wird.

\WSec{3}{99}{Äquivalenz in den Ordnungen.}{Äquivalenz in den Ordnungen.}
10. \emph{Definition. Wir wollen jetzt zwei Ideale $\mathfrak{a}$, $\mathfrak{a}'$ äquivalent nach der Ordnung $[Q]$ nennen, wenn}
\Weq{}{1}{\mathfrak{a}' = \eta' \mathfrak{a}}
\emph{ist, und $\eta'$ eine Zahl in $O'$ bedeutet. $\mathfrak{a}$ und $\mathfrak{a}'$ werden dabei immer zu $Q$ teilerfremd vorausgesetzt.}

Nimmt man eine durch $\mathfrak{a}$ teilbare Zahl $\mu = \mathfrak{a}\mathfrak{m}$ in $[Q]$ so an, daß $\mathfrak{m}$ ein primäres Ideal wird, und setzt $\mu' = \eta'\mu$, so wird:
\Weq{e-3-99-2}{2}{\begin{aligned}\mu&=\mathfrak{m}\mathfrak{a},\\ \mu'&=\mathfrak{m}\mathfrak{a}',\end{aligned}}
und wir können die Äquivalenz von $\mathfrak{a}$ und $\mathfrak{a}'$ nach $[Q]$ auch dadurch erklären, \emph{daß $\mathfrak{a}$ und $\mathfrak{a}'$ durch Multiplikation mit einem und demselben Ideal $\mathfrak{m}$ in Zahlen der Ordnung $[Q]$ verwandelt werden}.

Durch das Ideal $\mathfrak{m}$ ist nach \Go{\Here-s-3-97}{\S\,97} eine Schar paralleler quadratischer Formen $(a,b,c)$ bestimmt\footnote{Unter einer Schar paralleler Formen versteht man das System \[(a,\ b+2la,\ c+lb+l^2a),\] wenn $l$ alle ganzen rationalen Zahlen durchläuft.}, in der $a$ und $b$ aus
\Weq{}{3}{a = N(\mathfrak{m}),\quad \frac{b+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}}}
bestimmt wird\Sic{3x659}.
Und diese Formenschar ändert sich also nach \Go{\Here-e-3-99-2}{(2)} nicht, wenn $\mathfrak{a}$ durch ein äquivalentes Ideal $\mathfrak{a}'$ ersetzt wird.

Nimmt man aber in \Go{\Here-e-3-99-2}{(2)} an Stelle des Ideals $\mathfrak{m}$ ein anderes Ideal $\mathfrak{m}_1$ und setzt
\Weq{}{4}{\mu_1 = \mathfrak{m}_1\mathfrak{a},}
so ist
\[\frac{\mu}{\mu_1} = \frac{\mathfrak{m}}{\mathfrak{m}_1} = \eta\]
eine Zahl in $[O']$\Sic{3x660}, also $\mathfrak{m}_1$ äquivalent mit $\mathfrak{m}$.

\NFolio{3}{362}Setzt man also
\Weq{e-3-99-5}{5}{a_1 = N(\mathfrak{m}_1) = \mathfrak{m}_1\mathfrak{m}_1',\quad \frac{b_1+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}_1},}
so erhält man eine andere quadratische Form $(a_1,b_1,c_1)$, von der wir nachweisen können, daß sie mit $(a,b,c)$ äquivalent ist.

Wir setzen zur Abkürzung:
\[\omega = \frac{b+\sqrt{D}}{2a},\quad \omega_1 = \frac{b_1+\sqrt{D}}{2a_1}\]
und bemerken, daß
\[\eta a_1 = \eta \mathfrak{m}_1\mathfrak{m}_1' = \mathfrak{m}\mathfrak{m}_1',\]
\[\Tight \eta \omega_1 a_1 = \frac{\mathfrak{m}}{\mathfrak{m}_1}\,\frac{b_1+\sqrt{D}}{2}\]
durch $\mathfrak{m}$ teilbare Zahlen in $[Q]$ sind [nach \Go{\Here-e-3-99-5}{(5)}]. Demnach lassen sich nach \Go{\Here-s-3-97}{\S\,97}, 7. die ganzen rationalen Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ so bestimmen, daß:
\Weq{}{6}{\begin{aligned}\eta a_1&=a(\alpha-\gamma\omega),\\ \eta a_1\omega_1&=a(-\beta+\delta\omega),\end{aligned}}
und man beweist ganz wie in \Go{\Here-s-3-95}{\S\,95}, daß
\[\alpha\delta - \beta\gamma = 1\]
sein muß, daß also die beiden Formen
\[(a,b,c),\quad (a_1,b_1,c_1)\]
äquivalent sind. Wir haben also:

11. \emph{Satz. Jede durch ein Ideal $\mathfrak{a}$ repräsentierte Idealklasse nach $[Q]$ entspricht einer durch die Form $(a,b,c)$ repräsentierten Formklasse $A$ und umgekehrt.}

Um die Formklasse $A$ zu erhalten, nehme man ein primäres Ideal $\mathfrak{m}$ der zu $A$ reziproken Klasse $A^{-1}$ und setze $a = N(\mathfrak{m})$,
$\frac{b+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}}$. Und ist umgekehrt die Form $(a,b,c)$ gegeben, so ist der größte gemeinschaftliche Teiler $\mathfrak{m}$ von
\[a,\quad \frac{b+\sqrt{D}}{2}\]
ein Ideal der Klasse $A^{-1}$.

\WSec{3}{100}{Idealklassen nach den Ordnungen.}{Idealklassen nach den Ordnungen.}
Der Begriff der Äquivalenz der Ideale und die Sätze über Klassenzahlen lassen sich am übersichtlichsten darstellen, wenn
\NFolio{3}{363}man die Ideale nach Bd.~II, \Go{\Here-s-2-151}{\S\,169} durch die in Bd.~II, \Go{\Here-s-2-136}{\S\,153}\,ff. besprochenen \emph{Funktionale} repräsentiert, weil man dabei die gewöhnlichen Regeln der Multiplikation und Division benutzen kann\footnote{Vgl. auch des Verfassers Abhandlung „Über Zahlengruppen in algebraischen Körpern“, erste Mitteilung, Mathematische Annalen 48, 438.}.

\emph{Wir beschränken uns hier ein für allemal in dem Körper $\Omega$ auf Zahlen und Ideale, die zu einer beliebig anzunehmenden ganzen rationalen Zahl $Q$} (dem Führer einer Ordnung) \emph{teilerfremd sind.}

Nach dieser Voraussetzung bilden die ganzen und gebrochenen Zahlen des Körpers $\Omega$ die vorher mit $O$ bezeichnete Gruppe. Wir erweitern diese Gruppe durch Hinzufügung der \emph{Funktionale} und bezeichnen die so erweiterte \emph{Gruppe} mit $\overline{O}$. Jedem Element von $\overline{O}$ entspricht dann ein ganzes oder gebrochenes Ideal, und solchen Elementen, deren Quotient eine funktionale Einheit ist, entspricht \emph{dasselbe} Ideal.

Ist $\eta$ eine Zahl in $O$ und $\varepsilon$ irgend eine funktionale Einheit, so entspricht dem Produkt $\varepsilon\eta$ ein \emph{Hauptideal}. Demnach bezeichnen wir
\begin{quote}
\emph{mit $\overline{E}$ die Gruppe der funktionalen Einheiten,\\
\dito\ $E$\ \dito\ \dito\ \dito\ numerischen Einheiten},
\end{quote}
und durch
\Example{65}\[\overline{E}O\ \text{\emph{die Hauptklasse der Funktionale}.}\]
Nehmen wir ein Repräsentantensystem
\Weq{}{1}{\varphi_1,\ \varphi_2,\ \dots,\ \varphi_h}
nicht äquivalenter ganzer Funktionale in $\Omega$, so wird jedes ganze oder gebrochene Funktional $\Phi$ in der Weise darstellbar sein:
\[\Phi = \varphi_i \overline{\omega},\]
wo $\overline{\omega}$ ein Funktional aus $\overline{E}O$ ist, und die Idealklassen in $\Omega$ sind die Nebengruppen von $\overline{E}O$ in $\overline{O}$. Demnach ist die Klassenzahl $h$ der Index des Teilers $\overline{E}O$ von $\overline{O}$:
\Weq{e-3-100-2}{2}{h = (\overline{O},\ EO).\Sic{3x661}}

Hierbei hat man sich bei der schärferen Klasseneinteilung bei $O$ auf die Zahlen mit positiver Norm zu beschränken.

Betrachten wir nun die Klasseneinteilung der Ideale nach der Ordnung $[Q]$, so haben wir als \emph{Hauptklasse} die Funktionalgruppe $\overline{E}O'$ zu betrachten und die Klassenzahl ist
\[\EqTo{e-3-100-3}h' = (\overline{O},\ \overline{E}O').\]

\NFolio{3}{364}Um hieraus die Beziehung zwischen $h$ und $h'$ herzuleiten, machen wir von den allgemeinen Gruppensätzen Bd.~II, \Go{\Here-s-2-2}{\S\,2} Gebrauch, die wir folgendermaßen formulieren und ergänzen:

12. \emph{Satz. Ist $A$ eine Gruppe und $B$ ein Teiler von $A$ von endlichem Index $(A,B)$, ferner $C$ ein Teiler von $B$ von endlichem Index $(B,C)$, so ist} Bd.~II, \Go{\Here-s-2-2}{\S\,2}, (4):
\Weq{e-3-100-4}{4}{(A,C) = (A,B)(B,C).}

Ist $A$ wieder eine Gruppe mit dem Teiler $B$ vom Index $\mu$, so setzen wir
\Weq{e-3-100-5}{5}{A = a_1 B + a_2 B + \cdots + a_\mu B,}
worin $a_1, a_2, \dots, a_\mu$ ein volles Repräsentantensystem von $A$ nach $B$ ist.

Es sei nun $C$ eine Gruppe von Elementen, die mit den Elementen von $A$ zusammensetzbar sind (z.\,B. in unserem Falle einfach durch Multiplikation), so ergibt sich aus \Go{\Here-e-3-100-5}{(5)}:
\Weq{}{6}{AC = a_1 BC + a_2 BC + \cdots + a_u BC.\Sic{3x662}}

Nun kann in den beiden Nebengruppen $a_1BC$, $a_2BC$ nur dann ein und dasselbe Element vorkommen, wenn $a_1a_2^{-1}$ in $BC$, aber nicht in $B$ enthalten ist.

Daraus formulieren wir den Satz:

13. \emph{Satz. Ist $A$ eine Gruppe, $B$ ein Teiler von $A$ vom endlichen Index $(A,B)$, ferner $C$ eine mit $A$ zusammensetzbare Gruppe von der Art, daß $A$ und $BC$ außer den $B$ keine gemeinschaftlichen Elemente enthalten, so ist}
\Weq{e-3-100-7}{7}{(AC,\ BC) = (A,B).}

Die Voraussetzung dieses Satzes läßt sich auch so aussprechen:

\emph{$B$ ist der Durchschnitt von $A$ und $BC$,}

\noindent und sie ist z.\,B. erfüllt, wenn $C$ in $B$ enthalten, also $B = BC$ ist, und auch dann, wenn $C$ mit $A$ kein Element gemein hat.

14. \emph{Satz. Ist $A$ eine aus den beiden Gruppen $A'$ und $B$ zusammengesetzte Gruppe}
\Weq{e-3-100-8}{8}{A = A'B}
\emph{und $B'$ der Durchschnitt von $A'$ und $B$, so ist}
\Weq{e-3-100-9}{9}{(A,B) = (A',B'),}
\emph{vorausgesetzt, daß diese Indices endlich sind.}

Denn nach \Go{\Here-e-3-100-8}{(8)} ist in jeder Nebengruppe $aB$ zu $B$ in $A$ ein Element $a'$ aus $A'$ enthalten, und man kann also diese Nebengruppen
\NFolio{3}{365}auch durch $a'B$ darstellen, wo $a'$ in $A'$ enthalten ist. Sind dann $a_1'B, a_2'B$ \emph{verschiedene} Nebengruppen zu $B$ in $A$, so sind $a_1'B', a_2'B'$ \emph{verschiedene} Nebengruppen zu $B'$ in $A'$ und umgekehrt; denn $a_1'a_2'^{-1}$ ist dann und nur dann in $B'$ enthalten, wenn es zugleich in $B$ enthalten ist, und daraus folgt die Formel \Go{\Here-e-3-100-9}{(9)}.

Diese Sätze wenden wir nun auf die Ausdrücke \Go{\Here-e-3-100-2}{(2)} und \Go{\Here-e-3-100-3}{(3)} für $h$ und $h'$ an. Nach \Go{\Here-e-3-100-4}{(4)} ist
\Weq{}{10}{(\overline{O}, \overline{E}O') = (\overline{O}, \overline{E}O)(\overline{E}O, \overline{E}O'),}
also
\Weq{e-3-100-11}{11}{h' = h(\overline{E}O, \overline{E}O').}

Wir bezeichnen jetzt, wie schon oben, mit $E$ die Gruppe der numerischen Einheiten in $O$. Dann ist $\overline{E}E = \overline{E}$, da die numerischen Einheiten unter den funktionalen enthalten sind, und jede \emph{Zahl}, die in $\overline{E}O'$ enthalten ist, ist in $EO'$ enthalten. Folglich ist $EO'$ der Durchschnitt von $O$ und $\overline{E}O'$. Wenden wir also \Go{\Here-e-3-100-7}{(7)} an, indem wir $O, EO', \overline{E}$ an Stelle von $A, B, C$ setzen, so ist $B$ der Durchschnitt von $A$ und $BC$ und wir erhalten:
\Weq{e-3-100-12}{12}{(\overline{E}O, \overline{E}O') = (\overline{E}O, \overline{E}EO') = (O, EO').}

Es ist ferner nach \Go{\Here-e-3-100-4}{(4)}:
\Weq{e-3-100-13}{13}{(O, EO')(EO', O') = (O, O'),}
und wenn wir mit $E'$ die Gruppe der numerischen Einheit in\Sic{3x663} $O'$, also den Durchschnitt von $E$ mit $O'$ bezeichnen, so daß $E'O' = O'$ ist:
\[(EO', O') = (EO', E'O') = (E, E')\]
(nach 2)\Sic{3x664}, denn $E'$ ist der Durchschnitt von $E'O'$ und $E$.

Also haben wir nach \Go{\Here-e-3-100-13}{(13)}
\[(O, EO')(E, E') = (O, O')\]
und nach \Go{\Here-e-3-100-12}{(12)}
\[(\overline{E}O, \overline{E}O')(EE') = (O, O'),\]
also schließlich nach \Go{\Here-e-3-100-11}{(11)}:
\Weq{e-3-100-14}{14}{(E, E')h' = (O, O')h.}

15. \emph{Satz. Die Formel \Go{\Here-e-3-100-14}{(14)} gilt unverändert, wenn $O'$ nicht gerade die Ordnungsgruppe, sondern irgend eine in $O$ enthaltene Zahlgruppe von endlichem Index $(O, O')$ bedeutet, wenn wir zwei Ideale $\mathfrak{a}, \mathfrak{a}'$ nach $O'$ äquivalent nennen, falls ihr Quotient $\mathfrak{a}'/\mathfrak{a} = \eta'$ eine Zahl in $O'$ ist.}
\NFolio{3}{366}\emph{Ist $E'$ die Gruppe der in $O'$ enthaltenen Einheiten, und hat $(E, E')$ einen endlichen Wert, so ist die Klassenzahl $h'$ endlich und durch die Formel \Go{\Here-e-3-100-12}{(12)} bestimmt\Sic{3x665}.}

Ist z.\,B. $O$ die Gruppe aller Zahlen in $\Omega$ (außer 0), $O'$ die Gruppe der Zahlen mit positiver Norm, so ist, falls es überhaupt Zahlen mit negativer Norm gibt, $(O, O') = 2$. Gibt es dann Einheiten mit negativer Norm, so ist auch $(E, E') = 2$. Haben aber alle Einheiten positive Norm, so ist $(E, E') = 1$, und wir erhalten im ersten Falle $h' = h$, im zweiten Falle $2h' = h$\Sic{3x666}.

Die Äquivalenz nach $O$ ist dann die \emph{allgemeine Äquivalenz}, die nach $O'$ die \emph{verschärfte}.

Kehren wir zu den Ordnungen $[Q]$ zurück und verstehen unter $O$ die zu $Q$ teilerfremden Zahlen (wenn nötig nur die mit positiver Norm), so haben wir $(O, O')$ \Go{\Here-s-3-99}{im vorigen Paragraphen} bestimmt.

Ist die Diskriminante $D$ und ihr Stamm $\Delta$ negativ, so gibt es im allgemeinen sowohl in $E$ als in $E'$ nur die zwei Einheiten $\pm 1$. In den beiden Ausnahmefällen $\Delta = -3, -4$ enthält $E$ sechs und vier Einheiten, $E'$ aber, wenn $Q > 1$ ist, nur zwei, und es ist also $(E, E') = 1$ im allgemeinen, $(E, E') = 3$ im Falle $\Delta = -3$, $(E, E') = 2$ im Falle $\Delta = -4$. Also haben wir in diesen Fällen nach \Go{\Here-e-3-98-10}{\S\,98, (10)}:
\Weq{e-3-100-15}{15}{\lambda h' = Q\prod\left(1 - \frac{(\Delta, q)}{q}\right)h,}
worin:
\Weq{}{16}{\begin{aligned}
\lambda &= 2, & &\text{für } \Delta = -4 \\
\lambda &= 3, & &\text{\dito} \ \Delta = -3 \\
\lambda &= 1, & &\text{\dito} \ \Delta < -4
\end{aligned}}

Dies ist die Beziehung, die zuerst von Gauss abgeleitet und später von Dirichlet auf anderem Wege bestätigt ist.

Ist z.\,B. $\Delta \equiv 1 \pmod{4}$, $Q = 2$, so ist nach Gaussscher Bezeichnung $h$ die Klassenzahl für die Formen zweiter, $h'$ die der Formen erster Art. Es ist
\[\begin{aligned}
Q\left(1 - \frac{(\Delta, q)}{2}\right) &= 1, & \Delta &\equiv 1 \pmod{8}, \\
&= 3, & \Delta &\equiv 5 \pmod{8}.
\end{aligned}\]
Also
\[\begin{aligned}
h' &= h, & \Delta &\equiv 1 \\
&= 3h, & \Delta &\equiv 5
\end{aligned} \pmod{8},\]
und nur in dem Ausnahmefalle $\Delta = -3$ kommt $h' = h$.

\NFolio{3}{367}Ist $D$ positiv, so ist noch $(E, E')$ zu bestimmen.

Es sei
\[\varepsilon = \frac{t + u\sqrt{D}}{2}
\Sic{3x668}\]
die fundamentale Einheit in $O$ und $\lambda$ der kleinste positive Exponent, für den
\[\varepsilon^{\lambda} = \frac{t + u\sqrt{D}}{2}\]
in $O'$ enthalten ist. Dann besteht $E$ aus den Potenzen $\pm \varepsilon^{\nu}$, und $E'$ aus den Potenzen $\pm \varepsilon^{\lambda\nu}$, und es ist
\[(E, E') = \lambda,\]
und die Formel \Go{\Here-e-3-100-15}{(15)} gibt die Klassenzahl $h'$. Eine weitere Bestimmung läßt sich im allgemeinen für $\lambda$ nicht geben.

Ist wieder $\Delta \equiv 1 \pmod{4}$ und $Q = 2$, so ist $\lambda = 1$ oder $= 3$; nämlich $= 1$, wenn in (17) $u$ gerade ist, und $= 3$, wenn $u$ ungerade ist. Letzteres kann nur vorkommen, wenn $\Delta \equiv 5 \pmod{8}$ ist, und folglich ist für $\Delta \equiv 1 \pmod{8}$ immer $\lambda = 1$, während für $\Delta \equiv 1 \pmod{8}$\Sic{3x667}
$\lambda$ sowohl $= 1$ als $= 3$ sein kann.

\UnitStart{c-3-14}{3}{Abschnitt 14. Komposition der Formen und Ideale.}{Band III, Abschnitt 14}
\NextFolio{3}{368}\ChapterHead{Vierzehnter Abschnitt.}{Komposition der Formen und Ideale.}
\WSec{3}{101}{Komposition in den Ordnungen.}{Komposition in den Ordnungen.}
Es sei $\Delta$ die Körperdiskriminante und $D = Q^2\Delta$ die Diskriminante der Ordnung $[Q]$.

Ist $T = (a, b, c)$ eine primitive quadratische Form der Diskriminanten\Sic{3x669} $D$
mit positivem, zu $Q$ teilerfremdem $a$, so können wir daraus eine Basisform $\lambda$ in $O$ eines zu $Q$ teilerfremden Ideals $\mathfrak{a}$ in folgender Weise bestimmen:

Wir setzen
\Weq{e-3-101-1}{1}{\lambda = a t_1 + \frac{b + \sqrt{D}}{2} t_2,}
\Weq{e-3-101-2}{2}{\Tight N(\lambda) = a(a t_1^2 + b t_1 t_2 + c t_2^2).}

Bezeichnen wir das durch das Funktional $\lambda$ bestimmte Ideal, d.\,h. den größten gemeinschaftlichen Teiler von
\Weq{}{3}{a, \frac{b + \sqrt{D}}{2}}
mit $\mathfrak{a}$, so folgt aus \Go{\Here-e-3-101-2}{(2)}
\Weq{}{4}{N(\mathfrak{a}) = a.}

Hierin ist $a$ die kleinste durch $\mathfrak{a}$ teilbare natürliche Zahl. Denn ist diese kleinste Zahl $a_1$, so muß $a_1$ ein Teiler von $a$ sein, also etwa $a = a_1 a_2$. Hierin können $a_1, a_2, b$ keinen gemeinsamen Teiler haben, denn sie können erstens nicht alle drei gerade sein, weil sonst $a = 4a'$, $b = 2b'$, $c = c'$,
\[D = 4(b'^2 - 4a'c)\]
wäre, und 4 müßte in $Q$ aufgehen\Sic{3x670}, entgegen der Annahme, daß $a$ zu $Q$ teilerfremd sei; und ebenso würde ein ungerader gemeinschaftlicher Primteiler von $a_1, b, a_2$ in $Q$ aufgehen.

\NFolio{3}{369}Setzen wir also
\[\lambda_1 = a_1 t_1 + \frac{b+\sqrt D}{2}\,t_2,\]
so wird
\[N(\lambda_1) = a_1 (a_1 t_1^2 + b\,t_1 t_2 + a_2 c\,t_2^2),\]
und $(a_1,\ b,\ a_2 c)$ ist gleichfalls primitiv. Da nun $\lambda_1$ durch $\mathfrak{a}$ teilbar ist, so muß $a_1$ durch $N(\mathfrak{a})$, d.\,h. durch $a$ teilbar und mithin $=a$ sein. Also ist $\mathfrak{a}$ primär.

Wenn wir in \Go{\Here-e-3-101-1}{(1)} die $\sqrt D$ ein für allemal fest bestimmen, z.\,B. positiv reell oder positiv imaginär, so ist die lineare Form $\lambda$ durch die quadratische Form $T$ \emph{eindeutig bestimmt}. Die Form des konjugierten Ideals würde nicht durch Änderung des Vorzeichens von $\sqrt D$, sondern von $b$ erhalten.

Es seien $\mathfrak{a}$ und $\mathfrak{b}$ irgend zwei zum Führer $Q$ der Ordnung $[Q]$, die wir jetzt mit $O$ bezeichnen wollen, teilerfremde Ideale, und
\Weq{}{5}{\begin{aligned}
\mu &= \alpha_1 u_1 + \alpha_2 u_2,\\
\nu &= \beta_1 v_1 + \beta_2 v_2
\end{aligned}}
seien Basisformen von $\mathfrak{a}$ und $\mathfrak{b}$ in $O$. Aus $\mathfrak{a}$ und $\mathfrak{b}$ bilden wir das Produkt
\[\mathfrak{a}\,\mathfrak{b} = \mathfrak{c}\]
mit der Basisform in $O$:
\Weq{}{6}{\lambda = \gamma_1 t_1 + \gamma_2 t_2.}

Die zu $\mu$, $\nu$, $\lambda$ gehörigen quadratischen Formen mögen in $U$, $V$, $T$ bezeichnet sein.

1. \emph{Wir nennen $\lambda$ aus $\mu$ und $\nu$, $T$ aus $U$ und $V$ zusammengesetzt oder komponiert.}

Wir setzen:
\Weq{}{7}{\begin{aligned}
T &= (a,\ b,\ c),\\
U &= (a_1,\ b_1,\ c_1),\\
V &= (a_2,\ b_2,\ c_2),
\end{aligned}}
und unsere Aufgabe ist gelöst, wenn $T$ aus $U$ und $V$ abgeleitet werden kann.

Ist
\[\begin{array}{lcl}
\mathfrak{a} & \text{äquivalent mit} & \mathfrak{a}', \\
\mathfrak{b} & \text{\dito}\quad\text{\dito} & \mathfrak{b}',
\end{array}\]
so ist auch
\[\mathfrak{a}\,\mathfrak{b} \quad \text{\dito}\quad\text{\dito} \quad \mathfrak{a}'\mathfrak{b}',\]
also
\[\mathfrak{c} \quad \text{\dito}\quad\text{\dito} \quad \mathfrak{c}',\]
und wenn also $U$, $V$ durch äquivalente Formen $U'$, $V'$ ersetzt werden, so tritt auch an Stelle von $T$ eine äquivalente Form $T'$.

\NFolio{3}{370}Bezeichnen wir die Klassen in $O$, zu denen $\lambda$, $\mu$, $\nu$ gehören\Sic{3x671}, mit $A$, $B$, $C$ und bezeichnen ebenso die Klassen der quadratischen Formen $U$, $V$, $T$, so heißt auch $C$ aus $A$ und $B$ \emph{komponiert}, und man setzt symbolisch
\Weq{}{8}{C = AB.}

Diese \Example{85}\emph{Komposition der Klassen} ist eindeutig bestimmt, wenn irgend drei Repräsentanten $U$, $V$, $T$ derselben gegeben sind, und es genügt also, wenn wir $U$, $V$ in ihren Klassen irgendwie passend wählen.

In jeder Idealklasse gibt es Ideale, die zu einem beliebigen Ideal relativ prim sind. Wir nehmen also zunächst $\mathfrak{a}$ in $A$ primär, sonst beliebig, dann $\mathfrak{b}$ gleichfalls primär und relativ prim, nicht nur zu $\mathfrak{a}$, sondern zu $a_1$. Dann sind $a_1$ und $a_2$ relativ prim (denn der größte gemeinschaftliche Teiler $d$ von $a_1$ und $a_2$ wäre relativ prim zu $\mathfrak{b}$, und folglich wäre $a_2 : d$ durch $\mathfrak{b}$ teilbar). Daraus folgt aber $d=1$, weil $a_2$ die kleinste durch $\mathfrak{b}$ teilbare natürliche Zahl sein sollte.

Hat man $a_1$, $a_2$ so bestimmt, so kann man $b$ den beiden Kongruenzen
\[\begin{aligned}
b &\equiv b_1 \pmod{2 a_1}, \\
&\equiv b_2 \pmod{2 a_2}
\end{aligned}\]
gemäß bestimmen, und dann ist
\[b^2 - D = 4\,a_1 a_2 c\]
durch $4 a_1 a_2$ teilbar. Wir setzen also
\Weq{}{9}{\begin{aligned}
U &= (a_1,\ b,\ a_2 c), \\
V &= (a_2,\ b,\ a_1 c).
\end{aligned}}

Es ist $a_1 a_2$ die kleinste durch $\mathfrak{a}\mathfrak{b}$ teilbare ganze rationale Zahl, und $\mathfrak{a}\mathfrak{b}$ ist der größte gemeinschaftliche Teiler von
\[a_1 a_2, \quad \frac{b-\sqrt D}{2};\]
folglich ist
\Weq{}{10}{T = (a_1 a_2,\ b,\ c)}
die aus $U$ und $V$ komponierte Form, und die den quadratischen Formen $T$, $U$, $V$ entsprechenden Linearformen $\lambda$, $\mu$, $\nu$ sind:
\[\begin{aligned}
\lambda &= a_1 a_2\,t_1 + \frac{b-\sqrt D}{2}\,t_2, \\
\mu &= a_1\,u_1 + \frac{b-\sqrt D}{2}\,u_2, \\
\nu &= a_2\,v_1 + \frac{b-\sqrt D}{2}\,v_2.
\end{aligned}\]

\NFolio{3}{371}Daraus folgt, mit Rücksicht auf
\[\left(\frac{b-\sqrt D}{2}\right)^2 = a_1 a_2 c + b\,\frac{b-\sqrt D}{2}:
\Sic{3x672}\]
\Weq{e-3-101-11}{11}{\Tight \mu\nu = a_1 a_2 (u_1 v_1 - c\,u_2 v_2) + \frac{b-\sqrt D}{2}\,(a_1 u_1 v_2 + a_2 u_2 v_1 + b\,u_2 v_2).}

Macht man also die bilineare Substitution:
\Weq{e-3-101-12}{12}{\begin{aligned}
t_1 &= u_1 v_1 - c\,u_2 v_2, \\
t_2 &= a_1 u_1 v_2 + a_2 u_2 v_1 + b\,u_2 v_2,
\end{aligned}}
so ergibt sich
\Weq{}{13}{\lambda = \mu\nu,}
und folglich
\Weq{e-3-101-14}{14}{T = UV.}

In der Forderung, daß $a_1$ und $a_2$ relativ prim sein sollen, liegt bisweilen eine gewisse Unbequemlichkeit, z.\,B. wenn es sich um die Komposition einer Form mit sich selbst handelt.

Lassen wir also die Voraussetzung fallen, daß $\mathfrak{a}$ zu $\mathfrak{b}$ und $a_1$ zu $a_2$ relativ prim seien, halten dagegen an der Annahme fest, daß
\Weq{e-3-101-15}{15}{b^2 - D = 4\,a_1 a_2 c}
durch $4 a_1 a_2$ teilbar sei, so gilt die Relation \Go{\Here-e-3-101-11}{(11)} noch, und es folgt, daß $\mathfrak{a}\mathfrak{b}$ der größte gemeinschaftliche Teiler von
\[a_1 a_2, \quad a_1\,\frac{b-\sqrt D}{2}, \quad a_2\,\frac{b-\sqrt D}{2}, \quad b\,\frac{b-\sqrt D}{2}\]
ist (Bd.~II, \Go{\Here-s-2-143}{\S\,160}, 2).
Haben nun $a_1$, $a_2$, $b$ keinen gemeinschaftlichen Teiler, so kann man der Gleichung $k_1 a_1 + k_2 a_2 + kb = 1$ durch ganze rationale $k$ genügen, und demnach ist $\mathfrak{a}\mathfrak{b}$ auch der größte gemeinschaftliche Teiler von
\Weq{}{16}{a_1 a_2, \quad \frac{b-\sqrt D}{2}.}

2. \emph{Es ist zu beweisen, daß $a_1 a_2$ die kleinste durch $\mathfrak{a}\mathfrak{b}$ teilbare natürliche Zahl ist.}

Setzen wir nämlich diese kleinste Zahl $=a$, so ist $a_1 a_2$ durch $a$ teilbar, etwa
\[a_1 a_2 = a\,a'.\]

\NFolio{3}{372}Bilden wir die beiden Formen
\[\begin{aligned}
\lambda &= a_1 a_2\,t_1 + \frac{b-\sqrt D}{2}\,t_2, \\
\lambda' &= a\,t_1 + \frac{b-\sqrt D}{2}\,t_2,
\end{aligned}\]
so folgt:
\[\begin{aligned}
N(\lambda) &= a_1 a_2 (a_1 a_2\,t_1^2 + b\,t_1 t_2 + c\,t_2^2), \\
N(\lambda') &= a (a\,t_1^2 + b\,t_1 t_2 + a'c\,t_2^2).
\end{aligned}\]

Die beiden Formen $(a_1 a_2,\ b,\ c)$, $(a,\ b,\ a'c)$ sind primitiv (weil ein gemeinsamer Primteiler von $a_1 a_2$, $b$, $c$ wegen \Go{\Here-e-3-101-15}{(15)} in $Q$ aufgehen müßte), und es folgt für die absolute Norm:
\[\begin{aligned}
N_a(\lambda) &= a_1 a_2 = N(\mathfrak{a}\mathfrak{b}), \\
N_a(\lambda') &= a;
\end{aligned}\]
da aber $\lambda'$ durch $\mathfrak{a}\mathfrak{b}$ teilbar ist, so muß $a$ durch $a_1 a_2$ teilbar und mithin $a'=1$ sein.

Hieraus ergibt sich:

3. \emph{Sind $a_1$, $a_2$, $b$ ohne gemeinsamen Teiler und}
\[D = b^2 - 4\,a_1 a_2 c,\]
\emph{so ist die Form}
\[T = (a_1 a_2,\ b,\ c)\]
\emph{aus den beiden Formen}
\[U = (a_1,\ b,\ c\,a_2), \quad V = (a_2,\ b,\ c\,a_1)\]
\emph{komponiert.}

Wendet man dies auf zwei entgegengesetzte Formen
\[U = (a,\ b,\ c), \quad V = (c,\ b,\ a)\]
an, so ergibt sich
\[T = (ac,\ b,\ 1),\]
und dies ist mit der Hauptform $\left(1,\ 0,\ \dfrac{-D}{4}\right)$ oder $\left(1,\ 1,\ \dfrac{1-D}{4}\right)$ äquivalent.

4. \emph{Zwei entgegengesetzte Klassen geben komponiert die Hauptklasse.}

Um eine Klasse $A$ wiederholt mit sich selbst zusammenzusetzen, wähle man $\mathfrak{a}$ in $A$ so, daß es relativ prim zu $D$ ist, und bezeichne mit $(a,\ b,\ c)$ die entsprechende Form. Dann ist $a$ relativ prim zu $b$. Denn wäre $d$ ein Teiler von $a$ und $b$, so wäre $d$ auch in $D$ enthalten, also relativ prim zu $\mathfrak{a}$. Es wäre also auch $a:d$ durch $a$ teilbar\Sic{3x673}, was, wenn $d>1$ ist, der Definition von $a$ widerspricht.

\NFolio{3}{373}Nun kann man aber $b$ so wählen, daß
\Weq{e-3-101-17}{17}{b^2 \equiv D \pmod{4a^n}}
ist, für ein beliebig großes $n$. Denn man kann $b$ um ein beliebiges Vielfaches von $2a$ verändern. Nehmen wir also \Go{\Here-e-3-101-17}{(17)} als erfüllt an für einen Exponenten $n$, und setzen demgemäß
\Weq{e-3-101-18}{18}{b^2 = D + 4a^n c,}
so folgt:
\[(b + 2ha^n)^2 - D \equiv 4a^n(c+hb) \pmod{4a^{n+1}},\]
und wenn man also $h$ aus der Kongruenz $c + hb \equiv 0 \pmod{a}$ bestimmt, so ergibt sich ein der Kongruenz \Go{\Here-e-3-101-17}{(17)} für $n+1$ genügendes $b$.

Da nun $b$ relativ prim zu $a$ ist, so folgt nach 2., daß, wenn $n \geqq m$ ist, $a^m$ die kleinste durch $\mathfrak{a}^m$ teilbare natürliche Zahl ist, und daraus ergibt sich folgende Kompositionsregel:

5. \emph{Genügt die Form $(a, b, a^n c) = U$\Sic{3x674} der Bedingung \Go{\Here-e-3-101-18}{(18)}, und ist $m \leqq n$, so ist}
\[U^m = (a^m, b, a^{n-m}c).\]

Hiermit sind die Klassen quadratischer Formen der Diskriminante $\Delta$ zu einer\Sic{3x675} \emph{Abelschen Gruppe} vereinigt, die mit der Gruppe der \emph{Idealklassen isomorph} ist, und es ist zugleich ein Weg angegeben, wie man durch passend gewählte Repräsentanten die Komposition in diesen Gruppen wirklich ausführen kann\footnote{Die \emph{Einheit} in der Gruppe der Klassen bildet die \emph{Hauptklasse}. Über die Komposition der quadratischen Formen ist zu erwähnen: Gauss, „Disquisitiones arithmeticae“, Art.~235 u.\,f. Dirichlet, De formarum binariarum secundi gradus compositione (1851), Werke Bd.~II, S.~105. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4. Aufl., \S\,145\,f. Dedekind, Crelles Journal, Bd.~129. H. Weber, Göttinger Nachrichten, 9. Februar 1907.}.

\WSec{3}{102}{Komposition der Ordnungen.}{Komposition der Ordnungen.}
Eine Ordnung $O = [Q]$ im Körper $\Omega$ ist durch den Führer $Q$ vollständig bestimmt. Es seien $O_1$, $O_2$ zwei Ordnungen mit den Führern $Q_1$, $Q_2$, und der größte gemeinschaftliche Teiler von $Q_1$ und $Q_2$ sei $Q$. Ist dann $M$ das kleinste gemeinschaftliche Multiplum von $Q_1$ und $Q_2$, so ist
\Weq{}{1}{Q_1 Q_2 = QM.}

\NFolio{3}{374}6. \emph{Die zum Führer $Q$ gehörige Ordnung $O$ heißt aus $O_1$ und $O_2$ zusammengesetzt oder komponiert.}

Wir setzen symbolisch
\Weq{}{2}{O = O_1 O_2.}

Die Diskriminanten dieser drei Ordnungen sind
\Weq{}{3}{D = Q^2 \Delta, \quad D_1 = Q_1^2 \Delta, \quad D_2 = Q_2^2 \Delta.}

Sind $Q_1$ und $Q_2$ relativ prim, so ist die aus beiden komponierte Ordnung die Hauptordnung $O_0$.

Um die Komposition der Ordnungen auszuführen, kann man ebenso verfahren, wie im vorigen Paragraphen. Wir setzen
\Weq{}{4}{Q_1 = Qm_1, \quad Q_2 = Qm_2,}
und dann sind $m_1$, $m_2$ relativ prim zueinander.

Es mögen dann $\mathfrak{a}$ und $\mathfrak{b}$ zwei Ideale bedeuten, die zu $Q_1 Q_2$ relativ prim sind.

Ist dann
\[\begin{aligned}
\mathfrak{a}&\ \text{äquivalent}\ \mathfrak{a}'&&\ \text{nach}\ O_1,\\
\mathfrak{b}&\ \text{\dito}\ \mathfrak{b}'&&\ \text{\dito}\ O_2,
\end{aligned}\]
so ist
\[\begin{aligned}
\frac{\mathfrak{a}}{\mathfrak{a}'}&=\eta_1\ \text{eine Zahl in}\ O_1,\\
\frac{\mathfrak{b}}{\mathfrak{b}'}&=\eta_2\ \text{\dito}\ \text{\dito}\ \text{\dito}\ O_2,
\end{aligned}\]
d.\,h. $\eta_1$ ist nach dem Modul $Q_1$, $\eta_2$ nach dem Modul $Q_2$ mit einer rationalen Zahl kongruent. Also sind beide, und folglich ihr Produkt, nach dem Modul $Q$ mit einer rationalen Zahl kongruent und gehören in die Ordnung $Q$\Sic{3x676}.
Demnach ist auch
\[\mathfrak{c} = \mathfrak{a}\mathfrak{b} \ \text{äquivalent mit} \ \mathfrak{c}' = \mathfrak{a}'\mathfrak{b}' \ \text{nach} \ O.\]

Es sei $a_1$ die kleinste durch $\mathfrak{a}$ teilbare natürliche Zahl und $\mathfrak{b}$ relativ prim zu $a_1$ (folglich auch zu $\mathfrak{a}$), und wenn $a_2$ die kleinste durch $b$ teilbare\Sic{3x677} natürliche Zahl ist, so sind auch $a_1$ und $a_2$ relativ prim.
Man kann dann immer, was auch $b_1$, $b_2$ sein mögen, den Kongruenzen
\[\begin{aligned}
b_1 &\equiv m_1 b \pmod{2a_1},\\
b_2 &\equiv m_2 b \pmod{2a_2}
\end{aligned}\]
genügen und demnach die Basisformen von $\mathfrak{a}$ und $\mathfrak{b}$ in der Gestalt annehmen:
\[\Folio{3}{375}\mu = a_1 u_1 + m_1 \frac{b - \sqrt{D}}{2} u_2,\]
\[\Tight \nu = a_2 v_1 + m_2 \frac{b - \sqrt{D}}{2} v_2,\]
und es ist
\[b^2 - D = 4a_1 a_2 c\]
durch $4a_1 a_2$ teilbar. Dann ist $a_1 a_2$ die kleinste durch $\mathfrak{a}\mathfrak{b}$ teilbare natürliche Zahl, und es ist
\[\lambda = a_1 a_2 t_1 + \frac{b - \sqrt{D}}{2} t_2\]
eine Basisform von $\mathfrak{c}$.

Demnach gibt die Zusammensetzung der entsprechenden quadratischen Formen der Diskriminanten $D_1$, $D_2$:
\Weq{}{5}{\begin{aligned} U &= (a_1, m_1 b, m_1^2 a_2 c), \\ V &= (a_2, m_2 b, m_2^2 a_1 c), \end{aligned}}
die Form $T$ der Diskriminante $D$:
\Weq{}{6}{T = (a_1 a_2, b, c).}

\UnitStart{c-3-15}{3}{Abschnitt 15. Geschlechter der quadratischen Formen.}{Band III, Abschnitt 15}
\NextFolio{3}{376}\ChapterHead{Fünfzehnter Abschnitt.}{Geschlechter der quadratischen Formen.}
\WSec{3}{103}{Darstellung von Zahlen durch quadratische Formen.}{Darstellung von Zahlen durch quadratische Formen.}
Eine natürliche Zahl $m$ heißt durch die primitive Form $(a,b,c)$ mit der Diskriminante $D$ \emph{eigentlich darstellbar}, wenn es zwei relative Primzahlen $x$, $y$ gibt, die die Gleichung
\Weq{}{1}{ax^2 + bxy + cy^2 = m}
erfüllen, und man kann eine mit $(a,b,c)$ äquivalente Form $(m,n,l)$ finden, deren Diskriminante
\Weq{e-3-103-2}{2}{D = n^2 - 4ml}
ist. Ist $m$ durch die Form $(a,b,c)$ darstellbar, so ist sie auch durch jede äquivalente Form, also durch jede Form der Klasse $A$, zu der $(a,b,c)$ gehört, darstellbar. Wir nennen dann $m$ durch die \emph{Klasse $A$} darstellbar. Sind $A$, $A'$ zwei Klassen, $m$, $m'$ zwei zueinander teilerfremde Zahlen, die durch diese Klasse eigentlich\Sic{3x678} darstellbar sind, so ist das Produkt $mm'$ durch die zusammengesetzte Klasse $AA'$ eigentlich darstellbar. Dies folgt aus den Kompositionen der Formen \Go{\Here-e-3-101-12}{(12)}, \Go{\Here-e-3-101-14}{(14), \S\,101}.

Aus \Go{\Here-e-3-103-2}{(2)} ergab sich:
\Weq{e-3-103-3}{3}{n^2 \equiv D \pmod{4m}.}

Ist $(m,n,l)$ imprimitiv, so kann $D$ keine Stammdiskriminante sein. Wir bezeichnen, wie bisher, den Stamm von $D$ mit $\Delta$ und setzen
\[D = Q^2 \Delta,\]
und der größte gemeinschaftliche Teiler von $m$, $n$, $l$ geht in $Q^2$ auf. Wir nehmen daher im Folgenden an, $m$ \emph{sei relativ prim zu} $Q$, und sind dann sicher, daß die durch \Go{\Here-e-3-103-2}{(2)} \emph{bestimmte Form $(m,n,l)$ primitiv} ist.

\NFolio{3}{377}Ist umgekehrt die Kongruenz \Go{\Here-e-3-103-3}{(3)} erfüllt, so kann man
$D = n^2 - 4\,ml$ setzen und erhält eine Form der Diskriminante $D$,
$(m, n, l)$, durch die $m$ eigentlich darstellbar ist.

1. \emph{Die notwendige und hinreichende Bedingung dafür, daß eine zu $Q$ teilerfremde Zahl $m$ durch eine Form der Diskriminante $D$ eigentlich darstellbar ist, besteht also darin, daß die Kongruenz}
\Weq{e-3-103-4}{4}{x^2 \equiv D \pmod{4m}}
\emph{lösbar sei.}

Aus einer Form $(a,b,c)$ erhält man eine Schar \emph{äquivalenter
Formen}:
\Weq{e-3-103-5}{5}{(a,\ b+2\lambda a,\ C),}
worin $\lambda$ eine beliebige ganze Zahl und $C$ durch die Gleichung
\[D = (b+2\lambda a)^2 - 4aC\]
bestimmt ist und sich gleich $a\lambda^2+b\lambda+c$ ergibt. Das System \Go{\Here-e-3-103-5}{(5)}
wird eine \emph{Schar paralleler Formen} genannt.

Wenn die Kongruenz \Go{\Here-e-3-103-4}{(4)} erfüllt ist, so ist auch
\[(x+2\lambda m)^2 \equiv D \pmod{4m},\]
und wir wollen die ganze Schar der Wurzeln von \Go{\Here-e-3-103-4}{(4)}, die nach
dem Modul $2m$ kongruent sind, als \emph{eine Wurzel} betrachten. In
diesem Sinne sei die Anzahl der Wurzeln von \Go{\Here-e-3-103-4}{(4)}, die demnach
sicher endlich ist, mit $\psi(D,m)$ zu bezeichnen.

2. \emph{Jede Wurzel von \Go{\Here-e-3-103-4}{(4)} gibt Anlaß zu einer Schar paralleler Formen, durch die die Zahl $m$ eigentlich darstellbar ist.}

Die Zahl $\psi(D,m)$ läßt sich leicht bestimmen. Sind zunächst
$m'$, $m''$ relativ prim, so ist
\Weq{e-3-103-6}{6}{\psi(D,m'),\ \psi(D,m'') = \psi(D,m'm'').\Sic{3x679}}

Denn ist
\Weq{e-3-103-7}{7}{x'^2 \equiv D \pmod{4m'}, \quad x''^2 \equiv D \pmod{4m''},}
und
\Weq{e-3-103-8}{8}{\begin{aligned} x &\equiv x' \pmod{2m'}, \\ &\equiv x'' \pmod{2m''}, \end{aligned}}
so ist $(x^2-D):4$ durch $m'$ und durch $m''$, also auch durch $m'm''$
teilbar, und die Kongruenz
\Weq{e-3-103-9}{9}{x^2 \equiv D \pmod{4m'm''}}
erfüllt. Umgekehrt gibt jede Wurzel der Kongruenz \Go{\Here-e-3-103-9}{(9)} je eine
Wurzel der beiden Kongruenzen \Go{\Here-e-3-103-7}{(7)}. Also erhält man alle
\NFolio{3}{378}Wurzeln von \Go{\Here-e-3-103-9}{(9)} und nur diese, wenn man in \Go{\Here-e-3-103-8}{(8)} die Wurzeln
$x'$, $x''$ von \Go{\Here-e-3-103-7}{(7)} paarweise kombiniert, und daraus folgt \Go{\Here-e-3-103-6}{(6)}.

Nach \Go{\Here-e-3-103-6}{(6)} ist nur noch nötig, die Funktion $\psi(D,m)$ für den
Fall zu bestimmen, daß $m=q^k$ eine Potenz einer in $Q$ nicht
aufgehenden Primzahl $q$ ist. Wir brauchen das Symbol $(D,n)$ in
dem in \Go{\Here-s-3-85}{\S\,85} erklärten Sinn und unterscheiden drei Fälle:

1) Wenn $q$ in $\Delta$ aufgeht, so ist $(D,q)=0$, und die Kongruenz
 \Go{\Here-e-3-103-3}{(3)} hat nur dann eine Lösung, wenn $k=1$ ist, nämlich je
nachdem $D$ gerade oder ungerade, ist $x\equiv 0$ oder $\equiv q \pmod{2q}$,
dagegen keine Lösung, wenn $k>1$ ist, und dies gilt auch für
$q=2$. Denn in diesem Falle müßte $Q$ ungerade, $\Delta$ durch 4
teilbar sein, folglich $x$ gerade. Die Kongruenz
\[\left(\frac{x}{2}\right)^2 \equiv Q^2\,\frac{\Delta}{4} \pmod{2^k}\]
ist aber nur lösbar für $k=1$, da $\Delta:4$ keine Diskriminante ist.

2) Ist $(D,q)=-1$, so ist die Kongruenz \Go{\Here-e-3-103-3}{(3)} nicht lösbar,
weil dann $D$ quadratischer Nichtrest von $q$ oder (für $q=2$)
von 8 ist.

3) Ist $(D,q)=+1$, so ist $D$ quadratischer Rest von $q$
(oder von 8) und die Kongruenz,
\[x^2 \equiv D \quad \operatorname{mod}\ 4q^k\]
hat, wie aus der Zahlentheorie bekannt ist, \emph{zwei Wurzeln}.

Wir fassen diese Resultate übersichtlich so zusammen:
\[\begin{array}{rcll}
\text{Ist }1) & (D,q)=0, & \text{so ist} & \psi(D,q)=1,\quad\psi(D,q^k)=0\quad(k>1),\\[0.4em]
\begin{array}{r}\text{\dito\ }2)\\[0.3em]\text{\dito\ }3)\end{array}
& \begin{array}{l}(D,q)=-1,\\[0.3em](D,q)=+1,\end{array}
& \begin{array}{c}\text{\dito\ \dito}\\[0.3em]\text{\dito\ \dito}\end{array}
& \left.\begin{array}{l}\psi(D,q^k)=0\\[0.3em]\psi(D,q^k)=2\end{array}\right\}\quad(k\geqq 1).
\end{array}\]
wozu noch kommt:
\[\psi(D,1)=1.\]

Nach \Go{\Here-e-3-103-5}{(5)} ist also $\psi(D,m)$\Sic{3x681} immer dann gleich Null, wenn in
$m$ eine Primzahl aufgeht, für die $(D,q)=-1$ ist, oder wenn
in $m$ ein Primfaktor von $D$ mehr als einmal aufgeht.

In den anderen Fällen ist $\psi(D,q)$ eine Potenz\Sic{3x680} von 2, deren
Exponent gleich der Anzahl der in $m$, aber nicht in $D$ aufgehenden
Primzahlen ist.

Zwischen den Symbolen $\psi(D,m)$ und $(D,m)$ besteht die
folgende allgemeine Beziehung immer unter der Voraussetzung,
daß $m$ relativ prim zu $Q$ ist:

\NFolio{3}{379}Es durchlaufe $\varepsilon$ die sämtlichen Teiler von $m$ (1 und $m$
eingeschlossen) und $e^2$ die sämtlichen quadratischen Teiler von
$m$; dann ist
\Weq{e-3-103-10}{10}{\sum\limits^{e^2}\ \psi\!\left(D,\frac{m}{e^2}\right) = \sum\limits^{\varepsilon}\ (D,\varepsilon).}

Ist diese Relation richtig für zwei Zahlen $m'$, $m''$, die keinen
gemeinsamen Teiler haben, so folgt sie für $m=m'm''$. Denn
haben $e'$, $\varepsilon'$ und $e''$, $\varepsilon''$ dieselbe Bedeutung für $m'$ und $m''$, wie
$e$, $\varepsilon$ für $m$, so sind $\varepsilon=\varepsilon'\varepsilon''$ die Teiler und $e^2=e'^2e''^2$ die
quadratischen Teiler von $m=m'm''$. Es ist aber nach \Go{\Here-e-3-103-6}{(6)} und
\Go{\Here-e-3-85-8}{\S\,85, (8)}:
\[\sum\limits^{e'^2}\ \sum\limits^{e''^2}\ \psi\!\left(D,\frac{m'}{e'^2}\right)\psi\!\left(D,\frac{m''}{e''^2}\right) = \sum\limits^{e^2}\ \psi\!\left(D,\frac{m}{e^2}\right),\]
\[\Tight \sum\limits^{\varepsilon'}\ \sum\limits^{\varepsilon''}\ (D,\varepsilon')(D,\varepsilon'') = \sum(D,\varepsilon).\]

Hiernach brauchen wir die Relation \Go{\Here-e-3-103-10}{(10)} nur noch unter der
Voraussetzung zu beweisen, daß $m=q^k$ eine Primzahlpotenz ist.

Unter dieser Voraussetzung ist aber:
\[\begin{aligned}
\frac{n}{e^2}&=q^{k-2s}, & 0&\leqq s \leqq \frac{k}{2},\\
\varepsilon&=q^s, & s&=0,1,2,\dots,k.
\end{aligned}
\Sic{3x682}\]

Ist nun
\[\begin{aligned}
&1. & (D,q)&=0, & &\text{so ist} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= 1,\\
&2. & (D,q)&=-1, & &\text{\dito\ \dito} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= 1\ (k\ \text{gerade}),\\
& & & & & & &= 0\ (k\ \text{ungerade}),\\
&3. & (D,q)&=1, & &\text{\dito\ \dito} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= k+1,
\end{aligned}\]
und ebenso groß ergibt sich in den drei Fällen die Summe
\[\sum\limits_{0,\,k}^{s}\ (D,q^s);\]
denn im Falle 1. hat nur das dem $s=0$ entsprechende Glied
dieser Summe den Wert 1, die anderen verschwinden; im Falle 2.
haben die den geraden $s$ entsprechenden Glieder den Wert $+1$,
die anderen den Wert $-1$, und im Falle 3. haben alle
$k+1$-Glieder den Wert $+1$.

Damit ist also die Relation \Go{\Here-e-3-103-10}{(10)} allgemein bewiesen.

\NextFolio{3}{380}\WSec{3}{104}{Charaktere und Geschlechter der quadratischen Formen.}{Charaktere und Geschlechter der quadratischen Formen.}
Unter einem Stammteiler $\delta$ einer Diskriminante $D$ wollen
wir folgendes verstehen (\Go{\Here-s-3-84}{\S\,84}):

1. \emph{$\delta$ ist eine in $D$ aufgehende Stammdiskriminante.}

2. \emph{Der Quotient $D:\delta = D_1$ ist selbst noch Diskriminante.}

Ein ungerader Stammteiler kann keine anderen Primfaktoren
enthalten als solche, die in $D$ aufgehen, und keinen mehr als
einmal; dagegen ist ein beliebiges Produkt aus verschiedenen in
$D$ aufgehenden ungeraden Primzahlen, mit einem solchen Vorzeichen
versehen, daß $\delta \equiv 1 \pmod{4}$ wird, immer ein Stammteiler.

Außerdem kommt noch unter den Stammteilern vor:
\Weq{e-3-104-1}{1}{\begin{aligned}
&-4, \text{ wenn } D \equiv 0,\ -4 \pmod{16}, \\
&+8, \text{ \dito{} } D \equiv 0,\ 8 \pmod{32}, \\
&-8, \text{ \dito{} } D \equiv 0,\ -8 \pmod{32},
\end{aligned}}

Bezeichnen wir also mit $\delta_1$ die ungeraden Stammteiler, so
ergeben sich die sämtlichen Stammteiler $\delta$:
\[\begin{aligned}
1)\ & \delta = \delta_1, & D &\equiv\ \ \ 1 \pmod{4}, \\
& & &\equiv\ \ \ 4 \pmod{16}, \\
2)\ & \delta = \delta_1,\ -4\delta_1, & D &\equiv -4 \pmod{16}, \\
& & &\equiv\ 16 \pmod{32}, \\
3)\ & \delta = \delta_1,\ \phantom{+}8\delta_1, & D &\equiv\ \ \ 8 \pmod{32}, \\
4)\ & \delta = \delta_1,\ -8\delta_1, & D &\equiv -8 \pmod{32}, \\
5)\ & \delta = \delta_1,\ -4\delta_1, & D &\equiv\ \ \ 0 \pmod{32}. \\
& \ \ \ \ 8\delta_1,\ -8\delta_1, & &
\end{aligned}\]

Die Anzahl der Stammteiler (1 als Stammteiler mitgerechnet)
ist hiernach stets eine Potenz von 2.

3. \emph{Setzen wir sie gleich $2^\lambda$, so ist $\lambda$ in den Fällen 1), 2),
3), 4) gleich der Anzahl der in $D$ aufgehenden verschiedenen
Primzahlen, in dem Falle 5)\Sic{3x683} um eins größer.}

Die Stammteiler von $D$ lassen sich durch Anwendung einer
symbolischen Multiplikation zu einer \emph{Abelschen Gruppe} machen.

Wenn nämlich $\delta_1$, $\delta_2$ zwei Stammteiler von $D$ sind, so ist
das Produkt $\delta_1\delta_2$ auch eine Diskriminante, aber nicht immer
eine Stammdiskriminante. Wir bezeichnen mit $\delta$ den \emph{Stamm}
von $\delta_1\delta_2$ und setzen symbolisch
\Weq{e-3-104-2}{2}{\delta = \delta_1\delta_2.}

\NFolio{3}{381}Haben $\delta_1, \delta_2$ keinen gemeinschaftlichen Teiler, so ist diese
symbolische Multiplikation eine wirkliche. Haben sie aber einen
gemeinschaftlichen Teiler, so ist noch ein quadratischer Faktor
aus dem wahren Produkt $\delta_1\delta_2$ abzuwerfen. Setzen wir in \Go{\Here-e-3-104-2}{(2)}
$\delta_1 = \delta_2$, so ist $\delta = 1$, d.\,h. es ist jedes Element der Gruppe
der $\delta$ sich selbst reziprok, und es besteht zugleich mit \Go{\Here-e-3-104-2}{(2)}:
\Weq{}{3}{\delta_1 = \delta\delta_2.}

Die Elemente dieser Gruppe lassen sich folgendermaßen durch eine
Basis darstellen (Bd.~II, \Go{\Here-s-2-9}{\S\,11}):
\Weq{e-3-104-4}{4}{\delta = \delta_1^{\varepsilon_1}\delta_2^{\varepsilon_2}\dots\delta_\lambda^{\varepsilon_\lambda},}
worin $\varepsilon_1,\Br  \varepsilon_2,\Br  \dots\Br  \varepsilon_\lambda$ die Werte 0 oder 1 haben, und $\lambda$ die oben
angegebene Bedeutung hat. $\delta_1,\Br  \delta_2,\Br  \dots \delta_\lambda$ sind in dem Falle 1) die
in $D$ aufgehenden ungeraden Primdiskriminanten $\pm p$, im Falle 2)
kommt dazu noch $-4$, im Falle 3) $8$, im Falle 4) $-8$, im
Falle 5) $8$ und $-8$ (oder $-4$ und $8$ oder $-4$ und $-8$).

Mit Hilfe der \Example{145}Stammteiler werden nun die \emph{Charaktere} der
primitiven quadratischen Formen definiert.

Wir wählen in einer Formenklasse $A$ einen Repräsentanten
$(a,b,c)$, in dem $a$ positiv und relativ prim zu $D$ ist. Ist dann eine
zu $D$ teilerfremde Zahl $m$ durch $A$ darstellbar, so ist
\[m = ax^2 + bxy + cy^2,\]
\Weq{e-3-104-5}{5}{\Tight 4am = (2ax + by)^2 - Dy^2.}

Es sei nun $\delta$ ein Stammteiler von $D$ und $m$ \emph{relativ prim
zu} $\delta$, so ist, zunächst für ein ungerades $\delta$, nach \Go{\Here-e-3-85-14}{\S\,85, (14)}, \Go{\Here-e-3-85-16}{(16)}:
\Weq{e-3-104-6}{6}{(\delta, m) = (\delta, a).}

Diese Relation gilt aber auch für $\delta = -4\delta_1,\Br  +8\delta_1,\Br  -8\delta_1$.
Denn es ist in diesen Fällen $a$ und $m$ ungerade und nach \Go{\Here-e-3-104-1}{(1)}
und \Go{\Here-e-3-104-5}{(5)}:
\[\begin{aligned}
\delta &= -4\delta_1, & D &\equiv 0, -4 \pmod{16}, & am &\equiv 1 \pmod{4}, \\
\delta &= 8\delta_1, & D &\equiv 0, 8 \pmod{32}, & am &\equiv \pm 1 \pmod{8}, \\
\delta &= -8\delta_1, & D &\equiv 0, -8 \pmod{32}, & am &\equiv 1, 3 \pmod{8},
\end{aligned}\]
woraus nach \Go{\Here-s-3-85}{\S\,85} auch für diese Fälle die Gleichung \Go{\Here-e-3-104-6}{(6)} folgt,
die danach allgemein bewiesen ist.

4. \emph{Der Wert des Symbols $(\delta, m)$ ist also nicht von
der Zahl $m$, sondern nur von der Formenklasse $A$ abhängig,
durch die $m$ darstellbar ist. Es wird der zum Stammteiler $\delta$ gehörige Charakter dieser Klasse genannt und
mit $\chi(\delta, A)$ bezeichnet.}

\NFolio{3}{382}Es gilt zunächst für jede beliebige Klasse $A$ und für beliebige
Stammteiler $\delta, \delta_1, \delta_2$:
\Weq{}{7}{\chi(1, A) = 1,}
\Weq{e-3-104-8}{8}{\Tight \chi(\delta_1, A)\chi(\delta_2, A) = \chi(\delta_1\delta_2, A),}
\Weq{}{9}{\Tight \chi(\delta, A_0) = 1,}
worin $\delta_1\delta_2$ das oben definierte symbolische Produkt ist und $A_0$
die Hauptklasse bedeutet, durch die die Zahl 1 darstellbar ist.

Sind für eine Klasse $A$ die Charaktere $\chi(\delta_1, A)$, $\chi(\delta_2, A)$ $\dots$
$\chi(\delta_\lambda, A)$ gegeben, so sind nach \Go{\Here-e-3-104-4}{(4)} und \Go{\Here-e-3-104-8}{(8)} \emph{alle} $\chi(\delta, A)$ bestimmt.
Jeder dieser Charaktere kann aber $= +1$ oder $= -1$ sein,
und so ergeben sich $2^\lambda$ mögliche Bestimmungen über die Charaktere.
Diese sind aber nicht voneinander unabhängig.

Denn es folgt aus \Go{\Here-e-3-104-5}{(5)}
\[Dy^2 \equiv (2ax + by)^2 \pmod{4m},\]
und daraus folgt, wenn man $m$ relaliv\Sic{3x684} prim zu $a$, folglich zu $y$
annimmt:
\[(Dy^2, m) = (\Delta, m) = 1.\]
Daraus ergibt sich, daß für jede Klasse $A$
\Weq{e-3-104-10}{10}{\chi(\Delta, A) = +1.}

Nun läßt sich zu jedem Stammteiler $\delta$ ein bestimmter, von
$\delta$ verschiedener \emph{komplementärer} Stammteiler $\delta'$ so bestimmen,
daß im Sinne der symbolischen Multiplikation
\Weq{}{11}{\delta\delta' = \Delta}
ist. Das Komplement von $\delta'$ ist wieder $\delta$, und jeder Primteiler,
der in $\delta$ und $\delta'$ zugleich aufgeht, muß in $Q$ aufgehen.

Daraus folgt nach \Go{\Here-e-3-104-10}{(10)} für jede Klasse $A$:
\Weq{e-3-104-12}{12}{\chi(\delta, A) = \chi(\delta', A),}
und hiernach ist die Anzahl der möglichen Bestimmungen über
die $\chi(\delta, A)$ nur noch $2^{\lambda-1}$.

Man vereinigt in \Example{53}\emph{ein Geschlecht (Genus)} alle Formenklassen $A$, in denen sämtliche Charaktere $\chi(\delta, A)$ übereinstimmen,
und gelangt zu dem Resultate:

5. \emph{Die Anzahl der existierenden Geschlechter ist
höchstens gleich $2^{\lambda-1}$.}

Ob die Anzahl der existierenden Geschlechter wirklich so
groß ist, ist eine tiefere Frage, auf die wir später zurückkommen.

\NFolio{3}{383}Wenn die Klasse $A$ aus der Klasse $A'$, $A''$ komponiert ist,
so ist symbolisch
\[A = A'A''.\]

Sei $m'$, $m''$ durch die Klasse $A'$, $A''$ darstellbar, und nehmen
wir $m'$, $m''$ relativ prim, so ist $m = m'm''$ durch $A$ darstellbar
(\Go{\Here-s-3-103}{\S\,103}), und daraus ergibt sich für die Charaktere die Formel:
\Weq{e-3-104-13}{13}{\chi(\delta, A'A'') = \chi(\delta, A')\chi(\delta, A'').}

Nach 1. ist das Symbol\Sic{3x685} $\chi(\delta, A)$ durch irgend eine zu $\delta$
teilerfremde, durch $A$ eigentlich darstellbare Zahl $m$ bestimmt,
und wir definieren daher die Charaktere dieser Zahlen $m$ durch
\Weq{}{14}{\chi(\delta, m) = \chi(\delta, A).}

Es ist aber zweckmäßig, daß man sich noch von der Voraussetzung frei macht, daß $m$ zu $\delta$ relativ prim sei, und dies
kann auf folgende Weise geschehen. An der Voraussetzung, daß
$m$ relativ prim zu $Q$ sei, soll aber festgehalten werden.

Ist $m$ durch die Klasse $A$ eigentlich darstellbar, so können
wir in $A$ einen Repräsentanten
\Weq{}{15}{\varphi = (m, B, C)}
finden. Wir zerlegen $m$ in zwei Faktoren
\Weq{}{16}{m = nn',}
so daß $n$ und $n'$ teilerfremd sind und $n$ relativ prim zu $\delta$, $n'$
relativ prim zu $\delta'$ ist.

Dies ist immer möglich, meist auf mehrere Arten, da nach
Voraussetzung $m$ relativ prim zu $Q$ ist, und also $m$, $\delta$, $\delta'$ keinen
gemeinschaftlichen Teiler haben. Man nehme z.\,B. in $n$ die in
$\delta'$ aufgehenden Primzahlen in so hohen Potenzen auf, als sie
in $m$ enthalten sind, und außerdem noch die Primzahlpotenzen,
die zu $\delta$ teilerfremd sind.

Dann ist die Form $\varphi$ aus den beiden Formen
\[(n, B, Cn') \qquad (n', B, Cn)\]
komponiert, deren Charaktere nach \Go{\Here-e-3-104-12}{(12)} und 4. durch
\[(\delta, n), \quad (\delta'\ n')\]
bestimmt sind, und es ist also nach \Go{\Here-e-3-104-13}{(13)}:
\Weq{}{17}{\chi(\delta, A) = (\delta, n)(\delta', n').}

Hierin kann aber auch noch die Forderung aufgegeben
werden, daß $m$ durch $A$ eigentlich darstellbar sei; denn ein
gemeinsamer Teiler von $x, y$ (relativ prim zu $Q$) gibt einen
\NFolio{3}{384}quadratischen Teiler von $m$, den man wieder in zwei teilerfremde
quadratische Faktoren zerlegt, von denen der eine zu $n$, der andere
zu $n'$ genommen wird, und dadurch ändern sich $(\delta, n)$ und
$(\delta', n')$ nicht.

Man kann hiernach einen Charakter $\chi(\delta, n)$ einer beliebigen
zu $Q$ teilerfremden Zahl folgendermaßen bestimmen.

Man setze:
\Weq{e-3-104-18}{18}{n = \varepsilon n'}
und verstehe unter $\varepsilon$ das Produkt der in $n$ aufgehenden Potenzen
solcher Primzahlen, die zugleich in $\delta$ aufgehen; dann ist $\varepsilon$ relativ
prim zu $\delta'$ und $n'$ relativ prim zu $\delta$, und man setze:
\Weq{e-3-104-19}{19}{\chi(\delta, n) = (\delta', \varepsilon)(\delta, n'),}
wodurch $\chi(\delta, n)$ eindeutig und immer von Null verschieden bestimmt ist. Ist dann $(a, b, c)$ ein Repräsentant der Klasse $A$,
so ist
\Weq{}{20}{\chi(\delta, ax^2 + bxy + cy^2) = \chi(\delta, A),}
worin $x, y$ beliebige ganze Zahlen mit oder ohne gemeinsamen
Teiler sind, für die $ax^2 + bxy + cy^2$ teilerfremd zu $Q$ wird.

Über das so definierte Symbol $\chi(\delta, n)$ gilt eine Reihe von
Sätzen, die wir noch ableiten müssen.

6. \emph{Sind $n_1$ und $n_2$ irgend zwei zu $Q$ teilerfremde
Zahlen, so ist}
\Weq{e-3-104-21}{21}{\chi(\delta, n_1)\chi(\delta, n_2) = \chi(\delta, n_1n_2).}

Denn setzen wir nach \Go{\Here-e-3-104-18}{(18)}
\[n_1 = \varepsilon_1 n_1', \quad n_2 = \varepsilon_2 n_2',\]
so ist
\[n_1 n_2 = \varepsilon_1 \varepsilon_2 n_1' n_2',\]
und dies geht in \Go{\Here-e-3-104-18}{(18)} über, wenn man $n = n_1n_2$, $\varepsilon = \varepsilon_1\varepsilon_2$,
$n' = n_1'n_2'$ setzt. Also folgt \Go{\Here-e-3-104-21}{(21)} aus \Go{\Here-e-3-103-8}{\S\,103 (8)}.\Sic{3x686}

7. \emph{Läßt man $e$ die Reihe der Divisoren von $n$ durchlaufen, und setzt $n = ee'$, so ist}
\Weq{e-3-104-22}{22}{\chi(\delta, n)\sum\limits^{e}(D, e) = \sum\limits^{e}(\delta, e)(\delta', e').}

Wenn die Formel \Go{\Here-e-3-104-22}{(22)} für $n = n_1$ und $n = n_2$ gilt, so gilt
sie, unter der Voraussetzung, daß $n_1, n_2$ relativ prim sind, auch
für $n = n_1n_2$ [nach \Go{\Here-e-3-104-21}{(21)}]; sie braucht also nur noch für eine
Primzahlpotenz $n = p^k$ bewiesen zu werden, wenn $p$ nicht in $Q$
\NFolio{3}{385}aufgeht. In diesem Falle ist aber $(D, p^s) = (\Delta, p^s)$ [\Go{\Here-e-3-85-9}{\S\,85 (9)}],
und es ist also zu beweisen:
\[\chi(\delta, p^k) \sum\limits_{0,\,k}^{s} (\Delta, p^s) = \sum\limits_{0,\,k}^{s} (\delta, p^s)(\delta', p^{k-s}).\]

Geht nun $p$ nicht in $\delta$ auf, so ist
\[\chi(\delta, p^k) = (\delta, p^k),\]
und wenn man rechts jedes Glied unter dem Summenzeichen mit
$(\delta, p^{k-s})^2 = 1$ multipliziert, so erhält man übereinstimmend mit
der linken Seite
\[(\delta, p^k) \sum\limits^{s} (\Delta, p^{k-s}).\]

Geht aber $p$ in $\delta$ und folglich nicht in $\delta'$ auf, so ist $\chi(\delta, p^k)$
$= (\delta', p^k)$, multipliziert man also ebenso mit $(\delta', p^s)^2$, so folgt
das gleiche, wodurch \Go{\Here-e-3-104-22}{(22)} bewiesen ist.

8. \emph{Ist $\chi(\delta, n)$ von $\chi(\delta', n)$ verschieden, so ist}
\Weq{}{23}{\sum(D, \bar e) = 0, \quad \sum(\delta, e)(\delta', e') = 0.\Sic{3x687}}

Denn da sich die beiden Summen nicht ändern, wenn $\delta$ mit
$\delta'$ vertauscht wird, so folgt dies aus \Go{\Here-e-3-104-22}{(22)}.

9. \emph{Sind $\delta_1, \delta_2$ zwei Stammteiler von $D$ und $\delta_1\delta_2$ ihr
symbolisches Produkt, so ist}
\Weq{e-3-104-24}{24}{\chi(\delta_1, n)\, \chi(\delta_2, n) = \chi(\delta_1\delta_2, n).}

Diese Formel braucht wegen \Go{\Here-e-3-104-21}{(21)} nur für den Fall bewiesen
zu werden, daß $n$ eine Primzahl ist.

Es ist aber symbolisch
\[(\delta_1\delta_2)' = \delta_1'\delta_2 = \delta_1\delta_2',\]
und hiernach ergibt sich \Go{\Here-e-3-104-24}{(24)} leicht aus der Definition \Go{\Here-e-3-104-19}{(19)}.

\WSec{3}{105}{Anwendung des Legendreschen Symbols.}{Anwendung des Legendreschen Symbols.}
Will man sich der bekannteren Bezeichnung nach Legendre
und Jacobi bedienen, so gestaltet sich die Sache folgendermaßen.
Bedeutet $l$ eine ungerade Primzahl und $a$ eine durch $l$ nicht
teilbare Zahl, so ist nach Legendre:
\Weq{}{1}{\left(\frac{a}{l}\right) = +1,}
\emph{wenn $a$ quadratischer Rest} von $l$ ist,
\[\left(\frac{a}{l}\right) = -1,\]
\NFolio{3}{386}\emph{wenn $a$ quadratischer Nichtrest} von $l$ ist, und nach der von
Jacobi eingeführten erweiterten Definition dieses Symbols ist
\Weq{}{2}{\left(\frac{a}{l\,l'\,l''\dots}\right) = \left(\frac{a}{l}\right)\left(\frac{a}{l'}\right)\left(\frac{a}{l''}\right)\cdots}

Ist ferner $a$ ungerade, so ist
\Weq{}{3}{\left(\frac{-1}{a}\right) = (-1)^{\frac{a-1}{2}}, \quad \left(\frac{-2}{a}\right) = (-1)^{\frac{a^2-1}{8}},\Sic{3x688}}
und daraus, wenn $a, b, \dots$ relativ prim zu $m$ sind:
\Weq{}{4}{\left(\frac{a}{m}\right)\left(\frac{b}{m}\right)\cdots = \left(\frac{ab\dots}{m}\right);}
ist $D$ eine Diskriminante und $a$ eine zu $2D$ teilerfremde Zahl,
die durch eine Form $\varphi$ der Diskriminante $D$ eigentlich darstellbar
ist, ferner $l$ eine in $D$ aufgehende ungerade Primzahl,
so ist der Wert des Symbols $\left(\frac{a}{l}\right)$ nicht von der besonderen
Zahl $a$, sondern nur von der Formenklasse $A$, zu der $\varphi$ gehört,
abhängig. Dasselbe gilt von
\Weq{}{5}{\begin{gathered}
\left(\frac{-1}{a}\right) \quad \text{mod} \quad D \equiv 0,-4 \pmod{16},\\
\left.\begin{aligned}
\left(\frac{2}{a}\right)& \quad D \equiv 0,8\\
\left(\frac{-2}{a}\right)& \quad D \equiv 0,-8
\end{aligned}\right\} \pmod{32}.
\end{gathered}
\Sic{3x689}}

Hieraus lassen sich die Charaktere der Formenklassen
zusammensetzen.

Wir werden bei einer späteren Anwendung den Fall besonders
zu berücksichtigen haben, daß $D$ durch 4 teilbar ist.
Wir setzen daher:
\Weq{}{6}{D = -4m\footnotemark{},}
\footnotetext{Nach der Bezeichnung von Gauss: Formen erster Art der \emph{Determinante} $-m$.}
und erhalten für diesen Fall, wenn $l, l', \dots$ die verschiedenen
in $m$ aufgehenden ungeraden Primzahlen sind, die folgenden
Charaktere:
\Weq{e-3-105-7}{7}{\Folio{3}{387}\begin{aligned}
&\left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 3 \pmod{4}, \\
&\left(\frac{-1}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 1 \pmod{4}, \\
& && m \equiv 4 \pmod{8}, \\
&\left(\frac{2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 6 \pmod{8}, \\
&\left(\frac{-2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 2 \pmod{8}, \\
&\left(\frac{-1}{a}\right),\ \left(\frac{2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 0 \pmod{8}.
\end{aligned}}

Die Anzahl dieser Grundcharaktere ist, wie man sieht, gleich
der in \Go{\Here-s-3-104}{\S\,104}, 3. näher bestimmten Zahl $\lambda$ und die Anzahl der
Vorzeichenkombinationen ist gleich $2^\lambda$.

Die Abhängigkeit zwischen diesen Charakteren kann man so
darstellen.

Ist
\[m = n^2 m', \quad D = Q^2\Delta = -4n^2m'\]
und $n^2$ die größte in $m$ aufgehende Quadratzahl, so ist
\Weq{}{8}{\begin{aligned}
&\Delta \equiv -m', && \text{wenn } m' \equiv 3 \pmod{4}, \\
&\Delta \equiv -4m' && \text{\dito}\quad m' \equiv 1, 2 \pmod{4};
\end{aligned}
\Sic{3x690}}
im ersten Fall ist $m'$ ungerade und nicht gleich 1, also gleich
einer der Primzahlen $l$ oder gleich einem Produkt aus mehreren
von ihnen, und aus
\[\left(\frac{\Delta}{a}\right) = \left(\frac{-m'}{a}\right) = \left(\frac{a}{m'}\right) = 1,\]
worin das Reziprozitätsgesetz der quadratischen Reste angewandt
ist, ergibt sich eine Relation zwischen den Charakteren.

Im zweiten Fall ist bei ungeradem $m'$
\[\left(\frac{-m'}{a}\right) = \left(\frac{-1}{a}\right)\left(\frac{a}{m'}\right) = 1,\]
und dies ist wieder ein Produkt mehrerer der Charaktere \Go{\Here-e-3-105-7}{(7)},
und ist endlich $m' = 2m''$ gerade, so ist
\[\left(\frac{-m'}{a}\right) = \left(\frac{\pm 2}{a}\right)\left(\frac{a}{m''}\right),
\Sic{3x691}\]
wo das Zeichen $\pm$ so bestimmt wird, daß $\pm m'' \equiv 1 \pmod{4}$ wird.
Also ist wiederum die Anzahl der Geschlechter höchstens $= 2^{\lambda-1}$.

\NextFolio{3}{388}\WSec{3}{106}{Die Geschlechter der Idealklassen.}{Die Geschlechter der Idealklassen.}
In \Go{\Here-s-3-100}{\S\,100} haben wir gesehen, wie wir aus einer Zahlgruppe
im Körper $\Omega$ Einteilungen der Ideale in Klassen ableiten können,
und wie für diese Einteilungen die Klassenzahl zu bestimmen ist.

Wir wollen hier auch die Einteilung in \emph{Geschlechter} aus
diesem Gesichtspunkte betrachten.

Um unsere Betrachtungen gleich auf die Ordnungen ausdehnen
zu können, scheiden wir von dem Gebiet der \emph{natürlichen
Zahlen} zunächst alle Zahlen aus, die mit irgend einer
beliebig angenommenen Zahl $S$ einen gemeinschaftlichen Teiler
haben.
Hierauf nehmen wir einen positiven rationalen Modul $m$, und
nehmen in $S$ unter anderen alle Primzahlen auf, die in $m$ enthalten
sind.

Damit sind also alle Zahlen ausgeschieden, die einen gemeinschaftlichen
Teiler mit $m$ haben.

Aus den übrigbleibenden Zahlen und ihren Quotienten
kann man eine \emph{Gruppe rationaler Brüche} bilden, die wir mit
$Z$ bezeichnen wollen.

\emph{Ersetzen wir (nach Gauss) eine Zahl $a^{-1}$ durch die
ganze Zahl, die, mit $a$ multipliziert, eine der Einheit
kongruente Zahl ergibt, so können wir die Lehre von
der Kongruenz nach dem Modul $m$ ohne weiteres auf
die gebrochenen Zahlen $Z$ übertragen.}

Sind dann $a/b$ und $a_1/b_1$ Brüche in $Z$, so ist $a/b \equiv a_1/b_1$,
wenn $ab_1 \equiv a_1 b$ im gewöhnlichen Sinne ist.

Vereinigen wir also alle untereinander kongruenten Zahlen
in $Z$ in eine Klasse, so zerfällt $Z$ in $\varphi(m)$-Zahlklassen, deren
jede durch eine ganze rationale Zahl repräsentiert werden kann.

Ist $M$ die Gruppe der Zahlen $a$ aus $Z$, die der Bedingung
\[a \equiv 1 \pmod{m}\]
genügen, so sind die Zahlklassen (modulo $m$) die Nebengruppen
zu $M$, und es ist
\Weq{}{1}{(Z, M) = \varphi(m).}

Wir betrachten nun, wie im \Go{\Here-s-3-98}{\S\,98}, die Gruppen $O$ der ganzen
und gebrochenen Zahlen $\omega$ des quadratischen Körpers $\Omega$, \emph{oder
einer Ordnung $[Q]$ dieses Körpers, von denen wir alle}
\NFolio{3}{389}\emph{Zahlen ausschließen, die im Zähler oder im Nenner nicht relativ prim zu $S$ sind.} (Im Falle der Ordnungen müssen die Primfaktoren des Führers $Q$ in $S$ enthalten sein.)

Wir bilden nun aus $M$ einen Teiler $A$\Sic{3x692}, in den wir alle Zahlen $a$ aufnehmen, die einer Kongruenz
\Weq{}{2}{N(\omega) \equiv a \pmod{m}}
genügen, d.\,h. für die eine Zahl $\omega$ in $O$ existiert, deren Norm mit $a$ kongruent ist.

1. \emph{Diese Zahlen heißen \Example{109}Normenreste für den Modul $m$.}

Aus der Definition der Normenreste ergibt sich, daß die Normenreste der Multiplikation und Division gegenüber eine Gruppe bilden.

Ferner ergibt sich, daß \emph{jedes Quadrat und jeder quadratische Rest} (modulo $m$) \emph{zugleich Normenrest ist}, daß also \emph{jeder Normennichtrest zugleich quadratischer Nichtrest ist}. Aus der Gruppennatur von $A$ folgt:

\emph{Das Produkt aus Normenrest und Normenrest ist Normenrest.}

\emph{Das Produkt aus Normenrest und Normennichtrest ist Normennichtrest.}

Die Gruppe der Normenreste hat stets einen endlichen Index $(Z, A)$, denn sie vereinigt in sich ganze \emph{Zahlklassen} nach dem Modul $m$, deren Anzahl endlich ist.

\WSec{3}{107}{Zusammensetzung der Normenrestgruppen.}{Zusammensetzung der Normenrestgruppen.}
Wir wollen zwei Moduln $m_1, m_2$ betrachten, die zueinander relativ prim sind, und bezeichnen die Gruppen der Normenreste von $m_1$ und $m_2$ mit $A_1$ und $A_2$. Setzen wir für den Augenblick
\[(Z, A_1) = \mu\]
und zerlegen
\Weq{}{1}{Z = a_1 A_1 + a_2 A_1 + \cdots + a_\mu A_1,}
so können wir die $a_1, a_2, \ldots, a_\mu$ durch beliebige nach dem Modul $m_1$ kongruente Zahlen ersetzen. Da $m_1$ und $m_2$ relativ prim vorausgesetzt sind, so lassen sich, welches auch die rationalen Zahlen $c_i$ seien, rationale $x_i$ aus den Kongruenzen
\[a_i + x_i m_1 \equiv c_i \pmod{m_2}\]
bestimmen, und man kann also die $a_i$ so wählen, daß sie in $A_2$ enthalten sind. Man kann also jede Zahl $z$ in $Z$ als Produkt
\NFolio{3}{390}einer Zahl in $A_1$ mit einer Zahl in $A_2$ darstellen, was wir symbolisch durch
\Weq{}{2}{Z = A_1 A_2}
ausdrücken.

Der \emph{Durchschnitt} $A$ der Gruppen $A_1$ und $A_2$ enthält alle und nur die Zahlen, die zugleich Normenreste von $m_1$ und von $m_2$ sind, und wir beweisen, daß $A$ die Gruppe der Normenreste $m$
\Weq{}{3}{m = m_1 m_2}
ist.

Ist nämlich $a$ eine Zahl, die zugleich in $A_1$ und in $A_2$ enthalten ist, so gibt es zwei Zahlen $\omega_1, \omega_2$ in $O$, die den Bedingungen
\Weq{}{4}{\begin{aligned} N(\omega_1) &\equiv a \pmod{m_1},\\ N(\omega_2) &\equiv a \pmod{m_2} \end{aligned}}
genügen. Es lassen sich nun zwei rationale Zahlen $x_1, x_2$ so bestimmen, daß
\[\begin{aligned}
x_1 &\equiv 1 \pmod{m_1}, & x_2 &\equiv 0 \pmod{m_1},\\
&\equiv 0 \pmod{m_2}, & &\equiv 1 \pmod{m_2},
\end{aligned}\]
und wenn wir dann also
\[\omega = x_1 \omega_1 + x_2 \omega_2\]
setzen, so ist
\Weq{}{5}{\begin{aligned} N(\omega) &\equiv N(\omega_1) \equiv a \pmod{m_1},\\ &\equiv N(\omega_2) \equiv a \pmod{m_2}, \end{aligned}}
und da $m_1$ und $m_2$ relativ prim sind, so ist auch
\Weq{}{6}{N(\omega) \equiv a \pmod{m},}
also $a$ Normenrest von $m$. Umgekehrt ist ein Normenrest von $m$ zugleich Normenrest jedes Teilers von $m$, also auch von $m_1$ und $m_2$.

Hieraus ergibt sich nun mit Hilfe der Sätze 13. und 14., \Go{\Here-s-3-100}{\S\,100}:
\[\begin{aligned}
(Z, A_1) &= (A_1 A_2, A_1) = (A_1 A_2, A_1 A) = (A_2, A),\\
(Z, A) &= (Z, A_2)(A_2, A) = (Z, A_1)(Z, A_2),
\end{aligned}\]
und wir haben die Beziehung:
\Weq{}{7}{(Z, A) = (Z, A_1)(Z, A_2).}

Damit ist die Frage nach den Normenresten auf den Fall zurückgeführt, daß der Modul eine \emph{Primzahlpotenz} ist.

\WSec{3}{108}{Normenreste der Primzahlpotenzen.}{Normenreste der Primzahlpotenzen.}
Es sei $O$ eine Ordnungsgruppe im Körper $\Omega$ (\Go{\Here-s-3-98}{\S\,98}) und $P$, die Gruppen\Sic{3x693} der rationalen Zahlen, die relativ prim zur Diskriminante
\NFolio{3}{391}$D$ dieser Ordnung und zugleich Normenreste einer Primzahl $p$ \emph{in bezug auf diese Ordnung sind}, d.\,h. der Zahlen $a$, die der Bedingung
\Weq{}{1}{N(\omega) \equiv a \pmod{p}}
für eine Zahl $\omega$ der Ordnung $O$ genügen. Es gilt zunächst der Satz:

1. \emph{Wenn $p$ nicht in $D$ aufgeht, so ist jede Zahl $a$ in $Z$ Normenrest.}

Es braucht dies nur bewiesen zu werden für den Fall, daß $a$ ein quadratischer \emph{Nichtrest} ist, da ja jeder quadratischer\Sic{3x694} Rest zugleich Normenrest ist.

Es sei also $\mathfrak{p}$ ein in $p$ aufgehendes Primideal des Körpers $\Omega$.

Ist dann $D$ quadratischer Rest von $p$, so ist $\mathfrak{p}$ vom \emph{ersten Grade} (\Go{\Here-s-3-92}{\S\,92}), und jede Zahl ist nach dem Modul $\mathfrak{p}$ mit einer rationalen Zahl kongruent.

Da $p$ nicht in $D$ aufgeht, so ist das zu $\mathfrak{p}$ konjugierte Ideal $\mathfrak{p}'$ von $\mathfrak{p}$ verschieden, und wir können eine Zahl $\omega$ in $O$ finden, die den Kongruenzen:
\[\begin{aligned}
\omega &\equiv a \pmod{\mathfrak{p}},\\
&\equiv 1 \pmod{\mathfrak{p}'}\footnotemark{}
\end{aligned}\]
\footnotetext{Setzt man $\omega = a + \xi \pi Q$, wo $\pi$ eine durch $\mathfrak{p}$, aber nicht durch $\mathfrak{p}'$ teilbare Zahl ist, so kann man die Zahl $\xi$ aus der Kongruenz $a + \xi \pi Q \equiv 1 \pmod{\mathfrak{p}'}$ bestimmen, und $\omega$ gehört wegen des Faktors $Q$ zur Ordnung $O$.}
genügt (Bd.~II, \Go{\Here-s-2-149}{\S\,166}). Ist dann $\omega'$ zu $\omega$ konjugiert, so ist
\[\omega \equiv a, \quad \omega' \equiv 1 \pmod{\mathfrak{p}},\]
und folglich
\[N(\omega) \equiv a \pmod{\mathfrak{p}}.\]

Ist aber $D$ quadratischer Nichtrest von $p$, so ist $\mathfrak{p} = p$, und $D^{\frac{p-1}{2}} \equiv -1 \pmod{p}$, folglich $\sqrt{D}^{\,p} \equiv -\sqrt{D}$
und für jede Zahl in $O$
\Weq{e-3-108-2}{2}{\begin{aligned} \omega^p &\equiv \omega' \pmod{p},\\ N(\omega) &\equiv \omega^{p+1} \pmod{p}. \end{aligned}}

Ist nun $\gamma$ eine primitive Wurzel von $p$ im Körper $\Omega$, so ist $c \equiv \gamma^{p+1} \pmod{p}$ eine primitive Wurzel von $p$ im Körper der rationalen Zahlen (Bd.~II, \Go{\Here-s-2-150}{\S\,167}).

Setzen wir also
\Weq{}{3}{a \equiv \gamma^{(p+1)x}, \quad \omega \equiv \gamma^x \pmod{p},}
so ist nach \Go{\Here-e-3-108-2}{(2)} $N(\omega) \equiv a \pmod{p}$ und unser Satz somit bewiesen.

\NFolio{3}{392}2. \emph{Ist $p$ eine in $D$ aufgehende ungerade Primzahl, so ist $a$ dann und nur dann Normenrest, wenn $a$ quadratischer Rest von} $p$ ist.

Das ergibt sich unmittelbar aus der Bedingung für die Normenreste:
\Weq{}{4}{x^2 - D y^2 \equiv 4a \pmod{p},}
die sich in diesem Fall auf $x^2 \equiv 4a \pmod{p}$ reduziert.

Die Primzahl 2 kommt nicht in Betracht, weil $x^2 \equiv a \pmod{2}$ immer lösbar ist, wohl aber die Moduln 4 und 8. Ist $D$ ungerade, so ist $D \equiv 1 \pmod{4}$, und die Bedingung für einen Normenrest $a$ ist:
\[\frac{x^2 - D y^2}{4} \equiv a \pmod{4} \text{ oder } \pmod{8},\]
und diese Kongruenz ist für jedes ungerade $a$ lösbar (durch gerade $x, y$), also:

3. \emph{Geht 4 in $D$ nicht auf, so ist jede ungerade Zahl $a$ Normenrest von 4 und von 8.}

Ist $D$ durch 4 teilbar, so ist die Bedingung für einen Normenrest $a$ die Möglichkeit der Kongruenz:
\Weq{}{5}{x^2 - \frac{D}{4} y^2 \equiv a \pmod{4} \text{ oder } \pmod{8}.}

Da $a$ ungerade ist, so können $x$ und $D y^2/4$ nicht beide ungerade sein.

Geht man hiernach die einzelnen Fälle durch, so ergibt sich
\[\begin{array}{l}
\dfrac{D}{4} \equiv 0 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv 1 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 1 \pmod{8}, \quad \text{keine Bedingung für } a,\\[6pt]
\dfrac{D}{4} \equiv 2 \pmod{8}, \quad a \equiv +1,\ -1 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 3 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 4 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 5 \pmod{8}, \quad \text{keine Bedingung für } a,\\[6pt]
\dfrac{D}{4} \equiv 6 \pmod{8}, \quad a \equiv +1,\ 3 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 7 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8}.
\end{array}\]

\NFolio{3}{393}Danach haben wir:

4. \emph{Ist $\frac14 D \equiv 1 \pmod{8}$\Sic{3x695}, so ist jede ungerade Zahl Normenrest von 4 und von 8.}

\emph{Ist $\frac14 D \equiv 0 \pmod{8}$, so sind nur die Zahlen von der Form $4n+1$ Normenreste von 4 und die Zahlen der Form $8n+1$ Normenreste von 8.}

\emph{Ist $\frac14 D \equiv 2 \pmod{4}$, so sind alle ungeraden Zahlen Normenreste von 4.}

\emph{Ist $\frac14 D \equiv 2$, oder $\equiv 6 \pmod{8}$, so sind im ersten Fall die Zahlen $8n+1$, $8n-1$, im zweiten Fall die Zahlen $8n+1$, $8n+3$ Normenreste von 8.}

\emph{Ist $\frac14 D \equiv 3, 4, 7 \pmod{8}$, so sind alle und nur die Zahlen der Form $4n+1$ Normenreste von 4 und von 8.}

5. \emph{Ist $p$ eine ungerade Primzahl, und ein durch $p$ nicht teilbares $a$ Normenrest von $p^k$ (für irgend einen positiven Exponenten $k$), so ist $a$ auch Normenrest von $p^{k+1}$.}

Zum Beweis sei
\[N(\omega) = a + p^k b,\]
\[\Tight \omega_1 = \omega\,(1 + x\,p^k),\]
worin $x$ rational. Folglich
\[\begin{aligned}
N(\omega_1)&=(a+p^k b)(1+xp^k)^2,\\
&\equiv a+p^k(b+ax) \pmod{p^{k+1}},
\end{aligned}
\Sic{3x696}\]
und wenn $x$ aus der Kongruenz $b + a x \equiv 0 \pmod{p}$ bestimmt wird, so folgt
\[N(\omega_1) \equiv a \pmod{p^{k+1}}.\]

6. \emph{Ist $D$ ungerade, so gilt dasselbe auch noch für $p = 2$.}

Denn in diesem Falle ist jedes ungerade $a$ Normenrest von 8. Man setze also
\[N(\omega) = a + 2^k b, \qquad k \geqq 3,\]
\[\Tight \omega_1 = \omega \left(1 + 2^k x\,\frac{1+\sqrt{D}}{2}\right),\]
\[\Tight N(\omega_1) \equiv (a + 2^k b)(1 + 2^k x) \pmod{2^{k+1}},\]
und wenn man $a x + b \equiv 0 \pmod{2}$ annimmt, so folgt
\[N(\omega_1) \equiv a \pmod{2^{k+1}}.\]

7. \emph{Ist $D$ gerade und $a$ Normenrest von $2^k \geqq 8$, so ist $a$ auch Normenrest von $2^{k+1}$.}

\NFolio{3}{394}Denn man setze
\[\begin{aligned}
N(\omega) &= a + 2^k b,\\
\omega_1 &= \omega (1 + 2^{k-1} x),
\end{aligned}\]
worin $x$ rational. Dann ist $2k - 2 > k$, und folglich
\[\begin{aligned}
N(\omega_1) &\equiv (a + 2^k b)(1 + 2^k x) \pmod{2^{k+1}};\\
&\equiv a + 2^k (b + a x);
\end{aligned}\]
wenn also
\[a x + b \equiv 0 \pmod{2},\]
so ist
\[N(\omega_1) \equiv a \pmod{2^{k+1}}.\]
Aus alledem ergibt sich nun folgender Satz:

8. \emph{Ist eine Zahl $r$ in $Z$ quadratischer Rest jeder in $D$ aufgehenden ungeraden Primzahl, und ist außerdem bei geraden $D$}
\[\begin{aligned}
& \text{a)} \left\{
\begin{array}{ll}
r \equiv 1 \pmod{8} & \text{falls } \dfrac{D}{4} \equiv 0 \pmod{8},\\[4pt]
r \equiv +1, -1 \pmod{8} & \text{\dito}\quad \dfrac{D}{4} \equiv 2 \pmod{8},\\[4pt]
r \equiv 1, 3 \pmod{8} & \text{\dito}\quad \dfrac{D}{4} \equiv 6 \pmod{8},
\end{array}
\right. \\[6pt]
& \text{b)}\ r \equiv +1, -5 \pmod{4} \qquad \text{\dito}\quad \dfrac{D}{4} \equiv 3, 4, 7 \pmod{8},
\end{aligned}
\Sic{3x697}\]
\emph{so ist $r$ Normenrest von jedem beliebigen zu $r$ teilerfremden Modul $m$.}

Diese Zahlen $r$ bilden eine Gruppe $R$, die wir die \emph{Gruppe der absoluten Normenreste} nennen.

Ist $b$ ein fester quadratischer Nichtrest der ungeraden Primzahl $p$, und $z$ eine Zahl in $Z$, so ist entweder $z$ oder $b^{-1} z$ in der Gruppe der Normenreste enthalten. Ist also $P$ die Gruppe der Normenreste von $p^k$, so ist
\[\begin{aligned}
(Z, P) &= 1, \quad \text{wenn } p \text{ nicht in } D \text{ aufgeht},\\
(Z, P) &= 2, \quad \text{wenn } p \text{ in } D \text{ aufgeht},
\end{aligned}\]
ferner, wenn $L$ die Gruppe der Normenreste von $2^k$ ist:
\[\begin{aligned}
(Z, L) &= 1, & D &\equiv 1 \pmod{4},\\
& & D &\equiv 4, 20 \pmod{32},\\
(Z, L) &= 2, & D &\equiv 8, 12, 16, 24, 28 \pmod{32},\\
(Z, L) &= 4, & D &\equiv 0 \pmod{32}\footnotemark{}.
\end{aligned}\]
\footnotetext{Es ist nicht zu befürchten, daß das in \S\,99 und in Bd.~II, \Go{\Here-s-2-19}{\S\,21} erklärte\Sic{3x698} Symbol $(Z, P)$ für den Index eines Teilers einer Gruppe mit dem in \Go{\Here-s-3-85}{\S\,85} ähnlich bezeichneten erweiterten Legendre-Jacobischen Symbol verwechselt werde.}

\NFolio{3}{395}9. \emph{Bezeichnen wir also mit $\nu$ die Anzahl der verschiedenen ungeraden in $D$ aufgehenden Primzahlen, so ist nach \Go{\Here-s-3-98}{\S\,98}, 12.}\Sic{3x699}
\[\begin{aligned}
(Z, R) &= 2^{\nu}, & D &\equiv 1 \pmod{4}, \quad D \equiv 4 \pmod{16},\\
(Z, R) &= 2^{\nu+1}, & D &\equiv 8, 12, 16, 24, 28 \pmod{32},\\
(Z, R) &= 2^{\nu+2}, & D &\equiv 0 \pmod{32},
\end{aligned}\]
\emph{oder allgemein}
\[(Z, R) = 2^{\lambda},\]
\emph{wo $\lambda$ dieselbe Bedeutung hat wie in \Go{\Here-s-3-104}{\S\,104}, 3.}

Diese Zahl stimmt, wie man sieht, mit der Anzahl der Stammteiler von $D$ überein, und aus 8. folgt, daß ein absoluter Normenrest $r$ diese Eigenschaft behält, wenn $r$ um ein Vielfaches von $D$ vermehrt wird.

Daraus der Satz:

10. \emph{Die absoluten Normenreste sind in einer endlichen Anzahl von arithmetischen Progressionen, die nach Vielfachen von $D$ fortschreiten, enthalten.}

Die in $D$ aufgehenden ungeraden Primzahlen und in den Fällen a) und b) von Nr.~8 die Zahl 8 oder 4 heißen die \emph{charakteristischen Primzahlen und Primzahlpotenzen der Ordnung}.

\WSec{3}{109}{Die Geschlechter der Ideale.}{Die Geschlechter der Ideale.}
Nach dem Vorigen können wir die Gesamtheit der rationalen Zahlen $z$, mit Ausschluß derer, die zu $D$ im Zähler oder Nenner nicht relativ prim sind, in $\mu$ Klassen (Nebengruppen) zerlegen, wobei
\Weq{}{1}{(Z, R) = \mu}
der oben bestimmte Wert ist. Hiernach ist:
\Weq{}{2}{Z = R + R_1 + R_2 \ldots + R_{\mu - 1}.}

Wenn eine Zahl $z$ in eine dieser Nebengruppen gehört, so gehören alle mit $z$ nach dem Modul $D$ kongruenten Zahlen in dieselbe Nebengruppe.

11. \emph{Die Hauptklasse $R$ der Normenreste ist bei der Multiplikation und Division eine Gruppe.}

Gehört $r$ in die Hauptklasse $R$, so gehören zwei Zahlen $z$ und $rz$ in ein und \emph{dieselbe Klasse}.

Die Gesamtheit der zu $D$ teilerfremden ganzen und gebrochenen Ideale $\mathfrak{a}$ des Körpers $\Omega$ bilden auch eine Gruppe $\overline{O}$.

\NFolio{3}{396}12. \emph{Wir teilen die Ideale $\mathfrak{a}$ in Geschlechter $G, G_1, G_2, \ldots$ ein}, indem \emph{wir alle Ideale $\mathfrak{a}_{\nu}$, deren Normen $N(\mathfrak{a}_{\nu})$ in einer Klasse $R_{\nu}$ enthalten sind, in ein Geschlecht $G_{\nu}$ vereinigen}.

13. \emph{Die Ideale, deren Normen zugleich Normenreste $r$ sind, gehören dem \Example{62}Hauptgeschlecht $G$ an, und das Hauptgeschlecht ist selbst eine Gruppe.}

Wollen wir gleich die Ordnungen berücksichtigen, so müssen wir auch Äquivalenz nach der Ordnung $[Q]$ zulassen (\Go{\Here-s-3-100}{\S\,100}), was ja (für $Q = 1$) die allgemeine Äquivalenz einschließt. Dann gilt das Folgende:

14. \emph{Die Ideale der Hauptklasse gehören dem Hauptgeschlecht an, und äquivalente Ideale haben dasselbe Geschlecht.}

Denn ist $\mathfrak{a}$ äquivalent mit $\mathfrak{a}_1$, so gibt es eine Zahl $\eta$ in $[Q]$, für die $\mathfrak{a} = \eta \mathfrak{a}_1$ ist; folglich ist $N(\mathfrak{a}) = N(\eta) N(\mathfrak{a}_1)$ und $N(\eta)$ ist eine Zahl in $R$. Folglich gehören $\mathfrak{a}$ und $\mathfrak{a}_1$ nach 13. in dasselbe Geschlecht. Die Geschlechter umfassen daher nicht bloß die einzelnen Ideale, sondern die \emph{Idealklassen}.

Damit eine Zahl $a$ aus $Z$ Idealnorm sein kann, ist eine gewisse Bedingung zu erfüllen. Ist nämlich
\Weq{}{3}{a = N(\mathfrak{a}),}
und zunächst $\mathfrak{a}$ \emph{ein primäres ganzes Ideal}, so ist nach \Go{\Here-s-3-91}{\S\,91}
\Weq{}{4}{\Delta = b^2 - 4 a c,}
worin $b, c$ ganze rationale Zahlen sind, und folglich ist
\Weq{e-3-109-5}{5}{(\Delta, a) = +1.}

Ist $\mathfrak{a}$ nicht primär, sondern gleich $m \mathfrak{a}_0$ mit primärem $\mathfrak{a}_0$, und $a_0 = N(\mathfrak{a}_0)$, so ist $a = m^2 a_0$, und folglich muß nach \Go{\Here-e-3-85-15}{\S\,85, (15)} auch hier die Bedingung \Go{\Here-e-3-109-5}{(5)} befriedigt sein, und das gleiche ergibt sich auch für gebrochene Zahlen, wenn Zähler und Nenner relativ prim zu $D$ sind, wenn man in \Go{\Here-e-3-109-5}{(5)} $a$ als ganzzahligen Repräsentanten seiner Klasse nach dem Modul $D$ ansieht.

Da es nun Zahlen $a$ gibt, für die $(\Delta, a) = -1$ ist, so kann nicht jede Zahl in $Z$ Norm eines Ideals sein, und die Anzahl der Geschlechter ist also kleiner als $\mu$. Sie muß ein Teiler von $\mu$, d.\,h. eine Potenz von 2 sein, und folglich haben wir den Satz:

15. \emph{Die Anzahl $g$ der Geschlechter ist höchstens gleich}
\[\frac{1}{2} (Z, R),\]
\emph{also der Hälfte der in 9. bestimmten Zahl.}

\NFolio{3}{397}Daß diese Zahl wirklich die genaue Anzahl der Geschlechter ist, werden wir später beweisen. Wir bemerken hierzu noch folgendes:

Die Tatsache, daß es für jedes $\Delta$ Zahlen $a$ gibt, für die $(\Delta, a) = -1$ ist, folgt aus dem Reziprozitätsgesetze der quadratischen Reste. Kann man, ohne dieses Gesetz vorauszusetzen, die Existenz solcher Zahlen $a$ nachweisen, so läßt sich umgekehrt dadurch ein Beweis des Reziprozitätsgesetzes ableiten. In dieser Weise hat Gauss seinen zweiten Beweis dieses Gesetzes hergeleitet. (Vgl. Dirichlet-Dedekind, \S\,152\,ff.)

Ist $r$ ein Normenrest und $\delta$ irgend ein Stammteiler von $D$, so ist
\Weq{}{6}{N(\omega) = \frac{x^2 - y^2 D}{4} \equiv r \pmod{\delta}}
und folglich, wenn $r$ relativ prim zu $\delta$ ist,
\Weq{}{7}{(\delta, r) = +1.}

Für ungerade $\delta$ ist dies evident, für die geraden folgt es leicht in den verschiedenen Fällen von \Go{\Here-s-3-108}{\S\,108}. Wir setzen also allgemein, wenn $z$ relativ prim zu $D$ ist:
\Weq{}{8}{\chi(z) = (\delta, z).}

Dann ist $(\delta, r) = 1$ für jede Zahl $r$ der Gruppe der absoluten Normenreste, und allgemein ist
\Weq{}{9}{\chi(z) \chi(z_1) = \chi(z z_1).}

Für alle Ideale $\mathfrak{a}$ des \emph{Hauptgeschlechtes}, die zu $D$ teilerfremd sind, ist
\[\chi[N(\mathfrak{a})] = +1,\]
und daraus folgt, daß $\chi[N(\mathfrak{a})]$ für alle \emph{Ideale $\mathfrak{a}$ eines Geschlechtes einen} und denselben Wert $\chi(G)$ hat.

\emph{Diese Funktionen sind also die Charaktere der Gruppe der Geschlechter.}

\UnitStart{c-3-16}{3}{Abschnitt 16. Klassenzahl in quadratischen Körpern.}{Band III, Abschnitt 16}
\NextFolio{3}{398}\ChapterHead{Sechzehnter Abschnitt.}{Klassenzahl in quadratischen Körpern.}
\WSec{3}{110}{Fundamentale Einheiten in den Ordnungen.}{Fundamentale Einheiten in den Ordnungen.}
Die Theorie der Einheiten, die wir allgemein in Bd.~II, \Go{\Here-s-2-186}{\S\,191}
auseinandergesetzt haben, nimmt für die quadratischen Körper
eine einfachere Gestalt an, muß aber andererseits erweitert und
für die \emph{Ordnungen} ausgebildet werden.

Die ganzen Zahlen der Ordnung $O$ mit der Diskriminante $D$
sind nach \Go{\Here-e-3-96-6}{\S\,96, (6)} in der Form $x_1 + x_2\theta$ enthalten, worin
\[\begin{array}{ll}
\theta = \tfrac{1}{2}\sqrt{D}, & \text{wenn } D \equiv 0 \pmod{4},\\[4pt]
\theta = \dfrac{1+\sqrt{D}}{2}, & \text{\dito}\quad D \equiv 1 \pmod{4},
\end{array}\]
und $x_1, x_2$ ganze rationale Zahlen sind.

Eine solche Zahl $\varepsilon$ ist eine Einheit, wenn
\Weq{}{1}{N(\varepsilon) = (x_1+x_2\theta)(x_1+x_2\theta') = \pm 1}
ist. Hierfür ergibt sich die Bedingung
\Weq{e-3-110-2}{2}{x_1^2 - x_2^2 D = \pm 4.}

Ist $D$ negativ, so kann hier nur das positive Zeichen stehen,
und es gibt im allgemeinen nur die zwei Lösungen $x = \pm 2$,
$y = 0$\Sic{3x700} und in den beiden Ausnahmefällen die vier oder sechs
Lösungen:
\[\begin{array}{lll}
D = -4, & x_1 = \pm 2, & x_2 = 0,\\
 & x_1 = 0, & x_2 = \pm 1.\\
D = -3, & x_1 = \pm 2, & x_2 = 0,\\
 & x_1 = \pm 1, & x_2 = \pm 1.
\end{array}\]

\NFolio{3}{399}Daraus folgt:

1. \emph{Für ein negatives $D$ gibt es im allgemeinen nur die zwei Einheiten}
\[\varepsilon = +1, \qquad \varepsilon = -1,\]
\emph{und für zwei besondere Fälle}
\[\begin{aligned}
D=-4\colon\quad &\varepsilon=+1,-1,+i,-i,\\
D=-3\colon\quad &\varepsilon=+1,-1,\\
&-\frac{1+\sqrt{-3}}{2},-\frac{1-\sqrt{-3}}{2},+\frac{1+\sqrt{-3}}{2},+\frac{1-\sqrt{-3}}{2}
\end{aligned}\]

Die von Null verschiedenen Zahlen der Ordnung $O$ sind dann zu je zwei oder in den beiden Ausnahmefällen zu je vier oder zu je sechs assoziiert.

2. \emph{Ist $D$ positiv, so gibt es eine Lösung der Pellschen Gleichung}:
\[T^2 - U^2 D = \pm 4,\]
\emph{in der $T$ und $U$ positive und möglichst kleine Werte haben. Ist dann}
\[\varepsilon = \frac{T + U\sqrt{D}}{2},\]
\emph{so sind alle Einheiten in der Form $\pm \varepsilon^{\pm\nu}$ enthalten, wo $\nu$ die Reihe der Zahlen $0, 1, 2, \ldots$ durchläuft}.

Ist die Gleichung \Go{\Here-e-3-110-2}{(2)} für das negative Zeichen lösbar, so ist $N(\varepsilon) = -1$, und es hat $\pm \varepsilon^{\pm\nu}$ für gerade $\nu$ eine positive, für ungerade $\nu$ eine negative Norm. Ist aber \Go{\Here-e-3-110-2}{(2)} nur für das obere Zeichen lösbar, so haben alle Einheiten positive Norm. Unter den Zahlen $y$ der Ordnung $O$, die nicht Einheiten sind, gibt es aber immer solche mit negativer Norm.

Ist $N(\varepsilon) = -1$, so gibt es zu jeder Zahl $y$ in $O$ mit negativer Norm eine assoziierte mit positiver Norm. Ist aber $N(\varepsilon) = +1$, so zerfallen die Zahlen $y$ in zwei Klassen, von denen die eine positive und die andere negative Norm hat, und keine Zahl der einen Klasse ist mit einer der anderen Klasse assoziiert.

Demgemäß betrachten wir nur die Zahlen $y$ der Ordnung $O$ mit \emph{positiver Norm}, unter denen $y$ und $\pm \varepsilon^{\pm\nu} y$ nur dann assoziiert sind, wenn
\[\varepsilon = \frac{T + U\sqrt{D}}{2}\]
\NFolio{3}{400}die fundamentale Einheit mit positiver Norm, also $T$, $U$ die
kleinste positive Lösung von
\Weq{e-3-110-3}{3}{T^2 - U^2 D = +4}
ist.

Bei positiver Diskriminante gibt es unendliche Scharen assoziierter
Zahlen, und es kommt darauf an, durch eine passende Bestimmung von
jeder dieser Scharen eine bestimmte auszusondern. Dazu bieten uns
die allgemeinen Betrachtungen von Bd.~II, \Go{\Here-s-2-190}{\S\,195} die Hilfsmittel,
die wir jetzt auf unseren speziellen Fall anwenden.

Es sei nach \Go{\Here-s-3-98}{\S\,98}\Sic{3x701}
\[\lambda = a\, t_1 + \frac{b+\sqrt{D}}{2}\, t_2\]
eine Basisform in der Ordnung $[Q]$ eines Ideals $\mathfrak{a}$, das wir
\emph{primär} voraussetzen wollen und
\Weq{e-3-110-4}{4}{\begin{aligned}
y &= a\, x_1 + \frac{b+\sqrt{D}}{2}\, x_2 \\
y' &= a\, x_1 + \frac{b-\sqrt{D}}{2}\, x_2
\end{aligned}}
mit ganzen rationalen $x_1$, $x_2$ eine durch $\mathfrak{a}$ teilbare
ganze Zahl $y$ in $[Q]$ mit positiver Norm nebst ihrer Konjugierten
$y'$, und da wir $\mathfrak{a}$ als primär vorausgesetzt haben, so ist
\Weq{}{5}{a = N(\mathfrak{a}).}

Es sei ferner
\Weq{e-3-110-6}{6}{\begin{aligned}
\varepsilon &= \frac{T+U\sqrt{D}}{2}, \\
\varepsilon' &= \frac{T-U\sqrt{D}}{2}
\end{aligned}}
die fundamentale Einheit in $O$ mit ihrer Konjugierten, die beide
\emph{positiv sind} und positive Norm haben.

Wir bestimmen die Zahlen $\xi_1$ und $\xi_2$ aus den linearen
Gleichungen:
\Weq{e-3-110-7}{7}{\begin{aligned}
\xi_1 \log \varepsilon + \xi_2 &= \log |y|, \\
\xi_1 \log \varepsilon' + \xi_2 &= \log |y'|, \\
\xi_1 \log \frac{\varepsilon}{\varepsilon'} &= \log \left| \frac{y}{y'} \right|, \\
\xi_2 &= \tfrac{1}{2} \log |y y'|,
\end{aligned}}
worin $|y|$ den absoluten Wert von $y$ bedeutet.

\NFolio{3}{401}Ersetzt man $y$ durch eine assoziierte Zahl $\pm\varepsilon^k y$, so geht $\xi_1$
in $\xi_1 + k$ über, worin $k$ eine positive oder negative ganze Zahl
ist, und man kann also $y$ unter den Assoziierten immer auf eine
Weise so wählen, daß
\Weq{e-3-110-8}{8}{0 \leqq \xi_1 < 1}
wird. Die so bestimmte Zahl $y$ ist dann die \emph{reduzierte
Zahl}.

Beachtet man noch, daß die Gleichungen \Go{\Here-e-3-110-7}{(7)} sich nicht
ändern, wenn $y$ durch $-y$ ersetzt wird, so folgt:

3. \emph{In einer Schar assoziierter Zahlen gibt es immer
zwei und nur zwei reduzierte Zahlen, die sich nur im
Vorzeichen unterscheiden.}

Aus \Go{\Here-e-3-110-7}{(7)} ergibt sich, wenn $\xi_1$ der Bedingung \Go{\Here-e-3-110-8}{(8)} genügt:
\Weq{}{9}{0 \leqq \log\left|\frac{y}{y'}\right| < \log\frac{\varepsilon}{\varepsilon'},}
und daraus
\Weq{e-3-110-10}{10}{1 \leqq \left|\frac{y}{y'}\right| < \frac{\varepsilon}{\varepsilon'},}
und umgekehrt folgen aus \Go{\Here-e-3-110-10}{(10)} wieder die Gleichungen \Go{\Here-e-3-110-7}{(7)} mit
der Bedingung \Go{\Here-e-3-110-8}{(8)}.

Da wir überdies \emph{vorausgesetzt haben}, daß $y$ eine \emph{positive}
Norm haben soll, so haben $y$, $y'$ das gleiche Vorzeichen, und dieses
ist positiv, wenn $x_2$ positiv ist. Denn dann ist $y - y' = x_2\sqrt{D}$
positiv, und da $|y| > |y'|$ ist, so müssen $y$ und $y'$ positiv sein.

In dem besonderen Falle $x_2 = 0$ ist $y$ und $y'$ positiv, wenn
wir $x_1$ positiv voraussetzen. Damit ist dann die in 3. noch übriggebliebene
Zweideutigkeit beseitigt.

Da also $y$ und $y'$ positiv sind, so folgt aus \Go{\Here-e-3-110-10}{(10)}:
\Weq{}{11}{y'\varepsilon - y\varepsilon' > 0.}

Woraus nach \Go{\Here-e-3-110-4}{(4)} und \Go{\Here-e-3-110-6}{(6)}:
\Weq{e-3-110-12}{12}{2aUx_1 - (T-bU)x_2 > 0, \qquad x_2 \geqq 0.}

Und diese Bedingungen, die wir die \emph{Isolierungsbedingungen}
nennen, schließen bereits in sich, daß $y'$ und folglich
$N(y)$ positiv ist. Denn nach \Go{\Here-e-3-110-3}{(3)} ist
\[T > U\sqrt{D},\]
und demnach folgt aus \Go{\Here-e-3-110-12}{(12)}:
\[U[2ax_1 + (b-\sqrt{D})x_2] > 0.\]

Damit ist bewiesen:

\NFolio{3}{402}4. \emph{Ist $\mathfrak{a}$ ein zu $Q$ teilerfremdes Ideal, so liefert uns
jedes den Bedingungen \Go{\Here-e-3-110-12}{(12)} genügende Zahlenpaar $x_1, x_2$
eine durch $\mathfrak{a}$ teilbare positive Zahl $y$ mit positiver Norm
der Ordnung} $[Q]$
\Weq{}{13}{y = a\,x_1 + \frac{b+\sqrt{D}}{2}x_2,}
\emph{und unter diesen Zahlen sind keine zwei assoziiert.}

\WSec{3}{111}{Die Dirichletsche Grenzformel.}{Die Dirichletsche Grenzformel.}
Bedeutet $t$ eine positive Konstante, so ist durch die Bedingung:
\Weq{}{1}{N(y) = a\,(a\,x_1^2 + b\,x_1 x_2 + c\,x_2^2) \leqq t,}
und, bei positiver Diskriminante, durch die Isolierungsbedingungen,
in einer Ebene, in der $x_1, x_2$ rechtwinkelige Koordinaten sind,
ein Gebiet $F_t$ begrenzt, das bei negativer Diskriminante durch
eine Ellipse, bei positiver Diskriminante durch einen Hyperbelbogen
und durch gerade Linien begrenzt ist. Die Punkte, deren
Koordinaten $x_1, x_2$ ganze rationale Zahlen sind, heißen \emph{Gitterpunkte}.

Einem ganzen System von assoziierten Zahlen, deren Norm
positiv und kleiner als $t$ ist, entspricht dann bei positiver Diskriminante
ein Gitterpunkt in $F_t$ und bei negativer Diskriminante
zwei und in den beiden Ausnahmefällen vier und sechs Gitterpunkte.

Bezeichnet $Z_t$ die Anzahl der Gitterpunkte in dem Gebiete
$F_t$ und $V$ die Fläche des Gebietes $F_t$\Sic{3x702}, so ist [Bd.~II, \Go{\Here-s-2-189}{\S\,194}, (6)]:
\Weq{e-3-111-2}{2}{V = Z_t\,t^{-1} + R_t\,t^{-\frac{1}{2}},}
worin $R_t$ mit unendlich wachsendem $t$ nicht unendlich wird.

Bei negativer Diskriminante erhält man $V$ aus dem bekannten
Flächeninhalt der Ellipse:
\Weq{}{3}{V = \frac{2\pi}{a\sqrt{-D}},}
und bei positiver Diskriminante erhält man ihn am einfachsten,
indem man nach \Go{\Here-e-3-110-7}{\S\,110, (7)} an Stelle von $x_1, x_2$ die Integrationsvariablen
$\xi_1, \xi_2$ einführt, deren Grenzen $0, 1$ und $-\infty, 0$ sind:
\Weq{}{4}{V = \frac{\log\varepsilon}{a\sqrt{D}}.}

\NFolio{3}{403}Hiernach ergibt sich aus \Go{\Here-e-3-111-2}{(2)}:
\Weq{e-3-111-5}{5}{\begin{aligned}
\Lim\limits_{t=\infty}\frac{Z_t}{t} &= \frac{\log\varepsilon}{a\sqrt D}, & D&>0,\\
&= \frac{2\pi}{a\sqrt{-D}}, & D&<0.
\end{aligned}}
Nach Bd.~II, \Go{\Here-s-2-191}{\S\,196}, 4. ist aber
\[\Lim\limits_{s=1}\sum\frac{s-1}{(Ny)^s} = \Lim\limits_{t=\infty}\frac{Z_t}{t},\]
und es ergibt sich also aus \Go{\Here-e-3-111-5}{(5)}:
\Weq{e-3-111-6}{6}{\begin{aligned}
\Lim\limits_{s=1}\sum\frac{s-1}{(Ny)^s} &= \frac{1}{a\sqrt D}\log\varepsilon, & D&>0,\\
&= \frac{2\pi}{a\sqrt{-D}}, & D&<0.
\end{aligned}}

Hier durchläuft $y$ die Reihe der ganzen Zahlen der Ordnung
$[Q]$, die durch ein zu $Q$ teilerfremdes primäres Ideal $\mathfrak{a}$ teilbar
sind, wobei jedoch von einer Schar assoziierter Zahlen immer
nur ein Repräsentant, der jetzt beliebig gewählt sein kann, beizubehalten
ist (bei negativen $D$ zwei oder vier oder sechs).

Hierbei sind unter assoziierten Zahlen (nach der Ordnung
$[Q]$) solche zu verstehen, deren Quotient \emph{eine Einheit der
Ordnung} $Q$ ist.

Wir wollen jetzt von den Zahlen $y$ noch alle die ausschließen,
die nicht relativ prim zu $Q$ sind. Dann modifiziert sich die
Summe \Go{\Here-e-3-111-6}{(6)} in folgender Weise: Ist $r$ ein Primfaktor von $Q$, so
sind alle Zahlen der Ordnung $[Q]$, die zu $r$ nicht teilerfremd
sind, durch $r$ teilbar, weil sie ja nach dem Modul $r$ mit einer
rationalen Zahl kongruent sind.

Setzen wir also
\Weq{}{7}{y = r\,y_1,}
so ist $y_1$ durch $\mathfrak{a}$ teilbar, braucht aber nicht der Ordnung $[Q]$,
sondern nur der Ordnung $\left[\dfrac{Q}{r}\right] = [Q_1]$ anzugehören. Ist bei
positiver Diskriminante $\varepsilon_1$ die fundamentale Einheit der Ordnung
$[Q_1]$, so ist
\Weq{}{8}{\varepsilon = \varepsilon_1^{\lambda}}
eine Potenz von $\varepsilon_1$, und es ist $\sqrt D = r\sqrt{D_1}$. Die Zahlen
\Weq{e-3-111-9}{9}{y = r\,y_1\,\varepsilon_1^{t}, \quad t = 0, 1, 2, \ldots, \lambda - 1}
\NFolio{3}{404}haben alle dieselbe Norm; sie sind assoziiert nach $[Q_1]$, aber
nicht nach $[Q]$. Demnach erhalten wir nach \Go{\Here-e-3-111-6}{(6)}:
\[\Lim\limits_{s=1}\sum\frac{s-1}{(Ny_1)^s} = \frac{r}{a\sqrt D}\,\frac{\log\varepsilon}{\lambda};\]
um daraus die auf die Zahlen \Go{\Here-e-3-111-9}{(9)} bezügliche Summe zu erhalten,
hat man, da $N(\varepsilon_1)=1$, $N(r)=r^2$ ist, mit $\lambda$ zu multiplizieren
und mit $r^2$ zu dividieren. Man erhält so:
\[\Lim\sum\frac{s-1}{(Ny)^s} = \frac{1}{r\,a\sqrt D}\log\varepsilon.\]

Zieht man dies von der Summe \Go{\Here-e-3-111-6}{(6)} ab und verfährt ebenso
mit allen Primfaktoren $r$ von $Q$, so ergibt sich:
\Weq{e-3-111-10}{10}{\Lim\sum\frac{s-1}{(Ny)^s} = \prod\Bigl(1-\frac1r\Bigr)\frac{1}{a\sqrt D}\log\varepsilon, \qquad D>0,}
und noch einfacher bei negativer Diskriminante:
\[= \prod\Bigl(1-\frac1r\Bigr)\frac{\pi}{a\sqrt{-D}}, \qquad D<0,\]
worin sich die Summe nur auf die \emph{Zahlen $y$ erstreckt, die
zu $Q$ teilerfremd sind}, und das Produkt $\prod$ sich auf alle
Primfaktoren von $r$\Sic{3x703} bezieht.
Nur in den beiden Ausnahmefällen
$D=-4$, $D=-3$ ist die rechte Seite der letzten Formel
noch durch 2 oder durch 3 zu dividieren.

Zerlegt man $y$ in Idealfaktoren
\Weq{}{11}{y = \mathfrak{a}\,\mathfrak{m},}
so durchläuft $\mathfrak{m}$ alle Ideale einer bestimmten \emph{Idealklasse} nach
der Ordnung $[Q]$, die zu $Q$ teilerfremd sind. Diese Klasse ist,
wenn $\mathfrak{a}$ in die Klasse $A$ gehört,
\[M = A^{-1},\]
und unter den Zahlen
\[N(y) = a\,N(\mathfrak{m})\]
kommt im Falle der positiven Diskriminante jedes $N(\mathfrak{m})$ nur einmal, im Falle einer negativen Diskriminante zwei- oder vier- oder
sechsmal vor.

Demnach ergibt sich aus \Go{\Here-e-3-111-10}{(10)}:
\Weq{e-3-111-12}{12}{\begin{aligned}
\Lim\limits_{s=1}\sum\frac{s-1}{(N\mathfrak{m})^s} &= \prod\Bigl(1-\frac1r\Bigr)\frac{1}{\sqrt D}\log\varepsilon, & D&>0\\
&= \prod\Bigl(1-\frac1r\Bigr)\frac{\pi}{\sqrt{-D}}, & D&<0
\end{aligned}}
\NFolio{3}{405}und in den beiden Ausnahmefällen $D=-4$, $D=-3$ ist der
letzte Ausdruck durch 2 oder durch 3 zu dividieren.

\emph{Es durchläuft hierin $\mathfrak{m}$ die Gesamtheit der Ideale einer
Klasse (nach $[Q]$), und man sieht, daß dieser Grenzwert
von dieser besonderen Klasse nicht abhängig ist.}

Es ist bisweilen zweckmäßig, in der Summe auf der linken
Seite der Formel \Go{\Here-e-3-111-12}{(12)} nicht bloß solche Ideale von $\mathfrak{m}$ auszuschließen, die mit $Q$ einen Teiler gemein haben, sondern auch
die, die nicht teilerfremd zu $\Delta$ sind. Die Formel \Go{\Here-e-3-111-12}{(12)} gilt unter
dieser Voraussetzung unverändert, wenn man unter den $r$ der
rechten Seite nicht nur die Primteiler von $Q$, sondern alle Primteiler
von $D$ versteht.

Ist nämlich $\mathfrak{r}$ ein in $D$, aber nicht in $Q$ aufgehendes Primideal, so ist $N(\mathfrak{r}) = r_1$ eine in $D$, aber nicht in $Q$ aufgehende
natürliche Primzahl, und es ist $N(\mathfrak{r}\mathfrak{m}) = r_1\,N(\mathfrak{m})$. Nimmt man
also von der Summe der linken Seite von $y$\Sic{3x704} die den $\mathfrak{r}\mathfrak{m}$ entsprechenden
Glieder noch weg, so kommt rechts der Faktor
$\Bigl(1 - \frac{1}{r_1}\Bigr)$ hinzu.

5. \emph{Der Grenzwert in der Formel \Go{\Here-e-3-111-12}{(12)} ist nur von der
Diskriminante $D$, nicht von der besonderen Klasse $M$
abhängig und ist stets von Null verschieden.}

\WSec{3}{112}{Klassenzahl.}{Klassenzahl.}
Wir nehmen nun eine Funktion $F(z)$ an, die übrigens nur
für ganzzahlige Werte von $z$ definiert zu sein braucht, von der
wir voraussetzen, daß die unendliche Reihe
\Weq{}{1}{\sum\limits^{\mathfrak{a}} F(N\mathfrak{a}),}
in der $\mathfrak{a}$ die Gesamtheit der Ideale des Körpers $\Omega$ (oder nur
einen Teil davon) durchläuft, \emph{unbedingt konvergent} sei. Wir
wollen, wenn es sich um Ordnungen $[Q]$ handelt, von $\mathfrak{a}$ alle die
\emph{ausschließen, die nicht relativ prim zu $Q$ sind.}

Irgend eine natürliche zu $Q$ teilerfremde Zahl $m$ kommt
dann unter den $N(\mathfrak{a})$ nach \Go{\Here-s-3-93}{\S\,93}, 4.
\[\sum\limits^{n} (\Delta, n)\]
mal vor, wenn $n$ die Teiler von $m$ durchläuft, und wir erhalten
die Formel:
\Weq{e-3-112-2}{2}{\sum F(N\mathfrak{a}) = \sum\limits^{m} \sum\limits^{n} (\Delta, n)\,F(m),}
\NFolio{3}{406}worin $m$ alle positiven ganzen Zahlen, die zu $Q$ relativ prim sind,
und $n$ für jedes $m$ die Teiler von $m$ durchläuft.

Ordnen wir auf der rechten Seite von \Go{\Here-e-3-112-2}{(2)} nach $n$, so kommen
für ein gegebenes $n$ unter den $m$ alle Vielfachen von $n$ vor, und
wir können auch setzen:
\Weq{e-3-112-3}{3}{\sum F(N\mathfrak{a}) = \sum\limits^{m}\sum\limits^{n}(\Delta,n)\,F(mn),}
worin jetzt $m$ und $n$, voneinander unabhängig, alle natürlichen
Zahlenwerte annehmen, die mit $Q$ keinen Teiler gemein haben.

Ist im besonderen $F$ so beschaffen, daß
\Weq{}{4}{F(mn) = F(m)\,F(n)}
ist, so können wir \Go{\Here-e-3-112-3}{(3)} auch so darstellen:
\Weq{e-3-112-5}{5}{\sum\limits^{\mathfrak{a}}F(N\mathfrak{a}) = \sum\limits^{m}F(m)\sum\limits^{n}(\Delta,n)\,F(n).}

Bei den Summen nach $m$ und $n$ sind die Zahlen ausgeschlossen, die mit $Q$ einen Teiler gemein haben.

Ebenso sind auf der linken Seite die Ideale ausgeschlossen,
die zu $Q$ nicht relativ prim sind.

Die Formel \Go{\Here-e-3-112-5}{(5)} können wir zunächst anwenden, um aus den
Formeln \Go{\Here-s-3-111}{des vorigen Paragraphen} die \emph{Klassenzahl} zu bestimmen.
Man erhält auf diese Weise auch das Verhältnis der Klassenzahl
im \emph{Körper} zu der Klassenzahl nach der Ordnung $[Q]$. Da wir
dieses Verhältnis aber schon auf anderem Wege bestimmt haben
(\Go{\Here-s-3-100}{\S\,100}), so wollen wir uns hier auf die \emph{Klassenzahl des Körpers}
beschränken, d.\,h. wir wollen $Q = 1$ setzen.

Setzen wir in \Go{\Here-e-3-112-5}{(5)} $F(z) = z^{-s}$, so findet die vorausgesetzte
unbedingte Konvergenz statt, solange $s > 1$ ist. Multiplizieren
wir aber mit $s - 1$ und lassen $s$ in $1$ übergehen, so können wir
von \Go{\Here-e-3-111-12}{\S\,111, (12)} Gebrauch machen.

Diese Formel wenden wir in der ersten Fassung an, bei
der $\mathfrak{m}$ die zu $Q$ teilerfremden Ideale der Klasse $M$ durchläuft
und $r$ die Primfaktoren von $Q$ bedeuten. Diese fallen also für
$Q = 1$ ganz weg, und $\mathfrak{m}$ ist in der Summenformel:
\Weq{}{6}{\begin{aligned}
\sum\frac{s-1}{(N\mathfrak{m})^s} &= \frac{1}{\sqrt{\Delta}}\log\varepsilon, & \Delta&>0\\
&= \frac{\pi}{\sqrt{-\Delta}}, & \Delta&<0
\end{aligned}}
keiner Beschränkung in bezug auf Teilbarkeit mehr unterworfen.

\NFolio{3}{407}Jeder Teil der Summe auf der linken Seite der Formel \Go{\Here-e-3-112-5}{(5)},
der sich auf eine Idealklasse bezieht, gibt dann denselben Beitrag
zu der Summe, und wir erhalten:
\Weq{e-3-112-7}{7}{\begin{aligned}
\Lim\limits_{s=1}(s-1)\sum\frac{1}{m^s}\sum\frac{(\Delta,n)}{n^s} &= h\,\frac{1}{\sqrt{\Delta}}\log\varepsilon, & \Delta&>0\\
&= h\,\frac{\pi}{\sqrt{-\Delta}}, & \Delta&<0.
\end{aligned}}

\emph{Hier ist $h$ die Klassenzahl des Körpers $\Omega$, und um
nicht immer wieder die beiden Ausnahmefälle $\Delta = -4$,
$\Delta = -3$ anführen zu müssen, wollen wir festsetzen, daß
in diesen beiden Fällen, in denen die Klassenzahl 1 ist,
unter $h$ der Wert $\frac{1}{2}$ oder $\frac{1}{3}$ verstanden werden soll.}

So oft $n$ ein volles Restsystem nach dem Modul $\Delta$ durchläuft, ist $\sum(\Delta,n) = 0$ [\Go{\Here-e-3-85-22}{\S\,85, (22)}], und folglich bleibt die Summe
$\sum(\Delta,n)$, wenn die $n$ der Größe nach geordnet sind, wie weit
auch $n$ wächst, immer endlich. Danach ist der Satz Bd.~II,
\Go{\Here-s-2-191}{\S\,196}, 1. anwendbar, nach dem
\[\Lim\limits_{s=1}\sum\frac{(\Delta,n)}{n^s} = \sum\frac{(\Delta,n)}{n}\]
ist. Andererseits ist
\[\Lim(s-1)\sum\frac{1}{m^s} = 1\]
(Bd.~II, \Go{\Here-s-2-191}{\S\,196}, S.~723), und es ergibt sich aus \Go{\Here-e-3-112-7}{(7)}:
\Weq{e-3-112-8}{8}{\begin{aligned}
h\log\varepsilon &= \sqrt{\Delta}\sum\limits_{1,\,\infty}^{n}\frac{(\Delta,n)}{n}, & \Delta&>0\\
h\pi &= \sqrt{-\Delta}\sum\limits_{1,\,\infty}^{n}\frac{(\Delta,n)}{n}, & \Delta&<0.
\end{aligned}}

Die Summe
\[\sigma = \sum\frac{(\Delta,n)}{n}\]
läßt sich in endlicher Form darstellen. Es ist nämlich nach
\Go{\Here-e-3-86-2}{\S\,86, (2)}:
\Weq{}{9}{\sqrt{\Delta}\,(\Delta,n) = \sum\limits^{k}(\Delta,k)\,e^{-\frac{2nk\pi i}{\Delta}},}
worin $k$ ein vollständiges Restsystem nach dem Modul $\Delta$ durchläuft
und bei negativer Diskriminante $\sqrt{\Delta} = i\sqrt{-\Delta}$ zu setzen
ist. Danach folgt:
\[\sigma = \frac{1}{\sqrt{\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\,e^{-\frac{2nk\pi i}{\Delta}},\]
\NFolio{3}{408}und da $\sigma$ reell ist:
\[\begin{aligned}
\Delta>0. &\qquad \sigma = \frac{1}{\sqrt{\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\cos\frac{2nk\pi}{\Delta},\\
\Delta<0. &\qquad \sigma = \frac{1}{\sqrt{-\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\sin\frac{mk\pi}{-\Delta}.
\end{aligned}
\Sic{3x705}\]

Die beiden unendlichen Reihen nach $n$ haben aber bestimmte
Werte, die Abel in der Abhandlung über die Binomialreihe
aus der Potenzwickelung\Sic{3x706} von $\log(1-z)$ abgeleitet hat, und die sich
auch aus der Theorie der Fourierschen Reihen ergeben. Wird
dann $k$ positiv und zwischen $0$ und $\pm\Delta$ genommen, so ergibt sich:
\[\begin{aligned}
\sum\frac{1}{n}\cos\frac{2nk\pi}{\Delta} &= -\log\left(2\sin\frac{k\pi}{\Delta}\right),\\
\sum\frac{1}{n}\sin\frac{2nk\pi}{-\Delta} &= \frac{\pi}{2}\left(1 - \frac{2k}{-\Delta}\right).
\end{aligned}\]
Also ergibt sich aus \Go{\Here-e-3-112-8}{(8)} [mit Rücksicht auf $\sum(\Delta,k) = 0$]:
\Weq{}{10}{\begin{aligned}
h\log\varepsilon &= -\sum\limits^{k}(\Delta,k)\log\sin\frac{k\pi}{\Delta}, & \Delta&>0,\\
h &= \frac{1}{\Delta}\sum\limits^{k}(\Delta,k)\,k, & \Delta&<0.
\end{aligned}}

Für den Fall der negativen Diskriminante kann man den
Ausdruck für $h$ so umgestalten, daß er die Form einer ganzen
Zahl annimmt.

Ist zunächst $\Delta$ ungerade ($\equiv 1 \bmod 4$), so kann man die
Zahlenreihe $k$ so zerlegen:
\[\begin{aligned}
\nu, &\quad -\Delta - \nu,\\
2\nu, &\quad -\Delta - 2\nu,
\end{aligned}
\qquad 0 < \nu < -\frac{\Delta}{2},\]
und erhält also, da hier $(\Delta,-\nu) = -(\Delta,\nu)$ ist (\Go{\Here-s-3-85}{\S\,85}), zwei
Formen des Ausdrucks $h$:
\[\begin{aligned}
h &= \frac{2}{\Delta}\sum\limits^{\nu}(\Delta,\nu)\,\nu + \sum\limits^{\nu}(\Delta,\nu),\\
h &= \frac{4}{\Delta}\sum(\Delta,2\nu)\,\nu + \sum\limits^{\nu}(\Delta,\nu),
\end{aligned}
\Sic{3x707}\]
woraus, wenn man die erste mit 2, die zweite mit $(\Delta,2)$ multipliziert
und subtrahiert:
\Weq{}{11}{[2 - (\Delta,2)]\,h = \sum\limits^{\nu}(\Delta,\nu).}

Wenn also $(\Delta,2) = -1$ ist, so muß die rechte Seite
durch 3 teilbar sein.

\NFolio{3}{409}Für den Fall eines \emph{geraden} $\Delta$ zerlegt man $k$ in
\[\nu, \quad -\frac{\Delta}{2} + \nu, \qquad 0 < \nu < \frac{\Delta}{2}
\Sic{3x708}\]
und wendet die Formel an:
\[\left(\Delta,\ -\frac{\Delta}{2} + \nu\right) = -(\Delta,\nu),\]
die sich aus den Sätzen des \Go{\Here-s-3-85}{\S\,85} leicht ergibt.

Dann findet man zunächst:
\[h = \frac{1}{2}\sum\limits^{\nu}(\Delta,\nu),\]
und wenn man die $\nu$ nochmals zerlegt in
\Weq{}{12}{\begin{aligned}
&\mu, \quad -\frac{\Delta}{2} - \mu: \qquad 0 < \mu \leqq \frac{-\Delta}{4},\\
&h = \sum(\Delta,\mu).
\end{aligned}}

Die Formel für positive Diskriminanten läßt sich mit Hilfe
der Kreisteilungstheorie umformen, worauf wir hier nicht eingehen
wollen.

\WSec{3}{113}{Die Anzahl der Geschlechter.}{Die Anzahl der Geschlechter.}
Die Formel \Go{\Here-e-3-112-5}{(5) des vorigen Paragraphen} gestattet die Bestimmung
der genauen Anzahl der Geschlechter nach Dirichlet.
Wir verstehen unter $\delta$ irgend einen Stammteiler von $D$ und setzen:
\Weq{}{1}{\begin{aligned}
&F(z) = \frac{(\delta,z)}{z^s}, \quad \text{wo } z \text{ relativ prim zu } D \text{ ist,}\\
&F(z) = 0, \qquad \text{wenn } z \text{ und } D \text{ einen gemeinsamen Teiler haben.}
\end{aligned}}

Dann ist $(\delta,N\mathfrak{a})$ einer der Charaktere des durch $\mathfrak{a}$ bestimmten
Geschlechtes. Bezeichnen wir diesen Charakter also mit $(\delta,A)$,
so folgt aus \Go{\Here-e-3-112-5}{\S\,112, (5)}:
\Weq{e-3-113-2}{2}{\sum\limits^{A}(\delta,A)\sum\limits^{\mathfrak{a}}\frac{1}{(N\mathfrak{a})^s} = \sum\frac{(\delta,m)}{m^s}\sum\frac{(\delta',n)}{n^s}.}

Darin ist $\delta' = \delta\Delta$ und kann, da $n$ relativ prim zu $D$ ist,
auch durch den \emph{Stamm} von $\delta\Delta$ ersetzt werden (nach der symbolischen
Multiplikation in \Go{\Here-s-3-104}{\S\,104}). Ist $\delta = 1$, so ist $\delta' = \Delta$,
und ist $\delta = \Delta$, so ist $\delta' = 1$.

Von den beiden Fällen $\delta = 1$, $\delta = \Delta$ abgesehen, behalten
also die Summen auf der rechten Seite von \Go{\Here-e-3-113-2}{(2)} für $s = 1$ einen
endlichen Wert (die nach dem vorigen Paragraphen durch Klassenzahlen
der Diskriminanten $\delta$, $\delta'$ ausdrückbar sind).

Auf der linken Seite von \Go{\Here-e-3-113-2}{(2)} durchläuft in der Summe nach $\mathfrak{a}$
das Zeichen $\mathfrak{a}$ die Gesamtheit der Ideale der einzelnen \emph{Klassen},
\NFolio{3}{410}und die Summe $\sum\limits^{\mathfrak a}\dfrac{s-1}{(N\mathfrak a)^s}$, über eine Klasse $A$ ausgedehnt, hat für $s=1$ einen bestimmten von Null verschiedenen Grenzwert, der nach \Go{\Here-s-3-111}{\S\,111}, 5. für alle Klassen der gleiche ist. Daraus folgt nach 2.:
\Weq{e-3-113-3}{3}{\sum\limits^{A}(\delta,A)=0,}
außer wenn $\delta=1$ oder $=\Delta$ ist,
\Weq{e-3-113-4}{4}{\sum\limits^{A}(\delta,A)=h,}
wenn $\delta=1$ oder $=\Delta$ ist [weil $(\Delta,A)=1$, \Go{\Here-e-3-104-10}{\S\,104, (10)}].

Ferner ist für jede Klasse $A_0$ des Hauptgeschlechts $(\delta,A_0)=1$, während es für jede Klasse $A$, die nicht dem Hauptgeschlecht angehört, wenigstens ein $\delta_1$ gibt, so daß $(\delta_1,A)=-1$ ist. Daraus folgt, wenn $2^\nu$ die Anzahl der Stammteiler ist,
\Weq{e-3-113-5}{5}{\begin{aligned}
\sum\limits^{\delta}(\delta,A_0) &= 2^{\nu},\\
(\delta_1,A)\sum\limits^{\delta}(\delta,A) &= \sum\limits^{\delta}(\delta\delta_1,A),
\end{aligned}}
und da $\delta\delta_1$ zugleich mit $\delta$ die Gesamtheit der Stammteiler durchläuft (wenn man $\delta\delta_1$ nach der symbolischen Multiplikation in \Go{\Here-s-3-104}{\S\,104} reduziert):
\[(\delta_1,A)\sum\limits^{\delta}(\delta,A) = \sum\limits^{\delta}(\delta,A),\]
und wenn also $(\delta_1,A)=-1$ ist:
\Weq{e-3-113-6}{6}{\sum\limits^{\delta}(\delta,A)=0.}

Hiernach können wir die Doppelsumme
\[\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)\]
auf zwei Arten bestimmen. Es ergibt sich nach \Go{\Here-e-3-113-3}{(3)}, \Go{\Here-e-3-113-4}{(4)}:
\Weq{}{7}{\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)=2h,}
und nach \Go{\Here-e-3-113-5}{(5)}, \Go{\Here-e-3-113-6}{(6)}:
\Weq{}{8}{\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)=2^{\nu}g,}
wenn $g$ die Anzahl der Klassen des Hauptgeschlechtes (und folglich jedes Geschlechtes) bedeutet. Die Vergleichung gibt:
\Weq{}{9}{h=2^{\nu-1}g,}
also den Satz:

6. \emph{Die Anzahl der Geschlechter ist genau gleich $2^{\nu-1}$, d.\,h. gleich $\tfrac{1}{2}(Z,R)$, \Go{\Here-s-3-108}{\S\,108}, 9.}

\UnitStart{c-3-17}{3}{Abschnitt 17. Elliptische Funktionen und quadratische Formen.}{Band III, Abschnitt 17}
\NextFolio{3}{411}\BookHead{Drittes Buch.}{Komplexe Multiplikation.}
\NextFolio{3}{413}\ChapterHead{Siebzehnter Abschnitt.}{Elliptische Funktionen und quadratische Formen.}
\WSec{3}{114}{Singuläre Perioden der doppelt periodischen Funktionen.}{Singuläre Perioden der doppelt periodischen Funktionen.}
Bezeichnen wir mit $\varphi(u)$ eine doppelt periodische Funktion mit den Perioden $\omega_1$, $\omega_2$, so besitzt, wenn $n$ eine ganze Zahl bedeutet, $\varphi(nu)$ dieselben Perioden, und hierauf beruht die Multiplikation der elliptischen Funktionen, die im sechsten Abschnitt betrachtet wurde. Es entsteht nun die Frage, ob sich nicht noch auf andere Weise ein Multiplikator $\mu$ so bestimmen läßt, daß $\varphi(\mu u)$ die Perioden $\omega_1$, $\omega_2$ besitzt, ob also eine Multiplikation auch mit nicht ganzzahligem Multiplikator existiert. Dies wird dann und nur dann der Fall sein, wenn für ein System ganzer Zahlen $a$, $b$, $c$, $\partial$ die Gleichungen bestehen:
\[\begin{aligned}
\mu\,\omega_1 &= a\,\omega_1 + b\,\omega_2,\\
\mu\,\omega_2 &= c\,\omega_1 + \partial\,\omega_2.
\end{aligned}\]

Setzen wir, um die darin enthaltene Forderung näher zu ergründen:
\[\omega = \dfrac{\omega_2}{\omega_1}\]
und nehmen an, daß $\omega$ einen positiven imaginären Bestandteil habe, so folgt:
\[\mu=a+b\omega,\]
\Weq{e-3-114-1}{1}{\Tight \omega=\dfrac{c+\partial\omega}{a+b\omega}.}

Solange $\omega$ als variabel betrachtet wird, ist diese Gleichung nur möglich, wenn $b=c=0$, $a=\partial$ und $\mu$ also eine ganze Zahl ist.

\NFolio{3}{414}Ist dagegen die Gleichung \Go{\Here-e-3-114-1}{(1)} nicht eine identische, so ist $\omega$
die Wurzel einer ganzzahligen quadratischen Gleichung:
\Weq{e-3-114-2}{2}{b\,\omega^2 + (a-\partial)\,\omega - c = 0,}
also, wenn wir
\[a\,\partial - b\,c = n\]
\[\Tight m = -4\,b\,c - (a-\partial)^2 = 4\,n - (a+\partial)^2\]
setzen, so ist
\[m \equiv 0 \ \text{ oder } \ \equiv -1 \pmod{4},\]
und es ergibt sich:
\[\omega = \frac{-a+\partial+\sqrt{-m}}{2\,b},\]
\[\Tight \mu = \frac{a+\partial+\sqrt{-m}}{2},\]
\[\Tight n = \frac{a+\partial+\sqrt{-m}}{2}\cdot\frac{a+\partial-\sqrt{-m}}{2},\]
\[\Tight \mu^2 - (a+\partial)\,\mu + n = 0.\]

Damit $\omega$ einen positiven imaginären Teil habe, muß $m$ und
umsomehr also $n$ \emph{positiv} sein, und $\mu$ ist eine komplexe, ganze,
algebraische Zahl. Daher erklärt sich die Bezeichnung \Example{84}\emph{komplexe
Multiplikation}.

Wenn nun umgekehrt $\omega$ einer quadratischen Gleichung
\Weq{e-3-114-3}{3}{A\,\omega^2 + B\,\omega + C = 0}
genügt, worin $A$, $B$, $C$ ganze Zahlen sind, und die Diskriminante
\Weq{e-3-114-4}{4}{D = B^2 - 4\,A\,C}
negativ ist, so ist $\omega$ nicht reell, und in einer der beiden Wurzeln
von \Go{\Here-e-3-114-3}{(3)} ist der imaginäre Teil positiv. Diese soll für $\omega$ genommen
werden. Es heißt dann $\omega$ eine Wurzel der quadratischen Form
$(A, B, C)$.

Unbeschadet der Allgemeinheit können $A$, $B$, $C$ ohne gemeinsamen
Teiler und $A$, $C$ positiv angenommen werden. Es lassen sich dann für
$\omega$ unendlich viele Relationen von der Form \Go{\Here-e-3-114-1}{(1)} [oder \Go{\Here-e-3-114-2}{(2)}]
aufstellen. Man hat nur, wenn $x$ eine ganze von Null verschiedene Zahl
ist, zu setzen:
\Weq{e-3-114-5}{5}{\begin{aligned}
b &= A\,x,\\
c &= -\,C\,x,\\
a-\partial &= B\,x.
\end{aligned}}
\NFolio{3}{415}Setzt man noch
\Weq{e-3-114-6}{6}{a+\partial = y,}
so folgt:
\Weq{e-3-114-7}{7}{\begin{aligned}
a&=\frac{y+B\,x}{2},\\
b&=A\,x,\\
c&=-C\,x,\\
\partial&=\frac{y-B\,x}{2},
\end{aligned}}
woraus sich, wenn
\[a\,\partial - b\,c = n\]
gesetzt wird, ergibt:
\Weq{e-3-114-8}{8}{4\,n = y^2 - D\,x^2.}

Die Zahl $n$ wird also in die beiden komplexen ganzzahligen Faktoren
\[n = \frac{y+x\sqrt{D}}{2}\cdot\frac{y-x\sqrt{D}}{2}\]
zerlegt. Für $\omega$ und $\mu$ findet sich noch:
\[\omega = \frac{-B+\sqrt{D}}{2\,A} = \frac{2\,C}{-B-\sqrt{D}},\]
\[\Tight \mu = a+b\,\omega = \frac{y+\sqrt{D}\,x}{2}.\]

Die hier eingeführten Zahlen $x$, $y$ sind nur an die eine Bedingung
geknüpft, daß $y+B\,x$ und folglich auch $y-B\,x$ gerade Zahlen seien,
damit $a$, $\partial$ nach \Go{\Here-e-3-114-7}{(7)} ganze Zahlen werden. Ist also $B$
gerade, so muß $y$ gerade sein, während $x$ beliebig ist; ist $B$
ungerade, so sind $x$ und $y$ beide gerade oder beide ungerade
anzunehmen. Nach \Go{\Here-e-3-114-4}{(4)} kann man diese Unterscheidung auch so ausdrücken:
\[\begin{aligned}
\text{1) Ist }D&\equiv0 \pmod{4}, &\text{so ist }y&\equiv0 \pmod{2},\\
\text{2) Ist }D&\equiv1 \pmod{4}, &\text{so ist }y&\equiv x \pmod{2}.
\end{aligned}\]

Sollen bei gegebenen $A$, $B$, $C$ die Zahlen $a$, $b$, $c$, $\partial$
ohne gemeinsamen Teiler sein, so kommen noch andere Bedingungen hinzu:

Aus \Go{\Here-e-3-114-5}{(5)}, \Go{\Here-e-3-114-6}{(6)} folgt, daß jeder gemeinsame Teiler von $a$, $b$, $c$,
$\partial$ auch Teiler von $x$ und $y$ ist; umgekehrt ist jeder
gemeinsame Teiler von $x$ und $y$ auch Teiler von $b$, $c$, $2\,a$,
$2\,\partial$. Sollen also $a$, $b$, $c$, $\partial$ ohne gemeinsamen
Teiler sein, so können $x$ und $y$
\NFolio{3}{416}keinen größeren gemeinsamen Teiler haben als 2. Haben $x$ und $y$ den
größten gemeinschaftlichen Teiler 2, so sind $b$ und $c$ gerade und
$a$, $b$, $c$, $\partial$ sind dann und nur dann relativ prim, wenn $a$
und $\partial$, also auch $n = a\,\partial - b\,c$ \emph{ungerade} sind.

Die Gleichung \Go{\Here-e-3-114-8}{(8)} hat, wenn wir von dem interesselosen Fall $n=1$
absehen, keine diesen Bedingungen genügende Lösung, in der $x=0$ ist.
Ändern wir aber die Vorzeichen von $x$, $y$ zugleich, so gehen $a$,
$b$, $c$, $\partial$ nach (10) in $-a$\Sic{3x709}, $-b$, $-c$, $-\partial$ über,
und die Gleichung \Go{\Here-e-3-114-1}{(1)} ändert sich nicht. Die Transformation
$
$ bleibt also
ungeändert.

Wir nennen jetzt der Kürze wegen eine Lösung der Gleichung \Go{\Here-e-3-114-8}{(8)} eine
eigentliche Lösung und $n = \frac{1}{4}(y^2-D\,x^2)$ eine
\emph{eigentliche Darstellung} von $n$, wenn $x$ und $y$ den
folgenden Bedingungen genügt\Sic{3x710}:

$x$ \emph{ist} positiv.

\emph{Der größte gemeinschaftliche Teiler von $x$ und $y$ ist 1 oder 2.}

\emph{Ist er $=2$, so ist $n$ ungerade.}

Wenn nun $\omega$ einer gegebenen Gleichung \Go{\Here-e-3-114-3}{(3)} genügt, so ist durch
jedes System $%
$
eine eigentliche Lösung von \Go{\Here-e-3-114-8}{(8)} eindeutig bestimmt. Denn nach \Go{\Here-e-3-114-5}{(5)} ist
$x$ der größte gemeinschaftliche Teiler von $b$, $c$, $a-\partial$, und
durch \Go{\Here-e-3-114-6}{(6)} ist $y$ bestimmt, und andererseits ist aus einer eigentlichen
Lösung von \Go{\Here-e-3-114-8}{(8)} durch \Go{\Here-e-3-114-7}{(7)} das System $a$, $b$, $c$, $\partial$
vollständig bestimmt. Es ist aber noch die Frage zu entscheiden, ob
zwei \emph{verschiedene} eigentliche Lösungen $x$, $y$ und $x'$, $y'$ zu
äquivalentem System $%
$ führen können. Unter äquivalentem System sind hier nach
\Go{\Here-s-3-28}{\S\,28}, \Go{\Here-s-3-53}{\S\,53} zwei solche zu verstehen, bei denen
\Weq{e-3-114-9}{9}{%
$ eine \emph{lineare} Transformation ist, also
\Weq{}{10}{\alpha\,\delta - \beta\,\gamma = 1.}

Wenn wir beide Seiten der Gleichung \Go{\Here-e-3-114-9}{(9)} von rechts mit
$%
$
zusammensetzen, so ergibt sich:
\[\Folio{3}{417}%
,\]
oder, wenn wir für $a$, $b$, $c$, $\partial$ die Ausdrücke \Go{\Here-e-3-114-7}{(7)} und für
$a'$, $b'$, $c'$, $\partial'$ die entsprechenden
\[a' = \frac{y'+B\,x'}{2}, \quad b' = A\,x',\]
\[\Tight c' = -\,C\,x', \qquad \partial' = \frac{y'-B\,x'}{2}\]
setzen:
\[.\]

Daraus folgt:
\[\begin{array}{r@{}c@{}l}
4\,n\,\alpha &{}={}& y\,y' - D\,x\,x' + B(x'y-y'x),\\
2\,n\,\beta &{}={}& A(x'y-y'x),\\
2\,n\,\gamma &{}={}& -\,C(x'y-y'x),\\
4\,n\,\delta &{}={}& y\,y' - D\,x\,x' - B(x'y-y'x),\\ \hline
2\,n(\alpha-\delta) &{}={}& B(x'y-y'x),\\
2\,n(\alpha+\delta) &{}={}& y\,y' - D\,x\,x'.
\end{array}\]

Da nun $A$, $B$, $C$ ohne gemeinsamen Teiler sind, so folgt, daß $x'y -
y'x$ durch $2n$ teilbar sein muß, und nach der letzten Gleichung ist
auch $y\,y' - D\,x\,x'$ durch $2n$ teilbar. Also setzen wir
\Weq{e-3-114-11}{11}{\begin{aligned}
x'y - y'x &= 2\,n\,\xi,\\
y\,y' - D\,x\,x' &= 2\,n\,\eta
\end{aligned}}
und erhalten:
\[\alpha = \frac{\eta+B\,\xi}{2}, \qquad \beta = A\,\xi,\]
\[\Tight \gamma = -\,C\,\xi, \qquad \delta = \frac{\eta-B\,\xi}{2},\]
woraus nach (10) folgt:
\Weq{e-3-114-12}{12}{\eta^2 - D\,\xi^2 = 4.}

Lösen wir die Gleichungen \Go{\Here-e-3-114-11}{(11)} nach $x'$ und $y'$ auf, so folgt:
\Weq{e-3-114-13}{13}{\begin{aligned}
2\,x' &= \xi\,y + \eta\,x,\\
2\,y' &= \eta\,y + D\,\xi\,x.
\end{aligned}}

Ist $-D > 4$, so hat \Go{\Here-e-3-114-12}{(12)} nur die beiden Lösungen
\Weq{e-3-114-14}{14}{\xi = 0, \qquad \eta = \pm 2,}
\NFolio{3}{418}und daraus ergibt sich, da $x$ und $x'$ positiv sein sollen:
\[x' = x, \quad y' = y, \quad (\eta = + 2).\]

Ist aber $-D = 4$, so hat \Go{\Here-e-3-114-12}{(12)} außerdem noch die Lösung
\[\xi = \pm 1, \quad \eta = 0,\]
und es folgt aus \Go{\Here-e-3-114-13}{(13)}:
\[\begin{aligned}
y' &= \mp 2\,x, \\
x' &= \pm \frac{y}{2},
\end{aligned}\]
und das Zeichen von $\eta$\Sic{3x711} ist so zu bestimmen, daß $x'$ positiv wird.

Ist endlich $-D = 3$, so haben wir außer \Go{\Here-e-3-114-14}{(14)} die Lösungen
\[\xi = \pm 1, \quad \eta = \pm 1,\]
worin zunächst beide Zeichen beliebig sind.

Dann folgt aber aus \Go{\Here-e-3-114-13}{(13)}:
\[\begin{aligned}
\pm 2\,x' &= x \pm y, \\
\pm 2\,y' &= y \mp 3\,x,
\end{aligned}\]
und man kann die Vorzeichen auf zwei Arten so wählen, daß $x'$ positiv wird. Wir haben also den Satz:

I. {\itshape Bei gegebener Gleichung \Go{\Here-e-3-114-3}{(3)} führt jede eigentliche Lösung der Gleichung \Go{\Here-e-3-114-8}{(8)} zu einer Transformation $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ von der $n$ten Ordnung. Verschiedene Lösungen von \Go{\Here-e-3-114-8}{(8)} führen im allgemeinen zu nicht äquivalenten Systemen $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$. In den beiden Ausnahmefällen $D = -4$ und $D = -3$ führen je zwei oder je drei verschiedene Lösungen von \Go{\Here-e-3-114-8}{(8)} zu äquivalenten Systemen.}

Bezeichnen wir mit $k$ eine Zahl, die im allgemeinen \emph{gleich der Zahl der eigentlichen Lösungen} von \Go{\Here-e-3-114-8}{(8)} ist, für $D = -4$ und $D = -3$ aber die \emph{Hälfte} oder ein \emph{Drittel} der Zahl dieser Lösungen, so können wir das Theorem I. so fassen:

II. {\itshape Aus einer Gleichung \Go{\Here-e-3-114-3}{(3)} können wir $k$ nicht äquivalente Systeme $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ ableiten, die der Gleichung \Go{\Here-e-3-114-1}{(1)} genügen.}

\WSec{3}{115}{Die singulären Werte der Invariante $j(\omega)$.}{Die singulären Werte der Invariante j(ω).}
Die Frage, die zunächst unser Interesse in Anspruch nimmt, ist die nach den \emph{Werten der Modulfunktionen} von $\omega$ für die
\NFolio{3}{419}besonderen Werte des Arguments $\omega$, die wir im vorigen Paragraphen betrachtet haben. Von diesen hängen die Moduln der elliptischen Funktionen ab, die eine komplexe Multiplikation zulassen. Sie heißen nach Kronecker \emph{singuläre Moduln}. Wir werden dementsprechend auch von den \emph{singulären Werten der Modulfunktionen}, insbesondere von den \emph{singulären Invarianten} $j(\omega)$ sprechen, und verstehen darunter die Werte, die diese Funktionen annehmen, \emph{wenn $\omega$ die Wurzel} (mit positiv imaginärem Bestandteil) einer \emph{quadratischen Form mit negativer Diskriminante} ist.

Wenn $\omega$ der Gleichung \Go{\Here-e-3-114-3}{(3), \S\,114}, genügt und $a, b, c, \partial, n$ wie im vorigen Paragraphen bestimmt sind, so folgt zunächst:
\Weq{e-3-115-1}{1}{j(\omega) = j\left(\frac{c + \partial\,\omega}{a + b\,\omega}\right),}
und wenn also
\Weq{e-3-115-2}{2}{F_n(u, v) = 0}
die zum Transformationsgrad $n$ gehörige Invariantengleichung ist (\Go{\Here-s-3-69}{\S\,69}), so ist \Go{\Here-e-3-115-2}{(2)} befriedigt, wenn $a, b, c, \partial$ ohne gemeinsamen Teiler sind und
\Weq{}{3}{u = j(\omega), \quad v = j\left(\frac{c + \partial\,\omega}{a + b\,\omega}\right) = u}
gesetzt wird. Danach gelangen wir zu dem ersten Hauptsatz dieser Theorie:

III. \emph{Der singuläre Wert}
\[u = j(\omega)\]
\emph{ist eine Wurzel der algebraischen Gleichung:}
\Weq{e-3-115-4}{4}{F_n(u, u) = 0.}

Ist umgekehrt $u$ eine Wurzel der Gleichung \Go{\Here-e-3-115-4}{(4)}, so ist, wenn $\omega$ aus der Gleichung $j(\omega) = u$ bestimmt wird, einer von den der Gleichung \Go{\Here-e-3-115-2}{(2)} genügenden Werten von $v$ gleichfalls $= u$, und es besteht also eine Gleichung von der Form \Go{\Here-e-3-115-1}{(1)}; diese hat nach \Go{\Here-s-3-53}{\S\,53} zur Folge, daß $\omega$ mit $\dfrac{c + \partial\,\omega}{a + b\,\omega}$ äquivalent ist, und daraus ergibt sich eine Gleichung von der Form \Go{\Here-e-3-114-3}{\S\,114, (3)}. Also haben wir die Ergänzung zu III.:

IV. \emph{Jede Wurzel von \Go{\Here-e-3-115-4}{(4)} ist eine singuläre Invariante.}

\NFolio{3}{420}Ist $\tau$ eine Variable mit positiv imaginärem Teil, und $v$ gleichfalls eine Variable, so zerfällt $F_n[v, j(\tau)]$ nach \Go{\Here-s-3-69}{\S\,69} in die linearen Faktoren
\[v - j\left(\frac{c + \partial\,\tau}{a + b\,\tau}\right),\]
worin $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ ein vollständiges Repräsentantensystem nicht äquivalenter Transformationen $n$ten Grades durchläuft, und folglich kann $F_n(u, u)$ in die Faktoren
\Weq{e-3-115-5}{5}{j(\tau) - j\left(\frac{c + \partial\,\tau}{a + b\,\tau}\right)}
zerlegt werden, wenn $u = j(\tau)$ gesetzt wird.

Aus dem Theorem II., \Go{\Here-s-3-114}{\S\,114}, aber folgt, daß, wenn wir $\tau = \omega$ setzen, $k$ von den Faktoren \Go{\Here-e-3-115-5}{(5)} verschwinden. Wir können aber auch noch folgern, daß der Quotient
\Weq{e-3-115-6}{6}{\dfrac{j(\tau) - j\left(\dfrac{c + \partial\,\tau}{a + b\,\tau}\right)}{j(\tau) - j(\omega)}}
für $j(\tau) = j(\omega)$ endlich und von Null verschieden bleibt. Denn differentiiert man Zähler und Nenner nach $\tau$ und setzt dann $\tau = \omega$, so ergibt sich der Grenzwert:
\[1 - \frac{n}{(a + b\,\omega)^2} = \frac{2\sqrt{D}\,x}{y + \sqrt{D}\,x},\]
der von Null verschieden ist.

Die Invariante $j(\omega)$ bleibt unverändert, wenn $\omega$ durch eine äquivalente Zahl ersetzt wird, hat aber für jede andere Zahl $\omega$ einen anderen Wert. Sie gehört also nicht zu der individuellen Form $(A, B, C)$, sondern zu der ganzen \emph{Klasse} äquivalenter Formen, und wird darum die \Example{80}\emph{Klasseninvariante} genannt.

Ferner ist die Zahl $k$ nicht von den Koeffizienten $A, B, C$, sondern nur von $D$ und $n$ abhängig, und ist daher für alle primitiven Formen der Diskriminante $D$ dieselbe. Wir führen nun die folgende Funktion der Variablen $u$ ein: Es bedeute $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_h$ ein vollständiges System nicht äquivalenter Zahlen der Diskriminante $D$, also das System der Wurzeln eines Systems nicht äquivalenter Formen $(A, B, C)$ der Diskriminante $D$. Wir setzen
\Weq{}{7}{H_m(u) = [u - j(\omega_1)]\,[u - j(\omega_2)]\,\ldots\,[u - j(\omega_h)],}
\NFolio{3}{421}worin, wie wir jetzt öfter tun werden,
\Weq{}{8}{m = -D}
gesetzt ist, so daß $m$ eine positive ganze Zahl bedeutet.

Diese Funktion, die für die Folge sehr wichtig ist, heißt die \emph{Klassenfunktion}. Die Wurzeln der Gleichung
\Weq{}{9}{H_m(u) = 0}
sind die Klasseninvarianten der Diskriminante $D = -m$, und diese Gleichung heißt darum die \Example{79}\emph{Klassengleichung}.

Der Grad $h$ der Klassengleichung ist gleich der Zahl primitiver Klassen der quadratischen Formen der Diskriminante $D$. Wenn man nun die Quotienten \Go{\Here-e-3-115-6}{(6)} betrachtet, so ergibt sich aus alledem:

V. \emph{Die Funktion $F_n(u, u)$ ist durch $[H_m(u)]^k$ teilbar, und der Quotient ist relativ prim zu $H_m(u)$.}

Hiernach läßt sich die Funktion $F_n(u, u)$ in Faktoren zerlegen, und es ergibt sich, wenn $C$ eine Konstante ist, die gleich den Koeffizienten der höchsten Potenz $u^N$ von $u$ ist:
\Weq{e-3-115-10}{10}{F_n(u, u) = C\,H_m^k(u)\,H_{m'}^{k'}(u)\,H_{m''}^{k''}(u) \ \ldots,}
wenn sich das Produkt auf alle die positiven ganzen Zahlen $m, m', m'', \ldots$ erstreckt, für die Gleichung \Go{\Here-e-3-114-8}{\S\,114, (8)}
\Weq{}{11}{4\,n = y^2 + m\,x^2}
eigentliche Lösungen zuläßt, und $k, k', k'', \ldots$ jedesmal die Anzahl dieser Lösungen bedeutet (mit der dort angegebenen Modifikation in den beiden Ausnahmefällen $D = -4$, $D = -3$).

Es ist zunächst der Grad $N$ der Gleichung $F_n(u, u)$ zu bestimmen\Sic{3x713}.

Wenn wir die Repräsentanten in \Go{\Here-e-3-115-5}{(5)} wie in \Go{\Here-s-3-69}{\S\,69} auswählen, so wird
\Weq{e-3-115-12}{12}{F_n[j(\tau), j(\tau)] = \prod\left[j(\tau) - j\left(\frac{c + \partial\,\tau}{a}\right)\right].}

Hierin bedeutete\Sic{3x712} $a, \partial$ alle der Bedingung $a\,\partial = n$ genügenden Paare positiver ganzer Zahlen,
und $c$ durchläuft ein Restsystem nach dem Modul $a$, mit Ausschluß solcher Werte, die zu dem größten gemeinschaftlichen Teiler $e$ von $a$ und $\partial$ nicht relativ prim sind, so daß die Anzahl der Werte von $c$, die zu einer Zerlegung von $n$ in die beiden Faktoren $a$ und $\partial$ gehören, gleich $a\,\varphi(e){:}e$ ist. Ist nun $N$ der Grad von $F_n(u, u)$ und $C$ der Koeffizient der höchsten Potenz von $u$, so beginnt die Entwickelung
\NFolio{3}{422}von $F_n[j(\tau), j(\tau)]$ nach Potenzen von $q=e^{\pi i \tau}$ mit $Cq^{-2N}$
[\Go{\Here-e-3-69-4}{\S\,69, (4)}].

Wenn wir also die Faktoren der rechten Seite von \Go{\Here-e-3-115-12}{(12)} in gleicher Weise
entwickeln, so können wir sowohl $C$ als $N$ bestimmen.

Für einen Faktor der rechten Seite von \Go{\Here-e-3-115-1}{(1)}\Sic{3x714}
\[j(\tau) - j\left(\frac{c+\partial\tau}{a}\right)\]
haben wir folgende Anfänge der Entwickelung
\[\begin{array}{lll}
1. & -q^{-\frac{2\partial}{a}} e^{-\frac{2\pi i c}{a}}, & \partial > a,\\
2. & q^{-2}, & \partial < a,\\
3. & q^{-2}\left(1-e^{-\frac{2\pi i c}{a}}\right), & \partial = a.
\end{array}\]

Nehmen wir zunächst an, $n$ sei kein Quadrat, so kommt der Fall 3. nicht
vor, und es ist
\[N = \sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e) + \sum\limits_{\partial < a} \frac{a}{e}\varphi(e),\]
oder, was dasselbe ist,
\Weq{e-3-115-13}{13}{N = 2\sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e).}

$C$ ist nach 1. jedenfalls eine $n$te Einheitswurzel, und da es zugleich
eine rationale Zahl ist, so muß es $=\pm 1$ sein.

Ist sodann $n$ ein Quadrat, so kommen $\varphi(\sqrt{n})$ Faktoren von der
Form 3. vor und es ergibt sich:
\Weq{e-3-115-14}{14}{N = 2\sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e) + \varphi(\sqrt{n}).}

$C$ ist hier zwar auch von Null verschieden, aber nicht gleich $\pm 1$.
Den Wert von $C$ brauchen wir in diesem Falle nicht näher zu bestimmen.
(Er ist, wie aus der Kreisteilungstheorie folgt, immer ein Teiler von
$\sqrt{n}$).

Wenn im besondern $n$ eine Primzahl ist, so ist
\Weq{e-3-115-15}{15}{N = 2n.}

Man kann über $x$ und $y$ immer so verfügen, daß unter Einhaltung der
Bedingungen \Go{\Here-s-3-114}{\S\,114} $n = \frac{1}{4}(y^2+mx^2)$ kein Quadrat wird. Zu dem
Ende nehme man $x$ durch 4, $y$ durch 2, aber nicht durch 4 teilbar, und
überdies $y$ ohne ungeraden gemeinsamen Teiler mit $mx^2$ an. Ist dann
$\frac{1}{4}(y^2+mx^2)$ ein Quadrat $M^2$, so
\NFolio{3}{423}hat es einen ungraden quadratischen Primteiler $p^2$, der nicht in $y^2$
aufgeht, und es ist
\[(y+4\lambda p)^2 + m x^2 = 4M^2 + 8\lambda y p + 16\lambda^2 p^2,\]
und diese Zahl ist, wenn $\lambda$ nicht durch $p$ teilbar ist, zwar durch
$p$, aber nicht durch $p^2$ teilbar, und kann also kein Quadrat sein.
Überdies kann man über $\lambda$ noch so verfügen, daß $y+4\lambda p$ mit
$x$ keinen ungeraden gemeinsamen Teiler hat, daß also die Bedingungen
\Go{\Here-s-3-114}{\S\,114} erfüllt sind. Demnach genügt $j(\omega)$ für jedes $m$ einer
Gleichung $F_n(u,u)$, in der\Sic{3x716} $C=\pm 1$ ist, und daraus folgt nach Bd.~II,
\Go{\Here-s-2-133}{\S\,149}:

VI. \emph{Die Klassenvarianten\Sic{3x715} sind ganze algebraische Zahlen.}

\WSec{3}{116}{\Example{82}Klassenzahlrelationen.}{Klassenzahlrelationen.}
Wenn man den Grad, wie er sich hiernach für beide Teile der Gleichung
\Go{\Here-e-3-115-10}{(10), \S\,115} ergibt, gleich setzt, so erhält man die Formel
\Weq{}{1}{N = hk + h'k' + h''k'' + \cdots,}
\Weq{e-3-116-2}{2}{\Tight \sum h k = 2\sum \frac{\partial}{e}\varphi(e) + \varphi(\sqrt{n}),}
worin $\varphi(\sqrt{n})=0$ zu setzen ist, wenn $n$ kein Quadrat ist, und
$N$ durch \Go{\Here-e-3-115-13}{(13)}, \Go{\Here-e-3-115-14}{(14)} oder \Go{\Here-e-3-115-15}{(15) des vorigen Paragraphen} bestimmt ist.
Dies ist die \emph{Kroneckersche Klassenzahlrelation}, der wir noch eine etwas
bequemere Form geben wollen\footnote{Die Klassenzahlrelationen, von
denen die hier abgeleitete nur der einfachste Fall ist, sind von
Kronecker entdeckt (Crelles Journal, Bd.~57) und von
Gierster (Mathematische Annalen, Bd.~21, 22) und
Hurwitz (ebenda Bd.~25) bedeutend verallgemeinert.}.

Wir fassen neben $n$ alle Werte $n'$ ins Auge, die aus $n$ durch
Fortheben eines quadratischen Faktors entstehen, bilden für sie die
Gleichung \Go{\Here-e-3-116-2}{(2)} und addieren alle so gewonnenen Resultate. Dabei ist nur,
falls $n$ ein Quadrat ist, der Wert $n'=1$ auszuschließen, weil
$F_1(u,u)=0$ ist.

Es sei also $\delta^2$ irgend ein von $n$ selbst verschiedener
quadratischer Faktor von $n$ und
\[n = n'\delta^2.\]

Zerlegen wir $n'$ in zwei Faktoren $n' = a'\partial'$ und bezeichnen mit
$e'$ den größten gemeinschaftlichen Teiler von $\partial'$ und $a'$, so
ist
\Weq{}{3}{\Folio{3}{424}\sum N' = 2\sum\limits^{\delta}\sum\limits_{\partial' > a'}^{\partial'} \frac{\partial'}{e'}\varphi(e') + \sum\limits^{n'} \varphi(\sqrt{n'}),}
wenn $\delta^2$ alle quadratischen Faktoren von $n$ (mit etwaiger
Ausnahme von $n$ selbst) durchläuft.

Setzen wir nun
\[\partial'\delta = \partial, \quad a'\delta = a, \quad e'\delta = e,\]
so ist $a\partial = n$, und $e$ ist der größte gemeinschaftliche Teiler
von $a$ und $\partial$; zugleich hat $\partial' > a'$ zur Folge, daß
$\partial > a$ ist. Umgekehrt erhält man aus jeder Zerlegung $a\partial$
von $n$ und jedem Teiler $e'$ von $e$ eine Zerlegung $a'\partial'$ von
$n'$, wobei
\[\delta = \frac{e}{e'}, \quad \partial' = \frac{\partial e'}{e}, \quad a' = \frac{a e'}{e}\]
wird. Demnach ist
\Weq{}{4}{\sum N' = 2\sum\limits_{\partial>a} \frac{\partial}{e} \sum \varphi(e') + \sum\limits^{n'} \varphi(\sqrt{n'}).}

Hierin machen wir nun Gebrauch von der zahlentheoretischen Relation:
$\sum \varphi(\partial) = n$, worin sich die Summe auf alle Divisoren von
$n$ bezieht. Nehmen wir zunächst an, daß $n$ kein Quadrat sei, so sind
auch alle $n'$ keine Quadrate und $\varphi(\sqrt{n'})=0$. Also erhalten
wir wegen $\sum \varphi(e') = e$
\Weq{}{5}{\sum N' = 2\sum\limits_{\partial>\sqrt{n}} \partial.}

Wenn dagegen $n$ ein Quadrat ist, so durchläuft $e'$ noch immer die
sämtlichen Divisoren von $e$, $\sqrt{n'}$ aber die sämtlichen Divisoren
von $\sqrt{n}$, mit Ausnahme von 1; danach ergibt sich für diesen Fall:
\Weq{}{6}{\sum N' = 2\sum\limits_{\partial>\sqrt{n}} \partial + \sqrt{n} - 1.}

In beiden Fällen durchläuft $\partial$ die sämtlichen Divisoren von $n$,
die \emph{größer als} $\sqrt{n}$ sind.

Wir haben nun noch die Summe der Ausdrücke $\sum k h$ für die
verschiedenen Werte von $n'$ oder $\delta$ zu bilden. Setzen wir aber
$n = \delta^2 n'$, so erhalten wir aus jeder eigentlichen Lösung von
\Weq{e-3-116-7}{7}{4n' = y'^2 + m x'^2}
durch Multiplikation mit $\delta^2$ eine (wenn $\delta > 1$ ist,
uneigentliche) Lösung von
\Weq{e-3-116-8}{8}{4n = y^2 + m x^2,}
nämlich
\[y = \delta y', \quad x = \delta x'.\]

\NFolio{3}{425}Ist umgekehrt irgend eine Lösung $x, y$ von \Go{\Here-e-3-116-8}{(8)} gegeben, so ist $4n$
durch das Quadrat eines jeden gemeinschaftlichen Teilers von $x$ und $y$
teilbar. Wir bezeichnen mit $\delta$ den größten gemeinschaftlichen
Teiler von $x, y$, dessen \emph{Quadrat} zugleich Teiler von $n$ ist, der also
entweder gleich dem größten gemeinschaftlichen Teiler von $x, y$ oder
gleich der Hälfte desselben ist, und setzen
\[y = \delta y', \quad n = \delta x',
\Sic{3x717}\]
und erhalten so eine \emph{eigentliche Lösung} von \Go{\Here-e-3-116-7}{(7)}.

Wenn wir also für $-m$ alle Diskriminanten setzen, für die die Gleichung
\Go{\Here-e-3-116-8}{(8)} überhaupt Lösungen hat, und mit $k$ die \emph{Anzahl} dieser Lösungen (mit
positivem $x$) verstehen, ferner mit $h(m)$ die Klassenzahl primitiver
Formen der Diskriminante $-m$, so ergibt sich die Formel
\Weq{e-3-116-9}{9}{\sum k\, h(m) = 2\sum \partial,}
wenn $n$ kein Quadrat ist,
\[= 2\sum \partial + \sqrt{n} - 1,\]
wenn $n$ ein Quadrat ist.

Hier ist noch daran zu erinnern, daß in den beiden Ausnahmefällen $m=3$,
$m=4$ unter $k$ in \Go{\Here-s-3-115}{\S\,115} nur der dritte Teil oder die Hälfte der Zahl
der eigentlichen Lösungen von \Go{\Here-e-3-116-8}{(8)} verstanden war.

Diesem Umstand wollen wir jetzt dadurch gerecht werden, daß wir unter
$k$ die Gesamtzahl der Lösungen von \Go{\Here-e-3-116-8}{(8)} verstehen, aber
\[h(3) = \tfrac{1}{3}, \quad h(4) = \tfrac{1}{2}\]
setzen [statt $h(3)=1$, $h(4)=1$].

Es ist ferner zu bemerken, daß bei der Bildung der Summe \Go{\Here-e-3-116-9}{(9)} die zu dem
Wert $n'=1$ gehörigen Lösungen nicht mitgezählt sind. Dies kommt nur für
den Fall in Betracht, daß $n$ ein Quadrat ist. Es hat dann die Gleichung
\Go{\Here-e-3-116-7}{(7)}:
\[4 = y'^2 + m x'^2\]
nur die folgenden eigentlichen Lösungen:
\[\begin{array}{lllll}
m=3: & x'=1, & y'=\pm 1, & k=2, & h=\tfrac{1}{3},\\
m=4: & x'=1, & y'=0, & k=1, & h=\tfrac{1}{2},
\end{array}\]
und es würde also, wenn man diese Ausnahme beseitigen wollte, zu \Go{\Here-e-3-116-9}{(9)}
noch zu addieren sein:
\[\sum k h, \text{ auf } n'=1 \text{ bezogen}, = \tfrac{1}{2}+\tfrac{2}{3} = \tfrac{7}{6}.\]

\NFolio{3}{426}Demnach lautet jetzt die Formel
\Weq{e-3-116-10}{10}{\sum k\, h(m) = 2\sum\partial,}
$n$ kein Quadrat,
\[= 2\sum\partial + \sqrt{n} + \tfrac{1}{6},\]
$n$ ein Quadrat.

Die Summe auf der linken Seite von \Go{\Here-e-3-116-10}{(10)} zerlegen wir in ihre einzelnen Bestandteile, indem wir jede Lösung der Gleichung \Go{\Here-e-3-116-8}{(8)} besonders nehmen. Dann bekommen wir eine Summe von Ausdrücken $h(m)$, wo aber dasselbe $m$ so oft vorkommt, als \Go{\Here-e-3-116-8}{(8)} Lösungen hat. Eine der Lösungen ergibt aber
\[m = \frac{4n-y^2}{x^2},\]
und diese kommt, wenn $y=0$ ist, \emph{einmal}, wenn $y$ von Null verschieden ist, zweimal (mit $+y$ und $-y$) vor. Es ist aber die Anzahl der primitiven Klassen der Diskriminante $-m$ gleich der Anzahl der nicht primitiven Klassen der Diskriminante $-x^2m$ vom Teiler $x$, und wenn wir also jetzt (zum Unterschied von der vorigen Formel) mit $h(m)$ die \emph{Gesamtzahl} der Klassen von der Diskriminante $-m$ (primitiven und imprimitiven) verstehen, so erhalten wir aus \Go{\Here-e-3-116-10}{(10)}:
\Weq{}{11}{\begin{aligned}
&h(4n) + 2h(4n-1) + 2h(4n-4) + 2h(4n-9) + \cdots \\
&= 2\sum\limits_{\partial>\sqrt{n}}\partial, \quad (n \text{ kein Quadrat}), \\
&= 2\sum\limits_{\partial>\sqrt{n}}\partial + \sqrt{n} + \tfrac{1}{6}, \quad (n \text{ ein Quadrat}).
\end{aligned}}

Darin ist links die Summe der $h(4n-y^2)$ so lange fortzusetzen, als $4n-y^2$ positiv bleibt, und rechts durchläuft $\partial$ alle Divisoren von $n$, die größer als $\sqrt{n}$ sind.

\emph{Dabei ist jedoch zu beachten, daß die Formen $(x,0,x)$ nur je mit $\frac{1}{2}$ und $(x,x,x)$ mit $\frac{1}{3}$ in Rechnung zu setzen sind,} weil sie aus den Darstellungen von $4n$ durch die Diskriminante $m=-4,-3$ hervorgehen.

\WSec{3}{117}{Arithmetische Natur der Klassenfunktion $H_m(u)$.}{Arithmetische Natur der Klassenfunktion Hm(u).}
Wir kehren jetzt wieder zurück zu der Gleichung \Go{\Here-e-3-115-10}{(10), \S\,115}, um daraus die Natur der Koeffizienten der Klassengleichung $H_m(u)=0$ abzuleiten. Zunächst aber betrachten wir die beiden speziellen Fälle: $m=4$ und $m=3$.

\NFolio{3}{427}Setzen wir wie in \Go{\Here-e-3-54-4}{\S\,54, (4)}
\[\gamma_2(\omega) = \sqrt[3]{j(\omega)}, \quad \gamma_3(\omega) = \sqrt[2]{j(\omega)-1728},\]
so ergibt sich aus \Go{\Here-e-3-54-14}{\S\,54, (14)}:
\[\gamma_3(i) = -\gamma_3(i), \quad \text{also} \quad \gamma_3(i) = 0.\]

Es ist ferner nach derselben Formel, wenn wir
\[\varrho = \frac{-1+i\sqrt{3}}{2}, \qquad \varrho+1 = \frac{-1}{\varrho}\]
setzen:
\[\gamma_2(\varrho+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\varrho) = \gamma_2\left(-\frac{1}{\varrho}\right) = \gamma_2(\varrho),\]
folglich $\gamma_2(\varrho) = 0$, und wir erhalten
\Weq{}{1}{\begin{aligned}
H_3(u) &= u, & j(\varrho) &= 0, \\
H_4(u) &= u-1728, & j(i) &= 1728.
\end{aligned}}

Es haben also die beiden Funktionen $H_3(u)$ und $H_4(u)$ ganze rationale Zahlenkoeffizienten. Diese Eigenschaft können wir nun durch vollständige Induktion allgemein für alle $H_m$ nachweisen.

Zunächst bemerken wir, daß, wenn bewiesen ist, daß $H_m(u)$ \emph{rationale} Koeffizienten hat, sogleich folgt, daß die Koeffizienten \emph{ganze} rationale Zahlen sind (der erste $=1$). Denn diese Koeffizienten sind ganze algebraische Zahlen (nach \Go{\Here-s-3-115}{\S\,115}, VI.) und folglich, wenn sie rational sind, \emph{ganze rationale Zahlen}. Nun betrachten wir die größten unter den Werten von $m$, die in der Gleichung \Go{\Here-e-3-115-10}{(10), \S\,115} vorkommen; das sind
\[\begin{aligned}
m &= 4n, & x &= 1, & y &= 0, & k &= 1, \\
m &= 4n-1, & x &= 1, & y &= \pm 1, & k &= 2.
\end{aligned}\]

Es enthält hiernach $F_k(u,u)$\Sic{3x718} die beiden Faktoren $H_{4n}(u)$, $H_{4n-1}(u)^2$, und sonst lauter Faktoren $H_m(u)$, in denen $m<4n-1$ ist. Nehmen wir an, daß von den letzteren schon bewiesen sei, daß sie rationale Koeffizienten haben, so folgt, daß
\[H_{4n}(u)\, H_{4n-1}(u)^2 = \Phi(u)\]
rationale Koeffizienten hat, und man hat also, um $H_{4n-1}(u)$ zu finden, den größten gemeinschaftlichen Teiler von $\Phi(u)$ und $\Phi'(u)$ zu suchen, was durch rationale Rechnung geschieht. Damit ist aber auch $H_{4n}(u)$ auf rationalem Wege gefunden, und da $H_3(u)$ und $H_4(u)$ rationale Koeffizienten haben, so folgt allgemein:

VII. \emph{Die Klassenfunktionen $H_m(u)$ haben ganze rationale Zahlenkoeffizienten.}

\NextFolio{3}{428}\WSec{3}{118}{Komposition der quadratischen Formen.}{Komposition der quadratischen Formen.}
Da wir uns in der algebraischen Theorie der Klassengleichung auf die Theorie der Komposition der quadratischen Formen stützen müssen, so schicken wir darüber die folgenden Bemerkungen voraus:

Zwei primitive Formen $\varphi_1=(a_1,b_1,c_1)$, $\varphi_2=(a_2,b_2,c_2)$ der Diskriminante $-m$ heißen \emph{einhellig} (einig, concordantes), wenn $a_1,a_2,\tfrac{1}{2}(b_1+b_2)$ ohne gemeinschaftlichen Teiler sind; $\varphi_1$ und $\varphi_2$ sind also gewiß einhellig, wenn schon $a_1,a_2$ ohne gemeinsamen Teiler sind, und da man, wenn nur die Klassen $k_1,k_2$ von $\varphi_1,\varphi_2$ gegeben sind, $\varphi_1,\varphi_2$ in ihren Klassen immer so wählen kann, so folgt, daß man in irgend zwei Klassen (die auch identisch sein können), immer zwei einhellige Formen finden kann. Wenn also diese Voraussetzung zutrifft, so folgt aus
\[\tfrac{1}{4}(b_1^2-b_2^2) = \tfrac{1}{2}(b_1-b_2)\cdot\tfrac{1}{2}(b_1+b_2) = a_1c_1-a_2c_2,\]
daß $\tfrac{1}{2}(b_1-b_2)$ durch den größten gemeinschaftlichen Teiler $\delta$ von $a_1,a_2$ teilbar ist, und daraus, daß man die beiden Kongruenzen
\Weq{e-3-118-1}{1}{b' \equiv b_1 \pmod{2a_1}, \quad b' \equiv b_2 \pmod{2a_2}}
immer befriedigen kann.

Denn aus der ersten von ihnen folgt $b'=b_1+2\lambda a_1$, und man hat also $\lambda$ aus der Kongruenz
\[\tfrac{1}{2}(b_1-b_2) + a_1\lambda \equiv 0 \pmod{a_2}\]
zu bestimmen, die immer lösbar ist. Ist $\mu$ das kleinste gemeinschaftliche Vielfache von $a_1$ und $a_2$, also $a_1a_2=\mu\delta$, so kann $b'$ nach \Go{\Here-e-3-118-1}{(1)} noch durch $b=b'+2\mu h$ ersetzt werden, wenn $h$ eine beliebige ganze Zahl ist. Da nun $\tfrac{1}{4}(b_1^2+m)$ durch $a_1$, $\tfrac{1}{2}(b_2^2+m)$\Sic{3x719} durch $a_2$ teilbar ist,
so ist $\tfrac{1}{4}(b'^2+m)$ durch $\mu$ teilbar, und wenn wir $h$ aus der Kongruenz
\[\frac{b'^2+m}{4\mu} + b'h \equiv 0 \pmod{\delta}\]
bestimmen, die immer lösbar ist, da $b'$ nach Voraussetzung relativ prim zu $\delta$ ist, so wird $b^2+m=4a_1a_2c$ durch $4a_1a_2$ teilbar. Die zwei Klassen $k_1,k_2$ sind dann repräsentiert durch
\[\varphi_1=(a_1,b,a_2c), \quad \varphi_2=(a_2,b,a_1c),\]
und die Form
\[\varphi = \varphi_1\varphi_2 = (a_1a_2,b,c)\]
\NFolio{3}{429}ist aus $\varphi_1\varphi_2$ komponiert. Die Form $\varphi$ gehört in eine Klasse $k$, die aus $k_1,k_2$ \emph{komponiert} heißt.

Nehmen wir $\varphi=(a,b,c)$ so an, daß $a$ relativ prim zu $m$ ist, so ist auch $b$ relativ prim zu $a$ (wegen $m=4ac-b^2$). Ist $a=a_1a_2$, so sind auch $(a_1,b,ca_2)$, $(a_2,b,ca_1)$ \Example{38}einhellige primitive Formen, und man erhält die Komposition
\[(a,b,c) = (a_1,b,ca_2),\ (a_2,b,ca),
\Sic{3x720}\]
und durch wiederholte Anwendung dieses Satzes gelangt man zu dem Resultat:

I. \emph{Die Form $\varphi=(a,b,c)$ läßt sich, wenn $a$ relativ prim zu $m$ ist, aus solchen Formen zusammensetzen, deren erste Koeffizienten Primzahlen, nämlich die Primfaktoren von $a$ sind.}

Eine dieser Komponenten, etwa
\[(p,b,acp^{-1}),\]
läßt sich durch eine äquivalente Form $(p,b',c'p^g)$ ersetzen, deren dritter Koeffizient $c'p^g$ durch eine beliebig hohe Potenz von $p$ teilbar ist.

Um dies zu beweisen, brauchen wir für die Äquivalenz das Zeichen $\sim$, und haben
\[(p,b,cp^{g-1}) \sim (p,b+2\lambda p^g,c'p^g),\]
worin $c'$ wegen der Gleichheit der Diskriminanten aus
\[pc' = c+\lambda b+\lambda^2 p^g\]
zu bestimmen ist. Da nun $b$ durch $p$ nicht teilbar ist, so kann $\lambda$ aus der Kongruenz $c+\lambda b \equiv 0 \pmod{p}$ bestimmt werden, und $c'$ ergibt sich als ganze Zahl. Damit ist mit Rücksicht auf (I.) bewiesen:

II. \emph{Man kann in jeder Klasse $k$ von primitiven Formen der Diskriminante $D$ einen Repräsentanten $\varphi$ finden, der sich aus Formen}
\[P=(p,b,p^gc),\]
\emph{worin $p$ eine in $D$ nicht aufgehende Primzahl, und $g$ ein beliebiger Exponent ist, zusammensetzen läßt.}

Die Form $P$ läßt sich leicht mit sich selbst zusammensetzen, denn es ist im Sinne der Kompositionen, wenn $g>\nu$ ist:
\[(p^\nu,b,p^{g-\nu}c)(p,b,p^gc) = (p^{\nu+1},b,p^{g-\nu-1}c),\]
und folglich durch den Schluß von $\nu-1$ auf $\nu$:
\Weq{}{2}{P^\nu = (p^\nu,b,p^{g-\nu}c).}

\NFolio{3}{430}In der Kette der Kompositionen
\Weq{}{3}{P,\ P^2,\ P^3,\ \ldots}
kann eine Form vorkommen, die in die \emph{Hauptklasse} gehört, die also mit $(1,\,0,\,\tfrac14 m)$ oder $[1,\,1,\,\tfrac14(m+1)]$ äquivalent ist. Wenn dies bei $P^{\varepsilon}$ eintritt, so ist $p^{\varepsilon}$ durch die Hauptform darstellbar, und es gibt eine \emph{eigentliche} Darstellung
\Weq{e-3-118-4}{4}{4\,p^{\varepsilon} = y^2 - D\,x^2.}
Ist umgekehrt eine solche Darstellung möglich, so gibt es in der Hauptklasse eine Form $(p^{\varepsilon},\,b,\,c)$.

\emph{Ist $\varepsilon$ der kleinste positive Exponent, für den die Gleichung \Go{\Here-e-3-118-4}{(4)} eigentlich lösbar ist, so heißt $\varepsilon$ der Index von $p$, und $p$ gehört zum Exponenten $\varepsilon$.}

Ist
\Weq{e-3-118-5}{5}{P = (p,\,b,\,p^{\varepsilon-1}c),}
so ist
\[b^2 \equiv D \pmod{4\,p^{\varepsilon}},\]
und wenn diese Bedingung erfüllt ist, so ist in der Form $(p,\,b,\,c')$ der Diskriminante $D$ der dritte Koeffizient durch $p^{\varepsilon-1}$ teilbar. Die Form \Go{\Here-e-3-118-5}{(5)} bleibt erhalten, wenn wir $b$ durch irgend eine nach dem Modul $2\,p^{\varepsilon}$ kongruente Zahl $b'$ ersetzen. Ist also $a$ nicht durch $p$ teilbar und
\[\varphi = (a,\,B,\,C)\]
irgend eine mit $P$ einhellige Form der Diskriminante $D$, so lassen sich die beiden Kongruenzen
\[x \equiv b \pmod{2\,p^{\varepsilon}}, \quad x \equiv B \pmod{2\,a}\]
zugleich befriedigen, und wenn man dieses $x$ also an Stelle von $b$ und $B$ setzt, folgt:

III. \emph{Ist $l$ die Klasse von $P$ und $k$ eine beliebige Klasse der Diskriminante $D$, so kann man in $l$ und $k$ die Repräsentanten wählen}:
\Weq{}{6}{(p,\,b,\,a\,c\,p^{\varepsilon-1}),\quad (a,\,b,\,c\,p^{\varepsilon}),}
\emph{und in der komponierten Klasse $lk$ erhält man einen Repräsentanten}
\Weq{}{7}{(a\,p,\,b,\,p^{\varepsilon-1}c).}
\emph{Ist also}
\[\omega = \frac{-b+\sqrt{-m}}{2\,a}\]
\emph{eine Wurzel der Klasse $k$, so ist $\omega\colon p$ eine Wurzel der Klasse} $lk$.

\NextFolio{3}{431}\WSec{3}{119}{Die Diskriminante der Invariantengleichung.}{Die Diskriminante der Invariantengleichung.}
Wir stellen uns jetzt die Frage, wann eine Invariantengleichung
\Weq{e-3-119-1}{1}{F_p(v,\,u) = 0,}
worin $p$ eine Primzahl ist, für $u = j(\omega)$ zwei oder mehrere gleiche Wurzeln $v$ hat, oder wann unter den $p+1$ Größen
\Weq{e-3-119-2}{2}{j(p\,\omega),\quad j\!\left(\frac{\omega+c}{p}\right),\quad c = 0,\,1,\,\ldots,\,p-1}
zwei oder mehrere einander gleiche vorkommen. Dies findet dann und nur dann statt, wenn unter den $p+1$ Größen
\Weq{e-3-119-3}{3}{p\,\omega,\quad \frac{\omega+c}{p}}
zwei äquivalente vorkommen. Es muß also jedenfalls $\omega$ einer ganzzahligen quadratischen Gleichung mit negativer Diskriminante $D=-m$ genügen, die wir in der Form annehmen:
\Weq{e-3-119-4}{4}{A\,\omega^2 + B\,\omega + C = 0,\quad 4\,A\,C - B^2 = m > 0,}
worin $A,\,B,\,C$ ohne gemeinsamen Teiler sind.

Ersetzen wir $\omega$ durch eine äquivalente Zahl, also \Go{\Here-e-3-119-4}{(4)} durch eine äquivalente Gleichung, so werden die Größen \Go{\Here-e-3-119-2}{(2)} nur untereinander vertauscht. Die Frage nach der \emph{Anzahl} der gleichen Wurzeln von \Go{\Here-e-3-119-1}{(1)} wird also davon nicht berührt, und wir können daher annehmen, daß $A$ durch $p$ nicht teilbar sei. Ist nun zunächst $p\,\omega$ äquivalent mit $\dfrac{\omega+c}{p}$, so ist:
\Weq{}{5}{\frac{\omega+c}{p} = \frac{\gamma+\delta\,p\,\omega}{\alpha+\beta\,p\,\omega},\quad \alpha\,\delta-\beta\,\gamma = 1.}

Schreiben wir diese Gleichung so:
\Weq{}{6}{\beta\,p\,\omega^2 + (\alpha+\beta\,c\,p-\delta\,p^2)\,\omega + c\,\alpha-\gamma\,p = 0,}
so folgt durch Vergleichung mit \Go{\Here-e-3-119-4}{(4)} (da $A$ durch $p$ unteilbar sein sollte), daß $\alpha$ durch $p$ teilbar, also $=p\,\alpha'$ sein muß, und daß eine ganze Zahl $x$ existiert, die den Bedingungen genügt:
\Weq{}{7}{\beta = A\,x,\quad \alpha'+\beta\,c-\delta\,p = B\,x,\quad c\,\alpha'-\gamma = C\,x.}

Setzen wir noch
\Weq{}{8}{\alpha'-\beta\,c+\delta\,p = y,}
so folgt:
\Weq{}{9}{\begin{aligned}
2\,\alpha' &= B\,x+y,\\
2\,(\beta\,c-\delta\,p) &= B\,x-y.
\end{aligned}}
\NFolio{3}{432}und aus
\Weq{e-3-119-10}{10}{p\,\alpha'\,\delta-\beta\,\gamma = 1}
folgt sodann
\Weq{e-3-119-11}{11}{y^2+m\,x^2 = 4.}

Der Wert $x=0$ ist auszuschließen, weil sonst $\beta=0$ sein müßte, was der Gleichung \Go{\Here-e-3-119-10}{(10)} widerspricht, und wir können unbeschadet der Allgemeinheit $x$ positiv annehmen. Da überdies $m$ nach dem Modul 4 entweder $\equiv 0$ oder $\equiv 3$ sein muß, so bleiben zur Erfüllung von \Go{\Here-e-3-119-11}{(11)} nur folgende zwei Möglichkeiten übrig:
\[1.\quad m=3,\quad x=1,\quad y=\pm 1.\]

Da es für die Diskriminante $-3$ nur eine Formenklasse gibt, so können wir $A=1,\,B=1,\,C=1$ annehmen, d.\,h. für $\omega$ die imaginäre dritte Einheitswurzel $e^{\frac{2\pi i}{3}}$ setzen, und erhalten unter den Größen \Go{\Here-e-3-119-3}{(3)} drei äquivalente, indem wir $y=+1$ und $=-1$ annehmen:
\Weq{e-3-119-12}{12}{p\,\omega,\quad \frac{\omega}{p},\quad \frac{\omega+1}{p},}
wie auch aus den Gleichungen
\[\frac{\omega}{p} = \frac{-1}{p+p\,\omega}, \quad \frac{\omega+1}{p} = \frac{-1}{p\,\omega}\]
erkannt wird, aus denen die Äquivalenz der drei Größen \Go{\Here-e-3-119-12}{(12)} evident ist.
\[2.\quad m=4,\quad x=1,\quad y=0.\]

Weil es auch hier nur eine Formenklasse gibt, so können wir $B=0,\,A=C=1$, d.\,h. $\omega=i$ annehmen, und finden die zwei äquivalenten Werte:
\[p\,\omega,\quad \frac{\omega}{p},\]
wie auch aus der Gleichung
\[p\,\omega = \frac{-p}{\omega}\]
folgt.

Es seien ferner zwei der Werte \Go{\Here-e-3-119-3}{(3)}
\[\frac{\omega+c}{p}, \quad \frac{\omega+c'}{p}\]
äquivalent, so daß eine Gleichung besteht:
\Weq{}{13}{\frac{\omega+c}{p} = \frac{\gamma\,p+\delta\,(\omega+c')}{\alpha\,p+\beta\,(\omega+c')}, \quad \alpha\,\delta-\beta\,\gamma = 1,}
\NFolio{3}{433}oder
\Weq{}{14}{\beta\,\omega^2 + (\beta\,c'+\beta\,c+\alpha\,p-\delta\,p)\,\omega + \beta\,c\,c'+\alpha\,c\,p-\delta\,c'\,p-\gamma\,p^2 = 0,}
woraus durch Vergleichung mit \Go{\Here-e-3-119-4}{(4)}:
\Weq{e-3-119-15}{15}{\begin{aligned}
\beta &= A\,x,\\
\beta\,c'+\beta\,c+\alpha\,p-\delta\,p &= B\,x,\\
\beta\,c\,c'+\alpha\,c\,p-\delta\,c'\,p-\gamma\,p^2 &= C\,x,
\end{aligned}}
und wenn man wieder
\Weq{e-3-119-16}{16}{\beta\,c'-\beta\,c+\alpha\,p+\delta\,p = y}
setzt:
\Weq{e-3-119-17}{17}{\begin{aligned}
2\,(\beta\,c'+\alpha\,p) &= B\,x+y,\\
2\,(\beta\,c-\delta\,p) &= B\,x-y.
\end{aligned}}

Daraus
\Weq{e-3-119-18}{18}{y^2+m\,x^2 = 4\,p^2.}

Ist $x$ durch $p$ teilbar, so muß auch $y$ durch $p$ teilbar sein, und wir kommen durch Wegheben des Faktors $p^2$ auf die Gleichung \Go{\Here-e-3-119-11}{(11)} zurück, die, wie wir gesehen haben, nur für die Fälle $m=3$ und $m=4$ lösbar ist. Wir nehmen also weiter an, $x$ sei durch $p$ unteilbar.

Ist $m$ durch $p$ teilbar, so ist auch $y$ durch $p$ teilbar, $\beta$ ist nach \Go{\Here-e-3-119-15}{(15)} nicht durch $p$ teilbar. Dann aber folgt aus \Go{\Here-e-3-119-16}{(16)}: $c\equiv c' \pmod{p}$, und beide entsprechen also der nämlichen Wurzel von \Go{\Here-e-3-119-1}{(1)}.

Es gehe jetzt also $p$ weder in $x$ noch in $m$ auf. Dann geht es auch nicht in $y$ auf, und nach \Go{\Here-e-3-119-17}{(17)} werden $c$ und $c'$ aus den Kongruenzen
\Weq{}{19}{\beta\,c' \equiv \frac{B\,x+y}{2}, \quad \beta\,c \equiv \frac{B\,x-y}{2} \pmod{p}}
bestimmt, und wenn $c,\,c'$ bestimmt sind, ergeben sich aus \Go{\Here-e-3-119-17}{(17)} $\alpha$ und $\delta$ als \emph{ganze Zahlen}. Damit sind die beiden ersten Gleichungen \Go{\Here-e-3-119-15}{(15)} befriedigt, und $\gamma$ erhält man aus der letzten Gleichung \Go{\Here-e-3-119-15}{(15)} gleichfalls als ganze Zahl.

Es ist nämlich
\Weq{e-3-119-20}{20}{\gamma\,p^2 = \beta\,c\,c'+(\alpha\,c-\delta\,c')\,p-C\,x \equiv 0 \pmod{p^2}.}

Denn wir haben aus \Go{\Here-e-3-119-17}{(17)} und \Go{\Here-e-3-119-15}{(15)}
\[\begin{aligned}
\beta^2\,c\,c'+\beta\,(\alpha\,c-\delta\,c')\,p-\alpha\,\delta\,p^2-A\,C\,x^2
&= \beta\,[\beta\,c\,c'+(\alpha\,c-\delta\,c')\,p-C\,x]-\alpha\,\delta\,p^2\\
&= -\frac{y^2+m\,x^2}{4} = -p^2;
\end{aligned}\]
\NFolio{3}{434}folglich ist das zweite Glied von \Go{\Here-e-3-119-20}{(20)} durch $p^2$ teilbar, und wenn
man $\gamma p^2$ dafür einsetzt, so folgt
\[\alpha\delta - \beta\gamma = 1.\]

Wir kommen also zu dem Resultat:

IV. \emph{Die Invariantengleichung $F_p(v,u)$ hat immer dann
und nur dann mehrfache Wurzeln, wenn $u=j(\omega)$ ist, worin $\omega$
die Wurzel einer quadratischen Gleichung ist, deren Diskriminante
nicht durch $p$ teilbar ist, aber eine Lösung der Gleichung \Go{\Here-e-3-119-18}{(18)}
gestattet}.

Es gibt für ein gegebenes $p$ nur eine endliche Anzahl von
Werten $m$, die dieser Forderung entsprechen, da $m < 4p^2$ sein
muß. Die Werte $m=3$, $m=4$ sind darunter als spezielle
Fälle enthalten.

Da nach \Go{\Here-e-3-119-18}{(18)} $-m$ quadratischer Rest von $p$ ist, so ist $p$
durch eine Form der Diskriminante $-m$ darstellbar; $p^2$ ist aber
durch die \emph{Hauptform} einer Diskriminante darstellbar\Sic{3x721}. Die
Formenklasse, durch die $p$ darstellbar ist, ist also selbst entweder
die Hauptklasse oder sie gibt, mit sich selbst komponiert, die
Hauptklasse, ist also zweiseitig. Wir können das Theorem IV. also
auch folgendermaßen aussprechen:

V. \emph{Die Wurzeln der Diskriminante der Invariantengleichung
$F_p(v,u)$ sind die singulären Invarianten $j(\omega)$, worin $\omega$
die Wurzel einer quadratischen Gleichung von negativer Diskriminante
$D$ ist, für die die Primzahl $p$ den Index 1 oder 2 hat.}

\UnitStart{c-3-18}{3}{Abschnitt 18. Galoissche Gruppe der Klassengleichung.}{Band III, Abschnitt 18}
\NextFolio{3}{435}\ChapterHead{Achtzehnter Abschnitt.}{Galoissche Gruppe der Klassengleichung.}
\WSec{3}{120}{Relationen zwischen den Klasseninvarianten derselben Diskriminante.}{Relationen zwischen den Klasseninvarianten derselben Diskriminante.}
Es ist für die Folge eine Bezeichnung zweckmäßig, durch
die die Abhängigkeit der Klasseninvariante von der \emph{Formenklasse}
einfacher ausgedrückt wird. Wir setzen daher, wenn $k$ eine beliebige
primitive Klasse der Diskriminante $-m$ bedeutet, die
nach \Go{\Here-s-3-118}{\S\,118}, III. durch $(a, b, c p^{\varepsilon})$ repräsentiert wird:
\[(k) = j\left(\frac{-b + \sqrt{-m}}{2a}\right) = j(\omega).\]

Wenn eine oder mehrere der $(k)$ unter einem Funktionszeichen
auftreten, so werden wir die Klammern auch weglassen,
also z.\,B. $f(k, k', \ldots)$ für $f[(k), (k'), \ldots]$ schreiben.

Ist also
\Weq{}{1}{(k) = j(\omega),}
und $l$ eine durch $(p, b, a c p^{\varepsilon-1})$ repräsentierte Klasse, so ist nach
\Go{\Here-s-3-118}{\S\,118}, III.:
\Weq{}{2}{(lk) = j\left(\frac{\omega}{p}\right),}
und es genügen also die beiden Größen
\[u = (k), \quad v = (lk)\]
der Invariantengleichung
\Weq{e-3-120-3}{3}{F_p(v, u) = 0.}

Die Größe $v = (lk)$ ist aber außerdem eine Wurzel der
Klassengleichung
\Weq{e-3-120-4}{4}{H_m(v) = 0,}
und es ist zunächst festzustellen, wieviele Wurzeln die Gleichung
\Go{\Here-e-3-120-3}{(3)} mit \Go{\Here-e-3-120-4}{(4)} gemein hat.

\NFolio{3}{436}Die sämtlichen Wurzeln von \Go{\Here-e-3-120-3}{(3)} sind aber nach \Go{\Here-s-3-69}{\S\,69}:
\Weq{}{5}{j(p\omega), \quad j\left(\frac{\omega + \lambda}{p}\right),}
wenn $\lambda$ ein Restsystem nach dem Modul $p$ durchläuft. Die erste
von diesen gehört nicht zu den Wurzeln von \Go{\Here-e-3-120-4}{(4)}, denn $\omega' = p\omega$
genügt der Gleichung:
\[a\omega'^2 + p b \omega' + p^{\varepsilon+2} c = 0,\]
die primitiv und von der Diskriminante $-mp^2$ ist. Wenn wir aber
$p\omega' = \omega + \lambda$ setzen, so erhalten wir für $\omega'$ die Gleichung:
\Weq{}{6}{a p^2 \omega'^2 + p(b - 2a\lambda)\omega' + (a\lambda^2 - b\lambda + c p^{\varepsilon}) = 0,}
und diese Gleichungen sind ebenfalls von der Diskriminante
$-mp^2$. Es sind aber zwei darunter, die imprimitiv vom Teiler $p$
sind, nämlich die den Werten
\Weq{e-3-120-7}{7}{\lambda \equiv 0, \quad a\lambda - b \equiv 0 \pmod{p}}
entsprechen. Die erste ist die Wurzel der Form $(a p, b, c p^{\varepsilon-1})$, die
zweite die der Form
\[(a p, \; b - 2a\lambda, \; C),\]
und da $b - 2a\lambda \equiv b \pmod{2a}$ und [nach \Go{\Here-e-3-120-7}{(7)}] $\equiv -b \pmod{2p}$
ist, so ist diese Form komponiert aus $(a, b, c p^{\varepsilon})$ und $(p, -b, a c p^{\varepsilon-1})$,
die in die zu $l$ reziproke Klasse $l^{-1}$ gehört. Daraus ergibt sich:

I. \emph{Die Gleichungen \Go{\Here-e-3-120-3}{(3)} und \Go{\Here-e-3-120-4}{(4)} haben nur zwei Wurzeln
miteinander gemein, nämlich die Klasseninvarianten
$(lk)$ und $(l^{-1}k)$, und wenn die Klasse $l$
zweiseitig ist, so haben sie nur eine Wurzel
gemein.}

Setzt man also in \Go{\Here-e-3-120-3}{(3)} $u = (k)$, so ist der größte gemeinschaftliche
Teiler von \Go{\Here-e-3-120-3}{(3)} und \Go{\Here-e-3-120-4}{(4)} vom zweiten, und wenn $l$
zweiseitig ist, vom ersten Grade. Im ersteren Falle sind $(lk)$ und
$(l^{-1}k)$ die Wurzeln einer quadratischen Gleichung, deren Koeffizienten
rational von $u$ abhängen, und deren Form im übrigen
nur von der Klasse $l$, nicht von $k$ abhängig ist. Dem hiermit
bewiesenen können wir den Ausdruck geben:

II. \emph{Es ist}
\Weq{e-3-120-8}{8}{(lk) + (l^{-1}k) = f_l(k),}
\emph{oder, wenn $l$ zweiseitig ist,}
\Weq{}{9}{(lk) = f_l(k),}
\emph{worin $f_l(k)$ eine rationale Funktion von $(k)$ bedeutet,
deren rationale Zahlenkoeffizienten nur
von der Klasse $l$, nicht von der Klasse $k$ abhängen.}

\NFolio{3}{437}Wir betrachten nun die Reihe der Klasseninvarianten
\Weq{e-3-120-10}{10}{\ldots, (l^{-2}k), (l^{-1}k), (k), (lk), (l^2k), (l^3k), \ldots,}
die beliebig nach vorwärts und nach rückwärts fortgesetzt werden
kann. In dieser Reihe ist, wenn $l$ zum Exponenten $\varepsilon$ gehört,
$(l^{\nu}k)$ mit $(l^{\nu+\varepsilon}k)$ identisch, während alle zwischenliegenden
Glieder davon und untereinander verschieden sind. Ist $l$ zweiseitig, so
enthält die Reihe \Go{\Here-e-3-120-10}{(10)} nur zwei verschiedene Glieder, von denen
jedes durch das andere \emph{rational} ausdrückbar ist. Anderenfalls
schließen wir nach \Go{\Here-e-3-120-8}{(8)}, daß jedes Glied der Reihe \Go{\Here-e-3-120-10}{(10)} rational
ausdrückbar ist durch die beiden vorhergehenden (oder auch durch
die beiden folgenden) in der Form
\Weq{}{11}{(l^{\nu+1}k) = -(l^{\nu-1}k) + f_l(l^{\nu}k).}

Durch eine wiederholte Anwendung dieser Formel gelangt
man zu dem Satze, \emph{daß jedes Glied der Reihe \Go{\Here-e-3-120-10}{(10)} rational
ausgedrückt werden kann durch irgend zwei aufeinanderfolgende
Glieder derselben Reihe}.

\emph{Ist aber $l$ zweiseitig, so sind alle Glieder der Reihe
\Go{\Here-e-3-120-10}{(10)} rational durch eines ausdrückbar.}

\WSec{3}{121}{Trennung der entgegengesetzten Klassen.}{Trennung der entgegengesetzten Klassen.}
Es kommt nun darauf an, auch im Falle eines nicht zweiseitigen
$l$ die beiden Wurzeln der quadratischen Gleichung voneinander
zu trennen, was durch Adjunktion von $\sqrt{D}$ möglich ist.

Ist die Klasse $l$ nicht zweiseitig, so sind die beiden Klasseninvarianten
$(lk)$, $(l^{-1}k)$ voneinander verschieden und daher
(\Go{\Here-s-3-118}{\S\,118}, III.)
\[v = (lk) = j\left(\frac{\omega}{p}\right)\]
eine \emph{einfache Wurzel} der Transformationsgleichung
\[F_p(u, v) = 0\]
(\Go{\Here-s-3-119}{\S\,119}, V.). Setzen wir also
\Weq{}{1}{M = \left(\frac{\eta\left(\dfrac{\omega}{p}\right)}{\eta(\omega)}\right)^{24},}
so folgt nach \Go{\Here-s-3-72}{\S\,72}, daß $M$ \emph{rational} durch
\[j(\omega) \quad \text{und} \quad j\left(\frac{\omega}{p}\right),\]
\NFolio{3}{438}also \emph{rational} durch $(k)$ und $(lk)$ ausdrückbar ist, und aus \Go{\Here-s-3-72}{\S\,72}
ergibt sich, daß $M$ eine \emph{ganze algebraische Zahl} ist.

Diesen Satz wenden wir an auf je zwei aufeinanderfolgende
Glieder der Reihe (7)\Sic{3x722} und erhalten, wenn wir
\[\omega_1 = \frac{\omega}{p}, \quad \omega_2 = \frac{\omega_1}{p}, \quad \dotsc, \quad \omega_\varepsilon = \frac{\omega_{\varepsilon-1}}{p}\]
setzen, und wenn $\varphi$ eine durch die Klasse $l$ vollständig bestimmte
rationale Funktion bedeutet:
\Weq{}{2}{\begin{aligned}
M &= \left(\frac{\eta(\omega_1)}{\eta(\omega)}\right)^{24} &&= \varphi(k,\, lk), \\
M_1 &= \left(\frac{\eta(\omega_2)}{\eta(\omega_1)}\right)^{24} &&= \varphi(lk,\, l^2k), \\
&\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc \\
M_{\varepsilon-1} &= \left(\frac{\eta(\omega_\varepsilon)}{\eta(\omega_{\varepsilon-1})}\right)^{24} &&= \varphi(l^{\varepsilon-1}k,\, k).
\end{aligned}}

Durch Multiplikation aller dieser Gleichungen folgt:
\Weq{e-3-121-3}{3}{\left(\frac{\eta(\omega_\varepsilon)}{\eta(\omega)}\right)^{24} = \varphi(k,\, lk)\,\varphi(lk,\, l^2k)\,\dotsc\,\varphi(l^{\varepsilon-1}k,\, k).}

Nach \Go{\Here-s-3-120}{\S\,120} kann aber die rechte Seite dieser Gleichung als
rationale Funktion $\Phi(k, lk)$ von $(k)$ und $(lk)$ (mit rationalen Zahlkoeffizienten)
dargestellt werden.

Andererseits ist, da $l$ zum Exponenten $\varepsilon$ gehört, $l^\varepsilon$ mit der
Hauptform, also $l^\varepsilon k$ mit $k$ und $\omega_\varepsilon$ mit $\omega$ äquivalent, also besteht
eine Gleichung:
\Weq{e-3-121-4}{4}{\omega_\varepsilon = \frac{\gamma + \delta\,\omega}{\alpha + \beta\,\omega}, \quad \alpha\delta - \beta\gamma = 1,}
und es ist $\eta(\omega_\varepsilon) : \eta(\omega)$ nach \Go{\Here-s-3-38}{\S\,38} zu bestimmen. Genügt, wie
wir angenommen haben, $\omega$ der Gleichung
\Weq{e-3-121-5}{5}{a\,\omega^2 + b\,\omega + c\,p^\varepsilon = 0,}
so erhält man aus \Go{\Here-e-3-121-4}{(4)}, da $\omega_\varepsilon = \omega/p^\varepsilon$ ist:
\[\beta\,\omega^2 + (\alpha - p^\varepsilon\delta)\,\omega + \gamma\,p^\varepsilon = 0,
\Sic{3x723}\]
was durch Vergleichung mit \Go{\Here-e-3-121-5}{(5)} gibt
\[\beta = a\,x, \quad \alpha - p^\varepsilon\delta = b\,x, \quad \gamma = -c\,x,\]
und wenn man $\alpha + p^\varepsilon\delta = y$ setzt:
\Weq{e-3-121-6}{6}{\alpha = \frac{y + b\,x}{2}, \quad \beta = a\,x,}
\[\Tight p^\varepsilon\gamma = -c\,x, \quad p^\varepsilon\delta = \frac{y - b\,x}{2},
\Sic{3x724}\]

\NFolio{3}{439}also
\[4 p^\varepsilon = y^2 + m x^2.\]

Daraus sind $x$ und $y$ bis auf die Vorzeichen bestimmt, und $x$ kann positiv angenommen werden, und das Vorzeichen von $y$ ergibt sich aus der Kongruenz
\Weq{e-3-121-7}{7}{y \equiv b x \pmod{p^\varepsilon}.}

Betrachtet man dagegen die Komposition $l^{-1} k$, so hat man die Form $(a, b, c p^\varepsilon)$ mit $(p, -b, a c p^{\varepsilon - 1})$ zu komponieren; man bestimmt $b'$ aus den beiden Kongruenzen:
\[b' \equiv b \pmod{2a}, \qquad b' \equiv -b \pmod{2 p^\varepsilon},\]
und es ist alles ebenso durchzuführen, nur daß an Stelle von \Go{\Here-e-3-121-7}{(7)} der Kongruenz\Sic{3x725}
\Weq{}{8}{y \equiv -b x \pmod{p^\varepsilon}}
tritt, d.\,h. $y$ bekommt das entgegengesetzte Zeichen.

Nach \Go{\Here-e-3-121-5}{(5)} und \Go{\Here-e-3-121-6}{(6)} ist aber
\Weq{}{9}{\alpha + \beta\omega = \frac{y + (2 a \omega + b) x}{2} = \frac{y + \sqrt{-m}\, x}{2},}
worin, wenn $a$ und $x$ und folglich $\beta$ positiv angenommen sind, $\sqrt{-m}$ positiv imaginär zu nehmen ist.

Es ist aber nach \Go{\Here-e-3-38-4}{\S\,38, (4)}
\[\left( \frac{\eta(\omega_\varepsilon)}{\eta(\omega)} \right)^{24} = \left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12},\]
und folglich erhält man nach \Go{\Here-e-3-121-3}{(3)}
\Weq{e-3-121-10}{10}{\Phi(k, lk) = \left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12}.}

Auf die gleiche Weise ergibt sich wegen (16)\Sic{3x726}:
\Weq{}{11}{\Phi(k, l^{-1}k) = \left( \frac{y - \sqrt{-m}\, x}{2} \right)^{12},}
und die Gleichung \Go{\Here-e-3-121-10}{(10)} ist daher \emph{nicht erfüllt}, wenn $(lk)$ durch $(l^{-1}k)$ ersetzt wird, außer wenn
\Weq{e-3-121-12}{12}{\left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12} = \left( \frac{y - \sqrt{-m}\, x}{2} \right)^{12}}
ist.

Dies ist aber nicht möglich, wenn, wie wir angenommen haben, $p$ nicht in $m$ aufgeht. Denn zerlegt man $p$ im Körper $\Omega = \mathfrak{R}(\sqrt{D})$ in die zwei voneinander verschiedenen konjugierten Primideale $\mathfrak{p}, \mathfrak{p}'$, so geht das eine in $\frac{1}{2}(y + \sqrt{-m}\, x)$, das andere
\NFolio{3}{440}in $\frac{1}{2}(y - \sqrt{-m}\, x)$ auf, und diese beiden Größen müssen also relativ prim sein. Folglich kann die Gleichung \Go{\Here-e-3-121-12}{(12)} nicht bestehen.

Die quadratische Gleichung, deren beide Wurzeln $(lk)$, $(l^{-1}k)$ sind, hat also mit (18)\Sic{3x727}
nur \emph{eine} Wurzel gemein, und daraus ergibt sich der wichtige Satz:

III. \emph{Nach Adjunktion von $\sqrt{D}$ ist $(lk)$ rational ausdrückbar durch $(k)$ in der Form}:
\Weq{e-3-121-13}{13}{(lk) = f_l(k, \sqrt{D}),}
\emph{wo $f_l$ eine rationale Funktion ist, deren Form durch die Klasse $l$ allein bestimmt ist.}

Die Änderung des Zeichens von $\sqrt{D}$ hat den Erfolg, daß $(lk)$ in $(l^{-1}k)$ übergeht, also:
\[f_l(k, \sqrt{D}) = f_{l^{-1}}(k, -\sqrt{D}).\]

Ist $l$ zweiseitig, so gilt nach I. dieselbe Formel, nur daß $\sqrt{D}$ in $f_l$ dann nicht vorkommt.

Ist $l'$ eine zweite Klasse von derselben Beschaffenheit wie $l$, so kann man die Formel \Go{\Here-e-3-121-13}{(13)} auf $l'k$ anwenden und erhält:
\[(l\, l' k) = f_l(l' k, \sqrt{D}),\]
was mit Anwendung von
\[(l' k) = f_{l'}(k, \sqrt{D})\]
in eine Gleichung der Form:
\[(l\, l' k) = f_{l l'}(k, \sqrt{D})\]
übergeht. Da man auf der linken Seite $l$ mit $l'$ vertauschen kann, so folgt
\[f_{l l'}(k, \sqrt{D}) = f_{l' l}(k, \sqrt{D}),\]
so daß $f_{l l'}$ nur von der zusammengesetzten Klasse $l l'$ abhängt. Ebenso läßt sich ableiten
\[(l\, l'\, l'' k) = f_{l l' l''}(k, \sqrt{-m}),\]
und da nach \Go{\Here-s-3-118}{\S\,118}, II. jede beliebige Klasse $s$ der Diskriminante $D$ aus solchen Klassen $l$ zusammensetzbar ist, so ist die Formel \Go{\Here-e-3-121-13}{(13)} nebst den daraus gezogenen Folgerungen nicht mehr an die über $l$ gemachte besondere Voraussetzung gebunden, daß der erste Koeffizient eine Primzahl sei.

\emph{Wir haben also, wenn $s, k$ zwei beliebige Klassen der Diskriminante $D$ bedeuten, die Formeln:}
\Weq{e-3-121-14}{14}{(sk) = f_s(k, \sqrt{D}),}
\Weq{e-3-121-15}{15}{\Tight (s^{-1}k) = f_s(k, -\sqrt{D}).}

\NFolio{3}{441}Ist $k$ die Hauptklasse, so ist
\[2\omega = \sqrt{D} \text{ oder } 2\omega = -1+\sqrt{D},\]
und da $\sqrt{D}$ rein imaginär ist, so ist $k=j(\omega)$\Sic{3x728} nach \Go{\Here-e-3-69-4}{\S\,69 (4)} \emph{reell}.
Demnach ergibt sich aus \Go{\Here-e-3-121-14}{(14)} und \Go{\Here-e-3-121-15}{(15)}, da jetzt $(sk)=(s)$ wird:

\emph{Die Invarianten entgegengesetzter Klassen sind konjugiert imaginär, die Invarianten zweiseitiger Klassen sind reell.}

Kehren wir zu einer beliebigen Klasse $k$ zurück und setzen in der Formel \Go{\Here-e-3-121-15}{(15)} $sk$ an Stelle von $k$, so folgt:
\Weq{}{16}{(k) = f_s(sk, -\sqrt{D}),}
oder, indem man $sk=k'$ setzt und $f$ für $f_s$ schreibt, nach (21)\Sic{3x729}
\Weq{}{17}{\begin{aligned} (k') &= f(k, \sqrt{D}),\\ (k) &= f(k', -\sqrt{D}), \end{aligned}}
worin nun $k, k'$ irgend zwei Klassen der Determinante $D$ sein können.

Hiernach sind wir imstande, die Galoissche Gruppe der Klassengleichung, oder zunächst wenigstens eine Gruppe von Permutationen zu bestimmen, in der die Gruppe der Klassengleichung als Teiler enthalten ist.

Nehmen wir zunächst an, es sei die $\sqrt{D}$ dem Rationalitätsbereich der rationalen Zahlen adjungiert, und wenn $(k), (k'), (k'')\ldots$ die sämtlichen Klasseninvarianten der Diskriminante $D$ bedeuten,
\[R(k, k', k'', \ldots)\]
irgend eine rationale Funktion dieser Größen. Nach unserem Satze läßt sich diese Funktion rational ausdrücken durch eine der Größen $(k)$, also etwa:
\[R(k, k', k'', \ldots) = R'(k).\]

Bedeutet ferner $(s)$ eine beliebige Klasseninvariante der Diskriminante $D$, und hat die Funktion $R$ die Eigenschaft, durch die sämtlichen $h$ Permutationen
\[\begin{pmatrix} k, & k', & k'', & \ldots \\ sk, & sk', & sk'', & \ldots \end{pmatrix},\]
deren Gesamtheit wir mit $\mathfrak{S}$ bezeichnen wollen, ungeändert zu bleiben, so ist $R'(k)=R'(sk)$, und daher \emph{rational ausdrückbar}.

\emph{Die Galoissche Gruppe der Klassengleichung nach Adjunktion von $\sqrt{D}$ ist also in dem System} $\mathfrak{S}$ enthalten,
\NFolio{3}{442}\emph{und da $\mathfrak{S}$ eine Abelsche Gruppe ist, so ist die Klassengleichung eine Abelsche.}

Nehmen wir an, die Funktion $R$ habe reelle (rationale) Koeffizienten, so wird gleichwohl ihr rationaler Ausdruck die Form $a+b\sqrt{D}$ haben, worin $a, b$ rationale Zahlen sind. Der imaginäre Teil wird dann und nur dann wegfallen, wenn $R$ auch durch die Vertauschung sämtlicher Klassen $k, k', k'', \ldots$ mit ihren entgegengesetzten ungeändert bleibt. Daraus folgt, daß ohne Adjunktion von $\sqrt{D}$ die Galoissche Gruppe der Klassengleichung enthalten ist in dem System von $2h$ Permutationen, die man erhält, wenn man in $\mathfrak{S}$ jede Klasse in ihre entgegengesetzte verwandelt. Nur in dem besonderen Falle, in dem alle Klassen zweiseitig sind (der nur für eine endliche Anzahl von Determinanten stattfindet), ist dies letztere System mit $\mathfrak{S}$ identisch, und die Klassengleichung ist ohne Adjunktion von $\sqrt{D}$ eine Abelsche.

Der algebraische Körper, der aus den rationalen Funktionen einer Klasseninvariante gebildet ist, ist daher, von dem zuletzt erwähnten Ausnahmefall abgesehen, kein \emph{Normalkörper}, sondern ist von seinen konjugierten Körpern verschieden. Dagegen erhält man einen Normalkörper, wenn man die Quadratwurzel $\sqrt{D}$ dem Körper der Klasseninvarianten adjungiert. Denn jede rationale Funktion sämtlicher Wurzeln der Gleichung kann durch eine von ihnen und $\sqrt{D}$ rational ausgedrückt werden.

\WSec{3}{122}{Irreducibilität.}{Irreducibilität.}
Wir betrachten jetzt den algebraischen Zahlkörper
\Weq{}{1}{\mathfrak{K} = \mathfrak{R}(k, \sqrt{D}),}
der aus einer Klasseninvariante $(k)$ der Diskriminante $D$ und $\sqrt{D}$ zusammengesetzt ist; in diesem Körper sind nach dem vorigen Paragraphen \emph{alle} zu derselben Diskriminante gehörenden Klasseninvarianten $(k), (k'), (k''), \ldots$ enthalten. Diesen Körper nennen wir den \Example{81}\emph{Klassenkörper} der Diskriminante $D$. Den quadratischen Körper $\mathfrak{R}(\sqrt{D})$ bezeichnen wir wie bisher mit $\Omega$, der, wenn $D=Q^2\Delta$ und $\Delta$ der Stamm von $D$ ist, mit $\mathfrak{R}(\sqrt{\Delta})$ identisch ist.
$h$ sei die \emph{Klassenzahl} der Diskriminante $D$.

1. Es sei $(k)$ irgend eine der $h$ Klassenvarianten\Sic{3x730} und
\Weq{e-3-122-2}{2}{\Phi(k) = (k)^\nu + \alpha_1(k)^{\nu-1} + \alpha_2(k)^{\nu-2}\cdots + \alpha_\nu = 0}
die Gleichung niedrigsten Grades in $\Omega$, deren Wurzel $(k)$ ist. Da $(k)$ eine ganze Zahl ist, so müssen auch die $\alpha_i$ ganze Zahlen
\NFolio{3}{443}des Körpers $\Omega$ sein (Bd.~II, \Go{\Here-s-2-133}{\S\,149}). Es ist dann, wenn $t$ eine Variable bedeutet, $\Phi(t)$ ein Divisor der Klassenfunktion $H_m(t)$, und folglich ist auch die Diskriminante von $\Phi(t)$ ein Teiler der Diskriminante von $H_m(t)$.

Ist $\zeta$ eine beliebige ganze Zahl des Körpers $\mathfrak{K}$, so ist die Relativspur in bezug auf $\Omega$ (Bd.~II, \Go{\Here-s-2-159}{\S\,175}):
\[\mathfrak{S}\left(\frac{\zeta}{t-(k)}\,\Phi(t)\right) = \varphi(t)\]
eine ganze Funktion von $t$, höchstens vom Grade $\nu-1$, deren Koeffizienten \emph{ganze Zahlen} von $\Omega$ sind. Lassen wir also $t$ in $(k)$ übergehen, so folgt:
\Weq{e-3-122-3}{3}{\zeta = \frac{\varphi(k)}{\Phi'(k)},}
und daraus:
\Weq{e-3-122-4}{4}{b\zeta = \beta_0 + \beta_1(k) + \beta_2(k)^2 + \cdots + \beta_{\nu-1}(k)^{\nu-1},}
worin $\beta_0,\Br  \beta_1,\Br  \ldots,\Br  \beta_{\nu-1}$ \emph{ganze Zahlen} in $\Omega$ sind, und $b$ eine ganze rationale Zahl bedeutet, für die man die Diskriminante der Gleichung \Go{\Here-e-3-122-2}{(2)}:
\[b = N[\Phi'(k)]\]
nehmen kann. Die Körperdiskriminante geht dann in $b$ auf, und \emph{keine der in $b$ nicht aufgehenden Primzahlen ist in $\Omega$ oder in $\mathfrak{K}$ durch das Quadrat eines Primideals teilbar} (Bd.~II, \Go{\Here-s-2-158}{\S\,174}). Die Zahl $b$ hängt nicht von der besonderen Zahl $\zeta$ ab.

Eine ganze Zahl $\zeta$ ist nur auf eine Weise in der Form \Go{\Here-e-3-122-4}{(4)} darstellbar, weil sonst $(k)$ einer Gleichung von niedrigerem als dem $\nu$ten Grade genügen würde, was der Voraussetzung widerspricht; \emph{und daraus folgt, daß $\zeta$ nur dann durch eine ganze Zahl $\alpha$ des Körpers $\Omega$ teilbar ist, wenn alle Koeffizienten $\beta_0,\Br  \beta_1,\Br  \ldots,\Br  \beta_{\nu-1}$ durch $\alpha$ teilbar sind.} Denn stellt man $\zeta/\alpha$ in der Form \Go{\Here-e-3-122-4}{(4)} dar, so müssen die Koeffizienten in dieser Darstellung ebenfalls ganze Zahlen sein.

Ersetzen wir $(k)$ in \Go{\Here-e-3-122-3}{(3)} durch eine andere Wurzel der Gleichung \Go{\Here-e-3-122-2}{(2)}, so geht $\zeta$ in einen konjugierten Wert über, der ebenfalls eine ganze Zahl ist.

2. Nach dem Fermatschen Satze ist für jede beliebige Primzahl $p$, wenn $a$ eine ganze rationale Zahl bedeutet:
\Weq{e-3-122-5}{5}{a^p \equiv a \pmod{p}.}

\NFolio{3}{444}Ferner ist, wenn $p$ nicht in $2D$ aufgeht, nach \Go{\Here-s-3-85}{\S\,85}
\[D^{\frac{p-1}{2}} \equiv (D, p) \pmod{p},\]
also:
\Weq{e-3-122-6}{6}{\sqrt{D}^p \equiv (D, p)\sqrt{D} \pmod{p}.}

Bezeichnet daher $\alpha$ wie oben eine ganze Zahl des Körpers $\Omega$:
\[\alpha = \frac{x + y\sqrt{\Delta}}{2},\]
also, wenn man mit $2Q$ multipliziert, $x$ für $Qx$ schreibt und mit $\alpha'$ die zu $\alpha$ konjugierte Zahl bezeichnet:
\[2Q\alpha = x + y\sqrt{D}, \quad 2Q\alpha' = x - y\sqrt{D},\]
und daraus folgt nach dem Fermatschen Satze und nach \Go{\Here-e-3-122-6}{(6)}:
\Weq{e-3-122-7}{7}{\begin{aligned} \alpha^p &\equiv \alpha, & (D,p) &= +1,\\ \alpha^p &\equiv \alpha', & (D,p) &= -1, \end{aligned} \pmod{p}.}

Daraus folgt nun, wenn $f(k, \sqrt{-m})$ irgend eine Zahl von der Form \Go{\Here-e-3-122-4}{(4)} ist, mit Anwendung des polynomischen Lehrsatzes:
\Weq{}{8}{\begin{aligned} f(k,\sqrt{D})^p &\equiv f(k^p, \sqrt{D}), & (D,p) &= +1,\\ f(k,\sqrt{D})^p &\equiv f(k^p, -\sqrt{D}), & (D,p) &= -1, \end{aligned} \pmod{p},}
worin $k^p$ für $(k)^p$ steht, also die Bedeutung einer wirklichen Potenz hat.

3. Wenn $\mathfrak{P}$ ein in $p$ aufgehendes Primideal in $\mathfrak{K}$ ist, so ist die Norm von $\mathfrak{P}$ eine Potenz von $p$:
\Weq{}{9}{N(\mathfrak{P}) = p^f.}

Der Exponent $f$ ist der \emph{Grad} des Primideals $\mathfrak{P}$. Für jede beliebige ganze Zahl $\zeta$ des Körpers $\mathfrak{K}$ ist
\Weq{}{10}{\zeta^{N(\mathfrak{P})} \equiv \zeta \pmod{\mathfrak{P}},}
und wenn umgekehrt $p^f$ die niedrigste Potenz von $p$ ist, bei der die Kongruenz
\Weq{}{11}{\zeta^{p^f} \equiv \zeta \pmod{\mathfrak{P}}}
durch \emph{jede} Zahl $\zeta$ befriedigt wird, so ist $f$ der Grad des Ideals $\mathfrak{P}$ (Bd.~II, \Go{\Here-s-2-150}{\S\,167}).

Es sind nun die Grade der Primideale zu ermitteln, die in der Primzahl $p$ enthalten sind.

Da $p$ nicht in der Grundzahl des Körpers $\mathfrak{K}$ aufgeht, so ist $p$ nicht durch das Quadrat eines Primideals teilbar.

\NFolio{3}{445}4. Bedeuten $(k), (k'), \ldots, (k^{(h-1)})$ die sämtlichen Wurzeln der
Gleichung
\[H_m(u) = 0,\]
so ist für ein variables $t$
\[H_m(t) = [t - (k)] [t - (k')] \ldots [t - (k^{(h-1)})],\]
und diese Funktion hat ganze rationale Koeffizienten. Es ist
also nach \Go{\Here-e-3-122-5}{(5)}:
\[[H_m(t)]^p \equiv H_m(t^p) \pmod{p},\]
also, wenn wir $t = (k)$ setzen:
\[[(k)^p - (k)] [(k)^p - (k')] \ldots [(k)^p - (k^{(h-1)})] \equiv 0 \pmod{p}.\]

Bedeutet also $\mathfrak P$ ein in $p$ aufgehendes Primideal in $\mathfrak K$, so muß
wenigstens einer der Faktoren der linken Seite durch $\mathfrak P$ teilbar
sein, und daraus folgt eine Kongruenz
\Weq{e-3-122-12}{12}{(k)^p \equiv (k') \pmod{\mathfrak P},}
worin $(k')$ irgend eine der Klasseninvarianten ist, die auch mit
$(k)$ identisch sein kann.

5. Ist zunächst
\[(D, p) = -1,\]
so kann $\mathfrak P$ jedenfalls nicht vom ersten Grade sein, weil ja schon
\Weq{e-3-122-13}{13}{\begin{aligned}
\sqrt{D}^p &\equiv -\sqrt{D}\\
\sqrt{D}^{p^2} &\equiv \sqrt{D}
\end{aligned} \pmod{\mathfrak P}}
ist. Ist aber in \Go{\Here-e-3-122-12}{(12)} (nach \Go{\Here-s-3-121}{\S\,121})
\[(k') = f(k, \sqrt{D}), \quad k = f(k', -\sqrt{D}),
\Sic{3x731}\]
so folgt aus \Go{\Here-e-3-122-13}{(13)}
\[(k')^p \equiv f(k^p, -\sqrt{D}) \equiv f(k', -\sqrt{D}) \equiv k,\]
\[\Tight (k)^{p^2} \equiv k \pmod{\mathfrak P},\]
und mithin ist für alle ganze Zahlen $\zeta$ des Körpers $\mathfrak K$
\Weq{e-3-122-14}{14}{\zeta^{p^2} \equiv \zeta \pmod{\mathfrak P},}
und $\mathfrak P$ ist vom \emph{zweiten} Grade.

6. Ist zweitens
\[(D, p) = +1,\]
so gibt es, wie in \Go{\Here-s-3-118}{\S\,118} bewiesen ist, zwei entgegengesetzte Klassen
$l, l^{-1}$ (die, wenn $l$ zweiseitig ist, miteinander identisch sind), die
durch Formen mit dem ersten Koeffizienten $p$ repräsentiert
werden können, und wenn $(k)$ eine beliebige Klasseninvariante
ist, so ist nach \Go{\Here-s-3-120}{\S\,120} die Invariantengleichung für den Transformationsgrad $p$:
\Weq{}{15}{F_p(u, v) = 0}
\NFolio{3}{446}befriedigt für
\[u = (k), \quad v = (lk) \quad \text{und} \quad v = (l^{-1}k).\]

Nach dem, was am Schlusse des \Go{\Here-s-3-69}{\S\,69} bewiesen ist [Formel
\Go{\Here-e-3-69-32}{(32)}], folgt aber hieraus die Kongruenz
\Weq{e-3-122-16}{16}{[(k)^p - (lk)] [(lk)^p - (k)] \equiv 0 \pmod{p}.}

Wenn nun $\mathfrak P$ ein in $p$ aufgehendes Primideal ist, so muß
einer der beiden Faktoren auf der linken Seite von \Go{\Here-e-3-122-17}{(17)}\Sic{3x732}
durch $\mathfrak P$
teilbar sein. Welche der beiden hiernach möglichen Annahmen
wir weiter verfolgen, ist gleichgültig, da die eine in die andere
übergeht, wenn $k$ mit $l^{-1}k$ und $l$ mit $l^{-1}$ vertauscht wird. Sei
also
\Weq{e-3-122-17}{17}{(k)^p \equiv (lk) \pmod{\mathfrak P}.}

Wenn die Kongruenz \Go{\Here-e-3-122-17}{(17)} für irgend einen der konjugierten
Werte $(k)$ befriedigt ist, so gilt sie auch für jeden anderen.
Denn es ist nach \Go{\Here-s-3-121}{\S\,121}:
\[(k') = f(k, \sqrt{D}), \quad (lk') = f(lk, \sqrt{D}),\]
also
\[(k')^p \equiv f(k^p, \sqrt{D}) \equiv f(lk, \sqrt{D}) \equiv (lk') \pmod{\mathfrak P}.\]

Es folgt also aus \Go{\Here-e-3-122-14}{(14)}\Sic{3x733},
wenn man $k$ durch $l^{-1}k$ ersetzt:
\Weq{}{18}{(l^{-1}k)^p \equiv (k) \pmod{\mathfrak P},}
d.\,h. je nachdem für $l$ die eine oder die andere der beiden zu $p$
gehörigen Klassen $l$ gesetzt wird, ist der eine oder der andere
Faktor von \Go{\Here-e-3-122-16}{(16)} durch $\mathfrak P$ teilbar.

Durch wiederholte Anwendung von \Go{\Here-e-3-122-17}{(17)} ergibt sich für jeden
beliebigen positiven Exponenten $\pi$
\Weq{e-3-122-19}{19}{(k)^{p^\pi} \equiv (l^\pi k) \pmod{\mathfrak P}}
(Schluß von $\pi$ auf $\pi + 1$).

Wenn nun $l$ zum Exponenten $\varepsilon$ gehört, oder $\varepsilon$ der Index von
$p$ ist, so ist nach \Go{\Here-e-3-122-19}{(19)}:
\Weq{e-3-122-20}{20}{(k)^{p^\varepsilon} \equiv (k) \pmod{\mathfrak P},}
und $p^\varepsilon$ ist die \emph{niedrigste Potenz} von $p$, die dieser Bedingung
genügt. Denn wenn noch eine niedrigere Potenz von $p$ die Kongruenz \Go{\Here-e-3-122-19}{(19)} erfüllt\Sic{3x734},
so folgt aus \Go{\Here-e-3-122-20}{(20)}, daß zwei \emph{verschiedene}
Klasseninvarianten $(k)$, $(k')$ nach dem Modul $\mathfrak P$ kongruent sind.
Es wäre also ihre Differenz $(k) - (k')$ durch $\mathfrak P$ und mithin die
Diskriminante von $H_m$ durch $p$ teilbar, gegen die Voraussetzung.

\NFolio{3}{447}Daraus ergibt sich nun wieder nach \Go{\Here-e-3-122-7}{(7)}, daß die Kongruenz
\Weq{}{21}{\zeta^{p^\varepsilon} \equiv \zeta \pmod{\mathfrak P}}
für jede ganze Zahl $\zeta$ in $\mathfrak K$ erfüllt ist und daraus also der Satz:

\emph{Eine Primzahl $p$ zerfällt im Körper $\mathfrak K$ in lauter voneinander verschiedene Primideale, deren Grad gleich dem Index von} $p$ ist.

Wir wollen noch beweisen, daß es unter den verschiedenen
in $p$ aufgehenden Primidealen $\mathfrak P$ immer eines gibt, für welches
von den beiden aus \Go{\Here-e-3-122-16}{(16)} folgenden Kongruenzen die Kongruenz
\Go{\Here-e-3-122-17}{(17)} besteht.

Dazu bemerken wir: Wenn wir die sämtlichen Zahlen des
Körpers $\mathfrak K$ in die konjugiert imaginären verwandeln, indem wir
$\sqrt{D}$ mit $-\sqrt{D}$ und jede Klasseninvariante $(k)$ mit der entgegengesetzten $(k^{-1})$ vertauschen, so gehen die sämtlichen Zahlen eines
Ideals $\mathfrak A$ in die Zahlen eines konjugiert imaginären Ideals $\mathfrak A'$
über, das auch mit $\mathfrak A$ identisch sein kann, und die Norm des
Ideals $\mathfrak A$ ist gleich der Norm des Ideals $\mathfrak A'$. Ist $\mathfrak A$ ein Primideal,
so ist auch $\mathfrak A'$ ein Primideal.

Ist nun die Kongruenz \Go{\Here-e-3-122-17}{(17)} nicht erfüllt, so muß nach \Go{\Here-e-3-122-16}{(16)}
\[(lk)^p \equiv (k) \pmod{\mathfrak P}\]
sein, und auch diese Kongruenz bleibt bestehen, wenn $k$ durch
eine andere Klasse $k'$ ersetzt wird. Setzen wir also $l^{-1}k^{-1}$ an
Stelle von $k$, so folgt:
\[(k^{-1})^p \equiv (l^{-1}k^{-1}) \pmod{\mathfrak P}.\]

Da also $(k^{-1})^p - (l^{-1}k^{-1})$ eine Zahl in $\mathfrak P$ ist, so ist $(k)^p - (lk)$
in dem zu $\mathfrak P$ konjugierten Ideal $\mathfrak P'$ enthalten, und es ist
\[(k)^p \equiv (lk) \pmod{\mathfrak P'},\]
was aus \Go{\Here-e-3-122-17}{(17)} durch Vertauschung von $\mathfrak P$ mit $\mathfrak P'$ hervorgeht.

7. Aus diesen Sätzen ist die Irreducibilität der Klassengleichung auch nach Adjunktion von $\sqrt{D}$ eine einfache Folge.

Sind $k, k'$ zwei beliebige Klassen der Diskriminante $D$, so
können wir $k'$ nach \Go{\Here-s-3-118}{\S\,118} in der Weise zusammensetzen:
\[k' = k l l' l'' \ldots,\]
daß durch die Klassen $l, l', l'', \ldots$ die Primzahlen $p, p', p'', \ldots$
darstellbar sind. Nach dem, was soeben bewiesen ist, können
wir also die Primteiler $\mathfrak P,\Br  \mathfrak P',\Br  \mathfrak P''$ dieser Primzahlen so wählen, daß
\Weq{e-3-122-22}{22}{\Folio{3}{448}\begin{aligned}
(k)^p &\equiv (kl) & & \pmod{\mathfrak P},\\
(kl)^{p'} &\equiv (kll') & & \pmod{\mathfrak P'},\\
(kll')^{p''} &\equiv (kll'l'') & & \pmod{\mathfrak P''}
\end{aligned}}
\[\Tight \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\]

Nehmen wir jetzt an, es zerfalle die Klassengleichung, es sei
also für ein variables $t$
\[H_m(t) = H_1(t) H_2(t),\]
so können wir, da $k, k'$ beliebige Klassen waren, $(k)$ unter den
Wurzeln von $H_1(t)$, $(k')$ unter denen von $H_2(t)$ wählen. In der
Kette \Go{\Here-e-3-122-22}{(22)} gehört also das Anfangsglied $(k)$ zu den Wurzeln $(k_1)$
von $H_1(t)$ und das Endglied $(k')$ zu den Wurzeln $(k_2)$ von $H_2(t)$.
Da mindestens an einer Stelle der Kette \Go{\Here-e-3-122-22}{(22)} der Übergang von
den Wurzeln des einen Faktors zu denen des anderen stattfinden
muß, so gibt es ein Paar von Wurzeln $(k_1), (k_2)$, das für irgend
eine Primzahl $p$ und ein darin aufgehendes Primideal $\mathfrak P$ der
Kongruenz
\[(k_1)^p \equiv (k_2) \pmod{\mathfrak P}\]
genügt. Da nun $H_1(k_1) = 0$ ist, so folgt durch den oft angewandten Schluß
\[H_1(k_1)^p \equiv H_1(k_1^p) \equiv H_1(k_2) \equiv 0 \pmod{\mathfrak P}.\]

Da nun
\[H_1(k_2) = \prod\limits^{k_1} [(k_2) - (k_1)]\]
ist, so muß eine der Differenzen $(k_2) - (k_1)$ durch $\mathfrak P$ teilbar sein,
was nicht möglich ist, da $p$ nicht in der Diskriminante von $H$
aufgeht.

\emph{Damit ist die Irreducibilität der Klassengleichung bewiesen; der Grad des} Körpers $\mathfrak K$ \emph{ist gleich
dem Doppelten der Klassenzahl $h$ festgestellt, und
die \Go{\Here-s-3-121}{im vorigen Paragraphen} gefundene Gruppe $\mathfrak S$
ist als die wahre Gruppe der Klassengleichung erkannt}.

8. Hiernach können wir alle Primzahlen $p$, \emph{abgesehen
von einer endlichen Anzahl von Ausnahmen} (die in $2D$
oder der Diskriminante von $H$ aufgehen) in ihre Primfaktoren
im Körper $\mathfrak K$ zerlegen.

Ist $(D, p) = +1$, so zerfällt $p$ und Körper\Sic{3x735} $\Omega$
in zwei konjugierte Primideale ersten Grades. Ist $p$ vom Index $\varepsilon$, so ist
jedes in $p$ aufgehende Primideal $\mathfrak p$ vom Grade $\varepsilon$. Ist also
\[p = \mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_r,\]
\NFolio{3}{449}so ist wegen 5. $N(p) = p^{2h}$\Sic{3x736}, und folglich
\[2h = r\varepsilon.\]

Die Anzahl der Primfaktoren, in die $p$ im Körper $\mathfrak{K}$ zerfällt,
ist also gleich $2h/\varepsilon$.

Ist ferner $(D, p) = -1$, so sind die Primfaktoren von $p$ vom zweiten Grade, und ihre Anzahl ist also $= h$.

9. Eine interessante Folgerung ziehen wir noch aus diesen Resultaten. Es sei $(D, p) = +1$ und $\varepsilon$ der Index von $p$. Dann ist $4p^{\varepsilon}$ durch die Form $x^2 - Dy^2$ darstellbar und
\Weq{}{23}{p^{\varepsilon} = \mu\mu',}
wenn zur Abkürzung
\Weq{}{24}{\mu = \frac{x + y\sqrt{D}}{2}, \quad \mu' = \frac{x - y\sqrt{D}}{2}}
gesetzt wird. Wir wissen nun, daß $p$ in lauter verschiedene Primideale vom Grade $\varepsilon$ zerfällt. Da $p$ ungerade ist, und $x, y$ höchstens den gemeinschaftlichen Teiler 2 haben, so haben $\mu, \mu'$ keinen gemeinsamen Primfaktor in $\mathfrak{K}$. Jedem Primideal $\mathfrak{P}$, das in $\mu$ aufgeht, entspricht ein davon verschiedenes (konjugiertes) Primideal $\mathfrak{P}'$, das aus $\mathfrak{P}$ dadurch entsteht, daß man für alle Zahlen von $\mathfrak{P}$ die konjugiert imaginären Zahlen setzt. Es ist also $\mu$ nicht nur durch $\mathfrak{P}$, sondern durch $\mathfrak{P}^{\varepsilon}$ teilbar.

Nach \Go{\Here-s-3-121}{\S\,121} ist
\Weq{e-3-122-25}{25}{\left(\frac{\eta(\omega_1)}{\eta(\omega)}\right)^2 \left(\frac{\eta(\omega_2)}{\eta(\omega_1)}\right)^2 \cdots \left(\frac{\eta(\omega_{\varepsilon})}{\eta(\omega_{\varepsilon-1})}\right)^2 = \varrho\mu,}
und nach \Go{\Here-s-3-72}{\S\,72}, 4 genügen die Faktoren $P^2$ auf der linken Seite dieses Ausdrucks einer Gleichung $P^2\varphi(P^2, \gamma_2, \gamma_3) = p$, worin $\varphi(P^2, \gamma_2, \gamma_3)$ eine ganze algebraische Zahl ist.

Daraus folgt aber, daß $P^2$ nicht durch eine höhere als die erste Potenz von $\mathfrak{P}$ teilbar sein kann, während doch $\mu$ durch $\mathfrak{P}^{\varepsilon}$ teilbar ist. Wir schließen also aus \Go{\Here-e-3-122-25}{(25)}, daß \emph{jede} der Zahlen $P^2$ durch die erste Potenz von $\mathfrak{P}$ teilbar sein muß, daß mithin alle diese Zahlen \emph{assoziiert sind}. Bezeichnet also $\varrho$ irgend eine algebraische Einheit, so ist
\[\frac{x + y\sqrt{-m}}{2} = \varrho P^{2\varepsilon},\]
also ist $\mu$ wirklich als $\varepsilon$te Potenz einer im Körper $\mathfrak{K}$ existierenden Zahl dargestellt, und $P^2$ selbst ist eine Darstellung eines Primideals im Körper $\Omega$ durch ein \emph{Hauptideal} im Körper $\mathfrak{K}$.

\NextFolio{3}{450}\WSec{3}{123}{Beziehungen zwischen Klasseninvarianten in den verschiedenen Ordnungen.}{Beziehungen zwischen Klasseninvarianten in den verschiedenen Ordnungen.}
Zwischen den Klasseninvarianten verschiedener Diskriminanten $D = Q^2\Delta$ mit dem gleichen Stamm $\Delta$ bestehen algebraische Beziehungen, die wir jetzt aufzusuchen haben.

Es sei $p$ eine beliebige Primzahl (auch $p = 2$ nicht ausgeschlossen) und
\Weq{}{1}{D' = p^2 D.}

Es sei $-D = m$, $-D' = m'$, also $m' = p^2 m$, und
\Weq{e-3-123-2}{2}{H_m(u) = 0,}
\Weq{e-3-123-3}{3}{\Tight H_{m'}(v) = 0}
seien die zu den Diskriminanten $-m, -m'$ gehörigen Klassengleichungen.
\[v = j(\omega')\]
sei eine beliebige Wurzel der zweiten und
\Weq{e-3-123-4}{4}{A'\omega'^2 + B'\omega' + C' = 0, \quad B'^2 - 4A'C' = D'}
die primitive quadratische Gleichung, der $\omega'$ genügt. $A'$ möge, was erlaubt ist, durch $p$ unteilbar vorausgesetzt sein.

Wir betrachten nun die Invariantengleichung
\Weq{e-3-123-5}{5}{F_p(u, v) = 0,}
deren Wurzeln sind:
\Weq{e-3-123-6}{6}{u = j(p\omega'), \quad j\left(\frac{\omega' + c}{p}\right), \quad c = 0, 1, 2, \ldots, p - 1.}

Das Argument dieser Funktionen:
\[\omega = p\omega' \quad \text{oder} \quad = \frac{\omega' + c}{p}\]
genügt einer aus \Go{\Here-e-3-123-4}{(4)} abzuleitenden quadratischen Gleichung, nämlich:
\Weq{}{7}{\begin{gathered}
\omega = p\omega', \quad A'\omega^2 + B'p\omega + C'p^2 = 0, \\
\omega = \frac{\omega' + c}{p}, \\
A'p^2\omega^2 + (B' - 2A'c)p\omega + A'c^2 - B'c + C' = 0.
\end{gathered}}

Die Diskriminanten dieser Gleichungen sind $p^2D' = p^4D$, und die erste von ihnen ist immer primitiv, die Diskriminante
\NFolio{3}{451}der zweiten Gleichung reduziert sich nur dann auf $D$, wenn sie imprimitiv ist und
\Weq{e-3-123-8}{8}{\begin{gathered}
B' - 2A'c \ \text{durch} \ p, \\
A'^{2}c - B'c + C' \ \text{durch} \ p^2
\end{gathered}\Sic{3x737}}
teilbar ist, und dann genügt die entsprechende Zahl \Go{\Here-e-3-123-6}{(6)} gleichzeitig der Gleichung \Go{\Here-e-3-123-5}{(5)} und der Gleichung \Go{\Here-e-3-123-2}{(2)}. Dies trifft aber, wie wir gleich zeigen, nur für einen Wert $c$ zu, und folglich läßt sich der betreffende Wert $u$ \emph{rational} durch $v$ ausdrücken.

Denn ist zunächst $p$ ungerade, so hat die erste Kongruenz \Go{\Here-e-3-123-8}{(8)}:
\[2A'c - B' \equiv 0 \pmod{p}\]
nur \emph{eine} Wurzel, und für diese ist
\[(2A'c - B')^2 - p^2D = 4A'(A'c^2 - B'c + C') \equiv 0 \pmod{p^2}.\]

Ist $p = 2$, so ist $D'$ und folglich $B'$ gerade und mithin $B' - 2A'c$ immer durch 2 teilbar. Es ist dann
\[\left(A'c - \frac{B'}{2}\right)^2 - D = A'(A'c^2 - B'c + C'),\]
und da $D \equiv 0$ oder $\equiv 1 \pmod{4}$ ist, so ist die linke Seite hier durch 4 teilbar, wenn $A'c - \frac{B'}{2} \equiv D \pmod{2}$ angenommen wird.

Geht man umgekehrt von einer Gleichung
\Weq{e-3-123-9}{9}{A\omega^2 + B\omega + C = 0, \quad B^2 - 4AC = D}
der Diskriminante $D$ aus, nimmt $A$ relativ prim zu $p$ an und setzt $\omega' = p\omega$, so genügt $\omega'$ der primitiven Gleichung
\Weq{}{10}{A\omega'^2 + Bp\omega' + Cp^2 = 0}
von der Diskriminante $D' = p^2D$, und wenn wir also $v = j(\omega')$
setzen, so ist $u = j(\omega)$ rational durch $v$ ausdrückbar. Daraus folgt also der Satz:

1. \emph{Jede Klasseninvariante für die Diskriminante $D$ ist rational ausdrückbar durch eine Klasseninvariante für die Diskriminante $p^2D$.}

Um aber die Frage zu beantworten, wie viele Werte von $v$ zu demselben Werte von $u = j(\omega)$ führen, bemerken wir, daß die verschiedenen Werte von $v$, die dies leisten, Wurzeln der Gleichung \Go{\Here-e-3-123-5}{(5)} und \Go{\Here-e-3-123-3}{(3)} sein müssen, also in einer der Formen
\Weq{e-3-123-11}{11}{j(p\omega), \quad j\left(\frac{\omega + c}{p}\right)}
\NFolio{3}{452}enthalten sind. Nun haben wir aus \Go{\Here-e-3-123-9}{(9)}:
\Weq{e-3-123-12}{12}{\begin{gathered}
\omega' = p\omega, \quad A\omega'^2 + Bp\omega' + Cp^2 = 0, \\
\omega' = \frac{\omega + c}{p}, \\
Ap^2\omega'^2 + (B - 2Ac)p\omega' + Ac^2 - Bc + C = 0,
\end{gathered}}
deren Diskriminante $D'$ ist. Unter den Größen \Go{\Here-e-3-123-11}{(11)} werden aber nur diejenigen der Gleichung \Go{\Here-e-3-123-3}{(3)} genügen, für die die entsprechende Gleichung \Go{\Here-e-3-123-12}{(12)} primitiv ist.

Die erste der Gleichungen \Go{\Here-e-3-123-12}{(12)} ist nach unserer Voraussetzung stets primitiv; von den übrigen sind nur die nicht primitiv, für die
\Weq{e-3-123-13}{13}{Ac^2 - Bc + C \equiv 0 \pmod{p},}
und von den Größen \Go{\Here-e-3-123-11}{(11)} fallen soviele aus, die nicht Lösungen von \Go{\Here-e-3-123-3}{(3)} sind, als die Kongruenz \Go{\Here-e-3-123-13}{(13)} Lösungen hat. Bezeichnen wir für den Augenblick die Zahl dieser Lösungen mit $t$, so ist die Anzahl der Werte von $v$, die zu demselben Wert von $u$ gehören, $(p + 1 - t)$.

Nehmen wir zunächst $p = 2$, so haben wir, da $A$ ungerade ist, folgende Fälle:
\[\begin{aligned}
B &\equiv 0, & & & c &\equiv C \pmod{2}, & t &= 1, \\
B &\equiv 1, & C &\equiv 0, & c &\equiv 0, 1 \pmod{2}, & t &= 2, \\
B &\equiv 1, & C &\equiv 1 & & \pmod{2}, & t &= 0,
\end{aligned}\]
(weil $c^2 - c$ immer gerade ist). Dies läßt sich so zusammenfassen:
\[\begin{aligned}
D &\equiv 0 \pmod{4}, & t &= 1, \\
D &\equiv 1 \pmod{8}, & t &= 2, \\
D &\equiv 5 \pmod{8}, & t &= 0.
\end{aligned}\]

Mit Benutzung des Zeichens $(D, p)$ (\Go{\Here-s-3-85}{\S\,85}) können wir also setzen:
\Weq{e-3-123-14}{14}{t = (D, p) + 1.}

Ist $p$ ungerade, so ist die Kongruenz \Go{\Here-e-3-123-13}{(13)} gleichbedeutend mit
\[(2Ac - B)^2 \equiv D \pmod{p},\]
und diese hat eine Lösung ($2Ac - B \equiv 0$), wenn $p$ in $D$ aufgeht, wenn also $(D, p) = 0$ ist, zwei Lösungen, wenn $D$ quadratischer Rest von $p$, also $(D, p) = +1$ ist, und keine Lösung, wenn $D$ quadratischer Nichtrest, also $(D, p) = -1$ ist. Also gilt auch hier die Formel \Go{\Here-e-3-123-14}{(14)}.

Nehmen wir daher vorläufig an, was wir gleich genauer untersuchen werden, es seien unter den $p + 1$ Größen
\Weq{e-3-123-15}{15}{\Folio{3}{453}p\,\omega, \quad \frac{\omega+c}{p}}
keine zwei äquivalente, so gehören zu jedem Werte von $u$ $[p-(D,p)]$ Werte $v$, und wenn wir die Grade von \Go{\Here-e-3-123-2}{(2)} und \Go{\Here-e-3-123-3}{(3)} mit $h$ und $h'$ bezeichnen, so ergibt sich (in Übereinstimmung mit den Formeln \Go{\Here-s-3-100}{\S\,100}) folgende Beziehung:
\Weq{e-3-123-16}{16}{h' = [p-(D,p)]\,h.}

Nach \Go{\Here-s-3-122}{\S\,122} sind $h$ und $h'$ die Klassenzahlen der Diskriminanten $D, D'$.

Es handelt sich also noch um die Frage, ob unter den Größen \Go{\Here-e-3-123-15}{(15)} nach Ausschluß der wegen \Go{\Here-e-3-123-13}{(13)} wegfallenden, noch äquivalente vorkommen können. Ist zunächst $p\omega$ äquivalent mit $\frac{\omega+c}{p}$, so ist:
\Weq{}{17}{\frac{\omega+c}{p} = \frac{\gamma+\delta p\omega}{\alpha+\beta p\omega}, \quad \alpha\delta-\beta\gamma=1,}
oder:
\Weq{}{18}{\beta p\,\omega^2 + (\alpha+\beta c p - \delta p^2)\omega + c\alpha - \gamma p = 0.}

Diese Gleichung muß aus \Go{\Here-e-3-123-9}{(9)} durch Multiplikation mit einer ganzen Zahl $g$ hervorgehen, und es folgt also:
\[\beta p = gA, \quad \alpha+\beta c p-\delta p^2 = gB, \quad c\alpha - gp = gC.
\Sic{3x738}\]

Da $A$ durch $p$ unteilbar angenommen war, so folgt hieraus, daß $g$ und folglich $\alpha$ durch $p$ teilbar ist. Setzen wir $g=px$, $\alpha=p\alpha'$, so folgt:
\Weq{}{19}{\beta=Ax, \quad \alpha'+\beta c-\delta p=Bx, \quad c\alpha'-\gamma=Cx.}

Setzen wir noch
\Weq{}{20}{\alpha'-\beta c+\delta p=y,}
so ergibt sich:
\Weq{}{21}{\begin{aligned} 2\alpha' &= Bx+y,\\ 2(\beta c-\delta p) &= Bx-y, \end{aligned}}
und aus
\Weq{e-3-123-22}{22}{p\alpha'\delta-\beta\gamma=1}
folgt sodann
\Weq{e-3-123-23}{23}{y^2-Dx^2=4.}

Der Wert $x=0$ ist auszuschließen, weil sonst $\beta=0$ sein müßte, was der Gleichung \Go{\Here-e-3-123-22}{(22)} widerspricht, und wir können unbeschadet der Allgemeinheit $x$ positiv annehmen. Da überdies $D$ nach dem Modul 4 entweder $\equiv 0$ oder $\equiv 1$ ist, so
\NFolio{3}{454}bleiben zur Erfüllung von \Go{\Here-e-3-123-23}{(23)} nur folgende zwei Möglichkeiten übrig:

1. $D=-3, \ x=1, \ y=\pm 1.$

Da es für die Diskriminante $-3$ nur eine Formenklasse gibt, so können wir $A=1$, $B=1$, $C=1$ annehmen, d.\,h. für $\omega$ die imaginäre dritte Einheitswurzel $e^{\frac{2\pi i}{3}}$ setzen, und erhalten unter den Größen \Go{\Here-e-3-123-15}{(15)} drei äquivalente, indem wir $y=+1$, und $=-1$ annehmen:
\Weq{e-3-123-24}{24}{p\,\omega, \quad \frac{\omega}{p}, \quad \frac{\omega+1}{p},}
wie auch aus den Gleichungen:
\[\frac{\omega}{p} = \frac{-1}{p+p\omega}, \quad \frac{\omega+1}{p} = \frac{-1}{p\omega}\]
erkannt wird, aus denen die Äquivalenz der drei Größen \Go{\Here-e-3-123-24}{(24)} evident ist.

2. $D=-4, \ x=1, \ y=0.$

Wir können ebenso $B=0$, $A=C=1$, d.\,h. $\omega=i$ annehmen und finden die zwei äquivalenten Werte:
\Weq{}{25}{p\,\omega, \quad \frac{\omega}{p},}
wie auch aus der Gleichung:
\[p\,\omega = \frac{-p}{\omega}\]
folgt.

Es seien ferner zwei der Werte \Go{\Here-e-3-123-3}{(3)}\Sic{3x739}
\[\frac{\omega+c}{p}, \quad \frac{\omega+c'}{p}\]
äquivalent, so daß eine Gleichung besteht:
\Weq{}{26}{\frac{\omega+c}{p} = \frac{\gamma p+\delta(\omega+c')}{\alpha p+\beta(\omega+c')}, \quad \alpha\delta-\beta\gamma=1,}
oder
\Weq{}{27}{\begin{aligned} \beta\,\omega^2 + (\beta c'+\beta c+\alpha p-\delta p)\omega \; +\phantom{0}\\ \beta c c'+\alpha c p-\delta c' p-\gamma p^2 &= 0, \end{aligned}}
woraus durch Vergleichung mit \Go{\Here-e-3-123-9}{(9)}
\Weq{e-3-123-28}{28}{\begin{aligned} \beta &= Ax,\\ \beta c'+\beta c+\alpha p-\delta p &= Bx,\\ \beta c c'+\alpha c p-\delta c' p-\gamma p^2 &= Cx, \end{aligned}}
\NFolio{3}{455}folgt, und wenn man wieder
\Weq{}{29}{\beta c'-\beta c+\alpha p+\delta p=y}
setzt:
\Weq{}{30}{\begin{aligned} 2(\beta c'+\alpha p) &= Bx+y,\\ 2(\beta c-\delta p) &= Bx-y. \end{aligned}}

Daraus
\Weq{}{31}{y^2-Dx^2=4p^2.}

Aus \Go{\Here-e-3-123-28}{(28)} ergeben sich die Kongruenzen
\Weq{e-3-123-32}{32}{\begin{aligned} \beta c c' &\equiv Cx, \quad \beta(c+c') \equiv Bx, \quad \beta \equiv Ax\\ Dx^2 &\equiv \beta^2(c-c')^2 \pmod{p}. \end{aligned}}

Soll $c'$ von $c$ modulo $p$ verschieden sein, so kann hiernach weder $x$ noch $D$ durch $p$ teilbar sein und es folgt aus \Go{\Here-e-3-123-32}{(32)}
\Weq{}{33}{\begin{aligned} A(c+c') &\equiv B,\\ Acc' &\equiv C, \end{aligned}}
und dies führt durch Elimination von $c'$ für $c$ auf die Kongruenz \Go{\Here-e-3-123-13}{(13)}, also auf den auszuschließenden Wert von $c$.

\emph{Fassen wir dies zusammen, so sehen wir, daß unter den Größen \Go{\Here-e-3-123-15}{(15)} nur in den beiden Ausnahmefällen $D=-3$, $D=-4$ äquivalente vorkommen, und zwar sind im Falle $D=-3$ je drei, im Falle $D=-4$ je zwei von ihnen äquivalent.}

In diesen Fällen muß also die rechte Seite der Formel \Go{\Here-e-3-123-16}{(16)} noch durch 3 oder durch 2 geteilt werden, und die Formel bleibt also auch dann noch richtig, wenn man, wie schon früher, für $D=-3, -4$ unter $h$ nicht 1, sondern $\frac{1}{3}$ und $\frac{1}{2}$ versteht.

\WSec{3}{124}{Klassenkörper und Ordnungskörper.}{Klassenkörper und Ordnungskörper.}
Ist $D=Q^2\Delta$ eine Diskriminante und $\Delta$ ihr Stamm, so sind nach den Resultaten\Sic{3x740} des vorigen Paragraphen die Klasseninvariante $u$ der Diskriminante $\Delta$ rational durch die Klasseninvariante $v$ der Diskriminante $D$ ausdrückbar, und zu jedem $u$ gehören $r$ Werte von $v$, wenn $r$ nach der Formel \Go{\Here-e-3-123-16}{(16), \S\,123} bestimmt wird. Diese Werte von $v$ sind die Wurzeln einer Gleichung $r$ten Grades, deren Koeffizienten rational von $u$ abhängen. Die Größen $v$ gehören also einem Körper $\mathfrak{K}(D)$ über $\mathfrak{K}(\Delta)$ an, der kein anderer ist als der Klassenkörper der Diskriminante $D$.

In bezug auf die quadratischen Körper $\Omega=\mathfrak{R}(\sqrt{\Delta})$ sind beide Körper Abelsche. Wir wollen, wenn eine genauere Unterscheidung
\NFolio{3}{456}nötig ist, den Körper $\mathfrak{K}(\Delta)$ den \emph{Klassenkörper von $\Omega$, $\mathfrak{K}(D)$ den Klassenkörper für die Diskriminante} $D$ oder den \Example{113}\emph{Ordnungskörper für den Führer} $Q$ nennen.

Nach den Resultaten von \Go{\Here-s-3-122}{\S\,122} ist, \emph{vielleicht mit einer endlichen Zahl von Ausnahmen},

\emph{ein Primideal $\mathfrak{p}$ des Körpers $\Omega$ im Körper $\mathfrak{K}(\Delta)$ dann und nur dann in Primideale ersten Grades zerlegbar, wenn $\mathfrak{p}$ in $\Omega$ vom ersten Grade ist und der Hauptklasse angehört, also gleich einer komplexen Primzahl}
\[\pi = \frac{x+y\sqrt{\Delta}}{2}\]
\emph{ist}.

\emph{Soll $\mathfrak{p}$ in $\mathfrak{K}(D)$ in Primideale ersten Grades $\mathfrak{P}$ zerlegt werden, so kommt noch hinzu, daß $\pi$ der durch $Q$ bestimmten Ordnung angehöre, d.\,h. nach dem Modul $Q$ mit einer rationalen Zahl kongruent sei} (\Go{\Here-s-3-96}{\S\,96}).

\UnitStart{c-3-19}{3}{Abschnitt 19. Berechnung der Klasseninvarianten.}{Band III, Abschnitt 19}
\NextFolio{3}{457}\ChapterHead{Neunzehnter Abschnitt.}{Berechnung der Klasseninvarianten.}
\WSec{3}{125}{Die Klasseninvariante $\gamma_2$.}{Die Klasseninvariante γ₂.}
Wir haben schon oben bemerkt, daß außer der Funktion $j(\omega)$ noch
andere Modulfunktionen zur Bildung von Klasseninvarianten geeignet
sind, und oft zu einfacheren Resultaten Anlaß geben. Unter diesen
tritt uns zunächst die Funktion $\gamma_2(\omega)$ entgegen, die durch
$\sqrt[3]{j(\omega)}$ definiert ist.

Wir haben im \Go{\Here-s-3-71}{\S\,71} gesehen, daß zwischen den Funktionen
\Weq{}{1}{u = \gamma_2(\omega), \quad v = \gamma_2\left(\frac{c+\partial\omega}{a}\right),}
falls $a\partial = n$ durch 3 nicht teilbar ist, und $c$ durch 3
teilbar angenommen ist, eine Transformationsgleichung
\Weq{}{2}{\Phi_n(u, v) = 0}
besteht. Die Funktion $\Phi_n$ hängt aber nur von den beiden
Argumenten $vu^{-n}$, $u^3$ ab, und in $\Phi_n(u, u) = 0$ kommt also,
wenn $n \equiv 1 \pmod{3}$ ist, nur $u^3$, d.\,h. $j(\omega)$
vor; in diesem Falle kann daher diese Gleichung kein anderes Resultat
ergeben, als die Invariantengleichung. Anders ist es aber in dem
Falle
\Weq{e-3-125-3}{3}{n \equiv -1 \pmod{3},}
den wir jetzt voraussetzen wollen.

Wenn einer der Werte $v = u$ werden soll, so muß eine Relation
bestehen
\Weq{e-3-125-4}{4}{\frac{\gamma+\delta\omega}{\alpha+\beta\omega} = \frac{c+\partial\omega}{a}, \quad \alpha\delta-\beta\gamma = 1,}
und zugleich muß [\Go{\Here-e-3-54-15}{\S\,54, (15)}]
\Weq{e-3-125-5}{5}{-\alpha\beta+\alpha\gamma+\beta\delta-\alpha^2\beta\delta \equiv 0 \pmod{3}}
sein. Es ist also jedenfalls $\omega$ Wurzel einer quadratischen
Gleichung:
\Weq{e-3-125-6}{6}{A\omega^2+B\omega+C = 0, \quad D = B^2-4AC.}

\NFolio{3}{458}Besteht umgekehrt eine solche Gleichung, so folgt durch Vergleichung
mit \Go{\Here-e-3-125-4}{(4)} in der früher angewandten Art, wenn $x, y$ ganze Zahlen sind:
\Weq{e-3-125-7}{7}{\begin{aligned}
\partial\beta &= Ax, \\
c\alpha-a\gamma &= Cx, \\
c\beta+\partial\alpha-a\delta &= Bx, \\
c\beta-\partial\alpha-a\delta &= y,
\end{aligned}}
woraus:
\Weq{}{8}{\begin{aligned}
2\partial\alpha &= Bx-y, \\
2(c\beta-a\delta) &= Bx+y, \\
4n &= y^2-Dx^2.
\end{aligned}}

Setzen wir $A$ relativ prim zu $3n$ voraus, so muß $\partial = 1$,
$a = n$ angenommen werden; denn nach \Go{\Here-e-3-125-7}{(7)} muß unter dieser
Voraussetzung $x$ durch $\partial$ teilbar sein, und folglich auch
$c\alpha-a\gamma$ und $c\beta-a\delta$, woraus folgt, daß auch $a, c$
durch $\partial$ teilbar sein müßten, während doch $a, c, \partial$
keinen gemeinsamen Teiler haben. Also ist
\Weq{}{9}{\begin{aligned}
2\alpha &= Bx-y, & \beta &= Ax, \\
2n\gamma &= c(Bx-y)-2Cx, & 2n\delta &= 2cAx-Bx-y.
\end{aligned}}

Die Zahlen $x, y$ sind hier außer den in \Go{\Here-s-3-114}{\S\,114}, 1), 2) angegebenen
Beschränkungen wegen \Go{\Here-e-3-125-3}{(3)} noch der unterworfen, daß
$y^2-Dx^2 \equiv -1 \pmod{3}$ werde. \emph{Dadurch ist
ausgeschlossen, daß $D$ durch 3 teilbar sei.} $x$ muß von Null
verschieden sein, und wir können es, ohne die Allgemeinheit zu
beschränken, positiv annehmen. (Eine gleichzeitige
Vorzeichenänderung von $x$ und $y$ bewirkt nur eine
Vorzeichenänderung von $\alpha, \beta, \gamma, \delta$, die ohne
Belang ist.)

Ist $D \equiv -1 \pmod{3}$, so müssen $x$ und $y$ durch 3
unteilbar sein; ist $D \equiv 1 \pmod{3}$, so ist $y$ durch
3 teilbar, $x$ nicht teilbar. Im übrigen können die Zahlen $x, y$
beliebig angenommen werden. Es ist dann $c$ bestimmt aus den beiden
(miteinander verträglichen) Kongruenzen:
\[\begin{aligned}
cAx &\equiv \frac{Bx+y}{2} \\[4pt]
c\,\frac{Bx-y}{2} &\equiv Cx
\end{aligned} \pmod{n}\]
und kann, da $n$ durch 3 unteilbar ist, noch der Bedingung
\[c \equiv 0 \pmod{3}\]
unterworfen werden.

\NFolio{3}{459}Nun ist nach \Go{\Here-e-3-125-7}{(7)} $\beta$ durch 3 nicht teilbar, und daher reduziert
sich die Kongruenz \Go{\Here-e-3-125-5}{(5)} durch Multiplikation mit $\beta$ auf:
\[\alpha+\delta \equiv 0 \pmod{3}\]
oder nach \Go{\Here-e-3-125-7}{(7)} und \Go{\Here-e-3-125-3}{(3)} auf
\Weq{}{10}{B \equiv 0 \pmod{3}.}

Ersetzen wir in \Go{\Here-e-3-125-6}{(6)} $\omega$ durch $\omega\pm 1$, so geht $B$ über in
$B\pm 2A$, und von den drei Zahlen $B, B+2A, B-2A$ ist eine und nur
eine durch 3 teilbar. Wir nehmen also an, es sei $B$ selbst durch 3
teilbar, dann folgt, daß von den drei Werten
\Weq{}{11}{\gamma_2(\omega), \quad \gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), \quad \gamma_2(\omega-1) = e^{\frac{2\pi i}{3}}\gamma_2(\omega)}
\emph{nur der erste} der Gleichung
\Weq{e-3-125-12}{12}{\Phi_n(u, u) = 0}
genügt. Die Gleichung \Go{\Here-e-3-125-12}{(12)} und
\Weq{}{13}{u^3-j(\omega) = 0}
haben daher \emph{nur eine} gemeinsame Wurzel, und diese ist rational durch
$j(\omega)$ ausdrückbar. Damit ist bewiesen:

1. $\gamma_2(\omega)$ \emph{ist eine Klasseninvariante, wenn
$\omega$ die Wurzel einer quadratischen Form ist, deren Diskriminante
und erster Koeffizient durch 3 nicht teilbar sind, während der
mittlere Koeffizient durch 3 teilbar ist.}

Wenden wir dies Ergebnis auf den Fall $n = 2$ an, so erhalten wir
zunächst aus der Gleichung \Go{\Here-e-3-71-5}{(5), \S\,71}:
\Weq{e-3-125-14}{14}{\Phi_2(u, u) = u^4-2u^3-495u^2+2^4\cdot 3^3\cdot 5^3 = 0.}

Die Gleichung
\[y^2-Dx^2 = 8\]
ist, da $D \equiv 0$ oder $\equiv 1 \pmod{4}$ sein muß, nur
für drei negative Werte von $D$ lösbar, nämlich
\Weq{}{15}{\begin{aligned}
D &= -8, & x &= 1, & y &= 0, \\
D &= -7, & x &= 1, & y &= \pm 1, \\
D &= -4, & x &= 1, & y &= \pm 2.
\end{aligned}}

Diesen drei Werten von $D$ entsprechend kann man für die Gleichung
\Go{\Here-e-3-125-6}{(6)} die folgenden wählen:
\[\begin{aligned}
D &= -8, & \omega^2+2 &= 0, \\
D &= -7, & \omega^2+3\omega+4 &= 0, \\
D &= -4, & \omega^2+1 &= 0
\end{aligned}\]
oder
\[\Folio{3}{460}\begin{aligned}
D &= -8, & \omega &= \sqrt{-2}, \\
D &= -7, & \omega &= \frac{-3+\sqrt{-7}}{2}, \\
D &= -4, & \omega &= i.
\end{aligned}\]

Der Wert $\gamma_2(i)$ ist aber (nach \Go{\Here-s-3-117}{\S\,117}) bekannt, nämlich
$=12$, und daher muß die linke Seite von \Go{\Here-e-3-125-14}{(14)} durch $u-12$ teilbar
sein. Da dieser Faktor bekannt ist, findet man leicht die übrigen:
\[u^4-2u^3-495u^2+2^4\cdot 3^3\cdot 5^3 = (u-12)(u-20)(u+15)^2.\]

Da $\gamma_2(\omega)$ ebenso wie $j(\omega)$ für ein rein imaginäres
$\omega$ einen positiven Wert hat, so muß der Faktor $u-20$ dem
Werte $D = -8$ entsprechen, und wir erhalten:
\Weq{e-3-125-16}{16}{\gamma_2(i) = 12,}
\Weq{e-3-125-17}{17}{\Tight \gamma_2(\sqrt{-2}) = 20,}
\Weq{e-3-125-18}{18}{\Tight \gamma_2\left(\frac{-3+\sqrt{-7}}{2}\right) = -15.}

Es existieren außer $-7$ noch fünf ungerade durch 3 nicht teilbare
negative Diskriminanten:
\Weq{}{19}{-11, \quad -19, \quad -43, \quad -67, \quad -163\footnotemark{},}
\footnotetext{Daß nicht mehr Diskriminanten dieser Art existieren, kann bis
jetzt nur daraus geschlossen werden, daß, soweit man die Berechnung
der Klassenzahlen fortgesetzt hat, weitere Zahlen dieser Art nicht
gefunden sind [vgl. die Tafel der Klassenzahlen von
Gauss (Werke, Bd.~II, S.~450)].}
für die es nur \emph{eine} Formenklasse gibt. Für diese ist also nach
unserem Satze:
\[-\gamma_2\left(\frac{-3+\sqrt{-m}}{2}\right)\]
eine \emph{ganze rationale Zahl} $Z$.

Um diese rationalen Zahlen zu finden, wollen wir Grenzen aufsuchen,
zwischen denen sie liegen müssen, die um weniger als eine Einheit
voneinander verschieden sind.

Nach \Go{\Here-e-3-54-5}{\S\,54, (5)}, \Go{\Here-e-3-54-8}{(8)} ist:
\[\gamma_2(\omega) = f(\omega)^{16}-\frac{16}{f(\omega)^8} = f_1(\omega)^{16}+\frac{16}{f_1(\omega)^8} = f_2(\omega)^{16}+\frac{16}{f_2(\omega)^8},\]
ferner nach \Go{\Here-e-3-34-19}{\S\,34, (19)}:
\[f_2\left(\frac{-3+\omega}{2}\right) f(\omega) = e^{-\frac{\pi i}{8}}\sqrt{2},\]
\NFolio{3}{461}also
\[-\gamma_2\left(\frac{-3+\omega}{2}\right) = f(\omega)^8 - \frac{256}{f(\omega)^{16}}.\]

Setzt man also:
\Weq{}{20}{q = e^{-\pi\sqrt{m}},}
so erhält man [\Go{\Here-e-3-24-11}{\S\,24, (11)}]:
\[Z = -\gamma_2\left(\frac{-3+i\sqrt{m}}{2}\right)\]
\[\Tight = q^{-\frac{1}{3}} \prod\limits_{1,\,\infty}^{\nu} (1+q^{2\nu-1})^8 - \frac{256\,q^{\frac{2}{3}}}{\prod\limits_{1,\,\infty}^{\nu} (1+q^{2\nu-1})^{16}}.\]

Wir machen nun Gebrauch von der für jedes echt gebrochene positive $x$ gültigen Grenzbestimmung:
\[1+x < e^x < \frac{1}{1-x}, \quad e^{-x} > 1-x,\]
und erhalten:
\[1 < \prod(1+q^{2\nu-1}) < e^{\frac{q}{1-q^2}},\]
woraus
\[q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}} < Z < q^{-\frac{1}{3}} e^{\frac{8q}{1-q^2}} - 256\,q^{\frac{2}{3}} e^{-\frac{16q}{1-q^2}},\]
und indem man die obere Grenze noch vergrößert, kann man dafür auch setzen:
\[Z < q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}} + \frac{8\,q^{\frac{2}{3}}}{1-8\,q-q^2} + \frac{2^{12}\,q^{\frac{5}{3}}}{1-q^2}.\]
Für $m=11$ ist $q$ ungefähr $=2^{-15}$, woraus man ersieht, daß der Unterschied beider Grenzen:
\[\frac{8\,q^{\frac{2}{3}}}{1-8\,q-q^2} + \frac{2^{12}\,q^{\frac{5}{3}}}{1-q^2}\]
bereits für $m=11$ und noch mehr also für die größeren Werte von $m$ sehr klein ist. $Z$ ist also die zunächst über
\[q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}}\]
gelegene ganze Zahl, und dieser Wert, für die größeren $m$ schon $q^{-\frac{1}{3}}$, kommen einer\Sic{3x741} ganzen Zahl außerordentlich nahe.
Daraus berechnet man diese Zahlen\footnote{Man tut gut, sich bei diesen und vielen der später beschriebenen Rechnungen ein- für allemal den Briggischen Logarithmus
\[\log(\pi \log e) = 0{,}134\,934\,184\,0\]
zu merken, bei dem man übrigens meist mit 7 Dezimalen ausreicht.}:
\[\Folio{3}{462}-\gamma_2\left(\frac{-3+\sqrt{-11}}{2}\right) = 32,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-19}}{2}\right) = 96 = 32\cdot 3,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-43}}{2}\right) = 960 = 64\cdot 15,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-67}}{2}\right) = 5280 = 32\cdot 3\cdot 5\cdot 11,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-163}}{2}\right) = 640320 = 64\cdot 3\cdot 5\cdot 23\cdot 29.\]

Bei diesen Zahlen ist die Zerlegbarkeit in verhältnismäßig kleine Primzahlen bemerkenswert.

Auch für die Diskriminante $-27$ existiert nur eine Klasse. Da aber diese Diskriminante durch 3 teilbar ist, so ist nicht $\gamma_3(\omega)$\Sic{3x742}, sondern erst $j(\omega)$ eine rationale Zahl. Man findet durch ähnliche Rechnung:
\[-j\left(\frac{-1+\sqrt{-27}}{3}\right) = 3\cdot 2^{15}\cdot 5^3.
\Sic{3x743}\]

\WSec{3}{126}{Die Klasseninvarianten $f(\omega)^{24}$.}{Die Klasseninvarianten f(ω)²⁴.}
Die Wurzeln der kubischen Gleichung
\Weq{e-3-126-1}{1}{(u-16)^3 - u\,j(\omega) = 0}
sind, wie wir früher allgemein gesehen haben (\Go{\Here-s-3-54}{\S\,54}),
\[u = f(\omega)^{24}, \quad -f_1(\omega)^{24}, \quad -f_2(\omega)^{24},\]
oder
\Weq{e-3-126-2}{2}{f(\omega)^{24}, \quad f(\omega+1)^{24}, \quad f\left(1-\frac{1}{\omega}\right)^{24}.}

Es sei nun wieder $\omega$ die Wurzel der quadratischen Gleichung:
\Weq{e-3-126-3}{3}{A\omega^2 + B\omega + C = 0}
mit der negativen Diskriminante:
\Weq{}{4}{D = B^2 - 4AC,}
worin $A$, $B$, $C$ keinen gemeinschaftlichen Teiler haben, und $j(\omega)$ sei die \emph{Klasseninvariante}. Setzen wir
\[\omega' = \omega+1, \quad \omega'' = 1-\frac{1}{\omega},\]
so ist
\Weq{e-3-126-5}{5}{\begin{aligned}
&A\omega'^2 + (B-2A)\omega' + (A-B+C) = 0,\\
&A+B+C-(B+2C)\omega''+C\omega''^2 = 0.
\end{aligned}}

\NFolio{3}{463}Die drei Argumente von \Go{\Here-e-3-126-2}{(2)} sind also die Wurzeln von äquivalenten quadratischen Formen.

Wir unterscheiden die drei Fälle:

1. $D\equiv 0 \pmod{4}$. Hier ist $B$ gerade, und $A$ und $C$ können nicht beide gerade sein; von den drei Formen \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)} hat also die eine zwei ungerade äußere Koeffizienten, die beiden anderen haben einen geraden und einen ungeraden äußeren Koeffizienten.

2. Ist $D\equiv 1 \pmod{8}$, so ist $B$ ungerade, $B^2\equiv 1 \pmod{8}$, $AC\equiv 0 \pmod{2}$, also ist wenigstens einer der beiden Koeffizienten gerade, und unter den drei Formen \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)} ist eine, aber auch nur eine, die zwei gerade äußere Koeffizienten hat.

3. Ist $D\equiv 5 \pmod{8}$, so ist $4AC\equiv 4 \pmod{8}$ und die beiden äußeren Koeffizienten $A$ und $C$ sind \emph{ungerade}.

Wenn es nun gelingt, eine ganzzahlige Gleichung aufzustellen, der von den drei Wurzeln \Go{\Here-e-3-126-2}{(2)} nur die eine genügt, so folgt daraus, daß diese \emph{eine} Wurzel rational durch $j(\omega)$ ausdrückbar und also eine Klasseninvariante ist.

Es besteht zwischen den Funktionen
\Weq{e-3-126-6}{6}{u = f(\omega)^{24}, \quad v = f\left(\frac{c+\partial\omega}{a}\right)^{24} \quad (c\equiv 0) \pmod{2}}
für einen ungeraden Transformationsgrad $n$ (\Go{\Here-s-3-73}{\S\S\,73}, 74) eine Transformationsgleichung:
\[\Phi_n(u,v) = 0,\]
und die Gleichung:
\Weq{e-3-126-7}{7}{\Phi_n(u,u) = 0}
ist also nach \Go{\Here-s-3-53}{\S\,53} nur dann befriedigt, wenn für eine der Größen \Go{\Here-e-3-126-6}{(6)}:
\Weq{e-3-126-8}{8}{\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},}
worin
\Weq{e-3-126-9}{9}{\begin{aligned}
&\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{2}\\
\text{oder}\quad &\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \pmod{2}
\end{aligned}}
eine zur ersten oder zur zweiten Klasse (\Go{\Here-s-3-36}{\S\,36}) gehörige lineare Transformation ist.

Die Vergleichung von \Go{\Here-e-3-126-8}{(8)} mit \Go{\Here-e-3-126-3}{(3)} führt aber, wie oben, zu den Bedingungen:
\Weq{e-3-126-10}{10}{\Folio{3}{464}\begin{aligned}
&\beta\partial = Ax,\\
&\alpha c - \gamma a = Cx,\\
&\beta c - \delta a + \alpha\partial = Bx,\\
&\beta c - \delta a - \alpha\partial = y,\\
&\beta c - \delta a = \frac{Bx+y}{2}, \quad \alpha\partial = \frac{Bx-y}{2},\\
&4n = y^2 - Dx^2.
\end{aligned}}

Nehmen wir $A$ und $n$ ohne gemeinsamen Teiler an, so muß $\partial = 1$, $a = n$ sein, denn eine in $x$ und $\partial$ aufgehende Primzahl müßte auch in $y$ und folglich in $\alpha c - \gamma a$ und $\beta c - \delta a$ und, wegen $\alpha\delta - \beta\gamma = 1$, auch in $a$ und $c$ aufgehen, während doch $a$, $c$, $\partial$ keinen gemeinsamen Teiler haben sollen. Aus \Go{\Here-e-3-126-10}{(10)} wird $\alpha$, $\beta$, $\gamma$, $\delta$, $c$ ebenso bestimmt, wie \Go{\Here-s-3-125}{im vorigen Paragraphen}. Es ergeben sich zunächst die beiden Kongruenzen
\[cAx \equiv \frac{Bx+y}{2}, \quad c\,\frac{Bx-y}{2} \equiv Cx \pmod{n},\]
von denen die eine aus der anderen folgt, wenn $x$ teilerfremd zu $n$ ist, und die Bedingung
\[c \equiv 0 \pmod{2}\]
ist damit verträglich. Weiter folgt:
\Weq{}{11}{\begin{aligned}
&\alpha = \frac{Bx-y}{2}, \quad n\gamma = -Cx + c\,\frac{Bx-y}{2},\\
&\beta = Ax, \qquad\qquad n\delta = -\frac{Bx+y}{2} + Acx.
\end{aligned}}

Wenn nun $D$ und mithin $B$ ungerade ist, so müssen, da wegen \Go{\Here-e-3-126-9}{(9)} $\alpha$ und $\delta$ beide gerade oder beide ungerade sind, $x$ und $y$ gerade sein; also sind $\beta$ und $\gamma$ gerade, und $\alpha$ und $\delta$ müssen ungerade sein. Folglich muß von den beiden Zahlen $\frac{1}{2}x$, $\frac{1}{2}y$ eine gerade, eine ungerade sein. Das ist aber unabhängig davon, wie sich $A$ und $C$ gegen den Modul 2 verhalten.

Wenn also von den drei Größen \Go{\Here-e-3-126-2}{(2)} die eine der Gleichung \Go{\Here-e-3-126-7}{(7)} genügt, so tun es auch die beiden anderen, und wir können diese drei nicht voneinander trennen.

Wir müssen daher $B$ gerade annehmen und setzen zur Vereinfachung:
\Weq{}{12}{D = -4m,}
worin $m$ eine positive ganze Zahl ist.

Wir unterscheiden:

\NFolio{3}{465}1. Wenn $D\equiv 4\pmod{8}$ ist, setzen wir
\[n=m,\quad x=1,\quad y=0,\]
\[\Tight \alpha=\frac{B}{2},\quad \beta=A,\]
\[\Tight \gamma\equiv -C,\quad \delta\equiv\frac{B}{2}\pmod{2}.\]

Die Kongruenz \Go{\Here-e-3-126-9}{(9)} fordert also, da nicht alle drei Koeffizienten $A$, $B$, $C$ gerade sein können, daß die beiden äußeren Koeffizienten ungerade, der mittlere durch 4 teilbar sei, und dies findet nur für eine der drei Formen \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)} statt; folglich genügt eine der drei Funktionen \Go{\Here-e-3-126-2}{(2)} der Gleichung \Go{\Here-e-3-126-7}{(7)}, und ist also Klasseninvariante.
\[\begin{aligned}
2.\quad &D\equiv 0\pmod{8},\\
&n=m+1,\quad x=1,\quad y=\pm 2,\\
&\alpha=\frac{B}{2}-1,\quad \beta=A,\\
&\gamma\equiv -C,\quad \delta\equiv\frac{B}{2}+1\pmod{2}.
\end{aligned}\]

Es müssen also auch hier die beiden äußeren Koeffizienten ungerade $B\equiv 2\pmod{4}$ sein, und es verhält sich dann alles wie oben. Damit ist bewiesen:

1. \emph{Ist $\omega$ die Wurzel einer primitiven quadratischen Gleichung mit negativer, durch 4 teilbarer Diskriminante $D$ und ungeraden äußeren Koeffizienten, so ist $f(\omega)^{24}$ Klasseninvariante für die Diskriminante $D$.}

Die Annahme, daß $A$ relativ prim zu $n$, d.\,h. zu $m+1$ oder zu $m$ sei, kann nachträglich als unwesentlich aufgegeben werden.

Denn wenden wir auf $\omega$ eine lineare Transformation $(S)$ an, so geht die Gleichung \Go{\Here-e-3-126-3}{(3)} bei ungeraden $A$, $C$ in eine äquivalente Gleichung über, in der die äußeren Koeffizienten dann und nur dann beide ungerade sind, wenn $(S)$ zur ersten oder zweiten Klasse gehört, also wenn $f(\omega)^{24}$ durch $(S)$ ungeändert bleibt. Man kann dann noch $(S)$ so bestimmen, daß der erste Koeffizient in der umgeformten Gleichung \Go{\Here-e-3-126-3}{(3)} zu einer beliebigen Zahl, also auch zu $n$ relativ prim wird.

\NFolio{3}{466}Auf den Fall $m=1$ ist dies Verfahren nicht anwendbar, weil $\Phi_n(u,u)$ für $n=1$, $\omega=i$ (aber auch nur für diesen Wert) identisch verschwindet, für $m=1$ haben wir aber bereits früher gefunden (\Go{\Here-s-3-83}{\S\,83}):
\[f(i)^{24}=64,\]
so daß also auch in diesem Falle der ausgesprochene Satz gilt.

Wenn $m$ ungerade ist, so ist bei ungeradem $A$, $C$ der mittlere Koeffizient $B$ durch 4 teilbar; dagegen ist bei geradem $m$ unter der gleichen Voraussetzung $B$ nicht durch 4 teilbar. Durch die Substitution $\omega+1$ für $\omega$ erreichen wir aber auch im Fall eines geraden $m$, daß $B$ durch 4 teilbar wird; dann aber wird auch $C$ gerade. Durch die Vertauschung $(\omega,\omega+1)$ geht aber $f(\omega)^{24}$ in $-f_1(\omega)^{24}$ über, so daß wir also unserem Satz auch den folgenden Ausdruck geben können:

2. \emph{Ist $\omega$ die Wurzel der quadratischen Gleichung:}
\[A\omega^2+B\omega+C=0,\]
\emph{worin $A$ ungerade, $B$ gerade ist\Sic{3x744}, so ist, je nachdem $D\equiv 4$ oder $D\equiv 0\pmod{8}$ ist, $f(\omega)^{24}$ oder $f_1(\omega)^{24}$ Klasseninvariante.}

Da $A$ und $C$ nicht beide gerade sein können, so sind nur drei Fälle möglich, von denen durch die Vertauschungen
\[(\omega,\omega+1),\quad \left(\omega,-\frac{1}{\omega}\right)\]
der zweite auf den ersten und der dritte auf den zweiten zurückgeführt wird. Wir haben also in diesen Fällen:
\Weq{e-3-126-13}{13}{\begin{array}{lll}
A\equiv 1, & C\equiv 1 \pmod{2}, & \text{Klasseninvariante } f(\omega)^{24},\\
A\equiv 1, & C\equiv 0 & \text{\dito}\quad\text{\dito}\quad f_1(\omega)^{24},\\
A\equiv 0, & C\equiv 1 & \text{\dito}\quad\text{\dito}\quad f_2(\omega)^{24}.
\end{array}}

Insbesondere ist also, wenn wir die Hauptform der Diskriminante $-4m$, $(1,0,m)$, zugrunde legen, $f(\sqrt{-m})^{24}$ bei ungeradem und $f_1(\sqrt{-m})^{24}$ bei geradem $m$ eine Klasseninvariante. Diese beiden Zahlen haben einen reellen positiven Wert, und sollen in den weiter unten folgenden Rechnungen vorzugsweise berücksichtigt werden.

Aus der Gleichung \Go{\Here-e-3-126-1}{(1)} schließen wir (Bd.~II, \Go{\Here-s-2-137}{\S\,154}, 11.), da $j(\omega)$ eine ganze algebraische Zahl ist, daß auch $f(\omega)^{24}$ eine ganze algebraische Zahl sein muß, und die Form der Gleichung \Go{\Here-e-3-126-1}{(1)} zeigt, daß die Norm dieser Zahl eine Potenz von 2 ist.

\NextFolio{3}{467}\WSec{3}{127}{Die Potenzen von $f(\omega)$ als Klasseninvarianten.}{Die Potenzen von f(ω) als Klasseninvarianten.}
Nach der Definition von $\gamma_2(\omega)$ ist:
\Weq{e-3-127-1}{1}{f(\omega)^8=\dfrac{f(\omega)^{24}-16}{\gamma_2(\omega)}.}

Ist $\omega$ die Wurzel einer Gleichung:
\Weq{e-3-127-2}{2}{A\omega^2+2B\omega+C=0,\quad AC-B^2=m,}
deren Diskriminante $-4m$ durch 3 nicht teilbar ist, so können wir, wenn nötig, durch Übergang zu einer äquivalenten Gleichung, $A$, $C$ als ungerade, $A$ durch 3 unteilbar und $B$ durch 3 teilbar voraussetzen. Dann aber sind nach den beiden vorigen Paragraphen $f(\omega)^{24}$ und $\gamma_2(\omega)$ Klasseninvarianten, und wir erhalten aus \Go{\Here-e-3-127-1}{(1)} den Satz:

3. \emph{Ist $\omega$ Wurzel einer quadratischen Form von negativer, durch 3 nicht teilbarer Diskriminante, deren beide äußere Koeffizienten ungerade, deren mittlerer Koeffizient durch 6 teilbar ist, so ist}
\[f(\omega)^8\]
\emph{eine Klasseninvariante.}

Um die Frage zu untersuchen, ob auch noch niedrigere Potenzen von $f(\omega)$ Klasseninvarianten sein können, machen wir Gebrauch von der Formel:
\Weq{e-3-127-3}{3}{f(\omega+2r)^6=i^{-r}f(\omega)^6,}
worin $r$ eine ganze Zahl ist; die Werte
\[\omega_r=\omega+2r\]
sind die Wurzeln von äquivalenten quadratischen Gleichungen
\[A\omega_r^2+2B_r\omega_r+C_r=0,\]
worin
\Weq{}{4}{B_r=B-2Ar,}
und hierin läßt sich $r$ nach dem Modul 4 so bestimmen, daß bei ungeradem $m$:
\Weq{}{5}{B_r\equiv 0,2,4,6\pmod{8}}
und bei geradem $m$:
\Weq{}{6}{B_r\equiv 1,3,5,7\pmod{8}.}

Wenn es nun gelingt, eine Gleichung mit rationalen Koeffizienten aufzufinden, der von den vier Werten \Go{\Here-e-3-127-3}{(3)} entweder nur
\NFolio{3}{468}der eine, der dem Werte $r=0$ oder zwei, die den Werten $r=0,2$ entsprechen, genügen, so folgt, daß $f(\omega)^6$ oder $f(\omega)^{12}$ Klasseninvarianten sind.

Ist außerdem $m$ durch 3 unteilbar, so kann man die $B_r$ alle durch 3 teilbar voraussetzen, und es folgt dann durch Kombination mit dem Satz 1.\Sic{3x745}, daß auch
\[f(\omega)^8f(\omega)^{-6}=f(\omega)^2 \quad\text{oder}\quad f(\omega)^{12}f(\omega)^{-8}=f(\omega)^4\]
unter den Klasseninvarianten enthalten sind.

Nachdem so unser nächstes Ziel bezeichnet ist, machen wir von dem Ergebnis des \Go{\Here-s-3-73}{\S\,73} Gebrauch, daß zwischen
\[v=f\!\left(\frac{c+\partial\omega}{a}\right)^{3},\quad u=f(\omega)^3\]
eine Modulargleichung:
\Weq{e-3-127-7}{7}{\Phi_n(u,v)=0}
besteht, wenn
\[a\partial=n,\quad c\equiv 0\pmod{16}\]
ist. Die hieraus abgeleitete Gleichung
\Weq{}{8}{\Phi_n(u,u)=0}
ist dann und nur dann befriedigt, wenn
\Weq{e-3-127-9}{9}{\dfrac{c+\partial\omega}{a}=\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega},}
worin $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ eine lineare Transformation der ersten oder zweiten Klasse ist, die [nach \Go{\Here-e-3-40-12}{\S\,40, (12)}] der Bedingung genügt:
\[\left(\frac{2}{\alpha-\beta}\right)e^{-\frac{\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)}=1,\]
oder der damit gleichbedeutenden:
\Weq{e-3-127-10}{10}{\alpha\gamma+\beta\delta+2\alpha^2-2\alpha\beta-2\alpha\delta\equiv 0\pmod{16}.}

Aus \Go{\Here-e-3-127-9}{(9)} folgt aber, wenn $\omega$ der Gleichung \Go{\Here-e-3-127-2}{(2)} genügt, wie wir \Go{\Here-s-3-126}{im vorigen Paragraphen} gesehen haben,
\Weq{}{11}{\begin{array}{ll}
n=y^2+mx^2, & \\
\alpha=Bx-y, & n\gamma=-Cx+c(Bx-y),\\
\beta=Ax, & n\delta=-Bx-y+Acx.
\end{array}}

Nehmen wir zunächst $m$ ungerade an, so können wir $n=m$, also $x=1$, $y=0$ setzen, und da $c$ durch 16 teilbar ist, folgt:
\[\alpha=B,\quad \beta=A,\quad \gamma\equiv -mC,\quad \delta\equiv -mB\pmod{8},\]
\NFolio{3}{469}also ergibt \Go{\Here-e-3-127-10}{(10)}:
\Weq{e-3-127-12}{12}{B\left(m\,\frac{A+C}{2} - (m+1)\,B + A\right) \equiv 0 \pmod{8}.}

Wenn nun $m \equiv 3 \pmod{4}$, so ist $A + C \equiv 0 \pmod{4}$ und der in \Go{\Here-e-3-127-12}{(12)} in der Klammer stehende Ausdruck ungerade, daher ist \Go{\Here-e-3-127-12}{(12)} \emph{nur} unter der Voraussetzung befriedigt, daß
\[B \equiv 0 \pmod{8}.\]

Wir wollen, um Wiederholungen zu vermeiden, bei den im folgenden auszusprechenden Theoremen ein- für allemal voraussetzen, daß $\omega$ die Wurzel einer solchen Gleichung \Go{\Here-e-3-127-3}{(3)} der Diskriminante\Sic{3x746} $-4m$ sei, in der $A$ ungerade, $B$ durch 8 teilbar sei. Damit ist also das Theorem bewiesen:

4. \emph{Ist $m \equiv 3 \pmod{4}$, so ist $f(\omega)^6$ Klasseninvariante.}

Ist ferner $m \equiv 5 \pmod{8}$, so reduziert sich die Kongruenz \Go{\Here-e-3-127-12}{(12)} auf:
\[B\left(\frac{5C - A}{2} + 2B\right) \equiv 0 \pmod{8},\]
und diese Bedingung ist erfüllt, wenn $B$ durch 4 teilbar ist, dagegen nicht erfüllt, wenn $B$ nur durch 2, nicht durch 4 teilbar ist. Daraus folgt:

5. \emph{Ist $m \equiv 5 \pmod{8}$, so ist $f(\omega)^{12}$ Klasseninvariante.}

Ist $m \equiv 1 \pmod{8}$, so läßt sich aus der Kongruenz \Go{\Here-e-3-127-12}{(12)} nichts schließen. Dies stimmt mit dem Umstande überein, daß in diesem Falle $\Phi_m(u, u)$ nur von $u^8$ abhängig ist. Um auch hier zu ähnlichen Resultaten zu gelangen, wenden wir die Transformation zweiter Ordnung an. Wir nehmen in \Go{\Here-e-3-127-7}{(7)}:
\Weq{}{13}{n \equiv 1 \pmod{8}}
und setzen:
\[u\,v = \pm \sqrt{2}^{3},\]
d.\,h.:
\[f\left(\frac{c + \partial\omega}{a}\right)^{3} f(\omega)^{3} = \pm \sqrt{2}^{3},\]
oder [\Go{\Here-e-3-34-18}{\S\,34, (18)}]:
\Weq{e-3-127-14}{14}{f\left(\frac{c + \partial\omega}{a}\right)^{3} = \pm f\left(\frac{\omega - 1}{\omega + 1}\right)^{3}.}

Die Gleichung \Go{\Here-e-3-127-7}{(7)} geht dadurch über in eine Gleichung:
\Weq{e-3-127-15}{15}{\Phi_n\left(u, \frac{\pm\sqrt{2}^{3}}{u}\right) = 0,}
\NFolio{3}{470}oder genauer gesagt, je nach der Wahl des Vorzeichens in zwei Gleichungen, die außer dem Produkt
\[\sqrt{2}\, f(\omega)^2\]
nur rationale Zahlkoeffizienten enthalten. Letzteres ersieht man daraus, daß in der Gleichung \Go{\Here-e-3-127-7}{(7)} nur solche Produkte $u^h v^k$ vorkommen, in denen $h+k$ gerade ist (vgl. den Anfang von \Go{\Here-s-3-74}{\S\,74}).

Die Relation \Go{\Here-e-3-127-14}{(14)} fordert nun, daß $\omega$ einer Gleichung
\Weq{e-3-127-16}{16}{\frac{c + \partial\omega}{a} = \frac{\gamma(\omega+1) + \delta(\omega-1)}{\alpha(\omega+1) + \beta(\omega-1)}}
genüge, in der $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ eine zur ersten oder zweiten Klasse gehörige lineare Transformation ist. Damit aber eine der beiden Gleichungen \Go{\Here-e-3-127-14}{(14)} wirklich erfüllt sei, ist nach \Go{\Here-e-3-40-12}{\S\,40, (12)} noch erforderlich:
\Weq{e-3-127-17}{17}{(\alpha - \beta)(\alpha + \beta + \gamma - \delta) \equiv 0 \pmod{8}.}

Nun folgt aber, wenn $\omega$ Wurzel der quadratischen Gleichung \Go{\Here-e-3-127-2}{(2)} ist, aus \Go{\Here-e-3-127-16}{(16)} wie oben:
\Weq{e-3-127-18}{18}{\begin{aligned}
\partial(\alpha + \beta) &= Ax, \\
\partial(\alpha - \beta) &= Bx + y, \\
c(\alpha - \beta) - a(\gamma - \delta) &= Cx, \\
c(\alpha + \beta) - a(\gamma + \delta) &= Bx - y, \\
2n &= y^2 + mx^2.
\end{aligned}}

Ist nun, wie vorausgesetzt war,
\[m \equiv 1 \pmod{8},\]
so setzen wir:
\[n = \frac{m+1}{2} \quad \text{oder} \quad \frac{m+9}{2},\]
je nachdem $m \equiv 1$ oder $\equiv 9 \pmod{16}$ ist, so daß auch $n \equiv 1 \pmod{8}$ wird, dann ist $x = 1$, $y = \pm 1$ oder $= \pm 3$ zu setzen, und wenn wir $A$ relativ prim zu $n$ voraussetzen, so wird $\partial = 1$, $a = n$, und aus \Go{\Here-e-3-127-18}{(18)} folgt:
\[\begin{aligned}
\alpha + \beta &= A, & n(\gamma - \delta) &= -C + c(B+y), \\
\alpha - \beta &= B + y, & n(\gamma + \delta) &= -B + y + cA.
\end{aligned}\]

Hiernach ergibt die Bedingung \Go{\Here-e-3-127-17}{(17)}, da $B+y$ ungerade, $c \equiv 0 \pmod{16}$ ist:
\[A \equiv C \pmod{8},\]
\NFolio{3}{471}was nur möglich ist, wenn $B \equiv 0 \pmod{4}$ ist. Um aber zu entscheiden, welche der beiden Gleichungen \Go{\Here-e-3-127-15}{(15)} erfüllt ist, kommt es nach \Go{\Here-e-3-40-12}{\S\,40, (12)} darauf an, ob
\[(\alpha - \beta)^2 - 1 + (\alpha - \beta)(\alpha + \beta + \gamma - \delta)\]
oder, was dasselbe ist,
\[(B+y)^2 - 1 + (B+y)(A - nC)\]
durch 16 oder nur durch 8 teilbar ist. Vermehrt man aber in diesem Ausdruck $B$ um ein ungerades Vielfache von 4, so verändert er sich um ein ungerades Vielfache von 8, woraus zu schließen, daß, je nachdem $B \equiv 0$ oder $\equiv 4 \pmod{8}$, die \emph{eine oder die andere} der beiden Gleichungen \Go{\Here-e-3-127-15}{(15)} befriedigt ist.

Damit ist bewiesen:

6. Ist $m \equiv 1 \pmod{8}$, \emph{so ist $\sqrt{2}\, f(\omega)^6$ Klasseninvariante}.

In den Fällen, wo $m \equiv 3 \pmod{4}$ ist, können wir noch einen Schritt weiter gehen. Wir haben in \Go{\Here-s-3-73}{\S\,73} neben den Schlaeflischen Modulargleichungen auch die Gleichungen
\Weq{e-3-127-19}{19}{\Phi_n(u_1, v_1) = 0}
kennen gelernt, die zwischen
\Weq{}{20}{u_1 = f_1(\omega)^3, \quad v_1 = \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right)^3}
bestehen, und aus \Go{\Here-e-3-73-10}{\S\,73, (10)}, \Go{\Here-e-3-73-15}{(15)} ergibt sich, daß, wenn $n \equiv 7 \pmod{8}$ vorausgesetzt wird, $\Phi_n(u_1, v_1)$ rational durch
\[u_1 v_1, \quad u_1^8 + v_1^8\]
dargestellt werden kann. Wenn wir also in \Go{\Here-e-3-127-19}{(19)}
\Weq{e-3-127-21}{21}{v_1 = f_1\left(\frac{c+\partial\omega}{a}\right)^3 = \pm f_2(\omega)^3, \quad u_1 = f_1(\omega)^3}
setzen, so wird
\[u_1 v_1 = \frac{\pm \sqrt{2}^{3}}{f(\omega)^3},\]
und $u_1^8 + v_1^8$ kann rational durch $f(\omega)^{24}$ ausgedrückt werden [\Go{\Here-e-3-34-11}{\S\,34, (11)}], d.\,h. es geht
\[\Phi_n(u_1, v_1) = 0\]
in eine oder, nach der Wahl des Vorzeichens, zwei rationale Gleichungen für
\[\xi = \sqrt{2}\, f(\omega)^3\]
über, die wir mit
\Weq{e-3-127-22}{22}{F(\pm\xi) = 0}
bezeichnen wollen.

\NFolio{3}{472}Die Gleichung \Go{\Here-e-3-127-22}{(22)} hat aber wieder eine Gleichung der Form \Go{\Here-e-3-127-21}{(21)} zur Folge, so daß in beiden die Vorzeichen übereinstimmen, und die Gleichung \Go{\Here-e-3-127-21}{(21)} fordert nach \Go{\Here-e-3-40-7}{\S\,40, (7)}:
\Weq{e-3-127-23}{23}{\begin{aligned}
&\frac{c + \partial\omega}{a} = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}, \quad \delta \equiv 0 \pmod{2}, \\
&\gamma^2 - 1 + \gamma(2\alpha - \delta) \equiv 0 \ \text{oder} \equiv 8 \pmod{16},
\end{aligned}}
und zwar gilt, je nachdem die eine oder die andere Kongruenz stattfindet, in \Go{\Here-e-3-127-21}{(21)} und \Go{\Here-e-3-127-22}{(22)} das eine oder das andere Vorzeichen.

Nehmen wir $m = n$, also $m \equiv -1 \pmod{8}$, so ergibt sich aus \Go{\Here-e-3-127-2}{(2)} und \Go{\Here-e-3-127-23}{(23)} ganz wie oben:
\[\begin{aligned}
\beta &= A, & n\gamma &= -C + cB, \\
\alpha &= B, & n\delta &= -B + cA,
\end{aligned}\]
also aus der zweiten Kongruenz \Go{\Here-e-3-127-23}{(23)}:
\[C^2 + CB - 1 \equiv 0 \ \text{oder} \equiv 8 \pmod{16},\]
woraus zunächst folgt, daß $B$ jedenfalls durch 8 teilbar sein muß; vermehren wir aber $B$ um ein ungerades Vielfache von 8, so geht die eine dieser Kongruenzen in die andere über, und infolgedessen geht in \Go{\Here-e-3-127-21}{(21)} das eine in das andere Vorzeichen über. Für ein bestimmtes $\omega$ besteht also nur die eine der beiden Gleichungen \Go{\Here-e-3-127-22}{(22)} und es folgt:

7. \emph{Ist $m \equiv 7 \pmod{8}$, so ist $\sqrt{2}\, f(\omega)^3$ Klasseninvariante.}

Wenn wir einer durch alle bekannten Beispiele bestätigten Induktion vertrauen dürfen, so besteht noch das folgende Theorem:

8. \emph{Ist $m \equiv 3 \pmod{8}$, so ist $f(\omega)^3$ Klasseninvariante.}

Indessen fehlt hierfür noch der allgemeine Beweis.

Ist $m \equiv 2 \pmod{4}$, so wenden wir dasselbe Verfahren an, wie oben im Falle $m \equiv 1 \pmod{8}$.

Wir setzen:
\Weq{e-3-127-24}{24}{2n = m + y^2,}
und nehmen $y = 0$ oder $= \pm 2$, so daß $n \equiv 1 \pmod{4}$ wird.

Wenn wir dann in der Gleichung \Go{\Here-e-3-127-19}{(19)}
\Weq{}{25}{v_1 = f_2\left(\frac{\omega}{2}\right)^3 = \frac{\sqrt{2}^{3}}{f_1(\omega)^3}, \quad u_1 = f_1(\omega)^3}
setzen, so ergibt sich eine Gleichung, die nur $\sqrt{2}\, f_1(\omega)^6$ und rationale Koeffizienten enthält. \Go{\Here-e-3-127-19}{(19)} ist aber nur dann erfüllt [\Go{\Here-e-3-40-7}{\S\,40, (7)}], wenn
\Weq{e-3-127-26}{26}{\Folio{3}{473}\frac{c+\partial\omega}{a} = \frac{2\gamma+\delta\omega}{2\alpha+\beta\omega}, \quad \delta \equiv 0 \pmod{2}}
und außerdem
\Weq{}{27}{\gamma^2 - 1 + \gamma(2\alpha-\delta) \equiv 0 \pmod{16};}
aus \Go{\Here-e-3-127-26}{(26)} und \Go{\Here-e-3-127-24}{(24)} folgt:
\[\begin{aligned}
2\alpha &= B+y, & 2n\gamma &\equiv -C\\
\beta &= A, & 2n\delta &\equiv -(B-y)
\end{aligned} \pmod{16},
\Sic{3x747}\]
und daraus schließt man wie oben:

9. \emph{Ist $m \equiv 2 \pmod{4}$, so ist $\sqrt{2}\,f_1(\omega)^6$ Klasseninvariante.}

Wiederum weisen sämtliche Beispiele darauf hin, daß, wenn
$m \equiv 4 \pmod{8}$ ist, $\sqrt{2}\,f_1(\omega)^{12}$ \emph{Klasseninvariante ist}. Aber
auch hierfür fehlt noch der Beweis. Wenn $m$ durch 8 teilbar
ist, tritt eine Reduktion nicht ein.

In den Fällen 4. bis 8. ergibt sich\Sic{3x748} nach 3. eine weitere
Reduktion auf die dritte Wurzel, wenn $m$ nicht durch 3 teilbar
ist. Demnach erhalten wir folgende Fälle:
\[m \equiv \pm 1 \pmod{3},\]
\[\Tight \begin{array}{lll}
 & & \text{Klasseninvariante}\\
1) & m \equiv 3 \pmod{4} & f(\omega)^2,\\
2) & m \equiv 5 \pmod{8} & f(\omega)^4,\\
3) & m \equiv 1 \ \text{\dito} & \sqrt{2}\,f(\omega)^2,\\
4) & m \equiv 7 \ \text{\dito} & \sqrt{2}\,f(\omega),\\
5) & m \equiv 3 \ \text{\dito} & f(\omega),\\
6) & m \equiv 2 \ \text{\dito} & \sqrt{2}\,f_1(\omega)^2,\\
7) & m \equiv 4 \ \text{\dito} & \sqrt{2}\,f_1(\omega)^4,
\end{array}\]
wovon freilich die Fälle 5) und 7) nur durch Induktion geschlossen
sind.

Die Klasseninvarianten $f(\omega)$ eignen sich ganz besonders zur
numerischen Berechnung, weil sie unter allen die einfachsten
Resultate liefern. Wir geben daher zunächst eine größere Reihe
von Beispielen, die sich auf Grund unserer bisherigen Entwickelungen leicht ableiten lassen, und die zugleich die Methoden
kennen lehren, deren man sich auch zu weiter fortgesetzten Rechnungen dieser Art bedienen kann.

Es wird bei diesen Berechnungen häufig die Aufgabe gestellt,
reduzible, ganze rationale Funktionen in Faktoren zu zerlegen.
Eine solche Zerlegung ist, wenn sie gefunden ist, natürlich sofort
\NFolio{3}{474}zu verifizieren; aber auch das Auffinden der Faktoren gelingt
leicht, wenigstens soweit die Rechnungen bis jetzt fortgesetzt sind,
da man häufig in den späteren Fällen früher gefundene Resultate benutzen kann, und überdies die allgemeine Form der Faktoren kennt. Beispiele werden dies erläutern.

\WSec{3}{128}{Die ersten Fälle der Berechnung von $f(\sqrt{-m})$.}{Die ersten Fälle der Berechnung von f(√-m).}
Setzen wir in der kubischen Gleichung:
\Weq{e-3-128-1}{1}{u^3 - \gamma_2(\omega)\,u - 16 = 0,}
deren Wurzeln nach \Go{\Here-s-3-54}{\S\,54}
\[f(\omega)^8, \quad -f_1(\omega)^8, \quad -f_2(\omega)^8\]
sind, $\omega = i$, also [\Go{\Here-e-3-125-16}{\S\,125, (16)}], $\gamma_2 = 12$, so folgt:
\[u^3 - 12u - 16 = 0,\]
eine Gleichung, deren einzige positive Wurzel $u = 4$ ist, so daß
wir in Übereinstimmung mit \Go{\Here-s-3-126}{\S\,126} erhalten:
\Weq{}{2}{f(i) = \sqrt[4]{2};}
setzen wir $\omega = \sqrt{-2}$, also $\gamma_2 = 20$ [\Go{\Here-e-3-125-17}{\S\,125, (17)}], so erhalten
wir aus \Go{\Here-e-3-128-1}{(1)} die Gleichung:
\[u^3 - 20u - 16 = 0\]
mit der einzigen rationalen Wurzel $-4$. Da aber nach den
Sätzen der beiden vorhergehenden Paragraphen $f_1(\sqrt{-2})^8$ rational
sein muß, so ist:
\Weq{}{3}{f_1(\sqrt{-2}) = \sqrt[4]{2}.}

Wir setzen ferner $\omega = e^{\frac{2\pi i}{3}}$, also $\gamma_2(\omega) = 0$ (\Go{\Here-s-3-117}{\S\,117}) und
erhalten aus \Go{\Here-e-3-128-1}{(1)}:
\[u^3 = 16.\]

Dieser Gleichung genügt [\Go{\Here-e-3-34-19}{\S\,34, (19)}]:
\[u = -f_2\left(\frac{-1+\sqrt{-3}}{2}\right)^8 = \frac{16\,e^{\frac{2\pi i}{3}}}{f(\sqrt{-3})^8},\]
woraus der reelle positive Wert:
\Weq{}{4}{f(\sqrt{-3}) = \sqrt[3]{2}.}

Um die übrigen Resultate des \Go{\Here-s-3-125}{\S\,125} anwenden zu können,
setzen wir
\[m = 7, \quad 11, \quad 19, \quad 43, \quad 67, \quad 163,\]
\NFolio{3}{475}und benutzen die aus \Go{\Here-e-3-34-19}{\S\,34, (19)} folgende Formel:
\[f(\omega)\,f_2\left(\frac{-3+\omega}{2}\right) = e^{-\frac{\pi i}{8}}\sqrt{2}.\]

Demnach ist, wenn wir
\[f(\sqrt{-m}) = x\]
setzen, $x$ nach \Go{\Here-e-3-128-1}{(1)} die reelle positive Wurzel der Gleichung
\Weq{e-3-128-5}{5}{x^{24} + \gamma_2\left(\frac{-3+\sqrt{-m}}{2}\right) x^{16} - 2^8 = 0.}

Für $m = 7$ erhalten wir nach \Go{\Here-e-3-125-18}{\S\,125, (18)}
\Weq{e-3-128-6}{6}{f(\sqrt{-7}) = \sqrt{2},}
während in den anderen Fällen, nach Einsetzen der Werte für $\gamma_2$,
sich die Gleichung \Go{\Here-e-3-128-5}{(5)} erst in zwei Faktoren 12ten, diese wieder
in zwei Faktoren 6ten und schließlich diese in zwei 3ten Grades
spaltet. Die so erhaltenen Gleichungen sind kubische Gleichungen
für $x^8$, $x^4$, $x^2$, $x$, von denen wir jedesmal nur die beibehalten,
die eine reelle positive Wurzel hat, der schließlich $f(\sqrt{-m})$
selbst genügt.

Um die erste Zerlegung zu finden, setzen wir die Gleichung
\Go{\Here-e-3-128-5}{(5)} in die Form:
\[(x^{12} - a x^4)^2 - (b x^8 + c)^2 = 0,\]
und haben die \emph{ganzen} Zahlen $a$, $b$, $c$ aus den Gleichungen:
\[2a + b^2 = -\gamma_2, \quad 2bc = a^2, \quad c^2 = 2^8\]
zu bestimmen, also $c = \pm 16$; die Gleichung 12ten Grades mit
positiver Wurzel lautet also:
\[x^{12} - b x^8 - a x^4 - 16 = 0.\]

Die Zahlen $a$, $b$ bestimmen sich aus den obigen Gleichungen
leicht, und so findet man schließlich die gesuchten kubischen
Gleichungen. Man erhält z.\,B. für $m = 11$ successive
\[\begin{aligned}
x^{12} - 8x^8 + 16x^4 - 16 &= 0,\\
x^6 - 4x^2 - 4 &= 0,\\
x^3 - 2x^2 + 2x - 2 &= 0.
\end{aligned}\]

In den fünf Fällen des \Go{\Here-s-3-125}{\S\,125} findet man folgende Gleichungen:
\Weq{}{7}{x = f(\sqrt{-11}), \quad x^3 - 2x^2 + 2x - 2 = 0,}
\Weq{e-3-128-8}{8}{\Tight x = f(\sqrt{-19}), \quad x^3 - 2x - 2 = 0,}
\Weq{}{9}{\Tight x = f(\sqrt{-43}), \quad x^3 - 2x^2 - 2 = 0,}
\Weq{}{10}{\Tight x = f(\sqrt{-67}), \quad x^3 - 2x^2 - 2x - 2 = 0,}
\Weq{}{11}{\Tight x = f(\sqrt{-163}), \quad x^3 - 6x^2 + 4x - 2 = 0.}

\NextFolio{3}{476}\WSec{3}{129}{Anwendung der Transformation zweiter Ordnung zur Berechnung von Klasseninvarianten.}{Anwendung der Transformation zweiter Ordnung zur Berechnung von Klasseninvarianten.}
Die Transformation zweiter Ordnung läßt sich, wenn nötig
in mehrmaliger Wiederholung, auf alle solche Diskriminanten
$-4m$ anwenden, für die $y^2 + m x^2$ eine Potenz von 2 ist, also
z.\,B. auf $m = 7$, $15$, $23$, $31$.

Diese Rechnungen sind aber beschwerlich, und wir werden
einfachere Wege finden, um in diesen Fällen zum Ziele zu kommen.
Bessere Dienste leistet die Transformation zweiter Ordnung, um
aus einer bekannten Klasseninvariante eine neue zu finden, die zu
einer Diskriminante gehört, die das Vierfache der ersteren ist.

Dazu führen folgende Formeln:

Nach \Go{\Here-s-3-34}{\S\,34} ist:
\[f_1(\omega)^8 + f_2(\omega)^8 = f(\omega)^8,\]
\[\Tight f_1(\omega)^8 f_2(\omega)^8 = \frac{16}{f(\omega)^8},\]
woraus
\[f_1(\omega)^8 - f_2(\omega)^8 = \frac{\sqrt{f(\omega)^{24} - 64}}{f(\omega)^4}.\]

Das Vorzeichen der Wurzel wechselt nur für $f(\omega)^{24} = 64$,
also für $\omega = i$, und ist, solange $-i\omega$ reell und größer als 1
ist, positiv zu nehmen, da die linke Seite für ein verschwindendes
$q$ positiv unendlich wird. Es ergibt sich daraus:
\[2 f_2(\omega)^8 = \frac{f(\omega)^{12} - \sqrt{f(\omega)^{24} - 64}}{f(\omega)^4},\]
oder
\[f_2(\omega)^8 f(\omega)^4 \left[f(\omega)^{12} + \sqrt{f(\omega)^{24} - 64}\right] = 32,\]
und auf dieselbe Weise:
\[f_2(\omega)^8 f_1(\omega)^4 \left[f_1(\omega)^{12} + \sqrt{f_1(\omega)^{24} + 64}\right] = 32.\]

Ferner ist nach \Go{\Here-e-3-34-16}{\S\,34, (16)}:
\[f_1(2\omega)\,f_2(\omega) = \sqrt{2},\]
woraus
\Weq{}{1}{\begin{aligned}
2 f_1(2\omega)^8 &= f(\omega)^4\left[f(\omega)^{12} + \sqrt{f(\omega)^{24} - 64}\right],\\
&= f_1(\omega)^4\left[f_1(\omega)^{12} + \sqrt{f_1(\omega)^{24} + 64}\right].
\end{aligned}}

Diese Formeln können dazu dienen, wenn $f(\omega)$ oder $f_1(\omega)$
bekannt ist, $f_1(2\omega)$ zu berechnen, also $f_1(\sqrt{-4m})$ aus $f(\sqrt{-m})$
\NFolio{3}{477}oder $f_1(\sqrt{-m})$. Auf diese Weise findet man sehr leicht, wenn
man aus den Formeln \Go{\Here-s-3-128}{des vorigen Paragraphen} $f(i)$, $f_1(\sqrt{-2})$,
$f(\sqrt{-3})$, $f(\sqrt{-7})$ entnimmt:
\Weq{}{2}{f_1(\sqrt{-4})^8 = 8,}
\Weq{}{3}{\Tight f_1(\sqrt{-16})^8 = 8\sqrt2(1+\sqrt2)^2,}
\Weq{}{4}{\Tight f_1(\sqrt{-8})^8 = 8(1+\sqrt2),}
\Weq{}{5}{\Tight f_1(\sqrt{-32})^8 = 32(1+\sqrt2)^2+8\sqrt2\sqrt{8(1+\sqrt2)^4+(1+\sqrt2)}.}

Setzen wir:
\[f_1(\sqrt{-32})^8 = 8x,\]
so ist $x$ Wurzel der biquadratischen Klassengleichung:
\Weq{}{6}{(x^2-24x-2)^2-8(8x+1)^2=0,}
die durch Adjunktion von $\sqrt2$ in zwei quadratische Gleichungen
\[x^2-8(1\pm\sqrt2)^2x-2(1\pm\sqrt2)=0\]
zerfällt. Ferner finden wir so:
\Weq{}{7}{f_1(\sqrt{-12})^4 = 2\sqrt[6]{2}(1+\sqrt3),}
\Weq{}{8}{\Tight f_1(\sqrt{-28})^4 = 2\sqrt2(3+\sqrt7).}

Auf andere Fälle werden wir diese Methode später noch anwenden.

\WSec{3}{130}{Berechnung von Klasseninvarianten aus den Schlaeflischen Modulargleichungen.}{Berechnung von Klasseninvarianten aus den Schlaeflischen Modulargleichungen.}
I. Wenn wir in einer der Gleichungen zwischen $u=f(\omega)$
und $v=f(n\omega)$ oder zwischen $u=f_1(\omega)$, $v=f_1(n\omega)$ (\Go{\Here-s-3-73}{\S\,73}),
für $u$ einen der bekannten Werte von $f(\sqrt{-m})$ oder $f_1(\sqrt{-m})$
einsetzen, so erhalten wir eine Gleichung, welcher $f(\sqrt{-n^2m})$
oder $f_1(\sqrt{-n^2m})$ genügt.

Diese Gleichung enthält unter Umständen noch fremde Faktoren, die man
aufzusuchen und zu beseitigen hat.

Ist $n$ eine Primzahl, so erhalten wir nach \Go{\Here-s-3-123}{\S\,123} vollständigen
Aufschluß über diese überflüssigen Faktoren. Geht $n$ in $m$ auf,
so ist in der betreffenden Gleichung ein zur Determinante $-m$
gehöriger Linearfaktor abzusondern, ist $-m$ quadratischer Nichtrest
von $n$, so sind überflüssige Faktoren überhaupt nicht vorhanden,
ist $-m$ quadratischer Rest von $n$, so ist ein zur Diskriminante
\NFolio{3}{478}$-4m$ gehöriger quadratischer Faktor abzusondern, und
wenn $m=1$ ist, so ist die nach Absonderung der fremden
Faktoren übrig bleibende Gleichung ein Quadrat.

Als Beispiele für diese Fälle nehmen wir:
\[\begin{aligned}
&1. & m&=3, & n&=3, & &\text{Absonderung eines Linearfaktors.}\\
&2. & m&=2, & n&=5, & &\text{kein fremder Faktor.}\\
&3. & m&=2, & n&=3, & &\text{Absonderung eines quadratischen Faktors.}\\
&4. & m&=1, & n&=3, & &\text{Quadrat.}\\
&5. & m&=1, & n&=5, & &\text{Quadrat nach Absonderung eines quadratischen Faktors.}\\
&6. & m&=1, & n&=7, & &\text{Quadrat.}
\end{aligned}\]

Im Falle 1. hat man in der auf den Transformationsgrad $n=3$
bezüglichen Formel des \Go{\Here-s-3-73}{\S\,73} zu setzen:
\[u^3=2,\quad v^3=f(\sqrt{-27})^3=2x,\]
also
\[A=x^2+\frac{1}{x^2},\quad B=4x-\frac{2}{x},\]
und folglich:
\[x^4-4x^3+2x+1=(x-1)(x^3-3x^2-3x-1)=0,\]
so daß man für $m=27$ erhält:
\Weq{}{1}{f(\sqrt{-27})^3=2x,\quad x^3-3x^2-3x-1=0.}

Im Falle 2. setzen wir im System II. des \Go{\Here-s-3-73}{\S\,73} ($n=5$):
\[u_1=f_1(\sqrt{-2})=\sqrt[4]{2},\quad v_1=f_1(\sqrt{-50})=\sqrt[4]{2}\,x,\]
\[\Tight A_1=\frac{1}{x^3}-x^3,\quad B_1=2\Bigl(x^2+\frac{1}{x^2}\Bigr),\]
so daß man (ohne fremden Teiler) die Gleichung 6ten Grades:
\Weq{e-3-130-2}{2}{\frac{1}{x^3}-x^3+2\Bigl(x^2+\frac{1}{x^2}\Bigr)=0,\quad f_1(\sqrt{-50})=\sqrt[4]{2}\,x}
erhält, die sich für
\[y=\frac{1}{x}-x\]
auf den dritten Grad reduziert:
\Weq{}{3}{y^3+2y^2+3y+4=0.}

\NFolio{3}{479}Im Falle 3. setzen wir im System II. des \Go{\Here-s-3-73}{\S\,73} ($n=3$):
\[u_1=\sqrt[4]{2},\quad v_1^3=f_1(\sqrt{-18})^3=\sqrt[4]{2}\,x,\]
\[\Tight A_1=\frac{2}{x^2}-\frac{x^2}{2},\quad B_1=2x+\frac{4}{x},\]
\[\Tight x^4-4x^3-8x-4=(x^2+2)(x^2-4x-2),\]
also
\Weq{e-3-130-4}{4}{x^2-4x-2=0,\quad f_1(\sqrt{-18})^3=\sqrt[4]{2}\,x.}

Die Auflösung von \Go{\Here-e-3-130-4}{(4)} ergibt:
\Weq{}{5}{x=2+\sqrt6.}

Im Falle 4. ist:
\[u=f(i)=\sqrt[4]{2},\quad v^3=f(\sqrt{-9})^3=\sqrt[4]{2}\,x,\]
\[\Tight A=\frac{x^2}{2}+\frac{2}{x^2},\quad B=2x-\frac{4}{x},\]
\[\Tight x^4-4x^3+8x+4=(x^2-2x-2)^2=0,\]
also
\Weq{}{6}{x^2-2x-2=0,\quad f(\sqrt{-9})^3=\sqrt[4]{2}\,x,}
\Weq{}{7}{\Tight x=1+\sqrt3.}

Im Falle 5.:
\[u=f(i)=\sqrt[4]{2},\quad v=f(\sqrt{-25})=\sqrt[4]{2}\,x,\]
\[\Tight A=x^3+\frac{1}{x^3},\quad B=2\Bigl(x^2-\frac{1}{x^2}\Bigr),\]
\[\Tight x^3+\frac{1}{x^3}-2\Bigl(x^2-\frac{1}{x^2}\Bigr)=\Bigl(x+\frac{1}{x}\Bigr)\Bigl(x-\frac{1}{x}-1\Bigr)^2=0.\]
\Weq{}{8}{\Tight x-\frac{1}{x}-1=0,\quad f(\sqrt{-25})=\sqrt[4]{2}\,x,}
\Weq{}{9}{\Tight x=\frac{1+\sqrt5}{2}.}

Endlich setzen wir für $n=7$:
\[u=\sqrt[4]{2},\quad v=f(\sqrt{-49})=\frac{x}{\sqrt[4]{2}}\]
und finden
\[\begin{aligned}
0 &= (x^8-4x^7+28x^4-32x+16)\\
  &= (x^4-2x^3-2x^2-4x+4)^2,
\end{aligned}\]
woraus leicht durch Auflösung einer quadratischen Gleichung:
\Weq{e-3-130-10}{10}{x+\frac{2}{x}=1+\sqrt7,\quad x=\sqrt[4]{2}\,f(\sqrt{-49}).}

\NFolio{3}{480}Auf dieselbe Weise sind die in der Tabelle am Ende aufgeführten
Klasseninvarianten für
\[m=75,\quad 36,\quad 100,\quad 63,\quad 175\]
berechnet, und diese Rechnungen lassen sich auch noch weiter
fortsetzen.

II. Aus den Schlaeflischen Modulargleichungen läßt sich noch auf
verschiedene andere Arten für die Berechnung von Klasseninvarianten
Nutzen ziehen.

Setzen wir
\[\omega=-\frac{m}{\omega},\quad \omega=\sqrt{-m},\]
so wird
\Weq{}{11}{f(\omega)=f\Bigl(\frac{\omega}{m}\Bigr)=f(\sqrt{-m});}
wenn also in der Modulargleichung für den Transformationsgrad $m$
\[u=v\]
gesetzt wird, so ergibt sich eine Gleichung, unter deren Wurzeln
$u=f(\sqrt{-m})$ vorkommt. In dem System I. des \Go{\Here-s-3-73}{\S\,73} ist dann
immer $A=2$ zu setzen, und es ergeben sich die Formeln:
\[m=3,\quad B=u^6-\frac{8}{u^6}=2,\]
\[\Tight m=5,\quad B=u^4-\frac{4}{u^4}=2,\]
\[\Tight m=7,\quad B=u^6+\frac{8}{u^6}=9,\]
\[\Tight m=11,\quad B=u^2-\frac{2}{u^2},\quad B^5-B^3-2B=2,\]
\[\Tight m=13,\quad B=u^{12}-\frac{64}{u^{12}}=9\cdot2^5,\]
\[\Tight m=17,\quad B=u^8+\frac{16}{u^8},\quad B^2-68B-544=0,\]
\[\Tight m=19,\quad B=u^6-\frac{8}{u^6},\quad B^3-38B^2+252B-648=0.\]

Die Fälle $m=3,7,11,19$ ergeben keine neuen Resultate, können
aber zur Verifizierung der früher gefundenen verwandt werden;
aus $m=5,13$ erhalten wir durch Auflösung einer
quadratischen Gleichung:
\Weq{}{12}{\Folio{3}{481}f(\sqrt{-5})^4 = 1 + \sqrt5,}
\Weq{}{13}{\Tight f(\sqrt{-13})^4 = 3 + \sqrt{13}.}

Für $m = 17$ ist die Klassenzahl 4, also die oben angegebene
Gleichung, die in bezug auf $u^8$ vom 4ten Grade ist, die Klassengleichung.
Löst man sie in bezug auf $B$ auf, so erhält man:
\[\begin{aligned}
u^8 + \frac{16}{u^8} &= 34 + 10\sqrt{17}, \\
u^4 + \frac{4}{u^4} &= 5 + \sqrt{17}, \\
\left(u^2 + \frac{2}{u^2}\right)^2 &= \frac{(1+\sqrt{17})^2}{2}.
\end{aligned}\]
Wenn man also
\[\sqrt2\,x = f(\sqrt{-17})^2\]
setzt, so erhält man für $x$ die quadratische Gleichung:
\Weq{}{14}{x + \frac1x = \frac{1+\sqrt{17}}{2}.}

III. Wir setzen für $\omega$ die Wurzel der quadratischen
Gleichung:
\[2\omega^2 + 2r\omega + n = 0,\]
worin $n$ eine ungerade ganze Zahl bedeutet und $r$ eine ganze
Zahl, deren Quadrat kleiner als $2n$ ist, also:
\Weq{e-3-130-15}{15}{2\omega + 2r = -\frac{n}{\omega},}
\Weq{e-3-130-16}{16}{\Tight \omega = \frac{-r+\sqrt{-m}}{2}, \quad m = 2n-r^2.}

Es ist dann nach \Go{\Here-s-3-34}{\S\,34}:
\Weq{}{17}{f_2(\omega) f_1(2\omega+2r) = e^{-\frac{r\pi i}{12}}\sqrt2,}
und nach \Go{\Here-e-3-130-15}{(15)}, \Go{\Here-e-3-130-16}{(16)}:
\Weq{}{18}{f_2(\omega) f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{12}}\sqrt2,}
\Weq{}{19}{\Tight f_2(\omega) = \frac{e^{-\frac{r\pi i}{12}}\sqrt2}{f_1(r+\sqrt{-m})};}
setzen wir also, je nachdem $r$ und folglich auch $m$ gerade oder
ungerade ist,
\Weq{}{20}{x = f_1(\sqrt{-m}), \quad x = f(\sqrt{-m}),}
\NFolio{3}{482}so wird
\Weq{}{21}{f_2(\omega) = \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x}, \quad f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,}
und diese Werte hat man für $u_1$, $v_1$ in das System II., \Go{\Here-s-3-73}{\S\,73} zu
substituieren, um eine Gleichung für $x$ zu erhalten.

Indem man für $r$ die verschiedenen zulässigen Werte setzt,
bekommt man aus \Go{\Here-e-3-130-16}{(16)}:
\[\begin{aligned}
n &= 3, & m &= 6,\ 5,\ 2,\\
n &= 5, & m &= 10,\ 9,\ 6,\ 1,\\
n &= 7, & m &= 14,\ 13,\ 10,\ 5,\\
n &= 11, & m &= 22,\ 21,\ 18,\ 13,\ 6,\\
n &= 13, & m &= 26,\ 25,\ 22,\ 17,\ 10,\ 1,\\
n &= 17, & m &= 34,\ 33,\ 30,\ 25,\ 18,\ 9,\\
n &= 19, & m &= 38,\ 37,\ 34,\ 29,\ 22,\ 13,\ 2.
\end{aligned}\]

Als einfaches Beispiel wählen wir $n = 7$ und erhalten aus
\Go{\Here-s-3-73}{\S\,73}, II.:
\[\frac{x^8}{4} + \frac{4}{x^8} = 7 + 4\sqrt2 \cos\frac{r\pi}{4}.\]

Daraus ergibt sich für $r = 0$:
\Weq{}{22}{\frac{x^2}{\sqrt2} + \frac{\sqrt2}{x^2} = 1+\sqrt2, \quad x = f_1(\sqrt{-14}),}
für $r=1$ das bereits bekannte
\Weq{}{23}{f(\sqrt{-13})^4 = 3+\sqrt{13},}
für $r=2$:
\Weq{e-3-130-24}{24}{f_1(\sqrt{-10})^2 = \frac{1+\sqrt5}{\sqrt2}.}

Als zweites Beispiel nehmen wir noch $n = 13$ und erhalten:
\Weq{e-3-130-25}{25}{A_1 = \frac{\sqrt2}{x^2} - \frac{x^2}{\sqrt2}, \quad B_1 = 16\cos\frac{r\pi}{2};}
für $r = 0, 4$, also $m = 26, 10$ ergibt sich hieraus $B_1 = 16$, und
folglich nach \Go{\Here-s-3-73}{\S\,73}:
\[A_1^7 - 6A_1^5 + A_1^3 + 20A_1 + 16 = 0,\]
während für $r=2$, also $m=22$ in dieser Gleichung $A_1$ in
$-A_1$ zu verwandeln ist.

Man findet aber leicht die Zerlegung:
\Weq{}{26}{A_1^7 - 6A_1^5 + A_1^3 + 20A_1 + 16 = (A_1+1)^2(A_1-2)^2(A_1^3+2A_1^2+A_1+4).}

\NFolio{3}{483}Ist $-i\omega > \sqrt2$, so ist auch $f_1^2(\omega) > \sqrt2$, denn $f_1(\omega)^2$ geht,
während $-i\omega$ von $\sqrt2$ bis $\infty$ geht, ebenfalls, und zwar stets
wachsend\footnote{Aus \Go{\Here-e-3-54-11}{\S\,54, (11)} folgt nämlich durch die Substitution $(\omega, 1-\frac1{\omega})$:
\[d\,f_1(\omega)^8 = -\frac{\pi i}{3}\vartheta_{10}^4\left[f(\omega)^8+f_1(\omega)^8\right]d\omega. \Sic{3x749}\]},
von $\sqrt2$ bis $\infty$, und folglich ist $A_1$ negativ für
$r = 0, 2, 4$.

Der erste Faktor $A_1+1$ verschwindet, wie aus dem schon
bekannten Resultat \Go{\Here-e-3-130-24}{(24)} hervorgeht, für $r = 4$; daher verschwindet
der dritte Faktor $A_1^3+2A_1^2+A_1+4$ für $r = 0$, während
$A_1+2$ für $r = 2$ verschwindet.

Wir erhalten also nach \Go{\Here-e-3-130-25}{(25)}:
\Weq{}{27}{f_1(\sqrt{-10})^2 = \sqrt2\,y, \quad y - \frac1y = 1,}
\Weq{}{28}{\Tight f_1(\sqrt{-22})^2 = \sqrt2\,y, \quad y - \frac1y = 2,}
\Weq{e-3-130-29}{29}{\Tight f_1(\sqrt{-26})^2 = \sqrt2\,y, \quad y^6-2y^5-2y^4+2y^2-2y-1=0.}

\Strich

IV. Als Beispiel für eine andere Art der Verwendung der
Schlaeflischen Modulargleichungen, die zu der sonst schwer zugänglichen
Klasseninvariante $f(\sqrt{-41})$ führt, möge das Folgende
dienen.

Wir setzen:
\Weq{e-3-130-30}{30}{2n\omega^2 + 2r\omega + n = 0,}
\Weq{}{31}{\Tight \omega = \frac{-r+\sqrt{-m}}{2n}, \quad m = 2n^2-r^2.}

Es kann hierin $r$ jede Zahl bedeuten, die $m$ positiv macht,
die aber mit $n$ keinen Teiler gemeinschaftlich hat [weil sonst
\Go{\Here-e-3-130-30}{(30)} imprimitiv ist]. Es wird dann nach \Go{\Here-s-3-34}{\S\,34}:
\Weq{}{32}{f_2\left(\frac{\omega}{n}\right) = f_1[2(n\omega+r)] = \frac{e^{-\frac{r\pi i}{12}}\sqrt2}{f_2(n\omega)},}
\[\Tight f_1[2(n\omega+r)] = f_1(r+\sqrt{-m}) = e^{-\frac{r\pi i}{24}}x,\]
\NFolio{3}{484}also:
\[f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,\]
\[\Tight f_2(n\omega) = \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x},\]
wenn, je nachdem $r$ gerade oder ungerade ist,
\Weq{}{33}{x = f_1(\sqrt{-m}) \quad\text{oder}\quad = f(\sqrt{-m})}
gesetzt wird. Nehmen wir also in der zu $n$ gehörigen Modulargleichung
II., \Go{\Here-s-3-73}{\S\,73}:
\[u_1 = f_2(\omega),\]
\[\Tight v_1 = \left(\frac2n\right) f_2(n\omega) = \left(\frac2n\right) \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x}\]
oder
\[v_1 = f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,\]
so ergeben sich zwei Gleichungen, aus denen man durch Elimination
von $u_1$ eine Gleichung für $x$ herleitet.

Um für $n = 5$ diese Rechnung durchzuführen, setzen wir:
\Weq{e-3-130-34}{34}{\begin{aligned}
x f_2(\omega) &= \sqrt2\,e^{-\frac{5r\pi i}{24}}\xi, \\
\frac{x}{f_2(\omega)} &= e^{-\frac{5r\pi i}{24}}\eta,
\end{aligned}\Sic{3x750}}
woraus man, entsprechend den beiden Annahmen für $v_1$, für ein
ungerades $r$ die Gleichungen erhält:
\Weq{e-3-130-35}{35}{\begin{aligned}
\xi^3+\frac1{\xi^3}+2\left(\eta^2-\frac1{\eta^2}\right)&=0, \\
\eta^3+\frac1{\eta^3}+2\left(\xi^2-\frac1{\xi^2}\right)&=0.
\end{aligned}}

Diese Gleichungen gelten für $r = 1, 3, 7$, die zu den Werten
$m = 49, 41, 1$ gehören.

Subtrahiert man die beiden Gleichungen \Go{\Here-e-3-130-35}{(35)}, so kann man
den Faktor $\xi - \eta$ abwerfen, der nur für $m = 1$ verschwinden
kann:
\[[(\xi+\eta)^2 - \xi\eta]\left(1-\frac1{\xi^3\eta^3}\right) - 2(\xi+\eta)\left(1+\frac1{\xi^2\eta^2}\right) = 0,\]
\NFolio{3}{485}und wenn man die beiden Gleichungen \Go{\Here-e-3-130-35}{(35)} addiert:
\[\begin{aligned}
&[(\xi+\eta)^3-3\,\xi\eta(\xi+\eta)]\left(1+\frac{1}{\xi^3\eta^3}\right)\\
&+\,2[(\xi+\eta)^2-2\,\xi\eta]\left(1-\frac{1}{\xi^2\eta^2}\right)=0.
\end{aligned}\]

Es ist aber nach \Go{\Here-e-3-130-34}{(34)}:
\[\sqrt2\,\xi\eta=x^2,\]
und man erhält also eine Gleichung für $x^2$, wenn man $(\xi+\eta)$
eliminiert. Diese Gleichung wird nach dem gewöhnlichen Eliminationsverfahren, wenn man
\[z=\frac{x^2}{\sqrt2}+\frac{\sqrt2}{x^2}\]
setzt, in der Form
\Weq{e-3-130-36}{36}{z^6-9\,z^5+20\,z^4+6\,z^3-19\,z^2-17\,z-6=0}
gefunden. Hierin ist aber noch der auf die Determinante $-49$ bezügliche
Faktor enthalten. Für diesen ist [nach Formel \Go{\Here-e-3-130-10}{(10)}]:
\[z=2+\sqrt7.\]

Es muß also die linke Seite von \Go{\Here-e-3-130-36}{(36)} durch
\[z^2-4\,z-3\]
teilbar sein, und die Ausführung der Division ergibt den für die
Determinante $-41$ gültigen Faktor:
\Weq{e-3-130-37}{37}{\begin{aligned}
z^4-5\,z^3+3\,z^2+3\,z+2&=0, \\
z&=\dfrac{f(\sqrt{-41})}{\sqrt2}+\dfrac{\sqrt2}{f(\sqrt{-41})}.
\end{aligned}\Sic{3x751}}

\WSec{3}{131}{Berechnung von Klasseninvarianten aus den irrationalen Formen der Modulargleichungen.}{Berechnung von Klasseninvarianten aus den irrationalen Formen der Modulargleichungen.}
In außerordentlich einfacher Weise führen vielfach die irrationalen
Formen der Modulargleichungen zur Aufstellung von Klassengleichungen.

1. Im \Go{\Here-s-3-75}{\S\,75} haben wir gesehen, daß, falls $m\equiv -1 \pmod{8}$
ist, zwischen den beiden Funktionen:
\[\begin{aligned}
2A&=f(\omega)f(m\omega)+(-1)^{\frac{m+1}{8}}[f_1(\omega)f_1(m\omega)+f_2(\omega)f_2(m\omega)],\\
B&=\frac{2}{f_1(\omega)f_1(m\omega)}+\frac{2}{f_2(\omega)f_2(m\omega)}+\frac{(-1)^{\frac{m+1}{8}}2}{f(\omega)f(m\omega)}
\end{aligned}\]
\NFolio{3}{486}eine algebraische Gleichung besteht, und diese Gleichungen sind dort
für $m=7,\ 23,\ 31,\ 47,\ 71$ aufgestellt.

Setzen wir darin:
\[\omega=\frac{-1}{\sqrt{-m}},\quad m\omega=\sqrt{-m},\quad f(\sqrt{-m})=\sqrt2\,x,\]
so wird nach \Go{\Here-s-3-34}{\S\,34}:
\[A=x^2+\frac{(-1)^{\frac{m+1}{8}}}{x},\quad B=4\,x+\frac{(-1)^{\frac{m+1}{8}}}{x}.
\Sic{3x752}\]

Daraus ergibt sich z.\,B. für $m=23$, wo $A=1$ ist, die Gleichung:
\Weq{e-3-131-1}{1}{f(\sqrt{-23})=\sqrt2\,x,\quad x^3-x-1=0}
und für $m=31$:
\[x^9-4\,x^6+3\,x^3-1=0.\]

Dies ist zunächst eine kubische Gleichung für $x^3$; man spaltet daraus
aber leicht die kubische Gleichung für $x$ selbst ab:
\Weq{}{2}{f(\sqrt{-31})=\sqrt2\,x,\quad x^3-x^2-1=0.}

Ähnlich ergeben sich die Gleichungen:
\Weq{}{3}{f(\sqrt{-47})=\sqrt2\,x,\quad x^5-x^3-2\,x^2-2\,x-1=0,}
\Weq{}{4}{\Tight f(\sqrt{-71})=\sqrt2\,x,\quad x^7-2\,x^6-x^5+x^4+x^3+x^2-x-1=0.}

Im letzten Falle, $m=71$, ist von der unmittelbar erhaltenen Gleichung
9ten Grades der der Aufgabe fremde Faktor $(x+1)^2$ abgesondert.

2. Um zu einer weiteren Berechnungsart zu gelangen, wenden wir die
Transformation zweiter Ordnung an. Wir haben zunächst allgemein
[für ein veränderliches $\omega$, \Go{\Here-e-3-34-17}{\S\,34, (17)}]:
\[\begin{aligned}
f(2\omega)^8+f_2(2\omega)^8&=2\,\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4},\\
f(2\omega)^8-f_2(2\omega)^8&=\frac{16}{f_2(\omega)^8},
\end{aligned}\]
woraus:
\[\begin{aligned}
f(2\omega)^8&=\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4}+\frac{8}{f_2(\omega)^8},\\
f_2(2\omega)^8&=\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4}-\frac{8}{f_2(\omega)^8};
\end{aligned}\]
\NFolio{3}{487}daraus
\[f(\omega)^8f(2\omega)^8+f_1(\omega)^8f_2(2\omega)^8=8+\frac{[f(\omega)^8+f_1(\omega)^8]^2}{f_2(\omega)^4},\]
was sich nach \Go{\Here-s-3-34}{\S\,34} leicht in die Form bringen läßt:
\[[f(\omega)^4f(2\omega)^4+f_1(\omega)^4f_2(2\omega)^4]^2=16+f_2(\omega)^{12}+\frac{64}{f_2(\omega)^{12}},\]
und hieraus kann die Wurzel gezogen werden:
\Weq{e-3-131-5}{5}{f(\omega)^4f(2\omega)^4+f_1(\omega)^4f_2(2\omega)^4=f_2(\omega)^6+\dfrac{8}{f_2(\omega)^6}.}

Es genüge nun $\omega$ der quadratischen Gleichung:
\Weq{}{6}{2\,\omega^2+2\,r\,\omega+n=0}
mit ungeradem $n$, also:
\Weq{}{7}{\omega=\dfrac{-r+\sqrt{-m}}{2},\quad m=2\,n-r^2.}

Wenn dann
\Weq{}{8}{\sqrt2\,x=f(\sqrt{-m})^2,\quad \text{oder}\ =f_1(\sqrt{-m})^2}
gesetzt wird, je nachdem $r$ ungerade oder gerade ist, so wird
\Weq{}{9}{f_2(\omega)^2=e^{-\frac{r\pi i}{12}}\dfrac{\sqrt2}{x}.}

Ferner folgt aus
\[2\,\omega=-\frac{n}{\omega}-2\,r\]
nach den Formeln des \Go{\Here-s-3-34}{\S\,34}:
\[f(2\omega)=f\!\left(\frac{\omega}{n}\right)e^{\frac{r\pi i}{12}}\]
\Weq{e-3-131-10}{10}{\Tight \begin{aligned}
f_1(2\omega)&=f_2\!\left(\dfrac{\omega}{n}\right)e^{\frac{r\pi i}{12}} \\
f_2(2\omega)&=f_1\!\left(\dfrac{\omega}{n}\right)e^{-\frac{r\pi i}{6}},
\end{aligned}}
so daß die Gleichung \Go{\Here-e-3-131-5}{(5)} ergibt:
\Weq{e-3-131-11}{11}{f(\omega)^4f\!\left(\dfrac{\omega}{n}\right)^4+(-1)^r f_1(\omega)^4f_1\!\left(\dfrac{\omega}{n}\right)^4=e^{-\frac{r\pi i}{12}}\sqrt8\left(x^3+\dfrac{e^{-\frac{r\pi i}{2}}}{x^3}\right).}

\NFolio{3}{488}Aus \Go{\Here-e-3-131-10}{(10)} folgt noch weiter:
\Weq{e-3-131-12}{12}{f_2(\omega)f_2\!\left(\dfrac{\omega}{n}\right)=\sqrt2\,e^{-\frac{r\pi i}{12}},}
\Weq{e-3-131-13}{13}{\Tight f(\omega)f\!\left(\dfrac{\omega}{n}\right)f_1(\omega)f_1\!\left(\dfrac{\omega}{n}\right)=\sqrt2\,e^{\frac{r\pi i}{12}}.}

Wenn wir $n=23$ und $r=0$ annehmen, so gibt die Gleichung \Go{\Here-e-3-75-8}{\S\,75, (8)}
mit Benutzung von \Go{\Here-e-3-131-12}{(12)}:
\Weq{}{14}{f(\omega)f\!\left(\dfrac{\omega}{n}\right)-f_1(\omega)f_1\!\left(\dfrac{\omega}{n}\right)=2+\sqrt2,}
woraus durch zweimaliges Quadrieren mit Benutzung von \Go{\Here-e-3-131-11}{(11)} und \Go{\Here-e-3-131-13}{(13)} folgt:
\[x^3+\frac{1}{x^3}=36+26\,\sqrt2;\]
hieraus leitet man die einfachere Gleichung ab:
\Weq{}{15}{x+\dfrac{1}{x}=3+\sqrt2,\quad \sqrt2\,x=f_1^2(\sqrt{-46}).}

3. Wir machen endlich noch eine Anwendung der Transformationsgleichungen
des \Go{\Here-s-3-76}{\S\,76} für einen zusammengesetzten Transformationsgrad auf die
Determinante $-39$.

Setzen wir
\[u=f(\sqrt{-39}),\quad v=f\!\left(\sqrt{\dfrac{-13}{3}}\right),\quad \frac{u^2+v^2}{uv}=z,\]
so ist in der auf $n=39$ bezüglichen Gleichung \Go{\Here-e-3-76-22}{(22), \S\,76} zu setzen:
\[A=\frac{u^2}{v^2}-2\,\frac{v}{u},\quad B=\frac{v^2}{u^2}-2\,\frac{u}{v},\]
und die erwähnte Gleichung gibt:
\[z^3+z^2-5\,z-6=0,\]
woraus nach Abwerfung des Faktors $z+2$ die folgende hervorgeht:
\Weq{e-3-131-16}{16}{z^2-z-3=0,\quad z=\dfrac{1+\sqrt{13}}{2}.}

Zwischen $u$ und $v$ besteht aber andererseits eine
Transformationsgleichung dritter Ordnung (\Go{\Here-s-3-73}{\S\,73}):
\[\frac{u^6v^6-8}{u^3v^3}=\frac{u^{12}+v^{12}}{u^6v^6}=z^6-6\,z^4+9\,z^2-2,\]
was sich mit Hilfe von \Go{\Here-e-3-131-16}{(16)} auf die Form $z^4-2=\dfrac{27+7\sqrt{13}}{2}$
bringen läßt.

\NFolio{3}{489}Daraus erhält man
\[\begin{aligned}
u^3v^3 &= 4\,(3+\sqrt{13}), \\
u^6+v^6 &= 4\,(17+5\sqrt{13}), \\
u^3-v^3 &= \sqrt{2}\,(3+\sqrt{13}),
\end{aligned}\]
so daß, wenn $u^3 = \sqrt{8}\,x$ gesetzt wird, für $x$ die quadratische Gleichung folgt:
\Weq{}{17}{x^2 - \frac{3+\sqrt{13}}{2}\,(x+1) = 0, \quad f(\sqrt{-39})^3 = \sqrt{8}\,x.}

Wir wollen unsere Resultate jetzt noch anwenden auf zwei Probleme, die in die allgemeine Transformationstheorie des siebenten Abschnittes gehören.

\WSec{3}{132}{Die Schlaeflische Modulargleichung für den 23sten Transformationsgrad.}{Die Schlaeflische Modulargleichung für den 23sten Transformationsgrad.}
Jede Klassengleichung tritt als Divisor in einer großen Zahl von Transformationsgleichungen auf und kann daher, wenn sie auf andere Weise bekannt ist, zur Berechnung von Transformationsgleichungen benutzt werden. Wir nehmen als Beispiel den 23sten Transformationsgrad.

Nach \Go{\Here-s-3-73}{\S\,73} besteht, wenn
\Weq{}{1}{u = f(\omega), \quad v = f(23\,\omega), \quad f\left(\frac{c+\omega}{23}\right), \quad c \equiv 0 \pmod{48}}
gesetzt ist, eine Gleichung zwischen
\Weq{}{2}{\begin{aligned}
A &= \left(\frac{u}{v}\right)^{12} + \left(\frac{v}{u}\right)^{12} \\
B &= uv + \frac{2}{uv},
\end{aligned}}
und es ist schon in \Go{\Here-e-3-74-14}{\S\,74, (14)} gezeigt, daß diese Gleichung die Form hat:
\Weq{e-3-132-3}{3}{A = B^{11} + m_1 B^{10} + \cdots + m_{10} B + m_{11},}
worin die Koeffizienten $m_1, m_2 \ldots, m_{11}$ rationale Zahlen sind. Statt nun diese rationalen Zahlenkoeffizienten wie dort aus den Entwickelungen von $u$ und $v$ nach Potenzen von $q$ zu berechnen, suchen wir die Wurzeln der Gleichung \Go{\Here-e-3-132-3}{(3)} für $u=v$ aus der komplexen Multiplikation zu bestimmen.

\NFolio{3}{490}Durch Multiplikation mit $u^{12}v^{12}$ geht die Gleichung \Go{\Here-e-3-132-3}{(3)} in eine Form über, welche $u$, $v$ nicht im Nenner enthält, die wir für den Augenblick mit
\Weq{}{4}{F(u, v) = 0}
bezeichnen, so daß für ein unbestimmtes $x$ und $\omega$:
\Weq{}{5}{F[f(\omega), x] = [x - f(23\,\omega)] \prod \left[x - f\left(\frac{c+\omega}{23}\right)\right].}

Wir untersuchen nun, für welche Werte von $\omega$ die Funktion:
\Weq{e-3-132-6}{6}{\begin{aligned}
F(u, u) &= F[f(\omega), f(\omega)] \\
&= [f(\omega) - f(23\,\omega)] \prod \left[f(\omega) - f\left(\frac{c+\omega}{23}\right)\right]
\end{aligned}}
verschwindet. Es verschwindet zunächst offenbar der Faktor:
\[f(\omega) - f\left(\frac{\omega}{23}\right)\]
für
\[u = f(\sqrt{-23}) = f\left(\frac{\sqrt{-23}}{23}\right).\]

Verstehen wir ferner unter $r$ eine der Zahlen $\pm 2$ oder $\pm 4$, und dementsprechend unter
\[m = 23 - r^2\]
entweder 19 oder 7, so verschwinden von den Faktoren von \Go{\Here-e-3-132-6}{(6)} für $\omega = \sqrt{-m}$ je zwei, nämlich:
\[f(\omega) - f\left(\frac{24\,r + \omega}{23}\right),\]
denn es ist
\[\begin{aligned}
f\left(\frac{24\,r + \sqrt{-m}}{23}\right) &= e^{\frac{r\pi i}{24}} f\left(\frac{r + \sqrt{-m}}{23}\right) \\
&= e^{\frac{r\pi i}{24}} f\left(\frac{1}{r - \sqrt{-m}}\right) = f(\sqrt{-m}).
\end{aligned}
\Sic{3x753}\]

Wir fügen noch hinzu, daß
\[\frac{f(\omega) - f\left(\dfrac{24\,r + \omega}{23}\right)}{f(\omega) - f(\sqrt{-m})}\]
für $\omega = \sqrt{-m}$ einer endlichen Grenze zustrebt, wie man durch Differentiation nach $\omega$ erkennt (\Go{\Here-s-3-54}{\S\,54}), und daraus folgt, daß $F(u, u)$ durch $[u - f(\sqrt{-m})]^2$ teilbar ist.

\NFolio{3}{491}Wenn man $u = v$ setzt, so wird
\[A = 2, \quad B = u^2 + \frac{2}{u^2},\]
und wenn $u = f(\sqrt{-m})$, $m = 7, 19, 23$ gesetzt wird, so erhält man aus \Go{\Here-e-3-128-6}{\S\,128, (6)}, \Go{\Here-e-3-128-8}{(8)}, \Go{\Here-e-3-131-1}{\S\,131, (1)} durch Elimination von $u$ die Gleichungen für $B$:
\[\begin{aligned}
m &= 7, & B - 3 &= 0, \\
m &= 19, & B^2 - 6B^2 + 10B - 6 &= 0, \\
m &= 23, & B^3 - 5B^2 + 4B - 1 &= 0.
\end{aligned}
\Sic{3x754}\]

Die beiden letzten kubischen Gleichungen sind, da sie keine rationale Wurzel haben, irreducibel, und daraus ergibt sich ohne Rechnung die gesuchte Modulargleichung \Go{\Here-e-3-132-3}{(3)}:
\Weq{}{7}{A - 2 = (B-3)^2\,(B^3 - 6B^2 + 10B - 6)^2\,(B^3 - 5B^2 + 4B - 1).}

In der Abhandlung: „Ein Beitrag zur Transformationstheorie der elliptischen Funktionen mit einer Anwendung auf Zahlentheorie“, Math. Annalen 43, 185, habe ich auf demselben Wege auch noch die Transformationsgleichung für den 47sten Transformationsgrad abgeleitet.

\WSec{3}{133}{Die Resolventen 7ten und 11ten Grades für den 7ten und 11ten Transformationsgrad.}{Die Resolventen 7ten und 11ten Grades für den 7ten und 11ten Transformationsgrad.}
Wir haben in \Go{\Here-s-3-82}{\S\,82} gesehen, daß für den 7ten und 11ten Transformationsgrad Resolventen der Grade 7 und 11 existieren. Auch bei der Bildung dieser Gleichungen kann die Theorie der komplexen Multiplikation nützliche Dienste leisten.

Wir betrachten, wenn $n = 7$ oder $= 11$ ist, die Transformationsgleichung
\[F_n(u, v) = 0,\]
deren Wurzeln, wenn $u = f(\omega)$ gesetzt wird,
\Weq{}{1}{v_\infty = f(n\,\omega), \quad v_c = f\left(\frac{\omega+c}{n}\right)}
sind, wobei $c$ als Index von $v$ nach dem Modul $n$ genommen werden kann, während es unter dem Zeichen $f$ durch 48 teilbar vorausgesetzt werden muß.

Diese Gleichungen sind nach \Go{\Here-s-3-73}{\S\,73}:
\Weq{e-3-133-2}{2}{n = 7, \quad v^8 - u^7v^7 + 7u^4v^4 - 8\,uv + u^8 = 0,}
\Weq{e-3-133-3}{3}{\Tight n = 11, \quad v^{12} - u^{11}v^{11} + 11\,u^9v^9 - 44\,u^7v^7 + 88\,u^5v^5 - 88\,u^3v^3 + 32\,uv + u^{12} = 0.}

\NFolio{3}{492}Wir haben in \Go{\Here-s-3-73}{\S\,73} den Einfluß der drei Vertauschungen
\Weq{}{4}{\begin{aligned}
(c') &= (\omega, \omega+2), \\
(c'') &= \left(\omega, \frac{-1}{\omega}\right), \\
(c''') &= \left(\omega, \frac{\omega-1}{\omega+1}\right),
\end{aligned}}
durch die $u$ übergeht in
\[e^{-\frac{\pi i}{12}}u, \quad u, \quad \frac{\sqrt{2}}{u},\]
auf die Wurzeln der Gleichungen \Go{\Here-e-3-133-2}{(2)} und \Go{\Here-e-3-133-3}{(3)} untersucht. Dieser Einfluß ergibt sich aus den Zusammensetzungen:
\Weq{}{5}{\begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix} = \begin{pmatrix} n, & 0 \\ c', & 1 \end{pmatrix},}
\Weq{}{6}{\Tight c' \equiv c + 2 \pmod{n};}
\Weq{}{7}{\Tight \begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} -c'', & n \\ -\dfrac{c\,c''+1}{n}, & c \end{pmatrix}\begin{pmatrix} n, & 0 \\ c'', & 1 \end{pmatrix},}
\Weq{}{8}{\Tight c\,c'' \equiv -1 \pmod{n};}
\Weq{}{9}{\Tight \begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix}\begin{pmatrix} n, & 0 \\ c''', & 1 \end{pmatrix},}
\Weq{}{10}{\Tight c''' \equiv \frac{c-1}{c+1} \pmod{n},}
\[\Tight \begin{gathered}
\alpha - \beta = 1 - c''', \quad \gamma + \delta = c + 1, \\
\alpha + \beta = n, \quad n\,(\gamma - \delta) = (c-1) - c'''\,(c+1),
\end{gathered}\]
und nach \Go{\Here-s-3-34}{\S\,34} und \Go{\Here-e-3-40-12}{\S\,40, (12)} geht also durch die Substitutionen $(c')$, $(c'')$, $(c''')$, mit Rücksicht auf
\[2 \equiv 2\,n^2 \pmod{48},\]
die Wurzel $v_c$ über in:
\Weq{}{11}{e^{-\frac{\pi i n}{12}} v_{c'}, \quad v_{c''}, \quad \left(\frac{2}{n}\right)\frac{\sqrt{2}}{v_{c'''}},}
und dies gilt auch für $c = \infty$. Die Vertauschungen der Indices, die sich so ergeben, sind:
\Weq{}{12}{\begin{aligned}
n &= 7, & c &= \infty, 0, 1, 2, 3, 4, 5, 6, \\
& & c' &= \infty, 2, 3, 4, 5, 6, 0, 1, \\
& & c'' &= 0, \infty, 6, 3, 2, 5, 4, 1, \\
& & c''' &= 1, 6, 0, 5, 4, 2, 3, \infty.
\end{aligned}}
\Weq{e-3-133-13}{13}{\Folio{3}{493}\begin{aligned}
n &= 11,\quad & c &= \infty,\ 0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7,\ \ 8,\ 9,\ 10,\\
&& c' &= \infty,\ 2,\ \ 3,\ 4,\ 5,\ 6,\ 7,\ 8,\ 9,\ 10,\ 0,\ \ 1,\\
&& c'' &= 0,\ \infty,\ 10,\ 5,\ 7,\ 8,\ 2,\ 9,\ 3,\ \ 4,\ 6,\ \ 1,\\
&& c''' &= 1,\ 10,\ \ 0,\ 4,\ 6,\ 5,\ 8,\ 7,\ 9,\ \ \ 2,\ 3,\ \infty.
\end{aligned}}

Als Wurzeln der Resolventen 7ten und 11ten Grades können wir nach \Go{\Here-s-3-82}{\S\,82} je eine der beiden folgenden Funktionen betrachten:
\Weq{e-3-133-14}{14}{\begin{aligned}
n &= 7,\\
w_\nu &= \frac{(v_\infty - v_\nu)(v_{\nu+1}-v_{\nu+3})(v_{\nu+2}-v_{\nu+6})(v_{\nu+4}-v_{\nu+5})}{i\sqrt{7}\,u^4},\\
w'_\nu &= \frac{(v_\infty - v_\nu)(v_{\nu+1}-v_{\nu+5})(v_{\nu+2}-v_{\nu+3})(v_{\nu+4}-v_{\nu+6})}{-i\sqrt{7}\,u^4},
\end{aligned}}
\Weq{e-3-133-15}{15}{\Tight \begin{aligned}
n &= 11,\quad w_\nu =\\
&\frac{(v_\infty-v_\nu)(v_{\nu+1}-v_{\nu+2})(v_{\nu+3}-v_{\nu+6})(v_{\nu+4}-v_{\nu+8})(v_{\nu+5}-v_{\nu+10})(v_{\nu+9}-v_{\nu+7})}{i\sqrt{11}\,u^6},\\
w'_\nu &=\\
&\frac{(v_\infty-v_\nu)(v_{\nu+1}-v_{\nu+6})(v_{\nu+3}-v_{\nu+7})(v_{\nu+4}-v_{\nu+2})(v_{\nu+5}-v_{\nu+8})(v_{\nu+9}-v_{\nu+10})}{-i\sqrt{11}\,u^6},
\end{aligned}}
worin $\sqrt{7}$ und $\sqrt{11}$ positiv genommen sein sollen.

Es tritt nun zunächst der folgende bemerkenswerte Unterschied zwischen beiden Fällen hervor.

Durch die beiden Vertauschungen $(c')$, $(c'')$ werden im Falle $n = 7$ die $w_\nu$ nur untereinander vertauscht, und zwar in folgender Weise:
\[\begin{aligned}
& w_0,\ w_1,\ w_2,\ w_3,\ w_4,\ w_5,\ w_6,\\
(c') \quad & w_2,\ w_3,\ w_4,\ w_5,\ w_6,\ w_0,\ w_1,\\
(c'') \quad & w_0,\ w_2,\ w_1,\ w_6,\ w_4,\ w_5,\ w_3,
\end{aligned}\]
während [nach \Go{\Here-e-3-133-13}{(13)}] im Falle $n = 11$ durch die Vertauschung $(c')$ die Größen $w$ gleichzeitig ihr Vorzeichen ändern, so daß folgende Vertauschungen eintreten:
\[\begin{aligned}
& w_0,\ w_1,\ w_2,\ w_3,\ w_4,\ w_5,\ w_6,\ w_7,\ w_8,\ w_9,\ w_{10},\\
(c') \quad & -w_2,\ -w_3,\ -w_4,\ -w_5,\ -w_6,\ -w_7,\ -w_8,\ -w_9,\ -w_{10},\ -w_0,\ -w_1,\\
(c'') \quad & w_0,\ w_9,\ w_6,\ w_3,\ w_5,\ w_4,\ w_2,\ w_8,\ w_7,\ w_1,\ w_{10},
\end{aligned}\]
und ebenso verhält es sich mit $w'$.

Daraus folgt nun (\Go{\Here-s-3-54}{\S\,54}), daß die $w_\nu$ Wurzeln einer Gleichung 7ten oder 11ten Grades:
\Weq{}{16}{w^n + A_1 w^{n-1} + A_2 w^{n-2} + \cdots + A_n = 0}
\NFolio{3}{494}sind, daß darin aber im Falle $n = 7$ sämtliche $A_i$ rational von $f(\omega)^{24}$ abhängen, dagegen im Falle $n = 11$ die $A_i$ mit geradem Index ebenfalls rational von $f(\omega)^{24}$ abhängen, während die mit ungeradem Index das Produkt von $f(\omega)^{12}$ mit einer rationalen Funktion von $f(\omega)^{24}$ sind. Die Zahlkoeffizienten enthalten außer rationalen Zahlen nur noch die Irrationalität $i\sqrt{7}$ bzw. $i\sqrt{11}$, und demnach wollen wir diese Gleichungen bezeichnen durch
\Weq{e-3-133-17}{17}{\begin{aligned}
\Phi\bigl[w, f(\omega)^{24},\ \ i\sqrt{7}\bigr] &= 0,\\
\Phi\bigl[w, f(\omega)^{12},\ \ i\sqrt{11}\bigr] &= 0.
\end{aligned}}

Ändern wir gleichzeitig die Vorzeichen von $i$ und $w$, so ergibt sich, wie wir in \Go{\Here-s-3-82}{\S\,82} gesehen haben, eine Gleichung, deren Wurzeln die Größen $w'$ sind.

Auch bei der Anwendung der Substitution $(c''')$ zeigt sich für die beiden Fälle ein Unterschied.

Es ergibt sich nämlich aus \Go{\Here-e-3-133-13}{(13)}, mit Rücksicht darauf, daß nach \Go{\Here-e-3-133-2}{(2)} das Produkt sämtlicher $v_\nu$ den Wert $u^8$ hat, daß im Falle $n = 7$ durch die Substitution $(c''')$ die $w_\nu$ nur untereinander vertauscht werden, und zwar in folgender Weise:
\[\begin{pmatrix} w_0, & w_1, & w_2, & w_3, & w_4, & w_5, & w_6\\ w_5, & w_3, & w_6, & w_2, & w_4, & w_0, & w_1 \end{pmatrix},\]
und daraus folgt, daß in diesem Falle \emph{die Koeffizienten $A_\nu$ alle ungeändert bleiben, durch die Vertauschung}:
\[\left(f(\omega)^{24},\ \frac{2^{12}}{f(\omega)^{24}}\right).\]

\emph{Überdies kommen im Nenner dieser Koeffizienten nur Potenzen von $f(\omega)^{24}$ vor (\Go{\Here-s-3-73}{\S\,73}), und die Potenzen von $f(\omega)^{24}$ steigen bis zu derselben Höhe wie die von} $f(\omega)^{-24}$.

Im Falle $n = 11$ gehen durch die Vertauschung $(c''')$ die Größen $w_\nu$ in die Größen $w'_\nu$ über, und zwar in folgender Reihenfolge:
\[\begin{pmatrix} w_0, & w_1, & w_2, & w_3, & w_4, & w_5, & w_6, & w_7, & w_8, & w_9, & w_{10}\\ w'_8, & w'_2, & w'_7, & w'_0, & w'_9, & w'_5, & w'_6, & w'_4, & w'_3, & w'_{10}, & w'_1 \end{pmatrix}.\]

Nach \Go{\Here-e-3-133-17}{(17)} können wir diese Eigenschaft durch die in bezug auf $w$ identische Gleichung ausdrücken:
\[-\Phi\bigl[-w, f(\omega)^{12}, -i\sqrt{11}\bigr] = \Phi\!\left(w, \frac{2^6}{f(\omega)^{12}}, i\sqrt{11}\right),\]
und daraus ergeben sich die folgenden Eigenschaften der Koeffizienten $A_\nu$:

\NFolio{3}{495}$A_\nu$ \emph{bleibt ungeändert durch die gleichzeitige Vertauschung}\Sic{3x755}:
\[\left( f(\omega)^{12}, \frac{64}{f(\omega)^{12}} \right), \quad
\left( i\sqrt{11}, -i\sqrt{11} \right),\]
\emph{und enthält bei geradem $\nu$ nur die geraden, bei ungeradem $\nu$
nur die ungeraden Potenzen von} $f(\omega)^{12}$.

Auch hier treten nur Potenzen von $f(\omega)$ im Nenner auf, und die
Potenzen von $f(\omega)$ steigen bis zur selben Höhe wie die von
$f(\omega)^{-1}$.

Um über die Grade der Funktionen $A_\nu$ ins Klare zu kommen,
betrachten wir die Anfänge der Entwickelungen nach steigenden
Potenzen von $q = e^{\pi i \omega}$.

Es beginnt die Entwickelung von $f(\omega)$ mit $q^{-\frac{1}{24}}$,
die von $v_\infty$ mit $q^{-\frac{n}{24}}$, von $v_c$ mit
$q^{-\frac{1}{24n}} e^{-\frac{2\pi i c}{48}\, \frac{1}{n}}$, worin
aber in der letzten Exponentialgröße, wenn wir $c$ auf seinen
kleinsten Rest $ \pmod{n}$ reduzieren, auch $\frac{1}{48}$
nach dem Modul $n$ zu nehmen, also für $n = 7, 11$:
\[\frac{1}{48} \equiv -1 \pmod{7}, \qquad
\frac{1}{48} \equiv 3 \pmod{11}\]
zu setzen ist. Wenn wir also hiernach
\[\varrho = e^{\frac{2\pi i}{7}} \quad \text{oder} \quad = e^{-\frac{6\pi i}{11}}\]
setzen, so erhalten wir aus \Go{\Here-e-3-133-14}{(14)}, \Go{\Here-e-3-133-15}{(15)} als Anfänge der Entwickelung
für $n=7$:
\[i\sqrt{7}\, w_\nu = q^{-\frac{1}{7}} \varrho^{3\nu} (\varrho - \varrho^3)(\varrho^2 - \varrho^6)(\varrho^4 - \varrho^5) + \cdots,\]
für $n=11$:
\[i\sqrt{11}\, w_\nu = q^{-\frac{5}{22}} \varrho^{5\nu} (\varrho - \varrho^2)(\varrho^3 - \varrho^6)(\varrho^4 - \varrho^8)(\varrho^5 - \varrho^{10})(\varrho^9 - \varrho^7) + \cdots\]

Es ist aber für $n = 7$:
\[(\varrho - \varrho^3)(\varrho^2 - \varrho^6)(\varrho^4 - \varrho^5) = -\varrho - \varrho^2 - \varrho^4 + \varrho^3 + \varrho^5 + \varrho^6,\]
und für $n = 11$:
\[(\varrho - \varrho^2)(\varrho^3 - \varrho^6)(\varrho^4 - \varrho^8)(\varrho^5 - \varrho^{10})(\varrho^9 - \varrho^7) =\]
\[\Tight -\varrho - \varrho^3 - \varrho^4 - \varrho^5 - \varrho^9 +.\varrho^2 + \varrho^6 + \varrho^8 + \varrho^7 + \varrho^{10}.\]

\NFolio{3}{496}Da 1, 2, 4 die quadratischen Reste von 7; 1, 3, 4, 5, 9 die
quadratischen Reste von 11 sind, so können diese beiden Summen nach
Bd.~I, \Go{\Here-s-1-171}{\S\,179} bestimmt werden, und ergeben in den beiden Fällen:
\[i\sqrt{7} \quad \text{und} \quad -i\sqrt{11},
\Sic{3x756}\]
so daß
\Weq{e-3-133-18}{18}{\begin{aligned}
w_\nu &= q^{-\frac{1}{7}} \varrho^{3\nu} + \cdots, & n &= 7, \\
w_\nu &= -q^{-\frac{5}{22}} \varrho^{5\nu} + \cdots, & n &= 11.
\end{aligned}\Sic{3x757}}

Hierdurch läßt sich eine obere Grenze ableiten, bis zu der in
$A_\nu$ die Potenzen von $f(\omega)$ höchstens ansteigen können,
wenn man noch beachtet, daß die $A_\nu$ als ganze rationale (und
symmetrische) Funktionen der $w_\nu$ darstellbar sind.

Für $n=7$ ergibt sich so, da alle Exponenten von $f(\omega)$ durch
24 teilbar sein müssen, daß $A_1$, $A_2$, $A_3$, $A_4$, $A_5$, $A_6$
Konstanten sind, während $A_7$ nur die erste Potenz von
$f(\omega)^{24}$, und zwar mit dem Koeffizienten $-1$ [nach \Go{\Here-e-3-133-18}{(18)}]\Sic{3x758},
enthält.

Für $n=11$ muß, wenn $f(\omega)^{12\lambda}$ die höchste in $A_\nu$
vorkommende Potenz von $f(\omega)$ ist,
\[\lambda \leqq \frac{5\nu}{11}\]
sein, und überdies muß $\lambda$ mit $\nu$ zugleich gerade oder
ungerade sein. Daher sind $A_2$, $A_4$ konstant, $A_6$, $A_8$
enthalten die höchste Potenz $f(\omega)^{24}$, $A_{10}$ enthält
auch $f(\omega)^{48}$. Da die $A$ mit ungeradem Index nur ungerade
Potenzen von $f(\omega)^{12}$ enthalten, so ist $A_1 = 0$, $A_3$,
$A_5$ enthalten $f(\omega)^{12}$, $A_7$, $A_9$ enthalten bis
$f(\omega)^{36}$, in $A_{11}$ steigt $f(\omega)$ bis zur 60sten
Potenz an.

Für den Fall $n=7$ wollen wir nun die Konstanten vollständig mit
Hilfe der komplexen Multiplikation bestimmen, und zwar genügt dazu
die Betrachtung der Werte der $w_\nu$ für $\omega = i$.

Für $\omega = i$ wird
\[u = f(i) = \sqrt[4]{2},\]
und wenn wir diesen Wert in die Gleichung \Go{\Here-e-3-133-2}{(2)} einführen, und
\[\sqrt[4]{2}\, v = x\]
setzen, so ergibt sich:
\Weq{}{19}{x^8 - 4x^7 + 28x^4 - 32x + 16 = 0.}

Die linke Seite dieser Gleichung ist das Quadrat des Ausdruckes:
\Weq{e-3-133-20}{20}{x^4 - 2x^3 - 2x^2 - 4x + 4,}
\NFolio{3}{497}so daß also die Werte von $v$ für $\omega = i$ paarweise einander
gleich werden. Aus \Go{\Here-e-3-119-15}{\S\,119, (15)}, \Go{\Here-e-3-119-17}{(17)} folgt, wenn $\omega = i$,
also $A=1$, $C=1$, $B=0$, $m=4$, $p=x=7$, $y=0$ gesetzt wird, daß
für $cc' \equiv -1 \pmod{7}$ $v_c = v_{c'}$ wird, so daß
also:
\Weq{}{21}{v_\infty = v_0, \quad v_1 = v_6, \quad v_2 = v_3, \quad v_4 = v_5.}

Der Ausdruck \Go{\Here-e-3-133-20}{(20)} läßt sich in die beiden quadratischen Faktoren:
\[x^2 - (1+\sqrt{7})\, x + 2, \qquad x^2 - (1-\sqrt{7})\, x + 2\]
zerlegen, so daß die acht Werte von $x$ paarweise je einer der vier
Größen
\Weq{}{22}{\frac{1+\sqrt{7}}{2} \pm \frac{\sqrt[4]{7}}{\sqrt{2}}, \qquad \frac{1-\sqrt{7}}{2} \pm i\, \frac{\sqrt[4]{7}}{\sqrt{2}}}
gleich werden, und es handelt sich noch darum, diese vier Werte
den einzelnen $v_\nu$ zuzuordnen. Dazu bemerken wir, daß $v_\infty$,
$v_0$ für $\omega = i$ reell sind, und daß ebenso $v_1$, $v_6$ reell
sein müssen, weil sie gleichzeitig einander gleich und konjugiert
imaginär sind.

Aus $v_0$ entsteht $v_\nu$ dadurch, daß man $q$ mit einer gewissen
Einheitswurzel multipliziert; da aber die Entwickelung von $v_0$
nach Potenzen von $q$ nur positive Koeffizienten enthält [vgl.
\Go{\Here-e-3-24-11}{\S\,24, (11)}], so folgt, daß $v_0$ größer sein muß als $v_1$, und
mithin ist
\Weq{e-3-133-23}{23}{\begin{aligned}
\sqrt[4]{2}\, v_\infty &= \sqrt[4]{2}\, v_0 = \frac{1+\sqrt{7}}{2} + \frac{\sqrt[4]{7}}{\sqrt{2}}, \\
\sqrt[4]{2}\, v_1 &= \sqrt[4]{2}\, v_6 = \frac{1+\sqrt{7}}{2} - \frac{\sqrt[4]{7}}{\sqrt{2}}.
\end{aligned}}

Für die beiden anderen Wurzelpaare ergibt sich:
\Weq{e-3-133-24}{24}{\begin{aligned}
\sqrt[4]{2}\, v_2 &= \sqrt{2}\, v_3 = \frac{1-\sqrt{7}}{2} + i\, \frac{\sqrt[4]{7}}{\sqrt{2}}, \\
\sqrt[4]{2}\, v_4 &= \sqrt{2}\, v_5 = \frac{1-\sqrt{7}}{2} - i\, \frac{\sqrt[4]{7}}{\sqrt{2}}.
\end{aligned}\Sic{3x759}}

Daß in diesen Ausdrücken das Vorzeichen von $i$ richtig gewählt
ist, schließt man auf folgende Weise:

Aus \Go{\Here-e-3-133-23}{(23)} ist zu ersehen, daß für $\omega = i$, also für
$u = \sqrt{2}$\Sic{3x760}, die Wurzel $w_0$ verschwindet, und daß also für
diesen Wert $A_7$ verschwinden muß. Nach den oben nachgewiesenen
Eigenschaften ist hierdurch $A_7$ vollständig bestimmt, nämlich:
\Weq{}{25}{A_7 = -\left( u^{12} - \frac{64}{u^{12}} \right)^2,\Sic{3x761}}
\NFolio{3}{498}woraus folgt, daß für keinen anderen Wert von $u^{24}$ als 64 zwei
der Werte $v_\nu$ einander gleich werden. Es tritt diese Gleichheit
also nur für $\omega = i$ und gewisse mit $i$ äquivalente Werte von $\omega$
ein, und daher nicht für einen anderen rein imaginären Wert
von $\omega$.

Der Anfang der Entwickelung nach steigenden Potenzen von
$q$ ergibt nun:
\Weq{e-3-133-26}{26}{\begin{aligned}
v_2 - v_5 &= f\left(\frac{\omega - 2\cdot 48}{7}\right) - f\left(\frac{\omega + 2\cdot 48}{7}\right)\\
&= 2\,i\,q^{-\frac{1}{7\cdot 24}} \sin\frac{4\pi}{7} + \cdots,
\end{aligned}}
so daß für einen hinlänglich großen reellen Wert von $-i\omega$ die
linke Seite von \Go{\Here-e-3-133-26}{(26)} positiv imaginär ist. Wenn nun $-i\omega$ auf
reellem Wege von $\infty$ bis 1 geht, so geht, wie wir oben gesehen
haben, $v_2 - v_5$ nicht durch Null. Es muß also auch für $\omega = i$
die Differenz $v_2 - v_5$ positiv imaginär sein, wie in \Go{\Here-e-3-133-24}{(24)} angenommen
ist.

Wenn man also die Werte \Go{\Here-e-3-133-23}{(23)}, \Go{\Here-e-3-133-24}{(24)} in \Go{\Here-e-3-133-14}{(14)} einsetzt, so
ergibt sich für $\omega = i$:
\[w_0 = 0, \quad w_5 = 0\]
\Weq{}{27}{\Tight \begin{aligned}
w_1 = w_2 = w_3 = w_6 &= \frac{7 + i\sqrt{7}}{2},\\
w_4 &= -\frac{i\sqrt{7}\,(1+i\sqrt{7})^2}{4}.
\end{aligned}}

Danach kann für den Fall $n = 7$ die Resolvente vollständig
gebildet werden. Sie lautet:
\Weq{}{28}{\begin{aligned}
&w^2\left(w - \frac{7+i\sqrt7}{2}\right)^4\left(w + \frac{i\sqrt7\,(1+i\sqrt7)^2}{4}\right)\\
&= \left(u^{12} - \frac{64}{u^{12}}\right)^2,
\end{aligned}\Sic{3x762}}
und nimmt eine einfachere Gestalt an, wenn man
\[w + \frac{i\sqrt7\,(1+i\sqrt7)^2}{4} = z^2\]
setzt:
\Weq{}{29}{z\left(z^2 - \frac{i\sqrt7\,(1+i\sqrt7)^2}{4}\right)\left(z^2+i\sqrt7\right)^2 = u^{12} - \frac{64}{u^{12}}.\Sic{3x763}}

\NFolio{3}{499}Für den Fall $n = 11$ ist die entsprechende Rechnung noch
nicht durchgeführt. Verhältnismäßig einfach erhält man, wenn
man mit Benutzung der Betrachtungsweise des \Go{\Here-s-3-119}{\S\,119} die Werte
von $\omega$ aufsucht, für die eine der Größen $w_\nu$ verschwindet:
\[\omega = i, \quad \omega = \sqrt{-7}, \quad \omega = \frac{1+\sqrt{-7}}{1-\sqrt{-7}},\]
\[\Tight u = \sqrt[4]{2}, \quad u = \sqrt{2}, \quad u = 1,\]
und daraus
\[A_{11} = \left(u^{12} - \frac{2^6}{u^{12}}\right)^3\left(u^{12}-\frac{2^{12}}{u^{12}}\right)\left(u^{12}-\frac{1}{u^{12}}\right).
\Sic{3x764}\]

\UnitStart{c-3-20}{3}{Abschnitt 20. Die Multiplikatorgleichung in der komplexen Multiplikation.}{Band III, Abschnitt 20}
\NextFolio{3}{500}\ChapterHead{Zwanzigster Abschnitt.}{Die Multiplikatorgleichung in der komplexen Multiplikation.}
\WSec{3}{134}{Die Klasseninvariante $\gamma_3(\omega)$.}{Die Klasseninvariante γ₃(ω).}
Wir haben jetzt die Funktion
\[\gamma_3(\omega) = \sqrt{j(\omega) - 12^3}\]
auf deren Eigenschaft als Klasseninvariante zu prüfen.

Wir haben zunächst für ein variables $\omega$ die Multiplikatorgleichung
 1ster Stufe (\Go{\Here-s-3-72}{\S\,72}, 3), wonach, wenn
\Weq{}{1}{n \equiv 3, \quad c \equiv 0 \pmod{4},}
die $\nu$ Größe\Sic{3x765},
\Weq{}{2}{M = (-1)^{\frac{a-1}{2}} \partial^3\left(\frac{\eta\left(\frac{c+\partial\omega}{a}\right)}{\eta(\omega)}\right)^6 \gamma_3(\omega),}
durch die linearen Transformationen nur miteinander permutiert
werden. Setzen wir also
\Weq{}{3}{u = j(\omega), \quad v = j\left(\frac{c+\partial\omega}{a}\right),}
so besteht zwischen $u, v$ die Invariantengleichung
\Weq{e-3-134-4}{4}{F(v,u) = 0,}
und es ist
\[F(x,u) = \prod(x-v),\]
wenn das Produktzeichen sich über die $\nu$ Wertsysteme von
$a, b, c$\Sic{3x766} erstreckt. Die Summe
\Weq{e-3-134-5}{5}{F(x,u)\sum \frac{M}{x-v} = \psi(x,u)}
ist für ein unbestimmtes $x$ durch lineare Transformation ungeändert
und daher eine rationale Funktion von $u$. Da die Funktion
aber für jeden endlichen Wert von $j(\omega)$ einen endlichen
\NFolio{3}{501}Wert hat, so ist sie eine \emph{ganze Funktion} von $j(\omega)$. Lassen
wir in \Go{\Here-e-3-134-5}{(5)} $x$ in $v$ übergehen, so ergibt sich
\Weq{e-3-134-6}{6}{M = \frac{\psi(v,u)}{F'(v)},}
worin $\psi(v,u)$ eine \emph{ganze rationale Funktion von} $u$ und $v$
ist, mit \emph{rationalen Zahlenkoeffizienten}.

Lassen wir nun in \Go{\Here-e-3-134-6}{(6)} $\omega$ in die Wurzel einer quadratischen
Gleichung der negativen Diskriminante
\[D = B^2 - 4AC\]
übergehen:
\Weq{}{7}{A\omega^2 + B\omega + C = 0,}
so können einer oder mehrere der Werte $v$ gleich $u$ werden. Ist
dies nur für einen der $\nu$ Werte $v$ der Fall, so wird $F'(v)$ für
$v = u$ nicht verschwinden, und wir können nach \Go{\Here-e-3-134-6}{(6)} $M$ rational
durch \emph{diesen singulären} Wert von $u$ ausdrücken.

Die Gleichung $u = v$ führt aber die Bedingung mit sich:
\[\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}.\]
Daraus folgt:
\Weq{e-3-134-8}{8}{\begin{aligned}
\partial\beta &= Ax, & \partial\alpha &= \frac{Bx-y}{2},\\
c\beta-a\delta &= \frac{Bx+y}{2}, & c\alpha-a\gamma &= Cx,
\end{aligned}}
\Weq{e-3-134-9}{9}{\Tight 4n = y^2 - Dx^2,}
worin $x$ positiv angenommen werden kann.

Wir nehmen $A$ ungerade und relativ prim zu $D$ an. Ist
$D \equiv 1 \pmod{4}$, so setzen wir $n = -D$ und erhalten aus \Go{\Here-e-3-134-9}{(9)}:
\[y^2 + n(x^2-4) = 0.\]

Der Wert $x=1$ ist hiernach nur dann zulässig, wenn $-D$
das Dreifache einer Quadratzahl ist. Sehen wir zunächst von
diesem Fall ab, so bleibt nur
\[x = 2, \quad y = 0,\]
und aus \Go{\Here-e-3-134-8}{(8)} ergibt sich:
\[\begin{aligned}
\partial &= 1, & \beta &= 2A, & \alpha &= B,\\
a &= n, & \gamma &\equiv 2C, & \delta &\equiv B \pmod{4},\\
\alpha + \beta\omega &= \sqrt{D}, &&&&
\end{aligned}\]
und durch die beiden letzten Gleichungen \Go{\Here-e-3-134-8}{(8)} ist $c$ nach dem
Modul $n$ bestimmt.

\NFolio{3}{502}Nach \Go{\Here-e-3-38-15}{\S\,38 (15)} ist also
\Weq{e-3-134-10}{10}{M = (-1)^{A + C + \frac{B+1}{2}} \sqrt{D}^3\, \gamma_3(\omega),}
und es wird hier nur einer der Werte $v = u$, demnach ist $M$
und folglich auch $\sqrt{D}\,\gamma_3(\omega)$ rational durch $j(\omega)$ ausdrückbar.

Um auch den Ausnahmefall zu erledigen, setzen wir
\[n = -D = 3\,m^2.\]

Dann wird \Go{\Here-e-3-134-9}{(9)}:
\[y^2 + 3\,m^2(x^2 - 4) = 0,\]
und diese hat die drei Lösungen:
\[\begin{aligned}
x &= 2, & y &= 0, \\
x &= 1, & y &= \mp 3\,m.
\end{aligned}\]

Die Gleichungen \Go{\Here-e-3-134-8}{(8)} ergeben für $x = 2$ wieder die Formel \Go{\Here-e-3-134-10}{(10)}:
\[M_1 = (-1)^{A + C + \frac{B+1}{2}} \sqrt{D}^3\, \gamma_3(\omega),\]
und die beiden anderen Fälle ergeben
\[\begin{aligned}
\partial &= 1, & a &= n, \\
\alpha &= \frac{B \pm 3\,m}{2}, & \beta &= A, \\
\gamma &\equiv C, & \alpha + \delta &\equiv B \pmod{4}, \\
\alpha + \beta\omega &= \frac{\sqrt{D} \pm 3\,m}{2}. &&
\end{aligned}\]

Daraus erhält man nach \Go{\Here-e-3-38-15}{\S\,38 (15)} für $M_2$, $M_3$ die Werte
\[M_2 = (-1)^{\frac{B-1}{2}} \left(\frac{3\,m + \sqrt{D}}{2}\right)^3 \gamma_3(\omega),\]
\[\Tight M_3 = (-1)^{\frac{B-1}{2}} \left(\frac{-3\,m + \sqrt{D}}{2}\right)^3 \gamma_3(\omega).\]

Nun sind zwar nicht die Größen $M_1$, $M_2$, $M_3$ einzeln, wohl
aber, wie wir gleich zeigen werden, ihre symmetrischen Funktionen, z.\,B. ihre Summe, durch $j(\omega)$ rational ausdrückbar, und
daraus ergibt sich auch für diesen Fall, daß $\sqrt{D}\,\gamma_3(\omega)$ Klasseninvariante ist.

Von der Annahme, die wir gemacht haben, daß $A$ relativ
prim zu $2\,D$ sei, können wir uns nachträglich befreien, da $\gamma_3(\omega)$
durch alle linearen Transformatoren\Sic{3x767} höchstens sein Zeichen
ändert. Wir haben dann den Satz:

1. \emph{Ist $D \equiv 1 \pmod{4}$, so ist $\sqrt{D}\,\gamma_3(\omega)$ Klasseninvariante der Diskriminante $D$.}

\NFolio{3}{503}Um den Satz vollständig zu begründen, müssen wir noch beweisen, daß die symmetrischen Funktionen der $M_1$, $M_2$, $M_3$ in
dem zuletzt betrachteten Ausnahmefall rationale Funktionen von
$j(\omega)$ sind. Dies erfordert, daß wir untersuchen, was aus \Go{\Here-e-3-134-6}{(6)} wird,
wenn für einen singulären Wert $u$ von $v$ der Nenner $F'(v)$, und,
da $M$ endlich bleibt, auch der Zähler verschwindet. Wir lassen
zunächst wieder $\omega$ variabel und bezeichnen die Wurzeln von
\Go{\Here-e-3-134-4}{(4)} mit
\Weq{e-3-134-11}{11}{v_1,\, v_2,\, v_2,\, \ldots,\, v_\nu.\Sic{3x768}}

Es mögen nun für den betrachteten besonderen Wert von $\omega$
\Weq{e-3-134-12}{12}{v_1,\, v_2,\, \ldots,\, v_\lambda}
einander gleich werden, während die übrigen $v_{\lambda+1}, \ldots, v_\nu$ davon
verschieden bleiben. Wir nehmen irgend eine symmetrische Funktion der Größe \Go{\Here-e-3-134-12}{(12)}\Sic{3x769}, z.\,B., für ein unbestimmtes $t$:
\Weq{}{13}{\sigma = (t - v_1),\, (t - v_2),\, \ldots,\, (t - v_\lambda);\Sic{3x771}}
wenn wir in $\sigma$ alle Permutationen der Größen \Go{\Here-e-3-134-11}{(11)} ausführen, so
bestimmen wir $r$ Werte
\Weq{e-3-134-14}{14}{\sigma_1,\, \sigma_2,\, \ldots,\, \sigma_r,}
wenn
\[r = \frac{\nu!}{\lambda!\,(\nu - \lambda)!}\]
die Anzahl der Kombinationen von $\nu$ Größen zu je $\lambda$ (ohne Wiederholung) bedeutet. Über $t$ können wir so verfügen, daß auch für
den singulären Wert $\omega$ \emph{nur eine} der Größen \Go{\Here-e-3-134-14}{(14)} gleich dem
ersten $\sigma$ wird. Die $\sigma$ sind die Wurzeln einer Gleichung
\[\Phi(x, u) = 0\]
vom Grade $r$, und für den singulären Wert $x = \sigma$ bleibt $\Phi'(\sigma)$
von Null verschieden.

Betrachten wir nun eine symmetrische Funktion $S$ der \Go{\Here-e-3-134-12}{(12)}
entsprechenden Größe\Sic{3x770}
\[M_1,\, M_2,\, \ldots,\, M_\lambda,\]
so nimmt diese durch die $\nu$ Kombinationen der Zahlen $a$, $\partial$, $c$, die
zu den Werten \Go{\Here-e-3-134-11}{(11)} führen, gleichfalls $r$ Werte $S_1, S_2, \ldots, S_r$ an,
und die Summe
\[\Phi(x, u) \sum \frac{S}{x - \sigma} = \Theta(x, u)\]
ist eine rationale ganze Funktion von $x$ und $u$. Daraus folgt,
indem man $x$ in $\sigma$ übergehen läßt:
\[S = \frac{\Theta(\sigma, u)}{\Phi'(u)}.
\Sic{3x772}\]

\NFolio{3}{504}Für den singulären Wert werden nun alle die Größen \Go{\Here-e-3-134-12}{(12)}
einander gleich und gleich $u$, also $\sigma$ eine rationale Funktion von
$u$, und damit ist der gesuchte Beweis geführt.

Als bemerkenswerte Beispiele wählen wir die Fälle des \Go{\Here-s-3-125}{\S\,125}:
\[\begin{aligned}
\gamma_3\left(\frac{-1+\sqrt{-3}}{2}\right) &= 24\sqrt{-3}, \\
\gamma_3\left(\frac{-1+\sqrt{-7}}{2}\right) &= 27\sqrt{-7}, \\
\gamma_3\left(\frac{-1+\sqrt{-11}}{2}\right) &= 7\cdot 8\sqrt{-11}, \\
\gamma_3\left(\frac{-1+\sqrt{-19}}{2}\right) &= 8\cdot 27\sqrt{-19}, \\
\gamma_3\left(\frac{-1+\sqrt{-27}}{2}\right) &= 8\cdot 11\cdot 23\sqrt{-3}, \\
\gamma_3\left(\frac{-1+\sqrt{-43}}{2}\right) &= 8\cdot 7\cdot 81\sqrt{-43}, \\
\gamma_3\left(\frac{-1+\sqrt{-67}}{2}\right) &= 7\cdot 8\cdot 9\cdot 31\sqrt{-67}, \\
\gamma_3\left(\frac{-1+\sqrt{-163}}{2}\right) &= 8\cdot 27\cdot 7\cdot 11\cdot 19\cdot 127\sqrt{-163}.
\end{aligned}
\Sic{3x773}\]

Auch hier ist die Zerlegbarkeit der rationalen Faktoren in verhältnismäßig kleine Primzahlen auffällig. Wir geben hier noch
einige Beispiele, in denen nicht $\sqrt{D}$, sondern $\sqrt{-D}$ vorkommt.

Wir haben im \Go{\Here-s-3-128}{\S\,128} gefunden:
\[f_1(\sqrt{-2})^4 = 2, \quad f(\sqrt{-3})^3 = 2, \quad f(\sqrt{-7})^2 = 2.\]

Darauf wenden wir die Formeln an (\Go{\Here-s-3-129}{\S\,129}):
\[f_1^8 - f_2^8 = \frac{\sqrt{f^{24} - 64}}{f^4},\]
\[\Tight f^8 + f_2^8 = \frac{\sqrt{f_1^{24} + 64}}{f_1^4},\]
und finden
\[\begin{aligned}
f(\sqrt{-2})^8 + f_2(\sqrt{-2})^8 &= 4\sqrt{2}, \\
f_1(\sqrt{-3})^8 - f_2(\sqrt{-3})^8 &= \frac{4\sqrt{3}}{\sqrt[3]{2}}, \\
f_1(\sqrt{-7})^8 - f_2(\sqrt{-7})^8 &= 6\sqrt{7}.
\end{aligned}\]

\NFolio{3}{505}Hieraus erhält man $\varkappa^2$ und $\varkappa'^2$ aus den Formeln [\Go{\Here-e-3-54-3}{\S\,54, (3)}]
\[\varkappa^2 = \frac{f_2(\omega)^8}{f(\omega)^8}, \quad \varkappa'^2 = \frac{f_1(\omega)^8}{f(\omega)^8},\]
also
\[\begin{aligned}
\omega &= \sqrt{-2}\colon & \varkappa^2 &= (\sqrt{2} - 1)^2, \\
\omega &= \sqrt{-3}\colon & \varkappa^2 &= \frac{2 - \sqrt{3}}{4} = \frac{(1 - \sqrt{3})^2}{8}, \\
\omega &= \sqrt{-7}\colon & \varkappa^2 &= \frac{8 - 3\sqrt{7}}{16} = \frac{(3 - \sqrt{7})^2}{32}.
\end{aligned}\]

\WSec{3}{135}{Die Klasseninvariante $\varkappa^2$ und $\varkappa$.}{Die Klasseninvariante κ² und κ.}
Es ist in \Go{\Here-s-3-126}{\S\,126} gezeigt, daß, wenn die Diskriminante $D$ durch
$4$ teilbar ist, und die quadratische Gleichung, deren Wurzel $\omega$
ist, ungerade äußere Koeffizienten hat, $f(\omega)^{24}$ Klasseninvariante
für die Diskriminante $D$ ist.

Es ist aber nach \Go{\Here-s-3-54}{\S\,54} und \Go{\Here-s-3-34}{\S\,34}
\Weq{}{1}{\varkappa^2 \varkappa'^2 = \frac{16}{f(\omega)^{24}}, \quad \varkappa^2 = \frac{f_2(\omega)^8}{f(\omega)^8} = \frac{16}{f(\omega)^8\, f_1(2\omega)^8}.}

Genügt nun $\omega$ der Gleichung
\Weq{e-3-135-2}{2}{A\,\omega^2 + B\,\omega + C = 0}
mit der Diskriminante
\[D = B^2 - 4\,A\,C,\]
so genügt $\omega' = 2\,\omega$ der Gleichung
\[A\,\omega'^2 + 2\,B\,\omega' + 4\,C = 0\]
mit der Diskriminante $4\,D$, und nach \Go{\Here-e-3-126-13}{\S\,126, (13)} ist daher
$f_1(2\omega)^{24}$ Klasseninvariante für diese Diskriminante. Es ist also
$\varkappa^2 \varkappa'^2$ und $\varkappa^6$ rational ausdrückbar durch Klasseninvarianten der
Diskriminante $D$ und $4\,D$.

Die identische Gleichung
\Weq{}{3}{\frac{\varkappa^2 \varkappa'^2 + \varkappa^4 \varkappa'^4 + 2\,\varkappa^6}{1 + \varkappa^6} = \varkappa^2}
zeigt, daß dasselbe auch für den Modul $\varkappa^2$ gilt.

Da $\varkappa^2$ durch jede lineare Substitution in eine rationale
(linear gebrochene) Funktion von $\varkappa^2$ übergeht, so kann jetzt auch
die Voraussetzung, daß die Koeffizienten $A$, $C$ ungerade sein
sollen, fallen gelassen werden, und wir haben den Satz:

2. \emph{Ist die Diskriminante $D \equiv 0 \pmod{4}$, so ist $\varkappa^2(\omega)$ Klasseninvariante der Diskriminante $4\,D$.}
\NFolio{3}{506}Im \Go{\Here-s-3-134}{\S\,134} ist ferner nachgewiesen, daß für $D\equiv 1 \pmod{4}$
$\sqrt{D}\,\gamma_3(\omega)$ Klasseninvariante ist. Es ist aber (\Go{\Here-s-3-54}{\S\,54})
\Weq{e-3-135-4}{4}{\gamma_3(\omega) = \dfrac{8(2+\varkappa^2\varkappa'^2)(\varkappa'^2-\varkappa^2)}{\varkappa^2\varkappa'^2}.}

Genügt $\omega$ der Gleichung \Go{\Here-e-3-135-2}{(2)}, und setzt man:
\Weq{}{5}{\omega = \dfrac{\omega'-1}{\omega'+1},}
so ergibt sich für $\omega'$ die Gleichung:
\Weq{e-3-135-6}{6}{(A+B+C)\omega'^2 - 2(A-C)\omega' + (A-B+C) = 0.}

Ist $D\equiv 5 \pmod{8}$, so sind $A$, $B$, $C$ ungerade, und ist
$D\equiv 1 \pmod{8}$, so können wir $A$ und $C$ gerade annehmen, und
folglich ist in beiden Fällen \Go{\Here-e-3-135-6}{(6)} eine primitive Gleichung für $\omega'$
von der Diskriminante $4D$. Es ist daher nach \Go{\Here-s-3-126}{\S\,126}, 1. $f(\omega')^{24}$
eine Klasseninvariante für diese Diskriminante, und da nun
nach \Go{\Here-e-3-34-18}{\S\,34 (18)}
\[f(\omega)f(\omega') = \sqrt{2}\]
ist, so gilt dasselbe für $f(\omega)^{24}$. Daraus folgt, daß $\varkappa^2\varkappa'^2$
Klasseninvariante für $4D$ ist, und da man nach \Go{\Here-e-3-135-4}{(4)} $\varkappa^2$ rational
durch $\gamma_3$ und $\varkappa^2\varkappa'^2$ ausdrücken kann, so ergibt sich:

3. \emph{Ist die Diskriminante $D\equiv 1 \pmod{4}$, so ist
$\varkappa^2$ rational ausdrückbar durch eine Klasseninvariante der Diskriminante $4D$ und durch $\sqrt{D}$.}

Ist $j(\omega)$ Klasseninvariante der Diskriminante $D$, so sind
$j(2\omega)$, $j(\frac{1}{2}\omega)$ Klasseninvarianten für $4D$, und es ist:
\Weq{}{7}{\begin{aligned}
j(2\omega) &= \dfrac{(f_1(2\omega)^{24}+16)^3}{f_1(2\omega)^{24}} = \dfrac{[256+f_2(\omega)^{24}]^3}{f_2(\omega)^{48}} \\
&= \dfrac{16(16\varkappa'^2+\varkappa^4)^3}{\varkappa^8\varkappa'^2}, \\
j\left(\dfrac{\omega}{2}\right) &= \dfrac{\left[f_2\!\left(\dfrac{\omega}{2}\right)^{24}+16\right]^3}{f_2\!\left(\dfrac{\omega}{2}\right)^{24}} = \dfrac{[256+f_1(\omega)^{24}]^3}{f_1(\omega)^{48}} \\
&= \dfrac{16(16\varkappa^2+\varkappa'^4)^3}{\varkappa^2\varkappa'^8}.
\end{aligned}}

Hieraus ergibt sich, daß auch umgekehrt die Klasseninvarianten
der Diskriminante $4D$ rational durch $\varkappa^2$ ausdrückbar sind.

\NFolio{3}{507}Um auch $\varkappa(\omega)$ selbst als Klasseninvariante auffassen zu
können, wendet man die Gausssche Transformation (\Go{\Here-s-3-9}{\S\,9}, \Go{\Here-s-3-32}{\S\,32})
an. Danach ist:
\[\varkappa^2\left(\dfrac{\omega}{2}\right) = \dfrac{4\varkappa(\omega)}{[1+\varkappa(\omega)]^2},\]
woraus:
\[\varkappa(\omega) = \dfrac{\varkappa^2\left(\dfrac{\omega}{2}\right)[1+\varkappa^2(\omega)]}{4-2\varkappa^2\left(\dfrac{\omega}{2}\right)}.\]

Es ist also $\varkappa(\omega)$ rational ausgedrückt durch $\varkappa^2(\omega)$ und
$\varkappa^2\left(\dfrac{\omega}{2}\right)$, und $\omega' = \dfrac{\omega}{2}$ genügt der Gleichung
\Weq{e-3-135-8}{8}{4A\omega'^2 + 2B\omega' + C = 0.}

Ist $C$ eine gerade Zahl, was wir annehmen können, wenn
$D\equiv 0 \pmod{4}$ oder $\equiv 1 \pmod{8}$ ist, so kann in \Go{\Here-e-3-135-8}{(8)} der
Faktor 2 weggehoben werden und die Diskriminante von \Go{\Here-e-3-135-8}{(8)} ist
gleich $D$. Ist aber $C$ ungerade, was bei $D\equiv 5 \pmod{8}$ notwendig ist, so ist die Diskriminante von \Go{\Here-e-3-135-8}{(8)} gleich $4D$. Daraus
folgt nach 2. und 3.:

4. a) Ist $D\equiv 0 \pmod{4}$, \emph{so ist $\varkappa(\omega)$ rational ausdrückbar durch die Klasseninvarianten der Diskriminante} $4D$.

b) Ist $D\equiv 1 \pmod{8}$, \emph{so ist $\varkappa(\omega)$ ausdrückbar durch $\sqrt{D}$ und durch die Klasseninvarianten der Diskriminante} $4D$.

c) \emph{Ist $D\equiv 5 \pmod{8}$, so ist $\varkappa(\omega)$ rational ausdrückbar durch $\sqrt{D}$ und durch die Klasseninvarianten der Diskriminante} $16D$.

\WSec{3}{136}{Quadratische Transformationsgrade.}{Quadratische Transformationsgrade.}
Wenn der Transformationsgrad $n$ eine \emph{ungerade Quadratzahl}
ist, so ist nach \Go{\Here-s-3-72}{\S\,72}, 5. für ein variables $\omega$:
\Weq{}{1}{M = (-1)^{\frac{a-1}{2}} \partial^3\left(\dfrac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}\right)^6,\Sic{3x774}}
\NFolio{3}{508}wenn $a\partial = n$ und $c$ durch 8 teilbar ist, eine ganze algebraische
Funktion des Körpers $\mathfrak{R}(v,u)$, worin
\Weq{e-3-136-2}{2}{v = j\left(\frac{c+\partial\omega}{2}\right), \qquad u = j(\omega).\Sic{3x775}}

Es werde nun darin für $\omega$ eine Wurzel der primitiven
quadratischen Gleichung
\Weq{e-3-136-3}{3}{A\omega^2 + B\omega + C = 0,}
mit negativer Diskriminante
\Weq{}{4}{D = B^2 - 4AC.}
gesetzt, und wir nehmen ein für allemal an, daß $A$ positiv und
relativ prim zu $2Dn$ sei, was keine Beschränkung ist. Soll nun
$v = u$ werden, so ist dafür die notwendige und hinreichende
Bedingung:
\Weq{e-3-136-5}{5}{\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},}
\Weq{e-3-136-6}{6}{\Tight \alpha\delta - \beta\gamma = 1.}

Vergleicht man \Go{\Here-e-3-136-5}{(5)} mit \Go{\Here-e-3-136-3}{(3)}, so folgt (\Go{\Here-s-3-114}{\S\,114}), daß es zwei
ganze positive Zahlen $x, y$ geben muß, deren erste positiv angenommen werden kann und die den Bedingungen genügen:
\Weq{e-3-136-7}{7}{\begin{aligned}
\partial\beta &= Ax, & c\beta+\partial\alpha-a\delta &= Bx,\\
c\alpha-a\gamma &= Cx, & -c\beta+\partial\alpha+a\delta &= y,\\
2\partial\alpha &= Bx+y, & & \\
2(c\beta-a\delta) &= Bx-y, & &
\end{aligned}}
und daraus wegen \Go{\Here-e-3-136-6}{(6)}:
\Weq{e-3-136-8}{8}{4n = y^2 - Dx^2.}

Ein Primteiler von $\partial$ müßte, da $A$ relativ prim zu $n$ angenommen ist, in $x$ und in $y$ aufgehen. Dann aber auch in
\[c\alpha - a\gamma \quad\text{und in}\quad c\beta - a\delta,\]
folglich in $a, \partial, c$. Da diese drei Zahlen aber ohne gemeinschaftlichen Teiler sind, so muß $\partial = 1$ sein, und aus \Go{\Here-e-3-136-7}{(7)} ergibt sich:
\Weq{e-3-136-9}{9}{\begin{aligned}
\alpha &= \frac{Bx+y}{2}, & \beta &= Ax,\\
c\alpha - n\gamma &= Cx, & c\beta - n\delta &= \frac{Bx-y}{2};
\end{aligned}}
daraus folgt, daß $x$ und $y$ keinen ungeraden gemeinschaftlichen Teiler haben, und daß, wenn $x$ und $y$ gerade sind, $\frac{1}{2}(Bx+y)$ ungerade sein muß. Da wir überdies $x$ positiv annehmen können,
\NFolio{3}{509}so kommen nur \emph{eigentliche Lösungen} von \Go{\Here-e-3-136-8}{(8)} in Betracht
(\Go{\Here-s-3-114}{\S\,114}). Jede eigentliche Lösung führt aber nach \Go{\Here-e-3-136-9}{(9)} zu einem
Wertsystem $\alpha, \beta$, und durch die Kongruenzen
\Weq{}{10}{c\alpha \equiv Cx, \qquad c\beta \equiv \dfrac{Bx-y}{2} \pmod{n}}
zu einem bestimmten Wert von $c \pmod{n}$, der auch noch durch
8 teilbar angenommen werden kann. Wenn umgekehrt $x, y$
diesen Bedingungen genügen, so habe $\alpha$\Sic{3x776} und $\beta$ keinen gemeinsamen Teiler, wie aus
\[\alpha\,\dfrac{Bx-y}{2} - \beta Cx = -n\]
hervorgeht. Denn danach müßte ein ungerader Teiler von $\alpha$
und $\beta$ in $n$ aufgehen, und müßte daher, da $A$ relativ prim zu $n$
angenommen war, in $x$ und folglich in $y$ aufgehen.

Es folgt aber noch, wenn wir von den beiden Ausnahmefällen
$D=-3$, $D=-4$ absehen, die uns hier überhaupt
nicht interessieren, weil für diese $j(\omega)$ rational ist, daß \emph{verschiedene} Lösungen von \Go{\Here-e-3-136-8}{(8)} auch zu verschiedenen Werten $c$
führen. Denn nehmen wir an, daß ein und derselbe Wert von $c$
zu zwei verschiedenen Systemen $(\alpha, \beta, \gamma, \delta)$ führen könnte, so
würde aus \Go{\Here-e-3-136-5}{(5)} eine Relation der Form
\[\omega = \dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\]
folgen, und diese Substitution ist, wenn sie nicht identisch ist,
nur für die beiden erwähnten Ausnahmefälle möglich.

Demnach \emph{ist die Anzahl der $v$-Werte in \Go{\Here-e-3-136-2}{(2)}, die nach
\Go{\Here-e-3-136-3}{(3)} gleich $u$ werden, so groß wie die Anzahl der eigentlichen Lösungen der Gleichung} \Go{\Here-e-3-136-8}{(8)}.

Hat die Gleichung \Go{\Here-e-3-136-8}{(8)} nur \emph{eine} solche Lösung, so ist der
entsprechende Wert von $M$ rational durch $u$ ausdrückbar. Hat
sie aber mehrere Lösungen, so sind die zugehörigen Werte von $M$
die Wurzeln einer rationalen Gleichung:
\Weq{e-3-136-11}{11}{\Phi(M,u) = 0,}
deren Grad in bezug auf $M$ ebenso groß ist, wie die Anzahl
dieser Lösungen (\Go{\Here-s-3-134}{\S\,134}).

Es genügt ferner $u$ der Klassengleichung
\[H_{-D}(u) = 0.\]

\NFolio{3}{510}Wir können $\Phi(M,u)$ als \emph{ganze Funktion von} $u$ darstellen und können dann diese Funktion durch ihren größten gemeinschaftlichen Teiler mit $H_{-D}(u)$ ersetzen.

Wir können $\alpha$ und $\beta$ positiv annehmen. Für $\beta$ liegt dies in den bereits gemachten Voraussetzungen. Für $\alpha$ können wir es immer dadurch erreichen, daß wir $B$ um ein Vielfaches von $2A$ vermehren, wodurch wir zu einer äquivalenten (parallelen) Form kommen. Dadurch kann $Bx+y$ positiv gemacht werden.

Bestimmen wir also den Quotienten
\[\frac{\eta\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)}{\eta(\omega)} = E\binom{\alpha,\ \beta}{\gamma,\ \delta}\]
nach \Go{\Here-e-3-38-15}{\S\,38, (15)}, so ergibt sich, da $\beta$ gerade oder ungerade ist, je nachdem $x$ gerade oder ungerade ist:
\Weq{e-3-136-12}{12}{\begin{aligned}
x\equiv 0 \pmod{2}:&\quad M=\left(\frac{\beta}{\alpha}\right)i^{3\frac{\alpha-1}{2}}e^{\frac{\pi i}{4}\alpha(\gamma-\beta)}\sqrt{\alpha+\beta\omega}^{\,3},\\
x\equiv 1 \pmod{2}:&\quad M=\left(\frac{\alpha}{\beta}\right)i^{3\frac{1-\beta}{2}}e^{\frac{\pi i}{4}\beta(\alpha+\delta)}\sqrt{-i(\alpha+\beta\omega)}^{\,3}.
\end{aligned}}

Die Quadratwurzeln
\Weq{e-3-136-13}{13}{\begin{aligned}
\sqrt{\alpha+\beta\omega}&=\sqrt{\dfrac{y+x\sqrt D}{2}},\\
\sqrt{-i(\alpha+\beta\omega)}&=\sqrt{-i\dfrac{y+x\sqrt D}{2}}
\end{aligned}}
haben positiven reellen Bestandteil. Diese Werte von $M$ genügen also der Gleichung \Go{\Here-e-3-136-11}{(11)}. Kommen unter ihnen gleiche vor, so kann der Grad der Gleichung \Go{\Here-e-3-136-11}{(11)} durch Absonderung mehrfacher Wurzeln auf rationalem Wege erniedrigt werden.

Da die Gleichung \Go{\Here-e-3-136-11}{(11)} zur Zerlegung der Klassengleichung nach den Vorzeichen von $M$ angewandt werden soll, so ist es von Wichtigkeit, zu entscheiden, ob unter den zu demselben $\omega$ gehörigen Werten von $M$ in \Go{\Here-e-3-136-12}{(12)} solche vorkommen, die sich nur durch das Vorzeichen unterscheiden.

Wir untersuchen, wann zwei verschiedene von den Werten \Go{\Here-e-3-136-12}{(12)}, etwa $M$, $M'$, dieselbe 8te Potenz haben. Ist
\Weq{}{14}{M^8=M'^8,}
so muß, wenn $\varrho$ eine zwölfte Einheitswurzel und $x,y;\ x',y'$ zwei verschiedene Lösungen der Gleichung \Go{\Here-e-3-136-8}{(8)} sind:
\Weq{e-3-136-15}{15}{y'+x'\sqrt D=\varrho(y+x\sqrt D).}

\NFolio{3}{511}Daraus folgt, daß $\varrho$ einer \emph{quadratischen Gleichung} genügen muß, also daß
\Weq{}{16}{\varrho=\pm i\quad\text{oder}\quad \varrho=\dfrac{\pm 1\pm\sqrt{-3}}{2}}
sein muß, weil dies die einzigen nicht reellen zwölften Einheitswurzeln sind, die einer quadratischen Gleichung genügen, und $\varrho=\pm1$ zu $x=x'$, $y=y'$ führen würde. Demnach muß $\sqrt D$ einem Körper angehören, der durch eine dieser Irrationalitäten $\varrho$ bestimmt ist, d.\,h. es muß
\Weq{e-3-136-17}{17}{D=-4m^2\quad\text{oder}\quad D=-3m^2}
sein. Im \emph{ersten Fall} folgt aus \Go{\Here-e-3-136-15}{(15)}
\Weq{e-3-136-18}{18}{\begin{aligned}
y'&=\pm 2mx,\\
2mx'&=\mp y,
\end{aligned}}
also nach \Go{\Here-e-3-136-8}{(8)}:
\[n=m^2(x^2+x'^2),\]
und da $n$ ungerade vorausgesetzt war, muß auch $m$ ungerade sein; nach \Go{\Here-e-3-136-18}{(18)} sind $y,y'$ und wegen \Go{\Here-e-3-136-8}{(8)} auch $x,x'$ gerade, und aus \Go{\Here-e-3-136-12}{(12)} folgt, da $\gamma$ und $\beta$ gerade sind:
\[M^4=(\alpha+\beta\omega)^6=\left(\dfrac{y+ixm}{2}\right)^6,
\Sic{3x777}\]
und aus \Go{\Here-e-3-136-18}{(18)}:
\[M'^4=(\alpha'+\beta'\omega)^6=\left(\dfrac{y'+ix'm}{2}\right)^6=-\left(\dfrac{y+ixm}{2}\right)^6,\]
\Weq{}{19}{\Tight M'^4=-M^4.}

Es haben also $M$ und $M'$ nicht gleiche, sondern entgegengesetzte 4te Potenzen.

Im zweiten der Ausnahmefälle \Go{\Here-e-3-136-17}{(17)} folgt in gleicher Weise aus \Go{\Here-e-3-136-15}{(15)}:
\Weq{}{20}{\begin{aligned}
\pm 2y'&=y-3mx,\\
\pm 2mx'&=y+mx.
\end{aligned}}

Darauf folgt, wenn man die oberen Zeichen nimmt,
\Weq{e-3-136-21}{21}{m(x'y-y'x)=2n,}
und hieraus schließt man, daß $m$ ungerade sein muß; denn wäre $m$ gerade, so müßte $y$ und $y'$ gerade sein, und nach \Go{\Here-e-3-136-21}{(21)} wäre $2n$ durch 4, also $n$ durch 2 teilbar. Dieser Fall ist also nicht weiter zu berücksichtigen, wenn wir ein gerades $D$ voraussetzen.

Hiermit ist folgender Satz bewiesen:

1. \emph{Es sei $D\equiv 0\pmod{4}$ eine negative Diskriminante, $x,y$ seien zwei Zahlen ohne gemeinsamen ungeraden}
\NFolio{3}{512}\emph{Teiler und so, daß, wenn $x$ gerade ist, $y\equiv 2\pmod{4}$, ferner so, daß}
\[n=\tfrac14(y^2-Dx^2)\]
\emph{eine ungerade Quadratzahl ist. Es sei ferner $M$ durch die Formel \Go{\Here-e-3-136-12}{(12)} bestimmt. Dann hat die Funktion $H_{-D}(u)$ einen Teiler}
\Weq{}{22}{\Phi(M,u),}
\emph{der mit keiner der Funktionen}
\Weq{}{23}{\Phi(-M,u),\quad \Phi(iM,u),\quad \Phi(-i,Mu)\Sic{3x778}}
\emph{eine gemeinsame Wurzel} hat.

\WSec{3}{137}{Zurückführung ungerader Diskriminanten auf gerade.}{Zurückführung ungerader Diskriminanten auf gerade.}
Nach einem von Kronecker ausgesprochenen Satz läßt sich die Klassengleichung unter Adjunktion von Quadratwurzeln in so viele Faktoren zerlegen, als es für die betreffende Klassengleichung Geschlechter der Formenklassen gibt, und zwar so, daß jedem dieser Faktoren nur die Klasseninvarianten genügen, für die die entsprechenden quadratischen Formen $(A,B,C)$ zu einem und demselben Geschlecht gehören. Diese Zerlegung erhalten wir aus den im\Sic{3x779} vorigen Paragraphen bewiesenen Satz 1.

Daß dieser Satz in der Form, in der wir ihn ausgesprochen haben, sich nur auf gerade Diskriminanten $D$ bezieht, ist für den Beweis des Kroneckerschen Satzes keine Beschränkung.

Denn wenn $D\equiv 1\pmod{8}$ ist, dann ist nach \Go{\Here-s-3-123}{\S\,123} der Klassenkörper $\mathfrak{K}(D)$ identisch mit dem Klassenkörper $\mathfrak{K}(4D)$. Ist aber $D\equiv 5\pmod{8}$, dann ist der Grad von $\mathfrak{K}(4D)$ dreimal so groß als der von $\mathfrak{K}(D)$, aber der letztere ist in dem ersteren enthalten, und die Anzahl der Geschlechter für $\mathfrak{K}(D)$ und $\mathfrak{K}(4D)$ ist die gleiche (\Go{\Here-s-3-104}{\S\,104}).

Ist $u=j(\omega)$ eine Klasseninvariante für $D\equiv 1\pmod{8}$, so sind\Sic{3x781}
\Weq{}{1}{v=j(\omega')=j(2\omega),\quad j\left(\dfrac{\omega}{2}\right),\quad j\left(\dfrac{\omega+1}{2}\right)}
Klasseninvarianten von $4D$, und $u$ ist eine rationale Funktion von $v$:
\Weq{e-3-137-2}{2}{u=\varphi(v),}
die ungeändert bleibt, welche der drei Größen \Go{\Here-e-3-137-2}{(2)}\Sic{3x780} man auch für $v$ setzen mag.
Alle Charaktere der Formen, deren Wurzeln $\omega$ und $\omega'$ sind, haben denselben Wert.

\NFolio{3}{513}Ersetzt man in \Go{\Here-e-3-137-2}{(2)} $v$ durch eine andere Klasseninvariante derselben Diskriminante $4D$ und desselben Geschlechtes, so geht auch $u$ in eine andere Klasseninvariante der Diskriminante $D$ über, bleibt aber auch in demselben Geschlecht.

Läßt man also in \Go{\Here-e-3-137-2}{(2)} $v$ die Klasseninvarianten \emph{eines Geschlechtes der Diskriminante} $4D$ durchlaufen, so durchläuft $u$ die Invarianten des entsprechenden Geschlechtes der Diskriminante $D$ [indem es jeden dieser Werte dreimal, bei $D\equiv 1\pmod{8}$ nur einmal annimmt], und die symmetrischen Funktionen dieser $u$ sind in dem gleichen Rationalitätsbereich enthalten wie die Größen $v$. Ist daher die Klassenfunktion $H_{-4D}(v)$ nach den Geschlechtern in Faktoren zerlegbar, so gilt das gleiche von $H_{-D}(u)$\footnote{Die Durchführung der entsprechenden Betrachtungen für ein ungerades $D$ würde zwar auch möglich sein, würde aber zahlreiche Unterscheidungen und Weitläufigkeiten nötig machen. Hier ist ein Punkt, wo die Gausssche Bezeichnung und Unterscheidung von Formen erster und zweiter Art, deren ich mich noch in der ersten Auflage bedient habe, eine gewisse Vereinfachung des Ausdrucks mit sich bringen würde. Es hängt das mit der Ausnahmestellung zusammen, die die Zahl 2 in der ganzen Theorie der elliptischen Funktionen einnimmt, die in der Weierstrassschen Theorie etwas zurücktritt, aber doch nicht ganz verschwindet. Auf der anderen Seite ist diese Auszeichnung der Zahl 2 auch wieder die Quelle von großen Vereinfachungen, namentlich in den numerischen Resultaten.}.

\WSec{3}{138}{Zerfällung der Klassengleichung nach den Geschlechtern.}{Zerfällung der Klassengleichung nach den Geschlechtern.}
Um den Satz 1., \Go{\Here-s-3-136}{\S\,136}, anzuwenden, setze man
\Weq{}{1}{D=B^2-4AC=-4m,}
und zerlege $m$ in zwei Faktoren
\Weq{}{2}{m=m'm'',}
\emph{wobei vorausgesetzt ist, daß $m''$ ungerade und ohne quadratischen Teiler sei.}

Nun machen wir in dem Satz 1., \Go{\Here-s-3-136}{\S\,136}, die Annahme:
\Weq{}{3}{\begin{aligned}
x&=4,\quad y=2(4m'-m''),\\
n&=(4m'+m'')^2.
\end{aligned}}
\Weq{e-3-138-4}{4}{\Tight \begin{aligned}
\alpha&=2B+4m'-m'',\\
\alpha m''&=4AC-(B-m'')^2,\\
\beta&=4A.
\end{aligned}}
\Weq{}{5}{\Tight \begin{aligned}
\alpha+\beta\omega&=2i\sqrt{m'm''}+4m'-m'',\\
&=(2\sqrt{m'}+i\sqrt{m''})^2,
\end{aligned}\Sic{3x782}}
\NFolio{3}{514}worin die Quadratwurzeln positiv zu nehmen sind. Sodann ist, weil $B$ gerade ist
\[\alpha m'' \equiv -1 \pmod{4}, \quad \left(\frac{\beta}{\alpha}\right)=\left(\frac{A}{\alpha}\right),\]
und folglich nach dem Reziprozitätsgesetz und nach \Go{\Here-e-3-138-4}{(4)}:
\[\left(\frac{\alpha m''}{A}\right) = \left(\frac{-1}{A}\right) = \left(\frac{-1}{A}\right)\left(\frac{A}{\alpha m''}\right),\]
also:
\[\left(\frac{A}{\alpha m''}\right) = 1.\]
\Weq{}{6}{\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{A}{m''}\right),}
\Weq{}{7}{\Tight \beta \equiv 4, \quad \gamma \equiv 4\,C \pmod{8}, \quad \alpha \equiv 1 \pmod{2} \quad [\S\,136, (7)],}
also:
\[e^{\frac{\pi i \alpha}{4}(\gamma-\beta)} = (-1)^{C-1},\]
ferner:
\[B + 2m' \equiv 2C \pmod{4},\]
also:
\[\frac{\alpha-1}{2} \equiv -\frac{m''+1}{2} + 2C \pmod{4},\]
\[\Tight i^{3\frac{\alpha-1}{2}} = (-1)^C i^{-3\frac{m''+1}{2}},\]
und demnach endlich nach \Go{\Here-e-3-136-12}{\S\,136, (12)}, \Go{\Here-e-3-136-13}{(13)}:
\[M = -\left(\frac{A}{m''}\right) i^{-3\frac{m''+1}{2}} \left(2\sqrt{m'} + i\sqrt{m''}\right)^3,\]
wofür man auch setzen kann:
\Weq{e-3-138-8}{8}{M = -\left(\frac{A}{m''}\right)\left(2\, i^{-\frac{m''+1}{2}}\sqrt{m'} + i^{-\frac{m''-1}{2}}\sqrt{m''}\right)^3.}

Nach dem Satz 1. (\Go{\Here-s-3-136}{\S\,136}) ist dann $H_{-D}(u)$ teilbar durch eine Funktion
\[\Phi(M,u),\]
die zu $\Phi(-M,u)$ relativ prim ist. Setzen wir
\Weq{e-3-138-9}{9}{\mu = -\left(2\, i^{\frac{m''+1}{2}}\sqrt{m'} + i^{\frac{m''-1}{2}}\sqrt{m''}\right)^3,
\Sic{3x783}}
so ist für jede Klasseninvariante von $D$ eine der beiden Gleichungen
\Weq{}{10}{\Phi(\mu,u)=0, \quad \Phi(-\mu,u)=0}
\NFolio{3}{515}befriedigt, und zwar die erste oder die zweite, je nachdem
\Weq{e-3-138-11}{11}{\left(\frac{A}{m''}\right) = +1 \quad \text{oder} \quad \left(\frac{A}{m''}\right) = -1}
ist.

2. \emph{Hieraus folgt, daß das Vorzeichen $\left(\dfrac{A}{m''}\right)=\pm 1$ nicht von der besonderen Form $(A,B,C)$, sondern nur von der durch diese Form repräsentierten Klasse abhängt, also ein Charakter der Formenklasse ist.}

Nun ist die Invariante einer zweiseitigen Klasse reell, und die Invarianten entgegengesetzter Klassen sind \emph{konjugiert imaginär}. Für zwei entgegengesetzte Formen $(A,B,C)$, $(A,-B,C)$ ist aber das Vorzeichen \Go{\Here-e-3-138-11}{(11)} das gleiche, und daraus folgt, daß $\Phi(\mu,u)$ entweder reelle oder konjugiert imaginäre Wurzeln, und folglich \emph{reelle Koeffizienten} hat, und sich daher nicht ändert, wenn $\mu$ durch den konjugiert imaginären Wert $\mu'$ ersetzt wird. Nun sind die beiden Fälle $m''\equiv 1$, $m''\equiv 3 \pmod{4}$ zu unterscheiden, weil es davon abhängt, welches Glied in \Go{\Here-e-3-138-9}{(9)} imaginär ist. Das eine Mal kommt $i$ nur in der Verbindung $i\sqrt{m'}$, das andere Mal in $i\sqrt{m''}$ vor, und demnach ist:
\Weq{e-3-138-12}{12}{\begin{aligned}
\Phi(\mu,u) = \tfrac{1}{2}\bigl[\Phi(\mu,u)+\Phi(\mu',u)\bigr] &= \Psi(\sqrt{m''},u): m''\equiv 1 \\
&= \Psi(\sqrt{m'},u): m''\equiv 3
\end{aligned} \pmod{4}.}

Die Funktion $\Psi$, und folglich auch $\Phi$, hat reelle Koeffizienten und enthält nur die eine der beiden Quadratwurzeln $\sqrt{m''}, \sqrt{m'}$. Die $\sqrt{m''}$ ist nach unserer Voraussetzung immer \emph{irrational}, $\sqrt{m'}$ ist nur dann rational, wenn $m'$ ein Quadrat ist. Da $H(u)$ rationale Koeffizienten hat, so muß es, wenn $m''\equiv 1$ durch $\Psi(\sqrt{m''},n)$\Sic{3x784} und $\Psi(-\sqrt{m''},n)$, und wenn $m''\equiv 3$, und $m'$ kein Quadrat ist, durch $\Psi(\sqrt{m'},n)$ und $\Psi(-\sqrt{m'},n)$ teilbar sein.

Nun ändert $M$ sein Vorzeichen durch die gleichzeitigen Vorzeichenänderungen:
\Weq{}{13}{\begin{aligned}
(i,-i), (\sqrt{m''},-\sqrt{m''}): & m''\equiv 1 \\
(i,-i), (\sqrt{m'},-\sqrt{m'}): & m''\equiv 3
\end{aligned} \pmod{4},}
und folglich ist, wenn nicht $m''\equiv 3$, und zugleich $m'$ ein Quadrat ist, in beiden Fällen:
\Weq{}{14}{H(u) = \Phi(M,u)\,\Phi(-M,u),}
und diese Zerlegung ist nur dann nicht möglich, wenn $m''\equiv 1 \pmod{4}$ und zugleich\Sic{3x785} $m'$ ein Quadrat oder $m'=1$ ist.

\NFolio{3}{516}3. \emph{Jedes der beiden Vorzeichen \Go{\Here-e-3-138-11}{(11)} kommt in gleich vielen Klassen der Diskriminante $D=-4m'm''$ vor und die Klassenfunktion ist durch Adjunktion von}
\[\begin{array}{ll}
\sqrt{m''}, & \text{wenn } m''\equiv 1 \\
\sqrt{m''}, & \text{\dito}\quad m''\equiv 3
\end{array} \pmod{4}
\Sic{3x786}\]
\emph{in zwei Faktoren vom Grade $\tfrac12 h$ zerlegbar, außer wenn $m''\equiv 3$ und $m'$ ein Quadrat} ist.

In diesem Ausnahmefall ist, wenn wir $Q^2=4m'$ setzen, $-m''=\Delta$ der Stamm von
\[D = Q^2\Delta,\]
und es ist für jede durch eine Form der Diskriminante $D$ darstellbare und zu $D$ teilerfremde Zahl $A$:
\[(D,A) = \left(\frac{A}{m''}\right) = +1\]
und $H(u)$ ist mit $\Phi(M,u)$ identisch.

Zerlegt man $m$ in einer zweiten Art in zwei Faktoren
\Weq{}{15}{m = m_1' m_1'',}
wo $m_1''$ denselben Bedingungen genügt wie $m''$, so erhält man in gleicher Weise eine Zerlegung
\Weq{e-3-138-16}{16}{H(u) = \Phi(M_1,u)\,\Phi(-M_1,u),}
und indem man den größten gemeinschaftlichen Teiler von $\Phi(M,u)$ und $\Phi(M_1,u)$ aufsucht, erhält man eine Zerlegung von $H(u)$ in vier Faktoren:
\[H(u) = \Phi_1(u)\,\Phi_2(u)\,\Phi_3(u)\,\Phi_4(u),\]
vorausgesetzt, daß in $\Phi(M,u)$ eine Quadratwurzel einer Primzahl vorkommt, die in $\Phi(M_1,u)$ nicht enthalten ist. So fährt man fort und zerlegt allmählich $H(u)$ in Faktoren, deren Anzahl eine Potenz von $2$ ist.

Wir wollen die Anwendung auf die einzelnen Fälle etwas genauer betrachten.

1) Ist $m\equiv 3 \pmod{4}$, so sind alle Charaktere in der Form
\[\left(\frac{A}{m''}\right)\]
enthalten, und die Formel \Go{\Here-e-3-138-8}{(8)} reicht hin, um \emph{alle} Geschlechter voneinander zu trennen. Ist hier $m''\equiv 3$, so ist $m'\equiv 1 \pmod{4}$ und aus \Go{\Here-e-3-138-12}{(12)} folgt, daß in den Teilgleichungen nur die Quadratwurzeln aus solchen Zahlen vorkommen, die von der Form $4n+1$
\NFolio{3}{517}sind. Bezeichnen wir also mit $p, p', p'', \ldots$ die Primfaktoren von $m$ von der Form $4n+1$, mit $q, q', q'', \ldots$ die Primfaktoren von $m$ von der Form $4n+3$, so kommen in den Teilgleichungen die folgenden Quadratwurzeln vor:
\[\sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \quad \sqrt{qq'}, \sqrt{qq''}, \ldots;\]
wenn also nur ein $q$ in $m$ enthalten ist, so kommt $\sqrt{q}$ in den Teilgleichungen nicht vor. Da in diesem Fall wenigstens ein $q$ in $m$ aufgehen muß, so ist die Anzahl der zur Zerlegung erforderlichen Quadratwurzeln gleich der Anzahl der in $m$ aufgehenden Primzahlen, vermindert um $1$, also gleich der Anzahl der diesem Fall entsprechenden unabhängigen Charaktere.

2) Ist
\[m\equiv 1 \pmod{4}, \quad m\equiv 6, 2 \pmod{8}, \quad m\equiv 4 \pmod{16},\]
so können nach \Go{\Here-s-3-105}{\S\,105} beziehungsweise die Charaktere
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right), \ \left(\frac{-2}{A}\right), \ \left(\frac{-1}{A}\right)\]
durch die Charaktere von der Form
\[\left(\frac{A}{m''}\right)\]
ausgedrückt werden, und es reicht also auch in diesen Fällen die Formel \Go{\Here-e-3-138-8}{(8)} aus, um alle Geschlechter voneinander zu trennen.

Die Formeln \Go{\Here-e-3-138-9}{(9)}, \Go{\Here-e-3-138-12}{(12)} lehren, daß in diesen Fällen zur vollständigen Trennung der Geschlechter folgende Adjunktionen nötig sind:
\Weq{}{17}{\begin{aligned}
m&\equiv 1 \pmod{4}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots \\
m&\equiv 6 \pmod{8}, & \sqrt{2}, \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{qq'}, \sqrt{qq''}, \ldots \\
m&\equiv 2 \pmod{8}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{2q}, \sqrt{2q'}, \sqrt{2q''}, \ldots \\
m&\equiv 4 \pmod{16}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots
\end{aligned}}

Denn im Fall $m\equiv 1 \pmod{4}$ ist die Anzahl der $q$ jedenfalls gerade. Setzt man also $m = q r^2 m''$, $m' = q r^2$ und versteht unter $r^2$ die größte in $r^2 m''$ aufgehende Quadratzahl, so ist $m''\equiv 3 \pmod{4}$ und die Formel \Go{\Here-e-3-138-12}{(12)} gibt die Adjunktion von $\sqrt{q}$, also ist in diesem Fall zur vollkommenen Trennung der Geschlechter
\[\sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \quad \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots\]
zu adjungieren, und die Anzahl der Quadratwurzeln ist gleich der Anzahl der in $m$ aufgehenden Primzahlen, wieder in Übereinstimmung
\NFolio{3}{518}mit der Anzahl der unabhängigen Charaktere. Auf ähnliche Art ergeben sich die übrigen Fälle von \Go{\Here-e-3-138-16}{(16)}\Sic{3x787}.

In den noch übrigen Fällen, nämlich $m \equiv 12 \pmod{16}$ und $m \equiv 0 \pmod{8}$, ist die vorstehende Zerlegung zwar auch noch anwendbar, in den so gewonnenen Teilgleichungen sind aber immer noch je zwei oder je vier Geschlechter vereinigt, entsprechend den Charakteren
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right).\]

Wir leiten also noch eine zweite Transformationsformel wie \Go{\Here-e-3-138-8}{(8)} her, indem wir die Gleichung
\[4n = y^2 - Dx^2\]
\Go{\Here-e-3-136-8}{(8), \S\,136}, folgendermaßen befriedigen:
\[m = m'm'' \equiv 0 \pmod{4},\]
\[\Tight x = 2, \quad y = 2(m' - m''), \quad n = (m'+m'')^2,\]
worin wieder $m''$ ungerade und durch kein Quadrat teilbar angenommen ist, aber auch $= 1$ sein kann, und aus \Go{\Here-e-3-136-9}{\S\,136, (9)} erhält man
\[\alpha = B + m' - m'', \quad \beta = 2A, \quad \gamma \equiv -2C \pmod{8},\]
\[\Tight \alpha m'' = AC - \left(\tfrac12 B - m''\right)^2,\]
\[\Tight \sqrt{\alpha + \beta\omega} = \sqrt{m'} + i\sqrt{m''}.\]

Nehmen wir der Einfachheit halber $B \equiv 0 \pmod{8}$, was nötigenfalls durch Übergang zu einer parallelen Form erreicht wird, so ergibt sich $m' \equiv C \pmod{8}$, $\alpha \equiv C - m'' \pmod{8}$ und folglich
\[i^{3\frac{\alpha-1}{2}} e^{\frac{\pi i}{4}\alpha(\gamma-\beta)} = (-1)^{\frac14 C} (-1)^{\frac{A+1}{2}} i^{3\frac{m''-1}{2}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{2}{m''}\right)\left(\frac{A}{m''}\right)\left(\frac{2}{\alpha m''}\right)\left(\frac{A}{\alpha m''}\right).\]
\[\Tight \left(\frac{A}{\alpha m''}\right) = 1, \quad \left(\frac{2}{\alpha m''}\right) = (-1)^{\frac14 C},\]
und daraus ergibt sich nach \Go{\Here-e-3-136-12}{\S\,136, (12)}, \Go{\Here-e-3-136-13}{(13)}:
\Weq{e-3-138-18}{18}{M = -\left(\frac{2}{m''}\right)\left(\frac{A}{m''}\right)\left(\frac{-1}{A}\right) \left(i^{\frac{m''-1}{2}}\sqrt{m'} + i^{\frac{m''+1}{2}}\sqrt{m''}\right)^3.}

Diese Formel ergänzt die vorige für den Fall $m \equiv 12 \pmod{16}$, und zeigt, daß auch in diesem Falle die vollständige Zerfällung der Klassengleichung durch Adjunktion von
\[\sqrt{p}, \ \sqrt{p'}, \ \sqrt{p''}, \ \ldots, \ \sqrt{q}, \ \sqrt{q'}, \ \sqrt{q''}, \ \ldots\]
geschieht.

\NFolio{3}{519}Ist nun $m$ durch eine noch höhere als die zweite Potenz von 2 teilbar, so kann man, wenn der Exponent von 2 ungerade ist, nach \Go{\Here-e-3-105-7}{\S\,105, (7)} alle Charaktere auf solche von der Form
\[\left(\frac{A}{m''}\right), \ \left(\frac{-1}{A}\right)\left(\frac{A}{m''}\right)\]
zurückführen. Man setze
\[m = 2r^2 m'',\]
indem man wieder unter $r^2$ die größte in $\tfrac12 m$ aufgehende Quadratzahl versteht und wende, je nachdem $m'' \equiv 1$ oder $\equiv 3 \pmod{4}$ ist, die Formel \Go{\Here-e-3-138-8}{(8)} oder \Go{\Here-e-3-138-18}{(18)} an. Man erhält dann die vollständige Zerfällung der Klassengleichung unter Adjunktion der Quadratwurzeln aus sämtlichen in $m$ aufgehenden Primzahlen, ausschließlich $\sqrt2$\Sic{3x788}.

Ist aber der Exponent der höchsten in $m$ aufgehenden Potenz von 2 eine gerade Zahl, so genügt auch \Go{\Here-e-3-138-18}{(18)} noch nicht zur vollständigen Zerlegung der Klassengleichung. Man kann zwar hier wieder durch die Formeln \Go{\Here-e-3-138-8}{(8)}, \Go{\Here-e-3-138-18}{(18)} durch Adjunktion sämtlicher $\sqrt p$ und $\sqrt q$ die Funktion $H$ zerfällen, die $\sqrt2$ bekommt man aber dadurch nicht hinein, und es bleiben also immer noch je zwei Geschlechter in einer solchen Teilgleichung enthalten. Um auch diese noch zu trennen, leiten wir unter der Voraussetzung, daß $m$ durch 8 teilbar sei, noch eine dritte Formel her.

Wir setzen
\[m = m'm'',\]
\[\Tight x = 1, \quad y = \tfrac12 m' - 2m'', \quad n = \left(\tfrac14 m' + m''\right)^2.\]
\[\Tight \sqrt{-i(\alpha+\beta\omega)} = e^{-\frac{\pi i}{4}}\left(\tfrac12\sqrt{m'} + i\sqrt{m''}\right),\]
worin wieder $m''$ ungerade und durch kein Quadrat teilbar ist. Hier folgt aus \Go{\Here-s-3-136}{\S\,136}:
\Weq{e-3-138-19}{19}{M = (-1)^{\frac{m}{8}} e^{\frac{\pi i}{4} A m''} \left(\frac{A}{m''}\right) \left(i^{-\frac{m''+1}{2}} \tfrac12\sqrt{m'} + i^{-\frac{m''-1}{2}}\sqrt{m''}\right)^3.}

Nachdem die Zerlegung nach den Charakteren $\left(\dfrac{A}{m''}\right)$ durch die Formeln \Go{\Here-e-3-138-8}{(8)} und \Go{\Here-e-3-138-18}{(18)} erledigt ist, handelt es sich nur noch um die Zerlegung nach den Charakteren
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right),\]
d.\,h. nach dem Verhalten von $A$ gegen den Modul 8. Es genügt daher, in der Formel \Go{\Here-e-3-138-19}{(19)} $m'' = 1$ zu setzen, wodurch man folgende vier Werte von $M$ erhält:
\Weq{e-3-138-20}{20}{\Folio{3}{520}\begin{aligned}
M &= (-1)^{\frac{m}{8}} \frac{1+i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3, & A &\equiv 1 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{-1+i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M', & A &\equiv 3 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{-1-i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M'', & A &\equiv 5 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{1-i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M''', & A &\equiv 7 \pmod{8}.
\end{aligned}}

Die vier Werte von $M$ gehen aus dem ersten hervor durch die Vertauschungen:
\Weq{}{21}{\begin{aligned}
M, &\quad \sqrt2, \quad i, \quad \sqrt{m}, \\
M', &\quad -\sqrt2, \quad -i, \quad -\sqrt{m}, \\
M'', &\quad -\sqrt2, \quad i, \quad \sqrt{m}, \\
M''', &\quad \sqrt2, \quad -i, \quad -\sqrt{m}.
\end{aligned}}

Ist nun $\Phi(M,u) = 0$ in demselben Sinne wie oben die zwischen $u$ und $M$ bestehende Gleichung, so sind die vier Funktionen
\[\Phi(M,u), \quad \Phi(-M,u), \quad \Phi(iM,u), \quad \Phi(-iM,u)\]
ohne gemeinsamen Teiler, und wenn $\Phi(M,u)$ in $H(u)$ enthalten ist, so sind auch die drei anderen Funktionen $\Phi(-M,u)$, $\Phi(iM,u)$, $\Phi(-iM,u)$ in $H(u)$ enthalten, da die Vorzeichen der Irrationalitäten \Go{\Here-e-3-138-20}{(20)} beliebig geändert werden können. Es ist daher
\[H(u) = \Phi(M,u)\,\Phi(-M,u)\,\Phi(iM,u)\,\Phi(-iM,u),\]
und es kommt also jeder der vier Fälle
\[A \equiv 1, \quad A \equiv 3, \quad A \equiv 5, \quad A \equiv 7 \pmod{8}\]
in gleich vielen Formenklassen der Diskriminante $-4m$ vor.

Eine Ausnahme tritt nur dann ein, wenn $m$ ein Quadrat oder das Doppelte eines Quadrates ist, weil im ersten Falle $\sqrt m$ rational und daher nur die Vertauschung $(M, M'')$ gestattet ist, im zweiten Falle $\sqrt2$ und $\sqrt m$ gleichzeitig ihr Zeichen ändern, also nur die Vertauschung $(M, M')$ zulässig ist.

Aber es genügen auch schon diese Vertauschungen, um die Teilgleichung durch Adjunktion von $\sqrt2$ weiter zu zerfällen.

\NFolio{3}{521}Im ersten Falle kommen nach \Go{\Here-s-3-105}{\S\,105} nur die beiden Kongruenzen
\[A \equiv 1, \quad A \equiv 5 \pmod{8},\]
im zweiten Falle nur die beiden Kongruenzen
\[A \equiv 1, \quad A \equiv 3 \pmod{8}\]
vor, und zwar wieder in gleich viel Formenklassen. Die vollständige Zerlegung der Klassengleichung nach den Geschlechtern erfordert, wenn $m$ durch 8 teilbar ist, immer die Adjunktion der Wurzeln aus \emph{sämtlichen} in $m$ aufgehenden Primzahlen, einschließlich 2.

Man bemerkt, daß in diesen Betrachtungen ein neuer Beweis der von Gauss und Dirichlet bewiesenen Sätze über die Existenz der Geschlechter enthalten ist, freilich nur für negative Diskriminanten.

\WSec{3}{139}{Beispiele.}{Beispiele.}
Zur wirklichen Ausrechnung der Zerfällung der Klassengleichung sind die Formeln des vorigen Paragraphen nur in beschränktem Maße anwendbar wegen des zu hohen Grades der Transformationsgleichungen. Wir werden nachher in einem Falle eine wenigstens nahe verwandte Methode zur Anwendung bringen. Ist die Klassengleichung bekannt, so läßt sich meist leichter die Zerlegung direkt finden, indem man einen Ansatz von bekannter Form mit unbestimmten Koeffizienten macht; so findet man aus den Formeln \Go{\Here-e-3-130-2}{\S\,130, (2)}, \Go{\Here-e-3-130-29}{(29)}, \Go{\Here-e-3-130-37}{(37)} die folgenden Teilgleichungen, worin das positive Zeichen der Quadratwurzel dem Hauptgeschlecht entspricht:
\[m = 50, \quad f_1\!\left(\sqrt{-50}\right) = \sqrt[4]{2}\, x,\]
\[\Tight x^3 - x^2 = \frac{1+\sqrt5}{2}(x+1),\]
\[\Tight m = 26, \quad f_1\!\left(\sqrt{-26}\right)^2 = \sqrt2\, x,\]
\[\Tight x^3 - x^2 = \frac{3+\sqrt{13}}{2}(x+1),\]
\[\Tight m = 41, \quad z = \frac{f\!\left(\sqrt{-41}\right)^2}{\sqrt2} + \frac{\sqrt2}{f\!\left(\sqrt{-41}\right)^2},\]
\[\Tight z^2 - \frac{5+\sqrt{41}}{2} z + \frac{7+\sqrt{41}}{2} = 0.\]

\NFolio{3}{522}Um aber eine Anwendung unserer allgemeinen Methode zu geben, nehmen wir $m \equiv 3 \pmod{8}$ an und setzen $D = -m$. Wir befriedigen die Gleichung:
\[4n = y^2 + mx^2,\]
indem wir setzen
\[m = m'm'',\]
\[\Tight x = 1, \quad y = \frac{m'-m''}{2}, \quad 4n = \left(\frac{m'+m''}{2}\right)^2,\]
wobei $y$ und folglich $n$ ungerade ausfällt. Es wird ferner nach \Go{\Here-e-3-136-13}{\S\,136, (13)}
\[\alpha + \beta\omega = \left(\frac{\sqrt{m'} + i\sqrt{m''}}{2}\right)^2.\]

Setzen wir unter der Voraussetzung, daß $n$ durch 3 nicht teilbar ist,
\Weq{}{1}{M = \left(\frac{c}{e}\right) i^{\frac{a-1}{2}} \sqrt{\partial}\, \frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)},}
so läßt sich $M$ mit Anwendung von \Go{\Here-e-3-38-15}{\S\,38, (15)} bestimmen und man findet, wenn $m''$ denjenigen der beiden Faktoren $m'$, $m''$ bedeutet, der modulo 4 mit 1 kongruent ist:
\Weq{e-3-139-2}{2}{M = -\left(\frac{A}{m''}\right)(-1)^{\frac{m'-m''-2}{8}} e^{-\frac{\pi i}{3}A(m'-m'')}\, \frac{\sqrt{m''} - i\sqrt{m'}}{2}.}

Um hiervon eine Anwendung zu machen, setzen wir $n = 25$, also
\[20 = m' + m'',\]
und folglich
\[\begin{aligned}
m'' &= 1,  & m' &= 19, & m &= 19,\\
m'' &= 17, & m' &= 3,  & m &= 51,\\
m'' &= 13, & m' &= 7,  & m &= 91,\\
m'' &= 9,  & m' &= 11, & m &= 99.
\end{aligned}\]

Legen wir die Form
\[\left(1, \ \frac{m'-m''}{2}, \ n\right)\]
zugrunde, so ist $A = 1$ zu setzen, und \Go{\Here-e-3-139-2}{(2)} ergibt:
\Weq{}{3}{\begin{array}{ll}
m = 19, & M = -\dfrac{1-i\sqrt{19}}{2},\\[6pt]
m = 51, & M = e^{-\frac{\pi i}{3}}\dfrac{\sqrt{17} - i\sqrt{3}}{2},\\[6pt]
m = 91, & M = \dfrac{\sqrt{13} - i\sqrt{7}}{2},\\[6pt]
m = 99, & M = e^{\frac{\pi i}{3}}\dfrac{3 - i\sqrt{11}}{2}.
\end{array}}

\NFolio{3}{523}Nun genügt nach \Go{\Here-e-3-72-27}{\S\,72, (27)}, \Go{\Here-e-3-72-28}{(28)} $M$ einer Transformationsgleichung, die, wenn
\[\begin{aligned}
\chi &= M^5 + 5M^4 + 15M^3 + 25M^2 + 25M\\
&= M^3\left[\left(M + \frac{5}{M}\right)^2 + 5\left(M + \frac{5}{M}\right) + 5\right]
\end{aligned}\]
gesetzt wird, die Gestalt erhält:
\Weq{}{4}{j(\omega) = \gamma_2(\omega)^3 = \frac{(\chi^2 + 10\chi + 5)^3}{\chi}.}

Für $m = 19$ erhält man hieraus den schon oben (\Go{\Here-s-3-125}{\S\,125}) gefundenen Wert
\[\gamma_2\left(\frac{-3+\sqrt{-19}}{2}\right) = -96,\]
und für die drei übrigen Werte von $m$ erhält man
\Weq{e-3-139-5}{5}{\begin{array}{l}
j\left(\dfrac{-7+\sqrt{-51}}{2}\right) = -2^{14}\cdot 27\left(6263 + 1519\sqrt{17}\right),\\[6pt]
\gamma_2\left(\dfrac{-3+\sqrt{-91}}{2}\right) = -48\left(227 + 63\sqrt{13}\right),\\[6pt]
j\left(\dfrac{-1+\sqrt{-99}}{2}\right) = -2^{12}\left(4\,591\,804\,316 + 799\,330\,532\sqrt{33}\right).
\end{array}}

Hieraus kann man zu kubischen Gleichungen für
\[f\left(\sqrt{-51}\right)^{24}, \quad f\left(\sqrt{-91}\right)^{8}, \quad f\left(\sqrt{-99}\right)^{24}\]
gelangen, indem man von den Formeln Gebrauch macht (\Go{\Here-s-3-34}{\S\,34}, \Go{\Here-s-3-54}{\S\,54}):
\[f_2\left(\frac{-r+\sqrt{-m}}{2}\right) = \frac{\sqrt{2}\, e^{-\frac{r\pi i}{24}}}{f(\sqrt{-m})},\]
\[\Tight \gamma_2\left(\frac{-r+\sqrt{-m}}{2}\right) e^{-\frac{r\pi i}{3}} = \frac{f(\sqrt{-m})^{24} - 16^2}{f(\sqrt{-m})^{16}},\]
worin $r = 7, 3, 1$; $m = 51, 91, 99$ zu setzen ist. Setzt man also für $r = 3$:
\[f(\sqrt{-m}) = x,\]
so erhält man:
\Weq{}{6}{x^{24} + \gamma_2(\omega) x^{16} - 16^2 = 0,}
und für $r = 7, 1$:
\[f(\sqrt{-m})^3 = 2x,\]
für diese beiden Fälle:
\Weq{}{7}{x^{24} - \left[3 - 2^{-8} j(\omega)\right] x^{16} + 3x^8 - 1 = 0,}
\NFolio{3}{524}wo für $\gamma_2(\omega)$ und $j(\omega)$ die Werte \Go{\Here-e-3-139-5}{(5)} einzusetzen sind. Diese Gleichungen lassen sich noch zerlegen, und man erhält für $x$ selbst viel einfachere Gleichungen:
\Weq{}{8}{\begin{array}{ll}
f(\sqrt{-51})^3 = 2x, & x^3 - 4x^2 - x - 1 = \sqrt{17}\,x^2,\\
f(\sqrt{-91}) = x, & x^3 - 2x^2 - x - 2 = \sqrt{13}\,x,\\
f(\sqrt{-99})^3 = 2x, & x^3 - 13x^2 - 4x - 1 = \sqrt{33}\left(2x^2 + x\right).
\end{array}}

Die Darstellung der Klasseninvarianten $j(\omega)$ durch eine einzige Quadratwurzel ist immer dann möglich, wenn zwei Geschlechter und in jedem Geschlecht eine Klasse vorhanden ist. Diese Werte von $m$ finden sich in der Gaussschen Tafel der Klassenzahlen (Werke, Bd.~II, S.~450\,ff.) unter der Bezeichnung II, 3, von denen die auszuwählen sind, die $\equiv 3 \pmod{8}$ sind. Ihre Anzahl ist aller Wahrscheinlichkeit nach endlich, wie die erwähnte Tafel aufweist; es sind die Zahlen:
\[m = 35, \quad 51, \quad 75, \quad 91, \quad 99, \quad 115, \quad 123,\]
\[\Tight 147, \quad 187, \quad 235, \quad 267, \quad 403, \quad 427.\]

Wenn die Formenklassen in eine beliebige Anzahl von Geschlechtern zerfallen, aber in jedem Geschlecht nur eine Klasse enthalten ist, dann lassen sich nach dem in \Go{\Here-s-3-138}{\S\,138} bewiesenen Satze alle Klasseninvarianten durch \emph{Quadratwurzeln} ausdrücken. Von Euler und Gauss ist durch Induktion geschlossen, daß es nur eine endliche Anzahl, nämlich 65, solcher Diskriminanten gibt\footnote{Euler, Nouv. Mém. de Berlin 1776, S.~338. Gauss, Disq. art.~303. Euler ist auf diese Zahlen auf einem anderen Wege gelangt, nämlich von der Aufgabe, große Primzahlen zu ermitteln (Vgl. die Straßburger Dissertation von Peter Meyer: Beweis eines von Euler entdeckten Satzes, betreffend die Bestimmung von Primzahlen, Straßburg 1906). Diese Zahlen sind:

1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 15, 16, 18, 21, 22, 24, 25, 28, 30, 33, 37, 40, 42, 45, 48, 57, 58, 60, 70, 72, 78, 85, 88, 93, 102, 105, 112, 120, 130, 133, 165, 168, 177, 190, 210, 232, 240, 253, 273, 280, 312, 330, 345, 357, 385, 408, 462, 520, 760, 840, 1320, 1365, 1848.}. In der Abhandlung „Zur komplexen Multiplikation elliptischer Funktionen“ (Mathematische Annalen, Bd.~33) habe ich diese Zahlen alle berechnet. Sie sind auch in der Tafel der Klasseninvarianten, die diesem Buche beigefügt ist, enthalten.

\UnitStart{c-3-21}{3}{Abschnitt 21. Die Normen der Klasseninvarianten f(ω).}{Band III, Abschnitt 21}
\NextFolio{3}{525}\ChapterHead{Einundzwanzigster Abschnitt.}{Die Normen der Klasseninvarianten $f(\omega)$.}
\WSec{3}{140}{Konvergenz einer unendlichen Reihe.}{Konvergenz einer unendlichen Reihe.}
Wir betrachten eine beliebige quadratische Form
\Weq{}{1}{\psi(x,y) = Ax + 2Bxy + Cy^2\Sic{3x789}}
mit negativer Diskriminante
\Weq{}{2}{-m = B^2 - AC,}
in der vorläufig die Koeffizienten $A$, $B$, $C$ nicht notwendig als ganze Zahlen betrachtet werden sollen, nur sollen sie reell sein. Nehmen wir $x$, $y$ als rechtwinkelige Koordinaten in einer Ebene an, so entsprechen den ganzzahligen Werten von $x$, $y$ die \emph{Gitterpunkte}. Die Gleichung
\[\psi(x,y) = t\]
stellt für ein konstantes $t$ eine Ellipse dar, und die Anzahl $Z(t)$ der Werte von $\psi$, für \emph{ganzzahlige} $x$, $y$, die kleiner als $t$ sind, ist gleich der Anzahl der im Innern dieser Ellipse gelegenen Gitterpunkte. Nach Bd.~II, \Go{\Here-s-2-189}{\S\,194}, (5) nähert sich der Grenzwert des Verhältnisses $Z(t):t$ für ein unendlich großes $t$, dem Flächeninhalt der Ellipse $\psi = 1$, nämlich dem Werte $\pi:\sqrt{m}$. Also haben wir
\Weq{}{3}{\Lim \frac{Z(t)}{t} = \frac{\pi}{\sqrt{m}}.}

Lassen wir also in der unendlichen Reihe
\Weq{}{4}{S = \sum\limits^{x,\,y} \frac{1}{\psi(x,y)^s}}
die Zahlen $x$, $y$ alle ganzzahligen Werte, ausgenommen die Kombination $x=0$, $y=0$, durchlaufen, so ist nach Bd.~II, \Go{\Here-s-2-191}{\S\,196}, 4 $S$ für $s>1$ konvergent, und es ist
\Weq{e-3-140-5}{5}{\Lim\limits_{s=1} (s-1)S = \frac{\pi}{\sqrt{m}}.}

\NFolio{3}{526}Im folgenden soll durch direkte Umformung der Summe $S$
nachgewiesen werden, daß
\[S - \frac{\pi}{(s-1)\sqrt{m}}\]
für $s=1$ einen endlichen Grenzwert hat und dieser Grenzwert
soll bestimmt werden.

\WSec{3}{141}{Die Kroneckersche Grenzformel.}{Die Kroneckersche Grenzformel.}
Wir ordnen die Glieder der Reihe
\[S = \sum\limits^{x,y}\frac{1}{\psi(x,y)^s}\]
zunächst in der Weise an, daß wir die dem verschwindenden $y$
entsprechenden Glieder absondern und von den übrigen je zwei,
welche entgegengesetzten Werten von $x$ und $y$ entsprechen, zusammenfassen.

So erhalten wir:
\Weq{}{1}{S = M_s + N_s,}
wenn zur Abkürzung
\Weq{}{2}{M_s = 2\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(Ax^2+2Bxy+Cy^2)^s},}
\Weq{}{3}{\Tight N_s = 2\sum\limits_{1,\,\infty}^{x}\frac{1}{(Ax^2)^s}}
gesetzt ist. Der Wert $N$, den $N_s$ für $s=1$ erhält, läßt sich,
da die Reihe für $s=1$ unbedingt konvergent bleibt, direkt
bestimmen und ergibt:
\Weq{e-3-141-4}{4}{N = \frac{2}{A}\sum\limits_{1,\,\infty}^{x}\frac{1}{x^2} = \frac{\pi^2}{3A}.}

Um das Verhalten von $M_s$ für $s=1$ zu ermitteln, zerlegen
wir die Funktion $\psi(x,y) = Ax^2 + 2Bxy + Cy^2$ in zwei konjugiert
imaginäre lineare Faktoren:
\[Ax^2 + 2Bxy + Cy^2 = A(x+\omega_1y)(x-\omega_2y),\]
wenn
\Weq{}{5}{\omega_1 = \frac{B+i\sqrt{m}}{A}, \quad \omega_2 = \frac{-B+i\sqrt{m}}{A}}
so erklärt werden, daß $\sqrt{m}$ positiv ist.

Hierdurch wird
\Weq{e-3-141-6}{6}{M = \frac{2}{A^s}\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(x+\omega_1y)^s(x-\omega_2y)^s}.\Sic{3x790}}

\NFolio{3}{527}Nun ist nach einem bekannten Satz aus der Theorie der
$\Gamma$-Funktionen, wenn $k$ eine beliebige Größe mit positiv imaginärem
Bestandteil bedeutet:
\[\frac{1}{(-ik)^s} = \frac{(2\pi)^s}{\Gamma(s)}\int_0^\infty e^{2\pi ik\xi}\,\xi^{s-1}\,d\xi,\]
worin die Potenz $(-ik)^s$ dadurch eindeutig erklärt ist, daß, wenn
$-ik = \varrho e^{i\Theta}$ gesetzt, $\varrho$ positiv und der Winkel $\Theta$ zwischen $-\frac{\pi}{2}$
und $+\frac{\pi}{2}$ angenommen wird, $(-ik)^s = \varrho^s e^{i\Theta s}$ zu setzen ist.

Ersetzt man hierin $ik$ durch die konjugiert imaginäre
Größe $-ik'$, indem man zugleich einen neuen Integrationsbuchstaben
$\eta$ wählt, und multipliziert beide Gleichungen, so folgt:
\Weq{e-3-141-7}{7}{\frac{1}{(kk')^s} = \frac{(2\pi)^{2s}}{\Gamma(s)\Gamma(s)}\int_0^\infty\int_0^\infty e^{2\pi i(k\xi-k'\eta)}(\xi\eta)^{s-1}\,d\xi\,d\eta.}

Hierin setzen wir für $k, k'$ die beiden konjugierten Faktoren
$x+\omega_1y$, $x-\omega_2y$ von $\psi$ und führen den Integralausdruck \Go{\Here-e-3-141-7}{(7)}
in \Go{\Here-e-3-141-6}{(6)} ein.

Dadurch erhalten wir:
\Weq{e-3-141-8}{8}{M_s = \frac{(2\pi)^{2s}}{A_s\Gamma(s)\Gamma(s)}\sum\limits^{x,y}2\int_0^\infty\int_0^\infty e^{2\pi i[x(\xi-\eta)+y(\omega_1\xi+\omega_2\eta)]}(\xi\eta)^{s-1}\,d\xi\,d\eta.\Sic{3x791}}

Wir fassen nun das Produkt der beiden Integrale auf der
rechten Seite dieses Ausdruckes, das wir zur Abkürzung durch
\Weq{}{9}{W = 2\int_0^\infty\int_0^\infty e^{2\pi i[x(\xi-\eta)+y(\omega_1\xi+\omega_2\eta)]}(\xi\eta)^{s-1}\,d\xi\,d\eta}
bezeichnen, als Doppelintegral auf, das sich, wenn $\xi, \eta$ als rechtwinkelige
Koordinaten in der Ebene gedeutet werden, über den positiven
Quadranten des Koordinatensystems erstreckt.

\FigLine{\Fig{III2}}

Um das Doppelintegral umzuformen, teilen wir den Integrationsbereich
durch eine den Winkel halbierende Gerade in die beiden
Teile I, II (s. die Fig.~2), und substituieren im ersten Teil
\[\Folio{3}{528}\xi - \eta = u, \qquad \xi + \eta = v,\]
im zweiten Teil:
\[\xi - \eta = -u, \qquad \xi + \eta = v.\]

Wenn man dann, wie die Figur andeutet, zuerst bei konstantem
$u$ in bezug auf $v$ integriert, so erhält man:
\[W = \int_0^\infty e^{2\pi ixu}\,du\int_u^\infty e^{\pi iy[u(\omega_1-\omega_2)+v(\omega_1+\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv,\]
\[\Tight {}+\int_0^\infty e^{-2\pi ixu}\,du\int_u^\infty e^{\pi iy[-u(\omega_1-\omega_2)+v(\omega_1+\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv,\]
oder, wenn man zur Abkürzung
\Weq{e-3-141-10}{10}{\varphi_{\pm}(u) = \int_u^\infty e^{\pi iy[v(\omega_1+\omega_2)\pm u(\omega_1-\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv}
setzt,
\Weq{e-3-141-11}{11}{W = \int_0^\infty e^{2\pi ixu}\varphi_+(u)\,du + \int_0^\infty e^{-2\pi ixu}\varphi_-(u)\,du.}

Diese nach $u$ genommenen Integrale zerlegen wir in lauter
solche Bestandteile, deren Grenzen die Reihe der ganzen Zahlen
sind, wir setzen also, da $x$ eine ganze Zahl ist:
\Weq{e-3-141-12}{12}{\begin{aligned}
\int_0^\infty e^{\pm2\pi ixu}\varphi_{\pm}(u)\,du &= \sum\limits_{0,\,\infty}^{\nu}\int_\nu^{\nu+1}e^{\pm2\pi ixu}\varphi_{\pm}(u)\,du,\\
&= \sum\limits_{0,\,\infty}^{\nu}\int_0^1 e^{\pm2\pi ixu}\varphi_{\pm}(u+\nu)\,du,\\
&= \int_0^1 e^{\pm2\pi ixu}f(u)\,du,
\end{aligned}}
wenn wiederum
\Weq{}{13}{f(u) = \sum\limits_{0,\,\infty}^{\nu}\varphi_{\pm}(u+\nu)}
gesetzt ist.

Wenn wir nun zunächst die Summation in bezug auf $x$ ausführen, so können wir von der Grundformel aus der Theorie der
\emph{Fourierschen Reihen} Gebrauch machen:
\Weq{e-3-141-14}{14}{\begin{aligned}
\sum\limits_{-\infty,\,\infty}^{x}\int_0^1 e^{\pm2\pi ixu}f(u)\,du &= \tfrac{1}{2}[f(0)+f(1)]\\
&= \tfrac{1}{2}\varphi_{\pm}(0) + \sum\limits_{1,\,\infty}^{\nu}\varphi_{\pm}(\nu),
\end{aligned}}
\NFolio{3}{529}und erhalten also, da nach \Go{\Here-e-3-141-10}{(10)}
\Weq{e-3-141-15}{15}{\varphi_+(0) = \varphi_-(0) = \varphi(0) = \int_0^\infty e^{\pi iyv(\omega_1+\omega_2)}\left(\frac{v}{2}\right)^{2s-2}dv}
ist, aus \Go{\Here-e-3-141-11}{(11)}, \Go{\Here-e-3-141-12}{(12)} und \Go{\Here-e-3-141-14}{(14)}:
\Weq{}{16}{\sum\limits_{-\infty,\,\infty}^{x}W = \varphi(0) + \sum\limits_{1,\,\infty}^{\nu}[\varphi_+(\nu)+\varphi_-(\nu)].}

Führen wir dies in \Go{\Here-e-3-141-8}{(8)} ein, so zerfällt $M_s$ in zwei Teile:
\Weq{}{17}{M_s = P_s + Q_s,}
wenn
\Weq{}{18}{P_s = \frac{(2\pi)^{2s}}{A^s\Gamma(s)\Gamma(s)}\sum\limits_{1,\,\infty}^{y}\varphi(0),}
\Weq{e-3-141-19}{19}{\Tight Q_s = \frac{(2\pi)^{2s}}{A^s\Gamma(s)\Gamma(s)}\sum\limits_{1,\,\infty}^{y}\sum\limits_{1,\,\infty}^{\nu}[\varphi_+(\nu)+\varphi_-(\nu)]}
gesetzt wird.

Nach \Go{\Here-e-3-141-15}{(15)} ist, wenn wir für $v$ eine neue Integrationsvariable
$t$ durch die Gleichung
\[\pi iv(\omega_1+\omega_2) = -\frac{2\pi v\sqrt{m}}{A} = -t\]
einführen, und die Summation nach $y$ ausführen:
\[\sum\limits_{1,\,\infty}^{y}\varphi(0) = \frac{2A^{2s-1}}{(4\pi\sqrt{m})^{2s-1}}\int_0^\infty\frac{t^{2s-2}\,dt}{e^t-1},\]
also:
\Weq{e-3-141-20}{20}{P_s = \frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt{m})^{2s-1}\Gamma(s)^2}\,2\int_0^\infty\frac{t^{2s-2}\,dt}{e^t-1}.}

Hieraus läßt sich der Grenzwert $P$ leicht bestimmen. Es
ist nämlich das Integral
\Weq{e-3-141-21}{21}{\int_0^\infty t^{2s-2}e^{-t}\left(\frac{1}{1-e^{-t}}-\frac{1}{t}\right)dt,}
da der in der Klammer stehende Ausdruck für $t=0$ und $t=\infty$
einen endlichen Wert behält, bis $s=1$ stetig, und hat daher
den Grenzwert:
\[\int_0^\infty e^{-t}\left(\frac{1}{1-e^{-t}}-\frac{1}{t}\right)dt = -\Gamma'(1) = 0{,}5772\ldots\]

\NFolio{3}{530}Zerlegt man also das Integral \Go{\Here-e-3-141-21}{(21)} in seine beiden Bestandteile und setzt
\[\int_0^\infty t^{2s-3}e^{-t}\,dt = \Gamma(2s-2) = \frac{\Gamma(2s-1)}{2(s-1)},\]
so folgt:
\[\Lim\limits_{s=1}\left(\int_0^\infty \frac{t^{2s-2}\,dt}{e^t-1} - \frac{\Gamma(2s-1)}{2(s-1)}\right) = -\Gamma'(1),\]
und wenn man also die Entwickelung nach Potenzen von $s-1$:
\[\Gamma(2s-1) = 1 + 2\Gamma'(1)(s-1) + \cdots\]
einsetzt,
\Weq{}{22}{\Lim\limits_{s=1}\left\{2\int_0^\infty \frac{t^{2s-2}\,dt}{e^t-1} - \frac{1}{s-1}\right\} = 0.}

Man erhält ferner durch Entwickelung nach Potenzen von $s-1$:
\Weq{}{23}{\begin{aligned}
\frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt m)^{2s-1}\Gamma(s)^2}
&= \frac{\pi}{\sqrt m}\left[1+(s-1)\left(\log\frac{A}{4m}-2\Gamma'(1)\right)+\cdots\right]
\end{aligned}}
so daß nach \Go{\Here-e-3-141-20}{(20)}:
\Weq{}{24}{\begin{aligned}
P_s &= \frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt m)^{2s-1}\Gamma(s)^2}\left(2\int_0^\infty \frac{t^{2s-2}\,dt}{e_t-1} - \frac{1}{s-1}\right)\\
&\quad + \frac{\pi}{\sqrt m(s-1)} + \frac{\pi}{\sqrt m}\left(\log\frac{A}{4m}-2\Gamma'(1)\right)+\cdots,
\end{aligned}\Sic{3x792}}
worin die noch folgenden Glieder mit $s-1$ verschwinden. Daraus folgt:
\Weq{e-3-141-25}{25}{\Lim\left(P_s - \frac{\pi}{\sqrt m(s-1)}\right) = \frac{\pi}{\sqrt m}\left(\log\frac{A}{4m}-2\Gamma'(1)\right).}

Es bleibt noch der Bestandteil $Q_s$ zu untersuchen übrig, der für $s=1$ einen endlichen Grenzwert $Q$ erhält; diesen können wir ohne weiteres durch Einsetzen des Wertes $s=1$ bestimmen.

Es läßt sich nämlich in \Go{\Here-e-3-141-10}{(10)}, solange $u$ und $y$ größer als Null sind, nach Einsetzen des Wertes $s=1$ die Integration
\NFolio{3}{531}ausführen und ergibt mit Rücksicht auf den Wert $2i\sqrt m$ von $A(\omega_1+\omega_2)$:
\[\varphi_\pm(\nu) = \frac{A}{2\pi\sqrt m\,y}\,e^{2\pi i y\nu\omega},\]
worin $\omega=\omega_1$ oder $=\omega_2$ zu setzen ist, je nachdem das obere oder untere Zeichen in $\varphi_\pm(\nu)$ genommen wird. Durch Ausführung der Summation nach $y$ folgt hieraus:
\[\sum\limits_{1,\,\infty}^{\nu}\sum\limits_{1,\,\infty}^{y}\varphi_\pm(\nu) = -\frac{A}{2\pi\sqrt m}\sum\limits_{1,\,\infty}^{\nu}\log\left(1-e^{2\pi i\nu\omega}\right),\]
und die Summe nach $\nu$ läßt sich auf die Funktion $\eta(\omega)$ zurückführen, da nach \Go{\Here-e-3-24-8}{\S\,24, (8)}:
\[\eta(\omega) = e^{\frac{\pi i \omega}{12}}\prod\limits_{1,\,\infty}^{\nu}\left(1-e^{2\pi i\nu\omega}\right)\]
ist. Danach wird, immer für $s=1$,
\[\sum\limits_{1,\,\infty}^{\nu}\sum\limits_{1,\,\infty}^{y}\varphi_\pm(\nu) = -\frac{A}{2\pi\sqrt m}\left(\log\eta(\omega) - \frac{\pi i \omega}{12}\right).\]

Führen wir dies Resultat in \Go{\Here-e-3-141-19}{(19)} ein, nachdem wir dort $s=1$ gesetzt haben, so ergibt sich der Grenzwert von $Q_s$:
\Weq{e-3-141-26}{26}{Q = -\frac{2\pi}{\sqrt m}\log\eta(\omega_1)\eta(\omega_2) - \frac{\pi^2}{3A}.}

Hiernach erhalten wir aus \Go{\Here-e-3-141-4}{(4)}, \Go{\Here-e-3-141-25}{(25)}, \Go{\Here-e-3-141-26}{(26)} die folgende Grenzformel, deren Ableitung das Ziel dieser Betrachtung war:
\Weq{e-3-141-27}{27}{\begin{aligned}
\Lim\limits_{s=1}\sum\limits^{x,y}\frac{1}{(Ax^2+2Bxy+Cy^2)^s} - \frac{\pi}{(s-1)\sqrt m}\\
= -\frac{2\pi\Gamma'(1)}{\sqrt m} + \frac{\pi}{\sqrt m}\log\frac{A}{4m} - \frac{2\pi}{\sqrt m}\log\eta(\omega_1)\eta(\omega_2).
\end{aligned}}

Aus \Go{\Here-e-3-141-27}{(27)} ergibt sich in Übereinstimmung mit \Go{\Here-e-3-140-5}{\S\,140, (5)}:
\[\Lim (s-1)\sum\limits^{x,y}\frac{1}{\psi^s} = \frac{\pi}{\sqrt m},\]
also nur abhängig von $m$, nicht von der besonderen Form $\psi$. Verstehen wir also jetzt unter $A, 2B, C$ ganze Zahlen und lassen $\psi$ ein vollständiges Repräsentantensystem der zur Diskriminante $-4m$ gehörigen Formenklassen durchlaufen, so folgt
\Weq{e-3-141-28}{28}{\Lim\limits_{s=1}(s-1)\sum\limits^{\psi}\sum\limits^{x,y}\frac{1}{\psi^s} = \frac{\pi h}{\sqrt m},}
wenn $h$ die zur Diskriminante $-4m$ gehörige Klassenzahl ist.

\NFolio{3}{532}Aus \Go{\Here-e-3-141-27}{(27)} leitet man eine einfachere Formel her für die Funktion
\[f(\omega) = e^{-\frac{\pi i}{24}}\,\frac{\eta\!\left(\frac{\omega+1}{2}\right)}{\eta(\omega)} = e^{\frac{\pi i}{24}}\,\frac{\eta\!\left(\frac{\omega-1}{2}\right)}{\eta(\omega)}.\]

Ersetzt man nämlich
\[\begin{aligned}
A &\ \text{durch}\ 2A,\\
B &\ \text{\dito}\ \ A+B,\\
C &\ \text{\dito}\ \ \tfrac12(A+2B+C),
\end{aligned}\]
so bleibt $m=AC-B^2$ ungeändert und $\omega_1,\omega_2$ gehen über in
\[\omega_1' = \frac{\omega_1+1}{2},\quad \omega_2' = \frac{\omega_2-1}{2}.\]

Setzt man also
\Weq{e-3-141-29}{29}{\begin{aligned}
\psi &= (A,\,2B,\,C),\\
\psi' &= [2A,\,2(A+B),\,\tfrac12(A+2B+C)],
\end{aligned}}
so ergibt sich aus \Go{\Here-e-3-141-27}{(27)}
\Weq{e-3-141-30}{30}{\Lim\limits_{s=1}\left(\sum\limits^{x,y}\frac{1}{\psi^s} - \sum\limits^{x,y}\frac{1}{\psi'^s}\right) = \frac{2\pi}{\sqrt m}\log\frac{f(\omega_1)f(\omega_2)}{\sqrt 2}.}

Wir nehmen jetzt nicht nur $A, 2B, C$, sondern auch $A, B, C$ als ganze Zahlen ohne gemeinschaftlichen Teiler und $A$ ungerade an. Dann ist $\psi$ eine primitive Form der Diskriminante $-4m$, und wir betrachten zunächst die beiden Fälle
\[m\equiv 1,\quad m\equiv 2 \pmod{4}.\]

Nehmen wir, was keine weitere Beschränkung ist, $B\equiv m+1 \pmod{2}$ an, d.\,h. $B$ gerade oder ungerade, je nachdem $m$ ungerade oder gerade ist, so ergibt sich aus
\[m = AC-B^2\text{:}\]
\[\Tight \begin{aligned}
A-C&\equiv 0 \pmod{4} \quad m\ \text{ungerade},\\
A+C&\equiv 0\ \text{\dito} \qquad\ \ m\ \text{gerade},
\end{aligned}\]
und die Form $\psi'$ ist primitiv von der Diskriminante $-4m$. Es ist nach der Komposition der quadratischen Formen:
\[\psi' = \psi_0\psi,\]
wenn
\[\begin{aligned}
\psi_0 &= \left(2,\,2,\,\tfrac{m+1}{2}\right) & (m\ \text{ungerade}),\\
&= \left(2,\,0,\,\tfrac{m}{2}\right) & (m\ \text{gerade}),
\end{aligned}\]
\NFolio{3}{533}und folglich durchläuft $\psi'$ gleichzeitig mit $\psi$ ein Repräsentantensystem der Diskriminante $-4m$. Es durchläuft aber $\omega_1$ dieselbe Wertreihe wie $\omega_2$, wenn auch in anderer Reihenfolge, und demnach ergibt sich durch Summation der Formel \Go{\Here-e-3-141-30}{(30)}:
\Weq{e-3-141-31}{31}{\prod\,\frac{f(\omega)}{\sqrt[4]2} = 1,}
wenn sich das Produkt $\prod$ auf die Wurzeln mit positiv imaginärem Teil eines vollen Formensystems mit der Diskriminante $-4m$ bezieht.

\emph{Wir werden in der Folge der Kürze wegen diese Wertreihe der $\omega$ ein vollständiges Wurzelsystem der Diskriminante $-4m$ nennen.}

\WSec{3}{142}{Die Normen der Klasseninvarianten $f(\omega)$.}{Die Normen der Klasseninvarianten f(ω).}
Wir lassen $\omega$ ein vollständiges Wurzelsystem der Diskriminante $-4m$ durchlaufen, und setzen voraus, daß in der Form $(A, 2B, C)$, deren Wurzel $\omega$ ist, $A, C$ ungerade, $A$ relativ prim zu $m$ sei, worin keine weitere Beschränkung liegt; dann sind nach \Go{\Here-s-3-126}{\S\,126} die 24sten Potenzen von $f(\omega)$ Klasseninvarianten und ihre Norm ist eine Potenz von 2.

In einer zweiseitigen Klasse gibt es stets einen Repräsentanten von einer der beiden Formen:
\[(A,\,0,\,C),\quad (A,\,2B,\,A),\]
worin $A$ ungerade vorausgesetzt werden kann. Im ersten Falle ist $\omega$ rein imaginär und folglich [\Go{\Here-e-3-24-11}{\S\,24, (11)}]:
\[f(\omega),\quad f_1(\omega),\quad f_2(\omega)\]
reell und positiv; im zweiten Falle sind $\omega$ und $1:\omega$ konjugiert imaginär, folglich:
\[f(\omega) = f\!\left(-\frac{1}{\omega}\right)\]
reell und
\[f_1(\omega) = f_2\!\left(-\frac{1}{\omega}\right),\quad f_2(\omega) = f_1\!\left(-\frac{1}{\omega}\right)\]
konjugiert imaginär, und nach der Formel $f(\omega)f_1(\omega)f_2(\omega)=\sqrt 2$ ist auch hier $f(\omega)$ positiv.

Wir können also den Repräsentanten $(A, 2B, C)$ immer so gewählt annehmen, daß $A$ und $C$ ungerade sind und daß $f(\omega)$ für eine zweiseitige Klasse reell und positiv wird; repräsentieren
\NFolio{3}{534}wir ferner zwei entgegengesetzte Klassen durch $(A, \pm 2B, C)$, so sind
die entsprechenden Werte von $f(\omega)$ konjugiert imaginär, ihr Produkt
daher positiv, und es folgt also nach diesen Bestimmungen, daß das
Produkt
\[\prod f(\omega)\]
einen positiven reellen Wert hat, der eine Potenz von 2 ist. Wir setzen,
indem wir mit $h$ die Klassenzahl bezeichnen, diese Potenz $= 2^{h\tau}$,
so daß
\Weq{e-3-142-1}{1}{\prod\,\frac{f(\omega)}{2^\tau} = 1.}

Es wird unsere Aufgabe sein, diesen Exponenten $\tau$ zu bestimmen. Wir
schicken aber noch folgende Bemerkung voraus, die dieser Aufgabe ein
erhöhtes Interesse verleiht.

Infolge der Gleichung [\Go{\Here-e-3-54-8}{\S\,54, (8)}]:
\Weq{e-3-142-2}{2}{f(\omega)^{24} - \gamma_2(\omega) f(\omega)^8 - 16 = 0}
ist, wenn $\omega$ die Wurzel einer zur Klasse $k$ gehörigen Form der
Diskriminante $-4m$ ist, $f(\omega)$ eine \emph{ganze algebraische Zahl}, und da
$f(\omega)^8$ in \Go{\Here-e-3-142-2}{(2)} auch durch $-f_1(\omega)^8$, $-f_2(\omega)^8$ ersetzt
werden kann, so sind auch $f_1(\omega)$, $f_2(\omega)$ ganze algebraische
Zahlen. Mithin ist es auch
\[\frac{\sqrt{2}}{f(\omega)} = f_1(\omega) f_2(\omega).\]

Ist $p$ eine ungerade Primzahl, von der $-m$ quadratischer Rest ist, und
$p$ durch die Formen der Klasse $l$ (der Diskriminante $-4m$) darstellbar,
so ist bei passender Bestimmung von $c$ nach \Go{\Here-s-3-118}{\S\,118}:
\[\frac{c+\omega}{p}\]
die Wurzel einer zur komponierten Klasse $lk$ gehörigen Form, und es kann
(wenn nicht gerade $p=3$ ist), $c$ durch 48 teilbar angenommen werden.
Setzen wir also:
\[u = f(\omega), \quad v = f\left(\frac{c+\omega}{p}\right),\]
so ist sowohl $uv$ als $2:uv$ eine \emph{ganze algebraische Zahl}.

Wenn wir daher nach \Go{\Here-s-3-74}{\S\,74}
\[\begin{aligned}
B &= (uv)^s + \left(\frac{2}{p}\right)\frac{2^s}{(uv)^s},\\
A &= \left(\frac{u}{v}\right)^r + \left(\frac{v}{u}\right)^r
\end{aligned}\]
\NFolio{3}{535}setzen (wo jetzt $A$, $B$ natürlich nicht zu verwechseln sind mit den
Koeffizienten der quadratischen Form), so ist $B$ eine ganze algebraische
Zahl, und nach \Go{\Here-e-3-74-14}{\S\,74, (14)} ist $A$ die Wurzel einer algebraischen
Gleichung, deren Koeffizienten ganze algebraische Zahlen sind. Es ist
also $A$ ebenfalls eine ganze algebraische Zahl.

Da aber die beiden Quotienten $u^r:v^r$ und $v^r:u^r$ die Wurzeln der
quadratischen Gleichung
\[x^2 - Ax + 1 = 0\]
sind, so folgt, daß
\[\frac{u}{v} \quad \text{und} \quad \frac{v}{u}\]
ganze Zahlen, und da sie zueinander reziprok sind, \emph{Einheiten sind.}

Es sind also $u$ und $v$ \emph{assoziierte Zahlen}.

Da man nun nach \Go{\Here-s-3-118}{\S\,118} durch wiederholte Kompositionen mit Klassen $l$
(durch die Primzahlen darstellbar sind) von jeder Klasse $k$ zu jeder
anderen Klasse $k'$ derselben Diskriminante gelangen kann, und da zwei
mit einer dritten assoziierten Zahl untereinander assoziiert sind, so
haben wir den Satz:

\emph{Setzt man für $\omega$ die $h$ Wurzeln der
Formen eines Systems von Repräsentanten der Diskriminante $-4m$, so sind
die $h$ Zahlen $f(\omega)$ untereinander assoziiert}; und daraus nach \Go{\Here-e-3-142-1}{(1)}
unmittelbar den merkwürdigen Satz, der sich leicht an allen Beispielen
bestätigen läßt:

\emph{$f(\omega):2^\tau$ ist eine ganze Zahl, und
zwar eine Einheit.}

1. Die Bestimmung der Exponenten $\tau$ ist durch elementare
Hilfsmittel möglich, wenn $m \equiv 1$ oder $\equiv 2 \pmod{4}$
oder $m \equiv 3 \pmod{8}$.

Machen wir in der Gleichung mit ungeraden äußeren Koeffizienten
\Weq{e-3-142-3}{3}{A\omega^2 + 2B\omega + C = 0}
mit der Diskriminante $4(B^2 - AC) = -4m$ die Substitution
\Weq{e-3-142-4}{4}{\omega = \frac{\omega'-1}{\omega'+1}, \quad \omega' = -\frac{\omega+1}{\omega-1},}
so erhalten wir die Gleichung
\Weq{e-3-142-5}{5}{\frac{A+2B+C}{2}\,\omega'^2 - (A-C)\,\omega' + \frac{A-2B+C}{2} = 0,}
\NFolio{3}{536}die gleichfalls die Diskriminante $-4m$ hat, und worin, wenn $m \equiv 1$
oder $\equiv 2 \pmod{4}$ ist, die beiden äußeren Koeffizienten
ungerade sind; denn es ist:
\[\begin{aligned}
&\text{für } m \equiv 1 \pmod{4}, \quad B \equiv 0 \pmod{2}, \quad A+C \equiv 2 \pmod{4},\\
&\text{für } m \equiv 2 \pmod{4}, \quad B \equiv 1 \pmod{2}, \quad A+C \equiv 0 \pmod{4}.
\end{aligned}\]

Daraus folgt, daß
\[f(\omega) \quad\text{und}\quad f\left(\dfrac{\omega-1}{\omega+1}\right),\]
von 24sten Einheitswurzeln abgesehen, dieselbe Wertreihe durchläuft.
Denn ersetzt man $\omega'$ durch eine äquivalente Zahl, so muß, wenn die
äußeren Koeffizienten ungerade bleiben sollen, die Substitution zur
ersten oder zweiten Klasse (\Go{\Here-s-3-36}{\S\,36}) gehören, und daraus folgt aus \Go{\Here-e-3-142-4}{(4)}, daß
auch $\omega$ in eine äquivalente Zahl übergeht. Wenn aber zwei Formen
\Go{\Here-e-3-142-5}{(5)} äquivalent sind, so sind auch die entsprechenden Formen \Go{\Here-e-3-142-3}{(3)} äquivalent
und umgekehrt.

Demnach ist
\[\prod\, f(\omega)\, f\!\left(\frac{\omega-1}{\omega+1}\right) = 2^{2h\tau},\]
andererseits ist aber [\Go{\Here-e-3-34-18}{\S\,34, (18)}]:
\[f(\omega)\, f\!\left(\frac{\omega-1}{\omega+1}\right) = \sqrt{2},\]
woraus sich ergibt:
\Weq{}{6}{\tau = \frac{1}{4}, \quad m \equiv 1,\, 2 \pmod{4},}
in Übereinstimmung mit dem Resultat \Go{\Here-s-3-141}{des vorigen Paragraphen} [\Go{\Here-e-3-141-31}{\S\,141, (31)}].

2. Ist sodann $m \equiv 3 \pmod{8}$, so entsprechen einer Wurzel
$\omega'$ einer Form der Diskriminante $-m$ je drei Wurzeln von Formen der
Diskriminante $-4m$:
\[2\omega', \quad \frac{\omega'}{2}, \quad \frac{\omega'+1}{2},\]
und es sind die 24sten Potenzen der Größen:
\[\begin{aligned}
f_1(2\omega') &= \frac{\sqrt{2}}{f_2(\omega')},\\
f_2\!\left(\frac{\omega'}{2}\right) &= \frac{\sqrt{2}}{f_1(\omega')},\\
f_2\!\left(\frac{\omega'+1}{2}\right) &= \frac{\sqrt{2}}{f(\omega')},
\end{aligned}\]
\NFolio{3}{537}deren Produkt $= 2$ ist, Klasseninvariante der Diskriminante $-4D$\Sic{3x793}.
Hiernach ist:
\[\prod f(\omega) = 2^{\frac{1}{3}h},\]
also
\Weq{}{7}{\tau = \frac{1}{3}, \quad m \equiv 3 \pmod{8}.}

3. Für den Fall $m \equiv 7 \pmod{8}$ können wir den
Wert von $\tau$ auf diesem einfachen Wege nicht bestimmen. Es ist dazu
die \Go{\Here-s-3-141}{im vorigen Paragraphen} abgeleitete Grenzformel erforderlich. Zunächst
behandeln wir die beiden Fälle $m \equiv 3 \pmod{4}$
gleichmäßig und setzen:
\[\varphi = ax^2 + bxy + cy^2 = (a,b,c),\]
\Weq{}{8}{\Tight b^2 - 4ac = -m,}
\Weq{}{9}{\Tight S' = \sum\limits^{x,y}\frac{1}{\varphi(x,y)^s},}
worin $x, y$ alle ganzzahligen Werte, mit Ausnahme der Kombination
$0, 0$, durchlaufen.

Die Summe $S$ zerlegen\Sic{3x794} wir in vier Partialsummen
\[S_{00}', \quad S_{01}', \quad S_{10}', \quad S_{11}',\]
so daß $x, y$ in $S_{00}'$ nur geradzahlige, in $S_{11}'$ nur
ungeradzahlige Werte durchläuft. In $S_{10}'$ durchläuft $x$ die
ungeraden, $y$ die geraden Zahlen und umgekehrt in $S_{01}'$. Dann ist
\Weq{e-3-142-10}{10}{S' + 2S_{00}' = (S_{01}'+S_{00}') + (S_{10}'+S_{00}') + (S_{11}'+S_{00}').}

Ersetzen wir
\[\begin{array}{l@{\quad}l@{\quad}l@{\quad}c@{\quad}l}
\text{in} & S_{00}' & x,y & \text{durch} & 2x,\ 2y,\\
\text{\dito} & S_{01}'+S_{00}' & x,y & \text{\dito} & 2x,\ y,\\
\text{\dito} & S_{10}'+S_{00}' & x,y & \text{\dito} & x,\ 2y,\\
\text{\dito} & S_{00}'+S_{11}' & x,y & \text{\dito} & x-y,\ x+y,
\end{array}\]
so sind die neuen $x, y$ keiner weiteren Beschränkung mehr unterworfen,
als der, daß nicht beide zugleich verschwinden. Setzen wir daher:
\Weq{}{11}{\begin{aligned}
\varphi &= (a,b,c),\\
\varphi_1 &= (4a, 2b, c),\\
\varphi_2 &= (a, 2b, 4c),\\
\varphi_3 &= (a+b+c,\ 2(c-a),\ a-b+c),
\end{aligned}}
so ist
\Weq{}{12}{\begin{aligned}
4^s S_{00}' &= S',\\
S_{01}' + S_{00}' &= \sum\limits^{x,y} \varphi_1^{-s},\\
S_{10}' + S_{00}' &= \sum\limits^{x,y} \varphi_2^{-s},\\
S_{00}' + S_{11}' &= \sum\limits^{x,y} \varphi_3^{-s}.
\end{aligned}}

\NFolio{3}{538}Wir setzen $a$ als ungerade voraus und lassen $\varphi$ ein volles
Repräsentantensystem der Diskriminante $-m$ durchlaufen. Ist
dann $m \equiv 3 \pmod{8}$, so ist $c$ ungerade, und $\varphi_1$, $\varphi_2$, $\varphi_3$
durchlaufen zusammen ein Repräsentantensystem der Diskriminante $-4m$. Denn unter den $3h$ Wurzeln dieser Formen
\[\frac{\omega}{2}, \quad 2\,\omega, \quad 1 - \frac{2}{\omega+1}\]
kommen nach \Go{\Here-s-3-123}{\S\,123} keine äquivalenten vor.

Ist dagegen $m \equiv 7 \pmod{8}$, so ist $c$ gerade, $\frac{1}{2}\varphi_1$, $\frac{1}{2}\varphi_3$ durchlaufen je ein Repräsentantensystem der Diskriminante $-m$, $\varphi_2$
durchläuft ein Repräsentantensystem der Diskriminante $-4m$.

Durchläuft also $\psi$ ein Repräsentantensystem der Diskriminante $-4m$, und setzen wir
\Weq{}{13}{S = \sum\limits^{x,y}\, \frac{1}{\psi^s},}
so ergibt sich aus \Go{\Here-e-3-142-10}{(10)}:
\Weq{e-3-142-14}{14}{\begin{aligned}
\Bigl(1 + \frac{2}{4^s}\Bigr) \sum\limits^{\varphi} S' &= \sum\limits^{\psi} S, & m &\equiv 3 \\
\Bigl(1 + \frac{2}{4^s} - \frac{2}{2^s}\Bigr) \sum\limits^{\varphi} S' &= \sum\limits^{\psi} S, & m &\equiv 7
\end{aligned} \pmod{8}.}

Setzen wir in den Formeln \Go{\Here-e-3-141-29}{(29)}, \Go{\Here-e-3-141-30}{(30) des vorigen Paragraphen}
\[\psi' = 2\,\varphi, \quad \psi = (A, 2B, C),\]
also:
\[\begin{aligned}
A &= a, \\
B &= b - a, \\
C &= 4c - 2b + a,
\end{aligned}\]
so ergibt sich:
\[S - \frac{1}{2^s} S' = \frac{2\pi}{\sqrt{m}} \log \frac{f(\omega_1)f(\omega_2)}{\sqrt{2}},\]
und wenn $\psi$ ein Repräsentantensystem der Diskriminante $-4m$
durchläuft, so durchläuft $\varphi$ dreimal oder nur einmal ein Repräsentantensystem der Diskriminante $-m$, je nachdem $m \equiv 3$
oder $\equiv 7 \pmod{8}$ ist. Wir erhalten also, wenn $\varepsilon$ in diesen
beiden Fällen 3 oder 1 ist:
\Weq{}{15}{\Lim\limits_{s=1} \Bigl(\sum\limits^{\psi} S - \frac{\varepsilon}{2^s} \sum\limits^{\varphi} S'\Bigr) = \frac{4\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}},}
worin $\omega$ die Wurzeln der Formen $\psi$ durchläuft. Und daraus
ergibt sich nach \Go{\Here-e-3-142-14}{(14)}:
\Weq{}{16}{\Folio{3}{539}\begin{aligned}
\Lim\limits_{s=1} (4^s + 2 - 3\cdot 2^s) \sum\limits^{\psi} S &= \frac{24\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}}, & m &\equiv 3 \pmod{8}, \\
\Lim\limits_{s=1} (4^s + 2 - 3\cdot 2^s) \sum\limits^{\psi} S &= \frac{8\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}}, & m &\equiv 7 \pmod{8}.
\end{aligned}}

Es ist aber [\Go{\Here-e-3-141-28}{\S\,141, (28)}]:
\[\Lim (s-1) \sum\limits^{\psi} S = \frac{\pi h}{\sqrt{m}}, \quad \Lim \frac{4^s + 2 - 3\cdot 2^s}{s-1} = 2 \log 2,\]
also:
\Weq{}{17}{\begin{aligned}
\log \prod \frac{f(\omega)}{\sqrt[3]{2}} &= 0, & m &\equiv 3 \pmod{8}, \\
\log \prod \frac{f(\omega)}{\sqrt{2}} &= 0, & m &\equiv 7 \pmod{8}.
\end{aligned}}

Die erste dieser Formeln gibt das bereits auf andere Weise
abgeleitete Resultat; die zweite gibt das neue:
\Weq{}{18}{\tau = \tfrac{1}{2}, \quad m \equiv 7 \pmod{8}.}

4. Es bleibt noch die Bestimmung von $\tau$ in dem Falle übrig,
wo $m$ durch eine höhere Potenz von 2 teilbar ist. Um auch noch
diese Bestimmung auszuführen, sei
\Weq{}{19}{m = 4m',}
\Weq{}{20}{\Tight \omega' = \frac{-B + i\sqrt{m}}{A}, \quad m' = AC - B^2,\Sic{3x795}}
also $\omega'$ die Wurzel der quadratischen Form $(A, 2B, C)$ der
Diskriminante $-m$, worin $A$ und $C$ als \emph{ungerade} vorausgesetzt
werden können. Es sind dann
\Weq{}{21}{\omega_1 = 2\,\omega', \quad \omega_2 = \frac{\omega'}{2}}
Wurzeln der Formen
\Weq{}{22}{(A, 4B, 4C), \quad (4A, 4B, C),}
und es sind nach \Go{\Here-e-3-126-13}{\S\,126, (13)} die 24sten Potenzen von
\[f_1(\omega_1) = \frac{\sqrt{2}}{f_2(\omega')}, \quad f_2(\omega_2) = \frac{\sqrt{2}}{f_1(\omega')}\]
Klasseninvarianten der Diskriminante $-4m$.

Durchläuft $\omega'$ ein vollständiges Wurzelsystem der Diskriminante $-m$, so durchlaufen $\omega_1$ und $\omega_2$ zusammen ein vollständiges
Wurzelsystem der Diskriminante $-4m$ (\Go{\Here-s-3-123}{\S\,123}), und wir erhalten,
\NFolio{3}{540}wenn $\omega$ ein vollständiges Wurzelsystem von Formen mit ungeraden
äußeren Koeffizienten durchläuft, mit Benutzung der Formel:
\[f_1(\omega')f_2(\omega')f(\omega') = \sqrt{2},\]
wenn $h'$ die zur Diskriminante $-m'$\Sic{3x796} gehörige Klassenzahl ist:
\Weq{e-3-142-23}{23}{\prod f(\omega) = \prod f_1(\omega_1)f_2(\omega_2) = \frac{2^h}{\prod f_1(\omega')f_2(\omega')} = \sqrt{2}^{\,h'} \prod f(\omega'),\Sic{3x797}}
worin $h$, $h'$ die Klassenzahlen für die Diskriminanten $-4m$, $-m$
bedeuten. Es ist dann (\Go{\Here-s-3-123}{\S\,123}):
\[h = 2h'.\]

Sind also wie oben $\tau$, $\tau'$ so bestimmt, daß
\[\frac{f(\omega)}{2^\tau}, \quad \frac{f(\omega')}{2^{\tau'}}\]
Einheiten werden, so ist
\[\prod f(\omega) = 2^{h\tau}, \quad \prod f(\omega') = 2^{h'\tau'},\]
und daraus nach \Go{\Here-e-3-142-23}{(23)}:
\Weq{}{24}{\tau = \frac{\tau'}{2} + \frac{1}{4},}
eine Formel, die auch noch für $m' = 1$ gilt, wo $h' = h$ und
die beiden Werte $2\,\omega'$ und $\omega' : 2$ äquivalent sind.

Durch wiederholte Anwendung dieser Formel ergibt sich, wenn
\[m = 4^\lambda m'\]
ist, für ein beliebiges positives $\lambda$:
\[\tau = \frac{\tau'}{2^\lambda} + \frac{1}{2} - \frac{1}{2^{\lambda+1}}.\]

Fassen wir das hiermit Bewiesene zusammen, so können wir
sagen, daß folgende Größen \emph{algebraische Einheiten} sind:
\[\begin{aligned}
\frac{f(\omega)}{\sqrt[4]{2}}, & \quad m \equiv 1, 2 \pmod{4}, \\
\frac{f(\omega)}{\sqrt[3]{2}}, & \quad m \equiv 3 \pmod{8}, \\
\frac{f(\omega)}{\sqrt{2}}, & \quad m \equiv 7 \pmod{8},
\end{aligned}\]
\[\Folio{3}{541}\begin{aligned}
\frac{f(\omega)}{2^{\frac{1}{2} - \frac{1}{2^{\lambda+2}}}}, & \quad m = 4^\lambda m', \quad m' \equiv 1, 2 \pmod{4}, \\
\frac{f(\omega)}{2^{\frac{1}{2} - \frac{1}{3\cdot 2^{\lambda+1}}}}, & \quad m = 4^\lambda m', \quad m' \equiv 4 \pmod{8}, \\
\frac{f(\omega)}{\sqrt{2}}, & \quad m = 4^\lambda m', \quad m' \equiv 7 \pmod{8}.
\end{aligned}
\Sic{3x798}\]

\WSec{3}{143}{Partialnormen von $f(\omega)$.}{Partialnormen von f(ω).}
Wir machen von der Grenzformel \Go{\Here-e-3-141-30}{(30) des \S\,141} noch eine
Anwendung auf die Bestimmung des Produktes
\Weq{e-3-143-1}{1}{\prod f(\omega),}
in dem sich das Produktzeichen $\prod$ nicht über ein vollständiges
Wurzelsystem, sondern nur über die Wurzeln $\omega$ der Formenklassen
eines Geschlechts erstreckt. Wir beschränken uns dabei aber
auf den Fall, daß
\Weq{}{2}{\Delta = -4m}
eine \emph{Stammdiskriminante} ist, daß also $m$ keinen quadratischen
Teiler habe und entweder $\equiv 1$ oder $\equiv 2 \pmod{4}$ ist oder, was
dasselbe ist,
\Weq{}{3}{\Delta \equiv -4 \ \text{oder} \ \equiv 8 \pmod{16}.}

Es sei $\delta$ ein von $\Delta$ und 1 verschiedener \emph{Stammteiler} von
$\Delta$ und $\chi(\delta, k)$ der diesem Stammteiler entsprechende Charakter
der Klasse $k$.

Ist $\delta'$ der zu $\delta$ komplementäre Stammteiler zu $\delta$, so ist\Sic{3x799} in
diesem Falle
\[\begin{aligned}
\delta\,\delta' &= \Delta, \\
\chi(\delta, k) &= \chi(\delta', k),
\end{aligned}\]
und wir bekommen also alle Geschlechter, wenn wir für $\delta$ die
\emph{ungeraden Stammteiler} setzen, was wir hier tun wollen. Es sei
nun wie in \Go{\Here-e-3-141-29}{\S\,141, (29)}, \Go{\Here-e-3-141-30}{(30)}:
\Weq{}{4}{\begin{aligned}
\psi_0 &= \Bigl(2, 2, \frac{m+1}{2}\Bigr), \ \Bigl(2, 0, \frac{m}{2}\Bigr), \\
\psi &= (A, 2B, C), \\
\psi' &= \psi_0\,\psi.
\end{aligned}}

\NFolio{3}{542}Sind dann $k$, $k_0$, $k'$ die Klassen, zu denen $\psi$, $\psi_0$, $\psi'$ gehören, so ist
\[\chi(\delta, k') = \chi(\delta, k_0)\,\chi(\delta, k),\]
also
\Weq{e-3-143-5}{5}{\begin{aligned}
\chi(\delta, k) &= (\delta, A), \\
\chi(\delta, k') &= (\delta, 2)(\delta, A).
\end{aligned}}

Ist $\omega_1$ eine Wurzel der Klasse $k$, so ist $\omega_2$ Wurzel der entgegengesetzten Klasse $k^{-1}$, in diesen beiden Klassen sind aber die Charaktere $\chi(\delta, k)$ und $\chi(\delta, k^{-1})$ dieselben. Multiplizieren wir daher die Formel \Go{\Here-e-3-141-30}{\S\,141, (30)} mit $\chi(\delta, k)$ und bilden die Summe über alle Klassen $k$, so folgt:
\Weq{}{6}{\sum\limits^{k}\,\chi(\delta,k)\Bigl(\sum\limits^{x,y}\frac{1}{\psi^s} - \sum\limits^{x,y}\frac{1}{\psi'^s}\Bigr) = \frac{4\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}},}
und wegen \Go{\Here-e-3-143-5}{(5)} kann man für die linke Seite schreiben:
\[[1-(\delta,2)]\sum\limits^{k}\frac{\chi(\delta,k)}{1}\sum\limits^{x,y}\frac{1}{\psi^s}.\]

Demnach haben wir:
\Weq{e-3-143-7}{7}{\begin{aligned}
(\delta,2) = +1\colon &\quad \frac{2\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} = 0, \\
(\delta,2) = -1\colon &\quad \frac{2\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} = \sum\limits^{k}\,\chi(\delta,k)\sum\limits^{x,y}\frac{1}{\psi^s},
\end{aligned}}
wobei rechts der Grenzwert für $s=1$ zu nehmen ist.

In \Go{\Here-s-3-113}{\S\,113} haben wir die Formel bewiesen:
\Weq{e-3-143-8}{8}{\sum\limits^{k}\,\chi(\delta,k)\sum\limits^{x,y}\frac{1}{\psi^s} = \sum\frac{(\delta,n)}{n^s}\sum\frac{(\delta',n)}{n^s}.}

Wenn wir mit $K(\delta)$ die Klassenzahl für die Diskriminante $\delta$ bezeichnen, so ist, wie in \Go{\Here-e-3-112-8}{\S\,112, (8)} bewiesen ist:
\Weq{}{9}{\begin{aligned}
\sum\limits^{n} \frac{(\delta,n)}{n} &= \frac{\pi}{\sqrt{-\delta}}\,K(\delta) \qquad \delta<0, \\
\sum\limits^{n} \frac{(\delta,n)}{n} &= \frac{\log\varepsilon}{\sqrt{\delta}}\,K(\delta) \qquad \delta>0,
\end{aligned}}
worin die Quadratwurzeln positiv zu nehmen sind, und
\[\varepsilon = \frac{T+U\sqrt{\delta}}{2}\]
die fundamentale positive Einheit des quadratischen Körpers mit der Grundzahl $\delta$ ist. Für die beiden Ausnahmefälle $\delta=-3$, $\delta=-4$ gelten diese Formeln, wenn man unter $K$ nicht die
\NFolio{3}{543}Klassenzahl selbst, sondern den dritten Teil oder die Hälfte davon versteht.

Nun ist $\delta'$ immer gerade und von entgegengesetztem Vorzeichen wie $\delta$, und $4m=-\delta\delta'$; danach ergeben sich aus \Go{\Here-e-3-143-7}{(7)} die Formeln:
\Weq{e-3-143-10}{10}{\begin{aligned}
2\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} &= 0, & \delta&\equiv 1 \pmod{8}, \\
&= K(\delta)K(\delta')\log\varepsilon, & \delta&\equiv 5 \pmod{8},
\end{aligned}}
worin
\Weq{e-3-143-11}{11}{\begin{aligned}
\varepsilon &= \frac{T+U\sqrt{\delta}}{2}, & \delta&>0\equiv 1 \pmod{8}, \\
&= \frac{T+U\sqrt{\delta'}}{2}, & \delta&<0\equiv 5 \pmod{8}
\end{aligned}\Sic{3x800}}
zu setzen ist. Die erste der Formeln \Go{\Here-e-3-143-10}{(10)} gilt auch noch für $\delta=1$.

Da nun für alle Klassen eines Geschlechts und für jedes $\delta$ der Charakter $\chi(\delta,k)$ denselben Wert hat, so sind durch \Go{\Here-e-3-143-10}{(10)} und \Go{\Here-e-3-143-11}{(11)} die Produkte \Go{\Here-e-3-143-1}{(1)} bestimmt. Denn es ist nach \Go{\Here-s-3-113}{\S\,113}
\[\sum\limits^{\delta}\,\chi(\delta,k) = 0,\]
außer wenn $k$ die Hauptklasse\Sic{3x801} ist, und für diese ist die Summe gleich der Anzahl $g$ der Geschlechter. Man erhält z.\,B. für die Wurzeln $\omega$ des \emph{Hauptgeschlechts}
\[\left(\prod\,\frac{f(\omega)}{\sqrt[4]{2}}\right)^{2g} = \prod\,\varepsilon^{K(\delta)K(\delta')},\]
worin $g$ die Anzahl der Geschlechter bedeutet, und das Produkt links über alle Wurzeln $\omega$ des Hauptgeschlechts, das Produkt rechts über alle Stammteiler $\delta$ von $\Delta$, die $\equiv 5 \pmod{8}$ sind, auszudehnen ist.

Um das Produkt der Klasseninvarianten für ein anderes als das Hauptgeschlecht zu bilden, hat man die Formel \Go{\Here-e-3-143-8}{(8)} vor der Summation mit $\chi(\delta,k^{-1})$ zu multiplizieren, wenn $k$ eine Klasse des betreffenden Geschlechts bedeutet.

Die Anwendung der Formel \Go{\Here-e-3-143-10}{(10)} verlangt die Kenntnis der Klassenzahlen positiver und negativer Diskriminanten und der Zahlen $T$, $U$. Die Klassenzahlen sind in weitem Umfange von Gauss berechnet und aus seinem Nachlaß im zweiten Bande der Werke, S.~450 bis 476, veröffentlicht. Für die Lösungen $T$, $U$ der Pellschen Gleichung enthält Legendres „Theorie des nombres“ oder auch der „Canon Pellianus“ von Degen eine Tabelle.

\NFolio{3}{544}Es existieren 63 negative Diskriminanten von der Eigenschaft, daß in jedem Geschlecht nur eine Klasse enthalten ist; daß es nicht mehr gibt, selbst daß die Zahl nur eine endliche ist, kann freilich bis jetzt nur durch Induktion geschlossen, nicht bewiesen werden. Die Mehrzahl dieser Diskriminanten, die bereits in \Go{\Here-s-3-139}{\S\,139} zusammengestellt sind, ist $\equiv 1, 2 \pmod{4}$ und ohne quadratischen Teiler oder $\equiv 8 \pmod{16}$.

Für die ersteren lassen sich die \emph{Klasseninvarianten} nach der Formel \Go{\Here-e-3-143-10}{(10)} vollständig berechnen, und eine ähnliche Formel, auf deren Bildung wir hier nicht eingehen wollen, führt auch für die durch 8 teilbaren Diskriminanten zum Ziel.

Für die vereinzelten Diskriminanten dieser Art, die hierher nicht passen, lassen sich die Klasseninvarianten $f(\omega)$ nach einer der anderen Methoden berechnen.\footnote{Vgl.\ des Verfassers Abhandlung: „Zur komplexen Multiplikation elliptischer Funktionen“. Mathematische Annalen, Bd.~23\Sic{3x803}. Ich mache hier auf einen Fehler in der Gaussschen Tafel aufmerksam, den ich bei Gelegenheit dieser Rechnungen gefunden habe: Gauss' Werke, Bd.~II, S.~475 muß die positive Determinante 136 die Bezeichnung IV, 2, nicht IV, 1 haben.}

Um an einem einfachen, leicht zu übersehenden Beispiele die Rechnung durchzuführen, wählen wir $m=105=3\cdot 5\cdot 7$. Wenn wir die Werte von $\delta$, die $\equiv 1 \pmod{8}$ sind, weglassen, da diese in der Summe der Formeln \Go{\Here-e-3-143-10}{(10)} keinen Beitrag geben, so haben wir:
\[\begin{aligned}
\delta &= -3, & 5, & & 21, & & -35, \\
\delta' &= 140, & -84, & & -20, & & 12
\end{aligned}\]
zu setzen und erhalten, da $g=8$ ist:
\[\begin{aligned}
16\log\frac{f(\sqrt{-105})}{\sqrt[4]{2}} &= K(-3)\,K(140)\log\frac{T+U\sqrt{140}}{2}, \\
&\quad + K(5)\,K(-84)\log\frac{T+U\sqrt{84}}{2}, \\
&\quad + K(21)\,K(-20)\log\frac{T+U\sqrt{20}}{2}, \\
&\quad + K(-35)\,K(12)\log\frac{T+U\sqrt{12}}{2}.
\end{aligned}
\Sic{3x802}\]

\NFolio{3}{545}Es ist aber
\[\begin{aligned}
K(-3) &= \tfrac{1}{3}, & K(-84) &= 4, & K(-20) &= 2, & K(-35) &= 2, \\
K(+140) &= 4, & K(5) &= 1, & K(21) &= 2, & K(12) &= 2\footnotemark{},
\end{aligned}\]
\footnotetext{Nach Gaussscher Bezeichnung sind die Klassenzahlen zweiter Art zu nehmen.}
wie man aus den Gaussschen Tafeln oder hier auch leicht durch direkte Abzählung findet.

Ferner ist nach den Legendreschen oder Degenschen Tafeln:
\[\begin{aligned}
\log\left(\frac{T+\sqrt{140}\,U}{2}\right) &= \log(6+\sqrt{35}) = \log\frac{(\sqrt{5}+\sqrt{7})^2}{2}, \\
\log\left(\frac{T+\sqrt{5}\,U}{2}\right) &= \log\left(\frac{1+\sqrt{5}}{2}\right)^2 = \tfrac{2}{3}\log(2+\sqrt{5}), \\
\log\frac{T+\sqrt{21}\,U}{2} &= \log\frac{5+\sqrt{21}}{2} = \tfrac{1}{3}\log(55+12\sqrt{21}) \\
&= \log\left(\frac{\sqrt{3}+\sqrt{7}}{2}\right)^2, \\
\log\left(\frac{T+\sqrt{12}\,U}{2}\right) &= \log(2+\sqrt{3}),
\end{aligned}\]
und daraus erhält man:
\[\left(\frac{f(\sqrt{-105})}{\sqrt[4]{2}}\right)^{12} = (2+\sqrt{5})^2(55+12\sqrt{21})(6+\sqrt{35})(2+\sqrt{3})^3,\]
oder was damit gleichbedeutend ist:
\[\sqrt{2}^{13}f(\sqrt{-105})^6 = (1+\sqrt{5})^3(\sqrt{3}+\sqrt{7})^3(\sqrt{5}+\sqrt{7})(1+\sqrt{3})^3.\]

\WSec{3}{144}{Berechnung einiger weiterer Klasseninvarianten.}{Berechnung einiger weiterer Klasseninvarianten.}
Nächst den Diskriminanten, bei denen in jedem Geschlecht nur \emph{eine} Formenklasse vorkommt, die wir im vorhergehenden Paragraphen betrachtet haben, geben die einfachsten Resultate die, welche in jedem Geschlecht zwei Formenklassen enthalten, und unter diesen wieder die, bei denen nur zwei Geschlechter vorkommen. Die Klasseninvarianten für diese Diskriminanten $-4m$ sind die Wurzeln quadratischer Gleichungen, deren Koeffizienten nur eine Quadratwurzel enthalten. Wir setzen wieder Stammdiskriminanten voraus, und erhalten nach der Gaussschen Tafel die folgenden Werte von $m$:
\[\Folio{3}{546}\begin{aligned}
m &= 14,\ 34,\ 46,\ 82,\ 142 \equiv \pm2 \pmod{16},\\
m &= 17,\ 49,\ 73,\ 97,\ 193 \equiv 1 \pmod{8}.
\end{aligned}\]

Die Formenklassen des \emph{Hauptgeschlechts} können in diesen Fällen repräsentiert werden für ein gerades $m$ durch
\Weq{e-3-144-1}{1}{(1, 0, m), \quad \left(2, 0, \dfrac{m}{2}\right),}
für ein ungerades $m$ durch
\Weq{}{2}{(1, 0, m), \quad \left(2, 1, \dfrac{m+1}{2}\right),}
von denen die letztere äquivalent ist mit
\Weq{}{3}{\left(\dfrac{m+1}{2},\ \dfrac{m-1}{2},\ \dfrac{m+1}{2}\right).}

Für die Formen \Go{\Here-e-3-144-1}{(1)} sind nach \Go{\Here-s-3-127}{\S\,127}, 6. die Klasseninvarianten
\[\frac{f_1(\sqrt{-m})^2}{\sqrt2} \quad \text{und} \quad \frac{1}{\sqrt2} f_2\left(\frac{\sqrt{-m}}{2}\right)^2 = \frac{\sqrt2}{f_1(\sqrt{-m})^2} \qquad (\S\,34)\]
und für die Formen \Go{\Here-e-3-127-2}{(2)}, \Go{\Here-e-3-127-3}{(3) (\S\,127}, 3.)
\[\frac{f(\sqrt{-m})^2}{\sqrt2} \quad \text{und} \quad \frac{1}{\sqrt2} f\left(\frac{1+\sqrt{-m}}{1-\sqrt{-m}}\right)^2 = \frac{\sqrt2}{f(\sqrt{-m})^2},\]
und nach \Go{\Here-s-3-142}{\S\,142} sind dies ganze algebraische Zahlen.

Setzen wir also, entsprechend den beiden Fällen:
\Weq{e-3-144-4}{4}{\sqrt2\, x = f_1(\sqrt{-m})^2, \quad f(\sqrt{-m})^2,}
so ist
\[x + \frac{1}{x}\]
eine ganze algebraische Zahl, die nur eine Quadratwurzel enthält, und aus \Go{\Here-s-3-138}{\S\,138} erhalten wir Aufschluß, welche Quadratwurzel darin vorkommt.

Es ist $\sqrt2$, wenn $m \equiv 6 \pmod{8}$ ist, also für $m = 14, 46, 142$, $\sqrt{\dfrac{m}{2}}$, wenn $m \equiv 2 \pmod{8}$ ist, also für $m = 34, 82$, ferner $\sqrt m$ im Fall eines ungeraden $m$ (mit Ausnahme von $m = 49$, wo $\sqrt7$ an die Stelle tritt).

Setzen wir also
\Weq{e-3-144-5}{5}{x + \frac{1}{x} = a + b\sqrt p,}
so sind $a, b$ rationale Zahlen, die höchstens den Nenner 2 haben. Es müssen aber auch $a$ und $b$ positiv sein. Denn ändern wir in \Go{\Here-e-3-144-5}{(5)} das Vorzeichen von $\sqrt p$, so entsteht eine andere quadratische
\NFolio{3}{547}Gleichung, deren Wurzeln die zum zweiten Geschlecht gehörigen Klasseninvarianten sind, und die daher konjugiert imaginär sind, während die Wurzeln von \Go{\Here-e-3-144-5}{(5)} reell sind. Daraus ergibt sich die Größenbestimmung:
\[(a+b\sqrt p)^2 > 4 > (a-b\sqrt p)^2;\]
also müssen $a$ und $b$ gleiches Zeichen haben. Da aber $x$ nach \Go{\Here-e-3-144-4}{(4)} positiv ist, so müssen $a$ und $b$ beide positiv sein.

Um $a$ und $b$ wirklich zu finden, braucht man nur den Ausdruck auf der linken Seite von \Go{\Here-e-3-144-5}{(5)} nach \Go{\Here-e-3-144-4}{(4)} auf wenige Dezimalen zu berechnen, wobei es weitaus hinreichend ist,
\[f(\sqrt{-m}) = f_1(\sqrt{-m}) = e^{\frac{\pi\sqrt m}{24}}\]
zu setzen, und die so gefundenen Dezimalen mit den Dezimalen von $\sqrt p$ zu vergleichen, um alsbald $b$ und sodann $a$ zu erhalten. Die Rechnung ist überaus einfach und gibt folgende Resultate:
\[\begin{aligned}
m &= 14, & x + \frac1x &= 1 + \sqrt2,\\
m &= 17, & x + \frac1x &= \frac{1+\sqrt{17}}{2},\\
m &= 34, & x + \frac1x &= \frac{3+\sqrt{17}}{2},\\
m &= 46, & x + \frac1x &= 3 + \sqrt2,\\
m &= 49, & x + \frac1x &= 2 + \sqrt7,\\
m &= 73, & x + \frac1x &= \frac{5+\sqrt{73}}{2},\\
m &= 82, & x + \frac1x &= \frac{15+\sqrt{41}}{2},\\
m &= 97, & x + \frac1x &= \frac{9+\sqrt{97}}{2},\\
m &= 142, & x + \frac1x &= 9 + 5\sqrt2,\\
m &= 193, & x + \frac1x &= 13 + \sqrt{193}.
\end{aligned}
\Sic{3x804}\]

\UnitStart{c-3-22}{3}{Abschnitt 22. Cayleys Entwickelung der Modulfunktionen.}{Band III, Abschnitt 22}
\NextFolio{3}{548}\ChapterHead{Zweiundzwanzigster Abschnitt.}{Cayleys Entwickelung der Modulfunktionen.}
\WSec{3}{145}{Grenzwerte für $s = 1$.}{Grenzwerte für s = 1.}
In diesem Abschnitt soll eine funktionentheoretische Anwendung der Grenzformel gegeben werden. Es bedeutet also hier $\omega$ nicht eine quadratische Irrationalzahl, sondern eine Variable mit positiv imaginärem Bestandteil. Die Modulfunktionen gehören zu den Funktionen mit \emph{natürlichen Grenzen}, d.\,h. wenn man sich der Grenze der Konvergenz nähert, so liegen auf dieser Grenze, hier also auf der Achse der reellen $\omega$, die singulären Punkte überall dicht, so daß man diese Funktionen über diese Grenze hinaus nicht analytisch fortsetzen kann. Cayley hat in seinen letzten Untersuchungen Entwickelungen der Modulfunktionen gegeben, die darum merkwürdig sind, weil sie das Verhalten der Funktionen bei der Annäherung an die Grenze augenfällig machen. Der Schlüssel zu diesen Entwickelungen ist die Grenzformel \Go{\Here-e-3-141-27}{\S\,141, (27)}\footnote{Die erste Cayleysche Arbeit findet sich in dem Comptes Rendus der Pariser Akademie von 1893, Bd.~161\Sic{3x805}. Weiteres in einem Briefwechsel mit dem Verfasser dieses Buches, der im 47.\ Bande der mathematischen Annalen veröffentlicht ist.}.

Wenn man in dieser Formel:
\Weq{}{1}{\begin{aligned}
&\Lim\limits_{s=1} \sum\limits^{x,y} \frac{1}{(Ax^2+2Bxy+Cy^2)^s} - \frac{\pi}{(s-1)\sqrt m}\\
&= -\frac{2\pi\Gamma'(1)}{\sqrt m} + \frac{\pi}{\sqrt m}\log\frac{A}{4m} - \frac{2\pi}{\sqrt m}\log \eta(\omega_1),\ \eta(\omega_2),
\end{aligned}\Sic{3x806}}
\[\Tight \omega_1 = \frac{B+i\sqrt m}{A}, \quad \omega_2 = \frac{-B+i\sqrt m}{A},\]
\Weq{}{2}{\Tight \omega_1 = \alpha+\beta i, \quad \omega_2 = -\alpha+\beta i, \quad \beta > 0}
\NFolio{3}{549}setzt, so ergibt sich
\[A = 1, \quad B = \alpha, \quad C = \alpha^2+\beta^2, \quad m = \beta^2,\]
und die Formel 1 ergibt:
\Weq{e-3-145-3}{3}{\begin{aligned}
\sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s} &= \sum\limits^{x,y} \frac{1}{(x+\omega_1 y)^s (x-\omega_2 y)^s}\\
&= \frac{\pi}{(s-1)\beta} - \frac{2\pi\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2 - \frac{2\pi}{\beta}\log \eta(\omega_1)\eta(\omega_2).
\end{aligned}}

Das Zeichen Lim ist hier der Kürze wegen weggelassen.

Wir setzen
\Weq{}{4}{S = \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s},}
worin $x, y$ alle ganzzahligen Werte mit Ausnahme der Kombination $0,0$ durchlaufen. $S$ ist eine unbedingt konvergente Reihe, solange $s > 1$ ist.

Nun teilen wir die Glieder von $S$ in drei Arten ein, je nachdem die $x, y$ gerade oder ungerade sind, und setzen
\Weq{}{5}{\begin{aligned}
S_0 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & x &\equiv y \pmod{2},\\
S_1 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & x &\equiv 0 \pmod{2},\\
S_2 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & y &\equiv 0 \pmod{2}.
\end{aligned}}

In $S_0$ sind also die Zahlen $x, y$ entweder beide gerade oder beide ungerade, in $S_1$ durchläuft $x$ die geraden, $y$ alle ganzen Zahlen, in $S_2$ ist $y$ gerade, $x$ beliebig. Betrachtet man die Summe $S_0+S_1+S_2$, so kommen darin alle Glieder von $S$ vor, und zwar die Glieder dreimal, in denen $x$ und $y$ beide gerade sind. Hebt man in der Summe dieser Glieder den Faktor $4^{-s}$ heraus, so bleibt $S$ selbst übrig, und es ergibt sich also:
\Weq{}{6}{S_0+S_1+S_2 = \left(1+\frac{2}{4^s}\right) S.}

Geht man zur Grenze $s = 1$ über, so hat man zu setzen
\Weq{e-3-145-7}{7}{\frac{1}{4^s} = \frac14 - \frac{s-1}{2}\log2 \ldots,}
und erhält aus \Go{\Here-e-3-145-3}{(3)} die für $s = 1$ gültige Formel:
\Weq{e-3-145-8}{8}{S_0+S_1+S_2 = \frac32 S - \frac{\pi}{\beta}\log2.}

\NFolio{3}{550}Ersetzen wir $\alpha$ und $\beta$ in $S$ durch $2\alpha$ und $2\beta$, so hat das
denselben Erfolg, als wenn wir $y$ durch $2y$ ersetzen, d.\,h. es
geht $S$ in $S_2$ über, und demnach erhalten wir aus \Go{\Here-e-3-145-3}{(3)}:
\Weq{e-3-145-9}{9}{\begin{aligned}
2\,S_2 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log 2\,\eta(2\omega_1)\,\eta(2\omega_2).
\end{aligned}}

Ersetzt man $\alpha$, $\beta$ durch $\frac12\alpha$, $\frac12\beta$ und multipliziert mit $4^{-s}$, so
ist der Erfolg derselbe, als ob man $x$ durch $2x$ ersetzt hätte, und
man erhält $S_1$. Also nach \Go{\Here-e-3-145-3}{(3)} mit Rücksicht auf \Go{\Here-e-3-145-7}{(7)}:
\Weq{e-3-145-10}{10}{\begin{aligned}
2\,S_1 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log \eta\left(\frac{\omega_1}{2}\right)\eta\left(\frac{\omega_2}{2}\right).
\end{aligned}}

Ersetzt man endlich $\alpha$, $\beta$ durch $\frac12(\alpha+1)$, $\frac12\beta$ und dann
$2x-y$ durch $x$, so ergibt sich in gleicher Weise:
\Weq{e-3-145-11}{11}{\begin{aligned}
2\,S_0 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log \eta\left(\frac{1+\omega_1}{2}\right)\eta\left(\frac{-1+\omega_2}{2}\right),
\end{aligned}}
und demnach mit Rücksicht auf die Formeln [\Go{\Here-e-3-34-9}{\S\,34, (9)}]:
\[f(\omega) = e^{-\frac{\pi i}{24}}\frac{\eta\left(\frac{\omega+1}{2}\right)}{\eta(\omega)}
= e^{\frac{\pi i}{24}}\frac{\eta\left(\frac{\omega-1}{2}\right)}{\eta(\omega)},\]
\[\Tight f_1(\omega) = \frac{\eta\left(\frac{\omega}{2}\right)}{\eta(\omega)}, \qquad
f_2(\omega) = \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)},\]
indem man die Formeln \Go{\Here-e-3-145-9}{(9)}, \Go{\Here-e-3-145-10}{(10)}, \Go{\Here-e-3-145-11}{(11)} von \Go{\Here-e-3-145-3}{(3)} subtrahiert:
\[\begin{aligned}
S - 2\,S_0 &= \frac{2\pi}{\beta}\log f(\omega_1)\ f(\omega_2), \\
S - 2\,S_1 &= \frac{2\pi}{\beta}\log f_1(\omega_1)\ f_1(\omega_2), \\
S - 2\,S_2 &= \frac{2\pi}{\beta}\log f_2(\omega_1)\ f_2(\omega_2),
\end{aligned}\]
woraus sich durch Addition nach \Go{\Here-e-3-34-11}{\S\,34, (11)} die Relation \Go{\Here-e-3-145-8}{(8)} wieder
ergibt.

\NFolio{3}{551}In der Differenz $2S_0 - S$ kommen nun genau dieselben
Glieder vor wie in $S$, nur erhalten die, in denen $x+y$ ungerade
ist, das negative Zeichen, und wir können daher auch setzen:
\Weq{e-3-145-12}{12}{\begin{aligned}
\frac{-2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{x+y}}{[(x-\alpha y)^2+\beta^2y^2]^s},\\
\frac{-2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{x}}{[(x-\alpha y)^2+\beta^2y^2]^s},\\
\frac{-2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{y}}{[(x-\alpha y)^2+\beta^2y^2]^s},
\end{aligned}}
worin nun $x, y$ \emph{alle} ganzzahligen Wertpaare mit Ausnahme von
$0,0$ annehmen. Diese drei Formeln lassen sich nach \Go{\Here-e-3-34-13}{\S\,34, (13)}, \Go{\Here-e-3-34-14}{(14)}
aus einer von ihnen ableiten, z.\,B. indem man in der zweiten
\Weq{}{13}{\begin{array}{rcll}
\omega_1,\ \omega_2 & \text{durch} & \omega_1+1, & \omega_2-1,\\
& \text{und durch} & \dfrac{-1}{\omega_1}, & \dfrac{-1}{\omega_2},\\
\text{also} &&&\\
\alpha,\ \beta & \text{durch} & \alpha+1, & \beta,\\
& \text{und durch} & \dfrac{-\alpha}{\alpha^2+\beta^2}, & \dfrac{\beta}{\alpha^2+\beta^2}
\end{array}}
ersetzt.

\WSec{3}{146}{Ein Satz über Reihenkonvergenz.}{Ein Satz über Reihenkonvergenz.}
Wollte man in den Ausdrücken \Go{\Here-e-3-145-12}{(12), \S\,145} die Zeichen Lim
und $\sum$ miteinander vertauschen, also ohne weiteres unter dem
Summenzeichen $s=1$ setzen, so würde man keine unbedingt
konvergente Reihen erhalten, und es muß also untersucht werden,
in welchem Sinne diese Formeln dann noch gültig bleiben.

Um diese Untersuchung durchzuführen, wollen wir zunächst
einen allgemeinen Satz aus der Reihenlehre ableiten, der eine
Verschärfung des Satzes Bd.~II, \Go{\Here-s-2-191}{\S\,196}, 3. ist. Es sei
\Weq{}{1}{\mu_1 \leqq \mu_2 \leqq \mu_3 \leqq \mu_4 \ldots}
eine Reihe von \emph{unendlich vielen} positiven Zahlen, und $Z(t)$
bedeute die Anzahl dieser Zahlen, die nicht größer als $t$ sind.
Dieses $Z(t)$ soll für jedes $t$ einen endlichen Wert haben, woraus
dann folgt, daß die $\mu_n$ mit $n$ ins unendliche wachsen. Wir
wollen aber noch weiter voraussetzen, daß
\Weq{e-3-146-2}{2}{\frac{Z(t)}{t} = a + \frac{\theta}{\sqrt{t}}}
\NFolio{3}{552}sei, worin $a$ eine konstante (unabhängig von $t$), und $\theta$ eine Funktion von $t$, die in endlichen Grenzen eingeschlossen bleibt.

Nehmen wir zunächst an, die $\mu_n$ seien alle voneinander verschieden, so ist $Z(\mu_n) = n$, und aus \Go{\Here-e-3-146-2}{(2)} folgt:
\Weq{e-3-146-3}{3}{\frac{n}{\mu_n} = a + \frac{\theta}{\sqrt{\mu_n}};}
daraus folgt, daß $n:\mu_n$ endlich bleibt, und folglich mit veränderter Bedeutung von $\theta$:
\[\frac{n}{\mu_n} = a + \frac{\theta}{\sqrt{n}},\]
oder, nach dem binomischen Satz, für irgend ein positives $s$:
\Weq{e-3-146-4}{4}{\frac{n^s}{\mu_n^s} = a^s\left(1 + \frac{\theta}{\sqrt{n}}\right),}
worin alle die mit $\theta$ bezeichneten Größen endliche Werte haben.

Diese Formeln gelten aber auch noch, wenn unter den $\mu_n$ gleiche vorkommen. Denn seien etwa (wie in Bd.~II, \Go{\Here-s-2-191}{\S\,196}, 3.)
\[\mu_{m+1}, \mu_{m+2}, \ldots, \mu_{m+l} = \mu_n\]
einander gleich und
\[m < n \leqq m+l,\]
so ist
\[Z(\mu_n-0) = m, \qquad Z(\mu_n) = m+l,\]
\[\Tight \frac{Z(\mu_n-0)}{\mu_n} < \frac{n}{\mu_n} \leqq \frac{Z(\mu_n)}{\mu_n},\]
\[\Tight a + \frac{\theta'}{\sqrt{\mu_n}} < \frac{n}{\mu_n} < a + \frac{\theta}{\sqrt{\mu_n}},\]
woraus \Go{\Here-e-3-146-3}{(3)} folgt und \Go{\Here-e-3-146-4}{(4)} wie oben abgeleitet werden kann.

Der Satz, den wir beweisen wollen, lautet so:

\emph{Es sei $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3,\Br  \ldots$ eine unendliche Reihe positiver oder negativer, aber endlicher Größen und}
\Weq{e-3-146-5}{5}{\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_n = \gamma_n\sqrt{n},}
\emph{so beschaffen, daß $\gamma_n$ dem absoluten Werte nach unter einer endlichen Konstanten bleibt.}

\emph{Dann ist}
\Weq{}{6}{\sigma = \frac{\varepsilon_1}{\mu_1^s} + \frac{\varepsilon_2}{\mu_2^s} + \frac{\varepsilon_3}{\mu_3^s} + \cdots}
\emph{konvergent und eine stetige Funktion von $s$, so lange}
\[s > \tfrac{1}{2}\]
\emph{ist.}

\NFolio{3}{553}Wegen \Go{\Here-e-3-146-4}{(4)} braucht dieser Satz nur bewiesen zu werden für
$\mu_n = n$, weil die Reihe $\sum\, \varepsilon_n\theta/n^{s+\frac{1}{2}}$ unbedingt konvergiert und
also nach bekannten elementaren Sätzen diese Eigenschaft hat.

Setzen wir also
\Weq{}{7}{\sigma = \frac{\varepsilon_1}{1^s} + \frac{\varepsilon_2}{2^s} + \frac{\varepsilon_3}{2^s} + \cdots\Sic{3x807}}
und nach \Go{\Here-e-3-146-5}{(5)} $\varepsilon_n = \gamma_n\sqrt{n} - \gamma_{n-1}\sqrt{n-1}$, so wird
\Weq{e-3-146-8}{8}{\sigma = \frac{\varepsilon_1}{1^s} + \gamma_2\sqrt{2}\left(\frac{1}{2} - \frac{1}{3^s}\right) + \gamma_3\sqrt{3}\left(\frac{1}{3^s} - \frac{1}{4^s}\right) + \cdots\Sic{3x808}}

Da nun für ein unendlich großes $n$
\[\sqrt{n}\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) = \frac{s}{n^{s+\frac{1}{2}}}\]
ist, so ist die Reihe \Go{\Here-e-3-146-8}{(8)} unbedingt konvergent, solange $s > \frac{1}{2}$
ist, und daraus folgt auch für diese Reihe unsere Behauptung
nach denselben elementaren Sätzen.

\WSec{3}{147}{Entwickelung von $f, f_1, f_2$.}{Entwickelung von f, f₁, f₂.}
Die Reihen \Go{\Here-e-3-145-12}{(12), \S\,145} sind nun in diesem Falle. Betrachten
wir z.\,B. die zweite von ihnen, aus denen, wie wir gesehen
haben, die anderen hergeleitet werden können, und setzen für
$\mu_1, \mu_2, \mu_3, \ldots$ die der Größe nach geordneten Werte der Funktion
\Weq{e-3-147-1}{1}{(x-\alpha y)^2 + \beta^2y^2 = n.}

Wir nehmen $xy$ als rechtwinkelige Koordinaten in der Ebene
und überlagern die Ebene mit zwei \emph{Gittern}, indem wir in dem
einen Gitter für die $x$ die geraden, in dem anderen die ungeraden
ganzen Zahlen setzen.

Die Anzahl der Gitterpunkte, die im Innern der Ellipse \Go{\Here-e-3-147-1}{(1)}
oder auf ihrer Peripherie liegen, für die daher $\mu_n \leqq n$ ist, bezeichnen wir für die beiden Arten mit $Z^0(n), Z^1(n)$.

Setzen wir
\[x = \xi\sqrt{n}, \qquad y = \eta\sqrt{n},\]
so geht \Go{\Here-e-3-147-1}{(1)} über in
\Weq{}{2}{(\xi-\alpha\eta)^2 + \beta^2\eta^2 = 1,}
und der Flächeninhalt dieser Ellipse ist $\pi/\beta$, und nach Bd.~II,
\Go{\Here-s-2-189}{\S\,194}, 1.:
\Weq{e-3-147-3}{3}{\Folio{3}{554}\begin{aligned}
\frac{Z^0(t)}{t} &= \frac{\pi}{2\,\beta} + \frac{\gamma^0}{\sqrt{t}}, \\
\frac{Z^1(t)}{t} &= \frac{\pi}{2\,\beta} + \frac{\gamma^1}{\sqrt{t}},
\end{aligned}}
worin $\gamma^0$ und $\gamma^1$ für $t=\infty$ endlich bleiben. Der Faktor $\frac{1}{2}$ bei
$\pi/2\,\beta$ kommt daher, daß hier die Gittermaschen Rechtecke vom Inhalt 2 sind. Dies ist
aber in Übereinstimmung mit der Formel \Go{\Here-e-3-146-2}{\S\,146, (2)}.

Aus \Go{\Here-e-3-147-3}{(3)} ergibt sich
\Weq{}{4}{Z^0(t) - Z^1(t) = \gamma\sqrt{t},}
worin $\gamma$ gleichfalls endlich bleibt.

Nun können wir die in der Formel \Go{\Here-e-3-145-12}{(12), \S\,145} vorkommende Summe
\[\sigma = \sum \frac{(-1)^x}{[(x-\alpha y)^2 + \beta^2 y^2]^s}\]
so schreiben:
\[\sigma = \frac{\varepsilon_1}{\mu_1^s} + \frac{\varepsilon_2}{\mu_2^s} + \frac{\varepsilon_3}{\mu_3^s} + \cdots,\]
worin die $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, \dots\ nur die Werte $\pm 1$ haben und
\Weq{}{5}{\begin{aligned}
\varepsilon_1 + \varepsilon_2 + \varepsilon_3 + \cdots + \varepsilon_n &= Z^0(n) - Z^1(n), \\
&= \gamma \sqrt{n}.
\end{aligned}}
Damit sind die Voraussetzungen unseres Satzes \Go{\Here-s-3-146}{\S\,146} erfüllt.

Es ist also $\sigma$ für $s > \frac{1}{2}$ eine stetige Funktion von $s$, also
insbesondere auch für $s=1$, und wir erhalten aus \Go{\Here-e-3-145-12}{\S\,145, (12)}:
\Weq{e-3-147-6}{6}{\begin{aligned}
-\frac{2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \sum \frac{(-1)^{x+y}}{(x-\alpha y)^2 + \beta^2 y^2}, \\
-\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \sum \frac{(-1)^{x}}{(x-\alpha y)^2 + \beta^2 y^2}, \\
-\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \sum \frac{(-1)^{y}}{(x-\alpha y)^2 + \beta^2 y^2}.
\end{aligned}}

Man kann diese Formeln auch noch anders darstellen. Wir führen die Bezeichnung ein:
\Weq{}{7}{\begin{aligned}
\sum \frac{1}{(x-\alpha y)^2 + \beta^2 y^2} &= S_{00} : x \text{ gerade}, \ y \text{ gerade}, \\
&= S_{01} : x \text{ gerade}, \ y \text{ ungerade}, \\
&= S_{10} : x \text{ ungerade}, \ y \text{ gerade}, \\
&= S_{11} : x \text{ ungerade}, \ y \text{ ungerade}.
\end{aligned}}
\NFolio{3}{555}Dann ist
\Weq{}{8}{\begin{aligned}
\frac{2\pi}{\beta}\log f(\omega_1) f(\omega_2) &= -S_{00} + S_{10} + S_{01} - S_{11}, \\
\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= -S_{00} + S_{10} - S_{01} + S_{11}, \\
\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= -S_{00} - S_{10} + S_{01} + S_{11},
\end{aligned}}
woraus durch Addition:
\[\frac{2\pi}{\beta}\log 2 = -3\,S_{00} + S_{10} + S_{01} + S_{11},\]
und wenn man hierdurch $S_{00}$ eliminierte:
\Weq{e-3-147-9}{9}{\begin{aligned}
\frac{2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 + \tfrac{2}{3}S_{10} + \tfrac{2}{3}S_{01} - \tfrac{4}{3}S_{11}, \\
\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 + \tfrac{2}{3}S_{10} - \tfrac{4}{3}S_{01} + \tfrac{2}{3}S_{11}, \\
\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 - \tfrac{4}{3}S_{10} + \tfrac{2}{3}S_{01} + \tfrac{2}{3}S_{11}.
\end{aligned}}

Diese Summen sind aber so zu verstehen, daß in allen zugleich
\[(x-\alpha y)^2 + \beta^2 y^2 < n\]
sein soll, und dann $n$ ins Unendliche wächst. Jede einzelne Summe $S$ wird dann
unendlich, aber ihre Verbindungen, wie sie in diesen Formeln vorkommen, erhalten
endliche Grenzwerte.

Wir wollen noch mit $S'_{01}$, $S'_{10}$, $S'_{11}$ die Summen bezeichnen, die denselben
Ausdruck haben wie $S_{01}$, $S_{10}$, $S_{11}$ nach \Go{\Here-e-3-147-6}{(6)}\Sic{3x809}, nur mit dem Unterschied, \emph{daß $x$
und $y$ keinen gemeinschaftlichen Teiler haben sollen.}

Setzen wir
\[\begin{gathered}
S_{10} + S_{01} - 2\,S_{11} = T_n,\\
(x-\alpha y)^2 + \beta^2 y^2 < n,\\
\Lim\limits_{n=\infty} T_n = T
\end{gathered}\]
und bezeichnen mit $T_n^{(p)}$ die Summe, die aus $T_n$ entsteht, wenn alle Glieder
ausgeschieden werden, in denen $x$ und $y$ beide durch die ungerade Primzahl $p$ teilbar
sind, so ergibt sich:
\[T_n^{(p)} = T_n - \frac{1}{p^2}\,T_{np^{-2}}\]
und durch Grenzübergang zu $n=\infty$:
\[T^{(p)} = T\left(1 - \frac{1}{p^2}\right).\]

\NFolio{3}{556}Verfährt man so mit allen Primzahlen und setzt
\[S'_{10} + S'_{01} - 2\,S'_{11} = T',\]
so folgt
\[T' = T\,\prod\left(1 - \frac{1}{p^2}\right),\]
worin sich das Produkt $\prod$ auf \emph{alle ungeraden Primzahlen} $p$ erstreckt. Nun erhält man
durch Entwickelung nach steigenden Potenzen von $p^{-2}$:
\[\begin{aligned}
\frac{1}{\prod(1-p^{-2})} &= 1 + \frac{1}{3^2} + \frac{1}{5^2} + \frac{1}{7^2} + \frac{1}{9^2} + \cdots,\\
&= \frac{\pi^2}{8},
\end{aligned}\]
und folglich
\[T = \frac{\pi^2}{8}\,T',\]
und indem man ebenso mit den beiden anderen Summen verfährt, folgt aus \Go{\Here-e-3-147-9}{(9)}:
\Weq{e-3-147-10}{10}{\begin{aligned}
\log f(\omega_1)\,f(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(S'_{10} + S'_{01} - 2\,S'_{11}\right), \\
\log f_1(\omega_1)\,f_1(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(S'_{10} - 2\,S'_{01} + S'_{11}\right), \\
\log f_2(\omega_1)\,f_2(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(-2\,S'_{10} + S'_{01} + S'_{11}\right).
\end{aligned}}

Diese Formeln vereinfachen sich wesentlich, wenn man $\alpha = 0$, also
\[\omega_1 = \omega_2 = \omega = i\,\beta\]
setzt, also wenn man ein \emph{rein imaginäres} $\omega$ annimmt. Dann wird
\[S'_{10} = \sum \frac{1}{x^2 - \omega^2 y^2} \qquad \begin{array}{l}x \text{ ungerade}, \ y \text{ gerade},\\xy \text{ relativ prim}.\end{array}\]

Sondert man das Glied $x = \pm 1$, $y = 0$ ab und nimmt von den übrigen je vier zusammen,
so ergibt sich
\[S'_{10} = 2 + 4\sum \frac{1}{x^2 - \omega^2 y^2},\]
worin $x$, $y$ nur \emph{positive Werte} durchlaufen.

Ebenso verfährt man mit den anderen Summen. Setzt man dann
\Weq{e-3-147-11}{11}{\Folio{3}{557}\begin{aligned}
\sum \frac{\omega}{y^2\omega^2 - x^2} &= S_1 \qquad x, y \text{ ungerade}, \\
&= S_2 \qquad x \text{ ungerade}, \ y \text{ gerade}, \\
&= S_3 \qquad x \text{ gerade}, \ y \text{ ungerade},
\end{aligned}}
$x$, $y$ positiv und relativ prim, so folgt:
\[\begin{aligned}
\beta\,S'_{10} &= -2\,i\,\omega + 4\,i\,S_2,\\
\beta\,S'_{01} &= +\frac{2\,i}{\omega} + 4\,i\,S_3,\\
\beta\,S'_{11} &= 4\,i\,S_1,
\end{aligned}\]
und folglich ergibt sich aus \Go{\Here-e-3-147-10}{(10)} für ein rein imaginäres $\omega$:
\Weq{}{12}{\begin{aligned}
\log f(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(-\omega + \frac{1}{\omega} - 4\,S_1 + 2\,S_2 + 2\,S_3\right), \\
\log f_1(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(-\omega - \frac{2}{\omega} + 2\,S_1 + 2\,S_2 - 4\,S_3\right), \\
\log f_2(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(2\,\omega + \frac{1}{\omega} + 2\,S_1 - 4\,S_2 + 2\,S_3\right).
\end{aligned}}

\WSec{3}{148}{Elementare Ableitung der Entwickelungen.}{Elementare Ableitung der Entwickelungen.}
Man kann zu den vorstehenden Entwickelungen auch auf dem folgenden Wege gelangen. Es ist
nach einer bekannten Formel der Analysis:
\Weq{}{1}{\sum\limits_{1,\,\infty}^{x} \frac{\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} + \frac{\pi i}{2\,y}\,\frac{q^{2y}+1}{q^{2y}-1},}
wenn $q = e^{\pi i \omega}$ ist\footnote{Aus der Entwickelung:
\[\cotg z = \frac{1}{z} + \frac{2\,z}{z^2-\pi^2} + \frac{2\,z}{z^2-4\pi^2} + \frac{2\,z}{z^2-9\pi^2} + \cdots\]}. Daraus durch Entwickelung nach Potenzen von $q$:
\Weq{e-3-148-2}{2}{\sum\limits_{1,\,\infty}^{x} \frac{\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} - \frac{\pi i}{y}\left(\frac{1}{2} + \sum\limits_{1,\,\infty}^{n} q^{2ny}\right).}
Ersetzt man hier $y$ durch $\tfrac{1}{2}y$, so folgt:
\Weq{e-3-148-3}{3}{\sum\limits_{1,\,\infty}^{x} \frac{2\,\omega}{\omega^2 y^2 - 4x^2} = -\frac{1}{\omega y^2} - \frac{\pi i}{y}\left(\frac{1}{2} + \sum\limits_{1,\,\infty} q^{ny}\right),}
und wenn man \Go{\Here-e-3-148-2}{(2)} von \Go{\Here-e-3-148-3}{(3)} abzieht:
\Weq{}{4}{\sum \frac{(-1)^x\,\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} - \frac{\pi i}{y}\sum\limits_{1,\,\infty}^{x} q^{(2n-1)y}.\Sic{3x810}}

\NFolio{3}{558}Summiert man diese Formeln abermals nach $y$ von $1$ bis $\infty$
und macht von den Formeln Gebrauch, die teils bekannt sind,
teils aus \Go{\Here-e-3-24-11}{\S\,24, (11)} folgen:
\[\sum\limits^{y}\frac{1}{y^2}=\frac{\pi^2}{6},\quad
\sum\limits^{y}\frac{(-1)^y}{y^2}=-\frac{\pi^2}{12},\quad
\sum\frac{(-1)^y}{y}=-\log 2,\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{q^{(2n-1)y}}{y}
=-\log\prod(1-q^{2n-1})=-\log f_1(\omega)-\frac{\pi i\omega}{24},\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{(-1)^y q^{2ny}}{y}
=-\log\prod(1+q^{2n})=-\log f_2(\omega)+\frac{\pi i\omega}{12}-\tfrac{1}{2}\log 2,
\Sic{3x812}\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{(-1)^y q^{(2n-1)y}}{y}
=-\log\prod(1+q^{2n-1})=-\log f(\omega)-\frac{\pi i\omega}{24},\]
so ergibt sich:
\Weq{e-3-148-5}{5}{\begin{aligned}
\sum\limits_{1,\,\infty}^{y}\sum\limits_{1,\,\infty}^{x}\frac{(-1)^{x+y}\omega}{\omega^2y^2-x^2}
&=\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}+\pi i\log f(\omega),\\[4pt]
\sum\limits^{y}\sum\limits^{x}\frac{(-1)^x\omega}{\omega^2y^2-x^2}
&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}+\pi i\log f_1(\omega),\\[4pt]
\sum\limits^{y}\sum\limits^{x}\frac{(-1)^y\omega}{\omega^2y^2-x^2}
&=\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}+\pi i\log f_2(\omega)\,.
\end{aligned}}

Die Doppelsummen auf der linken Seite dieser Formeln sind
so zu verstehen, daß zuerst die Summation in bezug auf $x$, dann
die Summation in bezug auf $y$ auszuführen ist. Man kann aber
auch so summieren, daß man
\Weq{e-3-148-6}{6}{0<x<m,\quad 0<y<n,\quad n=\infty\,,\quad \frac{m}{n}=\infty}
nimmt, und dann $m$ und $n$ so ins Unendliche wachsen läßt, daß
$m:n$ unendlich wird. Daß beides dasselbe gibt, kann man auf
verschiedene Weise zeigen, z.\,B. durch Vergleichung der Summen
mit Integralen.

Setzt man also, wie in \Go{\Here-e-3-147-10}{\S\,147, (10)}\Sic{3x811}, indem man $x$, $y$ an die
Bedingung \Go{\Here-e-3-148-6}{(6)} bindet:
\[\begin{aligned}
\sum\limits^{x,y}\frac{\omega}{\omega^2y^2-x^2}&=S_0 & x,\,y&\ \text{gerade,}\\
&=S_1 & x,\,y&\ \text{ungerade,}\\
&=S_2 & x\ \text{ungerade,}\ y&\ \text{gerade,}\\
&=S_3 & x\ \text{gerade,}\ y&\ \text{ungerade,}
\end{aligned}\]
so folgt aus \Go{\Here-e-3-148-5}{(5)}:
\[\Folio{3}{559}\begin{aligned}
S_0+S_1-S_2-S_3&=\phantom{-}\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}+\pi i\log f(\omega),\\[4pt]
S_0-S_1-S_2+S_3&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}+\pi i\log f_1(\omega),\\[4pt]
S_0-S_1+S_2-S_3&=\phantom{-}\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}+\pi i\log f_2(\omega).
\end{aligned}\]
Daraus durch Addition:
\[3S_0-S_1-S_2-S_3=\pi i\log\sqrt{2},\]
und wenn man $S_0$ eliminiert:
\[\begin{aligned}
\tfrac{4}{3}S_1-\tfrac{2}{3}S_2-\tfrac{2}{3}S_3&=\phantom{-}\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f(\omega),\\[4pt]
-\tfrac{2}{3}S_1-\tfrac{2}{3}S_2+\tfrac{4}{3}S_3&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f_1(\omega),\\[4pt]
-\tfrac{2}{3}S_1+\tfrac{4}{3}S_2-\tfrac{2}{3}S_3&=\phantom{-}\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f_2(\omega).
\end{aligned}\]

Man kann nun ebenso wie vorhin von den Summen $S$ zu
den $S'$ übergehen, in denen $x$, $y$ relativ prim sind, und findet:
\Weq{}{7}{\begin{aligned}
\log f(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(-\omega+\frac{1}{\omega}-4S_1'+2S_2'+2S_3'\Bigr),\\
\log f_1(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(-\omega-\frac{2}{\omega}+2S_1'+2S_2'-4S_3'\Bigr),\\
\log f_2(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(-\omega-\frac{1}{\omega}+2S_1'-4S_2'+2S_3'\Bigr).
\end{aligned}\Sic{3x813}}

Diese Formeln stimmen der Form nach mit \Go{\Here-e-3-147-11}{\S\,147, (11)}\Sic{3x814}
überein, was insofern auffallend ist, als die Art des Grenzüberganges beide Male eine verschiedene ist.

\WSec{3}{149}{Entwickelungen für die Funktion $\log\eta(\omega)$.}{Entwickelungen für die Funktion log η(ω).}
Betrachten wir die Summe
\Weq{e-3-149-1}{1}{U=\sum\limits^{x,y}\frac{1}{(x+\omega y)^{2s}},}
erstreckt über alle $x$, $y$ mit Ausnahme der Kombination $0$, $0$.

Indem man die Glieder mit $y=0$ absondert, kann man
dafür setzen:
\Weq{e-3-149-2}{2}{U=2\sum\limits_{1,\,\infty}^{x}\frac{1}{x^{2s}}+2\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(x+\omega y)^{2s}};}
sodann ist
\[\Folio{3}{560}\begin{aligned}
\frac{\Gamma(2s)}{[-2\pi i(x+\omega y)]^{2s}} &= \int_0^\infty e^{2\pi i(x+y\omega)\xi}\xi^{2s-1}\,d\xi,\\
&= \int_0^1 e^{2\pi i x\xi}\sum\limits_{0,\,\infty}^{n} e^{2\pi i y\omega(\xi+n)}(\xi+n)^{2s-1}\,d\xi.
\end{aligned}\]

Summiert man nun nach $x$ und wendet die Fouriersche Reihe an:
\[\sum\limits^{x} \int_0^1 e^{2\pi i x\xi} f(\xi)\,d\xi = \tfrac{1}{2}[f(0)+f(1)],\]
so folgt:
\[\frac{\Gamma(2s)}{(-2\pi i)^{2s}} \sum\limits_{-\infty,\,\infty}^{x} \frac{1}{(x+\omega y)^{2s}} = \sum\limits_{1,\,\infty}^{n} e^{2\pi i y\omega n}\,n^{2s-1},\]
und durch Summation nach $y$:
\[\begin{aligned}
\frac{\Gamma(2s)}{(-2\pi i)^{2s}} \sum\limits_{1,\,\infty}^{y} \sum\limits_{-\infty,\,\infty}^{x} \frac{1}{(x+\omega y)^{2s}} &= \sum\limits_{1,\,\infty}^{n} \frac{e^{2\pi i\omega n}}{1-e^{2\pi i\omega n}}\,n^{2s-1}\\
&= -\frac{1}{2\pi i}\sum\limits_{1,\,\infty}^{n} \frac{d\log(1-e^{2\pi i\omega n})}{d\omega}\,n^{2s-2}.
\end{aligned}\]

Hiernach bekommen wir durch den Grenzübergang mit Rücksicht auf die Definition der Funktion $\eta(\omega)$ [\Go{\Here-e-3-24-8}{\S\,24, (8)}]:
\[\Lim\limits_{s=1}\sum\limits_{1,\,\infty}^{y} \sum\limits^{x} \frac{1}{(x+\omega y)^{2s}} = -2\pi i\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi^2}{6}.\]

Ferner ist
\[\Lim\sum \frac{1}{x^{2s}} = \frac{\pi^2}{6},\]
und demnach folgt \Go{\Here-e-3-149-1}{(1)} und \Go{\Here-e-3-149-2}{(2)}\Sic{3x815}:
\Weq{}{3}{\Lim\limits_{s=1}\sum\limits^{x,y} \frac{1}{(x+\omega y)^{2s}} = -4\pi i\,\frac{d\log\eta(\omega)}{d\omega}}
[zu summieren, wie zu \Go{\Here-e-3-149-1}{(1)} angegeben]. Wollte man hier unter dem Summenzeichen zur Grenze übergehen, so würde man erhalten:
\Weq{e-3-149-4}{4}{-4\pi i\,\frac{d\log\eta(\omega)}{d\omega} = \sum\limits^{x,y} \frac{1}{(x+\omega y)^2},}
dann aber würde man eine nur bedingt konvergente Summe haben, und es müßte eine genaue Art des Grenzüberganges festgestellt werden. Man müßte in der $xy$-Ebene eine geschlossene Kurve annehmen, innerhalb deren die Punkte $x, y$ liegen, und dann diese Kurve ins Unendliche hinausrücken lassen. Der Wert der Summe wird von der Beschaffenheit dieser Kurve abhängen. Vielleicht ergibt sich dafür die Ellipse $|x+\omega y| = n$. An sich hat die Formel \Go{\Here-e-3-149-4}{(4)} keinen Sinn.

\UnitStart{c-3-23}{3}{Abschnitt 23. Der Teilungskörper.}{Band III, Abschnitt 23}
\NextFolio{3}{561}\BookHead{Viertes Buch.}{Klassenkörper.}
\NextFolio{3}{563}\ChapterHead{Dreiundzwanzigster Abschnitt.}{Der Teilungskörper.}
\WSec{3}{150}{Die homogenen Weierstrassschen Funktionen.}{Die homogenen Weierstrassschen Funktionen.}
Wir waren in \Go{\Here-s-3-114}{\S\,114} von der Frage ausgegangen, unter welchen
Voraussetzungen eine doppelt periodische Funktion $\varphi(u)$ mit den
Perioden $\omega_1, \omega_2$ eine Multiplikation $\varphi(\mu u)$
gestattet, d.\,h. unter welchen Umständen $\mu\omega_1, \mu\omega_2$
sich linear und ganzzahlig durch $\omega_1, \omega_2$ ausdrücken
lassen, und waren zu dem Resultat gelangt, daß dies bei
veränderlichem $\omega_1, \omega_2$ nur möglich ist, wenn $\mu$ eine
ganze rationale Zahl ist, und daß nur, wenn
\Weq{e-3-150-1}{1}{\omega = \frac{\omega_2}{\omega_1}}
eine imaginäre quadratische Irrationalzahl ist, auch $\mu$ eine
komplexe Zahl desselben Körpers wie $\omega$ sein kann. Es kommt
jetzt darauf an, die aus dieser Annahme folgenden Formeln der
komplexen Multiplikation etwas genauer zu erforschen.

Wir wollen zunächst, als das formal einfachere, die komplexe
Multiplikation der Weierstrassschen elliptischen Funktion $\wp(u)$
untersuchen, müssen dann aber auch noch die komplexe Multiplikation
der Jacobischen elliptischen Funktionen in Betracht ziehen.

In den \Go{\Here-e-3-37-8}{\S\,37, (8)}, \Go{\Here-e-3-46-13}{\S\,46, (13)} haben wir die Formeln für die
Homogeneität der Funktionen $\sigma(u)$, $\wp(u)$ und der
Invarianten $g_2, g_3, 16\,G = g_2^3 - 27\,g_3^2$ abgeleitet, die wir
hier noch einmal zusammenstellen:
\Weq{}{2}{\begin{aligned}
\sigma(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda\ \sigma(u, \omega_1, \omega_2), \\
\wp(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-2}\, \wp(u, \omega_1, \omega_2), \\
g_2(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-4}\, g_2(\omega_1, \omega_2), \\
g_3(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-6}\, g_3(\omega_1, \omega_2), \\
G(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-12}\, G(\omega_1, \omega_2),
\end{aligned}}
\NFolio{3}{564}und die Funktionen \Go{\Here-e-3-46-12}{\S\,46, (12)}, \Go{\Here-e-3-46-15}{(15)}, \Go{\Here-e-3-46-16}{(16)}:
\Weq{e-3-150-3}{3}{\begin{aligned}
\frac{4\cdot 27\,g_2^3}{G} &= j(\omega), \\
\frac{4\cdot 27\cdot 27\,g_3^2}{G} &= j(\omega) - 27\cdot 64, \\
\omega_1^{12}\,G &= 2^8\,\pi^{12}\,\eta(\omega)^{24}
\end{aligned}}
hängen von dem Verhältnis \Go{\Here-e-3-150-1}{(1)} ab.

In \Go{\Here-e-3-54-4}{\S\,54, (4)}, \Go{\Here-e-3-54-5}{(5)} sind noch die eindeutigen Funktionen von $\omega$:
\Weq{}{4}{\begin{aligned}
\gamma_2(\omega) &= \sqrt[3]{j(\omega)} = \frac{f(\omega)^{24} - 16}{f(\omega)^8}, \\
\gamma_3(\omega) &= \sqrt{j(\omega) - 27\cdot 64} = \frac{[f(\omega)^{24} + 8]\,[f_1(\omega)^8 - f_2(\omega)^8]}{f(\omega)^8}
\end{aligned}}
definiert.

Aus der letzten Gleichung \Go{\Here-e-3-150-3}{(3)} erkennt man [etwa aus der Entwickelung
von $\eta(\omega)$, \Go{\Here-e-3-24-8}{\S\,24, (8)}], daß $G$ nicht verschwinden kann,
solange $\omega$ einen positiv imaginären Bestandteil hat, und
folglich können auch $g_2, g_3$ nicht beide zugleich verschwinden.

Aus den Reihenentwickelungen des \Go{\Here-s-3-56}{\S\,56} ergibt sich:
\Weq{e-3-150-5}{5}{\begin{aligned}
\sigma(u) &= \sum\limits^{m,n} a_{m,n}\left(\tfrac{1}{2}g_2\right)^m (2g_3)^n \frac{u^{2\nu+1}}{(2\nu+1)!}, \\
\nu &= 2m + 3n,
\end{aligned}}
worin die rationalen Koeffizienten $a_{m,n}$ nur Potenzen von 3 im
Nenner haben können (nach Schwarz-Weierstrass sind es ganze Zahlen,
worauf es hier aber nicht ankommt).

Ebenso ist
\Weq{e-3-150-6}{6}{\wp(u) = \sum b_{m,n}\left(\tfrac{1}{2}g_2\right)^m (2g_3)^n \frac{u^{2\nu-2}}{(2\nu+1)!}}
mit rationalen Koeffizienten $b_{m,n}$. Um Funktionen von zwei
Variablen zu erhalten, machen wir folgende Substitution:

Wenn von den beiden Invarianten $g_2, g_3$ keine verschwindet, so
setzen wir:
\Weq{e-3-150-7}{7}{u = \sqrt{\frac{g_2 g_3}{G}}\, w,}
also
\[g_2^m g_3^n u^{2\nu+1} = \left(\frac{g_2^3}{G}\right)^{m+n} \left(\frac{g_2^2}{G}\right)^{m+2n} \sqrt{\frac{g_2 g_3}{G}}\, w^{2\nu+1},
\Sic{3x816}\]
und dadurch ergibt sich aus \Go{\Here-e-3-150-5}{(5)}:
\Weq{e-3-150-8}{8}{\sqrt{\frac{G}{g_2 g_3}}\, \sigma(u) = \sum A_{m,n}\, j^{m+n} (j - 27\cdot 64)^{m+2n} \frac{w^{2\nu+1}}{(2\nu+1)!}}
\NFolio{3}{565}worin die $A_{m,n}$ rationale Zahlen sind, die im Nenner nur Potenzen
von 2 und von 3 enthalten können.

In gleicher Weise ergibt sich aus der Reihenentwickelung \Go{\Here-e-3-150-6}{(6)} für
die $\wp$-Funktion:
\Weq{e-3-150-9}{9}{\frac{g_2 g_3}{G}\, \wp(u) = \sum\limits^{m,n} B_{m,n}\, j^{m+n} (j - 27\cdot 64)^{m+2n} \frac{w^{2\nu-2}}{(2\nu+1)!},}
worin die $B_{m,n}$ rationale Zahlkoeffizienten sind. Daß auch sie
nur Potenzen von 2 und 3 im Nenner haben, machen die ersten Fälle
wahrscheinlich, kommt aber für uns jetzt nicht in Betracht.

Ist $g_2$ oder $g_3$ gleich Null, so ist die Substitution \Go{\Here-e-3-150-7}{(7)} nicht
brauchbar. Ist zunächst
\[g_3 = 0,\]
so fallen in den Reihen für $\sigma(u)$ und $\wp(u)$ die Glieder
weg, in denen $n$ positiv ist. Es ist dann
\[\sigma(u) = \sum a_{m,0}\, g_2^m\, \frac{u^{4m+1}}{(4m+1)!},\]
\[\Tight \wp(u) = \sum b_{m,0}\, g_2^m\, \frac{u^{4m-2}}{(2m+1)!}.
\Sic{3x817}\]

Wir setzen dann
\Weq{e-3-150-10}{10}{u = g_2^{-\frac{1}{4}}\, w}
und erhalten
\Weq{e-3-150-11}{11}{\begin{aligned}
g_2^{\frac{1}{4}}\, \sigma(u) &= \sum\limits^{m} A_m\, \frac{w^{4m+1}}{(4m+1)!}, \\
g_2^{-\frac{1}{2}}\, \wp(u) &= \sum\limits^{m} B_m\, \frac{w^{4m-2}}{(4m+1)!},
\end{aligned}}
wenn $A_m, B_m$ wieder rationale Zahlen sind.

Ist endlich
\[g_2 = 0,\]
so setzen wir
\Weq{e-3-150-12}{12}{u = g_3^{-\frac{1}{6}}\, w,}
und erhalten
\Weq{e-3-150-13}{13}{\begin{aligned}
g_3^{\frac{1}{6}}\, \sigma(u) &= \sum\limits^{n} A_n\, \frac{w^{6n+1}}{(6n+1)!}, \\
g_3^{-\frac{1}{3}}\, \wp(u) &= \sum\limits^{n} B_n\, \frac{w^{6n-2}}{(6n+1)!}.
\end{aligned}}

In den Entwickelungen \Go{\Here-e-3-150-8}{(8)}, \Go{\Here-e-3-150-9}{(9)}, \Go{\Here-e-3-150-11}{(11)}, \Go{\Here-e-3-150-13}{(13)} ist
\Weq{}{14}{A_{00} = 1, \quad B_{00} = 1, \quad A_0 = 1, \quad B_0 = 1.}

\NextFolio{3}{566}\WSec{3}{151}{Die komplexe Multiplikation der Funktion $\wp(u)$.}{Die komplexe Multiplikation der Funktion ℘(u).}
Wir nehmen jetzt an, die Perioden $\omega_1$, $\omega_2$ der Funktion $\wp(u)$ genügen einer quadratischen Gleichung
\Weq{e-3-151-1}{1}{A\omega_2^2 + B\omega_2\omega_1 + C\omega_1^2 = 0,}
in der $A$, $B$, $C$ ganze rationale Zahlen ohne gemeinschaftlichen Teiler sind. Es sei $A$ positiv, und die Diskriminante der quadratischen Form $(A, B, C)$
\Weq{}{2}{B^2 - 4AC = \Delta}
sei eine \emph{negative Stammdiskriminante}, d.\,h. es enthalte $\Delta$ keinen quadratischen Faktor, nach dessen Absonderung eine Diskriminante übrig bleibt (\Go{\Here-s-3-84}{\S\,84}).

Setzen wir
\Weq{}{3}{\omega = \dfrac{\omega_2}{\omega_1},}
so folgt aus \Go{\Here-e-3-151-1}{(1)}:
\Weq{e-3-151-4}{4}{2A\omega = -B + \sqrt{\Delta},}
und wenn wir $\sqrt{\Delta}$ positiv imaginär annehmen, so erhält $\omega$ einen positiv imaginären Teil und kann als Modul einer $\vartheta$-Funktion dienen. $\Delta$ ist die Grundzahl eines imaginären quadratischen Körpers, den wir mit $\Omega$ bezeichnen\footnote{Die Annahme, daß $\Delta$ Stammdiskriminante sei, ist hier zur Vereinfachung gemacht. In meiner Abhandlung „Über Zahlgruppen in algebraischen Körpern“ (Mathematische Annalen, Bd. L) ist diese Annahme nicht gemacht. Man erhält dann allgemeinere Körper, die zu den Ordnungen gehören, wie in \Go{\Here-s-3-124}{\S\,124}.}.

Durch die singuläre Invariante $j(\omega)$ wird der Klassenkörper $\mathfrak{K}(\Delta)$ bestimmt, dessen Relativgrad in bezug auf $\Omega$ gleich der Klassenzahl der Diskriminante $\Delta$ ist. Die ganzen Zahlen des quadratischen Körpers $\Omega = \mathfrak{R}(\sqrt{\Delta})$ sind von der Form:
\Weq{e-3-151-5}{5}{\mu = \dfrac{x + y\sqrt{\Delta}}{2},}
worin $x$ und $y$ ganze rationale Zahlen sind, die der Bedingung
\[x \equiv By \pmod{2}\]
genügen. Zu der durch \Go{\Here-e-3-151-5}{(5)} definierten Zahl $\mu$ bestimmen wir vier ganze rationale Zahlen $a$, $b$, $c$, $\partial$:
\Weq{e-3-151-6}{6}{\begin{aligned} a &= \dfrac{x+By}{2}, & b &= Ay, \\ c &= -Cy, & \partial &= \dfrac{x-By}{2}, \end{aligned}}
\NFolio{3}{567}woraus:
\Weq{}{7}{a\partial - bc = \dfrac{x^2 - \Delta y^2}{4} = \mu\mu' = m,}
wenn
\Weq{}{8}{\mu' = \dfrac{x - y\sqrt{\Delta}}{2}}
die zu $\mu$ konjugierte Zahl des Körpers $\Omega$ ist.

Nehmen wir $y$ von Null verschieden, so folgt aus \Go{\Here-e-3-151-1}{(1)} durch Multiplikation mit $y$:
\[b\omega_2^2 + (a-\partial)\omega_2\omega_1 - c\omega_1^2 = 0,\]
und dafür kann man auch schreiben:
\[(a\omega_1 + b\omega_2)\omega_2 = (c\omega_1 + \partial\omega_2)\omega_1\]
oder
\Weq{}{9}{\omega = \dfrac{c + \partial\omega}{a + b\omega}.}

Nach \Go{\Here-e-3-151-4}{(4)} und \Go{\Here-e-3-151-5}{(5)} folgt aus \Go{\Here-e-3-151-6}{(6)}:
\Weq{}{10}{\begin{aligned} a + b\omega &= \dfrac{x + (2A\omega+B)y}{2} = \mu, \\ c + \partial\omega &= \mu\omega, \end{aligned}}
oder in homogener Form:
\Weq{e-3-151-11}{11}{\begin{aligned} \mu\omega_1 &= a\omega_1 + b\omega_2, \\ \mu\omega_2 &= c\omega_1 + \partial\omega_2, \end{aligned}}
und durch Auflösung dieser linearen Gleichungen:
\Weq{}{12}{\begin{aligned} \mu'\omega_1 &= \phantom{-}\partial\omega_1 - b\omega_2, \\ \mu'\omega_2 &= -c\omega_1 + a\omega_2. \end{aligned}}

Daraus ergibt sich, daß $\wp(\mu u)$ eine doppelt-periodische Funktion mit den Perioden $\omega_1$, $\omega_2$ ist, und da sie außerdem eine gerade Funktion von $u$ ist, so läßt sie sich rational durch $\wp(u)$ darstellen (\Go{\Here-s-3-21}{\S\,21}). Wenn wir also mit $R$ und $P$ ganze rationale Funktionen von $\wp(u)$ ohne gemeinschaftlichen Teiler bezeichnen, so ist
\Weq{}{13}{\wp(\mu u) = \dfrac{R}{P}.}

Da der Quotient $\wp(\mu u):\wp(u)$ für $u=0$, d.\,h. für $\wp(u)=\infty$, endlich bleibt, so ist der Grad von $R$ um eine Einheit höher als der Grad des Nenners.

\NextFolio{3}{568}\WSec{3}{152}{Die Pole der Funktion $\wp(\mu u)$.}{Die Pole der Funktion ℘(μ u).}
Um den Grad der Funktionen $R$ und $P$ festzustellen, müssen wir die Nullstellen von $P$, also die Unendlichkeitsstellen von $\wp(\mu u)$, abzählen, die nicht zugleich Unendlichkeitsstellen von $\wp(u)$ sind. Es wird aber $\wp(\mu u):\wp(u)$ dann und nur dann unendlich, wenn
\Weq{}{1}{u = \dfrac{h_1\omega_1 + h_2\omega_2}{\mu}}
wird, wenn $h_1$, $h_2$ ganze Zahlen sind, wenn $h_1\omega_1 + h_2\omega_2$, aber nicht $(h_1\omega_1+h_2\omega_2):\mu$ eine Periode ist. Setzen wir also
\Weq{}{2}{\wp(\mu u) = \dfrac{R_\mu[\wp(u)]}{P_\mu[\wp(u)]},}
und bezeichnen mit $g$ die Wurzeln von $P_\mu(x)$, so ist
\Weq{e-3-152-3}{3}{g = \wp\left(\dfrac{h_1\omega_1+h_2\omega_2}{\mu}\right).}

Die Zahl $g$ ändert sich nicht, wenn $h_1$ und $h_2$ um Vielfache von $m=\mu\mu'$ geändert werden, weil dadurch nach \Go{\Here-e-3-151-11}{(11), \S\,151} das Argument der $\wp$-Funktionen um eine Periode geändert wird.

Da die Funktionen $\wp(u)$ und $\wp(\mu u)$ nicht geändert werden, wenn wir die Periode $\omega_1$, $\omega_2$ einer linearen Transformation mit der Determinante 1 unterwerfen, so beschränken wir die Allgemeinheit nicht, wenn wir annehmen, $A$ sei relativ prim zu $m$ und wegen der Periodizität von $\wp(u)$ können wir daher auch setzen:
\[g = \wp\left(\dfrac{h_1\omega_1+h_2 A\omega_2}{\mu}\right).\]

Wegen der Homogenität von $\wp(u)$ können wir nun $\omega_1=1$, $\omega_2=\omega$ setzen und erhalten nach \Go{\Here-e-3-151-4}{\S\,151, (4)}:
\[A\omega = \dfrac{-B+\sqrt{\Delta}}{2},\]
und demnach ist
\Weq{e-3-152-4}{4}{h_1\omega_1 + h_2 A\omega_2 = h_1 + h_2\left(\dfrac{-B+\sqrt{\Delta}}{2}\right).}
Wenn wir daher
\[h_1 + h_2\dfrac{-B+\sqrt{\Delta}}{2} = \nu\]
setzen, so ergibt sich aus \Go{\Here-e-3-152-3}{(3)}:
\Weq{}{5}{g = \wp\left(\dfrac{\nu}{\mu}\right),}
\NFolio{3}{569}worin $\nu$ ebenso wie $\mu$ eine ganze Zahl des Körpers $\Omega$ ist, \emph{die nicht durch $\mu$ teilbar} ist.

Ist diese Bedingung erfüllt, so ist $g$ eine Wurzel von $P_\mu(x)$. Weil aber $\wp(\mu u)$ in der $u$-Ebene für $u\equiv 0\ (\mathrm{modd}.\ \omega_1,\omega_2)$ unendlich in der zweiten Ordnung wird, so ist $P_\mu(x)$ durch $(x-g)^2$ teilbar, es sei denn, daß
\[\wp(u) - g\]
für $u=\nu:\mu$ selbst in der zweiten Ordnung verschwindet; dies tritt wegen \Go{\Here-e-3-46-18}{\S\,46, (18)} dann ein, wenn
\[\wp'\left(\dfrac{\nu}{\mu}\right) = 0\]
ist, also wenn $\nu:\mu$ eine halbe Periode ist, und also
\Weq{e-3-152-6}{6}{g = e_1, e_2, e_3}
wird.

1. \emph{Nach \Go{\Here-e-3-152-4}{(4)} ist, wenn $\omega_1=1$, $\omega_2=\omega$ gesetzt ist, jede ganze Zahl des Körpers $\Omega$ eine Periode von $\wp(u)$. Dies gilt nicht umgekehrt; da aber $A\omega$ eine ganze Zahl in $\Omega$ ist, so muß jede Periode durch Multiplikation mit $A$ in eine ganze Zahl verwandelt werden.}

Daraus folgt, daß zwei Werte
\[g = \wp\left(\dfrac{\nu}{\mu}\right), \qquad g' = \wp\left(\dfrac{\nu'}{\mu}\right)\]
dann und nur dann einander gleich sind, wenn
\[\nu \equiv \pm \nu' \pmod{\mu}\]
ist. Denn ist $g=g'$, so muß entweder
\[\dfrac{\nu+\nu'}{\mu} \quad \text{oder} \quad \dfrac{\nu-\nu'}{\mu}\]
durch Multiplikation mit $A$ in eine ganze Zahl verwandelt werden. $A$ ist aber relativ prim zu $\mu$, und folglich muß eine dieser beiden Zahlen selbst ganz sein. Die Anzahl der inkongruenten Werte von $\nu$ ist aber gleich $N(\mu) = m$ (Bd.~II, \Go{\Here-s-2-148}{\S\,165}).

Lassen wir also $\nu$ ein volles Restsystem nach dem Modul $\mu$ mit Ausschluß der Null durchlaufen, so bekommen wir jeden Wert von $g$ zweimal, außer wenn
\Weq{e-3-152-7}{7}{2\nu \equiv 0 \pmod{\mu},}
und in diesem Falle ist $\wp\left(\dfrac{\nu}{\mu}\right)$ einer der Werte $e$. Daraus folgt:
\Weq{}{8}{\Folio{3}{570}P_\mu(x) = \prod\left[x - \wp\left(\frac{\nu}{\mu}\right)\right],}
und $P_\mu(x)$ ist vom Grade $m - 1$.

In dem Produkt $P_\mu(x)$ kommt jeder Faktor $x - g$ zweimal vor, außer wenn $g$ einem der $e$ gleich ist, wenn also die Kongruenz \Go{\Here-e-3-152-7}{(7)} für ein von Null verschiedenes $\nu$ erfüllt werden kann.

1) Wenn $\mu$ relativ prim zu 2 ist, also wenn $m$ \emph{ungerade} ist, so hat die Kongruenz \Go{\Here-e-3-152-7}{(7)} nur die Wurzel $\nu = 0$. Dann ist $P_\mu(x)$ ein Quadrat, und wenn $S(x)$ eine Funktion vom Grade $\frac{1}{2}(m - 1)$ ist,
\Weq{e-3-152-9}{9}{P_\mu(x) = S^2, \quad m \equiv 1 \pmod{2}.}
Wenn $\mu$ mit 2 einen Teiler gemein hat, sind drei Fälle zu unterscheiden.

2) Wenn $\mu$ durch 2 teilbar ist, so muß $\nu$, wenn es der Kongruenz \Go{\Here-e-3-152-7}{(7)} genügen soll, ein Vielfaches von $\frac{1}{2}\mu$ sein, und da es drei von Null verschiedene nach dem Modul 2 inkongruente Zahlen in $\Omega$ gibt, so hat \Go{\Here-e-3-152-7}{(7)} drei Wurzeln. Es kommen also unter den $g$ die drei Werte $e_1, e_2, e_3$ vor, und wir haben:
\Weq{}{10}{P_\mu(x) = \wp'(u)^2 S^2, \quad m \equiv 0 \pmod{2},}
worin $S$ eine ganze Funktion vom Grade $\frac{1}{2}m - 2$ ist.

3) Wenn 2 im Körper $\Omega$ in zwei (gleiche oder verschiedene) Primideale zerfällt, also wenn $\Delta \equiv 0 \pmod{4}$ oder $\equiv 1 \pmod{8}$ ist, so kann $\mu$ durch einen dieser Primfaktoren teilbar sein, ohne durch 2 teilbar zu sein. Dann hat die Kongruenz \Go{\Here-e-3-152-7}{(7)} nur eine von Null verschiedene Wurzel und es kommt unter den Zahlen $g$ nur eine der drei Zahlen \Go{\Here-e-3-152-6}{(6)}, etwa $e$, vor. In diesem Falle ist
\Weq{e-3-152-11}{11}{P_u(x) = [\wp(u) - e]\, S^2,\Sic{3x818}}
worin $S$ eine Funktion vom Grade $\frac{1}{2}m - 1$ ist.

In bezug auf die beiden besonderen Fälle $g_3 = 0$ und $g_2 = 0$ ist noch folgendes zu bemerken.

4) Wenn $g_3 = 0$ ist, so ist $\Delta = -4$, $j(\omega) = 0$\Sic{3x819}, und es ergibt sich aus der Differentialgleichung \Go{\Here-e-3-46-18}{\S\,46, (18)}:
\[\wp'(u)^2 = 4\wp(u)^3 - g_2 \wp(u),\]
durch die mit Rücksicht auf das Anfangsglied der Entwickelung die $\wp$-Funktion eindeutig bestimmt ist.

\NFolio{3}{571}Ersetzt man dann $u$ durch $iu$, so folgt:
\[-[\wp'(iu)]^2 = 4\wp^3(iu) - g_2 \wp(iu),\]
und daraus:
\Weq{}{12}{\wp(iu) = -\wp(u).}

Die Größen $g$ sind also einander paarweise entgegengesetzt, eine der drei Größen $e_1, e_2, e_3$ ist gleich Null, die beiden anderen ebenfalls entgegengesetzt gleich. Daraus folgt, daß in den Formeln \Go{\Here-e-3-152-9}{(9)} bis \Go{\Here-e-3-152-11}{(11)} \emph{die Funktion $S$ in diesem Falle nur die geraden Potenzen von $\wp(u)$ enthalten kann.}

5) Ist $g_2 = 0$, so ist $\Delta = -3$, $j(\omega) = 64\cdot 27$\Sic{3x820}, und es ist, wenn mit $\varrho$ eine imaginäre dritte Einheitswurzel bezeichnet wird:
\Weq{e-3-152-13}{13}{\wp(u) = \varrho\, \wp(\varrho^2 u) = \varrho^2\, \wp(\varrho u),}
und die Wurzeln $g$ von $S$ ordnen sich zu dreien in der Weise:
\Weq{}{14}{g, \quad \varrho g, \quad \varrho^2 g.}

Unter diesen drei Werten sind nur dann zwei einander gleich, wenn sie alle drei verschwinden. Aus \Go{\Here-e-3-152-13}{(13)} aber ergibt sich, daß dies eintritt, wenn $u$ mit einem der Werte $\pm 1 : \sqrt{-3}$ kongruent wird. Denn für $\Delta = -3$ sind $1, \varrho, \varrho^2$ Perioden von $\wp(u)$, und da nun
\[\frac{\varrho - \varrho^2}{\sqrt{-3}} = 1\]
ist, so ist nach \Go{\Here-e-3-152-13}{(13)}:
\[\wp\left(\frac{\varrho}{\sqrt{-3}}\right) = \wp\left(\frac{\varrho^2}{\sqrt{-3}}\right) = 0,\]
und der Wert Null kommt also unter den $g$ dann und nur dann vor, wenn $m$ durch 3 teilbar ist.

Daraus folgt:

Ist $\Delta = -3$ und $m \equiv 0 \pmod{3}$, so ist $S : \wp(u)$ eine rationale Funktion von $\wp(u)^3$.

Ist $\Delta = -3$ und $m \equiv 1 \pmod{3}$, so ist $S$ selbst eine rationale Funktion von $\wp(u)^3$.

[Da $m$ die Form $\frac{1}{4}(x^2 + 3y^2)$ haben muß, so kann hier $m$ nicht $\equiv -1 \pmod{3}$ sein.]

\WSec{3}{153}{Die Funktion $\tau(u)$.}{Die Funktion τ(u).}
Wir führen nun nach \Go{\Here-e-3-150-6}{\S\,150 (6)}, \Go{\Here-e-3-150-8}{(8)}, \Go{\Here-e-3-150-9}{(9)}, \Go{\Here-e-3-150-10}{(10)}, \Go{\Here-e-3-150-12}{(12)}, \Go{\Here-e-3-150-13}{(13)} eine Funktion $\tau = \tau(u)$ ein, die nur von zwei Argumenten $w, \omega$ abhängt, indem wir setzen:
\Weq{e-3-153-1}{1}{\Folio{3}{572}\begin{aligned}
&\text{a)} \quad \tau(u) = \frac{g_2 g_3}{G} \wp(u), \quad \text{im allgemeinen,} \\
&\text{b)} \quad \phantom{\tau(u)} = \frac{\wp(u)^2}{g_2}, \quad \text{wenn } g_3 = 0, \\
&\text{c)} \quad \phantom{\tau(u)} = \frac{\wp(u)^3}{g_3}, \quad \text{wenn } g_2 = 0.
\end{aligned}}

Und wenn dann $\mu$ wie oben eine ganze Zahl des Körpers $\Omega$ ist, so können wir in allen drei Fällen setzen:
\Weq{e-3-153-2}{2}{\tau(\mu u) = \frac{\Psi(\tau)}{\Phi(\tau)},}
worin $\Phi, \Psi$ ganze Funktionen\Sic{3x821} von $\tau$ sind, die bis auf konstante Faktoren im Falle \Go{\Here-e-3-153-1}{(1)} a) mit $R, P$ \Go{\Here-s-3-152}{des vorigen Paragraphen} übereinstimmen, in den Fällen \Go{\Here-e-3-153-1}{(1)} b) und \Go{\Here-e-3-153-1}{(1)} c) daraus durch Erhebung ins Quadrat oder in den Kubus hervorgehen [\Go{\Here-s-3-152}{\S\,152}, 4), 5)].

Wir richten den Bruch \Go{\Here-e-3-153-2}{(2)} so ein, daß die höchste Potenz von $\tau$ im Nenner $\Phi$ den Koeffizienten 1 hat. Die übrigen Koeffizienten von $\Phi$ sind dann rational zusammengesetzt aus Größen der Form
\[\tau\left(\frac{\nu}{\mu}\right) = \tau\left(\frac{\nu \mu'}{m}\right),\]
und da $\nu\mu'$ eine Periode von $\tau$ ist, so gehören diese Größen zu den Wurzeln der Teilungsgleichung der Perioden, und sind daher, da der Modul der entsprechenden elliptischen Funktionen eine algebraische Zahl ist, selbst algebraische Zahlen (\Go{\Here-s-3-58}{\S\,58}, \Go{\Here-s-3-61}{\S\,61}).

Daraus folgt:

2. \emph{Die Koeffizienten in $\Phi(\tau)$ sind algebraische Zahlen.}

Wir erweitern den Bruch $\Psi : \Phi$ durch Multiplikation von Zähler und Nenner mit dem Produkt der konjugierten Werte $\Phi', \Phi'', \Phi''', \ldots$ und erhalten:
\Weq{}{3}{\tau(\mu u) = \frac{Z}{N},}
worin nun $Z$ und $N$ ganze Funktionen von $\tau$ sind, die einen gemeinsamen Teiler enthalten können, wobei jedoch $N$ rationale Zahlenkoeffizienten hat.

\NFolio{3}{573}Nach \Go{\Here-e-3-150-8}{\S\,150, (8)}, \Go{\Here-e-3-150-10}{(10)}, \Go{\Here-e-3-150-13}{(13)} beginnt die Entwickelung von $\tau(u)$ nach steigenden Potenzen von $u$ mit einer negativen Potenz von $u$. Wir ordnen in der Gleichung
\Weq{}{4}{\tau(\mu u)\, N = Z}
die Funktion $Z$ nach fallenden Potenzen von $\tau$, entwickeln beide Seiten nach steigenden Potenzen von $u$ und vergleichen die Koeffizienten gleich hoher Potenzen von $u$. Dann bekommen wir für die Bestimmung der Koeffizienten von $Z$ eine Reihe linearer Gleichungen, deren jede folgende nur einen neuen dieser Koeffizienten enthält, und daraus können diese Koeffizienten successive rational berechnet werden. Beachtet man nun die Form der Entwickelungen des \Go{\Here-s-3-150}{\S\,150}, so ergibt sich, daß die Koeffizienten von $Z$ rationale Funktionen von $j(\omega)$ und $\sqrt{\Delta}$ sind.

Befreit man nach dem Euklidischen Algorithmus $N$ und $Z$ von gemeinschaftlichen Faktoren, so kommt man zu den Funktionen $\Psi, \Phi$ zurück, und es ergibt sich, wenn wir unter dem \emph{Klassenkörper} den Inbegriff der rationalen Funktionen von $\sqrt{\Delta}$ und $j(\omega)$ verstehen:

3. \emph{Die Koeffizienten der Funktionen $\Phi(\tau)$, $\Psi(\tau)$ in \Go{\Here-e-3-153-2}{(2)} gehören dem Klassenkörper an.}

\WSec{3}{154}{Der Teilungskörper.}{Der Teilungskörper.}
Wenn wir (durch rationale Rechnung) die Funktion $\Phi(x)$ von allen mehrfach darin vorkommenden Faktoren befreien, so bleibt eine ganze Funktion $T_\mu(x)$ von $x$ übrig, deren Koeffizienten dem Klassenkörper angehören, und die Wurzeln von $T_\mu(x)$ sind sämtliche voneinander verschiedene unter den Größen
\Weq{}{1}{\tau\left(\frac{\nu}{\mu}\right).}

Zwei dieser Größen
\[\tau\left(\frac{\nu}{\mu}\right), \quad \tau\left(\frac{\nu'}{\mu}\right)\]
sind einander gleich,
\[\begin{array}{rl}
\text{im Falle (1) a), wenn } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu}, \\
\text{(1) b), wenn } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu} \equiv \pm i\dfrac{\nu'}{\mu}, \\
\text{(1) c), wenn } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu}, \quad \pm\varrho\dfrac{\nu'}{\mu}, \quad \pm\varrho^2\dfrac{\nu'}{\mu},
\end{array}
\Sic{3x822}\]
\NFolio{3}{574}worin die Kongruenz auf die Perioden bezogen wird, also (\Go{\Here-s-3-152}{\S\,152}, 1.)
\Weq{e-3-154-2}{2}{\begin{array}{rll}
\text{im Falle a),} & \text{wenn } \nu \equiv \pm\nu', & \\
\text{b),} & \text{wenn } \nu \equiv \pm\nu', \ \pm i\nu' & \pmod{\mu}, \\
\text{c),} & \text{wenn } \nu \equiv \pm\nu', \ \pm\varrho\nu', \ \pm\varrho^2\nu'. &
\end{array}}

Es seien jetzt
\Weq{e-3-154-3}{3}{\mu = \mathfrak{a}\,\mathfrak{m}, \quad \mu_1 = \mathfrak{a}_1\,\mathfrak{m}}
zwei ganze Zahlen mit dem größten gemeinschaftlichen Idealteiler $\mathfrak{m}$ im Körper $\Omega$. Dann haben $T_\mu$ und $T_{\mu_1}$ einen gemeinsamen Linearteiler, wenn
\Weq{}{4}{\tau\left(\frac{\nu}{\mu}\right) = \tau\left(\frac{\nu_1}{\mu_1}\right),}
und dies findet nach \Go{\Here-e-3-154-2}{(2)} dann und nur dann statt, wenn
\Weq{e-3-154-5}{5}{\mu\nu_1 \equiv \varepsilon\mu_1\nu \pmod{\mu\mu_1},}
worin $\varepsilon$ eine \emph{Einheit des Körpers} $\Omega$ ist, also $\varepsilon = \pm 1$ im allgemeinen, $\varepsilon = \pm 1, \pm i$, wenn $\Delta = -4$, und $\varepsilon = \pm 1,\Br  \pm\varrho,\Br  \pm\varrho^2$, wenn $\Delta = -3$ ist. Aus \Go{\Here-e-3-154-5}{(5)} folgt aber, daß $\nu$ durch $\mathfrak{a}$ und $\nu_1$ durch $\mathfrak{a}_1$ teilbar sein muß.

Denken wir uns $\nu$ gegeben und $\nu_1$ gesucht, so ist die Kongruenz \Go{\Here-e-3-154-5}{(5)} nur möglich, wenn $\mu_1\nu$ durch $\mu$ teilbar ist, und da $\mathfrak{a}$ und $\mathfrak{a}_1$ relativ prim sind, so muß $\nu$ durch $\mathfrak{a}$ teilbar sein. Ist $\alpha$ eine durch $\mathfrak{a}$ teilbare ganze Zahl in $\Omega$, so beschaffen, daß $\alpha : \mathfrak{a}$ relativ prim zu $\mathfrak{m}$ ist, so können wir demnach
\Weq{}{6}{\nu \equiv \alpha\xi \pmod{\mu}}
setzen (Bd.~II, \Go{\Here-s-2-149}{\S\,166}, 7.) und erhalten die sämtlichen voneinander verschiedenen Werte $\tau\left(\dfrac{\nu}{\mu}\right)$, und jeden zwei-, vier- oder sechsmal, wenn wir $\xi$ ein volles Restsystem nach dem Modul $\mathfrak{m}$ durchlaufen lassen (mit Ausschluß der Null). Man erhält dann die sämtlichen gemeinsamen Wurzeln von $T_\mu$ und $T_{\mu_1}$ in der Form
\Weq{e-3-154-7}{7}{\tau_\xi = \tau\left(\frac{\alpha\xi}{\mu}\right).}

Der größte gemeinschaftliche Teiler $D_{\mathfrak m}$ von $T_\mu$ und $T_{\mu_1}$ hat also alle die Größen \Go{\Here-e-3-154-7}{(7)} zu Wurzeln. Aus $D_{\mathfrak m}$ läßt sich noch auf rationalem Wege ein Teiler $T_{\mathfrak m}$ absondern, der nur die unter den Größen \Go{\Here-e-3-154-7}{(7)} zu Wurzeln hat, in denen $\xi$ relativ prim zu $\mathfrak{m}$ ist, wenn man $D_{\mathfrak m}$ von allen Faktoren befreit, die es mit einem $D_{\mathfrak m'}$ gemein hat, wenn $\mathfrak{m}'$ ein Teiler von $\mathfrak{m}$ ist. Da in dieser
\NFolio{3}{575}Betrachtung in \Go{\Here-e-3-154-3}{(3)} $\mathfrak{m}$ jedes beliebige Ideal in $\Omega$ bedeuten kann, so kommen wir zu folgendem \emph{Hauptsatz}:

4. \emph{Ist $\mathfrak{m}$ ein beliebiges Ideal des Körpers $\Omega$, so existiert eine Funktion $T_{\mathfrak m}$ in $\Omega$\Sic{3x823}, deren Wurzeln die voneinander verschiedenen der Zahlen $\tau_\xi$ sind, wenn $\xi$ ein System inkongruenter, zu $\mathfrak{m}$ teilerfremder Zahlen durchläuft.}

Um den Grad der Funktion $T_{\mathfrak m}$ zu bestimmen, bemerken wir, daß zwei Größen $\tau_\xi, \tau_{\xi'}$ nur dann einander gleich sind, wenn
\Weq{}{8}{\xi \equiv \varepsilon\xi' \pmod{\mathfrak{m}}}
ist. Es werden also so viele von den $\tau_\xi$ einander gleich, als es modulo $\mathfrak{m}$ inkongruente Einheiten gibt; das sind im allgemeinen zwei, für $\Delta = -4$ sind es vier und für $\Delta = -3$ sind es sechs. Diese Zahlen verringern sich aber wiederum, wenn verschiedene der Einheiten $\varepsilon$ nach dem Modul $\mathfrak{m}$ kongruent sind, wenn also $1 - \varepsilon$ durch $\mathfrak{m}$ teilbar ist. Das kann aber nur vorkommen, wenn $\mathfrak{m}$ ein Teiler von 2 oder von 3 ist. Also:

5. \emph{Der Grad der Funktion $T_{\mathfrak m}$ ist gleich der Anzahl $\psi(\mathfrak{m})$} (Bd.~II, \S\,168) \emph{der nach dem Modul $\mathfrak{m}$ inkongruenten, zu $\mathfrak{m}$ teilerfremden Zahlen in $\Omega$, geteilt durch die Anzahl der nach $\mathfrak{m}$ inkongruenten Einheiten in $\Omega$.}

Die Wurzeln der Funktion $T_{\mathfrak m}$ bestimmen einen algebraischen Körper $\mathfrak{T}_{\mathfrak m}$ über dem Klassenkörper, dessen relativer Grad höchstens gleich dem Grade von $T_{\mathfrak m}$ ist, und beide Grade sind gleich, wenn $T_{\mathfrak m}$ irreduzibel ist.

6. \emph{Diesen Körper $\mathfrak{T}_{\mathfrak m}$ wollen wir den \Example{155}Teilungskörper für den Modul $\mathfrak{m}$ nennen.}

Diese Teilungskörper spielen für den Körper $\Omega$ eine ähnliche Rolle, wie die Kreisteilungskörper für den Körper der rationalen Zahlen, nur daß sich hier noch der Klassenkörper dazwischen schiebt, zu dem es im Körper der rationalen Zahlen, ebenso wie in jedem einklassigen Körper, kein Analogon gibt.

Nach dem Multiplikationstheorem (\Go{\Here-s-3-151}{\S\,151}) kann
\Weq{}{9}{\tau(\xi u) = \theta_\xi[\tau(u)]}
rational durch $\tau(u)$ ausgedrückt werden. Setzen wir $u = \xi'\dfrac{\alpha}{\mu}$, so folgt:
\Weq{}{10}{\tau_{\xi\xi'} = \tau\left(\frac{\xi\xi'\alpha}{\mu}\right) = \theta_\xi(\tau_{\xi'}),}
\NFolio{3}{576}und folglich durch Vertauschung von $\xi$ mit $\xi'$:
\Weq{}{11}{\theta_\xi(\tau_{\xi'}) = \theta_{\xi'}(\tau_\xi),}
und damit nach Bd.~I, \Go{\Here-s-1-162}{\S\,169}:

7. \emph{Der Teilungskörper ist in bezug auf den Klassenkörper relativ Abelsch.}

Die Zahlen $\xi$, nach dem Modul $\mathfrak{m}$ genommen, bilden bei der Multiplikation eine Gruppe, und die Relativgruppe des Teilungskörpers ist mit dieser Gruppe isomorph (oder wenigstens mit einem Teiler dieser Gruppe. Die Irreduzibilität von $T_{\mathfrak m}$ wird weiterhin bewiesen werden, wodurch dann die Gruppe von $\mathfrak{T}_{\mathfrak m}$ selbst festgestellt ist).

\WSec{3}{155}{Multiplikation der elliptischen Funktionen für einen ungeraden Multiplikator.}{Multiplikation der elliptischen Funktionen für einen ungeraden Multiplikator.}
Für den Nachweis der Existenz des Teilungskörpers ist die Benutzung der Weierstrassschen Funktion und der daraus abgeleiteten $\tau$-Funktion sehr zweckmäßig, und es wäre am bequemsten, wenn man darauf auch die weitere Untersuchung dieses Körpers gründen könnte. Dafür aber ist die arithmetische Natur der Multiplikationsformeln noch nicht genügend bekannt, und es ist darum zurzeit noch notwendig, die komplexe Multiplikation und Teilung auch der Jacobischen elliptischen Funktionen zu betrachten.

Hierbei wollen wir den Multiplikationsformeln, die wir in \Go{\Here-s-3-57}{\S\,57} abgeleitet haben, noch eine etwas andere Gestalt geben.

Wir betrachten zunächst durchweg den Multiplikator $m$ als \emph{ungerade} Zahl. Wir setzen, wenn
\Weq{}{1}{\varkappa = \frac{\vartheta_{10}}{\vartheta_{00}}}
den Modul der elliptischen Funktionen bedeutet, nach Kronecker\footnote{Zur Theorie der elliptischen Funktionen. Sitzungsbericht der Berliner Akademie vom 29. Juli 1886.}:
\Weq{e-3-155-2}{2}{\lambda = 4\left(\varkappa + \frac{1}{\varkappa}\right) = 4\,\frac{f(\omega)^4}{f_2(\omega)^4} + 4\,\frac{f_2(\omega)^4}{f(\omega)^4} \quad [\S\,54, (3)],}
und entwickeln diesen Ausdruck nach steigenden Potenzen von
\[q = e^{\pi i \omega}.\]

\NFolio{3}{577}Man kann die Form dieser Entwickelung aus den Produktformeln [\Go{\Here-e-3-24-11}{\S\,24, (11)}]:
\[\lambda = q^{-\frac{1}{2}} \prod\left(\frac{1+q^{2\nu-1}}{1+q^{2\nu}}\right)^4 + 16\,q^{\frac{1}{2}}\ \prod\left(\frac{1+q^{2\nu}}{1+q^{2\nu-1}}\right)^4\]
ableiten, und findet:
\Weq{e-3-155-3}{3}{\lambda = q^{-\frac{1}{2}}(1 + \lambda_1 q + \lambda_2 q^2 + \lambda_3 q^3 + \cdots),}
worin die Konstanten $\lambda_1,\Br  \lambda_2,\Br  \lambda_3,\Br  \ldots$ \emph{ganze rationale Zahlen} sind.

Setzen wir ferner
\Weq{e-3-155-4}{4}{x = \sqrt{\varkappa}\ \sn\left(\frac{w}{\sqrt{\varkappa}},\varkappa\right),}
so bleibt \Go{\Here-e-3-155-4}{(4)} nach \Go{\Here-e-3-45-9}{\S\,45, (9)} ungeändert, wenn $\varkappa$ mit $1:\varkappa$ vertauscht wird. Es genügt $x$ der Differentialgleichung
\Weq{e-3-155-5}{5}{\left(\frac{dx}{dw}\right)^2 = 1 - \tfrac{1}{4}\lambda x^2 + x^4.}

Entwickelt man also $x$ nach dem Taylorschen Lehrsatz in eine Reihe nach steigenden Potenzen von $w$:
\Weq{e-3-155-6}{6}{x = w + X_1 w^3 + X_2 w^5 \ldots,}
\emph{so sind die Koeffizienten $X_1, X_2, \ldots$ ganze rationale Funktionen von $\lambda$ mit rationalen Zahlenkoeffizienten}, wie sich aus \Go{\Here-e-3-155-5}{(5)} nach der Methode der unbestimmten Koeffizienten ergibt.

Benutzt man die Bezeichnung von \Go{\Here-s-3-42}{\S\,42}, so ist
\Weq{e-3-155-7}{7}{x = \sqrt{\varkappa}\ \sn v = \frac{\vartheta_{11}(u)}{\vartheta_{01}(u)},}
und nach \Go{\Here-s-3-57}{\S\,57}, IV. mit einer etwas modifizierten Bedeutung der $A, B, C, D$:
\Weq{e-3-155-8}{8}{\begin{aligned}
\sqrt{\varkappa}\ \sn mv &= \frac{xA(x)}{D(x)}, \\
\cn mv &= \sqrt{1-\frac{x^2}{\varkappa}}\ \frac{B(x)}{D(x)}, \\
\dn mv &= \sqrt{1-\varkappa x^2}\ \frac{C(x)}{D(x)}.
\end{aligned}}
Hier sind $A(x), B(x), C(x), D(x)$ ganze rationale Funktionen von $x$ vom Grade $\frac{1}{2}(m^2-1)$\Sic{3x824}, und es ist aus den Rekursionsformeln \Go{\Here-e-3-57-13}{\S\,57, (13)}, \Go{\Here-e-3-57-14}{(14)} zu ersehen, daß die Funktionen $A, D$ und das Produkt $BC$ ganze rationale Funktionen von $\lambda$ sind, deren
\NFolio{3}{578}Zahlenkoeffizienten rational sind. Daß es ganze Zahlen sind, ist
wegen des Nenners 2, der zunächst auftritt, nicht zu ersehen.

Um dies näher zu untersuchen, betrachten wir die Wurzeln
der Funktion $A(x)$: Sie sind, wenn gesetzt wird:
\[\Omega_{h,h'} = \frac{2hK+2h'iK'}{m},\]
\Weq{}{9}{\Tight x_{h,h'} = \sqrt{\varkappa}\,\sn \Omega_{h,h'} = \frac{\vartheta_{11}\left(\frac{h+h'\omega}{m},\omega\right)}{\vartheta_{01}\left(\frac{h+h'\omega}{m},\omega\right)},}
worin $h,h'$ irgend welche ganze Zahlen sein können; nur dürfen
sie nicht beide gleich Null sein. Man erhält \emph{alle} Wurzeln von
$A(x)$, wenn man $h,h'$ je ein volles Restsystem nach dem Modul
$m$ durchlaufen läßt, abgesehen von der Kombination 0,0. Es ist
dann
\Weq{e-3-155-10}{10}{x_{h,h'} = \frac{-i\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{\pi i h}{m}(2\nu+1)} q^{\left(\frac{2h+1}{2}+\frac{h'}{m}\right)^2}}{\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{2\pi i \nu h}{m}} q^{\left(\nu+\frac{h'}{m}\right)^2}}.\Sic{3x825}}

Um diesen Ausdruck nach steigenden Potenzen von $q$ zu entwickeln,
muß man zunächst die niedrigste Potenz von $q$ im Nenner
aufsuchen, d.\,h. das Glied, in dem $\nu+\frac{h'}{m}$ so klein als möglich
wird. Dies findet statt, wenn $\nu$ die zunächst an $-h'/m$ gelegene
ganze Zahl ist. Es gibt, da $m$ ungerade ist, \emph{nur eine} solche
Zahl $\nu$, und die Formel \Go{\Here-e-3-155-10}{(10)} erhält die Gestalt:
\Weq{}{11}{x_{h,h'} = \frac{Q_1}{1+Q_2} = Q_1 - Q_1 Q_2 + Q_1 Q_2^2 - \dots,}
worin $Q_1$ und $Q_2$ nach steigenden Potenzen von $q$ geordnete Reihen
sind, deren Koeffizienten \emph{ganze algebraische Zahlen} (Kreisteilungszahlen)
sind.

\emph{Demnach läßt sich $x_{h,h'}$ nach steigenden Potenzen
von $q$ entwickeln und die Koeffizienten dieser Entwickelung
sind ganze algebraische Zahlen.}

Ist $S$ eine symmetrische Funktion der $x_{h,h'}$ mit rationalen
ganzzahligen Koeffizienten, so läßt auch diese sich in derselben
Weise nach Potenzen von $q$ entwickeln. Andererseits ist $S$ nach
dem Fundamentalsatz über symmetrische Funktionen rational durch
\NFolio{3}{579}die Koeffizienten von $A(x)$ ausdrückbar, ist also eine ganze rationale
Funktion von $\lambda$ mit rationalen Zahlenkoeffizienten von der Form:
\Weq{e-3-155-12}{12}{S = S_0\lambda^s + S_1\lambda^{s-1} + S_2\lambda^{s-2} + \cdots + S_s,}
worin die $S_0, S_1, S_2, \ldots$, rationale Zahlen sind. Daß es \emph{ganze
Zahlen} sind, soll eben bewiesen werden. Das ergibt sich aber
sehr einfach, wenn man in \Go{\Here-e-3-155-12}{(12)} für $\lambda$ die Entwickelung \Go{\Here-e-3-155-3}{(3)} einsetzt
und dann die Koeffizienten gleich hoher Potenzen von $q$ auf
beiden Seiten miteinander vergleicht. Man bekommt nämlich zur
Bestimmung der $S_0, S_1, S_2, \ldots$, eine Reihe linearer Gleichungen,
deren jede folgende nur ein neues $S_i$ und zwar mit dem Koeffizienten
 1 enthält, während auf der anderen Seite dieser Gleichungen
ganze algebraische Zahlen stehen. Hiernach sind also
die $S_0, S_1, S_2, \ldots$, ganze algebraische Zahlen, und da sie rational
sind, sind es auch \emph{ganze rationale Zahlen}.

Da wir überdies nach \Go{\Here-s-3-57}{\S\,57}, II und \Go{\Here-e-3-155-7}{(7)} $A(0)$ und $A(\infty)$
kennen, so ergibt sich für $A(x)$ der Ausdruck:
\Weq{e-3-155-13}{13}{A(x) = \pm x^{m^2-1} + a_1 x^{m^2-3} + a_2 x^{m^2-5} + \cdots + m,}
\emph{worin die $a_1, a_2, \ldots$, ganze ganzzahlige Funktionen von
$\lambda$ sind.}

Ferner ist nach \Go{\Here-e-3-57-7}{\S\,57, (7)}:
\[D(x) = \pm x^{m^2-1} A\left(\frac{1}{x}\right),\]
und folglich:
\Weq{}{14}{\pm D(x) = \pm 1 + a_1 x^2 + a_2 x^4 + \cdots + m x^{m^2-2}.\Sic{3x826}}
\[\Tight \text{[Das Zeichen } \pm \text{ in (13) und (14) ist nach \S\,57 bestimmt durch}
(-1)^{\frac{m-1}{2}}\text{].}\]

Für die Funktionen $B$ und $C$ gilt die Relation:
\Weq{}{15}{B(x) = x^{m^2-1} C\left(\frac{1}{x}\right),}
und ihre Wurzeln sind daher zueinander reziprok. Der erste und
der letzte Koeffizient sind in $B$ und in $C$ gleich der Einheit.

Die Wurzeln von $B$ sind:
\[y_{h,h'} = \sqrt{\varkappa}\,\sn(\Omega_{h,h'}+K) = \sqrt{\varkappa}\,\frac{\cn \Omega_{h,h'}}{\dn \Omega_{h,h'}}\]
\Weq{}{16}{\Tight = \frac{\vartheta_{10}\left(\frac{h+h'\omega}{m},\omega\right)}{\vartheta_{00}\left(\frac{h+h'\omega}{m},\omega\right)}}
\NFolio{3}{580}und lassen sich in folgender Weise entwickeln:
\Weq{e-3-155-17}{17}{\frac{\sum\limits^{\nu} q^{\left(\nu+\frac12+\frac{h'}{m}\right)^2} e^{\frac{(2\nu+1)\pi i}{m}h}}{\sum\limits^{\nu} q^{\left(\nu+\frac{h'}{m}\right)^2} e^{\frac{2\nu\pi i}{m}h}}.}

Im Nenner dieses Ausdruckes kommt nur ein Glied mit
niedrigster Potenz von $q$ vor, das man erhält, wenn man für $\nu$
die dem Bruch $-h'/m$ zunächst gelegene ganze Zahl setzt.

Im Zähler kommt im allgemeinen auch nur ein niedrigstes
Glied vor, dessen Koeffizient eine Einheit ist. In dem besonderen
Falle, wo $h'/m$ eine ganze Zahl ist, kommen aber im Zähler zwei
gleiche niedrigste Glieder vor, nämlich (für $h'=0$) $\nu=0,-1$.
Diese geben zusammen
\[q^{\frac14}\,2\cos\frac{h\pi}{m}\]
und $2\cos\dfrac{h\pi}{m}$ ist eine algebraische Einheit. [Zu schließen aus
Bd.~I, \Go{\Here-s-1-137}{\S\,144}, (19).]

Demnach läßt sich sowohl der Ausdruck \Go{\Here-e-3-155-17}{(17)}, \emph{als auch sein
reziproker Wert} nach steigenden Potenzen von $q$ in der Art
entwickeln, daß der Koeffizient des ersten Gliedes den Wert 1
hat und alle übrigen Koeffizienten ganze algebraische Zahlen sind.
Daraus schließt man, ebenso wie in bezug auf $A(x)$, daß sich
$B(x)\,C(x)$ in der Weise darstellen läßt:
\Weq{e-3-155-18}{18}{B(x)\,C(x) = x^{2m^2-2} + b_1 x^{2m^2-4} + \cdots + 1,}
worin die $b_1, b_2 \ldots$ ganze rationale Funktionen von $\lambda$ mit ganzen
rationalen Zahlenkoeffizienten sind. Außerdem sind die Koeffizienten
$b$, die gleichweit vom Anfang und vom Ende abstehen,
einander gleich.

Betrachten wir noch die aus \Go{\Here-e-3-155-8}{(8)} fließende Gleichung:
\Weq{}{19}{x A(x) - \sqrt{\varkappa}\,\sn mv\,D(x) = 0,}
die in bezug auf $x$ vom Grade $m^2$ ist. Ihre Wurzeln sind die
Größen:
\[\sqrt{\varkappa}\,\sn v, \quad \sqrt{\varkappa}\,\sn(v+\Omega_{h,h'}).\]

Das Produkt dieser Wurzeln ist, vom Vorzeichen abgesehen,
gleich dem unabhängigen Gliede in dieser Gleichung, also gleich
\[\pm \sqrt{\varkappa}\,\sn mv,\]
und daraus ergibt sich:
\Weq{e-3-155-20}{20}{\pm\frac{\sqrt{\varkappa}\,\sn mv}{\sqrt{\varkappa}\,\sn v} = \prod\limits^{h,h'} \sqrt{\varkappa}\,\sn(v+\Omega_{h,h'}).}

\NextFolio{3}{581}\WSec{3}{156}{Übergang zu den singulären Moduln.}{Übergang zu den singulären Moduln.}
Wir nehmen jetzt an, daß $\omega$ die Wurzel einer quadratischen
Gleichung:
\Weq{}{1}{a\omega^2 + b\omega + c = 0}
mit der \emph{negativen Stammdiskriminante}
\Weq{}{2}{\Delta = b^2 - 4ac}
sei.

Ist dann $j(\omega)$ die Invariante, so genügt die Größe $\lambda$ [\Go{\Here-e-3-155-2}{\S\,155,
(2)}] der Gleichung 6ten Grades:
\Weq{}{3}{\lambda^6 - 9\cdot16\lambda^4 - [j(\omega)-27\cdot2^8]\lambda^2 + 64[j(\omega)-27\cdot64] = 0,}
deren Koeffizienten ganze algebraische Zahlen sind. Folglich ist
$\lambda$ selbst eine \emph{ganze algebraische Zahl} (Bd.~II, \Go{\Here-s-2-137}{\S\,154}, 11.)\footnote{Dieser Umstand ist es, der die Einführung von $\lambda$ an Stelle von $\varkappa$ besonders empfiehlt, weil $\varkappa$ im allgemeinen keine ganze Zahl ist, sondern erst $4\varkappa$.}
und in \Go{\Here-s-3-135}{\S\,135} haben wir gesehen, daß $\lambda$ Klasseninvariante der
Diskriminante $4\Delta$ oder $16\Delta$ ist.

Wir adjungieren also dem Klassenkörper $\mathfrak{K}(\Delta)$ die Zahl $\lambda$
und erhalten einen Klassenkörper:
\Weq{}{4}{\begin{array}{l}
\mathfrak{L} = \mathfrak{K}(4\Delta), \text{ wenn } \Delta \equiv 0 \pmod{4}, \text{ oder } \equiv 1 \pmod{8}.\\
\mathfrak{L} = \mathfrak{K}(16\Delta), \qquad \Delta \equiv 5 \pmod{8}.
\end{array}}

Ist $h$ die Klassenzahl von $\Delta$, also der Relativgrad von $\mathfrak{K}(\Delta)$
in bezug auf den quadratischen Körper $\Omega = \mathfrak{R}(\sqrt{\Delta})$, und $h'$ der
Relativgrad von $\mathfrak{L}$ in bezug auf $\Omega$, so ist (\Go{\Here-s-3-100}{\S\,100}, \Go{\Here-s-3-123}{\S\,123}):
\Weq{}{5}{\begin{array}{ll}
h' = h, & \text{wenn } \Delta \equiv 1 \pmod{8},\\
h' = 2h, & \text{\dito}\quad \Delta \equiv 0 \pmod{4},\\
h' = 6h, & \text{\dito}\quad \Delta \equiv 5 \pmod{8}.
\end{array}}

In dem ersten dieser drei Fälle ist also $\mathfrak{L}$ mit $\mathfrak{K}(\Delta)$ identisch.

Durch die Substitution des singulären Moduls $\omega$ gehen die
Koeffizienten $a_1, a_2 \ldots, b_1, b_2, \ldots$, in \Go{\Here-e-3-155-13}{\S\,155, (13)}, \Go{\Here-e-3-155-18}{(18)} in ganze
algebraische Zahlen über, und daraus folgt, Bd.~II, \Go{\Here-s-2-137}{\S\,154}, 11.,
daß die Wurzeln von $A(x)$, nämlich:
\Weq{e-3-156-6}{6}{\sqrt{\varkappa}\,\sn \Omega_{h,h'}, \text{\emph{ganze Zahlen}}}
und die Wurzeln von $B(x)$:
\Weq{e-3-156-7}{7}{\sqrt{\varkappa}\,\frac{\cn \Omega_{h,h'}}{\dn \Omega_{h,h'}}, \text{\emph{Einheiten}}}
sind.

\NFolio{3}{582}Nun ist für variable $\varkappa$ und $v$ [\Go{\Here-e-3-45-5}{\S\,45, (5)}]:
\Weq{e-3-156-8}{8}{\dn (v,\varkappa) = \dfrac{\dn (iv,\varkappa')}{\cn (iv,\varkappa')}.}

Setzen wir hierin:
\[v = \Omega_{h,h'} = \dfrac{2hK + 2h'iK'}{m},\]
\[\Tight iv = \dfrac{-2h'K' + 2hiK}{m} = \Omega'_{-h',h},\]
so haben die $\Omega'$ dieselbe Bedeutung für $\varkappa'$ wie die $\Omega$ für $\varkappa$, d.\,h. sie entsprechen der Vertauschung von $(\omega, -1/\omega)$ und es ergibt sich aus \Go{\Here-e-3-156-7}{(7)} und \Go{\Here-e-3-156-8}{(8)}, daß auch
\[\dfrac{\dn \Omega_{h,h'}}{\sqrt{\varkappa'}} \text{ eine Einheit ist.}\]

Es sind also auch
\Weq{}{9}{\begin{aligned}
\dfrac{1}{\sqrt{\varkappa'}}\,\dn \Omega_{h,h'}
&= \dfrac{\vartheta_{00}\left(\dfrac{h+h'\omega}{m}\right)}{\vartheta_{01}\left(\dfrac{h+h'\omega}{m}\right)}, \\
\sqrt{\dfrac{\varkappa}{\varkappa'}}\,\cn \Omega_{h,h'}
&= \dfrac{\vartheta_{10}\left(\dfrac{h+h'\omega}{m}\right)}{\vartheta_{01}\left(\dfrac{h+h'\omega}{m}\right)}\ \text{algebraische Einheiten.}
\end{aligned}}

Aus der Formel \Go{\Here-e-3-155-20}{\S\,155, (20)} folgt für $v=0$:
\Weq{}{10}{\pm m = \prod\limits^{h,h'}\ \sqrt{\varkappa}\ \sn \Omega_{h,h'} = \prod\, x_{h,h'}.}

1. \emph{Die ganzen Zahlen $\varkappa_{\mu,\mu'}$\Sic{3x827} sind also Teiler der Zahl $m$.}

Wir setzen jetzt, wenn $m$ und $n$ zwei ungerade Zahlen sind:
\[\Omega_{h,h'} = \dfrac{2hK + 2h'iK'}{m},\]
\[\Tight H_{l,l'} = \dfrac{2lK + 2l'iK'}{n},\]
und substituieren in der Formel \Go{\Here-e-3-155-20}{\S\,155, (20)}:
\[v = H_{l,l'}.\]
Dadurch ergibt sich:
\Weq{e-3-156-11}{11}{\dfrac{\sqrt{\varkappa}\,\sn m\,H_{l,l'}}{\sqrt{\varkappa}\,\sn H_{l,l'}} = \prod\limits^{h,h'}\ \sqrt{\varkappa}\ \sn (H_{l,l'} + \Omega_{h,h'}),}
\NFolio{3}{583}worin
\[H_{l,l'} + \Omega_{h,h'} = \dfrac{2(lm+hn)K + 2(lm+h'n)iK'}{mn},
\Sic{3x828}\]
und folglich sind die Faktoren des Produktes \Go{\Here-e-3-156-11}{(11)}:
\[\sqrt{\varkappa}\ \sn (H_{l,l'} + \Omega_{h,h'})\]
ganze Zahlen [nach \Go{\Here-e-3-156-6}{(6)}]. Vertauscht man in \Go{\Here-e-3-156-11}{(11)} wieder $m$ und $n$, so folgt:
\Weq{e-3-156-12}{12}{\dfrac{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}}{\sqrt{\varkappa}\ \sn \Omega_{h,h'}} \text{ ist eine ganze Zahl.}}
Dies gilt für beliebige ungerade $n$, also auch, wenn $n$ relativ prim zu $m$ ist, für $n^{-1} \pmod{m}$ und es ist also auch
\[\dfrac{\sqrt{\varkappa}\ \sn n^{-1}\,\Omega_{h,h'}}{\sqrt{\varkappa}\ \sn \Omega_{h,h'}} \text{ eine ganze Zahl.}\]

Ersetzt man hierin $h,h'$ durch $nh, nh'$, so folgt, daß auch
\[\dfrac{\sqrt{\varkappa}\ \sn \Omega_{h,h'}}{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}} \text{ eine ganze Zahl ist,}\]
also ist der Quotient \Go{\Here-e-3-156-12}{(12)} eine \emph{Einheit}, oder anders ausgedrückt:

2. \emph{Durchläuft $n$ eine Reihe ungerader, zu $m$ teilerfremder Zahlen, so sind die ganzen Zahlen:}
\Weq{}{13}{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}}
\emph{miteinander assoziiert.}

\WSec{3}{157}{Komplexe Multiplikatoren.}{Komplexe Multiplikatoren.}
Es genüge $\omega$ wie im vorigen Paragraphen der quadratischen Gleichung
\Weq{e-3-157-1}{1}{a\omega^2 + b\omega + c = 0}
mit negativer Stammdiskriminante
\[\Delta = b^2 - 4ac,\]
also sei:
\Weq{e-3-157-2}{2}{\omega = \dfrac{-b + \sqrt{\Delta}}{2a}.}

Wir legen unseren Betrachtungen wie im vorigen Paragraphen die Funktion
\Weq{}{3}{\sqrt{\varkappa}\ \sn v = \dfrac{\vartheta_{11}(u)}{\vartheta_{01}(u)} = \boldsymbol{s}(u)}
\NFolio{3}{584}zugrunde, die wir als Funktion von $u = v/2K$ mit $\boldsymbol{s}(u)$ bezeichnen. Diese Funktion hat dann die durch
\Weq{e-3-157-4}{4}{\begin{aligned}
\boldsymbol{s}(u+1) &= -\boldsymbol{s}(u), \\
\boldsymbol{s}(u+\omega) &= \boldsymbol{s}(u)
\end{aligned}}
ausgedrückte doppelte Periodizität. Alle Perioden von $\boldsymbol{s}(u)$ sind in der Form $2m + n\omega$ enthalten, worin $m, n$ ganze rationale Zahlen sind, und gehen also durch Multiplikation mit $a$ in ganze Zahlen über.

Zwei Zahlen $u, u'$, die sich nur um eine Periode unterscheiden, heißen kongruent nach dem Modul $2, \omega$:
\[u' \equiv u \pmod{2, \omega}.\]

\emph{Da die Funktion $\sn v$ einen Wert nur zweimal im Periodenparallelogramm annimmt}, so wird nur dann
\[\boldsymbol{s}(u) = \boldsymbol{s}(u'),\]
\emph{wenn entweder}
\Weq{e-3-157-5}{5}{\begin{aligned}
u &\equiv u' \\
&\text{oder} \\
u &\equiv 1 - u'
\end{aligned} \pmod{2, \omega}}
\emph{ist, und $\boldsymbol{s}(u)$ verschwindet nur, wenn}
\[u \equiv 0, 1 \pmod{2, \omega}\]
ist.

Da jede gebrochene Zahl in $\Omega$ durch Multiplikation mit einer ganzen rationalen Zahl in eine ganze Zahl verwandelt werden kann, so ergibt sich aus \Go{\Here-e-3-156-6}{\S\,156, (6)} der Satz:

1. \emph{Ist $\eta$ irgend eine gebrochene Zahl des Körpers $\Omega$, so ist $\boldsymbol{s}(\eta)$ eine algebraische Zahl, und wenn insbesondere $\eta$ so dargestellt werden kann, daß sein Nenner relativ prim zu 2 ist, so ist $\boldsymbol{s}(\eta)$ eine ganze algebraische Zahl.}

Es sei jetzt
\Weq{e-3-157-6}{6}{\mu = y + x\sqrt{\Delta}}
eine ganze Zahl in $\Omega$, in der $x, y$ ganze rationale Zahlen sind\footnote{Im Fall eines geraden $\Delta$ kann hiernach $\mu$ jede ganze Zahl aus $\Omega$ sein. Im Fall eines ungeraden $\Delta$ ist $\mu$ eine Zahl der Ordnung [2].}, und
\[\mu' = y - x\sqrt{\Delta},\]
die zu $\mu$ konjugierte Zahl. Ferner
\Weq{}{7}{m = \mu\mu' = y^2 - \Delta x^2}
die Norm von $\mu$, die wir als \emph{ungerade} voraussetzen.

\NFolio{3}{585}Es ist dann nach \Go{\Here-e-3-157-2}{(2)}
\Weq{e-3-157-8}{8}{\begin{aligned}
\mu &= y + bx + 2a\omega x, \\
\mu\omega &= -2cx + (y-bx)\omega, \\
m &= (y+bx)(y-bx) + 4acx^2,
\end{aligned}}
woraus folgt, daß
\[y + bx \text{ und } y - bx\]
ungerade sind.

Daraus ergibt sich nach \Go{\Here-e-3-157-4}{(4)}:
\Weq{}{9}{\begin{aligned}
\boldsymbol{s}[\mu(u+1)] &= -\boldsymbol{s}(\mu u), \\
\boldsymbol{s}[\mu(u+\omega)] &= \boldsymbol{s}(\mu u).
\end{aligned}}

Die Funktion $\boldsymbol{s}(\mu u)$ hat also dieselben Perioden wie $\boldsymbol{s}(u)$,
und da $\boldsymbol{s}(\mu u)$ eine ungerade Funktion von $u$ ist, so kann sie rational durch $\boldsymbol{s}(u)$ ausgedrückt werden. Wir bezeichnen mit $A(\boldsymbol{s})$, $D(\boldsymbol{s})$ ganze rationale Funktionen von $\boldsymbol{s} = \boldsymbol{s}(u)$, die übrigens nur die geraden Potenzen von $\boldsymbol{s}$ enthalten, und setzen:
\Weq{e-3-157-10}{10}{\boldsymbol{s}(\mu u) = \mu\,\boldsymbol{s}(u)\,\dfrac{A(\boldsymbol{s})}{D(\boldsymbol{s})}.}

Die Werte von $\boldsymbol{s}(u)$, für die $\boldsymbol{s}(\mu u)$ Null oder unendlich wird, sind nach 3. algebraische\Sic{3x829} Zahlen, und da sich aus diesen die Koeffizienten von $A$ und $D$ zusammensetzen lassen, so sind diese auch algebraische Zahlen. Um ihre Natur näher zu bestimmen, denken wir uns den Bruch \Go{\Here-e-3-157-10}{(10)} zunächst so erweitert, daß $D$ rationale Koeffizienten erhält. Das geschieht dadurch, daß wir Zähler und Nenner mit dem Produkt aller zum Nenner konjugierten Faktoren multiplizieren. Wir können also $A(\boldsymbol{s})$ und $D(\boldsymbol{s})$ in die Form setzen:
\Weq{}{11}{\begin{aligned}
A(\boldsymbol{s}) &= A_1 + A_3\boldsymbol{s}^2 + A_5\boldsymbol{s}^4 + \cdots, \\
D(\boldsymbol{s}) &= D_1 + D_3\boldsymbol{s}^2 + D_5\boldsymbol{s}^4 + \cdots,
\end{aligned}}
worin die $D_1, D_3, \dots$, nach unserer Voraussetzung rationale Zahlen sind, während $A_1, A_3, \dots$, zu bestimmen sind. Setzen wir wie in \Go{\Here-e-3-155-4}{\S\,155, (4)}, \Go{\Here-e-3-155-6}{(6)}:
\[w = \sqrt{\varkappa}\,v = 2\sqrt{\varkappa}\,Ku,\]
so geht $\boldsymbol{s}(u)$ in $\sqrt{\varkappa}\ \sn\left(\dfrac{w}{\sqrt{\varkappa}}\right)$ über, und die Gleichung \Go{\Here-e-3-157-10}{(10)} ergibt:
\Weq{}{12}{\dfrac{D\left[\sqrt{\varkappa}\ \sn\left(\dfrac{\omega}{\sqrt{\varkappa}}\right)\right]\ \sqrt{\varkappa}\ \sn\left(\dfrac{\mu w}{\sqrt{\varkappa}}\right)}{\mu\ \sn\left(\dfrac{w}{\sqrt{\varkappa}}\right)} = A_1 + A_3\boldsymbol{s}^2 + A_5\boldsymbol{s}^4 + \cdots\Sic{3x831}\Sic{3x830}}

\NFolio{3}{586}Entwickelt man die linke Seite nach Potenzen von $w$, so sind
die Koeffizienten rational durch $\lambda$ und $\sqrt{\Delta}$ ausdrückbar, gehören
also dem Körper
\[\mathfrak{L} = \mathfrak{R}(\lambda, \sqrt{\Delta})\]
an. Entwickelt man die rechte Seite in gleicher Weise und
ordnet nach den Potenzen von $w$, so tritt $A_\nu$ zuerst in dem
Koeffizienten von $w^{\nu-1}$ auf, und zwar mit dem Faktor 1 behaftet.
Danach läßt sich $A_\nu$ bestimmen, wenn die früheren Koeffizienten
schon bestimmt sind, und es folgt, daß alle diese Koeffizienten
dem Körper $\mathfrak{L}$ angehören.

Da man nachträglich wieder Zähler und Nenner des Bruches
$A/D$ durch rationale Rechnung von gemeinschaftlichen Faktoren
befreien kann, so ergibt sich der Satz:

2. \emph{Wenn in dem Ausdruck \Go{\Here-e-3-157-8}{(8)} Zähler\Sic{3x832} und Nenner
$A(\boldsymbol{s})$, $D(\boldsymbol{s})$ von gemeinschaftlichen Faktoren befreit sind, so gehören diese Funktionen dem Körper $\mathfrak{L}$ an}.

Um die Funktion $A(x)$ darzustellen, nehmen wir den Koeffizienten
der höchsten Potenz von $x$ gleich 1 an und untersuchen,
für welche Werte von $u$ die Funktion $\boldsymbol{s}(\mu u)$ verschwindet. Wir
bezeichnen einen Wert $u$, für den $\boldsymbol{s}(\mu u)$ verschwindet, mit $2\varrho/\mu$
und erhalten dann als Bedingung des Verschwindens nach \Go{\Here-e-3-157-5}{(5)}
eine der beiden Kongruenzen
\[2\varrho \equiv 0, 1 \pmod{2, \omega}.\]

Es ist also $\varrho$ eine Zahl des Körpers $\Omega$, die zwar gebrochen
sein, aber keine anderen Nenner als einen Teiler von $2a$ haben
kann. Andererseits kann man $\varrho$ um ein Vielfaches von $\mu$ verändern,
ohne daß der Wert $\boldsymbol{s}(2\varrho/\mu)$ geändert wird, und da es
nur auf den letzteren ankommt, und man der Kongruenz:
\[\varrho \equiv \frac{\xi}{2a} \pmod{\mu},\]
wenn $\xi$ eine ganze Zahl in $\Omega$ ist, durch eine ganze Zahl $\varrho$ genügen
kann, so können wir $\varrho$ als \emph{ganze Zahl} annehmen, wenn wir voraussetzen,
\emph{daß der erste Koeffizient $a$ in \Go{\Here-e-3-157-1}{(1)} ungerade und
relativ prim zu $\mu$ sei}. Diese Annahme halten wir von jetzt an
fest.

Lassen wir also $\varrho$ ein vollständiges Restsystem nach dem
Modul $\mu$ mit Ausschluß der Null durchlaufen, so erhalten wir
alle Werte von $\boldsymbol{s}$, für die $A(\boldsymbol{s})$ verschwindet, in der Form:
\Weq{e-3-157-13}{13}{\boldsymbol{s}\left(\frac{2\varrho}{\mu}\right).}

\NFolio{3}{587}Es ist noch zu zeigen, daß von den Zahlen \Go{\Here-e-3-157-13}{(13)} keine zwei
einander gleich sind. Wäre
\[\boldsymbol{s}\left(\frac{2\varrho}{\mu}\right) = \boldsymbol{s}\left(\frac{2\varrho'}{\mu}\right),\]
ohne daß $\varrho \equiv \varrho' \pmod{\mu}$ wäre, so müßte nach \Go{\Here-e-3-157-5}{(5)}
\[\frac{2(\varrho + \varrho')}{\mu} \equiv 1 \pmod{2, \omega}\]
sein. Es müßte also $a(1+\omega)$ durch 2 teilbar sein, also auch,
wenn $\omega$ zu $\omega'$ konjugiert ist, $a(1+\omega')$ durch 2 teilbar, und
mithin
\[a(\omega - \omega') = \sqrt{\Delta} \equiv 0 \pmod{2}.\]

Es wäre also $\Delta$ durch 4 teilbar, und $\frac{1}{4}\Delta = \frac{1}{4}a^2(\omega - \omega')^2$
wäre gleichfalls noch Diskriminante, was der Annahme widerspricht,
daß $\Delta$ Stammdiskriminante sei\footnote{Es müßte $b$ gerade und $a-b+c$ durch 4 teilbar sein, und
$\frac{1}{4}\Delta = \left(\frac{b}{2}-a\right)^2 - a(a-b+c)$ wäre Diskriminante. Für eine beliebige
Diskriminante $D$ könnte man denselben Zweck erreichen, wenn man zum
Zähler der Ausdrücke \Go{\Here-e-3-157-13}{(13)} eine Potenz von 2 als Faktor hinzufügte.}. Hiernach sind die
Größen \Go{\Here-e-3-157-13}{(13)}, deren Anzahl $m-1$ beträgt (Bd.~II, \Go{\Here-s-2-148}{\S\,165}), alle
voneinander verschieden, und es ergibt sich
\Weq{}{14}{A(x) = \prod\limits^{\varrho}\left[x - \boldsymbol{s}\left(\frac{2\varrho}{\mu}\right)\right].}

Die Funktion $\boldsymbol{s}(u)$ genügt nach \Go{\Here-e-3-44-20}{\S\,44, (20)} der Gleichung:
\[\boldsymbol{s}\left(u + \frac{\omega}{2}\right) = \frac{1}{\boldsymbol{s}(u)},\]
und wegen \Go{\Here-e-3-157-8}{(8)} und \Go{\Here-e-3-157-4}{(4)}:
\[\boldsymbol{s}\left[\mu\left(u + \frac{\omega}{2}\right)\right] = \frac{(-1)^{cx}}{\boldsymbol{s}(\mu u)},\]
und demnach ergibt sich aus \Go{\Here-e-3-157-10}{(10)}, wenn man $u$ durch $u + \dfrac{\omega}{2}$
ersetzt:
\Weq{}{15}{\frac{(-1)^{cx}}{\boldsymbol{s}(\mu u)} = \frac{1}{\boldsymbol{s}(u)}\,\frac{A\left(\dfrac{1}{\boldsymbol{s}}\right)}{D\left(\dfrac{1}{\boldsymbol{s}}\right)} = \frac{(-1)^{cx} D(\boldsymbol{s})}{\boldsymbol{s}(u) A(\boldsymbol{s})},}
\Weq{e-3-157-16}{16}{\Tight A(\boldsymbol{s}) A\left(\frac{1}{\boldsymbol{s}}\right) = (-1)^{cx} D(\boldsymbol{s}) D\left(\frac{1}{\boldsymbol{s}}\right).}

\NFolio{3}{588}Da $A$ und $D$ ohne gemeinschaftliche Teiler sind, so ist für eine Variable $x$ und eine Konstante $h$:
\[h\,x^{m-1} A\!\left(\frac{1}{x}\right) = D(x),\]
und indem man $x$ durch $1/x$ ersetzt:
\[h\,A(x) = x^{m-1} D\!\left(\frac{1}{x}\right),\]
und nach \Go{\Here-e-3-157-16}{(16)}:
\[h^2 = (-1)^{cx}.\]

Also ist
\Weq{e-3-157-17}{17}{D(x) = \varepsilon\,x^{m-1} A\!\left(\frac{1}{x}\right),}
worin $\varepsilon = \pm 1$ oder $= \pm i$ ist. Das hängt nach \Go{\Here-e-3-157-16}{(16)} davon ab, ob $cx$ gerade oder ungerade ist\footnote{Aus \Go{\Here-s-3-138}{\S\,138} ergibt sich, daß $i$ im Körper $\mathfrak{L}$ enthalten ist; \Go{\Here-e-3-157-17}{(17)} steht also nicht im Widerspruch mit dem Satze 2.}.

Gebrauchen wir also wieder die Bezeichnung \Go{\Here-e-3-157-10}{(10)}, jedoch jetzt unter der Voraussetzung, daß $A$ und $D$ ohne gemeinschaftliche Teiler sind, so ergibt sich:
\Weq{e-3-157-18}{18}{\varepsilon\,\boldsymbol{s}(\mu u) = \frac{A_1\boldsymbol{s} + A_3\boldsymbol{s}^3 + \cdots A_{m-2}\boldsymbol{s}^{m-2} + \boldsymbol{s}^m}{1 + A_{m-2}\boldsymbol{s}^2 + \cdots A_3\boldsymbol{s}^{m-3} + A_1\boldsymbol{s}^{m-1}},}
und die $A_1, A_3, \ldots, A_{m-1}$ sind\Sic{3x833} \emph{ganze Zahlen des Körpers} $\mathfrak{L}$, denn sie sind die symmetrischen Grundfunktionen der ganzen Zahlen \Go{\Here-e-3-157-13}{(13)}.

Im besonderen ergibt sich, wenn man $u=0$ setzt:
\Weq{e-3-157-19}{19}{A_1 = \varepsilon\mu,}
und daraus:
\Weq{}{20}{\varepsilon\mu = \prod\limits^{\varrho} \boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right).}
Die $\boldsymbol{s}\!\left(\dfrac{2\varrho}{\mu}\right)$ sind also Teiler von $\mu$.

Aus \Go{\Here-e-3-157-10}{(10)} folgt:
\Weq{}{21}{\boldsymbol{s}A(\boldsymbol{s}) - \boldsymbol{s}(\mu u)D(\boldsymbol{s}) = 0,}
und dies ist, wenn $\boldsymbol{s}(\mu u)$ als gegeben betrachtet wird, eine Gleichung für $\boldsymbol{s}(u)$ vom $m^{\text{ten}}$ Grade, deren Wurzeln sind:
\[\boldsymbol{s}(u),\ \boldsymbol{s}\!\left(u+\frac{2\varrho}{\mu}\right).\]

\NFolio{3}{589}Das Produkt dieser Wurzeln ist also, da $\boldsymbol{s}^m$ den Koeffizienten 1
hat, gleich dem negativen unabhängigen Glied, d.\,h. es ist:
\Weq{e-3-157-22}{22}{\varepsilon\,\frac{\boldsymbol{s}(\mu u)}{\boldsymbol{s}(u)} = \prod\limits^{\varrho} \boldsymbol{s}\left(u + \frac{2\varrho}{\mu}\right),}
und daraus für $u = 0$ wie oben:
\Weq{e-3-157-23}{23}{\varepsilon\mu = \prod\limits^{\varrho} \boldsymbol{s}\left(\frac{2\varrho}{\mu}\right).}

Es sei jetzt $\eta$ eine gebrochene Zahl in $\Omega$ mit dem ungeraden
Idealnenner $\mathfrak{a}$; dann folgt aus \Go{\Here-e-3-157-22}{(22)}, daß $\boldsymbol{s}(\mu\eta)/\boldsymbol{s}(\eta)$ eine ganze
Zahl ist, wenn $\mu$ eine beliebige Zahl \Go{\Here-e-3-157-6}{(6)} in $\Omega$ ist. Nehmen wir
$\mu$ relativ prim zu $\mathfrak{a}$ und setzen $\mu'\mu \equiv 1 \pmod{\mathfrak{a}}$, so können wir
$\eta$ durch $\mu'\eta$ ersetzen und finden, daß auch $\boldsymbol{s}(\eta)/\boldsymbol{s}(\mu'\eta)$
eine ganze Zahl ist, worin $\mu'$ ebenso beliebig ist wie $\mu$. Folglich ist
auch $\boldsymbol{s}(\eta)/\boldsymbol{s}(\mu\eta)$ eine ganze Zahl und mithin eine \emph{Einheit}.

Wir haben also den Satz:

3. \emph{Ist $\eta$ eine Zahl in $\Omega$ mit ungeradem Idealnenner,
und durchläuft $\mu$ eine Reihe relativer Primzahlen
zu $\mathfrak{a}$, so sind die Zahlen}
\[\boldsymbol{s}(\mu\eta)\]
\emph{miteinander assoziiert.}

Noch eine weitere Folgerung ergibt sich daraus, wenn man
in \Go{\Here-e-3-157-22}{(22)} $u = 2\varrho_1/\mu_1$ setzt:
\Weq{}{24}{\frac{\boldsymbol{s}\left(\dfrac{2\mu\varrho_1}{\mu_1}\right)}{\boldsymbol{s}\left(\dfrac{2\varrho_1}{\mu_1}\right)} = \prod\limits^{\varrho} \boldsymbol{s}\left(\frac{2\varrho_1}{\mu_1} + \frac{2\varrho}{\mu}\right).}

Sind nun $\mu$ und $\varrho_1$ relativ prim zu $\mu_1$, so ist die linke Seite
nach 3. eine Einheit, und folglich müssen auch alle Faktoren der
rechten Seite
\Weq{e-3-157-25}{25}{\boldsymbol{s}\left(\frac{2\varrho_1}{\mu_1} + \frac{2\varrho}{\mu_2}\right),\Sic{3x834}}
die ja ganze Zahlen sind, Einheiten sein.

Auf diese Form läßt sich aber jedes $\boldsymbol{s}(\eta)$ bringen, wenn
\[\eta = \frac{\nu}{\mu}\]
eine gebrochene Zahl in $\Omega$ ist, in deren Nenner zwei verschiedene
Primideale aufgehen, falls dieser Nenner ungerade ist. Denn man
kann in diesem Falle den Nenner $\mu$ von $\eta$ in zwei Ideale $\mathfrak{a}_1\mathfrak{a}_2$
\NFolio{3}{590}zerlegen, die zueinander relativ prim sind, und man kann dann
zwei ungerade ganze Zahlen $\alpha_1, \alpha_2$ in $\Omega$ bestimmen, die zueinander
relativ prim sind, von denen die eine durch $\mathfrak{a}_1$, die andere
durch $\mathfrak{a}_2$ teilbar ist. Es ist dann $\eta\alpha_1\alpha_2$ eine ganze Zahl in $\Omega$
und man kann nach Bd.~II, \Go{\Here-s-2-149}{\S\,166}, (4) zwei ganze Zahlen $\varrho_1, \varrho_2$
so bestimmen, daß
\[\frac{\nu\,\alpha_1\alpha_2}{\mu} = \varrho_1\alpha_2 + \varrho_2\alpha_1\]
und daher
\[\boldsymbol{s}\!\left(\frac{2\nu}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\varrho_1}{\alpha_1} + \frac{2\varrho_2}{\alpha_2}\right)\]
wird. Dies ist aber von der Form \Go{\Here-e-3-157-25}{(25)}. Wir bekommen daraus
den Satz:

4. \emph{Enthält eine gebrochene Zahl $\eta$ in $\Omega$ mit ungeradem
Nenner zwei oder mehr verschiedene Primfaktoren im Nenner, so
ist $\boldsymbol{s}(\eta)$ eine Einheit.}

\WSec{3}{158}{Zerlegung der Funktion $A(x)$.}{Zerlegung der Funktion A(x).}
Es seien jetzt
\Weq{}{1}{\begin{aligned} \mu &= y + x\sqrt{\Delta}, \\ \mu_1 &= y_1 + x_1\sqrt{\Delta} \end{aligned}}
zwei ungerade ganze Zahlen in $\Omega$ von der Form \Go{\Here-e-3-157-6}{\S\,157, (6)}. Es
sei $\mathfrak{m}$ der größte gemeinschaftliche Idealteiler von $\mu$ und $\mu_1$.
Setzt man also
\Weq{e-3-158-2}{2}{\begin{aligned} \mu &= \mathfrak{m}\mathfrak{a}, \\ \mu_1 &= \mathfrak{m}\mathfrak{a}_1 \end{aligned}}
so sind $\mathfrak{a}$ und $\mathfrak{a}_1$ zwei \emph{äquivalente Ideale} ohne gemeinsamen
Teiler.

Die den beiden Zahlen $\mu, \mu_1$ entsprechenden Funktionen $\boldsymbol{A}(x)$
bezeichnen wir mit
\[\boldsymbol{A}_\mu(x), \ \boldsymbol{A}_{\mu_1}(x),\]
und fragen, welche gemeinschaftliche Wurzeln diese Funktionen
haben, wann also die Gleichung:
\Weq{e-3-158-3}{3}{\boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\varrho_1}{\mu_1}\right)}
erfüllt sein kann, wenn $\varrho$ nach dem Modul $\mu$, $\varrho_1$ nach dem Modul $\mu_1$
genommen ist.

\NFolio{3}{591}Da die Kongruenz
\[\frac{2\varrho}{\mu} + \frac{2\varrho_1}{\mu_1} \equiv 1 \pmod{2,\,\omega}\]
nicht möglich ist, was man ganz wie oben (\Go{\Here-f-3-589}{S.~589})\Sic{3x835} zeigt, so ist
für die Gleichung \Go{\Here-e-3-158-3}{(3)} notwendig und hinreichend:
\Weq{}{4}{\frac{2(\mu_1\varrho - \mu\varrho_1)}{\mu\mu_1} \equiv 0 \pmod{2,\,\omega}.}
Daraus folgt:
\Weq{e-3-158-5}{5}{\mu\varrho_1 \equiv \mu_1\varrho \pmod{\mu\mu_1},}
und dies ist nur dann möglich, wenn
\Weq{e-3-158-6}{6}{\varrho \equiv 0 \pmod{\mathfrak{a}}, \quad \varrho_1 \equiv 0 \pmod{\mathfrak{a}_1}.}

Sind umgekehrt die Bedingungen \Go{\Here-e-3-158-5}{(5)} und \Go{\Here-e-3-158-6}{(6)} erfüllt, so ist:
\[\frac{2\varrho}{\mu} - \frac{2\varrho_1}{\mu_1}\]
eine ganze Zahl und die Gleichung \Go{\Here-e-3-158-3}{(3)} ist befriedigt.

Man nehme nun eine durch $\mathfrak{a}$ teilbare ganze Zahl in $\Omega$:
\Weq{}{7}{\alpha = \mathfrak{a}\mathfrak{c},}
worin $\mathfrak{c}$ relativ prim zu $\mu$ und $\mu_1$ ist. Wenn dann $\varrho$ durch $\mathfrak{a}$
teilbar ist, so kann man eine ganze Zahl $\xi$ nach dem Modul $\mathfrak{m}$
aus der Kongruenz
\[\varrho \equiv \alpha\xi \pmod{\mu}\]
bestimmen (Bd.~II, \Go{\Here-s-2-149}{\S\,166}, 7.); dann ist
\Weq{e-3-158-8}{8}{\alpha_1 = \frac{\alpha\mu_1}{\mu} = \mathfrak{a}_1\mathfrak{c}}
eine durch $\mathfrak{a}_1\mathfrak{c}$ und durch kein anderes Ideal teilbare ganze
Zahl, und aus \Go{\Here-e-3-158-5}{(5)} ergibt sich
\[\varrho_1 \equiv \alpha_1\xi \pmod{\mu_1}.\]

5. \emph{Wir erhalten also die gemeinschaftlichen Wurzeln von
$\boldsymbol{A}_\mu(x),\Br  \boldsymbol{A}_{\mu_1}(x)$ in der Form}:
\Weq{e-3-158-9}{9}{\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\alpha_1\xi}{\mu_1}\right),}
\emph{worin $\xi$ ein vollständiges Restsystem nach dem Modul $\mathfrak{m}$ durchläuft}.

\emph{Hierin kann $\mathfrak{m}$ jedes beliebige ungerade Ideal in $\Omega$ bedeuten.}

Denn man kann zu jedem solchen Ideal zwei Zahlen $\mu, \mu_1$
von der Form \Go{\Here-e-3-158-2}{(2)} wählen und dann $\omega$ unter den äquivalenten
Zahlen so, daß $a$ ungerade und relativ prim zu $\mu\mu_1$ wird.

\NFolio{3}{592}Sucht man den größten gemeinschaftlichen Teiler von $\boldsymbol{A}_\mu$ und
$\boldsymbol{A}_{\mu_1}$, so erhält man eine ganze Funktion $\boldsymbol{A}_{\mathfrak{m}}$, deren Koeffizient\Sic{3x836}
ganze Zahlen in $\mathfrak{L}$ sind, deren Wurzeln die Größen \Go{\Here-e-3-158-9}{(9)} sind, und
wenn man endlich $\boldsymbol{A}_{\mathfrak{m}}$ von Faktoren befreit, die es mit irgend
einem $\boldsymbol{A}_{\mathfrak{m}'}$ gemein hat, in dem $\mathfrak{m}'$ ein echter Teiler von $\mathfrak{m}$ ist, so
erhält man eine ganze Funktion:
\Weq{e-3-158-10}{10}{T_{\mathfrak{m}}(x) = x^{\nu} - \tau_{\nu-1}x^{\nu-1} + \tau_{\nu-2}x^{\nu-2} - \cdots \pm \tau_0,}
deren Wurzeln nur die unter den Größen \Go{\Here-e-3-158-8}{(8)} sind\Sic{3x838}, in denen $\xi$
relativ prim zu $\mathfrak{m}$ ist.

Der Grad $\nu$ dieser Funktion ist nach Bd.~II, \S\,168 zu bestimmen.
Wir wollen sie die \emph{Idealteilungsfunktion} nennen. Ihre Koeffizienten
sind \emph{ganze Zahlen} des Körpers $\mathfrak{L}$, und es ist
speziell
\Weq{e-3-158-11}{11}{\tau_0 = \prod\limits^{\xi}\,\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right),}
worin $\xi$ ein vollständiges System inkongruenter, zu $\mathfrak{m}$ teilerfremder
Zahlen durchläuft.

Die Wurzeln von $T_{\mathfrak{m}}(x)$ sind gleich und entgegengesetzt, und
wir erhalten eine Gleichung von Graden\Sic{3x837} $\tfrac{1}{2}\nu$ für die Größe
\[\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right)^{2}.\]

Durch Adjunktion dieser Größen zu dem Körper $\mathfrak{L}$ entsteht
ein Körper $\mathfrak{T}_{\mathfrak{m}}$, den wir gleichfalls Teilungskörper nennen. Er
ergibt sich aus dem Teilungskörper des \Go{\Here-s-3-154}{\S\,154} durch Adjunktion
von $\varkappa$. Die Gruppe dieses Körpers ist in der Gruppe der Zahlen
$\xi \pmod{\mathfrak{m}}$ enthalten, wie leicht aus den Multiplikationsformeln
folgt.

Wir bemerken noch, daß sich der allgemeine Teilungskörper
$\mathfrak{T}_{\mathfrak{m}}$ durch Anwendung des Additionstheorems auf den Fall
zurückführen läßt, wo $\mathfrak{m}$ eine Potenz eines Primideals in $\Omega$ ist.

\WSec{3}{159}{Primideale.}{Primideale.}
6. \emph{Ist $\eta$ eine gebrochene Zahl des Körpers $\Omega$, die in
reduzierter Form den ungeraden Idealnenner $\mathfrak{a}$ hat, und ist $\mathfrak{m}$
ein zu $\mathfrak{a}$ relativ primes Ideal, so ist die ganze Zahl $\boldsymbol{s}(\eta)$ relativ
prim zu $\mathfrak{m}$.}

Denn man nehme in $\Omega$ eine durch $\mathfrak{a}$ teilbare, zu $2\mathfrak{m}$ teilerfremde
ganze Zahl $\mu$ an. Dann ist $\mu\eta$ eine ganze Zahl. In dem
Produkt \Go{\Here-e-3-157-23}{\S\,157, (23)}
\Weq{e-3-159-1}{1}{\Folio{3}{593}\mu = \prod\limits^{\varrho}\,\boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right)}
kommt eine Zahl $2\varrho$ vor, die mit $\mu\eta$ nach dem Modul $\mu$ kongruent
ist. Folglich ist $\boldsymbol{s}(\eta)$ ein Teiler von $\mu$ und mithin relativ
prim zu $\mathfrak{m}$, wie bewiesen werden sollte.

Nehmen wir jetzt an, daß in der Formel \Go{\Here-e-3-158-11}{(11), \S\,158}
\Weq{e-3-159-2}{2}{\tau_0 = \prod\limits^{\xi}\,\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right)}
$\mathfrak{m}$ ein \emph{Primideal des Körpers} $\Omega$ sei und setzen demgemäß
$\mathfrak{m} = \mathfrak{p}$, so daß $\xi$ ein volles Restsystem nach dem Modul $\mathfrak{p}$ mit
Ausschluß der Null durchläuft.

Nehmen wir dann $\mu$ so an, daß es nur durch die erste Potenz
von $\mathfrak{p}$ teilbar und durch ein beliebig gewähltes anderes Primideal
$\mathfrak{p}'$ nicht teilbar ist, so kann $\tau_0$ nach dem Satz 6.\ nicht durch $\mathfrak{p}'$
teilbar sein. Nun ist $\tau_0$ nur von dem Ideal $\mathfrak{p}$ abhängig und
unabhängig davon, wie im übrigen die Zahl $\mu$ genommen ist.
Folglich ist $\tau_0$ nach dem Satz 6.\ durch kein von $\mathfrak{p}$ verschiedenes
Primideal teilbar. Es kann aber auch $\mathfrak{p}$ nicht in einer höheren
als der ersten Potenz in $\tau_0$ aufgehen, denn die Faktoren des
Produktes \Go{\Here-e-3-159-1}{(1)} kommen alle unter den Faktoren des Produktes \Go{\Here-e-3-159-2}{(2)}
vor\Sic{3x840}, und folglich ist $\mu$ durch $\tau_0$ teilbar. Demnach können wir
geradezu
\Weq{}{3}{\tau_0 = \mathfrak{p}}
setzen, und da $\tau_0$ eine Zahl im Körper $\mathfrak{L}$ ist, \emph{so folgt}:

7. \emph{Jedes ungerade Primideal des Körpers $\Omega$ ist ein
Körper $\mathfrak{L}$, ein Hauptideal\Sic{3x839}.}

Auch in der Annahme, daß $\mu$ relativ prim zu $a$ sein sollte,
liegt keine Einschränkung dieses Satzes. Denn wir können bei
gegebenem $\mathfrak{p}$ unter den äquivalenten Formen $(a, b, c)$, ohne $\lambda$ zu
ändern, eine auswählen, bei dem diese Forderung erfüllt ist.

Noch nicht bewiesen ist aber hierdurch, daß $\mathfrak{p}$ auch im
Klassenkörper $\mathfrak{K}(\Delta)$ selbst ein Hauptideal ist. Wenigstens folgt
dies nur in dem Fall $\Delta \equiv 1 \pmod{8}$, wo $\mathfrak{K}$ mit $\mathfrak{L}$ identisch
ist\footnote{Vgl.\ hierzu \Go{\Here-s-3-122}{\S\,122}, wo auch der Fall der Primzahl 2 erledigt ist.}.

Nach dem Satz 3., \Go{\Here-s-3-157}{\S\,157} sind die Faktoren des Produktes \Go{\Here-e-3-159-2}{(2)}
alle miteinander assoziiert. Die Anzahl dieser Faktoren ist
$N(\mathfrak{p}) - 1$, und demnach können wir auch setzen:
\Weq{}{4}{\mathfrak{p} = \Bigl[\boldsymbol{s}\!\left(\frac{2\alpha}{\mu}\right)\Bigr]^{N(\mathfrak{p})-1}.}

\NextFolio{3}{594}\WSec{3}{160}{Primideale ersten Grades in $\mathfrak{T}_{\mathfrak{m}}$.}{Primideale ersten Grades in T m.}
Es kommt nun vor allem darauf an, die Primzahlen $p$ aufzusuchen, die im Körper $\mathfrak{L}$ in Primideale ersten Grades zerlegbar sind. Nach \Go{\Here-s-3-122}{\S\,122} und \Go{\Here-s-3-156}{\S\,156} sind das die Primzahlen $p$, die durch die Hauptform der Diskriminante $D = 4\Delta$ oder $16\Delta$ darstellbar sind. Diese sind von der Form:
\[\begin{aligned}
1) \quad & p = y^2 - \Delta x^2, \qquad \Delta \equiv 0 \pmod{4} \text{ oder } \equiv 1 \pmod{8},\\
2) \quad & p = y^2 - 4\Delta x^2, \qquad \Delta \equiv 5 \pmod{8}.
\end{aligned}\]

Ist $\Delta \equiv 1 \pmod{8}$, so muß der dritte Koeffizient der Form $(a, b, c)$ gerade sein. Ist $\Delta \equiv 0 \pmod{4}$, so können wir $c$ gerade annehmen, indem wir nötigenfalls zu der Parallelform $(a, b+2a, a+b+c)$ übergehen. Zerfällt also $p$ in die beiden Primfaktoren $\pi, \pi'$, so ist
\Weq{e-3-160-1}{1}{\begin{aligned}
1) \quad & \pi = y + x\sqrt{\Delta},\\
2) \quad & \pi = y + 2x\sqrt{\Delta},
\end{aligned}}
und um die Multiplikationsformel \Go{\Here-e-3-157-10}{\S\,157, (10)}, \Go{\Here-e-3-157-17}{(17)} auf $\mu = \pi$ anzuwenden, haben wir im letzteren Falle $x$ durch $2x$ zu ersetzen. Wir können also in allen Fällen $cx$ gerade und daher $\varepsilon = \pm 1$ annehmen.

Die in den Darstellungen \Go{\Here-e-3-160-1}{(1)}, 1), 2) liegenden Bedingungen für den Modul 2 lassen sich in die eine zusammenfassen:
\[\pi \equiv 1 \pmod{2}.\]

Setzen wir, wenn $N(\pi) = p$ ist, für den Augenblick zur Abkürzung:
\Weq{}{2}{\begin{aligned}
\varphi(x) &= A_1x + A_3x^3 + \cdots + A_{p-2}x^{p-2} + x^p,\\
\psi(x) &= 1 + A_{p-2}x^2 + \cdots + A_3x^{p-3} + A_1x^{p-1},
\end{aligned}}
so ist nach \Go{\Here-e-3-157-18}{\S\,157, (18)}, \Go{\Here-e-3-157-19}{(19)}
\Weq{}{3}{A_1 = \pm\pi,}
und
\Weq{e-3-160-4}{4}{\pm \boldsymbol{s}(\pi u) = \frac{\varphi(\boldsymbol{s})}{\psi(\boldsymbol{s})},}
und daraus ergibt sich durch Differentiation nach $u$:
\Weq{e-3-160-5}{5}{\pm \frac{\pi \boldsymbol{s}'(\pi u)}{\boldsymbol{s}'(u)} = \frac{\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi(\boldsymbol{s})\psi'(\boldsymbol{s})}{\psi(\boldsymbol{s})^2}.}

Nach \Go{\Here-e-3-155-5}{\S\,155, (5)} ist aber
\[\boldsymbol{s}'(u)^2 = 1 - \tfrac{1}{4}\lambda \boldsymbol{s}^2 + \boldsymbol{s}^4,\]
\NFolio{3}{595}und aus \Go{\Here-e-3-160-5}{(5)} ergibt sich durch Quadrieren mit Benutzung von \Go{\Here-e-3-160-4}{(4)}:
\[\pi^2 \frac{4\psi(\boldsymbol{s})^4 - \lambda\varphi(\boldsymbol{s})^2\psi(\boldsymbol{s})^2 + 4\psi(\boldsymbol{s})^4}{4 - \lambda \boldsymbol{s}^2 + 4\boldsymbol{s}^4} = [\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi'(\boldsymbol{s})\psi(\boldsymbol{s})]^2.
\Sic{3x842}\Sic{3x841}\]

Da rechts eine ganze Funktion von $\boldsymbol{s}$ steht, so muß auf der linken Seite der Zähler durch den Nenner teilbar sein (was sich auch aus der Betrachtung der Nullpunkte ergibt), und es folgt:
\[\pi^2 \Phi = [\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi(\boldsymbol{s})\psi'(\boldsymbol{s})]^2,\]
wo $\Phi$ eine ganze Funktion von $\boldsymbol{s}$ ist, deren Koeffizienten ganze Zahlen in $\mathfrak{L}$ sind. Es muß also $\Phi$ das Quadrat einer ganzen Funktion sein, deren Koeffizienten gleichfalls ganze algebraische Zahlen sind (Bd.~I, \Go{\Here-s-1-2}{\S\,2}; Bd.~II, \Go{\Here-s-2-142}{\S\,159}), und es ergibt sich daraus für ein variables $x$:
\Weq{e-3-160-6}{6}{\varphi'(x)\psi(x) - \psi'(x)\varphi(x) \equiv 0 \pmod{\pi}.}

Hiernach läßt sich beweisen, daß die Koeffizienten $A_1, A_3, A_5, \ldots, A_{p-2}$ alle durch $\pi$ teilbar sind.

Von $A_1$ wissen wir das schon. Nehmen wir also an, es sei bewiesen für
\[A_1, A_3, \ldots, A_{2\nu-1} \quad (2\nu+1 < p),\]
so folgt:
\[\begin{aligned}
\varphi(x) &\equiv A_{2\nu+1}x^{2\nu+1} + \cdots\\
\varphi'(x) &\equiv (2\nu+1)A_{2\nu+1}x^{2\nu} + \cdots \pmod{\pi}\\
\psi(x) &\equiv 1 + A_{p-2}x^2 + \cdots\\
\psi'(x) &\equiv 2A_{p-2}x + \cdots
\end{aligned}\]

Suchen wir also in \Go{\Here-e-3-160-6}{(6)} den Koeffizienten von $x^{2\nu}$, so folgt:
\[(2\nu+1)A_{2\nu+1} \equiv 0 \pmod{\pi}.\]

Da $2\nu+1 < p$ und $p$ eine Primzahl ist, so ist $2\nu+1$ relativ prim zu $\pi$, und es folgt:
\Weq{}{7}{A_{2\nu+1} \equiv 0 \pmod{\pi}.}

Setzen wir in \Go{\Here-e-3-160-4}{(4)} für $u$ einen der Werte $2\alpha\xi/\mu$, \Go{\Here-e-3-158-9}{\S\,158, (9)}, so wird $\boldsymbol{s}(u)$ eine Wurzel der Ideal-Teilungsgleichung \Go{\Here-e-3-158-10}{\S\,158, (10)}, und es folgt:
\[\pm \boldsymbol{s}(\pi u) \equiv [\boldsymbol{s}(u)]^p \pmod{\pi},\]
und wenn wir ein Quadrat erheben\Sic{3x843}:
\Weq{}{8}{\boldsymbol{s}(\pi u)^2 \equiv [\boldsymbol{s}(u)]^{2p} \pmod{\pi}.}

Insbesondere ist also
\Weq{}{9}{\boldsymbol{s}(u)^2 \equiv \boldsymbol{s}(u)^{2p} \pmod{\pi},}
wenn
\Weq{e-3-160-10}{10}{\pi \equiv \pm 1 \pmod{\mathfrak{m}}}
\NFolio{3}{596}ist. Die Zahl $\boldsymbol{s}(u)^2$ erzeugt den Körper $\mathfrak{T}_{\mathfrak{m}}$. Es ist außerdem
nach \Go{\Here-s-3-122}{\S\,122} für jede Zahl $\varrho$ in $\mathfrak{L}$:
\Weq{}{11}{\varrho \equiv \varrho^{p} \pmod{\mathfrak{P}},}
wenn $\mathfrak{P}$ ein in $\pi$ aufgehendes Primideal in $\mathfrak{L}$ ist, und folglich ist
für jede ganze Zahl $\tau$ in $\mathfrak{T}_{\mathfrak{m}}$, wenn $\mathfrak{P}'$ ein Primideal in $\mathfrak{T}_{\mathfrak{m}}$ ist:
\Weq{}{12}{\tau^{p} \equiv \tau \pmod{\mathfrak{P}'},}
wenn die Bedingungen \Go{\Here-e-3-160-10}{(10)} und \Go{\Here-e-3-160-1}{(1)} erfüllt sind.

Daraus ergibt sich:

8. \emph{Damit eine in $\Omega$ existierende Primzahl $\pi$ im Körper $\mathfrak{T}_{\mathfrak{m}}$ in Primideale ersten Grades zerfalle, ist notwendig und hinreichend, daß}
\[\begin{aligned}
\pi &\equiv 1 \pmod{2}, \\
\pi &\equiv \pm 1 \pmod{\mathfrak{m}}.
\end{aligned}\]

Von einer gewissen endlichen Anzahl von Primzahlen (die in
den Diskriminanten der auftretenden Gleichungen aufgehen) ist
dabei abgesehen.

\WSec{3}{161}{Zahlgruppen und Idealgruppen.}{Zahlgruppen und Idealgruppen.}
Wie in \Go{\Here-s-3-98}{\S\,98} und \Go{\Here-s-3-106}{\S\,106} bezeichne ich mit $O$ die Gesamtheit
der ganzen und gebrochenen Zahlen des quadratischen Körpers $\Omega$,
nach Ausschluß aller Zahlen, die zu einem beliebig angenommenen
$S$ nicht teilerfremd sind. $S$ kann eine rationale Zahl, eine Zahl
in $\Omega$ oder auch ein Ideal sein. Ich will es den \Example{42}\emph{Exkludenten}
nennen. In den drei Abhandlungen „über Zahlgruppen in algebraischen
Körpern“\footnote{Mathematische Annalen Bd.~48, 49, 50.} habe ich gewisse Systeme von Zahlen aus $O$
unter dem Namen \Example{175}\emph{Zahlgruppen} zusammengefaßt, die dadurch
definiert waren, daß das \emph{Produkt} und der \emph{Quotient} je zweier
Zahlen einer solchen Gruppe in derselben Gruppe enthalten waren.
Eine solche Zahlgruppe kann niemals die Zahl Null enthalten,
enthält aber sicher die Zahl 1\footnote{Fueter nennt diese Gruppen „\emph{Zahlstrahlen}“. Vgl. Fueter, Die
Theorie der Zahlstrahlen I, II; Crelle, Bd.~130, 132.}.

Im gleichen Sinne wie von Zahlgruppen können wir auch von
\emph{Idealgruppen} reden, die ebenfalls ihren Exkludenten haben
können. Es kommen hierbei natürlich auch gebrochene Ideale
vor, und man bedient sich dabei nicht ohne Nutzen der Darstellungsweise
durch die \emph{Funktionale} (Bd.~II, \Go{\Here-s-2-151}{\S\,169}).

\NFolio{3}{597}Die Gesamtheit der ganzen und gebrochenen Zahlen des Körpers $\Omega$, der wir
einen beliebigen Exkludenten $S$ beilegen, bildet die Zahlgruppe $O$ und die
Gesamtheit der Ideale $\overline{O}$ in dem gleichen Sinne eine \emph{Idealgruppe}.

Ebenso bildet die Gesamtheit der \emph{numerischen Einheiten} eine Zahlgruppe $E$
und die Gesamtheit der \emph{funktionalen Einheiten} eine Idealgruppe $\overline{E}$.

Die Multiplikation zweier Gruppen $A$ und $B$ zu dem Produkt $AB$ geschieht
dadurch, daß man jedes Element von $A$ mit jedem Element von $B$
multipliziert. Ist $A$ eine Zahlgruppe, so ist $\overline{E}A$ eine
Idealgruppe. Diese enthält aber nur Hauptideale und kann daher
\emph{Hauptidealgruppe} genannt werden.

Wenn die ganze Gruppe $O$ in eine \emph{endliche Anzahl von Nebengruppen} nach $A$
zerfällt:
\Weq{}{1}{O = A\alpha_1 + A\alpha_2 + \cdots + A\alpha_j,}
so heißt die Zahl $j$ der Index von $A$ und wird mit
\Weq{}{2}{j = (O, A)}
bezeichnet (wie in \Go{\Here-s-3-100}{\S\,100}).

Wir sprechen den ersten Satz aus:

1. \emph{Ist $A$ eine Zahlgruppe mit endlichem Index $j$, und $\eta$ eine
beliebige Zahl in $O$, so ist $\eta^j$ in $A$ enthalten.}

Denn von der unbegrenzten Reihe der Potenzen $1, \eta, \eta^2, \eta^3, \dots$,
müssen zwei verschiedene Glieder in derselben Nebengruppe $A\alpha_i$
enthalten sein, und ihr Quotient, der ja auch eine Potenz von $\eta$ ist, ist
in $A$ enthalten. Der niedrigste Exponent $r$, für den $\eta^r$ in $A$
enthalten ist, erweist sich in bekannter Weise als Teiler von $j$.

2. \emph{Ist $A$ eine Zahlgruppe mit endlichem Index, so läßt sich auch
die Idealgruppe $\overline{O}$ nach $\overline{E}A$ in eine endliche Zahl von
Nebengruppen zerlegen}:
\Weq{e-3-161-3}{3}{\begin{aligned}
\overline{O} &= \overline{A}_1 + \overline{A}_2 + \cdots + \overline{A}_h,\\
&= A\mathfrak{a}_1 + A\mathfrak{a}_2 + \cdots + A\mathfrak{a}_h,
\end{aligned}}
und zwar können wir darin $\mathfrak{a}_1,\Br  \mathfrak{a}_2,\Br  \dots,\Br 
\mathfrak{a}_h$ als \emph{ganze Ideale} in $\overline{O}$ wählen, da wir jedes
gebrochene Ideal in $\overline{O}$ nach 1. durch Multiplikation mit einer
Zahl in $A$ in ein ganzes Ideal verwandeln können. Wir brauchen nur für
$\eta$ eine Zahl zu wählen, die durch den Nenner des Ideals teilbar ist, und
mit einer genügend hohen Potenz von $\eta$ zu multiplizieren.

\NFolio{3}{598}Die Zahl
\Weq{}{4}{h = (\overline{O},\, \overline{E}A)}
heißt die \emph{Klassenzahl des Körpers $\Omega$ nach $A$}, und das System
$A\mathfrak{a}_1,\Br  A\mathfrak{a}_2,\Br  \ldots,\Br  A\mathfrak{a}_h$ die \emph{Idealklassen nach $A$}. Den Satz 2. können
wir nach den allgemeinen Gruppensätzen im \Go{\Here-s-3-100}{\S\,100}, 12. beweisen.
Danach ist:
\[\begin{aligned}
(\overline{O},\, \overline{E}A) &= (\overline{O},\, \overline{E}O)\,(\overline{E}O,\, \overline{E}A), \\
(\overline{E}O,\, \overline{E}A) &= (\overline{E}O,\, \overline{E}EA) = (O,\, EA), \\
(O,\, EA)\,(EA,\, A) &= (O,\, A), \\
(EA,\, A) &= (E,\, E'),
\end{aligned}\]
wenn $E'$ die Gruppe der in $A$ enthaltenen numerischen Einheiten
bedeutet. Folglich ist
\Weq{}{5}{(\overline{O},\, \overline{E}A) = (\overline{O},\, \overline{E}O)\,\dfrac{(O,\, A)}{(E,\, E')},}
und $(\overline{O},\, \overline{E}O)$ ist die Zahl der absoluten Idealklassen in $\Omega$, also
eine endliche Zahl. Die Zahl $(E,\, E')$ ist im quadratischen Körper
mit negativer Diskriminante gleich 1, wenn $-1$ in $A$ vorkommt,
gleich 2, wenn $-1$ nicht in $A$ vorkommt, und kann nur in den
beiden Ausnahmefällen $\Delta = -4$, $\Delta = -3$ bis zu 4 oder bis
zu 6 ansteigen.

Gehören $\mathfrak{a}_1, \mathfrak{a}_1'$ einer Klasse $\overline{A_1}$ an, und $\mathfrak{a}_2, \mathfrak{a}_2'$ einer Klasse
$\overline{A_2}$, so gehören die Produkte $\mathfrak{a}_1 \mathfrak{a}_2$ und $\mathfrak{a}_1' \mathfrak{a}_2'$ in \emph{dieselbe Klasse}, die
wir die Klasse $\overline{A_1}\,\overline{A_2}$ nennen. Die Klassen lassen sich also komponieren und
bilden eine endliche Abelsche Gruppe, in der die
Hauptklasse $\overline{E}A$ die Einheit ist.

Eine Zahlgruppe $A$ soll \emph{Kongruenzgruppe} heißen, wenn
sie nicht nur aus einzelnen Zahlen, sondern aus ganzen \emph{Zahlklassen}
nach einem Modul $M$ besteht, d.\,h. wenn $\alpha$ zu $A$ gehört,
so sollen auch alle mit $\alpha$ nach dem Modul $M$ kongruenten Zahlen
zu $A$ gehören; $M$ soll der \emph{Modul der Kongruenzgruppe} heißen.
Eine Kongruenzgruppe hat immer einen endlichen Index, weil ja
schon die Anzahl der Zahlklassen nach dem Modul $M$ endlich ist.
Statt $M$ kann man auch jedes Vielfache von $M$ als Modul wählen.
Darum gewinnen wir auch keinen allgemeineren Begriff, wenn
wir für $M$ ein Ideal nehmen. Wir können sogar $M$ als natürliche
Zahl annehmen.

Wenn ein Ideal $\mathfrak{m}$ relativ prim zu $M$ ist, so kann man in
jeder durch $\alpha$ repräsentierten Zahlklasse eine Zahl $\alpha_0$ aus der
Kongruenz
\Weq{e-3-161-6}{6}{\Folio{3}{599}\alpha_0 = \alpha + M\vartheta \equiv 0 \pmod{\mathfrak{m}}}
bestimmen, worin $\vartheta$ eine ganze Zahl in $\Omega$ ist.

Daraus folgt, daß jedes im Exkludenten aufgehende Primideal
$\mathfrak{e}$ in $M$ aufgehen muß, weil sonst $\alpha_0$ für $\mathfrak{m} = \mathfrak{e}$ durch $\mathfrak{e}$
teilbar wäre.

Haben $\alpha$ und $M$ einen gemeinschaftlichen Teiler, so haben
alle Zahlen der Form $\alpha + M\xi$, in der $\xi$ eine beliebige Zahl ist,
denselben gemeinschaftlichen Teiler mit $M$. Es gibt aber in $A$
auch Zahlen, die relativ prim zu $M$ sind, z.\,B. die Zahl 1. Es
gilt dann der folgende Satz:

3. \emph{Ist $\mathfrak{m}$ relativ prim zu $M$, so kann man in $A$
eine durch $\mathfrak{m}$ teilbare ganze Zahl $\alpha_0 = \mathfrak{m}\mathfrak{n}$ von der
Art bestimmen, daß $\mathfrak{n}$ zu $M$ und einem beliebig
gegebenen Ideal $\mathfrak{c}$ relativ prim wird.}

Hat man nämlich nach \Go{\Here-e-3-161-6}{(6)} eine durch $\mathfrak{m}$ teilbare Zahl
\[\alpha_0 = \mathfrak{m}\mathfrak{n}\]
bestimmt, die zu $M$ teilerfremd ist, so erhält man andere solche
Zahlen:
\[\alpha_0' = \alpha_0 + M\xi = \mathfrak{m}\mathfrak{n}',\]
wenn
\[\xi = \mathfrak{m}\mathfrak{x}\]
eine beliebige durch $\mathfrak{m}$ teilbare ganze Zahl ist. Ist nun $\mathfrak{q}$ ein in $\mathfrak{c}$,
aber nicht in $\alpha_0$ aufgehendes Primideal, so nehme man $\mathfrak{x}$ durch
$\mathfrak{q}$ teilbar an, dann ist $\mathfrak{n}'$ nicht durch $\mathfrak{q}$ teilbar. Geht aber $\mathfrak{q}$ in $\mathfrak{c}$
und in $\alpha_0$ auf, so nehme man $\mathfrak{x}$ durch $\mathfrak{q}$ nicht teilbar an; dann
ist auch $\mathfrak{n}'$ nicht durch $\mathfrak{q}$ teilbar.

Daraus folgt:

4. \emph{Ist $\mathfrak{m}$ ein beliebiges zu $M$ teilerfremdes Ideal,
so gibt es in jeder Idealklasse $\overline{A_\nu}$ Ideale, die zu $\mathfrak{m}$
relativ prim sind.}

Man nehme, um dies zu beweisen, ein Ideal $\mathfrak{b}$ in der Klasse
$(\overline{A_\nu})^{-1}$ und bestimme nach 3. eine Zahl
\[\alpha = \mathfrak{a}\mathfrak{b},\]
so daß $\mathfrak{a}$ relativ prim zu $\mathfrak{m}$ ist, dann gehört $\mathfrak{a}$ in die Klasse $\overline{A_\nu}$
und genügt der Forderung des Satzes 4.

\WSec{3}{162}{Die durch ein Ideal teilbaren Ideale der Hauptklasse.}{Die durch ein Ideal teilbaren Ideale der Hauptklasse.}
\emph{Es soll jetzt unter $\Omega$ der quadratische Körper mit
negativer Grundzahl $\Delta$ verstanden werden.}

\NFolio{3}{600}In diesem Körper sei $A$ eine Kongruenzgruppe mit dem Modul
$M$ und dem Exkludenten $S$. Die Gruppe $A$ enthält, wie wir gesehen
haben, unendlich viele \emph{ganze} Zahlen. Wir fragen nach
der Anzahl $T(t)$ der ganzen Zahlen in $A$, die durch irgend ein
gegebenes ganzes zu $M$ teilerfremdes Ideal $\mathfrak{m}$ teilbar sind, deren
Norm nicht größer als die positive Zahl $t$ ist.

Es sei $(\alpha_1, \alpha_2)$ eine Basis von $\mathfrak{m}$, also nach \Go{\Here-e-3-91-11}{\S\,91, (11)}:
\Weq{}{1}{\alpha_1 = a_{22}\,a, \quad \alpha_2 = a_{22}\,\dfrac{b + \sqrt{\Delta}}{2}.}
Hierin bedeute $a_{22}$ die größte in $\mathfrak{m}$ aufgehende ganze rationale
Zahl, $a_{22}\,a$ die kleinste durch $\mathfrak{m}$ teilbare ganze rationale Zahl;
$b$ ist eine Wurzel der Kongruenz:
\[b^2 \equiv \Delta \pmod{4a},\]
und es ist:
\Weq{}{2}{\Delta = b^2 - 4ac.}
\Weq{e-3-162-3}{3}{\Tight N(\mathfrak{m}) = a_{22}^2\,a.}
Da $\mathfrak{m}$ relativ prim zu $M$ vorausgesetzt ist, so können wir nach
\Go{\Here-e-3-161-6}{\S\,161, (6)} in jeder in $A$ vorkommenden Zahlklasse nach $M$ eine
durch $\mathfrak{m}$ teilbare Zahl $\alpha_0$ bestimmen. Diese Zahl hat die Form
\[\alpha_0 = x_0\alpha_1 + y_0\alpha_2,\]
und wenn wir
\Weq{}{4}{\begin{aligned} \alpha &= \alpha_0 + M(x\alpha_1 + y\alpha_2) \\ &= (x_0 + Mx)\alpha_1 + (y_0 + My)\alpha_2 \end{aligned}}
setzen und $x, y$ alle positiven und negativen ganzen rationalen
Zahlen durchlaufen lassen, so durchläuft $\alpha$ die Gesamtheit der
durch $\mathfrak{m}$ teilbaren und nach $M$ mit $\alpha_0$ kongruenten ganzen Zahlen
der Gruppe $A$.

Um alle durch $\mathfrak{m}$ teilbaren ganzen Zahlen in $A$ zu erhalten,
haben wir ein vollständiges Restsystem nach $M$ in $\Omega$ zu suchen
und darunter die in $A$ enthaltenen durch $\mathfrak{m}$ teilbaren Zahlen $\alpha_0$
auszuwählen.

Soll die Norm dieser Zahl $\alpha$ nicht größer als $t$ sein, so ergibt
sich dafür, wenn wir die quadratische Form
\[a x^2 + b x y + c y^2\]
mit $\varphi(x, y)$ bezeichnen, die Bedingung:
\[\varphi(x_0 + Mx, \; y_0 + My) \leqq \dfrac{t}{a_{22}^2\,a}, \qquad [\S\,91, (2), (4)].\]

\NFolio{3}{601}Nehmen wir in einer Ebene ein rechtwinkeliges Koordinatensystem
$X, Y$ an, und bezeichnen als \emph{Gitterpunkte} die Punkte
mit den Koordinaten
\[X = (x_0 + Mx)\, a_{22}\, \sqrt{\dfrac{a}{t}},\]
\[\Tight Y = (y_0 + My)\, a_{22}\, \sqrt{\dfrac{a}{t}},\]
worin $x_0, y_0$ festgehalten werden und $x, y$ alle ganzen rationalen
Zahlen durchläuft, so wird durch dieses Gitter die Ebene in
Quadrate geteilt, deren Fläche
\[\delta^2 = M^2\, \dfrac{a_{22}^2\, a}{t}\]
ist, und wenn $T_0$ die Anzahl der Gitterpunkte ist, die innerhalb
der Ellipse
\[\varphi(X, Y) = 1\]
oder auf ihrer Grenze liegen, so ist $T_0\,\delta^2$ für ein unendliches $t$
gleich dem Flächeninhalt dieser Ellipse, also gleich $\dfrac{\pi}{\sqrt{-\Delta}}$\Sic{3x845}.

Berücksichtigt man noch die Flächenelemente $\delta^2$, die von der
Peripherie der Ellipse durchschnitten werden, aus denen man ein
Maß für den Fehler dieser Flächenbestimmung erhält, so ist
\Weq{e-3-162-5}{5}{T_0 = \dfrac{\pi t}{M^2\, a_{22}^2\, a\, \sqrt{-\Delta}} + R_0\sqrt{t},}
worin $R_0$ eine mit unendlich wachsendem $t$ endlich bleibende
Größe ist [Bd.~II, \Go{\Here-s-2-189}{\S\,194}, (6)].

Einen solchen Ausdruck erhalten wir für jedes $\alpha_0$, und wenn
wir diese Ausdrücke alle addieren, so erhalten wir mit Rücksicht
auf \Go{\Here-e-3-162-3}{(3)} den Satz:

\emph{Ist $A$ eine Kongruenzgruppe mit dem Modul $M$
und $\mathfrak{m}$ ein zu $M$ teilerfremdes Ideal in $\Omega$, ferner $T$
die Anzahl der in $\overline{E}A$ enthaltenen ganzen Hauptideale,
deren Norm\Sic{3x846} nicht größer als $t$ ist, so ist}
\Weq{e-3-162-6}{6}{T = \dfrac{g t}{N(\mathfrak{m})} + R\sqrt{t},}
\emph{worin $g$ eine von $\mathfrak{m}$ und $t$ unabhängige, von Null
verschiedene Zahl und $R$ eine mit unendlich wachsendem $A$\Sic{3x844} endliche}
\emph{Funktion von $t$ ist.}

\NFolio{3}{602}Die Konstante $g$ ist nach \Go{\Here-e-3-162-5}{(5)} näher bestimmt:
\Weq{}{7}{g = \frac{\gamma\,\pi}{M^2\sqrt{-\Delta}},}
wenn $\gamma$ die Anzahl der in $A$ enthaltenen Zahlklassen nach dem Modul $M$ ist.

Will man unter $T$ die Anzahl der ganzen Ideale der Hauptklasse $\overline{E}A$ verstehen, deren Norm nicht größer als $t$ ist, so bleibt \Go{\Here-e-3-162-6}{(6)} auch dann noch bestehen, nur hat man, wenn $-1$ in $A$ vorkommt, die Zahl $g$ zu halbieren, und in den beiden Ausnahmefällen $\Delta = -4$, $\Delta = -3$ möglicherweise noch durch 4 oder durch 6 zu teilen.

\WSec{3}{163}{Die Dirichletschen Summen.}{Die Dirichletschen Summen.}
Wir verstehen jetzt unter $\overline{O}$ die Idealgruppe der sämtlichen Ideale in $\Omega$ (mit Rücksicht auf den Exkludenten $S$); $A$ sei eine Kongruenzgruppe und
\Weq{}{1}{\overline{A} = \overline{E}A,}
die Gruppe der entsprechenden Hauptideale. Wir zerlegen $\overline{O}$ nach \Go{\Here-e-3-161-3}{\S\,161, (3)} in die \emph{Klassen} nach $A$:
\Weq{}{2}{\overline{O} = \overline{A}_1 + \overline{A}_2 + \cdots + \overline{A}_h,}
und betrachten die Summen:
\Weq{e-3-163-3}{3}{S_i = \sum\limits^{\mathfrak{a}_i}\frac{1}{(N\mathfrak{a}_i)^s},}
worin $s$ eine positive Variable $> 1$ bedeutet, und $\mathfrak{a}_i$ die sämtlichen ganzen Ideale einer Klasse $\overline{A}_i$ durchläuft.

Die Summen $S_i$ formen wir in folgender Weise um:

Da $N(\mathfrak{a}_i)$ eine der Zahlen 1, 2, 3, \dots\ sein muß, so bezeichnen wir mit $a_\nu$ die Anzahl der Ideale der Klasse $\overline{A}_i$, deren Norm $= \nu$ ist, und erhalten
\Weq{}{4}{S_i = a_1 + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \frac{a_4}{4^s} + \cdots}
wobei, wenn eine Zahl $\nu$ unter der $N(\mathfrak{a}_i)$\Sic{3x847} nicht vorkommt, $a_\nu = 0$ zu setzen ist.
Bezeichnen wir mit $Z(\nu)$ die Anzahl der Ideale der Klasse $\overline{A}_i$, deren Norm nicht größer als $\nu$ ist, so erhalten wir für $Z(\nu)$ aus der Formel \Go{\Here-e-3-162-6}{(6) des vorigen Paragraphen} einen Grenzwert:
\NFolio{3}{603}Wir nehmen nach \Go{\Here-s-3-161}{\S\,161}, 4. in der Klasse $(A_i)^{-1}$ ein zu $M$ teilerfremdes Ideal $\mathfrak{m}$ und lassen in
\Weq{}{5}{\mathfrak{m}\,\mathfrak{a}_i = \overline{\alpha}}
$\mathfrak{a}_i$ die Ideale der Klasse $\overline{A}_i$, und folglich $\overline{\alpha}$ die durch $\mathfrak{m}$ teilbaren Ideale der Hauptklasse durchlaufen; ist dann
\[N(\mathfrak{a}_i) \leqq \nu,\]
so ist
\[N(\mathfrak{m})\,N(\mathfrak{a}_i) = N(\alpha) \leqq \nu\,N(\mathfrak{m}).\]
Bedeutet wie früher $T$ die Anzahl der durch $\mathfrak{m}$ teilbaren Ideale der Hauptklasse, deren Norm nicht größer als $t$ ist, so ist, wenn $t = \nu N(\mathfrak{m})$ gesetzt wird,
\[Z(\nu) = T,\]
und aus der Formel \Go{\Here-e-3-162-6}{\S\,162, (6)} ergibt sich
\Weq{e-3-163-6}{6}{Z(\nu) = g\nu + R_\nu\sqrt{\nu},}
worin $g$ eine Zahl, die für alle Klassen $\overline{A}_i$ dieselbe ist, und $R_\nu$ eine Funktion von $\nu$ bedeutet, die mit unendlich wachsendem $\nu$ nicht unendlich wird.

Nach der Bedeutung von $a_\nu$ ist
\Weq{}{7}{a_\nu = Z(\nu) - Z(\nu - 1), \quad Z(0) = 0}
und folglich
\Weq{}{8}{S_i = \sum\limits_{0,\,\infty}^{\nu}\frac{Z(\nu) - Z(\nu - 1)}{\nu^s}.\Sic{3x848}}

Setzen wir für $Z(\nu)$ den Ausdruck \Go{\Here-e-3-163-6}{(6)}, so folgt:
\Weq{e-3-163-9}{9}{S_i = g\sum\frac{1}{\nu^s} + \sum R_\nu\sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right).}

Das zweite Glied dieser Summe:
\[\sum R_\nu\sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right)\]
ist unbedingt konvergent, solange $s > \frac{1}{2}$ ist, und ist daher eine stetige Funktion von $s$, die für $s = 1$ in
\[\sum\limits_{1,\,\infty}\frac{R_\nu}{\sqrt{\nu}\,(\nu+1)}\]
übergeht; denn es ist
\[\Lim\limits_{\nu=\infty} \nu^{s+\frac{1}{2}} R_\nu \sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right) = s\Lim R_\nu\]
\NFolio{3}{604}endlich. Die erste Summe in \Go{\Here-e-3-163-9}{(9)} ist
\Weq{}{10}{\sum\frac{1}{\nu^s} = \frac{1}{s-1} + C_s,}
wo $C_s$ für $s = 1$ endlich bleibt, nämlich in den Wert der Eulerschen Konstante $0{,}5772\dots$ übergeht (Bd.~II, S.~723).

Berücksichtigt man dies, so ergibt sich aus \Go{\Here-e-3-163-9}{(9)} das Resultat:

5. \emph{Hat $S_i$ die Bedeutung \Go{\Here-e-3-163-3}{(3)}, so ist}
\Weq{e-3-163-11}{11}{S_i = \frac{g}{s-1} + C_i,}
\emph{worin $g$ eine von der besonderen Klasse $\overline{A}_i$ unabhängige von Null verschiedene Konstante ist, und $C_i$ eine von $\overline{A}_i$ abhängige Funktion von $s$, die für $s = 1$ endlich bleibt.}

Die Gruppe $h$ten Grades der Idealklasse $\overline{A}_i$ ist eine Abelsche\Sic{3x849}, und es gibt daher $h$ Charaktere $\chi_\varkappa(\overline{A}_i)$, die sämtlich $h$te Einheitswurzeln sind, darunter der \emph{Hauptcharakter} $\chi_1$, der für jede Klasse $= 1$ ist. Ebenso hat für die Hauptklasse $\overline{A}_1$ jeder der Charaktere den Wert $+1$. Für diese Charaktere bestehen die Sätze:
\Weq{e-3-163-12}{12}{\begin{aligned}
&\sum\limits^{i}\chi_\varkappa(\overline{A}_i) = 0, \quad \sum\limits^{\varkappa}\chi_\varkappa(\overline{A}_i) = 0, \\
&\varkappa = 2,3,\dots,h, \quad i = 2,3,\dots,h, \\
&\sum\limits^{i}\chi_1(\overline{A}_i) = h, \quad \sum\limits^{\varkappa}\chi_\varkappa(\overline{A}_1) = h
\end{aligned}}
(Bd.~II, \Go{\Here-s-2-11}{\S\,13}). Wenn das \emph{ganze Ideal} $\mathfrak{a}$ in $\overline{O}$ in die Klasse $\overline{A}$ gehört, so setzen wir für jedes $\chi$:
\Weq{e-3-163-13}{13}{\chi(\mathfrak{a}) = \chi(\overline{A}),}
und haben so für jedes Ideal in $\overline{O}$ die \emph{Charaktere nach der Gruppe} $A$ bestimmt. Für irgend zwei Ideale $\mathfrak{a}$ und $\mathfrak{b}$ aus $\overline{O}$ besteht die Relation:
\Weq{e-3-163-14}{14}{\chi(\mathfrak{a})\,\chi(\mathfrak{b}) = \chi(\mathfrak{ab}).}

Nun bilden wir aus $S_i$ die $h$ Summe:\Sic{3x850}
\Weq{}{15}{Q_\varkappa = \sum\limits^{i}\chi_\varkappa(\overline{A}_i)\,S_i,}
wofür wir nach \Go{\Here-e-3-163-3}{(3)} und \Go{\Here-e-3-163-13}{(13)} auch setzen können:
\Weq{e-3-163-16}{16}{Q = \sum\limits^{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{(N\mathfrak{a})^s}.}

\NFolio{3}{605}Darin kann $\chi$ jeder der Charaktere $\chi_\varkappa$ sein, und die Summe erstreckt sich über sämtliche Ideale $\mathfrak{a}$ von $\overline{O}$. Nach \Go{\Here-e-3-163-11}{(11)} ist, wenn wir
\[G_\varkappa = \sum\limits^{i}\chi_\varkappa(\overline{A}_i)\,C_i\]
setzen,
\Weq{e-3-163-17}{17}{\begin{aligned}
Q_1 &= \frac{hG}{s-1} + G_1, \\
Q_\varkappa &= G_\varkappa, \quad \varkappa > 1.
\end{aligned}\Sic{3x851}}
worin die $G_1, G_2, \dots, G_h$ \emph{Funktionen von $s$ sind, die für $s = 1$ einen endlichen Wert behalten.}

Die Summen $Q$ lassen sich in derselben Weise umformen, die wir schon im \Go{\Here-s-2-192}{\S\,197} des zweiten Bandes kennen gelernt haben.

Danach ist, wenn $\mathfrak{p}$ irgend ein Primideal in $\overline{O}$ bedeutet:
\[\begin{aligned}
\frac{1}{1 - \chi(\mathfrak{p})N(\mathfrak{p})^{-s}} &= 1 + \chi(\mathfrak{p})N(\mathfrak{p})^{-s} + \chi(\mathfrak{p})^2 N(\mathfrak{p})^{-2s} + \cdots \\
&= 1 + \frac{\chi(\mathfrak{p})}{N(\mathfrak{p})^s} + \frac{\chi(\mathfrak{p}^2)}{N(\mathfrak{p}^2)^s} + \frac{\chi(\mathfrak{p}^3)}{N(\mathfrak{p}^3)^s} + \cdots,
\end{aligned}\]
und da sich alle Ideale $\mathfrak{a}$ als Produkte solcher Ideale $\mathfrak{p}$ darstellen lassen, so folgt:
\Weq{e-3-163-18}{18}{Q = \prod\,\frac{1}{1 - \chi(\mathfrak{p})N(\mathfrak{p})^{-s}},}
worin sich das unendliche Produkt $\prod$ auf alle Primideale $\mathfrak{p}$ in $\overline{O}$ erstreckt.

Zu jedem Ideal $\mathfrak{a}$ in $\overline{O}$ \emph{gehört} ein gewisser Exponent $\varphi$, d.\,h.\ es gibt einen gewissen niedrigsten positiven Exponenten $\varphi$, für den $\mathfrak{a}^\varphi$ in der Hauptklasse $\overline{A}_1$ enthalten ist. Die Zahl $\varphi$ ist immer ein Teiler der Klassenzahl $h$. Wir setzen:
\Weq{}{19}{h = \varepsilon\varphi.}

Gehört in diesem Sinne $\mathfrak{a}$ zum Exponenten $\varphi$, so sind sämtliche Charaktere $\chi_k(\mathfrak{a})$ $\varphi$te Einheitswurzeln, und jede $\varphi$te Einheitswurzel kommt darunter $\varepsilon$ mal vor (Bd.~II, \Go{\Here-u-2-sup2}{\S\,198}, 1.).

Gehört also $\mathfrak{p}$ zum Exponenten $\varphi$, so ist
\[\begin{aligned}
&[1 - \chi_1(\mathfrak{p})N(\mathfrak{p})^{-s}][1 - \chi_2(\mathfrak{p})N(\mathfrak{p})^{-s}]\cdots[1 - \chi_h(\mathfrak{p})N(\mathfrak{p})^{-s}] \\
&\qquad = [1 - N(\mathfrak{p})^{-\varphi s}]^\varepsilon,
\end{aligned}\]
und es folgt aus \Go{\Here-e-3-163-18}{(18)}:
\Weq{e-3-163-20}{20}{Q_1 Q_2 \cdots Q_h = \prod\,\frac{1}{[1 - N(\mathfrak{p})^{-\varphi s}]^\varepsilon}.}
\NFolio{3}{606}Es handelt sich nun um den Grenzwert, dem diese Ausdrücke sich nähern, wenn $s=1$ wird.

Was die linke Seite betrifft, so folgt aus \Go{\Here-e-3-163-17}{(17)}, daß
\Weq{e-3-163-21}{21}{\left\{\begin{aligned}
&\Lim (s-1)\,Q_1 = hg \text{ endlich und von Null verschieden,}\\
&\Lim Q_2\,Q_3\ldots Q_h \text{ endlich (vielleicht Null)}
\end{aligned}\right.}
ist. Zur Beurteilung der rechten Seite bemerken wir, daß die Primideale $\mathfrak{p}$ vom ersten oder vom zweiten Grade sind, und daß demnach $N(\mathfrak{p})$ gleich einer natürlichen Primzahl oder gleich dem Quadrat einer natürlichen Primzahl ist. Ferner stützen wir uns auf den bekannten Satz der Analysis, nach dem ein unendliches Produkt
\[(1-q_1)\,(1-q_2)\,(1-q_3)\ldots\]
unbedingt konvergiert und einen von Null verschiedenen Grenzwert hat, wenn
\[q_1+q_2+q_3+\cdots\]
eine unbedingt konvergente Reihe ist, und keines der $q_i=1$ ist.

Wir teilen danach die Primideale $\mathfrak{p}$ in zwei Arten, $\mathfrak{p}_1, \mathfrak{p}_2$, und zwar sollen die $\mathfrak{p}_1$ vom ersten Grade sein und zum Exponenten $\varphi=1$ gehören (also $\varepsilon=h$). Die $\mathfrak{p}_2$ sollen entweder vom zweiten Grade sein, oder zu einem höheren Exponenten $\varphi$ gehören. \emph{Es sind also $\mathfrak{p}_1$ die zur Hauptklasse $\overline{A}_1$ gehörigen Primideale ersten Grades.}

Dann ist
\[N(\mathfrak{p}_1)^{\varphi} = N(\mathfrak{p}_1) = p_1\]
eine natürliche Primzahl und
\[N(\mathfrak{p}_2)^{\varphi} = p_2^{k}\]
mindestens die 2te (höchstens die $2h$te) Potenz einer Primzahl. Nach dem erwähnten analytischen Satze ist dann das Produkt
\[\prod\bigl[1-N(\mathfrak{p}_2)^{-s\varphi}\bigr]^{\varepsilon}\]
für $s=1$ endlich und von Null verschieden, und es folgt aus \Go{\Here-e-3-163-20}{(20)}, \Go{\Here-e-3-163-21}{(21)} der Satz:

6. \emph{Der Grenzwert}
\[\Lim\limits_{s=1} \prod\,\dfrac{s-1}{\prod\bigl[1-N(\mathfrak{p}_1)^{-s}\bigr]^{h}}
\Sic{3x852}\]
\emph{ist endlich, wenn $\mathfrak{p}_1$ die Primideale ersten Grades der Hauptklasse $\overline{A}_1$ durchläuft.}

Ein besonderes Interesse nimmt die Frage in Anspruch, ob dieser Grenzwert verschwinden kann.

\NextFolio{3}{607}\WSec{3}{164}{Der Klassenkörper.}{Der Klassenkörper.}
Zu der Zahlgruppe $A$ in dem quadratischen Körper $\Omega$ soll ein algebraischer Körper über $\Omega$ existieren, den man mit $\mathfrak{K}$ oder $\mathfrak{K}(A)$ bezeichne, von dem wir nur voraussetzen wollen:

7. \emph{Definition des Klassenkörpers.}

\emph{Die Primideale $\mathfrak{p}_1$ ersten Grades der Hauptklasse $\overline{A}_1$, und nur diese, sollen im Körper $\mathfrak{K}(A)$ wieder in Primideale ersten Grades zerfallen.}

Es sind also nur die Primideale in $\Omega$, die wir vorhin mit $\mathfrak{p}_1$ bezeichnet haben, die in $\mathfrak{K}$ in Primideale ersten Grades zerfallen.

Eine beliebige endliche Anzahl von Primzahlen können dabei ausgenommen sein. Sie werden dann in den Exkludenten genommen.

Ist $n$ der relative Grad des Körpers $\mathfrak{K}$ über $\Omega$ und $p$ eine natürliche Primzahl, in der die Ideale $\mathfrak{p}_1$ und $\mathfrak{P}$ in $\Omega$ und $\mathfrak{K}$ aufgehen, und bezeichnet man mit $N_\Omega, N_\mathfrak{K}$ die absoluten Normen im Körper $\Omega$ und $\mathfrak{K}$, so ist
\[N_\mathfrak{K}(\mathfrak{P}) = N_\Omega(\mathfrak{p}_1) = p, \quad N_\mathfrak{K}(\mathfrak{p}_1) = p^n,\]
und folglich muß $\mathfrak{p}_1$ im Körper $\mathfrak{K}$ in $n$ Primideale $\mathfrak{P}$ zerfallen:
\Weq{}{1}{\mathfrak{p}_1 = \mathfrak{P}_1 \mathfrak{P}_2 \ldots \mathfrak{P}_n.}
Die Primideale, die in den Grundzahlen der Körper $\Omega$ oder $\mathfrak{K}$ aufgehen, sollen immer ausgeschlossen sein. Dann sind die $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$ voneinander verschieden.

Ob ein solcher Körper $\mathfrak{K}$ existiert, bleibt vorläufig unentschieden. Wir wollen untersuchen, was aus der Definition geschlossen werden kann.

Da in jedem Ideal $\mathfrak{p}_1$ $n$ Ideale $\mathfrak{P}$ aufgehen, so ist
\Weq{e-3-164-2}{2}{\prod \left[1 - N_\mathfrak{K}(\mathfrak{p}_1)^{-s}\right]^n = \prod \left[1 - N_\mathfrak{K}(\mathfrak{P})^{-s}\right],\Sic{3x853}}
worin sich das erste Produkt auf alle Ideale $\mathfrak{p}_1$ des Körpers $\Omega$, das zweite auf alle Ideale $\mathfrak{P}$ ersten Grades des Körpers $\mathfrak{K}$ erstreckt, und nach dem für jeden beliebigen Körper gültigen Satz I, \Go{\Here-s-2-192}{\S\,197} des II. Bandes hat
\Weq{e-3-164-3}{3}{(s-1)\prod \frac{1}{\left[1-N_\mathfrak{K}(\mathfrak{P})^{-s}\right]}}
für $s=1$ einen von Null verschiedenen endlichen Grenzwert, der dort auf die Klassenzahl im Körper $\mathfrak{K}$ zurückgeführt ist. Setzen wir zur Abkürzung
\Weq{}{4}{\Folio{3}{608}P = \prod \frac{1}{\left[1-N(\mathfrak{p}_1)^{-s}\right]},}
so ist nach \Go{\Here-e-3-164-2}{(2)} und \Go{\Here-e-3-164-3}{(3)} für $s=1$
\Weq{e-3-164-5}{5}{(s-1)\,P^n \text{ endlich und von Null verschieden,}}
und nach \Go{\Here-s-3-163}{\S\,163}, 6.:
\Weq{}{6}{(s-1)\,P^h \text{ endlich,}}
und wenn man hieraus $P$ eliminiert, so folgt:
\[(s-1)^{n-h} \text{ endlich.}\]
Also ist
\Weq{}{7}{n \geqq h.}

Daraus folgt der Satz:

8. \emph{Der Relativgrad $n$ des Klassenkörpers kann nicht kleiner sein als die Klassenzahl $h$ der Gruppe. Ist $n=h$, so ist $(s-1)P^h$ für $s=1$ nicht Null, und die Summen $Q_2, Q_3, \ldots, Q_h$ sind gleichfalls von Null verschieden.}

Kann man eine Gleichung in $\Omega$ vom Grade $h$ bilden, aus der sich ein Körper ableiten läßt, der die charakteristischen Eigenschaften des Klassenkörpers erkennen läßt, und ist der Grad dieses Körpers nicht größer als $h$, so folgt also, daß er auch nicht kleiner sein kann, also $= h$ sein muß. Damit ist die \emph{Irreduzibilität} der fraglichen Gleichung erwiesen.

Hierauf beruht der Nachweis der \emph{Irreduzibilität der Kreisteilungsgleichung}, den wir im \Go{\Here-u-2-sup2}{\S\,198} des II. Bandes gegeben haben. Dort trat an Stelle von $\Omega$ der Körper der rationalen Zahlen. Im nächsten Abschnitt werden wir noch weitere Anwendungen hiervon machen.

Ob es Gruppen gibt, bei denen der Grad des Klassenkörpers größer als die Klassenzahl ist, bleibt dahingestellt. Ich halte es für unwahrscheinlich.

Wir beweisen noch, daß es höchstens \emph{einen} Klassenkörper geben kann. Jeder solche Körper wird durch Adjunktion einer algebraischen Zahl $\xi$ zu $\Omega$ erzeugt.

Es sei $\xi$ eine den Klassenkörper $\mathfrak{K} = \Omega(\xi)$ erzeugende \emph{ganze Zahl}, die also einer in $\Omega$ irreduzibelen Gleichung
\Weq{}{8}{f(\xi) = \xi^n + \alpha_1 \xi^{n-1} + \alpha_2 \xi^{n-2} + \cdots + \alpha_n = 0}
genügt, in der die $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ ganze Zahlen in $\Omega$ sind.

\NFolio{3}{609}Jede ganze Zahl $\eta$ des Körpers $\mathfrak{K}$ kann (Bd.~I, \Go{\Here-s-1-144}{\S\,151}) in der
Form dargestellt werden:
\[\eta = \frac{\varphi(\xi)}{f'(\xi)},\]
worin $\varphi(\xi)$ ganze Koeffizienten in $\Omega$ hat. Man kann dies in die
Form setzen:
\Weq{e-3-164-9}{9}{\gamma\eta = \gamma_0 + \gamma_1\xi + \gamma_2\xi^2 + \cdots + \gamma_{n-1}\xi^{n-1},}
worin $\gamma,\Br  \gamma_0,\Br  \gamma_1,\Br  \ldots,\Br  \gamma_{n-1}$ ganze Zahlen in $\Omega$ sind, und so, daß die
erste, $\gamma$, ein Teiler der Diskriminante von $f$ ist. Die Primfaktoren von
$\gamma$ schließen wir durch den Exkludenten aus.

Es sei

$\mathfrak{P}$ ein Primideal ersten Grades in $\mathfrak{K}$,

$\mathfrak{p}_1$ das durch $\mathfrak{P}$ teilbare Primideal ersten Grades in $\Omega$,

$p$ die Norm von $\mathfrak{p}_1$ und von $\mathfrak{P}$;

\noindent dann ist für jede ganze Zahl $\alpha$ in $\Omega$:
\[\alpha^p \equiv \alpha \pmod{\mathfrak{p}_1}\]
und
\Weq{e-3-164-10}{10}{\xi^p \equiv \xi \pmod{\mathfrak{P}},}
also nach \Go{\Here-e-3-164-9}{(9)} für jede ganze Zahl $\eta$ in $\mathfrak{K}$:
\[\eta^p \equiv \eta \pmod{\mathfrak{P}}.\]

9. \emph{Die notwendige und hinreichende Bedingung dafür, daß $\mathfrak{K}(\xi)$ Klassenkörper sei\Sic{3x854}, besteht also darin, daß für jedes in einem $\mathfrak{p}_1$ aufgehende Primideal $\mathfrak{P}$ und nur für dieses die Kongruenz \Go{\Here-e-3-164-10}{(10)} erfüllt sei.}

Es seien nun
\[\mathfrak{K} = \Omega(\xi), \quad \mathfrak{K}' = \Omega(\xi')\]
zwei Klassenkörper derselben Gruppe $A$. Zunächst ergibt sich leicht, daß sie \emph{von gleichem Grade} sein müssen. Denn für beide muß die Bedingung \Go{\Here-e-3-164-5}{(5)} erfüllt sein. Sind also $n$ und $n'$ die Grade, so muß $(s-1)^{n'-n}$ für $s=1$ endlich und von Null verschieden sein, was nur möglich ist, wenn $n=n'$ ist.

Durch Zusammensetzung von $\mathfrak{K}$ und $\mathfrak{K}'$ leiten wir einen dritten Körper ab:
\[\mathfrak{K}'' = \Omega(\xi, \xi'),\]
von dem wir zeigen, daß er auch ein Klassenkörper ist.

\NFolio{3}{610}Den Körper $\mathfrak{K}''$ können wir erzeugen durch eine Zahl:
\Weq{e-3-164-11}{11}{\xi'' = \alpha\xi + \alpha'\xi',}
in der $\alpha, \alpha'$ ganze Zahlen in $\Omega$ sind.

Es sei $\mathfrak{P}''$ ein in einem $\mathfrak{p}_1$ aufgehendes Primideal in $\mathfrak{K}''$ und
$\mathfrak{P}, \mathfrak{P}'$ die durch $\mathfrak{P}''$ teilbaren Primideale in $\mathfrak{K}, \mathfrak{K}'$ und $N(\mathfrak{p}_1) = p$.
Dann ist nach 9.:
\Weq{e-3-164-12}{12}{\xi^p \equiv \xi \pmod{\mathfrak{P}}, \quad \xi'^p \equiv \xi' \pmod{\mathfrak{P}'},}
und folglich ist nach \Go{\Here-e-3-164-11}{(11)}:
\Weq{e-3-164-13}{13}{\xi''^p \equiv \alpha^p \xi^p + \alpha'^p \xi'^p \equiv \xi'' \pmod{\mathfrak{P}''}.}
Ist umgekehrt die Kongruenz \Go{\Here-e-3-164-13}{(13)} befriedigt, so folgen daraus wieder die
Kongruenzen \Go{\Here-e-3-164-12}{(12)}, weil man $\xi$ und $\xi'$ rational [in der Form \Go{\Here-e-3-164-9}{(9)}] durch
$\xi''$ ausdrücken kann.

Es ist also $\mathfrak{K}''$ ebenfalls Klassenkörper, und sein Grad ist ebenso
hoch wie der von $\mathfrak{K}$ und $\mathfrak{K}'$. Es sind also $\xi$ und $\xi'$ primitive
Zahlen von $\mathfrak{K}''$, und folglich sind alle diese Körper identisch (Bd.~I,
\Go{\Here-s-1-144}{\S\,151}, 3.). Ist $\mathfrak{K}$ ein Klassenkörper, so sind die mit $\mathfrak{K}$ konjugierten
Körper auch Klassenkörper und sind daher mit $\mathfrak{K}$ identisch.

Damit ist der Satz bewiesen:

10. \emph{Es gibt für eine gegebene Zahlgruppe nur einen Klassenkörper, und dies ist ein Normalkörper.}

Wir wollen nun die hauptsächlichsten Eigenschaften und Anwendungen des
Klassenkörpers in den aus der komplexen Multiplikation stammenden Fällen
näher kennen lernen.

Nehmen wir an, daß die Zahlgruppe $A$ eine andere Gruppe $A'$ als Teiler von
endlichem Index $(A, A')$ enthalte, und daß diese beiden Gruppen
Klassenkörper besitzen:
\Weq{}{14}{\begin{aligned} \mathfrak{K} &= \mathfrak{K}(A) = \Omega(\xi), \\ \mathfrak{K}' &= \mathfrak{K}(A') = \Omega(\xi'), \end{aligned}}
dann läßt sich beweisen, daß der Körper $\mathfrak{K}$ in $\mathfrak{K}'$ enthalten ist. Sind
nämlich $\mathfrak{p}_1, \mathfrak{p}_1'$ die Primideale in $\Omega$ ersten Grades der
Hauptklassen $\overline{A}_1, \overline{A}_1'$, dann sind die $\mathfrak{p}_1'$ unter den $\mathfrak{p}_1$
enthalten. Wenn daher $p$ die Primzahl ist, in der $\mathfrak{p}_1$ und $\mathfrak{p}_1'$ aufgeht,
so ist nach 9.:
\Weq{e-3-164-15}{15}{\begin{aligned} \xi^p &\equiv \xi \pmod{\mathfrak{P}} \text{ für alle } \mathfrak{p}_1 \text{ und folglich für alle } \mathfrak{p}_1', \\ \xi'^p &\equiv \xi' \pmod{\mathfrak{P}'} \text{ für alle } \mathfrak{p}_1', \end{aligned}}
wenn $\mathfrak{P}$ und $\mathfrak{P}'$ Primideale ersten Grades in $\mathfrak{K}$ und $\mathfrak{K}'$ sind.

\NFolio{3}{611}Wir bilden jetzt den Körper:
\Weq{}{16}{\mathfrak{K}'' = \Omega(\xi, \xi') = \Omega(\xi''),}
indem wir
\Weq{e-3-164-17}{17}{\xi'' = \alpha\xi + \alpha'\xi'}
setzen, und bezeichnen ein Primideal ersten Grades dieses Körpers,
das in einem $\mathfrak{p}_1'$ aufgeht, mit $\mathfrak{P}''$.

$\mathfrak{P}, \mathfrak{P}'$ seien, wie oben, die durch $\mathfrak{P}''$ teilbaren Primideale in
$\mathfrak{K}, \mathfrak{K}'$. Dann ist nach \Go{\Here-e-3-164-15}{(15)} und \Go{\Here-e-3-164-17}{(17)}
\[\xi''^{p} \equiv \xi'' \pmod{\mathfrak{P}''},\]
und folglich ist $\mathfrak{K}''$ ein Klassenkörper von $A'$.

Demnach ist $\mathfrak{K}''$ mit $\mathfrak{K}'$ identisch; $\xi'$ ist eine primitive Zahl
von $\mathfrak{K}''$, und folglich kann jede Zahl in $\mathfrak{K}''$, also auch $\xi$, rational
durch $\xi'$ ausgedrückt werden.

Daraus folgt:

11. \emph{Enthält eine Zahlgruppe $A$ eine andere Zahlgruppe
$A'$ als Teiler von endlichem Index, und existieren
die Klassenkörper $\mathfrak{K}(A)$, $\mathfrak{K}(A')$, so ist $\mathfrak{K}(A)$
in $\mathfrak{K}(A')$ enthalten.}

\WSec{3}{165}{Primideale in den Klassen.}{Primideale in den Klassen.}
Wir kehren jetzt zu den Funktionen $Q$ zurück, die wir in
\Go{\Here-e-3-163-16}{\S\,163, (16)} durch unendliche Reihen und in \Go{\Here-e-3-163-18}{\S\,163, (18)} durch
unendliche Produkte:
\Weq{}{1}{Q_{\varkappa} = \prod\, \frac{1}{1 - \chi_{\varkappa}(\mathfrak{p})\,N(\mathfrak{p})^{-s}}}
dargestellt haben, worin $\chi_{\varkappa}$ einen der Charaktere der Gruppe
bedeutet und $\mathfrak{p}$ alle Primideale in $\overline{O}$ durchläuft. Den Logarithmus
dieses Produktes entwickeln wir in folgender Weise:
\Weq{e-3-165-2}{2}{\log Q_{\varkappa} = \sum \frac{\chi_{\varkappa}(\mathfrak{p})}{N(\mathfrak{p})^{s}} + \frac{1}{2}\sum \frac{\chi_{\varkappa}(\mathfrak{p}^2)}{N(\mathfrak{p})^{2s}} + \frac{1}{3}\sum \frac{\chi_{\varkappa}(\mathfrak{p}^3)}{N(\mathfrak{p})^{3s}} + \cdots}

Das Vielfache von $2\pi i$, das in dem $\log Q$ nicht näher definiert
ist, brauchen wir nicht zu kennen, da es sich mit $s$ nur unstetig
ändern könnte, und da rechts und links stetige Funktionen von
$s$ stehen, solange $s > 1$ ist, so ändert sich dieses Vielfache überhaupt
nicht mit $s$.

Es sei $\overline{A}_i$ eine der Klassen der Idealgruppe $\overline{A}$ und $\overline{A}_i'$ die
entgegengesetzte Klasse. Dann ist nach \Go{\Here-e-3-163-12}{(12)}, \Go{\Here-e-3-163-13}{(13)}, \Go{\Here-e-3-163-14}{(14), \S\,163}:
\[\sum\limits^{k} \chi_{\varkappa}(\overline{A}_i')\,\chi_{\varkappa}(\mathfrak{a}) = h \ \text{oder} = 0,
\Sic{3x855}\]
\NFolio{3}{612}je nachdem das Ideal $\mathfrak a$ in der Klasse $A_i$ oder in einer anderen
Klasse enthalten ist. Multiplizieren wir also die Formel \Go{\Here-e-3-165-2}{(2)} mit
$\chi_\varkappa(\overline{A_i'})$ und summieren in bezug auf $\varkappa$, so folgt:
\Weq{e-3-165-3}{3}{\frac{1}{h}\sum\limits^{\varkappa}\chi_\varkappa(A_i') \log Q_k
= \sum\limits^{(1)}\frac{1}{N(\mathfrak p)^s} + \frac{1}{2}\sum\limits^{(2)}\frac{1}{N(\mathfrak p)^{2s}} + \frac{1}{3}\sum\limits^{(3)}\frac{1}{N(\mathfrak p)^{3s}} + \cdots,
\Sic{3x857}\Sic{3x856}}
worin sich die Summen $\sum\limits^{(1)},\Br  \sum\limits^{(2)},\Br  \sum\limits^{(3)},\Br  \ldots$ auf alle Primideale $\mathfrak p$ erstrecken,
deren erste, zweite, dritte, $\ldots$ Potenz in der Klasse $\overline{A_i}$ enthalten ist.

Wir gehen in \Go{\Here-e-3-165-3}{(3)} zur Grenze $s = 1$ über; die Summen $\sum\limits^{(2)},\Br  \sum\limits^{(3)},\Br  \ldots$
behalten dabei einen endlichen Wert, da ihre unbedingte Konvergenz für $s = 1$ nicht aufhört. Dasselbe gilt von dem Teil
der Summe $\sum\limits^{(1)}$, der sich auf Primideale von höherem als dem
ersten Grade bezieht, und es bleibt also nur noch fraglich, ob
die Summe
\[\sum \frac{1}{N(\mathfrak p)^s},\]
erstreckt über alle Primideale ersten Grades der Klasse $\overline{A_i}$, endlich
bleibt oder unendlich wird. Ersteres würde der Fall sein, wenn
es in $\overline{A_i}$ gar keine oder nur eine endliche Anzahl von Primidealen
ersten Grades gäbe.

Setzen wir aber die Existenz eines Klassenkörpers vom Grade $h$
voraus, so folgt aus \Go{\Here-s-3-164}{\S\,164}, 8. und \Go{\Here-e-3-163-21}{\S\,163, (21)}, daß
\[\log Q_2,\ \log Q_3,\ \ldots,\ \log Q_h\]
endliche Grenzwerte behalten, während $\log Q_1$ unendlich wird. Die
linke Seite von \Go{\Here-e-3-165-3}{(3)} wird also unendlich und die rechte Seite kann
nicht endlich bleiben.

Damit ist bewiesen:

12. \emph{Wenn ein Klassenkörper existiert, dessen Grad
nicht höher ist als die Klassenzahl, so enthält jede
Klasse unendlich viele Primideale ersten Grades.}

\WSec{3}{166}{Primideale in den Idealklassen.}{Primideale in den Idealklassen.}
Nehmen wir als Gruppe zunächst die Gesamtheit der Zahlen $O$
des Körpers $\Omega$ ohne die Null, so sind die Klassen die Idealklassen
des Körpers $\Omega$, die, wie wir gesehen haben, den Klassen
quadratischer Formen der Diskriminante $\Delta$ eindeutig zugeordnet
\NFolio{3}{613}werden können. Nehmen wir als Gruppe die Ordnung $O' = [Q]$ mit dem Führer $Q$, die durch die Kongruenzbedingung definiert ist, daß jede Zahl in $O'$ nach dem Modul $Q$ mit einer rationalen Zahl kongruent sein soll, so haben wir eine Kongruenzgruppe, deren Exkludent und Modul $= Q$ ist. Die Klassen entsprechen den Formenklassen der Diskriminante $D = Q^2\Delta$. Der zweite Fall schließt den ersten in sich (für $Q = 1$). Der Klassenkörper ist hier der Klassenkörper $\mathfrak{K}(D)$, den wir zum Unterschied von allgemeineren als \emph{Ordnungskörper} bezeichnen wollen.

Denn ist $(k)$ eine Klasseninvariante, so ist (\Go{\Here-s-3-122}{\S\,122})
\[(k)^p \equiv (k) \pmod{\mathfrak{P}}\]
nur dann befriedigt, wenn $p$ durch die Hauptklasse der Diskriminante $D$ darstellbar ist. Dann zerfällt $p$ in $\Omega$ in zwei konjugierte Primideale $\mathfrak{p}$, $\mathfrak{p}'$, die durch \emph{Zahlen} in $O$ oder in $O'$ darstellbar, also Hauptideale sind.

Der Körper $\mathfrak{K}(\Delta)$ ist der \emph{Klassenkörper von $\Omega$ im engeren Sinne}, der den Idealklassen dieses Körpers entspricht, und auch als \emph{Haupt-Klassenkörper} $\mathfrak{K}(\Omega)$ bezeichnet sein mag.

In jeder Idealklasse, sowohl nach $O$ als nach $O'$, gibt es also unendlich viele Primideale ersten Grades. Mit anderen Worten: Ist $\mathfrak{a}$ ein beliebiges (zu $Q$ teilerfremdes) Ideal, so gibt es unendlich viele Primideale $\mathfrak{p}$, die mit $\mathfrak{a}$ nach $O'$ äquivalent sind. Dann sind nach \Go{\Here-s-3-95}{\S\,95} auch die den Idealen $\mathfrak{a}$ und $\mathfrak{p}$ entsprechenden Formen äquivalent, und $p$ ist durch die zu $\mathfrak{a}$ gehörige Form \emph{darstellbar}. Damit ist der Satz bewiesen:

1. \emph{Durch jede primitive Form der Diskriminante $D$ sind unendlich viele Primzahlen darstellbar}\footnote{Dieser Satz, sowohl für negative als für positive Diskriminanten, ist zuerst von Dirichlet bewiesen, der Beweis aber nur in einem speziellen Fall publiziert (Bericht der Berliner Akademie 1840, Werke Bd.~I, S.~497). Der ausgeführte Beweis ist von H. Weber gegeben (Mathematische Annalen XX, 1882). Eine gleichfalls von Dirichlet herrührende Verallgemeinerung, auf die wir im nächsten Paragraphen zurückkommen, ist von A. Meyer bewiesen (Crelles Journ., Bd.~103). Der hier im Text gegebene Beweis beruht auf anderer Grundlage, bezieht sich aber freilich einstweilen (solange der Klassenkörper für positive Diskriminanten nicht bekannt ist) nur auf negative Diskriminanten.}.

\WSec{3}{167}{Primzahlen in Linearformen.}{Primzahlen in Linearformen.}
Wir definieren nun eine Zahlgruppe $A$ in $\Omega$ folgendermaßen:

\NFolio{3}{614}Es sei $\mathfrak{m}$ ein ganzes Ideal in $\Omega$, und $A$ bestehe aus allen ganzen und gebrochenen Zahlen $\alpha$ in $\Omega$, die zu $\mathfrak{m}$ teilerfremd sind und der Bedingung genügen:
\Weq{}{1}{\alpha \equiv 1 \pmod{\mathfrak{m}}.}

Nehmen wir die Primteiler von $\mathfrak{m}$ in den Exkludenten, und bezeichnen mit $O$ die Gruppe der Zahlen in $\Omega$, so zerfällt $O$ nach dem Modul $\mathfrak{m}$ in $\psi(\mathfrak{m})$ Zahlklassen, worin $\psi(\mathfrak{m})$ die Bedeutung wie in Bd.~II, \S\,168 hat, nämlich, wenn $\mathfrak{p}$ die Primteiler von $\mathfrak{m}$ durchläuft:
\Weq{}{2}{\psi(\mathfrak{m}) = N(\mathfrak{m})\ \prod\Bigl(1 - \frac{1}{N(\mathfrak{p})}\Bigr).}

In die Gruppe $A$ gehören nicht bloß einzelne Zahlen, sondern Zahlklassen nach dem Modul $\mathfrak{m}$. Hiernach ist:
\Weq{}{3}{(O, A) = \psi(\mathfrak{m}).}

Um die Klassenzahl für unsere Gruppe zu bestimmen, wenden wir die Sätze des \Go{\Here-s-3-161}{\S\,161} an.
Danach ist, wenn $\overline{E}$ die Gruppe der funktionalen Einheiten und $E$ die Gruppe der numerischen Einheiten bedeutet:
\[(\overline{O}, \overline{E}A) = (\overline{O}, \overline{E}O)\,(\overline{E}O, \overline{E}A),\]
\[\Tight (\overline{E}O, \overline{E}A) = (\overline{E}O, \overline{E}EA) = (O, EA).\]

Weiter ist
\[(O, EA)\,(EA, A) = (O, A) = \psi(\mathfrak{m}).\]
$(EA, A) = e$ ist die Zahl der nach $\mathfrak{m}$ inkongruenten Einheiten, und
\[(\overline{O}, \overline{E}O) = H\]
die Klassenzahl des Körpers $\Omega$,
\[(\overline{O}, \overline{E}A) = h\]
die Klassenzahl nach $A$. Daraus ergibt sich:
\Weq{e-3-167-4}{4}{h = \frac{H\,\psi(\mathfrak{m})}{e}.}

Die Zahl $e$ ist im allgemeinen gleich der Anzahl der Einheiten in $\Omega$, also $= 2$, und in den beiden Ausnahmefällen $\Delta = -4$, $\Delta = -3$ ist $e = 4$ und $e = 6$. Die Zahl $e$ ist kleiner, wenn unter den Einheiten Kongruente (modulo $\mathfrak{m}$) vorkommen, was nur möglich ist, wenn $\mathfrak{m}$ ein Teiler von 2 oder von 3 ist.

\NFolio{3}{615}\emph{Bedeutet $E$ die Gruppe der Einheiten oder auch eine darin enthaltene Gruppe, so bekommen wir denselben Wert der Klassenzahl und denselben Klassenkörper, wenn wir $EA$ an Stelle von $A$ treten lassen.}

Dies gilt nicht nur für diese besondere Gruppe, sondern allgemein. Wir hätten also z.\,B. die Zahlen $\alpha$ der Gruppe $A$ auch durch
\[\alpha \equiv \pm 1 \pmod{\mathfrak{m}}\]
definieren können, denn $E = +1, -1$ ist auch in den Ausnahmefällen $\Delta = -4$, $\Delta = -3$ eine Gruppe.

Nun läßt sich nachweisen, daß der Teilungskörper $\mathfrak{T}_{\mathfrak{m}}$ der Klassenkörper zu $A$ ist. Schließen wir zunächst noch alle in der Diskriminante des Teilungskörpers aufgehenden Primfaktoren aus, und bezeichnen mit $\tau$ irgend eine Zahl des Teilungskörpers, so ist nach \Go{\Here-s-3-160}{\S\,160}
\Weq{}{5}{\tau^p \equiv \tau \pmod{\mathfrak{p}}}
nur dann erfüllt, wenn $\mathfrak{p}$ ein \emph{Primideal ersten Grades} in $\Omega$ ist, das der Hauptklasse angehört. Das aber ist das Kennzeichen des Klassenkörpers. Der Grad des Teilungskörpers ist aber nach \Go{\Here-s-3-154}{\S\,154} höchstens gleich dem in \Go{\Here-e-3-167-4}{(4)} gegebenen Ausdruck $h$, folglich ist er genau gleich $h$ und die Teilungsgleichung irreduzibel. Außerdem ist damit bewiesen, daß es in jeder der Idealklassen $\overline{A}_\nu$ nach $A$ unendlich viele Primideale ersten Grades gibt.

Man kann diesem Satz folgenden Ausdruck geben:

Ist $\beta$ eine beliebige Zahl in $O$, $\mathfrak{a}$ ein beliebiges Ideal in $\overline{O}$, so ist durch
\Weq{e-3-167-6}{6}{\overline{A}_\nu = \mathfrak{a}\beta A}
eine Klasse nach $A$ bestimmt (\Go{\Here-s-3-161}{\S\,161}), und in dieser Klasse sind unendlich viele Primideale ersten Grades enthalten. Ein solches Primideal ist nach \Go{\Here-e-3-167-6}{(6)} in der Form darstellbar:
\Weq{}{7}{\mathfrak{p} = \mathfrak{a}\beta\alpha,}
worin $\alpha \equiv 1 \pmod{\mathfrak{m}}$ ist. Setzen wir also
\[\alpha\beta = \pi,\]
so ist
\[\pi \equiv \beta \pmod{\mathfrak{m}}.\]
Daraus folgt:

2. \emph{Ist $\beta$ eine Zahl in $O$, $\mathfrak{a}$ ein Ideal in $\overline{O}$, so gibt es unendlich viele im allgemeinen gebrochene Zahlen $\pi$ in $O$, die der Bedingung}
\Weq{}{8}{\Folio{3}{616}\pi \equiv \beta \pmod{\mathfrak{m}}}
\emph{genügen, für die}
\Weq{}{9}{\mathfrak{p} = \mathfrak{a}\pi}
\emph{ein Primideal wird.}

Nimmt man $\mathfrak{a} = 1$, so wird $\pi$ eine ganze Zahl, also eine in $\Omega$ existierende Primzahl. Der Satz lautet für diesen besonderen Fall:

3. \emph{Es gibt im Körper $\Omega$ unendlich viele existierende Primzahlen $\pi$, deren Norm eine natürliche Primzahl ist, die nach einem beliebigen Modul $\mathfrak{m}$ mit einer beliebigen zu $\mathfrak{m}$ teilerfremden Zahl $\beta$ kongruent sind.}

Nehmen wir für den Modul $\mathfrak{m}$ eine ganze Zahl $\mu$ in $\Omega$, so erhalten wir folgenden Satz:

4. \emph{Ist $\mu$ eine ganze Zahl in $\Omega$, so sind in der Linearform}
\[\mu\xi + \beta,\]
\emph{in der $\xi$ die ganzen Zahlen von $\Omega$ durchläuft und $\beta$ relativ prim zu $\mu$ ist, unendlich viele Primzahlen enthalten.}

Man hat hier eine schöne Verallgemeinerung des Satzes von den Primzahlen in arithmetischen Progressionen (Bd.~II, \Go{\Here-u-2-sup2}{\S\,198})\footnote{Für den Fall $\Delta = -4$ ist dieser Beweis gegeben von H. Weber, Crelles Journ., Bd.~129 (Dirichlet-Band), für $\Delta = -3$ in einer Straßburger Dissertation von H. Bresslau (Straßburg 1907).}.

\WSec{3}{168}{Reduktion der Klassengleichung in den Kreisteilungskörpern.}{Reduktion der Klassengleichung in den Kreisteilungskörpern.}
Wir definieren eine weitere Gruppe $A$ durch folgende Bestimmung:

Es seien $Q$, $m$ zwei ganze rationale Zahlen, deren Primfaktoren wir in den Exkludenten $S$ aufnehmen. $O$ sei wie in \Go{\Here-s-3-98}{\S\,98} die Gruppe der Zahlen in $\Omega$, und $O'$ die Gruppe der Zahlen der Ordnung $[Q]$, und $A$ bestehe aus allen ganzen und gebrochenen Zahlen $\alpha$ in $O'$, die der Kongruenzbedingung
\Weq{}{1}{N(\alpha) \equiv 1 \pmod{m}}
genügen. Zunächst haben wir die Klassenzahl
\Weq{}{2}{h = (\overline{O}, \overline{E}A) = (\overline{O}, \overline{E}O')\,(\overline{E}O', \overline{E}A)}
\NFolio{3}{617}zu bestimmen. Der erste Faktor ist die Klassenzahl der quadratischen Formen der Ordnung $O'$ [\Go{\Here-e-3-100-3}{\S\,100, (3)}], die wir mit $H'$ bezeichnen. Es ist also
\Weq{}{3}{h = H' (\bar{E} O', \bar{E} A) = H' (O', A)}
(nach \Go{\Here-s-3-100}{\S\,100}, 13.).

Es bleibt noch $(O', A)$ zu bestimmen.

Bedeutet $\varrho_1,\Br  \varrho_2,\Br  \dots,\Br  \varrho_\mu$ ein vollständiges Repräsentantensystem von $O'$ nach $A$, so müssen die Zahlen
\Weq{e-3-168-4}{4}{N(\varrho_1),\ N(\varrho_2)\dots,\ N(\varrho_\mu)}
nach dem Modul $m$ alle verschieden sein, und jede Norm einer Zahl in $O$ ist\Sic{3x858} mit einer dieser Zahlen nach $m$ kongruent. Ist daher $Z$ die Gruppe der rationalen Zahlen, $M$ die Gruppe der Zahlen $z$ aus $Z$, die der Bedingung
\[z \equiv 1 \pmod{m}\]
genügen, $R_m$ die Gruppe der Normenreste nach $m$, so ist \Go{\Here-e-3-168-4}{(4)} ein vollständiges Repräsentantensystem von $R_m$ nach $M$ und folglich
\[\mu = (O', A) = (R_m, M).\]

Dafür kann man auch setzen (\Go{\Here-s-3-100}{\S\,100}, 12.):
\Weq{}{5}{(O', A) = \frac{(Z, M)}{(Z, R_m)}.}

Nun ist
\Weq{}{6}{(Z, M) = \varphi(m) = m \prod\Bigl(1 - \frac{1}{r}\Bigr),}
wenn $r$ die Primfaktoren von $m$ durchläuft und folglich
\Weq{e-3-168-7}{7}{h = \frac{H'\varphi(m)}{(Z, R_m)}.}

Den Klassenkörper $\mathfrak{K}(A)$ unserer Gruppe erhalten wir, wenn wir dem Klassenkörper $\mathfrak{K}(D)$ eine primitive $m$te Einheitswurzel adjungieren:
\Weq{}{8}{\mathfrak{K}(A) = \mathfrak{K}(D, \varrho).}
Denn die Bedingung dafür, daß ein in einer Primzahl $p$ aufgehendes Primideal $\mathfrak{P}$ des Körpers $\mathfrak{K}(D,\varrho)$ vom ersten Grade sei, ist, wenn $(k)$ eine Klasseninvariante der Diskriminante $D$ bedeutet:
\Weq{e-3-168-9}{9}{(k)^p \equiv (k), \quad \varrho^p \equiv \varrho \pmod{\mathfrak{P}},}
wenn alle störenden Primzahlen, z.\,B. die in den Diskriminanten der die Zahlen $(k)$ und $(\varrho)$ definierenden Gleichungen, in den Exkludenten $S$ aufgenommen sind.

\NFolio{3}{618}Die erste der Bedingungen \Go{\Here-e-3-168-9}{(9)} fordert, daß $p$ durch die Hauptform der Diskriminante $D$ eigentlich darstellbar sei (\Go{\Here-s-3-122}{\S\,122}), die zweite, daß
\Weq{}{10}{p \equiv 1 \pmod{m}}
sei.

Damit ein Primideal $\mathfrak{p}$ ersten Grades in $\Omega$, das nicht in $S$ aufgeht, in $\bar{E}A$ enthalten sei, ist notwendig und hinreichend, daß

1. $\mathfrak{p}$ ein Hauptideal, d.\,h. eine existierende Zahl $\pi$ sei, und daß diese Zahl $\pi$ in $A$ enthalten sei, d.\,h. daß

2. $N(\pi) = p \equiv 1 \pmod{m}$

\noindent sei. Diese Bedingungen stimmen genau mit den Bedingungen \Go{\Here-e-3-168-9}{(9)} überein, und folglich ist $\mathfrak{K}(D, \varrho)$ \emph{der Klassenkörper der Gruppe $A$.}

Der Grad des Körpers $\mathfrak{K}(A)$ ist daher nicht nur höchstens, sondern genau gleich $h$.

Die Zahl $(Z, R_m)$ ist $=1$, wenn in $m$ keine der charakteristischen Primzahlen des \Go{\Here-s-3-108}{\S\,108} aufgeht, und dann ist der Grad des Körpers $\mathfrak{K}(A)$ gleich $H'\varphi(m)$. Nehmen wir umgekehrt alle charakteristischen Primzahlen und Primzahlpotenzen in $m$ auf, so wird $R_m = R$ die Gruppe der \emph{absoluten Normenreste}, und es ist
\[(Z, R) = 2g,\]
wenn $g$ die Anzahl der Geschlechter der Diskriminante $D$ ist (\Go{\Here-s-3-113}{\S\,113}, 7.). Bezeichnet also $H'_g$ die Anzahl der Klassen eines Geschlechtes, so ist $H' = g H'_g$, und die Formel \Go{\Here-e-3-168-7}{(7)} ergibt:
\Weq{e-3-168-11}{11}{h = \tfrac{1}{2} H'_g \varphi(m).}

Nach \Go{\Here-s-3-138}{\S\,138} zerfällt die Klassenfunktion $H_{-D}(u)$ durch Adjunktion von Quadratwurzeln in so viele Faktoren, als es Geschlechter von Formenklassen gibt, und der Grad eines jeden dieser Faktoren ist $H'_g$.

Wäre nun die Klassengleichung durch Adjunktion irgend welcher Einheitswurzeln noch weiter zerlegbar, als nach den Geschlechtern, so könnte man $m$ so annehmen, daß auch diese Einheitswurzeln und auch $\sqrt{\Delta}$ in dem Körper $\mathfrak{R}(\varrho)$ enthalten wären.

Ist dann $h''$ der niedrigste Grad, auf den die Klassengleichung durch Adjunktion von Einheitswurzeln reduziert werden kann, so ist der absolute Grad des Körpers $\mathfrak{K}(D, \varrho)$ höchstens gleich $h''\varphi(m)$
\NFolio{3}{619}und der Relativgrad in bezug auf $\Omega$ höchstens gleich $\tfrac{1}{2} h''\varphi(m)$, und daraus geht nach \Go{\Here-e-3-168-11}{(11)} hervor, daß $h''$ nicht kleiner als $H'_g$ sein kann. Damit ist bewiesen:

5. \emph{Die Klassengleichung $H_{-D}(u)$ ist in dem Körper, der alle Einheitswurzeln enthält, nicht weiter zerlegbar als in die den Geschlechtern entsprechenden Faktoren.}

\WSec{3}{169}{Beziehung der Teilungskörper zu dem Klassenkörper.}{Beziehung der Teilungskörper zu dem Klassenkörper.}
Wir haben in den beiden letzten Paragraphen zwei Arten von Gruppen betrachtet, von denen die erste zu den Teilungskörpern der elliptischen Funktionen, die zweite zu den Ordnungskörpern in Verbindung mit Einheitswurzeln führte. Zwischen diesen besteht eine Beziehung:

Die erste Gruppe $A$ bestand aus den Zahlen $\alpha$ in $O$, die der Bedingung
\Weq{}{1}{\alpha \equiv \pm 1 \pmod{\mathfrak{m}}}
genügten, wenn $\mathfrak{m}$ irgend ein Ideal in $\Omega$ ist, die zweite Gruppe $A'$ bestand aus den Zahlen $\alpha'$ der Ordnung $[Q]$, die der Bedingung
\Weq{e-3-169-2}{2}{N(\alpha') \equiv 1 \pmod{m}}
genügten, wenn $m$ und $Q$ natürliche Zahlen bedeuten.

Nehmen wir an, es sei $\mathfrak{m}$ ein Primideal oder eine Potenz eines Primideals, so können wir $Q$ und $m$ so annehmen, daß die Gruppe $A'$ in der Gruppe $A$ enthalten ist.

Denn ist $r$ eine rationale Zahl, so ist, da $\alpha'$ der Ordnung $[Q]$ angehört:
\Weq{e-3-169-3}{3}{\alpha' \equiv r \pmod{Q}, \quad N(\alpha') \equiv r^2 \pmod{Q},}
und wenn $Q$ durch $m$ teilbar ist:
\Weq{e-3-169-4}{4}{\alpha' \equiv r \pmod{m},}
also nach \Go{\Here-e-3-169-2}{(2)} und \Go{\Here-e-3-169-3}{(3)}
\[r^2 \equiv 1 \pmod{m}\]
\Weq{e-3-169-5}{5}{\Tight (r - 1)(r + 1) \equiv 0 \pmod{m},}
wir nehmen also $Q$ durch $m$ und $m$ durch $\mathfrak{m}$ teilbar an; dann ist nach \Go{\Here-e-3-169-5}{(5)}, wenn $\mathfrak{m}$, wie wir angenommen haben, ein Primideal oder eine Potenz eines solchen ist, entweder
\Weq{}{6}{r \equiv 1 \text{ oder } r \equiv -1 \pmod{\mathfrak{m}},}
\NFolio{3}{620}und aus \Go{\Here-e-3-169-4}{(4)} folgt:
\Weq{}{7}{\alpha' \equiv \pm 1 \pmod{\mathfrak{m}};}
folglich ist $A'$ in $A$ enthalten, und nach \Go{\Here-s-3-164}{\S\,164}, 11. ist also $\mathfrak{K}(A)$ in $\mathfrak{K}(A')$ enthalten. Da nun nach \Go{\Here-s-3-158}{\S\,158} jeder Teilungskörper sich aus solchen zusammensetzen läßt, deren Teiler ein Primideal oder eine Potenz eines Primideals ist, so folgt:

6. \emph{Der Teilungskörper der elliptischen Funktionen ist zurückführbar auf Ordnungskörper und Kreisteilungskörper}\footnote{Auf anderem Wege ist ein Teil dieses Satzes bewiesen in der Straßburger Dissertation von Daniel Bauer, „Über den Teilungskörper der elliptischen Funktionen mit singulärem Modul“. Straßburg 1903.}.

\UnitStart{c-3-24}{3}{Abschnitt 24. Algebraische Funktionen einer Variablen.}{Band III, Abschnitt 24}
\NextFolio{3}{621}\BookHead{Fünftes Buch.}{Algebraische Funktionen.}
\NextFolio{3}{623}\ChapterHead{Vierundzwanzigster Abschnitt.}{Algebraische Funktionen einer Variablen.}
\WSec{3}{170}{Einleitendes.}{Einleitendes.}
Die Theorie der algebraischen Funktionen einer Veränderlichen ist der
Ausgangspunkt der allgemeinen Untersuchungen von Abel über
die neuen Transzendenten, die seitdem den Namen „\emph{Abelsche
Funktionen}“ erhalten haben, und die höchste Verallgemeinerung
der elliptischen Funktionen sind. Die Hauptprobleme dieser Theorie
sind durch die Arbeiten von Riemann, Weierstrass,
Clebsch, Brill und Noether zu einem
gewissen Abschluß gebracht. Insbesondere hat Riemann in der
Vorstellung der mehrblätterigen (Riemannschen) Flächen ein durch seine
Anschaulichkeit außerordentlich wirksames Hilfsmittel für die
Untersuchung dieser Funktionen geschaffen.

Alle diese Untersuchungen aber, die sich einerseits auf die
Funktionentheorie, andererseits, wie bei Clebsch,
Brill, Noether, auf die Methoden der rationalen
Algebra (Theorie der Formen und Invarianten oder der algebraischen
Kurven) stützen, müssen immer gewisse Einschränkungen machen, sie
müssen gewisse „Ausnahmefälle“ ausschließen und sich mit
der Behandlung der sogenannten allgemeinen Fälle begnügen. Nicht
unterworfen ist dieser Beschränkung die nach Analogie der
Zahlentheorie von Dedekind und mir ausgearbeitete Theorie
der algebraischen Funktionen, von der hier eine Übersicht gegeben
werden soll\footnote{Zur Literatur über algebraische und
Abelsche Funktionen sei hier erwähnt: Abel, Mém. sur une
propriété générale d'une classe très-étendue de fonctions
transcendentes\Sic{3x859} (1826 der Pariser Akademie vorgelegt, Werke, neue
Ausgabe von Sylow und Lie, Bd.~I, S.~145).
Riemann, Theorie der Abelschen Funktionen, Crelles Journ.,
Bd.~54, 1857, Werke 2. Aufl., Nr.~88\Sic{3x860}. Weierstrass,
Vorlesungen 1875/76, Werke, Bd.~IV. Clebsch, Über die
Anwendung der Abelschen Funktionen in der Geometrie, Crelles
Journ., Bd.~63, 1864. Clebsch und Gordan,
Theorie der Abelschen Funktionen, Leipzig 1866. Brill und Noether, Über die algebraischen Funktionen und ihre
Anwendung in der Geometrie, Mathematische Annalen VII, 1874.
Brill und Noether, Die Entwickelung der Theorie
der algebraischen Funktionen, Bericht der Deutschen
Mathematiker-Vereinigung 1894. Appell et Goursat,
Théorie des fonctions algébriques, Paris 1895. Über die
zahlentheoretischen Methoden: Kronecker, Über die
Diskriminante algebraischer Funktionen, Crelles Journ., Bd.~91, 1881,
und: Festschrift zu Kummers Doktor-Jubiläum, Crelles
Journ., Bd.~92, 1881. Dedekind und Weber,
Theorie der algebraischen Funktionen einer Veränderlichen, Crelles
Journ., Bd.~92, 1879\Sic{3x861}. Hensel und Landsberg,
Theorie der algebraischen Funktionen einer Variablen, Leipzig 1902.
Die Form der Theorie, die im folgenden dargestellt ist, stützt sich
auf den in Bd.~II, \Go{\Here-s-2-136}{\S\,153} eingeführten Begriff der Funktionale, die in
dieser Form bereits in einer von Wellstein angeregten
Straßburger Dissertation von Rehfeld (1906) zur Behandlung
eines speziellen Problems der Funktionentheorie angewandt wurden.}.

\NextFolio{3}{624}\WSec{3}{171}{Definition der algebraischen Funktionen.}{Definition der algebraischen Funktionen.}
Eine Variable $\theta$ heißt eine algebraische Funktion einer
unabhängigen Veränderlichen $z$, wenn die beiden Variablen durch eine
algebraische Gleichung
\Weq{e-3-171-1}{1}{F(\theta,z)=0}
miteinander verbunden sind. $F$ bedeutet hierin einen Ausdruck von der
Form
\Weq{e-3-171-2}{2}{F(\theta,z)=a_0\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n,}
dessen Koeffizienten $a_0, a_1, \ldots, a_n$ ganze rationale Funktionen
von $z$ ohne gemeinschaftlichen Teiler sind. Über die konstanten
Koeffizienten in diesen Ausdrücken machen wir weiter keine
Voraussetzung, als daß es reelle oder komplexe Zahlen
sind\footnote{Es würde nirgends eine Lücke bleiben,
wenn wir uns dabei auf \emph{algebraische Zahlen} beschränken wollten.
Betrachtet man $\theta, z$ als Cartesische Koordinaten in der Ebene,
so stellt die Gleichung \Go{\Here-e-3-171-1}{(1)} eine algebraische Kurve dar, und man kann
die Theorie dieser Kurven anwenden, wie es Clebsch und Gordan und Brill und Noether getan
haben. Freilich haben dabei nur die reellen Werte dieser Variablen
eine wirklich anschauliche Bedeutung.}.

Wir setzen dabei die Funktion $F(\theta,z)$
in dem Sinne als irreduzibel voraus, daß sie nicht in Faktoren
zerfallen soll, die selbst rationale Funktionen von $\theta$ und $z$
sind.

Jede ganze Funktion $G(\theta,z)$ läßt sich nach Bd.~I, \Go{\Here-s-1-51}{\S\,20}
nur auf eine Weise in irreduzible Faktoren zerlegen (abgesehen von
konstanten Faktoren). Wir sagen, daß die Funktion $G(\theta,z)$
\NFolio{3}{625}dann und nur dann verschwinde, wenn unter ihren irreduziblen Faktoren die Funktion $F(\theta,z)$ vorkommt. Dies ist die Definition des Verschwindens, nach der, wenn man ganz korrekt sein wollte, eine jede Gleichung $G(\theta,z) = 0$ als Kongruenz nach dem Modul $F$ aufzufassen wäre. Um nicht weitläufig zu sein, wollen wir aber diese Ausdrucksweise hier nicht brauchen.

Wenn wir die Gleichung \Go{\Here-e-3-171-1}{(1)} durch $a_0$ dividieren, so erhält sie die Form
\Weq{e-3-171-3}{3}{f(\theta,z) = \theta^n + b_1\theta^{n-1} + b_2\theta^{n-2} + \cdots + b_{n-1}\theta + b_n,}
worin die $b_1, b_2, \ldots, b_n$ ganze oder gebrochene rationale Funktionen von $z$ sind.

Das System aller ganzen und gebrochenen rationalen Funktionen $\Phi(\theta,z)$ von $\theta$ und $z$, in denen der Nenner nicht durch $F$ teilbar ist, also nicht verschwindet, hat die Eigenschaft, sich durch Addition, Subtraktion, Multiplikation und Division (außer durch 0) zu reproduzieren, und bildet daher einen \Example{87}\emph{Körper algebraischer Funktionen} (Bd.~I, \Go{\Here-s-1-139}{\S\,146}), den ich mit $\Omega$ bezeichnen will.

Der Grad $n$ der irreduziblen Gleichung \Go{\Here-e-3-171-2}{(2)} oder \Go{\Here-e-3-171-3}{(3)}, also der Gleichung niedrigsten Grades, der $\theta$ genügt, heißt der \emph{Grad des algebraischen Körpers in bezug auf} $\theta$\Sic{3x862} oder auch der \emph{Grad von} $\theta$.

Ist $\varphi(\theta)$ eine ganze Funktion von $\theta$, deren Koeffizienten ganze oder gebrochene rationale Funktionen von $z$ sind, so kann man durch Division eine Gleichung bilden:
\[\varphi(\theta) = f(\theta)q(\theta) + r(\theta),\]
worin $q(\theta)$ und $r(\theta)$ ebensolche Funktionen wie $\varphi$ sind, von denen jedoch $r(\theta)$ \emph{höchstens vom Grade $n-1$ ist}. Wegen \Go{\Here-e-3-171-3}{(3)} ist dann
\Weq{e-3-171-4}{4}{\varphi(\theta) = r(\theta).}

Ist $\varphi(\theta)$ nicht durch $f(\theta)$ teilbar, so haben die beiden Funktionen keinen rationalen Teiler gemein, und man kann zwei Funktionen des Körpers $f_1(\theta), \varphi_1(\theta)$ so bestimmen, daß
\[f(\theta)f_1(\theta) + \varphi(\theta)\varphi_1(\theta) = 1\]
wird (Bd.~I, \Go{\Here-s-1-6}{\S\,6}). Da nun $f(\theta) = 0$ ist, so folgt hieraus:
\Weq{e-3-171-5}{5}{\varphi_1(\theta) = \frac{1}{\varphi(\theta)}.}

\NFolio{3}{626}Man kann also jede gebrochene Funktion von $\theta$ durch eine ganze Funktion von $\theta$ ersetzen und erhält so den Satz:

1. \emph{Jede Funktion $\zeta$ des Körpers $\Omega$ läßt sich auf eine einzige Weise in die Form setzen:}
\Weq{e-3-171-6}{6}{\zeta = x_0 + x_1\theta + x_2\theta^2 + \cdots + x_{n-1}\theta^{n-1},}
\emph{deren Koeffizienten $x_0, x_1, x_2, \ldots, x_{n-1}$ rationale Funktionen von $z$ sind.}

Daß dies überhaupt möglich ist, schließt man aus \Go{\Here-e-3-171-4}{(4)} und \Go{\Here-e-3-171-5}{(5)}; daß es nur auf eine Weise möglich ist, folgt aus der Irreduzibilität von $f(\theta)$; denn hätte man zwei verschiedene Darstellungen einer und derselben Größe $\zeta$ in der Form \Go{\Here-e-3-171-6}{(6)}, so würde ihre Differenz eine Gleichung für $\theta$ von niedrigerem als $n$tem Grade ergeben.

Wählt man $n$ Funktionen des Körpers $\Omega$ beliebig aus:
\Weq{e-3-171-7}{7}{\begin{aligned}
\eta_1 &= x_0^{(1)} + x_1^{(1)}\theta + \cdots + x_{n-1}^{(1)}\theta^{n-1}, \\
\eta_2 &= x_0^{(2)} + x_2^{(2)}\theta + \cdots + x_{n-1}^{(2)}\theta^{n-1}, \\
&\qquad\qquad\qquad\cdots\cdots\cdots\cdots \\
\eta_n &= x_0^{(n)} + x_1^{(n)}\theta + \cdots + x_{n-1}^{(n)}\theta^{n-1},
\end{aligned}
\Sic{3x863}}
mit der einzigen Beschränkung, daß die Determinante
\[\sum \pm x_0^{(1)} x_1^{(2)} \cdots x_{n-1}^{(n)}\]
nicht identisch Null ist, so kann man durch Elimination der Potenzen von $\theta$ aus \Go{\Here-e-3-171-6}{(6)} und \Go{\Here-e-3-171-7}{(7)} jede Funktion $\zeta$ in $\Omega$ in die Form setzen:
\Weq{}{8}{\zeta = y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n,}
deren Koeffizienten $y_i$ rationale Funktionen von $z$ sind.

Ein solches System von Funktionen $\eta_1, \eta_2, \ldots, \eta_n$ heißt eine \emph{Basis des Körpers} $\Omega$.

Damit ein Funktionensystem $\eta_1, \eta_2, \ldots, \eta_n$ eine Basis von $\Omega$ bilde, ist notwendig und hinreichend, daß keine Gleichung von der Form
\[y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n = 0\]
bestehe, in der die Koeffizienten $y_1, y_2, \ldots, y_n$ nicht sämtlich identisch verschwinden.

So bilden die Funktionen
\[1, \theta, \theta^2, \ldots, \theta^{n-1}\]
eine Basis von $\Omega$.

\NFolio{3}{627}Der Übergang von einer Basis $\eta_1, \eta_2, \ldots, \eta_n$ zu einer anderen $\eta_1', \eta_2', \ldots, \eta_n'$ geschieht durch eine lineare Substitution:
\Weq{e-3-171-9}{9}{(\eta_1', \eta_2', \ldots, \eta_n') = L(\eta_1, \eta_2, \ldots, \eta_n)}
oder kürzer geschrieben
\Weq{e-3-171-10}{10}{(\eta_i') = L(\eta_i),}
worin $L$ die Bedeutung hat
\Weq{}{11}{L = \begin{pmatrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,n} \\
l_{2,1}, & l_{2,2}, & \ldots, & l_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
l_{n,1}, & l_{n,2}, & \ldots, & l_{n,n}
\end{pmatrix} \quad \text{(Bd.~II, \S\,41).}}

Die Elemente $l_{i,k}$ dieser Substitution sind rationale Funktionen von $z$.

\emph{Das System $(\eta')$ ist dann und nur dann wieder eine Basis, wenn die Determinante $|L|$ dieser Substitution nicht verschwindet.}

\WSec{3}{172}{Normen und Spuren.}{Normen und Spuren.}
Wählt man zur Darstellung der Funktionen in $\Omega$ eine beliebige Basis $\eta_1, \eta_2, \ldots, \eta_n$, so kann man, wenn $\zeta$ eine beliebige Funktion des Körpers ist, da die Produkte $\zeta\eta_i$ im Körper enthalten sind, setzen:
\Weq{e-3-172-1}{1}{\begin{aligned}
\zeta\eta_1 &= y_{1,1}\eta_1 + y_{1,2}\eta_2 + \cdots + y_{1,n}\eta_n, \\
\zeta\eta_2 &= y_{2,1}\eta_1 + y_{2,2}\eta_2 + \cdots + y_{2,n}\eta_n, \\
&\qquad\qquad\qquad\cdots\cdots\cdots\cdots \\
\zeta\eta_n &= y_{n,1}\eta_1 + y_{n,2}\eta_2 + \cdots + y_{n,n}\eta_n,
\end{aligned}}
und daraus erhält man durch Elimination der $\eta$:
\Weq{e-3-172-2}{2}{\begin{vmatrix}
y_{1,1} - \zeta, & y_{1,2}, & \ldots, & y_{1,n} \\
y_{2,1}, & y_{2,2} - \zeta, & \ldots, & y_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
y_{n,1}, & y_{n,2}, & \ldots, & y_{n,n} - \zeta
\end{vmatrix} = 0,}
eine Gleichung, die nach Potenzen von $\zeta$ geordnet, die Gestalt erhält:
\Weq{e-3-172-3}{3}{\varphi(\zeta) = \zeta^n + b_1\zeta^{n-1} + \cdots + b_{n-1}\zeta + b_n = 0,}
in der $b_1, b_2, \ldots, b_n$ rationale Funktionen von $z$ sind. Diese Koeffizienten sind von der Wahl der Basis $\eta_i$ unabhängig. Denn die Gleichungen \Go{\Here-e-3-172-1}{(1)}, durch die der Übergang von der Basis $\eta_i$
\NFolio{3}{628}zu der Basis $\zeta\eta_i$ vermittelt wird, können wir nach der Bezeichnung \Go{\Here-e-3-171-9}{(9)}, \Go{\Here-e-3-171-10}{(10) des vorigen Paragraphen} so darstellen:
\Weq{e-3-172-4}{4}{(\zeta\eta_i) = Y(\eta_i),}
und demnach ergibt sich durch Übergang zu der Basis $\eta_i'$:
\[(\zeta\eta_i') = LYL^{-1}(\eta_i').\]

Die Funktionen $b_1, b_2, \ldots, b_n$ sind also durch die Funktion $\zeta$ vollständig bestimmt.

Die Funktion
\Weq{e-3-172-5}{5}{(-1)^n b_n =
\begin{vmatrix}
y_{1,1}, & y_{1,2}, & \ldots, & y_{1,n} \\
y_{2,1}, & y_{2,2}, & \ldots, & y_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
y_{n,1}, & y_{n,2}, & \ldots, & y_{n,n}
\end{vmatrix}}
heißt die \emph{Norm der Funktion} $\zeta$ und wird mit $N(\zeta)$ bezeichnet. Über sie gelten folgende Sätze:

1. \emph{Wenn $\zeta$ nicht identisch Null ist, so ist $N(\zeta)$ von Null verschieden.}

Denn wenn die Determinante des Systems \Go{\Here-e-3-172-1}{(1)} verschwindet, so lassen sich rationale Funktionen $y_1, y_2, \ldots, y_n$, die nicht alle verschwinden, so bestimmen, daß
\[\zeta(y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n) = 0\]
wird, und dies fordert, da $\eta_1, \eta_2, \ldots, \eta_n$ eine Basis ist, $\zeta = 0$.

2. \emph{Ist $\zeta$ eine rationale Funktion von $z$, so ist ihre Norm die $n$te Potenz dieser Funktion.}

Denn ist $\zeta$ rational, so reduzieren sich die Gleichungen \Go{\Here-e-3-172-1}{(1)} auf die Identitäten $\zeta\eta_i = \zeta\eta_i$. Es verschwinden also in der Determinante \Go{\Here-e-3-172-5}{(5)} alle Glieder mit Ausnahme der Diagonalglieder, und diese werden alle gleich $\zeta$. Wir drücken diesen Satz durch die Formel aus:
\[N(a) = a^n.\]

3. \emph{Sind $\zeta, \zeta'$ zwei Funktionen in $\Omega$, so gilt der Satz}
\Weq{e-3-172-6}{6}{N(\zeta\zeta') = N(\zeta)N(\zeta').}

Denn ist nach \Go{\Here-e-3-172-4}{(4)}:
\[(\zeta\eta_i) = Y(\eta_i), \quad (\zeta'\eta_i) = Y'(\eta_i),\]
so ist
\[(\zeta\zeta'\eta_i) = YY'(\eta_i),\]
und daraus folgt die Formel \Go{\Here-e-3-172-6}{(6)}, weil die Determinante einer zusammengesetzten linearen Substitution, hier $YY'$, gleich dem Produkt der Determinante\Sic{3x864} der Komponenten ist.

\NFolio{3}{629}\emph{4. Aus 2. und 3. folgt, wenn $\zeta$ von Null verschieden ist:}
\[N(\zeta)\,N\left(\frac{1}{\zeta}\right) = 1,\]
\emph{und daraus für irgend zwei $\zeta, \zeta'$:}
\Weq{}{7}{N\left(\frac{\zeta'}{\zeta}\right) = \frac{N(\zeta')}{N(\zeta)}.}

5. \emph{Ist $t$ eine unbestimmte oder variable Größe, und $\varphi(t)$ die Funktion, die nach \Go{\Here-e-3-172-3}{(3)} für $t = \zeta$ zu Null wird, so ist}
\Weq{e-3-172-8}{8}{\varphi(t) = N(t - \zeta).}

Das ergibt sich aus \Go{\Here-e-3-172-1}{(1)} und \Go{\Here-e-3-172-2}{(2)}. Denn ersetzt man in \Go{\Here-e-3-172-1}{(1)} $\zeta$ durch $\zeta - t$, so ist dies gleichbedeutend damit, daß man $y_{i,i}$ durch $y_{i,i} - t$ ersetzt und die übrigen $y_{i,k}$ ungeändert läßt.

Zerlegen wir die Funktion $\varphi(t)$, die eine rationale Funktion von $t$ und $z$ ist, in ein Produkt von irreduziblen Faktoren $\varphi_1(t), \varphi_2(t), \dots$ so muß einer dieser Faktoren für $t = \zeta$ verschwinden. Sei dies $\varphi_1(t)$, und
\Weq{}{9}{\varphi_1(t) = t^e + b_1' t^{e-1} + \cdots + b_{e-1}' t + b_e'}
sei vom Grade $e$. Es ist dann $\varphi_1(\zeta) = 0$ die Gleichung niedrigsten Grades, der $\zeta$ genügt, und aus $\zeta$ leitet man einen Körper $\Omega_1$ ab, der in $\Omega$ enthalten ist und den Grad $e$ hat. Jede Zahl $\eta$ des Körpers $\Omega_1$\Sic{3x866} kann, und zwar auf eine Art, in der Form dargestellt werden:
\Weq{}{10}{\eta = x_0 + x_1 \zeta + \cdots + x_{e-1} \zeta^{e-1}.}

Sei ferner
\Weq{}{11}{\theta^f + \eta_1 \theta^{f-1} + \cdots + \eta_{f-1} \theta^{f-1} + \eta_f = 0\Sic{3x865}}
die Gleichung niedrigsten Grades mit Koeffizienten in $\Omega_1$, der $\theta$ genügt, also $f$ der Relativgrad von $\Omega$ in bezug auf $\Omega_1$.

Durch die $ef$ Funktionen
\Weq{e-3-172-12}{12}{\zeta^h \theta^k \qquad \begin{array}{l} h = 0, 1, \dots, e-1 \\ k = 0, 1, \dots, f-1 \end{array}}
kann jede Funktion des Körpers linear ausgedrückt werden, und zwischen ihnen besteht keine lineare Gleichung mit rational von $z$ abhängigen Koeffizienten. Denn sonst würde $\theta$ oder $\zeta$ aus einer Gleichung von niedrigerem Grade als $f$ oder $e$ entstehen. Demnach
\NFolio{3}{630}bilden die Funktionen \Go{\Here-e-3-172-12}{(12)} eine Basis des Körpers $\Omega$, und es folgt
\Weq{}{13}{ef = n.}
Es sind also $e$ und $f$ Teiler von $n$.

Bedeutet
\Weq{}{14}{\zeta_1, \zeta_2, \dots, \zeta_e}
eine Basis des Körpers $\Omega_1$, so bilden die $n$ Größen:
\Weq{e-3-172-15}{15}{\zeta_1 \theta^k, \zeta_2 \theta^k, \dots, \zeta_e \theta^k, \qquad k = 0, 1, 2, \dots, f-1}
eine Basis von $\Omega$. Bildet man die Substitution der $e$ Größen:
\Weq{}{16}{(\zeta \zeta_i) = Y_1(\zeta_i),}
so ist
\Weq{}{17}{(-1)^e b_e' = |Y_1| = N_1(\zeta)}
die Norm von $\zeta$ im Körper $\Omega_1$, und wenn man die Substitution für $(\zeta \zeta_i \theta_k)$\Sic{3x867} im Körper $\Omega$ mit der Basis \Go{\Here-e-3-172-15}{(15)} bildet, so ergibt sich
\[(\zeta \zeta_i \theta^k) = Y_1(\zeta_i)\, Y_1(\zeta_i \theta) \dots Y_1(\zeta_i \theta^{e-1}),
\Sic{3x868}\]
woraus
\Weq{e-3-172-18}{18}{N(\zeta) = |Y_1|^f.}
Aus der Substitutionsdeterminante $|Y_1|$ leitet man die Funktion $\varphi_1(t)$ nach der Formel \Go{\Here-e-3-172-2}{(2)} ab, und es folgt also nach \Go{\Here-e-3-172-18}{(18)}:
\Weq{e-3-172-19}{19}{N(t - \zeta) = [\varphi_1(t)]^f,}
und daraus:

6. \emph{Die Funktion $\varphi(t) = N(t - \zeta)$ ist entweder irreduzibel oder eine Potenz einer irreduziblen Funktion.}

Ist der Exponent $f$ dieser Potenz größer als 1, so ist der Körper $\Omega$ imprimitiv, $\Omega_1$ ist ein Teilkörper, und $\Omega$ ist ein Körper vom Grade $f$ über $\Omega_1$ (Bd.~I, \Go{\Here-s-1-144}{\S\,151}).

Ist $f = 1$, $e = n$, so heißt $\zeta$ eine \emph{primitive Funktion des Körpers} $\Omega$, und $\Omega_1$ ist mit $\Omega$ identisch.

Wir kehren zu der Gleichung \Go{\Here-e-3-172-2}{(2)} oder \Go{\Here-e-3-172-3}{(3)} zurück, die, wie wir gesehen haben, von der Wahl der Basis unabhängig ist, und definieren den Koeffizienten
\Weq{e-3-172-20}{20}{-b_1 = y_{1,1} + y_{2,2} + \cdots + y_{n,n} = S(\zeta)}
als die \emph{Spur der Funktion} $\zeta$. Für die Spur ergeben sich aus der Definition die folgenden fundamentalen Sätze, in denen $\zeta, \zeta'$ irgend zwei Funktionen in $\Omega$, und $x$ eine rationale Funktion bedeutet:
\Weq{e-3-172-21}{21}{\Folio{3}{631}\begin{aligned}
S(0) &= 0, \\
S(1) &= n, \\
S(x\xi) &= x\,S(\zeta), \\
S(\zeta + \zeta') &= S(\zeta) + S(\zeta').
\end{aligned}\Sic{3x869}}

Alle Spuren sind rationale Funktionen von $z$.

\WSec{3}{173}{Diskriminanten.}{Diskriminanten.}
Ist $(\eta_1, \eta_2, \dots, \eta_n) = (\eta_i)$ ein System von $n$ Funktionen im Körper $\Omega$, so sind die $n^2$ Spuren $S(\eta_i \eta_k)$ rationale Funktionen von $z$. Wir definieren als \emph{Diskriminante des Systems} $(\eta_i)$ die Determinante
\Weq{e-3-173-1}{1}{\Delta(\eta_1, \eta_2, \dots, \eta_n) =
\begin{vmatrix}
S(\eta_1\eta_1), & S(\eta_1\eta_2), & \dots, & S(\eta_1\eta_n) \\
S(\eta_2\eta_1), & S(\eta_2\eta_2), & \dots, & S(\eta_2\eta_n) \\
\cdots & \cdots & \cdots & \cdots \\
S(\eta_n\eta_1), & S(\eta_n\eta_2), & \dots, & S(\eta_n\eta_n)
\end{vmatrix},}
wofür wir auch kürzer $\Delta(\eta_i)$ schreiben.

Wir beweisen den Satz:

7. \emph{Die Diskriminante $\Delta(\eta_i)$ ist dann und nur dann von Null verschieden, wenn $(\eta_i)$ eine Basis des Körpers $\Omega$ ist.}

Nehmen wir, um ihn zu beweisen, zunächst an, daß $\Delta(\eta_i) = 0$ sei. Dann kann man nach einem elementaren Determinantensatz die rationalen Funktionen $y_1, y_2, \dots, y_n$, ohne daß sie alle Null sind, so bestimmen, daß
\Weq{e-3-173-2}{2}{y_1 S(\eta_1\eta_k) + y_2 S(\eta_2\eta_k) + \cdots + y_n S(\eta_n\eta_k) = S[\eta_k(y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n)] = 0 \qquad (k = 1, 2, \dots, n)}
ist. Bedeutet $x_1, x_2, \dots, x_n$ ein beliebiges System rationaler Funktionen, und setzt man
\Weq{}{3}{\begin{aligned}
y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n &= \eta, \\
x_1\eta_1 + x_2\eta_2 + \cdots + x_n\eta_n &= \xi,
\end{aligned}}
so folgt aus \Go{\Here-e-3-173-2}{(2)} durch Multiplikation mit $x_k$ und Summation:
\Weq{e-3-173-4}{4}{S(\xi\eta) = 0.}

Ist nun $(\eta_i)$ eine Basis, so kann $\xi$ jede beliebige Funktion in $\Omega$, also auch $1/\eta$ sein, und dann gibt die Formel \Go{\Here-e-3-173-4}{(4)} das widersprechende Resultat $S(1) = 0$; also kann die Diskriminante einer Basis $(\eta_i)$ nicht verschwinden.

\NFolio{3}{632}Um auch das Umgekehrte zu beweisen, nehmen wir an, es sei $(\eta_i)$ eine Basis und
\Weq{e-3-173-5}{5}{(\eta_i') = X(\eta_i)}
eine lineare Substitution. Das System $(\eta_i')$ ist dann und nur dann gleichfalls eine Basis, wenn die Determinante $|X|$ dieser Substitution von Null verschieden ist (\Go{\Here-s-3-171}{\S\,171}). Setzt man nach \Go{\Here-e-3-173-5}{(5)}
\[\eta_h' = x_{h,1}\eta_1 + x_{h,2}\eta_2 + \cdots + x_{h,n}\eta_n,\]
so wird
\[S(\eta_h'\eta_k') = \sum\limits^{i\,i'} x_{h,i} x_{k,i'} S(\eta_i \eta_{i'}),\]
und indem man daraus die Determinante bildet:
\Weq{e-3-173-6}{6}{\Delta(\eta_1', \eta_2', \dots, \eta_n') = |X|^2 \Delta(\eta_1, \eta_2, \dots, \eta_n).}

Ist also $\Delta(\eta_i')$ von Null verschieden, so kann $|X|$ nicht verschwinden und $(\eta_i')$ ist eine Basis. Damit ist 7. bewiesen.

Aus \Go{\Here-e-3-173-6}{(6)} ergibt sich noch nach der Definition der Norm in \Go{\Here-s-3-172}{\S\,172}, wenn man $\eta_i' = \zeta\eta_i$ setzt, und $\zeta$ eine beliebige Funktion in $\Omega$ ist:
\Weq{}{7}{\Delta(\zeta\eta_i) = N(\zeta)^2 \Delta(\eta_i).}

\WSec{3}{174}{Die Potenzsummen.}{Die Potenzsummen.}
Die Spuren der Potenzen von $\theta$
\Weq{e-3-174-1}{1}{s_k = S(\theta^k)}
sind nichts anderes als die \emph{Potenzsummen}, die nach den Newtonschen Formeln berechnet werden können. Da wir aber hier nicht von den „Wurzeln“ der Gleichung $f(\theta) = 0$ sprechen dürfen, die wir noch nicht haben, so müssen diese Formeln direkt aus der Definition der Spur abgeleitet werden.

Ist $f(\theta) = 0$ die den Körper $\Omega$ definierende Gleichung, so setzen wir
\Weq{e-3-174-2}{2}{f(t) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n}
und bilden den Quotienten:
\Weq{}{3}{\frac{f(t)}{t - \theta} = \eta_0 + \eta_1 t + \eta_2 t^2 + \cdots + \eta_{n-1} t^{n-1},}
worin
\Weq{e-3-174-4}{4}{\begin{aligned}
\eta_0 &= a_{n-1} + a_{n-2}\theta + \cdots + a_1\theta^{n-2} + \theta^{n-1}, \\
\eta_1 &= a_{n-2} + a_{n-3}\theta + \cdots + \theta^{n-2}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{n-2} &= a_1 + \theta, \\
\eta_{n-1} &= 1.
\end{aligned}}

\NFolio{3}{633}Zwischen diesen Funktionen bestehen die Relationen:
\Weq{e-3-174-5}{5}{\begin{aligned}
\theta\,\eta_0 &= -a_n\eta_{n-1}, \\
\theta\,\eta_1 &= \eta_0 - a_{n-1}\eta_{n-1}, \\
\theta\,\eta_2 &= \eta_1 - a_{n-2}\eta_{n-1}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots \\
\theta\,\eta_{n-1} &= \eta_{n-2} - a_1\eta_{n-1},
\end{aligned}}
und die $\eta_0, \eta_1, \ldots, \eta_{n-1}$ bilden eine Basis von $\Omega$, da man durch
\Go{\Here-e-3-174-4}{(4)} die Potenzen von $\theta$ linear durch die $\eta_i$ ausdrücken kann.

Ist also $\zeta$ eine beliebige Funktion in $\Omega$, so kann man setzen:
\Weq{e-3-174-6}{6}{\zeta = y_0\eta_0 + y_1\eta_1 + \cdots + y_{n-1}\eta_{n-1}.}

Wir leiten aus $y_0, y_1, \ldots, y_{n-1}$ eine Fortsetzung der Reihe dieser rationalen
Funktionen $y_n, y_{n+1}, y_{n+2}, \ldots$ ab, indem wir setzen:
\Weq{e-3-174-7}{7}{a_n y_r + a_{n-1}y_{r+1} + \cdots + a_1 y_{r+n-1} + y_{r+n} = 0
\qquad (r = 0, 1, 2, \ldots).}

Dann ergibt sich aus \Go{\Here-e-3-174-5}{(5)} und \Go{\Here-e-3-174-6}{(6)}:
\[\begin{aligned}
\zeta\theta &= \eta_0 y_1 + \eta_1 y_2 + \cdots + \eta_{n-2}y_{n-1}, \\
&\quad - \eta_{n-1}(a_n y_0 + a_{n-1}y_1 + \cdots + a_1 y_{n-1}), \\
&= y_1\eta_0 + y_2\eta_1 + \cdots + y_n\eta_{n-1},
\end{aligned}\]
und allgemein für ein positives $r$:
\Weq{}{8}{\zeta\theta^r = y_r\eta_0 + y_{r+1}\eta_1 + \cdots + y_{r+n-1}\eta_{n-1},}
wie man aus \Go{\Here-e-3-174-5}{(5)} und \Go{\Here-e-3-174-7}{(7)} durch den Schluß von $r$ auf $r+1$ leicht bestätigt.
Ordnet man diese Summe nach Potenzen von $\theta$, so ergibt sich ein Ausdruck von der
Form
\Weq{}{9}{\zeta\theta^r = x_{0,r} + x_{1,r}\theta + x_{2,r}\theta^2 + \cdots + x_{n-1,r}\theta^{n-1},}
worin
\Weq{}{10}{\begin{aligned}
x_{0,r} &= y_r a_{n-1} + y_{r+1}a_{n-2} + \cdots + y_{r+n-2}a_1 + y_{r+n-1}, \\
x_{1,r} &= y_r a_{n-2} + y_{r+1}a_{n-3} + \cdots + y_{r+n-1}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x_{n-2,r} &= y_r a_1 + y_{r+1}, \\
x_{n-1,r} &= y_r.
\end{aligned}
\Sic{3x870}}

Nach der Definition der Spur [\Go{\Here-e-3-172-20}{\S\,172, (20)}] ist aber
\Weq{}{11}{\begin{aligned}
S(\zeta) &= x_{0,0} + x_{1,1} + \cdots + x_{n-1,n-1}, \\
&= y_0 a_{n-1} + 2y_1 a_{n-2} + 3y_2 a_{n-3} + \cdots + n y_{n-1}.
\end{aligned}}

Will man diesen Ausdruck auf $\zeta = \eta_r$ anwenden, so hat man $y_r = 1$, die übrigen
$y = 0$ zu setzen und erhält
\[S(\eta_r) = (r+1)a_{n-r-1}, \quad S(\eta_{n-1-r}) = (n-r)a_r,\]
\NFolio{3}{634}und folglich, solange $r \leqq n$ ist, nach \Go{\Here-e-3-174-4}{(4)} mit der Bezeichnung \Go{\Here-e-3-174-1}{(1)}:
\Weq{e-3-174-12}{12}{(n-r)a_r = a_r s_0 + a_{r-1}s_1 + \cdots + a_1 s_{r-1} + s_r,}
und wenn man die Spur von $\theta^r f(\theta) = 0$ nimmt:
\Weq{e-3-174-13}{13}{0 = a_n s_r + a_{n-1}s_{r+1} + \cdots + a_1 s_{r+n-1} + s_{r+n}.}
Dies sind die Newtonschen Formeln (Bd.~I, \Go{\Here-s-1-42}{\S\,46}).

Bezeichnen wir mit
\[f'(t) = n t^{n-1} + (n-1)a_1 t^{n-2} + \cdots + 2a_{n-2}t + a_{n-1}\]
die abgeleitete Funktion von $f(t)$, multiplizieren die Gleichung \Go{\Here-e-3-174-12}{(12)} mit
$\theta^{n-r-1}$ und summieren von $r=0$ bis $r=n-1$, so folgt:
\Weq{}{14}{f'(\theta) = \eta_0 s_0 + \eta_1 s_1 + \cdots + \eta_{n-1}s_{n-1},}
und wenn man für irgend ein positives $k$ die Gleichungen \Go{\Here-e-3-174-12}{(12)} mit
$\theta^{n-r+k-1}$ multipliziert und noch so viele von den Gleichungen \Go{\Here-e-3-174-13}{(13)} hinzunimmt,
bis $n-r+k-1$ anfängt, negativ zu werden, so ergibt sich:
\Weq{e-3-174-15}{15}{\theta^k f'(\theta) = \eta_0 s_k + \eta_1 s_{k+1} + \cdots + \eta_{n-1}s_{k+n-1}.}

Um die Norm von $f'(\theta)$ zu bilden, hätte man in diesen Gleichungen zunächst die
Basis $\eta_0, \eta_1, \ldots, \eta_{n-1}$ durch die Substitution \Go{\Here-e-3-174-2}{(2)} durch\Sic{3x872}
$(1, \theta, \theta^2, \ldots, \theta^{n-1})$ auszudrücken, dann die Gleichung \Go{\Here-e-3-174-15}{(15)} für
$k = 0, 1, \ldots, n-1$ zu bilden und die Determinante dieses Systems zu nehmen. Statt
dessen kann man die Determinante in bezug auf die $\eta$ nehmen, und dann mit der
Substitutionsdeterminante:
\[\begin{vmatrix}
a_{n-1}, & a_{n-2}, & \ldots, & a_1, & 1 \\
a_{n-2}, & a_{n-3}, & \ldots, & 1, & 0 \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
1, & 0, & \ldots, & 0, & 0
\end{vmatrix}
= (-1)^{\frac{1}{2}n(n+1)}
\Sic{3x871}\]
multiplizieren. Dadurch erhält man
\Weq{}{16}{N[f'(\theta)] = (-1)^{\frac{1}{2}n(n+1)}
\begin{vmatrix}
s_0, & s_1, & \ldots, & s_{n-1} \\
s_1, & s_2, & \ldots, & s_n \\
\cdots & \cdots & \cdots & \cdots \\
s_{n-1}, & s_n, & \ldots, & s_{2n-2}
\end{vmatrix}.}

Diese Determinante ist aber nach der Definition der Diskriminante (\Go{\Here-s-3-173}{\S\,173}):
\[\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1}),\]
und wir haben also:
\Weq{e-3-174-17}{17}{Nf'(\theta) = (-1)^{\frac{1}{2}n(n+1)}\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1}).}

\NFolio{3}{635}In der Betrachtung dieses Abschnittes haben wir, dem Hauptziel der Untersuchung
entsprechend, die Koeffizienten $a_1, a_2, \ldots, a_n$ \emph{als rationale Funktionen von} $z$
betrachtet. Alles bleibt aber vollständig ungeändert, wenn wir für diese Größen
irgend einen \emph{Rationalitätsbereich} festsetzen.

\WSec{3}{175}{Ganze Funktionen von $z$.}{Ganze Funktionen von z.}
Jede Funktion $\omega$ des Körpers $\Omega$ genügt, wie wir gesehen haben, einer
Gleichung niedrigsten Grades:
\Weq{e-3-175-1}{1}{\omega^e + b_1\omega^{e-1} + b_2\omega^{e-2} + \cdots + b_e = 0,}
deren Koeffizienten $b_1, b_2, \ldots, b_e$ rationale Funktionen von $z$ sind.

1. \emph{Wenn diese Koeffizienten ganze rationale Funktionen von $z$ sind, so heißt
$\omega$ eine ganze algebraische oder kurz eine ganze Funktion von $z$.}

Über die ganzen algebraischen Funktionen gelten die nämlichen Sätze, wie über die
ganzen Zahlen (Bd.~II, \Go{\Here-s-2-133}{\S\,149}).

Setzen wir
\Weq{}{2}{\varphi(t) = t^e + b_1 t^{e-1} + b_2 t^{e-2} + \cdots + b_e,}
so ist, wie wir in \Go{\Here-s-3-172}{\S\,172} gesehen haben,
\Weq{}{3}{N(t - \omega) = \varphi(t)^f \quad (ef = n)}
eine ganze Potenz von $\varphi(t)$. Wenn wir daher $N(t-\omega)$ nach Potenzen von $t$
ordnen, so werden die Koeffizienten alle wieder ganze rationale Funktionen, also
insbesondere:

2. \emph{Die Norm und die Spur einer ganzen Funktion $\omega$ sind ganze rationale
Funktionen von $z$.}

3. \emph{Eine rationale Funktion von $z$ ist nur dann eine ganze algebraische
Funktion, wenn sie eine ganze rationale Funktion ist.}

Denn ist $\omega = -b$ rational, so ist $e = 1$ und $\omega + b = 0$ die Gleichung
niedrigsten Grades für $\omega$, also $\omega$ nur dann ganz, wenn $b$ ganz und rational
ist.

4. \emph{Jede Funktion $\eta$ in $\Omega$ kann durch Multiplikation mit einer von Null
verschiedenen rationalen Funktion von $z$ in eine ganze algebraische Funktion verwandelt
werden.}

Denn jede Funktion $\eta$ genügt einer Gleichung niedrigsten Grades:
\Weq{}{4}{b_0\eta^e + b_1\eta^{e-1} + \cdots + b_{e-1}\eta + b_e = 0,}
\NFolio{3}{636}und wenn man mit $b_0^{e-1}$ multipliziert und $b_0\eta = \omega$ setzt, so erhält man
eine Gleichung von der Form \Go{\Here-e-3-175-1}{(1)}.

5. \emph{Eine Funktion $\omega$ des Körpers $\Omega$ ist eine ganze Funktion, wenn
sie irgend einer Gleichung}
\Weq{e-3-175-5}{5}{\psi(\omega) = \omega^m + c_1\omega^{m-1} + \cdots + c_{m-1}\omega + c_m = 0}
\emph{genügt, in der $c_1, c_2, \ldots, c_m$ ganze rationale Funktionen sind, wenn
dies auch nicht die Gleichung niedrigsten Grades ist.}

Denn ist $\varphi(\omega) = 0$ die Gleichung niedrigsten Grades für $\omega$, so muß
$\psi(t)$ für ein variables $t$ durch $\varphi(t)$ teilbar sein. Das ist einfach der
Inhalt der Gleichung \Go{\Here-e-3-175-5}{(5)}. Es ist also
\[\psi(t) = \chi(t)\varphi(t),\]
worin $\psi(t)$ ebenfalls\Sic{3x873} eine ganze Funktion von $t$ ist.
Wenn nun, wie vorausgesetzt,
$\psi(t)$ ganze Koeffizienten hat, so müssen nach einem Satz von Gauss auch
die Koeffizienten von $\varphi(t)$ und von $\chi(t)$ ganze Funktionen sein. Vgl.\ Bd.~I,
\Go{\Here-s-1-2}{\S\,2}, \Go{\Here-s-1-51}{\S\,20}, \Go{\Here-s-3-148}{\S\,148}\footnote{Bei diesem Beweis braucht nicht die Zerlegbarkeit der ganzen rationalen Funktionen in
lineare Faktoren vorausgesetzt zu werden, sondern nur die Zerlegbarkeit in irreduzible
Faktoren. Man kann also für die Zahlenkoeffizienten noch einen beliebigen
Rationalitätsbereich festsetzen. Wir werden aber in der Folge die Zerlegbarkeit einer
ganzen rationalen Funktion von $z$ in lineare Faktoren, d.\,h.\ den Fundamentalsatz der
Algebra, doch voraussetzen müssen.}.

Hieraus ergibt sich der folgende Hauptsatz:

6. \emph{Summe, Differenz, Produkt zweier ganzer Funktionen in $\Omega$ sind wieder
ganze Funktionen}.

Sind nämlich $\omega'$, $\omega''$ zwei ganze Funktionen in $\Omega$, die den
Gleichungen genügen:
\Weq{e-3-175-6}{6}{\begin{aligned}
\omega'^{\,n'} + b_1'\omega'^{\,n'-1} + \cdots + b_{n'-1}'\omega' + b_{n'}' &= 0, \\
\omega''^{\,n''} + b_1''\omega''^{\,n''-1} + \cdots + b_{n''-1}''\omega'' + b_{n''}'' &= 0,
\end{aligned}}
so bezeichne man mit
\[\omega_1, \omega_2, \ldots, \omega_m\]
die Produkte
\[\omega'^{\,\nu'}\omega''^{\,\nu''}; \quad \nu' = 0, 1, \ldots, n'-1, \quad
\nu'' = 0, 1, \ldots, n''-1,\]
und mit $\omega$ eine der drei Funktionen $\omega' \pm \omega''$, $\omega'\omega''$, dann
kann man mit Hilfe der Gleichungen \Go{\Here-e-3-175-6}{(6)} setzen:
\Weq{e-3-175-7}{7}{\begin{aligned}
\omega\omega_1 &= x_{1,1}\omega_1 + \cdots + x_{1,m}\omega_m, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\omega\omega_m &= x_{m,1}\omega_1 + \cdots + x_{m,m}\omega_m,
\end{aligned}}
\NFolio{3}{637}wo $m = n'n''$ ist, und die $x_{\nu,\nu'}$ ganze rationale Funktionen von $z$
sind. Aus \Go{\Here-e-3-175-7}{(7)} ergibt sich durch Elimination der $\omega_i$:
\[\begin{vmatrix}
x_{1,1} - \omega, & x_{1,2}, & \ldots, & x_{1,m} \\
x_{2,1}, & x_{2,2} - \omega, & \ldots, & x_{2,m} \\
\hdotsfor{4} \\
x_{m,1}, & x_{m,2}, & \ldots, & x_{m,m} - \omega
\end{vmatrix} = 0,\]
und dies ist eine Gleichung für $\omega$ von der Form \Go{\Here-e-3-175-5}{(5)}.

Durch wiederholte Anwendung dieses Satzes folgt, daß jede
\emph{ganze rationale Funktion von ganzen Funktionen wieder
eine ganze Funktion ist.}

7. \emph{Eine ganze Funktion $\omega$ heißt durch eine ganze
Funktion $\omega'$ teilbar, wenn eine dritte ganze Funktion
$\omega''$ existiert, so daß}
\Weq{}{8}{\omega = \omega'\omega''}
\emph{ist.}

Aus dieser Definition ergibt sich ohne weiteres:

\emph{Ist $\omega$ teilbar durch $\omega'$ und $\omega'$ teilbar durch $\omega''$, so
ist auch $\omega$ durch $\omega''$ teilbar.}

\emph{Sind $\omega'$ und $\omega''$ durch $\omega$ teilbar, so ist auch $\omega' \pm \omega''$
durch $\omega$ teilbar.}

\emph{Sind $\omega_1,\Br  \omega_2,\Br  \omega_3,\Br  \ldots$ durch $\omega$ teilbar und $\omega_1',\Br  \omega_2',\Br  \omega_3',\Br  \ldots$
beliebige ganze Funktionen, so ist auch}
\[\omega_1 \omega_1' + \omega_2 \omega_2' + \omega_3 \omega_3' + \cdots\]
\emph{durch $\omega$ teilbar.}

\WSec{3}{176}{Minimalbasis und Körperdiskriminante.}{Minimalbasis und Körperdiskriminante.}
Da man jede Funktion des Körpers $\Omega$ durch Multiplikation
mit einer ganzen rationalen Funktion in eine ganze algebraische
Funktion von $z$ verwandeln kann, so gibt es auch Körperbasen,
die aus \emph{ganzen Funktionen} bestehen (z.\,B. nach der Bezeichnung
in \Go{\Here-e-3-171-2}{\S\,171, (2)} die Potenzen von $a_0 \theta$).

Ist nun
\Weq{e-3-176-1}{1}{\omega_1, \ \omega_2, \ \ldots, \ \omega_n}
eine solche aus ganzen Funktionen bestehende Basis, so ist jede
in der Form
\Weq{e-3-176-2}{2}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\NFolio{3}{638}enthaltene Funktion, wenn die $x_1, x_2, \ldots, x_n$ ganze rationale
Funktionen sind, eine ganze Funktion in $\Omega$. Es ist aber nicht
gesagt, daß auch umgekehrt in der Form \Go{\Here-e-3-176-2}{(2)} mit \emph{ganzen} Koeffizienten
$x_i$ alle ganzen Funktionen in $\Omega$ enthalten sind.

Gibt es also ganze Funktionen in der Form \Go{\Here-e-3-176-2}{(2)}, in der die
$x_i$ nicht alle ganze rationale Funktionen sind, so können wir eine
ganze Funktion finden:
\[\frac{x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}{z - c},\]
in der die $x_i$ ganz und nicht alle durch $z - c$ teilbar sind.
Reduzieren wir die $x_i$ auf ihre konstanten Reste (nach $z - c$),
so ergibt sich eine ganze Funktion $\omega$ in der Form:
\Weq{}{3}{\omega = \frac{c_1 \omega_1 + c_2 \omega_2 + \cdots + c_n \omega_n}{z - c},}
in der die Konstanten $c_1, c_2, \ldots, c_n$ jedenfalls nicht alle verschwinden.
Ist etwa $c_1$ von Null verschieden, so können wir $\omega_1$
durch $\omega, \omega_2, \ldots, \omega_n$ ausdrücken und erhalten eine neue ganzzahlige
Basis von $\Omega$:
\Weq{e-3-176-4}{4}{\omega, \omega_2, \ldots, \omega_n.}

Für die Diskriminante ergibt sich aber nach \Go{\Here-e-3-173-6}{\S\,173, (6)} die
Beziehung:
\Weq{}{5}{\Delta(\omega, \omega_2, \ldots, \omega_n) = \frac{c_1^2}{(z-c)^2} \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

Beide Diskriminanten sind ganze rationale Funktionen von $z$,
aber die Diskriminante der Basis \Go{\Here-e-3-176-4}{(4)} ist von \emph{niedrigerem Grade
als die Diskriminante der Basis} \Go{\Here-e-3-176-1}{(1)}.

Wenn wir auf diese Weise fortfahren, den Grad der Diskriminante
zu erniedrigen, müssen wir schließlich zu einer aus
ganzen Funktionen bestehenden Basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ kommen von
der Eigenschaft, daß in der Form \Go{\Here-e-3-176-2}{(2)} mit ganzen rationalen $x_i$
alle und nur die ganzen Funktionen in $\Omega$ ausgedrückt sind.

8. \emph{Definition: Eine ganzzahlige Basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$
des Körpers $\Omega$ heißt eine Minimalbasis, wenn in der
Form}
\Weq{}{6}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\emph{mit ganzen rationalen $x_1, x_2, \ldots, x_n$ alle ganzen
Funktionen des Körpers $\Omega$ darstellbar sind.}

Eine solche Minimalbasis existiert also immer.

\NFolio{3}{639}9. \emph{Ein aus einer Minimalbasis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ abgeleitetes
System ganzer Funktionen}
\Weq{e-3-176-7}{7}{\omega_\nu' = x_{\nu,1} \omega_1 + x_{\nu,2} \omega_2 + \cdots + x_{\nu,n} \omega_n,}
\[\Tight \nu = 1, 2, \ldots, n\]
\emph{ist dann und nur dann eine Minimalbasis, wenn die
Determinante}
\Weq{}{8}{X = \sum \pm x_{1,1} x_{2,2} \ldots x_{n,n}}
\emph{eine von Null verschiedene Konstante ist.}

Denn hat diese Determinante, die eine rationale Funktion
von $z$ ist, einen Linearfaktor $z - c$, so kann man die Konstanten
$c_1, c_2, \ldots, c_n$ so bestimmen, daß die $n$ ganzen rationalen Funktionen
\[c_1 x_{1,\nu} + c_2 x_{2,\nu} + \cdots + c_n x_{n,\nu}\]
durch $z - c$ teilbar werden, ohne daß alle $c_i$ verschwinden.
Dann ist aber
\[\frac{c_1 \omega_1' + c_2 \omega_2' + \cdots + c_n \omega_n'}{z - c}\]
eine ganze Funktion, und $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ keine Minimalbasis.

Für die Diskriminante erhält man aus \Go{\Here-e-3-176-7}{(7)} nach \Go{\Here-e-3-173-6}{\S\,173, (6)}
\Weq{e-3-176-9}{9}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = X^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

Daraus folgt:

10. \emph{Die Diskriminante einer Minimalbasis ist, von
einem konstanten Faktor abgesehen, von der besonderen
Wahl der Basis unabhängig.}

Die Diskriminante einer Minimalbasis hat unter allen Diskriminanten
aus ganzen Funktionen gebildeter Basen den \emph{niedrigsten
Grad} (daher der Name Minimalbasis). Es ist eine durch
den Körper selbst, abgesehen von einem konstanten Faktor,
eindeutig bestimmte ganze rationale Funktion von $z$. Sie wird
daher auch die \emph{Diskriminante des Körpers} $\Omega$ genannt und
mit $\Delta(\Omega)$ bezeichnet.

\UnitStart{c-3-25}{3}{Abschnitt 25. Funktionale.}{Band III, Abschnitt 25}
\NextFolio{3}{640}\ChapterHead{Fünfundzwanzigster Abschnitt.}{Funktionale.}
\WSec{3}{177}{Rationale Funktionale.}{Rationale Funktionale.}
Wir übertragen nun den Begriff des Funktionals, der uns im
17. Abschnitt des zweiten Bandes zur Begründung der Theorie
der algebraischen Zahlen gedient hat, auf die algebraischen Funktionen.

Wir adjungieren also dem Körper $\Omega$ beliebige Variable und
rechnen damit nach den Regeln der Buchstabenrechnung. Es
entsteht so ein erweiterter Körper $\overline{\Omega}$, dessen Elemente \emph{Funktionale}
heißen. Der Körper $\overline{\Omega}$ selbst heißt der \emph{Funktionalkörper}.
Die Variablen sind hier nicht im Sinne der Analysis
als Zeichen für veränderliche Zahlen, sondern als bloße Rechnungssymbole
aufzufassen, und sind wohl zu unterscheiden von den
Variablen $z, \theta$ des Körpers $\Omega$. Wir wollen diese Hilfsvariablen
die \emph{Funktionalvariablen} nennen.

Aus dem Körper $Z$ der rationalen Funktionen von $z$ entsteht
durch Adjunktion der Variablen der \emph{Körper $\overline{Z}$ der rationalen
Funktionale}.

Eine ganze rationale Funktion der Variablen:
\[\Phi(u, v, w, \ldots)\]
mit ganzen rationalen Funktionen von $z$ als Koeffizienten heißt
eine ganze Funktion in $Z$. Der größte gemeinschaftliche Teiler
der Koeffizienten von $\Phi$ heißt der \emph{Teiler der Funktion}, und
die Funktion heißt \emph{primitiv}, wenn die Koeffizienten keinen gemeinschaftlichen
Teiler haben. Die primitiven rationalen Funktionen
und ihre Quotienten werden auch \emph{Einheiten im Körper}
$\overline{Z}$ genannt.

\NFolio{3}{641}Die Quotienten ganzer Funktionen in $Z$ sind die Funktionale in $\overline{Z}$. Jedes Funktional $\overline{A}$ in $\overline{Z}$ kann in die Form gesetzt werden:
\Weq{e-3-177-1}{1}{\overline{A} = \frac{\Phi_1}{\Phi_2} = a\frac{E_1}{E_2} = aE,}
worin $\Phi_1$, $\Phi_2$, $E_1$, $E_2$ ganze Funktionen in $Z$ sind, darunter die Einheiten $E_1$, $E_2$, und $E$ ist eine Einheit in $\overline{Z}$, die sich als gebrochene Funktion darstellt. $a$ ist der Quotient der Teiler von $\Phi_1$ und $\Phi_2$, also eine ganze oder gebrochene rationale Funktion von $z$.

Die Funktionen $a$ und $E$ in der Formel \Go{\Here-e-3-177-1}{(1)} sind durch $\overline{A}$ völlig bestimmt, abgesehen von \emph{konstanten} Faktoren, die hier die Rolle der \emph{numerischen Einheiten} spielen. Wir wollen $a$ die „\emph{Absolute}“ von $\overline{A}$ nennen. Es gilt dann der Satz:

1. \emph{Die Absolute eines Produktes ist gleich dem Produkt der Absoluten der Faktoren,}
und wir definieren:

2. \emph{Ein rationales Funktional heißt ganz, wenn seine Absolute eine ganze Funktion von $z$ ist.}

Aus 1. folgt, daß das Produkt zweier ganzer Funktionale in $\overline{Z}$ wieder ein ganzes Funktional ist. Dasselbe folgt auch für die Summe und Differenz zweier ganzer Funktionale $\overline{A}_1$, $\overline{A}_2$ in $\overline{Z}$. Setzen wir nämlich:
\[\overline{A}_1 = a_1\frac{E_1}{E}, \quad \overline{A}_2 = \frac{a_2E_2}{E},\]
\[\Tight \overline{A}_1 \pm \overline{A}_2 = \frac{a_1E_1 \pm a_2E_2}{E},\]
worin $a_1$, $a_2$ ganze rationale Funktionen von $z$ sind; $E_1$, $E_2$, $E$ ganze Einheiten, so ist die Absolute von $\overline{A}_1 \pm \overline{A}_2$ der Teiler der ganzen Funktion $a_1E_1 \pm a_2E_2$, also auch eine ganze Funktion von $z$. Also gilt der Satz:

3. \emph{Summe, Differenz und Produkt zweier ganzer Funktionale in $\overline{Z}$ sind wieder ganze rationale Funktionale.}

Alle Einheiten und deren Reziproken sind nach der Definition als \emph{ganz} zu bezeichnen. Ist die Absolute eines ganzen rationalen Funktionals $\overline{A}$ linear ($= z - c$), so heißt $\overline{A}$ ein \emph{rationales Primfunktional} oder ein \emph{Primfunktional in} $\overline{Z}$.

\NFolio{3}{642}4. \emph{Jedes ganze rationale Funktional läßt sich in Primfaktoren zerlegen und zwar, von Einheitsfaktoren abgesehen, nur auf eine Weise.}

\emph{Ist ein Produkt von ganzen Funktionalen in $\overline{Z}$ durch ein Primfunktional teilbar, so ist wenigstens einer der Faktoren durch dieses Primfunktional teilbar.}

\WSec{3}{178}{Funktionale des Körpers $\overline{\Omega}$.}{Funktionale des Körpers Ω.}
Ein Funktional des Körpers $\overline{\Omega}$ ist ein Ausdruck von der Form:
\Weq{e-3-178-1}{1}{\overline{\omega} = \overline{x}_0 + \overline{x}_1\theta + \cdots + \overline{x}_{n-1}\theta^{n-1},}
wo $\theta$ die den Körper $\Omega$ erzeugende algebraische Funktion ist, und $\overline{x}_0,\Br  \overline{x}_1,\Br  \ldots,\Br  \overline{x}_{n-1}$ \emph{rationale Funktionale} sind. $\overline{\omega}$ ist nur dann $= 0$, wenn alle Koeffizienten $\overline{x}_0,\Br  \overline{x}_1,\Br  \ldots,\Br  \overline{x}_{n-1}$ verschwinden.

Jedes Funktional, das in bezug auf $\theta$ von höherem als dem $(n-1)$ten Grad ist, kann durch den Rest der Division durch $f(\theta)$ ersetzt, also auf den $(n-1)$ten Grad reduziert werden, und der Quotient zweier Ausdrücke \Go{\Here-e-3-178-1}{(1)}, in der der Nenner\Sic{3x874} nicht $=0$ ist, kann wie in \Go{\Here-s-3-171}{\S\,171}, 1. auf die Form \Go{\Here-e-3-178-1}{(1)} gebracht werden.

Nimmt man eine beliebige Basis
\[\omega_1, \omega_2, \ldots, \omega_n\]
des Körpers $\Omega$, so kann $\overline{\omega}$ auch in die Form
\Weq{}{2}{\overline{\omega} = \overline{x}_1\omega_1 + \overline{x}_2\omega_2 + \cdots + \overline{x}_n\omega_n}
gesetzt werden. Wendet man dies auf die Produkte $\overline{\omega}\omega_i$ an und setzt
\Weq{}{3}{\overline{\omega}\omega_i = \overline{x}_{i,1}\omega_1 + \overline{x}_{i,2}\omega_2 + \cdots + \overline{x}_{i,n}\omega_n,}
worin die $\overline{x}_{i,n}$ rationale\Sic{3x877} Funktionale sind, so ergibt sich für $\overline{\omega}$ eine Gleichung:
\Weq{}{4}{\left|\begin{array}{lll}
\overline{x}_{1,1} - \overline{\omega}, & \overline{x}_{1,2}, & \ldots, \overline{x}_{1,n} \\
\overline{x}_{2,1}, & \overline{x}_{2,2} - \overline{\omega}, & \ldots, \overline{x}_{2,n} \\
\cdot & \cdot & \cdots \\
\overline{x}_{n,1}, & \overline{x}_{n,2}, & \ldots, \overline{x}_{n,n} - \overline{\omega}
\end{array}\right| = 0,}
also:

5. \emph{Jedes Funktional in $\overline{\Omega}$ genügt einer Gleichung}
\Weq{}{5}{\varphi(\overline{\omega}) = 0,}
\emph{worin}
\Weq{e-3-178-6}{6}{\varphi(t) = t^n + \overline{A}_1 t_2^{n-1} + \overline{A}_2 t^{n-2}, \cdots + \overline{A}_n\Sic{3x876}\Sic{3x875}}
\NFolio{3}{643}\emph{eine rationale Funktion $n$ten Grades von $t$ ist, deren Koeffizienten $\overline{A}_1,\Br \allowbreak \overline{A}_2,\Br \allowbreak \ldots,\Br \allowbreak \overline{A}_n$ Funktionale des Körpers $\overline{Z}$ sind.}

Wir definieren die Norm und die Spur des Funktionals wie in \Go{\Here-s-3-172}{\S\,172}:
\Weq{}{7}{N(\overline{\omega}) = \left|\begin{array}{llll}
\overline{x}_{1,1}, & \overline{x}_{1,2}, & \ldots, & \overline{x}_{1,n} \\
\overline{x}_{2,1}, & x_{2,2}, & \ldots, & \overline{x}_{2,n} \\
\cdot & \cdot & \cdots & \cdot \\
\overline{x}_{n,1}, & \overline{x}_{n,2}, & \ldots, & \overline{x}_{n,n}
\end{array}\right|\Sic{3x878}}
\Weq{}{8}{\Tight S(\overline{\omega}) = \overline{x}_{1,1} + \overline{x}_{2,2} + \cdots + \overline{x}_{n,n},}
und die Sätze \Go{\Here-e-3-172-6}{\S\,172, (6)} und \Go{\Here-e-3-172-21}{(21)} gelten unverändert auch von den Normen und Spuren der Funktionale.

Es ist dann, wie in \Go{\Here-e-3-172-8}{\S\,172, (8)},
\Weq{}{9}{\varphi(t) = N(t - \overline{\omega}),}
und die \emph{Diskriminante eines Funktionalsystems} ist wie in \Go{\Here-e-3-173-1}{\S\,173, (1)} erklärt, und wenn das Funktional $\overline{\omega}$ in einem in $\overline{\Omega}$ enthaltenen Körper $e$ten Grades $\overline{\Omega}_1$ enthalten ist, so genügt $\overline{\omega}$ einer Gleichung $e$ten Grades $\varphi_1(t) = 0$. Wie in \Go{\Here-e-3-172-19}{\S\,172, (19)} wird bewiesen, daß
\[\varphi(t) = [\varphi_1(t)]^f \quad (n = ef)\]
eine Potenz von $\varphi_1(t)$ ist.

\WSec{3}{179}{Ganze Funktionale des Körpers $\overline{\Omega}$.}{Ganze Funktionale des Körpers Ω.}
6. \emph{Definition. Ein Funktional $\overline{\omega}$ in $\overline{\Omega}$ heißt ganz, wenn es einer Gleichung:}
\Weq{}{1}{F(\overline{\omega}) = \overline{\omega}^m + \overline{A}_1\overline{\omega}^{m-1} + \cdots + \overline{A}_{m-1}\overline{\omega} + \overline{A}_m = 0}
\emph{genügt, deren Koeffizienten $\overline{A}_1,\Br  \ldots,\Br  \overline{A}_m$ ganze rationale Funktionale sind.}

Aus dem Gaussschen Satz (Bd.~I, \Go{\Here-s-1-2}{\S\,2}) folgt, da man nach \Go{\Here-s-3-177}{\S\,177} die Primfaktoren in $\overline{Z}$ kennt, daß, wenn $F(t)$ in $\overline{Z}$ reduzibel ist, auch jede in $F(t)$ aufgehende Funktion ganze Koeffizienten hat, insbesondere also auch die Gleichung niedrigsten Grades $\varphi(\overline{\omega}) = 0$, der $\overline{\omega}$ genügt.

Die notwendige und hinreichende Bedingung für ein ganzes Funktional $\overline{\omega}$ ist also die, daß
\[N(t - \overline{\omega})\]
bei Ordnung nach Potenzen von $t$ ganze rationale Funktionale zu Koeffizienten hat.
\NFolio{3}{644}Wie in \Go{\Here-s-3-175}{\S\,175} beweist man die Sätze:

7. \emph{Summe, Differenz, Produkt von ganzen Funktionalen in $\overline{\Omega}$ sind wieder ganze Funktionale.}

8. \emph{Ist $\overline{\omega}$ ein ganzes Funktional in $\overline{\Omega}$ nach der Definition 6. und zugleich rational, so ist es ein ganzes Funktional in $\overline{Z}$ (nach der Definition 2.).}

9. \emph{Ist $\overline{\omega}$ ein ganzes Funktional in $\overline{\Omega}$, so ist $N(\overline{\omega})$ ein ganzes Funktional in $\overline{Z}$, und die Absolute von $N(\overline{\omega})$ heißt die „absolute Norm von $\overline{\omega}$“.}

Die absolute Norm von $\overline{\omega}$ ist also eine Funktion in $Z$.

Bezeichnen wir die absolute Norm mit $N_a(\overline{\omega})$, so gilt der Satz:
\Weq{}{2}{N_a(\overline{\omega}\,\overline{\omega}') = N_a(\overline{\omega})\,N_a(\overline{\omega}').}

\WSec{3}{180}{Teilbarkeit von Funktionalen. Einheiten.}{Teilbarkeit von Funktionalen. Einheiten.}
Es sind nun die Sätze von Bd.~II, \Go{\Here-s-2-138}{\S\,155} mit ganz geringen Modifikationen, auf die im folgenden aufmerksam gemacht ist, zu wiederholen. Zur Vereinfachung des Ausdruckes sollen hier mit den kleinen griechischen Buchstaben ganze Funktionale in $\overline{\Omega}$, mit den kleinen lateinischen Buchstaben ganze Funktionale in $\overline{Z}$ bezeichnet sein. Dann haben wir:

1. \emph{Definition: Wenn $\beta$ von Null verschieden ist, so heißt $\alpha$ durch $\beta$ teilbar, wenn $\alpha/\beta = \gamma$ ein ganzes Funktional in $\overline{\Omega}$ ist.}

2. \emph{Sind $\xi, \eta, \ldots$ beliebige ganze Funktionale in $\overline{\Omega}$ und $\alpha, \beta, \ldots$ durch $\delta$ teilbar, so ist auch}
\[\xi\alpha + \eta\beta + \cdots\]
\emph{durch $\delta$ teilbar.}

3. \emph{Definition: Ein ganzes Funktional $\varepsilon$, dessen Reziprokes $1/\varepsilon$ ganz ist, d.\,h. ein Teiler der Zahl 1 heißt eine Einheit in $\overline{\Omega}$. Eine Einheit ist Teiler eines jeden ganzen Funktionals. Produkt und Quotient zweier Einheiten sind wieder Einheiten.}

4. \emph{Zwei ganze Funktionale $\alpha$, $\beta$, die gegenseitig durcheinander teilbar sind, heißen assoziiert. Ihr Quotient $\alpha/\beta = \varepsilon$ ist eine Einheit. Zwei Funktionale $\alpha$ und $\alpha\varepsilon$ sind assoziiert.}

5. \emph{Ist $\alpha$ teilbar durch $\beta$, so ist jedes mit $\alpha$ assoziierte Funktional teilbar durch jedes mit $\beta$ assoziierte Funktional.}

\NFolio{3}{645}6. \emph{Sind zwei ganze Funktionale mit einem dritten assoziiert, so sind sie auch untereinander assoziiert.}

7. \emph{Die Norm $N(\alpha)$ ist durch $\alpha$ teilbar.}

Dies folgt aus der Gleichung \Go{\Here-e-3-178-6}{(6), \S\,178}: $\varphi(\alpha)=0$, deren letzter Koeffizient $\overline{A}_n=\pm N(\alpha)$ ist. Denn danach ist:
\[\pm N(\alpha) = \alpha(\alpha^{n-1}+\overline{A}_1\alpha^{n-2}+\cdots+\overline{A}_{n-1}).\]

8. \emph{Ein ganzes Funktional, dessen absolute Norm eine Konstante ist, ist eine Einheit, und umgekehrt ist die absolute Norm einer Einheit $\varepsilon$ eine von Null verschiedene Konstante.}

Denn wenn $\varepsilon$ eine Einheit ist, so sind
\[N(\varepsilon) \text{ und } N\left(\frac{1}{\varepsilon}\right) = \frac{1}{N(\varepsilon)}\]
ganze Funktionale in $\overline{Z}$; folglich $N(\varepsilon)$ eine Einheit in $\overline{Z}$. Umgekehrt ist $N(\varepsilon)$ durch $\varepsilon$ teilbar, also, wenn $N(\varepsilon)$ eine Einheit in $\overline{Z}$ ist, $\varepsilon$ ein Teiler von 1, d.\,h. eine Einheit.

9. \emph{Es gibt ganze rationale Funktionen von $z$, z.\,B. die absolute Norm von $\alpha$, die durch $\alpha$ teilbar sind. Ist $a$ eine durch $\alpha$ teilbare ganze rationale Funktion von $z$ von möglichst niedrigem Grade, so ist jede andere durch $\alpha$ teilbare ganze rationale Funktion von $z$ durch $a$ teilbar.}

\WSec{3}{181}{Größter gemeinschaftlicher Teiler.}{Größter gemeinschaftlicher Teiler.}
Sind $\alpha, \beta, \ldots$ ganze Funktionale in $\overline{\Omega}$ und $x, y, \ldots$ Variable, die in $\alpha, \beta, \ldots$ nicht vorkommen, so ist
\Weq{}{1}{\delta = \alpha x + \beta y + \cdots}
nach \Go{\Here-s-3-180}{\S\,180}, 2. ebenfalls ein ganzes Funktional, und zwar ist $\delta$ \emph{teilbar durch jeden gemeinsamen Teiler von $\alpha, \beta, \ldots$} Sind $x_0, y_0, \ldots$ beliebige ganze Funktionen oder Funktionale in $\overline{Z}$, so ist, wie jetzt bewiesen werden soll,
\Weq{}{2}{\delta_0 = \alpha x_0 + \beta y_0 + \cdots}
durch $\delta$ teilbar. Denn bezeichnen wir die absolute Norm von $\delta$ mit $D$, so ist
\Weq{}{3}{N(\delta) = D E(x, y, \ldots) = D E,}
und $E(x, y, \ldots)$ ist eine Einheit in $\overline{Z}$, zugleich aber eine ganze homogene Funktion der Variablen $x, y, \ldots$

\NFolio{3}{646}Bedeutet $t$ eine neue Variable, so ist
\[N(\delta t - \delta_0) = D E(x t - x_0,\ y t - y_0, \ldots),\]
also, wenn man nach absteigenden Potenzen von $t$ ordnet und den Faktor $N(\delta) = D E$ beiderseits forthebt:
\Weq{}{4}{N\left(t - \frac{\delta_0}{\delta}\right) = t^n + \overline{C}_1 t^{n-1} + \overline{C}_2 t^{n-2} + \cdots,}
worin $\overline{C}_1,\Br  \overline{C}_2 \ldots$ keinen anderen Nenner als $E$ haben, und folglich ganze Funktionale in $\overline{Z}$ sind. Demnach ist nach der Definition \Go{\Here-s-3-179}{\S\,179}, 6. auch $\delta_0 : \delta$ ein ganzes Funktional, wie bewiesen werden sollte.

Demnach erhalten wir folgende Definitionen:

1. \emph{Das Funktional $\delta = \alpha x + \beta y + \cdots$ und jedes mit $\delta$ assoziierte Funktional ist der größte gemeinschaftliche Teiler von $\alpha, \beta, \ldots$}

2. \emph{Ist $\alpha x + \beta y$ eine Einheit, so heißen $\alpha$ und $\beta$ teilerfremd oder relativ prim. Gibt es Funktionale $\xi, \eta$, für die $\alpha \xi + \beta \eta$ eine Einheit ist, so sind $\alpha, \beta$ relativ prim.}

3. \emph{Ist $\alpha$ relativ prim zu $\beta$ und zu $\gamma$, so ist es auch relativ prim zu $\beta\gamma$.}

Denn nach Voraussetzung sind
\[\varepsilon = \alpha x + \beta y,\quad \varepsilon_1 = \alpha u + \beta v
\Sic{3x879}\]
Einheiten ($x, y, u, v$ neue Variablen).
\[\alpha(\alpha u x + \gamma v x + \beta u y) + \beta \gamma v y = \varepsilon \varepsilon_1,\]
also nach 3.\Sic{3x880} $\alpha$ und $\beta\gamma$ relativ prim.

4. \emph{Ist $\alpha$ relativ prim zu $\beta$ und $\alpha\mu$ durch $\beta$ teilbar, so ist $\mu$ durch $\beta$ teilbar.}

Denn aus der Voraussetzung folgt:
\[\alpha \mu x + \beta \mu y = \varepsilon \mu,\]
woraus, da $\varepsilon$ eine Einheit ist, sich der Beweis ergibt.

\WSec{3}{182}{Primfunktionale in $\overline{\Omega}$.}{Primfunktionale in Ω.}
1. \emph{Definition. Ein ganzes Funktional $\pi$ in $\overline{\Omega}$ heißt ein Primfunktional, wenn es keine Einheit ist und außer durch die Einheiten nur durch die mit ihm assoziierten Funktionale teilbar ist.}

\NFolio{3}{647}Daraus folgt:

2. \emph{Ist ein Produkt $\alpha\beta$ durch $\pi$ teilbar, so ist wenigstens einer der beiden Faktoren, $\alpha$ oder $\beta$, durch $\pi$ teilbar.}

Denn ist weder $\alpha$ noch $\beta$ durch $\pi$ teilbar, so sind beide relativ prim zu $\pi$ und nach \Go{\Here-s-3-181}{\S\,181}, 3. ist $\pi$ auch relativ prim zu $\alpha\beta$.

3. \emph{Jedes von Null verschiedene ganze Funktional $\overline{\omega}$ ist durch ein Primfunktional teilbar.}

Denn ist $\overline{\omega}$ nicht selbst ein Primfunktional, so ist es durch ein von $\omega$ verschiedenes\Sic{3x881} Funktional $\alpha$ teilbar.
Ist
\[\overline{\omega} = \alpha \overline{\omega}',\]
so ist $\overline{\omega}'$ keine Einheit und
\[N_a(\overline{\omega}) = N_a(\alpha)\, N_a(\overline{\omega}').\]

Die hier vorkommenden absoluten Normen sind ganze Funktionen in $z$ und der Grad von $N_a(\overline{\omega}')$ ist kleiner als der Grad von $N_a(\omega)$\Sic{3x882}.
Ist $\overline{\omega}'$ noch kein Primfunktional, so kann man so fortfahren und muß schließlich auf einen Primfaktor $\pi$ von $\overline{\omega}$ kommen.

In dieser Weise schließt man weiter wie in Bd.~II, \Go{\Here-s-2-141}{\S\,158}, wobei nur an Stelle der dort benutzten \emph{Größe} der ganzen rationalen Zahlen hier die \emph{Höhe des Grades} ganzer rationaler Funktionen der Variablen $z$ tritt. So erhält man auch die Sätze:

4. \emph{Jedes ganze Funktional $\overline{\omega}$ in $\overline{\Omega}$, das keine Einheit ist, läßt sich in eine endliche Anzahl von Primfaktoren zerlegen, und zwar nur auf eine Weise, wenn assoziierte Funktionale als nicht verschieden betrachtet werden.}

Im folgenden müssen wir von dem Satz Gebrauch machen, daß eine ganze rationale Funktion von $z$ mit numerischen Koeffizienten in lineare Faktoren zerlegbar ist, mit anderen Worten, wir müssen den Fundamentalsatz der Algebra von der Wurzelexistenz voraussetzen. Es folgt daraus zunächst:

5. \emph{Die ganze rationale Funktion von $z$ niedrigsten Grades, die durch ein Primfunktional $\pi$ teilbar ist, ist eine lineare Funktion $z - c$.}

Nach \Go{\Here-s-3-180}{\S\,180}, 9. gibt es überhaupt ganz
rationale Funktionen\Sic{3x883} von $z$, die durch $\pi$ teilbar sind. Zerlegt man eine solche Funktion
\NFolio{3}{648}in lineare Faktoren, so muß nach 2. einer dieser Linearfaktoren durch $\pi$ teilbar sein. Es können nicht zwei verschiedene Linearfunktionen $z - c$ und $z - c'$ durch dasselbe $\pi$ teilbar sein, weil sonst die von Null verschiedene Konstante $c - c'$ durch $\pi$ teilbar wäre.

6. \emph{Jede ganze Funktion $\omega$ in $\Omega$ ist nach dem Modul $\pi$ mit einer Konstante $b$ kongruent, d.\,h. man kann die Konstante $b$ so wählen, das
$\omega - b$\Sic{3x884} durch $\pi$ teilbar wird}.

Denn die Funktion $\omega$ genügt nach \Go{\Here-s-3-175}{\S\,175} einer Gleichung:
\[\omega^n + a_1 \omega^{n-1} + \cdots + a_{n-1}\omega + a_n = 0,\]
worin die $a_1, \ldots, a_n$ ganze rationale Funktionen von $z$ sind. Sind $a_1^0, \ldots, a_n^0$ die Reste dieser Funktionen bei der Teilung durch $z - c$, also Konstanten, so folgt:
\[\omega^n + a_1^0 \omega^{n-1} + \cdots + a_{n-1}^0 \omega + a_n^0 \equiv 0 \pmod{\pi},\]
und wenn man die Funktion auf der linken Seite in Linearfaktoren zerlegt:
\Weq{}{1}{(\omega - b)(\omega - b')(\omega - b'') \cdots \equiv 0 \pmod{\pi}.}
Es muß also wenigstens einer dieser Linearfaktoren durch $\pi$ teilbar sein, was zu beweisen war.

Aus der nachgewiesenen einwertigen Zerlegbarkeit der Funktionale in Primfaktoren ergeben sich weitgehende Folgerungen, von denen die wichtigsten hier angeführt werden sollen.

Wenn in einem Funktional $\varphi$ des Körpers $\Omega$\Sic{3x885} eine gewisse Anzahl der Hilfsvariablen, $x, y, \ldots$, nur im Zähler vorkommen, so möge
\[\varphi = \varphi(x, y, \ldots)\]
eine \emph{holomorphe Funktion} von $x, y, \ldots$ heißen. Von denen gilt der Satz:

7. \emph{Eine holomorphe Funktion ist nur dann ein ganzes Funktional in $\overline{\Omega}$, wenn die Koeffizienten der geordneten Funktion $\varphi$ ganze Funktionale sind.}

Es genügt offenbar, den Satz für holomorphe Funktionen einer Variablen
\Weq{e-3-182-2}{2}{\varphi = x^m \varphi_0 + x^{m-1}\varphi_1 + \cdots + x \varphi_{m-1} + \varphi_m}
nachzuweisen, weil er daraus durch vollständige Induktion allgemein bewiesen werden kann.

Dieser Beweis ergibt sich aber aus dem Gaussschen Satz:

\NFolio{3}{649}Haben zwei holomorphe Funktionen
\[\begin{aligned}
\alpha &= \alpha_0 x^h + \alpha_1 x^{h-1} + \cdots + \alpha_h, \\
\beta &= \beta_0 x^k + \beta_1 x^{k-1} + \cdots + \beta_k
\end{aligned}\]
ein Produkt
\[\gamma = \gamma_0 x^{h+k} + \gamma_1 x^{h+k-1} + \cdots + \gamma_{h+k},\]
dessen Koeffizienten ganze Funktionale sind, so können die $\gamma_0$,
$\gamma_1, \ldots, \gamma_{h+k}$ nur dann alle durch ein Primfunktional $\pi$ teilbar
sein, wenn entweder alle $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$, oder alle $\beta_0, \beta_1, \ldots, \beta_k$
durch $\pi$ teilbar sind, was ganz so bewiesen wird, wie in Bd.~I, \Go{\Here-s-1-2}{\S\,2}.

Wenn nun \Go{\Here-e-3-182-2}{(2)} ein ganzes Funktional ist, ohne daß $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_m$
ganz sind, so kann man ein ganzes Funktional $\mu$ und darin einen
Primfaktor $\pi$ so bestimmen, daß
\Weq{}{3}{\chi = \mu\varphi = \alpha_0 x^m + \alpha_1 x^{m-1} + \cdots + \alpha_m,}
durch $\pi$ teilbar ist, $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_n$\Sic{3x886} aber nicht alle durch $\pi$ teilbar
sind.

Ist nun $\varphi$ ganz, so genügt es einer Gleichung:
\Weq{e-3-182-4}{4}{E\varphi^m = a_1 E_1 \varphi^{m-1} + a_2 E_2 \varphi^{m-2} + \cdots + a_m E_m}
und daraus durch Multiplikation mit $\mu^m$:
\Weq{e-3-182-5}{5}{E\chi^m = \mu(a_1 E_1 \chi^{m-1} + a_2 E_2 \mu \chi^{m-2} + a_m E_m),\Sic{3x887}}
worin die $a_1, a_2, \ldots$ ganze Funktionen in $Z$, die $E, E_1, \ldots, E_m$
Einheiten in $\bar{Z}$ sind. Die Einheiten $E, E_1, \ldots, E_m$ können zwar
$x$ noch enthalten, können aber holomorph angenommen werden.
Ordnen wir rechter Hand und linker Hand von \Go{\Here-e-3-182-5}{(5)} nach $x$, so
sind die Koeffizienten von $E$ nicht alle durch $\pi$ teilbar. Ebenso
sind nach dem erwähnten Satz die Koeffizienten von $\chi^m$ nicht
alle durch $\pi$ teilbar, während auf der rechten Seite alle Koeffizienten
den Faktor $\mu$, also auch den Faktor $\pi$ haben. Das ist
unmöglich und damit unser Satz bewiesen (Bd.~II, \Go{\Here-s-2-142}{\S\,159}).

8. \emph{Ein holomorphes ganzes Funktional $\varphi$ ist der
größte gemeinschaftliche Teiler aller seiner Koeffizienten.}

Sind $\alpha, \beta, \ldots$ die Koeffizienten von $\varphi$, so ist $\varphi$ jedenfalls
durch den größten gemeinschaftlichen Teiler von $\alpha, \beta, \ldots$ teilbar.
Zerlegen wir eine Linearfunktion $z - c$ in ihre funktionalen Primfaktoren,
so können wir in diesen Primfunktionalen $\pi$ die Variablen
beliebig bezeichnen, und da jedes Primfunktional in einem $z - c$
aufgehen muß, so können wir darin die Variablen von den Variablen
$x, y, \ldots$ in $\varphi$ verschieden annehmen. Demnach können
\NFolio{3}{650}wir ein von den $x, y, \ldots$ freies, mit $\varphi$ assoziiertes Funktional
$\psi = \varepsilon\varphi$ bestimmen. Da dann $\varphi/\psi$ ganz ist, so müssen nach 7.
die Koeffizienten von $\varphi$ alle durch $\psi$, und folglich auch alle
durch $\varphi$ teilbar sein. Was zu beweisen war.

Damit ist zugleich bewiesen:

9. \emph{Ein holomorphes ganzes Funktional geht in
ein assoziiertes über, wenn die Variablen anders
bezeichnet werden.}

10. \emph{Jedes Funktional $\bar\omega$ in $\bar\Omega$ geht durch Multiplikation
mit einer Einheit in $\bar Z$ in ein holomorphes
Funktional über.}

Denn man kann zunächst $\bar\omega$ als Quotienten zweier ganzer
holomorpher Funktionale
\[\omega = \frac{\psi}{\varphi}
\Sic{3x888}\]
darstellen. Setzt man $N(\varphi) = \varphi\varphi'$, so ist, wie die Formel \Go{\Here-e-3-182-4}{(4)}
zeigt, in der $a_m E_m = \pm N(\varphi)$ ist, $\varphi'$ mit einem holomorphen
Funktional assoziiert, und es folgt:
\Weq{}{6}{E_m \bar\omega = \frac{\psi \varphi'}{a_m}.}

11. \emph{Zu einem ganzen Funktional $\bar\omega$ kann man ein
zweites $\mu$ so wählen, daß $\mu$ durch beliebig gegebene
Primfunktionale $\pi_1, \pi_2, \ldots$ nicht teilbar wird, und daß}
\Weq{}{7}{\bar\omega \mu = \alpha}
\emph{eine Funktion in $\Omega$ wird.}

Man stelle $\bar\omega$ nach 10. durch ein holomorphes Funktional $\varphi$
dar. Dessen Koeffizienten sind nach 8. alle durch $\bar\omega$, aber nicht
alle durch $\bar\omega \pi_1$ teilbar. Es gibt also eine Funktion $\alpha_1$, die durch
$\bar\omega$, aber nicht durch $\bar\omega \pi_1$ teilbar ist.

Nun setze man:
\[\bar\omega_1 = \bar\omega \pi_2 \pi_3 \ldots, \quad \bar\omega_2 = \bar\omega \pi_1 \pi_3 \ldots, \quad \bar\omega_3 = \omega \pi_2 \pi_3 \ldots
\Sic{3x889}\]
und bestimme:
\[\begin{aligned}
&\alpha_1 \text{ teilbar durch } \bar\omega_1, \text{ nicht teilbar durch } \bar\omega_1 \pi_1, \\
&\alpha_2 \text{ \dito} \text{ \dito} \bar\omega_2, \text{ \dito} \text{ \dito} \text{ \dito} \bar\omega_2 \pi_2, \\
&\alpha_3 \text{ \dito} \text{ \dito} \bar\omega_3, \text{ \dito} \text{ \dito} \text{ \dito} \bar\omega_3 \pi_3.
\end{aligned}\]
\[\Tight \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\]

Dann genügt
\[\alpha = \alpha_1 + \alpha_2 + \alpha_3 + \cdots\]
den Forderungen des Satzes 11.

\NFolio{3}{651}12. \emph{Jedes ganze Funktional $\bar\omega$ ist der größte gemeinschaftliche
Teiler zweier Funktionen $\alpha, \beta$ in $\Omega$.}

Um dies zu beweisen, nehmen wir $\alpha = \bar\omega \mu$, teilbar durch $\bar\omega$,
dann $\beta$ teilbar durch $\bar\omega$ und $\beta : \bar\omega$ relativ prim zu $\mu$; dann ist
\[\bar\omega = \alpha x + \beta y\]
der größte gemeinschaftliche Teiler von $\alpha$ und $\beta$.

\WSec{3}{183}{Basen und Basisformen der Funktionale.}{Basen und Basisformen der Funktionale.}
Es sei jetzt
\Weq{}{1}{\omega_1, \omega_2, \ldots, \omega_n}
eine Minimalbasis des Körpers $\Omega$ (\Go{\Here-s-3-176}{\S\,176}) und
\Weq{}{2}{\alpha_1, \alpha_2, \ldots, \alpha_n}
eine andere Basis von $\Omega$. Die lineare Substitution, durch die
die $\alpha$ mit dem $\omega$\Sic{3x890} zusammenhängen, sei:
\Weq{e-3-183-3}{3}{\alpha_s = \sum\limits^{i} a_{s,i} \omega_i,}
worin die $a_{s,i}$ ganze Funktionen in $Z$ sind, deren Determinante
\Weq{e-3-183-4}{4}{A = \sum \pm a_{1,1} a_{2,2} \ldots a_{n,n}}
nicht identisch verschwindet. Sind $t_1, t_2, \ldots, t_n$ Variable, so ist
\Weq{e-3-183-5}{5}{\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n}
der größte gemeinschaftliche Teiler von $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$.

Setzt man für $t_1, t_2, \ldots, t_n$ ganze Funktionen in $Z$, so entstehen
aus $\lambda$ ganze Funktionen in $\Omega$, die alle durch $\lambda$ teilbar sind.

1. \emph{Man nennt $\lambda$ eine Basisform und $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$
eine Basis des Funktionals $\lambda$, wenn man alle durch
$\lambda$ teilbaren Zahlen in $\Omega$\Sic{3x891} dadurch erhält, daß man
für $t_i$ ganze Funktionen in $Z$ setzt.}

Bilden die $\alpha_i$ eine solche Basis, so kann man ganze Funktionen,
$g_{r,s}^{(i)}$ in $Z$, so bestimmen, daß
\Weq{}{6}{\alpha_r \omega_s = \sum\limits^{i} g_{r,s}^{(i)} \alpha_i}
wird.

Daraus folgt:
\Weq{e-3-183-7}{7}{\lambda \omega_s = \sum\limits^{i} \alpha_i t_{i,s},}
wenn
\Weq{}{8}{t_{i,s} = \sum\limits^{r} g_{r,s}^{(i)} t_r}
\NFolio{3}{652}gesetzt ist, und indem man für $\alpha_i$ in \Go{\Here-e-3-183-7}{(7)} die Ausdrücke \Go{\Here-e-3-183-3}{(3)} substituiert:
\Weq{}{9}{\lambda \omega_r = \sum\limits^{i} \omega_i \sum\limits^{s} a_{s,i} t_{s,r}.}

Nach der Definition der Norm (\Go{\Here-s-3-172}{\S\,172}) ist also $N(\lambda)$ die
Determinante aus den Koeffizienten
\[\sum\limits^{s} a_{s,i} t_{s,r},\]
und diese kann man nach dem Multiplikationssatz der Determinante
in
\Weq{e-3-183-10}{10}{N(\lambda) = A T}
zerlegen, worin $A$ die Bedeutung \Go{\Here-e-3-183-4}{(4)} hat, und $T$ die Determinante ist:
\Weq{}{11}{T = \sum \pm t_{1,1} t_{2,2} \ldots t_{n,n}.}

Hierin ist $T$ eine homogene Funktion $n$ten Grades der $t_i$,
deren Koeffizienten ganze Funktionen in $Z$ sind. $A$ ist selbst
eine ganze Funktion in $z$. Man beweist nun wie in Bd.~II, \Go{\Here-s-2-147}{\S\,164},
daß $T$ eine Einheit ist. Wäre das nämlich nicht der Fall, so
hätte $T$ irgend einen Linearfaktor $z - c$, und man könnte
nach einem elementaren Determinantensatz holomorphe ganze
Funktionale $y_i$ in $z$, die nicht alle durch $z - c$ teilbar sind, so
bestimmen, daß
\[u_s = y_1 t_{s1} + \cdots + y_n t_{sn}\]
durch $z - c$ teilbar wird (man kann den $y_i$ sogar konstanten
Koeffizienten\Sic{3x892} geben, da man sie auf ihre Reste nach $z - c$ reduzieren
kann).

Setzt man nun
\[\omega = \omega_1 y_1 + \omega_2 y_2 + \cdots + \omega_n y_n,\]
so folgt aus \Go{\Here-e-3-183-7}{(7)}
\[\lambda \omega = \alpha_1 u_1 + \alpha_2 u_2 + \cdots + \alpha_n u_n,\]
und daraus folgt, weil die $\alpha_i$ durch $\lambda$, die $u_i$ durch $z - c$ teilbar
sind, daß $\omega$ durch $z - c$ teilbar ist, was der Definition der
Minimalbasis widerspricht. Demnach ergibt sich aus \Go{\Here-e-3-183-10}{(10)}, daß $A$
die absolute Norm des Funktionals $\lambda$ ist:
\Weq{}{12}{N_a(\lambda) = \sum \pm a_{11} a_{22} \ldots a_{nn}.}

Für ein Primfunktional $\pi$ können wir leicht eine Basis finden.
Es können nicht alle Elemente $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ einer Minimalbasis
durch $\pi$ teilbar sein, weil ja durch die Linearform
\Weq{e-3-183-13}{13}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\NFolio{3}{653}auch die Funktion „1“ darstellbar sein muß. Nehmen wir an,
$\omega_1$ sei nicht durch $\pi$ teilbar. Nach \Go{\Here-s-3-182}{\S\,182}, 6. gibt es Konstanten
$c_1, c_2, \ldots, c_n$, deren erste unbeschadet der Allgemeinheit $= 1$
angenommen werden kann, die den Bedingungen:
\[\omega_1 \equiv 1, \ \omega_2 \equiv c_2, \ \ldots, \ \omega_n = c_n \pmod{\pi}
\Sic{3x893}\]
genügen. Wir setzen:
\Weq{e-3-183-14}{14}{\begin{aligned}
\alpha_1 &= (z - c)\,\omega_1,\\
\alpha_2 &= \omega_2 - c_2\,\omega_1,\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\alpha_n &= \omega_n - c_n\,\omega_1.
\end{aligned}}

Daß dies eine Basis von $\pi$ ist, ersieht man sofort, wenn man
die Funktion \Go{\Here-e-3-183-13}{(13)} so darstellt:
\Weq{}{15}{\omega = x_2\alpha_2 + \cdots + x_n\alpha_n + (x_1 + c_2x_2 + \cdots + c_nx_n)\,\omega_1\,;}
da $\alpha_2, \ldots, \alpha_n$ durch $\pi$ teilbar sind, so kann $\omega$ nur dann durch
$\pi$ teilbar sein, wenn die ganze Funktion in $Z$:
\[x_1 + c_2x_2 + \cdots + c_nx_n\]
durch $(z - c)$ teilbar und folglich $\omega$ durch die Formel \Go{\Here-e-3-183-5}{(5)} darstellbar
ist. Hiernach ergeben die Formeln \Go{\Here-e-3-183-10}{(10)} und \Go{\Here-e-3-183-14}{(14)}:
\Weq{}{16}{N_a(\pi) = z - c\,,}
also den Satz:

2. \emph{Die absolute Norm eines Primfunktionals ist eine lineare Funktion von $z$.}

Dieser Satz bedeutet einen wesentlichen Unterschied zwischen
den Theorien der Zahlen und der Funktionen. In der Zahlentheorie
gibt es Primideale verschiedener Grade, deren Norm eine
Potenz einer Primzahl ist. In der Theorie der Funktionen haben
wir nur Primfunktionale ersten Grades. Dies rührt daher, daß
wir vermöge des Fundamentalsatzes der Algebra jede ganze
Funktion einer Variablen nach dem Modul $\pi$ in lineare Faktoren
zerlegen können.

Die Zahl der Primfaktoren, in die $(z - c)$ zerfällt, ist hiernach
$n$, da $N(z-c) = (z-c)^n$ ist.

Fassen wir die untereinander gleichen Primfaktoren in
Potenzen zusammen, so ist
\Weq{e-3-183-17}{17}{z - c = \varepsilon\,\pi_1^{e_1}\pi_2^{e_2}\pi_3^{e_3}\ldots\,,}
worin
\Weq{}{18}{n = e_1 + e_2 + e_3 + \cdots\,,}
wo $\varepsilon$ eine Einheit ist.

\NextFolio{3}{654}\WSec{3}{184}{Basisform und Verzweigungsfunktional.}{Basisform und Verzweigungsfunktional.}
Unter der Basisform des Körpers $\Omega$ wollen wir die Linearform
verstehen:
\Weq{}{1}{\tau = \omega_1t_1 + \omega_2t_2 + \cdots + \omega_nt_n\,,}
in der $t_1, t_2, \ldots, t_n$ die Funktionalvariablen sind, und deren Koeffizienten
$\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ eine Minimalbasis von $\Omega$ bilden. Diese
Form ist der größte gemeinschaftliche Teiler von $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$
und folglich eine \emph{Einheit.} Aus $\tau$ kann man alle ganzen
Funktionen in $\Omega$ ableiten, indem man für die Variablen $t_1,
t_2, \ldots, t_n$ ganze Funktionen in $Z$ setzt.

Setzen wir
\Weq{}{2}{F(t) = N(t - \tau) = t^n + A_1t^{n-1} + \cdots + A_{n-1}t + A_n\,,}
so sind die $A_1, A_2, \ldots, A_n$ holomorphe ganze Funktionale in
$\overline{Z}$, und $\tau$ genügt der Gleichung $n$ten Grades:
\Weq{}{3}{F(\tau) = 0.}

Ist $\pi$ ein Primfunktional und
\[N_a(\pi) = z - c\,,\]
so kann man nach \Go{\Here-s-3-182}{\S\,182}, 6. die \emph{Konstanten} $c_1, c_2, \ldots, c_n$ aus
den Kongruenzen
\Weq{}{4}{\omega_1 \equiv c_1, \ \omega_2 \equiv c_2, \ \ldots, \ \omega_n \equiv c_n \pmod{\pi}}
bestimmen, und wenn man
\Weq{}{5}{\tau_0 = c_1t_1 + c_2t_2 + \cdots + c_nt_n}
setzt, so ist $\tau_0$ ein \emph{konstantes Funktional}, und $\tau - \tau_0$ ist
durch $\pi$ teilbar. Es ist nun zu beweisen:

3. \emph{Das Primfunktional $\pi$ ist der größte gemeinschaftliche
Teiler von $\tau - \tau_0$ und $z - c$:}
\Weq{}{6}{\pi = u(\tau - \tau_0) + v(z - c)\,,}
\emph{und wenn daher $(z - c)$ durch eine höhere als die
erste Potenz von $\pi$ teilbar ist, so ist $\tau - \tau_0$ nur durch
die erste Potenz von $\pi$ teilbar.}

Zunächst ergibt sich aus der Definition \Go{\Here-s-3-181}{\S\,181}, daß
\Weq{}{7}{\tau - \tau_0 = t_1(\omega_1 - c_1) + t_2(\omega_2 - c_2) + \cdots + t_n(\omega_n - c_n)}
der größte gemeinschaftliche Teiler von $(\omega_1 - c_1),\Br  (\omega_2 - c_2),\Br  \ldots,\Br 
(\omega_n - c_n)$ ist. Ist nun
\Weq{e-3-184-8}{8}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots x_n\omega_n \equiv 0 \pmod{\pi}\,,
\Sic{3x894}}
\NFolio{3}{655}so ist $x_1c_1 + x_2c_2 + \cdots + x_nc_n$ durch $\pi$, und weil es eine
Funktion in $Z$ ist, durch $(z - c)$ teilbar. Wir setzen:
\[x_1c_1 + x_2c_2 + \cdots + x_nc_n = (z - c)y\]
und erhalten aus \Go{\Here-e-3-184-8}{(8)}
\Weq{e-3-184-9}{9}{\begin{aligned}
\omega &= x_1(\omega_1 - c_1) + x_2(\omega_2 - c_2) + \cdots + x_n(\omega_n - c_n) + (z - c)y\\
&= (\tau - \tau_0) + (z - c)y.
\end{aligned}}

Hätte nun $(\tau - \tau_0)$ und $(z - c)$ den gemeinschaftlichen Teiler
$\pi\delta$, so könnte man nach \Go{\Here-s-3-182}{\S\,182}, 11. eine durch $\pi$ teilbare, zu $\delta$
teilerfremde Funktion $\omega$ in $\Omega$ finden. Dem widerspricht aber die
Gleichung \Go{\Here-e-3-184-9}{(9)}, und damit ist unser Satz bewiesen.

Es sei
\Weq{}{10}{\Phi(t) = B_0t^m + B_1t^{m-1} + \cdots + B_{m-1}t + B_m}
eine Funktion $m$ten Grades von $t$, und $B_0, B_1, \ldots, B_m$ seien ganze
holomorphe Funktionale in $\overline{Z}$ mit den Funktionalvariablen $t_1,
t_2, \ldots, t_n$, die der Kongruenzbedingung
\Weq{e-3-184-11}{11}{\Phi(\tau) \equiv 0 \pmod{z - c}}
genügt [wie z.\,B. die Funktion $F(t) = N(t - \tau)$]. Dann ist
\[\Phi(\tau_0) \equiv 0 \pmod{\pi}\,,\]
und wenn wir $\Phi(t)$ durch $\tau - \tau_0$ dividieren\Sic{3x895}, so ergibt sich
\Weq{e-3-184-12}{12}{\Phi(t) \equiv (t - \tau_0)\Phi_1(t) \pmod{\pi}\,,}
worin $\Phi_1(t)$ ein holomorphes ganzes Funktional in $\overline{Z}$ ist (weil
$\tau_0$ als \emph{konstantes} Funktional in $\overline{Z}$ enthalten ist). Da nun in \Go{\Here-e-3-184-12}{(12)}
außer den Funktionalvariablen nur rationale Funktionen von $z$
vorkommen, so muß diese Kongruenz auch für den Modul $z - c$
gültig sein:
\Weq{}{13}{\Phi(t) \equiv (t - \tau_0)\Phi_1(t) \pmod{z - c}.}

Ist $\pi'$ ein zweites Primfunktional, das auch mit $\pi$ identisch
sein kann, und $z - c$ durch $\pi\pi'$ teilbar, und $\tau \equiv \tau_0' \pmod{\pi'}$,
so ist $(\tau - \tau_0)\!: \pi$ relativ prim zu $\pi'$ (nach 3.) und wegen \Go{\Here-e-3-184-11}{(11)}
ist $\Phi_1(\tau_0') \equiv 0 \pmod{\pi'}$. Daraus schließt man
\[\Phi_1(t) \equiv (t - \tau_0')\Phi_2(t)\]
zunächst für den Modul $\pi'$, dann aber auch, da die Funktionale
in $\overline{Z}$ liegen, auch für den Modul $(z - c)$. Wir haben also:
\Weq{}{14}{\Phi(t) \equiv (t - \tau_0)(t - \tau_0')\Phi_2(t) \pmod{z - c}.}

Daraus schließen wir auf folgenden wichtigen Satz:

4. \emph{Es sei nach \Go{\Here-e-3-183-17}{\S\,183, (17)}}
\Weq{}{15}{z - c = \pi_1\pi_2\ldots\pi_n}

\NFolio{3}{656}\emph{in $n$ (gleiche oder verschiedene) Primfaktoren zerlegt, und}
\Weq{}{16}{\tau_1, \tau_2, \ldots, \tau_n}
\emph{seien die konstanten Funktionale, denen $\tau$ nach den
Modulen}
\Weq{}{17}{\pi_1, \pi_2, \ldots, \pi_n}
\emph{kongruent wird}.

\emph{Es sei $\Phi(t)$ ein ganzes holomorphes Funktional in $z$
vom Grade $m$ in bezug auf $t$, das der Bedingung}
\Weq{e-3-184-18}{18}{\Phi(\tau) \equiv 0 \pmod{z - c}}
\emph{genügt. Dann ist:}
\Weq{}{19}{\Phi(t) \equiv (t - \tau_1)(t - \tau_2)\ldots(t - \tau_n)\,\Psi(t) \pmod{z - c}\,,}
\emph{worin $\Psi$ ein ebensolches Funktional vom Grade $m - n$ ist.}

Es folgt daraus:

5. \emph{Ein Funktional $\Phi$, das der Bedingung \Go{\Here-e-3-184-18}{(18)} genügt, kann nicht von niedrigerem als $n$tem Grade
sein.}

Und auf die Funktion $F(t)$ angewandt, folgt die Formel:
\Weq{e-3-184-20}{20}{F(t) = N(t - \tau) \equiv (t - \tau_1)(t - \tau_2)\ldots(t - \tau_n) \pmod{z - c}.}

Die Kongruenz \Go{\Here-e-3-184-20}{(20)} können wir in folgender Weise durch
eine Gleichung ersetzen:

Wir fassen, wie in \Go{\Here-e-3-183-17}{(17) des vorigen Paragraphen}, in der
Zerlegung von $z - c$ in Primfaktoren die gleichen Faktoren zusammen
und setzen:
\Weq{}{21}{\begin{aligned}
z - c &= \pi_1^{e_1}\pi_2^{e_2}\ldots\pi_m^{e_m}\\
e_1 + e_2 + \cdots + e_m &= n\,,
\end{aligned}}
dann ist nach \Go{\Here-e-3-184-20}{(20)}:
\Weq{e-3-184-22}{22}{F(t) = (t - \tau_1)^{e_1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m} + (z - c)R(t)\,,}
worin $R(t)$ ein ganzes Funktional zunächst in $\Omega$ ist. Die
Formel \Go{\Here-e-3-184-22}{(22)} selbst sagt aber, daß $R(t)$ in $\overline{Z}$ enthalten ist, und
daß es eine ganze Funktion der Funktionalvariablen $t, t_1, t_2,
\ldots, t_n$ ist.

Wir können also auch die Ableitung der Gleichung \Go{\Here-e-3-184-12}{(12)}\Sic{3x896} in
bezug auf $t$ bilden und erhalten:
\Weq{}{23}{\begin{aligned}
F'(t) = {}& e_1(t - \tau_1)^{e_1-1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m}\\
+ {}& e_2(t - \tau_1)^{e_1}(t - \tau_2)^{e_2-1}\ldots(t - \tau_m)^{e_m}\\
& \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
+ {}& e_m(t - \tau_2)^{e_1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m-1} + (z - c)R'(t)
\end{aligned}
\Sic{3x897}}
\NFolio{3}{657}und hierin liegt der Beweis des folgenden Hauptsatzes, den man
erhält, wenn man $t = \tau_1$ setzt.

6. \emph{Wenn $e_1 = 1$ ist, so ist $F'(\tau)$ nicht durch $\pi_1$
teilbar. Sonst ist $F'(\tau)$ durch $\pi_1^{e_1-1}$, aber nicht durch
$\pi_1^{e_1}$ teilbar. Das Gleiche gilt von den übrigen Primfaktoren
von $(z-c)$ und folglich ist $F'(\tau)$ teilerfremd zu allen
Primfaktoren $z-c$ in $Z$, die nicht durch das Quadrat eines
Primfaktors in $\Omega$ teilbar sind.}

Es gibt also nur eine endliche Anzahl von Primfaktoren $(z-c)$, die
durch eine höhere als die erste Potenz eines Primfaktors in $\Omega$
teilbar sind, und $F'(\tau)$ ist, in Primfaktoren zerlegt, das
Produkt aller Faktoren $\pi^{e-1}$, wenn $\pi^e$ die höchste in
$N(\pi) = z - c$ aufgehende Potenz von $\pi$ ist.

Das Funktional $F'(\tau)$ wird das \emph{Verzweigungsfunktional} des
Körpers $\Omega$ genannt.

Für die absolute Norm des Verzweigungsfunktionals erhalten wir:
\Weq{e-3-184-24}{24}{N_a F'(\tau) = \prod (z-c)^{e_1-1+e_2-1+\cdots},}
worin sich das Produkt $\prod$ auf alle Linearfaktoren $(z-c)$
erstreckt, die durch eine höhere als die erste Potenz eines
Primfaktors teilbar sind.

Wir können noch zeigen, daß diese absolute Norm nichts anderes ist,
als die \emph{Körperdiskriminante} $D$.

Um dies zu beweisen, setzen wir:
\Weq{}{25}{\tau^k = u_{k,1}\omega_1 + u_{k,2}\omega_2 + \cdots + u_{k,n}\omega_n,\Sic{3x898}}
worin die $u_{k,1}, u_{k,2}, \ldots, u_{k,n}$ homogene Funktionen
$k$ten Grades von $t_1, t_2, \ldots, t_n$ sind, und die Determinante
\Weq{}{26}{U =
\begin{vmatrix}
u_{1,0}, & u_{2,0}, & \ldots, & u_{n,0} \\
u_{1,1}, & u_{2,1}, & \ldots, & u_{n,1} \\
\cdot & \cdot & \cdot & \cdot \\
u_{1,n-1}, & u_{2,n-1}, & \ldots, & u_{n,n-1}
\end{vmatrix}}
ist eine Einheit.

Denn wäre $U$ keine Einheit, so hätte sie wenigstens einen
Linearfaktor $z-c$, und man könnte die ganzen rationalen holomorphen
Funktionale $y_0, y_1, \ldots, y_{n-1}$ so bestimmen, daß
\[u_{r,0}y_0 + u_{r,1}y_1 + \cdots + u_{r,n-1}y_{n-1} \equiv 0 \pmod{z-c}\]
wäre, ohne daß alle $y_s$ durch $z-c$ teilbar sind.

\NFolio{3}{658}Dann würde sich aus \Go{\Here-e-3-184-20}{(20)} eine Kongruenz\Sic{3x900} ergeben:
\[y_0 + y_1\tau + y_2\tau^2 + \cdots + y_{n-1}\tau^{n-1} \equiv 0 \pmod{z-c},\]
was nach dem Satz 5. nicht möglich ist.

Nach \Go{\Here-e-3-174-17}{\S\,174, (17)} und \Go{\Here-e-3-176-9}{\S\,176, (9)} ist
\Weq{}{27}{\begin{aligned}
N F'(\tau) &= \pm \Delta(1, \tau, \tau^2, \ldots, \tau^{n-1}) \\
&= \pm U^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n) \\
&= \pm U^2 \Delta;
\end{aligned}}
also ist
\Weq{e-3-184-28}{28}{N_a F'(\tau) = \Delta}
\emph{die Körperdiskriminante, die hiernach durch \Go{\Here-e-3-184-24}{(24)} in lineare Faktoren
zerlegt ist.}

Die gewonnenen Resultate benutzen wir noch zum Beweis des folgenden
Satzes:

7. \emph{Ist eine ganze Funktion in $\Omega$}
\Weq{}{29}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n}
\emph{durch jedes in $z-c$ aufgehende Primfunktional teilbar, so
ist $S(\omega)$ durch $z-c$ teilbar.}

Die $x_1, x_2, \ldots, x_n$ sind hier ganze Funktionen in $Z$. Die
Funktion $\omega$ geht aus $\tau$ hervor durch die Substitution
\Weq{e-3-184-30}{30}{t_1 = x_1,\ t_2 = x_2,\ \ldots,\ t_n = x_n.}
Ist also $\omega$ durch $\pi$ teilbar, und $\omega_1 \equiv c_1,\Br 
\ldots,\Br  \omega_n \equiv c_n \pmod{\pi}$, so ist
\[x_1c_1 + x_2c_2 + \cdots + x_nc_n \equiv 0 \pmod{\pi}\]
und folglich auch, als Funktion in $Z$, durch $z-c$ teilbar. Sind
also $\tau_1, \tau_2, \ldots, \tau_m$ die konstanten Funktionale,
denen $\tau$ nach den Primfaktoren $\pi_1, \pi_2, \ldots, \pi_m$ von
$(z-c)$ kongruent ist, und gehen diese durch die Substitution \Go{\Here-e-3-184-30}{(30)} in
$\tau_1^0,\Br  \tau_2^0,\Br  \ldots,\Br  \tau_m^0$ über, so sind alle diese
Funktionen durch $(z-c)$ teilbar [weil sie n. V. durch einen
Primteiler von $(z-c)$ teilbar sind]. Nun ist nach \Go{\Here-e-3-184-22}{(22)}
\Weq{}{31}{-S(\tau) \equiv e_1\tau_1 + e_2\tau_2 + \cdots + e_m\tau_m,\Sic{3x899}}
und mithin
\[-S(\omega) \equiv e_1\tau_1^0 + e_2\tau_2^0 + \cdots + e_m\tau_m^0 \equiv 0 \pmod{z-c},\]
wie zu beweisen war.

\WSec{3}{185}{Die gebrochenen Funktionen in $\Omega$ und die Taylorsche Entwickelung.}{Die gebrochenen Funktionen in Ω und die Taylorsche Entwickelung.}
Eine gebrochene Funktion $\eta$ im Körper $\Omega$ kann auf
unendlich viele Arten durch Multiplikation mit einer ganzen Funktion
$\nu$ in eine ganze Funktion $\mu$ verwandelt werden. Es ist dann
\Weq{}{1}{\Folio{3}{659}\eta = \frac{\mu}{\nu},}
und $\mu$ heißt der Zähler, $\nu$ der Nenner von $\eta$. Diese beiden
Funktionen sind durch $\eta$ nicht vollständig bestimmt, wohl aber
sind die Funktionale bestimmt, die übrig bleiben, wenn alle
gemeinschaftlichen Funktionalfaktoren im Zähler und Nenner
herausgehoben werden. Denn ist
\Weq{e-3-185-2}{2}{\frac{\mu}{\nu} = \frac{\mu'}{\nu'}; \quad \mu\nu' = \nu\mu',}
so muß jedes Primfunktional, das in $\nu$, aber nicht in $\mu$
aufgeht, in $\nu'$ aufgehen. Die so aus $\eta$ bestimmten Funktionale
$\bar\alpha$ und $\bar\beta$ nennen wir Zählerfunktional und
Nennerfunktional von $\eta$. Um $\eta$ durch Funktionen darzustellen,
nehme man zunächst eine Funktion $\nu$, teilbar durch $\bar\beta$,
aber sonst beliebig und setze $\nu = \bar\beta\bar\gamma$; darin kann
$\bar\gamma$ relativ prim zu einem beliebigen Funktional angenommen
werden. Dann ist $\eta\nu$ eine durch $\bar\gamma$ teilbare ganze
Funktion, und man setze
\[\eta\nu = \mu = \bar\alpha\bar\gamma.\]
Das Funktional $\bar\alpha$ kann aber, wie wir später noch
nachweisen werden, bei gegebenem $\bar\beta$ nicht mehr beliebig
sein.

Die Funktionale $\bar\alpha, \bar\beta$ werden wir auch kurz \emph{den
Zähler und den Nenner} von $\eta$ nennen.

Ist $\pi$ ein Primfunktional, so gibt es \emph{Zahlen} (Konstanten) $a, b,
a', b'$, die den Kongruenzen
\[\mu \equiv a,\ \ \nu \equiv b,\ \ \mu' \equiv a',\ \ \nu' \equiv b' \pmod{\pi}\]
genügen, und aus \Go{\Here-e-3-185-2}{(2)} folgt
\[ab' = ba', \quad \frac{a}{b} = \frac{a'}{b'} = c,\]
vorausgesetzt, daß $\nu$ und $\nu'$ nicht durch $\pi$ teilbar sind.
Es ist dann $\eta - c$ eine Funktion in $\Omega$, in der der Zähler,
aber nicht der Nenner durch $\pi$ teilbar ist. Ist $\varrho$ eine
ganze oder gebrochene Funktion, in der der Zähler durch $\pi$, aber
nicht durch $\pi^2$, der Nenner auch nicht durch $\pi$ teilbar ist,
so ist $(\eta - c) : \varrho$ eine Funktion, deren Nenner nicht durch
$\pi$ teilbar ist und deren Zähler den Faktor $\pi$ einmal weniger
enthält als $(\eta - c)$. Wir setzen:
\[\eta - c = \varrho\eta_1.\]

Dieselbe Betrachtung wenden wir auf $\eta_1$ an und bekommen so eine
beliebig fortzusetzende Reihe von Gleichungen:
\Weq{}{3}{\Folio{3}{660}\begin{aligned}
\eta &= c + \varrho\eta_1, \\
\eta_1 &= c_1 + \varrho\eta_2, \\
&\;\cdots \\
\eta_{r-1} &= c_{r-1} + \varrho\eta_r,
\end{aligned}}
woraus sich ergibt:
\Weq{e-3-185-4}{4}{\eta = c + c_1\varrho + c_2\varrho^2 + \cdots + c_{r-1}\varrho^{r-1} + \eta_r\varrho^r.}

Die Reihe der Konstanten $c, c_1, c_2, \ldots, c_{r-1}$ ist durch
$\eta$ vollständig bestimmt und $\eta_1, \eta_2, \ldots, \eta_r$ ist
eine Reihe von Funktionen in $\Omega$, deren Nenner nicht durch $\pi$
teilbar ist.

Man könnte diesen Ausdruck die \emph{Taylorsche Entwickelung} der Funktion
$\eta$ nach Potenzen von $\varrho$ nennen. Eine ähnliche Entwickelung
läßt sich auch für eine Funktion $\eta$ geben, deren Nenner durch
$\pi$ teilbar ist, nur daß dabei auch negative Potenzen auftreten:
Man kann nämlich eine Potenz $\varrho^s$ so bestimmen, daß der Nenner
von $\varrho^s\eta$ nicht mehr durch $\pi$ teilbar ist, und wenn man
auf dieses Produkt die Entwickelung \Go{\Here-e-3-185-4}{(4)} anwendet, so folgt:
\Weq{e-3-185-5}{5}{\eta = c\varrho^{-s} + c_1\varrho^{-s+1} + \cdots + c_{r-1}\varrho^{r-s-1} + \eta_r\varrho^{r-s}.}

\WSec{3}{186}{Birationale Transformation.}{Birationale Transformation.}
Wir kommen jetzt zu einem Gegenstand, der das Gebiet der
algebraischen Funktionen vorzugsweise von dem der algebraischen
Zahlen unterscheidet, und der Grund dafür ist, daß die Theorie der
ganzen Funktionen und Funktionale für die Funktionen bei weitem
nicht den Charakter der Invarianz hat, wie bei den Zahlen; das ist
die birationale Transformation.

Ist $z_1$ irgend eine nicht konstante Funktion des Körpers $\Omega$
und $N(t - z_1)$ die $f$te Potenz einer irreduziblen Funktion $e$ten
Grades (\Go{\Here-s-3-172}{\S\,172}, 6.), so besteht zwischen $z$ und $z_1$ eine Gleichung,
die in bezug auf $z_1$ vom $e$ten Grade ist, deren Grad in bezug auf
$z$, wenn Nenner und überflüssige Faktoren weggeschafft sind, mit
$e_1$ bezeichnet werde. Diese Gleichung sei
\Weq{e-3-186-1}{1}{G\bigl(\overset{e}{z_1},\, \overset{e_1}{z}\bigr) = 0.}

Unter den verschiedenen Gleichungen dieser Form gibt es nur eine
irreduzible und diese ist sowohl in bezug auf $z$ als in bezug auf
$z_1$ von möglichst niedrigem Grade (Bd.~I, \Go{\Here-s-1-51}{\S\,20}).

Ist $\theta$ eine primitive Funktion des Körpers $\Omega$, so ist
nach \Go{\Here-e-3-172-12}{\S\,172, (12)}
\Weq{}{2}{z_1^h\theta^k \qquad
\begin{aligned}
h &= 0, 1, \ldots, e-1 \\
k &= 0, 1, \ldots, f-1
\end{aligned}}
\NFolio{3}{661}eine Basis des Körpers $\Omega$, und folglich kann jede Funktion $\omega$
in $\Omega$ in der Form dargestellt werden:
\Weq{}{3}{\omega = \xi_0 + \xi_1\theta + \cdots + \xi_{f-1}\theta^{f-1},}
worin die $\xi_0, \xi_1, \ldots, \xi_{f-1}$ rationale Funktionen von $z$ und
$z_1$ sind, also Zahlen des durch \Go{\Here-e-3-186-1}{(1)} bestimmten Körpers\Sic{3x902}. Setzen wir
\Weq{}{4}{n = ef, \quad n_1 = e_1 f,}
so lassen sich die Funktionen $\xi_i$ in jeder der beiden Formen
darstellen:
\Weq{}{5}{\begin{aligned}
\xi &= x_0 + x_1 z_1 + x_2 z^2 + \cdots + x_{e-1} z_1^{e-1}, \\
&= y_0 + y_1 z + y_2 z^2 + \cdots + y_{e_1-1} z^{e_1-1},
\end{aligned}\Sic{3x901}}
worin die $x$ rationale Funktionen von $z$, die $y$ rationale Funktionen
von $z_1$ sind.

1. \emph{Demnach läßt sich jede Funktion $\omega$ linear mit
rationalen Koeffizienten in $z_1$ darstellen durch die $n_1$-Funktionen:}
\Weq{}{6}{z^r\theta^s \quad \begin{aligned} r &= 0, 1, \ldots, e_1-1 \\ s &= 0, 1, \ldots, f-1 \end{aligned},}
\emph{die wir in irgend einer Reihenfolge mit}
\Weq{}{7}{\eta_1, \eta_2, \ldots, \eta_{n_1}}
\emph{bezeichnen, und diese Funktionen sind linear unabhängig, d.\,h. es
besteht zwischen ihnen keine lineare Relation mit rationalen
Koeffizienten in $z_1$:}
\[x_1\eta_1 + x_2\eta_2 + \cdots + x_{n_1}\eta_{n_1} = 0,\]
\emph{außer wenn die $x_1, x_2, \ldots, x_{n_1}$ alle verschwinden.}

Denn $f$ ist der niedrigste Grad einer Gleichung für $\theta$ mit
rationalen Koeffizienten in $z$ und $z_1$ (\Go{\Here-s-3-172}{\S\,172}).

Betrachten wir nun das Funktional
\Weq{}{8}{\tau_1 = t_1\eta_1 + t_2\eta_2 + \cdots + t_{n_1}\eta_{n_1}}
mit den Funktionalvariablen $t_1, t_2, \ldots, t_{n_1}$, so ergibt sich
ein System von Gleichungen:
\Weq{e-3-186-9}{9}{\tau_1^r = x_{1,r}\eta_1 + x_{2,r}\eta_2 + \cdots + x_{n_1,r}\eta_{n_1},}
worin $r$ jede natürliche Zahl, auch 0, sein kann, und die $x_{i,r}$
rationale holomorphe Funktionale in $z_1$ sind. Es ergibt sich daraus
durch Elimination der $\eta$ eine Gleichung
\Weq{e-3-186-10}{10}{\Phi(\tau_1) = \tau_1^m + A_1\tau_1^{m-1} + \cdots + A_{m-1}\tau_1 + A_m = 0}
höchstens vom Grade $n_1$ mit rationalen Funktionalen in $z_1$ als
Koeffizienten.

\NFolio{3}{662}Es ist zu beweisen, daß dieser Grad \emph{nicht kleiner als} $n_1$ sein
kann, oder was damit gleichbedeutend ist, daß die $\eta_1, \eta_2,
\ldots, \eta_{n_1}$ rational durch $\tau_1$ darstellbar sind. Dies
ergibt sich, wenn man \Go{\Here-e-3-186-10}{(10)} nach einem der $t_\nu$ partiell
differentiiert:
\[\Phi'(r_1)\,\eta_\nu + \frac{\partial A_1}{\partial t_\nu}\tau_1^{m-1}
+ \cdots + \frac{\partial A_{m-1}}{\partial t_\nu}\tau_1
+ \frac{\partial A_m}{\partial t_\nu} = 0.
\Sic{3x903}\]

Da nun $\Phi'(\tau_1)$ nicht verschwindet, wenn $m$ der möglichst
niedrige Grad der Gleichung \Go{\Here-e-3-186-10}{(10)} ist, so erhält man daraus
unmittelbar die gesuchte Darstellung von $\eta_\nu$. Also muß\ $m =
n_1$ sein. Damit ist bewiesen:

2. \emph{Das Funktional $\tau_1$ genügt einer irreduziblen
Gleichung $n_1$ten Grades in $z_1$.}

Setzen wir also in \Go{\Here-e-3-186-9}{(9)} $r = 0, 1, 2, \ldots, n_1-1$, so ergibt sich ein
System linearer Gleichungen für $\eta_1, \eta_2, \ldots, \eta_{n_1}$,
deren Determinante ein nicht verschwindendes Funktional in $z_1$ ist,
und man kann also für die Variable $t_i$ solche konstante Werte
setzen, daß die Determinante auch dann nicht verschwindet. Geht
$\tau_1$ durch diese Substitution in $\theta_1$ über, so kann man aus
dem System \Go{\Here-e-3-186-9}{(9)} die $\eta_1, \eta_2, \ldots, \eta_{n_1}$ rational durch
$z_1$ und $\theta_1$ ausdrücken.

Damit ist aber bewiesen:

3. \emph{Ist $z_1$ eine beliebige, nicht konstante Funktion in
$\Omega$, und $\theta_1$ eine zweite Funktion desselben Körpers, die
keiner Gleichung von niedrigerem als $n_1$ten Grade in $z_1$ genügt,
so sind alle Funktionen des Körpers $\Omega$, also auch $z$ und
$\theta$, rational durch $z_1$ und $\theta_1$ ausdrückbar.}

Zwischen irgend zwei Funktionen $\alpha, \beta$ des Körpers $\Omega$
besteht immer eine Gleichung mit konstanten Koeffizienten
\Weq{}{11}{F(\alpha, \beta) = 0,}
und unter allen möglichen Gleichungen dieser Form ist eine von
möglichst niedrigem Grade, sowohl in bezug auf $\alpha$ als in bezug
auf $\beta$.

\UnitStart{c-3-26}{3}{Abschnitt 26. Zahlenwerte der algebraischen Funktionen.}{Band III, Abschnitt 26}
\NextFolio{3}{663}\ChapterHead{Sechsundzwanzigster Abschnitt.}{Zahlenwerte der algebraischen Funktionen.}
\WSec{3}{187}{Der Punkt.}{Der Punkt.}
Es entsteht nun die Frage, wie man den algebraischen Funktionen
eine Bedeutung im Gebiete der \emph{Zahlen} beilegen kann. Wir
setzen dabei das Gebiet der reellen und imaginären rationalen
und irrationalen Zahlen als gegeben voraus, und in diesem
Gebiete das Rechnen mit den vier Spezies. Wir erweitern dieses
Gebiet durch Hinzufügung eines Zahlzeichens „Unendlich“: $\infty$,
und rechnen auch mit diesem Zeichen in bekannter Weise, so daß
\Weq{}{1}{\frac{1}{\infty} = 0, \quad \frac{1}{0} = \infty, \quad \infty \cdot \infty = \infty}
ist, während den Symbolen
\[\infty \pm \infty, \quad 0 \cdot \infty, \quad \frac{0}{0}, \quad \frac{\infty}{\infty}\]
\emph{keine Bedeutung zukommt} (oder auch, in jedem einzelnen
Falle nach Bedarf, ein beliebiger Zahlwert beigelegt wird).

Der Körper $\Omega$ besteht jetzt aus allen möglichen algebraischen
Funktionen $\alpha, \beta, \gamma, \dots$, die nach \Go{\Here-s-3-186}{\S\,186} als rationale Funktionen
von zweien unter ihnen mit Zahlenkoeffizienten dargestellt werden
können. Auf die Art dieser Darstellung kommt es zunächst
nicht an.

Wir stellen nun folgende Definition auf:

1. \emph{Wenn alle Individuen $\alpha, \beta, \gamma, \dots$ des Körpers $\Omega$
durch bestimmte Zahlwerte $\alpha_0, \beta_0, \gamma_0, \dots$ in der Weise ersetzt werden, daß}
\[\begin{aligned}
&1. & \alpha &= \alpha_0,\ \text{wenn $\alpha$ konstant,}\\
&2. & (\alpha + \beta)_0 &= \alpha_0 + \beta_0,\\
&3. & (\alpha - \beta)_0 &= \alpha_0 - \beta_0,\\
&4. & (\alpha\beta)_0 &= \alpha_0\beta_0,\\
&5. & \left(\frac{\alpha}{\beta}\right)_0 &= \frac{\alpha_0}{\beta_0},
\end{aligned}\]
\NFolio{3}{664}\emph{so ordnen wir einem solchen Zusammentreffen von Werten
einen Punkt $\mathfrak{P}$ zu.} Wir sagen: $\alpha = \alpha_0$, oder $\alpha$ hat den Wert $\alpha_0$
im Punkte $\mathfrak{P}$. Zwei Punkte $\mathfrak{P}$ und $\mathfrak{P}'$ heißen dann und nur dann
verschieden, wenn es wenigstens eine Funktion in $\Omega$ gibt, die in
$\mathfrak{P}$ und $\mathfrak{P}'$ verschiedene Werte hat.

Die Regeln 2. bis 5. versagen in den Ausnahmefällen, nämlich
2. und 3., wenn $\alpha_0$ und $\beta_0 = \infty$ sind; 4., wenn $\alpha_0 = 0$, $\beta_0 = \infty$
oder $\alpha_0 = \infty$, $\beta_0 = 0$ wird, und 5., wenn $\alpha_0$ und $\beta_0$ beide $= 0$
oder beide $= \infty$ sind.

Trotzdem müssen die Funktionen $(\alpha \pm \beta)_0$, $(\alpha\beta)_0$ und $(\alpha : \beta)_0$
auch in diesen Fällen bestimmte Werte haben, die aber nicht unmittelbar
aus den Vorschriften 2. bis 5., sondern auf indirektem
Wege bestimmt werden.

\emph{Der Punkt ist hiernach ein zu dem Körper $\Omega$ gehöriger
invarianter Begriff}, der nichts mit dem zufälligen
Umstand zu tun hat, welche der Funktionen von $\Omega$ wir als die
unabhängige Variable betrachten.

Um alle Punkte zu finden, verfahre man so: Ist $\mathfrak{P}$ ein Punkt,
so gibt es Funktionen, die in ihm einen endlichen Wert haben,
denn wenn eine Funktion $\alpha$ in $\mathfrak{P}$ unendlich ist, so ist $1 : \alpha$ endlich.
Eine solche Funktion nehme man als unabhängige Variable $z$
und bezeichne ihren Wert im Punkt $\mathfrak{P}$ mit $c$. Alle ganzen Funktionen
von $z$ sind dann gleichfalls in $\mathfrak{P}$ endlich, denn ist $\omega$ eine
ganze Funktion, die der Gleichung
\[\omega^{n} + a_1\omega^{n-1} + \cdots + a_n = 0\]
genügt, so muß
\[1 + \frac{a_1}{\omega} + \frac{a_2}{\omega^2} + \cdots + \frac{a_n}{\omega^n} = 0\]
in $\mathfrak{P}$ befriedigt sein, und da die $a_1, a_2, \dots, a_n$ als ganze rationale
Funktionen von $z$ in $\mathfrak{P}$ endlich sind, so kann $\omega$ nicht $= \infty$ sein.

Jede Kongruenz nach dem Modul $z - c$ muß daher im
Punkt $\mathfrak{P}$ in eine richtige Gleichung übergehen, auch wenn diese
Kongruenz zwischen holomorphen ganzen Funktionalen besteht.
Ist also $\tau$ die Basisform von $\Omega$ in $Z$, so muß nach \Go{\Here-e-3-184-20}{\S\,184, (20)} die
Gleichung bestehen:
\[(\tau - \tau_1)(\tau - \tau_2)\dots(\tau - \tau_n) = 0.\]

Es muß also einer der Faktoren der linken Seite in $\mathfrak{P}$ verschwinden.
Ist dies $\tau - \tau_1$, so entspricht diesem Faktor ein
Primfaktor $\pi$ von $z - c$. Es wird also in $\mathfrak{P}$
\Weq{}{2}{\omega_1 = c_1, \quad \omega_2 = c_2, \dots, \omega_n = c_n,}
\NFolio{3}{665}wenn $c_1, c_2, \ldots, c_n$ die durch die Kongruenzen
\Weq{}{3}{\omega_1 \equiv c_1,\ \omega_2 \equiv c_2,\ \ldots,\ \omega_n \equiv c_n \pmod{\pi}}
bestimmten Zahlwerte sind. Hierdurch sind die Werte aller ganzen Funktionen von $z$ im Punkt $\mathfrak{P}$ bestimmt. Jede ganze Funktion $\omega$ ist nach dem Modul $z - c$ einem Ausdruck
\[a_1\omega_1 + a_2\omega_2 + \cdots + a_n\omega_n\]
mit konstantem Koeffizienten\Sic{3x904} $a$ kongruent und ist dann und nur dann durch $\pi$ teilbar, wenn
\[a_1c_1 + a_2c_2 + \cdots + a_nc_n = 0\]
ist. Demnach folgt:

2. \emph{Unter den ganzen Funktionen von $z$ haben nur die durch $\pi$ teilbaren in $\mathfrak{P}$ den Wert 0.}

Da man jede gebrochene Funktion in $\Omega$ so darstellen kann, daß Zähler und Nenner nicht zugleich durch $\pi$ teilbar sind, so ist hierdurch der Wert einer jeden Funktion in $\mathfrak{P}$ bestimmt.

3. \emph{Der Primfaktor $\pi$ heißt durch den Punkt $\mathfrak{P}$ erzeugt. Er kann nicht durch einen von $\mathfrak{P}$ verschiedenen Punkt erzeugt werden.}

Man kann auch umgekehrt aus jedem Primfaktor $\pi$ in $z$ einen Punkt erzeugen.

Ist $z - c$ die durch $\pi$ teilbare Linearfunktion, so gebe man der Funktion $z$ den Wert $c$. Dann nehme man eine durch $\pi$, aber nicht durch $\pi^2$ teilbare Funktion $\varrho$ und setze nach \Go{\Here-e-3-185-5}{\S\,185, (5)} für jede Funktion $\eta$:
\Weq{}{4}{\eta = a\varrho^m + \eta_1\varrho^{m+1},}
worin $m$ eine ganze rationale Zahl, $\eta_1$ eine Funktion, deren Nenner nicht durch $\pi$ teilbar ist. Der Funktion $\varrho$ erteile man den Wert 0 und der Funktion $\eta$ den Wert
\[\begin{aligned}
\eta_0 &= \infty, \text{ wenn } m < 0,\\
\eta_0 &= a, \text{ wenn } m = 0,\\
\eta_0 &= 0, \text{ wenn } m > 0.
\end{aligned}\]

4. \emph{Die so bestimmten Werte aller Funktionen $\eta$ genügen den Bedingungen 1. bis 5. und konstituieren also einen Punkt, der durch das Primfunktional $\pi$ erzeugt heißt.}

Man kann also aus einer einzigen Funktion $z$ und den Primfaktoren der Linearformen $z - c$ alle Punkte ableiten, in denen
\NFolio{3}{666}$z$ einen endlichen Wert hat. Um auch die übrigen zu bestimmen, muß man noch eine zweite Funktion, etwa $z_1 = 1 : z$, zu Hilfe nehmen, die in den noch fehlenden, in endlicher Anzahl vorhandenen \Example{129}Punkten den endlichen Wert 0 hat.

\emph{Die Gesamtheit der Punkte bilden\Sic{3x905} die absolute Riemannsche Fläche}\footnote{Nach Riemanns Theorie der algebraischen Funktionen entspricht jeder Punkt der geschlossenen mehrblätterigen Fläche einem Punkte in unserem Sinne. Ist $z$ unabhängige Variable, so ist die Riemannsche Fläche $n$-blätterig über die $z$-Ebene ausgebreitet.
Als absolute Riemannsche Fläche kann man irgend eine Fläche betrachten, auf die die Gesamtheit jener mehrblätterigen Flächen eindeutig und stetig bezogen werden kann.}.

\WSec{3}{188}{Ordnungszahlen.}{Ordnungszahlen.}
1. \emph{Ist $\mathfrak{P}$ ein Punkt, so schreiben wir jeder Funktion $\eta$, die in diesem Punkte einen endlichen und von Null verschiedenen Wert erhält, in $\mathfrak{P}$ die Ordnung 0 zu}.

2. \emph{Wenn $\omega$ die Gesamtheit der in $\mathfrak{P}$ verschwindenden Funktionen durchläuft, und $\varrho$ eine von diesen Funktionen ist, für die alle}
\[\frac{\omega}{\varrho}\]
\emph{endliche Werte haben, so hat $\varrho$ die Ordnung 1.}

Man sagt auch, $\varrho$ wird in $\mathfrak{P}$ unendlich klein in der ersten Ordnung.

Ist $\dfrac{\varrho'}{\varrho}$ weder Null noch Unendlich, so hat $\varrho'$ hiernach gleichfalls die Ordnung 1. Umgekehrt ist, wenn $\varrho$ und $\varrho'$ beide die Ordnungszahl 1 haben, $\varrho : \varrho'$ und $\varrho' : \varrho$ weder Null noch Unendlich.

3. \emph{Ist $\varrho$ von der ersten Ordnung und $\omega$ irgend eine Funktion in $\Omega$, so hat $\omega$ die Ordnungszahl $n$, wenn $\varrho^{-n}\omega$ in $\mathfrak{P}$ weder Null noch unendlich wird.}

Diese Bestimmung der Ordnung $n$ ist unabhängig davon, welche Funktion erster Ordnung wir genommen haben. Ist $n$ positiv, so wird $\omega$ Null, ist $n$ negativ, so wird $\omega$ unendlich, und ist $n = 0$, so hat $\omega$ in $\mathfrak{P}$ einen endlichen, von Null verschiedenen Wert.

\NFolio{3}{667}Die Definition der \Example{114}Ordnungszahl haftet also am Punkte $\mathfrak{P}$. Sie ist für den Körper $\Omega$ invariant.

Daß jede Funktion in jedem Punkte $\mathfrak{P}$ eine bestimmte \emph{ganze Zahl} $n$ als Ordnungszahl erhält, ergibt sich nun aus \Go{\Here-e-3-185-5}{\S\,185, (5)}.

Man nehme eine Funktion $z$, die in $\mathfrak{P}$ endlich bleibt, als unabhängige Variable, bestimme das zu $\mathfrak{P}$ gehörige Primfunktional $\pi$ und wähle eine Funktion $\varrho$, deren Zähler durch $\pi$, aber nicht durch $\pi^2$ teilbar ist. Diese Funktion ist von der ersten Ordnung.

Dann kann man jede Funktion $\omega$ in die Form setzen:
\Weq{e-3-188-1}{1}{\omega = a\varrho^n + \eta_1\varrho^{n+1},}
worin $a$ eine von Null verschiedene Konstante ist, und $n$ ist \emph{die Ordnungszahl} von $\omega$.

Hat $\varrho$ die Ordnung 1, so hat $\varrho^n$ die Ordnung $n$.

Über die Ordnungszahlen gelten folgende Sätze, die alle leicht aus \Go{\Here-e-3-188-1}{(1)} folgen:

4. \emph{Die Ordnung eines Produktes zweier Funktionen ist gleich der Summe der Ordnungen der Faktoren. Die Ordnung eines Quotienten ist gleich der Differenz der Ordnungen von Zähler und Nenner.}

\emph{Die Ordnung einer Summe ist gleich der niedrigsten unter den Ordnungen der Summanden. Kommen unter den Summanden mehrere von gleicher niedrigster Ordnungszahl vor, so kann die Ordnung der Summe größer, aber nicht kleiner sein.}

\emph{Von einer Funktion, die in $\mathfrak{P}$ Null in der $n$ten Ordnung wird, sagt man auch, sie wird Null in der ersten Ordnung in $n$ zusammengefallenen Punkten.}

\WSec{3}{189}{\Example{120}Polygone.}{Polygone.}
1. \emph{Definition. Komplexe von Punkten, die denselben Punkt auch mehrmals enthalten können, heißen Polygone oder Vielecke} (des Körpers $\Omega$).

Die Zahl der Punkte eines Polygons heißt seine \emph{Ordnung}, und ein Polygon $m$ter Ordnung wird auch kurz ein $m$-Eck genannt.

Als Bezeichnung für die Polygone sollen die Buchstaben des großen deutschen Alphabets $\mathfrak{A},\Br  \mathfrak{B},\Br  \mathfrak{C},\Br  \ldots$ dienen.

\NFolio{3}{668}2. \emph{Unter dem Produkt $\mathfrak{A}\mathfrak{B}$ zweier Polygone versteht man das Polygon, das die Punkte von $\mathfrak{A}$ und $\mathfrak{B}$ zugleich enthält, und zwar einen Punkt $\mathfrak{P}$, der $r$mal in $\mathfrak{A}$ und $s$mal in $\mathfrak{B}$ vorkommt, $r+s$mal. Die Ordnung eines Produktes ist gleich der Summe der Ordnungen der Faktoren.}

Wenn wir also mit $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots$ verschiedene Punkte bezeichnen, so können wir jedes Polygon $\mathfrak{A}$ auf eine Weise in die Form setzen:
\Weq{}{1}{\mathfrak{A} = \mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\cdots}
Die Punkte sind also in der Rechnung mit Polygonen die \emph{Primelemente}. Um auch für die Einheit einen Vertreter zu haben, muß noch das „Nulleck“ $\mathfrak{O}$, das gar keinen Punkt enthält, mitgenannt werden.

Der \emph{größte gemeinschaftliche Teiler} zweier Polygone $\mathfrak{A}, \mathfrak{B}$ enthält jeden Punkt, der in $\mathfrak{A}$ und $\mathfrak{B}$ vorkommt, und zwar so oft, als er in jedem von beiden vorkommt.

Das \emph{kleinste gemeinschaftliche Vielfache} enthält jeden Punkt von $\mathfrak{A}$ und $\mathfrak{B}$, und zwar in der höchsten der Ordnungen, in denen er in $\mathfrak{A}$ und $\mathfrak{B}$ vorkommt.

3. \emph{Ist $z$ eine Variable des Körpers $\Omega$ und $n$ der Grad des Körpers in bezug auf $z$, so nimmt $z$ jeden Wert $c$ in $n$ Punkten an.}

Denn zerlegt man $z - c$ in seine Primfaktoren [\Go{\Here-e-3-183-17}{\S\,183, (17)}]:
\[z - c = \pi_1^{e_1}\pi_2^{e_2}\cdots, \quad e_1 + e_2 + \cdots = n,\]
so erzeugt jeder dieser Primfaktoren einen Punkt, z.\,B. $\pi_1$ den Punkt $\mathfrak{P}_1$, in dem die Funktion $z - c$ Null in der $e_1$ten Ordnung wird. Rechnet man diesen Punkt $e_1$fach, so erhält man ein Polygon $\mathfrak{P}_1^{e_1}\mathfrak{P}_2^{e_2}\cdots$ von der Ordnung $n$, in dessen Punkten die Funktion $z - c$ verschwindet.

Derselbe Satz gilt aber auch für den Wert $c = \infty$, wie man daraus schließt, daß der Grad des Körpers $\Omega$ in bezug auf $1 : z$ derselbe ist wie in bezug auf $z$.

4. \emph{Die $n$ Punkte, in denen $z$ einen Wert $c$ annimmt, heißen konjugiert nach $z$, und die Werte $\eta_1, \eta_2, \ldots, \eta_n$, die eine Funktion $\eta$ in $\Omega$ in $n$ konjugierten Punkten annimmt, heißen gleichfalls konjugiert nach $z$, und $z$ heißt von der Ordnung $n$. Die Konstanten, und nur diese, haben die Ordnung 0.}

\NextFolio{3}{669}\WSec{3}{190}{Verzweigungspunkte und Verzweigungszahlen.}{Verzweigungspunkte und Verzweigungszahlen.}
Nach \Go{\Here-s-3-184}{\S\,184} gibt es nur eine endliche Anzahl von Punkten, in denen $z-c$ Null in höherer als der ersten Ordnung wird. Diese heißen die Verzweigungspunkte von $\Omega$ in $z$.

Wir konstruieren ein Polygon $\mathfrak{Z}_z$, das $(e-1)$mal jeden Punkt $\mathfrak{P}$ enthält, in dem $z-c$ oder $1:z$ Null in der $e$ten Ordnung wird. Dieses Polygon heißt das \Example{170}\emph{Verzweigungspolygon von $\Omega$ in bezug auf $z$}, und seine Ordnung
\Weq{}{2}{w_z = \sum(e-1)}
heißt die \emph{Verzweigungszahl} in bezug auf $z$\footnote{Breitet man die Riemannsche Fläche über der $z$-Ebene aus, so ist $n$ die Anzahl der übereinanderliegenden Blätter, $w_z$ ist die Anzahl der Verzweigungspunkte dieser Fläche.}.

In \Go{\Here-e-3-184-20}{\S\,184, (20)} haben wir die Formel erhalten:
\Weq{e-3-190-3}{3}{N(t-\tau) \equiv (t-\tau_1)(t-\tau_2)\ldots(t-\tau_n) \pmod{z-c},}
worin $\tau$ die Basisform des Körpers $\Omega$ nach $z$ bedeutet und $\tau_1, \tau_2, \ldots, \tau_n$ die gleichen oder verschiedenen konstanten Funktionale, denen $\tau$ nach den Primfaktoren von $z-c$ kongruent wird, also die Werte, die $\tau$ in den nach $z$ konjugierten Punkten $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$ annimmt. In jedem dieser Punkte muß \Go{\Here-e-3-190-3}{(3)} in eine richtige Gleichung übergehen, und daraus folgen z.\,B.:
\Weq{}{4}{N(\tau) = \tau_1 \tau_2 \ldots \tau_n \,,}
\Weq{e-3-190-5}{5}{\Tight S(\tau) = \tau_1 + \tau_2 + \cdots + \tau_n}
als Werte der rationalen Funktionale $N(\tau)$ und $S(\tau)$ für $z=c$. Setzt man für die Funktionalvariablen rationale Funktionen von $z$, so gelten entsprechende Formeln für die Funktionen in $\Omega$, vorausgesetzt, daß nicht einer der Ausnahmefälle $0\cdot \infty$, $\infty+\infty$ eintritt.

Ist daher $\eta_1, \eta_2, \ldots, \eta_n$ eine Basis von $\Omega$, und sind $\eta_{i,1},\Br  \eta_{i,2},\Br  \ldots,\Br  \eta_{i,n}$ konjugierte Werte nach $z$ von $\eta_i$, so ist nach \Go{\Here-e-3-190-5}{(5)} und der Definition der Diskriminante in \Go{\Here-s-3-173}{\S\,173}
\Weq{}{6}{\Delta(\eta_1, \eta_2, \ldots, \eta_n) = (\sum \pm \eta_{1,1}\eta_{2,2}\ldots\eta_{n,n})^2.}
Stehen zwei Funktionen $z$ und $z'$ in $\Omega$ in einer linearen Beziehung:
\Weq{}{7}{z' = \dfrac{az+b}{cz+\partial},}
\NFolio{3}{670}worin $a, b, c, \partial$ Konstanten sind, deren Determinante $a\partial - bc$ von Null verschieden ist, so sind die Verzweigungspolygone $\mathfrak{Z}_z$ und $\mathfrak{Z}_{z'}$ identisch, und daher ist auch $w_z = w_{z'}$, denn wenn in einem Punkte $z-z_0$ oder $1:z$ Null in der $e$ten Ordnung wird, so ist in demselben Punkte auch
\[z' - z_0' = \dfrac{(a\partial-bc)(z-z_0)}{(cz+\partial)(cz_0+\partial)}\]
oder wenn $z_0$ unendlich, also $z_0' = a:c$ ist:
\[z' - z_0' = \dfrac{-(a\partial-bc)}{c(cz+\partial)},\]
und wenn $z_0' = \infty$, also $cz_0+\partial = 0$ ist:
\[\dfrac{1}{z'} = \dfrac{cz+\partial}{az+b}\]
ebenfalls unendlich klein in der $e$ten Ordnung.

Wenden wir dies auf $z' = 1:z$ an, so erhalten wir die Verzweigungspunkte, in denen $z$ einen endlichen Wert hat, aus der Körperdiskriminante $D_z$ nach \Go{\Here-e-3-184-24}{\S\,184, (24)}, \Go{\Here-e-3-184-28}{(28)}. Es fehlen dann noch die Verzweigungspunkte, in denen $z=\infty$, also $z'=0$ wird, und diese ergeben sich in gleicher Weise aus den verschwindenden Wurzeln der Körperdiskriminante $D_{z'}$. Demnach haben wir den Satz:

5. \emph{Die Verzweigungszahl $w_z$ ist gleich dem Grade der Körperdiskriminante $D_z$, vermehrt um die Anzahl der verschwindenden Wurzeln von $D_{z'}$.} ($z' = 1:z$).

\WSec{3}{191}{Polygonquotienten und Polygonklassen.}{Polygonquotienten und Polygonklassen.}
Eine Funktion $\eta$ in $\Omega$ hat nur in einer endlichen Zahl von Punkten eine von Null verschiedene Ordnungszahl. Die Summe der positiven Ordnungszahlen ist ebenso groß wie die Summe der negativen, nämlich gleich der Ordnung der Funktion $\eta$ (\Go{\Here-s-3-189}{\S\,189}, 4.). Sind die Ordnungszahlen von $\eta$ für jeden Punkt $\mathfrak{P}$ bekannt, so ist dadurch die Funktion $\eta$ bis auf einen konstanten Faktor bestimmt. Denn wenn eine zweite Funktion $\eta'$ überall dieselben Ordnungszahlen hat, so hat $\eta:\eta'$ überall die Ordnungszahl $0$ und ist daher konstant (\Go{\Here-s-3-189}{\S\,189}, 4.).

Wir bilden ein Polygon $\mathfrak{A}$, in das wir jeden Punkt, in dem $\eta$ eine positive Ordnungszahl hat, so oft aufnehmen, als diese Ordnungszahl angibt, und ein zweites Polygon $\mathfrak{B}$, in das wir in
\NFolio{3}{671}entsprechender Weise die Punkte aufnehmen, in denen $\eta$ eine negative Ordnungszahl hat. Dann sind die Polygone $\mathfrak{A}$ und $\mathfrak{B}$ von gleicher Ordnung, nämlich von der Ordnung der Funktion $\eta$, und durch diese Polygone ist die Funktion $\eta$ bis auf einen konstanten Faktor bestimmt.

Wir können daher die symbolische Bezeichnung einführen:
\Weq{e-3-191-1}{1}{\eta = \dfrac{\mathfrak{A}}{\mathfrak{B}}\,,}
und $\mathfrak{A}$ den \emph{Zähler} oder das \Example{111}\emph{Obereck}, $\mathfrak{B}$ den \emph{Nenner} oder das \emph{Untereck} von $\eta$ nennen. Nach dieser Definition sind zunächst $\mathfrak{A}$ und $\mathfrak{B}$ relativ prim zueinander. Wir wollen aber diese Bezeichnung noch dadurch erweitern, daß wir, wenn $\mathfrak{M}$ ein beliebiges Polygon ist:
\Weq{e-3-191-2}{2}{\dfrac{\mathfrak{M}\mathfrak{A}}{\mathfrak{M}\mathfrak{B}} = \dfrac{\mathfrak{A}}{\mathfrak{B}}}
setzen. Dann ist die Bezeichnung \Go{\Here-e-3-191-1}{(1)} von der Beschränkung frei, daß $\mathfrak{A}$ und $\mathfrak{B}$ relativ prim sein sollen. Beide Polygone sind immer noch von gleicher Ordnung, aber diese kann größer sein als die Ordnung von $\eta$.

Bei dieser Darstellung der Funktionen $\eta$ gelten dann für die Multiplikation und Division dieselben Regeln, wie beim Rechnen mit Zahlenbrüchen im Gebiete der natürlichen Zahlen.

In \Go{\Here-e-3-191-1}{(1)} können $\mathfrak{A}, \mathfrak{B}$ nicht beliebige $m$-Ecke sein, und die Erforschung der Beziehung zwischen diesen ist die große Frage, die, in anderer Weise, durch das \emph{Abelsche Theorem} beantwortet wird.

Wir stellen folgende Definition auf:

1. \emph{Können zwei $n$-Ecke $\mathfrak{A}, \mathfrak{A}'$ Obereck und Untereck einer Funktion $\eta$ in $\Omega$ sein, so heißen $\mathfrak{A}$ und $\mathfrak{A}'$ äquivalent.}

In Zeichen: Gibt es eine Funktion $\eta$, der die Bezeichnung
\[\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\]
zukommt, so ist
\Weq{}{3}{\mathfrak{A} \sim \mathfrak{A}'.}

Aus der Formel
\[\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\,, \quad \eta' = \dfrac{\mathfrak{A}}{\mathfrak{A}''}\,, \quad \dfrac{\eta'}{\eta} = \dfrac{\mathfrak{A}'}{\mathfrak{A}''}\]
ergibt sich der Satz:

\NFolio{3}{672}2. \emph{Sind zwei $n$-Ecke mit einem dritten äquivalent, so sind sie auch untereinander äquivalent. Man vereinigt danach äquivalente Polygone $\mathfrak{A}, \mathfrak{A}', \ldots$ in einer \Example{121}Polygonklasse $A$. Jedes Polygon ist in einer, und nur in einer Klasse enthalten}.

Es existieren auch Polygone, die mit keinem anderen äquivalent sind, und die daher jedes für sich eine besondere Klasse bilden. Diese heißen \emph{isolierte Polygone}.

3. \emph{Ist $\mathfrak{A} \sim \mathfrak{A}'$, $\mathfrak{B} \sim \mathfrak{B}'$, so ist $\mathfrak{A}\mathfrak{B} \sim \mathfrak{A}'\mathfrak{B}'$.}

Dies folgt aus
\Weq{}{4}{\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\,, \quad \eta_1 = \dfrac{\mathfrak{B}}{\mathfrak{B}'}\,, \quad \eta\eta_1 = \dfrac{\mathfrak{A}\mathfrak{B}}{\mathfrak{A}'\mathfrak{B}'}.}

Die Klasse $C$, der das Produkt $\mathfrak{A}\mathfrak{B}$ aus den Klassen $A, B$ angehört, enthält daher alle Produkte aus einem Polygon der Klasse $A$ mit einem Polygon der Klasse $B$ (unter Umständen auch noch andere) und ist daher durch die Klassen $A$ und $B$ vollständig bestimmt. Darauf beruht die Multiplikation (Komposition) der Klassen, die sich in der Formel ausdrückt:
\Weq{}{5}{C = AB = BA.}

Aus einer Gleichung zwischen drei Klassen $A, B, M$
\[MA = MB\]
folgt hiernach $A = B$. Denn ist $\mathfrak{M}\mathfrak{A} \sim \mathfrak{M}\mathfrak{B}$, so folgt aus \Go{\Here-e-3-191-2}{(2)} $\mathfrak{A} \sim \mathfrak{B}$. Ist $\mathfrak{A} \sim \mathfrak{A}'$ und
\[\mathfrak{A}\mathfrak{B} = \mathfrak{C} \quad \text{und} \quad \mathfrak{A}'\mathfrak{B} = \mathfrak{C}'\,,\]
so ist auch $\mathfrak{C} \sim \mathfrak{C}'$. Wenn also $\mathfrak{A}$ in $\mathfrak{C}$ enthalten ist, so ist jedes mit $\mathfrak{A}$ äquivalente Polygon in einem mit $\mathfrak{C}$ äquivalenten Polygon $\mathfrak{C}'$ enthalten.

4. \emph{Wir nennen eine Klasse $C$ durch eine Klasse $A$ teilbar, wenn ein Polygon von $A$ in einem Polygon von $C$ enthalten ist, und setzen}
\Weq{}{6}{AB = C.}

\emph{Die Klasse $B$ ist durch $A$ und $C$ vollständig bestimmt.}

\WSec{3}{192}{Polygonscharen.}{Polygonscharen.}
Wenn $\mathfrak{A},\Br  \mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ Polygone einer Klasse $A$ sind, so gibt es $s$ Funktionen in $\Omega$:
\Weq{}{1}{\eta_1 = \dfrac{\mathfrak{A}_1}{\mathfrak{A}}\,, \quad \eta_2 = \dfrac{\mathfrak{A}_2}{\mathfrak{A}}\,, \quad \cdots, \quad \eta_s = \dfrac{\mathfrak{A}_s}{\mathfrak{A}}\,.}

\NFolio{3}{673}Ist $\mathfrak{P}$ irgend ein Punkt und $\varrho$ eine Funktion, die in diesem
Punkt die Ordnung 1 hat, so setzen wir nach \Go{\Here-s-3-185}{\S\,185}
\Weq{e-3-192-2}{2}{\begin{aligned}
\eta_1 &= e_1\varrho^m + \sigma_1\varrho^{m+1},\\
\eta_2 &= e_2\varrho^m + \sigma_2\varrho^{m+1},\\
&\text{\quad$\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot$}\\
\eta_s &= e_s\varrho^m + \sigma_s\varrho^{m+1},
\end{aligned}}
worin $e_1, e_2, \ldots, e_s$ Konstanten sind, die nicht alle verschwinden,
und $\sigma_1,\Br  \sigma_2,\Br  \ldots,\Br  \sigma_s$ Funktionen, die in $\mathfrak{P}$ endlich sind;
$m$ ist die niedrigste Ordnungszahl in $\mathfrak{P}$, die unter den Funktionen $\eta_i$ vorkommt.

Der Inbegriff der Funktionen
\Weq{}{3}{\eta = c_1\eta_1 + c_2\eta_2 + \cdots + c_s\eta_s}
mit Konstanten $c_1, c_2, \ldots, c_s$ heißt eine \emph{Schar}. Wir bezeichnen sie durch
\Weq{}{4}{(\eta_1, \eta_2, \ldots, \eta_s),}
und nennen $\eta_1, \eta_2, \ldots, \eta_s$ eine \emph{Basis der Schar}. Die Ordnung
von $\eta$ in $\mathfrak{P}$ ist nicht kleiner als $m$ (sie ist größer, wenn
$e_1c_1 + e_2c_2 + \cdots + e_sc_s = 0$ ist). Es kann aber $\eta$ in keinem
Punkt $\mathfrak{P}$ unendlich werden, der nicht in $\mathfrak{A}$ enthalten ist, und
auch nicht in höhere Ordnung\Sic{3x906}, als der Punkt $\mathfrak{P}$ in $\mathfrak{A}$ eingeht.

Wir können also setzen:
\Weq{}{5}{\eta = \frac{\mathfrak{A}'}{\mathfrak{A}},}
worin $\mathfrak{A}'$ gleichfalls zur Klasse $A$ gehört.

Nimmt man statt $\mathfrak{A}$ ein anderes Polygon $\mathfrak{B}$ der Klasse $A$
und setzt
\Weq{}{6}{\zeta = \frac{\mathfrak{A}}{\mathfrak{B}},}
so folgt aus 1.:\Sic{3x907}
\Weq{e-3-192-7}{7}{\begin{aligned}
\zeta\eta_1 &= \eta_1' = \frac{\mathfrak{A}_1}{\mathfrak{B}},\\
\zeta\eta_2 &= \eta_2' = \frac{\mathfrak{A}_2}{\mathfrak{B}},\\
&\text{\quad$\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot$}\\
\zeta\eta_s &= \eta_s' = \frac{\mathfrak{A}_s}{\mathfrak{B}}
\end{aligned}}
und
\Weq{}{8}{\zeta\eta = \eta' = c_1\eta_1' + c_2\eta_2' + \cdots + c_s\eta_s' = \frac{\mathfrak{A}'}{\mathfrak{B}}.}

Jedes durch den Nenner $\mathfrak{A}$ und ein Konstantensystem $c_1,
c_2, \ldots, c_s$ erzeugte Polygon $\mathfrak{A}'$ wird also auch durch jeden mit
\NFolio{3}{674}$\mathfrak{A}$ äquivalenten Nenner und dasselbe Konstantensystem erzeugt,
und dies Polygon $\mathfrak{A}'$ ist also nur abhängig von den Konstanten
und von den Polygonen $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$. Der Inbegriff dieser
Polygone wird eine \emph{Polygonschar} mit der \emph{Basis} $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$
genannt und mit
\Weq{}{9}{(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s)}
bezeichnet.

Wenn die Polygone $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ den größten gemeinschaftlichen
Teiler $\mathfrak{M}$ haben, so ist dieser Teiler in allen Polygonen
der Schar enthalten und heißt der \emph{Teiler der Schar}. Aber
man kann in der Schar ein Polygon $\mathfrak{A}' = \mathfrak{M}\mathfrak{B}$ so bestimmen,
daß $\mathfrak{B}$ beliebig gegebene Punkte nicht enthält.

Denn ist ein Punkt $\mathfrak{P}$ $\mu$ mal in $\mathfrak{M}$ und $\nu$ mal in $\mathfrak{A}$ enthalten
und $\varrho$ eine Funktion, die in $\mathfrak{P}$ von der ersten Ordnung verschwindet,
so ist in den Entwickelungen \Go{\Here-e-3-192-2}{(2)}:
\[m = \mu - \nu,\]
und die Entwickelung von $\eta = \mathfrak{A}' : \mathfrak{A} = \mathfrak{M}\mathfrak{B} : \mathfrak{A}$ lautet
\[\eta = e\varrho^m + \sigma\varrho^{m+1},\]
worin
\[e = e_1c_1 + e_2c_2 + \cdots + e_sc_s.\]

Wählt man also die $c_i$ so, daß $e$ nicht verschwindet, so ist
$\mathfrak{P}$ nicht in $\mathfrak{B}$ enthalten.

Eine Schar, die einen Teiler $\mathfrak{M}$ hat, heißt eine \emph{uneigentliche
Schar}.

Wenn zwischen den Funktionen $\eta_1, \eta_2, \ldots, \eta_s$ eine Relation
von der Form besteht:
\Weq{}{10}{c_1\eta_1 + c_2\eta_2 + \cdots + c_s\eta_s = 0,}
in der die Konstanten $c_1, c_2, \ldots, c_s$ nicht alle $= 0$ sind, so besteht
dieselbe Relation
\Weq{}{11}{c_1\eta_1' + c_2\eta_1' + \cdots + c_s\eta_s' = 0\Sic{3x908}}
zwischen den Funktionen \Go{\Here-e-3-192-7}{(7)}. Wir nennen dann diese Funktionen
\emph{linear abhängig}. Dem entsprechend heißen auch die Polygone
der Schar $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ linear abhängig. Man kann dann eine
der Funktionen, etwa $\eta_s$, linear durch die übrigen ausdrücken,
und die Schar $(\eta_1, \eta_2, \ldots, \eta_s)$ ist mit $(\eta_1, \eta_2, \ldots, \eta_{s-1})$ identisch.
Gleiches gilt von den Polygonscharen $(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s)$ und $(\mathfrak{A}_1,
\mathfrak{A}_2, \ldots, \mathfrak{A}_{s-1})$. Durch wiederholte Anwendung dieser Reduktion
kann man jede Schar durch eine \emph{linear unabhängige} oder
\emph{irreduzible Basis} darstellen. Zwei irreduzible Basen einer
\NFolio{3}{675}Schar haben gleich viel Elemente, und diese Zahl heißt die
\Example{142}\emph{Dimension der Schar} und die \emph{Schar heißt eine $s$-fache}.
Sind $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ linear abhängig oder unabhängig, so gilt
dasselbe von $\mathfrak{M}\mathfrak{A}_1,\Br  \mathfrak{M}\mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{M}\mathfrak{A}_s$.

Man kann in einer Schar der Dimension $s > 1$
\Weq{}{12}{S = (\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s)}
ein Polygon finden, das einen beliebigen Punkt $\mathfrak{P}$ mindestens
einmal öfter enthält als der Teiler $\mathfrak{M}$ dieser Schar.

Dieser Zweck wird erreicht, wenn man für diesen Punkt die
Entwickelung \Go{\Here-e-3-192-2}{(2)} ansetzt und dann eine der Konstanten $c_1, c_2, \ldots, c_s$
aus der Gleichung
\Weq{}{13}{c_1e_1 + c_2e_2 + \cdots + c_se_s = 0}
bestimmt. Diese Polygone bilden dann eine Schar von der $(s-1)$ten
Dimension, deren Teiler durch $\mathfrak{M}\mathfrak{P}$ teilbar ist.

Dieser Satz läßt sich dahin erweitern:

5. \emph{Die Polygone einer $s$-fachen Schar, die durch
ein $r$-Eck $\mathfrak{R}$ teilbar sind, bilden eine mindestens
$(s-r)$-fache Schar.}

Ist dieser Satz schon für ein $r$-Eck bewiesen, so folgt er
für ein $(r+1)$-Eck $\mathfrak{R}\mathfrak{P}$ aus dem vorhergehenden.
Denn durch
Hinzutreten des Punktes $\mathfrak{P}$ wird entweder die Dimension nicht
verändert, wenn $\mathfrak{P}$ im Teiler der durch $\mathfrak{R}$ reduzierten Schar aufgeht,
oder sie wird um 1 vermindert.

Man kann das Polygon $\mathfrak{R}$ so wählen, daß die Dimension von
$S$ genau auf $(s-r)$ reduziert wird. Zu diesem Zweck hat man
die Punkte von $\mathfrak{R}$ successive so zu wählen, daß jeder folgende
im Teiler der durch die vorangehende reduzierten\Sic{3x909} Schar nicht
enthalten ist. Daraus folgt:

6. \emph{In einer $s$-fachen Schar gibt es mindestens
ein Polygon, das durch ein gegebenes $(s-1)$-Eck
teilbar ist.}

Ist die Klasse $A$, der alle Polygone der Schar $S$ angehören,
von der $m$ten Ordnung, so kann die Dimension $s$ der Schar nicht
größer sein als $m+1$. Denn sonst könnte man nach 6. in
$S$ ein Polygon finden, das durch ein $(m+1)$-Eck teilbar wäre,
was widersinnig ist, da $S$ nur $m$-Ecke enthält. Es hat daher die
Dimension $s$ der Schar bei gegebener Klasse $A$ ein \emph{Maximum}.
Ist dieses Maximum erreicht, so sind alle Polygone der Klasse $A$
\NFolio{3}{676}in $S$ enthalten. Denn gibt es ein nicht in $S$ enthaltenes Polygon
$\mathfrak{A}_{s+1}$ in $A$, so ist
\[(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s, \mathfrak{A}_{s+1})\]
eine Schar von der Dimension $s+1$. Damit ist bewiesen:

7. \emph{Die Polygone einer Klasse bilden eine Schar
von einer endlichen Dimension $s$. Diese Zahl soll
die Dimension der Klasse heißen.}

Wenn es in einer Klasse $C$ Polygone gibt, die durch ein
Polygon $\mathfrak{A}$ einer Klasse $A$ teilbar sind, so ist $C$ durch $A$ teilbar.
Ist
\[C = AB,\]
so erhält man die Dimension von $B$ dadurch, daß man die Schar
aus $C$ aussucht, die durch irgend ein Polygon $\mathfrak{A}$ in $A$ teilbar
ist. Diese Dimension ist also nur von den beiden Klassen $A$
und $C$ abhängig und soll mit $(A, C)$ bezeichnet werden. Das
Zeichen für die Dimension einer Klasse $A$ ist hiernach $(O, A)$,
wenn $O$ die Klasse des Nullecks ist. Wir haben dann
\Weq{e-3-192-14}{14}{(A, C) = (A, AB) = (O, B),}
und wenn $a$ die Ordnung der Klasse $A$ ist, so ist nach 5.:
\Weq{e-3-192-15}{15}{(A, C) \geqq (O, C) - a.}

Bezeichnen wir mit $A$ die eigentliche Klasse, die man erhält,
wenn man $\mathfrak{M}$ überall weghebt, so soll die uneigentliche Klasse
mit dem Teiler $\mathfrak{M}$ durch $\mathfrak{M}A$ bezeichnet sein.

8. \emph{Der Teiler einer uneigentlichen Klasse ist ein
isoliertes Polygon.}

Ist nämlich $\mathfrak{M}A$ eine uneigentliche Klasse, so läßt sich in
$A$ ein Polygon $\mathfrak{A}$ finden, das relativ prim zu $\mathfrak{M}$ ist. Ist $\mathfrak{M}'$ mit
$\mathfrak{M}$ äquivalent, so ist $\mathfrak{M}'\mathfrak{A}$ in $\mathfrak{M}A$ enthalten und mithin durch
$\mathfrak{M}$ teilbar. Es ist also auch $\mathfrak{M}'$ durch $\mathfrak{M}$ teilbar, also mit $\mathfrak{M}$
identisch. Es gibt also in der Klasse von $\mathfrak{M}$ nur das einzige
Polygon $\mathfrak{M}$.

\WSec{3}{193}{Normalbasen.}{Normalbasen.}
Nach dem Vorigen können wir eine Funktion $z$ des Körpers
$\Omega$ von der $n$ten Ordnung in der Form
\Weq{e-3-193-1}{1}{z = \frac{\mathfrak{U}'}{\mathfrak{U}}}
\NFolio{3}{677}darstellen, worin $\mathfrak{U}$ und $\mathfrak{U}'$ äquivalente $n$-Ecke ohne gemeinschaftlichen Teiler sind. Eine ganze Funktion $\omega$ von $z$ ist dadurch charakterisiert, daß sie in keinem Punkt unendlich wird, der nicht in $\mathfrak{U}$ enthalten ist. Folglich läßt sich eine solche Funktion $\omega$ so darstellen:
\Weq{e-3-193-2}{2}{\omega = \dfrac{\mathfrak{A}}{\mathfrak{U}^r},}
worin $r$ ein positiver Exponent ist. In \Go{\Here-e-3-193-2}{(2)} können Zähler und Nenner gemeinschaftliche Teiler haben. Wir können aber annehmen, daß $\mathfrak{A}$ nicht durch $\mathfrak{U}$ teilbar ist. Dann hat in \Go{\Here-e-3-193-2}{(2)} der Exponent $r$ den kleinst möglichen Wert. \emph{Diese Zahl $r$ soll der Exponent von $\omega$ in $z$ heißen.}

1. Setzen wir $z' = 1:z$, so ist nach \Go{\Here-e-3-193-1}{(1)}, \Go{\Here-e-3-193-2}{(2)}:
\[z' = \frac{\mathfrak{U}}{\mathfrak{U}'}, \quad \omega' = \omega z'^r = \frac{\mathfrak{A}}{\mathfrak{U}'^r},\]
und wenn $\mathfrak{A}$ nicht durch $\mathfrak{U}'$ teilbar ist, so ist $r$ der Exponent von $\omega'$ in bezug auf $z'$. Die Annahme, daß $\mathfrak{A}$ nicht durch $\mathfrak{U}'$ teilbar sei, bedeutet, daß $\omega$ nicht durch $z$ teilbar sei, und daraus folgt, daß auch $\omega'$ nicht durch $z'$ teilbar ist.

2. Der Exponent einer ganzen rationalen Funktion von $z$ vom $m$ten Grade
\[x = a_0 + a_1 z + \cdots + a_m z^m\]
ist gleich $m$. Denn diese Funktion wird in jedem in $\mathfrak{U}$ enthaltenen Punkt unendlich von der $m$ten Ordnung. Der Exponent des Produktes $x\omega$ ist gleich $r + m$.

3. Der Exponent einer Summe
\[\omega = c_1\omega_1 + c_2\omega_2 + \cdots + c_s\omega_s\]
ist höchstens gleich dem größten der Exponenten von $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_s$.

4. Wir bestimmen eine Reihe ganzer Funktionen von $z$
\[\lambda_1, \lambda_2, \lambda_3, \ldots\]
durch folgende recurrente Bestimmung:

1) $\lambda_1$ konstant (Exponent $r_1 = 0$),

2) $\lambda_2$ eine nicht rationale ganze Funktion von $z$ mit möglichst kleinem Exponenten $r_2$,

3) $\lambda_s$ eine nicht in der Form
\Weq{e-3-193-3}{3}{x_1\lambda_1 + x_2\lambda_2 + \cdots + x_{s-1}\lambda_{s-1}}
enthaltene ganze Funktion von $z$ mit möglichst kleinem Exponenten $r_s$,
\NFolio{3}{678}und setzen diese Reihe fort, solange man noch Funktionen $\lambda_s$ finden kann, die nicht in der Form \Go{\Here-e-3-193-3}{(3)} enthalten sind.

Nach 4., 3) sind die Funktionen $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_s$ in dem Sinne linear unabhängig, daß zwischen ihnen keine lineare Gleichung besteht mit rationalen Koeffizienten in $z$. Da es nicht mehr als $n$ linear unabhängige Funktionen gibt, so kann $s$ nicht größer als $n$ sein. Andererseits gibt es, solange $s \leqq n$ ist, immer noch ganze Funktionen, die von $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_{s-1}$ nicht linear abhängig sind, und darunter auch solche von kleinstem Exponenten. Wir erhalten also $n$ Funktionen
\Weq{}{4}{L = (\lambda_1, \lambda_2, \ldots, \lambda_n),}
und diese bilden eine Basis des Körpers $\Omega$ nach $z$. Sie bilden eine Minimalbasis; denn wäre dies nicht der Fall, so müßte für irgend ein $s \leqq n$ eine Funktion $x_1\lambda_1 + x_2\lambda_2 + \cdots + x_s\lambda_s$ durch eine lineare Funktion $z - c$ teilbar sein, ohne daß $x_s$ durch $z - c$ teilbar ist. Reduziert man $x_1, x_2, \ldots, x_s$ auf ihre Reste nach $z - c$, so ergibt sich eine Gleichung:
\[c_1\lambda_1 + c_2\lambda_2 + \cdots + c_s\lambda_s = (z - c)\mu,\]
worin die $c_1, c_2, \ldots, c_s$ konstant sind, $c_s$ von Null verschieden und $\mu$ eine ganze Funktion ist. Es ist $\mu$ nicht in der Form \Go{\Here-e-3-193-3}{(3)} enthalten und sein Exponent ist nach 2. und 3. kleiner als der Exponent von $\lambda_s$, was der Bestimmung 4. 3) widerspricht. Also:

5. \emph{Die Funktionen $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_n$ bilden eine Minimalbasis von $\Omega$ nach $z$. Sie heißt \Example{104}eine Normalbasis.}

Die Exponenten $r_1, r_2, r_3, \ldots, r_n$ dieser Funktionen genügen der Bedingung:
\Weq{e-3-193-5}{5}{r_1 = 0, \quad 1 \leqq r_2 \leqq r_3 \ldots \leqq r_n.}
Denn wäre $r_s < r_{s-1}$, so hätte man nach 3. 3)\Sic{3x910} $\lambda_s$ an Stelle von $\lambda_{s-1}$ nehmen müssen.

Von den Funktionen $\lambda_i$ ist keine durch $z$ teilbar; denn wäre $\lambda_s = z\mu$, so hätte $\mu$ einen kleineren Exponenten als $\lambda_s$ und wäre nicht in der Form \Go{\Here-e-3-193-3}{(3)} enthalten. Es müßte also $\mu$ an Stelle von $\lambda_s$ treten.

6. Demnach sind (nach 1.)
\[r_1, r_2, \ldots, r_n\]
die Exponenten von
\Weq{e-3-193-6}{6}{\lambda_1' = z'^{r_1}\lambda_1, \quad \lambda_2' = z'^{r_2}\lambda_2, \ldots, \lambda_n' = z'^{r_n}\lambda_n}
in bezug auf $z' = 1:z$, und diese Funktionen sind die Elemente einer Normalbasis von $\Omega$ nach $z'$.

\NFolio{3}{679}Bezeichnen wir nämlich mit $x_i'$ ganze rationale Funktionen von $z'$, höchstens vom Grade $m$, so ist
\Weq{e-3-193-7}{7}{x_i = z^m x_i'}
eine ganze rationale Funktion von $z$. Wäre nun
\[\lambda_s' = \sum\limits_{0,\,s-1}^{i} x_i'\lambda_i',
\Sic{3x911}\]
so würde aus \Go{\Here-e-3-193-6}{(6)} und \Go{\Here-e-3-193-7}{(7)} folgen:
\[z^m\lambda_s = \sum\limits_{0,\,s-1}^{i} x_i z^{r_s-r_i}\lambda_i,\]
und dies ist unmöglich, weil die $\lambda_i$ linear unabhängig sind; und es kann auch keine Funktion $\lambda_s'$ von niedrigerem Exponenten als $r_s$ geben, weil man daraus eine Funktion $\lambda_s$ von niedrigerem Exponenten herleiten könnte.

Die Körperdiskriminanten $D_z, D_{z'}$ in bezug auf die Variable $z$ und $z'$ sind
\[\begin{aligned}
D_z &= \Delta(\lambda_1, \lambda_2, \ldots, \lambda_n), \\
D_{z'} &= \Delta(\lambda_1', \lambda_2', \ldots, \lambda_n'),
\end{aligned}\]
und daraus folgt nach \Go{\Here-e-3-193-6}{(6)}:
\Weq{}{8}{D_{z'} = z'^{2(r_1+r_2+\cdots+r_n)}D_z.}

Ist also $\delta$ der Grad von $D_z$, so ist
\[2(r_1+r_2+\cdots+r_n) - \delta\]
die Anzahl der verschwindenden Wurzeln von $D_{z'}$, und es ergibt sich nach \Go{\Here-s-3-190}{\S\,190}, 5.:
\Weq{e-3-193-9}{9}{w_z = 2(r_1+r_2+\cdots+r_n).}

7. \emph{Die Verzweigungszahl $w_z$ ist also immer eine gerade Zahl.}

\WSec{3}{194}{Differentialquotienten.}{Differentialquotienten.}
Die Differentialquotienten können wir, wo wir keinen Gebrauch von der \emph{Stetigkeit} machen, nicht in der gewöhnlichen Weise einführen. Wir nehmen zwei Funktionen $\alpha, \beta$ aus $\Omega$, zwischen denen die irreduzible Gleichung
\Weq{e-3-194-1}{1}{F(\alpha, \beta) = 0}
besteht, bezeichnen mit $F'(\alpha), F'(\beta)$ die abgeleiteten Funktionen und \emph{definieren} den Differentialquotienten als Funktion des Körpers $\Omega$ durch die Formel:
\Weq{}{2}{\left(\frac{d\alpha}{d\beta}\right) = -\frac{F'(\beta)}{F'(\alpha)}.}

\NFolio{3}{680}Es seien $\alpha_0, \beta_0$ die endlichen Werte der Funktionen $\alpha, \beta$ in einem Punkt $\mathfrak{P}$. Dann ist $F(\alpha_0, \beta_0) = 0$, und wir können die Gleichung \Go{\Here-e-3-194-1}{(1)} so darstellen:
\Weq{e-3-194-3}{3}{\begin{aligned}
0 = {} & (\alpha - \alpha_0)F'(\alpha_0) + (\beta - \beta_0)F'(\beta_0) \\
& + \tfrac{1}{2}\left[(\alpha-\alpha_0)^2 F''(\alpha_0,\alpha_0) + 2(\alpha-\alpha_0)(\beta-\beta_0)F''(\alpha_0,\beta_0) \right. \\
& \left. \quad + (\beta-\beta_0)^2 F''(\beta_0,\beta_0)\right] + \cdots
\end{aligned}}
Die beiden zueinander reziproken Funktionen
\[\frac{\alpha - \alpha_0}{\beta - \beta_0}, \quad \frac{\beta - \beta_0}{\alpha - \alpha_0}\]
können nicht beide in dem Punkt $\mathfrak{P}$ unendlich sein. Es sei also:
\[\left(\frac{\alpha - \alpha_0}{\beta - \beta_0}\right)_0\]
der endliche Wert des ersten dieser Quotienten. Dann ergibt sich aus \Go{\Here-e-3-194-3}{(3)}, wenn $F'(\alpha_0)$ nicht Null ist:
\Weq{e-3-194-4}{4}{\left(\frac{\alpha - \alpha_0}{\beta - \beta_0}\right)_0 = -\frac{F'(\beta_0)}{F'(\alpha_0)} = -\left(\frac{F'(\beta)}{F'(\alpha)}\right)_0 = \left(\frac{d\alpha}{d\beta}\right)_0.}
Diese Gleichung besteht für alle Punkte $\mathfrak{P}$, mit etwaiger Ausnahme einer endlichen Anzahl\footnote{Unter den auszunehmenden Punkten sind jedenfalls die enthalten, in denen $\alpha_0$ oder $\beta_0$ unendlich wird. Denn für diese Punkte sind die Funktionen $\alpha - \alpha_0$, $\beta - \beta_0$ gar nicht erklärt.}.

1. \emph{Eine Funktion $\eta$ in $\Omega$, die in allen Punkten, mit Ausnahme einer endlichen Anzahl, der Bedingung genügt}:
\Weq{e-3-194-5}{5}{\eta_0 = \left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0}
\emph{ist mit $\left(\dfrac{d\alpha}{d\beta}\right)$ identisch}.

Denn aus \Go{\Here-e-3-194-4}{(4)} und \Go{\Here-e-3-194-5}{(5)} folgt, daß die Funktion
\[\left(\frac{d\alpha}{d\beta}\right) - \eta\]
unendlich viele Nullpunkte hat und daher identisch verschwinden muß.

Die Formel \Go{\Here-e-3-194-5}{(5)} kann also gleichfalls als Definition des Differentialquotienten dienen.

Daraus ergeben sich einfach die Hauptsätze über die Differentialquotienten:

\NFolio{3}{681}2. \emph{Seien $\alpha, \beta, \gamma$ drei Funktionen in $\Omega$; dann ist}
\Weq{}{6}{\left(\frac{d\alpha}{d\beta}\right)\left(\frac{d\beta}{d\gamma}\right) = \left(\frac{d\alpha}{d\gamma}\right).}

Denn es ist für unendlich viele Punkte
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0 \left(\frac{\beta-\beta_0}{\gamma-\gamma_0}\right)_0 = \left(\frac{\alpha-\alpha_0}{\gamma-\gamma_0}\right)_0,\]
und daraus folgt wie bei 1. der Satz 2.

Demnach kann man jeder Funktion $\alpha$ in $\Omega$ eine Funktion $d\alpha$ so zuordnen, daß für irgend zwei dieser Funktionen:
\Weq{}{7}{\left(\frac{d\alpha}{d\beta}\right) = \frac{d\alpha}{d\beta}}
ein wirklicher Quotient zweier Funktionen $d\alpha, d\beta$ wird. Diese Funktionen nennen wir die \emph{Differentiale} von $\alpha, \beta$. Die Differentiale der Konstanten und nur diese sind gleich Null. Die anderen Differentiale sind alle vollständig bestimmt, wenn eines von ihnen willkürlich (z.\,B. konstant) angenommen ist.

3. \emph{Sind $\alpha, \beta, \gamma, \ldots$, beliebige Funktionen in $\Omega$, die einer Gleichung}
\Weq{}{8}{F(\alpha, \beta, \gamma, \ldots) = 0}
\emph{genügen, so ist}
\Weq{e-3-194-9}{9}{F'(\alpha)\,d\alpha + F'(\beta)\,d\beta + F'(\gamma)\,d\gamma + \cdots = 0.}

Um diesen Satz zu beweisen, nehme man einen Punkt $\mathfrak{P}$, in dem keine der Funktionen $\alpha, \beta, \gamma \ldots$ oder $d\alpha, d\beta, d\gamma, \ldots$ unendlich oder Null wird und auch die abgeleiteten $F'(\alpha), F'(\beta), F'(\gamma)$ nicht verschwinden, und ordnen wie in \Go{\Here-e-3-194-3}{(3)}\Sic{3x912} die Funktion $F$ nach Potenzen und Produkten von $\alpha - \alpha_0,\Br  \beta - \beta_0,\Br  \gamma - \gamma_0,\Br  \ldots$ Dann ergibt sich, daß die Gleichung \Go{\Here-e-3-194-9}{(9)} für unendlich viele Punkte, und mithin identisch erfüllt ist. Als Spezialfälle von \Go{\Here-e-3-194-9}{(9)} ergeben sich:
\Weq{e-3-194-10}{10}{\begin{aligned}
d(\alpha+\beta) &= d\alpha + d\beta,\\
d(\alpha\beta) &= \beta\,d\alpha + \alpha\,d\beta,\\
d\left(\frac{\alpha}{\beta}\right) &= \frac{\beta\,d\alpha - \alpha\,d\beta}{\beta^2}.
\end{aligned}}

Der Begriff des Differentials läßt sich ohne weiteres auf \emph{holomorphe Funktionale} übertragen, wenn die Funktionalvariablen als Konstanten betrachtet werden. Der Satz 3. und die daraus folgenden Formeln \Go{\Here-e-3-194-10}{(10)} gelten dann auch noch, wenn $\alpha, \beta, \gamma, \ldots$ holomorphe Funktionale sind und $F(\alpha, \beta, \gamma, \ldots)$ eine ganze rationale Funktion von $\alpha, \beta, \gamma, \ldots$, ist.

\NFolio{3}{682}Ist $\alpha$ eine ganze rationale Funktion von $z$, so ist $d\alpha/dz$ ebenfalls eine ganze rationale Funktion, nämlich die Derivierte von $\alpha$ nach $z$.

\WSec{3}{195}{Darstellung der Differentialquotienten durch Polygonquotienten.}{Darstellung der Differentialquotienten durch Polygonquotienten.}
Wir nehmen irgend eine Funktion $z$ der $n$ten Ordnung in $\Omega$ und eine Minimalbasis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ in bezug auf $z$. Alle ganzen Funktionen von $z$ des Körpers $\Omega$ sind dann in der Form darstellbar:
\Weq{e-3-195-1}{1}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n}
und gehen aus dem Basisfunktional
\Weq{e-3-195-2}{2}{\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_n\omega_n}
hervor, wenn für die Funktionalvariablen $t_1, t_2, \ldots, t_n$ ganze rationale Funktionen $x_1, x_2, \ldots, x_n$ von $z$ gesetzt werden.

Setzen wir, wie in \Go{\Here-s-3-184}{\S\,184},
\[N(t - \tau) = F(t, z),\]
so genügt $\tau$ der irreduzibeln rationalen Gleichung:
\[F(\tau, z) = 0,\]
und man erhält nach \Go{\Here-s-3-194}{\S\,194}, 3.:
\Weq{e-3-195-3}{3}{F'(\tau)\,d\tau + F'(z)\,dz = 0,}
und hierin ist $F'(\tau)$ das \emph{Verzweigungsfunktional} (\Go{\Here-s-3-184}{\S\,184}).

Nach \Go{\Here-e-3-195-1}{(1)} und \Go{\Here-e-3-195-2}{(2)} ist
\Weq{e-3-195-4}{4}{d\omega = d\tau + \omega_1\,dx_1 + \omega_2\,dx_2 + \cdots + \omega_n\,dx_n,}
wo in $d\tau$ die $t_i$ durch die $x_i$ zu ersetzen sind, und es folgt also aus \Go{\Here-e-3-195-3}{(3)} der Satz:

4. \emph{Ist $\omega$ eine ganze Funktion von $z$, so ist}
\Weq{}{5}{F'(\tau)\frac{d\omega}{dz} = -F'(z) + \omega_1\frac{dx_1}{dz} + \cdots + \omega_n\frac{dx_n}{dz}\Sic{3x913}}
\emph{ein ganzes Funktional.}

Andererseits ist $F'(\omega)$ nach \Go{\Here-s-3-182}{\S\,182}, 8. durch $F'(\tau)$ teilbar. Setzen wir also:
\Weq{}{6}{F'(\omega) = \varrho\,F'(\tau),}
so ist $\varrho$ ein ganzes Funktional, und aus \Go{\Here-e-3-195-4}{(4)} ergibt sich, wenn man die $t_i$ durch die $x_i$ ersetzt:
\Weq{}{7}{\Folio{3}{683}\begin{aligned}
-F'(z) &= F'(\omega)\left(\frac{d\omega}{dz} - \omega_1\frac{dx_1}{dz} - \cdots - \omega_n\frac{dx_n}{dz}\right)\\
&= \varrho\,F'(\tau)\left(\frac{d\omega}{dz} - \omega_1\frac{dx_1}{dz} - \cdots - \omega_n\frac{dx_n}{dz}\right),
\end{aligned}}
und daraus folgt, daß auch $F'(z)$ (nach Ersetzung der $t_i$ durch die $x_i$) durch $\varrho$ teilbar ist.

Wir nennen demnach, mit Rücksicht auf die geometrische Analogie, $\varrho$ das \emph{Funktional der Doppelpunkte} in $\omega, z$.

Ist $\mathfrak{P}$ ein Punkt, in dem $z$ endlich und $F'(\tau)$ von Null verschieden ist, der also kein Verzweigungspunkt in $z$ ist, so hat eine ganze Funktion $\omega$ von $z$ nach 4. in $\mathfrak{P}$ einen endlichen Differentialquotienten. Eine gebrochene Funktion $\eta$ von $z$, die in $\mathfrak{P}$ endlich ist, läßt sich als Quotient zweier ganzer Funktionen $\omega' : \omega$ darstellen, deren Nenner $\omega$ in $\mathfrak{P}$ nicht verschwindet.

Daraus folgt:
\[\frac{d\eta}{dz} = \frac{1}{\omega^2}\left(\omega'\frac{d\omega}{dz} - \omega\frac{d\omega'}{dz}\right),
\Sic{3x914}\]
und folglich ist $d\eta : dz$ im Punkt $\mathfrak{P}$ gleichfalls endlich.

Um das Verhalten eines beliebigen Differentialquotienten $d\alpha : d\beta$ in irgend einem Punkt $\mathfrak{P}$ zu erkennen, nehme man eine Funktion $z$, die in $\mathfrak{P}$ Null von der ersten Ordnung wird, und bezeichne mit $r, s$ die Ordnungszahlen von $\alpha - \alpha_0, \beta - \beta_0$ in Punkt $\mathfrak{P}$. Für\Sic{3x915} den Fall, daß $\alpha$ in $\mathfrak{P}$ unendlich wird, setze man $\alpha_0 = 0$ und erhält eine negative Ordnungszahl $r$. Entsprechendes gilt, wenn $\beta$ unendlich wird.

Dann ist nach \Go{\Here-s-3-185}{\S\,185}:
\Weq{}{8}{\begin{aligned}
\alpha - \alpha_0 &= z^r\alpha',\\
\beta - \beta_0 &= z^s\beta',
\end{aligned}}
worin $\alpha'$ und $\beta'$ Funktionen in $\Omega$ sind, die in $\mathfrak{P}$ weder Null noch unendlich werden.

Daraus ergibt sich nach \Go{\Here-s-3-194}{\S\,194}:
\[\begin{aligned}
\frac{d\alpha}{dz} &= r z^{r-1}\alpha' + z^r\frac{d\alpha'}{dz},\\
\frac{d\beta}{dz} &= s z^{s-1}\beta' + z^s\frac{d\beta'}{dz},
\end{aligned}\]
\Weq{}{9}{\Tight \frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta} = \frac{r + z\dfrac{d\alpha'}{\alpha'\,dz}}{s + z\dfrac{d\beta'}{\beta'\,dz}},}
\NFolio{3}{684}und wenn man in den Punkt $\mathfrak{P}$ geht:
\Weq{e-3-195-10}{10}{\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}\right)_0 = \frac{r}{s},}
was ein endlicher von Null verschiedener Wert ist.

Daraus folgt:

5. \emph{Die Ordnungszahl des \Example{29}Differentialquotienten $d\alpha : d\beta$ in irgend einem Punkt $\mathfrak{P}$ ist gleich der Differenz der Ordnungszahlen von $\alpha - \alpha_0$ und $\beta - \beta_0$.}

Ist $r > s$, oder $r < s$, so ist
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0 = 0 \text{ oder} = \infty,\]
und folglich nach \Go{\Here-e-3-195-10}{(10)} auch
\[\left(\frac{d\alpha}{d\beta}\right)_0 = 0 \text{ oder} = \infty.\]

Ist $r = s$, so folgt aus \Go{\Here-e-3-195-10}{(10)}
\Weq{}{11}{\left(\frac{d\alpha}{d\beta}\right)_0 = \left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0.}

\emph{Hier ist jede Spur der Variablen $z$ herausgefallen, und diese Formel gilt für jeden Punkt $\mathfrak{P}$ ohne Ausnahme}.

Danach lassen sich die Nullpunkte und Unendlichkeitspunkte der Differentialquotienten genau feststellen und damit diese Funktionen als \emph{Polygonquotienten} darstellen.

Ist $a$ die Ordnungszahl von $\alpha - \alpha_0$ in einem Punkt $\mathfrak{P}$ nach \Go{\Here-s-3-188}{\S\,188}, so enthält das Verzweigungspolygon $\mathfrak{Z}_\alpha$ den Punkt $\mathfrak{P}$ $a - 1$mal oder $-a-1$mal, je nachdem $a$ positiv oder negativ ist. Ist $a$ negativ, so enthält das Nennerpolygon $\mathfrak{A}$ von $\alpha$ den Punkt $\mathfrak{P}$ $(-a)$mal, und folglich ist in beiden Fällen der Punkt $\mathfrak{P}$ in $\mathfrak{Z}_\alpha : \mathfrak{A}^2$ $(a-1)$mal enthalten. Hat $\mathfrak{Z}_\beta, \mathfrak{B}, b$ die entsprechende Bedeutung für $\beta$, so enthält also der Quotient:
\[\frac{\mathfrak{Z}_\alpha \mathfrak{B}^2}{\mathfrak{Z}_\beta \mathfrak{A}^2}\]
$(a-b)$mal den Punkt $\mathfrak{P}$.

Die Ordnungszahl von $d\alpha : d\beta$ in $\mathfrak{P}$ ist aber nach 5. ebenso groß, und daraus ergibt sich die Darstellung:
\Weq{e-3-195-12}{12}{\frac{d\alpha}{d\beta} = \frac{\mathfrak{Z}_\alpha \mathfrak{B}^2}{\mathfrak{Z}_\beta \mathfrak{A}^2},}
worin, um es zu wiederholen, $\mathfrak{Z}_\alpha,\Br  \mathfrak{Z}_\beta$ die Verzweigungspolygone, $\mathfrak{A}, \mathfrak{B}$ die Nenner von $\alpha, \beta$ sind.

\NextFolio{3}{685}\WSec{3}{196}{Geschlecht des Körpers $\Omega$.}{Geschlecht des Körpers Ω.}
Da in einem Polygonquotienten Zähler und Nenner von gleicher Ordnung sind, so folgt aus der letzten Formel [\Go{\Here-e-3-195-12}{\S\,195, (12)}]:
\Weq{}{1}{w_\alpha - 2a = w_\beta - 2b.}

Bezeichnen wir also mit $n$ die Ordnung und mit $w$ die Verzweigungszahl für eine beliebige Variable, die, wie wir im \Go{\Here-s-3-193}{\S\,193} gesehen haben, eine gerade Zahl ist, so ist die ganze Zahl:
\Weq{e-3-196-2}{2}{p = \tfrac{1}{2}w - n + 1,}
eine zu dem Körper $\Omega$ gehörige invariante ganze Zahl, die das \Example{54}\emph{Geschlecht des Körpers} genannt wird. Daß diese Zahl nicht negativ sein kann, ergibt sich aus \Go{\Here-e-3-193-5}{\S\,193, (5)} und \Go{\Here-e-3-193-9}{(9)}, wonach
\Weq{}{3}{p = (r_2-1)+(r_3-1)+\cdots+(r_n-1)}
ist, und so aus lauter Summanden besteht, deren keiner negativ ist.

Zwei Funktionen $\alpha$, $\beta$ nennen wir ein \emph{primitives Paar} des Körpers $\Omega$, wenn alle Funktionen in $\Omega$ rational durch $\alpha$ und $\beta$ ausgedrückt werden können. Ist $\alpha$ von der $m$ten, $\beta$ von der $n$ten Ordnung, so ist nach \Go{\Here-s-3-171}{\S\,171} für ein primitives Paar notwendig und hinreichend, daß die zwischen $\alpha$ und $\beta$ bestehende irreduzible Gleichung:
\Weq{e-3-196-4}{4}{F(\overset{n}{\alpha},\overset{m}{\beta}) = 0}
in $\alpha$ vom $n$ten, in $\beta$ vom $m$ten Grade sei.

Es sollen die Funktionen $F'(\alpha)$, $F'(\beta)$ durch Polygonquotienten dargestellt werden. Wir setzen:
\Weq{e-3-196-5}{5}{\alpha = \dfrac{\mathfrak{M}}{\mathfrak{A}}, \quad \beta = \dfrac{\mathfrak{N}}{\mathfrak{B}},}
worin $\mathfrak{A}$, $\mathfrak{M}$ von der $m$ten, $\mathfrak{B}$, $\mathfrak{N}$ von der $n$ten Ordnung sind. $\mathfrak{A}$ hat dann mit $\mathfrak{M}$ und $\mathfrak{B}$ mit $\mathfrak{N}$ keinen Punkt gemein. Wir setzen:
\Weq{}{6}{\begin{aligned}
F(\alpha,\beta) &= a_0\alpha^n + a_1\alpha^{n-1} + \cdots + a_n,\\
F'(\alpha) &= na_0\alpha^{n-1} + (n-1)a_1\alpha^{n-2} + \cdots + a_{n-1},\\
\alpha F'(\alpha) &= -a_1\alpha^{n-1} - 2a_2\alpha^{n-2} - \cdots - na_n.
\end{aligned}}

Aus der zweiten dieser Gleichungen schließt man, daß im Nenner von $F'(\alpha)$ keine Punkte vorkommen, die nicht in $\mathfrak{A}$ oder in $\mathfrak{B}$ enthalten sind, und aus dem dritten\Sic{3x916} folgt, daß dieser Nenner höchstens $= \mathfrak{A}^{n-2}\mathfrak{B}^m$ sein kann. Wir setzen also:
\Weq{e-3-196-7}{7}{F'(\alpha) = \dfrac{\mathfrak{L}}{\mathfrak{A}^{n-2}\mathfrak{B}^m}.}

\NFolio{3}{686}Es soll jetzt bewiesen werden, daß $\mathfrak{L}$ durch das Verzweigungspolygon $\mathfrak{Z}_\beta$ teilbar ist.

Nehmen wir zunächst an, daß $\mathfrak{A}$ und $\mathfrak{B}$ relativ prim zu $\mathfrak{Z}_\beta$ seien; dann gibt es eine ganze rationale Funktion $x$ von $\beta$, die in keinem Punkt von $\mathfrak{Z}_\beta$ verschwindet, für die $\omega = x\alpha$ eine ganze Funktion von $\beta$ wird. Setzen wir
\[f(\omega) = x^n F(\alpha,\beta),\]
so ist:
\[f'(\omega) = x^{n-1}F'(\alpha).\]

Ist $\tau$ die Basisform von $\Omega$ in bezug auf $\beta$, so ist nach \Go{\Here-s-3-182}{\S\,182} $f'(\omega)$ durch $f'(\tau)$ teilbar, und da nach Voraussetzung $\beta$ in keinem Verzweigungspunkt unendlich wird, so ist $f'(\tau)$ und folglich auch $F'(\alpha)$ durch das Verzweigungspolygon $\mathfrak{Z}_\beta$ teilbar, und unsere Behauptung erwiesen. Wir setzen:
\[\mathfrak{L} = \mathfrak{R}\mathfrak{Z}_\beta,\]
\Weq{e-3-196-8}{8}{\Tight F'(\alpha) = \dfrac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}^{n-2}\mathfrak{B}^m}.}

Diese Formel ist hierdurch nur unter der Voraussetzung erwiesen, daß weder $\alpha$ noch $\beta$ in einem der Verzweigungspunkte unendlich wird.

Machen wir aber die lineare Substitution:
\Weq{e-3-196-9}{9}{\begin{aligned}
\alpha(\alpha_1+1) &= a\alpha_1,\\
\beta(\beta_1+1) &= b\beta_1,
\end{aligned}}
so ist nach \Go{\Here-s-3-190}{\S\,190}
\[\mathfrak{Z}_\beta = \mathfrak{Z}_{\beta_1},\]
und wir können die Konstanten $a$, $b$ so wählen, daß $\alpha_1$ und $\beta_1$ in keinem Punkte von $\mathfrak{Z}_\beta$ unendlich werden. Wir haben nur für $a$ und $b$ irgend konstante Werte zu nehmen, die $\alpha$ und $\beta$ in keinem Punkte von $\mathfrak{Z}_\beta$ annehmen.

Ist $F_1(\alpha_1,\beta_1)=0$ die zwischen $\alpha_1$, $\beta_1$ bestehende rationale Gleichung, so ist:
\[F_1(\alpha_1,\beta_1) = (\alpha_1+1)^n(\beta_1+1)^m F(\alpha,\beta),\]
oder auch nach \Go{\Here-e-3-196-9}{(9)}:
\[\alpha^n\beta^m F_1(\alpha_1,\beta_1) = a^n b^m \alpha_1^n \beta_1^m F(\alpha,\beta);\]
ferner $d\alpha : d\alpha_1 = \alpha^2 : a\alpha_1^2$, und folglich, mit Rücksicht auf $F=0$, $F_1=0$:
\Weq{e-3-196-10}{10}{\alpha^{n-2}\beta^m F_1'(\alpha_1) = a^{n-1}b^m \alpha_1^{n-2}\beta_1^m F'(\alpha).}

\NFolio{3}{687}Nach \Go{\Here-e-3-196-9}{(9)} verschwinden $\alpha_1$, $\beta_1$ in denselben Punkten und mit denselben Ordnungszahlen wie $\alpha$, $\beta$, und daraus ergeben sich, den Darstellungen \Go{\Here-e-3-196-2}{(2)} und \Go{\Here-e-3-196-4}{(4)}\Sic{3x917} entsprechend, die Polygondarstellungen:
\Weq{}{11}{\alpha_1 = \dfrac{\mathfrak{M}}{\mathfrak{A}_1}, \quad \beta_1 = \dfrac{\mathfrak{N}}{\mathfrak{B}_1},}
und aus \Go{\Here-e-3-196-5}{(5)}, \Go{\Here-e-3-196-7}{(7)} und \Go{\Here-e-3-196-10}{(10)}:
\Weq{}{12}{F_1'(\alpha_1) = \dfrac{\mathfrak{L}}{\mathfrak{A}_1^{n-2}\mathfrak{B}_1^m}.}

Damit ist die Formel \Go{\Here-e-3-196-8}{(8)} \emph{allgemein} bewiesen.

Setzt man nach \Go{\Here-e-3-194-9}{\S\,194, (9)}:
\[F'(\alpha)\,d\alpha + F'(\beta)\,d\beta = 0,\]
so folgt aus \Go{\Here-e-3-196-8}{(8)} und \Go{\Here-e-3-195-12}{\S\,195, (12)}:
\Weq{}{13}{F'(\beta) = \dfrac{\mathfrak{R}\mathfrak{Z}_\alpha}{\mathfrak{A}^n\mathfrak{B}^{m-2}}.}

Beide Ableitungen $F'(\alpha)$, $F'(\beta)$ verschwinden also in den Punkten von $\mathfrak{R}$, und $\mathfrak{R}$ heißt das Polygon der Doppelpunkte in $(\alpha,\beta)$.

Die Ordnung von $\mathfrak{A}^n\mathfrak{B}^{m-2}$ ist $2n(m-1)$ und daraus ergibt sich für die Ordnung $2r$ von $\mathfrak{R}$ eine gerade Zahl, nämlich:
\[2r = 2n(m-1) - w_\alpha = 2m(n-1) - w_\beta,\]
und für das Geschlecht $p$ ergibt sich nach \Go{\Here-e-3-196-2}{(2)}:
\Weq{}{14}{p = (n-1)(m-1) - r.}

\UnitStart{c-3-27}{3}{Abschnitt 27. Algebraische und Abelsche Differentiale.}{Band III, Abschnitt 27}
\NextFolio{3}{688}\ChapterHead{Siebenundzwanzigster Abschnitt.}{Algebraische und Abelsche Differentiale.}
\WSec{3}{197}{Differentiale in $\Omega$.}{Differentiale in Ω.}
Sind $z$ und $z_1$ zwei Variable in $\Omega$ von den Ordnungen $n$, $n_1$ mit den Unterecken $\mathfrak{U}$, $\mathfrak{U}_1$, mit den Verzweigungsecken: $\mathfrak{Z}$, $\mathfrak{Z}_1$, den Verzweigungszahlen $w$, $w_1$, so ist nach \Go{\Here-e-3-195-12}{\S\,195, (12)}
\[\dfrac{dz}{dz_1} = \dfrac{\mathfrak{Z}\mathfrak{U}_1^2}{\mathfrak{Z}_1\mathfrak{U}^2}.\]

Setzt man
\Weq{e-3-197-1}{1}{\omega = \dfrac{\mathfrak{A}\mathfrak{U}^2}{\mathfrak{B}\mathfrak{Z}}, \quad \omega_1 = \dfrac{\mathfrak{A}\mathfrak{U}_1^2}{\mathfrak{B}\mathfrak{Z}_1},}
so wird hiernach
\Weq{}{2}{\omega\,dz = \omega_1\,dz_1.}

Ist $\mathfrak{A}\mathfrak{U}^2$ äquivalent mit $\mathfrak{B}\mathfrak{Z}$, so ist $\omega$ eine Funktion in $\Omega$, und $\omega_1$ ist gleichfalls eine Funktion in $\Omega$. Sind $a$, $b$ die Ordnungen von $\mathfrak{A}$ und $\mathfrak{B}$, so ist [\Go{\Here-e-3-196-2}{\S\,196, (2)}]
\Weq{}{3}{\begin{aligned}
b+w &= a+2n,\\
a &= b+2p-2,
\end{aligned}}
wenn $p$ das Geschlecht des Körpers $\Omega$ ist.

Wir setzen jetzt in einer neuen symbolischen Bezeichnung
\Weq{}{4}{dz = \dfrac{\mathfrak{Z}}{\mathfrak{U}^2},}
\Weq{e-3-197-5}{5}{\Tight \omega\,dz = dJ = \dfrac{\mathfrak{A}}{\mathfrak{B}},}
und nennen diese Ausdrücke die zum Körper $\Omega$ gehörigen \emph{Differentiale}.

Im Zähler und Nenner $\mathfrak{A}$, $\mathfrak{B}$ eines Differentials können gemeinschaftliche Faktoren zugefügt oder weggelassen werden. Haben $\mathfrak{A}$ und $\mathfrak{B}$ keinen gemeinschaftlichen Teiler, so heißt $\mathfrak{A}$ das \emph{Obereck}, $\mathfrak{B}$ das \emph{Untereck} des Differentials $dJ$.

\NFolio{3}{689}Die Bezeichnung \Go{\Here-e-3-197-5}{(5)} eines Differentials unterscheidet sich von
der ähnlichen Bezeichnung der \emph{Funktionen} in $\Omega$ dadurch, daß
der Grad des Zählers um $(2p - 2)$ höher ist als der des Nenners.

Die in \Go{\Here-s-3-194}{\S\,194} definierte\Sic{3x918} Differentiale $d\alpha$ der Funktionen in
$\Omega$ sind spezielle Fälle der allgemeinen Differentiale \Go{\Here-e-3-197-5}{(5)}. Denn
nicht alle diese $dJ$ sind Differentiale von Funktionen in $\Omega$.
Wir unterscheiden \emph{eigentliche Differentiale} $d\alpha$, d.\,h. solche,
die Differentiale von Funktionen in $\Omega$ sind, und \emph{uneigentliche
oder Abelsche Differentiale} $dJ$, die das nicht sind. Für die
letzteren hat $J$ selbst keine Bedeutung und erhält eine solche
erst in der Integralrechnung, die der rein arithmetischen Methode
nicht zugänglich ist.

Ist $z$ eine beliebige Variable in $\Omega$ und $dJ$ ein Differential,
so ist $dJ:dz$ eine Funktion in $\alpha$\Sic{3x919},
und $dJ:dz$ ist ein \emph{Differentialquotient}.
Wir unterscheiden auch hier \emph{eigentliche und uneigentliche
Differentialquotienten}. Der Quotient zweier Differentiale $dJ:dJ'$
ist gleichfalls immer eine Funktion in $\Omega$ und kann ebenfalls
ein Differentialquotient genannt werden.

Damit ein Polygonquotient $\mathfrak{A}:\mathfrak{B}$ das Symbol für ein Differential
sein kann, ist notwendig, daß die Differenz $(a - b)$ der Ordnungen von
$\mathfrak{A}$ und $\mathfrak{B}$ gleich $(2p - 2)$ sei. Aber diese Bedingung ist nicht
hinreichend; es kommt noch hinzu, daß eine Variable $z$ in $\Omega$
existieren muß, für die
\Weq{e-3-197-6}{6}{\mathfrak{U}^2\mathfrak{A} \sim \mathfrak{Z}\mathfrak{B}}
ist. Ist diese Forderung befriedigt, so bleibt sie erhalten, wenn
$z$ durch irgend eine andere Variable in $\Omega$ und $\mathfrak{A}$ und $\mathfrak{B}$ durch
äquivalente Polygone ersetzt werden. Sind also $\mathfrak{A}'$, $\mathfrak{A}''$, \dots{} Polygone
der durch $\mathfrak{A}$ bestimmten Klasse $A$, so sind $\mathfrak{A}':\mathfrak{B}$, $\mathfrak{A}'':\mathfrak{B}$, \dots{}
gleichfalls Differentiale.

Ist
\[A = (\mathfrak{A}_1,\ \mathfrak{A}_2,\ \mathfrak{A}_3,\ \dots)\]
und $\mathfrak{A}_1$, $\mathfrak{A}_2$, $\mathfrak{A}_3$, \dots{} eine Basis von $A$, so sind die entsprechenden
Differentialquotienten
\[\frac{dJ_1}{dz},\ \frac{dJ_2}{dz},\ \frac{dJ_3}{dz},\ \dots\]
die Basis einer Funktionenschar von endlicher Dimension, und wir
können
\[(dJ_1,\ dJ_2,\ dJ_3,\ \dots)\]
die Basis einer Schar von Differentialen von derselben Dimension
nennen.

\NFolio{3}{690}Jedes Differential $dJ$, dessen Untereck $\mathfrak{B}$ oder ein Teiler
von $\mathfrak{B}$ ist, kann dann in der Form dargestellt werden:
\Weq{}{7}{dJ = c_1dJ_1 + c_2dJ_2 + c_3dJ_3 + \cdots}
mit konstanten Koeffizienten.

Die einfachsten Differentiale sind die, deren Untereck das
Nulleck ist, und deren Oberecke $\mathfrak{W}$ also von der Ordnung
$(2p - 2)$ sind. Diese heißen \Example{28}\emph{Differentiale erster Gattung}
und werden mit $dW$ bezeichnet. Sie sind dadurch charakterisiert,
daß für jede Variable $z$ die Polygone $\mathfrak{U}^2\mathfrak{W}$ und $\mathfrak{Z}$ äquivalent sein
müssen, und die $\mathfrak{W}$ bilden also, ihre Existenz vorausgesetzt, eine
Polygonklasse $W$, deren Dimension zu bestimmen ist.

Das Polygon $\mathfrak{W}$ heißt das Grundpolygon des Differentials $dW$
und wird ein \emph{vollständiges Polygon erster Gattung genannt}. Ist
$\mathfrak{W} = \mathfrak{A}\mathfrak{B}$, so heißen auch $\mathfrak{A}$ und $\mathfrak{B}$ Polygone erster
Gattung und zwar \emph{Ergänzungspolygone} voneinander.

Jedes Polygon, das nicht Teiler eines vollständigen Polygons
erster Gattung ist, heißt von der \emph{zweiten Gattung}.

Ist $\mathfrak{A}$ ein Polygon erster Gattung, so ist auch jedes mit $\mathfrak{A}$
äquivalente Polygon $\mathfrak{A}'$ von der ersten Gattung, und wir nennen
die Klasse $A$ von $\mathfrak{A}$ eine \emph{Klasse erster Gattung}. Denn ist
$\mathfrak{A}\mathfrak{B} = \mathfrak{W}$, so ist $AB = W$, wenn $B$ die Klasse von $\mathfrak{B}$ ist, und
es ist $\mathfrak{A}'\mathfrak{B} = \mathfrak{W}'$ mit $\mathfrak{W}$ äquivalent, also von der ersten Gattung.

Ist also $q$ die Anzahl der linear unabhängigen Polygone
erster Gattung, die durch ein Polygon der Klasse $A$ teilbar sind,
so ist nach \Go{\Here-e-3-192-14}{\S\,192, (14)}
\Weq{}{8}{q = (A,\ W) = (O,\ B),}
also gleich der Dimension der Ergänzungsklasse.

Ist $A$ eine Klasse zweiter Gattung, so gibt es kein durch
$\mathfrak{A}$ teilbares Polygon erster Gattung, und es ist
\[(A,\ W) = 0.\]

\WSec{3}{198}{Die Polygonschar erster Gattung.}{Die Polygonschar erster Gattung.}
Um die Dimension $(O, W)$ der Polygonschar erster Gattung zu
bestimmen und damit zugleich ihre Existenz nachzuweisen, nehmen
wir eine beliebige Variable $z$ in $\Omega$ mit dem Verzweigungseck
$\mathfrak{Z}$ und dem Untereck $\mathfrak{U}$. Ist $dW$ ein Differential erster Gattung,
so ist
\Weq{}{1}{w = \frac{dW}{dz} = \frac{\mathfrak{W}\mathfrak{U}^2}{\mathfrak{Z}}}
\NFolio{3}{691}eine Funktion in $\Omega$, die wir einen \emph{Differentialquotienten}
erster Gattung nennen.

Ist $\mathfrak{P}$ ein Punkt, in dem $(z - z_0)$ unendlich klein von der
Ordnung $e$ wird, so kommt dieser Punkt $(e - 1)$ mal in $\mathfrak{Z}$ vor,
und folglich ist $[w(z - z_0)]_0 = 0$. Wird $z$ in einem anderen
Punkte $\mathfrak{P}$ unendlich in der $e$ten Ordnung, so kommt dieser
Punkt $e$ mal in $\mathfrak{U}$ und $(e - 1)$ mal in $\mathfrak{Z}$ vor, also einmal im
Zähler von $wz$, und folglich ist auch in diesem Punkte $(wz)_0 = 0$,
und diese beiden Forderungen, nämlich:

a) In jedem Punkte, in dem $z$ einen endlichen Wert $z_0$ hat,
ist $[w(z - z_0)]_0 = 0$;

b) In einem Punkte, in dem $z$ unendlich wird, ist $(wz)_0 = 0$,
sind auch ausreichend, einen Differentialquotienten erster Gattung
$w$ zu definieren.

Um die erste Bedingung zu erfüllen, nehmen wir eine
Minimalbasis nach $z$:
\Weq{e-3-198-2}{2}{\omega_1,\ \omega_2,\ \dots,\ \omega_n,}
setzen
\Weq{e-3-198-3}{3}{a_{r,\,s} = S(\omega_r\omega_s),}
so daß
\Weq{}{4}{\Delta = \sum \pm a_{1,1}a_{2,2}\dots a_{n,n}}
die Körperdiskriminante (nach $z$) ist, und bestimmen eine Basis
\Weq{e-3-198-5}{5}{\varepsilon_1,\ \varepsilon_2,\ \dots,\ \varepsilon_n}
aus den Gleichungen:
\Weq{e-3-198-6}{6}{\omega_r = \sum a_{r,\,i}\varepsilon_i.}

Ist $(r, s)$ ein Zeichen, das $= 0$ ist, wenn $r$ und $s$ verschieden
sind, und $= 1$, wenn $r = s$ ist, so kann man die rationalen
Funktionen $a'_{r,\,s}$ von $z$ so bestimmen, daß
\Weq{e-3-198-7}{7}{\sum\limits^{i} a_{i,\,r}a'_{i,\,s} = (r,\ s)}
wird, und erhält aus \Go{\Here-e-3-198-6}{(6)}:
\Weq{}{8}{\varepsilon_r = \sum\limits^{i} a'_{i,\,r}\omega_i,}
und die Größen $a'_{r,\,s}$ haben keinen anderen Nenner als $\Delta$.
Daraus ergibt sich wegen \Go{\Here-e-3-198-3}{(3)} und \Go{\Here-e-3-198-7}{(7)}:
\Weq{e-3-198-9}{9}{\begin{aligned}
S(\varepsilon_r\omega_s) &= (r,\ s), \\
a'_{r,\,s} &= S(\varepsilon_r\varepsilon_s).
\end{aligned}}

\NFolio{3}{692}Ist umgekehrt für ein Funktionensystem $\eta_1$, $\eta_2$, \dots, $\eta_n$ die
Bedingung
\Weq{e-3-198-10}{10}{S(\eta_r\omega_s) = (r,\ s)}
befriedigt, so ist $\eta_r = \varepsilon_r$; denn setzt man
\[\eta_r = \sum\limits^{i} x_{i,\,r}\varepsilon_i,\]
so folgt aus \Go{\Here-e-3-198-9}{(9)} und \Go{\Here-e-3-198-10}{(10)} $x_{r,\,s} = (r,\ s)$. Demnach sind die Bedingungen
\Go{\Here-e-3-198-9}{(9)} und \Go{\Here-e-3-198-6}{(6)} vollständig gleichbedeutend.

Die Größen $\varepsilon_i$ bilden eine Basis von $\Omega$, sind aber nicht
ganze Funktionen. Die Basen \Go{\Here-e-3-198-5}{(5)} und \Go{\Here-e-3-198-2}{(2)} heißen \emph{zueinander
komplementär}.

Die Größen
\Weq{e-3-198-11}{11}{\Delta\varepsilon_1,\ \Delta\varepsilon_2,\ \dots,\ \Delta\varepsilon_n}
sind ganze Funktionen, und wenn $t_1$, $t_2$, \dots, $t_n$ Funktionalvariablen
sind, so ist
\Weq{}{12}{\Delta(\varepsilon_1t_1 + \varepsilon_2t_2 + \cdots + \varepsilon_nt_n) = \Delta\varepsilon}
der größte gemeinschaftliche Teiler der Funktionen \Go{\Here-e-3-198-11}{(11)}.

Ist
\Weq{}{13}{r = (z - c_1)(z - c_2)(z - c_3)\dots}
das Produkt aller voneinander verschiedenen Linearfaktoren von
$\Delta$ und
\Weq{}{14}{\varkappa = \pi_1\pi_2\pi_3\dots}
das Produkt der verschieden in $\Delta$ aufgehenden Primfunktionale,
so können wir jede durch $r$ teilbare ganze Funktion $\varrho$ von $z$
in $\Omega$ in die Form setzen:
\[\varrho = r(x_1\varepsilon_1 + x_2\varepsilon_2 + \cdots + x_n\varepsilon_n),\]
worin die $x_1$, $x_2$, \dots, $x_n$ rationale Funktionen von $z$ sind. Dann
erhält man nach \Go{\Here-e-3-198-9}{(9)}
\[rx_i = S(\varrho\omega_i),\]
und da $\varrho\omega_i$ durch jeden Primfaktor von $r$ teilbar ist, so ist
$S(\varrho\omega_i)$ nach dem Satz \Go{\Here-s-3-184}{\S\,184}, 7. eine durch $r$ teilbare ganze
Funktion in $Z$,
und folglich $x_i$ eine ganze rationale Funktion.

Hieraus folgt, daß
\[\Delta\varrho = r(x_1\Delta\varepsilon_1 + x_2\Delta\varepsilon_2 + \cdots + x_n\Delta\varepsilon_n)\]
durch $r\varepsilon\Delta$ teilbar ist, und daß sonach $r\varepsilon$ ein in $\varrho$ aufgehendes
ganzes Funktional ist.

Wäre $\pi$ ein nicht in $\varkappa$ enthaltener Primfaktor von $r\varepsilon$, so
könnte man $\varrho$ so annehmen, daß es nicht durch $\pi$ teilbar ist,
\NFolio{3}{693}und $\varrho$ könnte nicht durch $r\varepsilon$ teilbar sein. Ebenso schließt man,
daß jeder der Primfaktoren $\pi_1, \pi_2, \ldots$, aber keiner mehr als einmal
in $r\varepsilon$ aufgeht; also ist, von Einheitsfaktoren abgesehen,
\Weq{}{15}{r\varepsilon = \varkappa.}

Also genügt jede der Funktionen $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_n$ der Bedingung a).
Umgekehrt ist auch jede dieser Bedingung genügende Funktion $w$
in der Form enthalten:
\Weq{e-3-198-16}{16}{w = x_1\varepsilon_1 + x_2\varepsilon_2 + \cdots + x_n\varepsilon_n,}
worin die $x_1, x_2, \ldots, x_n$ ganze rationale Funktionen von $z$ sind.

Denn es ist $rw$ eine durch $\varkappa$ teilbare ganze Funktion, und
folglich nach \Go{\Here-e-3-198-9}{(9)}, \Go{\Here-e-3-198-16}{(16)} und \Go{\Here-s-3-184}{\S\,184}, 7.:
\[S(rw\omega_i) = rx_i\]
eine durch $r$ teilbare ganze Funktion von $z$, folglich
\Weq{e-3-198-17}{17}{x_i = S(w\omega_i).}

Um also die Differentialquotienten erster Gattung zu erhalten,
hat man unter den Funktionen \Go{\Here-e-3-198-16}{(16)} die auszusuchen, die
der Bedingung b) genügen.

Zu dem Zweck nehmen wir für \Go{\Here-e-3-198-2}{(2)} die in \Go{\Here-s-3-193}{\S\,193} betrachtete
Normalbasis
\[\lambda_1, \lambda_2, \ldots, \lambda_n\]
und bezeichnen die dazu \Example{83}komplementäre Basis mit
\[\mu_1, \mu_2, \ldots, \mu_n,\]
die durch
\Weq{}{18}{S(\lambda_r\mu_s) = (r, s)}
definiert ist.

Setzen wir dann
\Weq{e-3-198-19}{19}{w = y_1\mu_1 + y_2\mu_2 + \cdots + y_n\mu_n,}
so ist, wenn $r_i$ der Exponent von $\lambda_i$ ist, nach \Go{\Here-e-3-198-17}{(17)}
\[\frac{y_i}{z^{r_i-1}} = S\!\left(wz\frac{\lambda_i}{z^{r_i}}\right)\!.\]

Nach der Definition von $r_i$ ist $\lambda_i:z^{r_i}$ für $z=\infty$ endlich und
$wz$ verschwindet wegen b). Folglich muß $y_i:z^{r_i-1}$ für $z=\infty$
verschwinden, d.\,h. $y_i$ kann höchstens vom Grade $(r_i-2)$ sein
und enthält daher höchstens $r_i-1$ konstante Koeffizienten.

Da $\mu_1=1$\Sic{3x920}, $r_1=0$ ist und der Grad von $y_1$ nicht negativ
sein kann, so muß $y_1$ identisch Null sein und es folgt
\[S(w) = 0.\]

\NFolio{3}{694}Dies ist das \emph{Abelsche Theorem für die Differentialquotienten
erster Gattung}.

Um zu zeigen, daß diese Forderung über die $y_i$ für die Erfüllung
von b) auch genügt, betrachten wir die Funktionen in $\Omega$
als Funktionen von $z' = 1:z$. Für diese bildet
\[\lambda_1' = z'^{r_1}\lambda_1,\quad \lambda_2' = z'^{r_2}\lambda_2,\quad \ldots,\quad \lambda_n' = z'^{r_n}\lambda_n\]
nach \Go{\Here-s-3-193}{\S\,193}, 6. eine Minimalbasis, und
\[\mu_1' = z^{r_1}\mu_1,\quad \mu_2' = z^{r_2}\mu_2,\quad \ldots,\quad \mu_n' = z^{r_n}\mu_n\]
ist nach \Go{\Here-e-3-198-10}{(10)} die dazu komplementäre Basis. Folglich ist $z'\mu' = 0$
für $z' = 0$ [nach a), auf $z'$ angewandt], also
\[z^{r_i-1}\mu_i = 0,\]
\[\Tight zy_i\mu_i = \frac{y_i}{z^{i-2}}z^{r_i-1}\mu_i = 0 \text{ für } z = \infty,
\Sic{3x921}\]
wenn der Grad von $y_i$ nicht höher als $(r_i-1)$\Sic{3x922} ist.

Damit ist nachgewiesen, daß alle in der Form \Go{\Here-e-3-198-19}{(19)} enthaltenen
Funktionen, in denen die $y_i$ ganze rationale Funktionen
von $z$, höchstens vom Grade $r_i-2$ sind, Differentialquotienten
erster Gattung sind, und daß auch umgekehrt in dieser Form
alle Differentialquotienten erster Gattung darstellbar sind, und
es folgt der Hauptsatz:

1. \emph{Die Klasse der Differentiale erster Gattung
ist von der Dimension}
\[(O,W) = (r_2-1)+(r_3-1)+\cdots+(r_n-1) = p.\]

Hieraus ergibt sich noch folgendes: Ist $A$ eine beliebige
Polygonklasse von der Ordnung $a$ und $W$ die Hauptklasse erster
Gattung, so ist nach \Go{\Here-e-3-192-14}{\S\,192, (14)}:
\[(A, W) \geqq (O, W) - a = p - a,\]
also, wenn $a \leqq p - 1$ ist:
\[(A, W) \geqq 1.\]

Es gibt also, wenn $a$ kleiner als $p$ ist, immer Polygone erster
Gattung, die durch $\mathfrak{A}$ teilbar sind, und daraus folgt:

2. \emph{Jedes Polygon von $(p-1)$ter und niedrigerer
Ordnung ist von der ersten Gattung.}

Nach \Go{\Here-s-3-192}{\S\,192}, 5. kann man, wenn $m$ nicht größer als $p$ ist,
ein $m$-Eck $\mathfrak{M}$ so wählen, daß, wenn $M$ die durch $\mathfrak{M}$ bestimmte
Klasse ist,
\[(M, W) = p - m\]
\NFolio{3}{695}wird, und wenn man hier $m=p$ setzt, so folgt, daß es Klassen
der Ordnung $p$ von der zweiten Gattung gibt.

\WSec{3}{199}{Der \Example{141}Riemann-Rochsche Satz.}{Der Riemann-Rochsche Satz.}
Das unter dem Namen des Riemann-Rochschen Satzes
bekannte Theorem hat den Zweck, die Dimensionen von Polygonklassen
zu bestimmen.

Wir betrachten zunächst eine \emph{eigentliche Polygonklasse}
$A$ von der Ordnung $n$, nehmen darin zwei teilerfremde
Polygone $\mathfrak{A}$, $\mathfrak{A}'$ und setzen:
\[z = \frac{\mathfrak{A}'}{\mathfrak{A}}.\]

Ist dann $\mathfrak{A}''$ ein anderes Polygon derselben Klasse, so
setzen wir
\[\omega = \frac{\mathfrak{A}''}{\mathfrak{A}},\quad \frac{\omega}{z} = \frac{\mathfrak{A}''}{\mathfrak{A}'}.\]

Es ist also $\omega$ eine ganze Funktion von $z$, und $\omega:z$ eine
ganze Funktion von $1:z$. Wenn also $\omega$ nicht konstant ist, so ist
der Exponent $r$ von $\omega$ gleich 1. Umgekehrt ist auch jede ganze
Funktion $\omega$ von $z$ vom Exponenten 0 oder 1 in der Form
$\mathfrak{A}'':\mathfrak{A}$ darstellbar.

Wir erhalten also die ganze Klasse $A$ aus der Gesamtheit
der ganzen Funktionen von $z$, deren Exponent $\leqq 1$ ist. Diese
erhalten wir aber leicht aus der Normalbasis $(\lambda_1, \lambda_2, \ldots, \lambda_n)$ in $z$,
mit der Reihe der Exponenten $r_1, r_2, \ldots, r_n$ (\Go{\Here-s-3-193}{\S\,193}). Ist $\lambda_s$ die
letzte dieser Funktionen, deren Exponent gleich 1 oder 0 ist, so
ist jede ganze Funktion, deren Exponent $\leqq 1$ ist, in der Form
\Weq{e-3-199-1}{1}{\omega = c_0 z + c_1\lambda_1 + c_2\lambda_2 + \cdots + c_s\lambda_s}
darstellbar ($c_0$ muß konstant sein, weil es nach der Definition
der Normalbasis eine ganze Funktion sein muß, und wenn sein
Exponent positiv wäre, so wäre der Exponent von $\omega$ größer als
eins). Demnach ist
\Weq{e-3-199-2}{2}{(O, A) = s + 1,}
und diese Zahl ist also immer $\leqq n + 1$.

Die obere Grenze $n+1$ wird nur dann erreicht, wenn alle
$r_2, r_3, \ldots, r_n = 1$ und folglich $p = 0$ ist.

Da in einer eigentlichen Klasse mindestens zwei Polygone
enthalten sind, also $(O, A) \geqq 2$ sein muß, so kann $n = 1$ nur
in dem Falle $p = 0$ vorkommen.

\NFolio{3}{696}Eine Funktion $z$, die nur in je einem Punkte 0 und $\infty$ wird,
also die Ordnung 1 hat, gibt es daher nur in dem Falle $p = 0$.
Jede Funktion in $\Omega$ \emph{ist durch} ein solches $z$ \emph{rational darstellbar}
\footnote{Dieser Funktionenkörper führt zu den von den Geometern so
genannten „\emph{Unikursalkurven}“.}.

Wenn $r_i > 2$ ist, so sind $\mu_i$ und $z\mu_i$ nach \Go{\Here-s-3-198}{\S\,198} Differentialquotienten
erster Gattung. Es gibt also nach \Go{\Here-e-3-199-1}{(1)} Polygone $\mathfrak{W}$, $\mathfrak{W}'$
von der ersten Gattung, die der Bedingung genügen:
\[\mu_i = \frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad \mu_i z = \frac{\mathfrak{A}^2\mathfrak{W}'}{\mathfrak{Z}},\quad z = \frac{\mathfrak{W}'}{\mathfrak{W}} = \frac{\mathfrak{A}'}{\mathfrak{A}},\]
und da $\mathfrak{A}$, $\mathfrak{A}'$ teilerfremd sind, so muß $\mathfrak{A}$ in $\mathfrak{W}$, $\mathfrak{A}'$ in $\mathfrak{W}'$ aufgehen.
Es ist also $A$ eine Klasse erster Gattung.

Ist $A$ eine Klasse zweiter Gattung, so sind also alle Exponenten
$r_1, r_2, \ldots, r_n$ gleich 2 oder kleiner als 2, und es ist im
besonderen $r_{s+1}=2, r_{s+2}=2, \ldots, r_n=2$. Folglich ist
\[p = (r_2-1)+(r_3-1)+\cdots+(r_n-1) = n-s,\]
und wir haben nach \Go{\Here-e-3-199-2}{(2)} den Satz:

3. \emph{Die Dimension einer eigentlichen Klasse $A$ von
der zweiten Gattung ist}
\Weq{e-3-199-3}{3}{(O,A) = n - p + 1.}

Ist ferner $A$ eine eigentliche Klasse erster Gattung und
\Weq{}{4}{AB = W}
die vollständige Klasse erster Gattung, so nehme man ein Polygon $\mathfrak{B}$
in $B$ und bilde die Differentialquotienten erster Gattung:
\[w = \frac{\mathfrak{A}^3\mathfrak{B}}{\mathfrak{Z}},\quad zw = \frac{\mathfrak{A}^2\mathfrak{A}'\mathfrak{B}}{\mathfrak{Z}},\]
und diese Form bleibt erhalten, wenn $\mathfrak{B}$ durch ein äquivalentes
Polygon $\mathfrak{B}'$ ersetzt wird. Die Dimension $(O, B)$ ist also so groß
wie die Dimension der Schar der Differentialquotienten erster
Gattung $w$, die die Eigenschaft haben, daß auch $zw$ noch von
der ersten Gattung ist. Damit dies der Fall sei, dürfen in dem
Ausdruck:
\[w = y_1\mu_1 + y_2\mu_2 + \cdots + y_n\mu_n\]
die Grade der Funktionen $y_1, y_2, \ldots, y_n$ nur bis zu der Höhe
$r_1-2, r_2-2, \ldots, r_n-2$\Sic{3x923}, ansteigen, und daraus folgt:
\Weq{}{5}{\Folio{3}{697}\begin{aligned}
(O, B) &= (r_{s+1} - 2) + (r_{s+2} - 2) + \cdots + (r_n - 2), \\
p &= (r_{s+1} - 1) + (r_{s+2} - 1) + \cdots + (r_n - 1), \\
(O, B) &= p - n + s,
\end{aligned}}
und nach \Go{\Here-e-3-199-2}{(2)}:
\[(O, A) - (O, B) = n - p + 1.\]

Nun ist nach \Go{\Here-e-3-192-14}{\S\,192, (14)} $(O, B) = (A, W)$, und wir haben
den Riemann-Rochschen Satz für Klassen erster Gattung:

4. \emph{Die Dimension einer eigentlichen Klasse $A$
erster Gattung ist}
\Weq{e-3-199-6}{6}{(O, A) = n - p + 1 + (A, W).}

Diese Formel schließt \Go{\Here-e-3-199-3}{(3)} in sich, weil für Polygone zweiter
Gattung $(A, W) = 0$ ist.

Da die Dimension einer eigentlichen Klasse mindestens
gleich 2 ist, so folgt für eine Klasse zweiter Gattung:
\[n \geqq p + 1,\]
und hierin ist der Beweis eines Satzes von Riemann enthalten:

5. \emph{Eine Funktion, deren Ordnung kleiner als
$(p + 1)$ ist, ist von der ersten Gattung.}

Es folgt weiter daraus, daß die Klasse $W$ der Polygone
erster Gattung eine eigentliche ist. Denn angenommen, $W$ habe
den Teiler $\mathfrak{M}$, und es sei $W = \mathfrak{M} A$, so wäre $(O, W) = (O, A)$
$= p$. Nimmt man $\mathfrak{A}$ in $A$ relativ prim zu $\mathfrak{M}$, so gibt es in $W$ nur
ein durch $\mathfrak{A}$ teilbares Polygon, nämlich $\mathfrak{A}\mathfrak{M}$, und folglich ist
$(A, W) = 1$. Demnach gibt die Formel \Go{\Here-e-3-199-6}{(6)}:
\[n = 2p - 2,\]
also gleich der Ordnung von $W$. Die Ordnung von $A$ ist also
ebenso groß\ wie die von $W$, und folglich $\mathfrak{M} = \mathfrak{O}$.

Der Satz 4. gilt unverändert auch für uneigentliche Klassen.
Um das nachzuweisen, sei zunächst $A$ von der ersten Gattung
und vom Teiler $\mathfrak{M}$:
\Weq{e-3-199-7}{7}{\begin{aligned}
A &= \mathfrak{M} A', \\
AB &= W, \\
A'B' &= W, \\
B' &= \mathfrak{M} B, \quad (\S\,192,\,8.) \\
(A', W) &= (O, B').
\end{aligned}}

Die Ordnungen von $\mathfrak{M}, A, B$ seien $m, a, b$, also $a + b$ die
Ordnung von $W$, d.\,h.
\Weq{e-3-199-8}{8}{a + b = 2(p - 1).}

\NFolio{3}{698}Nach \Go{\Here-e-3-199-7}{(7)} und \Go{\Here-s-3-192}{\S\,192} ist
\Weq{}{9}{(O, B) \geqq (O, B') - m,}
und nach \Go{\Here-e-3-199-6}{(6)}, angewandt auf $A'$:
\[(O, A) = (O, A') = a - m - p + 1 + (O, B'),\]
also nach \Go{\Here-e-3-199-8}{(8)}:
\[(O, A) - \tfrac{1}{2} a \leqq (O, B) - \tfrac{1}{2} b.\]

Da wir aber $A$ und $B$ vertauschen können, so ergibt sich
hieraus
\[(O, A) - \tfrac{1}{2} a = (O, B) - \tfrac{1}{2} b,\]
und wenn man
\[(O, B) = (A, W),\]
\[\Tight \tfrac{1}{2}(a - b) = a - p + 1\]
setzt:
\[(O, A) = a - p + 1 + (A, W)\]
in genauer Übereinstimmung mit \Go{\Here-e-3-199-6}{(6)}.

Um auch für uneigentliche Klassen zweiter Gattung den
entsprechenden Satz abzuleiten, sei
\Weq{}{10}{A = \mathfrak{M} A'}
eine uneigentliche Klasse zweiter Gattung vom Teiler $\mathfrak{M}$.

In einer eigentlichen Klasse zweiter Gattung, $C$, deren
Dimension größer ist als die Ordnung $a$ von $A$, gibt es nach
\Go{\Here-s-3-192}{\S\,192}, 5. immer Polygone, die durch ein Polygon der Klasse $A$
teilbar sind, und $C$ ist also auch durch $A$ teilbar.

Aus \Go{\Here-e-3-192-15}{\S\,192, (15)} folgt:
\[(O, A) \geqq (O, C) - c + a,\]
und aus \Go{\Here-e-3-199-3}{(3)}:
\[(O, C) = c - p + 1,\]
also
\Weq{e-3-199-11}{11}{(O, A) \geqq a - p + 1.}

Nun ist $A'$ eine eigentliche Klasse von derselben Dimension
wie $A$, also, wenn $m$ die Ordnung von $\mathfrak{M}$ ist, nach \Go{\Here-e-3-199-6}{(6)}:
\Weq{}{12}{(O, A) = (O, A') = a - m - p + 1 + (A', W),}
also nach \Go{\Here-e-3-199-11}{(11)}:
\Weq{e-3-199-13}{13}{(A', W) \geqq m.}

\emph{Daraus folgt, daß $A'$ von der ersten Gattung sein muß.}

Ist $W = A'B'$, so folgt aus \Go{\Here-e-3-199-13}{(13)}:
\Weq{}{14}{(A', W) = (O, B') \geqq m.}

\NFolio{3}{699}Wäre nun $(O, B') > m$, so könnte man in $B'$ ein durch $\mathfrak{M}$
teilbares Polygon $\mathfrak{M}\mathfrak{B}$ finden (\Go{\Here-s-3-192}{\S\,192}, 5.), und es wäre:
\[\mathfrak{A}' \mathfrak{M} \mathfrak{B} = \mathfrak{A} \mathfrak{B} = \mathfrak{W}\]
ein vollständiges Polygon erster Gattung, es wäre also $\mathfrak{A}$ selbst
von der ersten Gattung; gegen die Voraussetzung. Also ist
$(O, B') = (A', W) = m$ und
\Weq{e-3-199-15}{15}{(O, A) = a - p + 1.}

Also gilt auch hier der Riemann-Rochsche Satz in der
Form 3.

Besteht $A$ aus einem isolierten Polygon $\mathfrak{M}$, so ist $(O, A) = 1$,
also $a = p$, und daraus folgt:

6. \emph{Ein isoliertes Polygon zweiter Gattung muß\
ein $p$-Eck sein, und umgekehrt ist jedes $p$-Eck
zweiter Gattung ein isoliertes Polygon.}

7. \emph{Geht ein Punkt $\mathfrak{P}$ im Teiler einer uneigentlichen
Klasse zweiter Gattung $A$ auf, und ist $A = \mathfrak{P} A'$,
so muß\ $A'$ von der ersten Gattung sein.}

Denn es ist nach dem Satz \Go{\Here-e-3-199-6}{(6)} und \Go{\Here-e-3-199-15}{(15)}:
\[\begin{aligned}
(O, A) &= a - p + 1, \\
(O, A') &= a - p + (A', W), \\
(O, A) &= (O, A'),
\end{aligned}\]
also $(A', W) = 1$.

\WSec{3}{200}{Differentiale zweiter und dritter Gattung.}{Differentiale zweiter und dritter Gattung.}
Wir können jetzt die Bedingung für ein Differential:
\Weq{e-3-200-1}{1}{dJ = \frac{\mathfrak{A}}{\mathfrak{B}},}
die wir in \Go{\Here-e-3-197-6}{\S\,197, (6)} mit Rücksicht auf eine Variable $z$ in der
Form ausgedrückt haben:
\[\mathfrak{U}^2 \mathfrak{A} \sim \mathfrak{Z} \mathfrak{B},\]
invariant darstellen, wenn wir die vollständigen Polygone erster
Gattung benutzen, wonach
\[\mathfrak{U}^2 \mathfrak{W} \sim \mathfrak{Z}\]
ist:
\[\mathfrak{A} \sim \mathfrak{W} \mathfrak{B},\]
oder, indem wir die Klassen einführen:

\NFolio{3}{700}1. \emph{Der Polygonquotient \Go{\Here-e-3-200-1}{(1)} ist ein Differential,
wenn die Klassen $A$, $B$ von $\mathfrak{A}$ und $\mathfrak{B}$ relativ prim
sind und der Bedingung genügen:}
\Weq{}{2}{A = WB.}

Sind $a$ und $b$ die Ordnungszahlen von $A$ und $B$, so ist:
\Weq{e-3-200-3}{3}{a - b = 2p - 2,}
und da $A$ jedenfalls von der zweiten Gattung ist, nach \Go{\Here-e-3-199-15}{\S\,199, (15)}:
\Weq{e-3-200-4}{4}{(O, A) = b + p - 1.}

Besteht $B$ aus einem einzelnen Punkt $\mathfrak{P}$, so ist $(O, A) = p$,
und die Dimension von $A$ ist ebenso groß\ wie die von $W$; ist daher
\[(\mathfrak{W}_1, \mathfrak{W}_2, \ldots, \mathfrak{W}_p)\]
eine Basis von $W$, so ist
\[(\mathfrak{P} \mathfrak{W}_1, \mathfrak{P} \mathfrak{W}_2, \ldots, \mathfrak{P} \mathfrak{W}_p)\]
eine Basis von $A$. Daher ist $A$ eine uneigentliche Klasse mit
dem Teiler $\mathfrak{P}$, und es folgt:

2. \emph{Ein einzelner Punkt $\mathfrak{P}$ kann nicht Untereck
eines Differentials sein.}

Hat die Klasse $A$ einen Teiler $\mathfrak{M}$ vom Grade $m$, so muß\ $\mathfrak{M}$
im Teiler von $B$ enthalten sein; denn $\mathfrak{M}$ muß\ in jedem der
Polygone $\mathfrak{W}\mathfrak{B}$, und folglich, da $W$ eine eigentliche Klasse ist, in
jedem der $\mathfrak{B}$ aufgehen. Ist
\[\mathfrak{M} A' = A, \quad \mathfrak{M} B' = B,\]
so muß
\Weq{}{5}{(O, A) = (O, A')}
sein. Es ist aber nach \Go{\Here-e-3-200-3}{(3)} und \Go{\Here-e-3-200-4}{(4)}, auf $A$ und $A'$ angewandt,
wenn $A'$ von der zweiten Gattung ist:
\[(O, A) = (O, A') + m,\]
also $(O, A) > (O, A')$; folglich muß\ $m = 0$ sein.

$A'$ kann aber nur dann von der ersten Gattung sein, wenn
$B$ ein isoliertes Polygon und $B = \mathfrak{M}$ ist. Dann ist:
\[A' = W, \quad (O, A') = p,\]
also muß\ $(O, A) = p$, $b = 1$ sein, und wir kommen auf den
Fall des Satzes 2. Folglich:

3. \emph{Jedes Polygon von mehr als einem Punkt kann
Untereck eines Differentials sein.}

Unter einem \emph{Differential zweiter Gattung} versteht man
ein solches, dessen Untereck eine Potenz eines einzelnen Punktes $\mathfrak{P}$
\NFolio{3}{701}ist. Ein Differential, dessen Untereck nur aus zwei einfachen Punkten besteht, heißt ein Differential dritter Gattung. Wir beweisen den Satz:

4. \emph{Jedes Differential $dJ$ läßt sich linear und mit konstanten Koeffizienten aus Differentialen erster, zweiter und dritter Gattung zusammensetzen.}

Dieser Satz kann nach \Go{\Here-e-3-200-4}{(4)} auch so ausgesprochen werden, daß die Klasse $A$ eine Basis
\Weq{}{6}{\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_{b+p-1}}
von der Art hat, daß die Quotienten
\Weq{}{7}{dJ_r = \frac{\mathfrak{A}_r}{\mathfrak{B}}}
Differentiale von einer der drei Gattungen sind.

Um ihn durch vollständige Induktion zu beweisen, nehmen wir an, es sei für irgend ein $\mathfrak{B}$ eine solche Basis gefunden, und suchen eine ebensolche für das Untereck $\mathfrak{P}\mathfrak{B}$, wenn $\mathfrak{P}$ ein beliebiger Punkt ist. Eine solche Basis können wir in der Form annehmen:
\Weq{}{8}{\mathfrak{P}\mathfrak{A}_1, \mathfrak{P}\mathfrak{A}_2, \ldots, \mathfrak{P}\mathfrak{A}_{b+p-1}, \mathfrak{A}_{b+p},}
worin $\mathfrak{A}_{b+p}$ ein mit $\mathfrak{W}\mathfrak{B}\mathfrak{P}$ äquivalentes Polygon sein muß, das den Punkt $\mathfrak{P}$ nicht enthält.

Wenn der Punkt $\mathfrak{P}$ in $\mathfrak{B}$ aufgeht, setzen wir:
\[\mathfrak{B} = \mathfrak{M}\mathfrak{P}^m,\]
so daß $\mathfrak{P}$ nicht mehr in $\mathfrak{M}$ aufgeht. Das Polygon $\mathfrak{W}\mathfrak{P}^{m+1}$ gehört dann in eine eigentliche Klasse, in der also ein durch $\mathfrak{P}$ nicht teilbares Polygon $\mathfrak{N}$ existiert.

Wir setzen dann:
\[\mathfrak{A}_{b+p} = \mathfrak{M}\mathfrak{N},\]
und erhalten daraus ein Differential zweiter Gattung:
\Weq{}{9}{dJ_{b+p} = \frac{\mathfrak{A}_{b+p}}{\mathfrak{B}\mathfrak{P}} = \frac{\mathfrak{N}}{\mathfrak{P}^{m+1}}.}

Geht $\mathfrak{P}$ in $\mathfrak{B}$ nicht auf, so nehme man einen in $\mathfrak{B}$ aufgehenden Punkt $\mathfrak{P}_0$. Dann gehört $\mathfrak{W}\mathfrak{P}_0\mathfrak{P}$ in eine eigentliche Klasse und enthält ein durch $\mathfrak{P}$ nicht teilbares Polygon $\mathfrak{N}$. Ist dann
\[\mathfrak{B} = \mathfrak{P}_0\mathfrak{M}, \quad \mathfrak{A}_{b+p} = \mathfrak{M}\mathfrak{N},\]
so ist
\Weq{}{10}{dJ_{b+p} = \frac{\mathfrak{A}_{b+p}}{\mathfrak{B}\mathfrak{P}} = \frac{\mathfrak{N}}{\mathfrak{P}_0\mathfrak{P}}}
\NFolio{3}{702}ein Differential dritter Gattung. Damit ist der Satz 4. bewiesen, sogar mit der Verschärfung, daß die darin auftretenden Differentiale dritter Gattung einen beliebigen festen Punkt $\mathfrak{P}_0$ im Untereck enthalten.

\WSec{3}{201}{Die Residuen.}{Die Residuen.}
Ist $\mathfrak{P}$ ein Punkt, der $m$ mal im Untereck $\mathfrak{B}$ eines Differentials $dJ$ aufgeht ($m \geqq 0$),
so nehme man eine Funktion $z$ in $\Omega$, die in $\mathfrak{P}$ unendlich groß in der ersten Ordnung wird. Dann kann man nach \Go{\Here-e-3-197-1}{\S\,197, (1)} und \Go{\Here-e-3-185-5}{\S\,185, (5)} setzen:
\Weq{e-3-201-1}{1}{\frac{dJ}{dz} = a_{m-2}z^{m-2} + a_{m-3}z^{m-3} + \cdots + a_0 + a_{-1}z^{-1} + \eta z^{-2},}
worin die $a$ Konstanten sind, $\eta$ eine in $\mathfrak{P}$ endliche Funktion in $\Omega$.

\emph{Der Koeffizient $-a_{-1}$ von $-z^{-1}$ heißt das Residuum des Differentials $dJ$ in bezug auf den Punkt $\mathfrak{P}$.}

Das Residuum von $dJ$ im Punkt $\mathfrak{P}$ kann nur dann von Null verschieden sein, wenn $m>0$ ist, d.\,h. wenn der Punkt $\mathfrak{P}$ im Untereck von $dJ$ vorkommt. Solche Punkte sollen Pole von $dJ$ heißen.

1. \emph{Das Residuum eines eigentlichen Differentials ist gleich Null. Denn durch Differentiation einer Potenz von $z$ kann niemals $z^{-1}$ entstehen.}

Nimmt man für $z$ eine Funktion $z_1$, die gleichfalls in $\mathfrak{P}$ unendlich von der ersten Ordnung wird, so kann man setzen:
\[z = cz_1 + \eta_1, \quad z^{-1} = c^{-1}z_1^{-1} + \eta_2,\]
\Weq{e-3-201-2}{2}{\Tight \frac{dz}{dz_1} = c + z_1^{-2}\eta_3,}
worin die $c$ Konstanten, $\eta_1, \eta_2, \eta_3$, in $\mathfrak{P}$ endlich sind.

Setzt man
\[\frac{a_{m-2}z^{m-1}}{m-1} + \frac{a_{m-3}z^{m-2}}{m-2} + \cdots + a_0 = \omega,
\Sic{3x924}\]
so ergibt sich aus \Go{\Here-e-3-201-1}{(1)}:
\[\frac{dJ}{dz_1} = \frac{d\omega}{dz_1} + a_{-1}z^{-1}\frac{dz}{dz_1} + z^{-2}\eta',\]
wo $\eta'$ in $\mathfrak{P}$ endlich bleibt, und darin gibt nach 1. nur der Teil
\[a_{-1}z^{-1}\frac{dz}{dz_1}\]
\NFolio{3}{703}einen Beitrag zu dem Gliede mit $z_1^{-1}$, und dieser hat nach \Go{\Here-e-3-201-2}{(2)} den Koeffizienten $a_{-1}$. Daraus folgt:

2. \emph{Das Residuum von $dJ$ ist von der Wahl der Funktion $z$ unabhängig.}

Es gilt ferner noch der folgende Satz:

3. \emph{Die Summe aller Residuen eines Differentials ist gleich Null.}

Wir erweitern den Ausdruck $\mathfrak{A}/\mathfrak{B}$ des Differentials $dJ$, wenn nötig, durch Hinzufügung von Punkten im Zähler und Nenner, so daß die voneinander verschiedenen Punkte des Unterecks
\Weq{}{3}{\mathfrak{P}_1 \mathfrak{P}_2 \ldots \mathfrak{P}_n}
ein Polygon einer eigentlichen Klasse bilden. Die Pole von $dJ$ sind dann unter diesen $\mathfrak{P}$ enthalten, möglicherweise auch noch andere Punkte, für die das Residuum von $dJ$ gleich Null ist.

Als Nenner von $dJ$ können wir dann
\Weq{}{4}{\mathfrak{B} = \mathfrak{P}_1^{m_1} \mathfrak{P}_2^{m_2} \ldots \mathfrak{P}_n^{m_n}}
nehmen, wenn wir die zuviel genommenen Punkte wieder im Zähler zufügen.

Wir nehmen eine Funktion $z$ in $\Omega$ von der $n$ten Ordnung, die in jedem der Punkte $\mathfrak{P}_i$ und in jedem nur zur ersten Ordnung unendlich wird, und bilden die Entwickelung für den Punkt $\mathfrak{P}_i$:
\Weq{e-3-201-5}{5}{\frac{dJ}{dz} = a_{m-2}^{(i)}z^{m-2} + \cdots + a_0^{(i)} + a_{-1}^{(i)}z^{-1} + \eta^{(i)}z^{-2}.}

Wenn wir für den Koeffizienten $a_r^{(i)}$ den Wert 0 zulassen, können wir in allen Punkten $\mathfrak{P}_i$ mit derselben Potenz $z^{m-2}$ anfangen. Die Summe der Residuen von $dJ$ ist
\[-\sum\limits^{i} a_{-1}^{(i)}.\]

Nach \Go{\Here-s-3-182}{\S\,182}, 11. läßt sich ein Funktionensystem $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ so bestimmen, daß $\alpha_r$ in dem Punkte $\mathfrak{P}_r$ unendlich klein in der ersten Ordnung wird, in den übrigen Punkten $\mathfrak{P}_i$ endlich und von Null verschieden bleibt.

Setzt man dann
\[\alpha_1^m \alpha_2^m \ldots \alpha_n^m = \alpha_i^m \varrho_i,\]
so wird
\Weq{}{6}{\begin{aligned}
\varrho_1 &= 0^m \text{ in } \mathfrak{P}_2, \mathfrak{P}_3, \ldots, \mathfrak{P}_n, & \text{endlich und nicht} &= 0 \text{ in } \mathfrak{P}_1, \\
\varrho_2 &= 0^m \text{\dito} \mathfrak{P}_1, \mathfrak{P}_3, \ldots, \mathfrak{P}_n, & \text{\dito\ \dito\ \dito} &= 0 \text{\dito} \mathfrak{P}_2, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\varrho_n &= 0^m \text{\dito} \mathfrak{P}_1, \mathfrak{P}_2, \ldots, \mathfrak{P}_{n-1} & \text{\dito\ \dito\ \dito} &= 0 \text{ in } \mathfrak{P}_n.
\end{aligned}}

\NFolio{3}{704}Verstehen wir nun unter $x_1, x_2, \ldots, x_n$ rationale Funktionen von $z$, die nicht alle identisch $=0$ sind, und setzen:
\Weq{}{7}{\eta = x_1\varrho_1 + x_2\varrho_2 + \cdots + x_n\varrho_n,}
so kann $\eta$ nur dann für $z=\infty$, d.\,h. in den Punkten $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$ endlich sein, wenn die $x_i$ für $z=\infty$ endlich bleiben, also Brüche sind, deren Zähler nicht von höherem Grade ist als der Nenner.

Sind nämlich die $x_1, x_2, \ldots, x_n$ für $z=\infty$ nicht alle endlich, so gibt es einen positiven Exponenten $r$, so daß die Produkte $x_1z^{-r},\Br  x_2z^{-r},\Br  \ldots,\Br  x_nz^{-r}$ für $z=\infty$ endlich sind, und mindestens eines dieser Produkte, etwa $x_1z^{-r}$, von Null verschieden. Dann ist
\[z^{-r}\eta = x_1z^{-r}\varrho_1 + x_2z^{-r}\varrho_2 + \cdots + x_nz^{-r}\varrho_n\]
im Punkte $\mathfrak{P}_1$ endlich und von Null verschieden, und $\eta$ kann daher in $\mathfrak{P}_1$ nicht endlich sein. Ebenso sieht man, daß keine Relation von der Form
\[x_1\varrho_1 + x_2\varrho_2 + \cdots + x_n\varrho_n = 0\]
bestehen kann, d.\,h. die $\varrho_1,\Br  \varrho_2,\Br  \ldots,\Br  \varrho_n$ bilden eine Basis nach $z$.

Setzen wir also
\Weq{e-3-201-8}{8}{\varrho_i \frac{dJ}{dz} = x_{i,1}\varrho_1 + x_{i,2}\varrho_2 + \cdots + x_{i,n}\varrho_n,}
so ist
\Weq{e-3-201-9}{9}{S\left(\frac{dJ}{dz}\right) = x_{1,1} + x_{2,2} + \cdots + x_{n,n}.}

Nach \Go{\Here-e-3-201-5}{(5)} ist
\[z^{-m+2}\frac{dJ}{dz}\varrho_i\]
für $z=\infty$ endlich und folglich gilt das gleiche von
\Weq{}{10}{z^{-m+2}x_{i,1}, \quad x^{-m+2}x_{i,2}, \quad \ldots, \quad z^{-m+2}x_{i,n}.\Sic{3x925}}

Es enthalten also die Funktionen $zx_{r,s}$ jeden der Punkte $\mathfrak{P}$ höchstens $m-1$ mal im Nenner, und
\[z\frac{dJ}{dz}\varrho_1\]
enthält jeden der Punkte $\mathfrak{P}_2,\Br  \mathfrak{P}_3,\Br  \ldots$ im Zähler. ($\mathfrak{P}_1$ im allgemeinen nicht.)

Nun ist nach \Go{\Here-e-3-201-8}{(8)}:
\[z\frac{dJ}{dz}\varrho_1 = zx_{1,1}\varrho_1 + zx_{1,2}\varrho_2 + \cdots + zx_{1,n}\varrho_n.\]

\NFolio{3}{705}Diese Funktion muß also in $\mathfrak P_2,\Br  \mathfrak P_3,\Br  \ldots$ verschwinden. In dem Punkte $\mathfrak P_2$ verschwindet aber $z\,x_{1,1}\varrho_1,\Br  z\,x_{1,3}\varrho_3,\Br  \ldots,\Br  z\,x_{1,n}\varrho_n$, während $\varrho_2$ nicht verschwindet. Folglich muß $z\,x_{1,2}$ in $\mathfrak P_2$, d.\,h. für $z=\infty$, verschwinden und $z^2 x_{1,2}$ endlich bleiben. Wir haben also:

\emph{Ist $r$ nicht gleich $s$, so ist $z^2 x_{r,s}$ für $z=\infty$ endlich.}

Wir definieren nun die rationale Funktion $u^{(i)}$ durch:
\Weq{e-3-201-11}{11}{x_{i,i} = a^{(i)}_{m-2} z^{m-2} + a^{(i)}_{m-3} z^{m-3} + \cdots + a^{(i)}_{-1} z^{-1} + u^{(i)} z^{-2},}
worin die Konstante $a^{(i)}_\nu$ dieselbe sein soll wie in \Go{\Here-e-3-201-5}{(5)}, und wir erhalten:
\Weq{}{12}{\frac{dJ}{dz} - x_{i,i} = z^{-2}\bigl[\eta^{(i)} - u^{(i)}\bigr],}
und nach \Go{\Here-e-3-201-8}{(8)}:
\[\bigl[\eta^{(i)} - u^{(i)}\bigr]\varrho_i = z^2 x_{i,1}\varrho_1 + \cdots + z^2 x_{i,i-1}\varrho_{i-1} + z^2 x_{i,i+1}\varrho_{i+1} + \cdots + z^2 x_{i,n}\varrho_n.\]

Im Punkte $\mathfrak P_i$ ist $\eta^{(i)}$ endlich und $\varrho_i$ von Null verschieden, während auf der rechten Seite alles in $\mathfrak P_i$ verschwindet. Folglich muß auch $u^{(i)}$ in $\mathfrak P_i$, und, weil es rational ist, für $z=\infty$ endlich sein, und aus \Go{\Here-e-3-201-9}{(9)} und \Go{\Here-e-3-201-11}{(11)} folgt:
\Weq{e-3-201-13}{13}{S\left(\frac{dJ}{dz}\right) = \sum\limits^{i} a^{(i)}_{m-2} z^{m-2} + \cdots + \sum\limits^{i} a^{(i)}_{-1} z^{-1} + \sum\limits^{i} u^{(i)} z^{-2}.}

Nach unserer Annahme über $z$ enthält das Untereck $\mathfrak B$ von $dJ$ keinen Punkt, in dem $z$ einen endlichen Wert hat.

Ist $\mathfrak P$ ein Punkt, in dem $z$ den endlichen Wert $z_0$ hat, so ist
\Weq{}{14}{(z - z_0) = \frac{\mathfrak N}{\mathfrak U}, \quad \frac{dJ}{dz} = \frac{\mathfrak A \mathfrak U^2}{\mathfrak Z\mathfrak B}, \quad (z-z_0)\frac{dJ}{dz} = \frac{\mathfrak U \mathfrak N \mathfrak A}{\mathfrak Z\mathfrak B},}
und in $\mathfrak N$ ist der Punkt $\mathfrak P$ einmal öfter enthalten als in $\mathfrak Z$, folglich ist:
\Weq{}{15}{\left[(z-z_0)\frac{dJ}{dz}\right]_0 = 0 \quad \text{(in $\mathfrak P$).}}
Das ist die Forderung a) in \Go{\Here-s-3-198}{\S\,198}.

Ist daher $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_n$ die Normalbasis in $z$, und $\mu_1, \mu_2, \ldots, \mu_n$ die komplementäre Basis, so ist:
\Weq{}{16}{\frac{dJ}{dz} = y_1 \mu_1 + y_2 \mu_2 + \cdots + y_n \mu_n,}
worin die $y_i$ ganze rationale Funktionen von $z$ sind, woraus folgt, daß
\Weq{}{17}{S\left(\frac{dJ}{dz}\right) = y_1 \quad [\S\,198, (18)]}
\emph{eine ganze rationale Funktion von $z$ ist.}

\NFolio{3}{706}Da diese Funktion hiernach keine negativen Potenzen von $z$ enthalten kann, so ergibt sich aus \Go{\Here-e-3-201-13}{(13)} der zu beweisende Satz:
\[\sum\limits^{i} a^{(i)}_{-1} = 0,\]
der mit der besonderen Annahme über die Variable $z$ nichts mehr zu tun hat.

Als spezielle Anwendung folgt hieraus, daß ein Differential zweiter Gattung kein Residuum hat, und daß die beiden Residuen der Differentiale dritter Gattung gleich und entgegengesetzt sind.

\emph{Ein eigentliches Differential} $d\sigma$, wie wir schon gesehen haben, \emph{hat kein Residuum}, und die Residuen des „\emph{logarithmischen Differentials}“ $d\sigma:\sigma$ sind ganze Zahlen, nämlich die Ordnungszahlen in $z$\Sic{3x928}.

Wir wollen diese Betrachtungen mit dem Beweis des folgenden Satzes beschließen:

4. \emph{Nennen wir Differentiale zweiter Gattung linear abhängig, wenn eine lineare Verbindung von ihnen und von Differentialen erster Gattung mit konstanten Koeffizienten einem eigentlichen Differential gleich ist, so sind höchstens $p+1$ Differentiale zweiter Gattung immer linear abhängig.}

Um dies zu beweisen, nehmen wir ein $p$-Eck zweiter Gattung:
\Weq{}{18}{\mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_p}
mit $p$ verschiedenen Punkten. Ist dann $\mathfrak P$ ein gegebener Punkt, so setzen wir:
\Weq{}{19}{\mathfrak U = \mathfrak P \mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_r\Sic{3x926}}
und erhalten eine Klasse $B$, in deren Teiler jedenfalls $\mathfrak P$ nicht aufgeht, weil sonst $\mathfrak P_1 \mathfrak P_2 \ldots\Br  \mathfrak P_n$\Sic{3x927}
nach $\S\,199$, 7. von der ersten Gattung sein müßte. Wir können also eine Funktion in $\Omega$:
\Weq{}{20}{z = \frac{\mathfrak A}{\mathfrak U}}
bestimmen, in deren Untereck jedenfalls der Punkt $\mathfrak P$ enthalten ist. Wir bilden nun das eigentliche Differential
\Weq{}{21}{dz = \frac{\mathfrak Z}{\mathfrak U^2},}
in dessen Zähler $\mathfrak Z$ (dem Verzweigungspolygon nach $z$) der Punkt $\mathfrak P$ nicht aufgeht, weil er in $\mathfrak U$ nur einfach aufgeht, und wenn wir $dz$ nach $\S\,200$, 4. durch Differentiale erster, zweiter und dritter
\NFolio{3}{707}Gattung ausdrücken, so kann die dritte Gattung nicht in diesem Ausdruck vorkommen, weil sonst die Residuen nicht $=0$ sein könnten. Dieser Ausdruck gibt also eine lineare Abhängigkeit zwischen den Differentialen zweiter Gattung, deren Unterecke $\mathfrak P^2,\Br  \mathfrak P_1^2,\Br  \mathfrak P_2^2,\Br  \ldots,\Br  \mathfrak P_p^2$ sind.

Nimmt man für irgend einen positiven Exponenten $m$:
\[\mathfrak U = \mathfrak P^{m-1}\mathfrak P_1\mathfrak P_2\ldots\mathfrak P_p,\]
und setzt
\[z = \frac{\mathfrak A}{\mathfrak U}, \quad dz = \frac{\mathfrak Z}{\mathfrak U^2},\]
so ist $\mathfrak Z$ durch $\mathfrak P^{m-2}$, $\mathfrak U^2$ durch $\mathfrak P^{2m-2}$, folglich das Untereck von $dz$ durch $\mathfrak P^m$ teilbar. Man bekommt dann eine lineare Abhängigkeit zwischen den Differentialen mit den Unterecken
\[\mathfrak P^m, \mathfrak P^{m-1}, \ldots, \mathfrak P^2, \mathfrak P_1^2, \mathfrak P_2^2, \ldots, \mathfrak P_p^2,\]
und damit ist der Satz 4. allgemein bewiesen.

\UnitStart{u-3-tab}{3}{Tabellen I bis VI}{Band III, Tabellen}
\NextFolio{3}{709}\PlainHead{Tabellen.}
\NextFolio{3}{711}\TableHead{I}{Tabelle I.}{Entwickelungen der sechzehn $\vartheta$-Quotienten (\Go{\Here-f-3-88}{S.~88}).}
$\nu$ durchläuft alle ganzen Zahlen von $-\infty$ bis $+\infty$.
\Weq{}{1}{\frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{11}(a)} = 2i\sum\frac{e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{2}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{10}(a)} = 2i\sum\frac{(-1)^{\nu}e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{3}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{01}(a)} = 2i\sum\frac{q^{\nu}\,e^{\pi i v}\,e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{4}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{00}(a)} = 2i\sum\frac{(-1)^{\nu}q^{\nu}\,e^{\pi i v}\,e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{5}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{11}(a)} = -2i\sum\frac{e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{6}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{10}(a)} = 2i\sum\frac{(-1)^{\nu}e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{7}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{01}(a)} = 2\sum\frac{e^{2\pi i a \nu}\,q^{\nu}\,e^{\pi i v}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{00}(a)} = 2\sum(-1)^{\nu}\frac{e^{2\pi i a \nu}\,q^{\nu}\,e^{\pi i v}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{9}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} = 2i\sum\frac{e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} = -2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{11}{\Tight \frac{\vartheta_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 2i\sum\frac{e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}-1}.\Sic{3x929}}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = -2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{13}{\Folio{3}{712}\frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{11}(a)} = -2i\sum\frac{e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{14}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{10}(a)} = 2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{01}(a)} = 2\sum\frac{e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{00}(a)} = 2i\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}+1}.\Sic{3x930}}

\NextFolio{3}{713}\TableHead{II}{Tabelle II.}{Zweite Form der Entwickelung der sechzehn $\vartheta$-Quotienten (\Go{\Here-f-3-91}{S.~91}).}
In den Tabellen II, III, IV, V durchläuft $m$ die Reihe der
positiven geraden, $n$ die Reihe der positiven ungeraden Zahlen,
also:
\[\begin{aligned}
m &= 2, 4, 6, 8, 10, \ldots, \\
n &= 1, 3, 5, 7, 9, \ldots
\end{aligned}\]

Ebenso soll $m'$ die geraden, $n'$ die ungeraden Zahlen durchlaufen.
\Weq{e-3-TII-1}{1}{\begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} &= \cotg \pi v + \cotg \pi a \\
&\quad {} - 2i\sum\left[\frac{q^m e^{m\pi i a}}{e^{-2\pi i v}-q^m}-\frac{q^m e^{-m\pi i a}}{e^{2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{e-3-TII-2}{2}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{10}(a)} &= \cotg \pi v - \tg \pi a \\
&\quad {} - 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^m e^{m\pi i a}}{e^{-2\pi i v}-q^m}-\frac{q^m e^{-m\pi i a}}{e^{2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{}{3}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{01}(a)} &= \frac{1}{\sin \pi v} \\
&\quad {} + 2i\sum\left[\frac{q^{\frac{m}{2}} e^{-m\pi i a} e^{\pi i v}}{e^{2\pi i v}-q^m}-\frac{q^{\frac{m}{2}} e^{m\pi i a} e^{-\pi i v}}{e^{-2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{00}(a)} &= \frac{1}{\sin \pi v} \\
&\quad {} + 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^{\frac{m}{2}} e^{-m\pi i a} e^{\pi i v}}{e^{2\pi i v}-q^m}-\frac{q^{\frac{m}{2}} e^{m\pi i a} e^{-\pi i v}}{e^{-2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{e-3-TII-5}{5}{\Folio{3}{714}\frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{11}(a)} = -\,\tg \pi\,v + \cotg \pi\,a - 2i\sum\left[\frac{q^m\,e^{-m\pi i a}}{e^{2\pi i v}+q^m} - \frac{q^m\,e^{m\pi i a}}{e^{-2\pi i v}+q^m}\right].}
\Weq{}{6}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{10}(a)} = -\,\tg \pi\,v + \tg \pi\,a + 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^m\,e^{-m\pi i a}}{e^{2\pi i v}+q^m} - \frac{q^m\,e^{m\pi i a}}{e^{-2\pi i v}+q^m}\right].\Sic{3x931}}
\Weq{}{7}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{01}(a)} = \frac{1}{\cos\pi\,v} + 2\sum\left[\frac{q^{\frac{m}{2}}\,e^{m\pi i a}\,e^{\pi i v}}{q^m\,e^{2\pi i v}+1} + \frac{q^{\frac{m}{2}}\,e^{-m\pi i a}\,e^{-\pi i v}}{q^m\,e^{-2\pi i v}+1}\right].}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{00}(a)} = \frac{1}{\cos\pi\,v} + 2\sum(-1)^{\frac{m}{2}}\left[\frac{q^{\frac{m}{2}}\,e^{m\pi i a}\,e^{\pi i v}}{q^m\,e^{2\pi i v}+1} + \frac{q^{\frac{m}{2}}\,e^{-m\pi i a}\,e^{-\pi i v}}{q^\pi\,e^{-2\pi i v}+1}\right].\Sic{3x932}}
\Weq{e-3-TII-9}{9}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} = \frac{1}{\sin\pi\,a} + 2i\sum\left[\frac{q^n\,e^{-n\pi i a}}{e^{2\pi i v}-q^n} - \frac{q^n\,e^{n\pi i a}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} = \frac{1}{\cos\pi\,a} + 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^n\,e^{-n\pi i a}}{e^{2\pi i v}-q^n} + \frac{q^n\,e^{n\pi i a}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 2i\sum\left[\frac{q^{\frac{n}{2}}\,e^{-n\pi i a}\,e^{\pi i v}}{e^{2\pi i v}-q^n} - \frac{q^{\frac{n}{2}}\,e^{n\pi i a}\,e^{-\pi i v}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^{\frac{n}{2}}\,e^{-n\pi i a}\,e^{\pi i v}}{e^{2\pi i v}-q} + \frac{q^{\frac{n}{2}}\,e^{n\pi i a}\,e^{-\pi i v}}{e^{-2\pi i v}-q^n}\right].\Sic{3x933}}
\Weq{e-3-TII-13}{13}{\Folio{3}{715}\begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{11}(a)} &= \frac{1}{\sin \pi a} \\
&\quad {} + 2i\sum\left[\frac{q^n e^{n\pi i a}}{e^{-2\pi i v}+q^n}-\frac{q^n e^{-n\pi i a}}{e^{2\pi i v}+q^n}\right].
\end{aligned}}
\Weq{}{14}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{10}(a)} &= \frac{1}{\cos \pi a} \\
&\quad {} - 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^n e^{n\pi i a}}{e^{-2\pi i v}+q^n}+\frac{q^n e^{-n\pi i a}}{e^{2\pi i v}+q^n}\right].
\end{aligned}}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{01}(a)}
= 2\sum\left[\frac{q^{\frac{n}{2}} e^{n\pi i a} e^{-\pi i v}}{e^{-2\pi i v}+q^n}+\frac{q^{\frac{n}{2}} e^{-n\pi i a} e^{\pi i v}}{e^{2\pi i v}+q^n}\right].}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{00}(a)}
= -2i\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^{\frac{n}{2}} e^{n\pi i a} e^{-\pi i v}}{e^{-2\pi i v}+q^n}-\frac{q^{\frac{n}{2}} e^{-n\pi i a} e^{\pi i v}}{e^{2\pi i v}+q^n}\right].}

\NextFolio{3}{716}\TableHead{III}{Tabelle III.}{Entwickelung der $\vartheta$-Quotienten in trigonometrischen Reihen (\Go{\Here-f-3-92}{S.~92}).}
\Weq{e-3-TIII-1}{1}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)}
= \cotg \pi v + \cotg \pi a + 4\sum q^{\frac{mm'}{2}}\sin \pi (m a + m' v).}
\Weq{e-3-TIII-2}{2}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{10}(a)}
= \cotg \pi v - \tg \pi a + 4\sum(-1)^{\frac{m}{2}} q^{\frac{mm'}{2}}\sin \pi (m a + m' v).}
\Weq{}{3}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{01}(a)}
= \frac{1}{\sin \pi v} + 4\sum q^{\frac{mn}{2}}\sin \pi (m a + n v).}
\Weq{}{4}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{00}(a)}
= \frac{1}{\sin \pi v} + 4\sum(-1)^{\frac{m}{2}} q^{\frac{mn}{2}}\sin \pi (m a + n v).}
\Weq{}{5}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{11}(a)}
\qquad \text{Vertauschung von } a \text{ und } v \text{ in (2).}}
\Weq{}{6}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{10}(a)} &= \tg \pi v + \tg \pi a \\
&\quad {} - 4\sum(-1)^{\frac{m+m'}{2}} q^{\frac{mm'}{2}}\sin \pi (m a + n' v).
\end{aligned}
\Sic{3x934}}
\Weq{}{7}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{01}(a)} &= \frac{1}{\cos \pi v} \\
&\quad {} + 4\sum(-1)^{\frac{n-2}{2}} q^{\frac{mn}{2}}\cos \pi (m a + n v).
\end{aligned}
\Sic{3x935}}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{00}(a)}
= \frac{1}{\cos \pi v} + 4\sum(-1)^{\frac{m+n-1}{2}} q^{\frac{mn}{2}}\cos \pi (m a + n v).}
\Weq{}{9}{\Folio{3}{717}\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} \quad \text{Vertauschung von } a \text{ und } v \text{ in (3).}}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} \quad \text{Vertauschung von } a \text{ und } v \text{ in (7).}}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 4\sum q^{\frac{nn'}{2}} \sin \pi (na+n'v).}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = 4\sum (-1)^{\frac{n-1}{2}} q^{\frac{nn'}{2}} \cos \pi (na+n'v).}
\Weq{}{13}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{11}(a)} \quad \text{Vertauschung von } a \text{ und } v \text{ in (4).}}
\Weq{}{14}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{10}(a)} \quad \text{Vertauschung von } a \text{ und } v \text{ in (8).}}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{01}(a)} \quad \text{Vertauschung von } a \text{ und } v \text{ in (12).}}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{00}(a)} = -4\sum (-1)^{\frac{n+n'}{2}} q^{\frac{nn'}{2}} \sin \pi (na+n'v).}

\NextFolio{3}{718}\TableHead{IV}{Tabelle IV.}{Entwickelungen der elliptischen Funktionen (\Go{\Here-f-3-163}{S.~163}).}
\Weq{}{1}{\begin{aligned}
\frac{2\varkappa K}{\pi}\sn 2Ku &= 4\sin\pi v \sum \frac{(1+q^n)q^{\frac{n}{2}}}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1-q^n}\sin n\pi u.
\end{aligned}\Sic{3x936}}
\Weq{}{2}{\Tight \begin{aligned}
\frac{2\varkappa K}{\pi}\cn 2Ku &= 4\cos\pi v \sum (-1)^{\frac{n-1}{2}} \frac{(1-q^n)q^{\frac{n}{2}}}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1+q^n}\cos n\pi u.
\end{aligned}\Sic{3x937}}
\Weq{}{3}{\Tight \begin{aligned}
\frac{2K}{\pi}\dn 2Ku &= 1+4\sum \frac{(-1)^{\frac{n-1}{2}} q^n(\cos2\pi u-q^n)}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 1+4\sum \frac{q^{\frac{m}{2}}}{1+q^m}\cos m\pi u.
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{1}{\sn 2Ku} &= \frac{1}{\sin\pi u} + 4\sin\pi n \sum \frac{q^{\frac{m}{2}}(1+q^m)}{1-q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\sin\pi u} + 4\sum \frac{q^n}{1-q^n}\sin\pi n u.
\end{aligned}\Sic{3x939}\Sic{3x938}}
\Weq{}{5}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} &= \cotg\pi u + 4\sin2\pi u \sum \frac{q^{\frac{m}{2}}}{1-q^m\cos2\pi u+q^m} \\
&= \cotg\pi u - 4\sum \frac{q^m}{1+q^m}\sin\pi m u.
\end{aligned}\Sic{3x940}}
\Weq{}{6}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\dn 2Ku}{\sn 2Ku} &= \frac{1}{\sin\pi u} + 4\sin\pi u \sum \frac{(-1)^{\frac{m}{2}} q^{\frac{m}{2}}(1-q^m)}{1-q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\sin\pi u} - 4\sum \frac{q^n}{1+q^n}\sin n\pi u.
\end{aligned}\Sic{3x941}}
\Weq{}{7}{\Folio{3}{719}\begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{1}{\cn 2Ku} &= \frac{1}{\cos\pi u} - 4\cos\pi u \sum \frac{(-1)^{\frac{m}{2}} q^{\frac{n}{2}}(1+q^m)}{1+2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\cos\pi u} - 4\sum (-1)^{\frac{n-1}{2}} \frac{q^n}{1+q^n}\cos n\pi u.
\end{aligned}\Sic{3x943}\Sic{3x942}}
\Weq{}{8}{\Tight \begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{\sn Ku}{\cn 2Ku} &= \tg\pi u + 4\sin2\pi u \sum \frac{(-1)^{\frac{m}{2}} q^m}{1-q^m\cos2\pi u+q^{2m}} \\
&= \tg\pi u + 4\sum (-1)^{\frac{m}{2}} \frac{q^m}{1+q^m}\sin m\pi u.
\end{aligned}\Sic{3x945}\Sic{3x944}}
\Weq{}{9}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\dn 2Ku}{\cn 2Ku} &= \frac{1}{\cos\pi u} + 4\cos\pi u \sum \frac{q^{\frac{m}{2}}(1+q^m)}{1+2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\cos\pi u} + 4\sum (-1)^{\frac{n-1}{2}} \frac{q^n}{1-q^n}\cos n\pi u.
\end{aligned}}
\Weq{}{10}{\Tight \begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{1}{\dn 2Ku} &= 1-4\sum (-1)^{\frac{n-1}{2}} \frac{q^n(q^n+\cos2\pi u)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 1+4\sum (-1)^{\frac{m}{2}} \frac{q^{\frac{m}{2}}}{1+q^m}\cos m\pi u.
\end{aligned}}
\Weq{}{11}{\Tight \begin{aligned}
\frac{2\varkappa\varkappa' K}{\pi}\frac{\sn 2Ku}{\dn 2Ku} &= 4\sin\pi u \sum \frac{(-1)^{\frac{n-1}{2}} q^{\frac{n}{2}}(1-q^n)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1-q^n}\sin n\pi u.
\end{aligned}\Sic{3x946}}
\Weq{}{12}{\Tight \begin{aligned}
\frac{2\varkappa K}{\pi}\frac{\cn 2Ku}{\dn 2Ku} &= 4\cos\pi u \sum \frac{(-1)^{\frac{n-1}{2}} q^{\frac{n}{2}}(1+q^n)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1+q^n}\cos n\pi u.
\end{aligned}\Sic{3x948}\Sic{3x947}}

\NextFolio{3}{720}\TableHead{V}{Tabelle V.}{Entwickelung der Transzendenten zweiter Gattung (\Go{\Here-f-3-164}{S.~164}).}
\Weq{}{1}{\begin{aligned}
\frac{d\log H(2Ku)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \sn 2Ku}{\pi\,du} \\
&= \cotg\pi u + 4\sin2\pi u \sum \frac{q^m}{1-2q^m\cos2\pi u+q^{2m}}, \\
&= \cotg\pi u + 4\sum \frac{q^m}{1-q^m}\sin m\pi u.
\end{aligned}}
\Weq{}{2}{\Tight \begin{aligned}
\frac{d\log H(2Ku+K)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \cn 2Ku}{\pi\,du}, \\
&= -\tg\pi u - 4\sin2\pi u \sum \frac{q^m}{1+2q^m\cos2\pi u+q^m}, \\
&= -\tg\pi u + 4\sum \frac{(-1)^{\frac{m}{2}} q^m}{1-q^m}\sin m\pi u.
\end{aligned}\Sic{3x949}}
\Weq{e-3-TV-3}{3}{\Tight \begin{aligned}
\frac{d\log \Theta(2Ku)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku), \\
&= 4\sin2\pi u \sum \frac{q^n}{1-2q^n\cos2\pi u+q^{2n}}, \\
&= 4\sum \frac{q^{\frac{m}{2}}\sin\pi m u}{1-q^m}.
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
\frac{d\log \Theta(2Ku+K)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \dn 2Ku}{\pi\,du}, \\
&= -4\sin2\pi u \sum \frac{q^n}{1+2q^n\cos2\pi u+q^{2n}}, \\
&= 4\sum (-1)^{\frac{m}{2}} \frac{q^{\frac{m}{2}}}{1-q^m}\sin m\pi u.
\end{aligned}}

\NextFolio{3}{721}\TableHead{VI}{Tabelle VI.}{Verzeichnis von Klasseninvarianten.}
(Zum neunzehnten Abschnitt.)
\InvRow{}{f(\sqrt{-1})}{\sqrt[4]{2},}{m = 1}
\InvRow{}{f_1(\sqrt{-2})}{\sqrt[4]{2},}{m = 2}
\InvRow{}{f(\sqrt{-3})}{\sqrt[3]{2},}{m = 3}
\InvRow{}{f_1(\sqrt{-4})}{\sqrt[3]{8},}{m = 4 \Sic{3x950}}
\InvRow{}{f(\sqrt{-5})^4}{1 + \sqrt5,}{m = 5}
\InvRow{}{f_1(\sqrt{-6})^6}{4 + 2\sqrt2,}{m = 6}
\InvRow{}{f(\sqrt{-7})}{\sqrt2,}{m = 7}
\InvRow{}{f_1(\sqrt{-8})^8}{8 + 8\sqrt2,}{m = 8}
\InvRow{}{f(\sqrt{-9})^3}{\sqrt[4]{2}\,(1+\sqrt3),}{m = 9}
\InvRow{}{\sqrt2\,f_1(\sqrt{-10})^2}{1 + \sqrt5,}{m = 10}
\InvRow{}{f(\sqrt{-11})}{x, \quad x^3 - 2x^2 + 2x - 2 = 0,}{m = 11}
\InvRow{}{f_1(\sqrt{-12})^4}{2\,\sqrt[6]{2}\,(1+\sqrt3),}{m = 12}
\InvRow{}{f(\sqrt{-13})^4}{3 + \sqrt{13},}{m = 13}
\InvRow{}{f_1(\sqrt{-14})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 1 + \sqrt2,}{m = 14}
\InvRow{}{f(\sqrt{-15})^3}{\sqrt2\,(1+\sqrt5),}{m = 15}
\InvRow{}{f_1(\sqrt{-16})^4}{2\,\sqrt[4]{8}\,(1+\sqrt2),}{m = 16}
\InvRow{}{f(\sqrt{-17})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{1+\sqrt{17}}{2},}{m = 17}
\InvRow{}{f_1(\sqrt{-18})^3}{\sqrt2\,(2+\sqrt6),}{m = 18 \Sic{3x951}}
\InvRow{}{f(\sqrt{-19})}{x, \quad x^3 - 2x - 2 = 0,}{m = 19}\InvRow{\NFolio{3}{722}}{f_1(\sqrt{-20})^4}{\sqrt8\,x, \quad x^2 = \frac{1+\sqrt5}{2}\,(2x+1),}{m = 20}
\InvRow{}{2f(\sqrt{-21})^{12}}{(\sqrt3+\sqrt7)^3(3+\sqrt7)^2,}{m = 21}
\InvRow{}{f_1(\sqrt{-22})^2}{\sqrt2\,(1+\sqrt2),}{m = 22}
\InvRow{}{f(\sqrt{-23})}{\sqrt2\,x, \quad x^3 - x - 1 = 0,}{m = 23}
\InvRow{}{f_1(\sqrt{-24})^{24}}{2^9(1+\sqrt2)^2(2+\sqrt3)^3(\sqrt2+\sqrt3)^3,}{m = 24}
\InvRow{}{\sqrt[4]{8}\,f(\sqrt{-25})}{1 + \sqrt5,}{m = 25}
\InvRow{}{f_1(\sqrt{-26})^2}{\sqrt2\,x, \quad x^3 - x^2 = \frac{3+\sqrt{13}}{2}\,(x+1),}{m = 26}
\InvRow{}{f(\sqrt{-27})^3}{2x, \quad x^3 - 3x^2 - 3x - 1 = 0,}{m = 27}
\InvRow{}{f_1(\sqrt{-28})^4}{2\sqrt2\,(3+\sqrt7),}{m = 28}
\InvRow{}{f(\sqrt{-29})^4}{2x,}{m = 29}
\InvCont{}{2x^3 - 9x^2 - 8x - 5 = \sqrt{29}\,(x+1)^2,}{}
\InvRow{}{f_1(\sqrt{-30})^6}{2\sqrt2\,(3+\sqrt{10})(2+\sqrt5),}{m = 30}
\InvRow{}{f(\sqrt{-31})}{\sqrt2\,x, \quad x^3 - x^2 - 1 = 0,}{m = 31}
\InvRow{}{f_1(\sqrt{-32})^8}{8x,}{m = 32}
\InvCont{}{x^2 - 8(1+\sqrt2)^2 x - 2(1+\sqrt2) = 0,}{}
\InvRow{}{\sqrt2\,f(\sqrt{-33})^6}{(3+\sqrt{11})(1+\sqrt3)^3,}{m = 33}
\InvRow{}{f_1(\sqrt{-34})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{3+\sqrt{17}}{2},}{m = 34}
\InvRow{}{f(\sqrt{-35})}{x, \quad x^3 - 2 = (1+\sqrt5)(x^2-x),}{m = 35}
\InvRow{}{f_1(\sqrt{-36})^3}{\sqrt[8]{8}\,x, \quad x^2 - 4x - 2 = 2\sqrt3\,(x+1),}{m = 36}
\InvRow{}{f(\sqrt{-37})^4}{2(6+\sqrt{37}),}{m = 37}
\InvRow{}{f_1(\sqrt{-38})^2}{\sqrt2\,x,}{m = 38}
\InvCont{}{x^3 - 2x^2 - (2x+1)(1+\sqrt2) = 0,}{}
\InvRow{}{f(\sqrt{-39})^3}{\sqrt8\,x, \quad x^2 = \frac{3+\sqrt{13}}{2}\,(x+1),}{m = 39}
\InvRow{}{f_1(\sqrt{-40})^8}{2(1+\sqrt5)^2(1+\sqrt2)^2(3+\sqrt{10}),}{m = 40}
\InvRow{}{f(\sqrt{-41})}{\sqrt2\,x,}{m = 41 \Sic{3x952}}
\InvCont{}{\left(x+\frac{1}{x}\right)^2 - \frac{5+\sqrt{41}}{2}\left(x+\frac{1}{x}\right) + \frac{7+\sqrt{41}}{2} = 0,}{}
\InvRow{\NFolio{3}{723}}{\sqrt8\,f_1(\sqrt{-42})^6}{(2\sqrt2+\sqrt7)(3+\sqrt7)^3,}{m = 42 \Sic{3x953}}
\InvRow{}{f(\sqrt{-43})}{x, \quad x^3 - 2x^2 - 2 = 0,}{m = 43}
\InvRow{}{f_1(\sqrt{-44})^4}{\sqrt8\,x,}{m = 44}
\InvCont{}{(x^3 - 6x^2 + 8x - 3) - \sqrt{11}\,(2x^2-2x+1) = 0,}{}
\InvRow{}{f(\sqrt{-45})^{12}}{2(2+\sqrt5)^3(\sqrt3+\sqrt5)^4,}{m = 45}
\InvRow{}{f_1(\sqrt{-46})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 3 + \sqrt2,}{m = 46}
\InvRow{}{f(\sqrt{-47})}{\sqrt2\,x,}{m = 47}
\InvCont{}{x^5 - x^3 - 2x^2 - 2x - 1 = 0,}{}
\InvRow{}{f_1(\sqrt{-48})^8}{}{m = 48}
\InvCont{}{8\,\sqrt[6]{2}\,(1+\sqrt3)(\sqrt2+\sqrt3)^2(1+\sqrt2)^2,}{}
\InvRow{}{f(\sqrt{-49})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 2 + \sqrt7,}{m = 49}
\InvRow{}{f_1(\sqrt{-50})}{\sqrt[4]{2}\,x, \quad x^3 - x^2 = \frac{1+\sqrt5}{2}\,(x+1),}{m = 50}
\InvRow{}{f(\sqrt{-51})^3}{2x, \quad x^3 - 4x^2 - x - 1 = \sqrt{17}\,x^2,}{m = 51}
\InvRow{}{f_1(\sqrt{-52})^4}{\sqrt8\,x,}{m = 52}
\InvCont{}{x^2 - 2(4+\sqrt{13})x - \frac{3+\sqrt{13}}{2} = 0,}{}

\Strich
\InvRow{}{f(\sqrt{-55})}{\sqrt2\,x, \quad x^2 - x = \frac{1+\sqrt5}{2},}{m = 55}
\InvRow{}{\sqrt2\,f(\sqrt{-57})^6}{(1+\sqrt3)^3(13+3\sqrt{19}),}{m = 57}
\InvRow{}{\sqrt2\,f_1(\sqrt{-58})^2}{5 + \sqrt{29},}{m = 58}
\InvRow{}{f_1(\sqrt{-60})^{12}}{}{m = 60}
\InvCont{}{\sqrt2^5(1+\sqrt5)^2(2+\sqrt3)^3(\sqrt3+\sqrt5)^3,}{}
\InvRow{}{f(\sqrt{-63})^3}{\sqrt8\,x,}{m = 63}
\InvCont{}{\sqrt7\,(x^2-x+1) = \sqrt3\,(x^2+3x-1),}{}
\InvRow{}{f(\sqrt{-67})}{x, \quad x^3 - 2x^2 - 2x - 2 = 0,}{m = 67}
\InvRow{}{\sqrt8\,f_1(\sqrt{-70})^2}{(1+\sqrt5)^2(1+\sqrt2),}{m = 70}
\InvRow{}{f(\sqrt{-71})}{\sqrt2\,x,}{m = 71}
\InvCont{}{x^7 - 2x^6 - x^5 + x^4 + x^3 + x^2 - x - 1 = 0,}{}\InvRow{\NFolio{3}{724}}{f_1(\sqrt{-72})^{24}}{2^6(2+\sqrt6)^4(1+\sqrt2)^9(2+\sqrt3)^6,}{m = 72 \Sic{3x954}}
\InvRow{}{f(\sqrt{-73})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{5+\sqrt{73}}{2},}{m = 73}
\InvRow{}{\sqrt[3]{2}\,f(\sqrt{-75})}{x, \quad x^3 - 2x^2 - 2x - 4 = 2\sqrt5\,x,}{m = 75}
\InvRow{}{\sqrt8\,f_1(\sqrt{-78})^6}{(3+\sqrt{13})^3(5+\sqrt{26}),}{m = 78}
\InvRow{}{f_1(\sqrt{-82})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{15+\sqrt{41}}{2}}{m = 82 \Sic{3x955}}
\InvRow{}{16f(\sqrt{-85})^4}{(1+\sqrt5)^4(9+\sqrt{85}),}{m = 85}
\InvRow{}{f_1(\sqrt{-88})^8}{4(1+\sqrt2)^2(3+\sqrt{11})^2(7\sqrt2+3\sqrt{11}),}{m = 88}
\InvRow{}{f(\sqrt{-91})}{x, \quad x^3 - 2x^2 - x - 2 = \sqrt{13}\,x,}{m = 91}
\InvRow{}{2f(\sqrt{-93})^{12}}{(3\sqrt3+\sqrt{31})^3(39+7\sqrt{31})^2,}{m = 93}
\InvRow{}{f(\sqrt{-97})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{9+\sqrt{97}}{2},}{m = 97}
\InvRow{}{f(\sqrt{-99})^3}{2x,}{m = 99}
\InvCont{}{x^3 - 13x^2 - 4x - 1 = \sqrt{33}\,(2x^2+x),}{}
\InvRow{}{\sqrt[8]{2}\,f_1(\sqrt{-100})}{x,}{m = 100}
\InvCont{}{x^2 - x - 1 = \sqrt5\,(x+1),}{}
\InvRow{}{f_1(\sqrt{-102})^6}{\sqrt2^3(1+\sqrt2)^3(3\sqrt2+\sqrt{17})^2,}{m = 102}
\InvRow{}{\sqrt2^{13}\,f(\sqrt{-105})^6}{}{}
\InvCont{}{(1+\sqrt5)^3(1+\sqrt3)^3(\sqrt3+\sqrt7)^3(\sqrt5+\sqrt7),}{m = 105}
\InvRow{}{f_1(\sqrt{-112})^8}{}{m = 112}
\InvCont{}{\sqrt2^7(1+\sqrt2)^4(2\sqrt2+\sqrt7)^2(3+\sqrt7),}{}
\InvRow{}{8f_1(\sqrt{-120})^{24}}{(1+\sqrt3)^6(1+\sqrt5)^6(\sqrt2+\sqrt3)^6}{m = 120}
\InvCont{}{(\sqrt3+\sqrt5)^6(\sqrt5+\sqrt6)^3(3+\sqrt{10})^2,}{}
\InvRow{}{\sqrt2^7\,f_1(\sqrt{-130})^2}{(1+\sqrt5)^3(3+\sqrt{13}),}{m = 130}
\InvRow{}{2f(\sqrt{-133})^4}{(3+\sqrt7)^2(5\sqrt7+3\sqrt{19}),}{m = 133}
\InvRow{}{f_1(\sqrt{-142})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 9 + 5\sqrt2,}{m = 142}\InvRow{\NFolio{3}{725}}{f(\sqrt{-163})}{x,\quad x^3 - 6x^2 + 4x - 2 = 0,}{m = 163}
\InvRow{}{2^9 f(\sqrt{-165})^{12}}{(1+\sqrt5)^6(\sqrt3+\sqrt5)^6}{m = 165}
\InvCont{}{(3\sqrt5+2\sqrt{11})^2(\sqrt{11}+\sqrt{15})^3}{}
\InvRow{}{2^6 f_1(\sqrt{-168})^{24}}{(1+\sqrt3)^{12}(1+\sqrt2)^6,}{m = 168}
\InvCont{}{(3+\sqrt7)^6(\sqrt3+\sqrt7)^6(\sqrt6+\sqrt7)^3(\sqrt7+\sqrt8)^2,}{}
\InvRow{}{f(\sqrt{-175})}{\sqrt2\,x,}{m = 175}
\InvCont{}{2x^3 - 4x^2 + x - 3 = \sqrt5(2x^2 - x + 1),}{}
\InvRow{}{\sqrt2^{7} f(\sqrt{-177})^6}{(23+3\sqrt{59})(1+\sqrt3)^9,}{m = 177}
\InvRow{}{\sqrt2^{5} f_1(\sqrt{-190})^2}{(1+\sqrt5)^3(3+\sqrt{10}),}{m = 190}
\InvRow{}{f(\sqrt{-193})^2}{\sqrt2\,x, \qquad x + \frac1x = 13 + \sqrt{193},}{m = 193}
\InvRow{}{\sqrt2^{9} f_1(\sqrt{-210})^6}{}{m = 210}
\InvCont{}{(1+\sqrt5)^3(\sqrt2+\sqrt3)^3(\sqrt3+\sqrt7)^3(5\sqrt5+\sqrt{14}),
\Sic{3x956}}{}
\InvRow{}{f_1(\sqrt{-232})^8}{}{m = 232}
\InvCont{}{2(1+\sqrt2)^6(5+\sqrt{29})^2(99+13\sqrt{58}),}{}
\InvRow{}{f_1(\sqrt{-240})^{24}}{\sqrt2^{17}(1+\sqrt5)^2(2+\sqrt3)^3(\sqrt3+\sqrt5)^3}{m = 240}
\InvCont{}{(1+\sqrt2)^6(3+\sqrt{10})^6(\sqrt2+\sqrt3)^6(\sqrt5+\sqrt6)^6,}{}
\InvRow{}{2 f(\sqrt{-253})^4}{(5+\sqrt{23})^2(13\sqrt{11}+9\sqrt{23}),}{m = 253}
\InvRow{}{\sqrt2^{13} f(\sqrt{-273})^6}{}{m = 273}
\InvCont{}{(3+\sqrt{13})^3(1+\sqrt3)^3(\sqrt3+\sqrt7)^3(11\sqrt{13}+15\sqrt7),}{}
\InvRow{}{8 f_1(\sqrt{-280})^8}{(1+\sqrt5)^4(1+\sqrt2)^2(3+\sqrt7)^2}{m = 280}
\InvCont{}{(\sqrt5+\sqrt7)^2(\sqrt7+\sqrt8)^2(5\sqrt5+3\sqrt{14}),}{}
\InvRow{}{2^6 f_1(\sqrt{-312})^{24}}{(1+\sqrt3)^{18}(3+\sqrt{13})^6(\sqrt2+\sqrt3)^6}{m = 312}
\InvCont{}{(2\sqrt3+\sqrt{13})^6(3\sqrt3+\sqrt{26})^3(5+\sqrt{26})^2,}{}
\InvRow{}{\sqrt2^{15} f_1(\sqrt{-330})^6}{(1+\sqrt5)^6}{m = 330}
\InvCont{}{(\sqrt5+\sqrt6)^3(\sqrt{11}+\sqrt{15})^3(\sqrt{10}+\sqrt{11}),}{}
\InvRow{}{\sqrt2^{19} f(\sqrt{-345})^6}{(1+\sqrt5)^6}{m = 345}
\InvCont{}{(1+\sqrt3)^3(3\sqrt3+\sqrt{23})^3(15\sqrt5+7\sqrt{23}),}{}
\InvRow{}{2^{16} f(\sqrt{-357})^6}{}{m = 357
\Sic{3x957}}
\InvCont{}{(\sqrt3+\sqrt7)^{12}(3+\sqrt7)^6(\sqrt{17}+\sqrt{21})^3(11+\sqrt{119})^2,}{}
\InvRow{}{\sqrt2^{7} f(\sqrt{-385})^2}{}{m = 385}
\InvCont{}{(1+\sqrt5)^2(3+\sqrt{11})(\sqrt5+\sqrt7)(\sqrt7+\sqrt{11}),}{}\InvRow{\NFolio{3}{726}}{f_1(\sqrt{-408})^{24}}{(1+\sqrt3)^{12}(\sqrt2+\sqrt3)^{12}(1+\sqrt2)^6}{m = 408}
\InvCont{}{(7+\sqrt{51})^6(3\sqrt2+\sqrt{17})^4(5\sqrt2+\sqrt{51})^3,}{}
\InvRow{}{\sqrt2^{9} f_1(\sqrt{-462})^6}{(\sqrt3+\sqrt7)^3}{m = 462}
\InvCont{}{(\sqrt6+\sqrt7)^3(\sqrt7+\sqrt{11})^3(22\sqrt{22}+39\sqrt7),}{}
\InvRow{}{2^5 f_1(\sqrt{-520})^8}{(1+\sqrt5)^6(1+\sqrt2)^4(3+\sqrt{13})^2}{m = 520}
\InvCont{}{(3+\sqrt{10})^2(5+\sqrt{26})(57+5\sqrt{130}),
\Sic{3x958}}{}
\InvRow{}{2 f_1(\sqrt{-760})^8}{(1+\sqrt5)^6(3+\sqrt{10})^2(13+3\sqrt{19})^2}{m = 760
\Sic{3x959}}
\InvCont{}{(3\sqrt2+\sqrt{19})^2(2\sqrt5+\sqrt{19})^2(51\sqrt{10}+37\sqrt{19}),}{}
\InvRow{}{2^{12} f_1(\sqrt{-840})^{24}}{(\sqrt3+\sqrt5)^{12}(1+\sqrt2)^6}{m = 840}
\InvCont{}{(1+\sqrt3)^6(1+\sqrt5)^6(3+\sqrt7)^6(3+\sqrt{10})^6}{}
\InvCont{}{(\sqrt2+\sqrt3)^6(\sqrt5+\sqrt7)^6(\sqrt6+\sqrt7)^6}{}
\InvCont{}{(\sqrt{14}+\sqrt{15})^3(3\sqrt3+2\sqrt7)^2(5\sqrt5+3\sqrt{14})^2,}{}
\InvRow{}{2^{24} f_1(\sqrt{-1320})^{24}}{(1+\sqrt3)^{18}(1+\sqrt5)^{12}(1+\sqrt2)^6}{m = 1320}
\InvCont{}{(3+\sqrt{10})^6(3+\sqrt{11})^6(\sqrt3+\sqrt5)^6(\sqrt5+\sqrt6)^6}{}
\InvCont{}{(\sqrt{11}+\sqrt{15})^6(3\sqrt5+2\sqrt{11})^6(4\sqrt2+\sqrt{33})^6}{}
\InvCont{}{(3\sqrt6+\sqrt{55})^3(\sqrt{10}+\sqrt{11})^2,}{}
\InvRow{}{2^{31} f(\sqrt{-1365})^{12}}{(\sqrt3+\sqrt7)^{12}(1+\sqrt5)^6(3+\sqrt7)^6}{m = 1365}
\InvCont{}{(3+\sqrt{13})^6(\sqrt3+\sqrt5)^6(2\sqrt3+\sqrt{13})^6}{}
\InvCont{}{(\sqrt{35}+\sqrt{39})^3(3\sqrt7+\sqrt{65})^2,}{}
\InvRow{}{2^{21} f_1(\sqrt{-1848})^{24}}{(1+\sqrt3)^{12}(\sqrt2+\sqrt3)^{12}}{m = 1848}
\InvCont{}{(3+\sqrt7)^{12}(3+\sqrt{11})^6(\sqrt3+\sqrt7)^6(\sqrt6+\sqrt7)^6}{}
\InvCont{}{(\sqrt7+\sqrt{11})^6(2\sqrt2+\sqrt7)^6(7\sqrt2+3\sqrt{11})^6}{}
\InvCont{}{(5\sqrt3+\sqrt{77})^6(\sqrt{21}+\sqrt{22})^3(22\sqrt{22}+39\sqrt7)^2.}{}

\UnitStart{u-3-index}{3}{Register}{Band III, Register}
\PlainHead{Register.}
\IndexNote{(Die Zahlen geben die Seiten an. Die Definitionen vorkommender Konstanten und Funktionen sind unter den Stichwörtern Konstante, Funktion, Modulfunktion nachgewiesen.)}
\IndexPages{\FolioSpan{3}{727}{731}\FolioTarget{3}{727}\FolioTarget{3}{728}\FolioTarget{3}{729}\FolioTarget{3}{730}\FolioTarget{3}{731}}
\begin{IndexColumns}
\IndexLetter{A}
\IndexLine{0}{Abbildung, eindeutige \Go{\Here-f-3-6}{6}.}
\IndexLine{0}{Abelsche Differentiale \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{--- Relationen \Go{\Here-f-3-205}{205}\,ff.}
\IndexLine{0}{Abelsches Theorem \Go{\Here-f-3-44}{44}, \Go{\Here-f-3-671}{671}, \Go{\Here-f-3-694}{694}.}
\IndexLine{0}{Abgeleitete Ideale \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Absolute eines rationalen Funktionals \Go{\Here-f-3-641}{641}.}
\IndexLine{0}{Absolute Normenreste \Go{\Here-f-3-394}{394}.}
\IndexLine{1}{--- Norm eines Funktionals \Go{\Here-f-3-644}{644}.}
\IndexLine{3}{---~---~--- Primfunktionals \Go{\Here-f-3-653}{653}.}
\IndexLine{0}{Additionstheorem der elliptischen Integrale \Go{\Here-f-3-43}{43}\,ff.}
\IndexLine{1}{--- von $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-50}{50}, \Go{\Here-f-3-142}{142}\,ff.}
\IndexLine{1}{--- der $\wp$-Funktion \Go{\Here-f-3-162}{162}.}
\IndexLine{1}{--- der $\vartheta$-Funktionen \Go{\Here-f-3-76}{76}\,ff.}
\IndexLine{1}{--- von $\theta(v)$, $H(v)$ \Go{\Here-f-3-142}{142}.}
\IndexLine{0}{Algebraische Darstellung von $\vartheta$ \Go{\Here-f-3-135}{135}\,ff.}
\IndexLine{2}{---~--- der Thetanullwerte \Go{\Here-f-3-135}{135}\,ff.}
\IndexLine{1}{--- Funktionen \Go{\Here-f-3-624}{624}.}
\IndexLine{0}{Allgemeine Teilungsgleichung \Go{\Here-f-3-216}{216}.}
\IndexLine{0}{Amplitude \Go{\Here-f-3-49}{49}.}
\IndexLine{0}{Anzahl der Geschlechter \Go{\Here-f-3-409}{409}.}
\IndexLine{0}{Äquivalenz, allgemeine, verschärfte \Go{\Here-f-3-366}{366}.}
\IndexLine{1}{--- in Ordnungen \Go{\Here-f-3-361}{361}\,ff.}
\IndexLine{1}{--- von Formen \Go{\Here-f-3-331}{331}.}
\IndexLine{3}{---~---~--- im quadratischen Körper \Go{\Here-f-3-347}{347}\,ff.}
\IndexLine{0}{Argument von $\vartheta$ \Go{\Here-f-3-68}{68}.}
\IndexLine{0}{Arithmetische Natur der Klassenfunktion \Go{\Here-f-3-426}{426}\,ff.}
\IndexLine{0}{Assoziierte Funktionale \Go{\Here-f-3-641}{641}.}
\IndexLetter{B}
\IndexLine{0}{Basis eines Funktionals \Go{\Here-f-3-651}{651}.}
\IndexLine{1}{--- eines Funktionenkörpers \Go{\Here-f-3-626}{626}.}
\IndexLine{1}{--- einer Ordnung \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Basisform \Go{\Here-f-3-356}{356}, \Go{\Here-f-3-651}{651}.}
\IndexLine{1}{--- eines Primfunktionals \Go{\Here-f-3-653}{653}.}
\IndexLine{0}{Birationale Transformation \Go{\Here-f-3-660}{660}.}
\IndexLetter{C}
\IndexLine{0}{Cauchy \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Cayleys Entwickelung der Modulfunktionen \Go{\Here-f-3-548}{548}.}
\IndexLine{0}{Charakter der $T$-Funktion \Go{\Here-f-3-64}{64}.}
\IndexLine{1}{--- einer ganzen Funktion \Go{\Here-f-3-53}{53}.}
\IndexLine{1}{--- einer quadratischen Form \Go{\Here-f-3-381}{381}.}
\IndexLine{0}{Charakteristik der $T$-Funktion \Go{\Here-f-3-64}{64}.}
\IndexLine{0}{Concordante Formen \Go{\Here-f-3-428}{428}.}
\IndexLetter{D}
\IndexLine{0}{Darstellung von Zahlen durch quadratische Formen \Go{\Here-f-3-376}{376}\,ff.}
\IndexLine{0}{Dekomposition von Substitutionen \Go{\Here-f-3-99}{99}\,ff.}
\IndexLine{0}{Derivierten von $\vartheta$ \Go{\Here-f-3-81}{81}\,ff.}
\IndexLine{0}{Differentiale \Go{\Here-f-3-681}{681}, \Go{\Here-f-3-688}{688}.}
\IndexLine{1}{---, Abelsche \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{---, eigentliche \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{---, elliptische \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- erster Gattung \Go{\Here-f-3-690}{690}.}
\IndexLine{1}{--- zweiter und dritter Gattung \Go{\Here-f-3-690}{690}, \Go{\Here-f-3-699}{699}.}
\IndexLine{0}{Differentialgleichung für $K$ \Go{\Here-f-3-168}{168}.}
\IndexLine{0}{Differentialquotienten \Go{\Here-f-3-679}{679}.}
\IndexLine{1}{--- erster Gattung \Go{\Here-f-3-691}{691}.}
\IndexLine{1}{---, Darstellung durch Polygonquotienten \Go{\Here-f-3-683}{683}.}
\IndexLine{0}{Dimensionen einer Polygonschar \Go{\Here-f-3-675}{675}.}
\IndexLine{0}{Dirichletsche Grenzformel \Go{\Here-f-3-404}{404}.}
\IndexLine{1}{--- Summen \Go{\Here-f-3-602}{602}.}
\IndexLine{0}{Diskriminante \Go{\Here-f-3-321}{321}\,ff.}
\IndexLine{1}{--- der Invariantengleichung \Go{\Here-f-3-431}{431}\,ff.}
\IndexLine{1}{--- des quadratischen Körpers \Go{\Here-f-3-339}{339}.}
\IndexLine{1}{--- einer Ordnung \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Diskriminante im algebraischen Funktionenkörper \Go{\Here-f-3-631}{631}.}
\IndexLine{0}{Diskriminantenform, Zahlen von \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Doppelpunkte \Go{\Here-f-3-687}{687}.}
\IndexLine{0}{Doppelt periodische Funktionen \Go{\Here-f-3-57}{57}.}
\IndexLine{3}{---~---~--- der zweiten Art \Go{\Here-f-3-59}{59}.}
\IndexLine{0}{Doppelverhältnis \Go{\Here-f-3-6}{6}.}
\IndexLetter{E}
\IndexLine{0}{Eigentliche Darstellbarkeit \Go{\Here-f-3-366}{366}.}
\IndexLine{1}{--- Teilungsgleichung \Go{\Here-f-3-216}{216}.}
\IndexLine{1}{--- Transformation \Go{\Here-f-3-103}{103}.}
\IndexLine{0}{Einheiten im Teilungskörper \Go{\Here-f-3-589}{589}.}
\IndexLine{1}{---, funktionale \Go{\Here-f-3-644}{644}.}
\IndexLine{0}{Einheitsfunktionen \Go{\Here-f-3-55}{55}.}
\IndexLine{0}{Einhellige Formen \Go{\Here-f-3-428}{428}.}
\IndexLine{0}{Einige Formen \Go{\Here-f-3-428}{428}.}
\IndexLine{0}{Elliptische Differentiale \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- Differentialgleichungen \Go{\Here-f-3-139}{139}, \Go{\Here-f-3-166}{166}.}
\IndexLine{1}{--- Funktionen Jacobis \Go{\Here-f-3-137}{137}\,ff.}
\IndexLine{1}{--- Integrale \Go{\Here-f-3-3}{3}.}
\IndexLine{1}{--- Kurven \Go{\Here-f-3-19}{19}, \Go{\Here-f-3-23}{23}.}
\IndexLine{0}{Entgegengesetzte Formen \Go{\Here-f-3-372}{372}.}
\IndexLine{0}{Entwickelung von $\log \eta(\omega)$ \Go{\Here-f-3-559}{559}.}
\IndexLine{0}{Euler \Go{\Here-f-3-17}{17}.}
\IndexLine{0}{Exponent einer ganzen Funktion \Go{\Here-f-3-677}{677}.}
\IndexLetter{F}
\IndexLine{0}{Formen zu einer Idealbasis \Go{\Here-f-3-332}{332}.}
\IndexLine{0}{Formenklassen \Go{\Here-f-3-333}{333}.}
\IndexLine{0}{Fremde Zahlen \Go{\Here-f-3-358}{358}.}
\IndexLine{0}{Fundamentale Einheiten \Go{\Here-f-3-398}{398}\,ff.}
\IndexLine{0}{Fundamentalsatz für $\theta$-Funktionen \Go{\Here-f-3-69}{69}.}
\IndexLine{0}{Funktionale \Go{\Here-f-3-363}{363}.}
\IndexLine{1}{--- im Körper $\overline{\Omega}$ \Go{\Here-f-3-642}{642}.}
\IndexLine{1}{---, rationale \Go{\Here-f-3-639}{639}.}
\IndexLine{0}{Funktion $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-49}{49}.}
\IndexLine{1}{--- $E(v)$ \Go{\Here-f-3-154}{154}\,ff.}
\IndexLine{1}{--- $H(u)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- $\wp(u)$ \Go{\Here-f-3-150}{150}.}
\IndexLine{1}{--- $\Pi(u,v)$ \Go{\Here-f-3-157}{157}.}
\IndexLine{1}{--- $\sigma(u)$ \Go{\Here-f-3-116}{116}.}
\IndexLine{1}{--- $T$ \Go{\Here-f-3-61}{61}.}
\IndexLine{1}{--- $\theta(u)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- $Z(v)$ \Go{\Here-f-3-154}{154}\,ff.}
\IndexLine{1}{--- $\zeta(u)$ \Go{\Here-f-3-161}{161}.}
\IndexLetter{G}
\IndexLine{0}{Galoissche Gruppe der Teilungsgleichung \Go{\Here-f-3-208}{208}.}
\IndexLine{3}{---~---~--- Transformationsgleichung \Go{\Here-f-3-284}{284}\,ff., \Go{\Here-f-3-305}{305}\,ff.}
\IndexLine{0}{Ganze Funktionale in $\overline{\Omega}$ \Go{\Here-f-3-643}{643}.}
\IndexLine{1}{--- Funktionen \Go{\Here-f-3-55}{55}, \Go{\Here-f-3-635}{635}.}
\IndexLine{1}{--- rationale Funktionale \Go{\Here-f-3-641}{641}.}
\IndexLine{0}{Gattung der Integrale \Go{\Here-f-3-39}{39}.}
\IndexLine{1}{--- von Punkten \Go{\Here-f-3-39}{39}.}
\IndexLine{0}{Gausssche Summen \Go{\Here-f-3-328}{328}.}
\IndexLine{1}{--- Transformation \Go{\Here-f-3-105}{105}\,ff., \Go{\Here-f-3-146}{146}.}
\IndexLine{0}{Gebrochene Funktionen \Go{\Here-f-3-658}{658}.}
\IndexLine{0}{Gehörig, zu einer Gruppe \Go{\Here-f-3-178}{178}.}
\IndexLine{0}{Genera von Formenklassen \Go{\Here-f-3-382}{382}.}
\IndexLine{0}{Geschlecht des Körpers \Go{\Here-f-3-685}{685}.}
\IndexLine{0}{Geschlechter von Formenklassen \Go{\Here-f-3-382}{382}.}
\IndexLine{2}{---~--- Idealklassen \Go{\Here-f-3-388}{388}, \Go{\Here-f-3-395}{395}\,ff.}
\IndexLine{0}{Gitterpunkte \Go{\Here-f-3-402}{402}.}
\IndexLine{0}{Grad eines algebraischen Funktionenkörpers \Go{\Here-f-3-625}{625}.}
\IndexLine{0}{Grundzahl \Go{\Here-f-3-339}{339}.}
\IndexLine{0}{Gruppe der Idealklassen \Go{\Here-f-3-598}{598}.}
\IndexLine{1}{--- von Kollineationen \Go{\Here-f-3-98}{98}.}
\IndexLine{1}{--- der Teilungsgleichung \Go{\Here-f-3-208}{208}\,ff.}
\IndexLine{1}{--- des Teilungskörpers \Go{\Here-f-3-576}{576}.}
\IndexLine{1}{--- der Transformationsgleichungen \Go{\Here-f-3-284}{284}\,ff., \Go{\Here-f-3-305}{305}\,ff.}
\IndexLine{0}{Gudermannsche Bezeichnung der elliptischen Funktionen \Go{\Here-f-3-49}{49}.}
\IndexLetter{H}
\IndexLine{0}{Hauptcharakteristiken \Go{\Here-f-3-72}{72}.}
\IndexLine{0}{Hauptordnung \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Haupt-$\vartheta$-Funktionen \Go{\Here-f-3-72}{72}.}
\IndexLine{0}{Haupttransformationen \Go{\Here-f-3-100}{100}.}
\IndexLine{1}{--- 2.\,Ordnung \Go{\Here-f-3-105}{105}.}
\IndexLine{1}{--- ungerader Ordnung \Go{\Here-f-3-110}{110}\,ff.}
\IndexLine{0}{Hermite \Go{\Here-f-3-16}{16}.}
\IndexLine{0}{Hermitesche Transformation \Go{\Here-f-3-17}{17}.}
\IndexLine{0}{Holomorphe Funktionen \Go{\Here-f-3-648}{648}.}
\IndexLine{0}{Homogene Variabeln \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- Weierstrasssche Funktionen \Go{\Here-f-3-564}{564}.}
\IndexLetter{I}
\IndexLine{0}{Idealgruppen \Go{\Here-f-3-596}{596}.}
\IndexLine{0}{Idealklassen \Go{\Here-f-3-333}{333}.}
\IndexLine{1}{--- nach den Ordnungen \Go{\Here-f-3-362}{362}\,ff.}
\IndexLine{0}{Idealteilungsfunktion \Go{\Here-f-3-592}{592}.}
\IndexLine{0}{Index \Go{\Here-f-3-430}{430}.}
\IndexLine{1}{--- eines Gruppenteilers \Go{\Here-f-3-597}{597}.}
\IndexLine{0}{Integrale der ersten, zweiten, dritten Gattung \Go{\Here-f-3-39}{39}, \Go{\Here-f-3-43}{43}, \Go{\Here-f-3-154}{154}, \Go{\Here-f-3-690}{690}, \Go{\Here-f-3-699}{699}.}
\IndexLine{1}{---, elliptische \Go{\Here-f-3-3}{3}.}
\IndexLine{0}{Invarianten, der elliptischen Funktionen \Go{\Here-f-3-13}{13}, \Go{\Here-f-3-15}{15}.}
\IndexLine{1}{--- der $f_4(x)$ \Go{\Here-f-3-15}{15}, \Go{\Here-f-3-152}{152}.}
\IndexLine{0}{Invariantengleichung \Go{\Here-f-3-237}{237}\,ff.}
\IndexLine{0}{Irreduzibilität der Klassengleichung \Go{\Here-f-3-442}{442}, \Go{\Here-f-3-619}{619}.}
\IndexLine{1}{--- des Klassenkörpers \Go{\Here-f-3-608}{608}.}
\IndexLine{0}{Isolierbedingungen \Go{\Here-f-3-401}{401}.}
\IndexLine{0}{Isolierte Polygone \Go{\Here-f-3-672}{672}.}
\IndexLetter{J}
\IndexLine{0}{Jacobische Bezeichnung der elliptischen Funktionen \Go{\Here-f-3-49}{49}.}
\IndexLine{1}{--- Funktionen $\theta(v)$, $H(v)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- Modulargleichungen \Go{\Here-f-3-273}{273} ff.}
\IndexLine{1}{--- $\vartheta$-Formeln \Go{\Here-f-3-80}{80}.}
\IndexLine{1}{--- Transformation \Go{\Here-f-3-30}{30}.}
\IndexLine{1}{--- Transzendenten \Go{\Here-f-3-153}{153}, \Go{\Here-f-3-157}{157}.}
\IndexLetter{K}
\IndexLine{0}{Klassenfunktion \Go{\Here-f-3-421}{421}.}
\IndexLine{0}{Klassengleichung \Go{\Here-f-3-421}{421}.}
\IndexLine{0}{Klasseninvarianten 420, Tabelle VI.}
\IndexLine{1}{---, Berechnung \Go{\Here-f-3-457}{457} ff.}
\IndexLine{1}{--- derselben Diskriminante \Go{\Here-f-3-435}{435}.}
\IndexLine{0}{Klassenkörper \Go{\Here-f-3-422}{422}, \Go{\Here-f-3-607}{607}, \Go{\Here-f-3-620}{620}.}
\IndexLine{1}{--- und Ordnungskörper \Go{\Here-f-3-455}{455}.}
\IndexLine{0}{Klassenzahl \Go{\Here-f-3-405}{405} ff.}
\IndexLine{0}{Klassenzahlrelationen \Go{\Here-f-3-423}{423}.}
\IndexLine{0}{Kollineationen \Go{\Here-f-3-97}{97}.}
\IndexLine{0}{Komplement des Moduls \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Komplementärer Modul \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Komplementäre Stammteiler \Go{\Here-f-3-382}{382}.}
\IndexLine{0}{Komplexe Multiplikation \Go{\Here-f-3-414}{414} ff.}
\IndexLine{2}{---~--- der Jacobischen elliptischen Funktionen \Go{\Here-f-3-583}{583}.}
\IndexLine{2}{---~--- von $\wp(u)$ \Go{\Here-f-3-566}{566}.}
\IndexLine{0}{Komposition der Formen \Go{\Here-f-3-335}{335}.}
\IndexLine{3}{---~---~--- in den Ordnungen \Go{\Here-f-3-369}{369} ff.}
\IndexLine{2}{---~--- Klassen \Go{\Here-f-3-370}{370}.}
\IndexLine{2}{---~--- Ordnungen \Go{\Here-f-3-373}{373} ff.}
\IndexLine{2}{---~--- quadratischen Formen \Go{\Here-f-3-428}{428} ff.}
\IndexLine{0}{Kongruenz (nach $\omega_1$, $\omega_2$) \Go{\Here-f-3-57}{57}.}
\IndexLine{0}{Kongruenzgruppe \Go{\Here-f-3-178}{178}, \Go{\Here-f-3-598}{598}.}
\IndexLine{0}{Kongruenzmoduln \Go{\Here-f-3-178}{178}.}
\IndexLine{0}{Konstante $e_1$, $e_2$, $e_3$ \Go{\Here-f-3-151}{151}.}
\IndexLine{1}{--- $\eta_1$, $\eta_2$ \Go{\Here-f-3-118}{118}, \Go{\Here-f-3-161}{161}.}
\IndexLine{1}{--- $\varkappa$ \Go{\Here-f-3-9}{9}, \Go{\Here-f-3-137}{137}.}
\IndexLine{1}{--- $K$, $K'$ \Go{\Here-f-3-139}{139} ff., \Go{\Here-f-3-168}{168} ff.}
\IndexLine{1}{--- $q$ \Go{\Here-f-3-83}{83}.}
\IndexLine{0}{Körper algebraischer Funktionen \Go{\Here-f-3-625}{625}.}
\IndexLine{0}{Körperdiskriminante \Go{\Here-f-3-637}{637}.}
\IndexLine{0}{Kovarianten der $f_4(x)$ \Go{\Here-f-3-16}{16}.}
\IndexLine{0}{Kroneckersche Grenzformel \Go{\Here-f-3-526}{526} f.}
\IndexLine{1}{--- Klassenzahlrelation \Go{\Here-f-3-423}{423}.}
\IndexLine{0}{Kurven, elliptische \Go{\Here-f-3-19}{19}.}
\IndexLine{1}{---, rationale \Go{\Here-f-3-19}{19}.}
\IndexLetter{L}
\IndexLine{0}{Landensche Transformation \Go{\Here-f-3-105}{105} ff., \Go{\Here-f-3-146}{146}.}
\IndexLine{0}{Legendre \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Legendresche Relation 156 (161, 118).}
\IndexLine{0}{Legendresches Symbol \Go{\Here-f-3-322}{322}, \Go{\Here-f-3-385}{385} ff.}
\IndexLine{2}{---~---, erweitertes \Go{\Here-f-3-323}{323}.}
\IndexLine{0}{Lineare Abhängigkeit \Go{\Here-f-3-70}{70}.}
\IndexLine{0}{Lineare Abhängigkeit der Funktionen $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-114}{114}.}
\IndexLine{2}{---~--- der $\vartheta$-Funktionen \Go{\Here-f-3-103}{103}.}
\IndexLine{1}{--- Fundamentaltransformationen \Go{\Here-f-3-101}{101}.}
\IndexLine{1}{--- Substitution \Go{\Here-f-3-6}{6}, \Go{\Here-f-3-8}{8}.}
\IndexLine{1}{--- Transformation \Go{\Here-f-3-5}{5}, \Go{\Here-f-3-8}{8}, \Go{\Here-f-3-98}{98}.}
\IndexLine{2}{---~--- von $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-147}{147} ff.}
\IndexLine{3}{---~---~--- $\eta(\omega)$ \Go{\Here-f-3-124}{124}.}
\IndexLine{2}{---~--- der Funktionen $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-114}{114}, \Go{\Here-f-3-132}{132}.}
\IndexLine{2}{---~--- von $\sigma$ \Go{\Here-f-3-118}{118}.}
\IndexLine{2}{---~--- der $\vartheta$-Funktionen \Go{\Here-f-3-103}{103} ff., \Go{\Here-f-3-130}{130}.}
\IndexLine{0}{Linearformen, Primzahlen in den \Go{\Here-f-3-613}{613}.}
\IndexLetter{M}
\IndexLine{0}{Minimalbasis im Funktionenkörper \Go{\Here-f-3-637}{637}.}
\IndexLine{0}{Modulargleichung \Go{\Here-f-3-36}{36}, \Go{\Here-f-3-226}{226}.}
\IndexLine{1}{--- in irrationaler Form \Go{\Here-f-3-269}{269} ff.}
\IndexLine{1}{---, Jacobische \Go{\Here-f-3-273}{273} ff.}
\IndexLine{0}{Modularkorrespondenzen \Go{\Here-f-3-280}{280} ff.}
\IndexLine{0}{Modul der elliptischen Integrale \Go{\Here-f-3-9}{9}.}
\IndexLine{4}{---~---~---~--- durch Thetanullwerte dargestellt \Go{\Here-f-3-137}{137}.}
\IndexLine{2}{---~--- Kongruenzgruppe \Go{\Here-f-3-598}{598}.}
\IndexLine{2}{---~--- $\vartheta$-Funktion \Go{\Here-f-3-68}{68}.}
\IndexLine{0}{Modulfunktionen \Go{\Here-f-3-177}{177}.}
\IndexLine{1}{---, $\eta(\omega)$ \Go{\Here-f-3-85}{85}, \Go{\Here-f-3-112}{112} ff.}
\IndexLine{1}{---, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-85}{85} f., \Go{\Here-f-3-112}{112} ff.}
\IndexLine{1}{---, $\gamma_2(\omega)$, $\gamma_3(\omega)$ \Go{\Here-f-3-179}{179}.}
\IndexLine{1}{---, $j(\omega)$ \Go{\Here-f-3-153}{153}, \Go{\Here-f-3-174}{174} ff.}
\IndexLine{0}{Monodromiegruppe der Teilungsgleichung \Go{\Here-f-3-212}{212} ff.}
\IndexLine{0}{Multiplikation der elliptischen Funktionen \Go{\Here-f-3-190}{190} ff., \Go{\Here-f-3-576}{576}.}
\IndexLine{1}{--- des elliptischen Differentials mit 2: \Go{\Here-f-3-18}{18}.}
\IndexLine{1}{--- von $\wp(u)$ \Go{\Here-f-3-196}{196} ff.}
\IndexLine{1}{--- bei Transformationen \Go{\Here-f-3-97}{97}.}
\IndexLine{0}{Multiplikator einer Transformation \Go{\Here-f-3-31}{31}.}
\IndexLine{0}{Multiplikatorgleichung \Go{\Here-f-3-37}{37}, \Go{\Here-f-3-226}{226}.}
\IndexLine{1}{--- erster Stufe \Go{\Here-f-3-249}{249} ff.}
\IndexLetter{N}
\IndexLine{0}{Normalbasen \Go{\Here-f-3-676}{676}.}
\IndexLine{0}{Normalform des elliptischen Differentials \Go{\Here-f-3-9}{9}.}
\IndexLine{1}{---, Legendresche \Go{\Here-f-3-13}{13}.}
\IndexLine{1}{---, Weierstrasssche \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Normalintegrale der drei Gattungen \Go{\Here-f-3-43}{43}.}
\IndexLine{0}{Normen im algebraischen Funktionenkörper \Go{\Here-f-3-627}{627}.}
\IndexLine{0}{Normenreste \Go{\Here-f-3-389}{389}.}
\IndexLine{1}{--- der Primzahlpotenzen \Go{\Here-f-3-390}{390} ff.}
\IndexLine{0}{Normenrestgruppen \Go{\Here-f-3-389}{389} ff.}
\IndexLetter{O}
\IndexLine{0}{Ordnung der doppelt periodischen Funktionen \Go{\Here-f-3-58}{58}.}
\IndexLine{2}{---~--- Nullpunkte \Go{\Here-f-3-54}{54}.}
\IndexLine{2}{---~--- $T$-Funktion \Go{\Here-f-3-61}{61}, \Go{\Here-f-3-67}{67}.}
\IndexLine{2}{---~--- Unstetigkeitspunkte \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Ordnungen im quadratischen Körper \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Ordnungsgruppe \Go{\Here-f-3-358}{358}.}
\IndexLine{0}{Ordnungskörper \Go{\Here-f-3-455}{455}.}
\IndexLine{0}{Ordnungszahlen \Go{\Here-f-3-666}{666}.}
\IndexLetter{P}
\IndexLine{0}{Parallele Formen \Go{\Here-f-3-361}{361}, \Go{\Here-f-3-377}{377}.}
\IndexLine{0}{Partielle Differentialgleichung für $\vartheta$ \Go{\Here-f-3-71}{71}.}
\IndexLine{0}{Periodenparallelogramm \Go{\Here-f-3-56}{56}.}
\IndexLine{0}{Periodenteilung \Go{\Here-f-3-204}{204}.}
\IndexLine{0}{Periodizität, allgemeine \Go{\Here-f-3-56}{56}.}
\IndexLine{1}{--- von $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-51}{51}.}
\IndexLine{0}{Periodizitätsfaktor \Go{\Here-f-3-61}{61}.}
\IndexLine{0}{Pole von $\wp(\mu,u)$ \Go{\Here-f-3-568}{568}.}
\IndexLine{0}{Polygone in algebraischen Körpern \Go{\Here-f-3-667}{667}.}
\IndexLine{0}{Polygonklasse \Go{\Here-f-3-671}{671}.}
\IndexLine{0}{Polygonquotienten \Go{\Here-f-3-671}{671}.}
\IndexLine{0}{Polygonschar erster Gattung \Go{\Here-f-3-672}{672}.}
\IndexLine{0}{Polygonscharen \Go{\Here-f-3-672}{672}.}
\IndexLine{0}{Positive Idealbasen \Go{\Here-f-3-331}{331}.}
\IndexLine{0}{Potenzsummen \Go{\Here-f-3-632}{632}.}
\IndexLine{0}{Primäre Ideale \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Primdiskriminanten \Go{\Here-f-3-322}{322}.}
\IndexLine{0}{Primfunktionale \Go{\Here-f-3-646}{646}.}
\IndexLine{0}{Primideale ersten Grades im Teilungskörper \Go{\Here-f-3-594}{594}.}
\IndexLine{1}{--- in den Klassen \Go{\Here-f-3-611}{611}.}
\IndexLine{0}{Produktdarstellung der $\vartheta$-Funktionen \Go{\Here-f-3-83}{83} ff.}
\IndexLine{0}{Punkt im algebraischen Körper \Go{\Here-f-3-661}{661}.}
\IndexLine{0}{Punkte der 1., 2., 3. Gattung \Go{\Here-f-3-39}{39}.}
\IndexLetter{Q}
\IndexLine{0}{Quadratische Klassengleichungen \Go{\Here-f-3-546}{546}.}
\IndexLine{1}{--- Körper \Go{\Here-f-3-338}{338} ff.}
\IndexLine{1}{--- Substitutionen \Go{\Here-f-3-13}{13}.}
\IndexLetter{R}
\IndexLine{0}{Rationale Integrale \Go{\Here-f-3-4}{4}.}
\IndexLine{0}{Raumkurve vierter Ordnung \Go{\Here-f-3-23}{23}.}
\IndexLine{0}{Reihendarstellung der $\vartheta$-Funktionen \Go{\Here-f-3-86}{86} ff.}
\IndexLine{0}{Reihenentwickelung der elliptischen Funktionen, Tabelle IV, \Go{\Here-f-3-162}{162} ff.}
\IndexLine{2}{---~--- Transzendenten 2. Gattung, Tabelle V.}
\IndexLine{2}{---~--- $\wp$-Funktion \Go{\Here-f-3-185}{185} ff.}
\IndexLine{2}{---~--- $\sigma$-Funktionen \Go{\Here-f-3-182}{182} ff., \Go{\Here-f-3-186}{186}.}
\IndexLine{2}{---~--- $\vartheta$-Quotienten, Tabelle I, II, III.}
\IndexLine{0}{Reihenkonvergenz \Go{\Here-f-3-553}{553}.}
\IndexLine{0}{Residuen \Go{\Here-f-3-54}{54}, \Go{\Here-f-3-702}{702} ff.}
\IndexLine{0}{Residuensumme \Go{\Here-f-3-703}{703}.}
\IndexLine{0}{Resolventen für den 5. Transformationsgrad \Go{\Here-f-3-309}{309} ff.}
\IndexLine{0}{Reziproke Substitution \Go{\Here-f-3-98}{98}.}
\IndexLine{0}{Reziprozitätsgesetz der quadratischen Reste \Go{\Here-f-3-345}{345}.}
\IndexLine{0}{Riemann-Rochscher Satz \Go{\Here-f-3-695}{695}.}
\IndexLine{0}{Riemannsche Fläche \Go{\Here-f-3-666}{666}.}
\IndexLetter{S}
\IndexLine{0}{Satz von Cauchy \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Schläflische Modulargleichungen \Go{\Here-f-3-256}{256} ff.}
\IndexLine{2}{---~--- für Primzahlgrad \Go{\Here-f-3-265}{265} ff.}
\IndexLine{2}{---~--- für zusammengesetzten Grad \Go{\Here-f-3-274}{274} ff.}
\IndexLine{0}{Sigma-Funktionen \Go{\Here-f-3-116}{116}.}
\IndexLine{2}{---~--- durch $\vartheta$ dargestellt \Go{\Here-f-3-122}{122} ff.}
\IndexLine{0}{Sigmanullwerte \Go{\Here-f-3-119}{119} ff.}
\IndexLine{0}{Singuläre Moduln \Go{\Here-f-3-419}{419}.}
\IndexLine{1}{--- Perioden \Go{\Here-f-3-413}{413} ff.}
\IndexLine{1}{--- Werte der Modulfunktionen \Go{\Here-f-3-419}{419}.}
\IndexLine{2}{---~--- von $j(\omega)$ \Go{\Here-f-3-418}{418}.}
\IndexLine{0}{Spuren im algebraischen Funktionenkörper \Go{\Here-f-3-627}{627}.}
\IndexLine{0}{Stammdiskriminante \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Stamm einer Diskriminante \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Stammteiler einer Diskriminante \Go{\Here-f-3-380}{380}.}
\IndexLine{0}{Substitutionen, ganze \Go{\Here-f-3-6}{6}.}
\IndexLine{1}{---, Hermitesche \Go{\Here-f-3-17}{17}.}
\IndexLine{1}{---, lineare \Go{\Here-f-3-6}{6}, \Go{\Here-f-3-8}{8}.}
\IndexLine{1}{---, quadratische \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Symbol von Legendre \Go{\Here-f-3-322}{322}.}
\IndexLine{3}{---~---~---, erweitertes \Go{\Here-f-3-323}{323}.}
\IndexLine{0}{Symbolische Multiplikation von Stammteilern \Go{\Here-f-3-380}{380} ff.}
\IndexLetter{T}
\IndexLine{0}{Taylorsche Entwickelung \Go{\Here-f-3-660}{660}.}
\IndexLine{0}{Teilbarkeit der Funktionale \Go{\Here-f-3-644}{644}.}
\IndexLine{0}{Teiler einer uneigentlichen Polygonklasse \Go{\Here-f-3-674}{674}.}
\IndexLine{1}{--- eines Ideals \Go{\Here-f-3-353}{353}.}
\IndexLine{1}{---, größter gemeinschaftlicher von Funktionalen \Go{\Here-f-3-645}{645}.}
\IndexLine{0}{Teilung der elliptischen Funktionen \Go{\Here-f-3-200}{200}.}
\IndexLine{4}{---~---~---~--- mit singulärem Modul \Go{\Here-f-3-588}{588}.}
\IndexLine{2}{---~--- Perioden \Go{\Here-f-3-204}{204}.}
\IndexLine{0}{Teilungsgleichung \Go{\Here-f-3-202}{202}.}
\IndexLine{1}{---, allgemeine, eigentliche \Go{\Here-f-3-216}{216}.}
\IndexLine{1}{---, auf Transformationsgleichungen zurückgeführt \Go{\Here-f-3-217}{217} ff.}
\IndexLine{1}{---, ihre Gruppe \Go{\Here-f-3-208}{208} ff.}
\IndexLine{0}{Teilungskörper \Go{\Here-f-3-573}{573}, \Go{\Here-f-3-592}{592}, \Go{\Here-f-3-620}{620}.}
\IndexLine{1}{--- und Klassenkörper \Go{\Here-f-3-620}{620}.}
\IndexLine{0}{Thetafunktion \Go{\Here-f-3-68}{68} ff.}
\IndexLine{0}{Thetanullwerte \Go{\Here-f-3-85}{85}.}
\IndexLine{0}{Thetaquotienten \Go{\Here-f-3-88}{88} ff.}
\IndexLine{0}{Transformation von Differentialen \Go{\Here-f-3-5}{5}.}
\IndexLine{1}{---, Gausssche \Go{\Here-f-3-33}{33}.}
\IndexLine{1}{---, Hermitesche \Go{\Here-f-3-17}{17}.}
\IndexLine{1}{---, Jacobische \Go{\Here-f-3-32}{32}.}
\IndexLine{1}{---, Landensche \Go{\Here-f-3-34}{34}.}
\IndexLine{1}{--- 2. Grades \Go{\Here-f-3-32}{32}.}
\IndexLine{1}{--- 3. Grades \Go{\Here-f-3-35}{35}.}
\IndexLine{1}{--- der $T$-Funktionen \Go{\Here-f-3-94}{94}.}
\IndexLine{0}{Transformationsgleichung \Go{\Here-f-3-221}{221}.}
\IndexLine{1}{---, Bildung der \Go{\Here-f-3-225}{225} ff.}
\IndexLine{1}{--- erster Stufe \Go{\Here-f-3-246}{246}.}
\IndexLine{1}{--- für $\gamma_2$ und $\gamma_3$ \Go{\Here-f-3-247}{247} ff.}
\IndexLine{0}{Transformationsgrad \Go{\Here-f-3-94}{94}, \Go{\Here-f-3-234}{234}.}
\IndexLine{0}{Transformationszahl \Go{\Here-f-3-94}{94}, \Go{\Here-f-3-234}{234}.}
\IndexLetter{U}
\IndexLine{0}{Uneigentliche Äquivalenz \Go{\Here-f-3-331}{331}.}
\IndexLine{1}{--- Diskriminanten \Go{\Here-f-3-321}{321}.}
\IndexLine{1}{--- Polygonklassen \Go{\Here-f-3-674}{674}.}
\IndexLine{0}{Unstetigkeitspunkte \Go{\Here-f-3-53}{53}.}
\IndexLetter{V}
\IndexLine{0}{Vertauschung von Argument und Parameter \Go{\Here-f-3-157}{157}.}
\IndexLine{0}{Verwandte $T$-Funktionen \Go{\Here-f-3-65}{65}.}
\IndexLine{1}{--- $\theta$-Funktionen \Go{\Here-f-3-70}{70}.}
\IndexLine{0}{Verzweigungspolygon \Go{\Here-f-3-669}{669}.}
\IndexLine{0}{Verzweigungspunkt \Go{\Here-f-3-669}{669}.}
\IndexLine{0}{Verzweigungszahl \Go{\Here-f-3-669}{669}.}
\IndexLetter{W}
\IndexLine{0}{Weierstrass \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Weierstrasssche Primfaktoren \Go{\Here-f-3-56}{56}.}
\IndexLine{1}{--- $\wp$-Funktion \Go{\Here-f-3-150}{150}.}
\IndexLine{1}{--- $\sigma$-Funktionen \Go{\Here-f-3-116}{116}.}
\IndexLine{1}{--- Transzendenten 2. und 3. Gattung \Go{\Here-f-3-160}{160} ff.}
\IndexLine{0}{Wurzeln der Transformationsgleichung \Go{\Here-f-3-231}{231}.}
\IndexLine{0}{Wurzelsystem, vollständiges \Go{\Here-f-3-533}{533}.}
\IndexLetter{Z}
\IndexLine{0}{Zahlgruppen \Go{\Here-f-3-358}{358}, \Go{\Here-f-3-596}{596}.}
\IndexLine{0}{Zahlringe \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Zerfällung der Klassengleichung \Go{\Here-f-3-616}{616}.}
\IndexLine{0}{Zusammensetzung der Transformationen \Go{\Here-f-3-95}{95} ff.}
\IndexLine{0}{Zweiteilung der elliptischen Funktionen \Go{\Here-f-3-200}{200}.}
\end{IndexColumns}

\UnitStart{u-3-corr}{3}{Berichtigungen}{Band III, Berichtigungen}
\begingroup\Corrections
\NextFolio{3}{732}
\CorrHead{Berichtigungen zum ersten Bande.}

\noindent (Kleinere Versehen, die der Leser leicht selbst verbessert, sind hier nicht aufgeführt.)

\Strich

\Errat{Seite 185, Zeile 4 v.\,o. lies $(m-s)(n-s)+s$ statt $(m-s)(n-s)$ nach einigen leicht ersichtlichen Änderungen in den letzten Zeilen von Seite 184.}
\Errat{Seite 186, Formel (4) lies $n\mu + m\nu$ statt $n\nu + m\mu$.}
\Errat{Seite 195, Zeile 7 v.\,o. lies zwei statt drei.}
\Errat{Seite 198, Zeile 13 v.\,o. lies $U_1^2$ statt $U_1$.}
\Errat{Seite 215, Zeile 7 v.\,u. lies $\lambda : r^2$ statt $\lambda r^2$.}
\Errat{Seite 221, Formel (13) und (14) lies $r^{-1}$ statt $r$.}
\Errat{Seite 246, Zeile 6 v.\,u. ist $O_1$ zu streichen.}
\Errat{Seite 320, Formel 7 das zweite $\Phi(z)\theta(z)^2$ durch $\Phi(x)\theta(x)^2$ zu ersetzen.}
\Errat{Seite 339, Zeile 4 v.\,u. lies reellem statt imaginärem.}
\Errat{Seite 445, Zeile 19 v.\,o. lies unlösbar statt lösbar.}
\Errat{Seite 487, Zeile 13 v.\,o. lies $(\operatorname{mod}p)$ statt $(\operatorname{mod}m)$.}
\Errat{Seite 541, Zeile 9 v.\,o. lies $\mu$ statt $m$.}
\Errat{Seite 552, Zeile 11 v.\,o. lies $\psi'/\pi$ statt $\psi/\pi$.}
\Errat{Seite 657, Zeile 7 v.\,u. ist hinter „Normalgleichung“ einzuschalten: mit reellen Wurzeln.}
\CorrHead{Berichtigungen zum zweiten Bande.}
\Errat{Seite 231, 232. Bei der Anwendung, die hier von dem Satze 4 gemacht ist, wurde übersehen, daß die Invarianten selbst zum Rationalitätsbereich gehören, daß also die Darstellung von $J$ als rationale Funktion von $\theta$ eine reine Identität ($J = J$) ist. Demnach ist der Absatz Seite 231 unten von „Aus diesem Satze“ bis 232 oben „unentschieden bleiben“ zu streichen.}
\Errat{Seite 640, Zeile 14 v.\,o. lies $F'(\tau)$ statt $F'(\tau')$.}
\Errat{Seite 697, Zeile 13 v.\,u.: Die hier folgende Schlußweise muß folgendermaßen abgeändert werden:}

\noindent Aus (13) ergibt sich durch Multiplikation mit $g_s$ und Summation:
\[-n\varkappa \sum \delta_s g_s + \alpha u < \sum g_s \lambda_s < \sum \delta_s g_s + \alpha u.
\Sic{3x961}\]

\NFolio{3}{733}Setzt man
\[n\varkappa\sum\delta_s|g_s| = g,\]
so ist um so mehr, da die Summe der absoluten Werte nicht kleiner ist, als der absolute Wert der Summe:
\Weq{}{14}{-g + \alpha u < \sum g_s\lambda_s < g + \alpha u.}
Man setze nun
\[-g + \alpha u = a, \qquad g + \alpha u = a'\]
\[\Tight \alpha\delta = a' - a = 2g\]
und erhält:
\Weq{}{15}{a < \sum g_s\lambda_s < a'.}
Ersetzt man $u$ durch $u' = u + \delta$, so geht $a$ in $a'$ über (das wäre bei der Formulierung des Textes nicht der Fall), und wenn man $a'' = a' + \alpha\delta = g + \alpha u'$ setzt, und wenn $\lambda_s'$ ebenso von $u'$ abhängt wie $\lambda_s$ von $u$, so ergibt sich
\[a' < \sum g_s\lambda_s' < a''.\]
Durch Fortsetzung dieses Verfahrens wird eine Reihe von ganzen Zahlen
\[\eta, \eta', \eta'', \eta''', \ldots\]
den folgenden Bedingungen gemäß bestimmt.

Von hier kann wie im Text Seite 698 oben fortgefahren werden. Der Text auf S.~697 wird richtig durch folgende vier Korrekturen:

\Errat{Seite 697, Zeile 13 v.\,u. lies $nk\sum\delta_s|g_s|$ statt $k\sum\delta_s\gamma_s$.}
\Errat{Seite 697, Zeile 11 v.\,u. lies $-g$ statt $-ng$.}
\Errat{Seite 697, Zeile 3 v.\,u. lies $-g$ statt $-ng$.}
\Errat{Seite 697, Zeile 1 v.\,u. lies $2g$ statt $(n+1)g$.}
\CorrHead{Berichtigungen zum dritten Bande.}

\Errat{Seite \Go{\Here-f-3-28}{28}, Formel (23) lies $K^2$ statt $K_2$.}
\Errat{Seite \Go{\Here-f-3-124}{124}, Formelsystem (8) lies $u$ statt $u_1$.}
\Errat{Seite \Go{\Here-f-3-180}{180}, Zeile 9 v.\,u. lies $\alpha^2\beta\delta$ statt $\alpha^2\beta\gamma$.}
\Errat{Seite \Go{\Here-f-3-185}{185}, letzte Zeile und Seite \Go{\Here-f-3-186}{186}, Formel (6), (7) lies $g_2^2$ statt $g_3^2$.}
\Errat{Seite \Go{\Here-f-3-333}{333}, Zeile 8 v.\,o. lies „äquivalent, wenn“ statt „äquivalent. Wenn“.}
\Errat{Seite \Go{\Here-f-3-340}{340}, Zeile 4 v.\,u. lies $a_{22}$ statt $a_{12}$.}
\Errat{Seite \Go{\Here-f-3-394}{394}, Zeile 18 v.\,o. b) ist $-5$ zu streichen.}
\Errat{Seite \Go{\Here-f-3-525}{525}, Formel (1) lies $Ax^2$ statt $Ax$.}
\par\endgroup

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\csname L@en@words\endcsname\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=en-u-1-front,level=0]{English AI translation}
\bookmark[dest=en-u-1-front,level=1]{Volume I (1895)}%
\UnitStart{u-1-front}{1}{Title page and preface}{Volume I, Title and preface}
\TitleLeaf{page}{\begin{center}\NFolio{1}{III}{\LARGE \Wide{LEHRBUCH}}\\[10pt]
{\small DER}\\[10pt]
{\Huge \Wide{ALGEBRA.}}\\[5pt]
{\large [TEXTBOOK OF ALGEBRA]}\\[17pt]
{\small BY}\\[10pt]
{\LARGE HEINRICH WEBER,}\\[3pt]
{\footnotesize PROFESSOR OF MATHEMATICS AT THE UNIVERSITY OF GÖTTINGEN.}\\[14pt]
\rule{3cm}{0.4pt}\\[20pt]
{\large \Wide{IN TWO VOLUMES.}}\\[14pt]
{\large \textbf{FIRST VOLUME.}}\\[14pt]
\rule{2.5cm}{0.4pt}\\[17pt]
{\small \Wide{WITH 28 FIGURES PRINTED IN THE TEXT.}}\\[20pt]
\rule{.62\linewidth}{.6pt}\\[10pt]
{\large BRAUNSCHWEIG,}\\[3pt]
{\small PRINTED AND PUBLISHED BY FRIEDRICH VIEWEG AND SON.}\\[3pt]
{\large \Wide{1895.}}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{1}{IV}\rule{.36\linewidth}{0.4pt}\\[4pt]
\Wide{All rights reserved}.\\[1pt]
\rule{.36\linewidth}{0.4pt}
\end{center}}
\PrefaceHead{PREFACE.}
\NFolio{1}{V}Given the way algebra has developed in recent decades, a survey that brings together the various theoretical approaches and the many different applications may be useful even after Serret's textbook, excellent as it was in its day.

For years I have had plans for such an undertaking, which, after all, seemed large and far-reaching and called for various kinds of preparatory work. Only after I had covered the whole ground several times in university lectures and treated some parts in more detail did I decide to set about the work, of which the first volume is now complete.

I meant to write a textbook that, without presupposing much prior knowledge, would introduce the reader to modern algebra and lead them on to the more advanced and difficult parts, where interest in the subject really comes alive. The necessary tools, elementary and advanced alike, were to emerge from the development itself, so as to make the exposition as independent of other textbooks as possible.

Two things have become particularly important in the latest developments in algebra: on the one hand, group theory, which is coming more and more to dominate the subject and whose power to bring order and clarity can be felt everywhere, and on the other, the way number theory has come into play.
\NFolio{1}{VI}Although algebra goes in part beyond number theory and reaches into other fields, for example the theory of functions, or, in its applications, into geometry as well, the theory of numbers still provides the best example for all algebraic reasoning, and the questions of number theory that are of most interest today are chiefly algebraic in nature. That marked out the path I was to take in my work.

This large body of material is divided into two volumes. The first volume contains the elementary part of algebra, which one may call, by a traditional expression, \emph{symbolic calculation}; it then gives rules for computing the roots of equations numerically and the beginnings of Galois theory.

The second volume, which will, I hope, follow the first before long, is to present the general theory of finite groups, the theory of groups of linear substitutions, and applications to various particular problems. It is to close with the theory of algebraic numbers, where an attempt is made to bring together the different points of view from which the theory has so far been considered.

Finally, the second volume is to contain an alphabetical index to both volumes.

As can only be expected in a discipline that is developing rapidly and is being worked on from very different sides, usage and notation in algebra vary widely and often disagree. This makes it very difficult both to give a unified account and to find one's way into the various works.

I have therefore tried to use the most suitable language I could find and to use it consistently, and in doing so I have often consulted colleagues. I may express the hope that this has helped to establish a uniform terminology.

The references to the literature and the historical notes in the book make no claim at all to completeness, though I have tried,
\NFolio{1}{VII}as far as possible, to mention the most important sources and aids in the literature in the appropriate places.

It is a pleasant duty to thank here the many friends and colleagues who have taken a lively and active part in the progress of my work. My thanks go first to my friend Dedekind for his steadfast help in correcting the proofs. Though he had no influence on the plan or execution of my work, I do not want to leave unmentioned that many years ago a set of notes from a course he gave at Göttingen in the winter of 1857/58 on higher algebra, and in particular on Galois theory, stirred in me an even livelier interest in that theory, which had probably never before been taught so fully at our universities.

I must also say how much I owe in ideas and instruction to my friend and colleague F.~Klein, who followed the progress of the work with the keenest interest and whose expert advice, always given with the greatest readiness, had a great influence on a number of parts of the book.

I cannot name here all the colleagues and friends who have helped me with their advice; the reader will find them mentioned in the relevant places. But I must still acknowledge Mr. E.~Hess in Marburg, Mr. Fr.~Meyer in Clausthal, and Mr. R.~Fricke in Braunschweig, whose expert and careful work on the laborious task of correcting the proofs has helped make the text accurate and correct.

Finally, my thanks go to the publishers, whose readiness to meet my wishes and whose care in printing and producing the book have done much to make the work as a whole a success.

\smallskip

Göttingen, November 1894.

\smallskip

\Signed{The Author.}

\UnitStart{u-1-toc}{1}{Weber’s table of contents}{Volume I, Contents}
\TocHead{\NFolio{1}{IX}Contents of the first volume.}
\TocLine{1}{Introduction}{1}
\TocBook{First Book.}{The foundations.}
\TocChap{First Chapter.}{Rational functions.}{c-1-1}
\TocSec{1}{1}{Integral functions}{23}
\TocSec{1}{2}{A theorem of Gauss}{25}
\TocSec{1}{3}{Division}{27}
\TocSec{1}{4}{Division by a linear function}{30}
\TocSec{1}{5}{Fractional functions; divisibility}{32}
\TocSec{1}{6}{Greatest common divisor}{34}
\TocSec{1}{7}{Products of linear factors}{39}
\TocSec{1}{8}{The binomial theorem}{42}
\TocSec{1}{9}{Interpolation}{44}
\TocSec{1}{10}{Solution of the interpolation problem by differences}{46}
\TocSec{1}{11}{Arithmetic sequences of higher order}{47}
\TocSec{1}{12}{The multinomial theorem}{50}
\TocSec{1}{13}{Derived functions}{51}
\TocSec{1}{14}{Derivative of a product}{54}
\TocSec{1}{15}{Integral functions of several variables: forms}{56}
\TocSec{1}{16}{The derivatives of functions of several variables}{59}
\TocSec{1}{17}{Euler's theorem on homogeneous functions}{62}
\TocChap{Second Chapter.}{Determinants.}{c-1-2}
\TocSec{1}{18}{Permutations of $n$ elements}{64}
\TocSec{1}{19}{Permutations of the first and second kind}{65}
\TocSec{1}{20}{Determinants}{68}
\TocSec{1}{21}{Principal theorems on determinants}{70}
\TocSec{1}{22}{\NFolio{1}{X}Subdeterminants}{72}
\TocSec{1}{23}{The subdeterminants in the wider sense}{77}
\TocSec{1}{24}{Linear homogeneous equations}{81}
\TocSec{1}{25}{Elimination from linear equations}{87}
\TocSec{1}{26}{Inhomogeneous linear equations}{89}
\TocSec{1}{27}{Multiplication of determinants}{92}
\TocSec{1}{28}{Determinants of subdeterminants}{95}
\TocSec{1}{29}{Interpolation}{98}
\TocChap{Third Chapter.}{The roots of algebraic equations.}{c-1-3}
\TocSec{1}{30}{The concept of a root. Multiple roots}{101}
\TocSec{1}{31}{Continuity of integral functions}{103}
\TocSec{1}{32}{Changes of sign of $f(x)$. Roots of equations of odd degree and of pure equations}{107}
\TocSec{1}{33}{Solution of pure equations by trigonometric functions}{111}
\TocSec{1}{34}{Freeing an equation of its second term}{114}
\TocSec{1}{35}{Cubic equations. Cardano's formula}{116}
\TocSec{1}{36}{Cayley's expression for Cardano's formula}{118}
\TocSec{1}{37}{The biquadratic equations}{119}
\TocSec{1}{38}{Proof of the fundamental theorem of algebra}{121}
\TocSec{1}{39}{An algorithm for calculating the roots}{127}
\TocSec{1}{40}{Continuity of the roots}{132}
\TocChap{Fourth Chapter.}{Symmetric functions.}{c-1-4}
\TocSec{1}{41}{The concept of a symmetric function. Symmetric fundamental functions}{138}
\TocSec{1}{42}{The power sums}{140}
\TocSec{1}{43}{Proof of the fundamental theorem for two variables}{143}
\TocSec{1}{44}{General proof of the fundamental theorem}{144}
\TocSec{1}{45}{Second proof of the theorem on symmetric functions}{147}
\TocSec{1}{46}{Discriminants}{150}
\TocSec{1}{47}{Discriminants of the forms of third and fourth order}{153}
\TocSec{1}{48}{Resultants}{156}
\TocSec{1}{49}{Elimination. Bézout's theorem}{159}
\TocSec{1}{50}{Elimination from several equations}{161}
\TocSec{1}{51}{Decomposable and indecomposable functions}{164}
\TocSec{1}{52}{The Tschirnhausen transformation}{170}
\TocSec{1}{53}{Application to the cubic and biquadratic equations}{173}
\TocSec{1}{54}{The Tschirnhausen transformation of the equation of the fifth degree}{175}
\TocChap{Fifth Chapter.}{Linear transformation. Invariants.}{c-1-5}
\TocSec{1}{55}{Linear transformation}{178}
\TocSec{1}{56}{Quadratic forms}{179}
\TocSec{1}{57}{\NFolio{1}{XI}Transformation of quadratic forms into a sum of squares}{181}
\TocSec{1}{58}{The law of inertia of quadratic forms}{183}
\TocSec{1}{59}{Transformation of forms of degree $n$}{185}
\TocSec{1}{60}{Invariants and covariants}{186}
\TocSec{1}{61}{Linear transformation of binary forms}{189}
\TocSec{1}{62}{Binary cubic forms}{192}
\TocSec{1}{63}{The full system of forms of the binary cubic form}{196}
\TocSec{1}{64}{Biquadratic forms}{199}
\TocSec{1}{65}{Solution of the biquadratic equation}{201}
\TocSec{1}{66}{The covariants}{203}
\TocSec{1}{67}{The full system of invariants of the binary biquadratic form}{206}
\TocChap{Sixth Chapter.}{Tschirnhausen transformation.}{c-1-6}
\TocSec{1}{68}{Hermite's form of the Tschirnhausen transformation}{210}
\TocSec{1}{69}{The invariance property of the Tschirnhausen transformation}{212}
\TocSec{1}{70}{Further remarks on Hermite's theorem}{215}
\TocSec{1}{71}{Transformation of the cubic equation}{219}
\TocSec{1}{72}{Carrying out the transformation in general}{223}
\TocSec{1}{73}{The Bezoutiant}{225}
\TocSec{1}{74}{Transformation of the equation of the fifth degree}{230}
\TocSec{1}{75}{Normal form of the equation of the fifth degree}{233}
\TocBook{Second Book.}{The roots.}
\TocChap{Seventh Chapter.}{Reality of the roots.}{c-1-7}
\TocSec{1}{76}{General remarks on the reality of the roots of equations and on discriminants}{241}
\TocSec{1}{77}{Discussion of the quadratic and cubic equation}{243}
\TocSec{1}{78}{Discussion of the biquadratic equation}{246}
\TocSec{1}{79}{The Bezoutiant and its significance for the reality of the roots}{252}
\TocSec{1}{80}{The inertia of forms of the second degree}{255}
\TocSec{1}{81}{Quadratic forms with vanishing determinant}{257}
\TocSec{1}{82}{Quadratic forms with nonvanishing determinant}{260}
\TocSec{1}{83}{The number of positive and negative squares}{261}
\TocSec{1}{84}{Application to the Bezoutiant}{265}
\TocChap{Eighth Chapter.}{Sturm's theorem.}{c-1-8}
\TocSec{1}{85}{Sturm's problem}{270}
\TocSec{1}{86}{Sturm chains}{271}
\TocSec{1}{87}{\NFolio{1}{XII}First example: spherical harmonics}{273}
\TocSec{1}{88}{Second example}{276}
\TocSec{1}{89}{Sturm's functions}{279}
\TocSec{1}{90}{Hermite's solution of Sturm's problem}{280}
\TocSec{1}{91}{Determination of Hermite's form $H$}{282}
\TocSec{1}{92}{The determinant of Hermite's form}{283}
\TocSec{1}{93}{Outlines of the theory of characteristics}{285}
\TocSec{1}{94}{The characteristic of a system of three functions}{287}
\TocSec{1}{95}{Relation of the characteristics to the points of intersection}{290}
\TocSec{1}{96}{Using characteristics to enclose the complex roots of an equation}{292}
\TocSec{1}{97}{Determination of the characteristic}{294}
\TocSec{1}{98}{Gauss's first proof of the fundamental theorem of algebra}{295}
\TocChap{Ninth Chapter.}{Estimation of the roots.}{c-1-9}
\TocSec{1}{99}{The Budan-Fourier theorem}{299}
\TocSec{1}{100}{Newton's rule}{304}
\TocSec{1}{101}{Descartes's theorem}{308}
\TocSec{1}{102}{Jacobi's criterion}{311}
\TocSec{1}{103}{Klein's geometric comparison of the various criteria}{312}
\TocSec{1}{104}{Determination of an upper bound for the roots}{316}
\TocSec{1}{105}{Estimation of the imaginary roots}{318}
\TocSec{1}{106}{Rolle's theorem}{319}
\TocSec{1}{107}{Laguerre's theorems on equations with only real roots}{322}
\TocChap{Tenth Chapter.}{Approximate calculation of the roots.}{c-1-10}
\TocSec{1}{108}{Interpolation. Regula falsi}{331}
\TocSec{1}{109}{Newton's method of approximation}{335}
\TocSec{1}{110}{Daniel Bernoulli's method of approximation and related methods}{341}
\TocSec{1}{111}{Gräffe's method of approximation}{344}
\TocSec{1}{112}{Trigonometric solution of cubic equations}{349}
\TocSec{1}{113}{Gauss's method of solving trinomial equations}{352}
\TocSec{1}{114}{Computation of the imaginary roots of a trinomial equation}{355}
\TocChap{Eleventh Chapter.}{Continued fractions.}{c-1-11}
\TocSec{1}{115}{Conversion of rational fractions into continued fractions}{358}
\TocSec{1}{116}{Continued fraction expansion of irrational numbers}{361}
\TocSec{1}{117}{The convergents}{362}
\TocSec{1}{118}{Solution of indeterminate equations with two unknowns}{365}
\TocSec{1}{119}{\NFolio{1}{XIII}Convergence of the convergents}{369}
\TocSec{1}{120}{Equivalent numbers}{371}
\TocSec{1}{121}{Expansion of equivalent numbers in continued fractions}{374}
\TocSec{1}{122}{Quadratic irrational numbers}{377}
\TocSec{1}{123}{Reduced numbers with negative discriminant}{379}
\TocSec{1}{124}{Reduced numbers with positive discriminant}{383}
\TocSec{1}{125}{Expansion of real quadratic irrational numbers in continued fractions}{386}
\TocSec{1}{126}{Examples}{392}
\TocSec{1}{127}{Pell's equation}{395}
\TocSec{1}{128}{Derivation of all solutions of Pell's equation from the least positive one}{399}
\TocSec{1}{129}{Approximate calculation of the real roots of a numerical equation by continued fractions}{401}
\TocSec{1}{130}{Rational roots of equations with integral coefficients. Reducible equations}{403}
\TocChap{Twelfth Chapter.}{The theory of roots of unity.}{c-1-12}
\TocSec{1}{131}{Roots of unity}{408}
\TocSec{1}{132}{Primitive roots of unity}{411}
\TocSec{1}{133}{Equations for the primitive $n^{\text{th}}$ roots of unity}{414}
\TocSec{1}{134}{Irreducibility}{417}
\TocSec{1}{135}{The discriminant of the cyclotomic equation}{421}
\TocSec{1}{136}{Primitive congruence roots}{425}
\TocSec{1}{137}{Multiplication and division of the trigonometric functions}{432}
\TocSec{1}{138}{Determination of signs. Quadratic residues}{439}
\TocBook{Third Book.}{Algebraic quantities.}
\TocChap{Thirteenth Chapter.}{Galois theory.}{c-1-13}
\TocSec{1}{139}{The concept of a field}{449}
\TocSec{1}{140}{Adjunction}{451}
\TocSec{1}{141}{Functions in a field}{452}
\TocSec{1}{142}{Algebraic fields}{455}
\TocSec{1}{143}{Simultaneous adjunction of several algebraic quantities}{457}
\TocSec{1}{144}{Primitive and imprimitive fields}{460}
\TocSec{1}{145}{Normal fields. Galois resolvent}{464}
\TocSec{1}{146}{The substitutions of a normal field}{467}
\TocSec{1}{147}{Composition of substitutions}{470}
\TocSec{1}{148}{Permutation groups}{472}
\TocSec{1}{149}{The Galois group}{476}
\TocSec{1}{150}{\NFolio{1}{XIV}Transitive and intransitive groups}{481}
\TocSec{1}{151}{Primitive and imprimitive groups}{483}
\TocChap{Fourteenth Chapter.}{Application of permutation groups to equations.}{c-1-14}
\TocSec{1}{152}{The effect of permutation groups on functions of independent variables}{488}
\TocSec{1}{153}{Decomposition of permutations into transpositions and cycles}{492}
\TocSec{1}{154}{Divisors of the group, cosets and conjugate groups}{501}
\TocSec{1}{155}{Reduction of the Galois resolvent by adjunction. Normal divisors of a group}{507}
\TocSec{1}{156}{The group of the resolvents}{511}
\TocSec{1}{157}{Reduction of the Galois group by adjunction of arbitrary irrationalities}{513}
\TocSec{1}{158}{Imprimitive groups}{516}
\TocChap{Fifteenth Chapter.}{Cyclic equations.}{c-1-15}
\TocSec{1}{159}{Cubic equations}{522}
\TocSec{1}{160}{Permutation groups of four elements}{524}
\TocSec{1}{161}{Solution of biquadratic equations}{528}
\TocSec{1}{162}{Abelian equations}{533}
\TocSec{1}{163}{Reduction of Abelian equations to cyclic ones}{537}
\TocSec{1}{164}{Lagrange's resolvents}{542}
\TocSec{1}{165}{Solution of cyclic equations}{546}
\TocSec{1}{166}{Division of the angle}{551}
\TocChap{Sixteenth Chapter.}{Cyclotomy.}{c-1-16}
\TocSec{1}{167}{The cyclotomic periods and the period equations}{554}
\TocSec{1}{168}{Gauss's method of calculating the resolvents}{560}
\TocSec{1}{169}{Reduction of the cyclotomic equation to pure equations. Division into seventeen parts}{564}
\TocSec{1}{170}{Properties of the numbers $\psi$}{570}
\TocSec{1}{171}{Gauss sums}{574}
\TocSec{1}{172}{The periods of ${}^1/_3 (n - 1)$ and ${}^1/_4 (n - 1)$ terms}{579}
\TocSec{1}{173}{Gauss's complex numbers}{585}
\TocSec{1}{174}{The field of the third roots of unity}{592}
\TocChap{Seventeenth Chapter.}{Algebraic solution of equations.}{c-1-17}
\TocSec{1}{175}{Reduction of the groups by pure equations}{595}
\TocSec{1}{176}{Metacyclic equations}{597}
\TocSec{1}{177}{\NFolio{1}{XV}Simplicity of the alternating group}{600}
\TocSec{1}{178}{Non-metacyclic equations in the field of the rational numbers}{603}
\TocSec{1}{179}{Solution by real radicals}{606}
\TocSec{1}{180}{Metacyclic equations of prime degree}{609}
\TocSec{1}{181}{Application to metacyclic equations of degree $5$}{621}
\TocSec{1}{182}{The group of the resolvent}{627}
\TocChap{Eighteenth Chapter.}{Roots of metacyclic equations.}{c-1-18}
\TocSec{1}{183}{Statement of the problem. Lemma}{630}
\TocSec{1}{184}{Theorems on the resolvents}{633}
\TocSec{1}{185}{Roots of metacyclic equations}{638}
\TocSec{1}{186}{Removal of the restrictive assumptions}{641}
\TocSec{1}{187}{Reality of the roots}{647}
\TocSec{1}{188}{Metacyclic equations of the fifth degree}{648}

\UnitStart{u-1-intro}{1}{Introduction}{Volume I, Introduction}
\NextFolio{1}{1}\PlainHead{Introduction}
In what follows, we take the \emph{natural numbers} $1,2,3\ldots$ and the rules for calculating with them as known and given. The fundamental operations, the so-called \emph{four species}, are \emph{addition}, \emph{multiplication}, to which exponentiation belongs as repeated multiplication, \emph{subtraction}, and \emph{division}. The first two are called the direct operations; what sets them apart is that they can be carried out without restriction in the realm of the natural numbers. The first of the indirect or inverse operations, subtraction, can be performed only if the minuend is greater than the subtrahend.

The problem of division can be understood in two ways. In the first, elementary sense, the question is how many times the divisor is \emph{contained} in the dividend. A number is not contained in a smaller one. But if the dividend is equal to or greater than the divisor, the answer gives a \emph{quotient} and, in most cases, a \emph{remainder} smaller than the divisor. If there is no remainder, we say that \emph{the division is exact}, that the \emph{dividend is divisible by the divisor}, or that the \emph{divisor is a factor or divisor of the number} that is the \emph{dividend}.

This problem, which arises at the very first stages of arithmetic, leads to a deeper distinction among numbers that is the foundation of all number theory.

Since a factor can never be greater than the number of which it is a factor, every number has only finitely many factors. Every number is divisible by $1$ and by itself, and a number that has no other divisor is called a \emph{prime number}.
\NFolio{1}{2}For convenience, the number $1$ itself is not usually called a prime number. If two numbers are divisible by a third, then their sum and their difference are divisible by it as well; and if one number is divisible by a second and the second by a third, then the first is also divisible by the third.

Any two numbers have the common divisor $1$. If they have no other common divisor, as with the pairs $5$ and $7$ or $21$ and $38$, the two numbers are called \emph{relatively prime numbers} or \emph{coprime numbers}.

Among the common divisors of any two given numbers, one will be the greatest, and finding this greatest common divisor is a very important problem. A procedure for doing so is known as the algorithm for the greatest common divisor and is found as early as Euclid\footnote{Elemente, Book VII, II, vol.~II of Heiberg's edition.}.

If $a,a_1$ are the two numbers, take the larger, say $a$, as the dividend and the smaller, $a_1$, as the divisor, and find the quotient $q_1$ and, if the division is not exact, the remainder $a_2$, so that $a=q_1a_1+a_2$, with $a_2<a_1$. Every common divisor of $a$ and $a_1$ is then also a common divisor of $a_1$ and $a_2$, and conversely. If we do the same with $a_1,a_2$ as with $a$ and $a_1$ and, if the division is not exact, put $a_1=q_2a_2+a_3$, then again $a_3<a_2$, and every common divisor of $a_1$ and $a_2$ is also a common divisor of $a_2$ and $a_3$, and conversely. If we go on dividing in this way, then since the numbers $a,a_1,a_2,a_3\ldots$ keep decreasing, the division must necessarily be exact after a finite number of steps, and we must ultimately come to a pair of equations $a_{\nu-2}=q_{\nu-1}a_{\nu-1}+a_\nu$, $a_{\nu-1}=q_\nu a_\nu$. Then $a_\nu$ is a common divisor of all the preceding $a$, and hence of $a$ and $a_1$, and every common divisor of $a$ and $a_1$ is a divisor of $a_\nu$. Thus $a_\nu$ is the \emph{greatest common divisor} of $a$ and $a_1$, and we have at the same time arrived at the theorem that every common divisor of two numbers must divide their \emph{greatest} common divisor.

\NFolio{1}{3}If $a$ and $a_1$ are relatively prime numbers, the last divisor is $a_\nu=1$. If, under this assumption, we multiply the preceding equations by any number $b$, it follows that $b$ is the greatest common divisor of $ab$ and $a_1b$, and hence that every common divisor of $ab$ and $a_1$, or of $a$ and $a_1b$, must divide $b$. Thus if $a_1$ is relatively prime to $a$ and to $b$, it is also relatively prime to $ab$, and in the special case where $a_1$ is a prime number, it follows that a product can be divisible by a prime only if at least one of the factors is divisible by it.

Thus if the product $ab$ is divisible by $a_1$ and $a_1$ is relatively prime to $a$, then $b$ must be divisible by $a_1$.

If $a,b$ are any two numbers with greatest common divisor $d$, and if $a=da'$, $b=db'$, then $a'$ and $b'$ are relatively prime to one another. Any number $m$ that is a multiple of both $a$ and $b$ has the form $m=am'=da'm'$, and in this expression $a'm'$ must be a multiple of $b'$, so $m'$ must also be a multiple of $b'$. In other words, every number that is a multiple of both $a$ and $b$ is divisible by $a'b'd$. This number $a'b'd$, itself a common multiple of $a$ and $b$, is therefore called \emph{the least common multiple of $a$ and} $b$.

If a number is divisible by two relatively prime numbers, it is divisible by their product as well. Thus if a number $m$ is divisible by several numbers, any two of which are relatively prime to one another, it is also divisible by the product of all these numbers.

This is the basis for the proof of the important theorem that a number $m$ can always be expressed as a product of prime numbers in one and only one way. For since a divisor cannot be greater than the dividend, $m$ can certainly be divisible by only finitely many prime numbers. If $a$ is one of these primes and $a^\alpha$ is the highest power of $a$ that divides $m$, then $\alpha$ is also a definite number. Now let $b^\beta,c^\gamma\ldots$ likewise be the highest powers of the other primes $b,c\ldots$ that divide $m$. Then, since any two of $a^\alpha,b^\beta,c^\gamma\ldots$ are relatively prime, $m$ must also be divisible by the product $a^\alpha b^\beta c^\gamma\ldots$, and $m$ must equal this product, since otherwise some other
\NFolio{1}{4}prime or a higher power of one of the primes $a,b,c\ldots$ would have to divide $m$.

\Strich

We now give an overview of the extensions of the concept of number that have proved necessary in mathematics and have gradually been introduced.

By a \Example{93}\emph{manifold} or \emph{set}, or the shorthand symbol $\mathfrak M$, we mean a system of objects or elements of any kind so clearly delimited and complete in itself that, for any object at all, it is fully determined whether it belongs to the system or not, whether or not we are able to make that decision in any particular case.

A set is called \emph{ordered} if, of any two distinct elements, one is always definitely specified as the greater, and if $a>b$, $b>c$ always imply $a>c$. If $a>b$ and $b>c$, or $a>b>c$, we say that $b$ lies between $a$ and $c$.

The natural numbers form an ordered set; between two successive elements there is no further element. Such a manifold is called \emph{discrete}. An ordered set with the property that other elements can always be found between any two elements is called \Example{27}\emph{dense}. We can form a dense set by forming pairs of natural numbers and taking these pairs as elements of a set. These pairs are to be called fractions and denoted by $m:n$ or $\frac{m}{n}$; two such fractions $m:n$ and $m':n'$ are taken to be equal if $mn'=nm'$. If we group all fractions equal to one another into a single element, we get a manifold, which is ordered if we also stipulate that $m:n$ is greater than $m':n'$ if $mn'>nm'$. To see that this manifold is dense, let $\mu=m:n$, $\mu'=m':n'$ be two fractions with $\mu>\mu'$. Then, with $h$ an arbitrary number, we can write
\[\mu=\frac{hmn'}{hnn'},
\qquad
\mu'=\frac{hm'n}{hnn'},\]
\NFolio{1}{5}where $hmn'>hm'n$. We can always choose $h$ so that there are numbers between $hmn'$ and $hm'n$, and if $p$ is such a number, then $p:hnn'$ lies between $\mu$ and $\mu'$.

The points of a straight line can likewise be taken as an ordered set, if by greater and smaller we mean some indication of position, for example farther to the right and farther to the left, or higher and lower.

\Strich

A division of an ordered set $\mathfrak M$ into two parts $A,B$ such that every element $a$ of $A$ is smaller than every element $b$ of $B$ is called a \Example{143}\emph{cut} in $\mathfrak M$ and is conveniently denoted by $(A,B)$. We make such a cut by picking out any element $\mu$ of $\mathfrak M$, putting all the smaller elements in $A$ and all the greater ones in $B$, and assigning $\mu$ itself to $A$ or $B$ as we please. Strictly speaking, we get two cuts, depending on which we do, but we will always regard them as equal. If, in a cut $(A,B)$, an element $\mu$ is either the greatest element of $A$ or the least element of $B$, we say that $\mu$ generates the cut $(A,B)$. But it may also happen that $A$ has no greatest element and $B$ no least element.

\emph{If every cut in a dense set is generated by a definite element $\mu$, the set is \Example{148}called continuous}.

Continuity and density alike are properties that by their very nature lie beyond our senses. They can therefore never be established rigorously in things in the external world—in spatial quantities, spans of time, or masses—however much they may seem to lie in the very nature of our intuition. But it is quite possible to construct purely conceptual systems that have density without continuity, or both density and continuity\footnote{This was shown by Dedekind, to whom we owe the very definition of continuity given above. Cf. the writings of Dedekind, ``Stetigkeit und irrationale Zahlen'', Braunschweig 1872, 1892. ``Was sind und was sollen die Zahlen?'', Braunschweig 1888, 1893. Other manifolds that have continuity were constructed by Weierstrass and G. Cantor.

The definition of continuity that we take as our starting point here, following Dedekind, is exhaustive in the following sense: a set that is continuous in this sense, if it also has the property of measurability that we are about to discuss, cannot be part of a richer continuous set. I do not know whether this property has already been proved somewhere, and I hope to come back to it on another occasion. But I note that such a property can be proved only for measurable sets. A set that is merely ordered, however dense, can always be regarded as part of a still denser one.}.

The rational fractions give an example of a dense set. This manifold, which we will denote
\NFolio{1}{6}by $\mathfrak R$, is not continuous. For if we take any rational fraction $\mu=m:n$ in which $m$ and $n$ have no common divisor and are not both squares, then $\mu$ is not the square of a rational fraction. For if $\mu=p^2:q^2$, it would follow that $mq^2=np^2$, and from this, $m=p^2$, $n=q^2$, which the assumption rules out. Thus if we form a cut $(A,B)$ in the manifold $\mathfrak R$ by putting into $A$ every element $a$ of $\mathfrak R$ whose square is less than $\mu$, and into $B$ every element $b$ whose square is greater than $\mu$, then $A$ has no greatest element, $B$ has no least element, and the cut $(A,B)$ is not generated by an element of $\mathfrak R$.

For suppose $a=p:q$ is any element of $A$, so that $p^2:q^2<m:n$ or $np^2<mq^2$. Take an arbitrary natural number $y$ and choose another natural number $x$ so that $x>y$ and $x(mq^2-np^2)>ny(2p+1)$, from which it follows that
\[x^2(mq^2-np^2)>nxy(2p+1)>n(2pxy+y^2),\]
and hence also that
\[mq^2x^2>n(px+y)^2.\]
Thus if we put $a'=(px+y):qx$, then $a'>a$ and $a'^2<\mu$, so $a'$ also belongs to $A$; and it can be shown in the same way that there is no least element in $B$.

The manifold $\mathfrak R$ can, however, serve as our starting point for constructing a continuous set. The totality of all cuts in $\mathfrak R$ is certainly a manifold, which we may denote by $\mathfrak S$. If we consider two distinct elements of it, $\alpha=(A,B)$, $\alpha'=(A',B')$, then either $A$ will be part of $A'$ or $A'$ part of $A$. For if any
\NFolio{1}{7}element $a$ belongs to $A$, then every smaller element of $\mathfrak R$ belongs to $A$ as well. If $A$ is part of $A'$, we will call $\alpha$ smaller than $\alpha'$, and this makes $\mathfrak S$ an \emph{ordered} set.

If we take the cuts generated by the rational fractions as equivalent to the fractions themselves, and call them rational cuts for short, then the set $\mathfrak S$ contains the set $\mathfrak R$, and $\mathfrak S$ is at any rate a dense set. The set $\mathfrak S$ is also \emph{continuous}. For let us denote the cuts by the capital German letters $\mathfrak A,\mathfrak B\ldots$ and consider any cut in the manifold of cuts, $(\mathfrak A,\mathfrak B)$. We can determine an element $\alpha=(A,B)$ in $\mathfrak S$ by putting in $A$ every rational fraction that generates one of the cuts in $\mathfrak A$ and sending all the other rational fractions, which thus generate the rational cuts in $\mathfrak B$, to $B$. This cut $\alpha$ in $\mathfrak R$ \emph{generates} the cut $(\mathfrak A,\mathfrak B)$ in $\mathfrak S$. To prove this, we need to show that every element $\alpha'$ of $\mathfrak S$ smaller than $\alpha$ belongs to $\mathfrak A$, and every element $\beta'$ of $\mathfrak S$ greater than $\alpha$ belongs to $\mathfrak B$.

Let $\alpha'=(A',B')$ and $\alpha'<\alpha$. Then there are rational fractions in $A$ that are not in $A'$, so there is a rational $\mu$ such that $\alpha'<\mu<\alpha$. This $\mu$ generates a cut in $\mathfrak A$, so it itself belongs to $\mathfrak A$; since $\alpha'<\mu$, it follows that $\alpha'$ also belongs to $\mathfrak A$. In just the same way, we show that every $\beta'$ greater than $\alpha$ belongs to $\mathfrak B$, and this proves the continuity of $\mathfrak S$.

This very abstract way of looking at things assures us that there is no contradiction in assuming a continuous set, and that such sets exist at least in the realm of thought. Geometry, like analysis, which is always glad to draw on geometric intuition, for a long time tacitly assumed the existence of continuous sets—for example, the points of a straight line or of any other connected line—as a kind of axiom. Nor did the ancients miss the distinction between a dense and a continuous set, which underlies the distinction between commensurable and incommensurable segments.\footnote{Euclid, Elemente, Book X.}

\NFolio{1}{8}We too will keep geometric intuition as a tool in what follows and, for example, will have no hesitation in treating the points of a straight line as a continuous set.

\Strich

An ordered set $\mathfrak M$ is called \Example{94}\emph{measurable} under the following assumptions: addition and taking multiples are always possible in $\mathfrak M$, as is subtraction of a smaller element from a greater one. That is, from any two elements $a,b$ (which may be identical), a definite rule gives a new element $a+b$ of $\mathfrak M$ such that $a+b$ is greater than $a$ and than $b$ and the familiar rules of addition expressed by the formulas $a+b=b+a$, $(a+b)+c=a+(b+c)$ hold. And given two elements $a,c$, the second greater than the first, we can find a third element $b$ such that $a+b=c$, also written in the notation for subtraction as $b=c-a$. Thus two unequal elements of $\mathfrak M$ always have a definite \emph{difference}. It follows from these assumptions that a sum grows when one of its summands grows. Repeated addition of the same element $a$, say $m$ times, is called taking a multiple, and the result is denoted by $ma$.

There is one more assumption, namely that for every given $a$ a sufficiently high multiple $ma$ is greater than any other given element $b$. Thus there is no greatest element in a measurable set.

There is no least element in a dense measurable set either. For if $a$ were the least and $b$ any element, there could be no elements between $b$ and $b+a$: if $b<c<b+a$, the definition of measurability would imply that $a'=c-b$ is smaller than $a$. Conversely, it also follows that a measurable set with no least element is dense. For if $a$ and $a+b$ are any two elements, we need only add to $a$ an element smaller than $b$ to get an element between $a$ and $a+b$.

If a set is continuous, the assumptions for measurability can be simplified further, since subtraction then follows from addition. For if $a$ and $c$ are two elements
\NFolio{1}{9}of a continuous ordered set $\mathfrak M$ in which addition is defined, and if $c>a$, we get a cut $(A,B)$ in $\mathfrak M$ by assigning to $A$ all elements $x$ for which $a+x\leqq c$, and to $B$ those for which $a+x>c$. This cut is generated by an element $b$, for which $a+b=c$ must hold.

By our definition the natural numbers form a measurable set with a least element, namely $1$. The manifold of rational fractions also becomes measurable if we define addition and subtraction by the familiar rules for fractions. The manifold of straight segments, or lengths along a line, which are added simply by laying them end to end, is particularly important and in a sense typical of measurable sets. Quantities of matter compared on a balance and intervals of time measured by a clock also give examples of measurable sets. The way we measure does not lie in the nature of the manifold itself; it is put there by the thinking observer. For example, it would be just as permissible to take the sum $a+b$ of two segments $a$ and $b$ to be the hypotenuse of a right triangle with legs $a,b$, instead of, as is usual, the segment made by laying $a$ and $b$ end to end.

To make the continuous set $\mathfrak S$ of cuts in the manifold of rational fractions $\mathfrak R$ measurable, note first the following.

If $\alpha=(A,B)$ is an element of $\mathfrak S$ and $\mu$ is any given rational fraction, we can always find an element $a'$ in $A$ such that $a'+\mu=b'$ belongs to $B$. For if we choose any two elements $a,b$, we can choose the natural number $m$ so that $m\mu>b-a$, and hence $a+m\mu$ belongs to $B$. If $h$ is then the least integer for which $a+h\mu$ belongs to $B$\Sic{1x1}, then $a+(h-1)\mu=a'$ belongs to $A$, so $a'+\mu=b'$ belongs to $B$.

By the sum $(A,B)+(A',B')=(A'',B'')$, or $\alpha+\alpha'=\alpha''$, we now mean the cut in $\mathfrak R$ formed by assigning a rational fraction $a''$ to $A''$ only if there is an $a$ in $A$ and an $a'$ in $A'$ such that $a''\leqq a+a'$. In fact, $(A'',B'')$ is a cut: if $a''$ belongs to $A''$, so does every smaller fraction, and there are fractions that belong to $A''$ and fractions that do not belong to
\NFolio{1}{10}$A''$, namely fractions of the forms $a+a'$ and $b+b'$. Moreover, $\alpha''$ is greater than $\alpha$ and $\alpha'$. First, $A''$ contains all of $A$, and if $a'$ is any fraction in $A'$, we can choose $a$ in $A$ so that the element $a+a'$ of $A''$ belongs to $B$; thus $A''$ is larger than $A$. Adding the cuts generated by rational fractions $\mu,\mu'$ gives the cut generated by $\mu+\mu'$.

\Strich

We now turn to the definition of \emph{ratios}, which have been regarded since ancient times as the foundation of the theory of numbers, and to begin with we follow Euclid.\footnote{Elemente, Book V.}

If we form pairs from the elements of a measurable set $\mathfrak M$ and take the pairs themselves as elements, we get a new manifold. We denote such a pair by $a:b$, or also by $\frac{a}{b}$, but distinguish $a:b$ from $b:a$ if $a$ and $b$ are different elements, and call $a$ the numerator and $b$ the denominator of $a:b$. We will call these pairs ratios, and will now order this new set and make it measurable.

Assume first that there are two integers $m,n$ such that $na=mb$, as is always the case, for example, if $\mathfrak M$ is the system of natural numbers or if $a,b$ are two commensurable segments. Then, if $p,q$ are two other integers, $qa=pb$ if and only if $mq=np$. This requirement completely determines the pair of numbers $p,q$ if we add the condition that $p,q$ must be relatively prime numbers. Then, if $h$ is any integer, we can have $m=hp$, $n=hq$. In this case we call the ratio $a:b$ \emph{rational} and set it equal to the rational fraction $m:n$ or $p:q$. The rational fractions can thus be understood as ratios of integers.

All rational ratios equal to one another form a \emph{rational number}, and the rational numbers, like the rational fractions, form an ordered, dense, and measurable manifold.

\Strich

\NFolio{1}{11}The natural numbers themselves fit into the manifold of rational numbers if we take a natural number $m$ to mean the ratio $m:1$.

Let us now return to any measurable manifold $\mathfrak M$ and take any two elements $a$ and $b$ from it. If we choose two natural numbers $m,n$, as we always can, so that $na>mb$, the ratio $a:b$ is said to be greater than the rational ratio $m:n$, or
\[\frac{a}{b}>\frac{m}{n},\]
and if $m:n>p:q$, then $a:b>p:q$ as well.

Likewise, if $n'a<m'b$, it follows that
\[\frac{a}{b}<\frac{m'}{n'}.\]

If $a:b>m:n$, we can find one, and therefore arbitrarily many, rational numbers $m_1:n_1$ such that
\[\frac{a}{b}>\frac{m_1}{n_1}>\frac{m}{n};\]
that is, we can insert arbitrarily many rational ratios \emph{between} $a:b$ and $m:n$. To see this, choose an arbitrary integer $k$ and find an integer $h$ such that $h(na-mb)>kb$, which is always possible. Then
\[\frac{a}{b}>\frac{hm+k}{hn}>\frac{m}{n}.\]

And likewise, if $n'a<m'b$, $h'(m'b-n'a)>k'a$, it follows that
\[\frac{a}{b}<\frac{h'm'}{h'n'+k'}<\frac{m'}{n'}.\]

Now let $a:b$ and $\alpha:\beta$ be any two ratios, which for brevity we will also denote by $e,\varepsilon$, with elements from the same manifold or from different manifolds. Two cases are possible: 1) there is no rational ratio $\mu$ between $e$ and $\varepsilon$, or 2) there is a rational ratio between $e$ and $\varepsilon$.

In case 1), the two ratios $e$ and $\varepsilon$ are called \emph{equal to one another}, and we see that two ratios equal to a third are also equal to one another. For if $e<\mu<\varepsilon$, any other ratio $e'$ is either less
\NFolio{1}{12}than, equal to, or greater than $\mu$. If $e'$ is equal to $\mu$, there are rational ratios both between $e$ and $e'$ and between $e'$ and $\varepsilon$. But if $e'$ is less than $\mu$, then $\mu$ lies between $e'$ and $\varepsilon$, and if $e'$ is greater than $\mu$, then $\mu$ lies between $e$ and $e'$; so $e'$ cannot be equal to both $e$ and $\varepsilon$.

In case 2), the ratios $e,\varepsilon$ are called \emph{unequal}. Thus either $\alpha)$ $e<\mu<\varepsilon$ or $\beta)$ $e>\mu'>\varepsilon$, and the two cases exclude each other, since $e<\mu<\varepsilon$, $\varepsilon<\mu'$ imply that $\mu<\mu'$ and hence that $e<\mu'$.

The order relation $2\alpha)$ or $2\beta)$ still holds if $e$ or $\varepsilon$ is replaced by an equal element. For if $\mu<\varepsilon$ and $\mu\geqq\varepsilon'$, then a rational ratio lies between $\varepsilon$ and $\varepsilon'$, and $\varepsilon,\varepsilon'$ are not equal.

In case $2\alpha)$, $e$ is said to be \emph{less than} $\varepsilon$; in case $2\beta)$, $e$ is said to be \emph{greater than} $\varepsilon$.

An arbitrary number of rational ratios can be inserted between two unequal ratios.

If we now group together all ratios equal to one another, we arrive at a generic concept, which we call \emph{number} in the general sense of the word. A number is thus a name or sign for a certain manifold whose elements are precisely the ratios equal to any one of them.\footnote{The natural numbers, too, can be traced back to the generic concept in a simple and consistent way.} This concept of number includes the rational ratios and therefore also the natural numbers as the ratios $m:1$; these form the \emph{rational numbers}.

Numbers that do not arise from rational ratios are called \emph{irrational numbers}.

From what we have shown so far, the numbers form an \emph{ordered set}, and we can determine their order by choosing, for each number, any one of the ratios it contains as a representative.

\Strich

Of two ratios with the same denominator and unequal numerators, the greater is the one with the greater numerator, and
\NFolio{1}{13}of two ratios with the same numerator and unequal denominators, the smaller is the one with the greater denominator.

For let $a,a',b$ be any elements of a measurable set and let $a'>a$. First choose an integer $n$ such that $na>b$ and $n(a'-a)>b$. Then take the \emph{least} integer $m$ that satisfies $mb>na$. We then have $na<mb$, but $mb<na'$. For if $mb\geqq na'\geqq na+n(a'-a)$, then $mb>na+b$; so, contrary to the assumption, we would already have $(m-1)b>na$. Then
\[\frac{a}{b}<\frac{m}{n}<\frac{a'}{b},\]
so $a:b<a':b$; and we can show in just the same way that if $b'>b$, then $a:b>a:b'$.

We also express this theorem by saying that a ratio increases with its numerator and decreases as its denominator increases.

The following theorem also follows easily: If $a,b,c,d$ are elements of the same measurable set and $a:b=c:d$, then $a:c=b:d$ as well.

For suppose $a:c<b:d$. Then there would have to be two integers $m,n$ such that
\[\begin{aligned} na&<mc\\ nb&>md. \end{aligned}\]
But by the theorem just proved we would then have $na:nb<mc:md$, and hence $a:b<c:d$, contrary to the assumption.

This brings us to the following \emph{main theorem. If any three of the four quantities $a,b,c,d$ are given arbitrarily from a continuous measurable set, the fourth can be determined in the same set so that} $a:b=c:d$ holds.

The theorem follows directly from the assumption of continuity. For if, for example, we put an element $x$ of $\mathfrak M$ into $A$ or $B$ according as $x:b$ is less than or greater than $c:d$, we get a cut generated by an element $a$ satisfying the condition $a:b=c:d$. But this theorem also holds in certain sets that are not continuous, for example for the rational fractions.

It follows that as representatives of any two numbers we can always choose two ratios whose elements belong to the same
\NFolio{1}{14}manifold and whose common denominator can be chosen arbitrarily. Addition is then defined by
\[\frac{a}{c}+\frac{b}{c}=\frac{a+b}{c}.\]
This rule includes, as a special case, addition of rational fractions, and to justify it in general we need only show that if $a:c=a':c'$ and $b:c=b':c'$, then $(a+b):c=(a'+b'):c'$ as well. We prove this by showing that if $a:c=a':c'$ and $(a+b):c>(a'+b'):c'$, then $b:c>b':c'$ as well. Suppose, then, that for two integers $m$ and $n$ we have
\[\frac{a+b}{c}>\frac{m}{n}>\frac{a'+b'}{c'}.\]
Then $n(a+b)>mc$, and hence
\[\frac{b}{c}>\frac{mc-na}{nc},
\qquad \frac{mc'-na'}{nc'}>\frac{b'}{c'}.\]

On the other hand, it follows easily from the assumption $a:c=a':c'$ that
\[\frac{mc-na}{nc}=\frac{mc'-na'}{nc'},\]
so $b:c>b':c'$, as we wished to show.

This proves that the numbers, as we have defined them, also form a measurable set. If $a$ and $c$ are taken from a continuous manifold, then the ratios $a:c$ form a continuous set even with $c$ fixed. Thus, since there do exist continuous sets, the numbers form a continuous set as well.

Let $\alpha,\beta,\gamma,\delta$ now be numbers. Then, in the proportion $\alpha:\beta=\gamma:\delta$, any one of the four numbers can be determined from the other three given numbers. If we set $\delta=1$ and solve for $\alpha$, this gives \emph{multiplication} $\alpha=\beta\gamma$. The factors can be interchanged by the theorem that $\alpha:\gamma=\beta:\delta$ follows from $\alpha:\beta=\gamma:\delta$. If we solve for $\gamma$, we get division; and the definition of addition given above gives the fundamental formula $\alpha(\beta+\gamma)=\alpha\beta+\alpha\gamma$. Thus the four fundamental operations can be carried out in the domain of numbers, with the sole restriction that in subtraction the subtrahend must be smaller than the minuend.

\Strich

\NFolio{1}{15}Constructing a cut in the sequence of numbers always gives a proof that there is a number meeting certain requirements. Thus we get a cut $(A,B)$ by putting in $A$ all and only those numbers whose square is smaller than a given number $\alpha$. This cut corresponds to a definite number whose square equals $\alpha$ and which is denoted by $\sqrt\alpha$, and this proves the existence of square roots.

The sequences of numbers that G. Cantor introduced to define irrational numbers can also be reduced to cuts.\footnote{Cantor, Ueber die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen. Mathematische Annalen, vol.~5 (1872); cf. also Heine, Elemente der Functionenlehre. Journal für Mathematik, vol.~74 (1872).}

By a sequence of numbers, Cantor means any infinite system of numbers arranged in a definite order,
\[S=x_1,x_2,x_3,x_4\ldots,\]
with the following property: there is a definite number $g$ below which none of the numbers in $S$ falls, and if $\delta$ is an arbitrarily chosen number and $x_n,x_m$ are distinct elements of $S$, then $x_n-x_m$ or $x_m-x_n$ always stays less than $\delta$ whenever $m$ and $n$ exceed a sufficiently large number.

There are always numbers that no term of such a sequence exceeds. For once we choose $\delta$ and determine $n$ suitably, $x_m$, whatever the value of $m$, never exceeds the greatest of the numbers $x_1,x_2\ldots x_n,x_n+\delta$. We now get a cut $(A,B)$ by putting into $B$ the numbers that no $x_n$ exceeds once $n$ has a sufficiently high value, and into $A$ all the other numbers (those, then, that are exceeded by infinitely many $x_n$). If this cut is generated by the number $\alpha$, then however small $\varepsilon$ may be, there are always infinitely many terms $x_n$ between $\alpha-\varepsilon$ and $\alpha+\varepsilon$\Sic{1x2}, and we can say that this number $\alpha$, fully determined by $S$, is generated by the sequence $S$. For Cantor, the sequence $S$ is itself the definition of the number $\alpha$. Of course, one and the same
\NFolio{1}{16}number $\alpha$ can be generated by very different sequences. But all these sequences are to be regarded as equal to one another. For instance, we may take all the numbers of $S$ to be rational fractions. Conversely, it is also easy to show that for each given number $\alpha$ we can always specify sequences $S$ that generate $\alpha$, so that the totality of sequences $S$ likewise forms a continuous set.

\Strich

In defining the fundamental operations we met with an inconvenient restriction on subtraction, which we get rid of by introducing \emph{zero} and the \emph{negative numbers}.

Let $x$ stand for any element of the number system defined so far, which we will now call the system of \emph{positive numbers}. We take a second copy of this number system, and in this second system, which we will call the system of \emph{negative numbers}, we distinguish each element by writing it as $-x$. We now order the second system in exactly the opposite way from the first, so that wherever the system $x$ says ``greater'', the system $-x$ says ``smaller'', and vice versa. Addition and subtraction are defined in $-x$ just as in $x$, so that we are to have $(-x)+(-y)=-(x+y)$; $(-x)-(-y)=-(x-y)$.

We will, however, order these two number systems together so that every $-x$ is smaller than every $x$. This gives us an ordered set with no greatest and no least element. This system is also continuous in general, except that no element generates the one cut $(-x,x)$; so here, where the two systems meet, there is still a break in continuity. To make the system continuous, then, we must add one more number, \emph{zero or} 0, corresponding to the cut $(-x,x)$ and defined by that very cut. We then have an ordered continuous set, unbounded on both sides, the full sequence of \emph{real} numbers.

In the number domain thus extended, we now define addition in general as follows:
\NFolio{1}{17}\[x+(-x)=0,
\qquad x+0=x,\]
\[\Tight x+(-y)=x-y,\quad \text{if }x>y,
\quad =-(y-x),\quad \text{if }y>x.\]

With this definition of addition, if $z_1,z_2,z_3$ are any three numbers in the full domain of numbers, the following laws hold:
\[z_1+z_2=z_2+z_1,
\qquad (z_1+z_2)+z_3=z_1+(z_2+z_3).\]
These are called the commutative and associative laws. We form the sum of any number of summands by combining, in any order, two summands at a time into a sum. Subtraction need no longer be considered separately if we define $z_1-z_2$ as $z_1+(-z_2)$ and set $-(-z)=z$.

We picture the number sequence by points, taking a fixed point marked $0$ on a straight line and laying off the positive numbers as segments to one side, say to the right, and the negative numbers to the other side (the left). We get the image of the sum of two segments $z_1+z_2$ by starting at the point $z_1$ and laying off the segment of length $\pm z_2$ to the right or to the left according as $z_2$ is positive or negative.

Multiplication and division are defined in the extended number domain by the equations
\[x(-y)=(-x)y=-xy,\]
\[\Tight (-x)(-y)=xy,
\qquad 0x=0.\]
Division, the inverse of multiplication, is always possible except when the divisor is zero.

\Strich

A further extension of the concept of number is the introduction of \emph{complex quantities}. We form pairs $(x,y)$ by taking two numbers at a time from the full number sequence, and regard two such pairs $(x,y)$ and $(a,b)$ as equal only if $x=a$, $y=b$. These pairs of numbers form a manifold whose elements are not ordered, but on which the operations of addition, subtraction, multiplication, and division are to be performed by the following rules. Let
\[(x,y)+(a,b)=(x+a,y+b),\]
\[\Tight (x,y)(a,b)=(xa-yb,xb+ya),\]
\NFolio{1}{18}and let us also stipulate that $(x,0)=x$, which does not conflict with these equations. The pair $(x,y)$ is $=0$ only if $x$ and $y$ are both zero. Further, for short we denote $(0,1)$ by $i$. The equations above then give
\[(x,0)(0,1)=(0,x)\quad\text{or}\quad =ix,\]
\[\Tight (x,0)+(0,y)=(x,y)=x+yi,\]
\[\Tight x+yi+a+bi=(x+a)+(y+b)i,\]
and the inverse of addition:
\[x+yi-(a+bi)=(x-a)+i(y-b);\]
then multiplication:
\[(x+yi)(a+bi)=xa-yb+i(xb+ya),
\qquad i^2=-1,\]
\[\Tight (x+yi)(x-yi)=x^2+y^2,\]
\[\Tight x+yi=(a+bi)\frac{(a-bi)(x+yi)}{(a^2+b^2)},\]
or
\[\frac{x+yi}{a+bi}=\frac{ax+by+i(ay-bx)}{a^2+b^2},\]
which defines division except when $a+bi=0$. Numbers of the form $ix$ are called \emph{purely imaginary numbers} and $i$ the imaginary unit. The numbers $a+bi$ are called \emph{imaginary} or \emph{complex}. The systems of \emph{real} and \emph{purely imaginary} numbers are included as special cases.

Thus in the domain of \emph{complex numbers} $x+yi$, the fundamental operations can be carried out without restriction (apart from division by zero), and calculation with real numbers is a special case.

Following Gauss, we represent the complex numbers $z=x+yi$ geometrically by points in a plane: we use a rectangular coordinate system and take the point with coordinates $x,y$ to be the image of the numerical value $z$. The points on the $x$-axis represent the real numbers $x$ in the way described above. The points on the $y$-axis are the images of the purely imaginary numbers $yi$. The origin of the coordinate system is the image of the number $0$. The radius vector from the origin to the point $z$ has the numerical value $\varrho=\sqrt{x^2+y^2}$, which is called the \emph{absolute value} or magnitude or, in older terminology, the modulus of the complex number $z$.

\NFolio{1}{19}The number $0$ alone has absolute value $0$. Every positive number occurs as the absolute value of infinitely many complex numbers, and the points representing all numbers with the same absolute value lie on a circle centered at the origin of the coordinate system.

Two imaginary numbers that differ only in the sign of $i$, that is, $x+yi$ and $x-yi$, are called conjugate imaginary numbers. Their product is the square of the absolute value of each.

If one of two conjugate imaginary numbers is equal to zero, so is the other. Thus in any correct numerical equation we may replace $i$ with $-i$ without affecting its correctness.

We will also state the frequently used theorem that the absolute value of the sum of two nonzero complex numbers is never greater than the sum of the absolute values of the summands, and is equal to it only when the ratio (quotient) of the two summands is real and positive. For let
\[z=x+yi,
\qquad c=a+bi,
\qquad Z=(x+a)+(y+b)i,\]
\[\Tight \varrho^2=x^2+y^2,
\qquad r^2=a^2+b^2,
\qquad R^2=(x+a)^2+(y+b)^2.\]
Then
\[(r+\varrho-R)(r+\varrho+R)
   =(r+\varrho)^2-R^2=2(r\varrho-ax-by);\]
this is certainly positive if $ax+by\leqq 0$. But if $ax+by>0$, it follows from
\[r^2\varrho^2-(ax+by)^2=(ay-bx)^2\]
that $r\varrho\geqq ax+by$, with equality only if $ay-bx=0$. Thus $r+\varrho>R$, with $r+\varrho=R$ only in the special case when $ay-bx=0$, $ax+by>0$. This proves the assertion.

In the geometric representation this theorem expresses the fact that in a triangle one side is smaller than the sum of the other two. The theorem has the further consequence that the absolute value of a sum cannot be smaller than the difference of the absolute values of the summands. For if we apply the preceding theorem to the sum $c=Z-z$, it follows that $r\leqq R+\varrho$, or
\[R\geqq r-\varrho.\]

\NFolio{1}{20}Equality occurs here only when the quotient $z:c$ is real and negative.

\Strich

A word remains to be said about the most important tool of algebra, symbolic calculation. This tool is used so widely that the term symbolic calculation is sometimes used as an outright synonym for algebra. We take the rules for calculating with such expressions in letters as known. Equations between expressions in letters can be of two kinds. One kind consists of what are called identities, that is, the two expressions set equal to one another can be transformed by the rules of calculation until they agree exactly. From these equations in letters we then get correct numerical equations by replacing the letters with any numbers, real or complex, provided this does not call for division by zero. The letters in such equations are also often called variables, because we can imagine assigning one numerical value after another to the letters without ever running into a contradiction.

The other kind of equation between expressions in letters does not have this character of identities. Rather, such equations impose a requirement on the numbers that can be substituted for the letters without making an error. It is algebra's task to find numerical values that satisfy such a requirement, to \emph{solve the equation}. In these equations the letters are also called ``\emph{unknowns}''. Very often one and the same equation contains letters of two kinds: those to which arbitrary numerical values are to be assigned and those whose numerical values are still to be found.

\UnitStart{c-1-1}{1}{Chapter 1. Rational functions.}{Volume I, Chapter 1}
\NextFolio{1}{21}\BookHead{First Book.}{The foundations.}
\NextFolio{1}{23}\ChapterHead{First Chapter.}{Rational functions.}
\WSec{1}{1}{Integral functions.}{Integral functions.}
We turn next to \Example{51}\emph{integral rational} or, for short, \emph{integral functions of one variable}. By these we mean expressions of the following form:
\Weq{e-1-1-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n,}
where $n$ is an integer exponent, the \emph{degree} of the function $f(x)$. The degree is a \emph{natural} number. But it is also sometimes useful to speak of integral rational functions of degree 0, meaning a constant. We call $x$ the \emph{variable} and $a_0,a_1,a_2\ldots a_{n-1},a_n$ the \emph{coefficients}. Both $x$ and $a_0,a_1\ldots a_n$ are symbols for indeterminate quantities, which we handle by the rules of symbolic calculation and for which we may also, in some circumstances, substitute definite numerical values (cf. the introduction).

When the function $f(x)$ is written as in \Go{\Here-e-1-1-1}{(1)}, we say that it is \emph{ordered by descending powers of $x$}. The summands may be arranged in any other order, for example by ascending powers of $x$:
\[f(x)=a_n+a_{n-1}x+\cdots+a_1x^{n-1}+a_0x^n.\]

Addition (subtraction) and multiplication of integral rational functions give integral rational functions again. The rules of symbolic calculation tell us at once how to form these new functions.

When we add, the coefficient of any power $x^\nu$ in the sum is the sum of the coefficients of $x^\nu$ in the individual summands. The degree of the resulting function is
\NFolio{1}{24}equal to the highest of the degrees of the summands, and can drop only in the special case when the highest degree occurs in several summands and the sum of the coefficients of the highest powers is zero.

When two or more integral rational functions are multiplied, the resulting function has degree equal to the sum of the degrees of the factors.

To see how the coefficients of the product are formed, we put
\Weq{}{2}{\begin{aligned}
A(x)&=a_0x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots,\\
B(x)&=b_0x^n+b_1x^{n-1}+b_2x^{n-2}+\cdots,
\end{aligned}}
\Weq{}{3}{\Tight A(x)B(x)=C(x)=c_0x^{m+n}+c_1x^{m+n-1}+c_2x^{m+n-2}+\cdots,}
and get
\[\begin{aligned}
c_0&=a_0b_0,\\
c_1&=a_0b_1+a_1b_0,\\
c_2&=a_0b_2+a_1b_1+a_2b_0,\\
 &\cdots,
\end{aligned}\]
or, in general notation, if $\nu$ is any of the numbers $0,1,2\ldots m+n$,
\Weq{e-1-1-4}{4}{c_\nu=a_0b_\nu+a_1b_{\nu-1}+a_2b_{\nu-2}+\cdots a_{\nu-1}b_1+a_\nu b_0,}
where all $a$ with index greater than $m$ and all $b$ with index greater than $n$ are to be set equal to zero. For $c_\nu$ is the coefficient of $x^{m+n-\nu}$, so $c_\nu x^{m+n-\nu}$ is formed by multiplying all the terms of the form $a_\mu x^{m-\mu}$ by all the terms of the form $b_{\nu-\mu}x^{n-\nu+\mu}$ and then adding. If $a_0=1$ and $b_0=1$, then $c_0=1$ as well.

\emph{If in every factor of such a product the highest power of $x$ has coefficient $1$, then in the product the coefficient of the highest power is also $=1$.}

It follows from these rules for calculating with integral functions that the rules of calculation expressed in formulas such as $ab=ba$, $(ab)c=a(bc)$, $(a+b)c=ac+bc$, and the like also hold when $a,b,c$ are integral functions of $x$, with the understanding that integral functions are considered equal only if like powers have equal coefficients.

By integral functions of several variables we mean sums of products of positive integer powers of the variables $x,y,z\ldots$, with arbitrary coefficients that are taken as constant. We can think of these functions as formed
\NFolio{1}{25}from functions of one variable $x$ by treating their coefficients $a_0,a_1\ldots a_n$ themselves as integral rational functions of other variables $y,z\ldots$. In this way functions of $m$ variables arise from functions of $m-1$ variables. All terms of such a function are of the form $x^r y^s z^t\ldots$ multiplied by a coefficient, and when the function is properly collected, each combination of exponents $r,s,t\ldots$ occurs only once. Two integral functions arranged in this way are considered equal only if they contain the same products $x^r y^s z^t\ldots$ with the same coefficients.

\WSec{1}{2}{A theorem of Gauss.}{A theorem of Gauss.}
We will put the rule for multiplying two integral rational functions to use at once to prove a theorem of Gauss that will be useful to us later, but will serve here as an introduction to the way these calculations are done and as an example.\footnote{Gauss, \emph{Disquisitiones arithmeticae}, Art.~42.}

We consider here the case where the coefficients in the functions $A(x),B(x)$ are \emph{integers}, so that by \Go{\Here-e-1-1-4}{(4)} the coefficients of $C(x)=A(x)B(x)$ are integers as well.

If the integer coefficients $a_0,a_1,\ldots a_m$ of a function $A(x)$ have no common divisor, then the function $A(x)$ is called an \Example{169}\emph{original} or \emph{primitive} function, and the theorem we are going to prove is this:

\emph{If $A(x)$ and $B(x)$ are primitive functions, then their product $C(x)$ is a primitive function as well.}

The proof follows almost at once from a glance at formula \Go{\Here-e-1-1-4}{(4)}.

For if all the coefficients $c_0,c_1,c_2\ldots c_{m+n}$ given by \Go{\Here-e-1-1-4}{(4)} have a common divisor greater than $1$, there must also be at least one prime that divides all these coefficients. Let $p$ be such a prime. Since $A(x),B(x)$ are assumed primitive, it cannot divide all of $a_0,a_1\ldots a_m$, nor can it divide all of $b_0,b_1\ldots b_n$.

\NFolio{1}{26}Now suppose $p$ divides
\[a_0,a_1\ldots a_{r-1},\quad \text{but not }a_r,\]
and that it divides
\[b_0,b_1\ldots b_{s-1},\quad \text{but not }b_s.\]
Then by assumption $r\leqq m$, and it can also be zero if $p$ fails to divide $a_0$ at the outset. Likewise $s\leqq n$.

Now form $c_{r+s}$ according to \Go{\Here-e-1-1-4}{(4)} and arrange it as follows:
\Weq{e-1-2-1}{1}{\begin{aligned}
c_{r+s}={}&a_rb_s+a_{r-1}b_{s+1}+a_{r-2}b_{s+2}+\cdots\\
            &+a_{r+1}b_{s-1}+a_{r+2}b_{s-2}+\cdots.
\end{aligned}}
We see at once that $c_{r+s}$ cannot be divisible by $p$, as we assumed it was. For the first term $a_rb_s$ is not divisible by $p$, while all the other terms, which have one of the coefficients $a_0,\Br a_1\ldots\Br  a_{r-1},\Br b_0,\Br b_1\ldots\Br  b_{s-1}$ as a factor, are divisible by $p$. Thus the assumption that $C(x)$ is not primitive while $A(x)$ and $B(x)$ are leads to a contradiction.

This theorem can be extended to functions of several variables. We call an integral rational function of $m$ variables with integer coefficients \emph{original} or \emph{primitive} if the coefficients have no common divisor, and we state the theorem that \emph{the product of two primitive functions is again a primitive function}.

To see that this is true, we need only take the coefficients $a_0,a_1,a_2\ldots$ and $b_0,b_1,b_2\ldots$ in the argument above to be not integers but integral rational functions of $m-1$ variables $y,z\ldots$, and call such a function divisible by a prime $p$ if all its coefficients are divisible by $p$. If we then assume that the theorem to be proved has already been proved for functions of $m-1$ variables, formula \Go{\Here-e-1-2-1}{(1)} establishes it for functions of $m$ variables, and so complete induction, or the inference from $m-1$ to $m$, gives its general validity.

An imprimitive function is one whose integer coefficients all have a common divisor. We call this divisor the \emph{divisor of the function}. We can then also state the theorem we have proved as follows:

\NFolio{1}{27}\emph{The divisor of a product of two integral functions is equal to the product of the divisors of the two functions.}

For if $PA$ and $QB$ are two integral functions with divisors $P$ and $Q$, then $A$ and $B$ are primitive functions. Thus $AB=C$ is also a primitive function and $PQ$ is the divisor of the function $PA\cdot QB=PQC$.

For functions of one variable, we can put the theorem in the following particularly useful form without substantially changing what it says.

\emph{If}
\[\begin{aligned}
\varphi(x)&=x^m+\alpha_1x^{m-1}+\alpha_2x^{m-2}+\cdots+\alpha_m\\
\psi(x)&=x^n+\beta_1x^{n-1}+\beta_2x^{n-2}+\cdots+\beta_n
\end{aligned}\]
\emph{are two integral rational functions in which the highest powers of $x$ have coefficient $1$ while the other coefficients are rational numbers, then in the product}
\[\varphi(x)\psi(x)=x^{m+n}+\gamma_1x^{m+n-1}
 +\gamma_2x^{m+n-2}+\cdots+\gamma_{m+n}\]
\emph{the coefficients $\gamma$ cannot all be integers if the coefficients $\alpha,\beta$ in $\varphi(x)$ and $\psi(x)$ are not all integers}.

For if we denote the least common denominator of the coefficients $\alpha$ of $\varphi$ by $a_0$, and that of the coefficients $\beta$ of $\psi$ by $b_0$, then $a_0\varphi(x)=A(x)$, $b_0\psi(x)=B(x)$ are primitive functions of $x$. Their product $a_0b_0\varphi(x)\psi(x)$, if the coefficients $\gamma$ were integers, would have divisor $a_0b_0$ and so, if $a_0$ and $b_0$ were not both equal to $1$, would not be primitive. But this would contradict the theorem proved above.

\WSec{1}{3}{Division.}{Division.}
Let
\Weq{}{1}{\begin{aligned}
A&=A(x)=a_0x^m+a_1x^{m-1}+\cdots\\
B&=B(x)=b_0x^n+b_1x^{n-1}+\cdots
\end{aligned}}
again be two integral rational functions of $x$; but let us now assume
\NFolio{1}{28}that $m\geqq n$ and that $a_0$ and $b_0$ are different from zero. Then the difference
\Weq{e-1-3-2}{2}{A-\frac{a_0}{b_0}x^{m-n}B}
is also an integral rational function of $x$, but its degree is \emph{less} than $m$, because the highest power has the same coefficient in both terms of the difference and therefore cancels.

We write this difference as
\Weq{}{3}{A'=A'(x)=a'_0x^{m'}+a'_1x^{m'-1}+\cdots,
\qquad m'<m.}

If $m'$ is still $\geqq n$, we can put $A'$ in place of $A$ in \Go{\Here-e-1-3-2}{(2)} and repeat the argument.

This gives a chain of equations:
\Weq{e-1-3-4}{4}{\begin{aligned}
A-\frac{a_0}{b_0}x^{m-n}B&=A',\\
A'-\frac{a'_0}{b_0}x^{m'-n}B&=A'',\\
A''-\frac{a''_0}{b_0}x^{m''-n}B&=A''',\\
 &\cdots.
\end{aligned}}
We can continue this chain until the degree of the resulting function is less than $n$. Since in the sequence of functions $A,A',A''\ldots$ the degree drops by \emph{at least} one at each step, the chain of equations \Go{\Here-e-1-3-4}{(4)} has \emph{at most} $m-n+1$ links. It may have fewer links, however, if \emph{several} powers cancel at once. If we add all the equations \Go{\Here-e-1-3-4}{(4)}, denote the last of the functions $A,A'\ldots$ by $C$, and put, for short,
\Weq{}{5}{Q=\frac{a_0}{b_0}x^{m-n}+\frac{a'_0}{b_0}x^{m'-n}+\cdots,}
so that $Q$ is also an integral rational function of $x$, it follows that
\Weq{}{6}{A=QB+C.}

The operation just described, by which we find the functions $Q,C$ from $A,B$, is called \emph{division}. $A$ is the \emph{dividend}, $B$ the \emph{divisor}, $C$ the \emph{remainder}, and $Q$ the \emph{quotient}. \emph{The degree of the remainder is always lower than the degree of the divisor.}

\NFolio{1}{29}The coefficients of the functions $Q$ and $C$ are built up from the coefficients $a$ and $b$ by addition, subtraction, multiplication, and division. Only powers of $b_0$ occur in the denominator, however, so if $b_0=1$, the coefficients of $Q$ and $C$ are integral functions of the $a$ and $b$. The highest power of $b_0$ that can occur in the denominator is the $(m-n+1)^{\text{th}}$, since in the chain \Go{\Here-e-1-3-4}{(4)} each successive equation introduces one more factor of $b_0$ into the denominator. In special cases, however, the highest power of $b_0$ in all the denominators may be lower.

Take, for example, a function of the third degree for $A$,
\Weq{}{7}{f(x)=a_0x^3+a_1x^2+a_2x+a_3,}
and for $B$ the so-called first derivative of $f(x)$, which is of the second degree,
\Weq{}{8}{f'(x)=3a_0x^2+2a_1x+a_2.}
We get
\Weq{}{9}{Q=\frac{1}{3}x+\frac{a_1}{9a_0},}
\Weq{}{10}{\Tight C=\frac{6a_0a_2-2a_1^2}{9a_0}x
   +\frac{9a_0a_3-a_1a_2}{9a_0}.}

We may take it as known from the elements how best to lay out the calculation prescribed by equations \Go{\Here-e-1-3-4}{(4)}. We point out the analogy between this calculation and division in the decimal number system. A function $f(x)$ represents a number written in decimal notation if the coefficients $a_0,a_1\ldots$ are integers between zero (inclusive) and $10$ (exclusive), and we set $x=10$. If we also allow numbers greater than $10$ as coefficients, a number can be represented in various ways by $f(x)$. We make use of this in division to avoid fractional and negative coefficients in the results as simply as possible.

\NextFolio{1}{30}\WSec{1}{4}{Division by a linear function.}{Division by a linear function.}
We will also apply the general rule for division to a special case. Let the dividend
\Weq{e-1-4-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
be arbitrary, but the divisor of the \emph{first degree} or, as we also say, \emph{linear}. We will also assume the coefficient of the first power of $x$ in the divisor to be $=1$, so that we take the divisor in the simple form $(x-\alpha)$, where $\alpha$ remains arbitrary. The quotient $Q$ is then of the $(n-1)^{\text{th}}$ degree and the remainder $C$ of degree 0, that is, independent of $x$. Thus if we put
\Weq{e-1-4-2}{2}{f(x)=(x-\alpha)Q+C,}
then $C$ no longer contains $x$, and if we put
\Weq{}{3}{Q=q_0x^{n-1}+q_1x^{n-2}+\cdots+q_{n-2}x+q_{n-1},}
it follows from \Go{\Here-e-1-4-2}{(2)} that
\Weq{}{4}{\begin{aligned}
f(x)={}&q_0x^n+q_1x^{n-1}+\cdots+q_{n-2}x^2+q_{n-1}x+C\\
 &-\alpha q_0x^{n-1}-\cdots-\alpha q_{n-3}x^2
   -\alpha q_{n-2}x-\alpha q_{n-1},
\end{aligned}}
and from comparison with \Go{\Here-e-1-4-1}{(1)} that
\Weq{}{5}{\begin{aligned}
q_0&=a_0\\
q_1-\alpha q_0&=a_1\\
q_2-\alpha q_1&=a_2\\
 &\cdots\\
q_{n-1}-\alpha q_{n-2}&=a_{n-1}\\
C-\alpha q_{n-1}&=a_n.
\end{aligned}}

This gives
\Weq{e-1-4-6}{6}{\begin{aligned}
q_0&=a_0\\
q_1&=a_0\alpha+a_1\\
q_2&=a_0\alpha^2+a_1\alpha+a_2\\
 &\cdots\\
q_{n-1}&=a_0\alpha^{n-1}+a_1\alpha^{n-2}+\cdots a_{n-1}\\
C&=a_0\alpha^n+a_1\alpha^{n-1}+\cdots a_{n-1}\alpha+a_n=f(\alpha).
\end{aligned}}
We get $C$ from $f(x)$ by setting $x=\alpha$, so it can also be denoted by $f(\alpha)$.

\NFolio{1}{31}Thus we also have the formula
\Weq{}{7}{\frac{f(x)-f(\alpha)}{x-\alpha}=Q(x),}
where $Q(x)$ is an integral function of degree $n-1$.

If in the expressions \Go{\Here-e-1-4-6}{(6)} we replace the indeterminate quantity $\alpha$ with the symbol $x$, we get a sequence of integral rational functions of $x$. Setting $a_0=1$ for simplicity, we write them as follows:
\Weq{e-1-4-8}{8}{\begin{aligned}
f_0&=1,\\
f_1&=x+a_1,\\
f_2&=x^2+a_1x+a_2,\\
 &\cdots\\
f_{n-1}&=x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots a_{n-1}.
\end{aligned}}

These functions $f_0,f_1\ldots f_{n-1}$ will serve us well later. For now we add the following remarks.

By \Go{\Here-e-1-4-8}{(8)} we can express the powers $1,x,x^2\ldots x^{n-1}$ of $x$ linearly in terms of the functions $f_0,f_1\ldots f_{n-1}$ so that only integral rational combinations of the $a$ occur in the coefficients, for example
\[\begin{aligned}
 1&=f_0,\\
x&=f_1-a_1f_0,\\
x^2&=f_2-a_1f_1+(a_1^2-a_2)f_0,\\
 &\cdots.
\end{aligned}\]
It follows that any integral rational function of $x$ whose degree is no greater than $n-1$ can likewise be expressed linearly in terms of $f_0,f_1,\ldots,f_{n-1}$ in the form
\Weq{}{9}{y_0f_0+y_1f_1+\cdots+y_{n-1}f_{n-1},}
where the coefficients $y_0,y_1\ldots y_{n-1}$ are independent of $x$.

Thus if $F(x)$ is an arbitrary integral rational function of $x$, we can use $f(x)$ as the divisor and, by \Go{\Here-s-1-3}{\S~3}, write
\Weq{}{10}{F(x)=Qf(x)+y_0f_0+y_1f_1+\cdots+y_{n-1}f_{n-1},}
where $Q$ is also an integral rational function of $x$.

For computing the functions $f_\nu(x)$ by recurrence, \Go{\Here-e-1-4-8}{(8)} gives the relation
\Weq{}{11}{f_\nu(x)-xf_{\nu-1}(x)=a_\nu.}

\NextFolio{1}{32}\WSec{1}{5}{Fractional functions; divisibility.}{Fractional functions; divisibility.}
If $F(x)$ and $f(x)$ are two integral rational functions of $x$, the fraction
\Weq{}{1}{\frac{F(x)}{f(x)}}
is called a \emph{fractional rational function or, for short, a fractional or rational function of} $x$.

If the degree of the numerator is lower than that of the denominator, the function is called \emph{proper}; otherwise it is improper.

By \Go{\Here-s-1-3}{\S~3}, the integral rational functions $Q$ and $\varphi(x)$ can be chosen so that
\Weq{}{2}{F(x)=Qf(x)+\varphi(x),}
and the degree of $\varphi(x)$ is less than that of $f(x)$; hence
\Weq{}{3}{\frac{F(x)}{f(x)}=Q+\frac{\varphi(x)}{f(x)},}
and from this we get the theorem:

\emph{Every fractional function can be decomposed into the sum of an integral function and a proper fractional function.}

If $n$ is the degree of $f(x)$, then the degree of $\varphi(x)$ is at most $n-1$, but it may be lower; in particular, it may even happen that $\varphi(x)$ \emph{vanishes identically}.

\emph{In this case the function $F(x)$ is said to be divisible by $f(x)$}. The function
\[\frac{F(x)}{f(x)}\]
is then fractional only in appearance; it is actually equal to the \emph{integral} function $Q$.

The formula
\[\frac{x^m-1}{x-1}=x^{m-1}+x^{m-2}+x^{m-3}+\cdots+1\]
gives a simple example.

\NFolio{1}{33}The same laws hold for divisibility of functions as for divisibility of numbers, in particular the following:

1. \emph{If the function $F(x)$ is divisible by the function $f(x)$, and $f(x)$ by a third function $\varphi(x)$, then $F(x)$ is also divisible by $\varphi(x)$.}

For if
\[F=Qf,
\qquad
f=q\varphi,\]
with $Q$ and $q$ integral rational functions, then
\[F=Qq\varphi,\]
and since $Qq$ is an integral rational function, $F$ is divisible by $\varphi$.

2. \emph{If $F(x)$ is divisible by $f(x)$ and $Q$ is an arbitrary integral rational function, then $QF(x)$ is also divisible by $f(x)$.}

3. \emph{If $F(x)$ and $f(x)$ are divisible by $\varphi(x)$, then $F(x)\pm f(x)$ is also divisible by $\varphi(x)$, or more generally:}

4. \emph{If $F_1,F_2\ldots$ are divisible by $f(x)$ and $Q_1,Q_2\ldots$ are arbitrary integral rational functions, then $Q_1F_1+Q_2F_2+\cdots$ is also divisible by $f(x)$.}

The last theorem includes the two before it, and its proof is simple.

If $F_1,F_2\ldots$ are divisible by $f$, we can choose integral rational functions $\Phi_1,\Phi_2\ldots$ so that
\[F_1=\Phi_1f,
\qquad
F_2=\Phi_2f\ldots\]
and consequently
\[Q_1F_1+Q_2F_2+\cdots=(Q_1\Phi_1+Q_2\Phi_2+\cdots)f.\]

Now $Q_1\Phi_1+Q_2\Phi_2+\cdots$ is an integral rational function, so the theorem is proved.

5. \emph{Every function is divisible by itself.}

Multiplying the functions by arbitrary factors independent of $x$ makes no difference to whether they are divisible or not.

A quantity independent of $x$ and different from zero can be treated as a function of degree zero. If we call such a quantity a \emph{constant}, we can say:

6. \emph{Every function is divisible by every constant.}

\NFolio{1}{34}When one function is divisible by another, the degree of the quotient is the difference between the degree of the dividend and the degree of the divisor. The degree of the dividend therefore cannot be less than that of the divisor. If the degrees are equal, the quotient is a constant, and it follows that:

7. \emph{If one of two integral rational functions of the same degree is divisible by the other, they differ only by a constant factor, and the second is also divisible by the first.}

8. \emph{By \Go{\Here-s-1-4}{\S~4}, the necessary and sufficient condition for the function $f(x)$ to be divisible by the linear function $x-\alpha$ is that $f(\alpha)=0$.}

\WSec{1}{6}{Greatest common divisor.}{Greatest common divisor.}
It is a problem of fundamental importance to decide whether two integral rational functions have a common divisor other than the constants. The \emph{algorithm for the greatest common divisor} gives the solution in just the same way as it answers the corresponding question about the divisibility of integers. (See the introduction.)

Let
\Weq{}{1}{f(x)=A,
\qquad
\varphi(x)=A'}
be two given functions; let the degree of $\varphi(x)$ be lower than that of $f(x)$, or at least no higher.

We divide $A$ by $A'$ and denote the remainder, whose degree is lower than that of $A'$, by $A''$, so that
\[A=Q'A'+A''.\]
We then divide $A'$ by $A''$ and denote the remainder by $A'''$, and continue in this way to form the sequence of functions
\Weq{}{2}{A,A',A'',A'''\ldots,}
whose degrees $n,n',n'',n'''\ldots$ keep decreasing and so come down to zero after a finite number of divisions. Let the last remainder, of degree zero and hence a constant, be $A^{(\nu)}$. We then have the chain of equations
\Weq{e-1-6-3}{3}{\Folio{1}{35}\begin{aligned}
A&=Q'A'+A''\\
A'&=Q''A''+A'''\\
&\cdots\\
A^{(\nu-3)}&=Q^{(\nu-2)}A^{(\nu-2)}+A^{(\nu-1)}\\
A^{(\nu-2)}&=Q^{(\nu-1)}A^{(\nu-1)}+A^{(\nu)},
\end{aligned}}
in which $A^{(\nu)}$ is a constant.

Now if $A,A'$ have any common divisor, then by the theorems of the preceding section it is also a divisor of $A'',A''',A''''$ and so on through $A^{(\nu)}$, as a glance at equations \Go{\Here-e-1-6-3}{(3)} shows. So if $A^{(\nu)}$ is a nonzero constant, there can be no divisor of $f(x)$ and $\varphi(x)$ that depends on $x$. Such functions are called \Example{158}\emph{coprime} or \emph{relatively prime}. Counting only divisors that depend on $x$, we also say that \emph{the functions have no common divisor}.

The condition for the two functions to have a common divisor is therefore
\Weq{}{4}{A^{(\nu)}=0.}
In this case $A^{(\nu-1)}$ divides $A^{(\nu-2)}$, as the last equation in \Go{\Here-e-1-6-3}{(3)} shows, and by the next-to-last equation it divides $A^{(\nu-3)}$, and so on, so it also divides $A$ and $A'$, that is, $f$ and $\varphi$. And since, conversely, every common divisor of $A,A'$ also divides $A^{(\nu-1)}$, $A^{(\nu-1)}$ is called the \emph{greatest common divisor} of $f$ and $\varphi$. Algorithm \Go{\Here-e-1-6-3}{(3)} shows that $A^{(\nu)}$ or $A^{(\nu-1)}$ can be derived from the coefficients of $f$ and $\varphi$ by the \emph{rational operations of arithmetic}, in such a way that the only divisions are by the nonzero coefficients of the highest powers of $x$ in the functions $A,A',A''\ldots$.

Let us apply these considerations to two examples.

First let
\Weq{}{5}{\begin{aligned}
A&=a_0x^2+a_1x+a_2\\
B&=b_0x^2+b_1x+b_2
\end{aligned}}
be two functions of degree two, so that $a_0,b_0$ are nonzero.

\NFolio{1}{36}The first step is to form the equation
\Weq{}{6}{A=\frac{a_0}{b_0}B+C,}
where
\Weq{}{7}{C=c_0x+c_1}
and
\Weq{e-1-6-8}{8}{c_0=\frac{a_1b_0-b_1a_0}{b_0},
\qquad
c_1=\frac{a_2b_0-b_2a_0}{b_0}.}
If $c_0=0$, so that $C$ is constant, then $A,B$ have a common factor only if $c_1=0$ as well, and then $A$ is divisible by $B$, that is, $A$ and $B$ differ only by a constant factor. But if $c_0$ is nonzero, we continue the calculation by setting
\[B=QC+D,\]
where, by \Go{\Here-s-1-4}{\S~4}, on setting $\alpha=-c_1:c_0$ there, we have
\Weq{e-1-6-9}{9}{D=\frac{b_0c_1^2-b_1c_0c_1+b_2c_0^2}{c_0^2}.}

If $D$ is nonzero, $A,B$ have no common divisor. But if $D=0$, then $C$ is the greatest common factor of $A$ and $B$.

Substituting the values of $c_0,c_1$ from \Go{\Here-e-1-6-8}{(8)} into \Go{\Here-e-1-6-9}{(9)} and dropping the denominator $b_0c_0^2$, we get the condition for $A$ and $B$ to have a common divisor $C$ in the form
\Weq{e-1-6-10}{10}{\begin{aligned}
&a_0^2b_2^2+a_2^2b_0^2-2a_0a_2b_0b_2-a_1a_2b_0b_1-a_0a_1b_1b_2\\
&\qquad{}+a_0a_2b_1^2+a_1^2b_0b_2=0,
\end{aligned}}
or
\Weq{e-1-6-11}{11}{(a_0b_2-b_0a_2)^2+(a_0b_1-a_1b_0)(a_2b_1-a_1b_2)=0.}

This condition is also satisfied when $c_0$ and $c_1$ are both zero, and so it is the necessary and sufficient condition for $A,B$ to have a common divisor.

The left-hand side of \Go{\Here-e-1-6-10}{(10)} or \Go{\Here-e-1-6-11}{(11)} is called the \Example{140}\emph{resultant of the functions $A$ and $B$}.

For our second example we take the one we already chose in \Go{\Here-s-1-3}{\S~3}.

If we set
\Weq{}{12}{\begin{aligned}
f(x)&=a_0x^3+a_1x^2+a_2x+a_3=A\\
f'(x)&=3a_0x^2+2a_1x+a_2=B,
\end{aligned}}
and assume that $a_0$ is nonzero, then by \Go{\Here-s-1-3}{\S~3} we have
\Weq{}{13}{\Folio{1}{37}A=QB+C,}
with
\Weq{}{14}{C=c_0x+c_1,}
where
\Weq{e-1-6-15}{15}{c_0=\frac{6a_0a_2-2a_1^2}{9a_0},
\qquad
c_1=\frac{9a_0a_3-a_1a_2}{9a_0}.}

If $c_0$ is zero, the algorithm ends here: if $c_1$ is nonzero, then $A$ and $B$ have no common divisor; but if $c_1$ is also zero, then $B$ itself is the greatest common divisor of $A$ and $B$, that is, $A$ is divisible by $B$. The conditions for this are therefore
\Weq{e-1-6-16}{16}{3a_0a_2-a_1^2=0,
\qquad
 9a_0a_3-a_1a_2=0.}

If $c_0$ is not zero, we go a step further and set
\Weq{}{17}{B=PC+D,}
where $D$ is constant and is given by
\Weq{e-1-6-18}{18}{D=\frac{a_2c_0^2-2a_1c_0c_1+3a_0c_1^2}{c_0^2}.}

If this expression is nonzero, $A$ and $B$ are coprime; if it is zero, then $A$ and $B$ have greatest common divisor $C$. Substituting the values \Go{\Here-e-1-6-15}{(15)} for $c_0,c_1$, dropping the denominator, factoring out the nonzero factor $9a_0$, and reversing the sign, we find by a simple calculation that the condition takes the form
\Weq{e-1-6-19}{19}{a_1^2a_2^2+18a_0a_1a_2a_3-4a_0a_2^3-4a_1^3a_3-27a_0^2a_3^2=0.}
As is easy to see by calculation or directly from \Go{\Here-e-1-6-18}{(18)}, it is also satisfied when conditions \Go{\Here-e-1-6-16}{(16)} hold, so it is the necessary and sufficient condition for $f(x)$ and $f'(x)$ to have a common divisor. The left-hand side of \Go{\Here-e-1-6-19}{(19)}, which is a homogeneous integral rational function of the coefficients of $f(x)$, is called the \Example{30}\emph{discriminant} of the function $f(x)$.

We will derive one more theorem from algorithm \Go{\Here-e-1-6-3}{(3)}, one that is often used.

From the first of these equations it follows that
\Weq{e-1-6-20}{20}{A''=A-Q'A',}
and substituting this value of $A''$ in the next equation gives
\[A'''=(1+Q'Q'')A'-Q''A,\]
\NFolio{1}{38}so that, if $p,p'$ denote integral rational functions,
\Weq{e-1-6-21}{21}{A'''=pA+p'A'.}

Substituting the expressions \Go{\Here-e-1-6-20}{(20)}, \Go{\Here-e-1-6-21}{(21)} in the third equation in \Go{\Here-e-1-6-3}{(3)} gives another expression of the form \Go{\Here-e-1-6-21}{(21)} for $A''''$. Continuing in this way, we finally get
\Weq{e-1-6-22}{22}{A^{(\nu)}=PA+P'A',}
where $P,P'$ are integral rational functions whose coefficients are formed from the coefficients of $A$ and $A'$ by rational operations of arithmetic.

In formula \Go{\Here-e-1-6-22}{(22)}, $A^{(\nu)}$ is a constant. This theorem is especially important when $A^{(\nu)}$ is nonzero, so that $A,A'$ are relatively prime. If in this case we set
\[P=A^{(\nu)}F(x),
\qquad
P'=A^{(\nu)}\Phi(x),\]
we can drop the factor $A^{(\nu)}$ and state the theorem as follows:

I. \emph{If $f(x)$ and $\psi(x)$ are two integral functions with no common divisor, then we can find two other integral functions $F(x)$ and $\Phi(x)$ that satisfy the equation}
\Weq{e-1-6-23}{23}{F(x)f(x)+\Phi(x)\psi(x)=1}
\emph{identically}.

The theorem can be generalized further. If we multiply equation \Go{\Here-e-1-6-23}{(23)} by an arbitrary integral function $\chi(x)$, we get
\Weq{e-1-6-24}{24}{F(x)\chi(x)f(x)+\Phi(x)\chi(x)\psi(x)=\chi(x),}
and by \Go{\Here-s-1-3}{\S~3} we can set
\Weq{}{25}{\Phi(x)\chi(x)=Q(x)f(x)+\varphi(x),}
with $Q(x),\varphi(x)$ integral rational functions of $x$ and the degree of $\varphi(x)$ lower than that of $f(x)$. Substituting this in \Go{\Here-e-1-6-24}{(24)} and replacing $F(x)\chi(x)+Q(x)\psi(x)$ by $F(x)$ again, we get
\[F(x)f(x)+\varphi(x)\psi(x)=\chi(x).\]
We can therefore generalize the preceding theorem as follows:

II. \emph{If $f(x),\psi(x),\chi(x)$ are given integral rational functions and $f(x)$ and $\psi(x)$ have no common divisor, we can choose integral}
\NFolio{1}{39}\emph{rational functions $F(x),\varphi(x)$, with $\varphi(x)$ of lower degree than $f(x)$, such that the equation}
\Weq{}{26}{F(x)f(x)+\varphi(x)\psi(x)=\chi(x)}
\emph{holds identically}.

\WSec{1}{7}{Products of linear factors.}{Products of linear factors.}
By \Go{\Here-s-1-1}{\S~1}, multiplying integral functions gives integral functions of higher degree, and the degree of the product is the sum of the degrees of the individual factors.

Thus if we multiply $n$ \emph{linear factors} together, we get a function of degree $n$, and we must look a little more closely at how it is formed.

Let us take the linear factors in the simple form $x-\alpha_1$, $x-\alpha_2$, $\ldots$ $x-\alpha_n$ and, since the coefficient of the highest power (by \Go{\Here-s-1-1}{\S~1}) is $=1$, set
\Weq{e-1-7-1}{1}{\begin{aligned}
f(x)&=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n)\\
 &=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots a_n.
\end{aligned}}

A little reflection shows the following rule for forming the coefficients $a_1,a_2\ldots a_n$:

Here $-a_1$ is the sum of the $\alpha$, $a_2$ is the sum of the products of the $\alpha$ taken two at a time, $-a_3$ is the sum of the products of the $\alpha$ taken three at a time, and in general $(-1)^\nu a_\nu$ is the sum of the products of any $\nu$ of the quantities $\alpha$. In formulas:
\Weq{e-1-7-2}{2}{\begin{aligned}
-a_1&=\sum \alpha_1\\
+a_2&=\sum \alpha_1\alpha_2\\
&\cdots\\
(-1)^\nu a_\nu&=\sum \alpha_1\alpha_2\ldots\alpha_\nu\\
&\cdots\\
(-1)^n a_n&=\alpha_1\alpha_2\ldots\alpha_n.
\end{aligned}}

But to see more clearly that this rule is correct, we use \emph{complete induction}.

We first check that it is correct in the first few cases by actually multiplying out:
\[\Folio{1}{40}(x-\alpha_1)(x-\alpha_2)=x^2-(\alpha_1+\alpha_2)x+\alpha_1\alpha_2,\]
\[\Tight \begin{aligned}
 (x-\alpha_1)(x-\alpha_2)(x-\alpha_3)&=x^3-(\alpha_1+\alpha_2+\alpha_3)x^2\\
&\quad +(\alpha_1\alpha_2+\alpha_1\alpha_3+\alpha_2\alpha_3)x-\alpha_1\alpha_2\alpha_3.
\end{aligned}\]

If we assume our rule is correct for $n-1$ factors and set
\[(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{n-1})=x^{n-1}+a'_1x^{n-2}+\cdots a'_{n-1},\]
then multiplying by $x-\alpha_n$ gives
\Weq{e-1-7-3}{3}{\begin{aligned}
a_1&=a'_1-\alpha_n\\
a_2&=a'_2-\alpha_n a'_1\\
a_3&=a'_3-\alpha_n a'_2\\
&\cdots\\
a_\nu&=a'_\nu-\alpha_n a'_{\nu-1}\\
&\cdots\\
a_n&=-\alpha_n a'_{n-1},
\end{aligned}}
and from this it is immediately clear that formulas \Go{\Here-e-1-7-2}{(2)} are correct.

It is important to find how many terms occur in each of the sums \Go{\Here-e-1-7-2}{(2)}. We denote the number of terms in the sum $(-1)^\nu a_\nu$ by $B_\nu^{(n)}$. This is the number of combinations without repetition of $n$ elements in the $\nu^{\text{th}}$ class (that is, combinations of any $\nu$ distinct elements out of the $n$ elements). To find it, first imagine forming the $B_{\nu-1}^{(n)}$ combinations of the $(\nu-1)^{\text{th}}$ class. From each of these combinations, by adding one of the $n-\nu+1$ missing elements in turn, we can form $n-\nu+1$ combinations of the $\nu^{\text{th}}$ class. But this way each combination is formed $\nu$ times, once by adding each of its elements, so that we get the relation
\Weq{e-1-7-4}{4}{B_\nu^{(n)}=B_{\nu-1}^{(n)}\frac{n-\nu+1}{\nu},}
while $B_1^{(n)}$ obviously has the value $n$. If, then, we multiply the equations that follow from \Go{\Here-e-1-7-4}{(4)},
\Weq{}{5}{\begin{aligned}
B_1^{(n)}&=n\\
B_2^{(n)}&=B_1^{(n)}\frac{n-1}{2}\\
&\cdots\\
B_\nu^{(n)}&=B_{\nu-1}^{(n)}\frac{n-\nu+1}{\nu},
\end{aligned}}
we get
\Weq{e-1-7-6}{6}{\Folio{1}{41}B_\nu^{(n)}=\frac{n\cdot(n-1)(n-2)\ldots(n-\nu+1)}{1\cdot2\cdot3\ldots\nu}.}

Later on, when $m$ is an arbitrary positive integer, we will often use the notation
\Weq{}{7}{\Pi(m)=1\cdot2\cdot3\ldots m,
\qquad
\Pi(0)=1,}
so that
\Weq{e-1-7-8}{8}{\Pi(m)=m\Pi(m-1).}

With this notation the expression for $B_\nu^{(n)}$ can be written more clearly as
\Weq{e-1-7-9}{9}{B_\nu^{(n)}=B_{n-\nu}^{(n)}=\frac{\Pi(n)}{\Pi(\nu)\Pi(n-\nu)},}
which, if we set $B_0^{(n)}=1$, holds also for $\nu=0$ and $\nu=n$, and shows that $B_\nu^{(n)}$ is unchanged when $\nu$ and $n-\nu$ are interchanged.

The derivation of formula \Go{\Here-e-1-7-4}{(4)} that we have just given by the rules of the theory of combinations is quite correct and convincing, but to justify it precisely takes a little thought that is not easily put into a few words. We will therefore now prove it correct by complete induction as well.

Indeed, formulas \Go{\Here-e-1-7-3}{(3)} give the following recurrence formulas:
\Weq{e-1-7-10}{10}{\begin{aligned}
B_1^{(n)}&=B_1^{(n-1)}+1\\
B_2^{(n)}&=B_2^{(n-1)}+B_1^{(n-1)}\\
&\cdots\\
B_\nu^{(n)}&=B_\nu^{(n-1)}+B_{\nu-1}^{(n-1)}\\
&\cdots\\
B_n^{(n)}&=B_{n-1}^{(n-1)}.
\end{aligned}}

Now formula \Go{\Here-e-1-7-6}{(6)} is very easy to check for the first few values of $n$ by counting. If we assume it is correct for $n-1$, then \Go{\Here-e-1-7-10}{(10)} gives
\[B_\nu^{(n)}=\frac{\Pi(n-1)}{\Pi(\nu)\Pi(n-\nu-1)}+\frac{\Pi(n-1)}{\Pi(\nu-1)\Pi(n-\nu)},\]
and hence by \Go{\Here-e-1-7-8}{(8)}
\[B_\nu^{(n)}=\frac{\Pi(n)}{\Pi(\nu)\Pi(n-\nu)},\]
which proves that formula \Go{\Here-e-1-7-9}{(9)} holds in general.

\NFolio{1}{42}It follows from the meaning of $B_\nu^{(n)}$, and can also be proved from formulas \Go{\Here-e-1-7-10}{(10)} by complete induction, that the $B_\nu^{(n)}$ are \emph{positive integers}.

\WSec{1}{8}{The binomial theorem.}{The binomial theorem.}
If in formula \Go{\Here-e-1-7-1}{(1) of the preceding section} we set the quantities $\alpha_1,\alpha_2\ldots \alpha_n$, which until now were arbitrary, equal to one another, we get the \emph{binomial theorem}, which is nothing more than arranging the $n$th power of a binomial $x+y$ in powers of $x$. For if we set
\[\alpha_1=\alpha_2=\cdots=\alpha_n=-y,\]
formula \Go{\Here-e-1-7-2}{(2)} gives
\[a_\nu=(-1)^\nu\sum \alpha_1\alpha_2\ldots\alpha_\nu=y^\nu B_\nu^{(n)},\]
where, by the definition \Go{\Here-s-1-7}{in the preceding section}, $B_\nu^{(n)}$ denotes the number of terms in the sum, all of which become equal to one another and to $(-1)^\nu y^\nu$.

It follows that
\Weq{e-1-8-1}{1}{(x+y)^n=x^n+B_1^{(n)}x^{n-1}y+B_2^{(n)}x^{n-2}y^2+\cdots+B_n^{(n)}y^n,}
or, written out,
\[\begin{aligned}
(x+y)^n
&=x^n+nx^{n-1}y+\frac{n(n-1)}{1\cdot2}x^{n-2}y^2+\cdots+y^n\\
&=\Pi(n)\sum\limits_{0,\,n}^{\nu} \frac{x^{n-\nu}y^\nu}{\Pi(n-\nu)\Pi(\nu)}
 =\Pi(n)\sum \frac{x^\alpha y^\beta}{\Pi(\alpha)\Pi(\beta)},
\end{aligned}\]
where the last sum runs over all nonnegative integer values $\alpha,\beta$ that satisfy the condition $\alpha+\beta=n$.

Accordingly, the coefficients $B_\nu^{(n)}$ are called the \emph{binomial coefficients}.

For ease of reference, we give here a small table of the first few values of the binomial coefficients:
\[\begin{array}{c@{\qquad}c}
n=1&1,\quad 1\\
n=2&1,\quad 2,\quad 1\\
n=3&1,\quad 3,\quad 3,\quad 1\\
n=4&1,\quad 4,\quad 6,\quad 4,\quad 1\\
n=5&1,\quad 5,\quad 10,\quad 10,\quad 5,\quad 1\\
n=6&1,\quad 6,\quad 15,\quad 20,\quad 15,\quad 6,\quad 1\\
n=7&1,\quad 7,\quad 21,\quad 35,\quad 35,\quad 21,\quad 7,\quad 1.
\end{array}\]

\Strich

\NFolio{1}{43}Of the various properties of the binomial coefficients, we will derive two that we will put to an interesting use later.

If in \Go{\Here-e-1-8-1}{(1)} we replace $x,y$ by $1,x$ and take $n=0,1,2,3\ldots$, we get the formulas
\Weq{e-1-8-2}{2}{\begin{aligned}
1&=B_0^{(0)}\\
1+x&=B_0^{(1)}+B_1^{(1)}x\\
(1+x)^2&=B_0^{(2)}+B_1^{(2)}x+B_2^{(2)}x^2\\
&\cdots\\
(1+x)^n&=B_0^{(n)}+B_1^{(n)}x+B_2^{(n)}x^2+\cdots+B_n^{(n)}x^n.
\end{aligned}}

We now make use of the familiar formula for the sum of a geometric series:
\[1+(1+x)+(1+x)^2+\cdots+(1+x)^n=\frac{(1+x)^{n+1}-1}{x}.\]
If we expand $(1+x)^{n+1}$ here by the binomial formula again, replacing $n$ by $n+1$ in the last formula in \Go{\Here-e-1-8-2}{(2)} and setting $B_0^{(n+1)}=1$, we get
\Weq{}{3}{\frac{(1+x)^{n+1}-1}{x}=B_1^{(n+1)}+B_2^{(n+1)}x+\cdots+B_{n+1}^{(n+1)}x^n.}

If we compare this with the sum of the right-hand sides of \Go{\Here-e-1-8-2}{(2)} and, following the rules in \Go{\Here-s-1-1}{\S~1}, equate the coefficients of corresponding powers of $x$, we get
\Weq{}{4}{\begin{aligned}
B_0^{(0)}+B_0^{(1)}+B_0^{(2)}+\cdots+B_0^{(n)}&=B_1^{(n+1)}\\
B_1^{(1)}+B_1^{(2)}+\cdots+B_1^{(n)}&=B_2^{(n+1)}\\
&\cdots\\
B_n^{(n)}&=B_{n+1}^{(n+1)},
\end{aligned}}
or in general
\Weq{}{5}{B_\nu^{(\nu)}+B_\nu^{(\nu+1)}+\cdots+B_\nu^{(n)}=B_{\nu+1}^{(n+1)}.}

If, on the other hand, we multiply equations \Go{\Here-e-1-8-2}{(2)} in turn by
\[B_0^{(n)},\quad -B_1^{(n)},\quad +B_2^{(n)},\cdots\pm B_n^{(n)}\]
(with the upper sign for even and the lower for odd $n$), the sum of the left-hand sides is
\[\begin{gathered}
B_0^{(n)}-B_1^{(n)}(1+x)+B_2^{(n)}(1+x)^2-\cdots\pm B_n^{(n)}(1+x)^n \\
 =[1-(1+x)]^n=(-x)^n,
\end{gathered}\]
and equating the coefficients of like powers on the right and left gives the system of formulas
\Weq{}{6}{\Folio{1}{44}\begin{aligned}
0&=B_0^{(0)}B_0^{(n)}-B_0^{(1)}B_1^{(n)}+B_0^{(2)}B_2^{(n)}-\cdots\pm B_0^{(n)}B_n^{(n)}\\
0&=-B_1^{(1)}B_1^{(n)}+B_1^{(2)}B_2^{(n)}-\cdots\pm B_1^{(n)}B_n^{(n)}\\
&\cdots\\
\pm 1&=\pm B_n^{(n)}B_n^{(n)}.
\end{aligned}}
Using the relation $B_\nu^{(n)}=B_{n-\nu}^{(n)}$, we can also write this system in reverse order as
\Weq{}{7}{\begin{aligned}
1&=B_0^{(n)}B_0^{(n)}\\
0&=B_1^{(n)}B_0^{(n)}-B_0^{(n-1)}B_1^{(n)}\\
0&=B_2^{(n)}B_0^{(n)}-B_1^{(n-1)}B_1^{(n)}+B_0^{(n-2)}B_2^{(n)}\\
&\cdots\\
0&=B_n^{(n)}B_0^{(n)}-B_{n-1}^{(n-1)}B_1^{(n)}+B_{n-2}^{(n-2)}B_2^{(n)}-\cdots\pm B_0^{(0)}B_n^{(n)},
\end{aligned}}
or more compactly as
\Weq{e-1-8-8}{8}{\begin{aligned}
\sum\limits_{0,\,\mu}^{\nu}(-1)^\nu B_{\mu-\nu}^{(n-\nu)}B_\nu^{(n)}
 &=1\qquad \mu=0\\
 &=0\qquad \mu=1,2\ldots n.
\end{aligned}}

\WSec{1}{9}{Interpolation.}{Interpolation.}
Let us apply the formulas we have just found to a problem in the theory of interpolation.

\emph{We are to find an integral rational function of degree $n$ that takes prescribed values for $n+1$ given values of the variable $x$.}

The problem, then, is to find the $n+1$ coefficients $a_0,a_1,\ldots a_n$ in
\Weq{}{1}{f(x)=a_0x^n+a_1x^{n-1}+\cdots a_{n-1}x+a_n}
from the $n+1$ equations
\Weq{e-1-9-2}{2}{f(\alpha_0)=A_0,\quad f(\alpha_1)=A_1\ldots\quad f(\alpha_n)=A_n,}
where $\alpha_0,\alpha_1\ldots\alpha_n$ are the given values of $x$ and $A_0,A_1\ldots A_n$ the corresponding values of $f(x)$. Equations \Go{\Here-e-1-9-2}{(2)} form a system of equations of the first degree in the unknowns $a_0,a_1\ldots a_n$; this system can in general be solved by determinants, as we will see in the next chapter. We will come back to this problem later, but will treat
\NFolio{1}{45}it for now under the special assumption that the given values of $x$ are the first $n+1$ integers $0,1,2,\ldots n$.

The binomial coefficients $B_\nu^{(n)}$, as defined by \Go{\Here-e-1-7-6}{\S~7 (6)}, still make perfectly good sense even when $n$ is not an integer, as we assumed before, but an arbitrary variable quantity. Then
\Weq{e-1-9-3}{3}{B_\nu^{(x)}=\frac{x(x-1)\ldots(x-\nu+1)}{1\cdot2\cdot3\ldots\nu}}
is an integral rational function of degree $\nu$ in $x$\footnote{The role of these generalized binomial coefficients in the expansion of powers of the binomial is a matter for analysis, not for us here.}. The coefficient of $x^\nu$ is nonzero, so $x^\nu$ can in turn be expressed in terms of $B_\nu^{(x)}$ and lower powers of $x$. Thus any integral function $f(x)$ of degree $n$ in $x$ can also be expressed as a linear combination of $B_0^{(x)},B_1^{(x)}\ldots B_n^{(x)}$ in the form
\Weq{e-1-9-4}{4}{f(x)=M_0B_0^{(x)}+M_1B_1^{(x)}+\cdots+M_nB_n^{(x)},}
where $M_0,M_1\ldots M_n$ are constants, and the function $f(x)$ is determined once these constants are determined.

Let $f(0),f(1),f(2)\ldots f(n)$ now be given, as we have assumed. Since by \Go{\Here-e-1-9-3}{(3)} $B_\nu^{(x)}$ always vanishes when $x$ has one of the values $0,1,2,\ldots\nu-1$, we get from \Go{\Here-e-1-9-4}{(4)} the following linear equations for the unknowns $M$:
\Weq{e-1-9-5}{5}{\begin{aligned}
f(0)&=M_0B_0^{(0)}\\
f(1)&=M_0B_0^{(1)}+M_1B_1^{(1)}\\
f(2)&=M_0B_0^{(2)}+M_1B_1^{(2)}+M_2B_2^{(2)}\\
 &\quad\cdots\\
f(n)&=M_0B_0^{(n)}+M_1B_1^{(n)}+M_2B_2^{(n)}+\cdots+M_nB_n^{(n)}.
\end{aligned}}

We now have to solve these equations for $M_0,M_1\ldots M_n$, which is very easy with the help of the final equations \Go{\Here-e-1-8-8}{(8) of the preceding section}. Indeed, the first equation in \Go{\Here-e-1-9-5}{(5)} gives directly
\Weq{e-1-9-6}{6}{M_0=f(0).}

\NFolio{1}{46}Multiplying the first equation in \Go{\Here-e-1-9-5}{(5)} by $B_0^{(1)}$ and the second by $-B_1^{(1)}$, then adding, we get by the system of formulas just mentioned (applied to $n=1$)
\[-M_1=B_0^{(1)}f(0)-B_1^{(1)}f(1).\]
More generally, multiplying the first $\nu+1$ equations\Sic{1x7} in \Go{\Here-e-1-9-5}{(5)} in turn by $B_0^{(\nu)}$, $-B_1^{(\nu)}$, $+B_2^{(\nu)}\cdots\pm B_\nu^{(\nu)}$ and adding, we get
\Weq{}{7}{\pm M_\nu=B_0^{(\nu)}f(0)-B_1^{(\nu)}f(1)+B_2^{(\nu)}f(2)\cdots\pm B_\nu^{(\nu)}f(\nu),}
which by \Go{\Here-e-1-9-4}{(4)} determines the function $f(x)$\Sic{1x6} and solves the problem. It is clear that as long as we make no special assumption about the values $f(0),f(1)\ldots f(n)$, any integral rational function of $x$ can be represented in this form.

\WSec{1}{10}{Solution of the interpolation problem by differences.}{Solution of the interpolation problem by differences.}
The definition of the integral rational function $B_\nu^{(x)}$
\Weq{}{1}{B_\nu^{(x)}=\frac{x\cdot(x-1)\ldots(x-\nu+1)}{1\cdot2\cdot3\ldots\nu}}
gives the relation already proved for the special case of a positive integer $x$:
\Weq{e-1-10-2}{2}{B_\nu^{(x+1)}=B_\nu^{(x)}+B_{\nu-1}^{(x)},\qquad B_0^{(x+1)}=B_0^{(x)}=1.}
This gives us a way to find the coefficients $M_0,M_1\ldots M_n$ that is much more convenient for practical calculation than using the formulas from the preceding section.

Indeed, by formulas \Go{\Here-e-1-9-4}{(4)} and \Go{\Here-e-1-9-6}{(6) of \S~9},
\Weq{e-1-10-3}{3}{f(x)=f(0)+M_1B_1^{(x)}+M_2B_2^{(x)}+\cdots+M_nB_n^{(x)}.}
If we replace $x$ by $x+1$ here and form the difference
\Weq{}{4}{\Delta_x=f(x+1)-f(x),}
then by \Go{\Here-e-1-10-2}{(2)} we get
\Weq{e-1-10-5}{5}{\Delta_x=M_1+M_2B_1^{(x)}+M_3B_2^{(x)}+\cdots+M_nB_{n-1}^{(x)},}
from which it follows (since \Go{\Here-e-1-10-5}{(5)} is an equation of the same kind as \Go{\Here-e-1-10-3}{(3)}, only with $n-1$ in place of $n$) that
\NFolio{1}{47}\[M_1=\Delta_0=f(1)-f(0).\]

If we set
\Weq{}{6}{\begin{aligned}
\Delta_{x+1}-\Delta_x&=\Delta_x' \\
\Delta_{x+1}'-\Delta_x'&=\Delta_x'' \\
 &\cdots \\
\Delta_{x+1}^{(n-2)}-\Delta_x^{(n-2)}&=\Delta_x^{(n-1)},
\end{aligned}}
we have accordingly
\[M_0=f(0),\quad M_1=\Delta_0,\quad M_2=\Delta_0'\ldots M_n=\Delta_0^{(n-1)},\]
and formula \Go{\Here-e-1-10-3}{(3)} gives
\Weq{e-1-10-7}{7}{f(x)=f(0)+\Delta_0B_1^{(x)}+\Delta_0'B_2^{(x)}+\cdots+\Delta_0^{(n-1)}B_n^{(x)}.}
The functions $\Delta_x,\Delta_x',\Delta_x''\ldots$ can likewise be expressed as follows:
\Weq{}{8}{\begin{aligned}
\Delta_x&=\Delta_0+\Delta_0'B_1^{(x)}+\cdots+\Delta_0^{(n-1)}B_{n-1}^{(x)} \\
\Delta_x'&=\Delta_0'+\Delta_0''B_1^{(x)}+\cdots+\Delta_0^{(n-1)}B_{n-2}^{(x)} \\
 &\cdots.
\end{aligned}}

The $\Delta_x,\Br \Delta_x',\Br \Delta_x''\ldots\Delta_x^{(n-1)}$ are integral rational functions of degrees $n-1,n-2,\ldots 0$, the last of them therefore constant. To express them all, we need only the values $f(0),\Br \Delta_0,\Br \Delta_0',\Br \Delta_0''\ldots\Delta_0^{(n-1)}$, which are easiest to calculate by setting up a table that, for example, for $n=3$ would look like this:
\[\begin{array}{c|c|c|c}
f(0)&\Delta_0&\Delta_0'&\Delta_0''\\
f(1)&\Delta_1&\Delta_1'&\\
f(2)&\Delta_2&&\\
f(3)&&&
\end{array}\]
Once $f(0),f(1),\ldots$ are given, the table is filled in by simple subtractions.

\WSec{1}{11}{Arithmetic sequences of higher order.}{Arithmetic sequences of higher order.}
The preceding discussion is the basis for the theory of arithmetic sequences of higher order.

We denote by
\Weq{e-1-11-1}{1}{u_0,u_1,u_2,u_3\ldots}
an arbitrary infinite sequence of quantities, and by
\Weq{}{2}{\Folio{1}{48}\Delta_0=u_1-u_0,
\Delta_1=u_2-u_1,
\Delta_2=u_3-u_2\ldots}
the sequence of its differences, by
\Weq{}{3}{\Delta'_0=\Delta_1-\Delta_0,
\Delta'_1=\Delta_2-\Delta_1\ldots}
the sequence of its second differences, and so on.

It is clear that sequence \Go{\Here-e-1-11-1}{(1)} is \emph{completely determined} if its first term and the sequence of its first differences are given, for
\[\begin{gathered}
u_1=u_0+\Delta_0,\quad u_2=u_0+\Delta_0+\Delta_1\ldots, \\
u_m=u_0+\Delta_0+\Delta_1+\cdots+\Delta_{m-1}.
\end{gathered}\]

Likewise, sequence \Go{\Here-e-1-11-1}{(1)} is completely determined if its first two terms and the sequence of its second differences are given, and so on. Sequence \Go{\Here-e-1-11-1}{(1)} is \emph{called an arithmetic sequence of order $n$ if the sequence of its $n$th differences is constant}, so that the sequence of its $(n+1)$th differences consists entirely of zeros.

We get an arithmetic sequence of order $n$ if we take an integral function $f(x)$ of degree $n$ and substitute the numbers $0,1,2,3\ldots$ for $x$.

For if we set
\[\begin{aligned}
\Delta_x&=f(x+1)-f(x) \\
\Delta'_x&=\Delta_{(x+1)}-\Delta_x \\
 &\cdots \\
\Delta_x^{(n-1)}&=\Delta_{(x+1)}^{(n-2)}-\Delta_x^{(n-2)},
\end{aligned}\]
then $\Delta_x$ is of degree $(n-1)$ and $\Delta'_x$ of degree $(n-2)$ in $x$, so that $\Delta_x^{(n-1)}$ is constant.

Now if
\[u_0,u_1,u_2\ldots\]
is an arithmetic sequence of order $n$, the whole sequence is completely determined once the $n$ values $u_0,u_1,u_2\ldots u_{n-1}$ and the constant $n$th difference are given. But this last is determined if the $(n+1)$th term $u_n$ is given as well. We can therefore state the theorem:

\emph{An arithmetic sequence of order $n$ is completely determined once its first $n+1$ terms are given.}

Now since a function $f(x)$ of degree $n$ is likewise completely determined by the arbitrarily given values
\[f(0),f(1),f(2)\ldots f(n),\]
\NFolio{1}{49}it follows \emph{that all arithmetic sequences of order $n$ are generated from integral rational functions $f(x)$ of degree $n$ by substituting the sequence of natural numbers for $x$}.

The expression for the general term is then given by formula \Go{\Here-e-1-10-7}{(7) of the preceding section}.

The sums of the first $m+1$ terms of an arithmetic sequence of order $n$,
\[s_m=u_0+u_1+\cdots+u_m,\]
form an arithmetic sequence of order $(n+1)$, since their first differences
\[s_{m+1}-s_m=u_{m+1}\]
form an arithmetic sequence of order $n$.

Thus we can use formula \Go{\Here-e-1-10-7}{(7) of \S~10} to find the sum $s_m$ in general if we take $s_0,s_1\ldots s_{n+1}$ as known.

To find the generating function $F(x)$ of $s_m$ when $f(x)$ is the generating function of $u_m$, we set
\[\begin{aligned}
F(0)&=f(0) \\
F(1)&=f(0)+f(1) \\
F(2)&=f(0)+f(1)+f(2) \\
 &\cdots
\end{aligned}\]
and then use formula \Go{\Here-e-1-10-7}{(7) of \S~10},
\[F(x)=F(0)+D_0B_1^{(x)}+D'_0B_2^{(x)}+\cdots,\]
with
\[\begin{aligned}
D_0&=F(1)-F(0)=f(1),&
D'_0&=f(2)-f(1)=\Delta_1,\\
D_1&=F(2)-F(1)=f(2),&
D'_1&=f(3)-f(2)=\Delta_2,\\
D_2&=F(3)-F(2)=f(3),&
D''_0&=\Delta_2-\Delta_1=\Delta'_1\\
 &\cdots&&\cdots.
\end{aligned}\]
This gives
\Weq{}{4}{F(x)=f(0)+f(1)B_1^{(x)}+\Delta_1B_2^{(x)}+\Delta'_1B_3^{(x)}+\cdots.}

If we take, for example, $f(x)=x^2$, then $F(m)$ gives us the sum of the first $m$ squares. We have
\[\Delta_x=2x+1,\qquad \Delta'_x=2,\]
and so
\[\Folio{1}{50}\begin{aligned}
F(x)&=x+3\frac{x(x-1)}{1\cdot2}+2\frac{x(x-1)(x-2)}{1\cdot2\cdot3} \\
 &=\frac{x(x+1)(2x+1)}{6}.
\end{aligned}\]

For $f(x)=x^3$, the same calculation gives
\[F(x)=\left(\frac{x(x+1)}{2}\right)^2.\]

So the sum of the first $m$ cubes is the square of the $m$th triangular number.

\WSec{1}{12}{The multinomial theorem.}{The multinomial theorem.}
In \Go{\Here-s-1-8}{\S~8} the binomial theorem was put in the form
\Weq{e-1-12-1}{1}{(x+y)^n=\Pi(n)\sum\limits^{\alpha,\beta}\frac{x^\alpha y^\beta}{\Pi(\alpha)\Pi(\beta)},}
in which the sum runs over all combinations of two numbers $\alpha,\beta$ that are both nonnegative and satisfy the condition
\Weq{}{2}{\alpha+\beta=n.}

This form allows us to generalize to the $n$th power of a polynomial, first by induction:
\Weq{e-1-12-3}{3}{(x+y+z+\cdots)^n=\Pi(n)\sum\limits^{\alpha,\beta,\gamma\ldots}
\frac{x^\alpha y^\beta z^\gamma\ldots}{\Pi(\alpha)\Pi(\beta)\Pi(\gamma)\ldots},}
where $\alpha,\beta,\gamma\ldots$ run through all positive or zero integer values that satisfy the condition
\Weq{e-1-12-4}{4}{\alpha+\beta+\gamma+\cdots=n.}
To prove that this formula holds in general, however, suppose it has been proved for a polynomial with one fewer term, as indeed it has when the polynomial has only two terms.

We then set
\Weq{}{5}{u=y+z+\cdots}
and apply formula \Go{\Here-e-1-12-1}{(1)} to $(x+u)$, which gives
\Weq{e-1-12-6}{6}{\Folio{1}{51}(x+y+z+\cdots)^n=\Pi(n)\sum\limits^{\alpha,\nu}\frac{x^\alpha u^\nu}{\Pi(\alpha)\Pi(\nu)}}
with the restriction
\Weq{e-1-12-7}{7}{\alpha+\nu=n.}

But by our assumption we have already proved
\Weq{}{8}{u^\nu=\Pi(\nu)\sum\limits^{\beta,\gamma\ldots}
\frac{y^\beta z^\gamma\ldots}{\Pi(\beta)\Pi(\gamma)\ldots}}
with
\Weq{}{9}{\beta+\gamma+\cdots=\nu.}
Substituting this in \Go{\Here-e-1-12-6}{(6)} gives formula \Go{\Here-e-1-12-3}{(3)} at once, and \Go{\Here-e-1-12-7}{(7)} becomes \Go{\Here-e-1-12-4}{(4)}.

The coefficients
\Weq{}{10}{P_{\alpha,\beta,\gamma\ldots}^{(n)}=\frac{\Pi(n)}{\Pi(\alpha)\Pi(\beta)\Pi(\gamma)\ldots},}
which are integers by the way they arise, are called the \emph{multinomial coefficients}.

For example, for the third power of a trinomial we get
\Weq{}{11}{\begin{aligned}
 (x+y+z)^3={}&x^3+y^3+z^3+3x^2y+3xy^2 \\
 &+3x^2z+3xz^2+3y^2z+3yz^2+6xyz.
\end{aligned}}

\WSec{1}{13}{Derived functions.}{Derived functions.}
Let
\Weq{e-1-13-1}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
be an integral rational function of order $n$.

If we replace $x$ in it by a binomial $x+y$, we can apply the binomial theorem to each term and arrange the result in descending or ascending powers of $x$ or of $y$. We will arrange it in ascending powers of $y$. The highest power of $y$ that occurs is the $n$th, and the coefficient of the zeroth power of $y$ is the function $f(x)$ itself, as we can see by setting $y=0$. So we denote the other coefficients by
\[f'(x),\qquad \frac{f''(x)}{\Pi(2)},\qquad \frac{f'''(x)}{\Pi(3)}\ldots\]
and write
\Weq{e-1-13-2}{2}{\Folio{1}{52}\begin{aligned}
f(x+y)&=f(x)+yf'(x)+\frac{y^2}{1\cdot2}f''(x)+\cdots \\
 &=\sum\limits_{0,\,n}^{\nu}\frac{y^\nu}{\Pi(\nu)}\,f^{(\nu)}(x).
\end{aligned}}

The functions $f'(x),f''(x),f'''(x)\ldots$ are called the \emph{first, second, third, \ldots{} derivatives or derived functions of $f(x)$}. They are integral functions of $x$, and the degree of $f^{(\nu)}(x)$ cannot exceed $n-\nu$, since in no term does the sum of the exponents of $x$ and $y$ exceed the degree $n$.

The first derivative, which is thus \emph{the coefficient of the first power of $y$ in the expansion of $f(x+y)$ in ascending powers of} $y$, is found by applying the binomial theorem to \Go{\Here-e-1-13-1}{(1)}:
\Weq{e-1-13-3}{3}{f'(x)=na_0x^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots.}

The main theorem about derived functions follows from \Go{\Here-e-1-13-2}{(2)} by replacing $x$ by $x+z$ or $y$ by $y+z$:
\Weq{e-1-13-4}{4}{f(x+y+z)=\sum\limits_{0,\,n}^{\nu}\frac{y^\nu}{\Pi(\nu)}f^{(\nu)}(x+z)
 =\sum\limits_{0,\,n}^{\nu}\frac{(y+z)^\nu}{\Pi(\nu)}f^{(\nu)}(x).}

Let $f^{(\nu,\mu)}(x)$ denote the $\mu$th derivative of $f^{(\nu)}(x)$. Then by \Go{\Here-e-1-13-2}{(2)} we have
\Weq{}{5}{f^{(\nu)}(x+z)=\sum\limits_{0,\,n-\nu}^{\mu}\frac{z^\mu}{\Pi(\mu)}f^{(\nu,\mu)}(x),}
and by the binomial theorem we have
\Weq{}{6}{\frac{(y+z)^\nu}{\Pi(\nu)}
 =\sum\limits^{\beta,\gamma}\frac{y^\beta z^\gamma}{\Pi(\beta)\Pi(\gamma)},
\qquad \beta+\gamma=\nu.}

Substituting these expressions in \Go{\Here-e-1-13-4}{(4)} gives
\Weq{}{7}{\sum\limits_{0,\,n}^{\nu}\sum\limits_{0,\,n-\nu}^{\mu}
\frac{y^\nu z^\mu}{\Pi(\nu)\Pi(\mu)}f^{(\nu,\mu)}(x)
 =
\sum\limits^{\beta,\gamma}
\frac{y^\beta z^\gamma}{\Pi(\beta)\Pi(\gamma)}f^{(\beta+\gamma)}(x).}

The last sum is to run over all nonnegative numbers $\beta,\gamma$ whose sum does not exceed the degree $n$ of $f(x)$. But the exponents $\nu,\mu$ on the left-hand side run through the same combinations of numbers, and comparing the coefficients of like powers and products gives (by \Go{\Here-s-1-1}{\S~1})
\Weq{e-1-13-8}{8}{f^{(\nu,\mu)}(x)=f^{(\nu+\mu)}(x),}
and hence the theorem:

\NFolio{1}{53}\emph{The $\mu$th derivative of the $\nu$th derivative is the $(\nu+\mu)$th derivative of the original function.}

So we get all the higher derivatives by taking the first derivative of each preceding one according to rule \Go{\Here-e-1-13-3}{(3)}:
\Weq{e-1-13-9}{9}{\begin{aligned}
f(x)&=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+a_3x^{n-3}+\cdots\\
f'(x)&=na_0x^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots\\
f''(x)&=n(n-1)a_0x^{n-2}+(n-1)(n-2)a_1x^{n-3}+\cdots\\
 &\cdots.
\end{aligned}}

These derivatives take a somewhat simpler form in a different notation, one that is in frequent use and almost indispensable for certain purposes. We will take it up next.

Since the coefficients $a_0,a_1\ldots a_n$ are unspecified, there is obviously no restriction in writing an integral rational function of degree $n$ as
\Weq{}{10}{f(x)=a_0x^n+B_1^{(n)}a_1x^{n-1}+B_2^{(n)}a_2x^{n-2}+\cdots+a_n,}
or, in full, as
\Weq{}{11}{f(x)=a_0x^n+na_1x^{n-1}+\frac{n(n-1)}{1\cdot2}a_2x^{n-2}+\cdots.}
When a function $f(x)$ is represented this way, we will say it is ``\emph{written with the binomial coefficients}''.

Formulas \Go{\Here-e-1-13-9}{(9)} already show a greater uniformity in this notation, and now read
\Weq{}{12}{\begin{gathered}
f(x)=a_0x^n+na_1x^{n-1}+\frac{n(n-1)}{1\cdot2}a_2x^{n-2}+\cdots \\
\frac{1}{n}f'(x) \\
 =a_0x^{n-1}+(n-1)a_1x^{n-2}+\frac{(n-1)(n-2)}{1\cdot2}a_2x^{n-3}+\cdots \\
\frac{1}{n(n-1)}f''(x) \\
 =a_0x^{n-2}+(n-2)a_1x^{n-3}+\frac{(n-2)(n-3)}{1\cdot2}a_2x^{n-4}+\cdots \\
\cdots\cdots\cdots\cdots\cdots,
\end{gathered}}
with the right-hand sides all written with the binomial coefficients as well. We will see further uses of this notation later, but we should point out even here that the choice of one representation or the other
\NFolio{1}{54}is not quite immaterial after all, and that the first is often preferable. Especially when the coefficients are numbers and their number-theoretic behavior matters, we must not overlook the fact that the binomial coefficients introduce a numerical element foreign to the matter at hand. The fact that Gauss uses the notation with the binomial coefficients in the theory of quadratic forms (in the Disq. ar.), writing the quadratic forms as $ax^2+2bxy+cy^2$, and that this notation has come into general use, has led in number theory to an unnecessary and very regrettable complication.

\WSec{1}{14}{Derivative of a product.}{Derivative of a product.}
The derived functions we have been considering are none other than the differential quotients familiar from differential calculus. But here, where we are dealing with integral rational functions, we have arrived at the concept without using infinitesimal calculus, from the coefficients of the powers of $y$ in the expansion of the function $f(x+y)$. If we denote the $\nu$th derivative of $f(x)$ by $D_\nu f$, then by \Go{\Here-e-1-13-2}{(2), \S~13},
\Weq{e-1-14-1}{1}{f(x+y)=f(x)+yD_1f+\frac{y^2}{1\cdot2}D_2f+\frac{y^3}{1\cdot2\cdot3}D_3f+\cdots.}
From this we get at once the two basic principles expressed in the formulas
\Weq{e-1-14-2}{2}{D_\nu(Cf)=C D_\nu f,}
\Weq{}{3}{\Tight D_\nu(f+\varphi)=D_\nu f+D_\nu\varphi,}
where $C$ is a constant and $\varphi$ a second integral rational function of $x$.

A generalization of formula \Go{\Here-e-1-14-2}{(2)} gives expressions for the derivatives of the product $f\varphi$. If, using \Go{\Here-e-1-14-1}{(1)}, we write for short
\Weq{e-1-14-4}{4}{\begin{aligned}
f(x+y)&=u_0+yu_1+y^2u_2+\cdots y^nu_n \\
\varphi(x+y)&=v_0+yv_1+y^2v_2+\cdots y^mv_m,
\end{aligned}}
so that
\Weq{}{5}{u_\nu=\frac{D_\nu f}{\Pi(\nu)},\qquad
v_\nu=\frac{D_\nu\varphi}{\Pi(\nu)},}
\NFolio{1}{55}then multiplying the two formulas \Go{\Here-e-1-14-4}{(4)} and picking out the coefficient of $y^\nu$ in the product gives
\Weq{}{6}{\frac{D_\nu(f\varphi)}{\Pi(\nu)}
 =u_\nu v_0+u_{\nu-1}v_1+u_{\nu-2}v_2+\cdots u_0v_\nu,}
or
\Weq{e-1-14-7}{7}{D_\nu(f\varphi)=\varphi D_\nu f+B_1^{(\nu)}D_{\nu-1}fD_1\varphi
 +B_2^{(\nu)}D_{\nu-2}fD_2\varphi+\cdots,}
where $B_1^{(\nu)},B_2^{(\nu)}\ldots$ are the binomial coefficients. In much the same way, we can use the multinomial coefficients to form the derivatives of a product of more than two factors.

We will use this to form the \emph{first derivative}, which we now denote by $D$ instead of $D_1$, for a product of $n$ factors.

For two factors, \Go{\Here-e-1-14-7}{(7)} gives
\[\begin{aligned}
D(f\varphi)&=\varphi Df+fD\varphi \\
 &=\varphi f'(x)+f\varphi'(x),
\end{aligned}\]
and in general, if we denote the factors by $u_1,u_2\ldots u_n$ and their derivatives by $u'_1,u'_2\ldots u'_n$, we have
\Weq{}{8}{\begin{gathered}
D(u_1u_2\ldots u_n) \\
 =u'_1u_2\ldots u_n+u_1u'_2\ldots u_n+\cdots+u_1u_2\ldots u'_n,
\end{gathered}}
or, more briefly,
\[\frac{D(u_1u_2\ldots u_n)}{u_1u_2\ldots u_n}
 =\sum \frac{D u_\nu}{u_\nu}.\]

Thus if we consider a product of linear factors
\Weq{}{9}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n),}
we find, since the first derivatives of $x-\alpha_1$, $x-\alpha_2,\ldots x-\alpha_n$ are all equal to $1$, that
\Weq{}{10}{\begin{aligned}
f'(x)&=(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_n) \\
 &\quad +(x-\alpha_1)(x-\alpha_3)\ldots(x-\alpha_n) \\
 &\quad\cdots \\
 &\quad +(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{n-1}),
\end{aligned}}
which can also be written as
\Weq{e-1-14-11}{11}{f'(x)=\frac{f(x)}{x-\alpha_1}+\frac{f(x)}{x-\alpha_2}+\cdots+\frac{f(x)}{x-\alpha_n}.}

A very important result follows when we set $x$ equal to one of the values $\alpha_1,\alpha_2\ldots\alpha_n$, namely
\Weq{}{12}{\Folio{1}{56}\begin{aligned}
f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n) \\
f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n) \\
 &\cdots \\
f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1}).
\end{aligned}}

\WSec{1}{15}{Integral functions of several variables: forms.}{Integral functions of several variables: forms.}
So far we have dealt chiefly with integral rational functions of one variable, but we cannot always confine ourselves to these, and in fact we have already used functions of several variables. By an integral rational function $F(x,y,z,\ldots)$ of degree $n$ in several variables we mean a sum of terms
\[\sum A_{\alpha,\beta,\gamma\ldots}x^\alpha y^\beta z^\gamma\ldots,\]
where $\alpha,\beta,\gamma\ldots$ are nonnegative integer exponents whose sum $\alpha+\beta+\gamma+\cdots$ does not exceed the value $n$ and actually reaches it in at least one term. The degree is thus determined by the greatest value that the sum $\alpha+\beta+\gamma+\cdots$ takes.

If the sum of the exponents $\alpha+\beta+\gamma+\cdots$ has \emph{the same} value in all terms, the function is called \emph{homogeneous}.

A fundamental property of \emph{homogeneous functions of degree $n$ is that multiplying all the variables by the same factor has the same effect as multiplying the function by the $n$th power of that factor}; in symbols, with $t$ denoting an arbitrary variable,
\Weq{e-1-15-1}{1}{F(tx,ty,tz\ldots)=t^nF(x,y,z\ldots).}
For if we replace the variables in the product $x^\alpha y^\beta z^\gamma\ldots$ by $tx,ty,tz,\ldots$, it acquires the factor
\[t^{\alpha+\beta+\gamma+\cdots}.\]
If $\alpha+\beta+\gamma+\cdots$ has the same value $n$ in all the terms, we can take the factor $t^n$ outside the sum. But if the sum $\alpha+\beta+\gamma+\cdots$ has different values in the individual terms, no such common factor can be taken out, at least
\NFolio{1}{57}not without leaving \emph{different} powers of $t$ in the individual terms.

By increasing the number of variables, we can turn any nonhomogeneous function into a homogeneous one of the same degree. For if $m-1$ is the number of variables in a nonhomogeneous function of the $n^{\text{th}}$ degree, we set
\[x=\frac{x_1}{x_m},\qquad y=\frac{x_2}{x_m},\qquad z=\frac{x_3}{x_m}\cdots\]
and find that
\[x_m^n F\!\left(\frac{x_1}{x_m},\ \frac{x_2}{x_m},\ \frac{x_3}{x_m}\cdots\right)\]
is a homogeneous integral function of degree $n$ in the variables $x_1,x_2\ldots x_m$, which we denote by
\[\Phi(x_1,x_2\ldots x_m).\]

It is sometimes convenient to write homogeneous functions of several variables \emph{with the multinomial coefficients}.

We therefore set
\Weq{e-1-15-2}{2}{\begin{aligned}
 &\Phi(x_1,x_2\ldots x_m) \\
 &\quad=\sum\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
A_{\alpha_1,\alpha_2\ldots\alpha_m}
x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m},
\end{aligned}}
where the sum runs over all nonnegative numbers satisfying the condition
\Weq{e-1-15-3}{3}{\alpha_1+\alpha_2+\cdots+\alpha_m=n.}
Without the restriction \Go{\Here-e-1-15-3}{(3)}, this notation can also be used for nonhomogeneous functions.

But the homogeneous function can also be written as follows:
\Weq{e-1-15-4}{4}{\Phi(x_1,x_2\ldots x_m)=
\sum A_{\nu_1,\nu_2\ldots\nu_n}x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n},}
where each of the indices $\nu_1,\nu_2\ldots\nu_n$ runs independently of the others through the values $1,2\ldots m$. The sum \Go{\Here-e-1-15-4}{(4)} thus consists of $m^n$ terms, but they are not all distinct. For the product $x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n}$ stays the same when the indices $\nu_1,\nu_2\ldots\nu_n$ are permuted arbitrarily among themselves. Now the number of permutations of $n$ elements is $\Pi(n)$. If there are groups of $\alpha_1,\alpha_2\ldots$ equal elements among them, the number of permutations is reduced to
\[\Folio{1}{58}\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots},\]
so that in \Go{\Here-e-1-15-4}{(4)} any product $x_1^{\alpha_1}x_2^{\alpha_2}\ldots$ occurs exactly
\[\frac{\Pi(n)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots}\]
times. If we also stipulate that $A_{\nu_1,\nu_2\ldots\nu_n}$ is not to change when the indices are permuted arbitrarily, then notations \Go{\Here-e-1-15-2}{(2)} and \Go{\Here-e-1-15-4}{(4)} are seen to be identical if, on collecting equal factors, we set
\[x_{\nu_1}x_{\nu_2}\ldots x_{\nu_n}=x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m}\]
and
\[A_{\nu_1,\nu_2\ldots\nu_n}=A_{\alpha_1,\alpha_2\ldots\alpha_m}.\]

Let $(m,n)$ denote the number of terms in the function $\Phi$ [as in \Go{\Here-e-1-15-2}{(2)}]. By counting first the terms that have the factor $x_1$ and then the remaining terms, which form a homogeneous function of order $n$ in the remaining $m-1$ variables, we find the recurrence formula
\Weq{}{5}{(m,n)=(m,n-1)+(m-1,n),}
which we can use to verify by complete induction the expression
\Weq{}{6}{(m,n)=\frac{m(m+1)\ldots(m+n-1)}{1\cdot2\ldots n}
 =\frac{\Pi(m+n-1)}{\Pi(n)\Pi(m-1)}.}

Homogeneous integral functions are also called \emph{forms}. According to the number of variables, we distinguish \emph{unary} forms (simple powers), \Example{13}\emph{binary, ternary, and quaternary forms}. It is binary forms that particularly interest us here: their theory is essentially identical to the theory of integral rational functions of one variable. We get back from binary forms to these functions by treating one of the homogeneous variables as constant, for example by giving it the value $1$.

\NextFolio{1}{59}\WSec{1}{16}{The derivatives of functions of several variables.}{The derivatives of functions of several variables.}
In \Go{\Here-s-1-13}{\S~13} we defined the derived functions of an integral rational function of \emph{one} variable. The concept carries over directly to functions of several variables by taking derivatives with respect to each variable on its own, as if it were the only one. For example, if we set, as in \Go{\Here-s-1-15}{\S~15},
\Weq{}{1}{F(x,y,z\ldots)=\sum A_{\alpha,\beta,\gamma\ldots}x^\alpha y^\beta z^\gamma\ldots,}
then the first derivative with respect to $x$ is
\Weq{}{2}{F'(x)=\sum \alpha A_{\alpha,\beta,\gamma\ldots}x^{\alpha-1}y^\beta z^\gamma\ldots,}
or with respect to $y$ it is
\Weq{}{3}{F'(y)=\sum \beta A_{\alpha,\beta,\gamma\ldots}x^\alpha y^{\beta-1}z^\gamma\ldots,}
and so on. We can apply the same rules to these functions to take derivatives with respect to the different variables again, and so get the higher derivatives.

To make the results easier to survey, let $\Phi(x_1,x_2\ldots x_m)$ be an integral rational function of order $n$ in the $m$ variables $x_1,x_2\ldots x_m$. We replace these variables by the binomials
\[x_1+\xi_1,\quad x_2+\xi_2,\ldots,\quad x_m+\xi_m,\]
and in every term of the function
\[\Phi(x_1+\xi_1,x_2+\xi_2,\ldots x_m+\xi_m)=\Phi(x+\xi)\]
we carry out the multiplication
\[(x_1+\xi_1)^{\mu_1}(x_2+\xi_2)^{\mu_2}\ldots(x_m+\xi_m)^{\mu_m}\]
to get the expansion in powers of $\xi_1,\xi_2\ldots\xi_m$. Collecting like powers and products of the variables $\xi$ into a single term in each case, we express $\Phi(x+\xi)$ in the notation of \Go{\Here-e-1-15-2}{(2), \S~15}, in what differential calculus calls the Taylor expansion:
\Weq{e-1-16-4}{4}{\Phi(x+\xi)=\sum
\frac{\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi .}

The coefficients, which we denote by
\[D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi,\]
are functions of the variables $x$, and are called, when
\NFolio{1}{60}$\alpha_1+\alpha_2+\ldots+\alpha_m=\nu$, the \emph{derivatives of order $\nu$ of the function $\Phi$}.

They are also written as follows, in the notation usual in differential calculus:
\Weq{}{5}{D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi
 =
\frac{\partial^\nu\Phi}{\partial x_1^{\alpha_1}\partial x_2^{\alpha_2}\ldots\partial x_m^{\alpha_m}}.}

The rule for forming the derivatives can be summed up in the following theorems; for brevity we leave out the indices on the symbol $D$.

I. \emph{If $C$ is a constant, then}
\[D(C\Phi)=CD\Phi.\]

II. \emph{If $\Phi$ and $\Psi$ are any two functions, then}
\[D(\Phi+\Psi)=D\Phi+D\Psi.\]
Both follow directly from \Go{\Here-e-1-16-4}{(4)}.

Thus we can easily form the derivatives in general if we know them for the special case in which $\Phi$ is a product of powers, that is, if we know
\[D_{\alpha_1,\alpha_2\ldots\alpha_m}(x_1^{\mu_1}x_2^{\mu_2}\ldots x_m^{\mu_m}),\]
where the $\mu$ are arbitrary nonnegative exponents.

Now
\[(x_1+\xi_1)^{\mu_1}
 =\sum\limits^{\alpha_1}\frac{\Pi(\mu_1)}{\Pi(\alpha_1)\Pi(\mu_1-\alpha_1)}
\xi_1^{\alpha_1}x_1^{\mu_1-\alpha_1},\]
and consequently
\Weq{e-1-16-6}{6}{\begin{aligned}
&(x_1+\xi_1)^{\mu_1}\ldots(x_m+\xi_m)^{\mu_m}\\
&=\sum\limits^{\alpha_1\ldots\alpha_m}
\frac{\Pi(\mu_1)\ldots\Pi(\mu_m)x_1^{\mu_1-\alpha_1}\ldots x_m^{\mu_m-\alpha_m}}{\Pi(\mu_1-\alpha_1)\ldots\Pi(\mu_m-\alpha_m)\Pi(\alpha_1)\ldots\Pi(\alpha_m)}  \xi_1^{\alpha_1}\ldots\xi_m^{\alpha_m}.
\end{aligned}}
Comparing \Go{\Here-e-1-16-4}{(4)} and \Go{\Here-e-1-16-6}{(6)} therefore gives
\Weq{e-1-16-7}{7}{\begin{aligned}
&D_{\alpha_1\ldots\alpha_m}(x_1^{\mu_1}\ldots x_m^{\mu_m})\\
&\quad =
\frac{\Pi(\mu_1)\ldots\Pi(\mu_m)}{\Pi(\mu_1-\alpha_1)\ldots\Pi(\mu_m-\alpha_m)}
x_1^{\mu_1-\alpha_1}\ldots x_m^{\mu_m-\alpha_m}
\end{aligned}}
as long as $\alpha_1\leqq\mu_1\ldots\Br \alpha_m\leqq\mu_m$. On the other hand,
\Weq{e-1-16-8}{8}{D_{\alpha_1\ldots\alpha_m}(x_1^{\mu_1}\ldots x_m^{\mu_m})=0,}
whenever one of the indices $\alpha$ is greater than the corresponding exponent $\mu$.

\NFolio{1}{61}Now let $\beta_1,\beta_2\ldots\beta_m$ denote a second system of indices, and take the derivative $D_{\beta_1,\beta_2\ldots\beta_m}$ of the function \Go{\Here-e-1-16-7}{(7)}. Applying the same formulas \Go{\Here-e-1-16-7}{(7)} and \Go{\Here-e-1-16-8}{(8)} once more gives
\Weq{}{9}{D_{\beta_1\ldots\beta_m}D_{\alpha_1\ldots\alpha_m}  (x_1^{\mu_1}\ldots x_m^{\mu_m})  =  D_{\beta_1+\alpha_1\ldots\beta_m+\alpha_m}  (x_1^{\mu_1}\ldots x_m^{\mu_m}),}
and by II it follows that the theorem
\[\text{III.}\qquad D_{\beta_1,\ldots\beta_m}D_{\alpha_1,\ldots\alpha_m}\Phi=D_{\beta_1+\alpha_1,\ldots\beta_m+\alpha_m}\Phi\]
holds in general. This is a generalization of theorem \Go{\Here-e-1-13-8}{(8), \S~13}, and so the higher derivatives can be formed by repeatedly differentiating the lower ones.

For the first derivatives of a function $\Phi$,
\[D_{1,0\ldots0}\Phi,\quad D_{0,1\ldots0}\Phi,\ldots D_{0,0\ldots1}\Phi,\]
we also use the shorter symbols
\[\Phi'(x_1),\quad \Phi'(x_2)\ldots\Phi'(x_m),\]
and likewise for the second derivatives
\[D_{2,0\ldots0},\qquad D_{1,1\ldots0},\ldots\]
we use the symbols
\[\Phi''(x_1,x_1),\quad \Phi''(x_1,x_2)=\Phi''(x_2,x_1),\ldots.\]

This notation can also be generalized and would lead to an expression corresponding to formula \Go{\Here-e-1-15-4}{(4) in \S~15}.

We single out the formulas for quadratic forms because they are so often used. If we set
\Weq{}{10}{\Phi(x)=\sum a_{i,k}x_i x_k,}
where $i,k$ run independently through the numbers $1,2\ldots m$ and $a_{i,k}=a_{k,i}$, then
\Weq{}{11}{\begin{aligned}
\frac{1}{2}\Phi'(x_1)&=a_{1,1}x_1+a_{1,2}x_2+\cdots+a_{1,m}x_m\\
\frac{1}{2}\Phi'(x_2)&=a_{2,1}x_1+a_{2,2}x_2+\cdots+a_{2,m}x_m\\
 &\quad\cdots\\
\frac{1}{2}\Phi'(x_m)&=a_{m,1}x_1+a_{m,2}x_2+\cdots+a_{m,m}x_m,
\end{aligned}}
and we further set
\Weq{e-1-16-12}{12}{\Phi(x,\xi)=\Phi(\xi,x)=\sum \xi_i\Phi'(x_i)=\sum x_i\Phi'(\xi_i).}

Then
\Weq{}{13}{\Phi(x+\xi)=\Phi(x)+\Phi(x,\xi)+\Phi(\xi).}

\NFolio{1}{62}The function $\Phi(x,\xi)$ is called the \emph{polar} of $\Phi$. It is linear and homogeneous both in the $x$ variables and in the $\xi$ variables.

It can be expressed as
\Weq{}{14}{\Phi(x,\xi)=2\sum a_{ik}\xi_i x_k}
and satisfies the condition
\Weq{e-1-16-15}{15}{\Phi(x,x)=2\Phi(x).}

\WSec{1}{17}{Euler's theorem on homogeneous functions.}{Euler’s theorem on homogeneous functions.}
From what we have just worked out, we can easily derive a fundamental theorem about \emph{homogeneous functions}, discovered by Euler and named after him.

We get it most simply from formula \Go{\Here-e-1-16-4}{(4) of the preceding section} by letting $t$ denote an arbitrary variable, setting
\Weq{}{1}{\xi_1=tx_1,\quad \xi_2=tx_2\ldots,\quad \xi_m=tx_m,}
and then applying the fundamental formula \Go{\Here-e-1-15-1}{\S~15 (1)} for homogeneous functions.

This first gives us
\Weq{e-1-17-2}{2}{(1+t)^n\Phi(x)
 =
\sum \frac{(tx_1)^{\alpha_1}(tx_2)^{\alpha_2}\ldots(tx_m)^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi.}

If we apply the binomial theorem to the left-hand side of \Go{\Here-e-1-17-2}{(2)} and then equate the coefficients of like powers of $t$ on the two sides, we get, for each $\nu=1,2\ldots n$,
\Weq{e-1-17-3}{3}{\begin{aligned}
 &\frac{\Pi(n)}{\Pi(n-\nu)}\Phi(x_1,x_2\ldots x_m) \\
 &\quad=\sum\limits^{\alpha}\frac{\Pi(\nu)}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}x_1^{\alpha_1}x_2^{\alpha_2}\ldots x_m^{\alpha_m}D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi,
\end{aligned}}
where the sum runs over all systems of values of the $\alpha$ satisfying the condition
\Weq{e-1-17-4}{4}{\alpha_1+\alpha_2+\cdots+\alpha_m=\nu.}

This form contains the theorem we set out to prove in its full generality. In the special case $\nu=1$ we get the formula
\Weq{e-1-17-5}{5}{\Folio{1}{63}n\Phi(x_1,x_2\ldots x_m)
 =x_1\Phi'(x_1)+x_2\Phi'(x_2)+\cdots x_m\Phi'(x_m),}
of which formula \Go{\Here-e-1-16-15}{(15) of the preceding section} is a special case, and for $\nu=2$ we get
\Weq{e-1-17-6}{6}{n(n-1)\Phi(x_1,x_2\ldots x_m)
 =
\sum\limits^{i,k}x_i x_k\Phi''(x_i,x_k),}
where the sum runs from $i=1$ to $i=m$ and from $k=1$ to $k=m$, so that each term with unequal $i,k$ occurs twice in the sum.

If we set, with the $\alpha$ subject to condition \Go{\Here-e-1-17-4}{(4)},
\Weq{}{7}{\Phi_\nu(x,\xi)= \sum \frac{\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}}{\Pi(\alpha_1)\Pi(\alpha_2)\ldots\Pi(\alpha_m)}
D_{\alpha_1,\alpha_2\ldots\alpha_m}\Phi,\Sic{1x9}}
then by \Go{\Here-e-1-16-4}{(4) of \S~16} we have
\Weq{}{8}{\Phi(x+\xi)=\Phi(x)+\Phi_1(x,\xi)+\Phi_2(x,\xi)+\cdots+\Phi_n(x,\xi).}
Since the left-hand side is unchanged when $x$ and $\xi$ are interchanged, we get the relation
\Weq{}{9}{\Phi_{n-\nu}(x,\xi)=\Phi_\nu(\xi,x),}
and hence in particular
\Weq{}{10}{\Phi_n(x,\xi)=\Phi(\xi).}

The function $\Phi_\nu(x,\xi)$, considered as a function of $x$, is called the $\nu$th polar of the function $\Phi$ for the system of values $\xi$.

Let us specialize formula \Go{\Here-e-1-17-3}{(3)} to the case of a binary form ($m=2$).

We denote the variables by $x,y$ and write for short
\[\Phi(x,y)=u,\qquad D_{h,\nu-h}\Phi=u_h,\]
and from \Go{\Here-e-1-17-3}{(3)}\Sic{1x8} we get
\Weq{}{9}{\frac{\Pi(n)}{\Pi(n-\nu)}u
 =
\sum\limits_{0,\,\nu}^{h}\frac{\Pi(\nu)}{\Pi(h)\Pi(\nu-h)}
u_h x^h y^{\nu-h},}
where $\nu$ can take any value no greater than $n$.

\UnitStart{c-1-2}{1}{Chapter 2. Determinants.}{Volume I, Chapter 2}
\NextFolio{1}{64}\ChapterHead{Second Chapter.}{Determinants.}
\WSec{1}{18}{Permutations of $n$ elements.}{Permutations of n elements.}
We consider a system of $n$ distinct elements of any kind, for example the $n$ digits
\[1,2,3\ldots n.\]
We will denote their collection in this particular order by $\mathfrak A$. The elements of $\mathfrak A$ can be arranged in different ways, for example:
\[2,1,3\ldots n.\]

Passing from one arrangement to another is called a \emph{permutation}.

Let $\Pi(n)$ denote the number of different arrangements, which can depend only on the number $n$ of elements. We have at once $\Pi(1)=1$, $\Pi(2)=2$, and to find the number in general we start with $n-1$ elements and imagine adding an $n$th. In each arrangement of the $n-1$ elements, the $n$th element can now be put in $n$ different places: before the first, between the first and second, between the second and third, and so on, ending after the $(n-1)$th. All the arrangements formed this way are distinct. It follows that
\Weq{}{1}{\Pi(n)=n\Pi(n-1),}
from which complete induction gives
\Weq{}{2}{\Pi(n)=1\cdot2\cdot3\ldots n,}
\NFolio{1}{65}so that the symbol $\Pi(n)$ has the same meaning here as in the first chapter (\Go{\Here-s-1-7}{\S~7}).

We denote any arrangement of the system $\mathfrak A$ by $\mathfrak A'$, or, more explicitly, if $\alpha_1,\alpha_2\ldots\alpha_n$ are the \Example{178}digits $1,2\ldots n$ in some order, we write
\Weq{}{3}{\mathfrak A'=\alpha_1,\alpha_2\ldots\alpha_n.}

There are many different ways to get an arbitrary arrangement from another, that is, to carry out a permutation. Of particular interest to us are those carried out by what are called \Example{166}\emph{transpositions}, that is, by successively interchanging just two elements at a time. By performing several transpositions one after another, we can get from any arrangement, say $\mathfrak A$, to any other $\mathfrak A'$. One way to do this is to interchange first the element $1$ in $\mathfrak A$ with the element in first place in $\mathfrak A'$, that is, with $\alpha_1$ (unless $\alpha_1=1$), then, if $\alpha_2$ is not already $=2$, interchange $2$ and $\alpha_2$, and so on.

For example, to get from $(1,2,3,4)$ to $(4,3,2,1)$, we form the arrangements
\[(1,2,3,4),\qquad (4,2,3,1),\qquad (4,3,2,1).\]

If we denote a transposition simply by the two digits interchanged, so that the interchange of $1$ and $2$ is denoted by $(1,2)$, then here we have carried out the transpositions $(1,4)$, $(2,3)$ in succession.

Notice that we can go from one arrangement to a given other arrangement in infinitely many different ways by successive transpositions. Thus the arrangement $(1,2,3,4)$ is also carried by the transpositions $(1,2)$, $(1,3)$, $(2,4)$, $(1,2)$ into $(4,3,2,1)$.

\WSec{1}{19}{Permutations of the first and second kind.}{Permutations of the first and second kind.}
The $\Pi(n)$ arrangements of $n$ elements can be divided into two kinds by the following criterion.

From the $n$ elements of our system we can form $\frac{n(n-1)}{2}$ pairs and no more. Let us now assign, in a fixed way, $n$ real numerical values $a_1,a_2,\ldots a_n$ to the $n$ elements
\NFolio{1}{66}$1,2,\ldots n$, and form from these values the $\frac{n(n-1)}2$ differences $a_1-a_2$, $a_1-a_3\ldots$, with the smaller index on the minuend. The product of differences
\Weq{}{1}{\begin{aligned}
P=(a_1-a_2)(a_1-a_3)\ldots(a_1-a_n)& \\
 (a_2-a_3)\ldots(a_2-a_n)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_{n-1}-a_n)&
\end{aligned}}
has a nonzero value if $a_1,a_2\ldots a_n$ are distinct numerical values, for example a positive one if we have assumed $a_1>a_2>a_3\ldots>a_n$.

Now if we interchange the indices $1,2,3\ldots n$ in any way, passing, say, from $\mathfrak A$ to $\mathfrak A'$, then $P$ becomes
\Weq{}{2}{\begin{aligned}
P'=(a_{\alpha_1}-a_{\alpha_2})(a_{\alpha_1}-a_{\alpha_3})\ldots(a_{\alpha_1}-a_{\alpha_n})& \\
 (a_{\alpha_2}-a_{\alpha_3})\ldots(a_{\alpha_2}-a_{\alpha_n})& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_{\alpha_{n-1}}-a_{\alpha_n})&.
\end{aligned}}
Apart from sign, this product has the same factors as $P$; that is, $P'$ is either equal or opposite to $P$.

I. \emph{We now count the arrangement $\mathfrak A'$, and hence also the permutation that takes $\mathfrak A$ to $\mathfrak A'$, as being of the first kind if $P$ and $P'$ are equal, and of the second kind if they are opposite, so that $\mathfrak A$ itself belongs to the first kind.}

II. \emph{A single transposition $(h,k)$, in which $h,k$ denote any two of the digits $1,2\ldots n$, changes the sign of both $P$ and $P'$.}

For the factors that contain neither $h$ nor $k$ are unaffected by this transposition. Then in $P$ and $P'$ we have the factor $\pm(a_h-a_k)$ and the pairs of factors $\pm(a_h-a_\nu)(a_k-a_\nu)$, where $\nu$ runs through the numbers $1,2\ldots n$ except for $h,k$. The first factor changes sign under the transposition $(h,k)$, while each pair of factors stays the same. It follows that:

\NFolio{1}{67}III. \emph{Permutations of the first kind are composed of an even number of transpositions, and those of the second kind of an odd number}.

The so-called identity permutation, which leaves $\mathfrak A$ unchanged, therefore belongs to the first kind as well.

One further consequence is this: however different the paths we take in deriving $\mathfrak A'$ from $\mathfrak A$ by transpositions, the number of these transpositions is even along all of them or odd along all of them (depending on whether $\mathfrak A'$ is of the first or second kind).

If we perform a transposition, say $(1,2)$, in all the arrangements
\[\mathfrak A,\mathfrak A',\mathfrak A''\ldots\]
of the $n$ elements, each of these arrangements goes over into a particular other one, say $\mathfrak A$ into $\mathfrak B$, $\mathfrak A'$ into $\mathfrak B'$, $\mathfrak A''$ into $\mathfrak B''$ \ldots, and if we repeat the same transposition once more, $\mathfrak B$ goes back to $\mathfrak A$, $\mathfrak B'$ to $\mathfrak A'$ \ldots. It follows that the arrangements $\mathfrak B,\Br \mathfrak B',\Br \mathfrak B''\ldots$ are all distinct and thus, taken together, are exactly the same as the collection of the $\mathfrak A$. Now as we saw above, all the products of differences
\[P,P',P'',\ldots\]
formed from $P$ using the various arrangements $\mathfrak A,\Br \mathfrak A',\Br \mathfrak A''\ldots$ change sign under a transposition. It follows that to each $\mathfrak A$ of the first kind there corresponds a $\mathfrak B$ of the second kind, and to each $\mathfrak A$ of the second kind a $\mathfrak B$ of the first kind.

IV. \emph{Thus there are just as many arrangements of the first kind as of the second kind, namely} $\frac{1}{2}\Pi(n)$\footnote{We have arrived at these theorems here by considering the product $P$, that is, a numerical quantity. In Chapter XIV we will see how to reach the same results without using such a function.}.

For $n=3$ we have the following six arrangements, with the first horizontal row making up the first kind:
\Weq{e-1-19-3}{3}{\begin{array}{ccc}
(1,2,3),&(2,3,1),&(3,1,2)\\
(3,2,1),&(2,1,3),&(1,3,2).
\end{array}}

\NextFolio{1}{68}\WSec{1}{20}{Determinants.}{Determinants.}
We now consider a system of $n^2$ arbitrary quantities on which the rational operations of arithmetic can be performed. For a simple notation we choose a letter with a double index, $a_i^{(k)}$, with both $i$ and $k$ running through the digits $1,2,3\ldots n$. To make these quantities easier to survey, we arrange them in a square so that all the $a$ with the same upper index stand in a horizontal row and all the $a$ with the same lower index in a vertical row, and denote this square by $\Delta$, thus:
\Weq{e-1-20-1}{1}{\Delta=
\begin{vmatrix}
a_1^{(1)},&a_2^{(1)},&a_3^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)},&a_3^{(2)}&\ldots&a_n^{(2)}\\
a_1^{(3)},&a_2^{(3)},&a_3^{(3)}&\ldots&a_n^{(3)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)},&a_3^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}.}

For brevity we call the horizontal rows \emph{rows} and the vertical rows \emph{columns}.

By the square enclosed between vertical bars, however, we mean not just the collection of the quantities $a$, but a definite arithmetic combination of them. This can be calculated as soon as the $a$ are given numerically, and we will now describe it.

Form the product of the entries on the diagonal from upper left to lower right:
\Weq{}{2}{M=a_1^{(1)}a_2^{(2)}a_3^{(3)}\ldots a_n^{(n)}.}
From it form $\Pi(n)$ products $M,M',M''\ldots$ by permuting the lower indices, and give each product so formed \emph{a positive or negative sign, depending on whether the permutation used is of the first or second kind}, thus, in the notation of the preceding section:
\Weq{e-1-20-3}{3}{M'=\pm a_{\alpha_1}^{(1)}a_{\alpha_2}^{(2)}\ldots a_{\alpha_n}^{(n)}.}

\emph{The sum of these products}
\[M+M'+M''+\cdots=\sum M\]
\NFolio{1}{69}\emph{is to be $\Delta$}. We call $\Delta$ the \emph{determinant} of the $n^2$ elements $a_i^{(k)}$, and, when the distinction is needed, an $n$-\emph{row determinant} (also a determinant of degree $n$ or order $n$). The term $M$ in this sum, that is, the product of all the elements on the diagonal of the square, is called the \emph{principal term}.

If we take, for example, $n=2$, we get
\Weq{}{4}{\Delta=a_1^{(1)}a_2^{(2)}-a_2^{(1)}a_1^{(2)},}
and for $n=3$ [by \Go{\Here-e-1-19-3}{(3) of the preceding section}] we get
\Weq{}{5}{\begin{aligned}
\Delta={}&a_1^{(1)}a_2^{(2)}a_3^{(3)}
+a_2^{(1)}a_3^{(2)}a_1^{(3)}
+a_3^{(1)}a_1^{(2)}a_2^{(3)}\\
&-a_3^{(1)}a_2^{(2)}a_1^{(3)}
 -a_2^{(1)}a_1^{(2)}a_3^{(3)}
 -a_1^{(1)}a_3^{(2)}a_2^{(3)}.
\end{aligned}}
In a different notation these are
\Weq{}{6}{\begin{vmatrix}
a,&b\\
c,&d
\end{vmatrix}
 =ad-bc.}
and
\Weq{}{7}{\begin{aligned}
\begin{vmatrix}
a,&b,&c\\
a',&b',&c'\\
a'',&b'',&c''
\end{vmatrix}&=ab'c''+bc'a''+ca'b''\\
 &\quad-ac'b''-ba'c''-cb'a''.
\end{aligned}}

The reader is advised to practice calculating such determinants with numerical examples.

Notation \Go{\Here-e-1-20-1}{(1)} is too cumbersome in many cases, so other, shorter symbols are also in use. Thus Jacobi, writing out only the principal term of the expanded determinant, sets
\Weq{}{8}{\Delta=\sum \pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)},}
and Kronecker writes more briefly still:
\Weq{}{9}{\Delta=\left|a_i^{(k)}\right|.}

But these two notations are quite clear only when the elements are denoted by two indices in the way assumed here, and they cannot be used at all if, for example, the elements are given numerically.

Determinants sometimes occur for which
\[a_i^{(k)}=a_k^{(i)},\]
so that in \Go{\Here-e-1-20-1}{(1)} the elements in symmetric positions relative to the diagonal of the square are equal. In these cases we will usually write both indices below (to indicate that they are on an equal footing), thus setting
\[a_{i,k}=a_{k,i}.\]
Such determinants are called \emph{symmetric}.

\NextFolio{1}{70}\WSec{1}{21}{Principal theorems on determinants.}{Principal theorems on determinants.}
From the definition of the determinant it is easy to derive the first theorems useful in applications.

Rearranging the factors in the product [\Go{\Here-e-1-20-3}{\S~20, (3)}]
\Weq{}{1}{M'=\pm a_{\alpha_1}^{(1)}a_{\alpha_2}^{(2)}\ldots a_{\alpha_n}^{(n)}}
does not change its value. So we can also arrange the factors with the lower indices in their natural order $1,2\ldots n$. The upper indices will then appear in some permuted order, and $M'$ will therefore take the form
\Weq{}{2}{\pm a_1^{(\beta_1)}a_2^{(\beta_2)}\ldots a_n^{(\beta_n)},}
where
\[(\beta_1,\beta_2\ldots\beta_n)=\mathfrak B,\]
like
\[(\alpha_1,\alpha_2\ldots\alpha_n)=\mathfrak A,\]
denotes an arrangement of the digits $1,2\ldots n$. We can get the arrangement $\mathfrak B$ by undoing in the factors of $M'$ the transpositions that led to $\mathfrak A$, beginning with the last, to restore the original order of the lower indices. The resulting order of the upper indices is the arrangement $\mathfrak B$. It follows that $\mathfrak B$ is of the first or second kind depending on whether $\mathfrak A$ is of the first or second kind, since both are produced by the same number of transpositions. The full collection of the $\mathfrak B$, like the full collection of the $\mathfrak A$, represents all the permutations of the $n$ elements, since no two different $\mathfrak A$ can ever lead to the same $\mathfrak B$. This proves:

I. \emph{The determinant $\Delta$ can also be formed by permuting the upper indices in the principal term $a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)}$ in all possible ways, giving each product so formed a positive or negative sign depending on whether the permutation used is of the first or second kind, and then taking the sum of all these products.}

\NFolio{1}{71}In the representation of $\Delta$ in \Go{\Here-e-1-20-1}{\S~20, (1)}, the upper indices specify the rows and the lower indices the columns, so we can also state this theorem as follows:

II. \emph{A determinant is unchanged when the rows are made into columns and the columns into rows}.

If we interchange any two elements in all the arrangements $\mathfrak A,\Br \mathfrak A',\Br \mathfrak A''\ldots$ of the $n$ elements, the collection of these arrangements stays the same, but every arrangement of the first kind becomes one of the second kind and vice versa. So if we interchange any two lower indices in the terms $M,M',M''\ldots$ that make up $\Delta$, every term with a positive sign is carried into another that bore a negative sign in $\Delta$, and vice versa, so $\Delta$ changes sign. With the help of II, this gives the theorem:

III. \emph{If we interchange two lower or two upper indices in $\Delta$, the determinant changes only in sign}.

Put a little differently:

\emph{If we interchange two rows or two columns, the determinant changes only in sign}

\noindent and from this, more generally:

IV. \emph{If the rows or columns of a determinant are permuted, its absolute value is unchanged, and its sign stays the same or is reversed depending on whether the permutation used is of the first or second kind}.

From III we get the following fundamental theorem:

V. \emph{If the entries in corresponding positions in two rows or in two columns are equal (more briefly: if two rows or two columns are equal), the determinant has value zero.}

For by III interchanging the two rows or columns changes the sign, but on the other hand, since the two are identical,
\NFolio{1}{72}it cannot change anything, so zero is the only possible value for $\Delta$.

We are only putting theorem V another way when we say:

VI. \emph{We get a vanishing determinant if we replace the entries of one row or column by the corresponding entries of another, or, to put it briefly, if we replace one lower or upper index by another}.

\WSec{1}{22}{Subdeterminants.}{Subdeterminants.}
In each term of the expanded determinant
\[\sum \pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)},\]
whose value we shall now denote by $A$, each of the numbers $1,2\ldots n$ occurs once and \emph{only once} as a lower index. Thus a certain collection of terms will contain the factor $a_1^{(1)}$, another will contain the factor $a_1^{(2)}$, and so on, until finally one collection contains the factor $a_1^{(n)}$; each term of the determinant occurs in one and only one of these collections.

If, then, we denote the first of these collections by $a_1^{(1)}A_1^{(1)}$, the second by $a_1^{(2)}A_1^{(2)}$, and the last by $a_1^{(n)}A_1^{(n)}$, we can write the determinant as follows:
\Weq{}{1}{A=a_1^{(1)}A_1^{(1)}+a_1^{(2)}A_1^{(2)}+\cdots+a_1^{(n)}A_1^{(n)}.}

Instead of the lower index $1$ we could just as well have picked out any other, $\nu$, and so written
\Weq{e-1-22-2}{2}{A=a_\nu^{(1)}A_\nu^{(1)}+a_\nu^{(2)}A_\nu^{(2)}+\cdots+a_\nu^{(n)}A_\nu^{(n)}.}
\emph{Here the product $a_\nu^{(\mu)}A_\nu^{(\mu)}$ denotes the collection of all terms of the determinant that contain the factor $a_\nu^{(\mu)}$.}

Since the same rules apply to the upper indices as to the lower ones, we can also write the determinant as follows:
\Weq{e-1-22-3}{3}{A=a_1^{(\mu)}A_1^{(\mu)}+a_2^{(\mu)}A_2^{(\mu)}
 +\cdots+a_n^{(\mu)}A_n^{(\mu)},}
where $\mu$ can likewise be any of the indices $1,2\ldots n$.

\NFolio{1}{73}The quantities $A_\nu^{(\mu)}$, thus completely defined, are called the \Example{168}\emph{subdeterminants} of the determinant $A$. To see exactly how they are formed, we first consider the collection $a_1^{(1)}A_1^{(1)}$. We get it by leaving the lower index $1$ unchanged in the product
\[a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)},\]
permuting only the remaining indices $2,3\ldots n$ in every possible way, and summing the resulting terms according to the rule of signs. That is, $A_1^{(1)}$ is the $(n-1)$-row determinant
\Weq{}{4}{A_1^{(1)}=
\begin{vmatrix}
a_2^{(2)},&a_3^{(2)}&\ldots&a_n^{(2)}\\
a_2^{(3)},&a_3^{(3)}&\ldots&a_n^{(3)}\\
\cdot&\cdot&\cdot&\cdot\\
a_2^{(n)},&a_3^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},}
or the determinant we get from $A$ by leaving out the first row and the first column of the square array representing $A$ [\Go{\Here-e-1-20-1}{\S~20, (1)}].

From this the meaning of $A_\nu^{(\mu)}$ follows easily. By making $\mu-1$ row interchanges we can bring the $\mu$th row into first place, and by making a further $\nu-1$ column interchanges we can bring the $\nu$th column into first place\Sic{1x10}; the other rows and columns keep their order. The determinant itself has acquired the factor $(-1)^{\mu+\nu}$ and is unchanged in absolute value (\Go{\Here-s-1-21}{\S~21}, IV). But in this new order the element $a_\nu^{(\mu)}$ has taken the place of the element $a_1^{(1)}$, and from this we infer the following rule for forming the subdeterminant:

\emph{We get the subdeterminant $A_\nu^{(\mu)}$ by leaving out of the square array that represents the determinant the row and column that intersect at $a_\nu^{(\mu)}$, and including the factor $(-1)^{\nu+\mu}$.}

For the three-row determinant, for example, we get the following expression:
\Weq{e-1-22-5}{5}{\begin{aligned}
\begin{vmatrix}
a,&b,&c\\
a',&b',&c'\\
a'',&b'',&c''
\end{vmatrix}
&=a\begin{vmatrix}b',&c'\\b'',&c''\end{vmatrix}
-b\begin{vmatrix}a',&c'\\a'',&c''\end{vmatrix}
+c\begin{vmatrix}a',&b'\\a'',&b''\end{vmatrix}\\
&=a(b'c''-c'b'')+b(c'a''-a'c'')+c(a'b''-b'a'').
\end{aligned}}

\NFolio{1}{74}Since the lower index $\nu$ does not occur at all in $A_\nu^{(\mu)}$, $A_\nu^{(\mu)}$ does not change if the lower index $\nu$ is replaced by another. But then, by \Go{\Here-s-1-21}{\S~21}, VI, the determinant vanishes. So from \Go{\Here-e-1-22-2}{(2)} we get the following important relation, in which $\mu,\nu$ can be any two \emph{distinct} digits $1,2\ldots n$:
\Weq{e-1-22-6}{6}{0=a_\mu^{(1)}A_\nu^{(1)}+a_\mu^{(2)}A_\nu^{(2)}
 +\cdots+a_\mu^{(n)}A_\nu^{(n)};}
and likewise from \Go{\Here-e-1-22-3}{(3)} we get
\Weq{e-1-22-7}{7}{0=a_1^{(\mu)}A_1^{(\nu)}+a_2^{(\mu)}A_2^{(\nu)}
 +\cdots+a_n^{(\mu)}A_n^{(\nu)}.}

For example, replacing $a,b,c$ by $a',b',c'$ in \Go{\Here-e-1-22-5}{(5)} gives
\Weq{}{8}{a'(b'c''-c'b'')+b'(c'a''-a'c'')+c'(a'b''-b'a'')=0,}
a formula we can check by the simplest calculation.

If we multiply relation \Go{\Here-e-1-22-6}{(6)} by an arbitrary factor $\lambda$ and add it to \Go{\Here-e-1-22-2}{(2)}, we get the formula
\Weq{}{9}{\begin{aligned}
A={}&(a_\nu^{(1)}+\lambda a_\mu^{(1)})A_\nu^{(1)}
 +(a_\nu^{(2)}+\lambda a_\mu^{(2)})A_\nu^{(2)}\\
&\quad+\cdots+(a_\nu^{(n)}+\lambda a_\mu^{(n)})A_\nu^{(n)},
\end{aligned}}
which expresses the following theorem:

VII. \emph{The value of a determinant does not change if we add to the elements of one row the corresponding elements of another row multiplied by an arbitrary common factor.}

The same theorem holds for columns. It is often useful for simplifying determinants and calculating their numerical values. We add the following theorems, which can be read off at once from the expressions \Go{\Here-e-1-22-2}{(2)}, \Go{\Here-e-1-22-3}{(3)}.

VIII. \emph{If all the elements of a row or column have a common factor, it can be removed and placed as a factor in front of the determinant.}

For by \Go{\Here-e-1-22-2}{(2)} we have
\[p a_\nu^{(1)}A_\nu^{(1)}+p a_\nu^{(2)}A_\nu^{(2)}+\cdots+p a_\nu^{(n)}A_\nu^{(n)}=pA.\]

IX. \emph{If all the elements of a row or column vanish except one, the determinant reduces}
\NFolio{1}{75}\emph{to the product of this one element and the corresponding subdeterminant.}

For if $a_\nu^{(1)},\Br a_\nu^{(2)}\ldots\Br  a_\nu^{(n)}$ all vanish except $a_\nu^{(\mu)}$, then by \Go{\Here-e-1-22-2}{(2)} we have
\[A=a_\nu^{(\mu)}A_\nu^{(\mu)};\]
the value of $A$ is then entirely independent of $a_1^{(\mu)},\Br a_2^{(\mu)}\ldots\Br  a_n^{(\mu)}$ (except for $a_\nu^{(\mu)}$).

To give an application of these theorems, let us find the value of the determinant
\[\Delta=
\begin{vmatrix}
 1,&a,&a^2\\
 1,&b,&b^2\\
 1,&c,&c^2
\end{vmatrix},\]
where $a,b,c$ are arbitrary quantities.

If we multiply the second column by $a$ and subtract it from the third, and then multiply the first by $a$ and subtract it from the second, it follows from VII that
\[\Delta=
\begin{vmatrix}
 1,&0,&0\\
 1,&b-a,&b(b-a)\\
 1,&c-a,&c(c-a)
\end{vmatrix};\]
then by IX,
\[\Delta=
\begin{vmatrix}
b-a,&b(b-a)\\
c-a,&c(c-a)
\end{vmatrix};\]
and finally by VIII,
\Weq{}{10}{\Delta=(b-a)(c-a)
\begin{vmatrix}
 1,&b\\
 1,&c
\end{vmatrix}
 =(b-a)(c-a)(c-b).}

In the same way we can treat the $n$-row determinant
\[\begin{vmatrix}
 1,&a_1,&a_1^2&\ldots&a_1^{n-1}\\
 1,&a_2,&a_2^2&\ldots&a_2^{n-1}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
 1,&a_n,&a_n^2&\ldots&a_n^{n-1}
\end{vmatrix}\]
and find its value to be
\Weq{e-1-22-11}{11}{\begin{aligned}
 (a_2-a_1)(a_3-a_1)\ldots(a_n-a_1)& \\
 (a_3-a_2)\ldots(a_n-a_2)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (a_n-a_{n-1})&.
\end{aligned}}

\NFolio{1}{76}If we put the columns in reverse order, then, according as $n$ is even or odd,
\[\frac{n}{2}\quad\text{or}\quad \frac{n-1}{2}\]
interchanges are needed, so the determinant in this order differs from $\Delta$ by the factor
\[(-1)^{\frac{n(n-1)}{2}}.\]
It comes to the same thing if we give the $\frac{n(n-1)}{2}$ factors of the product \Go{\Here-e-1-22-11}{(11)} the opposite sign.

Thus, alongside \Go{\Here-e-1-22-11}{(11)}, we also have the equation
\Weq{e-1-22-12}{12}{\begin{vmatrix}
a_1^{n-1},&a_1^{n-2}&\ldots&a_1,&1\\
a_2^{n-1},&a_2^{n-2}&\ldots&a_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_n^{n-1},&a_n^{n-2}&\ldots&a_n,&1
\end{vmatrix}
 =
\begin{aligned}
 (a_1-a_2)(a_1-a_3)\ldots(a_1-a_n)&\\
 (a_2-a_3)\ldots(a_2-a_n)&\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot&\\
 (a_{n-1}-a_n)&.
\end{aligned}}

We should also mention here a notation for the subdeterminants, taken from differential calculus, that is often useful, especially when we need to find derivatives.

If the quantities $a_i^{(k)}$ are treated as independent variables, the determinant $A$ is only of the first degree in each of them. The derivative, or differential quotient, taken with respect to $a_i^{(k)}$ is therefore the coefficient of $a_i^{(k)}$, so that
\[\frac{\partial A}{\partial a_i^{(k)}}=A_i^{(k)}.\]

If, for example, the $a_i^{(k)}$ are functions of a variable $t$, then $A$ too is a function of $t$, and by the first rules of differential calculus we get the derivative of $A$ with respect to $t$ in the form
\[A'(t)=\sum A_i^{(k)}\,\frac{\partial a_i^{(k)}}{\partial t},\]
where $\frac{\partial a_i^{(k)}}{\partial t}$ denotes the derivative of $a_i^{(k)}$ with respect to $t$.

\NextFolio{1}{77}\WSec{1}{23}{The subdeterminants in the wider sense.}{The subdeterminants in the wider sense.}
We can now generalize the considerations of the preceding section as follows.

Before, we set out to find all the terms in the expanded determinant $A$ that contain the factor $a_1^{(1)}$; now we want to find all those that contain the factor
\[a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)},\]
where $\nu$ can be any number less than $n$.

We get these terms from the principal term
\[a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)}a_{\nu+1}^{(\nu+1)}\ldots a_n^{(n)}\]
by leaving the lower indices $1,2\ldots\nu$ unchanged and permuting only $\nu+1,\ldots n$ in every possible way, taking the rule of signs into account.

Thus the full collection of the terms we are looking for is
\Weq{e-1-23-1}{1}{a_1^{(1)}a_2^{(2)}\ldots a_\nu^{(\nu)}
\begin{vmatrix}
a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot\\
a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}.}

I. \emph{The determinant with $n-\nu$ rows that appears here as a factor, which we denote by $A_{1,2\ldots\nu}^{1,2\ldots\nu}$, is formed from $A$ by leaving out the first $\nu$ rows and columns.}

We want to generalize this result in the following way:

We choose any $\nu$ elements
\[a_{\alpha_1}^{(\beta_1)},
        a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)},\]
but in such a way that no two occur in the same row or in the same column, that is, that no lower index or upper index occurs twice, and denote the full collection of terms of the determinant that contain the product of these elements as a factor by
\Weq{e-1-23-2}{2}{\Folio{1}{78}a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}\,         A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

By rearranging rows and columns, which at most changes the sign of the determinant, we can always make the elements
\Weq{e-1-23-3}{3}{a_{\alpha_1}^{(\beta_1)},
        a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}}
take the places of the elements
\[a_1^{(1)},a_2^{(2)}\ldots a_\nu^{(\nu)}.\]
But then we can apply rule I to find $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$, and we get:

II. \emph{Apart from its sign, we get $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ as a determinant with $(n-\nu)$ rows by leaving out of $A$ all the rows and columns that intersect at one of the elements \Go{\Here-e-1-23-3}{(3)}, and leaving the remaining rows and columns in their original order.}

As for the sign, the following rule gives it.

Arrange the lower and upper indices $1,2\ldots n$ in the orders
\Weq{e-1-23-4}{4}{\alpha_1,\alpha_2\ldots\alpha_\nu,\alpha_{\nu+1}\ldots\alpha_n}
and
\Weq{e-1-23-5}{5}{\beta_1,\beta_2\ldots\beta_\nu,\beta_{\nu+1}\ldots\beta_n,}
taking $\alpha_{\nu+1}\ldots\alpha_n$, and likewise $\beta_{\nu+1}\ldots\beta_n$, \emph{in increasing order}.

III. \emph{The $(n-\nu)$-row determinant described in II is given a positive or a negative sign according as the two arrangements \Go{\Here-e-1-23-4}{(4)} and \Go{\Here-e-1-23-5}{(5)} of the digits $1,2\ldots n$ are of the same kind or of different kinds.}

For the determinant changes sign at each interchange of two lower or two upper indices. To reduce the general case \Go{\Here-e-1-23-2}{(2)} to the special case \Go{\Here-e-1-23-1}{(1)}, we must make as many transpositions of upper and lower indices as it takes to bring both permutations \Go{\Here-e-1-23-4}{(4)} and \Go{\Here-e-1-23-5}{(5)} back to the original order $1,2,3\ldots n$, and the sign changes just as many times.

\NFolio{1}{79}The quantities defined in this way,
\[A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu},\]
are called \emph{the $\nu$th subdeterminants or subdeterminants of the $\nu$th order}. They are represented by $(n-\nu)$-row determinants.

From III we get the following theorem about these subdeterminants:

IV. \emph{The subdeterminant $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ changes only in sign when two of its lower or two of its upper indices are interchanged, or more generally: its absolute value stays the same when the order of the indices $\alpha_1,\alpha_2\ldots\alpha_\nu$ is replaced by any other, and its sign changes or not according as the permutation is of the second or the first kind}.

Now if we let $\alpha_1',\Br \alpha_2'\ldots\Br \alpha_\nu'$ be any arrangement of $\alpha_1,\alpha_2\ldots\alpha_\nu$, the determinant $A$ also contains the collection of terms
\[\pm a_{\alpha_1'}^{(\beta_1)}a_{\alpha_2'}^{(\beta_2)}\ldots
        a_{\alpha_\nu'}^{(\beta_\nu)}         A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu},\]
and if we gather all these terms, we get the collection
\Weq{e-1-23-6}{6}{A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}         \sum \pm a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}\ldots
        a_{\alpha_\nu}^{(\beta_\nu)}.}

We shall call the $\nu$-row determinant that appears here,
\[\sum\pm a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}\ldots a_{\alpha_\nu}^{(\beta_\nu)}=
\begin{vmatrix}
a_{\alpha_1}^{(\beta_1)},&a_{\alpha_2}^{(\beta_1)}&\ldots&a_{\alpha_\nu}^{(\beta_1)}\\
a_{\alpha_1}^{(\beta_2)},&a_{\alpha_2}^{(\beta_2)}&\ldots&a_{\alpha_\nu}^{(\beta_2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_{\alpha_1}^{(\beta_\nu)},&a_{\alpha_2}^{(\beta_\nu)}&\ldots&a_{\alpha_\nu}^{(\beta_\nu)}
\end{vmatrix},
\Sic{1x11}\]
the \emph{complementary subdeterminant} to $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ and denote it by $B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$. It contains exactly the rows and columns that are missing from $A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}$ and
\NFolio{1}{80}agrees, apart from its sign, with the $(n-\nu)$th-order subdeterminant
\[A_{\alpha_{\nu+1}\ldots\alpha_n}^{\beta_{\nu+1}\ldots\beta_n}.\]
The collection of terms \Go{\Here-e-1-23-6}{(6)} is thus denoted by
\Weq{e-1-23-7}{7}{A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}         B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

If we now choose for $\alpha_1,\alpha_2\ldots\alpha_\nu$ every combination of $\nu$ of the digits $1,2\ldots n$, of which there are (by \Go{\Here-s-1-7}{\S~7}) $B_\nu^{(n)}$, then, keeping $\beta_1,\beta_2\ldots\beta_\nu$ fixed, we get just as many collections of the form \Go{\Here-e-1-23-7}{(7)}, and each term of the determinant $A$ occurs in one and only one of these collections.

V. \emph{Thus, if we sum all the expressions \Go{\Here-e-1-23-7}{(7)}, we get the determinant $A$:}
\Weq{}{8}{A=\sum\limits^{\alpha}
        A_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}
        B_{\alpha_1,\alpha_2\ldots\alpha_\nu}^{\beta_1,\beta_2\ldots\beta_\nu}.}

Of course we can also keep the combination of the $\alpha$'s fixed and sum over the $\beta$'s.

This is \emph{Laplace's theorem}.

We can get yet another expression for the determinant $A$ in terms of the first and second subdeterminants as follows.

Choose any row and column in $A$ that intersect at an element, say at $a_\nu^{(\mu)}$. Each term of $A$ contains \emph{one} element with the lower index $\nu$ and \emph{one} element with the upper index $\mu$. Thus in $A$ we have first the collection $a_\nu^{(\mu)}A_\nu^{(\mu)}$ and then the various collections $a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{i,\mu}$, where $i$ can be any index other than $\mu$ and $k$ any index other than $\nu$.

VI. \emph{We can therefore write:}
\Weq{}{9}{A=a_\nu^{(\mu)}A_\nu^{(\mu)}+
        \sum\limits^{i,k} a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{i,\mu},}
or, by IV,
\Weq{e-1-23-10}{10}{A=a_\nu^{(\mu)}A_\nu^{(\mu)}-
        \sum\limits^{i,k} a_\nu^{(i)}a_k^{(\mu)}A_{\nu,k}^{\mu,i}.}

We add that $A_{\nu,k}^{\mu,i}$ is the \emph{first subdeterminant} of the $(n-1)$-row determinant $A_\nu^{(\mu)}$ corresponding to the element $a_k^{(i)}$; for $A_{\nu,k}^{\mu,i}$ is the coefficient
\NFolio{1}{81}of $a_\nu^{(\mu)}a_k^{(i)}$ in the expansion of $A$, and $A_\nu^{(\mu)}$ is the coefficient of $a_\nu^{(\mu)}$, so that $A_{\nu,k}^{\mu,i}$ is the coefficient of $a_k^{(i)}$ in the determinant $A_\nu^{(\mu)}$.

By this theorem we can expand the so-called bordered determinant
\Weq{}{11}{U=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)},&u_1\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)},&u_2\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)},&u_n\\
v_1,&v_2&\ldots&v_n,&q
\end{vmatrix}}
in the elements of the last row and column, and get
\Weq{e-1-23-12}{12}{U=qA-\sum\limits^{i}\sum\limits^{k}u_i v_k A_k^{(i)}.}

We get this equation from \Go{\Here-e-1-23-10}{(10)} by changing $n$ to $n+1$ and giving the elements of the last row and column a notation of their own.

For the higher subdeterminants, too, notation using differential quotients is sometimes useful, so that we write, for example,
\Weq{}{13}{A_{\nu,k}^{i,\mu}=
        \frac{\partial^2 A}{\partial a_\nu^{(i)}\,\partial a_k^{(\mu)}}.}

\WSec{1}{24}{Linear homogeneous equations.}{Linear homogeneous equations.}
The chief application of determinants, to which the whole theory owes its origin, is the solution of linear equations.

Here we want to tackle the problem at once in its most general form, since the special form hardly simplifies matters and can easily be deduced afterward from the general result.

We consider a system of $m$ equations of the first degree in which the $n$ unknowns $x_1,x_2\ldots x_n$ occur \emph{homogeneously}:
\Weq{e-1-24-1}{1}{\Folio{1}{82}\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(m)}x_1+a_2^{(m)}x_2+\cdots+a_n^{(m)}x_n&=0,
\end{aligned}}
where the coefficients $a_i^{(k)}$ are taken as given quantities. For now we want to make no assumptions at all about the numbers $m,n$, but instead to pose the problem in general: find \emph{all} sets of values of $x_1,x_2\ldots x_n$ that satisfy equations \Go{\Here-e-1-24-1}{(1)}.

We can give one solution of equations \Go{\Here-e-1-24-1}{(1)} at once: whatever the coefficients $a_i^{(k)}$ may be, the equations are satisfied if
\Weq{e-1-24-2}{2}{x_1=0,\ x_2=0,\ldots x_n=0.}

We can mention another extreme case: if the coefficients $a_i^{(k)}$ all have the value zero, then equations \Go{\Here-e-1-24-1}{(1)} are satisfied for \emph{arbitrary values} of $x_1,x_2\ldots x_n$.

Before answering the question in general, we make the following observations.

We write the system of coefficients of \Go{\Here-e-1-24-1}{(1)} as a rectangular array:
\Weq{e-1-24-3}{3}{\begin{array}{cccc}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(m)},&a_2^{(m)}&\ldots&a_n^{(m)}.
\end{array}}

We call such an array, which in itself has no numerical meaning, a \emph{matrix} when we view it as a source of many determinants.

\emph{We get the determinants arising from the matrix by leaving out any rows and columns, in any number, subject only to the condition that the remaining elements form a square, and taking this square as a determinant.}

In this way we get from the matrix one-row determinants, two-row determinants, and so on. The largest determinants have $n$ or $m$ rows, according as $n$ or $m$ is the smaller number (or $n$ rows if $n=m$).

\NFolio{1}{83}We now assume that \emph{at least one} of the $\nu$-row determinants of the matrix is nonzero, while all those with $(\nu+1)$ rows, and hence all the larger ones, vanish if there are any. $\nu$ can be any number no greater than the smaller of $n$ and $m$ (or, if $n=m$, no greater than their common value).

Such a number $\nu$ can always be found if we exclude the quite uninteresting case, already dealt with, in which all the coefficients $a_i^{(k)}$ vanish.

To simplify the notation, we can assume without loss of generality that the nonvanishing $\nu$-row determinant is
\Weq{e-1-24-4}{4}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix}.}
For obviously we are free to arrange the system of equations \Go{\Here-e-1-24-1}{(1)} in any order, and we can also name the unknowns $x$ so that any $\nu$ of them occupy the first $\nu$ places.

As before, we denote the subdeterminants of $A$ by $A_i^{(k)}$, where $i,k$ range from $1$ to $\nu$.

I. \emph{If, to begin with, $\nu=n$, which requires that $m$ be no smaller than $n$, then equations \Go{\Here-e-1-24-1}{(1)} have no solution other than the one given in equations \Go{\Here-e-1-24-2}{(2)}.}

For if we take the first $n$ equations of \Go{\Here-e-1-24-1}{(1)},
\Weq{}{5}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n)}x_1+a_2^{(n)}x_2+\cdots+a_n^{(n)}x_n&=0,
\end{aligned}}
multiply them in order by $A_\mu^{(1)},\Br A_\mu^{(2)}\ldots\Br  A_\mu^{(n)}$, where $\mu$ can be any of the indices $1,2\ldots n$, and add them, it follows, since by \Go{\Here-e-1-22-2}{\S~22, (2)} and \Go{\Here-e-1-22-6}{(6)},
\[\sum\limits_{1,\,\nu}^{i} A_\mu^{(i)}a_\lambda^{(i)}=0\quad\text{or}\quad=A\]
\NFolio{1}{84}according as $\lambda$ differs from $\mu$ or not, that
\[A x_\mu=0;\]
and since by assumption $A$ is nonzero,
\[x_\mu=0.\]

We single out the special case $m=n$, which is the one most often used, and state the theorem for this case as follows:

II. \emph{If a system of $n$ linear homogeneous equations in $n$ unknowns has a nonzero determinant, then all the unknowns have the value zero}, or:

\emph{If a system of $n$ linear equations with as many unknowns occurring homogeneously has a solution in which not all the unknowns vanish, then the determinant of the system vanishes.}

By the \emph{determinant of a system of $n$ linear homogeneous equations} in $n$ unknowns we mean here the determinant formed from the $n^2$ coefficients of these equations.

Next we consider the case in which $\nu$ is less than $n$. Since $m$ must be equal to or greater than $\nu$, we choose the first $\nu$ equations of system \Go{\Here-e-1-24-1}{(1)} and write them as follows:
\Weq{e-1-24-6}{6}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_\nu^{(1)}x_\nu&=-a_{\nu+1}^{(1)}x_{\nu+1}-\cdots-a_n^{(1)}x_n \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_\nu^{(2)}x_\nu&=-a_{\nu+1}^{(2)}x_{\nu+1}-\cdots-a_n^{(2)}x_n \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
a_1^{(\nu)}x_1+a_2^{(\nu)}x_2+\cdots+a_\nu^{(\nu)}x_\nu&=-a_{\nu+1}^{(\nu)}x_{\nu+1}-\cdots-a_n^{(\nu)}x_n.
\end{aligned}}

We again let $\mu$ stand for one of the indices $1,2\ldots\nu$, multiply equations \Go{\Here-e-1-24-6}{(6)} in order by $A_\mu^{(1)},\Br A_\mu^{(2)}\ldots\Br  A_\mu^{(\nu)}$, and add them. Then, as before, by \Go{\Here-e-1-22-2}{\S~22, (2)} and \Go{\Here-e-1-22-6}{(6)}, it follows that
\Weq{e-1-24-7}{7}{A x_\mu=-C_{\nu+1,\mu}x_{\nu+1}-\cdots-C_{n,\mu}x_n,}
where for brevity we have set
\Weq{}{8}{C_{\lambda,\mu}=\sum\limits_{1,\,\nu}^{i}a_\lambda^{(i)}A_\mu^{(i)},
\qquad \lambda=\nu+1,\nu+2,\ldots n.}

By \Go{\Here-e-1-22-2}{\S~22, (2)}, $C_{\lambda,\mu}$ is the determinant we get from the determinant defined by \Go{\Here-e-1-24-4}{(4)} by replacing the
\NFolio{1}{85}elements $a_\mu^{(1)},\Br a_\mu^{(2)}\ldots\Br  a_\mu^{(\nu)}$ of the $\mu$th column with $a_\lambda^{(1)},\Br a_\lambda^{(2)}\ldots\Br  a_\lambda^{(\nu)}$.

Since $A$ is nonzero, \Go{\Here-e-1-24-7}{(7)} now expresses $x_1,x_2\ldots x_\nu$ linearly in terms of $x_{\nu+1},\ldots x_n$ and the known quantities.

It remains to show

III. \emph{that the expressions \Go{\Here-e-1-24-7}{(7)} satisfy equations \Go{\Here-e-1-24-1}{(1)}, whatever values $x_{\nu+1},\ldots x_n$ may have, so that $n-\nu$ of the unknowns remain arbitrary, and the other $\nu$ depend on them according to \Go{\Here-e-1-24-7}{(7)}}.

To see that this theorem is true, we need only substitute the expressions \Go{\Here-e-1-24-7}{(7)} in equations \Go{\Here-e-1-24-1}{(1)}. The calculation is much simpler if we use a summation sign $\sum$, placing the summation indices above it and the limits below, as we did earlier. To begin with, we can then write equations \Go{\Here-e-1-24-7}{(7)} as follows:
\Weq{e-1-24-9}{9}{Ax_\mu=-\sum\limits_{\nu+1,\,n}^{h}\sum\limits_{1,\,\nu}^{i}a_h^{(i)}A_\mu^{(i)}x_h,
\qquad \mu=1,2\ldots\nu.}

If $k$ denotes any of the digits $1,2\ldots m$, we multiply by $a_\mu^{(k)}$ and sum over $\mu$:
\Weq{}{10}{A\sum\limits_{1,\,\nu}^{\mu}a_\mu^{(k)}x_\mu
 =-\sum\limits_{\nu+1,\,n}^{h}x_h\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}
a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)},
\qquad k=1,2\ldots m.}
We add the sum
\[A\sum\limits_{\nu+1,\,n}^{h}a_h^{(k)}x_h\]
to both sides and get
\Weq{e-1-24-11}{11}{A\sum\limits_{1,\,n}^{\mu}a_\mu^{(k)}x_\mu
 =\sum\limits_{\nu+1,\,n}^{h}x_h\left(Aa_h^{(k)}-
\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)}\right).}

By \Go{\Here-e-1-23-12}{\S~23, (12)}, the factor of $x_h$ in the sum on the right is the determinant
\Weq{e-1-24-12}{12}{\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)},&a_h^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)},&a_h^{(2)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)},&a_h^{(\nu)}\\
a_1^{(k)},&a_2^{(k)}&\ldots&a_\nu^{(k)},&a_h^{(k)}
\end{vmatrix}.}
It therefore vanishes if $k\leqq\nu$, by \Go{\Here-s-1-21}{\S~21}, V, because
\NFolio{1}{86}two rows are the same, and if $k>\nu$, by assumption, because \Go{\Here-e-1-24-12}{(12)} is then a determinant with $\nu+1$ rows from matrix \Go{\Here-e-1-24-3}{(3)}. Thus from \Go{\Here-e-1-24-11}{(11)}, since $A$ is nonzero, we get
\Weq{}{13}{\sum\limits_{1,\,n}^{\mu}a_\mu^{(k)}x_\mu=0,\qquad k=1,2\ldots m,}
that is, the system of equations \Go{\Here-e-1-24-1}{(1)} is satisfied by \Go{\Here-e-1-24-7}{(7)}.

We should also single out from the theorem just proved the special case in which $m=n-1$ and $\nu=n-1$. In this case only \emph{one} of the unknowns remains arbitrary, and the \emph{ratios} of the unknowns are completely determined. We can put this result as follows:

If we denote the $(n-1)$-row determinants of the matrix
\Weq{}{14}{\begin{array}{cccc}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n-1)},&a_2^{(n-1)}&\ldots&a_n^{(n-1)},
\end{array}}
taken with alternating signs, by
\[A_1,A_2\ldots A_n,\]
and assume that at least one of these quantities is nonzero, then the solution of the system
\Weq{}{15}{\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=0 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=0 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n-1)}x_1+a_2^{(n-1)}x_2+\cdots+a_n^{(n-1)}x_n&=0,
\end{aligned}}
is given by the ratios
\Weq{}{16}{x_1:x_2:\cdots:x_n=A_1:A_2:\cdots:A_n.}
Thus for $n=3$ the system of equations
\Weq{}{17}{\begin{aligned}
ax+by+cz&=0 \\
a'x+b'y+c'z&=0,
\end{aligned}}
which often occurs in geometry, has its solution in the form
\Weq{}{18}{x:y:z=bc'-cb':ca'-ac':ab'-ba'.}

\NextFolio{1}{87}\WSec{1}{25}{Elimination from linear equations.}{Elimination from linear equations.}
Sometimes, with a given system of linear equations, the point is not so much to find the unknowns as to decide whether the system can be solved, that is, to set up the equations expressing the conditions that must hold among the \emph{coefficients} if solutions, or solutions of a particular kind, are to exist at all. Setting up these equations is called \emph{elimination}. The problem has already been solved implicitly in what precedes, but we want to return explicitly to a few questions that belong here.

As in the preceding section, we consider a system of $m$ linear equations in $n$ unknowns that occur \emph{homogeneously}, and ask: when does this system have a solution in which not all the unknowns vanish? We have already seen that it always does if $n>m$.

But if $n\leqq m$, the \emph{necessary} and \emph{sufficient} condition for such a solution is that all the $n$-row determinants of the matrix vanish. For if one of them does not vanish, the values of the unknowns are necessarily zero by \Go{\Here-s-1-24}{\S~24}, II, whereas if they all vanish, we can find a number $\nu<n$ such that all the $(\nu+1)$-row determinants of the matrix are zero and at least one of the $\nu$-row determinants does not vanish. Thus by \Go{\Here-s-1-24}{\S~24}, III, there is a solution of the required kind.

Now, if $n\leqq m$, we can form
\[\frac{m(m-1)\ldots(m-n+1)}{1\cdot2\ldots n}\]
$n$-row determinants from the matrix in \Go{\Here-e-1-24-3}{\S~24, (3)}, so that would be the number of conditions. If $n=m$, this number is $=1$, and we get the case of \Go{\Here-s-1-24}{\S~24}, II, and, as was to be expected, \emph{one} condition. In general, however, although all the conditions must be met, their number is greater than necessary, because some necessarily follow from the others.

\NFolio{1}{88}To get a system of necessary, sufficient, and mutually independent conditions, we put the question a little more precisely and ask for the conditions:

\emph{under which, in a system of $m$ linear homogeneous equations in $n$ unknowns, $\nu$ of the unknowns can be completely determined by the $n-\nu$ that remain arbitrary.}

This question too has really already been answered in \Go{\Here-s-1-24}{\S~24}. One of the $\nu$-row determinants must be nonzero, while all the $(\nu+1)$-row determinants vanish. But it is enough to know that a smaller number of the $(\nu+1)$-row determinants vanish.

Suppose the unknowns $x_{\nu+1},x_{\nu+2}\ldots x_n$ are to remain arbitrary and $x_1,x_2\ldots x_\nu$ are to be determined by them, and suppose the determinant
\Weq{}{1}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix}}
is nonzero.

We calculate the unknowns $x_1,x_2\ldots x_\nu$ by \Go{\Here-e-1-24-9}{\S~24, (9)}, and form the sums \Go{\Here-e-1-24-11}{(11)}. Their vanishing says that the given system of equations really is satisfied. The conditions for this are therefore
\Weq{e-1-25-2}{2}{\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)},&a_h^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)},&a_h^{(2)}\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)},&a_h^{(\nu)}\\
a_1^{(k)},&a_2^{(k)}&\ldots&a_\nu^{(k)},&a_h^{(k)}
\end{vmatrix}=0,}
or, written another way,
\Weq{e-1-25-3}{3}{Aa_h^{(k)}-\sum\limits_{1,\,\nu}^{i}\sum\limits_{1,\,\nu}^{\mu}
a_h^{(i)}a_\mu^{(k)}A_\mu^{(i)}=0,}
and these conditions are also sufficient. But equation \Go{\Here-e-1-25-2}{(2)} or \Go{\Here-e-1-25-3}{(3)} is satisfied identically if $h=1,2\ldots\nu$ or $k=1,2\ldots\nu$, and so for these values it gives no condition on the coefficients. We get such conditions only for
\Weq{e-1-25-4}{4}{\Folio{1}{89}\begin{aligned}
h&=\nu+1,\quad \nu+2\ldots n \\
k&=\nu+1,\quad \nu+2\ldots m,
\end{aligned}}
so there are
\Weq{}{5}{(n-\nu)(m-\nu)}
of them.

These conditions really are independent of one another, that is, none follows from the others. For by choosing the coefficients $a$ suitably we can give the left sides of \Go{\Here-e-1-25-3}{(3)} a wholly arbitrary value for each combination of indices in \Go{\Here-e-1-25-4}{(4)}, as we can see by setting all the $a_h^{(i)},a_\mu^{(k)}$ except $a_h^{(k)}$ equal to zero.

\WSec{1}{26}{Inhomogeneous linear equations.}{Inhomogeneous linear equations.}
In what precedes, we simplified the problem of solving linear equations considerably and reduced it to more general laws by assuming that the equations were homogeneous in the unknowns. But in applications the unknowns often do not occur homogeneously, and although in principle the two cases are not essentially different, we still want to consider inhomogeneous equations separately. We can derive this case from the homogeneous one by adding the requirement that \emph{one particular} unknown have the value $1$. If this unknown is among those that the problem leaves arbitrary, there is no difficulty at all, since we need only set it $=1$. But if it is among those determined by the others, certain further conditions must be satisfied to ensure that the value $1$ is admissible for this unknown.

We shall treat the question here on its own and with a slight change of notation, but for simplicity we confine ourselves to the most important case, in which the number of unknowns equals the number of equations.

We are to solve the following system of equations for the unknowns $x_1,x_2\ldots x_n$:
\Weq{e-1-26-1}{1}{\Folio{1}{90}\begin{aligned}
a_1^{(1)}x_1+a_2^{(1)}x_2+\cdots+a_n^{(1)}x_n&=y_1 \\
a_1^{(2)}x_1+a_2^{(2)}x_2+\cdots+a_n^{(2)}x_n&=y_2 \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
a_1^{(n)}x_1+a_2^{(n)}x_2+\cdots+a_n^{(n)}x_n&=y_n,
\end{aligned}}
where we take the coefficients $a_i^{(k)}$ and the constant terms $y_1,y_2\ldots y_n$ as given. We write
\Weq{}{2}{A=\sum\pm a_1^{(1)}a_2^{(2)}\ldots a_n^{(n)}}
for the \emph{determinant of the system} and, as before, use $A_i^{(k)}$ for the first subdeterminants of $A$. If $k$ is one of the indices $1,2\ldots n$ and we multiply equations \Go{\Here-e-1-26-1}{(1)} in order by $A_k^{(1)},A_k^{(2)}\ldots A_k^{(n)}$ and then add them, we get
\Weq{}{3}{x_1\sum\limits^{i}a_1^{(i)}A_k^{(i)}+
x_2\sum\limits^{i}a_2^{(i)}A_k^{(i)}+\cdots+x_n\sum\limits^{i}a_n^{(i)}A_k^{(i)}
 =\sum\limits^{i}y_iA_k^{(i)}.}

By \Go{\Here-e-1-22-2}{\S~22, (2)} and \Go{\Here-e-1-22-6}{(6)}, the coefficients of $x_1,x_2\ldots x_n$ here all vanish except the coefficient of $x_k$, which takes the value $A$. Thus we get
\Weq{e-1-26-4}{4}{A x_k=\sum\limits^{i}y_iA_k^{(i)},}
\emph{and if $A$ is nonzero, we can calculate the values of the unknowns uniquely from this equation so that equations \Go{\Here-e-1-26-1}{(1)} really are satisfied} [\Go{\Here-e-1-23-3}{\S~23, (3)}, \Go{\Here-e-1-23-7}{(7)}].

If we set $A_k^{(i)}=A\alpha_k^{(i)}$, we can write the solution in the form
\Weq{e-1-26-5}{5}{\begin{aligned}
x_1&=\alpha_1^{(1)}y_1+\alpha_1^{(2)}y_2+\cdots+\alpha_1^{(n)}y_n \\
x_2&=\alpha_2^{(1)}y_1+\alpha_2^{(2)}y_2+\cdots+\alpha_2^{(n)}y_n \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
x_n&=\alpha_n^{(1)}y_1+\alpha_n^{(2)}y_2+\cdots+\alpha_n^{(n)}y_n,
\end{aligned}}
whose analogy with system \Go{\Here-e-1-26-1}{(1)} is plain to see.

But if $A=0$, equations \Go{\Here-e-1-26-4}{(4)} tell us nothing about the values of the $x$'s; they only give a set of conditions that the $y$'s must certainly satisfy if equations \Go{\Here-e-1-26-1}{(1)} are to be solvable at all. To arrive at a result that holds in general, we proceed much as we did with the homogeneous equations. We assume that, besides the determinant $A$, all the subdeterminants up to a certain order are zero as well. We denote a nonvanishing $\nu$-row subdeterminant by
\Weq{}{6}{\Folio{1}{91}B=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_\nu^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(\nu)},&a_2^{(\nu)}&\ldots&a_\nu^{(\nu)}
\end{vmatrix},}
denote its subdeterminants by $B_k^{(h)}$, where $h,k$ run only through the values from $1$ to $\nu$, and now assume that \emph{all the $(\nu+1)$-row subdeterminants of $A$ vanish}.

If we multiply the first $\nu$ equations of system \Go{\Here-e-1-26-1}{(1)} by $B_k^{(1)},\Br B_k^{(2)}\ldots\Br  B_k^{(\nu)}$ and add them, we get [\Go{\Here-e-1-22-2}{\S~22, (2)}, \Go{\Here-e-1-22-6}{(6)}]:
\Weq{e-1-26-7}{7}{Bx_k=\sum\limits_{1,\,\nu}^{i}B_k^{(i)}y_i-
\sum\limits_{\nu+1,\,n}^{s}x_s\sum\limits_{1,\,\nu}^{i}B_k^{(i)}a_s^{(i)}.}

This determines $\nu$ of the unknowns $x$ in terms of the others, and to see how far this satisfies equations \Go{\Here-e-1-26-1}{(1)}, we substitute the expressions in \Go{\Here-e-1-26-1}{(1)}. For this we multiply \Go{\Here-e-1-26-7}{(7)} by $a_k^{(\lambda)}$, where $\lambda$ runs through the values $1,2\ldots n$, and sum over $k$. It follows that
\Weq{}{8}{B\sum\limits_{1,\,\nu}^{k}a_k^{(\lambda)}x_k
 =\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i
 -\sum\limits_{\nu+1,\,n}^{s}x_s\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_s^{(i)}a_k^{(\lambda)},}
and if we add
\[B\sum\limits_{\nu+1,\,n}^{k}a_k^{(\lambda)}x_k\]
to both sides, we get
\Weq{}{9}{B\sum\limits_{1,\,n}^{k}a_k^{(\lambda)}x_k
 =\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i
 +\sum\limits_{\nu+1,\,n}^{s}x_s\left(Ba_s^{(\lambda)}-
\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_s^{(i)}a_k^{(\lambda)}\right).}

Now by \Go{\Here-e-1-23-12}{\S~23, (12)}, the coefficient of $x_s$ on the right is a $(\nu+1)$-row subdeterminant of $A$, and so is zero by assumption. By \Go{\Here-e-1-26-1}{(1)} we are to have
\[\sum\limits_{1,\,n}^{k}a_k^{(\lambda)}x_k=y_\lambda,\]
so the expressions \Go{\Here-e-1-26-7}{(7)} satisfy equations \Go{\Here-e-1-26-1}{(1)} if and only if
\Weq{e-1-26-10}{10}{By_\lambda=\sum\limits_{1,\,\nu}^{i,k}B_k^{(i)}a_k^{(\lambda)}y_i.}
When $\lambda\leqq\nu$, this equation is always satisfied by \Go{\Here-e-1-22-2}{\S~22, (2)}, \Go{\Here-e-1-22-6}{(6)}. But if $\lambda=\nu+1,\nu+2\ldots n$, then \Go{\Here-e-1-26-10}{(10)} contains $n-\nu$ conditions on the $y$'s, which are independent of one another since each
\NFolio{1}{92}condition contains a new one of the quantities $y$. \emph{If any one of these conditions is not satisfied, the given system of equations has no solution.}

If in the system of equations \Go{\Here-e-1-26-1}{(1)} we treat the $x$'s not as unknowns but as variables, the $y$'s too will be variable quantities. From this point of view we call system \Go{\Here-e-1-26-1}{(1)} a \emph{linear substitution}, since it takes us from one system of variables to the other. Only if the determinant $A$, which we now call the \emph{substitution determinant}, is nonzero can the $y$'s be treated as independent variables. In that case system \Go{\Here-e-1-26-5}{(5)} expresses the variables $x$ in terms of the $y$'s, or in other words gives the \emph{inverse substitution} of \Go{\Here-e-1-26-1}{(1)}.

\WSec{1}{27}{Multiplication of determinants.}{Multiplication of determinants.}
The theorem we are now going to prove shows how to express the product of two determinants with the same number of rows as a single determinant with just as many rows. The simplest way to arrive at it is to consider the solution of two systems of linear equations.

Let the coefficients $a_i^{(k)}, b_i^{(k)}$, with $i,k$ running through the numbers $1,2\ldots n$, now be arbitrary \emph{variable} quantities, as are the quantities $x_i,y_i,z_i$, which are subject only to the relations
\Weq{e-1-27-1}{1}{\sum\limits^{i} a_i^{(k)}x_i=y_k}
and
\Weq{e-1-27-2}{2}{\sum\limits^{k} b_h^{(k)}y_k=z_h.}

Now if the problem is to determine the variables $x$ in terms of the variables $z$, it can be solved in two ways. By \Go{\Here-e-1-26-4}{\S~26, (4)}, we can solve equations \Go{\Here-e-1-27-1}{(1)} for $x$ and equations \Go{\Here-e-1-27-2}{(2)} for $y$ and substitute the latter expressions into the former. If we denote the determinants of the two systems of equations by $A,B$, so that
\NFolio{1}{93}\[A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},\qquad
B=\begin{vmatrix}
b_1^{(1)},&b_2^{(1)}&\ldots&b_n^{(1)}\\
b_1^{(2)},&b_2^{(2)}&\ldots&b_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
b_1^{(n)},&b_2^{(n)}&\ldots&b_n^{(n)}
\end{vmatrix},\]
and denote the first subdeterminants by $A_i^{(k)},B_i^{(k)}$, we get
\Weq{e-1-27-3}{3}{A x_k=\sum\limits^{i} A_k^{(i)}y_i,}
\Weq{e-1-27-4}{4}{\Tight B y_i=\sum\limits^{h} B_h^{(i)}z_h,}
and, by substituting \Go{\Here-e-1-27-4}{(4)} into \Go{\Here-e-1-27-3}{(3)},
\Weq{e-1-27-5}{5}{ABx_k=\sum\limits^{h} z_h\sum\limits^{i} A_k^{(i)}B_h^{(i)}.}

But we can also proceed by substituting the expressions for $y$ from \Go{\Here-e-1-27-1}{(1)} into \Go{\Here-e-1-27-2}{(2)}. If we set
\Weq{e-1-27-6}{6}{c_i^{(h)}=\sum\limits^{s} a_i^{(s)}b_h^{(s)},}
this gives
\Weq{e-1-27-7}{7}{\sum\limits^{i} c_i^{(h)}x_i=z_h.}

Now if we set
\Weq{}{8}{C=\begin{vmatrix}
c_1^{(1)},&c_2^{(1)}&\ldots&c_n^{(1)}\\
c_1^{(2)},&c_2^{(2)}&\ldots&c_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
c_1^{(n)},&c_2^{(n)}&\ldots&c_n^{(n)}
\end{vmatrix}.}
and denote the subdeterminants of $C$ by $C_i^{(k)}$, solving \Go{\Here-e-1-27-7}{(7)} gives
\Weq{e-1-27-9}{9}{Cx_k=\sum\limits^{h} z_h C_k^{(h)}.}
Comparing \Go{\Here-e-1-27-5}{(5)} with \Go{\Here-e-1-27-9}{(9)} gives
\Weq{e-1-27-10}{10}{AB=C,}
and for the subdeterminants,
\Weq{e-1-27-11}{11}{C_k^{(h)}=\sum\limits^{i} A_k^{(i)}B_h^{(i)}.\Sic{1x12}}

But there is still a gap in this reasoning: might not \Go{\Here-e-1-27-5}{(5)} and \Go{\Here-e-1-27-9}{(9)} differ by a factor common to both sides? To settle this doubt, we shall prove equation \Go{\Here-e-1-27-10}{(10)} directly; the correctness of \Go{\Here-e-1-27-11}{(11)} will then follow.

\NFolio{1}{94}We shall form the principal term of the determinant $C$ from \Go{\Here-e-1-27-6}{(6)}, using $s_1,s_2\ldots s_n$ to denote independent summation indices, each running from $1$ to $n$:
\Weq{}{12}{\begin{aligned}
c_1^{(1)}c_2^{(2)}\ldots c_n^{(n)}&=\sum\limits^{s_1}a_1^{(s_1)}b_1^{(s_1)}
\sum\limits^{s_2}a_2^{(s_2)}b_2^{(s_2)}\ldots
\sum\limits^{s_n}a_n^{(s_n)}b_n^{(s_n)} \\
 &=\sum\limits^{s_1,s_2\ldots s_n}a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}
b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)}.
\end{aligned}}

Permuting the lower indices of the $c$'s corresponds to permuting the lower indices of the $a$'s, and so if we form the determinant $C$ according to the rule of signs, we get
\Weq{e-1-27-13}{13}{\begin{aligned}
 &\sum \pm c_1^{(1)}c_2^{(2)}\ldots c_n^{(n)} \\
 &\quad=\sum\limits^{s_1,s_2\ldots s_n} b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)}
\sum\pm a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}.
\end{aligned}}

Now
\[\sum\pm a_1^{(s_1)}a_2^{(s_2)}\ldots a_n^{(s_n)}\]
is always zero by \Go{\Here-s-1-21}{\S~21}, VI, whenever the same digit occurs twice among $s_1,s_2\ldots s_n$. Thus the only terms in \Go{\Here-e-1-27-13}{(13)} that retain a nonzero value are those in which $s_1,s_2\ldots s_n$ is an arrangement of the indices $1,2\ldots n$, and this value is $+A$ or $-A$ according as the arrangement is of the first or second kind (\Go{\Here-s-1-21}{\S~21}, IV).

The right-hand side of \Go{\Here-e-1-27-13}{(13)} thus becomes
\[A\sum\limits^{s_1,s_2\ldots s_n}\pm b_1^{(s_1)}b_2^{(s_2)}\ldots b_n^{(s_n)},\]
with the sum taken over all permutations $s_1,s_2\ldots s_n$. But this sum is precisely the determinant $B$, and the formula
\[C=AB\]
is therefore proved.

We can state in words the rule given in formula \Go{\Here-e-1-27-6}{(6)} for forming the elements $c_i^{(h)}$:

\emph{To get the elements of the determinant $C$, which is the product of the two determinants $A,B$, we multiply the elements of a column of $A$ by the corresponding elements of a column of $B$ and add the products.}

The theorems on determinants allow us to vary the form of $C$ in many ways. We make the following remarks about this.

\NFolio{1}{95}If we interchange two columns in $A$ or in $B$, the elements $c_i^{(h)}$ do not change, but merely exchange places.

But if we interchange two rows in $A$ or in $B$, the $c_i^{(h)}$ change, since the factors in the individual products of the sum are paired differently. If, however, we make \emph{corresponding} interchanges in the rows of $A$ and $B$ at the same time, the $c_i^{(h)}$ stay unchanged, since this merely interchanges the individual terms of the sum.

By making the rows into columns in $A$ or in $B$ or in both at once, we get three more ways to form the product of two determinants as a determinant. We can also put this last point as follows:

\emph{To form the product of two determinants, we can multiply the elements of each row or column of one factor by the corresponding elements of the rows or columns of the other factor, add the products, and take these sums of products as the elements of a new determinant.}

The multiplication rule can be applied to the product of two determinants with different numbers of elements by using \Go{\Here-s-1-22}{\S~22}, IX to turn the determinant with fewer rows into another with more rows.

\WSec{1}{28}{Determinants of subdeterminants.}{Determinants of subdeterminants.}
Here we apply the multiplication law for determinants at once.

Let
\Weq{}{1}{A=\begin{vmatrix}
a_1^{(1)},&a_2^{(1)}&\ldots&a_n^{(1)}\\
a_1^{(2)},&a_2^{(2)}&\ldots&a_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
a_1^{(n)},&a_2^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}}
as before, and let
\Weq{e-1-28-2}{2}{\Folio{1}{96}\begin{matrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_n^{(1)}\\
A_1^{(2)},&A_2^{(2)}&\ldots&A_n^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
A_1^{(n)},&A_2^{(n)}&\ldots&A_n^{(n)}
\end{matrix}}
be the system of subdeterminants. If we form the determinant of \Go{\Here-e-1-28-2}{(2)}, which we shall denote by $\Delta$, we can apply the multiplication rule to the product $A\Delta$. By \Go{\Here-e-1-22-3}{\S~22, (3)} and \Go{\Here-e-1-22-7}{(7)}, this gives
\[A\Delta=\begin{vmatrix}
A,&0&\ldots&0\\
 0,&A&\ldots&0\\
\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&A
\end{vmatrix}=A^n,\]
and dividing by $A$ gives
\Weq{e-1-28-3}{3}{\Delta=A^{n-1}.}

Thus $\Delta$ is the $(n-1)^{\text{th}}$ power of $A$. To be sure, in this derivation we assumed at first that $A$ is nonzero. But since \Go{\Here-e-1-28-3}{(3)} is an identity in the elements $a_i^{(h)}$, that is, it holds even when these quantities are independent variables, it follows that formula \Go{\Here-e-1-28-3}{(3)} holds in this exceptional case too, that is, if $A$ vanishes, so does $\Delta$.

This result is a special case of a more general theorem that shows how to form any determinant of matrix \Go{\Here-e-1-28-2}{(2)}. Consider the $\nu$-row subdeterminant
\Weq{}{4}{\Delta_\nu=\begin{vmatrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_\nu^{(1)}\\
A_1^{(2)},&A_2^{(2)}&\ldots&A_\nu^{(2)}\\
\cdot&\cdot&\cdot&\cdot\\
A_1^{(\nu)},&A_2^{(\nu)}&\ldots&A_\nu^{(\nu)}
\end{vmatrix},}
from which all other $\nu$-row subdeterminants can be derived by permuting the upper and lower indices. We can apply the multiplication rule by turning $\Delta_\nu$ into an $n$-row determinant as in the closing remark \Go{\Here-s-1-27}{of the last section}.
\Weq{}{5}{\Folio{1}{97}\Delta_\nu=\begin{vmatrix}
A_1^{(1)},&A_2^{(1)}&\ldots&A_\nu^{(1)},&A_{\nu+1}^{(1)}&\ldots&A_n^{(1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
A_1^{(\nu)},&A_2^{(\nu)}&\ldots&A_\nu^{(\nu)},&A_{\nu+1}^{(\nu)}&\ldots&A_n^{(\nu)}\\
 0,&0&\ldots&0,&1&\ldots&0\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&0,&0&\ldots&1
\end{vmatrix},}
where $n-\nu$ rows and columns have been added, the added rows having only zeros except at their diagonal entries.

Now if we form the product $A\Delta_\nu$, we get
\Weq{}{6}{A\Delta_\nu=
\begin{vmatrix}
A,&0&\ldots&0,&a_{\nu+1}^{(1)}&\ldots&a_n^{(1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&A,&a_{\nu+1}^{(\nu)}&\ldots&a_n^{(\nu)}\\
 0,&0&\ldots&0,&a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
 0,&0&\ldots&0,&a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix},}
and by theorem IX, \Go{\Here-s-1-22}{\S~22}, this is
\[=A^\nu
\begin{vmatrix}
a_{\nu+1}^{(\nu+1)}&\ldots&a_n^{(\nu+1)}\\
\cdot&\cdot&\cdot\\
a_{\nu+1}^{(n)}&\ldots&a_n^{(n)}
\end{vmatrix}.\]

Dividing by $A$ and using the notation of \Go{\Here-s-1-23}{\S~23}, we get
\Weq{}{7}{\Delta_\nu=A^{\nu-1}A_{1,2\ldots\nu}^{1,2\ldots\nu}.}

For $\nu=2$ we get the special result
\Weq{e-1-28-8}{8}{A_1^{(1)}A_2^{(2)}-A_1^{(2)}A_2^{(1)}=A A_{1,2}^{1,2}.}

We shall often use formula \Go{\Here-e-1-28-8}{(8)} later. In the notation with differential quotients it can be written as follows:
\Weq{e-1-28-9}{9}{A\frac{\partial^2A}{\partial a_1^{(1)}\partial a_2^{(2)}}
 =\frac{\partial A}{\partial a_1^{(1)}}\frac{\partial A}{\partial a_2^{(2)}}
 -\frac{\partial A}{\partial a_1^{(2)}}\frac{\partial A}{\partial a_2^{(1)}}.}

It is especially important when $A$ is a \emph{symmetric determinant}, that is, when $a_i^{(k)}=a_k^{(i)}$. In that case we also have
\[\frac{\partial A}{\partial a_1^{(2)}}=\frac{\partial A}{\partial a_2^{(1)}},\]
\NFolio{1}{98}where the differentiation is carried out \emph{without} taking account of the dependence $a_i^{(k)}=a_k^{(i)}$; then formula \Go{\Here-e-1-28-9}{(9)} becomes
\Weq{}{10}{A\frac{\partial^2A}{\partial a_1^{(1)}\partial a_2^{(2)}}
 =\frac{\partial A}{\partial a_1^{(1)}}\frac{\partial A}{\partial a_2^{(2)}}
 -\left(\frac{\partial A}{\partial a_1^{(2)}}\right)^2.}

\WSec{1}{29}{Interpolation.}{Interpolation.}
In \Go{\Here-s-1-9}{\S~9}, under a special assumption, we already solved the problem of finding an integral rational function that takes given values at a sufficient number of prescribed values of the argument. We now want to solve this problem in general by using determinants. But first we make a few remarks.

In \Go{\Here-e-1-22-12}{\S~22, (12)}, the value of the determinant
\[\begin{vmatrix}
\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot\\
\alpha_n^{n-1},&\alpha_n^{n-2}&\ldots&\alpha_n,&1
\end{vmatrix}\]
was found to be equal to the product of differences
\Weq{e-1-29-1}{1}{\begin{aligned}
 (\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n)& \\
 (\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n)& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
 (\alpha_{n-1}-\alpha_n)&.
\end{aligned}}
For brevity we shall now denote this product of differences by
\Weq{e-1-29-2}{2}{[\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n],}
so that the quantity $[\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n]$ changes sign if two of the elements $\alpha_1,\alpha_2\ldots\alpha_n$ are interchanged.

We further define an integral rational function $f(x)$ of the $n^{\text{th}}$ degree in the variable $x$ by the equation
\Weq{}{3}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n),}
so that by \Go{\Here-s-1-13}{\S~13} we have
\Weq{e-1-29-4}{4}{\begin{aligned}
f'(\alpha_1)&=(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n), \\
f'(\alpha_2)&=(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n), \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
f'(\alpha_n)&=(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1}).
\end{aligned}}
\NFolio{1}{99}In the product of all these expressions each factor of the product \Go{\Here-e-1-29-1}{(1)} occurs twice with opposite signs, so that, since the number of factors in \Go{\Here-e-1-29-1}{(1)} is $\frac{n(n-1)}{2}$, we get the equation
\Weq{}{5}{f'(\alpha_1)f'(\alpha_2)\ldots f'(\alpha_n)=(-1)^{\frac{n(n-1)}2}[\alpha_1,\alpha_2\ldots\alpha_n]^2.}

But using relations \Go{\Here-e-1-29-4}{(4)}, we can also write our product \Go{\Here-e-1-29-1}{(1)} as follows:
\Weq{e-1-29-6}{6}{\begin{aligned}
 [\alpha_1,\alpha_2,\alpha_3\ldots\alpha_n]&=f'(\alpha_1)[\alpha_2,\alpha_3\ldots\alpha_n] \\
 &=-f'(\alpha_2)[\alpha_1,\alpha_3\ldots\alpha_n] \\
 &=+f'(\alpha_3)[\alpha_1,\alpha_2,\alpha_4\ldots\alpha_n] \\
 &\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
 &=(-1)^{n-1}f'(\alpha_n)[\alpha_1,\alpha_2\ldots\alpha_{n-1}],
\end{aligned}\Sic{1x13}}
where each of the expressions in brackets on the right has one element fewer than the expression in brackets on the left.

The problem, then, is now to find an integral rational function $\varphi(x)$ of the $(n-1)^{\text{th}}$ degree that takes, at the argument values $x=\alpha_1,\alpha_2\ldots\alpha_n$, the prescribed values $\varphi(\alpha_1),\Br \varphi(\alpha_2)\ldots\Br \varphi(\alpha_n)$ in that order.

If we set
\Weq{e-1-29-7}{7}{\varphi(x)=a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n,}
the $n$ unknown coefficients $a_1,a_2\ldots a_n$ must be found from the linear equations
\Weq{e-1-29-8}{8}{\begin{aligned}
\varphi(\alpha_1)&=a_1\alpha_1^{n-1}+a_2\alpha_1^{n-2}+\cdots+a_{n-1}\alpha_1+a_n, \\
\varphi(\alpha_2)&=a_1\alpha_2^{n-1}+a_2\alpha_2^{n-2}+\cdots+a_{n-1}\alpha_2+a_n, \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\varphi(\alpha_n)&=a_1\alpha_n^{n-1}+a_2\alpha_n^{n-2}+\cdots+a_{n-1}\alpha_n+a_n.
\end{aligned}}
But the determinant of this system is exactly the quantity \Go{\Here-e-1-29-2}{(2)},
\[[\alpha_1,\alpha_2\ldots\alpha_n],\]
and so by \Go{\Here-s-1-26}{\S~26} the problem is always solvable if this quantity is nonzero, that is, if no two of the $n$ quantities $\alpha_1,\alpha_2\ldots\alpha_n$ are equal.

But rather than solve equations \Go{\Here-e-1-29-8}{(8)} by \Go{\Here-s-1-26}{\S~26} and substitute the resulting expressions into \Go{\Here-e-1-29-7}{(7)}, it is better to use \Go{\Here-s-1-24}{\S~24}, II to eliminate the homogeneous quantities
\[1,a_1,a_2\ldots a_n\]
\NFolio{1}{100}from the $n+1$ equations \Go{\Here-e-1-29-7}{(7)} and \Go{\Here-e-1-29-8}{(8)}. This gives the determinant equation
\Weq{}{9}{\begin{vmatrix}
\varphi(x),&x^{n-1},&x^{n-2}&\ldots&x,&1\\
\varphi(\alpha_1),&\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\varphi(\alpha_2),&\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\
\varphi(\alpha_n),&\alpha_n^{n-1},&\alpha_n^{n-2}&\ldots&\alpha_n,&1
\end{vmatrix}=0.\Sic{1x14}}

We now expand this determinant in the elements of the first column. We can then use notation \Go{\Here-e-1-29-2}{(2)} for the subdeterminants that occur in this expansion, and so we get
\Weq{e-1-29-10}{10}{\begin{aligned}
 &\varphi(x)[\alpha_1,\alpha_2\ldots\alpha_n]
 -\varphi(\alpha_1)[x,\alpha_2,\alpha_3\ldots\alpha_n] \\
 &\quad+\varphi(\alpha_2)[x,\alpha_1,\alpha_3\ldots\alpha_n]
 +\cdots(-1)^n\varphi(\alpha_n)[x,\alpha_1,\alpha_2\ldots\alpha_{n-1}]=0.
\end{aligned}}

Now by \Go{\Here-e-1-29-1}{(1)} we have
\[[x,\alpha_2,\alpha_3  \ldots\alpha_n]=(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_n)[\alpha_2,\alpha_3  \ldots\alpha_n],\]
which we can also write as
\[[x,\alpha_2,\alpha_3\ldots\alpha_n]=\frac{f(x)}{x-\alpha_1}[\alpha_2,\alpha_3\ldots\alpha_n],\]
and likewise
\[[x,\alpha_1,\alpha_3\ldots\alpha_n]=\frac{f(x)}{x-\alpha_2}[\alpha_1,\alpha_3\ldots\alpha_n],\]
\[\Tight \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\]
\[\Tight [x,\alpha_1,\alpha_2\ldots\alpha_{n-1}]=\frac{f(x)}{x-\alpha_n}[\alpha_1,\alpha_2\ldots\alpha_{n-1}].\]
So if we divide \Go{\Here-e-1-29-10}{(10)} by $[\alpha_1,\alpha_2\ldots\alpha_n]$ and take the various expressions \Go{\Here-e-1-29-6}{(6)} into account, we finally get
\Weq{e-1-29-11}{11}{\begin{aligned}
\varphi(x)=f(x)\biggl(&\frac{\varphi(\alpha_1)}{(x-\alpha_1)f'(\alpha_1)}+\frac{\varphi(\alpha_2)}{(x-\alpha_2)f'(\alpha_2)} \\
 &\quad+\cdots+\frac{\varphi(\alpha_n)}{(x-\alpha_n)f'(\alpha_n)}\biggr),
\end{aligned}}
which completely determines the function $\varphi(x)$. This expression for $\varphi(x)$ is called \Example{74}\emph{Lagrange's interpolation formula}. It is very easy to check afterward that it satisfies the requirements by setting $x=\alpha_1,\alpha_2 \ldots\alpha_n$\Sic{1x15}. The denominators $x-\alpha_1,\Br x-\alpha_2\ldots\Br  x-\alpha_n$ in this expression are only apparent.

\UnitStart{c-1-3}{1}{Chapter 3. The roots of algebraic equations.}{Volume I, Chapter 3}
\NextFolio{1}{101}\ChapterHead{Third Chapter.}{The roots of algebraic equations.}
\WSec{1}{30}{The concept of a root. Multiple roots.}{The concept of a root. Multiple roots.}
In the first two chapters we considered algebraic quantities more from the formal side: we were concerned with rewriting expressions in letters by means of identities, and the letters could throughout be taken as symbols for variable quantities. Now \emph{numerical quantities} come more to the fore.

Following what was laid down in the Introduction, we understand by numbers here real or imaginary quantities of the form $a+bi$. To visualize them, we represent the real quantities by the points of a straight line and the imaginary quantities by the points of a plane. By the \emph{absolute value} of an imaginary quantity $a+bi$ we mean $\sqrt{a^2+b^2}$ and, following Weierstrass, denote it by
\[|a+bi|.\]

Now let
\Weq{}{1}{f(x)=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
be an integral function of $x$ whose coefficients are any real or imaginary numbers, with the first, $a_0$, assumed nonzero. If $\alpha$ is a number that makes the function $f(x)$ zero when substituted for $x$, that is, that satisfies the condition $f(\alpha)=0$, then $\alpha$ is called a \emph{root} of the equation
\[f(x)=0.\]

\NFolio{1}{102}We also say briefly that $\alpha$ \emph{is a root of} $f(x)$. By \Go{\Here-s-1-4}{\S~4}, $f(x)$ can then be divided by $x-\alpha$ without remainder, so that we can write
\Weq{e-1-30-2}{2}{f(x)=(x-\alpha)f_1(x),}
where $f_1(x)$ is only of the $(n-1)^{\text{th}}$ degree and has the same first coefficient $a_0$ as $f(x)$, so that
\[f_1(x)=a_0x^{n-1}+a'_1x^{n-2}+\cdots .\]
The coefficients of $f_1(x)$ are given in \Go{\Here-e-1-4-6}{\S~4, (6)}.

Every root of $f_1(x)$ is thus also a root of $f(x)$, and conversely every root of $f(x)$ is either $=\alpha$ or a root of $f_1(x)$. If one root $\alpha$ of $f(x)$ is known, the problem of finding the others is reduced to solving an equation of the $(n-1)^{\text{th}}$ degree.

Our aim in this chapter is to show that every function $f(x)$ of the $n^{\text{th}}$ degree has at least one root. This theorem is called the \emph{fundamental theorem of algebra}. First we draw from \Go{\Here-e-1-30-2}{(2)} the important consequence

I. \emph{An equation of the $n^{\text{th}}$ degree cannot have more than $n$ roots.}

For if $f(x)$ had more than $n$ roots, then $f_1(x)$, which is only of the $(n-1)^{\text{th}}$ degree, would have more than $n-1$ roots. But an equation of the first degree has no more than one root, which proves our theorem by complete induction. It is sometimes stated as follows:

II. \emph{If a function $f(x)$ of the $n^{\text{th}}$ degree has more than $n$ roots, then all its coefficients must be zero.}

If $\beta$ is a root of $f_1(x)$, we can likewise write
\[f_1(x)=(x-\beta)f_2(x),\quad f(x)=(x-\alpha)(x-\beta)f_2(x),\]
where $f_2(x)=a_0x^{n-2}+\cdots$ is only of the $(n-2)^{\text{th}}$ degree. If we assume, then, that each of the functions we get by these divisions, $f_1(x), f_2(x)\ldots$, has at least one root, we finally get
\Weq{}{3}{f(x)=a_0(x-\alpha)(x-\beta)\ldots(x-\nu).}
So we can also put the theorem we just set ourselves to establish in this form. We are to prove:

\noindent \NFolio{1}{103}A function of the $n^{\text{th}}$ degree can be decomposed into $n$ linear factors.

The quantities $\alpha,\beta\ldots\nu$ are then all the roots of $f(x)$, and so their number is $n$. But the same number may occur more than once among $\alpha,\beta\ldots\nu$. Then $f(x)$ would have fewer than $n$ roots, although the theorem that $f(x)$ can be decomposed into $n$ linear factors would still hold. To make the counts agree, the convention is that when $x-\alpha$ divides $f(x)$ more than once, we count $\alpha$ more than once among the roots, and so speak of simple roots, double roots, triple roots, and so on.

By the definition of derivatives [\Go{\Here-e-1-13-2}{\S~13 (2)}], if $\alpha$ is an arbitrary quantity, we have
\Weq{e-1-30-4}{4}{\begin{aligned}
f(x)&=f(\alpha)+(x-\alpha)f'(\alpha)+\frac{(x-\alpha)^2}{1\cdot2}f''(\alpha) \\
 &\quad+\frac{(x-\alpha)^3}{1\cdot2\cdot3}f'''(\alpha)+\cdots.
\end{aligned}}

If we again assume that $f(\alpha)$ vanishes, we get
\[f_1(x)=f'(\alpha)+\frac{x-\alpha}{1\cdot2}f''(\alpha)+\frac{(x-\alpha)^2}{1\cdot2\cdot3}f'''(\alpha)+\cdots,\]
and hence
\[f_1(\alpha)=f'(\alpha).\]

Thus $\alpha$ is a double root of $f(x)$ if $f(\alpha)$ and $f'(\alpha)$ vanish together. Formula \Go{\Here-e-1-30-4}{(4)} also shows that only under this assumption is $f(x)$ divisible by $(x-\alpha)^2$. This reasoning can be carried further, and leads to the theorem

III. \emph{The necessary and sufficient condition for $\alpha$ to be an $m$-fold root of $f(x)$ is that $f(\alpha),\Br f'(\alpha),\Br f''(\alpha),\Br \ldots\Br  f^{(m-1)}(\alpha)$ vanish and $f^{(m)}(\alpha)$ does not vanish.}

\WSec{1}{31}{Continuity of integral functions.}{Continuity of integral functions.}
If, as before,
\[f(x)=a_0x^n+a_1x^{n-1}+\cdots+a_n\]
is an integral function of $x$, we first prove the following theorem:

\NFolio{1}{104}IV. \emph{$f(x)$ becomes infinitely large along with $x$.}

This means that if $C$ is any given positive number, we can choose the positive number $R$ so that
\[|f(x)|>C\]
whenever the absolute value of $x$ becomes greater than $R$. Or, to put it geometrically, we can draw a circle about the origin in the $x$-plane such that outside it the absolute value of $f(x)$ no longer falls below $C$, however large we take $C$ to be. The theorem is clear for a simple power $x^n$: if $r$ is the absolute value of $x$, then $r^n$ is the absolute value of $x^n$, and $r^n$, as soon as $r$ is greater than $1$, is greater than $r$ and so grows to infinity with $r$.

To prove the theorem in general, we denote the absolute values of $x,a_0,a_1,a_2\ldots a_n$ by $r,c_0,c_1,c_2\ldots c_n$. Then
\Weq{e-1-31-2}{2}{|f(x)|=r^n\left|a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right|,}
and since, by the theorems proved in the Introduction, the absolute value of a sum can be no smaller than the difference and no greater than the sum of the absolute values of its terms, we have
\[\begin{aligned}
\left|a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\right|
 &\geqq c_0-\left|\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right| \\
 &\geqq c_0-\frac{c_1}{r}-\frac{c_2}{r^2}-\cdots\frac{c_n}{r^n}.
\end{aligned}\]

Since the $c_0,c_1\ldots c_n$ are fixed constants, we can choose $R$ so large that, as soon as $r>R$,
\[\frac{c_1}{r}+\frac{c_2}{r^2}+\cdots\frac{c_n}{r^n}\]
is as small as we please, for example less than $\tfrac12c_0$. Then
\[\left|a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\right|>\tfrac12c_0,
\Sic{1x16}\]
and so by \Go{\Here-e-1-31-2}{(2)},
\[|f(x)|>\tfrac12c_0R^n.\]
Hence, if we take
\[R^n>\frac{2C}{c_0},\]
\Weq{}{3}{\Folio{1}{105}|f(x)|>C.}
This brings us to the theorem

V. \emph{$f(x)$ is a continuous function of $x$.}

This is what it means: if the absolute value of $x$ is less than an arbitrarily chosen finite quantity $R$, then however small the positive quantity $\omega$ is taken to be, we can find a positive quantity $\varepsilon$ such that
\Weq{e-1-31-4}{4}{|f(x+h)-f(x)|<\omega}
as long as the absolute value $\varrho$ of $h$ is less than $\varepsilon$, and do so in such a way that $\varepsilon$ depends only on the choice of $\omega$, not on $x$.

By \Go{\Here-e-1-13-2}{\S~13, (2)}, we have
\Weq{e-1-31-5}{5}{\begin{aligned}
f(x+h)-f(x)&=h f'(x)+\frac{h^2}{1\cdot2}f''(x)+\cdots\frac{h^n}{\Pi(n)}f^{(n)}(x)\\
 &=h\left\{f'(x)+\frac{h}{2}f''(x)+\cdots+a_0h^{n-1}\right\}.
\end{aligned}}

Now if we take the absolute value of $h$ to be less than $1$, the absolute value of the quantity in braces,
\Weq{e-1-31-6}{6}{f'(x)+\frac{h}{2}f''(x)+\cdots+a_0h^{n-1},}
is less than a certain nonzero number $k$. We get this number by replacing $h$ in \Go{\Here-e-1-31-6}{(6)} by $1$, the coefficients $a_0,a_1\ldots a_{n-1}$ by their absolute values, and $x$ by $R$, since this replaces each individual term of the sum \Go{\Here-e-1-31-6}{(6)} by its absolute value or by a greater number. If we choose $\varepsilon$ so small that
\[\varepsilon k<\omega,\]
then by \Go{\Here-e-1-31-5}{(5)} the requirement \Go{\Here-e-1-31-4}{(4)} is met as long as
\[\varrho<\varepsilon.\]

We can also put the theorem on the continuity of the function $f(x)$ in a slightly different form that will be important later. By the theorem that the absolute value of a sum of two terms lies between the sum and the difference of their absolute values (cf. Introduction, \Go{\Here-f-1-19}{p. 19}), we get from \Go{\Here-e-1-31-5}{(5)}, on setting
\[\Folio{1}{106}\varphi(h)=h f'(x)+\frac{h^2}{1\cdot2}f''(x)+\cdots+h^n a_0,\]
the inequalities
\[|f(x)|-|\varphi(h)|<|f(x+h)|<|f(x)|+|\varphi(h)|,\]
or
\[-|\varphi(h)|<|f(x+h)|-|f(x)|<|\varphi(h)|.\]

Now if $\varrho<\varepsilon$, then $|\varphi(h)|<\omega$, and so we can also say

VI. \emph{The absolute value of the difference}
\[|f(x+h)|-|f(x)|\]
\emph{is less than any given quantity $\omega$ as soon as the absolute value of $h$ is less than a sufficiently small $\varepsilon$.}

We can further conclude that if we put $x=y+iz$ and take $h$ either real or purely imaginary, $|f(y+zi)|$ is a continuous function of $y$ for fixed $z$ and a continuous function of $z$ for fixed $y$.

VII. \emph{If the coefficients $a_0,a_1\ldots a_n$ and the variable $x$ are real, we can take $x$ so large in absolute value that the sign of $f(x)$ agrees with the sign of the first term $a_0x^n$. Thus, for positive $a_0$, it is positive when $n$ is even, and when $n$ is odd it is negative for negative $x$ and positive for positive $x$.}

For in
\[f(x)=x^n\left(a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots\frac{a_n}{x^n}\right)\]
we can take $x$ so large in absolute value that the absolute value of
\[\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\]
falls below that of $a_0$, so that the expression in parentheses
\[a_0+\frac{a_1}{x}+\frac{a_2}{x^2}+\cdots+\frac{a_n}{x^n}\]
has the sign of $a_0$, and keeps it for every $x$ of greater absolute value.

\NextFolio{1}{107}\WSec{1}{32}{Changes of sign of $f(x)$. Roots of equations of odd degree and of pure equations.}{Changes of sign of f(x). Roots of equations of odd degree and of pure equations.}
On the strength of the theorems of the preceding section we can prove the following important theorem.

VIII. \emph{If the coefficients of $f(x)$ are real and there are two real values $a,b$ of $x$ for which $f(a)$ and $f(b)$ have opposite signs, then between $a$ and $b$ there is at least one root $\xi$ of the equation $f(x)=0$.}

Let us assume that $a<b$, that $f(a)$ is negative, and that $f(b)$ is positive. We divide the numbers between $a$ and $b$ into two parts $\mathfrak A$ and $\mathfrak B$ as follows: a number $\alpha$ belongs to $\mathfrak A$ if between $\alpha$ and $a$, including the endpoints, there is \emph{no $x$ for which $f(x)$ is positive}, and a number $\beta$ belongs to $\mathfrak B$ if between $\beta$ and $a$ there is at least \emph{one value of $x$ for which $f(x)$ is positive}. Obviously there is no third possibility, so every number between $a$ and $b$ is in $\mathfrak A$ or $\mathfrak B$. We also put the numbers less than $a$ in $\mathfrak A$ and those greater than $b$ in $\mathfrak B$.

If $\alpha$ belongs to $\mathfrak A$, then so does every $x$ less than $\alpha$, and if $\beta$ belongs to $\mathfrak B$, then so does every greater $x$.

\emph{Thus every $\beta$ is greater than every} $\alpha$, and the two sets of numbers $\mathfrak A$, $\mathfrak B$ form a \emph{cut} (Introduction, \Go{\Here-f-1-5}{p. 5}) generated by a number $\xi$, so that \emph{every number} $\alpha$ less than $\xi$ belongs to $\mathfrak A$ and \emph{every number} $\beta$ greater than $\xi$ belongs to $\mathfrak B$.

Now if for some number $x_0$ the value of $f(x_0)$ is negative or positive, by V of the preceding section we can choose a positive quantity $\varepsilon$ such that for every $x$ between $x_0-\varepsilon$ and $x_0+\varepsilon$ the values of $f(x)$ are always negative or always positive. It follows that $f(\xi)$ can be neither negative nor positive and so must be zero. For if $f(\xi)$ were negative, $f(x)$ would also be negative between $\xi$ and $\xi+\varepsilon$; these values would then belong to $\mathfrak A$, even though they are greater than $\xi$. And if $f(\xi)$ were positive, $f(x)$ would be positive as long as $x$ is between $\xi-\varepsilon$ and $\xi$; these values, though less than $\xi$, would then belong to $\mathfrak B$. Both are impossible by the definition of
\NFolio{1}{108}$\xi$. We can argue in much the same way if $f(a)$ is positive and $f(b)$ negative, and so our theorem is proved.

We draw two important consequences from this: if $f(\xi)$ vanishes, we can find an interval
\[\xi-\varepsilon<x<\xi+\varepsilon\]
in which $f(x)$ does not vanish except at $x=\xi$. There are then four possibilities for the signs of $f(x)$ in the two intervals $\xi-\varepsilon<x<\xi$ and $\xi<x<\xi+\varepsilon$, set out in the following table:
\[\begin{array}{lcc}
&\multicolumn{2}{c}{\xi-\varepsilon<\xi<\xi+\varepsilon}\\
1.\ f(x)&+&-\\
2.\ f(x)&-&+\\
3.\ f(x)&+&+\\
4.\ f(x)&-&-.
\end{array}\]

If $f^{(\nu)}(x)$ is the first of the derivatives of $f(x)$ that is nonzero for $x=\xi$, then the formula [\Go{\Here-e-1-13-2}{\S~13, (2)}]
\[f(\xi+h)=\frac{h^\nu}{\Pi(\nu)}f^{(\nu)}(\xi)+\cdots\]
shows that these four cases are distinguished as follows:
\[\begin{array}{lll}
1.&\nu\text{ odd}& f^{(\nu)}(\xi)<0\\
2.&\nu\text{ odd}& f^{(\nu)}(\xi)>0\\
3.&\nu\text{ even}& f^{(\nu)}(\xi)>0\\
4.&\nu\text{ even}& f^{(\nu)}(\xi)<0.
\end{array}\]

We say that in the first case $f(x)$ passes through zero \emph{decreasing}, and in the second \emph{increasing}. In case 3, $f(\xi)=0$ is a \emph{minimum}, and in case 4 a \emph{maximum}.

In particular, if $f'(\xi)$ is nonzero, and hence $\xi$ is a simple root, the positive or negative sign of $f'(\xi)$ tells us whether the function $f(x)$ increases or decreases as \emph{$x$ passes through} $\xi$.

With these tools we prove two more important theorems.

IX. \emph{The equation}
\[x^n-a=0\]
\emph{has, if $a$ is a positive number, one and only one positive root.}

\NFolio{1}{109}For if we set
\Weq{e-1-32-1}{1}{f(x)=x^n-a,}
then by \Go{\Here-s-1-31}{\S~31}, VII, $f(x)$ is positive for a sufficiently large positive $x$, and negative for $x=0$. So there is a positive value of $x$, denoted by $\sqrt[n]{a}$, for which $f(x)$ vanishes.

But there can be only one such value, since $x^n$ keeps increasing with $x$ as long as $x$ stays positive.

If $n$ is odd, then for negative $a$ there is also one and only one negative root of \Go{\Here-e-1-32-1}{(1)}, which we prove in the same way.

X. \emph{An equation of odd degree with real coefficients always has at least one real root.}

For by theorem VII, if the degree is odd, $f(x)$ can take both positive and negative values, so by VIII, $f(x)=0$ has a root. Finally we prove

XI. \emph{A \Example{136}pure equation always has a root.}

By a pure equation we mean an equation of the form
\Weq{}{2}{x^n-a=0,}
where $a$ is an arbitrary complex quantity.

We have already proved that this equation always has a root for real positive $a$, and for $a=0$ it is obviously satisfied by $x=0$.

The general proof can be divided into two parts: it is enough to take first $n=2$, then $n$ odd. For if the quantities $\sqrt[n]{a}$ and $\sqrt[2]{a}$, or $\sqrt{a}$, exist for every $a$, then the existence of
\[\sqrt[2n]{a}=\sqrt[2]{\sqrt[n]{a}},\qquad \sqrt[4n]{a}=\sqrt[2]{\sqrt[2n]{a}}\ldots,\]
and thus of $\sqrt[n]{a}$ for any $n$ at all, is assured. It would even be enough to prove the existence of $\sqrt[n]{a}$ for the case in which $n$ is prime. But for now there is no particular advantage in that.

We denote the complex quantity $a$ by $b+ci$ and, since $x$ will in general also be complex, set
\[x=y+iz.\]

\NFolio{1}{110}Then we must first show that
\Weq{e-1-32-3}{3}{(y+iz)^2=b+ic,}
whatever real values $b,c$ may have, can be satisfied by real $y,z$. But equation \Go{\Here-e-1-32-3}{(3)} is satisfied if
\Weq{e-1-32-4}{4}{y^2-z^2=b,
\qquad 2yz=c,}
so that
\[(y^2+z^2)^2=b^2+c^2\]
and hence
\Weq{e-1-32-5}{5}{y^2+z^2=\sqrt{b^2+c^2}.}
By IX there always exists \emph{one} positive square root $\sqrt{b^2+c^2}$.

Now from \Go{\Here-e-1-32-4}{(4)} and \Go{\Here-e-1-32-5}{(5)} it follows that
\[y^2=\frac{b+\sqrt{b^2+c^2}}{2},\qquad
z^2=\frac{-b+\sqrt{b^2+c^2}}{2},\]
and both quantities $\pm b+\sqrt{b^2+c^2}$ are obviously positive, since $b^2+c^2\geqq b^2$\Sic{1x17} and so also $\sqrt{b^2+c^2}\geqq\sqrt{b^2}$\Sic{1x18}. This gives
\[\begin{aligned}
y&=\pm\sqrt{\frac{b+\sqrt{b^2+c^2}}{2}} \\
z&=\pm\sqrt{\frac{-b+\sqrt{b^2+c^2}}{2}},
\end{aligned}\]
but one sign is determined by the other through the condition
\[2yz=c;\]
one of the two signs, however, remains arbitrary, so that we get not merely one but two (opposite) solutions of \Go{\Here-e-1-32-3}{(3)}.

Next let $n$ be odd. We take the equation to be solved in the form
\Weq{e-1-32-6}{6}{(y+iz)^n=b+ci.}

If $c=0$, so that $a$ is real, we can set $z=0$ and get by IX a real value of $x$. But if we take $c$ to be nonzero, then \Go{\Here-e-1-32-6}{(6)} gives (Introduction, \Go{\Here-f-1-19}{p. 19})
\Weq{e-1-32-7}{7}{(y-iz)^n=b-ci.}

If we multiply equations \Go{\Here-e-1-32-6}{(6)}, \Go{\Here-e-1-32-7}{(7)} together, we get
\[(y^2+z^2)^n=b^2+c^2,\]
and hence (by IX)
\Weq{e-1-32-8}{8}{\Folio{1}{111}y^2+z^2=\sqrt[n]{b^2+c^2},}
which determines the absolute value of $x$. Moreover, \Go{\Here-e-1-32-6}{(6)} and \Go{\Here-e-1-32-7}{(7)} give
\Weq{e-1-32-9}{9}{\varphi(y,z)=\frac{(y-iz)^n(b+ic)-(y+iz)^n(b-ic)}{2i}=0.}

Now $\varphi(y,z)$ is an \emph{integral homogeneous} function of the $n^{\text{th}}$ degree in the two variables $y,z$, and indeed with \emph{real coefficients} (since interchanging $i$ and $-i$ leaves $\varphi(y,z)$ unchanged). If we arrange it in descending powers of $y$, the first term is $cy^n$, which is nonzero by assumption. So if we set
\[y=\lambda z,\]
we get from \Go{\Here-e-1-32-9}{(9)}
\Weq{}{10}{\varphi(\lambda,1)=0,}
an equation of the $n^{\text{th}}$ degree for $\lambda$, which by X certainly has a root. Once $\lambda$ has been found, it follows from \Go{\Here-e-1-32-8}{(8)} that
\Weq{e-1-32-11}{11}{z=\sqrt{\frac{\sqrt[n]{b^2+c^2}}{1+\lambda^2}},\qquad
y=\lambda\sqrt{\frac{\sqrt[n]{b^2+c^2}}{1+\lambda^2}}.}

This does indeed satisfy equations \Go{\Here-e-1-32-8}{(8)}, \Go{\Here-e-1-32-9}{(9)}. But from \Go{\Here-e-1-32-9}{(9)} it follows that
\[\frac{(y+iz)^n}{b+ic}=\frac{(y-iz)^n}{b-ic},\]
and from \Go{\Here-e-1-32-8}{(8)} that the common value of these two fractions is $\pm 1$. We therefore have
\[(y+iz)^n=\pm(b+ci),\qquad (y-iz)^n=\pm(b-ci),\]
and so the sign of the square root in \Go{\Here-e-1-32-11}{(11)} can be chosen to make equations \Go{\Here-e-1-32-6}{(6)} and \Go{\Here-e-1-32-7}{(7)} hold.

\WSec{1}{33}{Solution of pure equations by trigonometric functions.}{Solution of pure equations by trigonometric functions.}
We can show much more fully and simply that a pure equation can be solved if we take the trigonometric functions and their simplest properties as known. These functions are, to be sure, foreign to
\NFolio{1}{112}algebra proper, and so it is more satisfying to answer the questions \emph{of principle} without their help, as we have done above and shall do again later. But for applications and for a picture we can grasp more readily, we do not want to do without this aid.

If $b,c$ are real numbers, let us set
\Weq{}{1}{b=r\cos\varphi,
\qquad c=r\sin\varphi.}
If we take $r$ positive, this determines the angle $\varphi$ up to a multiple of $2\pi$. It will be completely determined if we fix an interval of length $2\pi$ in which it is to lie, for example:
\[-\pi<\varphi\leqq \pi.\]

Geometrically, $r,\varphi$ are the polar coordinates of the point whose rectangular coordinates are $b,c$.

The quantity $r$ is the absolute value of the complex quantity $a=b+ci$, and we will call $\varphi$ the \emph{phase} of this complex quantity.

The product of two complex quantities
\Weq{}{2}{\begin{aligned}
a&=r(\cos\varphi+i\sin\varphi)\\
a'&=r'(\cos\varphi'+i\sin\varphi'),
\end{aligned}}
takes the form
\Weq{e-1-33-3}{3}{aa'=rr'[\cos(\varphi+\varphi')+i\sin(\varphi+\varphi')],}
and from this, if $n$ is an arbitrary positive (or even negative) integer, we get the theorem named after de Moivre:
\Weq{e-1-33-4}{4}{(\cos\varphi+i\sin\varphi)^n=\cos n\varphi+i\sin n\varphi.}
This theorem led to treating the quantity $\cos\varphi+i\sin\varphi$ as an exponential function with an imaginary exponent and hence to writing
\[\cos\varphi+i\sin\varphi=e^{i\varphi}.\]
This gives formulas \Go{\Here-e-1-33-3}{(3)} and \Go{\Here-e-1-33-4}{(4)} the form
\Weq{}{5}{e^{i\varphi}e^{i\varphi'}=e^{i(\varphi+\varphi')},\qquad (e^{i\varphi})^n=e^{in\varphi}.}

If, then, we set
\Weq{}{6}{a=r(\cos\varphi+i\sin\varphi)}
and take $\sqrt[n]{r}$ to mean the positive value, shown in \Go{\Here-s-1-32}{\S~32}, IX to exist and to be uniquely determined, whose $n^{\text{th}}$ power is $=r$, then
\Weq{}{7}{\Folio{1}{113}x=\sqrt[n]{r}\left(\cos\frac{\varphi}{n}+i\sin\frac{\varphi}{n}\right)}
is a quantity whose $n^{\text{th}}$ power is $=a$, and thus a root of the equation
\Weq{e-1-33-8}{8}{x^n=a,}
where $n$ is an arbitrary positive integer. The same requirement is also met by each of the values
\Weq{e-1-33-9}{9}{x_k=\sqrt[n]{r}\left[\cos\left(\frac{\varphi+2k\pi}{n}\right)+i\sin\left(\frac{\varphi+2k\pi}{n}\right)\right],}
where $k$ is an arbitrary integer. But \Go{\Here-e-1-33-9}{(9)} contains $n$ distinct values and no more, and we get them by setting
\Weq{e-1-33-10}{10}{k=0,1,2,\ldots n-1.}
For if we increase $k$ by a multiple of $n$, the value of \Go{\Here-e-1-33-9}{(9)} does not change, whereas the $n$ values in \Go{\Here-e-1-33-10}{(10)} give distinct values of $x$, since they have different phases.

\emph{Equation \Go{\Here-e-1-33-8}{(8)} thus has not just one root but $n$ distinct roots}.

The geometric images of the values $x_k$ all lie on a circle of radius $\sqrt[n]{r}$, at angular intervals of $2\pi:n$. We get the first of these points by dividing the given angle $\varphi$ into $n$ equal parts. The radius $\sqrt[n]{r}$ is greater or less than $r$ according as $r$ is less or greater than $1$. The accompanying Fig.~1 illustrates these relations for $n=3$ on the assumption that $r>1$.

\FigLine{\Fig{1}}

We can get the different values of $x_k$ by multiplying the first of them,
\[x_0=\sqrt[n]{r}\left(\cos\frac{\varphi}{n}+i\sin\frac{\varphi}{n}\right),\]
by the different values of
\Weq{}{11}{\Folio{1}{114}\varepsilon_k=\cos\frac{2k\pi}{n}+i\sin\frac{2k\pi}{n}.}
The quantities $\varepsilon_k$ are roots of the equation
\Weq{}{12}{x^n=1,}
and are called the $n^{\text{th}}$ \Example{37}\emph{roots of unity}. There are $n$ and only $n$ distinct values; for odd $n$ only one (for $k=0$) is real, and for even $n$ two (for $k=0$ and $k=\frac n2$) are real.

The geometric images of the $n^{\text{th}}$ roots of unity are the vertices of a regular $n$-gon inscribed in the circle of radius $1$. How to determine them algebraically is the subject of \emph{cyclotomy}. Let us denote the value of $\varepsilon_k$ for $k=1$ by $\varepsilon$, setting
\[\varepsilon=\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n}.\]
Then de Moivre's theorem gives
\[\varepsilon_k=\varepsilon^k,\]
so that all the $n^{\text{th}}$ roots of unity are expressed as powers of one of them.

\WSec{1}{34}{Freeing an equation of its second term.}{Freeing an equation of its second term.}
Now that we know for certain that the roots of pure equations exist, we can prove that equations of the second, third, and fourth degrees, or, as they are also called, quadratic, cubic, and biquadratic equations, have roots, by reducing the task of finding their roots to solving \emph{pure equations}. We shall return to this question later from various more general points of view, but here we will briefly discuss the older methods of solution. Though they give little insight into how these questions fit together in general, they are very simple to apply. They give the impression that the method might be extended to equations of higher degree, but this is not the case. First, the following general observation. If for simplicity we take the coefficient of $x^n$ in the function
\Weq{}{1}{\Folio{1}{115}f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n}
to be $1$, as we can in general do by dividing by the coefficient of $x^n$, then by a simple substitution
\Weq{e-1-34-2}{2}{x=y-\frac{a_1}{n},}
we can transform $f(x)$ into another function of the $n^{\text{th}}$ degree, $\varphi(y)$, in which the second term $y^{n-1}$ does not occur; for by the binomial theorem we have
\[\begin{aligned}
x^n&=y^n-a_1y^{n-1}+\frac{n-1}{2n}a_1^2y^{n-2}+\cdots \\
x^{n-1}&=y^{n-1}-\frac{n-1}{n}a_1y^{n-2}+\cdots \\
x^{n-2}&=y^{n-2}-\cdots,
\end{aligned}\]
and so
\[f(x)=y^n+\left(a_2-\frac{n-1}{2n}a_1^2\right)y^{n-2}+\cdots .\]

If we actually carry out the transformation for the cases $n=2,3,4$, we get
\Weq{}{3}{\begin{array}{rcl}
n=2 & \varphi(y)&=y^2+a\\[0.25em]
n=3 & \varphi(y)&=y^3+ay+b\\[0.25em]
n=4 & \varphi(y)&=y^4+ay^2+by+c,
\end{array}}
if we set
\Weq{e-1-34-4}{4}{\begin{array}{rcll}
\text{for }n=2:&& a&=-\dfrac{a_1^2}{4}+a_2,\\[0.75em]
\text{for }n=3:&& a&=-\dfrac{a_1^2}{3}+a_2\\[0.75em]
&& b&=\dfrac{2a_1^3}{27}-\dfrac{a_1a_2}{3}+a_3,\\[0.75em]
\text{for }n=4:&& a&=-\dfrac{3a_1^2}{8}+a_2\\[0.75em]
&& b&=\dfrac{a_1^3}{8}-\dfrac{a_1a_2}{2}+a_3\\[0.75em]
&& c&=-\dfrac{3a_1^4}{256}+\dfrac{a_1^2a_2}{16}-\dfrac{a_1a_3}{4}+a_4,
\end{array}}
and \Go{\Here-e-1-34-2}{(2)} reduces the solution of the equation $f(x)=0$ to that of $\varphi(y)=0$. This gives, first, for $n=2$,
\NFolio{1}{116}\[y=\pm\sqrt{-a},\]
and hence
\[x=-\frac{a_1}{2}\pm\sqrt{\frac{a_1^2}{4}-a_2}
   =\frac{-a_1\pm\sqrt{a_1^2-4a_2}}{2}.\]

We thus have two roots:
\Weq{}{5}{\begin{aligned}
\alpha&=\frac{-a_1+\sqrt{a_1^2-4a_2}}{2} \\
\beta&=\frac{-a_1-\sqrt{a_1^2-4a_2}}{2}.
\end{aligned}}

\WSec{1}{35}{Cubic equations. Cardano's formula.}{Cubic equations. Cardano’s formula.}
We take the \emph{equation of the third degree} in the reduced form
\Weq{e-1-35-1}{1}{y^3+ay+b=0}
and introduce two new unknowns $u,v$ by setting
\Weq{}{2}{y=u+v.}
Substituting this in \Go{\Here-e-1-35-1}{(1)} gives
\Weq{e-1-35-3}{3}{u^3+v^3+(3uv+a)(u+v)+b=0.}

We determine one of the two quantities $u,v$ in terms of the other by the equation
\Weq{e-1-35-4}{4}{3uv=-a,}
and from \Go{\Here-e-1-35-3}{(3)} we get
\Weq{e-1-35-5}{5}{u^3+v^3=-b.}

But from \Go{\Here-e-1-35-4}{(4)} and \Go{\Here-e-1-35-5}{(5)}, $u^3$ and $v^3$ can be found by taking a square root. For we have
\Weq{e-1-35-6}{6}{\begin{aligned}
 (u^3-v^3)^2&=(u^3+v^3)^2-4u^3v^3 \\
 &=b^2+\frac{4a^3}{27}.
\end{aligned}}

If for brevity we set
\Weq{}{7}{R=\frac{b^2}{4}+\frac{a^3}{27},}
we find
\[u^3-v^3=2\sqrt R.\]

\NFolio{1}{117}We choose one of the two signs for $\sqrt R$ and get, by \Go{\Here-e-1-35-5}{(5)},
\Weq{e-1-35-8}{8}{\begin{array}{rclcrcl}
u^3&=&-\dfrac b2+\sqrt R,&& v^3&=&-\dfrac b2-\sqrt R,\\[0.75em]
u&=&\sqrt[3]{\dfrac{-b}{2}+\sqrt R},&& v&=&\sqrt[3]{\dfrac{-b}{2}-\sqrt R},
\end{array}}
and hence
\Weq{e-1-35-9}{9}{y=\sqrt[3]{\frac{-b}{2}+\sqrt R}+\sqrt[3]{\frac{-b}{2}-\sqrt R}.}

Multiplying the two expressions \Go{\Here-e-1-35-8}{(8)} gives
\[u^3v^3=-\frac{a^3}{27}\]
and shows that, if we take one particular value among the three values of the cube root for $u$, then
\Weq{}{10}{v=\frac{-a}{3u}=\frac{-a}{3\sqrt[3]{\dfrac{-b}{2}+\sqrt R}}\Sic{1x19}}
is in any case one of the three values of $\sqrt[3]{\dfrac{-b}{2}-\sqrt R}$. But it follows from \Go{\Here-e-1-35-4}{(4)} \emph{that only if we take this value for $v$} does $y=u+v$ satisfy equation \Go{\Here-e-1-35-1}{(1)}. In this way, corresponding to the three values of $u$, we get \emph{three roots} of equation \Go{\Here-e-1-35-1}{(1)}. But the existence of \emph{one} root of the cubic equation already implies the existence of three, since we have already shown that the quadratic equation has two roots.

To deduce the other two roots from the one root \Go{\Here-e-1-35-9}{(9)}, we set
\[\alpha=u+v\]
and divide $y^3+ay+b$ by $y-\alpha$. The quotient, whose roots are the other two roots $\beta,\gamma$ of the cubic equation \Go{\Here-e-1-35-1}{(1)}, is
\[y^2+\alpha y+\alpha^2+a=0,\]
from which, by \Go{\Here-e-1-34-4}{(4) of the preceding section}, we find
\[y=\frac{-\alpha\pm\sqrt{-3\alpha^2-4a}}{2}.\]
Substituting $\alpha=u+v$ and, by \Go{\Here-e-1-35-4}{(4)}, $a=-3uv$ here gives
\[\Folio{1}{118}\begin{aligned}
y&=\frac{-(u+v)\pm\sqrt{-3(u+v)^2+12uv}}{2} \\
 &=\frac{-(u+v)\pm\sqrt{-3}\,(u-v)}{2}.
\end{aligned}\]

So if we set
\Weq{}{11}{\varepsilon=\frac{-1+\sqrt{-3}}{2},}
from which it follows that
\Weq{}{12}{\begin{aligned}
\varepsilon^3&=1 \\
\varepsilon^2+\varepsilon+1&=0 \\
\varepsilon^2&=\frac{-1-\sqrt{-3}}{2},
\end{aligned}}
we get the three roots of the cubic equation \Go{\Here-e-1-35-1}{(1)}\Sic{1x20}:
\Weq{}{13}{\begin{array}{rcl}
\alpha&=&u+v\\
\beta&=&\varepsilon u+\varepsilon^2v\\
\gamma&=&\varepsilon^2u+\varepsilon v.
\end{array}}

Here $\varepsilon$ is a cube root of unity different from $1$, expressed algebraically without the trigonometric functions. If we substitute $\varepsilon u$ or $\varepsilon^2u$ for $u$, and so $\varepsilon^2v$, $\varepsilon v$ for $v$, the three quantities $\alpha,\beta,\gamma$ change places with one another.

The expression \Go{\Here-e-1-35-9}{(9)} for the root of a cubic equation is called \Example{15}\emph{Cardano's formula}.

\WSec{1}{36}{Cayley's expression for Cardano's formula.}{Cayley’s expression for Cardano’s formula.}
Every cube root, as we have seen, has three distinct values, which we can get from one of them by multiplying by $1,\varepsilon,\varepsilon^2$. Thus each of the two quantities $u,v$, as defined by \Go{\Here-e-1-35-8}{(8), \S~35}, also has three values, and the sum $u+v$, if we take only conditions \Go{\Here-e-1-35-8}{(8)} into account, therefore has \emph{nine distinct} values. But only three of them give solutions of the cubic equation, and only by bringing in relation \Go{\Here-e-1-35-4}{(4), \S~35},
\Weq{e-1-36-1}{1}{3uv=-a,}
do we pick out the usable ones among the nine values.
\NFolio{1}{119}This is a shortcoming of Cardano's formula, which for that reason does not yet suffice \emph{on its own} to give the roots of the cubic equation unambiguously. Cayley remedied this shortcoming with the following expression. Define two new quantities $\xi,\eta$ by the equations
\Weq{e-1-36-2}{2}{u=\xi^2\eta,
\qquad
v=\xi\eta^2.}
Multiplying and using \Go{\Here-e-1-36-1}{(1)} gives
\Weq{}{3}{\xi\eta=\sqrt[3]{\frac{-a}{3}};}
consequently, if we put this value into \Go{\Here-e-1-36-2}{(2)} and substitute for $u,v$ their expressions in \Go{\Here-e-1-35-8}{\S~35, (8)}, we have
\Weq{}{4}{\xi=\sqrt[3]{\frac{3b}{2a}+\sqrt{\frac{9b^2}{4a^2}+\frac a3}},\qquad
\eta=\sqrt[3]{\frac{3b}{2a}-\sqrt{\frac{9b^2}{4a^2}+\frac a3}}.}
And if we now put the root $y$ of the cubic equation in the form
\Weq{}{5}{y=\xi\eta(\xi+\eta),}
we get an expression that, when we independently replace $\xi$ by $\xi,\varepsilon\xi,\varepsilon^2\xi$ and $\eta$ by $\eta,\Br \varepsilon\eta,\Br \varepsilon^2\eta$, takes not nine but \emph{only the three values}
\[\begin{array}{c}
\xi^2\eta+\xi\eta^2\\
\varepsilon\xi^2\eta+\varepsilon^2\xi\eta^2\\
\varepsilon^2\xi^2\eta+\varepsilon\xi\eta^2.
\end{array}\]
\footnote{Cayley, Phil. Mag. vol.~XXI, 1861. Collected\Sic{1x21} mathematical papers vol.~V, No.~310.}.

\WSec{1}{37}{The \Example{14}biquadratic equation.}{The biquadratic equation.}
A path like the one used to solve the cubic equation by Cardano's formula can be taken to solve the equation of the fourth degree
\Weq{e-1-37-1}{1}{y^4+ay^2+by+c=0.}

We set
\NFolio{1}{120}\[2y=u+v+w\]
and find, if for brevity we set
\Weq{e-1-37-2}{2}{s=u^2+v^2+w^2,\qquad
t=v^2w^2+w^2u^2+u^2v^2,}
that
\[\begin{aligned}
 4y^2&=s+2(vw+wu+uv) \\
 16y^4&=s^2+4s(vw+wu+uv)+4t \\
 &\quad+8uvw(u+v+w).
\end{aligned}\]
Substituting this in \Go{\Here-e-1-37-1}{(1)} gives
\[\begin{aligned}
s^2+4t+4as+16c+8(uvw+b)(u+v+w)& \\
 {}+4(s+2a)(vw+wu+uv)&=0.
\end{aligned}\]

But this equation is satisfied if we assume
\[s+2a=0,\qquad uvw+b=0,\qquad s^2+4t+4as+16c=0.\]

With the help of the first of these three equations, the third becomes
\[t=a^2-4c,\]
and if we put back the values \Go{\Here-e-1-37-2}{(2)} for $s,t$, we get
\Weq{e-1-37-3}{3}{\begin{array}{rcl}
u^2+v^2+w^2&=&-2a\\
v^2w^2+w^2u^2+u^2v^2&=&a^2-4c\\
uvw&=&-b.
\end{array}}

By \Go{\Here-s-1-7}{\S~7} these equations are satisfied if and only if $u^2,v^2,w^2$ are the roots of the cubic equation
\Weq{e-1-37-4}{4}{z^3+2az^2+(a^2-4c)z-b^2=0,}
and the signs of $u,v,w$ are chosen to satisfy the last of equations \Go{\Here-e-1-37-3}{(3)}. This last condition still allows four different choices of signs, so we get the four roots of the biquadratic equation as follows:
\Weq{e-1-37-5}{5}{\begin{array}{rcl}
2\alpha&=&u+v+w\\
2\beta&=&u-v-w\\
2\gamma&=&-u+v-w\\
2\delta&=&-u-v+w.
\end{array}}

This reduces the solution of the biquadratic equation to that of the cubic equation \Go{\Here-e-1-37-4}{(4)}.

This equation is called a \Example{24}\emph{cubic resolvent} of the biquadratic equation.

\NextFolio{1}{121}\WSec{1}{38}{Proof of the fundamental theorem.}{Proof of the fundamental theorem.}
We turn now to the proof of the \emph{fundamental theorem of algebra}, that every equation $f(x)=0$ has at least one root. We begin with a few general theorems:

1. \emph{If $S$ is any system of real numbers all greater than a given positive or negative number $C$ (that is, a system that contains no infinite negative numbers), then there is a greatest lower bound for the numbers $S$.}

By a \emph{greatest lower bound} $g$ we mean a number that no number in the system $S$ falls below, but with the further property that if $\delta$ is any given positive quantity, there is always at least one number in the system $S$ between $g$ and $g+\delta$ (including the endpoints), however small $\delta$ may be.

The proof follows at once from the fact that we can make a cut $(\mathfrak A,\mathfrak B)$ by putting a number $\alpha$ in $\mathfrak A$ if no number in the system $S$ \emph{falls below} it, and a number $\beta$ in $\mathfrak B$ if at least one number in $S$ falls below it. No number in $S$ falls below the number $g$ determined by this cut, for otherwise there would also be numbers smaller than $g$ and hence belonging to $\mathfrak A$ that nevertheless have numbers in $S$ below them. On the other hand, every number $\beta$ lying above $g$, however slightly, belongs to $\mathfrak B$ and so has a number in $S$ below it. But these are just the properties that characterize the greatest lower bound.

2. \emph{If $S'$ is a part of $S$, then the numbers $S'$ also have a greatest lower bound $g'$, and this is either equal to $g$ or greater than $g$.}

For it cannot be less than $g$, since then there would be numbers in $S'$ and hence also in $S$ that lie \emph{below} $g$.

Now let $f(x)$ be a \emph{real function} of $x$ that on the interval
\Weq{e-1-38-1}{1}{a\leqq x\leqq b}
\NFolio{1}{122}takes only finite values and is also \emph{continuous} on this interval. In agreement with \Go{\Here-s-1-31}{\S~31}, V and VI, this means that the absolute value of
\Weq{e-1-38-2}{2}{f(x\pm h)-f(x)}
is less than any given number $\eta$ throughout the interval if the positive $h$ is less than a certain number $\varepsilon$. (For $x=a$ we take only the upper sign in \Go{\Here-e-1-38-2}{(2)}, and for $x=b$ only the lower, so as not to go outside the interval with $x\pm h$.)

By theorem 1 the values of such a function on the interval have a greatest lower bound $g$, and we now prove the theorem:

3. \emph{The function $f(x)$ takes the value $g$ at some value $\xi$ in the interval, so that the greatest lower bound becomes a minimum of the function $f(x)$ on the interval}.

The proof is as follows. By theorem 2 the greatest lower bound of the values of the function on any part of interval \Go{\Here-e-1-38-1}{(1)} is either equal to or greater than $g$.

Now if $f(a)=g$, what we had to prove is true. If, however, $f(a)>g$, then by the continuity of $f(x)$ we can specify an interval $a\leqq x\leqq a+h$ on which $f(x)>g$ still holds, so that the greatest lower bound of $f(x)$ is greater than $g$.

We now make a cut $(\mathfrak A,\mathfrak B)$ in interval \Go{\Here-e-1-38-1}{(1)} as follows. We put a value $\alpha$ of interval \Go{\Here-e-1-38-1}{(1)} in $\mathfrak A$ if the greatest lower bound of $f(x)$ on the interval $a\leqq x\leqq \alpha$ is greater than $g$, and a value $\beta$ in $\mathfrak B$ if the greatest lower bound on the interval $a\leqq x\leqq \beta$ is equal to $g$.

The class $\mathfrak B$ may consist of the single value $b$. But then we must have $f(b)=g$, and our assertion holds for $x=b$. For if $f(b)>g$, we could choose a quantity $g'$ between $f(b)$ and $g$ and, by continuity, choose an interval $b-h\leqq x\leqq b$ on which all the values $f(x)$ are greater than $g'$; their greatest lower bound would then be equal to or greater than $g'$, and so certainly greater than $g$. But since $b-h$ belongs to $\mathfrak A$, the greatest lower bound is also greater than $g$ on the interval $a\leqq x\leqq b-h$, and hence on the whole of interval \Go{\Here-e-1-38-1}{(1)}, contrary to assumption.

\NFolio{1}{123}So if $f(b)>g$, the cut $(\mathfrak A,\mathfrak B)$ defines a number $\xi$ in the interior of interval \Go{\Here-e-1-38-1}{(1)}, and we can now show that it must satisfy
\Weq{}{3}{f(\xi)=g.}

If $f(\xi)>g$ and $f(\xi)>g'>g$, then by the continuity of $f(x)$ we can find an interval
\[\xi-h\leqq x\leqq \xi+h\]
on which all the values of the function are greater than $g'$, and so their greatest lower bound is greater than $g$. But since $\xi-h$ belongs to $\mathfrak A$, the greatest lower bound on the whole interval
\[a\leqq x\leqq \xi+h\]
is also greater than $g$, even though $\xi+h$ belongs to $\mathfrak B$. This is the contradiction.

Now let $f(x)$ be an integral rational function with arbitrary complex or real coefficients, and let the variable $x$ also be allowed to take complex values.

By \Go{\Here-s-1-31}{\S~31}, IV, if $C$ is an arbitrary positive value, we can choose the positive quantity $R$ so that
\Weq{}{4}{|f(x)|>C}
as soon as
\Weq{}{5}{|x|\geqq R.}
To picture this, we represent the region $(R)$ for the variable $x$ bounded by the inequality
\[|x|<R\]
as a disk of radius $R$ in the plane of the variable $x=y+iz$.

If we take $C$ greater than some value of $|f(x)|$ in the interior of the region $(R)$, for example greater than $|f(0)|$, then $|f(x)|$ will certainly be smaller somewhere in the interior of $(R)$ than it is on the boundary. Now the function $|f(x)|$, which we will call $X$ for short, is nowhere negative in the interior of $(R)$, so there is a greatest lower bound $g$ for the values of $X$, and we have to prove the theorem:

4. \emph{There is a value $\xi$ of $x$ in the interior of the region $(R)$ such that}
\Weq{}{6}{|f(\xi)|=g}
\NFolio{1}{124}\emph{holds, so that the greatest lower bound is a minimum here too}.

The greatest lower bound of $X$ on any part of the region is either equal to $g$ or greater than $g$.

A region of values defined by the inequalities
\Weq{}{7}{|x|\leqq R,\qquad -R\leqq y\leqq \alpha}
is shown in our Fig.~2 by the segment $(PQ\alpha Q')$, which we will call the segment $(P,\alpha)$. We first determine a value $\eta$ of $y$ by a cut $(\mathfrak A,\mathfrak B)$ as follows:

\FigLine{\Fig{2}}

A number $\alpha$ between $-R$ and $+R$ is put in $\mathfrak A$ if the greatest lower bound of $X$ on the segment $(P,\alpha)$ is greater than $g$, and a value $\beta$ is put in $\mathfrak B$ if the greatest lower bound of $X$ on the segment $(P,\beta)$ is equal to $g$. This cut $(\mathfrak A,\mathfrak B)$ defines a number $\eta$ with the property that the greatest lower bound of $X$ in the region $(P,y)$ is greater than $g$ if $y<\eta$, and equal to $g$ if $y>\eta$.

Now by \Go{\Here-s-1-31}{\S~31}, VI,
\[|f(\eta+iz)|\]
is a continuous function of $z$ on the interval
\Weq{}{8}{-\sqrt{R^2-\eta^2}\leqq z\leqq \sqrt{R^2-\eta^2},}
which is marked in Fig.~2 by $M,M'$.

So by theorem 3 this function takes a minimum value $\gamma$ at some value $\zeta$ of $z$ in this interval; thus if we set
\[\xi=\eta+i\zeta,\]
we have
\Weq{}{9}{|f(\xi)|=\gamma.}

\NFolio{1}{125}It is also easy to see now that $\gamma=g$ must hold. For since $g$ is the greatest lower bound of all the values of $X$ inside $(R)$, to begin with $\gamma$ cannot be less than $g$.

But $\gamma$ cannot be greater than $g$ either. For all the values that $X$ takes on the line segment $MM'$ are $\geqq\gamma$. Now if $\gamma>g$, we can choose a quantity $g'$ so that $\gamma>g'>g$, and by the continuity of $X$ proved in \Go{\Here-s-1-31}{\S~31}, VI, we can choose the numbers $\alpha,\beta$ so that
\[\alpha<\eta<\beta\]
and so that throughout the region $(P,\beta)-(P,\alpha)=(\alpha,\beta)$ ($QNN'Q'$ in Fig.~2), $X$ remains greater than $g'$. It follows that the greatest lower bound of $X$ in $(\alpha,\beta)$ is greater than $g$. Now since the greatest lower bound of $X$ in $(P,\alpha)$ is greater than $g$, it is also greater than $g$ in $(P,\beta)$, which is made up of $(P,\alpha)$ and $(\alpha,\beta)$. But $\beta$ belongs to $\mathfrak B$, and this would contradict the definition of $\mathfrak B$.

So the only possibility left is $\gamma=g$, which proves theorem 4, namely that there is a value $\xi$ in the interior of $(R)$ for which
\[|f(\xi)|=g\]
holds, and hence that $|f(x)|$ attains a minimum value. We now prove:

5. \emph{If $\alpha$ is any value of $x$ for which $f(\alpha)$ is different from zero, we can choose $h$ so that}
\Weq{}{10}{|f(\alpha+h)|<|f(\alpha)|}
\emph{holds.}

It then follows that, if $f(\xi)$ were different from zero, $g$ could not be the minimum of the function $|f(x)|$. But since we have proved that it is, we must have
\Weq{}{11}{f(\xi)=0,}
and $\xi$ is a root of the equation $f(x)=0$. \emph{The fundamental theorem will then have been proved}.

In proving theorem 5 we use the theorem already proved (\Go{\Here-s-1-32}{\S~32}) that a pure equation always has a root.

Some of the derivatives $f'(\alpha),f''(\alpha)\ldots$ may vanish, but the last, $f^{(n)}(\alpha)$, which is equal to $\Pi(n)a_0$, is
\NFolio{1}{126}different from zero. So suppose that $f'(\alpha),\Br f''(\alpha)\ldots\Br  f^{(m-1)}(\alpha)$ vanish and that $f^{(m)}(\alpha)$ does \emph{not} vanish. We then have by \Go{\Here-s-1-13}{\S~13}
\Weq{e-1-38-12}{12}{f(\alpha+h)=f(\alpha)+\frac{h^m}{\Pi(m)}f^{(m)}(\alpha)
 +\frac{h^{m+1}}{\Pi(m+1)}f^{(m+1)}(\alpha)+\cdots .}

We choose a positive number $\varepsilon$, as we always can by \Go{\Here-s-1-31}{\S~31}, V, so that
\Weq{e-1-38-13}{13}{\left|\frac{h}{m+1}\frac{f^{(m+1)}(\alpha)}{f^{(m)}(\alpha)}
+\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}+\cdots\right|<1}
as soon as
\Weq{}{14}{|h|<\varepsilon,}
and a positive proper fraction $\delta$ such that
\Weq{e-1-38-15}{15}{\delta |f(\alpha)|<\left|\frac{\varepsilon^m f^{(m)}(\alpha)}{\Pi(m)}\right|,}
which is likewise possible if $f(\alpha)$ does not vanish. Then we determine $h$ (using \Go{\Here-s-1-32}{\S~32}) from the equation
\Weq{e-1-38-16}{16}{\frac{h^m f^{(m)}(\alpha)}{\Pi(m)}=-\delta f(\alpha),}
from which it follows by \Go{\Here-e-1-38-15}{(15)} that
\[|h|<\varepsilon.\]
If in \Go{\Here-e-1-38-12}{(12)} we now put in the value of $h^m$ from \Go{\Here-e-1-38-16}{(16)}, we get
\[\begin{aligned}
 &f(\alpha+h)=(1-\delta)f(\alpha) \\
 &\quad-\delta f(\alpha)\left(\frac{h}{m+1}\frac{f^{(m+1)}(\alpha)}{f^{(m)}(\alpha)}
 +\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}\cdots\right),
\end{aligned}\]
so
\Weq{}{17}{\begin{aligned}
 &|f(\alpha+h)|\leqq|f(\alpha)|(1-\delta) \\
 &\quad+\delta\,|f(\alpha)|\,\biggl|\frac{hf^{(m+1)}(\alpha)}{(m+1)f^{(m)}(\alpha)}
 +\frac{h^2}{(m+1)(m+2)}\frac{f^{(m+2)}(\alpha)}{f^{(m)}(\alpha)}\cdots\biggr|,
\end{aligned}\Sic{1x23}}
and by \Go{\Here-e-1-38-13}{(13)}
\Weq{}{18}{|f(\alpha+h)|<|f(\alpha)| \qquad \text{q.\,e.\,d.}}
This completes the proof of the fundamental theorem.

\NextFolio{1}{127}\WSec{1}{39}{An algorithm for calculating the roots.}{An algorithm for calculating the roots.}
The proof in the preceding section that an algebraic equation has a root leaves nothing to be desired in cogency, but it still has one shortcoming: it does not show what steps to take to calculate a root by a convergent procedure. So we add the following considerations, meant to remedy this shortcoming, if only in theory. They give a second proof of the fundamental theorem as well, due in the main to Lipschitz (Lehrbuch der Analysis, vol.~I, \Go{\Here-s-1-61}{\S~61} ff.; I owe a simplification to a communication from Dedekind).

If the two integral rational functions $f(x)$ and $f'(x)$ have a common divisor, then by \Go{\Here-s-1-6}{\S~6} it can be found and removed by rational operations. We may therefore assume that $f(x)$ and $f'(x)$ have no common divisor and so do not both vanish at any value of $x$.

Let us now assume that we have already managed to calculate the roots of a function of the $(n-1)^{\text{th}}$ degree, and accordingly take $f'(x)$ to be decomposed into linear factors. Thus, if
\Weq{}{1}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots,}
let
\Weq{e-1-39-2}{2}{\begin{aligned}
f'(x)&=nx^{n-1}+(n-1)a_1x^{n-2}\ldots \\
 &=n(x-\beta_1)(x-\beta_2)\cdots(x-\beta_{n-1}),
\end{aligned}}
where the $\beta_1,\beta_2 \ldots\beta_{n-1}$ are taken to be known numbers, some of which may be identical. By our assumption the absolute values
\Weq{}{3}{|f(\beta_1)|,\ |f(\beta_2)|,\ldots |f(\beta_{n-1})|,}
which we denote by
\Weq{}{4}{b_1,b_2\ldots b_{n-1},}
are all different from zero. We will suppose we have chosen the notation so that $b_1$ is the smallest among them,
\NFolio{1}{128}or at any rate no greater than any of the others. By theorem 5, \Go{\Here-s-1-38}{\S~38}, we can then find a value $\alpha$ of $x$ that makes the absolute value $a$ of $f(\alpha)$ smaller than $b_1$, that is:
\Weq{}{5}{a<b_1\leqq b_2\leqq b_3\ldots\leqq b_{n-1}.}

We now bound a region $G$ for the variable $x$ in such a way that \emph{outside} this region the absolute value of $f(x)$ is always \emph{greater} than $a$, so that $G$ contains all the points $x$ at which $|f(x)|<a$ (but also some other points). By \Go{\Here-s-1-31}{\S~31}, IV, we can do this by drawing, with the origin as center, a circle $(R)$ of sufficiently large radius $R$ containing the points $\alpha,\Br \beta_1,\Br \beta_2 \ldots\Br \beta_{n-1}$. We then cut out from this circle the points $\beta_1,\beta_2 \ldots\beta_{n-1}$, where $|f(x)|$ is indeed greater than $a$, by enclosing them in circles with such small but nonzero radii $\varrho_1,\Br \varrho_2 \ldots\Br \varrho_{n-1}$ that in the interior of all these circles $(\varrho_1),\Br (\varrho_2)\ldots\Br  (\varrho_{n-1})$ the absolute value $|f(x)|$ remains greater than $a$ (\Go{\Here-s-1-31}{\S~31}, V). None of these circles then encloses the point $\alpha$, at which $|f(x)|=a$. The connected piece of the plane bounded by the circles $(R),\Br (\varrho_1)\ldots\Br  (\varrho_{n-1})$ is the region $G$.

\FigLine{\Fig{3}}

We now choose a sequence of numbers
\[\alpha,\alpha',\alpha'',\alpha'''\ldots\]
in such a way that the absolute values of $f(\alpha),\Br f(\alpha'),\Br f(\alpha'')\ldots$, which we denote by
\[a,a',a'',a'''\ldots,\]
keep \emph{decreasing}. The points $\alpha,\alpha',\alpha''$ so determined all stay in the \emph{interior of the region} $G$, since $|f(x)|<a$ at them.

We use a procedure very like the one used to prove theorem 5, \Go{\Here-s-1-38}{\S~38}, only simpler because $f'(\alpha)$ is already different from zero. We take $\delta$ to be a positive proper fraction still to be specified, and in the expansion
\Weq{}{6}{\Folio{1}{129}f(\alpha+h)=f(\alpha)+h f'(\alpha)+\frac{h^2}{1\cdot2}f''(\alpha)+\cdots}
we set
\Weq{}{7}{h=-\delta\frac{f(\alpha)}{f'(\alpha)},}
and get
\Weq{e-1-39-8}{8}{\begin{aligned}
 &f(\alpha+h)=(1-\delta)f(\alpha) \\
 &\quad+\delta^2\left\{\frac{f(\alpha)^2f''(\alpha)}{1\cdot2\cdot f'(\alpha)^2}
 -\frac{\delta}{1\cdot2\cdot3}\,\frac{f(\alpha)^3f'''(\alpha)}{f'(\alpha)^3}+\cdots\right\}.
\end{aligned}}

Now by \Go{\Here-e-1-39-2}{(2)}
\[f'(\alpha)=n(\alpha-\beta_1)(\alpha-\beta_2)\ldots(\alpha-\beta_{n-1}).\]
So if we denote the absolute values of $(\alpha-\beta_1),\Br (\alpha-\beta_2)\ldots\Br  (\alpha-\beta_{n-1})$ by $r_1,r_2 \ldots r_{n-1}$, then
\[|f'(\alpha)|=nr_1r_2\ldots r_{n-1}.\]
Since $\alpha$ lies outside the circle $\varrho_1$ drawn around $\beta_1$, we have $r_1>\varrho_1,r_2>\varrho_2\ldots$, and consequently
\[|f'(\alpha)|>n\varrho_1\varrho_2\ldots\varrho_{n-1}.\]
Thus $|f'(\alpha)|$ is greater than a positive number $k$ independent of the position of $\alpha$ within $G$. It follows that we can choose a sufficiently large positive number $Q$, also independent of the position of $\alpha$ and of the proper fraction $\delta$, so that
\Weq{e-1-39-9}{9}{\left|\frac{f(\alpha)^2f''(\alpha)}{1\cdot2\cdot f'(\alpha)^2}
 -\frac{\delta}{1\cdot2\cdot3}\,\frac{f(\alpha)^3f'''(\alpha)}{f'(\alpha)^3}+\cdots\right|<Q.}

To get $Q$, on the left side of \Go{\Here-e-1-39-9}{(9)} we can replace $f'(\alpha)$ in the denominators by $k$, replace $\delta$ by $1$ and all the other terms by their absolute values, and finally replace the absolute value of $\alpha$ by the larger value $R$, then increase the number so found by as much as we please. Then \Go{\Here-e-1-39-8}{(8)}, in turn, gives
\Weq{e-1-39-10}{10}{|f(\alpha+h)|<(1-\delta)|f(\alpha)|+\delta^2Q.}

Let us now choose $Q$ so that for every $\alpha$ inside $G$ we have
\[2Q>|f(\alpha)|=a,\]
which is plainly compatible with how we chose it above. We can then set
\[\delta=\frac{a}{2Q},\qquad
h=-\frac{a f(\alpha)}{2Q f'(\alpha)}\]
\NFolio{1}{130}and, denoting $\alpha+h$ by $\alpha'$, we get
\Weq{e-1-39-11}{11}{\alpha'=\alpha-\frac{a f(\alpha)}{2Q f'(\alpha)}.}
If we denote $|f(\alpha')|$ by $a'$, \Go{\Here-e-1-39-10}{(10)} gives
\Weq{}{12}{a'<a\left(1-\frac{a}{4Q}\right).}

By the same procedure we derive from $\alpha',a'$ a second pair of quantities $\alpha'',a''$, then from $\alpha'',a''$ a third, $\alpha''',a'''$, and so on. We thus get for the sequence of decreasing positive numbers $a,a',a''\ldots$ the inequalities
\Weq{e-1-39-13}{13}{\begin{aligned}
a'&<a\left(1-\frac{a}{4Q}\right) \\
a''&<a'\left(1-\frac{a'}{4Q}\right) \\
a'''&<a''\left(1-\frac{a''}{4Q}\right) \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}}
and we now prove that this sequence of numbers approaches the limit zero. If that were not so, we could find a positive number $\omega$ above which all the $a^{(\nu)}$ would stay. Then the differences
\[\left(1-\frac{a}{4Q}\right),\quad
\left(1-\frac{a'}{4Q}\right),\quad
\left(1-\frac{a''}{4Q}\right)\cdots\]
would all be less than the positive proper fraction
\[\Theta=1-\frac{\omega}{4Q},\]
and \Go{\Here-e-1-39-13}{(13)} would give
\[\begin{aligned}
a'&<a\Theta \\
a''&<a'\Theta \\
a'''&<a''\Theta \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot \\
a^{(\nu)}&<a^{(\nu-1)}\Theta,
\end{aligned}\]
from which, by multiplication,
\Weq{}{14}{a^{(\nu)}<a\Theta^\nu.}
But this is a contradiction, since $\Theta^\nu$ becomes infinitely small as $\nu$ grows without bound. We express the result thus reached by the equation
\Weq{}{15}{\Lim a^{(\nu)}=0.}

\NFolio{1}{131}If we write inequalities \Go{\Here-e-1-39-13}{(13)} as
\[\begin{aligned}
a-a'&>\frac{a^2}{4Q} \\
a'-a''&>\frac{a'^2}{4Q} \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot \\
a^{(\nu-1)}-a^{(\nu)}&>\frac{a^{(\nu-1)2}}{4Q}
\end{aligned}\]
and then add them from the $(\mu+1)^{\text{th}}$ through the $(\nu+1)^{\text{th}}$, we get
\[a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}
 <4Q\bigl(a^{(\mu)}-a^{(\nu+1)}\bigr),\]
so that, if $\mu$ and $\nu$ stand for two numbers growing without bound, we have
\Weq{e-1-39-16}{16}{\Lim\bigl(a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}\bigr)=0.}

For the sequence of numbers $\alpha,\alpha',\alpha''\ldots$, \Go{\Here-e-1-39-11}{(11)} gives the rule of formation
\Weq{}{17}{\begin{aligned}
\alpha-\alpha'&=\frac{a f(\alpha)}{2Q f'(\alpha)}, \\
\alpha'-\alpha''&=\frac{a' f(\alpha')}{2Q f'(\alpha')}, \\
\cdot\ \cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\alpha^{(\nu-1)}-\alpha^{(\nu)}&=
\frac{a^{(\nu-1)} f(\alpha^{(\nu-1)})}{2Q f'(\alpha^{(\nu-1)})}.
\end{aligned}}

If we add any number of these equations [from the $(\mu+1)^{\text{th}}$ through the $(\nu+1)^{\text{th}}$], we get
\Weq{}{18}{\alpha^{(\mu)}-\alpha^{(\nu+1)}=
\frac{a^{(\mu)}f(\alpha^{(\mu)})}{2Q f'(\alpha^{(\mu)})}+\cdots+
\frac{a^{(\nu)}f(\alpha^{(\nu)})}{2Q f'(\alpha^{(\nu)})}.}

Since
\[|f'(\alpha)|>k\]
holds throughout, we get from this, for the absolute value of the difference,
\Weq{}{19}{|\alpha^{(\mu)}-\alpha^{(\nu+1)}|<
\frac{a^{(\mu)2}+a^{(\mu+1)2}+\cdots+a^{(\nu)2}}{2Qk},}
and hence by \Go{\Here-e-1-39-16}{(16)}
\Weq{}{20}{\Lim|\alpha^{(\mu)}-\alpha^{(\nu+1)}|=0.}

This says (in the sense of a sequence of numbers explained in the Introduction, \Go{\Here-f-1-15}{p.~15}) that the numbers $\alpha,\alpha',\alpha''\ldots$ approach a definite limit, which we will call $\xi$.
\NFolio{1}{132}It then follows readily from the continuity of the function $f(x)$ that we must have $f(\xi)=0$. For if $|f(\xi)|>0$, then since the $\alpha^{(\nu)}$ come arbitrarily close to $\xi$, the absolute values $a^{(\nu)}$ of $f(\alpha^{(\nu)})$ could not sink below every positive value, as we have shown they do.

\WSec{1}{40}{Continuity of the roots.}{Continuity of the roots.}
We close this chapter with the proof of the theorem:

\emph{The roots of an algebraic equation are continuous functions of the coefficients.}

We must first explain what this theorem means.

Let
\Weq{}{1}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots}
be an integral rational function of $x$ of the $n^{\text{th}}$ degree. From what we have proved in the preceding sections, $f(x)$ can be decomposed into $n$ linear factors, some of which may be equal. Grouping equal factors and denoting the roots by $\alpha,\beta,\gamma \ldots$, we set
\Weq{e-1-40-2}{2}{f(x)=(x-\alpha)^a(x-\beta)^b(x-\gamma)^c\ldots,}
where $a,b,c \ldots$ are positive integers whose sum is equal to $n$.

The roots $\alpha,\beta,\gamma \ldots$ will change with the coefficients $a_1,a_2,a_3 \ldots$, and their multiplicities may change too.

We denote the changes in $a_1,a_2 \ldots$ by $\varepsilon_1,\varepsilon_2 \ldots$ and set
\Weq{}{3}{\varphi(x)=\varepsilon_1x^{n-1}+\varepsilon_2x^{n-2}+\cdots,}
\Weq{e-1-40-4}{4}{\Tight f(x)+\varphi(x)=f_1(x).}

We surround the points $\alpha,\beta,\gamma \ldots$ with regions as small as we please, making sure, however, that the regions are disjoint. For example, we can enclose the points $\alpha,\beta,\gamma \ldots$ in circles with radii $\varrho,\varrho',\varrho'' \ldots$. We denote these regions by $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$.

\NFolio{1}{133}If the absolute values of $\varepsilon_1,\varepsilon_2 \ldots$ lie \emph{below} sufficiently small values, we can prove of the function $f_1(x)$, first,
\begin{center}
\emph{that it has no roots outside the regions $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$},
\end{center}
and second,
\begin{center}
\emph{that it has exactly $a$ roots within $(\varrho)$, exactly $b$ within $(\varrho')$, exactly $c$ within $(\varrho'')$, and so on}.
\end{center}

In the last part of the theorem, however, we must bear in mind that if $f_1(x)$ has multiple roots, they must be counted according to their multiplicity.

Using \Go{\Here-s-1-31}{\S~31}, IV, we construct in the $x$-plane a circle of radius $R$ centered at the origin and enclosing the regions $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$, so that no roots of $f_1(x)$ lie outside the circle. We denote by $G$ the region that lies within this circle but outside $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$. We should add that $R$ can be chosen independently of $\varepsilon_1,\varepsilon_2 \ldots$, as long as we fix an upper bound for the absolute values of these quantities.

\FigLine{\Fig{4}}

Now if $x$ is a point of the region $G$, the absolute value of $x-\alpha$ is greater than $\varrho$, and hence by \Go{\Here-e-1-40-2}{(2)}
\Weq{}{5}{|f(x)|>\varrho^a\varrho'^b\varrho''^c\ldots.}

Now if $\alpha_1$ is a root of $f_1(x)$, \Go{\Here-e-1-40-4}{(4)} gives
\Weq{}{6}{f(\alpha_1)=-\varphi(\alpha_1),}
and $\alpha_1$ therefore cannot lie in the region $G$ if we ensure that throughout $G$
\Weq{e-1-40-7}{7}{|\varphi(x)|<\varrho^a\varrho'^b\varrho''^c\ldots.}
We can always do this by making the upper bound on $\varepsilon_1,\varepsilon_2 \ldots$ small enough. This proves the first part of our assertion: if inequality \Go{\Here-e-1-40-7}{(7)} is satisfied, no roots of $f_1(x)$ lie outside the regions $(\varrho),\Br (\varrho'),\Br (\varrho'')\ldots$.

\NFolio{1}{134}To prove the second part, we set
\Weq{e-1-40-8}{8}{f(x)=\psi(x)(x-\alpha)^a,}
\Weq{}{9}{\Tight \psi(x)=(x-\beta)^b(x-\gamma)^c\ldots.}

We now choose a positive number $A$, which must, however, be independent of $\varrho$, so that whenever $x$ lies inside or on the circumference of the region $(\varrho)$,
\Weq{e-1-40-10}{10}{|\psi(x)|>A,\qquad (\text{for } |x-\alpha|\leqq \varrho)}
still holds. To get such a number, for example, we can take $l$ to be half the least of the distances $(\alpha,\beta),\Br (\alpha,\gamma)\ldots$ and set
\[A=l^{b+c+\cdots}.\]
The requirement in \Go{\Here-e-1-40-10}{(10)} is then satisfied at least as long as $\varrho$ is less than $l$. If there is only a single point $\alpha$, we set $\psi(x)=1$, and for $A$ we may use any proper fraction.

Now let $\alpha_1,\alpha_2 \ldots$ be the roots of $f_1(x)$ in $(\varrho)$, and $a_1,a_2 \ldots$ their multiplicities, and let $\beta_1,\beta_2 \ldots$, $b_1,b_2 \ldots$, $\gamma_1,\gamma_2 \ldots$, $c_1,c_2 \ldots$ have the same meaning for the regions $(\varrho'),(\varrho'')\ldots$. Then
\Weq{}{11}{n=a_1+a_2+\cdots+b_1+b_2+\cdots+c_1+c_2+\cdots,}
since the total number of roots must be $n$. We can then write the function $f_1(x)$ as
\Weq{e-1-40-12}{12}{f_1(x)=\psi_1(x)(x-\alpha_1)^{a_1}(x-\alpha_2)^{a_2}\ldots,}
where
\Weq{}{13}{\begin{aligned}
\psi_1(x)=(x-\beta_1)^{b_1}(x-\beta_2)^{b_2}\ldots& \\
 (x-\gamma_1)^{c_1}(x-\gamma_2)^{c_2}\ldots&
\end{aligned}}

We can now choose a positive number $B$ independent of $\varrho,\varrho',\varrho''$ so that as long as $x$ stays inside or on the boundary of $(\varrho)$,
\Weq{}{14}{|\psi_1(x)|<B \qquad (\text{for } |x-\alpha|\leqq \varrho).}
holds.

For example, we can choose a quantity $L$ greater than twice the distance from the point $\alpha$ to any one of the points $\beta,\gamma \ldots$ and in any case greater than $1$, and then take
\[B>L^n .\]

Now it follows from \Go{\Here-e-1-40-4}{(4)} that
\Weq{}{15}{|f(x)|\leqq|f_1(x)|+|\varphi(x)|,\Sic{1x24}}
\NFolio{1}{135}so by \Go{\Here-e-1-40-8}{(8)} and \Go{\Here-e-1-40-12}{(12)}
\Weq{e-1-40-16}{16}{|\psi(x)|\cdot|x-\alpha|^a<|\psi_1(x)|\cdot|x-\alpha_1|^{a_1}\cdot|x-\alpha_2|^{a_2}\cdots+|\varphi(x)|.}
If we now take $x$ \emph{on} the circle of radius $\varrho$, that is, if we set
\[|x-\alpha|=\varrho,\]
then
\[|x-\alpha_1|<2\varrho,\qquad |x-\alpha_2|<2\varrho\ldots,\]
and consequently by \Go{\Here-e-1-40-10}{(10)} and \Go{\Here-e-1-40-16}{(16)}
\Weq{e-1-40-17}{17}{\varrho^a A < (2\varrho)^{a_1+a_2+\cdots}B+|\varphi(x)|.}

Let us take the upper bounds for the coefficients $\varepsilon_1,\varepsilon_2 \ldots$ of $\varphi$ so small that
\[|\varphi(x)|<\varrho^aA'\]
holds, where $A'$ is a number smaller than $A$. Then from \Go{\Here-e-1-40-17}{(17)} it follows that
\Weq{}{18}{A-A'<2^{a_1+a_2+\cdots}\varrho^{-a+a_1+a_2+\cdots}B.\Sic{1x25}}

But for sufficiently small $\varrho$ this would no longer be possible if $a$ were smaller than the sum\Sic{1x26} $a_1+a_2+\cdots$. It follows, then, that
\Weq{e-1-40-19}{19}{a\geqq a_1+a_2+\cdots.\Sic{1x27}}

In the same way we can prove that
\Weq{e-1-40-20}{20}{\begin{aligned}
b&\geqq b_1+b_2+\cdots \\
c&\geqq c_1+c_2+\cdots \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}}
must hold. But since the sums on both the left and the right in inequalities \Go{\Here-e-1-40-19}{(19)}, \Go{\Here-e-1-40-20}{(20)}\Sic{1x28} must be equal to $n$, only the equality signs can hold, that is:
\[\begin{aligned}
a&=a_1+a_2+\cdots \\
b&=b_1+b_2+\cdots \\
c&=c_1+c_2+\cdots \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot.
\end{aligned}\]
This proves the second part of our theorem as well.

We will add to the theorem we have proved the following observation about the case of multiple roots.

The necessary and sufficient condition for $f(x)=0$ to have multiple roots at all is that $f(x)$ and $f'(x)$ have a common factor. So if, following the principles developed in the first chapter, we apply the algorithm
\NFolio{1}{136}for the greatest common divisor to these two functions, then setting the last constant remainder equal to zero gives us the condition for common factors in the form of an equation between the coefficients:
\[F(a_1,a_2\ldots a_n)=0.\]
Here $F$ is an integral rational function of the arguments $a_1,a_2\ldots a_n$, called the \emph{discriminant} of $f$. We shall go into its properties and how to form it in more detail in the next chapter. In any case, since there do exist equations of the $n^{\text{th}}$ degree without multiple roots, $F$ cannot vanish identically.

Now if we consider
\[F(a_1+\varepsilon_1,a_2+\varepsilon_2 \ldots a_n+\varepsilon_n),\]
then this function too, when the $a_1,a_2 \ldots a_n$ are fixed numbers but the $\varepsilon_1,\Br \varepsilon_2 \ldots\Br \varepsilon_n$ are indeterminate, does not vanish identically. We can choose the $\varepsilon$ so that its value is different from zero, even when an arbitrary \Example{110}upper bound is set for the absolute values of the $\varepsilon$\footnote{This will not be justified rigorously until later. For now we assume it in these preliminary remarks, on which no further conclusions are based.}.

We see, then, from these considerations how an $a$-fold root $\alpha$ of $f(x)$ radiates out into $a$ simple roots as the coefficients vary continuously. So from this point of view too we are entitled to regard the $a$-fold root as arising when $a$ simple roots come together.

If we do not take the coefficient of the highest power of $x$ to be $1$, but instead consider the equation in the form
\Weq{e-1-40-21}{21}{a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n=0,}
then if $a_n=0$ one or more of the roots are equal to zero, and we can divide equation \Go{\Here-e-1-40-21}{(21)} by $x$ or a higher power of $x$, giving an equation of correspondingly lower degree whose last term is different from zero. So let us assume from the outset that $a_n$ is different from zero, and in \Go{\Here-e-1-40-21}{(21)} now set
\Weq{}{22}{x=\frac1y.}
\NFolio{1}{137}Multiplying by $y^n$ and dividing by $a_n$ then turns \Go{\Here-e-1-40-21}{(21)} into
\Weq{e-1-40-23}{23}{y^n+\frac{a_{n-1}}{a_n}y^{n-1}+\cdots+\frac{a_1}{a_n}y+\frac{a_0}{a_n}=0,}
and we can apply the theorem just stated to the roots of this equation by taking $a_0=0$, so that one of the roots of \Go{\Here-e-1-40-23}{(23)} vanishes. We thus get the theorem:

In equation \Go{\Here-e-1-40-21}{(21)} we can take $a_0$ so small that one of its roots grows beyond all bounds, while the others differ by as little as we please from the roots of the equation of the $(n-1)^{\text{th}}$ degree
\[a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n=0.\]

We can put \emph{this another way: as $a_0$ vanishes, one of the roots of \Go{\Here-e-1-40-21}{(21)} becomes infinite}.

If $a_1$ also vanishes, or $a_1$ and $a_2$, and so on, then two or three roots become infinite.

This justifies the expression sometimes used, that an equation of the $n^{\text{th}}$ degree turns into an equation of the $(n-1)^{\text{th}}$ degree when one root becomes infinite.

\UnitStart{c-1-4}{1}{Chapter 4. Symmetric functions.}{Volume I, Chapter 4}
\NextFolio{1}{138}\ChapterHead{Fourth Chapter.}{Symmetric functions.}
\WSec{1}{41}{The concept of a symmetric function. Symmetric fundamental functions.}{The concept of a symmetric function. Symmetric fundamental functions.}
In this chapter we consider \emph{integral functions} of arbitrary degree in an arbitrary number, $n$, of variables
\[\alpha_1,\alpha_2\ldots\alpha_n.\]

Such a function is called \emph{symmetric} \emph{if it remains unchanged when the variables $\alpha_1,\alpha_2\ldots\alpha_n$ are subjected to an arbitrary permutation}, and it is the properties of these symmetric functions and the rules for forming them that we must now study more closely.

For a function $\Phi(\alpha_1,\alpha_2\ldots\alpha_n)$ to be symmetric, it is enough that it not change when any two of the arguments $\alpha_1,\alpha_2\ldots\alpha_n$ are interchanged, since by \Go{\Here-s-1-18}{\S~18} all permutations can be formed by a sequence of transpositions.

In general the function $\Phi$ will not be homogeneous but will contain terms of different dimensions. If, however, we gather together all the terms of the same dimension, we can express every $\Phi$ as a sum of \emph{homogeneous} functions of different degrees. And if $\Phi$ is to be symmetric, each homogeneous part of a given degree must be symmetric on its own, since permutations of the variables do not change the dimensions of the terms.

\NFolio{1}{139}We may therefore confine ourselves to \emph{homogeneous symmetric functions}, out of which all the others can be built.

From this it is easy to give the general form of a symmetric function. We get it if, in a term of such a function,
\[\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n},\]
we permute the subscripts in every possible way (much as in forming determinants) and take the sum of all the resulting terms. We may call such a function an \emph{elementary component} of a symmetric function. If we take several such elementary components, multiply them by arbitrary factors independent of the $\alpha$, and add them, we get the most general symmetric function. The number of terms in one of these elementary components, if the exponents $\nu_1,\nu_2\ldots\nu_n$ are all different from one another, is $\Pi(n)$. But if one and the same exponent $\nu$ occurs more than once, we must omit the permutations that do not give distinct terms. For example, with three variables, if $\nu_1,\nu_2,\nu_3$ are different, an elementary component is
\[\begin{aligned}
 &\alpha_1^{\nu_1}\alpha_2^{\nu_2}\alpha_3^{\nu_3}
+\alpha_1^{\nu_1}\alpha_3^{\nu_2}\alpha_2^{\nu_3}
+\alpha_2^{\nu_1}\alpha_1^{\nu_2}\alpha_3^{\nu_3}
+\alpha_2^{\nu_1}\alpha_3^{\nu_2}\alpha_1^{\nu_3}\\
 &\qquad+\alpha_3^{\nu_1}\alpha_1^{\nu_2}\alpha_2^{\nu_3}
+\alpha_3^{\nu_1}\alpha_2^{\nu_2}\alpha_1^{\nu_3},
\end{aligned}\]
but if $\nu_3=\nu_2$, it is
\[\alpha_1^{\nu_1}\alpha_2^{\nu_2}\alpha_3^{\nu_2}
+\alpha_2^{\nu_1}\alpha_1^{\nu_2}\alpha_3^{\nu_2}
+\alpha_3^{\nu_1}\alpha_1^{\nu_2}\alpha_2^{\nu_2}.\]

The simplest example of a symmetric function is the sum of the variables
\[\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n.\]
The product $\alpha_1\alpha_2\ldots\alpha_n$ is another.

These two are the extreme cases of a sequence of symmetric functions that we call the \Example{151}\emph{symmetric fundamental functions} and form as follows.

The product
\Weq{}{1}{f(x)=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n)}
is a symmetric function of $\alpha_1,\alpha_2\ldots\alpha_n$, whatever $x$ may be, provided only that $x$ is independent of the $\alpha$. So if we multiply out the individual factors and
\NFolio{1}{140}arrange the terms by powers of $x$, the coefficients of the individual powers of $x$ are also symmetric functions. For when the $\alpha$ are interchanged, they do not change, any more than the function $f(x)$ does (\Go{\Here-s-1-1}{\S~1}). We set
\Weq{}{2}{f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n.}

The functions $a_1,a_2\ldots a_n$ are the coefficients of the algebraic equation whose roots are $\alpha_1,\alpha_2\ldots\alpha_n$. They are called the \emph{symmetric fundamental functions}. We have already formed these symmetric fundamental functions in \Go{\Here-s-1-7}{\S~7}. As we recall, $a_1$ is the sum of the $\alpha$ taken with a negative sign, $a_2$ is the sum of their products in pairs, $a_3$ is the sum of their products in threes taken with a negative sign, and so on; finally, $a_n$ is the product of all the $\alpha$, with a positive or a negative sign according as $n$\Sic{1x29} is even or odd. We write for short
\Weq{}{3}{\begin{aligned}
a_1&=-\sum\alpha_1 \\
a_2&=+\sum\alpha_1\alpha_2 \\
a_3&=-\sum\alpha_1\alpha_2\alpha_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
a_n&=\pm\alpha_1\alpha_2\ldots\alpha_n.
\end{aligned}}

The aim of our considerations is to prove the fundamental theorem: \emph{all symmetric functions of the $\alpha$ can be expressed rationally in terms of the fundamental functions.}

\WSec{1}{42}{\Example{123}The power sums.}{The power sums.}
We first consider another special kind of symmetric function, the \emph{power sums}. For if $\nu$ is any positive integer exponent, then
\Weq{e-1-42-1}{1}{s_\nu=\alpha_1^\nu+\alpha_2^\nu+\cdots+\alpha_n^\nu}
is clearly a symmetric function, and $s_\nu$ is called the $\nu^{\text{th}}$ power sum. We want to derive formulas that express the power sums in terms of the fundamental functions.

From now on, whenever $\varphi(x)$ is any function of $x$, we will denote by
\[S[\varphi(\alpha)]\]
\NFolio{1}{141}the sum we get by replacing $x$ in $\varphi(x)$ by each of the variables $\alpha_1,\alpha_2\ldots\alpha_n$ and adding the functions thus formed, that is,
\[S[\varphi(\alpha)]=\varphi(\alpha_1)+\varphi(\alpha_2)+\cdots+\varphi(\alpha_n).\]
Thus, for example,
\[S(\alpha^\nu)=s_\nu\]
is the $\nu^{\text{th}}$ power sum.

We now divide $f(x)$ by an arbitrary linear function $x-\alpha$ as in \Go{\Here-s-1-4}{\S~4} and get
\Weq{e-1-42-2}{2}{\begin{aligned}
\frac{f(x)}{x-\alpha}=x^{n-1}+f_1(\alpha)x^{n-2}+f_2(\alpha)x^{n-3}+\cdots+f_{n-1}(\alpha)& \\
 {}+\frac{f(\alpha)}{x-\alpha},&
\end{aligned}}
where we have [\Go{\Here-e-1-4-8}{\S~4, (8)}]
\Weq{e-1-42-3}{3}{\begin{aligned}
f_1(\alpha)&=\alpha+a_1 \\
f_2(\alpha)&=\alpha^2+a_1\alpha+a_2 \\
f_3(\alpha)&=\alpha^3+a_1\alpha^2+a_2\alpha+a_3 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
f_{n-1}(\alpha)&=\alpha^{n-1}+a_1\alpha^{n-2}+a_2\alpha^{n-3}+\cdots+a_{n-1}.
\end{aligned}}

In \Go{\Here-e-1-42-2}{(2)} we now substitute each of the quantities $\alpha_1,\alpha_2\ldots\alpha_n$ for $\alpha$, so that $f(\alpha)=0$, and form the sum $S$.

By \Go{\Here-e-1-14-11}{\S~14, (11)}, the left side then gives
\Weq{e-1-42-4}{4}{\begin{aligned}
S\left(\frac{f(x)}{x-\alpha}\right)&=f'(x) \\
 &=nx^{n-1}+(n-1)a_1x^{n-2}+(n-2)a_2x^{n-3}+\cdots+a_{n-1},
\end{aligned}}
while the right side becomes
\Weq{e-1-42-5}{5}{n x^{n-1}+x^{n-2}S[f_1(\alpha)]+x^{n-3}S[f_2(\alpha)]+\cdots+S[f_{n-1}(\alpha)].}
Comparing the coefficients of equal powers of $x$ in \Go{\Here-e-1-42-4}{(4)} and \Go{\Here-e-1-42-5}{(5)} gives
\Weq{e-1-42-6}{6}{\begin{aligned}
S[f_1(\alpha)]&=(n-1)a_1 \\
S[f_2(\alpha)]&=(n-2)a_2 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot \\
S[f_{n-1}(\alpha)]&=a_{n-1}.
\end{aligned}}
But by \Go{\Here-e-1-42-1}{(1)} and \Go{\Here-e-1-42-3}{(3)} we have
\[\begin{aligned}
S[f_1(\alpha)]&=s_1+na_1 \\
S[f_2(\alpha)]&=s_2+a_1s_1+na_2 \\
\cdot\ \cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
S[f_{n-1}(\alpha)]&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+na_{n-1},
\end{aligned}\]
\NFolio{1}{142}and hence \Go{\Here-e-1-42-6}{(6)} gives the following system of formulas due to Newton\footnote{Newton, Arithmetica universalis, ed. 's Gravesande, p.~592.}:
\Weq{e-1-42-7}{7}{\begin{aligned}
 0&=s_1+a_1 \\
 0&=s_2+a_1s_1+2a_2 \\
 0&=s_3+a_1s_2+a_2s_1+3a_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
 0&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+(n-1)a_{n-1}.
\end{aligned}}

But this system of formulas can be carried still further. For since
\[S[f(\alpha)]=0,\qquad S[\alpha f(\alpha)]=0,\qquad S[\alpha^2f(\alpha)]=0\ldots,\]
it follows that
\Weq{e-1-42-8}{8}{\begin{aligned}
 0&=s_n+a_1s_{n-1}+a_2s_{n-2}+\cdots+na_n \\
 0&=s_{n+1}+a_1s_n+a_2s_{n-1}+\cdots+a_ns_1 \\
 0&=s_{n+2}+a_1s_{n+1}+a_2s_n+\cdots+a_ns_2 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot.
\end{aligned}}

Formulas \Go{\Here-e-1-42-7}{(7)} and \Go{\Here-e-1-42-8}{(8)} thus solve the problem of expressing the functions $s_1,s_2,s_3\ldots$, one after another as far as we please, as integral rational functions of the symmetric fundamental functions, for example:
\Weq{}{9}{\begin{aligned}
s_1&=-a_1 \\
s_2&=+a_1^2-2a_2 \\
s_3&=-a_1^3+3a_1a_2-3a_3 \\
s_4&=+a_1^4-4a_1^2a_2+4a_1a_3+2a_2^2-4a_4 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot.
\end{aligned}}
And the way these expressions are formed shows that the coefficients in them are \emph{integers}.

Conversely, we can also use formulas \Go{\Here-e-1-42-7}{(7)} and \Go{\Here-e-1-42-8}{(8)} to express the symmetric fundamental functions $a_1,a_2,a_3\ldots$ rationally in terms of the power sums $s_1,s_2,s_3\ldots$. This way of expressing them is much less simple, however, in that the coefficients are not integers but fractions, for example:
\Weq{}{10}{\begin{aligned}
a_1&=-s_1 \\
 2a_2&=+s_1^2-s_2 \\
 6a_3&=-s_1^3+3s_1s_2-2s_3 \\
\cdot\ \cdot&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot.
\end{aligned}}

\NFolio{1}{143}We can also carry the system of formulas \Go{\Here-e-1-42-8}{(8)} in the opposite direction, by forming the equations
\[S[\alpha^{-1}f(\alpha)]=0,\qquad
S[\alpha^{-2}f(\alpha)]=0\ldots .\]
This gives us a way to express the power sums $s_\nu$ in terms of the fundamental functions for negative exponents $\nu$ as well. These sums of negative powers are also symmetric functions, though no longer \emph{integral} but \emph{fractional} ones. They become integral functions only after multiplication by powers of the product $\alpha_1\alpha_2\ldots\alpha_n$. For completeness we give the first two of these formulas here:
\Weq{}{11}{\begin{aligned}
 0&=s_{n-1}+a_1s_{n-2}+a_2s_{n-3}+\cdots+na_{n-1}+a_ns_{-1} \\
 0&=s_{n-2}+a_1s_{n-3}+a_2s_{n-4}+\cdots+a_{n-1}s_{-1}+a_ns_{-2}.
\end{aligned}}
By \Go{\Here-e-1-42-7}{(7)} they can also be written as
\[a_{n-1}+a_ns_{-1}=0,\qquad 2a_{n-2}+a_{n-1}s_{-1}+a_ns_{-2}=0.\]

\WSec{1}{43}{Proof of the fundamental theorem for two variables.}{Proof of the fundamental theorem for two variables.}
We now turn to the proof of the fundamental theorem of the theory of symmetric functions: they can all be expressed rationally in terms of the symmetric fundamental functions. Since our proof is by complete induction, we first derive the theorem on the assumption that only two independent variables $\alpha,\beta$ are given, but in a way that will also bring out the guiding idea for the general proof.

We denote the symmetric fundamental functions by
\Weq{e-1-43-1}{1}{a=-(\alpha+\beta),\qquad b=\alpha\beta}
and accordingly set
\Weq{}{2}{f(x)=(x-\alpha)(x-\beta)=x^2+ax+b.}

Now let $S(\alpha,\beta)$ be an arbitrary symmetric integral rational function of $\alpha$ and $\beta$. We can substitute the value $-(a+\alpha)$ from \Go{\Here-e-1-43-1}{(1)} for $\beta$, and if we arrange the result by powers of $\alpha$, we get
\Weq{e-1-43-3}{3}{\begin{aligned}
S(\alpha,\beta)=S(\alpha,-a-\alpha)=A_0\alpha^m+A_1\alpha^{m-1}& \\
 {}+\cdots+A_{m-1}\alpha+A_m,&
\end{aligned}}
\NFolio{1}{144}where the coefficients $A_0,A_1\ldots A_m$ depend only on $a$ and on any coefficients that may also occur in $S$. But we note explicitly that if no fractional numerical coefficients occur in $S(\alpha,\beta)$, then no fractions occur in the coefficients $A_0,A_1\ldots A_m$ either.

We now set
\Weq{}{4}{\Phi(x)=A_0x^m+A_1x^{m-1}+\cdots+A_{m-1}x+A_m,}
divide $\Phi(x)$ by $f(x)$ (as in \Go{\Here-s-1-3}{\S~3}), and get a quotient $Q$ and a remainder that is of degree at most one in $x$, so that
\Weq{e-1-43-5}{5}{\Phi(x)=Qf(x)+A+Bx.}
Here $A$ and $B$ are integral functions of $a$ and $b$, and they too contain no fractional numerical coefficients if none occur in $S$. If we now put $x=\alpha$, then from \Go{\Here-e-1-43-5}{(5)} and \Go{\Here-e-1-43-3}{(3)}, since $f(\alpha)$ vanishes, we get
\Weq{}{6}{S(\alpha,\beta)=A+B\alpha.}
But since $S(\alpha,\beta)$ is symmetric and so are $A,B$, interchanging $\alpha$ and $\beta$ gives
\Weq{}{7}{S(\alpha,\beta)=A+B\beta.}

Since $\alpha$ and $\beta$ are independent of one another, we conclude from this that $B=0$, and consequently that we must have
\Weq{}{8}{S(\alpha,\beta)=A,}
which proves the fundamental theorem for this case.

\WSec{1}{44}{General proof of the fundamental theorem.}{General proof of the fundamental theorem.}
We now assume that the fundamental theorem has been proved for symmetric functions of $n-1$ variables and derive it for $n$ variables by a procedure just like the one used in \Go{\Here-s-1-43}{\S~43}.

Once again, let
\Weq{}{1}{S=S(\alpha_1,\alpha_2\ldots\alpha_n)}
be an integral symmetric function of the $n$ variables $\alpha_1,\alpha_2\ldots\alpha_n$. If we arrange it by powers of $\alpha_1$ and accordingly set
\Weq{e-1-44-2}{2}{S=S_0\alpha_1^\mu+S_1\alpha_1^{\mu-1}+\cdots+S_{\mu-1}\alpha_1+S_\mu,}
\NFolio{1}{145}then the coefficients $S_0,S_1\ldots S_\mu$ are integral \emph{symmetric} functions of the $n-1$ variables $\alpha_2,\ldots\alpha_n$.

If we denote the symmetric fundamental functions of these latter variables by $a'_1,a'_2\ldots a'_{n-1}$, then by our assumption we can express the coefficients $S_0,S_1\ldots S_\mu$ rationally in terms of them. But by \Go{\Here-e-1-42-2}{\S~42, (2)} and \Go{\Here-e-1-42-3}{(3)}, we have
\[\begin{array}{l}
a'_1=f_1(\alpha_1)=\alpha_1+a_1\\
a'_2=f_2(\alpha_1)=\alpha_1^2+a_1\alpha_1+a_2\\
a'_3=f_3(\alpha_1)=\alpha_1^3+a_1\alpha_1^2+a_2\alpha_1+a_3\\
\makebox[23em][l]{\dotfill},
\end{array}\]
that is, the coefficients $S_0,S_1\ldots S_\mu$ can be expressed as integral rational functions of $\alpha_1,a_1,a_2\ldots a_n$. So if we introduce these expressions and then arrange \Go{\Here-e-1-44-2}{(2)} once again by powers of $\alpha_1$, we get
\Weq{}{3}{S=A_0\alpha_1^m+A_1\alpha_1^{m-1}+\cdots+A_{m-1}\alpha_1+A_m,}
where in general $m$ will be an exponent different from $\mu$, and the coefficients $A_0,A_1\ldots A_m$ are integral rational functions of $a_1,a_2\ldots a_n$. We set again
\Weq{}{4}{\Phi(x)=A_0x^m+A_1x^{m-1}+\cdots+A_{m-1}x+A_m}
and divide $\Phi(x)$ by
\[\begin{aligned}
f(x)&=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n\\
     &=(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n).
\end{aligned}\]

The division gives a quotient and a remainder of degree at most $n-1$ in $x$. We therefore set
\Weq{e-1-44-5}{5}{\Phi(x)=Qf(x)+\psi(x),}
\Weq{}{6}{\Tight \psi(x)=C_0x^{n-1}+C_1x^{n-2}+\cdots+C_{n-2}x+C_{n-1}.}
Here $C_0,C_1\ldots C_{n-1}$ are integral rational functions of $a_1,a_2\ldots a_n$, in which no fractions occur if $S$ in its original form has no fractional coefficients.

Now since $f(\alpha_1)$ vanishes and $S=\Phi(\alpha_1)$, by \Go{\Here-e-1-44-5}{(5)} we have
\Weq{}{7}{S=\psi(\alpha_1),}
and here, since $S$ is symmetric, $\alpha_1$ can be replaced by $\alpha_2,\alpha_3\ldots\alpha_n$. This gives the following $n$ equations:
\Weq{}{8}{\Folio{1}{146}\begin{gathered}
C_0\alpha_1^{n-1}+C_1\alpha_1^{n-2}+\cdots+C_{n-2}\alpha_1+(C_{n-1}-S)=0\\
C_0\alpha_2^{n-1}+C_1\alpha_2^{n-2}+\cdots+C_{n-2}\alpha_2+(C_{n-1}-S)=0\\
\makebox[30em]{\dotfill}\\
C_0\alpha_n^{n-1}+C_1\alpha_n^{n-2}+\cdots+C_{n-2}\alpha_n+(C_{n-1}-S)=0.
\end{gathered}}

If we look at this as a system of homogeneous linear equations in the $n$ unknowns
\[C_0,C_1\ldots C_{n-2},C_{n-1}-S,\]
its determinant
\[\begin{vmatrix}
\alpha_1^{n-1},&\alpha_1^{n-2}&\ldots&\alpha_1,&1\\
\alpha_2^{n-1},&\alpha_2^{n-2}&\ldots&\alpha_2,&1\\
\multicolumn{5}{c}{\makebox[12em]{\dotfill}}\\
\alpha_n^{n-1},&\alpha_n^{n-2}&\ldots&\alpha_n,&1
\end{vmatrix},\]
which by \Go{\Here-e-1-22-12}{\S~22, formula (12)}, is equal to the product of all the differences $\alpha_1-\alpha_2,\Br \alpha_1-\alpha_3\ldots$, is different from zero. Consequently by theorem II in \Go{\Here-s-1-24}{\S~24} we have
\[C_0=0,\quad C_1=0\ldots\quad C_{n-2}=0\]
and
\Weq{}{9}{S=C_{n-1}.}
This last equation contains the fundamental theorem we had to prove.

We can reach the same result by theorem II, \Go{\Here-s-1-30}{\S~30}. For since the function of the $(n-1)^{\text{th}}$ degree in $x$
\[C_0x^{n-1}+C_1x^{n-2}+\cdots+C_{n-2}x+C_{n-1}-S\]
vanishes for $x=\alpha_1,\alpha_2\ldots\alpha_n$, and hence for more than $n-1$ values, all its coefficients must be zero.

The proof of the fundamental theorem we have given here, following Cauchy\footnote{Cauchy, Exercices de mathématiques, $4^{\text{ème}}$ année.}, also gives us a way to work out, in particular cases, the expression of a symmetric function in terms of the fundamental functions. The other known proofs of the theorem make the same thing possible. We will give a second proof here that leads to an often simpler way of doing the calculation\footnote{Waring, Meditationes algebraicae. Gauss, Demonstratio nova altera theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse. Werke, vol.~III, p.~36.}.

\NextFolio{1}{147}\WSec{1}{45}{Second proof of the theorem on symmetric functions.}{Second proof of the theorem on symmetric functions.}
Let $S$ be an integral symmetric function of the variables $\alpha_1,\alpha_2\ldots\alpha_n$. The individual terms of this function are all of the form
\[M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n},\]
where $M$ is a coefficient independent of the $\alpha$. These terms are now to be arranged in a definite way. Once the order of the variables $\alpha_1,\alpha_2\ldots\alpha_n$ is fixed, we compare two terms
\[A=M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n},\qquad
A'=M'\alpha_1^{\nu'_1}\alpha_2^{\nu'_2}\ldots\alpha_n^{\nu'_n}\]
and call $A$ the \emph{higher} one if the first of the differences
\[\nu_1-\nu'_1,\nu_2-\nu'_2\ldots\nu_n-\nu'_n\]
that is different from zero has a \emph{positive} value, that is, if either $\nu_1>\nu'_1$ or $\nu_1=\nu'_1,\nu_2>\nu'_2$ or $\nu_1=\nu'_1,\Br \nu_2=\nu'_2,\Br \nu_3>\nu'_3$ and so on.

Since we assume that all terms in which all the exponents $\nu_1,\nu_2\ldots\nu_n$ agree have been combined into a single term, this settles which of any two terms is the higher; and if $A$ is higher than $A'$ and $A'$ higher than $A''$, then $A$ is also higher than $A''$.

Now if in this ordering
\[A=M\alpha_1^{\nu_1}\alpha_2^{\nu_2}\ldots\alpha_n^{\nu_n}\]
is the highest term of our function $S$, then it follows that
\[\nu_1\geqq\nu_2\]
must hold. For if $\nu_1<\nu_2$, the term
\[M\alpha_1^{\nu_2}\alpha_2^{\nu_1}\ldots\alpha_n^{\nu_n},\]
which by symmetry must also occur in $S$, would come higher than $A$ in the order, contrary to assumption. In the same way it follows that $\nu_2\geqq\nu_3$ must hold, for if $\nu_2<\nu_3$, the term
\[M\alpha_1^{\nu_1}\alpha_2^{\nu_3}\alpha_3^{\nu_2}\ldots\alpha_n^{\nu_n}\]
would stand higher than $A$, and so on. We conclude, then, that the exponents in $A$,
\[\Folio{1}{148}\nu_1,\nu_2,\nu_3\ldots\nu_n,\]
\emph{form a decreasing sequence of numbers, or at least one that never increases}, or that the differences
\[\nu_1-\nu_2,\nu_2-\nu_3,\ldots\nu_{n-1}-\nu_n\]
are all positive or at least not negative.

Second, we conclude that no exponent greater than $\nu_1$ can occur in any term of the function $S$. For otherwise there would also be a term in which $\alpha_1$ had that higher exponent, and this term would be of higher order than $A$, contrary to assumption. Thus the terms that can occur at all in a symmetric function, apart from their coefficients, are completely determined by its highest term, and for a given highest term there are only finitely many possible terms.

We can specify the \emph{order} of the symmetric function by the sequence of exponents of its highest term:
\[(\nu_1,\nu_2\ldots\nu_n).\]

Leaving aside the case in which all the exponents are zero, so that the function is a constant, the lowest possible order is
\[(1,0,0\ldots0),\]
to which the single symmetric function
\[M(\alpha_1+\alpha_2+\cdots+\alpha_n)=-Ma_1\]
corresponds. The next higher order is
\[(1,1,0\ldots0),\]
to which the symmetric function
\[Ma_1+M'a_2\]
corresponds; and so in the first $n$ orders we get the fundamental functions themselves and their linear combinations, and no others.

The next order after these is characterized by
\[(2,0,0\ldots0)\]
and contains the linear combinations of the fundamental functions with the sum of the squares.

In all these cases we have already shown that the symmetric functions can be so expressed. We will therefore give the general proof by showing how to express
\NFolio{1}{149}the function $S$ of order $(\nu_1,\ \nu_2 \ldots \nu_n)$ in terms of the fundamental functions on the assumption that we already know how to do so for functions of lower order, that is, by the method of complete induction.

For this we note that multiplying two symmetric functions $S$ and $S'$, whose highest terms are
\[A = M\,\alpha_1^{\nu_1}\,\alpha_2^{\nu_2} \ldots \alpha_n^{\nu_n},\qquad
A' = M'\,\alpha_1^{\nu'_1}\alpha_2^{\nu'_2} \ldots \alpha_n^{\nu'_n},\]
gives a symmetric function whose highest term is the product
\[A\,A' = M\,M'\,\alpha_1^{\nu_1+\nu'_1}\,\alpha_2^{\nu_2+\nu'_2} \ldots \alpha_n^{\nu_n+\nu'_n}.\]
For suppose there is in $S\,S'$ a term higher than $A\,A'$ that comes from multiplying the two terms
\[B = N\,\alpha_1^{\mu_1}\,\alpha_2^{\mu_2} \ldots \alpha_n^{\mu_n},\qquad
B' = N'\,\alpha_1^{\mu'_1}\alpha_2^{\mu'_2} \ldots \alpha_n^{\mu'_n},\]
so that
\[B\,B' = N\,N'\,\alpha_1^{\mu_1+\mu'_1}\,\alpha_2^{\mu_2+\mu'_2} \ldots \alpha_n^{\mu_n+\mu'_n},\]
and suppose that $B = A$ and $B' = A'$ do not both hold. Then the first of the differences
\[\mu_1 - \nu_1 + \mu'_1 - \nu'_1,\quad \mu_2 - \nu_2 + \mu'_2 - \nu'_2, \ldots \mu_n - \nu_n + \mu'_n - \nu'_n\]
that is different from zero would be positive, which is impossible, since the first nonzero difference among
\[\mu_1 - \nu_1,\quad \mu_2 - \nu_2 \ldots \mu_n - \nu_n\]
and among
\[\mu'_1 - \nu'_1,\quad \mu'_2 - \nu'_2 \ldots \mu'_n - \nu'_n\]
is negative by assumption. Repeating this argument gives the more general theorem that the highest term of a product of several factors is found by multiplying the highest terms of the individual factors.

Now the highest terms of the symmetric fundamental functions
\[a_1,\ a_2,\ a_3 \ldots a_n,\]
apart from the sign, are
\[\alpha_1,\quad \alpha_1\,\alpha_2,\quad \alpha_1\,\alpha_2\,\alpha_3, \ldots, \alpha_1\,\alpha_2\,\alpha_3 \ldots \alpha_n,\]
so if we form the product
\[P = \pm\,M\,a_1^{\nu_1-\nu_2}\,a_2^{\nu_2-\nu_3} \ldots a_{n-1}^{\nu_{n-1}-\nu_n}\,a_n^{\nu_n},\]
we get a symmetric function whose highest term, like that of $S$, is $A$.

\NFolio{1}{150}The difference
\[S - P = S'\]
is therefore again a symmetric function, whose highest term is lower than that of $S$ and which by our assumption we can express rationally in terms of the fundamental functions. Since $P$ is likewise expressed in this way, we have reached our goal. Here again it is clear that expressing the function in terms of the fundamental functions introduces no fractions if $S$ contained none to begin with.

This method of calculating symmetric functions also tells us the degree of the integral rational function of $a_1,\ a_2 \ldots a_n$ that expresses a given symmetric function of $\alpha_1,\ \alpha_2 \ldots \alpha_n$. For if $(\nu_1,\ \nu_2 \ldots \nu_n)$ is the order of the symmetric function (measured by the sequence of exponents of the first term), then $\nu_1$ is the degree of $P$ in all the $a_1, a_2 \ldots a_n$ taken together, and no term of higher degree can occur in the expanded expression for $S$. Nor can the term $P$ be canceled by any of the terms that follow, since $P$ is completely determined by the order of $S$, and the order of $S'$ and of all subsequent symmetric functions is lower than the order of $S$.

If, then, in place of $a_1, a_2 \ldots a_n$ we put
\[\frac{a_1}{a_0},\quad \frac{a_2}{a_0} \ldots \frac{a_n}{a_0},\]
then $a_0^{\nu_1}\,S$ is an \emph{integral homogeneous function} of the $\nu_1^{\text{th}}$ \emph{degree in} $a_0,\ a_1 \ldots a_n$, and multiplying $S$ by a lower power of $a_0$ cannot turn it into an integral function of the $a$.

\WSec{1}{46}{Discriminants.}{Discriminants.}
The preceding theorems show us how to express symmetric functions of the roots of an equation rationally in terms of its coefficients. The results were first derived on the assumption that the roots, or, what amounts to the same thing by the third chapter,
\NFolio{1}{151}the coefficients, were independent variables. But they cannot become false when particular numerical values are substituted for them, since at least for integral symmetric functions there are no denominators that can vanish.

We begin with a few applications to particular symmetric functions that will be important in what follows. We already noted in \Go{\Here-s-1-19}{\S~19} that interchanging two elements in the product of differences
\Weq{e-1-46-1}{1}{\begin{aligned}
P = {}&(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots(\alpha_1 - \alpha_n)\\
&\phantom{(\alpha_1 - \alpha_2)\,}(\alpha_2 - \alpha_3)\ldots(\alpha_2 - \alpha_n)\\
&\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
&\phantom{(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots}(\alpha_{n-1} - \alpha_n)
\end{aligned}}
changes only its sign. The square of this product will therefore remain unchanged under every interchange of two of the variables $\alpha$, and hence under all permutations; that is, it is a symmetric function of the variables. As we see from \Go{\Here-e-1-46-1}{(1)}, the order of this symmetric function is
\[(2\,n - 2,\ \ 2\,n - 4 \ldots 2,\, 0).\]

If, then, we take the function $f(x)$ with roots $\alpha_1, \alpha_2 \ldots \alpha_n$ in the form
\[f(x) = a_0\,x^n + a_1\,x^{n-1} + a_2\,x^{n-2} + \cdots + a_{n-1}\,x + a_n,\]
so that the coefficient of the highest power of $x$ need not be $1$, then $P^2$ is an integral rational function of
\Weq{e-1-46-2}{2}{\frac{a_1}{a_0},\ \ \frac{a_2}{a_0} \ldots \frac{a_n}{a_0},}
which we turn into a \emph{homogeneous} function of $a_0, a_1, \ldots a_n$ by multiplying by $a_0^{2n-2}$. We call this homogeneous function, defined then by
\Weq{e-1-46-3}{3}{a_0^{2\,n-2}\,P^2 = D,}
the \emph{discriminant of the function} $f(x)$. If we set $a_0 = 1$, we get the \emph{nonhomogeneous form of the discriminant}\footnote{Apart from the factor $(-\,1)^{\frac{n\,(n-1)}{2}}\ a_0^{2\,n-2}$, the discriminant is the same as what Gauss calls the determinant of the function (l. c., art.~6).}.

\NFolio{1}{152}\emph{The vanishing of the discriminant is the necessary and sufficient condition for two of the values} $\alpha_1,\ \alpha_2 \ldots \alpha_n$ \emph{to become equal to one another.}

We can write down a second expression for the discriminant as well.

By \Go{\Here-e-1-29-4}{\S~29, (4)}, we have
\[\begin{aligned}
f'(\alpha_1) &= a_0\,(\alpha_1 - \alpha_2)\,(\alpha_1 - \alpha_3)\ldots(\alpha_1 - \alpha_n)\\
f'(\alpha_2) &= a_0\,(\alpha_2 - \alpha_1)\,(\alpha_2 - \alpha_3)\ldots(\alpha_2 - \alpha_n)\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot &\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
f'(\alpha_n) &= a_0\,(\alpha_n - \alpha_1)\,(\alpha_n - \alpha_2)\ldots(\alpha_n - \alpha_{n-1}),
\end{aligned}\]
and since each factor $(\alpha_h - \alpha_k)$ occurs twice here, with opposite signs, it follows that
\Weq{}{5}{D = (-\,1)^{\frac{n\,(n-1)}{2}}\ a_0^{n-2}\,f'(\alpha_1)\,f'(\alpha_2) \ldots f'(\alpha_n).}

To work out the discriminant explicitly, we have, to begin with, a general method. By \Go{\Here-s-1-22}{\S~22} we had
\Weq{}{6}{(-\,1)^{\frac{n\,(n-1)}{2}}\ P = \left|\,
\begin{array}{l}
1,\ \alpha_1,\ \alpha_1^2 \ldots \alpha_1^{n-1}\\
1,\ \alpha_2,\ \alpha_2^2 \ldots \alpha_2^{n-1}\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
1,\ \alpha_n,\ \alpha_n^2 \ldots \alpha_n^{n-1}
\end{array}
\,\right|,}
and if, as in \Go{\Here-s-1-27}{\S~27}, we write the square of this determinant as a new determinant by multiplying along the columns and set
\[s_m = \alpha_1^m + \alpha_2^m + \cdots \alpha_n^m,\]
we get
\Weq{}{7}{D = a_0^{2\,n-2}\left|\,
\begin{array}{l}
s_0,\ \ \ s_1,\ s_2\ \ \ldots s_{n-1}\\
s_1,\ \ \ s_2,\ s_3\ \ \ldots s_n\\
\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\;\;\cdot\\
s_{n-1},\ s_n,\ s_{n+1} \ldots s_{2\,n-2}
\end{array}
\,\right|.}

But the quantities $s_m$ are the power sums that we already expressed in terms of the coefficients in \Go{\Here-s-1-42}{\S~42}; we need only put the quotients \Go{\Here-e-1-46-2}{(2)} in place of $a_1,\ a_2 \ldots a_n$.

So, for example, for $n = 2$ we find
\Weq{}{8}{D = a_0^2\,(s_0\,s_2 - s_1^2) = a_1^2 - 4\,a_0\,a_2,}
and for $n = 3$
\Weq{e-1-46-9}{9}{D = a_0^4\,(s_0\,s_2\,s_4 - s_0\,s_3^2 + 2\,s_1\,s_2\,s_3 - s_1^2\,s_4 - s_2^3).}

\NFolio{1}{153}Here, by \Go{\Here-s-1-42}{\S~42}, we are to substitute
\[\begin{aligned}
s_0 &= 3, \quad a_0 s_1 = -a_1\\
a_0^2 s_2 &= a_1^2 - 2 a_0 a_2\\
a_0^3 s_3 &= -a_1^3 + 3 a_0 a_1 a_2 - 3 a_0^2 a_3\\
a_0^4 s_4 &= a_1^4 - 4 a_0 a_1^2 a_2 + 4 a_0^2 a_1 a_3 + 2 a_0^2 a_2^2,
\end{aligned}\]
which gives
\Weq{e-1-46-10}{10}{D = a_1^2 a_2^2 + 18 a_0 a_1 a_2 a_3 - 4 a_0 a_2^3 - 4 a_1^3 a_3 - 27 a_0^2 a_3^2.}

\WSec{1}{47}{Discriminants of the forms of third and fourth order.}{Discriminants of the forms of third and fourth order.}
For functions of the third and fourth orders, the solutions of equations of those two degrees (\Go{\Here-s-1-35}{\S~35}, 37) give us a simple way to calculate the discriminants.

To begin with the cubic equation, the three roots of
\Weq{e-1-47-1}{1}{x^3 + a x + b = 0}
were given in the form
\Weq{e-1-47-2}{2}{\begin{aligned}
\alpha &= u + v\\
\beta &= \varepsilon u + \varepsilon^2 v\\
\gamma &= \varepsilon^2 u + \varepsilon v,
\end{aligned}}
where
\Weq{e-1-47-3}{3}{\varepsilon = \frac{-1 + \sqrt{-3}}{2}, \quad \varepsilon^2 = \frac{-1 - \sqrt{-3}}{2}}
are the complex cube roots of unity and $u$, $v$ are determined by \Go{\Here-e-1-35-8}{\S~35, (8)}.

From \Go{\Here-e-1-47-3}{(3)} we have
\Weq{}{4}{\varepsilon - \varepsilon^2 = \sqrt{-3}, \quad 1 - \varepsilon = \varepsilon^2 \sqrt{-3}, \quad 1 - \varepsilon^2 = -\varepsilon \sqrt{-3},}
and from \Go{\Here-e-1-47-2}{(2)}
\[\begin{aligned}
\alpha - \beta &= \sqrt{-3}\,(\varepsilon^2 u - \varepsilon v)\\
\alpha - \gamma &= -\sqrt{-3}\,(\varepsilon u - \varepsilon^2 v)\\
\beta - \gamma &= \sqrt{-3}\,(u - v).
\end{aligned}\]

Multiplying these gives
\Weq{}{5}{(\alpha - \beta)(\alpha - \gamma)(\beta - \gamma) = 3 \sqrt{-3}\,(u^3 - v^3).}

\NFolio{1}{154}Squaring this gives, by \Go{\Here-e-1-35-6}{\S~35, (6)}, the discriminant of the cubic equation \Go{\Here-e-1-47-1}{(1)}:
\Weq{}{6}{D = -(27 b^2 + 4 a^3).}

From this we get the discriminant of the general function
\Weq{}{7}{a_0 x^3 + a_1 x^2 + a_2 x + a_3,}
by substituting for $a$ and $b$ the expressions in \Go{\Here-e-1-34-4}{\S~34, (4)}, with $a_1$, $a_2$, $a_3$ replaced by
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0}, \quad \frac{a_3}{a_0},\]
and [\Go{\Here-e-1-46-3}{\S~46, (3)}] multiplying by $a_0^4$. We thus get
\[\begin{aligned}
a &= \frac{3 a_0 a_2 - a_1^2}{3 a_0^2},\\
b &= \frac{2 a_1^3 - 9 a_0 a_1 a_2 + 27 a_0^2 a_3}{27 a_0^3},
\end{aligned}\]
and consequently
\Weq{e-1-47-8}{8}{D = -\frac{1}{27 a_0^2}\left\{(2 a_1^3 - 9 a_0 a_1 a_2 + 27 a_0^2 a_3)^2 + 4(3 a_0 a_2 - a_1^2)^3\right\}.}

If we expand the square and the cube, we come back to formula \Go{\Here-e-1-46-10}{(10) of the preceding section}; but notice that formula \Go{\Here-e-1-47-8}{(8)} appears to have the denominator $27 a_0^2$, which cancels on expansion.

We can proceed in the same way with biquadratic equations. If $\alpha$, $\beta$, $\gamma$, $\delta$ are the roots of the biquadratic equation
\Weq{e-1-47-9}{9}{x^4 + a x^2 + b x + c = 0,}
then by \Go{\Here-e-1-37-5}{\S~37, (5)} we have
\Weq{e-1-47-10}{10}{\begin{aligned}
\alpha - \beta &= v + w, & \gamma - \delta &= v - w,\\
\alpha - \gamma &= w + u, & \delta - \beta &= w - u,\\
\alpha - \delta &= u + v, & \beta - \gamma &= u - v.
\end{aligned}}
Hence the discriminant of equation \Go{\Here-e-1-47-9}{(9)} is
\[D = (v^2 - w^2)^2 (w^2 - u^2)^2 (u^2 - v^2)^2;\]
that is, $D$ equals the discriminant of the cubic resolvent in \Go{\Here-e-1-37-4}{\S~37, (4)},
\Weq{e-1-47-11}{11}{z^3 + 2 a z^2 + (a^2 - 4c) z - b^2 = 0,}
whose roots are $u^2$, $v^2$, $w^2$.

Now if we calculate this discriminant by formula \Go{\Here-e-1-46-10}{(10) of \S~46}, putting
\NFolio{1}{155}\[a_0 = 1, \quad a_1 = 2\,a, \quad a_2 = a^2 - 4\,c, \quad a_3 = -\,b^2,\]
it follows that
\Weq{}{12}{\begin{aligned}
D ={}& -\,4\,a^3 b^2 + 144\,a c b^2 + 16\,a^4 c \\
& - 128\,a^2 c^2 + 256\,c^3 - 27\,b^4.
\end{aligned}}

If instead we calculate the discriminant of the cubic equation \Go{\Here-e-1-47-11}{(11)} by formula \Go{\Here-e-1-47-8}{(8)}, we get
\Weq{e-1-47-13}{13}{27\,D = 4\,(a^2 + 12\,c)^3 - (2\,a^3 - 72\,a c + 27\,b^2)^2.}

We derive from this the discriminant of the general function of the fourth degree
\Weq{}{14}{f(x) = a_0\,x^4 + a_1\,x^3 + a_2\,x^2 + a_3\,x + a_4}
by expressing $a$, $b$, $c$, as in \Go{\Here-e-1-34-4}{\S~34, (4)}, by
\[\frac{-\,3\,a_1^2}{8} + a_2,\]
\[\Tight \frac{a_1^3}{8} - \frac{a_1 a_2}{2} + a_3,\]
and
\[\frac{-\,3\,a_1^4}{256} + \frac{a_1^2 a_2}{16} - \frac{a_1 a_3}{4} + a_4,\]
then replacing $a_1$, $a_2$, $a_3$, $a_4$ by
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0}, \quad \frac{a_3}{a_0}, \quad \frac{a_4}{a_0}\]
and multiplying by $a_0^6$.

If, after carrying out this simple calculation, we write, for short,
\Weq{e-1-47-15}{15}{A = a_2^2 - 3\,a_1 a_3 + 12\,a_0 a_4,}
and
\Weq{e-1-47-16}{16}{B = 27\,a_1^2 a_4 + 27\,a_0 a_3^2 + 2\,a_2^3 - 72\,a_0 a_2 a_4 - 9\,a_1 a_2 a_3,}
then \Go{\Here-e-1-47-13}{(13)} gives
\Weq{e-1-47-17}{17}{27\,D = 4\,A^3 - B^2.}

The quantities $A$ and $B$, which will occupy us again in the next chapter, are called the \emph{first} and \emph{second invariants} of the biquadratic function $f$. Thus by \Go{\Here-e-1-47-17}{(17)} we can express the discriminant rationally in terms of these quantities, though not with integer coefficients; if we carry out the calculation prescribed in \Go{\Here-e-1-47-17}{(17)} to express $D$ in terms of the coefficients $a_0, a_1, a_2, a_3, a_4$\Sic{1x30} themselves, it must still be possible to cancel the factor 27. We will not set down the long expression here, since calculating it presents no difficulty at all.

\NextFolio{1}{156}\WSec{1}{48}{Resultants.}{Resultants.}
Another application of the theory of symmetric functions—one that includes, incidentally, the calculation of discriminants as a special case—is the calculation of resultants.

Let
\Weq{}{1}{f(x) = a_0\,x^n + a_1\,x^{n-1} + a_2\,x^{n-2} + \cdots + a_n,}
\Weq{}{2}{\Tight \varphi(x) = b_0\,x^m + b_1\,x^{m-1} + b_2\,x^{m-2} + \cdots + b_m}
be two integral rational functions of the $n^{\text{th}}$ and $m^{\text{th}}$ degrees, and let $\alpha_1, \alpha_2 \ldots \alpha_n$ be the roots of the first, so that we can also write
\Weq{}{3}{f(x) = a_0\,(x - \alpha_1)\,(x - \alpha_2) \ldots (x - \alpha_n).}

Now the product
\[\varphi(\alpha_1)\,\varphi(\alpha_2) \ldots \varphi(\alpha_n)\]
is a symmetric function of the roots of $f(x)$ and can therefore be expressed as an integral rational function of
\[\frac{a_1}{a_0}, \quad \frac{a_2}{a_0} \ldots \frac{a_n}{a_0}.\]
The order of this symmetric function is $(m, m \ldots m)$ (\Go{\Here-s-1-45}{\S~45}), and so
\Weq{e-1-48-4}{4}{R = a_0^m\,\varphi(\alpha_1)\,\varphi(\alpha_2) \ldots \varphi(\alpha_n)}
is an integral rational homogeneous function of the $m^{\text{th}}$ order in $a_0, a_1 \ldots a_n$. As the expression shows, it is also an integral homogeneous function of the $n^{\text{th}}$ order in $b_0, b_1 \ldots b_m$. It is called the \emph{resultant} of the two functions $f(x)$ and $\varphi(x)$. A second representation justifies the name.

If we denote the roots of $\varphi(x)$ by $\beta_1, \beta_2 \ldots \beta_m$, so that we write
\Weq{}{5}{\varphi(x) = b_0\,(x - \beta_1)\,(x - \beta_2) \ldots (x - \beta_m),}
then by \Go{\Here-e-1-48-4}{(4)} we have
\Weq{e-1-48-6}{6}{R = a_0^m\,b_0^n \prod\limits^{i,\,k}(\alpha_i - \beta_k),}
where the product sign $\prod$ ranges over all the indices $i = 1, 2 \ldots n$, $k = 1, 2 \ldots m$.

\NFolio{1}{157}This expression now shows that, apart from the factor $(-1)^{mn}$, $R$ depends on $\varphi(x)$ in the same way as on $f(x)$, and that we can therefore also write
\Weq{}{7}{(-1)^{mn}\, R = b_0^n\, f(\beta_1)\, f(\beta_2)\, \ldots\, f(\beta_m).}

Discriminants are thus a special case of resultants, which we get by taking for $\varphi(x)$ the derivative $f'(x)$.

\emph{The vanishing of the resultant of $f(x)$ and $\varphi(x)$ is the necessary and sufficient condition for the two equations}
\[f(x) = 0 \quad \text{and} \quad \varphi(x) = 0\]
\emph{to have a common root.}

The equation we get by setting the resultant equal to zero is also called the \Example{41}\emph{final equation} from $f(x) = 0$ and $\varphi(x) = 0$, and forming the final equation is called \emph{elimination} of $x$.

To calculate resultants we can use the greatest common divisor algorithm (\Go{\Here-s-1-6}{\S~6}). For if $m \leqq n$, we can find an integral function $Q$ and another such function $\psi(x)$ whose degree is \emph{less} than $m$, such that
\[f(x) = Q\varphi(x) + \psi(x).\]
Then if we put one of the roots $\beta_i$ in place of $x$, we have
\[f(\beta_i) = \psi(\beta_i),\]
and so
\Weq{}{8}{b_0^n \prod\limits^{i} f(\beta_i) = b_0^n \prod\limits^{i} \psi(\beta_i).}
If $m'$ is the degree of $\psi(x)$, then
\Weq{}{9}{b_0^{m'} \prod\limits^{i} \psi(\beta_i) = R'}
is the resultant of $\varphi(x)$ and $\psi(x)$, and hence
\Weq{}{10}{R = b_0^{n-m'}\, R'.}

This reduces the calculation of the resultant $R$ to that of $R'$. We can now divide $\varphi(x)$ by $\psi(x)$ in turn, and so reduce the calculation of $R'$ to that of a resultant of functions of ever lower degree, until at last we come to a constant, that is, a function of the coefficients $a$, $b$, which must be identical with the resultant we are looking for.

\NFolio{1}{158}Calculating resultants is usually quite laborious. We will give only the simplest example, the resultant of two quadratic functions:
\[f(x) = a_0 x^2 + a_1 x + a_2,\]
\[\Tight \varphi(x) = b_0 x^2 + b_1 x + b_2.\]

Here we can calculate the product
\[R = a_0^2 (b_0 \alpha_1^2 + b_1 \alpha_1 + b_2) (b_0 \alpha_2^2 + b_1 \alpha_2 + b_2)\]
directly. Putting
\[- a_0 (\alpha_1 + \alpha_2) = a_1, \qquad a_0 \alpha_1 \alpha_2 = a_2,\]
we get
\Weq{}{11}{R = a_0^2 b_2^2 + a_2^2 b_0^2 - b_0 b_1 a_1 a_2 - a_0 a_1 b_1 b_2
+ b_0 b_2 a_1^2 + a_0 a_2 b_1^2 - 2 a_0 b_0 a_2 b_2,}
or, what comes to the same thing,
\Weq{}{12}{R = (a_0 b_2 - a_2 b_0)^2 - (a_0 b_1 - a_1 b_0) (a_1 b_2 - a_2 b_1).}

Apart from a numerical (integer) factor, the individual terms of the resultant of the two functions $f(x)$ and $\varphi(x)$ of the $n^{\text{th}}$ and $m^{\text{th}}$ degrees have the form
\Weq{}{13}{a_0^{\nu_0} a_1^{\nu_1} \ldots a_n^{\nu_n} b_0^{\mu_0} b_1^{\mu_1} \ldots b_m^{\mu_m},}
where, as follows from the degrees found above,
\Weq{}{14}{\begin{aligned}
\nu_0 + \nu_1 + \cdots + \nu_n &= m \\
\mu_0 + \mu_1 + \cdots + \mu_m &= n.
\end{aligned}
\Sic{1x31}}

But we can give one more relation among these exponents.

For [by \Go{\Here-e-1-48-6}{(6)}] $R$ is a homogeneous function of the $n\,m^{\text{th}}$ degree in the $n+m$ variables $\alpha, \beta$; moreover, $a_0$ is of degree zero, $a_1$ of degree one, $a_2$ of degree two, and so on, in the $\alpha$, and in general $a_k$ and $b_k$ are of the $k^{\text{th}}$ degree in these variables. Hence
\Weq{e-1-48-15}{15}{\begin{aligned}
\nu_1 + 2 \nu_2 + 3 \nu_3 + \cdots + n \nu_n \\
{}+ \mu_1 + 2 \mu_2 + 3 \mu_3 + \cdots + m \mu_m &= n m,
\end{aligned}}
a relation from which we can draw an important conclusion that we will discuss in a little more detail in the next section.

\NextFolio{1}{159}\WSec{1}{49}{Elimination. Bézout's theorem.}{Elimination. Bézout’s theorem.}
If in the two functions
\Weq{e-1-49-1}{1}{\begin{aligned}
f(x) &= a_0 x^n + a_1 x^{n-1} + \cdots + a_n \\
\varphi(x) &= b_0 x^m + b_1 x^{m-1} + \cdots + b_m
\end{aligned}}
the coefficients $a$, $b$ are themselves integral rational functions of a quantity $y$, then the resultant will also be an integral rational function of $y$, which we will denote by $F(y)$. Forming this equation is the \emph{elimination} of $x$ from the two equations \Go{\Here-e-1-49-1}{(1)}.

The equation
\Weq{e-1-49-2}{2}{F(y) = 0}
has as roots all the values of $y$ for which the two equations
\Weq{e-1-49-3}{3}{f(x) = 0, \qquad \varphi(x) = 0}
have a common root. If condition \Go{\Here-e-1-49-2}{(2)} is satisfied, we find the values of $x$ that satisfy the two equations \Go{\Here-e-1-49-3}{(3)} by finding the greatest common divisor of $f(x)$ and $\varphi(x)$. This common divisor is of the \emph{first degree}, and so determines $x$ rationally, if there is only \emph{one} such common root; otherwise it is of a correspondingly higher degree, and to determine $x$ we still have to solve an equation of higher degree.

If each root of the resultant has just one common root $x$ corresponding to it, then the number of pairs of values $x$, $y$ that satisfy equations \Go{\Here-e-1-49-3}{(3)} equals the degree of the resultant in $y$. Now if the coefficients $a$ are of degree $\nu$ and the coefficients $b$ of degree $\mu$ in $y$, then by the degrees found \Go{\Here-s-1-48}{in the preceding section} the resultant has degree
\Weq{e-1-49-5}{5}{m\nu+n\mu;\Sic{1x32}}
that, then, is the number of common pairs of roots. But this number can still change: the coefficients may be such that
\NFolio{1}{160}the highest power of $y$ drops out of the final equation. We could then save the agreement with \Go{\Here-e-1-49-5}{(5)} only by arbitrarily adding roots at infinity. Multiple roots, too, give cause for concern. We can partly get around these difficulties by taking the equations in \emph{homogeneous} form, a form in which the problem of elimination arises especially in geometry.

For if the function $f(x)$ comes from a homogeneous function of the $n^{\text{th}}$ order in the three variables $x, y, z$ (a ternary form) by arranging it in powers of $x$, then the coefficients $a_0, a_1, a_2 \ldots a_n$ are homogeneous forms in the two variables $y, z$ of the degree indicated by the index. Thus $a_0$ is a constant, $a_1$ a linear form, $a_2$ a quadratic form, and so on, and the same holds for the coefficients $b_0, b_1 \ldots b_m$ of the function $\varphi(x)$.

If $x, y, z$ are triangular coordinates in the plane, then $f(x) = 0$, $\varphi(x) = 0$ are the equations of curves of the $n^{\text{th}}$ and $m^{\text{th}}$ orders, and the common roots of the two equations (the ratios $x:y:z$) represent the points of intersection of the two curves. The final equation we get by eliminating $x$ is a homogeneous equation whose degree, by \Go{\Here-e-1-48-15}{(15) of \S~48}, is $nm$.

There can be no lowering of the degree here; the final equation is always a homogeneous equation of the $nm^{\text{th}}$ degree in the two unknowns $y, z$. The only exception to watch for here is that the resultant may vanish identically (for all $y, z$), in which case there are infinitely many common roots. In geometry this means that the two curves have part of a curve in common, not just individual points.

If the equations $f = 0$, $\varphi = 0$ have only finitely many common roots, then in the expressions
\[y_1 = y + \beta x, \qquad z_1 = z + \gamma x\]
we can choose the constants $\beta, \gamma$ so that, whenever a single value of the ratio $y : z$ corresponds to several different values of $x$ satisfying equations \Go{\Here-e-1-49-1}{(1)}, the corresponding values of $y_1 : z_1$ are all different.

\NFolio{1}{161}We can then also regard $f$ and $\varphi$ as homogeneous functions of degrees $n$ and $m$\Sic{1x33} in the variables $x, y_1, z_1$, and the resultant will then be a homogeneous function $R(y_1, z_1)$ of the $mn^{\text{th}}$ degree in $y_1$ and $z_1$. Substituting
\[y_1 = b' + b\lambda, \qquad z_1 = c' + c\lambda\]
in it, we get an equation of the $mn^{\text{th}}$ degree in $\lambda$, and, if $R(y_1, z_1)$ does not vanish identically, we can choose the constants $b, b', c, c'$ so that the coefficient of the highest power of $\lambda$, namely $R(b, c)$, is not zero. Then only one set of values of the ratio $x:y:z$ corresponds to each root of the resultant, and so the number of common roots of $f$ and $\varphi$ is at most $mn$. To be able to state the theorem that the number of common roots is always equal to $mn$, we must still adopt a convention by which certain of these pairs of values are counted more than once.

The theorem which, in geometric dress, says that two curves of the $m^{\text{th}}$ and $n^{\text{th}}$ orders intersect in $mn$ points is called \emph{Bézout's theorem}.

\WSec{1}{50}{Elimination from several equations.}{Elimination from several equations.}
The principles of elimination that we applied to two equations above can be extended without difficulty to several equations with a corresponding number of unknowns.

Let us begin with the equations
\Weq{e-1-50-1}{1}{f(x) = 0, \quad \varphi(x) = 0, \quad \psi(x) = 0,}
of degrees $m, n, p$, taking their coefficients $a_i, b_i, c_i$ for now as independent variables.

We apply the greatest common divisor algorithm to two of them, say $f(x), \varphi(x)$, and get a last remainder, which is a rational function of the $a$ and $b$ and, once its denominators are cleared, agrees with the resultant $R$ of $f(x)$ and $\varphi(x)$, and a next-to-last remainder, which is a \emph{linear function} of $x$. The condition for $f = 0$ and $\varphi = 0$ to have a common root is that the resultant vanish, and the next-to-last remainder
\NFolio{1}{162}gives, on this assumption, a rational expression for the common root in terms of the coefficients.

We substitute this expression in $\psi(x)$ and clear all the denominators. This gives an integral rational function of the coefficients $a$, $b$, $c$, which we will denote by $S$, and \emph{its vanishing together with $R = 0$ gives the necessary and sufficient condition for the three equations \Go{\Here-e-1-50-1}{(1)} to have a common root}.

Let us now replace the coefficients $a$, $b$, $c$ of the functions \Go{\Here-e-1-50-1}{(1)} by integral rational functions of a second unknown $y$, whose coefficients we will denote by $\alpha$, $\beta$, $\gamma$ and for the moment regard as independent variables.

$R$ and $S$ will then be integral rational functions of $\alpha$, $\beta$, $\gamma$ and $y$. If, then, we treat the equations
\Weq{}{2}{R = 0, \qquad S = 0}
as equations in $y$, we can form their resultant $T$ by the rules \Go{\Here-s-1-49}{of the preceding section}. If it does not vanish identically, it will be an integral rational function of the coefficients $\alpha$, $\beta$, $\gamma$, and the equation
\Weq{e-1-50-3}{3}{T = 0}
is the necessary and sufficient condition for the system of equations \Go{\Here-e-1-50-1}{(1)} to be satisfied by one or more pairs of values $x$, $y$. $T$ is called the \emph{resultant of the system \Go{\Here-e-1-50-1}{(1)}.} Thus from the three equations \Go{\Here-e-1-50-1}{(1)}, by \emph{eliminating the unknowns $x$ and $y$, we can form a final equation for $z$\Sic{1x34}.}

If we now replace the $\alpha$, $\beta$, $\gamma$ in turn by integral rational functions of a third unknown $z$, then $T$ becomes an equation in $z$. The functions $f$, $\varphi$, $\psi$ become functions of the three unknowns $x$, $y$, $z$. The degree of equation \Go{\Here-e-1-50-3}{(3)} gives the number of sets of values $x$, $y$, $z$ for which all three equations \Go{\Here-e-1-50-1}{(1)} are satisfied at once.

But if the coefficients are such that $T$ vanishes identically (for all values of $z$), then there are infinitely many sets of values $x$, $y$, $z$ that satisfy equations \Go{\Here-e-1-50-1}{(1)} at once.

If we regard $x$, $y$, $z$ as Cartesian coordinates, equations \Go{\Here-e-1-50-1}{(1)} each represent a surface. The degree of the final equation $T = 0$ in $z$ gives the
\NFolio{1}{163}number of points of intersection of the three surfaces. But if $T$ is identically zero, the three surfaces have either part of a surface or a curve in common.

We can find the degree of the final equation in the following way, without any lengthy considerations about the degrees of the functions $R$, $S$, $T$. To free ourselves from exceptional cases, we introduce homogeneous variables by adding a fourth, $u$, and thus consider three homogeneous quaternary equations
\Weq{e-1-50-4}{4}{F(x, y, z, u) = 0, \quad \Phi(x, y, z, u) = 0, \quad \Psi(x, y, z, u) = 0}
of orders $m$, $n$, $p$.

Take the special case in which each of these three functions splits entirely into linear factors. Clearly, if the number of common solutions is not infinite, it must equal the product $mnp$; for we can set one linear factor of each of $F$, $\Phi$, $\Psi$ equal to zero at the same time, and so get $mnp$ systems of three linear equations each, which, if they are independent of one another, give as many sets of values of the ratios $x : y : z : u$.

The conclusion that the degree of the final equation of \Go{\Here-e-1-50-4}{(4)} is just as high in the general case looks questionable at first. But, as F. Klein has pointed out, the following simple argument removes the doubt altogether.

Imagine that we first form the final equation from equations \Go{\Here-e-1-50-4}{(4)} on the assumption that the coefficients in equations \Go{\Here-e-1-50-4}{(4)} are independent variables. The resultant we get after eliminating $x$, $y$ certainly does not vanish identically, since it already fails to vanish identically for particular sets of coefficients, for example when $F$, $\Phi$, $\Psi$ split into linear factors, and we get a homogeneous final equation of a certain degree in the two unknowns $z$, $u$, a degree we have yet to find.

If we specialize the coefficients in any way, the final equation may, to be sure, be satisfied identically; but if that does not happen, its order cannot change (since all the terms are of the same order). Now under the specialization assumed above, in which the functions $F$, $\Phi$, $\Psi$ split,
\NFolio{1}{164}the final equation does not vanish identically but has order $mnp$. This, then, must also be the degree of the final equation in the general case.

This proves \emph{Bézout}'s theorem for three homogeneous quaternary equations.

We have restricted ourselves to three equations here solely for the sake of simplicity. The extension required for the case of $n$ equations in $n + 1$ homogeneous unknowns follows at once and can be left to the reader.

For our general problem we need only add that these considerations show that the problem of algebra, so far as it concerns solving algebraic equations of any kind, is thus reduced to dealing with \emph{a chain of equations in one unknown each}.

\WSec{1}{51}{Decomposable and indecomposable functions.}{Decomposable and indecomposable functions.}
Among integral rational functions in several variables we must distinguish \emph{decomposable} and \emph{indecomposable} functions.

An integral rational function in any number of variables is called \emph{decomposable} if it can be written as the product of at least two integral rational functions of the same variables; if it cannot be written as such a product, it is called \emph{indecomposable}.

If a function is decomposable, the degree of each factor is lower than that of the function itself. A \emph{linear} function is therefore always indecomposable, and \emph{every integral rational function can be decomposed into finitely many indecomposable functions.}

We call an integral function $W$ divisible by another, $w$, if there is a third integral function $w'$ such that
\[W = w\,w'.\]
It then follows that if $U$ is divisible by $w$ and $V$ is an arbitrary integral function, the product $UV$
\NFolio{1}{165}is also divisible by $w$; and if $U$, $U'$, $U''\ldots$ are divisible by $w$ and $V$, $V'$, $V''\ldots$ are arbitrary integral rational functions, then $UV + U'V' + U''V''\ldots$ is also divisible by $w$.

If $W$ is divisible by $w$, we also say that $w$ \emph{divides $W$}.

Two integral rational functions $U$, $V$ that are not divisible by one and the same integral rational function are called \emph{relatively prime or coprime}.

We prove the following theorem:

I. \emph{If $U$, $V$, $v$ are integral rational functions in any number of variables, and if $U$ and $v$ are relatively prime and $UV$ is divisible by $v$, then $V$ is divisible by $v$.}

This theorem corresponds exactly to a familiar fundamental theorem about integers: if a product of two integers is divisible by a third integer that is coprime to one factor, the other factor must be divisible by that integer.

We prove it by complete induction. If $U$, $V$, $v$ depend on only \emph{one} variable $x$, the theorem is true; for by \Go{\Here-s-1-6}{\S~6} (Theorem I), if $U$ and $v$ are relatively prime, we can find two other integral functions $P$ and $p$ of $x$ such that
\[PU + pv = 1.\]
Multiplying by $V$ gives
\[PUV + pVv = V,\]
and we can see from this that if $UV$ is divisible by $v$, then $V$ is also divisible by $v$.

So we assume that the theorem we want to prove has been proved for functions of $n$ or fewer variables, and from this we deduce that it holds for functions of $n + 1$ variables.

To do this we must draw a few consequences from Theorem I, which we are assuming to be true, until we can conclude that the theorem holds for the next higher number of variables.

If $v$ is an indecomposable function, another function $U$ of the same variables is either relatively prime to $v$ or divisible by $v$. It follows by I that a product of
\NFolio{1}{166}two functions $UV$ can be divisible by $v$ only if one of the two factors is divisible by $v$. The same holds for a product of several functions, and so Theorem I gives the theorem:

II. \emph{A product of several integral rational functions is divisible by an indecomposable function $v$ only if at least one of the factors of the product is divisible by $v$.}

If an integral rational function $U$ is decomposed into indecomposable factors in two ways,
\[U = v\,v'\,v''\dots = w\,w'\,w''\dots,\]
then by II at least one of the factors $v, v', v''\dots$ must be divisible by $w$, say $v$. But then, since $v$ too is indecomposable, $v$ can differ from $w$ only by a constant factor.

Thus if $c$ is this constant factor, we have
\[c\,v'\,v''\cdots = w'\,w''\dots,\]
which shows that one of the functions $v', v''\dots$, say $v'$, is divisible by $w'$ and so differs from $w'$ only by a constant factor.

So we get a second consequence of Theorem I:

III. \emph{Apart from constant factors, an integral rational function can be decomposed into indecomposable factors in only one way}.

This gives us the notion of the \emph{greatest common divisor} of two or more integral rational functions $U, V\dots$. By this we mean the product of all the indecomposable factors that occur in the decompositions of each of the functions $U, V\dots$, or the function of highest possible degree that divides all the functions $U, V\dots$. By III this function is completely determined for every system of functions $U, V\dots$, apart from a constant factor.

Several functions $U, V, W\dots$ are called relatively prime if no two of them have a common divisor.

All these definitions and theorems are exactly analogous to some very familiar theorems of elementary number theory, where they arise as consequences of the greatest common
\NFolio{1}{167}divisor algorithm, except that here the indecomposable functions take the place of the prime numbers.

We give one more such theorem:

IV. \emph{If $u$, $v$ are relatively prime and $Uu$, $Uv$ are divisible by $w$, then $U$ is divisible by $w$}.

For if we decompose the integral rational functions $U, u, v, w$ into their indecomposable factors, any factor of $w$, since it cannot occur in both $u$ and $v$, must divide $U$. We cancel it from $U$ and $w$ and argue in the same way for the next factor of $w$, and so on.

We now consider integral rational functions of one variable $t$,
\[f(t) = u_0 t^m + u_1 t^{m-1} + \cdots + u_{m-1} t + u_m,\]
whose coefficients are integral rational functions of $n$ variables $x$, of which $t$ is independent.

If the coefficients $u_0, u_1 \ldots u_m$ have no common divisor, $f(t)$ is called \emph{primitive}; otherwise the greatest common divisor of the coefficients $u_0, u_1 \ldots u_m$ is called the \emph{divisor of the function} $f(t)$ (cf. \Go{\Here-s-1-2}{\S~2}).

Still assuming that I holds, we conclude:

V. \emph{The product of two primitive functions $f(t)$ and $\varphi(t)$ is again a primitive function, and the divisor of a product of two imprimitive functions equals the product of the divisors of the two factors.}

The proof is just the same as for the corresponding theorem in \Go{\Here-s-1-2}{\S~2}.

Let
\Weq{}{1}{\begin{aligned}
f(t) &= u_0 t^m + u_1 t^{m-1} + \cdots + u_m \\
\varphi(t) &= v_0 t^\mu + v_1 t^{\mu-1} + \cdots + v_\mu
\end{aligned}}
be two primitive functions and
\Weq{}{2}{F(t) = U_0 t^{m+\mu} + U_1 t^{m+\mu-1} + \cdots + U_{m+\mu}}
their product. Then if $r$ denotes any digit from the sequence $0, 1 \ldots m$, and $s$ any digit from $0, 1, 2 \ldots \mu$ (\Go{\Here-s-1-2}{\S~2}), we have
\Weq{e-1-51-3}{3}{\begin{aligned}
U_{r+s} &= u_r v_s + u_{r-1} v_{s+1} + \cdots \\
&\qquad + u_{r+1} v_{s-1} + \cdots.
\end{aligned}}

\NFolio{1}{168}Now if $w$ is any indecomposable function that divides neither all the $u_r$ nor all the $v_s$, we choose $r$ and $s$ in \Go{\Here-e-1-51-3}{(3)} so that $u_r$ is the first $u$ not divisible by $w$, and hence $u_{r-1}, u_{r-2}\dots$ are divisible by $w$, and so that $v_s$ is likewise the first $v$ not divisible by $w$. Then $U_{r+s}$ cannot be divisible by $w$ either, because all the terms except the first are divisible by $w$; that is, $F(t)$ is primitive.

It follows at once that if $p$ and $q$ are any integral rational functions of the $x$, then $pq$ is the divisor of the product of the two imprimitive functions $pf(t)$, $q\varphi(t)$; this is the second part of theorem V. It follows further:

VI. \emph{If an integral rational function $F(t)$ in the $n+1$ variables $x$ and $t$ can be decomposed into two factors that are integral in $t$ and at least rational in the $x$, then it can also be decomposed into two functions that are integral and rational in $x$ and $t$}.

For by assumption there is an integral rational function $w$ of the $x$ alone and there are two integral rational functions of the $x$ and $t$, $f_1(t)$, $\varphi_1(t)$, such that
\[w\,F(t) = f_1(t)\,\varphi_1(t).\]
By (V), $w$ must divide the product of the divisors of $f_1(t)$ and $\varphi_1(t)$, so we can also write
\[F(t) = f(t)\,\varphi(t),\]
where $f(t)$, $\varphi(t)$ are likewise integral rational functions of $x$ and $t$, and have the same degrees in $t$ as $f_1(t)$ and $\varphi_1(t)$, as was to be proved. — We conclude further that if two functions $F(t)$, $f(t)$, regarded as integral rational functions in the $n+1$ variables $x$ and $t$, are relatively prime in the sense defined above, then they must also prove relatively prime when treated as functions of $t$ alone and subjected to the greatest common divisor algorithm (\Go{\Here-s-1-6}{\S~6}). For if they had a common divisor that was integral in $t$ and fractional in the $x$, we could find an integral function $T$ of $x$ and $t$ and an integral function $P$ of the $x$ alone such that
\[P\,F(t) = T\,F_1(t), \qquad P\,f(t) = T\,f_1(t),\]
where $F_1, f_1$ are integral functions with no common
\NFolio{1}{169}divisor. By IV, then, $P$ would have to divide the divisor of $T$, and $F(t)$ and $f(t)$ could not be relatively prime. Thus by \Go{\Here-s-1-6}{\S~6} we can find two integral rational functions $Q$, $q$ of $x$ and $t$ and an integral rational function $X$ of the $x$ alone such that the identity
\Weq{e-1-51-4}{4}{QF(t) + qf(t) = X}
holds.

If now $\Phi(t)$ is another integral rational function of $x$ and $t$, multiplying \Go{\Here-e-1-51-4}{(4)} by $\Phi(t)$ gives
\[Q\Phi(t)F(t) + q\Phi(t)f(t) = X\Phi(t),\]
so that if $\Phi(t)F(t)$ is divisible by $f(t)$, then $X\Phi(t)$ is also divisible by $f(t)$.

Accordingly, if $\varphi(t)$ and $\psi(t)$ again denote two integral functions of $x$ and $t$, we can write
\Weq{e-1-51-5}{5}{\begin{aligned} X\Phi(t) &= \varphi(t)f(t) \\ F(t)\Phi(t) &= \psi(t)f(t). \end{aligned}}

If we multiply the second of these equations by $X$ and replace $X\Phi(t)$ by the expression $\varphi(t)f(t)$ from the first, we can cancel $f(t)$, and it follows that
\[\varphi(t)F(t) = X\psi(t).\]

By IV, then, $X$ must divide the divisor of $\varphi(t)f(t)$ as well as that of $\varphi(t)F(t)$, and since the functions $f(t)$ and $F(t)$, and hence their divisors too, are relatively prime, $X$ must divide the divisor of $\varphi(t)$. If we accordingly put
\[\varphi(t) = X\varphi_1(t),\]
it follows from \Go{\Here-e-1-51-5}{(5)} that
\[\Phi(t) = \varphi_1(t)f(t);\]
that is, $\Phi(t)$ is divisible by $f(t)$. Thus:

VII. \emph{If $F(t)$ and $f(t)$ are relatively prime and $\Phi(t)F(t)$ is divisible by $f(t)$, then $\Phi(t)$ is divisible by $f(t)$}.

But this is nothing other than Theorem I for functions in $n + 1$ variables, and so I is proved in general.

\NextFolio{1}{170}\WSec{1}{52}{The \Example{167}Tschirnhausen transformation.}{The Tschirnhausen transformation.}
We now come to another important application of the theory of symmetric functions and the calculation of resultants: the transformation of algebraic equations due to Tschirnhausen\footnote{Acta eruditorum, Leipzig 1683.}.

Let
\Weq{e-1-52-1}{1}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n}
be any function of the $n^{\text{th}}$ degree, and let
\Weq{}{2}{y = \frac{\chi(x)}{\psi(x)}}
be any (integral or fractional) rational function of $x$, for which we make only the one assumption that $f(x)$ and $\psi(x)$ are to have \emph{no common divisor}. By the last theorem of \Go{\Here-s-1-6}{\S~6} we can then find the functions $F(x)$ and $\varphi(x)$, the latter of degree at most $n-1$, so that
\Weq{}{3}{\chi(x) = F(x) f(x) + \varphi(x) \psi(x).}
Thus whenever a root of the equation
\Weq{e-1-52-4}{4}{f(x) = 0}
is put in place of $x$, we have
\[\frac{\chi(x)}{\psi(x)} = \varphi(x).\]
Now since we will consider the values of $y$ \emph{only for those values of $x$ that are roots of \Go{\Here-e-1-52-4}{(4)}}, we lose nothing in generality if we put
\[y = \varphi(x)\]
from the outset, taking it, then, to be an integral function of the $(n-1)^{\text{th}}$ degree. So let
\Weq{e-1-52-5}{5}{y = \varphi(x) = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_{n-1} x^{n-1},}
with the coefficients $\alpha$ left entirely undetermined for now.

If we write
\Weq{e-1-52-6}{6}{x_1, x_2 \ldots x_n}
for
\NFolio{1}{171}the roots of equation \Go{\Here-e-1-52-4}{(4)}, then \Go{\Here-e-1-52-5}{(5)} gives the corresponding values of $y$:
\Weq{e-1-52-7}{7}{y_1 = \varphi(x_1), \quad y_2 = \varphi(x_2) \ldots y_n = \varphi(x_n),}
and the product
\Weq{}{8}{\Phi(y) = (y - y_1)(y - y_2) \ldots (y - y_n)}
is a \emph{symmetric function} of the quantities \Go{\Here-e-1-52-6}{(6)} and can therefore \emph{be expressed rationally in terms of the coefficients of $f(x)$}.

Let $\Phi(y)$, expressed in this way, take the form
\Weq{}{9}{\Phi(y) = y^n + b_1 y^{n-1} + b_2 y^{n-2} + \cdots + b_{n-1} y + b_n.}

The coefficients $b_\nu$ are given in terms of the $y_i$ by the formulas of \Go{\Here-s-1-7}{\S~7},
\[b_1 = -\sum y_1, \quad b_2 = \sum y_1 y_2, \quad b_3 = -\sum y_1 y_2 y_3 \ldots,\]
which show \emph{that $b_\nu$ is an integral rational homogeneous function of the $\nu^{\text{th}}$ degree in the variables $\alpha_0,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$}.

$\Phi(y)$ is nothing other than the resultant of the two equations
\Weq{e-1-52-10}{10}{f(x) = 0, \quad \varphi(x) - y = 0.}
Conversely, by \Go{\Here-s-1-49}{\S~49}, when $y$ is equal to one of the values $y_1, y_2 \ldots y_n$, we can also express the common root of these two equations \Go{\Here-e-1-52-10}{(10)} rationally in terms of the coefficients of \Go{\Here-e-1-52-10}{(10)}, that is, rationally in terms of $a_i$, $\alpha_i$, $y$, provided that \emph{there is only one such common root.}

This happens if the $n$ values $y_1, y_2 \ldots y_n$ are all different. We then get an expression
\[x = \beta_0 + \beta_1 y + \beta_2 y^2 + \cdots + \beta_{n-1} y^{n-1}\]
that holds when we put one of the values \Go{\Here-e-1-52-6}{(6)} for $x$ and the corresponding value \Go{\Here-e-1-52-7}{(7)} for $y$. The quantities $\beta_i$ are formed rationally from the $a_i$ and $\alpha_i$.

But if some of the values $y_1, y_2 \ldots y_n$ are equal, finding the corresponding values of the $x$ still calls for solving an equation of the corresponding degree. \emph{This degree, however, is always less than $n$}, since the function $\varphi(x)$ can take the same value $y$ for at most $n-1$ values of $x$. Thus if the equation
\Weq{e-1-52-11}{11}{\Phi(y) = 0}
\NFolio{1}{172}has been solved completely, equation \Go{\Here-e-1-52-1}{(1)} has also been solved completely [if \Go{\Here-e-1-52-11}{(11)} has $n$ distinct roots], or at least reduced to solving an equation of lower degree [if \Go{\Here-e-1-52-11}{(11)} has equal roots].

We accordingly regard \Go{\Here-e-1-52-11}{(11)} as a transformation of equation \Go{\Here-e-1-52-1}{(1)}, and forming \Go{\Here-e-1-52-11}{(11)} from \Go{\Here-e-1-52-1}{(1)} is called the \emph{Tschirnhausen transformation} of equation \Go{\Here-e-1-52-1}{(1)}.

The purpose of such a transformation is to choose the coefficients $\alpha_i$ so that $\Phi(y)$ takes a simpler form than $f(x)$.

We can find the coefficients $b_\nu$ if we know the power sums of the $y_i$ (\Go{\Here-s-1-42}{\S~42}).

Let us denote the sums of the $m^{\text{th}}$ powers of the $x_i$ by $s_m$ and those of the $y_i$ by $\sigma_m$, so that
\[s_m = S x_i^m, \qquad \sigma_m = S y_i^m.\]
We can then find $\sigma_m$ in terms of the $s_m$ as follows.

We first expand $y^m$ by the multinomial theorem (\Go{\Here-s-1-12}{\S~12}), writing
\Weq{e-1-52-12}{12}{y^m = \sum\limits^{\nu} \frac{\Pi(m)}{\Pi(\nu_0)\,\Pi(\nu_1)\,\dots\,\Pi(\nu_{n-1})}\, \alpha_0^{\nu_0}\alpha_1^{\nu_1}\dots\alpha_{n-1}^{\nu_{n-1}}\, x^{\nu_1+2\nu_2+\cdots+(n-1)\nu_{n-1}},
\Sic{1x35}}
where the sum extends over all \emph{nonnegative} integer values of $\nu_0, \nu_1 \dots \nu_{n-1}$ that satisfy the condition
\Weq{}{13}{\nu_0 + \nu_1 + \cdots + \nu_{n-1} = m.}
Then if we substitute $x_1, x_2 \dots x_n$ for $x$ in \Go{\Here-e-1-52-12}{(12)} and take the sum of the resulting values of $y_1^m, y_2^m \dots y_n^m$, it follows that
\Weq{}{14}{\sigma_m = \sum\limits^{\nu} \frac{\Pi(m)}{\Pi(\nu_0)\,\Pi(\nu_1)\,\dots\,\Pi(\nu_{n-1})}\, s_{\nu_1+2\nu_2+\cdots+(n-1)\nu_{n-1}}\, \alpha_0^{\nu_0}\alpha_1^{\nu_1}\dots\alpha_{n-1}^{\nu_{n-1}}.
\Sic{1x36}}

This represents $\sigma_m$ as an integral homogeneous function of the $m^{\text{th}}$ order in the $\alpha_0,\Br  \alpha_1 \dots\Br  \alpha_{n-1}$. We get a slightly simpler notation from the second representation of forms (\Go{\Here-s-1-15}{\S~15}). If we let $\mu_1, \mu_2 \dots \mu_m$ run through the sequence of numbers $0, 1 \dots n-1$ independently of one another, then in a combination in which the index 0 occurs $\nu_0$ times, the index 1 $\nu_1$ times, the index 2 $\nu_2$ times, \dots, and the index $n-1$ $\nu_{n-1}$ times, we have
\[\nu_0 + \nu_1 + \nu_2 + \cdots + \nu_{n-1} = m\]
and
\[\Folio{1}{173}\mu_1 + \mu_2 + \cdots + \mu_m = \nu_1 + 2\nu_2 + \cdots + (n-1)\nu_{n-1},\]
and so the expression for $\sigma_m$ can be written as
\Weq{}{15}{\sigma_m = \sum\limits^{\mu} s_{\mu_1+\mu_2+\ldots+\mu_m}\, \alpha_{\mu_1}\alpha_{\mu_2}\ldots\alpha_{\mu_m}.}

For example,
\Weq{e-1-52-16}{16}{\begin{aligned}
\sigma_1 &= \alpha_0 s_0 + \alpha_1 s_1 + \cdots + \alpha_{n-1} s_{n-1} \\
\sigma_2 &= \sum\limits^{i,k} s_{i+k}\, \alpha_i \alpha_k \\
\sigma_3 &= \sum\limits^{h,i,k} s_{h+i+k}\, \alpha_h \alpha_i \alpha_k,
\end{aligned}}
where $h$, $i$, $k$ run through the sequence of numbers $0, 1, 2 \ldots n-1$.

\WSec{1}{53}{Application to the cubic and biquadratic equations.}{Application to the cubic and biquadratic equations.}
The aim that Tschirnhausen himself already had in mind in this transformation was to choose the substitution coefficients $\alpha_0,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$ so as to make enough terms vanish in the transformed equation $\Phi(y) = 0$ to make it solvable. This is easily done for equations of the third and fourth degrees, though deriving the formulas known from other methods is not simple by this route and does not seem possible without lengthy calculations.

Let us first take the cubic equation
\Weq{e-1-53-1}{1}{x^3 + a x^2 + b x + c = 0,}
which we transform by the substitution
\Weq{}{2}{y = \alpha + \beta x + \gamma x^2.}
To reduce the equation for $y$,
\Weq{e-1-53-3}{3}{y^3 + A y^2 + B y + C = 0,}
to a pure cubic equation, we have to determine the ratios $\alpha:\beta:\gamma$ from the two equations
\Weq{e-1-53-4}{4}{A = 0, \quad B = 0,}
the first of which is linear, the second quadratic.

Equations \Go{\Here-e-1-53-4}{(4)} are equivalent to
\Weq{}{5}{\sigma_1 = 0, \quad \sigma_2 = 0}
\NFolio{1}{174}and so, by \Go{\Here-e-1-52-16}{(16) of the preceding section}, give
\[\alpha s_0 + \beta s_1 + \gamma s_2 = 0,\]
\[\Tight \alpha^2 s_0 + 2\alpha\beta s_1 + 2\alpha\gamma s_2 + \beta^2 s_2 + 2\beta\gamma s_3 + \gamma^2 s_4 = 0,\]
where $s_0 = 3$. Multiplying the latter equation by $s_0$ and subtracting the square of the former from it gives
\Weq{e-1-53-6}{6}{\beta^2(s_0 s_2 - s_1^2) + 2\beta\gamma(s_0 s_3 - s_1 s_2) + \gamma^2(s_0 s_4 - s_2^2) = 0.}

The discriminant of this quadratic equation,
\[(s_0 s_3 - s_1 s_2)^2 - (s_0 s_2 - s_1^2)(s_0 s_4 - s_2^2),\]
expands to
\[-s_0(s_0 s_2 s_4 - s_0 s_3^2 - s_1^2 s_4 - s_2^3 + 2 s_1 s_2 s_3).\]
Thus if $D$ denotes the discriminant of the cubic equation \Go{\Here-e-1-53-1}{(1)} [\Go{\Here-e-1-46-9}{\S~46, (9)}], it equals $-3D$, and solving \Go{\Here-e-1-53-6}{(6)} therefore gives
\Weq{e-1-53-7}{7}{\frac{\beta}{\gamma} = \frac{-(s_0 s_3 - s_1 s_2) + \sqrt{-3D}}{s_0 s_2 - s_1^2}.}

Equation \Go{\Here-e-1-53-3}{(3)} has thus been reduced to a pure equation, which we now need only take a cube root to solve. We are free to choose either sign for the square root in \Go{\Here-e-1-53-7}{(7)}.

To use the Tschirnhausen transformation for the biquadratic equation, one way is to choose $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3$ in the transformed equation
\Weq{e-1-53-8}{8}{y^4 + b_1 y^3 + b_2 y^2 + b_3 y + b_4 = 0}
so that
\Weq{e-1-53-9}{9}{b_1 = 0, \quad b_3 = 0.}
This turns \Go{\Here-e-1-53-8}{(8)} into a quadratic equation in $y^2$, and we still have to take the square roots of its roots, so that once equations \Go{\Here-e-1-53-9}{(9)} have been solved we still have to take a square root twice.

If we use the first equation \Go{\Here-e-1-53-9}{(9)} to eliminate $\alpha_0$ from the second, we get a homogeneous cubic equation in $\alpha_1, \alpha_2, \alpha_3$. We can therefore choose one of the two ratios in $\alpha_1:\alpha_2:\alpha_3$ arbitrarily, for example by putting $\alpha_3 = 0$, and get a \emph{cubic equation} to determine the other. This reduces the solution of the biquadratic equation to solving a cubic equation and taking square roots.

\NextFolio{1}{175}\WSec{1}{54}{The Tschirnhausen transformation of the equation of the fifth degree.}{The Tschirnhausen transformation of the equation of the fifth degree.}
If we want to apply the Tschirnhausen transformation to the equation of the fifth degree
\Weq{}{1}{x^5 + a_1 x^4 + a_2 x^3 + a_3 x^2 + a_4 x + a_5 = 0,}
we have to put
\Weq{}{2}{y = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \alpha_3 x^3 + \alpha_4 x^4,}
and we get the transformed equation
\Weq{e-1-54-3}{3}{y^5 + b_1 y^4 + b_2 y^3 + b_3 y^2 + b_4 y + b_5 = 0.}

The first thought would be to determine the ratios of the five unknowns $\alpha$ so that
\Weq{e-1-54-4}{4}{b_1 = 0, \quad b_2 = 0, \quad b_3 = 0, \quad b_4 = 0,}
which would reduce \Go{\Here-e-1-54-3}{(3)} to a pure equation, and this was probably also the goal that Tschirnhausen had in mind. But of the four equations \Go{\Here-e-1-54-4}{(4)}, the first is linear, the second quadratic, the third of the third degree, and the fourth of the fourth degree. The final equation we can derive from them will therefore be of degree $2\cdot 3\cdot 4 = 24$ (by \Go{\Here-s-1-50}{\S~50}), so there is nothing to be gained from it in solving the equation of the fifth degree. We therefore first try to satisfy just the two equations
\Weq{e-1-54-5}{5}{b_1 = 0, \quad b_2 = 0,}
which puts equation \Go{\Here-e-1-54-3}{(3)} into a form that, following F. Klein (Vorlesungen über das Ikosaëder), is called a \Example{63}\emph{principal equation} of the fifth degree.

To satisfy the two equations \Go{\Here-e-1-54-5}{(5)}, we have the four ratios $\alpha_0 : \alpha_1 : \alpha_2 : \alpha_3 : \alpha_4$ at our disposal, and we can still use these quantities in a variety of ways to simplify the equation of the fifth degree.

We return to this subject in more detail in a later chapter and confine ourselves here to indicating the aims in general terms. To make them easier to visualize, we put them in geometric dress, which, incidentally, is by no means essential for understanding the algebraic theory as it will be presented later.

\NFolio{1}{176}If we use the linear equation $b_1 = 0$ to express one of the five quantities $\alpha$, say $\alpha_0$, in terms of the others, then we can regard the four remaining quantities $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4$ as homogeneous coordinates of a point in space. The equation $b_2 = 0$ then represents a surface of the second order, $b_3 = 0$ a surface of the third order, $b_4 = 0$ a surface of the fourth order, and $b_5 = 0$ a surface of the fifth order.

If we wanted, then, to make $b_2$, $b_3$, $b_4$ all zero and thus reduce the given equation to a pure one, we would have to find one of the 24 points in which three surfaces of the second, third, and fourth orders intersect, and such a point depends on an equation of the $24^{\text{th}}$ degree.

Instead of proceeding in this way, we look for a straight line on the surface $b_2 = 0$. On every surface of the second order there are one or two families of such straight lines (real or imaginary), and we can find one of these lines \emph{by taking square roots}, as will be shown below. Finding a point of intersection of one of these straight lines with the surface $b_3 = 0$ then leads to an equation of the third degree. If we further choose a common factor of the $\alpha$ so as to make the coefficient $b_4 = 1$, the equation for $y$ takes the form
\Weq{}{6}{y^5 + y + b = 0,}
which determines $y$ as a function of \emph{one} variable $b$.

This form of the equation is usually named after the English mathematician Jerrard, who made it known in 1834. But it was published much earlier (1786) by E. J. Bring in Lund\footnote{Cf. F. Klein, Vorlesungen über das Ikosaëder, p.~143.}. We therefore call it the Bring-Jerrard form.

We could just as well make $b_4 = 0$ by means of an equation of the fourth degree, and we would get a second normal form of the equation of the fifth degree:
\Weq{}{7}{y^5 + y^2 + b = 0,}
which is just as legitimate as the Bring-Jerrard form.

As for solving the equation of the fifth degree, of course, nothing is gained by these considerations. Their use
\NFolio{1}{177}is to reduce the equation of the fifth degree to a normal form that depends on only one variable coefficient. This can be done in infinitely many different ways, and the simplest way, namely without solving an equation of the third or fourth degree, is to regard the equation of the fifth degree $b_5 = 0$ itself as a transformation of the given equation of the fifth degree. For if we have solved the equation $b_5 = 0$, one of the five values of $y$ will be 0, and the given equation of the fifth degree will have been solved at the same time.

\UnitStart{c-1-5}{1}{Chapter 5. Linear transformation.}{Volume I, Chapter 5}
\NextFolio{1}{178}\ChapterHead{Fifth Chapter.}{Linear transformation.}
\WSec{1}{55}{Introduction of the linear transformation.}{Introduction of the linear transformation.}
If in any functions of the $m$ variables $x_1, x_2 \ldots x_m$ we substitute for these variables linear expressions in $m$ new variables $x_1', x_2' \ldots x_m'$,
\Weq{e-1-55-1}{1}{\begin{aligned}
x_1 &= \alpha_1^{(1)} x_1' + \alpha_1^{(2)} x_2' + \cdots + \alpha_1^{(m)} x_m', \\
x_2 &= \alpha_2^{(1)} x_1' + \alpha_2^{(2)} x_2' + \cdots + \alpha_2^{(m)} x_m', \\
& \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x_m &= \alpha_m^{(1)} x_1' + \alpha_m^{(2)} x_2' + \cdots + \alpha_m^{(m)} x_m',
\end{aligned}}
we call this a \emph{linear substitution}, and the result a \emph{linear transformation}.

The quantity
\Weq{}{2}{r = \begin{vmatrix}
\alpha_1^{(1)}, & \alpha_1^{(2)} & \ldots & \alpha_1^{(m)} \\
\alpha_2^{(1)}, & \alpha_2^{(2)} & \ldots & \alpha_2^{(m)} \\
\multicolumn{4}{c}{\cdot\ \cdot\ \cdot\ \cdot\ \cdot} \\
\alpha_m^{(1)}, & \alpha_m^{(2)} & \ldots & \alpha_m^{(m)}
\end{vmatrix}}
is called the \emph{substitution determinant}. It must always be nonzero, since otherwise \Go{\Here-e-1-55-1}{(1)} would express a dependence among the variables $x_1, x_2 \ldots x_m$.

Under a linear substitution every homogeneous function of the variables $x$ becomes a homogeneous function of the same degree in the variables $x'$.

\NFolio{1}{179}Thus, for example, every \emph{linear function}
\[y = \sum\limits^{i} a_i x_i\]
becomes another such function
\[y = \sum\limits^{i} a_i' x_i',\]
where
\Weq{e-1-55-3}{3}{a_k' = \sum\limits^{i} a_i \alpha_i^{(k)}.}

If we consider $m$ such linear functions
\[y_\nu = \sum\limits^{i} a_{i,\nu} x_i \qquad \nu = 1, 2 \ldots m,\]
we get $m$ transformed functions
\[y_\nu = \sum\limits^{i} a_{i,\nu}' x_i' \qquad \nu = 1, 2 \ldots m.\]

By the multiplication rule for determinants, the determinants of the systems $y_\nu, y_\nu'$,
\[\Delta = \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m}, \qquad \Delta' = \sum \pm a_{1,1}' a_{2,2}' \ldots a_{m,m}',\]
satisfy the relation
\Weq{e-1-55-4}{4}{\Delta' = r \Delta,}
so that one cannot vanish without the other.

\WSec{1}{56}{Quadratic forms.}{Quadratic forms.}
Of particular importance is the transformation of homogeneous functions of the second degree, or quadratic forms. As in the first chapter, we write them as follows:
\Weq{}{1}{\varphi(x_1, x_2 \ldots x_m) = \sum\limits^{i,k} a_{i,k} x_i x_k, \qquad a_{i,k} = a_{k,i}.}

Under the substitution \Go{\Here-e-1-55-1}{\S~55, (1)}, $\varphi$ becomes
\Weq{}{2}{\Phi(x_1', x_2' \ldots x_m') = \sum\limits^{i,k} a_{i,k}' x_i' x_k'.}

Let us put $x + \xi$ for $x$ and likewise $x' + \xi'$ for $x'$, so that the $\xi'$ depend on the $\xi$ in the same way as the $x'$ on the $x$. Then if we write, for short,
\[\tfrac{1}{2}\varphi'(x_i) = u_i, \qquad \tfrac{1}{2}\Phi'(x_i') = u_i',\]
comparing the first-degree terms (\Go{\Here-s-1-16}{\S~16}) gives
\Weq{}{3}{\Folio{1}{180}\sum \xi_\nu u_\nu = \sum \xi'_\nu u'_\nu,}
and hence, as in \Go{\Here-e-1-55-3}{\S~55, (3)},
\Weq{e-1-56-4}{4}{u'_k = \sum\limits^{i} \alpha_i^{(k)} u_i.}

Now
\Weq{e-1-56-5}{5}{u_k = \sum\limits^{i} a_{k,i} x_i, \qquad u'_k = \sum\limits^{i} a'_{k,i} x'_i,}
so that \Go{\Here-e-1-56-4}{(4)} gives us the transformation of $m$ linear functions. The coefficients of the given system are $a'_{k,h}$, and those of the transformed system, which we get by substituting the first system \Go{\Here-e-1-56-5}{(5)} into \Go{\Here-e-1-56-4}{(4)}, are
\Weq{e-1-56-6}{6}{b_{k,h} = \sum\limits^{i} \alpha_i^{(k)} a_{i,h}.}

By \Go{\Here-e-1-55-4}{\S~55, (4)}, the determinant of the former system is given by
\[H' = \sum \pm a'_{1,1} a'_{2,2} \ldots a'_{m,m}\]
\[\Tight = r \sum \pm b_{1,1} b_{2,2} \ldots b_{m,m},\]
and for the determinant of the $b_{k,h}$, \Go{\Here-e-1-56-6}{(6)} gives
\[= r \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m}.\]

So if we put
\Weq{}{7}{H = \sum \pm a_{1,1} a_{2,2} \ldots a_{m,m},}
we have the important theorem
\Weq{e-1-56-8}{8}{H' = r^2 H.}

The determinant $H$ is called the \emph{determinant of the form} $\varphi(x)$.

Thus under a linear transformation of the function $\varphi$ it changes only by the factor $r^2$, and it cannot vanish for the transformed form if it does not vanish for the original one.

\emph{The vanishing of the determinant $H$ means that the function $\varphi(x)$ can be regarded as a function of fewer than $m$ variables that are linear functions of the $x$.}

For first, if a linear transformation takes $\varphi(x)$ into a function $\Phi(x')$ that is independent of one of the variables, say $x'_1$, then $H'$ vanishes, since the entries in one of the rows (and columns) all vanish; and so by \Go{\Here-e-1-56-8}{(8)}, $H = 0$ as well.

Second, $H$ is the determinant of the system of linear equations
\Weq{e-1-56-9}{9}{\Folio{1}{181}\varphi'(x_i) = 0 \qquad i = 1, 2, \ldots m,}
and if this determinant vanishes, there is (\Go{\Here-s-1-24}{\S~24}, III) a set of quantities
\Weq{}{10}{x_1^{(0)}, x_2^{(0)} \ldots x_m^{(0)},}
whose entries do not all vanish and which satisfy equations \Go{\Here-e-1-56-9}{(9)} when substituted for the $x$.

Now if $x_i$, $x_i'$ are any two sets of quantities and $\lambda$ is also an arbitrary quantity, we have the identities
\Weq{e-1-56-11}{11}{\begin{aligned}
\varphi(x + \lambda x') &= \varphi(x) + \lambda \sum\limits^{i} x_i \varphi'(x_i') + \lambda^2 \varphi(x')\\
\varphi(x') &= \tfrac{1}{2}\sum x_i' \varphi'(x_i'),
\end{aligned}}
[\Go{\Here-e-1-16-12}{\S~16, (12)} to \Go{\Here-e-1-16-15}{(15)}]. Thus if we put the values $x_i^{(0)}$ in place of $x_i'$, we get
\Weq{}{12}{\varphi(x_i + \lambda x_i^{(0)}) = \varphi(x),}
with no dependence at all on $\lambda$. If we now assume that $x_1^{(0)}$ is nonzero and put
\[\lambda = -\frac{x_1}{x_1^{(0)}},\]
and further put
\Weq{}{13}{\begin{aligned}
y_2 &= x_2 x_1^{(0)} - x_1 x_2^{(0)}\\
y_3 &= x_3 x_1^{(0)} - x_1 x_3^{(0)}\\
&\cdots\cdots\cdots\cdots\\
y_m &= x_m x_1^{(0)} - x_1 x_m^{(0)},
\end{aligned}}
it follows that
\Weq{}{14}{x_1^{(0)\,2} \varphi(x) = \varphi(0, y_2, y_3 \ldots y_m),}
which expresses $\varphi(x)$ in terms of the $m - 1$ variables $y_2, y_3 \ldots y_m$.

\WSec{1}{57}{Transformation of quadratic forms into a sum of squares.}{Transformation of quadratic forms into a sum of squares.}
We at once make an important application of the theorem just proved to the discriminant of the function \Go{\Here-e-1-56-11}{(11)} (regarded as a function of the second degree in $\lambda$), without
\NFolio{1}{182}assuming any longer that the determinant of the function $\varphi$ vanishes. The discriminant is
\Weq{e-1-57-1}{1}{\psi(x) = [\sum x_i \varphi'(x'_i)]^2 - 4\varphi(x)\varphi(x').}

If in it we put $x_i + \lambda x'_i$ in place of $x_i$, substitute the expression \Go{\Here-e-1-56-11}{\S~56, (11)} for $\varphi(x + \lambda x')$, and put $\sum x'_i \varphi'(x'_i) = 2\varphi(x')$, we get
\[\psi(x + \lambda x') = \psi(x).\]
It follows that $\psi(x)$ depends only on $m - 1$ linear combinations of the $m$ variables. If we give $x'_1, x'_2 \ldots x'_m$ any particular values for which $\varphi(x')$ does not vanish and assume that $x'_1$ is nonzero, then we have
\[x_1'^2 \psi(x_1, x_2, \ldots x_m) = \psi(0, x_2 x'_1 - x_1 x'_2, \ldots x_m x'_1 - x_1 x'_m),
\Sic{1x37}\]
a function, then, of the $m - 1$ variables
\[y_2 = x_2 x'_1 - x_1 x'_2, \ldots y_m = x_m x'_1 - x_1 x'_m.\]

We can also confirm this by observing that
\[\psi'(x_1), \ \psi'(x_2) \ldots \psi'(x_m)\]
all vanish at once for $x_1,\Br  x_2 \ldots\Br  x_m = x'_1,\Br  x'_2 \ldots\Br  x'_m$, so that the determinant of the function $\psi$ must vanish.

Formula \Go{\Here-e-1-57-1}{(1)} now contains a very important result, which is easiest to see if we give the formula the following form.

We put
\Weq{e-1-57-2}{2}{\begin{aligned}
\psi(x) &= -4\varphi(x')\chi(y_2, \ldots y_m) \\
\sum x_i \varphi'(x'_i) &= 2\sqrt{\varphi(x')}\, Y_1,
\end{aligned}}
and get
\Weq{e-1-57-3}{3}{\varphi(x) = Y_1^2 + \chi(y_2, y_3 \ldots y_m),}
which represents $\varphi(x)$ as the sum of the square of a linear function $Y_1$\Sic{1x38} and a function $\chi$ of $m - 1$ variables.

From this, then, follows the important theorem:

\emph{A quadratic form in $m$ variables can always be represented as a sum of squares of $m$ or fewer linear functions.}

This theorem is obviously true for a function of one variable, which is, after all, itself a square. But \Go{\Here-e-1-57-3}{(3)} shows that the theorem holds for a function of $m$ variables if we assume that it holds for a function of $m - 1$ variables.

\NFolio{1}{183}As \Go{\Here-e-1-57-2}{(2)} shows, there are infinitely many ways to make this representation, since the quantities $x'$, which are entirely arbitrary, still occur in this formula.

A representation by fewer than $m$ squares is possible only if the determinant of the function $\varphi$ vanishes.

Since the expression \Go{\Here-e-1-57-2}{(2)} for $Y_1$ contains a square root, $Y_1$ may be real or imaginary, even if the coefficients of $\varphi$ and the $x$ and $x'$ are assumed to be real.

But if, in the case in which $Y_1$ is imaginary, we put $iY_1$ in place of $Y_1$, we can also state our theorem this way:

\emph{A real quadratic form in $m$ variables can be represented as a sum of at most $m$ positive or negative squares of real linear functions of the $x$}\footnote{For the general theory of linear transformations of forms of the second degree, besides the investigations of Jacobi and Hesse (Hesse, ``Vorlesungen über analytische Geometrie des Raumes'', third edition, edited by Gundelfinger, Leipzig 1876), the works of Weierstrass and Kronecker (Monatsberichte der Berliner Akademie 1868, 1874) are of particular importance. A detailed historical account of how the question developed can be found in the ``Bericht über den gegenwärtigen Stand der Invariantentheorie'' by Franz Meyer (first Jahresbericht der Deutschen Mathematiker-Vereinigung, Berlin 1892).}.

\WSec{1}{58}{The \Example{162}law of inertia of quadratic forms.}{The law of inertia of quadratic forms.}
For the decomposition of a quadratic form into squares we now have the following theorem, to which Sylvester gave the name law of inertia of quadratic forms (Philos. Mag. 1852).

\emph{However we may decompose a real quadratic form $\varphi(x)$ into a sum of positive and negative squares of linear functions, the numbers of positive and of negative squares, and therefore their total number too, are always the same from one decomposition to another, provided there is no linear dependence among these linear functions.}

The proof of this important theorem is very simple.

Let
\Weq{e-1-58-1}{1}{\Folio{1}{184}\begin{aligned}
\varphi(x) &= Y_1^2 + Y_2^2 + \cdots Y_\nu^2 - Y_1'^2 - Y_2'^2 - \cdots - Y_{\nu'}'^2\\
&= Z_1^2 + Z_2^2 + \cdots Z_\mu^2 - Z_1'^2 - Z_2'^2 - \cdots - Z_{\mu'}'^2
\end{aligned}}
be two decompositions of $\varphi(x)$ into squares. Thus let $Y_1,\Br  Y_2 \ldots\Br  Y_\nu,\Br  Y_1',\Br  Y_2' \ldots\Br  Y_{\nu'}'$ be homogeneous linear functions of $x$ among which there is no linear relation with constant coefficients, so that $\nu + \nu' \leqq m$; we make the same assumptions for the functions $Z_1,\Br  Z_2 \ldots\Br  Z_\mu,\Br  Z_1',\Br  Z_2' \ldots\Br  Z_{\mu'}'$, so that $\mu + \mu' \leqq m$ as well.

Suppose that
\[\nu < \mu.\]
We can then impose on the variables $x$ the linear equations
\Weq{e-1-58-2}{2}{\begin{aligned}
Y_1 &= 0, \quad Y_2 = 0 \ldots Y_\nu = 0\\
Z_1' &= 0, \quad Z_2' = 0 \ldots Z_{\mu'}' = 0,
\end{aligned}}
whose number $\nu + \mu'$ is less than $m$.

Now if all the functions $Z_1, Z_2 \ldots Z_\mu$ depended linearly on the functions $Y_1,\Br  Y_2 \ldots\Br  Y_\nu,\Br  Z_1',\Br  Z_2' \ldots\Br  Z_{\mu'}'$, we could eliminate the $\nu$ variables $Y_1, Y_2 \ldots Y_\nu$ from these $\mu$ equations and derive a linear equation among the $Z_1,\Br  Z_2 \ldots\Br  Z_\mu,\Br  Z_1' \ldots\Br  Z_{\mu'}'$, which by assumption does \emph{not} hold. It is therefore not a necessary consequence of equations \Go{\Here-e-1-58-2}{(2)} that all the $Z_1, Z_2 \ldots Z_\mu$ vanish, and we can add to equations \Go{\Here-e-1-58-2}{(2)} a nonhomogeneous equation, say
\[Z_1 = 1.\]
Then for the $m$ unknowns $x$ we have a system of $m$ or fewer equations that are independent of one another and hence do not contradict one another.

But then the second representation \Go{\Here-e-1-58-1}{(1)} gives a positive value for $\varphi(x)$, while the first gives a negative or zero value, a contradiction. It follows that
\[\nu \geqq \mu,\]
and since we can conclude in the same way that
\[\mu \geqq \nu,\]
only $\nu = \mu$ remains. We can prove in the same way that $\nu' = \mu'$, which completes the proof of our theorem.

\NextFolio{1}{185}\WSec{1}{59}{Transformation of forms of degree $n$.}{Transformation of forms of degree n.}
If a form of the $n^{\text{th}}$ degree in $m$ variables, $F(x)$, is transformed by a linear substitution [\Go{\Here-e-1-55-1}{\S~55, (1)}] into $\Phi(x')$, then the linear function of the variables $\xi_1, \xi_2 \ldots \xi_m$
\Weq{}{1}{\sum\limits^{i}\, \xi_i F'(x_i)}
is transformed at the same time, by applying the same substitution to the $\xi_i$, into
\Weq{}{2}{\sum\limits^{i}\, \xi_i' \Phi'(x_i'),\Sic{1x39}}
since both expressions give the coefficient of the first power of $t$ in the expansion of
\[F(x_i + t\xi_i) = \Phi(x_i' + t\xi_i')\]
in powers of $t$ (\Go{\Here-s-1-16}{\S~16}). Likewise the quadratic function
\Weq{e-1-59-3}{3}{\Sigma\, \xi_i \xi_k F''(x_i, x_k)\Sic{1x40}}
is transformed into
\Weq{e-1-59-4}{4}{\Sigma\, \xi_i' \xi_k' \Phi''(x_i', x_k').}

Let us apply the first result to a system of $m$ functions $F_1(x), F_2(x) \ldots F_m(x)$ of arbitrary degrees and denote by $\Delta$ the determinant
\[\begin{vmatrix}
F_1'(x_1),\ F_1'(x_2) \ldots F_1'(x_m) \\
F_2'(x_1),\ F_2'(x_2) \ldots F_2'(x_m) \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
F_m'(x_1),\ F_m'(x_2) \ldots F_m'(x_m)
\end{vmatrix}\! ,\]
and by $\Delta'$ the corresponding determinant formed from the functions $\Phi_1, \Phi_2 \ldots \Phi_m$. Then by \Go{\Here-e-1-55-4}{\S~55, (4)} we get, once again denoting the substitution determinant by $r$,
\Weq{e-1-59-5}{5}{\Delta' = r\Delta.}

The function $\Delta$ is called the \Example{47}\emph{functional determinant} of the $m$ functions $F_1, F_2 \ldots F_m$.

Likewise, let $H$ denote the determinant
\[\Folio{1}{186}\left|
\begin{array}{l}
F''(x_1, x_1),\ F''(x_1, x_2)\ldots F''(x_1, x_m) \\
F''(x_2, x_1),\ F''(x_2, x_2)\ldots F''(x_2, x_m) \\
\cdots\cdots\cdots\cdots\cdots\cdots \\
F''(x_m, x_1),\ F''(x_m, x_2)\ldots F''(x_m, x_m)
\end{array}
\right|,\]
and let $H'$ denote the corresponding determinant for the transformed function $\Phi$. Then the transformation \Go{\Here-e-1-59-3}{(3)}, \Go{\Here-e-1-59-4}{(4)} gives, by \Go{\Here-e-1-56-8}{\S~56, (8)},
\Weq{e-1-59-6}{6}{H' = r^2 H.}

$H$ is called the \Example{68}\emph{Hessian determinant}\footnote{Named after Hesse, who made frequent use of this determinant in geometric investigations, especially in the theory of curves of the third order and in elimination problems, and recognized its importance.} of the function $F$. In both formulas \Go{\Here-e-1-59-5}{(5)} and \Go{\Here-e-1-59-6}{(6)}, $r$ denotes the substitution determinant.

\WSec{1}{60}{Invariants and covariants.}{Invariants and covariants.}
When homogeneous functions are transformed linearly, certain functions of the coefficients always occur that, when the coefficients of the given form are replaced by those of the transformed form, change only by acquiring a factor that is a power of the substitution determinant. Such functions also occur when the several forms of a system are transformed together (simultaneously), and they depend on the coefficients of all the forms in the system. Examples are, for a system of $n$ linear forms, the \emph{determinant of the system}, and for a quadratic form, the \emph{determinant of the form}.

We call these functions \emph{invariants} of the form, or, if they depend on several forms, \emph{simultaneous invariants} of the system.

Thus if $I(a)$ is a function of the coefficients $a$ of a form $F(x)$, and if $a'$ are the coefficients of the transformed form $\Phi(x')$, then $I(a)$ is called an invariant if the identity
\Weq{e-1-60-1}{1}{\Folio{1}{187}I(a') = r^{\lambda} I(a)}
holds. We will call the exponent $\lambda$ the \emph{weight of the invariant}. If this exponent is zero, $I$ is called an \emph{absolute invariant}.

Usually we consider only \emph{integral rational} invariants, that is, functions $I$ that depend rationally on the coefficients $a$ and are also \emph{integral homogeneous functions} of them. The simultaneous invariants are to be homogeneous in the coefficients of each of the forms on which they depend.

Besides invariants there are also functions that contain the variables themselves along with the coefficients, but that otherwise have the same properties as the invariants \Go{\Here-e-1-60-1}{(1)}, ``\emph{the invariance property}''. Thus if $C(x, a)$ is such a function,
\Weq{e-1-60-2}{2}{C(x', a') = r^{\lambda} C(x, a).}

Such functions are called \Example{23}\emph{covariants} of the form $F(x)$. The functional determinant is a simultaneous covariant of a system of $m$ functions, and the Hessian determinant of a function of degree greater than two is a covariant of a single form. Among covariants too we consider chiefly integral rational homogeneous functions of $x$.

If $m$ is the number of variables $x$, $n$ the degree of the function $F(x)$, and $\nu$ and $\mu$ the degrees of $C(x, a)$ in $x$ and $a$, then the numbers $\lambda, \mu, \nu, m, n$ satisfy the relation
\Weq{e-1-60-3}{3}{n\mu = m\lambda + \nu,}
which we prove by comparing the degrees of the right and left sides of \Go{\Here-e-1-60-2}{(2)} in the substitution coefficients. For the $a'$ are of the $n^{\text{th}}$ degree in the substitution coefficients, $r$ of the $m^{\text{th}}$ degree, and $x$ of the first degree, which gives \Go{\Here-e-1-60-3}{(3)}. We get the corresponding formula for invariants by putting $\nu = 0$; indeed, invariants can be regarded as a special case of covariants.

We will briefly discuss a general rule for forming invariants and covariants, which we already used in the special cases of \Go{\Here-s-1-59}{\S~59}.

\NFolio{1}{188}If, following \Go{\Here-e-1-16-4}{\S~16, (4)}, we arrange the function
\[F(x_1 + t\xi_1, x_2 + t\xi_2 \ldots x_m + t\xi_m)\]
in powers of $t$, we get, as the coefficient of $t^\nu$,
\Weq{}{4}{F_\nu(x,\xi) = \frac{1}{\Pi(\nu)}\sum\limits^{\alpha}\frac{\Pi(\nu)}{\Pi(\alpha_1) \ldots \Pi(\alpha_m)}\xi_1^{\alpha_1}\xi_2^{\alpha_2}\ldots\xi_m^{\alpha_m}D_{\alpha_1,\alpha_2\ldots\alpha_m}(F),}
with
\[\alpha_1 + \alpha_2 + \cdots + \alpha_m = \nu.\]

If we apply the linear transformation \Go{\Here-e-1-55-1}{(1), \S~55}, to the variables $\xi$ and $x$ at the same time, then $F_\nu(x,\xi)$ becomes $\Phi_\nu(x',\xi')$, which we get from $F_\nu$ by replacing all the letters $x, \xi, a$ at once by $x', \xi', a'$ and $F$ by $\Phi$.

It follows that:

I. \emph{If we regard $F_\nu(x,\xi)$ as a form of the $\nu^{\text{th}}$ degree in $\xi$ and form an invariant of this form, whose coefficients thus still depend on the $x$, we get a covariant of the form $F$.}

And since the variables $x$ and $\xi$ undergo the same transformation, it follows in the same way that:

II. \emph{If we form a covariant of the function $F_\nu(x,\xi)$ regarded as a function of $\xi$, and then replace the $\xi$ in it by the $x$, we get a covariant of the original function $F(x)$.}

The same theorems hold for simultaneous invariants and covariants as well.

For the functions $F_\nu(x,\xi)$ we have the theorem
\Weq{}{5}{F_\nu(x,\xi) = F_{n-\nu}(\xi,x),}
which follows by comparing corresponding powers of $t$ on the two sides of the identity
\[F(x_1+t\xi_1\ldots x_m+t\xi_m) = t^n F(t^{-1}x_1+\xi_1\ldots t^{-1}x_m+\xi_m).\]

The functions
\[P_\nu(x,\xi) = \frac{\Pi(\nu)\;\Pi(n-\nu)}{\Pi(n)}F_\nu(x,\xi)\]
are called the \emph{polars of the function $F(x)$}; specifically, $P_\nu(x,\xi)$ is called the $\nu^{\text{th}}$ polar. The theorem
\[P_\nu(x,\xi) = P_{n-\nu}(\xi,x)\]
holds for them too.

\NFolio{1}{189}The constant factor $\Pi(\nu)\Pi(n-\nu):\Pi(n)$ has been included so that, when the form $F(x)$ is written with the multinomial coefficients, the functions $P_\nu$ will have coefficients as simple as possible.

For the binary form $f(x,y)$, to which we will mainly apply these definitions in what follows, we get the following expressions for the polars:
\[P_1(x,\xi) = \frac{1}{n}\left[\xi f'(x) + \eta f'(y)\right],\]
\[\Tight P_2(x,\xi) = \frac{1}{n(n-1)}\left\{\xi^2 f''(x,x) + 2\,\xi\,\eta\, f''(x,y) + \eta^2 f''(y,y)\right\},\]
and in general
\[n(n-1)\ldots(n-\nu+1)\,P_\nu(x,\xi) =\]
\[\Tight \xi^\nu\frac{\partial^\nu f}{\partial x^\nu} + \nu\,\xi^{\nu-1}\eta\,\frac{\partial^\nu f}{\partial x^{\nu-1}\partial y} + \cdots + \eta^\nu\frac{\partial^\nu f}{\partial y^\nu}.\]

\WSec{1}{61}{Linear transformation of binary forms.}{Linear transformation of binary forms.}
An integral rational function of the $n^{\text{th}}$ degree in $x$,
\Weq{e-1-61-1}{1}{f(x) = a_0x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a_{n-1}x + a_n,}
is turned into a binary form by replacing $x$ by $x:y$ and multiplying by $y^n$:
\Weq{e-1-61-2}{2}{f(x,y) = a_0x^n + a_1x^{n-1}y + a_2x^{n-2}y^2 + \cdots + a_ny^n.}

If we know the roots of $f(x)$, we can decompose $f(x)$ into $n$ linear factors:
\Weq{}{3}{f(x) = a_0(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_n),}
which gives
\Weq{}{4}{f(x,y) = a_0(x-\alpha_1y)(x-\alpha_2y)\ldots(x-\alpha_ny).}

But if we also replace $\alpha_1, \alpha_2\ldots\alpha_n$ by the ratios $\alpha_1:\beta_1,\Br  \alpha_2:\beta_2,\Br  \ldots\Br  \alpha_n:\beta_n$, we get
\Weq{}{5}{f(x,y) = A(x\beta_1 - y\alpha_1)(x\beta_2 - y\alpha_2)\ldots(x\beta_n - y\alpha_n),}
if we put
\[a_0 = A\beta_1\beta_2\ldots\beta_n.\]

\NFolio{1}{190}For the factors of $f(x, y)$, which we will now meet more often, we introduce the shorthand notation
\Weq{}{6}{x\beta_1 - y\alpha_1 = (x\beta_1).}

Likewise we will put
\Weq{}{7}{x_1 y_2 - x_2 y_1 = (x_1 y_2),}
where $x_1, y_1$ and $x_2, y_2$ are any two pairs of variables. If we use the inhomogeneous representation, we write more briefly still
\Weq{}{8}{\begin{aligned}
x - \alpha_1 &= (0, 1),\ x - \alpha_2 = (0, 2) \ldots x - \alpha_n = (0, n) \\
\alpha_1 - \alpha_2 &= (1, 2) \ldots \alpha_i - \alpha_k = (i, k).
\end{aligned}}

If in form \Go{\Here-e-1-61-2}{(2)} we make the linear substitution
\Weq{e-1-61-9}{9}{\begin{aligned}
x &= \alpha x' + \beta y' \\
y &= \gamma x' + \delta y'
\end{aligned}}
with the nonzero determinant
\Weq{}{10}{r = \alpha\delta - \beta\gamma,}
then the form $f(x, y)$ becomes a form $F(x', y')$ of the $n^{\text{th}}$ degree, and we have
\Weq{}{11}{F(x', y') = a'_0 x'^n + a'_1 x'^{n-1} y' + a'_2 x'^{n-2} y'^2 + \cdots a'_n y'^n.}

The coefficients $a'_0, a'_1 \ldots a'_n$ of the transformed form are given by expressions that are linear and homogeneous in the coefficients $a_0, a_1 \ldots a_n$ and homogeneous of the $n^{\text{th}}$ degree in the substitution coefficients $\alpha, \beta, \gamma, \delta$. Thus if we put $x' = 1, y' = 0$ or $x' = 0, y' = 1$, we get
\Weq{}{12}{a'_0 = f(\alpha, \gamma), \qquad a'_n = f(\beta, \delta).}

We can express the other coefficients $a'$ in terms of the derivatives of the function $f(x, y)$, for example
\[a'_1 = \beta f'(\alpha) + \delta f'(\gamma),
\Sic{1x41}\]
but we will not pursue this further.

If we apply transformation \Go{\Here-e-1-61-9}{(9)} to both pairs of variables $x, y$ and $\alpha_k, \beta_k$ at the same time, we get the transformed linear factors of $f(x, y)$, namely
\Weq{}{13}{(x\beta_k) = r(x'\beta'_k),\Sic{1x42}}
as we find by the multiplication rule for determinants or by calculating directly. These factors $(x\beta_k)$ are therefore also \emph{covariants} of $f(x, y)$, though of course irrational, since they do not depend rationally on the coefficients of $f(x)$. Likewise we get
\Weq{}{14}{\Folio{1}{191}(\alpha_h\beta_k) = r(\alpha'_h\beta'_k),\Sic{1x44}}
so that the determinants $(\alpha_h\beta_k)$ can be regarded as irrational \emph{invariants}. We will now show how to form rational invariants and covariants from them.

For this purpose it is best to consider the linear transformation in its inhomogeneous form
\Weq{e-1-61-15}{15}{x = \frac{\alpha x' + \beta}{\gamma x' + \delta}}
and apply it to the function $f(x)$ in \Go{\Here-e-1-61-1}{(1)}. If we put
\[F(x') = a'_0 x'^n + a'_1 x'^{n-1} + a'_2 x'^{n-2} + \cdots + a'_n,\]
it then follows that
\Weq{}{16}{F(x') = (\gamma x' + \delta)^n f(x).}

We can also write this equation as
\[F(x') = (\alpha x' + \beta)^n \left(a_0 + a_1 \frac{1}{x} + a_2\frac{1}{x^2}+\cdots\right),
\Sic{1x43}\]
from which, if we put $x' = -\delta : \gamma$, so that $x = \infty$, we get
\[a_0 r^n = (-\gamma)^n F\left(-\frac{\delta}{\gamma}\right).\]
Or, if $\alpha'_1,\Br  \alpha'_2,\Br  \ldots\Br  \alpha'_n$ depend on $\alpha_1, \alpha_2, \ldots \alpha_n$ in the same way as $x'$ depends on $x$, so that we put
\[F(x') = a'_0 (x' - \alpha'_1)(x' - \alpha'_2) \ldots (x' - \alpha'_n),\]
it follows that
\Weq{e-1-61-17}{17}{r^n a_0 = a'_0(\gamma\alpha'_1 + \delta)(\gamma\alpha'_2 + \delta) \ldots (\gamma\alpha'_n + \delta).}

Now by transformation \Go{\Here-e-1-61-15}{(15)} we have
\Weq{e-1-61-18}{18}{\begin{aligned}
x - \alpha_i &= \frac{r(x' - \alpha'_i)}{(\gamma x' + \delta)(\gamma\alpha'_i + \delta)} \\
\alpha_i - \alpha_k &= \frac{r(\alpha'_i - \alpha'_k)}{(\gamma\alpha'_i + \delta)(\gamma\alpha'_k + \delta)}.
\end{aligned}}

We now form a product $P$ from any of the factors
\[\begin{aligned}
&(0, 1), (0, 2) \ldots (0, n) \\
&(1, 2), (1, 3) \ldots (n - 1, n),
\end{aligned}\]
but in such a way that each of the digits $1, 2 \ldots n$ occurs the same number of times in all, say $\mu$ times. Let the index $0$, that is, the variable $x$, occur $\nu$ times, and let the total number of
\NFolio{1}{192}factors be $q$. Then, since each factor contains two indices,
\Weq{e-1-61-19}{19}{\nu + n\mu = 2q.}

If $P'$ is formed from $P$ by interchanging $x, \alpha_i$ with $x', \alpha_i'$, then \Go{\Here-e-1-61-17}{(17)} and \Go{\Here-e-1-61-18}{(18)} give
\Weq{e-1-61-20}{20}{{a_0'}^{\mu} P' = a_0^{\mu} r^{n\mu-q} (\gamma x' + \delta)^{\nu} P.}

We now form
\Weq{}{21}{C(x, y, a) = a_0^{\mu} y^{\nu} \sum P\left(\frac{x}{y}\right),}
taking the sum over all the values we get from $P$ by permuting the indices $1, 2, 3 \ldots n$ in every possible way. This sum is then a symmetric function of the roots of \Go{\Here-e-1-61-1}{(1)} and can therefore be expressed as an \emph{integral rational function} of the ratios $a_1 : a_0,\Br  a_2 : a_0 \ldots\Br  a_n : a_0$, with no term exceeding the $\mu^{\text{th}}$ order. Thus the function $C(x, y, a)$ is an integral homogeneous function of the $a_0, a_1 \ldots a_n$ of the $\mu^{\text{th}}$ order and an integral homogeneous function of $x, y$ of the $\nu^{\text{th}}$ order. Since by \Go{\Here-e-1-61-19}{(19)}, \Go{\Here-e-1-61-20}{(20)} it satisfies the condition
\Weq{}{22}{C(x', y', a') = r^{\lambda} C(x, y, a),\Sic{1x45}}
with
\Weq{}{23}{\lambda = n\mu - q, \quad 2\lambda = n\mu - \nu,}
it is a \emph{covariant} and, in the special case in which $\nu = 0$, an \emph{invariant}.

As the second expression shows, the weight $\lambda$ is always positive or zero, since $n\mu$ is at least as large as $\nu$. The extreme value $n\mu = \nu$ or $\lambda = 0$ occurs only when in $P$ each of the indices $1, 2, 3 \ldots n$ is paired only with 0, so that $P$ is a power of $f(x)$ itself.

\WSec{1}{62}{Binary cubic forms.}{Binary cubic forms.}
A binary quadratic form gives no invariant constructions other than the discriminant. We shall therefore leave quadratic forms aside and go straight on to consider cubic forms
\Weq{e-1-62-1}{1}{f(x, y) = a_0 x^3 + a_1 x^2 y + a_2 x y^2 + a_3 y^3.}
\NFolio{1}{193}Here we form the Hessian determinant as our first \emph{quadratic} covariant. We shall always follow the rule of writing the forms with integer numerical coefficients that have no common factor. We must therefore discard the factor 4 from the determinant formed from the second derivatives of \Go{\Here-e-1-62-1}{(1)}, and we get as our first covariant
\[H = \left|\begin{array}{cc} 3\,a_0\,x + a_1\,y, & a_1\,x + a_2\,y \\ a_1\,x + a_2\,y, & a_2\,x + 3\,a_3\,y \end{array}\right|,\]
or
\Weq{e-1-62-2}{2}{H = A_0\,x^2 + A_1\,x\,y + A_2\,y^2,}
if for short we set
\Weq{e-1-62-3}{3}{\begin{aligned}
A_0 &= 3\,a_0\,a_2 - a_1^2 \\
A_1 &= 9\,a_0\,a_3 - a_1\,a_2 \\
A_2 &= 3\,a_1\,a_3 - a_2^2.
\end{aligned}}

The discriminant of this quadratic form is an invariant of the given cubic form. But all its numerical coefficients contain the factor 3, so we set
\Weq{e-1-62-4}{4}{3\,D = 4\,A_0\,A_2 - A_1^2,}
and then $D$ agrees with the \emph{discriminant of the cubic form} [\Go{\Here-e-1-46-10}{\S~46, (10)}]:
\Weq{}{5}{D = a_1^2\,a_2^2 + 18\,a_0\,a_1\,a_2\,a_3 - 4\,a_0\,a_2^3 - 4\,a_1^3\,a_3 - 27\,a_0^2\,a_3^2.}

We get another cubic covariant by forming the functional determinant of $f(x,y)$ and $H(x,y)$:
\Weq{}{6}{Q(x,y) = f'(x)\,H'(y) - f'(y)\,H'(x),}
or
\Weq{e-1-62-7}{7}{Q = \left|\begin{array}{cc} 3\,a_0\,x^2 + 2\,a_1\,x\,y + a_2\,y^2, & 2\,A_0\,x + A_1\,y \\ a_1\,x^2 + 2\,a_2\,x\,y + 3\,a_3\,y^2, & A_1\,x + 2\,A_2\,y \end{array}\right|,}
from which no numerical factor can be canceled. We give here, in order, the expanded coefficients of $x^3$, $x^2y$, $xy^2$, $y^3$, which are not difficult to work out:
\[\begin{aligned}
&27\,a_0^2\,a_3 - 9\,a_0\,a_1\,a_2 + 2\,a_1^3,\\
&27\,a_0\,a_1\,a_3 - 18\,a_0\,a_2^2 + 3\,a_1^2\,a_2,\\
-\,&27\,a_0\,a_2\,a_3 + 18\,a_1^2\,a_3 - 3\,a_1\,a_2^2,\\
-\,&27\,a_0\,a_3^2 + 9\,a_1\,a_2\,a_3 - 2\,a_2^3.
\end{aligned}\]

\NFolio{1}{194}The behavior of $H$, $D$, $Q$ under a linear transformation follows from \Go{\Here-e-1-60-2}{\S~60, (2)}, \Go{\Here-e-1-60-3}{(3)}; if $H'$, $D'$, $Q'$ are the corresponding expressions for a transformed form, then
\Weq{e-1-62-8}{8}{H' = r^2\,H,\quad D' = r^6\,D,\quad Q' = r^3\,Q.}

We can use the covariants to transform the cubic form into a normal form that at the same time gives the solution of the cubic equation.

We choose the normal form
\Weq{e-1-62-9}{9}{f(x,y) = F(\xi,\eta) = \xi^3 + \eta^3,}
where $\xi$, $\eta$ are linear functions of $x$, $y$. As we are about to see, this form can always be produced if $D$ does not vanish, that is, if the equation $f = 0$ does not have two equal roots. The solutions of $f = 0$ then follow from the linear equations
\[\xi + \eta = 0,\quad \xi + \varepsilon\,\eta = 0,\quad \xi + \varepsilon^2\,\eta = 0,\]
where $\varepsilon$ is a cube root of unity.

To form $H'$, $D'$, $Q'$ for the normal form \Go{\Here-e-1-62-9}{(9)}, we set $a_0' = a_3' = 1$, $a_1' = a_2' = 0$ and get
\[H' = 9\,\xi\,\eta,\quad D' = -\,27,\quad Q' = 27\,(\xi^3 - \eta^3).\]

If the normal form \Go{\Here-e-1-62-9}{(9)} is derived from the general form $f(x,y)$ by a linear transformation, then by \Go{\Here-e-1-62-8}{(8)} we have
\Weq{e-1-62-10}{10}{\begin{aligned}
9\,\xi\,\eta &= r^2\,H \\
-\,27 &= r^6\,D \\
27\,(\xi^3 - \eta^3) &= r^3\,Q \\
\xi^3 + \eta^3 &= f.
\end{aligned}}
It follows that
\[r^6 = \frac{-\,27}{D},\quad 2\,\xi^3 = \frac{r^3\,Q}{27} + f,\quad 2\,\eta^3 = -\,\frac{r^3\,Q}{27} + f,\]
so if we take for $r^3$ the value $+\,9 : \sqrt{-3\,D}$\Sic{1x46} from the first equation, we have
\Weq{e-1-62-11}{11}{\begin{aligned}
6\,\xi^3\,\sqrt{-3\,D} &= +\,Q + 3\,\sqrt{-3\,D}\,f \\
6\,\eta^3\,\sqrt{-3\,D} &= -\,Q + 3\,\sqrt{-3\,D}\,f.
\end{aligned}}
Thus $\xi$ and $\eta$ are determined by two cube roots, one of which is determined by the other through the first equation of \Go{\Here-e-1-62-10}{(10)}.

\NFolio{1}{195}This also gives the proof that, if $D$ is different from zero, the normal form can be produced by a linear transformation. For under this assumption $H$ splits into two distinct linear factors, and if, apart from constant factors, we choose them as the new variables $\xi$, $\eta$ of a linear transformation, then $A_0' = 0$, $A_2' = 0$. But from the identities
\[3\,a_3\,A_0 + a_1\,A_2 = a_2\,A_1,\quad a_2\,A_0 + 3\,a_0\,A_2 = a_1\,A_1\]
it follows, unless we also have $A_1' = 0$, which the nonvanishing of $D$ rules out, that $a_1' = 0$, $a_2' = 0$; that is, the transformed form of $f$ contains only the cubes of $\xi$ and $\eta$.

If we cube the first equation of \Go{\Here-e-1-62-10}{(10)} and use \Go{\Here-e-1-62-11}{(11)} and the second equation of \Go{\Here-e-1-62-10}{(10)} to eliminate $\xi^3$, $\eta^3$, $r^6$, we get the following identity between the covariants:
\Weq{e-1-62-12}{12}{4\,H^3 + Q^2 + 27\,D\,f^2 = 0.}

To carry out the transformation to normal form, that is, to find the functions $\xi$, $\eta$ themselves, we decompose the function $H$ into its linear factors:
\[4\,A_0\,H = \bigl(2\,A_0\,x + A_1\,y + \sqrt{-3\,D}\,y\bigr)\,\bigl(2\,A_0\,x + A_1\,y - \sqrt{-3\,D}\,y\bigr).
\Sic{1x47}\]
Then $\xi$, $\eta$ differ from these two factors of $H$ only by a constant factor each. So, writing $h$, $k$ for two constant factors, we set
\Weq{e-1-62-13}{13}{\begin{aligned}
2\,\xi &= h\,\bigl(2\,A_0\,x + A_1\,y - \sqrt{-3\,D}\,y\bigr) \\
2\,\eta &= k\,\bigl(2\,A_0\,x + A_1\,y + \sqrt{-3\,D}\,y\bigr).
\end{aligned}}
Multiplying and using the first two equations of \Go{\Here-e-1-62-10}{(10)} gives
\Weq{e-1-62-14}{14}{3\,h\,k\,A_0\,\sqrt[3]{-D} = 1,}
and comparing the coefficients of $x^3$ in equations \Go{\Here-e-1-62-11}{(11)} gives
\Weq{e-1-62-15}{15}{\begin{aligned}
6\,h^3\,A_0^3\,\sqrt{-3\,D} &= +\,q_0 + 3\,\sqrt{-3\,D}\,a_0 \\
6\,k^3\,A_0^3\,\sqrt{-3\,D} &= -\,q_0 + 3\,\sqrt{-3\,D}\,a_0,
\end{aligned}}
where $q_0$ is the coefficient of $x^3$ in $Q$, so that
\Weq{}{16}{q_0 = 27\,a_0^2\,a_3 - 9\,a_0\,a_1\,a_2 + 2\,a_1^3.}

\NFolio{1}{196}The simplest way to see that the signs of $\sqrt{-3\,D}$ must be taken as in formulas \Go{\Here-e-1-62-13}{(13)}, given the signs in \Go{\Here-e-1-62-11}{(11)}, is to do the calculation for the special case $a_0 = 0$, $a_3 = 0$.

\WSec{1}{63}{The full system of forms of the binary cubic form.}{The full system of forms of the binary cubic form.}
We shall also show that the functions $D, f, H, Q$ exhaust the invariants and covariants of the cubic form, that is, that all invariants and covariants of a cubic form can be expressed rationally in terms of these four forms.

So let
\[C = C(x,y,a)\]
be a covariant of degree $\nu$ in the variables and degree $\mu$ in the coefficients, and let us assume that its numerical coefficients are all integers.

Then for any transformed form we have
\Weq{e-1-63-1}{1}{C' = C(\xi,\eta,a') = r^{\lambda}\,C(x,y,a),}
with
\Weq{e-1-63-2}{2}{\lambda = \frac{3\,\mu - \nu}{2}.}

Now let $\xi$, $\eta$ be the variables of the normal form we considered above. If $\varepsilon$ denotes a cube root of unity, then
\[\xi = \varepsilon\,\xi',\quad \eta = \varepsilon^2\,\eta'\]
is a linear substitution with determinant 1 that takes the normal form \Go{\Here-e-1-62-9}{\S~62, (9)} into itself. It follows that $C'$ cannot change when $\xi$, $\eta$ are replaced by $\varepsilon\,\xi$, $\varepsilon^2\,\eta$; so $C'$ can depend rationally only on $\xi\,\eta$, $\xi^3$, $\eta^3$.

Interchanging $\xi$ with $\eta$ corresponds to a substitution with determinant $-1$; thus $C'$ stays unchanged or changes sign according as $\lambda$ is even or odd. So $C'$ is a sum of terms of the form
\[M\,(\xi\,\eta)^h\,(\xi^{3k} \pm \eta^{3k}),\]
where $M$ is an integer factor (since we have assumed that the numerical coefficients in $C$, and hence also in $C'$, are integers
\NFolio{1}{197}) and the upper or lower sign applies according as $\lambda$ is even or odd. In the latter case the expression is divisible by $\xi^3 - \eta^3$, and the quotient can be expressed rationally, with integer coefficients, in terms of $\xi^3 + \eta^3$ and $\xi\eta$ (since a symmetric function of two quantities can be expressed in this way in terms of their sum and product). So if we set $\tau = 0$ or $= 1$ according as $\lambda$ is even or odd, we get an expression for $C'$ of the form
\[C'(\xi, \eta) = (\xi^3 - \eta^3)^\tau \; \sum \, M (\xi\eta)^\alpha (\xi^3 + \eta^3)^\beta,\]
where the $M$ are integer coefficients and $\alpha$, $\beta$ run through a series of nonnegative integers\Sic{1x48} satisfying the condition
\Weq{e-1-63-3}{3}{3\tau + 3\beta + 2\alpha = \nu.}
Thus, if we multiply by a sufficiently high power of 3, use \Go{\Here-e-1-62-10}{\S~62, (10)} to express $\xi\eta$, $\xi^3+\eta^3$, $\xi^3-\eta^3$ in terms of $H$, $f$, $Q$, and express $r$ in terms of $D^{-\frac{1}{6}}$, then \Go{\Here-e-1-63-1}{(1)} gives
\Weq{e-1-63-4}{4}{3^\sigma C = Q^\tau \, \sum \, M D^\gamma H^\alpha f^\beta,}
where
\Weq{e-1-63-5}{5}{6\gamma = \lambda - 3\tau - 2\alpha,}
and the $M$ are again integer factors.

Each value of $\gamma$ determines a value of $\alpha$ by \Go{\Here-e-1-63-5}{(5)} and a value of $\beta$ by \Go{\Here-e-1-63-3}{(3)}; likewise, each value of $\alpha$ or of $\beta$ determines the other two numbers, so that each exponent of $D$, $H$, or $f$ occurs only once in \Go{\Here-e-1-63-4}{(4)}.

That $\gamma$ is an \emph{integer} follows easily from \Go{\Here-e-1-63-2}{(2)}, \Go{\Here-e-1-63-3}{(3)}, \Go{\Here-e-1-63-5}{(5)}: by definition $\lambda - 3\tau$ is even, so to begin with $3\gamma$ is an integer; and since by \Go{\Here-e-1-63-3}{(3)} we also have
\[\lambda - 2\alpha = \frac{3}{2}(\mu - \nu + 2\beta + 2\tau),\]
$6\gamma$, and hence $3\gamma$, is divisible by 3. It follows that $\gamma$\Sic{1x49} too is an integer.

We can see that $\gamma$ must also be \emph{positive} as follows:

Suppose there are negative powers of $D$ on the right-hand side of \Go{\Here-e-1-63-4}{(4)}. We then multiply both sides by a power of $D$ high enough that no negative powers of $D$ remain on the right, but not so high that the right-hand side acquires the factor $D$. If in the resulting equation we set
\Weq{e-1-63-6}{6}{\Folio{1}{198}a_0 = 0, \quad a_1 = 1, \quad a_2 = 0, \quad a_3 = 0,}
then
\Weq{e-1-63-7}{7}{D = 0, \quad H = -x^2, \quad f = x^2 y, \quad Q = 2 x^3.}
The left-hand side would therefore vanish while the right-hand side would not, a contradiction.

Finally, we can also prove that no power of 3 can occur on the left-hand side of \Go{\Here-e-1-63-4}{(4)} unless it divides all the factors $M$ and can therefore be canceled.

In \Go{\Here-s-1-2}{\S~2} we proved that the product of two \emph{primitive} integral rational functions of any variables is again a \emph{primitive} function. A primitive function here means one whose coefficients are integers with no common divisor. What we have to show now is that a sum of the form
\[Q^\tau \, \sum \, M D^\gamma H^\alpha f^\beta,\]
where the $M$ are integers with no common divisor, cannot become imprimitive, and in particular cannot acquire the factor 3, when we substitute for $Q$, $D$, $H$, $f$ their expressions in the $a$, $x$, $y$. By the theorem just cited, since $Q$ is a primitive function, it is enough to prove this for the form
\Weq{e-1-63-8}{8}{\sum \, M D^\gamma H^\alpha f^\beta.}

We may also omit all terms in it whose $M$ already has the factor 3, and finally, by the same theorem, we may again assume that the expression is not divisible by $D$, so that it contains a term with $\gamma = 0$. Now suppose that under these assumptions the expanded expression \Go{\Here-e-1-63-8}{(8)} has 3 as a divisor, and substitute the particular values \Go{\Here-e-1-63-6}{(6)}, \Go{\Here-e-1-63-7}{(7)}, that is, set $D = 0$, $H = -x^2$, $f = x^2 y$. The expression reduces to the single term in which $\gamma = 0$, $2\alpha = \lambda$, namely
\[(-1)^\alpha M x^{2(\alpha + \beta)} y^\beta,\]
and it would follow that this $M$ must have 3 as a divisor, contrary to the assumption. This proves:

\emph{Every covariant of the cubic form with integer coefficients can be written as an integral rational expression with integer coefficients}
\NFolio{1}{199}\emph{$M$, in one of the following two forms}:
\[\sum \, M D^\gamma H^\alpha f^\beta, \quad Q \, \sum \, M D^\gamma H^\alpha f^\beta.\]

The invariants are included among the covariants as a special case, and are all powers of $D$.

\WSec{1}{64}{Biquadratic forms.}{Biquadratic forms.}
We now turn to the biquadratic form
\Weq{}{1}{f(x, y) = a_0 x^4 + a_1 x^3 y + a_2 x^2 y^2 + a_3 x y^3 + a_4 y^4.}

First we have the Hessian determinant as a covariant of order four. To remove a numerical factor, we divide it by 3:
\Weq{e-1-64-2}{2}{H = \frac{1}{3}
\begin{vmatrix}
12 a_0 x^2 + 6 a_1 x y + 2 a_2 y^2, & 3 a_1 x^2 + 4 a_2 x y + 3 a_3 y^2 \\
3 a_1 x^2 + 4 a_2 x y + 3 a_3 y^2, & 2 a_2 x^2 + 6 a_3 x y + 12 a_4 y^2
\end{vmatrix},}
or
\[H = A_0 x^4 + A_1 x^3 y + A_2 x^2 y^2 + A_3 x y^3 + A_4 y^4,\]
where
\[\begin{aligned}
A_0 &= 8 a_0 a_2 - 3 a_1^2, & A_4 &= 8 a_2 a_4 - 3 a_3^2, \\
A_1 &= 24 a_0 a_3 - 4 a_1 a_2, & A_3 &= 24 a_1 a_4 - 4 a_2 a_3, \\
A_2 &= 48 a_0 a_4 + 6 a_1 a_3 - 4 a_2^2. & &
\end{aligned}\]
We also have a covariant of degree six:
\Weq{}{3}{T = \frac{1}{12}
\begin{vmatrix}
f'(x), & f'(y) \\
H'(x), & H'(y)
\end{vmatrix}.}

The simplest way to form the invariants of the biquadratic form is to use differences of the roots, as in \Go{\Here-s-1-61}{\S~61}.

In this way we get one invariant of order two and one of order three in the coefficients:
\Weq{}{4}{A = \tfrac{1}{2} a_0^2 [(12)^2(34)^2 + (13)^2(24)^2 + (14)^2(23)^2],}
\Weq{}{5}{\Tight B = a_0^3 \, \sum \, (12)^2(34)^2(13)(42).}
The expressions are clearer if we set
\Weq{}{6}{U = (12)(34), \quad V = (13)(42), \quad W = (14)(23),}
namely:
\Weq{}{7}{\Folio{1}{200}\begin{aligned}
& A = \tfrac{1}{2} a_0^2 (U^2 + V^2 + W^2) \\
& B = a_0^3 \bigl[U^2(V - W) + V^2(W - U) + W^2(U - V)\bigr] \\
& \phantom{B} = a_0^3 (W - V)(U - W)(V - U).
\end{aligned}}

The formulas needed to calculate these quantities were already developed in \Go{\Here-s-1-47}{\S~47}. By formulas \Go{\Here-e-1-47-10}{(10)} there, we have
\[U = v^2 - w^2, \quad V = w^2 - u^2, \quad W = u^2 - v^2\]
if $u^2$, $v^2$, $w^2$ are the roots of the cubic resolvent
\[z^3 + 2 a z^2 + (a^2 - 4 c) z - b^2 = 0,\]
and it follows that
\[\begin{aligned}
A &= a_0^2 \bigl[(u^2 + v^2 + w^2)^2 - 3 (v^2 w^2 + w^2 u^2 + u^2 v^2)\bigr] \\
&= a_0^2 (a^2 + 12 c) \\
B &= a_0^3 (2 u^2 - v^2 - w^2)(2 v^2 - w^2 - u^2)(2 w^2 - u^2 - v^2) \\
&= a_0^3 (3 u^2 + 2 a)(3 v^2 + 2 a)(3 w^2 + 2 a) \\
&= a_0^3 (2 a^3 - 72 a c + 27 b^2).
\end{aligned}\]
Thus $A$, $B$ have the same meaning as in \Go{\Here-s-1-47}{\S~47}, and in terms of the coefficients $a_0, a_1, a_2, a_3, a_4$ they are given by
\Weq{e-1-64-8}{8}{A = a_2^2 - 3 a_1 a_3 + 12 a_0 a_4}
and
\Weq{e-1-64-9}{9}{B = 27 a_1^2 a_4 + 27 a_0 a_3^2 + 2 a_2^3 - 72 a_0 a_2 a_4 - 9 a_1 a_2 a_3.}

In the same place we also formed the discriminant of the biquadratic equation, a third invariant, though dependent on $A$ and $B$:
\Weq{}{10}{D = a_0^6 \, U^2 V^2 W^2.}
We found that
\Weq{e-1-64-11}{11}{27 D = 4 A^3 - B^2.}

By the formula of \Go{\Here-s-1-61}{\S~61}\Sic{1x50}, $2\lambda = n\mu - \nu$, we get the following relations for the invariant constructions found so far, using primes to denote them for a transformed form:
\Weq{e-1-64-12}{12}{\begin{aligned}
& H' = r^2 H, \quad T' = r^3 T, \\
& A' = r^4 A, \quad B' = r^6 B, \quad D' = r^{12} D.
\end{aligned}}

\NextFolio{1}{201}\WSec{1}{65}{Solution of the biquadratic equation.}{Solution of the biquadratic equation.}
We want to produce a normal form by a linear substitution with determinant 1. To derive it, we assume that the given biquadratic form has been decomposed into linear factors:
\Weq{}{1}{f(x,\,y) = a_0\,(x - \alpha y)\,(x - \beta y)\,(x - \gamma y)\,(x - \delta y).}

We set
\Weq{}{2}{\begin{gathered}
x\,\sqrt{\alpha - \beta} = \beta\,\xi - \alpha\,\eta, \quad r = 1,\\
y\,\sqrt{\alpha - \beta} = \xi - \eta,
\end{gathered}}
so that
\Weq{e-1-65-3}{3}{\begin{gathered}
x - \alpha y = -\sqrt{\alpha - \beta}\,\xi\\
x - \beta y = -\sqrt{\alpha - \beta}\,\eta\\
(x - \gamma y)\,\sqrt{\alpha - \beta} = (\beta - \gamma)\,\xi - (\alpha - \gamma)\,\eta\\
(x - \delta y)\,\sqrt{\alpha - \beta} = (\beta - \delta)\,\xi - (\alpha - \delta)\,\eta,
\end{gathered}}
and this takes $f(x,\,y)$ into
\Weq{e-1-65-4}{4}{F(\xi,\,\eta) = a_1'\,\xi^3\eta + a_2'\,\xi^2\eta^2 + a_3'\,\xi\eta^3.}
By \Go{\Here-e-1-65-3}{(3)} the coefficients $a_1', a_2', a_3'$ are easily expressed in terms of $\alpha, \beta, \gamma, \delta$:
\Weq{e-1-65-5}{5}{\begin{gathered}
a_1' = \phantom{-{}} a_0\,(\beta - \gamma)\,(\beta - \delta)\\
a_3' = \phantom{-{}} a_0\,(\alpha - \gamma)\,(\alpha - \delta)\\
a_2' = -a_0\,[(\alpha - \gamma)\,(\beta - \delta) + (\alpha - \delta)\,(\beta - \gamma)].
\end{gathered}}

By permuting the roots, we can produce the normal form \Go{\Here-e-1-65-4}{(4)} in six different ways, but these give only three different values of $a_2'$. These three values, if we set as above
\Weq{}{6}{\begin{gathered}
U = (\alpha - \beta)\,(\gamma - \delta),\\
V = (\alpha - \gamma)\,(\delta - \beta),\\
W = (\alpha - \delta)\,(\beta - \gamma),\\
U + V + W = 0,
\end{gathered}}
are
\Weq{}{7}{\Folio{1}{202}\begin{gathered}
a_2' = a_0\,(V - W),\\
a_2'' = a_0\,(W - U),\\
a_2''' = a_0\,(U - V).
\end{gathered}}

If we know $a_2', a_2'', a_2'''$, we can also find $U, V, W$ from
\Weq{}{8}{\begin{gathered}
3\,a_0\,U = a_2''' - a_2''\\
3\,a_0\,V = a_2' - a_2'''\\
3\,a_0\,W = a_2'' - a_2'.
\end{gathered}}
This shows that if two of the three quantities $a_2', a_2'', a_2'''$ are equal, one of the quantities $U, V, W$ vanishes, so two roots of the biquadratic equation are equal and its discriminant therefore vanishes.

If we also set
\Weq{}{9}{\begin{gathered}
\alpha\beta + \gamma\delta = u,\\
\alpha\gamma + \delta\beta = v,\\
\alpha\delta + \beta\gamma = w,
\end{gathered}}
then
\[a_0\,(u + v + w) = a_2,\]
[the sum of the products of the roots of $f(x,\,y)$ taken two at a time], and
\[\begin{gathered}
U = v - w,\\
V = w - u,\\
W = u - v,
\end{gathered}\]
so that
\Weq{}{10}{\begin{gathered}
3\,a_0\,u = a_2 - a_2',\\
3\,a_0\,v = a_2 - a_2'',\\
3\,a_0\,w = a_2 - a_2'''.
\end{gathered}}

Thus knowing the quantities $a_2', a_2'', a_2'''$ also gives us $u, v, w$. But once we know the quantities $u, v, w$, the solution of the biquadratic equation is reduced to taking square roots. For we have
\[\alpha\beta + \gamma\delta = u, \quad a_0\,\alpha\beta\cdot \gamma\delta = a_4,\]
and from this
\[2\,\alpha\beta = u + \sqrt{\frac{a_0\,u^2 - 4\,a_4}{a_0}}, \quad
2\,\gamma\delta = u - \sqrt{\frac{a_0\,u^2 - 4\,a_4}{a_0}}.
\Sic{1x51}\]

Since we can find the products
\[\alpha\gamma, \quad \alpha\delta, \quad \beta\gamma, \quad \beta\delta\]
\NFolio{1}{203}in the same way, we can now calculate $\alpha^2$ from them, for example from
\[\frac{\alpha\beta\cdot \alpha\gamma}{\beta\gamma}.\]

All that remains now, then, is to form the cubic equation whose roots are $a_2', a_2'', a_2'''$. But the invariants give it at once.

If we form the invariants $A', B'$ of the transformed form \Go{\Here-e-1-65-4}{(4)}, then by \Go{\Here-e-1-64-8}{\S~64, (8)}, \Go{\Here-e-1-64-9}{(9)}, \Go{\Here-e-1-64-12}{(12)}, since $r = 1$, we get
\Weq{e-1-65-11}{11}{\begin{gathered}
A = a_2'^{\,2} - 3\,a_1'\,a_3',\\
B = 2\,a_2'^{\,3} - 9\,a_1'\,a_2'\,a_3',\\
D = a_1'^{\,2}\,a_2'^{\,2}\,a_3'^{\,2} - 4\,a_1'^{\,3}\,a_3'^{\,3},
\end{gathered}}
and eliminating $a_1'\,a_3'$ gives
\[a_2'^{\,3} - 3\,a_2'\,A + B = 0.\]
Thus $a_2', a_2'', a_2'''$ are the roots of the cubic equation in $z$:
\Weq{e-1-65-12}{12}{z^3 - 3\,A\,z + B = 0.}

This is probably the simplest form one can give to the cubic resolvent of the biquadratic equation.

\WSec{1}{66}{The covariants.}{The covariants.}
If we form the covariant $H$ by \Go{\Here-e-1-64-2}{\S~64, (2)} for the transformed form
\Weq{e-1-66-1}{1}{f(x,\,y) = F(\xi,\,\eta) = a_1'\,\xi^3\eta + a_2'\,\xi^2\eta^2 + a_3'\,\xi\eta^3,}
we get
\Weq{e-1-66-2}{2}{\begin{gathered}
-H = 3\,a_1'^{\,2}\,\xi^4 + 4\,a_1'\,a_2'\,\xi^3\eta - (6\,a_1'\,a_3' - 4\,a_2'^{\,2})\,\xi^2\eta^2\\
{} + 4\,a_2'\,a_3'\,\xi\eta^3 + 3\,a_3'^{\,2}\,\eta^4,
\end{gathered}}
and from this it follows that
\Weq{}{3}{H + 4\,a_2'\,f = -3\,(a_1'\,\xi^2 - a_3'\,\eta^2)^2.}

So apart from the factor $-3$, this combination is the square of a quadratic form, and the same is true if we replace $a_2'$ by $a_2'', a_2'''$. For short, then, we set
\Weq{e-1-66-4}{4}{\Folio{1}{204}\begin{gathered}
H + 4\,a_2'\,f = -3\,\psi_1^2\\
H + 4\,a_2''\,f = -3\,\psi_2^2\\
H + 4\,a_2'''\,f = -3\,\psi_3^2.
\end{gathered}}

Of the three functions $\psi_1, \psi_2, \psi_3$, \emph{no two can have a common divisor} if we assume that the discriminant $D$ is different from zero. For then the three quantities $a_2', a_2'', a_2'''$ are also distinct. So if $\psi_1$ and $\psi_2$ vanish, $H$ and $f$ must vanish, that is, a common divisor of $\psi_1$ and $\psi_2$ would have to be a common divisor of $H$ and $f$. But $\xi$ was an arbitrary linear divisor of $f$. By \Go{\Here-e-1-66-2}{(2)} it can be a divisor of $H$ only if $a_3' = 0$, so again only if the discriminant $D$ vanishes [\Go{\Here-e-1-65-11}{\S~65, (11)}].

Now the functional determinant $T$ of $f$ and $H$ is identical to the functional determinant of $f$ and $H + \lambda f$, no matter what $\lambda$ is. So if we set $\lambda = 4\,a_2'$, we get
\[T = -\tfrac{1}{2}\,\psi_1\,[F'(\xi)\,\psi_1'(\eta) - F'(\eta)\,\psi_1'(\xi)].\]

Thus $T$ is divisible by $\psi_1$, and for the same reasons by $\psi_2$ and $\psi_3$. Consequently, apart from a factor independent of $\xi, \eta$, $T$ is identical to the product $\psi_1\,\psi_2\,\psi_3$.

If we now form the product of the three equations \Go{\Here-e-1-66-4}{(4)}, then, using the cubic equation \Go{\Here-e-1-65-12}{\S~65, (12)}, which the quantities $a_2', a_2'', a_2'''$ satisfy, we get
\[H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = c\,T^2,\]
where $c$ is a constant still to be found. By \Go{\Here-e-1-64-12}{\S~64, (12)}, $c$ does not change under a linear transformation, so we find its value by using the normal form \Go{\Here-e-1-66-1}{(1)}, \Go{\Here-e-1-66-2}{(2)} to equate the terms on the two sides with the highest power of $\xi$, giving $c = -27$.

Thus we have the following identity between the invariants and covariants:
\Weq{e-1-66-5}{5}{H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = -27\,T^2.}

The functions $\psi_1, \psi_2, \psi_3$ are also covariants, though their coefficients are not rational in the coefficients of $f$. We can easily express them in terms of the roots $\alpha, \beta, \gamma, \delta$ of $f = 0$. If for simplicity we set $y = 1$, then by \Go{\Here-e-1-65-3}{\S~65, (3)} and \Go{\Here-e-1-65-5}{(5)}, we get
\[\Folio{1}{205}\psi_1 = a_1'\xi^2 - a_3'\eta^2\]
\[\Tight = a_0\,\frac{(\beta-\gamma)(\beta-\delta)(x-\alpha)^2 - (\alpha-\gamma)(\alpha-\delta)(x-\beta)^2}{\alpha-\beta}.\]

But $\alpha - \beta$ can be canceled from the numerator and denominator, and $\psi_1$ can be written in two forms. To get $\psi_2$ and $\psi_3$, we need only permute $\beta$, $\gamma$, $\delta$ cyclically.

In this way we find
\[\begin{aligned}
\frac{\psi_1}{a_0} &= (\gamma-\beta)(x-\alpha)(x-\delta) - (\alpha-\delta)(x-\beta)(x-\gamma) \\
&= (\delta-\beta)(x-\alpha)(x-\gamma) - (\alpha-\gamma)(x-\beta)(x-\delta)
\end{aligned}\]
and
\Weq{e-1-66-6}{6}{\begin{aligned}
\frac{\psi_2}{a_0} &= (\delta-\gamma)(x-\alpha)(x-\beta) - (\alpha-\beta)(x-\gamma)(x-\delta) \\
&= (\beta-\gamma)(x-\alpha)(x-\delta) - (\alpha-\delta)(x-\gamma)(x-\beta) \\
\frac{\psi_3}{a_0} &= (\beta-\delta)(x-\alpha)(x-\gamma) - (\alpha-\gamma)(x-\delta)(x-\beta) \\
&= (\gamma-\delta)(x-\alpha)(x-\beta) - (\alpha-\beta)(x-\delta)(x-\gamma).
\end{aligned}}

The quantities $\psi_1^2$, $\psi_2^2$, $\psi_3^2$ can be taken as the roots of a cubic equation whose coefficients are covariants. We get this equation easily from \Go{\Here-e-1-66-4}{(4)}, in the form
\[\left(z + \frac{H+4a_2'f}{3}\right)\left(z + \frac{H+4a_2''f}{3}\right)\left(z + \frac{H+4a_2'''f}{3}\right) = 0.\]

By \Go{\Here-e-1-65-12}{\S~65, (12)}, and using expression \Go{\Here-e-1-66-5}{(5)} for $T^2$, this equation becomes
\Weq{e-1-66-7}{7}{z^3 + Hz^2 + \tfrac{1}{3}(H^2 - 16Af^2)z - T^2 = 0.}

It is also of interest to form the discriminant of this equation. The simplest way to get it is to start with the expression
\[\Delta = (\psi_1^2 - \psi_2^2)^2(\psi_1^2 - \psi_3^2)^2(\psi_2^2 - \psi_3^2)^2,\]
substitute the expressions \Go{\Here-e-1-66-4}{(4)}, and then put the discriminant of equation \Go{\Here-e-1-65-12}{\S~65, (12)},
\[27(4A^3 - B^2) = 3^6 D,\]
in place of $(a_2'-a_2'')^2(a_2'-a_2''')^2(a_2''-a_2''')^2$, where $D$ is the discriminant of $f$. This gives
\Weq{}{8}{\Delta = 2^{12} D f^6.}

\NextFolio{1}{206}\WSec{1}{67}{The full system of invariants of the binary biquadratic form.}{The full system of invariants of the binary biquadratic form.}
We shall also prove that the expressions $A$, $B$ exhaust the system of independent invariants of the binary biquadratic form. Usually one is content to show that every invariant is an integral \emph{rational} function of $A$, $B$. As we did in \Go{\Here-s-1-63}{\S~63} for the covariants of the cubic form, however, we shall also touch on the question of the numerical coefficients, and here a new phenomenon appears.

By \Go{\Here-e-1-64-11}{\S~64, (11)}, for example, the invariant $D$ is indeed expressed rationally in terms of $A$, $B$. But the numerical coefficients are not integers: they have denominator 27, although the coefficients in the expanded function $D$ are all integers.

So we now take integral \emph{invariants} to be homogeneous integral rational functions of the $\mu^{\text{th}}$ degree in the five variables $a_0, a_1, a_2, a_3, a_4$,
\Weq{}{1}{I(a_0, a_1, a_2, a_3, a_4) = I(a),}
whose coefficients are \emph{integers} and which have the invariant property
\Weq{e-1-67-2}{2}{I' = r^{2\mu} I}
when $I'$ or $I(a')$ is the same function of the coefficients of a transformed function.

Such invariants are $A$, $B$, $D$, between which we have the relation
\Weq{e-1-67-3}{3}{27 D = 4A^3 - B^2,}
and our aim is to prove that all integral invariants are integral rational functions of these three with integer coefficients.

If we form the function $I'$ for the normal form \Go{\Here-e-1-65-4}{(4) of \S~65}, then first, by \Go{\Here-e-1-67-2}{(2)}, since $r = 1$, we get
\[I(a) = I'(0, a_1', a_2', a_3', 0),\]
and this function $I$ can depend only on $a_2'$ and the product $a_1'a_3'$. For the substitution
\[\Folio{1}{207}\xi = \lambda\xi', \quad \eta = \frac{1}{\lambda}\eta',\]
whose determinant is 1, preserves the normal form \Go{\Here-e-1-65-4}{\S~65, (4)} and leaves $a_2'$ in it unchanged, while $a_1'$, $a_3'$ become $\lambda^2 a_1'$, $a_3' : \lambda^2$, and here $\lambda$ is an arbitrary quantity.

So if we set
\[a_2' = z,\]
then
\Weq{e-1-67-4}{4}{I = \varphi(a_1'a_3', z),}
where $\varphi$ is an integral rational function of the two arguments $a_1'a_3'$ and $z$, with integer coefficients.

But by \Go{\Here-e-1-65-11}{\S~65, (11)}, we have
\[3a_1'a_3' = z^2 - A,\]
and so if we multiply \Go{\Here-e-1-67-4}{(4)} by a suitable power of 3, say $3^\nu$, we get
\Weq{}{5}{3^\nu I = \psi(A, z),}
where $\psi$ is again a function of $A$ and $z$ with integer coefficients. But by \Go{\Here-e-1-65-12}{\S~65, (12)},
\[z^3 = 3Az - B,\]
so we can express all higher powers of $z$ in terms of the first and second, and thus get
\Weq{e-1-67-6}{6}{3^\nu I = \chi(A, B, z),}
where $\chi$ is of at most the second degree in $z$.

But the left-hand side of \Go{\Here-e-1-67-6}{(6)} stays unchanged when $z$ is replaced by $a_2'$, $a_2''$, $a_2'''$, that is, by three distinct values. Consequently, the function $\chi$ can no longer contain the variable $z$ at all (\Go{\Here-s-1-30}{\S~30}, II).

We therefore have
\Weq{e-1-67-7}{7}{3^\nu I = \chi(A, B),}
where $\chi$ is an integral rational function with integer coefficients.

If in \Go{\Here-e-1-67-7}{(7)} we set, by \Go{\Here-e-1-67-3}{(3)},
\[B^2 = 4A^3 - 27 D,\]
then \Go{\Here-e-1-67-7}{(7)} takes one of the two following forms:
\Weq{}{8}{3^\nu I = \Phi(A, D), \quad B\Phi(A, D),}
according as the degree of $I$ is even or odd.

\NFolio{1}{208}If $I$ is a \emph{primitive} function of the $a$, that is, one whose numerical coefficients have no common divisor, then the coefficients of the functions $\Phi$ can in any case have no common divisor other than a power of 3.

What we have to prove is that they are all divisible by $3^\nu$, or, what amounts to the same thing, that if we assume $\Phi(A, D)$ to be a \emph{primitive} function, then we must have $\nu = 0$.

So the question is this: Can the primitive function $\Phi(A, D)$ or $B\Phi(A, D)$ become a function with 3 as a divisor when we replace the $A$, $B$, $D$ by their expressions in the $a$? Since $B$ is primitive, by \Go{\Here-s-1-2}{\S~2} the function $B\Phi(A, D)$, when expressed in the $a$, can have 3 as a divisor only if $\Phi(A, D)$ does.

So the question comes down to this: Can the primitive function $\Phi(A, D)$ acquire 3 as a divisor when $A$, $D$ are replaced by their expressions?

We can easily see that the answer is no. First imagine removing from $\Phi(A, D)$ all terms whose coefficients are divisible by 3. For the remaining terms must obviously still have the same property of acquiring 3 as a divisor when the expressions for $A$, $D$ are substituted.

Second, we can assume that $\Phi(A, D)$ does not have the factor $D$, since by the theorem already cited (\Go{\Here-s-1-2}{\S~2}), removing this factor would not destroy the property in question.

But then $\Phi(A, D)$ would have to give a number divisible by 3 if all the $a$ except $a_2$ were set equal to zero and we set $a_2 = 1$. This gives $D = 0$, $A = 1$, so $\Phi(1, 0)$ would have to be a number divisible by 3. But it is the coefficient of the highest power of $A$ in $\Phi(A, D)$, which by assumption is not divisible by 3. This proves:

\emph{Every invariant of the biquadratic form with integer coefficients can be expressed rationally in terms of $A$, $B$, $D$ with integer coefficients, in one of the two forms}
\[\Phi(A, D), \quad B\Phi(A, D).\]

\NFolio{1}{209}Conversely, it is obvious that every such expression, if homogeneous in the coefficients $a$, represents an invariant with integer coefficients\footnote{Invariant theory is treated in detail in the following works: Clebsch, ``Theorie der binären algebraischen Formen''. Leipzig 1872. Faà di Bruno, ``Einleitung in die Theorie der binären Formen''. Translated into German by Walter. Leipzig 1881. P. Gordan's ``Vorlesungen über Invariantentheorie'', edited by Kerschensteiner. Leipzig 1885. Cf. also Franz Meyer, ``Bericht über den gegenwärtigen Stand der Invariantentheorie'' in the Jahresbericht der deutschen Mathematiker-Vereinigung 1890/91 (Berlin 1892).}.

\UnitStart{c-1-6}{1}{Chapter 6. Tschirnhausen transformation.}{Volume I, Chapter 6}
\NextFolio{1}{210}\ChapterHead{Sixth Chapter.}{Tschirnhausen transformation.}
\WSec{1}{68}{Hermite's form of the Tschirnhausen transformation.}{Hermite’s form of the Tschirnhausen transformation.}
We have already seen the basic idea of the \emph{Tschirnhausen transformation} in the fourth chapter.

The problem was to transform an algebraic equation of the $n^{\text{th}}$ degree
\Weq{e-1-68-1}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
by a substitution of the $(n-1)^{\text{th}}$ degree
\Weq{e-1-68-2}{2}{y = \alpha_0 + \alpha_1 x + \alpha_2 x^2 + \cdots + \alpha_{n-1} x^{n-1},}
so that the arbitrary coefficients $\alpha$ would give us a way to simplify the equation.

By giving the substitution \Go{\Here-e-1-68-2}{(2)} a special form, Hermite greatly simplified this problem and connected it with invariant theory\footnote{Hermite, Sur quelques théorèmes d'algèbre et la résolution de l'équation du quatrième degré, published separately from the Comptes rendus of the Paris Academy. Paris 1859.}.

In \Go{\Here-s-1-4}{\S~4} we saw a series of functions, $f_0, f_1, f_2 \ldots f_{n-1}$, in terms of which the powers of $x$ up to the $(n-1)^{\text{th}}$ can be expressed rationally, and it is these functions that Hermite uses to write the substitution \Go{\Here-e-1-68-2}{(2)}.

Here we use $x$ for a root of equation \Go{\Here-e-1-68-1}{(1)}, while $t$ is to be an indeterminate variable. Then by \Go{\Here-s-1-4}{\S~4} we have
\Weq{e-1-68-3}{3}{\Folio{1}{211}\frac{f(t)}{t-x} = t^{n-1}f_0(x) + t^{n-2}f_1(x) + \cdots + t f_{n-2}(x) + f_{n-1}(x)}
and
\Weq{e-1-68-4}{4}{\begin{aligned}
f_0(x) &= a_0\\
f_1(x) &= a_0 x + a_1\\
f_2(x) &= a_0 x^2 + a_1 x + a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
f_{n-1}(x) &= a_0 x^{n-1} + a_1 x^{n-2} + a_2 x^{n-3} + \cdots + a_{n-1}.
\end{aligned}}

We now take the substitution \Go{\Here-e-1-68-2}{(2)} in the form
\Weq{e-1-68-5}{5}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_1 f_{n-2}(x) + t_0 f_{n-1}(x),}
where $t_{n-1}, t_{n-2} \ldots t_1, t_0$ are the indeterminate quantities that have taken the place of the $\alpha$ and must not be confused with the powers of $t$. Thus $y$ \emph{comes from expression \Go{\Here-e-1-68-3}{(3)} when $t^k$ is replaced by $t_k$.}

If, as in \Go{\Here-s-1-42}{\S~42}, we use the sign $S$ placed before a function to indicate that the sum is to be taken over all the roots $x$ of equation \Go{\Here-e-1-68-1}{(1)}, we have
\Weq{e-1-68-6}{6}{\begin{aligned}
S[f_0(x)] &= n a_0\\
S[f_1(x)] &= (n-1) a_1\\
S[f_2(x)] &= (n-2) a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
S[f_{n-1}(x)] &= a_{n-1},
\end{aligned}}
and hence
\Weq{e-1-68-7}{7}{S(y) = n a_0 t_{n-1} + (n-1) a_1 t_{n-2} + \cdots + 2 a_{n-2} t_1 + a_{n-1} t_0,}
an expression we get from $f'(t)$ by replacing $t^k$ with $t_k$.

Eliminating the variable $t_{n-1}$ from \Go{\Here-e-1-68-5}{(5)} with the help of \Go{\Here-e-1-68-7}{(7)} gives
\Weq{e-1-68-8}{8}{y - \frac{1}{n} S(y) = t_{n-2} F_0(x) + t_{n-3} F_1(x) + \cdots + t_0 F_{n-2}(x),}
if
\Weq{e-1-68-9}{9}{\begin{aligned}
F_0 &= f_1 - \frac{n-1}{n} a_1 = a_0 x + \frac{a_1}{n},\\
F_1 &= f_2 - \frac{n-2}{n} a_2 = a_0 x^2 + a_1 x + \frac{2 a_2}{n},\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
F_{n-2} &= f_{n-1} - \frac{1}{n} a_{n-1} = a_0 x^{n-1} + a_1 x^{n-2} + \cdots + \frac{n-1}{n} a_{n-1},
\end{aligned}}
so that
\Weq{}{10}{\Folio{1}{212}S[F_0(x)] = 0, \quad S[F_1(x)] = 0, \ \ldots \ S[F_{n-2}(x)] = 0.}

If we set, in accordance with \Go{\Here-e-1-68-3}{(3)},
\Weq{e-1-68-11}{11}{\begin{aligned}
F(t, x) &= \frac{f(t)}{t-x} - \frac{1}{n} f'(t)\\
&= t^{n-2} F_0(x) + t^{n-3} F_1(x) + \cdots + t F_{n-3}(x) + F_{n-2}(x),
\end{aligned}}
the right-hand side of \Go{\Here-e-1-68-8}{(8)} comes from $F(t, x)$ by replacing $t^k$ with $t_k$.

If from the outset we take $y$ in the form
\Weq{e-1-68-12}{12}{y = t_{n-2} F_0(x) + t_{n-3} F_1(x) + \cdots + t_0 F_{n-2}(x),}
the equation
\Weq{}{13}{S(y) = 0}
is identically satisfied. What use this form of the substitution serves will become clear in what follows.

\WSec{1}{69}{The invariance property of the Tschirnhausen transformation.}{The invariance property of the Tschirnhausen transformation.}
We now have to examine what effect a linear transformation of the function $f(x)$ has on the Tschirnhausen transformation.

We make the linear substitution
\Weq{e-1-69-1}{1}{x = \frac{\alpha \xi + \beta}{\gamma \xi + \delta}, \quad \alpha \delta - \beta \gamma = r,}
in $f(x)$, which gives us
\Weq{}{2}{\varphi(\xi) = (\gamma \xi + \delta)^n f\left(\frac{\alpha \xi + \beta}{\gamma \xi + \delta}\right),}
so that $\varphi(\xi)$ is an integral rational function of the $n^{\text{th}}$ degree and $\varphi(\xi) = 0$ is the equation $f(x) = 0$ transformed by \Go{\Here-e-1-69-1}{(1)}.

We now derive a function $\Phi(\tau, \xi)$ from $\varphi(\xi)$ in just the same way as we derived $F(t, x)$ from $f(x)$ \Go{\Here-s-1-68}{in the preceding section}, namely
\Weq{}{3}{\begin{aligned}
\Phi(\tau, \xi) &= \frac{\varphi(\tau)}{\tau - \xi} - \frac{1}{n} \varphi'(\tau)\\
&= \tau^{n-2} \Phi_0(\xi) + \tau^{n-3} \Phi_1(\xi) + \cdots + \tau \Phi_{n-3}(\xi) + \Phi_{n-2}(\xi),
\end{aligned}}
where $\tau$, like $t$, is a variable, and the functions $\Phi_0(\xi),\Br  \Phi_1(\xi) \ldots\Br  \Phi_{n-2}(\xi)$ are formed from $\xi$ and the coefficients
\NFolio{1}{213}of $\varphi(\xi)$ just as the corresponding functions $F_0(x), F_1(x) \cdots F_{n-2}(x)$ are formed from $x$ and the coefficients of $f(x)$.

If, on the other hand, we make the substitution
\Weq{}{4}{t = \frac{\alpha\tau+\beta}{\gamma\tau+\delta}}
in $F(t, x)$ at the same time as substitution \Go{\Here-e-1-69-1}{(1)}, we get
\Weq{e-1-69-5}{5}{(\gamma\tau+\delta)^n f(t) = \varphi(\tau),}
and
\Weq{e-1-69-6}{6}{(\gamma\xi+\delta)(\gamma\tau+\delta)(t-x) = r(\tau-\xi),}
and by differentiating \Go{\Here-e-1-69-5}{(5)}, most easily using the formula
\[\frac{dt}{d\tau} = \frac{r}{(\gamma\tau+\delta)^2},\]
we get
\Weq{e-1-69-7}{7}{r(\gamma\tau+\delta)^{n-1}\frac{1}{n}f'(t) = (\gamma\tau+\delta)\frac{1}{n}\varphi'(\tau) - \gamma\varphi(\tau).}

From \Go{\Here-e-1-69-5}{(5)}, \Go{\Here-e-1-69-6}{(6)}, and \Go{\Here-e-1-69-7}{(7)} it follows that
\[r(\gamma\tau+\delta)^{n-2}\frac{f(t)}{t-x} = \frac{\varphi(\tau)}{\tau-\xi}\frac{\gamma\xi+\delta}{\gamma\tau+\delta}\]
and
\[r(\gamma\tau+\delta)^{n-2}\frac{1}{n}f'(t) = -\frac{\gamma(\tau-\xi)\varphi(\tau)}{(\gamma\tau+\delta)(\tau-\xi)} + \frac{1}{n}\varphi'(\tau),\]
and subtracting the two formulas gives
\[r(\gamma\tau+\delta)^{n-2}\left(\frac{f(t)}{t-x} - \frac{1}{n}f'(t)\right) = \frac{\varphi(\tau)}{\tau-\xi} - \frac{1}{n}\varphi'(\tau),\]
hence
\Weq{}{8}{r(\gamma\tau+\delta)^{n-2}F(t, x) = \Phi(\tau, \xi),}
or, written out more fully,
\Weq{e-1-69-9}{9}{\tau^{n-2}\Phi_0 + \tau^{n-3}\Phi_1 + \cdots + \Phi_{n-2} = r[(\alpha\tau+\beta)^{n-2}F_0 +(\alpha\tau+\beta)^{n-3}(\gamma\tau+\delta)F_1 +\cdots+(\gamma\tau+\delta)^{n-2}F_{n-2}].}

Now, replacing the powers $t^k$ in $F(t, x)$ by arbitrary variables $t_k$, and likewise $\tau^k$ in $\Phi(\tau,\xi)$\Sic{1x52} by $\tau_k$, we set
\Weq{}{10}{\begin{aligned}
Y(t, x) &= t_{n-2}F_0 + t_{n-3}F_1 + \cdots + t_0 F_{n-2},\\
H(\tau, \xi) &= \tau_{n-2}\Phi_0 + \tau_{n-3}\Phi_1 + \cdots + \tau_0\Phi_{n-2},
\end{aligned}}
so that the substitutions of the Tschirnhausen transformation are
\Weq{}{11}{y = Y(t, x), \qquad \eta = H(\tau, \xi)}
[\Go{\Here-e-1-68-12}{\S~68, (12)}].

\NFolio{1}{214}Equation \Go{\Here-e-1-69-9}{(9)}, which is an identity in $\tau$, remains true if, after expanding the indicated powers on the right, we replace $\tau^k$ by $\tau_k$. It thus shows that the functions $Y(t, x)$, $H(\tau, \xi)$ satisfy the relation
\Weq{e-1-69-12}{12}{H(\tau, \xi) = r\, Y(t, x),}
if we make the $t$ depend on the $\tau$ as follows:

Set
\Weq{e-1-69-13}{13}{\begin{aligned}
t_{n-2} &= (\alpha\tau+\beta)^{n-2}\\
t_{n-3} &= (\alpha\tau+\beta)^{n-3}(\gamma\tau+\delta)\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
t_0 &= (\gamma\tau+\delta)^{n-2},
\end{aligned}}
and replace $\tau^k$ by $\tau_k$ \emph{after expanding the powers}.

Now let $z$ be an arbitrary variable, and before expanding the powers in \Go{\Here-e-1-69-13}{(13)}, multiply these equations in turn by
\[1, \quad -(n-2)z, \quad \frac{(n-2)(n-3)}{1\cdot 2}z^2, \cdots \pm z^{n-2}.\]
On the left we then get an integral rational function of $z$ of the $(n-2)^{\text{th}}$ degree,
\Weq{}{14}{\begin{aligned}
T(z) &= t_{n-2} - (n-2)t_{n-3}z\\
&\quad + \frac{(n-2)(n-3)}{1\cdot 2}t_{n-4}z^2 - \cdots \pm t_0 z^{n-2},
\end{aligned}}
while on the right the binomial theorem gives
\[[(\alpha\tau+\beta) - z(\gamma\tau+\delta)]^{n-2} = [\tau(\alpha-\gamma z) + (\beta-\delta z)]^{n-2}.\]
If we set
\Weq{}{15}{z = \frac{\alpha\zeta+\beta}{\gamma\zeta+\delta}, \qquad \zeta = \frac{\delta z-\beta}{-\gamma z+\alpha},}
this becomes
\[(\alpha-\gamma z)^{n-2}(\tau-\zeta)^{n-2} = \frac{r^{n-2}(\tau-\zeta)^{n-2}}{(\gamma\zeta+\delta)^{n-2}}.\]

If we use the binomial theorem to expand the power $(\tau-\zeta)^{n-2}$ in this expression and then replace $\tau^k$ by $\tau_k$, we get a transformation of the function $T(z)$. So we set
\[\begin{aligned}
\Theta(\zeta) &= \tau_{n-2} - (n-2)\tau_{n-3}\zeta\\
&\quad + \frac{(n-2)(n-3)}{1\cdot 2}\tau_{n-4}\zeta^2 -\cdots \pm \tau_0\zeta^{n-2}
\end{aligned}
\Sic{1x53}\]
and get the identity
\Weq{}{16}{\Folio{1}{215}(\gamma\zeta+\delta)^{n-2}\, T\!\left(\frac{\alpha\zeta+\beta}{\gamma\zeta+\delta}\right) = r^{n-2}\Theta(\zeta),}
where the relation between the coefficients $t$ and $\tau$ is expressed by the symbolic equations \Go{\Here-e-1-69-13}{(13)} and is thus the same as in the functions $Y$ and $H$.

\emph{Thus $r^{n-2}\Theta(\zeta)$ is the result of transforming the function $(\gamma\zeta+\delta)^{n-2}T(z)$ by the same linear substitution that takes $(\gamma\zeta+\delta)^n f(z)$ into $\varphi(\zeta)$.}

If we denote the coefficients of this transformed function, that is, the quantities $r^{n-2}\tau_k$, by $t'$, equation \Go{\Here-e-1-69-12}{(12)}, which is linear in $\tau$, gives
\Weq{e-1-69-17}{17}{H(t', \xi) = r^{n-1}Y(t, x).}

Now $Y(t, x)$ gives rise to $n$ functions when we substitute the $n$ roots of $f(x)$ for $x$. Every homogeneous rational symmetric function of these $n$ functions can be expressed rationally in terms of the coefficients of $f(x)$. So if we denote such a function by $K(t, a)$ and denote the coefficients of $\varphi(\xi)$ by $a'$, equation \Go{\Here-e-1-69-17}{(17)} gives
\Weq{}{18}{K(t', a') = r^{\nu(n-1)}K(t, a),}
where $\nu$ denotes the degree of the symmetric function. This proves Hermite's beautiful theorem:

\emph{The coefficients of the equation obtained by applying the Tschirnhausen transformation}
\[y = Y(t, x)\]
\emph{to $f(x) = 0$, and all symmetric functions of the $n$ values of $y$, are simultaneous invariants of the two functions}
\[f(z), \quad T(z).\]

\WSec{1}{70}{Further remarks on Hermite's theorem.}{Further remarks on Hermite’s theorem.}
We saw in the preceding section that if we set
\Weq{e-1-70-1}{1}{y = t_{n-2}F_0(x) + t_{n-3}F_1(x) \cdots + t_0 F_{n-2}(x),}
the symmetric functions of the $n$ values $y_1, y_2 \cdots y_n$ that we get from $y$ by substituting for $x$ the $n$ roots of
\NFolio{1}{216}$f(x) = 0$ are simultaneous invariants of two forms of the $n^{\text{th}}$ and $(n-2)^{\text{th}}$ degrees, $f(z)$, $T(z)$.

By \Go{\Here-e-1-70-1}{(1)}, such an integral rational homogeneous symmetric function of the $\nu^{\text{th}}$ order,
\[P(y_1, y_2 \cdots y_n),\]
is clearly a homogeneous function of the $\nu^{\text{th}}$ order in the variables $t$. It is likewise a homogeneous function of the $\nu^{\text{th}}$ order in the $a$, since expression \Go{\Here-e-1-70-1}{(1)} is linear in the $a$ it contains explicitly, and the symmetric functions of the $x$ depend only on the ratios $a_1 : a_0,\Br  a_2 : a_0,\Br  \ldots\Br  a_n : a_0$. But in expressing $P$ in terms of the $a$, a power of $a_0$ might remain in the denominator, and we still have to show that this does not happen.

If we set
\[a_0^{\lambda} P(y_1, \ldots y_n) = K(t, a)\]
and choose the power $a_0^{\lambda}$ so that $K(t, a)$ is an integral function of the $a$ but no longer vanishes for $a_0 = 0$, it will follow that $\lambda = 0$ if we can show that for $a_0 = 0$ all the $y$ retain finite values.

If we let $a_0$ become zero while keeping the other $a$ unchanged, one of the roots $x$ grows without bound, as we saw in \Go{\Here-s-1-40}{\S~40}. But the corresponding $y$ nevertheless remains finite, as we can see from the equation \Go{\Here-e-1-68-11}{\S~68, (11)}, which is an identity in $t$:
\Weq{}{2}{\frac{f(t)}{t-x} - \frac{1}{n}f'(t) = t^{n-2}F_0(x) + t^{n-3}F_1(x) + \cdots + F_{n-2}(x).}
It shows that when $a_0 = 0$ and $x$ becomes infinite, the functions
\[F_0(x), \quad F_1(x) \cdots F_{n-2}(x)\]
become equal to the coefficients of $-\dfrac{1}{n}f'(t)$, that is, to
\[-\frac{n-1}{n}a_1, \quad -\frac{n-2}{n}a_2 \ldots, \quad -\frac{1}{n}a_{n-1}.
\Sic{1x54}\]
So the $y$ too remain finite, and $P(y_1, y_2 \cdots y_n)$ is an \emph{integral rational invariant} of degree $\nu$ both in the $t$ and in the $a$.

So if we take the equation for $y$ in the form
\Weq{e-1-70-3}{3}{y^n + P_2 y^{n-2} + P_3 y^{n-3} + \cdots + P_n = 0,}
then $P_{\nu}$ is such an invariant of the $\nu^{\text{th}}$ degree.

\NFolio{1}{217}The discriminant $\Delta$ of equation \Go{\Here-e-1-70-3}{(3)}, that is, the square of the product of differences
\Weq{}{4}{\begin{gathered} \Pi = (y_1 - y_2)(y_1 - y_3)\cdots \\ (y_2-y_3)\cdots, \end{gathered}}
is also an invariant of degree $n(n-1)$. To see more clearly how this quantity is formed, recall that we get $y$ by replacing $t^k$ with $t_k$ in
\[\frac{f(t)}{t-x} - \frac{1}{n}f'(t).\]
So we get $y_1-y_2$ from the formula
\Weq{}{5}{y_1-y_2 = (x_1-x_2)\frac{f(t)}{(t-x_1)(t-x_2)},}
by making the same replacement.

The quotient
\[\frac{f(t)}{(t-x_i)(t-x_k)}\]
is an integral rational function of $t$ of degree $n-2$. If we replace $t^k$ in it by $t_k$, let the resulting expression be denoted by $t_{i,k}$. We then have
\Weq{e-1-70-6}{6}{y_i - y_k = (x_i-x_k)t_{i,k}.}

So if we set
\Weq{e-1-70-7}{7}{\begin{gathered} a_0^{n-1}\Theta = t_{1,2}t_{1,3}\ldots t_{1,n} \\ t_{2,3}\ldots t_{2,n} \\ t_{n-1,n}, \end{gathered}}
then $\Theta$ is a homogeneous integral function of degree $\frac{1}{2}n(n-1)$ in the $t$; and as a symmetric function of the $x$ it can also be expressed rationally in terms of the coefficients $a$.

But if $D$ denotes the discriminant of $f(x)$, as in \Go{\Here-e-1-46-3}{\S~46, (3)}, it follows from \Go{\Here-e-1-70-6}{(6)} that
\Weq{e-1-70-8}{8}{\Delta = D\Theta^2,}
from which we conclude that $\Theta$ is an invariant \emph{that no longer contains the denominator $a_0$}. In the coefficients $a$, $\Delta$ has degree $n(n-1)$, while by \Go{\Here-s-1-46}{\S~46}, $D$ has degree $2n-2$; hence $\Theta$ has degree $\frac{1}{2}(n-1)(n-2)$ in the coefficients $a$.

\NFolio{1}{218}$\Theta$ is what is called a decomposable form of the $\frac{1}{2}n(n-1)^{\text{th}}$ degree in the variables $t$: by \Go{\Here-e-1-70-7}{(7)} it can be decomposed entirely into linear factors, though these are not rational in the $a$.

We already pointed out in \Go{\Here-s-1-52}{\S~52} that in the Tschirnhausen transformation $x$ too can be expressed rationally in terms of $y$; and the same holds for every rational function of $x$.

If we consider any such function $\varphi(x)$, which may also contain the coefficients $a$ and $t$ but is always assumed to be integral and homogeneous in both kinds of variables, we can set
\Weq{e-1-70-9}{9}{\varphi(x) = C_0 + C_1y + C_2y^2 + \cdots + C_{n-1}y^{n-1},}
where the $C_0, C_1, \ldots C_{n-1}$ can be expressed rationally in terms of $a$ and $t$.

If we write equation \Go{\Here-e-1-70-9}{(9)} for $x=x_1,x_2\ldots x_n$, $y=y_1,y_2,\ldots y_n$, we get a system of linear equations for finding the $C$, with determinant
\Weq{e-1-70-10}{10}{\begin{vmatrix} 1, & y_1, & y_1^2 & \ldots & y_1^{n-1} \\ 1, & y_2, & y_2^2 & \ldots & y_2^{n-1} \\ \cdot & \cdot & \cdot & \cdot & \cdot \\ 1, & y_n, & y_n^2 & \ldots & y_n^{n-1} \end{vmatrix},}
which is therefore equal to $\Theta\sqrt{D}$. The numerator of the expression for $C_\nu$ comes from determinant \Go{\Here-e-1-70-10}{(10)} by replacing the entries in the $(\nu+1)^{\text{th}}$ column by $\varphi(x_1),\Br  \varphi(x_2)\ldots\Br \varphi(x_n)$. Consequently, if we express everything in terms of the $x_i$, the numerator has the factor $\sqrt{D}$ (since it vanishes when two $x_i$ become equal).

So we can set
\[\Theta C_\nu = Q_\nu,\]
where $Q_\nu$ is an integral rational function of the $t$ and the $a$ that can at most still contain a power of $a_0$ in the denominator. We then get
\Weq{}{11}{\Theta\varphi(x) = Q_0 + Q_1y + Q_2y^2 + \cdots + Q_{n-1}y^{n-1}.}

The coefficients $Q_\nu$ are not invariants, however, and in most cases they are hard to calculate.

\NextFolio{1}{219}\WSec{1}{71}{Transformation of the cubic equation.}{Transformation of the cubic equation.}
Hermite's theorem (\Go{\Here-s-1-69}{\S~69}) is enough to carry out the transformation of the cubic equation without further calculation.

For this, if we use homogeneous variables $z_1, z_2$, we have to form simultaneous invariants of the cubic form
\Weq{}{1}{f(z_1,z_2) = a_0z_1^3 + a_1z_1^2z_2 + a_2z_1z_2^2 + a_3z_2^3}
and the linear form
\Weq{}{2}{T = -t_0z_1 + t_1z_2.}
But if we apply the linear substitution
\Weq{e-1-71-3}{3}{\begin{gathered} z_1 = \alpha z_1' + \beta z_2' \\ z_2 = \gamma z_1' + \delta z_2' \end{gathered}}
to $T$, we get
\[-t_0z_1 + t_1z_2 = -t_0'z_1' + t_1'z_2'\]
if
\[\begin{gathered} t_0' = +t_0\alpha - t_1\gamma, \\ t_1' = -t_0\beta + t_1\delta, \end{gathered}\]
or
\Weq{}{4}{\begin{gathered} rt_1 = \alpha t_1' + \beta t_0' \\ rt_0 = \gamma t_1' + \delta t_0'. \end{gathered}}

But this substitution comes from \Go{\Here-e-1-71-3}{(3)} if we replace $z_1, z_2, z_1', z_2'$ by $rt_1, rt_0, t_1', t_0'$. Now if $I(a,t_1,t_0)$ is a simultaneous invariant of $f$ and $T$, homogeneous of the $\nu^{\text{th}}$ degree in $t_0, t_1$ and of weight $\lambda$, so that
\[I(a',t_1',t_0') = r^\lambda I(a,t_1,t_0),\]
this interchange gives
\[I(a',z_1',z_2') = r^{\lambda-\nu}I(a,z_1,z_2);\]
that is, $I(a,z_1,z_2)$ is a covariant of $f$.

\emph{So we get all simultaneous invariants of $f$ and $T$ from the covariants of $f$ by replacing $z_1, z_2$ in them by $t_1, t_0$.}

But we have already worked out all the covariants of $f$ in \Go{\Here-s-1-62}{\S\S~62} and 63.

This makes it easy to form the cubic equation for $y$ that follows from the substitution of \Go{\Here-e-1-68-12}{\S~68, (12)},
\Weq{}{5}{\Folio{1}{220}y = t_1\Bigl(a_0x + \frac{a_1}{3}\Bigr) + t_0\Bigl(a_0x^2 + a_1x + \frac{2a_2}{3}\Bigr).}
If we write the equation in the form
\[y^3 + P_2y + P_3 = 0,\]
then $P_2, P_3$ are covariants of $f$, the former of the second order and the latter of the third, both in $t$ and in $a$.

Now since $P_2$ and $P_3$ are covariants of the cubic form, by \Go{\Here-s-1-62}{\S\S~62} and 63 they can differ from the two functions defined there,
\[H(t_1,t_0), \qquad Q(t_1,t_0),\]
only by constant, that is, numerical factors. We can find these constant factors by making any particular choice.

For example, we can take
\[t_1 = 1, \quad t_0 = 0, \quad a_0 = 1, \quad a_1 = 0;\]
then $y=x$, so
\[P_2 = a_2, \qquad P_3 = a_3.\]

On the other hand, formulas \Go{\Here-e-1-62-2}{(2)}, \Go{\Here-e-1-62-3}{(3)}, \Go{\Here-e-1-62-7}{(7) of \S~62} give, for this choice,
\[H(1,0) = 3a_2, \qquad Q(1,0) = 27a_3,\]
from which we conclude in general that
\[P_2 = \frac{1}{3}H(t_1,t_0), \qquad P_3 = \frac{1}{27}Q(t_1,t_0).\]
So we get the cubic equation for $y$:
\Weq{e-1-71-6}{6}{y^3 + \frac{1}{3}H(t_1,t_0)y + \frac{1}{27}Q(t_1,t_0) = 0.}

The discriminant $\Delta$ of this cubic equation is
\[\Delta = -\frac{1}{27}(4H^3 + Q^2),\]
so that using the relation \Go{\Here-e-1-62-12}{\S~62, (12)},
\Weq{e-1-71-7}{7}{4H^3 + Q^2 + 27Df^2 = 0,}
we have
\Weq{}{8}{\Delta = Df(t_1,t_0)^2,}
where $D$ is the discriminant of the given cubic equation, in agreement with the general results \Go{\Here-s-1-70}{of the preceding section}.

If we want to base the solution of the cubic equation on this, we must first follow the directions of the preceding section and express $x$ rationally in terms of $y$. We set
\Weq{e-1-71-9}{9}{a_0f(t_1,t_0)x = Q_0 + Q_1y + Q_2y^2.}

\NFolio{1}{221}The coefficients $Q$ are easy to calculate if we write this equation for $x_1$, $x_2$, $x_3$ and the corresponding $y_1$, $y_2$, $y_3$.

We shall give a few indications of how the calculation goes. It requires only expressing symmetric functions of the roots of a cubic equation in terms of the coefficients, following the directions in the fourth chapter (\Go{\Here-s-1-42}{\S\S~42} and 45). First, if we take the sum of the three equations \Go{\Here-e-1-71-9}{(9)}, then by \Go{\Here-e-1-71-6}{(6)} we get
\[3 Q_0 = \frac{2}{3} H(t_1, t_0) Q_2 - a_1 f(t_1, t_0),\]
so that only $Q_1$ and $Q_2$ remain to be calculated. We find them by multiplying equation \Go{\Here-e-1-71-9}{(9)} for $x = x_1$ once by
\[y_2 - y_3 = a_0 (x_2 - x_3) (t_1 - t_0 x_1)\]
and once by
\[y_2^2 - y_3^2 = -a_0 (x_2 - x_3) y_1 (t_1 - t_0 x_1),\]
and in each case adding the three analogous equations formed by cyclic interchange of the indices 1, 2, 3.

We then need only the two formulas
\[a_0^2 \sum x_1^2 (x_2 - x_3) = -\sqrt{D}\]
and
\[a_0^3 \sum x_1^3 (x_2 - x_3) = a_1 \sqrt{D},\]
and in this way we find
\[Q_0 = \frac{-a_1}{3} f(t_1, t_0) - \frac{2}{9}t_0H(t_1, t_0),
\Sic{1x55}\]
\[\Tight Q_1 = a_0 t_1^2 + \frac{2}{3} a_1 t_0 t_1 + \frac{1}{3} a_2 t_0^2,\]
\[\Tight Q_2 = -t_0.\]

If for simplicity we set $t_1 = t$, $t_0 = 1$, thus passing to inhomogeneous expressions, we get
\Weq{e-1-71-10}{10}{(3 a_0 x + a_1) f(t) = -\frac{2}{3} H(t) + y f'(t) - 3 y^2,}
while the equation for $y$ is
\Weq{e-1-71-11}{11}{y^3 + \frac{1}{3} H(t) y + \frac{1}{27} Q(t) = 0,}
with $H(t)$, $Q(t)$ standing for $H(t, 1)$, $Q(t, 1)$.

To solve the cubic equation, we now find $t$ from the quadratic equation
\[H(t) = 0.\]

\NFolio{1}{222}For the moment let us write for short
\Weq{}{12}{\varrho = \sqrt{-3 D}.}
Then from \Go{\Here-e-1-71-7}{(7)} it follows that
\Weq{e-1-71-13}{13}{Q = 3 \varrho f(t),}
and from \Go{\Here-e-1-71-11}{(11)} that
\Weq{e-1-71-14}{14}{y = -\frac{1}{3} \sqrt[3]{3 \varrho f(t)},}
while expression \Go{\Here-e-1-71-10}{(10)} gives
\Weq{e-1-71-15}{15}{(3 a_0 x + a_1) f(t) = y f'(t) - 3 y^2.}

To show that this result agrees with Cardano's formula, we return to \Go{\Here-s-1-62}{\S~62} and set $x = t$, $y = 1$ in the formulas there.

By \Go{\Here-e-1-71-13}{(13)} we have, from \Go{\Here-e-1-62-11}{\S~62, (11)}, \Go{\Here-e-1-62-13}{(13)},
\[\eta = 0, \quad \xi = -h \varrho,\]
and from \Go{\Here-e-1-62-10}{\S~62, (10)},
\[f(t) = \xi^3, \quad f'(t) = 3 \xi^2 \xi',\]
where, by \Go{\Here-e-1-62-13}{\S~62, (13)}, $\xi' = h A_0$ is the derivative of $\xi$ with respect to $t$, so that
\[f(t) = -h^3 \varrho^3, \quad f'(t) = 3 h^3 A_0 \varrho^2.\]
It then follows from \Go{\Here-e-1-71-14}{(14)} that
\[y = \frac{h \varrho \sqrt[3]{3 \varrho}}{3}\]
and from \Go{\Here-e-1-71-15}{(15)} that
\[3 a_0 x + a_1 = -h A_0 \sqrt[3]{3 \varrho} + \frac{1}{h \sqrt[3]{3 \varrho}},
\Sic{1x57}\]
or, by \Go{\Here-e-1-62-14}{\S~62, (14)}, \Go{\Here-e-1-62-15}{(15)},
\Weq{e-1-71-16}{16}{3 a_0 x + a_1 = A_0 (k - h) \sqrt[3]{3 \varrho},}
where by \Go{\Here-e-1-62-15}{\S~62, (15)},
\[h A_0 \sqrt[3]{3 \varrho} = \sqrt[3]{\frac{+q_0 + 3 \varrho a_0}{2}}
\Sic{1x56}\]
and
\[k A_0 \sqrt[3]{3 \varrho} = \sqrt[3]{\frac{-q_0 + 3 \varrho a_0}{2}}.\]

If we assume $a_0 = 1$, $a_1 = 0$, then \Go{\Here-e-1-71-16}{(16)} gives Cardano's formula (\Go{\Here-s-1-35}{\S~35}):
\Weq{}{17}{x = \sqrt[3]{\frac{-a_3}{2} + \sqrt{\frac{a_2^3}{27} + \frac{a_3^2}{4}}} + \sqrt[3]{\frac{-a_3}{2} - \sqrt{\frac{a_2^3}{27} + \frac{a_3^2}{4}}}.}

\NextFolio{1}{223}\WSec{1}{72}{Carrying out the transformation in general.}{Carrying out the transformation in general.}
We can go a substantial step further in carrying out the Tschirnhausen transformation in Hermite's form for the general case.

First we consider the general substitution \Go{\Here-e-1-68-5}{\S~68, (5)},
\Weq{e-1-72-1}{1}{y = t_{n-1} f_0 + t_{n-2} f_1 + t_{n-3} f_2 + \cdots + t_0 f_{n-1},}
from which we get the more special form \Go{\Here-e-1-68-12}{\S~68 (12)} if we impose on the variables $t$ the single linear condition
\Weq{}{2}{S(y) = n a_0 t_{n-1} + (n-1) a_1 t_{n-2} + \cdots + a_{n-1} t_0 = 0,}
but for the moment we shall not impose it.

In terms of the functions $f_0, f_1, f_2 \ldots f_{n-1}$ we can, by \Go{\Here-e-1-68-4}{\S~68, (4)}, express all powers of $x$, and hence all rational functions of $x$, \emph{linearly} and homogeneously.

If we can find this representation for the different powers of $y$, then by eliminating the $f_i$ we can form the equation of the $n^{\text{th}}$ degree for $y$.

But we can reach the same goal still more simply by expressing the $n$ products $y f_s$ linearly in terms of the $f$. For if we have the equations
\Weq{e-1-72-3}{3}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + E_{2,s} f_2 + \cdots + E_{n-1,s} f_{n-1},}
\[\Tight s = 0, 1, 2 \ldots n-1,\]
then eliminating $f_0, f_1 \ldots f_{n-1}$ from system \Go{\Here-e-1-72-3}{(3)} gives
\Weq{e-1-72-4}{4}{E =
\begin{vmatrix}
E_{0,0} - y, & E_{1,0}, & E_{2,0} & \cdots & E_{n-1,0} \\
E_{0,1}, & E_{1,1} - y, & E_{2,1} & \cdots & E_{n-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
E_{0,n-1}, & E_{1,n-1}, & E_{2,n-1} & \cdots & E_{n-1,n-1} - y
\end{vmatrix}
= 0,}
an equation of the $n^{\text{th}}$ degree for $y$, which is the transformed equation we were looking for. It all comes down, then, to finding the coefficients $E_{r,s}$, which by \Go{\Here-e-1-72-1}{(1)} are certainly linear functions of the variables $t$. In particular,
\Weq{}{5}{E_{0,0} = a_0 t_{n-1}, \quad E_{1,0} = a_0 t_{n-2}, \quad \ldots \quad E_{n-1,0} = a_0 t_0.}

To calculate the other $E$, note that by definition \Go{\Here-e-1-68-4}{\S~68, (4)}, the functions $f$ satisfy the following relations:
\Weq{e-1-72-6}{6}{\Folio{1}{224}\begin{aligned}
x f_0 &= f_1 - a_1 \\
x f_1 &= f_2 - a_2 \\
&\cdots\cdots\cdots\cdots \\
x f_{n-2} &= f_{n-1} - a_{n-1} \\
x f_{n-1} &= -a_n,
\end{aligned}}
the last of which is a consequence of the equation $f(x) = 0$.

If we now continue the sequence of variables $t_0, t_1 \ldots t_{n-1}$ by defining the new variables $t_n, t_{n+1}, t_{n+2} \ldots$ by the following equations,
\Weq{e-1-72-7}{7}{\begin{aligned}
a_0 t_n &+ a_1 t_{n-1} + a_2 t_{n-2} + \cdots + a_n t_0 = 0, \\
a_0 t_{n+1} &+ a_1 t_n + a_2 t_{n-1} + \cdots + a_n t_1 = 0, \\
a_0 t_{n+2} &+ a_1 t_{n+1} + a_2 t_n + \cdots + a_n t_2 = 0, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{aligned}}
then multiplying equations \Go{\Here-e-1-72-6}{(6)} in turn by $t_{n-1}, t_{n-2} \ldots t_0$ and adding gives
\[x y = t_n f_0 + t_{n-1} f_1 + \cdots + t_1 f_{n-1},\]
and multiplying \Go{\Here-e-1-72-6}{(6)} in the same way by $t_n, t_{n-1} \ldots t_1$ gives
\[x^2 y = t_{n+1} f_0 + t_n f_1 + \cdots + t_2 f_{n-1}.\]

This gives the following system:
\Weq{}{8}{\begin{aligned}
y &= t_{n-1} f_0 + t_{n-2} f_1 + \cdots + t_0 f_{n-1} \\
x y &= t_n f_0 + t_{n-1} f_1 + \cdots + t_1 f_{n-1} \\
x^2 y &= t_{n+1} f_0 + t_n f_1 + \cdots + t_2 f_{n-1} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x^s y &= t_{n+s-1} f_0 + t_{n+s-2} f_1 + \cdots + t_s f_{n-1}.
\end{aligned}}
If we now multiply these equations in turn by $a_s, a_{s-1} \ldots a_0$ and add, we get the expression we sought,
\[y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1},\]
where by \Go{\Here-e-1-72-7}{(7)},
\Weq{e-1-72-9}{9}{\begin{aligned}
E_{0,s} &= a_0 t_{n+s-1} + a_1 t_{n+s-2} + \cdots + a_s t_{n-1} \\
&= -a_{s+1} t_{n-2} \cdots - a_n t_{s-1} \\
E_{1,s} &= a_0 t_{n+s-2} + a_1 t_{n+s-3} + \cdots + a_s t_{n-2} \\
&= -a_{s+1} t_{n-3} \cdots - a_n t_{s-2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
E_{s-1,s} &= a_0 t_n + a_1 t_{n-1} + \cdots + a_s t_{n-s} \\
&= -a_{s+1} t_{n-s-1} \cdots - a_n t_0 \\
E_{s,s} &= a_0 t_{n-1} + a_1 t_{n-2} + \cdots + a_s t_{n-s-1} \\
E_{s+1,s} &= a_0 t_{n-2} + a_1 t_{n-3} + \cdots + a_s t_{n-s-2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
E_{n-1,s} &= a_0 t_s + a_1 t_{s-1} + \cdots + a_s t_0.
\end{aligned}}

\NFolio{1}{225}We have only to add that the extra variables $t_n, t_{n+1} \ldots$ that we introduced have already been eliminated again in the second expressions for $E_{0,s}, E_{1,s} \ldots E_{s-1,s}$, and that the variable $t_{n-1}$ occurs only in $E_{s,s}$.

\WSec{1}{73}{The Bezoutiant.}{The Bezoutiant.}
On expansion, equation \Go{\Here-e-1-72-4}{(4) of the preceding section} takes the form
\[y^n + P_1 y^{n-1} + P_2 y^{n-2} + \cdots + P_n = 0,\]
or, if we choose $t_{n-1}$ so that $S(y) = 0$,
\Weq{}{1}{y^n + P_2 y^{n-2} + \cdots + P_n = 0.}
In the latter case
\[- 2 P_2 = S(y^2)\]
is a function of the second degree in the $t$ and in the $a$. This function is particularly important in many applications, and Sylvester gave it the name Bezoutiant of the function $f(x)$, in honor of the French mathematician \emph{Bézout}, who gave the first correct treatments of elimination as early as the previous century.

We can calculate this function fairly easily from the formulas of the preceding section. First, alongside the variables $t_{n-1}, t_{n-2} \ldots t_0$, we introduce a second system of variables independent of them, $\tau_{n-1},\Br  \tau_{n-2} \ldots \tau_0$, and set
\Weq{}{2}{\begin{aligned}
y &= t_{n-1} f_0 + t_{n-2} f_1 + \cdots + t_0 f_{n-1} \\
z &= \tau_{n-1} f_0 + \tau_{n-2} f_1 + \cdots + \tau_0 f_{n-1}.
\end{aligned}}

Instead of forming $S(y^2)$ straight away, we first calculate $S(yz)$, from which we then get $S(y^2)$ by setting the $\tau$ equal to the $t$.

If we multiply formula \Go{\Here-e-1-72-3}{(3) of the preceding section},
\Weq{e-1-73-3}{3}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1},}
by $\tau_{n-s-1}$ and then sum over $s$ from $0$ to $n-1$, we find
\Weq{e-1-73-4}{4}{\begin{aligned}
y z = {} & f_0 \sum\limits_{0,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + f_1 \sum\limits_{0,\,n-1}^{s} E_{1,s} \tau_{n-s-1} + \cdots + f_{n-1} \sum\limits_{0,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1}.
\end{aligned}}

\NFolio{1}{226}Now by \Go{\Here-e-1-68-6}{\S~68, (6)}, we have
\[S f_0 = n a_0, \quad S f_1 = (n-1) a_1, \ldots S f_{n-1} = a_{n-1},\]
so that we get
\[\begin{aligned}
S(y z) = {} & n a_0 \sum\limits_{0,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + (n-1) a_1 \sum\limits_{0,\,n-1}^{s} E_{1,s} \tau_{n-s-1} \\
& \cdots\cdots\cdots\cdots \\
& + a_{n-1} \sum\limits_{0,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1}.
\end{aligned}\]

Now the coefficient of $\tau_{n-1}$ in this expression is
\[n a_0 E_{0,0} + (n-1) a_1 E_{1,0} + \cdots + a_{n-1} E_{n-1,0},\]
and hence by \Go{\Here-e-1-73-3}{(3)}
\[= a_0 S(y).\]

Now since $S(z)$ begins with the term $n a_0 \tau_{n-1}$, the difference
\Weq{}{5}{S(y z) - \frac{1}{n} S(y) S(z)}
contains no term multiplied by $\tau_{n-1}$. Moreover, this expression is symmetric in $t$ and $\tau$, so it does not contain $t_{n-1}$ either, and to form it we can simply take $t_{n-1}$ and $\tau_{n-1} = 0$.

We now set
\[S(y) = n a_0 t_{n-1} + \varphi(t),\]
where
\Weq{}{6}{\varphi(t) = (n-1) a_1 t_{n-2} + (n-2) a_2 t_{n-3} + \cdots + a_{n-1} t_0.}

Then we have
\Weq{e-1-73-7}{7}{\begin{aligned}
S(y z) - \frac{1}{n} S(y) S(z) = {} & n a_0 \sum\limits_{1,\,n-1}^{s} E_{0,s} \tau_{n-s-1} \\
& + (n-1) a_1 \sum\limits_{1,\,n-1}^{s} E_{1,s} \tau_{n-s-1} \\
& \cdots\cdots\cdots\cdots \\
& + a_{n-1} \sum\limits_{1,\,n-1}^{s} E_{n-1,s} \tau_{n-s-1} - \frac{1}{n} \varphi(t) \varphi(\tau),
\end{aligned}}
but we must keep in mind that $t_{n-1} = 0$ is to be assumed, so we set
\[E_{s,s} = a_1 t_{n-2} + \cdots + a_s t_{n-s-1},\]
while the other $E$ are given by formulas \Go{\Here-e-1-72-9}{(9) of the preceding section}.

\NFolio{1}{227}The expression on the right-hand side of \Go{\Here-e-1-73-7}{(7)} is a \emph{bilinear} function of the $t$ and $\tau$. Let its expansion have the form
\[\sum\limits_{0,\,n-2}^{h} \sum\limits_{0,\,n-2}^{k} B_{h,k} t_h \tau_k,\]
with the condition $B_{i,k} = B_{k,i}$. We then get the \Example{12}\emph{Bezoutiant} by setting $\tau = t$, that is,
\Weq{}{8}{B = \sum\limits_{0,\,n-2}^{h,k} B_{h,k} t_h t_k,}
where the coefficients $B_{i,k}$ are quadratic functions of the $a$; and from \Go{\Here-e-1-73-7}{(7)} we have
\Weq{e-1-73-9}{9}{S(y z) - \frac{1}{n} S(y) S(z) = \sum\limits_{0,\,n-2}^{h,k} B_{h,k} t_h \tau_k,}
and
\Weq{e-1-73-10}{10}{S(y^2) = \frac{1}{n} [S(y)]^2 + B.}

By formula \Go{\Here-e-1-68-8}{(8) of \S~68} we have
\[\begin{aligned}
y - \frac{1}{n} S(y) &= t_{n-2} F_0 + t_{n-3} F_1 + \cdots + t_0 F_{n-2} \\
z - \frac{1}{n} S(z) &= \tau_{n-2} F_0 + \tau_{n-3} F_1 + \cdots + \tau_0 F_{n-2},
\end{aligned}\]
and multiplying the two equations gives
\[y z - \frac{1}{n} [y S(z) + z S(y)] + \frac{1}{n^2} S(y) S(z)
= \sum\limits_{0,\,n-2}^{h,k} \tau_h t_k F_{n-h-2} F_{n-k-2}.\]

If we sum this formula over all the roots $x$, that is, take the sum denoted by $S$, it follows that
\[S(y z) - \frac{1}{n} S(y) S(z) = \sum\limits^{h,k} \tau_h t_k S(F_{n-h-2} F_{n-k-2}),\]
and comparison with \Go{\Here-e-1-73-9}{(9)} gives
\Weq{e-1-73-11}{11}{B_{h,k} = S(F_{n-h-2} F_{n-k-2}).}

We denote the determinant of the function $B$ by $\Delta$, so we set
\[\Delta = \sum \pm B_{0,0} B_{1,1} \ldots B_{n-2,\,n-2}.\]

But by the theorem on multiplication of determinants, and using the formulas
\[S F_0 = 0, \quad S F_1 = 0, \ldots S F_{n-2} = 0,\]
if we set
\[\Folio{1}{228}\Phi =
\begin{vmatrix}
1, & F_0(x_1), & F_1(x_1) & \ldots & F_{n-2}(x_1) \\
1, & F_0(x_2), & F_1(x_2) & \ldots & F_{n-2}(x_2) \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots} \\
1, & F_0(x_n), & F_1(x_n) & \ldots & F_{n-2}(x_n)
\end{vmatrix},\]
then by \Go{\Here-e-1-73-11}{(11)} we have
\Weq{e-1-73-12}{12}{\Phi^2 = n \Delta.}

Now if we look at expressions \Go{\Here-e-1-68-9}{(9) in \S~68} for the functions $F_0, F_1 \ldots F_{n-2}$, the theorem that a column multiplied by an arbitrary factor may be added to another column (\Go{\Here-s-1-22}{\S~22}, VII) readily gives for $\Phi$ the expression
\[a_0^{n-1}
\begin{vmatrix}
1, & x_1, & x_1^2 & \ldots & x_1^{n-1} \\
1, & x_2, & x_2^2 & \ldots & x_2^{n-1} \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots} \\
1, & x_n, & x_n^2 & \ldots & x_n^{n-1}
\end{vmatrix},\]
whose square is the discriminant of $f(x)$ by \Go{\Here-s-1-46}{\S~46}. Thus \Go{\Here-e-1-73-12}{(12)} gives us the important theorem:

\emph{The determinant of the Bezoutiant of $f(x)$ is one $n^{\text{th}}$ of the discriminant of $f(x)$.}

With our formulas the Bezoutiant is no longer at all difficult to calculate, and the calculation is fairly simple.

For $n = 3$ we get the result already apparent from the formulas of \Go{\Here-s-1-71}{\S~71}:
\Weq{e-1-73-13}{13}{B = - \frac{2}{3} H(t_1, t_0).}

To illustrate what precedes, we shall give the full system of formulas for calculating the Bezoutiant of the biquadratic form, leaving the slightly longer calculation for the form of the fifth degree to the reader.

For the form of the fourth degree
\[f(x) = a_0 x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4,\]
formulas \Go{\Here-e-1-73-7}{(7)} and \Go{\Here-e-1-72-9}{\S~72, (9)} give
\[
\begin{array}{rcl|r}
E_{0,1} &=& -a_2 t_2 - a_3 t_1 - a_4 t_0 & 4 a_0 \tau_2 \\
E_{1,1} &=& a_1 t_2 & 3 a_1 \tau_2 \\
E_{2,1} &=& a_0 t_2 + a_1 t_1 & 2 a_2 \tau_2 \\
E_{3,1} &=& a_0 t_1 + a_1 t_0 & a_3 \tau_2 \\
\hline
\end{array}\]
and
\[\Folio{1}{229}\begin{array}{rcl|r}
E_{0,2} &=& - a_3\,t_2 - a_4\,t_1 & 4\,a_0\,\tau_1 \\
E_{1,2} &=& - a_3\,t_1 - a_4\,t_0 & 3\,a_1\,\tau_1 \\
E_{2,2} &=& a_1\,t_2 + a_2\,t_1 & 2\,a_2\,\tau_1 \\
E_{3,2} &=& a_0\,t_2 + a_1\,t_1 + a_2\,t_0 & a_3\,\tau_1 \\
\hline
E_{0,3} &=& - a_4\,t_2 & 4\,a_0\,\tau_0 \\
E_{1,3} &=& - a_4\,t_1 & 3\,a_1\,\tau_0 \\
E_{2,3} &=& - a_4\,t_0 & 2\,a_2\,\tau_0 \\
E_{3,3} &=& a_1\,t_2 + a_2\,t_1 + a_3\,t_0 & a_3\,\tau_0.
\end{array}\]

Multiply these expressions by the factors placed to their right and add them; then add
\[\begin{array}{r}
-\dfrac{1}{4}\,\varphi(t)\,\varphi(\tau) \\[1ex]
= -\dfrac{1}{4}\cdot (3\,a_1\,t_2 + 2\,a_2\,t_1 + a_3\,t_0)\,(3\,a_1\,\tau_2 + 2\,a_2\,\tau_1 + a_3\,\tau_0)
\end{array}\]
and pick out the coefficients of $\tau_h t_k$. This gives
\Weq{e-1-73-14}{14}{\begin{array}{rl@{\qquad}rl}
B_{2,2} &= -\dfrac{1}{4}(8\,a_0\,a_2 - 3\,a_1^2), & B_{0,1} &= -\dfrac{1}{2}\;(6\,a_1\,a_4 - a_2\,a_3) \\[1.5ex]
B_{1,1} &= -4\,a_0\,a_4 - 2\,a_1\,a_3 + a_2^2, & B_{1,2} &= -\dfrac{1}{2}\;(6\,a_0\,a_3 - a_1\,a_2) \\[1.5ex]
B_{0,0} &= -\dfrac{1}{4}(8\,a_2\,a_4 - 3\,a_3^2), & B_{0,2} &= -\dfrac{1}{4}(16\,a_0\,a_4 - a_1\,a_3).
\end{array}}

We can proceed in the same way for a form of the fifth degree, and we find the following expressions for the coefficients of the Bezoutiant:
\[\begin{array}{rcl@{\qquad}rcl}
5\,B_{0,0} &=& 4\,a_4^2 - 10\,a_3\,a_5 \\
5\,B_{1,1} &=& 6\,a_3^2 - 10\,a_2\,a_4 - 20\,a_1\,a_5 \\
5\,B_{2,2} &=& 6\,a_2^2 - 10\,a_1\,a_3 - 20\,a_0\,a_4 \\
5\,B_{3,3} &=& 4\,a_1^2 - 10\,a_0\,a_2, \\
\end{array}\]
\[\Tight \begin{array}{rcl}
5\,B_{0,1} &=& 3\,a_3\,a_4 - 15\,a_2\,a_5 \\
5\,B_{0,2} &=& 2\,a_2\,a_4 - 20\,a_1\,a_5 \\
5\,B_{0,3} &=& a_1\,a_4 - 25\,a_0\,a_5 \\
5\,B_{1,2} &=& 4\,a_2\,a_3 - 15\,a_1\,a_4 - 25\,a_0\,a_5 \\
5\,B_{1,3} &=& 2\,a_1\,a_3 - 20\,a_0\,a_4 \\
5\,B_{2,3} &=& 3\,a_1\,a_2 - 15\,a_0\,a_3.
\end{array}\]

\NextFolio{1}{230}\WSec{1}{74}{Transformation of the equation of the fifth degree.}{Transformation of the equation of the fifth degree.}
We shall now apply these results to carry out the transformation of the equation of the fifth degree that we sketched in \Go{\Here-s-1-54}{\S~54}.

There are infinitely many ways to choose a system of values $t_0, t_1, t_2, t_3$ for which the Bezoutiant $B$ vanishes; in general this requires solving a quadratic equation. For example, we can set
\[t_2 = 0, \quad t_3 = 0\]
and find the ratio $t_0 : t_1$ from the quadratic equation
\[B_{0,0}\,t_0^2 + 2\,B_{0,1}\,t_0\,t_1 + B_{1,1}\,t_1^2 = 0\,.\]
These values of $t$ then contain the square root
\[\sqrt{B_{0,1}^2 - B_{0,0}\,B_{1,1}}\,.\]
But we can make other choices instead and get one square root or another. There is something arbitrary and indeterminate about the choice of this square root.

We pick out one of these ways of choosing the values and use it to transform the given equation of the fifth degree into a \emph{principal equation}, that is, one in which the third and fourth powers of the unknown do not occur. Or, following F. Klein, we assume that the equation to be transformed is \emph{a principal equation from the outset}:
\Weq{e-1-74-1}{1}{f(x) = a_0\,x^5 + a_3\,x^2 + a_4\,x + a_5 = 0\,.}

But let us also point out explicitly that, by \Go{\Here-e-1-70-8}{\S~70, (8)}, this preliminary Tschirnhausen transformation changes the discriminant of the given equation only by a factor $\Theta^2$, where $\Theta$ depends \emph{rationally} on the $t$ used, and hence also on the square root used to find them.

Under assumption \Go{\Here-e-1-74-1}{(1)}, the formulas \Go{\Here-s-1-73}{of the preceding section} now give the following coefficients for the Bezoutiant:
\Weq{e-1-74-2}{2}{\Folio{1}{231}\begin{array}{rcl@{\qquad}rcl}
5\,B_{0,0} &=& 4\,a_4^2 - 10\,a_3\,a_5, & 5\,B_{0,1} &=& 3\,a_3\,a_4 \\[1ex]
5\,B_{1,1} &=& 6\,a_3^2, & 5\,B_{0,2} &=& 0 \\[1ex]
5\,B_{2,2} &=& -20\,a_0\,a_4, & 5\,B_{0,3} &=& -25\,a_0\,a_5 \\[1ex]
5\,B_{3,3} &=& 0 & 5\,B_{1,2} &=& -25\,a_0\,a_5 \\[1ex]
5\,B_{1,3} &=& -20\,a_0\,a_4, & 5\,B_{2,3} &=& -15\,a_0\,a_3.
\end{array}}

Calculating the determinant from these, we readily find, by \Go{\Here-e-1-73-12}{\S~73, (12)}, that the discriminant of the \emph{principal equation of the fifth degree} is
\Weq{e-1-74-3}{3}{D = a_0^2\bigl(5^5\,a_0^2\,a_5^4 + 2^8\,a_0\,a_4^5 + 2250\,a_0\,a_3^2\,a_4\,a_5^2 - 1600\,a_0\,a_3\,a_4^3\,a_5 + 108\,a_3^5\,a_5 - 27\,a_3^4\,a_4^2\bigr)\,.}

Now since $B_{3,3} = 0$ here, we have a system of values of the $t$ for which the Bezoutiant vanishes, namely
\[t_0 = 0, \quad t_1 = 0, \quad t_2 = 0\,.\]

We now take our Tschirnhausen substitution in the following form [\Go{\Here-e-1-68-12}{\S~68, (12)}]:
\Weq{e-1-74-4}{4}{y = t_3\,F_0 + t_2\,(\alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3).}
We want to choose $\alpha_0, \alpha_1, \alpha_2$ so that the equation of the fifth degree for $y$ becomes a principal equation \emph{independently of} $t_3, t_2$, that is, so that $S(y^2)$ vanishes identically for all $t_2, t_3$.

Since $S(F_0^2) = B_{3,3}$ vanishes here, by \Go{\Here-e-1-73-11}{\S~73, (11)} this requirement is met if we choose $\alpha_0, \alpha_1, \alpha_2$ so that
\Weq{e-1-74-5}{5}{\alpha_0^2\,B_{0,0} + \alpha_1^2\,B_{1,1} + \alpha_2^2\,B_{2,2} + 2\,\alpha_0\,\alpha_1\,B_{0,1} + 2\,\alpha_0\,\alpha_2\,B_{0,2} + 2\,\alpha_1\,\alpha_2\,B_{1,2} = 0\,,}
and
\Weq{e-1-74-6}{6}{\alpha_0\,B_{0,3} + \alpha_1\,B_{1,3} + \alpha_2\,B_{2,3} = 0\,.}

Eliminating one of the three quantities $\alpha$ from these equations gives a quadratic equation for the ratio of the other two. There is no need in principle to rule out any special case, not even the case in which $B_{0,3}, B_{1,3}, B_{2,3}$ all vanish; in that case one would merely have to take any solution of equation \Go{\Here-e-1-74-5}{(5)} for the $\alpha$.

To avoid going into too much detail, however, we shall assume that $B_{0,3}$ is different from zero. The cases this rules out, in which a root of the given equation becomes zero or infinite, are of no real interest here, since they reduce to an equation of lower degree. The treatment remains exactly the same, of course, if
\NFolio{1}{232}we assume that another of the three quantities $B_{0,3}, B_{1,3}, B_{2,3}$ is different from zero.

Now to treat equations \Go{\Here-e-1-74-5}{(5)}, \Go{\Here-e-1-74-6}{(6)} symmetrically, and in particular to see what square root is needed to solve them, we proceed as follows. For short, we set
\Weq{}{7}{
\begin{array}{rcl}
B_0 &=& \alpha_0\,B_{0,0} + \alpha_1\,B_{0,1} + \alpha_2\,B_{0,2} \\
B_1 &=& \alpha_0\,B_{1,0} + \alpha_1\,B_{1,1} + \alpha_2\,B_{1,2} \\
B_2 &=& \alpha_0\,B_{2,0} + \alpha_1\,B_{2,1} + \alpha_2\,B_{2,2}\,.
\end{array}}
We can then write equations \Go{\Here-e-1-74-5}{(5)} and \Go{\Here-e-1-74-6}{(6)} as
\Weq{}{8}{\begin{array}{rcccccl}
\alpha_0\,B_0 & + & \alpha_1\,B_1 & + & \alpha_2\,B_2 & = & 0 \\
\alpha_0\,B_{0,3} & + & \alpha_1\,B_{1,3} & + & \alpha_2\,B_{2,3} & = & 0\,.
\end{array}}

We multiply the second by an indeterminate factor $\alpha_3$ and add it to the first, giving us
\Weq{}{9}{\alpha_0\,(B_0 + \alpha_3\,B_{0,3}) + \alpha_1\,(B_1 + \alpha_3\,B_{1,3}) + \alpha_2\,(B_2 + \alpha_3\,B_{2,3}) = 0\,,}
an equation that is satisfied if we set
\Weq{}{10}{\begin{array}{rcl}
B_0 + \alpha_3\,B_{0,3} &=& 0 \\
B_1 + \alpha_3\,B_{1,3} &=& \sigma\,\alpha_2 \\
B_2 + \alpha_3\,B_{2,3} &=& -\,\sigma\,\alpha_1\,.
\end{array}}
From these three equations, together with equation \Go{\Here-e-1-74-6}{(6)}, we have to find the unknowns $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \sigma$. Let us first write the equations out in full:
\Weq{}{11}{\begin{array}{rcrcrcrcl}
\alpha_0\,B_{0,0} & + & \alpha_1\,B_{0,1} & + & \alpha_2\,B_{0,2} & + & \alpha_3\,B_{0,3} & = & 0 \\
\alpha_0\,B_{1,0} & + & \alpha_1\,B_{1,1} & + & \alpha_2\,(B_{1,2} - \sigma) & + & \alpha_3\,B_{1,3} & = & 0 \\
\alpha_0\,B_{2,0} & + & \alpha_1\,(B_{2,1} + \sigma) & + & \alpha_2\,B_{2,2} & + & \alpha_3\,B_{2,3} & = & 0 \\
\alpha_0\,B_{3,0} & + & \alpha_1\,B_{3,1} & + & \alpha_2\,B_{3,2} & & & = & 0\,.
\end{array}}
Eliminating $\alpha_0,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3$ gives a quadratic equation for $\sigma$; once we have solved it, we can find the ratios $\alpha_0 : \alpha_1 : \alpha_2 : \alpha_3$ from linear equations.

The quadratic equation for $\sigma$, written as a determinant, is
\[%
 = 0\,.\]

\NFolio{1}{233}Since interchanging $\sigma$ and $-\sigma$ does not change the left-hand side, this is a pure quadratic equation, and by \Go{\Here-e-1-73-12}{\S~73, (12)} it gives
\[B_{0,3}^2\,\sigma^2 - \frac{1}{5}\,D = 0,
\Sic{1x58}\]
where $D$ is the discriminant of the given equation. Thus by \Go{\Here-e-1-74-2}{(2)} we get
\Weq{}{12}{5\,a_0\,a_5\,\sigma = \sqrt{\frac{1}{5}\,D},}
where either sign may be taken.

\WSec{1}{75}{Normal form of the equation of the fifth degree.}{Normal form of the equation of the fifth degree.}
As we remarked earlier, the main aim of these considerations is to produce a normal form of the equation of the fifth degree that depends on only \emph{one} indeterminate coefficient, \emph{one parameter}. The Bring-Jerrard form is such a normal form. To get it, by \Go{\Here-e-1-74-4}{(4) of the preceding section} we must set
\Weq{}{1}{y = t_3\,F_0 + t_2\,(\alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3),}
so that identically
\[S(y) = 0, \quad S(y^2) = 0,\]
and then find the ratio $t_3 : t_2$ from the cubic equation
\[S(y^3) = 0.\]
This cubic equation can indeed be formed, though its expression is lengthy. The formulas needed for this were calculated by Cayley\footnote{Cayley, on Tschirnhausen's Transformation, Phil. Trans. 1861, Mathematical Papers, vol. IV, no.~275.}.

A remarkable investigation by Gordan shows that another normal form, the Brioschi normal form, can be obtained without any new irrationality, and to close this discussion of the Tschirnhausen transformation we shall derive this result too\footnote{Gordan, Mathematische Annalen, vol. 28, 1886.}.

We keep the assumptions of the preceding section and write for short, for the moment,
\Weq{e-1-75-2}{2}{\Folio{1}{234}u = F_0, \quad v = \alpha_2\,F_1 + \alpha_1\,F_2 + \alpha_0\,F_3,}
where $\alpha_0, \alpha_1, \alpha_2$ are to have the values found in the preceding section.

By formula \Go{\Here-e-1-73-4}{\S~73, (4)}, the three functions
\[u^2, \quad u\,v, \quad v^2\]
can be expressed linearly and homogeneously in terms of $f_0, f_1, f_2, f_3, f_4$, and since
\Weq{e-1-75-3}{3}{S(u^2) = 0, \quad S(u\,v) = 0, \quad S(v^2) = 0,}
these expressions are also linear and homogeneous in $F_0, F_1, F_2, F_3$.

The calculation is easy to carry out using the formulas of \Go{\Here-s-1-72}{\S\S~72} and 73, but we shall not go into it here, since our only concern is to set out the basic idea. We will just note that the coefficients in the expressions for $u^2$, $u\,v$, $v^2$ are linear in the coefficients of the original equation of the fifth degree and quadratic in $\alpha_0, \alpha_1, \alpha_2$. If we now use \Go{\Here-e-1-75-2}{(2)} to eliminate the functions $F_0, F_1, F_2, F_3$ from these expressions, we get a relation of the form
\Weq{e-1-75-4}{4}{p\,u^2 + 2\,q\,u\,v + r\,v^2 = a\,u + b\,v,}
where $p, q, r, a, b$ depend rationally on the coefficients $a_i$ and $\alpha_i$, and in any case do not all vanish at once.

If we set, for the moment,
\[p\,u^2 + 2\,q\,u\,v + r\,v^2 = \varphi(u,v),\]
then by \Go{\Here-s-1-57}{\S~57} the expression
\[4\,\varphi(u',v')\,\varphi(u,v) - [u'\,\varphi'(u) + v'\,\varphi'(v)]^2\]
is the square of a linear function of $u, v$, which decomposes $\varphi(u,v)$ into the sum of two squares. If we choose $u' = b$, $v' = -a$, we get
\[\varphi(b,-a)\,\varphi(u,v) = [b\,(p\,u + q\,v) - a\,(q\,u + r\,v)]^2 + (p\,r - q^2)\,(a\,u + b\,v)^2,\]
or, if for short we set
\Weq{e-1-75-5}{5}{\begin{aligned}
p\,b^2 - 2\,q\,a\,b + r\,a^2 &= m,\\
b\,p - a\,q &= a',\\
b\,q - a\,r &= b',\\
q^2 - p\,r &= c,
\end{aligned}}
we have
\Weq{}{6}{m\,(p\,u^2 + 2\,q\,u\,v + r\,v^2) = (a'\,u + b'\,v)^2 - c\,(a\,u + b\,v)^2,}
\NFolio{1}{235}and by \Go{\Here-e-1-75-4}{(4)} we can also write this equation as
\Weq{e-1-75-7}{7}{m\,(a\,u + b\,v) = (a'\,u + b'\,v)^2 - c\,(a\,u + b\,v)^2.}

Now set
\Weq{e-1-75-8}{8}{y = \frac{a'\,u + b'\,v}{a\,u + b\,v},}
and form the equation of the fifth degree whose roots are the five values of $y$:
\Weq{e-1-75-9}{9}{y^5 + c_1\,y^4 + c_2\,y^3 + c_3\,y^2 + c_4\,y + c_5 = 0.}
We can specify its coefficients $c$ more precisely as follows.

From \Go{\Here-e-1-75-8}{(8)} we derive
\[y + \sqrt{c} = \frac{a'\,u + b'\,v + \sqrt{c}\,(a\,u + b\,v)}{a\,u + b\,v},\]
and from this, by \Go{\Here-e-1-75-7}{(7)},
\[y + \sqrt{c} = \frac{m}{a'\,u + b'\,v - \sqrt{c}\,(a\,u + b\,v)}\]
and
\[\frac{m}{y + \sqrt{c}} = a'\,u + b'\,v - \sqrt{c}\,(a\,u + b\,v).\]
But by \Go{\Here-e-1-75-3}{(3)} it follows that
\[S\left[\frac{1}{y + \sqrt{c}}\right] = 0, \quad S\left[\frac{1}{(y + \sqrt{c})^2}\right] = 0.\]

If we now derive from \Go{\Here-e-1-75-9}{(9)} the equation whose roots are the values
\[\xi = \frac{1}{y + \sqrt{c}},\]
that is, if we set
\[y = \frac{1 - \xi\,\sqrt{c}}{\xi},\]
the resulting equation for $\xi$ must have zero coefficients of $\xi^4$ and $\xi^3$, \emph{whichever sign we give to the} square root $\sqrt{c}$. This gives four equations between the coefficients $c_\nu$ of equation \Go{\Here-e-1-75-9}{(9)}.

The equation for $\xi$ is, in fact,
\[(1 - \xi\,\sqrt{c})^5 + c_1\,\xi\,(1 - \xi\,\sqrt{c})^4 + c_2\,\xi^2\,(1 - \xi\,\sqrt{c})^3 + c_3\,\xi^3\,(1 - \xi\,\sqrt{c})^2 + c_4\,\xi^4\,(1 - \xi\,\sqrt{c}) + c_5\,\xi^5 = 0.\]

Setting the coefficients of $\xi^4$ and $\xi^3$ in this equation equal to 0 gives
\[\Folio{1}{236}\begin{aligned}
5\,\sqrt{c}^{\,4} - 4\,c_1\,\sqrt{c}^{\,3} + 3\,c_2\,\sqrt{c}^{\,2} - 2\,c_3\,\sqrt{c} + c_4 &= 0,\\
-10\,\sqrt{c}^{\,3} + 6\,c_1\,\sqrt{c}^{\,2} - 3\,c_2\,\sqrt{c} + c_3 &= 0,
\end{aligned}\]
and because $\sqrt{c}$ can have either sign, these equations split into the four equations
\[\begin{aligned}
5\,c^2 + 3\,c_2\,c + c_4 &= 0,\\
4\,c_1\,c + 2\,c_3 &= 0,\\
10\,c + 3\,c_2 &= 0,\\
6\,c_1\,c + c_3 &= 0.
\end{aligned}\]

From the second and fourth of these equations it follows that
\[c_1 = 0, \quad c_3 = 0,\]
and then from the third and first that
\[c_2 = -\frac{10}{3}\,c, \quad c_4 = 5\,c^2,
\Sic{1x59}\]
so the equation for $y$ takes the form
\Weq{e-1-75-10}{10}{y^5 - \frac{10}{3}\,c\,y^3 + 5\,c^2\,y + c_5 = 0.}

This equation still depends on the two parameters $c_5$ and $c$. We can reduce it to an equation with one parameter by the substitution
\Weq{e-1-75-11}{11}{y = \sqrt{\frac{c}{3}}\,z, \quad \gamma = c_5\,\sqrt{\frac{3^5}{c^5}},}
which gives it the simple and elegant form
\Weq{}{12}{z^5 - 10\,z^3 + 45\,z + \gamma = 0.}

This is the Brioschi normal form. But substitution \Go{\Here-e-1-75-11}{(11)} has the drawback that it contains another square root, whereas formulas \Go{\Here-e-1-75-8}{(8)} and \Go{\Here-e-1-75-10}{(10)} contain only the two square roots discussed \Go{\Here-s-1-74}{in the preceding section}. As Klein pointed out, however, one can also pass from \Go{\Here-e-1-75-10}{(10)} by rational means to a normal form with only one parameter.

If, for example, we set
\Weq{}{13}{y = \frac{3\,c_5}{c^2}\,\frac{1}{z}, \quad \gamma = \frac{9\,c_5^2}{c^5},}
then from \Go{\Here-e-1-75-10}{(10)} we get the equation
\Weq{}{14}{z^5 + 15\,z^4 - 10\,\gamma\,z^2 + 3\,\gamma^2 = 0.}

\NFolio{1}{237}In this transformation we have tacitly assumed that the quantities denoted by $m$ and $c$ in \Go{\Here-e-1-75-5}{(5)} are not zero.

If $m = 0$, then in formula \Go{\Here-e-1-75-4}{(4)} $p\,u^2 + 2\,q\,u\,v + r\,v^2$ is divisible by $a\,u + b\,v$, so at least some of the roots must then satisfy the equation
\[a\,u + b\,v = 0,\]
that is, an equation of at most the fourth degree.

If $c = 0$, so that $p\,u^2 + 2\,q\,u\,v + r\,v^2$ is the square of a linear function, it follows from \Go{\Here-e-1-75-7}{(7)} that if we set
\[y = a'\,u + b'\,v,\]
then
\[S(y) = 0, \quad S(y^2) = 0, \quad S(y^3) = 0,\]
so that the Bring-Jerrard form can be produced by rational means.

Finally, we can sum up the results of these considerations as follows:

\emph{The principal equation of the fifth degree can be transformed into a normal form with one parameter by a transformation whose only irrationality is the square root of the discriminant.}

\UnitStart{c-1-7}{1}{Chapter 7. Reality of the roots.}{Volume I, Chapter 7}
\NextFolio{1}{239}\BookHead{Second Book.}{The roots.}
\NextFolio{1}{241}\ChapterHead{Seventh Chapter.}{Reality of the roots.}
\WSec{1}{76}{General remarks on the reality of the roots of equations and on the discriminant.}{General remarks on the reality of the roots of equations and on the discriminant.}
In this chapter we will take up the question of how many roots of an algebraic equation are real. We assume that the coefficients of the equation are \emph{real numbers}. We will call such equations simply \emph{real} equations, and begin with some general considerations.

The real equation of the $n^{\text{th}}$ degree
\[f(x) = 0\]
has, as we saw in the third chapter, $n$ roots, either real or imaginary, that is, of the form $\xi + i\eta$, with real $\xi$, $\eta$. But the count of $n$ roots holds in general only if we sometimes count a root more than once, namely $(m+1)$ times if $f(x)$ and the first $m$ derivatives of $f(x)$ all vanish. Now a complex expression of the form $X + iY$ is zero only if its two real components $X$ and $Y$ vanish separately, so that $X-iY$ vanishes along with $X+iY$; and with real coefficients, if $f(\xi+i\eta) = X+iY$, then $f(\xi-i\eta) = X-iY$. It follows from $f(\xi+i\eta)=0$ that $f(\xi-i\eta)=0$ must hold as well, so that to each \emph{imaginary} root $\xi+i\eta$ there corresponds a second imaginary root $\xi-i\eta$, distinct from it, that is, the \emph{conjugate imaginary} root
\NFolio{1}{242}. Since the conjugate quantities $f'(\xi-i\eta), f''(\xi-i\eta)\ldots$ vanish along with the derivatives $f'(\xi+i\eta), f''(\xi+i\eta)\ldots$, it follows \emph{that conjugate imaginary roots have the same multiplicity}.

It follows that imaginary roots always occur in even numbers, and that an equation of odd degree must always have at least one real root.

Our next aim will be to determine the number of real roots without solving the equation, directly from the values of certain \emph{rational functions of the coefficients of the equation}.

The discriminant plays a very important part here, and we must first consider its significance for our question.

In \Go{\Here-s-1-46}{\S~46} we defined the discriminant as the product of the squares of all the differences of the roots
\[(x_1 - x_2)^2,\]
multiplied also by $a_0^{2n-2}$, where $a_0$ is the coefficient of the highest power of the unknown in the given equation; and we showed there how the discriminant can be calculated as a rational function of the coefficients. The factor $a_0^{2n-2}$ is always positive, and here we could also take it to be 1 without any substantial loss of generality. As before, we will use the symbol $D$ for the discriminant.

\emph{The discriminant vanishes if and only if two of the roots are equal.}

Let us assume that $f(x)$ has been freed of repeated factors by removing the greatest common divisor of $f(x)$ and $f'(x)$, which can be done by rational calculation. Then $D$ will not vanish.

If $x_1$ and $x_2$ are real, then $(x_1 - x_2)^2$ is positive. If $x_1$ is real and $x_2$ imaginary, there is a root $x_2'$ conjugate to $x_2$, and the product
\[(x_1 - x_2)(x_1 - x_2')\]
is positive as the product of two conjugate imaginary quantities, and so is its square.

\NFolio{1}{243}If $x_1$ and $x_2$ are both imaginary but not conjugate, then the product
\[(x_1 - x_2)(x_1' - x_2')\]
and its square are positive.

Finally, if $x_1$ and $x_2$ are conjugate imaginary, their difference is \emph{purely imaginary} and its square is negative.

So in the product by which we defined the discriminant there are exactly as many negative factors as there are pairs of conjugate imaginary roots, and from this we infer the important fundamental theorem:

\emph{If $f(x) = 0$ is a real equation without multiple roots, the discriminant is positive or negative according as the number of pairs of conjugate imaginary roots is even or odd.}

The case in which there are only real roots is among those in which the discriminant is positive.

For quadratic and cubic equations, in which at most one pair of imaginary roots can occur, this fundamental theorem already completes the determination, that is, the distinction between the various cases possible as to the reality of the roots.

\WSec{1}{77}{Discussion of the quadratic and cubic equation.}{Discussion of the quadratic and cubic equation.}
For the quadratic equation
\[a_0 x^2 + a_1 x + a_2 = 0\]
we have (\Go{\Here-s-1-46}{\S~46})
\[\begin{array}{l}
D = a_1^2 - 4a_0a_2 > 0 \quad \text{real roots.}\\
\phantom{D = a_1^2 - 4a_0a_2 } < 0 \quad \text{imaginary roots.}
\end{array}\]
For the cubic equation
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
we have
\[D = a_1^2a_2^2 + 18a_0a_1a_2a_3 - 4a_0a_2^3 - 4a_1^3a_3 - 27a_0^2a_3^2\]
and
\[\begin{array}{l}
D > 0 \quad \text{three real roots,}\\
D < 0 \quad \text{one real, two imaginary roots.}
\end{array}\]

\NFolio{1}{244}The case $D=0$ gives no occasion here for further distinctions either. For in this case the two roots of the quadratic equation are equal and real, and of the three roots of the cubic equation two are equal and all three are real. An imaginary root cannot occur twice here, since its conjugate would then occur twice as well, nor can the single root be imaginary, since there would then have to be a second one.

For the cubic equation the only question left is to find the condition for all three roots to be equal.

In this case the left side of the cubic equation must be a perfect cube, so
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = a_0 (x - \alpha)^3.\]
Comparing the two sides of this identity gives
\[a_1 = -3a_0\alpha, \quad a_2 = 3a_0\alpha^2, \quad a_3 = -a_0\alpha^3,\]
from which, by eliminating $\alpha$, we get
\Weq{e-1-77-1}{1}{\begin{aligned} a_1^2 - 3a_0a_2 &= 0,\\ a_1a_2 - 9a_0a_3 &= 0. \end{aligned}}
It follows (on multiplying the first of these equations by $a_2$ and the second by $a_1$, and subtracting) that
\[a_2^2 - 3a_1a_3 = 0;\]
and conversely, if these conditions are satisfied, then
\[f(x) = a_0\left(x + \frac{a_1}{3a_0}\right)^3,\]
that is, all three roots are equal.

For the cubic equation
\[x^3 + a_1 x^2 + a_2 x + a_3 = 0\]
we can settle completely not only the reality of the roots but also their signs.

For if we denote the three roots by $\alpha$, $\beta$, $\gamma$, then
\Weq{e-1-77-2}{2}{a_1 = -(\alpha+\beta+\gamma), \quad a_2 = \alpha\beta+\alpha\gamma+\beta\gamma, \quad a_3 = -\alpha\beta\gamma.}

Now if $D<0$, so that only one root, say $\alpha$, is real, then $\beta\gamma$ is positive, and $\alpha$ will be negative or positive according as $a_3$ is positive or negative. But if $D$ is positive, so that all three roots are real, then if $\alpha$, $\beta$, $\gamma$ are positive, \Go{\Here-e-1-77-2}{(2)} gives
\Weq{}{3}{\Folio{1}{245}a_1 < 0, \quad a_2 > 0, \quad a_3 < 0;}
these conditions are necessary for all three roots to be positive. But they are also sufficient; for if one or three roots are negative, then $a_3 > 0$. If, on the other hand, two roots, say $\beta, \gamma$, are negative, then either
\[a_1 \geqq 0 \quad \text{or} \quad \alpha > -(\beta + \gamma).\]
In the latter case, however, it follows that
\[a_2 < \beta\gamma - (\beta + \gamma)^2 = -\beta^2 - \beta\gamma - \gamma^2,\]
so $a_2$ is negative.

Finally, if one root is equal to 0, $a_3$ must necessarily vanish.

By replacing $x$ with $-x$, we conclude that the necessary and sufficient condition for three negative roots is
\Weq{}{4}{a_1 > 0, \quad a_2 > 0, \quad a_3 > 0.}

Thus, on the assumption of a positive discriminant, we get the following table:
\[\begin{array}{ccc|c}
a_1 & a_2 & a_3 & \\ \hline
- & + & - & 3\\[2pt]
- & - & - & \\
+ & + & - & \raisebox{1.2em}{$\big\}1$}\\
+ & - & - & \\ \hline
+ & + & + & 0\\[2pt]
- & - & + & \\
- & + & + & \raisebox{1.2em}{$\big\}2$}\\
+ & - & + &
\end{array}\]
The last column gives the number of positive roots. We can state the result of this argument as follows:

\emph{When the discriminant is positive, the number of positive roots of the cubic equation is equal to the number of \Example{177}changes of sign in the sequence}
\[1, \; a_1, \; a_2, \; a_3,\]
where by a change of sign we mean a positive quantity followed by a negative one, or a negative quantity followed by a positive one.

\NFolio{1}{246}If one of the two quantities $a_1$, $a_2$ vanishes, we have one or two positive roots, since the roots cannot then all have the same sign.

If $a_3 = 0$, the discriminant reduces to
\[a_2^2(a_1^2 - 4a_2),\]
and if this is positive, the cubic equation has one root that vanishes and two other real roots. These are \emph{positive} if
\[a_1 < 0, \quad a_2 > 0,\]
negative if
\[a_1 > 0, \quad a_2 > 0,\]
and one is positive and one negative if
\[a_1 \gtreqless 0, \quad a_2 < 0.\]

\WSec{1}{78}{Discussion of the biquadratic equation.}{Discussion of the biquadratic equation.}
Equations of the fourth and fifth degrees have either no imaginary roots, or two, or four. If the discriminant is negative, there are two imaginary roots. If the discriminant is positive, there may be either four imaginary roots or none. We will have to distinguish these two cases later. But first we turn to an elementary consideration of the biquadratic equation, which for simplicity we will take in the reduced form
\Weq{e-1-78-1}{1}{x^4 + ax^2 + bx + c = 0,}
from which we can easily return to the general form.

If we denote the roots by $\alpha$, $\beta$, $\gamma$, $\delta$ and set, as in \Go{\Here-s-1-47}{\S~47},
\Weq{e-1-78-2}{2}{\begin{aligned} \alpha - \beta &= v+w, & \gamma - \delta &= v-w,\\ \alpha - \gamma &= w+u, & \delta - \beta &= w-u,\\ \alpha - \delta &= u+v, & \beta - \gamma &= u-v, \end{aligned}}
then $u^2$, $v^2$, $w^2$ are the roots of the cubic resolvent
\Weq{e-1-78-3}{3}{y^3 + 2ay^2 + (a^2-4c)y - b^2 = 0,}
and the discriminant $D$ of this cubic equation, which is determined by
\Weq{}{4}{\Folio{1}{247}27D = 4(a^2+12c)^3 - (2a^3-72ac+27b^2)^2,}
is also the discriminant of the biquadratic equation \Go{\Here-e-1-78-1}{(1)}; and the signs of the quantities $u$, $v$, $w$ are restricted by the condition
\Weq{}{5}{uvw = -b}
[\Go{\Here-e-1-37-3}{\S~37, (3)}].

If the discriminant is negative, equation \Go{\Here-e-1-78-3}{(3)}, like \Go{\Here-e-1-78-1}{(1)}, has two conjugate imaginary roots.

If $D$ is positive and all four roots $\alpha$, $\beta$, $\gamma$, $\delta$ are real, then $u$, $v$, $w$ will also be real, and so their squares, that is, the roots of \Go{\Here-e-1-78-3}{(3)}, will be \emph{positive}.

If all four roots are imaginary, with, say, $\alpha$ conjugate to $\beta$ and $\gamma$ to $\delta$, then it follows from \Go{\Here-e-1-78-2}{(2)} that $v$ and $w$ are purely imaginary and $u$ is real; so in this case equation \Go{\Here-e-1-78-3}{(3)} has one positive and two negative roots.

But in either case, if $b$ vanishes, one of the quantities $u$, $v$, $w$ can also be equal to zero.

Taking account of the results \Go{\Here-s-1-77}{of the last section} on the cubic equation, we thus arrive at the following result:

\emph{The necessary and sufficient condition for the existence of four distinct real roots is}
\Weq{e-1-78-6}{6}{D > 0, \quad a < 0, \quad a^2 - 4c > 0.}

In all other cases where $D$ is positive, the equation has four imaginary roots.

We can also carry the discussion through completely for $D=0$, that is, when two roots are equal.

If we assume $\gamma = \delta$, it follows from \Go{\Here-e-1-78-2}{(2)}, since we have assumed $\alpha+\beta+\gamma+\delta = 0$, that
\[2v = 2w = \alpha - \beta\]
and
\[2u = \alpha+\beta-2\gamma = 2(\alpha+\beta),\]
and hence by \Go{\Here-e-1-78-3}{(3)}
\Weq{e-1-78-7}{7}{\begin{aligned} -4a &= 2(\alpha+\beta)^2 + (\alpha-\beta)^2\\ 16(a^2-4c) &= (\alpha-\beta)^2[8(\alpha+\beta)^2+(\alpha-\beta)^2]. \end{aligned}}

To deal first with the case in which $\alpha=\beta$ as well, we get from \Go{\Here-e-1-78-7}{(7)} the condition $a^2-4c=0$ for this, and the first equation in \Go{\Here-e-1-78-7}{(7)} shows that $a$ is negative if $\alpha$ and $\gamma$
\NFolio{1}{248}are real, but positive if $\alpha$ and $\gamma$ are conjugate (and hence, since $\alpha+\gamma=0$, purely imaginary). It follows:

The biquadratic equation has two pairs of equal real roots if
\Weq{}{8}{D = 0, \quad a < 0, \quad a^2-4c = 0,}
and two pairs of equal imaginary roots if
\Weq{}{9}{D = 0, \quad a > 0, \quad a^2-4c = 0.}

But if $\alpha$ is distinct from $\beta$, then $\gamma$ must be real, and \Go{\Here-e-1-78-7}{(7)} shows that if $\alpha$ and $\beta$ are real, $a$ is negative and $a^2-4c$ is positive. If, on the other hand, $\alpha$ and $\beta$ are conjugate imaginary, either $a$ must be positive or $a^2-4c$ must be negative, since in this case $(\alpha-\beta)^2$ is negative, and if $2(\alpha+\beta)^2+(\alpha-\beta)^2$ is positive, then $8(\alpha+\beta)^2+(\alpha-\beta)^2$ must certainly be positive as well.

We can therefore extend \Go{\Here-e-1-78-6}{(6)} by saying:

\emph{The necessary and sufficient condition for the existence of four real roots, of which two (but no more) may be equal to one another, is}
\Weq{}{10}{D \geqq 0, \quad a < 0, \quad a^2-4c > 0.}

\emph{The necessary and sufficient condition for three equal roots}, which are necessarily all real, is by \Go{\Here-e-1-78-2}{(2)}
\[u^2 = v^2 = w^2.\]
The cubic resolvent \Go{\Here-e-1-78-3}{(3)} must therefore have three equal roots, and by \Go{\Here-e-1-77-1}{\S~77, (1)}, the necessary and sufficient conditions for this are
\Weq{e-1-78-11}{11}{\begin{aligned} a^2+12c &= 0\\ 2a^3-8ac+9b^2 &= 0. \end{aligned}}

By \Go{\Here-e-1-47-15}{\S~47, (15)}, \Go{\Here-e-1-47-16}{(16)}, the two invariants $A$ and $B$ of the biquadratic equation are
\[A = a^2+12c, \quad B = 2a^3-72ac+27b^2.\]
So we can also write equations \Go{\Here-e-1-78-11}{(11)} as
\[A = 0, \quad B+4aA = 0,\]
which makes \Go{\Here-e-1-78-11}{(11)} equivalent to
\[A = 0, \quad B = 0.\]

By eliminating $c$ from \Go{\Here-e-1-78-11}{(11)} we can also derive the equation
\Weq{e-1-78-12}{12}{8a^3+27b^2 = 0.}

\NFolio{1}{249}Finally, the \emph{condition for all four roots to be equal} is
\Weq{}{13}{a = 0, \quad b = 0, \quad c = 0.}

A geometric interpretation can give a very clear picture of these relations, and although geometric considerations are not strictly part of our plan, we do not want to let this occasion pass without drawing the reader's attention to it.

If we take $a$, $b$, $c$ as rectangular coordinates in space, we can think of every point in space as carrying a particular biquadratic equation of the form \Go{\Here-e-1-78-1}{(1)}, $f(x) = 0$; all equations that have a given number $x$ as a root are represented by points of a plane $[f(x) = 0]$. The equation $D = 0$ is the equation of a curved surface (of the fifth degree), the \emph{discriminant surface}, which is generated by the lines of intersection of the planes $f(x) = 0$, $f'(x) = 0$, and is thus a developable surface. It is the envelope of all the planes $f(x) = 0$.

The surface has an \emph{edge of regression} consisting of two branches, given by equations \Go{\Here-e-1-78-11}{(11)}, \Go{\Here-e-1-78-12}{(12)}, and a double line determined by the equations $b = 0$, $a^2 - 4c = 0$, which is therefore in the shape of a parabola. On the side where $a$ is negative the surface crosses itself along this parabola. On the side where $a$ is positive the parabola continues as an isolated line.

The discriminant surface divides the whole of space into three regions, two of which meet only along the double parabola, and these regions contain the points corresponding to no real roots, two, and four. If for the moment we call these three regions $[0]$, $[2]$, $[4]$, then $[0]$ borders on $[4]$ only along the double parabola, while both $[0]$ and $[4]$ border on $[2]$ along portions of the surface.

Let us use $[0, 2]$ and $[4, 2]$ for the boundary surfaces between $[0]$ and $[2]$ and between $[4]$ and $[2]$. The isolated part of the parabola continues into the interior of $[0]$. The edges of regression lie on the part of the surface that separates $[4]$ from $[2]$\Sic{1x60}.

At the origin of coordinates the three regions of space and their bounding surfaces and lines meet. The points on the portions of the surface $[0, 2]$ represent equations with two equal and
\NFolio{1}{250}two imaginary roots, and the points of $[2, 4]$ represent equations with two equal roots and two real roots distinct from them.

On the double parabola there are two pairs of equal roots, real on the part where $[0]$ borders on $[4]$, imaginary on the isolated part.

\FigLine{\Fig{5}}

The points on the edges of regression represent equations with three equal roots, and the origin of coordinates the equation with four equal roots.

Kronecker was the first to point out the discriminant surface and its significance for the discussion of the biquadratic equation. A model of the surface was constructed by Kerschensteiner.\footnote{Kronecker, Monatsbericht der Berliner Akademie for February 14, 1878. A description of the model can be found in the Katalog mathematischer Modelle edited by Dyck, Munich 1892, from which Fig.~5 above is taken.}

The analytic expression for the conditions for the reality of the roots can be put in a form in which only the covariants of the biquadratic form occur.\footnote{Clebsch, ``Theorie der binären Formen'' \S~47. Faà di Bruno, ``Theorie der binären Formen'', German translation by Walter (Leipzig 1881), \S~20, where there is a substantial addition by Noether.}

Our starting point is the expressions for the functions $\psi_1$, $\psi_2$, $\psi_3$ given in \Go{\Here-e-1-66-6}{\S~66, (6)}. If in
\NFolio{1}{251}those expressions we interchange $\alpha$ and $\beta$, then $\psi_1$, $\psi_2$, $\psi_3$ become $\psi_1$, $-\psi_3$, $-\psi_2$, and if we interchange $\alpha$ with $\beta$ and $\gamma$ with $\delta$ at the same time, then $\psi_1$, $\psi_2$, $\psi_3$ become $\psi_1$, $-\psi_2$, $-\psi_3$. This gives the following:

If we give the variable $x$ an arbitrary real value and the roots $\alpha$, $\beta$, $\gamma$, $\delta$ of the biquadratic form are all real, then $\psi_1$, $\psi_2$, $\psi_3$ are real as well.

If $\alpha$, $\beta$ are conjugate imaginary and $\gamma$, $\delta$ are real, then interchanging $\alpha$ and $\beta$ is equivalent to interchanging $i$ and $-i$. In this case, then, $\psi_1$ is real and $\psi_2$, $-\psi_3$ are conjugate imaginary\Sic{1x61}.

Finally, if $\alpha$, $\beta$ and $\gamma$, $\delta$ are two pairs of conjugate imaginary roots, then $\alpha$ and $\beta$, and $\gamma$ and $\delta$, are interchanged when $i$ goes over to $-i$; in this case, then, $\psi_1$ is real and $\psi_2$, $\psi_3$ are \emph{purely imaginary}.

If four roots are real, then $\psi_1^2$, $\psi_2^2$, $\psi_3^2$ are real and positive.

If two roots are real, then $\psi_1^2$ is real and positive, and $\psi_2^2$, $\psi_3^2$ are conjugate imaginary.

If four roots are imaginary, then $\psi_1^2$ is positive and $\psi_2^2$, $\psi_3^2$ are real and negative.

Now in \Go{\Here-e-1-66-7}{\S~66, (7)} we set up the cubic equation whose roots are $\psi_1^2$, $\psi_2^2$, $\psi_3^2$, and found its discriminant as well. In the preceding section we learned a criterion for the number of positive roots of a cubic equation, which leads to the following result:

If $D < 0$, the biquadratic equation has two real and two imaginary roots.

If $D > 0$, then for there to be four real roots there must be three changes of sign in the sequence
\[1, \quad H, \quad H^2 - 16 A f^2, \quad -T^2,\]
that is, we must have
\[H < 0, \quad H^2 - 16 A f^2 > 0.\]
With the three other possible combinations of signs, all four roots are imaginary. Here, however, any real value can be substituted for $x$.

\NextFolio{1}{252}\WSec{1}{79}{The Bezoutiant and its significance for the reality of the roots.}{The Bezoutiant and its significance for the reality of the roots.}
To investigate the reality of the roots of an arbitrary real equation in more general cases, we can make use of the function we called the \emph{Bezoutiant} of the equation in \Go{\Here-s-1-73}{\S~73}.

For any real equation of the $n^{\text{th}}$ degree
\Weq{e-1-79-1}{1}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n = 0,}
the Bezoutiant was defined as follows:

Set
\Weq{}{2}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_0 f_{n-1}(x),}
where the $t_0, t_1 \ldots t_{n-1}$ stand for indeterminate variables and
\[f_0(x) = 1, \quad f_1(x) = x + a_1, \quad f_2(x) = x^2 + a_1 x + a_2 \ldots.\]

Then we have [\Go{\Here-e-1-73-10}{\S~73, (10)}]
\Weq{e-1-79-3}{3}{S(y^2) = \frac{1}{n}\left[S(y)\right]^2 + B,}
where $B$ is a quadratic form in the $n - 1$ variables $t_0, t_1 \ldots t_{n-2}$, with coefficients formed rationally from the coefficients $a_i$. We defined this function $B$ as the Bezoutiant and actually formed it in the cases $n = 4$ and $n = 5$.

Now in the sum on the left side of \Go{\Here-e-1-79-3}{(3)},
\Weq{e-1-79-4}{4}{y_1^2 + y_2^2 + y_3^2 + \cdots + y_n^2,}
the $y_1, y_2 \ldots y_n$ are linear functions of the variables $t_0, t_1 \ldots t_{n-1}$, so formula \Go{\Here-e-1-79-3}{(3)} gives us a transformation of the quadratic form
\Weq{e-1-79-5}{5}{\frac{1}{n}\left[S(y)\right]^2 + B = \Phi(t_0, t_1 \ldots t_{n-1})}
into a \emph{sum of $n$ squares}.

For the moment we make no restricting assumptions at all about whether the roots of $f(x)$ are equal or distinct, and must first investigate to what extent the linear functions $y_1, y_2 \ldots y_n$ are independent of one another. On this question we have the following theorem:

\NFolio{1}{253}\emph{If $x_1, x_2 \ldots x_\nu$ are distinct roots of equation \Go{\Here-e-1-79-1}{(1)}, then $y_1, y_2 \ldots y_\nu$ are linearly independent.}

For suppose that among $y_1, y_2 \ldots y_\nu$ there were a linear relation holding identically in $t$,
\[\alpha_1 y_1 + \alpha_2 y_2 + \cdots + \alpha_\nu y_\nu = 0,\]
whose coefficients $\alpha$ were independent of the $t$ and not all zero. It would then split into the following equations:
\[\begin{aligned}
\alpha_1 f_0(x_1) + \alpha_2 f_0(x_2) + \cdots + \alpha_\nu f_0(x_\nu) &= 0, \\
\alpha_1 f_1(x_1) + \alpha_2 f_1(x_2) + \cdots + \alpha_\nu f_1(x_\nu) &= 0, \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
\alpha_1 f_{n-1}(x_1) + \alpha_2 f_{n-1}(x_2) + \cdots + \alpha_\nu f_{n-1}(x_\nu) &= 0.
\end{aligned}\]

Now since $\nu \leqq n$, the determinant of the first $\nu$ of these equations would have to vanish, so
\[\begin{vmatrix}
f_0(x_1), & f_1(x_1) & \ldots & f_{\nu-1}(x_1) \\
f_0(x_2), & f_1(x_2) & \ldots & f_{\nu-1}(x_2) \\
\cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \cdot \\
f_0(x_\nu), & f_1(x_\nu) & \ldots & f_{\nu-1}(x_\nu)
\end{vmatrix}
= 0,\]
or
\[\begin{vmatrix}
1, & x_1 + a_1, & x_1^2 + a_1 x_1 + a_2 \ldots \\
1, & x_2 + a_1, & x_2^2 + a_1 x_2 + a_2 \ldots \\
\cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
1, & x_\nu + a_1, & x_\nu^2 + a_1 x_\nu + a_2 \ldots
\end{vmatrix}
= 0.\]

But by repeatedly applying the theorem on adding columns, \Go{\Here-s-1-22}{\S~22}, (VII), we can bring this determinant to the form
\[\pm
\begin{vmatrix}
1, & x_1, & x_1^2 & \ldots & x_1^{\nu-1} \\
1, & x_2, & x_2^2 & \ldots & x_2^{\nu-1} \\
\cdot & \cdot & \cdot & \cdot\ \cdot\ \cdot\ \cdot & \cdot \\
1, & x_\nu, & x_\nu^2 & \ldots & x_\nu^{\nu-1}
\end{vmatrix}
=
\begin{aligned}
&(x_1 - x_2)(x_1 - x_3) \ldots (x_1 - x_\nu) \\
&\hphantom{(x_1 - x_2)}(x_2 - x_3) \ldots (x_2 - x_\nu) \\
&\hphantom{(x_1 - x_2)(x_2 - x_3)}\cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
&\hphantom{(x_1 - x_2)(x_2 - x_3)\cdot\cdot}(x_{\nu-1} - x_\nu).
\end{aligned}\]
It therefore cannot vanish if, as assumed, the $x_1, x_2 \ldots x_\nu$ are distinct.

Thus if we collect all the terms in the sum \Go{\Here-e-1-79-4}{(4)} that are equal to one another, \emph{as many squares of linearly independent functions remain as equation \Go{\Here-e-1-79-1}{(1)} has distinct roots.}

\NFolio{1}{254}Now if $x_1$ is a real root of \Go{\Here-e-1-79-1}{(1)}, then $y_1^2$ is a positive square in the sum \Go{\Here-e-1-79-4}{(4)}. But if $x_1$ and $x_2$ are conjugate imaginary, then $y_1$ and $y_2$ likewise take the form of two conjugate imaginary expressions
\[y_1 = u + vi, \quad y_2 = u - vi,\]
where $u$ and $v$ are real linear functions of the $t$. Hence
\[y_1^2 + y_2^2 = 2u^2 - 2v^2.\]

Thus \Go{\Here-e-1-79-4}{(4)} decomposes the function $\Phi(t)$ defined by \Go{\Here-e-1-79-5}{(5)} into a sum of squares whose number equals the number of \emph{distinct roots} of $f(x) = 0$, and of which as many are negative as there are pairs of imaginary roots among these distinct roots.

But by the law of inertia of quadratic forms (\Go{\Here-s-1-58}{\S~58}), these numbers remain the same under any other real linear transformation of the quadratic form into a sum of squares. Now $S(y)$ is a real linear function of the $t$, and $B$ no longer contains the variable $t_{n-1}$; thus formula \Go{\Here-e-1-79-5}{(5)} gives the theorem:

I. \emph{If a real linear transformation decomposes the Bezoutiant $B$ into a sum of $\pi$ positive and $\nu$ negative squares that cannot be reduced to a smaller number, then $\pi + \nu + 1$ is the number of distinct roots of $f(x) = 0$; and $\nu$ is the number of pairs of conjugate imaginary roots among them, $\pi - \nu + 1$ the number of real roots.}

If the determinant of $B$, and hence the discriminant of $f(x)$ (\Go{\Here-s-1-73}{\S~73}), is nonzero, then $\pi + \nu = n - 1$, and $\nu$ is less than or at most equal to $\frac{1}{2}n$.

The Bezoutiant is thus a quadratic form of a \emph{special nature}: of the squares into which it can be decomposed, at most $\frac{1}{2}n$ can be negative.

\NextFolio{1}{255}\WSec{1}{80}{The inertia of forms of the second degree.}{The inertia of forms of the second degree.}
The theorem of the preceding section has led us to study homogeneous functions of the second degree with real coefficients. In \Go{\Here-s-1-58}{\S~58} we learned a theorem about these functions, under the name of the \emph{law of inertia}, which is the basis for what follows. The theorem was that no matter how we transform a quadratic form in $m$ variables into a sum of positive and negative squares of linearly independent linear functions, which can be done in infinitely many different ways, the number of positive squares and likewise the number of negative squares are always the same.

If we denote the number of positive squares by $\pi$ and the number of negative squares by $\nu$, then $\pi + \nu$ is at most $m$.

If we denote the difference $m - \pi - \nu$ by $\varrho$, then, when we represent the general quadratic form in $m$ variables as a sum of $m$ squares, we can describe $\varrho$ as the number of squares with vanishing coefficients.

Thus the three numbers $\pi$, $\nu$, $\varrho$, none of which can be negative and whose sum equals the number of variables,
\Weq{}{1}{\pi + \nu + \varrho = m,}
do not change for a given quadratic form.

We must look for ways to find the numbers $\pi$, $\nu$, $\varrho$ from the coefficients of the quadratic form. If we apply these methods to the Bezoutiant, we get criteria for inferring the number of real roots of an equation from its coefficients.

So now, as in \Go{\Here-s-1-56}{\S~56}, let
\Weq{}{2}{\varphi(x_1, x_2 \ldots x_m) = \sum\limits_{1,\,m}^{i,k} a_{i,k} x_i x_k, \qquad a_{i,k} = a_{k,i}}
be a quadratic form in $m$ variables with \emph{real} coefficients $a_{i,k}$.

\NFolio{1}{256}When the determinant
\Weq{e-1-80-3}{3}{R = \sum \pm a_{1,1}\, a_{2,2} \ldots a_{m,m}\Sic{1x62}}
vanishes, it shows that a linear transformation can turn $\varphi$ into a function of fewer than $m$ variables, so that $\varrho$ is greater than zero.

The determinant $R$ is a symmetric determinant. Among its subdeterminants of various orders, some are again symmetric determinants: those we get from $R$ by striking out rows and columns that intersect in diagonal entries. Thus if $\alpha, \beta, \gamma \ldots$ are any of the indices $1, 2 \ldots m$, these subdeterminants can be written
\Weq{}{4}{\sum \pm a_{\alpha,\alpha}\, a_{\beta,\beta}\, a_{\gamma,\gamma} \ldots.}
We will call them the \emph{principal subdeterminants} of $R$.

Let us determine the number of principal subdeterminants.

There are as many principal subdeterminants with $\mu$ rows as there are ways of choosing groups of $\mu$ distinct indices from the sequence $1, 2, 3 \ldots m$, that is, as there are combinations of $m$ elements taken $\mu$ at a time, and this number is equal to the binomial coefficient $B_\mu^m$. The total number of principal subdeterminants, then, if we count the determinant $R$ itself and also the number 1 as a determinant with zero rows, is
\[1 + m + \frac{m(m-1)}{1\cdot 2} + \cdots + m + 1 = 2^m.\]

But usually only a small number of these actually need to be considered.

The indices $1, 2, 3 \ldots m$ can be arranged in $\Pi(m) = 1\cdot 2\cdot 3 \ldots m$ different ways; if we form the determinant
\[\webercut{\begin{vmatrix} a_{1,1}, & a_{1,2}, & a_{1,3} & \cdots & a_{1,m} \\
a_{2,1}, & a_{2,2}, & a_{2,3} & \cdots & a_{2,m} \\
a_{3,1}, & a_{3,2}, & a_{3,3} & \cdots & a_{3,m} \\
\cdot & \cdot & \cdot & \cdots & \cdot \\
a_{m,1}, & a_{m,2}, & a_{m,3} & \cdots & a_{m,m} \end{vmatrix}}\]
with any one of these arrangements, we can derive from it a sequence of principal subdeterminants
\NFolio{1}{257}as indicated by the strokes, that is, we get each preceding one from the next by dropping the last row and column; thus
\[R_0 = 1, \quad R_1 = a_{1,1}, \quad R_2 = a_{1,1}a_{2,2} - a_{1,2}^2\]
and
\[R_3 = \begin{vmatrix} a_{1,1}, & a_{1,2}, & a_{1,3} \\ a_{2,1}, & a_{2,2}, & a_{2,3} \\ a_{3,1}, & a_{3,2}, & a_{3,3} \end{vmatrix}, \ldots R_m = R.\]

Such a system, when arranged in descending order
\[R_m,\ R_{m-1} \ldots R_1,\ R_0,\]
is to be called a \emph{chain of principal subdeterminants}. There are $\Pi(m)$ different chains of this kind, in all of which the first member is $R$ and the last is 1.

\WSec{1}{81}{Quadratic forms with vanishing determinant.}{Quadratic forms with vanishing determinant.}
If the determinant $R$ of the quadratic form $\varphi(x_1, x_2 \ldots x_m)$, defined in \Go{\Here-e-1-80-3}{(3), \S~80}, vanishes, then, as we already saw in \Go{\Here-s-1-57}{\S~57}, $\varphi$ can be expressed in terms of fewer than $m$ independent linear functions of $x$. If we use $m - \varrho$ for the smallest number of variables in which $\varphi$ can be expressed, then $\varrho$ has the same meaning as in the preceding section.

Now if among the principal subdeterminants of $R$ there is one with $k$ rows that is nonzero, say
\[R_k = \sum \pm a_{1,1}a_{2,2} \ldots a_{k,k},\]
then on setting
\[x_{k+1} = 0,\quad x_{k+2} = 0, \ldots x_m = 0\]
we have in
\[\varphi(x_1, x_2 \ldots x_k, 0, 0, 0)\]
a quadratic form in the $k$ variables $x_1, x_2 \ldots x_k$ whose determinant $R_k$ is nonzero, so that the form cannot be expressed in terms of fewer than $k$ variables. Still less, then, can the function $\varphi$ depend on fewer than $k$ variables when $x_1, x_2 \ldots x_m$ can vary without restriction, and it follows that
\Weq{e-1-81-1}{1}{\varrho \leqq m - k.}

\NFolio{1}{258}Let us now assume that the form $\varphi(x_1, x_2 \ldots x_m)$ can be expressed in terms of $k$ independent linear forms in $x$, which we will denote by
\Weq{e-1-81-2}{2}{\begin{aligned}
z_1 &= \beta_1^{(1)}x_1 + \beta_2^{(1)}x_2 + \cdots + \beta_k^{(1)}x_k + \beta_{k+1}^{(1)}x_{k+1} + \cdots + \beta_m^{(1)}x_m \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
z_k &= \beta_1^{(k)}x_1 + \beta_2^{(k)}x_2 + \cdots + \beta_k^{(k)}x_k + \beta_{k+1}^{(k)}x_{k+1} + \cdots + \beta_m^{(k)}x_m.
\end{aligned}}

Since $z_1, z_2 \ldots z_k$ are to be linearly independent, at least one of the determinants with $k$ rows that can be formed from the matrix
\[\begin{matrix}
\beta_1^{(1)}, & \beta_2^{(1)} & \ldots & \beta_m^{(1)} \\
\cdot & \cdot & \cdot & \cdot \\
\beta_1^{(k)}, & \beta_2^{(k)} & \ldots & \beta_m^{(k)}
\end{matrix}\]
must be nonzero. For if they were all zero, we could find the unknowns $h_1, h_2 \ldots h_k$, not all zero, from the equations
\[h_1 \beta_s^{(1)} + h_2 \beta_s^{(2)} + \cdots + h_k \beta_s^{(k)} = 0, \quad s = 1, 2, 3 \ldots m\]
(\Go{\Here-s-1-24}{\S~24}), and the $z_1, z_2 \ldots z_k$ would satisfy an equation
\[h_1 z_1 + h_2 z_2 + \cdots + h_k z_k = 0,\]
and so would not be independent.

Without loss of generality, however, we may assume that the determinant
\[\sum \pm \beta_1^{(1)}\beta_2^{(2)} \ldots \beta_k^{(k)}\]
is nonzero, and then we can solve equations \Go{\Here-e-1-81-2}{(2)} for the variables $x_1, x_2 \ldots x_k$.

We give these solutions the form
\Weq{e-1-81-3}{3}{\begin{aligned}
x_1 &= y_1 + \alpha_{k+1}^{(1)}x_{k+1} + \cdots + \alpha_m^{(1)}x_m \\
x_2 &= y_2 + \alpha_{k+1}^{(2)}x_{k+1} + \cdots + \alpha_m^{(2)}x_m \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
x_k &= y_k + \alpha_{k+1}^{(k)}x_{k+1} + \cdots + \alpha_m^{(k)}x_m,
\end{aligned}}
where the $y_s$ are homogeneous linear combinations of the $z_s$, determined from the equations
\[\begin{aligned}
\beta_1^{(1)}y_1 + \beta_2^{(1)}y_2 + \cdots + \beta_k^{(1)}y_k &= z_1, \\
\beta_1^{(2)}y_1 + \beta_2^{(2)}y_2 + \cdots + \beta_k^{(2)}y_k &= z_2, \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\beta_1^{(k)}y_1 + \beta_2^{(k)}y_2 + \cdots + \beta_k^{(k)}y_k &= z_k,
\end{aligned}\]
\NFolio{1}{259}while the $\alpha$ are new coefficients derived from the $\beta$ in a way that is easy to see; we need not go further here into how they are formed.

Now by assumption the function $\varphi(x_1, x_2 \ldots x_m)$ can be expressed in terms of $z_1, z_2 \ldots z_k$, and so in terms of $y_1, y_2 \ldots y_k$ alone. If we denote this expression by $\Phi(y_1, y_2 \ldots y_k)$, we have [by means of \Go{\Here-e-1-81-3}{(3)}] the identity
\Weq{}{4}{\varphi(x_1, x_2 \ldots x_k, x_{k+1} \ldots x_m) = \Phi(y_1, y_2 \ldots y_k),}
and if in it we set $x_{k+1}, x_{k+2}, \ldots x_m = 0$, then
\Weq{}{5}{\Phi(x_1, x_2 \ldots x_k) = \varphi(x_1, x_2 \ldots x_k, 0, 0 \ldots 0).}
This determines $\Phi$ completely, since the names of the variables make no difference; we can therefore set
\Weq{e-1-81-6}{6}{\begin{aligned}
\Phi(y_1, y_2 \ldots y_k) &= \varphi(y_1, y_2 \ldots y_k, 0, 0 \ldots 0)\\
&= \varphi(x_1, x_2 \ldots x_m).
\end{aligned}}
Thus we get $\Phi$ from $\varphi$ by setting the last $m-k$ variables (in the arrangement chosen here) equal to zero:
\Weq{e-1-81-7}{7}{\Phi(x_1, \ldots x_k) = \sum\limits_{1,\,k}^{r,s} a_{r,s} x_r x_s.}

The determinant of $\Phi$ is one of the principal subdeterminants of $R$, the one we get by striking out the last $m-k$ rows and columns of $R$.

If we assume that $\varphi$ cannot be expressed in terms of still fewer than $k$ variables, so that $k = m - \varrho$, then the determinant of this function $\Phi$ cannot vanish.

From this and what we proved before we now get the theorem:

II. \emph{If all principal subdeterminants of $R$ with more than $k$ rows vanish, while among the principal subdeterminants with $k$ rows at least one is nonzero, then}
\[\varrho = m - k.\]

For \Go{\Here-e-1-81-7}{(7)} shows that if $\varrho = m - k$, at least one principal subdeterminant with $k$ rows must be nonzero, and \Go{\Here-e-1-81-1}{(1)} shows that if a principal subdeterminant with more than $k$ rows is also nonzero, then
\[\varrho < m - k.\]

\NFolio{1}{260}If $\pi, \nu, \varrho$ are the numbers of positive, negative, and vanishing squares into which $\varphi$ can be decomposed, then $\pi, \nu$ are the numbers of positive and negative squares into which the form $\Phi$ determined by \Go{\Here-e-1-81-7}{(7)} can be decomposed. So we need now only determine the numbers $\pi, \nu$ for this latter function, whose determinant is nonzero.

\WSec{1}{82}{Quadratic forms with nonvanishing determinant.}{Quadratic forms with nonvanishing determinant.}
In investigating forms $\varphi(x_1, x_2 \ldots x_m)$ with nonvanishing determinant, we make use of a theorem on determinants that we proved at the end of \Go{\Here-s-1-28}{\S~28} and will recall here.

If $A$ is a determinant of $m$ rows, and its first subdeterminants are $A_i^{(k)}$ and its second $A_{i,i'}^{k,k'}$, then
\Weq{e-1-82-1}{1}{A_1^{(1)} A_i^{(i)} - A_1^{(i)} A_i^{(1)} = A A_{1,i}^{1,i}.}

If $A$ is a nonzero \emph{symmetric determinant}, then $A_1^{(i)} = A_i^{(1)}$, and we can write formula \Go{\Here-e-1-82-1}{(1)} as follows:
\Weq{e-1-82-2}{2}{A_1^{(1)} A_i^{(i)} - A_1^{(i)2} = A A_{1,i}^{1,i}.}
Here $i$ can be any of the indices $2, 3 \ldots m$. If $A_1^{(1)} = 0$ and $A_{1,i}^{1,i} = 0$, it follows that $A_1^{(i)} = 0$ must hold as well, and from this we conclude that
\[A_1^{(1)}, \; A_{1,2}^{1,2}, \; A_{1,3}^{1,3} \ldots A_{1,m}^{1,m}\]
cannot all vanish at once, since otherwise
\[A_1^{(2)}, \; A_1^{(3)} \ldots A_1^{(m)}\]
would vanish as well, and hence $A$ would vanish, contrary to assumption (\Go{\Here-s-1-22}{\S~22}).

If we apply this to the determinant $R = R_m$ of our function $\varphi$, now assumed to be nonzero, it follows that the first principal subdeterminant $R_{m-1}$ may vanish, but then not all the second principal subdeterminants $R_{m-2}$ can vanish. We can argue in the same way if we replace $R$ by a nonvanishing $R_{m-1}, R_{m-2} \ldots$, and so we arrive at the following important theorem:

\NFolio{1}{261}III. \emph{If $R$ is nonzero, the indices $1, 2 \ldots m$ can be arranged so that in the chain of principal subdeterminants}
\Weq{e-1-82-3}{3}{R_m,\ R_{m-1} \ldots R_1,\ R_0}
\emph{no two consecutive members vanish.}

The determinant relation \Go{\Here-e-1-82-2}{(2)} gives, on setting
\[A = R_{k+1}, \quad (k = 1, 2 \ldots m-1),\]
an equation among three consecutive members of the chain \Go{\Here-e-1-82-3}{(3)}, which we can write as
\Weq{e-1-82-4}{4}{R_k S_k - T_k^2 = R_{k-1} R_{k+1},}
where $S_k$ and $T_k$ are certain subdeterminants of $R$, and so are integral rational functions of the coefficients $a_{i,k}$.

More precisely, $R_k$, $S_k$, $T_k$ are first subdeterminants of $R_{k+1}$, namely
\[R_k = \frac{\partial R_{k+1}}{\partial a_{k+1,k+1}}, \quad S_k = \frac{\partial R_{k+1}}{\partial a_{k,k}}, \quad T_k = \frac{\partial R_{k+1}}{\partial a_{k,k+1}}.\]

From now on we will assume that the indices have been arranged in accordance with theorem \Go{\Here-e-1-82-3}{(3)}. Then, if $R_k$ vanishes, $R_{k-1}$ and $R_{k+1}$ are nonzero and \Go{\Here-e-1-82-4}{(4)} shows that they have opposite signs. So:

IV. \emph{If an interior member of a chain of principal subdeterminants vanishes, the two adjacent members have opposite signs.}

\WSec{1}{83}{The number of positive and negative squares.}{The number of positive and negative squares.}
To determine the number of positive and negative squares in a form with nonvanishing determinant, we assume \emph{first} that in the chain of principal subdeterminants
\[R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0 = 1\]
no member vanishes. We can then choose the coefficient $\lambda$ so that the determinant of the form
\Weq{e-1-83-1}{1}{\Folio{1}{262}\psi = \varphi(x_1, x_2, x_3 \ldots x_m) - \lambda x_m^2}
vanishes. For the determinant is
\[\begin{vmatrix}
a_{1,1},\, a_{1,2} \ldots a_{1,m} \\
a_{2,1},\, a_{2,2} \ldots a_{2,m} \\
\cdots\cdots\cdots\cdots \\
a_{m,1},\, a_{m,2} \ldots a_{m,m} - \lambda
\end{vmatrix}
= R_m - \lambda R_{m-1},\]
and it vanishes if we set
\[\lambda = \frac{R_m}{R_{m-1}}.\]

The function $\psi$ can then be expressed in terms of $m-1$ variables $y$, and by formula \Go{\Here-e-1-81-6}{(6), \S~81}, we get
\[\psi(x_1, x_2 \ldots x_m) = \psi(y_1, y_2 \ldots y_{m-1}, 0),\]
or, by \Go{\Here-e-1-83-1}{(1)},
\Weq{}{2}{\varphi(x_1, x_2 \ldots x_m) = \frac{R_m}{R_{m-1}}\, x_m^2 + \varphi(y_1, y_2 \ldots y_{m-1}, 0).}
This reduces the study of the function $\varphi$ in $m$ variables to that of $\varphi_1(y) = \varphi(y_1, y_2 \ldots y_{m-1}, 0)$ in $m-1$ variables, whose determinant equals $R_{m-1}$ and is therefore nonzero. According as $R_m : R_{m-1}$ is positive or negative, the function $\varphi(x)$ will have one more positive or one more negative square than $\varphi_1(y)$.

Applying the same procedure to $\varphi_1(y)$ and the functions that follow gives the theorem:

The numbers of positive and negative members of the sequence
\Weq{}{3}{\frac{R_m}{R_{m-1}}, \quad \frac{R_{m-1}}{R_{m-2}}, \ldots \frac{R_1}{R_0}}
agree with the numbers of positive and negative squares into which the function $\varphi(x)$ can be decomposed.

We will put this theorem in a slightly different form, but first give the following explanation.

When we have a sequence of nonzero real numbers in a definite order, their signs may vary in many ways. If two quantities of the same sign follow one another, we have a \Example{176}\emph{succession of signs} (permanence); if, however, a quantity is followed by one of the opposite sign, we have a \emph{change of sign} (variation).

\NFolio{1}{263}If we now consider the sequence of quantities
\[R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0\]
from this point of view, then in passing from $R_k$ to $R_{k-1}$ we have a succession of signs or a change of sign according as the quotient $R_k : R_{k-1}$ is positive or negative.

So we can also state the following theorem:

V. \emph{If $\pi$ is the number of positive squares of $\varphi$ and $\nu$ the number of negative ones, then $\pi$ equals the number of successions of signs and $\nu$ the number of changes of sign in the chain}
\Weq{e-1-83-4}{4}{R_m,\ R_{m-1},\ R_{m-2} \ldots R_1,\ R_0.}

This statement of the theorem has the advantage that it carries over to the case where some interior members of the sequence \Go{\Here-e-1-83-4}{(4)} vanish, provided only that no two consecutive members are zero (as we can always assume by \Go{\Here-s-1-82}{\S~82}, III). For if $R_k = 0$ and $R_{k-1}$, $R_{k+1}$ are nonzero, then by \Go{\Here-s-1-82}{\S~82}, theorem IV, $R_{k-1}$ and $R_{k+1}$ have different signs. So in the sequence
\[R_{k+1},\ R_k,\ R_{k-1}\]
there is \emph{one change of sign} and \emph{one succession of signs}, whether we replace the vanishing $R_k$ with a positive or a negative quantity.

Now if we replace the chain \Go{\Here-e-1-83-4}{(4)}
\[R_m,\ R_{m-1} \ldots R_1,\ R_0,\]
in which some members vanish, with another
\Weq{e-1-83-5}{5}{R'_m,\ R'_{m-1} \ldots R'_1,\ R'_0,}
in which no member vanishes and the members corresponding to nonvanishing members of the sequence \Go{\Here-e-1-83-4}{(4)} have the same sign as those members, then the sequences \Go{\Here-e-1-83-4}{(4)} and \Go{\Here-e-1-83-5}{(5)} have equally many \emph{changes of sign}, whatever sign the $R'$ corresponding to the vanishing $R$ may have.

Let $\psi(x)$ now be an arbitrary second quadratic form in the variables $x$, with which we form
\Weq{}{6}{\varphi' = \varphi + \varepsilon \psi,}
where $\varepsilon$ is a coefficient still to be determined. We will show at once that we can choose $\varepsilon$ so that $\varphi'$ and $\varphi$ have the same number of positive and negative squares,
\NFolio{1}{264}but no members vanish in the chain of principal subdeterminants $R'_k$ of the form $\varphi'$, and finally that a nonvanishing $R_k$ has a corresponding $R'_k$ of the same sign. Then we can determine the numbers $\pi$, $\nu$ for $\varphi$ and for $\varphi'$ from sequence \Go{\Here-e-1-83-4}{(4)} as well as from sequence \Go{\Here-e-1-83-5}{(5)}, and the number of \emph{changes of sign}, the same in both, gives the number $\nu$ of negative squares.

To show now that the coefficient $\varepsilon$ can be chosen as indicated, let us assume that $\varphi$ has in some way been turned into a sum of squares
\[\varphi = \lambda_1 y_1^2 + \lambda_2 y_2^2 + \cdots + \lambda_m y_m^2,\]
and that $\psi$, expressed in the variables $y_1, y_2 \ldots y_m$, has the form
\[\psi = \sum \beta_{i,k} y_i y_k.\]

By theorem V, the numbers $\pi$, $\nu$ for the function $\varphi'$ can then be found from the chain of principal subdeterminants of
\[\begin{vmatrix}
\lambda_1 + \varepsilon\beta_{1,1}, & \varepsilon\beta_{1,2} \ldots & \varepsilon\beta_{1,m} \\
\varepsilon\beta_{2,1}, & \lambda_2 + \varepsilon\beta_{2,2} \ldots & \varepsilon\beta_{2,m} \\
\cdot & \cdot & \cdot \\
\varepsilon\beta_{m,1}, & \varepsilon\beta_{m,2} \ldots & \lambda_m + \varepsilon\beta_{m,m}
\end{vmatrix}.\]

Now we can take $\varepsilon$ so small that these principal subdeterminants agree \emph{in sign} with
\[\lambda_1\lambda_2\lambda_3 \ldots \lambda_m, \quad \lambda_1\lambda_2\lambda_3 \ldots \lambda_{m-1}, \quad \ldots, \quad \lambda_1\lambda_2, \quad \lambda_1, \quad 1.\]
The numbers of positive and negative squares of $\varphi'$ are then the numbers of positive and negative coefficients among the $\lambda$, none of which vanishes; that is, the numbers $\pi$ and $\nu$ are the same for $\varphi$ and $\varphi'$.

Now if the coefficients of $\psi$, expressed in the original variables, are $b_{i,k}$, so that
\[\psi = \sum b_{i,k} x_i x_k,\]
then one of the principal subdeterminants of $\varphi'$ is
\[R'_k = \begin{vmatrix}
a_{1,1} + \varepsilon b_{1,1} & \ldots & a_{1,k} + \varepsilon b_{1,k} \\
\cdot & \cdot & \cdot \\
a_{k,1} + \varepsilon b_{k,1} & \ldots & a_{k,k} + \varepsilon b_{k,k}
\end{vmatrix}.\]
Thus it is an integral rational function of $\varepsilon$ of the $k^{\text{th}}$ degree,
\[R'_k = R_k + \varepsilon M_1 + \varepsilon^2 M_2 + \ldots \varepsilon^k M_k,\]
\NFolio{1}{265}in which the $M_1, M_2 \ldots M_k$ depend rationally on the $a_{i,k}, b_{i,k}$. In particular,
\[M_k = \sum \pm b_{1,1} b_{2,2} \ldots b_{k,k},\]
and we can always choose the $b_{i,k}$ so that $M_k$ is nonzero. By \Go{\Here-s-1-31}{\S~31}, then, we can choose $\varepsilon$ so that if $R_k$ is nonzero, $R_k'$ has the same sign as $R_k$, and if $R_k$ vanishes, $R_k'$ does \emph{not} vanish.

We can combine what we have just proved with the results of \Go{\Here-s-1-81}{\S~81} into a general rule for determining the number of negative squares, even when the determinant vanishes.

VI. \emph{To determine the numbers $\pi$, $\nu$, $\varrho$ of the function $\varphi(x)$, arrange the variables $x_1, x_2 \ldots x_m$ so that in the chain of principal subdeterminants}
\Weq{e-1-83-7}{7}{R_m, R_{m-1} \ldots R_1, R_0}
\emph{as few initial members as possible vanish, and no two consecutive members among those that follow vanish; $\varrho$ is then the number of vanishing initial members, $\nu$ the number of changes of sign, and $\pi = m - \nu - \varrho$.}

Finally, we can also count the changes of sign in the sequence \Go{\Here-e-1-83-7}{(7)} from right to left, that is, we find the same number of changes of sign if we write the sequence in reverse order.

\WSec{1}{84}{Application to the Bezoutiant.}{Application to the Bezoutiant.}
Our detailed discussion of the inertia of quadratic forms had just one purpose: to determine the number of real and imaginary roots of an algebraic equation by counting the positive and negative squares of the Bezoutiant. If $n$ is the degree of the equation, its Bezoutiant is a quadratic form in $n - 1$ variables, and in \Go{\Here-s-1-73}{\S~73} we formed it in full for $n = 3, 4, 5$
\NFolio{1}{266}and learned how we can calculate it in other cases as well.

We have already noted that the Bezoutiant is not a general quadratic form, but has the particular feature that the number $\nu$ of its negative squares can never be greater than $\frac{1}{2}n$. This feature must find expression in certain inequalities among the coefficients, but these are not yet known. It is only in the case $n = 3$ that we can give the algebraic character of this restriction in full.

For the cubic equation
\[f(x) = a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0,\]
the Bezoutiant, by \Go{\Here-e-1-73-13}{\S~73, (13)}, is nothing other than the Hessian covariant
\[-\tfrac{2}{3} H(t_1, t_0) = -\tfrac{2}{3}(A_0 t_1^2 + A_1 t_1 t_0 + A_2 t_0^2).\]

Now if $D$ is the discriminant, so that
\[3D = 4A_0 A_2 - A_1^2,\]
we have the relation [\Go{\Here-e-1-62-4}{\S~62, (4)}, \Go{\Here-e-1-62-12}{(12)}]
\[4H^3 + Q^2 + 27Df^2 = 0.\]
So if we set $t_0 = 0$ in it, we find
\Weq{}{1}{4A_0^3 + q_0^2 + 27Da_0^2 = 0,}
where
\[q_0 = 27a_0^2 a_3 - 9a_0 a_1 a_2 + 2a_1^3\text{.}\]
This relation shows that $A_0$ and $D$ cannot both be positive, and hence that the form $-H$ \emph{cannot be decomposed into two negative squares}.

We will also apply the general theorem \Go{\Here-s-1-83}{of the preceding section} to the biquadratic equation, which for simplicity we take in the form
\Weq{}{2}{x^4 + ax^2 + bx + c = 0.}
To form the coefficients of the Bezoutiant, we must replace
\[a_0,\ a_1,\ a_2,\ a_3,\ a_4\]
in the formulas of \Go{\Here-e-1-73-14}{\S~73, (14)}, with
\[1,\ 0,\ a,\ b,\ c.\]
This gives us
\[\begin{aligned}
&B_{2,2} = -2a, \quad B_{1,1} = a^2 - 4c, \quad B_{0,0} = -\tfrac{1}{4}(8ac - 3b^2), \\
&B_{0,1} = \tfrac{1}{2}ab, \quad B_{2,0} = -4c, \quad B_{1,2} = -3b.
\end{aligned}\]

\NFolio{1}{267}We arrange the determinant as follows:
\[\begin{vmatrix}
-2a, & -3b, & -4c \\
-3b, & a^2 - 4c, & \tfrac{1}{2} a b \\
-4c, & \tfrac{1}{2} a b, & -\tfrac{1}{4} (8ac - 3b^2)
\end{vmatrix}.\]
We then get the chain of principal subdeterminants
\Weq{}{3}{\tfrac{1}{4} D, \; -2a^3 + 8ac - 9b^2, \; -2a, \; 1,\Sic{1x63}}
where $D$ denotes the discriminant, which by \Go{\Here-e-1-64-11}{\S~64, (11)}, is determined by
\Weq{e-1-84-4}{4}{27 D = 4(a^2 + 12c)^3 - (2a^3 - 72ac + 27b^2)^2.}

This gives the criterion for all four roots to be real:
\Weq{e-1-84-5}{5}{D > 0, \quad -2a^3 + 8ac - 9b^2 > 0, \quad -2a > 0.}

This criterion appears to differ from, and is certainly less simple than, the one given in \Go{\Here-s-1-78}{\S~78}:
\Weq{e-1-84-6}{6}{D > 0, \quad a < 0, \quad a^2 - 4c > 0.}

But now we want to show that the two say exactly the same thing.

To begin with, it is immediately clear that \Go{\Here-e-1-84-6}{(6)} must hold if \Go{\Here-e-1-84-5}{(5)} holds, for
\[- 2a(a^2 - 4c) - 9b^2\]
cannot be positive when $a$ and $a^2 - 4c$ are negative. But to see, conversely, that conditions \Go{\Here-e-1-84-5}{(5)} follow from \Go{\Here-e-1-84-6}{(6)}, we must take the value of $D$ into account.

For brevity we set
\Weq{e-1-84-7}{7}{\alpha = -2a, \quad \beta = -6a^3 + 24ac - 27b^2, \quad \gamma = 3a^2 - 12c,}
so that conditions \Go{\Here-e-1-84-5}{(5)} read
\[\alpha > 0, \quad \beta > 0, \quad D > 0\]
and conditions \Go{\Here-e-1-84-6}{(6)} read
\[\alpha > 0, \quad \gamma > 0, \quad D > 0\text{.}\]
We must then show that if $\alpha$, $\gamma$, and $D$ are positive, $\beta$ must be positive as well. To do this, we use \Go{\Here-e-1-84-7}{(7)} to express $D$ in \Go{\Here-e-1-84-4}{(4)} in terms of $\alpha, \beta, \gamma$ and get
\[27 D = 4(\alpha^2 - \gamma)^3 - [2\alpha(\alpha^2 - \gamma) - \beta]^2.\]

If $D$ is positive, then by this formula $\alpha^2 - \gamma$ must certainly be positive. So if we set
\[\Folio{1}{268}\alpha^2 - \gamma = \delta^2,\]
then $\alpha^2 > \delta^2$, and hence, if we take $\delta$ positive,
\[\alpha > \delta\]
and
\[27 D = 4 \delta^6 - (2\alpha\delta^2 - \beta)^2.\]

From this we see that when $\beta$ is negative, $D$ cannot be positive; for if $\beta$ is negative, then
\[2\alpha\delta^2 - \beta > 2\alpha\delta^2 > 2\delta^3,\]
so $4\delta^6 - (2\alpha\delta^2 - \beta)^2$ is negative.

This proves directly that criteria \Go{\Here-e-1-84-5}{(5)} and \Go{\Here-e-1-84-6}{(6)} say exactly the same thing.

Under the geometric interpretation in \Go{\Here-s-1-78}{\S~78}, $\beta = 0$ means a surface of the third order that passes through the parabola $b = 0$, $\gamma = 0$, and that, as far as negative values of $a$ are concerned, lies entirely in the region of space where $D$ is negative.

To have an example of an equation of the fifth degree before us, let us consider the equation
\[x^5 + x^2 + a = 0.\]

Thus in our general expressions, \Go{\Here-s-1-73}{\S~73} or again \Go{\Here-e-1-74-2}{\S~74, (2)}, \Go{\Here-e-1-74-3}{(3)}, we must set
\[a_0, a_1, a_2, a_3, a_4, a_5 =\]
\[\Tight 1, 0, 0, 1, 0, a,\]
and we get for the determinant of the Bezoutiant
\[\begin{vmatrix}
-2a, & 0, & 0, & -5a \\
0, & \tfrac{6}{5}, & -5a, & 0 \\
0, & -5a, & 0, & -3 \\
-5a, & 0, & -3, & 0
\end{vmatrix}\]
and for the discriminant
\[D = 108 a + 3125 a^4.\]
A chain of principal subdeterminants is
\Weq{e-1-84-8}{8}{\frac{1}{5}D, \; 50a^3, \; \frac{-12a}{5}, \; -2a, \; 1.\Sic{1x64}}

The discriminant is negative when
\Weq{e-1-84-9}{9}{0 < -a < \sqrt[3]{\frac{108}{3125}},}
and otherwise positive, in particular positive for all positive $a$. We see that if the discriminant is positive there are always \emph{two}
\NFolio{1}{269}changes of sign in \Go{\Here-e-1-84-8}{(8)}, while if the discriminant is negative, when $a$ is negative as well, there is \emph{one} change of sign.

Thus as long as $a$ lies in the interval \Go{\Here-e-1-84-9}{(9)}, our equation has two imaginary roots; if it lies outside this interval, it has four imaginary roots, and never four real roots.

A purely numerical example is provided by the equation
\[x^5 - x^3 - 2x^2 - 2x - 1 = 0,\]
taken from the complex multiplication of elliptic functions.

For the determinant of the Bezoutiant we get from \Go{\Here-s-1-73}{\S~73}
\[\begin{vmatrix}
\dfrac{-4}{5}, & \dfrac{-3}{5}, & \dfrac{4}{5}, & 5 \\[6pt]
\dfrac{-3}{5}, & \dfrac{4}{5}, & \dfrac{33}{5}, & 8 \\[6pt]
\dfrac{4}{5}, & \dfrac{33}{5}, & \dfrac{46}{5}, & 6 \\[6pt]
5, & 8, & 6, & 2
\end{vmatrix},\]
and the chain of principal subdeterminants
\[\frac{47^2}{5}, \; \frac{94}{5}, \; -1, \; \frac{-4}{5}, \; 1,\]
so that the discriminant of our equation is $47^2$. Thus the equation has two pairs of imaginary roots and one real root. We need not calculate the second member of this chain, $94 : 5$, if we know the discriminant; indeed, knowing the negative sign of the next-to-last member is already enough to make the preceding decision about the reality of the roots.

\UnitStart{c-1-8}{1}{Chapter 8. Sturm’s theorem.}{Volume I, Chapter 8}
\NextFolio{1}{270}\ChapterHead{Eighth Chapter.}{Sturm's theorem.}
\WSec{1}{85}{Sturm's problem.}{Sturm’s problem.}
The question treated in the preceding chapter, that of the number of real roots of an equation, is a special case of a more general problem, which will occupy us in this chapter and is the basis for all methods of calculating approximate numerical values of the roots of equations.

The question is: \emph{How many real roots of a real numerical equation lie between two given real numerical values $a$ and} $b$?

Once this is settled, the next step is to narrow the bounds $a$, $b$ until only \emph{one root} of the given equation lies between them, and finally to bring them so close together that either one can be taken as an \emph{approximate value} of that root.

If we take $a = -\infty$, $b = +\infty$, or at least take $a$ negative and $b$ positive with magnitudes so large that no roots can lie beyond these bounds, then this problem coincides with the one treated in the preceding chapter, that of determining the number of all real roots.

Let us first show how the general problem can be reduced to the special one, and thus how the considerations of the preceding chapter answer, at least in principle, the question we have now raised. Let us first
\NFolio{1}{271}find the number of \emph{positive roots} of an equation $f(x) = 0$. If we set $x = y^2$, then to every \emph{real value} of $y$ there corresponds a positive value of $x$, and conversely to every positive value of $x$ there correspond two real, opposite values of $y$. \emph{The number of positive roots of $f(x) = 0$ is therefore half the number of real roots of} $f(y^2) = 0$. If we then set
\[y = \frac{x - a}{b - x},\]
as $x$ goes from $a$ to $b$, $y$ will run through positive values from $0$ to infinity. And if we use this substitution to transform $f(x)$ into $F(y)$, then $f(x) = 0$ will have as many roots between $a$ and $b$ as $F(y) = 0$ has positive roots, and hence half as many as $F(z^2) = 0$ has real roots. In fact, then, we have reduced our problem to finding the number of real roots of a certain other equation whose degree is twice that of the given equation. But this reduction does not give the solution in its simplest form, and we must look for a simpler answer to the question.

\WSec{1}{86}{Sturm chains.}{Sturm chains.}
The following consideration leads us to a solution of the problem we set ourselves in the preceding section.

Let $\alpha$ and $\beta$ be any two real numbers, with $\alpha < \beta$. Let $f(x)$ also be a given integral rational function of $x$, and let us determine how many of its roots lie in the interval $\Delta$
\[\alpha < x < \beta\text{.}\]
We assume that $\alpha$, $\beta$ are not themselves roots of $f(x) = 0$, so that $f(\alpha)$ and $f(\beta)$ are nonzero. In addition, for the moment let us assume that $f(x)$ has no multiple root, at least in the interval $\Delta$, so that $f(x)$ and $f'(x)$ do not vanish together for any value in the interval.

\NFolio{1}{272}Let us assume we can construct in some way a sequence of $m + 1$ continuous functions
\Weq{}{1}{f(x), f_1(x), f_2(x) \ldots f_m(x), \quad (\mathfrak{K})}
with the following properties:

1. \emph{No two consecutive functions $f_\nu$ are to vanish together in the interval $\Delta$}.

2. \emph{The last of them, $f_m(x)$, is not to vanish at all in the interval $\Delta$, and so is to keep a constant sign}.

3. \emph{If an intermediate member, say $f_\nu(x)$, vanishes for some $x$ in the interval $\Delta$, the two adjacent functions $f_{\nu-1}(x)$ and $f_{\nu+1}(x)$ are to have opposite signs at that value}.

4. \emph{If $f(x)$ vanishes in the interval $\Delta$, then $f_1(x)$, at this value of $x$, is to have the same sign as} $f'(x)$.

We will call such a sequence of functions ($\mathfrak{K}$) a \Example{150}Sturm chain. We will see later how to form it; first we will draw consequences from the definition.

For every value of $x$ for which none of the functions of ($\mathfrak{K}$) vanishes, each of these functions has a definite sign. We count a \emph{change of sign} every time that, as we go through the chain from left to right, a positive member is followed by a negative one or a negative member by a positive one. We denote the number of changes of sign (variations) thus counted for a given value of $x$ by $V(x)$. If an intermediate member $f_\nu(x)$ vanishes, then by condition 3 we are to count a change of sign in passing from $f_{\nu-1}(x)$ to $f_{\nu+1}(x)$.

If $\alpha$, $\beta$ are two values for which none of the functions $f_\nu$ vanishes, and we now let $x$ increase continuously from $\alpha$ to $\beta$, the number of changes of sign can alter only when one of the functions of ($\mathfrak{K}$) changes sign and hence passes through zero (by the assumed continuity).

But if this is an intermediate function, the number of changes of sign does not alter (by condition 3). For in
\[f_{\nu-1}, \; f_\nu, \; f_{\nu+1}\]
\NFolio{1}{273}there is always \emph{one} change of sign both before and after $f_\nu$ passes through zero, since $f_{\nu+1}$ and $f_{\nu-1}$ have opposite signs.

But when $f(x)$ passes through zero, one change of sign is lost in passing through $x$, by condition 4. For if $f(x)$ goes from negative to positive values, then (cf. \Go{\Here-s-1-32}{\S~32}) $f'(x)$, and hence $f_1(x)$, is positive, and the signs change as follows:
\[\begin{array}{c}
f(x), \; f_1(x) \\
- \quad + \\
+ \quad +.
\end{array}\]
If $f(x)$ goes from positive to negative values, then $f'(x)$ and $f_1(x)$ are negative, and the signs are as follows:
\[\begin{array}{c}
f(x), \; f_1(x) \\
+ \quad - \\
- \quad -.
\end{array}\]
Thus in both cases a \emph{change of sign} has been lost.

Now since $f_m(x)$ does not change sign by condition 2, it follows that $V(\alpha) - V(\beta)$ is equal to the number of roots of $f(x) = 0$ lying between $\alpha$ and $\beta$, or:

\emph{The number of roots of $f(x) = 0$ between $\alpha$ and $\beta$ is equal to the excess of the number of changes of sign in the chain at $x = \alpha$ over the number of changes of sign at $x = \beta$.}

If, at $x = \alpha$ or $x = \beta$, one or more of the intermediate functions of $(\mathfrak{K})$ should vanish, it makes no difference, by condition 3, whether we replace this vanishing value with a positive or a negative one.

\WSec{1}{87}{First example: spherical harmonics.}{First example: spherical harmonics.}
Before we turn to the general methods for forming Sturm chains, let us look at a few examples in which special circumstances furnish such chains.

\NFolio{1}{274}We begin with the so-called \Example{91}\emph{spherical harmonics}, which are much used in mathematical physics and mechanics.

By spherical harmonics we mean a system of integral rational functions of increasing degree, defined as follows:
\[\begin{array}{l}
P_0(x) = 1 \\
P_1(x) = x \\
P_2(x) = \frac{3}{2}(x^2 - \frac{1}{3}) \\
P_3(x) = \frac{5}{2}(x^3 - \frac{3}{5}x) \\
\text{\quad\quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad .}
\end{array}\]
\[\Tight P_n(x) = \frac{1\cdot 3 \ldots (2n-1)}{1\cdot 2 \ldots n}
\left(x^n - \frac{n(n-1)}{2(2n-1)}x^{n-2}
+ \frac{n(n-1)(n-2)(n-3)}{2\cdot 4(2n-1)(2n-3)}x^{n-4} - \cdots\right),\]
so that $P_n(x)$ is an integral rational function of the $n^{\text{th}}$ degree and, according as $n$ is even or odd, contains only even or only odd powers. Using the symbol $\Pi(n)$, we can also write the general expression for the spherical harmonics as
\Weq{e-1-87-1}{1}{P_n(x) = \sum\limits^{\mu} \frac{(-1)^\mu}{2^n}
\frac{\Pi(2n-2\mu)x^{n-2\mu}}{\Pi(\mu)\,\Pi(n-2\mu)\,\Pi(n-\mu)},}
where the sum over $\mu$ is to run from $\mu = 0$ as far as $n - 2\mu$ is not negative.

These functions satisfy the following relations, which we can verify by substituting expression \Go{\Here-e-1-87-1}{(1)} and simply comparing coefficients of like powers of $x$:
\Weq{e-1-87-2}{2}{\begin{aligned}
n P_n(x) - (2n-1) x P_{n-1}(x) + (n-1) P_{n-2}(x) &= 0 \\
P_1(x) - x P_0(x) &= 0
\end{aligned}}
and
\Weq{e-1-87-3}{3}{(1-x^2) P_n'(x) + n x P_n(x) - n P_{n-1}(x) = 0.}

From the last equation it follows, for $x = \pm 1$, that
\[\pm P_n(\pm 1) = P_{n-1}(\pm 1),\]
and hence
\Weq{e-1-87-4}{4}{P_n(1) = 1, \quad P_n(-1) = (-1)^n.}

Now from \Go{\Here-e-1-87-2}{(2)} and \Go{\Here-e-1-87-3}{(3)} it follows that the functions $P_n$, arranged in descending order starting at an arbitrary $m$,
\Weq{e-1-87-5}{5}{\Folio{1}{275}P_m, \; P_{m-1}, \; P_{m-2} \ldots P_0,}
have the properties of a Sturm chain on the interval from $-1$ to $+1$. For if $P_n$ and $P_{n-1}$ vanished together for some $x$, then by \Go{\Here-e-1-87-2}{(2)} $P_{n-2}$ would have to vanish, and hence $P_{n-3}$ and so on down to $P_0$, which is impossible since $P_0=1$. Thus condition 2 of \Go{\Here-s-1-86}{\S~86} is also satisfied on any interval.

If $P_{n-1}=0$, then by \Go{\Here-e-1-87-2}{(2)} $P_n$ and $P_{n-2}$ have opposite signs, as condition 3 of \Go{\Here-s-1-86}{\S~86} requires.

From \Go{\Here-e-1-87-3}{(3)} it follows that $P_n(x)$ and $P_n'(x)$ never vanish together, since otherwise $P_{n-1}(x)$ would have to vanish too. And finally, \Go{\Here-e-1-87-3}{(3)} shows that when $P_n(x)$ vanishes and $-1<x<1$, $P_n'(x)$ and $P_{n-1}(x)$ have the same sign.

If we now substitute the values $-1, +1$ for $x$ in \Go{\Here-e-1-87-5}{(5)}, it follows from \Go{\Here-e-1-87-4}{(4)} that at $x=-1$ every step in \Go{\Here-e-1-87-5}{(5)} gives a change of sign, while at $x=+1$ there is no change of sign at all; and from this it follows:

\emph{The equation $P_m(x)=0$ has $m$ real roots between $x=-1$ and $x=+1$, and since $P_m$ is of the $m^{\text{th}}$ degree, these are all its roots.}

But we can draw a conclusion that goes a little further. Take an interval $\Delta=(\alpha,\beta)$ containing two and no more roots $\xi, \eta$ of $P_m=0$. Then in passing from $\alpha$ to $\beta$, two changes of sign are lost in chain \Go{\Here-e-1-87-5}{(5)}. We take $\alpha$ so close to $\xi$, and $\beta$ so close to $\eta$, that $P_{m-1}(\alpha)$ has the same sign as $P_{m-1}(\xi)$ and $P_{m-1}(\beta)$ the same sign as $P_{m-1}(\eta)$. If $P_m$ goes from negative to positive in passing through $\xi$, then it goes from positive to negative in passing through $\eta$; so $P_m'(\xi)$, and hence $P_{m-1}(\xi)$ and $P_{m-1}(\alpha)$, are positive, while $P_m'(\eta)$, and hence $P_{m-1}(\eta)$ and $P_{m-1}(\beta)$, are negative. The reverse holds if $P_m$ goes from positive to negative in passing through $\xi$. We see from this that in passing from $\alpha$ to $\beta$, \emph{one} change of sign is lost in
\[P_m, \quad P_{m-1},\]
so in the same passage, and hence also in passing from $\xi$ to $\eta$, the chain
\[P_{m-1}, \quad P_{m-2} \ldots P_0\]
\NFolio{1}{276}must likewise lose \emph{one} change of sign. From this we conclude:

\emph{Between two consecutive roots of $P_m=0$ lies one and only one root of $P_{m-1}=0$.}

\WSec{1}{88}{Second example.}{Second example.}
As our second example we consider an equation that, for brevity, we will call the \emph{secular equation}, since it was the investigation of the secular perturbations of the planets that first led to it\footnote{Laplace, Histoire de l'Académie des Sciences 1772. Among more recent works one may compare Dziobek, Theorie der Planetenbewegung, Leipzig 1888.}. It is probably known elsewhere by this name too, but it also comes up in many other investigations, for example in finding the principal axes of a surface of the second degree, and in the theory of small oscillations. Its general analytic significance is that it gives a particular transformation, the so-called orthogonal transformation, of a quadratic form into a sum of squares. We will take the equation here as it stands, without reference to any application, and discuss it using our general theorems.

Let $a_{i,k}$, with $i$ and $k$ running through the indices $1, 2, 3 \ldots n$, be any system of real quantities, and assume
\Weq{}{1}{a_{i,k} = a_{k,i}.}
We consider the symmetric determinant
\Weq{}{2}{L_n(x) = \begin{vmatrix} a_{1,1}-x, & a_{1,2} & \ldots & a_{1,n} \\ a_{2,1}, & a_{2,2}-x & \ldots & a_{2,n} \\ \cdot & \cdot & \cdot & \cdot \\ a_{n,1}, & a_{n,2} & \ldots & a_{n,n}-x \end{vmatrix},}
which is an integral rational function of $x$ of the $n^{\text{th}}$ degree, in which $x^n$ has coefficient $(-1)^n$. The equation $L_n(x)=0$ is what we will study.

We form the chain of principal subdeterminants taken with alternating signs
\Weq{e-1-88-3}{3}{L_n(x), \; -L_{n-1}(x), \; L_{n-2}(x) \ldots, \; (-1)^{n-1}L_1(x), \; (-1)^n,}
\NFolio{1}{277}and will now show that, if we add the assumption \emph{that no two consecutive quantities in \Go{\Here-e-1-88-3}{(3)} vanish together}, we have a Sturm chain.

This is a simple consequence of the formula we already used for a similar purpose in \Go{\Here-s-1-82}{\S~82}, which we can write as
\Weq{e-1-88-4}{4}{L_k S_k - T_k^2 = L_{k-1} L_{k+1},}
where $S_k$ and $T_k$ are integral rational functions of $x$.

We need only show that the requirements of \Go{\Here-s-1-86}{\S~86}, 1 through 4, are met. Now 1 is included in the assumption, and 2 is met since the last member is equal to $\pm 1$. It follows from formula \Go{\Here-e-1-88-4}{(4)} that when $L_k=0$, $L_{k-1}$ and $L_{k+1}$ have opposite signs, so condition 3 is satisfied.

Only condition 4 remains. If we apply formula \Go{\Here-e-1-88-4}{(4)} to $k=n-1$, it reads
\[\frac{\partial L_n}{\partial a_{n,n}} \cdot \frac{\partial L_n}{\partial a_{n-1,n-1}} - \left(\frac{\partial L_n}{\partial a_{n,n-1}}\right)^2 = L_n L_{n-2},\]
and this shows that when $L_n=0$,
\[\frac{\partial L_n}{\partial a_{n,n}}, \quad \frac{\partial L_n}{\partial a_{n-1,n-1}}\]
\emph{have the same sign}; likewise we can conclude that all the principal subdeterminants of $L_n$,
\[\frac{\partial L_n}{\partial a_{i,i}},\]
have the same sign.

Now the derivative of $L_n$ is (cf. \Go{\Here-s-1-22}{\S~22})
\[L_n'(x) = -\sum\limits_{1,\,n}^{i} \frac{\partial L_n}{\partial a_{i,i}},\]
and thus for a value of $x$ at which $L_n(x)$ vanishes it has the opposite sign to $L_{n-1}$, just as requirement 4 demands. From this we get the theorem:

I. \emph{If $\alpha, \beta$ are two real values, $\alpha<\beta$, then the number of roots of $L_n(x)$ lying between $\alpha$ and $\beta$ equals the excess of the number of changes of sign in the chain \Go{\Here-e-1-88-3}{(3)} at $x=\alpha$ over the number of changes of sign at $x=\beta$.}

As we already noted, the highest power of $x$ occurring in $L_k(x)$ is
\[\Folio{1}{278}(-1)^k x^k,\]
and if the absolute value of $x$ is large enough, the sign of this term decides the sign of $L_k(x)$. So if we take for $\alpha$ a negative value of sufficiently large magnitude and for $\beta$ a sufficiently large positive value, in \Go{\Here-e-1-88-3}{(3)} we have nothing but changes of sign at $x=\alpha$ and nothing but successions of signs at $x=\beta$. Thus there will be $n$ roots between $\alpha$ and $\beta$, and from this follows the theorem:

II. \emph{The equation $L_n(x)=0$ has only real roots.}

But these two theorems are of limited use so long as we cannot dispense with the assumption that no two consecutive members of the chain of the $L_k$ vanish together. The following simple argument frees the theorem from this restriction.

Suppose $L_k$ vanishes for some value of $x$, but $L_{k-1}$ does not. We can then choose quantities $a_{k+1,i}$ that do not occur in $L_k$ so that $L_{k+1}$ does not vanish for this value of $x$; for $L_{k+1}$ cannot vanish identically for all $a_{k+1,i}$, since it contains the term
\[-a_{k+1,k}^2 L_{k-1}\]
[\Go{\Here-e-1-23-12}{\S~23, (12)}].

Thus if some consecutive members of the chain
\Weq{e-1-88-5}{5}{L_n, \; -L_{n-1}, \; L_{n-2} \cdots \pm L_1, \; \mp 1}
vanish for some value of $x$, we can alter the $a_{i,k}$ to derive another sequence
\Weq{e-1-88-6}{6}{L_n', \; -L_{n-1}', \; L_{n-2}' \cdots \pm L_1', \; \mp 1}
in which no two consecutive members vanish together for any value of $x$ (in the interval $\alpha \ldots \beta$).

At the same time, we can choose the $a_{i,k}'$ on which the $L'$ depend so that they differ from the $a_{i,k}$ \emph{by less than any prescribed quantity $\omega$}.

Now if the numbers $\alpha, \beta$ are chosen so that no member of sequence \Go{\Here-e-1-88-5}{(5)} vanishes at $x=\alpha$ or $x=\beta$, we can take $\omega$ so small that corresponding members of \Go{\Here-e-1-88-5}{(5)} and \Go{\Here-e-1-88-6}{(6)} have the same sign. Our theorem, however, determines the number of roots of $L_n'=0$ between $\alpha$ and $\beta$ from the signs of sequence \Go{\Here-e-1-88-6}{(6)}.

\NFolio{1}{279}On the other hand, we can also take $\omega$ so small that the roots of $L_n' = 0$ differ as little as we please from those of $L_n = 0$ (\Go{\Here-s-1-40}{\S~40}).

A double root of $L_n=0$ may indeed split into two simple roots of $L_n'=0$; but since $L_n'=0$ has no imaginary roots, these are real. The same holds when $L_n=0$ has multiple roots.

\emph{Theorems I and II thus remain valid when we drop the assumption that no consecutive members of the chain of the $L_k$ vanish together; only now the multiple roots must be counted with their multiplicities.}

\WSec{1}{89}{Sturm's functions.}{Sturm’s functions.}
After these particular examples, we turn to the procedure for constructing a Sturm chain in every case\footnote{Sturm, Mém. sur la résolution des équations numériques. Mém. de l'académie de Paris. Sav. étrang. VI, 1835. Extract in Bull. de Ferussac XI, 1829.}. The way these functions are formed is extraordinarily simple in principle, though in practice the procedure usually cannot be carried out.

We consider here only equations \emph{without multiple roots}, or else assume that before we apply the procedure, $f(x)$ has been freed of every factor it has in common with its derivative $f'(x)$.

If we then take
\Weq{}{1}{f_1(x) = f'(x),}
the condition in \Go{\Here-s-1-86}{\S~86}, 4, is certainly satisfied. We now proceed as if we were looking for the greatest common divisor of $f(x)$ and $f_1(x)$, reversing the sign of the remainder each time; thus by division we form the equations
\Weq{e-1-89-2}{2}{\begin{gathered}
f = q_1 f_1 - f_2\\
f_1 = q_2 f_2 - f_3\\
\cdots\cdots\\
f_{m-2} = q_{m-1} f_{m-1} - f_m,
\end{gathered}}
\NFolio{1}{280}in which $q_1, q_2 \ldots q_{m-1}$, as well as $f_1, f_2 \ldots f_m$, are integral rational functions of $x$. The degrees of the functions $f, f_1, f_2, \ldots f_m$ \emph{decrease}, so we can continue the operation until $f_m$ is constant, or at least no longer vanishes in the interval under consideration. That $f_m$ cannot be zero follows from the assumption that $f$ and $f_1$ have no common divisor.

That the sequence
\Weq{e-1-89-3}{3}{f,\, f_1,\, f_2 \ldots f_m}
really is a Sturm chain follows at once if we go through the criteria in \Go{\Here-s-1-86}{\S~86}, 1 through 4. For if two consecutive functions in \Go{\Here-e-1-89-3}{(3)} vanish together, then by \Go{\Here-e-1-89-2}{(2)} all those that follow vanish too; but this is impossible, since $f_m$ is nonzero.

If, however, $f_\nu(x) = 0$, it follows from \Go{\Here-e-1-89-2}{(2)} that
\[f_{\nu-1}(x) = -f_{\nu+1}(x),\]
which satisfies all the requirements of \Go{\Here-s-1-86}{\S~86}.

It goes without saying that we may multiply the functions in the sequence \Go{\Here-e-1-89-3}{(3)} by positive factors, for example by constant ones, without their ceasing to form a Sturm chain.

For $n=2$ we may therefore take the following as the Sturm functions:
\[\begin{gathered}
f(x) = x^2 + a x + b\\
f_1(x) = 2x + a\\
f_2(x) = a^2 - 4b.
\end{gathered}\]

\WSec{1}{90}{Hermite's solution of Sturm's problem.}{Hermite’s solution of Sturm’s problem.}
Another way to solve Sturm's problem, which leads to simpler results, at least as far as the details of the calculation are concerned, was taken by Hermite, who draws on the law of inertia of quadratic forms and on the Tschirnhausen transformation\footnote{Hermite, Remarques sur le théorème de M. Sturm. Comptes rendus of the Paris Academy, vol. 36 (1853).}.

\NFolio{1}{281}Let
\Weq{}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
be the given equation and
\Weq{}{2}{x_1,\, x_2 \ldots x_n}
its roots, which we assume to be \emph{distinct from one another}.

We use the functions
\Weq{}{3}{f_0(x),\, f_1(x),\, f_2(x) \ldots f_{n-1}(x)}
defined in \Go{\Here-s-1-68}{\S~68} and, taking $t_0, t_1 \ldots t_{n-1}$ to be independent variables, set, as we did there,
\Weq{}{4}{y = t_{n-1} f_0(x) + t_{n-2} f_1(x) + \cdots + t_1 f_{n-2}(x) + t_0 f_{n-1}(x).}

Let $y_1, y_2 \ldots y_n$ be the values that $y$ takes for $x = x_1, x_2 \ldots x_n$.

Now let $\alpha$ be an arbitrary real value, and set
\Weq{}{5}{H_\alpha = (x_1-\alpha)y_1^2 + (x_2-\alpha)y_2^2 + \cdots + (x_n-\alpha)y_n^2.}

This is a quadratic form in the $n$ variables $t$, and we want first to find the number of its negative and positive terms. If $x_1$ is a real root, so that $y_1$ is also real, the square $(x_1-\alpha)y_1^2$ is positive or negative according as $x_1$ is greater or less than $\alpha$. But if $x_1, x_2$ form an imaginary pair, then $y_1, y_2$ are also imaginary conjugates, and
\[(x_1-\alpha)y_1^2 + (x_2-\alpha)y_2^2\]
splits into a \emph{positive} and a \emph{negative} square. This follows as in \Go{\Here-s-1-79}{\S~79} if we set $y_1\sqrt{x_1-\alpha} = u+iv$, $y_2\sqrt{x_2-\alpha} = u-iv$.

It follows that the number $N_\alpha$ of negative squares in $H_\alpha$ is the number of imaginary pairs plus the number of real roots less than $\alpha$.

So if we take a second real number $\beta > \alpha$, form the function $H_\beta$, and denote the number of its negative squares by $N_\beta$, then the \emph{difference}
\[N_\beta - N_\alpha\]
is \emph{equal to the number of real roots between $\alpha$ and $\beta$.}

So we have a way to find this number, that is, to solve Sturm's problem, if we express the coefficients of the function $H_\alpha$ as functions of the coefficients of $f(x)$ and of $\alpha$, and then examine the number $N_\alpha$.

\NextFolio{1}{282}\WSec{1}{91}{Determination of Hermite's form $H$.}{Determination of Hermite’s form H.}
To determine the Hermite form $H$, we can use the methods we learned in Chapter VI. In \Go{\Here-s-1-72}{\S~72} we derived the formula:
\Weq{e-1-91-1}{1}{y f_s = E_{0,s} f_0 + E_{1,s} f_1 + \cdots + E_{n-1,s} f_{n-1}.}

Using the relations
\[x f_0 = f_1 - a_1,\quad x f_1 = f_2 - a_2, \ldots x f_{n-1} = -a_n,\]
we get from this
\Weq{e-1-91-2}{2}{\begin{aligned}
x y f_s &= E_{0,s} f_1 + E_{1,s} f_2 + \cdots + E_{n-2,s} f_{n-1}\\
&\quad - a_1 E_{0,s} - a_2 E_{1,s} - \cdots - a_n E_{n-1,s}.
\end{aligned}\Sic{1x65}}

So we determine one more sequence of functions $E_{-1,s}$ by the equation
\Weq{}{3}{a_0 E_{-1,s} + a_1 E_{0,s} + a_2 E_{1,s} + \cdots + a_n E_{n-1,s} = 0}
and then get from \Go{\Here-e-1-91-1}{(1)} and \Go{\Here-e-1-91-2}{(2)}
\Weq{e-1-91-4}{4}{\begin{aligned}
(x-\alpha) y f_s &= (E_{-1,s} - \alpha E_{0,s}) f_0 + (E_{0,s} - \alpha E_{1,s}) f_1 + \cdots\\
&\quad + (E_{n-2,s} - \alpha E_{n-1,s}) f_{n-1}.
\end{aligned}}

But the relation [\Go{\Here-e-1-72-7}{\S~72 (7)}]
\[a_0 t_{n+s} + a_1 t_{n+s-1} + \cdots + a_n t_s = 0\]
lets us express the function $E_{-1,s}$ in just the same way as the other $E$, giving us the following system of formulas [\Go{\Here-e-1-72-9}{\S~72, (9)}]:
\Weq{}{5}{\begin{aligned}
E_{-1,s} &= a_0 t_{n+s} + a_1 t_{n+s-1} + \cdots + a_s t_n\\
&= -a_{s+1} t_{n-1} \cdots - a_n t_s\\
E_{0,s} &= a_0 t_{n+s-1} + a_1 t_{n+s-2} + \cdots + a_s t_{n-1}\\
&= -a_{s+1} t_{n-2} \cdots - a_n t_{s-1}\\
E_{1,s} &= a_0 t_{n+s-2} + a_1 t_{n+s-3} + \cdots + a_s t_{n-2}\\
&= -a_{s+1} t_{n-3} \cdots - a_n t_{s-2}\\
&\;\vdots\\
E_{s-1,s} &= a_0 t_n + a_1 t_{n-1} + \cdots + a_s t_{n-s}\\
&= -a_{s+1} t_{n-s-1} \cdots - a_n t_0\\
E_{s,s} &= a_0 t_{n-1} + a_1 t_{n-2} + \cdots + a_s t_{n-s-1}\\
E_{s+1,s} &= a_0 t_{n-2} + a_1 t_{n-3} + \cdots + a_s t_{n-s-2}\\
&\;\vdots\\
E_{n-1,s} &= a_0 t_s + a_1 t_{s-1} + \cdots + a_s t_0.
\end{aligned}}

\NFolio{1}{283}If we introduce a second system of variables $\tau$ and set
\[z = \tau_{n-1} f_0 + \tau_{n-2} f_1 + \cdots + \tau_0 f_{n-1},\]
then from \Go{\Here-e-1-91-4}{(4)}, using the formulas [\Go{\Here-e-1-68-6}{\S~68, (6)}]
\[S(f_s) = (n-s)\,a_s,\]
we get
\Weq{e-1-91-6}{6}{\begin{aligned}
S[(x-\alpha)\,y\,z] &= n\,a_0 \sum\limits_{0,\,n-1}^{s} (E_{-1,s} - \alpha\,E_{0,s})\,\tau_{n-s-1} \\
&\quad + (n-1)\,a_1 \sum\limits_{0,\,n-1}^{s} (E_{0,s} - \alpha\,E_{1,s})\,\tau_{n-s-1} \\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
&\quad + a_{n-1} \sum\limits_{0,\,n-1}^{s} (E_{n-2,s} - \alpha\,E_{n-1,s})\,\tau_{n-s-1},
\end{aligned}}
and this becomes the function $H$ itself when we set $\tau = t$.

If we take the case $n = 3$ as an example, we get
\[\begin{aligned}
E_{-1,0} &= -a_1 t_2 - a_2 t_1 - a_3 t_0, & E_{0,0} &= a_0 t_2, \\
E_{-1,1} &= -a_2 t_2 - a_3 t_1, & E_{0,1} &= -a_2 t_1 - a_3 t_0, \\
E_{-1,2} &= -a_3 t_2, & E_{0,2} &= -a_3 t_1, \\
E_{1,0} &= a_0 t_1, & E_{2,0} &= a_0 t_0, \\
E_{1,1} &= a_0 t_2 + a_1 t_1, & E_{2,1} &= a_0 t_1 + a_1 t_0, \\
E_{1,2} &= -a_3 t_0, & E_{2,2} &= a_0 t_2 + a_1 t_1 + a_2 t_0,
\end{aligned}\]
and from this we can easily calculate the coefficients of the form $H$ by \Go{\Here-e-1-91-6}{(6)}:
\[\begin{aligned}
H_{2,2} &= -a_0 (a_1 + 3 a_0 \alpha) \\
H_{1,1} &= -3 a_0 a_3 - a_1 a_2 - 2(a_1^2 - a_0 a_2)\alpha \\
H_{0,0} &= -a_2 a_3 + (2 a_1 a_3 - a_2^2)\alpha \\
H_{1,0} &= -2 a_1 a_3 + (3 a_0 a_3 - a_1 a_2)\alpha \\
H_{2,1} &= -2 a_0 (a_2 + a_1 \alpha) \\
H_{0,2} &= -a_0 (3 a_3 + a_2 \alpha).
\end{aligned}\]

\WSec{1}{92}{The determinant of Hermite's form.}{The determinant of Hermite’s form.}
To find the number of negative squares of the form $H$, it is important to know its determinant. This determinant can be calculated in general as follows.

\NFolio{1}{284}If we set
\[H = \sum\limits_{0,\,n-1}^{i} \sum\limits^{k} H_{i,k}\, t_i\, t_k,\]
the coefficients $H_{i,k}$ whose determinant we are to form are given by formula \Go{\Here-e-1-91-6}{\S~91, (6)}. Indeed, $H_{i,k}$ is the coefficient of $t_i \tau_k$ in that formula, so
\[H_{i,k} = S(x-\alpha)\,f_{n-i-1}\,f_{n-k-1}.\]

By the multiplication theorem, however, the determinant of these $n^2$ quantities can be written in the form
\[\Delta =
\begin{vmatrix}
(x_1-\alpha)f_0(x_1), & (x_1-\alpha)f_1(x_1), & \dots & (x_1-\alpha)f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
(x_n-\alpha)f_0(x_n), & (x_n-\alpha)f_1(x_n), & \dots & (x_n-\alpha)f_{n-1}(x_n)
\end{vmatrix}
\times
\begin{vmatrix}
f_0(x_1), & f_1(x_1), & \dots & f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
f_0(x_n), & f_1(x_n), & \dots & f_{n-1}(x_n)
\end{vmatrix},\]
or, since
\[a_0 (x_1-\alpha)(x_2-\alpha)\cdots(x_n-\alpha) = (-1)^n f(\alpha),\]
in the form
\[\frac{(-1)^n f(\alpha)}{a_0}
\begin{vmatrix}
f_0(x_1), & f_1(x_1) & \dots & f_{n-1}(x_1) \\
\cdots & \cdots & \cdots & \cdots \\
f_0(x_n), & f_1(x_n) & \dots & f_{n-1}(x_n)
\end{vmatrix}^2.\]

The determinant of the $f_k(x_i)$ that still appears here is the product of the following two:
\[\begin{vmatrix}
a_0, & 0 & \dots & 0 \\
a_1, & a_0 & \dots & 0 \\
\cdots & \cdots & \cdots & \cdots \\
a_{n-1}, & a_{n-2} & \dots & a_0
\end{vmatrix}
\begin{vmatrix}
1, & x_1, & x_1^2 & \dots & x_1^{n-1} \\
1, & x_2, & x_2^2 & \dots & x_2^{n-1} \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
1, & x_n, & x_n^2 & \dots & x_n^{n-1}
\end{vmatrix}.\]

Now if $D$ denotes the discriminant of the function $f(x)$ (\Go{\Here-s-1-46}{\S~46}), the square of this product is equal to $a_0^2 D$, so for $\Delta$ we get
\Weq{}{1}{\Delta = (-1)^n a_0 f(\alpha)\, D.}

Since by assumption $D$ is not to vanish, $\Delta$ will vanish only if we take one of the roots of $f(x) = 0$ for $\alpha$, and this too is to be excluded.

Let us denote a chain of principal subdeterminants of $\Delta$, beginning with the one of lowest order, by
\[\Delta_1(\alpha),\ \Delta_2(\alpha), \dots, \Delta_n(\alpha) = \Delta.\]
\NFolio{1}{285}Then by \Go{\Here-s-1-83}{\S~83}, V, the number of changes of sign in
\Weq{e-1-92-2}{2}{1,\ \Delta_1(\alpha), \Delta_2(\alpha) \dots \Delta_n(\alpha)}
is equal to the number $N_\alpha$ of negative squares in $H$, and so, if we count the corresponding number $N_\beta$ in
\[1,\ \Delta_1(\beta), \Delta_2(\beta) \dots \Delta_n(\beta),\]
$N_\beta - N_\alpha$ is the number of roots of $f(x)$ lying between $\alpha$ and $\beta$.

For the cubic equation, the expressions follow from the end of the preceding section. We form the chain
\[a_0,\quad \frac{1}{a_0} H_{2,2},\quad \frac{1}{a_0}\left(H_{2,2} H_{1,1} - H_{1,2}^2\right),\quad \frac{1}{a_0} \Delta,\]
which obviously has the same number of changes of sign as \Go{\Here-e-1-92-2}{(2)}, and so get the four functions
\[\begin{aligned}
&a_0,\qquad -3 a_0 \alpha - a_1,\\
&2\alpha^2 a_0(a_1^2 - 3a_0 a_2) + \alpha(2a_1^3 + 9a_0^2a_3 - 7a_0a_1a_2)\\
&\quad + 3a_0a_1a_3 + a_1^2a_2 - 4a_0a_2^2,\qquad -f(\alpha)\,D.
\end{aligned}\]

As a check, if we take $\alpha = -\infty$, $\beta = +\infty$, and also set $a_0 = 1$, we get the signs
\[\begin{aligned}
1, &\quad +1, \quad (a_1^2 - 3a_2), \quad D,\\
1, &\quad -1, \quad (a_1^2 - 3a_2), \quad -D.
\end{aligned}\]

In counting, we must bear in mind that if $D$ is positive, $a_1^2 - 3a_2$ cannot be negative [\Go{\Here-e-1-47-8}{\S~47, (8)}].

\WSec{1}{93}{Outlines of the theory of characteristics.\footnote{Monatsberichte der Berliner Akademie, March and August 1869, February 1873, February 1878.}}{Outlines of the theory of characteristics.}
The theory of characteristics developed by Kronecker generalizes Sturm's theorems to an extraordinary extent: it pursues, for systems of equations in arbitrarily many variables, the same aim as Sturm's theorem. We shall consider only the simplest case, which we will use to bound the complex roots of an equation; here we also make unrestricted
\NFolio{1}{286}use of geometric intuition and of the notation of differential calculus.

We begin with two real functions $\varphi(x,y)$, $\psi(x,y)$, and take the real variables $x, y$ as rectangular coordinates in a plane. The equations
\Weq{}{1}{\varphi(x,y) = 0,\qquad \psi(x,y) = 0}
then represent two curves, which for short we call the curve $\varphi$ and the curve $\psi$. We assume for now that these curves are closed and do not extend to infinity. We also assume that $\varphi$ is \emph{negative} \emph{inside} the curve $\varphi$ and positive \emph{outside} it; likewise, $\psi$ is negative \emph{inside} $\psi$ and positive \emph{outside} it.

As Fig.~6 shows, let $\vartheta$ be the angle that the normal $n$ at any point of $\varphi$, drawn in the direction in which $\varphi$ increases, that is, outward, makes with the direction of the positive $x$-axis. Then if $\varphi'(x)$ and $\varphi'(y)$ are the partial derivatives of $\varphi$ and the square root is taken positive,
\[\cos\vartheta = \frac{\varphi'(x)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}},\qquad \sin\vartheta = \frac{\varphi'(y)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}}.\]

Let us draw the tangent $t$ so that it lies relative to the normal $n$ just described as the positive $y$-axis lies relative to the positive $x$-axis, and denote by $\xi$ the angle it makes with the positive $x$-axis. Then
\[\cos\xi = -\frac{\varphi'(y)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}},\qquad \sin\xi = \frac{\varphi'(x)}{\sqrt{\varphi'(x)^2 + \varphi'(y)^2}}.\]

If we call motion along $\varphi$ in the direction $t$ \emph{positive} and let $dx, dy$ be the projections of this motion, then $dx$ and $dy$ are proportional to and have the same signs as $-\varphi'(y)$, $\varphi'(x)$; and if $\Phi$ is any other function, then
\[d\Phi = \Phi'(x)\,dx + \Phi'(y)\,dy\]
has the same sign as the \emph{functional determinant}
\Weq{}{2}{[\varphi, \Phi] = \varphi'(x)\Phi'(y) - \varphi'(y)\Phi'(x).}

With the usual convention for the coordinate directions, the positive direction of motion is the one that keeps the interior of the region to the left.

\NFolio{1}{287}If, at one of the points of intersection of the curves $\varphi$, $\psi$, the positive direction of motion along $\varphi$ leads into the interior of $\psi$, then $d\psi$, and hence the functional determinant $[\varphi, \psi]$, is negative, and in the opposite case it is positive (Fig.~7). We call a point of intersection of $\varphi$ and $\psi$ an \emph{exit point} $A(\varphi, \psi)$ or an entry point $E(\varphi,\psi)$ according as
the positive direction of motion along $\varphi$ leads from the interior of $\psi$ to the exterior or from the exterior to the interior, and so we have the theorem:
\Weq{}{4}{\begin{array}{lll}
\text{at an } A(\varphi, \psi) & \text{we have} & [\varphi, \psi] > 0 \\
\text{\dito}\ \ \text{\dito} & E(\varphi, \psi) & \text{\dito}\ \ [\varphi, \psi] < 0.
\end{array}}

\FigLine{\Fig{6}\hfil \Fig{7}}

There are as many $A(\varphi, \psi)$ as $E(\varphi, \psi)$; and if we interchange $\varphi$ and $\psi$, then the $A(\varphi, \psi)$ and $E(\varphi, \psi)$ become $E(\psi, \varphi)$ and $A(\psi, \varphi)$.

The two functions $\varphi$, $\psi$ uniquely determine a region of the plane characterized by the fact that the product $\varphi\psi$ is negative in it. We shall call it the \emph{inner region $(\varphi, \psi)$ or} $(\psi, \varphi)$. In our Fig.~7 it is the hatched area.

\WSec{1}{94}{The characteristic of a system of three functions.}{The characteristic of a system of three functions.}
We now add a third function $f(x, y)$ to the two functions $\varphi$, $\psi$. The curve represented by the equation $f = 0$, or the curve $f$, is likewise to be closed and bounded,
\NFolio{1}{288}and we also assume that it passes through none of the points of intersection of $\varphi$ and $\psi$.

We give these three functions a definite cyclic order
\[f,\ \varphi,\ \psi,\]
so that $\psi$ is followed again by $f$, and associate with this order a definite direction of motion along each of the three curves, say the positive one. We stipulate that with the reverse order
\[f,\ \psi,\ \varphi\]
we associate, on each of the three curves, the opposite direction of motion, that is, the negative one.

Now, with the first order, we traverse the curve $f$ in the positive direction and watch for the points of intersection of $f$ and $\varphi$. We call such a point an exit point $A(f; \varphi, \psi)$

\FigLine{\Fig{8}}

if the positive direction along $f$ leads from inside the inner region $(\varphi, \psi)$ to outside it, and an entry point $E(f; \varphi, \psi)$ if it leads from outside to inside.

In Fig.~8 the points $a$ are the exit points; the point $e$ is an entry point.

The total number of entry and exit points is the same as the number of points of intersection of $f$ and $\varphi$, and so, since both curves are closed, it is an \emph{even number}. If $a$ is the number of points $A(f; \varphi, \psi)$ and $e$ the number of points $E(f; \varphi, \psi)$, then $e - a$ is also an even number and
\[\tfrac{1}{2}(e - a) = k\]
is an integer, which, following Kronecker, we call the \Example{16}\emph{characteristic of the system of functions} $f$, $\varphi$, $\psi$. (In the case of Fig.~8 it is equal to $-1$.)

If we interchange the functions $f$, $\varphi$, $\psi$ cyclically, we get three ways of determining the characteristic; and if we reverse the order, replacing the positive directions by the negative ones as agreed, we get three more. If we now use the symbols $A(f; \varphi, \psi)$, $E(f; \varphi, \psi)$ also to denote the numbers of the corresponding points, these determinations are
\[\Folio{1}{289}\begin{array}{ll}
1. & \tfrac{1}{2}\big[E(f; \varphi, \psi) - A(f; \varphi, \psi)\big], \\
2. & \tfrac{1}{2}\big[E(\varphi; \psi, f) - A(\varphi; \psi, f)\big], \\
3. & \tfrac{1}{2}\big[E(\psi; f, \varphi) - A(\psi; f, \varphi)\big], \\
4. & \tfrac{1}{2}\big[E(f; \psi, \varphi) - A(f; \psi, \varphi)\big], \\
5. & \tfrac{1}{2}\big[E(\psi; \varphi, f) - A(\psi; \varphi, f)\big], \\
6. & \tfrac{1}{2}\big[E(\varphi; f, \psi) - A(\varphi; f, \psi)\big],
\end{array}\]
\emph{and the fundamental theorem is that all six determinations give the same number.}

To prove this, we traverse the curve $f$ in the positive direction and watch for all the points of intersection with $\varphi$ and $\psi$. The path along the curve $f$ must enter the inner region $(\varphi, \psi)$ as often as it leaves it, since it must return to its starting point. Now the curve $f$ enters at the points $E(f; \varphi, \psi)$ and $A(f; \psi, \varphi)$ and leaves at the points $A(f; \varphi, \psi)$ and $E(f; \psi, \varphi)$. Thus
\[E(f; \varphi, \psi) + A(f; \psi, \varphi) = A(f; \varphi, \psi) + E(f; \psi, \varphi),\]
which proves that 1 and 4 agree.

\FigLine{\Fig{9}}

If, second, we traverse the curve $\varphi$ in the negative direction and look at its points of intersection with $f$, we find that every point $E(f; \varphi, \psi)$ is also a point $E(\varphi; f, \psi)$, and every point $A(f; \varphi, \psi)$ a point $A(\varphi; f, \psi)$. For in Fig.~9, where the point $\alpha$ represents any one of the points of intersection of $f$ and $\varphi$, this point is an $E(f; \varphi, \psi)$ and an $E(\varphi; f, \psi)$ if $\psi$ is positive at $\alpha$, and an $A(f; \varphi, \psi)$ and an $A(\varphi; f, \psi)$ if $\psi$ is negative at $\alpha$.

It follows that 1 agrees with 6. Applying the first argument again, we see that 6 agrees with 2, then by the second argument that 2 agrees with 5, and finally by the first that 5 agrees with 3, \emph{so all six expressions agree.}

We are therefore entitled to call the number so determined simply the \emph{characteristic of the system of functions} $(f, \varphi, \psi)$.

\NextFolio{1}{290}\WSec{1}{95}{Relation of the characteristic to the points of intersection.}{Relation of the characteristic to the points of intersection.}
We must now bear in mind that calling the points of intersection of two curves entry or exit points means something essentially different in \Go{\Here-s-1-93}{\S~93} and in \Go{\Here-s-1-94}{\S~94}. In the former, only the relation of the points to the two curves that intersect was considered, while in \Go{\Here-s-1-94}{\S~94} their relation to a third curve also came into play; this is fully expressed by the notations we have chosen, $E(\varphi, \psi)$, $A(\varphi, \psi)$ and
$E(f; \varphi, \psi)$, $A(f; \varphi, \psi)$. But now we must look more closely at how the two ways of designating the points are related.

\FigLine{\Fig{10}}

For clarity we choose a somewhat simpler figure than before, one that also illustrates every possible case (Fig.~10).

At a point $E(\varphi, \psi)$ the curve $\varphi$ enters the region enclosed by the curve $\psi$, that is, $\psi$ goes from positive to negative values. If at the same time $f$ is positive, this point is an $E(\varphi; \psi, f)$, like point 1 in our figure; but if $f$ is negative, it is an $A(\varphi; \psi, f)$, like point 3. So we have:
\[\begin{array}{ll}
\text{A point } E(\varphi, \psi) \text{ is an} & \\
\quad E(\varphi; \psi, f), \text{ if } f > 0, & \text{(point 1 of Fig.~10)} \\
\quad A(\varphi; \psi, f), \text{ if } f < 0, & \text{(point 3 of Fig.~10).} \\
\text{A point } A(\varphi, \psi) \text{ is an} & \\
\quad E(\varphi; \psi, f), \text{ if } f < 0, & \text{(point 2 of Fig.~10)} \\
\quad A(\varphi; \psi, f), \text{ if } f > 0, & \text{(point 4 of Fig.~10).}
\end{array}\]

Now at the points $E(\varphi, \psi)$ the functional determinant $[\varphi, \psi]$ is negative, and at $A(\varphi, \psi)$ it is positive (\Go{\Here-s-1-93}{\S~93}), so we can sum up what we have proved as follows:

$E(\varphi; \psi, f)$ is the number of points of intersection of $\varphi$, $\psi$ at which $[\varphi, \psi]\, f < 0$,

$A(\varphi; \psi, f)$ is the number of points of intersection of $\varphi$, $\psi$ at which $[\varphi, \psi]\, f > 0$;
\NFolio{1}{291}so the characteristic is half the excess of the first number over the second.

We can put this theorem in the following form, which shows it to be entirely independent of relative magnitudes and to depend only on the relative positions of the curves and their points of intersection.

If we mark the points of intersection of $\varphi$, $\psi$ with the symbols $\alpha$ and $\varepsilon$ according as they are exit points $A(\varphi,\psi)$ or entry points $E(\varphi,\psi)$, and likewise with $\alpha$ and $\varepsilon$ according as they lie outside or inside the curve $f$, and then give the points $\alpha,\varepsilon$ and $\varepsilon,\alpha$ the \emph{character} $+1$, and the points $\alpha,\alpha$ and $\varepsilon,\varepsilon$ the \emph{character} $-1$\footnote{Kronecker means something else by the character of a point.}, then \emph{the characteristic of the system of functions $(f,\varphi,\psi)$ is equal to half the sum of the characters of all the points of intersection of} $\varphi,\psi$.

The theorems and definitions we have given here still hold without change when the curves under consideration consist of several paths, each closed in itself; the curves may also have double points. We need only be able to tell unambiguously whether any direction of motion on one of the curves is to count as positive or negative, that is, each part of a curve $f$ or $\varphi$ or $\psi$ must separate regions of the plane in which the functions $f$ or $\varphi$ or $\psi$ have opposite signs.

The only cases to exclude are those in which one curve passes through a double point of another, or the curves touch, or the three curves $f$, $\varphi$, $\psi$ pass through a \emph{single} point; for in these cases it would be doubtful whether to call a point an entry point or an exit point.

If the curves extend to infinity, then to apply our theorems we must close them by adding arbitrary pieces of curve, as we shall see in the next section.

\NextFolio{1}{292}\WSec{1}{96}{Using characteristics to enclose the complex roots of an equation.}{Using characteristics to enclose the complex roots of an equation.}
Now let
\[z = x + y i\]
be a complex variable and
\Weq{e-1-96-1}{1}{F(z) = \varphi(x,y) + i\,\psi(x,y)}
an integral rational function of $z$ with real or complex coefficients, with $\varphi(x,y)$, $\psi(x,y)$ real functions of the real variables $x, y$. We assume that $F(z)$ and $F'(z)$ do not vanish together. $F(z)$ vanishes only at the points of intersection of the two curves $\varphi$ and $\psi$. Differentiating \Go{\Here-e-1-96-1}{(1)} gives
\[F'(z) = \varphi'(x) + i\,\psi'(x) = -\,i\,\varphi'(y) + \psi'(y),\]
hence
\Weq{}{2}{\varphi'(x) = \psi'(y), \quad \varphi'(y) = -\,\psi'(x),}
and consequently
\Weq{}{3}{\begin{aligned}
[\varphi,\psi] &= \varphi'(x)\,\psi'(y) - \varphi'(y)\,\psi'(x)\\
&= \varphi'(x)^2 + \varphi'(y)^2 = \psi'(x)^2 + \psi'(y)^2.
\end{aligned}}

It follows that the functional determinant $[\varphi,\psi]$ is never negative and vanishes only where $\varphi'(x)$ and $\varphi'(y)$, and hence also $\psi'(x)$ and $\psi'(y)$, all vanish together.

But this never happens at a point of intersection of $\varphi$ and $\psi$, since $F(z)$ and $F'(z)$ would then vanish together there. On every part of the curve $\varphi$ or $\psi$, the sign of the function in the adjoining regions of the plane completely determines the positive direction of motion; even double points, if any, at which $\varphi$, $\varphi'(x)$, and $\varphi'(y)$ all vanish are no exception.

Since the functional determinant $[\varphi,\psi]$ is positive at every point of intersection of the curves $\varphi, \psi$, all these points are exit points $A(\varphi,\psi)$, and it follows that the curves $\varphi$ and $\psi$ cannot be closed but must extend to infinity, for otherwise an exit point would necessarily be followed by an entry point. In other respects, here too the curves $\varphi, \psi$ determine an inner region in which the product $\varphi\psi$ is negative.

\NFolio{1}{293}We now add to the two functions $\varphi, \psi$ a third function $f$ which, when set equal to zero, represents a \emph{closed curve}, and determine the characteristic of the system of functions in just the same way as before, by following the curve $f$:
\Weq{e-1-96-1-2}{1}{k = \tfrac{1}{2}\big[E(f;\varphi,\psi) - A(f;\varphi,\psi)\big] = \tfrac{1}{2}\big[E(f;\psi,\varphi) - A(f;\psi,\varphi)\big].}

Thus in Fig.~11, for example, the characteristic is $k = 2$.

\FigLine{\Fig{11}\hfil \Fig{12}}

To apply our theorems, we must close the curves $\varphi, \psi$ by adding arbitrary connections, all of which must run outside $f$. The characteristic of this system is then still given by \Go{\Here-e-1-96-1-2}{(1)}. As an example, we supplement Fig.~11 with Fig.~12, which shows these closing connections. Among the points of intersection added in this way, some may be exit points $A(\varphi,\psi)$ and others entry points $E(\varphi,\psi)$. We shall denote their numbers by
\[A'(\varphi,\psi), \quad E'(\varphi,\psi),\]
while $A(\varphi,\psi)$ denotes the number of points of intersection originally present. We must now always have
\Weq{e-1-96-2-2}{2}{A(\varphi,\psi) + A'(\varphi,\psi) = E'(\varphi,\psi).}
We divide the points $A(\varphi,\psi)$ into two groups $A_\alpha(\varphi,\psi)$, $A_\varepsilon(\varphi,\psi)$, the first lying outside $f$ and the second inside it. The points of intersection then have the following characters:
\[\Folio{1}{294}\begin{aligned}
A_\alpha(\varphi,\psi) &\quad -1,\\
A_\varepsilon(\varphi,\psi) &\quad +1,\\
A'(\varphi,\psi) &\quad -1,\\
E'(\varphi,\psi) &\quad +1.
\end{aligned}\]

Then, if for simplicity we leave out the notation $(\varphi,\psi)$ (\Go{\Here-s-1-95}{\S~95}), we have for twice the characteristic
\Weq{}{3}{-A_\alpha + A_\varepsilon - A' + E' = 2k;}
adding equation \Go{\Here-e-1-96-2-2}{(2)} to this gives
\Weq{}{4}{k = A_\varepsilon,}
that is, \emph{the characteristic is equal to the number of points of intersection of $\varphi, \psi$ lying inside $f$.}

So we have found a way to use the characteristic to determine how many roots of the equation
\[F(z) = 0\]
have their geometric images inside an arbitrarily given curve. The arbitrary connections added outside play no further part in this and can be left out altogether.

\WSec{1}{97}{Determination of the characteristic.}{Determination of the characteristic.}
To put the theorem proved above to use, we still have to show how to determine the characteristics in practice. For this purpose imagine the curve $f$ divided into arcs so that any one of them contains only one point of intersection with the curve $\varphi$ or one with the curve $\psi$. Let $a$ (Fig.~13) be the beginning of such an arc, $b$ its end, and $\xi$ the point of intersection of $f$ with $\varphi$ that lies in it. Then $\xi$ will be a point $E(f;\varphi,\psi)$ if the product $\varphi\psi$ is positive at $a$, and a point $A(f;\varphi,\psi)$ if $\varphi\psi$ is negative at $a$; and this gives us the
\NFolio{1}{295}means to determine the characteristic completely from the signs of the functions $\varphi, \psi$ at the points of division. But how to divide the curve $f$ into such arcs is what Sturm's theorem teaches us. For this purpose we imagine $x$ and $y$ expressed as functions of a variable $t$ which, along the curve $f$, runs through all real values from $-\infty$ to $+\infty$ (or even just through the values of a finite interval). Thus $\varphi$ and $\psi$ also become functions of the variable $t$, and we need only examine the locations of their roots by Sturm's theorem.

\FigLine{\Fig{13}}

\FigLine{\Fig{14}}

If, for example, as in Fig.~14, the curve $f$ is a circle with the equation
\[(x - \alpha)^2 + (y - \beta)^2 = \varrho^2,\]
we can set
\[x - \alpha = \varrho\, \frac{1 - t^2}{1 + t^2},\]
\[\Tight y - \beta = \varrho\, \frac{2t}{1 + t^2},\]
and $t$ runs through all values from $-\infty$ to $+\infty$ once as the point $x, y$ moves around the whole circle in the positive direction. When multiplied by a suitable power of $1 + t^2$, $\varphi$ and $\psi$ become integral rational functions of $t$ to which Sturm's theorem can be applied.

\WSec{1}{98}{Gauss's first proof of the fundamental theorem of algebra.}{Gauss’s first proof of the fundamental theorem of algebra.}
Gauss gave three different proofs of the fundamental theorem of algebra, that an equation of the $n^{\text{th}}$ degree has $n$ roots. The first, which appears in his doctoral dissertation and which he later developed further and presented in a different way, rests, though in a different guise,
\NFolio{1}{296}on the idea behind the concept of the characteristic\footnote{Gauss, Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores reales primi vel secundi gradus resolvi posse (1799). Beiträge zur Theorie der algebraischen Gleichungen (1849). Kronecker, Monatsberichte der Berliner Akademie, February 21, 1878.}. It is therefore fitting to close this chapter with an account of this proof.

So let $z = x + yi$ and let
\Weq{}{1}{F(z) = \varphi(x, y) + i\,\psi(x, y)}
be an integral rational function of $z$ of the $n^{\text{th}}$ degree with real or complex coefficients, in which $z^n$ has coefficient 1, so that
\Weq{}{2}{F(z) = z^n + a_1 z^{n-1} + a_2 z^{n-2} + \cdots + a_n.}

We again assume that $F(z)$ and $F'(z)$ have no common divisor, and the proof that $F(z)$ vanishes for $n$ values of $z$ now rests on the fact that if we choose a circle of sufficiently large radius for $f$, we can determine the characteristic of the system of functions $f, \varphi, \psi$ directly and find it equal to $n$. It follows by \Go{\Here-s-1-96}{\S~96} that inside the circle so chosen there are $n$ points $z$ at which $F(z)$ vanishes.

We use polar coordinates and, since $a_1, a_2, a_3 \dots a_n$ can also be complex, set
\[a_1 = p_1 e^{iq_1},\quad a_2 = p_2 e^{iq_2}, \dots a_n = p_n e^{iq_n},\]
\[\Tight z = R e^{i\vartheta},\]
where $p_1, p_2, \dots p_n, R$ are positive and the angles $q_1, q_2, \dots q_n, \vartheta$ can be chosen in any interval of length $2\pi$. This gives
\Weq{}{3}{\begin{aligned}
\varphi(x, y) &= R^n \cos n\vartheta + p_1 R^{n-1} \cos[(n-1)\vartheta + q_1] \\
&\quad + \cdots + p_n \cos q_n \\[4pt]
\psi(x, y) &= R^n \sin n\vartheta + p_1 R^{n-1} \sin[(n-1)\vartheta + q_1] \\
&\quad + \cdots + p_n \sin q_n,
\end{aligned}}
and we also form the derivatives with respect to $\vartheta$:
\Weq{}{4}{\Folio{1}{297}\begin{aligned}
\frac{d\varphi}{d\vartheta} &= -n R^n \sin n\vartheta - (n-1) p_1 R^{n-1} \sin[(n-1)\vartheta + q_1] \\
&\quad - \cdots - p_{n-1} \sin(\vartheta + q_{n-1}) \\[4pt]
\frac{d\psi}{d\vartheta} &= n R^n \cos n\vartheta + (n-1) p_1 R^{n-1} \cos[(n-1)\vartheta+q_1] \\
&\quad + \cdots + p_{n-1} \cos(\vartheta + q_{n-1}).
\end{aligned}
\Sic{1x66}}

We now divide the circumference of the circle of radius $R$ into $4n$ parts of angular size
\[2\omega = 2\,\frac{\pi}{4n},\]
starting at $\vartheta = -\omega$. The points of division are therefore
\[-\omega,\ \omega,\ 3\omega,\ 5\omega,\ \dots (8n - 3)\omega,\]
and we number the intervals in order $1, 2, 3 \dots 4n$. Fig.~15 shows this division for $n = 3$.

\FigLine{\Fig{15}}

In the intervals
\[1, 3, 5 \dots (4n - 1),\]
$\cos n\vartheta$ is greater in absolute value than $1 : \sqrt{2}$ and alternately positive and negative. In the intervals
\[2, 4, 6 \dots 4n,\]
$\sin n\vartheta$ is greater in absolute value than $1 : \sqrt{2}$ and likewise alternates in sign.

But we can take $R$ so large that in the intervals $1, 3, 5 \dots (4n - 1)$ the signs of $\varphi$ and $\dfrac{d\psi}{d\vartheta}$ agree with that of $\cos n\vartheta$, and in the intervals $2, 4, 6 \dots 4n$ the signs of $\psi$ and $-\dfrac{d\varphi}{d\vartheta}$\Sic{1x67} agree with that of $\sin n\vartheta$.

So since $\varphi$ changes sign in the intervals $2, 4, 6 \dots 4n$, it must pass through zero in each of them, and since the derivative $\dfrac{d\varphi}{d\vartheta}$ does not change sign, it can pass through zero only \emph{once} in \emph{each}.

\NFolio{1}{298}Likewise, we conclude that $\psi$ passes through zero once and only once in each of the intervals $1, 3, 5 \dots 4n - 1$. We thus have the division of the circumference called for in the preceding section to determine the characteristic, and since at the points of division $\omega,\Br  5\omega,\Br  9\omega \dots\Br  (8n - 3)\omega$\Sic{1x68} the product $\varphi\psi$ is positive, on the circumference there are only points $E(f; \varphi, \psi)$, and there are $2n$ of them; the number of roots of $F(z)$ is therefore $n$, as we set out to prove.

\UnitStart{c-1-9}{1}{Chapter 9. Estimation of the roots.}{Volume I, Chapter 9}
\NextFolio{1}{299}\ChapterHead{Ninth Chapter.}{Estimation of the roots.}
\WSec{1}{99}{The Budan-Fourier theorem.}{The Budan-Fourier theorem.}
The functions of the Sturm chains solve the problem of finding the number of roots of an equation between given limits completely and without exception; but actually calculating them is usually difficult and often impossible to carry out. A number of theorems are known for \emph{estimating} the number of roots between given limits. They give much simpler rules, though of course they do not answer the question completely, but give only a maximum that the number of roots cannot exceed. These rules are often very useful and sufficient in practice, and so they must not be left out here.

We first consider a procedure that goes back to Budan, but was then used and extended by Fourier\footnote{Budan, Nouvelle methode pour la résolution des équations numériques, (presented to the Paris Academy in 1803). Fourier, Analyse des équations déterminées. Paris 1831. For the history of this question, cf. Lagrange, Traité de la résolution des équations, Note VIII (Werke vol.~8).}.

In place of a Sturm chain, let us consider the sequence of derivatives of a real function $f(x)$ of the $n^{\text{th}}$ degree
\Weq{e-1-99-1}{1}{f(x),\ f'(x),\ f''(x)\ .\ .\ .\ f^{(n)}(x),}
in which $f^{(n)}(x)$ is therefore a constant that we assume to be nonzero and positive. Apart from a positive numerical factor, it is the coefficient of $x^n$ in $f(x)$.

\NFolio{1}{300}Let $\alpha$ and $\beta > \alpha$ again be two real numbers defining the interval $(\alpha, \beta)$ in which the real roots of $f(x)$ are to be counted.

We first assume that no two terms of the sequence \Go{\Here-e-1-99-1}{(1)} vanish together in the interval $(\alpha, \beta)$, and that no term of the sequence vanishes at $x = \alpha$, $x = \beta$.

Now let $x$ increase continuously from $\alpha$ to $\beta$. The pattern of signs in the sequence \Go{\Here-e-1-99-1}{(1)} can change only when one of the functions passes through zero. If $f^{(\nu)}(x)$ passes through zero at $x = \xi$, then $f^{(\nu)}(x)$ goes from negative to positive or from positive to negative values according as $f^{(\nu+1)}(x)$ is positive or negative, so one change of sign is lost between $f^{(\nu)}$ and $f^{(\nu+1)}$ in passing through $\xi$. This holds also when $f^{(\nu)}$ is the function $f(x)$ itself. But if $f^{(\nu)}$ is one of the derivatives, it is preceded by a function $f^{(\nu-1)}$, and since by assumption $f^{(\nu-1)}$ is not zero at $x = \xi$ and $f^{(\nu)}$ changes sign in passing through $\xi$, a change of sign is either lost or gained between $f^{(\nu-1)}$ and $f^{(\nu)}$ in passing through $\xi$. Thus when an interior term of the sequence \Go{\Here-e-1-99-1}{(1)} passes through zero, either the number of changes of sign stays the same or two changes of sign are lost.

But when $f(x)$ itself passes through zero, one change of sign is lost.

This gives us the theorem:

I. \emph{The number of roots of $f(x)$ lying between $\alpha$ and $\beta$ is at most the number of changes of sign lost between $\alpha$ and $\beta$, and if it is smaller, the difference is an even number.}

We can also put this in a formula:

If $V(x)$ is the number of changes of sign (variations) that the sequence \Go{\Here-e-1-99-1}{(1)} shows for any value $x$, then the number of roots lying between $\alpha$ and $\beta$ is
\Weq{}{2}{V(\alpha) - V(\beta) - 2h,}
where $h$ is a nonnegative integer.

The proof of theorem I still needs to be completed for the case in which several consecutive terms of the sequence \Go{\Here-e-1-99-1}{(1)} vanish together.

\NFolio{1}{301}Suppose, then, that for a value $\xi$ of $x$ between $\alpha$ and $\beta$ all the terms in the sequence
\Weq{e-1-99-3}{3}{f^{(\nu)}(x),\ f^{(\nu+1)}(x),\ .\ .\ .\ f^{(\nu+\mu-1)}(x),\ f^{(\nu+\mu)}(x)}
vanish except the last, and that the last, $f^{(\nu+\mu)}(x)$, has, say, a positive value.

We mark off two intervals $\delta_1$, $\delta_2$ around $\xi$, with all values of $x$ in $\delta_1$ less than $\xi$ and all those in $\delta_2$ greater than $\xi$, and take these intervals so small that the functions \Go{\Here-e-1-99-3}{(3)} vanish nowhere in them apart from $\xi$, so that $f^{(\nu+\mu)}(x)$ also remains positive.

Now when $f^{(\nu+\mu)}(x)$ is positive, $f^{(\nu+\mu-1)}(x)$ increases with $x$, so we have
\[\begin{array}{l}
f^{(\nu+\mu-1)}(x) \text{ in } \delta_1 \text{ negative,} \\
\text{in } \delta_2 \text{ positive.}
\end{array}\]

It follows that $f^{(\nu+\mu-2)}(x)$ decreases in $\delta_1$ and increases in $\delta_2$ and is therefore positive in both intervals. Continuing in this way, we find the pattern of signs in the sequence \Go{\Here-e-1-99-3}{(3)}:
\Weq{e-1-99-4}{4}{\begin{array}{ccccccc}
& f^{(\nu)}(x), & f^{(\nu+1)}(x), & f^{(\nu+2)}(x), & \ldots & f^{(\nu+\mu-1)}(x), & f^{(\nu+\mu)}(x) \\[4pt]
\delta_1, & (-1)^\mu & -(-1)^\mu & (-1)^\mu & \ldots & - & + \\[2pt]
\delta_2, & + & + & + & & + & +;
\end{array}\Sic{1x70}}
that is, on passing through $\xi$, every change of sign in the sequence \Go{\Here-e-1-99-3}{(3)} becomes a succession of signs, and $\mu$ changes of sign are lost in the sequence \Go{\Here-e-1-99-3}{(3)}.

If $f^{(\nu+\mu)}(\xi)$ is negative, all the signs in \Go{\Here-e-1-99-4}{(4)} are reversed, but otherwise the conclusion is the same.

Now if $\nu = 0$, that is, if $f^{(\nu)}(x)$ is the original function $f(x)$ itself, which then has a root of multiplicity $\mu$\Sic{1x69} at $\xi$, the sequence \Go{\Here-e-1-99-1}{(1)}, too, loses $\mu$ changes of sign on passing through $\xi$.

But if $\nu > 0$ and the function preceding $f^{(\nu)}(x)$, namely $f^{(\nu-1)}(x)$, is nonzero, we have the following signs:

1. $\mu$ even:
\[\begin{array}{ll}
\text{a)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x), & \text{b)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x) \\[2pt]
\delta_1,\quad + \quad + & \quad - \quad + \\[2pt]
\delta_2.\quad + \quad + & \quad - \quad +.
\end{array}\]

\NFolio{1}{302}2. $\mu$ odd:
\[\begin{array}{ll}
\text{a)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x), & \text{b)}\ f^{(\nu-1)}(x),\ f^{(\nu)}(x) \\[2pt]
\delta_1,\quad + \quad - & \quad - \quad - \\[2pt]
\delta_2,\quad + \quad + & \quad - \quad +.
\end{array}\]

Thus for even $\mu$ no change of sign is lost between $f^{(\nu-1)}$ and $f^{(\nu)}$, while for odd $\mu$ a change of sign is lost or one is gained. So on passing through $\xi$ in the sequence
\Weq{}{5}{f^{(\nu-1)},\ f^{(\nu)},\ f^{(\nu+1)}\ .\ .\ .\ f^{(\nu+\mu)}}
the loss of changes of sign is $\mu$ for even $\mu$ and $\mu \pm 1$ for odd $\mu$, and thus is always an \emph{even number} and never negative.

We can give these results an analytic form that is easy to take in and brings out their meaning more clearly.

As before, we denote by $V(x)$ the number of changes of sign in the sequence \Go{\Here-e-1-99-1}{(1)} for a given value of $x$, but now specify that if some terms of the sequence vanish for a value of $x$, they are simply skipped when we count the changes of sign. We can then regard $V(x)$ as a function of $x$ that can change only by whole numbers and is therefore discontinuous at the values of $x$ for which some terms of the sequence \Go{\Here-e-1-99-1}{(1)} vanish. We shall then denote by $V(x-0)$ and $V(x+0)$ the values of the function $V(x)$ immediately before and immediately after such a point. Now \Go{\Here-e-1-99-4}{(4)} shows that in all cases
\Weq{}{6}{V(\xi + 0) = V(\xi),}
and that, if $\xi$ is a root of $f(x)$ of multiplicity $\mu$,
\Weq{}{7}{V(\xi - 0) = V(\xi) + \mu + 2h,}
where $h$ is a nonnegative integer.

Thus, if for now we keep the assumption that none of the functions \Go{\Here-e-1-99-1}{(1)} vanishes at $x = \alpha$ or $x = \beta$, then $V(\alpha) - V(\beta)$ differs from the sum of all the numbers $\mu$, that is, from the number of roots lying in the interval $(\alpha, \beta)$, each counted according to its multiplicity, by an even, nonnegative number, \emph{and this removes the restriction on theorem I}.

\NFolio{1}{303}But we can also drop the assumption that none of the functions \Go{\Here-e-1-99-1}{(1)} vanishes at $\alpha$ and $\beta$, provided $\alpha$ and $\beta$ are not among the roots of $f(x)$.

For then our theorem applies to two values, the first a little greater than $\alpha$ and the second a little less than $\beta$, that enclose the same roots as $\alpha$ and $\beta$; that is, if we denote the number of these roots by $\mathfrak{z}$, we have
\[V(\alpha + 0) - V(\beta - 0) = \mathfrak{z} + 2h,\]
and since
\[V(\alpha + 0) = V(\alpha), \quad V(\beta - 0) = V(\beta) + 2h',\]
it follows that
\[V(\alpha) - V(\beta) = \mathfrak{z} + 2(h + h'),\]
which is again the expression of our theorem.

But if $\alpha$ or $\beta$ is itself a root of $f(x)$, then our theorem is correct only \emph{if these limiting values are not counted as part of the interval}.

The Budan-Fourier theorem does not, to be sure, give a completely certain answer about the number of roots in an interval as Sturm's theorem does, but in some cases it can take the place of Sturm's theorem. For if we have narrowed the interval $(\alpha, \beta)$ so far that \emph{no} change of sign or only \emph{one change of sign} is lost from $\alpha$ to $\beta$, it follows with certainty that in the first case there is no root in the interval, and in the second one and only one.

Thus Budan's sequence can isolate the roots completely only if several changes of sign are not lost at once when we pass through \emph{a single value} $\xi$. No matter how small we choose the interval $(\alpha, \beta)$, we cannot recognize this behavior with certainty, and so, if the roots have not been isolated after we have narrowed the interval a reasonable amount, we shall still have to turn to another procedure, ultimately to Sturm's theorem.

\NextFolio{1}{304}\WSec{1}{100}{Newton's rule.}{Newton’s rule.}
The procedure we are about to discuss supplements the preceding rule by letting us come closer to fixing the bounds of the roots exactly. It is due to Newton, but was not proved until Sylvester\footnote{Newton, Arithmetica universalis. Sylvester, Transactions of the R. Irish Academy, vol. 24 (1871). Phil. Mag., 4th ser., vol. 31. Cf. also Petersen, Theorie der algebr. Gleichungen. Copenhagen 1878.}.

Let
\Weq{}{1}{f(x) = a_0 x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0}
again be the equation to be investigated. Writing, as always, $\Pi(m)$ for the product $1\cdot 2\cdot 3 \ldots m$ and $f^{(\nu)}(x)$ for the $\nu^{\text{th}}$ derivative, we set
\Weq{e-1-100-2}{2}{f_\nu(x) = \frac{\Pi(n - \nu)}{\Pi(n)} f^{(\nu)}(x),}
\Weq{e-1-100-3}{3}{\Tight F_\nu(x) = f_\nu^2(x) - f_{\nu+1}(x) f_{\nu-1}(x),}
with the added stipulation that
\Weq{}{4}{F_0 = F = 1, \quad F_n = f_n^2,}
so that these are to be positive, which is what matters here.

For the derivatives of the functions $f_\nu$, $F_\nu$, we get from \Go{\Here-e-1-100-2}{(2)} and \Go{\Here-e-1-100-3}{(3)}
\Weq{}{5}{f_\nu'(x) = (n - \nu) f_{\nu+1},}
\Weq{e-1-100-6}{6}{\Tight f_\nu F_\nu'(x) = (n - \nu - 1)(F_\nu f_{\nu+1} + F_{\nu+1} f_{\nu-1}).}

Since positive numerical factors do not matter, we can replace Budan's sequence by the sequence of functions
\[f, f_1, f_2 \ldots f_n.\]

Newton's rule uses the double sequence
\Weq{e-1-100-7}{7}{\begin{array}{l}
f,\ f_1,\ f_2 \ldots f_n \\
F,\ F_1,\ F_2 \ldots F_n.
\end{array}}
\NFolio{1}{305}If we consider two successive terms of this double sequence, such as
\[\begin{array}{l}
f_\nu,\ f_{\nu+1} \\
F_\nu,\ F_{\nu+1},
\end{array}\]
at a value of $x$ at which none of the four functions vanishes, the following patterns of signs are possible:
\[\text{a)}\quad
\begin{array}{c}+\ +\\+\ +\end{array},\
\begin{array}{c}+\ +\\-\ -\end{array},\
\begin{array}{c}-\ -\\+\ +\end{array},\
\begin{array}{c}-\ -\\-\ -\end{array},\quad PP,\]
\[\Tight \text{b)}\quad
\begin{array}{c}+\ -\\+\ -\end{array},\
\begin{array}{c}+\ -\\-\ +\end{array},\
\begin{array}{c}-\ +\\+\ -\end{array},\
\begin{array}{c}-\ +\\-\ +\end{array},\quad VV,\]
\[\Tight \text{c)}\quad
\begin{array}{c}+\ +\\+\ -\end{array},\
\begin{array}{c}+\ +\\-\ +\end{array},\
\begin{array}{c}-\ -\\+\ -\end{array},\
\begin{array}{c}-\ -\\-\ +\end{array},\quad PV,\]
\[\Tight \text{d)}\quad
\begin{array}{c}+\ -\\+\ +\end{array},\
\begin{array}{c}+\ -\\-\ -\end{array},\
\begin{array}{c}-\ +\\+\ +\end{array},\
\begin{array}{c}-\ +\\-\ -\end{array},\quad VP.\]

We use the following expressions and symbols for these cases:

a) succession-succession (permanence-permanence) $PP$,

b) change-change (variation-variation) $VV$,

c) succession-change (permanence-variation) $PV$,

d) change-succession (variation-permanence) $VP$.

The two theorems we mean to prove are these:

II. \emph{The number of roots of $f(x)$ lying between $\alpha$ and $\beta$ is either exactly the number of change-successions lost in the double sequence \Go{\Here-e-1-100-7}{(7)} in passing from $\alpha$ to $\beta$, or less than that number by an even number.}

III. \emph{The number of roots of $f(x)$ lying between $\alpha$ and $\beta$ is either exactly the number of succession-successions gained in the double sequence \Go{\Here-e-1-100-7}{(7)} in passing from $\alpha$ to $\beta$, or less than that number by an even number.}

Of these two theorems, which do not always give the same upper bound for the number of roots, we shall use the one that gives the smaller upper bound.

\NFolio{1}{306}In proving this theorem we make the following assumptions, some of which we shall drop later.

1. $f(x)$ has no double or multiple roots.

2. No two neighboring functions $f_\nu(x)$ vanish for the same value of $x$.

3. Likewise, no two neighboring functions $F_\nu(x)$ vanish for the same value of $x$.

4. It follows from 2 [by formula \Go{\Here-e-1-100-3}{(3)}] that $f_\nu(x)$ and $F_\nu(x)$ do not vanish for the same value of $x$.

5. At $x = \alpha$ and $x = \beta$ themselves, none of the functions $f_\nu$, $F_\nu$ is to vanish.

The proof of theorems II and III now goes as follows:

Let $x$ increase continuously from $\alpha$ to $\beta$. The pattern of signs can change only when one of the functions $f_\nu$ or $F_\nu$ passes through zero, and all we need to do is see what effect such a passage has in the different cases. Let us first suppose that one of the intermediate functions $f$, say $f_\nu$, passes through zero, so that $0 < \nu < n$. According as $f_{\nu+1}$ is positive or negative, $f_\nu$ will increase or decrease. Thus in the first case $f_\nu(x - 0)$ will be negative and $f_\nu(x + 0)$ positive, and in the second the reverse. It further follows from \Go{\Here-e-1-100-3}{(3)} that when $f_\nu = 0$, $F_{\nu-1}$ and $F_{\nu+1}$ are positive, and $F_\nu$ has the opposite sign to $f_{\nu-1} f_{\nu+1}$. We put the possibilities that remain into a table, omitting the cases that arise from the ones listed by reversing the signs of all three functions $f_{\nu-1}$, $f_\nu$, $f_{\nu+1}$ at once, since they obviously give no different results. Only two cases are left:
\[\begin{array}{|c|ccc|}
 & \nu-1, & \nu, & \nu+1 \\ \hline
f(x-0) & + & - & + \\
f(x+0) & + & + & + \\ \hline
F & + & - & +
\end{array}
\qquad
\begin{array}{|ccc|}
\nu-1, & \nu, & \nu+1 \\ \hline
- & - & + \\
- & + & + \\ \hline
+ & + & +
\end{array}.\]

So in these cases we have
\[\begin{array}{|c|cc|}
x-0 & VV, & VV \\
x+0 & PV, & PV
\end{array}
\qquad
\begin{array}{|cc|}
PP, & VP \\
VP, & PP
\end{array}.\]

\NFolio{1}{307}\emph{Thus neither a $VP$ nor a $PP$ is lost or gained.}

But when $f(x)$ itself passes through zero, we may assume that $f_1(x)$ is positive, which is enough in view of the preceding remark, and then we have
\[\begin{array}{c|cc}
 & 0 & 1 \\ \hline
f(x-0) & - & + \\
f(x+0) & + & + \\ \hline
F & + & +
\end{array}
\text{.}\]

So here a $VP$ turns into a $PP$, that is, \emph{a $VP$ is lost and a $PP$ is gained.}

Finally, when $F_\nu$ passes through zero, where of course $0 < \nu < n$, this is what happens:

When $F_\nu = 0$, $f_{\nu-1}$ and $f_{\nu+1}$ must have the same sign, since otherwise $F_\nu$ would consist of two positive terms and could not vanish. Further, by \Go{\Here-e-1-100-6}{(6)}, $F_\nu'(x)$ has the same sign as the product $f_{\nu-1} f_\nu F_{\nu+1}$, so $F_\nu(x-0)$ has the opposite sign and $F_\nu(x+0)$ the same sign as that product.

Here too we can leave out of the list the cases that arise from the ones shown by reversing the signs of all three functions $F_{\nu-1}, F_\nu, F_{\nu+1}$ at once, which leaves the following cases:
\[\begin{array}{c|ccc||ccc}
f & \nu-1, & \nu, & \nu+1 & \nu-1, & \nu, & \nu+1 \\
 & + & + & + & + & + & + \\ \hline
F(x-0) & + & - & + & - & - & + \\ \hline
F(x+0) & + & + & + & - & + & +
\end{array}\]
\[\Tight \begin{array}{c|ccc||ccc}
f & \nu-1, & \nu, & \nu+1 & \nu-1, & \nu, & \nu+1 \\
 & + & - & + & + & - & + \\ \hline
F(x-0) & + & + & + & - & + & + \\ \hline
F(x+0) & + & - & + & - & - & +
\end{array}
\text{.}\]

The changes of sign in these four cases are:
\[\Folio{1}{308}\left|\begin{array}{c|cc|cc|cc|cc}
x-0 & PV, & PV & PP, & PV & VP, & VP & VV, & VP \\ \hline
x+0 & PP, & PP & PV, & PP & VV, & VV & VP, & VV
\end{array}\right|
\text{.}\]

In the first case two $PP$ are \emph{gained}; in the second and fourth cases nothing changes; in the third case two $VP$ are \emph{lost}.

This, then, proves theorems II and III.

We can drop assumptions 2 and 3, that no two neighboring functions in either of the sequences $f_\nu$ and $F_\nu$ are to vanish for the same $x$. For if we keep the first assumption, that there are no multiple roots, we can change the coefficients $a_\nu$ by amounts small enough that, first, assumptions 2 and 3 are satisfied and, second, the roots lying between $\alpha$ and $\beta$ change so little that none leaves the interval. Since the roots occur only singly, real roots cannot turn into imaginary ones in the process either.

We may leave open whether the theorem still holds in the case of multiple roots if they are counted correctly.

\WSec{1}{101}{Descartes's theorem.}{Descartes’s theorem.}
Descartes's theorem, which is also named after Harriot\footnote{Harriot, Artis analyticae praxis ad aequationes algebraicas resolvendas 1631. Gauss's Werke, vol.~III, p.~67. Lagrange, l. c.}, gives a rule for estimating the number of positive roots. We can view it simply as a special case of Budan's theorem, by taking $\alpha = 0$ and $\beta = \infty$, or at least taking the latter so large that for $x > \beta$ the functions
\Weq{e-1-101-1}{1}{f(x), f'(x), f''(x) \ldots f^{(n)}(x)}
all have the same sign. This sign agrees with that of the coefficient of the highest power of $x$ in $f(x)$ and may be taken to be positive.

If
\[f(x) = a_0 x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n,\]
\NFolio{1}{309}then at $x = 0$ the functions \Go{\Here-e-1-101-1}{(1)} take, apart from positive numerical factors, the values
\Weq{}{2}{a_n, a_{n-1}, a_{n-2} \ldots a_0,}
and so we have the theorem:

IV. \emph{The number of positive roots of the equation $f(x) = 0$ is equal to or less by an even number than the number of changes of sign in the sequence of coefficients of $f(x)$; any zero coefficients are simply skipped, and the root $x = 0$, if present, is not counted.}

To estimate the number of negative roots as well, we can either apply the Budan-Fourier theorem to the interval $(-\infty, 0)$, or replace $x$ by $-x$, that is, change the signs of $a_1, a_3, a_5 \ldots$ and then apply theorem IV.

We shall specialize Newton's criterion of \Go{\Here-s-1-100}{\S~100} in a similar way.

To this end, we note that
\[f_\nu(0) = \frac{\Pi(n-\nu)\,\Pi(\nu)}{\Pi(n)}\, a_{n-\nu},\]
and consequently
\[F_\nu(0) = \frac{\Pi(\nu)\,\Pi(\nu-1)\,\Pi(n-\nu)\,\Pi(n-\nu-1)}{\Pi(n)\,\Pi(n)}\left[\nu(n-\nu)\,a_{n-\nu}^2 - (\nu+1)(n-\nu+1)\,a_{n-\nu-1}\,a_{n-\nu+1}\right],\]
and further that the sequence of the $f_\nu(x)$ shows \emph{only successions of signs} at $x = +\infty$ and only changes of sign at $x = -\infty$.

If, then, we set
\Weq{}{3}{A_\nu = \nu(n-\nu)\,a_\nu^2 - (\nu+1)(n-\nu+1)\,a_{\nu-1}\,a_{\nu+1},}
\[\Tight A_0 = 1, \quad A_n = 1,\]
so that $A_\nu$ agrees with $F_{n-\nu}(0)$ apart from a positive factor, it follows that at $x = 0$ the double sequence \Go{\Here-e-1-100-7}{(7), \S~100}, written in reverse order, agrees in sign with
\Weq{e-1-101-4}{4}{\begin{array}{c}
a_0,\ a_1,\ a_2 \ldots a_n \\
A_0,\ A_1,\ A_2 \ldots A_n.
\end{array}}

In passing to $x = +\infty$ all changes of sign in the sequence $f(x), f_1(x) \ldots f_n(x)$ have been lost, and in passing to
\NFolio{1}{310}$x = -\infty$ all successions of signs have been lost; thus in the double sequence of the $f_\nu, F_\nu$ all $VP$ have been lost at $x = +\infty$, and all $PP$ at $x = -\infty$.

So by \Go{\Here-s-1-100}{\S~100}, II and III, we can state the following two theorems:

V. \emph{The number of positive roots of $f(x)$ is equal to or less by an even number than the number of change-successions in the double sequence \Go{\Here-e-1-101-4}{(4)}.}

VI. \emph{The number of negative roots of $f(x)$ is equal to or less by an even number than the number of succession-successions in the double sequence} \Go{\Here-e-1-101-4}{(4)}.

The sum of the numbers of $VP$ and $PP$, however, equals the number of successions of signs in the single sequence
\Weq{e-1-101-5}{5}{A_0, A_1, A_2 \ldots A_n,}
so we can combine V and VI into a single theorem:

VII. \emph{The total number of real roots of $f(x)$ is equal to or less by an even number than the number of successions of signs in the sequence} \Go{\Here-e-1-101-5}{(5)}.

The total number of changes of sign and successions of signs in the sequence \Go{\Here-e-1-101-5}{(5)} is equal to the number of real and imaginary roots taken together, namely $n$. For we must exclude here the case in which some terms of the sequence \Go{\Here-e-1-101-5}{(5)} vanish. Moreover, since the first and last terms of the sequence \Go{\Here-e-1-101-5}{(5)} have the same sign, the number of changes of sign in this sequence is even. So we can add to VII, without saying anything new, the theorem:

VIII. \emph{The number of imaginary roots of $f(x)$ is at least the number of changes of sign in the sequence} \Go{\Here-e-1-101-5}{(5)}.

As the last two theorems are stated, it does not matter whether some of the coefficients $a_1, a_2 \ldots a_n$ vanish, provided none of the $A_\nu$ is zero.

For the cubic equation
\[a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0,\]
we have
\[A_1 = 2(a_1^2 - 3a_0a_2),\]
\[\Tight A_2 = 2(a_2^2 - 3a_1a_3).\]
\NFolio{1}{311}So there are two changes of sign in the sequence
\[1,\ A_1,\ A_2,\ 1\]
if one or both of the two quantities $A_1$, $A_2$ are negative, and in those cases the equation has \emph{two imaginary roots}. But if $A_1$ and $A_2$ are positive, this theorem by itself does not decide the question; we must also consider the quantity
\[B = 9\,a_0\,a_3 - a_1\,a_2\]
and examine the sign of
\[3\,D = A_1\,A_2 - B^2\]
(\Go{\Here-s-1-62}{\S~62}).

For biquadratic equations we have to consider the three expressions:
\[\begin{aligned}
A_1 &= 3\,a_1^2 - 8\,a_0\,a_2,\\
A_2 &= 4\,a_2^2 - 9\,a_1\,a_3,\\
A_3 &= 3\,a_3^2 - 8\,a_2\,a_4.
\end{aligned}\]

If the signs are $-+-$ in that order, there are four imaginary roots. If all three signs are positive, there may be four, two, or no imaginary roots; in all other cases there are two or four imaginary roots.

\WSec{1}{102}{Jacobi's criterion.}{Jacobi’s criterion.}
To estimate the number of roots lying between two limits $\alpha$, $\beta$, Jacobi derived a criterion from Descartes's theorem. If, that is,
\Weq{}{1}{f(x) = 0}
is the given equation of the $n^{\text{th}}$ degree, and we want to decide how many roots it has between the two limits $\alpha$, $\beta$, then Jacobi\footnote{Observatiunculae ad theoriam aequationum algebraicarum pertinentes. Crelle's Journal, vol.~13. Gesammelte Werke, vol.~III.} sets
\Weq{}{2}{y = \frac{x-\alpha}{\beta-x},\qquad x = \frac{\alpha+\beta y}{1+y}}
and forms the equation
\Weq{}{3}{\Folio{1}{312}(1+y)^n f\left(\frac{\alpha+\beta y}{1+y}\right) = \varphi(y) = b_0\,y^n + b_1\,y^{n-1} + \cdots + b_n,}
in which the $b_0$, $b_1 \ldots b_n$ are homogeneous integral functions of the $n^{\text{th}}$ degree in $\alpha$ and $\beta$, and linear functions of the coefficients of $f(x)$. Now as $x$ increases from $\alpha$ to $\beta$, $y$ likewise increases from $0$ to $\infty$. Thus $\varphi(y)$ has exactly as many positive roots as $f(x)$ has roots between $\alpha$ and $\beta$.

So Descartes's theorem gives:

IX. \emph{The number of roots of $f(x)$ between $\alpha$ and $\beta$ is equal to or less by an even number than the number of changes of sign in the sequence}
\[b_0,\ b_1,\ b_2 \ldots b_n.\]

Thus whereas Budan's theorem requires us to count and compare the changes of sign in \emph{two sequences of values}, Jacobi's criterion requires only that we count the changes of sign in \emph{one sequence of values}.

In the same way we can recast Newton's rule by considering the quantities
\[B_\nu = \nu(n-\nu)\,b_\nu^2 - (\nu+1)(n-\nu+1)\,b_{\nu-1}\,b_{\nu+1},\]
and so we get the theorem:

X. \emph{The number of roots of $f(x)$ between $\alpha$ and $\beta$ is equal to or less by an even number than the number of change-successions in the double sequence}
\[\begin{aligned}
&b_0,\ b_1,\ b_2 \ldots b_n,\\
&B_0,\ B_1,\ B_2 \ldots B_n.
\end{aligned}\]

\WSec{1}{103}{Klein's geometric comparison of the various criteria.}{Klein’s geometric comparison of the various criteria.}
To compare the scope of the various criteria, Klein used a geometric interpretation, which we shall now discuss. Unless we are prepared to work with spaces of higher dimension and so give up the geometric intuition, we must
\NFolio{1}{313}limit ourselves here to the first few cases, and so we begin with the quadratic equations
\Weq{e-1-103-1}{1}{x^2 + a\,x + b = 0.}

If we take $a$ and $b$ as rectangular coordinates in a plane, each point of the plane is the image of one and only one quadratic equation, and conversely every quadratic equation with real coefficients has a point of the plane as its image.

The equation
\Weq{}{2}{a^2 - 4\,b = 0}
represents a parabola on which lie the images of the equations with equal roots. The interior points, that is, those lying in the hollow of the parabola, represent equations with imaginary roots, while the exterior points represent equations with real roots.

We now use \Go{\Here-s-1-89}{\S~89} to form the Sturm chain
\Weq{e-1-103-3}{3}{x^2 + a\,x + b,\quad 2\,x + a,\quad a^2 - 4\,b}
and examine the changes of sign. If $x$ is constant and $a$, $b$ are variable, then
\[x^2 + a\,x + b = 0\]
is the equation of the tangent to the parabola at the point
\[a = -2\,x,\quad b = x^2;\]
moreover, $x^2 + a\,x + b$ is positive in the part of the plane that also contains the parabola.

This tangent and the parabola divide the plane into four regions in which, as indicated in Fig.~16 (on the following page), the sequence \Go{\Here-e-1-103-3}{(3)} has 0, 1, or 2 changes of sign.

If, then, we set $x = \alpha$ and $x = \beta$, we get two such tangents and a division of the plane into four regions containing the points that represent equations with no roots, one root, or two roots between $\alpha$ and $\beta$. In Fig.~17 these four regions are marked with the corresponding numerals.

The distinction is between points from which no tangent, one tangent, or two tangents can be drawn to the parabola with their points of tangency between $\alpha$ and $\beta$. Fig.~17 thus distinguishes the various cases exactly and completely.

\NFolio{1}{314}If we now compare Budan's theorem with this, we have the three functions $f(x)$, $f'(x)$, $f''(x)$, that is,
\Weq{e-1-103-4}{4}{x^2 + a\,x + b,\quad 2\,x + a,\quad 1,}
to examine for changes of sign.

\FigLine{\Fig{16}\hfil \Fig{17}}

The two straight lines
\[x^2 + a\,x + b = 0,\quad 2\,x + a = 0\]
divide the plane into three regions in which the sequence \Go{\Here-e-1-103-4}{(4)} shows the changes of sign indicated in Fig.~18.

\FigLine{\Fig{18}\hfil \Fig{19}}

If we again take two values $x = \alpha$ and $x = \beta$, we get six regions, with the loss of changes of sign indicated in Fig.~19. So in the regions marked 0 and 1,
\NFolio{1}{315}the loss of changes of sign gives the right number of roots. In region 2, on the other hand, we cannot decide between two roots and none.

Now take Jacobi's criterion (\Go{\Here-s-1-102}{\S~102}). To estimate the number of roots lying between $\alpha$ and $\beta$, we must first transform equation \Go{\Here-e-1-103-1}{(1)} into
\[(\alpha+\beta y)^2+a(\alpha+\beta y)(1+y)+b(1+y)^2=0,\]
or
\[\begin{aligned}
&(\beta^2+a\beta+b)y^2+(2\alpha\beta+a(\alpha+\beta)+2b)y\\
&\quad{}+(\alpha^2+a\alpha+b)=0,
\end{aligned}\]
and then count the changes of sign in the three functions
\[\begin{aligned}
&\beta^2+a\beta+b\\
&2\alpha\beta+a(\alpha+\beta)+2b\\
&\alpha^2+a\alpha+b.
\end{aligned}\]
The first and third of these expressions, when set equal to zero, represent the two tangents to the parabola that we considered before. The middle one, $2\alpha\beta+a(\alpha+\beta)+2b$, vanishes for $a=-2\alpha$, $b=\alpha^2$ and for $a=-2\beta$, $b=\beta^2$, and so represents the line joining the two points $\alpha$, $\beta$, with the expression negative on the side that contains the point of intersection of the two tangents [at the point of intersection itself it equals $-(\beta-\alpha)^2$].

\FigLine{\Fig{20}}

Here we get five regions with zero, one, or two changes of sign, as Fig.~20 indicates.

We can see that this figure confines the uncertainty to a much smaller region than the preceding one does. From this point of view, then, Jacobi does not seem justified in preferring the Budan-Fourier criterion so decidedly to his own\footnote{Cf. F. Klein, Geometrisches zur Abzählung der reellen Wurzeln einer algebraischen Gleichung in Dyck's Catalog mathematischer Modelle (Munich 1892).}.

\NextFolio{1}{316}\WSec{1}{104}{Determination of an upper bound for the roots.}{Determination of an upper bound for the roots.}
In the third chapter we already made use of the theorem that we can always find a positive number greater than the absolute values of all the roots of a given equation. But what matters now is to find such an upper bound as simply and at the same time as accurately as possible.

We consider only the real roots at first, and so look for a positive number greater than the largest positive root of a given equation $f(x)=0$.

Budan's theorem gives us a way to find such a bound.

If we take the coefficient of the highest power of $x$ in $f(x)$ to be 1 (or at least positive), we can always take the positive number $\alpha$ so large that
\Weq{e-1-104-1}{1}{f(\alpha),\ f'(\alpha),\ f''(\alpha)\ldots f^{(n)}(\alpha)}
are all positive. Then in the sequence of functions
\[f(x),\ f'(x),\ f''(x)\ldots f^{(n)}(x),\]
no further change of sign is lost between $x=\alpha$ and $x=\infty$, so by theorem I no root of $f(x)$ can lie between $\alpha$ and $\infty$.

If we want a lower bound for the negative roots from the same theorem, we take the positive number $\beta$ so that
\Weq{}{2}{(-1)^n f(-\beta),\ (-1)^{n-1} f'(-\beta),\ \ldots f^{(n)}(-\beta)}
are all positive; then the equation $f(x)=0$ certainly has no negative root below $-\beta$.

This way of finding the bounds goes back as far as Newton.

Laguerre gave another way of finding an upper bound, which makes the calculation simpler\footnote{Laguerre, Nouvelles Annales d. math., 2nd ser., vol. XIX, 1880. Journal de math., 3rd ser., vol. IX, 1883.}.

Instead of the derivatives $f(x), f'(x), f''(x)\ldots$, he uses the functions $f_0(x),\Br  f_1(x),\Br  f_2(x),\Br  \ldots\Br  f_{n-1}(x)$, which have already served us well on several occasions,
\NFolio{1}{317}especially in the Tschirnhausen transformation.

We defined these functions in \Go{\Here-s-1-4}{\S~4} by
\[\begin{aligned}
f_0(x) &= 1\\
f_1(x) &= x+a_1\\
f_2(x) &= x^2+a_1x+a_2\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
f_{n-1}(x) &= x^{n-1}+a_1x^{n-2}+a_2x^{n-3}+\cdots+a_{n-1}\\
f(x)=f_n(x) &= x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_{n-1}x+a_n
\end{aligned}\]
and gave for them the recurrence formula
\[f_\nu(x)-xf_{\nu-1}(x)=a_\nu.\]

Now, as we have already shown in the passage cited, we have
\Weq{e-1-104-3}{3}{f(x)=(x-\alpha)\left[x^{n-1}f_0(\alpha)+x^{n-2}f_1(\alpha)+\cdots+f_{n-1}(\alpha)\right]+f(\alpha).}

A glance at this formula shows that if $\alpha$ is a number that makes the functions
\Weq{e-1-104-4}{4}{f_0(\alpha),\ f_1(\alpha),\ f_2(\alpha)\ldots f_{n-1}(\alpha),\ f(\alpha)}
positive, there can be no positive $x$ greater than $\alpha$ that makes $f(x)$ zero, since every term on the right-hand side of \Go{\Here-e-1-104-3}{(3)} is then positive.

So if we choose a positive $\alpha$ that makes the functions \Go{\Here-e-1-104-4}{(4)} all positive, it is an upper bound for the positive roots of $f(x)$.

In the same way we get a lower bound $-\beta$ for the negative roots if we choose the positive quantity $\beta$ so that
\Weq{}{5}{f_0(-\beta),\ -f_1(-\beta),\ f_2(-\beta),\ \ldots (-1)^n f(-\beta)}
are all positive.

This way of finding the bounds is simpler to use in calculations, but in some circumstances it gives less accurate bounds than Newton's method.

For if we differentiate \Go{\Here-e-1-104-3}{(3)} repeatedly with respect to $x$ and then set $x=\alpha$, we get, on the assumption that the quantities \Go{\Here-e-1-104-4}{(4)} are all positive, expressions for the derivatives $f'(x), f''(x), \ldots$\Sic{1x71} whose terms at $x=\alpha$ are all positive. So if the expressions \Go{\Here-e-1-104-4}{(4)} are positive, the derivatives \Go{\Here-e-1-104-1}{(1)} must all be positive too, whereas the converse need not hold.

\NFolio{1}{318}To find an upper bound for the absolute value of the imaginary roots that is valid even with complex coefficients, we consider the function
\[f(x)=x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\]
in which the coefficients $a_1, a_2\ldots a_n$ are real or imaginary. As before, we denote the absolute value of a complex quantity $a$ by $|a|$, and then, if we assume that the absolute value of $x$ is greater than 1, we have
\[\left| a_1+\frac{a_2}{x}+\cdots+\frac{a_n}{x^{n-1}} \right| <
|a_1|+|a_2|+\cdots+|a_n|=\alpha.\]

So if we take $x$ to have an absolute value greater than each of the two numbers 1 and $\alpha$, the expression
\[x^{1-n}f(x)=x+a_1+\frac{a_2}{x}+\cdots+\frac{a_n}{x^{n-1}}\]
cannot vanish, since the absolute value of $x$ is greater than the absolute value of the sum of all the other terms on the right-hand side.

So if we draw a circle centered at the origin, with radius $\alpha$ or 1 according as $\alpha$ is greater or less than 1, there are certainly no roots of $f(x)$ outside this circle.

\WSec{1}{105}{Estimation of the imaginary roots.}{Estimation of the imaginary roots.}
In \Go{\Here-s-1-96}{\S~96} we saw how the characteristic of a certain system of curves gives us the exact number of complex roots of an equation that lie inside a closed curve. This criterion, too, can be simplified if we no longer want the exact number of roots but only an upper bound for it, which in many cases is enough to determine the exact number as well.

Let, then, as in \Go{\Here-s-1-96}{\S~96},
\Weq{}{1}{F(z)=\varphi(x,y)+i\psi(x,y)\Sic{1x72}}
be a real or complex function of the complex argument
\NFolio{1}{319}$z = x + yi$, with $\varphi$ and $\psi$ real functions of $x$ and $y$, and let a closed curve $f$ now be drawn. We then have the theorem:

XI. \emph{If the curve $f$ is divided by the curve $\varphi$ into $2m$ segments in which $\varphi$ is alternately positive and negative, then the number of roots of $F(z)$ lying inside $f$ is at most $m$; and the same holds if $f$ is divided by $\psi$ into $2m$ such segments.}

The theorem follows directly from the characteristic theorem in \Go{\Here-s-1-96}{\S~96};\Sic{1x73} for by that theorem
\[k = \tfrac{1}{2}[E(f;\varphi,\psi) - A(f;\varphi,\psi)],\]
and if the curve $f$ is now intersected by the curve $\varphi$ at $2m$ points, then
\[m = \tfrac{1}{2}[E(f;\varphi,\psi) + A(f;\varphi,\psi)],\]
so
\[k = m - A(f;\varphi,\psi).\]

But by the theorem just cited, $k$ is the number of roots of $F$ lying inside $f$, and $A(f;\varphi,\psi)$ is in any case nonnegative. We can proceed in just the same way with the formula
\[k = \tfrac{1}{2}[E(f;\psi,\varphi) - A(f;\psi,\varphi)].\]

\WSec{1}{106}{Rolle's theorem.}{Rolle’s theorem.}
If the equation $f(x) = 0$ has two real roots $\alpha$ and $\beta$, the first of multiplicity $a$ and the second of multiplicity $b$, we can write
\Weq{e-1-106-1}{1}{f(x) = (x - \alpha)^a (x - \beta)^b f_1(x).}

Now if $\alpha < \beta$ and no root of $f(x) = 0$ lies between $\alpha$ and $\beta$, both $f(x)$ and $f_1(x)$ keep a constant sign throughout this interval. If we differentiate \Go{\Here-e-1-106-1}{(1)}, we get
\Weq{e-1-106-2}{2}{\Folio{1}{320}\dfrac{(x-\alpha)(x-\beta)f'(x)}{f(x)} = a(x-\beta) + b(x-\alpha) + (x-\alpha)(x-\beta)\dfrac{f_1'(x)}{f_1(x)}.}

The right-hand side of this expression is negative at $x = \alpha$, namely $a(\alpha - \beta)$, and positive at $x = \beta$, namely $b(\beta - \alpha)$, and so, as $x$ goes from $\alpha$ to $\beta$, it must cross zero once, or more generally an odd number of times. On the left-hand side of \Go{\Here-e-1-106-2}{(2)}, $(x-\alpha)(x-\beta)$ and $f(x)$ each keep a constant sign, and so $f'(x)$ must cross zero an odd number of times. This gives Rolle's theorem:

XII. \emph{If $\alpha$ and $\beta$ are two consecutive roots of $f(x) = 0$, then between $\alpha$ and $\beta$ (not counting the endpoints) there are an odd number of roots of $f'(x) = 0$, and hence at least one}.

Important consequences follow for the case in which the equation $f(x) = 0$ has \emph{only real roots}. If these are arranged in order of size as $\alpha, \beta, \gamma, \dots$, and $\alpha$ is a root of multiplicity $a$, $\beta$ one of multiplicity $b$, $\gamma$ one of multiplicity $c$, and so on, then $f'(x) = 0$ has a root of multiplicity $(a-1)$ at $\alpha$, one of multiplicity $(b-1)$ at $\beta$, and one of multiplicity $(c-1)$ at $\gamma$, and at least one real root between $\alpha$ and $\beta$, between $\beta$ and $\gamma$, and so on. But the total number of these roots is
\[a + b + c + \cdots - 1 = n - 1,\]
and since $f'(x)$ is of the $(n-1)^{\text{th}}$ degree, this minimum cannot be exceeded. This gives the theorem:

XIII. \emph{If $f(x) = 0$ has only real roots, then $f'(x) = 0$ also has only real roots, and those that do not coincide with multiple roots of $f(x)$ are simple roots separated by the roots of $f(x)$.}

If we apply this theorem repeatedly, we can generalize it as follows:

XIV. \emph{If $f(x)$ has only real roots, then $f'(x), f''(x), f'''(x) \dots$ also have only real roots. If one of these functions $f^{(\nu)}(x)$ has a root $\alpha$ of multiplicity $a$, and $a > 1$, then $\alpha$ is a root of $f(x)$ of multiplicity $(a+\nu)$.}

\NFolio{1}{321}These theorems can be substantially generalized by applying a linear transformation to them\footnote{Laguerre, Nouvelles Annales de Mathématiques, 2nd ser., vol.~19, 1880.}.

This is easier to do in homogeneous notation, taking $f(x,y)$ to mean a homogeneous integral function of the $n^{\text{th}}$ degree. If for an arbitrary value $\xi:\eta$ we form the polars of this function (\Go{\Here-s-1-60}{\S~60}),
\[P_1(x,\xi) = \frac{1}{n}\{\xi f'(x) + \eta f'(y)\}\]
\Weq{}{3}{\Tight P_2(x,\xi) = \frac{1}{n(n-1)}\{\xi^2 f''(x,x) + 2\xi\eta f''(x,y) + \eta^2 f''(y,y)\}}
\[\Tight P_3(x,\xi) = \frac{1}{n(n-1)(n-2)}\{\xi^3 f'''(x,x,x) + 3\xi^2\eta f'''(x,x,y) + 3\xi\eta^2 f'''(x,y,y) + \eta^3 f'''(y,y,y)\}\]
\[\Tight \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\]
these functions remain unchanged when we apply a linear transformation to $\xi, \eta$ and $x, y$ at the same time and replace $f$ and its derivatives by the corresponding transformed functions. A real linear transformation does not change whether the roots are real. Now if $\xi, \eta$ are real, we can choose the real linear substitution so that the transformed values are $\xi' = 1$, $\eta' = 0$; if we then also set $y = 1$, the polars become the derivatives of the function $f(x)$ with respect to $x$ (apart from numerical factors).

\emph{It follows that in theorems XIII and XIV the derivatives $f'(x), f''(x) \dots$ can be replaced by the polars $P_1(x,\xi), P_2(x,\xi) \dots$ for arbitrary real $\xi, \eta$.}

We apply this to the equation we get by setting the $(n-2)^{\text{th}}$ polar equal to zero:
\Weq{e-1-106-4}{4}{x^2 f''(\xi,\xi) + 2xy f''(\xi,\eta) + y^2 f''(\eta,\eta) = 0.}

If $f(x,y) = 0$ has only real roots, as we assume, then the quadratic equation \Go{\Here-e-1-106-4}{(4)} must also have real roots, that is, the Hessian determinant
\Weq{e-1-106-5}{5}{f''(\xi,\xi) f''(\eta,\eta) - f''(\xi,\eta)^2}
must be negative for all real $\xi, \eta$. It can vanish only
\NFolio{1}{322}if \Go{\Here-e-1-106-4}{(4)} has two equal roots, and by XIV this is possible only if $f(x,y)$ is the $n^{\text{th}}$ power of a linear function. In this case the determinant \Go{\Here-e-1-106-5}{(5)} vanishes identically: if, then, we set this case aside, it follows \emph{that for an equation with only real roots the equation we get by setting the Hessian determinant equal to zero has only imaginary roots.}

If we want to return to the inhomogeneous representation, we can use Euler's theorem to write
\Weq{}{6}{\begin{aligned}
xf'(x) + yf'(y) &= nf(x)\\
xf''(x,x) + yf''(x,y) &= (n-1)f'(x)\\
xf''(y,x) + yf''(y,y) &= (n-1)f'(y)
\end{aligned}}
and so eliminate $f'(y), f''(x,y), f''(y,y)$. Thus if we set $y = 1$, we get
\Weq{e-1-106-7}{7}{\begin{aligned}
f'(y) &= nf(x) - xf'(x)\\
f''(x,y) &= (n-1)f'(x) - xf''(x)\\
f''(y,y) &= n(n-1)f(x) - 2(n-1)xf'(x) + x^2 f''(x);
\end{aligned}}
so if we set
\Weq{}{8}{(n-1)H(x,y) = f''(x,x)f''(y,y) - f''(x,y)^2,}
we have
\Weq{e-1-106-9}{9}{H(x,y) = H(x) = nf(x)f''(x) - (n-1)f'(x)^2.}

$H(x)$ is of degree at most $2n-4$ in $x$.

\WSec{1}{107}{Laguerre's theorems on equations with only real roots.}{Laguerre’s theorems on equations with only real roots.}
We still want to see how Laguerre applied the theorems we have just derived to equations with only real roots.

Let $f(x) = 0$ be an equation of the $n^{\text{th}}$ degree with $n$ \emph{real} roots $\alpha, \alpha_1, \alpha_2 \dots$, which we assume to be \emph{distinct from one another}.

If $x$ is a variable quantity, we have the formula we have already used several times [\Go{\Here-e-1-14-11}{\S~14, (11)}]:
\Weq{}{1}{\Folio{1}{323}S\left(\frac{1}{x-\alpha}\right) = \frac{f'(x)}{f(x)},}
where the summation sign $S$ refers to the distinct roots $\alpha, \alpha_1, \alpha_2 \dots$. If we differentiate this once more with respect to $x$, it follows that
\Weq{}{2}{S\frac{1}{(x-\alpha)^2} = \frac{f'(x)^2 - f(x)f''(x)}{f(x)^2},}
and if we introduce the function $H$ [\Go{\Here-e-1-106-9}{\S~106, (9)}] on the right-hand side, we have
\Weq{e-1-107-3}{3}{S\frac{1}{(x-\alpha)^2} = \frac{f'(x)^2 - H(x)}{nf(x)^2}.}

If we apply to this formula a linear transformation under which an arbitrary other real value of the new variable corresponds to the value $x = \infty$, we get a more general formula, which we will first derive. We introduce homogeneous variables by replacing $x$ with $x:y$ and $\alpha$ with $\alpha:\beta$. This turns \Go{\Here-e-1-107-3}{(3)} into
\Weq{e-1-107-4}{4}{S\frac{\beta^2}{(x\beta - y\alpha)^2} = \frac{f'(x)^2 - y^2H(x,y)}{nf(x,y)^2};}
we now apply an arbitrary linear transformation:
\Weq{}{5}{\begin{aligned}
x &= ax' + by', & \alpha &= a\alpha' + b\beta', \\
y &= cx' + dy', & \beta &= c\alpha' + d\beta',
\end{aligned}}
or, solving for the new variables,
\Weq{}{6}{\begin{aligned}
rx' &= dx - by, \\
ry' &= -cx + ay, & r &= ad - bc.
\end{aligned}}

If under this transformation
\[f(x,y) = \varphi(x', y'),\]
then
\[rf'(x) = d\varphi'(x') - c\varphi'(y'),\]
and by the covariance property of the function $H$ (\Go{\Here-s-1-59}{\S~59}),
\[r^2 H(x,y) = H'(x', y'),\]
where $H'$ is derived from $\varphi$ in the same way as $H$ is from $f$. It follows from \Go{\Here-e-1-107-4}{(4)} that
\Weq{}{7}{S\frac{(c\alpha' + d\beta')^2}{(x'\beta' - y'\alpha')^2} = \frac{[d\varphi'(x') - c\varphi'(y')]^2 - (cx' + dy')^2 H'(x', y')}{n\varphi(x', y')^2}.}

In this formula, since it is only a matter of notation, we can drop the primes on $x'$, $y'$, $\alpha'$, $\beta'$, $H'$ and put $f$
\NFolio{1}{324}in place of $\varphi$. The two arbitrary quantities $c$ and $d$ remain in the formula.

For a more elegant notation, let us also set $c = -\eta$, $d = \xi$. We then get
\Weq{e-1-107-8}{8}{S\left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2 = \frac{[\xi f'(x) + \eta f'(y)]^2 - (x\eta - \xi y)^2 H(x,y)}{nf(x,y)^2},}
and in this form both the right-hand and the left-hand sides remain completely unchanged if we apply an arbitrary linear transformation simultaneously to the pairs of variables $x, y$; $\xi, \eta$; $\alpha, \beta$.

Formula \Go{\Here-e-1-107-8}{(8)} is an identity; it holds for every function $f(x, y)$ and for all values of the variables $x, y$; $\xi, \eta$. But now we assume that $f(x, y)$ has only real roots, so that the $\alpha, \beta$ are real, and we also take $\xi, \eta$ and $x, y$ to be real. Both sides of equation \Go{\Here-e-1-107-8}{(8)} are then positive by their very form. We denote their common value by $P$ and now determine a quantity $X:Y$ from the quadratic equation
\[P = \left(\frac{X\eta - Y\xi}{Xy - Yx}\right)^2,\]
or
\Weq{e-1-107-9}{9}{\Phi = (Xy - Yx)^2 P - (X\eta - Y\xi)^2 = 0.}

This equation has two real roots, which we get from
\[X\eta - Y\xi = \pm \sqrt{P}\,(Xy - Yx).\]
But as for the positions of the roots of this equation, we can say the following:

If we set $X = x$, $Y = y$, then $\Phi$ is negative.

But if we set $X = \alpha$, $Y = \beta$, with $\alpha:\beta$ any one of the roots of $f = 0$, then
\[\left(\frac{X\eta - Y\xi}{Xy - Yx}\right)^2 = \left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2,\]
which is equal to \emph{one term} in the sum
\[P = S\left(\frac{\xi\beta - \eta\alpha}{x\beta - y\alpha}\right)^2\]
and is therefore less than $P$. It follows that $\Phi$ is \emph{positive} for $X:Y = \alpha:\beta$.

If we now arrange the values of all the $\alpha:\beta$ and of $x:y$ in cyclic order by size, on a circle, say,
\NFolio{1}{325}and represent the value $X:Y$ by a variable point on that circle, denoting the points in question by $\alpha, x, X$, then $\Phi$ crosses zero as $X$ goes forward or backward from $x$ to the nearest points, which we will call $\alpha_1$ and $\alpha_2$. So if $X_1$, $X_2$ are the roots of equation \Go{\Here-e-1-107-9}{(9)}, we have the following order on the circle:
\Weq{e-1-107-10}{10}{\alpha_1,\ X_1,\ x,\ X_2,\ \alpha_2,}
\emph{and $(X_1, X_2)$ represents an interval that contains the arbitrarily chosen point $x$ but no root point of the equation $f = 0$. Thus $X_1$ and $X_2$ are closer to the two nearest roots $\alpha_1, \alpha_2$ than the starting value $x$ is.}

This holds whatever the position of the second arbitrary point $\xi$. The points $X_1, X_2$ will depend on it, to be sure, but they will always lie in the intervals $(\alpha_1, x)$ and $(x, \alpha_2)$.

The question now is: how should we choose the point $\xi$ so that $X_1$ lies as close as possible to $\alpha_1$ or $X_2$ as close as possible to $\alpha_2$? Or rather, since we have no need to know $\xi$ itself, what is the point $X_1$ closest to $\alpha_1$ and what is the point $X_2$ closest to $\alpha_2$?

Suppose the point $X$ is given. Then \Go{\Here-e-1-107-9}{(9)} is a quadratic equation for the point $\xi$, so for each position of $X$ there are two positions of $\xi$. But the only values of $X_1$ or $X_2$ allowed in \Go{\Here-e-1-107-10}{(10)} are those for which this quadratic equation gives real roots. So the only values of $X_1$ and $X_2$ that can occur are those for which the discriminant of \Go{\Here-e-1-107-9}{(9)} with respect to $\xi$ is positive, and we get the limiting positions of $X_1$ and $X_2$ by setting the discriminant of \Go{\Here-e-1-107-9}{(9)} equal to zero. Now the coefficients of $\xi^2$, $2\xi\eta$, $\eta^2$ in \Go{\Here-e-1-107-9}{(9)} are
\[\frac{f'(x)^2 - y^2 H}{nf^2}(Xy - Yx)^2 - Y^2,\]
\[\Tight \frac{f'(x)f'(y) + xyH}{nf^2}(Xy - Yx)^2 + XY,\]
\[\Tight \frac{f'(y)^2 - x^2 H}{nf^2}(Xy - Yx)^2 - X^2,\]
and we find the discriminant by subtracting the product of the two outer ones from the square
\NFolio{1}{326}of the middle one. Using the relation $xf'(x) + yf'(y) = nf$, we get
\[\frac{(Xy - Yx)^2}{nf^2}\left\{(n-1)H(Xy - Yx)^2 + [Xf'(x) + Yf'(y)]^2\right\},\]
and so we find the limiting values of $X:Y$ from the equation
\Weq{}{11}{[Xf'(x) + Yf'(y)]^2 + (n-1)(Xy - Yx)^2 H = 0,}
which is quadratic in $X:Y$.

Since $H$ is negative, this equation has two real roots, which we find from
\Weq{e-1-107-12}{12}{Xf'(x) + Yf'(y) = \pm(Xy - Yx)\sqrt{(1-n)H}.}

This formula includes several special results that we get when we leave the homogeneous form.

First take $y = 0$, so that $x:y$ is infinite, and set $Y = 1$. We get two values $X_1$, $X_2$ between which all the roots of $f(x)$ lie. If we write
\[f(x, y) = a_0 x^n + a_1 x^{n-1} y + a_2 x^{n-2} y^2 + \cdots,\]
then
\Weq{}{13}{H = [2na_0a_2 - (n-1)a_1^2]x^{2n-4},}
and we find the two values from
\Weq{}{14}{na_0 X = -a_1 \pm \sqrt{(n-1)^2a_1^2 - 2n(n-1)a_0a_2}.}

If we leave $x:y$ undetermined but return to the inhomogeneous form by setting $y = 1$, $Y = 1$ and using formulas \Go{\Here-e-1-106-7}{(7)} and \Go{\Here-e-1-106-9}{(9) of \S~106}, we get from \Go{\Here-e-1-107-12}{(12)}
\Weq{e-1-107-15}{15}{x - X = \frac{nf(x)}{f'(x) \pm \sqrt{(n-1)^2f'(x)^2 - n(n-1)f(x)f''(x)}},}
and these values have the following meaning:

If $x$ lies between two roots $\alpha_1, \alpha_2$ of $f(x)$, then of the two values of $X$ given by \Go{\Here-e-1-107-15}{(15)}, one is closer to $\alpha_1$, the other closer to $\alpha_2$, but both are still inside the interval $(\alpha_1, \alpha_2)$.

But if $x$ is greater than the greatest root of $f(x)$ or less than the least, all the roots lie between the two values of $X$, while $x$ lies outside.
\NFolio{1}{327}If $x$ is close to a root, one of the two values of $X$ gives a still more accurate value of that root.

\Strich

Just as $X_1, X_2$ determine an interval containing no root of the equation at all, we can also determine an interval in which roots are sure to lie. Here too it is best to start from the homogeneous form and use a linear transformation.

So let $f(x, y)$, as before, be a form of the $n^{\text{th}}$ degree with none but real roots; and let $x:y$, $\xi:\eta$, $\xi':\eta'$ be three real values, two of which are arbitrary, with the third depending on the other two through the relation
\Weq{e-1-107-16}{16}{\begin{aligned}
{}[\xi f'(x) + \eta f'(y)]\,[\xi' f'(x) + \eta' f'(y)] \\
{}- H(\xi y - \eta x)\,(\xi' y - \eta' x) = 0.
\end{aligned}}
Equation \Go{\Here-e-1-107-16}{(16)} remains unchanged if we apply the same linear transformation simultaneously to the three pairs of quantities $x, y$; $\xi, \eta$; $\xi', \eta'$. Hence we can generalize all the conclusions we draw from a special form of this equation. We can choose the linear substitution so that for the new variables $y = 0$, $\xi = 0$; \Go{\Here-e-1-107-16}{(16)} then gives for $\xi'$, $\eta'$ the equation
\[a_1(n\,a_0\,\xi' + a_1\,\eta') = [2\,n\,a_0\,a_2 - (n-1)\,a_1^2]\eta',\]
or, if we take $a_0 = 1$, $\eta' = 1$,
\[\xi' = -\frac{a_1^2 - 2\,a_2}{a_1}.\]

But if, as above, we denote by $\alpha$ the roots of $f$, we have
\[a_1^2 - 2\,a_2 = S(\alpha^2), \quad a_1 = -S(\alpha),\]
so
\[\xi' = \frac{S(\alpha^2)}{S(\alpha)}.\]

We can also write this as
\[S[\alpha(\alpha - \xi')] = 0,\]
from which it follows, since all the $\alpha$ are assumed real, that the products $\alpha(\alpha - \xi')$ can be neither all positive nor all negative; in other words, some of the roots must lie
\NFolio{1}{328}between $0$ and $\xi'$ and some outside this interval.

By applying the linear transformation we conclude in general \emph{that on the circle carrying the points $\alpha, x, \xi, \xi'$, if $\xi, \xi'$ are linked by \Go{\Here-e-1-107-16}{(16)}, at least one of the roots $\alpha$ lies in each of the two parts into which $\xi$ and $\xi'$ divide the circle.} The point $x$ and one of the points $\xi, \xi'$ are arbitrary; \Go{\Here-e-1-107-16}{(16)} determines the third point.

Let us assume in particular that the point $\xi'$ coincides with one of the two points $X$ determined by equation \Go{\Here-e-1-107-12}{(12)}, say by setting
\Weq{e-1-107-17}{17}{X f'(x) + Y f'(y) + (Xy - Yx)\sqrt{(1-n)H} = 0.}

If we introduce this into \Go{\Here-e-1-107-16}{(16)} by setting $\xi', \eta' = X, Y$ and then cancel the factor $Xy - Yx$, we get
\Weq{e-1-107-18}{18}{(n-1)\,[\xi f'(x) + \eta f'(y)] + (\xi y - \eta x)\sqrt{(1-n)H} = 0,
\Sic{1x74}}
which determines the point $\xi$ uniquely.

If we pass to the inhomogeneous form, we get [\Go{\Here-e-1-106-7}{\S~106, (7)} and \Go{\Here-e-1-106-9}{(9)}] from \Go{\Here-e-1-107-17}{(17)} and \Go{\Here-e-1-107-18}{(18)}
\Weq{e-1-107-19}{19}{x - X = \dfrac{n f(x)}{f'(x) + (n-1)\sqrt{\displaystyle f'(x)^2 - \frac{n}{n-1} f(x) f''(x)}},}
\Weq{e-1-107-20}{20}{\Tight x - \xi = \dfrac{n f(x)}{f'(x) + \sqrt{\displaystyle f'(x)^2 - \frac{n}{n-1} f(x) f''(x)}},}
where the square root can have either sign.

We can describe the positions of the points as follows. There is at least one root $\alpha$ such that
\Weq{}{21}{\xi,\ \alpha,\ X,\ x,}
follow one another in order of size, with no root between $x$ and $X$. We can also choose $\alpha$ so that there is no further root between $\alpha$ and $X$. But there may still be other roots between $\alpha$ and $\xi$.

\NFolio{1}{329}But if we now let $x$ approach the root $\alpha$, then $X$ approaches the same root, and \Go{\Here-e-1-107-20}{(20)} shows that $\xi$ too tends to the same limit. It follows that when $x$ is sufficiently close to a root, this nearest root lies in the interval $(\xi, X)$, which contains no second root, and that this interval closes more and more tightly around $\alpha$.

We take as an example (with Laguerre) the spherical harmonics, which we showed earlier (\Go{\Here-s-1-87}{\S~87}) have only real roots, all lying between $-1$ and $+1$. The function
\[P_n(x) = \frac{1\cdot 3 \ldots (2\,n-1)}{1\cdot 2 \ldots n} \left( x^n - \frac{n(n-1)}{2(2\,n-1)}\,x^{n-2} + \cdots \right)\]
has the property that
\[P_n(1) = 1, \qquad P_n'(1) = \frac{n(n+1)}{2},\]
\[\Tight P_n''(1) = \frac{n(n-1)(n+1)(n+2)}{8}.\]
This is easy to prove by complete induction: verify the formulas directly in the first cases $n = 2, 3 \ldots$, and then differentiate the recurrence formula
\[(1 - x^2)\,P_n'(x) + n\,x\,P_n(x) - n\,P_{n-1}(x) = 0\]
twice to show that they hold for index $n$, assuming they hold for index $n-1$.

If we then set $x = 1$ in \Go{\Here-e-1-107-19}{(19)} and \Go{\Here-e-1-107-20}{(20)}, we get two bounds between which the root nearest 1 lies, namely
\[X = 1 - \frac{2}{n + 1 + (n-1)\sqrt{\dfrac{n(n+1)}{2}}},\]
\[\Tight \xi = 1 - \frac{2}{n + 1 + \sqrt{\dfrac{n(n+1)}{2}}}.\]

For $n = 7$, for example, this gives
\[X = 0{.}94968 \ldots,
\Sic{1x75}\]
\[\Tight \xi = 0{.}84952 \ldots.\]

\NFolio{1}{330}The more accurate values of the two roots nearest 1, which we give for comparison, are, according to Gauss's calculation (Gauss, Werke, vol.~III, p.~195):
\[0{.}94911 \ldots; \quad 0{.}74153 \ldots.\]

So here only one root lies between $X$ and $\xi$, and it is not until the fourth decimal place that $X$ shows its excess over the value of this root.

\UnitStart{c-1-10}{1}{Chapter 10. Approximate calculation of the roots.}{Volume I, Chapter 10}
\NextFolio{1}{331}\ChapterHead{Tenth Chapter.}{Approximate calculation of the roots.}
\WSec{1}{108}{Interpolation. \Example{134}Regula falsi.}{Interpolation. Regula falsi.}
Once we have marked off intervals that contain just one root of an algebraic equation apiece, we can calculate the real roots numerically to any desired accuracy by narrowing each interval further and further, for example by repeatedly bisecting it. If we start with an interval of size 1 and repeatedly divide it into ten parts, each new step gives another decimal place.

Once a root has been separated from all the others, we need only consider the sign of the function $f(x)$ itself each time we narrow the interval further. The interpolation formula we learned in the first chapter can make the necessary calculations much easier.

In \Go{\Here-e-1-10-7}{\S~10, (7)}, we derived a formula for determining a function of the $n^{\text{th}}$ degree, which we will now denote by $\varphi(\xi)$, given $n+1$ consecutive values $\varphi(0),\Br  \varphi(1) \ldots\Br  \varphi(n)$. If we set
\Weq{}{1}{\begin{aligned}
B_\nu^{(\xi)} &= \frac{\xi(\xi-1)\ldots(\xi-\nu+1)}{1\cdot 2\cdot 3\ldots\nu}\\
\Delta_\xi &= \varphi(\xi+1) - \varphi(\xi),
\end{aligned}}
\Weq{}{2}{\Folio{1}{332}\begin{aligned}
\Delta'_\xi &= \Delta_{\xi+1} - \Delta_\xi. \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
\Delta_\xi^{(n-1)} &= \Delta_{\xi+1}^{(n-2)} - \Delta_\xi^{(n-2)},
\end{aligned}}
the formula is
\Weq{e-1-108-3}{3}{\varphi(\xi) = \varphi(0) + \Delta_0 B_1^{(\xi)} + \Delta'_0 B_2^{(\xi)} + \cdots + \Delta_0^{(n-1)} B_n^{(\xi)}.}

The value of the formula is that in many cases the numerical values in the sequence of differences $\Delta_0,\Br  \Delta'_0,\Br  \Delta''_0 \ldots$ fall off so quickly that we can make do with a few of the first terms of series \Go{\Here-e-1-108-3}{(3)}.

Now let $f(x)$ be the function we are investigating and $(\alpha, \beta)$ the interval containing one of the roots we seek. Taking $m$ to be any suitable integer, we set
\[\delta = \frac{\beta - \alpha}{m}; \qquad x = \alpha + \delta \xi,\]
and if we then set
\[\begin{aligned}
\Delta_x &= f(x + \delta) - f(x) \\
\Delta'_x &= \Delta_{x+\delta} - \Delta_x \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}\]
we have
\Weq{e-1-108-4}{4}{f(x) = f(\alpha) + \frac{\Delta_\alpha}{\delta}(x - \alpha) + \frac{\Delta'_\alpha}{\delta^2}\frac{(x-\alpha)(x-\alpha-\delta)}{2} + \cdots.}

We could just as well start from the other endpoint $\beta$ of the interval, and would then have to put
\[x = \beta - \delta \xi\]
in \Go{\Here-e-1-108-3}{(3)}. We would then get
\[\begin{aligned}
\Delta_x &= f(x - \delta) - f(x) \\
\Delta'_x &= \Delta_{x-\delta} - \Delta_x \\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot
\end{aligned}\]
and
\Weq{}{5}{f(x) = f(\beta)-\frac{\Delta_\beta}{\delta}(x-\beta) + \frac{\Delta'_\beta}{\delta^2}\frac{(x-\beta)(x-\beta+\delta)}{2} + \cdots.\Sic{1x76}}

If we interpret the equation
\[y = f(x)\]
as the equation of a curve in a rectangular coordinate system $x, y$, we can see the relations geometrically.

If, for example, we apply equation \Go{\Here-e-1-108-4}{(4)} to the interval from $\alpha$ to $(\alpha + \delta)$ and are content to use only the first difference, then in the language of geometry this means
\NFolio{1}{333}that we replace the arc of the curve between the two points $\alpha, f(\alpha)$ and $\alpha + \delta, f(\alpha + \delta)$ by its chord. If we take the second difference into account as well, we replace the arc of the curve through the three consecutive points with abscissas $\alpha,\Br  \alpha + \delta,\Br  \alpha + 2\delta$ by an arc of a parabola through the same points, with its axis parallel to the axis of ordinates; and this parabola will follow the curve even more closely than the chord. The smaller the interval $\delta$, the less influence the higher differences will have.

How far we must carry the approximation, then, depends not only on how accurately we want to know $f(x)$, but also, and substantially, on how closely spaced the values $\alpha,\Br  \alpha + \delta,\Br  \alpha + 2\delta \ldots$ are for which the function is known. These theorems are the basis on which our books of tables, especially logarithm tables, are arranged. To be sure, we are not dealing there with integral rational functions; but the same laws apply to continuous functions in general. So beside the values $f(\alpha),\Br  f(\alpha + \delta),\Br  f(\alpha + 2\delta) \ldots$ the tables also give the values of the first difference or of the first two differences. In the usual seven-place tables the first difference is enough. In Vega's ten-place table ``Thesaurus logarithmorum'' the second differences are also given and must be taken into account in very precise calculations.

We can use our interpolation formulas to good effect to calculate the roots of equations or, more precisely, to improve approximations found by other means.

We can state the problem as follows: given a value of $f(x)$ between $f(\alpha)$ and $f(\alpha + \delta)$, find the corresponding value of $x$.

We take $x = \alpha$ as a first approximation. If we now set
\[f(x) - f(\alpha) = \Delta,\]
then $\Delta$ is a given value of the same sign as $\Delta_\alpha = f(\alpha + \delta) - f(\alpha)$ and smaller in absolute value than $\Delta_\alpha$. If we also set $x - \alpha = u$, formula \Go{\Here-e-1-108-4}{(4)} gives
\Weq{e-1-108-6}{6}{\Delta = \frac{\Delta_\alpha u}{\delta} + \frac{\Delta'_\alpha}{\delta^2}\,\frac{u(u-\delta)}{2} + \cdots.}

\NFolio{1}{334}If for now we stop at the first difference, we get as the \emph{first correction}
\Weq{e-1-108-7}{7}{u = \delta\frac{\Delta}{\Delta_\alpha},}
and if we now set
\[u = \delta\frac{\Delta}{\Delta_\alpha} + u',\]
then on leaving out $u'$ in the second term of \Go{\Here-e-1-108-6}{(6)} we get
\[0 = \frac{\Delta_\alpha}{\delta}u' +
  \frac{\Delta'_\alpha \Delta(\Delta-\Delta_\alpha)}{2\Delta_\alpha^2},\]
giving as the second correction:
\Weq{e-1-108-8}{8}{u' = \delta\frac{\Delta'_\alpha
  \Delta(\Delta_\alpha-\Delta)}{2\Delta_\alpha^3}.}

We get the first correction by replacing the arc of the curve between $\alpha$ and $\alpha+\delta$ by its chord, as above, and the second by replacing the arc between $\alpha,\Br  \alpha+\delta,\Br  \alpha+2\delta$ by a parabola that passes through the same points but now has its \emph{axis parallel to the $x$-axis}.

Take as an example the equation
\[f(x) = x^3 - 2x - 2 = 0,\]
which has a real root between 1.7 and 1.8.

We calculate
\[\begin{array}{llll}
x = 1{.}7, & f(x) = -0{.}487, & \Delta_\alpha = 0{.}719, & \Delta'_\alpha = 0{.}108,\\
\phantom{x = {}}1{.}8, & \phantom{f(x) {}}{=} +0{.}232, & \phantom{\Delta_\alpha {}}{=} 0{.}827, & \\
\phantom{x = {}}1{.}9, & \phantom{f(x) {}}{=} \phantom{+}1{.}059. & &
\end{array}\]
Since we want $f(x) = 0$, we must set
\[\Delta = 0{.}487,\]
and the first correction to $\alpha = 1{.}7$ is, by \Go{\Here-e-1-108-7}{(7)},
\[u = 0{.}06773;\]
the second correction, by \Go{\Here-e-1-108-8}{(8)}, is
\[u' = 0{.}00164, \Sic{1x77}\]
so
\[\alpha + u + u' = 1{.}76937.\]

The more accurate value calculated another way is 1.76929\ldots{} So our result is accurate in the first three decimal places. But here we have no other means of estimating the accuracy
\NFolio{1}{335}in advance than the decrease in the differences $\Delta, \Delta', \Delta''\ldots$ If $\Delta'$ is so small as to fall outside the bounds of the accuracy we are aiming for, then taking only the first difference into account gives an accurate result. The rule for calculating roots that we have just set out is called the \emph{regula falsi}.

The simplest form of this rule, suited to the first approximation, is this:

If a root $x$ of the equation $f(x)=0$ lies between $\alpha$ and $\beta$ and $f(\alpha) = -a, f(\beta) = b$, then
\Weq{}{9}{x = \frac{b\alpha + a\beta}{a+b}}
is an approximate value of $x$. This is just another way of writing formula \Go{\Here-e-1-108-7}{(7)}.

\WSec{1}{109}{Newton's method of approximation.}{Newton’s method of approximation.}
A method for approximating the roots of an equation that is usually better than interpolation comes from Newton and was developed and studied more closely by Fourier.

The method is simply this. Let
\Weq{e-1-109-1}{1}{f(x) = 0}
be the equation to be solved, and suppose we have found a value $x = \alpha$ that we can take as some approximation to a root. In \Go{\Here-e-1-109-1}{(1)} we set
\[x = \alpha + h\]
and get
\Weq{}{2}{f(\alpha+h) = f(\alpha) + hf'(\alpha) +
  \frac{h^2}{1\cdot 2}f''(\alpha) + \cdots.}

If we now determine $h$ from the equation
\Weq{}{3}{f(\alpha) + hf'(\alpha) = 0,}
which assumes that $f'(\alpha)$ is not zero, then
\[f(\alpha+h) = \frac{h^2}{1\cdot 2}f''(\alpha) + \cdots,\]
and so if $h$ is a small number, the value will be small, since only the square
\NFolio{1}{336}and higher powers of $h$ occur. So under suitable assumptions we can take
\Weq{}{4}{\alpha' = \alpha - \frac{f(\alpha)}{f'(\alpha)}}
as a better approximation to the true value of the root.

If we then replace $\alpha$ with $\alpha'$, we get a still better approximation,
\[\alpha'' = \alpha' - \frac{f(\alpha')}{f'(\alpha')},\]
and so on.

But here the following two questions still have to be answered:

1. Under what assumptions is $\alpha'$ really a better value than $\alpha$?

2. How can we estimate the degree of accuracy we reach in this way?

Fourier answered these questions, but he makes the following assumption:

\emph{A root of $f(x)$ is enclosed in an interval $(\alpha,\beta)$ that contains no second root.}

\emph{In the interval $(\alpha,\beta)$, $f'(x)$ is nonzero and $f''(x)$ is nonzero too.}

The latter assumption, that $f''(x)$ is nonzero in the interval, is made only so that we can state the conditions for using the method more simply. Provided the interval is narrowed enough, the usefulness of the method does not in itself depend on it. But if $f(x)$ and $f''(x)$ have no common divisor, that is, if they do not vanish together, we can always meet Fourier's assumption by narrowing the interval; and if $f(x)$ and $f''(x)$ have a common divisor, we can first separate it out and then apply the methods of approximation to the individual factors of $f(x)$.

The simplest way to see what happens is geometrically, by interpreting $y=f(x)$ as the equation of a plane curve in a rectangular coordinate system.

Equation
\Weq{}{3}{y = f(\alpha) + (x-\alpha)f'(\alpha)}
is the equation of the tangent to the curve at the point $\alpha, f(\alpha)$,
\NFolio{1}{337}so Newton's method of approximation comes down to replacing the curve in the interval $(\alpha, \beta)$, as a first approximation, by its tangent at one of the endpoints instead of by its chord, as in the interpolation method.

\FigLine{\Fig{21}\hfil \Fig{22}}

If the second differential quotient vanishes in the interval $(\alpha, \beta)$, so that the curve has a point of inflection, it can happen that both tangents at the endpoints lead outside the interval. In that case Newton's method cannot be applied (Fig.~21).

\FigLine{\Fig{23}\hfil \Fig{24}}

But if the interval $(\alpha, \beta)$ has already been narrowed enough, the other case can occur, in which both tangents lead to points inside the interval (Fig.~22). In these cases, however, the regula falsi will always give a better approximation.

Now let us assume that $f'(x)$ and $f''(x)$ do not vanish in the interval $(\alpha, \beta)$. The curve then does not change the direction of its curvature, and it is always certain that \emph{one of the two tangents at the endpoints has its} point of intersection with the $x$-axis inside the interval. This is certainly so if we take the tangent at the endpoint of the interval
\NFolio{1}{338}where $f(x)$ and $f''(x)$ have \emph{the same sign}. Figs.~23 and 24 show what happens for positive $f'(x)$ and positive and negative $f''(x)$.

So in the first case $\beta'$ is a better approximation than $\beta$, and in the second $\alpha'$ is a better approximation than $\alpha$.

If we want to move the other bound at the same time to get a new, narrower interval, we can follow Fourier and draw from the other endpoint, so at $a$ in Fig.~23, the straight line parallel to $b\beta'$, and thus get the point $\alpha'$ as the lower bound of the new interval. Then in the first case
\[\alpha' = \alpha - \frac{f(\alpha)}{f'(\beta)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)},\]
in the second
\[\alpha' = \alpha - \frac{f(\alpha)}{f'(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\alpha)},\]
and $(\alpha', \beta')$ is a narrower interval containing the root we seek.

\FigLine{\Fig{25}}

There is hardly any need to consider separately the two other cases, in which $f'(x)$ is negative in the interval.

But to get two new bounds we can also combine Newton's method with the interpolation method, with still better results, as Fig.~25 shows.

The two new bounds are then:
\[\begin{gathered}
\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)} = \frac{\alpha f(\beta) - \beta f(\alpha)}{f(\beta) - f(\alpha)}, \\
\beta' = \beta - \frac{f(\beta)}{f'(\beta)}.
\end{gathered}\]

We sum up the results in the following theorem:

\emph{If we have marked off an interval $(\alpha, \beta)$ in which $f(x)$ changes sign once while $f'(x)$ and $f''(x)$ do not change sign at all, and if $\beta$ is the endpoint at which $f(\beta)$ and $f''(\beta)$ have the same sign, whether $\beta$ is less or greater than}
\NFolio{1}{339}\emph{$\alpha$, we get a narrower interval $(\alpha', \beta')$ with the same properties if the values}
\Weq{e-1-109-4-2}{4}{\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)}}
\emph{are used.}

To prove analytically what the geometry shows us, let us assume that $f'(x)$ and $f''(x)$ are positive in the interval, so that $\alpha < \beta$ and
\[f(\alpha) < 0, \quad f(\beta) > 0.\]

We restrict ourselves to this one case, since the other three are treated in exactly the same way.

We form the function
\[\varphi(x) = \frac{f(\beta) - f(x)}{\beta - x}\]
and its first derivative
\[\varphi'(x) = \frac{-(\beta - x)f'(x) + f(\beta) - f(x)}{(\beta - x)^2}.\]

The numerator of this expression,
\[\psi(x) = -(\beta - x)f'(x) + f(\beta) - f(x),\]
vanishes at $x = \beta$, and its derivative,
\[\psi'(x) = -(\beta - x)f''(x),\]
is therefore negative in the interval. It follows that $\psi(x)$ decreases as $x$ increases in the interval and therefore remains positive, since it vanishes at the greatest value $x = \beta$. Thus $\varphi'(x)$ is positive too, and $\varphi(x)$ increases steadily as $x$ increases in the interval. We therefore have
\Weq{e-1-109-5}{5}{\begin{gathered}
\frac{f(\beta) - f(\alpha)}{\beta - \alpha} < \frac{f(\beta) - f(x)}{\beta - x} < f'(\beta) \\
\alpha < x < \beta.
\end{gathered}}

If we now set
\[\alpha' = \alpha - \frac{f(\alpha)(\beta - \alpha)}{f(\beta) - f(\alpha)}, \quad \beta' = \beta - \frac{f(\beta)}{f'(\beta)},\]
then
\Weq{e-1-109-6}{6}{\beta' - \alpha' = f(\beta)\left\{\frac{\beta - \alpha}{f(\beta) - f(\alpha)} - \frac{1}{f'(\beta)}\right\},}
and by \Go{\Here-e-1-109-5}{(5)} this difference is positive, so
\[\alpha < \alpha' < \beta' < \beta.\]

\NFolio{1}{340}If we then put
\[x = \alpha' \quad \text{and} \quad x = \beta'\]
in \Go{\Here-e-1-109-5}{(5)} and note that
\[\beta - \alpha' = \frac{(\beta - \alpha)f(\beta)}{f(\beta) - f(\alpha)}, \quad \beta - \beta' = \frac{f(\beta)}{f'(\beta)},\]
we get
\[f(\alpha') < 0, \quad f(\beta') > 0.\]

The root we seek is therefore contained between $\alpha'$ and $\beta'$, and the interval $(\alpha', \beta')$ is smaller than $(\alpha, \beta)$.

If in these expressions we put $\alpha', \beta'$ in place of $\alpha, \beta$, we get a new, still narrower interval, and so on.

As for the convergence of this procedure, we can check it as follows. By \Go{\Here-e-1-109-6}{(6)} we set
\Weq{e-1-109-7}{7}{\frac{\beta' - \alpha'}{\beta - \alpha} = \Phi(\alpha, \beta) = \frac{f(\beta)\{f(\alpha) - f(\beta) + (\beta - \alpha)f'(\beta)\}}{(\beta - \alpha)f'(\beta)\{f(\beta) - f(\alpha)\}}.}

Here the numerator and denominator are both divisible by $(\beta - \alpha)^2$. If we cancel the common factor $(\beta - \alpha)^2$ and put $\xi, \eta$ in place of $\alpha, \beta$, we get an expression of the form
\[\Phi(\xi, \eta) = \frac{\psi_1(\xi, \eta)}{\psi_2(\xi, \eta)},\]
where $\psi_1$ and $\psi_2$ are integral rational functions of the two variables $\xi, \eta$.

If $x$ is the root lying in the interval $(\alpha, \beta)$, then under our assumptions on $f(x)$ neither function $\psi_1$ nor $\psi_2$ is zero when
\Weq{e-1-109-8}{8}{\alpha \leqq \xi < x, \quad x < \eta \leqq \beta.}

The function $\Phi(\xi, \eta)$ is less than 1 for $\xi = \alpha, \eta = \beta$, but also for every other pair of values in the interval $(\alpha, \beta)$ for which $f(\xi)$ is negative and $f(\eta)$ positive, since any such interval $(\xi, \eta)$ could take the place of $(\alpha, \beta)$.

Now since $\Phi(\xi, \eta)$ is a continuous function of the two variables $\xi, \eta$ as long as they stay in the region \Go{\Here-e-1-109-8}{(8)}, the function $\Phi(\xi, \eta)$ must have a maximum in this region, and that maximum must be less than 1, because $\Phi(\xi, \eta)$ remains less than 1 even in the limiting cases $\xi = x, \eta = x$.

So we can specify a positive proper fraction $\Theta$ such that
\[\Phi(\xi, \eta) < \Theta\]
\NFolio{1}{341}holds as long as $\xi, \eta$ belong to the region \Go{\Here-e-1-109-8}{(8)}. It then follows from \Go{\Here-e-1-109-7}{(7)} that
\[\beta' - \alpha' < (\beta - \alpha)\Theta.\]

Likewise, if we go in the same way from the interval $(\alpha', \beta')$ to a narrower interval $(\alpha'', \beta'')$, it follows that
\[\beta'' - \alpha'' < (\beta' - \alpha')\Theta',\]
where $\Theta'$ has the same meaning for $\alpha', \beta'$ as $\Theta$ has for $\alpha, \beta$. But since $\alpha', \beta'$ belong to the region \Go{\Here-e-1-109-8}{(8)}, $\Theta'$ is no greater than $\Theta$, and we can put $\Theta$ in place of $\Theta'$. It follows that
\[\beta'' - \alpha'' < (\beta - \alpha)\Theta^2,\]
and continuing in this way we conclude that
\[\beta^{(\nu)} - \alpha^{(\nu)} < (\beta - \alpha)\Theta^\nu.\]

So the intervals shrink at least as fast as the terms of a decreasing geometric progression.

As an example, take the equation
\[x^3 - 2x^2 - 2 = 0,\]
which has a root between
\[\alpha = 2{.}35 \quad \text{and} \quad \beta = 2{.}36.\]

Formulas \Go{\Here-e-1-109-4-2}{(4)} give
\[\beta' = 2{.}359304\ldots, \quad \alpha' = 2{.}359299\ldots,
\Sic{1x78}\]
so a value of the root accurate to the fourth decimal place is
\[2{.}3593.\]
A more accurate calculation shows that at this very value $f(x)$ is still negative, so we can take it for $\alpha'$. The next step in the approximation gives
\[2{.}359304.\]

\WSec{1}{110}{Daniel Bernoulli's method of approximation and related methods.}{Daniel Bernoulli’s method of approximation and related methods.}
The method of solving an equation approximately that comes from Daniel Bernoulli rests on the fact that, in a sequence of real quantities, the higher the powers we take, the more the powers of the largest of them outweigh the same powers of the others.

\NFolio{1}{342}Let $\alpha, \beta, \gamma \ldots$ be arbitrary real or complex quantities, but such that the absolute value of $\alpha$ is \emph{greater} than the absolute value of each of the others, so that the absolute values of the fractions $\beta:\alpha, \gamma:\alpha \ldots$ are proper fractions. Then
\Weq{e-1-110-1}{1}{\frac{\alpha^m + \beta^m + \gamma^m + \cdots}{\alpha^{m-1}+\beta^{m-1}+\gamma^{m-1}+\cdots}
= \alpha\,\frac{1+\left(\dfrac{\beta}{\alpha}\right)^m+\left(\dfrac{\gamma}{\alpha}\right)^m+\cdots}{1+\left(\dfrac{\beta}{\alpha}\right)^{m-1}+\left(\dfrac{\gamma}{\alpha}\right)^{m-1}+\cdots},}
and the larger $m$ becomes, the closer this expression comes to the limit $\alpha$, as the second form shows.

If $\alpha, \beta, \gamma \ldots$ are the roots of an algebraic equation, the left-hand side of \Go{\Here-e-1-110-1}{(1)} is the quotient of the $m^{\text{th}}$ and $(m-1)^{\text{th}}$ power sums, and so we have the theorem:

\emph{The quotient of the $m^{\text{th}}$ and $(m-1)^{\text{th}}$ power sums approaches the root of greatest absolute value as $m$ increases.}

If we take $m$ to be negative and assume that $\alpha$ is \emph{smaller} in absolute value than $\beta, \gamma \ldots$, it follows in the same way:

\emph{The quotient of the $-m^{\text{th}}$ and $-(m+1)^{\text{th}}$ power sums approaches the root of smallest absolute value as $m$ increases.}

Since the power sums are symmetric functions and can be calculated from the coefficients, we need only take $m$ large enough to get an approximate value for each of the roots greatest and smallest in absolute value.

But if among the roots of the equation there are some with the same absolute value, and that value is the greatest or the least, the method cannot be applied. Thus it does not apply, for example, to real equations with a pair of imaginary roots greater in absolute value than the real roots.

But even if the largest root occurs only once, if it does not much exceed the next one, the procedure will be slow to give any accuracy.

Jacobi extended Bernoulli's method in one direction\footnote{Observatiunculae etc. Werke, vol.~3, p.~280.}.

\NFolio{1}{343}Suppose that
\[x_1, x_2 \ldots x_k\]
are roots among $x_1, x_2 \ldots x_n$ whose absolute values exceed the absolute values of the roots that follow, $x_{k+1}, x_{k+2} \ldots x_n$, and set
\Weq{}{2}{\begin{array}{rcl}
p_m &=& x_1^m + x_2^m + \cdots + x_k^m\\
p_{m+1} &=& x_1^{m+1}+x_2^{m+1}+\cdots+x_k^{m+1}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\\
p_{m+k} &=& x_1^{m+k}+x_2^{m+k}+\cdots+x_k^{m+k}.
\end{array}}
Then, if we set
\Weq{}{3}{(x-x_1)(x-x_2)\ldots(x-x_k) = x^k + A_1 x^{k-1} + \cdots + A_k,}
the coefficients $A_1, A_2 \ldots A_k$ satisfy the equations
\Weq{e-1-110-4}{4}{\begin{array}{rcl}
p_{m+k} + p_{m+k-1}A_1 + p_{m+k-2}A_2 + \cdots + p_m A_k &=& 0\\
p_{m+k+1} + p_{m+k}A_1 + p_{m+k-1}A_2 + \cdots + p_{m+1}A_k &=& 0\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\\
p_{m+2k-1}+p_{m+2k-2}A_1+p_{m+2k-3}A_2+\cdots+p_{m+k-1}A_k &=& 0.
\end{array}}

If we add to equations \Go{\Here-e-1-110-4}{(4)} the equation
\[x^k + A_1 x^{k-1} + A_2 x^{k-2} + \cdots + A_k = 0\]
and eliminate $A_1, A_2 \ldots A_k$, we get the equation of the $k^{\text{th}}$ degree
\[\left|
\begin{array}{llll}
x^k, & x^{k-1}, & \cdots & 1\\
p_{m+k}, & p_{m+k-1}, & \cdots & p_m\\
p_{m+k+1}, & p_{m+k}, & \cdots & p_{m+1}\\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}\\
p_{m+2k-1}, & p_{m+2k-2}, & \cdots & p_{m+k-1}
\end{array}
\right| = 0,\]
whose roots are $x_1, x_2 \ldots x_k$. But the larger $m$ is, the more accurately we can replace the quantities $p_m, p_{m+1} \ldots$ by the corresponding power sums of all the roots.

For $k = 2$, for example, we get
\[x^2 + \frac{p_m p_{m+3} - p_{m+1}p_{m+2}}{p_{m+1}^2 - p_m p_{m+2}}\, x + \frac{p_{m+2}^2 - p_{m+1}p_{m+3}}{p_{m+1}^2 - p_m p_{m+2}} = 0,\]
an equation we can use when a real equation has a pair of conjugate roots of greatest absolute value.

If we apply Bernoulli's method to the sum of the negative powers, we get, as already noted,
\NFolio{1}{344}an approximation to the root of smallest absolute value. But by shifting the origin we can make any root the smallest in absolute value, though of course we need to know its value to a certain degree of approximation.

Fr. Meyer gave a formula that suffices in all cases\footnote{Mathematische Annalen, vol.~33.}. Let $\alpha_1,\Br  \alpha_2,\Br  \alpha_3 \ldots\Br  \alpha_n$ be the roots of the equation $f(x) = 0$; they can be real or imaginary. Find a point $p$ in the $x$-plane such that a circle can be drawn with center $p$ that contains \emph{only one} of the points $\alpha_1, \alpha_2 \ldots \alpha_n$, say the point $\alpha_1$, so that the absolute values of
\Weq{e-1-110-5}{5}{\frac{p-\alpha_1}{p-\alpha_2}, \quad \frac{p-\alpha_1}{p-\alpha_3}, \quad \cdots \quad \frac{p-\alpha_1}{p-\alpha_n}}
are proper fractions. Such points always exist; if necessary, they must be found by Sturm's method. If we choose in addition an arbitrary function $\varphi(x)$ that has no common divisor with $f(x)$, for example $\varphi(x) = 1$, and form the symmetric functions
\Weq{e-1-110-6}{6}{y_m = \dfrac{\dfrac{\alpha_1\varphi(\alpha_1)}{(p-\alpha_1)^m} + \dfrac{\alpha_2\varphi(\alpha_2)}{(p-\alpha_2)^m} + \cdots + \dfrac{\alpha_n\varphi(\alpha_n)}{(p-\alpha_n)^m}}{\dfrac{\varphi(\alpha_1)}{(p-\alpha_1)^m} + \dfrac{\varphi(\alpha_2)}{(p-\alpha_2)^m} + \cdots + \dfrac{\varphi(\alpha_n)}{(p-\alpha_n)^m}},}
then as $m$ increases they approach the limit $\alpha_1$, and the smaller the absolute values of the fractions \Go{\Here-e-1-110-5}{(5)} already are, the faster they approach it.

We see at once that this is correct if we write formula \Go{\Here-e-1-110-6}{(6)} as follows:
\[y_m = \frac{\alpha_1\varphi(\alpha_1) + \alpha_2\varphi(\alpha_2)\left(\dfrac{p-\alpha_1}{p-\alpha_2}\right)^m + \cdots + \alpha_n\varphi(\alpha_n)\left(\dfrac{p-\alpha_1}{p-\alpha_n}\right)^m}{\varphi(\alpha_1) + \varphi(\alpha_2)\left(\dfrac{p-\alpha_1}{p-\alpha_2}\right)^m + \cdots + \varphi(\alpha_n)\left(\dfrac{p-\alpha_1}{p-\alpha_n}\right)^m}.
\Sic{1x79}\]

\WSec{1}{111}{Gräffe's method of approximation.}{Gräffe’s method of approximation.}
A procedure that rests on much the same idea as Bernoulli's approximation was proposed by Gräffe
\NFolio{1}{345}and further developed by Encke\footnote{Crelle's Journal, vol.~22 (1841).}; it lends itself particularly well to carrying out the numerical calculations in practice.

If, as above, $\alpha, \beta, \gamma \ldots$ are the roots of an equation and $\alpha$ is the greatest of them in absolute value, with none of the others equaling the root $\alpha$ in absolute value, then
\Weq{e-1-111-1}{1}{\sqrt[m]{\alpha^m + \beta^m + \gamma^m + \cdots}}
has the value $\alpha$ as its limit as $m$ increases without bound; in fact it converges to $\alpha$ even faster than the quotient considered in the previous section,
\[\frac{\alpha^m + \beta^m + \gamma^m + \cdots}{\alpha^{m-1} + \beta^{m-1} + \gamma^{m-1} + \cdots},\]
as we see if we write, by the generalized binomial theorem,
\[\begin{aligned}
\sqrt[m]{\alpha^m + \beta^m + \gamma^m + \cdots} &= \alpha\sqrt[m]{1 + \left(\frac{\beta}{\alpha}\right)^m + \left(\frac{\gamma}{\alpha}\right)^m + \cdots} \\
&= \alpha\left[1 + \frac{1}{m}\left(\frac{\beta}{\alpha}\right)^m + \frac{1}{m}\left(\frac{\gamma}{\alpha}\right)^m + \cdots\right].
\end{aligned}\]

By the same principle we get the root of smallest absolute value as the limit of
\Weq{e-1-111-2}{2}{\dfrac{1}{\sqrt[m]{\dfrac{1}{\alpha^m} + \dfrac{1}{\beta^m} + \dfrac{1}{\gamma^m} + \cdots}},}
and if $p$ is an arbitrary value, we get the root nearest the value $p$ as the limit of
\Weq{e-1-111-3}{3}{p + \dfrac{1}{\sqrt[m]{\dfrac{1}{(\alpha-p)^m} + \dfrac{1}{(\beta-p)^m} + \cdots}}.}

If we transform the equation $f(x)$ by the substitution
\[y = \frac{1}{x}, \qquad y = \frac{1}{x - p},\]
expressions \Go{\Here-e-1-111-2}{(2)}, \Go{\Here-e-1-111-3}{(3)} follow from expression \Go{\Here-e-1-111-1}{(1)}, to which we will now restrict ourselves.

\NFolio{1}{346}If we apply formula \Go{\Here-e-1-111-1}{(1)} to a real equation, then $\alpha^m + \beta^m + \gamma^m + \cdots$ is a real number; and if the root $\alpha$ of greatest absolute value is real, the $m^{\text{th}}$ root is also to be taken as real. But if $m$ is an even number, then to decide on the sign we still need to know whether $\alpha$ is positive or negative. If necessary, we decide this by substituting the approximate value we have found into the given equation.

Similarly, if we apply formula \Go{\Here-e-1-111-1}{(1)} to an imaginary equation, we will have to decide which of the different $m^{\text{th}}$ roots gives the right approximation.

The expressions
\[s_m = \alpha^m + \beta^m + \gamma^m + \cdots\]
are particularly easy to calculate when we take $m$ to be the successive powers of 2, that is, $m = 2, 4, 8, 16 \ldots$, and in that case they give very good results.

$s_2$ is the negative of the coefficient of the $(n-1)^{\text{th}}$ power of the unknown in the equation whose roots are the squares of the roots of $f(x)$. This equation is easy to form as follows.

In $f(x)$, group the terms with even powers of $x$ and those with odd powers separately, and accordingly set
\[f(x) = \varphi(x^2) + x\,\psi(x^2).\]

Then
\[f_1(x) = \varphi(x)^2 - x\,\psi(x)^2 = 0\]
is the equation whose roots are the squares of the roots of $f(x)$. If we treat $f_1(x)$ in the same way, we get an equation whose roots are the fourth powers of the roots of $f(x)$, and so on.

This calculation is very easy to carry out and usually gives a good approximation after only a few steps.

Let us look at some examples.

First we take the equation
\Weq{e-1-111-4}{4}{x^3 - 2x - 2 = 0,}
which has one positive real root and two imaginary roots. The real root is greater than 1.7, and since the product of all three roots is 2 and $(1{.}7)^3 > 2$, the absolute value of the two imaginary roots is less than the real root. So the real root is the greatest in absolute value, and Gräffe's
\NFolio{1}{347}method of approximation must lead to it. We now get the equations whose roots are the second, fourth, eighth \ldots{} powers of the roots of equation \Go{\Here-e-1-111-4}{(4)}:
\[\begin{aligned}
x^3 - 4x^2 + 4x - 4 &= 0 \\
x^3 - 8x^2 - 16x - 16 &= 0 \\
x^3 - 96x^2 - 16^2 &= 0,
\end{aligned}\]
and
\[x = \sqrt[8]{96} = 1{.}7692\ldots\]
is already a value accurate to the first four decimal places. The next step would give no different result (because the first power of the unknown is missing from the last equation), but the step after that gives the value accurate to the sixth decimal place:
\[x = \sqrt[32]{85032960} = 1{.}769293\ldots.\]

We will look at a second example, an equation of the fifth degree that gives us an opportunity to apply several of the theorems from the previous section. Like the earlier examples, this one is taken from the theory of complex multiplication of elliptic functions. It is the equation of the fifth degree
\Weq{e-1-111-5}{5}{x^5 - x^3 - 2x^2 - 2x - 1 = 0.}

From it we derive the equation whose roots are the squares of the roots of \Go{\Here-e-1-111-5}{(5)} by replacing $x^2$ by $x$ in
\[(x^5 - x^3 - 2x)^2 - (2x^2+1)^2 = 0.
\Sic{1x80}\]
This gives
\Weq{}{6}{x^5 - 2x^4 - 3x^3 - 1 = 0,}
and if we now apply the same procedure twice more, we get the equations whose roots are the fourth and eighth powers of the roots of \Go{\Here-e-1-111-5}{(5)}:
\Weq{}{7}{x^5 - 10x^4 + 9x^3 - 4x^2 - 1 = 0,}
\Weq{e-1-111-8}{8}{\Tight x^5 - 82x^4 + x^3 - 36x^2 - 8x - 1 = 0.}

The last of these equations lends itself to discussion. By Descartes's theorem (\Go{\Here-s-1-101}{\S~101}), it has at least one positive root.

If for equation \Go{\Here-e-1-111-8}{(8)} we form the functions that occur in Newton's criterion (\Go{\Here-s-1-101}{\S~101}),
\NFolio{1}{348}\[1, \quad 4a_1^2 - 10a_0a_2, \quad 6a_2^2 - 12a_1a_3\]
\[\Tight 6a_3^2 - 12a_2a_4, \quad 4a_4^2 - 10a_3a_5, \quad 1,\]
we get the signs
\[+ \quad + \quad - \quad + \quad - \quad +,\]
so by \Go{\Here-s-1-101}{\S~101}, Theorem VIII, \Go{\Here-e-1-111-8}{(8)} has four imaginary roots. The positive root is certainly greater than 1, since the left-hand side of \Go{\Here-e-1-111-8}{(8)} is negative for $x = 0$ and $x = 1$.

Now to decide which of the roots has the greatest absolute value, let us set $x = 1 : z$ in \Go{\Here-e-1-111-8}{(8)} and then follow \Go{\Here-s-1-96}{\S~96}, 97 to see how many roots lie inside the unit circle in the $z$-plane. So if in
\[z^5 + 8z^4 + 36z^3 - z^2 + 82z - 1\]
we set $z = \cos\vartheta + i\sin\vartheta$, we get the real and imaginary parts:
\[\varphi = \cos 5\vartheta + 8\cos 4\vartheta + 36\cos 3\vartheta - \cos 2\vartheta + 82\cos\vartheta - 1,\]
\[\Tight \psi = \sin 5\vartheta + 8\sin 4\vartheta + 36\sin 3\vartheta - \sin 2\vartheta + 82\sin\vartheta.\]

We can now show that $\psi$ is positive when $0 < \vartheta < \pi$ and consequently negative when $0 > \vartheta > -\pi$, so that the unit circle is divided into two segments in which $\psi$ has opposite signs. It follows by \Go{\Here-s-1-96}{\S~96} that at most one root can lie inside the circle, and this is the real root, while the imaginary roots lie outside. It then follows for equation \Go{\Here-e-1-111-8}{(8)} that the real root has the greatest absolute value, and so this value is found by Gräffe's method.

To prove this property of the function $\psi$, we set $2\cos\vartheta = \xi$ and use the trigonometric formulas:
\[\begin{aligned}
\sin 5\vartheta &= \sin\vartheta(\xi^4 - 3\xi^2 + 1) \\
\sin 4\vartheta &= \sin\vartheta(\xi^3 - 2\xi) \\
\sin 3\vartheta &= \sin\vartheta(\xi^2 - 1) \\
\sin 2\vartheta &= \sin\vartheta\,\xi.
\end{aligned}\]

This gives
\[\psi = \sin\vartheta[\xi^4 + \xi^2(8\xi + 33) + (47 - 17\xi)],\]
and we see at once that the factor multiplying $\sin\vartheta$ stays positive as long as $\xi$ lies between $-2$ and $+2$.

\NFolio{1}{349}Equation \Go{\Here-e-1-111-8}{(8)} itself now gives a fairly good approximation to the real root:
\[x = \sqrt[8]{82} = 1{.}73471.\]

A more accurate value, which we get by going two steps further, is 1.73469, which is still correct in the fifth decimal place.

This method does not enclose the root we seek between two bounds. The sign that a sufficient degree of accuracy has been reached is that, if $s_\mu$, $s_{\mu'}$ are two successive power sums of the roots used in the calculation, they are, to sufficient accuracy, in the ratio of the $\mu^{\text{th}}$ power of a quantity to its $\mu'^{\text{th}}$ power, or that approximately
\[\mu \log s_{\mu'} - \mu' \log s_\mu = 0.\]
But we must make this check on several consecutive terms, since in special cases this relation can appear to hold and then cease to hold further on in the calculation.

\WSec{1}{112}{Trigonometric solution of cubic equations.}{Trigonometric solution of cubic equations.}
We will now discuss some methods of numerical solution that apply to equations of special forms. The aim of these methods is to put the widely available tables of trigonometric functions and logarithms to use in solving equations. We turn first to cubic equations, which we always take in the reduced form
\Weq{}{1}{x^3 + a x + b = 0,}
where $a$ and $b$ are real numbers. Since interchanging $x$ and $-x$ amounts to interchanging $b$ and $-b$, we can confine ourselves to the assumption that $b$ is negative, and then there are three cases left to consider. We set $b = -g$ and, according as $a$ is positive or negative, $a = \pm e$. We then have
\[\Folio{1}{350}\begin{aligned}
&\text{a)}\quad x^3 + e x - g = 0\\
&\text{b)}\quad x^3 - e x - g = 0, &&\frac{e^3}{27} < \frac{g^2}{4}\\
&\text{c)}\quad x^3 - e x - g = 0, &&\frac{e^3}{27} > \frac{g^2}{4}.
\end{aligned}\]

We exclude the limiting cases in which one of the quantities $e$, $g$, $4e^3 - 27g^2$ vanishes.

To apply Cardano's formula (\Go{\Here-s-1-35}{\S~35}), we set
\Weq{}{2}{R = \frac{g^2}{4} \pm \frac{e^3}{27},}
where the upper sign holds in case a) and the lower in cases b) and c). In cases a) and b) only one root is real; in case c) (the Casus irreducibilis) all three roots are real. Cardano's formula gives
\Weq{}{3}{x = \sqrt[3]{\frac{g}{2} + \sqrt{R}} + \sqrt[3]{\frac{g}{2} - \sqrt{R}}.}

Now we proceed as follows in the three cases:

a) We introduce an angle $\vartheta$, which we can choose between $0^0$ and $90^0$, by the equation
\Weq{e-1-112-4}{4}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\,\cotg \vartheta,}
so that
\[\sqrt{R} = \sqrt{\frac{e^3}{27}}\,\frac{1}{\sin\vartheta},\]
\[\Tight \begin{aligned}
x &= \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \vartheta + \frac{1}{\sin\vartheta}} + \sqrt[3]{\cotg \vartheta - \frac{1}{\sin\vartheta}}\right)\\
&= \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \frac{\vartheta}{2}} - \sqrt[3]{\tg \frac{\vartheta}{2}}\right),
\end{aligned}\]
and if we determine another angle $\varphi$ from
\Weq{e-1-112-5}{5}{\tg \frac{\vartheta}{2} = \tg \varphi^3,}
we get
\Weq{e-1-112-6}{6}{x = 2\sqrt{\frac{e}{3}}\,\cotg 2\varphi.}

We find the angles $\vartheta$, $\varphi$ and finally $x$ from the logarithmic trigonometric tables using formulas \Go{\Here-e-1-112-4}{(4)}, \Go{\Here-e-1-112-5}{(5)}, \Go{\Here-e-1-112-6}{(6)}.

\NFolio{1}{351}To get the imaginary roots, we replace $\tg \varphi$ by $\varrho\,\tg \varphi$, where $\varrho$ denotes an imaginary third root of unity.

b) In the second case we determine the angle $\vartheta$, again in the first quadrant, from
\Weq{}{7}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\,\frac{1}{\sin\vartheta}.}
Then
\[\sqrt{R} = \sqrt{\frac{e^3}{27}}\,\cotg \vartheta,\]
\[\Tight x = \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cotg \frac{\vartheta}{2}} + \sqrt[3]{\tg \frac{\vartheta}{2}}\right),\]
and with
\Weq{}{8}{\tg \frac{\vartheta}{2} = \tg \varphi^3,}
we have
\Weq{}{9}{x = 2\sqrt{\frac{e}{3}}\,\frac{1}{\sin 2\varphi}.}
c) In the last case, finally, where there are three real roots, we set
\Weq{}{10}{\frac{g}{2} = \sqrt{\frac{e^3}{27}}\cos\vartheta,}
so that
\[\sqrt{R} = i\sqrt{\frac{e^3}{27}}\sin\vartheta,\]
\[\Tight x = \sqrt{\frac{e}{3}}\left(\sqrt[3]{\cos\vartheta + i\sin\vartheta} + \sqrt[3]{\cos\vartheta - i\sin\vartheta}\right),\]
or, by de Moivre's theorem,
\Weq{}{11}{x = 2\sqrt{\frac{e}{3}}\cos\frac{1}{3}\vartheta.}

If we again take $\vartheta$ in the first quadrant, we get for the other two roots, which are also real,
\[-2\sqrt{\frac{e}{3}}\cos\frac{\pi + \vartheta}{3}, \qquad -2\sqrt{\frac{e}{3}}\cos\frac{\pi - \vartheta}{3}.\]

All these formulas are arranged for logarithmic calculation.

\NextFolio{1}{352}\WSec{1}{113}{Gauss's method of solving trinomial equations.}{Gauss’s method of solving trinomial equations.}
Gauss gave a simple way to find numerical values for the roots of an equation with only three terms. Such equations occur frequently and include all quadratic equations and all reduced cubic equations as special cases.

To begin with, we seek only the positive root, if there is one, of an equation of this kind, whose general form is
\Weq{}{1}{x^{m+n} + a x^m + b = 0.}
A negative root, if there is one, can be found by replacing $x$ with $-x$.

We have to distinguish three cases according to the signs of $a$, $b$, since if both signs are positive there is no positive root. So, denoting positive numbers by $e$ and $g$, we consider the three cases:
\[\begin{aligned}
&\text{a)}\quad x^{m+n} + e x^m - g = 0,\\
&\text{b)}\quad x^{m+n} - e x^m - g = 0,\\
&\text{c)}\quad x^{m+n} - e x^m + g = 0.
\end{aligned}\]

In the first two cases we have one positive root each by Descartes's theorem, and in the third there can be two positive roots or none.

Now, with Gauss, we set
\[\lambda = \frac{g^n}{e^{m+n}}\]
and look for suitable substitutions to reduce the three equations a), b), c) to the form
\[\sin^2\Theta + \cos^2\Theta = 1.\]
We set
\Weq{e-1-113-2}{2}{\begin{aligned}
&\text{a)}\quad \frac{x^{m+n}}{g} = \sin\Theta^2, \quad \frac{e x^m}{g} = \cos\Theta^2, \quad \lambda = \frac{\sin\Theta^{2m}}{\cos\Theta^{2m+2n}},\\
&\text{b)}\quad g x^{-m-n} = \sin\Theta^2, \quad e x^{-n} = \cos\Theta^2, \quad \lambda = \frac{\sin\Theta^{2n}}{\cos\Theta^{2m+2n}},\\
&\text{c)}\quad \frac{x^n}{e} = \sin\Theta^2, \quad \frac{g x^{-m}}{e} = \cos\Theta^2, \quad \lambda = \sin\Theta^{2m}\cos\Theta^{2n}.
\end{aligned}}

\NFolio{1}{353}The last equation tells us how to distinguish the case in which equation c) has two positive roots from the case in which it has none.

By the rules of differential calculus we find for the maximum of $\sin\Theta^{2m}\cos\Theta^{2n}$ the value
\[\frac{m^m n^n}{(m+n)^{m+n}},\]
attained at $\tg \Theta^2 = m:n$. So if $\lambda$ is below this bound, we have two real roots in c); otherwise none. In formulas \Go{\Here-e-1-113-2}{(2)}, $\lambda$ is a given quantity, and we must now find from the tables the angle $\Theta$ that satisfies these equations. If we do not yet know even roughly where this angle lies, it is useful, for a first approximation, to use a table in steps of, say, one degree, given to only two decimal places, and then to improve the value so found with more accurate tables.

Gauss uses not the trigonometric tables but the addition and subtraction logarithms he was the first to introduce. Let us show this briefly in one of the cases. For the details of how to apply the method in practice, see Gauss's paper\footnote{Beiträge zur Theorie der algebraischen Gleichungen, zweite Abtheilung (1849). Gauss, Werke, vol.~III, p.~85.}.

The tables of addition and subtraction logarithms, first introduced and calculated by Gauss and now also found in the usual books of tables, give for three numbers greater than 1,
\[a, \quad b = 1+\frac{1}{a}, \quad c = 1+a,\]
the \emph{Briggsian} logarithms
\[A, \quad B, \quad C.\]

If $\Theta$ is an angle in the \emph{first} octant, we can set
\Weq{}{3}{a = \cotg \Theta^2, \quad b = \frac{1}{\cos\Theta^2}, \quad c = \frac{1}{\sin\Theta^2}, \quad 0 < \Theta < 45^0,}
and if $\Theta$ lies in the \emph{second} octant,
\Weq{}{4}{a = \tg \Theta^2, \quad b = \frac{1}{\sin\Theta^2}, \quad c = \frac{1}{\cos\Theta^2}, \quad 45^0 < \Theta < 90^0.}

\NFolio{1}{354}Let us apply this to case b). Here we must distinguish whether $\lambda$ is less or greater than $2^m$, since that decides whether $\Theta$ lies in the first or the second octant. So there are again two cases to distinguish:
\[\alpha)\quad \lambda < 2^m,\]
\[\Tight \lambda = \frac{b^m}{a^n} = \frac{c^m}{a^{m+n}} = \frac{b^{m+n}}{c^n},\]
\Weq{}{5}{\Tight x^{m+n} = gc, \quad x^n = eb, \quad x^m = \frac{ga}{e};}
\[\Tight \beta)\quad \lambda > 2^m,\]
\[\Tight \lambda = a^{m+n}b^m = a^n c^m = \frac{c^{m+n}}{b^n},\]
\[\Tight x^{m+n} = gb, \quad x^n = ec, \quad x^m = \frac{g}{ea}.\]

So in case $\alpha)$ we would set
\Weq{e-1-113-6}{6}{\log\lambda = mB - nA}
and then look up the corresponding values of $A$ and $B$ in the table. Once we have found them, we have
\Weq{e-1-113-7}{7}{m\log x = A + \log g - \log e.}

To illustrate the use of these formulas with an example, let us consider the equation
\[x^3 - 2x - 2 = 0,\]
so that we take $e = g = 2$, $m = 1$, $n = 2$, $\lambda = \frac{1}{2}$. Formula \Go{\Here-e-1-113-6}{(6)} therefore gives
\Weq{}{8}{2A - B = 0{.}3010300}
and \Go{\Here-e-1-113-7}{(7)} gives
\Weq{}{9}{\log x = A.}

To find the first approximation to $A$, we use a short extract from the table:
\[\left|
\begin{array}{ll}
A = 0, & B = 0{.}301 \\
A = 0{.}1, & B = 0{.}254 \\
A = 0{.}2, & B = 0{.}212 \\
A = 0{.}3, & B = 0{.}176
\end{array}
\right|.\]

This gives
\[\begin{array}{c|c|c}
A & 2A - B & \text{Error} \\
\hline
0{.}2 & 0{.}188 & -0{.}113 \\
0{.}3 & 0{.}424 & +0{.}123.
\end{array}\]

\NFolio{1}{355}We can now use the interpolation method to find a more accurate value of $A$ by apportioning the total error of $0{.}236$ between the two values of $A$ in proportion to the individual errors, that is, by setting
\[A = 0{.}2 + \frac{0{.}1}{0{.}236}\,0{.}113 = 0{.}247\ldots.\]

With the help of a seven-place table by Zach we now get
\[\begin{array}{c|c|c|c}
A & B & 2A - B & \text{Error} \\
\hline
0{.}247 & 0{.}1948581 & 0{.}2991419 & -0{.}0018881 \\
0{.}248 & 0{.}1944969 & 0{.}3015031 & +0{.}0004731,
\end{array}\]
and by applying interpolation once more,
\[A = 0{.}2477996,\]
or
\[x = 1{.}769292.\]

\WSec{1}{114}{Computation of the imaginary roots of a trinomial equation.}{Computation of the imaginary roots of a trinomial equation.}
Gauss also gave a procedure for calculating the imaginary roots of a trinomial equation, which we will briefly discuss here. We assume real coefficients, though the method also applies to the general case. Let us put the equation in the form
\Weq{e-1-114-1}{1}{x^{m+n} - ex^m - g = 0,}
but here we need not restrict ourselves to positive values of $e$ and $g$.

We set
\[x = re^{i\vartheta}\]
and, by setting just the imaginary part of \Go{\Here-e-1-114-1}{(1)} equal to zero, get
\Weq{e-1-114-2}{2}{r^n = \frac{e\sin m\vartheta}{\sin(n+m)\vartheta};}
\NFolio{1}{356}but we get two more equations of this kind if we multiply \Go{\Here-e-1-114-1}{(1)} by $x^{-m}$ and by $x^{-m-n}$. This gives
\Weq{e-1-114-3}{3}{r^{n+m} = \frac{-g\sin m\vartheta}{\sin n\vartheta},}
\Weq{e-1-114-4}{4}{\Tight r^m = \frac{-g\sin(n+m)\vartheta}{e\sin n\vartheta},}
and each of these three equations follows from the other two. If we eliminate $r$ from two of them, then, setting as above
\[\lambda = \frac{g^n}{e^{n+m}},\]
we get
\Weq{e-1-114-5}{5}{\lambda = (-1)^n \frac{\sin n\vartheta^n \sin m\vartheta^m}{\sin(n+m)\vartheta^{n+m}}.}

Since only one of the two conjugate roots need be calculated, we can restrict $\vartheta$ to the first quadrant, but in that case we must sometimes take $r$ to be negative.

Let us now use the example we considered earlier,
\[x^3 - 2x - 2 = 0,\]
to show how to find the angle $\vartheta$ from formula \Go{\Here-e-1-114-5}{(5)} with the help of trigonometric tables, and then the corresponding value of $r$ from one of the three formulas \Go{\Here-e-1-114-2}{(2)}, \Go{\Here-e-1-114-3}{(3)}, \Go{\Here-e-1-114-4}{(4)}.

Here equation \Go{\Here-e-1-114-5}{(5)} becomes
\Weq{}{6}{\frac{1}{2} = \frac{\sin 2\vartheta^2 \sin\vartheta}{\sin 3\vartheta^3},}
or
\Weq{}{7}{3\log\sin 3\vartheta - 2\log\sin 2\vartheta - \log\sin\vartheta = 0{.}3010300,}
from which we see at once that the angle $\vartheta$ lies in the interval from 0 to $60^0$. After just a few trials we find that $\vartheta$ lies between $33^0$ and $34^0$, and if we then calculate the difference
\Weq{e-1-114-8}{8}{3\log\sin 3\vartheta - 2\log\sin 2\vartheta - \log\sin\vartheta - 0{.}3010300}
for these two values, we first get, to three decimal places,
\[0{.}025, \quad -0{.}012,
\Sic{1x82}\]
from which interpolation gives the more accurate value
\[\vartheta = 33^0\,40'.\]

\NFolio{1}{357}We then calculate the difference \Go{\Here-e-1-114-8}{(8)} somewhat more accurately, say to five places, for a few angles near the values $33^0\,40'$\Sic{1x83}, going from minute to minute, and find from the change of sign that $\vartheta$ lies between
\[33^0\,41' \text{ and } 33^0\,42'.\]
If we now carry out the calculation for these two values to seven places, interpolation again gives the more accurate value
\[\vartheta = 33^0 \quad 41' \quad 20{.}6''.\]

From formulas \Go{\Here-e-1-114-3}{(3)} or \Go{\Here-e-1-114-4}{(4)} we see that $r$ is negative here, and either of these equations gives $r$ very easily. We find the \emph{Briggsian} logarithms:
\[\begin{aligned}
\log(-r) &= 0{.}0266148\\
\log\cos\vartheta &= 9{.}9201547 - 10\\
\log\sin\vartheta &= 9{.}7440468 - 10.
\end{aligned}
\Sic{1x84}\]

So the two imaginary roots are:
\[-0{.}884646 \pm 0{.}589740\,i.\]

\UnitStart{c-1-11}{1}{Chapter 11. Continued fractions.}{Volume I, Chapter 11}
\NextFolio{1}{358}\ChapterHead{Eleventh Chapter.}{Continued fractions.}
\WSec{1}{115}{Conversion of rational fractions into continued fractions.}{Conversion of rational fractions into continued fractions.}
When we divide a natural number $m$ by another $n$ according to the ordinary rules, we get a quotient and a remainder that is positive and smaller than the divisor $n$. If $a$ denotes the quotient and $r$ the remainder, then
\Weq{e-1-115-1}{1}{m = an + r.}

All numbers $m, m', m''\ldots$ that give the same remainder are called \emph{equal in residue} or \emph{congruent} for the \emph{modulus} $n$, and following Gauss we express this by the symbol
\Weq{}{2}{m \equiv m' \pmod{n}.}
A formula of this kind is called a \emph{congruence}.

So if we consider the system of numbers
\[r = 0, 1, 2 \ldots n - 1,\]
any (positive or negative) integer $m$ is congruent modulo $n$ to \emph{one} and only \emph{one} of these numbers. But the same property also holds for any system of numbers
\[s = m_0, m_1, m_2 \ldots m_{n-1}\]
chosen so that all the numbers $r$ occur among their remainders (and each occurs only once). Then any number $m$ is, modulo $n$,
\NFolio{1}{359}congruent to one and only one of the numbers $s$. We will call such a system of numbers a \emph{complete system of residues} for the modulus $n$. For odd $n$, for example, the numbers
\[\varrho = \frac{-n+1}{2}, \ \frac{-n+3}{2} \cdots -1, 0, 1, 2 \cdots \frac{n-1}{2}\]
form such a complete system of residues.

The numbers $r$ are called the \emph{least} (or \emph{least positive}) residues, and the numbers $\varrho$ the \emph{least absolute residues}.

To continue the division indicated in \Go{\Here-e-1-115-1}{(1)}, let us denote $m, n, r$ by $m, m_1, m_2$, and then write $a_1, m_3$ for the quotient and remainder of dividing $m_1$ by $m_2$, and so on. If we also put $a_0$ for $a$, we get a sequence of equations:
\Weq{e-1-115-3}{3}{\begin{aligned}
m &= a_0\, m_1 + m_2\\
m_1 &= a_1\, m_2 + m_3\\
m_2 &= a_2\, m_3 + m_4\\
&\ \cdots\cdots\cdots\cdots\\
m_{\nu-1} &= a_{\nu-1}\, m_\nu + m_{\nu+1},
\end{aligned}}
which we can continue as long as none of the remainders vanishes, that is, as long as none of the divisions is exact. But since
\[m_1 > m_2 > m_3 > \cdots,\]
and there are only finitely many positive integers smaller than $m_1$, the division must come out exact after a finite number of divisions. If $m_\nu$ is divisible by $m_{\nu+1}$, then $m_{\nu+1}$ is the \emph{greatest common divisor of $m$ and} $m_1$.

For by equations \Go{\Here-e-1-115-3}{(3)}, $m_{\nu+1}$ then divides all the preceding $m_\mu$; conversely, every common divisor of two adjacent $m_\mu$ also divides all that follow, and so divides $m_{\nu+1}$ as well.

So if $m$ and $m_1$ have no common divisor apart from 1 (that is, if they are \emph{coprime} or \emph{relatively prime}), then $m_{\nu+1} = 1$ must hold, and we can write equations \Go{\Here-e-1-115-3}{(3)} as follows:
\Weq{}{4}{\frac{m}{m_1} = a_0 + \frac{m_2}{m_1}, \quad
\frac{m_1}{m_2} = a_1 + \frac{m_3}{m_2}, \cdots
\frac{m_{\nu-1}}{m_\nu} = a_{\nu-1} + \frac{1}{m_\nu}.}

\NFolio{1}{360}This gives the expansion of the fraction $m:m_1$ or $m:n$ into a \Example{78}\emph{continued fraction}. We get successively
\Weq{e-1-115-5}{5}{\frac{m}{n} = a_0 + \cfrac{1}{\dfrac{m_1}{m_2}}, \quad
\frac{m}{n} = a_0 + \cfrac{1}{a_1 + \cfrac{1}{\dfrac{m_2}{m_3}}} \cdots,}
and finally
\Weq{e-1-115-6}{6}{\frac{m}{n} = a_0 + \cfrac{1}{a_1 + \cfrac{1}{a_2 + \cdots + \cfrac{1}{a_{\nu-1} + \cfrac{1}{m_\nu}}}},}
and for ease of printing we also write these as
\Weq{e-1-115-7}{7}{\begin{aligned}
\frac{m}{n} &= \left(a_0, \frac{m_1}{m_2}\right), \quad \frac{m}{n} = \left(a_0, a_1, \frac{m_2}{m_3}\right)\\
\frac{m}{n} &= (a_0, a_1, a_2 \ldots a_{\nu-1}, m_\nu).
\end{aligned}}

There is still something to add. Every positive rational fraction can be written in the form $m:n$ with $m$ and $n$ relatively prime, so we can expand any such fraction into a continued fraction of the form \Go{\Here-e-1-115-6}{(6)} or \Go{\Here-e-1-115-7}{(7)}. This holds for negative rational fractions as well if we also allow negative values for the number $a_0$. But even then the $a_1, a_2 \ldots a_{\nu-1}, m_\nu$ are positive integers. These numbers are completely and unambiguously determined. There is only one respect in which we still have a choice.

Under the convention we have used so far, the last of the partial denominators $m_\nu$ is greater than 1, since we have assumed that $m_{\nu+1}$ is to be the first of the remainders equal to 1. Thus, if $a_\nu$ is a positive integer, we can set either
\[m_\nu = a_\nu\]
or
\[m_\nu = a_\nu + \frac{1}{1},\]
and so get the two continued fraction representations:
\Weq{}{8}{\Folio{1}{361}\frac{m}{n} = (a_0, a_1, a_2 \ldots a_\nu)
= (a_0, a_1, a_2 \ldots a_\nu, 1).}

I. \emph{Thus any rational fraction can be expanded into a continued fraction with either an even or an odd number of \Example{159}partial denominators, as we please.}

The numbers
\[\frac{m_1}{m_2}, \ \frac{m_2}{m_3}, \ \frac{m_3}{m_4} \ldots\]
that occur in formulas \Go{\Here-e-1-115-5}{(5)} we call the \emph{complete quotients} of the continued fraction; the numbers $a_0, a_1, a_2 \ldots$ are to be called the \emph{partial denominators} (although $a_0$ does not actually occur as a denominator).

If we replace $m$ by a number $m'$ congruent to it modulo $n$, the two fractions $m:n$ and $m':n$ differ only by an integer; so their continued fraction expansions differ only in their first terms $a_0$.

\WSec{1}{116}{Continued fraction expansion of irrational numbers.}{Continued fraction expansion of irrational numbers.}
If $x$ is a real irrational number, there is always one and only one integer $a_0$ such that $x$ lies between $a_0$ and $a_0 + 1$. The integer $a_0$ is positive if $x$ is greater than 1, zero if $x$ is a positive proper fraction, and negative if $x$ is negative. So if we set
\[x = a_0 + \frac{1}{x_1},\]
then $x_1$ is a positive improper fraction. Thus, if $a_1$ is the integer immediately \emph{below} $x_1$, then $a_1$ is positive. We set
\[\begin{aligned}
x_1 &= a_1 + \frac{1}{x_2}, \\
x_2 &= a_2 + \frac{1}{x_3}, \\
&\ \cdots\cdots\cdots \\
x_{n-1} &= a_{n-1} + \frac{1}{x_n},
\end{aligned}\]
\NFolio{1}{362}so that $x_1, x_2 \ldots x_n$ are positive improper fractions and $a_1, a_2 \ldots a_{n-1}$ are positive integers.

In the notation of the preceding section, then, $x$ is equal to the continued fraction
\[(a_0, a_1, a_2 \ldots a_{n-1}, x_n).\]

When $x$ is irrational, however, this continued fraction expansion can be \emph{carried on without limit}, that is, we can take $n$ as large as we please. Each continued fraction comes from the preceding one by setting
\[x_n = a_n + \frac{1}{x_{n+1}}.\]
Here too we call the integers $a_0, a_1, a_2 \ldots a_{n-1}$ the \emph{partial denominators}, and $x_n$ the \emph{complete quotient}.

The continued fraction expansion of rational numbers is included here as a special case. By theorem I, the continued fraction can be carried at most one term further if the complete quotient is an integer.

\WSec{1}{117}{The convergents.}{The convergents.}
If we turn a continued fraction
\Weq{e-1-117-1}{1}{x = (a_0, a_1, a_2 \ldots a_{n-1}, x_n),}
in which we can regard $x_n$ as a variable quantity, into an ordinary fraction, we get a linear expression in $x_n$ in both the numerator and the denominator. Thus
\Weq{e-1-117-2}{2}{x = \frac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}},}
where $P_n$, $Q_n$, $P_{n-1}$, $Q_{n-1}$ are integral rational functions of $a_0, a_1, a_2 \ldots a_{n-1}$. For the first values $n = 1, 2 \ldots$, this can be seen by direct calculation:
\[\begin{aligned}
x &= a_0 + \frac{1}{x_1} = \frac{a_0 x_1 + 1}{x_1}\\
&= a_0 + \cfrac{1}{a_1 + \cfrac{1}{x_2}} = \frac{(a_0 a_1 + 1)x_2 + a_0}{a_1 x_2 + 1}.
\end{aligned}\]

\NFolio{1}{363}If we assume that formula \Go{\Here-e-1-117-2}{(2)} has already been proved for $n$, then on setting
\[x_n = a_n + \frac{1}{x_{n+1}}\]
we get
\[x = \frac{(P_n a_n + P_{n-1}) x_{n+1} + P_n}{(Q_n a_n + Q_{n-1}) x_{n+1} + Q_n}.\]

\emph{But this is the formula we get from \Go{\Here-e-1-117-2}{(2)} by replacing $n$ with $n+1$ if we adopt the following rule for forming the $P_n$, $Q_n$:}
\Weq{e-1-117-3}{3}{\begin{aligned}
P_{n+1} &= a_n P_n + P_{n-1} \\
Q_{n+1} &= a_n Q_n + Q_{n-1}.
\end{aligned}}

These formulas completely determine the $P_n$, $Q_n$ for $n = 2, 3, 4 \ldots$ if we stipulate in addition that
\Weq{}{4}{\begin{aligned}
P_0 &= 1, & P_1 &= a_0, \\
Q_0 &= 0, & Q_1 &= 1.
\end{aligned}}

The fractions
\[\frac{P_0}{Q_0}, \ \frac{P_1}{Q_1}, \ \frac{P_2}{Q_2} \ldots,\]
the first of which, with denominator zero, is introduced only formally for the sake of uniformity, are called the \Example{101}\emph{convergents} of continued fraction \Go{\Here-e-1-117-1}{(1)}, with $P_n$ the numerator and $Q_n$ the denominator of the $n^{\text{th}}$ convergent.

The rule of formation \Go{\Here-e-1-117-3}{(3)} shows that if the $a$ are integers, then so are $P_n$ and $Q_n$. If the partial denominators are positive from $a_1$ on, then the denominators $Q_1, Q_2, Q_3 \ldots$ are all \emph{positive} and increase with $n$ and, since they are integers, increase without limit. Only in the special case where $a_1 = 1$ do we have $Q_1 = Q_2 = 1$, with the increase starting at $Q_3$; we can therefore state the following theorem:

II. \emph{If} $Q_{n-1}, Q_n$ \emph{are the denominators of two successive convergents, then}
\[0 \leqq Q_{n-1} \leqq Q_n, \quad Q_n = \infty \ \text{for} \ n = \infty,\]
\emph{where equality with the lower bound 0 can occur only for $n = 1$, and equality with the upper bound $Q_n$ only for $n = 2$.}

\NFolio{1}{364}The $P_1, P_2, P_3 \ldots$ are likewise all positive if $a_0$ is positive; if $a_0$ is negative, they are all negative, with the possible exception of $P_2 = a_0 a_1 + 1$, which can be zero. The $Q_n$ are quite independent of $a_0$. We can see how the $P_n$ depend on $a_0$ as follows.

If we take the sequence of numbers
\[a_1, \ a_2, \ a_3, \ a_4 \ldots\]
as given and consider the recurrence formula
\Weq{e-1-117-5}{5}{T_{n+1} = a_n T_n + T_{n-1},}
then $T_n$ is completely determined for all $n$ once $T_0$ and $T_1$ are given.

If we take two special cases, $Q_n$ and $R_n$, determined by the conditions
\Weq{e-1-117-6}{6}{\begin{aligned}
R_0 &= 1, & R_1 &= 0 \\
Q_0 &= 0, & Q_1 &= 1,
\end{aligned}}
we get the general solution of equation \Go{\Here-e-1-117-5}{(5)} in the form
\Weq{}{7}{T_n = T_0 R_n + T_1 Q_n,}
which thus also includes
\Weq{}{8}{P_n = R_n + a_0 Q_n.}
If we consider two solutions of \Go{\Here-e-1-117-5}{(5)}, $T_n$ and $S_n$, so that
\[\begin{aligned}
T_{n+1} &= a_n T_n + T_{n-1} \\
S_{n+1} &= a_n S_n + S_{n-1},
\end{aligned}\]
then eliminating $a_n$ gives
\[T_{n+1} S_n - T_n S_{n+1} = -(T_n S_{n-1} - T_{n-1} S_n),\]
or, if we set
\[T_n S_{n+1} - S_n T_{n+1} = \Delta_n,\]
\Weq{e-1-117-9}{9}{\Tight \Delta_n = -\Delta_{n-1} = \Delta_{n-2} = \cdots = (-1)^n \Delta_0.}

But for $T_n = R_n$ and $S_n = Q_n$ we have $\Delta_0 = 1$, [by \Go{\Here-e-1-117-6}{(6)}], and so by \Go{\Here-e-1-117-9}{(9)}
\[R_n Q_{n+1} - Q_n R_{n+1} = (-1)^n,\]
or, replacing $n$ by $n-1$ and reversing the sign,
\Weq{}{10}{R_n Q_{n-1} - Q_n R_{n-1} = (-1)^n.}

If we apply this to two functions $T_n$, $S_n$ defined by
\[T_n = T_0 R_n + T_1 Q_n, \quad S_n = S_0 R_n + S_1 Q_n,\]
\NFolio{1}{365}it follows that
\[T_n S_{n-1} - S_n T_{n-1} = (-1)^n (T_0 S_1 - T_1 S_0),\]
and in particular that
\Weq{}{11}{P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n.}

This formula, which we shall put to many more uses, shows that the numbers $P_n$, $Q_n$ have no common divisor, and thus that the convergents $P_n : Q_n$ cannot be reduced by cancellation.

If the continued fraction is finite, so that the complete quotient $x_{n-1} = a_{n-1}$ is an integer, then we form the convergents only as far as
\[\frac{P_n}{Q_n} = \frac{P_{n-1} a_{n-1} + P_{n-2}}{Q_{n-1} a_{n-1} + Q_{n-2}},\]
and formula \Go{\Here-e-1-117-2}{(2)} shows that the \emph{last convergent agrees with the value of the continued fraction.}

\WSec{1}{118}{Solution of indeterminate equations with two unknowns.}{Solution of indeterminate equations with two unknowns.}
The formulas we have just found lead to the solution of a problem that occurs in many applications:

\emph{Let $\alpha$, $\beta$ be two given integers with no common divisor. We are to find two other integers that satisfy the condition:}
\Weq{e-1-118-1}{1}{\alpha y - \beta x = 1.}

If this problem has a solution at all, it has infinitely many solutions, all of which can be derived from one of them.

For if $x_0$, $y_0$ is a solution, so that
\Weq{e-1-118-2}{2}{\alpha y_0 - \beta x_0 = 1,}
subtracting \Go{\Here-e-1-118-1}{(1)} and \Go{\Here-e-1-118-2}{(2)} gives
\[\alpha (y - y_0) = \beta (x - x_0).\]
It follows, since $\alpha$ has no common divisor with $\beta$,
\NFolio{1}{366}that $x - x_0$ is divisible by $\alpha$; if we therefore set, with $h$ denoting an arbitrary integer,
\[x = x_0 + h \alpha,\]
then
\[y = y_0 + h \beta,\]
and all the solutions of \Go{\Here-e-1-118-1}{(1)} are included in this form.

We need therefore look for only \emph{one} solution of \Go{\Here-e-1-118-1}{(1)}, which we can always find as follows. We assume $\beta$ is positive, which does not materially restrict generality, since we can replace $x$ by $-x$ if necessary, and following \Go{\Here-s-1-115}{\S~115} we expand the rational number $\alpha : \beta$ as a continued fraction:
\[\frac{\alpha}{\beta} = (a_0, a_1, a_2 \ldots a_{n-1}).\]

We form its convergents
\[\frac{P_0}{Q_0}, \quad \frac{P_1}{Q_1}, \quad \frac{P_2}{Q_2} \cdots \frac{P_{n-1}}{Q_{n-1}}, \quad \frac{P_n}{Q_n},\]
so that
\[\frac{\alpha}{\beta} = \frac{P_n}{Q_n}.\]

Now $\alpha$, $\beta$ have no common divisor, and neither do $P_n$, $Q_n$; and since $\beta$ and $Q_n$ are positive, we have
\[\alpha = P_n, \quad \beta = Q_n.\]
Furthermore, since by \Go{\Here-s-1-117}{\S~117}
\[P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n,\]
it follows that
\Weq{}{3}{x = (-1)^n P_{n-1}, \quad y = (-1)^n Q_{n-1}}
are integers satisfying equation \Go{\Here-e-1-118-1}{(1)}, and this solves the problem completely.

For numbers of moderate size the calculation is fairly simple.

If, for example, we take $\alpha = 24335$, $\beta = 3588$, we first get by \Go{\Here-s-1-115}{\S~115} the continued fraction
\[\frac{24335}{3588} = (6,\ 1,\ 3,\ 1,\ 1,\ 2,\ 6,\ 2,\ 1,\ 1,\ 4),\]
and the convergents
\[\frac{1}{0}, \quad \frac{6}{1}, \quad \frac{7}{1}, \quad \frac{27}{4}, \quad \frac{34}{5}, \quad \frac{61}{9}, \quad \frac{156}{23}, \quad \frac{997}{147}, \quad \frac{2150}{317}, \quad \frac{3147}{464},\]
\[\Tight \frac{5297}{781}, \quad \frac{24335}{3588},\]
\NFolio{1}{367}and since here $n = 11$, which is odd, we must set
\[x = -5297, \quad y = -781.\]

These values of $x$, $y$ are the smallest in absolute value that satisfy equation \Go{\Here-e-1-118-1}{(1)}.

We get the least positive solution by adding $\alpha$ and $\beta$ to these values, so that
\[x = 19038, \quad y = 2807.\]

To this we can also reduce the problem of solving the more general equation
\Weq{e-1-118-4}{4}{\alpha y - \beta x = \gamma}
in integers $x$, $y$.

To begin with, it is clear that if \Go{\Here-e-1-118-4}{(4)} is to be solvable at all, every common divisor of $\alpha$ and $\beta$ must also divide $\gamma$. Such a common divisor is then removed by division. So here too we assume that $\alpha$ and $\beta$ have no common divisor. It then follows just as above that all the solutions of \Go{\Here-e-1-118-4}{(4)} can be derived from one of them, $x_0$, $y_0$, in the form
\[x = x_0 + h \alpha, \quad y = y_0 + h \beta,\]
where $h$ is an unspecified integer. If we then set
\[x = \gamma \xi, \quad y = \gamma \eta\]
in \Go{\Here-e-1-118-4}{(4)} and divide by $\gamma$, \Go{\Here-e-1-118-4}{(4)} becomes
\[\alpha \eta - \beta \xi = 1,\]
an equation of the form \Go{\Here-e-1-118-1}{(1)}.

The solution is completely determined if one more condition is given from which we can determine $h$, for example that $y$ should lie between $0$ and $\beta$, with one of the two bounds included. Let us sum this up in the following theorem:

III. \emph{The indeterminate equation}
\[\alpha y - \beta x = \gamma\]
\emph{always has an integer solution $x$, $y$ if $\alpha$, $\beta$, $\gamma$ are integers and $\alpha$ and $\beta$ have no common divisor, and only one if the condition}
\[0 \leqq y < \beta,\]
\emph{or}
\[0 < y \leqq \beta\]
\emph{is added}.

\NFolio{1}{368}But from what we said above, there are also always solutions of equation \Go{\Here-e-1-118-4}{(4)} if $\gamma$ is divisible by the greatest common divisor of $\alpha$ and $\beta$. In particular, we can state the theorem: \emph{The greatest common divisor $\delta$ of two numbers $\alpha$, $\beta$ can be written in the form}
\[\alpha x - \beta y = \delta,\]
\emph{where $x$, $y$ are integers.}

Theorem III can be generalized as follows:

\emph{If $\alpha_1$, $\alpha_2$, $\alpha_3 \ldots$ are any number of given integers with no divisor common to them all, and $m$ is any given number, then we can always choose the integers $x_1$, $x_2$, $x_3 \ldots$ so that}
\Weq{e-1-118-5}{5}{m = \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3 + \cdots}
\emph{holds.}

If the right-hand side of \Go{\Here-e-1-118-5}{(5)} consists of only two terms, this theorem coincides with theorem III. Now assume we have proved that an equation \Go{\Here-e-1-118-5}{(5)} can be satisfied when its right-hand side consists of fewer terms. If $\delta$ is the greatest common divisor of $\alpha_2$, $\alpha_3 \ldots$, then since $\delta$ must be relatively prime to $\alpha_1$, we can satisfy both equations
\[\delta = \alpha_2 y_2 + \alpha_3 y_3 + \cdots\]
and
\[m = \alpha_1 x_1 + \delta x\]
with integer values of $x$, $x_1$, $y_2$, $y_3 \ldots$. Equation \Go{\Here-e-1-118-5}{(5)} is then satisfied by
\[x_1, \quad x_2 = x y_2, \quad x_3 = x y_3 \ldots.\]

In number theory the problem solved by theorem III is also stated like this: If $\alpha$, $\beta$, $\gamma$ are given numbers, we are to find a number $y$ that satisfies the congruence
\[\alpha y \equiv \gamma \pmod{\beta}.\]
This problem therefore always has a solution if $\gamma$ is divisible by the greatest common divisor of $\alpha$ and $\beta$.

\NextFolio{1}{369}\WSec{1}{119}{Convergence of the convergents.}{Convergence of the convergents.}
We now assume that the sequence of numbers $a_1, a_2, a_3 \ldots$ is infinite, and form the difference of two successive convergents:
\Weq{e-1-119-1}{1}{\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}} = \frac{(-1)^n}{Q_n Q_{n-1}}.}

This difference is thus positive for even $n$ and negative for odd $n$, and its absolute value decreases to zero as $n$ grows without limit. If we also form from \Go{\Here-e-1-119-1}{(1)}
\Weq{}{2}{\begin{aligned}
\frac{P_n}{Q_n} - \frac{P_{n-2}}{Q_{n-2}} &= \frac{(-1)^n}{Q_n Q_{n-1}} + \frac{(-1)^{n+1}}{Q_{n-1} Q_{n-2}} \\
&= \frac{(-1)^n}{Q_{n-1}}\left(\frac{1}{Q_n} - \frac{1}{Q_{n-2}}\right),
\end{aligned}}
then, since $Q_{n-2} < Q_n$, it follows that this difference is negative for even $n$ and positive for odd $n$.

It follows that the sequence of convergents with even index
\Weq{e-1-119-3}{3}{\frac{P_2}{Q_2}, \quad \frac{P_4}{Q_4}, \quad \frac{P_6}{Q_6} \ldots}
is \emph{decreasing}, and the sequence of convergents with odd index
\Weq{e-1-119-4}{4}{\frac{P_1}{Q_1}, \quad \frac{P_3}{Q_3}, \quad \frac{P_5}{Q_5} \ldots}
is \emph{increasing}.

Now by \Go{\Here-s-1-117}{\S~117}
\[x = \frac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}},\]
so
\Weq{e-1-119-5}{5}{\frac{P_n}{Q_n} - x = \frac{(-1)^n}{Q_n(Q_n x_n + Q_{n-1})},}
and since $Q_n, Q_{n-1}, x_n$ are positive, all the numbers in sequence \Go{\Here-e-1-119-3}{(3)} are greater than $x$, and all those in sequence \Go{\Here-e-1-119-4}{(4)} less than $x$.

\NFolio{1}{370}The difference \Go{\Here-e-1-119-5}{(5)} becomes arbitrarily small as $n$ increases without limit; and since $x_n > a_n$, so that $Q_n x_n + Q_{n-1} > Q_{n+1}$, it is less in absolute value than
\Weq{e-1-119-6}{6}{\frac{1}{Q_n Q_{n+1}},}
and all the more so than $1 : Q_n^2$.

The numbers in sequence \Go{\Here-e-1-119-3}{(3)} thus decrease toward the limit $x$, while those in sequence \Go{\Here-e-1-119-4}{(4)} increase toward it. Expression \Go{\Here-e-1-119-6}{(6)} gives a measure of the error we make in replacing $x$ by the convergent $P_n : Q_n$.

\emph{The convergents are thus approximate expressions for irrational numbers in terms of rational fractions}.

The following theorem expresses that, for the same degree of approximation to the irrational number $x$, these convergents are as simple as possible:

IV. \emph{Between the two rational fractions}
\[\frac{P_n}{Q_n}, \quad \frac{P_{n-1}}{Q_{n-1}}\]
\emph{we cannot insert any other rational fraction whose denominator is less than $Q_n$ or even equal to $Q_n$}.

Suppose the rational fraction $M : N$ lies between the convergents $P_n : Q_n$ and $P_{n-1} : Q_{n-1}$. Then the difference
\[\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}}\]
is greater in absolute value than, and has the same sign as,
\[\frac{M}{N} - \frac{P_{n-1}}{Q_{n-1}},\]
so
\[(-1)^n \left(\frac{P_n}{Q_n} - \frac{P_{n-1}}{Q_{n-1}}\right) > (-1)^n \left(\frac{M}{N} - \frac{P_{n-1}}{Q_{n-1}}\right).\]

Multiplying both sides by $N Q_{n-1}$ thus gives, by \Go{\Here-e-1-119-1}{(1)},
\[\frac{N}{Q_n} > (-1)^n (M Q_{n-1} - N P_{n-1}),\]
and since the right-hand side is a positive integer and therefore at least 1, it follows that
\[N > Q_n.\]

\NextFolio{1}{371}\WSec{1}{120}{Equivalent numbers.}{Equivalent numbers.}
Continued fractions lead us to consider a particular kind of linear substitution that is of great importance in algebra and number theory generally, and that we shall look at a little more closely.

If $x$ and $y$ are two numbers, or even variable quantities, related by
\Weq{e-1-120-1}{1}{y = \frac{\alpha x + \beta}{\gamma x + \delta},}
where $\alpha, \beta, \gamma, \delta$ are \emph{integers} satisfying the condition
\Weq{}{2}{\alpha \delta - \beta \gamma = \varepsilon = \pm 1,}
we call $x$ and $y$ \Example{8}\emph{equivalent}\footnote{Cf. Dedekind, Schreiben an Herrn Borchardt über die Theorie der elliptischen Modulfunctionen. Crelle's Journal, vol.~83 (1877).} to each other. We call them \emph{properly} or \emph{improperly equivalent}, according as $\varepsilon = +1$ or $\varepsilon = -1$. This relation is mutual, for \Go{\Here-e-1-120-1}{(1)} gives
\Weq{}{3}{x = \frac{\delta y - \beta}{-\gamma y + \alpha}.}

\emph{If two quantities are equivalent to a third, then they are also equivalent to each other.}

For if
\Weq{e-1-120-4}{4}{x = \frac{\alpha' z + \beta'}{\gamma' z + \delta'},}
then \Go{\Here-e-1-120-1}{(1)} gives
\Weq{e-1-120-5}{5}{y = \frac{\alpha'' z + \beta''}{\gamma'' z + \delta''},}
where
\Weq{e-1-120-6}{6}{\begin{aligned}
\alpha'' &= \alpha \alpha' + \beta \gamma', \quad \beta'' = \alpha \beta' + \beta \delta', \\
\gamma'' &= \gamma \alpha' + \delta \gamma', \quad \delta'' = \gamma \beta' + \delta \delta',
\end{aligned}}
and
\Weq{e-1-120-7}{7}{\alpha'' \delta'' - \beta'' \gamma'' = (\alpha \delta - \beta \gamma)(\alpha' \delta' - \beta' \gamma'),}
or
\Weq{e-1-120-8}{8}{\varepsilon'' = \varepsilon \varepsilon'.}

\NFolio{1}{372}The substitution \Go{\Here-e-1-120-5}{(5)} is said to be \emph{composed} of \Go{\Here-e-1-120-1}{(1)} and \Go{\Here-e-1-120-4}{(4)}.

We find that we need a shorter notation for these substitutions. Since what often matters is not the variables but only the entries $\alpha, \beta, \gamma, \delta$ of the substitution, we denote the whole substitution \Go{\Here-e-1-120-1}{(1)} by its entries, or even by just a single letter
\Weq{}{9}{S = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},}
and then, when necessary, write equation \Go{\Here-e-1-120-1}{(1)} as follows:
\[y = S(x) = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}(x).\]

We denote the composition of two substitutions by placing their symbols side by side, though we must pay attention to their \emph{order}; thus
\Weq{e-1-120-10}{10}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = \begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix},}
or
\Weq{}{11}{S S' = S''.}

Formulas \Go{\Here-e-1-120-6}{(6)} give the rule for forming a composite substitution. We can derive it from the multiplication rule for determinants, but we must remember to sum across the rows in the first factor and down the columns in the second, just as formulas \Go{\Here-e-1-120-6}{(6)} show.

Just as we compose two substitutions, we can also compose several:
\[S S_1 S_2 S_3 \ldots.\]

In forming a composite substitution we must not, at least in general, interchange the components; but we may combine any two adjacent ones into one, then another two, and so on. That is, the \emph{commutative} law does not hold, but the \emph{associative} law does.

This follows at once from the fact that if $x$ is expressed in terms of $x_1$, $x_1$ in terms of $x_2$, and $x_2$ in terms of $x_3$, we can find the expression for $x$ in terms of $x_3$ either by first replacing $x_1$ in the expression for $x$ by its expression in terms of $x_2$, and then expressing $x_2$ in terms of $x_3$, or by
\NFolio{1}{373}first expressing $x_1$ in terms of $x_3$ and substituting this into the expression for $x$ in terms of $x_1$.

By \Go{\Here-e-1-120-8}{(8)}, a composite equivalence is \emph{proper} or \emph{improper} depending on whether the number of improper ones among its components is even or odd.

If we compose the two substitutions
\Weq{e-1-120-12}{12}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}, \quad
\begin{pmatrix}\varepsilon\delta, & -\varepsilon\beta\\ -\varepsilon\gamma, & \varepsilon\alpha\end{pmatrix},}
then, whichever of the two we put first, we get
\Weq{e-1-120-13}{13}{\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}.}

By \Go{\Here-e-1-120-1}{(1)}, this substitution amounts to $y = x$; it changes nothing and is called the \emph{identity substitution}, and may also be denoted briefly by \Go{\Here-e-1-120-1}{(1)}. We therefore call the two substitutions \Go{\Here-e-1-120-12}{(12)} \emph{inverses} of each other and denote them by
\[S, \; S^{-1},\]
or write
\Weq{}{14}{\begin{pmatrix}\varepsilon\delta, & -\varepsilon\beta\\ -\varepsilon\gamma, & \varepsilon\alpha\end{pmatrix} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}^{-1}.}

Composition with the identity substitution \Go{\Here-e-1-120-13}{(13)} leaves every other substitution unchanged.

From this we can prove the following theorem very simply:

V. \emph{All rational numbers are equivalent to one another, both properly and improperly.}

For suppose $m:n$ and $m':n'$ are two rational fractions, with no common divisor between $m$ and $n$ or between $m'$ and $n'$. By \Go{\Here-s-1-118}{\S~118}, if we choose $\varepsilon, \varepsilon'$ to be $\pm 1$ as we please, we can determine the numbers $\mu, \nu$ and $\mu', \nu'$ so that
\[m\nu - n\mu = \varepsilon, \qquad m'\nu' - n'\mu' = \varepsilon',\]
and thus
\[M = \begin{pmatrix}m, & \mu\\ n, & \nu\end{pmatrix}, \quad M' = \begin{pmatrix}m', & \mu'\\ n', & \nu'\end{pmatrix}\]
are two linear substitutions. Then
\[M M'^{-1} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\]
is also a linear substitution, and
\[\Folio{1}{374}\begin{pmatrix}m, & \mu\\ n, & \nu\end{pmatrix} = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\begin{pmatrix}m', & \mu'\\ n', & \nu'\end{pmatrix},\]
so
\[m = \alpha m' + \beta n', \qquad n = \gamma m' + \delta n',\]
and therefore
\[\frac{m}{n} = \dfrac{\alpha\dfrac{m'}{n'}+\beta}{\gamma\dfrac{m'}{n'}+\delta},\]
which was to be proved. The equivalence is proper or improper according as $\varepsilon = \varepsilon'$ or $\varepsilon = -\varepsilon'$.

Every number is improperly equivalent to its negative and to its reciprocal, for
\[-x = \begin{pmatrix}-1, & 0\\ 0, & 1\end{pmatrix}(x), \qquad \frac{1}{x} = \begin{pmatrix}0, & 1\\ 1, & 0\end{pmatrix}(x).\]

\WSec{1}{121}{Expansion of equivalent numbers in continued fractions.}{Expansion of equivalent numbers in continued fractions.}
If one of two equivalent numbers is irrational, so is the other, and if one is real, so is the other. We make both assumptions, then: in
\Weq{e-1-121-1}{1}{y = \dfrac{\alpha x + \beta}{\gamma x + \delta}, \qquad \alpha\delta - \beta\gamma = \varepsilon}
we take $x$ to be irrational and real, and we now want to see how the continued fraction expansion of $y$ can be derived from that of $x$.

Let $x$, then, be expanded as a continued fraction with complete quotient $x_n$:
\Weq{e-1-121-2}{2}{x = (a_0, a_1, a_2 \ldots a_{n-1}, x_n),}
where for now we leave $n$ unspecified.

In terms of the convergents, this gives
\Weq{}{3}{x = \dfrac{P_n x_n + P_{n-1}}{Q_n x_n + Q_{n-1}}, \qquad P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n.}

\NFolio{1}{375}Substituting this into \Go{\Here-e-1-121-1}{(1)} gives
\Weq{}{4}{y = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} P_n, & P_{n-1} \\ Q_n, & Q_{n-1} \end{pmatrix}(x_n) = \begin{pmatrix} R_n, & R_{n-1} \\ S_n, & S_{n-1} \end{pmatrix}(x_n),}
where, by \Go{\Here-e-1-120-10}{\S~120, (10)} and \Go{\Here-e-1-120-6}{(6)}, \Go{\Here-e-1-120-7}{(7)},
\Weq{e-1-121-5}{5}{\begin{aligned}
R_n &= \alpha P_n + \beta Q_n, & R_{n-1} &= \alpha P_{n-1} + \beta Q_{n-1}, \\
S_n &= \gamma P_n + \delta Q_n, & S_{n-1} &= \gamma P_{n-1} + \delta Q_{n-1},
\end{aligned}}
and
\Weq{e-1-121-6}{6}{R_n S_{n-1} - S_n R_{n-1} = (-1)^n \varepsilon.}

Writing $S_n$ in the form
\[S_n = Q_n\left(\gamma \frac{P_n}{Q_n} + \delta\right),\]
we see that, since $P_n : Q_n$ approaches the value of $x$ as closely as we please and $Q_n$ is positive, $S_n$, when $n$ is chosen large enough, has the same sign as
\[(\gamma x + \delta).\]
Since $x$ is irrational, this quantity is not zero, and we will assume it to be positive. If it were negative, we would need only change the signs of the four numbers $\alpha, \beta, \gamma, \delta$ together, leaving \Go{\Here-e-1-121-1}{(1)} unchanged, to make it positive.

So $S_n$ will be positive for sufficiently large $n$. But now \Go{\Here-e-1-121-5}{(5)}, together with \Go{\Here-s-1-117}{\S~117}, gives
\[S_{n+1} = a_n S_n + S_{n-1},\]
from which we conclude that if $n$ is large enough for $S_{n-2}$ and the following $S$ to be positive, then $S_n$ increases with $n$, so that
\Weq{e-1-121-7}{7}{S_n > S_{n-1} > 0.}

We now expand the rational fraction $R_n : S_n$ as a finite continued fraction
\Weq{}{8}{\frac{R_n}{S_n} = (b_0, b_1, b_2 \ldots b_{m-1}),}
and denote the next-to-last convergent by $R' : S'$, so that we have the relation
\Weq{e-1-121-9}{9}{R_n S' - S_n R' = (-1)^m.}

By theorem I in \Go{\Here-s-1-115}{\S~115}, however, we can take $m$ to be even or odd as we please, and we choose it so that
\[(-1)^m = (-1)^n \varepsilon.\]
Besides, as we know from \Go{\Here-s-1-117}{\S~117}, II,
\Weq{e-1-121-10}{10}{\Folio{1}{376}S_n \geqq S' \geqq 0,}
where equality at the lower bound is possible only for $m = 1$, and at the upper bound only for $m = 2$ and $b_1 = 1$. Thus either can occur only when $S_n = 1$, which by \Go{\Here-e-1-121-7}{(7)} we can avoid by taking $n$ large enough.

But by \Go{\Here-s-1-118}{\S~118}, III, conditions \Go{\Here-e-1-121-9}{(9)}, \Go{\Here-e-1-121-10}{(10)} completely determine the numbers $S', R'$, and by \Go{\Here-e-1-121-6}{(6)}, \Go{\Here-e-1-121-7}{(7)} the numbers $S_{n-1}, R_{n-1}$ satisfy the same conditions. It follows that
\[S' = S_{n-1}, \qquad R' = R_{n-1}.\]

It now follows further that the continued fraction with complete quotient $x_n$,
\Weq{e-1-121-11}{11}{(b_0, b_1, b_2 \ldots b_{m-1}, x_n),}
has the value
\[\dfrac{R_n x_n + R_{n-1}}{S_n x_n + S_{n-1}},\]
\emph{and so agrees with $y$}.

If we now expand $x_n$ further as a continued fraction
\[x_n = (a_n, a_{n+1}, a_{n+2} \ldots),\]
then \Go{\Here-e-1-121-2}{(2)} and \Go{\Here-e-1-121-11}{(11)} give
\[x = (a_0, a_1, a_2 \ldots a_{n-1}, a_n, a_{n+1}, a_{n+2} \ldots)\]
and
\[y = (b_0, b_1, b_2 \ldots b_{m-1}, a_n, a_{n+1}, a_{n+2} \ldots),\]
or, in words, the theorem:

VI. \emph{The continued fraction expansions of two equivalent numbers agree from a certain partial denominator on}.

We can add that if the equivalence is proper ($\varepsilon = +1$), the numbers of partial denominators before those that agree are either both even or both odd, and that if the equivalence is improper, the number is even in one expansion and odd in the other.

It is easy to see that the converse also holds. For if two continued fractions agree from a certain partial denominator on, they can be written so as to have the same complete quotient. But the value of a continued fraction is always equivalent to each of its complete quotients [\Go{\Here-e-1-117-2}{\S~117, (2)}]; \emph{thus two continued fractions with the same complete quotient are also equivalent to each other.}

\NextFolio{1}{377}\WSec{1}{122}{Quadratic irrational numbers.}{Quadratic irrational numbers.}
Simple and beautiful laws emerge when we use continued fraction expansions to find the roots of a quadratic equation. A root of a quadratic equation with integer coefficients has the form
\Weq{}{1}{\omega = x + y\sqrt{d},}
where $x$, $y$, $d$ are rational numbers, integral or fractional. But without restricting generality we may take $d$ \emph{to be an integer with no square divisor}; for if $d$ has a denominator, we can multiply its numerator and denominator by that denominator and absorb into $y$ the square roots of the resulting square denominator and of any square divisor of the numerator. We further assume that $d$ is not equal to 1, since otherwise $\omega$ would be rational; $d$ can be positive or negative, and on this depends whether $\omega$ is real or imaginary.

If we change the sign of the square root, we get
\Weq{}{2}{\omega' = x - y\sqrt{d},}
which is called the \emph{conjugate} of $\omega$. The product of the two numbers $\omega$, $\omega'$,
\[\omega\omega' = x^2 - y^2 d,\]
is called the \emph{norm of} $\omega$ (or of $\omega'$). \emph{The norm of a product of two quadratic irrational numbers is equal to the product of the norms}.

The numbers $\omega$ and $\omega'$ are the roots of an equation with rational coefficients:
\Weq{e-1-122-3}{3}{\omega^2 - 2x\omega + (x^2 - y^2 d) = 0.}

To turn it into an equation with integer coefficients, we set
\Weq{e-1-122-4}{4}{x^2 - y^2 d = -\frac{a}{c}, \quad 2x = \frac{b}{c},}
where $a$, $b$, $c$ are integers with no common divisor, and from \Go{\Here-e-1-122-3}{(3)} we get
\Weq{e-1-122-5}{5}{c\omega^2 = a + b\omega,}
that is, a \emph{primitive} equation with integer coefficients.

\NFolio{1}{378}The numbers $a$, $b$, $c$ are determined by \Go{\Here-e-1-122-4}{(4)} only up to a common sign.

The discriminant of \Go{\Here-e-1-122-5}{(5)}\Sic{1x87} is
\Weq{e-1-122-6}{6}{D = b^2 + 4ac = 4c^2 y^2 d,}
which we will also call the \emph{discriminant of the irrational number} $\omega$. Thus $D$ is an integer with the same sign as $d$ and is divisible by $d$; for if $p$ is a prime divisor of $d$, occurring in $d$ only once by assumption, then $p$ cannot divide the denominator of $2cy$ and must therefore, by \Go{\Here-e-1-122-6}{(6)}, divide $D$. So $2cy$ is also an integer, and the quotient $D:d$ is a square.

By \Go{\Here-e-1-122-4}{(4)} and \Go{\Here-e-1-122-6}{(6)}, we can write $\omega$ and $\omega'$ as
\Weq{e-1-122-7}{7}{\omega = \frac{\sqrt{D}+b}{2c}, \quad \omega' = \frac{-\sqrt{D}+b}{2c},}
or, what amounts to the same thing,
\Weq{e-1-122-8}{8}{\omega = \frac{2a}{\sqrt{D}-b}, \quad \omega' = \frac{-2a}{\sqrt{D}+b},}
if the sign of the square root is fixed by
\Weq{e-1-122-9}{9}{\sqrt{D} = 2cy\sqrt{d}.}
Since an even square is divisible by 4, while an odd square leaves a remainder of 1 when divided by 4, \Go{\Here-e-1-122-6}{(6)} shows that we must have
\Weq{}{10}{D \equiv 0 \quad \text{or} \quad \equiv 1 \pmod{4}.}

We also want to see how the numbers $a$, $b$, $c$, $D$ change when we pass from $\omega$ to an equivalent number $\omega_1$. Let, then,
\Weq{}{11}{\omega_1 = \frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \omega = \frac{\delta\omega_1-\beta}{-\gamma\omega_1+\alpha}, \quad \alpha\delta - \beta\gamma = \varepsilon.\Sic{1x85}}

From \Go{\Here-e-1-122-5}{(5)} we get the quadratic equation for $\omega_1$
\Weq{}{12}{c_1\omega_1^2 = a_1 + b_1\omega_1,}
on setting
\Weq{e-1-122-13}{13}{\begin{aligned}
\mp a_1 &= -a\alpha^2 + b\alpha\beta + c\beta^2\\
\pm b_1 &= -2a\alpha\gamma + b(\alpha\delta+\beta\gamma) + 2c\beta\delta,\\
\pm c_1 &= -a\gamma^2 + b\gamma\delta + c\delta^2.
\end{aligned}\Sic{1x86}}
Solving \Go{\Here-e-1-122-13}{(13)} for $a$, $b$, $c$ gives
\Weq{e-1-122-14}{14}{\Folio{1}{379}\begin{aligned}
a &= \pm(a_1\delta^2 + b_1\beta\delta - c_1\beta^2)\\
b &= \pm(2a_1\gamma\delta + b_1(\alpha\delta + \beta\gamma) - 2c_1\alpha\beta),\\
-c &= \pm(a_1\gamma^2 + b_1\alpha\gamma - c_1\alpha^2),
\end{aligned}}
and further
\Weq{e-1-122-15}{15}{b^2 + 4ac = b_1^2 + 4a_1c_1 = D.}

Since $a$, $b$, $c$ have no common divisor, neither do $a_1$, $b_1$, $c_1$, as we see from \Go{\Here-e-1-122-14}{(14)}, and $a_1$, $b_1$, $c_1$ have the same meaning for $\omega_1$ as $a$, $b$, $c$ have for $\omega$.

VII. \emph{We also see from \Go{\Here-e-1-122-15}{(15)} that for equivalent numbers not only the irrationality $\sqrt{d}$ but also the discriminant is the same}.

If we set
\Weq{e-1-122-16}{16}{\omega_1 = x_1 + y_1\sqrt{d} = \frac{\alpha(x+y\sqrt{d})+\beta}{\gamma(x+y\sqrt{d})+\delta},}
and, to determine $x_1$, $y_1$, multiply the numerator and denominator of the last fraction by $\gamma(x-y\sqrt{d})+\delta$, then \Go{\Here-e-1-122-4}{(4)} and \Go{\Here-e-1-122-13}{(13)} give
\Weq{}{17}{2x_1 = \frac{b_1}{c_1}, \qquad y_1 = \frac{\varepsilon y c}{c_1}.}
Thus, if $\sqrt{D}$ is understood in the same sense as in \Go{\Here-e-1-122-7}{(7)} and \Go{\Here-e-1-122-8}{(8)}, then by \Go{\Here-e-1-122-9}{(9)}
\Weq{}{18}{\omega_1 = \frac{b_1 + \varepsilon\sqrt{D}}{2c_1}.}

\WSec{1}{123}{Reduced numbers with negative discriminant.}{Reduced numbers with negative discriminant.}
Our discussion so far applies equally to real and imaginary quadratic irrational numbers, and hence to positive and negative discriminants. But now we must separate the two cases, and we begin with negative discriminants. We are thus dealing with imaginary numbers:
\Weq{}{1}{\omega = x + y\sqrt{d} = \xi + i\eta,}
where $\xi$ and $\eta$ are real. We need consider only one of the two conjugate numbers $\xi+i\eta$, $\xi-i\eta$. So we take $\eta$ to be positive and give the following definition:

\NFolio{1}{380}\emph{A complex number $\omega = \xi + i\eta$ with positive $\eta$ is called reduced if}
\Weq{e-1-123-2}{2}{-\tfrac12 \leqq \xi \leqq \tfrac12, \quad \xi^2+\eta^2 \geqq 1.}

If we take $\xi$, $\eta$ as rectangular coordinates in a plane, each number $\omega$ is represented by a point of the plane, and the positions of the points corresponding to the \Example{133}reduced numbers are shown by the shaded region in Fig.~26 (including its boundary), which we call the fundamental region.

\FigLine{\Fig{26}}

From conditions \Go{\Here-e-1-123-2}{(2)} it also follows, as is easy to check in the figure, that
\Weq{e-1-123-3}{3}{\eta^2 \geqq \tfrac34.}

If we now pass from a number $\omega$ to an equivalent number $\omega_1$, formula \Go{\Here-e-1-122-16}{(16) of the preceding section} gives
\Weq{e-1-123-4}{4}{\omega_1 = \frac{(\alpha\xi+\beta)+i\alpha\eta}{(\gamma\xi+\delta)+i\gamma\eta} = \frac{[(\alpha\xi+\beta)(\gamma\xi+\delta)+\alpha\gamma\eta^2]+i\varepsilon\eta}{(\gamma\xi+\delta)^2+\gamma^2\eta^2},}
and this formula shows that $\eta_1$ has the same sign as $\eta$ or the opposite sign, according as $\varepsilon = +1$ or $=-1$, that is, according as the equivalence is proper or improper.

If, then, we restrict ourselves to numbers with positive imaginary part, only proper equivalence comes into play, and we now prove the fundamental theorem:

1. \emph{Every imaginary quadratic irrational number $x+y\sqrt{d}$ with positive imaginary part is equivalent to a reduced number.}

If by $\alpha$ we mean the integer nearest to $\xi$, then $\omega-\alpha$ satisfies the first of conditions \Go{\Here-e-1-123-2}{(2)}, namely that $-\tfrac12 \leqq \xi-\alpha \leqq \tfrac12$.

If now
\Weq{e-1-123-5}{5}{r^2 = (\xi-\alpha)^2+\eta^2 = (\omega-\alpha)(\omega'-\alpha)}
is greater than or equal to 1, then $\omega-\alpha$, which is equivalent to $\omega$, is already reduced. Otherwise, using a continued fraction expansion, we set
\Weq{e-1-123-6}{6}{\Folio{1}{381}\omega = \alpha - \dfrac{1}{\omega_1},}
so that $\omega_1 = \xi_1 + i\eta_1$ is also equivalent to $\omega$. We now treat the number $\omega_1$ just as we treated $\omega$, setting, if $\omega_1 - \alpha_1$ is not yet reduced,
\Weq{}{7}{\omega_1 = \alpha_1 - \dfrac{1}{\omega_2},}
and so on. If we consider the sequence of quantities formed in the same way as \Go{\Here-e-1-123-5}{(5)},
\[r_1^2 = (\xi_1-\alpha_1)^2 + \eta_1^2, \quad r_2^2 = (\xi_2-\alpha_2)^2 + \eta_2^2 \ldots,\]
all that remains to be shown is that after finitely many steps of this kind we reach an $r_\nu^2$ that is equal to or greater than 1.

But by \Go{\Here-e-1-123-6}{(6)},
\[r^2 = (\omega-\alpha)(\omega'-\alpha) = \dfrac{1}{\xi_1^2+\eta_1^2},\]
and so comparing the imaginary parts on the two sides of \Go{\Here-e-1-123-6}{(6)} gives
\[\eta = r^2 \eta_1.\]

In the same way we get the sequence of equations
\Weq{e-1-123-8}{8}{\eta = r^2\eta_1, \quad \eta_1 = r_1^2\eta_2, \quad \eta_2 = r_2^2\eta_3 \ldots.}
Now $i\eta = y\sqrt{d}$, and so by formula \Go{\Here-e-1-122-6}{(6), \S~122},
\[i\eta = \dfrac{\sqrt{D}}{2c},\]
where $c$ is an integer. But since equivalent numbers have the same discriminant, it follows likewise that
\[i\eta_1 = \dfrac{\sqrt{D}}{2c_1}, \quad i\eta_2 = \dfrac{\sqrt{D}}{2c_2}, \ldots,\]
where $c, c_1, c_2 \ldots$ is a sequence of positive integers. From \Go{\Here-e-1-123-8}{(8)} we then get
\Weq{}{9}{c_1 = r^2 c, \quad c_2 = r_1^2 c_1, \quad c_3 = r_2^2 c_2 \ldots.}
But as long as the numbers $r^2, r_1^2 \ldots r_\nu^2$ are less than 1, it follows that
\Weq{}{10}{c > c_1 > c_2 \ldots > c_{\nu+1},}
and since only finitely many positive integers can be less than $c$, the sequence must end. This proves our theorem 1.

\NFolio{1}{382}The reduced numbers represented on the boundary of the fundamental region are equivalent in pairs, namely
\[\begin{aligned}
&\text{a)} & \omega &= -\tfrac{1}{2} + i\eta & &\text{and} & \omega_1 &= \omega + 1 = \tfrac{1}{2} + i\eta & &\text{($a$ and $a'$ in the figure),}\\
&\text{b)} & \omega &= -\xi + i\eta & &\text{and} & \omega_1 &= -\frac{1}{\omega} = \xi + i\eta
\end{aligned}\]
when $\xi^2+\eta^2 = 1$ ($b$ and $b'$ in the figure). But we also have the following theorem:

2. \emph{Apart from cases a), b), no two reduced numbers are equivalent.}

For suppose we have two distinct reduced numbers
\Weq{}{11}{\omega = \xi + \eta i, \quad \omega_1 = \xi_1 + \eta_1 i,}
and assume, without restricting generality, that
\Weq{e-1-123-12}{12}{\eta_1 \geqq \eta.}
Then formula \Go{\Here-e-1-123-4}{(4)} gives
\Weq{e-1-123-13}{13}{\eta_1 = \dfrac{\eta}{(\gamma\xi+\delta)^2 + \gamma^2\eta^2},}
so by \Go{\Here-e-1-123-12}{(12)}
\Weq{e-1-123-14}{14}{(\gamma\xi+\delta)^2 + \gamma^2\eta^2 \leqq 1,}
and hence by \Go{\Here-e-1-123-3}{(3)} also
\Weq{}{15}{1 \geqq \gamma^2\eta^2 \geqq \tfrac{3}{4}\gamma^2.}
There are therefore two possibilities:
\[\alpha)\ \gamma = 0, \qquad \beta)\ \gamma = \pm 1.\]

In case $\alpha$), we have $\alpha\delta = 1$, so $\alpha = \delta = \pm 1$; from \Go{\Here-e-1-123-12}{(12)} and \Go{\Here-e-1-123-13}{(13)} we get $\eta_1 = \eta$, and further from \Go{\Here-e-1-123-4}{(4)}
\[\xi_1 = \xi \pm \beta.\]

But this is consistent with conditions \Go{\Here-e-1-123-2}{(2)} only if either $\xi_1 = \xi$, $\beta = 0$, so that $\omega_1$ is identical to $\omega$, or $\beta = \pm 1$ and $\xi_1 = -\xi = \pm \tfrac{1}{2}$, which is case a).

In case $\beta$), \Go{\Here-e-1-123-14}{(14)} gives $(\xi \pm \delta)^2 \leqq 1$, and so \emph{either} $\delta = 0$, $\beta\gamma = -1$ and $\xi^2+\eta^2 = 1$, $\eta_1 = \eta$. Further, by \Go{\Here-e-1-123-4}{(4)}, $\xi_1 = \pm\alpha - \xi$, so, since $\xi_1 = \xi$ is ruled out, $\xi_1 = -\xi$, $\alpha = 0$, which is the exceptional case b),

\emph{or} $\delta = \pm 1$, so $(\xi\pm 1)^2 + \eta^2 \leqq 1$, and consequently by \Go{\Here-e-1-123-3}{(3)}, $(\xi\pm 1)^2 \leqq \tfrac{1}{4}$. But since $(\xi\pm 1)$ must by \Go{\Here-e-1-123-2}{(2)} be at least $\tfrac{1}{2}$ in absolute value, it follows that $\xi = \mp\tfrac{1}{2}$, $\eta^2 = \tfrac{3}{4}$; hence by \Go{\Here-e-1-123-13}{(13)}, $\eta_1^2 = \eta^2 = \tfrac{3}{4}$, and by
\NFolio{1}{383}\Go{\Here-e-1-123-2}{(2)}, $\xi_1^2 = \tfrac{1}{4}$, $\xi_1 = \mp\tfrac{1}{2}$, which is included in both case a) and case b);

and this proves theorem 2. To it we now add a third theorem:

3. \emph{For a given negative discriminant $D$ there are only finitely many reduced irrational numbers.}

From the representation of irrational numbers in \Go{\Here-e-1-122-7}{\S~122, (7)},
\[\omega = \dfrac{\sqrt{D}+b}{2c}, \qquad \xi = \dfrac{b}{2c}, \qquad \eta = \dfrac{\sqrt{-D}}{2c},\]
and from the inequality \Go{\Here-e-1-123-3}{(3)}, $\eta^2 \geqq \tfrac{3}{4}$, it follows that
\[\dfrac{-D}{4c^2} \geqq \tfrac{3}{4},\]
or
\[c \leqq \sqrt{\dfrac{-D}{3}};\]
so if $D$ is given, there are only \emph{finitely many} values of the positive integer $c$. Further, from $-\tfrac{1}{2} \leqq \xi \leqq \tfrac{1}{2}$ it follows that
\[-c \leqq b \leqq c.\]

Thus for each value of $c$ there are only finitely many values of $b$, which was to be proved.

If we put all numbers equivalent to one another into a \emph{class of numbers}, then by 1, we have proved:

4. \emph{The number of classes of imaginary quadratic irrational numbers of a given discriminant is finite.}

\WSec{1}{124}{Reduced numbers with positive discriminant.}{Reduced numbers with positive discriminant.}
We now have a similar investigation to carry out for positive $d$, that is, for \emph{real quadratic irrational numbers}. Such a number $\omega = x + y\sqrt{d}$ is to be called \emph{reduced} if it satisfies the following conditions:

\NFolio{1}{384}\emph{$\omega$ is positive and greater than 1, and its conjugate $\omega'$ is negative and less than 1 in absolute value,}

\noindent or in symbols:
\Weq{}{1}{0 < y\sqrt{d} - x < 1 < y\sqrt{d} + x.}

If we take $x, y$ as rectangular coordinates in a plane, so that the points of the plane represent the numbers $\omega$, then the points representing the reduced numbers lie in the part of the plane shaded in Fig.~27, which corresponds to the assumption $d = 2$.

\FigLine{\Fig{27}}

Here we take proper and improper equivalence together, and first prove the following theorems:

1. \emph{Every number $\omega$ is equivalent to a reduced number.}

This is easy to see if we expand $\omega$ as a continued fraction and go as far as the complete quotient $\omega_n$:
\Weq{e-1-124-2}{2}{\omega = (\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}, \omega_n).}

Then $\omega$ is equivalent to $\omega_n$, and $\omega_n$ is positive and greater than 1 as soon as $n$ is greater than 0. Since $\omega_n$ is equivalent to $\omega$, all that remains is to show that, for sufficiently large $n$, the conjugate $\omega'_n$ of $\omega_n$ is negative and less than 1 in absolute value. We can see this from the following formulas. If $P_n : Q_n$ are the convergents, then \Go{\Here-e-1-124-2}{(2)} gives
\[\omega = \dfrac{P_n \omega_n + P_{n-1}}{Q_n \omega_n + Q_{n-1}},\]
or, on solving,
\Weq{e-1-124-3}{3}{\omega_n = -\dfrac{Q_{n-1}\omega - P_{n-1}}{Q_n\omega - P_n} = -\dfrac{Q_{n-1}}{Q_n} - \dfrac{(-1)^n}{Q_n(Q_n\omega - P_n)}.}

If in this equation we change $\sqrt{d}$ to $-\sqrt{d}$, then $\omega$ and $\omega_n$ change at the same time to $\omega'$ and $\omega'_n$, and from \Go{\Here-e-1-124-3}{(3)} we get
\Weq{e-1-124-4}{4}{\omega'_n = -\dfrac{Q_{n-1}\omega' - P_{n-1}}{Q_n\omega' - P_n} = -\dfrac{Q_{n-1}}{Q_n} \dfrac{\omega' - \dfrac{P_{n-1}}{Q_{n-1}}}{\omega' - \dfrac{P_n}{Q_n}},}
\Weq{e-1-124-5}{5}{\Folio{1}{385}\omega_n' + 1 = \frac{1}{Q_n}\left\{ Q_n - Q_{n-1} - \frac{(-1)^n}{Q_n\left(\omega' - \dfrac{P_n}{Q_n}\right)} \right\}.}

If now $n$ is taken large enough,
\[\omega' - \frac{P_n}{Q_n}, \quad \omega' - \frac{P_{n-1}}{Q_{n-1}}\]
differ by as little as we please from the nonzero difference $\omega'-\omega=-2y\sqrt{d}$\Sic{1x88}, so \Go{\Here-e-1-124-4}{(4)} shows that $\omega_n'$ is negative. But \Go{\Here-e-1-124-5}{(5)} shows that $\omega_n' + 1$ is positive, since $Q_n - Q_{n-1}$, being a positive integer, is at least 1, and
\[\frac{1}{Q_n\left(\omega' - \dfrac{P_n}{Q_n}\right)}\]
becomes arbitrarily small for sufficiently large $n$. This proves theorem 1.

Since the conjugate of the conjugate $\omega'$ is the original number $\omega$, it follows from the definition of reduced numbers \emph{that $\omega$ and $-1:\omega'$ are reduced at the same time.}

2. \emph{If $\omega$ is reduced and for an integer $\alpha$}
\Weq{}{6}{\omega = \alpha + \frac{1}{\omega_1},}
\emph{then $\omega_1$ is reduced if and only if $\alpha$ is the greatest integer contained in $\omega$, that is, if}
\Weq{e-1-124-7}{7}{\alpha < \omega < \alpha + 1.}
If condition \Go{\Here-e-1-124-7}{(7)} is satisfied, then $\omega_1$ is positive and greater than 1, and
\Weq{e-1-124-8}{8}{\omega_1' = \frac{1}{\omega' - \alpha}}
is a negative proper fraction, since $\omega'$ is negative; thus $\omega_1$ is reduced. On the other hand, $\omega_1$ cannot be reduced if $\alpha > \omega$, since then $\omega_1$ would be negative, or if $\alpha + 1 < \omega$, since then $\omega_1$ would be less than 1.

If we put \Go{\Here-e-1-124-8}{(8)} in the form
\Weq{e-1-124-9}{9}{-\frac{1}{\omega_1'} = \alpha + \frac{1}{-\dfrac{1}{\omega'}},}
\NFolio{1}{386}then, since $-1:\omega'$ and $-1:\omega_1'$ are also reduced, $\alpha$ is the greatest integer contained in $-1:\omega_1'$, and by \Go{\Here-e-1-124-9}{(9)} $\omega'$ is completely determined by $\omega_1'$, and hence $\omega$ by $\omega_1$.

It follows that:

3. \emph{If we expand a reduced number $\omega$ as a continued fraction, all the complete quotients $\omega_n$ are again reduced numbers, and any one of these complete quotients $\omega_n$ completely determines both the next, $\omega_{n+1}$, and the preceding one, $\omega_{n-1}$.}

\WSec{1}{125}{Expansion of real quadratic irrational numbers in continued fractions.}{Expansion of real quadratic irrational numbers in continued fractions.}
4. \emph{For a given discriminant there are only finitely many reduced numbers.}

It is easy to see that this is true if, following \Go{\Here-s-1-122}{\S~122}, we put the irrational number $\omega$ in the form
\Weq{}{1}{\omega = \frac{b+\sqrt{D}}{2c} = \frac{-2a}{b-\sqrt{D}}, \quad D = b^2 + 4ac.}

The conjugate number is
\Weq{}{2}{\omega' = \frac{b-\sqrt{D}}{2c} = \frac{-2a}{b+\sqrt{D}}.}

For $\omega$ to be reduced, we must have
\Weq{}{3}{0 < \frac{\sqrt{D}-b}{2c} < 1 < \frac{\sqrt{D}+b}{2c}.}
Thus $\sqrt{D}$ must have the same sign as $c$; if we take it to be positive, then
\Weq{e-1-125-4}{4}{0 < \sqrt{D} - b < 2c < \sqrt{D} + b.}

A second form of these conditions follows from the second representation:
\Weq{}{5}{0 < \sqrt{D} - b < 2a < \sqrt{D} + b.}
Thus $a$, $b$, $c$ are positive and $b$ is less than $\sqrt{D}$.

If $\lambda$ is the greatest integer contained in $\sqrt{D}$, so that
\[\lambda < \sqrt{D} < \lambda + 1,\]
\NFolio{1}{387}then $b$ has one of the values 1, 2, 3 \ldots{} $\lambda$, with the restriction, however, that only the even ones are to be taken for $b$ when $D$ is even and only the odd ones when $D$ is odd. We must then find $a$ and $c$ so that
\Weq{}{6}{\frac{D-b^2}{4} = ac,}
and
\Weq{e-1-125-7}{7}{\frac{\lambda-b+1}{2} \leqq c \leqq \frac{\lambda+b}{2},}
and $a$ must lie between the same bounds. Only one of these two bounds is an integer; the other can be replaced by the next higher integer if it is the lower bound, or by the next lower integer if it is the upper bound. Thus there are only finitely many allowable values for $b$; then $(D-b^2):4$ can be decomposed into two factors in only finitely many ways, and of these decompositions we keep only those in which both factors satisfy condition \Go{\Here-e-1-125-7}{(7)}. We must also leave out any combinations in which $a$, $b$, $c$ end up with a common divisor. This gives us a way to find all the reduced numbers for a given $D$ in practice.

In what follows we shall denote the numbers $\omega$ determined in this way by the symbol
\Weq{}{8}{\omega = \frac{\sqrt{D}+b}{2c} = \frac{2a}{\sqrt{D}-b} = \{a, b, c\}.}

From 3 in \Go{\Here-s-1-124}{\S~124} and 4 in \Go{\Here-s-1-125}{\S~125} we get the following important theorem:

5. \emph{The continued fraction expansion of a reduced number $\omega$ is periodic,}

\noindent that is, if $\omega$ is expanded as a continued fraction
\Weq{e-1-125-9}{9}{\omega = (\alpha_0, \alpha_1, \alpha_2 \ldots),}
then after a certain number of partial denominators the same partial denominators recur in the same order. Thus if the period consists of $\nu$ terms, then
\[\begin{array}{ccccc}
\alpha_0 &=& \alpha_\nu &=& \alpha_{2\nu} \ldots\\
\alpha_1 &=& \alpha_{\nu+1} &=& \alpha_{2\nu+1} \ldots\\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}\\
\alpha_{\nu-1} &=& \alpha_{2\nu-1} &=& \alpha_{3\nu-1} \ldots,
\end{array}\]
\NFolio{1}{388}and it suffices to denote the whole continued fraction by its period, say like this:
\Weq{}{10}{\omega = [\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}].}

This theorem is plainly equivalent to saying that the complete quotient $\omega_\nu$ of continued fraction \Go{\Here-e-1-125-9}{(9)} is identical to $\omega$ itself, and this gives the proof of the assertion. For the complete quotients $\omega_\nu$, being equivalent, all belong to the same discriminant, and so by 4, there are only finitely many possible complete quotients. In the sequence of complete quotients $\omega, \omega_1, \omega_2 \ldots$, a quotient that has already occurred must therefore eventually occur a second time. If $\omega_\nu$ is the first to occur a second time, then we must have $\omega_\nu = \omega$, since otherwise by 3 in \Go{\Here-s-1-124}{\S~124}, $\omega_{\nu-1}$ would also occur a second time.

Thus all the reduced numbers belonging to a discriminant can be arranged in periods:
\Weq{}{11}{\omega, \omega_1, \omega_2 \ldots \omega_{\nu-1},}
so that, if
\[\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{\nu-1}\]
are the greatest integers contained in them, then
\[\begin{array}{l}
\omega = [\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}]\\
\omega_1 = [\alpha_1, \alpha_2 \ldots \alpha_0]\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{array}\]
which gives the continued fraction expansion for each of these numbers.

If \emph{one} period does not exhaust the whole system of reduced numbers, we form a second period, and so on. Since a number $\omega$ completely determines both the preceding and the following number in the period, two different periods never have a number in common.

The following theorem holds for these periods:

6. \emph{Reduced numbers from the same period are equivalent; those from different periods are not equivalent.}

The first part of the assertion is clear from the outset, since reduced numbers of the same period are complete quotients of one another. The second part is proved by theorem VI in \Go{\Here-s-1-121}{\S~121}, which says that equivalent numbers, if their continued fraction expansions are carried far enough,
\NFolio{1}{389}eventually reach the same complete quotients. Thus, if both continued fractions are periodic, they must belong to the same period.

Once we have worked out the complete system of reduced numbers for a given discriminant $D$ by following the instructions at the beginning of the section, it is easy to arrange these numbers in periods and find the partial denominators $\alpha$ of the continued fraction. Let
\Weq{e-1-125-12}{12}{\omega = \frac{\sqrt{D}+b}{2c} = \frac{2a}{\sqrt{D}-b}}
be one of these numbers and
\Weq{e-1-125-13}{13}{\omega_1 = \frac{\sqrt{D}+b_1}{2c_1} = \frac{2a_1}{\sqrt{D}-b_1}}
the number immediately following it in the period, so that
\Weq{e-1-125-14}{14}{\omega = \alpha + \frac{1}{\omega_1}, \quad \omega_1 = \frac{1}{\omega-\alpha},}
where $\alpha$ denotes the greatest integer contained in $\omega$. By \Go{\Here-e-1-125-12}{(12)} and \Go{\Here-e-1-125-14}{(14)} we then have
\[\omega_1 = \frac{2c}{\sqrt{D}+b-2c\alpha},\]
and comparison with \Go{\Here-e-1-125-13}{(13)} gives
\Weq{e-1-125-15}{15}{a_1 = c, \quad b_1 = 2c\alpha - b.}

If, conversely, two of the reduced numbers belonging to $D$, $\{a, b, c\}$, $\{a_1, b_1, c_1\}$, are related as in \Go{\Here-e-1-125-15}{(15)}, with $\alpha$ some integer, the second immediately follows the first in the period. For \Go{\Here-e-1-125-15}{(15)} implies \Go{\Here-e-1-125-14}{(14)}, so by 2, $\alpha$ must be the greatest integer contained in $\omega$.

Thus $\omega_1$ is completely and uniquely determined from $\omega$ by conditions \Go{\Here-e-1-125-15}{(15)}.

7. \emph{We therefore arrange the numbers $\{a, b, c\}$ from left to right so that the last number $c$ of each is also the first number $a_1$ of the next, and so that the sum of the two middle numbers $b + b_1$ is divisible by $2c$. This arrangement is possible in only one way, and the quotient $(b + b_1) : 2c$\Sic{1x89} is the number $\alpha$ that appears as a partial denominator in the continued fraction.}

\NFolio{1}{390}Now consider any primitive quadratic equation with integer coefficients
\Weq{e-1-125-16}{16}{A + B\Omega + C\Omega^2 = 0,}
in which $A$, $B$, $C$ are integers with no common divisor and satisfy the condition
\[B^2 - 4AC = D.\]
The two roots $\Omega$, $\Omega'$ of this equation are quadratic irrational numbers belonging to discriminant $D$, and if we expand them as continued fractions, then by \Go{\Here-s-1-124}{\S~124} we will eventually reach complete quotients $\omega_1$, $\omega_2$ that are among the reduced numbers and must therefore appear in the periods discussed above.

It remains to decide whether these complete quotients $\omega_1$, $\omega_2$ belong to the same period or to different ones.

By 6, they are in the same period if and only if $\Omega$ and $\Omega'$ are equivalent to each other. If we call quadratic irrational numbers that are equivalent to their conjugates \Example{179}\emph{two-sided numbers}\footnote{Following Dedekind's suggestion, we use ``two-sided'' in place of Gauss's \emph{anceps} or the otherwise customary \emph{ambiguous}: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie. 4th edition, 1894, p.~139.}, we can say that the continued fraction expansions of the roots of equation \Go{\Here-e-1-125-16}{(16)} lead to one period or to two different periods, according as the roots are two-sided or not. We can tell which of the two cases occurs from the period itself.

For if $\omega$ is a reduced number and $\omega'$ is its conjugate, then $-1 : \omega'$ is also reduced; and if $\Omega$ is equivalent to $\omega$, then $\Omega'$ is equivalent to $\omega'$, and hence also to $-1 : \omega'$ (\Go{\Here-s-1-120}{\S~120}).

If
\[\omega = \{a, b, c\},\]
then by \Go{\Here-e-1-125-12}{(12)}
\[-\frac{1}{\omega'} = \{c, b, a\}.\]

Thus by \Go{\Here-e-1-124-9}{\S~124, (9)}, $-1 : \omega'$ follows $-1 : \omega_1'$ just as $\omega_1$ follows $\omega$. So if the period of $\omega$ is
\[\omega, \omega_1, \omega_2 \ldots \omega_{\nu-1},\]
then the period of $-1 : \omega'$ is
\[\frac{-1}{\omega'_{\nu-1}}, \frac{-1}{\omega'_{\nu-2}} \cdots \frac{-1}{\omega_1'}, \frac{-1}{\omega'}.\]

\NFolio{1}{391}If the period of the continued fraction expansion of $\omega$ is
\Weq{}{17}{[\alpha_0, \alpha_1 \ldots \alpha_{\nu-1}],}
then for $-1 : \omega'$ it is
\Weq{}{18}{[\alpha_{\nu-1}, \alpha_{\nu-2} \ldots \alpha_0],}
the reverse.

Now if $\omega$ is equivalent to $\omega'$, and thus also to $-1 : \omega'$, then by 6, the two periods must agree if we start at a suitable term; in other words, the period of $\omega$ must be \emph{reversible}.

This means that we must be able to choose two elements in the continued fraction expansion of $\omega$ so that the expansion reads the same whether we go left from one of these numbers or right from the other. In symbols, for some suitably chosen $k$ and for $i = 0, 1, 2 \ldots \nu - 1$ we must have
\[\alpha_i = \alpha_{\nu+k-i}.\]
Conversely, if the period is reversible, then by 6, $\omega$ is equivalent to $-1 : \omega'$, and hence also to $\omega'$. Thus we have the result:

8. \emph{Two-sided numbers have a reversible period in their continued fraction expansions, and conversely, numbers whose continued fraction expansions have a reversible period are two-sided.}

Finally, let us note that what distinguishes the real quadratic irrational numbers from all other numbers is that they can be expanded as periodic continued fractions. For if $\omega$ is a number expanded as a continued fraction, and $\omega_n$, $\omega_m$ are two complete quotients of this continued fraction, then
\[\omega = \frac{P_n\omega_n + P_{n-1}}{Q_n\omega_n + Q_{n-1}} = \frac{P_m\omega_m + P_{m-1}}{Q_m\omega_m + Q_{m-1}}.\]

Now if the continued fraction is periodic, whether the periodicity starts at the beginning or only later in the expansion, then for two distinct values of $n$ and $m$ we have $\omega_n = \omega_m$, and by eliminating
\NFolio{1}{392}$\omega_n$ we get a quadratic equation for $\omega$ that can be written in the form
\[\begin{vmatrix} P_n - \omega Q_n, & P_{n-1} - \omega Q_{n-1} \\ P_m - \omega Q_m, & P_{m-1} - \omega Q_{m-1} \end{vmatrix} = 0.\]

\WSec{1}{126}{Examples.}{Examples.}
Here we will work through a few examples of how to find the reduced numbers and periods, to show how the method is used; of course, we can add as many more examples as we please.

1. $D = 29$.

We first use \Go{\Here-s-1-125}{\S~125}, 4 to find all the reduced numbers belonging to $D$. The greatest integer contained in $\sqrt{D}$, $\lambda$, is here $= 5$; so $b$ can take only the values
\[b = 1, 3, 5,\]
which gives
\[ac = \frac{D-b^2}{4} = 7, 5, 1.\]

By \Go{\Here-e-1-125-7}{\S~125, (7)}, the bounds between which $a$ and $c$ must lie are, for the three values of $b$,
\[3, 3; \quad 2, 4; \quad 1, 5.\]

Thus we get just one reduced number:
\[\{1, 5, 1\}.\]

The period consists of a single term, and the continued fraction for $\omega$ is
\[\omega = \frac{5+\sqrt{29}}{2} = (5, 5, 5 \ldots).\]

2. $D = 116 = 4\cdot 29$.

Here $\lambda = 10$, and $b$ has one of the values
\[b = 2, 4, 6, 8, 10,\]
so that
\[ac = 28, 25, 20, 13, 4.\]
The bounds for $a$ and $c$ are
\[5, 6; \quad 4, 7; \quad 3, 8; \quad 2, 9; \quad 1, 10.\]
Once we also leave out the cases in which $a$, $b$, $c$ have the common factor
\NFolio{1}{393}2, we get the reduced numbers
\[\{5, 4, 5\}, \quad \{4, 6, 5\}, \quad \{5, 6, 4\}, \quad \{1, 10, 4\}, \quad \{4, 10, 1\}.\]
These can be arranged in a period as follows, with the first term repeated at the end:
\[\{4, 10, 1\}, \quad \{1, 10, 4\}, \quad \{4, 6, 5\}, \quad \{5, 4, 5\}, \quad \{5, 6, 4\}, \quad \{4, 10, 1\},\]
and for $\omega$ we get the continued fraction period
\[5 + \sqrt{29} = [10, 2, 1, 1, 2].\]
If we start with the fourth term, and so consider the continued fraction $[1, 2, 10, 2, 1]$, which is the expansion of $\dfrac{2 + \sqrt{29}}{5}$, we see that the period is \emph{reversible}.

3. $D = 76 = 4\cdot 19,\Br  \quad \lambda = 8$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8\phantom{.} \\
a\,c & = & 18, & 15, & 10, & 3.
\end{array}\]

\emph{Bounds} for $a$ and $c$:
\[4, 5; \quad 3, 6; \quad 2, 7; \quad 1, 8.\]
The reduced numbers are therefore
\[\{3, 4, 5\}, \quad \{5, 4, 3\}, \quad \{2, 6, 5\}, \quad \{5, 6, 2\}, \quad \{1, 8, 3\}, \quad \{3, 8, 1\}.\]

We get a period
\[\{3, 8, 1\}, \quad \{1, 8, 3\}, \quad \{3, 4, 5\}, \quad \{5, 6, 2\}, \quad \{2, 6, 5\}, \quad \{5, 4, 3\}, \quad \{3, 8, 1\},\]
and the period of the continued fraction for $4 + \sqrt{19}$ is
\[[8, 2, 1, 3, 1, 2].\]

This continued fraction too has a reversible period, since we get the same order of the numbers whether we read to the right from the first 2 or to the left from the second 2.

4. $D = 37, \qquad \lambda = 6,$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r}
b & = & 1, & 3, & 5\phantom{;} \\
a\,c & = & 9, & 7, & 3;
\end{array}\]

\emph{Bounds} for $a$, $c$:
\[3, 3; \quad 2, 4; \quad 1, 5.\]

\emph{Reduced numbers}:
\[\{3, 1, 3\}, \quad \{1, 5, 3\}, \quad \{3, 5, 1\};\]

\emph{Period}:
\[\{3, 5, 1\}, \quad \{1, 5, 3\}, \quad \{3, 1, 3\}, \quad \{3, 5, 1\};\]

\emph{Continued fraction} with reversible period $[1, 5, 1]$:
\[\Folio{1}{394}\frac{5 + \sqrt{37}}{2} = [5, 1, 1].\]
5. $D = 148 = 4\cdot 37 \quad \lambda = 12$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8, & 10, & 12\phantom{;} \\
a\,c & = & 36, & 33, & 28, & 21, & 12, & 1.
\end{array}\]

\emph{Bounds} for $a$, $c$:
\[6, 7; \quad 5, 8; \quad 4, 9; \quad 3, 10; \quad 2, 11; \quad 1, 12.\]

\emph{Reduced numbers}:
\[\begin{gathered}
\{4, 6, 7\}, \quad \{7, 6, 4\}, \quad \{3, 8, 7\}, \quad \{7, 8, 3\} \\
\{3, 10, 4\}, \quad \{4, 10, 3\}, \quad \{1, 12, 1\}.
\end{gathered}\]

Here we get three periods with 1, 3, and 3 terms:
\[\begin{gathered}
\{1, 12, 1\}, \quad \{1, 12, 1\}, \\
\{3, 10, 4\}, \quad \{4, 6, 7\}, \quad \{7, 8, 3\}, \quad \{3, 10, 4\}, \\
\{4, 10, 3\}, \quad \{3, 8, 7\}, \quad \{7, 6, 4\}, \quad \{4, 10, 3\},
\end{gathered}\]
and the continued fraction periods
\[[12], \quad [2, 1, 3], \quad [3, 1, 2].\]
Of these, the first is reversible, and the other two are reverses of each other.

6. $D = 136 = 4\cdot 34,\Br  \quad \lambda = 11,$
\[\begin{array}{r@{\;}c@{\;}r@{\;\;}r@{\;\;}r@{\;\;}r@{\;\;}r}
b & = & 2, & 4, & 6, & 8, & 10, \\
a\,c & = & 33, & 30, & 25, & 18, & 9;
\end{array}\]

\emph{Bounds} for $a$, $c$:
\[5, 6; \quad 4, 7; \quad 3, 8; \quad 2, 9; \quad 1, 10.\]

\emph{Reduced numbers}:
\[\begin{gathered}
\{5, 4, 6\}, \quad \{6, 4, 5\}, \quad \{5, 6, 5\}, \quad \{2, 8, 9\}, \quad \{9, 8, 2\} \\
\{3, 8, 6\}, \quad \{6, 8, 3\}, \quad \{1, 10, 9\}, \quad \{9, 10, 1\}, \quad \{3, 10, 3\};
\end{gathered}\]

\emph{Periods}:
\[\begin{gathered}
\{5, 4, 6\}, \quad \{6, 8, 3\}, \quad \{3, 10, 3\}, \quad \{3, 8, 6\}, \quad \{6, 4, 5\}, \quad \{5, 6, 5\}, \quad \{5, 4, 6\}, \\
\{9, 10, 1\}, \quad \{1, 10, 9\}, \quad \{9, 8, 2\}, \quad \{2, 8, 9\}, \quad \{9, 10, 1\};
\end{gathered}\]

\emph{Continued fraction periods}:
\[[1, 3, 3, 1, 1, 1], \quad [10, 1, 4, 1].\]

Here, then, we have two different periods, both reversible.

\NextFolio{1}{395}\WSec{1}{127}{Pell's equation.}{Pell’s equation.}
If $\omega$ is a reduced number belonging to discriminant $D$, its continued fraction expansion gives
\Weq{e-1-127-1}{1}{\omega = \dfrac{P_n \omega_n + P_{n-1}}{Q_n \omega_n + Q_{n-1}},}
and $\omega_n = \omega$ whenever $n$ is a multiple of the number of terms in the period, $\nu$. But then \Go{\Here-e-1-127-1}{(1)} gives
\Weq{e-1-127-2}{2}{Q_n \omega^2 = (P_n - Q_{n-1}) \omega + P_{n-1}.}

Now let $\omega$ satisfy the quadratic equation in \Go{\Here-e-1-122-5}{\S~122, (5)}:
\Weq{e-1-127-3}{3}{c \omega^2 = a + b \omega, \quad D = b^2 + 4 a c.}
Since $a$, $b$, $c$ have no common divisor, \Go{\Here-e-1-127-2}{(2)} must come from this equation by multiplication by an integer. If we denote this integer by $u$, then
\Weq{e-1-127-4}{4}{Q_n = u c, \quad P_{n-1} = u a, \quad P_n - Q_{n-1} = u b.}

If we set in addition
\Weq{e-1-127-5}{5}{P_n + Q_{n-1} = t,}
so that $t$ too is a positive integer, then \Go{\Here-e-1-127-4}{(4)} and \Go{\Here-e-1-127-5}{(5)} give
\[P_n = \frac{t + u b}{2}, \quad Q_n = u c\]
and
\Weq{e-1-127-6}{6}{P_{n-1} = u a, \quad Q_{n-1} = \frac{t - u b}{2},}
and hence, using the equation
\[P_n Q_{n-1} - Q_n P_{n-1} = (-1)^n,\]
we get
\Weq{e-1-127-7}{7}{t^2 - D u^2 = (-1)^n 4.}

Equation \Go{\Here-e-1-127-7}{(7)} is called the \Example{115}\emph{Pell equation}. The problem is to find, for a given $D$, all its integer solutions $t$, $u$. Since if $t$, $u$ satisfy the equation, then $\pm t$, $\pm u$ satisfy it too, we can confine ourselves to finding its positive solutions.

Formulas \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} give us infinitely many such solutions. We need only choose for $n$ any multiple of the period length $\nu$, take for $u$ the greatest common divisor of $Q_n$, $P_{n-1}$, $P_n - Q_{n-1}$, or simply the number
\NFolio{1}{396}$Q_n : c$, and find $t$ from \Go{\Here-e-1-127-5}{(5)} or, once $u$ is known, directly from \Go{\Here-e-1-127-7}{(7)}.

If $\nu$ is odd and $n$ is an odd multiple of $\nu$, then
\Weq{e-1-127-8}{8}{t^2 - D u^2 = -4,}
but if $\nu$ is even or $n$ is an even multiple of $\nu$, then
\Weq{e-1-127-9}{9}{t^2 - D u^2 = 4.}

Equation \Go{\Here-e-1-127-9}{(9)} has the obvious solution $t = 2$, $u = 0$; in all other solutions of \Go{\Here-e-1-127-8}{(8)} or \Go{\Here-e-1-127-9}{(9)}, $t$ and $u$ are different from zero, and we consider here only the positive solutions.

We now want to show that, starting from any equation of the form \Go{\Here-e-1-127-3}{(3)}, formulas \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)} give us \emph{all solutions} of \Go{\Here-e-1-127-8}{(8)} and \Go{\Here-e-1-127-9}{(9)}.

Suppose, then, that $t$, $u$ form any positive solution of equation \Go{\Here-e-1-127-8}{(8)} or \Go{\Here-e-1-127-9}{(9)}, and that $\omega = \{a, b, c\}$ is a reduced irrational number belonging to discriminant $D$. From equations \Go{\Here-e-1-127-6}{(6)} we determine $P_n$, $Q_n$, $P_{n-1}$, $Q_{n-1}$, which are obviously integers, since $t$ and $u b$ are either both even or both odd. Equation \Go{\Here-e-1-127-3}{(3)}, which $\omega$ satisfies, then gives \Go{\Here-e-1-127-2}{(2)}, which in turn gives
\Weq{e-1-127-10}{10}{\omega = \dfrac{P_n \omega + P_{n-1}}{Q_n \omega + Q_{n-1}};}
and \Go{\Here-e-1-127-8}{(8)} or \Go{\Here-e-1-127-9}{(9)} gives
\Weq{}{11}{P_n Q_{n-1} - Q_n P_{n-1} = \mp 1,}
where, as in the formulas that follow, the upper or lower sign is to be taken according as $t$, $u$ satisfy equation \Go{\Here-e-1-127-8}{(8)} or \Go{\Here-e-1-127-9}{(9)}. Now \Go{\Here-e-1-127-6}{(6)} gives
\[Q_n - Q_{n-1} = \frac{(2 c + b) u - t}{2},\]
and since $\{a, b, c\}$ is a reduced number, $2 c + b > \sqrt{D}$ [\Go{\Here-e-1-125-4}{\S~125, (4)}], so
\[Q_n - Q_{n-1} > \frac{u \sqrt{D} - t}{2} = \frac{u^2 D - t^2}{2(u \sqrt{D} + t)} = \frac{\pm 2}{u \sqrt{D} + t}.\]
But $u$ and $t$ are positive integers and $D > 1$, so $u \sqrt{D} + t > 2$, and hence $Q_n - Q_{n-1} > 0$ for the upper sign and $> -1$ for the lower sign.

Now since $Q_n - Q_{n-1}$ must be an integer, it follows that it is greater than or equal to zero, and we have
\NFolio{1}{397}\[Q_{n-1} \leqq Q_n,\]
where equality is possible only for the lower sign, that is, for equation \Go{\Here-e-1-127-9}{(9)}.

Further, since $b < \sqrt{D}$,
\[Q_{n-1} = \frac{t-ub}{2} > \frac{t-u\sqrt{D}}{2} = \frac{t^2-u^2D}{2(t+u\sqrt{D})} = \frac{\mp 2}{t+u\sqrt{D}},\]
so $Q_{n-1}$ is zero or positive, and it can be zero only for the upper sign, that is, for equation \Go{\Here-e-1-127-8}{(8)}. We conclude that
\Weq{e-1-127-12}{12}{0 \leqq Q_{n-1} \leqq Q_n,}
where equality at the lower bound can occur only for equation \Go{\Here-e-1-127-8}{(8)}, that is, for the upper signs, and at the upper bound only for equation \Go{\Here-e-1-127-9}{(9)}, that is, for the lower signs.

We now expand the rational fraction $P_n : Q_n$ as a finite continued fraction
\[\frac{P_n}{Q_n} = (\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}),\]
choosing $n$ by \Go{\Here-s-1-115}{\S~115}, I, so that
\[(-1)^n = \mp 1.\]
If $P' : Q'$ denotes the next-to-last convergent, then
\[P_n Q' - Q_n P' = \mp 1,\]
and by \Go{\Here-s-1-117}{\S~117}, II,
\[0 \leqq Q' \leqq Q_n,\]
where equality at the lower bound is possible only for $n=1$, hence for the upper signs, and at the upper bound only for $n=2$, hence for the lower signs, just as in \Go{\Here-e-1-127-12}{(12)}. It follows from \Go{\Here-s-1-118}{\S~118}, III, that
\[Q' = Q_{n-1}, \quad P' = P_{n-1},\]
and so by \Go{\Here-e-1-127-10}{(10)}
\[(\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}, \omega) = \omega,\]
that is, $[\alpha_0, \alpha_1, \alpha_2 \ldots \alpha_{n-1}]$ is a period of the continued fraction for $\omega$, from which the solution $t, u$ of \Go{\Here-e-1-127-7}{(7)} is derived by formulas \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)}. This proves that in this way we find \emph{all solutions} of equation \Go{\Here-e-1-127-7}{(7)}.

We can draw a few more important conclusions from this.

\NFolio{1}{398}From \Go{\Here-e-1-127-7}{(7)} we see that as $u$ increases, $t$ must also increase, so that when $u$ takes its least positive value, $t$ too is as small as possible. We may therefore speak of a least positive solution, which we shall denote by $T$, $U$. We find it by taking $n$ as small as possible in formulas \Go{\Here-e-1-127-4}{(4)}, \Go{\Here-e-1-127-5}{(5)}, that is, equal to the number of terms $\nu$ of the period. Thus if $\nu$ is even, only equation \Go{\Here-e-1-127-9}{(9)} is solvable, not equation \Go{\Here-e-1-127-8}{(8)}; but if $\nu$ is odd, both \Go{\Here-e-1-127-8}{(8)} and \Go{\Here-e-1-127-9}{(9)} are solvable. Since this can depend only on the discriminant $D$, and not on the particular number $\omega$, it follows

9. \emph{that for a given discriminant, the different periods either all have an even number of terms or all have an odd number of terms.}

If $D$ is even, and thus divisible by 4, then $t$ too must be even, and equation \Go{\Here-e-1-127-7}{(7)} can be divided term by term by 4. If $D$ is odd, then $t$, $u$ in turn are either both even or both odd; if both are odd, their squares, like all odd squares, are congruent to 1 modulo 8, so $D \equiv 5 \pmod{8}$ must hold. But even when $D \equiv 5 \pmod{8}$, it is not always possible to solve equation \Go{\Here-e-1-127-7}{(7)} with odd numbers\footnote{Cf. Cayley, Note sur l'équation $x^2 - D y^2 = \pm 4$, $D \equiv 5 \pmod{8}$, Crelle's Journal, vol.~53. Mathematical papers, Vol.~IV. Degen calculated tables of the solutions of the Pell equation in the form $y^2 = a x^2 + 1$ (Canon Pellianus, Havniae 1817). Such a table can also be found in Legendre's Zahlentheorie (in the German translation by Maser).}. If $D \equiv 1 \pmod{8}$, then $t$, $u$ must be even.

The examples in \Go{\Here-s-1-126}{\S~126}, treated in this way, give the following least positive solutions of the Pell equation, with the factor 4 canceled wherever possible:
\[\begin{aligned}
5^2 - 29\cdot 1^2 &= -4\\
70^2 - 29\cdot 13^2 &= -1\\
170^2 - 19\cdot 39^2 &= 1\\
6^2 - 37\cdot 1^2 &= -1\\
35^2 - 34\cdot 6^2 &= 1.
\end{aligned}\]

\NextFolio{1}{399}\WSec{1}{128}{Derivation of all solutions of Pell's equation from the least positive one.}{Derivation of all solutions of Pell’s equation from the least positive one.}
If $t$, $u$ form any solution of the Pell equation, then the expression
\[\frac{t^2 - D u^2}{4},\]
whose value is $\pm 1$, is the norm of both conjugate numbers
\[\frac{t + u\sqrt{D}}{2}, \quad \frac{t - u\sqrt{D}}{2}.\]

We shall call them the \emph{units} belonging to $\sqrt{D}$. If, then, $(t_1, u_1)$, $(t_2, u_2)$ are any two (positive or negative) solutions of the Pell equation
\[t^2 - D u^2 = \pm 4,\]
the two numbers
\[\Theta_1 = \frac{t_1 + u_1 \sqrt{D}}{2}, \quad \Theta_2 = \frac{t_2 + u_2 \sqrt{D}}{2}\]
have norm $\pm 1$, and the same therefore holds for their product
\[\Theta_3 = \Theta_1 \Theta_2 = \frac{t_3 + u_3 \sqrt{D}}{2}.\]
Here
\[t_3 = \frac{t_1 t_2 + u_1 u_2 D}{2}, \quad u_3 = \frac{t_1 u_2 + t_2 u_1}{2},\]
and $t_3$ and $u_3$, as we can see at once, are integers.

For if $D$ is even, then $t_1$, $t_2$ are even, and if $D$ is odd, then $t_1$, $u_1$ are either both even or both odd, and likewise $t_2$, $u_2$. Thus $\Theta_3$ is likewise a unit belonging to $\sqrt{D}$, and it follows \emph{that the product of two} (and hence of more than two as well) \emph{units is again a unit.}

If $\Theta$ is any unit, then $\pm \Theta^{-1}$ is the unit conjugate to $\Theta$. The units other than $\pm 1$ always go together in sets of four,
\[\pm \Theta, \quad \pm \Theta^{-1},\]
of which \emph{one} is positive and greater than 1. This one corresponds
\NFolio{1}{400}to the positive values of $t$, $u$; a second is positive and less than 1, and the other two are negative. If $T$, $U$ form the least positive solution of the Pell equation, then
\[\Theta = \frac{T + U\sqrt{D}}{2}\]
is the least positive unit belonging to $\sqrt{D}$ that is greater than 1, and we can show that the form $\pm \Theta^n$, where $n$ denotes an integer, includes all the units belonging to $\sqrt{D}$. It suffices to show that the expression $\Theta^n$ for positive $n$ gives all the units greater than 1. But this is very simple, for if $\Theta_1$ is any of these units, it will lie between two successive powers of $\Theta$, since these powers grow without limit as the exponent increases; thus
\[\Theta^n \leqq \Theta_1 < \Theta^{n+1},\]
and hence
\[1 \leqq \Theta_1 \Theta^{-n} < \Theta.\]
But since $\Theta_1 \Theta^{-n}$ is likewise a unit, unless equality holds, $\Theta_1 \Theta^{-n}$ is greater than 1 and less than $\Theta$, contrary to the assumption that $\Theta$ is the least unit greater than 1. We must therefore have
\[\Theta_1 = \Theta^n,\]
which was to be proved.

\emph{Note on Gauss's theory of quadratic forms}\footnote{Cf. Disq. ar. art.~183 ff., Dirichlet-Dedekind, Vorlesungen über Zahlentheorie. Fourth edition. \S~72 ff.}.

To connect our discussion with Gauss's familiar theory of quadratic forms, we add a few remarks that are not strictly necessary here and can therefore be skipped.

Two quadratic forms,
\[(A, B, C), \quad (-A, B, -C),\]
in Gauss's notation, are equivalent to one another in Gauss's sense if and only if the period
\NFolio{1}{401}of the continued fraction expansion consists of an odd number of terms. Now a reduced number $\omega = \{a, b, c\}$ is the \emph{first root} of
\[(a, \tfrac{1}{2}b, -c) \quad \text{or} \quad (2a, b, -2c)\]
(according as $D$ is even or odd) and $-\omega$ is the first root of\Sic{1x90}
\[(-a, \tfrac{1}{2}b, c) \quad \text{or} \quad (-2a, b, 2c).\]

If these two forms are equivalent, so that the periods of $\omega$ have an odd number of terms, then each two-sided class of forms corresponds to one system of equivalent numbers $\omega$, and each pair of opposite classes to two such systems. Thus the class number in Gauss's sense is equal to the number of periods of the reduced numbers $\omega$.

But if the number of terms in a period is even, the forms $(A, B, C), (-A, B, -C)$ are not equivalent, and Gauss's class number is twice the number of periods of the $\omega$.

\WSec{1}{129}{Approximate calculation of the real roots of a numerical equation by continued fractions.}{Approximate calculation of the real roots of a numerical equation by continued fractions.}
The theory of continued fractions is the basis of a method due to Lagrange for calculating the real roots of a numerical equation to any desired accuracy. It can now be explained in a few words.

Let $f(x) = 0$ be a real equation with at least one real root. By one of the various methods of Chapters VIII and IX, we can then always find an integer $a_0$ such that one or more of the roots of $f(x)$ lie between $a_0$ and $a_0 + 1$. If, then, we transform $f(x)$ by the substitution
\[x = a_0 + \frac{1}{x_1}\]
into $f_1(x_1)$, the function $f_1(x_1)$ will have one or more roots greater than 1. So we determine a \emph{positive integer} $a_1$ such that one or more of the roots of $f_1(x_1)$ lie between $a_1$ and $a_1 + 1$, and transform $f_1(x_1)$ by the substitution
\NFolio{1}{402}\[x_1 = a_1 + \frac{1}{x_2}\]
into $f_2(x_2)$. The equation $f_2 = 0$ then again has at least one root greater than 1, which therefore lies between the two positive integers $a_2$ and $a_2 + 1$, and so on. In this way we eventually come to isolate a single root, and in the sequence of convergents
\[(a_0), \quad (a_0, a_1), \quad (a_0, a_1, a_2), \quad (a_0, a_1, a_2, a_3) \ldots\]
we get a sequence of rational numbers that lie alternately above and below one of the roots $x$ and approach this root indefinitely. Once we have reached the convergent
\[(a_0, a_1, a_2 \ldots a_{\nu-1}) = \frac{P_\nu}{Q_\nu},\]
it differs from the true value of $x$ by less than $1 : Q_\nu^2$. The size of the denominator thus gives a direct measure of the accuracy already reached.

In the usual cases we will get the numbers $a_0, a_1, a_2 \ldots$ simply by watching for changes of sign in the functions $f, f_1, f_2 \ldots$.

To try this method on an example, let us take the cubic equation we considered earlier:
\[x^3 - 2x - 2 = 0.\]
It has a root between 1 and 2, so we must set $a_0 = 1$.

If we actually carry out the transformation described above, we get the following chain of equations:
\[\begin{aligned}
x^3 - 2x - 2 &= 0, & a_0 &= 1\\
3x^3 - x^2 - 3x - 1 &= 0, & a_1 &= 1\\
2x^3 - 4x^2 - 8x - 3 &= 0, & a_2 &= 3\\
9x^3 - 22x^2 - 14x - 2 &= 0, & a_3 &= 2\\
46x^3 - 6x^2 - 32x - 9 &= 0, & a_4 &= 1\\
x^3 - 94x^2 - 132x - 46 &= 0, & a_5 &= 95\\
3561x^3 - 9083x^2 - 191x - 1 &= 0, & a_6 &= 2;
\end{aligned}
\Sic{1x92}\Sic{1x91}\]
thus
\[x = (1, 1, 3, 2, 1, 95, 2 \ldots),\]
and the convergents are:
\[\Folio{1}{403}\frac{1}{1}, \frac{2}{1}, \frac{7}{4}, \frac{16}{9}, \frac{23}{13}, \frac{2201}{1244}, \frac{4425}{2501} \cdots.\]

If we convert the last two fractions to decimals, we get the two bounds for $x$:
\[1{.}7692926; \quad 1{.}76929228,\]
and the error in the latter, slightly too small, number is less than
\[0{.}00000016.\]

We get a good result here in so few steps because a fairly large partial denominator, 95, appears quite early. In most cases the partial denominators are small; then the denominators of the convergents grow slowly, and it takes a great deal of work to get a more accurate result.

It is easier to find larger partial denominators, 95 for example, if we notice that when a root of an equation is large, the negative of the coefficient of the next-to-highest power of the unknown gives an approximation to the root, though only a rough one, just as 94 approximates 95 in the next-to-last equation above.

\WSec{1}{130}{Rational roots of equations with integral coefficients. Reducible equations.}{Rational roots of equations with integral coefficients. Reducible equations.}
We close this chapter with a discussion of equations with integral coefficients. Although it is not directly related to the theory of continued fractions, it fits best here.

When we are dealing with equations whose coefficients are rational numbers, we first look for any rational roots they may have. If the equation
\[f(x) = a_0 x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n = 0\]
has rational coefficients, we can always assume that these coefficients are integers; all we need do to reduce the case of fractional coefficients to this one is multiply the whole equation by a common multiple of all the denominators.

\NFolio{1}{404}But we can go further and assume that $a_0 = 1$; for if in the product $a_0^{n-1} f(x)$ we set
\[a_0 x = x_1,\]
the equation becomes
\[x_1^n + a_1 x_1^{n-1} + a_0 a_2 x_1^{n-2} + \cdots + a_0^{n-1} a_n = 0.\]

Let us assume, then, that in the equation
\Weq{e-1-130-1}{1}{x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n = 0}
the coefficients $a_1, a_2 \ldots a_n$ are integers. A \emph{rational} root of \Go{\Here-e-1-130-1}{(1)} cannot be a fraction; for if we assume that \Go{\Here-e-1-130-1}{(1)} is satisfied by the fraction
\[x = \frac{p}{q},\]
where $p$ and $q$ are integers with no common divisor and $q$ is positive and greater than 1, then on multiplying by $q^{n-1}$ we get
\[\frac{p^n}{q} + a_1 p^{n-1} + a_2 q p^{n-2} + \cdots + a_n q^{n-1} = 0.\]
So $p^n : q$ would have to be an integer, which is impossible.

Now if equation \Go{\Here-e-1-130-1}{(1)} can be satisfied by setting $x$ equal to an integer, that integer must, as \Go{\Here-e-1-130-1}{(1)} shows, be a divisor of $a_n$. So we need only try substituting the various divisors of $a_n$ into the equation, with both positive and negative signs.

The general question of whether an integral rational function
\[f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_{n-1} x + a_n,\]
whose coefficients $a_1, a_2 \ldots a_n$ are integers, can be divisible by a rational function of lower degree $\nu$,
\[\varphi(x) = x^\nu + \alpha_1 x^{\nu-1} + \alpha_2 x^{\nu-2} + \cdots + \alpha_{\nu-1} x + \alpha_\nu,\]
with rational coefficients $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$, also comes down to the question of rational roots of an equation with integral coefficients. If $f(x)$ is divisible by $\varphi(x)$, the quotient $\psi(x)$ is again an integral rational function with rational coefficients, of degree $n - \nu$:
\[\psi(x) = x^{n-\nu} + \beta_1 x^{n-\nu-1} + \cdots + \beta_{n-\nu-1} x + \beta_{n-\nu};\]
and since $f(x)$ is also divisible by $\psi(x)$, in
\NFolio{1}{405}deciding our question we can assume $\nu\leqq\frac{1}{2}n$. Moreover, it follows from \Go{\Here-s-1-2}{\S~2} that the coefficients $\alpha$ and $\beta$ of $\varphi$ and $\psi$ must be \emph{integers}.

Now to decide whether such a division is possible, take the function $\varphi(x)$ with indeterminate coefficients $\alpha$, and divide $f(x)$ by $\varphi(x)$ (as in \Go{\Here-s-1-3}{\S~3}). This gives a remainder of degree $\nu-1$, and if we set its coefficients, which are all rational functions of the $\alpha$, equal to zero, we get $\nu$ equations that these coefficients must satisfy. By elimination (\Go{\Here-s-1-50}{\S~50}) we can form an equation that contains only one of these unknowns and must then have an integer root. But it will often be better not actually to carry out the elimination, and instead to try to satisfy the system of $\nu$ equations directly with integer values of the $\alpha$. The choice of numbers to try can be narrowed considerably by various devices based on theorems of number theory.

For an example let us take an equation of degree ten from the theory of elliptic functions, where such problems arise very often in the following way: we know from theory that the equation can be decomposed into factors of specified degrees, and the task is then to find those factors\footnote{Cf. the author's book ``Elliptische Functionen und algebraische Zahlen'', Braunschweig 1891. The example treated here, from the theory of transformation of the $47^{\text{th}}$ degree, is taken from the paper ``Ein Beitrag zur Transformationstheorie der elliptischen Functionen etc.'' by H. Weber (1893). Mathematische Annalen, vol.~43.}. One such equation is
\[x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 = 0.\]

We ask whether the left side can be decomposed into two factors of degree five. If one of the two factors is
\[x^5 + \alpha x^4 + \beta x^3 + \gamma x^2 + \delta x + \varepsilon,\]
then, since no odd powers occur in the given equation, the other is
\[x^5 - \alpha x^4 + \beta x^3 - \gamma x^2 + \delta x - \varepsilon,\]
and so we must have:
\[\begin{aligned}
x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 \\
= (x^5 + \beta x^3 + \delta x)^2 - (\alpha x^4 + \gamma x^2 + \varepsilon)^2.
\end{aligned}\]

\NFolio{1}{406}Equating corresponding coefficients gives
\[\begin{aligned}
1.&\quad \alpha^2 - 2\beta = 36,\\
2.&\quad \beta^2 + 2\delta - 2\alpha\gamma = 528,\\
3.&\quad \gamma^2 + 2\alpha\varepsilon - 2\beta\delta = 3897,\\
4.&\quad \delta^2 - 2\gamma\varepsilon = 14354,\\
5.&\quad \varepsilon^2 = 21025,
\end{aligned}\]
and now we seek integer values of $\alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$ that satisfy these five equations. First, from 5 we get:
\[\varepsilon = \sqrt{21025} = 145 = 5\cdot 29;\]
and we can take $\varepsilon$ positive, because the term independent of $x$ is in any case positive in one of the two factors. Reducing the right side of equation 4 modulo 145 gives
\Weq{}{4}{\delta^2 \equiv -1 \pmod{145},}
and this congruence has the four solutions
\[\delta \equiv \pm 12,\ \pm 17 \pmod{145}.\]
Since by 4, we also know that $\delta$ must be even, $\delta$ could have the following values:
\[\delta = \pm 12,\ \pm 128,\ \pm 162.\]
For now we go no further, since large numerical values of $\delta$ are unlikely to begin with. For these values of $\delta$, we get from 4 the corresponding values of $\gamma$:
\[\gamma = -49,\ 7,\ 41.\]

Using modulus 5 as well, we get
\[\gamma^2 \equiv 1,\ -1,\ 1 \pmod{5},\]
and from 3,
\[\beta \equiv \pm 1,\ \pm 2,\ \pm 1 \pmod{5},\]
and from 1,
\[\alpha^2 \equiv 1 \pm 2,\ 1 \mp 1,\ 1 \pm 2 \pmod{5}.\]

Since only 0, 1, and 4, not 2 and 3, can be congruent to a square modulo 5, it follows that we must take the signs in $\delta$ as follows:
\[\begin{aligned}
\delta &= -12,\ +128,\ -162\\
\alpha &\equiv \pm 2,\ 0,\ \pm 2 \pmod{5}.
\end{aligned}\]

Equation 2 also shows that the middle case must be ruled out, since the right side is not divisible by 5.
\NFolio{1}{407}That $\delta = -12$ must also be ruled out follows from equation 2, which for $\delta = -12$, $\gamma = -49$ implies the congruence
\[\beta^2 \equiv 6 \pmod{7},\]
which has no solution.

Thus all that remains is:
\[\delta = -162,\quad \gamma = 41.\]

From 3 we get the congruence for $\beta$:
\[17\,\beta \equiv 93 \pmod{145},\]
or
\[\beta \equiv -1 \pmod{5},\quad 2\,\beta \equiv -1 \pmod{29},\]
and hence
\[\beta \equiv 14 \pmod{145}.\]

If we take $\beta = 14$, it follows that $\alpha = -8$, and all the equations 1 through 5 are satisfied. This gives us the decomposition, which is easy to verify afterward:
\[\begin{aligned}
x^{10} - 36\,x^8 + 528\,x^6 - 3897\,x^4 + 14354\,x^2 - 21025 = \\
(x^5 - 8\,x^4 + 14\,x^3 + 41\,x^2 - 162\,x + 145)\\
(x^5 + 8\,x^4 + 14\,x^3 - 41\,x^2 - 162\,x - 145).
\end{aligned}\]

\UnitStart{c-1-12}{1}{Chapter 12. The theory of roots of unity.}{Volume I, Chapter 12}
\NextFolio{1}{408}\ChapterHead{Twelfth Chapter.}{The theory of roots of unity.}
\WSec{1}{131}{Roots of unity.}{Roots of unity.}
In general, by a root of unity we mean a real or imaginary number such that some power of it with an integer exponent equals 1. We have already met these roots of unity in \Go{\Here-s-1-33}{\S~33} and represented them by trigonometric and exponential functions. We have also used special cases, for example the cube roots of unity in \Go{\Here-s-1-35}{\S~35}, where they were expressed without trigonometric functions.

In all deeper investigations of algebraic equations, a more exact knowledge of roots of unity and their properties is indispensable. In this chapter, therefore, we will look more closely at the elementary part of the algebraic theory of roots of unity, without making use of their representation by trigonometric functions. Because of the geometric application to constructing regular polygons, which we already pointed out in \Go{\Here-s-1-33}{\S~33}, the theory of roots of unity is also called the \emph{theory of cyclotomy}. It is essentially the creation of Gauss\footnote{Gauss, Disq. ar. Sectio VII.}.

\NFolio{1}{409}If the $n^{\text{th}}$ power of a number $r$ equals 1, that is, if the equation
\Weq{}{1}{r^n = 1}
is satisfied for a positive integer $n$, then $r$ is called an $n^{\text{th}}$ \emph{root of unity}, or a \emph{root of unity of degree $n$}. Thus all the $n^{\text{th}}$ roots of unity, and only these, are roots of the $n^{\text{th}}$-degree equation
\Weq{}{2}{f(x) = x^n - 1 = 0.}

We have
\Weq{}{3}{f'(x) = n\,x^{n-1},}
and consequently $f(x)$ has no divisor in common with $f'(x)$; so $f(x)$ has no multiple roots, and there are $n$ distinct $n^{\text{th}}$ roots of unity and no more.

If $r$ is an $n^{\text{th}}$ root of unity, so is every integer power of $r$, for from $r^n = 1$ it follows that $r^{kn} = 1$ if $k$ is any positive or negative integer (and $k = 0$ is not excluded either); so $r^k$ is also an $n^{\text{th}}$ root of unity. But since there are only $n$ roots of unity of degree $n$, the powers $r^k$ cannot all be distinct. The following holds.

If two numbers $k, k'$ differ by a multiple of $n$, so that
\Weq{}{4}{k' \equiv k \pmod{n},}
then we also have
\Weq{e-1-131-5}{5}{r^k = r^{k'}.}
For if $k' = k + h\,n$, then
\[r^{k'} = r^k r^{h n},\]
and since $r^n = 1$, equation \Go{\Here-e-1-131-5}{(5)} follows.

Thus the sequence of numbers
\Weq{e-1-131-6}{6}{1, r, r^2, r^3 \ldots r^{n-1}}
certainly contains all the distinct $r^k$; but it does not follow, conversely, that the quantities \Go{\Here-e-1-131-6}{(6)} are all distinct.

Suppose $k$ and $k' = k + \mu$ are two numbers in the sequence
\[0, 1, 2 \ldots n-1\]
and
\[r^k = r^{k+\mu}.\]
\NFolio{1}{410}It follows that $r^\mu = 1$ must hold. Thus in the sequence \Go{\Here-e-1-131-6}{(6)} no earlier term can recur before the first term 1 occurs for the second time, and if $\mu$ is the \emph{least positive} number for which $r^\mu = 1$, the numbers
\Weq{}{7}{1, r, r^2 \ldots r^{\mu - 1}}
are all distinct.

\emph{Then $\mu$ must be a divisor of $n$.} For by division we can determine the integers $h, \mu'$ so that
\[n = h\mu + \mu'; \quad 0 \leqq \mu' < \mu.\]

But then, as we see from
\[r^n = r^{h\mu} r^{\mu'},\]
we also have $r^{\mu'} = 1$; that is, since $\mu$ is to be the least positive number for which $r^\mu = 1$, we have $\mu' = 0$, or $n$ is divisible by $\mu$.

\emph{Thus $r$ is also a $\mu^{\text{th}}$ root of unity, but not a root of unity of any lower degree.}

\emph{The number $r$ is called a primitive $n^{\text{th}}$ root of unity if it is not also a root of unity of lower degree.}

It follows from this definition that if $r$ is a primitive $n^{\text{th}}$ root of unity, the numbers in the sequence \Go{\Here-e-1-131-6}{(6)} are all distinct and include all the $n^{\text{th}}$ roots of unity, but that they make up only part of the $n^{\text{th}}$ roots of unity if $r$ is an imprimitive $n^{\text{th}}$ root of unity.

Every root of unity whose degree is a divisor of $n$ other than $n$ is also an imprimitive $n^{\text{th}}$ root of unity.

\emph{If $r$ is both an $n^{\text{th}}$ and an $m^{\text{th}}$ root of unity, it is also a $\mu^{\text{th}}$ root of unity when $\mu$ is the greatest common divisor of $n$ and $m$.}

For by \Go{\Here-s-1-118}{\S~118} we can choose the integers $x, y$ so that
\[m x + n y = \mu,\]
and consequently
\[r^\mu = r^{mx} r^{ny} = 1.\]

The following theorem corresponds to it:

\emph{If $r_1, r_2 \ldots$ are roots of unity of degrees $n_1, n_2 \ldots$, then they are all also roots of unity of degree $m$, where $m$ denotes any common multiple of $n_1, n_2 \ldots$.}

\NextFolio{1}{411}\WSec{1}{132}{Primitive roots of unity.}{Primitive roots of unity.}
In the preceding section we did not yet prove that primitive roots of unity exist for every degree $n$. This is what we must do first, and in the process we will also determine the exact number of primitive roots of unity.

Let the degree $n$ be decomposed into two factors $a, b$ that are relatively prime, so that
\[n = ab,\]
and let $\alpha$ be an $a^{\text{th}}$ and $\beta$ a $b^{\text{th}}$ root of unity. Then the product
\Weq{e-1-132-1}{1}{r = \alpha\beta}
is an $n^{\text{th}}$ root of unity. If $\alpha', \beta'$ are two other $a^{\text{th}}$ and $b^{\text{th}}$ roots of unity, then $r' = \alpha'\beta'$ is also an $n^{\text{th}}$ root of unity, and we have to show that $r'$ differs from $r$ unless both $\alpha = \alpha'$ and $\beta = \beta'$.

Since $a, b$ are relatively prime, by \Go{\Here-s-1-118}{\S~118} we can choose the integers $x, y$ so that
\Weq{e-1-132-2}{2}{ax + by = 1;}
then \Go{\Here-e-1-132-1}{(1)} gives
\[\alpha = r^{by}, \quad \beta = r^{ax}.\]

Thus $\alpha$ and $\beta$ are completely determined by $r$, and if $\alpha'\beta'$ is also to equal $r$, then we must have $\alpha = \alpha'$, $\beta = \beta'$.

If, then, we let $\alpha$ run through all the $a^{\text{th}}$ roots of unity in \Go{\Here-e-1-132-1}{(1)} and $\beta$ through all the $b^{\text{th}}$ roots of unity, $r$ takes exactly $ab = n$ distinct values, and it follows:

I. \emph{that all the $n^{\text{th}}$ roots of unity can be represented in the form $\alpha\beta$,}

\noindent and further:

II. \emph{that $r$ is a primitive $n^{\text{th}}$ root of unity if and only if $\alpha$ is a primitive $a^{\text{th}}$ and $\beta$ a primitive $b^{\text{th}}$ root of unity.}

For first let $\mu$ be the least positive exponent for which $r^\mu = 1$; then we also have $\alpha^\mu \beta^\mu = 1$, and by \Go{\Here-e-1-132-2}{(2)}, on raising both sides to the powers $by$ and $ax$, we get
\[\alpha^\mu = 1, \quad \beta^\mu = 1.\]

\NFolio{1}{412}Now if $\mu < n$, it cannot be divisible by both $a$ and $b$, and so $a$ and $b$ cannot both be the least positive exponents of the powers of $\alpha$ and $\beta$ that equal 1. In other words, if $r$ is not a primitive $n^{\text{th}}$ root of unity, then $\alpha$ and $\beta$ are not both primitive $a^{\text{th}}$ and $b^{\text{th}}$ roots of unity; or, if $\alpha$ and $\beta$ are primitive $a^{\text{th}}$ and $b^{\text{th}}$ roots of unity, their product $r$ is a primitive $n^{\text{th}}$ root of unity. On the other hand, it is clear that if $\alpha$ or $\beta$ is also a root of unity of lower degree than $a$ or $b$, then $r$ too will be a root of unity of lower degree than the $n^{\text{th}}$.

If $n$ splits into several factors $a, b, c \ldots$, of which any two are relatively prime, and if $\alpha, \beta, \gamma \ldots$ are roots of unity of degrees $a, b, c \ldots$, and we set
\Weq{e-1-132-3}{3}{r = \alpha\beta\gamma \ldots,}
then by applying the preceding theorems repeatedly we conclude that \Go{\Here-e-1-132-3}{(3)} includes all the $n^{\text{th}}$ roots of unity, and each only once, and further that $r$ is a \emph{primitive} $n^{\text{th}}$ root of unity if and only if $\alpha, \beta, \gamma \ldots$ are primitive roots of unity of degrees $a, b, c \ldots$.

If we now denote the number of primitive $n^{\text{th}}$ roots of unity by $\varphi(n)$, it follows from what we have proved here that
\Weq{e-1-132-4}{4}{\varphi(n) = \varphi(a)\varphi(b)\varphi(c) \ldots,}
when
\[n = abc \ldots\]
and any two of the numbers $a, b, c \ldots$ are relatively prime.

Now every number $n$ can be decomposed in one and only one way into a product of prime powers
\[n = p^\pi p_1^{\pi_1} p_2^{\pi_2} \ldots,\]
where $p, p_1, p_2 \ldots$ are distinct primes and $\pi, \pi_1, \pi_2 \ldots$ are positive exponents. So it follows from formula \Go{\Here-e-1-132-4}{(4)} that
\Weq{e-1-132-5}{5}{\varphi(n) = \varphi(p^\pi)\, \varphi(p_1^{\pi_1})\, \varphi(p_2^{\pi_2}) \ldots,}
and all that remains is to decide whether there are primitive roots of unity of degree $p^\pi$ and, if so, how many.

But this is a very easy question to settle. For if $\varrho$ is a root of unity of degree $p^\pi$, the lowest degree to which $\varrho$ belongs as a root of unity is a divisor of $p^\pi$, hence a power of $p$; so if it is not equal to
\NFolio{1}{413}$p^\pi$, it is a divisor of $p^{\pi-1}$. That is, every nonprimitive root of unity of degree $p^\pi$ is also a root of unity of degree $p^{\pi-1}$. But since there are $p^\pi$ roots of unity of degree $p^\pi$ and only $p^{\pi-1}$ roots of unity of degree $p^{\pi-1}$, there must be
\[p^\pi - p^{\pi-1} = p^\pi \left(1 - \frac{1}{p}\right)\]
primitive roots of unity of degree $p^\pi$. From this we get, by \Go{\Here-e-1-132-5}{(5)}, the number of all primitive $n^{\text{th}}$ roots of unity
\Weq{e-1-132-6}{6}{\varphi(n) = n\,\prod\left(1 - \frac{1}{p}\right),}
where the product sign $\prod$ extends over all the distinct primes dividing $n$. Only when $n = 1$ does formula \Go{\Here-e-1-132-6}{(6)} no longer apply; in this case we are to set $\varphi(1) = 1$. Thus the number $\varphi(n)$ is never zero. Since for every degree $n$ there is, then, at least one primitive root of unity $r$, all the $n^{\text{th}}$ roots of unity can be represented by the powers of $r$:
\Weq{}{7}{1, r, r^2, r^3 \ldots r^{n-1}.}

If $r^k$ is any power of $r$, then $r^{km} = 1$ if and only if $km$ is divisible by $n$. So if $n = n'n''$ and $n'$ is the greatest common divisor of $k$ and $n$, then $m$ must be divisible by $n''$, and $n''$ is the exponent of the lowest power of $r^k$ equal to 1; in other words, $r^k$ is a primitive $n''^{\text{th}}$ root of unity. From this we get the theorem:

III. \emph{If $r$ is a primitive $n^{\text{th}}$ root of unity, then $r^k$ is a primitive $n^{\text{th}}$ root of unity if and only if $k$ is relatively prime to $n$}.

If we take $k$ from the sequence of numbers $1, 2, 3 \ldots n$, we get the theorem of number theory \emph{that $\varphi(n)$ counts the numbers that are no greater than $n$ and are relatively prime to $n$}. This is the original definition of the symbol $\varphi(n)$ in general use in number theory.

If $k$ is relatively prime to $n$, we can choose an integer $x$ so that $kx \equiv 1 \pmod{n}$. If $r, r_1$ are two $n^{\text{th}}$ roots of unity, then $r^k = r_1^k$ can hold only when $r = r_1$, as we see on raising to the power $x$. By III it follows:

\NFolio{1}{414}IV. \emph{If $k$ is relatively prime to $n$ and $r$ runs through the sequence of primitive $n^{\text{th}}$ roots of unity, then $r^k$ runs through the same sequence of numbers, though it may be in a different order}.

Finally we give one more theorem: --

V. \emph{If $n$ is a prime, every $n^{\text{th}}$ root of unity except 1 is a primitive $n^{\text{th}}$ root of unity.}

\WSec{1}{133}{Equations for the primitive $n^{\text{th}}$ roots of unity.}{Equations for the primitive n th roots of unity.}
As we have seen, all the $n^{\text{th}}$ roots of unity are roots of an equation $f_n(x) = 0$ if
\Weq{e-1-133-1}{1}{f_n(x) = x^n - 1;}
if we remove from the function $f_n(x)$ all the factors it has in common with other functions of the same form $f_{n_1}(x)$, which is done by rational operations (\Go{\Here-s-1-6}{\S~6}), we get an equation $X_n = 0$ that is satisfied by the primitive $n^{\text{th}}$ roots of unity and by these alone, and $X_n$ has the form
\Weq{}{2}{X_n = x^\nu + a_1 x^{\nu-1} + \cdots + a_\nu.}

The degree $\nu$ is equal to $\varphi(n)$, and the coefficients $a_1, a_2 \ldots a_\nu$ are \emph{rational numbers}.

In looking for the common factors of $f_n$ and $f_{n_1}$, we can restrict $n_1$ to the divisors of $n$. We will shortly look more closely at how to form the function $X_n$ in a simple way. First, however, we prove a general theorem about these functions.

The $n^{\text{th}}$ roots of unity include all the primitive $\mu^{\text{th}}$ roots of unity, where $\mu$ is any divisor of $n$, including $n$ itself and 1, since the unit 1 itself is to be taken as the primitive first root of unity. If, then, we let $\mu$ run through all the divisors of $n$ and keep in mind that no two different $X_\mu$ ever have a common divisor, and that neither $f_n(x)$ nor $X_\mu$ contains repeated factors, it follows that
\Weq{e-1-133-3}{3}{f_n(x) = \prod X_\mu,}
\NFolio{1}{415}where the product sign $\prod$ extends over all the divisors $\mu$ of $n$.

As a by-product, this gives us a proof of the theorem of number theory
\Weq{}{4}{n = \sum\limits^{\mu}\varphi(\mu),}
if we equate the degrees of the functions on the right and left sides of \Go{\Here-e-1-133-3}{(3)}.

On the other hand, we conclude from Gauss's theorem (\Go{\Here-s-1-2}{\S~2}) that the coefficients of all the $X_\mu$ are \emph{integers}. For if there were fractional numbers among them too, the product could not have all its coefficients integral, though by \Go{\Here-e-1-133-3}{(3)} and \Go{\Here-e-1-133-1}{(1)} it must.

All the functions $f_n(x)$ have the divisor $x-1$, and if we carry out the division we get
\Weq{}{5}{\frac{x^n-1}{x-1} = x^{n-1} + x^{n-2} + \cdots + x + 1.}

From this we conclude that if $r$ is any primitive or nonprimitive $n^{\text{th}}$ root of unity, with the sole exception of $r=1$, then we always have
\Weq{e-1-133-6}{6}{1 + r + r^2 + \cdots + r^{n-1} = 0,}
whereas for $r=1$ the sum on the left of \Go{\Here-e-1-133-6}{(6)} obviously has the value $n$.

If $n$ is a prime, there are no imprimitive $n^{\text{th}}$ roots of unity apart from 1. Hence if $n$ is a prime, which we will indicate by writing $p$ for it, then
\Weq{}{7}{X_p = x^{p-1} + x^{p-2} + \cdots + x + 1.}

It is just as easy to form $X_n$ when $n$ is a \emph{prime power}, so that
\[n = p^{\pi},\]
or, if for short we set $p^{\pi-1} = p'$,
\[n = p'p.\]

In this case the $n^{\text{th}}$ roots of unity consist of the primitive $n^{\text{th}}$ roots of unity and the $p'^{\text{th}}$ roots of unity, and so we have:
\Weq{e-1-133-8}{8}{X_n = \frac{x^{pp'}-1}{x^{p'}-1} = x^{p'(p-1)} + x^{p'(p-2)} + \cdots + x^{p'} + 1.}

\NFolio{1}{416}If $p' > 1$, and thus $\pi > 1$, the term with the $(\nu-1)^{\text{th}}$ power of the unknown is missing from this equation; its coefficient is equal to the negative of the sum of the roots. So we have the theorem:

\emph{The sum of all the primitive $n^{\text{th}}$ roots of unity, when $n$ is a higher power of a prime, is always zero.}

To form $X_n$ in general, we will use a recursive procedure. We take $X_n$ as already formed, let $p$ denote a prime not dividing $n$ and $p'$ as before the $(\pi-1)^{\text{th}}$ power of $p$, and now form $X_{np'p}$, where of course $p'$ can also be 1.

Let $r$ denote the \emph{primitive} $n^{\text{th}}$ roots of unity, $\alpha$ any root of unity of degree $pp'$, and $\alpha'$ any root of unity of degree $p'$. Then we get all the primitive roots of unity of degree $npp'$ by taking all the $r\alpha$ and removing the $r\alpha'$ (\Go{\Here-s-1-132}{\S~132}, II). But the $r\alpha$ are the roots of the equation
\[X_n(x^{pp'}) = 0,\]
because the quantities
\[(r\alpha)^{pp'} = r^{pp'},\]
apart from their order, agree with the $r$ themselves (\Go{\Here-s-1-132}{\S~132}, IV). In the same way the $r\alpha'$ are the roots of the equation
\[X_n(x^{p'}) = 0;\]
and from this we get
\Weq{e-1-133-9}{9}{X_{npp'}(x) = \frac{X_n(x^{pp'})}{X_n(x^{p'})}.}

The value $n=1$ is no exception either, if by $X_1$ we mean the function $x-1$. So we can form $X_n$ relatively easily in every case. We consider a few special cases.

Suppose $n$ contains only two distinct primes $p$, $q$, and therefore
\[n = pp'qq'.\]
Then formulas \Go{\Here-e-1-133-8}{(8)} and \Go{\Here-e-1-133-9}{(9)} give
\[X_n = \frac{(x^n-1)\left(x^{\frac{n}{pq}}-1\right)}{\left(x^{\frac{n}{p}}-1\right)\left(x^{\frac{n}{q}}-1\right)},\]
\NFolio{1}{417}a formula that is easily generalized by complete induction as follows.

Let $\mu_1$ denote all the numbers that arise from $n$ when we divide $n$ by an even number of distinct prime divisors of $n$ ($n$ itself included), and $\mu_2$ the numbers that arise from $n$ when we divide $n$ by an odd number of such prime divisors. Then
\Weq{}{10}{X_n = \dfrac{\prod\limits_{\mu_1}(x^{\mu_1} - 1)}{\prod\limits_{\mu_2}(x^{\mu_2} - 1)}.}

The proof follows from \Go{\Here-e-1-133-9}{(9)} for $npp'$ if we assume the formula is already known to be correct for $n$.

If $r$ denotes each of the primitive $n^{\text{th}}$ roots of unity, then for \emph{odd} $n$ the $-r$ are the primitive $2n^{\text{th}}$ roots of unity (\Go{\Here-s-1-132}{\S~132}, I, II). Thus for odd $n$ we have
\Weq{}{11}{X_{2n}(x) = X_n(-x).}

If $n$ is a power of $2$, then by \Go{\Here-e-1-133-8}{(8)} we have:
\Weq{}{12}{X_n = \dfrac{x^n - 1}{x^{\frac{n}{2}} - 1} = x^{\frac{n}{2}} + 1.}

If we set $x = 1$ in formula \Go{\Here-e-1-133-8}{(8)}, $X_n$ takes the value $p$ when $n$ is a power of $p$. Formula \Go{\Here-e-1-133-9}{(9)}, on the other hand, gives the value $1$ for $X_{npp'}$ when $n > 1$ (for $n = 1$ both numerator and denominator on the right would be $= 0$).

So we have the theorem:

V. \emph{The function $X_n$ takes the value $p$ at $x = 1$ when $n$ is a power of the prime $p$, and the value $1$ when $n$ has more than one prime divisor}.

\WSec{1}{134}{Irreducibility.}{Irreducibility.}
The functions $X_n$, defined in the preceding section, have the property of \emph{irreducibility}, which is very important for a deeper study of them and for all applications; that is:

\emph{It is not possible to decompose a function $X_n$ of $x$ into factors of lower degree that are themselves}
\NFolio{1}{418}\emph{integral rational functions of $x$ with rational numerical coefficients.}

For the case in which $n$ is a prime, this important theorem was stated and first proved by Gauss. Many other proofs were given later, some of them more general and simpler. We follow a proof by Kronecker here.

As we saw a moment ago, the highest power of $x$ in the function $X_n$ has coefficient $1$, while the other coefficients are integers. Suppose now that $X_n$ can be decomposed into two factors with rational coefficients
\Weq{}{1}{X_n = \varphi(x)\,\psi(x).}
The product of the coefficients of the highest powers of $x$ in $\varphi$ and $\psi$ must then equal $1$, so we can assume that these leading coefficients in $\varphi$ and $\psi$ themselves have the value $1$ (since otherwise we would divide by the product of the two coefficients). But then it follows from Gauss's theorem (\Go{\Here-s-1-2}{\S~2}) that the remaining coefficients of $\varphi(x)$ and $\psi(x)$ must be \emph{integers}, so that $\varphi(x)$ and $\psi(x)$ themselves must become integers when we substitute an integer for $x$.

If, then, we set $x = 1$, we get
\[\varphi(1)\,\psi(1) = X_n(1),\]
which by theorem V is equal to $1$ or to a prime $p$. So one of the two factors $\varphi(1)$, $\psi(1)$ is certain to have the value $\pm 1$, while the other equals $\pm 1$ or $\pm p$. Let us assume, then, that
\Weq{e-1-134-2}{2}{\varphi(1) = \pm 1.}

The roots $r$ of the equation $X_n = 0$ are now distributed between the two equations $\varphi = 0$, $\psi = 0$. Since neither of the two factors $\varphi$, $\psi$ is independent of $x$, there must be among the primitive $n^{\text{th}}$ roots of unity $r$ one, which we will call $\varrho$, for which
\[\varphi(\varrho) = 0.\]

Now if $r$ denotes any primitive $n^{\text{th}}$ root of unity, the powers
\[r,\ r^2,\ r^3\ \dots\ r^{n-1}\]
include all the $n^{\text{th}}$ roots of unity except $1$, and so they include $\varrho$ too. It follows that the product
\Weq{e-1-134-3}{3}{\Folio{1}{419}\Phi(x) = \varphi(x)\,\varphi(x^2)\,\varphi(x^3)\dots\varphi(x^{n-1})}
vanishes at $x = r$. But since $r$ can be any root of $X_n$ and these roots are all distinct, $\Phi(x)$ must be divisible by $X_n$, so that
\Weq{}{4}{\Phi(x) = X_n\,\Psi(x).}

As we see from the way it is formed, the function $\Phi(x)$ has coefficient $1$ on the highest power of $x$ and otherwise has integral coefficients; the same is true of $X_n$. So $\Psi(x)$ too must have coefficient $1$ on the highest power of $x$ and otherwise have integral coefficients. But it follows from \Go{\Here-e-1-134-2}{(2)} and \Go{\Here-e-1-134-3}{(3)} that $\Phi(x)$ takes the value $\pm 1$ at $x = 1$, so that
\Weq{e-1-134-5}{5}{\pm 1 = X_n(1)\,\Psi(1),}
where $\Psi(1)$ must be an integer.

Now if $n$ is a prime power $p^{\pi}$, then $X_n(1) = p$, which contradicts equation \Go{\Here-e-1-134-5}{(5)}. So the irreducibility of $X_n$ is proved when $n$ is a prime or a power of a prime.

Thus the general proof still requires the following: \emph{If $a$ and $b$ are two integers with no common divisor, and if $X_a$ and $X_b$ are further assumed to be irreducible, it follows that $X_{ab}$ too is irreducible.}

To prove this, set $n = ab$ and suppose $\varphi(x)$ is a rational factor of $X_n$. Then the roots of $\varphi(x) = 0$ are among the primitive $n^{\text{th}}$ roots of unity, and so are of the form
\Weq{e-1-134-6}{6}{\varrho = \alpha\beta,}
where $\alpha$ and $\beta$ denote certain primitive $a^{\text{th}}$ and $b^{\text{th}}$ roots of unity (\Go{\Here-s-1-132}{\S~132}).

Now from $\varphi(x)$ we can derive (by a special case of the Tschirnhausen transformation) a function $\Phi(x)$ with rational coefficients whose roots are the $a^{\text{th}}$ powers of the roots of $\varphi(x)$. So the roots of $\Phi(x)$ are
\[\varrho^a = \beta^a,\]
that is, since $a$ is relatively prime to $b$, they are all primitive $b^{\text{th}}$ roots of unity. Thus if there is a $\varrho$ at all, $\Phi(x)$ must have a nonconstant factor in common with $X_b$. But we have assumed, as already proved, that $X_b$ has no rational factor except itself; so $\Phi(x)$ must be divisible by
\NFolio{1}{420}$X_b$, and the $\beta^a$, and hence also the $\beta$ themselves, that occur in \Go{\Here-e-1-134-6}{(6)} \emph{together include all the primitive $b^{\text{th}}$ roots of unity.} In the same way we now prove that $\alpha$ in \Go{\Here-e-1-134-6}{(6)} runs through all the primitive $a^{\text{th}}$ roots of unity, and hence that $\varrho$ runs through all the primitive $n^{\text{th}}$ roots of unity.

So the roots of $\varphi(x)$ agree completely with all the roots of $X_n$; consequently, if, say, we also fix the numerical factor by requiring the highest power of $x$ in $\varphi(x)$ to have coefficient $1$, then $\varphi(x)$ must be \emph{identical with $X_n$}.

\emph{Thus under the assumptions made, $X_n$ cannot be decomposed into factors of lower degree with rational coefficients.}

Using the same tools, we can prove the following theorem of Kronecker, which asserts the irreducibility of the functions $X_n$ in a broader sense\footnote{Mém. sur les facteurs irréductibles de l'expression $(x^n - 1)$. Liouville's Journal, vol.~XIV.}.

\emph{The function $X_n$ cannot be decomposed into factors that are integral and rational in $x$ and contain in their coefficients only rational numbers and roots of unity whose degrees are relatively prime to $n$.}

Suppose $a$ is relatively prime to $n$, that $r$ is a primitive $n^{\text{th}}$ and $\alpha$ a primitive $a^{\text{th}}$ root of unity, and that $\varphi(x,\alpha)$ is a divisor of $X_n$, so that for at least one $r$ we have
\Weq{e-1-134-7}{7}{\varphi(r,\alpha) = 0.}

Now let $\varrho$ be a primitive $na^{\text{th}}$ root of unity, hence a root of $X_{na} = 0$; then both $r$ and $\alpha$ are powers of $\varrho$ (\Go{\Here-s-1-131}{\S~131}), say
\[r = \varrho^{\xi},\quad \alpha = \varrho^{\eta},\]
where $\xi$ is relatively prime to $n$ but divisible by $a$, and $\eta$ is relatively prime to $a$ but divisible by $n$. Thus
\Weq{}{8}{\varphi(\varrho^{\xi}, \varrho^{\eta}) = 0.}

Now, as we have just proved, $X_{na}$ is irreducible, so the function $\varphi(x^{\xi}, x^{\eta})$, which has a divisor in common with $X_{na}$, must be divisible by this function; that is, for every integer $h$ relatively prime to $na$ we have:
\Weq{e-1-134-9}{9}{\varphi(\varrho^{h\xi}, \varrho^{h\eta}) = 0.}

\NFolio{1}{421}Now if $s$ is any number relatively prime to $n$, we can choose $h$ so that
\[h \equiv s \pmod{n}, \quad h \equiv 1 \pmod{a},\]
and so it follows from \Go{\Here-e-1-134-9}{(9)} that
\[\varphi(r^s, \alpha) = 0;\]
that is, equation \Go{\Here-e-1-134-7}{(7)} is satisfied for \emph{all} the roots of $X_n$. Thus $\varphi(x,\alpha)$ is divisible by $X_n$, and since, on the other hand, we assumed that $X_n$ is divisible by $\varphi(x,\alpha)$, it must be identical with $X_n$ except for a numerical factor.

\WSec{1}{135}{The discriminant of the cyclotomic equation.}{The discriminant of the cyclotomic equation.}
The roots of unity of degree $n$ can be represented in transcendental form by
\Weq{e-1-135-1}{1}{r = e^{\frac{2\pi i k}{n}} = \cos\frac{2\pi k}{n} + i \sin\frac{2\pi k}{n}.}

This root of unity is primitive or nonprimitive according as $k$ is relatively prime to $n$ or not. The simplest of the primitive roots is the one we get for $k = 1$, namely
\Weq{}{2}{r_0 = e^{\frac{2\pi i}{n}} = \cos\frac{2\pi}{n} + i \sin\frac{2\pi}{n} = a + bi.}

The angle $2\pi : n$ is the $n^{\text{th}}$ part of the whole circumference of the circle. The various division points we get by laying off this angle along the circumference from an arbitrary starting point determine the regular $n$-gon inscribed in the circle.

\FigLine{\Fig{28}}

The division points can be constructed if we know $r$ and hence $a$ and $b$ (or even just one of these two quantities). In particular, for the side $s$ of the regular $n$-gon, if we take the radius $c$ of the circumscribed circle to be 1, we get
\[s = 2 \sin\frac{\pi}{n} = \sqrt{2\left(1 - \cos\frac{2\pi}{n}\right)}.\]

The other quantities $r$ stand in the same relation to the other division points. Because of this geometric meaning
\NFolio{1}{422}we call the equation $X_n = 0$, whose roots are the quantities \Go{\Here-e-1-135-1}{(1)}, the \Example{88}\emph{cyclotomic equation}.

We now determine the discriminant of the cyclotomic equation $X_n = 0$, but restrict ourselves to the case in which $n$ is an \emph{odd prime}.

Then
\Weq{}{3}{X_n = x^{n-1} + x^{n-2} + \cdots + x + 1,}
and since the only imprimitive $n^{\text{th}}$ root of unity is 1, we have
\Weq{}{4}{f_n(x) = x^n - 1 = (x-1) X_n,}
and so
\Weq{e-1-135-5}{5}{f_n'(x) = n x^{n-1} = X_n + (x-1) X_n'.}

Now if $D$ is the discriminant of $X_n$, then by \Go{\Here-s-1-46}{\S~46}
\Weq{e-1-135-6}{6}{D = (-1)^{\frac{n-1}{2}} \prod X_n'(r),}
where the product sign $\prod$ extends over all the roots $r$ of the equation $X_n = 0$, and where, since $n$ is odd, we could set
\[(-1)^{\frac{(n-1)(n-2)}{2}} = (-1)^{\frac{n-1}{2}}.
\Sic{1x93}\]

But by \Go{\Here-e-1-135-5}{(5)} we have
\Weq{e-1-135-7}{7}{n r^{n-1} = (r-1) X_n'(r),}
and since the product of all the $r$ is 1 (because it is equal to the term independent of $x$ in $X_n$), and since
\[\prod(x-r) = \prod(r-x) = X_n,\]
so that
\[\prod(r-1) = X_n(1) = n, \qquad (\text{\S\,133}),\]
it follows from \Go{\Here-e-1-135-6}{(6)} and \Go{\Here-e-1-135-7}{(7)} that
\Weq{e-1-135-8}{8}{D = (-1)^{\frac{n-1}{2}} n^{n-2}.}

The roots of $X_n$, if $r$ is one of them, are all included in the list
\[r, r^2, r^3 \ldots r^{n-1},\]
and so if we introduce the product of differences
\Weq{e-1-135-9}{9}{\begin{aligned}
P = (r - r^2)(r - r^3) \cdots (r - r^{n-1})& \\
(r^2 - r^3) \cdots (r^2 - r^{n-1})& \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot& \\
(r^{n-2} - r^{n-1})&
\end{aligned}}
\NFolio{1}{423}we have (\Go{\Here-s-1-46}{\S~46})
\[D = P^2.\]

Thus by \Go{\Here-e-1-135-8}{(8)} we also have
\Weq{e-1-135-10}{10}{P = n^{\frac{n-3}{2}} \sqrt{(-1)^{\frac{n-1}{2}} n},}
which determines $P$ apart from its sign. The quantity $P$ is real if $n \equiv 1$, and imaginary if $n \equiv -1 \pmod{4}$, and is thus real for $n = 5, 13, 17, 29, 37 \ldots$ and imaginary for $n = 3, 7, 11, 19, 23, 31 \ldots$. The sign we have to give the square root in \Go{\Here-e-1-135-10}{(10)} depends on which $r$ we have chosen in expression \Go{\Here-e-1-135-9}{(9)}.

If we choose a particular $r$, say $r = r_0$, we can determine the sign in \Go{\Here-e-1-135-10}{(10)} as well. To do so, we divide the binomial factors of $P$,
\[r^\nu - r^\mu, \quad \nu < \mu,\]
of which there are $\frac{(n-1)(n-2)}{2}$\Sic{1x94}, into two classes. The differences of one class make up the product
\Weq{e-1-135-11}{11}{Q = (r - r^{n-1})(r^2 - r^{n-2}) \cdots \left(r^{\frac{n-1}{2}} - r^{\frac{n+1}{2}}\right),}
which thus contains all the factors in which $\mu + \nu = n$.

The remaining factors can be grouped in pairs of the following form:
\Weq{}{12}{R = (r^\nu - r^\mu)(r^{n-\mu} - r^{n-\nu}).}

The number of factors in $Q$ is $\frac{n-1}{2}$, so the number of pairs $R$ is
\[\frac{1}{2}\left(\frac{(n-1)(n-2)}{2} - \frac{n-1}{2}\right) = \frac{(n-1)(n-3)}{4} \equiv 0 \pmod{2}.
\Sic{1x95}\]

Now if
\[r = e^{\frac{2\pi i k}{n}},\]
then
\[R = -2 + r^{\mu-\nu} + r^{\nu-\mu} = -2\left(1 - \cos\frac{2\pi(\mu-\nu)}{n}\,k\right),\]
that is, $R$ is always negative. Consequently the product of all the $R$ has the sign
\[(-1)^{\frac{(n-1)(n-3)}{4}}=+1.
\Sic{1x96}\]

Further,
\Weq{e-1-135-13}{13}{Q = (2i)^{\frac{n-1}{2}} \sin\frac{2\pi k}{n} \sin\frac{4\pi k}{n} \cdots \sin\frac{(n-1)\pi k}{n},}
\NFolio{1}{424}and its sign depends on $k$. But if we take $k = 1$, hence $r = r_0$, then all the angles
\[\frac{2\pi}{n}, \frac{4\pi}{n} \ldots \frac{(n-1)\pi}{n}\]
lie between zero and $\pi$, and their sines are all positive. We conclude that in this case
\Weq{}{14}{P = i^{\frac{n-1}{2}} n^{\frac{n-3}{2}} \sqrt{n},\Sic{1x97}}
with $\sqrt{n}$ to be taken positive.

The sign of the product of the $R$ does not depend on the choice of $r$, but only on the nature of $n$. It is therefore of interest to determine separately the product $Q$, whose sign does depend on the choice of $r$. We get it as follows:

If we multiply expression \Go{\Here-e-1-135-11}{(11)} by
\[r \cdot r^2 \cdot r^3 \cdots r^{\frac{n-1}{2}} = r^{\frac{n^2-1}{8}}\]
and then by
\[r^{-1} \cdot r^{-2} \cdot r^{-3} \cdots r^{-\frac{n-1}{2}} = r^{-\frac{n^2-1}{8}},\]
we get
\[r^{\frac{n^2-1}{8}} Q = (r^2 - 1)(r^4 - 1) \cdots (r^{n-1} - 1)\]
and
\[r^{-\frac{n^2-1}{8}} Q = (1 - r^{n-2})(1 - r^{n-4}) \cdots (1 - r).\]

Now since the exponents $2, 4 \ldots n-1, n-2, n-4 \ldots 1$ together cover all the numbers $1, 2 \ldots n-1$, multiplying these two expressions gives:
\[Q^2 = (-1)^{\frac{n-1}{2}} \prod(r-1) = (-1)^{\frac{n-1}{2}} n,\]
and hence
\Weq{e-1-135-15}{15}{Q = \pm i^{\frac{n-1}{2}} \sqrt{n}.}

Comparison with \Go{\Here-e-1-135-13}{(13)} gives
\Weq{e-1-135-16}{16}{2^{\frac{n-1}{2}} \sin\frac{2\pi k}{n} \sin\frac{4\pi k}{n} \cdots \sin\frac{(n-1)\pi k}{n} = \pm \sqrt{n}.}

The sign in this formula, as in \Go{\Here-e-1-135-15}{(15)}, still depends on $k$; but it is positive if $k = 1$. Beyond this, we want to derive one more important theorem about this sign, which we will examine more closely later on.

\NFolio{1}{425}By definition \Go{\Here-e-1-135-11}{(11)}, $Q$ is an integral rational function of $r$, which, when we arrange it in powers of $r$, has rational integers as coefficients. So if we set
\[r = r_0^k,\]
then
\[Q = F(r_0^k),\]
where $F$ is the symbol for a rational function whose coefficients do not depend on $k$. Now if we give $k$ the successive values
\[k = 1,\ 2 \ldots n-1,\]
then $r_0^k$ represents all the roots of the cyclotomic equation $X_n = 0$, and the sum
\[\sum\limits^{k} Q = F(r_0) + F(r_0^2) + \cdots + F(r_0^{n-1})\]
is a \emph{symmetric function} of the roots of this equation; it can therefore be expressed rationally in terms of the coefficients of the equation, that is, in terms of rational numbers, and so is itself a \emph{rational number}. On the other hand, by formula \Go{\Here-e-1-135-15}{(15)} we have
\[\sum\limits^{k} Q = h\, i^{\frac{n-1}{2}} \sqrt{n},\]
where $h$ denotes an integer, namely the number of cases in which the positive sign is to be taken in \Go{\Here-e-1-135-15}{(15)}, minus the number of cases in which the negative sign holds. The two statements are compatible only if $h = 0$; and this proves the following theorem:

1. \emph{As $k$ runs through the sequence of numbers 1, 2, 3, \dots{} $n-1$, the positive and negative signs occur equally often in formula \Go{\Here-e-1-135-16}{(16)}.}

It hardly needs saying that for $k$ we can also take any other complete system of residues modulo $n$, excluding the number divisible by $n$.

\WSec{1}{136}{Primitive congruence roots.}{Primitive congruence roots.}
Running parallel to the theory of roots of unity is a theory of what are called binomial congruences. Without it, no further steps in the theory of cyclotomic equations
\NFolio{1}{426}can be taken. This is a fitting place to sketch its main outlines, since the analogy with the theory of roots of unity is plain here.

So now let $n$ be a \emph{prime} and
\Weq{}{1}{f(x) = a_0 x^m + a_1 x^{m-1} + \cdots + a_{m-1} x + a_m}
an integral function of $x$ whose coefficients $a$ are integers, with $a_0$ not divisible by $n$. If we substitute for $x$ an integer $\alpha$ such that $f(\alpha)$ is divisible by $n$, we say (by analogy with equations) that $\alpha$ is a root of the $m^{\text{th}}$-degree congruence:
\Weq{e-1-136-2}{2}{f(x) \equiv 0 \pmod{n}.}

If we increase $\alpha$ by a multiple of $n$, it remains a root of congruence \Go{\Here-e-1-136-2}{(2)}. Roots like these, congruent modulo $n$, do not count as distinct. On this understanding we can state the theorem:

1. \emph{A congruence of the $m^{\text{th}}$ degree for a prime modulus cannot have more than $m$ distinct roots}.

The theorem is true for $m = 1$, for the congruence $a_0 x + a \equiv 0 \pmod{n}$ has only one root, namely, if we choose $a_0'$ so that $a_0 a_0' \equiv 1 \pmod{n}$\Sic{1x98}, $\alpha \equiv -a a_0' \pmod{n}$. Let us now take our theorem as proved for degree $m-1$ and deduce from this that it holds for degree $m$. By \Go{\Here-s-1-4}{\S~4}, taking $\alpha$ arbitrary for the moment, we can set
\Weq{e-1-136-3}{3}{\frac{f(x) - f(\alpha)}{x - \alpha} = f_1(x),}
where $f_1(x)$ is an integral function of the $(m-1)^{\text{th}}$ degree whose coefficients are integers when $\alpha$ is an integer. So if $f(\alpha) \equiv 0$, it follows from \Go{\Here-e-1-136-3}{(3)} that
\Weq{e-1-136-4}{4}{f(x) \equiv (x - \alpha)\, f_1(x) \pmod{n}.}

So every root $\beta$ of congruence \Go{\Here-e-1-136-2}{(2)} must satisfy the condition $(\beta - \alpha)\, f_1(\beta) \equiv 0 \pmod{n}$. Thus either $\beta - \alpha$ or $f_1(\beta)$ is divisible by $n$.

By assumption there are at most $m-1$ values of $\beta$ for which $f_1(\beta)$ is divisible by $n$; so if there is still an $m^{\text{th}}$ root of \Go{\Here-e-1-136-4}{(4)}, it must be equal to $\alpha$.

Thus if a congruence of the form $f(x) \equiv 0 \pmod{\ n}$ has more roots than its degree, we conclude that
\NFolio{1}{427}the congruence is an identity, that is, all the coefficients of $f(x)$ must be divisible by $n$.

As we see, this theorem is exactly analogous to the algebraic theorem that an equation cannot have more roots than its degree indicates. But the other theorem, that every equation really does have that many roots, does not carry over. A congruence of the $m^{\text{th}}$ degree can have fewer roots, or even none at all. This makes a particular congruence all the more remarkable: in it the number of roots always equals the degree, by a theorem called \emph{Fermat's theorem}, which we state here as follows.

2. \emph{The congruences}
\Weq{e-1-136-5}{5}{x^n - x \equiv 0, \quad x^{n-1} - 1 \equiv 0 \pmod{n}}
\emph{have, when $n$ is a prime, as many roots as their degrees indicate, namely $n$ and $n-1$.}

The two assertions are not essentially different, for the first of congruences \Go{\Here-e-1-136-5}{(5)} has all the roots of the second and the additional root 0, which does not satisfy the second. In the same way the second has all the roots of the first, except for the root 0.

Now since there are only $n$ distinct numbers in all for the modulus $n$, what we have to prove is that for every integer $\alpha$ the congruence
\Weq{e-1-136-6}{6}{\alpha^n \equiv \alpha \pmod{n}.}
holds.

This congruence is true for $\alpha = 0$ and $\alpha = 1$. So we again prove it by complete induction, deducing from congruence \Go{\Here-e-1-136-6}{(6)}, assumed to be true, that
\Weq{e-1-136-7}{7}{(\alpha + 1)^n \equiv \alpha + 1 \pmod{n}}
holds. This follows from the binomial theorem if we notice that, apart from the first and last, both equal to 1, all the binomial coefficients, namely
\[n, \quad \frac{n(n-1)}{1\cdot 2}, \quad \frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}, \dots,\]
are integers divisible by $n$, because the numerator, but not the denominator, is divisible by $n$. Thus
\[(\alpha + 1)^n \equiv \alpha^n + 1 \pmod{n},\]
and so formula \Go{\Here-e-1-136-7}{(7)} follows from formula \Go{\Here-e-1-136-6}{(6)}.

\NFolio{1}{428}The difference
\[x(x-1)(x-2)\dots(x-n+1) - x^n + x\]
is a function of at most the $n-1^{\text{th}}$ degree. But it is congruent to zero for $n$ values of $x$, namely for $x = 0, 1, 2, \dots n-1$, and so we have identically
\[x(x-1)(x-2)\dots(x-n+1) \equiv x^n - x \pmod{n}.\]

From this, by comparing the coefficients of the first power of $x$ on the two sides, we get \emph{Wilson's theorem}:
\[1\cdot 2\cdot 3\dots(n-1) \equiv -1 \pmod{n}.\]

We now restrict ourselves to the second of congruences \Go{\Here-e-1-136-5}{(5)},
\Weq{e-1-136-8}{8}{x^{n-1} \equiv 1 \pmod{n},}
and first prove the theorem:

3. \emph{If $a$ is a divisor of $n-1$, then the congruence}
\Weq{e-1-136-9}{9}{x^a \equiv 1 \pmod{n}}
\emph{has exactly $a$ distinct roots.}

For when $n-1 = ab$, we have
\[x^{n-1} - 1 = (x^a - 1)(x^{a(b-1)} + x^{a(b-2)} + \cdots + x^a + 1),\]
and since every root of the left side must be a root of one factor or the other on the right, it follows that if $x^a - 1 \equiv 0$ had fewer than $a$ roots, the second factor would have more roots than its degree indicates, contrary to theorem 1.

If $\alpha$ is a number not divisible by $n$, if $a$ is the least positive number for which $\alpha^a \equiv 1 \pmod{n}$, and if $h$ is any positive integer for which $\alpha^h \equiv 1 \pmod{n}$, then $a$ is necessarily a divisor of $h$; in particular, $a$ is a divisor of $n - 1$.

For if we set $h = qa + a'$, where $q$ is an integer and $a' < a$, then we also have $\alpha^{a'} \equiv 1$; so $a' = 0$ must hold, since $a$ was to be the least positive number for which this congruence is satisfied.

\emph{A root $\alpha$ of congruence \Go{\Here-e-1-136-9}{(9)} with the property that no power lower than the $a^{\text{th}}$ is congruent to unity is called a \Example{128}primitive root of this congruence, or a primitive $a^{\text{th}}$ congruence root of the prime $n$, and a primitive root $g$ of congruence \Go{\Here-e-1-136-8}{(8)} is also called, for short, a primitive root of the prime $n$.}

\NFolio{1}{429}We want to prove that every prime $n$ has primitive roots and determine how many there are. We will follow the same path as for roots of unity.

Let $a$ and $b$ be two divisors of $n-1$ that are relatively prime, and let $\alpha$ be a primitive $a^{\text{th}}$ and $\beta$ a primitive $b^{\text{th}}$ congruence root of $n$. If we set $ab=c$, then $\gamma=\alpha\beta$ is a primitive $c^{\text{th}}$ congruence root, and conversely every primitive $c^{\text{th}}$ congruence root can also be represented in the form $\alpha\beta$.

For first we have $(\alpha\beta)^c = \alpha^c\beta^c \equiv 1 \pmod{n}$, and second, if $(\alpha\beta)^h = \alpha^h\beta^h \equiv 1 \pmod{n}$, then we also have $\alpha^{hb}\beta^{hb}\equiv 1$, hence $\alpha^{hb}\equiv 1$, so that $hb$ is divisible by $a$ and therefore $h$ is divisible by $a$ too. In the same way we conclude that $h$ must be divisible by $b$ and thus by $ab=c$; that is, $\alpha\beta$ is a primitive $c^{\text{th}}$ congruence root.

Conversely, if $\gamma$ is a primitive $c^{\text{th}}$ congruence root, we choose the positive integers $x, y$ so that
\Weq{e-1-136-10}{10}{a y + b x \equiv 1 \pmod{c},}
by first finding $x$ from $bx \equiv 1 \pmod{a}$ and then $y$ from $y \equiv \dfrac{1-bx}{a} \pmod{b}$. Then $y$ is relatively prime to $b$ and $x$ is relatively prime to $a$. So we have
\[\gamma \equiv \gamma^{bx}\gamma^{ay} = \alpha\beta \pmod{n},\]
and $\gamma^{bx} = \alpha$ is a primitive $a^{\text{th}}$ congruence root, while $\gamma^{ay} = \beta$ is a primitive $b^{\text{th}}$ congruence root (because $\alpha^h = \gamma^{bxh}$ can be $\equiv 1$ only when $h$ is divisible by $a$).

It remains to show that the products $\alpha\beta$ are all distinct, that is, that the congruence
\Weq{e-1-136-11}{11}{\alpha\beta \equiv \alpha'\beta' \pmod{n},}
when $\alpha, \alpha'$ and $\beta, \beta'$ are primitive $a^{\text{th}}$ and $b^{\text{th}}$ congruence roots, can be satisfied only if
\[\alpha \equiv \alpha', \quad \beta \equiv \beta' \pmod{n}.\]
But by \Go{\Here-e-1-136-10}{(10)} this follows when we raise \Go{\Here-e-1-136-11}{(11)} to the power
\[bx \equiv 1 \pmod{a},\]
which gives $\alpha \equiv \alpha'$ and then also $\beta \equiv \beta'$.

So if we denote the number of primitive $a^{\text{th}}$ congruence roots by $\varphi(a)$, it follows from what we have proved that
\Weq{}{12}{\varphi(c) = \varphi(a)\varphi(b).}

\NFolio{1}{430}It only remains, for a prime $p$ and a power $pp_1$ of $p$ dividing $n-1$, to determine $\varphi(pp_1)$.

If $\alpha$ is a nonprimitive congruence root of degree $p^{\pi}$ and $p^{\pi-1} = p_1$, then, with $\alpha^h$ the lowest power of $\alpha$ congruent to 1 modulo $n$, $h$ is a divisor of $pp_1$, that is, a power of $p$. But since $h$ is to be smaller than $pp_1$, it is also a divisor of $p_1$, and consequently $\alpha^{p_1} \equiv 1 \pmod{n}$; so a nonprimitive congruence root of degree $pp_1$ is also a congruence root of degree $p_1$. Conversely, every congruence root of degree $p_1$ is also an imprimitive congruence root of degree $pp_1$. Now since the two congruences $x^{pp_1} \equiv 1$, $x^{p_1} \equiv 1$ have as many roots as their degrees indicate, there remain $pp_1 - p_1$ \emph{primitive congruence roots} of the first, so that
\Weq{}{13}{\varphi(pp_1) = p_1(p-1).}

The function $\varphi(a)$ thus has the same meaning as in \Go{\Here-s-1-132}{\S~132}, and this also gives us $\varphi(n-1)$ for the number of primitive roots of the prime $n$. So let us state one more theorem:

4. \emph{A prime $n$ has $\varphi(n-1)$ primitive roots.}

This establishes the existence of primitive roots for every prime and at the same time determines their number. To find the primitive roots, to be sure, we have no general method other than trial, though a few devices can shorten the work somewhat.

If $g$ is a primitive root of the prime $n$, then the residues of the powers
\Weq{e-1-136-14}{14}{1, g, g^2, g^3 \ldots g^{n-2}}
are all distinct, for if $g^m \equiv g^{m+\mu}$, then $g^{\mu} \equiv 1$ would have to hold, which is impossible as long as $\mu$ is less than $n-1$. Thus among the residues of the sequence \Go{\Here-e-1-136-14}{(14)}, which do not include the residue 0, each of the numbers
\Weq{}{15}{1, 2, 3 \ldots n-1}
must occur, and each only once, or in other words:

5. \emph{If $a$ is a number not divisible by $n$, then there is one and only one number $\alpha$ in the sequence of numbers $0, 1, 2 \ldots n-2$ for which the congruence}
\Weq{}{16}{g^{\alpha} \equiv a \pmod{n}}
\NFolio{1}{431}\emph{holds. But the same congruence is also satisfied if we take as the exponent a number congruent to $\alpha$ modulo $n-1$, and in every complete system of residues we find just one such number $\alpha$.}

The exponent $\alpha$ is called the \Example{72}\emph{index} of $a$ with respect to the \emph{base} $g$, and we write
\Weq{e-1-136-17}{17}{\alpha \equiv \ind a \pmod{n-1}.}

Thus for every number not divisible by $n$ we have
\Weq{}{18}{g^{\ind a} \equiv a \pmod{n}.}

From the two formulas
\Weq{}{19}{g^{\ind a + \ind b} \equiv ab, \quad g^{m \ind a} \equiv a^m \pmod{n}}
we get the theorem:

6. \emph{The index of a product equals the sum of the indices of its factors; the index of the $m^{\text{th}}$ power of $a$ equals $m$ times the index of $a$.}

These theorems are quite analogous to the corresponding theorems for calculating with logarithms, and the analogy can be taken further. For example, we pass from one base $g$ to another base $g'$ by means of the formula
\Weq{}{20}{\overset{g}{\ind}\, a \equiv \overset{g}{\ind}\, g' \; \overset{g'}{\ind}\, a \pmod{n-1}.}

We add the easily proved theorem that of the numbers $a$ not divisible by $n$, the primitive roots are \emph{those} and \emph{only those} whose indices are relatively prime to $n-1$.

For practical calculations it is convenient to use what are called index tables, which correspond to tables of logarithms.

In congruence \Go{\Here-e-1-136-17}{(17)} we call $\alpha$ the index and $a$ the numerus, and it is best to make two tables: one gives the numerus for each index, the other the index for each numerus, with the second made by rearranging the first. Here we must keep in mind that the relevant modulus is $n-1$ for the indices and $n$ for the numeri, and that congruent numbers count as equivalent. Thus, for example, for $n = 13$ and base 2 we get
\[\Folio{1}{432}\begin{array}{c|cccccccccccc}
I & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\ \hline
N & 1 & 2 & 4 & 8 & 3 & 6 & 12 & 11 & 9 & 5 & 10 & 7
\end{array}\]
and
\[\begin{array}{c|cccccccccccc}
N & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\ \hline
I & 0 & 1 & 4 & 2 & 9 & 5 & 11 & 3 & 8 & 10 & 7 & 6
\end{array}.\]

The Canon Arithmeticus of Jacobi (1839) contains index tables for all the primes in the first thousand. On a smaller scale, tables based on calculations by Ostrogradsky appear in the ``Theorie der Congruenzen'' by \emph{Chebyshev} (German translation by Schapira, Berlin 1889).

We should also note that the index of 1 is always 0, and the index of $-1$ (or of $n-1$) is always $\dfrac{n-1}{2}$. For $(-1)^2$ has index 0 or $n-1$; so the number $-1$, whose index is not 0 and whose doubled index is 0 or $n-1$, must have index $\dfrac{n-1}{2}$; in formulas:
\Weq{}{21}{\ind 1 \equiv 0, \quad \ind(-1) \equiv \frac{n-1}{2} \pmod{n-1}.}

\WSec{1}{137}{Multiplication and division of the trigonometric functions.}{Multiplication and division of the trigonometric functions.}
We have already pointed out the connection between the theory of roots of unity and the geometric problem of dividing the circumference of a circle. The generalization of this problem leads to the division of an arbitrary angle. This problem too leads to algebraic equations. We have already used the one for trisection for the general solution of cubic equations (\Go{\Here-s-1-112}{\S~112}).

We begin now by setting out the general formulas.

By de Moivre's theorem (\Go{\Here-s-1-33}{\S~33}), if $n$ is any positive integer and $\varphi$ is any angle, we have
\Weq{}{1}{\Folio{1}{433}\cos n\varphi + i\sin n\varphi = (\cos\varphi + i\sin\varphi)^n,}
and if we apply the binomial theorem on the right, then separating the real and imaginary parts gives
\[\begin{aligned}
\cos n\varphi &= \cos^n\varphi - B_2^{(n)}\cos^{n-2}\varphi\sin^2\varphi\\
&\quad + B_4^{(n)}\cos^{n-4}\varphi\sin^4\varphi - \cdots
\end{aligned}\]
and
\Weq{}{2}{\begin{aligned}
\frac{\sin n\varphi}{\sin\varphi} &= n\cos^{n-1}\varphi - B_3^{(n)}\cos^{n-3}\varphi\sin^2\varphi\\
&\quad + B_5^{(n)}\cos^{n-5}\varphi\sin^4\varphi - \cdots,
\end{aligned}}
where $B_\nu^{(n)}$ denotes the binomial coefficients as before, and the sums on the right continue only so long as no negative exponents of $\cos\varphi$ occur. Now since $\sin^2\varphi = 1 - \cos^2\varphi$, both of these expressions can be represented rationally in terms of $\cos\varphi$; we set
\Weq{}{3}{2\cos\varphi = x,}
and introduce the notation
\Weq{}{4}{2\cos n\varphi = A_n(x), \qquad \frac{\sin n\varphi}{\sin\varphi} = B_n(x),}
where, then, $A_n(x)$ and $B_n(x)$ are integral rational functions of $x$, $A_n(x)$ of degree $n$, $B_n(x)$ of degree $n-1$. We want to find the general rule for these functions. We write them down for the first values $n = 1, 2, 3\ldots$, and then derive a recurrence formula for calculating the higher functions. We find
\Weq{}{5}{\begin{aligned}
A_1(x) &= x & B_1(x) &= 1\\
A_2(x) &= x^2 - 2, & B_2(x) &= x\\
A_3(x) &= x^3 - 3x, & B_3(x) &= x^2 - 1.
\end{aligned}}

But by familiar formulas we have
\[\begin{aligned}
\cos(n+1)\varphi + \cos(n-1)\varphi &= 2\cos\varphi\cos n\varphi\\
\sin(n+1)\varphi + \sin(n-1)\varphi &= 2\cos\varphi\sin n\varphi,
\end{aligned}\]
from which the recurrence formulas for $A_n$ and $B_n$ follow:
\Weq{e-1-137-6}{6}{\begin{aligned}
A_{n+1}(x) &= x A_n(x) - A_{n-1}(x),\\
B_{n+1}(x) &= x B_n(x) - B_{n-1}(x).
\end{aligned}}

From these we can calculate $A_n$, $B_n$ for any $n$ once we know these functions for $n = 1$ and $n = 2$. In this way we find
\[\Folio{1}{434}\begin{gathered}
A_4(x) = x^4 - 4x^2 + 2\\
A_5(x) = x^5 - 5x^3 + 5x\\
A_6(x) = x^6 - 6x^4 + 9x^2 - 2
\end{gathered}\]
and
\[\begin{gathered}
B_4(x) = x^3 - 2x\\
B_5(x) = x^4 - 3x^2 + 1\\
B_6(x) = x^5 - 4x^3 + 3x,
\end{gathered}\]
and we can go on. By induction we arrive at the following general rule:
\Weq{e-1-137-7}{7}{A_n(x) = \sum\limits^{\nu}(-1)^\nu \dfrac{n}{n-\nu} B_\nu^{(n-\nu)} x^{n-2\nu}, \quad 0 \leqq \nu \leqq \dfrac{n}{2},}
and
\Weq{e-1-137-8}{8}{B_n(x) = \sum\limits^{\nu}(-1)^\nu B_\nu^{(n-\nu-1)} x^{n-2\nu-1}, \quad 0 \leqq \nu \leqq \dfrac{n-1}{2},}
where the sums begin at $\nu=0$ and are to be continued as long as the exponents of $x$ do not become negative.

Since these formulas prove correct in the first cases, to prove them in general we need only show that they satisfy formulas \Go{\Here-e-1-137-6}{(6)}. For this purpose we form
\[A_{n-1}(x) = \sum\limits^{\nu}(-1)^\nu \dfrac{n-1}{n-\nu-1} B_\nu^{(n-\nu-1)} x^{n-2\nu-1},\]
and if we put $\nu-1$ in place of $\nu$, it follows that
\Weq{e-1-137-9}{9}{\begin{gathered} A_{n-1}(x) = -\sum\limits^{\nu}(-1)^\nu \dfrac{n-1}{n-\nu} B_{\nu-1}^{(n-\nu)} x^{n-2\nu+1}, \\ 1 \leqq \nu \leqq \dfrac{n+1}{2}. \end{gathered}}

If we take $B_{-1}^{(n)} = 0$, we can let $\nu$ start at 0 here too.

The values $\nu$ takes in formula \Go{\Here-e-1-137-7}{(7)} then differ from those in formula \Go{\Here-e-1-137-9}{(9)} only when $n$ is odd, because then the value $\nu = (n+1):2$ occurs in \Go{\Here-e-1-137-9}{(9)} but not in \Go{\Here-e-1-137-7}{(7)}. We can, however, add this value in \Go{\Here-e-1-137-7}{(7)} if we take
\[B_{\frac{n+1}{2}}^{\left(\frac{n-1}{2}\right)} = 0.\]
Then we get
\Weq{e-1-137-10}{10}{\Folio{1}{435}\begin{gathered} x A_n(x) - A_{n-1}(x) \\ = \sum\limits^{\nu}(-1)^\nu x^{n-2\nu+1} \dfrac{n B_\nu^{(n-\nu)} + (n-1) B_{\nu-1}^{(n-\nu)}}{n-\nu}, \quad 0 \leqq \nu \leqq \dfrac{n+1}{2}. \end{gathered}}

But as we can easily see from the expressions for the binomial coefficients (\Go{\Here-s-1-8}{\S~8}),
\[\dfrac{n B_\nu^{(n-\nu)} + (n-1) B_{\nu-1}^{(n-\nu)}}{n-\nu} = \dfrac{n+1}{n-\nu+1} B_\nu^{(n-\nu+1)},\]
even in the two limiting cases $\nu=0$, $\nu=(n+1):2$. Thus \Go{\Here-e-1-137-10}{(10)} agrees with what we get from the right side of \Go{\Here-e-1-137-7}{(7)} by replacing $n$ with $n+1$.

In just the same way, formula \Go{\Here-e-1-137-8}{(8)} gives
\[x B_n(x) - B_{n-1}(x) = \sum\limits^{\nu}(-1)^\nu x^{n-2\nu}\left(B_\nu^{(n-\nu-1)} + B_{\nu-1}^{(n-\nu-1)}\right),\]
and since
\[B_\nu^{(n-\nu-1)} + B_{\nu-1}^{(n-\nu-1)} = B_\nu^{(n-\nu)},\]
this proves \Go{\Here-e-1-137-8}{(8)} in general as well.

For clarity we write out the formulas a little more fully:
\Weq{e-1-137-11}{11}{A_n(x) = x^n - n x^{n-2} + \dfrac{n(n-3)}{1\cdot 2} x^{n-4} - \dfrac{n(n-4)(n-5)}{1\cdot 2\cdot 3} x^{n-6} + \cdots}
and
\Weq{}{12}{B_n(x) = x^{n-1} - (n-2) x^{n-3} + \dfrac{(n-3)(n-4)}{1\cdot 2} x^{n-5} - \dfrac{(n-4)(n-5)(n-6)}{1\cdot 2\cdot 3} x^{n-7} + \cdots.}

If we take $\cos n\varphi$ and $\sin n\varphi$ as given, then the equation of the $n^{\text{th}}$ degree
\Weq{e-1-137-13}{13}{2 \cos n\varphi = A_n(x)}
serves to determine the unknown $x = 2\cos\varphi$. The meaning of the $n$ roots of this equation follows from the fact that the cosine does not change when the angle increases by a multiple of $2\pi$. Thus every value
\Weq{e-1-137-14}{14}{x = 2\cos\left(\varphi + \dfrac{2\nu\pi}{n}\right),}
satisfies equation \Go{\Here-e-1-137-13}{(13)}, where $\nu$ denotes any positive or negative integer. But we get all the distinct values of \Go{\Here-e-1-137-14}{(14)} if we let $\nu$ run through a complete system of residues modulo $n$, say $\nu = 0, 1, 2 \ldots n-1$, and we
\NFolio{1}{436}can also easily see that these $n$ values are all distinct, except in the special case in which $\varphi$ is a multiple of $\frac{\pi}{n}$\Sic{1x99}. For two cosines are equal only if the sum or the difference of the angles is a multiple of $2\pi$.

The equation
\Weq{}{15}{\sin n\varphi = \sin\varphi\, B_n(x),}
when $B_n(x)$ is not zero, determines $\sin\varphi$ uniquely from $x$.

If we look for the term independent of $x$ in equation \Go{\Here-e-1-137-13}{(13)}, then using \Go{\Here-e-1-137-6}{(6)} we find, for even $n$,
\[2(-1)^{\frac{n}{2}} - 2\cos n\varphi,\]
and for odd $n$,
\[-2\cos n\varphi.\]
If we equate this to the product of the roots with a positive or negative sign, we get for even $n$
\Weq{}{16}{2^{n-1} \prod\limits^{\nu} \cos\left(\varphi + \dfrac{2\nu\pi}{n}\right) = (-1)^{\frac{n}{2}} - \cos n\varphi,}
and for odd $n$
\Weq{e-1-137-17}{17}{2^{n-1} \prod\limits^{\nu} \cos\left(\varphi + \dfrac{2\nu\pi}{n}\right) = \cos n\varphi.}
Since the functions on the right and left are continuous in $\varphi$, these formulas still hold in the case excluded at first, where $\varphi$ is a multiple of $\frac{\pi}{n}$\Sic{1x100}.

Here under the product sign we can put $\nu m$ in place of $\nu$ if $m$ is any number relatively prime to $n$, since $\nu m$ then runs through a complete system of residues modulo $n$ along with $\nu$. If we separate off the value $\nu=0$ and then let $\nu$ run through both the positive and the negative numbers whose absolute value is less than $n:2$, we get from \Go{\Here-e-1-137-17}{(17)} the formula valid for every odd $n$:
\Weq{e-1-137-18}{18}{2^{n-1} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\left(\varphi + \dfrac{2\nu m\pi}{n}\right) \cos\left(\varphi - \dfrac{2\nu m\pi}{n}\right) = \dfrac{\cos n\varphi}{\cos\varphi}.}

If we set $\varphi = 0$ here and take the square root, we get
\Weq{}{19}{\Folio{1}{437}2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{2\nu m\pi}{n} = \pm 1,}
where for the time being the sign is still undetermined.

But if we let $\varphi$ tend to $\pi:2$ in \Go{\Here-e-1-137-18}{(18)}, the right side, which takes the indeterminate form $0:0$, has the limiting value $(-1)^{\frac{n-1}{2}} n$, and we again get, now for every odd $n$, the formula that we derived in \Go{\Here-s-1-135}{\S~135}\Sic{1x101} for a prime $n$:
\Weq{e-1-137-20}{20}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \sin\frac{2\nu m\pi}{n} = \pm \sqrt{n}.}
For $m=1$ the positive sign is to be taken.

The function $B_n$, which in $x$ is of the $(n-1)^{\text{th}}$ degree, vanishes when $n\varphi$, but not $\varphi$, is a multiple of $\pi$, hence for
\Weq{e-1-137-21}{21}{x = 2\cos\frac{h\pi}{n},}
where $h$ is an integer not divisible by $n$. Suppose first that $n$ is even. Then we get all the \emph{distinct} values included in \Go{\Here-e-1-137-21}{(21)} if we set $m$ equal to any number relatively prime to $n$ and take
\Weq{e-1-137-22}{22}{h = m,\ 2m,\ 3m \ldots (n-1)m;}
for we can have
\[\cos\frac{h\pi}{n} = \cos\frac{h'\pi}{n}\]
only if either $h+h'$ or $h-h'$ is a multiple of $2n$, which cannot happen if $h$ and $h'$ are both taken from sequence \Go{\Here-e-1-137-22}{(22)}.

One of the values \Go{\Here-e-1-137-21}{(21)}, the one corresponding to $h = nm:2$, is zero, and the others are opposite in pairs. This gives for \emph{even} $n$
\Weq{}{23}{B_n(x) = x \prod\limits_{1,\,\frac{n}{2}-1}^{\nu} \left(x^2 - 4\cos^2\frac{\nu m\pi}{n}\right).}

If $n$ is odd, then $B_n(x)$ depends only on $x^2$; so the values \Go{\Here-e-1-137-21}{(21)} are equal and opposite in pairs (for $h$ and $h+n$). If, once again assuming $m$ relatively prime to $n$, we take
\NFolio{1}{438}\[h = 2m,\ 4m,\ 6m,\ \ldots (n-1)m,\]
no two of the values we get from \Go{\Here-e-1-137-21}{(21)} are equal or opposite, and we get all the distinct values of $x^2$.

Thus for \emph{odd} $n$ we have
\Weq{}{24}{B_n(x) = \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(x^2 - 4\cos^2\frac{2\nu m\pi}{n}\right).}

If in this formula we set
\[x = 2\cos\varphi,\quad x^2 = 4(1-\sin^2\varphi),\quad \cos^2\frac{2\nu m\pi}{n} = 1 - \sin^2\frac{2\nu m\pi}{n},\]
we can write it in this form:
\Weq{e-1-137-25}{25}{\frac{\sin n\varphi}{\sin\varphi} = (-1)^{\frac{n-1}{2}} 2^{n-1} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(\sin^2\varphi - \sin^2\frac{2\nu m\pi}{n}\right),}
from which formula \Go{\Here-e-1-137-20}{(20)} follows again for $\varphi=0$.

Since for odd $n$ the quantity $\cos n\varphi$ vanishes when
\[\cos\varphi = \pm \sin\frac{2\nu m\pi}{n},\]
we have also found how the function $A_n(x)$ decomposes into factors in this case. For \emph{odd} $n$ we have
\Weq{}{26}{A_n(x) = x \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left(x^2 - 4\sin^2\frac{2\nu m\pi}{n}\right).}

Thus the quantities
\Weq{}{27}{\alpha = \sin^2\frac{2\nu m\pi}{n}}
are the roots of an algebraic equation of degree $(n-1):2$
\[\Phi_n(x) = 0,\]
and we get the function $\Phi_n(x)$ if in place of the variable $x^2$ in the function $A_n(x):x$ we put a new variable $4x$ and divide by $2^{n-1}$. Thus [formula \Go{\Here-e-1-137-11}{(11)}]
\Weq{}{28}{\Phi_n(x) = \prod\limits^{\alpha}(x-\alpha) = x^{\frac{n-1}{2}} - \frac{n}{4} x^{\frac{n-3}{2}} + \frac{n(n-3)}{1\cdot 2}\,\frac{1}{16}\, x^{\frac{n-5}{2}} - \cdots,}
and for \Go{\Here-e-1-137-25}{(25)} we can write
\Weq{e-1-137-29}{29}{\frac{\sin n\varphi}{\sin\varphi} = (-1)^{\frac{n-1}{2}} 2^{n-1} \prod\limits^{\alpha}(\sin^2\varphi - \alpha).}

\NextFolio{1}{439}\WSec{1}{138}{Determination of signs. Quadratic residues.}{Determination of signs. Quadratic residues.}
In the preceding section we derived two formulas in which the signs still had to be determined, namely
\Weq{e-1-138-1}{1}{2^{\frac{n-1}{2}} \prod\limits^{\nu} \cos\frac{2\nu m\pi}{n} = \pm 1,}
\Weq{e-1-138-2}{2}{\Tight 2^{\frac{n-1}{2}} \prod\limits^{\nu} \sin\frac{2\nu m\pi}{n} = \pm \sqrt{n},}
where $m$ is relatively prime to the odd number $n$ and $\nu$ runs through the sequence of numbers
\Weq{}{$\nu$}{1,\ 2,\ \cdots\ \frac{n-1}{2}.}
We shall keep the notation $\nu$ here for the numbers in this sequence.

When any integer is divided by $n$, it leaves as remainder one of the numbers $\nu$, or $0$, or $n-\nu$. Instead of $n-\nu$ we may choose $-\nu$ if we allow negative remainders as well; and so, if we set aside the numbers divisible by $n$, we are left with one of the numbers $\pm\nu$ as the residue. We call this the \emph{least absolute residue} (to distinguish it from the least residue in the ordinary sense, which is taken from the numbers $1, 2, \ldots n-1$).

Now let $m$ be a number coprime to $n$. We consider the sequence of numbers
\Weq{}{$m\nu$}{m,\ 2m,\ 3m \cdots \frac{n-1}{2}\, m}
and find the least absolute residue $\varrho$ of each:
\Weq{}{$\varrho$}{\pm \nu_1,\ \pm \nu_2,\ \pm \nu_3 \cdots \pm \nu_{\frac{1}{2}(n-1)}.}
Among these numbers $\varrho$ no two are equal and no two are opposite; for if the sum or difference of two numbers $(\varrho)$, that is, $\varrho+\varrho'$ or $\varrho-\varrho'$, were zero, then for two distinct numbers $\nu, \nu'$ from $(\nu)$ the expression
\[m(\nu \pm \nu')\]
would have to be divisible by $n$. So $\nu \pm \nu'$ would also have to be divisible by $n$, which is impossible, since each of the numbers $\nu, \nu'$ is less than $n:2$.

\NFolio{1}{440}\emph{Thus the collection of numbers $(\varrho)$ agrees with the collection of numbers $(\nu)$ apart from the signs and the order.}

In formulas \Go{\Here-e-1-138-1}{(1)} and \Go{\Here-e-1-138-2}{(2)}, however, we can replace $\nu m$ by $\varrho$ because sine and cosine are periodic. And since $\cos(-\varphi) = \cos\varphi$, in formula \Go{\Here-e-1-138-1}{(1)} we can also replace $m\nu$ by $\nu$; that is, the sign does not depend on $m$. To determine it, we note that the cosine of an angle in the first quadrant is positive and in the second quadrant negative. Thus the sign in \Go{\Here-e-1-138-1}{(1)} is positive or negative according as an even or an odd number of the angles
\[\frac{2\nu\pi}{n}\]
lie in the second quadrant, or according as an even or an odd number of integers $\nu$ lie between $\dfrac{n}{4}$ and $\dfrac{n}{2}$.

If $x$ is any number that is not an integer, we denote by $E(x)$ the greatest integer less than $x$, so that $x$ lies between $E(x)$ and $E(x)+1$. The number of integers between two numbers $x$ and $y$ is then $E(y) - E(x)$, and so we have to see whether
\[E\left(\frac{n}{2}\right) - E\left(\frac{n}{4}\right)\]
is even or odd. We have to distinguish four cases, as the following table shows, with $k$ a nonnegative integer:
\[\begin{array}{lll}
n = 8k+1, & E\left(\dfrac{n}{2}\right) = 4k, & E\left(\dfrac{n}{4}\right) = 2k, \\[2ex]
n = 8k+3, & E\left(\dfrac{n}{2}\right) = 4k+1, & E\left(\dfrac{n}{4}\right) = 2k, \\[2ex]
n = 8k+5, & E\left(\dfrac{n}{2}\right) = 4k+2, & E\left(\dfrac{n}{4}\right) = 2k+1, \\[2ex]
n = 8k+7, & E\left(\dfrac{n}{2}\right) = 4k+3, & E\left(\dfrac{n}{4}\right) = 2k+1.
\end{array}\]

Thus in \Go{\Here-e-1-138-1}{(1)} we take the positive sign if $n$ is of the form $8k+1$ or $8k+7$, and the negative sign if $n$ is of the form $8k+3$ or $8k+5$. In the first two cases
\NFolio{1}{441}$\dfrac{n^2-1}{8}$ is even, and in the last two it is odd, so we get the exact form of formula \Go{\Here-e-1-138-1}{(1)}:
\Weq{e-1-138-3}{3}{2^{\frac{n-1}{2}} \prod\limits^{\nu} \cos \frac{2\nu m \pi}{n} = (-1)^{\frac{n^2-1}{8}}.}

In formula \Go{\Here-e-1-138-2}{(2)} the sign depends on $m$; it is positive or negative according as there are an even or an odd number of negative numbers among the $(\varrho)$.

Now, to show in the notation how the sign depends on $m$ and $n$, we write \Go{\Here-e-1-138-2}{(2)} as
\Weq{e-1-138-4}{4}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \sin \frac{2\nu m \pi}{n} = \left(\frac{m}{n}\right)\sqrt{n},}
where
\[\left(\frac{m}{n}\right) = \pm 1.\]

The symbol $\left(\dfrac{m}{n}\right)$ was introduced into number theory from another direction and in a more restricted form by Legendre, and was generalized by Jacobi. We shall call it the \emph{Legendre symbol}. Its significance for number theory will become clear in a moment; first we have the theorem:

1. \emph{The symbol} $\left(\dfrac{m}{n}\right)$ \emph{is equal to} $+1$ \emph{or equal to} $-1$\emph{, according as the number of negatives among the least absolute residues of} $m\nu$ \emph{is even or odd.}

For $m = 1$ the positive sign holds in formula \Go{\Here-e-1-138-2}{(2)}, as we have already seen; thus we have, as formula \Go{\Here-e-1-138-4}{(4)} also shows directly,
\[2.\quad \left(\frac{1}{n}\right) = +1.\]

If we change $m$ to $-m$, the sign of every factor in the product on the left-hand side of \Go{\Here-e-1-138-4}{(4)} changes. Since there are $\dfrac{n-1}{2}$ factors, we get
\[3.\quad \left(\frac{-m}{n}\right) = (-1)^{\frac{n-1}{2}} \left(\frac{m}{n}\right)\]
\emph{and for} $m = 1$
\NFolio{1}{442}\[4.\quad \left(\frac{-1}{n}\right) = (-1)^{\frac{n-1}{2}}.\]

If we put $2m$ in place of $m$ and use the formula
\[\sin \frac{4\nu m \pi}{n} = 2 \sin \frac{2\nu m \pi}{n} \cos \frac{2\nu m \pi}{n},\]
it follows from \Go{\Here-e-1-138-3}{(3)} that
\[5.\quad \left(\frac{2m}{n}\right) = (-1)^{\frac{n^2-1}{8}} \left(\frac{m}{n}\right),\]
\emph{and for} $m = 1$ that
\[6.\quad \left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}.\]

If we change $m$ by a multiple of $n$, all the factors in the product \Go{\Here-e-1-138-4}{(4)} remain unchanged, and it follows that:

7. \emph{We have}
\[\left(\frac{m}{n}\right) = \left(\frac{m'}{n}\right),\]
\emph{if} $m \equiv m'$ \emph{(mod} $n$\emph{).}

We now assume that not only $n$ but also $m$ is odd and positive, and use formula \Go{\Here-e-1-137-29}{(29) of \S~137}, replacing $n$ in it by $m$:
\Weq{e-1-138-5}{5}{\frac{\sin m \varphi}{\sin \varphi} = (-1)^{\frac{m-1}{2}} 2^{m-1} \prod\limits^{\beta} (\sin^2 \varphi - \beta),}
where $\beta$ runs through all the roots of the equation $\Phi_m(x) = 0$, which are given by
\Weq{}{6}{\beta = \sin^2 \frac{2\mu\pi}{m}.}
Now if $m'$ is a number coprime to $n$, then
\Weq{}{7}{\alpha = \sin^2 \frac{2\nu m' \pi}{n}}
runs through all the roots of the equation $\Phi_n(x) = 0$, and if in \Go{\Here-e-1-138-5}{(5)} we put
\Weq{}{8}{\varphi = \frac{2\nu m' \pi}{n}}
and take the product over all $\nu$, it follows that
\Weq{e-1-138-9}{9}{\frac{\prod\limits^{\nu} \sin \dfrac{2\nu m m' \pi}{n}}{\prod\limits^{\nu} \sin \dfrac{2\nu m' \pi}{n}} = (-1)^{\frac{(m-1)(n-1)}{4}} 2^{\frac{(m-1)(n-1)}{2}} \prod\limits^{\alpha}\prod\limits^{\beta} (\alpha - \beta).}

\NFolio{1}{443}But the right-hand side of this formula does not depend on $m'$ at all. The left-hand side therefore has the same value as if $m' = 1$, and if we substitute the values from \Go{\Here-e-1-138-4}{(4)} for the products, it follows that
\[\left(\frac{mm'}{n}\right) : \left(\frac{m'}{n}\right) = \left(\frac{m}{n}\right) : \left(\frac{1}{n}\right),\]
or
\[8.\quad \left(\frac{mm'}{n}\right) = \left(\frac{m}{n}\right)\left(\frac{m'}{n}\right).\]

Here we assumed at first that $m$ and $m'$ were positive and odd. But by theorems 3 and 5, theorem 8 still holds even if $m$ or $m'$ is negative or even, provided only that $m$ and $m'$ are relatively prime to $n$.

If we again take $m$ to be odd and positive, it now follows from \Go{\Here-e-1-138-4}{(4)} and \Go{\Here-e-1-138-9}{(9)} that
\Weq{}{10}{\left(\frac{m}{n}\right) = (-1)^{\frac{(m-1)(n-1)}{4}} 2^{\frac{(m-1)(n-1)}{2}} \prod\limits^{\alpha}\prod\limits^{\beta} (\alpha - \beta).}

If we interchange $m$ and $n$ here, every factor in the double product on the right-hand side changes sign; everything else remains unchanged. But the number of these factors is
\[\frac{n-1}{2} \cdot \frac{m-1}{2},\]
and from this it follows that
\[9.\quad \left(\frac{m}{n}\right) = (-1)^{\frac{(m-1)(n-1)}{4}} \left(\frac{n}{m}\right),\]
\emph{or} $\left(\dfrac{m}{n}\right)$ \emph{is equal to} $\left(\dfrac{n}{m}\right)$ \emph{if at least one of the two odd numbers} $m, n$ \emph{is of the form} $4k+1$, and $\left(\dfrac{m}{n}\right)$ \emph{is the opposite of} $\left(\dfrac{n}{m}\right)$ \emph{if both numbers are of the form} $4k+3$\emph{.}

This famous theorem is known as the \emph{law of reciprocity}. The proof given here is due to Eisenstein. With its help, and using theorems 5 and 6, we can find the value of the symbol $\left(\dfrac{m}{n}\right)$ very quickly by
\NFolio{1}{444}proceeding as if we were finding the greatest common divisor of $m$ and $n$.

From theorems 8 and 9 we get one last theorem, which holds when $n$ and $n'$ are two positive odd numbers coprime to $m$:
\[10.\quad \left(\frac{m}{n}\right)\left(\frac{m}{n'}\right) = \left(\frac{m}{nn'}\right).\]

When $m$ is odd and positive, we see that it holds by using the congruence
\Weq{}{7}{(n-1)(n'-1) = (nn'-1) - (n-1) - (n'-1) \equiv 0 \pmod{4},}
and applying formula 9 and then formula 8 to both sides of theorem 10. When $m$ is even or negative, it follows from theorems 4 and 6.

By these theorems we can reduce $\left(\dfrac{m}{n}\right)$ to a product of values $\left(\dfrac{q}{p}\right)$, where $p, q$ are prime numbers. But it is easier to compute $\left(\dfrac{m}{n}\right)$ by theorem 9 without this decomposition.

We now want to learn another meaning of the symbol $\left(\dfrac{m}{p}\right)$, in the case where $p$ is an odd prime. It was in this sense that Legendre originally introduced the symbol.

If we square all integers $x$ not divisible by $p$ and find the remainders on division by $p$, we get only $\dfrac{p-1}{2}$ distinct residues in all; for first, the squares of congruent numbers give the same remainders, and second, the squares of opposite numbers give the same remainders too. So we are sure to get all the residues if we square the $\dfrac{p-1}{2}$ numbers $\nu$
\[(\nu)\qquad 1,\ 2,\ 3\cdots\frac{p-1}{2}.\]
On the other hand, the squares of these numbers $\nu$ give residues that are all distinct; for if $\nu$ and $\nu'$ are two different ones among them,
\[\nu^2 - \nu'^2 = (\nu - \nu')(\nu + \nu')\]
can never
\NFolio{1}{445}be divisible by $p$, because $\nu - \nu'$ and $\nu + \nu'$ are both less than $p$. Thus of the numbers
\Weq{}{$s$}{1, 2, 3 \ldots p - 1,}
half occur among the residues of $x^2$ and half do not. The former numbers and all those congruent to them modulo $p$ are called the \Example{131}\emph{quadratic residues of $p$}, and the others the \emph{quadratic nonresidues of $p$}.

Now if $m$ is a quadratic residue, the congruence
\[x^2 \equiv m \pmod{p}\]
can be satisfied, and by theorems 7 and 8 we have
\[\left(\frac{m}{p}\right) = \left(\frac{x^2}{p}\right) = \left(\frac{x}{p}\right)^2 = +1.\]

Thus $\left(\dfrac{m}{p}\right) = +1$ if $m$ is a quadratic residue of $p$.

But \Go{\Here-s-1-135}{\S~135}, 1 states the theorem that, if we give $m$ in turn the values $1, 2, \ldots p-1$, $\left(\dfrac{m}{p}\right)$ has the positive sign just as often as the negative sign. We see from this that the negative sign holds when $m$ is a quadratic nonresidue, so it follows that:

11. \emph{If $p$ is an odd prime and $m$ is not divisible by $p$, then $\left(\dfrac{m}{p}\right) = +1$ or $= -1$, according as $m$ is a quadratic residue or a quadratic nonresidue of $p$.}

This contains all the principal theorems about quadratic residues, for example the theorem:

The product of two quadratic residues or of two nonresidues is a residue; the product of a residue and a nonresidue is a nonresidue.

\UnitStart{c-1-13}{1}{Chapter 13. Galois theory.}{Volume I, Chapter 13}
\NextFolio{1}{447}\BookHead{Third Book.}{Algebraic quantities.}
\NextFolio{1}{449}\ChapterHead{Thirteenth Chapter.}{Galois theory.}
\WSec{1}{139}{The concept of a field.}{The concept of a field.}
A system of numbers is called a \emph{number field} if it is so complete and closed in itself that the four fundamental operations of arithmetic (the four species), \emph{addition}, \emph{subtraction}, \emph{multiplication}, and \emph{division}, when performed with any numbers of the system, except for division by zero, always lead to numbers belonging to the same system. This concept, which gives us a natural way to classify the kinds of numbers, was introduced by Dedekind (Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 2nd ed., 1871, \S~159). It is of the greatest importance for algebra, and it matters that it should have a distinctive and expressive name. The word \emph{Zahlkörper} (number field) was formed by Dedekind on the model of many analogous expressions in which the word Körper (corpus, corps) likewise means a collection of things that belong together and have a certain completeness.

The concept of a number field can be extended and applied to all quantities with which we can calculate by the rules of the four species, and in particular to rational functions of any variables.

We therefore call a system of functions of one or more variables a function field if in that system we can carry out calculations with the four species without restriction and always arrive at a definite function of the same system (always excepting division by zero). The variables
\NFolio{1}{450}may be entirely independent of one another; but we do not rule out the case in which certain relations between them are laid down that have to be taken into account in calculating.

A function belonging to a function field counts as zero only if it vanishes identically, that is, for all values of the variables under consideration.

Since for the time being we do not want to restrict our inquiry, we shall now simply speak of \Example{86}\emph{fields} and call the objects we calculate with, which may be numbers or functions, \emph{quantities} or, again, the \emph{elements} of the field\footnote{Cf. the author's paper: ``Die allgemeinen Grundlagen der Galois'schen Gleichungstheorie.'' Mathematische Annalen, vol.~43.}.

A \emph{field}, then, is a system of quantities complete enough for us to add, subtract, multiply, and divide the quantities in it.

If all the quantities of a field are contained in a second field, the first is called a \emph{divisor} of the second.

If $\Omega$ is a divisor of $\Omega'$, we shall also say that $\Omega'$ \emph{is a field over} $\Omega$.

Strictly speaking, the single number ``zero'' forms a field by itself. But for brevity we shall exclude it once and for all.

The most obvious example of a field, then, is the \emph{set of all rational numbers}.

This field is a divisor of every other field, for every field contains at least one nonzero quantity $\omega$, and hence also the quotient $\omega:\omega=1$, that is, the number 1. It therefore contains all the integers too, since all integers arise by adding and subtracting ones; and from the integers we can in turn derive all fractions by division.

Other examples of number fields are the set of all complex numbers of the form $x+yi$, where $i=\sqrt{-1}$ and $x$ and $y$ range over all rational numbers; and further, the set of all (rational and irrational) \emph{real numbers}, or the set of all complex numbers $x+yi$ without restriction.

As an example of a function field we may take the set of all integral and fractional rational functions of one variable
\NFolio{1}{451}(including the constants). We may restrict the constant coefficients to any number field, say that of the rational numbers, or leave them entirely unrestricted.

We do not want to pile up any more examples here, since a close study of particular kinds of fields will be one of our main tasks later on.

\WSec{1}{140}{\Example{5}Adjunction.}{Adjunction.}
Take a field of quantities of any kind and denote it by $\Omega$. If we add any quantity $\alpha$ that is not contained in it, we get a new system of quantities
\[\Omega,\ \alpha,\]
but this will not be a field. To make it into a field, we have to add all the quantities that can be derived by combining $\alpha$ with the numbers of $\Omega$ by the fundamental operations of arithmetic. We thus get an enlarged field $\Omega'$ that contains both $\alpha$ and $\Omega$ and is completely determined by $\alpha$ and $\Omega$. We shall call it the field $\Omega, \alpha$.

Adding a new quantity $\alpha$ to a field $\Omega$ in this way is called \emph{adjoining} it, and we say that the field $\Omega'$ is formed from $\Omega$ by \emph{adjunction of} $\alpha$.

To $\Omega'$ we can in turn adjoin a quantity $\alpha'$ and get a third field $\Omega''$, which then contains $\Omega$, $\alpha$, and $\alpha'$, and so on. But we can also adjoin two or more numbers to $\Omega$ at once, and get the same field $\Omega''$ by adjoining $\alpha$ and $\alpha'$ to $\Omega$ at the same time. We can also adjoin one field to another and get a field that contains the numbers of both. In the example above, adjoining the field $\Omega, \alpha'$ to the field $\Omega' = \Omega, \alpha$ would again give the same field $\Omega''$.

Adjoining a part of a field to the field itself gives no new field.

For example, if to the field of rational numbers, which we may denote by $\mathfrak{R}$, we adjoin the number $i=\sqrt{-1}$,
\NFolio{1}{452}we get the field of complex numbers $x+yi$, with $x, y$ rational, which we shall call $\mathfrak{J}$. By adjoining a variable $u$ to the field $\mathfrak{R}$ we get the field consisting of all integral and fractional rational functions of $u$ with rational coefficients, and by adjoining $u$ and $i$ to $\mathfrak{R}$ we get the field of rational functions of $u$ whose coefficients are numbers in $\mathfrak{J}$, and so on.

One last remark: a \emph{field} of quantities is also often called a \Example{132}\emph{domain of rationality}, following Kronecker's example. It is sometimes useful to use the expression domain of rationality for a field when we want to say that, for a particular problem, the quantities of this field are to be treated as known or rational.

\WSec{1}{141}{Functions in a field.}{Functions in a field.}
We often have occasion to consider integral rational functions of one variable $x$
\Weq{e-1-141-1}{1}{f(x) = a_0 x^m + a_1 x^{m-1} + \cdots + a_{m-1} x + a_m}
whose coefficients belong to a particular field $\Omega$. We shall call them \emph{functions contained in $\Omega$}, or simply \emph{functions in $\Omega$}. They are not to be confused with functions that might \emph{belong to} the field $\Omega$ if $\Omega$ is a function field.

In the third chapter we saw that, when the coefficients $a_0, a_1 \ldots a_m$ have definite numerical values, there are $m$ roots $\alpha_1, \alpha_2 \ldots \alpha_m$ of $f(x)$ that likewise have definite numerical values, but some of them coincide if the discriminant $\Delta(a)$ of function \Go{\Here-e-1-141-1}{(1)} vanishes. If the coefficients $a$ of $f(x)$ are independent variables, then for each definite set of values of the $a$ there is a definite set of values of the $\alpha$, and the $\alpha$ vary continuously with the $a$ (\Go{\Here-s-1-40}{\S~40}). Thus, as long as we confine the variation of the $a$ to a sufficiently small region containing no values for which the discriminant $\Delta(a)$ vanishes, the $m$ quantities $\alpha$, as functions of the $a$, are completely determined and distinguished from one another if the value of each is given for some definite set of values of the $a$.

\NFolio{1}{453}If the $a$ are not independent variables but are themselves functions of other variables, all this remains true as long as the $a$ vary continuously.

We can therefore speak in all these cases of the $m$ roots of an equation of the $m^{\text{th}}$ degree, taking them as numbers or as algebraic functions of the equation's coefficients.

Now if $\Omega$ is an arbitrary field and $f(x)$ is a function in $\Omega$, there are two possibilities.

The function $f(x)$ either can or cannot be factored into factors of lower degree whose coefficients belong to the field $\Omega$. In the first case the function $f(x)$ is called \emph{reducible}, and in the second \emph{irreducible}, in $\Omega$. Sometimes, when the field $\Omega$ can be taken as known and fixed, for example when it is the field of rational numbers, we simply speak of reducible or irreducible functions without expressly adding ``in the field $\Omega$''. But just how important it is to specify exactly the field to which reducibility refers, or which we take as our domain of rationality, can be seen from the following remarks.

A linear function is of course irreducible in every field. If we multiply several functions of the form \Go{\Here-e-1-141-1}{(1)} together, we get a function of the same form, but this is of course reducible, since it can be split back into the factors that produced it.

A function $f(x)$ that is irreducible in $\Omega$ can become reducible in an enlarged field $\Omega'$ formed from $\Omega$ by some adjunction. Thus every function $f(x)$ becomes reducible in the field $\Omega'$ formed from $\Omega$ by adjoining a root $\alpha$ of $f(x) = 0$, for a linear factor $x - \alpha$ can be taken out of $f(x)$. In the field consisting of \emph{all} numbers, every function with numerical coefficients is reducible.

I. \emph{An irreducible function $f(x)$ cannot have a common divisor with another function $F(x)$ whose coefficients belong to the same field unless $F(x)$ is divisible by $f(x)$.}

\NFolio{1}{454}This theorem, which will serve us very well later on, is almost self-evident; for the greatest common divisor of two functions $F(x)$ and $f(x)$ can be found by rational calculation and is therefore contained in $\Omega$. Now since $f(x)$ has no divisor contained in $\Omega$ except itself or a constant (that is, a quantity contained in $\Omega$), this greatest common divisor must be either a constant or $f(x)$ itself.

It follows from this theorem that an irreducible function can never have repeated factors; otherwise it would have a common divisor with its derivative $f'(x)$. So $f'(x)$ would have to be divisible by $f(x)$, which is impossible since the degree of $f'(x)$ is lower than that of $f(x)$.

We can also state theorem I as follows:

II. \emph{If $f(x)$ is irreducible and $F(x)$ vanishes at one root of $f(x) = 0$, it also vanishes at all the other roots of $f(x) = 0$.}

In particular, we can conclude from this:

III. \emph{If $F(x)$ is of lower degree than the irreducible function $f(x)$ and vanishes at one root of $f(x)$, then $F(x)$ must vanish identically, that is, all the coefficients of $F(x)$ must be zero}.

Integral rational functions of several variables, $f(x, y, z \ldots)$, whose coefficients belong to the field $\Omega$, are also called functions in $\Omega$. We also call these \emph{reducible} or \emph{irreducible} functions according as they can or cannot be factored into several factors that are themselves functions in $\Omega$ and actually contain at least some of the variables $x, y, z \ldots$.

But here we must point out a distinction.

Among functions of more than one independent variable, there are some that cannot be factored at all into factors of lower degree that depend rationally on the variables; others that can indeed be factored, but only into factors whose coefficients are not in $\Omega$; and finally, a third kind, functions that can be factored into several functions in $\Omega$. Only this last kind shall we call reducible in $\Omega$. Those of the second kind we call \emph{factorable}
\NFolio{1}{455}functions, and those of the first kind \emph{unfactorable functions}. If, for example, $\Omega$ is the field of rational numbers, then $x^2 - y^2 = (x - y)(x + y)$ is reducible in $\Omega$. The function $x^2 - 2y^2$ can indeed be factored into $x + y\sqrt{2}, x - y\sqrt{2}$, but these factors are not functions in $\Omega$. Finally, the function $x^2 + y^2 + 1$ cannot be factored at all. A function that is irreducible in a field $\Omega$ but is factorable becomes reducible in an enlarged field.

We learned the fundamental theorems about irreducible functions in \Go{\Here-s-1-51}{\S~51}. In that account we did initially, in keeping with the standpoint there, take the field of all numbers as our domain of rationality, in which the distinction between unfactorable and irreducible functions disappears. But we used only the reducibility or irreducibility of a function, and the particular nature of the field $\Omega$ does not come into it. That account therefore contains the proof of the theorem:

IV. \emph{A reducible function in $\Omega$ can be factored into irreducible factors in only one way, if we do not count rational functions that differ only by a constant factor as different}.

\WSec{1}{142}{Algebraic fields.}{Algebraic fields.}
If $\Omega$ is an arbitrary field and $F(x)$ is a function in $\Omega$, then the equation
\Weq{e-1-142-1}{1}{F(x) = 0}
is called an \emph{equation in} $\Omega$. This equation is called reducible or irreducible according as the function $F(x)$ is reducible or irreducible. By adjoining a root $\alpha$ of such an equation to $\Omega$, we get (if $\alpha$ itself does not already belong to $\Omega$) a new field $\Omega'$, which we shall call an \emph{algebraic field} ``\emph{over}'' $\Omega$, or simply, when there can be no doubt about the meaning, an \emph{algebraic field}. For such a field we use the symbol
\[\Omega(\alpha).\]

\NFolio{1}{456}If $\beta, \gamma \ldots$ are roots of other equations in $\Omega$, or other roots of the same equation, then by adjoining $\alpha, \beta, \gamma \ldots$ at once we again get algebraic fields over $\Omega$, which we denote by
\[\Omega(\alpha, \beta, \gamma \ldots).\]
We shall see in a moment that this extension of the concept of an algebraic field is only apparent, so for now we shall stay with the adjunction of \emph{one} quantity $\alpha$, and thus with the study of $\Omega(\alpha)$.

Equation \Go{\Here-e-1-142-1}{(1)}, of which $\alpha$ is a root, may be reducible. But among the irreducible factors of $F(x)$ there is at least one that vanishes at $x = \alpha$; we shall denote it by $f(x)$. This function $f(x)$ is completely determined if we take the coefficient of the highest power of $x$ to be 1, since by the preceding section $x = \alpha$ cannot be a root of two different irreducible equations.

The equation $f(x) = 0$ thus has the form
\Weq{}{2}{x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a_{n-1}x + a_n = 0,}
where $a_1, a_2 \ldots a_n$ are quantities in $\Omega$. If $n$ is the degree of this equation, we also call $n$ the \emph{degree of the field} $\Omega(\alpha)$.

All quantities $\Theta$ of the field $\Omega(\alpha)$ can be derived from $\alpha$ and from numbers in $\Omega$ by addition, subtraction, multiplication, and division. They can therefore be expressed as rational functions of $\alpha$ with coefficients in $\Omega$, or in the form
\Weq{}{3}{\Theta = \dfrac{\chi(\alpha)}{\psi(\alpha)},}
where $\chi(x)$ and $\psi(x)$ are functions in $\Omega$. But since $\psi(\alpha)$ must be nonzero, $\psi(x)$ is not divisible by $f(x)$; and since we have assumed $f(x)$ to be irreducible, $\psi(x)$ is relatively prime to $f(x)$.

Thus by \Go{\Here-s-1-6}{\S~6}, theorem II, we can choose the functions $Q(x)$, $\varphi(x)$ in $\Omega$, with $\varphi(x)$ of degree at most $n - 1$, so that
\Weq{}{4}{Q(x) f(x) + \varphi(x) \psi(x) = \chi(x).}
If we now put $x = \alpha$ here, so that $f(\alpha) = 0$, it follows that
\Weq{}{5}{\dfrac{\chi(\alpha)}{\psi(\alpha)} = \varphi(\alpha).}

\NFolio{1}{457}If we denote the coefficients of $\varphi(x)$, which, as we have seen, are quantities in $\Omega$, by $c_0, c_1 \ldots c_{n-1}$, then every quantity $\Theta$ in $\Omega(\alpha)$ can be expressed in the form
\[\Theta = c_0 + c_1\alpha + c_2\alpha^2 + \cdots + c_{n-1}\alpha^{n-1}.\]

This representation is possible in only \emph{one way}; for if we have at the same time
\Weq{}{6}{\Theta = c_0' + c_1'\alpha + c_2'\alpha^2 + \cdots + c_{n-1}'\alpha^{n-1},}
then the function of the $(n-1)^{\text{th}}$ degree
\[c_0 - c_0' + (c_1 - c_1')x + (c_2 - c_2')x^2 + \cdots + (c_{n-1} - c_{n-1}')x^{n-1}\]
vanishes at $x = \alpha$. But by theorem III of the preceding section, this is possible only if
\[c_0 = c_0', \quad c_1 = c_1', \ldots c_{n-1} = c_{n-1}'.\]

If we take the field $\Omega$ as given, treat its quantities as rational, and take the field $\Omega(\alpha)$ as derived from it, we also call a rational function in $\Omega$ simply a \emph{rational function}, and so we can say:

\emph{The field $\Omega(\alpha)$ consists of all rational functions of $\alpha$.}

\WSec{1}{143}{Simultaneous adjunction of several algebraic quantities.}{Simultaneous adjunction of several algebraic quantities.}
Before looking more closely at the field $\Omega(\alpha)$, we give a general theorem, a very simple one, but with far-reaching consequences.

1. \emph{Let $\Phi_1(x,y,z\ldots)$, $\Phi_2(x,y,z\ldots)$, $\Phi_3(x,y,z\ldots)\ldots$ be integral rational functions of the variables $x,y,z\ldots$ with arbitrary coefficients, not all of which vanish at once in any one of the functions. Then there are infinitely many ways to give the variables rational numerical values such that none of the functions $\Phi_1, \Phi_2, \Phi_3\ldots$ vanishes.}

\NFolio{1}{458}To begin with, the theorem is obvious if the functions $\Phi_1, \Phi_2, \Phi_3\ldots$ depend on only one variable, for then there are only finitely many numerical values of that variable at which any one of these functions vanishes.

Then we can easily see that the theorem holds for functions of $n+1$ variables if we take it as proved for functions of $n$ variables. For if we arrange the functions in powers of the $(n+1)^{\text{th}}$ variable $t$, we can by assumption assign rational values to the other $n$ variables such that in none of the functions do all the coefficients of the powers of $t$ vanish. We then have functions of the single variable $t$ and can assign it a rational value for which none of the functions vanishes. This proves the theorem in general.

Our first task now is to show that we can replace the simultaneous adjunction of \emph{several} algebraic quantities by the adjunction of \emph{a single one}, in other words, that any field $\Omega(\alpha, \beta, \gamma\ldots)$ can be regarded as a field $\Omega(\alpha)$.

Let $\alpha, \beta, \gamma\ldots$ be any number of algebraic quantities, then, and let
\Weq{e-1-143-1}{1}{A(x) = 0, \quad B(x) = 0, \quad C(x) = 0\ldots}
be equations in $\Omega$ with roots $x=\alpha$, $x=\beta$, $x=\gamma\ldots$, in that order. We shall assume that none of these equations has a multiple root, an assumption that does not restrict the generality.

We saw in the preceding section that every quantity of a field $\Omega(\alpha)$ can be expressed as an \emph{integral rational function} in $\Omega$ of $\alpha$. If in this theorem we replace the field $\Omega$ by the field $\Omega(\beta, \gamma\ldots)$, it follows that every number in $\Omega(\alpha, \beta, \gamma\ldots)$ can be expressed as an integral rational function of $\alpha$ with coefficients from $\Omega(\beta, \gamma\ldots)$. If we repeat the same reasoning for the coefficients, we get:

2. \emph{Every quantity of the field $\Omega(\alpha, \beta, \gamma\ldots)$ can be expressed as an integral rational function in $\Omega$ of $\alpha, \beta, \gamma\ldots$.}

\NFolio{1}{459}We form a linear function of $\alpha, \beta, \gamma \ldots$,
\[\xi = x\alpha + y\beta + z\gamma + \cdots,\]
and note that each of the equations \Go{\Here-e-1-143-1}{(1)} has not just one root but several, as many as the degree of the equation. So if $\alpha', \beta', \gamma' \ldots$ is any combination, different from $\alpha, \beta, \gamma \ldots$, formed by taking one root from each of the equations \Go{\Here-e-1-143-1}{(1)}, we put
\[\xi' = x\alpha' + y\beta' + z\gamma' + \ldots\]
and form $\xi'', \xi''' \ldots$ in the same way. The number of quantities $\xi$ so formed, if $a$ is the degree of $A(x)$, $b$ the degree of $B(x)$, $c$ the degree of $C(x)$, and so on, is
\[m = abc \ldots.\]

The differences $\xi - \xi'$, $\xi - \xi''$, $\xi' - \xi'' \ldots$ are linear functions of $x, y, z \ldots$, and none is identically zero, since we have assumed that none of the equations \Go{\Here-e-1-143-1}{(1)} has equal roots. Thus by theorem 1 we can choose \emph{rational numbers} for $x, y, z \ldots$ such that none of these differences vanishes, so that the $m$ values $\xi, \xi', \xi'' \ldots$ are all distinct.

Now any rational function that is symmetric in the roots of each of the equations \Go{\Here-e-1-143-1}{(1)} can be expressed rationally in terms of the coefficients of these equations; that is, it is a number in $\Omega$. This includes the coefficients of the function of the $m^{\text{th}}$ degree in $t$,
\Weq{}{2}{F(t) = (t - \xi)(t - \xi')(t - \xi'') \ldots,}
so $F(t) = 0$ is an equation in $\Omega$ with no equal roots, one of whose roots is $\xi$.

Further, if $\Theta$ is a quantity in $\Omega(\alpha, \beta, \gamma \ldots)$, and hence an integral rational function of $\alpha, \beta, \gamma \ldots$, and if we denote by $\Theta', \Theta'' \ldots$ the quantities we get from this rational function by replacing the variables by $\alpha', \beta', \gamma' \ldots$ or $\alpha'', \beta'', \gamma'' \ldots$, and so on, then
\[F(t) \left( \frac{\Theta}{t - \xi} + \frac{\Theta'}{t - \xi'} + \frac{\Theta''}{t - \xi''} + \cdots \right) = \psi(t),\]
as a symmetric function of the $\alpha$ and of the $\beta \ldots$, is an integral rational function of the $(m-1)^{\text{th}}$ degree in $t$ in $\Omega$. If we put $t = \xi$, it follows that
\Weq{}{3}{\Folio{1}{460}\Theta = \frac{\psi(\xi)}{F'(\xi)},}
so $\Theta$ is contained in $\Omega(\xi)$. Conversely, every quantity in $\Omega(\xi)$ is also contained in $\Omega(\alpha, \beta, \gamma \dots)$, so the two fields are identical, that is,
\[\Omega(\xi) = \Omega(\alpha, \beta, \gamma \dots).\]

This, then, proves our claim.

\WSec{1}{144}{Primitive and imprimitive fields.}{Primitive and imprimitive fields.}
In view of the theorem just proved, we now restrict ourselves to the study of algebraic fields $\Omega(\alpha)$, where $\alpha$ is a root of an equation in $\Omega$. Let this equation, after removing repeated factors, be denoted by
\Weq{}{1}{F(x) = 0}
and have degree $m$. Let its roots be
\Weq{e-1-144-2}{2}{\alpha, \alpha_1, \alpha_2 \dots \alpha_{m-1}.}

It may be that $F(x)$ is reducible in $\Omega$; in that case there will be one and only one \emph{irreducible factor} $f(x)$ of $F(x)$ such that $\alpha$ is a root of the equation
\Weq{e-1-144-3}{3}{f(x) = 0.}
Let the degree of $f(x)$ be $n$, and let the roots of \Go{\Here-e-1-144-3}{(3)}, all of which are among the roots \Go{\Here-e-1-144-2}{(2)}, be
\Weq{e-1-144-4}{4}{\alpha, \alpha_1, \alpha_2 \dots \alpha_{n-1}.}

The degree of the field $\Omega(\alpha)$ is then likewise $n$, by the definition in \Go{\Here-s-1-142}{\S~142}.

Each of the quantities \Go{\Here-e-1-144-4}{(4)} gives rise to an algebraic field, and so we get the fields
\Weq{}{5}{\Omega(\alpha), \Omega(\alpha_1) \dots \Omega(\alpha_{n-1}),}
which we call the \emph{conjugate fields of $\Omega(\alpha)$}. Some or all of these fields may be identical, but they may also all be different; more about this later.

By \Go{\Here-s-1-142}{\S~142}, we get any quantity $\Theta$ in $\Omega(\alpha)$ by taking an integral rational function $\chi(t)$ in $\Omega$, of degree at most $(n-1)$, and replacing the variable $t$ by the number $\alpha$.

\NFolio{1}{461}If we put the various quantities \Go{\Here-e-1-144-4}{(4)} for $t$ in $\chi(t)$, we get $n$ quantities, one from each of the \Example{21}conjugate fields,
\Weq{}{6}{\Theta = \chi(\alpha),\ \Theta_1 = \chi(\alpha_1) \ldots \Theta_{n-1} = \chi(\alpha_{n-1}),}
and these are called the \emph{quantities conjugate to $\Theta$}.

Every symmetric function of these quantities is also a symmetric function of the roots of equation \Go{\Here-e-1-144-3}{(3)}, and is therefore contained in $\Omega$.

We shall single out two of these symmetric functions, which occur frequently, by giving them special names and notations: the sum
\Weq{}{7}{S(\Theta) = \Theta + \Theta_1 + \Theta_2 + \cdots + \Theta_{n-1},}
which we call the \Example{144}\emph{trace} of $\Theta$, and the product
\Weq{}{8}{N(\Theta) = \Theta \Theta_1 \Theta_2 \ldots \Theta_{n-1},}
which is called the \emph{norm} of $\Theta$. Conjugate numbers accordingly have the same traces and norms.

The product
\Weq{}{9}{(t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n-1}) = \Phi(t)}
is an integral rational function of the $n^{\text{th}}$ degree in $t$ in $\Omega$, and its roots are $\Theta$ and the quantities conjugate to $\Theta$. This gives the theorem:

1. \emph{Every quantity $\Theta$ in $\Omega(\alpha)$ is a root of an equation of the $n^{\text{th}}$ degree in $\Omega$ whose other roots are the quantities conjugate to $\Theta$.}

Calculating the function $\Phi(t)$ from $f(x)$ is nothing other than the \emph{Tschirnhausen transformation} that we considered from another point of view in the fourth and sixth chapters.

We now have to examine whether the function $\Phi(t)$ is irreducible.

If the function $\Phi(t)$ is reducible, it has an irreducible factor $\varphi(t)$ in which we can take the coefficient of the highest power of $t$ to be 1. Every such factor vanishes for at least one of the values $\Theta,\Br  \Theta_1 \ldots\Br  \Theta_{n-1}$.

Suppose, then, that
\[\varphi(\Theta) = \varphi[\chi(\alpha)] = 0,\]
that is, that the equations $\varphi[\chi(x)] = 0$ and $f(x) = 0$ have a common root. But since $f(x)$ is assumed irreducible, by theorem II of \Go{\Here-s-1-141}{\S~141}, $\varphi[\chi(x)]$ must vanish for all the roots
\NFolio{1}{462}$\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{n-1}$ of $f(x) = 0$, that is,
\[\varphi(\Theta) = 0,\quad \varphi(\Theta_1) = 0,\quad \varphi(\Theta_2) = 0 \ldots \varphi(\Theta_{n-1}) = 0.\]

So if the values conjugate to $\Theta$ are all different from one another, $\varphi(t)$ is identical with $\Phi(t)$, that is, $\Phi(t)$ is irreducible. But if among the values conjugate to $\Theta$ there are only $n_1$ distinct ones, say $\Theta,\Br  \Theta_1,\Br  \Theta_2 \ldots\Br  \Theta_{n_1-1}$, then
\Weq{}{10}{\varphi(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n_1-1}),}
and every other irreducible factor of $\Phi(t)$, since it must vanish for at least one of the conjugate values $\Theta$ and hence for all of them, is identical with $\varphi(t)$. Thus $\Phi(t)$ is a power of $\varphi(t)$, say
\Weq{}{11}{\Phi(t) = \varphi(t)^{n_2},}
and
\Weq{}{12}{n = n_1 n_2.}

This gives us the theorem:

2. \emph{The function $\Phi(t)$ is either irreducible or a power of an irreducible function. The $n$ numbers conjugate to a number in $\Omega(\alpha)$ are either all different from one another, or fall into $n_1$ groups of $n_2$ numbers equal to one another. In the first case $\Phi(t)$ is irreducible; in the second it is the $n_2^{\text{th}}$ power of an irreducible function of the $n_1^{\text{th}}$ degree in $\Omega$.}

A quantity $\Theta$ in $\Omega(\alpha)$ that differs from all its conjugate numbers, and thus satisfies an irreducible equation of the $n^{\text{th}}$ degree, is called a \Example{127}\emph{primitive quantity of the field}. By \Go{\Here-s-1-143}{\S~143}, theorem 1, we can find infinitely many such primitive quantities, even with rational numbers as the coefficients of $\Theta = \chi(\alpha)$. We need only choose the coefficients of $\chi$ so that no two of the conjugate quantities $\chi(\alpha)$ are equal.

3. \emph{Every quantity $\omega$ of the field $\Omega(\alpha)$ can be expressed rationally in terms of any primitive quantity $\Theta$ of the field.}

For if $\omega,\Br  \omega_1,\Br  \omega_2 \ldots\Br  \omega_{n-1}$ are the numbers conjugate to $\omega$, and $\Theta,\Br  \Theta_1,\Br  \Theta_2 \ldots\Br  \Theta_{n-1}$ are likewise the numbers conjugate to $\Theta$, and
\[\Folio{1}{463}\Phi(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{n-1}),\]
then
\[\Phi(t) \left( \frac{\omega}{t - \Theta} + \frac{\omega_1}{t - \Theta_1} + \cdots + \frac{\omega_{n-1}}{t - \Theta_{n-1}} \right) = \Psi(t)\]
is an integral rational function of the $n - 1^{\text{th}}$ degree in $t$, whose coefficients are numbers in $\Omega$. Putting $t = \Theta$ gives
\[\omega = \frac{\Psi(\Theta)}{\Phi'(\Theta)},\]
where $\Phi'(\Theta)$ is nonzero.

\emph{Thus the field $\Omega(\Theta)$ is identical with the field $\Omega(\alpha)$.}

4. \emph{If $\Theta$ is not primitive, not every quantity in $\Omega(\alpha)$ can be expressed rationally in terms of $\Theta$. The field $\Omega(\Theta)$ is a \Example{157}divisor of the field $\Omega(\alpha)$, and the degree of $\Omega(\Theta)$ is a divisor of the degree of $\Omega(\alpha)$.}

For every number of the field $\Omega(\Theta)$ satisfies an equation in $\Omega$ of degree $n_1$, where $n_1$ is a divisor of $n$ and is smaller than $n$. So a primitive quantity of the field $\Omega(\alpha)$, which satisfies an irreducible equation of the $n^{\text{th}}$ degree, cannot be contained in $\Omega(\Theta)$.

\emph{The field $\Omega(\alpha)$ is called primitive if it contains no imprimitive quantities except the quantities in $\Omega$, and imprimitive if it contains other imprimitive quantities as well.}

It follows at once from this definition that a field whose degree is a prime number is necessarily primitive; for an imprimitive quantity $\Theta$ in $\Omega(\alpha)$ satisfies an equation whose degree is a divisor of the degree $n$ of $\Omega(\alpha)$ and is different from $n$. When this divisor is 1, $\Theta$ is contained in $\Omega$.

We now want to learn a few of the most important properties of imprimitive fields.

Suppose $\Omega(\alpha)$ has a divisor $\Omega'$ different from $\Omega$ that in turn contains $\Omega$ as a divisor (so that $\Omega'$ is a field over $\Omega$), and suppose $\beta$ is a quantity belonging to the field $\Omega'$ but not to $\Omega$. Then the field $\Omega(\beta)$ is an algebraic field over $\Omega$ and a divisor of both $\Omega'$ and $\Omega(\alpha)$, and by what we proved earlier
\NFolio{1}{464}the degree $n_1$ of the field $\Omega(\beta)$ is a divisor of $n$. Now if $\Omega(\beta)$ does not exhaust the field $\Omega'$, we take a quantity $\gamma$ in $\Omega'$ but not in $\Omega(\beta)$. Then the field $\Omega(\beta, \gamma)$ is a divisor of $\Omega'$ and of $\Omega(\alpha)$ and in turn has $\Omega(\beta)$ as a divisor. The degree of $\Omega(\beta, \gamma)$ is therefore greater than that of $\Omega(\beta)$ and less than that of $\Omega(\alpha)$. If this still does not exhaust $\Omega'$, we go on in the same way, but must eventually come to a stop, since the degrees of the fields $\Omega(\beta),\Br  \Omega(\beta, \gamma) \ldots$ keep increasing and yet remain less than $n$. It follows that:

5. \emph{Every divisor of $\Omega(\alpha)$ that contains the field $\Omega$ is an algebraic field $\Omega(\beta)$ over $\Omega$. The degree of $\Omega(\beta)$ is a divisor of the degree of $\Omega(\alpha)$, and if the two fields have the same degree, they are identical.}

We can therefore also put our definition as follows:

6. \emph{An algebraic field over $\Omega$ is primitive if it has no field over $\Omega$ as a divisor other than $\Omega$ and itself.}

\WSec{1}{145}{\Example{107}Normal fields. Galois resolvent.}{Normal fields. Galois resolvent.}
If $\Omega(\alpha)$ is an algebraic field, its conjugate fields
\[\Omega(\alpha), \Omega(\alpha_1) \ldots \Omega(\alpha_{n-1})
\Sic{1x103}\]
all have the same degree, so if one is contained in another, the two are identical.

A field that is identical with all its conjugate fields is called a \emph{normal field}. Much simpler laws hold in normal fields, and the great advance that algebra owes to Galois rests essentially on reducing arbitrary fields to normal fields. Normal fields are therefore also called \emph{Galois fields}.

If a field $\Omega(\varrho)$ of the $\mu^{\text{th}}$ degree has the property that the numbers $\varrho_1,\Br  \varrho_2 \ldots\Br  \varrho_{\mu-1}$ conjugate to $\varrho$ are all contained in $\Omega(\varrho)$, it is a normal field; for then the fields $\Omega(\varrho_1),\Br  \Omega(\varrho_2) \ldots\Br  \Omega(\varrho_{\mu-1})$ are also all contained in $\Omega(\varrho)$ and so are all identical with $\Omega(\varrho)$.

\NFolio{1}{465}We shall call an equation a \Example{106}\emph{normal equation} if it is \emph{irreducible and has the property that all its roots can be expressed rationally (in $\Omega$) in terms of one of them}. Then a primitive element of a normal field of the $\mu^{\text{th}}$ degree is a root of a normal equation of the $\mu^{\text{th}}$ degree. The converse holds as well: if $\varrho$ is a root of a normal equation, then $\Omega(\varrho)$ is a normal field of the same degree. For if $\varrho_0$ is the root of the normal equation in terms of which all the others are expressed rationally, then $\Omega(\varrho_0)$ is certainly a normal field. But $\Omega(\varrho)$ is conjugate to it, and so identical with it. It follows also that in a normal equation every root can be expressed rationally not just in terms of one particular root, \emph{but in terms of any root at all}.

We can now reduce arbitrary algebraic fields to normal fields as follows.

Let
\Weq{e-1-145-1}{1}{F(x) = 0}
be any reducible or irreducible equation in $\Omega$ of the $m^{\text{th}}$ degree, which we assume only \emph{to have no multiple roots}. Let its roots be
\Weq{e-1-145-2}{2}{\alpha,\ \alpha_1 \ldots \alpha_{m-1}.}

From it we get $m$ algebraic fields,
\Weq{e-1-145-3}{3}{\Omega(\alpha),\ \Omega(\alpha_1) \ldots \Omega(\alpha_{m-1}),}
and we can obviously choose the function $F(x)$ so that any given algebraic fields over $\Omega$ occur among the fields \Go{\Here-e-1-145-3}{(3)}. We derive from all the quantities \Go{\Here-e-1-145-2}{(2)}, that is, from all the roots of equation \Go{\Here-e-1-145-1}{(1)}, the field over $\Omega$
\Weq{}{4}{N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1}),}
which we call the \emph{Galois field of the equation} $F(x) = 0$.

If $F(x)$ is irreducible, the fields \Go{\Here-e-1-145-3}{(3)} are the conjugate fields of $\Omega(\alpha)$. In this case we shall call the field $N$ the \emph{norm of each of the fields} $\Omega(\alpha),\Br  \Omega(\alpha_1) \ldots\Br  \Omega(\alpha_{m-1})$.

If $\Omega(\alpha)$ is a normal field, it is identical with its norm. In general we have to show \emph{that $N$ is a normal field}. We choose a primitive element $\varrho$ of the field $N$ (by \Go{\Here-s-1-143}{\S~143}), and can then also denote the field $N$
\NFolio{1}{466}by $\Omega(\varrho)$. If $\mu$ is the degree of $N$, then $\varrho$ satisfies an irreducible equation of the $\mu^{\text{th}}$ degree,
\Weq{}{5}{g(t) = 0,}
which we must show is a normal equation. To do this, we note first that one root $\varrho$ of this equation is a rational function of $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$, since it was contained in $N$. To indicate this, let us write
\[\varrho = \varrho(\alpha, \alpha_1 \ldots \alpha_{m-1}).\]
We now form all the different arrangements of the digits
\[0,\ 1,\ 2 \ldots m - 1,\]
of which there are $\Pi(m)$:
\Weq{e-1-145-6}{6}{(0, 1, 2 \ldots m - 1),\ (0', 1', 2' \ldots (m-1)'),\ (0'', 1'', 2'' \ldots (m-1)'')\,\ldots,}
where the digits with one prime, two primes, and so on are the same as those without primes, only in a different order. From these we form the functions
\Weq{e-1-145-7}{7}{\varrho = \varrho(\alpha_0, \alpha_1 \ldots \alpha_{m-1}),\ \varrho' = \varrho(\alpha_{0'}, \alpha_{1'} \ldots \alpha_{(m-1)'}),\ \varrho'' = \varrho(\alpha_{0''}, \alpha_{1''} \ldots \alpha_{(m-1)''})\,\ldots,}
without worrying whether any of them happen to be equal.

If we make one and the same interchange in all the arrangements \Go{\Here-e-1-145-6}{(6)}, for example interchanging 0 and 1, the collection of these arrangements does not change; only their order changes. For first, such an interchange can only produce arrangements of the digits, and second, one and the same interchange cannot turn two different arrangements into the same arrangement.

So any such interchange merely permutes the functions \Go{\Here-e-1-145-7}{(7)} among themselves. If, then, we form the product
\[G(t) = (t - \varrho)\,(t - \varrho')\,(t - \varrho'')\,\ldots\]
in a variable $t$, its coefficients, which are certainly functions of $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$, remain unchanged however we permute these quantities. That is, they are symmetric functions of the roots of the function $F(x)$, and so $G(t)$ is a function of $t$ in $\Omega$. All the roots of $G(t)$ are quantities in $N$, since they are expressed rationally in terms of the $\alpha$.

\NFolio{1}{467}Now $G(t)$ and $g(t)$ have a common root. But since $g(t)$ is irreducible, $G(t)$ must be divisible by $g(t)$; hence all the roots of $g(t)$ are also contained in $N$, that is, $N$ is a normal field, as was to be proved.

Any equation $g(t) = 0$ of this kind is called a \Example{49}\emph{Galois resolvent} of the equation $F(x) = 0$, and a \emph{Galois resolvent} is thus defined by the following conditions:

\emph{An equation $g(t) = 0$ is a Galois resolvent of a given equation $F(x) = 0$ in $\Omega$ if 1) $g(t)$ is irreducible, 2) all the roots of $F(x)$ can be expressed rationally in terms of a root $\varrho$ of $g(t)$, and 3) a root of $g(t)$ can be expressed rationally in terms of the roots of $F(x)$.}

For by 2), $N$ is contained in $\Omega(\varrho)$, and by 3), one of the fields conjugate to $\Omega(\varrho)$, namely $\Omega(\varrho_1)$, is contained in $N$. The degrees of $N$ and $\Omega(\varrho)$ therefore cannot differ, and consequently $N = \Omega(\varrho)$.

\emph{Every Galois resolvent is a normal equation, and a normal equation is its own Galois resolvent.}

\WSec{1}{146}{The substitutions of a normal field.}{The substitutions of a normal field.}
Now let $\Omega(\varrho)$ be a normal field of the $\mu^{\text{th}}$ degree and let $\varrho$ be one of its primitive numbers. Further, let
\Weq{e-1-146-1}{1}{g(t) = 0}
be the irreducible equation of the $\mu^{\text{th}}$ degree with root $t = \varrho$. Let the elements conjugate to $\varrho$ be
\Weq{e-1-146-2}{2}{\varrho,\ \varrho_1,\ \varrho_2 \ldots \varrho_{\mu-1}.}

Since by the definition of a normal field all the quantities \Go{\Here-e-1-146-2}{(2)} are contained in $\Omega(\varrho)$, we can choose $\Theta_1(t),\Br  \Theta_2(t) \ldots\Br  \Theta_{\mu-1}(t)$ as integral rational functions in $\Omega$, of degree at most $\mu - 1$, so that
\Weq{e-1-146-3}{3}{\Folio{1}{468}\varrho_1 = \Theta_1(\varrho),\ \varrho_2 = \Theta_2(\varrho) \ldots \varrho_{\mu-1} = \Theta_{\mu-1}(\varrho).}
If $\omega$ is any quantity in $\Omega(\varrho)$, the quantities conjugate to $\omega$ can be expressed as follows:
\Weq{}{4}{\omega = \varphi(\varrho),\ \omega_1 = \varphi(\varrho_1) \ldots \omega_{\mu-1} = \varphi(\varrho_{\mu-1}),}
where $\varphi(t)$ is a rational function in $\Omega$.

Now since $g(t)$ is irreducible, theorem II of \Go{\Here-s-1-141}{\S~141} holds, and we now state it as follows:

1. \emph{If a rational function $\Phi(t)$ in $\Omega$ has a root in common with $g(t)$, then all the following conjugate quantities vanish:}
\[\Phi(\varrho),\ \Phi(\varrho_1) \ldots \Phi(\varrho_{\mu-1}).\]

If in one of the functions $\Theta_k(\varrho)$ that express the roots of \Go{\Here-e-1-146-1}{(1)} as in \Go{\Here-e-1-146-3}{(3)} we replace $\varrho$ by another root $\varrho_h$, the result is again one of the roots; for if
\[g[\Theta_k(\varrho)] = 0,\]
then by theorem 1 we also have
\[g[\Theta_k(\varrho_h)] = 0,\]
and the list of quantities
\Weq{e-1-146-5}{5}{\varrho_h,\ \Theta_1(\varrho_h),\ \Theta_2(\varrho_h) \ldots \Theta_{\mu-1}(\varrho_h)}
agrees, apart from the order, with the list
\Weq{e-1-146-6}{6}{\varrho,\ \Theta_1(\varrho),\ \Theta_2(\varrho) \ldots \Theta_{\mu-1}(\varrho).}
This will be proved once we show that no two values in \Go{\Here-e-1-146-5}{(5)} are equal. For uniformity, let us denote the root $\varrho$ itself by $\Theta_0(\varrho)$ or $\Theta(\varrho)$. Then from the equality of two of the quantities \Go{\Here-e-1-146-5}{(5)},
\Weq{e-1-146-7}{7}{\Theta_i(\varrho_h) = \Theta_k(\varrho_h),}
it follows by theorem 1 that
\Weq{e-1-146-8}{8}{\Theta_i(\varrho) = \Theta_k(\varrho),}
which, if $i$ differs from $k$, is impossible. Thus the quantities \Go{\Here-e-1-146-5}{(5)} are all distinct, just as the quantities \Go{\Here-e-1-146-6}{(6)} are.

We can sum this up as a theorem:

2. \emph{If we interchange $\varrho$ and $\varrho_h$, every quantity conjugate to $\varrho$ goes over at the same time into a definite other one, and no two different quantities ever go over into the same one.}

When in all functions of $\varrho$ we put another root $\varrho_a$ in place of $\varrho$, we perform a \emph{substitution}. We denote this substitution by
\[\Folio{1}{469}\sigma_a = (\varrho, \varrho_a), \qquad a = 0, 1, 2 \ldots \mu - 1,\]
where $\sigma_0$ or $\sigma$ denotes what is called the \emph{identity substitution} $(\varrho, \varrho)$, in which $\varrho$ is replaced by itself, so that all numbers in $\Omega(\varrho)$ remain unchanged.

If we perform the substitution $\sigma_a$ in any one of the roots \Go{\Here-e-1-146-3}{(3)},
\[\varrho_h = \Theta_h(\varrho),\]
then $\varrho_h$ goes over into another root $\varrho_k$, determined by
\[\varrho_k = \Theta_h(\varrho_a) = \Theta_h \Theta_a(\varrho) = \Theta_k(\varrho).\]
Thus $\varrho_k$ is the same function of $\varrho_a$ as $\varrho_h$ is of $\varrho$.

Under the substitution $\sigma_a$, any quantity $\omega = \varphi(\varrho)$ of the field $\Omega(\varrho)$ goes over into $\omega_a = \varphi(\varrho_a)$. If we express $\omega$ in terms of $\varrho_h$ and $\omega_a$ in terms of $\varrho_k$,
\[\omega = \psi(\varrho_h), \qquad \omega_a = \psi(\varrho_k),\]
we see that $\omega$ goes over into $\omega_a$ under the substitution
\Weq{}{9}{\sigma_a = (\varrho_h, \varrho_k) = (\varrho_h, \Theta_h \Theta_a(\varrho)),}
and this is just another expression for the substitution $(\varrho, \varrho_a)$.

Here $\varrho_h$ is an arbitrary root of $g(t)$, and the corresponding $\varrho_k$ is determined by $\sigma_a$. But for a given $\sigma_a$ we can also choose $\varrho_k$ arbitrarily and determine the corresponding $\varrho_h$ by letting the index $h$ in $\Theta_h(\varrho_a)$ run through the values $0, 1, 2 \ldots \mu - 1$, so that every root $\varrho_k$ appears once. Thus:

3. \emph{Every substitution $\sigma_a$ can be expressed in the form $(\varrho_h, \varrho_k)$, in which either $\varrho_h$ or $\varrho_k$ is any given one of the $\mu$ roots $\varrho$, while the other is completely determined by $\sigma_a$.}

So the number of distinct substitutions $\sigma_a$, counting the identity substitution, is equal to the degree of the field $\Omega(\varrho)$, which we have already denoted above by $\mu$. Each of these substitutions takes the whole collection of quantities of the field $\Omega(\varrho)$ onto itself, so that each quantity goes over into a definite one, and no two different quantities ever go over into the same one [formulas \Go{\Here-e-1-146-7}{(7)}, \Go{\Here-e-1-146-8}{(8)}].

We therefore call the $\sigma_a$ \emph{the substitutions of the field} $\Omega(\varrho)$.

If $\omega = \varphi(\varrho)$ in the field $\Omega(\varrho)$ remains unchanged when we replace $\varrho$ by $\varrho_a$, that is, if
\[\Folio{1}{470}\varphi(\varrho) = \varphi(\varrho_a),\]
then we say \emph{that $\omega$ allows or admits the substitution $(\varrho, \varrho_a)$ or $\sigma_a$}.

The quantities $\omega$ that admit no substitution $\sigma_a$ other than the identity substitution are the primitive elements of the field $\Omega(\varrho)$.

4. \emph{A quantity that admits all substitutions $\sigma_a$ is necessarily an element of $\Omega$.}

For such a quantity is identical with all its conjugate quantities, and so by \Go{\Here-s-1-144}{\S~144} it satisfies an equation of the first degree in $\Omega$.

\WSec{1}{147}{Composition of the substitutions.}{Composition of the substitutions.}
If, in any function of $\varrho$, we first replace the root $\varrho$ by $\varrho_a$ and then $\varrho_a$ by $\varrho_b$, the effect is the same as if we had replaced $\varrho$ by $\varrho_b$ in the first place. So if we write
\Weq{}{1}{\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho, \varrho_b),}
it makes no difference to the result whether in all the numbers of the field $\Omega(\varrho)$ we first perform the substitution $\sigma$ and then the substitution $\sigma'$, or perform the single substitution $\sigma''$.

1. \emph{We therefore say that $\sigma''$ is composed or made up of $\sigma$ and $\sigma'$, and denote this relation by the symbolic equation}
\Weq{}{2}{\sigma \sigma' = \sigma''.}

Since by theorem 3 of the preceding section we can choose either the first or the second element arbitrarily in the notation $(\varrho_h, \varrho_k)$ for a substitution, we can choose $\varrho_a, \varrho_b$ so that $\sigma, \sigma'$ are any two given substitutions among the $\mu$ substitutions of the field $\Omega(\varrho)$; but $\sigma''$ is then completely determined. Likewise, if $\sigma$ and $\sigma''$ are given, $\sigma'$ is uniquely determined. For if we choose $\varrho$ arbitrarily, then $\varrho_a$ is completely determined by $\sigma$ and $\varrho_b$ by $\sigma''$, and so $\sigma' = (\varrho_a, \varrho_b)$ is given as well. Finally, if $\sigma'$ and $\sigma''$ are given, then $\sigma$ is uniquely determined, since first $\varrho_b$ is determined by $\sigma''$ and then $\varrho_a$ by $\sigma'$. We therefore have:

\NFolio{1}{471}2. \emph{Of the three substitutions of the field $\Omega(\varrho)$ linked by the symbolic equation $\sigma \sigma' = \sigma''$, any two may be given arbitrarily, and then the third is uniquely determined.}

We have represented the composition of substitutions symbolically by the multiplication sign. Here, however, we must pay close attention to the order of the factors or components, since $\sigma \sigma'$ can differ from $\sigma' \sigma$. That is, the commutative law of ordinary multiplication does not hold for the symbolic multiplication that represents composition; but the so-called associative law does hold, as the following theorem states:

3. \emph{If $\sigma, \sigma', \sigma''$ are any three of the $\mu$ substitutions of the field $\Omega(\varrho)$, then}
\Weq{}{3}{(\sigma \sigma') \sigma'' = \sigma (\sigma' \sigma'').}

The proof is very simple; for by theorem 3 of \Go{\Here-s-1-146}{\S~146} we can choose $\varrho_a, \varrho_b, \varrho_c$ so that
\Weq{}{4}{\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho_b, \varrho_c),}
and then
\[\sigma \sigma' = (\varrho, \varrho_b), \qquad (\sigma \sigma') \sigma'' = (\varrho, \varrho_b)(\varrho_b, \varrho_c) = (\varrho, \varrho_c)\]
and
\[\sigma' \sigma'' = (\varrho_a, \varrho_c), \qquad \sigma (\sigma' \sigma'') = (\varrho, \varrho_a)(\varrho_a, \varrho_c) = (\varrho, \varrho_c).\]

We therefore denote the substitution composed of the three substitutions $\sigma, \sigma', \sigma''$ simply by
\[\sigma \sigma' \sigma'',\]
and in general we can compose a definite substitution from any number of components
\[\sigma \sigma' \sigma'' \sigma''' \ldots\]
by combining two adjacent components at a time into a single substitution until the whole symbolic product has been reduced to a single substitution. For by theorem 3 of \Go{\Here-s-1-146}{\S~146} we can put
\[\sigma = (\varrho, \varrho_a), \quad \sigma' = (\varrho_a, \varrho_b), \quad \sigma'' = (\varrho_b, \varrho_c), \quad \sigma''' = (\varrho_c, \varrho_e)\]
and always get
\[(\varrho, \varrho_a)(\varrho_a, \varrho_b)(\varrho_b, \varrho_c)(\varrho_c, \varrho_e) = (\varrho, \varrho_e),\]
which can obviously be extended to any number of components.

\NFolio{1}{472}On the strength of properties 1, 2, and 3, we call the totality of the $\mu$ substitutions of the normal field $\Omega(\varrho)$ a \emph{group}, specifically a \emph{finite group of order} $\mu$. It is also called the \emph{group of substitutions of the field} $\Omega(\varrho)$.

We shall deal at length with the general theory of groups in later chapters.

\WSec{1}{148}{Permutation groups.}{Permutation groups.}
In \Go{\Here-s-1-145}{\S~145} we saw how, given any equation in $\Omega$ of degree $m$,
\Weq{e-1-148-1}{1}{F(x) = 0,}
assumed only to have no equal roots, we can find a normal field $\Omega(\varrho)$ to which all the roots of \Go{\Here-e-1-148-1}{(1)} belong. So if the roots of \Go{\Here-e-1-148-1}{(1)} are denoted by
\Weq{}{2}{\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1},}
then
\Weq{e-1-148-3}{3}{\alpha = \chi(\varrho), \quad \alpha_1 = \chi_1(\varrho), \ldots \alpha_{m-1} = \chi_{m-1}(\varrho),}
and the $\chi$ are rational functions in $\Omega$.

But if we put a quantity $\varrho_1$ conjugate to $\varrho$ in place of $\varrho$, thus performing a substitution $\sigma = (\varrho, \varrho_1)$, every root $\alpha$ goes over into a definite root, and no two distinct roots ever go over into the same one; for if
\[F(\alpha) = F[\chi(\varrho)] = 0,\]
then by \Go{\Here-s-1-146}{\S~146}, 1 we have
\[F[\chi(\varrho_1)] = 0,\]
that is, $\chi(\varrho_1)$ is also a root of equation \Go{\Here-e-1-148-1}{(1)}. We have already shown in general in \Go{\Here-s-1-146}{\S~146} that a substitution $\sigma$ cannot take two different quantities of the field $\Omega(\varrho)$ into the same quantity.

1. \emph{A substitution $\sigma$ therefore induces a certain permutation among the roots $\alpha$, replacing each of the indices $0, 1, 2 \ldots m-1$ by a definite index.}

\NFolio{1}{473}This leads us, then, to study more closely the permutations of $m$ digits,
\[0, 1, 2 \ldots m-1,\]
and their properties in general.

If the digit 0 goes over into $a_0$, 1 into $a_1$, 2 into $a_2$, and so on, and $m-1$ into $a_{m-1}$, then
\Weq{}{4}{a_0, a_1, a_2 \ldots a_{m-1}}
must be some other arrangement of the digits $0, 1, 2 \ldots m-1$. We denote the passage from one arrangement to the other by a symbol such as
\Weq{e-1-148-5}{5}{\pi_a = 
}
and call this passage a \emph{permutation}.

The number of all possible permutations of $m$ elements is
\[\Pi(m) = 1\cdot 2\cdot 3 \ldots m,\]
counting the \emph{identity permutation}
\[%
,\]
which leaves each element in its place.

The symbol \Go{\Here-e-1-148-5}{(5)} does not change its meaning if we rearrange the individual pairs
\[\begin{array}{ccccc}
0, & 1, & 2, & \ldots & m-1 \\
a_0, & a_1, & a_2, & \ldots & a_{m-1}.
\end{array}\]
So if
\[b_0, b_1, b_2 \ldots b_{m-1}\]
is any arrangement of the digits $0, 1, 2 \ldots m-1$, we can also write \Go{\Here-e-1-148-5}{(5)} as
\Weq{e-1-148-6}{6}{\pi_a = %
,}
which means exactly the same thing as \Go{\Here-e-1-148-5}{(5)}.

From this we can derive the very important concept of the \emph{composition of permutations}. If we replace an index $a$ by an index $b$, and then $b$ by $c$, the effect is the same as if we had replaced $a$ at once by $c$. If we carry out two permutations in succession, then, the result is a definite permutation, which we can represent as follows. If
\[\Folio{1}{474}\pi_a = %
\]
are any two permutations, by \Go{\Here-e-1-148-6}{(6)} we can also write the second like this:
\[\pi_b = %
.\]
If we now carry out both in succession, first $\pi_a$ and then $\pi_b$, we get a third permutation, which we call the composition of $\pi_a$ and $\pi_b$ and write as the symbolic product of $\pi_a$ and $\pi_b$:
\Weq{e-1-148-7}{7}{\pi_a \pi_b = %
.}

In this composition we cannot as a rule interchange the factors, since $\pi_a \pi_b$ does not in general agree with $\pi_b \pi_a$. But the associative principle holds, as the symbolic equation
\Weq{e-1-148-8}{8}{(\pi_a \pi_b)\pi_c = \pi_a(\pi_b \pi_c) = \pi_a \pi_b \pi_c.}
expresses. The following simple argument makes this clear.

If an index $p$ is changed into $q$ by $\pi_a$, that in turn into $r$ by $\pi_b$, and $r$ into $s$ by $\pi_c$, then $\pi_a \pi_b$ takes $p$ to $r$, and $\pi_b \pi_c$ takes $q$ to $s$. Hence $p$ is taken to $s$ by both $(\pi_a \pi_b)\pi_c$ and $\pi_a(\pi_b \pi_c)$. Formula \Go{\Here-e-1-148-8}{(8)} says nothing more than this.

For every permutation $\pi_a$ there is a definite \emph{opposite} (inverse) permutation, which undoes the change brought about by $\pi_a$ and thus produces the identity permutation when composed with $\pi_a$. We denote this permutation by $\pi_a^{-1}$, and if $\pi_a$ has the expression \Go{\Here-e-1-148-5}{(5)}, we have
\Weq{}{9}{\pi_a^{-1} = \begin{pmatrix} a_0, & a_1 & \ldots & a_{m-1} \\ 0, & 1 & \ldots & m-1 \end{pmatrix}.}

For according to the rule of composition in \Go{\Here-e-1-148-7}{(7)},
\[\pi_a \pi_a^{-1} = \begin{pmatrix} 0, & 1 & \ldots & m-1 \\ 0, & 1 & \ldots & m-1 \end{pmatrix}.\]
Likewise,
\[\pi_a^{-1}\pi_a = \begin{pmatrix} a_0, & a_1 & \ldots & a_{m-1} \\ a_0, & a_1 & \ldots & a_{m-1} \end{pmatrix},\]
\NFolio{1}{475}which is again the identity permutation. \emph{So the permutation opposite to $\pi_a^{-1}$ is the original permutation $\pi_a$ again.}

If $\pi_a \pi_b = \pi_c$, then
\[\pi_c^{-1} = \pi_b^{-1} \pi_a^{-1},\]
for $\pi_a \pi_b \pi_b^{-1} \pi_a^{-1}$ is the identity permutation.

If we denote the identity permutation by $\pi_0$, then
\Weq{}{10}{\pi_a \pi_a^{-1} = \pi_a^{-1} \pi_a = \pi_0,}
and $\pi_0$ is its own opposite (which does not rule out other permutations that are their own opposites). Composition with the identity permutation leaves every other permutation unchanged, so
\Weq{}{11}{\pi_0 \pi_a = \pi_a \pi_0 = \pi_a.}

2. \emph{If $\pi_c$ is composed of $\pi_a$ and $\pi_b$, so that}
\Weq{e-1-148-12}{12}{\pi_a \pi_b = \pi_c,}
\emph{then not only is $\pi_c$ completely and uniquely determined by $\pi_a$ and $\pi_b$, but $\pi_a$ is completely and uniquely determined by $\pi_b$ and $\pi_c$, and $\pi_b$ by $\pi_a$ and $\pi_c$.}

For it follows from \Go{\Here-e-1-148-12}{(12)} that
\Weq{}{13}{\pi_a = \pi_c \pi_b^{-1}, \quad \pi_b = \pi_a^{-1} \pi_c.}

3. \emph{A system taken from the totality of the $\Pi(m)$ permutations of $m$ elements,}
\[Q = \pi, \pi', \pi'', \pi''' \ldots,\]
\emph{that is so closed and complete in itself that composing any two, and hence any number, of the permutations of $Q$ always gives a permutation of the same system, is \Example{117}called a permutation group. By the order of a permutation group we mean the number of permutations it contains.}

The totality of \emph{all} $\Pi(m)$ permutations forms such a group. So does the identity permutation alone. What may lie between these two extreme cases of groups will occupy us in the following chapters.

\NFolio{1}{476}For now, let us give just one simple example, the \emph{group of cyclic permutations}, or, for short, the \Example{26}\emph{cyclic group}. We get it by replacing each digit in any arrangement of digits $(1, 2, 3 \ldots n)$ by the next one and the last by the first, and repeating this permutation until we return to the original arrangement. The order of the cyclic group is equal to the number of digits, for example with three digits:
\[\begin{pmatrix} 1, & 2, & 3 \\ 2, & 3, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 1, & 2, & 3 \\ 3, & 1, & 2 \end{pmatrix}, \quad
\begin{pmatrix} 1, & 2, & 3 \\ 1, & 2, & 3 \end{pmatrix}.\]

There are certain groups that will occupy us much more later, consisting only of permutations for whose composition the commutative law holds in addition to the laws already mentioned. Thus in these groups we always have $\pi_1 \pi_2 = \pi_2 \pi_1$, and as a result the analogy with multiplication is much more complete. Such groups, which include the cyclic groups, are called \emph{commutative} or Abelian \emph{groups}. If all the elements of a permutation group $Q_1$ are contained in a group $Q$, we call $Q_1$ \emph{a divisor of $Q$, and $Q$ divisible by $Q_1$}.

\WSec{1}{149}{The Galois group.}{The Galois group.}
If we take the roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ of an equation $F(x) = 0$ in the form given by \Go{\Here-e-1-148-3}{\S~148, (3)}, as quantities of the normal field $\Omega(\varrho)$ of the $\mu^{\text{th}}$ degree, and apply to them one of the $\mu$ substitutions $\sigma$ of the normal field, these roots undergo a certain permutation, as we have already shown. Thus to each substitution $\sigma$ there corresponds a certain permutation $\pi$ of the $m$ digits $0, 1, 2 \ldots m-1$. Two \emph{different substitutions} $\sigma_h, \sigma_k$ also lead to two \emph{different permutations} $\pi_h, \pi_k$.

For by \Go{\Here-s-1-145}{\S~145}, $\varrho$ is a rational function of $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$, which we shall write as
\[\varrho = \Phi(\alpha, \alpha_1 \ldots \alpha_{m-1}).\]
If we put
\[\alpha_s = \chi_s(\varrho),\]
it follows that
\Weq{}{1}{\varrho = \Phi[\chi(\varrho), \chi_1(\varrho) \ldots \chi_{m-1}(\varrho)],}
\NFolio{1}{477}and so by \Go{\Here-s-1-146}{\S~146}, 1, we have for every index $k$
\Weq{e-1-149-2}{2}{\varrho_k = \Phi[\chi(\varrho_k), \chi_1(\varrho_k) \ldots \chi_{m-1}(\varrho_k)].}

Now if the substitutions $\sigma_h, \sigma_k$ produce the same permutation among the $\alpha$, then for every index $s = 0, 1 \ldots m-1$ we have
\[\chi_s(\varrho_h) = \chi_s(\varrho_k),\]
and from \Go{\Here-e-1-149-2}{(2)} it follows that we must also have $\sigma_h = \sigma_k$.

If the substitution $\sigma_h$ produces the permutation $\pi_h$ among the roots of $F(x) = 0$, we say that the \emph{permutation $\pi_h$ corresponds to the substitution $\sigma_h$}.

To each substitution there corresponds a definite permutation, so the number of these permutations, counting the identity permutation that corresponds to the identity substitution, is $\mu$.

If the permutations $\pi_h$ and $\pi_k$ correspond to the substitutions $\sigma_h$ and $\sigma_k$, then the composed permutation $\pi_h \pi_k$ corresponds to the composed substitution $\sigma_h \sigma_k$. For the permutations are the result of the corresponding substitutions on certain quantities of the field $\Omega(\varrho)$, and it makes no difference whether we carry out two substitutions one after the other or carry out the substitution composed of the two all at once (by \Go{\Here-s-1-147}{\S~147}). We thus have the theorem:

I. \emph{To the $\mu$ substitutions of the field $\Omega(\varrho)$}
\Weq{}{3}{\sigma, \sigma_1, \sigma_2 \ldots \sigma_{\mu-1},}
\emph{there correspond $\mu$ permutations of $m$ digits}
\Weq{e-1-149-4}{4}{\pi, \pi_1, \pi_2 \ldots \pi_{\mu-1}}
\emph{in such a way that to the substitution formed by composing two substitutions there corresponds the permutation formed by composing the corresponding permutations}.

But it follows from this that the permutations \Go{\Here-e-1-149-4}{(4)} form a \emph{group}. We denote this group by $P$ and call it the \Example{48}\emph{Galois group of the equation} $F(x) = 0$, or the \emph{Galois group of each of the fields} $\Omega(\alpha),\Br  \Omega(\alpha_1) \ldots\Br  \Omega(\alpha_{m-1})$.

This group stands in the relation expressed by theorem I to the group of substitutions of the field $\Omega(\varrho)$, and this is why the two groups are called \emph{isomorphic}.

\NFolio{1}{478}To find the characteristic properties of the Galois group, we need only state theorems 1 through 4 of \Go{\Here-s-1-146}{\S~146} a little differently. Of a function of the $m$ roots that remains unchanged under a permutation, we say that \emph{it admits that permutation}, and thus we have:

a) \emph{Every rational equation in $\Omega$ that holds between the $m$ roots of $F(x)$ remains true when the roots are subjected to any permutation of the Galois group}.

b) \emph{Every rational function in $\Omega$ of the $m$ roots of $F(x)$ that admits all the permutations of the Galois group is a number in} $\Omega$.

For if we express the roots of $F(x)$ as rational functions of $\varrho$, a function of the roots $\alpha$ becomes a function $\varphi(\varrho)$. If we first carry out a permutation of the Galois group, we get one of the conjugate numbers $\varphi(\varrho_a)$, which comes from $\varphi(\varrho)$ by a substitution $\sigma_a = (\varrho, \varrho_a)$. Now if $\varphi(\varrho) = 0$, then by theorem 1 of \Go{\Here-s-1-146}{\S~146} we likewise have $\varphi(\varrho_a) = 0$ for all the conjugates, which proves a); and if the conjugate quantities $\varphi(\varrho_a)$ are all equal to one another, their common value is contained in $\Omega$ by \Go{\Here-s-1-146}{\S~146}, 4, which proves b).

To a) and b) we add a third property:

c) \emph{If a permutation $\pi$ of the roots of $F(x)$ can be applied to all rational equations in $\Omega$ that hold between the roots, then $\pi$ belongs to the Galois group, and the Galois group can therefore also be defined as the collection of all permutations that can be applied to all rational equations between the roots}.

For by \Go{\Here-s-1-143}{\S~143} we can choose $\varrho$ to be a rational (for example, linear) function of the $m$ quantities $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ such that all $\Pi(m)$ values that we get from it by the $\Pi(m)$ permutations of the $\alpha$ are different from one another. If $g(t) = 0$ is then the Galois resolvent of $F(x) = 0$ of which this $\varrho$ is a root, then
\[g(\varrho) = 0.\]

\NFolio{1}{479}Once $\varrho$ is expressed in terms of the roots $\alpha$, we can, by assumption, apply the permutation $\pi$ to this equation. Thus if $\varrho$ goes into $\varrho_a$, we get $g(\varrho_a) = 0$; that is, $\varrho_a$ too is a root of the resolvent, and so the permutation $\pi$ corresponds to a substitution $(\varrho, \varrho_a)$ of the field $\Omega(\varrho)$; that is, $\pi$ belongs to the Galois group.

From this we draw a further important conclusion:

d) \emph{If $P$ is a group of permutations of the $m$ roots $\alpha$ that has properties a) and b), then $P$ is the Galois group of the equation $F(x) = 0$}.

For to begin with, by c) every permutation of $P$ belongs to the Galois group, so $P$ is certainly a divisor of it.

But if $P$ contains only $\nu$ permutations, let us denote them by
\Weq{e-1-149-5}{5}{\pi_1, \pi_2 \ldots \pi_\nu.}
Applying these permutations to $\varrho$, suppose we get
\Weq{e-1-149-6}{6}{\varrho_1, \varrho_2 \ldots \varrho_\nu.}

If we apply one of the permutations \Go{\Here-e-1-149-5}{(5)}, say $\pi_k$, to one of the quantities \Go{\Here-e-1-149-6}{(6)}, say $\varrho_i$, it has the same effect as applying $\pi_i \pi_k$ to $\varrho$; let $\varrho_i'$ be the result of this permutation. Now our assumption that $P$ is a group implies that the composed permutation $\pi_i \pi_k$ also belongs to $P$, so that $\varrho_i'$ is among the quantities \Go{\Here-e-1-149-6}{(6)}. At the same time, by \Go{\Here-s-1-146}{\S~146}, 2, $\varrho_i'$ differs from $\varrho_h'$ whenever $\varrho_i$ differs from $\varrho_h$. It follows that the quantities
\Weq{}{7}{\varrho_1', \varrho_2' \ldots \varrho_\nu'}
agree with the quantities \Go{\Here-e-1-149-6}{(6)} apart from their order.

Thus the product
\[g'(t) = (t - \varrho_1)(t - \varrho_2) \ldots (t - \varrho_\nu)\]
is left unchanged by the permutations of the group $P$, and consequently, since we assume that $P$ has property b), it is a rational function of $t$ in $\Omega$. At the same time $g'(t)$ is a divisor of $g(t)$, and since $g(t)$ is irreducible, it must therefore coincide with $g(t)$. Thus $\nu$ is no smaller than the order of the Galois group, and $P$ is identical with the Galois group.

\NFolio{1}{480}If, as above, we choose the quantity $\varrho$ as a rational function of the $\alpha$ so that the $\Pi(m)$ quantities
\[\varrho, \varrho', \varrho'' \ldots\]
arising from the permutations of the $\alpha$ are all different from one another, then
\[G(t) = (t - \varrho)(t - \varrho')(t - \varrho'') \ldots\]
is a function in $\Omega$. Now each of the quantities $\varrho, \varrho', \varrho'' \ldots$ is a primitive quantity of the normal field $N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1})$, so each is a root of a Galois resolvent of the $\mu^{\text{th}}$ degree. These quantities occur $\mu$ at a time as the roots of one such equation. Thus $G(t)$, which has no repeated roots, must split into irreducible factors all of the $\mu^{\text{th}}$ degree, and from this we also see \emph{that $\mu$ is a divisor of $\Pi(m)$}. At the same time $\mu$ is the \emph{order of the Galois group} of $F(x)$.

If the degree of the Galois resolvent of an equation of the $m^{\text{th}}$ degree has its greatest value $\Pi(m)$, we say, using an expression due to Kronecker, that the equation has no \Example{6}\emph{affect}. The lower the degree $\mu$ of the Galois resolvent, the higher the affect of the equation. We shall call the quotient $\Pi(m) : \mu$, which must always be an integer, at most $\Pi(m)$ and at least 1, the \emph{degree of the affect}; for an equation without affect it thus has the value 1. When the affect has its highest possible degree $\Pi(m)$, the roots of the equation themselves are contained in the domain of rationality $\Omega$, and the equation is therefore solved.

If the Galois resolvent becomes reducible when an algebraic quantity is adjoined to $\Omega$, a new resolvent of lower degree arises and the degree of the affect of the equation $F(x) = 0$ increases. We thus come closer to solving the equation.

The Galois conception of the problem of solving an equation $F(x) = 0$ is to make the group smaller, or the affect higher, step by step, by adjoining in succession algebraic quantities of as simple a kind as possible, until the affect reaches its highest degree.

\emph{The general equation of the $m^{\text{th}}$ degree has no affect in the field $\Omega$ consisting of the rational functions of the coefficients $a_1, a_2 \ldots a_m$}.

\NFolio{1}{481}For the coefficients $a_1, a_2 \ldots a_m$, regarded as independent variables, can also be written as the symmetric fundamental functions of the roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$. If $g(t)$ is then an irreducible factor of $G(t)$, expressed rationally in terms of the $a$, that vanishes for $t = \varrho$, then on expressing $a_i$ and $\varrho$ in terms of the $\alpha$ we get an identity in $g(\varrho) = 0$. But in this identity the $\alpha$ can be permuted arbitrarily, which leaves the $a$ unchanged while $\varrho$ can go into any of the roots $\varrho, \varrho', \varrho'' \ldots$ of $G(t)$. Hence $g(t)$ vanishes for every root of $G(t)$ and must therefore coincide with $G(t)$\footnote{Évariste Galois died in a duel in 1832, barely 20 years old. The first hint of the theory that now bears his name is found in the paper ``Analyse d'un mémoire sur la résolution algébrique des équations'', published in 1830 in Férussac's ``Bulletin des sciences mathém.''. A fuller account is given in the famous letter to Auguste Chevalier, written on the eve of his death and published in the ``Revue encyclopédique'' for September 1832. It was not until 1846 that Liouville had all the previously published work of Galois reprinted in vol.~XI of his journal, along with several studies from the papers he left behind, including the most important one, ``Mém. sur les conditions de résolubilité des équations par radicaux''. A German edition by Maser appeared in 1889 (Berlin, Springer). The ``Revue encyclopédique'' for September 1832 contains interesting biographical material that Liouville did not reprint and that is also missing from the German edition. Among other works that have helped readers understand Galois theory or have developed it further, let us mention: J. A. Serret (``Cours d'algèbre supérieure'', 2nd edition, 1854, 4th, 1879); Betti (Annali di scienze fisiche e matematiche [1853]); C. Jordan, ``Traité des substitutions'' (1870). E. Netto, ``Substitutionentheorie'' (Leipzig 1882).}.

\WSec{1}{150}{Transitive and intransitive groups.}{Transitive and intransitive groups.}
From the Galois group $P$ we can derive a very simple criterion for whether the equation $F(x) = 0$ is reducible or irreducible.

Suppose $F(x)$ is reducible of degree $m$, and $f(x)$ is a factor of $F(x)$ in $\Omega$ of degree $n$, with $n < m$. Let the roots of $f(x)$
\NFolio{1}{482}be
\Weq{e-1-150-1}{1}{\alpha, \alpha_1, \alpha_2 \ldots \alpha_{n-1},}
and the remaining roots of $F(x)$ be
\Weq{e-1-150-2}{2}{\alpha_n, \alpha_{n+1} \ldots \alpha_{m-1}.}

If $\alpha'$ is any of the quantities \Go{\Here-e-1-150-1}{(1)} and $\alpha''$ one of the quantities \Go{\Here-e-1-150-2}{(2)}, there can be no permutation in the group $P$ that takes $\alpha'$ into $\alpha''$; for by assumption
\[f(\alpha') = 0,\]
and if there were a permutation in $P$ that replaced $\alpha'$ by $\alpha''$, then by property a) of \Go{\Here-s-1-149}{\S~149} we would also have $f(\alpha'') = 0$, contrary to our assumption.

\emph{Thus the permutations of} $P$ \emph{permute the roots \Go{\Here-e-1-150-1}{(1)} of} $f(x)$ \emph{only among themselves}.

Conversely, if the permutations of the group $P$ interchange a portion of the $m$ roots $\alpha$, such as the system \Go{\Here-e-1-150-1}{(1)}, only among themselves, then the product
\[(x - \alpha)(x - \alpha_1) \ldots (x - \alpha_{n-1}) = f(x)\]
admits all the permutations of $P$ and so by \Go{\Here-s-1-149}{\S~149}, b), is contained in $\Omega$; that is, $F(x)$ is reducible.

A permutation group is called \Example{165}\emph{transitive} if, for any element and any other, it contains at least one permutation that takes the one into the other. In the opposite case, when the elements can thus be divided into two or more parts so that no permutation of the group takes an element of one part into an element of another, the group is called \emph{intransitive}. We can accordingly sum up what we have proved in the theorem:

1. \emph{The equation $F(x) = 0$ is irreducible or reducible\Sic{1x105} according as its Galois group is transitive or intransitive}.

If some of the elements are connected in such a way that every element in that part can go into every other by permutations from $P$, we call the elements of that part \emph{transitively connected}. The different transitively connected systems whose elements all the permutations of $P$ permute only among themselves are called the \emph{systems of intransitivity}.

\NextFolio{1}{483}\WSec{1}{151}{Primitive and imprimitive groups.}{Primitive and imprimitive groups.}
Let $f(x) = 0$ now be an irreducible equation of the $n^{\text{th}}$ degree, so that its Galois group $P$ is transitive. Let the roots of $f(x)$ be
\Weq{e-1-151-1}{1}{\alpha, \alpha_1, \alpha_2 \ldots \alpha_{n-1}.}

If the field $\Omega(\alpha)$ is imprimitive (\Go{\Here-s-1-144}{\S~144}) and $\Theta = \chi(\alpha)$ is an imprimitive element whose conjugate values fall into $s$ systems of $r$ equal values each, so that
\[n = rs\]
with $r > 1$ and $s > 1$\Sic{1x106}, then the values \Go{\Here-e-1-151-1}{(1)} can be divided into $s$ rows of $r$ elements each, which we shall denote by
\Weq{e-1-151-2}{2}{\begin{array}{l}
A = \alpha, \alpha_1 \ldots \alpha_{r-1} \\
B = \beta, \beta_1 \ldots \beta_{r-1} \\
\cdots\cdots\cdots\cdots \\
S = \sigma, \sigma_1 \ldots \sigma_{r-1},
\end{array}}
so that
\Weq{e-1-151-3}{3}{\begin{array}{l}
\Theta = \chi(\alpha) = \chi(\alpha_1) \ldots = \chi(\alpha_{r-1}) \\
\Theta_1 = \chi(\beta) = \chi(\beta_1) \ldots = \chi(\beta_{r-1}) \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\Theta_{s-1} = \chi(\sigma) = \chi(\sigma_1) \ldots = \chi(\sigma_{r-1})
\end{array}}
are the conjugate values of $\Theta$. By \Go{\Here-s-1-144}{\S~144},
\Weq{}{4}{(t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{s-1}) = \varphi(t)}
is then an irreducible function in $\Omega$ of degree $s$ in $t$, whose roots are the values \Go{\Here-e-1-151-3}{(3)}.

It now follows from \Go{\Here-e-1-151-3}{(3)} that the group $P$ must be such that all its permutations interchange the elements of the individual rows $A, B \ldots S$ only among themselves and, in addition, interchange the rows $A, B \ldots S$ as wholes, so that two elements of one row are never replaced by two elements of different rows. For if, say, a permutation $\pi$ of $P$ were to take $\alpha$ and $\alpha_1$ into $\beta$ and $\sigma$, then, since we may carry out the permutation $\pi$ [by a), \Go{\Here-s-1-149}{\S~149}] in the equation $\chi(\alpha) = \chi(\alpha_1)$, we would also have $\chi(\beta) = \chi(\sigma)$, contrary to the assumption
\NFolio{1}{484}that the values \Go{\Here-e-1-151-3}{(3)} are different from one another. Permutation groups $P$ with this property—that is, groups whose permuted elements can be divided into rows $A, B \dots S$ with the same number of elements in each, so that no permutation of $P$ takes two elements of the same row into elements of different rows—are called \Example{71}\emph{imprimitive}. The individual rows $A, B \dots S$ are called the \emph{systems of imprimitivity}. Permutation groups for which no such decomposition of the elements is possible are called \emph{primitive groups}.

A group may very well be imprimitive in more than one way and have quite different systems of imprimitivity. For example, the group of cyclic permutations of six elements $(1, 2, 3, 4, 5, 6)$ is imprimitive in two ways and has the systems of imprimitivity
\[A = 1, 3, 5, \quad B = 2, 4, 6\]
and
\[A = 1, 4, \quad B = 2, 5, \quad C = 3, 6.\]

Now that we have defined primitive and imprimitive groups, we can state what we proved above as follows:

1. \emph{An imprimitive field has an imprimitive group}.

The imprimitivity of the group gives us an important result for imprimitive fields.

Let us denote by
\[\psi(x, x_1, \dots x_{r-1})\]
a rational \emph{symmetric function} of the $r$ variables $x, x_1 \dots x_{r-1}$ and put
\Weq{}{4}{\begin{aligned}
\omega &= \psi(\alpha, \alpha_1 \dots \alpha_{r-1}) \\
\omega_1 &= \psi(\beta, \beta_1 \dots \beta_{r-1}) \\
& \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \ \cdot \\
\omega_{s-1} &= \psi(\sigma, \sigma_1 \dots \sigma_{r-1}).
\end{aligned}}
We are then to prove that $\omega$ can be expressed rationally in terms of $\Theta$, that is, that it is contained in the field $\Omega(\Theta)$. For
\Weq{e-1-151-5}{5}{\varphi(t)\left(\dfrac{\omega}{t - \Theta} + \dfrac{\omega_1}{t - \Theta_1} + \cdots + \dfrac{\omega_{s-1}}{t - \Theta_{s-1}}\right) = \Phi(t)}
\NFolio{1}{485}is an integral rational function of $t$, whose coefficients are rational functions of $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{n-1}$ that remain unchanged whenever a permutation of the group $P$ is carried out, because these permutations either leave the $\omega$ unchanged or permute them in the same way as the $\Theta$. By \Go{\Here-s-1-149}{\S~149} b), these coefficients are therefore contained in $\Omega$. If we then substitute the value $\Theta$ for the indeterminate $t$ in \Go{\Here-e-1-151-5}{(5)}, it follows, since $\varphi'(\Theta)$ is different from zero, that
\Weq{}{6}{\omega = \frac{\Phi(\Theta)}{\varphi'(\Theta)}.}

If we apply this to the coefficients of the product
\Weq{}{7}{(u - \alpha)(u - \alpha_1) \ldots (u - \alpha_{r-1}) = \varphi(u, \Theta),}
where $u$ denotes a variable, we find that this function of the $r^{\text{th}}$ degree, whose roots are $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$, can be expressed rationally in terms of $\Theta$.

Thus the quantity $\alpha$, which was originally a root of an equation of the $n^{\text{th}}$ degree in $\Omega$, is also a root of an equation of the $r^{\text{th}}$ degree whose coefficients depend rationally on a root of an equation of the $s^{\text{th}}$ degree. An equation $f(x) = 0$ with a root $\alpha$ having this property is called an \emph{imprimitive equation}.

We can also state what we have proved in this way:

2. \emph{The imprimitive field $\Omega(\alpha)$ of the $n^{\text{th}}$ degree becomes a field $\Omega'(\alpha)$ of the $r^{\text{th}}$ degree when the field $\Omega' = \Omega(\Theta)$ of the $s^{\text{th}}$ degree is adjoined to $\Omega$}.

We still want to see whether the imprimitivity of the group is a sufficient criterion for the imprimitivity of the field, that is, whether imprimitive elements can always be found in a field $\Omega(\alpha)$ with an imprimitive group.

So let $f(x) = 0$ now be an irreducible equation of the $n^{\text{th}}$ degree with an imprimitive group, and let \Go{\Here-e-1-151-1}{(1)} be the roots of this equation, divided into the rows \Go{\Here-e-1-151-2}{(2)} in such a way that the permutations of the group do not separate the elements of any of these rows.

We choose a symmetric function $\psi(x, x_1 \ldots x_{r-1})$ so that the values
\Weq{e-1-151-8}{8}{\Folio{1}{486}\begin{aligned} y &= \psi(\alpha, \alpha_1 \ldots \alpha_{r-1}) \\ y_1 &= \psi(\beta, \beta_1 \ldots \beta_{r-1}) \\ & \phantom{=} \; \cdots\cdots\cdots\cdots \\ y_{s-1} &= \psi(\sigma, \sigma_1 \ldots \sigma_{r-1}) \end{aligned}}
are all different from one another.

To see that this is possible, we can put, for example,
\Weq{}{9}{\begin{aligned} \psi(t, A) &= (t - \alpha)(t - \alpha_1) \ldots (t - \alpha_{r-1}), \\ \psi(t, B) &= (t - \beta)(t - \beta_1) \ldots (t - \beta_{r-1}), \\ & \phantom{=} \; \cdots\cdots\cdots\cdots \\ \psi(t, S) &= (t - \sigma)(t - \sigma_1) \ldots (t - \sigma_{r-1}), \end{aligned}}
and then (by \Go{\Here-s-1-143}{\S~143}, 1) a rational value can be found for $t$ for which these quantities all turn out different from one another. These values can therefore be taken for the $y$ in \Go{\Here-e-1-151-8}{(8)}.

If we now let $u$ stand for an independent variable and put
\Weq{}{10}{\varphi(u) = (u - y)(u - y_1) \ldots (u - y_{s-1}),}
then $\varphi(u)$, since its coefficients are left unchanged by the permutations of the group, is a function in $\Omega$ whose roots are the quantities $y$. \emph{It is moreover irreducible}, for it follows from the assumed transitivity of the group that if a rational function of $y$ vanishes for one of the values \Go{\Here-e-1-151-8}{(8)}, it must vanish for all the others as well.

If $\omega$ is any symmetric function of $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$, we consider the expression
\[\varphi(u) \left( \frac{\omega}{u - y} + \frac{\omega_1}{u - y_1} + \cdots + \frac{\omega_{s-1}}{u - y_{s-1}} \right),\]
which is an integral rational function of $u$ in $\Omega$. By setting $u = y$, just as above, we conclude that $\omega$ can be expressed rationally in terms of $y$, and so the function
\Weq{e-1-151-11}{11}{\psi(t, A) = \psi(t, y),}
whose roots are the quantities $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{r-1}$, can also be expressed rationally in terms of $y$.

\emph{The equation $\psi(t, A) = 0$ is also irreducible in the field $\Omega(y)$}; for if $\psi_1(t, y)$ is a rational divisor of $\psi(t, y)$ and
\[\Folio{1}{487}\psi_1(\alpha, y) = 0,\]
then by the transitivity of the group we can apply to this equation a permutation that takes $\alpha$ into any quantity of the row $A$, while leaving $y$ unchanged. Thus every root of $\psi(t, y)$ is also a root of $\psi_1(t, y)$, and so the two functions are identical.

The equation $f(x) = 0$ of the $n^{\text{th}}$ degree is therefore imprimitive in the sense defined above; that is, a root $\alpha$ of this equation can be regarded as a root of an equation of the $r^{\text{th}}$ degree whose coefficients depend on the root $y$ of an equation of the $s^{\text{th}}$ degree.

To prove that the field $\Omega(\alpha)$ is then also imprimitive (in the sense of \Go{\Here-s-1-144}{\S~144}), we still have to show that there are quantities in $\Omega(\alpha)$ that satisfy an irreducible equation of the $s^{\text{th}}$ degree.

We shall show that $y$ itself is such a quantity, that is, that $y$ can be expressed rationally in terms of $\alpha$ alone.

This, however, is very easy to see. By \Go{\Here-e-1-151-11}{(11)} we have
\Weq{}{12}{\psi(\alpha, y) = 0,}
while $\psi(\alpha, y_1),\Br  \ldots\Br  \psi(\alpha, y_{s-1})$ are different from zero. For if, say, $\psi(\alpha, y_1) = 0$, then $\alpha$ would be a root of the equation $\psi(t, y_1) = 0$ of the $r^{\text{th}}$ degree, whose roots, after all, are the quantities $\beta, \beta_1 \ldots \beta_{r-1}$, which are distinct from $\alpha$. Thus the two equations
\Weq{}{13}{\psi(\alpha, u) = 0, \quad \varphi(u) = 0}
have one and only one common root $u = y$. The greatest common divisor of these two functions is therefore linear in $u$, and it gives $y$ rationally in terms of the coefficients of $\varphi(u)$ and $\psi(\alpha, u)$, hence \emph{rationally in terms of} $\alpha$. This proves the converse of 1:

3. \emph{A primitive field has a primitive group}.

\UnitStart{c-1-14}{1}{Chapter 14. Application of permutation groups to equations.}{Volume I, Chapter 14}
\NextFolio{1}{488}\ChapterHead{Fourteenth Chapter.}{Application of permutation groups to equations.}
\WSec{1}{152}{The effect of permutation groups on functions of independent variables.}{The effect of permutation groups on functions of independent variables.}
The results of the preceding chapter show that, if we are to go deeper into algebra, we need to study permutation groups more closely. We first set down some general theorems about them, which will be the basis for what follows\footnote{For the theory of permutations, the following are especially worth mentioning: Cauchy, ``Journal de l'École polytechn. X. cah. (1815)'' (several papers). ``C. Jordan, Traité des substitutions et des équations algébriques'', Paris 1870. Netto, ``Substitutionentheorie und ihre Anwendung auf die Algebra.'' Leipzig 1882.}.

Let
\Weq{}{1}{u,\ u_1,\ u_2 \ldots u_{m-1}}
be a system of independent symbols (variables), and let
\Weq{}{2}{\psi(u,\ u_1,\ u_2 \ldots u_{m-1})}
be an integral rational function of them with coefficients from an arbitrary field.

Two such functions $\psi$ are to be considered equal only if corresponding terms have the same coefficients when the expressions are arranged in powers and products of the $u$.

\NFolio{1}{489}If we subject the indices of the variables $u$, or, what amounts to the same thing, the $u$ themselves, to a permutation $\pi$, the function $\psi$ may change or it may remain unchanged. If it remains unchanged, we say that \emph{it admits the permutation $\pi$}. If it admits all $\Pi(m)$ possible permutations, it is symmetric and can be expressed in terms of the symmetric fundamental functions (\Go{\Here-s-1-44}{\S~44}). At the opposite extreme, the function takes a different value for each of the $\Pi(m)$ arrangements. In general, some permutations leave the function $\psi$ unchanged and others change it. We now state the theorem:

1. \emph{The collection of all permutations of the $u, u_1, u_2 \ldots u_{m-1}$ that leave an integral function $\psi(u, u_1, u_2 \ldots u_{m-1})$ unchanged is a permutation group}.

To prove it, suppose $\pi$ is one of the permutations that leaves $\psi$ unchanged, which we express by
\[\psi = \psi_\pi.\]
Now since the $u$ are independent variables, this identity must remain true when the variables are subjected to any permutation $\pi'$. But applying $\pi'$ to $\psi_\pi$ has the same effect as applying the composed permutation $\pi\pi'$ to $\psi$. It follows that
\[\psi_{\pi'} = \psi_{\pi\pi'},\]
and if now
\[\psi = \psi_{\pi'},\]
it follows that
\[\psi = \psi_{\pi\pi'};\]
that is, if the function $\psi$ is left unchanged by the permutations $\pi$ and $\pi'$, it is also left unchanged by $\pi\pi'$. By the definition of a group, this proves the theorem we stated.

This gives us a way to form permutation groups: we take any function of $m$ variables and find all the permutations that leave such a function unchanged. We shall see later that all permutation groups can be formed in this way.

\NFolio{1}{490}2. \emph{If}
\[P = \pi,\ \pi',\ \pi'',\ \pi''' \ldots\]
\emph{is a group of permutations of $m$ elements and $\pi_1$ is any one of them, then the system}
\[P_1 = \pi\pi_1,\ \pi'\pi_1,\ \pi''\pi_1,\ \pi'''\pi_1 \ldots,\]
\emph{agrees exactly with $P$ apart from the order}.

For the permutations in $P_1$, which are as numerous as the permutations of $P$, are certainly all among the permutations of $P$, since $P$ is a group (\Go{\Here-s-1-148}{\S~148}, 3). Moreover, the permutations of $P_1$ are all different from one another (by \Go{\Here-s-1-148}{\S~148}, 2), so $P$ and $P_1$ are identical apart from the order. We can likewise show that
\[P_1' = \pi_1\pi,\ \pi_1\pi',\ \pi_1\pi'',\ \pi_1\pi''', \ldots\]
is identical with $P$.

From this we get the following theorems:

3. \emph{Every permutation group contains the identity permutation}.

For $\pi_1$ itself must occur among the permutations of $P_1$, and if $\pi_0\pi_1 = \pi_1$, then (by \Go{\Here-s-1-148}{\S~148}, 2) $\pi_0$ is the identity permutation.

4. \emph{A permutation group $P$ contains the inverse of each of its permutations}.

For by 3 the identity permutation must occur in $P_1$. But if $\pi\pi_1$ is the identity permutation, then $\pi = \pi_1^{-1}$. Here $\pi_1$ can be any permutation from $P$.

If we replace the variables $u, u_1 \ldots u_{m-1}$ by particular quantities $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$, whether numerical values or quantities of some field, theorem 1 no longer holds in general. For example, if we take $m = 3$ and impose the relation $2\alpha_2 = \alpha + \alpha_1$ on the three quantities $\alpha, \alpha_1, \alpha_2$ without restricting them any further, then the function $\alpha_1 - \alpha_2$ is left unchanged only by the identity permutation and by the permutation
\[\begin{pmatrix} 0, & 1, & 2 \\ 1, & 2, & 0 \end{pmatrix}.\]

\NFolio{1}{491}But these two permutations do not form a group, because the permutation
\[\begin{pmatrix} 0, & 1, & 2 \\ 2, & 0, & 1 \end{pmatrix}\]
that results from repeating the latter is not among them.

For these functions we now have the following theorem:

5. \emph{If $P$ is a permutation group on $m$ digits, and $\alpha, \alpha_1 \dots \alpha_{m-1}$ are any quantities distinct from one another, then there are rational functions of the $\alpha$, even with rational coefficients, that do not change when a permutation of the group $P$ is applied to the indices of $\alpha$, and that do change when a permutation not belonging to $P$ is applied}.

To prove it, we take a function
\[\varrho = \Phi(\alpha, \alpha_1 \dots \alpha_{m-1})\]
of the kind we considered in \Go{\Here-s-1-143}{\S~143}, which takes $\Pi(m)$ different values when the $\alpha$ are interchanged in all possible ways.

If we denote the values that $\varrho$ takes when we apply the permutations of a group $P$ by
\Weq{e-1-152-1-2}{1}{\varrho, \varrho_1 \dots \varrho_{\mu-1},}
then by theorem 2 these quantities are permuted only among themselves when a permutation $\pi_1$ from the group $P$ is applied to all of them at once. For applying the permutation $\pi_1$ to all the functions \Go{\Here-e-1-152-1-2}{(1)} has the same effect as applying the permutations in $P_1$ to $\varrho$. But by 2, $P_1$ is identical with $P$ apart from the order.

Thus if $t$ denotes a variable, the function
\Weq{}{2}{\psi = (t - \varrho)(t - \varrho_1) \dots (t - \varrho_{\mu-1})}
remains unchanged whenever a permutation from $P$ is applied. Now if a permutation not contained in $P$ takes the quantities \Go{\Here-e-1-152-1-2}{(1)} into
\Weq{}{3}{\varrho', \varrho_1' \dots \varrho_{\mu-1}',}
then at least $\varrho'$ certainly does not occur among the quantities \Go{\Here-e-1-152-1-2}{(1)}, and consequently
\[\psi_1 = (t - \varrho')(t - \varrho_1') \dots (t - \varrho_{\mu-1}')\]
\NFolio{1}{492}is not identical with $\psi$. We can therefore (by \Go{\Here-s-1-143}{\S~143}, 1) give $t$ a rational value for which $\psi$ differs from every function formed in the same way as $\psi_1$.

Of course these considerations also apply when independent variables take the place of the $\alpha$.

A function that admits all the permutations of a group $P$, while changing under all permutations not belonging to $P$, is called a \emph{function belonging to the group $P$}.

The symmetric functions belong to the group $P_0$ that comprises \emph{all} permutations of $m$ digits. This is why it is also called the \emph{symmetric group}.

A function $\varrho$ that belongs to the group consisting of the identity permutation alone can be used to denote the permutations unambiguously; for there is only one permutation $\pi'$ that takes $\varrho$ into $\varrho'$. So we can use the symbol
\[\pi' = (\varrho, \varrho')\]
for this permutation, and thus
\[(\varrho, \varrho), \quad (\varrho, \varrho'), \quad (\varrho, \varrho'') \dots\]
denote all the permutations of the $m$ digits unambiguously.

\WSec{1}{153}{Decomposition of permutations into transpositions and into cycles.}{Decomposition of permutations into transpositions and into cycles.}
In the second chapter, in connection with determinants, we already mentioned that any permutation can be composed from a sequence of transpositions, that is, interchanges of just two digits. We denote such transpositions by writing the digits in question next to each other; for example, $(0,1)$ denotes the interchange of the digits 0 and 1.

A transposition carried out twice leads to the identity, so every transposition is its own inverse. Now if
\[\pi = \begin{pmatrix} 0, & 1, & 2 \dots m-1 \\ a_0, & a_1, & a_2 \dots a_{m-1} \end{pmatrix}\]
is any permutation of $m$ digits, then
\[\pi(m-1, a_{m-1}) = \pi_1\]
is a permutation that leaves $m-1$ unchanged and can therefore be represented by
\[\Folio{1}{493}\begin{pmatrix} 0, & 1, & 2 \dots m-2 \\ b_0, & b_1, & b_2 \dots b_{m-2} \end{pmatrix},\]
so it is a permutation of at most $m-1$ digits. Since we also have
\[\pi = \pi_1(m-1, a_{m-1}),\]
it follows by complete induction

1. \emph{that every permutation can be decomposed into transpositions (and in infinitely many different ways)}.

And from this it follows further:

2. \emph{If a permutation group on $m$ digits contains all transpositions with a fixed digit, for example}
\[(0,1), (0,2) \dots (0, m-1),\]
\emph{then it is identical with the symmetric group}.

For, as we can see from the composition
\[(1,2) = (0,1)(0,2)(0,1),\]
such a group also contains all the other transpositions, and by 1 all the permutations of the symmetric group can be composed from them.

A permutation $\pi$ is called \emph{cyclic} if the digits can be arranged in a sequence so that $\pi$ takes each digit into the next and the last back into the first, as in the example
\[\begin{pmatrix} 0, & 1, & 2 \dots m-2, & m-1 \\ 1, & 2, & 3 \dots m-1, & 0 \end{pmatrix};\]
such cyclic permutations are denoted more simply by writing the digits of the cycle next to each other, as
\[(0, 1, 2 \dots m-1).\]

It makes no difference which digit we start with; we could therefore also write
\[(1, 2 \dots m-1, 0)\]
for it. We now have the following theorem:

3. \emph{Every permutation $\pi$ can be decomposed, in just one way, into a sequence of cyclic permutations, no two of which have a digit in common}.

\NFolio{1}{494}For if
\Weq{e-1-153-1}{1}{\pi = \begin{pmatrix} 0, & 1, & 2 \dots m-1 \\ a_0, & a_1, & a_2 \dots a_{m-1} \end{pmatrix},\Sic{1x107}}
start with any digit, say 0, and continue the sequence
\Weq{e-1-153-2}{2}{0, \quad a_0 = b, \quad a_b = c \dots}
until a digit is encountered a second time. The first digit to recur must be 0, since the digit preceding any given digit in the sequence \Go{\Here-e-1-153-2}{(2)} is uniquely determined by \Go{\Here-e-1-153-1}{(1)}. The digits
\Weq{}{3}{(0, b, c \dots)}
then form a first cycle. If this has not exhausted all $m$ digits of \Go{\Here-e-1-153-1}{(1)}, pick one of those that remain and do the same, until all $m$ digits of \Go{\Here-e-1-153-1}{(1)} have been put into cycles. Since in each such cycle the digit before and the digit after any given digit are entirely determined by \Go{\Here-e-1-153-1}{(1)}, the cycles themselves are uniquely determined as well. But in the \emph{notation} for $\pi$ in terms of the cycles, we can not only arrange the different cycles in any order but also start each cycle with any of its digits. A digit that is left unchanged forms a one-element cycle of its own.

Let us take an example at random, which makes the procedure clear at once:
\[\pi_1 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 2, & 3, & 6, & 7, & 1, & 4, & 5, & 0 \end{pmatrix} = (0, 2, 6, 5, 4, 1, 3, 7)\]
\[\Tight \pi_2 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 4, & 2, & 1, & 3, & 5, & 7, & 0, & 6 \end{pmatrix} = (0, 4, 5, 7, 6)(1, 2)(3)\]
\[\Tight \pi_3 = \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7 \\ 7, & 2, & 3, & 6, & 5, & 0, & 1, & 4 \end{pmatrix} = (0, 7, 4, 5)(1, 2, 3, 6).\]

Writing the cycles next to one another amounts to composition in the same sense as before, with just this to add: permutations that have no digit in common can always be interchanged in a composition.

One-element cycles, which change nothing, are often left out of the notation as well.

\NFolio{1}{495}Considering the decomposition of permutations into cycles and into transpositions together gives us a proof of the division of permutations into two classes, which we already encountered in the second chapter when we dealt with determinants.

If $\tau$ denotes a transposition and $\pi$ is any permutation, the composed permutation $\tau\pi$ has one more or one fewer cycle than $\pi$. The two digits interchanged by $\tau$ may occur either in the same cycle of $\pi$ or in two different cycles. Suppose $\gamma = (1, 2 \dots a, a + 1 \dots b)$ is a cycle in $\pi$ and $\tau$ contains two digits from $\gamma$, say $\tau = (1, a)$. Then
\[\tau\gamma = (1, a + 1 \dots b)\ (2, 3 \dots a);\]
that is, composing $\gamma$ with $\tau$ splits it into two cycles, while $\tau$ does not affect the other cycles.

But if the two digits of $\tau$ occur in two different cycles of $\pi$, let these two cycles be
\[\gamma = (1, 2, 3 \dots a), \quad \gamma' = (1', 2', 3' \dots a')\]
and let $\tau = (1, 1')$. Then
\[\tau\gamma\gamma' = (1, 2', 3' \dots a', 1', 2, 3 \dots a);\]
that is, the two cycles $\gamma$, $\gamma'$ are joined into a single cycle by $\tau$, while the other cycles again remain unchanged.

Thus if we have represented a permutation $\pi$ of $m$ digits consisting of $\nu$ cycles (counting the one-element cycles) by $\mu$ transpositions, we can turn it into the identity permutation, which consists of $m$ one-element cycles, by composing it with these $\mu$ transpositions in reverse order. In all, then, we have gained $m - \nu$ cycles, and since each transposition corresponds to a cycle gained or lost, we must have $\mu \equiv m - \nu \pmod{.\ 2}$; that is, $\mu$ is even or odd according as $m - \nu$ is even or odd. But this last number depends only on the permutation $\pi$, not on how we decompose it into transpositions. We thus have the theorem:

\NFolio{1}{496}4. \emph{The permutations of $m$ digits fall into two kinds, those that can be decomposed into an even number of transpositions and those that can be decomposed into an odd number}.

Each of these two kinds contains the same number of permutations, namely $\frac{1}{2}\Pi(m)$; for composing with a fixed transposition takes every permutation of the first kind into one of the second kind and vice versa.

The composition of two permutations of the same kind always gives a permutation of the first kind, whereas composing a permutation of the first kind with one of the second gives a permutation of the second kind, as we can see at once by decomposing them into transpositions. It follows that:

5. \emph{The permutations of the first kind form a group}.

Let us call a function of $m$ variables $u_0, u_1 \dots u_{m-1}$, or of $m$ distinct quantities $\alpha_0,\Br  \alpha_1 \dots\Br  \alpha_{m-1}$, that changes sign when two of the variables are interchanged, such as the product of all the differences
\[(u_0 - u_1)(u_0 - u_2) \dots (u_0 - u_{m-1})\]
\[\Tight (u_1 - u_2) \dots (u_1 - u_{m-1})\]
\[\Tight \cdots\cdots\cdots\cdots,\]
an \Example{7}\emph{alternating function}. Then such a function is left unchanged by permutations of the first kind, while a permutation of the second kind changes it, namely, into its negative. Thus the alternating functions \emph{belong} to the group of permutations of the first kind.

Just as we earlier called the group to which the symmetric functions belong the symmetric group, we call the group of permutations of the first kind, to which the alternating functions belong, the \emph{alternating group}. We call the group consisting of the identity permutation alone the \emph{identity group}, or the \emph{unit group}.

A cyclic permutation of $n$ elements can be decomposed into $n - 1$ transpositions, as we can see from the composition
\[(1, 2, 3 \dots n) = (1, 2)(1, 3) \dots (1, n),\]
\NFolio{1}{497}and it follows that a cyclic permutation belongs to the first or the second kind according as the number of digits is odd or even.

Just as every permutation can be composed from transpositions, every permutation of the first kind can be composed from three-element cycles. It is enough to prove this for each pair of transpositions, since every permutation of the first kind can be composed from such pairs. Now
\[(0, 1)(0, 2) = (0, 1, 2)\]
and
\[(0, 3)(1, 2) = (0, 1, 2)(0, 1, 3),\]
which show that the assertion is true, since the two transpositions in a pair have either one digit or none in common. Thus:

6. \emph{All permutations of the first kind can be decomposed (in infinitely many ways) into cyclic permutations of three elements}.

From 6 it follows further:

7. \emph{A permutation group containing all three-element cyclic permutations with two fixed digits must contain the whole alternating group}.

For from the cycles $(0, 1, 2),\Br  (0, 1, 3),\Br  (0, 1, 4) \dots\Br  (0, 1, m - 1)$ we can compose all three-element cycles and hence, by 6, all permutations of the first kind, as we see from the compositions
\[(1, 0, 2) = (0, 1, 2)(0, 1, 2),\]
\[\Tight (0, 2, 3) = (0, 1, 2)(1, 0, 3)(1, 0, 2),\]
\[\Tight (1, 3, 4) = (1, 0, 3)(0, 1, 4)(0, 1, 3)\]
\[\Tight (2, 3, 4) = (1, 0, 2)(1, 3, 4)(0, 1, 2).\]

8. \emph{If $m$ is greater than 4, then a permutation group that contains all permutations $(0, 1)(2, 3)$ composed of two transpositions with no digit in common is divisible by the alternating group}.

For
\[(0, 1, 2) = (0, 1)(3, 4)(3, 4)(0, 2),\]
\NFolio{1}{498}and so if, besides the four digits 0, 1, 2, 3, there is a fifth, 4, we can compose all three-element cycles from pairs of transpositions of the form $(0, 1)(3, 4)$.

To this we add the proofs of two more important theorems about transitive permutation groups:

9. \emph{If a transitive permutation group on $m$ digits contains a single transposition, it is either the symmetric group or imprimitive}.

Let $P$ be the given group, let the $m$ digits it permutes be $0, 1, 2 \dots m - 1$, and suppose that the transposition $(0, 1)$ occurs in it. Let it contain the transpositions
\[(0, 1), (0, 2), (0, 3), \dots (0, \mu - 1)\]
but no other transposition with the digit 0. Now if $\mu = m$, then by 2, $P$ is the symmetric group. But if $\mu < m$, then by the same theorem $P$ contains all permutations of the digits
\[M = 0, 1, 2 \dots \mu - 1.\]

It follows that $P$ cannot contain a transposition of one of the digits $0, 1, 2, 3 \dots \mu - 1$ with another digit, say with $\mu$. For if $(1, \mu)$ occurs in $P$, then $(0, \mu) = (0, 1)(1, \mu)(0, 1)$ also occurs in it, contrary to the assumption.

Now if $P$ is transitive, there is a permutation $\pi$ in it that takes the digit 0 into a digit not in the system $M$, say into $\mu$, and then $\pi$ cannot take any of the digits of $M$ into a digit of $M$. For if, for example, 1 goes into $r$, then
\[\pi^{-1}(0, 1)\pi = (\mu, r),\]
and if $r$ belongs to $M$, then, as we have seen, $(\mu, r)$ cannot occur in $P$. Thus every permutation of $P$ either interchanges the digits of the system $M$ only among themselves or takes them into the digits of an entirely separate system $M'$, and all the permutations of the digits of $M'$ also occur in $P$.

If $M$ and $M'$ do not yet exhaust all the digits, then there is a permutation in $P$ that takes $M$ into a third system $M''$, which again cannot have any digit in common with $M$ or with $M'$.

\NFolio{1}{499}For let $\alpha$ denote any one of the digits $0, 1, 2, \ldots m - 1$\Sic{1x108}, and denote by $\alpha_\pi$ and $\alpha_{\pi'}$ the digits into which $\alpha$ goes under $\pi$ and under $\pi'$. Then $\alpha_{\pi\pi'}$ is the digit into which $\alpha_\pi$ goes under $\pi'$, or $\alpha$ under $\pi\pi'$. If $\alpha, \beta, \gamma \ldots$ are the digits of the system $M$, then
\[\begin{gathered}
\pi'^{-1}(\alpha, \beta) \pi' = (\alpha_{\pi'}, \beta_{\pi'}) \\
\pi\pi'^{-1}(\alpha, \beta) \pi'\pi^{-1} = (\alpha_{\pi'\pi^{-1}}, \beta_{\pi'\pi^{-1}}) = (\gamma, \delta).
\end{gathered}\]

Now if $\alpha_{\pi'} = \gamma_\pi$ is contained in $M'$, then $\alpha_{\pi'\pi^{-1}} = \gamma$ is contained in $M$, and consequently $\beta_{\pi'\pi^{-1}} = \delta$ must likewise be contained in $M$, since the transposition $(\gamma, \delta)$ occurs in $P$. Consequently $\alpha_{\pi'} = \gamma_\pi$ and $\beta_{\pi'} = \delta_\pi$; that is, if one of the digits of $M''$ is contained in $M'$, then $M'$ and $M''$ must be identical.

Thus all the digits $0, 1 \ldots m - 1$ fall into systems $M, M', M'' \ldots$ of $\mu$ digits each\Sic{1x109}, which $P$ permutes imprimitively; that is, the group $P$ is imprimitive.

If $m$ is a prime number, there are no imprimitive permutation groups; thus in this case a transitive group containing a transposition can only be the symmetric group.

In just the same way we conclude from theorem 7:

10. \emph{If a transitive permutation group on $n$ digits contains a three-element cycle, it contains the whole alternating group or is imprimitive}.

For if the group $P$ contains the three-element cycles
\[(0, 1, 2), (0, 1, 3) \ldots (0, 1, m - 1)\]
but no other with the digits $0, 1$, then by 7 it contains the whole alternating group on the digits $M = 0, 1, 2 \ldots m - 1$. Now if $m < n$, no three-element cycle can occur in $P$ that connects one or two of the digits of $M$ with other digits. For if $P$ contains, for example, $(0, m, m + 1)$, then, as we can see from the compositions
\[(0, 2, 1) (0, m, m + 1) (0, 1, 2) = (1, m, m + 1),\]
it also contains $(1, m, m + 1),\Br  \ldots\Br  (m - 1, m, m + 1)$, and hence by 7 the whole alternating group on the digits $0, 1, 2 \ldots m + 1$, contrary to the assumption. So the $n$ digits of $P$ fall, as before, into several systems of imprimitivity $M, M', M'' \ldots$. We can add

\NFolio{1}{500}11. \emph{that if the imprimitive case occurs, the group $P$ contains the whole symmetric group in case 9, and the whole alternating group in case 10, for each individual system of imprimitivity}.

We write repeated compositions of one and the same permutation with itself as powers. Thus if $\pi$ is any permutation, the same permutation must recur among the successive powers
\[\pi^0, \pi^1, \pi^2, \pi^3 \ldots,\]
where $\pi^0 = 1$ denotes the identity permutation. But from $\pi^\mu = \pi^{\mu+e}$ it follows that $\pi^e = 1$. If $e$ is the least positive exponent for which $\pi^e = 1$, then the permutations
\Weq{e-1-153-4}{4}{1, \pi, \pi^2 \ldots \pi^{e-1}}
are all different from one another, and as we continue with $\pi^e,\Br  \pi^{e+1},\Br  \ldots \pi^{2e-1} \ldots$ they repeat periodically in the same order. The sequence \Go{\Here-e-1-153-4}{(4)} is called the \emph{period of the permutation} $\pi$, and $e$ is called the \emph{order of} $\pi$. The period of $\pi$ forms a group, since composing any two of its elements gives an element of the same period.

If $\pi$ is a cyclic permutation
\[\pi = (0, 1, 2 \ldots n - 1),\]
then for even $n$ we have
\[\pi^2 = (0, 2, 4 \ldots n - 2) (1, 3 \ldots n - 1)\]
and for odd $n$
\[\pi^2 = (0, 2, 4 \ldots n - 1, 1, 3 \ldots n - 2),\]
and the order of $\pi$ in both cases is $n$.

If $\pi$ is decomposed into several cycles, the order of $\pi$ is the least common multiple of the numbers of elements in the individual cycles, for example
\[\pi = (0, 1) (2, 3, 4), \; \pi^2 = (0) (1) (2, 4, 3), \; \pi^3 = (0, 1) (2) (3) (4),\]
\[\Tight \pi^4 = (0), (1), (2, 3, 4), \; \pi^5 = (0, 1), (2, 4, 3), \; \pi^6 = 1.\]

If $\pi$ occurs in any permutation group $P$, then $P$ contains the whole period of $\pi$.

\NextFolio{1}{501}\WSec{1}{154}{Divisors of groups. Cosets and conjugate groups.}{Divisors of groups. Cosets and conjugate groups.}
We saw in \Go{\Here-s-1-152}{\S~152} that a function of $m$ independent variables always determines a permutation group on $m$ digits, but that this is not always true if particular quantities are put in place of the independent variables. Galois theory, however, reconciles this difference, or at least reduces it to its essence. Now let $F(x) = 0$ be any equation of the $m^{\text{th}}$ degree in a given field $\Omega$, with the distinct roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$.

We shall denote the normal field
\[\Omega(\varrho) = \Omega(\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1})\]
by $N$.

By the Galois group $P$ of the field $N$ or of the equation $F(x) = 0$ we can mean (by \Go{\Here-s-1-146}{\S~146}, 149) either the group of substitutions of the field $N$ or the isomorphic permutation group on the indices of the $\alpha$.

Let $p$ be the order of $P$, and let us denote the operations of $P$ (whether substitutions of $N$ or permutations of the $\alpha$) by
\Weq{}{1}{P = \pi,\ \pi_1,\ \pi_2, \ldots \pi_{p-1}.}
If the system $Q$ of permutations in $P$
\Weq{e-1-154-2}{2}{\varkappa,\ \varkappa_1,\ \varkappa_2, \ldots \varkappa_{q-1}}
forms a group on its own, so that any two elements of $Q$, composed with one another, again give an element of $Q$, the group $Q$ is called \emph{a divisor of} $P$\footnote{Also called a subgroup.}. We first derive an important general theorem about the divisors of a group.

If the order $q$ of the divisor is less than the order $p$ of $P$, we take an element $\pi_1$ in $P$ that is not in $Q$ and form the system
\Weq{e-1-154-3}{3}{Q\,\pi_1 = \varkappa\,\pi_1,\ \varkappa_1\,\pi_1 \ldots \varkappa_{q-1}\,\pi_1,}
\NFolio{1}{502}which we represent as the symbolic product $Q\pi_1$. The elements of \Go{\Here-e-1-154-3}{(3)} are distinct both from one another and from the elements of $Q$: for $\varkappa_1\pi_1 = \varkappa_2\pi_1$ would imply $\varkappa_1 = \varkappa_2$, and $\varkappa = \varkappa_1\pi_1$ would imply $\pi_1 = \varkappa_1^{-1}\varkappa$, which is impossible if $\pi_1$ does not belong to $Q$. The elements of $Q\pi_1$ do not form a group, for otherwise we would have to have $\varkappa_1\pi_1\varkappa_2\pi_1 = \varkappa_3\pi_1$, or $\pi_1 = \varkappa_1^{-1}\varkappa_3\varkappa_2^{-1}$, which would again require $\pi_1$ to be in $Q$.

We call the system $Q\pi_1$ a \Example{103}\emph{coset} of $Q$ (within $P$). The coset remains unchanged as a whole if $\pi_1$ is replaced by any element $\varkappa\pi_1$ of $Q\pi_1$, because $Q\varkappa$ is identical with $Q$.

If we call every system $Q\pi$ a coset, so that $Q$ itself is counted among them, then we can show that two cosets either are \emph{completely identical} or \emph{have no element in common}. For let $Q\pi_1$, $Q\pi_2$ be two cosets, and suppose $\varkappa_1\pi_1 = \varkappa_2\pi_2$, where $\varkappa_1, \varkappa_2$ are two elements of $Q$. Then, on setting $\varkappa = \varkappa_2^{-1}\varkappa_1$, it follows that $\pi_2=\varkappa\pi_1$\Sic{1x110}. But since $\varkappa$ belongs to $Q$ and hence $Q\varkappa = Q$, it follows that
\[Q\pi_2 = Q\varkappa\pi_1 = Q\pi_1.\]

If \Go{\Here-e-1-154-2}{(2)} and \Go{\Here-e-1-154-3}{(3)} do not yet exhaust the group $P$, we can form a further coset $Q\pi_2$, and we can go on forming cosets until $P$ is decomposed entirely into cosets. Since each of these cosets contains $q$\Sic{1x111} elements, we get Cauchy's important fundamental theorem:

1. \emph{The order of a divisor of a group $P$ is a divisor of the order of $P$}.

As a special case, this says that the \emph{order of an element of the group} (\Go{\Here-s-1-153}{\S~153}) \emph{is always a divisor of the order of the group}.

We can express the decomposition of $P$ into its cosets very aptly (following Galois) by the symbolic equation
\Weq{e-1-154-4}{4}{P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{j-1},}
where
\Weq{}{5}{p = jq.}
We call the quotient $j$ the \Example{73}\emph{index of the divisor} $Q$. This number expresses nothing peculiar to the group $Q$ itself, but only a relation of $Q$ to $P$.

\NFolio{1}{503}Since, as we have already seen, two cosets of $Q$ are either completely identical or have no element in common, we can state a further theorem:

2. \emph{If $\pi$ is any permutation from $P$, then the system of cosets}
\[Q\pi,\ Q\pi_1\pi,\ Q\pi_2\pi\ldots Q\pi_{j-1}\pi\]
\emph{differs from the system}
\[Q,\ Q\pi_1,\ Q\pi_2\ldots Q\pi_{j-1}\]
\emph{only in its order}.

We extend the name coset to systems of the form $\pi Q$, and we can also decompose $P$ into such systems. In particular, decomposition \Go{\Here-e-1-154-4}{(4)} gives us the second decomposition
\[P = Q + \pi_1^{-1}Q + \pi_2^{-1}Q + \cdots \pi_{j-1}^{-1}Q.\]
For if $\pi_1$ does not occur in $Q$, neither does $\pi_1^{-1}$, and we get a first coset $\pi_1^{-1}Q$. Then if $\pi_2$ does not occur in $Q\pi_1$, neither does $\pi_2^{-1}$ occur in $\pi_1^{-1}Q$; for $\pi_2^{-1} = \pi_1^{-1}\varkappa$ would imply $\pi_2 = \varkappa^{-1}\pi_1$, and so on.

We give preference here to decomposition \Go{\Here-e-1-154-4}{(4)} because of what it means for the algebraic problem, as we shall see in a moment.

We call a quantity $\psi$ of the field $N$ \emph{a quantity belonging to the group $Q$} (adding ``within $P$'' if necessary) if $\psi$ does not change when any one of the operations of $Q$ is applied to it, but does change when any other operation from $P$ is applied. As we can see, this extends the notion of belonging somewhat beyond the one laid down in \Go{\Here-s-1-152}{\S~152}, in that permutations outside $P$ are not considered at all here. But if $P$ is the symmetric group, the two definitions coincide.

With this definition of belonging, the following theorems now hold generally.

3. \emph{Every divisor $Q$ of $P$ has quantities in $N$ that belong to it, and every quantity in $N$ belongs to a definite divisor $Q$ of $P$}.

The first part of the theorem has already been proved in \Go{\Here-s-1-152}{\S~152}, 5. For if a function of the quantities $\alpha$ belongs to a group $Q$ within the symmetric
\NFolio{1}{504}group, it also belongs to $Q$ within any other group $P$ of which $Q$ is a divisor.

The second part, however, follows from the fundamental properties of the Galois group.

To see this, let us introduce the following notation. When any permutation $\pi$ of the group $P$ is applied to a function $\psi$ of the field $N$, let $\psi$ go into $\psi(\pi)$. Applying a permutation $\pi'$ to $\psi(\pi)$ has the same effect as applying the composed permutation $\pi\pi'$ to $\psi$; that is,
\Weq{}{6}{\psi(\pi)(\pi') = \psi(\pi\pi').}

Now if $\psi$ remains unchanged under the permutation $\varkappa$, then
\[\psi = \psi(\varkappa),\]
and by \Go{\Here-s-1-149}{\S~149}, a), any permutation $\pi$ from the group $P$ can be applied to this equation. This gives
\[\psi(\pi) = \psi(\varkappa\pi).\]

Therefore if $\psi(\pi)$ is also equal to $\psi$, then $\psi(\varkappa\pi) = \psi$ too; that is, the permutations that leave $\psi$ unchanged form a group, as was to be proved.

If $\psi$ is a function in $N$ belonging to the group $Q$, so that
\Weq{e-1-154-7}{7}{\psi(\varkappa) = \psi(\varkappa_1) = \cdots = \psi(\varkappa_{q-1}) = \psi,}
and $\pi_1$ is any permutation of $P$ not belonging to $Q$, then we can apply $\pi_1$ to equations \Go{\Here-e-1-154-7}{(7)} and get
\[\psi(\varkappa\pi_1) = \psi(\varkappa_1\pi_1) = \cdots = \psi(\varkappa_{q-1}\pi_1) = \psi_1,\]
and $\psi_1$ is different from $\psi$. Conversely, if for some $\pi$ we have
\Weq{e-1-154-8}{8}{\psi_1 = \psi(\pi) = \psi(\varkappa\pi_1),}
then $\pi$ must occur among the substitutions
\Weq{e-1-154-9}{9}{Q\pi_1 = \varkappa\pi_1,\ \varkappa_1\pi_1,\ldots \varkappa_{q-1}\pi_1;\Sic{1x112}}
for if we apply $\pi^{-1}$ to \Go{\Here-e-1-154-8}{(8)}, it follows that $\varkappa\pi_1\pi^{-1}$ must be in $Q$, say equal to $\varkappa_1$. But then it follows that
\[\pi = \varkappa_1^{-1}\varkappa\pi_1,\]
which is indeed contained in \Go{\Here-e-1-154-9}{(9)}.

We can accordingly state the following theorem:

4. \emph{All permutations of a coset $Q\pi$, and}
\NFolio{1}{505}\emph{no other operation from $P$, take a function $\psi$ belonging to $Q$ into a definite quantity $\psi_1$ different from $\psi$}.

Accordingly, just as many functions $\psi$ correspond to the $j$ cosets, namely
\Weq{e-1-154-10}{10}{\psi,\ \psi_1,\ \psi_2\ldots\psi_{j-1},}
and from theorem 2 we get the theorem:

5. \emph{The quantities \Go{\Here-e-1-154-10}{(10)} undergo a permutation when one and the same operation $\pi$ from $P$ is applied to all of them at once}.

For we can represent the quantities \Go{\Here-e-1-154-10}{(10)} as
\[\psi(\varkappa),\ \psi(\varkappa\pi_1),\ \psi(\varkappa\pi_2),\ldots \psi(\varkappa\pi_{j-1}),\]
and when $\pi$ is applied to them they become
\[\psi(\varkappa\pi),\ \psi(\varkappa\pi_1\pi),\ \psi(\varkappa\pi_2\pi),\ldots \psi(\varkappa\pi_{j-1}\pi),\]
where $\varkappa$ and $\pi$ are arbitrary permutations from $Q$ and $P$. But in each of the two sequences
\[\begin{aligned}
&\varkappa,\ \varkappa\pi_1,\ \varkappa\pi_2\ldots\varkappa\pi_{j-1}\\
&\varkappa\pi,\ \varkappa\pi_1\pi,\ \varkappa\pi_2\pi\ldots\varkappa\pi_{j-1}\pi
\end{aligned}\]
there occurs one and only one permutation from each of the cosets \Go{\Here-e-1-154-4}{(4)}.

The functions \Go{\Here-e-1-154-10}{(10)}, which, as we have seen, are all different from one another, are called \emph{conjugate functions}.

From what precedes, we can easily form the groups to which the individual functions \Go{\Here-e-1-154-10}{(10)} belong. For example, $\psi_1 = \psi(\pi_1)$, and if $\pi$ is a permutation from $P$ that leaves $\psi_1$ unchanged, we must have
\[\psi(\pi_1\pi) = \psi(\pi_1).\]
But we can apply to this equation the permutation $\pi_1^{-1}$, which is contained in $P$, giving
\[\psi(\pi_1\pi\pi_1^{-1}) = \psi;\]
that is, $\pi_1\pi\pi_1^{-1}$ must belong to $Q$. If we set it equal to $\varkappa$, it follows that
\Weq{}{11}{\pi = \pi_1^{-1}\varkappa\pi_1.}
Conversely, if $\pi$ has this form, then
\[\psi_1(\pi) = \psi(\pi_1\pi) = \psi(\pi_1\pi_1^{-1}\varkappa\pi_1) = \psi(\varkappa\pi_1) = \psi_1,\]
so $\psi_1$ admits this permutation. We can therefore represent the group to which $\psi_1$ belongs by the symbol
\[\pi_1^{-1}Q\pi_1,\]
\NFolio{1}{506}which does indeed give a group, as we can see from $\pi_1^{-1}\varkappa\pi_1\pi_1^{-1}\varkappa_1\pi_1 = \pi_1^{-1}\varkappa\varkappa_1\pi_1$. It also follows that $\pi_1^{-1}Q\pi_1$ is \emph{isomorphic} to $Q$ (\Go{\Here-s-1-149}{\S~149}).

We call the groups to which the conjugate functions \Go{\Here-e-1-154-10}{(10)} belong, namely
\Weq{e-1-154-12}{12}{Q,\quad \pi_1^{-1}Q\pi_1,\quad \pi_2^{-1}Q\pi_2,\ldots \pi_{j-1}^{-1}Q\pi_{j-1},}
\Example{22}\emph{conjugate divisors} of $P$, or simply conjugate groups\footnote{The name ``subgroup of equal standing'' is also in use.}.

If $\pi$ is any permutation from $P$, and thus of the form $\varkappa\pi_r$, then the group $\pi^{-1}Q\pi$ always occurs among the conjugate groups \Go{\Here-e-1-154-12}{(12)}, namely $= \pi_r^{-1}\varkappa^{-1}Q\varkappa\pi_r = \pi_r^{-1}Q\pi_r$.

Deriving $\pi^{-1}Q\pi$ from $Q$ is also called a \emph{transformation of the group $Q$ by $\pi$}, and $\pi^{-1}Q\pi$ is called a \emph{group transformed from $Q$}.

The following simple rule gives us the permutations of the conjugate groups $\pi^{-1}Q\pi$:

6. \emph{We get the permutation $\pi^{-1}\varkappa\pi$ by carrying out the permutation $\pi$ in the cycles of $\varkappa$}.

To prove the rule, let $\varkappa$ be decomposed into cycles (\Go{\Here-s-1-153}{\S~153}) as
\[\varkappa = (\alpha,\beta,\gamma\ldots)(\alpha',\beta',\gamma'\ldots)\ldots,\]
and let
\[\pi =
\begin{pmatrix}
\alpha, & \beta, & \gamma & \ldots \alpha', & \beta', & \gamma' & \ldots \\
\alpha_\pi, & \beta_\pi, & \gamma_\pi & \ldots \alpha'_\pi, & \beta'_\pi, & \gamma'_\pi & \ldots
\end{pmatrix}.\]

Under $\pi^{-1}$, $\alpha_\pi$ goes into $\alpha$; under $\varkappa$, $\alpha$ goes into $\beta$; and under $\pi$, $\beta$ goes into $\beta_\pi$. Thus $\pi^{-1}\varkappa\pi$ takes $\alpha_\pi$ into $\beta_\pi$. Since the same argument applies to $\beta_\pi, \gamma_\pi\ldots$ and so on, it follows that
\[\pi^{-1}\varkappa\pi = (\alpha_\pi,\beta_\pi,\gamma_\pi\ldots)(\alpha'_\pi,\beta'_\pi,\gamma'_\pi\ldots),\]
which proves rule 6.

We can make one more use of the decomposition into cosets in proving the theorem:

7. \emph{The order of a transitive permutation group on $m$ digits is always a multiple of $m$}.

\NFolio{1}{507}For all the permutations from $P$ that leave the digit $0$ unchanged form a divisor $Q$ of $P$. Moreover, by transitivity there are permutations $\pi_1, \pi_2 \ldots \pi_{m-1}$ in $P$ that take the digit $0$ into $1, 2 \ldots m-1$, and we have
\[P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{m-1},\]
so the order of $P$ is $m$ times the order of $Q$.

\WSec{1}{155}{Reduction of the Galois resolvent by adjunction. Normal divisors of a group.}{Reduction of the Galois resolvent by adjunction. Normal divisors of a group.}
We now have to consider the gradual reduction of the group of a given equation that may result from adjoining certain algebraic quantities.

As in the preceding section, let $P$ be the Galois group of order $p$ and $Q$ one of its divisors of order $q$ and index $j$. Further, let $\psi$ be a function of the roots belonging to $Q$, and let
\Weq{e-1-155-1}{1}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
be the conjugate quantities. We put the following theorem first.

1. \emph{The conjugate quantities \Go{\Here-e-1-155-1}{(1)} are the roots of an irreducible equation of degree $j$ in $\Omega$}.

For if $t$ denotes a variable, then
\Weq{}{2}{\varphi(t) = (t - \psi)(t - \psi_1) \ldots (t - \psi_{j-1})}
remains unchanged (by \Go{\Here-s-1-154}{\S~154}, 5) when a permutation from $P$ is applied; so the coefficients of the function $\varphi(t)$, whose roots are the quantities \Go{\Here-e-1-155-1}{(1)}, are contained in $\Omega$ [\Go{\Here-s-1-149}{\S~149}, b)].

To prove the irreducibility of $\varphi(t)$, suppose $\Phi(t)$ is any function in $\Omega$ that vanishes for $t = \psi$, so that $\Phi(\psi) = 0$. Since all permutations of $P$ may be applied to this equation, it follows that $\Phi(\psi_1),\Br  \Phi(\psi_2) \ldots\Br  \Phi(\psi_{j-1})$ must also be zero, and that $\Phi(t)$ must therefore be divisible by $\varphi(t)$. And that proves irreducibility.

\NFolio{1}{508}This brings us to Lagrange's theorem\footnote{Lagrange, Réflexions sur la résolution algébrique des équations. Mémoires de l'Académie de Berlin, années 1770, 1771. Oeuvres de Lagrange. Tome III. It is true that Lagrange gave the theorem only in a more special form. The general formulation is due to Galois.}:

2. \emph{Every quantity of the field $N$ that admits the permutations of the group $Q$ is contained in the field $\Omega(\psi)$ if $\psi$ is a function belonging to $Q$}.

A function $\omega$ that admits the permutations of $Q$ goes into one and the same function under the permutations of a coset $Q\pi_1$. Thus to the conjugate values
\Weq{e-1-155-3}{3}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
there correspond the values
\Weq{e-1-155-4}{4}{\omega, \omega_1, \omega_2 \ldots \omega_{j-1},}
which, however, need not all be different from one another.

If one of the permutations of $P$ is applied to the sequences of quantities \Go{\Here-e-1-155-3}{(3)}, \Go{\Here-e-1-155-4}{(4)}, a certain permutation takes place, and it is the same in both sequences, since if, for example, $\psi_1$ goes into $\psi_2$, then $\omega_1$ must also go into $\omega_2$ (\Go{\Here-s-1-154}{\S~154}, 5).

If we now consider the sum
\[\varphi(t) \left( \frac{\omega}{t - \psi} + \frac{\omega_1}{t - \psi_1} + \cdots + \frac{\omega_{j-1}}{t - \psi_{j-1}} \right) = \chi(t),\]
which is an integral function of the $(j-1)^{\text{th}}$ degree in $t$, we find that it remains unchanged under all the permutations $P$ and is therefore contained in $\Omega$. Then if we set $t = \psi$ and bear in mind that $\varphi(t)$ has no repeated roots, it follows that
\Weq{}{5}{\omega = \frac{\chi(\psi)}{\varphi'(\psi)}.}

Thus $\omega$ is expressed rationally in terms of $\psi$, and this is what theorem 2 says.

3. \emph{If we adjoin a function $\psi$ belonging to $Q$ to the field $\Omega$, the group of the field $N$ reduces to $Q$}.

For if we denote the field $\Omega(\psi)$ by $\Omega'$, then, \emph{first}, every equation in $\Omega'$ between $\alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ admits the permutations of $Q$, since $Q$ is contained in $P$ and since $\psi$ is left unchanged by
\NFolio{1}{509}$Q$; and \emph{second}, every function left unchanged by $Q$ is, by Lagrange's theorem, contained in $\Omega'$. But these are [by \Go{\Here-s-1-149}{\S~149}, a), b)] the characteristic properties of the Galois group in the field $\Omega'$. Thus to reduce the Galois group from order $p$ to order $q$, \emph{one} root of an auxiliary equation of the $j^{\text{th}}$ degree in $\Omega$ must be adjoined.

We can also state theorem 3 in this way:

\emph{The normal field $N = \Omega(\alpha, \alpha_1 \ldots \alpha_{m-1})$ is a field of the $p^{\text{th}}$ degree over $\Omega$ and of the $q^{\text{th}}$ degree over $\Omega' = \Omega(\psi)$}.

The lowering of the group by adjoining $\psi$ is accompanied by a splitting of the Galois resolvent, as already follows from the general principles. Suppose that (as in \Go{\Here-s-1-145}{\S~145}) $g(t) = 0$ is the Galois resolvent and $\varrho$ is one of its roots, and that the permutations of $Q$ take $\varrho$ into
\[\varrho, \varrho_1, \varrho_2 \ldots \varrho_{q-1},\]
while the permutations of the coset $Q\pi_i$ take it into
\[\varrho_{0,i},\ \varrho_{1,i}, \varrho_{2,i} \ldots \varrho_{q-1,i}.
\Sic{1x113}\]
Then each of the factors of $g(t)$ given by
\[g_i(t) = (t - \varrho_{0,i})(t - \varrho_{1,i}) \ldots (t - \varrho_{q-1,i})\]
is left unchanged by the substitutions of $Q$ and so is contained in $\Omega(\psi)$.

If we put
\[g(t, \psi) = (t - \varrho)(t - \varrho_1) \ldots (t - \varrho_{q-1}),\]
then carrying out a permutation from $Q\pi_i$ in this expression gives
\[g_i(t) = g(t, \psi_i),\]
and $g(t)$ can therefore be decomposed as follows:
\Weq{e-1-155-6}{6}{g(t) = g(t, \psi)\, g(t, \psi_1) \ldots g(t, \psi_{j-1}),}
where each factor is of degree $q$, and no two of these factors have a common divisor.

If $Q$ and $Q'$ are two different divisors of the group $P$, then $Q$ and $Q'$ will have certain permutations in common, always including the identity permutation. This may be the only permutation common to $Q$ and $Q'$, and in that case the two groups are called \emph{coprime}. But there may be other elements in common
\NFolio{1}{510}as well. We call the collection $R$ of all the permutations common to $Q$ and $Q'$ the \emph{greatest common divisor}, or the \emph{intersection}, of $Q$ and $Q'$. This $R$ is always a group, for if $\pi_1$ and $\pi_2$ both occur in $Q$ as well as in $Q'$, then $\pi_1 \pi_2$ must also occur in $Q$ and in $Q'$, and thus in $R$. The notion extends at once to several groups $Q, Q', Q'' \ldots$.

If $\psi$ is a function belonging to $Q$ and $\psi'$ a function belonging to $Q'$, then we can choose the rational numbers $x, x'$ (by \Go{\Here-s-1-143}{\S~143}, 1) so that $\omega = x\psi + x'\psi'$ becomes a function belonging to $R$. For in any event $\omega$ admits the permutations of $R$, since $\psi$ and $\psi'$ admit them. Now if $\pi$ is a permutation from $P$ not contained in $R$, we certainly cannot have both $\psi = \psi(\pi)$ and $\psi' = \psi'(\pi)$; so we can choose $x, x'$ so that we do not have $\omega = \omega(\pi)$ either. Thus if we adjoin $\psi$ and $\psi'$ at the same time, and hence $\omega$ as well, the group of the field $N$ reduces to $R$ by 3. We can reason in the same way with more than two groups $Q$, and get the theorem:

4. \emph{If $Q, Q', Q'' \ldots$ are divisors of $P$, $R$ is their intersection, and $\psi, \psi', \psi'' \ldots$ are functions belonging to $Q, Q', Q'' \ldots$, then the group of the field $N$ reduces to $R$ when $\psi, \psi', \psi'' \ldots$ are adjoined simultaneously}.

If we adjoin not only one root $\psi$ of the auxiliary equation $\varphi(t) = 0$, but all the quantities $\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{j-1}$ conjugate to $\psi$, so that we derive from $\Omega$ the field
\[\Omega'' = \Omega(\psi, \psi_1, \psi_2 \ldots \psi_{j-1}),\]
then by this theorem the result is that the group of $N$ in $\Omega''$ becomes the greatest common divisor $R$ of all the groups conjugate to $Q$. Thus (by \Go{\Here-s-1-154}{\S~154}) $R$ is the greatest common divisor of all the groups $\pi^{-1}Q\pi$ as $\pi$ runs through the permutations of $P$.

\emph{Of particular interest now is the case in which all the conjugate groups $\pi^{-1}Q\pi$ are identical with one another}. In this case, by theorem 2, each of the conjugate quantities $\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{j-1}$ is contained in $\Omega(\psi)$, the fields $\Omega(\psi),\Br  \Omega(\psi_1) \ldots\Br  \Omega(\psi_{j-1})$ and $\Omega(\psi, \psi_1 \ldots \psi_{j-1})$ are identical, and $\Omega(\psi)$ is a \emph{normal field} over $\Omega$.

\NFolio{1}{511}We therefore call a divisor $Q$ of the group $P$ with this property a \Example{108}\emph{normal divisor} (or a divisor that is normal)\footnote{Galois speaks of the proper decomposition (décomposition propre) of a group; hence the expression ``proper divisors'', which is also in use. More recent writers refer to normal divisors as ``distinguished or invariant subgroups''.}.

But if $Q$ is a normal divisor, adjoining a single root $\psi$ of the auxiliary equation amounts to adjoining all these roots at once.

5. \emph{If $Q$ itself is not normal, the greatest common divisor $R$ of all the conjugate divisors $\pi^{-1}Q\pi$ is certainly normal}.

For if a permutation $\varkappa$ is in $R$, and is thus contained in all the groups $\pi^{-1}Q\pi$, the same holds for every $\pi^{-1}\varkappa\pi$; that is, $\pi^{-1}R\pi$ is a divisor of $R$ and consequently, since it has the same order, $= R$.

A group that has no normal divisor other than itself and the identity group is called a \Example{34}\emph{simple group}. The intersection of all the groups conjugate to a simple group is either that group itself or the identity group.

If $Q$ is a normal divisor of $P$, and $R$ is a normal divisor of $Q$, then $R$ is indeed a divisor of $P$, but by no means always a normal one. On the other hand, if $R$ is a normal divisor of $P$, then $R$ is also a normal divisor of every divisor $Q$ of $P$ of which $R$ is a divisor.

\WSec{1}{156}{The group of the resolvents.}{The group of the resolvents.}
The auxiliary equation $\varphi(t) = 0$, on which we depend to find the function $\psi$, becomes the Galois resolvent when the divisor $Q$ to which $\psi$ belongs is the identity group. For then, by Lagrange's theorem (\Go{\Here-s-1-155}{\S~155}, 2), every function of the field $N$, and hence the roots $\alpha$ themselves, can be expressed rationally in terms of $\psi$, and $N$ is identical with $\Omega(\psi)$.

We will therefore call these equations $\varphi(t) = 0$ \emph{resolvents} in a general sense. But here we must distinguish two cases.

\NFolio{1}{512}1. If the conjugate groups $\pi^{-1}Q\pi$ are coprime, then adjoining all the roots of the resolvent $\varphi(t) = 0$ at once (by theorem 4, \Go{\Here-s-1-155}{\S~155}) amounts to adjoining a function belonging to the identity group, and solving the given equation reduces to solving the resolvent completely. We have
\[N = \Omega(\psi, \psi_1 \ldots \psi_{j-1}),\]
and a Galois resolvent of the equation $\varphi(t) = 0$ is also a Galois resolvent of the original equation. In this case we call $\varphi(t) = 0$ a \Example{161}\emph{total resolvent} of the given equation.

2. If the conjugate groups $\pi^{-1}Q\pi$ have a divisor $R$ of order $r$ other than the identity group, then $R$ is a normal divisor of $P$, and adjoining all the functions conjugate to $\psi$ at once amounts to adjoining a quantity belonging to $R$. This adjunction does not yet solve the Galois resolvent of the given equation completely, but only decomposes it into factors of degree $r$. In this case $\varphi(t) = 0$ is called a \emph{partial resolvent}.

If $P$ is a \emph{simple group}, there are only total resolvents, whereas if $P$ has normal divisors, a partial resolvent can be found for each such normal divisor.

The same distinction comes out when we examine the Galois group of the resolvent $\varphi(t)$. This group consists of all the permutations produced in the sequence of quantities
\Weq{e-1-156-1}{1}{\psi, \psi_1, \psi_2 \ldots \psi_{j-1}}
by applying all the operations $\pi$ of $P$. For every equation in $\Omega$ between the quantities \Go{\Here-e-1-156-1}{(1)} remains true when such a permutation is made, since we can apply the operations $\pi$ to such an equation; and if a function of the quantities \Go{\Here-e-1-156-1}{(1)} over $\Omega$ admits all these permutations, then it also admits all the permutations $\pi$ and is therefore equal to a quantity in $\Omega$.

We must now determine the order of this group. Among the operations of $P$, those and \emph{only} those that occur at the same time in
\NFolio{1}{513}the groups $\pi^{-1}Q\pi$ of all these functions, and hence in their greatest common divisor $R$, leave the quantities \Go{\Here-e-1-156-1}{(1)} unchanged. Let the operations of $R$ be denoted by $\sigma$. If $\pi$ and $\pi'$ are two operations that produce the same permutation of the quantities \Go{\Here-e-1-156-1}{(1)}, then $\pi'\pi^{-1}$ restores the original arrangement of the $\psi$'s and so is equal to one of the quantities $\sigma$, or
\[\pi' = \sigma\pi.\]

We therefore have the following result:

\emph{The permutations of the coset $R\pi$, and only these, produce one and the same permutation of the quantities \Go{\Here-e-1-156-1}{(1)}.}

The order of the Galois group of the resolvent $\varphi(t) = 0$ is therefore equal to the number of these cosets, that is, to the quotient $p : r$, or the index of the divisor $R$ in $P$.

If $R$ is the identity group, so that $r = 1$ and hence $\varphi(t) = 0$ is a total resolvent, the order of its group is just as high as that of the group of the original equation, and the two groups are, moreover, isomorphic. As far as the group is concerned, then, nothing has been gained. The given equation and the resolvent are equivalent, however different their degrees may be.

If, on the other hand, $Q$ is a normal divisor, so that $R$ is identical with $Q$, then $\varphi(t) = 0$ is a partial resolvent and the order of its group equals the index $j$ of the divisor $Q$ in $P$. After we adjoin one root of this resolvent, the group of the original equation is reduced to $Q$, and thus to order $q$. The group has thus been split.

If we want to form resolvents of the lowest possible degree, we must look for divisors of the group $P$ of the smallest possible index, and hence of the highest possible order; but if the group is to be reduced at the same time, the divisors must be normal divisors.

\WSec{1}{157}{Reduction of the Galois group by adjunction of arbitrary irrationalities.}{Reduction of the Galois group by adjunction of arbitrary irrationalities.}
In the Galois view, the problem of solving an algebraic equation is replaced by another,
\NFolio{1}{514}namely, to make the Galois resolvent break up into factors, and thus to lower the order of the group, by adjoining algebraic quantities of the simplest possible kind.

We now put the question as follows. In the original field $\Omega$ the Galois resolvent $g(t)$ is irreducible. The field $\Omega$ is to be extended to another field $\Omega'$ in which $g(t)$ becomes reducible. We require $\Omega'$ to be an algebraic field over $\Omega$, and so, by \Go{\Here-s-1-143}{\S~143}, there must be an algebraic quantity $\varepsilon$ such that $\Omega' = \Omega(\varepsilon)$. This quantity $\varepsilon$ will be a root of a certain irreducible equation in $\Omega$, which we will denote by
\Weq{}{1}{\chi(\varepsilon) = 0.}

Suppose that in the field $\Omega(\varepsilon)$ we can separate from $g(t)$ the irreducible factor
\Weq{}{2}{g_1(t) = g_1(t, \varepsilon),}
which has the root $t = \varrho$. We will denote the degree of $g_1(t, \varepsilon)$ by $q$ and the roots by
\Weq{e-1-157-3}{3}{\varrho, \varrho_1, \varrho_2 \ldots \varrho_{q-1},}
so that
\Weq{e-1-157-4}{4}{g_1(t, \varepsilon) = (t - \varrho)(t - \varrho_1) \ldots (t - \varrho_{q-1}).}

We must first show that the substitutions
\[(\varrho, \varrho), (\varrho, \varrho_1), (\varrho, \varrho_2) \ldots (\varrho, \varrho_{q-1})\]
contained in the group $P$ form a group $Q$. To show this, we put, as before (\Go{\Here-s-1-146}{\S~146}),
\[\varrho_i = \Theta_i(\varrho),\]
and note that the equation
\[g_1[\Theta_i(t), \varepsilon] = 0\]
then has a root, namely $t = \varrho$, in common with $g_1(t)$, and hence, since $g_1(t)$ is irreducible, is divisible by $g_1(t)$. It follows that if $\varrho_1$ and $\varrho_2$ are any two of the roots \Go{\Here-e-1-157-3}{(3)}, then $\Theta_1(\varrho_2) = \varrho_3$\Sic{1x114} is also among these roots. But the substitution $(\varrho, \varrho_3)$ is composed of $(\varrho, \varrho_1)$ and $(\varrho, \varrho_2)$, which proves that $Q$ is a group. We denote the index of $Q$ by $j$ and put
\Weq{}{5}{p = jq.}

\NFolio{1}{515}The product \Go{\Here-e-1-157-4}{(4)} now admits the substitutions of the group $Q$, and so, if $\psi$ denotes, as above, a function in $N$ belonging to this group, then by \Go{\Here-s-1-155}{\S~155}, 2, the function $g_1(t,\varepsilon)$ can be expressed rationally in terms of $\psi$. That is, $g_1(t,\varepsilon)$ is a function of $t$ in the $j^{\text{th}}$-degree field $\Omega(\psi)$, and we will accordingly denote it by $g(t,\psi)$.

The quantity $\psi$ is one of the roots of an irreducible equation of degree $j$,
\Weq{e-1-157-6}{6}{\varphi(u) = 0,}
whose other roots are $\psi_1, \psi_2 \dots \psi_{j-1}$, and by \Go{\Here-e-1-155-6}{\S~155, (6)} we can decompose $g(t)$ into the factors
\Weq{e-1-157-7}{7}{g(t) = g(t,\psi)\, g(t,\psi_1) \dots g(t,\psi_{j-1}).}

Now
\[g(t,\psi) = g_1(t,\varepsilon),\]
and it follows from \Go{\Here-e-1-157-7}{(7)} that this equation no longer holds if we substitute one of the other roots of \Go{\Here-e-1-157-6}{(6)} for $\psi$ on the left. We can therefore give $t$ a rational value such that the equation
\Weq{e-1-157-8}{8}{g(t,u) - g_1(t,\varepsilon) = 0}
has only the one root $u = \psi$ in common with equation \Go{\Here-e-1-157-6}{(6)}. The greatest common divisor of \Go{\Here-e-1-157-6}{(6)} and \Go{\Here-e-1-157-8}{(8)} is then linear in $u$, and if we put $u = \psi$ in it, we find \emph{that $\psi$ can be expressed rationally in terms of $\varepsilon$}. So the field $\Omega(\psi)$ is certainly a divisor of the field $\Omega(\varepsilon)$. The degree of the field $\Omega(\varepsilon)$, that is, the degree of the auxiliary equation $\chi(\varepsilon) = 0$, is therefore a multiple of $j$ and never lower than $j$. If the degree of the auxiliary equation equals $j$, as is always the case, for example, when the degree of $\chi$ is prime, then $\Omega(\varepsilon)$ is identical with $\Omega(\psi)$, that is, $\varepsilon$ can also be expressed rationally in terms of $\psi$. In this case the conjugate values $\varepsilon,\Br  \varepsilon_1 \dots\Br  \varepsilon_{j-1}$ are all the roots of $\chi = 0$, and we find them if, in the rational expression for $\varepsilon$ in terms of $\psi$, we replace the function $\psi$ by each of the conjugate functions $\psi, \psi_1 \dots \psi_{j-1}$. So we can take $\varepsilon$ itself for $\psi$, and we find the decomposition
\[g(t) = g(t,\varepsilon)\, g(t,\varepsilon_1) \dots g(t,\varepsilon_{j-1}).\]

The quantities $\varepsilon,\Br  \varepsilon_1,\Br  \varepsilon_2 \dots\Br  \varepsilon_{j-1}$ all belong to the field $\Omega(\varrho)$.

\NFolio{1}{516}These results are of great importance and deserve special emphasis.

According to Kronecker, if $F(x) = 0$ is the given equation and $N$ the corresponding Galois field, the quantities in $N$ are called \emph{natural irrationalities of the equation $F(x) = 0$}.

We then have the theorem:

\emph{Every possible reduction of the Galois group can be brought about by adjoining a natural irrationality. If $j$ is the index of the reduced group in the original group, the reduction cannot occur by adjoining a field of less than the $j^{\text{th}}$ degree. But the degree can equal $j$, and then the irrationality adjoined is a natural one. If the degree of the field adjoined is greater than $j$, it is a multiple of $j$.}

\WSec{1}{158}{Imprimitive groups.}{Imprimitive groups.}
Let us apply our general theorems to groups of a particular kind. We take first the \emph{imprimitive groups}. We saw in \Go{\Here-s-1-151}{\S~151} that if $f(x) = 0$ is an irreducible equation of the $n^{\text{th}}$ degree with an imprimitive group, then $n$ can be decomposed into two factors $r \boldsymbol{.} s$ in such a way that the roots fall into $s$ rows of $r$ terms each:
\Weq{}{1}{\begin{aligned}
A &= \alpha,\ \alpha_1 \dots \alpha_{r-1},\\
B &= \beta,\ \beta_1 \dots \beta_{r-1},\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
S &= \sigma,\ \sigma_1 \dots \sigma_{r-1},
\end{aligned}}
and that the permutations of the group $P$ do not separate the quantities in any one row from one another, but only permute them among themselves, while on the other hand the rows themselves are permuted among one another.

Among the permutations of the Galois group $P$ of $f(x)$ there will be certain ones, whose totality we denote by $Q$,
\NFolio{1}{517}that leave the individual rows $A, B \dots S$ in place and only permute the indices in each row. These permutations form a group by themselves, since composing two of them cannot interchange the rows $A, B \dots S$. This group $Q$ is a \emph{normal divisor} of $P$. For if $\varkappa$ is a permutation of $Q$ and $\pi$ one of $P$, the composite permutation $\pi^{-1} \varkappa \pi$ again belongs to $Q$, because the permutation of $A, B \dots S$ produced by $\pi^{-1}$ is not changed by $\varkappa$ and is undone by $\pi$. The group $Q$ is intransitive, and if we adjoin a function $\psi$ belonging to $Q$, not only does the Galois resolvent become reducible, but the function $f(x)$ itself decomposes into $s$ factors of the $r^{\text{th}}$ degree:
\Weq{e-1-158-2}{2}{f(x) = f_\alpha(x,\psi)\, f_\beta(x,\psi) \dots f_\sigma(x,\psi).}

The roots of $f_\alpha(x,\psi) = 0$ are the quantities $\alpha$, and the Galois group of this equation consists of all the permutations of the $\alpha$'s produced by $Q$.

The quantity $\psi$, if $j$ is the index of the divisor $Q$ in $P$, is a root of a partial resolvent of the $j^{\text{th}}$ degree, $\chi(u) = 0$, which is a normal equation and therefore its own Galois resolvent (\Go{\Here-s-1-155}{\S~155}). If we denote its roots by
\Weq{}{3}{\psi,\ \psi_1,\ \psi_2 \dots \psi_{j-1},}
then the Galois group of this resolvent consists of the substitutions
\Weq{}{4}{(\psi,\psi),\ (\psi,\psi_1),\ (\psi,\psi_2) \dots (\psi,\psi_{j-1}),}
produced by the permutations of the cosets
\Weq{}{5}{Q,\ Q\pi_1,\ Q\pi_2 \dots Q\pi_{j-1}.}
Each of these cosets produces a certain permutation of the rows $A, B \dots S$, and these permutations are all different. For if, say, $\pi_1$ and $\pi_2$ produce the same permutation of the rows, then $\pi_2 \pi_1^{-1}$ belongs to $Q$, and $Q\pi_1$, $Q\pi_2$ are not different cosets. The permutation group of the partial resolvent $\chi(u) = 0$ is therefore isomorphic to the group of permutations of the rows $A, B \dots S$ produced by $P$.

If by $Q_\alpha$ we mean the set of permutations of $P$ that leave row $A$ in place, then $Q_\alpha$
\NFolio{1}{518}is certainly a group. If $\pi_\beta$ is a permutation taking row $A$ into row $B$, and such a permutation must exist in $P$ by the assumption of transitivity, then $Q_\alpha \pi_\beta$ is a coset of $Q_\alpha$ whose permutations take $A$ into $B$. The group $\pi_\beta^{-1} Q_\alpha \pi_\beta = Q_\beta$ is conjugate to $Q_\alpha$; it is precisely the group whose permutations leave row $B$ in place. In this way we get the conjugate groups
\[Q_\alpha,\ Q_\beta \dots Q_\sigma,\]
whose greatest common divisor is the group $Q$ of index $j$ considered above.

A function $y_\alpha$ belonging to $Q_\alpha$ is a root of an equation of the $s^{\text{th}}$ degree in $\Omega$, $\varphi(y) = 0$, and the other roots $y_\beta \dots y_\sigma$ come from $y_\alpha$ by applying the permutations of the cosets $Q_\alpha \pi_\beta,\Br  \dots\Br  Q_\alpha \pi_\sigma$. The equation $\chi(u) = 0$ of degree $j$ that we found above is the Galois resolvent of the equation $\varphi(y) = 0$. We noted above that the group of the equation $\chi(u) = 0$ of degree $j$ is isomorphic to the group of permutations that $P$ produces among the systems $A, B \dots S$. But since $P$ is transitive, these systems too are carried into one another transitively, and so, by the theorem in \Go{\Here-s-1-154}{\S~154}, 7, $j$ must be divisible by $s$; in the special case where $j$ is prime, we must have $j = s$.

Adjoining all the roots of $\varphi(y)$ at once has the same effect as adjoining the function $\psi$: it reduces the group of the equation $f(x) = 0$ from $P$ to $Q$.

Adjoining $y_\alpha$ separates from $f(x)$ a rational factor $f(x, y_\alpha)$ whose roots are the quantities in row $A$, and adjoining the other $y$'s gives the decomposition
\Weq{}{6}{f(x) = f(x,y_\alpha)\, f(x,y_\beta) \dots f(x,y_\sigma);}
these functions $f(x,y_\alpha),\Br  f(x,y_\beta) \dots\Br  f(x,y_\sigma)$ agree with the factors in \Go{\Here-e-1-158-2}{(2)}, $f_\alpha(x,\psi),\Br  f_\beta(x,\psi) \dots\Br  f_\sigma(x,\psi)$.

We should note here, too, that $f(x,y_\alpha)$ is irreducible in the field $\Omega(y_\alpha)$. For since $f(x)$ is assumed irreducible, there are permutations in $P$ taking $\alpha$ into each $\alpha_i$, and these permutations belong to $Q_\alpha$. So if a rational function $\varphi(x, y_\alpha)$ vanishes for $x = \alpha$,
\NFolio{1}{519}every $\varphi(\alpha_i, y_\alpha)$ must be zero; that is, $\varphi(x, y_\alpha)$ must be divisible by $f(x, y_\alpha)$. It does not follow, however, that $f(x, y_\alpha) = f_\alpha(x, \psi)$ is also irreducible in the field $\Omega(\psi)$.

These are the same theorems as in \Go{\Here-s-1-151}{\S~151}. It was also shown there that for $y_\alpha$ we can take a function of $\alpha$ alone, and we will not go into that again.

But it is of interest to trace the connection between the Galois groups of the individual factors $f(x, y_\alpha),\Br  f(x, y_\beta),\Br  \ldots\Br  f(x, y_\sigma)$. We have already seen that we find the group of the factor $f(x, y_\alpha)$ in the field $\Omega(\psi)$ by looking for all the permutations of the $\alpha$'s produced by $Q$. We will denote this group by $P_\alpha$, and likewise use the symbols $P_\beta, \ldots P_\sigma$ for the other factors.

We pick out from $P$ any $s - 1$ permutations $\pi_\beta \ldots \pi_\sigma$ such that $\pi_\beta$ takes row $A$ into $B$, and so on up to $\pi_\sigma$, which takes row $A$ into $S$. For simplicity we now suppose, as we are obviously still quite free to do, that the $\beta, \ldots \sigma$ have been labeled so that $\pi_\beta, \ldots \pi_\sigma$ produce the following interchanges:
\[\begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \beta_0, & \beta_1 & \ldots & \beta_{r-1} \end{pmatrix}, \ldots
\begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \sigma_0, & \sigma_1 & \ldots & \sigma_{r-1} \end{pmatrix}.\]

Now let $\varkappa$ be any element of $Q$ that produces among the $\alpha$'s the interchange
\[(\alpha) = \begin{pmatrix} \alpha_0, & \alpha_1 & \ldots & \alpha_{r-1} \\ \alpha_{a_0}, & \alpha_{a_1} & \ldots & \alpha_{a_{r-1}} \end{pmatrix}.\]
Then
\[\varkappa_\beta = \pi_\beta^{-1} \varkappa \pi_\beta\]
is also contained in $Q$, and $\varkappa_\beta$ produces among the $\beta$'s the interchange
\[(\beta) = \begin{pmatrix} \beta_0, & \beta_1 & \ldots & \beta_{r-1} \\ \beta_{a_0}, & \beta_{a_1} & \ldots & \beta_{a_{r-1}} \end{pmatrix},\]
and thus exactly the same permutation of the indices of $\beta$ as $\varkappa$ produces among the indices of $\alpha$. If we take $(\beta)$ and a corresponding $\varkappa_\beta$ as given, then $\pi_\beta \varkappa_\beta \pi_\beta^{-1}$ gives us back $\varkappa$, so that the permutations of the $\beta$'s produced by $Q$ agree exactly with those produced among the $\alpha$'s; and the same holds for the other rows. This, then, proves the theorem.

\NFolio{1}{520}1. \emph{In an irreducible imprimitive equation the roots in the individual rows can be labeled so that the component equations} $f(x, y_\alpha) = 0,\Br  f(x, y_\beta) = 0,\Br  \ldots\Br  f(x, y_\sigma) = 0$ in the field $\Omega(\psi)$ \emph{all have the same group}.

If we do not wish to label the roots in the way just described, the groups are at least isomorphic.

We put one more question, which is answered in a way by the converse of this theorem: \emph{When does a transitive group have an intransitive normal divisor?}

Let $P$ be a transitive permutation group and $Q$ an intransitive normal divisor of $P$, and let
\[A = \alpha, \alpha_1 \ldots \alpha_{r-1}\]
be one of the systems whose elements are permuted by $Q$ only among themselves, but in such a way that the elements of $A$ are transitively connected by $Q$, that is, permutations in $Q$ can carry each $\alpha$ into any other $\alpha$. Now if an element $\pi$ of $P$ carries the quantities $A$ into
\[B = \beta, \beta_1 \ldots \beta_{r-1},\]
then these elements must either all coincide with the $\alpha$'s or all be different from them. For the group $\pi^{-1} Q \pi$, which by assumption is identical with $Q$, permutes the $\beta$'s only among themselves and in just the same way as the $\alpha$'s, hence transitively. So if only some of the $\alpha$'s occurred in $B$, then contrary to assumption $Q$ would interchange these $\alpha$'s with other quantities not in $A$.

If $A$ does not exhaust the elements on which the permutations of $P$ act, then, since $P$ is transitive, there is a permutation $\pi$ carrying $A$ into an entirely different system $B$. If $\varkappa$ is a permutation in $Q$, the permutation $\pi^{-1} \varkappa \pi$, which also belongs to $Q$, produces the same interchange among the indices of the $\beta$'s as $\varkappa$ among the indices of the $\alpha$'s. It follows that $Q$ likewise permutes the $\beta$'s only among themselves. If $A$ and $B$ together still do not exhaust the elements, we can form a third system $C$ in the same way; it comes from $A$ by $\pi'$ and from $B$ by $\pi^{-1}\pi'$,
\NFolio{1}{521}and has no element in common with either $A$ or $B$. We go on in this way until all the elements are exhausted, and come to the following theorem:

2. \emph{A transitive group can have an intransitive normal divisor other than the identity group only if it is imprimitive. The systems of intransitivity of the normal divisor are systems of imprimitivity of the given group.}

For equations we can also state theorem 2, in view of 1, as follows:

3. \emph{If an irreducible equation $f(x) = 0$ becomes reducible when we adjoin all the roots of a resolvent or one root of a normal equation of the $j^{\text{th}}$ degree, it decomposes into several irreducible factors of equal degree and with the same group. The number of these factors is a divisor of the degree $j$ and is equal to $j$ if $j$ is prime.}

Thus if an irreducible primitive equation is made reducible by adjoining the roots of a resolvent, it decomposes into linear factors, that is, it is completely solved. This is always the case when the degree of the equation $f(x) = 0$ is prime, since such an equation cannot be imprimitive.

\UnitStart{c-1-15}{1}{Chapter 15. Cyclic equations.}{Volume I, Chapter 15}
\NextFolio{1}{522}\ChapterHead{Fifteenth Chapter.}{Cyclic equations.}
\WSec{1}{159}{Cubic equations.}{Cubic equations.}
From the standpoint we have now reached, we will first look at how to solve equations of the third and fourth degrees.

The group of permutations of three digits consists of six elements, namely the identity permutation 1, two cycles of length three, and three transpositions:
\Weq{e-1-159-1}{1}{\begin{array}{ccc} 1 & (0,\,1,\,2) & (0,\,2,\,1) \\ (1,\,2) & (2,\,0) & (0,\,1). \end{array}}

The first three,
\[1, \; (0,\,1,\,2) \quad (0,\,2,\,1),\]
form the alternating group. It consists of the powers of the cyclic permutation $\pi = (0, 1, 2)$,
\Weq{e-1-159-2}{2}{\pi^0 = 1, \; \pi, \; \pi^2,}
and is therefore called a \emph{cyclic group}.

Now let $\alpha, \alpha_1, \alpha_2$ be the three roots of the cubic equation
\Weq{e-1-159-3}{3}{f(x) = x^3 - ax^2 + bx - c = 0.}

If we take as our base the field $\Omega$ consisting of all rational functions of the independent variables $a, b, c$, then \Go{\Here-e-1-159-1}{(1)} is the group of this equation; but if we adjoin
\Weq{}{4}{\sqrt{D} = (\alpha - \alpha_1)(\alpha - \alpha_2)(\alpha_1 - \alpha_2),}
\NFolio{1}{523}where
\Weq{}{5}{D = + a^2b^2 + 18\,abc - 4a^3c - 4b^3 - 27c^2}
is the discriminant of equation \Go{\Here-e-1-159-3}{(3)}, the group is reduced to \Go{\Here-e-1-159-2}{(2)}.

In the field $\Omega'$ formed from $\Omega$ by this adjunction, each root can be expressed rationally in terms of any other, for
\[\begin{gathered}
\alpha_1 + \alpha_2 = a - \alpha\\
\alpha_1 - \alpha_2 = \dfrac{\sqrt{D}}{f'(\alpha)},
\end{gathered}\]
and so
\Weq{}{6}{\begin{gathered}
2\alpha_1 = a - \alpha + \dfrac{\sqrt{D}}{f'(\alpha)}\\
2\alpha_2 = a - \alpha - \dfrac{\sqrt{D}}{f'(\alpha)};
\end{gathered}}
and the interchanges $\pi$, $\pi^2$ can be made in these formulas. The cubic equation is therefore its own Galois resolvent after we adjoin $\sqrt{D}$.

All this still holds if the domain of rationality is any particular field $\Omega$ containing $a$, $b$, $c$, and $\sqrt{D}$, unless $f(x)$ itself is reducible in $\Omega$ and so has a rational root. For apart from itself and the cyclic group \Go{\Here-e-1-159-2}{(2)}, the group \Go{\Here-e-1-159-1}{(1)} has only intransitive divisors, namely the identity group and three groups of type (1, 2).

If we now want to solve the cubic equation, that is, reduce it to a pure cubic equation, we must look for a function $v$ of the roots that does not itself admit the cyclic permutation $\pi$, although its cube does. But such a function can exist only if we adjoin the cube roots of unity, or, what amounts to the same thing, $\sqrt{-3}$, to the field $\Omega$; for $v$ must acquire a cube root of unity as a factor when we apply $\pi$.

This adjunction cannot reduce the group, because the group \Go{\Here-e-1-159-2}{(2)} has no divisor other than the identity group and the reduction to the identity group can come about only through a cubic equation, not through a quadratic one (\Go{\Here-s-1-157}{\S~157}). So we put
\[\varepsilon = \dfrac{-1+\sqrt{-3}}{2}, \qquad
\varepsilon^2=\dfrac{-1-\sqrt{-3}}{2}
\Sic{1x116}\]
\NFolio{1}{524}and
\Weq{e-1-159-7}{7}{\begin{gathered}
v = \alpha + \varepsilon\alpha_1 + \varepsilon^2\alpha_2 \\
v' = \alpha + \varepsilon^2\alpha_1 + \varepsilon\alpha_2;
\end{gathered}}
then the effect of $\pi$ is to take $v$ into $\varepsilon^2 v$ and $v'$ into $\varepsilon v'$, while $v^3$, $v'^3$, and $vv'$ remain unchanged, and so are contained in the field $\Omega'$. It is not hard to calculate these quantities. If for brevity we put
\[\begin{gathered}
A = \alpha^2\alpha_1 + \alpha_1^2\alpha_2 + \alpha_2^2\alpha, \\
A' = \alpha_1^2\alpha + \alpha_2^2\alpha_1 + \alpha^2\alpha_2,
\end{gathered}\]
then
\[\begin{gathered}
A + A' = ab - 3c \\
A - A' = \sqrt{D},
\end{gathered}\]
and for $v^3$ we find
\[v^3 = \alpha^3 + \alpha_1^3 + \alpha_2^3 + 6\alpha\alpha_1\alpha_2 + 3\varepsilon A + 3\varepsilon^2 A',\]
and so
\Weq{e-1-159-8}{8}{v^3 = a^3 - \frac{9}{2}ab + \frac{27}{2}c + \frac{3}{2}\sqrt{-3D};}
likewise
\Weq{e-1-159-9}{9}{v'^3 = a^3 - \frac{9}{2}ab + \frac{27}{2}c - \frac{3}{2}\sqrt{-3D}.}

But we also have
\Weq{e-1-159-10}{10}{vv' = \alpha^2 + \alpha_1^2 + \alpha_2^2 - \alpha\alpha_1 - \alpha\alpha_2 - \alpha_1\alpha_2 = a^2 - 3b,}
and from \Go{\Here-e-1-159-8}{(8)}, \Go{\Here-e-1-159-9}{(9)}, and \Go{\Here-e-1-159-10}{(10)} we find, in agreement with an earlier formula [\Go{\Here-e-1-47-8}{\S~47, (8)}],
\[27D = 4(a^2 - 3b)^3 - (2a^3 - 9ab + 27c)^2.\]

If to \Go{\Here-e-1-159-7}{(7)} we add the equation
\[a = \alpha + \alpha_1 + \alpha_2,\]
we find, in agreement with Cardano's formula,
\[\begin{gathered}
3\alpha = a + v + v' \\
3\alpha_1 = a + \varepsilon^2 v + \varepsilon v' \\
3\alpha_2 = a + \varepsilon v + \varepsilon^2 v'.
\end{gathered}\]

\WSec{1}{160}{Permutation groups of four elements.}{Permutation groups of four elements.}
Equations of the fourth degree offer a good example of Galois theory: things are so simple
\NFolio{1}{525}that we can readily take them all in, and yet the most important features of how groups are formed come to light.

From four digits, 0, 1, 2, 3, we can form 24 permutations, and this, then, is the order of the Galois group of the \emph{general} equation of the fourth degree in the field of rational functions of the coefficients (cf. the end of \Go{\Here-s-1-149}{\S~149}). We represent these permutations by their cycles as follows, with 1 denoting the identity permutation:
\Weq{}{1}{\begin{gathered}
P = 1, \quad (0,1), \quad (0,2), \quad (0,3), \quad (1,2), \quad (1,3), \quad (2,3) \\
(0,1)(2,3), \quad (0,2)(1,3), \quad (0,3)(1,2) \\
(0,1,2), \quad (0,1,3), \quad (0,2,3), \quad (1,2,3) \\
(0,2,1), \quad (0,3,1), \quad (0,3,2), \quad (1,3,2) \\
(0,1,2,3), \quad (0,1,3,2), \quad (0,2,3,1) \\
(0,2,1,3), \quad (0,3,1,2), \quad (0,3,2,1).
\end{gathered}}

In $P$, then, besides the identity permutation we have six transpositions, eight cycles of length three, six cycles of length four, and three permutations of the form $(0,1)(2,3)$, which we will call \emph{transposition pairs}.

The alternating group of order 12 is contained in $P$ as a normal divisor. This group cannot contain a single transposition or a cyclic permutation of length four, so the following are left:
\Weq{}{2}{\begin{gathered}
Q = 1, \quad (0,1)(2,3), \quad (0,2)(1,3), \quad (0,3)(1,2) \\
(0,1,2), \quad (0,1,3), \quad (0,2,3), \quad (1,2,3) \\
(0,2,1), \quad (0,3,1), \quad (0,3,2), \quad (1,3,2).
\end{gathered}}

We will now look for all the divisors of the group $P$. We leave aside the intransitive groups, which all consist either of three or of six permutations of just three elements, or of permutations of two pairs of two elements. We thus look only for the \emph{transitive divisors} of $P$. In addition, for any system of conjugate divisors we restrict ourselves to one representative, since the others can be derived from it by interchanging digits (\Go{\Here-s-1-154}{\S~154}, 6).

The following two theorems simplify matters considerably:

1. \emph{If a transitive permutation group on four digits contains a cycle of length three,}
\NFolio{1}{526}\emph{it is the symmetric or the alternating group}, and

2. \emph{if it contains two transpositions with an element in common, it is the symmetric group.}

For if a group contains the cycle $(0,1,2)$ and is also transitive, it contains a permutation $\pi$ taking 0 into 3. So the digit 3 is certainly present in the cycle of length three $\pi^{-1}(0,1,2)\pi$; the cycle might thus be, say, $(0,1,3)$, and accordingly we have in the group
\[\begin{gathered}
(0,1,2), \quad (0,1,2)^2 = (0,2,1) \\
(0,1,3), \quad (0,1,3)^2 = (0,3,1) \\
(0,1,2)(0,3,1) = (1,2,3) \\
(1,2,3)^2 = (1,3,2) \\
(0,3,1)(0,1,2) = (0,3,2) \\
(0,3,2)^2 = (0,2,3),
\end{gathered}\]
that is, all the cycles of length three there are. Thus all the permutations of the alternating group occur in the group in question (\Go{\Here-s-1-153}{\S~153}), and either that exhausts it or it contains a permutation of the second kind as well, in which case it is the symmetric group.

But if a transitive group contains the two transpositions $(0,1)$, $(0,2)$, it also contains
\[(0,1)(0,2) = (0,1,2),\]
and with it the whole alternating group; and since it also contains a transposition, it is the symmetric group.

Now if a group other than $P$ and $Q$ contains, to begin with, a transposition $(0,2)$, then, if it is transitive, it must also contain $(1,3)$, and thus the whole intransitive group of order four:
\Weq{e-1-160-3}{3}{1, \quad (0,2), \quad (1,3), \quad (0,2)(1,3).}

If the group is to be transitive, then, further permutations must be added. These can be sought only among the cycles of length four or among the transposition pairs. But a cycle of length four in which 0 and 2 are cyclically adjacent cannot occur, because, combined with $(0,2)$, it would give a cycle of length three, as in
\[(0,2)(0,2,3,1) = (0,3,1).\]

\NFolio{1}{527}Nor can 1 and 3 be cyclically adjacent, so only the following are left:
\Weq{e-1-160-4}{4}{(0,1,2,3), \quad (0,3,2,1), \quad (0,3)(1,2), \quad (0,1)(2,3).}

But if any of these permutations is added to \Go{\Here-e-1-160-3}{(3)}, all the others must be included as well, for
\[\begin{gathered}
(0,2)(0,1,2,3) = (0,3)(1,2) \\
(1,3)(0,1,2,3) = (0,1)(2,3) \\
(0,2)(1,3)(0,1,2,3) = (0,3,2,1),
\end{gathered}\]
and so by means of the transpositions $(0,2)$ and $(1,3)$ we can derive any of the permutations \Go{\Here-e-1-160-4}{(4)} from any other. The assumption, then, that a transposition occurs at all in a transitive group other than $P$ and $Q$ implies that it must be the group of order eight
\Weq{}{5}{\begin{gathered}
P_1 = 1, \quad (0,2), \quad (1,3), \quad (0,2)(1,3), \quad (0,1)(2,3), \quad (0,3)(1,2) \\
(0,1,2,3), \quad (0,3,2,1),
\end{gathered}}
or at least a group conjugate to it.

It is easy to see that $P_1$ really is a group by composing any two of its permutations.

There are three distinct groups conjugate to $P_1$, which we get by starting not from $(0,2)$, $(1,3)$ but from the transpositions $(0,1)$, $(2,3)$ or $(0,3)$, $(1,2)$. The intersection of these three groups is a normal divisor of $P$ and also of $Q$, namely
\Weq{e-1-160-6}{6}{Q_1 = 1, \quad (0,2)(1,3), \quad (0,1)(2,3), \quad (0,3)(1,2).}

If a transitive group other than $P$ and $Q$ contains no transposition, then either it contains no cycle of length four, in which case it is identical with \Go{\Here-e-1-160-6}{(6)}, or it contains a cycle of length four, in which case it also contains the whole cyclic group, for example
\Weq{}{7}{P_2 = 1, \quad (0,1,2,3), \quad (0,2)(1,3), \quad (0,3,2,1).}

If such a group contains another cycle of length four as well, say $(0,1,3,2)$, then, since $(0,1,2,3)(0,1,3,2) = (0,3,1)$, it is the symmetric group. If in addition to $P_2$ it contains another of the permutations of \Go{\Here-e-1-160-6}{(6)}, say $(0,1)(2,3)$, then, because
\[(0,1,2,3)(0,1)(2,3) = (1,3),\]
it is identical with $P_1$.

\NFolio{1}{528}We likewise get from $P_2$ three conjugate groups, but they have no common divisor other than 1.

\emph{Thus there are no transitive permutation groups on four elements other than $P$, $Q$, $P_1$, $Q_1$, $P_2$, and the divisors of $P$ conjugate to $P_1$ and $P_2$.}

Among the intransitive groups, the group \Go{\Here-e-1-160-3}{(3)},
\[P_3 = 1, \ (0,2), \ (1,3), \ (0,2)(1,3),\]
also deserves to be singled out; it likewise gives rise to a system of three conjugate groups.

\WSec{1}{161}{Solution of biquadratic equations.}{Solution of biquadratic equations.}
The various methods for solving biquadratic equations differ in the order in which they use the various divisors of the group $P$.

Let $\alpha$, $\alpha_1$, $\alpha_2$, $\alpha_3$ be the roots of the biquadratic equation
\Weq{}{1}{f(x) = x^4 - a_1x^3 + a_2x^2 - a_3x + a_4 = 0.}

We denote the discriminant by $D$ and put
\Weq{}{2}{\sqrt{D} = (\alpha-\alpha_1)(\alpha-\alpha_2)(\alpha-\alpha_3)(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_2-\alpha_3).}
Let us also recall the expressions for the invariants (\Go{\Here-s-1-64}{\S~64}),
\Weq{}{3}{A = a_2^2 - 3a_1a_3 + 12a_4,}
\Weq{}{4}{\Tight B = 27a_1^2a_4 + 27a_3^2 + 2a_2^3 - 72a_2a_4 - 9a_1a_2a_3,}
which give $D$ in the form
\Weq{}{5}{27D = 4A^3 - B^2.}

If we first adjoin $\sqrt{D}$, the group of the equation is reduced to $Q$; if we then look for a function belonging to $Q_1$, this function reduces the group to $Q_1$. Since $Q_1$ has index 3 in $Q$, such a function depends on a cubic equation, and in fact, since $Q_1$ is a normal divisor of $Q$, on a normal equation. If, for example, we take
\Weq{}{6}{y = (\alpha-\alpha_1)(\alpha_2-\alpha_3)}
\NFolio{1}{529}as a function belonging to $Q_1$, the two conjugate values are
\Weq{}{7}{\begin{aligned}
y_1 &= (\alpha-\alpha_2)(\alpha_3-\alpha_1)\\
y_2 &= (\alpha-\alpha_3)(\alpha_1-\alpha_2).
\end{aligned}}

These three quantities are the roots of a cubic partial resolvent whose coefficients are easily formed as invariants of $f$ (cf. \Go{\Here-s-1-64}{\S~64}, 65, where the quantities $y$, $y_1$, $y_2$ were denoted by $U$, $V$, $W$). The equation is
\Weq{e-1-161-8}{8}{y^3 - Ay + \sqrt{D} = 0.}

Its discriminant is $B^2$, and we can easily determine the sign of the product of the differences of the roots (by comparing the terms of highest order according to Gauss's definition, \Go{\Here-s-1-45}{\S~45}, or from \Go{\Here-s-1-64}{\S~64}). This gives
\Weq{e-1-161-9}{9}{(y-y_1)(y-y_2)(y_1-y_2) = B.}

As we have already noted, equation \Go{\Here-e-1-161-8}{(8)} is a normal equation, and it is easy to give explicit expressions for $y_1$, $y_2$ in terms of $y$. Multiplying \Go{\Here-e-1-161-9}{(9)} by $(y_1-y_2)$ and using the formulas $(y-y_1)(y-y_2) = 3y^2 - A$, $(y_1-y_2)^2 = y^2 - 4y_1y_2 = 4A - 3y^2$, we find
\Weq{e-1-161-10}{10}{\begin{aligned}
B(y_1-y_2) &= -9y^4 + 15Ay^2 - 4A^2\\
 &= 6Ay^2 + 9y\sqrt{D} - 4A^2\\
y_1+y_2 &= -y,
\end{aligned}}
which determine $y_1$, $y_2$. So if we now adjoin $y$ as well, the group of the biquadratic equation is reduced to
\[Q_1 = 1, \ (0,2)(1,3), \ (0,1)(2,3), \ (0,3)(1,2).\]

This group is imprimitive (in three ways, in fact), and the equation can now be solved by two square roots. The best way to do this is as follows. The three quantities
\Weq{}{11}{\begin{aligned}
v_1 &= (\alpha+\alpha_1-\alpha_2-\alpha_3)^2\\
v_2 &= (\alpha-\alpha_1+\alpha_2-\alpha_3)^2\\
v_3 &= (\alpha-\alpha_1-\alpha_2+\alpha_3)^2
\end{aligned}}
all admit the permutations of the group $Q_1$ and so can be expressed rationally in terms of $y$. We find these expressions as follows. We have
\[\Folio{1}{530}\begin{aligned}
v_1 &= a_1^2 - 4(\alpha+\alpha_1)(\alpha_2+\alpha_3)\\
y_1-y_2 &= (\alpha+\alpha_1)(\alpha_2+\alpha_3) - 2(\alpha\alpha_1+\alpha_2\alpha_3)\\
a_2 &= (\alpha+\alpha_1)(\alpha_2+\alpha_3) + \alpha\alpha_1 + \alpha_2\alpha_3,
\end{aligned}\]
and so, if we form $v_2$, $v_3$ in the same way,
\Weq{e-1-161-12}{12}{\begin{aligned}
3v_1 &= 3a_1^2 - 8a_2 - 4y_1 + 4y_2\\
3v_2 &= 3a_1^2 - 8a_2 - 4y_2 + 4y\\
3v_3 &= 3a_1^2 - 8a_2 - 4y + 4y_1.
\end{aligned}}

But there is one further relation, which comes from the fact that the product
\[(\alpha+\alpha_1-\alpha_2-\alpha_3)(\alpha-\alpha_1+\alpha_2-\alpha_3)(\alpha-\alpha_1-\alpha_2+\alpha_3)\]
is a symmetric function of the $\alpha$'s and is easily found to be equal to
\[a_1^3 - 4a_1a_2 + 8a_3.\]
So we make the signs of the three root quantities depend on one another through the relation
\Weq{e-1-161-13}{13}{\sqrt{v_1}\sqrt{v_2}\sqrt{v_3} = a_1^3 - 4a_1a_2 + 8a_3}
and put
\Weq{}{14}{\begin{aligned}
\sqrt{v_1} &= \alpha+\alpha_1-\alpha_2-\alpha_3\\
\sqrt{v_2} &= \alpha-\alpha_1+\alpha_2-\alpha_3\\
\sqrt{v_3} &= \alpha-\alpha_1-\alpha_2+\alpha_3\\
a_1 &= \alpha+\alpha_1+\alpha_2+\alpha_3.
\end{aligned}}

It then follows that
\Weq{e-1-161-15}{15}{\begin{aligned}
4\alpha &= a_1+\sqrt{v_1}+\sqrt{v_2}+\sqrt{v_3}\\
4\alpha_1 &= a_1+\sqrt{v_1}-\sqrt{v_2}-\sqrt{v_3}\\
4\alpha_2 &= a_1-\sqrt{v_1}+\sqrt{v_2}-\sqrt{v_3}\\
4\alpha_3 &= a_1-\sqrt{v_1}-\sqrt{v_2}+\sqrt{v_3}.
\end{aligned}}

If we give $\sqrt{D}$ in \Go{\Here-e-1-161-8}{(8)} the opposite sign and replace $y$ by $-y$, then by \Go{\Here-e-1-161-10}{(10)} we must replace $y_1$, $y_2$ by $-y_2$, $-y_1$. Thus $v_1$ stays unchanged and $v_2$ and $v_3$ are interchanged. If we take another root of equation \Go{\Here-e-1-161-8}{(8)} for $y$, say $y_1$, then by \Go{\Here-e-1-161-9}{(9)} $y_1$, $y_2$ must be replaced by $y_2$, $y$, and the quantities $v_1$, $v_2$, $v_3$ undergo a cyclic permutation, which also permutes the quantities $\alpha_1$, $\alpha_2$, $\alpha_3$ cyclically in \Go{\Here-e-1-161-15}{(15)}. Finally, if we choose the signs of $\sqrt{v_1}$, $\sqrt{v_2}$, $\sqrt{v_3}$ differently, but so that \Go{\Here-e-1-161-13}{(13)} still holds, certain permutations likewise take place among the quantities \Go{\Here-e-1-161-15}{(15)}.

\NFolio{1}{531}\emph{Whatever values we assign to the multivalued algebraic quantities that occur in solving the equation, the expressions \Go{\Here-e-1-161-15}{(15)} therefore always represent the roots of our biquadratic equation in some order.}

We can be briefer about the other ways of solving the biquadratic equation.

If at first we adjoin not $\sqrt{D}$ but a function belonging to the group $P_1$, we get a cubic resolvent that is not a normal equation. For this function we can take, for example, $y_1^2$\Sic{1x117}, which satisfies the cubic equation
\Weq{}{16}{y^6 - 2Ay^4 + A^2y^2 - D = 0.}
Better still, we take for the roots of the cubic resolvent
\Weq{}{17}{z = y_1 - y_2, \quad z_1 = y_2 - y, \quad z_2 = y - y_1.}

Then $z_1$\Sic{1x118} belongs to the group $P_1$, as follows already from the second equation \Go{\Here-e-1-161-10}{(10)}, or can be seen directly. From \Go{\Here-e-1-161-8}{(8)} and \Go{\Here-e-1-161-9}{(9)} we get the cubic equation for $z$:
\Weq{e-1-161-18}{18}{z^3 - 3Az + B = 0.}

Furthermore, if we put
\Weq{}{19}{u = \alpha\alpha_1 + \alpha_2\alpha_3,}
we find
\[z = a_2 - 3u,\]
and from this the resolvent for $u$:
\Weq{e-1-161-20}{20}{u^3 - a_2u^2 + (a_1a_3 - 4a_4)u + 4a_2a_4 - a_1^2a_4 - a_3^2 = 0.}

But if we adjoin not one but all the roots of equation \Go{\Here-e-1-161-18}{(18)} or \Go{\Here-e-1-161-20}{(20)}, we come back to the group $Q_1$. By \Go{\Here-e-1-161-12}{(12)} the quantities $v_1, v_2, v_3$ are expressed directly in terms of $z, z_1, z_2$, so we can use formulas \Go{\Here-e-1-161-15}{(15)} to express the $\alpha$'s by this method as well.

We can also solve the biquadratic equation by first adjoining a function of the roots belonging to the cyclic group $P_2$ (a cyclic function), for example
\Weq{}{21}{w = \alpha\alpha_1^2 + \alpha_1\alpha_2^2 + \alpha_2\alpha_3^2 + \alpha_3\alpha^2.}

This function takes six values and is therefore a root of an equation of the sixth degree. But this equation of the sixth degree, as is easy to see, is imprimitive and can be reduced to
\NFolio{1}{532}an equation of the third degree and two square roots. This equation of the sixth degree is a total resolvent, and two of its roots suffice to express the roots $\alpha$ rationally. The form of this resolvent is not simple.

Finally, we can also aim to make the function $f(x)$ directly reducible by adjoining a function $\xi$ belonging to the group $P_3$, and so decompose it into two quadratic factors. Such a function $\xi$ is likewise a root of an equation of the sixth degree, which can also be reduced, through imprimitivity, to the third and second degrees. If, for example, we take
\Weq{}{22}{\xi = \alpha + \alpha_2 - \tfrac{1}{2}a_1 = \tfrac{1}{2}\sqrt{v_2},}
then the six roots are opposite in pairs, giving a cubic equation for $\xi^2$. The quadratic factors of $f(x)$ can then be expressed rationally in terms of one of these quantities $\xi$.

To simplify the formulas, suppose that $a_1 = 0$ and
\Weq{}{23}{f(x) = x^4 + ax^2 + bx + c.\Sic{1x119}}
Then
\[\begin{aligned}
(\alpha\alpha_2 - \alpha_1\alpha_3)\,\xi &= b \\
\alpha\alpha_2 + \alpha_1\alpha_3 &= \xi^2 + a,
\end{aligned}\]
and so
\Weq{e-1-161-24}{24}{2\,\alpha\alpha_2 = \frac{b}{\xi} + \xi^2 + a, \qquad 2\,\alpha_1\alpha_3 = -\frac{b}{\xi} + \xi^2 + a,}
and the two quadratic factors of $f(x)$ become the following:
\Weq{e-1-161-25}{25}{\begin{aligned}
x^2 - \xi x + \tfrac{1}{2}\Bigl(\dfrac{b}{\xi} + \xi^2 + a\Bigr) &= 0 \\
x^2 + \xi x + \tfrac{1}{2}\Bigl(-\dfrac{b}{\xi} + \xi^2 + a\Bigr) &= 0.
\end{aligned}}
For $\xi^2$ we then find by multiplication from \Go{\Here-e-1-161-24}{(24)} the cubic equation
\[4c = (\xi^2 + a)^2 - \frac{b^2}{\xi^2},\]
or
\Weq{}{26}{\xi^6 + 2a\xi^4 + (a^2 - 4c)\xi^2 - b^2 = 0.}

If we take any root of this equation of the sixth degree for $\xi$, each of equations \Go{\Here-e-1-161-25}{(25)} gives a pair of roots of $f(x) = 0$.

\NextFolio{1}{533}\WSec{1}{162}{Abelian equations.}{Abelian equations.}
The order of a transitive permutation group on $m$ digits is always divisible by $m$ and so is never less than $m$. For if $P$ is such a group and $Q_0$ is the set of permutations in $P$ that leave the digit 0 unchanged, then $Q_0$ is itself a group and hence a divisor of $P$. By the assumed transitivity we can now find in $P$ a system of permutations $\pi_1, \pi_2 \ldots \pi_{m-1}$ taking 0 into 1, 0 into 2, \ldots{} 0 into $m-1$, and then $Q_0\pi_1$\Sic{1x120} is the system of all the permutations of $P$ taking 0 into 1. Thus
\Weq{}{1}{P = Q_0 + Q_0\pi_1 + Q_0\pi_2 + \cdots + Q_0\pi_{m-1},}
so the order of $P$ is the product of $m$ and the order of $Q_0$.

\emph{The order of the Galois group of an irreducible equation, then, is never lower than the degree of the equation itself.}

We defined a normal equation earlier by requiring that it be irreducible and that each of its roots be expressible rationally in terms of any other (\Go{\Here-s-1-145}{\S~145}). It follows that the group of a normal equation must reduce to the identity group when we adjoin one root; and conversely, an equation whose group behaves in this way, if it is also irreducible, is always a normal equation.

Now, adjoining the root $\alpha_0$ reduces $P$ to $Q_0$, adjoining $\alpha_1$ reduces it to $\pi_1^{-1}Q_0\pi_1$, and so on. If, then, $P$ is to be the group of a normal equation, it is necessary and sufficient that $Q_0$ be the identity group, so that $\pi, \pi_1, \pi_2, \ldots \pi_{m-1}$ exhaust the group. Thus we have:

\emph{For an irreducible equation to be a normal equation, it is necessary and sufficient that the order of the group agree with the degree of the equation.}

We consider first the particular kind of equation to which the cyclotomic equations first solved by Gauss
\NFolio{1}{534}belong. Abel taught us to solve equations of this kind in general, and so we will call them \Example{1}\emph{Abelian equations} after him\footnote{Abel, Mémoire sur une classe d'équations résolubles algébriquement. Crelle's Journal f. Mathematik, vol.~4, 1829. Oeuvres complètes, nouvelle édition, 1881, vol.~1, p.~418.}.

\emph{An equation of the $m^{\text{th}}$ degree $F(x) = 0$ with the roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ is called an Abelian equation if each root can be expressed rationally in terms of one of them, $\alpha$, and if, when}
\Weq{e-1-162-2}{2}{\alpha_1 = \Theta_1(\alpha), \quad \alpha_2 = \Theta_2(\alpha) \ldots \alpha_{m-1} = \Theta_{m-1}(\alpha)}
\emph{are these rational expressions, the condition}
\Weq{e-1-162-3}{3}{\Theta_h\Theta_k(\alpha) = \Theta_k\Theta_h(\alpha)}
\emph{holds for any two of these functions.}

Here the notation $\Theta_h\Theta_k(\alpha)$ means that we evaluate the function $\Theta_h(x)$ at the argument $x = \Theta_k(\alpha)$. Of course, this whole definition refers to a particular field $\Omega$ taken as rational. When $\Omega$ is the field of rational numbers, the equations that determine the roots of unity certainly belong among these equations. For if $r$ is a primitive root among the $m^{\text{th}}$ roots of unity, every one of them has the form $\Theta_h(r) = r^h$, and
\[\Theta_h\Theta_k(r) = \Theta_k\Theta_h(r) = r^{hk}.\]

Likewise, if the field $\Omega$ contains the $m^{\text{th}}$ roots of unity $r$, the \emph{pure equation}
\[x^m - a = 0,\]
in which $a$ belongs to the field $\Omega$, is one of the Abelian equations. For if $\alpha$ is one of its roots, all the roots have the form
\[\alpha_h = r^h\alpha;\]
thus $\Theta_h(x) = r^hx$, and hence
\[\Theta_h\Theta_k(x) = \Theta_k\Theta_h(x) = r^{h+k}x.\]

If the function $F(x)$ is not irreducible, it has a definite irreducible factor $\varphi(x)$ with root $\alpha$, and the relations expressed in \Go{\Here-e-1-162-2}{(2)} and \Go{\Here-e-1-162-3}{(3)} hold among the roots of $\varphi(x) = 0$ as well. So by \Go{\Here-s-1-145}{\S~145}, $\varphi(x) = 0$ is a Galois resolvent of
\NFolio{1}{535}$F(x) = 0$, and when $\varphi(x) = 0$ is solved, all the roots of $F(x)$ are known. It is enough, then, to restrict ourselves to \emph{irreducible Abelian equations}.

The Galois group of an Abelian equation, whether the equation is irreducible or not (provided only that its roots are distinct), has the property that the commutative law holds when we compose its permutations; it is therefore a \emph{commutative group}.

Let
\Weq{}{4}{\alpha,\ \alpha_1 = \Theta_1(\alpha),\ \alpha_2 = \Theta_2(\alpha) \ldots \alpha_{m-1} = \Theta_{m-1}(\alpha)}
be the roots of $F(x)$ and
\Weq{}{5}{\alpha,\ \alpha' = \Theta'(\alpha),\ \alpha'' = \Theta''(\alpha) \ldots}
the roots among them of the irreducible factor $\varphi(x)$ of $F(x)$.

Since, as we have already noted, $\varphi(x) = 0$ is a Galois resolvent, the group of the equation consists of the substitutions of the field $\Omega(\alpha)$, that is, the substitutions
\Weq{}{6}{\sigma = (\alpha, \alpha),\ \sigma' = (\alpha, \alpha'),\ \sigma'' = (\alpha, \alpha'') \ldots.}

But this group obeys the commutative law. For let
\[\begin{aligned}
\sigma' &= (\alpha, \alpha') = [\alpha, \Theta'(\alpha)]\\
\sigma'' &= (\alpha, \alpha'') = [\alpha, \Theta''(\alpha)];
\end{aligned}\]
then by \Go{\Here-s-1-147}{\S~147},
\[\begin{aligned}
\sigma'\sigma'' &= [\alpha, \Theta'(\alpha)][\Theta'(\alpha), \Theta'\Theta''(\alpha)] = [\alpha, \Theta'\Theta''(\alpha)]\\
\sigma''\sigma' &= [\alpha, \Theta''(\alpha)][\Theta''(\alpha), \Theta''\Theta'(\alpha)] = [\alpha, \Theta''\Theta'(\alpha)].
\end{aligned}\]
By \Go{\Here-e-1-162-3}{(3)}, therefore, $\sigma'\sigma'' = \sigma''\sigma'$, where $\sigma', \sigma''$ can be any two of the substitutions $\sigma$. Consequently, the group of substitutions of the field $\Omega(\alpha)$, and with it the isomorphic permutation group of the equation $F(x) = 0$, is \emph{commutative}.

The converse also holds, but here we must assume \emph{irreducibility}.

\emph{An irreducible equation $\varphi(x) = 0$ with a commutative group is an Abelian equation.}

Let $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ be the roots of $\varphi(x) = 0$ and $P$ the group of this equation. The group is transitive because of the irreducibility of $\varphi(x)$, and we now assume it is commutative as well. Let $Q$ be the divisor of $P$ that leaves the element $0$
\NFolio{1}{536}fixed. If $\pi_i$ is a permutation taking the digit 0 into $i$, then $\pi_i^{-1}\,Q\,\pi_i$ is the group of permutations in $P$ that do not change the digit $i$. But in any composition of permutations from $P$ we can interchange the components, so
\[\pi_i^{-1}\,Q\,\pi_i = \pi_i^{-1}\pi_i\,Q = Q;\]
that is, the group $Q$ also leaves the digit $i$ unchanged. By transitivity of $P$, however, $i$ can stand for any of the digits $1,2\ldots m-1$. It follows that $Q$ consists of the single identity permutation, and that no permutation in $P$ other than the identity leaves a digit unchanged. If we now adjoin \emph{one} root $\alpha$, the group $P$ is reduced to the identity group, or, in other words, the equation is solved; $\varphi(x)=0$ is a normal equation and thus its own Galois resolvent. If $\alpha_k=\Theta_k(\alpha)$, the Galois group of this equation consists of the substitutions
\[\sigma_k = [\alpha,\Theta_k(\alpha)],\]
and
\[\sigma_h\sigma_k = [\alpha,\Theta_h\Theta_k(\alpha)],\quad \sigma_k\sigma_h = [\alpha,\Theta_k\Theta_h(\alpha)].
\Sic{1x121}\]

Since the group is assumed commutative, we must have
\[\Theta_h\Theta_k(\alpha) = \Theta_k\Theta_h(\alpha);\]
that is, $\varphi(x)=0$ is an \emph{Abelian equation}. This is why commutative groups are also called Abelian groups (\Go{\Here-s-1-148}{\S~148}). It follows too from the theorem given above about the group of a normal equation that, in a transitive Abelian permutation group, the number of permutations equals the number of digits permuted.

Here we assumed that the given equation was irreducible. If we also want to consider reducible equations with commutative groups, we need only replace the equation itself by one of its Galois resolvents.

Finally, note that in a commutative group every divisor is normal, since we always have $\pi^{-1}\varkappa\pi = \varkappa$ when $\pi$ and $\varkappa$ are arbitrary elements of a commutative group.

\NextFolio{1}{537}\WSec{1}{163}{Reduction of Abelian equations to cyclic ones.}{Reduction of Abelian equations to cyclic ones.}
We have already seen that in a transitive Abelian group no permutation other than the identity leaves a digit unchanged. But another theorem follows from this. Suppose a permutation $\pi$ of such a group is decomposed into its cycles, and the cycle with the fewest elements has length $r$. Then $\pi^r$ leaves the elements of this cycle unchanged and so must be the identity permutation. But it follows that all the other cycles of $\pi$, if there are any, must also consist of $r$ elements. Thus:

1. \emph{A permutation in a transitive Abelian group contains only cycles of the same length.}

The number $r$ of elements in a cycle must be a divisor of $m$, if $m$ is the order of the group, and if $m=rs$, then $s$ is the number of cycles of length $r$ that make up $\pi$.

Now if $P$ is the group of an Abelian equation $F(x)=0$, we pick out any nonidentity permutation $\pi$ from $P$ and decompose it into its cycles
\Weq{}{1}{\pi = \gamma\gamma_1\gamma_2\cdots\gamma_{s-1},}
where each of the cycles $\gamma$ acts on $r$ roots of the equation $F(x)=0$. We arrange these roots so that
\Weq{}{2}{\begin{aligned}
\gamma &= (\alpha,\alpha_1,\alpha_2\ldots\alpha_{r-1})\\
\gamma_1 &= (\beta,\beta_1,\beta_2\ldots\beta_{r-1})\\
&\ \,\vdots\\
\gamma_{s-1} &= (\sigma,\sigma_1,\sigma_2\ldots\sigma_{r-1}).
\end{aligned}}

If $\pi_1$ is any permutation of $P$, then by commutativity
\Weq{}{3}{\pi_1^{-1}\pi\pi_1 = \pi.}

By the theorem on forming the permutations $\pi_1^{-1}\pi\pi_1$ (\Go{\Here-s-1-154}{\S~154}, 6), $\pi$ must therefore remain unchanged when we carry out the permutations $\pi_1$ in the cycles of $\pi$. But since the cycles are completely determined, apart from their order
\NFolio{1}{538}and their starting element, it follows that applying any permutation $\pi_1$ from $P$ cannot separate the elements of an individual cycle $\gamma$ from one another. It can only permute them (cyclically) among themselves and can also interchange the cycles. The group is therefore \emph{imprimitive} if $s>1$.

A rational function of the arguments $\alpha,\alpha_1,\ldots\alpha_{r-1}$ that does not change its value when we subject the $\alpha$'s to the cyclic permutation $\gamma$ and its repetitions is called a \emph{cyclic function} of the $\alpha$'s. If we denote such a cyclic function by
\Weq{}{4}{\omega = \psi(\alpha,\alpha_1\ldots\alpha_{r-1})}
and the conjugate values of $\omega$ by
\Weq{e-1-163-5}{5}{\omega,\ \omega_1,\ \omega_2\ldots\omega_{s-1},}
putting, for example,
\Weq{}{6}{\omega_1 = \psi(\beta,\beta_1\ldots\beta_{r-1}),}
then by \Go{\Here-s-1-158}{\S~158} these quantities are the roots of an irreducible equation of the $s^{\text{th}}$ degree,
\Weq{}{7}{\Phi(t) = 0,}
whose group we find by looking for the permutations of the quantities \Go{\Here-e-1-163-5}{(5)} produced by $P$.

But we get the permutation of the quantities \Go{\Here-e-1-163-5}{(5)} produced by $\pi_1\pi_2$ by composing the two permutations that $\pi_1$ and $\pi_2$ produce separately, so the permutation group of \Go{\Here-e-1-163-5}{(5)} is commutative as well. Hence $\Phi(t)=0$ is an Abelian equation of the $s^{\text{th}}$ degree.

When we adjoin $\omega$, $F(x)$ decomposes into $s$ factors of the $r^{\text{th}}$ degree:
\[F(x) = F(x,\omega)F(x,\omega_1)\ldots F(x,\omega_{s-1}).\]
The first of these, $F(x,\omega)$, has the roots $\alpha,\alpha_1\ldots\alpha_{r-1}$, and the group of the equation $F(x,\omega)=0$ consists solely of the period of the cyclic permutation $\gamma$.

We will call an equation whose group consists of a single cycle and its repetitions a \Example{25}\emph{cyclic equation}, so that cyclic equations are the simplest special case of Abelian equations. Thus we have shown that solving any Abelian equation reduces to solving an Abelian equation of lower degree and to solving a series
\NFolio{1}{539}of cyclic equations. We can apply this theorem again to the auxiliary equation of the $s^{\text{th}}$ degree, and go on until this auxiliary equation is reduced to the first degree. We thus arrive at the result:

\emph{Solving an Abelian equation can always be reduced to solving a series of cyclic equations whose degrees are divisors of the degree of the given equation.}

We need not include irreducibility in the definition of cyclic equations. So we can state the definition generally as follows:

\emph{An equation of the $m^{\text{th}}$ degree $F(x) = 0$ with $m$ distinct roots is called a cyclic equation in the field $\Omega$ if its roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ are not rational but can be arranged so that the cyclic functions of the roots are rational in $\Omega$.}

Thus if
\Weq{}{7}{\pi = (\alpha, \alpha_1, \alpha_2 \ldots \alpha_{m-1}),}
then every function that admits the permutations of the cyclic group
\Weq{}{8}{C = 1, \pi, \pi^2, \pi^3 \ldots \pi^{m-1}}
must be contained in $\Omega$. The Galois group of a cyclic equation is either the period $C$ itself, in which case the equation is irreducible, or a divisor of $C$. In the latter case, if $e$ and $f$ are two integer factors of $m$ and
\[m = ef,\]
it consists of the permutations
\Weq{}{9}{C_e = 1, \pi^e, \pi^{2e} \ldots \pi^{(f-1)e},}
and the cyclic equation decomposes into $e$ factors of the $f^{\text{th}}$ degree. For let us take a function $\psi(\alpha, \alpha_1 \ldots \alpha_{m-1})$ \emph{belonging} to the group $C$. By assumption it equals a quantity in $\Omega$, which we denote by $a$. No permutation outside $C$ can then be applied to the rational equation $\psi = a$, and hence the group of the equation can contain no substitutions other than those that occur in $C$. If $\pi$ occurs in the group of the equation, then the group is identical with $C$, and since $C$ is transitive, the equation is irreducible. But if $\pi^e$ is the lowest power of $\pi$ that occurs in the
\NFolio{1}{540}group of the equation, then $C_e$ is this group. But $C_e$, if $e > 1$\Sic{1x123}, is intransitive, and the equation is reducible.

The reduction just carried out can also be applied to cyclic equations whose degree is not prime.

For if $m = ef$ is any decomposition of $m$ into two factors, the permutation $\pi^e$ decomposes into $e$ cycles $\gamma$ of $f$ elements each:
\Weq{}{10}{\begin{aligned}
\gamma &= (\alpha, \alpha_e, \alpha_{2e} \ldots \alpha_{(f-1)e}), \\
\gamma_1 &= (\alpha_1, \alpha_{e+1}, \alpha_{2e+1} \ldots \alpha_{(f-1)e+1}), \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\gamma_{e-1} &= (\alpha_{e-1}, \alpha_{2e-1}, \alpha_{3e-1} \ldots \alpha_{m-1}).
\end{aligned}
\Sic{1x122}}

Now we determine a function $\psi$ belonging to the first of these cycles and put
\Weq{}{11}{\begin{aligned}
\eta &= \psi(\alpha, \alpha_e, \alpha_{2e} \ldots \alpha_{(f-1)e}), \\
\eta_1 &= \psi(\alpha_1, \alpha_{e+1}, \alpha_{2e+1} \ldots \alpha_{(f-1)e+1}), \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{e-1} &= \psi(\alpha_{e-1}, \alpha_{2e-1}, \alpha_{3e-1} \ldots \alpha_{m-1}).
\end{aligned}}

These quantities are all distinct, but they remain unchanged under a cyclic permutation of their arguments. Applying the permutation $\pi$ takes the quantities
\[\eta, \eta_1, \eta_2 \ldots \eta_{e-1}\]
into one another cyclically, and so by assumption their cyclic functions, and hence their symmetric functions too, are rational. Thus they are the roots of a cyclic equation of the $e^{\text{th}}$ degree, while $F(x)$ decomposes into $e$ factors of the $f^{\text{th}}$ degree,
\[F(x) = F(x, \eta)\, F(x, \eta_1) \ldots F(x, \eta_{e-1}),\]
each of which gives a cyclic equation of the $f^{\text{th}}$ degree for the roots of one of the cycles $\gamma$.

For if we put, say,
\[F_1 = (x - \alpha)(x - \alpha_e) \ldots (x - \alpha_{(f-1)e}),\]
this function admits the permutations of the period of $\gamma$. So it also admits the permutations of the group that becomes the Galois group of our equation after we adjoin $\eta$, since its permutations can be made up only of powers of $\gamma,\Br  \gamma_1 \ldots\Br  \gamma_{e-1}$. By Lagrange's theorem [\Go{\Here-s-1-155}{\S~155}, 2]\Sic{1x124}, therefore, $F_1$ can be expressed rationally in terms of $\eta$, so $F_1 = F(x, \eta)$. But the equation
\NFolio{1}{541}$F(x, \eta) = 0$ is again cyclic in $\Omega(\eta)$, since the cyclic functions of its roots belong to this field.

Cyclic equations, like all Abelian equations, have the property that each root can be expressed rationally in terms of any other. Here these expressions can be arranged cyclically as follows. If $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$ are the roots of the cyclic equation $F(x) = 0$, then the integral function of the $(m-1)^{\text{th}}$ degree in $x$,
\[F(x)\left(\frac{\alpha_1}{x-\alpha} + \frac{\alpha_2}{x-\alpha_1} + \cdots + \frac{\alpha}{x-\alpha_{m-1}}\right) = \Psi(x),\]
is left unchanged by the permutation $\pi$ and is therefore contained in $\Omega$. If we put $x = \alpha,\Br  \alpha_1 \ldots\Br  \alpha_{m-1}$ in it and introduce the notation
\[\frac{\Psi(x)}{F'(x)} = \Theta(x),\]
then it follows that
\Weq{}{11}{\alpha_1 = \Theta(\alpha), \alpha_2 = \Theta(\alpha_1), \ldots \alpha_{m-1} = \Theta(\alpha_{m-2}), \alpha = \Theta(\alpha_{m-1});}
and this holds whether $F(x)$ is reducible or irreducible, provided only that $F(x)$ and $F'(x)$ have no common divisor.

Solving cyclic equations of the $m^{\text{th}}$ degree is thus made to depend on solving cyclic equations whose degrees are the prime factors of $m$. If, for example, $m$ is a power of $2$, we solve the equation by a series of square roots. It was along this path that Gauss first treated the cyclotomic equations\footnote{Gauss, Disquisitiones arithmeticae, Sectio VII.}.

Finally we add a remark that will be important for what follows: in prime degree the notions of a \emph{normal equation} and a \emph{cyclic equation} coincide. For a cyclic equation of prime degree is certainly a normal equation, since it is irreducible. Conversely, if the degree $n$ of a normal equation, which is at the same time the order of its group, is prime, and $\pi$ is a nonidentity permutation of this group, then the order of $\pi$, which must indeed be a divisor of $n$, is equal to $n$, and the group of the equation is $1, \pi, \pi^2 \ldots \pi^{n-1}$, hence cyclic.

\NextFolio{1}{542}\WSec{1}{164}{Lagrange's resolvents.}{Lagrange’s resolvents.}
The method for solving cyclic equations that we will now learn applies equally to prime and composite degrees. It uses certain expressions known as the \Example{139}\emph{resolvents of Lagrange}\footnote{Lagrange, Réflexions etc., see \Go{\Here-f-1-508}{p.~508}. Earlier, by resolvents we meant equations used to solve other equations; here they are functions used to do so.}, which are of great use in all investigations into the algebraic solution of equations.

Let $F(x) = 0$ be an equation with roots $\alpha,\Br  \alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_{m-1}$. We denote any $m^{\text{th}}$ root of unity by $\varepsilon$ and introduce the notation
\Weq{e-1-164-1}{1}{(\varepsilon, \alpha) = \alpha + \varepsilon\alpha_1 + \varepsilon^2\alpha_2 + \cdots + \varepsilon^{m-1}\alpha_{m-1}.}

It is these sums, defined in this way, that are called the \emph{resolvents of Lagrange}. If these functions are known for all $m^{\text{th}}$ roots of unity $\varepsilon$, then the equation itself is solved as well. For by \Go{\Here-e-1-133-6}{\S~133 (6)} we have
\Weq{e-1-164-2}{2}{\sum\limits^{\varepsilon}\,\varepsilon^k = m \ \text{ or } = 0,}
according as $k$ is divisible by $m$ or not, and from this it follows that
\Weq{e-1-164-3}{3}{m\alpha = \sum\limits^{\varepsilon}(\varepsilon, \alpha),}
where the sums extend over all the $m^{\text{th}}$ roots of unity $\varepsilon$. We can express the other roots in the same way:
\Weq{e-1-164-4}{4}{m\alpha_k = \sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon, \alpha),}
so that everything is indeed reduced to knowing $\varepsilon$ and the functions $(\varepsilon, \alpha)$.

The sums \Go{\Here-e-1-164-2}{(2)} and \Go{\Here-e-1-164-3}{(3)} can be written in a slightly different way, since all the $m^{\text{th}}$ roots of unity are powers of a primitive one. So if by $\varepsilon$ we mean a fixed primitive $m^{\text{th}}$ root of unity, and if $\lambda$ is an index that runs through a complete system of residues modulo $m$, say the
\NFolio{1}{543}sequence of numbers $0, 1 \ldots m-1$, we can write for equations \Go{\Here-e-1-164-2}{(2)}, \Go{\Here-e-1-164-3}{(3)}
\[m\alpha = \sum\limits^{\lambda}(\varepsilon^\lambda, \alpha), \quad m\alpha_k = \sum\limits^{\lambda}\varepsilon^{-\lambda k}(\varepsilon^\lambda, \alpha).\]

We first examine these resolvents $(\varepsilon, \alpha)$ as functions of the $m$ \emph{independent variables} $\alpha$. To simplify the formulas, we agree that $\alpha_m = \alpha_0 = \alpha$ and, more generally, that $\alpha_h = \alpha_k$ whenever $h \equiv k \pmod{m}$. We then get the whole system of variables $\alpha$ by letting the index in $\alpha_h$ run through a complete system of residues modulo $m$.

The following theorems now hold for these resolvents.

1. \emph{If we apply the cyclic permutation $\pi = (0, 1, \ldots m-1)$ to the indices of the $\alpha$'s, then $(\varepsilon, \alpha)$ goes over into $\varepsilon^{-1}(\varepsilon, \alpha)$, and under the permutation $\pi^k$, $(\varepsilon, \alpha)$ goes over into $\varepsilon^{-k}(\varepsilon, \alpha)$.}

This is immediate from definition \Go{\Here-e-1-164-1}{(1)} of the resolvents.

Next let $\nu$ be any positive exponent, and use the \Example{122}multinomial theorem to form $(\varepsilon, \alpha)^\nu$. In the expanded power we put $\varepsilon^m = 1$ and then collect terms by powers of $\varepsilon$. This gives an expression of the form
\Weq{e-1-164-5}{5}{\begin{aligned}(\varepsilon, \alpha)^\nu &= A_0^{(\nu)} + \varepsilon A_1^{(\nu)} + \varepsilon^2 A_2^{(\nu)} + \cdots + \varepsilon^{m-1}A_{m-1}^{(\nu)}\\ &= \sum\limits_{0,\,m-1}^{h} \varepsilon^h A_h^{(\nu)},\end{aligned}}
where $A_0^{(\nu)},\Br  A_1^{(\nu)} \ldots\Br  A_{m-1}^{(\nu)}$ are forms of the $\nu^{\text{th}}$ degree in the variables $\alpha$, with integer coefficients, and independent of $\varepsilon$. Here too, let $A_h = A_k$ whenever $h \equiv k \pmod{m}$. We then prove the theorem:

2. \emph{If we apply the cyclic permutation $\pi$ to the indices of the $\alpha$'s, the indices of the coefficients of $(\varepsilon, \alpha)^\nu$ undergo the cyclic permutation $\pi^\nu$, that is, $A_h^{(\nu)}$ goes over into $A_{h+\nu}^{(\nu)}$}.

To show this, note that formula \Go{\Here-e-1-164-5}{(5)} holds for any $m^{\text{th}}$ root of unity $\varepsilon$, including $1$, and so from \Go{\Here-e-1-164-2}{(2)} we have
\Weq{}{6}{mA_k^{(\nu)} = \sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon, \alpha)^\nu.}

\NFolio{1}{544}If on the right side of this formula we make the permutation $\pi$ in the indices of the $\alpha$'s, we get, by 1,
\[\sum\limits^{\varepsilon} \varepsilon^{-k-\nu}(\varepsilon,\alpha)^{\nu};\]
that is, $A_k^{(\nu)}$ goes over into $A_{k+\nu}^{(\nu)}$, as asserted in theorem 2.

Theorem 2 is a special case of a general theorem. If we expand a product of any number of factors
\[(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots,\]
where $\nu, \nu_1, \nu_2\dots$ are positive integers and $\lambda_1, \lambda_2\dots$ are arbitrary integers, and collect terms by powers of $\varepsilon$, as we did with $(\varepsilon,\alpha)^{\nu}$, let the result be
\Weq{e-1-164-7}{7}{(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots = \sum\limits_{0,\,m-1}^{h}\varepsilon^h B_h,}
where the $B_h$ are forms in the variables $\alpha$ that are independent of $\varepsilon$. As this expansion too holds for all $m^{\text{th}}$ roots of unity $\varepsilon$, we can apply formula \Go{\Here-e-1-164-2}{(2)} and find
\[mB_k = \sum\limits^{\varepsilon} \varepsilon^{-k}(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots,
\Sic{1x125}\]
from which we can conclude by 1 that $B_k$ is taken by the substitution $\pi$ into
\[B_{k+\nu+\lambda_1\nu_1+\lambda_2\nu_2+\cdots}.\]
Thus we have:

3. \emph{The permutation $\pi$, applied to the indices of the $\alpha$'s, produces among the indices of the coefficients of the product}
\Weq{}{8}{(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots,\Sic{1x126}}
\emph{collected by powers of $\varepsilon$, the permutation $\pi^{\nu+\lambda_1\nu_1+\lambda_2\nu_2\cdots}$.}

In these theorems the permutation $\pi$ can be repeated; they remain true when $\pi$ is replaced by any power of $\pi$, and they hold whatever $m^{\text{th}}$ root of unity $\varepsilon$ may be. But if $\varepsilon$ is an imprimitive root of unity, certain simplifications occur that we have yet to see. If $e$ is a divisor of $m$,
\[m = ef,\]
and $\varepsilon$ is any $e^{\text{th}}$ root of unity, expression \Go{\Here-e-1-164-1}{(1)} becomes
\[\begin{aligned}
(\varepsilon,\alpha) &= \alpha + \varepsilon\alpha_1 + \cdots + \varepsilon^{e-1}\alpha_{e-1}\\
&\quad + \alpha_e + \varepsilon\alpha_{e+1} + \cdots + \varepsilon^{e-1}\alpha_{2e-1}\\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&\quad + \alpha_{e(f-1)} + \varepsilon\alpha_{e(f-1)+1} + \cdots + \varepsilon^{e-1}\alpha_{m-1}.
\end{aligned}\]

\NFolio{1}{545}We now introduce the notation
\Weq{}{9}{\begin{aligned}
\eta &= \alpha + \alpha_e + \alpha_{2e} + \cdots + \alpha_{(f-1)e}\\
\eta_1 &= \alpha_1 + \alpha_{e+1} + \alpha_{2e+1} + \cdots + \alpha_{(f-1)e+1},\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
\eta_{e-1} &= \alpha_{e-1} + \alpha_{2e-1} + \alpha_{3e-1} + \cdots + \alpha_{m-1},
\end{aligned}}
and call these quantities, as Gauss did in the special case of cyclotomy, the $f$-term periods of the quantities $\alpha$. Then
\Weq{e-1-164-10}{10}{(\varepsilon,\alpha) = \eta + \varepsilon\eta_1 + \varepsilon^2\eta_2 + \cdots + \varepsilon^{e-1}\eta_{e-1},}
for which we can also write $(\varepsilon,\eta)$.

Applying the permutation $\pi$ to the indices of $\alpha$ produces, among the indices, taken modulo $e$, of the quantities $\eta$, the cyclic permutation
\Weq{}{11}{\gamma = (0, 1, 2\dots e-1).}

In keeping with formula \Go{\Here-e-1-164-10}{(10)}, we can now also write formulas \Go{\Here-e-1-164-5}{(5)} and \Go{\Here-e-1-164-7}{(7)} as follows:
\[(\varepsilon,\eta)^{\nu} = E_0^{(\nu)} + \varepsilon E_1^{(\nu)} + \varepsilon^2 E_2^{(\nu)} + \cdots + \varepsilon^{e-1}E_{e-1}^{(\nu)},\]
\[\Tight (\varepsilon,\eta)^{\nu}(\varepsilon^{\lambda_1},\eta)^{\nu_1}(\varepsilon^{\lambda_2},\eta)^{\nu_2}\dots = G_0 + \varepsilon G_1 + \varepsilon^2 G_2 + \cdots + \varepsilon^{e-1}G_{e-1},\]
where
\[E_k^{(\nu)} = A_k^{(\nu)} + A_{e+k}^{(\nu)} + \cdots + A_{(f-1)e+k}^{(\nu)}\]
and
\[G_k = B_k + B_{e+k} + \cdots + B_{(f-1)e+k},\]
and $E_k^{(\nu)}$ and $G_k$ are integral homogeneous functions of the $\alpha$'s that can also be expressed as functions of the $\eta$'s.

The quantities $\eta_k$, $E_k^{(\nu)}$, $G_k$ remain unchanged if the permutation $\pi^e$ is applied to their indices, that is, if the index is changed by a multiple of $e$, and so we can now complete theorems 2 and 3 as follows:

4. \emph{If $\varepsilon$ is any $e^{\text{th}}$ root of unity and $e$ is a divisor of $m$, then, when the permutation $\pi$ is applied to the indices of $\alpha$, the indices $k$ of the coefficients $E_k^{(\nu)}$ of $(\varepsilon,\eta)^{\nu}$ undergo the permutation $\gamma^{\nu}$, and the indices of the coefficients $G$ of the product $(\varepsilon,\eta)^{\nu}(\varepsilon^{\lambda_1},\eta)^{\nu_1}(\varepsilon^{\lambda_2},\eta)^{\nu_2}\dots$ undergo the permutation $\gamma^{\nu+\lambda_1\nu_1+\lambda_2\nu_2\dots}$}

\NextFolio{1}{546}\WSec{1}{165}{Solution of cyclic equations.}{Solution of cyclic equations.}
By applying the theorems just proved, the resolvents of Lagrange lead to the solution of cyclic equations, or more precisely to their reduction to \emph{pure equations}.

We now take the $\alpha$ to be not arbitrary variables but the roots of a cyclic equation, so that the cyclic functions of the $\alpha$ are to be treated as known quantities.

By the theorem in \Go{\Here-s-1-164}{\S~164}, 2, the coefficients of $(\varepsilon,\alpha)^m$ are cyclic functions of the $\alpha$.

If we take $a_0, a_1\dots a_{m-1}$ to be quantities in $\Omega$ and set
\Weq{}{1}{\psi_\lambda = a_0 + a_1\varepsilon^\lambda + a_2\varepsilon^{2\lambda} + \cdots + a_{m-1}\varepsilon^{(m-1)\lambda},}
it follows from this theorem that
\Weq{e-1-165-2}{2}{(\varepsilon^\lambda,\alpha) = \sqrt[m]{\psi_\lambda}.}

If $\varepsilon$ in this formula denotes a primitive $m^{\text{th}}$ root of unity, all the resolvents are included in the form $(\varepsilon^\lambda,\alpha)$.

If we also note that $(1,\alpha) = a$, the sum of the roots, is among the known quantities, then by \Go{\Here-e-1-164-3}{\S~164 (3)} we have
\Weq{e-1-165-3}{3}{m\alpha = a + \sqrt[m]{\psi_1} + \sqrt[m]{\psi_2} + \cdots + \sqrt[m]{\psi_{m-1}}.}
Thus $\alpha$ is expressed in radicals of the $m^{\text{th}}$ degree, which contain under the radical signs not only the quantities that were in $\Omega$ to begin with but also $m^{\text{th}}$ roots of unity.

Taken by itself, each of these radicals has $m$ distinct values, which differ from one another by factors that are $m^{\text{th}}$ roots of unity. If we give each $m^{\text{th}}$ root all its values, \Go{\Here-e-1-165-3}{(3)} gives us many distinct values of $\alpha$, among which, by \Go{\Here-e-1-164-4}{\S~164, (4)}, are all the roots $\alpha,\Br  \alpha_1,\Br  \alpha_2\dots\Br \alpha_{m-1}$. But the number of expressions derived in this way from \Go{\Here-e-1-165-3}{(3)} is much greater, and we still have to tell which to keep and which to discard. The simplest way is the following.

\NFolio{1}{547}Applying the theorem in \Go{\Here-s-1-164}{\S~164}, 3, to just two factors, we find that
\[(\varepsilon,\alpha)^{\nu}(\varepsilon^{\lambda},\alpha)^{\mu}
\Sic{1x127}\]
is a function in $\Omega(\varepsilon)$ if $\nu + \lambda\mu \equiv 0 \pmod{m}$. So if we set $\mu = 1$, $\nu = m - \lambda$, and let
\[\chi_\lambda = b_0^{(\lambda)} + b_1^{(\lambda)}\varepsilon + \cdots + b_{m-1}^{(\lambda)}\varepsilon^{m-1}\]
denote a quantity in $\Omega(\varepsilon)$, it follows that
\[(\varepsilon,\alpha)^{m-\lambda}(\varepsilon^{\lambda},\alpha) = \chi_\lambda,\]
and hence by \Go{\Here-e-1-165-2}{(2)} that
\Weq{}{4}{\sqrt[m]{\psi_\lambda} = \frac{\chi_\lambda}{\left(\sqrt[m]{\psi_1}\right)^{m-\lambda}} = \frac{\chi_\lambda\left(\sqrt[m]{\psi_1}\right)^{\lambda}}{\psi_1}.}
Thus, with $\varepsilon$ a fixed primitive $m^{\text{th}}$ root of unity, all the radicals occurring in \Go{\Here-e-1-165-3}{(3)} are expressed rationally in terms of one of them, $\sqrt[m]{\psi_1}$.

If we give this one radical its $m$ distinct values, we get from \Go{\Here-e-1-165-3}{(3)} precisely the $m$ distinct values of $\alpha$.

There is only one exceptional case in which this procedure cannot be used, namely when $\psi_1 = 0$. But with a slight change in the procedure we can get rid of this exception. First we need the following.

Let $p$ be a prime that divides $m$, with $m = pn$; as before, let $\varepsilon$ be any fixed primitive $m^{\text{th}}$ root of unity. Then there is always a $\lambda$ not divisible by $p$ for which $(\varepsilon^{\lambda},\alpha)$ is nonzero. For if we form the difference $\alpha_n - \alpha_0$ by the formula in \Go{\Here-e-1-164-4}{\S~164, (4)}, we get
\[m(\alpha_n - \alpha_0) = \sum\limits_{0,\,m-1}^{\lambda}(\varepsilon^{-n\lambda} - 1)(\varepsilon^{\lambda},\alpha).\]
Now $\varepsilon^{-n\lambda} - 1$ is always $= 0$ whenever $\lambda$ is divisible by $p$, and if $(\varepsilon^{\lambda},\alpha)$ vanishes in all the other cases, that is, whenever $\lambda$ is not divisible by $p$, then $\alpha_n = \alpha_0$, contrary to the assumption that the $\alpha$ are all distinct. Thus there is at least one $\lambda$ not divisible by $p$ for which $(\varepsilon^{\lambda},\alpha)$ is nonzero.

We now decompose $m$ into its prime factors and set
\[m = p_1 p_2 \dots,\]
\NFolio{1}{548}where $p_1, p_2 \ldots$ are powers of \emph{distinct} primes. We also set
\[m = p_1 m_1 = p_2 m_2 \ldots\]
and choose, as we have just shown we can always do, $\lambda_1$ relatively prime to $p_1$, $\lambda_2$ relatively prime to $p_2$, and so on, such that
\[(\varepsilon^{\lambda_1}, \alpha), \quad (\varepsilon^{\lambda_2}, \alpha) \ldots\]
are nonzero. Then by the theorem in \Go{\Here-s-1-164}{\S~164}, 3,
\Weq{e-1-165-5}{5}{(\varepsilon^{\lambda}, \alpha)(\varepsilon^{\lambda_1}, \alpha)^{m_1 \nu}(\varepsilon^{\lambda_2}, \alpha)^{m_2 \nu} \ldots = \chi_{\lambda}}
is a quantity in $\Omega(\varepsilon)$ if
\Weq{e-1-165-6}{6}{\lambda \equiv -\nu(\lambda_1 m_1 + \lambda_2 m_2 + \cdots) \pmod{m}.}

But $(\varepsilon^{\lambda_1}, \alpha)^{m_1}$ is a $p_1^{\text{th}}$ root of a function in $\Omega(\varepsilon)$, so we set
\Weq{}{7}{(\varepsilon^{\lambda_1}, \alpha)^{m_1} = \sqrt[p_1]{\varphi_1}, \quad (\varepsilon^{\lambda_2},\alpha)^{m_2} = \sqrt[p_2]{\varphi_2} \ldots, \quad (\varepsilon^{\lambda}, \alpha) = \sqrt[m]{\psi_{\lambda}}.\Sic{1x128}}

Then \Go{\Here-e-1-165-5}{(5)} gives
\Weq{e-1-165-8}{8}{\sqrt[m]{\psi_{\lambda}} = \frac{\chi_{\lambda}}{\left(\sqrt[p_1]{\varphi_1}\sqrt[p_2]{\varphi_2} \ldots \right)^{\nu}}.}

Now $(\lambda_1 m_1 + \lambda_2 m_2 + \cdots)$ is relatively prime to $m$, since $m_2 \ldots$ are divisible by $p_1$ while $\lambda_1 m_1$ is relatively prime to $p_1$. Thus for each $\lambda$, \Go{\Here-e-1-165-6}{(6)} gives us a number $\nu$ completely determined modulo $m$.

If we now substitute the expressions \Go{\Here-e-1-165-8}{(8)} into \Go{\Here-e-1-165-3}{(3)} and give the radicals $\sqrt[p_1]{\varphi_1},\Br  \sqrt[p_2]{\varphi_2} \ldots$ all their values, we get exactly $m$ distinct values of $\alpha$ and no more.

We can use these last results to derive, in a somewhat more general form, a representation of the roots $\alpha$ that Abel gives in the passage cited, and that applies when the field $\Omega$ is real, that is, consists entirely of real numbers. The functions $\varphi, \psi, \chi$, as we used them above, are then made up of real numbers and the root of unity $\varepsilon$, which is found by dividing the circumference of the circle into $m$ equal parts. We may take, for example,
\[\varepsilon = e^{\frac{2\pi i}{m}} = \cos\frac{2\pi}{m} + i \sin\frac{2\pi}{m}.\]

When $\varepsilon$ is replaced by $\varepsilon^{-1}$, the function $\varphi_1$ goes over into its complex conjugate, which we denote by $\varphi_1'$.

\NFolio{1}{549}Let us choose a positive quantity $\varrho_1$ and an angle $\Theta_1$ so that
\Weq{}{9}{\varphi_1 = \varrho_1 e^{i\Theta_1}, \qquad \varphi_1' = \varrho_1 e^{-i\Theta_1},}
or
\Weq{e-1-165-10}{10}{\begin{aligned} \varphi_1 &= \varrho_1(\cos\Theta_1 + i\sin\Theta_1) \\ \varphi_1' &= \varrho_1(\cos\Theta_1 - i\sin\Theta_1). \end{aligned}}
It follows as well that
\Weq{e-1-165-11}{11}{\varrho_1^2 = \varphi_1 \varphi_1'.}

Now
\Weq{}{12}{(\varepsilon^{\lambda_1}, \alpha)(\varepsilon^{-\lambda_1}, \alpha) = \pm a_1}
is a quantity in the field $\Omega(\varepsilon)$ by (\Go{\Here-s-1-164}{\S~164}, 3), and in fact it is real, since it does not change when we pass to its complex conjugate, that is, when we interchange $\varepsilon$ and $\varepsilon^{-1}$. We choose the sign so that $a_1$ is positive. Thus by \Go{\Here-e-1-165-11}{(11)}, since $\varrho_1^2$ is positive,
\[\varrho_1^2 = (\pm a_1)^m = a_1^m,\]
and it follows that for odd $m$ we must have the upper sign, whereas for even $m$ the lower sign can also occur. We then have
\Weq{}{13}{\varrho_1 = \sqrt{a_1^m},}
where the square root is to be taken positive.

For the same reason,
\Weq{}{14}{\frac{\varphi_1 + \varphi_1'}{2} = b_1, \qquad \frac{\varphi_1 - \varphi_1'}{2i} = c_1}
are real quantities in $\Omega(\varepsilon)$, and from \Go{\Here-e-1-165-10}{(10)} we get
\Weq{e-1-165-15}{15}{\cos\Theta_1 = \frac{b_1}{\sqrt{a_1^m}}, \qquad \sin\Theta_1 = \frac{c_1}{\sqrt{a_1^m}},}
which also gives the relation
\[a_1^m = b_1^2 + c_1^2.\]

We therefore have
\[\sqrt[p_1]{\varphi_1} = \sqrt{a_1}^{\,m_1}\, e^{\frac{i\Theta_1}{p_1}},\]
and now we do the same with the functions $\varphi_2$ and so on. Thus we determine $\Theta_2 \ldots$ from a system of equations like \Go{\Here-e-1-165-15}{(15)}, and if we further set
\Weq{e-1-165-16}{16}{m_1\Theta_1 + m_2\Theta_2 + \cdots = \Theta,}
then by \Go{\Here-e-1-165-8}{(8)} we have
\Weq{}{17}{\Folio{1}{550}\sqrt[m]{\psi_{\lambda}} = \chi_{\lambda}\left(\sqrt{a_1^{m_1} a_2^{m_2} \ldots}\right)^{-\nu} e^{-\frac{i\Theta}{m}\nu}.}

By \Go{\Here-e-1-165-15}{(15)} we may write
\[e^{i\Theta_1} = \frac{b_1 + ic_1}{\sqrt{a_1^m}}, \qquad e^{i\Theta_2} = \frac{b_2 + ic_2}{\sqrt{a_2^m}} \cdots,\]
and so if we separate the real and imaginary parts to get
\Weq{}{18}{(b_1 + ic_1)^{m_1}(b_2 + ic_2)^{m_2} \cdots = B + iC}
and set
\Weq{}{19}{a_1^{m_1} a_2^{m_2} \cdots = A,}
it follows from \Go{\Here-e-1-165-16}{(16)} that
\[e^{i\Theta} = \frac{B + iC}{\sqrt{A}^{\,m}},\]
and hence that
\Weq{e-1-165-20}{20}{\sqrt{A}^{\,m}\cos\Theta = B, \qquad \sqrt{A}^{\,m}\sin\Theta = C,}
and
\Weq{e-1-165-21}{21}{\sqrt[m]{\psi_{\lambda}} = \chi_{\lambda}\sqrt{A}^{-\nu}\left(\cos\frac{\Theta\nu}{m} - i\sin\frac{\Theta\nu}{m}\right).}

The angle $\Theta$ is determined by \Go{\Here-e-1-165-20}{(20)} only up to a multiple of $2\pi$, so if we put $\Theta + 2h\pi$ in place of $\Theta$ and let $h$ run from $0$ to $m - 1$, \Go{\Here-e-1-165-21}{(21)} gives us the $m$ distinct values of the root quantity. The functions $\cos\dfrac{\Theta\nu}{m}$ and $\sin\dfrac{\Theta\nu}{m}$ can in turn be expressed rationally in terms of $\cos\dfrac{\Theta}{m}$, $\sin\dfrac{\Theta}{m}$. The solution of cyclic equations in the real field $\Omega$ thus comes down to the following.

\emph{First we adjoin to the field} $\Omega$ the $m^{\text{th}}$ \emph{root of unity $\varepsilon$ (division of the circumference of the circle into $m$ equal parts). We then know $A, B, C$. Next we adjoin the positive square root $\sqrt{A}$, after which \Go{\Here-e-1-165-20}{(20)} gives us $\cos\Theta$ and $\sin\Theta$. Finally we adjoin $\cos\dfrac{\Theta}{m}$, $\sin\dfrac{\Theta}{m}$ (division of the angle $\Theta$ into $m$ parts). The cyclic equation is then solved by \Go{\Here-e-1-165-21}{(21)}}.

These considerations lead to one more interesting result about the reality of the roots of cyclic equations.

\NFolio{1}{551}If, as in \Go{\Here-s-1-163}{\S~163}, we express each root in the sequence $\alpha,\Br  \alpha_1,\Br  \ldots\Br  \alpha_{m-1}$ rationally in terms of the one before it,
\[\alpha_1 = \Theta(\alpha), \quad \alpha_2 = \Theta(\alpha_1), \ldots \alpha_{m-1} = \Theta(\alpha_{m-2}), \quad \alpha = \Theta(\alpha_{m-1}),\]
where $\Theta(x)$, since we are assuming $\Omega$ is real, denotes a real rational function of $x$, it follows first of all that if one of the roots is real, all the others must be real too. This always happens when $m$ is odd, since a real equation of odd degree must always have at least one real root.

When $m$ is even, there may also be nonreal roots, and if one root is nonreal, they must all be so, since if there is a real root, all the others are real too. If we denote by $\Theta^{\nu}(x)$ the result of iterating the function $\Theta$ $\nu$ times, then
\[\alpha_{\nu+k} = \Theta^{\nu}(\alpha_k).
\Sic{1x129}\]

Thus if $\alpha = \alpha_0$ and $\alpha_k$ are complex conjugates, then for every $\nu$ the functions $\Theta^{\nu}(\alpha_0)$ and $\Theta^{\nu}(\alpha_k)$, that is, $\alpha_{\nu}$ and $\alpha_{\nu+k}$, are complex conjugates too.

It follows that $2k = m$ must hold, and we conclude that in the case of nonreal roots,
\[\alpha_k \quad \text{and} \quad \alpha_{k + \frac{m}{2}}\]
form a pair of complex conjugate roots for every index $k$.

Cubic equations become cyclic equations on adjunction of the square root of the discriminant. If the discriminant is positive, the roots are real, in agreement with this theorem.

\WSec{1}{166}{Division of the angle.}{Division of the angle.}
The equations on which the division of an angle into $m$ equal parts depends are also cyclic equations, and it was to this division that we reduced the general cyclic equations in a real field.

The problem can be stated as follows:

\emph{If} $\cos m\varphi$ and $\sin m\varphi$ \emph{are given, we are to find from them} $\cos\varphi$ and $\sin\varphi$.

\NFolio{1}{552}We take the given values of $\cos m\varphi$ and $\sin m\varphi$ to be less than 1 and to have sum of squares $= 1$.

We also adjoin $m^{\text{th}}$ roots of unity, which we will study in more detail in the next chapter, but which in any case depend on equations of degree less than $m$. To keep the field real, however, we adjoin not the roots of unity themselves but
\Weq{e-1-166-1}{1}{\sin\frac{2\pi}{m}, \qquad \cos\frac{2\pi}{m}.}

Let the field $\Omega$ then consist of all rational numbers and the rational functions of $\cos m\varphi$, $\sin m\varphi$, $\cos\frac{2\pi}{m}$, $\sin\frac{2\pi}{m}$.

We gave the equation of the $m^{\text{th}}$ degree on which $x = 2\cos\varphi$ depends in \Go{\Here-s-1-137}{\S~137}, in the form
\Weq{e-1-166-2}{2}{2\cos m\varphi = A_m(x),}
where $A_m(x)$ is an integral function of $x$ of the $m^{\text{th}}$ degree. But there we also found the equation
\Weq{e-1-166-3}{3}{\sin\varphi = \frac{\sin m\varphi}{B_m(x)},}
which expresses $\sin\varphi$ rationally in terms of $x$. The roots of unity do not yet occur in these formulas.

The $m$ roots of \Go{\Here-e-1-166-2}{(2)} now have the following meaning:
\[x_0 = 2\cos\varphi, \qquad x_1 = 2\cos\left(\varphi + \frac{2\pi}{m}\right)\dots,\]
\[\Tight x_{m-1} = 2\cos\left(\varphi + \frac{2(m-1)\pi}{m}\right).\]
With the help of \Go{\Here-e-1-166-2}{(2)} and \Go{\Here-e-1-166-3}{(3)}, and after adjoining the quantities \Go{\Here-e-1-166-1}{(1)}, we can express each of them as a rational function of another, as follows:
\[x_1 = f(x_0), \qquad x_2 = f(x_1)\dots, \qquad x_0 = f(x_{m-1}).\]

Any function of $x_0, x_1 \dots x_{m-1}$ can therefore be expressed as a rational function $F(x_0)$, and under a cyclic permutation
\[F(x_0) \text{ passes into } F(x_1), \ F(x_1) \text{ into } F(x_2) \dots F(x_{m-1}) \text{ into } F(x_0).\]
For a \emph{cyclic function}, then,
\NFolio{1}{553}\[F(x_0) = F(x_1) \cdots = F(x_{m-1}) = \frac{1}{m}\left[F(x_0) + F(x_1) \cdots + F(x_{m-1})\right],\]
and consequently $F(x_0)$ is rational, since it is expressed as a symmetric function of the roots.

\emph{The division of the angle therefore depends on a cyclic equation.}

This cyclic equation is irreducible; for if, in any rational equation $\Phi(x_0, \cos m\varphi, \sin m\varphi) = 0$, we replace $\varphi$ by $\varphi + \frac{2\pi k}{m}$, it becomes
\[\Phi(x_k, \cos m\varphi, \sin m\varphi) = 0,\]
and so it is satisfied by \emph{all} the roots of \Go{\Here-e-1-166-2}{(2)}.

If we were to adjoin only $\cos m\varphi$, and not $\sin m\varphi$ as well, the equation would no longer be cyclic. This is easy to see in the example of trisection, where $\sin m\varphi$ is precisely the square root of the discriminant (\Go{\Here-s-1-112}{\S~112}).

\UnitStart{c-1-16}{1}{Chapter 16. Cyclotomy.}{Volume I, Chapter 16}
\NextFolio{1}{554}\ChapterHead{Sixteenth Chapter.}{Cyclotomy.}
\WSec{1}{167}{The cyclotomic periods and the period equations.}{The cyclotomic periods and the period equations.}
The most important of the Abelian equations are those on which finding the roots of unity depends. We already learned the elementary properties of these roots in the twelfth chapter. Because of their relation to the geometric problem of dividing the circumference of a circle into a specified number of equal parts, all the equations connected with this problem are also called \emph{cyclotomic equations}.

The field $\Omega$, which contains the quantities we take as known, is here just the \emph{field of rational numbers}, which we will call the field $R$.

We will begin by considering the $n^{\text{th}}$ roots of unity on the assumption that $n$ is an odd prime (the prime 2 raises no further questions, since the only square roots of unity, $\pm 1$, are in $R$).

Besides the rational $n^{\text{th}}$ root of unity 1, there are $n - 1$ primitive roots, which can be represented by the transcendental expressions
\[e^{\frac{2\pi i}{n}}, \quad e^{\frac{4\pi i}{n}}, \quad e^{\frac{6\pi i}{n}} \dots e^{\frac{2(n-1)\pi i}{n}}.\]
If we denote one of them by $r$, then
\Weq{e-1-167-1}{1}{r, \ r^2, \ r^3 \dots r^{n-1}}
\NFolio{1}{555}also represents the whole system. In the exponent of $r$, only the residue modulo $n$ matters, since $r^h = r^k$ holds if and only if $h \equiv k \pmod{n}$.

As we saw in the twelfth chapter, the quantities \Go{\Here-e-1-167-1}{(1)} are the roots of an \emph{irreducible equation} of the $(n-1)^{\text{th}}$ degree,
\Weq{e-1-167-2}{2}{X = x^{n-1} + x^{n-2} + x^{n-3} + \cdots + x + 1 = 0,}
and we will first show that this equation is \emph{cyclic}. This follows from the existence of primitive roots of the prime $n$, which we studied in \Go{\Here-s-1-136}{\S~136}. We showed there that for every prime $n$ there are certain numbers $g$, called primitive roots of $n$, which are characterized by the fact that among the remainders on dividing the powers
\[1, \ g, \ g^2, \ g^3 \dots g^{n-2}\]
by $n$, each of the numbers
\[1, \ 2, \dots n-1
\Sic{1x130}\]
occurs exactly once. The residue of a power $g^h$ stays the same if $h$ is changed by a multiple of $n-1$. If
\[g^\alpha \equiv a \pmod{n},\]
then $\alpha$ is called the index of $a$ ($\alpha = \ind a$), and $a$ the number or numerus. The index is taken modulo $n-1$, the numerus modulo $n$ (\Go{\Here-s-1-136}{\S~136}).

If we take such a primitive root of $n$, we can write the quantities \Go{\Here-e-1-167-1}{(1)}, apart from their order, as
\[r, \ r^g, \ r^{g^2} \dots r^{g^{n-2}},\]
or, if we set
\Weq{e-1-167-3}{3}{r^{g^h} = r_h,}
as
\Weq{e-1-167-4}{4}{r, \ r_1, \ r_2 \dots r_{n-2}.}

Every number in the field $R(r)$, that is, every rational function of $r$, can be put in the form
\Weq{e-1-167-5}{5}{\varphi(r) = b_0 + b_1 r + b_2 r^2 + \cdots + b_{n-2} r^{n-2},}
or, since by \Go{\Here-e-1-167-2}{(2)}
\[1 + r + r^2 + \cdots + r^{n-1} = 0,\]
\NFolio{1}{556}in the form
\Weq{e-1-167-6}{6}{\varphi(r) = (b_1 - b_0)\,r + (b_2 - b_0)\,r^2 + \cdots + (b_{n-2} - b_0)\,r^{n-2} - b_0 r^{n-1};}
or again, since the powers $r, r^2, \ldots r^{n-1}$ are the same as $r, r_1, r_2 \ldots r_{n-2}$ apart from their order, in the form
\Weq{e-1-167-7}{7}{\varphi(r) = a\,r + a_1 r_1 + a_2 r_2 + \cdots + a_{n-2} r_{n-2},}
where the coefficients $b$ and $a$ are rational numbers.

I. \emph{Such a function $\varphi(r)$ can be zero only if all its coefficients $a, a_1 \ldots a_{n-2}$ vanish;}

\noindent for the expression \Go{\Here-e-1-167-5}{(5)} shows that $\varphi(r)$ cannot vanish unless $b_0, b_1 \ldots b_{n-2}$ are all zero. But if these are zero, \Go{\Here-e-1-167-6}{(6)} shows that all the coefficients $a$ must be zero too. Thus $\varphi(r)$ can be put in the form \Go{\Here-e-1-167-7}{(7)} in only one way.

If we stipulate that $a_h$ and $r_h$ do not change when the index $h$ is increased by a multiple of $n - 1$, we can also write
\Weq{}{8}{\varphi(r) = \sum\limits^{h} a_h r_h}
and let $h$ run through a complete system of residues modulo $n - 1$.

We must now show that the group of the equation $X = 0$ is none other than the period of the cyclic permutation
\[\pi = (r, r_1, r_2 \ldots r_{n-2}).\]

We denote this period, or cyclic group, by
\Weq{}{9}{C = 1, \pi, \pi^2 \ldots \pi^{n-2}.}

The equation $X = 0$ is certainly a \emph{normal equation}, since it is irreducible and by \Go{\Here-e-1-167-3}{(3)} all its roots can be expressed rationally in terms of one of them. It is therefore its own Galois resolvent (\Go{\Here-s-1-145}{\S~145}). Its substitutions are
\Weq{e-1-167-10}{10}{(r, r), (r, r_1), (r, r_2) \ldots (r, r_{n-2}),}
and by \Go{\Here-e-1-167-3}{(3)} we have
\[(r, r_h) = (r_k, r_{k+h}).\]

It follows that $(r, r_1)$ induces the cyclic permutation $\pi$ on the roots \Go{\Here-e-1-167-4}{(4)}, and hence that the group of substitutions
\NFolio{1}{557}\Go{\Here-e-1-167-10}{(10)} is isomorphic to the permutation group $C$. Thus $C$ is the Galois group of $X = 0$.

By \Go{\Here-s-1-163}{\S~163}, we can reduce the equation $X = 0$ to a series of cyclic equations of lower degree by finding functions that belong to the divisors of the group $C$. Now if we decompose $n - 1$ into two factors $e, f$, setting
\[n - 1 = ef,\]
the divisors of $C$ are the cyclic groups
\Weq{}{11}{C_e = 1, \pi^e, \pi^{2e} \ldots \pi^{(f-1)e},}
and in them the permutation $\pi^e$ is the same as the substitution $(r, r_e)$.

To get a function of the roots that belongs to $C_e$ and has as simple a form as possible, we follow Gauss in considering the $f$-\emph{term periods}
\Weq{e-1-167-12}{12}{\begin{aligned}
\eta &= r + r_e + r_{2e} + \cdots + r_{(f-1)e} \\
\eta_1 &= r_1 + r_{e+1} + r_{2e+1} + \cdots + r_{(f-1)e+1} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{e-1} &= r_{e-1} + r_{2e-1} + r_{3e-1} + \cdots + r_{n-2},
\end{aligned}}
which come from the first of them by the substitutions $(r, r),\Br  (r, r_1),\Br  (r, r_2) \ldots\Br  (r, r_{e-1})$. We also call the quantities \Go{\Here-e-1-167-12}{(12)} a system of \emph{conjugate periods}.

Each of these functions is unchanged by the substitution $(r, r_e)$, and they are all distinct from one another, since an equation $\eta_h - \eta_k = 0$, with $h$ different from $k$, could be written in the form
\[a r + a_1 r_1 + \cdots + a_{n-2} r_{n-2} = 0,\]
where the $a, a_1 \ldots a_{n-2}$ are integers not all zero ($+ 1$, $0$, or $- 1$), which is impossible by Theorem I. Each of the periods \Go{\Here-e-1-167-12}{(12)}, then, is a function \emph{belonging} to the group $C_e$, and these quantities are consequently the roots of an irreducible equation of the $e^{\text{th}}$ degree with integer coefficients. Once one of these quantities is adjoined, finding $r$ still depends on an equation of degree $f$.

By the general theorems of the fourteenth chapter, every function of the $r$ that admits the substitutions of the group $C_e$ can be expressed rationally in terms of any one of the quantities $\eta$. Here, however, we can also state the following theorem:

\NFolio{1}{558}II. \emph{Every number in $R(r)$ that admits the substitution $(r, r_e)$, and thus every number in the field $R(\eta)$, can be expressed as a homogeneous linear function of the \Example{90}periods $\eta, \eta_1 \ldots \eta_{e-1}$}.

For by I we can put every number of $R(r)$ in the form
\Weq{e-1-167-13}{13}{\varphi(r) = \sum a_h r_h}
in one and only one way, with rational coefficients $a_h$ and with $h$ running through a complete system of residues modulo $n - 1$. But
\[\varphi(r_e) = \sum a_h r_{h+e} = \sum a_{h-e} r_h,\]
so if $\varphi(r) = \varphi(r_e)$ is to hold, then $a_{h-e} = a_h$ must hold for every $h$; hence also $a_h = a_{h+e} = a_{h+2e} \ldots$. We can therefore put \Go{\Here-e-1-167-13}{(13)} in the form
\[\varphi(r) = \sum\limits_{0,\,e-1}^{h} a_h r_h + \sum\limits_{0,\,e-1}^{h} a_h r_{h+e} + \cdots + \sum\limits_{0,\,e-1}^{h} a_h r_{h+(f-1)e},\]
or
\Weq{e-1-167-14}{14}{\varphi(r) = a\eta + a_1\eta_1 + \cdots + a_{e-1}\eta_{e-1},}
as we were to prove. We should also note that if $\varphi$ has integer coefficients, the coefficients of the $\eta_h$ are integers too.

Since every number in the field $R(\eta)$ can be expressed in the linear form \Go{\Here-e-1-167-14}{(14)} in one and only one way, we call the system of quantities $\eta,\Br  \eta_1,\Br  \eta_2 \ldots\Br  \eta_{e-1}$ a \emph{basis of the field $R(\eta)$}.

If we know how to express the product of any two periods $\eta_h \eta_k$ in the form \Go{\Here-e-1-167-14}{(14)}, we can apply this repeatedly to express all rational functions of the periods $\eta$ in the same form. In the same way it is easy to form the equation whose roots are the $e$ quantities $\eta$, by applying the procedure to the product
\Weq{}{15}{F_e(x) = (x - \eta)(x - \eta_1) \cdots (x - \eta_{e-1}).}
This equation can also be written in determinant form.

Set
\Weq{}{16}{\eta\eta_h = a_{0,h}\eta + a_{1,h}\eta_1 + \cdots + a_{e-1,h}\eta_{e-1},}
where $a_{0,h}, a_{1,h} \ldots a_{e-1,h}$ are integers; we will see in more detail later how to calculate them. If we write this equation for $h = 0, 1, \ldots e - 1$ in the form
\[\Folio{1}{559}\begin{aligned}
(a_{0,0} - \eta)\,\eta + &\ a_{1,0}\eta_1 + \cdots \hspace{2em} a_{e-1,0}\eta_{e-1} = 0 \\
a_{0,1}\eta \ + &\ (a_{1,1} - \eta)\eta_1 + \cdots \hspace{2em} a_{e-1,1}\eta_{e-1} = 0 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
a_{0,e-1}\eta \ + &\ a_{1,e-1}\eta_1 + \cdots (a_{e-1,e-1} - \eta)\eta_{e-1} = 0,
\end{aligned}
\Sic{1x131}\]
we see that since $\eta, \eta_1 \ldots \eta_{e-1}$ do not vanish, the determinant of this system must be zero, so that
\Weq{e-1-167-17}{17}{\begin{vmatrix} a_{0,0}-\eta, & a_{1,0}, & \ldots & a_{e-1,0} \\ a_{0,1}, & a_{1,1}-\eta, & \ldots & a_{e-1,1} \\ \cdots & \cdots & \cdots & \cdots \\ a_{0,e-1}, & a_{1,e-1}, & \ldots & a_{e-1,e-1}-\eta \end{vmatrix} = 0.}
If we write $x$ in place of $\eta$, this must agree with $F_e(x)$ up to sign.

\emph{The function $F_e(x)$ thus has not just rational but integer coefficients.}

We can now also form the equation of the $f^{\text{th}}$ degree whose roots are $r, r_e, r_{2e} \ldots r_{(f-1)e}$; for with $x$ an indeterminate\Sic{1x132},
\Weq{e-1-167-18}{18}{\Phi_e(x) = (x - r)(x - r_e) \cdots (x - r_{(f-1)e})}
is a function in the field $R(\eta)$. Its coefficients can easily be calculated from Newton's formulas, which express the coefficients of an equation in terms of the power sums of its roots (\Go{\Here-s-1-42}{\S~42}). For by \Go{\Here-e-1-167-12}{(12)} and \Go{\Here-e-1-167-3}{(3)} we have
\[r^{g^h} + r_e^{g^h} + \cdots + r_{(f-1)e}^{g^h} = \eta_h,\]
so the period is itself equal to one of the power sums, and every power sum is equal to one of the periods.

The equation \Go{\Here-e-1-167-18}{(18)} can be treated just like the equation \Go{\Here-e-1-167-2}{(2)}, for the group of $\Phi_e(x) = 0$ is precisely $C_e$, and if $e'$ is a divisor of $f$, say $f = e'f'$, then $C_{ee'}$ is a divisor of $C_e$. But the period
\[\eta' = r + r_{ee'} + r_{2ee'} + \cdots + r_{(f'-1)ee'}\]
belongs to $C_{ee'}$, so it depends on an equation of degree $e'$ in the field $R(\eta)$.

If we take the numbers $e, e' \ldots$ to be primes, the series of resolvents consists of a series of equations whose degrees are the prime factors of $n - 1$.

As for the group of the equation of the $e^{\text{th}}$ degree whose roots are the $e$ quantities $\eta$, we find it very simply
\NFolio{1}{560}by noting that the substitution $(r, r_h)$ induces the substitution $(\eta_k, \eta_{k+h})$ among the $\eta_k$, when the index of $\eta$ is taken modulo $e$. The group of $F_e(x) = 0$ therefore consists of the powers of the cyclic permutation
\[(\eta, \eta_1, \eta_2 \ldots \eta_{e-1}).\]

\WSec{1}{168}{Gauss's method of calculating the resolvents.}{Gauss’s method of calculating the resolvents.}
To solve the cyclotomic equation in specific cases, all that remains, after what we worked out in the preceding section, is to express the products of any two conjugate periods as linear functions of those same periods. Gauss gave a simple procedure for this, which we will now learn. For this we need to change the notation for the periods a little.

We write any two of the periods in \Go{\Here-e-1-167-12}{\S~167, (12)} as
\Weq{e-1-168-1}{1}{\begin{aligned}
\eta^{(\lambda)} &= r^\lambda + r^{\lambda'} + r^{\lambda''} + \cdots\\
\eta^{(\mu)} &= r^\mu + r^{\mu'} + r^{\mu''} + \cdots,
\end{aligned}}
so that if $\lambda \equiv g^h \pmod{n}$, then $\eta^{(\lambda)} = \eta_h$ or, equivalently, $\eta^{(\lambda)} = \eta_{\ind \lambda}$; then
\Weq{e-1-168-2}{2}{\begin{aligned}
\lambda' &\equiv \lambda g^e, & \lambda'' &\equiv \lambda g^{2e} \cdots\\
\mu' &\equiv \mu g^e, & \mu'' &\equiv \mu g^{2e} \cdots
\end{aligned} \pmod{n}.}
Thus if we let the symbols $s$ and $t$ each run through a complete system of residues modulo $f$, we have
\[\eta^{(\lambda)} = \sum\limits^{s} r^{\lambda g^{se}}, \qquad \eta^{(\mu)} = \sum\limits^{t} r^{\mu g^{te}}.\]
Their product is
\[\eta^{(\lambda)} \eta^{(\mu)} = \sum\limits^{s}\sum\limits^{t} r^{\lambda g^{se} + \mu g^{te}}.\]

In forming this sum, if we first hold $s$ fixed and sum over $t$, we may replace $t$ by $t + s$, since both run through a complete system of residues modulo $f$ at the same time. This gives
\[\eta^{(\lambda)}\eta^{(\mu)} = \sum\limits^{s}\sum\limits^{t} r^{(\lambda + \mu g^{te})g^{se}}.\]

\NFolio{1}{561}But we may interchange the order of summation, giving also
\Weq{e-1-168-3}{3}{\eta^{(\lambda)}\eta^{(\mu)} = \sum\limits^{t}\sum\limits^{s} r^{(\lambda + \mu g^{te})g^{se}}.}
Now the sum over $s$,
\[\sum\limits^{s} r^{(\lambda + \mu g^{te})g^{se}},\]
is itself one of the periods, namely, in the notation \Go{\Here-e-1-168-1}{(1)}, the period
\[\eta^{(\lambda + \mu g^{te})}.\]

It follows from \Go{\Here-e-1-168-2}{(2)} and \Go{\Here-e-1-168-3}{(3)} that
\Weq{e-1-168-4}{4}{\eta^{(\lambda)}\eta^{(\mu)} = \eta^{(\lambda+\mu)} + \eta^{(\lambda+\mu')} + \eta^{(\lambda+\mu'')} + \cdots.}

The right-hand side of this expression contains $f$ terms; of course the same period may occur more than once among them. The improper period $\eta^{(0)}$, which is to be set equal to the integer $f$, may also occur. If we want to restore the homogeneous form of the expression, we use the relation
\[\eta + \eta_1 + \eta_2 + \cdots + \eta_{e-1} = -1,\]
which is just another way of writing the equation in \Go{\Here-e-1-167-2}{\S~167, (2)}.

Once we have calculated the expression for a product $\eta\eta_h$ by \Go{\Here-e-1-168-4}{(4)}, in the form we gave it above,
\Weq{}{5}{\eta\eta_h = a_{0,h}\eta + a_{1,h}\eta_1 + \cdots + a_{e-1,h}\eta_{e-1},}
we get the product of any two of the periods by the substitution $(\eta, \eta_k)$:
\Weq{}{6}{\eta_k\eta_{h+k} = a_{0,h}\eta_k + a_{1,h}\eta_{k+1} + \cdots + a_{e-1,h}\eta_{k-1}.}

To illustrate these rules with a simple example, we take $n = 13$. For 13, 2 is a primitive root, and we can use the table of indices given in \Go{\Here-s-1-136}{\S~136}:
\Weq{e-1-168-7}{7}{\begin{array}{c|cccccccccccc}
I & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11\\
\hline
N & 1, & 2, & 4, & 8, & 3, & 6, & 12, & 11, & 9, & 5, & 10, & 7
\end{array}.}

If we first take $e = 3$, $f = 4$, we get a cubic resolvent whose roots are
\Weq{}{8}{\begin{aligned}
\eta &= r + r_3 + r_6 + r_9\\
\eta_1 &= r_1 + r_4 + r_7 + r_{10}\\
\eta_2 &= r_2 + r_5 + r_8 + r_{11}.
\end{aligned}}
From table \Go{\Here-e-1-168-7}{(7)} we may also write them as
\Weq{}{9}{\Folio{1}{562}\begin{aligned}
\eta &= r + r^{-5} + r^{-1} + r^5 = \eta^{(1)}\\
\eta_1 &= r^2 + r^3 + r^{-2} + r^{-3} = \eta^{(2)}\\
\eta_2 &= r^4 + r^6 + r^{-4} + r^{-6} = \eta^{(4)}.
\end{aligned}}
Applying formula \Go{\Here-e-1-168-4}{(4)} gives, for example,
\[\begin{aligned}
\eta\eta &= \eta^{(2)} + \eta^{(-4)} + \eta^{(0)} + \eta^{(6)} = 4 + \eta^{(2)} + 2\eta^{(4)}\\
&= -4\eta - 3\eta_1 - 2\eta_2,
\end{aligned}\]
and in this way we get the formulas
\[\begin{aligned}
\eta^2 &= -4\eta - 3\eta_1 - 2\eta_2,\\
\eta\eta_1 &= \eta + 2\eta_1 + \eta_2,\\
\eta\eta_2 &= 2\eta + \eta_1 + \eta_2.
\end{aligned}\]
By \Go{\Here-e-1-167-17}{\S~167, (17)}, the equation for $\eta$ is thus
\[\begin{vmatrix}
-4-\eta, & -3, & -2\\
1, & 2-\eta, & 1\\
2, & 1, & 1-\eta
\end{vmatrix} = 0,\]
or
\Weq{}{10}{\eta^3 + \eta^2 - 4\eta + 1 = 0.}
The discriminant of this equation comes out to $169 = 13^2$, so it is positive. The equation therefore has three real roots, and, since the constant term is positive, two are positive and one is negative.

If we set $r = e^{\frac{2\pi i}{13}}$, this gives
\[\begin{aligned}
\eta &= 2\cos\frac{2\pi}{13} + 2\cos\frac{10\pi}{13} = 2\left(\cos\frac{2\pi}{13} - \cos\frac{3\pi}{13}\right),\\
\eta_1 &= 2\cos\frac{4\pi}{13} + 2\cos\frac{6\pi}{13} = 2\left(\cos\frac{4\pi}{13} + \cos\frac{6\pi}{13}\right),\\
\eta_2 &= 2\cos\frac{8\pi}{13} + 2\cos\frac{12\pi}{13} = -2\left(\cos\frac{\pi}{13} + \cos\frac{5\pi}{13}\right),
\end{aligned}\]
or again
\[\begin{aligned}
\eta &= 4\cos\frac{4\pi}{13}\cos\frac{6\pi}{13}, \qquad \eta_1 = 4\cos\frac{\pi}{13}\cos\frac{5\pi}{13},\\
\eta_2 &= -4\cos\frac{2\pi}{13}\cos\frac{3\pi}{13}.
\end{aligned}\]
Thus $\eta_2$ is the negative root, $\eta_1$ the larger and $\eta$ the smaller of the two positive roots.

The equation of the $4^{\text{th}}$ degree whose roots are $r$, $r^{-1}$, $r^5$, $r^{-5}$ is now easy to form if we set
\[\Folio{1}{563}\xi = r + r^{-1} = 2\cos\frac{2\pi}{13}, \qquad \xi' = r^5 + r^{-5} = 2\cos\frac{10\pi}{13}.\]
For
\[\xi + \xi' = \eta, \qquad \xi\xi' = \eta_2,\]
so
\Weq{e-1-168-11}{11}{\xi^2 - \eta\xi + \eta_2 = 0}
is the quadratic equation for $\xi$, from which we get the biquadratic equation for $r$,
\Weq{}{12}{r^4 - \eta r^3 + (\eta_2 + 2)r^2 - \eta r + 1 = 0.}

The quadratic equation \Go{\Here-e-1-168-11}{(11)} has one positive and one negative root. The positive root is $2\cos\frac{2\pi}{13}$. Instead of calculating $r$ itself, we then calculate $2\sin\frac{2\pi}{13}$, which we get as the positive square root $\sqrt{4 - \xi^2}$.

Instead of the three four-term periods $\eta$, we could also have started with two periods of six terms:
\Weq{}{13}{\begin{aligned}
\zeta &= r + r^3 + r^4 + r^{-1} + r^{-3} + r^{-4} \\
\zeta_1 &= r^2 + r^5 + r^6 + r^{-2} + r^{-5} + r^{-6}.
\end{aligned}}

For the product $\zeta\zeta_1$, formula \Go{\Here-e-1-168-4}{(4)} gives the value $3(\zeta + \zeta_1)$, or $-3$, so that $\zeta$, $\zeta_1$ are the roots of the quadratic equation
\Weq{}{14}{\zeta^2 + \zeta - 3 = 0.}
Since we can easily see from the expression in cosines that $\zeta$ is positive, it follows that
\Weq{}{15}{\zeta = \frac{-1 + \sqrt{13}}{2}, \qquad \zeta_1 = \frac{-1 - \sqrt{13}}{2}.}

After adjoining the values $\zeta$, $\zeta_1$, we can form a cubic equation for the two-term periods. If we set
\[\begin{aligned}
\xi &= r + r^{-1}, & \xi_1 &= r^2 + r^{-2},\\
\xi_2 &= r^4 + r^{-4}, & \xi_3 &= r^5 + r^{-5},\\
\xi_4 &= r^3 + r^{-3}, & \xi_5 &= r^6 + r^{-6},
\end{aligned}\]
it follows that
\[\zeta = \xi + \xi_2 + \xi_4, \qquad \zeta_1 = \xi_1 + \xi_3 + \xi_5, \qquad \zeta + \zeta_1 = -1,\]
and further that
\[\xi\xi_2 = \xi_3 + \xi_4, \qquad \xi\xi_4 = \xi_1 + \xi_2, \qquad \xi_2\xi_4 = \xi + \xi_5,\]
\[\Tight \xi\xi_2\xi_4 = 2 + \zeta_1 = 1 - \zeta.\]
\NFolio{1}{564}Thus $\xi$, $\xi_2$, $\xi_4$ are the roots of the cubic equation
\Weq{}{16}{x^3 - \zeta x^2 - x - 1 + \zeta = 0.}

\WSec{1}{169}{Reduction of the cyclotomic equation to pure equations.}{Reduction of the cyclotomic equation to pure equations.}
In his very first account, in the disq. arithm., Gauss used the resolvents to reduce the cyclotomic equations directly to \emph{pure equations}\footnote{Gauss, disq. arithm. art.~359, 360; disq. circa aequationes puras ulterior evolutio, Werke vol.~II. Lagrange, rés. des équations numériques. Jacobi, ``Ueber die Kreistheilung und ihre Anwendung in der Zahlentheorie''. Werke vol.~6. Kummer, Crelle's Journal, vol.~35 and Abhandl. d. Berl. Akademie 1856. We should also mention Eisenstein and Cauchy. A connected account of the theory of cyclotomy, with historical references, can be found in Bachmann's book ``Die Lehre von der Kreistheilung''. Leipzig 1872.}. To do this, we set
\[n - 1 = m,\]
and denote, as in the preceding chapter, a primitive $m^{\text{th}}$ root of unity by $\varepsilon$ and the $n^{\text{th}}$ roots of unity in the order fixed above by $r, r_1, r_2 \ldots r_{m-1}$. The resolvents of Lagrange are then
\[(\varepsilon^\lambda, r) = \sum\limits_{0,\,n-2}^{h} \varepsilon^{\lambda h} r_h = \sum\limits_{0,\,n-2}^{h} \varepsilon^{\lambda h} r^{g^h},\]
where $\lambda$ is an arbitrary exponent taken modulo $m$.

If we set $g^h = s$, so that $h \equiv \ind s \pmod{m}$, we may also write
\Weq{}{1}{(\varepsilon^\lambda, r) = \sum\limits_{1,\,n-1}^{s} \varepsilon^{\lambda\,\ind s} r^s.}

The next step in reducing these expressions rests on calculating the product of two such resolvents. We denote by $\mu$ a second number like $\lambda$ and let $s$ and $t$ each run independently through a system of residues modulo $n$, omitting zero.

Then
\[(\varepsilon^\lambda, r)(\varepsilon^\mu, r) = \sum\limits^{s} \sum\limits^{t} r^{(s+t)} \varepsilon^{\lambda\,\ind s + \mu\,\ind t}.\]

\NFolio{1}{565}If we sum over $t$ first, we may put $st$ in place of $t$, since $s$ is nonzero and so $st$ and $t$ run through a complete system of residues modulo $n$ together. This gives
\Weq{e-1-169-2}{2}{(\varepsilon^\lambda, r)(\varepsilon^\mu, r) = \sum\limits^{s} \sum\limits^{t} r^{s(t+1)} \varepsilon^{(\lambda+\mu)\,\ind s} \varepsilon^{\mu\,\ind t}.}

We deal first with the special case $\mu = -\lambda$, which we get from \Go{\Here-e-1-169-2}{(2)} by summing over $s$ first:
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = \sum\limits^{t} \varepsilon^{-\lambda\,\ind t} \sum\limits^{s} r^{s(t+1)}.\]

Here
\[\begin{aligned}
\sum\limits^{s} r^{s(t+1)} &= -1, \quad \text{if } t = 1, 2 \ldots n-2\\
&= n-1, \quad \text{if } t = n-1,
\end{aligned}\]
so, since by \Go{\Here-s-1-136}{\S~136} $\ind(n-1) = \frac{1}{2}(n-1)$ and
\[\varepsilon^{\frac{n-1}{2}} = -1,\]
we have
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = -\sum\limits_{1,\,n-1}^{t} \varepsilon^{-\lambda\,\ind t} + (-1)^\lambda n.\]

In the sum over $t$, $\ind t$ runs through a complete system of residues modulo $n-1$. If we assume, then, that $\lambda$ is \emph{not divisible} by $n-1$,
\[\sum\limits_{1,\,n-1}^{t} \varepsilon^{-\lambda\,\ind t} = 0,\]
and hence
\Weq{e-1-169-3}{3}{(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = (-1)^\lambda n;}
whereas if $\lambda$ is divisible by $n-1$, then $(\varepsilon^\lambda, r) = (1, r) = -1$.

We now go on, then, with the sum \Go{\Here-e-1-169-2}{(2)}, assuming that $\lambda + \mu$ is not divisible by $(n-1)$. Then $\sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s} = 0$, and in the sum on the right-hand side of \Go{\Here-e-1-169-2}{(2)} we may leave out the terms corresponding to $t = n-1$. This gives
\Weq{e-1-169-4}{4}{\begin{aligned}
(\varepsilon^\lambda, r)(\varepsilon^\mu, r) &= \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t} \sum\limits_{1,\,n-1}^{s} \varepsilon^{(\lambda+\mu)\,\ind s} r^{s(t+1)}\\
&= \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind(t+1)} \sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s(t+1)} r^{s(t+1)}.
\end{aligned}}

Now with $t$ fixed, $s(t+1)$ runs through a complete system of residues modulo $n$ along with $s$, so
\[\Folio{1}{566}\sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s(t+1)} r^{s(t+1)} = \sum\limits^{s} \varepsilon^{(\lambda+\mu)\,\ind s} r^s = (\varepsilon^{\lambda+\mu}, r),\]
and formula \Go{\Here-e-1-169-4}{(4)} gives
\Weq{e-1-169-5}{5}{\frac{(\varepsilon^\lambda, r)(\varepsilon^\mu, r)}{(\varepsilon^{\lambda+\mu}, r)} = \psi_{\lambda,\mu}(\varepsilon),}
if for short we set
\Weq{e-1-169-6}{6}{\sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind(t+1)} = \psi_{\lambda,\mu}(\varepsilon)}
and assume that $\lambda + \mu$ is not divisible by $n - 1 = m$. These functions $\psi$ are then made up of the $(n-1)^{\text{th}}$ roots of unity $\varepsilon$ with integer coefficients, and are therefore known if we take the $(n-1)^{\text{th}}$ roots of unity to be known. They are numbers in the field $R(\varepsilon)$.

We now assume that $\lambda$ is divisible by $\mu$, so we replace $\lambda$ by $\mu\lambda$ and set
\Weq{}{7}{\alpha = \varepsilon^\mu,}
so that $\alpha$ can also be a nonprimitive $(n-1)^{\text{th}}$ root of unity, for example an $e^{\text{th}}$ root of unity (if, as above, $m = ef$ and we take $\mu$ to be divisible by $f$, say $= f$). We must, however, exclude the case $\alpha = 1$, that is, $e = 1$.

We then set
\Weq{e-1-169-8}{8}{\sum\limits_{1,\,n-2}^{t} \alpha^{\ind t - (\lambda+1)\,\ind(t+1)} = \psi_\lambda(\alpha);}
here $\psi_\lambda(\alpha)$ is a number in the field $R(\alpha)$ that can easily be calculated with the help of a table of indices, and $\lambda$ can be taken modulo $e$. Formula \Go{\Here-e-1-169-5}{(5)} gives, under this assumption,
\Weq{e-1-169-9}{9}{(\alpha^\lambda, r)(\alpha, r) = (\alpha^{\lambda+1}, r)\psi_\lambda(\alpha),}
and this formula holds as long as $\mu(\lambda+1)$ is not divisible by $n - 1$: if $\mu$ is coprime to $m$, so that $\alpha$ is a primitive $m^{\text{th}}$ root of unity, it holds for $\lambda = 1, 2 \ldots n-3$, and if $f$ is the greatest common divisor of $\mu$ and $m$ and $m = ef$, it holds for $\lambda = 1, 2 \ldots e-2$.

Formula \Go{\Here-e-1-169-3}{(3)} now gives, if $\alpha^\lambda$ is not $= 1$,
\Weq{e-1-169-10}{10}{(\alpha^\lambda, r)(\alpha^{-\lambda}, r) = (-1)^{\mu\lambda} n.}

Formulas \Go{\Here-e-1-169-9}{(9)} and \Go{\Here-e-1-169-10}{(10)} are enough to determine not only the $r$ themselves but also all the periods $\eta$ by radicals whose degrees are the primes that divide $m$, with the functions $\psi_\lambda$ appearing under the radicals as the known quantities.

\NFolio{1}{567}Since the $f$-term periods include the quantities $r$ (for $f = 1$), let us go straight to finding these periods.

So let $\alpha$ be a primitive $e^{\text{th}}$ root of unity, and let us set $\mu = f$.

Then
\[(\alpha^\lambda, r) = r + \alpha^\lambda r_1 + \alpha^{2\lambda} r_2 + \cdots + \alpha^{(n-2)\lambda} r_{n-2},\]
or, by \Go{\Here-e-1-167-12}{\S~167, (12)},
\Weq{}{11}{(\alpha^\lambda, r) = (\alpha^\lambda, \eta) = \eta + \alpha^\lambda \eta_1 + \alpha^{2\lambda} \eta_2 + \cdots + \alpha^{(e-1)\lambda} \eta_{e-1},}
and formulas \Go{\Here-e-1-169-9}{(9)} and \Go{\Here-e-1-169-10}{(10)} give
\Weq{e-1-169-12}{12}{(\alpha^\lambda, \eta)(\alpha, \eta) = (\alpha^{\lambda+1}, \eta)\psi_\lambda(\alpha) \qquad \lambda = 1, 2 \ldots (e-2),}
\Weq{e-1-169-13}{13}{\Tight (\alpha^\lambda, \eta)(\alpha^{-\lambda}, \eta) = (-1)^{f\lambda} n.}

Equation \Go{\Here-e-1-169-13}{(13)} shows that none of the numbers $(\alpha^\lambda, \eta)$ vanishes, and by \Go{\Here-e-1-169-12}{(12)} the $\psi_\lambda(\alpha)$ are nonzero too. If we then write out equation \Go{\Here-e-1-169-12}{(12)} for $\lambda = 1, 2 \ldots \lambda - 1$, we get
\[\begin{aligned}
(\alpha, \eta)(\alpha, \eta) &= (\alpha^2, \eta)\psi_1(\alpha)\\
(\alpha^2, \eta)(\alpha, \eta) &= (\alpha^3, \eta)\psi_2(\alpha)\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
(\alpha^{\lambda-1}, \eta)(\alpha, \eta) &= (\alpha^\lambda, \eta)\psi_{\lambda-1}(\alpha).
\end{aligned}\]

Multiplying these equations and canceling the factor $(\alpha^2, \eta) \ldots\Br  (\alpha^{\lambda-1}, \eta)$, we get
\Weq{e-1-169-14}{14}{(\alpha, \eta)^\lambda = (\alpha^\lambda, \eta)\psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{\lambda-1}(\alpha).}

This expresses $(\alpha^\lambda, \eta)$ rationally in terms of $(\alpha, \eta)$. But if we set $\lambda = e - 1$ in \Go{\Here-e-1-169-14}{(14)}, we get
\[(\alpha, \eta)^{e-1} = (\alpha^{-1}, \eta)\psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{e-2}(\alpha),\]
and on multiplying by $(\alpha, \eta)$ and using \Go{\Here-e-1-169-13}{(13)} in the form
\[(\alpha, \eta)(\alpha^{-1}, \eta) = (-1)^f n,\]
we get
\Weq{e-1-169-15}{15}{(\alpha, \eta)^e = (-1)^f n\, \psi_1(\alpha)\psi_2(\alpha) \ldots \psi_{e-2}(\alpha),}
so forming $(\alpha, \eta)$ has been reduced to taking an $e^{\text{th}}$ root. If we set $e = m$, we get $(\varepsilon, r)$.

Let us apply this procedure to the interesting case $n = 17$, which leads to the remarkable geometric result, first found by Gauss, that dividing the circumference of the circle into 17 parts depends on a series of quadratic equations, and that the regular 17-gon can therefore be constructed with compass and straightedge.

\NFolio{1}{568}For the prime 17, 3 is a primitive root, and we find the table of indices
\[\begin{array}{c|cccccccccccccccc}
I & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\hline
N & 1 & 3 & 9 & 10 & 13 & 5 & 15 & 11 & 16 & 14 & 8 & 7 & 4 & 12 & 2 & 6
\end{array}
.\]

If we set $r = e^{\frac{2\pi i}{17}}$, the two-term periods are
\Weq{e-1-169-16}{16}{\begin{aligned}
\eta &= 2\cos\frac{2\pi}{17}, & \eta_1 &= 2\cos\frac{6\pi}{17} \\
\eta_2 &= 2\cos\frac{18\pi}{17} = -2\cos\frac{\pi}{17}, & \eta_3 &= 2\cos\frac{20\pi}{17} = -2\cos\frac{3\pi}{17}, \\
\eta_4 &= 2\cos\frac{26\pi}{17} = 2\cos\frac{8\pi}{17}, & \eta_5 &= 2\cos\frac{10\pi}{17} = -2\cos\frac{7\pi}{17}, \\
\eta_6 &= 2\cos\frac{30\pi}{17} = 2\cos\frac{4\pi}{17}, & \eta_7 &= 2\cos\frac{22\pi}{17} = -2\cos\frac{5\pi}{17}.
\end{aligned}}

The easiest way to calculate the functions $\psi$ is to use the following table:
\[\begin{array}{r|ccccccccccccccc}
t & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15\\
\hline
\ind t & 0 & 14 & 1 & 12 & 5 & 15 & 11 & 10 & 2 & 3 & 7 & 13 & 4 & 9 & 6 \\
\hline
\ind(t+1) & 14 & 1 & 12 & 5 & 15 & 11 & 10 & 2 & 3 & 7 & 13 & 4 & 9 & 6 & 8
\end{array}
.\]
From it, if $\alpha$ denotes an $8^{\text{th}}$ root of unity, we find by formula \Go{\Here-e-1-169-8}{(8)} that
\Weq{}{17}{\begin{aligned}
\psi_1(\alpha) &= \psi_6(\alpha) = 2\alpha + 2\alpha^2 + 3\alpha^4 + 4\alpha^5 + 2\alpha^6 + 2\alpha^7 \\
\psi_2(\alpha) &= \psi_5(\alpha) = 2 + 3\alpha + \alpha^3 + \alpha^4 + 3\alpha^5 + 4\alpha^6 + \alpha^7 \\
\psi_3(\alpha) &= \psi_4(\alpha) = 3 + 3\alpha + 2\alpha^2 + 3\alpha^3 + \alpha^5 + 2\alpha^6 + \alpha^7.
\end{aligned}}

If we take
\[\alpha = \frac{1+i}{\sqrt{2}}, \qquad \alpha^2 = i, \qquad \alpha^4 = -1,\]
we get
\Weq{}{18}{\begin{aligned}
\psi_1(\alpha) &= \psi_6(\alpha) = -3 - i\sqrt{8} \\
\psi_2(\alpha) &= \psi_5(\alpha) = 1 - 4i \\
\psi_3(\alpha) &= \psi_4(\alpha) = 3 + i\sqrt{8} \\
\psi_1(i) &= -1 + 4i,
\end{aligned}}
so by \Go{\Here-e-1-169-15}{(15)}
\Weq{}{19}{(\alpha, \eta)^8 = 17\,(3 + i\sqrt{8})^4\,(1 - 4i)^2.}

From \Go{\Here-e-1-169-13}{(13)} and \Go{\Here-e-1-169-14}{(14)}, however, we get
\Weq{e-1-169-20}{20}{\Folio{1}{569}\begin{aligned}
(-1,\eta)^2 &= 17 \\
(i,\eta)^2 &= (-1,\eta)(-1+4i) \\
(\alpha,\eta)^2 &= -(i,\eta)(3+i\sqrt{8}).
\end{aligned}}
In addition we have $(1,\eta) = -1$,
\Weq{}{21}{\begin{aligned}
(i,\eta)(-i,\eta) &= 17 \\
(\alpha,\eta)(\alpha^{-1},\eta) &= 17 \\
(\alpha^3,\eta)(\alpha^{-3},\eta) &= 17,
\end{aligned}}
and by \Go{\Here-e-1-169-9}{(9)}
\Weq{}{22}{(\alpha,\eta)(\alpha^3,\eta) = (-1,\eta)(3+i\sqrt{8}).}
This determines $(1,\eta)$, $(-1,\eta)$, $(\pm i,\eta)$, $(\alpha,\eta)$, $(\alpha^{-1},\eta)$, $(\alpha^3,\eta)$, $(\alpha^{-3},\eta)$\Sic{1x133} by square roots.

For the choices we made for $r$ and $\alpha$, we can easily see from the values of the cosines \Go{\Here-e-1-169-16}{(16)} that $(-1,\eta)$ is positive and hence equal to the positive square root $\sqrt{17}$, and that $(i,\eta)$ and $(\alpha,\eta)$ have positive real parts, which completely determines these quantities too. So
\[\begin{aligned}
(-1,\eta) &= \sqrt{17} \\
(i,\eta) &= \sqrt[4]{17}\left\{\sqrt{\frac{\sqrt{17}-1}{2}} + i\sqrt{\frac{\sqrt{17}+1}{2}}\right\},
\end{aligned}\]
with all roots taken positive, and by the last equation of \Go{\Here-e-1-169-20}{(20)} we can express $(\alpha,\eta)$ by square roots of real quantities, though the formula is rather long. We will not go into the geometric constructions associated with this\footnote{On this, cf. v. Staudt, Construction des regulären Siebzehnecks. Crelle's Journ. vol.~24, 1842.}.

We can settle the signs used above simply by writing, from \Go{\Here-e-1-169-16}{(16)},
\[\frac{1}{2}(-1,\eta) = \cos\frac{2\pi}{17} - \cos\frac{\pi}{17} + \cos\frac{8\pi}{17} + \cos\frac{4\pi}{17}
- \cos\frac{6\pi}{17} + \cos\frac{3\pi}{17} + \cos\frac{7\pi}{17} + \cos\frac{5\pi}{17}.\]

But by a familiar trigonometric formula,
\[\begin{aligned}
\cos\frac{2\pi}{17} - \cos\frac{\pi}{17} &= -2\sin\frac{\pi}{34}\sin\frac{3\pi}{34} \\
-\cos\frac{6\pi}{17} + \cos\frac{5\pi}{17} &= 2\sin\frac{\pi}{34}\sin\frac{11\pi}{34},
\end{aligned}\]
\NFolio{1}{570}and since $\sin\frac{11\pi}{34}$ is greater than $\sin\frac{3\pi}{34}$, the sum of these two expressions, and with it the whole sum $(-1,\eta)$, is positive.

Further, the real part of $(i,\eta)$ comes out to be
\[\eta - \eta_2 + \eta_4 - \eta_6 = 2\cos\frac{2\pi}{17} + 2\cos\frac{\pi}{17} + 2\cos\frac{8\pi}{17} - 2\cos\frac{4\pi}{17},\]
which we see at once is positive; finally, the real part of $(\alpha,\eta)$ is
\[\eta - \eta_4 + \frac{1}{\sqrt{2}}(\eta_1 - \eta_3 - \eta_5 + \eta_7)
= 2\cos\frac{2\pi}{17} - 2\cos\frac{8\pi}{17} + \sqrt{2}\left(\cos\frac{6\pi}{17} + \cos\frac{3\pi}{17} + \cos\frac{7\pi}{17} - \cos\frac{5\pi}{17}\right),\]
which likewise turns out to be positive.

\WSec{1}{170}{Properties of the numbers $\psi$.}{Properties of the numbers ψ.}
The formulas we derived for the resolvents in the preceding section have a wealth of applications for particular choices of $e$, even without specifying the prime $n$ exactly; they thus give theorems in number theory for whole classes of primes.

For algebra they give us solutions of cyclic equations of a prescribed degree in any number we please.

Before deriving the applications most important to algebra, we will make a few general observations about the functions $\psi$ defined in the preceding section.

To calculate the numbers $\psi_{\lambda,\mu}(\varepsilon)$ [\Go{\Here-e-1-169-5}{\S~169, (5)}], we use a table of indices, as we saw in the case $n = 17$. But these functions satisfy relations by which they can be reduced to a smaller number, a subject on which Jacobi carried out some remarkable investigations\footnote{Cf. Kronecker, Zur Theorie der Abel'schen Gleichungen. Journ. f. Mathem. vol.~93.}.

By its definition the function $\psi_{\lambda,\mu}(\varepsilon)$ does not change when $\lambda,\mu$ are interchanged, although its expression
\NFolio{1}{571}[\Go{\Here-e-1-169-6}{\S~169, (6)}] then takes a different form. Thus we get the same function $\psi_\lambda(\alpha)$ whether we replace $\lambda,\mu$ by $\lambda f, f$ or by $f, \lambda f$, and so by [\Go{\Here-e-1-169-8}{\S~169, (8)}]
\[\psi_\lambda(\alpha) = \sum\limits^{t} \alpha^{\ind t - (\lambda+1)\ind(t+1)}
= \sum\limits^{t} \alpha^{\lambda \ind t - (\lambda+1)\ind(t+1)}.\]
If two numbers $\lambda,\lambda'$ are related by the congruence
\Weq{}{1}{\lambda\lambda' \equiv 1 \pmod{e},}
it follows that
\[\psi_\lambda(\alpha^{\lambda'}) = \sum\limits^{t} \alpha^{\lambda\lambda' \ind t - (\lambda\lambda'+\lambda')\ind(t+1)}
= \sum\limits^{t} \alpha^{\ind t - (\lambda'+1)\ind(t+1)},\]
and hence we have the formula
\Weq{e-1-170-2}{2}{\psi_\lambda(\alpha^{\lambda'}) = \psi_{\lambda'}(\alpha).}

Next, if in \Go{\Here-e-1-169-5}{\S~169, (5)} we put $-\lambda-\mu$ in place of $\lambda$, and thus $-\lambda$ in place of $\lambda+\mu$ (which requires that $\lambda$ not be divisible by $m$), we get
\[\frac{(\varepsilon^{-\lambda-\mu}, r)(\varepsilon^\mu, r)}{(\varepsilon^{-\lambda}, r)} = \psi_{-\lambda-\mu,\mu}(\varepsilon).\]

We multiply the left-hand side by
\[\frac{(\varepsilon^{\lambda+\mu}, r)(\varepsilon^\lambda, r)}{(\varepsilon^{\lambda+\mu}, r)(\varepsilon^\lambda, r)} = 1\]
and apply the formula
\[(\varepsilon^\lambda, r)(\varepsilon^{-\lambda}, r) = (-1)^\lambda n\]
[\Go{\Here-e-1-169-3}{\S~169, (3)}] in the numerator and denominator. This gives
\[(-1)^\mu \frac{(\varepsilon^\lambda, r)(\varepsilon^\mu, r)}{(\varepsilon^{\lambda+\mu}, r)} = \psi_{-\lambda-\mu,\mu}(\varepsilon),\]
or
\[\psi_{-\lambda-\mu,\mu}(\varepsilon) = (-1)^\mu \psi_{\lambda,\mu}(\varepsilon),\]
and if we replace $\lambda,\mu$ by $\lambda f, f$ and determine $\lambda''$ from the congruence
\Weq{}{3}{\lambda + \lambda'' + 1 \equiv 0 \pmod{e},}
then
\Weq{e-1-170-4}{4}{\psi_\lambda(\alpha) = (-1)^f \psi_{\lambda''}(\alpha).}

This formula can in turn be combined with formula \Go{\Here-e-1-170-2}{(2)}, and in this way the number of functions $\psi_\lambda$ to be calculated for a given $e$, which is $e-2$, can be reduced to about one sixth.

We get a third formula by putting $\varepsilon^{-1}$ in place of $\varepsilon$ in \Go{\Here-e-1-169-5}{\S~169, (5)} and then multiplying, that is, by forming
\[\Folio{1}{572}\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1})
= \frac{(\varepsilon^\lambda,\,r)(\varepsilon^{-\lambda},\,r)(\varepsilon^\mu,\,r)(\varepsilon^{-\mu},\,r)}
       {(\varepsilon^{\lambda+\mu},\,r)(\varepsilon^{-\lambda-\mu},\,r)}.\]
With the help of \Go{\Here-e-1-169-3}{\S~169, (3)}, we thus find the formula
\Weq{}{5}{\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1}) = n,}
which in turn becomes, on substituting $\lambda f, f$ for $\lambda, \mu$,
\Weq{e-1-170-6}{6}{\psi_\lambda(\alpha)\,\psi_\lambda(\alpha^{-1}) = n.}

Finally, let us mention one more property of the functions $\psi$ that can also be read straight from their definition in \Go{\Here-e-1-169-5}{\S~169, (5)}. If $\lambda, \mu, \nu$ are three numbers such that $\lambda + \mu$, $\lambda + \mu + \nu$ are not divisible by $m$, then by that definition
\Weq{}{7}{\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon) = \frac{(\varepsilon^\lambda,\,r)(\varepsilon^\mu,\,r)(\varepsilon^\nu,\,r)}{(\varepsilon^{\lambda+\mu+\nu},\,r)};}
that is, the product $\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon)$ is unchanged under any permutation of the three numbers $\lambda, \mu, \nu$ (provided $\lambda + \nu$ and $\mu + \nu$ are not divisible by $m$ either). Thus, for example,
\[\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda+\mu,\nu}(\varepsilon) = \psi_{\mu,\nu}(\varepsilon)\,\psi_{\mu+\nu,\lambda}(\varepsilon),\]
and if we replace $\lambda, \mu, \nu$ there by $2\lambda f, f, f$ and note that $\psi_{2f,2\lambda f}(\varepsilon) = \psi_\lambda(\alpha^2)$, we get
\Weq{e-1-170-8}{8}{\psi_{2\lambda}(\alpha)\,\psi_{2\lambda+1}(\alpha) = \psi_1(\alpha)\,\psi_\lambda(\alpha^2),}
provided $2, 2\lambda + 1, 2\lambda + 2$ are not divisible by $e$.

Jacobi tried, with the help of these formulas and for a given $e$ assumed to be prime, to express all $e - 2$ functions $\psi_\lambda(\alpha)$ in terms of the conjugate values of a single one, that is, in terms of $\psi_1(\alpha),\Br  \psi_1(\alpha^2),\Br  \psi_1(\alpha^3) \ldots$, and carried the calculation as far as $e = 23$.

His conjecture, however, that such a representation is possible in general, is probably not correct, judging by the investigations of Kronecker.

Let us work through the case $e = 7$ as an example. In this case
\[\begin{aligned}
\lambda &= 1, 2, 3, 4, 5\\
\lambda' &= 1, 4, 5, 2, 3\\
\lambda'' &= 5, 4, 3, 2, 1,
\end{aligned}\]
so formulas \Go{\Here-e-1-170-2}{(2)} and \Go{\Here-e-1-170-4}{(4)} give
\[\begin{aligned}
&\psi_4(\alpha) = \psi_2(\alpha^4), \quad \psi_5(\alpha) = \psi_3(\alpha^5)\\
&\psi_1(\alpha) = \psi_5(\alpha), \quad \psi_2(\alpha) = \psi_4(\alpha),
\end{aligned}\]
and from these we also get
\[\Folio{1}{573}\begin{aligned}
\psi_1(\alpha) &= \psi_3(\alpha^5)\\
\psi_3(\alpha) &= \psi_1(\alpha^3).
\end{aligned}\]
If we set $\lambda = 1$ in \Go{\Here-e-1-170-8}{(8)}, we get
\[\psi_2(\alpha)\,\psi_3(\alpha) = \psi_1(\alpha)\,\psi_1(\alpha^2),\]
and finally by \Go{\Here-e-1-170-6}{(6)},
\[n = \psi_3(\alpha)\,\psi_3(\alpha^6) = \psi_3(\alpha)\,\psi_1(\alpha^4).\]

If we use these relations to evaluate the formula in \Go{\Here-e-1-169-15}{\S~169, (15)},
\[(\alpha, \eta)^7 = n\,\psi_1(\alpha)\,\psi_2(\alpha)\,\psi_3(\alpha)\,\psi_4(\alpha)\,\psi_5(\alpha),\]
we get
\Weq{}{9}{(\alpha, \eta)^7 = \psi_1(\alpha)^4\,\psi_1(\alpha^2)^2\,\psi_1(\alpha^4).}

This formula lets us verify directly the relation in \Go{\Here-e-1-169-14}{\S~169, (14)},
\[(\alpha, \eta)^{14} = (\alpha^2, \eta)^7\,\psi_1(\alpha)^7.\]

We will conclude these observations about the functions $\psi$ with the proof of a theorem that will be useful to us later.

If we determine a positive integer $\nu < m$ from the congruence
\Weq{}{10}{\lambda + \mu + \nu \equiv 0 \pmod{m},}
we can write the function $\psi_{\lambda,\mu}(\varepsilon)$, as defined by \Go{\Here-e-1-169-6}{\S~169, (6)}, in the form
\Weq{}{11}{\psi_{\lambda,\mu}(\varepsilon) = \sum\limits_{1,\,n-2}^{t} \varepsilon^{\mu\,\ind t + \nu\,\ind(t+1)}.}

Here we replace the $m^{\text{th}}$ root of unity $\varepsilon$ by the primitive root $g$ modulo the prime $n$ on which the system of indices is based, that is, we form the integer
\Weq{}{12}{\psi_{\lambda,\mu}(g) = \sum\limits_{1,\,n-2}^{t} g^{\mu\,\ind t + \nu\,\ind(t+1)} \equiv \sum\limits_{1,\,n-2}^{t} t^\mu(t+1)^\nu \pmod{n}.}
If we consider this number modulo $n$, we can extend the sum as far as $t = n - 1$, since for this value $(t + 1)$ is congruent to zero. Thus we have
\Weq{}{13}{\psi_{\lambda,\mu}(g) \equiv \sum\limits_{1,\,n-1}^{t} t^\mu(t+1)^\nu \pmod{n}.}

We can apply the binomial theorem to the power $(t + 1)^\nu$ and, with $B_h^{(\nu)}$ denoting the binomial coefficients as before, we get
\Weq{e-1-170-14}{14}{\psi_{\lambda,\mu}(g) \equiv \sum\limits_{0,\,\nu}^{h} B_h^{(\nu)} \sum\limits_{1,\,n-1}^{t} t^{\mu+h} \pmod{n}.}

\NFolio{1}{574}If we set $t \equiv g^s \pmod{n}$, then $s$ runs through a system of residues modulo $m$, and we have
\[\sum\limits_{1,\,n-1}^{t} t^{\mu+h} \equiv \sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \pmod{n}.\]

But by the formula for the sum of a geometric series,
\[(g^{\mu+h} - 1) \sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} = g^{m(\mu+h)} - 1 \equiv 0 \pmod{n},\]
so
\Weq{e-1-170-15}{15}{\sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \equiv 0 \pmod{n},}
except when $\mu + h \equiv 0 \pmod{m}$, in which case
\Weq{e-1-170-16}{16}{\sum\limits_{0,\,m-1}^{s} g^{s(\mu+h)} \equiv m \equiv -1 \pmod{n}.}

If we take $\lambda, \mu$ between $0$ and $m$, then \begin{quote} 1) if $\lambda + \mu < m$, \quad $\nu = m - \lambda - \mu$,\\ 2) \dito{} $\lambda + \mu > m$, \quad $\nu = 2m - \lambda - \mu$. \end{quote} In the sum \Go{\Here-e-1-170-14}{(14)}, then, the exponent $\mu + h$ runs in case 1) through the values $\mu + h = \mu,\Br  \mu + 1,\Br  \ldots\Br  m - \lambda$, and in case 2) through $\mu, \mu + 1, \ldots 2m - \lambda$.

In case 1), then, the condition $\mu + h \equiv 0 \pmod{m}$ assumed in \Go{\Here-e-1-170-16}{(16)} is never met; in case 2) it is met once, for $h = m - \mu$.

Hence, using \Go{\Here-e-1-170-15}{(15)} and \Go{\Here-e-1-170-16}{(16)} in \Go{\Here-e-1-170-14}{(14)}, and putting $\dfrac{\Pi(\nu)}{\Pi(h)\,\Pi(\nu-h)}$ for the binomial coefficient $B_h^{(\nu)}$, we have
\Weq{e-1-170-17}{17}{\begin{aligned}
&\text{1)}\quad \psi_{\lambda,\mu}(g) \equiv 0, \quad \lambda + \mu < m\\
&\text{2)}\quad \psi_{\lambda,\mu}(g) \equiv -\frac{\Pi(2m-\lambda-\mu)}{\Pi(m-\lambda)\,\Pi(m-\mu)}, \quad m < \lambda + \mu < 2m.
\end{aligned}
\pmod{n}.}

\WSec{1}{171}{Gauss sums.}{Gauss sums.}
In \Go{\Here-s-1-169}{\S~169} we showed that if $n - 1 = ef$, the periods $\eta, \eta_1, \ldots \eta_{e-1}$ satisfy an equation of the $e^{\text{th}}$ degree
\NFolio{1}{575}with integer coefficients. This equation has only real roots if $f$ is even, since $\tfrac{1}{2}(n - 1)$ is then a multiple of $e$, so that $r$ and $r^{-1}$ occur in the same period. But if $f$ is odd, all the roots are nonreal.

It is now of the greatest interest to study this equation of the $e^{\text{th}}$ degree for some particular values of $e$, making no special assumption about the prime $n$ except that $n - 1$ is to be divisible by $e$.

We consider the first special cases, taking $e = 2$ to begin with, as we may for any odd prime $n$. Here $\eta, \eta_1$ are therefore the two periods of $\tfrac{1}{2}(n - 1)$ terms, which we will now denote by $A, B$, so that
\[\begin{aligned}
A &= r + r_2 + r_4 + \cdots + r_{n-3}\\
B &= r_1 + r_3 + r_5 + \cdots + r_{n-2}.
\end{aligned}\]

The $r, r_2, r_4 \ldots$ have exponents $g^0, g^2 \ldots g^{n-3}$, that is, the exponents of $g$ are even numbers. So the exponents of $r$ are the \emph{quadratic residues} modulo $n$ (\Go{\Here-s-1-138}{\S~138}). Likewise the exponents of $r$ in the sum $B$ are the nonresidues. If we denote the residues by $a$ and the nonresidues by $b$, then
\Weq{}{1}{A = \sum r^a, \quad B = \sum r^b,}
and we have $(-1, r) = A - B$. These expressions $A, B$ are called the \Example{52}\emph{Gauss sums}.

If we make the assumption
\[e = 2, \quad \mu = f = \frac{n-1}{2}, \quad \lambda = 1, \quad \alpha = -1\]
in formula \Go{\Here-e-1-169-10}{(10) of \S~169}, we get
\Weq{}{2}{A - B = \pm \sqrt{(-1)^{\frac{n-1}{2}}\, n},}
while on the other hand
\[A + B = -1,\]
and hence
\Weq{}{3}{2A = -1 \pm \sqrt{(-1)^{\frac{n-1}{2}}\, n}, \quad 2B = -1 \mp \sqrt{(-1)^{\frac{n-1}{2}}\, n}.}

The sign we have to give the root depends on the choice of $r$. Once $r$ is fixed, however, the sign is completely determined. Finding it presents difficulties of its own, which led Gauss to devote a separate paper to it\footnote{Summatio quarundam serierum singularium. Gauss Werke, vol.~II. The sign was determined in another way, using higher analysis, by Dirichlet, Cauchy, and Kronecker. The path that Gauss takes, and that we follow in the text, uses only algebraic means. In Liouville's Journal Ser. 2, vol.~1, Kronecker gave a path to determining the sign that also becomes purely algebraic when we use an observation by Dedekind (Schlömilch's Ztschr. vol.~15, Literaturzeitung p.~21).}.

\NFolio{1}{576}Let $\mu$ and $\nu$ be two positive integers and $x$ a variable. We define a rational function of $x$ by the equation
\Weq{e-1-171-4}{4}{(\mu, \nu) = \frac{(1 - x^{\mu})(1 - x^{\mu - 1}) \ldots (1 - x^{\mu - \nu + 1})}{(1 - x)(1 - x^2) \ldots (1 - x^{\nu})}.}

When $\nu = \mu + 1$, this function vanishes identically because of the factor $1 - x^{\mu - \nu + 1}$, and the same is true when $\nu$ is still larger.

We set down a few recurrence formulas for these functions, which we can read directly from formula \Go{\Here-e-1-171-4}{(4)}:
\Weq{e-1-171-5}{5}{(1 - x^{\mu - \nu + 1})(\mu + 1, \nu) = (1 - x^{\mu + 1})(\mu, \nu),}
\Weq{e-1-171-6}{6}{\Tight (1 - x^{\nu + 1})\ (\mu, \nu + 1) = (1 - x^{\mu - \nu})(\mu, \nu),}
and then, by combining \Go{\Here-e-1-171-5}{(5)} and \Go{\Here-e-1-171-6}{(6)} after replacing $\mu$ in \Go{\Here-e-1-171-6}{(6)} by $\mu + 1$,
\Weq{e-1-171-7}{7}{(1 - x^{\nu + 1})(\mu + 1, \nu + 1) = (1 - x^{\mu + 1})(\mu, \nu).}
If we subtract \Go{\Here-e-1-171-6}{(6)} from \Go{\Here-e-1-171-7}{(7)} and divide by the nonzero $1 - x^{\nu + 1}$, we get one more formula:
\Weq{e-1-171-8}{8}{(\mu + 1, \nu + 1) = (\mu, \nu + 1) + x^{\mu - \nu}(\mu, \nu).}

If we set $(\mu, 0) = 1$ by definition and $(\mu, \nu) = 0$ for negative $\nu$, all these formulas hold in general for every integer $\nu$.

From the last formula we conclude by complete induction that $(\mu, \nu)$ is an \emph{integral function} of $x$. For if this property has been proved for any one $\mu$, it follows for the next larger $\mu$ from formula \Go{\Here-e-1-171-8}{(8)}. But, for example, $(1, \nu)$ is either 1 or 0, so the theorem holds in general.

If we replace $\mu$ by $\mu + 1$ in \Go{\Here-e-1-171-8}{(8)}, we can use it to rewrite formula \Go{\Here-e-1-171-5}{(5)} as follows:
\Weq{e-1-171-9}{9}{(1 - x^{\mu + 1})(\mu, \nu) = (\mu + 1, \nu) + (\mu + 1, \nu + 1) - (\mu + 2, \nu + 1).}

Now we consider an integral function
\Weq{e-1-171-10}{10}{f(x, \mu) = 1 - (\mu, 1) + (\mu, 2) - (\mu, 3) + \cdots = \sum\limits^{\nu} (-1)^{\nu} (\mu, \nu),}
\NFolio{1}{577}where the sum over $\nu$ runs from 0 to $\mu$, but may also be extended as far as we please, since $(\mu, \nu)$ vanishes when $\nu$ is negative or greater than $\mu$. We therefore also have
\[f(x, \mu) = -\sum\limits^{\nu} (-1)^{\nu} (\mu, \nu + 1),\]
and if we multiply formula \Go{\Here-e-1-171-9}{(9)} by $(-1)^{\nu}$ and sum over $\nu$, this gives
\Weq{e-1-171-11}{11}{(1 - x^{\mu + 1}) f(x, \mu) = f(x, \mu + 2).}

It follows that $f(x, \mu)$ vanishes for every odd $\mu$, since $f(x, 1) = 0$. On the other hand, \Go{\Here-e-1-171-10}{(10)} gives directly
\[f(x, 2) = 1 - x,\]
and so \Go{\Here-e-1-171-11}{(11)} gives, for every even $\mu$,
\Weq{e-1-171-12}{12}{f(x, \mu) = (1 - x)(1 - x^3)(1 - x^5) \ldots (1 - x^{\mu - 1}).}

For if this formula is true for $\mu$, \Go{\Here-e-1-171-11}{(11)} shows that it is true for $\mu + 2$.

We now apply this identity to our problem by setting $\mu = m = n - 1$ and $x = r$. Then
\[\frac{1 - x^m}{1 - x} = \frac{1 - r^{-1}}{1 - r} = -r^{-1}, \quad \frac{1 - x^{m - 1}}{1 - x^2} = \frac{1 - r^{-2}}{1 - r^2} = -r^{-2} \cdots,\]
so as long as $0 \leqq \nu \leqq m$, we have
\[(m, \nu) = (-1)^{\nu} r^{-(1 + 2 + \cdots + \nu)} = (-1)^{\nu} r^{-\frac{\nu(\nu + 1)}{2}},\]
or, replacing $r$ by $r^{-2}$,
\[(m, \nu) = (-1)^{\nu} r^{\nu^2 + \nu}.\]

Now
\[\nu^2 + \nu \equiv \nu^2 - (n - 1) \nu \equiv \left( \nu - \frac{n - 1}{2} \right)^2 - \left( \frac{n - 1}{2} \right)^2 \pmod{n},\]
so
\[(m, \nu) = (-1)^{\nu} r^{-\frac{m^2}{4}} r^{\left( \nu - \frac{m}{2} \right)^2},\]
and the defining equation \Go{\Here-e-1-171-10}{(10)} thus gives
\[f(r^{-2}, m) = r^{-\frac{m^2}{4}} \sum r^{\left( \nu - \frac{m}{2} \right)^2},\]
where $\nu$ runs through a complete system of residues modulo $n$. Now $\nu - {}^1/_2 m$ runs through such a system along with $\nu$, so we can also write
\[f(r^{-2}, m) = r^{-\frac{m^2}{4}} \sum r^{\nu^2}.\]
\NFolio{1}{578}Since in the sequence of numbers $\nu^2$ the number 0 occurs and, besides it, each quadratic residue occurs twice [for $\nu^2$ and $(-\nu)^2$], we have
\[r^{\frac{m^2}{4}} f(r^{-2}, m) = 1 + 2A = A - B,\]
and formula \Go{\Here-e-1-171-12}{(12)} gives
\[A - B = r^{\frac{m^2}{4}} (1 - r^{-2})(1 - r^{-6}) \ldots (1 - r^{-2n + 4}).\]

Now
\[r^{\frac{m^2}{4}} = r\, r^3 r^5 \ldots r^{n - 2},\]
and so at last we get the formula
\Weq{}{13}{A - B = (r - r^{-1})(r^3 - r^{-3}) \ldots (r^{n - 2} - r^{-n + 2}).}

If $\nu$ denotes an odd number and $\mu$ an even number between 0 and ${}^1/_2 n$, this product consists of the factors
\[r^{\nu} - r^{-\nu}, \quad r^{n - \mu} - r^{-n + \mu} = -(r^{\mu} - r^{-\mu}).\]

There are as many factors of the second kind as there are even numbers between 0 and ${}^1/_2 n$, or as there are positive integers less than ${}^1/_4 n$. Thus if, with $l$ an integer, we write $n = 4l + 1$ or $4l + 3$, then $l$ is this number, and we can write
\[A - B = (-1)^{l} \prod\limits^{\nu} (r^{\nu} - r^{-\nu}) \prod\limits^{\mu} (r^{\mu} - r^{-\mu}),\]
or, letting $h$ run through the numbers from 1 to ${}^1/_2 (n - 1)$, we can write
\[A - B = (-1)^{l} \prod\limits_{1,\,\frac{n - 1}{2}}^{h} (r^{h} - r^{-h}).\]

If we now set
\[r = e^{\frac{2 \pi i k}{n}}, \quad r^{h} - r^{-h} = 2i \sin \frac{2 \pi k h}{n},\]
then
\[A - B = (-1)^{l} (2i)^{\frac{n - 1}{2}} \prod\limits^{h} \sin \frac{2 \pi h k}{n}.\]

We have already evaluated the product that still occurs here [\Go{\Here-e-1-138-4}{\S~138, (4)}]:
\[2^{\frac{n - 1}{2}} \prod\limits^{h} \sin \frac{2 \pi k h}{n} = \left( \frac{k}{n} \right) \sqrt{n},\]
where $\sqrt{n}$ is to be taken positive.

\NFolio{1}{579}If we further put ${}^1/_2 (n - 1) = 2l$ or $= 2l + 1$, according as $n = 4l + 1$ or $4l + 3$, we now have, with the sign fixed exactly,
\Weq{}{14}{\begin{aligned} A - B &= \left( \frac{k}{n} \right) \sqrt{n}, & n \equiv 1 \pmod{4} \\ &= i \left( \frac{k}{n} \right) \sqrt{n}, & n \equiv 3 \pmod{4}. \end{aligned}}

\WSec{1}{172}{The periods of ${}^1/_3 (n - 1)$ and ${}^1/_4 (n - 1)$ terms.}{The periods of 1/3 (n - 1) and 1/4 (n - 1) terms.}
We now turn to the case $e = 3$, where we must assume that $n - 1$ is divisible by 3, so that $n = 7, 13, 19, 31, 37, 43 \ldots$. We denote by $\varrho$ a nonreal cube root of unity:
\[\varrho = \frac{-1 + \sqrt{-3}}{2}.\]
We determine the three periods $\eta, \eta_1, \eta_2$, each of ${}^1/_3 (n - 1)$ terms; as we saw in \Go{\Here-s-1-168}{\S~168}, they are the roots of a cyclic cubic equation. By \Go{\Here-s-1-169}{\S~169},
\[\psi_1(\varrho) = \sum\limits_{1,\,n - 2}^{t} \varrho^{\ind t - 2\, \ind(t + 1)},\]
or, since $-2 \equiv 1 \pmod{3}$, we may also write
\Weq{e-1-172-1}{1}{\psi_1(\varrho) = \sum\limits_{1,\,n - 2}^{t} \varrho^{\ind(t^2 + t)}.}
This number $\psi_1(\varrho)$ can be represented in either of the two forms
\Weq{e-1-172-2}{2}{\psi_1(\varrho) = a + b\varrho = \frac{A + b\sqrt{-3}}{2},}
where $a, b, A$ are integers and $A = 2a - b$.

Then
\Weq{e-1-172-3}{3}{\psi_1(\varrho^2) = a + b\varrho^2 = \frac{A - b\sqrt{-3}}{2},}
and formulas \Go{\Here-e-1-169-10}{(10)} and \Go{\Here-e-1-169-15}{(15) of \S~169} give
\Weq{e-1-172-4}{4}{\eta + \eta_1 + \eta_2 = -1,}
\Weq{e-1-172-5}{5}{\Tight (\varrho, \eta)^3 = n \psi_1(\varrho), \quad (\varrho^2, \eta)^3 = n \psi_1(\varrho^2),}
\Weq{e-1-172-6}{6}{\Folio{1}{580}(\varrho,\eta)(\varrho^2,\eta) = n, \quad \psi_1(\varrho)\psi_1(\varrho^2) = n,}
where
\Weq{}{7}{(\varrho,\eta) = \eta + \varrho\eta_1 + \varrho^2\eta_2, \quad (\varrho^2,\eta) = \eta + \varrho^2\eta_1 + \varrho\eta_2.}

For example, if for $n = 7, 13$ we use the primitive roots 3, 2 and the tables of indices, we get:
\[n = 7\]
\[\Tight \begin{array}{c|c|c|c|c|c|c}
N & 1 & 2 & 3 & 4 & 5 & 6 \\
\hline
I & 0 & 2 & 1 & 4 & 5 & 3;
\end{array}\]
\[\Tight n = 13\]
\[\Tight \begin{array}{c|c|c|c|c|c|c|c|c|c|c|c}
1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\
\hline
0 & 1 & 4 & 2 & 9 & 5 & 11 & 3 & 8 & 10 & 7 & 6;
\end{array}\]
\[\Tight \text{for } n = 7, \quad a + b\varrho = -(1 + 3\varrho),\]
\[\Tight \text{for } n = 13, \quad a + b\varrho = -(4 + 3\varrho).\]

From these formulas we can easily derive the cubic equation whose roots are $\eta, \eta_1, \eta_2$. By \Go{\Here-e-1-172-4}{(4)} it has the form
\Weq{e-1-172-8}{8}{\eta^3 + \eta^2 + \beta\eta + \gamma = 0,}
and the integers $\beta, \gamma$ are to be found.

Multiplying out in \Go{\Here-e-1-172-6}{(6)} gives
\[\begin{aligned}
n &= \eta^2 + \eta_1^2 + \eta_2^2 - \eta\eta_1 - \eta\eta_2 - \eta_1\eta_2 \\
  &= (\eta + \eta_1 + \eta_2)^2 - 3\beta,
\end{aligned}\]
and thus
\Weq{e-1-172-9}{9}{3\beta = -(n - 1).}

Expanding the cubes in \Go{\Here-e-1-172-5}{(5)}, and setting for the moment
\[s_3 = \eta^3 + \eta_1^3 + \eta_2^3, \quad s = \eta^2\eta_1 + \eta_1^2\eta_2 + \eta_2^2\eta,\]
\[\Tight s' = \eta_1^2\eta + \eta_2^2\eta_1 + \eta^2\eta_2,\]
we get
\[n\psi_1(\varrho) = s_3 - 6\gamma + 3s\varrho + 3s'\varrho^2.\]

But from \Go{\Here-e-1-172-8}{(8)} and \Go{\Here-e-1-172-9}{(9)} we get $s_3 = -n - 3\gamma$, so
\Weq{e-1-172-10}{10}{n[\psi_1(\varrho) + 1] = -9\gamma + 3s\varrho + 3s'\varrho^2,}
and likewise
\Weq{e-1-172-11}{11}{n[\psi_1(\varrho^2) + 1] = -9\gamma + 3s\varrho^2 + 3s'\varrho.}
We also have, on cubing \Go{\Here-e-1-172-4}{(4)},
\[n - 1 = -9\gamma + 3s + 3s'.\]
Adding the last three equations gives
\[n[\psi_1(\varrho) + \psi_1(\varrho^2)] + 3n - 1 = -27\gamma,\]
\NFolio{1}{581}or finally, by \Go{\Here-e-1-172-2}{(2)} and \Go{\Here-e-1-172-3}{(3)},
\Weq{e-1-172-12}{12}{-27\gamma = nA + 3n - 1.}

Since $\gamma$ is an integer, this relation implies
\Weq{}{13}{A \equiv 1 \pmod{3},}
and hence $A^3 \equiv 1 \pmod{9}$. Now by \Go{\Here-e-1-172-2}{(2)}, \Go{\Here-e-1-172-3}{(3)}, and \Go{\Here-e-1-172-6}{(6)},
\Weq{e-1-172-14}{14}{n = a^2 - ab + b^2,}
or
\Weq{e-1-172-15}{15}{4n = A^2 + 3b^2,}
and if we substitute this value in \Go{\Here-e-1-172-12}{(12)}, we get
\[-4\cdot 27\gamma = A^3 + 3Ab^2 + 3A^2 + 9b^2 - 4,\]
and from this
\[3b^2 \equiv 0 \pmod{9}.\]

Thus $b$ is divisible by 3, and if we set $b = 3B$, it follows from \Go{\Here-e-1-172-15}{(15)} that
\Weq{e-1-172-16}{16}{4n = A^2 + 27B^2.}

We can also easily form the square root of the discriminant, namely
\Weq{e-1-172-17}{17}{\sqrt{D} = (\eta - \eta_1)(\eta - \eta_2)(\eta_1 - \eta_2) = s - s',}
by subtracting \Go{\Here-e-1-172-11}{(11)} from \Go{\Here-e-1-172-10}{(10)}. This gives
\Weq{e-1-172-18}{18}{\sqrt{D} = nB.}

The cubic equation with the three quantities $\eta$ as its roots thus has three real roots, as also follows, incidentally, from what we observed at the beginning of \Go{\Here-s-1-171}{\S~171}. It simplifies if we set
\[3\eta + 1 = \zeta,\]
giving
\Weq{e-1-172-19}{19}{\zeta^3 - 3n\zeta - nA = 0.}

If we substitute in the left-hand side for $\zeta$ in turn
\Weq{e-1-172-20}{20}{-2\sqrt{n}, \quad -\sqrt{n}, \quad +\sqrt{n}, \quad +2\sqrt{n},}
we get the values
\[-n(2\sqrt{n} + A), \quad +n(2\sqrt{n} - A), \quad -n(2\sqrt{n} + A),\]
\[\Tight +n(2\sqrt{n} - A),\]
which alternate in sign since, by \Go{\Here-e-1-172-16}{(16)}, the absolute value of $A$ is less than $2\sqrt{n}$. So there is \emph{one} root of equation \Go{\Here-e-1-172-19}{(19)} in each of the three intervals bounded by the values \Go{\Here-e-1-172-20}{(20)}.

\NFolio{1}{582}As to which of the three roots of the cubic equation \Go{\Here-e-1-172-19}{(19)} is to be taken for $\zeta = 3\eta + 1$, which for $3\eta_1 + 1$, and which for $3\eta_2 + 1$, we can say this much in general: the sign of the product \Go{\Here-e-1-172-17}{(17)} has to agree with that of \Go{\Here-e-1-172-18}{(18)}, which is fixed by the definition \Go{\Here-e-1-172-1}{(1)}, \Go{\Here-e-1-172-2}{(2)}, though it still depends on the choice of the primitive root $g$. This rules out three of the six possible assignments. Which of the remaining three to choose depends on the choice of $r$ and would call for investigations like those we carried out \Go{\Here-s-1-171}{in the preceding section} to determine the sign of the square root\footnote{Kummer, Journ. f. Mathematik, vol.~32.}.

Let us also single out the theorem proved by formulas \Go{\Here-e-1-172-14}{(14)} and \Go{\Here-e-1-172-16}{(16)}:

\emph{If} $n$ \emph{is a prime of the form} $3k + 1$, \emph{then} $n$ \emph{can be represented by the form} $a^2 - ab + b^2$ and $4n$ \emph{by the form} $A^2 + 27B^2$, \emph{where} $a, b, A, B$ \emph{are integers.}

It follows further that $n$ can also be represented in the form $x^2 + 3y^2$. For if one of the two numbers $a, b$, say $a$, is even, then
\[n = \left(\frac{a}{2} - b\right)^2 + \tfrac{3}{4}a^2,\]
and if $a$ and $b$ are both odd, then
\[n = \tfrac{1}{4}(a + b)^2 + \tfrac{3}{4}(a - b)^2.
\Sic{1x134}\]

The two-term periods of the $9^{\text{th}}$ roots of unity likewise satisfy a cubic equation. Since this equation plays an important part in the general theory of cubic cyclotomic fields, which we will treat later, we will consider it here for completeness, even though it properly belongs to a broader subject in which the degrees of the roots of unity are no longer primes.

A $9^{\text{th}}$ root of unity $r$ satisfies the equation of the $6^{\text{th}}$ degree
\Weq{e-1-172-21}{21}{r^6 + r^3 + 1 = 0,}
and we have three conjugate two-term periods
\Weq{e-1-172-22}{22}{\eta = r + r^{-1}, \quad \eta' = r^2 + r^{-2}, \quad \eta'' = r^4 + r^{-4},}
which are the roots of the cubic equation
\Weq{}{23}{\eta^3 - 3\eta + 1 = 0.}
\NFolio{1}{583}If $\varrho$ is a cube root of unity, we can set $\varrho = r^3$ and get the resolvents
\Weq{}{24}{(\varrho,\eta) = \eta + \varrho\eta' + \varrho^2\eta'', \quad (\varrho^{-1},\eta) = \eta + \varrho^{-1}\eta' + \varrho^{-2}\eta'',}
for which \Go{\Here-e-1-172-22}{(22)}, with the help of \Go{\Here-e-1-172-21}{(21)}, gives
\[(\varrho, \eta) = 3r, \quad (\varrho^{-1}, \eta) = 3r^{-1},
\Sic{1x136}\]
and hence
\Weq{e-1-172-25}{25}{(\varrho, \eta)^3 = 27\varrho,}
\Weq{e-1-172-26}{26}{\Tight (\varrho, \eta)(\varrho^{-1}, \eta) = 9,}
in complete analogy with formulas \Go{\Here-e-1-172-5}{(5)} and \Go{\Here-e-1-172-6}{(6)}.

Let us also look briefly at the case $e = 4$, which occurs for primes $n$ of the form $4f + 1$ (with $f$ an integer), that is, for $n = 5, 13, 17, 29, 37, 41 \dots$.

Let the four periods of $f$ terms each again be $\eta, \eta_1, \eta_2, \eta_3$.

For $\alpha$ in \Go{\Here-e-1-169-8}{\S~169 (8)} we must put $i$. Since $-2 \equiv +2 \pmod{4}$, this gives
\Weq{e-1-172-27}{27}{\begin{aligned}
\psi_1(i) &= \sum i^{\ind t + 2\ind(t+1)}\\
\psi_2(i) &= \sum i^{\ind(t^2+t)} = a + bi,
\end{aligned}}
where $a$ and $b$ are integers. The function $\psi_1(i)$ has the same form as $\psi_2(i)$. But we will reduce one of these functions to the other in a moment.

By the results of \Go{\Here-s-1-171}{\S~171},
\Weq{e-1-172-28}{28}{(-1,\eta) = \eta + \eta_2 - \eta_1 - \eta_3 = \sqrt{n},}
and so
\Weq{e-1-172-29}{29}{2(\eta + \eta_2) = -1 + \sqrt{n}, \quad 2(\eta_1 + \eta_3) = -1 - \sqrt{n},}
where the sign of $\sqrt{n}$ is to be determined by \Go{\Here-s-1-171}{\S~171} and may be taken positive for a suitable choice of $r$.

Further, by \Go{\Here-e-1-169-14}{\S~169, (14)}, \Go{\Here-e-1-169-15}{(15)}, we have
\Weq{e-1-172-30}{30}{\begin{aligned}
(i,\eta)(-i,\eta) &= (-1)^f n\\
(i,\eta)^2 &= (-1,\eta)\psi_1(i),
\end{aligned}}
so by \Go{\Here-e-1-172-28}{(28)}
\Weq{e-1-172-31}{31}{(i,\eta)^2 = \psi_1(i)\sqrt{n}, \quad (-i,\eta)^2 = \psi_1(-i)\sqrt{n},}
\Weq{}{32}{\Tight (i,\eta)^4 = (-1)^f n\,\psi_1(i)\psi_2(i) = n\,\psi_1(i)^2.}
It follows that
\Weq{e-1-172-33}{33}{\psi_1(i) = (-1)^f \psi_2(i) = (-1)^f(a + bi),}
and from this by \Go{\Here-e-1-172-30}{(30)} that
\Weq{e-1-172-34}{34}{\psi_1(i)\psi_1(-i) = \psi_2(i)\psi_2(-i) = a^2 + b^2 = n.}

\NFolio{1}{584}To form the biquadratic equation with roots $\eta$, $\eta_1$, $\eta_2$, $\eta_3$, we first look for the quadratic equation with roots $\eta$, $\eta_2$, and get it from
\[\begin{aligned}
2(\eta+\eta_2)&=-1+\sqrt{n}\\
2(\eta-\eta_2)&=(i,\eta)+(-i,\eta).
\end{aligned}\]

If we square these two equations and subtract the second from the first, then by \Go{\Here-e-1-172-30}{(30)}, \Go{\Here-e-1-172-31}{(31)}, and \Go{\Here-e-1-172-33}{(33)} we get
\Weq{e-1-172-35}{35}{16\,\eta\,\eta_2=1+n-2\sqrt{n}-2n(-1)^f-2a(-1)^f\sqrt{n}.}

Now \Go{\Here-e-1-172-29}{(29)} and \Go{\Here-e-1-172-35}{(35)} determine the coefficients of the quadratic equation we are looking for. It is
\[\eta^2+\frac{\eta}{2}+\frac{1+n-2n(-1)^f}{16}=\left(\frac{\eta}{2}+\frac{a(-1)^f+1}{8}\right)\sqrt{n},\]
and we get the biquadratic equation for the four periods by squaring both sides:
\Weq{e-1-172-36}{36}{\left(\eta^2+\frac{\eta}{2}+\frac{1+n-2n(-1)^f}{16}\right)^2-n\left(\frac{\eta}{2}+\frac{a(-1)^f+1}{8}\right)^2=0.}

If we look for the coefficient of the first power of $\eta$, which must be an integer, we find
\Weq{e-1-172-37}{37}{\frac{1+n-2n(-1)^f}{16}-n\,\frac{a(-1)^f+1}{8}.}
Now $f$ is even if $n\equiv 1$ and odd if $n\equiv 5 \pmod{8}$, so
\[1+n-2n(-1)^f\equiv 0 \pmod{8}.\]

But then \Go{\Here-e-1-172-37}{(37)} requires $a(-1)^f+1$ to be divisible by 4, so
\Weq{e-1-172-38}{38}{a\equiv -(-1)^f \pmod{4},}
and from this, by \Go{\Here-e-1-172-34}{(34)}, we can further conclude that $b$ must be even, that is,
\Weq{e-1-172-39}{39}{b\equiv 0 \pmod{2}.}

The biquadratic equation takes a simpler form if we set
\Weq{}{40}{4\eta+1=\zeta.}
By \Go{\Here-e-1-172-36}{(36)} it then becomes
\Weq{}{41}{[\zeta^2+n(1-2(-1)^f)]^2-4n[\zeta+(-1)^f a]^2=0,}
or, if we separate the two cases $n\equiv 1$ and $\equiv 5 \pmod{8}$,
\Weq{}{42}{\begin{aligned}(\zeta^2-n)^2-4n(\zeta+a)^2&=0\\(\zeta^2+3n)^2-4n(\zeta-a)^2&=0.\end{aligned}}

\NFolio{1}{585}Here too, let us single out the theorem expressed in formula \Go{\Here-e-1-172-34}{(34)}:

\emph{Every prime of the form} $4f+1$ \emph{can be decomposed into the sum of two squares.}

\WSec{1}{173}{Gauss's complex numbers.}{Gauss’s complex numbers.}
The theorem just proved forms the basis of the theory of the number field that arises by adjunction of the imaginary unit $i=\sqrt{-1}$ to the field of rational numbers and that, by our convention, we are to denote by $R(i)$\footnote{Gauss, Theoria residuorum biquadraticorum, commentatio secunda. Werke, vol.~II.}.

Here we must distinguish the primes of the form $4f+1$ from those of the form $4f+3$, and for brevity we shall group the former with the prime 2 and denote them by $p$, and the latter by $q$, thus setting
\[p=4f+1,2;\quad q=4f+3.\]
The following theorems then hold:

1. \emph{For every $p$ there are two integers $a$ and $b$ such that}
\[p=a^2+b^2\]
\emph{holds.}

This was proved for primes of the form $4f+1$ in the concluding theorem of the preceding section, and for $p=2$ it is immediately clear from $2=1^2+1^2$.

A second theorem stands in contrast to this:

2. \emph{A prime $q$ can never be represented in the form $a^2+b^2$,} or the still more general theorem:

3. \emph{The sum $a^2+b^2$ of the squares of two integers is divisible by a prime $q$ only if $a$ and $b$ are divisible by $q$.}

Theorem 2 follows simply from the fact that if $a^2+b^2$ is odd, one of the two numbers $a$, $b$ is even, so its square is divisible by 4, while the other is odd, so its square
\NFolio{1}{586}is $\equiv 1 \pmod{4}$, and hence we must have $a^2+b^2\equiv 1 \pmod{4}$. Theorem 3, which incidentally includes the second, is proved as follows.

Suppose $a^2+b^2$, but not $b$, is divisible by $q$. We determine $b'$ from the congruence $bb'\equiv 1 \pmod{q}$ and find from $a^2+b^2\equiv 0 \pmod{q}$ that
\[(ab')^2\equiv -1 \pmod{q}.\]
But this is impossible, since by \Go{\Here-s-1-138}{\S~138}, 4, for every prime $q$ the number $-1$ is a quadratic nonresidue.

The field $R(i)$ comprises all numbers of the form $x+yi$, where $x$, $y$ are rational numbers, integral or fractional.

\emph{The numbers} $a+bi$ \emph{in which} $a$ and $b$ \emph{are integers in} $R$ \emph{are called the integers of the field} $R(i)$.

The product of two conjugate numbers
\[\xi=x+yi,\quad \xi'=x-yi,\]
that is,
\[\xi\xi'=x^2+y^2,\]
is called the norm of $\xi$ and is denoted by $N(\xi)$. The norm of a nonzero number $\xi$ is a positive rational number, and the norm of an integer is an integer. The norm of a product or a quotient is the product or the quotient of the norms.

\emph{An integer whose norm is 1 is called a unit.}

Since $a^2+b^2$ (for integral $a$, $b$) can be $=1$ only when $a=\pm 1$, $b=0$ or $a=0$, $b=\pm 1$, there are only four units in $R(i)$:
\[+1,\quad -1,\quad +i,\quad -i.\]
The reciprocal of a unit is also a unit.

Two numbers, one of which comes from the other by multiplication by a unit, are called \Example{10}\emph{associated numbers}.

Every complex number belongs to a system of four associated numbers:
\[a+bi,\quad -a-bi,\quad -b+ai,\quad b-ai.\]

The sum, difference, and product of two integers are again integers.

\emph{An integer} $\alpha$ \emph{is said to be divisible by an integer} $\beta$ \emph{if there is a third integer} $\gamma$ \emph{for which} $\alpha=\beta\gamma$ \emph{holds.}

\NFolio{1}{587}If $\alpha$ is divisible by $\beta$, then $N(\alpha)$ is divisible by $N(\beta)$. For from $\alpha=\beta\gamma$ it follows that $N(\alpha)=N(\beta)N(\gamma)$.

If $\alpha$, $\beta$, $\gamma$ are integers in $R(i)$ and $\alpha$ is divisible by $\gamma$, then $\alpha\beta$ is also divisible by $\gamma\beta$, and if $\alpha$ and $\beta$ are divisible by $\gamma$, then $\alpha\pm\beta$ is also divisible by $\gamma$.

Every integer is divisible by every unit.

But units are divisible only by units; for if $\alpha\beta$ is a unit, then $N(\alpha)N(\beta)=1$, so $N(\alpha)$ and $N(\beta)$ are both $=1$, that is, $\alpha$ and $\beta$ are units.

Associated numbers each divide the other, and if two numbers each divide the other, they are associated. For if $\alpha:\beta$ and $\beta:\alpha$ are both integers, then the product of these two numbers is $=1$; so both are units.

The same laws of decomposition into prime factors hold for the numbers of the field $R(i)$ as for the real integers.

\emph{An integer $\alpha$ of the field $R(i)$ that is not a unit is called composite if it can be decomposed into several integral factors, none of which is a unit.}

\emph{If it cannot be so decomposed, it is to be called a prime in the field $R(i)$.}

If $\xi=x+yi$ is a fractional number of the field $R(i)$, we can choose an integer $\mu=m+ni$ so that the norm of the difference $\xi-\mu$, that is, $(x-m)^2+(y-n)^2$, is less than, or at any rate no greater than, $1/2$; for we need only choose the rational integers $m$, $n$ so that $x-m$ and $y-n$ are no greater than $1/2$ in absolute value, and their squares are therefore no greater than $1/4$.

Thus, if $\alpha$ and $\alpha_1$ are two integers in $R(i)$ with $\alpha_1$ different from zero, we can use this to choose integers $\mu$ and $\alpha_2$ such that
\[\frac{\alpha}{\alpha_1}-\mu=\frac{\alpha_2}{\alpha_1},\quad \frac{N(\alpha_2)}{N(\alpha_1)}\leqq \frac{1}{2},\]
and hence
\[\alpha=\mu\alpha_1+\alpha_2,\quad N(\alpha_2)<N(\alpha_1).\]

If $\alpha_2$ is not zero, we can proceed in the same way with the numbers $\alpha_1$, $\alpha_2$ and find
\[\alpha_1=\mu_1\alpha_2+\alpha_3,\quad N(\alpha_3)<N(\alpha_2),\]
\NFolio{1}{588}and in this way we determine a sequence of integers $\alpha,\Br  \alpha_1,\Br  \alpha_2,\Br  \alpha_3 \dots$ with steadily decreasing norms, which we can continue as long as zero does not occur in it. Since these norms are positive rational integers that keep decreasing, zero must occur after finitely many steps, and so we get a system of equations
\Weq{e-1-173-1}{1}{\begin{aligned}
\alpha &= \mu\alpha_1 + \alpha_2,\\
\alpha_1 &= \mu_1\alpha_2 + \alpha_3,\\
&\cdots\cdots\cdots\cdots\\
\alpha_{h-2} &= \mu_{h-2}\alpha_{h-1} + \alpha_h,\\
\alpha_{h-1} &= \mu_{h-1}\alpha_h.
\end{aligned}}

We conclude from this that every number in the sequence $\alpha, \alpha_1, \alpha_2 \dots$, and in particular $\alpha$ and $\alpha_1$, is divisible by $\alpha_h$, and conversely that every common divisor of $\alpha$ and $\alpha_1$ is a divisor of all the subsequent $\alpha$, and thus of $\alpha_h$ as well. Any other number with both these properties must be associated with $\alpha_h$, and so we call $\alpha_h$ (and every number associated with $\alpha_h$) the \emph{greatest} common divisor of $\alpha$ and $\alpha_1$.

If we eliminate the intervening $\alpha$ from algorithm \Go{\Here-e-1-173-1}{(1)} by substituting $\alpha_2$ from the first equation into the second, then $\alpha_3$ from the second into the third, we arrive at a result of the form $\alpha\varkappa + \alpha_1\lambda = \alpha_h$. So if we put $\alpha, \beta, \delta$ in place of $\alpha, \alpha_1, \alpha_h$, we can state the theorem:

4. \emph{If $\alpha, \beta$ are any two integers in $R(i)$ and $\delta$ is their greatest common divisor, we can choose integers $\varkappa, \lambda$ so that}
\Weq{}{2}{\alpha\varkappa + \beta\lambda = \delta}
\emph{holds.}

If the greatest common divisor $\delta$ of two numbers $\alpha, \beta$ is a unit, then $\alpha$ and $\beta$ are called relatively prime, and in this case we can satisfy the equation
\Weq{e-1-173-3}{3}{\alpha\varkappa + \beta\lambda = 1}
with integral $\varkappa, \lambda$.

If $\beta$ is a prime, either $\alpha$ is divisible by $\beta$, or $\alpha$ and $\beta$ are relatively prime. In the latter case equation \Go{\Here-e-1-173-3}{(3)} holds. If $\gamma$ is then another number in $R(i)$, it follows from \Go{\Here-e-1-173-3}{(3)} that
\[\alpha\gamma\varkappa + \beta\gamma\lambda = \gamma.\]

\NFolio{1}{589}Consequently, if $\alpha\gamma$ is divisible by $\beta$, then $\gamma$ must also be divisible by $\beta$. So we have the following fundamental theorem:

5. \emph{A product of two or more integers in $R(i)$ is divisible by a prime in $R(i)$ only if at least one of its factors is divisible by that prime.}

If we now also notice that one prime can be divisible by another only when the quotient is a unit, that is, when the two are associated, and if we count associated primes as not essentially different, it follows:

6. \emph{An integer of the field $R(i)$ can always be decomposed into a product of primes, and in only one way.}

For let $\alpha$ be any integer in $R(i)$. If $\alpha$ is not itself a prime, then it can be decomposed, say into $\gamma\beta$; but the norms of $\gamma$ and $\beta$ are smaller than the norm of $\alpha$. If $\beta$ is still not a prime, it can be decomposed again, say into $\delta\varepsilon$; the norms of these factors, which are all positive integers, keep decreasing, so we are bound to come at last to a factor that is prime. Thus every number $\alpha$ is certainly divisible by a prime $\pi$. So if $\alpha = \pi\alpha'$, the same holds for $\alpha'$, and we have, say, $\alpha' = \pi'\alpha'' \dots$. Since the norms of $\alpha, \alpha', \alpha'' \dots$ again keep decreasing, in continuing this sequence we must eventually reach a unit. Thus $\alpha$ can be decomposed into finitely many prime factors, so
\[\alpha = \pi\pi'\pi'' \dots,\]
where any unit factor left over at the end can be combined with one of the primes $\pi$. Now if $\varkappa,\Br  \varkappa',\Br  \varkappa'' \dots$ are also primes and $\alpha = \varkappa\varkappa'\varkappa'' \dots$, then from
\[\varkappa\varkappa'\varkappa'' \dots = \pi\pi'\pi'' \dots\]
it follows by 5 that one of the primes $\pi$, say the first, is divisible by $\varkappa$ and is therefore not essentially different from $\varkappa$. Canceling $\varkappa = \pi$ on both sides, we can repeat the same argument with $\varkappa'$ and so on. We find, then, that every one of the primes $\varkappa$ must also occur among the $\pi$, and if a prime occurs several times among the $\varkappa$, it must occur at least as often among the $\pi$. But the same argument can be made in reverse, and it follows that the whole collection
\NFolio{1}{590}of the $\varkappa$, apart from unit factors, must agree with the whole collection of the $\pi$.

It remains to determine what the primes of the field $R(i)$ actually are.

Every prime is a divisor of infinitely many rational integers, for example, of its norm and all multiples of that norm. Among the positive rational integers divisible by a prime $\pi$ there is a least one, which we shall denote by $n$, and this must be a prime in the field $R$. For if it could be decomposed in $R$, then by 5 one of its factors, and hence a smaller number still, would have to be divisible by $\pi$. Likewise, conversely, every real prime $n$ is divisible by at least one prime $\pi$. So let $n = \pi\alpha$, from which, on taking norms, we get $n^2 = N(\pi)N(\alpha)$. Since $n$ is a prime and $N(\pi)$, $N(\alpha)$\Sic{1x138} are integers, two cases are possible:
\[\begin{aligned}
1.\quad & N(\pi) = n, \quad N(\alpha) = n,\\
2.\quad & N(\pi) = n^2, \quad N(\alpha) = 1.
\end{aligned}\]

In the first case, if $\pi'$ denotes the conjugate of $\pi$ and we set $\pi = a+bi$, then $n = \pi\pi' = a^2+b^2$, $\alpha = \pi'$, and we see that this case occurs only when $n$ is among the primes $p$ that can be decomposed into the sum of two squares. Conversely, every such number $p$ can be decomposed into two conjugate factors $\pi\pi'$, neither of which is a unit. \emph{The primes} $p$ \emph{are thus not primes in the field} $R(i)$.

In the second case, which therefore occurs for the primes $q$, $\alpha$ is a unit, so $n$ is associated with $\pi$; that is, the \emph{real primes} $q$ \emph{are, in the field} $R(i)$, \emph{primes as well.}

The prime 2 is, as we have already noted, of the first kind, and $2 = (1+i)(1-i)$. But it has a special place, because $1-i = -i(1+i)$, so $2 = -i(1+i)^2$. Thus the real prime 2 is (apart from the factor $-i$) the \emph{square of a prime} in the field $R(i)$. This case, as is easy to see, does not occur for any of the other primes $p$.

The full collection of primes of the field $R(i)$ thus consists of the real primes $q$ and the factors of the primes $p$. Once $p$ is decomposed into the sum $a^2+b^2$ of two squares, we also know the conjugate factors $a\pm bi$ of $p$. To these
\NFolio{1}{591}we add the associated numbers. It also follows from 5 that a prime $p$ can be decomposed into the sum of two squares in only \emph{one way}. This decomposition, however, does not yet determine the numbers $a, b$ completely: they can still be interchanged and given either sign. This amounts to replacing $\pi$ by any one of the four associated numbers $a+bi, -a-bi, -b+ai,$ $b-ai$. If $p$ is odd, one of the two numbers $a, b$ must be even and the other odd. If, say, we choose the even one of the two numbers for $b$ and fix the sign so that $a \equiv 1 \pmod{4}$, then we have singled out a particular one of the four associated numbers, which we may \emph{call \Example{124}primary}\footnote{In the passage cited, Gauss gives two different definitions of primary numbers to choose from, of which this is the first. He goes on to use the second.}.

This definition of primary numbers extends to all integers of the field $R(i)$ whose norm is odd, and we then have the law that the product of two primary numbers is again a primary number.

The system of four associated numbers in the field $R(i)$ is analogous to the pair of opposite numbers in the field $R$. In $R$ we regard the positive numbers as primary.

For any given prime $p$, one of the factors, $a+bi$, was derived from cyclotomy by formula \Go{\Here-e-1-172-27}{(27) of the preceding section}. By the formulas in \Go{\Here-e-1-172-38}{\S~172, (38)}, \Go{\Here-e-1-172-39}{(39)}, this number is primary if $p \equiv 5 \pmod{8}$, but is the opposite of the primary number if $p \equiv 1 \pmod{8}$. But as for which of the two conjugate numbers $a \pm bi$ these formulas represent, we have no general criterion.

For example, the complex primes in $R(i)$ whose norms are less than 200 are:
\[\begin{aligned}
&1+i,\ 1+2i,\ 3+2i,\ 1+4i,\ 5+2i,\ 1+6i,\ 5+4i,\\
&7+2i,\ 5+6i,\ 3+8i,\ 5+8i,\ 9+4i,\ 1+10i,\ 3+10i,\\
&7+8i,\ 11+4i,\ 7+10i,\ 11+6i,\ 13+2i,\ 9+10i,\ 7+12i,\\
&1+14i.
\end{aligned}\]

\NextFolio{1}{592}\WSec{1}{174}{The field of the third roots of unity.}{The field of the third roots of unity.}
The fundamental theorem of the preceding section, that every integer of the field $R(i)$ can be decomposed into indecomposable factors in only one way, so that the concept of an indecomposable number coincides with that of a prime, rests, as we see, chiefly on the algorithm for the greatest common divisor given in the formulas in \Go{\Here-e-1-173-1}{\S~173, (1)}. And so if we have such an algorithm in another field, one that terminates after finitely many steps, we can draw the same conclusions.

This is the case for the field that can be derived from $R$ by means of the third root of unity $\varrho = \dfrac{-1+\sqrt{-3}}{2}$ and can be denoted by $R(\varrho)$ or by $R(\sqrt{-3})$. This field comprises all numbers of the form $\xi = x+\varrho y$, where $x$, $y$ are rational numbers, and the norm of such a number is
\[\begin{aligned}
N(\xi) &= (x+\varrho y)(x+\varrho^2 y) = x^2 - xy + y^2\\
&= \frac{2x-y+y\sqrt{-3}}{2}\cdot\frac{2x-y-y\sqrt{-3}}{2} = \frac{(2x-y)^2+3y^2}{4}.
\end{aligned}\]

A number $\alpha = a+b\varrho$ is called an integer in $R(\varrho)$ if $a$, $b$ are rational integers. The units in this field are found from
\[N(\alpha) = a^2 - ab + b^2 = 1,\]
or
\[(2a-b)^2 + 3b^2 = 4,\]
which holds only for $b=0$, $a=\pm 1$ or for $b=\pm 1$, $a=0$ or $a=b$\Sic{1x139}, so here we have six units:
\[\pm 1,\quad \pm\varrho,\quad \pm\varrho^2.\]
A system of associated numbers here is
\[\begin{aligned}
&\pm(a+b\varrho),\quad \pm(a\varrho+b\varrho^2) = \pm[-b+(a-b)\varrho]\\
&\pm(a\varrho^2+b) = \pm(b-a-a\varrho).
\end{aligned}\]

If $\xi$ is any fractional number in $R(\varrho)$, we can choose the integer $\mu$ so that in $\xi-\mu = x+\varrho y$ the
\NFolio{1}{593}components $x$ and $y$ are no greater than $1/2$ in absolute value, and hence
\[N(\xi-\mu) = x^2 - xy + y^2 \leqq \frac{3}{4}.\]

With this property, just as \Go{\Here-s-1-173}{in the preceding section}, we can determine the greatest common divisor of two numbers $\alpha$, $\beta$ and thus prove that every integer in $R(\varrho)$ can be decomposed into primes of this field in only one way, if associated numbers are not counted as essentially different.

As in the preceding section, we conclude that we get all the primes of the field $R(\varrho)$ by decomposing all the real primes, and that a real prime either splits into two conjugate prime factors in $R(\varrho)$, $p=\pi\pi'$, or is itself a prime in the field $R(\varrho)$.

The prime 3 splits into the two factors $(1-\varrho)$, $(1-\varrho^2)$; but these are associated, so $3=-\varrho^2(1-\varrho)^2$ is associated with the square of a prime in $R(\varrho)$. We can choose $\sqrt{-3}$ for this prime. By \Go{\Here-s-1-172}{\S~172}, all primes of the form $3f+1$ can be decomposed into two conjugate factors in $R(\varrho)$, whereas primes of the form $3f+2$ can never be decomposed, because an expression of the form $a^2-ab+b^2$ cannot be $\equiv 2 \pmod{3}$. So we get all the primes in $R(\varrho)$ by finding the real primes of the form $3f+2$ and the conjugate factors of the other real primes.

If $a+b\varrho$ is a complex integer whose norm $a^2-ab+b^2$ is not divisible by 3, then of the two numbers $a$, $b$ either one must be divisible by 3 and the other not, or we must have $a\equiv b$ and hence $a^2-ab+b^2\equiv 1 \pmod{3}$. So among the associated numbers
\[a+b\varrho,\quad b+a\varrho^2,\quad b-(a-b)\varrho,\]
there is always one and only one in which the coefficient of $\varrho$ (or of $\varrho^2$) is divisible by 3. Let us assume that $b=3B$ is divisible by 3 and set $N(a+b\varrho)=p$. If we now also set $2a-b=A$, it follows that
\[4p = A^2 + 27B^2,\]
in agreement with \Go{\Here-s-1-172}{\S~172}. If $p$ is a real prime and we have represented $4p$ in this form, we get from it the complex factors of $p$:
\NFolio{1}{594}\[p = \left(\frac{A+3B}{2}+3\varrho B\right)\left(\frac{A-3B}{2}-3\varrho B\right)\!.\]

Here the complex primes whose norm is less than 200 are $1-\varrho$, $1+3\varrho$, $4+3\varrho$, $5+3\varrho$, $5+6\varrho$, $7+3\varrho$, $7+6\varrho$, $5+9\varrho$, $7+9\varrho$, $8+9\varrho$, $10+3\varrho$, $11+3\varrho$, $11+9\varrho$, $7+12\varrho$, $13+6\varrho$, $13+3\varrho$, $14+9\varrho$, $13+12\varrho$, $14+3\varrho$, $11+15\varrho$, $16+9\varrho$, $13+15\varrho$.

\UnitStart{c-1-17}{1}{Chapter 17. Algebraic solution of equations.}{Volume I, Chapter 17}
\NextFolio{1}{595}\ChapterHead{Seventeenth Chapter.}{Algebraic solution of equations.}
\WSec{1}{175}{Reduction of the group by pure equations.}{Reduction of the group by pure equations.}
One of the oldest questions, around which modern algebra has largely developed, is that of the so-called \emph{algebraic solution} of equations, by which we mean representing the roots of an equation by a series of radicals, or calculating them by a finite chain of root extractions. Group theory sheds the clearest light on this question.

Let us first make the question we are dealing with more precise. It is evidently whether and how we can extend the field $\Omega$ by successively adjoining root quantities (radicals) so that either all the roots or at least some of them are contained in the extended field. But a root quantity is one that does not itself lie in $\Omega$ even though some integral power of it does. It is thus, if $a$ is a quantity in $\Omega$, a root of an equation of the form
\[y^m - a = 0,\]
that is, of a \emph{pure equation}.

If an \emph{irreducible} equation is to be solvable algebraically, or is at least to have one or more roots that can be represented algebraically, then after we successively adjoin finitely many roots of pure equations, the given equation must become reducible, since some of its roots are to lie in the extended field. Since the original group $P$ is transitive, this group must eventually become intransitive or
\NFolio{1}{596}be reduced to the identity group. So at least once the adjunction of a root of a pure equation must reduce the group $P$.

Our investigation is greatly simplified if we recast the question a little\footnote{C. Jordan was the first to point out this way of posing the question (Traité des substitutions, p.~386).}.

In \Go{\Here-s-1-162}{\S~162} we saw that pure equations are among the Abelian equations, that all Abelian equations can be solved by a chain of cyclic equations of prime degree, and that these in turn can be solved by radicals.

So we replace the question of solvability by radicals with the equivalent question of solvability by roots of Abelian equations. If we replace the Abelian equation by a chain of cyclic equations of prime degree, the first reduction of the group will occur when we adjoin a root of one of these equations, and so the first question before us is:

\emph{Under what conditions is the group $P$ of an $n^{\text{th}}$-degree equation $f(x) = 0$ reduced by adjoining a root of a cyclic equation of prime degree $m$?}

Here we do not restrict ourselves to irreducible equations $f(x) = 0$, but discuss the question in general, always assuming, of course, that $f(x)$ has no multiple roots.

We may conceivably have to adjoin to the field $\Omega$ several roots of cyclic equations to begin with (for example, roots of unity) that do not change the group $P$. But since for now we are only trying to determine the necessary properties of the group $P$, let us assume that all the necessary preparations have been made and that the field $\Omega$ is such that adjoining a root of the cyclic equation $\varphi(x) = 0$, of prime degree $m$, reduces the group $P$ to one of its divisors, $Q$.

If we denote the roots of $\varphi(x) = 0$ by
\[\varepsilon,\ \varepsilon_1,\ \varepsilon_2 \ldots \varepsilon_{m-1},\]
then all these quantities can be expressed rationally (in $\Omega$) in terms of any one of them, and if $P$ is the group of $f(x) = 0$
\NFolio{1}{597}in $\Omega$, then $Q$ is the group of the same equation in $\Omega(\varepsilon)$, or, what comes to the same thing, in $\Omega(\varepsilon_1),\Br  \Omega(\varepsilon_2) \ldots\Br  \Omega(\varepsilon_{m-1})$. But now we can apply the concluding theorem of \Go{\Here-s-1-157}{\S~157}. By that theorem the index $j$ of the divisor $Q$ of $P$ must be a divisor of $m$, and since $m$ is assumed to be prime, we have $m = j$. In addition, by the same theorem $\varepsilon$ can be expressed rationally in terms of the roots of the equation $f(x) = 0$:
\[\varepsilon = \psi(x_0, x_1 \ldots x_{n-1}).
\Sic{1x140}\]

This function belongs to the group $Q$, and if we apply to it all the permutations of the group $P$, we get the functions $\varepsilon,\Br  \varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_{m-1}$ and no others. These functions belong to the conjugate groups $\pi^{-1}Q\pi$. But since each of these functions can be expressed rationally in terms of any other, they must all belong to the same group; that is, $Q$ is a normal divisor of $P$.

We have thus proved the first theorem:

I. \emph{If the group $P$ of an equation is reduced by adjoining the roots of an Abelian equation, then $P$ has a normal divisor $Q$ of prime index.}

The converse of this theorem also holds.

For if the group $P$ has a normal divisor $Q$ of index $m$, we can choose a function $\psi$ belonging to $Q$, and the functions $\psi,\Br  \psi_1,\Br  \psi_2 \ldots\Br  \psi_{m-1}$ conjugate to it all belong to the same group. The field $\Omega(\psi)$ is a normal field and $\psi$ is a root of a normal equation. In the field $\Omega(\psi)$, $Q$ is the group of $f(x) = 0$ (\Go{\Here-s-1-155}{\S~155}). But if $m$ is a prime, then by \Go{\Here-s-1-163}{\S~163} $\psi$ is a root of a cyclic equation, and so we have proved:

II. \emph{If the group $P$ of $f(x) = 0$ has a normal divisor $Q$ of prime index $m$, then adjoining a root of an $m^{\text{th}}$-degree cyclic equation reduces the group $P$ to $Q$.}

\WSec{1}{176}{Metacyclic equations.}{Metacyclic equations.}
Let us call an equation whose complete solution can be reduced to a chain of cyclic equations
\NFolio{1}{598}a \Example{95}\emph{metacyclic equation}. Cyclic equations themselves are included as a special case, and by what we said in \Go{\Here-s-1-175}{\S~175} the metacyclic equations are the same as the equations solvable by radicals. If $P$ is the group of such an equation, then by the preceding section it must have a normal divisor of prime index $j_1$, which we shall now denote by $P_1$. If $P_1$ consists of the identity permutation alone, then $P$ itself is cyclic and of prime order. If $P_1$ is not the identity group, then $P_1$ must in turn contain a normal divisor $P_2$ of prime index $j_2$, and so on until we finally reach the identity group.

That this composition of its group $P$ is also sufficient for an equation to be metacyclic follows from the preceding section. So we state the theorem:

III. \emph{The necessary and sufficient condition for an equation to be metacyclic is that there be a sequence of groups}
\[P, P_1, P_2, P_3 \ldots,\]
\emph{the first of which is the Galois group of the equation, the last the identity group, and each after the first a normal divisor of prime index in the one immediately preceding it.}

Accordingly, we call a permutation group $P$ with this property, that is, one for which we can choose a chain of groups
\[P, P_1, P_2 \ldots P_{\mu-1}, 1\]
so that each term is a normal divisor of prime index in the preceding one, a \emph{metacyclic group}\footnote{The expression ``metacyclic groups'' was first used by Kronecker, though in a narrower sense. I would like to propose this slight generalization of an expression already familiar in place of the expression ``solvable groups'' used by Frobenius and Hölder.}.

Here we have found the condition for the \emph{complete} solvability of an equation by a chain of cyclic equations. But there is still the question
\NFolio{1}{599}whether one or some of the roots can be represented in this way while others do not admit such a representation. The question is worth asking only for irreducible equations, since for reducible equations all conceivable combinations can occur, and here the following theorem holds:

IV. \emph{If a root of an irreducible equation can be determined by solving cyclic equations, then the equation is metacyclic.}

If an irreducible $n^{\text{th}}$-degree equation $f(x) = 0$ has even one root that becomes rational after we successively adjoin roots of cyclic equations, then these adjunctions must make it reducible, since in the end a linear factor has to split off. Let $P$, then, be the group of our equation after we have adjoined everything necessary up to the point where $f(x)$ is still not reducible, but the next adjunction, of the root $\varepsilon$ of a cyclic equation of prime degree $m$, makes it split into factors. By \Go{\Here-s-1-175}{\S~175}, $P$ must then have a normal divisor $Q$ of index $m$ to which the group of the equation is reduced after the adjunction of $\varepsilon$, and the permutation group $Q$ must be intransitive. If $Q$ is the identity group, then $f(x) = 0$ is completely solved by adjoining $\varepsilon$. But if $Q$ is still different from the identity group, the theorems of \Go{\Here-s-1-158}{\S~158} come into play. By these, $f(x)$ splits after the adjunction of $\varepsilon$, since the index of $Q$ here is prime, into $m$ factors, $\varphi(x, \varepsilon),\Br  \varphi_1(x, \varepsilon),\Br  \ldots\Br  \varphi_{m-1}(x, \varepsilon)$, all of the same degree $\mu$, and we have $\mu m = n$.

If, for example, $n$ is a prime, then we must have $\mu = 1$; the functions $\varphi$ are linear, and the equation $f(x) = 0$ is completely solved. Thus theorem IV holds for equations of prime degree. In the general case one of the $\mu^{\text{th}}$-degree factors $\varphi(x, \varepsilon),\Br  \varphi_1(x, \varepsilon),\Br  \ldots\Br  \varphi_{m-1}(x, \varepsilon)$, say $\varphi(x, \varepsilon)$, must have a root that becomes rational by adjoining roots of cyclic equations. So if we assume that our theorem has already been proved for equations of the $\mu^{\text{th}}$ degree, it follows that $\varphi(x, \varepsilon) = 0$ itself, and thus its group as well, is metacyclic.

But since by \Go{\Here-s-1-158}{\S~158} the different equations $\varphi = 0$, $\varphi_1 = 0,\Br  \ldots\Br  \varphi_{m-1} = 0$ have the same group, they are all metacyclic, and hence so is $f(x) = 0$.

\NFolio{1}{600}On the assumption, then, that theorem IV holds for equations of the $\mu^{\text{th}}$ degree, it follows that it holds for equations of the $\mu m^{\text{th}}$ degree; and since it holds for equations of prime degree, it is proved in general.

\WSec{1}{177}{Simplicity of the alternating group.}{Simplicity of the alternating group.}
We saw earlier (\Go{\Here-s-1-149}{\S~149}) that if we regard the coefficients of an $n^{\text{th}}$-degree equation as independent variables and take the field of all rational functions of these coefficients as the domain of rationality, then the Galois group of the equation is the symmetric group. The symmetric group always contains a normal divisor of index 2, the \emph{alternating group}, to which the group of the equation is reduced when the square root of the discriminant is adjoined. For four digits, the alternating group, which consists of the identity permutation, eight cycles of length three, and three pairs of transpositions, has the normal divisor of index 3:
\[1, \quad (0,\,1)(2,\,3), \quad (0,\,2)(1,\,3), \quad (0,\,3)(1,\,2).\]

This group has three different normal divisors of index 2. We give preference to one of them, 1, $(0,\,1)(2,\,3)$, which in turn has the identity group as a normal divisor of index 2. Thus the group of the 24 permutations of four digits is metacyclic, and every method of solving the biquadratic equation rests on this (\Go{\Here-s-1-160}{\S~160}, 161).

We now want to show that when $n$ is greater than 4, the alternating group has no normal divisors at all apart from the identity group, or, in the terminology introduced earlier, is \emph{simple}. It follows that the condition we found necessary for the algebraic solvability of an equation is not satisfied for equations of degree higher than four whose group is the symmetric or the alternating group, \emph{and thus that equations of degree higher than four, so long as their coefficients are independent variables, are no longer solvable algebraically.}

\NFolio{1}{601}Here is one way to prove that the alternating group is simple:

Let $A$ be the alternating group of permutations of $n$ digits $0, 1, 2 \ldots n-1$ and $Q$ a normal divisor of $A$. In \Go{\Here-s-1-153}{\S~153}, 6 and \Go{\Here-s-1-154}{\S~154}, 6 we saw that all permutations in $A$ can be composed from cycles of length three, and that if $\varkappa$ and $\pi$ are any permutations, we get the transform of $\varkappa$, $\pi^{-1}\varkappa\pi$, by carrying out the interchanges $\pi$ in the cycles of $\varkappa$. Now if $\varkappa$ is a cycle of length three, say $(0,\,1,\,2)$, we can choose $\pi$ from $A$ so that $\pi^{-1}\varkappa\pi$ represents any cycle of length three on the $n$ digits; for in
\[\pi = \begin{pmatrix} 0,\,1,\,2,\,3 \ldots n-1 \\ a_0,\,a_1,\,a_2,\,a_3 \ldots a_{n-1} \end{pmatrix}\]
we can choose the first three digits $a_0, a_1, a_2$ at will and then, if necessary to make $\pi$ belong to $A$, interchange $a_1$ and $a_2$. In this way $\varkappa$ gives us one of the two cycles $(a_0,\,a_1,\,a_2)$, $(a_0,\,a_2,\,a_1)$, each of which is the square of the other. Now if $Q$ is a normal divisor of $A$ and $\varkappa$ is a permutation from $Q$, then $\pi^{-1}\varkappa\pi$ is also contained in $Q$ if $\pi$ is contained in $A$, and it follows that if a cycle of length three occurs in $Q$, then $Q$ is identical with $A$.

Our proof rests on the fact that if $\varkappa$ is any permutation in $Q$, then $\pi^{-1}\varkappa\pi$ and hence also
\Weq{}{1}{\lambda = \varkappa^{-1}\pi^{-1}\varkappa\pi}
must occur in $Q$. What we have to show, then, is that if $\varkappa$ is any nonidentity permutation, we can always choose $\pi$ from $A$ so that the permutation $\lambda$ is a cycle of length three, and hence $Q$ is identical with $A$.

To this end we write both $\varkappa$ and $\pi$ as products of cycles and note that when forming $\lambda$ we need not take account of any cycles of $\varkappa$ whose digits are left unchanged by $\pi$, because they cancel between $\varkappa^{-1}$ and $\varkappa$. We must consider the different possible forms of $\varkappa$ one by one.

1. Suppose $\varkappa$ contains a cycle of more than three digits, say $(1,\,2,\,3 \ldots m)$. We take $\pi = (1,\,2,\,3)$ and get
\[\lambda = \varkappa^{-1}\pi^{-1}\varkappa\pi = (1,\,m,\,m-1 \ldots 2)(2,\,3,\,1,\,4 \ldots m) = (1,\,2,\,4).\]

\NFolio{1}{602}So a cycle of length three occurs in $Q$.

2. Suppose $\varkappa$ contains two cycles of length three, $(1,\,2,\,3)(4,\,5,\,6)$. We take $\pi = (1,\,3,\,4)$ and get
\[\lambda = (1,\,3,\,2)(4,\,6,\,5)(3,\,2,\,4)(1,\,5,\,6) = (1,\,2,\,5,\,3,\,4).\]

But this permutation $\lambda$, which is contained in $Q$, falls under case 1.

3. Suppose $\varkappa$ contains a cycle of length three and a cycle of length two, $(1,\,2,\,3)(4,\,5)$. (The fact that $\varkappa$, if it belongs to $A$, must contain a second cycle of even length does not matter here.) For $\pi = (1,\,2,\,4)$ we get
\[\lambda = (1,\,3,\,2)(4,\,5)(2,\,4,\,3)(1,\,5) = (1,\,2,\,5,\,3,\,4),\]
which again falls under case 1.

4. Suppose $\varkappa$ contains three transpositions, $(1,\,2)(3,\,4)(5,\,6)$. For $\pi = (1,\,3,\,5)$ it follows that
\[\lambda = (1,\,2)(3,\,4)(5,\,6)(3,\,2)(5,\,4)(1,\,6) = (1,\,3,\,5)(2,\,6,\,4),\]
which falls under case 2.

5. Suppose $\varkappa$ contains two transpositions and an element left unchanged, $(1,\,2)(3,\,4)(5)$. We set $\pi = (1,\,2,\,5)$ and get
\[\lambda = (1,\,2)(3,\,4)(5)(2,\,5)(3,\,4)(1) = (1,\,5,\,2).\]

This exhausts all the cases when $n > 4$. For $n = 4$, the one remaining case is that $\varkappa$ consists of two transpositions. This is just what gives rise to the special behavior for $n = 4$ that makes the algebraic solution of the equation of the $4^{\text{th}}$ degree possible\footnote{The first complete proof that the general equation of degree higher than the $4^{\text{th}}$ cannot be solved by radicals is due to Abel (Crelle's Journal, vol. I, 1826). For Ruffini's earlier attempts at a proof (1799 to 1806) and their relation to Abel's proof, cf. the paper by Burkhardt, \dito{}Die Anfänge der Gruppentheorie und Paolo Ruffini\dito{} (Abhandlungen zur Geschichte der Mathematik VI. Supplement to Schlömilch's Zeitschrift. Leipzig 1892).}.

It follows further from this theorem that the symmetric group has no other normal divisors besides itself, the alternating group, and the identity group. For if $S$ is the symmetric group, $A$ the alternating group, and $Q$ a normal divisor of $S$, then the greatest common divisor $Q'$ of $A$ and $Q$ is a normal divisor of $A$, so it is either equal to $A$ or equal to 1.

\NFolio{1}{603}If $Q'$ is equal to $A$, then $Q$ is either equal to $A$ as well or equal to $S$. But if $Q'$ is $=1$, then $Q$ contains no permutation of the first kind apart from the identity. So if $\varkappa$ and $\lambda$ are two different permutations of $Q$, both different from the identity, then $\varkappa^2$ and $\varkappa\lambda$, being of the first kind, must be $=1$; that is, $\lambda$ must be $=\varkappa$. Thus $Q$ can contain at most one permutation $\varkappa$ different from the identity permutation. But since $Q$ is to be a normal divisor of $S$, we must have $\pi^{-1}\varkappa\pi = \varkappa$ for every permutation $\pi$ of the symmetric group; that is, $\varkappa$ must not change when an arbitrary permutation is carried out in its cycles. But this is possible only if there are just two digits 1, 2 in all, and $\varkappa = (1,\,2)$. In that case, however, $1, (1,\,2)$ is the whole group $S$.

\WSec{1}{178}{Non-metacyclic equations in the field of the rational numbers.}{Non-metacyclic equations in the field of the rational numbers.}
The theorem of the preceding section established that an $n^{\text{th}}$-degree equation, if $n$ is greater than 4, can no longer be solved algebraically when its coefficients are treated as independent variables. But of still greater interest is the question whether there are $n^{\text{th}}$-degree equations in the field of rational numbers that cannot be solved algebraically. We can put the question a little more generally by asking whether there are equations with integer coefficients whose group is the symmetric group and which thus, in the terminology explained earlier, have no affect.

If we form the Galois resolvent $G(t)=0$ of degree $\Pi(n)$ for a general $n^{\text{th}}$-degree equation $f(x)=0$ with indeterminate coefficients $a$, then $G(t)$ is an integral function of the variables $t$ and $a$ that cannot be decomposed into factors that are themselves rational functions of $t$ and $a$. If we substitute quantities from any field $\Omega$ for the variables $a$ and $G(t)$ then becomes reducible in that field, the equation $f(x)=0$ has an affect in the domain of rationality $\Omega$. Our question thus comes down to whether in $G(t)$ we can put rational numbers in place of the variables $a$ so that $G(t)$ remains irreducible in the field of rational numbers.

\NFolio{1}{604}This question received a quite general answer in a paper by Hilbert\footnote{Ueber die Irreducibilität ganzer rationaler Functionen mit ganzzahligen Coëfficienten. Journal für Mathematik, vol.~110.}, which proves the general theorem that in an irreducible function of any number of variables one can substitute suitable rational numbers for any chosen subset of the variables and get an irreducible function of the remaining variables. We cannot go into this general theorem here.

But we shall answer the question we asked much more simply, though far less generally, by showing that equations without affect can be found for every prime degree.

In \Go{\Here-s-1-153}{\S~153}, 9 we proved that a transitive permutation group on $n$ digits that is not the symmetric group, when $n$ is prime, cannot contain a permutation consisting of a single transposition.

We have called an equation one with an affect if its group is not the symmetric group. So if the irreducible equation $f(x) = 0$ has an affect and its degree is prime, its group $P$ must be transitive and cannot contain a transposition of two roots. If, then, we adjoin any $n - 2$ of the roots to the domain of rationality, the group must be reduced to the identity group, since the only other permutation that could remain would be the interchange of the last two roots, which does not occur in $P$. It follows that the last two roots are contained in the extended field $\Omega$, or, in the form of a theorem:

1. \emph{If an irreducible equation of prime degree $n$ has an affect, any two of its roots can be expressed rationally in terms of the rest.}

As a corollary we have:

2. \emph{If the field $\Omega$ contains only real numbers, an irreducible equation of prime degree $n$ with an affect in $\Omega$ cannot have two imaginary roots and $n - 2$ real roots.}

Now there are countless equations of any given
\NFolio{1}{605}degree $n$, with real coefficients, that have two conjugate imaginary roots and $n - 2$ real roots. After all, in
\[f(x) = (x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_n)\]
\[\Tight = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n\]
we can take $\alpha_1, \alpha_2$ to be any pair of conjugate imaginary numbers and the remaining $\alpha$ to be real. But the number of real and imaginary roots of $f(x)$ does not change when the coefficients are varied continuously within certain finite limits (cf. the seventh chapter), and so there are also such equations with rational coefficients, since rational numbers can always be found arbitrarily close to any given real numbers.

So we need only show that the rational coefficients can be chosen so that $f(x)$ is irreducible. This follows from the next theorem:

3. \emph{If $p$ is a prime and $c_0, c_1, c_2 \ldots c_n$ a sequence of integers of which $c_0$ is not divisible by $p$, $c_1, c_2 \ldots c_n$ are divisible by $p$, but $c_n$ is not divisible by $p^2$, then the function}
\[\varphi(x) = c_0 x^n + c_1 x^{n-1} + \cdots + c_n\]
\emph{is irreducible.}

For if $\varphi(x)$ splits into two factors with rational coefficients, the factors can also be taken to have integer coefficients (by \Go{\Here-s-1-2}{\S~2}). So let
\[\varphi(x) = (\alpha_0 x^h + \alpha_1 x^{h-1} + \cdots + \alpha_h)(\beta_0 x^k + \beta_1 x^{k-1} + \cdots + \beta_k),\]
with $h$ and $k$ both greater than zero and their sum equal to $n$.

Since $\alpha_h \beta_k = c_n$, one of the two factors $\alpha_h, \beta_k$ must be divisible by $p$ and the other not. Let $\beta_k$ be divisible by $p$ and $\alpha_h$ not divisible by it. Since not all the $\beta$ can be divisible by $p$, because otherwise $c_0$ would be divisible by $p$ as well, let $\beta_\nu$ not be divisible by $p$ and let $\beta_{\nu+1},\Br  \beta_{\nu+2} \ldots\Br  \beta_k$ be divisible by $p$. The coefficient of $x^{k-\nu}$ in the product of the two factors is then $\alpha_h \beta_\nu + \alpha_{h-1}\beta_{\nu+1} + \cdots$, and thus not divisible by $p$. So we would have to have $k - \nu = n$, which is impossible, since already $k < n$ must hold.

Thus if for the coefficients of $f(x)$ we set
\[a_1 = \frac{c_1}{c_0}, \quad a_2 = \frac{c_2}{c_0} \cdots a_n = \frac{c_n}{c_0},\]
\NFolio{1}{606}then $f(x)$ is irreducible, and we still have enough freedom in choosing the integers $c$ to bring the rational fractions $a_1, a_2 \ldots a_n$ arbitrarily close to any prescribed system of values.

And so the theorem is proved:

4. \emph{For every prime degree there are infinitely many equations with rational coefficients without affect.}

The proof given here shows that we can find equations without affect whose coefficients are everywhere dense in a finite region, namely, the region in which the real coefficients of equations with just two conjugate imaginary roots lie. Thus, apart from being confined to prime degrees, the proof is not exhaustive in another respect as well: it tells us nothing about the other regions, where in all likelihood the situation is the same.

\WSec{1}{179}{Solution by real radicals.}{Solution by real radicals.}
In solving cubic equations with real coefficients, two cases have long been distinguished, according as the discriminant is negative or positive. In the second case, although the equation then has precisely three real roots, applying Cardano's formula requires taking the cube root of an imaginary expression, and the attempt to represent the roots in real form always leads back to a cubic equation of the same kind. That is why this case has been called the \emph{casus irreducibilis}. The cubic equations of the casus irreducibilis are a special case of the \emph{cyclic equations with real roots} that we met in \Go{\Here-s-1-165}{\S~165}. In solving these too, roots of imaginary quantities occur, or, what amounts to the same thing, divisions of angles. We can now prove that there is no way to avoid these roots of imaginary quantities or divisions of angles.\footnote{Cf. Hölder, Mathematische Annalen, vol.~38; Kneser, ibid., vol.~41.}

\NFolio{1}{607}We assume a \emph{real domain of rationality} $\Omega$, and in it we take a normal equation $g(t) = 0$, that is, an irreducible equation whose roots can all be expressed rationally in terms of any one of them, $\varrho$. If one of the roots is real, all the others must be real too, so $g(t)$ has either all real roots or all imaginary roots in conjugate pairs. The equation $g(t) = 0$ can be the Galois resolvent of any given equation $F(x) = 0$, whether irreducible or reducible, and so if $g(t)$ has only real roots, then $F(x)$ can also have only real roots, because the roots of $F(x)$ can be expressed rationally in terms of a root of $g(t)$. If there are imaginary roots among the roots of $F(x)$, then $g(t)$ has only imaginary roots. But if $F(x)$ has all its roots real, then the roots of $g(t)$ are real too, since after all they can be expressed rationally in terms of the roots of $F(x)$.

Now if $g(t)$ is reduced by adjoining a root $\varepsilon$ of an irreducible equation $\chi = 0$ \emph{whose degree is a prime}, then, as we saw in \Go{\Here-s-1-157}{\S~157}, all the roots of $\chi$ are contained in $\Omega(\varrho)$, so if $\varrho$ is real, all the roots of $\chi$ are real.

1. \emph{So a normal equation with real roots can be reduced only by such irreducible equations of prime degree as have all their roots real.}

We now ask whether a reduction of the normal equation can be brought about by adjoining a real radical $\sqrt[p]{a}$. We may assume here that the degree $p$ of the radical is prime, because every radical can be reduced to a sequence of root extractions of prime degree. We may also assume that $a$ is not the $p^{\text{th}}$ power of a rational quantity, because otherwise the real root $\sqrt[p]{a}$ would be rational.

On this assumption, as we shall now show, $x^p - a$ is irreducible. For if we denote one value of $\sqrt[p]{a}$, say the real one, by $\alpha$ and an imaginary $p^{\text{th}}$ root of unity by $\varepsilon$, then
\Weq{e-1-179-1}{1}{\alpha,\ \varepsilon\alpha,\ \varepsilon^2\alpha \ldots \varepsilon^{p-1}\alpha}
\NFolio{1}{608}are the roots of the equation
\Weq{e-1-179-2}{2}{x^p - a = 0.}

If this equation is reducible, then
\Weq{}{3}{x^p - a = f_1(x) f_2(x),}
and $f_1$, $f_2$ are functions in $\Omega$ of degree lower than the $p^{\text{th}}$. Some of the roots \Go{\Here-e-1-179-1}{(1)} belong to $f_1 = 0$, and the rest to $f_2 = 0$. So if $\mu$ is the degree of $f_1$, then for some exponent $\lambda$ the quantity
\[\varepsilon^\lambda \alpha^\mu = b\]
must belong to $\Omega$ [the term independent of $x$ in $f_1(x)$], and hence, on raising to the $p^{\text{th}}$ power, we get
\Weq{e-1-179-4}{4}{a^\mu = b^p.}

Now $0 < \mu < p$, so $\mu$ and $p$ are relatively prime, and we can determine two integers $h$ and $k$ from the equation
\[\mu h + p k = 1.\]
Thus by \Go{\Here-e-1-179-4}{(4)} we have
\[a = a^{\mu h} a^{p k} = (b^h a^k)^p;\]
so, contrary to our assumption, $a$ would be the $p^{\text{th}}$ power of a quantity in $\Omega$.

As we see, this theorem is independent of the assumption that $\Omega$ is a real field. But if we take it to be real and $p$ is not equal to 2, then equation \Go{\Here-e-1-179-2}{(2)} has imaginary roots and by 1 cannot reduce a normal equation $g(t) = 0$. But if $p = 2$, then this equation \Go{\Here-e-1-179-2}{(2)} can reduce $g(t)$ only if $a$ is positive and the degree of $g(t)$ is an \emph{even number}. Thus:

2. \emph{A normal equation of odd degree cannot be reduced by adjoining a real radical.}

This is what happens in the casus irreducibilis of the cubic equation once we adjoin the square root of the discriminant to the domain of rationality of the coefficients. For since the discriminant is positive, the domain of rationality remains real, and it remains real no matter how many real radicals we adjoin. So if the equation is to be solvable by real radicals, it must eventually split after such adjunctions, which is impossible by 2.

\NFolio{1}{609}The same holds for cyclic equations and, more generally, for all irreducible Abelian equations of odd degree, which therefore can never be solved by real radicals.

We can now, for example, distinguish three or four kinds of cubic equations in the field of rational numbers, all of which occur in certain geometric problems famous since antiquity. We leave out the reducible equations here. The order of the Galois group must then always be divisible by 3 (\Go{\Here-s-1-154}{\S~154}, 7) and is therefore equal to either 3 or 6. So by \Go{\Here-s-1-157}{\S~157} the group can never be reduced by adjoining square roots alone to an order below three, and so the equation cannot be solved by square roots either. The corresponding geometric problems cannot be solved with compass and straightedge.

If the group is of order 3, then we have a cyclic equation. The equations that come from cyclotomy belong here, for example, the one on which the construction of the regular heptagon depends. The three roots of such an equation are real and cannot be expressed by real radicals. Among the cubic equations with a group of the $6^{\text{th}}$ order we have to distinguish those with a positive discriminant from those with a negative one.

The former belong to the casus irreducibilis and can be reduced to the equation on which the trisection of an arbitrary angle depends. The equations with negative discriminant include as special cases the pure cubic equations $x^3 = a$ when $a$ is not a cube. For $a = 2$ we get the equation on which the \emph{Delian problem} of doubling the cube depends.

\WSec{1}{180}{Metacyclic equations of prime degree.}{Metacyclic equations of prime degree.}
The general conditions we found in \Go{\Here-s-1-176}{\S~176} are not yet simple enough to apply directly to finding metacyclic equations or to deciding whether a given
\NFolio{1}{610}equation is solvable by radicals. So, assuming to begin with that the degree $n$ of the equation is a prime, we derive a different criterion, first proposed by Galois.

Let $f(x) = 0$ now be an irreducible equation of degree $n$, and let $n$ be a prime greater than 2. If $f(x)$ is to be solvable algebraically, then by \Go{\Here-s-1-176}{\S~176} its group $P$ must be metacyclic; that is, there must be a chain of groups
\Weq{e-1-180-1}{1}{P,\ P_1,\ P_2 \ldots P_{\mu-1},\ 1,}
each after the first a normal divisor of prime index in the one immediately preceding it. By successively adjoining roots of cyclic equations of prime degree, we reduce the group of the equation from $P$ to $P_1, P_2 \ldots P_{\mu-1}, 1$.

As we already showed in \Go{\Here-s-1-176}{\S~176}, the function $f(x)$ itself cannot be reduced before the final adjunction, after which it splits into $n$ linear factors. Thus by \Go{\Here-s-1-158}{\S~158}, 3, the degree of the last cyclic equation, and hence the order of the next-to-last group $P_{\mu-1}$, must be equal to $n$.

The order of an element of a group is always a divisor of the order of the group, so $P_{\mu-1}$ can contain, apart from the identity permutation, only permutations of order $n$. It is therefore identical with the period $1, \pi, \pi^2 \ldots \pi^{n-1}$ of one of its elements. By \Go{\Here-s-1-153}{\S~153} it follows that $\pi$ must be a cyclic permutation of all $n$ digits, and we can choose the notation for the roots of $f(x)$ so that
\[\pi = (0,\ 1,\ 2 \ldots n-1).\]
If we denote the roots by $x_z$ and stipulate that $x_z = x_{z'}$ when $z \equiv z' \pmod{n}$, then $\pi$ sends each $z$ to $z+1$, $\pi^2$ sends it to $z+2$, and so on. So we can say that the group $P_{\mu-1}$ consists of the substitutions for $z$ given by
\Weq{e-1-180-2}{2}{(z,\ z+b), \qquad b = 0,\ 1,\ 2 \ldots n-1.}
Thus any irreducible metacyclic equation of prime degree can be turned into a cyclic equation by adjoining radicals.

The substitutions $(z, z+b)$ are a special case of the more general linear substitution
\Weq{e-1-180-3}{3}{(z,\ az+b),}
in which $a$ and $b$ are fixed numbers that can also be reduced modulo $n$. For $a$, of course, we must
\NFolio{1}{611}rule out the value 0, because otherwise \Go{\Here-e-1-180-3}{(3)} sends all the different $z$ to the same $b$, so that it does not represent a permutation of the quantities $x_z$ at all. But if $a$ is different from 0 $ \pmod{n}$, then \Go{\Here-e-1-180-3}{(3)} always represents a permutation, since only when $z \equiv z'$ can $az+b \equiv az'+b$ hold. We call \Go{\Here-e-1-180-3}{(3)} a substitution for $z$ that induces a permutation of the $x$. There are $n(n-1)$ different linear substitutions of the form \Go{\Here-e-1-180-3}{(3)}. They correspond to just as many different permutations of the $x$; for
\[az + b \equiv a'z + b' \pmod{n}\]
can hold for every $z$ only if $b \equiv b'$ (as we see from $z = 0$) and $a \equiv a'$ (as we see from $z = 1$).

All the permutations represented by \Go{\Here-e-1-180-3}{(3)} together form a group; for if
\[\lambda = (z,\ az+b), \qquad \lambda' = (z,\ a'z+b')\]
are two of these permutations, then
\[\lambda \lambda' =
\begin{pmatrix} x_z \\ x_{az+b} \end{pmatrix}
\begin{pmatrix} x_z \\ x_{a'z+b'} \end{pmatrix}
=
\begin{pmatrix} x_z \\ x_{a'(az+b)+b'} \end{pmatrix},\]
and hence
\Weq{e-1-180-4}{4}{\lambda \lambda' = \lambda'' = (z,\ aa'z + a'b + b'),}
which is again of the form $(z, a''z+b'')$.

Let us call the group formed by all substitutions of the form \Go{\Here-e-1-180-3}{(3)}, which is a generalization of the cyclic group \Go{\Here-e-1-180-2}{(2)}, a \emph{linear group}\footnote{Kronecker calls only this group metacyclic.}; the permutations it contains are to be called linear permutations.

The linear group contains various divisors. Among them we find a group of order $n-1$, namely $(z, az)$, which may in turn have divisors of its own.

Composition rule \Go{\Here-e-1-180-4}{(4)} shows how to form all divisors of the linear group. If $\lambda = (z, az+b)$ is a linear substitution, then by repeated use of \Go{\Here-e-1-180-4}{(4)} we get, for any exponent $h$,
\[\lambda^h = [z,\ a^h z + (1 + a + \cdots + a^{h-1})b],\]
and for $a = 1$ we get
\[\lambda^h = (z,\ z + hb).\]

\NFolio{1}{612}So if a group $L$ contains a substitution $\lambda$ in which $a = 1$ and $b$ is different from zero, it follows that $L$ contains the entire \emph{cyclic group} $(z, z + b)$ $(b = 0, 1, \ldots n - 1)$.

If $a$ is not equal to 1, we set
\[1 + a + \cdots + a^{h-1} = \frac{a^h - 1}{a - 1}\]
and conclude that if $e$ is the least positive exponent for which $a^e \equiv 1 \pmod{n}$, then $\lambda$ has order $e$.

The period of the substitution $\lambda$, unless $a = 1$, is an intransitive group. There is a digit $z$ that is not changed by $\lambda$ and its repetitions. It is determined by the congruence $z \equiv az + b \pmod{n}$ and can be denoted by
\[z_0 \equiv \frac{b}{1-a} \pmod{n}
\Sic{1x144}\]
if by $\dfrac{\mu}{\nu} \pmod{n}$ we mean an integer that, when multiplied by the factor $\nu$, is congruent modulo $n$ to $\mu$.

The cyclic group $(z, z + b)$ is transitive and of order $n$. We can show that every transitive linear group $ \pmod{n}$ must contain the cyclic group.

Let $g$ be a primitive root of $n$ and let $\alpha$ be the index of $a$, that is, $g^\alpha \equiv a \pmod{n}$ (\Go{\Here-s-1-136}{\S~136}). For brevity we shall for the moment also call $\alpha$ the \emph{index of the substitution} $\lambda = (z, az + b)$. The index can be taken less than $n - 1$ and equal to or greater than zero. If it is equal to zero, then $\lambda$ is either the identity substitution or belongs to the cyclic group. By \Go{\Here-e-1-180-4}{(4)}, the rule is that the index of a composite substitution is the sum of the indices of its components.

It follows that all indices of the substitutions of a linear group $L$ are multiples of the least positive one, and hence, if $\alpha_0$ is this least positive index and we set $g^{\alpha_0}=a_0$\Sic{1x145}, all substitutions of $L$ can be represented in the form
\[\lambda = (z, a_0^h z + b),\]
where $a_0$ is held fixed and only $h$ and $b$ run through certain sequences of numbers.

A substitution of the form $\lambda_0 = (z, a_0 z + b_0)$ must occur in the group $L$.

\NFolio{1}{613}If we now form the composition according to \Go{\Here-e-1-180-4}{(4)}
\[\lambda \lambda_0^{-h} = \left(z,\, z + a_0^{-h} b + \frac{a_0^{-h} - 1}{a_0 - 1} b_0\right),\]
we get the identity substitution if and only if
\[\frac{b_0}{a_0 - 1} \equiv \frac{b}{a_0^h - 1} \pmod{n}.\]

If this congruence holds for \emph{all} substitutions $\lambda$ of $L$, then the element $\dfrac{b_0}{1 - a_0}$\Sic{1x146} is left unchanged by the entire group and $L$ is intransitive. Consequently, in a transitive group $L$ there is always an element $\lambda$ for which $\lambda \lambda_0^{-h}$ is not the identity substitution even though its index is zero, and so $L$ contains the entire cyclic group.

By forming the various powers of $\lambda_0$, we see that the exponent $h$ in the substitutions $\lambda$ of the group $L$ can take every value. If $e$ is the least positive exponent satisfying the condition $a_0^e \equiv 1 \pmod{n}$, then the values $h = 0, 1, 2 \ldots e - 1$ occur, and here $e$ is a divisor of $n - 1$. From the composite substitution
\[(z, a_0^h z + b)(z, z + 1) = (z, a_0^h z + b + 1),\]
which must also occur in $L$, we see further that every value of $h$ occurs in combination with every one of the values $b = 0, 1, 2, \ldots n - 1$, so the whole group $L$ consists of the substitutions
\Weq{e-1-180-5}{5}{\lambda = (z, a_0^h z + b), \quad \begin{array}{l} h = 0, 1 \ldots e - 1 \\ b = 0, 1 \ldots n - 1, \end{array}}
and has order $en$. Conversely, every system of substitutions of this form is a group.

The following theorem holds for linear groups:

I. \emph{If a transitive linear group $L$ is a normal divisor of another permutation group $P$ on the same $n$ digits, then $P$ is also a linear group.}

The theorem can be proved as follows:

Let $\pi$ be any permutation
\[\pi = \begin{pmatrix} 0, & 1, & 2 \ldots n - 1 \\ a_0, & a_1, & a_2 \ldots a_{n-1} \end{pmatrix},\]
\NFolio{1}{614}which can also be represented by $(z, a_z)$. We can choose an integral function $\varphi(z)$ of $z$ with rational coefficients, of degree no higher than $n - 1$, so that we can set $a_z = \varphi(z)$. We need only determine the $n$ coefficients in $\varphi(z)$ from the $n$ linear equations
\[a_0 = \varphi(0), \quad a_1 = \varphi(1), \ldots a_{n-1} = \varphi(n - 1).\]
We can use Lagrange's interpolation formula derived in \Go{\Here-s-1-29}{\S~29}, but we can give it an even simpler form, since here all that matters is congruences modulo $n$. For if we set
\[\psi(z) = z(z - 1)(z - 2) \ldots (z - n + 1),\]
then the interpolation formula just mentioned gives
\[\varphi(z) = \psi(z)\left(\frac{a_0}{\psi'(0) z} + \frac{a_1}{\psi'(1)(z - 1)} + \cdots + \frac{a_{n-1}}{\psi'(n-1)(z - n + 1)}\right).\]

Now, as we saw in \Go{\Here-s-1-136}{\S~136}, the congruence
\[\psi(z) \equiv z^n - z \pmod{n}\]
holds identically; hence so does
\[\psi'(z) \equiv n z^{n-1} - 1 \equiv -1 \pmod{n},\]
and we can therefore represent $\varphi(z)$ with integer coefficients as follows:
\Weq{}{6}{\varphi(z) \equiv -a_0 \frac{\psi(z)}{z} - a_1 \frac{\psi(z)}{z - 1} - \cdots - a_{n-1}\frac{\psi(z)}{z - n + 1} \pmod{n}.}

If, as in our problem, the numbers $a_0, a_1 \ldots a_{n-1}$ agree, apart from their order, with the numbers $0, 1, 2 \ldots n - 1$, then when $n > 2$ we have $a_0 + a_1 + \cdots + a_{n-1} \equiv 0 \pmod{n}$, and so $\varphi(z)$ is of degree at most $n - 2$, though this is of no consequence for our proof.

Thus any permutation $\pi$ can be represented by a substitution $[z, \varphi(z)]$.

Now if $L$ is a transitive linear group and at the same time a normal divisor of another group $P$, if $\lambda$ is any permutation of $L$ and $\pi$ likewise any permutation of $P$, then $\pi^{-1}\lambda\pi = \lambda'$ is contained in $L$, and $\lambda\pi = \pi\lambda'$. If, on the basis of what we have just proved, we set $\pi = [z, \varphi(z)]$ and choose for $\lambda$ the cyclic substitution $(z, z + 1)$, which occurs in $L$ by the assumption of transitivity, then it must be possible to choose $a'$ and $a$ so that
\[(z, z + 1)[z, \varphi(z)] = [z, \varphi(z)](z, a'z + a),\]
\NFolio{1}{615}or, on carrying out the composition, so that
\Weq{e-1-180-7}{7}{\varphi(z + 1) \equiv a' \varphi(z) + a \pmod{n}}
for every integer $z$. Since $\varphi(z)$ does not reach degree $n$, the coefficients of the individual powers of $z$ on the two sides of \Go{\Here-e-1-180-7}{(7)} must be congruent (\Go{\Here-s-1-136}{\S~136}). Comparing the coefficients of the highest powers of $z$ gives $a' \equiv 1 \pmod{n}$, hence
\[\varphi(z + 1) \equiv \varphi(z) + a \pmod{n}.\]

If we put $z + 1, z + 2 \ldots z + h - 1$ in place of $z$ here, it follows that
\[\varphi(z + h) = \varphi(z) + ah,\]
where $h$ can be congruent to any integer modulo $n$. We can now put $z = 0$ in this and, writing $z$ for $h$ again and setting $\varphi(0) = b$, get
\Weq{}{8}{\varphi(z) = az + b.}

Thus the group $P$ consists entirely of linear permutations, and our theorem is proved.

We add the observation, which follows at once from a look at the formulas, that the \emph{cyclic group is a normal divisor of every linear group that contains it at all}.

If we apply the theorem we have proved to the group of a metacyclic equation, we get Galois's theorem:

II. \emph{The group of a metacyclic equation of prime degree is linear.}

For if we go back to the chain of groups \Go{\Here-e-1-180-1}{(1)}, we have seen that $P_{\mu - 1}$ is the cyclic group. If $P_{\mu - 1}$ is not identical with $P$, then $P_{\mu - 1}$ is a normal divisor of $P_{\mu - 2}$, and so $P_{\mu - 2}$ is linear. In turn, $P_{\mu - 2}$ is a normal divisor of $P_{\mu - 3}$, so $P_{\mu - 3}$ is linear as well, and so on until we reach the conclusion that $P$ itself must be linear. At the same time it follows that $P_{\mu - 1}$ is a normal divisor of all the preceding groups, and thus of $P$ itself.

The converse also holds:

III. \emph{Every irreducible equation of prime degree whose group is linear is metacyclic.}

To prove it, it is enough to show that every transitive linear group $L$ has a normal divisor $L'$ whose index
\NFolio{1}{616}is a prime and which, if it is not the identity group, is itself a transitive linear group.

But this is clear at once from the representation of the substitutions of the group $L$ by formula \Go{\Here-e-1-180-5}{(5)}.

If $e=1$ in that formula, then $L$ is the cyclic group of order $n$ with the normal divisor 1. But if $e>1$, let $p$ be a prime dividing $e$ and let $e=pe'$. The linear group $L'$ of order $ne'$, which consists of the substitutions
\[\lambda' = (z, a_0^{ph} z + b), \quad
\begin{aligned}
h &= 0, 1, 2 \ldots e'-1\\
b &= 0, 1, 2 \ldots n-1,
\end{aligned}\]
is certainly a divisor of $L$ of index $p$. But it is also normal, as we can easily see from composition rule \Go{\Here-e-1-180-4}{(4)}.

Thus for equations of prime degree the concepts of transitive linear groups and metacyclic groups coincide completely, so we can also use the two expressions synonymously in what follows.

If we want to pass from a group $P$ to a conjugate group $P' = \pi^{-1}P\pi$, we do so by carrying out the interchange $\pi$ in the cycles of all the permutations of $P$. Thus $P'$ will agree with $P$ except for the notation for the roots, and so, if $P$ is linear, it too is to be called linear, even if the roots have to be renumbered to give a representation by linear substitutions.

For ease of application, note too that we can derive the \emph{full linear group} by repeating and composing the two substitutions
\Weq{e-1-180-9}{9}{s = (z, z+1), \quad t = (z, gz),}
and in the same way any divisor $L$ of the full linear group from
\Weq{e-1-180-10}{10}{s = (z, z+1), \quad t^{\alpha_0} = (z, a_0 z).}
We therefore call the two substitutions \Go{\Here-e-1-180-9}{(9)} or \Go{\Here-e-1-180-10}{(10)} the \emph{generating substitutions of these groups}.

If we set $a_0 = g^2$, we get a frequently occurring linear group $(z, az+b)$, in which $a$ runs only through the quadratic residues of $n$, and which Kronecker called the \emph{semi-metacyclic group}.

This representation by the generating substitutions makes it easy to draw a conclusion about the relation of the metacyclic
\NFolio{1}{617}groups to the symmetric and alternating groups.

The permutation arising from $s$ consists of a single cycle with an odd number of terms, $(0, 1, 2 \ldots n-1)$, and therefore belongs to the alternating group. The substitution $t$ leaves the index 0 unchanged and again gives a single cycle for the remaining digits. For $t$ takes 1 to $g$, $g$ to $g^2$, $g^2$ to $g^3$, and so on, and since the powers $1, g, g^2 \ldots g^{n-2}$ agree with the digits $1, 2 \ldots n-1$ apart from their order, $t$ corresponds to the cycle $(1, g, g^2 \ldots g^{n-2})$, which has an even number of terms and therefore belongs to the permutations of the second kind, so it is not contained in the alternating group. By contrast, $t^2$ is contained in it. This gives the result:

IV. \emph{The full metacyclic group is not a divisor of the alternating group. The greatest common divisor of the two groups is the semi-metacyclic group.}

Every transitive divisor of the metacyclic group is itself metacyclic.

The condition for metacyclic equations can be given in various forms that follow from what we have seen so far.

The full linear group is contained in the symmetric group as a divisor of index $\nu = 1\cdot 2\cdot 3 \ldots (n-2)$. A function $y$ of the $n$ variables $x_0, x_1 \ldots x_{n-1}$ belonging to the full linear group, which we can call a \emph{metacyclic function}, therefore satisfies a resolvent $F(y)=0$ of degree $\nu$, whose coefficients are symmetric functions of the $x$.

If we now substitute the roots of a metacyclic equation $f(x)=0$ for $x$, then $y$ becomes rational.

Conversely, if the function $y$ becomes rational when we substitute the roots of an irreducible equation $f(x)=0$ for the $x$, while $F'(y)$ remains different from zero, then $f(x)$ is metacyclic; for then the group of $f(x)=0$ is certainly a divisor of the full metacyclic group, and so, since $f(x)$ is irreducible, it is itself metacyclic. But it is enough for the algebraic solvability of $f(x)=0$ if the resolvent $F(y)=0$ simply has a rational root that is
\NFolio{1}{618}not a repeated root. For the different roots of this resolvent belong to conjugate groups, and so if one of these roots is rational, one of the conjugate groups is metacyclic. Thus we have the theorem:

V. \emph{The necessary and sufficient condition for the equation $f(x)=0$ to be solvable by radicals is that the $\nu^{\text{th}}$-degree resolvent $F(y)=0$, which we have arranged by a suitable choice of the function $y$ to have no repeated roots, have a rational root.}

We can derive another form of this condition as follows.

Of the permutations of a linear group, only the identity leaves any two digits unchanged. For if $(z, az+b)$ leaves two digits unchanged, then the congruence $az+b \equiv z \pmod{n}$ must have two distinct solutions. But this is possible only when $a \equiv 1$, $b \equiv 0 \pmod{n}$.

So if the group $P$ of $f(x)$ is metacyclic, adjoining any two roots reduces it to the identity group, and consequently all the roots can be expressed rationally in terms of any two of them. Thus:

VI. \emph{If an irreducible equation of prime degree is metacyclic, all its roots can be expressed rationally in terms of any two of them.}

But the converse of this theorem also holds, and we can prove it simply as follows.

Suppose an irreducible equation of prime degree $n$ has the property that all its roots can be expressed rationally in terms of any two of them. If, say, $x_\nu = \psi(x_0, x_1)$ is such an expression, then we can apply all the permutations of the group $P$ of our equation to this relation. So if one of these permutations leaves $x_0$ and $x_1$ unchanged, it leaves all the $x_\nu$ unchanged too; that is, it is the identity permutation. \emph{Thus $P$ contains no permutation other than the identity that leaves two digits unchanged.}

Now if one of the permutations $\pi = cc_1 \ldots$ in $P$ contains two or more different cycles $c, c_1 \ldots$ and $c$ has order $h$, while $c_1$ is of a higher order, then $\pi^h=c_1^h\ldots$\Sic{1x147}, and $\pi^h$ leaves
\NFolio{1}{619}the digits of $c$ unchanged, yet is not the identity substitution, because $c_1^h$ does not leave all the digits unchanged. But this is impossible if $h>1$. So either $\pi$ must leave one digit unchanged, or it must consist of cycles of equal order. But since $n$ is prime, in the latter case $\pi$ can only form a single cycle of the $n^{\text{th}}$ order.

So apart from the identity, $P$ contains only cyclic permutations of the $n^{\text{th}}$ order, which we shall denote by $\gamma$, and permutations $\varkappa$ that leave one digit unchanged and otherwise consist of cycles of equal order.

We shall denote each of the permutations $\varkappa$ that leave the digit 0 unchanged by $\varkappa_0$. Likewise $\varkappa_1,\Br  \varkappa_2 \ldots \varkappa_{n-1}$ denote the permutations $\varkappa$ that leave the digits 1, 2 \ldots{} $n-1$ unchanged, respectively. Since $P$ is transitive, there must be equally many $\varkappa_0$, $\varkappa_1$, $\varkappa_2$, and so on.

For if $\pi$ is a permutation that takes 0 to 1, then every $\pi^{-1}\varkappa_0\pi$ is a $\varkappa_1$, and conversely every $\pi\varkappa_1\pi^{-1}$ is a $\varkappa_0$, and similarly for the other digits. So if $\mu$ is the number of $\varkappa_0$, $\nu$ the number of $\gamma$, and $m$ the order of $P$, then, since we still have to count the identity permutation,
\Weq{e-1-180-11}{11}{m = \mu n + \nu + 1.}

Now the $\varkappa_0$, together with the identity permutation, form a group $Q$ of order $\mu+1$ and a divisor of $P$, namely, the set of all permutations of $P$ that leave 0 unchanged. Thus if $\pi_1, \pi_2 \ldots \pi_{n-1}$ are permutations in $P$ that take 0 to $1, 2 \ldots n-1$, then $Q\pi_1$ is the set of all permutations of $P$ that take 0 to 1, and so on.

\noindent Thus we get the decomposition of $P$ into the cosets
\[P = Q + Q\pi_1 + Q\pi_2 + \cdots + Q\pi_{n-1},\]
from which it follows that
\Weq{e-1-180-12}{12}{m = n(\mu+1),}
and so from \Go{\Here-e-1-180-11}{(11)} and \Go{\Here-e-1-180-12}{(12)}, $\nu = n-1$.

So there are $n-1$ and no more cyclic permutations of the $n^{\text{th}}$ order in $P$, and consequently these, together with the identity, again form a cyclic group
\[C = 1, \gamma, \gamma^2 \ldots \gamma^{n-1},\]
since along with $\gamma$ all powers of $\gamma$ occur in $P$.

Now if $\gamma$ is a cyclic permutation of the $n^{\text{th}}$ order, then every $\pi^{-1}\gamma^h\pi$ is also cyclic and so, if $\pi$ belongs to $P$
\NFolio{1}{620}, it must also be contained in $C$. Thus $C$ is a normal divisor of $P$, and consequently by theorem I the group $P$ must be linear.

VII. \emph{An irreducible equation of prime degree in which all the roots can be expressed rationally in terms of any two of them is metacyclic.}

From these theorems we infer a remarkable property of metacyclic equations when the domain of rationality is real, first noticed by Kronecker\footnote{Ueber algebraisch auflösbare Gleichungen. Monatsbericht der Berliner Akademie, April 14, 1856.}. If two roots of such an equation are real, it follows from VI that all its roots are real. But such an equation, being of odd degree, must always have a real root. So it follows:

VIII. \emph{An irreducible metacyclic equation of odd prime degree with real coefficients has either all its roots real or only one.}

If all the roots are real, then the discriminant, as a product of squares $(x_h - x_k)^2$ of real quantities alone, is positive. If only one root is real, then each complex factor $(x_h - x_k)^2$ of the discriminant has a conjugate factor, and their product is positive. Only when $x_h$ and $x_k$ are conjugate imaginary, and so $x_h - x_k$ is purely imaginary, is $(x_h - x_k)^2$ negative, so the discriminant gets a factor $-1$ for each pair of conjugate imaginary roots. The sign of the discriminant is therefore $(-1)^{\frac{n-1}{2}}$. It follows that:

IX. \emph{If $n \equiv 1 \pmod{4}$, the discriminant is always positive, but if $n \equiv 3 \pmod{4}$, the sign of the discriminant decides which of the two cases in theorem VIII occurs.}

\NextFolio{1}{621}\WSec{1}{181}{Application to metacyclic equations of degree $5$.}{Application to metacyclic equations of degree 5.}
We make one more application of the general theorems, to equations of the $5^{\text{th}}$ degree. If $n = 5$, the cyclic group has $5$ permutations, the semi-metacyclic group $10$, and the full metacyclic group $20$. For a general equation of the $5^{\text{th}}$ degree, a metacyclic function satisfies a resolvent of the $6^{\text{th}}$ degree, and if this equation of the $6^{\text{th}}$ degree has a rational root, the given equation of the $5^{\text{th}}$ degree is metacyclic. The semi-metacyclic functions, that is, the functions that admit the permutations of the semi-metacyclic group, satisfy a resolvent of the $12^{\text{th}}$ degree, which, however, splits into two factors of the $6^{\text{th}}$ degree after we adjoin the square root of the discriminant.

If we apply the generating substitutions for the modulus $5$
\[s = (z, z+1),\quad t = (z, 2z),\quad t^2 = (z, 4z)\]
to the digits $0, 1, 2, 3, 4$, we get the permutations
\Weq{}{1}{\begin{array}{lccccc}
 & 0, & 1, & 2, & 3, & 4\\
(s) & 1, & 2, & 3, & 4, & 0\\
(t) & 0, & 2, & 4, & 1, & 3\\
(t^2) & 0, & 4, & 3, & 2, & 1.
\end{array}}

If we apply the substitutions $s, t^2, t$ to the pairs of digits $(0,1), (1,2), (2,3), (3,4), (4,0)$, we get
\Weq{}{2}{\begin{array}{lccccc}
 & (0,1), & (1,2), & (2,3), & (3,4), & (4,0)\\
(s) & (1,2), & (2,3), & (3,4), & (4,0), & (0,1)\\
(t^2) & (0,4), & (4,3), & (3,2), & (2,1), & (1,0);
\end{array}}
thus these pairs, taken as a whole, are left unchanged by $s$ and by $t^2$, and hence by the semi-metacyclic group, and a symmetric function of the corresponding pairs of roots is semi-metacyclic. The substitution $t$ produces the interchanges
\Weq{e-1-181-3}{3}{\begin{array}{lccccc}
 & (0,1), & (1,2), & (2,3), & (3,4), & (4,0)\\
(t) & (0,2), & (2,4), & (4,1), & (1,3), & (3,0),
\end{array}}
\NFolio{1}{622}so it takes the five pairs into five others; and since there are only ten pairs of five things, all the pairs occur in the two rows of \Go{\Here-e-1-181-3}{(3)}.

We can now form semi-metacyclic functions in a great many ways. The simplest is
\Weq{}{4}{u = x_0x_1 + x_1x_2 + x_2x_3 + x_3x_4 + x_4x_0,}
which $t$ takes into
\Weq{}{5}{u' = x_0x_2 + x_2x_4 + x_4x_1 + x_1x_3 + x_3x_0,}
and $u'$ is itself one of the semi-metacyclic functions.

If
\Weq{e-1-181-6}{6}{f(x) = x^5 - ax^4 + bx^3 - cx^2 + dx - e = 0}
is the equation whose roots are $x_0, x_1, x_2, x_3, x_4$, then
\Weq{e-1-181-7}{7}{u + u' = b.}

The function
\Weq{e-1-181-8}{8}{y = u - u'}
is likewise semi-metacyclic, but the square $y^2$ is fully metacyclic and is therefore a root of a resolvent of the $6^{\text{th}}$ degree, as Lagrange already found.

If $\sqrt{\Delta}$ is the product of the ten differences of roots $(x_0 - x_1)$, $(x_0 - x_2) \dots$, so that $\Delta$ is the discriminant of $f(x)$, then
\Weq{}{9}{Y = \dfrac{u - u'}{\sqrt{\Delta}}}
is also fully metacyclic and is a root of an equation of the $6^{\text{th}}$ degree\footnote{Jacobi, ``observatiunculae ad theoriam aequationum pertinentes'', Crelle's Journ. vol.~13. Jacobi's Werke, vol.~3. Cayley, philos. transactions 1861, Collected math. papers, Vol.~IV, p.~309.}.

To form the functions conjugate to $u$, we denote the full metacyclic group by $M$, the semi-metacyclic group by $N$, and the alternating group by $A$, and decompose $A$ into the cosets:
\Weq{}{10}{\begin{aligned}A &= N + N(1,2)(3,4) + Nt(0,1) + Nt(0,2)\\ &+ Nt(0,3) + Nt(0,4).\end{aligned}}

These cosets are indeed all distinct. For if, for example, $N = N(1,2)(3,4)$, then $(1,2)(3,4)$ would have to occur in $N$, and hence
\[(1,2)(3,4)t = (1,2)(3,4)(1,2,4,3) = (1,4)\]
in $M$. This is not possible, because no permutation occurs in $M$ that leaves two digits unchanged; and in
\NFolio{1}{623}a similar way we can show that no two other cosets are equal.

We thus get the values conjugate to $u$ within $A$ by applying the permutations
\[(1,\,2)(3,\,4), \quad t(0,1) = (0,1,2,4,3), \quad t(0,2) = (0,2,4,3,1)\]
\[\Tight t(0,3) = (0,3,1,2,4), \quad t(0,4) = (0,4,3,1,2):\]
\Weq{e-1-181-11}{11}{\Tight \begin{aligned}
u_1 &= x_0x_1 + x_1x_2 + x_2x_3 + x_3x_4 + x_4x_0, \\
u_2 &= x_0x_2 + x_2x_1 + x_1x_4 + x_4x_3 + x_3x_0, \\
u_3 &= x_1x_2 + x_2x_4 + x_4x_0 + x_0x_3 + x_3x_1, \\
u_4 &= x_2x_0 + x_0x_4 + x_4x_1 + x_1x_3 + x_3x_2, \\
u_5 &= x_3x_2 + x_2x_4 + x_4x_1 + x_1x_0 + x_0x_3, \\
u_6 &= x_4x_2 + x_2x_0 + x_0x_1 + x_1x_3 + x_3x_4.
\end{aligned}}
We find the corresponding $u_1', u_2', u_3', u_4', u_5', u_6'$ by applying the permutation $t$ to $u_1$ and then treating $u_1'$ just as we did $u_1$ a moment ago, or simply by combining the pairs missing in each $u$ to form the corresponding $u'$, so that condition \Go{\Here-e-1-181-7}{(7)} is satisfied for all these $u$:
\Weq{e-1-181-12}{12}{\begin{aligned}
u_1' &= x_0x_2 + x_0x_3 + x_1x_3 + x_1x_4 + x_2x_4, \\
u_2' &= x_0x_1 + x_0x_4 + x_1x_3 + x_2x_3 + x_2x_4, \\
u_3' &= x_0x_1 + x_0x_2 + x_2x_3 + x_3x_4 + x_1x_4, \\
u_4' &= x_0x_1 + x_0x_3 + x_1x_2 + x_2x_4 + x_3x_4, \\
u_5' &= x_0x_2 + x_0x_4 + x_1x_2 + x_1x_3 + x_3x_4, \\
u_6' &= x_0x_3 + x_0x_4 + x_1x_2 + x_1x_4 + x_2x_3.
\end{aligned}}

The six quantities \Go{\Here-e-1-181-8}{(8)}, $y_1, y_2, y_3, y_4, y_5, y_6$, are the roots of an equation of the $6^{\text{th}}$ degree whose coefficients depend rationally on $a, b, c, d, e$ and $\sqrt{\Delta}$. Since all the $y$ change sign when $\sqrt{\Delta}$ changes sign, this equation has the form
\Weq{}{12}{y^6 + a_2y^4 + a_4y^2 + a_6 - \sqrt{\Delta}(a_1y^5 + a_3y^3 + a_5y) = 0,}
where the $a$ are rational functions of the coefficients of $f(x)$. But they must also be integral functions of these coefficients. For $a_2,\Br  a_4,\Br  a_6,\Br  a_1\sqrt{\Delta},\Br  a_3\sqrt{\Delta},\Br  a_5\sqrt{\Delta}$\Sic{1x148} are integral functions of the $x$, which here, of course, can be taken as independent variables; so the last three must be divisible by the product of differences $\sqrt{\Delta}$, and then $a_2, a_4, a_6, a_1, a_3, a_5$ must turn out to be integral symmetric functions of the $x$. If we work out the degrees in the $x$, we find, since the $y$ are of the second degree,
\[\Folio{1}{624}\begin{array}{lcccccc}
 & a_1\sqrt{\Delta}, & a_2, & a_3\sqrt{\Delta}, & a_4, & a_5\sqrt{\Delta}, & a_6\\
\text{the degrees} & 2 & 4 & 6 & 8 & 10 & 12.
\end{array}\]
But $\sqrt{\Delta}$ is of the $10^{\text{th}}$ degree in the $x$, so we must have $a_1=0$, $a_3=0$, and $a_5$ must be a number.

We can calculate the coefficients $a_2$, $a_4$, $a_5$, $a_6$ by actually forming the expressions according to the rules for expressing symmetric functions, as Cayley did. But the calculation and the formulas are very lengthy.

We shall be content here to form the resolvent for a special case. The value we find for the number $a_5$ will, of course, hold in general.

Let the equation of the $5^{\text{th}}$ degree have the Bring-Jerrard form\footnote{Runge, Acta mathematica, vol.~7.}
\Weq{e-1-181-13}{13}{x^5+\alpha x+\beta=0.}
Then $a_2$, $a_4$, $a_6$ are integral rational functions of $\alpha$ and $\beta$. Of the coefficients of the general equation \Go{\Here-e-1-181-6}{(6)}, $d$ is of the $4^{\text{th}}$ and $e$ of the $5^{\text{th}}$ order in the $x$. It follows that the coefficient $e$ can occur in $a_2$, $a_4$, $a_6$ only multiplied by one of the coefficients $a$, $b$, $c$, so that when $a$, $b$, $c$ are set equal to zero, $e$ must drop out of these expressions. For equation \Go{\Here-e-1-181-13}{(13)}, then, $a_2$, $a_4$, $a_6$ cannot depend on $\beta$; and taking the degree into account, we get, with $m$, $m_1$, $m_2$, $m_3$ denoting numbers,
\Weq{}{14}{a_2=m_1\alpha,\quad a_4=m_2\alpha^2,\quad a_6=m_3\alpha^3,\quad a_5=m.}

We can determine the numbers $m$, $m_1$, $m_2$, $m_3$ from a special assumption. If we set $\beta=0$, we have
\Weq{e-1-181-15}{15}{\begin{aligned}
x_0&=0,\quad x_1=\sqrt[4]{-\alpha},\quad x_2=i\sqrt[4]{-\alpha},\\
&\hphantom{{}=0,\quad{}} x_3=-\sqrt[4]{-\alpha},\quad x_4=-i\sqrt[4]{-\alpha},
\end{aligned}}
and from this we get
\Weq{e-1-181-16}{16}{\begin{aligned}
\sqrt{\Delta} &= (x_0-x_1)(x_0-x_2)(x_0-x_3)(x_0-x_4)(x_1-x_2)\\
&\quad (x_1-x_3)(x_1-x_4)(x_2-x_3)(x_2-x_4)(x_3-x_4)\\
&= 16i\sqrt{-\alpha}^5 = -16\sqrt{\alpha}^5\\
\Delta &= 256\alpha^5.
\end{aligned}}

\NFolio{1}{625}Since $b=0$ here, \Go{\Here-e-1-181-7}{(7)} and \Go{\Here-e-1-181-8}{(8)} give $y=2u$, and from \Go{\Here-e-1-181-11}{(11)} and \Go{\Here-e-1-181-15}{(15)} we get the values of the $y$:
\[\begin{aligned}
y_1&=y_2=y_3=y_6=-2\sqrt{\alpha}\\
y_4&=(4-2i)\sqrt{\alpha},\quad y_5=(4+2i)\sqrt{\alpha}.
\end{aligned}\]

We thus get, for $\beta=0$, the following identity in $y$:
\Weq{e-1-181-17}{17}{\begin{aligned}
&y^6+a_2y^4+a_4y^2+a_6-a_5\sqrt{\Delta}\,y\\
&=(y+2\sqrt{\alpha})^4(y^2-8y\sqrt{\alpha}+20\alpha)\\
&=y^6-20\alpha y^4+240\alpha^2y^2+512\sqrt{\alpha}^5y+320\alpha^3.
\end{aligned}}

From this, however, we find the general resolvent for equation \Go{\Here-e-1-181-13}{(13)} by putting $\sqrt{\Delta}$ in place of $-16\sqrt{\alpha}^5$ according to \Go{\Here-e-1-181-16}{(16)}, so that
\Weq{}{18}{y^6-20\alpha y^4+240\alpha^2y^2-32\sqrt{\Delta}\,y+320\alpha^3=0.}

The discriminant $\Delta$ is given here, as follows from formula \Go{\Here-e-1-74-3}{(3) in \S~74}, by the expression
\Weq{e-1-181-19}{19}{\Delta=5^5\beta^4+2^8\alpha^5.}

The equation for $u$ is simpler still, namely
\Weq{e-1-181-20}{20}{u^6-5\alpha u^4+15\alpha^2u^2-\sqrt{\Delta}\,u+5\alpha^3=0,}
and if we set $u^2=v$, we get the rational equation of the $6^{\text{th}}$ degree for $v$
\Weq{e-1-181-21}{21}{(v^3-5\alpha v^2+15\alpha^2v+5\alpha^3)^2=\Delta v.}

We get another form of this equation from \Go{\Here-e-1-181-17}{(17)} by multiplying the second of the three expressions by the one we get from it when we change $\sqrt{\alpha}$ to $-\sqrt{\alpha}$. This gives
\[(v-\alpha)^4(v^2-6\alpha v+25\alpha^2)=0,
\Sic{1x149}\]
and \Go{\Here-e-1-181-21}{(21)} must reduce to this when we set $\beta=0$. But since the part of \Go{\Here-e-1-181-21}{(21)} that depends on $\beta$ is determined by \Go{\Here-e-1-181-19}{(19)}, we get the desired form of the resolvent:
\Weq{e-1-181-22}{22}{(v-\alpha)^4(v^2-6\alpha v+25\alpha^2)=5^5\beta^4v.}

We can still ask whether the function $v$ introduced here is always genuinely metacyclic, or whether it might remain unchanged under other permutations as well for particular equations.

If this were to happen, equation \Go{\Here-e-1-181-21}{(21)} or \Go{\Here-e-1-181-22}{(22)} would have to have equal roots, or \Go{\Here-e-1-181-20}{(20)} would have to have roots that were equal or negatives of each other.

\NFolio{1}{626}The value $u=0$ or $v=0$ occurs only when $\alpha=0$. Then \Go{\Here-e-1-181-13}{(13)} is indeed the familiar metacyclic equation $x^5+\beta=0$; so we now leave this case aside. Equation \Go{\Here-e-1-181-20}{(20)} can have two roots that are negatives of each other only when $\Delta=0$, that is, when equation \Go{\Here-e-1-181-13}{(13)} has equal roots. This too must be ruled out, since we have assumed \Go{\Here-e-1-181-13}{(13)} to be irreducible.

The only question left, then, is whether \Go{\Here-e-1-181-20}{(20)} can have equal roots. In that case the differentiated equation
\[6u^5-20\alpha u^3+30\alpha^2u-\sqrt{\Delta}=0\]
would have to be satisfied along with \Go{\Here-e-1-181-20}{(20)}, and if we eliminate $\sqrt{\Delta}$ between this equation and \Go{\Here-e-1-181-20}{(20)}, we get
\[5u^6-15\alpha u^4+15\alpha^2u^2-5\alpha^3=5(u^2-\alpha)^3=0.\]

So we would have to have $v=\alpha$ and hence, by \Go{\Here-e-1-181-22}{(22)}, $\beta=0$. But then the equation of the $5^{\text{th}}$ degree would again be reducible, since it has the factor $x$.

Thus, to test a given equation of the form \Go{\Here-e-1-181-13}{(13)} for solvability, we must first establish its irreducibility and then see whether \Go{\Here-e-1-181-21}{(21)} or \Go{\Here-e-1-181-22}{(22)} has a rational root.

If $\alpha$ and $\beta$ are integers, then a rational $v$ must also be an integer and is to be sought among the factors of $25\alpha^6$.

If, for example, $\alpha=5$, $\beta=5t$, and $t$ is an integer not divisible by 5, then $x^5+\alpha x+\beta$ is irreducible by \Go{\Here-s-1-178}{\S~178}, 3. For $v$ we must try powers of 5 with a positive or negative sign, but no such number can satisfy \Go{\Here-e-1-181-22}{(22)}, because the power of 5 on the left is not high enough.

\emph{So no equation of the form} $x^5+5x+5t=0$ \emph{is metacyclic}.

If we want to find metacyclic equations, we set in \Go{\Here-e-1-181-22}{(22)}
\[\beta=\alpha\mu,\quad v=\alpha\lambda,\]
which gives
\Weq{e-1-181-23}{23}{\begin{aligned}
\alpha&=\dfrac{5^5\mu^4\lambda}{(\lambda-1)^4(\lambda^2-6\lambda+25)}\\
\beta&=\dfrac{5^5\mu^5\lambda}{(\lambda-1)^4(\lambda^2-6\lambda+25)}.
\end{aligned}\Sic{1x150}}
\NFolio{1}{627}If we now put rational quantities in place of $\lambda$ and $\mu$ here (from any domain of rationality, even, for example, from the field of rational functions of $\lambda$ and $\mu$), then the equation of the $5^{\text{th}}$ degree
\Weq{e-1-181-24}{24}{x^5+\alpha x+\beta=0}
is algebraically solvable, since even the case in which this equation becomes reducible leads to algebraically solvable equations.

Conversely, we can say that no irreducible equation of the $5^{\text{th}}$ degree of the form \Go{\Here-e-1-181-24}{(24)} is algebraically solvable unless the coefficients $\alpha$, $\beta$ can be written in the form \Go{\Here-e-1-181-23}{(23)}.

If, for example, we set $\lambda=-1$, $\mu=1$, we get $512\alpha=-5^5$, $512\beta=-5^5$\Sic{1x151}. Equation \Go{\Here-e-1-181-24}{(24)} takes a simpler form if we introduce a new unknown $\xi$ in place of $x$ by the equation $x\xi=5$. We thus get the equation
\[\xi^5+5\xi^4-512=0
\Sic{1x152}\]
as an example of an \emph{algebraically solvable} equation that is, moreover, \emph{irreducible}.\Sic{1x153}

\WSec{1}{182}{The group of the resolvent.}{The group of the resolvent.}
The theorems we derived in the preceding section allow us to draw a remarkable conclusion about equations of the $6^{\text{th}}$ degree.

We again take the $x_0$, $x_1$, $x_2$, $x_3$, $x_4$ of the preceding section as independent variables. Then the six quantities
\Weq{}{1}{\begin{aligned}
v_1&=(u_1-u_1')^2, & v_2&=(u_2-u_2')^2, & v_3&=(u_3-u_3')^2\\
v_4&=(u_4-u_4')^2, & v_5&=(u_5-u_5')^2, & v_6&=(u_6-u_6')^2
\end{aligned}}
are the roots of an equation of the $6^{\text{th}}$ degree, $F(v)=0$, whose coefficients can be expressed rationally in terms of the symmetric fundamental functions $a$, $b$, $c$, $d$, $e$ of the $x$, and which is irreducible in the field of rational functions of these quantities. This equation is a resolvent of the equation of the $5^{\text{th}}$ degree, $f(x)=0$, whose roots are the $x$.

If $M$ is the full metacyclic group of the $x$, then the groups $\pi^{-1}M\pi$ conjugate to $M$ have no common
\NFolio{1}{628}divisor other than the identity permutation. For any common divisor of all these groups would have to be a normal divisor of the symmetric group and hence of the alternating group as well; but since it cannot be the alternating group itself, it must reduce to the identity group by \Go{\Here-s-1-177}{\S~177}.

The resolvent $F(v) = 0$ is therefore, in the terminology introduced in \Go{\Here-s-1-156}{\S~156}, a \emph{total resolvent} of $f(x) = 0$, and its group must have the same order as the group of $f(x) = 0$, whose order is $1\cdot 2\cdot 3\cdot 4\cdot 5 = 120$. Since $F(v)$\Sic{1x154} is also irreducible, the permutation group on the indices of the six quantities $v$ is transitive. It is of order 120, while the order of the symmetric group of permutations of six digits is $6\cdot 120$. This gives us the theorem:

\emph{The symmetric permutation group on six digits has a transitive divisor of index 6.}

To find this remarkable group, which we shall call $C$, we need only examine the effect of all 120 permutations of the $x$ on the $v$ or on the quantities \Go{\Here-e-1-181-11}{(11) of the preceding section}.

We saw earlier (\Go{\Here-s-1-153}{\S~153}, 2) that the transpositions $(0, 1)$, $(0, 2)$, $(0, 3)$, $(0, 4)$ generate the whole symmetric group of permutations of five digits by repeated composition. It is therefore enough to find the effect of these four transpositions on the indices of the $v$. Applying the transposition $(0, 1)$ takes each expression in \Go{\Here-e-1-181-11}{(11), \S~181}, into one of the expressions in \Go{\Here-e-1-181-12}{(12)}, and conversely; and if we work out this change for the four transpositions just named, we get the following four generating permutations $\pi_1, \pi_2, \pi_3, \pi_4$ of the group $C$:
\[\begin{aligned}
(0, 1)&: \quad \pi_1 = (1, 3) (2, 5) (4, 6) \\
(0, 2)&: \quad \pi_2 = (1, 4) (2, 3) (5, 6) \\
(0, 3)&: \quad \pi_3 = (1, 5) (2, 6) (3, 4) \\
(0, 4)&: \quad \pi_4 = (1, 6) (2, 4) (3, 5),
\end{aligned}\]
where the transpositions $(1, 3) \ldots$ appearing in the $\pi$ refer to the indices of the $u$ or the $v$.

Among the 120 permutations of the group $C$ are, in particular,
\[\Folio{1}{629}\begin{aligned}
\pi_1 \pi_2 &= (1, 2, 6) (3, 4, 5) \\
\pi_1 \pi_2 \pi_3 &= (1, 6, 5, 4) \\
\pi_1 \pi_2 \pi_3 \pi_4 &= (2, 4, 6, 3, 5) \\
(\pi_1 \pi_2 \pi_3 \pi_4)^3 &= (2, 3, 4, 5, 6).
\end{aligned}\]

It is now easy to form a function of the six quantities $v$ belonging to the group $C$.

A function such as
\[v_1 v_3 + v_2 v_4 + v_5 v_6\]
is left unchanged by $\pi_1$ and by $\pi_1 \pi_2$; but if we apply the powers of the cyclic permutation $(2, 3, 4, 5, 6)$ to it, we get five functions, which we shall denote as follows:
\Weq{e-1-182-2}{2}{\begin{aligned}
w_0 &= v_1 v_2 + v_4 v_5 + v_3 v_6 \\
w_1 &= v_1 v_4 + v_2 v_6 + v_3 v_5 \\
w_2 &= v_1 v_6 + v_2 v_5 + v_3 v_4 \\
w_3 &= v_1 v_3 + v_2 v_4 + v_5 v_6 \\
w_4 &= v_1 v_5 + v_2 v_3 + v_4 v_6.
\end{aligned}}

If we apply the permutations $\pi_1, \pi_2, \pi_3, \pi_4$ to the functions \Go{\Here-e-1-182-2}{(2)}, these functions are merely permuted among themselves, as follows:
\[\pi_1 = (w_0, w_1), \quad \pi_2 = (w_0, w_2), \quad \pi_3 = (w_0, w_3), \quad \pi_4 = (w_0, w_4);\]
that is, the $\pi_1, \pi_2, \pi_3, \pi_4$ correspond to the transpositions $(0, 1)$, $(0, 2)$, $(0, 3)$, $(0, 4)$ on the indices of the $w$, so by \Go{\Here-s-1-153}{\S~153}, 2, the symmetric group on the indices of the $w$ corresponds to the whole group $C$. A symmetric function of the five quantities $w$ is therefore a function belonging to $C$ provided it is not also a symmetric function of the $v$, as the sum of the $w$ is.

We can take, for example, the sum of the squares for this purpose,
\[W = w_0^2 + w_1^2 + w_2^2 + w_3^2 + w_4^2,\]
or a function
\[(\lambda - w_0) (\lambda - w_1) (\lambda - w_2) (\lambda - w_3) (\lambda - w_4)\]
for any rational $\lambda$.

Such a quantity $W$ is the root of an irreducible equation of the $6^{\text{th}}$ degree whose coefficients are symmetric functions of the six quantities $v$.

\UnitStart{c-1-18}{1}{Chapter 18. Roots of metacyclic equations.}{Volume I, Chapter 18}
\NextFolio{1}{630}\ChapterHead{Eighteenth Chapter.}{Roots of metacyclic equations.}
\WSec{1}{183}{Statement of the problem. Lemma.}{Statement of the problem. Lemma.}
In the preceding chapter we found general criteria for deciding whether a given equation of prime degree is metacyclic or not. But this is still far from exhausting the subject. In the form in which Abel posed the problem, the task, rather, is to give a procedure for finding all metacyclic equations. It was in this form that Kronecker took up the problem, on which Abel had left only brief indications without proofs, and solved it completely by finding first not the equations themselves but their roots\footnote{Abel, Sur la résolution algébrique des équations (Oeuvres complètes, ed. Sylow, tome II, p.~217), letter to Crelle of March 14, 1826 (Oeuvres tome II, p.~266). --- Kronecker, Ueber die algebraisch auflösbaren Gleichungen. Monatsberichte der Berl. Akademie 1853, 1856. --- H. Weber, Ueber algebraisch auflösbare Gleichungen von Primzahlgrad. Sitzungsberichte der Gesellschaft zur Beförderung der Naturwissenschaften zu Marburg 1892. The account that follows has been simplified from the one given there and corrected at one point.}. Thus for each prime $n$ Kronecker gave an expression derived from a given field $\Omega$ by repeatedly extracting roots, with the twofold
\NFolio{1}{631}property that it includes every root of an irreducible metacyclic equation of the $n^{\text{th}}$ degree in $\Omega$, and that, conversely, every such expression satisfies an irreducible equation of the $n^{\text{th}}$ degree in $\Omega$.

The resolvents of Lagrange give us the basis for this investigation.

Let $n$ now be a prime, let $x_0, x_1, x_2 \ldots x_{n-1}$ be a system of independent variables, and choose the notation so that $x_n = x_0$, $x_{n+1} = x_1 \ldots$. Finally, let $\varepsilon$ be an $n^{\text{th}}$ root of unity. We then set
\Weq{}{1}{(\varepsilon, x) = x_0 + \varepsilon x_1 + \varepsilon^2 x_2 + \cdots + \varepsilon^{n-1} x_{n-1} = \sum\limits_{0,\,n-1}^{h} \varepsilon^h x_h.}

We have already met these expressions in the fourteenth chapter under the name of the \emph{resolvents of Lagrange}, and there (\Go{\Here-s-1-164}{\S~164}) we examined how they behave under \emph{cyclic permutations}.

What we have to determine now is the effect on these functions of linear permutations of the kind considered in \Go{\Here-s-1-180}{\S~180}.

We begin with a lemma that we really need only repeat from earlier on. The \emph{imaginary} $n^{\text{th}}$ roots of unity $\varepsilon$ are the roots of an equation $X = 0$ if we set
\Weq{}{2}{X = \xi^{n-1} + \xi^{n-2} + \cdots + \xi + 1}
and let $\xi$ denote a variable.

The function $X$ is irreducible in the field $R$ of rational numbers, as we saw earlier (\Go{\Here-s-1-134}{\S~134}).

If we take as our starting point any field $\Omega$ in which $X$ is irreducible, and derive from it the field $\Omega(\varepsilon)$ consisting of all rational functions of $\varepsilon$ with coefficients in $\Omega$, then by \Go{\Here-s-1-142}{\S~142} every quantity of this field can be written in one and only one way in the form
\Weq{e-1-183-3}{3}{c_0 + c_1 \varepsilon + c_2 \varepsilon^2 + \cdots + c_{n-2} \varepsilon^{n-2},}
where the $c$ are quantities in $\Omega$.

For brevity we shall call this form of the quantities in $\Omega(\varepsilon)$ the \emph{normal form}, and so we state the theorem:

1. \emph{If $\Omega$ is a field in which the cyclotomic equation $X = 0$ is irreducible, then every}
{\itshape \NFolio{1}{632}quantity in the field $\Omega(\varepsilon)$ can be put in the normal form
\[\Phi(\varepsilon) = c_0 + c_1\varepsilon + c_2\varepsilon^2 + \cdots + c_{n-2}\varepsilon^{n-2}\]
in only one way, with the coefficients $c$ in $\Omega$.}

In this theorem we can take for $\Omega$ the field formed from $R$ by adjoining $n$ independent variables $x_0, x_1, x_2 \ldots x_{n-1}$; for if $X$ were reducible in this field, so that
\[X = X_1 X_2,\]
where $X_1, X_2$ are integral functions of $\xi$ and rational functions of the $x$, we could put such rational numbers in place of the variables $x_0, x_1 \ldots x_{n-1}$ that $X_1, X_2$ would become functions over $R$ without changing their degree in $\xi$\Sic{1x155} (\Go{\Here-s-1-143}{\S~143}), and this contradicts the irreducibility of $X$ in $R$.

This field $\Omega$ has various divisors in which $X$ is likewise irreducible, and any of them can therefore be taken for $\Omega$ in Theorem 1. We get such divisors by fixing any \emph{permutation group} $P$ on the $n$ digits $0, 1, 2 \ldots n-1$ and considering the totality of all rational functions of $x_0, x_1 \ldots x_{n-1}$ over $R$ that \emph{admit} the permutations of this group.

The totality of all these functions obviously forms a field, and so for each permutation group on the $n$ digits we get a definite corresponding field $\Omega$. The quantities of such a field can be expressed rationally in terms of the \emph{symmetric functions} of the $x$ and \emph{one function belonging to the group $P$}.

We call the field $\Omega$ determined in this way the \emph{field belonging to the group $P$}. Any such field can take the place of $\Omega$ in 1. (Cf. \Go{\Here-s-1-152}{\S~152}.)

We can therefore state the second theorem:

2. \emph{If a rational function $\Phi(x_0, x_1 \ldots x_{n-1}, \varepsilon)$ of the field $\Omega(\varepsilon)$ remains unchanged when the permutations of a group $P$ are applied to the indices of the $x$, then the coefficients $c_0, c_1, c_2 \ldots c_{n-2}$ in the normal form of $\Phi$ also admit the permutations of $P$.}

If $\Phi(\varepsilon)$ is any element of the field $\Omega(\varepsilon)$, we get the conjugate quantities by putting any other
\NFolio{1}{633}root of $X = 0$ in place of $\varepsilon$, that is, by making the substitution $(\varepsilon, \varepsilon^h)$ for $h = 1, 2 \ldots n-1$. All these fields are again contained in $\Omega(\varepsilon)$; they are therefore identical with one another, that is, $\Omega(\varepsilon)$ is a \emph{normal field}. If a quantity $\Phi(\varepsilon)$ has the property that it remains unchanged when $\varepsilon$ is replaced by each of the $\varepsilon^h$, then it is itself contained in $\Omega$. This follows already from the general theorems of \Go{\Here-s-1-144}{\S~144}. But we see at once that it is true if, under the assumption $\Phi(\varepsilon^h) = \Phi(\varepsilon)$, we write
\[\Phi(\varepsilon) = \frac{1}{n-1}\sum\limits_{1,\,n-1}^{h}\Phi(\varepsilon^h) = c_0 - \frac{c_1 + c_2 + \cdots + c_{n-2}}{n-1},\]
from which we then conclude by 1\Sic{1x156} that $c_1, c_2 \ldots c_{n-2}$ are all zero. Thus:

3. \emph{If a quantity in $\Omega(\varepsilon)$ admits all the substitutions $(\varepsilon, \varepsilon^h)$, it is contained in $\Omega$.}

\WSec{1}{184}{Theorems on the resolvents.}{Theorems on the resolvents.}
We now consider the resolvents of Lagrange $(\varepsilon, x)$ under the assumption that $\varepsilon$ is an \emph{imaginary} $n^{\text{th}}$ root of unity and the $x$ are independent variables, and apply to them the theorems of the preceding section.

We first examine the effect of the linear permutations on $(\varepsilon, x)$; for this it is enough to determine the effect of the two generating substitutions
\Weq{}{1}{s = (h, h+1), \quad t = (h, gh),}
where $h$, taken modulo $n$, runs through the indices of $x$, and $g$ denotes a primitive root of the prime $n$ (\Go{\Here-s-1-180}{\S~180}).

Now if we apply the substitution $s$ to
\Weq{}{2}{(\varepsilon, x) = x_0 + \varepsilon x_1 + \varepsilon^2 x_2 + \cdots + \varepsilon^{n-1}x_{n-1},}
this function becomes
\[x_1 + \varepsilon x_2 + \varepsilon^2 x_3 + \cdots + \varepsilon^{n-1}x_0 = \varepsilon^{-1}(\varepsilon, x).\]

The effect of the substitution $s$, then, is this:
\[(\varepsilon, x) \quad \text{goes over into} \quad \varepsilon^{-1}(\varepsilon, x).\]

\NFolio{1}{634}Turning now to the substitution $t$, if in
\Weq{}{2}{(\varepsilon, x) = x_0 + \sum\limits_{1,\,n-1}^{h}\varepsilon^h x_h}
we put $x_{gh}$ in place of $x_h$, this function becomes
\Weq{e-1-184-3}{3}{x_0 + \sum\limits_{1,\,n-1}^{h}\varepsilon^h x_{gh}.\Sic{1x157}}

In this sum $h$ can run through any system of residues modulo $n$ with $0$ omitted, so we can replace $h$ by $g^{-1}h$; the sum \Go{\Here-e-1-184-3}{(3)} then becomes
\[x_0 + \sum\limits^{h}\varepsilon^{g^{-1}h}x_h = (\varepsilon^{g^{-1}}, x).\]

By applying the permutations $s$ and $t$ repeatedly, we find the effect of $s^\lambda, t^\lambda$, which consists of the interchanges
\[(\varepsilon, x), \varepsilon^{-\lambda}(\varepsilon, x),\]
\[\Tight (\varepsilon, x), (\varepsilon^{g^{-\lambda}}, x),\]
and in particular for $\lambda = -1$ of
\[(\varepsilon, x), \varepsilon(\varepsilon, x),\]
\[\Tight (\varepsilon, x), (\varepsilon^{g}, x).\]
This gives us the following theorem:

4. {\itshape The generating permutations of the metacyclic group, $s, t$, produce the interchanges
\[(s)\colon (\varepsilon, x), \varepsilon^{-1}(\varepsilon, x); \qquad (s^{-1})\colon (\varepsilon, x), \varepsilon(\varepsilon, x),\]
\[\Tight (t)\colon (\varepsilon, x), (\varepsilon^{g^{-1}}, x); \qquad (t^{-1})\colon (\varepsilon, x), (\varepsilon^{g}, x).\]
}

Since $s$ generates the cyclic group, we get the following consequence from 2 and 4:

5. {\itshape If we write the functions
\Weq{e-1-184-4}{4}{(\varepsilon, x)^n = \Phi(\varepsilon), \quad (\varepsilon^\lambda, x)(\varepsilon, x)^{-\lambda} = F(\varepsilon)}
in normal form [\Go{\Here-e-1-183-3}{\S~183, (3)}], their coefficients are cyclic functions of $x_0, x_1 \ldots x_{n-1}$ (\Go{\Here-s-1-163}{\S~163}).}

Here $\lambda$ can be any integer not divisible by $n$.

From the function $F(\varepsilon)$, by taking $\lambda = g$ and giving $\varepsilon$ its $n-1$ different values, we get $n-1$ functions, all unchanged by $s$, which we shall denote as follows:
\Weq{e-1-184-5}{5}{\Folio{1}{635}\begin{aligned}
(\varepsilon^{g}, x)(\varepsilon, x)^{-g} &= f_0\\
(\varepsilon^{g^2}, x)(\varepsilon^{g}, x)^{-g} &= f_1\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
(\varepsilon^{g^{n-1}}, x)(\varepsilon^{g^{n-2}}, x)^{-g} &= f_{n-2},
\end{aligned}}
so that, if we set $(\varepsilon^{g}, x)(\varepsilon, x)^{-g} = f(\varepsilon)$,
\Weq{}{6}{f_h = f(\varepsilon^{g^h}).}
If we apply the permutation $t^{-1}$ to \Go{\Here-e-1-184-5}{(5)}, the functions
\[f_0, f_1, f_2 \ldots f_{n-2}\]
undergo, as we see from Theorem 4, the cyclic permutation $(0, 1, 2 \ldots n-2)$.

Moreover, as long as the $x$ are variable, the functions $f_\nu$ are all \emph{distinct from one another}, as we see from \Go{\Here-e-1-184-5}{(5)}, since their decompositions into linear factors are different.

If, then, we form a cyclic function of these $n-1$ quantities
\Weq{}{7}{C(f_0, f_1, f_2 \ldots f_{n-2}),}
it remains unchanged under $s$ as well as under $t^{-1}$, and hence under $t$ and the whole metacyclic group. This gives us the theorem:

6. \emph{If we write a cyclic function of the quantities $f_0, f_1 \ldots f_{n-2}$\Sic{1x158} in normal form, its coefficients are metacyclic functions of the variables $x_0, x_1 \ldots x_{n-1}$.}

Here a metacyclic function means any function that is left unchanged by the permutations of the linear group.

But the functions $f_0, f_1 \ldots f_{n-2}$ are also permuted cyclically if we leave the $x$ unchanged and make the substitution $(\varepsilon, \varepsilon^g)$ for $\varepsilon$. So if the cyclic function $C$ of the $f$ does not contain $\varepsilon$ in its coefficients, $C$ remains unchanged under all the substitutions $(\varepsilon, \varepsilon^h)$, and from 3 we get the theorem:

7. \emph{If $C(f_0, f_1 \ldots f_{n-2})$ is a cyclic function of the quantities $f_0, f_1 \ldots f_{n-2}$ with rational coefficients, then $C$ is a metacyclic function of the variables $x_0, x_1 \ldots x_{n-1}$ with rational coefficients.}

If we raise the functions $f_0, f_1 \ldots f_{n-2}$ as given by \Go{\Here-e-1-184-5}{(5)} in turn to the powers $g^{n-2}, g^{n-3} \ldots 1$ and then multiply them all together, and if we also note that $\varepsilon^{g^{n-1}} = \varepsilon$ holds, then
\NFolio{1}{636}all the resolvents except $(\varepsilon, x)$ cancel in the product of the left sides of equations \Go{\Here-e-1-184-5}{(5)}, and we get
\Weq{e-1-184-8}{8}{(\varepsilon, x)^{1-g^{n-1}} = f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

Now letting $\lambda$ denote an integer exponent still to be determined, we derive from \Go{\Here-e-1-184-8}{(8)} the following relation:
\Weq{e-1-184-9}{9}{(\varepsilon^\lambda, x)^n = \left[ (\varepsilon, x)^{\frac{g^{n-1}-1}{n}} (\varepsilon^\lambda, x) \right]^n f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

If $g_1$ denotes any fixed primitive root of $n$, we can set $g = g_1 + l n$, where $l$ denotes any integer, since primitive roots are defined only up to multiples of $n$. Then
\[g^{n-1} \equiv g_1^{n-1} + n(n-1) l g_1^{n-2} \pmod{n^2},\]
from which
\[\frac{g^{n-1}-1}{n} \equiv \frac{g_1^{n-1}-1}{n} - l g^{n-2} \pmod{n},\]
and we can choose $l$ so that
\[\frac{-g^{n-1}+1}{n}\equiv1 \pmod{n}.
\Sic{1x159}\]

With this assumption we now set in \Go{\Here-e-1-184-9}{(9)}
\Weq{e-1-184-10}{10}{\lambda = \frac{-g^{n-1}+1}{n} \equiv 1 \pmod{n},}
and, as in \Go{\Here-e-1-184-4}{(4)},
\Weq{}{11}{F(\varepsilon) = (\varepsilon^\lambda, x)(\varepsilon, x)^{-\lambda} = (\varepsilon, x)^{nk},}
where $\varepsilon^\lambda = \varepsilon$ and we have set $1 - \lambda$, which is divisible by $n$, $= nk$. From this we get
\Weq{e-1-184-12}{12}{(\varepsilon, x)^n = [F(\varepsilon)]^n f_0^{g^{n-2}} f_1^{g^{n-3}} \cdots f_{n-2}.}

These formulas can be generalized if we note that the functions $f_0, f_1 \ldots f_{n-2}$ undergo a cyclic permutation when the substitution $(\varepsilon, \varepsilon^g)$ is made. Thus, if we agree that $f_h = f_k$ whenever $h \equiv k \pmod{n-1}$, and set
\Weq{e-1-184-13}{13}{F(\varepsilon^{g^\nu}) = F_\nu = (\varepsilon^{g^\nu}, x)^{nk},}
then making the substitution $(\varepsilon, \varepsilon^{g^\nu})$ in \Go{\Here-e-1-184-12}{(12)} gives
\Weq{e-1-184-14}{14}{(\varepsilon^{g^\nu}, x)^n = F_\nu^n f_\nu^{g^{n-2}} f_{\nu+1}^{g^{n-3}} \cdots f_{\nu+n-2}.}

\NFolio{1}{637}These formulas hold for every $\nu$ if we also agree, for the $F_\nu$, that $F_h = F_k$ whenever $h \equiv k \pmod{n-1}$. It then follows from 4 that the functions $F_0, F_1 \ldots F_{n-2}$ remain unchanged under the substitution $s$ and undergo a cyclic permutation under $t^{-1}$.

If we want to reduce the exponents here to their least positive residues modulo $n$, we set
\Weq{e-1-184-15}{15}{g^\nu = n q_\nu + r_\nu, \quad 0 < r_\nu < n, \quad r_0 = 1,}
and the numbers $r_\nu$ are the numbers $1, 2 \ldots n-1$ in some order, with $r_0$ always $= 1$.

Then by \Go{\Here-e-1-184-5}{(5)} we have
\Weq{e-1-184-16}{16}{f_{\nu-1} = (\varepsilon^{r_\nu}, x)(\varepsilon^{r_{\nu-1}}, x)^{-g},}
and we further set
\Weq{e-1-184-17}{17}{\Phi_\nu = F_\nu f_\nu^{q_{n-2}} f_{\nu+1}^{q_{n-3}} \cdots f_{\nu+n-3}^{q_1},\Sic{1x160}}
and get from \Go{\Here-e-1-184-14}{(14)}
\Weq{e-1-184-18}{18}{(\varepsilon^{r_\nu}, x)^n = \Phi_\nu^n f_\nu^{r_{n-2}} f_{\nu+1}^{r_{n-3}} \cdots f_{\nu+n-2}^{r_0}.}

The exponents $r_\nu$ are unchanged when $g$ is replaced by $g - l n$, so they are independent of condition \Go{\Here-e-1-184-10}{(10)} and can be derived from \emph{any} primitive root $g$.

To repeat, the characteristic properties of the functions $f_\nu, F_\nu, \Phi_\nu$ in these formulas, which we shall denote collectively by $\omega_\nu$, are as follows:

$\alpha)$ \emph{The functions $\omega_\nu$ are unchanged by the cyclic permutation $s = (h, h+1)$ of the indices of $x$.}

$\beta)$ \emph{The linear permutation $t^{-1} = (h, g^{-1} h)$ of the indices of the $x$ induces the cyclic permutation $(0, 1, 2 \ldots n-2)$ on the indices of $\omega$.}

$\gamma)$ \emph{The substitution $\sigma = (\varepsilon, \varepsilon^g)$ induces the same cyclic permutation $(0, 1, 2 \ldots n-2)$ on the indices of $\omega$.}

$\delta)$ \emph{The cyclic functions of $\omega_\nu$ are metacyclic functions of the $x$ and are free of $\varepsilon$.}

\NFolio{1}{638}By Lagrange's theorem (\Go{\Here-s-1-155}{\S~155}), any function $\Theta_\nu$ with the four properties $\alpha)$, $\beta)$, $\gamma)$, $\delta)$ can be expressed rationally over the field $\Omega$ of metacyclic functions of $x$ in terms of one of these functions, $\omega_\nu$, as long as $\omega_0,\Br  \omega_1 \ldots\Br  \omega_{n-2}$ are distinct from one another; so we can choose the $f_\nu$ for these functions.

For if $u$ denotes a variable and we set
\Weq{}{19}{(u - \omega_0)(u - \omega_1) \cdots (u - \omega_{n-2}) = \varphi(u),}
the function $\varphi(u)$ admits the permutations $s, t$ and also the substitution $\sigma = (\varepsilon, \varepsilon^g)$; so by Theorem 3 of \Go{\Here-s-1-183}{\S~183} it is an integral function of $u$ with coefficients that are metacyclic in $x$ and independent of $\varepsilon$.

Now if $\Theta_0,\Br  \Theta_1 \ldots\Br  \Theta_{n-2}$ is a system of functions with the properties $\alpha) \beta) \gamma) \delta)$, the sum
\Weq{e-1-184-20}{20}{\sum\limits_{0,\,n-2}^{\nu} \frac{\Theta_\nu\, \varphi(u)}{u - \omega_\nu} = \chi(u)}
is an integral function of the $(n-2)^{\text{th}}$ degree in $u$ which likewise admits the substitutions $s, t, \sigma$ and thus has coefficients in $\Omega$. If we set
\Weq{}{21}{\frac{\chi(u)}{\varphi'(u)} = \Theta(u)}
and then put $u = \omega_\nu$ in \Go{\Here-e-1-184-20}{(20)}, it follows that
\[\Theta_\nu = \Theta(\omega_\nu),\]
where $\Theta$ denotes a rational function whose coefficients are metacyclic functions of the $x$ and no longer contain $\varepsilon$.

\WSec{1}{185}{Roots of metacyclic equations.}{Roots of metacyclic equations.}
We are now to replace the variables $x_0, x_1 \ldots x_{n-1}$ in the formulas of the preceding section by the roots $\xi_0, \xi_1 \ldots \xi_{n-1}$ of a metacyclic equation of degree $n$ irreducible in some field $\mathfrak{K}$. We put them in an order that makes the metacyclic functions of the $\xi$ rational (in $\mathfrak{K}$), as is always possible by the theorems of the preceding chapter. For the time being, however, we make two further restrictive assumptions,
\NFolio{1}{639}which we shall later remove from the result. These assumptions are:

1. that when we substitute the $\xi$ for the $x$, none of the resolvents $(\varepsilon, \xi)$ in which $\varepsilon$ is an imaginary $n^{\text{th}}$ root of unity vanishes.

By \Go{\Here-e-1-184-13}{(13)}, \Go{\Here-e-1-184-16}{(16)}, \Go{\Here-e-1-184-17}{(17), \S~184}, the functions $f_\nu, F_\nu, \Phi_\nu$ then take definite nonzero values, and we make the second assumption,

2. that under the same substitution no two of the functions $f_0, f_1 \ldots f_{n-2}$\Sic{1x161} become equal.

We assume that when we substitute the $\xi$ for the $x$,
\[f_0, f_1 \ldots f_{n-2}\]
become
\[k_0, k_1 \ldots k_{n-2},\]
so that $k_0, k_1 \ldots k_{n-2}$ are distinct from one another, and
\[\Phi_0, \Phi_1 \ldots \Phi_{n-2}\]
become
\[K_0, K_1 \ldots K_{n-2},\]
though some of the $K$ may be equal.

By property $\delta)$ of the functions $f_\nu$, the quantities $k_0, k_1 \ldots k_{n-2}$ are the roots of a cyclic equation of the $(n-1)^{\text{th}}$ (and hence even) degree, $\psi(u) = 0$, so that, if $u$ denotes a variable,
\Weq{}{1}{\psi(u) = (u - k_0)(u - k_1) \cdots (u - k_{n-2})}
is a function of the $(n-1)^{\text{th}}$ degree in $u$ with rational coefficients. The quantities $k_0, k_1 \ldots k_{n-2}$ can be expressed rationally in terms of one another in the form
\Weq{}{2}{k_1 = \Theta(k_0), \quad k_2 = \Theta(k_1), \ldots k_{n-2} = \Theta(k_{n-3}), \quad k_0 = \Theta(k_{n-2}).\Sic{1x162}}

(\Go{\Here-s-1-163}{\S\,163}).

Likewise, by the final theorem of \Go{\Here-s-1-184}{\S~184}, the quantities $K_\nu$ can be expressed in terms of the $k_\nu$, in the form
\Weq{}{3}{K_0 = \Phi(k_0), \quad K_1 = \Phi(k_1), \ldots K_{n-2} = \Phi(k_{n-2}),}
where $\Phi$ denotes a rational function (in $\mathfrak{K}$).

Thus formula \Go{\Here-e-1-184-18}{(18), \S~184}, gives us the following result:

For short we set
\Weq{}{4}{\tau_\nu = \sqrt[n]{k_\nu},}
and get
\Weq{e-1-185-5}{5}{\Folio{1}{640}(\varepsilon^{r_\nu}, \xi) = K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0};}
and if we add all these formulas and further set the rational quantity $(1, \xi) = A$\Sic{1x163}, we get
\Weq{e-1-185-6}{6}{n\xi_0 = A + \sum\limits_{0,\,n-2}^{\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0}.}

By \Go{\Here-e-1-184-16}{\S~184, (16)} and \Go{\Here-e-1-184-17}{(17)}, the quantities $K_\nu$ and $k_\nu$ are all nonzero.

Formula \Go{\Here-e-1-185-6}{(6)} gives one of the roots $\xi$.

If for short we set
\[R_\nu = k_\nu^{r_{n-2}} k_{\nu+1}^{r_{n-3}} \ldots k_{\nu+n-2}\]
and write \Go{\Here-e-1-185-6}{(6)} in the form
\Weq{e-1-185-7}{7}{n\xi_0 = A + K_0 \sqrt[n]{R_0} + K_1 \sqrt[n]{R_1} + \cdots + K_{n-2} \sqrt[n]{R_{n-2}},}
then $\xi_0$ is expressed in terms of $n-1$ radicals of the $n^{\text{th}}$ degree, each of which can take $n$ different values on its own. But these values cannot be independent of one another, or else \Go{\Here-e-1-185-7}{(7)} would give too many values of $\xi$. In fact, from \Go{\Here-e-1-185-5}{(5)}, if we set, as in \Go{\Here-e-1-184-16}{\S~184, (16)},
\[(\varepsilon^{r_\nu}, \xi) (\varepsilon^{r_{\nu-1}}, \xi)^{-g} = k_{\nu-1},\]
we get
\Weq{e-1-185-8}{8}{K_\nu \sqrt[n]{R_\nu} = K_{\nu-1}^g k_{\nu-1} \left( \sqrt[n]{R_{\nu-1}} \right)^g,}
and so we can express all these radicals rationally in terms of one of them and the $k_\nu$.

But the expression \Go{\Here-e-1-185-6}{(6)} has the great advantage over \Go{\Here-e-1-185-7}{(7)} \emph{that, however we choose the $n-1$ radicals $\sqrt[n]{k_\nu}$, it still gives only $n$ different values, namely the $n$ roots $\xi$}.

To prove this, let $\varepsilon_0,\Br  \varepsilon_1 \ldots\Br  \varepsilon_{n-2}$ be any system whatever of $n^{\text{th}}$ roots of unity, and in \Go{\Here-e-1-185-5}{(5)} replace
\[\sqrt[n]{k_0}, \quad \sqrt[n]{k_1} \ldots \sqrt[n]{k_{n-2}}\]
by
\[\varepsilon_0 \sqrt[n]{k_0}, \; \varepsilon_1 \sqrt[n]{k_1} \ldots \varepsilon_{n-2} \sqrt[n]{k_{n-2}}.\]
\NFolio{1}{641}Then \Go{\Here-e-1-185-6}{(6)}\Sic{1x164} takes another form, which we write as
\Weq{}{9}{n\xi = A + \sum\limits_{0,\,n-2}^{\nu} E_\nu K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0},}
where $E_\nu$ is an $n^{\text{th}}$ root of unity expressed in terms of $\varepsilon$ as follows:
\Weq{e-1-185-10}{10}{E_\nu = \varepsilon_\nu^{r_{n-2}} \varepsilon_{\nu+1}^{r_{n-3}} \ldots \varepsilon_{\nu+n-2}^{r_0}.}

Now by the definition of $r_\nu$ [\Go{\Here-e-1-184-15}{\S~184, (15)}]
\Weq{}{11}{r_\nu \equiv g r_{\nu-1} \pmod{n};}
and by \Go{\Here-e-1-185-10}{(10)}, since the index of $r$ is to be taken modulo $n-1$,
\[E_{\nu-1} = \varepsilon_{\nu-1}^{r_{n-2}} \varepsilon_\nu^{r_{n-3}} \ldots \varepsilon_{\nu+n-3}^{r_0},\]
\[\Tight E_{\nu-1}^g = \varepsilon_\nu^{r_{n-2}} \varepsilon_{\nu+1}^{r_{n-3}} \ldots \varepsilon_{\nu-1}^{r_0},\]
so that
\Weq{e-1-185-12}{12}{E_\nu = E_{\nu-1}^g = E_0^{r_\nu}.}

Thus, however the $\varepsilon$ are chosen, we get
\Weq{}{13}{E_0 = \varepsilon_0^{r_{n-2}} \varepsilon_1^{r_{n-3}} \ldots \varepsilon_{n-2}^{r_0},}
and by \Go{\Here-e-1-185-12}{(12)} this determines the other $E_\nu$ completely. So \Go{\Here-e-1-185-6}{(6)} does indeed give only $n$ values, which can be found, for example, by giving \emph{one} of the radicals $\tau_\nu$ its different values. (Compare Cayley's solution of cubic equations, \Go{\Here-s-1-36}{\S~36}.)

If we want to find the quantities $\xi_0, \xi_1 \ldots \xi_{n-1}$ in the order on which the formation of the cyclic and metacyclic groups is based, we must multiply by $\varepsilon^{-h r_\nu}$ in \Go{\Here-e-1-185-5}{(5)} before summing, and we find (\Go{\Here-s-1-133}{\S~133})
\Weq{}{14}{n\xi_h = A + \sum\limits^{\nu} \varepsilon^{-h r_\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \ldots \tau_{\nu+n-2}^{r_0},}
where choosing the radicals differently only permutes the $\xi_h$ cyclically.

\WSec{1}{186}{Removal of the restrictive assumptions.}{Removal of the restrictive assumptions.}
It would be a substantial restriction on these investigations into solvable equations if we had to retain assumptions 1 and 2 of the preceding section.

\NFolio{1}{642}But that is not necessary, as we shall now show.

Let $\eta_0, \eta_1 \ldots \eta_{n-1}$ now be the $n$ roots of \emph{any} irreducible metacyclic equation of the $n^{\text{th}}$ degree.

We introduce the new unknowns $\xi_0, \xi_1 \ldots \xi_{n-1}$ by a system of equations
\Weq{e-1-186-1}{1}{\xi_0 = \psi(\eta_0), \quad \xi_1 = \psi(\eta_1), \ldots \xi_{n-1} = \psi(\eta_{n-1}),}
where $\psi(y)$ is to be an integral function of the $(n-1)^{\text{th}}$ degree
\Weq{}{2}{\psi(y) = a_0 + a_1 y + a_2 y^2 + \cdots + a_{n-1} y^{n-1}}
with indeterminate coefficients from the field $\mathfrak{K}$. We assume, however, that the $n$ quantities $\xi_0, \xi_1 \ldots \xi_{n-1}$ are distinct from one another; then the $\xi$ too are the roots of an irreducible metacyclic equation, and \Go{\Here-e-1-186-1}{(1)} expresses a Tschirnhausen transformation (\Go{\Here-s-1-52}{\S~52}). The quantity $\xi_0$ is a primitive element of the field $\mathfrak{K}(\eta_0)$; consequently the fields $\mathfrak{K}(\xi_0)$ and $\mathfrak{K}(\eta_0)$ are identical, and so are the conjugate fields $\mathfrak{K}(\xi_r)$ and $\mathfrak{K}(\eta_r)$. Hence if we set
\Weq{e-1-186-3}{3}{\chi(x) = b_0 + b_1 x + b_2 x^2 + \cdots + b_{n-1} x^{n-1},}
where the coefficients $b$ are likewise quantities in $\mathfrak{K}$, we have in turn
\Weq{}{4}{\eta_0 = \chi(\xi_0), \quad \eta_1 = \chi(\xi_1) \ldots \eta_{n-1} = \chi(\xi_{n-1}).}

It is now easy to see that we can choose the coefficients $a_0, a_1 \ldots a_{n-1}$ in \Go{\Here-e-1-186-1}{(1)} so that the $\xi$ satisfy assumptions 1 and 2 \Go{\Here-s-1-185}{of the preceding section}.

For if we treat the $a$ as independent variables, the $\xi$ defined by \Go{\Here-e-1-186-1}{(1)} also become variables, related to the $a$ by a linear substitution with a nonvanishing determinant. Indeed, the determinant of this substitution is
\[\begin{vmatrix}
1, & \eta_0, & \eta_0^2 & \ldots & \eta_0^{n-1} \\
1, & \eta_1, & \eta_1^2 & \ldots & \eta_1^{n-1} \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
1, & \eta_{n-1}, & \eta_{n-1}^2 & \ldots & \eta_{n-1}^{n-1}
\end{vmatrix},\]
that is, the product of the differences of the $\eta$, which by assumption is nonzero.

The functions $(\varepsilon, x)$ and the differences $f_\alpha - f_\beta$, which by \Go{\Here-s-1-184}{\S~184} do not vanish identically as functions of the variables $x_0, x_1 \ldots x_{n-1}$,
\NFolio{1}{643}therefore become, on substituting $x_h = \psi(\eta_h)$ for the $x$, functions of the variables $a$ that likewise cannot vanish identically. By the theorem in \Go{\Here-s-1-143}{\S~143}, 1, we can therefore assign such rational numbers to the quantities $a_0, a_1 \ldots a_{n-1}$ that the functions $(\varepsilon, x)$ and the differences $f_\alpha - f_\beta$, which then become $(\varepsilon, \xi)$ and $k_\alpha - k_\beta$, are nonzero, and that the $\xi_h$ also remain distinct from one another, as we had to show.

Now that this is established, we introduce the system of variables $x_0, x_1 \ldots x_{n-1}$ and a system of variables $y$ depending on it,
\Weq{}{5}{y_0 = \chi(x_0), \quad y_1 = \chi(x_1), \ldots y_{n-1} = \chi(x_{n-1}),}
with $\chi$ denoting the function \Go{\Here-e-1-186-3}{(3)}, and set
\Weq{e-1-186-6}{6}{\dfrac{(\varepsilon^{r_\nu}, y)}{(\varepsilon^{r_\nu}, x)} = \Theta_\nu.}

Whenever a permutation is applied to the indices of the $x$, the indices of the $y$ undergo the same permutation. Thus if we apply the cyclic permutation $s$ to \Go{\Here-e-1-186-6}{(6)}, $\Theta_\nu$ does not change (by \Go{\Here-s-1-184}{\S~184}, 4).

If, then, we write $\Theta_\nu$ in the normal form of \Go{\Here-s-1-183}{\S~183}, its coefficients are cyclic functions of $x_0, x_1 \ldots x_{n-1}$.

If we apply the permutation $t^{-1} = (h, g^{-1}h)$ to $\Theta_\nu$, then by \Go{\Here-s-1-184}{\S~184}, 4, it goes over into $\Theta_{\nu+1}$; in other words, the $\Theta_\nu$ undergo a cyclic permutation.

But the substitution $\sigma = (\varepsilon, \varepsilon^g)$ has the same effect, so the system of functions $\Theta_0,\Br  \Theta_1 \ldots\Br  \Theta_{n-2}$ has the properties $\alpha)\ \beta)\ \gamma)\ \delta)$ (\Go{\Here-s-1-184}{\S~184}).

Thus by the theorem proved at the end of \Go{\Here-s-1-184}{\S~184}, if we replace the $x$ by the $\xi$ and hence the $y$ by the $\eta$, $\Theta_\nu$ becomes a rational function of $k_\nu$,
\Weq{}{7}{Q_\nu = Q(k_\nu),}
and \Go{\Here-e-1-186-6}{(6)} gives
\Weq{}{8}{(\varepsilon^{r_\nu}, \eta) = Q_\nu (\varepsilon^{r_\nu}, \xi).}
If we substitute in this formula the expression \Go{\Here-e-1-185-5}{(5), \S~185}, for $(\varepsilon^{r_\nu}, \xi)$, we get an expression for $(\varepsilon^{r_\nu}, \eta)$ of exactly the same form, with the sole difference that $K_\nu$ is replaced by $Q_\nu K_\nu$. The functions $Q_\nu K_\nu$ have essentially the same properties as the function $K_\nu$, except that
\NFolio{1}{644}some of them may be zero. With the same change, \Go{\Here-e-1-185-6}{\S~185 (6)} then gives the value of $\eta_0$.

The restrictive assumptions of \Go{\Here-s-1-185}{\S~185} have thus been removed, and we have the general theorem:

I. \emph{Every root $\xi$ of a metacyclic equation of prime degree $n$ can be expressed in the form}
\Weq{e-1-186-9}{9}{\xi = A + \sum\limits_{0,\,n-2}^{\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0},}
\emph{where $A$ is a rational quantity, $k_0, k_1 \dots k_{n-2}$ are the distinct, nonzero roots of a cyclic equation of the $(n-1)^{\text{th}}$ degree, and $K_\nu$ is a rational function of $k_\nu$ whose form is the same for all $\nu$. The exponents $r_0, r_1 \dots r_{n-2}$ are the least positive residues of the numbers $1, g, g^2 \dots g^{n-2}$ when $g$ is a primitive root of $n$. The $n$ values we get from \Go{\Here-e-1-186-9}{(9)} by giving the radicals $\tau_\nu = \sqrt[n]{k_\nu}$ their different values are the $n$ roots of one and the same rational equation.}

Formula \Go{\Here-e-1-186-9}{(9)} follows from \Go{\Here-e-1-185-6}{\S~185 (6)} if $A$ and $K_\nu$ are replaced by $nA$ and $nK_\nu$, which has been done for simplicity.

But Theorem I also has a converse.

To prove this, let $\varepsilon$ be any imaginary $n^{\text{th}}$ root of unity and set
\Weq{e-1-186-10}{10}{\begin{aligned}\xi_h &= A + \sum\limits_{0,\,n-2}^{\nu} \varepsilon^{h r_\nu} K_\nu \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0}\\ h &= 0, 1, 2 \dots n-1,\end{aligned}}
or, for short,
\Weq{e-1-186-11}{11}{\xi_h = A + \sum\limits_{0,\,n-2}^{\nu} \varepsilon^{h r_\nu} K_\nu \sqrt[n]{R_\nu},}
where, as before, we set
\Weq{e-1-186-12}{12}{\sqrt[n]{R_\nu} = \tau_\nu^{r_{n-2}} \tau_{\nu+1}^{r_{n-3}} \cdots \tau_{\nu+n-2}^{r_0}.}
We now have to examine how $\xi_h$ changes when we

1. choose a different value for one of the radicals $\tau_\nu = \sqrt[n]{k_\nu}$ and

2. permute $k_0, k_1 \dots k_{n-2}$ cyclically.

\NFolio{1}{645}Let us give one of the radicals, say $\tau_\alpha$, a different sign, that is, make the interchange
\Weq{e-1-186-13}{13}{(\tau_\alpha,\ \varepsilon^\beta \tau_\alpha),}
where $\beta$ can be any exponent and $\alpha$ is one of the indices $0, 1 \ldots n-2$.

In \Go{\Here-e-1-186-12}{(12)} the radical $\tau_\alpha$ has the exponent $r_{n+\nu-\alpha-2} = r_{\nu-\alpha-1}$, so the interchange \Go{\Here-e-1-186-13}{(13)} corresponds to the interchange
\Weq{}{14}{\left(\sqrt[n]{R_\nu},\ \varepsilon^{\beta r_{\nu-\alpha-1}} \sqrt[n]{R_\nu}\right).}

Now by the definition of the numbers $r$ we have in general $r_{\alpha+\beta} \equiv r_\alpha r_\beta \pmod{n}$, so if we make the interchange \Go{\Here-e-1-186-13}{(13)} in \Go{\Here-e-1-186-11}{(11)}, $h$ goes over into $h + \beta r_{-\alpha-1}$.

1. Thus the interchange \Go{\Here-e-1-186-13}{(13)} induces the cyclic permutation
\[(h,\ h + \beta r_{-\alpha-1})\]
on the indices of $\xi$.

If, secondly, we make the cyclic permutation
\Weq{e-1-186-15}{15}{(\tau_0,\ \tau_1, \ldots \tau_{n-2}),}
it corresponds to the interchanges
\Weq{}{16}{\left(\sqrt[n]{R_\nu},\ \sqrt[n]{R_{\nu+1}}\right), \quad (K_\nu, K_{\nu+1}), \quad \nu = 0, 1, 2 \ldots n-2,}
and $\xi_h$ becomes
\[A + \sum\limits^{\nu} \varepsilon^{h r_\nu} K_{\nu+1} \sqrt[n]{R_{\nu+1}} = A + \sum \varepsilon^{h r_{\nu-1}} K_\nu \sqrt[n]{R_\nu}\]
\[\Tight = A + \sum \varepsilon^{h g^{-1} r_\nu} K_\nu \sqrt[n]{R_\nu}.\]

2. Accordingly, under permutation \Go{\Here-e-1-186-15}{(15)} the indices of $\xi$ undergo the permutation
\[(h,\ g^{-1} h).\]

Now consider any rational symmetric (or even just metacyclic) function of the $\xi$:
\[S(\xi_0,\ \xi_1 \ldots \xi_{n-1}).\]
When we substitute the values \Go{\Here-e-1-186-10}{(10)}, we get a rational function of the radicals
\[\tau_0,\ \tau_1, \ldots \tau_{n-2}.\]

But this function does not change when we give one of these radicals another of its $n$ values, so it must depend rationally on $k_0, k_1 \ldots k_{n-2}$. By
\NFolio{1}{646}2, this function is also unchanged when we make the cyclic permutation $(k_0, k_1 \ldots k_{n-2})$ of the $k_\nu$, and since the quantities $k_\nu$ are the roots of a cyclic equation in the field $\mathfrak{K}$, the function $S(\xi_0, \xi_1 \ldots \xi_{n-1})$\Sic{1x165} is a quantity in $\mathfrak{K}$, that is, rational. Applying this to the coefficients of the equation whose roots are the quantities \Go{\Here-e-1-186-10}{(10)}, we see that these quantities are the roots of an equation of the $n^{\text{th}}$ degree in $\mathfrak{K}$.

As for the irreducibility of this equation, we have the following:

If one of the radicals $\sqrt[n]{R_\nu}$ is rational, they are all rational in $\mathfrak{K}(k_0)$\Sic{1x166}, and if one is irrational, the others are too [\Go{\Here-e-1-185-8}{\S~185, (8)}]. Which of the two cases occurs thus depends, by \Go{\Here-s-1-179}{\S~179}, on whether the function $x^n - R_0$ is reducible or irreducible in $\mathfrak{K}(k_0)$. If it is reducible, one of the quantities $\xi_h$ is rational in the field $\mathfrak{K}$, and the equation for $\xi$ is reducible.\Sic{1x167}

But if $\sqrt[n]{R_0}$ is irrational, then $x^n - R_0$ is irreducible in $\mathfrak{K}(k_0)$. Any equation $\Phi(\xi_0) = 0$ becomes, when we substitute the value of $\xi_0$, an equation $\Psi\!\left(\sqrt[n]{R_0}\right) = 0$ whose coefficients lie in $\mathfrak{K}(k_0)$, and which must therefore still hold when we replace $\sqrt[n]{R_0}$ by any of its $n$ values.

This takes $\xi_0$ to each of the values $\xi_0, \xi_1 \ldots \xi_{n-1}$; that is, the equation of the $n^{\text{th}}$ degree whose roots are the $n$ quantities $\xi$ is irreducible in $\mathfrak{K}(k_0)$.

We can therefore state the converse of Theorem I as follows:

II. \emph{Every quantity $\xi$ included in the form \Go{\Here-e-1-186-9}{(9)} is a root of an equation of the $n^{\text{th}}$ degree in $\mathfrak{K}$, and this equation is irreducible apart from the special case in which one of its roots is rational.\Sic{1x168}}

\NextFolio{1}{647}\WSec{1}{187}{Reality of the roots.}{Reality of the roots.}
When the field $\mathfrak{K}$ is real, there are, as we saw in \Go{\Here-s-1-180}{\S~180}, two kinds of metacyclic equations of prime degree $n$: those with one real and $n-1$ imaginary roots, and those with all their roots real. Likewise in \Go{\Here-s-1-165}{\S~165} we saw that there are two kinds of cyclic equations of even degree, namely those with all their roots real and those with all their roots imaginary.

Now if the cyclic equation whose roots are the quantities $k_0, k_1 \ldots k_{n-2}$\Sic{1x169} is of the first kind, so that $k_0, k_1 \ldots k_{n-2}$ are real, and if we take the radicals $\tau_0, \tau_1, \ldots \tau_{n-2}$ to be real as well, formula \Go{\Here-e-1-186-10}{(10), \S~186}, shows that $\xi_0$ is real and that $\xi_h$ and $\xi_{-h}$ are conjugate imaginary roots.

If, on the other hand, the $k$ are imaginary, then by \Go{\Here-s-1-165}{\S~165} the quantities $k_\nu$ and $k_{\nu+\frac{n-1}{2}}$ are conjugate imaginaries, and by formula \Go{\Here-e-1-185-8}{(8) in \S~185} we can write, with $\Phi$ denoting a rational function,
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}} = \Phi(k_\nu) \left(\sqrt[n]{R_\nu}\right)^{g^{\frac{n-1}{2}}},\]
or alternatively
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}}\ \sqrt[n]{R_\nu} = \Phi(k_\nu) \left(\sqrt[n]{R_\nu}\right)^{g^{\frac{n-1}{2}}+1}.\]

Now since $g$ is a primitive root of $n$, $g^{\frac{n-1}{2}}+1$ is divisible by $n$, so the right side becomes rational. Thus if $\Psi$ denotes a rational function, we have
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}}\ \sqrt[n]{R_\nu} = \Psi(k_\nu),\]
and this formula shows that
\[\Psi(k_\nu) = \Psi\!\left(k_{\nu+\frac{n-1}{2}}\right),\]
so that $\Psi(k_\nu)$ is real. It follows that
\[\sqrt[n]{R_{\nu+\frac{n-1}{2}}} \quad \text{and} \quad \sqrt[n]{R_\nu}\]
\NFolio{1}{648}are conjugate imaginaries; for first, their $n^{\text{th}}$ powers are conjugate imaginaries, so the radicals themselves are conjugate imaginaries up to a factor that is an $n^{\text{th}}$ root of unity. But since their product is real, this $n^{\text{th}}$ root of unity must be $= 1$. Since in addition
\[r_\nu \equiv - r_{\nu + \frac{n-1}{2}} \pmod{n},\]
formula \Go{\Here-e-1-186-11}{(11)} shows that the roots $\xi_z$ are all real in this case.

This proves the theorem for a real field $\mathfrak{K}$:

\emph{If the cyclic equation whose roots are $k_0$, $k_1 \ldots k_{n-2}$ has real roots, one of the roots $\xi$ is real and the others are imaginary; if this cyclic equation has imaginary roots, all the $\xi$ are real.}

\WSec{1}{188}{Metacyclic equations of the fifth degree.}{Metacyclic equations of the fifth degree.}
The theorems of the preceding section put the roots of a metacyclic equation of prime degree into a form that holds in general and lets us actually construct all these quantities, assuming we know the roots of cyclic equations. Cyclotomy, for example, supplies whole systems of cyclic equations of every degree, whose roots are the cyclotomic periods. So, for example, for the field of rational numbers we can construct as many metacyclic equations as we please. That this includes all such equations in the field of rational numbers is a very remarkable theorem due to Kronecker, which we shall meet in Vol. II. Here, as an application and illustration of what came before, we shall take up the particular problem of finding the roots of all metacyclic equations of the fifth degree in an arbitrary field $\mathfrak{K}$.

For this it is necessary and sufficient to determine in general the roots $k_0, k_1, k_2, k_3$ of a cyclic equation of the fourth degree, with the assumption that $k_0, k_1, k_2, k_3$ \emph{are distinct from one another and none of them is zero}.

\NFolio{1}{649}We take as our starting point the function
\Weq{}{1}{w = (k_0 - k_2)(k_1 - k_3),}
which must be nonzero and which, for a real field $\mathfrak{K}$, is always real, since either $k_0, k_1, k_2, k_3$ are real or $k_0, k_2$ and $k_1, k_3$ form two conjugate imaginary pairs.

Under the cyclic permutation $(0, 1, 2, 3)$, $w$ changes sign. The square of $w$ is therefore a cyclic function, which by assumption is to be known. So, using the lowercase Latin letters $a, b, c \ldots$ to denote quantities in $\mathfrak{K}$, that is, rational quantities, we set
\Weq{e-1-188-2}{2}{w = 4\sqrt{c},}
and also note that any function of the $k$ that changes sign under the cyclic permutation $(0, 1, 2, 3)$ is the product of a rational quantity and $\sqrt{c}$.

All that remains, then, is to form enough cyclic functions to let us calculate the four quantities $k_0, k_1, k_2, k_3$ from them and express them algebraically in terms of independent rational quantities.

Now two more cyclic functions are
\[(k_0 - k_2)^2 + (k_1 - k_3)^2, \qquad \frac{(k_0 - k_2)^2 - (k_1 - k_3)^2}{(k_0 - k_2)(k_1 - k_3)},\]
so if $a, b$ are rational quantities, we get
\Weq{e-1-188-3}{3}{\begin{aligned}
(k_0 - k_2)^2 + (k_1 - k_3)^2 &= 8\,b \\
(k_0 - k_2)^2 - (k_1 - k_3)^2 &= 8\,a\sqrt{c}.
\end{aligned}}

But the three rational quantities $a, b, c$ are not independent of one another; by \Go{\Here-e-1-188-2}{(2)} and \Go{\Here-e-1-188-3}{(3)} they are related by
\Weq{e-1-188-4}{4}{b^2 = c\,(1 + a^2).}

From \Go{\Here-e-1-188-3}{(3)} we also get
\Weq{e-1-188-5}{5}{\begin{aligned}
k_0 - k_2 &= 2\sqrt{b + a\sqrt{c}} \\
k_1 - k_3 &= 2\sqrt{b - a\sqrt{c}},
\end{aligned}}
and the two square roots are related by
\Weq{e-1-188-6}{6}{\sqrt{c} = \sqrt{b + a\sqrt{c}}\; \sqrt{b - a\sqrt{c}}.}

If we further let $C$ and $B$ denote two more rational quantities, we have
\Weq{}{7}{\Folio{1}{650}\begin{aligned}k_0+k_1+k_2+k_3 &= 4\,C,\\ k_0-k_1+k_2-k_3 &= 4\,B\sqrt{c},\end{aligned}}
and thus
\Weq{}{8}{\begin{aligned}k_0+k_2 &= 2\,(C+B\sqrt{c}),\\ k_1+k_3 &= 2\,(C-B\sqrt{c});\end{aligned}}
by \Go{\Here-e-1-188-5}{(5)} this gives
\Weq{e-1-188-9}{9}{\begin{aligned}k_0 &= C+B\sqrt{c}+\sqrt{b+a\sqrt{c}}\\ k_1 &= C-B\sqrt{c}+\sqrt{b-a\sqrt{c}}\\ k_2 &= C+B\sqrt{c}-\sqrt{b+a\sqrt{c}}\\ k_3 &= C-B\sqrt{c}-\sqrt{b-a\sqrt{c}}.\end{aligned}}

Conversely, it is also easy to show that these quantities are the roots of a cyclic biquadratic equation. For if for short we set
\Weq{}{10}{r = \sqrt{c}, \quad \varrho = \sqrt{b+a\sqrt{c}}, \quad \varrho' = \sqrt{b-a\sqrt{c}},}
so that by \Go{\Here-e-1-188-6}{(6)}
\[r = \varrho\varrho', \quad \varrho^2 = b+ar, \quad \varrho'^2 = b-ar,\]
then we can express any rational function of $k_0, k_1, k_2, k_3$ as a linear function of the six radicals
\[1, \quad r, \quad \varrho, \quad \varrho', \quad r\varrho, \quad r\varrho'\]
with rational coefficients. The cyclic permutation $(k_0, k_1, k_2, k_3)$ corresponds to the interchange
\[\begin{array}{lll}
r, & \varrho, & \varrho',\\
-r, & \varrho', & -\varrho,
\end{array}\]
and if we repeat this interchange, we see that a cyclic function of the $k$ cannot change when the following interchanges are made in its linear representation in terms of these six quantities:
\[\begin{array}{llllll}
1, & r, & \varrho, & \varrho', & r\varrho, & r\varrho'\\
1, & -r, & \varrho', & -\varrho, & -r\varrho', & r\varrho\\
1, & r, & -\varrho, & -\varrho', & -r\varrho, & -r\varrho'\\
1, & -r, & -\varrho', & \varrho, & r\varrho', & -r\varrho.
\end{array}\]
Adding the four expressions we get in this way gives us a rational expression for the cyclic function of the $k$.

To form the biquadratic equation whose roots are the $k$, it is best to introduce $k - C = x$ as the
\NFolio{1}{651}unknown. A simple calculation then gives the equation
\Weq{e-1-188-11}{11}{x^4 - 2\,(B^2c + b)\,x^2 - 4\,B\,a\,c\,x + B^4c^2 - 2\,B^2bc + c = 0.}

But the representation of the $k$ by formulas \Go{\Here-e-1-188-9}{(9)} is not altogether satisfactory yet, since relation \Go{\Here-e-1-188-4}{(4)} still holds between the rational quantities $a$, $b$, $c$ that appear in it, and we want a representation in terms of independent quantities.

There is one special case to settle first, namely $b = 0$, which gives $a = i$. Formulas \Go{\Here-e-1-188-9}{(9)} then give
\[\begin{aligned}
k_0 &= C + B\sqrt{c} + \frac{1+i}{\sqrt{2}}\sqrt[4]{c}\\
k_1 &= C - B\sqrt{c} + \frac{1-i}{\sqrt{2}}\sqrt[4]{c}\\
k_2 &= C + B\sqrt{c} - \frac{1+i}{\sqrt{2}}\sqrt[4]{c}\\
k_3 &= C - B\sqrt{c} - \frac{1-i}{\sqrt{2}}\sqrt[4]{c},
\end{aligned}\]
and the biquadratic equation \Go{\Here-e-1-188-11}{(11)} becomes
\[x^4 - 2\,B^2c\,x^2 - 4\,i\,B\,c\,x + B^4c^2 + c = 0.\]

But this case belongs here only if $i$ is contained in the field $\mathfrak{K}$, so never for real fields.

If, however, $b$ does not vanish, we introduce a new rational quantity $h$ by setting
\[b = h\,(1 + a^2), \quad c = h^2\,(1 + a^2).\]
This makes relation \Go{\Here-e-1-188-4}{(4)} hold identically, and if we replace $Bh$ by $B$, formulas \Go{\Here-e-1-188-9}{(9)} give
\Weq{e-1-188-12}{12}{\begin{aligned}
k_0 &= C + B\sqrt{1+a^2} + \sqrt{h\,\bigl(1+a^2+a\sqrt{1+a^2}\bigr)}\\
k_1 &= C - B\sqrt{1+a^2} + \sqrt{h\,\bigl(1+a^2-a\sqrt{1+a^2}\bigr)}\\
k_2 &= C + B\sqrt{1+a^2} - \sqrt{h\,\bigl(1+a^2+a\sqrt{1+a^2}\bigr)}\\
k_3 &= C - B\sqrt{1+a^2} - \sqrt{h\,\bigl(1+a^2-a\sqrt{1+a^2}\bigr)}.
\end{aligned}}

This expression for $k_0$ has the further advantage that, however we choose the signs of the square roots it contains, it gives only four different values.

\NFolio{1}{652}In Abel we find a somewhat different expression for $k_0$, namely
\[k_0 = C + B\sqrt{1+e^2} + \sqrt{h\left(1+e^2+\sqrt{1+e^2}\right)},\]
which follows from \Go{\Here-e-1-188-12}{(12)} if we set $a = 1:e$ and then replace $B$ and $h$ by $Be$ and $he^2$. The expression \Go{\Here-e-1-188-12}{(12)} is thus more general in that it also covers the special case $a=0$, in which the biquadratic equation splits into two quadratic equations.

To express a root of a metacyclic equation of the $5^{\text{th}}$ degree, then, we substitute these expressions for $k_0, k_1, k_2, k_3$ into formula \Go{\Here-e-1-186-9}{(9) of \S~186}. If we take $g=2$, the exponents $r_0, r_1, r_2, r_3$ are congruent, in order, to 1, 2, 4, 8, and hence equal to 1, 2, 4, 3. So if we set, as in \Go{\Here-s-1-185}{\S~185},
\[\begin{aligned}
\tau_0 &= \sqrt[5]{k_0}, & \tau_1 &= \sqrt[5]{k_1} \\
\tau_2 &= \sqrt[5]{k_2}, & \tau_3 &= \sqrt[5]{k_3,}
\end{aligned}\]
we get
\Weq{}{13}{\begin{aligned}
\xi = A &+ K_0\, \tau_0^3\tau_1^4\tau_2^2\tau_3 + K_1\, \tau_1^3\tau_2^4\tau_3^2\tau_0 \\
        &+ K_2\, \tau_2^3\tau_3^4\tau_0^2\tau_1 + K_3\, \tau_3^3\tau_0^4\tau_1^2\tau_2.
\end{aligned}}

The coefficients in this expression, $K_0, K_1, K_2, K_3$, are rational functions of $k_0, k_1, k_2, k_3$ that are themselves permuted cyclically when the $k$ are permuted cyclically. According to Abel, we are to set
\[K_0 = A_1 + A_2 k_0 + A_3 k_2 + A_4 k_0 k_2,\]
with $A_1, A_2, A_3, A_4$ rational; but this is not general enough, because there is a linear relation between $k_0 k_2$, $k_0$ and $k_2$ that is easy to derive from \Go{\Here-e-1-188-12}{(12)}. The simplest course is to express the $k$ in terms of the three radicals
\[\begin{aligned}
r &= \sqrt{1+a^2}, & \varrho &= \sqrt{h\left(1+a^2+a\sqrt{1+a^2}\right)} \\
\varrho' &= \sqrt{h\left(1+a^2-a\sqrt{1+a^2}\right)}, & \varrho\varrho' &= hr.
\end{aligned}\]

We can express the radical $\varrho'$ linearly in terms of $r\varrho$ and $\varrho$, as we see from the formula
\[hr^2\varrho' = r\varrho\varrho'^2\]
if on the right we substitute for $\varrho'^2$ its expression in terms of $r$ and remember that $r^2$ is rational. Thus if, in place of the cyclic permutation of the $k$, we make the interchange
\[\begin{pmatrix}
r, & \varrho, & \varrho' \\
-r, & \varrho', & -\varrho
\end{pmatrix}\]
\NFolio{1}{653}and let $A_1$, $A_2$, $A_3$, $A_4$ denote rational quantities, we get
\Weq{}{14}{\begin{aligned}
K_0 &= A_1 + A_2 r + A_3 \varrho + A_4 r\varrho\\
K_1 &= A_1 - A_2 r + A_3 \varrho' - A_4 r\varrho'\\
K_2 &= A_1 + A_2 r - A_3 \varrho -A_4r\varrho\\
K_3 &= A_1 - A_2 r -A_3\varrho'+A_4r\varrho'.
\end{aligned}\Sic{1x171}\Sic{1x170}}

These quantities $K_0$, $K_1$, $K_2$, $K_3$ are themselves the roots of a cyclic biquadratic equation. Their form is only seemingly more general than that of the $k$; for if we put $K_0$ in the form
\[K_0 = A_1 + A_2 r + \sqrt{\varrho^2(A_3+A_4 r)^2},\]
we recognize the form of $k_0$ in \Go{\Here-e-1-188-9}{(9)} again, with different $a$, $b$, $c$, of course.

\UnitStart{u-1-corr}{1}{Corrections}{Volume I, Corrections}
\begingroup\Corrections
\NextFolio{1}{654}
\CorrHead{Corrections.}

\Errat{Page \Go{\Here-f-1-182}{182}, in the formula, line 12, read $x_m$ instead of $x_n$.}
\Errat{Page \Go{\Here-f-1-347}{347}, in the formula, line 24, read $(2x^2+1)^2$ instead of $(2x^2-1)^2$.}
\par\endgroup

\bookmark[dest=en-u-2-front,level=1]{Volume II (1896)}%
\UnitStart{u-2-front}{2}{Title page and preface}{Volume II, Title and preface}
\TitleLeaf{page}{\begin{center}\NFolio{2}{III}{\LARGE LEHRBUCH}\\[21pt]
{\small DER}\\[21pt]
{\Huge \Wide{ALGEBRA}.}\\[9pt]
{\large [Textbook of Algebra]}\\[26pt]
{\large \textsc{By}}\\[21pt]
{\LARGE HEINRICH WEBER,}\\[4pt]
{\footnotesize PROFESSOR OF MATHEMATICS AT THE UNIVERSITY OF STRASSBURG.}\\[21pt]
\rule{2.5cm}{0.4pt}\\[21pt]
{\large \Wide{IN TWO VOLUMES}.}\\[14pt]
\rule{2cm}{0.4pt}\\[11pt]
{\large \textbf{SECOND VOLUME.}}\\[62pt]
\rule{.62\linewidth}{.6pt}\\[14pt]
{\Large BRAUNSCHWEIG,}\\[5pt]
{\small PRINTED AND PUBLISHED BY FRIEDRICH VIEWEG AND SON.}\\[5pt]
{\Large 1896.}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{2}{IV}\rule{.36\linewidth}{0.4pt}\\[3pt]
\Wide{All rights reserved.}\\[1pt]
\rule{.36\linewidth}{0.4pt}
\end{center}}
\PrefaceHead{PREFACE TO THE SECOND VOLUME.}
\NFolio{2}{V}In keeping with the intention announced in the preface to the first volume, I can today present the second volume of my Lehrbuch der Algebra to the public. The plan laid out there has been carried through in its essential points. In the applications I have tried to choose problems that have already acquired an interest of their own in other fields, in geometry or the theory of functions, and that at the same time illustrate the main points of algebraic theory in as many different ways as possible.

I have carried the application of the theory of algebraic numbers as far as the theory of cyclotomic numbers. If life and the strength to work hold out, I hope in a continuation of this work to present the further applications to the field of elliptic functions, only some of which are contained in my book ``Elliptische Functionen und algebraische Zahlen''.

While preparing the second volume and seeing it through the press, I again had the help and advice of the friends I named in the preface to the first edition. But the first volume has already made many a new friend as well, who has furthered my work with suggestions and advice. I thank them all here and ask them to continue to take an interest in the work.

\smallskip

Strassburg, July 1896.

\Signed{The Author.}

\UnitStart{u-2-toc}{2}{Weber’s table of contents}{Volume II, Contents}
\TocHead{\NFolio{2}{VII}Contents of the second volume.}
\TocBook{First Book.}{Groups.}
\TocChap{First Chapter.}{General group theory.}{c-2-1}
\TocSec{2}{1}{Definition of groups}{3}
\TocSec{2}{2}{The divisors of finite groups}{7}
\TocSec{2}{3}{Normal divisors of a group}{10}
\TocSec{2}{4}{Composition of the parts}{12}
\TocSec{2}{5}{Multiple isomorphism}{15}
\TocSec{2}{6}{The composition series and the theorem of C. Jordan}{17}
\TocSec{2}{7}{Further theorems on the composition series}{24}
\TocSec{2}{8}{Metacyclic groups}{27}
\TocChap{Second Chapter.}{Abelian groups.}{c-2-2}
\TocSec{2}{9}{Representation of Abelian groups by a basis}{32}
\TocSec{2}{10}{The invariants of Abelian groups}{39}
\TocSec{2}{11}{Group characters}{43}
\TocSec{2}{12}{Divisors of an Abelian group. Reciprocal groups}{48}
\TocSec{2}{13}{The genera in an Abelian group}{52}
\TocSec{2}{14}{Indices for an odd prime power as modulus}{54}
\TocSec{2}{15}{Indices for a power of 2 as modulus}{58}
\TocSec{2}{16}{The groups of number classes for a composite modulus}{60}
\TocChap{Third Chapter.}{The group of cyclotomic fields.}{c-2-3}
\TocSec{2}{17}{The resolvents of the theory of cyclotomy}{63}
\TocSec{2}{18}{Cyclotomic fields}{67}
\TocSec{2}{19}{Primary and nonprimary divisors of the group $\mathfrak{N}$}{72}
\TocSec{2}{20}{The cyclotomic periods}{74}
\TocSec{2}{21}{Cyclotomic fields with given group}{79}
\TocSec{2}{22}{Determination of the group $\mathfrak{A}$}{92}
\TocChap{\NFolio{2}{VIII}Fourth Chapter.}{Cubic and biquadratic Abelian fields.}{c-2-4}
\TocSec{2}{23}{Cubic cyclotomic fields}{94}
\TocSec{2}{24}{Biquadratic cyclotomic fields}{101}
\TocSec{2}{25}{Cubic Abelian equations}{107}
\TocSec{2}{26}{Biquadratic Abelian equations}{110}
\TocChap{Fifth Chapter.}{Constitution of general groups.}{c-2-5}
\TocSec{2}{27}{Forming groups after Cayley}{114}
\TocSec{2}{28}{The relation of general groups to permutation groups}{117}
\TocSec{2}{29}{Sylow's first theorem}{121}
\TocSec{2}{30}{Sylow's second theorem}{125}
\TocSec{2}{31}{Groups of order $p^\alpha$}{127}
\TocSec{2}{32}{A theorem of Frobenius}{129}
\TocSec{2}{33}{Groups of order $p^{\alpha} q$}{134}
\TocSec{2}{34}{Simple groups}{136}
\TocSec{2}{35}{Groups of order $pq$}{140}
\TocSec{2}{36}{Bounds for the index of a divisor of the symmetric permutation group}{143}
\TocBook{Second Book.}{Linear groups.}
\TocChap{Sixth Chapter.}{Groups of linear substitutions.}{c-2-6}
\TocSec{2}{37}{Linear substitutions and their composition}{151}
\TocSec{2}{38}{Substitution of the ratios}{158}
\TocSec{2}{39}{Permutations as linear substitutions}{159}
\TocSec{2}{40}{The invariants of finite groups of linear substitutions}{161}
\TocSec{2}{41}{Hilbert's theorem}{165}
\TocSec{2}{42}{Finiteness of the system of invariants of a finite group of linear substitutions}{168}
\TocSec{2}{43}{The form problem}{171}
\TocSec{2}{44}{Klein's extension of the fundamental algebraic problem}{176}
\TocSec{2}{45}{Influence of relative invariants}{177}
\TocSec{2}{46}{The extended concept of an invariant}{179}
\TocSec{2}{47}{Normal forms}{181}
\TocChap{Seventh Chapter.}{Groups of binary linear substitutions.}{c-2-7}
\TocSec{2}{48}{Ternary orthogonal substitutions}{184}
\TocSec{2}{49}{Linear fractional substitutions}{189}
\TocSec{2}{50}{\NFolio{2}{IX}Reality conditions}{193}
\TocSec{2}{51}{Finite groups of linear fractional substitutions. Poles of the groups}{195}
\TocSec{2}{52}{The different kinds of possible groups}{199}
\TocSec{2}{53}{Transformation of the substitutions of $G$ to simple forms}{203}
\TocSec{2}{54}{The fundamental forms}{205}
\TocChap{Eighth Chapter.}{The polyhedral groups.}{c-2-8}
\TocSec{2}{55}{The cyclic groups and the dihedral groups}{209}
\TocSec{2}{56}{The tetrahedral group}{212}
\TocSec{2}{57}{The octahedral group}{216}
\TocSec{2}{58}{The icosahedral group}{220}
\TocSec{2}{59}{The divisors of the icosahedral group}{227}
\TocSec{2}{60}{The fundamental forms of the icosahedral group}{230}
\TocSec{2}{61}{The invariants of the icosahedron}{232}
\TocSec{2}{62}{Polyhedral groups of the second kind. Crystallographic groups}{234}
\TocChap{Ninth Chapter.}{Congruence groups.}{c-2-9}
\TocSec{2}{63}{Function congruences}{242}
\TocSec{2}{64}{Congruence fields}{245}
\TocSec{2}{65}{Congruence groups in the field $\mathfrak{E}$}{250}
\TocSec{2}{66}{Simplicity of the group $E$}{254}
\TocSec{2}{67}{Congruence fields of the second degree}{259}
\TocSec{2}{68}{The real linear congruence group $L_p$}{261}
\TocSec{2}{69}{Imaginary form of the group $L_p$}{266}
\TocSec{2}{70}{Divisors of the group $L_p$ whose order is divisible by $p$}{271}
\TocSec{2}{71}{Divisors of the group $L_p$ whose order is not divisible by $p$}{273}
\TocSec{2}{72}{Constitution of the group $L_7$ of order 168}{282}
\TocBook{Third Book.}{Applications of group theory.}
\TocChap{Tenth Chapter.}{General theory of metacyclic equations.}{c-2-10}
\TocSec{2}{73}{The resolvents of the composition series}{289}
\TocSec{2}{74}{Metacyclic equations}{292}
\TocSec{2}{75}{Metacyclic equations whose degree is a power of a prime}{297}
\TocSec{2}{76}{Representation of the Abelian group $Q$}{298}
\TocSec{2}{77}{Analytic representation of the permutations}{299}
\TocSec{2}{78}{Representation of the metacyclic group $P$}{301}
\TocSec{2}{79}{Ternary linear congruence group for the modulus 2}{306}
\TocSec{2}{80}{Resolvents of the equation of degree 8}{308}
\TocSec{2}{81}{\NFolio{2}{X}The triple systems of the resolvents}{310}
\TocSec{2}{82}{Application to equations of degree $8$}{313}
\TocSec{2}{83}{Metacyclic equations of degree $8$}{314}
\TocSec{2}{84}{Biquadratic equations}{319}
\TocChap{Eleventh Chapter.}{The points of inflection of a curve of the third order.}{c-2-11}
\TocSec{2}{85}{Ternary forms and algebraic curves}{322}
\TocSec{2}{86}{Singular points. Points of inflection. Double tangents}{324}
\TocSec{2}{87}{Fundamental covariants of a ternary form}{327}
\TocSec{2}{88}{The Hessian curve}{329}
\TocSec{2}{89}{Inflection points of a curve of the third order}{331}
\TocSec{2}{90}{Transformation of the cubic form into its canonical form}{333}
\TocSec{2}{91}{The invariants of the curve of the third order and the biquadratic equation}{336}
\TocSec{2}{92}{Triple equations}{342}
\TocSec{2}{93}{The group of the triple equations}{344}
\TocSec{2}{94}{Reality of the roots of triple equations}{348}
\TocChap{Twelfth Chapter.}{The double tangents of a curve of the fourth order.}{c-2-12}
\TocSec{2}{95}{Number of the double tangents of a curve of the fourth order}{351}
\TocSec{2}{96}{Steiner's complexes}{357}
\TocSec{2}{97}{Complex pairs and complex triples}{363}
\TocSec{2}{98}{Aronhold's systems of seven}{367}
\TocSec{2}{99}{The Hesse-Cayley algorithm for denoting the double tangents}{369}
\TocSec{2}{100}{Rational determination of the curve from a complete system of seven}{374}
\TocSec{2}{101}{The Galois group of the double tangent problem}{380}
\TocSec{2}{102}{Representation of the group}{384}
\TocSec{2}{103}{Simplicity of the group of the double tangent problem}{387}
\TocSec{2}{104}{Reality of the double tangents}{391}
\TocSec{2}{105}{Proof of the existence of the four cases}{398}
\TocChap{Thirteenth Chapter.}{General theory of the equation of the fifth degree.}{c-2-13}
\TocSec{2}{106}{Statement of the question}{403}
\TocSec{2}{107}{Lüroth's theorem}{404}
\TocSec{2}{108}{Resolvents with one parameter}{407}
\TocSec{2}{109}{Group of the resolvents with one parameter}{410}
\TocSec{2}{110}{The icosahedral equation}{415}
\TocSec{2}{111}{The resolvents of the icosahedral equation}{419}
\TocSec{2}{112}{The principal resolvent of the fifth degree}{422}
\TocSec{2}{113}{\NFolio{2}{XI}Resolvents of the sixth degree}{426}
\TocSec{2}{114}{On the solution of the icosahedral equation by transcendental functions}{429}
\TocChap{Fourteenth Chapter.}{Groups of linear ternary substitutions.}{c-2-14}
\TocSec{2}{115}{Ternary linear substitution group of order 168}{433}
\TocSec{2}{116}{Poles and axes of ternary groups}{438}
\TocSec{2}{117}{Application to the group $G_{168}$. Sevenfold poles}{442}
\TocSec{2}{118}{The principal axes}{444}
\TocSec{2}{119}{The three- and sixfold poles}{448}
\TocSec{2}{120}{The configuration of the group $G_{168}$}{451}
\TocSec{2}{121}{Invariant curves of the group $G_{168}$}{453}
\TocSec{2}{122}{The first invariant of the group $G_{168}$ and the fundamental curve}{454}
\TocSec{2}{123}{The higher invariants}{459}
\TocSec{2}{124}{The full system of invariants}{461}
\TocChap{Fifteenth Chapter.}{The form problem of the group $G_{168}$ and the theory of equations of the seventh degree.}{c-2-15}
\TocSec{2}{125}{The resolvents of the form problem}{466}
\TocSec{2}{126}{Reduction of the general resolvent of the seventh degree to the special one}{471}
\TocSec{2}{127}{Permutation group of order 168 on seven digits}{473}
\TocSec{2}{128}{Equations of the seventh degree with a group of order 168}{476}
\TocSec{2}{129}{Contragredient groups}{478}
\TocSec{2}{130}{Solution of the equation of the seventh degree with the group $P_{168}$ by the form problem of the group $G_{168}$}{481}
\TocSec{2}{131}{Possibility of determining the functions $X_1, X_2, X_3$}{484}
\TocBook{Fourth Book.}{Algebraic numbers.}
\TocChap{Sixteenth Chapter.}{Numbers and functionals of an algebraic field.}{c-2-16}
\TocSec{2}{132}{Definition of the algebraic numbers}{489}
\TocSec{2}{133}{Integral algebraic numbers}{490}
\TocSec{2}{134}{Algebraic fields}{493}
\TocSec{2}{135}{Integral functions in an algebraic field}{495}
\TocSec{2}{136}{The functionals of an algebraic field $\Omega$ and the extended field $\overline{\Omega}$}{499}
\TocSec{2}{137}{Integral functionals}{504}
\TocSec{2}{138}{Divisibility. Associated functionals. Units}{509}
\TocSec{2}{139}{Greatest common divisor}{512}
\TocSec{2}{140}{\NFolio{2}{XII}Prime functionals in the field $\Omega$}{515}
\TocSec{2}{141}{Decomposition of the integral and fractional functionals into prime factors}{516}
\TocSec{2}{142}{Integral functions in the field $\overline{\Omega}$}{520}
\TocSec{2}{143}{The prime factors of the numbers of the field $\Omega$}{523}
\TocChap{Seventeenth Chapter.}{Theory of algebraic fields.}{c-2-17}
\TocSec{2}{144}{Basis of an algebraic number field. Discriminants}{527}
\TocSec{2}{145}{The minimal basis and the field discriminant}{529}
\TocSec{2}{146}{The bases of the functionals}{532}
\TocSec{2}{147}{The absolute norms of the functionals}{536}
\TocSec{2}{148}{Complete system of residues for a modulus}{539}
\TocSec{2}{149}{Congruences}{541}
\TocSec{2}{150}{Fermat's theorem}{544}
\TocSec{2}{151}{Dedekind's ideals}{547}
\TocSec{2}{152}{Equivalence}{552}
\TocSec{2}{153}{The class number of the field $\Omega$}{554}
\TocSec{2}{154}{The group of the ideal classes}{557}
\TocChap{Eighteenth Chapter.}{Discriminants.}{c-2-18}
\TocSec{2}{155}{Minimum of a quadratic form}{559}
\TocSec{2}{156}{Application to algebraic fields}{566}
\TocSec{2}{157}{Prime factors of the natural primes}{569}
\TocSec{2}{158}{Dedekind's theorem on the field discriminant}{578}
\TocChap{Nineteenth Chapter.}{Relation of a field to its divisors.}{c-2-19}
\TocSec{2}{159}{Relative norms}{583}
\TocSec{2}{160}{Prime ideals in the relatively normal field}{588}
\TocSec{2}{161}{Primitive roots of the prime ideals}{591}
\TocSec{2}{162}{The partial fundamental ideal}{593}
\TocSec{2}{163}{The ideals in the divisors of the field $\Omega$}{597}
\TocChap{Twentieth Chapter.}{Quadratic fields.}{c-2-20}
\TocSec{2}{164}{Basis of a quadratic field}{601}
\TocSec{2}{165}{The prime ideals in $\Omega$}{603}
\TocSec{2}{166}{Functionals in the quadratic field and quadratic irrational numbers}{607}
\TocSec{2}{167}{Equivalent functionals and equivalent numbers}{610}
\TocSec{2}{168}{Composition of the quadratic irrational numbers}{613}
\TocChap{\NFolio{2}{XIII}Twenty-first Chapter.}{Cyclotomic fields.}{c-2-21}
\TocSec{2}{169}{Decomposition of the prime $q$ in the cyclotomic field $\Omega_{q^\varkappa}$}{617}
\TocSec{2}{170}{Minimal basis of the field $\Omega_m$}{620}
\TocSec{2}{171}{The prime ideals in the field $\Omega_m$}{622}
\TocSec{2}{172}{The conjugate prime ideals}{623}
\TocSec{2}{173}{Representation of the prime factors of $p$}{628}
\TocSec{2}{174}{Kummer's theorem}{632}
\TocSec{2}{175}{The roots of unity in the field $\Omega_m$}{638}
\TocSec{2}{176}{The real field $H_m$ contained in $\Omega_m$}{641}
\TocSec{2}{177}{The prime ideals of the field $H_m$}{643}
\TocSec{2}{178}{The units of the field $H_m$}{645}
\TocChap{Twenty-second Chapter.}{Abelian fields and cyclotomic fields.}{c-2-22}
\TocSec{2}{179}{Simple Abelian fields}{648}
\TocSec{2}{180}{The resolvents}{651}
\TocSec{2}{181}{Preparation for the proof}{654}
\TocSec{2}{182}{Proof of the first lemma for an odd $m$}{659}
\TocSec{2}{183}{Proof of the second lemma for an odd $m$}{666}
\TocSec{2}{184}{Preliminaries concerning the case of an even $m$}{667}
\TocChap{Twenty-third Chapter.}{Class number.}{c-2-23}
\TocSec{2}{185}{Dirichlet's theorem on the units}{670}
\TocSec{2}{186}{Systems of independent units and systems of exponents of the units}{677}
\TocSec{2}{187}{Fundamental systems of units}{681}
\TocSec{2}{188}{Reduced numbers}{684}
\TocSec{2}{189}{Bounds for the number of integers of the field $\Omega$ divisible by an ideal}{686}
\TocSec{2}{190}{Determination of the volume}{690}
\TocSec{2}{191}{Theorems from the theory of series}{694}
\TocSec{2}{192}{Application to the determination of the class number}{701}
\TocChap{Twenty-fourth Chapter.}{Class number of the cyclotomic fields.}{c-2-24}
\TocSec{2}{193}{Representation of the class number in the cyclotomic field $\Omega_m$}{705}
\TocSec{2}{194}{Determination of the sums $X$}{708}
\TocSec{2}{195}{On the class number in the real field contained in $\Omega_m$}{711}
\TocSec{2}{196}{Class number in the field of the eighth roots of unity}{717}
\TocSec{2}{197}{Recurrent calculation of the class number in the field $\Omega_m$ when $m$ is a power of 2}{719}
\TocSec{2}{198}{The class number factor $A$}{722}
\TocSec{2}{199}{The class number factor $B$}{726}
\TocSec{2}{200}{\NFolio{2}{XIV}Normal units in $H_m$}{728}
\TocSec{2}{201}{Fundamental system of units of the field $H_m$}{735}
\TocSec{2}{202}{Positive units}{742}
\TocChap{Twenty-fifth Chapter.}{Transcendental numbers.}{c-2-25}
\TocSec{2}{203}{Countable sets}{745}
\TocSec{2}{204}{Uncountable sets}{748}
\TocSec{2}{205}{Transcendence of the number $e$}{751}
\TocSec{2}{206}{Transcendence of the number $\pi$}{756}
\TocSec{2}{207}{Lindemann's general theorem on the exponential function}{760}
\TocBook{}{Supplements.}
\TocLine{2}{I. Irreducibility of the cyclotomic equation}{769}
\TocLine{2}{II. The irreducibility of the cyclotomic equation and the theorem on the primes contained in a linear form}{777}
\TocLine{2}{Index to Volumes I and II}{785}
\TocLine{2}{Corrections}{795}

\UnitStart{c-2-1}{2}{Chapter 1. General group theory.}{Volume II, Chapter 1}
\NextFolio{2}{1}\BookHead{First Book.}{Groups.}
\NextFolio{2}{3}\ChapterHead{First Chapter.}{General group theory.}
\WSec{2}{1}{Definition of groups.}{Definition of groups.}
\noindent In Vol. I, in our study of permutations, we became acquainted with the concept of a group and made important algebraic applications of it. Our next task, then, must be to give this concept, so very important throughout modern mathematics, a more general form and to learn the laws that govern it. We begin with the following definition:

A system $P$ of things (elements) of any kind is a group if the following assumptions are satisfied:

1. \emph{A rule is given by which a first and a second element of the system determine a unique third element of the same system.}

If $a$ is the first element, $b$ the second, and $c$ the third, we write symbolically
\[ab = c, \quad c = ab,\]
and say that $c$ is \emph{composed} of $a$ and $b$, and that $a$ and $b$ are the \emph{components} of $c$.

In this composition we do not in general assume the commutative law; that is, $ab$ may differ from $ba$. On the other hand,

2. \emph{we assume the associative law,} that is, if $a, b, c$ are any three elements of $P$, then
\[(ab)c = a(bc),\]
\NFolio{2}{4}and it follows by complete induction that we always get the same result if, in any finite sequence of elements of $P$, $a, b, c, d \ldots$, we first compose two adjacent elements, then again two adjacent elements, and so on, until the whole sequence has been reduced to a single element, denoted by $abcd \ldots$. For example:
\[\begin{aligned}
abcd &= (ab)cd = [(ab)c]d = (ab)(cd)\\
&= a(bc)d = [a(bc)]d = a[(bc)d]\\
&= ab(cd) = (ab)(cd) = a[b(cd)]\footnotemark{}.
\end{aligned}\]
\footnotetext{Cf. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, \S~2.}

3. \emph{We assume that if $ab = ab'$ or $ab = a'b$, then necessarily $b = b'$ in the first case and $a = a'$ in the second.}

If $P$ comprises a finite number of elements, the group is called \emph{finite} and the number of its elements its \Example{55}\emph{order}.

For finite groups, 1, 2, and 3 have the following \emph{consequence:}

4. \emph{If any two of the three elements $a, b, c$ of $P$ are given, the third can always be determined in one and only one way so that}
\[ab = c\]
\emph{holds.}

For if $a, b$ are the given elements, assertion 4 is the same as 1. But if $a$ and $c$ are given, let the second component $b$ in the composite $ab$ run through the whole system $P$, whose order is $= n$. Then by 1 and 3 the composites $ab$ are all distinct elements of $P$, and since their number is $= n$, all the elements of $P$, including $c$, must occur among them. We reason in the same way if $b$ and $c$ are given, letting $a$ run through the whole system $P$.

For infinite groups we can no longer reason in this way. \emph{For infinite groups, then, property 4 is added as a requirement to the definition.}

\NFolio{2}{5}In the permutation groups considered in Vol. I it is easy to recognize the features of the general concept of a group.

We first draw a few quite general conclusions from this definition.

By 4, for every given $b$ there is \emph{one} element $e$ in $P$ that satisfies the condition
\Weq{e-2-1-1}{1}{eb = b,}
and this $e$ is independent of $b$; for \Go{\Here-e-2-1-1}{(1)} gives, for every $c$,
\[ebc = bc,\]
and by 4, $bc$ can be any element of $P$. Similarly there is an element $e'$ that satisfies, for every $b$, the condition
\Weq{e-2-1-2}{2}{be' = b.}
But this element $e'$ is no different from $e$; for if we put $b = e'$ in \Go{\Here-e-2-1-1}{(1)} and $b = e$ in \Go{\Here-e-2-1-2}{(2)}, it follows that
\[e e' = e', \quad e e' = e,\]
and hence
\[e = e'.\]

The element $e$ changes nothing when composed with any elements of $P$, and is called the \Example{36}\emph{identity of the group}.

In many cases it can simply be denoted by ``1'' without any risk of misunderstanding.

For each element $a$, by 4 there is a definite element $a^{-1}$ that satisfies the condition
\Weq{e-2-1-3}{3}{a^{-1} a = e.}
From \Go{\Here-e-2-1-3}{(3)}, \Go{\Here-e-2-1-1}{(1)}, and \Go{\Here-e-2-1-2}{(2)} it follows that
\[a^{-1} a a^{-1} = e a^{-1} = a^{-1} = a^{-1} e,\]
and consequently, by 3,
\Weq{}{4}{a a^{-1} = e.}

The two elements $a$, $a^{-1}$ are said to be \emph{inverse} or \emph{reciprocal} to one another.

In particular cases the commutative law may also hold for the composition of the elements of a group $P$; that is, for any two elements $a$, $b$ of the group we may have
\[a b = b a.\]

\NFolio{2}{6}5. \emph{Groups with this property are called commutative groups, or Abelian groups.}

If the elements of two groups
\[a, b, c, d \ldots\]
and
\[a', b', c', d' \ldots\]
correspond one-to-one in such a way that whenever $ab = c$, we also have $a'b' = c'$, the groups are called \emph{isomorphic}, and we have the obvious theorem that two groups isomorphic to a third are isomorphic to one another. Thus we may collect all groups isomorphic to one another into a class of groups that is itself a group, whose elements are the generic concepts we get by bringing the corresponding elements of the individual isomorphic groups together under a general concept. The individual groups isomorphic to one another are then to be understood as different representatives of a generic concept.

The properties of groups that come into consideration are of various kinds. They may belong to particular groups and be derived from the nature of the elements that make up the group, or from the nature of the law of composition. Or they may belong to groups as such, and must then follow solely from the definition of the concept of a group. The latter properties are shared by all isomorphic groups and may be called invariant properties of the group. If a comparison is allowed, one might recall the distinction between metric and projective properties in geometry.

Examples of the first kind of property, derived from the particular nature of the elements, are, in permutation groups, transitivity and intransitivity, primitivity and imprimitivity. The invariant properties include commutativity or noncommutativity, the order, the divisors and their index, and the normal divisors. It is these invariant properties that we must deal with first, the choice of representative of a class of isomorphic groups making no difference to their derivation.

\NextFolio{2}{7}\WSec{2}{2}{The divisors of finite groups.}{The divisors of finite groups.}
As we saw in Vol. I, it is an especially important question whether a part of the elements of a group is itself a group. For this it is necessary and sufficient that any two elements of this part, when composed, again give an element belonging to the same part. This smaller group is then called a \Example{156}\emph{divisor} (\emph{Theiler} or \emph{Divisor})\footnote{Also called a subgroup.} of the whole group. The identity element ``1'' forms a group by itself in every group and so is a divisor of every group.

We now restrict ourselves, as we shall do almost always from here on, to \emph{finite groups}. Let
\[P = 1, a_1, a_2 \ldots a_{n-1}\]
be a group of order $n$ with the elements $a_0 = 1$, $a_1$, $a_2 \ldots a_{n-1}$, and let
\[Q = 1, a_1, a_2 \ldots a_{\nu-1}\]
be a divisor of $P$ of order $\nu$. Every such divisor $Q$ must have the basic properties of a group and so certainly contains the identity element ``1'' and, with each of its elements $a_1$, the inverse element $a_1^{-1}$. If $\nu < n$, we call $Q$ a \emph{proper divisor} of $P$. If, then, $b$ is an element of $P$ not in $Q$, the elements
\[Q_1 = b, a_1 b, a_2 b \ldots a_{\nu-1} b\]
are all distinct (\Go{\Here-s-2-1}{\S~1}, 3) and none of them belongs to $Q$; for if, say, $a_1 b$ belonged to $Q$, then, since $Q$ is a group, $a_1^{-1} a_1 b = b$ would also have to belong to $Q$, contrary to the assumption.

If $Q$ and $Q_1$ do not yet exhaust the whole group $P$, we take one of the remaining elements, which we may call $c$, and form
\[Q_2 = c, a_1 c, a_2 c \ldots a_{\nu-1} c.\]
We readily see that the elements of $Q_2$ are all distinct not only from one another but also from the elements of $Q$ and
\NFolio{2}{8}$Q_1$. For if, say, $a_1 c = a_2 b$, it would follow that $c = a_1^{-1} a_2 b$; but $a_1^{-1} a_2$ belongs to $Q$ and is therefore identical with one of the elements $1, a_1, a_2 \ldots a_{\nu-1}$, so that $c$ would belong to $Q_1$, contrary to the assumption. We continue in this way to form the systems $Q, Q_1, Q_2 \ldots Q_{\mu-1}$, the last of which is to be
\[Q_{\mu-1} = g, a_1 g, a_2 g \ldots a_{\nu-1} g.\]
Then the systems $Q, Q_1, Q_2 \ldots Q_{\mu-1}$ must exhaust $P$, and since these systems contain only distinct elements, we have
\[n = \nu \mu,\]
or, in the form of a theorem:

1. \emph{The order of a group is divisible by the order of each of its divisors. The quotient $\mu = n : \nu$ is to be called the index of the divisor $Q$.}

As in the special case of permutation groups, we call the systems $Q_1, Q_2 \ldots Q_{\mu-1}$ the \emph{cosets} belonging to $Q$ and denote them by
\[Q_1 = Qb, \quad Q_2 = Qc \ldots Q_{\mu-1} = Qg,\]
so that we may also write symbolically
\Weq{e-2-2-1}{1}{P = Q + Qb + Qc + \cdots + Qg.}

Sometimes we shall also speak of the entire system $Q, Q_1 \ldots Q_{\mu-1}$ (including $Q$ itself) as a system of cosets, and thus call the representation \Go{\Here-e-2-2-1}{(1)} the \emph{decomposition of $P$ into a system of cosets}.

It also follows from the way the cosets are formed that if $b$, $c$ are any two elements of $P$, the two systems $Qb$ and $Qc$ either coincide entirely or have no element in common. For if $a_1 b = a_2 c$, where $a_1$, $a_2$ are two elements of $Q$, then for every other element $a$ of $Q$ we also have
\[a a_1 b = a a_2 c,\]
and as $a$ runs through the whole group $Q$, each of $a a_1$ and $a a_2$ also runs through the whole group $Q$, as we noted in \Go{\Here-s-2-1}{\S~1}; consequently $Qb$ and $Qc$ are identical.

As in Vol.~I, \Go{\Here-s-1-154}{\S~154}, 2, we can also decompose $P$ into cosets in the following way:
\[P = Q + b^{-1} Q + c^{-1} Q + \cdots + g^{-1} Q.\]

\NFolio{2}{9}The cosets do not have the defining properties of a group. For if the composition of two elements of $Q_1$ were to give another element of $Q_1$, we would have, say,
\[a_1 b a_2 b = a_3 b,\]
and so $a_1 b a_2 = a_3$, $b = a_1^{-1} a_3 a_2^{-1}$. Thus $b$ would belong to $Q$, contrary to the assumption.

The German name Nebengruppe (``side group''), then, is not to be taken literally.

Two divisors $Q$, $Q'$ of $P$ always have the element 1 in common. But they may have other elements in common as well, and these common elements form a group, which we shall denote by $R$. For if the elements $a$ and $b$ belong both to $Q$ and to $Q'$, then since $Q$ and $Q'$ are groups the same holds for the composite $ab$; thus $R$ is a group. We call this common group the \emph{greatest common divisor} of $Q$ and $Q'$ or, with a hint of geometry, the \emph{intersection of $Q$ and} $Q'$. It follows in the same way that the elements common to any number of divisors of $P$ form a group, which we likewise call the greatest common divisor or the intersection of all these groups.

In every group we can form divisors by the following procedure.

The identity element by itself is always a divisor.

If we denote the repeated composition of an element with itself by powers (with $a^0$ denoting the identity element), the sequence of elements
\[1,\ a,\ a^2,\ a^3 \ldots,\]
all of which belong to the group $P$, cannot consist entirely of distinct elements. If, then, the first element to recur is given by
\[a^\mu = a^{\mu+\alpha},\]
it follows that $a^\alpha = 1$ and that $\alpha$ is the least positive number that satisfies this condition. Then if $m = q\alpha$ is any multiple of $\alpha$, we have $a^m = 1$, and conversely, whenever $a^m = 1$, $m$ must be divisible by $\alpha$; otherwise we could write $m = q\alpha + \alpha'$, where $\alpha'$ is positive and less than $\alpha$, and we would have $a^{\alpha'} = 1$, contrary to the assumption
\NFolio{2}{10}that $\alpha$ is the least positive exponent for which $a^\alpha = 1$. We have
\[a^\mu = a^{\mu'}\]
if and only if $\mu \equiv \mu' \pmod{\alpha}$, and the exponents here may also be negative, with $a^{-r}$ denoting the $r^{\text{th}}$ power of the element $a^{-1}$ or the element inverse to $a^r$.

The sequence
\[A = 1,\ a,\ a^2 \ldots a^{\alpha-1}\]
then contains $\alpha$ distinct elements of $P$, and all powers of $a$ are represented. The elements $A$ obviously form a group of order $\alpha$, since the exponents simply add under composition. This group is a divisor of $P$, and so $\alpha$ is \emph{a divisor of $n$}. Thus for every element we have $a^n = 1$.

\emph{The group $A$ is called the period of the element $a$, and $\alpha$ is also called the \Example{56}order of the element $a$.}

\WSec{2}{3}{Normal divisors of a group.}{Normal divisors of a group.}
Suppose, as above, that $P$ is a group and $Q$ a divisor of $P$, and that $b$ is an element of $P$ not in $Q$. Then the coset $Qb$ is not a group. On the other hand, the system $b^{-1}Qb$, or, written out,
\[1,\ b^{-1}a_1 b,\ b^{-1}a_2 b \ldots b^{-1}a_{\nu-1} b,\]
certainly forms a group, because
\[b^{-1}a_1 b\cdot b^{-1}a_2 b = b^{-1}a_1 a_2 b,\]
and this group is isomorphic to $Q$. The group $b^{-1}Qb$ is called \emph{the group transformed by $b$}. If $b$ itself belongs to $Q$, then $b^{-1}Qb$ is identical with $Q$. Taking the various elements of $P$ for $b$, we get a whole family of such groups, which we call the \emph{divisors of $P$ conjugate to $Q$}, or simply \emph{conjugate groups}.

It may happen that all the conjugate divisors are identical. We have already seen with permutation groups that this case is especially important, and so we now introduce the following general definition:

\NFolio{2}{11}\emph{If $Q$ is a divisor of $P$ identical with all its conjugate divisors, then $Q$ is called a normal divisor of $P$}\footnote{Also called a distinguished or invariant subgroup.}.

The group consisting of the single element 1 is a normal divisor of every group. We also get a normal divisor by taking the greatest common divisor $R$ of all the divisors conjugate to any divisor $Q$ of $P$.

For we have already proved above that $R$, as the intersection of several divisors of $P$, is a group.

Now if
\Weq{e-2-3-1}{1}{Q,\ Q',\ Q'' \ldots}
are the divisors of $P$ conjugate to $Q$, and $b$ is any element of $P$, then the system of groups
\Weq{e-2-3-2}{2}{b^{-1}Qb,\ b^{-1}Q'b,\ b^{-1}Q''b \ldots}
is no different from the system \Go{\Here-e-2-3-1}{(1)}. But if $R$ is the intersection of the groups \Go{\Here-e-2-3-1}{(1)}, then $b^{-1}Rb$ is the intersection of \Go{\Here-e-2-3-2}{(2)}, and consequently $R$ is identical with $b^{-1}Rb$, that is, $R$ is a normal divisor of $P$.

If $N$ is a normal divisor of any group $P$, and $b$ is any element of $P$, then
\Weq{}{3}{b^{-1}Nb = N \quad \text{or} \quad Nb = bN.}

If $P$ has order $n$ and $N$ has order $\nu$ and index $\mu$, so that $n = \mu\nu$, then we can choose the $\mu$ elements $1, b_1 \ldots b_{\mu-1}$ so as to get the decomposition of $P$ into the cosets
\[\begin{aligned}
P &= N + Nb_1 + Nb_2 + \cdots + Nb_{\mu-1} \\
  &= N + b_1 N + b_2 N + \cdots + b_{\mu-1} N.
\end{aligned}\]
Thus the system of cosets is
\Weq{e-2-3-4}{4}{N,\ N_1 = Nb_1 = b_1 N,\ N_2 = Nb_2 = b_2 N \ldots,\quad N_{\mu-1} = Nb_{\mu-1} = b_{\mu-1} N.}

If $a$ is any element of $N$, then $Na$ is identical with $N$, so $Nab$ is also identical with $Nb$; and since every element $c$ of $P$ occurs in $N$ or in one of its cosets, and hence has the form $ab_k$, $Nc = cN$ must coincide with one of the systems \Go{\Here-e-2-3-4}{(4)}.

\NFolio{2}{12}We mention one more theorem, whose truth follows immediately from the isomorphism of transformed groups:

\emph{If $Q$ is a divisor of $P$ and $R$ is a divisor of $Q$, then, if $Q'$ and $R'$ are formed from $Q$ and $R$ by transforming them by the same element of $P$, $R'$ is also a divisor of $Q'$, and if $R$ is a normal divisor of $Q$, then $R'$ is also a normal divisor of $Q'$.}

\WSec{2}{4}{Composition of the parts.}{Composition of the parts.}
If $A$ and $B$ are any two sequences of elements from a group $P$ (whether groups or not), then by the symbolic product $AB$ we mean the collection of all the elements we get by composing one element $a$ of $A$ with one element $b$ of $B$ according to the rule in force in $P$, to form $ab$. We shall call this way of composing $A$ and $B$ to form $AB$ the \emph{composition of the parts} (of $P$). Here we distinguish between a \emph{part} and a \emph{divisor} of $P$: a divisor is always to be a group, but a part need not be.

We can likewise compose three or more parts $A, B, C \ldots$ of $P$, and the associative law holds for the composition of parts, as follows immediately from the fact that this law holds in $P$. The meaning of a composite $ABC \ldots$ is thus uniquely determined.

In the composition $AB$, one of the parts $A$, $B$ may also consist of a single element, in which case the notation $AB$ agrees with the notation used above for cosets.

The following theorems hold for the composition of parts:

1. \emph{The necessary and sufficient condition for a part $A$ of $P$ to be a group is given by the equation}
\Weq{}{1}{AA = A.}

For this equation says nothing more than that if $a$ and $a'$ belong to $A$, then $aa'$ belongs to $A$ as well, that is, that $A$ is a group.

\NFolio{2}{13}2. \emph{The two equations}
\Weq{e-2-4-2}{2}{AA = A,}
\Weq{e-2-4-3}{3}{\Tight AB = BA,}
\emph{where $A$ is fixed and $B$ can be any part of $P$, say that $A$ is a normal divisor of $P$.}

For by \Go{\Here-e-2-4-2}{(2)}, $A$ is a divisor of $P$, and by \Go{\Here-e-2-4-3}{(3)}, for every element $b$ of $P$ we have
\[b^{-1}Ab = A,\]
that is, $A$ is a normal divisor.

3. \emph{If $A$ and $B$ are two divisors of $P$ (groups), then either of the two equations}
\Weq{e-2-4-4}{4}{AB = A, \quad BA = A,}
\emph{is the necessary and sufficient condition for $B$ to be a divisor of $A$.}

For if $B$ is a group and a divisor of the group $A$, and if $a$ belongs to $A$ and $b$ to $B$ and hence also to $A$, then $ab$ belongs to $A$ as well. Thus $A$ contains every element of $AB$.

But second, since $B$, as a group, also contains the element 1, $AB$ also contains every element of $A$, and so $AB$ is identical with $A$.

In the same way we see that $BA$ is identical with $A$. Conversely, since $A$ as a group contains the identity element, either of equations \Go{\Here-e-2-4-4}{(4)} implies that every element of $B$ belongs to $A$, so that $B$ is a divisor of $A$.

4. \emph{Under the composition of parts the system of cosets belonging to a normal divisor of $P$ itself forms a group, in which the normal divisor $N$ is the identity and}
\[Nb, \quad Nb^{-1}\]
\emph{are inverse elements.}

For if $N$ is a normal divisor of $P$ and
\Weq{e-2-4-5}{5}{N, \; N_1 = Nb_1, \; N_2 = Nb_2, \dots}
is the system of cosets, then
\[N_h N_k = N b_h N b_k.\]

\NFolio{2}{14}But by the defining property of normal divisors, $N$ commutes with each $b$, so $b_h N = N b_h$, and hence
\[N_h N_k = N N b_h b_k.\]

Since $b_h b_k$ belongs to $P$, $N b_h b_k$ is identical with one of the cosets \Go{\Here-e-2-4-5}{(5)}, and since we may put $NN = N$ (by 1), it follows, on putting $N b_h b_k = N_l$, that
\Weq{}{6}{N_h N_k = N_l.}

This establishes property \Go{\Here-s-2-1}{\S~1}, 1 of groups for the composition of cosets. We have already pointed out that \Go{\Here-s-2-1}{\S~1}, 2 also holds, namely the associative law. It remains to establish \Go{\Here-s-2-1}{\S~1}, 3: if we put
\Weq{e-2-4-7}{7}{N_h N_i = N_k N_l,}
then if $N_h = N_k$, we must also have $N_i = N_l$, and if $N_i = N_l$, we must also have $N_h = N_k$.

Using the representation \Go{\Here-e-2-4-5}{(5)}, however, we can write \Go{\Here-e-2-4-7}{(7)} in two ways:
\Weq{e-2-4-8}{8}{\begin{aligned}
N b_h b_i &= N b_k b_l \\
b_h b_i N &= b_k b_l N.
\end{aligned}}

Now if $N_i = N_l$, we may also take $b_i = b_l$, and from \Go{\Here-e-2-4-8}{(8)}, by composing with $b_i^{-1}$, we get
\[N b_h = N b_k;\]
and if $N b_h = N b_k$, we take $b_h = b_k$ and get from \Go{\Here-e-2-4-8}{(8)}, by composing with $b_h^{-1}$,
\[b_i N = b_l N,\]
and thus $N_i = N_l$ as well.

This proves, then, that the system of cosets becomes a group under the composition of parts. That the normal divisor $N$ is the identity element in this group follows immediately from 1, since this gives
\[N N_k = N N b_k = N_k.\]
And since $N b_k N b_k^{-1} = N b_k b_k^{-1} = N$, $N b_k$ and $N b_k^{-1}$ are inverse elements.

We call the group of quantities $N_k$, whose existence has thus been established, the \emph{group of cosets} or the \emph{group complementary to $N$} relative to $P$. We
\NFolio{2}{15}denote it, following Hölder\footnote{Mathematische Annalen, vol.~34. The symbol suggests a quotient, to which the complementary group does indeed bear a certain resemblance.}, by $P/N$. The order of the complementary group is equal to the index of the group $N$.

We close these considerations by mentioning one more theorem about normal divisors.

5. \emph{If $N$ is a divisor of $P$, and $N'$ is a divisor of $N$ and also a normal divisor of $P$, then $N'$ is also a normal divisor of $N$.}

This is self-evident, since for every element $b$ of $P$ we have $b^{-1}N'b = N'$, and every element of $N$ is also an element of $P$.

\emph{But we must not conclude conversely that if $N$ is a normal divisor of $P$ and $N'$ is a normal divisor of $N$, then $N'$ must also be a normal divisor of $P$.}

\WSec{2}{5}{Multiple isomorphism.}{Multiple isomorphism.}
Let $N$, as above, be a normal divisor of $P$ of order $\nu$ and index $\mu$, so that $n = \mu \nu$. Then the group $P/N$ complementary to $N$\Sic{2x172} has order $\mu$. We shall denote it, or a group isomorphic to it, by $Q$, and its elements corresponding to the cosets $N, Nb_1, Nb_2 \dots$ by $A, B, C \dots$. To each of these elements there correspond $\nu$ elements of the group $P$, say
\[\begin{gathered}
\text{to the element $A$ the elements $a, a_1 \dots a_{\nu-1}$}\\
\text{to the element $B$ the elements $b, b_1 \dots b_{\nu-1}$}\\
\ldots\ldots\ldots\ldots\ldots\ldots\ldots
\end{gathered}\]

The correspondence is then such that every composite element $ab$ corresponds to the composite element $AB$. For the elements $A$ and $B$ correspond to the cosets $Na$ and $Nb$, and since $N$ is a normal divisor, we have
\[Na \, Nb = Nab.\]

Thus the same law holds here for the composition of the $A, B \dots$ on the one hand and the $a, b \dots$ on the other as for
\NFolio{2}{16}\Example{77}isomorphic groups (\Go{\Here-s-2-1}{\S~1}), except that each element $A$ has not just one corresponding element $a$ but several. This fact suggests extending the concept of isomorphism, as we do in the following definition:

\emph{A group $P$ with elements $a, b, c \dots$ is called (multiply) isomorphic to a group $Q$ with elements $A, B, C \dots$ if the two groups can be brought into correspondence in such a way that one or more of the elements $a, b, c \dots$ correspond to each of the elements $A, B, C \dots$, and moreover that each element of $P$ corresponds to one and only one element of $Q$\Sic{2x173}, and that if $a$ corresponds to $A$ and $b$ to $B$, then $ab$ corresponds to the element $AB$.}

We can first prove that the same number of elements $a, b, c \dots$ correspond to each of the elements $A, B, C \dots$, and therefore that \emph{the order of $Q$ is a divisor of the order of $P$}. For let $A$ be the identity element in $Q$, to which, say, the elements $a, a_1 \dots a_{\nu-1}$ in $P$ correspond. These latter elements must form a group of order $\nu$, which we shall denote by $N$, because by the definition of isomorphism the element $a a_1$ must correspond to the element $AA = A$. If, then, $b$ is an element of $P$ corresponding to the element $B$, all the elements of $Nb$ in turn must correspond to this same element $B$ of $Q$. For each $ab$ must correspond to the element $AB = B$. If $b_1, b$ are two elements corresponding to the element $B$, then $b_1 b^{-1} = a$ corresponds to the element $A$ and so belongs to $N$; thus $b_1 = ab$ belongs to $Nb$. Thus $Nb$ exhausts all the elements corresponding to the element $B$, and each element of $Q$ has $\nu$ corresponding elements in $P$. The isomorphism is called \emph{$\nu$-fold}. But every element $b^{-1}ab$ likewise corresponds to the identity element $A$, and so $b^{-1}Nb = N$, that is, $N$ is a normal divisor of $P$, and $Q$ is \Example{39}simply isomorphic to $P/N$.

We see, then, that there is no multiple isomorphism other than that between the complementary group of a normal divisor and the whole group. But we could extend the concept of isomorphism still further by saying that two groups that are $\mu$- and $\nu$-fold
\NFolio{2}{17}isomorphic to a third group are $\mu$-$\nu$-fold isomorphic to one another. By far the most important is simple isomorphism, so we shall just call it isomorphism, while a multiple isomorphism must always be marked by a qualification\footnote{Cf. C. Jordan, Traité des substitutions. Netto, Substitutionentheorie. The term ``$\mu$-stufig'' ($\mu$-fold) is due to Netto. According to Jordan, simple isomorphism is called ``holohedral'' and multiple isomorphism ``merohedral''. Simple isomorphism is sometimes also called equivalence.}.

\WSec{2}{6}{\Example{18}The composition series and the theorem of C. Jordan.}{The composition series and the theorem of C. Jordan.}
A group $P$ is called \emph{simple} if it has no normal divisors except itself and the identity, and \emph{composite} if it has other normal divisors as well.

A normal divisor that has no other normal divisor \emph{above it,} and thus is not part of another proper normal divisor of $P$, is called \emph{a maximal normal divisor} of $P$\footnote{In another terminology, a distinguished maximal subgroup.}. If $P_1$ is a maximal normal divisor of $P$, $P_2$ a maximal normal divisor of $P_1$, $P_3$ a maximal normal divisor of $P_2$, and so on, then the series of groups
\Weq{e-2-6-1}{1}{P,\, P_1,\, P_2,\, P_3 \ldots 1,}
which necessarily ends with the group 1 consisting of the identity element alone, is called a \emph{composition series} of the group $P$.

Let us denote the orders of the groups \Go{\Here-e-2-6-1}{(1)} by $n, n_1, n_2, n_3 \ldots 1$, and the quotients $n : n_1$, $n_1 : n_2$, $n_2 : n_3 \ldots$, that is, the indices of $P_1$ in $P$, of $P_2$ in $P_1$, and so on, by $\nu_1, \nu_2, \nu_3 \ldots$. We call the series of integers
\Weq{}{2}{\nu_1,\, \nu_2,\, \nu_3 \ldots}
the \emph{index series} of the group $P$.

For a given group $P$ the maximal normal divisors $P_1, P_2, P_3 \ldots$ can in general be chosen in several different ways, and the orders $n_1, n_2, n_3 \ldots$ and the indices $\nu_1, \nu_2, \nu_3 \ldots$ may accordingly turn out
\NFolio{2}{18}differently. But the following beautiful and important theorem of C. Jordan\footnote{C. Jordan, Traité des substitutions, Paris 1870. Netto, Substitutionentheorie, Leipzig 1882. We follow here the proof given by Hölder, building on Netto (Math. Annalen, vol.~34).} holds:

I. \emph{However the composition series of a group $P$ is chosen, the index series is always the same apart from the order.}

The proof rests on considering the complementary groups introduced in the preceding section.

Let $Q$ and $Q_1$ be normal divisors of $P$, with $Q_1$ at the same time a divisor (and hence, by \Go{\Here-s-2-4}{\S~4}, 5, a normal divisor) of $Q$.

Then the following theorem holds:

1. \emph{The group $Q/Q_1$ is a normal divisor of the group $P/Q_1$, and the index of $Q/Q_1$ in $P/Q_1$ is equal to the index of $Q$ in $P$.}

To see that it is correct, we need only look more closely at how the individual groups are formed.

Let $n, q, q_1$ be the orders of $P, Q, Q_1$, and let
\Weq{}{3}{n = \nu q,\quad q = \nu_1 q_1,\quad n = \mu q_1,\quad \mu = \nu \nu_1.}

We now decompose $Q$ into the cosets of $Q_1$, that is, if $b_1, b_2 \ldots b_{\nu_1 - 1}$ are suitably chosen elements in $Q$, we put
\Weq{}{4}{Q = Q_1 + Q_1 b_1 + \cdots Q_1 b_{\nu_1 - 1}.}

The elements of the group $Q/Q_1$ are
\Weq{e-2-6-5}{5}{Q_1,\, Q_1 b_1,\, \ldots\, Q_1 b_{\nu_1 - 1}.}

When we decompose $P$ into the cosets of $Q_1$, the elements \Go{\Here-e-2-6-5}{(5)} are certainly among them, and consequently $Q/Q_1$ is a divisor of $P/Q_1$.

It remains, then, to show that this divisor is a normal divisor.

Now if $a$ denotes any element of $P$, every element of $P/Q_1$ has the form $Q_1 a$, and so we need only show that, if $b$ is any element of $Q$, every element
\Weq{}{6}{Q_1 a^{-1} Q_1 b Q_1 a}
belongs to $Q/Q_1$, that is, occurs among those of the form $Q_1 b$.

\NFolio{2}{19}This follows immediately from
\Weq{}{7}{Q_1 a^{-1} Q_1 b Q_1 a = Q_1 a^{-1} b a,}
because if $b$ occurs in $Q$, then so does $a^{-1} b a$ (since $Q$ is a normal divisor of $P$). And counting shows that the indices, too, are stated correctly. For the orders of $P/Q_1$ and $Q/Q_1$ are $\nu \nu_1$ and $\nu_1$, so the index is $\nu$.

Alongside this we have the following theorem:

2. \emph{If $Q_1$ is a normal divisor of $P$ of order $q_1$, and the group $P/Q_1$ itself has a divisor $M$ of order $m$, then $P$ has a divisor $Q$ of order $q = m q_1$. At the same time $Q_1$ is a normal divisor of $Q$, and $M = Q/Q_1$. If $M$ is a normal divisor of $P/Q_1$, then $Q$ is also a normal divisor of $P$.}

Let $\mu$ be the index of $Q_1$ in $P$, and let $P$ be decomposed into the cosets
\Weq{}{8}{P = Q_1 + Q_1 e_1 + Q_1 e_2 \cdots + Q_1 e_{\mu - 1},}
so that $e_1, e_2 \ldots e_{\mu - 1}$ are suitably chosen elements of $P$, and
\Weq{e-2-6-9}{9}{Q_1,\, Q_1 e_1,\, Q_1 e_2 \ldots Q_1 e_{\mu - 1}}
are the elements of $P/Q_1$. Now if the group $P/Q_1$ contains a divisor $M$, it must consist of some of the elements \Go{\Here-e-2-6-9}{(9)}, say
\Weq{e-2-6-10}{10}{Q_1,\, Q_1 b_1,\, Q_1 b_2 \ldots Q_1 b_{\nu_1 - 1},}
and if this system is to form a group, then for any two elements $b_i, b_k$ the product
\Weq{e-2-6-11}{11}{Q_1 b_i Q_1 b_k = Q_1 b_i b_k}
must again occur in \Go{\Here-e-2-6-10}{(10)}, and hence be, say, $= Q_1 b_h$. So if we denote the system $1, b_1, b_2 \ldots b_{\nu_1 - 1}$ by $B$, we can write relation \Go{\Here-e-2-6-11}{(11)} by the method of the composition of parts as
\Weq{}{12}{Q_1 B Q_1 B = Q_1 B,}
and by \Go{\Here-s-2-4}{\S~4}, 1 this says that the elements of $P$ contained in
\Weq{}{13}{Q = Q_1 B}
form a group that contains the group $Q_1$ as a divisor and is itself a divisor of $P$. That $Q_1$ is a normal divisor of $Q$ follows from \Go{\Here-s-2-4}{\S~4}, 5, because $Q_1$ is assumed to be a normal divisor
\NFolio{2}{20}of $P$; and the representation \Go{\Here-e-2-6-10}{(10)} of the group $M$ shows that $M = Q/Q_1$.

It remains to show that if $M$ is a normal divisor of $P/Q_1$, then $Q$ is also a normal divisor of $P$. Here is how this follows:

If $e$ is any element of $P$ and $Q_1 b_k$ an element of $M$, the assumption that $M$ is a normal divisor of $P/Q_1$ gives
\[Q_1 e^{-1} Q_1 b_k Q_1 e = Q_1 b_h,\]
which, using the composition of parts, we may also express by the formula
\Weq{e-2-6-14}{14}{Q_1 e^{-1} Q_1 B Q_1 e = Q_1 B.}
Now since $Q_1$ is a normal divisor of $P$, $Q_1$ can be interchanged with each of the other factors, so \Go{\Here-e-2-6-14}{(14)} gives
\[e^{-1} Q_1 B e = Q_1 B,\]
or
\Weq{}{15}{e^{-1} Q e = Q,}
which says that $Q$ is a normal divisor of $P$.

Theorems 1 and 2 give the corollary:

3. \emph{A normal divisor $Q$ of $P$ is a maximal normal divisor if and only if the complementary group $P/Q$ is simple.}

If $Q$ and $Q'$ are two normal divisors of $P$, then the symbolic product $Q Q'$ is also a normal divisor.

For since $Q$ is a normal divisor, we have
\[Q Q' = Q' Q,\]
and hence
\[Q Q' Q Q' = Q Q Q' Q' = Q Q',\]
which by \Go{\Here-s-2-4}{\S~4}, 1 is the test that $Q Q'$ is a group. It then follows, again by \Go{\Here-s-2-4}{\S~4}, 2, that it is a normal divisor of $P$, since
\[Q Q' B = Q B Q' = B Q Q'\]
if $B$ is any part of $P$.

Now if $Q$ is a \emph{maximal normal divisor} of $P$ and $Q'$ is not contained in $Q$\Sic{2x174}, then $Q Q'$ is a normal divisor of $P$ containing both $Q$ and $Q'$, and therefore differs from $Q$. Consequently, since there is no normal divisor of $P$ above $Q$ except $P$ itself, we have
\Weq{}{16}{Q Q' = P,}
and likewise
\Weq{e-2-6-17}{17}{Q' Q = P}
\NFolio{2}{21}must hold. These theorems hold even if only one of the two groups $Q$, $Q'$ is a maximal normal divisor of $P$. We now assume that both have this property, and take $R$ to be the greatest common divisor of $Q$ and $Q'$. The group $R$ is then a normal divisor of $P$ as well as of $Q$ and $Q'$. For if $a$ is any element of $P$ and $c$ belongs to both $Q$ and $Q'$, then $a^{-1}ca$ belongs to both $Q$ and $Q'$, and hence also to $R$. Thus $a^{-1}Ra = R$, and $R$ is a normal divisor of $P$ and therefore a normal divisor of $Q$ and of $Q'$ (\Go{\Here-s-2-4}{\S~4}, 5). To decompose $Q$ into the cosets of $R$, we choose a suitable system of elements $1, b_1, b_2, b_3 \ldots$ in $Q$ such that $R, Rb_1, Rb_2, Rb_3 \ldots$ are all distinct, and put
\[Q = R + Rb_1 + Rb_2 + Rb_3 + \ldots,\]
which, if we put
\Weq{}{18}{B = 1, b_1, b_2, b_3 \ldots,}
we may also write briefly as
\Weq{}{19}{Q = RB.}
Now by \Go{\Here-e-2-6-17}{(17)}\Sic{2x175}, $Q'Q = P$, and so we also have
\Weq{}{20}{P = Q'RB = Q'B,}
or
\[P = Q' + Q'b_1 + Q'b_2 + Q'b_3 \ldots.\]

But the cosets
\Weq{}{21}{Q',\ Q'b_1,\ Q'b_2,\ Q'b_3 \ldots}
are all distinct. For if, say,
\[Q'b_2 = Q'b_1,\]
then, since $Q'$ contains the identity, there would have to be an element $e$ in $Q'$ such that
\[b_2 = eb_1.\]
But this element $e$ equals $b_2b_1^{-1}$, and so, since the $b$'s belong to $Q$, it too belongs to $Q$ and hence to $R$. Then we would also have $Rb_2 = Rb_1$, contrary to the assumption.

We can now form the elements of the group complementary to $R$ in $Q$, and of the group complementary to $Q'$ in $P$. We get the two groups
\Weq{}{22}{\begin{aligned}
Q/R &= R,\ Rb_1,\ Rb_2,\ Rb_3 \ldots \\
P/Q' &= Q',\ Q'b_1,\ Q'b_2,\ Q'b_3 \ldots.
\end{aligned}}

\NFolio{2}{22}From this, however, we can readily see that these groups not only have the same order but are \emph{isomorphic}. For we have at the same time
\[Rb_1\,Rb_2 = Rb_1b_2\]
and
\[Q'b_1\,Q'b_2 = Q'b_1b_2.\]

We can likewise conclude that the two groups
\[Q'/R,\quad P/Q\]
are isomorphic.

But the groups $P/Q$ and $P/Q'$ are simple by 3), since $Q$, $Q'$ are maximal normal divisors. Consequently the groups $Q'/R$ and $Q/R$ isomorphic to them are also simple, and so we have the theorem:

4. \emph{If $Q$ and $Q'$ are two distinct maximal normal divisors of $P$ and $R$ is the intersection of $Q$ and $Q'$, then $R$ is a maximal normal divisor of both $Q$ and $Q'$, and the index of $R$ in $Q$ is equal to the index of $Q'$ in $P$.}

This gives us the foundation for a very simple proof of the theorem on the constancy of the index series.

For a clearer view, we write the different composition series we are to compare by placing beneath each term its index in the preceding term.

Let, then, any two given composition series of $P$ with their corresponding indices be as follows:
\Weq{}{23}{\begin{aligned}
&P,\ Q,\ Q_1,\ Q_2,\ Q_3 \ldots \\
&\hphantom{P,\ }\nu,\ \nu_1,\ \nu_2,\ \nu_3 \ldots
\end{aligned}}
\Weq{}{24}{\Tight \begin{aligned}
&P,\ Q',\ Q_1',\ Q_2',\ Q_3' \ldots \\
&\hphantom{P,\ }\nu',\ \nu_1',\ \nu_2',\ \nu_3' \ldots.
\end{aligned}}

Let $R$ be the intersection of $Q$ and $Q'$, and let $\mu$ and $\mu'$ be the indices of $R$ in $Q$ and $Q'$. Because of the isomorphism of the groups $P/Q$ and $Q'/R$, we have $\mu' = \nu$, and for the corresponding reason $\mu = \nu'$. We form a composition series of $R$ with its corresponding index series
\Weq{}{25}{\begin{aligned}
&R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{R,\ }\mu_1,\ \mu_2,\ \mu_3 \ldots,
\end{aligned}}
\NFolio{2}{23}and since $R$ is a maximal normal divisor of $Q$ and of $Q'$, we can form from it two new composition series of $P$, namely
\Weq{e-2-6-26}{26}{\begin{aligned}
&P,\ Q,\ R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{P,\ }\nu,\ \nu',\ \mu_1,\ \mu_2,\ \mu_3 \ldots
\end{aligned}}
\Weq{e-2-6-27}{27}{\Tight \begin{aligned}
&P,\ Q',\ R,\ R_1,\ R_2,\ R_3 \ldots \\
&\hphantom{P,\ }\nu',\ \nu,\ \mu_1,\ \mu_2,\ \mu_3 \ldots.
\end{aligned}}
Thus the two composition series \Go{\Here-e-2-6-26}{(26)} and \Go{\Here-e-2-6-27}{(27)} of $P$ have the same index series.

Suppose now that the theorem to be proved has already been established for groups of order $\leqq \frac{1}{2}n$ (where $n$ denotes the order of $P$). It follows that all the index series of $Q$, whose order is of course a proper divisor of $n$ and so is at most $= \frac{1}{2}n$, agree with one another, and hence that the series
\[\nu',\ \mu_1,\ \mu_2,\ \mu_3 \ldots\]
and
\[\nu_1,\ \nu_2,\ \nu_3,\ \nu_4 \ldots\]
agree apart from the order. Likewise, the index series of $Q'$,
\[\nu,\ \mu_1,\ \mu_2,\ \mu_3 \ldots\]
and
\[\nu_1',\ \nu_2',\ \nu_3',\ \nu_4' \ldots,\]
agree. Thus the two index series of $P$,
\[\nu,\ \nu_1,\ \nu_2,\ \nu_3,\ \nu_4 \ldots\]
and
\[\nu',\ \nu_1',\ \nu_2',\ \nu_3',\ \nu_4' \ldots,\]
also agree, since the first agrees with $\nu,\Br  \nu',\Br  \mu_1,\Br  \mu_2,\Br  \mu_3 \ldots$ and the second with $\nu',\Br  \nu,\Br  \mu_1,\Br  \mu_2,\Br  \mu_3 \ldots$.

But for groups of order 2, which have only the one normal divisor 1, the theorem is obvious, and so it is proved in general by complete induction.

If in two composition series of $P$, which we now display with their index series as follows,
\Weq{}{28}{\begin{aligned}
&P,\ P_1,\ P_2,\ P_3 \ldots P_{\mu-1},\ 1 \\
&\hphantom{P,\ }j_1,\ j_2,\ j_3 \ldots j_{\mu-1},\ j_\mu
\end{aligned}}
\Weq{}{29}{\Tight \begin{aligned}
&P,\ P_1',\ P_2',\ P_3' \ldots P_{\mu-1}',\ 1 \\
&\hphantom{P,\ }j_1',\ j_2',\ j_3' \ldots j_{\mu-1}',\ j_\mu',
\end{aligned}}
a common term $P_r = P_s'$ occurs, then the theorem on the constancy of the index series also holds for the group $P_r = P_s'$. It follows, first, that $s = r$, and
\NFolio{2}{24}that the index series $j_{r+1}, j_{r+2} \ldots j_\mu$ and $j_{r+1}', j_{r+2}' \ldots j_\mu'$ agree apart from the order. Consequently the preceding parts of the index series,
\[j_1, j_2 \ldots j_r \quad \text{and} \quad j_1', j_2' \ldots j_r',\]
must also agree.

\WSec{2}{7}{Further theorems on the composition series.}{Further theorems on the composition series.}
Many further theorems hold for composition series, and here we shall derive the most important of them.

II. \emph{If $P_\nu$ is any normal divisor of $P$, then there is a composition series of $P$ in which $P_\nu$ occurs}.

If $P_\nu$ is a maximal normal divisor of $P$, we can put $P_\nu = P_1$ and continue the composition series from there as we please. But if $P_\nu$ is not a maximal normal divisor of $P$, we look for a maximal normal divisor above $P_\nu$, which we denote by $P_1$. Then $P_\nu$ is a normal divisor of $P_1$. If it is maximal, we put $P_\nu = P_2$ and continue the composition series from there as we please. But if $P_\nu$ is still not a maximal normal divisor of $P_1$, we look for a maximal normal divisor of $P_1$ above $P_\nu$ and continue in this way until we finally reach $P_\nu$, which must happen after a finite number of steps. If we then append a composition series of $P_\nu$, we have a composition series of $P$ in which $P_\nu$ occurs, as theorem II requires.

In a composition series of a group $P$, by definition every term is a normal divisor of the preceding one\Sic{2x176}. The first term $P_1$ and the last term 1 are also normal divisors of $P$ itself. For the terms $P_2, P_3 \ldots$ in between, this will in general not be the case. Thus the composition series has certain distinguished terms that are also normal divisors of $P$ itself and that play a special role\footnote{They form the so-called \Example{66}principal series of $P$ (Netto).}. We shall now derive another important theorem about them.

Suppose that $Q$ is a term of a composition series of $P$ and is also a normal divisor of $P$, while the term that follows $Q$,
\NFolio{2}{25}$Q_1$, is not a normal divisor of $P$. Then among the groups $a^{-1} Q_1 a$ conjugate under $P$ there are several distinct ones, which we shall denote by
\Weq{e-2-7-1}{1}{Q_1,\ Q_1',\ Q_1'',\ Q_1''' \cdots.}
\emph{The greatest common divisor $R$ of all these groups is again a normal divisor of $P$.}

Now all the groups \Go{\Here-e-2-7-1}{(1)} are maximal normal divisors of $Q$, as we see from the last theorem of \Go{\Here-s-2-3}{\S~3}: $Q, Q_1$ are isomorphic to $a^{-1} Q a, a^{-1} Q_1 a$, while $Q$, as a normal divisor of $P$, is identical with $a^{-1} Q a$. Thus we can let any of the groups \Go{\Here-e-2-7-1}{(1)} follow $Q$ in the composition series, and they all have the same index $\nu$.

Now if $Q_2$ is the greatest common divisor of $Q_1, Q_1'$ (and hence different from $Q_1$), then by the theorem in \Go{\Here-s-2-6}{\S~6}, 4, $Q_2$ is a maximal normal divisor of $Q_1$ and $Q_1'$, again of index $\nu$. Thus, starting from $Q$, we can continue the composition series in the following two ways:
\Weq{}{2}{\begin{array}{ccc@{\qquad}ccc}
Q, & Q_1, & Q_2, & Q & Q_1' & Q_2 \\
& \nu & \nu & & \nu & \nu.
\end{array}}
We shall now generalize the law expressed here and prove it by complete induction.

If $Q_2$ is not yet equal to $R$, we add to $Q_1, Q_1'$ a third group $Q_1''$ from the series \Go{\Here-e-2-7-1}{(1)}, so that the intersection $Q_3$ of $Q_1, Q_1', Q_1''$ is a proper divisor of $Q_2$, and we continue in this way until we reach the greatest common divisor $R$ of all the groups \Go{\Here-e-2-7-1}{(1)}.

Let, then,
\Weq{e-2-7-3}{3}{\begin{array}{l}
Q_2 \text{ the intersection of } Q_1,\ Q_1' \\
Q_3 \text{ \ \dito\qquad \dito\qquad \dito\ } Q_1,\ Q_1',\ Q_1'' \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
Q_r \text{ \ \dito\qquad \dito\qquad \dito\ } Q_1,\ Q_1',\ Q_1'' \cdots Q_1^{(r-1)},
\end{array}}
and let the groups $Q_1, Q_1' \cdots Q_1^{(r-1)}$ be arranged so that each of the groups $Q_1, Q_2 \cdots Q_r$ is a proper divisor of the preceding one. We can continue this arrangement as long as $Q_r$ is not equal to $R$.

We shall prove that we can choose the composition series of $P$ so that
\Weq{e-2-7-4}{4}{\begin{array}{cccc}
Q, & Q_1, & Q_2 & \cdots\ Q_r\\
& \nu & \nu & \nu
\end{array}}
\NFolio{2}{26}occurs in it, and that all the indices in this part of the series are equal to $\nu$.

The assertion is true for $r = 2$, and we prove it in general by complete induction, assuming that it has already been proved true for $r$.

If $Q_r$ is not equal to $R$, we choose $Q_1^{(r)}$ so that $Q_{r+1}$ is the intersection of $Q_1,\Br  Q_1' \cdots\Br  Q_1^{(r-1)},\Br  Q_1^{(r)}$, and also denote the intersection of $Q_1,\Br  Q_1' \cdots\Br  Q_1^{(r-2)},\Br  Q_1^{(r)}$ by $Q_r'$. Then $Q_r'$ differs from $Q_r$, and $Q_{r+1}$ is the intersection of $Q_r$ and $Q_r'$. Now by assumption \Go{\Here-e-2-7-4}{(4)} we have two corresponding parts of the composition series with the constant index series $\nu$:
\Weq{}{5}{\begin{array}{l}
Q,\ Q_1 \cdots Q_{r-1}\ Q_r,\\
Q,\ Q_1 \cdots Q_{r-1}\ Q_r'.
\end{array}}
For the second of these series is formed in just the same way as the first, according to rule \Go{\Here-e-2-7-3}{(3)}, except that $Q_1^{(r)}$ has taken the place of $Q_1^{(r-1)}$. By the theorem in \Go{\Here-s-2-6}{\S~6}, 4\Sic{2x177}, $Q_{r+1}$ is therefore a maximal normal divisor of both $Q_r$ and $Q_r'$, of index $\nu$, and it follows, as we were to prove, that the composition series can be continued in the form
\Weq{}{6}{Q,\ Q_1 \cdots Q_{r-1},\ Q_r,\ Q_{r+1},}
and that the newly added index is also $\nu$.

We can now continue in this way until we reach the group $R$, getting a part of the composition series
\Weq{}{7}{\begin{array}{ccc}
Q,\ Q_1,\ Q_2 & \cdots & R,\\
\nu\quad\ \nu & & \nu,
\end{array}}
whose last term $R$ is again a normal divisor of $P$ and in which all the indices agree.

If we continue the composition series from $R$, the index may change; but from there we can again keep it the same until we reach another normal divisor of $P$.

This proves the following theorem:

III. \emph{The composition series of $P$ with its index series}
\Weq{}{8}{\begin{array}{c}
P,\ P_1,\ P_2,\ P_3 \cdots\\
j_1,\ j_2,\ j_3 \cdots
\end{array}}
\emph{can be arranged so that whenever a change occurs in the index series, that is, whenever $j_{r+1}$ differs from $j_r$, $P_r$ is a normal divisor of $P$.}

\NextFolio{2}{27}\WSec{2}{8}{Metacyclic groups.}{Metacyclic groups.}
In \Go{\Here-s-1-176}{\S~176} of Vol. I we defined metacyclic groups in the case of permutation groups and learned their importance for solving equations. But the concept does not depend on the particular meaning of the group elements, and so we now give a general definition:

\emph{A group whose index series consists entirely of prime numbers is to be called a metacyclic group.}

For these groups there is a theorem important for applications to algebra but independent of these applications, so we shall derive it here. The theorem is:

IV. \emph{A metacyclic group has a commutative normal divisor different from the identity group}\footnote{C. Jordan, Traité des substitutions, Livre IV.}.

Let $P$ be a metacyclic group and
\Weq{e-2-8-1}{1}{\begin{array}{c}
P,\ P_1,\ P_2 \cdots P_{\mu-1},\ 1\\
j_1,\ j_2 \cdots j_{\mu-1},\ j_\mu
\end{array}}
its composition series, whose index series $j_1, j_2 \cdots$ consists entirely of prime numbers. Then $P_{\mu-1}$ is in any event a commutative group; for if $\pi$ is any element other than 1 in $P_{\mu-1}$, the powers
\Weq{e-2-8-2}{2}{1,\ \pi,\ \pi^2 \cdots \pi^{j_\mu - 1}}
are all distinct (since $j_\mu$ is prime), and so make up the whole group $P_{\mu-1}$. But the cyclic group \Go{\Here-e-2-8-2}{(2)} is certainly commutative, because for any two exponents $h, k$ we always have
\[\pi^h \pi^k = \pi^k \pi^h = \pi^{h+k}.\]
At the same time, by the definition of the composition series, $P_{\mu-1}$ is a normal divisor of $P_{\mu-2}$.

We therefore now assume that we have a commutative normal divisor $Q_\nu$, different from the identity, of some group $P_\nu$ in the series \Go{\Here-e-2-8-1}{(1)}. We assume further,
\NFolio{2}{28}if $P_\nu$ has several divisors with the same properties as $Q_\nu$, that one of the least possible order has been taken for $Q_\nu$.

If we can then show how to go from $Q_\nu$ to a commutative normal divisor $Q_{\nu-1}$ of $P_{\nu-1}$ that also contains $Q_\nu$, we can continue in this way until we reach a commutative normal divisor $Q$ of $P$ itself, as our theorem requires.

Choose any element $\gamma$ of the group $P_{\nu-1}$ that does not belong to $P_\nu$. Then, since $P_\nu$ is a normal divisor of $P_{\nu-1}$,
\Weq{}{3}{\gamma P_\nu = P_\nu \gamma;}
thus if $h$ is the least exponent for which $\gamma^h$ belongs to $P_\nu$, then $h$ is greater than 1 and
\Weq{}{4}{\gamma^h P_\nu = P_\nu,}
and the elements contained in the system of cosets
\Weq{e-2-8-5}{5}{P_\nu,\ \gamma P_\nu,\ \gamma^2 P_\nu \ldots \gamma^{h-1} P_\nu,}
all of which are distinct from one another, form a group whose order, if we denote the order of $P_\nu$ by $p_\nu$, is $h p_\nu$. But the group \Go{\Here-e-2-8-5}{(5)} is also a divisor of $P_{\nu-1}$, so $h p_\nu$ must be a divisor of $p_{\nu-1} = j_\nu p_\nu$, and $h$ is a divisor of $j_\nu$. But since $j_\nu$ is prime, we must have $h = j_\nu$, and \Go{\Here-e-2-8-5}{(5)} exhausts the whole group $P_{\nu-1}$:
\Weq{}{6}{P_{\nu-1} = P_\nu + \gamma P_\nu + \gamma^2 P_\nu + \cdots \gamma^{j_\nu - 1} P_\nu.}

We now consider the system of transformed groups
\Weq{e-2-8-7}{7}{\gamma^{-1} Q_\nu \gamma,}
where $\gamma$ runs through all the elements of $P_{\nu-1}$.

These groups are all isomorphic to one another, so like $Q_\nu$ they are commutative. They all lie in $P_\nu$ and, since $\gamma^{-1} P_\nu \gamma = P_\nu$, they are normal divisors of $P_\nu$ by the last theorem of \Go{\Here-s-2-3}{\S~3}.

If all the groups \Go{\Here-e-2-8-7}{(7)} are identical, then $Q_\nu$ is a normal divisor of $P_{\nu-1}$, and we can determine $Q_{\nu-1}$ simply by taking $Q_\nu$ itself or, if $P_{\nu-1}$ should have a commutative normal divisor of still lower order, that divisor, for $Q_{\nu-1}$.

\NFolio{2}{29}In the other case we denote the distinct groups \Go{\Here-e-2-8-7}{(7)} by
\Weq{e-2-8-8}{8}{Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots,}
and from them form a group
\Weq{}{9}{R = (Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots),}
defined as the smallest group containing each of the groups \Go{\Here-e-2-8-8}{(8)} as a divisor. We may call it the \emph{least common multiple} of the groups $Q_\nu, Q'_\nu, Q''_\nu \ldots$.

It is easy to see that there is one and only one such group $R$, and that every group divisible by $Q_\nu, Q'_\nu, Q''_\nu \ldots$ must also be divisible by $R$. For first, there are finite groups, for example the group $P_\nu$, that contain all the groups \Go{\Here-e-2-8-8}{(8)} as divisors, and second, if two groups $R, R'$ contain all these groups, then so does the intersection of $R$ and $R'$. Thus if $R$ has the least possible order, this intersection must be identical with $R$, so $R$ is a \emph{divisor of} $R'$. If $R'$ also has the least possible order, then $R'$ is no different from $R$.

What we now prove about this group $R$ is:

a) that it is a normal divisor of $P_{\nu-1}$,

b) that it is a commutative group.

Once we have shown both, we are done; for then, unless $P_{\nu-1}$ has a commutative normal divisor \emph{of lower order}, we can take $R$ itself for $Q_{\nu-1}$.

The first point is immediately clear. For if $\gamma$ is any element of $P_{\nu-1}$, then
\[\gamma^{-1} R \gamma = (\gamma^{-1} Q_\nu \gamma, \; \gamma^{-1} Q'_\nu \gamma, \; \gamma^{-1} Q''_\nu \gamma \; \ldots)\]
is the least common multiple of the groups
\[\gamma^{-1} Q_\nu \gamma, \; \gamma^{-1} Q'_\nu \gamma, \; \gamma^{-1} Q''_\nu \gamma \; \ldots.\]

But by definition \Go{\Here-e-2-8-7}{(7)} these groups, taken as a whole, are no different from the groups
\[Q_\nu, \; Q'_\nu, \; Q''_\nu \; \ldots,\]
and consequently
\[\gamma^{-1} R \gamma = R,\]
that is, $R$ is a normal divisor of $P_{\nu-1}$.

\NFolio{2}{30}But to show that $R$ is a commutative group, we must first make two preliminary observations.

1) We must prove that any two of the groups $Q_\nu, Q'_\nu, Q''_\nu \ldots$ have no common divisor other than the identity.

It is enough to show that $Q_\nu, Q'_\nu$ have this property. For if
\[Q'_\nu = \gamma'^{-1} Q_\nu \gamma', \quad Q''_\nu = \gamma''^{-1} Q_\nu \gamma''\]
have greatest common divisor $T$, then $Q_\nu$ and $Q'''_\nu = \gamma' Q''_\nu \gamma'^{-1}$ have greatest common divisor $\gamma' T \gamma'^{-1}$.

Suppose, then, that $T$ is the greatest common divisor of $Q_\nu$ and $Q'_\nu$. Then $T$ is certainly a commutative group, because $Q_\nu, Q'_\nu$ are. But $T$ is also a normal divisor of $P_\nu$. For $Q_\nu$ and $Q'_\nu$ are such divisors; and if $\tau$ is an element of $T$ and $\pi$ an element of $P_\nu$, then $\pi^{-1}\tau\pi$ belongs both to $Q_\nu$ and to $Q'_\nu$, and so also to $T$. Consequently $\pi^{-1} T \pi = T$.

Now we assumed that $Q_\nu$ was a commutative normal divisor of $P_\nu$ above the identity, of the least possible order. Moreover, $Q_\nu$ and $Q'_\nu$ were distinct. So $T$ can only be the identity group itself, as was to be proved.

2) To form the group $R$, we can proceed by composing the elements of $Q_\nu, Q'_\nu, Q''_\nu \ldots$ with one another in any order, with repetitions, as long as new elements are still produced. For all the composites formed in this way constitute a group $C$ contained in $R$, since $R$ contains the individual elements of $Q_\nu, Q'_\nu, Q''_\nu \ldots$. On the other hand, the groups $Q_\nu, Q'_\nu, Q''_\nu \ldots$ are also contained in $C$, so $R$ is contained in $C$ and $C$ is identical with $R$.

So to finish proving that $R$ is a commutative group, we need only show that if $\alpha, \beta$ are any two elements from $Q_\nu, Q'_\nu, Q''_\nu \ldots$, the commutation relation
\Weq{e-2-8-10}{10}{\alpha\beta = \beta\alpha}
holds.

Now if $\alpha, \beta$ both belong to the same group $Q_\nu$, \Go{\Here-e-2-8-10}{(10)} follows from our assumption that $Q_\nu$ is commutative; and the same holds if both occur in one of the other groups $Q'_\nu, Q''_\nu \ldots$.

\NFolio{2}{31}But if $\alpha$ and $\beta$ belong to two different groups, say to $Q_\nu$ and $Q'_\nu$, we reason as follows. Since $\beta$ belongs to $P_\nu$ and $Q_\nu$ is a normal divisor of $P_\nu$,
\Weq{e-2-8-11}{11}{\beta^{-1}\alpha\beta = \alpha'}
also belongs to $Q_\nu$. It follows that
\Weq{e-2-8-12}{12}{\beta\alpha'\alpha^{-1} = \alpha\beta\alpha^{-1} = \beta',}
and since $\alpha$ belongs to $P_\nu$ and $Q'_\nu$ is a normal divisor of $P_\nu$, $\beta'$ also belongs to $Q'_\nu$. But \Go{\Here-e-2-8-12}{(12)} gives
\[\alpha'\alpha^{-1} = \beta^{-1}\beta' = \delta,\]
so the element $\delta$ belongs both to $Q_\nu$ and to $Q'_\nu$. By what we proved under 1), it can therefore only be the identity element, that is,
\[\alpha' = \alpha, \quad \beta' = \beta,\]
and so it follows from \Go{\Here-e-2-8-11}{(11)} that $\alpha\beta = \beta\alpha$, as was to be proved.

\UnitStart{c-2-2}{2}{Chapter 2. Abelian groups.}{Volume II, Chapter 2}
\NextFolio{2}{32}\ChapterHead{Second Chapter.}{Abelian groups.}
\WSec{2}{9}{Representation of Abelian groups by a basis.}{Representation of Abelian groups by a basis.}
In \Go{\Here-s-2-1}{\S~1} we already called groups in which the commutative law holds for composition commutative or Abelian groups. In these groups, which are particularly important for applications, the laws are much simpler than in groups in general, as we shall now see. The same rules hold for composing elements of these groups as for multiplying numbers, so, as in multiplication, we call the composites of elements of such a group products and powers.

Here too we restrict ourselves to finite groups.

It follows from the definition of Abelian groups that the commutative law holds for the composition of their parts as well (\Go{\Here-s-2-4}{\S~4}). Every divisor of an Abelian group is itself an Abelian group, and is at the same time a normal divisor, so for these groups we can omit the qualification ``normal''.

We have already called a group consisting only of repetitions of one element, such as
\[1, \; A, \; A^2 \; \ldots \; A^{a-1},\]
a cyclic group (Vol.~I, \Go{\Here-s-1-148}{\S~148}), and we keep this name here. If $a$ is the least positive number for which $A^a = 1$, and thus $a$ is the order of the group, then $a$ is also called the order of the element $A$. If $m$ is any exponent for which $A^m = 1$, then $m$ is a
\NFolio{2}{33}multiple of $a$. The element 1 has order 1. All cyclic groups are commutative.

For every Abelian group $S$ we now have the fundamental theorem that a system of elements $A, B, C \ldots$ of orders $a, b, c \ldots$ can always be chosen so that in the form
\[\Theta = A^\alpha B^\beta C^\gamma \ldots\]
every element $\Theta$ of $S$ can be represented, and each only once, as $\alpha$ runs through a complete system of residues with modulus $a$, $\beta$ through a complete system of residues with modulus $b$, $\gamma$ through a complete system of residues with modulus $c$, and so on.

A system of elements suited to such a representation is called a \emph{basis of the group}, and so we can state the theorem to be proved as follows:

I. \emph{Every Abelian group can be represented by a basis.}

The proof of the theorem rests on the following series of conclusions:

1. \emph{If $n$ is the order of the group $S$, if $A_1, A_2 \ldots A_n$ are its elements and $a_1, a_2 \ldots a_n$ their orders, and if $\alpha_1, \alpha_2 \ldots \alpha_n$ run through complete systems of residues with moduli $a_1, a_2 \ldots a_n$, then the form}
\Weq{e-2-9-1}{1}{\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_n^{\alpha_n}}
\emph{represents every element of $S$, and represents each equally often.}

That every element does occur in the form \Go{\Here-e-2-9-1}{(1)} is immediately clear; for example, we get $A_1$ by putting $\alpha_1 = 1,\Br  \alpha_2 = 0 \ldots\Br  \alpha_n = 0$.

It remains to prove that we get each element equally often.

Now if
\Weq{e-2-9-2}{2}{1 = A_1^{h_1} A_2^{h_2} \ldots A_n^{h_n}}
is a representation of the element 1, then $\Theta$ does not change when we replace $\alpha_1, \alpha_2 \ldots \alpha_n$ in \Go{\Here-e-2-9-1}{(1)} by $\alpha_1 + h_1,\Br  \alpha_2 + h_2 \ldots\Br  \alpha_n + h_n$. Thus \Go{\Here-e-2-9-1}{(1)} represents each element $\Theta$ at least as often as \Go{\Here-e-2-9-2}{(2)} represents the element 1.

Conversely, if the two sequences of exponents $\alpha_1, \alpha_2 \ldots \alpha_n$ and $\alpha_1',\Br  \alpha_2' \ldots\Br  \alpha_n'$ give two representations of the element $\Theta$, we have
\Weq{}{3}{\Folio{2}{34}1 = A_1^{\alpha_1' - \alpha_1} A_2^{\alpha_2' - \alpha_2} \ldots A_n^{\alpha_n' - \alpha_n},}
and hence a representation of the element 1. So by \Go{\Here-e-2-9-2}{(2)} we can put
\[\alpha_1' = \alpha_1 + h_1,\ \alpha_2' = \alpha_2 + h_2 \ldots \alpha_n' = \alpha_n + h_n.\]

Consequently there can be no more distinct representations of the element $\Theta$ than there are representations of the element 1. We denote the number of these representations by $h$. But the total number of distinct possible choices of the $\alpha$ in \Go{\Here-e-2-9-1}{(1)} is the product $a_1 a_2 \ldots a_n$, and since $n$ is the number of elements of $S$, it follows that
\Weq{e-2-9-4}{4}{n h = a_1 a_2 \ldots a_n.}

Formula \Go{\Here-e-2-9-4}{(4)} gives the theorem:

2. \emph{If $r$ is a prime dividing the order $n$ of the group, then there is an element of order $r$ in $S$.}

For from \Go{\Here-e-2-9-4}{(4)} we see first that one of the orders $a_1, a_2, \ldots a_n$ is divisible by $r$. Thus if, say, $a_1 = rk$, then $A_1^k$ is an element of order $r$.

3. \emph{If $A, B \ldots$ are any elements of $S$ of orders $a, b \ldots$, then $AB \ldots$ is also an element of $S$, and the order of this product is a divisor of the least common multiple $m$ of $a, b \ldots$.}

For
\[(AB \ldots)^m = A^m B^m \ldots = 1,\]
so $m$ is a multiple of the order of $AB \ldots$.

4. \emph{If the order $n$ of the group $S$ is decomposed into two factors $n = ab$ with $a$ and $b$ relatively prime, then there are in $S$ exactly $a$ elements $A$ whose order is a divisor of $a$, and $b$ elements $B$ whose order is a divisor of $b$, and in the form}
\Weq{}{5}{\Theta = AB}
\emph{all the elements of $S$ occur, and each only once.}

To see why this theorem is true, we reason as follows. The collection $\mathfrak{A}$ of elements $A$ whose
\NFolio{2}{35}order is a divisor of $a$ is a group contained in $S$; for if $A, A'$ are two such elements, then by 3 the order of $AA'$ is a divisor of $a$, so $AA'$ also belongs to $\mathfrak{A}$.

Likewise the collection $\mathfrak{B}$ of elements $B$ whose order is a divisor of $b$ is a group. The element 1 occurs in both $\mathfrak{A}$ and $\mathfrak{B}$; they have no other element in common.

The order $a'$ of $\mathfrak{A}$ is relatively prime to $b$. For if $r$ is a prime dividing $a'$, then by 2 there is in $\mathfrak{A}$ an element of order $r$. But since the order of every element of $\mathfrak{A}$ is a divisor of $a$, $r$ is also a divisor of $a$ and not of $b$.

In the same way we prove that the order $b'$ of $\mathfrak{B}$ is relatively prime to $a$.

Now determine (as in Vol.~I, \Go{\Here-s-1-118}{\S~118}) two integers $x$ and $y$ such that
\Weq{}{6}{a x + b y = 1,}
and take any element $\Theta$ of $S$. Then
\Weq{e-2-9-7}{7}{\Theta = \Theta^{ax} \Theta^{by},}
and since $(\Theta^{by})^a = 1$, $\Theta^{by}$ lies in $\mathfrak{A}$, while for the same reason $\Theta^{ax}$ lies in $\mathfrak{B}$. Thus from \Go{\Here-e-2-9-7}{(7)} it follows that
\Weq{e-2-9-8}{8}{\Theta = AB.}

Thus every element $\Theta$ occurs in the form $AB$. But such a representation is possible in only one way. For if $A', B'$ are two elements from $\mathfrak{A}$ and $\mathfrak{B}$, and if
\[AB = A'B',\]
then, on raising to the power $by = 1 - ax$, we get $A = A'$ and consequently $B = B'$ as well. But the number of distinct products of the form $AB$ is $= a'b'$, and thus we have
\[n = ab = a'b',\]
and since $a$ is relatively prime to $b'$ and $b$ relatively prime to $a'$,
\[a' = a,\quad b' = b.\]
This proves theorem 4 in all its parts.

If the two groups $\mathfrak{A}, \mathfrak{B}$ are now represented by bases, it follows from formula \Go{\Here-e-2-9-8}{(8)} that $S$ is also represented by a basis, and that the basis of $S$ contains the elements of the bases of $\mathfrak{A}$ and $\mathfrak{B}$ and no others.

\NFolio{2}{36}If $a$ and $b$ can be decomposed further into factors that are relatively prime to one another, we can proceed in the same way again with the groups $\mathfrak{A}$ and $\mathfrak{B}$. So our theorem I will be proved in general if we can establish it for groups whose order is a power of a prime.

Now let the order $n$ of the group $S$ be a power of a prime $p$:
\Weq{}{9}{n = p^k.}

The orders of all the elements of $S$, being divisors of $n$, must likewise be powers of $p$. We must show that such a group can be represented by a basis.

Choose in $S$ an element $A$ of the highest possible order $a$. Then $a$ is a power of $p$ and the orders of all other elements are divisors of $a$, so that for every element $\Theta$ of $S$ we have
\Weq{e-2-9-10}{10}{\Theta^a = 1.}
The elements
\Weq{e-2-9-11}{11}{1, A, A^2 \ldots A^{a-1}}
are all distinct, and taken together they form a divisor of $S$. If this exhausts the group $S$, so that every element is of the form $A^\alpha$, then $S$ is represented by a basis with one element. But if \Go{\Here-e-2-9-11}{(11)} does not yet exhaust $S$, there will still be, for every element $\Theta$ of $S$, some exponent $h$ such that $\Theta^h$ occurs in the sequence \Go{\Here-e-2-9-11}{(11)}. This will certainly happen when $h$ is the order of $\Theta$, so that $\Theta^h = 1$. Among these numbers $h$ there will be a least positive one, which we shall denote by $b$. Thus for every element $\Theta$ there is a certain least positive number $b$ such that
\Weq{e-2-9-12}{12}{\Theta^b = A^\lambda}
occurs in the sequence \Go{\Here-e-2-9-11}{(11)}.

This number $b$ is a divisor of $a$, hence also a power of $p$, and at the same time a divisor of $\lambda$. For if we put $a = qb + b'$, where $0 \leqq b' < b$, then from \Go{\Here-e-2-9-10}{(10)} and \Go{\Here-e-2-9-12}{(12)} it follows that
\[\Theta^a = A^{\lambda q} \Theta^{b'} = 1,\]
or $\Theta^{b'} = A^{-\lambda q}$. If, then, $b'$ is not zero, there is, contrary to the assumption, a number smaller than $b$, namely $b'$, satisfying requirement \Go{\Here-e-2-9-12}{(12)}.

\NFolio{2}{37}From \Go{\Here-e-2-9-12}{(12)} it also follows that
\[1 = \Theta^a = A^{\frac{\lambda a}{b}};\]
thus $\lambda a : b$ must be a multiple of $a$, and consequently $\lambda$ a multiple of $b$. If, then, we put
\Weq{e-2-9-13}{13}{B = \Theta A^{-\frac{\lambda}{b}},}
we have $B^b = 1$, and at the same time $B^b$ is the lowest power of $B$ equal to a power of $A$: for if $B^{b'}$ is a power of $A$, then by \Go{\Here-e-2-9-13}{(13)} the same is true of $\Theta^{b'}$. We take the element $\Theta$ to be chosen so that $b$ is as large as possible. Then for every other element $\Theta_1$ of $S$, $\Theta_1^b$ is always a power of $A$ whose exponent is divisible by $b$.

Now if
\[\begin{gathered}
\alpha = 0, 1, 2 \ldots a-1 \\
\beta = 0, 1, 2 \ldots b-1,
\end{gathered}\]
then the elements
\Weq{e-2-9-14}{14}{A^\alpha B^\beta,}
$ab$ in number, are all distinct. They form a divisor $S'$ of $S$, represented by the basis $A, B$. If $S'$ is identical with $S$, we are done.

But if \Go{\Here-e-2-9-14}{(14)} does not yet exhaust $S$, we continue in the same way.

Let us use complete induction to make the argument general at once.

Suppose we have found a divisor $S_{\nu-1}$ of $S$ represented by a basis in the form
\Weq{}{15}{S_{\nu-1} = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_{\nu-1}^{\alpha_{\nu-1}}.}
We make the following assumptions about it:

1) Let the orders of $A_1, A_2 \ldots A_{\nu-1}$ be $a_1, a_2 \ldots a_{\nu-1}$, and suppose that
\[a_1 \geqq a_2 \geqq \ldots \geqq a_{\nu-1}.\]

2) For each element $\Theta$ of $S$, let
\Weq{e-2-9-16}{16}{\Theta^{a_{\nu-1}} = A_1^{\lambda_1} A_2^{\lambda_2} \ldots A_{\nu-2}^{\lambda_{\nu-2}},}
that is, let this power belong to $S_{\nu-2}$, and let the exponents $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-2}$ be divisible by $a_{\nu-1}$.

The group $S'$ found above satisfies these requirements if we put $\nu = 3$ and $a_{\nu-1} = b$, and it remains to show
\NFolio{2}{38}how, if $S_{\nu-1}$ does not yet exhaust the whole group $S$, we can derive from it a larger group $S_\nu$ with the same properties.

For every element $\Theta$ of $S$ there will be a certain least positive exponent $a_\nu$ for which $\Theta^{a_\nu}$ belongs to $S_{\nu-1}$. By \Go{\Here-e-2-9-16}{(16)} this $a_\nu$ is equal to or less than $a_{\nu-1}$, and it is also a power of $p$, since it must be a divisor of the order of $\Theta$. We choose $\Theta$ so that the exponent $a_\nu$ is as large as possible. If $\Theta_1$ is any other element of $S$ and $\Theta_1^h$ the lowest power of $\Theta_1$ that belongs to $S_{\nu-1}$, then $h$ too is a power of $p$ and is equal to or less than $a_\nu$. Therefore $\Theta_1^{a_\nu}$ belongs to $S_{\nu-1}$.

Now if we put
\Weq{e-2-9-17}{17}{\Theta_1^{a_\nu} = A_1^{\lambda_1} A_2^{\lambda_2} \ldots A_{\nu-1}^{\lambda_{\nu-1}},}
then all the exponents $\lambda$ are divisible by $a_\nu$. For
\[\Theta_1^{a_{\nu-1}} = A_1^{\frac{\lambda_1 a_{\nu-1}}{a_\nu}} A_2^{\frac{\lambda_2 a_{\nu-1}}{a_\nu}} \ldots A_{\nu-1}^{\frac{\lambda_{\nu-1} a_{\nu-1}}{a_\nu}},\]
and by assumption 2) the exponents of $A_1, A_2 \ldots A_{\nu-1}$ on the right side of this formula must be integers divisible by $a_{\nu-1}$. Consequently $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-1}$ are divisible by $a_\nu$. Thus if we return to the particular $\Theta$ considered above and let $h_1, h_2 \ldots h_{\nu-1}$ denote integers, we may put
\[\Theta^{a_\nu} = A_1^{h_1 a_\nu} A_2^{h_2 a_\nu} \ldots A_{\nu-1}^{h_{\nu-1} a_\nu},\]
and if we then take
\[A_\nu = \Theta A_1^{-h_1} A_2^{-h_2} \ldots A_{\nu-1}^{-h_{\nu-1}},\]
then
\Weq{}{18}{A_\nu^{a_\nu} = 1}
is the lowest power of $A_\nu$ that belongs to $S_{\nu-1}$ (since otherwise a still lower power of $\Theta$ would also belong to $S_{\nu-1}$).

Then
\Weq{e-2-9-19}{19}{A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}, \quad \alpha_i = 0, 1, 2 \ldots a_i - 1}
is $= 1$ only if $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ are divisible by $a_1, a_2 \ldots a_\nu$ and consequently are $= 0$, so the elements represented in \Go{\Here-e-2-9-19}{(19)} are all distinct. But these elements form a group $S_\nu$ with the basis $A_1, A_2 \ldots A_\nu$, which satisfies requirement 1).

\NFolio{2}{39}At the same time, as formula \Go{\Here-e-2-9-17}{(17)} shows, if $\Theta_1$ is any element of $S$, then $\Theta_1^{a_\nu}$ belongs to $S_{\nu-1}$, and the exponents $\lambda_1,\Br  \lambda_2 \ldots \lambda_{\nu-1}$ are divisible by $a_\nu$. So requirement 2) is also satisfied.

This proves our theorem I. The argument also shows \emph{that for any Abelian group $S$ the elements of a \Example{11}basis can always be chosen so that their orders are powers of primes}.

It also follows from representability by a basis that every Abelian group is metacyclic; for if the elements of such a group $S$ are represented in the form
\[A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu},\]
and $p$ is a prime dividing the order $a_1$ of $A_1$, then the elements
\[A' = A_1^{\alpha_1 p} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu},\]
as $\alpha_1$ runs through a complete system of residues with modulus $a_1 : p$, form a divisor $S'$ of $S$ of index $p$, which can be represented by the basis $A_1^p, A_2 \ldots A_\nu$. We can in turn find a divisor of prime index in $S'$ in the same way, and so on. Thus $S$ is metacyclic (\Go{\Here-s-2-8}{\S~8}).

\WSec{2}{10}{The invariants of Abelian groups.}{The invariants of Abelian groups.}
The proof we gave in the preceding section that an Abelian group can be represented by a basis also shows how to find such a basis, and indeed one in which the orders of the basis elements are powers of primes. Even so, one and the same group can sometimes be represented in different ways by bases.

Take, for example, two elements $A, B$ whose orders $a, b$ are relatively prime. As the elements of a two-member basis they represent a group
\Weq{e-2-10-1}{1}{A^\alpha B^\beta \qquad \begin{aligned}
\alpha &= 0, 1, 2 \ldots a-1 \\
\beta &= 0, 1, 2 \ldots b-1.
\end{aligned}}
But the same group can also be represented by the one-member basis $AB$ in the form
\Weq{e-2-10-2}{2}{(AB)^s \qquad s = 0, 1, 2 \ldots ab-1.}

\NFolio{2}{40}For if $\alpha$ and $\beta$ are given arbitrarily, we can determine $s$ modulo $ab$ so that
\[s \equiv \alpha \pmod{a}, \quad s \equiv \beta \pmod{b},\]
which makes \Go{\Here-e-2-10-2}{(2)} identical with \Go{\Here-e-2-10-1}{(1)}. Nevertheless, in a certain sense the structure of the basis is completely determined by the nature of the groups, as the following theorem shows:

II. {\itshape If
\[A_1, A_2 \ldots A_\nu\]
with orders
\[a_1, a_2 \ldots a_\nu\]
and
\[B_1, B_2 \ldots B_\mu\]
with orders
\[b_1, b_2 \ldots b_\mu\]
are two bases of an Abelian group $S$ of order $n$, if $p$ is a prime that divides $n$, and if
\Weq{e-2-10-1-2}{1}{a_1 = p_1 a_1', \quad a_2 = p_2 a_2', \quad \ldots \quad a_\nu = p_\nu a_\nu',}
and
\Weq{e-2-10-2-2}{2}{b_1 = p_1' b_1', \quad b_2 = p_2' b_2', \quad \ldots \quad b_\mu = p_\mu' b_\mu',}
where $p_1,\Br  p_2 \ldots\Br  p_\nu,\Br  p_1',\Br  p_2' \ldots\Br  p_\mu'$ are the highest powers of $p$ that divide $a_1,\Br  a_2 \ldots\Br  a_\nu,\Br  b_1,\Br  b_2 \ldots\Br  b_\mu$, then all the prime powers $p_1, p_2 \ldots p_\nu$ greater than $1$ also occur among the $p_1', p_2' \ldots p_\mu'$, and conversely.}

To prove this theorem, we take the elements of the two bases $A$ and $B$ in such an order that
\Weq{}{3}{\begin{aligned}
p_1 &\geqq p_2 \geqq \ldots \geqq p_\nu \\
p_1' &\geqq p_2' \geqq \ldots \geqq p_\mu'.
\end{aligned}}

The integers $a_1',\Br  a_2' \ldots\Br  a_\nu',\Br  b_1',\Br  b_2' \ldots\Br  b_\mu'$ in \Go{\Here-e-2-10-1-2}{(1)} and \Go{\Here-e-2-10-2-2}{(2)} are by definition not divisible by $p$, so if we denote the least common multiple of $a_1', a_2' \ldots a_\nu'$ by $m$, then $m$ is not divisible by $p$ either. But if
\Weq{e-2-10-4}{4}{\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}}
is an arbitrary element of $S$, it follows that we must have
\[\Theta^{p_1 m} = 1.\]

\NFolio{2}{41}Substituting $B_1, B_2 \ldots B_\mu$ for $\Theta$ in this equation, we find that $p_1 m$ is divisible by each of the numbers $b_1, b_2 \ldots b_\mu$. Thus $p_1$ is divisible by $p_1'$ and $m$ by the least common multiple of $b_1', b_2' \ldots b_\mu'$. We can now interchange $A$ and $B$ throughout this argument. So $p_1'$ must also be divisible by $p_1$, and hence
\Weq{}{5}{p_1 = p_1';}
we also find that $m$ is the least common multiple of $b_1', b_2' \ldots b_\mu'$ as well.

To prove our theorem in general from this, let us suppose that for some $s$ we have shown that we must have
\Weq{e-2-10-6}{6}{p_1 = p_1', p_2 = p_2', \ldots p_{s-1} = p_{s-1}'.}
By \Go{\Here-e-2-10-4}{(4)}, for every element $\Theta$ we have
\Weq{e-2-10-7}{7}{\Theta^{p_s m} = A_1^{\alpha_1 p_s m} A_2^{\alpha_2 p_s m} \ldots A_{s-1}^{\alpha_{s-1} p_s m},}
where $m$, as before, is the least common multiple both of $a_1', a_2' \ldots a_\nu'$ and of $b_1', b_2' \ldots b_\mu'$, and so is not divisible by $p$.

We now count how many distinct elements are contained in the form \Go{\Here-e-2-10-7}{(7)}.

If we let $\alpha_1$ run through the numbers $0, 1, 2 \ldots \dfrac{p_1}{p_s} - 1$, the elements
\Weq{e-2-10-8}{8}{1,\ A_1^{p_s m},\ A_1^{2 p_s m} \ldots A_1^{\left(\frac{p_1}{p_s}-1\right) p_s m}}
are all distinct, while $A_1^{\frac{p_1}{p_s} p_s m}$ is again $= 1$, so all the other powers $A_1^{\alpha_1 p_s m}$ occur again in the list \Go{\Here-e-2-10-8}{(8)}. We reason in the same way for the other factors in \Go{\Here-e-2-10-7}{(7)}, and so find the exact number of distinct elements contained in $\Theta^{p_s m}$:
\Weq{}{9}{z = \frac{p_1}{p_s} \frac{p_2}{p_s} \ldots \frac{p_{s-1}}{p_s}.}

If the two numbers $p_s$, $p_s'$ are not equal, one is greater than the other. So let us assume that
\Weq{e-2-10-10}{10}{p_s' \geqq p_s.}

Now we express $\Theta$ in terms of the basis $B$ and put
\Weq{}{11}{\Theta^{p_s m} = B_1^{\beta_1 p_s m} B_2^{\beta_2 p_s m} \ldots B_\mu^{\beta_\mu p_s m},}
\NFolio{2}{42}and again count how many distinct elements this form contains. The two values of $z$ must then agree.

If, as in \Go{\Here-e-2-10-7}{(7)}, we count the distinct elements contained in the form
\Weq{}{12}{B_1^{\beta_1 p_s m} B_2^{\beta_2 p_s m} \ldots B_{s-1}^{\beta_{s-1} p_s m},}
assumption \Go{\Here-e-2-10-6}{(6)} gives the value $z$ for this count too. So the only element that can be contained in the form
\Weq{}{13}{B_s^{\beta_s p_s m} \ldots B_\mu^{\beta_\mu p_s m}}
is $1$, from which we conclude that $p_s$ must be divisible by $p_s'$. But this is compatible with \Go{\Here-e-2-10-10}{(10)} only on the assumption that
\Weq{}{14}{p_s = p_s' \text{ holds}.}

This proves our theorem II.

Thus the prime powers contained in the orders of the elements of a basis of $S$ are entirely independent of the particular basis we choose, and we therefore call them the \Example{75}\emph{invariants of the group}. The product of all the invariants is equal to the order $n$ of the group.

By \Go{\Here-s-2-9}{\S~9} we can find a basis of $S$ in which the orders of the elements are all prime powers. By theorem II these orders are the invariants of the group and are therefore completely determined by the group.

That the invariants in turn completely determine the nature of the group follows from the theorem:

III. \emph{Two groups with the same invariants are isomorphic, and isomorphic groups have the same invariants.}

For if two groups $S$ and $S'$ have basis elements that agree in their number and in their orders, if, say,
\[\Theta = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu}\]
are the elements of $S$ and
\[\Theta' = B_1^{\alpha_1} B_2^{\alpha_2} \ldots B_\nu^{\alpha_\nu}\]
the elements of $S'$, where in both cases the $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$ run through systems of residues modulo $a_1, a_2 \ldots a_\nu$, then we need only make $\Theta$ and $\Theta'$ correspond when
\NFolio{2}{43}the exponents $\alpha$ are the same in both; this puts the two groups in isomorphic correspondence.

So if two groups have the same invariants, we can make these invariants the orders of the basis elements in both groups, which brings us to this case.

Conversely, if two groups are isomorphic, the elements of the second group that correspond to the basis elements of the first form a basis of the second, and so the invariants must be the same in both\footnote{On the theory of Abelian groups, see:

Gauss, Démonstration de quelques théorèmes concernant les périodes des classes des formes binaires du second degré. Werke, vol.~II, p.~266.

Schering, Die Fundamentalclassen der zusammensetzbaren arithmetischen Formen, Göttinger Abhandlungen, vol.~14.

Frobenius and Stickelberger, Ueber Gruppen vertauschbarer Elemente. Crelle's Journal, vol.~86, p.~217.

Weber, ``Theorie der Abel'schen Zahlkörper'', Acta mathematica, vols.~8 and 9.

The concept of invariants was first introduced in the paper by Frobenius and Stickelberger, but it was defined somewhat differently from the way it is here. The author followed this earlier definition, which proves less suitable when applied to cyclotomic numbers, in the paper cited in Acta mathematica.}.

\WSec{2}{11}{Group characters.}{Group characters.}
One of the main problems in the theory of Abelian groups is to find all the divisors of an Abelian group. Introducing the concept of group characters makes this problem much easier to solve, and the concept is important in many other respects as well.

Let $S$ be an Abelian group of the $n^{\text{th}}$ order, let its elements be denoted by $A$, and let
\Weq{}{1}{A_1, A_2 \ldots A_\nu}
be the elements of a basis of $S$, with orders $a_1, a_2 \ldots a_\nu$. Thus every element $A$ can be written, and in just one way, in the form
\Weq{e-2-11-2}{2}{A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_\nu^{\alpha_\nu},}
\NFolio{2}{44}with
\Weq{}{3}{0 \leqq \alpha_1 < a_1,\ 0 \leqq \alpha_2 < a_2, \ldots 0 \leqq \alpha_\nu < a_\nu.}

The exponents $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$, or any numbers congruent to them modulo $a_1, a_2 \ldots a_\nu$, are called the \emph{indices} of the element $A$, and we have the theorem:

1. \emph{We get the indices of a product $A A'$ by adding the corresponding indices of the two factors.}

If we assign to each element $A$ a \emph{numerical value} in any way, we may call this assignment a function of $A$. We will now call such a function $\chi(A)$ a \Example{60}\emph{group character} if for any two elements $A$, $A'$ of $S$ it satisfies the condition
\Weq{e-2-11-4}{4}{\chi(AA') = \chi(A)\chi(A'),}
and hence also the more general condition
\[\chi(AA'A''\ldots) = \chi(A)\chi(A')\chi(A'')\ldots.\]

Two such functions $\chi$ and $\chi_1$ are considered different if there is at least one element $A$ for which $\chi(A)$ differs from $\chi_1(A)$. We will now describe these characters more precisely.

Putting $A' = 1$, we get from \Go{\Here-e-2-11-4}{(4)}
\Weq{}{5}{\chi(A) = \chi(A)\chi(1),}
and if we rule out once and for all the case in which $\chi(A) = 0$ throughout, we have
\Weq{e-2-11-6}{6}{\chi(1) = 1,}
giving us the first theorem:

2. \emph{Every character has the value 1 at the identity element.}

Next, putting $A' = A$, we get from \Go{\Here-e-2-11-4}{(4)}
\[\chi(A^2) = [\chi(A)]^2,\]
and from this, by complete induction, for every exponent $h$,
\Weq{e-2-11-7}{7}{\chi(A^h) = \chi(A)^h.}

So if $a$ denotes the order of the element $A$, putting $h = a$ in \Go{\Here-e-2-11-7}{(7)} and using \Go{\Here-e-2-11-6}{(6)} gives
\Weq{}{8}{\chi(A)^a = 1,}
hence:

\NFolio{2}{45}3. \emph{The values of a character $\chi(A)$ are roots of unity whose orders are divisors of the order of $A$.}

This makes it easy to find all the characters. For if we put
\Weq{}{9}{\chi(A_1) = \omega_1,\ \chi(A_2) = \omega_2 \ldots \chi(A_\nu) = \omega_\nu,}
then
\Weq{e-2-11-10}{10}{\omega_1^{a_1} = 1,\ \omega_2^{a_2} = 1, \ldots \omega_\nu^{a_\nu} = 1,}
and by \Go{\Here-e-2-11-2}{(2)} and \Go{\Here-e-2-11-4}{(4)} we have
\Weq{e-2-11-11}{11}{\chi(A) = \omega_1^{\alpha_1}\omega_2^{\alpha_2}\ldots\omega_\nu^{\alpha_\nu}.}

Conversely, if $\omega_1,\Br  \omega_2 \ldots\Br  \omega_\nu$ is any solution of equations \Go{\Here-e-2-11-10}{(10)}, \Go{\Here-e-2-11-11}{(11)} defines a function of $A$ that by theorem 1 satisfies condition \Go{\Here-e-2-11-4}{(4)} and is therefore a character of the group.

The equations \Go{\Here-e-2-11-10}{(10)} have $a_1, a_2 \ldots a_\nu$ roots, respectively, and if we combine every root of each equation with every root of the others, we get
\[a_1 a_2 \ldots a_\nu = n\]
combinations. All these combinations lead to different characters $\chi(A)$. For if we denote a second combination of roots of equation \Go{\Here-e-2-11-10}{(10)} by $\omega_1',\Br  \omega_2' \ldots\Br  \omega_\nu'$, and if for every element $A$ we have
\[\omega_1^{\alpha_1}\omega_2^{\alpha_2}\ldots\omega_\nu^{\alpha_\nu} = \omega_1'^{\alpha_1}\omega_2'^{\alpha_2}\ldots\omega_\nu'^{\alpha_\nu},\]
then putting $\alpha_1 = 1,\Br  \alpha_2 = 0 \ldots\Br  \alpha_\nu = 0$ gives $\omega_1 = \omega_1'$ and likewise $\omega_2 = \omega_2' \ldots\Br  \omega_\nu = \omega_\nu'$. This gives the theorem:

4. \emph{There are $n$ and no more distinct characters of an Abelian group of the $n^{\text{th}}$ order, all represented by formula \Go{\Here-e-2-11-11}{(11)}.}

If by $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ we mean a system of \emph{primitive roots} of equations \Go{\Here-e-2-11-10}{(10)}, we can put
\Weq{}{12}{\omega_1 = \varepsilon_1^{\beta_1},\ \omega_2 = \varepsilon_2^{\beta_2}, \ldots \omega_\nu = \varepsilon_\nu^{\beta_\nu},}
and take the $\beta_1, \beta_2 \ldots \beta_\nu$, just like the $\alpha_1,\Br  \alpha_2 \ldots\Br  \alpha_\nu$, each from a complete system of residues modulo $a_1, a_2 \ldots a_\nu$. With $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ held fixed, we then get all $n$ group characters in the form
\Weq{e-2-11-13}{13}{\chi(A) = \varepsilon_1^{\alpha_1\beta_1}\varepsilon_2^{\alpha_2\beta_2}\ldots\varepsilon_\nu^{\alpha_\nu\beta_\nu}.}

\NFolio{2}{46}Among these characters is the one we get by putting $\beta_1 = 0,\Br  \beta_2 = 0 \ldots\Br  \beta_\nu = 0$, which has the value 1 at every element $A$. We will call it the \emph{identity character}.

The $n$ characters of $S$ can now in turn be combined into an Abelian group, one isomorphic to $S$.

For by \Go{\Here-e-2-11-13}{(13)} each of the $n$ characters is determined by a system of numbers $\beta_1, \beta_2 \ldots \beta_\nu$ taken modulo the system $a_1, a_2 \ldots a_\nu$, and this system of $\beta$'s is also the system of indices of a particular element $B$ of $S$, namely
\Weq{}{14}{B = A_1^{\beta_1}A_2^{\beta_2}\ldots A_\nu^{\beta_\nu},}
so that to each element $B$ of $S$ there corresponds a particular character, which we denote by $\chi_B(A)$ or, leaving out $A$, by $\chi_B$. But this correspondence between the characters $\chi$ and the elements $B$ changes if we use a different basis or choose the roots of unity $\varepsilon_1,\Br  \varepsilon_2 \ldots\Br  \varepsilon_\nu$ differently.

If $B'$ is a second element of $S$ with indices $\beta_1',\Br  \beta_2' \ldots\Br  \beta_\nu'$, we get the character $\chi_{B'}$ in the same way; if we now take $\chi_{BB'}$ to mean the character defined for each $A$ by the formula
\Weq{e-2-11-15}{15}{\chi_{BB'}(A) = \varepsilon_1^{\alpha_1(\beta_1+\beta_1')}\varepsilon_2^{\alpha_2(\beta_2+\beta_2')}\ldots\varepsilon_\nu^{\alpha_\nu(\beta_\nu+\beta_\nu')},}
we have combined the characters $\chi$ into a group isomorphic to $S$. The identity element in this \emph{character group} is the identity character.

So the group of characters too can be represented by a basis, which we get by putting
\Weq{}{16}{\chi_1(A) = \varepsilon_1^{\alpha_1},\ \chi_2(A) = \varepsilon_2^{\alpha_2} \ldots \chi_\nu(A) = \varepsilon_\nu^{\alpha_\nu}.}
Then every character has the form
\Weq{e-2-11-17}{17}{\chi_B = \chi_1^{\beta_1}\chi_2^{\beta_2}\ldots\chi_\nu^{\beta_\nu},}
and if $B, B'$ are two elements of $S$, we have
\Weq{e-2-11-18}{18}{\chi_B\chi_{B'} = \chi_{BB'}.}

If $\chi_1, \chi_2$ are any two of the characters and $\chi_1\chi_2$ is the one composed of the two, then by \Go{\Here-e-2-11-15}{(15)}, for every element $A$,
\Weq{}{19}{\chi_1(A)\chi_2(A) = \chi_1\chi_2(A).}

\NFolio{2}{47}We will state what we have found as a theorem as well:

5. \emph{The characters of a group $S$ can be combined into a group isomorphic to $S$.}

We should also mention the theorem that follows at once from the definition of $\chi_B$ by formula \Go{\Here-e-2-11-13}{(13)}:
\Weq{e-2-11-20}{20}{\chi_B(A) = \chi_A(B).}

Finally, we have the following theorem as well:

6. \emph{When $A$ runs through all the elements of the group $S$, with the character $\chi$ held fixed, we have}
\Weq{e-2-11-21}{21}{\sum\limits^{A}\,\chi(A) = n \text{ or } = 0,}
\emph{according as $\chi$ is or is not the identity character. Likewise, if the element $A$ is held fixed and $\chi$ runs through the characters, then}
\Weq{e-2-11-22}{22}{\sum\limits^{\chi}\,\chi(A) = n \text{ or } = 0,}
\emph{according as $A$ is or is not the identity element.}

When $\chi$ or $A$ is the identity element of its group, formulas \Go{\Here-e-2-11-21}{(21)} and \Go{\Here-e-2-11-22}{(22)} are obvious, since in that case each of the $n$ terms of the sum has the value 1. But if $\chi$ is not the identity character, there is an element $B$ in $S$ for which $\chi(B)$ is not $= 1$. If we then put
\[\sum\limits^{A}\,\chi(A) = \sigma,\]
multiplying by $\chi(B)$ gives
\[\sum\limits^{A}\,\chi(AB) = \sigma\chi(B).\]

But since $AB$ runs through the whole group $S$ as $A$ does, we also have $\sum\limits^{A}\,\chi(AB) = \sigma$, so $\sigma[1 - \chi(B)] = 0$, or $\sigma = 0$, as was to be proved.

The proof of formula \Go{\Here-e-2-11-22}{(22)} is the same; it also follows directly from \Go{\Here-e-2-11-21}{(21)} by \Go{\Here-e-2-11-20}{(20)}.

\NextFolio{2}{48}\WSec{2}{12}{Divisors of an Abelian group. Reciprocal groups.}{Divisors of an Abelian group. Reciprocal groups.}
As we noted above, a divisor $T$ of an Abelian group $S$ is always a normal divisor, so by \Go{\Here-s-2-4}{\S~4} there is a group complementary to $T$,
\[S/T,\]
whose elements are the cosets of $T$, namely
\Weq{e-2-12-1}{1}{T,\ TA',\ TA''\ldots,}
where $A', A'' \ldots$ denote certain elements of $S$. The number of elements \Go{\Here-e-2-12-1}{(1)}, and thus the order of the group $S/T$, is, if $t$ is the order of $T$, equal to the index of the divisor $T$ in $S$, that is,
\[\frac{n}{t} = j.\]

But this group $S/T$ is itself an Abelian group as well; for we have
\[TA'\,TA'' = TA'A'',\ \ TA''\,TA' = TA''A',\]
so the two are equal.

We now have to find the characters of the group $S/T$. We denote the elements of this group by
\Weq{}{2}{T,\ T_1,\ T_2 \ldots T_{j-1},}
and one of its characters by $\xi(T_i)$.

From this function $\xi(T)$ we can now derive a function $\xi(A)$ of the elements of $S$ by putting
\Weq{}{3}{\xi(A_i) = \xi(T_i)}
whenever $A_i$ is any element of the coset $T_i$. For the elements of the group $T$ itself we then have $\xi(A) = 1$.

But this function $\xi(A_i)$ is among the characters of $S$. For if $A_i$ occurs in $T_i$ and $A_k$ in $T_k$, then $A_iA_k$ occurs in $T_iT_k$, and consequently
\Weq{e-2-12-4}{4}{\xi(A_i)\xi(A_k) = \xi(T_i)\xi(T_k) = \xi(T_iT_k) = \xi(A_iA_k).}
But by \Go{\Here-e-2-11-4}{\S~11, (4)}, this is the definition of a character of $S$.

\NFolio{2}{49}Conversely, if one of the characters $\chi = \xi$ of the group $S$ has the same value for all the elements of the group $T$, that value can only be 1, since $T$ certainly contains the identity element of $S$ (\Go{\Here-s-2-11}{\S~11}, theorem 2). If $A_i$ is any element of $T_i$ and $A$ runs through the entire group $T$, then $AA_i$ runs through the coset $T_i$. But then $\xi(A) = 1$, and consequently
\Weq{}{5}{\xi(AA_i) = \xi(A_i);}
that is, $\xi(A)$ has one and the same value at all the elements of a coset $T_i$, and we can thus treat $\xi(A)$ as a function of $T_i$ and denote it by $\xi(T_i)$.

Now if $A_i$ occurs in $T_i$ and $A_k$ in $T_k$, then $A_iA_k$ is contained in $T_iT_k$, so
\Weq{}{6}{\xi(T_i)\xi(T_k) = \xi(T_iT_k);}
that is, $\xi(T_i)$ is among the characters of the group $S/T$. There are therefore exactly $j$ such characters $\xi(A)$, defined by having the value 1 at every element in $T$. These $j$ characters $\xi$ form a group under composition of characters; for if $\xi_1(A) = 1$, $\xi_2(A) = 1$, then $\xi_1\xi_2(A) = 1$ as well [\Go{\Here-e-2-11-18}{\S~11, (18)}]. Since by \Go{\Here-e-2-12-4}{(4)} we can also regard the functions $\xi$ as the characters of the group $S/T$, by theorem 5 of \Go{\Here-s-2-11}{\S~11} the group of the $\xi$ is isomorphic to the group $S/T$.

So we have proved the following theorem:

7. \emph{If an Abelian group $S$ has a divisor $T$ of order $t$ and index $j$, then among the characters of $S$ there are exactly $j$ and no more that have the value 1 at every element of $T$, while for each element of $S$ not contained in $T$ at least one of them has a value different from 1. These characters form a group isomorphic to $S/T$.}

We will say that these characters \emph{belong to the group $T$}.

Since each character $\chi_B$ corresponds to a particular element $B$ of $S$, when $\chi_B$ runs through the group of characters belonging to $T$, $B$ too, by formula \Go{\Here-e-2-11-18}{(18) of \S~11}, runs through a group of order $j$, isomorphic to the group of the $\chi_B$ and thus also to the group $S/T$.
\NFolio{2}{50}We will denote this group of the $B$, which is thus also a divisor of $S$, by $U$ and call it the \emph{reciprocal group of $T$}. Here again, however, we should note that the notion of the reciprocal group in general depends on the choice of the basis and of the roots of unity $\varepsilon$, and so does not belong to the groups $S$ and $T$ as such.

The following theorem characterizes the reciprocal group of $T$:

8. \emph{If we let $A$ run through the elements of a divisor $T$ of $S$ and look for all elements $B$ of $S$ that, for every $A$, satisfy the condition}
\Weq{}{7}{\chi_B(A) = 1,}
\emph{then $B$ runs through the elements of the reciprocal group $U$ of $T$, whose order is equal to the index of $T$.}

By the theorem in \Go{\Here-e-2-11-20}{\S~11, (20)}, $T$ is the reciprocal group of $U$, so the relation between these two groups is mutual.

We have another theorem about these reciprocal groups:

9. \emph{If $T'$ is a divisor of $T$, then, in the reverse direction, the reciprocal group $U$ of $T$ is a divisor of the reciprocal group $U'$ of $T'$.}

For every element $A'$ of $T'$ is also contained in $T$, and consequently, as $B$ runs through the group $U$, $\chi_B(A') = 1$. So $B$ must occur in the group $U'$.

If from the whole set of characters $\chi$ we choose any number of them $\xi_1, \xi_2 \dots \xi_\mu$, whether or not they form a group, all elements $A$ satisfying the $\mu$ conditions
\Weq{e-2-12-8}{8}{\xi_1(A) = 1,\ \xi_2(A) = 1, \dots \xi_\mu(A) = 1}
form a group, because from $\xi_i(A) = 1$, $\xi_i(A') = 1$ it follows that $\xi_i(AA') = 1$ as well. If the $\xi_1, \xi_2 \dots \xi_\mu$ do not form a group, equations \Go{\Here-e-2-12-8}{(8)} imply enough further equations $\xi_{\mu+1}(A) = 1 \dots$ to complete the $\xi_1, \xi_2 \dots \xi_\mu$ to a group.

10. \emph{It follows from theorem 7 that we can find every possible divisor of $S$ in this way.}

\NFolio{2}{51}It may be helpful to illustrate these theorems with a simple example. Let the order of the group $S$ be the square of a prime, $n = p^2$. Then either $S$ has just the one invariant $p^2$ and is cyclic:
\[\text{a)}\quad S = 1, A, A^2 \dots A^{p^2-1};\]
or $S$ has two invariants, both equal to $p$, and in that case $S$ consists of the elements
\[\text{b)}\quad S = A_1^{\alpha_1}A_2^{\alpha_2}, \quad \alpha_1,
\alpha_2 = 0, 1 \dots p-1.\]

In case a) we get the $p^2$ characters
\[\chi_B(A^\alpha) = \varepsilon^{\beta\alpha},\]
where $\varepsilon$ is a primitive root of the equation $\varepsilon^{pp} = 1$. If, to form the divisors of $S$ by theorem 10, we take one of the characters $\chi_B$ in which $\beta$ is not divisible by $p$, then $\chi_B(A^\alpha)$ can be $= 1$ only if $\alpha$ is divisible by $p^2$ and hence is $= 0$; that is, we get only the divisor of $S$ consisting of the identity element. But if we take $\beta = p\beta'$ to be divisible by $p$ but not by $p^2$, then $\chi_{p\beta'}(A^\alpha)$ is $= 1$ if and only if $\alpha = p\alpha'$ is divisible by $p$. Thus we get the divisor
\[T = 1, A^p, A^{2p} \dots A^{(p-1)p},\]
and here the reciprocal divisor $U$ of $T$ is identical with $T$.

In case b), to form the characters, we need to take two $p^{\text{th}}$ roots of unity $\varepsilon^{\beta_1},\Br  \varepsilon^{\beta_2}$, and if we put
\[B = A_1^{\beta_1}A_2^{\beta_2},\]
we get
\[\chi_B(A_1^{\alpha_1}A_2^{\alpha_2}) = \varepsilon^{\alpha_1\beta_1 + \alpha_2\beta_2}.\]

If we set two of these characters $= 1$, so that
\[\alpha_1\beta_1 + \alpha_2\beta_2 \equiv 0, \quad
\alpha_1\beta_1' + \alpha_2\beta_2' \equiv 0,\]
then, if the determinant $\beta_1\beta_2' - \beta_2\beta_1'$ is not divisible by $p$, it follows that $\alpha_1$ and $\alpha_2$ must be divisible by $p$. But if the determinant is divisible by $p$, one of the two congruences is a consequence of the other. In the first case, then, we get a group consisting only of the identity element. So we get all divisors $T_{\beta_1,\beta_2}$ other than 1 and $S$ by fixing $\beta_1, \beta_2$ and choosing $\alpha_1, \alpha_2$ in every way that the congruence
\Weq{e-2-12-9}{9}{\alpha_1\beta_1 + \alpha_2\beta_2 \equiv 0 \pmod{p}}
\NFolio{2}{52}allows. If $\alpha_1, \alpha_2$ is a solution of this congruence in which the two numbers are not both zero, we get all solutions by letting the factor $h$ in $h\alpha_1, h\alpha_2$ run through the numbers $0, 1 \dots p-1$, and so, if $\alpha_1, \alpha_2$ is a fixed pair of values satisfying condition \Go{\Here-e-2-12-9}{(9)}, the group $T$ takes the form
\[(A_1^{\alpha_1}A_2^{\alpha_2})^h, \quad h = 0, 1, \dots p-1.\]

We get the reciprocal group $U$ by finding all values of the $\beta$ that satisfy condition \Go{\Here-e-2-12-9}{(9)}, and thus find the group $U$ in the form
\[(A_1^{\beta_1}A_2^{\beta_2})^h, \quad h = 0, 1, \dots p-1,\]
where $\alpha_1,\Br  \alpha_2,\Br  \beta_1,\Br  \beta_2$ are now four fixed numbers satisfying condition \Go{\Here-e-2-12-9}{(9)}. If we put $\beta_1 = 0$, $\beta_2 = 1$, $\alpha_1 = 1$, $\alpha_2 = 0$, we get the special case of the two reciprocal groups
\[A_1^h, \quad A_2^h, \quad h = 0, 1, \dots p-1.\]

\WSec{2}{13}{The genera in an Abelian group.}{The genera in an Abelian group.}
An element of an Abelian group $S$ that is identical with its inverse, and whose square is therefore equal to the identity element, is called a \emph{two-sided element}\footnote{Cf. Vol.~I, \Go{\Here-f-1-390}{p.~390}, note.}. The identity element is therefore always among the two-sided elements.

If we represent the elements of $S$ by a basis $A_1, A_2 \dots A_\nu$ whose elements have orders $a_1, a_2 \dots a_\nu$, then
\Weq{}{1}{A = A_1^{\alpha_1}A_2^{\alpha_2} \dots A_\nu^{\alpha_\nu}}
is a two-sided element if and only if
\Weq{e-2-13-2}{2}{2\alpha_1 \equiv 0 \pmod{a_1}, \ 2\alpha_2 \equiv 0 \pmod{a_2}, \dots 2\alpha_\nu \equiv 0 \pmod{a_\nu}.}

Now if a power of 2 occurs $\lambda$ times among the invariants of the group, we can take the basis of $S$ ordered so that $a_1, a_2 \dots a_\lambda$ are even and $a_{\lambda+1} \dots a_\nu$ are odd. This gives the solutions of \Go{\Here-e-2-13-2}{(2)}:
\[\Folio{2}{53}\alpha_1 = \frac{\eta_1 a_1}{2},\ \alpha_2 = \frac{\eta_2 a_2}{2} \cdots \alpha_\lambda = \frac{\eta_\lambda a_\lambda}{2},\ \alpha_{\lambda+1}=0 \ldots \alpha_\nu = 0,\]
where $\eta_1, \eta_2 \ldots \eta_\lambda$ can be 0 or 1, and we get all the two-sided elements in the form
\[A_1^{\frac{\eta_1 a_1}{2}} A_2^{\frac{\eta_2 a_2}{2}} \ldots A_\lambda^{\frac{\eta_\lambda a_\lambda}{2}};\]
their number, since all combinations of 0 and 1 for the exponents $\eta$ are allowed, is $= 2^\lambda$.

If $\chi$ is an arbitrary character of $S$, then for a two-sided element $A$ we have $\chi(A) = \pm 1$, since
\[\chi(A)^2 = \chi(1) = 1.\]

Likewise, we call a character two-sided if it is a two-sided element of the group of characters. Since the group of characters is isomorphic to the group $S$, there are as many two-sided characters as two-sided elements, namely $2^\lambda$. By \Go{\Here-e-2-11-17}{\S~11, (17)}, they are represented by
\[\chi_1^{\frac{\eta_1 a_1}{2}} \chi_2^{\frac{\eta_2 a_2}{2}} \ldots \chi_\lambda^{\frac{\eta_\lambda a_\lambda}{2}}.\]

\emph{The two-sided characters have the value $\pm 1$ at every element.}

The two-sided elements form a group $T$ of order $2^\lambda$ on their own. The two-sided characters likewise form a group isomorphic to it, and we get the reciprocal group $U$ of $T$ by finding all elements $A$ at which all two-sided characters have the value $+1$. This group, which by theorem 7 of \Go{\Here-s-2-12}{\S~12} is a divisor of $S$ of index $2^\lambda$, depends by this last definition neither on the choice of the basis nor on the roots of unity used to represent the characters, and is completely determined by the nature of the group $S$. If we denote it by $G$, then what characterizes the system of cosets
\Weq{}{3}{G,\ G_1,\ G_2 \ldots G_{2^\lambda - 1}}
is that at all elements of any one of these systems the two-sided characters give one and the same system of values. The systems $G, G_1, G_2 \ldots$ are called the \emph{genera} (Geschlechter) contained in $S$. The group $G$ in particular is called the \emph{principal genus}.

\NFolio{2}{54}\emph{Thus the number of genera is the same as the number of two-sided elements}\footnote{Gauss first introduced these concepts in the theory of quadratic forms and used the term ``Genera''. Disqu. arithm. art.~228 f.}.

\WSec{2}{14}{Indices for an odd prime power as modulus.}{Indices for an odd prime power as modulus.}
The natural numbers provide the most important example of a commutative group when we combine them with one another by ordinary multiplication.

To derive a finite group from this, we take an arbitrary positive integer $m$ as modulus and decompose $m$ into its prime factors
\Weq{}{1}{m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \ldots,}
where $q_1, q_2 \ldots$ denote distinct odd primes and $\lambda,\Br  \varkappa_1,\Br  \varkappa_2 \ldots$ positive exponents, though $\lambda$ may also be zero, namely when $m$ is odd.

We now collect all numbers, positive as well as negative, that are congruent to one another modulo $m$ into a \emph{number class}, and represent each such number class by a representative, say by the remainder on division, that is, by one of the numbers $0, 1, 2 \ldots m-1$.

If $a$ and $a'$ are two numbers of one such class and $b$ and $b'$ two numbers of a second class, then the products $ab$ and $a'b'$ also belong to the same class. For if $a \equiv a'$, $b \equiv b'$, then $ab \equiv a'b' \pmod{m}$ as well. Thus multiplication composes not only the numbers but the classes too.

Even so, these number classes taken together do not yet form a group. For from a congruence
\[ab \equiv ac \pmod{m},\]
$b \equiv c$ necessarily follows only if $a$ is relatively prime to $m$. Thus in general the requirement of \Go{\Here-s-2-1}{\S~1}, 3 is not met here.

The greatest common divisor that a number $a$ has with $m$ is the same throughout the class represented by $a$,
\NFolio{2}{55}and can be called the divisor of the class. If $d, d'$ are the divisors of two classes $a, a'$, then the greatest common divisor of $m$ and $dd'$ is the divisor of the class $aa'$. It follows that composing number classes whose numbers are relatively prime to $m$ always gives number classes of the same kind again, and for these the requirement of \Go{\Here-s-2-1}{\S~1}, 3 is met as well.

1. \emph{The number classes whose members are relatively prime to the modulus thus form an Abelian group under composition by multiplication.}

This is the group we are going to study, and our chief aim is to find a basis.

We will denote every number class that contains only numbers coprime to $m$ by $N$, and the group of number classes $N$, whose existence we have now established, by $\mathfrak{N}$. We will denote by $n$ any number coprime to $m$.

The order of this group is equal to the number of numbers relatively prime to $m$ that are positive and no greater than $m$, and we found this number in \Go{\Here-s-1-132}{\S~132} of Vol. I. It is
\Weq{}{2}{\mu = \varphi(m) = 2^{\lambda-1} q_1^{\varkappa_1 - 1}(q_1 - 1)\, q_2^{\varkappa_2 - 1}(q_2 - 1) \ldots,}
or
\[= q_1^{\varkappa_1 - 1}(q_1 - 1)\, q_2^{\varkappa_2 - 1}(q_2 - 1) \ldots\]
if $\lambda = 0$.

The order of an element $N$ of this group is the least positive exponent $e$ to which we must raise a representative $n$ of $N$ for $n^e$ to be congruent to unity modulo $m$. Since each $e$ must be a divisor of the order $\varphi(m)$ of the group, we get the \emph{generalized form of Fermat's theorem}:
\Weq{}{3}{n^{\varphi(m)} \equiv 1 \pmod{m},}
a formula that holds for every number $n$ coprime to $m$.

Now if $q$ is one of the odd prime factors of $m$ and $q^\varkappa$ is the highest power of $q$ dividing $m$, we take a primitive root $g$ of $q$, which, if $\varkappa$ is greater than 1, we choose so that $g^q - g$ is not divisible by $q^2$ (Vol. I, \Go{\Here-s-1-184}{\S~184}). For brevity we will call a number $g$ that meets this last condition a \emph{primitive root of $q^2$}.

\NFolio{2}{56}Now if $\varkappa = 1$, then by the definition of $g$ the numbers
\[1,\ g,\ g^2 \ldots g^{q-2}\]
are all distinct modulo $q$, while $g^{q-1}$ is again congruent to 1.

But if $\varkappa > 1$, we have
\Weq{e-2-14-4}{4}{g^{q-1} = 1 + hq,}
and by our assumption about $g$, $h$ is not divisible by $q$. If we raise equation \Go{\Here-e-2-14-4}{(4)} to the power $q$ and apply the binomial theorem on the right, we get
\[g^{q(q-1)} = 1 + hq^2 + h^2\, \frac{q^3(q-1)}{2} + \cdots,\]
so that
\Weq{e-2-14-5}{5}{g^{q(q-1)} = 1 + h_1 q^2,}
where
\[h_1 = h + h^2\, \frac{q(q-1)}{2} + \cdots\]
is not divisible by $q$. (This would no longer be true for $q = 2$, which is why the prime 2 needs to be treated differently.)

If we raise \Go{\Here-e-2-14-5}{(5)} once more to the $q^{\text{th}}$ power, we get
\[g^{q^2(q-1)} = 1 + h_2 q^3,\]
and we can go on in this way to get, for any positive exponent $\lambda$,
\Weq{e-2-14-6}{6}{g^{q^{\lambda-1}(q-1)} = 1 + hq^\lambda,}
where $h$ is an integer not divisible by $q$. For brevity, let us put
\Weq{}{7}{q^{\varkappa-1}(q-1) = \varphi(q^\varkappa) = c;}
then we have
\Weq{e-2-14-8}{8}{g^c \equiv 1 \pmod{q^\varkappa},}
and we still have to show that $c$ is the least positive exponent for which congruence \Go{\Here-e-2-14-8}{(8)} holds. Suppose $e$ is this least exponent, so that
\Weq{e-2-14-9}{9}{g^e \equiv 1 \pmod{q^\varkappa}.}
Then $e$ must be a divisor of $c$, since otherwise congruence \Go{\Here-e-2-14-8}{(8)} would still hold if we replaced $c$ by the remainder on dividing $c$ by $e$, which is less than $e$.

On the other hand, $e$ must be divisible by $q-1$, because the congruence $g^e \equiv 1 \pmod{q}$ contained in \Go{\Here-e-2-14-9}{(9)} holds only for exponents divisible by $q-1$.

\NFolio{2}{57}So $e$ has the form $q^{\lambda-1}(q-1)$ with a positive $\lambda$. But $\lambda$ cannot be less than $\varkappa$, as follows from \Go{\Here-e-2-14-6}{(6)}, which shows that $q^\lambda$ is the highest power of $q$ dividing the difference
\[g^{q^{\lambda-1}(q-1)} - 1.\]
So $c$ is the least positive number for which congruence \Go{\Here-e-2-14-8}{(8)} holds, or equivalently, the numbers
\Weq{e-2-14-10}{10}{1, g, g^2 \ldots g^{c-1}}
are all incongruent modulo $q^\varkappa$; thus $g$ can also be called a \emph{primitive root} of $q^\varkappa$.

There are $c$ terms in this sequence \Go{\Here-e-2-14-10}{(10)}. But that is also the number of numbers $n$ not divisible by $q$ that are incongruent modulo $q^\varkappa$, and that proves:

2. \emph{If} $q$ \emph{is an odd prime,} $n$ \emph{an arbitrary number that} $q$ \emph{does not divide,} $g$ \emph{a primitive root of} $q^2$ and $\varkappa$ \emph{a positive exponent, then one and only one number} $\gamma$ \emph{can be determined modulo} $c$ \emph{such that the congruence}
\[n \equiv g^\gamma \pmod{q^\varkappa}\]
\emph{is satisfied.}

The number $c$ is always divisible by 2, and so we single out the further theorem that
\Weq{e-2-14-11}{11}{g^{\frac12 c} \equiv -1 \pmod{q^\varkappa}.}
For in the product
\[g^c - 1 = (g^{\frac12 c} - 1)(g^{\frac12 c} + 1),\]
which is divisible by $q^\varkappa$, the first factor is not divisible by $q^\varkappa$, so the second factor must be divisible by $q$. But then the first factor cannot be divisible by $q$ either, since otherwise the sum of the two factors, and hence $g$ itself, would have to be divisible by $q$. The second factor must therefore be divisible by $q^\varkappa$.

So we have here a complete analogy with the theorems on primitive roots and systems of indices that we met in \Go{\Here-s-1-136}{\S~136} of Vol. I, and here too we can call $\gamma$ the index of $n$ for the modulus $q^\varkappa$.

\NextFolio{2}{58}\WSec{2}{15}{Indices for a power of 2 as modulus.}{Indices for a power of 2 as modulus.}
We must now state a similar theorem for the powers $2^\lambda$ of the prime 2, which, as we noted earlier, behaves differently.

If $\lambda = 1$, for every number not divisible by 2 we have $n \equiv 1 \pmod{2}$. If $\lambda = 2$, we are to take $-1$ as a primitive root of 4, for every odd number $n$ satisfies one of the congruences
\[n \equiv (-1)^\alpha \pmod{4},\]
where $\alpha = 0$ or $= 1$.

But already for modulus 8 there is no primitive root, that is, no number whose powers represent all the number classes of odd numbers modulo 8. For if $g$ is any odd number, at most the two powers $1, g$ are distinct modulo 8, since $g^2 \equiv 1 \pmod{8}$ always holds. So if we take $g$ not congruent to 1 and not congruent to $-1 \pmod{8}$, that is, $g = 3$ or $= 5$, then every odd number is congruent modulo 8 to one of the four numbers
\[(-1)^\alpha g^\beta \qquad \alpha = 0, 1, \quad \beta = 0, 1.\]

There are $2^{\lambda-1}$ classes of odd numbers modulo $2^\lambda$. Yet for every odd number $g$, if $\lambda > 2$, we have
\Weq{e-2-15-1}{1}{g^{2^{\lambda-2}} \equiv 1 \pmod{2^\lambda}.}

For if we assume \Go{\Here-e-2-15-1}{(1)} is true and accordingly put
\[g^{2^{\lambda-2}} = 1 + h\, 2^\lambda,\]
then squaring gives
\[g^{2^{\lambda-1}} \equiv 1 \pmod{2^{\lambda+1}}.\]

Thus if formula \Go{\Here-e-2-15-1}{(1)} is true for $\lambda$, it is also true for $\lambda + 1$, and since it holds for $\lambda = 3$, it holds in general. It follows that among the powers of an odd number $g$ at most $2^{\lambda-2}$ distinct ones modulo $2^\lambda$ can occur.

On the other hand, it follows easily for $g = 5$ that $5^{2^{\lambda-2}}$ is the lowest power congruent to unity modulo $2^\lambda$. For if $5^e$ is the lowest power
\NFolio{2}{59}congruent to unity, then by \Go{\Here-e-2-15-1}{(1)} $e$ is a divisor of $2^{\lambda-2}$, and thus a power of 2; and if $e < 2^{\lambda-2}$, we would have to have
\[5^{2^{\lambda-3}} \equiv 1 \pmod{2^\lambda}.\]
But this is impossible, for we have, for every $\lambda$ greater than 2, the formula
\[5^{2^{\lambda-3}} = 1 + 2^{\lambda-1} h\footnotemark{}\]
\footnotetext{If we took 3 as the basis instead of 5, this formula would not yet hold for $\lambda = 3$, but it would hold for every larger $\lambda$, so 3 could serve as a basis just as well as 5. We prefer the basis 5 because all its powers are $\equiv 1 \pmod{4}$.} with $h$ odd, a formula we can prove by complete induction just as we did formula \Go{\Here-e-2-15-1}{(1)}. So if $\lambda \geqq 3$, the $2^{\lambda-2}$ powers
\Weq{e-2-15-2}{2}{1, 5, 5^2 \ldots 5^{2^{\lambda-2}-1}}
are all distinct modulo $2^\lambda$. Now a relation of the form $5^h \equiv -5^\varkappa$ is impossible for modulus 4, and all the more so for any higher power of 2. Consequently the quantities
\Weq{e-2-15-3}{3}{-1, -5, -5^2 \ldots -5^{2^{\lambda-2}-1}}
are distinct modulo $2^\lambda$, both from one another and from the quantities \Go{\Here-e-2-15-2}{(2)}, and since there are $2^{\lambda-1}$ quantities in all, every odd number is congruent to one and only one of the quantities \Go{\Here-e-2-15-2}{(2)}, \Go{\Here-e-2-15-3}{(3)} modulo $2^\lambda$.

So if we put
\Weq{}{4}{a = 2, \quad b = 2^{\lambda-2},}
we get the following theorem for $\lambda \geqq 3$:

3. \emph{For every odd number} $n$ \emph{one can specify, modulo the pair} $a, b$\emph{, a completely determined pair of numbers} $\alpha, \beta$ \emph{such that}
\[n \equiv (-1)^\alpha 5^\beta \pmod{2^\lambda}\]
\emph{holds.}

The case $\lambda = 2$ fits here too, since $b = 1$ then and we can put $\beta = 0$. To include the case $\lambda = 1$ as well, though it is of no particular interest, we would have to put $a = 1, b = 1$.

\NextFolio{2}{60}\WSec{2}{16}{The groups of number classes for a composite modulus.}{The groups of number classes for a composite modulus.}
Combining the two theorems 2 and 3 of the two preceding sections gives the following result, which completely solves the problem we set at the beginning of \Go{\Here-s-2-14}{\S~14}:

4. \emph{If the modulus is}
\[m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \ldots,\]
and $g_1, g_2 \ldots$ \emph{are primitive roots of the squares of the primes} $q_1, q_2 \ldots$\emph{, and if moreover}
\[a = 2, \quad b = \tfrac12 \varphi(2^\lambda), \quad c_1 = \varphi(q_1^{\varkappa_1}), \quad c_2 = \varphi(q_2^{\varkappa_2}) \ldots,
\Sic{2x179}\]
\emph{then for every number} $n$ \emph{relatively prime to} $m$ \emph{we can determine uniquely a system of numbers} $\alpha,\Br  \beta,\Br  \gamma_1,\Br  \gamma_2 \ldots$ \emph{modulo} $a, b, c_1, c_2 \ldots$ \emph{that satisfy the equations}
\Weq{}{1}{\begin{aligned}
n &\equiv (-1)^\alpha 5^\beta \pmod{2^\lambda} \\
&\equiv g_1^{\gamma_1} \pmod{q_1^{\varkappa_1}} \\
&\equiv g_2^{\gamma_2} \pmod{q_2^{\varkappa_2}} \\
&\; \cdots\cdots\cdots\cdots\cdots\cdots.
\end{aligned}}

\emph{The numbers $\alpha,\Br  \beta,\Br  \gamma_1,\Br  \gamma_2 \ldots$ are called the system of indices of $n$ for the modulus $m$.}

For now we have assumed $\lambda \geqq 3$. But the theorem also holds for the other values of $\lambda$ if we put
\[\text{for } \lambda = 0, 1, \quad a = 1, \quad b = 1\]
and
\[\text{\dito} \quad \lambda = 2, \qquad\quad a = 2, \quad b = 1.\]
For $\lambda = 0, 1$ we must set the indices $\alpha$ and $\beta = 0$, or leave them out altogether; for $\lambda = 2$, $\beta$ drops out, while $\alpha$ can be 0 or 1.

So to represent the group $\mathfrak{N}$ of number classes $N$ modulo $m$ by a basis, we find the number classes
\Weq{e-2-16-2}{2}{A, B, C_1, C_2 \ldots,}
or at least representatives of these classes, from the congruences
\[\Folio{2}{61}\begin{aligned}
A &\equiv -1 \pmod{2^{\lambda}} &&\equiv 1 \pmod{q_1^{\varkappa_1}} &&\equiv 1 \pmod{q_2^{\varkappa_2}} \ldots\\
B &\equiv \phantom{-}5\;\dito{} &&\equiv 1\;\dito{} &&\equiv 1\;\dito{} \ldots\\
C_1 &\equiv \phantom{-}1\;\dito{} &&\equiv g_1\;\dito{} &&\equiv 1\;\dito{} \ldots\\
C_2 &\equiv \phantom{-}1\;\dito{} &&\equiv 1\;\dito{} &&\equiv g_2\;\dito{} \ldots\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{aligned}\]
which is always possible. Then by theorem 4 we get, for every number $n$ of our group,
\Weq{}{3}{n \equiv A^{\alpha} B^{\beta} C_1^{\gamma_1} C_2^{\gamma_2} \ldots \pmod{m}.}

So the $A, B, C_1, C_2 \ldots$ are the elements of a basis of the group $\mathfrak{N}$, with orders $a, b, c_1, c_2 \ldots$.

If $m$ is odd or divisible only by the first power of 2, the two elements $A, B$ drop out of the basis. If $m$ is divisible by 4 but not by 8, $B$ drops out and the element $A$ of order two remains.

5. \emph{If we decompose the numbers $a, b, c_1, c_2 \ldots$ into powers of distinct primes, we get the invariants of the group $\mathfrak{N}$.}

To bring the different cases together, we denote the elements of basis \Go{\Here-e-2-16-2}{(2)} by
\Weq{}{4}{C_{-1}, C_0, C_1 \ldots C_\mu.}

Here $C_{-1}, C_0$ are to stand for $A$ and $B$, and are thus both to be set equal to 1 if $\lambda = 0$ or $\lambda = 1$. If $\lambda = 2$, we are to put $B = C_{-1} = 1$, $A = C_0$, and if $\lambda>2$\Sic{2x180}, $A = C_{-1}$, $B = C_0$.

Let the orders of these elements be denoted by
\Weq{e-2-16-5}{5}{c_{-1}, c_0, c_1 \ldots c_\mu,}
and the indices of a number from $\mathfrak{N}$, taken with the quantities \Go{\Here-e-2-16-5}{(5)} as moduli, by
\Weq{}{6}{\nu_{-1}, \nu_0, \nu_1 \ldots \nu_\mu.}

If $\lambda = 0$ or 1, $\nu_{-1}$ and $\nu_0$ have only the value 0. If $\lambda = 2$, $\nu_{-1}$ has the value 0 and $\nu_0$ the value 0 or 1. If $\lambda \geqq 3$, $\nu_{-1}$ has one of the two values 0, 1, and $\nu_0$ one of the values $0, 1, 2, \ldots c_0 - 1$; $\mu$ is always equal to the number of distinct odd primes dividing $m$. Leaving $\nu_{-1}, c_{-1}$ aside, we will call $\nu_0, \nu_1 \ldots \nu_\mu$ the \emph{indices} of $n$ corresponding to the primes $2, q_1 \ldots q_\mu$, and $c_0, c_1 \ldots c_\mu$ the \emph{index moduli} corresponding to the same primes. These index moduli are
\[c_0 = \varphi(2^{\lambda-1}), \quad c_1 = \varphi(q_1^{\varkappa_1}), \ldots c_\mu = \varphi(q_\mu^{\varkappa_\mu}),\]
\NFolio{2}{62}and only if $\lambda = 2$ are we to put $c_0 = 2$, not $= 1$.

If we now denote by $\varepsilon_{-1},\Br  \varepsilon_0,\Br  \varepsilon_1 \ldots\Br  \varepsilon_\mu$ a system of primitive roots of unity of orders $c_{-1}, c_0, c_1 \ldots c_\mu$, and by $\beta_{-1},\Br  \beta_0,\Br  \beta_1 \ldots\Br  \beta_\mu$ the indices of a number $b$, we get the characters of the group $\mathfrak{N}$ in the form
\Weq{e-2-16-7}{7}{\chi_b(n) = \varepsilon_{-1}^{\beta_{-1}\nu_{-1}} \varepsilon_0^{\beta_0\nu_0} \varepsilon_1^{\beta_1\nu_1} \ldots \varepsilon_\mu^{\beta_\mu\nu_\mu}.}

In this formula $\varepsilon_{-1} = 1$ if $\lambda = 0, 1, 2$; in the other cases $\varepsilon_{-1} = -1$, and $\varepsilon_1,\Br  \ldots\Br  \varepsilon_\mu$ are primitive roots of unity of orders
\[c_1 = \varphi(q_1^{\varkappa_1}), \ldots c_\mu = \varphi(q_\mu^{\varkappa_\mu}).\]

\UnitStart{c-2-3}{2}{Chapter 3. The group of cyclotomic fields.}{Volume II, Chapter 3}
\NextFolio{2}{63}\ChapterHead{Third Chapter.}{The group of cyclotomic fields.}
\WSec{2}{17}{The resolvents of the theory of cyclotomy.}{The resolvents of the theory of cyclotomy.}
Let us apply the theorems on Abelian groups to cyclotomy in the case where the order of the roots of unity is not a prime but a higher power of a prime. If $q$ is an odd prime and $m = q^{\varkappa}$, $\varkappa > 1$, we take a primitive congruence root $g$ of $m$ and put, for every number $n$ not divisible by $q$,
\Weq{}{1}{n \equiv g^{\nu} \pmod{m}.}

Then $\nu$ is the \emph{index} of $n$. When $n$ runs through the group $\mathfrak{N}$ of number classes not divisible by $q$ modulo $m$, whose order is
\Weq{}{2}{c = \varphi(q^{\varkappa}) = q^{\varkappa - 1}(q - 1),}
$\nu$ runs through a complete system of residues modulo $c$. We now take a primitive $m^{\text{th}}$ root of unity $r$ and a primitive $c^{\text{th}}$ root of unity $\varepsilon$ and form the \emph{resolvents} of Lagrange
\Weq{e-2-17-3}{3}{(\varepsilon^{\beta}, r) = \sum\limits^{n} \varepsilon^{\beta \nu} r^n,}
where $\beta$ is an arbitrary exponent. The question is when such a resolvent can vanish. If $\varkappa = 1$, so $m$ is a prime, it vanishes for no value of $\beta$, as we saw in Vol. I, \Go{\Here-s-1-169}{\S~169}. In the general case of arbitrary $\varkappa$, let $n'$ denote an arbitrary number from $\mathfrak{N}$. Then $n n'$ runs through the whole group $\mathfrak{N}$ along with $n$. So in \Go{\Here-e-2-17-3}{(3)} we can replace $n$ by $n n'$ if at the same time we replace
\NFolio{2}{64}$\nu$ by $\nu + \nu'$, with $\nu'$ denoting the index of $n'$. This gives from \Go{\Here-e-2-17-3}{(3)}
\[\varepsilon^{-\beta \nu'} (\varepsilon^{\beta}, r) = \sum\limits^{n} \varepsilon^{\beta \nu} r^{n n'},\]
and if we multiply by $r^{n'}$ and sum over $n'$, we get
\Weq{e-2-17-4}{4}{(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) = \sum\limits^{n, n'} \varepsilon^{\beta \nu} r^{n'(n+1)}.}

So we first have to determine the sum
\Weq{}{5}{\sigma = \sum\limits^{n'} r^{n'(n+1)}.}
But the sum $\sigma$ always vanishes when $n + 1$ is not divisible by $q^{\varkappa - 1}$ (by Vol. I, \Go{\Here-s-1-133}{\S~133}); for then $r^{n+1}$ is a root of unity whose order is a power of $q$ higher than the first. So $\sigma$ can be nonzero only when $n$ has the form
\Weq{e-2-17-6}{6}{n \equiv -1 + t q^{\varkappa - 1} \pmod{m},}
and in that case we will denote its value by $\sigma_t$. We get all values of $n$ modulo $m$ contained in the form \Go{\Here-e-2-17-6}{(6)} by letting $t$ run through a complete system of residues modulo $q$, for example by putting
\Weq{}{7}{t = 0, 1, 2 \ldots q - 1.}
The sum $\sigma$ consists of $\varphi(m)$ terms. If $t = 0$, each of these terms is $= 1$, and it follows that
\Weq{e-2-17-8}{8}{\sigma_0 = \varphi(m) = q^{\varkappa} - q^{\varkappa - 1}.}
For any other value of $t$, $r^{n+1}$ is a primitive $q^{\text{th}}$ root of unity, and every such root of unity occurs in $\sigma_t$ exactly $\varphi(m) : (q - 1) = q^{\varkappa - 1}$ times. The sum of all primitive $q^{\text{th}}$ roots of unity is equal to $-1$, so for $t = 1, 2 \ldots q - 1$ we have
\Weq{e-2-17-9}{9}{\sigma_t = -q^{\varkappa - 1}.}
This determines the sum $\sigma$.

But to deduce the value of the sum in \Go{\Here-e-2-17-4}{(4)} from this, we still need to find the index $\nu$ of the numbers $n$ of form \Go{\Here-e-2-17-6}{(6)}.

For these numbers, however,
\[g^{\nu} \equiv -1 \pmod{q^{\varkappa - 1}},\]
and since by Fermat's theorem [\Go{\Here-e-2-14-11}{\S~14, (11)}]
\Weq{e-2-17-10}{10}{g^{\frac{1}{2}\varphi(q^{\varkappa})} \equiv -1 \pmod{q^{\varkappa}},}
\NFolio{2}{65}it follows that
\[g^\nu \equiv g^{\frac{1}{2}\varphi(q^\varkappa)} \pmod{q^{\varkappa-1}},\]
so $\nu \equiv \tfrac{1}{2}\varphi(q^{\varkappa})\ \bigl[\mathrm{mod}\ \varphi(q^{\varkappa-1})\bigr]$, since the index of a number for modulus $q^{\varkappa-1}$ is completely determined modulo $\varphi(q^{\varkappa-1})$. So we have
\Weq{e-2-17-11}{11}{\nu \equiv \tfrac{1}{2}\varphi(q^\varkappa) + \tau\varphi(q^{\varkappa-1})\ \bigl[\mathrm{mod}\ \varphi(q^\varkappa)\bigr],}
and here, since $\varphi(q^\varkappa) = q\,\varphi(q^{\varkappa-1})$, $\tau$ runs through a complete system of residues modulo $q$ along with $t$. The value $t=0$ corresponds by \Go{\Here-e-2-17-10}{(10)} to the value $\tau=0$.

But we have
\[\varepsilon^{\frac{1}{2}\varphi(q^\varkappa)} = -1, \qquad \varepsilon^{\varphi(q^{\varkappa-1})} = \varrho,\]
where $\varrho$ is a primitive $q^{\text{th}}$ root of unity, so by \Go{\Here-e-2-17-11}{(11)}
\[\varepsilon^\nu = -\varrho^\tau,\]
and from \Go{\Here-e-2-17-8}{(8)} and \Go{\Here-e-2-17-9}{(9)} we therefore get
\[(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) = \sum \varepsilon^{\beta\nu}\sigma_t\]
\[\Tight = (-1)^\beta (q^\varkappa - q^{\varkappa-1}) - (-1)^\beta q^{\varkappa-1} \sum\limits_{1,\,q-1}^{\tau} \varrho^{\tau\beta}.\]

Now the sum $\sum\limits_{1,\,q-1}^{\tau} \varrho^{\tau\beta}$ has the value $-1$ if $\beta$ is not divisible by $q$, and the value $q-1$ if $\beta$ is divisible by $q$, so we get the following result:
\Weq{}{12}{\begin{aligned}
(\varepsilon^{-\beta}, r)(\varepsilon^{\beta}, r) &= 0, & \beta &\equiv 0 \pmod{q} \\
&= (-1)^\beta q^\varkappa, & \beta\ \text{not} &\equiv 0 \pmod{q}.
\end{aligned}}

So if $\beta$ is not divisible by $q$, neither of the factors $(\varepsilon^{-\beta}, r),\Br  (\varepsilon^{\beta}, r)$ can vanish; but if $\beta$ is divisible by $q$, at least one of the two factors vanishes. The following direct examination of the sum shows that both of them vanish in that case.

If $\beta$ is divisible by $q$, then for every integer $t$ we have
\[\varepsilon^{\beta[\nu + t\varphi(q^{\varkappa-1})]} = \varepsilon^{\beta\nu}\]
and
\[g^{t\varphi(q^{\varkappa-1})} \equiv 1 + \tau q^{\varkappa-1} \pmod{q^\varkappa},\]
where $\tau$ now runs through a complete system of residues modulo $q$ along with $t$. So if, under the assumption that $\beta$ is divisible by $q$, we replace $\nu$ by $\nu + t\varphi(q^{\varkappa-1})$ in \Go{\Here-e-2-17-3}{(3)}, that is, replace $n$ by $n(1+\tau q^{\varkappa-1})$, it follows that
\[(\varepsilon^\beta, r) = \sum\limits^{n} \varepsilon^{\beta\nu} r^n r^{n q^{\varkappa-1}\tau}.\]

\NFolio{2}{66}So this sum does not depend on the choice of $\tau$, which can be arbitrary. Summing here from $\tau=0$ to $\tau=q-1$, we find, since $\sum r^{n q^{\varkappa-1}\tau}=0$, that
\Weq{}{13}{(\varepsilon^\beta, r) = 0.}

So we have the theorem:

1. \emph{If the order of the root of unity $r$ is a power of an odd prime $q$ higher than the first\Sic{2x181}, the resolvent $(\varepsilon^\beta, r)$ vanishes if and only if $\beta$ is divisible by $q$.}

We still have to consider the case where the order of the root of unity $r$ is a power of 2. So we put
\[m = 2^\lambda\]
and assume first that $\lambda \geqq 3$. Then for every odd number $n$ we can determine a pair of indices $\nu, \nu_1$ from the congruences
\[n \equiv (-1)^{\nu_1} 5^\nu \pmod{m};\]
$\nu_1$ is determined modulo 2, and $\nu$ modulo $2^{\lambda-2}$. By resolvents we mean in this case the sums
\Weq{e-2-17-14}{14}{\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^n,}
where $\Theta$ denotes a primitive root of unity of order $2^{\lambda-2}$. Now we proceed much as before. If in \Go{\Here-e-2-17-14}{(14)} we replace $n$ by $nn'$ and denote the indices of $n'$ by $\nu_1', \nu'$, we get
\Weq{e-2-17-15}{15}{(-1)^{-\beta_1 \nu_1'} \Theta^{-\beta \nu'} \bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^{n n'},}
and from this, multiplying by $r^{n'}$ and summing over $n'$, we get
\Weq{e-2-17-16}{16}{\bigl((-1)^{-\beta_1}, \Theta^{-\beta}, r\bigr)\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = \sum\limits^{n n'} (-1)^{\beta_1 \nu_1} \Theta^{\beta \nu} r^{n'(n+1)}.}

But for the reasons given above,
\[\begin{aligned}
\sum\limits^{n'} r^{n'(n+1)} &= 0, & &\text{if } n+1 \text{ is not divisible by } 2^{\lambda-1}\text{,} \\
&= 2^{\lambda-1} & &\text{for } n+1 \equiv 0 \pmod{2^\lambda},\ \nu=0,\ \nu_1=1, \\
&= -2^{\lambda-1} & &\text{for } n+1 \equiv 2^{\lambda-1} \pmod{2^\lambda},\ \nu=2^{\lambda-3},\ \nu_1=1,
\end{aligned}\]
and from this \Go{\Here-e-2-17-16}{(16)} gives
\Weq{e-2-17-17}{17}{\begin{aligned}
\bigl((-1)^{-\beta_1}, \Theta^{-\beta}, r\bigr)\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) &= (-1)^{\beta_1} 2^\lambda, & \beta &\equiv 1 \pmod{2} \\
&= 0, & \beta &\equiv 0 \pmod{2}.
\end{aligned}}
\NFolio{2}{67}That each of the two factors vanishes for even $\beta$ can be seen by putting in \Go{\Here-e-2-17-15}{(15)}
\[n' = 1 + 2^{\lambda-1},\]
and hence
\[r^{n'} = -r, \qquad \nu_1' = 0, \qquad \nu' = 2^{\lambda-3}.\]
Then, since $n$ is odd, this formula gives
\[\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = -\Theta^{\beta 2^{\lambda-3}} \bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr).\]
But for even $\beta$ we have $\Theta^{\beta 2^{\lambda-3}} = +1$, and consequently
\Weq{}{18}{\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr) = 0;}
thus:

2. \emph{If the order of the root of unity $r$ is a power of 2 and greater than 4, the resolvent $\bigl((-1)^{\beta_1}, \Theta^\beta, r\bigr)$ vanishes if and only if $\beta$ is even.}

In the case $m=4$, and so $r=i$, we have only the two resolvents $i+i^3, i-i^3$, which we can cover by the notation $((-1)^\beta, i)$, $\beta=0,1$, and $((-1)^\beta, i)$ is $=0$ if and only if $\beta=0$.

\WSec{2}{18}{Cyclotomic fields.}{Cyclotomic fields.}
The theory of Abelian groups gives us a deeper insight into the theory of roots of unity and of the algebraic numbers that arise from them.

Let $m$ now be any positive integer, decomposed into its prime factors:
\Weq{}{1}{m = 2^\lambda q_1^{\varkappa_1} q_2^{\varkappa_2} \cdots,}
and let $r$ be a primitive $m^{\text{th}}$ root of unity. We can exclude the case $\lambda=1$ from consideration once and for all; for if $m$ is odd and $r$ runs through the primitive $m^{\text{th}}$ roots of unity, no two of them are negatives of one another, and $-r$ runs through the primitive $2m^{\text{th}}$ roots of unity.

$r$ is a root of an irreducible Abelian equation with integer coefficients and of degree
\Weq{}{2}{\nu = \varphi(m),}
as we showed in \Go{\Here-s-1-134}{\S~134} of Vol. I.

\NFolio{2}{68}The collection of all rational functions of $r$ with rational numbers as coefficients is thus a number field $\Omega(r)$ of degree $\nu$, which we call a \Example{89}\emph{cyclotomic field}. But we will take the notion of a cyclotomic field a little more generally still, to mean any field whose numbers are all rational functions of some roots of unity.

To distinguish it more precisely, we call the field $\Omega(r)$ of the $\nu^{\text{th}}$ degree, which consists of \emph{all} rational functions of an $m^{\text{th}}$ root of unity $r$, the \emph{full cyclotomic field} of order $m$ and denote it by $\Omega_m$.

Any roots of unity $r, r', r'' \ldots$, of any orders $m, m', m'' \ldots$, can always be viewed as powers of one and the same root of unity $\varrho$, whose order is the least common multiple of $m, m', m'' \ldots$. Thus a cyclotomic field that contains only rational functions of $r, r', r'' \ldots$ is a divisor of the full cyclotomic field $\Omega(\varrho)$, so we get every cyclotomic field there is by finding all the divisors of all the full cyclotomic fields.

The Galois group of the field $\Omega_m$ consists of all the substitutions
\Weq{}{3}{(r, r^n),}
as $n$ ranges over all numbers relatively prime to $m$ taken modulo $m$. For the cyclotomic equation of the $\nu^{\text{th}}$ degree, whose roots are the $r^n$, is a normal equation and hence its own Galois resolvent. Since, if $a, b$ are two of these numbers $n$, we have
\[(r, r^a)(r, r^b) = (r, r^{ab}),\]
this group is isomorphic to the group $\mathfrak{N}$ of all the number classes $N$ of numbers coprime to $m$ that we considered in the preceding sections\Sic{2x182}.

If $\mathfrak{A}$ is a divisor of $\mathfrak{N}$ and $\varrho$ a function in $\Omega_m$ belonging to $\mathfrak{A}$, the collection of rational functions of $\varrho$, $\Omega(\varrho)$, is a field contained in $\Omega_m$.

Conversely, if $\Omega$ is a divisor of $\Omega_m$ and $\varrho$ a primitive number of the field $\Omega$, and thus also a number in $\Omega_m$, then $\Omega$ can be represented as the collection of rational functions of $\varrho$ and denoted by $\Omega(\varrho)$.

\NFolio{2}{69}This function $\varrho$ then belongs to a certain group $\mathfrak{A}$ that is a divisor of $\mathfrak{N}$. We say that the group $\mathfrak{A}$ and the field $\Omega(\varrho)$ \emph{belong together} as well, and from this we draw the theorem:

1. \emph{To every divisor $\mathfrak{A}$ of $\mathfrak{N}$ there corresponds a certain cyclotomic field $\Omega(\varrho)$ contained in $\Omega_m$, and conversely to every divisor $\Omega(\varrho)$ of $\Omega_m$ there corresponds a certain divisor $\mathfrak{A}$ of the group $\mathfrak{N}$, in the sense that, if $a$ is a number from $\mathfrak{A}$, all numbers of the field $\Omega(\varrho)$ admit the permutations $(r,r^a)$, and conversely every number in $\Omega_m$ that admits these permutations is contained in $\Omega(\varrho)$.}

By Vol. I, \Go{\Here-s-1-156}{\S~156}, we get the Galois group of such a field $\Omega(\varrho)$ by decomposing $\mathfrak{N}$ into the system of cosets
\[\mathfrak{N} = \mathfrak{A} + \mathfrak{A}_1 + \mathfrak{A}_2 + \cdots\]
and finding the permutations of the cosets $\mathfrak{A},\Br  \mathfrak{A}_1,\Br  \mathfrak{A}_2 \ldots$ that composition with the elements of $\mathfrak{N}$ produces. But by \Go{\Here-s-2-4}{\S~4} this group is isomorphic to the group $\mathfrak{N}/\mathfrak{A}$, so it is also isomorphic to the reciprocal group of $\mathfrak{A}$ (\Go{\Here-s-2-12}{\S~12}), which we will denote by $\mathfrak{B}$. If $a$ is the order of $\mathfrak{A}$ and $b$ that of $\mathfrak{B}$, then $ab = \nu$, and $\varrho$ satisfies an irreducible Abelian equation of degree $b$.

2. \emph{So we get all cyclotomic fields by forming all the divisors $\mathfrak{A}$ of the group $\mathfrak{N}$ for each modulus $m$, finding a function $\varrho$ belonging to each of these groups $\mathfrak{A}$, and deriving the fields $\Omega(\varrho)$ from them.}

But we still have the question whether one and the same field $\Omega$ can occur more than once in this process, which leads us to investigate the common divisors of two cyclotomic fields.

By the definition given above, we must distinguish carefully between the group to which a field $\Omega$ \emph{belongs} and the Galois group of the field; the two groups are reciprocal to one another. Thus the field $\Omega_m$ itself belongs to the identity group, while its Galois group is $\mathfrak{N}$.

\NFolio{2}{70}We now have the theorem:

3. \emph{If $\Omega'$ and $\Omega''$ are two divisors of $\Omega_m$ belonging to the groups $\mathfrak{A}'$ and $\mathfrak{A}''$, then $\Omega''$ is a divisor of $\Omega'$ if and only if $\mathfrak{A}'$ is a divisor of $\mathfrak{A}''$.}

For if $\Omega''$ is a divisor of $\Omega'$, all numbers of $\Omega''$ must admit the substitutions of the group $\mathfrak{A}'$ to which $\Omega'$ belongs, so $\mathfrak{A}'$ must be contained in $\mathfrak{A}''$. And conversely, if $\mathfrak{A}'$ is contained in $\mathfrak{A}''$, all numbers of $\Omega''$ admit every substitution of $\mathfrak{A}'$ and so can be expressed rationally in terms of a primitive number of the field $\Omega'$; that is, $\Omega''$ is contained in $\Omega'$ (\Go{\Here-s-1-144}{\S~144} of Vol. I).

The field $\Omega_m$ contains as divisors all fields $\Omega_{m_1}$ for which $m_1$ is a divisor of $m$; for $\Omega_{m_1}$ consists of all rational functions of $r^{\frac{m}{m_1}}$. Now
\[r^{a\frac{m}{m_1}} = r^{\frac{m}{m_1}}\]
holds if and only if
\Weq{e-2-18-4}{4}{a \equiv 1 \pmod{m_1}.}

So the numbers $a$ from $\mathfrak{N}$ that satisfy congruence \Go{\Here-e-2-18-4}{(4)} form the group to which the field $\Omega_{m_1}$ belongs. We will denote this group by $\mathfrak{A}_{m_1}$ and write, symbolically,
\Weq{e-2-18-5}{5}{\mathfrak{A}_{m_1} \equiv 1 \pmod{m_1}.}
Since the degree of the field $\Omega_{m_1}$ is equal to $\varphi(m_1)$, which is also the index of the divisor $\mathfrak{A}_{m_1}$ in $\mathfrak{N}$, the order of $\mathfrak{A}_{m_1}$ is equal to $\varphi(m):\varphi(m_1)$.

If $m = m_1 m_2$ and $m_1$ is relatively prime to $m_2$, we get all the numbers of $\mathfrak{A}_{m_1}$ from $a = 1 + x m_1$ by choosing $x$ so that $a$ is congruent modulo $m_2$ to all the numbers relatively prime to $m_2$ in turn. Thus, in agreement with the general result above, we find that in this case the degree is $=\varphi(m_2)$.

But if $m_1$ and $m_2$ are any two divisors of $m$, and $\mu$ is the greatest common divisor of $m_1$ and $m_2$, then the greatest common divisor of the two fields $\Omega_{m_1}, \Omega_{m_2}$ will belong to the group we get as the least common multiple of the two groups
\Weq{}{6}{\mathfrak{A}_{m_1} \equiv 1 \pmod{m_1},\quad \mathfrak{A}_{m_2} \equiv 1 \pmod{m_2}.}
\NFolio{2}{71}But that is the group
\Weq{}{7}{\mathfrak{A}_\mu \equiv 1 \pmod{\mu},}
that is, the group consisting of all the numbers of $\mathfrak{N}$ that satisfy the congruence $a \equiv 1 \pmod{\mu}$. For to begin with, it is clear that $\mathfrak{A}_{m_1}$ and $\mathfrak{A}_{m_2}$ are divisors of $\mathfrak{A}_\mu$. So the least common multiple of $\mathfrak{A}_{m_1}$ and $\mathfrak{A}_{m_2}$ is also contained in $\mathfrak{A}_\mu$. But if on the other hand $\alpha = 1 + \xi\mu$ is any number in $\mathfrak{A}_\mu$, we can choose the numbers $a_1 = 1 + x_1 m_1$ in $\mathfrak{A}_{m_1}$ and $a_2 = 1 + x_2 m_2$ in $\mathfrak{A}_{m_2}$ so that $\alpha \equiv a_1 a_2 \pmod{m}$. We need only put $\xi\mu \equiv x_1 m_1 + x_2 m_2 + x_1 x_2 m_1 m_2 \pmod{m}$\Sic{2x183}, which is always possible by Vol. I, \Go{\Here-s-1-118}{\S~118}. Thus $\mathfrak{A}_\mu$ is also contained in the least common multiple of $\mathfrak{A}_{m_1}$ and $\mathfrak{A}_{m_2}$, which is therefore $\mathfrak{A}_\mu$ itself. Hence the theorem:

4. \emph{If $m_1$ and $m_2$ are any two natural numbers and $\mu$ is the greatest common divisor of $m_1$ and $m_2$, then the field $\Omega_\mu$ is the greatest common divisor of $\Omega_{m_1}$ and $\Omega_{m_2}$, and $\Omega_{\frac{m_1 m_2}{\mu}}$ is their least common multiple.}

It follows that if two full cyclotomic fields $\Omega_m$ and $\Omega_{m'}$ have a common divisor $\Omega$ and $m'$ is less than $m$, there must be a proper divisor $d$ of $m$ such that $\Omega$ is also a divisor of $\Omega_d$.

We will call a divisor of $\Omega_m$ \emph{primary} if it is not also contained in a full cyclotomic field $\Omega_{m'}$ with smaller $m'$. So it follows that to get all nonprimary divisors of $\Omega_m$ we let the index $d$ in $\Omega_d$ run through all proper divisors of $m$ and find the divisors of $\Omega_d$.

If we now denote all the distinct primes dividing $m$ (including 2) by $q_1, q_2, \ldots q_\tau$ and put
\Weq{}{8}{m = q_1 m_1 = q_2 m_2 = \cdots = q_\tau m_\tau,}
then every $d$ is a divisor of one of $m_1, m_2, \ldots m_\tau$, and we get the nonprimary divisors of $\Omega_m$ by finding all the divisors of the fields
\Weq{}{9}{\Omega_{m_1},\ \Omega_{m_2},\ \ldots\ \Omega_{m_\tau}.}
But these fields belong to the groups
\Weq{}{10}{Q_1 \equiv 1 \pmod{m_1},\ \ Q_2 \equiv 1 \pmod{m_2},\ \ldots\ Q_\tau \equiv 1 \pmod{m_\tau},}
\NFolio{2}{72}and so by theorem 3 a divisor $\Omega$ of $\Omega_m$ is nonprimary if and only if the group $\mathfrak{A}$ to which $\Omega$ belongs contains one of the groups $Q_1, Q_2, \ldots Q_\tau$. So if we call those divisors of the group $\mathfrak{N}$ that contain none of the groups $Q_1, Q_2 \ldots Q_\tau$ as a divisor \emph{primary divisors}, we can state the theorem:

5. \emph{To get all the primary divisors of $\Omega_m$, we must find all the primary divisors of the group $\mathfrak{N}$ and form the fields that belong to them.}

6. \emph{If, however, we list all the primary divisors of all full cyclotomic fields, we get every cyclotomic field, and each just once, each represented by roots of unity of the lowest possible order.}

The field $\Omega_{2m}$, when $m$ is odd, has no primary divisor at all and is identical with $\Omega_m$. In all other cases $\Omega_m$ is at least its own primary divisor.

Before going on, we still need to be clear about the size and structure of the groups $Q$.

\WSec{2}{19}{Primary and nonprimary divisors of the group $\mathfrak{N}$.}{Primary and nonprimary divisors of the group N.}
We denote by $q$ any one of the primes dividing $m$ and put $m = q m'$. We then consider the group
\[Q \equiv 1 \pmod{m'}.\]

To find the conditions on a number in $Q$, we use the representation of the group $\mathfrak{N}$ by a basis and the notation for the indices as we introduced and explained them in \Go{\Here-s-2-16}{\S~16}, and accordingly denote the reciprocal group of $Q$ by $P$.

We denote the indices of a number in $Q$ by
\[\gamma_{-1}, \gamma_0, \gamma_1, \ldots \gamma_\mu,\]
and those of a number in $P$ by
\[\delta_{-1}, \delta_0, \delta_1, \ldots \delta_\mu.\]

\NFolio{2}{73}Then the $\gamma$ must satisfy the condition:
\Weq{e-2-19-1}{1}{C_{-1}^{\gamma_{-1}} C_0^{\gamma_0} C_1^{\gamma_1} \dots C_\mu^{\gamma_\mu} \equiv 1 \pmod{m'}.}

This condition requires all indices except the one corresponding to the prime $q$, which we denote by $\gamma$, to be zero. For $\gamma$ itself, we must distinguish whether $q$ still divides $m'$ or not, that is, whether $q$ is a repeated factor of $m$ or occurs just once. If $q$ is no longer contained in $m'$, congruence \Go{\Here-e-2-19-1}{(1)} imposes no restriction at all on $\gamma$, and $\gamma$ can take any value modulo $c$, that is, any of the values $0, 1, \dots q - 2$.

But if $q$ is still contained in $m'$, so that $m$ is divisible by $q^\varkappa$ and $\varkappa > 1$, condition \Go{\Here-e-2-19-1}{(1)} requires
\[C^\gamma \equiv 1 \pmod{q^{\varkappa-1}},\]
hence
\Weq{}{2}{\gamma \equiv 0 \, \left(\mathrm{mod}\ \dfrac{c}{q}\right),}
and thus $\gamma$ can take any of the values
\[0, \dfrac{c}{q}, \dfrac{2c}{q}, \dots \dfrac{(q-1)c}{q}.\]
In the first case the order of the group $Q$ is equal to $q - 1$, in the second to $q$.

By theorem 7 of \Go{\Here-s-2-12}{\S~12} and formula \Go{\Here-e-2-16-7}{(7) of \S~16}, we get the indices $\delta$ of a number from the group $P$ from the condition that for all admissible $\gamma$ we must have
\Weq{e-2-19-3}{3}{\varepsilon_{-1}^{\gamma_{-1}\delta_{-1}} \varepsilon_0^{\gamma_0\delta_0} \varepsilon_1^{\gamma_1\delta_1} \dots \varepsilon_\mu^{\gamma_\mu\delta_\mu} = 1.}
But given what we have just shown about the indices $\gamma$, \Go{\Here-e-2-19-3}{(3)} requires only that the index $\delta$ corresponding to the prime $q$ be divisible by $q$ or by $q - 1$, according as $q$ occurs more than once or only once in $m$. We therefore single out the theorem:

7. \emph{The reciprocal group $P$ of $Q$ is characterized by the fact that the index $\delta$ corresponding to $q$ is divisible, for all its numbers, by $q$ or by $q - 1$, according as $q$ occurs more than once or only once in $m$.}

\noindent And from this:

8. \emph{A nonprimary divisor $\mathfrak{A}$ of $\mathfrak{N}$ is characterized by the fact that in the reciprocal group $\mathfrak{B}$}
\NFolio{2}{74}\emph{the index $\beta$ corresponding to some prime $q$ is divisible, for all the numbers $b$, by $q$ or by $q - 1$, according as $q$ occurs more than once or only once among the prime factors of $m$.}

\WSec{2}{20}{The cyclotomic periods.}{The cyclotomic periods.}
The simplest functions that suggest themselves when we try to represent cyclotomic fields are the \emph{cyclotomic periods}, a direct generalization of the Gauss periods considered in \Go{\Here-s-1-167}{\S~167} of Vol. I. Here is what we mean by them.

Let $\mathfrak{A}$ be a divisor of the group $\mathfrak{N}$ of index $e$, and let $a$ run through the numbers of $\mathfrak{A}$. If $r$ is a primitive $m^{\text{th}}$ root of unity, the sum
\Weq{e-2-20-1}{1}{\eta = \sum\limits^{a}\, r^a}
is called \emph{a cyclotomic period belonging to the group $\mathfrak{A}$} of index $e$.

If we make one of the substitutions $(r, r^a)$ in \Go{\Here-e-2-20-1}{(1)}, $\eta$ remains unchanged, as follows at once from the fact that the $a$ form a group.

To decompose $\mathfrak{N}$ into the cosets of $\mathfrak{A}$, we must choose the numbers $1, n_1, n_2, \ldots n_{e-1}$ from $\mathfrak{N}$ so that we get
\Weq{}{2}{\mathfrak{N} = \mathfrak{A} + \mathfrak{A} n_1 + \mathfrak{A} n_2 + \cdots + \mathfrak{A} n_{e-1}.}
If we then apply the substitutions
\Weq{}{3}{(r, r), (r, r^{n_1}), \ldots (r, r^{n_{e-1}}),}
to $\eta$, it goes over into the conjugate periods
\Weq{e-2-20-4}{4}{\eta, \eta_1, \ldots \eta_{e-1},}
and if these are all distinct, $\eta$ \emph{belongs} to the group $\mathfrak{A}$. The field $\Omega(\eta)$ belonging to $\mathfrak{A}$ consists of all rational functions of $\eta$, and the numbers $\eta_1 \ldots \eta_{e-1}$ all belong to the same group $\mathfrak{A}$.

But if the quantities \Go{\Here-e-2-20-4}{(4)} are not all distinct, the number $\eta$ belongs not to the group $\mathfrak{A}$ but to a larger group $\mathfrak{A}'$, of which $\mathfrak{A}$
\NFolio{2}{75}is a divisor. To find the conditions under which this happens, we extend a little further the notion of \emph{resolvents}, which we already considered in \Go{\Here-s-2-17}{\S~17}.

Let $n$ run through the numbers of the group $\mathfrak{N}$, and let $\chi(n)$ denote one of its characters. Then, if $r$ is an $m^{\text{th}}$ root of unity, the extended resolvents are:
\Weq{e-2-20-5}{5}{(\chi, r) = \sum\limits^{n} \chi(n) r^n.}

If $\mathfrak{B}$ denotes the group reciprocal to $\mathfrak{A}$ and $b$ runs through the numbers of $\mathfrak{B}$, then by \Go{\Here-s-2-12}{\S~12}, 7 there are as many characters $\chi_b$ as the order of $\mathfrak{B}$, distinguished by the fact that
\[\chi_b(a) = 1\]
for every number $a$ in the group $\mathfrak{A}$. By the definition of characters in \Go{\Here-e-2-11-4}{\S~11, (4)}, it follows that for every $n$:
\Weq{}{6}{\chi_b(a n) = \chi_b(n),}
that is, the character $\chi_b$ takes one and the same value for all numbers in any given coset $\mathfrak{A} n_1,\Br  \mathfrak{A} n_2 \ldots$. Thus the resolvent $(\chi_b, r)$ depends only on the periods $\eta$ and takes the form:
\Weq{e-2-20-7}{7}{(\chi_b, r) = \eta + \chi_b(n_1) \eta_1 + \cdots + \chi_b(n_{e-1}) \eta_{e-1}.}

If $\eta$ belongs to a group $\mathfrak{A}'$, then the conjugate numbers $\eta_1, \eta_2, \ldots \eta_{e-1}$ belong to the same group (because $\mathfrak{A}'$ is a normal divisor of $\mathfrak{N}$, Vol. I, \Go{\Here-s-1-154}{\S~154}). So if $a'$ is any number in $\mathfrak{A}'$, the quantities $\eta,\Br  \eta_1,\Br  \eta_2,\Br  \ldots\Br  \eta_{e-1}$ are left unchanged by the substitution $(r, r^{a'})$, and by \Go{\Here-e-2-20-7}{(7)} we also have
\Weq{e-2-20-8}{8}{(\chi_b, r) = (\chi_b, r^{a'}).}

On the other hand, since $a' n$ runs through the whole group $\mathfrak{N}$ as $n$ does, \Go{\Here-e-2-20-5}{(5)} gives
\[\begin{aligned}
(\chi_b, r) &= \sum\limits^{n} \chi_b(n a') r^{n a'} = \chi_b(a') \sum\limits^{n} \chi_b(n) r^{n a'}\\
&= \chi_b(a') (\chi_b, r^{a'}),
\end{aligned}\]
hence by \Go{\Here-e-2-20-8}{(8)}:
\Weq{e-2-20-9}{9}{(\chi_b, r) = \chi_b(a') (\chi_b, r).}

If $\mathfrak{A}$ is not identical with $\mathfrak{A}'$ but is a proper divisor of $\mathfrak{A}'$, then the group $\mathfrak{B}'$ reciprocal to $\mathfrak{A}'$ is a proper divisor of $\mathfrak{B}$ (by \Go{\Here-s-2-12}{\S~12}, 9)\Sic{2x185}. So if $b$ is a number in $\mathfrak{B}$ that is not
\NFolio{2}{76}also in $\mathfrak{B}'$, we can choose $a'$ so that $\chi_b(a')$ is not $= 1$. But then \Go{\Here-e-2-20-9}{(9)} gives
\Weq{}{10}{(\chi_b, r) = 0,}
hence the theorem:

1. \emph{If the period $\eta$ belongs not to $\mathfrak{A}$ but to a larger group $\mathfrak{A}'$, then every resolvent $(\chi_b, r)$ vanishes for which $b$ is a number in $\mathfrak{B}$ that does not occur in $\mathfrak{B}'$.}

To inquire further into the conditions of this theorem, we must consider how the characters are formed.

We use the notation introduced at the end of \Go{\Here-s-2-16}{\S~16}. Then if $\beta_{-1},\Br  \beta_0,\Br  \beta_1,\Br  \ldots\Br  \beta_\mu$ are the indices of $b$ and $\nu_{-1},\Br  \nu_0,\Br  \nu_1,\Br  \ldots\Br  \nu_\mu$ those of $n$, we have
\Weq{}{11}{\chi_b(n) = \varepsilon_{-1}^{\beta_{-1}\,\nu_{-1}}\, \varepsilon_0^{\beta_0\nu_0}\, \varepsilon_1^{\beta_1\nu_1} \ldots \varepsilon_\mu^{\beta_\mu\nu_\mu}.}

If $r_0, r_1, \ldots r_\mu$ denote primitive roots of unity of orders $2^\lambda,\Br  q_1^{\varkappa_1},\Br  q_2^{\varkappa_2},\Br  \ldots\Br  q_\mu^{\varkappa_\mu}$, we can represent any primitive $m^{\text{th}}$ root of unity in the form (Vol. I, \Go{\Here-s-1-132}{\S~132})
\Weq{}{12}{r = r_0 r_1 \ldots r_\mu.}
If we determine $n_0, n_1, \ldots n_\mu$ from the congruences
\Weq{}{13}{n \equiv n_0 \pmod{2^\lambda}, \quad n \equiv n_1 \pmod{q_1^{\varkappa_1}}, \ldots n \equiv n_\mu \pmod{q_\mu^{\varkappa_\mu}},}
then by \Go{\Here-e-2-20-5}{(5)} $(\chi_b, r)$ splits into the product of the following sums:
\Weq{}{14}{\sum\limits^{n_0}\, \varepsilon_{-1}^{\beta_{-1}\,\nu_{-1}}\, \varepsilon_0^{\beta_0\nu_0}\, r_0^{n_0}, \quad \sum\limits^{n_1}\, \varepsilon_1^{\beta_1\nu_1}\, r_1^{n_1}, \ldots \sum\limits^{n_\mu}\, \varepsilon_\mu^{\beta_\mu\nu_\mu}\, r_\mu^{n_\mu}.}

Now if $b$ is a number that occurs in $\mathfrak{B}$ but not in $\mathfrak{B}'$, one of these sums must vanish by theorem 1.

By \Go{\Here-s-2-17}{\S~17} the necessary and sufficient condition for this is that one of the congruences
\Weq{e-2-20-15}{15}{\beta_0 \equiv 0 \pmod{2}, \quad \beta_1 \equiv 0 \pmod{q_1}, \ldots \beta_\mu \equiv 0 \pmod{q_\mu}}
be satisfied, and specifically one whose modulus occurs more than once as a factor of $m$.

To begin with, if the assumption of theorem 1 holds, this condition must be satisfied for every number $b$ that occurs in $\mathfrak{B}$ but not in $\mathfrak{B}'$. But if $b'$ is a number in $\mathfrak{B}'$, then for every integer exponent $x$ the product $b'^{x} b$ is in $\mathfrak{B}$ but
\NFolio{2}{77}not in $\mathfrak{B}'$. So if $\beta_0',\Br  \beta_1',\Br  \dots\Br  \beta_\mu'$ are the indices of $b'$, for every $x$ one of the congruences
\Weq{e-2-20-16}{16}{\begin{aligned}
x\beta_0' + \beta_0 &\equiv 0 \pmod{2} \\
x\beta_1' + \beta_1 &\equiv 0 \pmod{q_1} \\
&\cdots\cdots\cdots\cdots \\
x\beta_\mu' + \beta_\mu &\equiv 0 \pmod{q_\mu}
\end{aligned}}
must be satisfied.

Now if two numbers $\beta', \beta$ are not both divisible by a prime $q$, we can always choose $x$ so that $x\beta' + \beta$ is not divisible by $q$. We need only take $x$ not divisible by $q$ when $\beta$ is divisible by $q$, and take $x$ divisible by $q$ when $\beta$ is not divisible by $q$. We can therefore also choose $x$ to meet several such requirements at once. So it follows from \Go{\Here-e-2-20-16}{(16)} that either $\beta_0', \beta_0$ must be divisible by $2$, or $\beta_1', \beta_1$ by $q_1 \dots$, or $\beta_\mu', \beta_\mu$ by $q_\mu$. That is, one of the congruences \Go{\Here-e-2-20-15}{(15)} must be satisfied even when $b$ is any number in $\mathfrak{B}$, whether it occurs in $\mathfrak{B}'$ or not. Finally, it again follows from \Go{\Here-e-2-20-16}{(16)}, if we let $b, b'$ stand for any two numbers in $\mathfrak{B}$, that one and the same congruence among \Go{\Here-e-2-20-15}{(15)} must hold for all numbers in $\mathfrak{B}$. We can now sum this up as follows:

2. \emph{If the period $\eta$ does not belong to $\mathfrak{A}$, there must be a prime $q$ among the primes (including 2) that occur more than once in $m$ such that for every number $b$ in $\mathfrak{B}$ the index $\beta$ corresponding to $q$ is divisible by $q$.}

We now consider the group $Q$, defined in the notation \Go{\Here-e-2-18-5}{(5) of \S~18} by the congruence
\Weq{}{17}{Q \equiv 1 \pmod{\dfrac{m}{q}},}
and denote the reciprocal group by $P$.

By theorem 7 of \Go{\Here-s-2-19}{\S~19}, every group that, like $\mathfrak{B}$, has the property that the index $\beta$ corresponding to $q$ is divisible by $q$ is a divisor of the group $P$. Consequently, by \Go{\Here-s-2-12}{\S~12}, 9\Sic{2x186}, $Q$ is a divisor of $\mathfrak{A}$, so by \Go{\Here-s-2-19}{\S~19}, 8, $\mathfrak{A}$ is a nonprimary divisor of $\mathfrak{N}$. This brings us to the theorem:

3. \emph{If $\mathfrak{A}$ is a primary divisor of $\mathfrak{N}$, the period $\eta$ belongs to the group $\mathfrak{A}$.}

\NFolio{2}{78}All primary divisors of the full cyclotomic field $\Omega_m$ can therefore be represented in the form $\Omega(\eta)$; that is, all the numbers of such a divisor can be expressed rationally in terms of the cyclotomic periods $\eta$. And since the nonprimary divisors of $\Omega_m$ reappear as primary divisors of lower cyclotomic fields, it follows that:

4. \emph{All cyclotomic fields can be represented in the form $\Omega(\eta)$.}

\noindent Or, in other words:

5. \emph{Every rational function of roots of unity can be represented as a rational function of a cyclotomic period.}

\noindent And this theorem can also be stated in the following form:

6. \emph{If $\mathfrak{A}$ is any primary or nonprimary divisor of $\mathfrak{N}$ of index $e$, there is a divisor $m_1$ of $m$ and a cyclotomic period $\eta$ of index $e$ lying in $\Omega_{m_1}$ such that $\eta$, considered as a function of $r$, is a function belonging to the group $\mathfrak{A}$; that is, if $a$ belongs to $\mathfrak{A}$, it remains unchanged under the substitution $(r, r^a)$, and over all the substitutions of $\mathfrak{N}$ it takes $e$ distinct values.}

If $a$ runs through a group $\mathfrak{A}$ that is a primary divisor of $\mathfrak{N}$, and we set
\[\eta_h = \sum\limits^{a} r^{ah}\]
even when $h$ is not relatively prime to $m$, we can express these quantities $\eta_h$, which all admit the permutations of the group $\mathfrak{A}$, rationally in terms of $\eta = \sum r^a$. Conversely, every rational function of $\eta$ can also be expressed linearly in terms of the $\eta_h$. To prove this it is enough to show that the product of two $\eta_h$ can be expressed linearly in terms of the $\eta_h$. But we have:
\[\eta_h \eta_k = \sum\limits^{a, a'} r^{ha + ka'};\]
if we sum first over $a'$ with $a$ fixed, we can replace $a'$ by $aa'$, since $aa'$ runs through the group $\mathfrak{A}$ as $a'$ does. This gives
\[\eta_h \eta_k = \sum\limits^{a, a'} r^{a(h + ka')} = \sum\limits^{a'} \eta_{h + ka'}.\]

\NFolio{2}{79}If the prime $q$ occurs only once in $m$ and $\mathfrak{A}$ is divisible by $Q$, then $\mathfrak{A}$ is not primary, to be sure, but the period $\eta$ nevertheless belongs to the group $\mathfrak{A}$.

In this case, however, $\eta$ can be expressed in terms of roots of unity of lower order. We can find this expression as follows. All numbers of $Q$ are of the form $1 + hm'$, where $h$ runs through the numbers $0, 1, \dots q - 1$, except for the single value for which
\Weq{e-2-20-18}{18}{1 + hm' = kq}
becomes divisible by $q$. If, then, on the assumption that $\mathfrak{A}$ is divisible by $Q$, we set
\[\mathfrak{A} = Q + Qa_1 + Qa_2 \dots,\]
it follows that every number $a$ in $\mathfrak{A}$ is of the form
\Weq{}{19}{a = a'(1 + hm'),}
where $a'$ runs through the numbers $1, a_1, a_2 \dots$. We can further conclude that the residues of the numbers $1, a_1, a_2 \dots$\Sic{2x187} modulo $m'$ form a group. If we now sum over all values $h = 0, 1, \dots q - 1$ and then take out the one value determined by \Go{\Here-e-2-20-18}{(18)}, it follows that:
\[\eta = \sum\limits^{a} r^a = \sum\limits^{a'} \sum\limits^{h} r^{a'(1 + hm')} - \sum\limits^{a'} r^{a'kq},\]
or, since $\sum\limits^{h} r^{a'm'h} = 0$:
\[\eta = -\sum\limits^{a'} r^{a'kq}.\]

Now $r^q$ is an $m'^{\text{th}}$ root of unity, so apart from its sign $\eta$ is equal to a period formed from $m'^{\text{th}}$ roots of unity\footnote{Compare the paper by Fuchs: Ueber die Perioden, welche aus den Wurzeln der Gleichung $\omega^n = 1$ gebildet sind, wenn $n$ eine zusammengesetzte Zahl ist. Crelle's Journal, vol.~61 (1863).}.

\WSec{2}{21}{Cyclotomic fields with given group.}{Cyclotomic fields with given group.}
What we have found, then, is that every cyclotomic period
\[\eta = \sum\limits^{a} r^a\]
in which $r$ is a primitive $m^{\text{th}}$ root of unity and $a$ runs through the numbers of a group $\mathfrak{A}$, provided that $\mathfrak{A}$ is a primary divisor of $\mathfrak{N}$,
\NFolio{2}{80}is a root of an Abelian equation whose group is isomorphic to the group $\mathfrak{B}$ reciprocal to $\mathfrak{A}$.

The problem we now set ourselves and intend to solve is this:

I. \emph{Find in all possible ways the modulus $m$ and the group $\mathfrak{A}$ such that $\mathfrak{B}$ has an arbitrarily given system of invariants.}

\noindent Or, what amounts to the same thing:

\emph{Find all cyclotomic fields with a given group.}

In doing so we always assume that $\mathfrak{A}$ is to be a primary divisor of $\mathfrak{N}$, since otherwise we would get one and the same field more than once. The problem falls into two parts, namely:

II. \emph{Which moduli $m$ can give rise to a group $\mathfrak{B}$ with given invariants}?

III. \emph{How do we find this group $\mathfrak{B}$ and the corresponding group} $\mathfrak{A}$?

In this investigation we must change our earlier notation a little to keep things clear. The exceptional position of the prime 2, which we always had to take into account in our previous work, made a somewhat cumbersome notation necessary. We will no longer need to make this distinction to the same extent, so the notation can now be simplified.

We denote the indices of a number $a$ in the group $\mathfrak{A}$ by
\[\alpha_1, \alpha_2, \dots \alpha_\mu \quad \text{(indices of $a$)}\]
and the corresponding index moduli by
\[c_1, c_2, \dots c_\mu \quad \text{(index moduli)},\]
so that $\mu$ equals the number of primes dividing $m$ or, if $m$ is divisible by 8, is greater by 1.

Further, let
\[\omega_1, \omega_2, \dots \omega_\mu\]
be primitive roots of unity of orders $c_1, c_2, \dots c_\mu$. If the indices of a number $b$ in the group $\mathfrak{B}$ reciprocal to $\mathfrak{A}$ are
\[\beta_1, \beta_2, \dots \beta_\mu \quad \text{(indices of $b$)},\]
\NFolio{2}{81}then the relation between the $\alpha$ and the $\beta$ is expressed by the equation
\Weq{e-2-21-1}{1}{\omega_1^{\alpha_1\beta_1}\,\omega_2^{\alpha_2\beta_2}\,\dots\,\omega_\mu^{\alpha_\mu\beta_\mu}=1.}

We denote the invariants of the group $\mathfrak{B}$, which by \Go{\Here-s-2-10}{\S~10} are all prime powers, by
\[i_1, i_2, \dots i_\nu \quad (\text{invariants of } \mathfrak{B}).\]
We take these invariants to be arbitrarily given prime powers and denote their least common multiple by $J$, so that we can write
\Weq{e-2-21-2}{2}{J=i_1i_1'=i_2i_2'=\dots=i_\nu i_\nu'.}

We also assume that $\mathfrak{A}$ is a primary divisor of $\mathfrak{N}$, which by \Go{\Here-s-2-19}{\S~19}, 8 is equivalent to the condition:

IV. \emph{None of the indices $\beta$ is to be divisible for all numbers $b$ by $q$ if the corresponding prime $q$ occurs more than once in $m$, or by $q-1$ if $q$ occurs only once in $m$.}

By the definition of the invariants, the group $\mathfrak{B}$ must have a basis with elements
\[\begin{aligned}
&\phantom{\text{of the orders}} \quad g_1, g_2, \dots g_\nu \quad (\text{basis of } \mathfrak{B})\\
&\text{of the orders} \quad i_1, i_2, \dots i_\nu,
\end{aligned}\]
so that each number $b$ occurs once and only once in the form
\Weq{e-2-21-3}{3}{b\equiv g_1^{x_1}g_2^{x_2}\dots g_\nu^{x_\nu} \pmod{m}}
when the exponents $x_1, x_2, \dots x_\nu$ each run through a complete system of residues modulo $i_1, i_2, \dots i_\nu$.

The quantities of the form \Go{\Here-e-2-21-3}{(3)} certainly form a group when $g_1, g_2, \dots g_\nu$ are arbitrary numbers and the integer exponents $x$ vary without restriction. But if the $g_h$ are to be the elements of a basis of this group and their orders are to be $i_h$, then $1\equiv g_1^{x_1}g_2^{x_2}\dots\Br  g_\nu^{x_\nu} \pmod{m}$ can hold only when $x_h$ is divisible by $i_h$. Thus:

1. \emph{The necessary and sufficient condition for $g_1, g_2, \dots g_\nu$ to be the elements of a basis of a group $\mathfrak{B}$, with orders $i_1, i_2, \dots i_\nu$, is that the congruence}
\Weq{}{4}{g_1^{x_1}g_2^{x_2}\dots g_\nu^{x_\nu}\equiv 1 \pmod{m}}
\NFolio{2}{82}\emph{hold if and only if the congruences}
\Weq{}{5}{x_1\equiv 0 \pmod{i_1},\quad x_2\equiv 0 \pmod{i_2},\quad \dots\ x_\nu\equiv 0 \pmod{i_\nu}}
\emph{hold simultaneously.}

Thus $J$ is the least positive number that satisfies the congruence
\[b^J\equiv 1 \pmod{m}\]
for all $b$, or the least positive number for which, for every system of the $\beta$,
\Weq{e-2-21-6}{6}{J\beta_1\equiv 0 \pmod{c_1},\quad J\beta_2\equiv 0 \pmod{c_2},\quad \dots\ J\beta_\mu\equiv 0 \pmod{c_\mu}.}

This gives us our first conclusions about the composition of the number $m$.

a) \emph{An odd prime $q$ that does not divide $J$ can occur only once in $m$.}

For if $m$ is divisible by $q^\varkappa$, then one of the quantities $c$, say $c_1=\varphi(q^\varkappa)=q^{\varkappa-1}(q-1)$, is itself divisible by $q$ if $\varkappa>1$. It follows from \Go{\Here-e-2-21-6}{(6)} that all the $\beta_1$ would have to be divisible by $q$, contrary to assumption IV.

b) \emph{An odd prime $q$ that divides $J$ can occur in $m$ at most once more than it occurs in $J$.}

For we can conclude in just the same way that if $c_1=q^{\varkappa-1}(q-1)$ and $J$ is not divisible by $q^{\varkappa-1}$, all the $\beta_1$ would have to be divisible by $q$.

c) \emph{If $J$ is odd, then $m$ must also be odd.}

For if $m$ is divisible by a power of 2, and hence at least by 4, the index modulus corresponding to 2 is even, and by \Go{\Here-e-2-21-6}{(6)} the corresponding $\beta$ would all have to be even, contrary to requirement IV.

d) \emph{If $J$ is divisible by a power of 2, then $m$ can contain the factor 2 at most two more times than $J$ does.}

For if $m$ is divisible by $2^\lambda$ and $\lambda>2$, two of the index moduli are
\[c_1=2,\quad c_2=2^{\lambda-2}.\]

\NFolio{2}{83}So if $J$ were not divisible by $2^{\lambda-2}$, all the $\beta_2$ would have to be divisible by 2, again contrary to requirement IV.

e) \emph{If $q$ is a prime that occurs only once in $m$, then $q-1$ must be divisible by at least one of the primes dividing $J$.}

For if $c_1=q-1$ were relatively prime to $J$, then all the $\beta_1$ would have to be divisible by $q-1$, contrary to IV. The remaining conditions on $m$ will emerge later.

\emph{Finding the group $\mathfrak{B}$:}

The group $\mathfrak{B}$ is determined once its basis $g_1, g_2, \dots g_\nu$ is given. We will determine the elements of the basis by their indices, and so introduce the following notation:
\Weq{e-2-21-7}{7}{\begin{aligned}
&\gamma_{1,1}, \gamma_{1,2}, \dots \gamma_{1,\mu} \quad \text{the indices of } g_1\\
&\gamma_{2,1}, \gamma_{2,2}, \dots \gamma_{2,\mu} \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad g_2\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
&\gamma_{\nu,1}, \gamma_{\nu,2}, \dots \gamma_{\nu,\mu} \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad g_\nu.
\end{aligned}}

By \Go{\Here-e-2-21-3}{(3)}, the indices $\beta_1, \beta_2, \dots \beta_\mu$ of any element $b$ then take the form:
\Weq{e-2-21-8}{8}{\begin{aligned}
\beta_1 &\equiv \gamma_{1,1}x_1+\gamma_{2,1}x_2+\dots+\gamma_{\nu,1}x_\nu \pmod{c_1}\\
\beta_2 &\equiv \gamma_{1,2}x_1+\gamma_{2,2}x_2+\dots+\gamma_{\nu,2}x_\nu \pmod{c_2}\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\beta_\mu &\equiv \gamma_{1,\mu}x_1+\gamma_{2,\mu}x_2+\dots+\gamma_{\nu,\mu}x_\nu \pmod{c_\mu}.
\end{aligned}}
We now ask what conditions on the numbers $\gamma_{h,k}$ are necessary and sufficient for $g_1, g_2 \dots g_\nu$ to be the basis of a group $\mathfrak{B}$ with the required properties. According to 1, the first thing we need is this:

2. \emph{The numbers $\gamma_{h,k}$ must be such that the congruences}
\Weq{e-2-21-9}{9}{\begin{aligned}
\gamma_{1,1}x_1+\gamma_{2,1}x_2+\dots+\gamma_{\nu,1}x_\nu &\equiv 0 \pmod{c_1}\\
\gamma_{1,2}x_1+\gamma_{2,2}x_2+\dots+\gamma_{\nu,2}x_\nu &\equiv 0 \pmod{c_2}\\
&\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\gamma_{1,\mu}x_1+\gamma_{2,\mu}x_2+\dots+\gamma_{\nu,\mu}x_\nu &\equiv 0 \pmod{c_\mu}
\end{aligned}}
\emph{hold if and only if the congruences}
\Weq{}{10}{x_1\equiv 0 \pmod{i_1},\quad x_2\equiv 0 \pmod{i_2},\quad \dots\ x_\nu\equiv 0 \pmod{i_\nu}}
\emph{also hold.}

\NFolio{2}{84}If this condition is met, then $g_1, g_2, \dots g_\nu$ certainly form the basis of a group with invariants $i_1, i_2, \dots i_\nu$. But if the requirement laid down in IV is also to be met, we have the further consequence:

3. \emph{If $q_h$ is a prime dividing $m$ to which the index $\beta_h$ corresponds, then the $\nu$ quantities}
\[\gamma_{1,h}, \gamma_{2,h}, \dots \gamma_{\nu,h},\]
\emph{must not all be divisible by $q_h$ when $q_h$ occurs more than once in $m$, or by $q_h-1$ when $q_h$ occurs only once in $m$.}

Conditions 2 and 3 are therefore necessary and sufficient, and all that remains is to put them in a form that lets us decide whether they can be met.

We denote by $\delta_{k,h}$ \emph{the greatest common divisor of $i_k$ and} $c_h$ and set
\Weq{e-2-21-11}{11}{i_k=\delta_{k,h}\,i_{k,h}, \quad c_h=\delta_{k,h}\,c_{k,h}, \quad \begin{aligned}k&=1,2,\dots\nu,\\ h&=1,2,\dots\mu,\end{aligned}}
so that $i_{k,h}$ and $c_{k,h}$ are \emph{relatively prime}. Notice that the quantities
\[\delta_{k,h}, \quad i_{k,h}, \quad c_{k,h}\]
are completely determined by $m$ and the invariants $i_k$. By the definition of the invariants, the $\delta_{k,h}$ and $i_{k,h}$ must be \emph{prime powers}.

From the assumptions we made about the number $m$ in a) through d), there is a consequence for the $c_{k,h}$ that we must point out.

4. \emph{If $q_h^\varkappa$ is one of the factors of $m$ corresponding to the index $\beta_h$, so that $c_h=q_h^{\varkappa-1}(q_h-1)$, or $c_h=2^{\varkappa-2}$ when $q=2$ and $\varkappa>2$, and $c_h=2$ when $\varkappa=2$, then, if $\varkappa>1$, the numbers}
\Weq{e-2-21-12}{12}{c_{1,h}, c_{2,h}, \dots c_{\nu,h}}
\emph{cannot all be divisible by $q_h$, and if $\varkappa=1$, they cannot all be divisible by $q_h-1$\Sic{2x188}.}

For if all the quantities \Go{\Here-e-2-21-12}{(12)} are divisible by $q_h$, then by \Go{\Here-e-2-21-11}{(11)} none of the numbers
\Weq{e-2-21-13}{13}{\delta_{1,h},\ \delta_{2,h}, \dots \delta_{\nu,h}}
\NFolio{2}{85}is divisible by $q_h^{\varkappa-1}$, and none of the numbers
\Weq{}{14}{i_{1,h},\ i_{2,h},\ \dots\ i_{\nu,h}}
is divisible by $q_h$. Consequently, by \Go{\Here-e-2-21-11}{(11)}, none of the numbers $i_1, i_2, \dots i_\nu$, and hence not $J$ either, is divisible by $q_h^{\varkappa-1}$, contrary to assumptions a) and b). For $q_h = 2$ we need only put $\varkappa - 1$ or $2$ (when $\varkappa = 2$) in place of $\varkappa$ in this argument to reach the same contradiction with c) and d).

But if $\varkappa = 1$ and the numbers \Go{\Here-e-2-21-12}{(12)} are all divisible by $q_h - 1$, then they must all equal $q_h - 1$; the numbers \Go{\Here-e-2-21-13}{(13)} are all $= 1$, and it would follow that the numbers $i_k$, and hence $J$ as well, are relatively prime to $q_h - 1$, contrary to assumption e).

Returning now to the requirement in 2 for the quantities $\gamma_{k,h}$, we see first that the congruences \Go{\Here-e-2-21-9}{(9)} must hold when we set $x_k = i_k$ and the other $x = 0$, so that:
\[\gamma_{k,h}\, i_k \equiv 0 \pmod{c_h},\]
and hence by \Go{\Here-e-2-21-11}{(11)}:
\[i_{k,h}\, \gamma_{k,h} \equiv 0 \pmod{c_{k,h}}.\]

But since $i_{k,h}$ and $c_{k,h}$ are relatively prime, $\gamma_{k,h}$ must be divisible by $c_{k,h}$. We therefore introduce a new system of integers $e_{k,h}$ by the equations
\Weq{e-2-21-15}{15}{\gamma_{k,h} = c_{k,h}\, e_{k,h}}
and look for the conditions on these numbers that follow from 2. Since the numbers $\gamma_{k,h}$, as their definition shows, are determined only modulo $c_h$, we need determine $e_{k,h}$ only modulo $\delta_{k,h}$. If we take one of the congruences \Go{\Here-e-2-21-9}{(9)}:
\[\gamma_{1,h}x_1 + \gamma_{2,h}x_2 + \cdots + \gamma_{\nu,h}x_\nu \equiv 0 \pmod{c_h},\]
and introduce \Go{\Here-e-2-21-15}{(15)} into it, it takes the form:
\Weq{e-2-21-16}{16}{c_{1,h}e_{1,h}x_1 + c_{2,h}e_{2,h}x_2 + \cdots + c_{\nu,h}e_{\nu,h}x_\nu \equiv 0 \pmod{c_h}.}

Now in this congruence we put, by \Go{\Here-e-2-21-11}{(11)}:
\[c_{k,h} = \frac{c_h}{\delta_{k,h}} = \frac{c_h\, i_{k,h}}{i_k}\,.\]

Thus the congruences \Go{\Here-e-2-21-16}{(16)} are equivalent to the requirement that
\[\Folio{2}{86}\frac{e_{1,h}i_{1,h}x_1}{i_1} + \frac{e_{2,h}i_{2,h}x_2}{i_2} + \cdots \frac{e_{\nu,h}i_{\nu,h}x_\nu}{i_\nu}\]
be integers or, using the notation \Go{\Here-e-2-21-2}{(2)}, to the congruences:
\Weq{e-2-21-17}{17}{e_{1,h}i_{1,h}i'_1x_1 + e_{2,h}i_{2,h}i'_2x_2 + \cdots e_{\nu,h}i_{\nu,h}i'_\nu x_\nu \equiv 0 \pmod{J}.}

These congruences, as we see, are always satisfied when $x_1$ is divisible by $i_1$, $x_2$ by $i_2 \dots$, and $x_\nu$ by $i_\nu$. So requirement 2 now reduces to this:

5. \emph{The $e_{k,h}$ are to be chosen so that the congruences \Go{\Here-e-2-21-17}{(17)} hold for no values of the $x$ other than those satisfying the congruences $x_k \equiv 0 \pmod{i_k}$.}

To this we must add requirement 3 in another form:

6. \emph{The numbers}
\[c_{1,h}e_{1,h},\ c_{2,h}e_{2,h},\ \dots\ c_{\nu,h}e_{\nu,h}\]
\emph{must not all be divisible by $q_h$ when $\varkappa > 1$, or by $(q_h - 1)$ when $\varkappa = 1$.}

By 4, there is nothing impossible about requirement 6.

\emph{Requirements 5 and 6 give the necessary and sufficient conditions on the numbers $e_{k,h}$\Sic{2x189}.}

The only question now is whether, and under what assumptions, these requirements can be met by a suitable choice of the $e_{k,h}$.

This question becomes much simpler because congruence \Go{\Here-e-2-21-17}{(17)} can be split into several congruences. The invariants $i_k$, as we have assumed, are prime powers. Let $p$ denote one of these primes, and let
\Weq{}{18}{i_1 = p^{\pi_1},\ i_2 = p^{\pi_2},\ \dots\ i_\varrho = p^{\pi_\varrho},}
while the remaining $i_k$, if there are any, are not divisible by $p$. Let $\pi$ denote the greatest of the exponents $\pi_1, \pi_2, \dots \pi_\varrho$.

We then have
\[J = p^\pi J',\]
and $J'$ is not divisible by $p$. We also have
\[i'_1 = p^{\pi-\pi_1}J',\ i'_2 = p^{\pi-\pi_2}J',\ \dots\ i'_\varrho = p^{\pi-\pi_\varrho}J',\]
while $i'_{\varrho+1}, \dots i'_\nu$ are divisible by $p^\pi$.

\NFolio{2}{87}Thus congruence \Go{\Here-e-2-21-17}{(17)} implies:
\Weq{e-2-21-19}{19}{\begin{gathered}
e_{1,h}i_{1,h}p^{\pi-\pi_1}x_1 + e_{2,h}i_{2,h}p^{\pi-\pi_2}x_2 + \cdots e_{\varrho,h}i_{\varrho,h}p^{\pi-\pi_\varrho}x_\varrho\\
\equiv 0 \pmod{p^\pi} \qquad h = 1, 2, \dots \mu.
\end{gathered}}
Each of the other primes dividing $J$ gives just such a system of congruences, and together these systems are fully equivalent to congruence \Go{\Here-e-2-21-17}{(17)}. The congruences \Go{\Here-e-2-21-19}{(19)} must be satisfiable only when the numbers
\[p^{\pi-\pi_1}x_1,\ p^{\pi-\pi_2}x_2,\ \dots\ p^{\pi-\pi_\varrho}x_\varrho\]
are divisible by $p^\pi$.

Thus, to shorten the notation, we put:
\[p^{\pi-\pi_1}x_1 = y_1,\ p^{\pi-\pi_2}x_2 = y_2,\ \dots\ p^{\pi-\pi_\varrho}x_\varrho = y_\varrho.\]
Then \Go{\Here-e-2-21-19}{(19)} takes the form:
\Weq{e-2-21-20}{20}{e_{1,h}i_{1,h}y_1 + e_{2,h}i_{2,h}y_2 + \cdots e_{\varrho,h}i_{\varrho,h}y_\varrho \equiv 0 \pmod{p^\pi},}
and these congruences must have as a necessary consequence
\[y_1 \equiv 0,\ y_2 \equiv 0,\ \dots\ y_\varrho \equiv 0 \pmod{p^\pi}.\]

The system of linear congruences \Go{\Here-e-2-21-20}{(20)} can now be examined by the same means as a system of linear equations, namely by determinants (cf. chapter II of Vol. I).

To make things clearer, let us for the moment write the congruences \Go{\Here-e-2-21-20}{(20)} as follows:
\Weq{e-2-21-21}{21}{\begin{gathered}
a_{1,1}y_1 + a_{2,1}y_2 + \cdots + a_{\varrho,1}y_\varrho \equiv 0\\
a_{1,2}y_1 + a_{2,2}y_2 + \cdots + a_{\varrho,2}y_\varrho \equiv 0 \pmod{p^\pi}.\\
\dots\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
a_{1,\mu}y_1 + a_{2,\mu}y_2 + \cdots + a_{\varrho,\mu}y_\varrho \equiv 0.
\end{gathered}}

If the coefficients $a_{k,h}$ are all divisible by $p$, these congruences are already satisfied when the $y$ are all divisible only by $p^{\pi-1}$, so this case must not occur.

Suppose now that from the matrix
\Weq{e-2-21-22}{22}{\begin{matrix}
a_{1,1}, & a_{2,1}, & \dots & a_{\varrho,1} \\
a_{1,2}, & a_{2,2}, & \dots & a_{\varrho,2} \\
\dots & \dots & \dots & \dots \\
a_{1,\mu}, & a_{2,\mu}, & \dots & a_{\varrho,\mu}
\end{matrix}}
\NFolio{2}{88}we can form a determinant of $\tau$ rows that is not divisible by $p$, while all determinants of more than $\tau$ rows, if there are any, are divisible by $p$. We can assume that the indices are arranged so that
\[\Delta = \sum \pm a_{1,1}a_{2,2} \dots a_{\tau,\tau}\]
is not divisible by $p$. Let $\Delta_{k,h}$ denote the subdeterminants of $\Delta$, and set
\[\Delta_{k,1}a_{s,1} + \Delta_{k,2}a_{s,2} + \cdots \Delta_{k,\tau}a_{s,\tau} = D_{k,s}.\]
Then $D_{k,s} = \Delta$ when $k = s$, and $= 0$ when $s \leqq \tau$ and differs from $k$; when $s > \tau$, it is a determinant of $\tau$ rows of the matrix \Go{\Here-e-2-21-22}{(22)}. With this notation we can derive the following from the first $\tau$ congruences \Go{\Here-e-2-21-21}{(21)}:
\Weq{e-2-21-23}{23}{\begin{gathered}
\Delta y_1 + D_{1,\tau+1}y_{\tau+1} + \cdots D_{1,\varrho}y_\varrho \equiv 0\\
\Delta y_2 + D_{2,\tau+1}y_{\tau+1} + \cdots D_{2,\varrho}y_\varrho \equiv 0 \pmod{p^\pi}\\
\dots\dots\dots\dots\dots\dots\dots\dots\dots\\
\Delta y_\tau + D_{\tau,\tau+1}y_{\tau+1} + \cdots D_{\tau,\varrho}y_\varrho \equiv 0.
\end{gathered}}

To shorten the notation, set
\[A_{s,r} = \Delta a_{s,r} - \sum\limits_{1,\,\tau}^{k} a_{k,r}D_{k,s} = \Delta a_{s,r} - \sum\limits_{1,\,\tau}^{h}\sum\limits_{1,\,\tau}^{k} \Delta_{k,h}a_{s,h}a_{k,r}.\]
Then by Vol. I, \Go{\Here-s-1-23}{\S~23}, $A_{s,r}$ is a determinant of $\tau+1$ rows of the matrix \Go{\Here-e-2-21-22}{(22)}, and so by assumption is divisible by $p$.

With this notation, \Go{\Here-e-2-21-23}{(23)} gives us:
\[\Delta (a_{1,r}y_1 + a_{2,r}y_2 + \cdots + a_{\varrho,r}y_\varrho)
\equiv A_{\tau+1,r}y_{\tau+1} + \cdots + A_{\varrho,r}y_\varrho \pmod{p^\pi},\]
and we see that if $\tau < \varrho$, the congruences \Go{\Here-e-2-21-20}{(20)} are already satisfied if $y_{\tau+1}, \dots y_\varrho$ are taken to be divisible by $p^{\pi-1}$, since all the $A_{s,r}$ are divisible by $p$. So this is not admissible. We must therefore have $\tau = \varrho$, and this is also sufficient, because \Go{\Here-e-2-21-23}{(23)} then reduces to
\[\Delta y_1 \equiv 0,\ \Delta y_2 \equiv 0 \dots \Delta y_\varrho \equiv 0 \pmod{p^\pi},\]
and consequently, since $\Delta$ is not divisible by $p$, $y_1, y_2, \dots y_\varrho$ must be divisible by $p^\pi$.

This puts requirement 5\Sic{2x190} in another form, which we can state, returning to our original notation in \Go{\Here-e-2-21-20}{(20)}, as follows:

\NFolio{2}{89}7. \emph{The number} $\varrho$ \emph{of invariants divisible by a prime} $p$ \emph{must be less than or equal to the number} $\mu$ \emph{of index moduli, and from the matrix}
\Weq{e-2-21-24}{24}{\begin{gathered}
e_{1,1}\,i_{1,1}, \quad e_{2,1}\,i_{2,1}, \; \dots \; e_{\varrho,1}\,i_{\varrho,1} \\
e_{1,2}\,i_{1,2}, \quad e_{2,2}\,i_{2,2}, \; \dots \; e_{\varrho,2}\,i_{\varrho,2} \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot \\
e_{1,\mu}\,i_{1,\mu}, \quad e_{2,\mu}\,i_{2,\mu}, \; \dots \; e_{\varrho,\mu}\,i_{\varrho,\mu}
\end{gathered}}
\emph{it must be possible to form at least one determinant of} $\varrho$ \emph{rows that is not divisible by} $p$.

This entails, first of all, a requirement on the $i_{k,h}$, that is, in the end, a condition on the number $m$.

Every term in any determinant of $\varrho$ rows of the matrix \Go{\Here-e-2-21-24}{(24)} contains a factor of the form
\[i_{1,h_1}\,i_{2,h_2}, \; \dots \; i_{\varrho,h_\varrho},\]
where $h_1, h_2, \dots h_\varrho$ stand for some selection of $\varrho$ distinct numbers from the sequence $1, 2, \dots \mu$. If all these products were divisible by $p$, then certainly all determinants of $\varrho$ rows of the matrix \Go{\Here-e-2-21-24}{(24)} would also be divisible by $p$. So there must be at least one such selection for which the product is not divisible by $p$. But since the $i_{k,h}$ can only be powers of $p$, we must have
\[i_{1,h_1} = 1, \quad i_{2,h_2} = 1, \; \dots \; i_{\varrho,h_\varrho} = 1.\]
Returning to the meaning of the $i_{k,h}$ in \Go{\Here-e-2-21-11}{(11)}, we can express this last requirement on the order $m$ as follows:

f) \emph{If a prime} $p$ \emph{divides} $\varrho$ \emph{invariants} $i_1, i_2, \dots i_\varrho$, \emph{then the number} $\mu$ \emph{of index moduli must be at least} $\varrho$, \emph{and it must be possible to choose} $\varrho$ \emph{of these index moduli} $c_{h_1},\Br  c_{h_2},\Br  \dots\Br  c_{h_\varrho}$ \emph{so that} $c_{h_1}$ \emph{is divisible by} $i_1$, $c_{h_2}$ by $i_2 \dots$, $c_{h_\varrho}$ by $i_\varrho$ {\relax}\footnote{The proof that this requirement can always be met in infinitely many ways rests on the theorem of number theory that there are infinitely many primes among the numbers in an arithmetic progression whose first term and common difference have no common divisor, a theorem that up to now has been proved only by Dirichlet, using integral calculus. (Abhandlungen der Berliner Akademie 1837; Dirichlet's Werke, vol.~I, no.~21; Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, Supplement VI; Bachmann, Analytische Zahlentheorie, chapter IV). Keeping the notation used above, we can include $p^{\pi+1}$ (for $p=2$, $\pi>1$, however, $2^{\pi+2}$)\Sic{2x191} as a factor in $m$ to satisfy requirement f) for a given $p$. But then, if $\varrho > 1$, there must also be $\varrho - 1$ prime factors $q$ in $m$ that are subject to congruences of the form $q \equiv 1 \pmod{i_1} \dots$.}.

\NFolio{2}{90}This, however, exhausts what we need to require of $m$. For if condition f) is met, we need only, for example, take the $e_{1,h_1},\Br  e_{2,h_2},\Br  \dots\Br  e_{\varrho,h_\varrho}$ not divisible by $p$ and the other $e$ divisible by $p$. Then the determinant
\[\begin{vmatrix}
e_{1,h_1}\,i_{1,h_1}, & \dots & e_{1,h_\varrho}\,i_{1,h_\varrho} \\
\cdot\ \cdot\ \cdot & \cdots & \cdot\ \cdot\ \cdot \\
e_{\varrho,h_1}\,i_{\varrho,h_1}, & \dots & e_{\varrho,h_\varrho}\,i_{\varrho,h_\varrho}
\end{vmatrix}
\equiv e_{1,h_1}\,e_{2,h_2} \dots e_{\varrho,h_\varrho} \pmod{p}\]
is certainly not divisible by $p$.

And with this choice condition 6 can still be met. To see this, let $p^\pi$ denote any one of the invariants, say $i_1$, and let $c_h$ be the index modulus that by f) is divisible by $p^\pi$, so that
\Weq{e-2-21-25}{25}{c_h = p^\pi c_{1,h}.}
If $q_h$ is the prime divisor of $m$ belonging to the index modulus $c_h$, then $p$ is either equal to $q_h$ or a divisor of $q_h - 1$. With the choice we just made, $e_{1,h}$ is not divisible by $p$, while $e_{2,h}, e_{3,h}, \dots e_{\nu,h}$ are divisible by $p$. The products
\[c_{1,h}\,e_{1,h}, \quad c_{2,h}\,e_{2,h}, \; \dots \; c_{\nu,h}\,e_{\nu,h}\]
are then required not all to be divisible by $q_h$ or by $q_h - 1$.

If, first, $q_h$ occurs only once in $m$, then $c_h = q_h - 1$, and by \Go{\Here-e-2-21-25}{(25)} $c_{1,h}$ is not divisible by $q_h - 1$. We can therefore still choose $e_{1,h}$ so that $c_{1,h}\,e_{1,h}$ is not divisible by $q_h - 1$. But if $q_h$ occurs $\varkappa$ times in $m$, with $\varkappa > 1$, and $q_h = p$, then for odd $p$ we have $c_h = p^{\varkappa - 1}(p-1)$, and by assumption b), $\pi \geqq \varkappa - 1$. So if $c_h$ is to be divisible by $p^\pi$, we must have $\pi = \varkappa - 1$, and \Go{\Here-e-2-21-25}{(25)} gives $c_{1,h} = p - 1$. But if $p = 2$, then $c_h = 2$ or $= 2^{\varkappa-2}$\Sic{2x192}, and so by assumption d) we must have $\pi = 1$ or $= \varkappa - 2$, and $c_{1,h} = 1$. So
\NFolio{2}{91}in these cases too we can choose $e_{1,h}$ so that $c_{1,h}\,e_{1,h}$ is not divisible by $q_h$.

The requirements we have thus placed on the $e_{k,h}$ are only that they be divisible by certain primes and not divisible by others, so they can still be met together in infinitely many ways. But this last assumption about the $e_{k,h}$ was meant only to show that the earlier, more general requirements can always be met. There may be many other ways to meet them.

\Strich

\weberhead{Survey of the results.}

If the aim is to represent all cyclotomic fields by cyclotomic periods, each just once and in the simplest possible way, proceed as follows:

Take any system of prime powers as invariants
\[i_1, i_2, \dots i_\nu,\]
and then choose a number $m$ according to the following conditions.

If $p^\pi$ is the highest power of a prime $p$ that occurs among the invariants, include $p$ in $m$ at most $(\pi+1)$ times or, if $p = 2$, at most $(\pi+2)$ times.

A prime $q$ that does not divide any of the invariants may be included in $m$ only once; but the only primes $q$ that may occur once in $m$ are those for which $q - 1$ is divisible by one of the prime factors $p$ of the invariants. Thus $p$ itself can occur to the first power in $m$ only if $p - 1$ is divisible by one of the other $p$.

Further, $m$ must meet the condition that among the index moduli
\[c_1, c_2, \dots c_\mu\]
there are $\varrho$ distinct ones, such as $c_1, c_2, \dots c_\varrho$, divisible in order by $i_1, i_2, \dots i_\varrho$ when $i_1, i_2, \dots i_\varrho$ are powers of one and the same prime. Then determine the quantities $i_{k,h}$ and $c_{k,h}$ by formulas \Go{\Here-e-2-21-11}{(11)} and divide the given invariants into systems, putting all powers of one and the same prime into one system.

For each of these systems form the matrix \Go{\Here-e-2-21-24}{(24)}, and choose the numbers $e_{k,h}$\Sic{2x193} so that from each such matrix we can form a
\NFolio{2}{92}determinant of $\varrho$ rows that is not divisible by the prime in question, and so that the products
\[c_{1,h}\,e_{1,h}, \quad c_{2,h}\,e_{2,h}, \; \dots \; c_{\nu,h}\,e_{\nu,h}\]
are not all divisible by $q_h$ or by $q_h - 1$. Then set
\[\gamma_{k,h} = c_{k,h}\,e_{k,h},\]
and by \Go{\Here-e-2-21-7}{(7)} we have the indices of a basis of an Abelian group $\mathfrak{B}$ whose reciprocal group $\mathfrak{A}$ is a primary divisor of the whole group $\mathfrak{N}$.

\WSec{2}{22}{Determination of the group $\mathfrak{A}$.}{Determination of the group A.}
The ultimate aim of this investigation is not so much to find the group $\mathfrak{B}$ as to find the group $\mathfrak{A}$, from which we can form the cyclotomic periods $\eta = \sum r^a$ directly. We can do this as follows. By \Go{\Here-e-2-21-1}{(1)} the indices $\alpha$ of the numbers in $\mathfrak{A}$ depend on the $\beta$ through the equation
\Weq{e-2-22-1}{1}{\omega_1^{\alpha_1\beta_1}\,\omega_2^{\alpha_2\beta_2} \dots
\omega_\mu^{\alpha_\mu\beta_\mu} = 1,}
where $\omega_1,\Br  \omega_2,\Br  \dots\Br  \omega_\mu$ denote fixed primitive roots of unity of orders $c_1, c_2, \dots c_\mu$. Now if $C$ denotes the least common multiple of $c_1, c_2, \dots c_\mu$, and we set
\Weq{}{2}{C = c_1 c_1' = c_2 c_2' = \dots = c_\mu c_\mu',}
and denote a primitive $C^{\text{th}}$ root of unity by $\omega$, we can also write in place of \Go{\Here-e-2-22-1}{(1)}
\[\omega^{c_1'\alpha_1\beta_1 + c_2'\alpha_2\beta_2 + \dots +
c_\mu'\alpha_\mu\beta_\mu} = 1.\]
We therefore get the congruence for the $\alpha$
\[c_1'\alpha_1\beta_1 + c_2'\alpha_2\beta_2 + \dots +
c_\mu'\alpha_\mu\beta_\mu \equiv 0 \pmod{C},\]
which is equivalent to the condition that the sums
\[\frac{\alpha_1\beta_1}{c_1} + \frac{\alpha_2\beta_2}{c_2} + \dots +
\frac{\alpha_\mu\beta_\mu}{c_\mu} = \sum\limits_{1,\,\mu}^{h} \frac{\alpha_h
\beta_h}{c_h}\]
be integers. Substituting the expressions from \Go{\Here-e-2-21-8}{\S~21, (8)} for the $\beta_k$, we find that
\[\sum\limits^{k} x_k \sum\limits^{h} \frac{\alpha_h\,\gamma_{k,h}}{c_h},\]
\NFolio{2}{93}or, since the integers $x_k$ are arbitrary, the sums
\[\sum\limits_{1,\,\mu}^{h}\frac{\alpha_h\,\gamma_{k,h}}{c_h}\qquad k=1,2,\ldots \nu\]
must also be integers. If we then set, by \Go{\Here-e-2-21-15}{(15)} and \Go{\Here-e-2-21-11}{(11) of \S~21},
\[\gamma_{k,h}=c_{k,h}\,e_{k,h},\quad c_h=\delta_{k,h}\,c_{k,h},\quad i_k=\delta_{k,h}\,i_{k,h},\]
it follows that
\[\sum\limits^{h}\frac{\alpha_h\,e_{k,h}}{\delta_{k,h}}=\sum\limits^{h}\frac{\alpha_h\,i_{k,h}\,e_{k,h}}{i_k}\]
must be integers, and this requirement is equivalent to the system of congruences
\[\sum\limits^{h} \alpha_h\,i_{k,h}\,e_{k,h}\equiv 0 \pmod{i_k},\]
or, written out in full,
\Weq{e-2-22-3}{3}{\begin{aligned}
&e_{1,1}i_{1,1}\alpha_1+e_{1,2}i_{1,2}\alpha_2+\cdots+e_{1,\mu}i_{1,\mu}\alpha_\mu\equiv 0 \pmod{i_1}\\
&e_{2,1}i_{2,1}\alpha_1+e_{2,2}i_{2,2}\alpha_2+\cdots+e_{2,\mu}i_{2,\mu}\alpha_\mu\equiv 0 \pmod{i_2}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&e_{\nu,1}i_{\nu,1}\alpha_1+e_{\nu,2}i_{\nu,2}\alpha_2+\cdots+e_{\nu,\mu}i_{\nu,\mu}\alpha_\mu\equiv 0 \pmod{i_\nu}.
\end{aligned}\Sic{2x194}}

As they must be, the numbers $\alpha_1,\Br  \alpha_2,\Br  \ldots\Br  \alpha_\mu$ are determined by these congruences only modulo $c_1, c_2, \ldots c_\mu$, because $i_{k,h}c_h=i_k c_{k,h}$ is divisible by $i_k$, and \emph{to find the indices of all the numbers of the group $\mathfrak{A}$, we need only find all the solutions of congruences \Go{\Here-e-2-22-3}{(3)}.}

\UnitStart{c-2-4}{2}{Chapter 4. Cubic and biquadratic Abelian fields.}{Volume II, Chapter 4}
\NextFolio{2}{94}\ChapterHead{Fourth Chapter.}{Cubic and biquadratic Abelian fields.}
\WSec{2}{23}{Cubic cyclotomic fields.}{Cubic cyclotomic fields.}
The general investigations set out in the last few sections can be applied to many special cases, and we will look at the simplest of them here. What is remarkable is that even the simplest cases, when tackled directly, lead into almost the same difficulties that we overcame in the general investigation.

We will begin with the problem of finding all \emph{cubic cyclotomic fields, that is, all cyclotomic periods that satisfy a rational equation of the $3^{\text{rd}}$ degree,} choosing the simplest of the several expressions that the same quantity can take.

We have only one invariant here, $i_1=3$, and by the rules in the summary in \Go{\Here-s-2-21}{\S~21} we may include in $m$ the factor 9, but not 3, as well as any number of primes of the form $6N+1$, that is, the primes 7, 13, 19, 31, 37, 43, 61, 67, 73, 79, 97 . . . . This gives the following suitable values of $m$ below 200:
\[\begin{aligned}
m &= 7,\ 9,\ 13,\ 19,\ 31,\ 37,\ 43,\ 61,\ \mathbf{63},\ 67,\ 73,\ 79,\ \mathbf{91},\ 97,\ 103,\ 109,\\
&\quad \mathbf{117},\ 127,\ \mathbf{133},\ 139,\ 151,\ 157,\ 163,\ \mathbf{171},\ 181,\ 193,\ 199,
\end{aligned}\]
with the numbers that have more than one prime divisor set in bold. The smallest number $m$ with more than two prime divisors is $7\cdot 9\cdot 13=819$.

\NFolio{2}{95}Thus if $q_1, q_2, q_3 \ldots$ denote numbers chosen from the sequence consisting of 9 and the primes 7, 13, 19, 31 . . ., the general expression for $m$ is:
\Weq{}{1}{m = q_1\,q_2\,q_3\cdots q_\mu.}

If $q_1=9$, the index moduli are $c_1=6$, $c_2=q_2-1$, $c_3=q_3-1 \ldots$. If neither 9 nor 7 is among the factors of $m$, the index modulus 6 drops out.

The quantities $\delta_{1,1},\Br  \delta_{1,2},\Br  \ldots \delta_{1,\mu}$ are the greatest common divisors of $i_1=3$ and $c_1, c_2, \ldots c_\mu$. Thus they are all $=3$, and it follows by \Go{\Here-e-2-21-11}{\S~21, (11)} that:
\[i_{1,h}=1,\quad c_{1,h}=\tfrac{1}{3}\,c_h.
\Sic{2x195}\]

The matrix in \Go{\Here-e-2-21-24}{\S~21, (24)} consists here of just the one column $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$, and these quantities can be chosen arbitrarily as long as at least one is not divisible by 3. The numbers $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$, moreover, are determined only modulo 3, so they can be taken equal to 0, 1 or 2. But condition 6 of \Go{\Here-s-2-21}{\S~21} also requires that if $q_1=9$, then $c_{1,1}e_{1,1}=2e_{1,1}$ not be divisible by 3, and that if $q_2$ is a prime, then
\[c_{1,2}\,e_{1,2}=\tfrac{1}{3}(q_2-1)\,e_{1,2}\]
not be divisible by $q_2-1$. In other words, \emph{none of the numbers} $e_{1,1}, e_{1,2}, \ldots e_{1,\mu}$ may be divisible by 3, and we can choose $\pm 1$ for each of them.

Thus to find the indices $\alpha_1,\Br  \alpha_2,\Br  \ldots\Br  \alpha_\mu$ of all numbers $a$ that can occur in the period
\Weq{}{2}{\eta = \sum r^a,}
we take, by \Go{\Here-e-2-22-3}{\S~22, (3)}, all numbers $\alpha$ (modulo 3) satisfying a congruence
\Weq{e-2-23-3}{3}{\pm\alpha_1\pm\alpha_2\pm\alpha_3\cdots\pm\alpha_\mu\equiv 0 \pmod{3},}
where \emph{one combination of signs must be kept fixed for any one group}.

For given $m$ the number of possible cubic fields depends only on the number $\mu$ of index moduli and, since one of the signs in \Go{\Here-e-2-23-3}{(3)} can be chosen arbitrarily, is $2^{\mu-1}$.

The result would take much the same form if we put some other prime $p$ in place of 3 for $i_1$. The only change would be that in congruence \Go{\Here-e-2-23-3}{(3)} each pair of signs would give way
\NFolio{2}{96}to a complete system of residues modulo $p$ (with 0 excluded).

But let us keep the assumption $i_1=3$, and let $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots\Br  \varepsilon_\mu$ stand for any combination of the numbers $\pm 1$. We can then also write congruence \Go{\Here-e-2-23-3}{(3)} as
\Weq{e-2-23-4}{4}{\varepsilon_1\alpha_1+\varepsilon_2\alpha_2+\cdots+\varepsilon_\mu\alpha_\mu\equiv 0 \pmod{3}.}

The combination of signs $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots\Br  \varepsilon_\mu$, in which one sign can be chosen arbitrarily since changing all the signs at once in \Go{\Here-e-2-23-4}{(4)} changes nothing, determines the individual group $\mathfrak{A}$, and obviously these groups $\mathfrak{A}$ are all distinct. For example, if $\varepsilon_1=\varepsilon_2=+1$ in one group and $\varepsilon_1=+1$, $\varepsilon_2=-1$ in another, the first contains the combination of numbers:
\[\alpha_1\equiv 1,\quad \alpha_2\equiv -1,\quad \alpha_3\equiv 0,\quad \ldots\ \alpha_\mu\equiv 0 \pmod{3},\]
which does not occur in the second.

To finish finding the groups $\mathfrak{A}$, we choose a system of primitive roots $g_1, g_2, \ldots g_\mu$ of $q_1, q_2, \ldots q_\mu$ and determine $a$ modulo $m$ from the congruences:
\Weq{}{5}{\begin{aligned}
a &\equiv g_1^{\alpha_1} \pmod{q_1}\\
&\equiv g_2^{\alpha_2} \pmod{q_2}\\
&\cdots\cdots\cdots\cdots\cdots\\
&\equiv g_\mu^{\alpha_\mu} \pmod{q_\mu}.
\end{aligned}\Sic{2x196}}

If we set, with $\sigma$ standing for one of the residues 0, $\pm 1$,
\Weq{e-2-23-6}{6}{\sigma \equiv \varepsilon_1\nu_1+\varepsilon_2\nu_2+\cdots+\varepsilon_\mu\nu_\mu \pmod{3},}
then $\mathfrak{A}$ consists of all numbers $a$ whose indices $\nu_1=\alpha_1,\Br  \nu_2=\alpha_2,\Br  \ldots\Br  \nu_\mu=\alpha_\mu$ satisfy the condition $\sigma=0$. The other two values $\sigma=1$, $\sigma=-1$ determine the two cosets $\mathfrak{A}'$, $\mathfrak{A}''$ of $\mathfrak{A}$, so that
\[\mathfrak{N} = \mathfrak{A} + \mathfrak{A}' + \mathfrak{A}''.\]
If $a'$ and $a''$ are numbers taken from $\mathfrak{A}'$ and $\mathfrak{A}''$, one from each, then $\mathfrak{A}'=\mathfrak{A}a'$, $\mathfrak{A}''=\mathfrak{A}a''$.

We now denote by $\eta$ the cyclotomic period that belongs to $\mathfrak{A}$, and by $\eta'$, $\eta''$ the conjugate periods, so that
\Weq{}{7}{\eta = \sum r^a,\quad \eta' = \sum r^{a'},\quad \eta'' = \sum r^{a''}.}

If $\varrho$ is an imaginary third root of unity, we then get the resolvent
\[(\varrho, \eta) = \eta + \varrho\,\eta' + \varrho^2\,\eta'',\]
\NFolio{2}{97}which, using the notation \Go{\Here-e-2-23-6}{(6)}, we can write as:
\Weq{e-2-23-8}{8}{(\varrho, \eta) = \sum\limits^{n}\, \varrho^{\sigma} r^n,}
where $n$ runs through all the numbers of the group $\mathfrak{N}$, and in $\sigma$ we substitute the indices of $n$ each time for $\nu_1, \nu_2 \ldots \nu_\mu$.

Let $r_1, r_2, \ldots r_\mu$ denote primitive roots of unity of orders $q_1, q_2, \ldots q_\mu$, and set
\[r = r_1 r_2 \ldots r_\mu. \Sic{2x199}\]
The expression \Go{\Here-e-2-23-8}{(8)} can then be factored: if we set
\[n \equiv n_h \pmod{q_h},\]
it becomes
\Weq{e-2-23-9}{9}{(\varrho, \eta) = \sum\, \varrho^{\varepsilon_1 \nu_1} r_1^{n_1}\, \sum\, \varrho^{\varepsilon_2 \nu_2} r_2^{n_2} \ldots \sum\, \varrho^{\varepsilon_\mu\nu_\mu} r_\mu^{n_\mu}.\Sic{2x197}}

The factors of this product are exactly the resolvents we investigated in \Go{\Here-s-1-172}{\S~172} of Vol. I, and if we set
\Weq{}{10}{\sum\limits^{n_h}\, \varrho^{\nu_h} r_h^{n_h} = (\varrho, \eta_h), \quad h = 1, 2, \ldots \mu,\Sic{2x198}}
we get:
\Weq{e-2-23-11}{11}{(\varrho, \eta) = (\varrho^{\varepsilon_1}, \eta_1)(\varrho^{\varepsilon_2}, \eta_2) \ldots (\varrho^{\varepsilon_\mu}, \eta_\mu).}

If we now apply formulas \Go{\Here-e-1-172-5}{(5)}, \Go{\Here-e-1-172-6}{(6)}, \Go{\Here-e-1-172-25}{(25)}, \Go{\Here-e-1-172-26}{(26) of the section just cited}, we get:
\Weq{e-2-23-12}{12}{(\varrho, \eta)(\varrho^{-1}, \eta) = m;}
\Weq{e-2-23-13}{13}{\Tight (\varrho, \eta)^3 = m(a + b\varrho), \quad (\varrho^2, \eta)^3 = m(a + b\varrho^2),}
where $a$ and $b$ are certain integers that can be calculated from the formulas cited but vary with the choice of the $\varepsilon$.

It further follows from \Go{\Here-e-2-23-12}{(12)} and \Go{\Here-e-2-23-13}{(13)} that:
\Weq{e-2-23-14}{14}{m = a^2 - ab + b^2.}

We can now set up the cubic equation whose roots are the quantities $\eta, \eta', \eta''$. Let it be:
\Weq{e-2-23-15}{15}{\eta^3 - \alpha \eta^2 + \beta \eta - \gamma = 0,}
where $\alpha, \beta, \gamma$ are integers. To begin with, $\alpha$ equals the sum of all primitive $m^{\text{th}}$ roots of unity, so
\[\alpha = \sum\, r_1\, \sum\, r_2 \ldots \sum\, r_\mu,\]
and this value is $= 0$ or $= (-1)^{\mu}$ according as 9 is or is not among the factors of $m$. The other two coefficients can be calculated in just the way shown in the passage
\NFolio{2}{98}cited above. Here we will arrange the calculation a little differently. We set:
\[\zeta = \eta - \frac{\alpha}{3},\]
so that $(\varrho, \eta) = (\varrho, \zeta)$, since $1 + \varrho + \varrho^2 = 0$. The cubic equation for $\zeta$ is then:
\Weq{}{16}{\zeta^3 + P\zeta - Q = 0,}
where
\Weq{}{17}{P = \beta - \frac{\alpha^2}{3}, \quad Q = \frac{2\alpha^3}{27} - \frac{\alpha\beta}{3} + \gamma.}

Now from \Go{\Here-e-2-23-12}{(12)} we get:
\[\begin{aligned}
(\varrho, \zeta)(\varrho^{-1}, \zeta) = m &= \zeta^2 + \zeta'^2 + \zeta''^2 - \zeta\zeta' - \zeta\zeta'' - \zeta'\zeta'' \\
&= -3P,
\end{aligned}\]
or
\Weq{}{18}{P = -\frac{m}{3},}
and from \Go{\Here-e-2-23-13}{(13)}, after a little calculation, if we set
\[S = \zeta^2\zeta' + \zeta'^2\zeta'' + \zeta''^2\zeta, \quad S' = \zeta\zeta'^2 + \zeta'\zeta''^2 + \zeta''\zeta^2,\]
we get:
\[\begin{aligned}
m(a + b\varrho) &= 9Q + 3\varrho S + 3\varrho^2 S' \\
m(a + b\varrho^2) &= 9Q + 3\varrho^2 S + 3\varrho S' \\
0 &= 9Q + 3S + 3S'.
\end{aligned}\]
Adding gives:
\Weq{e-2-23-19}{19}{27Q = m(2a - b),}
and subtracting the first two gives:
\Weq{}{20}{mb = 3(S - S') = 3(\zeta - \zeta')(\zeta'' - \zeta)(\zeta'' - \zeta').}

If $m$ is divisible by 9, then $\alpha = 0$, and $P$ and $Q$ are \emph{integers}, with $P$ divisible by 3. But if $m$ is not divisible by 9, it is only $3P$ and $27Q$ that are integers not divisible by 3.

If $D$ is the discriminant of equation \Go{\Here-e-2-23-15}{(15)}, and hence an integer, then
\Weq{}{21}{\begin{aligned}
\sqrt{D} &= (\eta - \eta')(\eta'' - \eta)(\eta'' - \eta') = (\zeta - \zeta')(\zeta'' - \zeta)(\zeta'' - \zeta') \\
&= \frac{mb}{3}
\end{aligned}}
is also an integer, so if $m$ is not divisible by 9, $b$ is divisible by 3. Now by \Go{\Here-e-2-23-14}{(14)}
\Weq{e-2-23-22}{22}{\Folio{2}{99}4m = (2a - b)^2 + 3b^2,}
and if $m$ is divisible by 9, then $2a - b$ is divisible by 3 by \Go{\Here-e-2-23-19}{(19)}; it follows from \Go{\Here-e-2-23-22}{(22)} that $b$ is divisible by 3 in this case as well. Thus in all cases we can set
\[2a - b = A, \quad b = 3B,\]
so that $A, B$ are integers satisfying the condition
\Weq{}{23}{4m = A^2 + 27B^2.}
The equation for $\zeta$ then becomes
\Weq{}{24}{\zeta^3 - \frac{m}{3}\zeta - \frac{mA}{27} = 0,}
and for the discriminant of this equation we get
\Weq{}{25}{\sqrt{D} = mB.}

To carry out the calculation in the simplest examples, we take from \Go{\Here-s-1-172}{\S~172} of Vol. I the values for $q_1 = 9, q_2 = 7, q_3 = 13$:
\[\begin{aligned}
q_1 &= 9, & a + b\varrho &= 3\varrho, \\
q_2 &= 7, & a + b\varrho &= -(1 + 3\varrho), \\
q_3 &= 13, & a + b\varrho &= -(4 + 3\varrho).
\end{aligned}\]

These give the two values for $m = 63$:
\[\begin{aligned}
m = 63:\quad a + b\varrho &= -3\varrho(1 + 3\varrho) = 9 + 6\varrho, \\
a + b\varrho &= -3\varrho(1 + 3\varrho^2) = -9 - 3\varrho;
\end{aligned}\]
for
\[\begin{aligned}
m = 91:\quad a + b\varrho &= (1 + 3\varrho)(4 + 3\varrho) = -5 + 6\varrho, \\
a + b\varrho &= (1 + 3\varrho)(4 + 3\varrho^2) = 10 + 9\varrho;
\end{aligned}\]
and for $m = 819$ the values:
\[\begin{aligned}
a + b\varrho &= 3\varrho(1 + 3\varrho)(4 + 3\varrho) = -3(6 + 11\varrho), \\
&= 3\varrho(1 + 3\varrho)(4 + 3\varrho^2) = -3(9 - \varrho), \\
&= 3\varrho(1 + 3\varrho^2)(4 + 3\varrho) = 3(9 + 10\varrho), \\
&= 3\varrho(1 + 3\varrho^2)(4 + 3\varrho^2) = 3(6 - 5\varrho).
\end{aligned}\]

From these we find the cubic equations for $\eta$ in these three cases:
\[\begin{aligned}
m = 63:\quad &\eta^3 - 21\eta - 28 = 0, & (\eta = \zeta) \\
&\eta^3 - 21\eta + 35 = 0, \\
m = 91:\quad &\eta^3 - \eta^2 - 30\eta + 64 = 0, & (\eta = \zeta + \tfrac{1}{3}) \\
&\eta^3 - \eta^2 - 30\eta - 27 = 0;
\end{aligned}\]
\[\Folio{2}{100}\begin{aligned}
m = 819:\quad &\eta^3 - 273\eta + 91 = 0, & (\eta = \zeta) \\
&\eta^3 - 273\eta + 91\cdot 19 = 0, \\
&\eta^3 - 273\eta - 91\cdot 8 = 0, \\
&\eta^3 - 273\eta - 91\cdot 17 = 0.
\end{aligned} \Sic{2x201}\]

The roots of these individual equations are best found from equation \Go{\Here-e-2-23-9}{(9)} or \Go{\Here-e-2-23-11}{(11)}, by collecting terms according to powers of $\varrho$ and using only $\varrho^3 = 1$, not $\varrho^2 + \varrho + 1 = 0$.

For example, in the case $m = 63$ this gives:
\[\begin{aligned}
(\varrho, \eta) &= (\eta_1 + \varrho\eta_1' + \varrho^2\eta_1'')(\eta_2 + \varrho\eta_2' + \varrho^2\eta_2'') \\
\text{or} \\
&= (\eta_1 + \varrho\eta_1' + \varrho^2\eta_1'')(\eta_2 + \varrho\eta_2'' + \varrho^2\eta_2'),
\end{aligned}\]
where we are to set
\[\begin{aligned}
\eta_1 &= r_1 + r_1^{-1}, & \eta_1' &= r_1^2 + r_1^{-2}, & \eta_1'' &= r_1^4 + r_1^{-4} \\
\eta_2 &= r_2 + r_2^{-1}, & \eta_2' &= r_2^3 + r_2^{-3}, & \eta_2'' &= r_2^2 + r_2^{-2}
\end{aligned}\]
(Vol. I, \Go{\Here-s-1-172}{\S~172}), and so we find:
\[\begin{aligned}
\eta &= \eta_1\eta_2 + \eta_1'\eta_2'' + \eta_1''\eta_2' \\
\text{or} \\
\eta &= \eta_1\eta_2 + \eta_1'\eta_2' + \eta_1''\eta_2''.
\end{aligned}\]

To find the groups $\mathfrak{A}$ from this, we must choose two numbers $x, y$ so that $7x + 9y = 1$, and then set
\[r = r_1 r_2, \quad \text{thus} \quad r_1 = r^{7x}, \ r_2 = r^{9y}.\]
With $x = 4, y = -3$ we get the two values of $\eta$\Sic{2x200}:
\[\begin{aligned}
\eta &= (r^{28} + r^{-28})(r^{27} + r^{-27}) + (r^7 + r^{-7})(r^9 + r^{-9}) \\
&\qquad + (r^{14} + r^{-14})(r^{18} + r^{-18}) \\
\eta &= (r^{28} + r^{-28})(r^{27} + r^{-27}) + (r^7 + r^{-7})(r^{18} + r^{-18}) \\
&\qquad + (r^{14} + r^{-14})(r^9 + r^{-9}),
\end{aligned}\]
hence
\[\mathfrak{A} = \pm 1, \ \pm 8, \ \pm 2, \ \pm 16, \ \pm 4, \ \pm 32,\]
or
\[\mathfrak{A} = \pm 1, \ \pm 8, \ \pm 11, \ \pm 25, \ \pm 5, \ \pm 23.\]

The two groups can be represented by the powers of 2 and of 11, taken with both signs\Sic{2x202}.

The cubic equations whose laws of formation we now know comprise, together with their Tschirnhausen transformations, \emph{all cubic cyclotomic equations}. But these equations are also all distinct
\NFolio{2}{101}from one another and cannot be carried into one another by Tschirnhausen transformations, because they belong to primary divisors of different full cyclotomic fields or, if they are contained in the same full cyclotomic field, have different groups.

Of course, cyclotomic periods leading to cubic equations can also be formed from other roots of unity. But these periods can be expressed in terms of roots of unity of lower degree, and are not primary. For example, if $r$ is a $35^{\text{th}}$ root of unity, we get a period of 8 terms whose exponents are formed from the powers of $-8$:
\[\eta = r + r^{-1} + r^6 + r^{-6} + r^8 + r^{-8} + r^{13} + r^{-13},\]
which therefore also satisfies a cubic equation.

But we have
\[1 + r^7 + r^{-7} + r^{14} + r^{-14} = 0,\]
and multiplying this equation by $(r^{15} + r^{-15})$ gives:
\[r^{15} + r^{-15} + r + r^{-1} + r^6 + r^{-6} + r^8 + r^{-8} + r^{13} + r^{-13} = 0,\]
hence
\[\eta = -(r^{15} + r^{-15}),\]
which already occurs among the periods of the $7^{\text{th}}$ roots of unity. This phenomenon is explained by the fact that $m = 35$ lacks the property required in \Go{\Here-s-2-21}{\S~21}, that $q - 1$ be divisible by 3 for every prime $q$ dividing $m$.

\WSec{2}{24}{Biquadratic cyclotomic fields.}{Biquadratic cyclotomic fields.}
Among biquadratic cyclotomic equations we must distinguish two kinds. We can take two invariants $i_1 = i_2 = 2$ or just one invariant $i_1 = 4$. We will start with the first case.

In this case, the summary in \Go{\Here-s-2-21}{\S~21} gives us the following conditions on $m$:

$m$ can be odd, or divisible by 4 or by 8, but not by any higher power of 2. No odd prime can occur more than once in $m$, and there must be at least two index moduli. So except in
\NFolio{2}{102}the case $m = 8$, at least two distinct primes must divide $m$.

If we set:
\[m = q_1\, q_2 \cdots q_\mu\]
when $m$ is odd or divisible by 4 but by no higher power of 2, and
\[m = q_2\, q_3 \cdots q_\mu\]
when $m$ is divisible by 8, so that $q_1 = 4$ is possible and $q_2 = 8$ in the second formula, while the other $q$ are odd primes, then the index moduli in the three cases are:
\[\begin{aligned}
& q_1 - 1,\quad q_2 - 1,\ \ldots,\ q_\mu - 1\\
& 2\phantom{{}_1 -{}1,}\ ,\quad q_2 - 1,\ \ldots,\ q_\mu - 1\\
& 2,\quad 2\phantom{{}_1 -{}1}\ ,\quad q_3 - 1,\ \ldots,\ q_\mu - 1.
\end{aligned}\]

Since all the index moduli are thus divisible by 2, this exhausts the conditions on $m$.

We have [\Go{\Here-e-2-21-11}{\S~21, (11)}]:
\Weq{}{1}{\delta_{k,h} = 2,\ i_{k,h} = 1,\ c_{k,h} = \tfrac{1}{2} c_h,\ k = 1, 2,\ h = 1, 2, \ldots \mu.}

Now we must choose the quantities $e_{k,h}$ so that at least one odd determinant of two rows can be formed from the matrix
\Weq{e-2-24-2}{2}{\begin{array}{cccc}
e_{1,1}, & e_{1,2}, & \ldots & e_{1,\mu}\\
e_{2,1}, & e_{2,2}, & \ldots & e_{2,\mu}.
\end{array}}

For $\mathfrak{A}$ to be a primary divisor of $\mathfrak{N}$, there is also the condition in \Go{\Here-s-2-21}{\S~21}, 6, and here we must distinguish between the cases where $m$ is and is not divisible by 8. If $m$ is divisible by 8, the number of index moduli is one greater than the number of prime factors of $m$, and there is one index modulus to which no prime factor of $m$ corresponds; in the other case the two numbers agree. By \Go{\Here-s-2-21}{\S~21}, 6 we must choose the $e_{k,h}$ so that in none of the pairs
\[e_{1,1}, e_{2,1};\ e_{1,2}, e_{2,2};\ \ldots\ e_{1,\mu}, e_{2,\mu}\]
that correspond to a prime factor of $m$ are both numbers even. If $m$ is divisible by 8, there is one pair among them, corresponding to the index modulus $c_k = 2$, on which no such restriction is imposed.

Once the numbers $e_{k,h}$ have been determined (modulo 2) in this way,
\NFolio{2}{103}\Go{\Here-s-2-22}{\S~22} gives us the two congruences for the indices of the numbers in $\mathfrak{A}$:
\Weq{e-2-24-3}{3}{\begin{aligned}
e_{1,1}\alpha_1 + e_{1,2}\alpha_2 + \cdots + e_{1,\mu}\alpha_\mu &\equiv 0\\
e_{2,1}\alpha_1 + e_{2,2}\alpha_2 + \cdots + e_{2,\mu}\alpha_\mu &\equiv 0
\end{aligned} \pmod{2}.}

To find the number of possible groups $\mathfrak{A}$, bear in mind that we can replace relations \Go{\Here-e-2-24-3}{(3)} by two independent linear combinations without changing what they say. We can therefore choose one of the pairs of numbers in matrix \Go{\Here-e-2-24-2}{(2)}, for example, by taking $e_{1,1}, e_{2,1} = 1, 0$, and so write \Go{\Here-e-2-24-2}{(2)} as:
\[\begin{array}{cccc}
1, & e_{1,2}, & \ldots & e_{1,\mu}\\
0, & e_{2,2}, & \ldots & e_{2,\mu}.
\end{array}\]

Now we can take any combination of the numbers 0, 1 for the $e_{2,2} \ldots e_{2,\mu}$ except the one in which all $e_{2,h} = 0$. Each $e_{2,h} = 0$ must be matched by $e_{1,h} = 1$, whereas $e_{2,h} = 1$ can be matched by $e_{1,h} = 0$ or $= 1$. The number of combinations formed in this way is:
\[1 + (\mu - 1)2 + \frac{(\mu - 1)(\mu - 2)}{1\cdot 2} 2^2 + \cdots + 2^{\mu - 1} - 1 = 3^{\mu - 1} - 1.\]

But we can still add the second of equations \Go{\Here-e-2-24-3}{(3)} to the first without changing its meaning, so the combinations we have found give the same group in pairs. This leaves
\Weq{}{4}{\frac{3^{\mu - 1} - 1}{2}}
distinct combinations of the $e_{k,h}$\Sic{2x203}, which also, as is easy to see, lead to distinct groups $\mathfrak{A}$. For suppose that in one case we took $e_{1,2}, e_{2,2} = 1, 0$, and in the other $= 0, 1$. Then $\alpha_1 = 1,\Br  \alpha_2 = 1,\Br  \alpha_3 = 0,\Br  \ldots\Br  \alpha_\mu = 0$\Sic{2x204} satisfies the first choice, but not the second.

The number we have just found covers all cases only if $m$ is not divisible by 8, since we assumed that $e_{1,h}, e_{2,h} = 0, 0$ never occurs. But if $m$ is divisible by 8, one pair can take these values, so we must add the cases indicated by
\[\begin{array}{ccccc}
1 & 0 & e_{1,3} & \ldots & e_{1,\mu}\\
0 & 0 & e_{2,3} & \ldots & e_{2,\mu},
\end{array}\]
\NFolio{2}{104}whose number we find, just as above, to be
\[= \frac{3^{\mu - 2} - 1}{2}.\]
Thus if $m$ is divisible by 8, the total number of groups $\mathfrak{A}$ is
\Weq{e-2-24-5}{5}{\frac{3^{\mu - 1} - 1}{2} + \frac{3^{\mu - 2} - 1}{2} = 2\cdot 3^{\mu - 2} - 1.}

The smallest values $m$ can take in this case are
\[m = 8, 12, 15, 20, 21, 24, 28, 33, 35, 39, 40, 44 \ldots.\]

The smallest number that gives rise to more than one such group is $m = 24$, for which $\mu = 3$, and which therefore gives five distinct groups by \Go{\Here-e-2-24-5}{(5)}. We get the following admissible and distinct combinations of the $e_{k,h}$\Sic{2x205}:
\[\begin{array}{ccccc}
1\ 0\ 1 & 1\ 1\ 0 & 1\ 1\ 0 & 1\ 0\ 0 & 1\ 0\ 0\\
0\ 1\ 0, & 0\ 0\ 1, & 0\ 1\ 1, & 0\ 1\ 1, & 0\ 0\ 1,
\end{array}\]
which give the following conditions on the indices:
\[\begin{aligned}
& \alpha_1 \equiv \alpha_3,\quad \alpha_2 \equiv 0,\\
& \alpha_1 \equiv \alpha_2,\quad \alpha_3 \equiv 0,\\
& \alpha_1 \equiv \alpha_2 \equiv \alpha_3, \pmod{2}\\
& \alpha_1 \equiv 0,\quad \alpha_2 \equiv \alpha_3\\
& \alpha_1 \equiv 0,\quad \alpha_3 \equiv 0.
\end{aligned}\]
If we then determine the numbers $a$ by the congruences
\[a \equiv (-1)^{\alpha_2} 5^{\alpha_1} \pmod{8}, \quad a \equiv 2^{\alpha_3} \pmod{3},\]
we find the following five groups of two elements:
\[\begin{aligned}
\mathfrak{A}_1 &= 1,\ 5\\
\mathfrak{A}_2 &= 1,\ 19\\
\mathfrak{A}_3 &= 1,\ 11\\
\mathfrak{A}_4 &= 1,\ 23\\
\mathfrak{A}_5 &= 1,\ 7.
\end{aligned}\]

To calculate the periods $\eta$, we can proceed much as \Go{\Here-s-2-23}{in the preceding section}. We denote the indices of a number $n$ by $\nu_1, \nu_2, \ldots \nu_\mu$ and set
\[\begin{aligned}
e_{1,1} \nu_1 + e_{1,2} \nu_2 + \cdots + e_{1,\mu} \nu_\mu &= \sigma_1,\\
e_{2,1} \nu_1 + e_{2,2} \nu_2 + \cdots + e_{2,\mu} \nu_\mu &= \sigma_2,
\end{aligned}\]
\NFolio{2}{105}and when $\varepsilon_1$, $\varepsilon_2$ have the value 0 or 1, we get the resolvents
\Weq{}{6}{\begin{aligned}
\Omega_{\varepsilon_1,\varepsilon_2} &= \sum\limits^{n} (-1)^{\varepsilon_1\sigma_1+\varepsilon_2\sigma_2}\, r^n\\
&= \eta + (-1)^{\varepsilon_1}\eta' + (-1)^{\varepsilon_2}\eta'' + (-1)^{\varepsilon_1+\varepsilon_2}\eta'''.
\end{aligned}}

Now if $m = q_1\, q_2 \ldots q_\mu$ is not divisible by 8, we can, with $r_1, r_2, \ldots r_\mu$ denoting primitive roots of orders $q_1, q_2, \ldots q_\mu$, set
\[r = r_1\, r_2 \ldots r_\mu,\]
and further
\[\begin{aligned}
n &\equiv n_1 \pmod{q_1}\\
&\equiv n_2 \pmod{q_2}\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
&\equiv n_\mu \pmod{q_\mu},
\end{aligned}\]
which gives:
\Weq{}{7}{\Omega_{\varepsilon_1,\varepsilon_2} = \prod\limits_{1,\,\mu}^{h} \sum\limits^{n_h} (-1)^{\nu_h(\varepsilon_1 e_{1,h}+\varepsilon_2 e_{2,h})}\, r_h^{n_h}.}

The individual factors of this product are the Gauss sums determined in \Go{\Here-s-2-171}{\S~171} (Vol. I), where they are expressed in terms of square roots. Only when $q_1 = 4$ and $\varepsilon_1\, e_{1,1} + \varepsilon_2\, e_{2,1} = 0$\Sic{2x206} do we have $\Omega_{\varepsilon_1,\varepsilon_2} = 0$.

But if $m$ is divisible by 8 and
\[m = q_2\, q_3 \ldots q_\mu, \quad q_2 = 8,\]
we get, on setting $r = r_2\, r_3 \ldots r_\mu$:
\[\begin{aligned}
\Omega_{\varepsilon_1,\varepsilon_2} &= \sum\limits^{n_2} (-1)^{\varepsilon_1(e_{1,1}\nu_1+e_{1,2}\nu_2)}(-1)^{\varepsilon_2(e_{2,1}\nu_1+e_{2,2}\nu_2)}\, r_2^{n_2}\\
&\times \prod\limits_{3,\,\mu}^{h} \sum\limits^{n_h} (-1)^{\nu_h(\varepsilon_1 e_{1,h}+\varepsilon_2 e_{2,h})}\, r_h^{n_h}.
\end{aligned}\]

For the five groups written down above for $m = 24$, we can calculate the periods from this formula or just as easily calculate them directly by setting
\[r = e^{\frac{\pi i}{12}} = e^{\frac{\pi i}{3}}\, e^{-\frac{\pi i}{4}}.\]
We then get for the five quantities:
\[\mathfrak{A}_1)\quad \eta = \frac{(1+i)\sqrt{3}}{\sqrt{2}};\]
\[\Tight \mathfrak{A}_2)\quad \eta = \frac{\sqrt{3}-i}{\sqrt{2}};\]
\[\Folio{2}{106}\mathfrak{A}_3)\quad \eta = i\,\frac{\sqrt{3}-1}{\sqrt{2}};\]
\[\Tight \mathfrak{A}_4)\quad \eta = \frac{1+\sqrt{3}}{\sqrt{2}};\]
\[\Tight \mathfrak{A}_5)\quad \eta = \frac{1+i\sqrt{3}}{\sqrt{2}}.\]

Finally, we still have to consider the case of a single invariant $i_1 = 4$. The conditions on $m$ are then simply that $m$ can be divisible by 4, 8, 16, but by no higher power of 2, that odd primes can occur only once in $m$, and that at least one of the index moduli must be divisible by 4. The first values, then, are:
\[m = 5,\ 13,\ 15,\ 16,\ 17,\ 20,\ 29,\ 35,\ 37,\ 39,\ 40\ \ldots. \Sic{2x207}\]

Suppose that of the index moduli, $c_1, c_2, \ldots c_\varrho$ are divisible by 4 and $c_{\varrho+1},\Br  c_{\varrho+2},\Br  \ldots\Br  c_\mu$ are divisible by 2 but not by 4. Then $\varrho$ must be at least 1, and consequently
\[\begin{aligned}
&\delta_{1,1} = \delta_{1,2} = \cdots = \delta_{1,\varrho} = 4, \quad \delta_{1,\varrho+1} = \cdots = \delta_{1,\mu} = 2\\
&i_{1,1} = i_{1,2} = \cdots = i_{1,\varrho} = 1, \quad i_{1,\varrho+1} = \cdots = i_{1,\mu} = 2\\
&c_{1,1} = \frac{c_1}{4}, \cdots\cdots, c_{1,\varrho} = \frac{c_\varrho}{4}, \quad c_{1,\varrho+1} = \frac{c_{\varrho+1}}{2}, \cdots, c_{1,\mu} = \frac{c_\mu}{2}.
\end{aligned}\]

Now the $e_{1,h}$ are to be chosen so that at least one of the numbers
\[e_{1,1}, e_{1,2}, \ldots e_{1,\varrho}\]
is odd, and so that (by \Go{\Here-s-2-21}{\S~21}, 6) none of the numbers
\[e_{1,1}, e_{1,2}, \ldots e_{1,\varrho}\]
is divisible by 4 and none of
\[e_{1,\varrho+1}, e_{1,\varrho+2}, \ldots e_{1,\mu}\]
is divisible by 2. Here again, when $m$ is divisible by 8 or by 16, the exception is the number $e_{1,h}$ to which no prime factor of $m$ corresponds; it can also be even.

We then get the congruence for the indices $\alpha$ of the numbers $a$:
\[e_{1,1}\alpha_1 + \cdots + e_{1,\varrho}\alpha_\varrho + 2\,(e_{1,\varrho+1}\alpha_{\varrho+1} + \cdots + e_{1,\mu}\alpha_\mu) \equiv 0 \pmod{4}.\]

\NFolio{2}{107}If we take $m = 48$ as an example, we have two possibilities, namely:
\[\begin{aligned}
e_{1,1} &= 1, & e_{1,2} &= 0, & e_{1,3} &= 1\\
e_{1,1} &= 1, & e_{1,2} &= 1, & e_{1,3} &= 1,
\end{aligned}\]
and from them we find the two groups:
\[\begin{aligned}
\mathfrak{A}_1 &= 1,\ 23,\ 31,\ 41\\
\mathfrak{A}_2 &= 1,\ \ 7,\ 41,\ 47.
\end{aligned} \Sic{2x208}\]

\WSec{2}{25}{Cubic Abelian equations.}{Cubic Abelian equations.}
We will conclude these considerations on cubic and biquadratic cyclotomic equations with a proof of a remarkable theorem, one that can give these equations a far greater and more general interest and is a special case of a wholly general theorem that we will meet only later.

The theorem reads as follows:

\emph{All cubic and biquadratic Abelian equations in the field of rational numbers are cyclotomic equations.}

This gives the results of the last two sections greater value. For it follows that the cyclotomic periods $\eta$ we formed there represent \emph{all Abelian number fields} of the third and fourth degrees, and that there are no other fields of this kind than those discussed there.

We can prove this theorem simply and without further preparation in the special cases of cubic and biquadratic equations because the same laws for decomposing numbers into their prime factors hold in the fields of the third and fourth roots of unity $R(\varrho)$, $R(i)$ as in the fields of rational numbers, as was shown in \Go{\Here-s-1-173}{\S\S~173} and 174 of Vol. I. For this reason it is also of interest to look more closely at these special cases, since they show us more clearly the course and aim of the general proof to be given later.

\NFolio{2}{108}Let us begin, then, with the cubic equations, and let $x_0, x_1, x_2$ denote the roots of any Abelian equation of the third degree. Since 3 is a prime, the equation must be cyclic; that is, \emph{the cyclic functions of the quantities} $x_0, x_1, x_2$ \emph{are rational numbers.}

If $\varrho$ denotes an imaginary third root of unity, we have the two resolvents
\Weq{}{1}{\begin{aligned}
(\varrho, x_0) &= x_0 + \varrho\, x_1 + \varrho^2 x_2\\
(\varrho^2, x_0) &= x_0 + \varrho^2 x_1 + \varrho\, x_2,
\end{aligned}}
whose cubes must therefore be numbers of the field $R(\varrho)$ and whose product must be a rational number.

Accordingly, with $a, b, c$ denoting rational numbers (integers or fractions), we set
\Weq{e-2-25-2}{2}{\begin{aligned}
(\varrho, x_0)^3 &= a + b\varrho\\
(\varrho^2, x_0)^3 &= a + b\varrho^2\\
(\varrho, x_0)(\varrho^2, x_0) &= c,
\end{aligned}}
and hence also:
\Weq{e-2-25-3}{3}{(a+b\varrho)(a+b\varrho^2) = c^3.}

Now in the field $R(\varrho)$, besides the six units
\[\pm 1,\ \pm\varrho,\ \pm\varrho^2,\]
which can all be written as powers of $-\varrho$, the primes are $\sqrt{-3} = \varrho - \varrho^2$, the real primes $q$ of the form $3N+2$, and the two complex factors of the real primes $p$ of the form $3N+1$. In \Go{\Here-s-1-172}{\S~172} of Vol. I we gave the decomposition of these primes into the two complex factors $\pi, \pi'$:
\Weq{}{4}{p = \pi\pi',}
in the form
\Weq{}{5}{p = \psi_1(\varrho)\,\psi_1(\varrho^2).}

We can therefore set
\Weq{e-2-25-6}{6}{\pi = \psi_1(\varrho), \quad \pi' = \psi_1(\varrho^2).}
We have thus singled out one of the numbers associated with $\pi$, and these numbers $\pi, \pi'$ stand in a definite relation to the cyclotomic periods $\eta$ of the $p^{\text{th}}$ roots of unity:
\Weq{e-2-25-7}{7}{(\varrho, \eta)^3 = p\pi, \quad (\varrho^2, \eta)^3 = p\pi'}
[Vol. I, \Go{\Here-e-1-172-5}{\S~172, (5)}].

\NFolio{2}{109}Now $a + b\varrho$ is a number, integral or fractional, in the field $R(\varrho)$. If we decompose its numerator and denominator into prime factors, cancel common factors, and let $q_1, q_2, \ldots$ stand for real primes of the form $3N+2$ and $\pi_1,\Br  \pi_1',\Br  \pi_2,\Br  \pi_2',\Br  \ldots$ for conjugate pairs of imaginary primes of the form \Go{\Here-e-2-25-6}{(6)}, we get
\Weq{e-2-25-8}{8}{\begin{aligned}
a + b\varrho &= (-\varrho)^\lambda (\sqrt{-3})^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1} \pi_1'^{t_1'} \pi_2^{t_2} \pi_2'^{t_2'} \ldots \\
a + b\varrho^2 &= (-\varrho^2)^\lambda (-\sqrt{-3})^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1'} \pi_1'^{t_1} \pi_2^{t_2'} \pi_2'^{t_2} \ldots,
\end{aligned}}
where
\[\lambda, \ n, \ s_1, \ s_2 \ldots t_1, \ t_1', \ t_2, \ t_2' \ldots\]
are positive or negative integers.

But by \Go{\Here-e-2-25-3}{(3)} the product of the two numbers \Go{\Here-e-2-25-8}{(8)} is the cube of a rational number, and since a rational number can be decomposed into prime factors in only one way, this gives the following conditions:
\Weq{}{8}{\begin{aligned}
n &\equiv 0, \quad s_1 \equiv 0, \quad s_2 \equiv 0 \ldots \\
t_1+t_1' &\equiv 0, \quad t_2+t_2' \equiv 0 \ldots \pmod{3}.
\end{aligned}}
So we set
\Weq{}{9}{\begin{aligned}
n &= 3\mu, \quad s_1 = 3\sigma_1, \quad s_2 = 3\sigma_2 \ldots \\
t_1+t_1' &= 3\tau_1, \quad t_2+t_2' = 3\tau_2 \ldots,
\end{aligned}}
so that $\mu,\Br  \sigma_1,\Br  \sigma_2 \ldots \tau_1,\Br  \tau_2 \ldots$\Sic{2x209} are integers. Now by formulas \Go{\Here-e-2-25-7}{(7)}:
\Weq{}{10}{\begin{aligned}
\pi^t \pi'^{t'} &= p^{-(t+t')} (\varrho,\eta)^{3t} (\varrho^2,\eta)^{3t'} \\
\pi^{t'} \pi'^{t} &= p^{-(t+t')} (\varrho,\eta)^{3t'} (\varrho^2,\eta)^{3t}.
\end{aligned}}

Finally, if we denote a $9^{\text{th}}$ root of unity by $\varepsilon$, we can set
\[-\varrho = (-\varepsilon)^3\]
and so represent $a+b\varrho$ and $a+b\varrho^2$ as cubes. Thus by \Go{\Here-e-2-25-2}{(2)} we get:
\Weq{e-2-25-11}{11}{(\varrho, x_0)^3 = (-\varepsilon)^{3\lambda} (\sqrt{-3})^{3\mu} q_1^{3\sigma_1} q_2^{3\sigma_2} \ldots p_1^{-3\tau_1} p_2^{-3\tau_2} \ldots H_1^3,}
where
\Weq{}{12}{H_1 = (\varrho,\eta_1)^{t_1} (\varrho^2,\eta_1)^{t_1'} (\varrho,\eta_2)^{t_2} (\varrho^2,\eta_2)^{t_2'} \ldots}
is a cyclotomic number. If $H_2$ denotes the number that results from $H_1$ by interchanging $\varrho$ and $\varrho^2$, then $H_1 H_2$ is a rational number.

Taking the cube root in \Go{\Here-e-2-25-11}{(11)}, we get, since a further third root of unity $\varrho_1$ can appear as a factor,
\Weq{e-2-25-13}{13}{(\varrho, x_0) = (-\varepsilon)^\lambda \varrho_1 (\sqrt{-3})^\mu q_1^{\sigma_1} q_2^{\sigma_2} \ldots p_1^{-\tau_1} p_2^{-\tau_2} \ldots H_1,}
\NFolio{2}{110}and likewise we get
\Weq{e-2-25-14}{14}{(\varrho^2, x_0) = (-\varepsilon^2)^\lambda \varrho_2 (-\sqrt{-3})^\mu q_1^{\sigma_1} q_2^{\sigma_2} \ldots p_1^{-\tau_1} p_2^{-\tau_2} \ldots H_2.}

Since the product of these two expressions must be rational, we also get the following relation between the roots of unity $\varrho, \varrho_1, \varrho_2$:
\[\varrho^\lambda \varrho_1 \varrho_2 = 1.\]

If we set
\Weq{e-2-25-15}{15}{x_0 + x_1 + x_2 = A,}
then $A$ too is a rational number, and from \Go{\Here-e-2-25-13}{(13)}, \Go{\Here-e-2-25-14}{(14)}, \Go{\Here-e-2-25-15}{(15)} it follows that
\Weq{}{16}{\begin{aligned}
x_0 &= \tfrac{1}{3}\left[A + (\varrho, x_0) + (\varrho^2, x_0)\right] \\
x_1 &= \tfrac{1}{3}\left[A + \varrho^2 (\varrho, x_0) + \varrho (\varrho^2, x_0)\right] \\
x_2 &= \tfrac{1}{3}\left[A + \varrho (\varrho, x_0) + \varrho^2 (\varrho^2, x_0)\right]
\end{aligned}}
are cyclotomic numbers. From formulas \Go{\Here-e-2-25-13}{(13)}, \Go{\Here-e-2-25-14}{(14)} we can see how these numbers are composed of the periods $\eta_1, \eta_2, \ldots$. But there is no need to go into this any further, since in \Go{\Here-s-2-23}{\S~23} we have already completed the construction of all cyclotomic numbers that satisfy cubic equations.

\WSec{2}{26}{Biquadratic Abelian equations.}{Biquadratic Abelian equations.}
We can prove the corresponding theorem for the biquadratic Abelian equations in much the same way. The only difference is that here we must distinguish two cases, namely equations with a noncyclic group and equations with a cyclic group.

For the noncyclic Abelian equations with roots $x_0, x_1, x_2, x_3$, the group is:
\Weq{}{1}{1, \ \ (0,1)(2,3), \ \ (0,2)(1,3), \ \ (0,3)(1,2),}
so the three squares
\Weq{e-2-26-2}{2}{\begin{aligned}
(x_0+x_1-x_2-x_3)^2 &= a \\
(x_0-x_1+x_2-x_3)^2 &= b \\
(x_0-x_1-x_2+x_3)^2 &= c
\end{aligned}}
and the product
\Weq{e-2-26-3}{3}{(x_0+x_1-x_2-x_3)(x_0-x_1+x_2-x_3)(x_0-x_1-x_2+x_3) = d,\Sic{2x211}}
\NFolio{2}{111}and also the sum
\Weq{}{4}{x_0 + x_1 + x_2 + x_3 = 4A,}
are rational numbers.

Taking square roots in \Go{\Here-e-2-26-2}{(2)} and noting that by \Go{\Here-e-2-26-3}{(3)} $\sqrt{a}$ differs from $\sqrt{bc}$ only by a rational factor, we find by addition:
\Weq{e-2-26-5}{5}{x_0 = A + B\sqrt{b} + C\sqrt{c} + D\sqrt{bc},}
where $A, B, C, D$ are rational numbers. From this we get $x_1, x_2, x_3$ by changing the signs of $\sqrt{b}, \sqrt{c}$.

But by Vol. I, \Go{\Here-s-1-171}{\S~171}, all square roots can be expressed rationally in terms of the cyclotomic periods (the Gauss sums), if necessary with the help of $i$, which is itself, of course, a cyclotomic number. Thus \Go{\Here-e-2-26-5}{(5)} already contains the proof of our theorem.

\Strich

If the group of the biquadratic equation is cyclic, we can order the roots so that the group consists of the permutations
\Weq{}{6}{1, \ \ (0,1,2,3), \ \ (0,2)(1,3), \ \ (0,3,2,1),}
and then we put:
\Weq{}{7}{\begin{aligned}
4A &= x_0+x_1+x_2+x_3 \\
(i,x_0) &= x_0+ix_1-x_2-ix_3 \\
(-1,x_0) &= x_0-x_1+x_2-x_3 \\
(-i,x_0) &= x_0-ix_1-x_2+ix_3.
\end{aligned}}
Here $A$ and $(-1,x_0)^2=m$ are rational, and so $(-1,x_0)$ can be expressed in terms of cyclotomic numbers. The fourth powers
\Weq{e-2-26-8}{8}{(i,x_0)^4 = a+bi, \quad (-i,x_0)^4 = a-bi}
are numbers of the field $R(i)$, and to draw the same conclusions as for the cubic equations, it remains only to represent $a+bi$ and $a-bi$ as fourth powers of cyclotomic numbers. For this we also use the theorem that
\Weq{e-2-26-9}{9}{(i,x_0)(-i,x_0) = c}
is a rational number.

\NFolio{2}{112}In the field $R(i)$ we have (Vol. I, \Go{\Here-s-1-173}{\S~173}) the units $\pm 1, \pm i$ and, as primes, the associated factors $1\pm i$ of 2, the real primes $q$ of the form $4N+3$, and the two complex factors $\pi, \pi'$ of the real primes $p$ of the form $4N+1$.

In Vol. I, \Go{\Here-s-1-172}{\S~172} we found the decomposition
\[p = \psi_1(i)\,\psi_1(-i),\]
which lets us set
\Weq{}{10}{\pi=\psi_1(i), \quad \pi'=\psi_1(-i),}
and, if $\eta$ is an $N$-term period of $p^{\text{th}}$ roots of unity,
\[(i,\eta)^4 = p\,\psi_1(i)^2, \quad (-i,\eta)^4 = p\,\psi_1(-i)^2,\]
or
\Weq{e-2-26-11}{11}{(i,\eta)^4=\pi^3\pi', \quad (-i,\eta)^4=\pi\pi'^3, \quad (i,\eta)(-i,\eta)=(-1)^N p.\Sic{2x212}}

Now if, as with the cubic equations, we decompose the numbers $a+bi$, $a-bi$ into their prime factors in $R(i)$, we find, using corresponding notation,
\Weq{}{12}{\begin{aligned}
a+bi &= i^\lambda (1+i)^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1} \pi_1'^{t_1'} \pi_2^{t_2} \pi_2'^{t_2'} \ldots \\
a-bi &= i^{-\lambda}(1-i)^n q_1^{s_1} q_2^{s_2} \ldots \pi_1^{t_1'} \pi_1'^{t_1} \pi_2^{t_2'} \pi_2'^{t_2} \ldots.
\end{aligned}}

But the product of these two numbers must be the fourth power of a rational number [by \Go{\Here-e-2-26-8}{(8)} and \Go{\Here-e-2-26-9}{(9)}], and from this it follows that:
\Weq{e-2-26-13}{13}{\begin{aligned}
n &\equiv 0 & & \pmod{4} \\
s_1 &\equiv 0, \quad s_2 \equiv 0 \ldots & & \pmod{2} \\
t_1+t_1' &\equiv 0, \quad t_2+t_2' \equiv 0 \ldots & & \pmod{4} \\
t_1-t_1' &\equiv 0, \quad t_2-t_2' \equiv 0 \ldots & & \pmod{2}.
\end{aligned}}

But now \Go{\Here-e-2-26-11}{(11)} gives:
\Weq{}{14}{\pi^t\pi'^{t'} = (\pi^3\pi')^{\frac{t-t'}{2}}(\pi\pi')^{\frac{-t+3t'}{2}} = (i,\eta)^{2(t-t')}\,p^{\frac{-t+3t'}{2}},}
and also
\Weq{}{15}{(1+i)^n = (-1)^{\frac{n}{4}}\,2^{\frac{n}{2}}.}
Thus, using \Go{\Here-e-2-26-13}{(13)}, if $H_1, H_2$ denote two cyclotomic numbers, namely the product of all the numbers occurring in the decomposition of $a+bi$ of the form
\[(i,\eta)^{\frac{t-t'}{2}},\]
\NFolio{2}{113}and the number that results from it on interchanging $i$ with $-i$, and if $c$ denotes a rational number, we can write:
\[\begin{aligned}
a + b i &= i^{\lambda}\, c^2 H_1^4\\
a - b i &= i^{-\lambda} c^2 H_2^4.
\end{aligned}\]

Taking fourth roots in \Go{\Here-e-2-26-8}{(8)}, which may introduce a power of $i$ as a factor, we get:
\Weq{e-2-26-15-2}{15}{\begin{aligned}
(i, x_0) &= i^h \sqrt[4]{i}^{\lambda} \sqrt{c}\, H_1\\
(-i, x_0) &= i^{-h} \sqrt[4]{-i}^{\lambda} \sqrt{c}\, H_2\\
(-1, x_0) &= \sqrt{m}.
\end{aligned}}
Since $\sqrt[4]{i}$, $\sqrt{c}$ and $\sqrt{m}$ are cyclotomic numbers, this proves our theorem in this case too.

Here too, a closer look at the structure of the expressions in \Go{\Here-e-2-26-15-2}{(15)} can help us see more about how $x_0, x_1, x_2, x_3$ are composed of the periods $\eta$, but again it cannot give any results other than those already derived in \Go{\Here-s-2-24}{\S~24}.

We have thus proved in full the theorem \emph{that all Abelian fields of the third and fourth degrees are cyclotomic fields, and that all these fields can be expressed rationally in terms of the cyclotomic periods.}

\UnitStart{c-2-5}{2}{Chapter 5. Constitution of general groups.}{Volume II, Chapter 5}
\NextFolio{2}{114}\ChapterHead{Fifth Chapter.}{Constitution of general groups.}
\WSec{2}{27}{Forming groups after Cayley.}{Forming groups after Cayley.}
The general definition of a group given in \Go{\Here-s-2-1}{\S~1} leaves much about the nature of the concept in the dark. The different individual groups that we have come to know in the course of our investigations likewise only point toward general laws and show that the concept of a group is not in itself contradictory. There is more in the definition of a group than meets the eye, and the number of possible groups that can be composed of a given number of elements is very limited. We have learned only a very small part of the general laws at work here, so that every new special group, particularly one with fewer elements, holds a fresh interest and calls for close study.

\emph{What groups can there be on a given number of elements, that is, at a given order?} This is the general question at issue, and we are still far from a complete solution. Cayley was the first to tackle the problem for the lowest orders\footnote{On the theory of groups, as depending on the symbolic equation $\Theta^n = 1$. Philosophical Magazine, vol.~II, 1854. (Cayley's mathematical papers, vol.~II, 125.) American Journal of mathematics, vol.~I.}.

\NFolio{2}{115}For any order $n$ we always have one group, namely the cyclic group, which we get by setting $a^n = 1$ and taking the $n$ elements
\[1, a, a^2 \ldots a^{n-1}\]
to be distinct.

When $n$ is a prime, this is the only group of order $n$ (if isomorphic groups are counted as identical). For the order of any element of a group is a divisor of the order of the group, so in a group of prime order every element except the identity element has order $n$.

To give a complete representation of a group of order $n$, we would have to construct a square table with $n^2$ cells arranged in $n$ rows and $n$ columns. We label each row and each column with one of the given elements and put the composite element in the cell where they intersect, with, say, the row label naming the first component and the column label the second:
\[\begin{array}{c!{\vrule width 0.8pt}c|c|c|c}
 & 1 & \alpha & \beta & \gamma \ldots \\
\noalign{\hrule height 0.8pt}
1 & 1 & \alpha & \beta & \gamma \ldots \\ \hline
\alpha & \alpha & \alpha^2 & \alpha\beta & \alpha\gamma \ldots \\ \hline
\beta & \beta & \beta\alpha & \beta^2 & \beta\gamma \ldots \\ \hline
\gamma & \gamma & \gamma\alpha & \gamma\beta & \gamma^2 \ldots \\
\multicolumn{5}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots}.
\end{array}\]

But we cannot fill the cells of such a table with the elements just as we please. We must abide by the associative law, so that when we look for $\alpha\beta\gamma$, first looking up the element $(\alpha\beta)$ in row $\alpha$ and column $\beta$, and then the element $(\alpha\beta)\gamma$ in row $(\alpha\beta)$ and column $\gamma$, we get the same result as if we first look up $(\beta\gamma)$ in row $\beta$ and column $\gamma$, and then $\alpha(\beta\gamma)$ in row $\alpha$ and column $(\beta\gamma)$.

For $n = 4$, if there is an element of the $4^{\text{th}}$ order, we have the cyclic group
\[1, \alpha, \alpha^2, \alpha^3,\]
\NFolio{2}{116}and if all the elements are of the $1^{\text{st}}$ or $2^{\text{nd}}$ order, the groups
\[1, \alpha, \beta, \alpha\beta\]
with the condition $\alpha\beta = \beta\alpha$. So there are only these two groups of the $4^{\text{th}}$ order. If the elements are denoted by $1, \alpha, \beta, \gamma$, we have the two tables:
\[\begin{array}{c|cccc}
 & 1 & \alpha & \beta & \gamma \\
\hline
1 & 1 & \alpha & \beta & \gamma \\
\alpha & \alpha & \beta & \gamma & 1 \\
\beta & \beta & \gamma & 1 & \alpha \\
\gamma & \gamma & 1 & \alpha & \beta
\end{array}
\qquad
\begin{array}{c|cccc}
 & 1 & \alpha & \beta & \gamma \\
\hline
1 & 1 & \alpha & \beta & \gamma \\
\alpha & \alpha & 1 & \gamma & \beta \\
\beta & \beta & \gamma & 1 & \alpha \\
\gamma & \gamma & \beta & \alpha & 1.
\end{array}\]

We can settle the case $n = 6$ completely as follows. We denote the six elements by $1,\Br  \alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$, with 1 the identity of the group. If there is an element of order 6 among them, the group is cyclic.

Apart from this case, then, the orders of the elements $\alpha,\Br  \beta,\Br  \gamma,\Br  \delta,\Br  \varepsilon$ can only be 2 or 3. If $\alpha$ and $\beta$ are of the $2^{\text{nd}}$ order, then $\alpha\beta$ cannot be of the $2^{\text{nd}}$ order, for otherwise we would have
\[\alpha = \alpha^{-1}, \quad \beta = \beta^{-1}, \quad \alpha\beta = \beta^{-1}\alpha^{-1} = \beta\alpha,\]
and $1, \alpha, \beta, \alpha\beta$ would be a group of the $4^{\text{th}}$ order. But such a group cannot be a divisor of a group of the $6^{\text{th}}$ order.

So there must be at least one element of the $3^{\text{rd}}$ order. If we denote one such element by $\alpha$ and take $\gamma$ not contained in $1, \alpha, \alpha^2$, the group can be arranged as follows:
\Weq{}{1}{S = 1, \alpha, \alpha^2, \gamma, \gamma\alpha, \gamma\alpha^2.}

To find the condition for this to be a group, we form
\[\gamma S = \gamma, \gamma\alpha, \gamma\alpha^2, \gamma^2, \gamma^2\alpha, \gamma^2\alpha^2,\]
which must be identical with $S$, so that we must have
\[\gamma^2 = 1 \text{ or } = \alpha \text{ or } = \alpha^2.\]
If, however, $\gamma^2 = \alpha$ or $= \alpha^2$, then $\gamma^3 = \alpha\gamma$ or $= \alpha^2\gamma$, and $\gamma^6$, but no lower power of $\gamma$, is $= 1$; that is, $S$ is
\NFolio{2}{117}cyclic ($S = 1,\Br  \gamma,\Br  \gamma^2,\Br  \gamma^3,\Br  \gamma^4,\Br  \gamma^5$). The only assumption left is that $\gamma$ is of the $2^{\text{nd}}$ order, so that
\Weq{}{2}{\gamma^2 = 1.}
But since we can replace $\gamma$ by $\gamma\alpha$ or $\gamma\alpha^2$, these too must be of the $2^{\text{nd}}$ order, and it follows that:
\Weq{}{3}{\gamma\alpha = \alpha^2\gamma, \quad \gamma\alpha^2 = \alpha\gamma.}
With these relations we can always reduce any composite of any number of powers of $\alpha$ and $\gamma$ to one and only one of the elements $S$. And if we now denote
\[1, \alpha, \alpha^2, \gamma, \gamma\alpha, \gamma\alpha^2\]
by
\[1, \alpha, \beta, \gamma, \delta, \varepsilon,\]
we get the following table:
\[\begin{array}{c!{\vrule width 0.8pt}c|c|c|c|c|c}
 & 1 & \alpha & \beta & \gamma & \delta & \varepsilon \\
\noalign{\hrule height 0.8pt}
1 & 1 & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline
\alpha & \alpha & \beta & 1 & \varepsilon & \gamma & \delta \\ \hline
\beta & \beta & 1 & \alpha & \delta & \varepsilon & \gamma \\ \hline
\gamma & \gamma & \delta & \varepsilon & 1 & \alpha & \beta \\ \hline
\delta & \delta & \varepsilon & \gamma & \beta & 1 & \alpha \\ \hline
\varepsilon & \varepsilon & \gamma & \delta & \alpha & \beta & 1.
\end{array}\]

As they must, all the elements occur in every row and in every column.

\WSec{2}{28}{The relation of general groups to permutation groups.}{The relation of general groups to permutation groups.}
The groups we have used most so far are permutation groups; the following considerations give this kind of group an added importance for general group theory as well.

Let
\Weq{}{1}{P = a_0, a_1, a_2, \ldots, a_{n-1}}
be any group of order $n$. If we pick any
\NFolio{2}{118}element $b$ from $P$, the complex $Pb$ is identical with $P$. Thus the two sequences
\[A = a_0,\ a_1,\ a_2,\ \ldots,\ a_{n-1}\]
and
\[Ab = a_0b,\ a_1b,\ a_2b,\ \ldots,\ a_{n-1}b\]
can differ only in their arrangement. Passing from $A$ to $Ab$ is therefore a permutation of the $n$ digits $0, 1, 2 \ldots n - 1$, and to each element $b$ of $P$ there corresponds such a permutation, which we will denote by $\pi_b$. Two distinct elements $b, c$ always give two distinct permutations $\pi_b, \pi_c$, and the identity element gives the identity permutation. If we put
\[\pi_b = (A,\ Ab), \quad \pi_c = (A,\ Ac),\]
we can also denote $\pi_c$ by $(Ab, Abc)$, and it follows that
\Weq{}{2}{\pi_b \pi_c = \pi_{bc};}
that is, the permutations $\pi$ form a permutation group isomorphic to $P$. This permutation group is transitive, since, for example, the element $a_0$ can be taken to any other element of $P$. So we have the theorem:

1. \emph{Every group of order $n$ is isomorphic to a transitive permutation group on $n$ digits.}

Of course, there are other permutation groups isomorphic to a given group, and it would be of particular interest to construct one on as few digits as possible. This problem still has no general solution. Here we must make do with a few theorems.

Suppose that $R$ is any divisor of $P$ of index $j$, and denote the elements of $R$ by $c$; further, decomposing $P$ into a system of cosets, we put
\Weq{}{3}{P = R + Rb_1 + Rb_2 + \cdots + Rb_{j-1}.}

If $a$ is then any element of $P$, the two systems
\Weq{e-2-28-4}{4}{\begin{aligned}
B &= R,\ Rb_1,\ Rb_2,\ \ldots,\ Rb_{j-1}\\
Ba &= Ra,\ Rb_1a,\ Rb_2a,\ \ldots,\ Rb_{j-1}a,
\end{aligned}}
agree except for their order, and thus to each element $a$ there corresponds a particular permutation $\pi_a$ of the $j$ digits $0, 1 \ldots j - 1$, which we can denote by
\Weq{e-2-28-5}{5}{\pi_a = (B,\ Ba).}
\NFolio{2}{119}Here too the law
\Weq{e-2-28-6}{6}{\pi_a \pi_{a'} = \pi_{aa'},}
holds if $a'$ is likewise any element of $P$. It remains to ask whether distinct elements $a$ can give rise to the same permutation $\pi$. If $\pi_a = \pi_{a'}$, then \Go{\Here-e-2-28-6}{(6)} gives
\[\pi_{a'a^{-1}} = 1;\]
so if we denote all elements satisfying the condition
\Weq{e-2-28-7}{7}{\pi_{a_0} = 1}
by $a_0$, we have $a' = a_0 a$, and the point is to find all the elements $a_0$. But if we are to have
\Weq{e-2-28-8}{8}{Rba_0 = Rb,}
then we must have
\[ba_0 = cb\]
or
\[a_0 = b^{-1}cb;\]
that is, $a_0$ must belong to the group $b^{-1}Rb$, and this is also sufficient for \Go{\Here-e-2-28-8}{(8)} to hold.

It follows that the elements $a_0$ satisfying condition \Go{\Here-e-2-28-7}{(7)} make up the whole group $R_0$, which is the intersection of all the divisors of $P$ conjugate to $R$:
\[R,\ b_1^{-1}Rb_1,\ b_2^{-1}Rb_2,\ \ldots,\ b_{j-1}^{-1}Rb_{j-1}.\]
As we showed earlier, this is a normal divisor of $P$.

For the case $R_0 = 1$, this gives the theorem:

2. \emph{If a group $P$ has a divisor of index $j$ that has no element other than the identity element in common with all its conjugate divisors, then $P$ is (simply) isomorphic to a transitive permutation group on $j$ digits.}

That the permutation group is transitive can be seen from \Go{\Here-e-2-28-4}{(4)}, where $a$ can be taken to be any of the elements $b_1, b_2, \ldots, b_{j-1}$.

Theorem 2 always applies when $P$ is a \emph{simple group} and $R$ is a proper divisor of $P$, since $R_0$, as a normal divisor of $P$, must then reduce to the identity group\footnote{Hölder, Mathematische Annalen, vol.~40, p.~57.}.

Now let $R$ and $Q$ denote any two divisors of the group $P$, with $R$ of index $j$ and $Q$ of order $q$.

\NFolio{2}{120}We decompose $P$ as in \Go{\Here-e-2-28-4}{(4)} into the $j$ cosets $B$, denote all the elements of $Q$ by $e$, and now examine the permutation
\[\pi_e = (B,\ Be)\]
that the elements $e$ induce among the $j$ elements \Go{\Here-e-2-28-4}{(4)}. By \Go{\Here-e-2-28-5}{(5)} and \Go{\Here-e-2-28-6}{(6)}, these permutations certainly form a group $\Pi$ that is simply or multiply isomorphic to $Q$.

If $a_1$ is any element of $P$, then the complex
\[P_1 = Ra_1Q\]
formed by composing the parts contains a certain number of the cosets $B$. We find this number by asking what condition must hold for $Ra_1 = Ra_1e$, or for $a_1e$ to lie in $Ra_1$, or $e$ in $a_1^{-1}Ra_1$. Thus if
\[Q_1 \text{ the intersection of } Q \text{ and } a_1^{-1}Ra_1\]
has index $h_1$ in $Q$, then $P_1$ contains exactly $h_1$, and no more, of the complexes $B$.

If $a_2$ is a second element of $P$, the complex
\[P_2 = Ra_2Q\]
either coincides entirely with $P_1$ or has no element at all in common with it. For if $P_1$ and $P_2$ have an element in common, they have one of the complexes $B$ in common. But this is possible only if $a_2e$ lies in $Ra_1e'$, and hence $a_2$ in $P_1$; in that case $P_1$ and $P_2$ are identical. Thus we can go on forming the complexes $P_1, P_2 \ldots$ until we have exhausted the group $P$, and we get the decomposition of the group $P$ according to the two groups $Q$ and $R$:
\Weq{e-2-28-9}{9}{\begin{aligned}
P &= Ra_1Q + Ra_2Q + \cdots\\
&= P_1 \phantom{{}={}} + P_2 \phantom{{}={}} + \cdots.
\end{aligned}}

If $a_2$ does not occur in $Ra_1Q$, then $a_2^{-1}$ does not lie in $Qa_1^{-1}R$. This observation gives the second decomposition:
\Weq{}{10}{P = Qa_1^{-1}R + Qa_2^{-1}R + \cdots\footnotemark{}.}
\footnotetext{I owe these decompositions to a communication from Dedekind.}

The parts $P_1, P_2, \ldots$ of \Go{\Here-e-2-28-9}{(9)} contain $h_1, h_2, \ldots$ elements of the sequence $B$ in turn, where $h_1, h_2, \ldots$ denote the indices in $Q$ of the intersections of $Q$ with $a_1^{-1}Ra_1, a_2^{-1}Ra_2, \ldots$\Sic{2x213}, and hence are divisors of the order $q$ of $Q$.

\NFolio{2}{121}Now if $e$ is any element of $Q$, then $Qe = Q$, and consequently $Ra_iQe = Ra_iQ$ as well. It follows that composing with $e$ leaves the collection of the $h_i$ elements that make up $P_i$ unchanged, and that the permutation group $\Pi$ therefore only interchanges them among themselves. But we can also see directly that these $h_i$ elements $B$ are \emph{transitively} connected by $\Pi$; for $P_i$\Sic{2x214} consists of precisely those complexes $B$ that can be derived from one of them by applying elements of $Q$, and so any of these complexes $B$ in $P_i$ can be taken to any other by permutations in $\Pi$.

We will state the result we have reached as a theorem in the following form:

3. \emph{If $P$ is a group of order $n$, $R$ a divisor of $P$ of index $j$, and $Q$ a divisor of $P$ of order $q$, then there is a permutation group $\Pi$ on $j$ digits that is simply or multiply isomorphic to $Q$. The $j$ digits split into sequences of $h_1, h_2, h_3, \ldots$ digits, each sequence transitively connected by $\Pi$, so that}
\Weq{}{11}{j = h_1 + h_2 + h_3 + \cdots}
\emph{holds, and $h_1, h_2, h_3, \ldots$ are divisors of $q$. The numbers $h_1, h_2, h_3, \ldots$ are the indices of divisors of $Q$ that arise as intersections of $Q$ with the conjugate groups $a^{-1}Ra$.}

If the various groups $Q_1, Q_2, \ldots$ have no common divisor other than the identity element, as always happens for simple groups $P$, then the isomorphism is simple.

\WSec{2}{29}{Sylow's first theorem.}{Sylow’s first theorem.}
It is not easy to get beyond the lowest orders in constructing groups by the direct route taken by Cayley. For going further in this direction, a theorem is of great use that is due in a limited form to Cauchy, but was proved in general by Sylow. We will prove this important theorem
\NFolio{2}{122}here by a method of Frobenius that rests only on the general concept of a group\footnote{Cauchy, Exerc. d'analyse, Tom. III. Sylow, Mathem. Annalen, vol.~5. Frobenius, Journ. für Mathematik, vol.~100. Netto, Mathem. Annalen, vol.~13; Substitutionentheorie. \S~48.}.

The theorem can be stated simply as follows:

I. \emph{If $P$ is a group of order $n$ with elements of any kind, and $p^{\varkappa}$ is a prime power dividing $n$, then the group $P$ has a divisor of order $p^{\varkappa}$.}

Cauchy proved this theorem for $\varkappa = 1$. When $n$ is a prime it is evident; for $n = 4$ and $n = 6$ it can easily be read off from the lists in \Go{\Here-s-2-27}{\S~27}, so it can be taken as proved for the cases $n = 2, 3, 4, 5, 6, 7$. On the strength of this observation we can use complete induction, and accordingly we assume that \emph{the theorem has been proved for groups whose order is less than} $n$.

We will denote the elements of the group $P$ by the letters $a, b, c, \ldots$, and take $x$ to stand for a variable element in $P$ that runs through the whole group $P$.

We first collect all the elements $a$ satisfying the condition
\Weq{e-2-29-1}{1}{x^{-1}ax = a \quad \text{or} \quad ax = xa,}
so that $a$ stands for any element that \emph{commutes} with all the elements of $P$. The identity element is certainly among them, and all these elements $a$ form a group $A$ contained in $P$. For from
\[x^{-1}ax = a,\quad x^{-1}a'x = a'\]
it follows that
\[x^{-1}aa'x = aa'.\]

$A$ is an Abelian group and a \emph{normal divisor of} $P$; for definition \Go{\Here-e-2-29-1}{(1)} gives $x^{-1}Ax = A$, and for any two elements $a, a'$ of $A$ we have
\[aa' = a'a.\]
We denote the order and index of this group by $\nu$ and $j$, so that
\Weq{}{2}{n = \nu j}
\NFolio{2}{123}holds. Now if $c$ is an element not belonging to $A$, then $x^{-1}cx$ will not equal $c$ for every element $x$. But among the $x$ there will be certain elements $b, b', \ldots$, the identity element certainly among them, that satisfy the condition
\[x^{-1}cx = c,\]
and these elements form a group, because from
\Weq{e-2-29-3}{3}{b^{-1}cb = c,\quad b'^{-1}cb' = c}
it follows that we must also have
\[(b'b)^{-1}c(b'b) = b^{-1}b'^{-1}cb'b = c.\]
We denote this group by $B$ and its order and index by $\mu, \varepsilon$, so that
\Weq{}{4}{n = \mu\varepsilon.}
Now $B$ is a proper divisor of $P$, so $\varepsilon$ is certainly greater than 1, for otherwise $c$ would lie in $A$, contrary to the assumption.

If $g$ is an element of $P$ not in $B$, and $b$ is any element of $B$, then by \Go{\Here-e-2-29-3}{(3)}
\Weq{}{5}{g^{-1}b^{-1}cbg = g^{-1}cg,}
which differs from $c$ because $g$ does not occur in $B$. Thus if we decompose $P$ into the cosets
\Weq{}{6}{P = B + Bg_1 + Bg_2 + \cdots + Bg_{\varepsilon-1},}
then substituting all the elements of any one of these cosets for $x$ in $x^{-1}cx$ always gives the same element $g^{-1}cg$, and so we get $\varepsilon$ elements and no more, each equally often:
\Weq{}{7}{c,\ g_1^{-1}cg_1,\ g_2^{-1}cg_2,\ \ldots,\ g_{\varepsilon-1}^{-1}cg_{\varepsilon-1}.}
All these elements, whose totality we denote by $C$, differ from one another and from the elements $a$. But $C$ is not a group, since the identity element is not among them.

Now if $A$ and $C$ have not exhausted the elements of $P$, take an element $c'$ not occurring in $A$ or $C$ and form, by the same rule, the group $B'$ of order $\mu'$ of all elements satisfying the condition
\[b'^{-1}c'b' = c',\]
and the system $C'$:
\Weq{}{8}{c',\ g_1'^{-1}c'g_1',\ g_2'^{-1}c'g_2',\ \ldots,\ g_{\varepsilon'-1}'^{-1}c'g_{\varepsilon'-1}'.\Sic{2x215}}
\NFolio{2}{124}We then see that all these elements differ from the elements of $C$, because if $g'^{-1}c'g' = g^{-1}cg$, we would also have $c' = g'g^{-1}cgg'^{-1}$, and so $c'$ would already occur in $C$, contrary to the assumption. We go on in this way forming the groups $B, B', B'', \ldots$ and the systems $C, C', C'', \ldots$ until all the elements of $P$ have been accounted for in the systems $A, C, C', C'', \ldots$. We then have the numerical equations:
\Weq{}{9}{n = \nu j = \mu\varepsilon = \mu'\varepsilon' = \mu''\varepsilon''\ldots}
\Weq{e-2-29-10}{10}{\Tight n = \nu + \varepsilon + \varepsilon' + \varepsilon'' + \cdots.}

These formulas let us prove Sylow's theorem by complete induction, distinguishing two cases:

1) \emph{The order $\nu$ of $A$ is divisible by $p$}. In this case, since $A$ is an Abelian group, by \Go{\Here-s-2-9}{\S~9}, 2 there is an element $a$ in $A$ of order $p$, and the cyclic group of the $p^{\text{th}}$ order
\[1,\ a,\ a^2,\ \ldots,\ a^{p-1},\]
which we denote by $Q$, is a normal divisor of $P$, since, after all, for an element $a$ of $A$ we were to have $x^{-1}ax = a$ in every case. The complementary group to $Q$, $P/Q$, has order $n:p$, and its order is therefore less than $n$ and divisible by $p^{\varkappa-1}$. By our assumption, then, there is a divisor of $P/Q$ of order $p^{\varkappa-1}$, and consequently, by \Go{\Here-s-2-6}{\S~6}, 2, there is a divisor of $P$ of order $p^{\varkappa}$.

2) \emph{The order} $\nu$ \emph{of} $A$ \emph{is not divisible by} $p$. Since $n$ is divisible by $p$, in this case \Go{\Here-e-2-29-10}{(10)} shows that the numbers $\varepsilon,\Br  \varepsilon',\Br  \varepsilon'',\Br  \ldots$, all greater than 1, cannot all be divisible by $p$. Now if $\varepsilon$ is not divisible by $p$, then $\mu$ is divisible by $p^{\varkappa}$. The order of the group $B$ is less than $n$ and divisible by $p^{\varkappa}$, and so by assumption there is a divisor of $B$, and hence also of $P$, of order $p^{\varkappa}$.

This proves Theorem I.

But there are still important additions to this theorem.

\NextFolio{2}{125}\WSec{2}{30}{Sylow's second theorem.}{Sylow’s second theorem.}
Let $P$ now be, as above, a group of order $n$, and let $p^{\varkappa}$ be the \emph{highest} power of the prime $p$ that divides $n$; let $Q$ be a divisor of $P$ of order $p^{\varkappa}$, which exists by Theorem I, \Go{\Here-s-2-29}{\S~29}.

The collection of all elements $c$ of $P$ satisfying the condition
\Weq{e-2-30-1}{1}{c^{-1}Qc = Q,}
among them certainly all the elements of $Q$, forms a group; for from
\[Qc = cQ,\quad Qc' = c'Q\]
it follows that $Qcc' = cc'Q$ as well. We can call these elements $c$ the \emph{elements commuting with the group $Q$ in} $P$. If we denote the group of the $c$ by $R$, then $R$ is a divisor of $P$, and $Q$ is a divisor of $R$, in fact a normal divisor. In particular cases $R$ can be identical with $Q$ or with $P$. But if $b$ is any element of $P$ not contained in $R$, then among the elements of the group $b^{-1}Qb$ there is certainly at least one not contained in $Q$.

If we denote the index of $Q$ in $R$ by $r$, and the index of $R$ in $P$ by $j$, then
\Weq{}{2}{n = p^{\varkappa}rj,}
and $r$ and $j$ are not divisible by $p$.

The theorem we have to prove is:

II. \emph{The index $j$ of $R$ is of the form $pk + 1$, where $k$ is some integer $[j \equiv 1 \pmod{p}]$; there are $j$ and no more distinct divisors of $P$ of order $p^{\varkappa}$, and they are all conjugate to one another. Every divisor of $P$ whose order is a power of $p$ is contained in one of these conjugate groups}.

If $c$ is an element of $R$ not contained in $Q$\Sic{2x216}, of order $\gamma$, and $s$ is the least positive exponent for which $c^s$ is contained in $Q$, then every other exponent $t$ for which $c^t$ belongs to $Q$ must be divisible
\NFolio{2}{126}by $s$. For if we put $t = m s + s_1$, where $s_1 < s$, then $c^{s_1}$ lies in $Q$, and so $s_1$ must be $= 0$. Thus $s$ is a divisor of $\gamma$. Now by \Go{\Here-e-2-30-1}{(1)} the elements
\[Q + c\,Q + c^2\,Q + \cdots c^{s-1}\,Q\]
form a group contained in $P$, in fact of order $p^{\varkappa} s$, and since $p^{\varkappa} s$ must therefore be a divisor of $n$, it follows that $s$ cannot be divisible by $p$. Now if the order $\gamma$ of $c$ were a power of $p$, then $s$ too would have to be a power of $p$, which, as we have just seen, is impossible.

So the order of $c$ certainly cannot be a power of $p$; that is, \emph{outside the elements of $Q$ there are no elements in $R$ whose order is a power of $p$.}

Now if $b$ denotes an element of $P$ not belonging to $R$, then by the definition of $R$ there is at least one element in the group
\[Q' = b^{-1}\,Q\,b\]
that does not occur in $Q$, and the order of this element must be a power of $p$, since the order of $Q'$ is $p^{\varkappa}$, hence a power of $p$. So this element cannot occur in $R$, \emph{and $Q'$ is therefore not a divisor of $R$.}

If we choose the elements $b_1, b_2, \ldots, b_{j-1}$ from $P$ so that we can write
\Weq{e-2-30-10}{10}{P = R + R\,b_1 + R\,b_2 + \cdots + R\,b_{j-1},}
then the $j - 1$ groups
\[b_1^{-1}\,Q\,b_1,\ \ b_2^{-1}\,Q\,b_2,\ \ \ldots,\ \ b_{j-1}^{-1}\,Q\,b_{j-1},\]
all of order $p^{\varkappa}$, are different from $Q$. But they also differ from one another; for if, for example,
\[b_1^{-1}\,Q\,b_1 = b_2^{-1}\,Q\,b_2,\]
it would follow that
\[b_2\,b_1^{-1}\,Q\,b_1\,b_2^{-1} = Q;\]
that is, $b_2\,b_1^{-1} = c$ would lie in $R$, and hence $b_2 = c\,b_1$ in $R\,b_1$, which is impossible by \Go{\Here-e-2-30-10}{(10)}. Thus we certainly have $j$ distinct conjugate groups of the $p^{\varkappa\,\text{th}}$ order:
\Weq{e-2-30-11}{11}{Q,\ \ b_1^{-1}\,Q\,b_1,\ \ b_2^{-1}\,Q\,b_2,\ \ \ldots,\ \ b_{j-1}^{-1}\,Q\,b_{j-1}.}

If $Q' = b^{-1}\,Q\,b$ is one of them, then $R' = b^{-1}\,R\,b$ contains the divisor $Q'$, but outside it no element whose order
\NFolio{2}{127}is a power of $p$. $R'$ consists of all the elements of $P$ that commute with $Q'$.

We now go on to apply Theorem 3, \Go{\Here-s-2-28}{\S~28}, taking $P$, $R$, $Q$ to be the groups denoted here by the same letters. Since $Q$ is a divisor of $R$ here, $h_1 = 1$. But of the conjugate groups $b^{-1}Rb$, none except $R$ is divisible by $Q$, so the remaining $h_2, h_3, \ldots$ are all greater than $1$. But since they must be divisors of the order of $Q$, they are powers of $p$, and it therefore follows from the equation
\[j = h_1 + h_2 + h_3 + \cdots\]
that $j \equiv 1 \pmod{p}$.

But if $Q_1$ is any divisor of $P$ whose order is a power of $p$, we apply the decomposition of $j$ in Theorem 3, \Go{\Here-s-2-28}{\S~28} once more, taking $P$, $R$, $Q_1$ for the groups $P$, $R$, $Q$ that occur there. Then again
\[j = h_1 + h_2 + h_3 + \cdots,\]
where $h_1, h_2, h_3, \ldots$ are now the indices in $Q_1$\Sic{2x217} of the intersections of $Q_1$ with the group $R$ and its conjugates, and so are powers of $p$ too. But since $j \equiv 1 \pmod{p}$, we must have $h = 1$ for at least one of the numbers; that is, one of the groups $b_\lambda^{-1}Rb_\lambda$, and consequently also one of the groups \Go{\Here-e-2-30-11}{(11)}, is divisible by $Q_1$. If $Q_1$ has order $p^\varkappa$, it is identical with one of the groups \Go{\Here-e-2-30-11}{(11)}.

This completes the proof of Theorem II.

\WSec{2}{31}{Groups of order $p^\alpha$.}{Groups of order pα.}
From his theorems Sylow deduced a remarkable property of groups whose order is a power of a prime $p$, namely $p^\alpha$. So let $P$ be such a group and $\beta$ a positive number less than $\alpha$. Then by Theorem I, \Go{\Here-s-2-29}{\S~29}, the group $P$ contains a divisor $Q$ of order $p^\beta$, with index $p^{\alpha-\beta}$. We apply Theorem 3, \Go{\Here-s-2-28}{\S~28}, taking this group $Q$ of order $p^\beta$ for both $R$ and $Q$; then $h_1, h_2, h_3, \ldots$
\NFolio{2}{128}are the indices in $Q$ of $Q$ and the divisors of $P$ conjugate to $Q$. Hence $h_1 = 1$ and
\[p^{\alpha-\beta} = h_1 + h_2 + h_3 \ldots.\]

The summands $h_1, h_2, h_3, \ldots$, as divisors of the order of $Q$, can only be powers of $p$ here, and since $h_1 = 1$, at least $p$ of these summands must be $= 1$, since otherwise their sum could not be divisible by $p$. This means exactly that at least $p - 1$ of the conjugate groups $b^{-1}Qb$, with $b$ not in $Q$, must be divisible by $Q$ and therefore equal to $Q$. But if
\[b^{-1}Qb = Q,\]
then for every exponent $s$ we also have
\[b^{-s}Qb^s = Q.\]

If $b^r$ is the lowest power of $b$ contained in $Q$, then, since the order of $b$ is a power of $p$, $r$ must also be a power of $p$, and
\[b^{\frac{r}{p}} = c\]
is an element of $P$ that does not itself lie in $Q$, but whose $p^{\text{th}}$ power lies in $Q$, and that at the same time satisfies the condition
\[cQc^{-1} = Q.\]
It follows that the elements
\[R = Q + Qc + Qc^2 + \cdots + Qc^{p-1}\]
form a group of order $p^{\beta+1}$, of which $Q$ is a normal divisor. We thus have the theorem:

III. \emph{If $P$ is a group of order $p^\alpha$ and $Q$ a divisor of $P$ of order $p^\beta$ ($\beta < \alpha$), then there is a divisor $R$ of $P$ of order $p^{\beta+1}$ of which $Q$ is a normal divisor.}

If we take $\beta = \alpha - 1$ in this theorem, $R$ coincides with $P$, and it follows that $Q$ is a normal divisor of $P$. If we apply the same theorem to the group $Q$, and so on, we get:

IV. \emph{Every group whose order is a prime power is metacyclic (\Go{\Here-s-2-8}{\S~8}).}

\NextFolio{2}{129}\WSec{2}{32}{A theorem of Frobenius.}{A theorem of Frobenius.}
Frobenius established a theorem that can be considered a counterpart to Sylow's fourth theorem and can be stated as follows\footnote{Frobenius, Sitzungsberichte der Berl. Akademie, May 4, 1893.}:

V. \emph{Every group whose order is a product of distinct primes is metacyclic.}

We assume, then, that the order $n$ of a group $P$ is \emph{not divisible by any square}. If $t$ is the largest prime divisor of $n$, then by the \emph{Cauchy–Sylow} theorem (\Go{\Here-s-2-29}{\S~29}) there is a divisor $T$ of $P$ of order $t$, which, because $t$ is a prime, is a cyclic group and therefore consists of the elements
\[T = 1, \; a, \; a^2, \; \ldots \; a^{t-1}.\]
Now if it could be shown that under our assumptions $T$ is a normal divisor of $P$, we could apply the same reasoning to the group $P/T$, whose order is $n:t$, and if $t_1$ is the second largest prime dividing $n$, we could conclude that the group $P/T$ has a normal divisor $N$ of order $t_1$. But it would then follow (\Go{\Here-s-2-6}{\S~6}, 2) that $P$ has a normal divisor $T_1$ of order $t\,t_1$, of which $T$ is in turn a normal divisor. If we consider the group $P/T_1$ in the same way, and so on, we get a composition series of $P$:
\[P, \; T_k, \; T_{k-1}, \; \ldots \; T_1, \; T, \; 1,\]
in which the sequence of indices consists of the prime factors of $n$ in increasing order, and $P$ turns out to be metacyclic. Everything therefore comes down to showing that $T$ is a \emph{normal divisor} of $P$.

This theorem is easier to prove if we treat it as a special case of a more general theorem than if we tackle it directly. Under the assumptions we have made about $P$ and $n$, this more general theorem is as follows:

$\alpha$) \emph{If $n = \mu\nu$ is split into two factors, and every prime divisor of $\nu$ is greater than every prime divisor}
\NFolio{2}{130}\emph{of $\mu$, then there are $\nu$ and no more elements in $P$ whose order divides $\nu$.}

If we apply this theorem with $\nu = t$, it follows that there can be no elements in $P$ outside $T$ whose order is $= t$. But if $c$ is any element of $P$, the group $c^{-1}Tc$ conjugate to $T$ is likewise of order $t$, and must therefore be identical with $T$. This proves that $T$ is a normal divisor of $P$.

To prove theorem $\alpha$), we use complete induction. It is obviously true when $\mu = 1$, $\nu = n$, and so we assume the following to have been proved:

$\alpha'$) \emph{If $\mu'\nu'$ is not divisible by any square, every prime divisor of $\nu'$ is greater than every prime divisor of $\mu'$, and the number of prime divisors of $\mu'$ is less than the number of prime divisors of $\mu$, then in every group of order $\mu'\nu'$ there are exactly $\nu'$ elements whose order is a divisor of $\nu'$.}

To deduce the proof of theorem $\alpha$) from this, we denote by $p$ the largest prime divisor of $\mu$ and by $Q$ a group of order $p$ contained in $P$, whose existence is assured by the \emph{Cauchy–Sylow} theorem. Then all prime factors of $\nu$ are greater than $p$. As in \Go{\Here-s-2-30}{\S~30}, we denote by $R$ the group formed by all the elements $c$ of $P$ satisfying the condition
\[c^{-1}Qc = Q,\]
and we denote its order, as above, by $pr$; $j$ denotes, as before, the index of the divisor $R$ of $P$. We put $r = r_1 r_2$, taking $r_1$ to be the greatest common divisor of $\mu$ and $r$, so that $r_2$ is the greatest common divisor of $\nu$ and $r$. Then
\[n = \mu\nu = r_1 p r_2 j.\]

By the hypothesis $\alpha'$), then, $P$ contains exactly $p\nu$ elements whose order is a divisor of $p\nu$; let $U$ denote the collection of these elements. But the group $R$, again by $\alpha'$), contains exactly $pr_2$ elements whose order is a divisor of $pr_2$, and hence a divisor of $p\nu$. We will denote this system by $V$. Obviously all the elements of $V$ are also contained in $U$.

\NFolio{2}{131}Now if we can prove that in $U$ \emph{there are exactly $(p-1)\nu$ elements whose order is divisible by $p$,} we are done; for it then follows that among the elements of $U$, and therefore also among the elements of $P$, there are exactly
\[p\nu - (p-1)\nu = \nu\]
whose order is a divisor of $\nu$.

But this follows from the following:

$\beta$) \emph{If $v$ is an element of $V$, then all the elements of $vQ$ (of which there are $p$) belong to $V$. Among them there are $p-1$ whose order is divisible by $p$, and one whose order is not divisible by $p$. In $V$ there are $(p-1)r_2$ elements whose order is divisible by $p$ and $r_2$ elements whose order is not divisible by $p$.}

For if $a$ is an element of $Q$ other than $1$, then, since $v$ belongs to $R$ and so $v^{-1}av$ lies in $Q$, and since $Q$ consists of the powers of $a$, we have
\Weq{e-2-32-1}{1}{v^{-1}av = a^s.}

Applying this repeatedly gives, for every exponent $h$,
\Weq{}{2}{v^{-h}av^h = a^{s^h}.}

If we take $h$ to be the order of the element $v$, which by assumption is a divisor of $p\nu$, so that $v^h = 1$, then we get
\Weq{}{3}{a = a^{s^h}, \quad s^h \equiv 1 \pmod{p}.}

But the only prime factors that divide $h$ are equal to or greater than $p$, so $p-1$ is relatively prime to $h$, and we can satisfy the congruence
\Weq{}{4}{xh \equiv 1 \pmod{p-1};}
accordingly Fermat's theorem gives
\Weq{}{5}{s^{xh} \equiv s \equiv 1 \pmod{p},}
and hence by \Go{\Here-e-2-32-1}{(1)}
\Weq{}{6}{av = va;}
that is, $a$ and $v$ commute. It follows that for every exponent $\lambda$ we have
\Weq{e-2-32-7}{7}{(va)^\lambda = v^\lambda a^\lambda.}

\NFolio{2}{132}If, as before, $h$ is the order of $v$, and we set $\lambda = h$ when $h$ is divisible by $p$, and $\lambda = hp$ when $h$ is not divisible by $p$, then \Go{\Here-e-2-32-7}{(7)} gives $(va)^\lambda = 1$; that is, the order of $va$ is a divisor of $h$ or of $hp$, and in either case a divisor of $p\nu$; that is, $va$ \emph{lies in} $V$.

If we now replace $a$ by $a^x$ in \Go{\Here-e-2-32-7}{(7)} and let $x$ run through the numbers $0, 1, \ldots p-1$, then $a^x$ runs through the group $Q$ and $va^x$ through the system $vQ$, and for every $\lambda$ we have
\Weq{}{8}{(va^x)^\lambda = v^\lambda a^{x\lambda}.}

Now if the order $h$ of $v$ is not divisible by $p$, then
\[(va^x)^h = a^{xh},\]
which is $= 1$ only when $x = 0$; on the other hand,
\[(va^x)^{ph} = 1;\]
that is, the order of $va^x$, when $x$ is not $= 0$, is a divisor of $ph$ but not of $h$, and hence is divisible by $p$; whereas it is $= h$ when $x = 0$.

But if the order $h$ of $v$ is divisible by $p$, it is of the form $pg$, and $g$ is not divisible by $p$, since $p$ occurs only once as a factor of $n$, and hence also of $h$. Thus $v^g$ is an element of $R$ of order $p$, and so by \Go{\Here-s-2-30}{\S~30} it must lie in $Q$. If we accordingly set
\[v^g = a^y,\]
then
\[(va^x)^g = a^{y+gx},\]
and this is $= 1$ if and only if $y + gx \equiv 0 \pmod{p}$, which holds for just \emph{one} value of $x$. For this value of $x$ the order of $va^x$ is a divisor of $g$; for the other values of $x$ it is a divisor of $pg$ but not of $g$, and hence is divisible by $p$. This proves the first two assertions of theorem $\beta$).

To see the last part as well, note that if $v_1, v_2$ are two elements of $V$, the systems $v_1 Q, v_2 Q$ are either entirely identical or have not a single element in common. It follows that we can write $V$ in the form
\[V = v_1 Q + v_2 Q + \cdots + v_{r_2} Q\]
(although $V$ is not in general a group), and in each of these $r_2$ constituent systems $vQ$ there are $p-1$ elements whose order
\NFolio{2}{133}is divisible by $p$ and one element whose order is not divisible by $p$.

By Theorem II, \Go{\Here-s-2-30}{\S~30}, there are $j$ and no more distinct conjugate groups $Q, Q', Q'', \ldots Q^{(j-1)}$ in $P$, and $j$ distinct conjugate groups $R, R', R'', \ldots R^{(j-1)}$.

We can now prove the theorem:

$\gamma$) \emph{Every element of $P$ whose order is divisible by $p$ occurs in one and only one of the groups $R, R', R'' \ldots R^{(j-1)}$.}

The groups $Q, Q', Q'' \ldots$ are cyclic, since their order is a prime, and since they are distinct, no two of them have any element in common other than the identity element. Let
\[Q = 1, a, a^2, \ldots a^{p-1}.\]

The group $R$, which consists of all the elements $c$ satisfying the condition
\[c^{-1}Qc = Q,\]
contains no element of order $p$ outside the powers of $a$; and the same holds for the other groups $Q', R', Q'', R'' \ldots$.

Now if $b$ is an element of $P$ whose order is divisible by $p$ and, say, equal to $ps$, so that $s$ is not divisible by $p$, then $b^s$ is an element of order $p$, and so occurs in one and only one of the cyclic groups $Q, Q', Q'' \ldots$. But if $b^s = a$ is an element of $Q$, then
\[b^{-1}ab = a;\]
that is, $b$ occurs in the group $R$, and cannot occur in any of the other groups, say in $R'$, because then $b^s$ would also occur in $Q'$, which is impossible since $Q$ and $Q'$ have only the identity element in common. This proves $\gamma$).

$\delta$) \emph{In $U$ there are exactly $jr_2(p-1)$ elements whose order is divisible by $p$.}

By $U$ we meant the collection of all elements of $P$ whose order is a divisor of $p\nu$\Sic{2x218}. Now by $\beta$) there are exactly $r_2(p-1)$ elements of $U$ in $R$ whose order is divisible by $p$, and since any of the $j$ groups $R, R', R'', \ldots$ can take the place of $R$, $\delta$) follows from $\gamma$). So to show what, as we saw above, is the whole point, that in $U$
\NFolio{2}{134}there are exactly $(p-1)\nu$ elements whose order is divisible by $p$, all that remains is to prove the formula
\[\varepsilon)\quad \nu = j\,r_2.\]
The following argument gives it. By $\alpha')$ the number of elements in $U$ is $p\,\nu$. But among these elements of $U$ there is certainly one, the identity element, whose order is not divisible by $p$, and consequently by $\delta$)
\[j\,r_2\,(p-1) < p\,\nu.\]

On the other hand, $n = \mu\,\nu = p\,r_1 r_2 j$, and since $\nu$ is relatively prime to $p\,r_1$, $j\,r_2$ is divisible by $\nu$. Thus $j\,r_2 : \nu$ is a positive integer less than $p : p-1$, and hence also less than 2, so it can only equal 1. This proves $\varepsilon$), and with it the whole theorem.

\WSec{2}{33}{Groups of order $p^{\alpha} q$.}{Groups of order pα q.}
In the paper already mentioned, Frobenius stated the theorem:

VI. \emph{Every group of order $p^{\alpha} q$ is metacyclic if $p$ and $q$ are distinct primes and $\alpha$ is any positive exponent.}

The following proof of this theorem comes from a letter that Frobenius wrote to the author.

To begin with, it is clear that it is enough to show that no group $P$ of order $p^{\alpha} q$ is simple. For our theorem is proved for $\alpha = 1$. So if we take it as proved for every smaller $\alpha$ and assume that $P$ has a proper normal divisor $Q$ containing more than the identity element, then the two groups $Q$, $P/Q$ are metacyclic by assumption or by Theorem IV, and so $P$ is metacyclic as well.

So we now assume that the group $P$ of order $p^{\alpha} q$ is simple, and we have to derive a contradiction from this assumption to show that it is impossible.

$\alpha$) First, by Theorem I, \Go{\Here-s-2-29}{\S~29}, we have a divisor of $P$ of order $q$. Let us assume that there is a
\NFolio{2}{135}divisor of $P$ of order $p^{\beta} q$, with $0 \leqq \beta < \alpha$, and that $\beta$ is taken as large as possible. Then the assumed simplicity of the group $P$ allows us to apply Theorem 2, \Go{\Here-s-2-28}{\S~28}, by which $P$ is isomorphic to a permutation group on $p^{\alpha-\beta}$ digits. Among the permutations of this group there are some whose order is divisible by $q$, and which, when decomposed into cycles, must therefore contain a cycle on $q$ digits, and from this it follows that
\Weq{e-2-33-1}{1}{p^{\alpha-\beta} > q.}

$\beta$) Now, secondly, let $Q$ be a divisor of $P$ of order $p^{\alpha}$ and index $q$. Since by assumption $P$ is simple, the group denoted by $R$ in \Go{\Here-s-2-30}{\S~30}, which consists of the elements of $P$ that commute with $Q$, cannot be identical with $P$, since otherwise $Q$ would be a normal divisor of $P$, which is impossible, after all, since $P$ is assumed to be simple. But since $Q$ is a divisor of $R$, and the index of $Q$ in $P$ is a prime, we must have $R = Q$. By II, \Go{\Here-s-2-30}{\S~30}, there are therefore $q$ and no more distinct conjugate groups
\[Q,\ Q_1,\ Q_2,\ \dots\ Q_{q-1},\]
all of order $p^{\alpha}$. Of these groups we take two, say $Q$, $Q_1$, that have a greatest common divisor $Q_0$ of order $p^{\gamma}$, and we choose these two groups so that $\gamma$ is \emph{as large as possible}. Then $0 \leqq \gamma < \alpha$. If we now apply Theorem 3, \Go{\Here-s-2-28}{\S~28}, to the group $P$, taking the group $Q$ for both groups $Q$, $R$ of that theorem, we have
\[q = h_1 + h_2 + h_3 + \cdots,\]
where $h_1 = 1$, and the remaining summands $h_2, h_3, \dots$ are the indices of the greatest common divisors of $Q$ with one of the groups $Q_1, Q_2, \dots$ in each case. Thus $h_2, h_3, \dots$\Sic{2x219} are divisible by $p^{\alpha-\gamma}$, and it follows that
\[q \equiv 1 \pmod{p^{\alpha-\gamma}},\]
hence
\Weq{}{2}{q > p^{\alpha-\gamma},}
and therefore by \Go{\Here-e-2-33-1}{(1)}
\Weq{e-2-33-3}{3}{\gamma > \beta,\quad \gamma > 0.}

$\gamma$) Now if $Q_0$ is the intersection of $Q$ and $Q_1$ of order $p^\gamma$\Sic{2x220}, then by \Go{\Here-s-2-31}{\S~31}, III, we can find a divisor $R$ of $Q$ of order $p^{\gamma+1}$ of which $Q_0$ is a normal divisor, and $R$
\NFolio{2}{136}is then contained in none of the groups $Q_1, Q_2, \dots, Q_{q-1}$, because we assumed that $Q$ shares no divisor of order greater than $p^{\gamma}$ with any of these groups. In the same way we can find a divisor $R_1$ of $Q_1$ of order $p^{\gamma+1}$ of which $Q_0$ is a normal divisor and which is contained in none of the groups $Q, Q_2, \dots, Q_{q-1}$. Now both $R$ and $R_1$ are contained in $P$. We consider the smallest group $S$ that contains both $R$ and $R_1$, which is in any case contained in $P$ (the least common multiple of $R$ and $R_1$). The order of this group $S$ cannot be a power of $p$, since otherwise, by Theorem II, \Go{\Here-s-2-30}{\S~30}, $S$, and hence $R$ and $R_1$, would have to lie in one of the groups $Q, Q_1, \dots, Q_{q-1}$. But $R$ lies only in $Q$, and $R_1$ only in $Q_1$, so this assumption is untenable. The order of $S$ must therefore be of the form $p^{\lambda} q$.

But $\lambda$ cannot be less than $\alpha$; for since $S$ contains a group of order $p^{\gamma+1}$, namely $R$, we have
\Weq{e-2-33-4}{4}{\lambda \geqq \gamma+1 > \beta.}

But by the assumption made in $\alpha$), $P$ contains no divisor of order $p^{\lambda} q$ in which $\lambda$ is both greater than $\beta$ and less than $\alpha$. By \Go{\Here-e-2-33-4}{(4)}, then, we must have $\lambda = \alpha$; that is, $S$ is identical with $P$.

Now $Q_0$ is a normal divisor of both $R$ and $R_1$. So if we collect into a group all the elements $c$ of $P$ satisfying the condition
\[c^{-1}\,Q_0\,c = Q_0,\]
this group contains both $R$ and $R_1$, and is therefore the whole group $P$. Thus $Q_0$ is also a normal divisor of $P$. Since by \Go{\Here-e-2-33-3}{(3)} $\gamma$ is greater than zero, the order of $Q_0$ is greater than 1, and we come up against a contradiction with the assumption that $P$ is simple.

\WSec{2}{34}{Simple groups.}{Simple groups.}
The theorems we have learned in the preceding sections allow us to draw fairly far-reaching conclusions about the nature of groups. They show that, at least among the lower orders, metacyclic (and cyclic) groups decidedly predominate. All the more interest attaches
\NFolio{2}{137}to the few among them that are not metacyclic, and especially to the simple noncyclic groups.

No one has yet succeeded in bringing the orders of simple groups under a definite law, and we have had to content ourselves with finding all the simple groups up to certain bounds on their orders, partly by means of the theorems developed above and partly by special methods. Hölder carried out these investigations for orders up to 200 and Cole for orders up to 500\footnote{Hölder, Mathematische Annalen, vol.~40. Cole, American Journal, vol.~14.}. The only simple noncyclic groups found were those of orders 60, 168, 360, already known from other investigations. A simple group of order 660 is also known, and more recently Cole and Moore have drawn attention to a simple group of order 504\footnote{Bulletin of the New York mathem. society, Oct. 1893.}. These investigations become very laborious as the orders increase. Here we will confine ourselves to the orders in the first hundred.

The three general theorems of Sylow and Frobenius show that most of the groups here are metacyclic, and only the orders
\[36,\ 60,\ 72,\ 84,\ 90,\ 100\]
remain. But the Sylow theorem shows that a group of the $36^{\text{th}}$ order cannot be simple. For such a group would have to have a divisor of the $9^{\text{th}}$ order, and so would have to be representable by permutations of four digits. But this is impossible, since there are only 24 permutations of four digits. By \Go{\Here-s-2-30}{\S~30}, II, a group of order $72 = 8\cdot 9$ must contain a divisor of order 18, since 8 is not $\equiv 1 \pmod{3}$; so if it were simple, it too would be representable by permutations of four digits, which is even less possible. That no simple groups of orders 84 and 100 can exist likewise follows at once from the Sylow theorems, since when we single out the groups of the $7^{\text{th}}$ or $25^{\text{th}}$ order, no divisor remains that is congruent to 1 modulo 7 or 5. That all these orders can belong only to metacyclic groups follows at once by \Go{\Here-s-2-6}{\S~6}, 2, since the groups whose orders
\NFolio{2}{138}are proper divisors of these numbers have already been shown to be metacyclic.

All that remains is to examine the numbers 60 and 90. We already know that a simple group of the $60^{\text{th}}$ order exists: the alternating group of permutations of five letters (Vol. I, \Go{\Here-s-1-177}{\S~177}). But whether it is the only one is still an open question.

By \Go{\Here-s-2-29}{\S~29}, I, a simple group $P$ of order 60 contains as divisors a group of the $5^{\text{th}}$ order and a group of the $3^{\text{rd}}$ order. If we take the group of the $5^{\text{th}}$ order for $Q$ in the second Sylow theorem (\Go{\Here-s-2-30}{\S~30}), then $R$ must be of the $10^{\text{th}}$ order, since the index of $R$ is congruent to 1 modulo 5 and so can only be $= 6$. Thus the group $P$ of the $60^{\text{th}}$ order can be represented, by \Go{\Here-s-2-28}{\S~28}, 2, as a transitive permutation group on six digits; but it cannot contain a cyclic permutation on just three digits, since, being a simple group, it must be primitive (by Vol. I, \Go{\Here-s-1-158}{\S~158}, 2), and hence, if it contained a three-cycle, it would have to contain the whole alternating group of the $360^{\text{th}}$ order, by Vol. I, \Go{\Here-s-1-153}{\S~153}, 10. We can therefore take one of the permutations of the $3^{\text{rd}}$ order in the form:
\[a = (1, 2, 3) (4, 5, 6).\]

To this let us add a permutation of the $5^{\text{th}}$ order, $b$, which can only be cyclic. If we leave out the digit 6, we can take in place of $b$ a power of $b$ (which of course must also occur in $P$) that makes, say, 1, 2 the first two digits, and then only six possibilities for $b$ remain:
\[(1, 2, 3, 4, 5), \quad (1, 2, 4, 3, 5), \quad (1, 2, 4, 5, 3),\]
\[\Tight (1, 2, 3, 5, 4), \quad (1, 2, 5, 3, 4), \quad (1, 2, 5, 4, 3).\]
But of these six assumptions, the three in any one row are not essentially different (that is, they differ only in notation). For if, for example, in the second assumption $b = (1, 2, 4, 3, 5)$ we replace the element $a$ by $a^2$ and $b$ by $b^3$, we get
\[(1, 3, 2) (4, 6, 5); \quad (1, 3, 2, 5, 4),\]
which turns into the first assumption on interchanging the digits 2 and 3 and the digits 4 and 5. The third assumption $b = (1, 2, 4, 5, 3)$ turns into the first if we replace $b$ by $b^4$ and $a$ by $a^2$ and then
\NFolio{2}{139}interchange 1 and 2 and 4 and 5; and the other three assumptions about $b$ can be reduced to one another in the same way. So only two possibilities remain to be examined:
\[\begin{gathered}
a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 4, 5) \\
a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 5, 4).
\end{gathered}\]

But the first of these must be rejected, since in
\[a^2 b = (1, 4, 6)\]
it would give a three-cycle, which cannot occur. So only one possibility remains:
\[a = (1, 2, 3) (4, 5, 6), \quad b = (1, 2, 3, 5, 4).\]
If we do not count equivalent groups as different, there is therefore only \emph{one} simple group of the $60^{\text{th}}$ order.

We can take these two elements $a, b$ as generators of the whole group and derive the whole group of the $60^{\text{th}}$ order by composing them repeatedly in a great variety of ways. Besides the identity element we get the permutations of the $5^{\text{th}}$ order:
\[\begin{gathered}
(2, 3, 6, 5, 4), \quad (1, 3, 5, 6, 4), \quad (1, 2, 5, 4, 6), \\
(1, 2, 6, 3, 5), \quad (1, 2, 4, 6, 3), \quad (1, 2, 3, 5, 4),
\end{gathered}\]
which with their powers give 24; then the permutations of the $3^{\text{rd}}$ order:
\[\begin{array}{ll}
(1, 2, 3) (4, 5, 6), & (1, 3, 5) (2, 4, 6), \\
(1, 2, 4) (3, 6, 5), & (1, 3, 6) (2, 4, 5), \\
(1, 2, 5) (3, 6, 4), & (1, 4, 5) (2, 3, 6), \\
(1, 2, 6) (3, 4, 5), & (1, 4, 6) (2, 3, 5), \\
(1, 3, 4) (2, 6, 5), & (1, 5, 6) (2, 3, 4),
\end{array}\]
which with their squares give 20 in all. Finally we get 15 more permutations of the $2^{\text{nd}}$ order:
\[\begin{array}{lll}
(1, 2) (3, 4), & (1, 2) (5, 6), & (3, 4) (5, 6), \\
(1, 3) (4, 5), & (1, 3) (2, 6), & (2, 6) (4, 5), \\
(1, 4) (2, 5), & (1, 4) (3, 6), & (2, 5) (3, 6), \\
(1, 5) (2, 3), & (1, 5) (4, 6), & (2, 3) (4, 6), \\
(1, 6) (2, 4), & (1, 6) (3, 5), & (2, 4) (3, 5),
\end{array}\]
of which the three in each row, together with the identity element, form a group of the $4^{\text{th}}$ order.

That this group can also be represented by permutations of five digits follows already from
\NFolio{2}{140}the fact that a simple permutation group of the $60^{\text{th}}$ order on five digits actually exists, namely the alternating group.

But we can also verify this by finding a divisor of the $12^{\text{th}}$ order of $P$ (\Go{\Here-s-2-28}{\S~28}, 2)\Sic{2x221}. We get this divisor of the $12^{\text{th}}$ order, for example, from the fact that the group of the $4^{\text{th}}$ order
\[Q = 1, (1, 2) (3, 4), (1, 2) (5, 6), (3, 4) (5, 6)\]
commutes with the permutations of the $3^{\text{rd}}$ order:
\[c = (1, 3, 5) (2, 4, 6);\]
that is, it satisfies the condition $c^{-1} Q c = Q$, and we thus get a group of the $12^{\text{th}}$ order:
\[Q, \; Q c, \; Q c^2.\]

The simple group of the $60^{\text{th}}$ order is also called the \emph{icosahedral group}, for a reason we will learn later.

The same argument also shows that a simple group of the $90^{\text{th}}$ order does not exist. For this group would have to contain an element of the $5^{\text{th}}$ order and an element of the $3^{\text{rd}}$ order. Since $90 = 5\cdot 18$ and 18 has no divisor other than 6 congruent to 1 modulo 5, if we choose a group of the $5^{\text{th}}$ order for $Q$, $R$ must have index 6, and the group $P$ could therefore be represented as a transitive permutation group on six digits. Just as above, we conclude that it would have to contain the two elements $a, b$, which, as we have seen, leads to the icosahedral group, which cannot be a divisor of a group of the $90^{\text{th}}$ order.

\WSec{2}{35}{Groups of order $pq$.}{Groups of order pq.}
It is of interest now to examine how the groups of a given order are constituted. The basis for this is the theorems we derived in the preceding sections. Admittedly, so far it is only for the simpler orders that we can survey all the groups that occur. A paper by Hölder\footnote{Hölder, Die Gruppen der Ordnungen $p^3, pq^2, pqr, p^4$. Mathematische Annalen, vol.~43.} goes furthest in this direction. Here we consider only the simple case
\NFolio{2}{141}in which the order $pq$ is the product of two primes, which may also be equal.

Such a group $P$ is metacyclic and has a normal divisor $Q$ of order $p$, which is therefore a cyclic group that we can write as follows:
\Weq{}{1}{Q = 1, a, a^2, \dots a^{p-1} \quad (a^p = 1).}

Now if $b$ is an element of $P$ not contained in $Q$, then
\[b^{-1} Q b = Q.\]

If $b^h$ is the lowest power of $b$ that occurs in $Q$, then $Q + Qb + \cdots Qb^{h-1}$ is a group that must be identical with $P$, and consequently we must have $h = q$. Thus we can write $P$ as follows:
\Weq{}{2}{P = Q + Qb + Qb^2 + \cdots + Qb^{q-1}.}

Now if $g$ is a primitive root modulo the prime $p$, and $\nu$ is an exponent as yet undetermined, to be taken modulo $p - 1$, then, since $b^{-1} a b$ lies in $Q$, it follows that
\Weq{e-2-35-3}{3}{b^{-1} a b = a^{g^\nu},}
which gives for every exponent $\alpha$
\Weq{}{4}{b^{-1} a^\alpha b = a^{\alpha g^\nu},}
and, by composing repeatedly with $b$,
\Weq{e-2-35-5}{5}{b^{-\beta} a^\alpha b^\beta = a^{\alpha g^{\nu\beta}}.}

Now in any case $b^{pq} = 1$, so if we set $\beta = pq$ in \Go{\Here-e-2-35-5}{(5)}, it follows that for every $\alpha$
\[a^{\alpha g^{\nu pq}} = a^\alpha,\]
so we must have $g^{\nu pq} \equiv 1 \pmod{p}$, or
\Weq{}{6}{\nu pq \equiv 0 \pmod{p - 1}.}
From this we conclude further that, if $p - 1$ is not divisible by $q$, as is always the case when $p = q$, then $\nu$ is divisible by $p - 1$, so that by \Go{\Here-e-2-35-3}{(3)}
\[ab = ba,\]
and consequently for every $\alpha, \beta, \alpha', \beta'$ also
\[a^\alpha b^\beta = b^\beta a^\alpha, \quad a^\alpha b^\beta a^{\alpha'} b^{\beta'} = a^{\alpha'} b^{\beta'} a^\alpha b^\beta;\]
that is, the group must be Abelian. But we have already examined this case in the second chapter of this volume and found that when $p = q$ there are two groups (with
\NFolio{2}{142}the two invariants $p, p$ or with one invariant $p^2$), and when $p$ is different from $q$, one group (with the two invariants $p, q$).

So we still have to examine the case
\[p \equiv 1 \pmod{q},\]
in which $\nu$ can have any value satisfying the condition
\[\nu \equiv 0\ \left(\mathrm{mod}\ \frac{p-1}{q}\right).\]
There are $q$ distinct such values modulo $p - 1$, namely:
\Weq{}{7}{\nu = 0,\quad \frac{p-1}{q},\quad 2\,\frac{p-1}{q},\quad \dots\ \frac{(q-1)(p-1)}{q}.}

The case $\nu = 0$ leads here too to an Abelian group. But the other values of $\nu$ are also admissible and give just as many noncommutative groups. These noncommutative groups are isomorphic to one another and can be turned into one another by replacing $b$ with a suitable $b^\beta$, as formula \Go{\Here-e-2-35-5}{(5)} shows.

We can assume $b^q = 1$, for $b^q$ certainly lies in $Q$, and $b^{pq} = 1$. So if $b^q$ is not $= 1$, we replace $b$ by $b^p$.

We get one of the noncommutative groups by letting $\alpha$ run through the numbers $0, 1, \dots p - 1$ and $\beta$ through the numbers $0, 1, \dots q - 1$ in
\Weq{e-2-35-8}{8}{\Theta = a^\alpha b^\beta.}
By \Go{\Here-e-2-35-5}{(5)}, the composition of two elements of this group follows from
\Weq{e-2-35-9}{9}{b^\beta a^\alpha = a^{\alpha g^{-\nu\beta}} b^\beta, \quad a^p = 1,\ b^q = 1,}
which lets us reduce any composite of elements $\Theta$ to the form $\Theta$.

To show that the elements \Go{\Here-e-2-35-8}{(8)}, under the rules of composition \Go{\Here-e-2-35-9}{(9)}, really do form a group, we must establish the properties of a group: that from $\Theta\Theta' = \Theta\Theta''$ and from $\Theta'\Theta = \Theta''\Theta$ it follows that $\Theta' = \Theta''$, and further that the associative law
\[\Theta(\Theta'\Theta'') = (\Theta\Theta')\Theta''\]
holds. Both, however, follow very easily from the composition given by \Go{\Here-e-2-35-9}{(9)}:
\Weq{}{10}{a^\alpha b^\beta a^{\alpha'} b^{\beta'} = a^{\alpha+\alpha' g^{-\nu\beta}} b^{\beta+\beta'}.}

\NextFolio{2}{143}\WSec{2}{36}{Bounds for the index of a divisor of the symmetric permutation group.}{Bounds for the index of a divisor of the symmetric permutation group.}
We close these considerations by proving a theorem on permutation groups that gained a certain fame from the difficulty its proof presented at first, and that is important for assessing algebraic questions\footnote{Bertrand, Journal de Mathématiques, Tome XV (1845). Serret, Algèbre supér., Section IV, Chapitre III. C. Jordan, Traité des substitutions, p.~67. Netto, Substitutionentheorie, Chapter VI. Crelle's Journ., vol.~100.}.

We are concerned with the symmetric permutation group $P$ on $n$ digits and its divisors of the smallest possible index. We know that the group $P$ always has a divisor of index 2, namely the alternating group. Besides this, a divisor of index $n$ is known that comprises all the permutations of $P$ that leave one digit unchanged, and is therefore intransitive.

First we have the following theorem:

I. \emph{The index of an imprimitive divisor of $P$ is always, except for $n = 4$, greater than $n$\Sic{2x222}, and the index of an intransitive divisor is greater than or equal to $n$, and equal to $n$ only when the divisor leaves one digit fixed and permutes the other $n - 1$ digits in every possible way.}

Suppose $Q$ is an imprimitive divisor of $P$ of index $j$, and there are $r$ systems of imprimitivity of $s$ digits each, so that $n = rs$. We get a number that the order of the group $Q$ certainly cannot exceed by counting all permutations within each of the $r$ systems and then all permutations of the systems as well. Thus the order of $Q$ is less than or equal to the product $[\Pi(s)]^r\,\Pi(r)$, where for every integer $n$ we put
\[\Pi(n) = 1\cdot 2\cdot 3\dots n,\]
\NFolio{2}{144}and consequently
\Weq{}{1}{j \geqq \frac{\Pi(n)}{[\Pi(s)]^r\,\Pi(r)}.}

It is easy to see that this number is greater than $n$ when neither of the factors $r, s$ equals 1. We can see this by writing the quotient as
\[\frac{\Pi(n)}{[\Pi(s)]^r\,\Pi(r)} = \frac{(r+1)(r+2)\dots n}{(2\cdot 3\dots s)^r} =\]
\[\Tight \frac{n}{2}\cdot\left(\frac{r+1}{2}\cdot\frac{r+2}{2}\dots\frac{2r-1}{2}\right)\left(\frac{2r}{3}\cdot\frac{2r+1}{3}\dots\frac{3r-1}{3}\right)\dots\]
\[\Tight \left(\frac{(s-1)r}{s}\cdot\frac{(s-1)r+1}{s}\dots\frac{n-1}{s}\right).\]
For it follows that
\Weq{}{2}{j > \frac{n}{2}\left(\frac{r+1}{2}\right)^{r-1}\left(\frac{2r}{3}\right)^r \dots \left(\frac{(s-1)r}{s}\right)^r.}

The factors $\dfrac{r+1}{2},\Br  \dfrac{2r}{3},\Br  \dots \dfrac{(s-1)r}{s}$ are all greater than or equal to 1, for
\[\frac{(h-1)r}{h} - 1 = \frac{(h-1)(r-1)-1}{h},\]
which is always positive, and the first factor
\[\left(\frac{r+1}{2}\right)^{r-1}\]
is greater than 2 when $r > 2$. But if $r = 2$, then the product of the two factors is
\[\left(\frac{r+1}{2}\right)^{r-1}\left(\frac{2r}{3}\right)^r = \frac{3}{2}\left(\frac{4}{3}\right)^2 = \frac{8}{3} > 2,\]
and consequently $j > n$ in every case except $r = s = 2$\Sic{2x223}.

If, secondly, the group $Q$ is intransitive, and the system of $n$ digits splits into two systems of $a$ and $b$ digits, so that $Q$ interchanges the digits of these two systems only within each system, and $n = a + b$, then all the permutations of $Q$ lie in the group consisting of all permutations of the $a$ and of the $b$ digits; that is, the order of $Q$ is less than or equal to $\Pi(a)\Pi(b)$, and consequently the index $j$ of $Q$ satisfies
\Weq{e-2-36-3}{3}{j \geqq \frac{\Pi(n)}{\Pi(a)\,\Pi(b)} = \frac{n}{1}\,\frac{n-1}{2}\dots\frac{b+1}{a}.}

\NFolio{2}{145}If, as we are free to do, we assume that $b \geqq a$, then the expression on the right of this inequality is greater than $n$ except when $b = n - 1, a = 1$, the only case in which it equals $n$. In this special case it is possible to have $j = n$, but only if $Q$ permutes the $n - 1$ elements in every possible way, as stated in Theorem I.

The expressions \Go{\Here-e-2-36-3}{(3)} for the lower bound on $j$ are nothing but the binomial coefficients $B_a^{(n)}$, whose form shows at once that up to the middle, that is, as long as $2a \leqq n$, they form an \emph{increasing sequence} of numbers.

For later use we will draw the following conclusion:

$\alpha$) \emph{If $a = 1$, so that the group $Q$ leaves one digit unchanged, its order is a divisor of $\Pi(n-1)$; but if $a > 1$, the order of $Q$ is $\leqq \Pi(n-2)\,\Pi(2)$.}

The next theorem we will prove is this:

II. \emph{Apart from the alternating group there is no transitive and primitive divisor $Q$ of $P$ whose index is $\leqq n$, except in the two cases $n = 4, n = 6$.}

In the proof we use the theorems (\Go{\Here-s-1-153}{\S~153}, 9, 10 of Vol. I) that a transitive and primitive divisor of $P$ that does not contain the whole alternating group, and so is identical with neither the alternating group nor the symmetric group itself, can contain neither a transposition nor a cyclic permutation on just three digits.

So let $P$ be the symmetric permutation group on the $n$ digits $0, 1, 2 \dots n - 1$, and let $Q$ be a primitive and transitive divisor of $P$ of index $j$ that does not contain the alternating group. Let $P$ further be decomposed into cosets:
\Weq{}{4}{P = Q + Q\pi_1 + Q\pi_2 + \dots + Q\pi_{j-1}.}

We consider the system of transpositions
\Weq{e-2-36-5}{5}{(0, 1), (0, 2), \dots (0, n-1),}
none of which can occur in $Q$. Now if $j < n$, at least two of these permutations, say $(0,1), (0,2)$, must occur in the same
\NFolio{2}{146}coset, say $Q\pi_1$, and consequently there are two permutations $\varkappa_1, \varkappa_2$ in $Q$ satisfying the condition
\[\varkappa_1 \pi_1 = (0, 1), \quad \varkappa_2 \pi_1 = (0, 2).\]
So
\[\varkappa_1 \pi_1 \pi_1^{-1} \varkappa_2^{-1} = \varkappa_1 \varkappa_2^{-1} = (0,1)(0,2) = (0,1,2)\]
is contained in $Q$. But this contradicts our assumption that $Q$ is to contain no three-cycle. Thus $j$ cannot be $< n$. But if $j = n$, so that the order of $Q$ equals $\Pi(n-1)$, then the $n-1$ permutations \Go{\Here-e-2-36-5}{(5)} must occur in $n-1$ distinct cosets, and $P$ can be written as follows:
\Weq{}{6}{P = Q + Q(0,1) + Q(0,2) + \cdots + Q(0, n-1).}

Take any other transposition, say $(2,3)$. It cannot occur in $Q$, or in $Q(0,2)$ or $Q(0,3)$, since otherwise $(2,3)(0,2) = (0,2,3)$ or $(2,3)(0,3) = (0,3,2)$ would occur in $Q$. We can therefore assume, without loss of generality, that $(2,3)$ occurs in $Q(0,1)$, and from this it follows:

$\beta$) \emph{The group $Q$ contains the double transposition}
\Weq{}{7}{(0,1)(2,3).}

The group $Q$ has a divisor $Q_0$ consisting of all the permutations that leave the digit 0 in its place. Since $Q$ is transitive, if $\varkappa_1,\Br  \varkappa_2,\Br  \ldots,\Br  \varkappa_{n-1}$ are elements of $Q$ that take 0 to 1, to 2, \ldots, to $n-1$, we have
\Weq{e-2-36-8}{8}{Q = Q_0 + Q_0 \varkappa_1 + \cdots + Q_0 \varkappa_{n-1},}
and since $Q$ is of order $\Pi(n-1)$, it follows that $Q_0$ has order
\Weq{e-2-36-9}{9}{g = \frac{\Pi(n-1)}{n}.}
Since $g$ is an integer, so that $\Pi(n-1)$ must be divisible by $n$, our first conclusion is that the case $j = n$ can never arise when $n$ is a prime, and for this case our Theorem II is therefore proved.

In general, however, we can conclude:

$\gamma$) \emph{If $n$ is not $= 4$, then the $n-1$ digits $1, 2, \ldots, n-1$ are still transitively connected by $Q_0$.}

\NFolio{2}{147}For if $Q_0$ were intransitive on these $n-1$ digits, then by $\alpha$) we would have to have
\[\begin{aligned}
&\text{either } \Pi(n-2) \text{ divisible by } g,\\
&\text{or } \Pi(n-3)\,\Pi(2) \geqq g,
\end{aligned}\]
and hence by \Go{\Here-e-2-36-9}{(9)}
\[\begin{aligned}
&\text{either } \frac{n}{n-1} \text{ an integer, hence } n \geqq 2(n-1)\\
&\text{or } n^2 - 5n + 2 \leqq 0.
\end{aligned}\]

The first is impossible when $n > 2$, the second when $n > 4$.

We set aside the case $n = 4$ and now consider the divisor $Q_{0,1}$ of $Q$ that leaves the two digits 0, 1 unchanged.

Since $Q_0$, viewed as a permutation group on the $n-1$ digits, is transitive\Sic{2x224}, the order $g_1$ of $Q_{0,1}$, as we see by applying the decomposition \Go{\Here-e-2-36-8}{(8)} once again, is $g : n-1$, and hence
\Weq{e-2-36-10}{10}{g_1 = \frac{\Pi(n-1)}{n(n-1)} = \frac{\Pi(n-2)}{n}.}

From this we conclude, much as before:

$\delta$) \emph{If $n$ is not $= 6$, then the $n-2$ digits $2, 3, \ldots, n-1$ are transitively connected by $Q_{0,1}$.}

For if they were not, then by $\alpha$) we would have to have
\[\begin{aligned}
&\text{either } \Pi(n-3) \text{ divisible by } g_1,\\
&\text{or } \Pi(n-4)\,\Pi(2) \geqq g_1,
\end{aligned}\]
and hence by \Go{\Here-e-2-36-10}{(10)}
\[\begin{aligned}
&\text{either } \frac{n}{n-2} \text{ an integer, hence } n \geqq 2n - 4,\\
&\text{or } n^2 - 7n + 6 \leqq 0.
\end{aligned}\]

The first is not possible when $n > 4$, the second when $n > 6$.

Now if $n > 6$, we also have the following:

$\varepsilon$) \emph{The group $Q_{0,1,2}$, which leaves the three digits 0, 1, 2 unchanged, has order}
\[g_2 = \frac{g_1}{n-2} = \frac{\Pi(n-3)}{n},\]
\emph{and it is not possible for a fourth digit 3 to be left unchanged by the whole group $Q_{0,1,2}$.}

\NFolio{2}{148}The order $g_2$ follows in just the same way as that of $Q_0$ and $Q_{0,1}$. But if a fourth digit 3 were left unchanged by the whole group $Q_{0,1,2}$, then $g_2$ would be a divisor of the order of the symmetric group on $n-4$ digits, and hence a divisor of $\Pi(n-4)$. Thus
\[\frac{n\,\Pi(n-4)}{\Pi(n-3)} = \frac{n}{n-3}\]
would have to be an integer, so $n \geqq 2n - 6$ or $n \leqq 6$.

From $\varepsilon$) we conclude that there is a permutation $\varkappa$ in $Q$ that takes $0, 1, 2, 3$ to $0, 1, 2, 4$, where 4 is a digit different from 3. By $\beta$), then, $Q$ also contains the permutation
\[\varkappa^{-1}(0,1)(2,3)\varkappa = (0,1)(2,4),\]
and consequently also
\[(0,1)(2,3)(0,1)(2,4) = (2,3,4),\]
a three-cycle, which contradicts the assumption. This completes the proof of Theorem II.

That the cases $n = 4$ and $n = 6$ really are exceptions follows from Vol. I, \Go{\Here-s-1-160}{\S~160} and \Go{\Here-s-1-182}{\S~182}, where we saw \emph{that the symmetric permutation group on four digits has a transitive divisor of index 3 and the one on six digits a transitive divisor of index 6.}

\UnitStart{c-2-6}{2}{Chapter 6. Groups of linear substitutions.}{Volume II, Chapter 6}
\NextFolio{2}{149}\BookHead{Second Book.}{Linear groups.}
\NextFolio{2}{151}\ChapterHead{Sixth Chapter.}{Groups of \Example{92}linear substitutions.}
\WSec{2}{37}{Linear substitutions and their composition.}{Linear substitutions and their composition.}
One of the most effective means of constructing groups, and one that also leads to many applications, is the use of linear substitutions and their composition. We have already met such linear substitutions more than once and have considered them, for example, in the second chapter of Vol. I in connection with the multiplication law for determinants, and then in the eleventh chapter in connection with equivalent numbers.

By a \emph{linear substitution} in $n$ variables we mean a system of equations that expresses a system of $n$ variables $y_1, y_2, \dots y_n$ linearly in terms of another system $x_1, x_2, \dots x_n$. According to the number of variables, we distinguish \emph{unary, binary, ternary, quaternary} substitutions, and in general we will call the number of variables the \emph{dimension} of the substitution. For now we restrict ourselves to \emph{homogeneous substitutions}, so that, if the coefficients are denoted by $a_i^{(\varkappa)}$, the substitution is represented by the system of equations
\Weq{e-2-37-1}{1}{y_\varkappa = \sum\limits_{1,\,n}^{i} a_i^{(\varkappa)} x_i \qquad \varkappa = 1, 2, \dots n.}
Often the variables themselves are not at issue, so that such a substitution is fully specified by its coefficients $a_i^{(\varkappa)}$. Sometimes, to denote
\NFolio{2}{152}a substitution, we also use a single letter, say $A$, and then write
\Weq{e-2-37-2}{2}{A = \begin{pmatrix} a_1^{(1)}, & a_2^{(1)}, & \dots & a_n^{(1)} \\ a_1^{(2)}, & a_2^{(2)}, & \dots & a_n^{(2)} \\ \multicolumn{4}{c}{\cdots\cdots\cdots\cdots} \\ a_1^{(n)}, & a_2^{(n)}, & \dots & a_n^{(n)} \end{pmatrix}.}

We will also write $A = (a_i^{(\varkappa)})$ for short and denote the determinant of the coefficients of the substitution by $|A|$. We always assume that this determinant is nonzero. We also write the system of equations \Go{\Here-e-2-37-1}{(1)} symbolically as
\Weq{}{3}{(y_1, y_2, \dots y_n) = A (x_1, x_2, \dots x_n),}
or more briefly still as
\Weq{e-2-37-4}{4}{(y) = A (x).}

The substitution
\Weq{}{5}{y_1 = x_1, \quad y_2 = x_2, \quad \dots \quad y_n = x_n}
or
\Weq{}{6}{J = \begin{pmatrix} 1, & 0, & \dots & 0 \\ 0, & 1, & \dots & 0 \\ \multicolumn{3}{c}{\cdots\cdots\cdots} \\ 0, & 0, & \dots & 1 \end{pmatrix}}
is called the \emph{identity substitution}. A substitution of the form
\Weq{e-2-37-7}{7}{y_1 = \mu_1 x_1, \quad y_2 = \mu_2 x_2, \quad \dots, \quad y_n = \mu_n x_n}
or
\Weq{}{8}{M = \begin{pmatrix} \mu_1, & 0, & \dots & 0 \\ 0, & \mu_2, & \dots & 0 \\ \multicolumn{3}{c}{\cdots\cdots\cdots} \\ 0, & 0, & \dots & \mu_n \end{pmatrix}}
is to be called a \emph{multiplicative substitution}, or a \emph{multiplication} for short, and the elements $\mu_1, \mu_2, \dots, \mu_n$ the \emph{multipliers}, a term justified by equations \Go{\Here-e-2-37-7}{(7)}.

Suppose we have a second linear substitution of dimension $n$ that introduces a new system of variables $z$:
\Weq{e-2-37-9}{9}{z_i = \sum\limits_{1,\,n}^{h} b_h^{(i)} y_h, \quad (z) = B (y),}
and substitute the values of $y$ from \Go{\Here-e-2-37-1}{(1)}. We then get $z$
\NFolio{2}{153}expressed in terms of $x$ by a new linear substitution $E$, which we can write as
\Weq{e-2-37-10}{10}{z = E (x) = B A (x),}
and the substitution $E = BA$ is said to be \emph{compounded} or \emph{composed} of $B$ and $A$. But we must distinguish between $AB$ and $BA$. Two substitutions $A, B$ with the special property that $AB = BA$ are said to \emph{commute} with one another, or to be \emph{commutative}. We get the coefficients of the substitution $E$ by putting the expressions \Go{\Here-e-2-37-1}{(1)} into \Go{\Here-e-2-37-9}{(9)}:
\Weq{e-2-37-11}{11}{\begin{gathered} z_k = \sum\limits^{h} e_h^{(k)} x_h, \\ e_h^{(k)} = \sum\limits_{1,\,n}^{i} b_i^{(k)} a_h^{(i)}. \end{gathered}}

These formulas are just the ones we used in \Go{\Here-s-1-27}{\S~27} of Vol. I\footnote{The notation there, though, was a little different, for a reason that is easy to see.}, so we can state the law of composition of substitutions expressed in \Go{\Here-e-2-37-11}{(11)} as follows:

1. \emph{To form the substitution $BA$ composed of two substitutions $B, A$, we proceed just as if we were to multiply the two determinants $|B|, |A|$ by the rule for multiplication. To form the elements of a row, we multiply the elements of a row of the first component by the corresponding elements of the columns of the second component, and then add. To put it briefly, we sum by rows in the first component and by columns in the second.}

From this rule we draw the consequence:

2. \emph{The determinant of a composite substitution is equal to the product of the determinants of its components.}

\NFolio{2}{154}To compose three substitutions of the same dimension, $C$, $B$, $A$, we must put the expressions \Go{\Here-e-2-37-10}{(10)} for $z$ into a new linear substitution
\Weq{e-2-37-12}{12}{(u) = C(z)}
and express the variables $u$ in terms of $x$:
\Weq{}{13}{(u) = CBA(x).}

Since it obviously makes no difference whether we put the expressions \Go{\Here-e-2-37-10}{(10)} into \Go{\Here-e-2-37-12}{(12)} or first express $z$ in terms of $y$ by \Go{\Here-e-2-37-9}{(9)} and then $y$ in terms of $x$ by \Go{\Here-e-2-37-4}{(4)}, the \emph{associative law} holds for this composition:
\Weq{}{14}{C(BA) = (CB)A = CBA.}
This is also easy to confirm by calculation if we use \Go{\Here-e-2-37-11}{(11)} to form the elements of $C(BA)$ and $(CB)A$. For both we find the expression:
\[\sum\limits^{i} \sum\limits^{h} c_i^{(k)}\, b_h^{(i)}\, a_l^{(h)}.\]

So we state the theorem:

3. \emph{In composing linear substitutions, the associative law holds, but the commutative law does not always hold.}

A multiplication in which all the multipliers are equal, that is,
\[N = \begin{pmatrix} \nu, & 0, & \ldots & 0 \\ 0, & \nu, & \ldots & 0 \\ \cdot & \cdot & \cdot & \cdot \\ 0, & 0, & \ldots & \nu \end{pmatrix},\]
is to be called a \emph{similarity substitution}, and two substitutions that can be derived from one another by composition with a similarity substitution, as $A$ and $AN$ or $A$ and $NA$ can, are called \emph{similar substitutions}. The law of composition gives the following theorems at once:

4. \emph{A similarity substitution commutes with every substitution $A$ of the same dimension; two similarity substitutions composed with one another give another similarity substitution, and two substitutions similar to a third are similar to one another as well.}

\NFolio{2}{155}Just as easily we get:

5. \emph{Composition with the identity substitution $J$ does not change any substitution.}

Thus the substitution $J$ is taken as the \emph{identity} for composition and can be omitted wherever it occurs in composition with other substitutions.

We have, further, the theorem:

6. \emph{For every substitution $A$ there is one and only one inverse substitution $A^{-1}$ for which the condition}
\Weq{}{15}{AA^{-1} = A^{-1}A = J}
\emph{holds.}

This last theorem follows from the basic formulas of determinant theory if we determine the elements $\alpha_h^{(k)}$ of $A^{-1}$ from the linear equations
\Weq{}{16}{\begin{aligned} \sum\limits^{i} a_i^{(h)}\alpha_k^{(i)} &{}= 0, & h \gtrless k\\ &{}= 1, & h = k, \end{aligned}}
from which, if we denote the subdeterminants of $|A|$ by $A_h^{(k)}$, we get
\Weq{}{17}{|A|\,\alpha_h^{(k)} = A_k^{(h)},}
and which imply the other system
\Weq{}{18}{\begin{aligned} \sum\limits^{i} \alpha_i^{(h)} a_k^{(i)} &{}= 0, & h \gtrless k\\ &{}= 1, & h = k. \end{aligned}}
The inverse substitution to $A$ is nothing other than the solution of the system of equations \Go{\Here-e-2-37-1}{(1)} of the direct substitution $A$, so that from $(y) = A(x)$ it follows that
\Weq{}{19}{(x) = A^{-1}(y).}

For the composition of inverse substitutions, the equation $ABB^{-1}A^{-1} = J$ gives the theorem:
\Weq{}{20}{(AB)^{-1} = B^{-1}A^{-1}.}

If $A$, $B$, $C$ are three substitutions, composition with $A^{-1}$ shows from either of the equations
\[AB = AC, \quad BA = CA\]
that we must have $B = C$. Thus the composition of substitutions has the characteristic properties of a group, and so the collection of all substitutions
\NFolio{2}{156}of a given dimension is an (infinite) \emph{group} (\Go{\Here-s-2-1}{\S~1}). If we pick out from this collection any set so closed that composing any two of its elements gives an element of the same set, then this set likewise forms a \emph{group}, which may be finite or infinite.

If $L$ denotes a fixed substitution, then from every substitution $A$ of the same dimension we can derive a substitution
\Weq{e-2-37-21}{21}{A' = L^{-1}AL,}
which is called the \emph{transform of $A$ by $L$}.

If we put
\Weq{}{22}{(x) = L(x'), \quad (y) = L(y'),}
then \Go{\Here-e-2-37-4}{(4)} gives
\Weq{}{23}{(y') = A'(x'),}
so that passing to the transformed substitution amounts to transforming both systems of variables at once by $L^{-1}$.

If
\[A' = L^{-1}AL, \quad B' = L^{-1}BL,\]
then by the laws of composition
\[A'B' = L^{-1}ABL,\]
and from this we have the theorem:

7. \emph{As $A$ runs through the substitutions of a group, the transform $L^{-1}AL$, with $L$ fixed, runs through the substitutions of an isomorphic group.}

We must not confuse inverse substitutions with \emph{transposed substitutions}.

For from every substitution $A$ we get another, definite substitution, called the transposed substitution of $A$, which for the moment we will denote by $A_1$, if in $A$ we turn the rows into columns and vice versa, that is, if in \Go{\Here-e-2-37-2}{(2)} we interchange the upper and lower indices of the $a$.

If in the sum \Go{\Here-e-2-37-11}{(11)}, $\sum\limits^{i} b_i^{(k)} a_h^{(i)}$, we interchange the lower and upper indices and at the same time interchange $a$ and $b$, we get an expression that by \Go{\Here-e-2-37-11}{(11)} equals $e_k^{(h)}$.

\NFolio{2}{157}This observation gives us the rule for composing transposed substitutions, expressed in the following theorem:

8. \emph{If $A_1$, $B_1$ are the transposes of $A$, $B$, then $A_1 B_1$ is the transpose of $BA$. In symbols:}
\Weq{}{24}{(BA)_1 = A_1 B_1.}

If we multiply the substitution formulas \Go{\Here-e-2-37-1}{(1)} by an indeterminate factor $\eta_k$ and then sum over $k$, it follows that
\Weq{}{25}{\sum y_k \eta_k = \sum\limits^{i} \sum\limits^{k} x_i\, a_i^{(k)}\, \eta_k,}
or, if we set
\Weq{e-2-37-26}{26}{\sum\limits^{k} a_i^{(k)} \eta_k = \xi_i,}
that
\Weq{}{27}{\sum y_k \eta_k = \sum x_i \xi_i.}

So if we represent the substitutions \Go{\Here-e-2-37-1}{(1)} by \Go{\Here-e-2-37-4}{(4)}, the formulas \Go{\Here-e-2-37-26}{(26)} express the substitution
\[(\xi) = A_1(\eta),\]
and we can state one more theorem:

9. \emph{If $A$, $A_1$ are substitutions of dimension $n$ that are transposes of one another, and if $x$, $y$, $\xi$, $\eta$ are four systems of variables related to one another by the substitutions}
\Weq{e-2-37-28}{28}{(y) = A(x), \quad (\xi) = A_1(\eta),}
\emph{then the identity}
\Weq{}{29}{y_1\eta_1 + y_2\eta_2 + \cdots y_n\eta_n = x_1\xi_1 + x_2\xi_2 + \cdots x_n\xi_n.}
\emph{holds.}

If two sequences of variables
\[\begin{gathered} x_1, x_2, \ldots x_n \\ \xi_1, \xi_2, \ldots \xi_n \end{gathered}\]
are transformed simultaneously by the substitutions \Go{\Here-e-2-37-28}{(28)} into two new sequences
\[\begin{gathered} y_1, y_2, \ldots y_n \\ \eta_1, \eta_2, \ldots \eta_n, \end{gathered}\]
then the two sequences of variables are said to be \emph{contragredient} to one another, and formulas \Go{\Here-e-2-37-28}{(28)} represent two mutually \emph{contragredient transformations}.

\NextFolio{2}{158}\WSec{2}{38}{Substitution of the ratios.}{Substitution of the ratios.}
We have already seen above that two substitutions of the same dimension that are similar to a third are similar to one another. We can therefore bring all mutually similar substitutions of the $n^{\text{th}}$ dimension together in a class, and every substitution can be placed in one and only one such class. The individual substitutions in a class are called its \emph{representatives}, and each class is completely determined by any one of its representatives.

If $A$ is similar to $A'$ and $B$ is similar to $B'$, then $AB$ is also similar to $A'B'$.

If, then, we denote by $\mathfrak{A}, \mathfrak{B}$ the classes to which $A, A'$ and $B, B'$ belong, we always arrive at the same class, whichever representatives of $\mathfrak{A}$ and $\mathfrak{B}$ we compose. We therefore say that this class, represented by $AB$ or $A'B'$, is composed of $\mathfrak{A}$ and $\mathfrak{B}$, and denote it by $\mathfrak{A}\mathfrak{B}$. The same rules apply to this composition as to the composition of the substitutions themselves, so the classes as a whole also form a group.

This way of viewing substitutions and their composition is convenient whenever, as in projective geometry, for example, only the ratios of the variables matter. We therefore call the classes of substitutions \emph{substitutions of the ratios.}

But we shall denote these substitutions of the ratios in the same way as the other substitutions, namely, each class by a representative. This is not likely to cause any misunderstanding. The representative can be chosen on quite different grounds.

It is often convenient to choose it so that the determinant is $= 1$. For a substitution of the $n^{\text{th}}$ dimension, however, this determines the multiplicative substitution $(\mu)$ only up to an $n^{\text{th}}$ root of unity. If the representatives are chosen in this way, the property is preserved under composition, so these representatives of the classes also form a substitution group in their own right.

\NFolio{2}{159}Among binary substitutions, the substitution $A$:
\[(y_1, y_2) = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} (x_1, x_2),\]
when viewed as a substitution of the ratios, is equivalent to the \emph{linear fractional substitution}:
\[\eta = \frac{a\,\xi + b}{c\,\xi + d},\]
if we set $\xi = x_1 : x_2$ and $\eta = y_1 : y_2$; if a second substitution $A'$:
\[(z_1, z_2) = \begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix} (y_1, y_2),\]
or
\[\zeta = \frac{a'\eta + b'}{c'\eta + d'},\]
follows, then the composite substitution
\[A'' = A'A,\]
which expresses $\zeta$ in terms of $\xi$:
\[\zeta = \frac{a''\xi + b''}{c''\xi + d''},\]
is given by the rules of composition in the form
\[\begin{pmatrix} a'', & b'' \\ c'', & d'' \end{pmatrix} = \begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix} \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} = \begin{pmatrix} a'a + b'c, & a'b + b'd \\ c'a + d'c, & c'b + d'd \end{pmatrix}.\]

If such a substitution is multiplicative, so that it has the form
\[\begin{pmatrix} a, & 0 \\ 0, & d \end{pmatrix},\]
we shall also call the ratio $a : d$ the \emph{multiplier}.

\WSec{2}{39}{Permutations as linear substitutions.}{Permutations as linear substitutions.}
The importance to algebra of linear substitutions, and particularly of the \emph{finite} groups formed from them, comes from the fact that permutation groups on $n$ elements can be viewed as special cases of such substitution groups.

\NFolio{2}{160}For if we denote by $x_1, x_2, \dots, x_n$ a system of $n$ variables and by $\alpha_1, \alpha_2, \dots \alpha_n$ any arrangement of the $n$ digits $1, 2, \dots n$, then the equations
\Weq{}{1}{x_1 = x'_{\alpha_1}, \quad x_2 = x'_{\alpha_2}, \quad \dots \quad x_n = x'_{\alpha_n}}
define a linear substitution of the $n^{\text{th}}$ dimension:
\Weq{}{2}{A = 
, \quad (x) = A(x'),}
in which just one coefficient in each row and in each column is nonzero, and that one has the value 1.

The determinant $|A|$ of the substitution is therefore $= \pm 1$. But if, after carrying out the substitution, we put $x_i$ in place of $x'_i$ again, the result is nothing but the permutation
\[%
\]
of the indices of $x$.

If $B$ is a second substitution formed in the same way,
\Weq{}{3}{(x') = B(x''),}
or in full:
\Weq{}{4}{x'_1 = x''_{\beta_1}, \quad x'_2 = x''_{\beta_2}, \quad \dots, \quad x'_n = x''_{\beta_n},}
composition according to the rules of \Go{\Here-s-2-37}{\S~37} gives:
\Weq{}{5}{x_1 = x''_{\beta_{\alpha_1}}, \quad x_2 = x''_{\beta_{\alpha_2}}, \quad \dots \quad x_n = x''_{\beta_{\alpha_n}},}
which we write for short as
\Weq{}{6}{(x) = AB(x'').}

But by Vol. I, \Go{\Here-s-1-148}{\S~148}, we have (by the composition of permutations):
\Weq{}{7}{%
.}

So if we view the substitutions $A, B$ as permutations of the indices, the substitution $AB$ is equivalent to the composite permutation $AB$.

The permutation groups on $n$ digits are thus nothing but a special case of \emph{finite groups} of linear substitutions of the $n^{\text{th}}$ dimension.

Permutations of the first kind correspond to substitutions with determinant $+1$, and permutations of the second kind to substitutions with determinant $-1$.

\NFolio{2}{161}This follows simply from the fact that a transposition, for example $(1, 2)$, corresponds to the substitution
\[%
,\]
whose determinant is $-1$, and that all permutations of the first kind can be composed from an even number of transpositions, and all permutations of the second kind from an odd number.

\WSec{2}{40}{The invariants of finite groups of linear substitutions.}{The invariants of finite groups of linear substitutions.}
We now confine ourselves to \emph{finite groups} of homogeneous linear substitutions. The example of permutation groups shows that such groups exist. We shall meet others later.

We denote such a group by $S$ and its substitutions by $A, B, C, \dots$. If in any function of the variables $x_1, x_2, \dots, x_n$ the variables $(x)$ are replaced by $A(x)$, we say that \emph{the substitution $A$ is applied to the variables $(x)$}. We begin by defining the following notion:

1. \emph{A form $\Phi(x_1, x_2, \dots, x_n)$ in $n$ variables is called an invariant or invariant form of the group $S$ if it remains unchanged when all the substitutions $A, B, C, \dots$ of the group $S$ are applied to the variables $(x)$.}

Here, as before (Vol. I, \Go{\Here-s-1-15}{\S~15}), a form is understood to mean an integral homogeneous function of the variables $x$.

We can also express this definition by the formulas:
\Weq{}{1}{\Phi[A(x)] = \Phi[B(x)] = \Phi[C(x)] \dots.}

It is easy to see that for every finite group $S$ there are as many invariant forms as we please. We need only
\NFolio{2}{162}take an arbitrary form $\varphi(x)$ in the $n$ variables $x$, form the functions
\Weq{e-2-40-2}{2}{\varphi[A(x)],\ \varphi[B(x)],\ \varphi[C(x)],\ \ldots}
for all the substitutions of the group, and take any symmetric function of the forms \Go{\Here-e-2-40-2}{(2)} for $\Phi$.

For if we apply a substitution of the group $S$ to $(x)$, the collection of functions \Go{\Here-e-2-40-2}{(2)} does not change; only their order changes.

We can give the notion of an invariant a still wider meaning, as follows:

2. \emph{A form $\mathit\Psi(x_1,x_2,\ldots,x_n)$ is also called an invariant of the group $S$ if it acquires constant factors when the substitutions $A,B,C \ldots$ of the group $S$ are applied to the variables $(x)$.}

This property is expressed by the formulas:
\Weq{e-2-40-3}{3}{\mathit\Psi[A(x)]=\alpha\,\mathit\Psi(x),\ \mathit\Psi[B(x)]=\beta\,\mathit\Psi(x),\ \mathit\Psi[C(x)]=\gamma\,\mathit\Psi(x)\ldots,}
where the coefficients $\alpha,\beta,\gamma\ldots$ are independent of the $x$.

When a distinction is needed, we shall call the forms defined in 1 the \emph{absolute invariants}, and those in 2 the \emph{relative invariants} of the group $S$.

From formulas \Go{\Here-e-2-40-3}{(3)} we get:
\Weq{}{4}{\mathit\Psi[AB(x)] = \alpha\beta\,\mathit\Psi(x),}
and it follows that the factors $\alpha,\beta,\gamma,\ldots$, taken together, must form a group under composition by multiplication.

This (commutative) group and the group $S$ are in general multiply isomorphic, since different substitutions from $S$ can lead to the same factor $\alpha$.

If $\mu$ is the order of the group $S$, then the order of each element $A, B \ldots$ of $S$ is a divisor of $\mu$, and consequently $A^\mu = B^\mu \cdots$ is equal to the identity substitution.

It follows that the factors $\alpha,\beta,\gamma\ldots$ are \emph{$\mu^{\text{th}}$ roots of unity}.

If $e$ is the least positive number satisfying the condition
\Weq{}{5}{\alpha^e = \beta^e = \gamma^e = \cdots = 1,}
then $\alpha, \beta, \gamma, \ldots$ are also $e^{\text{th}}$ roots of
\NFolio{2}{163}unity, and we shall call $e$ the \emph{index of the invariant} $\mathit\Psi(x)$. If $\varepsilon$ is a primitive $e^{\text{th}}$ root of unity, we can set
\[\alpha=\varepsilon^a,\quad \beta=\varepsilon^b,\quad \gamma=\varepsilon^c \ldots,\]
and the exponents $a,b,c\ldots$ can have no common divisor with $e$. It follows that we can choose the integers $x,y,z,\ldots$ so that
\[ax+by+cz+\cdots \equiv 1 \pmod{e}\]
(Vol. I, \Go{\Here-s-1-118}{\S~118}). Now since the factors form a group, the number
\[\alpha^x\,\beta^y\,\gamma^z \cdots = \varepsilon\]
also occurs among the factors $\alpha,\beta,\gamma,\ldots$, so the factors $\alpha,\beta,\gamma\ldots$ taken together must coincide with the powers of $\varepsilon$:
\[1,\ \varepsilon,\ \varepsilon^2,\ \ldots\ \varepsilon^{e-1}.\]

If we look in $S$ for all the substitutions $A$ that satisfy the condition
\Weq{e-2-40-4-2}{4}{\mathit\Psi[A(x)] = \mathit\Psi(x),}
which the identity substitution certainly does, we get a new group $T$, which is a divisor of $S$. If $E$ then denotes a substitution from $S$ satisfying the condition
\Weq{}{5}{\mathit\Psi[E(x)] = \varepsilon\,\mathit\Psi(x),}
all substitutions $AE$ and $EA$ have the same property, and we get the decomposition of $S$ into the cosets:
\Weq{}{6}{S = T + TE + TE^2 + \cdots + TE^{e-1};}
the index of the divisor $T$ is therefore $=e$\Sic{2x225}. At the same time, since every substitution $E^{-1}AE$ satisfies condition \Go{\Here-e-2-40-4-2}{(4)}, we also get
\Weq{}{7}{E^{-1}TE = T,}
from which it follows that $T$ is a \emph{normal divisor} of $S$. We have thus proved the theorem:

3. \emph{If $\mathit\Psi(x)$ is an invariant of the group $S$ and has index $e$, then all the substitutions of $S$ that leave $\mathit\Psi(x)$ unchanged form a normal divisor $T$ of $S$ of index $e$.}

For the group $T$, $\mathit\Psi(x)$ is an absolute invariant. The invariants of index 1 are the absolute invariants of $S$. The group $T$ is called the \emph{group belonging to the invariant $\mathit\Psi(x)$}.

\NFolio{2}{164}If the group $S$ of order $\mu$ has an invariant of index $\mu$, then $T$ is the identity group and $S$ is a cyclic group consisting of the elements $1, E, E^2 \ldots E^{\mu-1}$.

If we take as our example the symmetric permutation group $P$ on $n$ elements $x_1,x_2,\ldots,x_n$, which, as we know from \Go{\Here-s-2-39}{\S~39}, is among the groups of linear substitutions, we have as absolute invariants the \emph{symmetric functions} of the $n$ variables $x$. The product of differences
\[\sqrt{\Delta} = (x_1-x_2)(x_1-x_3)\ldots(x_{n-1}-x_n)\]
is a relative invariant of index 2, to which the alternating group belongs. Since for every $n$ except 4\Sic{2x226} the group $P$ has no normal divisor other than the alternating group and is not cyclic either, there are no relative invariants of index higher than 2.

Here the absolute invariants, that is, the symmetric functions, can be expressed rationally in terms of a finite number of such forms, namely the symmetric fundamental functions, and the invariants of index 2 are products of $\sqrt{\Delta}$ with absolute invariants. We shall prove in what follows that analogous theorems hold in the general case as well.

We close here with the proof of a general theorem that is of great use in forming the invariants of a group $S$ in all applications.

In \Go{\Here-s-1-60}{\S~60} of Vol. I, given any form in the $n$ variables, $F(x_1,x_2,\ldots x_n) = F(x)$, we defined certain forms in the same variables, $C(x_1,x_2,\ldots x_n) = C(x)$, as covariants. They were characterized by the fact that if $F(x)$ is transformed by any linear substitution into a new form $F'(y)$, the form $C$ satisfies the condition
\[C'(y) = r^\lambda\,C(x),\]
where $C'$ depends on the coefficients of $F'$ in the same way as $C$ depends on the coefficients of $F$. Here $r$ denotes the determinant of the substitution and so is a constant. The coefficients of the form $F$ enter into $C$ only homogeneously. As an example of a covariant we give the Hessian determinant.

Now if $F(x)$ is an invariant of the group $S$, and the $y$ are likewise related to the $x$ by a substitution from $S$, then the coefficients of $F$ differ from the coefficients of $F'$ only by a common constant factor, so the same is true of the two forms $C$
\NFolio{2}{165}and $C'$. We conclude that $C$ too is among the invariants of the group $S$, and state this as a theorem:

4. \emph{If we form any covariants of an invariant form of the group $S$, we get new invariant forms of the group.}

\WSec{2}{41}{Hilbert's theorem.}{Hilbert’s theorem.}
The proof of the theorem that the system of invariants of a linear substitution group is finite rests on a very general theorem about systems of forms of any kind, which Hilbert discovered and applied with remarkable success in a variety of investigations into the finiteness of systems of invariants. We now turn to its derivation\footnote{Hilbert, ``Ueber die Theorie der algebraischen Formen''. Mathematische Annalen, vol. 36 (1890).}.

I. \emph{If $\mathfrak{S}$ denotes any system consisting of a finite or infinite number of forms in the $n$ variables $x_1,x_2,\ldots x_n$, then a finite number of forms $F_1,F_2,\ldots,F_\mu$ can be chosen from $\mathfrak{S}$ so that every form $F$ of $\mathfrak{S}$ can be represented by an expression}
\Weq{}{1}{F = A_1F_1 + A_2F_2 + \cdots + A_\mu F_\mu,}
\emph{where $A_1,A_2,\ldots A_\mu$ are forms in the variables $x_1,x_2,\ldots x_n$.}

The system of forms $\mathfrak{S}$ must be defined completely enough to settle, for each individual form in the variables $x$, whether it belongs to $\mathfrak{S}$ or not; apart from that, the definition is subject to no assumption.

If $\mathfrak{S}$ consists of only a finite number of forms, our theorem goes without saying, since in that case we can of course take all the forms of $\mathfrak{S}$ for $F_1,F_2,\ldots F_\mu$. The proof, then, need only deal with the case of an infinite system $\mathfrak{S}$.

To simplify the wording, we shall call the system of forms $F_1,F_2,\ldots F_\mu$ a \emph{basis of the system} $\mathfrak{S}$. The functions $A_1,A_2,\ldots A_\mu$ must be such that the
\NFolio{2}{166}$\mu$ products $A_1F_1, A_2F_2, \ldots, A_\mu F_\mu$ are all of the same degree, the degree of $F$. Of course, we do not in general require the converse, that all functions of the form $A_1F_1+A_2F_2+\cdots+A_\mu F_\mu$ with arbitrary $A_i$ belong to the system $\mathfrak S$\footnote{This is true only of special systems $\mathfrak S$ called modules.}.

The theorem we have to prove is evident when we are dealing with functions of a single variable $x_1$. For then all the forms of a system $\mathfrak S$ are powers of the variable $x_1$ with nonnegative exponents, multiplied by arbitrary constant coefficients. We need not consider functions that vanish identically. If we take for $F_1$ one of these functions of \emph{the lowest possible degree}, then every other function of $\mathfrak S$ can be represented as a product $A_1F_1$, where $A_1$ is likewise a power of $x_1$ with a nonnegative exponent and a constant coefficient.

To reach the general proof by complete induction, we first assume that theorem I has been proved for every system $\mathfrak S_0$ of forms in $n$ variables $x$, and consider first a system $\mathfrak S_r$ of forms $F$ that contain, besides the $x$, an $(n+1)^{\text{th}}$ variable $y$, but not to any power higher than the $r^{\text{th}}$, where $r$ is any positive integer. Each function $F$ can then be written in one and only one way in the form:
\Weq{e-2-41-2}{2}{F = y^r\varphi + \psi,}
where $y$ no longer occurs in $\varphi$ at all and occurs in $\psi$ at most to the $(r-1)^{\text{th}}$ power.

As $F$ runs through the system $\mathfrak S_r$, $\varphi$ runs through a certain system $\mathfrak S_0$, which by our assumption can be represented by a basis, let us say in the form:
\Weq{e-2-41-3}{3}{\varphi = a_1\varphi_1 + a_2\varphi_2 + \cdots + a_\mu\varphi_\mu.}

Now since $\varphi_1,\Br \varphi_2,\Br \ldots,\Br \varphi_\mu$ belong to the system $\mathfrak S_0$, there are functions $F_1, F_2,\ldots,F_\mu$ in $\mathfrak S_r$ such that
\Weq{e-2-41-4}{4}{F_1=y^r\varphi_1+\psi_1,\ F_2=y^r\varphi_2+\psi_2,\ \ldots,\ F_\mu=y^r\varphi_\mu+\psi_\mu,}
with $y$ occurring in $\psi_1,\psi_2,\ldots,\psi_\mu$ at most to the $(r-1)^{\text{th}}$ power.

\NFolio{2}{167}From \Go{\Here-e-2-41-2}{(2)}, \Go{\Here-e-2-41-3}{(3)}, and \Go{\Here-e-2-41-4}{(4)}, if we also set
\[\Psi = \psi - a_1\psi_1 - a_2\psi_2 \cdots - a_\mu\psi_\mu,\]
we get:
\Weq{e-2-41-5}{5}{F = a_1F_1+a_2F_2+\cdots+a_\mu F_\mu+\Psi,}
where $\Psi$ contains the variable $y$ at most to degree $r-1$. All functions $\Psi$ that satisfy condition \Go{\Here-e-2-41-5}{(5)} form a system $\mathfrak S_{r-1}$.

We now go on to assume that theorem I has been proved for the functions of every system $\mathfrak S_{r-1}$. We can then represent $\Psi$ by a basis in the form:
\Weq{e-2-41-6}{6}{\Psi = b_1\Psi_1+b_2\Psi_2+\cdots+b_\nu\Psi_\nu,}
where $\Psi_1,\Psi_2,\ldots,\Psi_\nu$ are particular functions of our system $\mathfrak S_{r-1}$. We can therefore choose the coefficients $a_{i,k}$ so that the functions
\Weq{}{7}{\begin{aligned}
F_1' &= a_{1,1}F_1+a_{2,1}F_2+\cdots+a_{\mu,1}F_\mu+\Psi_1\\
F_2' &= a_{1,2}F_1+a_{2,2}F_2+\cdots+a_{\mu,2}F_\mu+\Psi_2\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
F_\nu' &= a_{1,\nu}F_1+a_{2,\nu}F_2+\cdots+a_{\mu,\nu}F_\mu+\Psi_\nu
\end{aligned}}
belong to $\mathfrak S_r$.

If we multiply by $b_1,b_2,\ldots b_\nu$ and in the sum set, by \Go{\Here-e-2-41-5}{(5)} and \Go{\Here-e-2-41-6}{(6)},
\[\begin{aligned}
b_1\Psi_1+b_2\Psi_2+\cdots+b_\nu\Psi_\nu &= \Psi\\
&= F - a_1F_1-a_2F_2-\cdots-a_\mu F_\mu,
\end{aligned}\]
we get
\Weq{}{8}{\begin{aligned}
F &= b_1F_1'+b_2F_2'+\cdots+b_\nu F_\nu'\\
&\quad+A_1F_1+A_2F_2+\cdots+A_\mu F_\mu,
\end{aligned}}
where
\Weq{}{9}{\begin{aligned}
A_1 &= a_1 - a_{1,1}b_1 - \cdots - a_{1,\nu}b_\nu\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_\mu &= a_\mu - a_{\mu,1}b_1 - \cdots - a_{\mu,\nu}b_\nu.
\end{aligned}}

The forms $F_1',\Br \ldots\Br  F_\nu',\Br  F_1,\Br \ldots\Br  F_\mu$ belong to the system $\mathfrak S_r$ and form a basis of this system. Thus, on the assumption that theorem I holds for $\mathfrak S_0$, it has been proved for every system $\mathfrak S_r$.

Now let $\mathfrak S$ be any system of forms in $n+1$ variables. We pick out any form $F_0$ of degree $r$ from this system and substitute for the variables on which the system depends
\Weq{e-2-41-10}{10}{y,\ x_1+\lambda_1y,\ \ldots,\ x_n+\lambda_ny,}
\NFolio{2}{168}where $\lambda_1,\ldots\lambda_n$ are constants that we choose so that the coefficient of $y^r$ in $F_0$ does not vanish, that is, so that $F_0(1,\lambda_1,\ldots\lambda_n)$ is nonzero. The system $\mathfrak S$ then becomes a system of forms in the variables $y,x_1,\ldots x_n$, just as any form in the variables \Go{\Here-e-2-41-10}{(10)} becomes a form in these variables; conversely, any form that depends on these variables can also be represented as a form in the linear combinations \Go{\Here-e-2-41-10}{(10)}.

We now arrange any form $F$ of the system $\mathfrak S$ in powers of $y$ and then divide by $F_0$ with respect to $y$, giving, say,
\Weq{e-2-41-11}{11}{F = a_0F_0 + \Phi,}
with $a_0$ the quotient and $\Phi$ the remainder of the division. $a_0$ and $\Phi$ are \emph{integral functions} of the variables $x, y$, because the coefficient of the highest power of $y$ in the divisor $F_0$ is constant. The degree of $\Phi$ in $y$ does not exceed $r-1$. Now as $F$ runs through the system $\mathfrak S$, the collection of functions $\Phi$ defined by \Go{\Here-e-2-41-11}{(11)} forms a system $\mathfrak S_{r-1}$, which we take to have been shown already to be representable by a basis. We can therefore set:
\Weq{e-2-41-12}{12}{\Phi = A_1\Phi_1 + \cdots + A_\mu\Phi_\mu,}
with $\Phi_1,\ldots\Phi_\mu$ belonging to the system $\mathfrak S_{r-1}$, that is, so that we can find in the system $\mathfrak S$ the forms
\Weq{e-2-41-13}{13}{F_1 = a_1F_0+\Phi_1,\ \ldots,\ F_\mu = a_\mu F_0+\Phi_\mu.}
So if we set
\Weq{}{14}{A_0 = a_0 - a_1A_1 - \cdots - a_\mu A_\mu,}
it follows from \Go{\Here-e-2-41-11}{(11)}, \Go{\Here-e-2-41-12}{(12)}, and \Go{\Here-e-2-41-13}{(13)} that
\Weq{}{15}{F = A_0F_0+A_1F_1+\cdots+A_\mu F_\mu,}
which proves theorem I in general.

\WSec{2}{42}{Finiteness of the system of invariants of a finite group of linear substitutions.}{Finiteness of the system of invariants of a finite group of linear substitutions.}
The proof of theorem I given in the preceding section is in itself subject to no exceptions. But we lose nothing essential of its generality if we exclude, once and for all, forms that vanish identically. If
\NFolio{2}{169}in addition the system $\mathfrak{S}$ contains forms of the $0^{\text{th}}$ degree, that is, nonzero constants, then our theorem is self-evident, since we can take such a constant for $F_1$: if we set $A_1 = F : F_1$, we have $F = A_1F_1$. In this form, however, the theorem is empty. But if we exclude all constant forms from $\mathfrak{S}$, a system $\mathfrak{S}'$ remains that no longer contains any forms of the $0^{\text{th}}$ degree and for which our theorem holds as well. The basis $F_1, F_2, \ldots F_\mu$ then likewise contains no forms of the $0^{\text{th}}$ degree, so we can also state theorem I as follows:

II. \emph{All forms of positive degree in the system $\mathfrak{S}$ can be expressed in terms of a basis $F_1, F_2, \ldots F_\mu$, whose elements are of positive degree, in the form}:
\Weq{e-2-42-1}{1}{F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_\mu F_\mu.}
\emph{The degrees of $\Phi_1, \Phi_2, \ldots \Phi_\mu$ are then lower than the degree of} $F$.

The most important applications of this theorem are in investigating whether all the forms of a given system $\mathfrak{S}$ can be represented as \emph{integral rational functions of a finite number} of them. Such a system of forms is called \emph{finite} (not in the sense that it consists of only a finite number of forms). The following theorem holds:

III. \emph{If, for every form $F$ in $\mathfrak{S}$, the coefficients $\Phi_1, \Phi_2, \ldots \Phi_\mu$ in representation \Go{\Here-e-2-42-1}{(1)} of theorem II can be chosen so that they themselves belong to the system $\mathfrak{S}$ whenever they are not constant, then the system $\mathfrak{S}$ is finite}.

This follows at once from the fact that the degrees of the forms $\Phi_1, \Phi_2, \ldots \Phi_\mu$ are lower than the degree of $F$. So if we apply representation \Go{\Here-e-2-42-1}{(1)} to the nonconstant functions among the $\Phi$, we reach coefficients of still lower degree, and by repeating the process we must eventually reach constants.

We can now conclude, by a very simple argument that I owe to an oral communication from Hurwitz, that the system of invariants $\mathfrak{J}$ of a finite group of linear substitutions $S$ is finite.

\NFolio{2}{170}Let $F_1, F_2, \ldots, F_\mu$ be a basis of the system $\mathfrak{J}$ chosen as in II, and let $F$ be any other nonconstant invariant of $S$. We can then choose the forms $A_1, A_2, \ldots, A_\mu$ so that
\Weq{e-2-42-2}{2}{F = A_1F_1 + A_2F_2 + \cdots + A_\mu F_\mu.}
If we apply all the substitutions of the group $S$ to this identity, then by assumption $F, F_1, F_2, \ldots F_\mu$ remain unchanged, while $A_\varkappa$ goes over, say, into $A_\varkappa,\Br  A_\varkappa',\Br  A_\varkappa'' \ldots$. If we add the equations derived in this way from \Go{\Here-e-2-42-2}{(2)} and set, with $m$ denoting the order of the group $S$,
\Weq{}{3}{m\Phi_\varkappa = A_\varkappa + A_\varkappa' + A_\varkappa'' + \cdots,}
it follows that:
\Weq{e-2-42-4}{4}{F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_\mu F_\mu.}

But the functions $\Phi_1, \Phi_2, \ldots \Phi_\mu$ are invariants of $S$ by \Go{\Here-s-2-40}{\S~40}, and this proves, by III, that the system $\mathfrak{J}$ is finite.

The same argument can also be applied to relative invariants, as follows:

We denote by $F(x)$ the whole system of functions that satisfy the conditions of \Go{\Here-e-2-40-3}{\S~40, (3)}:
\[F[A(x)] = \alpha F(x), \quad F[B(x)] = \beta F(x) \ldots,\]
for fixed factors $\alpha, \beta, \ldots$, which, as we have seen, are roots of unity.

By Hilbert's theorem we can choose a particular system of such functions $F_1, F_2, \ldots, F_m$ so that we can set
\Weq{}{5}{F = A_1F_1 + A_2F_2 + \cdots + A_mF_m,}
where $A_1, A_2, \ldots, A_m$ are forms in the variables $(x)$. If we treat this formula as we treated formula \Go{\Here-e-2-42-2}{(2)}, applying the substitutions of the group $S$ to it and then adding, we get the counterpart of formula \Go{\Here-e-2-42-4}{(4)}:
\[F = \Phi_1F_1 + \Phi_2F_2 + \cdots + \Phi_mF_m,\]
where the coefficients $\Phi_1, \Phi_2, \ldots, \Phi_m$ are \emph{absolute invariants}.

To complete the account, we should add that inhomogeneous functions of the variables can be invariants only if their individual homogeneous parts are invariants.

\NFolio{2}{171}Finally, we may also ask about fractional invariants. If
\[\frac{F(x)}{F_1(x)}\]
is such a fractional invariant, we assume first that the two integral rational functions $F(x), F_1(x)$ in the $n$ variables $x$ have been cleared of common divisors (Vol. I, \Go{\Here-s-1-51}{\S~51}).

If we confine ourselves for now to absolute invariants, and hence have
\[\frac{F(x)}{F_1(x)} = \frac{F[A(x)]}{F_1[A(x)]},\]
then, since the $x$ are being treated here as independent variables, the numerator and denominator have no common divisor on either the right or the left, and it follows that:
\[F[A(x)] = \alpha F(x), \quad F_1[A(x)] = \alpha F_1(x),\]
where $\alpha$ is a constant factor that, as we saw before, is a root of unity. The numerator and denominator of a fractional invariant must therefore themselves be invariants, even if only relative ones.

But if we are not looking for the very simplest representation, we can also represent absolute fractional invariants as quotients of absolute integral invariants. We need only multiply the numerator and denominator by a suitable power of the denominator; that is, if the $\alpha$ are $e^{\text{th}}$ roots of unity, we set
\[\frac{F(x)}{F_1(x)} = \frac{F(x) F_1(x)^{e-1}}{[F_1(x)]^e}.\]
It follows that we can also represent all relative invariants with a given system of factors $\alpha, \beta, \ldots$ as products of one of them with absolute invariants, though these may be fractional.

\WSec{2}{43}{The form problem.}{The form problem.}
In the preceding section we showed that for a finite group of linear substitutions there are a finite number of independent invariants. If $n$ is the dimension of the linear
\NFolio{2}{172}substitution, then these forms are homogeneous functions in $n$ variables, so no more than $n$ of them can be independent of one another. This does not say that all these forms can be expressed \emph{rationally} in terms of $n$ of them, but there must always be a rational equation relating $n+1$ invariants, which we get by eliminating the $n$ variables.

But we still have to examine the converse question, whether there really are always $n$ independent invariants for a linear substitution group of dimension $n$.

If we assign fixed values to the variables, all the invariants of the group then take definite values as well. The question we still have to answer is whether definite systems of values of the variables correspond to a system of values of the invariants, and whether there are only finitely many of them. Once this is proved, we can view the variables as (multivalued) algebraic functions of the invariants, and the number of mutually independent invariants cannot be less than the number of variables, since otherwise some of the variables would still be arbitrary when the values of the invariants were given.

If $(x)$ is a system of values of the variables corresponding to a definite system of values of the invariants, and $A$ is a substitution of the group $S$, then by the nature of the invariants the system $A(x)$ corresponds to the same system of values of the invariants, so our problem has at least as many solutions as the order of the group. That this is the exact number of solutions follows from the considerations below.

In special cases, that is, for special values of the invariants, several of these systems of values of the variables may coincide. But this can happen only for systems of values of the $(x)$ for which a relation of the form $(x) = A(x)$ holds, since $A(x) = B(x)$ would imply $(x) = A^{-1}B(x)$, which is included in the form $(x) = A(x)$.

We take a homogeneous linear function $\Theta$ of the variables $x_1, x_2, \dots x_n$, which we write as follows:
\Weq{}{1}{\Theta = \Theta(x) = c_1 x_1 + c_2 x_2 + \cdots + c_n x_n.}

\NFolio{2}{173}If $A$ denotes a substitution of the finite group $S$, we can derive from $\Theta(x)$ a new function:
\Weq{}{2}{\Theta[A(x)] = c_1' x_1 + c_2' x_2 + \cdots + c_n'x_n,\Sic{2x228}}
whose coefficients $c_i'$ are related to the original coefficients $c_i$, as in \Go{\Here-s-2-37}{\S~37}, 9, by the \emph{transposed substitution} of $A$:
\[(c') = A_1(c).\]

Now if $A, B, C, \dots$ are all the substitutions of the group $S$, we can form in the same way the functions
\Weq{e-2-43-3}{3}{\Theta[A(x)],\ \Theta[B(x)],\ \Theta[C(x)],\ \dots,}
which we also write more briefly as
\Weq{e-2-43-4}{4}{\Theta,\ \Theta_1,\ \Theta_2,\ \dots,\ \Theta_{\mu-1},}
where $\mu$ is the order of the group $S$.

We can now choose the coefficients $c_i$, which have so far been entirely arbitrary, so that no two of the functions \Go{\Here-e-2-43-4}{(4)} are identical (Vol. I, \Go{\Here-s-1-143}{\S~143}, 1). But from \Go{\Here-e-2-43-3}{(3)} it follows:

1. \emph{If we apply any substitution from $S$ to the $\mu$ functions \Go{\Here-e-2-43-4}{(4)} at the same time, the collection of these functions does not change; it is only permuted.}

From this it follows further:

2. \emph{Every symmetric function of the quantities \Go{\Here-e-2-43-4}{(4)} is an absolute invariant of the group $S$.}

We add that in place of the function $\Theta$ we could use any other function, not necessarily linear, even a fractional or inhomogeneous function, as long as the $\mu$ functions \Go{\Here-e-2-43-4}{(4)} are distinct from one another.

Now if we form the product
\Weq{}{5}{\begin{aligned}
\Phi(t) &= (t-\Theta)(t-\Theta_1)\dots(t-\Theta_{\mu-1}) \\
&= t^\mu + A_1 t^{\mu-1} + A_2 t^{\mu-2} + \cdots + A_\mu,
\end{aligned}}
which is an integral rational function of the $\mu^{\text{th}}$ degree in $t$, then by 2 the coefficients $A_1, A_2, \dots, A_\mu$ are invariants of the group $S$, and the quantities $\Theta,\Br  \Theta_1,\Br  \dots,\Br  \Theta_{\mu-1}$ are the roots of the equation
\Weq{e-2-43-6}{6}{\Phi(t) = 0.}

\NFolio{2}{174}We now take as our domain of rationality $\Omega$ the field consisting of the absolute invariants of the group $S$ and all numbers\footnote{We can also restrict ourselves to a particular number field, provided only that it contains the coefficients of the substitutions of the group $S$.}. The coefficients of $\Phi(t)$ belong to this domain of rationality, and we first prove the theorem:

3. \emph{The function $\Phi(t)$ is irreducible in $\Omega$.}

For if $\Psi(t)$ is any function in $\Omega$ that vanishes at $t = \Theta$, then in the equation $\Psi(\Theta) = 0$, since the $x_1, x_2, \dots, x_n$ are independent variables, we can replace the system $(x)$ of these variables by $A(x)$ for any substitution $A$ from $S$. This can carry $\Theta$ into each of the functions $\Theta_1,\Br  \Theta_2,\Br  \dots,\Br  \Theta_{\mu-1}$, while the coefficients of $\Psi$ remain unchanged, and consequently $\Psi(\Theta_1) = 0$, $\Psi(\Theta_2) = 0$, $\dots \Psi(\Theta_{\mu-1}) = 0$. Thus $\Psi(t)$ must be divisible by $\Phi(t)$, which proves irreducibility.

Now let $\omega$ denote any function of the variables $x$, and let
\[\omega,\ \omega_1,\ \omega_2,\ \dots,\ \omega_{\mu-1}\]
be the functions that result from $\omega$ when we apply the substitutions of $S$; we need not assume here that they are all distinct. If $t$ is a variable, then
\Weq{}{7}{\Phi(t)\left(\frac{\omega}{t-\Theta} + \frac{\omega_1}{t-\Theta_1} + \cdots + \frac{\omega_{\mu-1}}{t-\Theta_{\mu-1}}\right) = \Psi(t)}
is an integral rational function of the $(\mu-1)^{\text{th}}$ degree in $t$, and at the same time it is an invariant of $S$, hence a function in $\Omega$. If we set $t = \Theta$ in it, an argument we have often used before (Vol. I, \Go{\Here-s-1-143}{\S~143}, 155) gives:
\Weq{}{8}{\omega = \frac{\Psi(\Theta)}{\Phi'(\Theta)},}
which contains the theorem:

4. \emph{Every rational function of the variables $(x)$ can be expressed rationally in terms of $\Theta$ and thus belongs to the field $\Omega(\Theta)$.}

From this theorem we can derive a second proof that all the invariants of the group $S$ can be expressed rationally in terms of a finite number of them, namely the coefficients of the function $\Phi(t)$. For if, by theorem 4, we represent an absolute invariant
\NFolio{2}{175}$J$ as a rational function of $\Theta$, this function cannot change when one of the substitutions $(\Theta, \Theta_1),\Br  (\Theta, \Theta_2),\Br  \dots$ is performed, so it can be expressed rationally in terms of the coefficients of $\Phi(t)$. This proof, to be sure, would leave open whether such a representation by integral functions is possible.

Among the functions $\omega$ of the variables $x$ are the variables $x$ themselves, and this answers in the affirmative the question from which we started, whether the variables $x$ can be viewed as algebraic functions of the invariants.

The task of expressing the variables $x$ as algebraic functions of the invariants of the group $S$, that is, of finding the field $\Omega(\Theta)$, is called, following F. Klein, the \Example{44}\emph{form problem of the group $S$}\footnote{Vorlesungen über das Ikosaëder, p. 123. (Leipzig 1884.)}. If the number of variables is $n$, we call the form problem one of the $n^{\text{th}}$ dimension.

The field $\Omega(\Theta)$ is an algebraic field over $\Omega$, completely determined by the group $S$. It is a normal field, for by 4 the conjugate quantities $\Theta,\Br  \Theta_1,\Br  \Theta_2,\Br  \dots\Br  \Theta_{\mu-1}$ are all contained in the field $\Omega(\Theta)$ itself. The equation $\Phi(t) = 0$ is a normal equation and is the \emph{Galois resolvent of the form problem} (Vol. I, \Go{\Here-s-1-145}{\S~145}).

5. \emph{The Galois group of the form problem, that is, the Galois group of the equation $\Phi(t) = 0$, is isomorphic to the group $S$.}

To prove this, we denote two substitutions from $S$ by $A, B$ and the substitution composed from them by $AB = C$. Now if
\[\Theta_1 = \Theta[A(x)],\ \Theta_2 = \Theta[B(x)],\ \Theta_3 = \Theta[C(x)],\]
then we have the substitution
\[(\Theta, \Theta_2) = (\Theta_1, \Theta_3),\]
and consequently
\[(\Theta, \Theta_1)(\Theta, \Theta_2) = (\Theta, \Theta_1)(\Theta_1, \Theta_3) = (\Theta, \Theta_3),\]
that is, the group of substitutions $(\Theta, \Theta_1),\Br  (\Theta, \Theta_2),\Br  \dots$ is isomorphic to the group of the $A, B, \dots$.

If, instead of the function $\Theta$, we take a function $\eta$ whose values are not all distinct but which admits the substitutions of a
\NFolio{2}{176}divisor $S'$ of $S$ of index $j$ and no others, then $\eta$ satisfies an equation of the $j^{\text{th}}$ degree, which we take as a resolvent of the form problem. Every function that likewise admits the permutations of $S'$ is then a rational function of $\eta$ and of the invariants of the group $S$. The resolvent for $\eta$ is a partial or total resolvent according as the group $S'$ and its conjugate divisors of $S$ have a common divisor or are relatively prime (Vol. I, \Go{\Here-s-1-156}{\S~156}).

\WSec{2}{44}{Klein's extension of the fundamental algebraic problem.}{Klein’s extension of the fundamental algebraic problem.}
The considerations of the preceding section are a direct generalization of Galois theory for a general equation of the $n^{\text{th}}$ degree, and this theory is contained as a special case in the theory of linear substitution groups.

For by \Go{\Here-s-2-39}{\S~39} the symmetric functions of $n$ independent variables $x_1, x_2, \ldots, x_n$ are the invariants of the group $S$ consisting of the permutations of these $n$ variables, and by Vol. I, \Go{\Here-s-1-145}{\S~145}, the equation $\Phi(t) = 0$ is therefore in this case the Galois resolvent of the equation of the $n^{\text{th}}$ degree whose roots are the quantities $x_i$. So we can view the general problem of algebra, solving an equation of the $n^{\text{th}}$ degree, as a form problem of a linear substitution group of the $n^{\text{th}}$ dimension. But there are special equations that can be solved by form problems of lower dimension, in particular the \emph{pure equations}, which can be solved by a form problem of the first dimension.

For homogeneous linear substitutions in one dimension have only the form
\Weq{e-2-44-1}{1}{x' = \alpha x,}
and if they are to form a finite group of order $\mu$, the coefficients $\alpha$ must be roots of unity of degree $\mu$. Conversely, if we let $\alpha$ in \Go{\Here-e-2-44-1}{(1)} run through all the $\mu^{\text{th}}$ roots of unity, we have a group of order $\mu$. This group has an absolute invariant $x^{\mu}$, and when it is given, we get $x$ as its $\mu^{\text{th}}$ root.

\NFolio{2}{177}The solution of the general equations of the $2^{\text{nd}}$, $3^{\text{rd}}$, and $4^{\text{th}}$ degrees can thus be reduced to form problems of just one dimension. We shall see in a later chapter that the general equation of the $5^{\text{th}}$ degree can be reduced to a binary form problem, and now, as a direct extension of the problem of reducing the solution of an equation to pure equations, we can ask the question: what is the least number of dimensions of a form problem by which a given equation can be solved? The problem would then have to be stated as follows:

\emph{From the roots of a given equation we are to form as few rational functions as possible, in such a way that they become homogeneous linear functions of themselves when the permutations of the Galois group of the given equation are applied to the roots.}

In this way F. Klein extended the problem of solving an equation algebraically. To make a start on answering the question, he proved that the general equations of the $6^{\text{th}}$ and $7^{\text{th}}$ degrees can be reduced to quaternary form problems.

The general equation of the $n^{\text{th}}$ degree, as we have seen, is directly equivalent to a form problem of $n$ dimensions. But the question whether the general equation of the $n^{\text{th}}$ degree, when $n$ is greater than 7, corresponds to a form problem of fewer than $n$ dimensions has not yet been answered; the answer will probably have to be no\footnote{F. Klein, Zur Theorie der allgemeinen Gleichungen $6^{\text{ten}}$ und $7^{\text{ten}}$ Grades; Mathematische Annalen, vol. XXVIII, p. 18. Cf. also ``The Evanston Colloquium, Lectures on Mathematics by Felix Klein'', Lecture IX, London and New York, Macmillan and Co. (1894).}.

\WSec{2}{45}{Influence of relative invariants.}{Influence of relative invariants.}
In defining the form problem in \Go{\Here-s-2-43}{\S~43} we used only the absolute invariants of the group $S$. But, as we have seen, there are also cases in which, besides the absolute invariants, there are
\NFolio{2}{178}relative invariants as well, and these can be used to simplify the form problem.

If $r$ is such a relative invariant, then a certain power of $r$, whose degree $e$ is a divisor of the order $\mu$ of $S$, is an absolute invariant, so $r$ is determined by a \emph{pure equation} in $\Omega$.

All substitutions of $S$ that leave $r$ unchanged form a group $T_r$ of their own, and the group $T_r$ is, as we saw in \Go{\Here-s-2-40}{\S~40}, a normal divisor of $S$.

But we see further that every function of the variables $x$ that remains unchanged under the substitutions of the group $T_r$ can be expressed rationally in terms of $r$, that is, it belongs to the field $\Omega_r$ formed from $\Omega$ by the adjunction of $r$.

For by \Go{\Here-s-2-40}{\S~40} there is a substitution $E$ in $S$ and a primitive $e^{\text{th}}$ root of unity $\varepsilon$ such that $r$ is carried by $E$ into $\varepsilon r$, and all the values that $r$ can take,
\[r, \varepsilon r, \varepsilon^2 r, \ldots \varepsilon^{e-1} r,\]
are reached by repeating the substitution $E$. If, moreover, $\tau$ denotes a function of the $x$ that admits the substitutions of the group $T_r$ and goes over under $E$ and its powers into
\[\tau, \tau_1, \tau_2, \ldots \tau_{e-1},\]
then all these functions likewise admit the substitutions of $T_r$, because $T_r$ is a normal divisor of $S$. The function
\Weq{e-2-45-1}{1}{(\varepsilon^{-h}, \tau) = \tau + \varepsilon^{-h}\tau_1 + \cdots + \varepsilon^{-h(e-1)}\tau_{e-1}, \qquad (h = 0, 1, 2, \ldots e-1),}
formed by analogy with the resolvents of Lagrange (Vol. I, \Go{\Here-s-1-164}{\S~164}), acquires the factor $\varepsilon^h$ when the substitution $E$ is applied, so if we set
\Weq{e-2-45-2}{2}{(\varepsilon^{-h}, \tau) = r^h \Psi_h,}
then $\Psi_h$ is an absolute invariant and thus belongs to the field $\Omega$.

But from \Go{\Here-e-2-45-1}{(1)} and \Go{\Here-e-2-45-2}{(2)} we get
\Weq{}{3}{e\tau = \Psi + r\Psi_1 + r^2\Psi_2 + \cdots + r^{e-1}\Psi_{e-1},}
which proves the assertion.

If we set
\Weq{}{4}{\mu = e\nu,}
\NFolio{2}{179}then $\nu$ is the order of the group $T_r$, and if the function $\Theta$ that we used in \Go{\Here-s-2-43}{\S~43} to solve the form problem goes over under the substitutions of $T_r$ into
\[\Theta,\ \Theta_1,\ \ldots \Theta_{\nu-1},\]
then
\[\Phi_r(t) = (t - \Theta)(t - \Theta_1) \ldots (t - \Theta_{\nu-1})\]
is a function of $t$ in the enlarged domain of rationality $\Omega_r$; the field $\Omega(\Theta)$ is identical with $\Omega_r(\Theta)$. It is thus an algebraic field of the $\mu^{\text{th}}$ degree over $\Omega$ and of the $\nu^{\text{th}}$ degree over $\Omega_r$. The form problem of the $\mu^{\text{th}}$ degree is consequently reduced, by the adjunction of a radical, to a form problem of the $\nu^{\text{th}}$ degree.

\WSec{2}{46}{The extended concept of an invariant.}{The extended concept of an invariant.}
Relative invariants are really a special case of a more general notion, which we can use to reduce the form problem in much the same way as relative invariants.

We look for systems of homogeneous forms of the same degree in the variables $x_1, x_2 \ldots x_n$:
\Weq{e-2-46-1}{1}{X_1, X_2, \ldots X_m,}
such that when the substitutions of the group $S$ are applied, the functions $X_1, X_2, \ldots X_m$ undergo a system $\Sigma$ of \emph{linear substitutions}. The substitutions $\Sigma$ then form a group as well, a group that is simply or multiply isomorphic to $S$. If $m = 1$, we get, as we see, the notion of relative invariants. We now look for all the substitutions of $S$ that leave each of the functions \Go{\Here-e-2-46-1}{(1)} unchanged. These substitutions form a group that we denote by $T$ and that we want to show is a normal divisor of $S$. If we denote by $s$ a substitution from $S$ under which the $X$ undergo the substitution $\sigma$, then under $s^{-1}$ the $X$ undergo the substitution $\sigma^{-1}$. If, further, $\tau$ is a substitution from $T$, the $X$ remain unchanged under $\tau$. Thus under $s^{-1}\tau s$ the $X$ undergo the substitution $\sigma^{-1}\sigma = 1$, that is, they remain unchanged.
\NFolio{2}{180}So $s^{-1}\tau s$ is also in $T$, and $T$ is consequently a normal divisor of $S$.

We denote by $\mu, \nu$ the orders of $S$ and $T$ and set
\[\mu = e\nu;\]
then $e$ is the index of $T$ and also the order of the group $\Sigma$.

Every absolute invariant of the group $T$, that is, every function of $x$ that admits the substitutions of $T$, can be expressed rationally over $\Omega$ in terms of the $X$.

This follows by the argument we have so often used: if we denote by $\varrho$ a function of the $X$ that takes $e$ distinct values $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$ and set
\Weq{}{2}{\Phi(t) = (t-\varrho)(t-\varrho_1)\ldots(t-\varrho_{e-1}),}
then $\Phi(t)$ is a rational function of the variable $t$ in $\Omega$.

An absolute invariant $r$ of $T$ takes at most $e$ distinct values corresponding to the values $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$, namely $r, r_1, \ldots r_{e-1}$, though in some cases equal values may also occur. The function of $t$
\[\frac{\Phi(t)\,r}{t-\varrho} + \frac{\Phi(t)\,r_1}{t-\varrho_1} + \cdots + \frac{\Phi(t)\,r_{e-1}}{t-\varrho_{e-1}} = \Psi(t)
\Sic{2x229}\]
then belongs to $\Omega$, and for $t=\varrho$ we get:
\Weq{}{3}{r = \frac{\Psi(\varrho)}{\Phi'(\varrho)},}
which, since $\Phi'(\varrho)$ is nonzero, expresses $r$ rationally in terms of $\varrho$. Thus $r$ belongs to the field $\Omega(X_1, X_2, \ldots X_m)$.

The invariants of the group $\Sigma$\Sic{2x230} are also invariants of the group $S$; once the form problem for the group $\Sigma$ is solved, the $X_1, \ldots X_m$ are known, and so are the invariants of the group $T$. The form problem for the group $S$ is thus reduced to solving in succession the two form problems for the groups $\Sigma$ and $T$, both of lower degree than the form problem for $S$. A form problem that can in this way be split into two form problems of lower degree we may call an \emph{imprimitive form problem}. Since such a reduction requires $T$ to be a normal divisor of $S$ distinct from $S$ and from the identity, the corresponding form problem is always primitive if $S$ is a simple group.

\NFolio{2}{181}Conversely, we can also conclude that if $S$ has a normal divisor of index $e$, the form problem is imprimitive. To get a system of functions $X_1, \ldots X_m$, we need only take an invariant $\varrho$ of the group $T$ that has $e$ distinct values in $S$, and we can take the values $\varrho,\Br  \varrho_1,\Br  \ldots\Br  \varrho_{e-1}$ themselves for $X_1, \ldots X_m$. The group $\Sigma$ is then the permutation group induced by $S$ among the $\varrho$.

But in the sense of \Go{\Here-s-2-44}{\S~44} the point will always be to make $m$ as small as possible, and the problem is reduced in this sense only if $m < n$.

\WSec{2}{47}{Normal forms.}{Normal forms.}
There is one more general point to consider before we turn to particular applications. We saw in \Go{\Here-s-2-37}{\S~37} that from any group $S$ of linear substitutions we can derive infinitely many isomorphic groups by transforming it by an arbitrary substitution $L$ of the same dimension, that is, by forming the transformed group
\Weq{}{1}{L^{-1} S L;}
this is equivalent to introducing other variables $y$ in place of $x$ by the substitution
\Weq{e-2-47-2}{2}{(x) = L(y).}

We can use this transformation to represent the group $S$ in a simple normal form, and then the invariants too take definite normal forms, which can be very simple in some cases. If for the normal form we construct the resolvent of the form problem [\Go{\Here-e-2-43-6}{\S~43, (6)}]\Sic{2x231}, which we now wish to write in the form:
\Weq{e-2-47-3}{3}{\Phi(\Theta, A_1, A_2, \ldots) = 0,}
where $A_1, A_2, \ldots$ denote invariants of the group $S$, this too will take a simple shape when we use the normal form. The variables $x_i$ can, as we have
\NFolio{2}{182}seen, be expressed rationally in terms of $\Theta$ and the $A_k$, and we set
\Weq{e-2-47-4}{4}{x_i = \varphi_i(\Theta, A_1, A_2, \ldots).}

These expressions too, once we have chosen the function $\Theta$, will take definite shapes for the normal form.

But it can also happen that the invariants are given not in normal form but in some arbitrary other form, which we shall call the general form. The task will then be to find the substitution $L$ that transforms the general form into a normal form known in advance to be possible. This problem, as we shall now see, is none other than the form problem itself posed for the normal form.

Let us suppose that the invariants in the general form, as functions of $y$, are $B_1, B_2, \ldots$, so that substitution \Go{\Here-e-2-47-2}{(2)} gives the identities
\Weq{e-2-47-5}{5}{A_1 = B_1, \ A_2 = B_2, \ldots.}
The problem is, given the form of the functions $A_i, B_i$, to find the substitution $L$ that makes equations \Go{\Here-e-2-47-5}{(5)} identities. This problem is solved if we assume equation \Go{\Here-e-2-47-3}{(3)} solved for a suitably chosen special system of values of the $A_i$. To prove this, we form the total differentials of equations \Go{\Here-e-2-47-3}{(3)} and \Go{\Here-e-2-47-4}{(4)}:
\[0 = \Phi'(\Theta)\,d\Theta + \sum\limits^{s} \Phi'(A_s)\,dA_s,\]
\[\Tight dx_i = \varphi_i'(\Theta)\,d\Theta + \sum\limits^{s} \varphi_i'(A_s)\,dA_s,\]
where $\Phi'(\Theta)$, $\Phi'(A_s)$, $\varphi_i'(\Theta)$, $\varphi_i'(A_s)$ denote the partial derivatives. If we eliminate $d\Theta$, we get:
\Weq{e-2-47-6}{6}{dx_i = \sum\limits^{s} \frac{\varphi_i'(A_s)\,\Phi'(\Theta) - \Phi'(A_s)\,\varphi_i'(\Theta)}{\Phi'(\Theta)}\, dA_s.}

Now by equations \Go{\Here-e-2-47-5}{(5)} we have:
\Weq{}{7}{dA_s = \sum\limits^{k} B_s'(y_k)\, dy_k,}
and if we therefore set
\Weq{}{8}{x_i = \alpha_{1,i} y_1 + \cdots + \alpha_{n,i} y_n,}
\Weq{e-2-47-9}{9}{\Tight dx_i = \alpha_{1,i}\, dy_1 + \cdots + \alpha_{n,i}\, dy_n,}
\NFolio{2}{183}comparing \Go{\Here-e-2-47-6}{(6)} with \Go{\Here-e-2-47-9}{(9)} gives:
\Weq{e-2-47-10}{10}{\alpha_{k,i} = \sum\limits^{s} \frac{\varphi_i'(A_s)\,\Phi'(\Theta) - \Phi'(A_s)\,\varphi_i'(\Theta)}{\Phi'(\Theta)}\, B_s'(y_k).}

The right-hand side of these equations, then, must reduce to a constant, and we can find its value by assigning any special system of values to the $y$, subject only to the condition that $\Phi'(\Theta)$ does not vanish. For this special system of values the values of the $A_i$ are determined by equations \Go{\Here-e-2-47-5}{(5)}, and $\Theta$ is known if we assume that the form problem \Go{\Here-e-2-47-3}{(3)} has been solved for this special system of values of the $A_i$. Formula \Go{\Here-e-2-47-10}{(10)} then completely determines the coefficients $\alpha_{k,i}$ and thus the substitution $L$.

\UnitStart{c-2-7}{2}{Chapter 7. Groups of binary linear substitutions.}{Volume II, Chapter 7}
\NextFolio{2}{184}\ChapterHead{Seventh Chapter.}{Groups of binary linear substitutions.}
\WSec{2}{48}{Ternary orthogonal substitutions.}{Ternary orthogonal substitutions.}
Our task now is to pick out narrower groups from the whole collection of linear substitutions, and eventually to arrive at finite groups. We get such narrower groups, which may still be infinite, if we require given homogeneous functions of the variables to remain invariant. But we shall not pursue the problem in this generality, and shall go straight to the most important special case. We shall confine ourselves to ternary substitutions and require a quadratic form with nonvanishing determinant to remain invariant. Since, as we saw earlier (Vol. I, \Go{\Here-s-1-57}{\S~57}), every such quadratic form can be transformed linearly into a sum of squares, we do not restrict the problem any further if we take the sum of squares for this quadratic form. Such substitutions are called \emph{orthogonal}.

The substitution
\Weq{e-2-48-1}{1}{(y_1, y_2, y_3) = A (x_1, x_2, x_3)}
is therefore orthogonal if its coefficients are chosen so that the identity
\Weq{e-2-48-2}{2}{y_1^2 + y_2^2 + y_3^2 = x_1^2 + x_2^2 + x_3^2.}
holds.

If we substitute expressions \Go{\Here-e-2-48-1}{(1)} in \Go{\Here-e-2-48-2}{(2)} and equate the coefficients of corresponding terms, we
\NFolio{2}{185}get six relations between the nine coefficients of $A$.

If we take
\Weq{}{3}{A = \begin{pmatrix} a_1, & a_2, & a_3\\ b_1, & b_2, & b_3\\ c_1, & c_2, & c_3 \end{pmatrix},}
these relations read:
\Weq{e-2-48-4}{4}{\begin{array}{r@{}c@{}l@{\qquad}r@{}c@{}l}
a_1^2+b_1^2+c_1^2 &{}={}& 1, & a_2a_3+b_2b_3+c_2c_3 &{}={}& 0\\
a_2^2+b_2^2+c_2^2 &{}={}& 1, & a_3a_1+b_3b_1+c_3c_1 &{}={}& 0\\
a_3^2+b_3^2+c_3^2 &{}={}& 1, & a_1a_2+b_1b_2+c_1c_2 &{}={}& 0,
\end{array}}
and are familiar from analytic geometry. By the rule for multiplying determinants, it follows from these relations that the square of the determinant $|A|$ of the substitution has the value 1, and consequently $|A|$ has the value $\pm 1$.

It follows from formulas \Go{\Here-e-2-48-4}{(4)} that the \emph{inverse substitution} of $A$,
\[A^{-1} = \begin{pmatrix} a_1, & b_1, & c_1\\ a_2, & b_2, & c_2\\ a_3, & b_3, & c_3 \end{pmatrix},\]
is identical to the transposed substitution, and this property could also serve as the definition of orthogonal substitutions.

All the orthogonal substitutions form a group. Within it is a narrower group distinguished by the value
\Weq{e-2-48-5}{5}{|A| = + 1,}
which we shall call the group of \emph{proper orthogonal substitutions}.

We can interpret the linear substitution \Go{\Here-e-2-48-1}{(1)} as a change from one rectangular coordinate system to a second with the same origin, by taking $x_1, x_2, x_3$ and $y_1, y_2, y_3$ as the rectangular coordinates of one and the same (variable) point in the first and second coordinate systems. The relative position of the two coordinate systems is determined by $A$, and conversely. If condition \Go{\Here-e-2-48-5}{(5)} holds, as we now assume, the first coordinate system can be brought into coincidence with the second by a rotation about a fixed axis through a definite angle of rotation.

\NFolio{2}{186}For if we set
\[D = \begin{vmatrix} a_1 - 1, & a_2, & a_3\\ b_1, & b_2 - 1, & b_3\\ c_1, & c_2, & c_3 - 1 \end{vmatrix},\]
we get from relations \Go{\Here-e-2-48-4}{(4)}:
\[|A|\, D = - D,\]
and so, if \Go{\Here-e-2-48-5}{(5)} holds, $D = 0$. Three quantities $\lambda, \mu, \nu$ can therefore be found from the equations:
\Weq{}{6}{\begin{array}{l}
\lambda = a_1 \lambda + a_2 \mu + a_3 \nu\\
\mu = b_1 \lambda + b_2 \mu + b_3 \nu\\
\nu = c_1 \lambda + c_2 \mu + c_3 \nu\\
\lambda^2 + \mu^2 + \nu^2 = 1,
\end{array}}
and these three quantities $\lambda, \mu, \nu$ determine the direction of a straight line that makes the same angles with the axes $y_1, y_2, y_3$ as with the axes $x_1, x_2, x_3$. A line drawn through the origin in this direction is the axis of rotation.

In the case $|A| = - 1$ this conclusion no longer holds.

There is also another interpretation of the orthogonal substitution $(y) = A (x)$, in which $(x)$ and $(y)$ are the coordinates of two distinct points $x$ and $y$ in one and the same coordinate system. If $x$ sweeps out a part of space (a line, surface, or solid), the corresponding point $y$ fills out a congruent part of space (if $|A| = - 1$, a congruent mirror image). This is shown by the following consideration.

The group of \emph{proper} orthogonal substitutions is equivalent to a group that can be formed from the various positions of a body free to rotate about a fixed point. We get this group by taking any position $E$ as the identity, from which we reach any other position $A$ by a rotation about a definite axis through a definite angle. If $B$ is a third position, then by the composite position $AB$ we mean the position we reach if we carry out the rotation that led to $A$ starting not from the identity position but from position $B$. For if we take a system of axes rigidly attached to the body, for example the system of the principal axes of inertia, and denote by $(x)$ the coordinates
\NFolio{2}{187}of any point fixed in space, referred to this system of axes in the identity position $E$, then we get the coordinates of the same point referred to the system of axes in position $A$ or $B$ by two orthogonal substitutions $A(x)$ and $B(x)$.

Accordingly, $AB(x)$ are the coordinates in system $A$ of a point $y$ with coordinates $(y) = B(x)$ in system $E$. The point $y$ therefore has the same coordinates in system $E$ as the point $x$ has in system $B$, that is, $y$ lies in relation to the identity position as $x$ does to position $B$. Now if we perform the rotation that takes $E$ to $B$ in such a way that we keep the point $x$ fixed but let the point $y$ and the system of axes $A$ accompany the rotation, the point $y$ goes to $x$, and the coordinates of $x$ in the new position of system $A$ are the same as those of the point $y$ in the original position of $A$, that is, $AB(x)$. But we can plainly reach this new position of system $A$ by carrying out the rotation that leads to position $A$ starting not from the identity position but from position $B$.

From the group of proper substitutions we get all the orthogonal substitutions by composing with \emph{one} improper substitution, say with $(x_1, x_2, x_3) = (y_1, y_2, - y_3)$, which in the second geometric interpretation is a reflection in the plane $x_1, x_2$, in which the point $y$ is the mirror image of the point $x$.

Of particular interest now are the \emph{finite groups} contained in the full group of proper orthogonal substitutions; we shall go into these in more detail later. Here we mean to say only the following about the geometric side of the question. Such a finite group $G$ of orthogonal substitutions, of order $g$, corresponds to a finite group of positions of a body. If we imagine fixing the body in these different positions at once and joining the whole into a new rigid body, we get a figure that can coincide with itself in a finite number $g$ of distinct positions. For every group we can find bodies of infinitely many different shapes. The easiest relations to picture, and the most familiar, arise when we take the body to be bounded by plane faces.

\NFolio{2}{188}Such figures include regular pyramids, bipyramids, and the regular solids (tetrahedron, octahedron, cube, dodecahedron, and icosahedron).

A regular pyramid of $g$ sides can be brought into coincidence with itself in $g$ different ways by rotating it about its principal axis through an angle $2\pi:g$ and repeating this rotation.

If $g$ is even, a regular bipyramid with $g$ faces can be brought into coincidence with itself not only by rotating about its principal axis through the angle $4\pi:g$ but also (in $\tfrac{1}{2}g$ different ways) by rotating about an axis in the equatorial plane through an angle of rotation of 180 degrees.

The tetrahedron admits 12 distinct positions in which it occupies the same space.

To find them, let us mark the place of one vertex in the identity position with 1. We then get three positions of the tetrahedron in which vertex 1 stays fixed. But we can bring each vertex to the place of 1, which quadruples the number.

We find the same number if we keep the plane of a face fixed, which still leaves three positions of the tetrahedron, and bring each face into the starting plane.

Finally, we can also count by bringing each edge into coincidence with a fixed segment in two ways. We proceed in the same way for the other regular solids. We thus find that the order of the group is

equal to the product of the number of vertices and the number of edges or faces that meet at a vertex, or

equal to the product of the number of faces and the number of sides or vertices of a bounding face, or

equal to twice the number of edges.

Each of these counts gives

\begin{quote} for the tetrahedron 12 positions,\\ for the octahedron and the cube 24 positions,\\ for the dodecahedron and the icosahedron 60 positions. \end{quote}

\NFolio{2}{189}Finally, we note that instead of the \emph{positions} of the body, we can also take the rotations themselves as elements of the group.

\WSec{2}{49}{Linear fractional substitutions.}{Linear fractional substitutions.}
The group of ternary orthogonal substitutions, as we shall now show, is isomorphic to the group of linear fractional substitutions of one variable, or of binary substitutions of the ratios (\Go{\Here-s-2-38}{\S~38}).

We write a ternary orthogonal substitution as
\Weq{}{1}{(y_1,\ y_2,\ y_3) = A\,(x_1,\ x_2,\ x_3),}
\Weq{e-2-49-2}{2}{\Tight y_1^2 + y_2^2 + y_3^2 = x_1^2 + x_2^2 + x_3^2.}

Following \Go{\Here-e-2-37-21}{\S~37, (21)}, we first apply to this the transformation by the fixed (nonorthogonal) substitution
\Weq{e-2-49-3}{3}{L = \left\{\begin{array}{ccc}
i, & 0, & 0 \\[4pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{1}{\sqrt{2}} \\[6pt]
0, & \dfrac{i}{\sqrt{2}}, & \dfrac{-i}{\sqrt{2}}
\end{array}\right\},\quad
L^{-1} = \left\{\begin{array}{ccc}
-i, & 0, & 0 \\[4pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{-i}{\sqrt{2}} \\[6pt]
0, & \dfrac{1}{\sqrt{2}}, & \dfrac{i}{\sqrt{2}}
\end{array}\right\},}
where $i = \sqrt{-1}$ and the determinant of the substitution has the value 1, and set
\Weq{e-2-49-4}{4}{\begin{aligned}
(y_1,\ y_2,\ y_3) &= L\,(y_1',\ y_2',\ y_3')\\
(x_1,\ x_2,\ x_3) &= L\,(x_1',\ x_2',\ x_3'),
\end{aligned}}
\Weq{e-2-49-5}{5}{\Tight (y_1',\ y_2',\ y_3') = A'\,(x_1',\ x_2',\ x_3'),}
where
\Weq{}{6}{A' = L^{-1} A L}
likewise denotes a linear substitution whose determinant $|A'| = |A|$ is therefore equal to $\pm 1$. Under substitutions \Go{\Here-e-2-49-4}{(4)}, relation \Go{\Here-e-2-49-2}{(2)} becomes
\Weq{e-2-49-7}{7}{-y_1'^2 + 2\,y_2'\,y_3' = -x_1'^2 + 2\,x_2'\,x_3',}
giving six relations between the coefficients of $A'$. We shall not write these out here, since we can find the substitution $A'$ more simply another way.

\NFolio{2}{190}For if we take $\xi_1, \xi_2$ to be new variables and set
\Weq{e-2-49-8}{8}{x_1' = \sqrt{2}\,\xi_1\,\xi_2,\quad x_2' = \xi_1^2,\quad x_3' = \xi_2^2,}
then $x_1'^2 - 2\,x_2'\,x_3'$ vanishes identically and by \Go{\Here-e-2-49-5}{(5)} and \Go{\Here-e-2-49-8}{(8)} $y_1', y_2', y_3'$ become binary quadratic forms in the variables $\xi_1, \xi_2$. By \Go{\Here-e-2-49-7}{(7)} these forms must satisfy the equation
\Weq{e-2-49-9}{9}{y_1'^2 - 2\,y_2'\,y_3' = 0}
identically, that is, $y_2' y_3'$ must be a perfect square. We now factor each of the quadratic forms $y_1', y_2', y_3'$ into two linear factors. The forms $y_2'$ and $y_3'$ cannot have a common factor, since then the other factor would also agree in both functions, and so the three coefficients of $y_2'$ and $y_3'$ would have to be proportional to one another. But then $|A'|$ would vanish, which is impossible. Hence it follows from \Go{\Here-e-2-49-9}{(9)} that $y_2'$ and $y_3'$ must be squares of linear functions. If we set
\Weq{e-2-49-10}{10}{\eta_1 = \alpha\,\xi_1 + \beta\,\xi_2,\quad \eta_2 = \gamma\,\xi_1 + \delta\,\xi_2,}
we can therefore, taking account of \Go{\Here-e-2-49-9}{(9)}, set
\Weq{e-2-49-11}{11}{y_1' = \sqrt{2}\,\eta_1\,\eta_2,\quad y_2' = \eta_1^2,\quad y_3' = \eta_2^2;}
if we carry out the multiplications and then apply substitution \Go{\Here-e-2-49-8}{(8)} in reverse, we get from \Go{\Here-e-2-49-10}{(10)} and \Go{\Here-e-2-49-11}{(11)}:
\[\begin{aligned}
y_1' &= (\alpha\delta + \beta\gamma)\,x_1' + \sqrt{2}\,\alpha\gamma\,x_2' + \sqrt{2}\,\beta\delta\,x_3', \\
y_2' &= \sqrt{2}\,\alpha\beta\,x_1' + \alpha^2\,x_2' + \beta^2\,x_3', \\
y_3' &= \sqrt{2}\,\gamma\delta\,x_1' + \gamma^2\,x_2' + \delta^2\,x_3'.
\end{aligned}\]

Thus the substitution $A'$ reads:
\Weq{e-2-49-12}{12}{A' = \begin{pmatrix}
\alpha\delta + \beta\gamma, & \sqrt{2}\,\alpha\gamma, & \sqrt{2}\,\beta\delta \\
\sqrt{2}\,\alpha\beta, & \alpha^2, & \beta^2 \\
\sqrt{2}\,\gamma\delta, & \gamma^2, & \delta^2
\end{pmatrix}.}

This substitution does not yet fully satisfy condition \Go{\Here-e-2-49-7}{(7)}; all that follows is that the right- and left-hand sides differ by a constant factor depending on the coefficients $\alpha, \beta, \gamma, \delta$. But the coefficient of $x_1'^2$ in the combination $y_1'^2 - 2\,y_2'\,y_3'$ is:
\[(\alpha\delta + \beta\gamma)^2 - 4\,\alpha\delta\beta\gamma = (\alpha\delta - \beta\gamma)^2,\]
\NFolio{2}{191}and so we must set the determinant $\alpha\delta - \beta\gamma = \pm 1$. If we calculate the determinant $|A'|$, we get $(\alpha\delta - \beta\gamma)^3$ for it, so if we consider only the proper orthogonal substitutions we must set
\Weq{e-2-49-13}{13}{\alpha\delta - \beta\gamma = 1,}
whereas
\Weq{e-2-49-14}{14}{\alpha\delta - \beta\gamma = -1}
corresponds to the improper orthogonal substitutions. This completely determines the substitution $A'$ and reduces it to the binary substitution
\Weq{}{15}{(\eta_1, \eta_2) = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} (\xi_1, \xi_2),\quad \alpha\delta - \beta\gamma = \pm 1,}
or, if we set $\eta_1 : \eta_2 = \eta$, $\xi_1 : \xi_2 = \xi$, to the linear fractional substitution
\Weq{e-2-49-16}{16}{\eta = \dfrac{\alpha\xi + \beta}{\gamma\xi + \delta}.}

But there is still the following to note. The two substitutions $A, A'$ are transforms of one another, and so each corresponds uniquely to the other.

But $A'$ determines the numbers $\alpha, \beta, \gamma, \delta$ only up to their common sign. So if we consider the linear substitution
\Weq{e-2-49-17}{17}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
with either condition \Go{\Here-e-2-49-13}{(13)} or condition \Go{\Here-e-2-49-14}{(14)}, it does indeed determine the substitution $A'$ and hence $A$ uniquely; but conversely each $A'$ corresponds to two substitutions of form \Go{\Here-e-2-49-17}{(17)}:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}
\quad\text{and}\quad
\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}.\]

But we get a one-to-one correspondence again if we combine these two substitutions into a single notion, which we denote by $A''$.

Finally, as for substitution \Go{\Here-e-2-49-16}{(16)}, which we denote by
\Weq{}{18}{A''' = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
and regard, following \Go{\Here-s-2-38}{\S~38}, as a substitution of the ratios, we can choose a common factor for $\alpha, \beta, \gamma, \delta$
\NFolio{2}{192}so as to satisfy either condition \Go{\Here-e-2-49-13}{(13)} or condition \Go{\Here-e-2-49-14}{(14)}. Thus from each substitution $A'''$ we get two orthogonal substitutions $A$, one proper and the other improper.

Thus the three substitutions
\Weq{e-2-49-19}{19}{A,\ A',\ A''}
correspond uniquely to one another, but the substitutions
\Weq{}{20}{A,\ A',\ A'''}
do so only if we also require $A$ to be a proper orthogonal substitution.

Now if
\Weq{}{21}{B,\ B',\ B''}
is a second system of substitutions of form \Go{\Here-e-2-49-19}{(19)}, then $AB$, $A'B'$ are likewise corresponding substitutions, as follows immediately from the fact that the $A'$ are the transformed substitutions of the $A$. But we still have to show that
\Weq{}{22}{AB,\ A'B',\ A''B''}
is also a corresponding system of form \Go{\Here-e-2-49-19}{(19)}, that is, that the groups of the $A, A', A''$ are isomorphic. Once this is shown, it follows at once from the relation between $A''$ and $A'''$ that (when we restrict ourselves to proper orthogonal substitutions $A$) the group of the $A'''$ is also isomorphic to them.

To prove this, let us set
\Weq{}{23}{(\eta_1,\eta_2) = A''(\xi_1,\xi_2),\quad (\xi_1,\xi_2) = B''(\zeta_1,\zeta_2);}
it follows that
\Weq{}{24}{(\eta_1,\eta_2) = A''B''(\zeta_1,\zeta_2).}

From $A''$, $B''$, $A''B''$ we now derive by \Go{\Here-e-2-49-12}{(12)} three ternary substitutions $A'$, $B'$, $C'$. By \Go{\Here-e-2-49-8}{(8)} we thus get:
\Weq{e-2-49-25}{25}{\begin{aligned}
(\sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2) &= A'(\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2)\\
(\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2) &= B'(\sqrt{2}\,\zeta_1\zeta_2,\ \zeta_1^2,\ \zeta_2^2)\\
(\sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2) &= C'(\sqrt{2}\,\zeta_1\zeta_2,\ \zeta_1^2,\ \zeta_2^2).
\end{aligned}}

These formulas are identities in $\zeta_1, \zeta_2$, and therefore they must remain valid when $\sqrt{2}\,\zeta_1\zeta_2,\Br  \zeta_1^2,\Br  \zeta_2^2$ are replaced by three
\NFolio{2}{193}independent variables $z_1', z_2', z_3'$. If we denote the resulting expressions for
\[\sqrt{2}\,\xi_1\xi_2,\ \xi_1^2,\ \xi_2^2;\quad \sqrt{2}\,\eta_1\eta_2,\ \eta_1^2,\ \eta_2^2\]
by
\[x_1', x_2', x_3';\quad y_1', y_2', y_3',\]
formulas \Go{\Here-e-2-49-25}{(25)} give:
\Weq{}{26}{\begin{aligned}
(y_1', y_2', y_3') &= A'(x_1', x_2', x_3')\\
(x_1', x_2', x_3') &= B'(z_1', z_2', z_3')\\
(y_1', y_2', y_3') &= C'(z_1', z_2', z_3'),
\end{aligned}}
that is,
\[C' = A'B',\]
as was to be proved.

\WSec{2}{50}{Reality conditions.}{Reality conditions.}
We have one more question to answer. So far we have nowhere taken account of whether the coefficients are real. But if we are to make any geometrical application, the orthogonal substitution $A$ must be real. We must still ask, then, what conditions to impose on the substitution coefficients $\alpha, \beta, \gamma, \delta$ in $A''$ if the coefficients of $A$ are to be real.

To answer this question, we form the composition
\[A = LA'L^{-1}\]
as in \Go{\Here-e-2-49-3}{\S~49, (3)}, \Go{\Here-e-2-49-12}{(12)}, and find:
\Weq{e-2-50-1}{1}{A = \left\{
\begin{array}{ccc}
\alpha\delta+\beta\gamma, & i(\alpha\gamma+\beta\delta), & \alpha\gamma-\beta\delta\\[4pt]
-i(\alpha\beta+\gamma\delta), & \dfrac{\alpha^2+\beta^2+\gamma^2+\delta^2}{2}, & i\,\dfrac{-\alpha^2+\beta^2-\gamma^2+\delta^2}{2}\\[8pt]
\alpha\beta-\gamma\delta, & i\,\dfrac{\alpha^2+\beta^2-\gamma^2-\delta^2}{2}, & \dfrac{\alpha^2-\beta^2-\gamma^2+\delta^2}{2}
\end{array}
\right\}.}

The coefficients of this substitution must therefore be real, and in addition
\Weq{e-2-50-2}{2}{\alpha\delta - \beta\gamma = \pm 1.}

If one of the four coefficients $\alpha, \beta, \gamma, \delta$ vanishes, then a second one must vanish too. For if, for example, $\beta = 0$, then $i\alpha\gamma$ and $\alpha\gamma$ must both be real. But this is compatible with \Go{\Here-e-2-50-2}{(2)}
\NFolio{2}{194}only if $\gamma = 0$. Likewise, $\alpha$ and $\delta$ can vanish only together.

Now if both $\beta$ and $\gamma = 0$, then $\alpha^2 + \delta^2$ and $i(\alpha^2 - \delta^2)$ must be real, so $\alpha^2$ and $\delta^2$ are complex conjugates, with their product $= 1$ by \Go{\Here-e-2-50-2}{(2)}. Thus, according as the upper or the lower sign holds in \Go{\Here-e-2-50-2}{(2)}, $\alpha, \pm\delta$ must be complex conjugates. Likewise, if $\alpha$ and $\delta = 0$, it follows that $\beta$ and $\mp\gamma$ must be complex conjugates.

Let us now assume, then, that none of the four numbers $\alpha, \beta, \gamma, \delta$ vanishes. For the quantities
\[\begin{aligned}
&\alpha\delta+\beta\gamma,\quad i(\alpha\gamma+\beta\delta),\quad -i(\alpha\beta+\gamma\delta)\\
&\alpha\delta-\beta\gamma,\quad \alpha\gamma-\beta\delta,\quad \alpha\beta-\gamma\delta
\end{aligned}\]
to be real, we must have
\[\begin{aligned}
&\alpha\delta \text{ and } \beta\gamma \text{ real,}\\
&\alpha\gamma \text{ conjugate imaginary with } -\beta\delta,\\
&\alpha\beta \quad \text{\dito}\quad \text{\dito}\quad \text{\dito}\quad -\gamma\delta,
\end{aligned}\]
and it follows that
\[\alpha^2 = \frac{\alpha\gamma \cdot \alpha\beta}{\beta\gamma} \text{ conjugate imaginary with } \delta^2 = \frac{\beta\delta \cdot \gamma\delta}{\beta\gamma}\]
and
\[\beta^2 = \frac{\alpha\beta \cdot \delta\beta}{\alpha\delta} \quad \text{\dito}\quad \text{\dito}\quad \text{\dito}\quad \gamma^2 = \frac{\gamma\delta \cdot \alpha\gamma}{\alpha\delta}.\]
Thus $\alpha$ must be conjugate to $\pm\delta$, and $\beta$ to $\mp\gamma$. Using the same sign both times would contradict the requirement that $\alpha\gamma$ and $-\beta\delta$ be conjugates. Since the product of two complex conjugate quantities is always positive, the upper or the lower signs apply according as the upper or the lower sign holds in \Go{\Here-e-2-50-2}{(2)}, that is, according as $A$ is a proper or an improper orthogonal substitution. We thus arrive at the following general result, which also covers the special cases in which some of $\alpha, \beta, \gamma, \delta$ vanish:

\emph{The necessary and sufficient condition for the orthogonal substitution \Go{\Here-e-2-50-1}{(1)}, \Go{\Here-e-2-50-2}{(2)} to be real is that $\alpha, \pm\delta$ and $\beta, \mp\gamma$ form two pairs of complex conjugates, with the upper signs for proper orthogonal substitutions and the lower signs for improper orthogonal substitutions.}

\NextFolio{2}{195}\WSec{2}{51}{Finite groups of linear fractional substitutions. Poles of the groups.}{Finite groups of linear fractional substitutions. Poles of the groups.}
It follows from what we have done so far that once all finite groups of linear fractional substitutions have been found, all finite groups of proper orthogonal ternary substitutions and all finite groups of binary linear substitutions with determinant 1 can be found at once.

There are also finite groups that contain improper as well as proper orthogonal substitutions.

These groups, which we shall return to later, cannot be derived from the groups of linear fractional substitutions alone, because in the fractional substitutions the distinction between proper and improper orthogonal substitutions is lost.

So for now we seek to find \emph{all finite groups of linear fractional substitutions}\footnote{On the theory of these groups, see in particular: Gordan, Ueber endliche Gruppen linearer Transformationen einer Veränderlichen. Mathematische Annalen, vol.~XII, p.~23 (1877); Klein, Vorlesungen über das Ikosaëder (Leipzig 1884).}.

We denote such a group of order $n$ by $G$, and its elements by
\Weq{e-2-51-1}{1}{x,\ \Theta_1(x),\ \Theta_2(x),\ \ldots,\ \Theta_{n-1}(x),}
where the $\Theta$ are symbols for linear functions
\Weq{e-2-51-2}{2}{\Theta(x) = \frac{\alpha x + \beta}{\gamma x + \delta},}
which are also denoted by
\Weq{}{3}{\Theta = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}.}

By \Go{\Here-s-2-37}{\S~37}, from any group of the form \Go{\Here-e-2-51-1}{(1)} we can derive a whole family of isomorphic groups if we let $L$ denote an arbitrary linear substitution:
\Weq{e-2-51-4}{4}{1,\ L\Theta_1L^{-1},\ L\Theta_2L^{-1},\ \ldots,\ L\Theta_{n-1}L^{-1}.}
\NFolio{2}{196}We consider our task complete once we have found a representative of each of these families.

We shall use this freedom later to represent the groups we find as simply as possible.

The determinant
\[\alpha\delta - \beta\gamma = \Delta\]
must be nonzero, and when simplicity calls for it we can always take it $= 1$, as we shall sometimes do.

In the sense of group theory, we denote repetition of a substitution by exponents: $\Theta, \Theta^2, \Theta^3, \ldots$. These are not powers, then, but in each case linear substitutions of the group \Go{\Here-e-2-51-1}{(1)}. The identity substitution $x = x$, which serves as the identity of the group, is also denoted by $\Theta^0$ or by 1.

Two inverse substitutions $\Theta, \Theta^{-1}$ can be written in the form:
\[\Theta = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\Theta^{-1} = \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}.\]

Since the group is finite by assumption, each of its elements has a definite \emph{order}; that is, for each $\Theta$ there is a definite least positive number $t$ for which $\Theta^t = 1$. This number $t$ must be a divisor of $n$.

For what follows it is important to consider, for each substitution of the group except the identity substitution, the values of the variable that are equal to their transforms, that is, the roots of the equations
\Weq{e-2-51-5}{5}{x = \Theta(x).}

We shall call these values the \Example{118}\emph{poles} of the substitution $\Theta$.

Equation \Go{\Here-e-2-51-5}{(5)} is quadratic and, when we substitute expression \Go{\Here-e-2-51-2}{(2)} for $\Theta$, takes the form:
\Weq{e-2-51-6}{6}{\gamma x^2 + (\delta - \alpha) x - \beta = 0.}

This equation has two roots, which are equal only if
\Weq{e-2-51-7}{7}{(\delta - \alpha)^2 + 4\beta\gamma = 0}
or
\Weq{e-2-51-8}{8}{(\alpha + \delta)^2 = 4\Delta.}
\NFolio{2}{197}It is easy to see that this case cannot arise if $\Theta$ has finite order.

First, if $\beta$ or $\gamma = 0$, it follows from \Go{\Here-e-2-51-7}{(7)} that we must have $\alpha = \delta$, and both can be taken $= 1$.

Now if $\Theta$ is one of the two substitutions
\[\begin{pmatrix} 1, & 0 \\ \gamma, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix},\]
then for every $\lambda$ we have
\[\Theta^\lambda = \begin{pmatrix} 1, & 0 \\ \lambda\gamma, & 1 \end{pmatrix} \text{ or } \begin{pmatrix} 1, & \lambda\beta \\ 0, & 1 \end{pmatrix},\]
as one easily finds by complete induction. Since $\beta$ and $\gamma$ cannot both be zero unless $\Theta$ is the identity substitution, $\Theta^\lambda$ cannot equal 1 for any positive $\lambda$, as it would have to if $\lambda$ were the order of $\Theta$.

But if $\beta$ is nonzero, we now take $\Delta = 1$ and, by \Go{\Here-e-2-51-8}{(8)}, $\alpha + \delta = 2$, set
\[L = \begin{pmatrix} \beta, & 0 \\ 1-\alpha, & \beta^{-1} \end{pmatrix},\]
and find
\[\begin{aligned}
L^{-1}\Theta L &= \begin{pmatrix} \beta^{-1}, & 0 \\ \alpha-1, & \beta \end{pmatrix} \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \beta, & 0 \\ 1-\alpha, & \beta^{-1} \end{pmatrix} \\
&= \begin{pmatrix} 1, & \beta^{-1} \\ 0, & 1 \end{pmatrix}.
\end{aligned}\]
Hence
\[\Theta = L \begin{pmatrix} 1, & \beta^{-1} \\ 0, & 1 \end{pmatrix} L^{-1},\]
and from this
\[\Theta^\lambda = L \begin{pmatrix} 1, & \lambda\beta^{-1} \\ 0, & 1 \end{pmatrix} L^{-1},\]
which again cannot equal 1 for any positive $\lambda$. We therefore have the theorem:

1. \emph{Each of the $n-1$ nonidentity substitutions of a group of the $n^{\text{th}}$ order has two distinct poles.}

Each nonidentity substitution of the group $G$ thus gives us two poles. But the very same value can occur as a pole of several different substitutions. If we count one of these values $h$ times when it occurs as a pole of $h$ substitutions of the group, we find that the number of poles
\NFolio{2}{198}is $2n-2$. These values will be called the \emph{poles of the group}. Counting these poles exactly gives us the most important information about the number and nature of the possible finite groups.

If the substitution coefficients $\beta, \gamma$ are zero, then $\Theta$ is a multiplicative substitution
\[\begin{pmatrix} \alpha, & 0 \\ 0, & \delta \end{pmatrix}.\]

For this substitution to have finite order, the quotient $\alpha : \delta = \varepsilon$ must be \emph{a root of unity whose order is a divisor of $n$}. We take the poles of this substitution to be $x = 0$ and $x = \infty$, which satisfy the condition
\[x = \varepsilon x.\]

By \Go{\Here-e-2-51-4}{(4)}, we can derive from $G$ an isomorphic group
\[L G L^{-1} = G'\]
by taking for $L$ any linear substitution
\[L = \begin{pmatrix} A, & B \\ C, & D \end{pmatrix}.\]
The poles of this group are found by applying the substitution $L$ to the poles of $G$. Thus if $a$ is one of the poles of $G$, then
\[a' = \frac{Aa + B}{Ca + D}\]
is the corresponding pole of $G'$.

We can choose the substitution coefficients $A, B, C, D$ so that three of the poles of $G'$ take prescribed values. For example, to make the poles $0, \infty, 1$ of $G'$ correspond to the poles $a, b, c$ of $G$, set
\[L(x) = \frac{c-b}{c-a} \, \frac{x-a}{x-b}.\]

So if $a$ and $b$ are the poles of one and the same substitution $\Theta$ of $G$, the corresponding substitution of $G'$ is multiplicative.

From this we get the theorem:

2. \emph{For every group of linear substitutions we can find a transformed group in which any one of the given substitutions,}
\NFolio{2}{199}\emph{as long as it is not the identity, corresponds to a multiplication. This determines the transforming substitution $L$ itself up to a multiplication.}

\WSec{2}{52}{The different kinds of possible groups.}{The different kinds of possible groups.}
Let $a$ be one of the poles of the group $G$, and suppose there are $\nu - 1$ elements in $G$, and no more, $\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_{\nu-1}$, such that
\Weq{e-2-52-1}{1}{a = \Theta_1(a) = \Theta_2(a) \cdots = \Theta_{\nu-1}(a).}
We shall call such a pole a $\nu$-\emph{fold pole}. It is clear, first of all, that the elements
\Weq{e-2-52-2}{2}{1, \Theta_1, \Theta_2, \ldots, \Theta_{\nu-1}}
themselves form a group, and indeed a divisor of $G$; for from
\[a = \Theta_1(a), \quad a = \Theta_2(a)\]
it follows, if we replace $a$ on the right-hand side of the second equation by the equal quantity $\Theta_1(a)$, that
\[a = \Theta_2 \Theta_1(a).\]

\emph{So $\nu$ must be a divisor of $n$}:
\Weq{}{3}{n = \nu\mu.}

We denote the group \Go{\Here-e-2-52-2}{(2)} by $Q$.

It can be proved that this group must be cyclic, that is, that it consists of the repetitions of one of its elements.

For if, following theorem 2, we send $a$ to infinity by a transformation, the substitutions \Go{\Here-e-2-52-2}{(2)} take the form:
\[x, \; \varepsilon_1 x + c_1, \; \varepsilon_2 x + c_2, \ldots, \varepsilon_{\nu-1} x + c_{\nu-1},\]
and composing two of them gives:
\[\begin{aligned}
\Theta_1 \Theta_2 &= \varepsilon_1 \varepsilon_2 x + (c_2 \varepsilon_1 + c_1) \\
\Theta^\lambda &= \varepsilon^\lambda x + c(\varepsilon^{\lambda-1} + \varepsilon^{\lambda-2} + \cdots + 1) \\
\Theta^{-1} &= \varepsilon^{-1} x - c \varepsilon^{-1}.
\end{aligned}\]

From this we conclude that all the $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ must be $\nu$th roots of unity. Moreover, no two of the $\varepsilon$ can be equal. For if, for example, $\varepsilon_1 = \varepsilon_2$, then we would have
\[\Theta_1 \Theta_2^{-1} = x + (c_1 - c_2).\]

\NFolio{2}{200}This substitution must occur in $G$, and by theorem 1 we must have $c_1 = c_2$, so $\Theta_1$ and $\Theta_2$ are identical. Thus the numbers $1,\Br  \varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ taken together must include all the $\nu^{\text{th}}$ roots of unity, and so coincide with the powers of a primitive one among them. On the other hand, all powers of any one of the quantities $\Theta$ must occur in the group \Go{\Here-e-2-52-2}{(2)}\Sic{2x232}. So if the $\varepsilon$ occurring in $\Theta$ is a primitive $\nu^{\text{th}}$ root of unity, the whole group \Go{\Here-e-2-52-2}{(2)} is exhausted by the powers of $\Theta$. Thus this group $Q$ consists of the elements
\Weq{e-2-52-4}{4}{1, \Theta, \Theta^2, \ldots, \Theta^{\nu-1}.}

If we take $\Theta$ to be a multiplicative substitution (by theorem 2), then 0 is the second pole of $\Theta$ and at the same time the second pole of all the substitutions \Go{\Here-e-2-52-4}{(4)}. This pole, too, is therefore at least \emph{$\nu$-fold}. But since the two poles of $\Theta$ can be interchanged in this argument, we get the theorems:

3. \emph{A $\nu$-fold pole determines a cyclic group $Q$ of the $\nu^{\text{th}}$ order contained in $G$.}

4. \emph{The two poles of any substitution $\Theta$ of the group $G$ are poles of the same multiplicity and are the only two poles of the group $Q$.}

By \Go{\Here-s-2-2}{\S~2} we can choose $\mu - 1$ elements
\Weq{}{5}{\psi_1, \psi_2, \ldots, \psi_{\mu-1}}
in $G$ so that $\psi_1 Q,\Br  \psi_2 Q,\Br  \ldots,\Br  \psi_{\mu-1} Q$ are the cosets of $Q$, and hence
\Weq{e-2-52-6}{6}{G = Q + \psi_1 Q + \psi_2 Q + \cdots + \psi_{\mu-1} Q.}
We now set
\Weq{}{7}{a_1 = \psi_1(a), a_2 = \psi_2(a), \ldots, a_{\mu-1} = \psi_{\mu-1}(a).}

The quantities $a_1, a_2, \ldots, a_{\mu-1}$ not only all differ from $a$ but are also distinct from one another. For if, say,
\[\psi_1(a) = \psi_2(a),\]
it would follow that
\[a = \psi_1^{-1}\psi_1(a) = \psi_1^{-1}\psi_2(a),\]
and $\psi_1^{-1}\psi_2$ would be in $Q$, and hence $\psi_2$ in $\psi_1 Q$, contrary to the assumption. It is now easy to show that these values $a_1, a_2, \ldots, a_{\mu-1}$ are all $\nu$-fold poles of the group. It is enough to show this for $a_1$.

\NFolio{2}{201}We take any one of equations \Go{\Here-e-2-52-1}{(1)},
\Weq{}{8}{a = \Theta(a),}
and in the equation
\Weq{e-2-52-9}{9}{a_1 = \psi_1(a)}
replace $a$ by the equal value $\Theta(a)$. This gives us:
\Weq{e-2-52-10}{10}{a_1 = \psi_1 \Theta(a).}

But by \Go{\Here-e-2-52-9}{(9)}, $a = \psi_1^{-1}(a_1)$, and so from \Go{\Here-e-2-52-10}{(10)} we find:
\Weq{}{11}{a_1 = \psi_1 \Theta \psi_1^{-1}(a_1).}

Since we have $\nu - 1$ distinct substitutions $\Theta$, we see from this that $a_1$ is a $\nu$-fold pole, belonging, in fact, to the group $\psi_1 Q \psi_1^{-1}$ conjugate to $Q$. For this reason we call
\Weq{e-2-52-12}{12}{a, a_1, a_2, \ldots, a_{\mu-1}}
\emph{a system of conjugate $\nu$-fold poles of $G$.}

By \Go{\Here-e-2-52-6}{(6)}, any substitution $\chi$ of $G$ can always be put in the form $\psi_i \Theta$, with $\Theta$ belonging to $Q$. It follows that $\chi(a) = \psi_i \Theta(a) = a_i$, and likewise, if we set $\psi_i \Theta \psi_k = \psi_h \Theta'$ with $\Theta'$ also belonging to $Q$, we have:
\[\chi(a_k) = \psi_i \Theta \psi_k(a) = \psi_h \Theta'(a) = a_h.\]

Moreover, two quantities $\chi(a_h), \chi(a_k)$ can be equal only if $a_h = a_k$, so we have the theorem:

5. \emph{The two sequences}
\[a, \quad a_1, \quad a_2, \quad \ldots, \quad a_{\mu-1}\]
and
\[\chi(a), \quad \chi(a_1), \quad \chi(a_2), \quad \ldots, \quad \chi(a_{\mu-1})\]
\emph{agree, apart from their order, whichever substitution of $G$ is taken for $\chi$}.

If $b$ is then a pole not in the system \Go{\Here-e-2-52-12}{(12)}, $\chi(b)$ cannot occur in \Go{\Here-e-2-52-12}{(12)} either. It follows that two systems of conjugate poles, unless they coincide completely, have no pole in common.

We can thus arrange all the poles of the group $G$ into systems of conjugate poles, and by \Go{\Here-s-2-51}{\S~51} their total number is $2n - 2$, if we count each $\nu$-fold pole $(\nu - 1)$ times.

\NFolio{2}{202}This observation puts a substantial bound on the numbers $\nu$. For we now have:
\Weq{e-2-52-13}{13}{2n - 2 = \mu(\nu - 1) + \mu'(\nu' - 1) + \mu''(\nu'' - 1) + \cdots,}
or, if we let $h$ denote the number of systems of conjugate poles and set $n = \mu \nu = \mu' \nu' = \cdots$:
\Weq{e-2-52-14}{14}{2n - 2 = nh - \mu - \mu' - \mu'' - \cdots.}

The numbers $\nu, \nu', \nu'' \ldots$ are at least 2, so
\[1 \leqq \mu \leqq \frac{n}{2}, \quad 1 \leqq \mu' \leqq \frac{n}{2}, \cdots,\]
and hence by \Go{\Here-e-2-52-14}{(14)}
\[\frac{nh}{2} \leqq 2n - 2 \leqq (n-1)h,\]
or
\[2 \leqq h \leqq 4 - \frac{4}{n}.\]

Thus $h$ can have only one of the two values 2 or 3, and we find five ways to satisfy equation \Go{\Here-e-2-52-13}{(13)}.

If, first, $h = 2$, it follows from \Go{\Here-e-2-52-14}{(14)} that
\[\mu + \mu' = 2, \quad \mu = \mu' = 1, \quad \nu = \nu' = n.\]
Thus we have:

I. \emph{Cyclotomic group} or \emph{cyclic group}:
\[\nu = \nu' = n, \quad n \text{ arbitrary.}\]
\[\Tight \mu = \mu' = 1.\]

Next, if $h = 3$, it follows from \Go{\Here-e-2-52-14}{(14)} that
\Weq{e-2-52-15}{15}{\mu + \mu' + \mu'' = n + 2.}

From this we must conclude that at least one of the numbers $\nu, \nu', \nu''$ is 2. For if they were all $\geqq 3$, then we would have
\[\mu \leqq \frac{n}{3}, \quad \mu' \leqq \frac{n}{3}, \quad \mu'' \leqq \frac{n}{3},\]
and therefore $\mu + \mu' + \mu'' \leqq n$, which contradicts \Go{\Here-e-2-52-15}{(15)}.

So if $\nu = 2$, $\mu = \dfrac{n}{2}$, it follows from \Go{\Here-e-2-52-15}{(15)} that
\Weq{e-2-52-16}{16}{\mu' + \mu'' = \frac{n}{2} + 2.}

Let us first assume that $\nu' = 2$ as well. If we then set $\nu'' = m$, it follows from \Go{\Here-e-2-52-16}{(16)} that
\[\mu'' = 2, \quad n = 2m,\]
\NFolio{2}{203}and we find a second possibility:

II. Dihedral group, $\nu = \nu' = 2,\Br  \nu'' = m,\Br  n = 2m,\Br  m \geqq 2$:
\[\mu = \mu' = m, \quad \mu'' = 2.\]

Next, if neither of the numbers $\nu', \nu''$ equals 2, one of them must equal 3. For if both are $\geqq 4$, then
\[\mu' + \mu'' \leqq \frac{n}{2},\]
which contradicts \Go{\Here-e-2-52-16}{(16)}. So if $\nu' = 3$, $\mu' = \dfrac{n}{3}$, it follows from \Go{\Here-e-2-52-16}{(16)} that
\Weq{}{17}{\mu'' = \frac{n}{6} + 2, \quad \nu'' = \frac{6n}{n+12},}
which shows that $\nu'' < 6$ must hold, so its only possible values are 3, 4, 5.

This gives us three more possible cases:

III. \emph{Tetrahedral group}: $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 3,\Br  n = 12$:
\[\mu = 6, \quad \mu' = 4, \quad \mu'' = 4.\]

IV. \emph{Octahedral group}: $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 4,\Br  n = 24$:
\[\mu = 12, \quad \mu' = 8, \quad \mu'' = 6.\]

V. \emph{Icosahedral group:} $\nu = 2,\Br  \nu' = 3,\Br  \nu'' = 5,\Br  n = 60$:
\[\mu = 30, \quad \mu' = 20, \quad \mu'' = 12.\]
This exhausts all the possibilities.

Of course, we have not yet proved that these groups, which for now we have listed under their usual names and which we bring together under the common name of the \Example{119}\emph{polyhedral groups}, actually exist, or established how much variety there is among them. It is the considerations that follow that will lead to this proof.

\WSec{2}{53}{Transformation of the substitutions of $G$ to simple forms.}{Transformation of the substitutions of G to simple forms.}
Before we proceed to set up these groups definitively, we shall derive a theorem that further restricts the possible substitutions.

\NFolio{2}{204}Suppose $a$ is a $\nu$-fold pole of the group $G$ and that
\Weq{e-2-53-1}{1}{a = \Theta(a) = \Theta^2(a)\cdots = \Theta^{\nu-1}(a).}
Then the second pole $a'$ of $\Theta$ is likewise $\nu$-fold by \Go{\Here-s-2-52}{\S~52}, 4, and we have
\Weq{e-2-53-2}{2}{a' = \Theta(a') = \Theta^2(a')\cdots = \Theta^{\nu-1}(a').}

Now if the group $G$ has more than one system of conjugate $\nu$-fold poles, then $a, a'$ may occur either in the same system or in different ones.

But if there is only \emph{one} system of $\nu$-fold poles, then $a$ and $a'$ must occur in the same system, and so there must be a substitution $\psi$ in $G$, not among the powers of $\Theta$, such that
\Weq{e-2-53-3}{3}{a' = \psi(a).}
From this, using \Go{\Here-e-2-53-1}{(1)} and \Go{\Here-e-2-53-2}{(2)}, we find:
\[\psi(a) = \Theta\psi(a), \quad a = \psi^{-1}\Theta\psi(a),\]
from which we must conclude that $\psi^{-1}\Theta\psi$ occurs among the powers of $\Theta$, and hence by \Go{\Here-e-2-53-2}{(2)} that we must also have
\[a' = \psi^{-1}\Theta\psi(a'), \quad \psi(a') = \Theta\psi(a').\]
So $\psi(a')$ is also a pole of $\Theta$, and since $\psi(a')$ cannot be $= a'$, for otherwise $a'$ would be a pole of $\psi$, which cannot be since $\psi$ is not among the powers of $\Theta$, it follows that
\Weq{e-2-53-4}{4}{\psi(a') = a.}

If we now transform the group to send the poles $a$ and $a'$ to $0$ and $\infty$, then $\Theta$ takes the form
\[\Theta(x) = \varepsilon x,\]
where $\varepsilon$ is a primitive $\nu^{\text{th}}$ root of unity, and by \Go{\Here-e-2-53-3}{(3)} and \Go{\Here-e-2-53-4}{(4)} $\psi$ must have the form
\[\psi(x) = \frac{c}{x},\]
where $c$ is a constant. By transforming the group once more, we can give the constant $c$ any value we please; for example, by transforming with the substitution of $x\sqrt{c}$ for $x$, we can give it the value $1$. Thus we have the following theorem:

1. \emph{If the group $G$ has only one system of conjugate $\nu$-fold poles, we can}
\NFolio{2}{205}\emph{transform the group so that it contains the two substitutions}
\[\Theta = \varepsilon x, \quad \psi = \frac{c}{x},\]
\emph{where $\varepsilon$ denotes a primitive $\nu^{\text{th}}$ root of unity and $c$ can have any prescribed value, for example $1$.}

In the cases listed in \Go{\Here-s-2-52}{\S~52}, the assumption of this theorem is always met for one of the distinct values of $\nu$, except for the cyclic group and the dihedral group with $m = 2$.

Finally, we prove the following theorem:

2. \emph{If $a, a'$ are the poles of a substitution $\Theta$ of $G$, then the poles conjugate to $a$ and $a'$,}
\[b = \chi(a), \quad b' = \chi(a'),\]
\emph{where $\chi$ is any substitution of $G$, are the two poles of one and the same substitution, namely the substitution $\chi\Theta\chi^{-1}$.}

A glance at the equations makes this clear at once:
\[\begin{aligned}
a &= \Theta(a), & \chi\Theta\chi^{-1}\chi(a) &= \chi\Theta(a) = \chi(a) \\
a' &= \Theta(a'), & \chi\Theta\chi^{-1}\chi(a') &= \chi\Theta(a') = \chi(a').
\end{aligned}\]

\WSec{2}{54}{The fundamental forms.}{The fundamental forms.}
To finish constructing all the finite groups $G$, we need to take a closer look at the invariants of the corresponding groups of binary substitutions.

So alongside the linear fractional substitutions
\Weq{e-2-54-1}{1}{y = \frac{\alpha x + \beta}{\gamma x + \delta},}
which we denoted by $A'''$ in \Go{\Here-s-2-49}{\S~49}, we must also consider the binary substitutions
\Weq{e-2-54-2}{2}{(y_1, y_2) = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}(x_1, x_2),}
\NFolio{2}{206}which we denoted there by $A''$ and which lead back to substitution \Go{\Here-e-2-54-1}{(1)} if we set $y_1 : y_2 = y$, $x_1 : x_2 = x$. In \Go{\Here-e-2-54-2}{(2)} we always assume
\Weq{}{3}{\alpha\delta - \beta\gamma = 1,}
but the two substitutions
\[\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}, \quad
\begin{pmatrix}-\alpha, & -\beta \\ -\gamma, & -\delta\end{pmatrix}\]
are taken to be identical.

There can be no misunderstanding if we use the same symbol, such as
\[\Theta = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix},\]
for both kinds of substitution, since the rule for composition is then exactly the same for both.

Now if
\Weq{}{4}{a, a_1, a_2, \ldots, a_{\mu-1}}
is a system of conjugate poles of the group $G$, then
\Weq{e-2-54-5}{5}{f(x) = (x-a)(x-a_1)\cdots(x-a_{\mu-1})}
is an integral function of the $\mu^{\text{th}}$ degree whose roots are those conjugate poles. This function $f(x)$ has the following property:

If we take any substitution of the group $G$,
\[\psi(x) = \frac{\alpha x + \beta}{\gamma x + \delta},\]
then the roots of the function
\Weq{e-2-54-6}{6}{(\gamma x + \delta)^{\mu} f[\psi(x)]}
are the quantities $\psi^{-1}(a),\Br  \psi^{-1}(a_1),\Br  \ldots,\Br  \psi^{-1}(a_{\mu-1})$. But apart from their order these coincide, by \Go{\Here-s-2-52}{\S~52}, 5, with the quantities $a, a_1, a_2, \ldots, a_{\mu-1}$, so equations \Go{\Here-e-2-54-5}{(5)} and \Go{\Here-e-2-54-6}{(6)} can differ only by a constant factor. If we therefore set
\Weq{}{7}{x_2^{\mu} f\left(\frac{x_1}{x_2}\right) = f(x_1, x_2),}
the form $f$ remains unchanged, apart from a constant factor, when any substitution of the group $G$ is applied to $(x_1, x_2)$.

So by the definition in \Go{\Here-s-2-40}{\S~40}, 2, $f(x_1, x_2)$ is an \emph{invariant of the group} $G$, and we have the theorem:

\NFolio{2}{207}1. \emph{Each system of conjugate poles of the group $G$ has a corresponding invariant form whose degree is equal to the number of poles in the system and whose roots are precisely those poles.}

We denote the invariant forms belonging to the different systems of conjugate poles by $f_1, f_2, \ldots$. Their degrees are $\mu, \mu', \ldots$, and we shall call them the \Example{57}fundamental forms of the group.

Now suppose $F(x_1, x_2)$ is \emph{any} invariant form of the group $G$ and $f(x, y)$ is a fundamental form, and suppose $F(x, 1) = 0$ and $f(x, 1) = 0$ have a common root. Then all the roots of $f = 0$ must also be roots of $F = 0$. For by assumption the two functions $F(x, 1)$ and $F[\psi(x), 1]$ have the same roots. So if $F(a, 1) = 0$, then $F[\psi(a), 1] = F(a_1, 1) = 0$ as well. Thus we have the following theorem:

2. \emph{If an invariant form $F(x_1, x_2)$ belonging to $G$ has a divisor in common with one of the fundamental forms $f(x_1, x_2)$, then $F(x_1, x_2)$ is divisible by $f(x_1, x_2)$.}

If $F(x_1, x_2)$ is an invariant form of the group $G$, and $\xi$ is a root of the equation $F(x, 1) = 0$, then as $\psi$ ranges over the elements of the group $G$, all $n$ quantities $\psi(\xi)$ are also roots of the same equation. So if the degree of $F$ is lower than the order of the group, these quantities cannot all be distinct, and for some two distinct substitutions $\chi, \psi$ of $G$ it follows that
\[\chi(\xi) = \psi(\xi),\]
or
\[\xi = \chi^{-1}\psi(\xi).\]
That is, $\xi$ must occur among the poles of the group $G$, and so by theorem 2, $F$ is divisible by one of the fundamental forms. Since we can reason in the same way about the quotient of the division, it follows that:

3. \emph{An invariant form $F$ of the group $G$ whose degree is lower than the order of the group is, apart from a constant factor, a product of powers of the fundamental forms.}

\NFolio{2}{208}Here we have assumed throughout that the coefficients of $F(x_1, x_2)$ are not all zero. If we drop this assumption, then, we can also state theorem 3 this way:

4. \emph{If $F(x_1, x_2)$ is an invariant form of the group $G$ whose degree is lower than the order of $G$, and cannot be expressed as a product of the fundamental forms, then $F(x_1, x_2)$ must vanish identically.}

\UnitStart{c-2-8}{2}{Chapter 8. The polyhedral groups.}{Volume II, Chapter 8}
\NextFolio{2}{209}\ChapterHead{Eighth Chapter.}{The polyhedral groups.}
\WSec{2}{55}{The cyclic groups and the dihedral groups.}{The cyclic groups and the dihedral groups.}
We now go on to apply the general principles to the actual construction of the various polyhedral groups, first of all, then, to show that the types of these groups found possible in \Go{\Here-s-2-52}{\S~52} all exist.

For cyclic groups of the $n^{\text{th}}$ order, we have only two systems of conjugate poles, each of which contains just one pole counted $(n-1)$ times. These two poles must therefore be the common poles of all the substitutions of the group, and by \Go{\Here-s-2-51}{\S~51}, 2, can be taken to be $0$ and $\infty$. We then have just the two linear fundamental forms
\Weq{}{1}{f_1 = x_1, \quad f_2 = x_2.}

All the substitutions of the group are multiplicative, and the multiplier must be an $n^{\text{th}}$ root of unity. They must therefore have the form
\Weq{}{2}{x, \varepsilon x, \varepsilon^2 x, \ldots, \varepsilon^{n-1} x,}
if $\varepsilon$ is a primitive $n^{\text{th}}$ root of unity.

So for every $n$ we do indeed get a cyclic group, which we shall denote by $C_n$:
\Weq{}{3}{C_n = 
, \quad r = 0, 1, \ldots, n-1,}
or, written with determinant $1$:
\Weq{}{4}{C_n = %
.}

\NFolio{2}{210}In the dihedral group of order $n = 2m$, which we shall denote by $D_m$, we have, by \Go{\Here-s-2-52}{\S~52}, II\Sic{2x233}, two systems of $m$ conjugate twofold poles each and one system of two conjugate $m$-fold poles. By the theorem in \Go{\Here-s-2-53}{\S~53} the latter must therefore be the poles of a substitution. If we make them coincide with $0$ and $\infty$, we get the fundamental form of the second degree:
\[f_1 = x_1 x_2.\]

But this can be an invariant form of the group only if all the substitutions fall into one of the two forms
\[%
,\]
and in these $\alpha:\delta$ and $\beta:\gamma$\Sic{2x234} must be $m^{\text{th}}$ roots of unity. We thus get the substitutions of the group, with $\varepsilon$ a primitive $m^{\text{th}}$ root of unity:
\[x, \varepsilon x, \varepsilon^2 x, \ldots, \varepsilon^{m-1} x\]
\[\Tight \frac{1}{x}, \frac{\varepsilon}{x}, \frac{\varepsilon^2}{x}, \cdots, \frac{\varepsilon^{m-1}}{x},\]
that is,
\Weq{}{5}{D_m = %
,}
or, written with determinant $+1$:
\Weq{}{6}{D_m = %
, \quad r = 0, 1, \ldots, m-1.}

We see at once that these substitutions really do form a group.

Besides $0$ and $\infty$, we also have, from the equations
\[x = \frac{\varepsilon^h}{x},\]
the poles $\pm \varepsilon^{\frac{1}{2}h}$, which give us the two further fundamental forms of the $m^{\text{th}}$ degree:
\Weq{}{7}{f_2 = x_1^m + x_2^m, \quad f_3 = x_1^m - x_2^m.}

This shows that the dihedral groups and the cyclic groups are quite distinct, since their fundamental forms have different degrees.

\NFolio{2}{211}Transforming the dihedral group $D_m$ by the substitution
\[%
\]
changes it into
\[%
,\]
or into
\[\begin{gathered}
x, \; \varepsilon x, \; \varepsilon^2 x, \; \ldots, \; \varepsilon^{m-1} x\\[4pt]
\dfrac{-1}{x}, \; \dfrac{-\varepsilon}{x}, \; \dfrac{-\varepsilon^2}{x}, \; \cdots, \; \dfrac{-\varepsilon^{m-1}}{x},
\end{gathered}\]
and the fundamental forms for this representation are:
\[f_1 = x_1 x_2, \quad f_2 = x_1^m + i^m x_2^m, \quad f_3 = x_1^m - i^m x_2^m.\]

The dihedral group $D_m$ contains the cyclic group $C_m$ as a divisor, and indeed $C_m$ is a \emph{normal divisor} of $D_m$.

Transformation by any multiplicative substitution
\[%
\]
leaves $C_m$ unchanged, while the substitutions of $D_m$ not in $C_m$ change their form; for we have:
\[\begin{gathered}
%
.
\end{gathered}\]

But apart from such a multiplicative substitution the group $D_m$ is completely determined by the group $C_m$ it contains. For if we set
\[D_m = C_m + \varphi C_m,\]
where we have put
\[\varphi = %
,\]
then, since $C_m$ must be a normal divisor of $D_m$, we must have $\varphi C_m = C_m \varphi$; that is, for each exponent $r$ we must be able to find an exponent $s$, and conversely, such that
\[%
.\]

If $\beta$ and $\gamma = 0$, then $\varphi$ itself would have the form $\varepsilon x$, with $\varepsilon$ a $2m^{\text{th}}$ root of unity, and $D_m$ would thus be a cyclic group, not a dihedral group. But if $\beta$ or $\gamma$ is nonzero, it follows that $\varepsilon^s = \varepsilon^{-r}$ and $\alpha = \delta = 0$, so that
\[\varphi = %
,\]
which can be brought to the form $%
$ by a multiplicative transformation.

Among the dihedral groups, special mention should be made of the group $D_2$, which has three systems of two twofold poles each. It consists of the four substitutions
\[%
\]
and is called the \Example{171}\emph{four-group}.

\WSec{2}{56}{The tetrahedral group.}{The tetrahedral group.}
In the tetrahedral group, by \Go{\Here-s-2-52}{\S~52}, III, we have a system of six conjugate twofold poles. By \Go{\Here-s-2-53}{\S~53} we can therefore assume that the two substitutions
\[\Theta(x) = -x, \quad \psi(x) = \frac{1}{x}\]
occur in the group, and consequently so does
\[\psi_1(x) = \psi\,\Theta(x) = -\frac{1}{x}.\]

The two substitutions $\psi$ and $\psi_1$ give the poles $\pm 1$ and $\pm i$. Since $\psi$ and $\psi_1$ are of the $2^{\text{nd}}$ order and the only poles that occur in $G$ are twofold or threefold, these must be among the twofold poles (\Go{\Here-s-2-52}{\S~52}, 3). The substitution $\Theta(x)$ gives the twofold poles $0, \infty$. Thus the equation that determines the twofold poles is $x(x^4-1) = 0$, and we get the first fundamental form, of the $6^{\text{th}}$ degree:
\Weq{e-2-56-1}{1}{f(x_1, x_2) = x_1 x_2 (x_1^4 - x_2^4).}

\NFolio{2}{213}To find the remaining substitutions of the group, we note that by the theorem in \Go{\Here-s-2-53}{\S~53}, 2, if we take $\pm 1$ for $a, a'$ and $0, \infty$ for $b, b'$, we can infer that there is a substitution $\chi$ in $G$ that satisfies the conditions
\[\chi(-1) = 0, \quad \chi(+1) = \infty,\]
and hence that $\chi$ must have the form
\Weq{e-2-56-2}{2}{\chi = \lambda\,\frac{x+1}{x-1},}
where $\lambda$ is a constant factor.

If we substitute the six conjugate poles $0, \infty, +1, -1,$ $+i, -i$ into $\chi$, we must get the same values in a different order (\Go{\Here-s-2-52}{\S~52}, 5). Now these values are
\[-\lambda,\ \lambda,\ \infty,\ 0,\ -\lambda i,\ \lambda i.\]

Thus $\lambda = \pm 1$ or $= \pm i$ must hold. The value $\pm 1$ is not admissible, for then
\[\chi(i) = \mp i, \quad \Theta\chi(i) = \pm i,\]
and so $\pm i$ would be poles of either $\chi$ or $\Theta\chi$, though they are only twofold and are the poles of $\Theta\psi$. Thus $\lambda = \pm i$ is necessary, and we can take the upper sign without loss of generality, because the lower sign then corresponds to the substitution $\Theta\chi$. Hence
\[\chi(x) = i\,\frac{x+1}{x-1}.\]

From this we find
\[\chi^2(x) = \frac{x+i}{x-i}, \quad \chi^3(x) = x,\]
and we get the 12 substitutions:
\Weq{e-2-56-3}{3}{\begin{array}{cccc}
1, & \Theta, & \psi, & \Theta\psi \\
\chi, & \Theta\chi, & \psi\chi, & \Theta\psi\chi \\
\chi^2, & \Theta\chi^2, & \psi\chi^2, & \Theta\psi\chi^2,
\end{array}}
or
\Weq{e-2-56-4}{4}{\pm x,\ \pm\frac{1}{x},\ \pm i\,\frac{x+1}{x-1},\ \pm i\,\frac{x-1}{x+1},\ \pm\frac{x+i}{x-i},\ \pm\frac{x-i}{x+i}.}

That these substitutions really do form a group, the \emph{tetrahedral group}, whose generating elements are $\Theta, \psi, \chi$, follows from
\Weq{e-2-56-5}{5}{\chi\Theta = \Theta\psi\chi,\ \chi^2\Theta = \psi\chi^2,\ \psi\Theta = \Theta\psi,\ \chi\psi = \Theta\chi,\ \chi^2\psi = \Theta\psi\chi^2,}
\NFolio{2}{214}which, using $\Theta^2 = \psi^2 = \chi^3 = 1$, can be derived from the three relations
\[\psi\Theta = \Theta\psi, \quad \chi\Theta = \Theta\psi\chi, \quad \chi\psi = \Theta\chi.\]

It also follows from \Go{\Here-e-2-56-5}{(5)} that the four-group
\Weq{}{6}{1,\ \Theta,\ \psi,\ \Theta\psi}
is a \emph{normal divisor} of the tetrahedral group.

The substitutions of the tetrahedral group can be written in either of the two forms
\[\chi^\lambda \psi^\mu \Theta^\nu, \quad \Theta^\nu \psi^\mu \chi^\lambda,\]
\[\Tight \lambda = 0, 1, 2, \quad \mu = 0, 1, \quad \nu = 0, 1.\]

To find the two fundamental forms of the fourth order $\Phi_1, \Phi_2$ belonging to the threefold poles, we can either compute the poles still missing from \Go{\Here-e-2-56-4}{(4)}\Sic{2x235} or proceed as follows:

Since the fundamental forms $\Phi_1, \Phi_2$ must admit the substitutions $\Theta$ and $\psi$ and cannot be divisible by $x_1$ and $x_2$, they can only be of the following form:
\[\begin{aligned}
\Phi_1 &= x_1^4 + m_1 x_1^2 x_2^2 + x_2^4 \\
\Phi_2 &= x_1^4 + m_2 x_1^2 x_2^2 + x_2^4,
\end{aligned}\]
where $m_1, m_2$ are constants still to be determined. But if we form the Hessian covariant of $\Phi_1$, then by \Go{\Here-s-2-40}{\S~40}, 4, we get an invariant of the group:
\[\frac{1}{12}\left[\frac{\partial^2 \Phi_1}{\partial x_1^2}\,\frac{\partial^2 \Phi_1}{\partial x_2^2} - \left(\frac{\partial^2 \Phi_1}{\partial x_1\,\partial x_2}\right)^2\right] = 2m_1(x_1^4+x_2^4) + (12-m_1^2)\,x_1^2 x_2^2.\]

Since there are no other fundamental forms of the fourth order, this form can only agree with either $\Phi_1$ or $\Phi_2$ (apart from a constant factor). So we must have
\[\frac{12-m_1^2}{2m_1} = m_1 \ \text{or}\ m_2.\]
But the first assumption gives $m_1 = \pm 2$. Then $\Phi_1$ would be a square, which cannot be. So the only possibility left is:
\[m_1^2 + 2m_1 m_2 = 12,\]
and likewise from $\Phi_2$:
\[m_2^2 + 2m_1 m_2 = 12,\]
so that
\[m_1 = -m_2 = \pm 2\sqrt{-3}.\]
\NFolio{2}{215}And the two fundamental forms are:
\Weq{e-2-56-7}{7}{\begin{aligned}
\Phi_1 &= x_1^4 + 2\sqrt{-3}\,x_1^2 x_2^2 + x_2^4 \\
\Phi_2 &= x_1^4 - 2\sqrt{-3}\,x_1^2 x_2^2 + x_2^4.
\end{aligned}}

We can derive a relation between the three fundamental forms $f, \Phi_1, \Phi_2$ by eliminating $x_1, x_2$. From \Go{\Here-e-2-56-7}{(7)} we find
\[2(x_1^4+x_2^4) = \Phi_1 + \Phi_2\]
and
\[4\sqrt{-3}\,x_1^2 x_2^2 = \Phi_1 - \Phi_2,\]
and from \Go{\Here-e-2-56-1}{(1)} we find
\[f^2 = x_1^2 x_2^2 (x_1^4+x_2^4)^2 - 4x_1^6 x_2^6,\]
from which we easily compute
\Weq{}{8}{12\sqrt{-3}\,f^2 = \Phi_1^3 - \Phi_2^3.}

Written with determinant 1, the substitutions $\Theta, \psi, \chi$ take the form
\Weq{e-2-56-9}{9}{\begin{pmatrix} i, & 0 \\ 0, & -i \end{pmatrix},\quad
\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix},\quad
\begin{pmatrix} \dfrac{1-i}{2}, & \dfrac{1-i}{2} \\[6pt] -\dfrac{1+i}{2}, & \dfrac{1+i}{2} \end{pmatrix},}
and from the conditions in \Go{\Here-s-2-50}{\S~50} it follows that the corresponding group of orthogonal ternary substitutions is real.

If we apply the substitutions \Go{\Here-e-2-56-9}{(9)} with determinant 1 to the fundamental form $f(x_1, x_2)$, a very simple calculation shows \emph{that the fundamental form $f$ is an absolute invariant} of the binary group $G$.

The Hessian determinant of $f$ has the same property:
\[\begin{aligned}
H &= -\frac{1}{25}\left[f''(x_1,x_1)\,f''(x_2,x_2) - f''(x_1,x_2)^2\right] \\
&= (x_1^4+x_2^4)^2 + 12\,x_1^4 x_2^4.
\end{aligned}\]
It is nothing but the product of the two functions $\Phi_1, \Phi_2$, whereas the functions $\Phi_1$ and $\Phi_2$ themselves acquire a cube root of unity as a factor under the third substitution in \Go{\Here-e-2-56-9}{(9)}.

\NextFolio{2}{216}\WSec{2}{57}{The octahedral group.}{The octahedral group.}
In the octahedral group there is a system of six conjugate fourfold poles. We therefore have a substitution of the $4^{\text{th}}$ order whose period
\[1, \ \Theta, \ \Theta^2, \ \Theta^3, \ \Theta^4 = 1\]
gives a pair of these conjugate fourfold poles. By \Go{\Here-s-2-53}{\S~53}, 1, we can take the substitutions
\Weq{}{1}{\Theta(x) = ix, \quad \psi(x) = \frac{1}{x},}
to be in the group, and we have
\Weq{e-2-57-2}{2}{\psi^2 = 1, \quad \Theta\psi = \psi\Theta^3, \quad \Theta^2\psi = \psi\Theta^2, \quad \Theta^3\psi = \psi\Theta.}

The fundamental form of the $6^{\text{th}}$ degree belonging to the system of fourfold poles must remain unchanged up to a constant factor under the substitutions $\Theta$ and $\psi$, and in addition it must contain the factor $x_1x_2$, so it must be of one of the two forms
\[x_1x_2(x_1^4 - x_2^4), \quad x_1x_2(x_1^4 + x_2^4).\]

It makes no difference which of the two assumptions we pursue, since one goes over into the other by substituting $\sqrt{i}\,x_2$ for $x_2$\Sic{2x236}, which amounts to passing to a transformed group. If we take
\Weq{e-2-57-3}{3}{f(x_1, x_2) = x_1x_2(x_1^4 - x_2^4)}
as the fundamental form of the $6^{\text{th}}$ degree, then the six fourfold poles are
\Weq{}{4}{0, \ \infty, \ 1, \ -1, \ i, \ -i.}

Now by \Go{\Here-s-2-53}{\S~53}, 2, there must be a substitution $\chi$ in $G$ such that
\[\chi(-1) = 0, \quad \chi(+1) = \infty,\]
and if we determine the constant factor as for the tetrahedral group [\Go{\Here-e-2-56-2}{\S~56, (2)}], we find
\Weq{}{5}{\chi(x) = i\,\frac{x+1}{x-1}.}

From this we get
\[\chi^2(x) = \frac{x+i}{x-i}, \quad \chi^3(x) = x,\]
\NFolio{2}{217}and the relations
\Weq{e-2-57-6}{6}{\begin{gathered}\Theta\chi = \chi^2\psi\Theta^3, \quad \Theta^2\chi = \chi\psi, \quad \Theta^3\chi = \chi^2\Theta \\
\psi\chi = \chi\psi\Theta^2, \quad \psi\chi^2 = \chi^2\Theta^2.\end{gathered}}

These relations together with \Go{\Here-e-2-57-2}{(2)} show that the substitutions
\Weq{e-2-57-7}{7}{\chi^{\lambda}\psi^{\mu}\Theta^{\nu}, \quad \lambda = 0, 1, 2; \quad \mu = 0, 1; \quad \nu = 0, 1, 2, 3}
do indeed form a group, because with their help we can put every substitution of the form
\[\chi^{\lambda}\psi^{\mu}\Theta^{\nu}\chi, \quad \chi^{\lambda}\psi^{\mu}\Theta^{\nu}\psi,\]
and hence, by repetition, every substitution of the form
\[\chi^{\lambda}\psi^{\mu}\Theta^{\nu}\,\chi^{\lambda'}\psi^{\mu'}\Theta^{\nu'},\]
into the form \Go{\Here-e-2-57-7}{(7)}. The group can be written explicitly in the form
\Weq{e-2-57-8}{8}{i^{\nu}x, \quad \frac{i^{\nu}}{x}, \quad i^{\nu}\,\frac{x - i^{\nu'}}{x + i^{\nu'}}, \quad \nu, \nu' = 0, 1, 2, 3}
and is of the $24^{\text{th}}$ order. It is the \emph{octahedral group}.

The group has a normal divisor of the $12^{\text{th}}$ order, which can be written in the form $\chi^{\lambda}\psi^{\mu}\Theta^{2\nu}$ and is a tetrahedral group.

The representation becomes simpler in one respect if we introduce, in place of $\psi$, a new element
\Weq{}{9}{\omega = \psi\Theta = \frac{-i}{x},}
which, like $\psi$, is of the second order. The group can then be represented by
\[\chi^{\lambda}\omega^{\mu}\Theta^{\nu},\]
and the following relations take the place of \Go{\Here-e-2-57-2}{(2)} and \Go{\Here-e-2-57-6}{(6)}:
\[\omega\chi = \chi^2\omega, \quad \omega\chi^2 = \chi\omega\]
\Weq{e-2-57-10}{10}{\Tight \begin{gathered}\Theta\chi = \chi^2\omega\Theta^2, \; \Theta^2\chi = \chi\omega\Theta^3, \; \Theta^3\chi = \chi^2\Theta, \; \Theta^2\chi^2 = \chi^2\omega\Theta \\
\Theta\omega = \omega\Theta^3, \quad \Theta^2\omega = \omega\Theta^2, \quad \Theta^3\omega = \omega\Theta.\end{gathered}}

But all these relations follow from the four
\Weq{e-2-57-11}{11}{\omega\chi = \chi^2\omega, \quad \Theta\omega = \omega\Theta^3, \quad \Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3,}
together with the formulas that express the orders:
\Weq{}{12}{\chi^3 = 1, \quad \omega^2 = 1, \quad \Theta^4 = 1.}
\NFolio{2}{218}For we find first, from the second of relations \Go{\Here-e-2-57-11}{(11)}:
\[\Theta^2\omega = \Theta\omega\Theta^3 = \omega\Theta^2, \quad \Theta^3\omega = \Theta\omega\Theta^2 = \omega\Theta;\]
then, from the last of \Go{\Here-e-2-57-11}{(11)}:
\[\Theta^3\chi = \Theta\chi\omega\Theta^3 = \chi^2\omega\Theta^2\omega\Theta^3 = \chi^2\Theta;\]
and further:
\[\omega\chi^2 = \chi^2\omega\chi = \chi\omega,\]
\[\Tight \Theta^2\chi^2 = \chi\omega\Theta^3\chi = \chi\omega\chi^2\Theta = \chi^2\omega\Theta.\]

If we now have any three elements $\chi$, $\omega$, $\Theta$ that can be composed according to some rule, with $\chi$ of the third order, $\omega$ of the second, and $\Theta$ of the fourth, then from the fact that relations \Go{\Here-e-2-57-11}{(11)} hold it follows that the elements $\chi^{\lambda}\omega^{\mu}\Theta^{\nu}$ form a group of the $24^{\text{th}}$ order isomorphic to the octahedral group. It only remains to show that these assumptions imply that the 24 elements $\chi^{\lambda}\omega^{\mu}\Theta^{\nu}$ are all distinct. Suppose we had
\[\chi^{\lambda}\omega^{\mu}\Theta^{\nu} = \chi^{\lambda'}\omega^{\mu'}\Theta^{\nu'}.\]
It would follow that
\[\chi^{\lambda - \lambda'} = \omega^{\mu'}\Theta^{\nu' - \nu}\omega^{-\mu},\]
and by \Go{\Here-e-2-57-11}{(11)} that
\[\chi^{\lambda - \lambda'} = \omega^{\mu' - \mu}\Theta^{\pm(\nu - \nu')}.\]

But it follows from \Go{\Here-e-2-57-11}{(11)} that $\omega\Theta$, $\omega\Theta^2$, $\omega\Theta^3$ are of the second order, and since $\chi$ is of the third order, this relation can hold only when $\lambda - \lambda'$ is divisible by 3, $\mu - \mu'$ by 2, and $\nu - \nu'$ by 4, so that $\chi^{\lambda} = \chi^{\lambda'}$, $\omega^{\mu} = \omega^{\mu'}$, $\Theta^{\nu} = \Theta^{\nu'}$.

By the relation
\[\omega = \chi\Theta\chi\Theta^2,\]
which follows from \Go{\Here-e-2-57-10}{(10)}, we can form $\omega$ from $\chi$ and $\Theta$, and hence we can take $\chi$ and $\Theta$ as \emph{generating substitutions} of the group.

The two fundamental forms still missing, of the eighth and twelfth degrees, are very easy to find if we first form the Hessian covariant of $f$.

This gives the fundamental form of the eighth degree:
\Weq{}{13}{W = x_1^8 + 14\,x_1^4x_2^4 + x_2^8,}
and if we form the functional determinant of $f$ and $W$, which is again a covariant of $f$ (Vol.~I, \Go{\Here-s-1-59}{\S~59}, 60), we get the fundamental form of the twelfth degree:
\Weq{}{14}{K = x_1^{12} - 33\,x_1^8x_2^4 - 33\,x_1^4x_2^8 + x_2^{12}.}

\NFolio{2}{219}The roots of $f$ correspond to the six vertices of the octahedron or the six faces of the cube; the roots of $W$ to the eight faces of the octahedron or the eight vertices of the cube; and the roots of $K$ to the 12 edges of both the octahedron and the cube (cf. \Go{\Here-s-2-48}{\S~48}).

If we write the forms $W$, $K$ as follows:
\[W = (x_1^4 + x_2^4)^2 + 12\,x_1^4x_2^4, \quad K = (x_1^4 + x_2^4)^3 - 36\,x_1^4x_2^4(x_1^4 + x_2^4),\]
the identity relating the three functions $f$, $W$, $K$ is easy to derive:
\Weq{}{15}{W^3 - K^2 = 108\,f^4.}

The octahedral group, as we see, contains the tetrahedral group and comes from it by adding the single substitution $\Theta(x) = ix$. So the fundamental forms of the octahedron are also invariant forms of the tetrahedron, and indeed the forms $f$ of the tetrahedron and the octahedron coincide exactly, and we have $W = \Phi_1\Phi_2$ and
\[K = \tfrac{1}{2}(\Phi_1^3 + \Phi_2^3), \quad (\S\,56).\]

Written with determinant 1, the two generating substitutions of the octahedral group are:
\[\Theta = \begin{pmatrix} \sqrt{i}, & 0 \\ 0, & \dfrac{1}{\sqrt{i}} \end{pmatrix}, \quad
\chi = \begin{pmatrix} \dfrac{1}{\sqrt{2i}}, & \dfrac{1}{\sqrt{2i}} \\[6pt] \dfrac{1}{i\sqrt{2i}}, & \dfrac{-1}{i\sqrt{2i}} \end{pmatrix},\]
where we are to set $\sqrt{2i} = 1 + i$.

Now under the substitution $\Theta$ the form $f(x_1, x_2)$ \emph{changes} its \emph{sign}, as formula \Go{\Here-e-2-57-3}{(3)} shows at once. Applying $\chi$ changes the linear factors of $f$ as follows:
\[\begin{gathered}
x_1, \quad x_2, \quad x_1 + x_2, \quad x_1 - x_2, \quad x_1 + ix_2, \quad x_1 - ix_2 \\
\frac{x_1 + x_2}{\sqrt{2i}}, \quad \frac{x_1 - x_2}{i\sqrt{2i}}, \quad -i(x_1 + ix_2), \quad (x_1 - ix_2), \quad \frac{2x_1}{\sqrt{2i}}, \quad \frac{2x_2}{\sqrt{2i}},
\end{gathered}\]
and from this we see that $f(x_1, x_2)$ \emph{remains unchanged} under the substitution $\chi$. This determines at the same time how the form $f$ changes under all the other octahedral substitutions.

The Hessian covariant $W$ of $f$ remains unchanged when $f$ is replaced by $-f$, and so $W$ remains absolutely unchanged under the
\NFolio{2}{220}octahedral substitutions, whereas $K$ undergoes the same changes of sign as $f$.

\WSec{2}{58}{The icosahedral group.}{The icosahedral group.}
Since in the icosahedral group we have only one system of conjugate fivefold poles, we can (\Go{\Here-s-2-53}{\S~53}, 1) take the two substitutions
\Weq{e-2-58-1}{1}{\Theta(x) = \varepsilon x, \quad \psi(x) = \frac{-1}{x}}
to be in this group, where $\varepsilon$ denotes a primitive fifth root of unity. Here we take the substitution $\psi$ in the form $-1:x$, as we are free to do, because it makes the formulas simpler. Since the fundamental form of the $12^{\text{th}}$ degree belonging to the system of fivefold poles admits the substitutions \Go{\Here-e-2-58-1}{(1)}, it must have the form
\Weq{}{2}{f(x_1,x_2) = x_1x_2(x_1^{10} + m\,x_1^5x_2^5 - x_2^{10}),}
and it remains to determine the constant factor $m$. The other two fundamental forms are of the $20^{\text{th}}$ and $30^{\text{th}}$ degrees. Now by the theorem in \Go{\Here-s-2-54}{\S~54}, 4, we can determine $m$ if we can form a covariant of $f(x)$ of degree lower than 60 that cannot be expressed as a product of powers of three functions of the $12^{\text{th}}$, $20^{\text{th}}$, and $30^{\text{th}}$ degrees; by the theorem just cited, it must vanish identically.

Now it is easy to form a covariant of $f$ of the $16^{\text{th}}$ degree if we take the fourth polar of the form $f(x_1,x_2)$, as in Vol.~I, \Go{\Here-s-1-60}{\S~60}:
\[12\cdot 11\cdot 10\cdot 9\;P_4(x,\xi) = u_0\xi_1^4 + u_1\xi_1^3\xi_2 + u_2\xi_1^2\xi_2^2 + u_3\xi_1\xi_2^3 + u_4\xi_2^4,\]
where
\[u_0 = \frac{\partial^4 f}{\partial x_1^4}, \quad u_1 = 4\,\frac{\partial^4 f}{\partial x_1^3\,\partial x_2}, \quad u_2 = 6\,\frac{\partial^4 f}{\partial x_1^2\,\partial x_2^2}\]
and
\[u_3 = 4\,\frac{\partial^4 f}{\partial x_1\,\partial x_2^3}, \quad u_4 = \frac{\partial^4 f}{\partial x_2^4}.\]
From this we get a covariant of $f$ of the $16^{\text{th}}$ degree as
\NFolio{2}{221}the first invariant of the form that is biquadratic in the variables $\xi_1, \xi_2$, namely (Vol.~I, \Go{\Here-s-1-64}{\S~64}):
\Weq{e-2-58-3}{3}{u_2^2 - 3\,u_1u_3 + 12\,u_0u_4.}

But since a form of the $16^{\text{th}}$ degree cannot be expressed as a product of forms of the $12^{\text{th}}$, $20^{\text{th}}$, and 30th degrees, this covariant must vanish identically. Here we have
\[u_0 = 11\cdot 10\cdot 9\cdot 8\,x_1^7x_2 + 6\cdot 5\cdot 4\cdot 3\,m\,x_1^2x_2^6,\]
\[\Tight u_1 = 4\cdot 11\cdot 10\cdot 9\,x_1^8 + 4\cdot 6\cdot 5\cdot 4\cdot 6\,m\,x_1^3x_2^5,\]
\[\Tight u_2 = 6^3\cdot 5^2\,m\,x_1^4x_2^4,\]
\[\Tight u_3 = -4\cdot 11\cdot 10\cdot 9\,x_2^8 + 4\cdot 6\cdot 5\cdot 4\cdot 6\,m\,x_2^3x_1^5,\]
\[\Tight u_4 = -11\cdot 10\cdot 9\cdot 8\,x_2^7x_1 + 6\cdot 5\cdot 4\cdot 3\,m\,x_2^2x_1^6,\]
and if we form the covariant \Go{\Here-e-2-58-3}{(3)} from these and set the coefficient of $x_1^8x_2^8$ equal to 0, we find $m = \pm 11$. Both numbers are admissible here. One assumption is reduced to the other by interchanging $x_1$ with $-x_1$, that is, by a transformation of the group. So we set:
\Weq{}{4}{f(x_1,x_2) = x_1x_2(x_1^{10} + 11\,x_1^5x_2^5 - x_2^{10}).}

The ten fivefold poles still missing are thus found by solving the equation
\[x^{10} + 11\,x^5 - 1 = 0,\]
which gives
\[x^5 = \frac{-11 \pm 5\sqrt5}{2} = \left(\frac{-1 \pm \sqrt5}{2}\right)^5.\]
So if we set
\Weq{e-2-58-5}{5}{\begin{aligned}
\omega &= \varepsilon + \varepsilon^4 = 2\cos\frac{2\pi}{5} = \frac{-1+\sqrt5}{2} \\
\omega' &= \varepsilon^2 + \varepsilon^3 = 2\cos\frac{4\pi}{5} = \frac{-1-\sqrt5}{2},
\end{aligned}}
so that
\Weq{e-2-58-6}{6}{\omega^2 + \omega = 1, \quad \omega + \omega' = -1, \quad \omega\omega' = -1,}
then the fivefold poles apart from 0 and $\infty$ are:
\Weq{e-2-58-7}{7}{\xi = \varepsilon^\lambda\omega, \quad \varepsilon^\lambda\omega' = \frac{-\varepsilon^\lambda}{\omega}, \quad \lambda = 0, 1, 2, 3, 4.}

Now we apply theorem \Go{\Here-s-2-53}{\S~53}, 2. According to it, if $a, a'$ are two poles of a substitution $\Theta$, and $b$ is a pole conjugate to $a$, there must be a substitution $\chi$ in the group
\NFolio{2}{222}such that $b = \chi(a)$, $b' = \chi(a')$ are the two poles of the substitution $\chi^{-1}\Theta\chi$. We can take $\infty$ and 0 for $a$ and $a'$, and $\omega$ for $b$. Then $b'$ will be a pole $\xi$ from the list \Go{\Here-e-2-58-7}{(7)} still to be determined more precisely, and for $\chi$ we get the form
\[\chi(x) = \frac{\alpha x + \beta}{\gamma x + \delta} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\]
where we are to set
\Weq{e-2-58-8}{8}{\omega = \frac{\alpha}{\gamma}, \quad \xi = \frac{\beta}{\delta}.}

For $\Theta$ we can now take any of the substitutions $\varepsilon^h x$, provided only that $h$ is not divisible by 5, and thus get the substitution
\[\begin{aligned}
\chi^{-1}\Theta\chi &= \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}\begin{pmatrix} \varepsilon^h, & 0 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \\
&= \begin{pmatrix} \varepsilon^h\alpha\delta - \beta\gamma, & (\varepsilon^h-1)\beta\delta \\ -(\varepsilon^h-1)\alpha\gamma, & \alpha\delta - \varepsilon^h\beta\gamma \end{pmatrix},
\end{aligned}\]
whose poles must be $\omega$ and $\xi$. By \Go{\Here-e-2-51-6}{\S~51, (6)}, $\omega$ and $\xi$ must therefore be the roots of the quadratic equation
\[\alpha\gamma x^2 + (\alpha\delta + \beta\gamma)x + \beta\delta = 0,\]
from which it follows that
\[\frac{\beta\delta}{\alpha\gamma} = \omega\xi, \quad \frac{\delta}{\gamma} + \frac{\beta}{\alpha} = -\omega - \xi.\]
The second of these equations, together with \Go{\Here-e-2-58-8}{(8)}, gives
\[(\alpha + \delta)(\alpha\delta + \beta\gamma) = 0,\]
and since $\alpha\delta + \beta\gamma$ cannot vanish, for otherwise we would have $\omega + \xi = 0$, which is impossible by \Go{\Here-e-2-58-7}{(7)}, we must have $\alpha + \delta = 0$. Thus, if for simplicity we take $\gamma = 1$, we get for $\chi$:
\Weq{}{9}{\chi = \begin{pmatrix} \omega, & \beta \\ 1, & -\omega \end{pmatrix}.}

Here $\beta$, which by \Go{\Here-e-2-58-8}{(8)} has the value $-\omega\xi$, remains to be determined.

If we take the substitution $\chi$ as known, we can form the whole icosahedral group.

For if we let $r$ and $s$ run through the numbers 0, 1, 2, 3, 4, this group contains the substitutions
\Weq{e-2-58-10}{10}{\Theta^r, \quad \psi\Theta^r, \quad \Theta^r\chi\Theta^s, \quad \Theta^r\chi\psi\Theta^s,}
\NFolio{2}{223}exactly 60 in number. To see that they are all distinct, write them in the form:
\Weq{e-2-58-11}{11}{\Theta^r = \begin{pmatrix} \varepsilon^r, & 0 \\ 0, & 1 \end{pmatrix},}
\Weq{e-2-58-12}{12}{\Tight \psi\Theta^r = \begin{pmatrix} 0, & 1 \\ -\varepsilon^r, & 0 \end{pmatrix},}
\Weq{e-2-58-13}{13}{\Tight \Theta^r\chi\Theta^s = \begin{pmatrix} \varepsilon^r\omega, & \varepsilon^{r-s}\beta \\ 1, & -\varepsilon^{-s}\omega \end{pmatrix},}
\Weq{e-2-58-14}{14}{\Tight \begin{aligned}
\Theta^r\chi\psi\Theta^s &= \begin{pmatrix} -\varepsilon^{r+s}\beta, & \varepsilon^r\omega \\ \varepsilon^s\omega, & 1 \end{pmatrix} \\
&= \begin{pmatrix} -\varepsilon^r\beta\omega^{-1}, & \varepsilon^{r-s} \\ 1, & \varepsilon^{-s}\omega^{-1} \end{pmatrix}.
\end{aligned}}
Since $-\omega^2$ is not a power of $\varepsilon$, it is clear that no two of them are equal.

As we have seen, the icosahedral group has 12 fivefold poles. These poles fall into pairs, each consisting of the poles of four substitutions of the $5^{\text{th}}$ order, which together with the identity form a cycle of five elements. Consequently the group contains 24 elements of the $5^{\text{th}}$ order. Likewise there are 20 threefold poles, which lead to 20 substitutions of the third order, and 30 twofold poles, which in pairs are the poles of one substitution of the second order each, so that there are 15 substitutions of the second order. Together with the identity, this gives
\[24 + 20 + 15 + 1 = 60.\]

We now determine $\beta$ in the substitution $\chi$ by looking at the orders of \Go{\Here-e-2-58-13}{(13)} and \Go{\Here-e-2-58-14}{(14)}. For this we first form the second and third repetitions of an arbitrary linear substitution $S = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}$:
\[\begin{aligned}
S^2 &= \begin{pmatrix} a^2 + bc, & b(a+d) \\ c(a+d), & bc + d^2 \end{pmatrix} \\
S^3 &= \begin{pmatrix} a^3 + 2abc + bcd, & b(a^2+bc+ad+d^2) \\ c(a^2+bc+ad+d^2), & d^3+abc+2bcd \end{pmatrix},
\end{aligned}\]
and if we set aside the case where $b$ or $c$ vanishes, which does not come into play here, we get the necessary and sufficient condition:

\NFolio{2}{224}for a substitution of the second order,
\Weq{e-2-58-15}{15}{a + d = 0,}
and for a substitution of the third order,
\Weq{e-2-58-16}{16}{a^2 + bc + ad + d^2 = 0.}

Now the substitutions \Go{\Here-e-2-58-11}{(11)}, apart from the identity among them, are of the fifth order. The five substitutions \Go{\Here-e-2-58-12}{(12)} are of the second order. By \Go{\Here-e-2-58-15}{(15)}, the five substitutions of \Go{\Here-e-2-58-13}{(13)} that have the form $\Theta^r\chi\Theta^{-r}$ (and only these) are of the second order, so five more of the substitutions \Go{\Here-e-2-58-14}{(14)} must be of the second order. But by \Go{\Here-e-2-58-15}{(15)} this is possible only \emph{if $\beta$ is a power of $\varepsilon$}.

The substitutions of the third order must now be distributed between the forms \Go{\Here-e-2-58-13}{(13)} and \Go{\Here-e-2-58-14}{(14)}. By \Go{\Here-e-2-58-16}{(16)}, the resulting conditions are:

for \Go{\Here-e-2-58-13}{(13)} to be of the third order,
\Weq{e-2-58-17}{17}{\omega^2(\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1) = -\beta,}
and for \Go{\Here-e-2-58-14}{(14)} to be of the third order,
\Weq{e-2-58-18}{18}{\omega^2 = \beta - \varepsilon^{-(r+s)} - \beta^2\varepsilon^{r+s}.}

But for even one of the two conditions \Go{\Here-e-2-58-17}{(17)} and \Go{\Here-e-2-58-18}{(18)} to be satisfied, we must have
\[\beta = 1.\]
For $\omega^2$ is real, so the whole left-hand side of \Go{\Here-e-2-58-17}{(17)} is likewise real. Thus $\beta$ must be real and, since it is a power of $\varepsilon$, must equal 1.

But if \Go{\Here-e-2-58-18}{(18)} is to be satisfied, its right-hand side\Sic{2x237} must not change when we pass to the complex conjugates; that is, we must have
\[\beta - \varepsilon^{-(r+s)} - \beta^2\varepsilon^{r+s} = \beta^{-1} - \varepsilon^{r+s} - \beta^{-2}\varepsilon^{-(r+s)},\]
or
\[(\beta - \beta^{-1})(1 - \beta^{-1}\varepsilon^{-(r+s)} - \beta\varepsilon^{r+s}) = 0,\]
and since $\beta$ is a power of $\varepsilon$, this is possible only if $\beta = \beta^{-1}$, so $\beta = 1$.

It follows that five of the substitutions \Go{\Here-e-2-58-14}{(14)} are of the second order, namely $\Theta^r\chi\psi\Theta^{-r}$, and that \Go{\Here-e-2-58-13}{(13)} is of the third order when
\[\omega^2(\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1) = -1,\]
\NFolio{2}{225}or, on multiplying by $\omega'^2$, by \Go{\Here-e-2-58-5}{(5)} and \Go{\Here-e-2-58-6}{(6)},
\[\begin{aligned}
\varepsilon^{r+s} + \varepsilon^{-(r+s)} - 1 &= -\varepsilon - \varepsilon^{-1} - 2 \\
\varepsilon + \varepsilon^{-1} + \varepsilon^{r+s} + \varepsilon^{-(r+s)} + 1 &= 0.
\end{aligned}\]
This condition is satisfied if and only if $r + s \equiv \pm 2 \pmod{5}$.

For \Go{\Here-e-2-58-14}{(14)} to be of the third order, we must have, by \Go{\Here-e-2-58-18}{(18)} and \Go{\Here-e-2-58-5}{(5)},
\[\begin{aligned}
\varepsilon^2 + \varepsilon^{-2} + 2 &= 1 - \varepsilon^{-(r+s)} - \varepsilon^{r+s} \\
\varepsilon^2 + \varepsilon^{-2} + \varepsilon^{r+s} + \varepsilon^{-(r+s)} + 1 &= 0,
\end{aligned}\]
and this condition is satisfied if and only if $r + s \equiv \pm 1 \pmod{5}$.

Thus in \Go{\Here-e-2-58-13}{(13)} and \Go{\Here-e-2-58-14}{(14)} we get, as we must, exactly 10 substitutions of the second order and 20 of the third order, so the remaining cases are left for the fifth order.

Summing up the result of this argument, we have:

The substitution $\chi$ must have the form
\Weq{}{19}{\chi = \begin{pmatrix} \omega, & 1 \\ 1, & -\omega \end{pmatrix},}
and among the 60 substitutions \Go{\Here-e-2-58-10}{(10)},
\Weq{e-2-58-20}{20}{\Theta^r, \; \psi\Theta^r, \; \Theta^r\chi\Theta^s, \; \Theta^r\chi\psi\Theta^s,}
there occur, apart from the identity:

15 \emph{substitutions} of the $2^{\text{nd}}$ \emph{order}:

$\psi\Theta^r,\Br  \; \Theta^r\chi\Theta^{-r},\Br  \; \Theta^r\chi\psi\Theta^{-r},\Br  \; r = 0,\Br  1,\Br  2,\Br  3,\Br  4,$
\Weq{}{21}{\begin{aligned}
&\text{20 }\text{\emph{substitutions}}\text{ of }\text{\emph{degree} }3\text{:} \\
&\Theta^r\chi\Theta^s, \quad r+s \equiv \pm 2 \pmod{5} \\
&\Theta^r\chi\psi\Theta^s, \quad r+s \equiv \pm 1 \pmod{5}, \\
&\text{24 }\text{\emph{substitutions}}\text{ of }\text{\emph{degree} }5\text{:} \\
&\Theta^r, \; \Theta^r\chi\Theta^s, \quad r+s \equiv \pm 1 \pmod{5} \\
&\Theta^r\chi\psi\Theta^s, \quad r+s \equiv \pm 2 \pmod{5}.
\end{aligned}}

In explicit form the substitutions \Go{\Here-e-2-58-20}{(20)} are:
\Weq{e-2-58-22}{22}{
,}
or
\[\varepsilon^r x, \quad \frac{-\varepsilon^r}{x}, \quad \frac{\varepsilon^r\omega x + \varepsilon^{r-s}}{x - \varepsilon^{-s}\omega}, \quad \frac{-\varepsilon^{r+s} x + \varepsilon^r\omega}{\varepsilon^s\omega x + 1}.\]

\NFolio{2}{226}So to establish at last the existence of the icosahedral group, we still have to show that the substitutions \Go{\Here-e-2-58-20}{(20)} taken together form a group. But this follows from the laws of composition we are now going to derive.

First, from the expressions for $\Theta$, $\psi$, $\chi$,
\[\Theta = %
,\]
we find very easily:
\Weq{e-2-58-23}{23}{\psi\Theta = \Theta^{-1}\psi, \quad \chi\psi = \psi\chi.}

Next, for any exponent $\lambda$ we get:
\[\chi\Theta^\lambda\chi = %
,\]
or, on setting
\Weq{e-2-58-24}{24}{\omega = \varepsilon+\varepsilon^{-1}, \quad \omega' = \varepsilon^2+\varepsilon^{-2}, \quad \omega\omega' = -1}
by \Go{\Here-e-2-58-5}{(5)} and \Go{\Here-e-2-58-6}{(6)}:
\[\chi\Theta^\lambda\chi = %
.\]

If we first set $\lambda=1$ in this expression, then by \Go{\Here-e-2-58-24}{(24)}, \Go{\Here-e-2-58-13}{(13)}, \Go{\Here-e-2-58-14}{(14)} we find:
\[\chi\Theta\chi = %
= \Theta\chi\psi\Theta,\]
from which, on taking the inverse substitution on both sides, we get
\[\chi\Theta^{-1}\chi = \Theta^{-1}\chi\psi\Theta^{-1}.\]
If, on the other hand, we set $\lambda=2$, we find:
\[\chi\Theta^2\chi = %
= \Theta^{-2}\chi\Theta^{-2},\]
in which $\Theta$ can again be replaced by $\Theta^{-1}$. Thus we have the composition formulas:
\Weq{e-2-58-25}{25}{\chi\Theta^{\pm1}\chi = \Theta^{\pm1}\chi\psi\Theta^{\pm1}, \quad \chi\Theta^{\pm2}\chi = \Theta^{\mp2}\chi\Theta^{\mp2}.}

Using formulas \Go{\Here-e-2-58-23}{(23)} and \Go{\Here-e-2-58-25}{(25)}, we can now compose any two of the substitutions \Go{\Here-e-2-58-20}{(20)} and always arrive at a substitution of the form \Go{\Here-e-2-58-20}{(20)}. This
\NFolio{2}{227}proves that they form a group and completes the construction of the icosahedral group.

The first formula \Go{\Here-e-2-58-25}{(25)} also gives
\[\psi = \chi\Theta^{\mp1}\chi\Theta^{\pm1}\chi\Theta^{\mp1},\]
from which we conclude that $\psi$ can be derived from $\chi$ and $\Theta$, so $\chi$ and $\Theta$ alone can be taken as \emph{generating substitutions of the icosahedral group}.

To write the substitution $\chi$ with determinant 1, we use the relation
\[-\omega^2-1 = \omega-2 = (\varepsilon^2-\varepsilon^{-2})^2,\]
and if we also put $\varepsilon+\varepsilon^{-1}$ for $\omega$, we get:
\Weq{e-2-58-26}{26}{\chi = \begin{pmatrix} \dfrac{1}{\varepsilon-\varepsilon^{-1}}, & \dfrac{1}{\varepsilon^2-\varepsilon^{-2}} \\[2mm] \dfrac{1}{\varepsilon^2-\varepsilon^{-2}}, & \dfrac{-1}{\varepsilon-\varepsilon^{-1}} \end{pmatrix}.}

\WSec{2}{59}{The divisors of the icosahedral group.}{The divisors of the icosahedral group.}
The divisors of the icosahedral group must be sought among the smaller polyhedral groups. Among them we find first the cyclic groups $C_n$, each of which consists of the period of one of the icosahedral substitutions. The count of these groups follows at once from the list in the preceding section, where we arranged the substitutions by their orders, namely:
\[\begin{aligned}
&15 \text{ groups } C_2, \\
&10 \quad \text{\dito} \quad C_3, \\
&\phantom{0}6 \quad \text{\dito} \quad C_5.
\end{aligned}\]

The icosahedral group also contains dihedral groups $D_2$, $D_3$, $D_5$, and we give the following as representatives:
\[\begin{aligned}
D_2 &: 1, \psi, \chi, \psi\chi, \\
D_3 &: 1, \chi\Theta^2, \Theta^{-2}\chi, \psi\chi, \psi\Theta^2, \Theta^{-2}\psi\chi\Theta^2, \\
D_5 &: \Theta^r, \psi\Theta^r, \quad r=0,1,2,3,4.
\end{aligned}
\Sic{2x238}\]

\NFolio{2}{228}We get the number of dihedral groups from the fact that the dihedral group is completely determined by the cyclic group it contains (\Go{\Here-s-2-55}{\S~55}). For the four-group, however, we must also bear in mind that we get the same group whether we start from $\psi$, from $\chi$, or from $\psi\chi$, so the number found directly must be divided by 3. Thus the number of $D_2$ is 5, that of $D_3$ is 10, and that of $D_5$ is 6.

Of particular importance, however, are the tetrahedral groups contained in the icosahedral group. We shall determine one of them, which we denote by $Q$.

The tetrahedral group must contain a four-group $D_2$ (by \Go{\Here-s-2-56}{\S~56}). We start with such a group $D_2$ and choose
\[1, \psi, \chi, \psi\chi\]
for it.

Now there must also be a substitution of the third order in $Q$. We can take it in one of the two forms $\Theta^r\chi\Theta^s$ or $\Theta^r\chi\psi\Theta^s$. Since both assumptions give the same result, we choose as the substitution of the third order
\[\varphi = \Theta^r\chi\Theta^s, \quad r+s\equiv\pm2 \pmod{5} \quad [\S\,58, (21)].\]

But neither of the numbers $r, s$ can be $\equiv0$, for then either $\chi\varphi$ or $\varphi\chi$ would be a power of $\Theta$, and thus of the $5^{\text{th}}$ order, whereas no element of the $5^{\text{th}}$ order can occur in $Q$.

Further, by \Go{\Here-e-2-58-23}{\S~58, (23)}, \Go{\Here-e-2-58-25}{(25)}, we form:
\[\begin{aligned}
\chi\varphi &= \Theta^r\chi\psi\Theta^{r+s}, \quad r\equiv\pm1 \\
\chi\varphi &= \Theta^{-r}\chi\Theta^{-r+s}, \quad r\equiv\pm2,
\end{aligned}\]
which for the reason just given rules out $r\equiv-s$ in the first case and $r\equiv s$ in the second, and requires $2r+s\equiv\pm1$ in the first case and $-2r+s\equiv\pm2$ in the second. This leaves the four possible cases
\[r\equiv\pm1, \quad s\equiv\pm2, \quad r\equiv\pm2, \quad s\equiv\pm1 \pmod{5}.\]

If one of the four substitutions of the third order thus determined occurs in $Q$, the other three occur as well. For if we set
\Weq{e-2-59-1}{1}{\varphi = \Theta\chi\Theta^2,}
it follows from \Go{\Here-e-2-58-23}{\S~58, (23)}, \Go{\Here-e-2-58-25}{(25)} that
\Weq{e-2-59-2}{2}{\varphi^{-1} = \Theta^{-2}\chi\Theta^{-1}, \quad \varphi\chi = \Theta^{-1}\chi\Theta^{-2}, \quad \chi\varphi^{-1} = \Theta^2\chi\Theta.}

\NFolio{2}{229}If we also form $\varphi\psi$, $\varphi^{-1}\psi$, $\varphi\chi\psi$, $\chi\varphi^{-1}\psi$, then we find:
\[\begin{aligned}
\varphi\psi &= \Theta\chi\psi\Theta^{-2}, \quad \varphi^{-1}\psi = \Theta^{-2}\chi\psi\Theta, \quad \varphi\chi\psi = \Theta^{-1}\chi\psi\Theta^2, \\
&\chi\varphi^{-1}\psi = \Theta^2\chi\psi\Theta^{-1},
\end{aligned}\]
which shows that we would get no different result if we chose the substitution of the third order we start from in the second form $\Theta^r\chi\psi\Theta^s$. The whole group $Q$ is therefore completely determined by the chosen four-group $D_2$, and we get it in the form
\Weq{}{3}{\begin{array}{ll}
1 & \psi \\
\varphi=\Theta\chi\Theta^2, & \varphi\psi=\Theta\chi\psi\Theta^{-2}, \\
\varphi^{-1}=\Theta^{-2}\chi\Theta^{-1}, & \varphi^{-1}\psi=\Theta^{-2}\chi\psi\Theta, \\
\chi & \chi\psi \\
\varphi\chi=\Theta^{-1}\chi\Theta^{-2}, & \varphi\chi\psi=\Theta^{-1}\chi\psi\Theta^2, \\
\varphi^{-1}\chi=\Theta^2\chi\psi\Theta^{-1}, & \varphi^{-1}\chi\psi=\Theta^2\chi\Theta.
\end{array}}

We can derive this group from the substitutions $\varphi, \psi, \chi$ as generators and put it in the form:
\Weq{}{4}{Q = \varphi^r\chi^s\psi^t, \qquad \begin{gathered}r=0,1,2,\\ s=0,1; \quad t=0,1.\end{gathered}}

That this really represents a tetrahedral group follows from the compositions that are easy to find from \Go{\Here-e-2-59-1}{(1)} using \Go{\Here-e-2-58-23}{\S~58, (23)}, \Go{\Here-e-2-58-25}{(25)}:
\Weq{}{5}{\begin{aligned}
\psi\varphi &= \varphi\chi\psi, \quad \chi\varphi = \varphi\psi, \\
\psi\varphi^2 &= \chi\varphi^2\psi, \quad \chi\varphi^2 = \varphi^2\chi\psi, \quad \psi\chi = \chi\psi.
\end{aligned}}

Since the icosahedral group\Sic{2x239} contains five four-groups $D_2$, it has five tetrahedral groups as divisors. We can derive these from $Q$ by transforming it using powers of $\Theta$, and we get them in the form
\[\Theta^{-r}Q\Theta^r \quad r=0,1,2,3,4.\]

The only substitution common to all these groups is the identity. For the two groups $Q$ and $\Theta^{-1}Q\Theta$ have only the two elements
\[\Theta^{-2}\chi\Theta^{-1}, \quad \Theta\chi\Theta^2\]
in common besides the identity, and neither of them occurs in $\Theta Q\Theta^{-1}$.

It now follows from theorem 2 in \Go{\Here-s-2-28}{\S~28} that the icosahedral group is isomorphic to a permutation group
\NFolio{2}{230}of the $60^{\text{th}}$ order on five digits. To find this permutation group we compose the cosets
\[Q, \quad Q\Theta, \quad Q\Theta^2, \quad Q\Theta^3, \quad Q\Theta^4\]
with all the elements $\sigma$ of the icosahedral group, that is, we form
\[Q\sigma, \quad Q\Theta\sigma, \quad Q\Theta^2\sigma, \quad Q\Theta^3\sigma, \quad Q\Theta^4\sigma\]
and examine the resulting permutation of these cosets. For the generating substitutions of the icosahedral group $\sigma = \Theta, \psi, \chi$, this gives us the permutations
\[(1, \ \Theta, \ \Theta^2, \ \Theta^3, \ \Theta^4) \qquad \sigma = \Theta\]
\[\Tight \begin{pmatrix} Q, & Q\Theta, & Q\Theta^2, & Q\Theta^3, & Q\Theta^4 \\ Q, & Q\Theta^4, & Q\Theta^3, & Q\Theta^2, & Q\Theta \end{pmatrix} \qquad \sigma = \psi\]
\[\Tight \begin{pmatrix} Q, & Q\Theta, & Q\Theta^2, & Q\Theta^3, & Q\Theta^4 \\ Q, & Q\Theta^3, & Q\Theta^4, & Q\Theta, & Q\Theta^2 \end{pmatrix} \qquad \sigma = \chi.\]
The last of these follows from formulas \Go{\Here-e-2-59-1}{(1)} and \Go{\Here-e-2-59-2}{(2)}, which give
\[\Theta\chi = \varphi\Theta^3, \quad \Theta^2\chi = \chi\varphi^2\Theta^4, \quad \Theta^3\chi = \varphi^2\Theta, \quad \Theta^4\chi = \varphi\chi\Theta^2.\]

We see that these permutations are all of the first kind, so the permutation group in question can only be the alternating group on five digits (Vol.~I, \Go{\Here-s-1-177}{\S~177}). It also follows that the icosahedral group is simple, and hence coincides with the group that we already provisionally called the icosahedral group in \Go{\Here-s-2-34}{\S~34}.

\WSec{2}{60}{The fundamental forms of the icosahedral group.}{The fundamental forms of the icosahedral group.}
Above we found one of the three fundamental forms of the icosahedral group, $f$:
\Weq{}{1}{f = x_1 x_2 (x_1^{10} + 11 x_1^5 x_2^5 - x_2^{10}).}

So we still lack two of these forms, one of the $20^{\text{th}}$ degree and one of the $30^{\text{th}}$ degree.

The fundamental form of the $20^{\text{th}}$ degree is given by the Hessian covariant of $f$. We put
\Weq{e-2-60-2}{2}{H = \frac{1}{121}\,[f''(x_1,x_1)\, f''(x_2,x_2) - f''(x_1,x_2)^2],}
\NFolio{2}{231}and by a simple calculation find:
\Weq{}{3}{H = -(x_1^{20} + x_2^{20}) + 228\,(x_1^{15}x_2^5 - x_2^{15}x_1^5) - 494\,x_1^{10}x_2^{10}.}

We can define the fundamental form of the $30^{\text{th}}$ degree as the functional determinant of $H$ and $f$. If we set
\Weq{e-2-60-4}{4}{T = \frac{1}{20}\,[f'(x_1)\,H'(x_2) - f'(x_2)\,H'(x_1)],}
we find
\Weq{}{5}{T = (x_1^{30} + x_2^{30}) + 522\,(x_1^{25}x_2^5 - x_1^5x_2^{25}) - 10005\,(x_1^{20}x_2^{10} + x_2^{20}x_1^{10}).}

There is an identity relating these three forms as well. To find it, we set
\[\lambda = x_1^{10} - x_2^{10}, \quad \mu = x_1^5 x_2^5,\]
and on taking the factor $x_1^{10} + x_2^{10}$ out of $T$ and then forming $T^2$, we get:
\[f^5 = \mu\,(\lambda + 11\mu)^5,\]
\[\Tight H = -\lambda^2 + 228\,\lambda\mu - 496\,\mu^2,\]
\[\Tight T^2 = (\lambda^2 + 4\mu^2)\,(\lambda^2 + 522\,\lambda\mu - 10004\,\mu^2)^2.\]

Numerical calculation then gives
\Weq{e-2-60-6}{6}{T^2 + H^3 = 1728\,f^5,}
which is the relation we were looking for.

As we have seen, the icosahedral group is simple, so by \Go{\Here-s-2-40}{\S~40} it can have no relative invariants. It follows that the icosahedral forms $f$, $H$, $T$ remain absolutely unchanged when subjected to the binary icosahedral substitutions written with determinant $1$. But the same thing can also be shown directly, without using those general theorems, in the following way.

Relation \Go{\Here-e-2-60-6}{(6)} can be written in the form
\Weq{e-2-60-7}{7}{\frac{T^2}{f^5} + \frac{H^3}{f^5} = 1728,}
and we can regard the two quotients $T^2 : f^5$, $H^3 : f^5$ as functions of the single variable $x = x_1 : x_2$. If we apply a substitution of the icosahedral group to this variable, these two quotients change only by constant factors. That is, if we set
\Weq{e-2-60-8}{8}{\frac{T^2}{f^5} = \Phi(x), \quad \frac{H^3}{f^5} = \Psi(x), \quad y = \frac{\alpha x + \beta}{\gamma x + \delta},}
\NFolio{2}{232}and denote two constants by $h$, $k$, we have
\[\Phi(y) = h\,\Phi(x), \quad \Psi(y) = k\,\Psi(x),\]
provided that $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ is one of the icosahedral substitutions. Now since $y$, like $x$, is an independent variable, by \Go{\Here-e-2-60-7}{(7)} we have the identity
\[\Phi(x) + \Psi(x) = h\,\Phi(x) + k\,\Psi(x) = 1728,\]
and since $\Phi$ and $\Psi$ are not in a constant ratio, we must have $h = k = 1$. That is, the quotients $\Phi$ and $\Psi$ remain absolutely unchanged under the icosahedral substitutions.

It follows further \emph{that $f$, $H$, $T$ remain absolutely unchanged under the homogeneous icosahedral substitutions with determinant $1$.}

For if such a substitution takes $f$ to $cf$, it takes $H$ and $T$ to $c^2H$ and $c^3T$ [by \Go{\Here-e-2-60-2}{(2)} and \Go{\Here-e-2-60-4}{(4)}], and the quotients $\Phi$ and $\Psi$ to $c\Phi$ and $c\Psi$. But since $\Phi$ and $\Psi$ remain unchanged, we must have $c = 1$.

If we set $\Psi(x) = z$, then $\Phi(x) = 1728 - z$, and from \Go{\Here-e-2-60-8}{(8)} we get the two equations:
\Weq{}{9}{H^3 - z f^5 = 0,}
\Weq{}{10}{\Tight T^2 - (1728 - z)\,f^5 = 0.}
By identity \Go{\Here-e-2-60-6}{(6)}, either follows from the other, so they are really only two different forms of one and the same equation. Now if we take $z$ as given, we have an equation of the $60^{\text{th}}$ degree for $x$, called the \emph{icosahedral equation}.

We shall return in a later chapter to the properties of this equation and its relation to the general equation of the $5^{\text{th}}$ degree.

\WSec{2}{61}{The invariants of the icosahedron.}{The invariants of the icosahedron.}
The fundamental forms of the polyhedral groups that we have met so far exhaust, as we can now prove, the domain of invariants of the groups in question. We
\NFolio{2}{233}shall confine ourselves in this proof to the icosahedral group, since very similar arguments apply to the other groups, and we can leave them to the reader. The fact that in the tetrahedral and octahedral groups relative invariants occur alongside the absolute ones, whereas the icosahedral group, being simple, has only absolute invariants, makes no essential difference here.

So we shall prove that all the invariants of the icosahedral group can be expressed as integral rational functions of the three forms $f$, $H$, $T$.

The following chain of reasoning leads us there:

1. \emph{No two of the icosahedral forms $f$, $H$, $T$ have a common divisor.}

This follows at once from the definition of these functions, by which the equations $f = 0$, $H = 0$, $T = 0$ give the fivefold, threefold, and twofold poles, all of which are distinct from one another.

2. \emph{A double root of the icosahedral equation}
\Weq{e-2-61-1}{1}{H^3 - z f^5 = 0}
\emph{is necessarily a root of $f$, $H$ or $T$, and so can occur only for one of the values $z = 0, \infty, 1728$.}

For if \Go{\Here-e-2-61-1}{(1)} has a double root, then along with the function its first derivative must vanish, or, if we use the homogeneous form, by Euler's theory [Vol.~I, \Go{\Here-e-1-17-5}{\S~17, (5)}] the two derivatives with respect to $x_1$ and $x_2$ must vanish together, so
\[3H^2 H'(x_1) - 5z f^4 f'(x_1) = 0\]
and
\[3H^2 H'(x_2) - 5z f^4 f'(x_2) = 0.\]
Consequently, since $H$ and $f$ cannot vanish together by 1, only three possibilities remain: either $H = 0$, $z = 0$, or $f = 0$, $z = \infty$, or finally
\[H'(x_1)\,f'(x_2) - H'(x_2)\,f'(x_1) = 0,\]
that is, $T = 0$, $z = 1728$ [\Go{\Here-e-2-60-4}{\S~60, (4)}]. Here we may add the evident theorem:

\NFolio{2}{234}3. \emph{If} $J(x_1, x_2)$ \emph{is any invariant form of the icosahedral group and} $\xi$ \emph{is one of its roots, so that} $J(\xi, 1) = 0$\emph{, then among the roots of} $J$ \emph{are also all the quantities obtained from} $\xi$ \emph{by the fractional icosahedral substitutions.}

Therefore, if $J$ has a divisor in common with one of the functions $f$, $H$, $T$, then $J$ is divisible by the form in question.

Now let us first divide out of $J$ the highest possible powers of the three fundamental forms $f$, $H$, $T$, so that $J$ is coprime to these functions. If $\xi$ is then a root of $J$, we can choose $\eta$ so that $\xi$ is a root of the form
\[\Theta = H^3 - \eta f^5,\]
and by 2, $\xi$ is then a simple root of $\Theta$. By 3, all the other roots of $\Theta$ must then also be roots of $J$, that is, $J$ is divisible by $\Theta$. The quotient is again an invariant form of the icosahedron, and we can repeat the argument. In this way we arrive at the theorem:

4. \emph{Every invariant of the icosahedron can be expressed in the form:}
\Weq{}{2}{J(x_1,x_2) = C f^\alpha H^\beta T^\gamma F(H^3, f^5),}
\emph{where $\alpha$, $\beta$, $\gamma$ are nonnegative integers, $C$ is a constant, and $F$ is a homogeneous integral function.}

\WSec{2}{62}{Polyhedral groups of the second kind. Crystallographic groups.}{Polyhedral groups of the second kind. Crystallographic groups.}
In \Go{\Here-s-2-51}{\S~51} we already drew attention to groups of ternary linear substitutions that contain improper as well as proper orthogonal substitutions, and that we call \emph{groups of the second kind}.

We shall now call the finite ones among them \emph{polyhedral groups} of the second kind, or \emph{extended polyhedral groups}, and call the substitutions they contain with
\NFolio{2}{235}determinant $-1$ \emph{substitutions of the second kind}.

According to the results of \Go{\Here-s-2-50}{\S~50}, these groups are isomorphic to the groups of binary linear substitutions with determinants $+1$ and $-1$, whereas the two kinds cannot be distinguished in the fractional substitutions that led us to the polyhedral groups.

Apart from their interest for group theory in general, the finite groups of the second kind are important for their application in crystallography. There is now no substantial difficulty in determining them all. By substitutions without further qualification we mean binary linear substitutions with determinant $\pm 1$, and we recall that two such substitutions whose coefficients differ only in their common sign, as in
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix},\]
are not counted as distinct (\Go{\Here-s-2-49}{\S~49}).

Since a group of linear substitutions contains the identity substitution, whose determinant is $+1$, every group $Q$ of the second kind must contain proper substitutions as well as improper ones, and the proper substitutions form a group $P$ on their own. If $\varphi$ is any substitution of the second kind occurring in $Q$, every composition of $\varphi$ with a substitution of the second kind from $Q$ occurs in $P$, so we can always decompose $Q$ as follows:
\Weq{}{1}{Q = P + P\varphi.}

The group $P$ must be one of the polyhedral groups considered earlier. We must have $\varphi^{-1}P\varphi = P$, so $P$ is a normal divisor of $Q$. Conversely, if $P$ is a polyhedral group and $\varphi$ is a substitution of the second kind satisfying the condition $\varphi^{-1}P\varphi = P$, and if $\varphi^2$ is contained in $P$\Sic{2x240}, then $Q = P + P\varphi$ is a \emph{group of the second kind}.

Here too we do not regard two groups obtained from one another by transformation as essentially different. To form all the $Q$, we have to go through the various cases.

I. If $P$ is the identity group, which we denote by $C_1$ as a cyclic group of order one, so that $P$ consists only of the
\NFolio{2}{236}identity substitution, then we must have $\varphi^2 = 1$, and this is sufficient as well. Here we can bring $\varphi$ by transformation to the form $
$, and we get the condition $\alpha^2 = \pm 1$, hence two forms of the substitution $\varphi$:
\[\varphi' = %
,\]
the first of which is called \emph{inversion}, the second \emph{reflection}. If we pass from these to an orthogonal change of coordinates by \Go{\Here-e-2-50-1}{\S~50, (1)}, then $\varphi'$ means changing the signs of all three coordinates at once, and $\varphi''$ means interchanging $x$ and $-x$. This gives the two groups of the second kind:
\Weq{}{2}{C_1' = %
, \quad h = 0, 1.}

II. Let $P$ be a cyclic group $C_n$, $n > 1$.

If we put
\Weq{}{3}{c = %
, \quad \alpha\delta - \beta\gamma = -1,}
we first form
\Weq{}{6}{\varphi^{-1} c \varphi = %
.}

Both these substitutions must occur in the sequence \Go{\Here-e-2-62-4}{(4)}, so we must have $\beta\delta = 0$, $\alpha\gamma = 0$. Thus either $\beta = \gamma = 0$ or $\alpha = \delta = 0$. If $\beta = \gamma = 0$, it follows from \Go{\Here-e-2-62-7}{(7)} that $\alpha$ must be of the form $\varepsilon^{\frac{1}{2}r}$, so that we must have
\[\varphi = %
,\]
\NFolio{2}{237}where $r$ is an integer. According as we take $r$ odd or even, we get two distinct groups that cannot be transformed into one another:
\[1)\quad C_n' = %
 \quad h = 0, 1, \ldots, n-1. \quad \text{(both signs)}.\]

If $n$ is even, then $C_1'$ and $C_1''$ both occur in $C_n''$; but if $n$ is odd, then $C_1'$ occurs in $C_n'$ and $C_1''$ in $C_n''$.

If, next, $\alpha = \delta = 0$, $\beta\gamma = 1$, we can put $\varphi$ into another form by the transformation
\[%
,\]
which leaves the group $P$ unchanged, and we get a third group:
\[3)\quad C_n''' = %
 \qquad h = 0, 1, \ldots, n-1.\]

III. Let $P$ be the dihedral group $D_n$, consisting of the substitutions
\Weq{}{8}{\begin{aligned} D_n = {}& 1, c, c^2, \ldots, c^{n-1} \\ & d, cd, c^2d, \ldots, c^{n-1}d, \\ = {}& C_n + C_n d \end{aligned} \qquad d = %
.}
The substitution $c$ is of the $n^{\text{th}}$ order, and the $c^\lambda d$ are all of the $2^{\text{nd}}$ order. But $\varphi^{-1}c\varphi$ is of the $n^{\text{th}}$ order, and so, if $n > 2$, it must be among the powers of $c$. Hence the preceding considerations apply to finding $\varphi$, and the group $Q$ must contain one of the groups $C_n'$, $C_n''$, $C_n'''$. Since $d$ does not occur in these groups, we get the following forms for the dihedral groups of the second kind:
\Weq{e-2-62-9}{9}{C_n' + C_n'd, \quad C_n'' + C_n''d, \quad C_n''' + C_n'''d,}
\NFolio{2}{238}of which the first two are
\[1)\quad D_n' = 
\]
\[\Tight h = 0, 1, \ldots, n-1,\]
while the third group in \Go{\Here-e-2-62-9}{(9)} gives
\[%
\]
\[\Tight h = 0, 1, \ldots, n-1,\]
which agrees with $D_n''$ for even $n$ and with $D_n'$ for odd $n$.

The case $n=2$, where $c = %
$, is only an apparent exception, since in this case we can have
\Weq{}{10}{\varphi^{-1} c \varphi = d \quad \text{or} \quad \varphi^{-1} c \varphi = c d.}
If we follow out these assumptions by a straightforward calculation, we get two further groups:
\Weq{e-2-62-11}{11}{\begin{aligned}
&1,\ c,\ d,\ cd,\ \varphi_1,\ \varphi_1 c,\ \varphi_1 d,\ \varphi_1 c d\\
&1,\ c,\ d,\ cd,\ \varphi_2,\ \varphi_2 c,\ \varphi_2 d,\ \varphi_2 c d,
\end{aligned}}
where
\[\varphi_1 = %
.\]

\NFolio{2}{239}But we have
\[\varphi_2^{-1} \varphi_1 \varphi_2 = %
,\]
\[\Tight \begin{aligned}
&c\varphi_1 = \varphi_1 d,\quad d\varphi_1 = \varphi_1 c,\quad cd\varphi_1 = \varphi_1 dc\\
&c\varphi_2 = \varphi_2 dc,\quad d\varphi_2 = \varphi_2 d,\quad cd\varphi_2 = \varphi_2 c,
\end{aligned}\]
and it follows from these formulas that the groups \Go{\Here-e-2-62-11}{(11)} are transformed into $D_2'$ by transformation with $\varphi_1$ and $\varphi_2$.

The following general remarks are useful in determining the remaining polyhedral groups of the second kind. The inversion $j = %
$ is a similarity substitution (\Go{\Here-s-2-37}{\S~37}) and therefore commutes with every other substitution. Hence from any polyhedral group of the first kind we can derive at least one group of the second kind:
\Weq{}{12}{P + Pj.}

To find any other groups of this kind that may exist, we recall that by Sylow's theorem (\Go{\Here-s-2-29}{\S~29}, I) every group $G$ must contain a group whose order is the highest power of 2 dividing the order of $G$. Now the extended tetrahedral, octahedral, and icosahedral groups have orders 24, 48, and 120, so they must contain divisors of orders 8, 16, and 8, respectively.

Let $T$ now be the tetrahedral group, $O$ the octahedral group, and $J$ the icosahedral group. In $T$ and $J$ there is a four-group $D_2$, but no substitution of order four; in $O$ there is a dihedral group $D_4$, but no substitution of order eight. The extended polyhedral groups must therefore contain one of the extended dihedral groups considered in III.

Now, of the extended dihedral groups, $D_2''$ comes from $D_2$ by inversion, whereas
\[\begin{aligned}
D_2' = &\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\ \begin{pmatrix}\sqrt{i}, & 0\\ 0, & +i\sqrt{i}\end{pmatrix},\ \begin{pmatrix}i, & 0\\ 0, & -i\end{pmatrix},\ \begin{pmatrix}i\sqrt{i}, & 0\\ 0, & +\sqrt{i}\end{pmatrix},\\
&\begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix},\ \begin{pmatrix}0, & -i\sqrt{i}\\ \sqrt{i}, & 0\end{pmatrix},\ \begin{pmatrix}0, & i\\ i, & 0\end{pmatrix},\ \begin{pmatrix}0, & -\sqrt{i}\\ i\sqrt{i}, & 0\end{pmatrix}
\end{aligned}\]
\NFolio{2}{240}comes from composing $D_2$ with
\[j_1 = \begin{pmatrix} 0, & -\sqrt{i} \\ i\sqrt{i}, & 0 \end{pmatrix},\]
so that we have
\[D_2' = D_2 + D_2 j_1\text{.}\]
Now in general we have
\[j_1^{-1} \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} j_1 = \begin{pmatrix} \delta, & \gamma i \\ -\beta i, & \alpha \end{pmatrix},\]
and from this we conclude by \Go{\Here-e-2-56-4}{\S~56, (4)}, that $j_1^{-1} T j_1 = T$, so that we can derive two extended groups $T' = T+Tj$ and $T'' = T+Tj_1$ from the tetrahedral group; but only two, since by \Go{\Here-s-2-56}{\S~56} the tetrahedral group is completely determined by a four-group contained in it. For if, instead of the extension $D_2'$, we choose to extend the four-group to one of the groups \Go{\Here-e-2-62-11}{(11)}, we get an extended tetrahedral group $T'''$ that becomes $T''$ on transformation with $\varphi_1$ or $\varphi_2$.

Since the substitution
\[\begin{pmatrix} 0, & e^{\frac{\pi i}{8}} \\ e^{-\frac{\pi i}{8}}, & 0 \end{pmatrix}\]
does not commute with the octahedral group in \Go{\Here-e-2-57-8}{\S~57, (8)}, no further group of the second kind can be derived from the octahedral group except by inversion, and the same holds for the icosahedral group. To apply this line of reasoning, we must transform the icosahedral group so that one of its four-groups takes its simplest form. This is somewhat lengthy, but not at all difficult, and we shall not carry it out any further here.

This gives us the following further groups of the second kind:
\[\begin{aligned}
&\text{IV.}\quad 1)\ T' = T+Tj, \qquad 2)\ T'' = T+Tj_1.\\
&\text{V.}\qquad\qquad O' = O+Oj.\\
&\text{VI.}\qquad\qquad J' = J+Jj.
\end{aligned}
\Sic{2x241}\]

\NFolio{2}{241}These include the 32 symmetry systems of the crystallographers. They are the groups:
\[\begin{array}{ll}
C_1,\ C_1',\ C_1'' & D_2,\ D_2',\ D_2''\\
C_2,\ C_2',\ C_2'',\ C_2''' & D_3,\ D_3',\ D_3''\\
C_3,\ C_3',\ C_3'',\ C_3''' & D_4,\ D_4''\\
C_4,\ C_4'',\ C_4''' & D_6,\ D_6''\\
C_6,\ C_6'',\ C_6''' & T,\ T',\ T''\\
 & O,\ O'.
\end{array}
\Sic{2x243}\Sic{2x242}\]

The remaining polyhedral groups are ruled out in crystallography by the crystallographic law of rational indices\footnote{Cf. \emph{Schoenflies}, Krystallsysteme u. Krystallstructur. Leipzig, 1891.}.

\UnitStart{c-2-9}{2}{Chapter 9. Congruence groups.}{Volume II, Chapter 9}
\NextFolio{2}{242}\ChapterHead{Ninth Chapter.}{Congruence groups.}
\WSec{2}{63}{Function congruences.}{Function congruences.}
From the linear substitutions that we learned to form and compose in the earlier chapters, we can derive quite another kind of finite group, the \Example{19}\emph{congruence groups}.

These congruence groups are of interest in several ways. They come in the first place from the theory of elliptic functions, where they appear as the Galois groups of the modular equations. But they are also important for group theory in general, because they give us a way of forming whole series of \emph{simple groups}. This is all the more remarkable because, as we saw in the fourth chapter, simple groups are very rare, at least among the lower orders.

The theory of these congruence groups is not only enormously generalized, but its governing laws stand out much more sharply if we base it on an extension of the notion of congruence due to Gauss, which has since been developed and applied in various ways to problems of group theory, especially by Galois\footnote{Galois, ``Sur la théorie des nombres''. Bulletin des sciences math. de Ferussac. 1830. (Cf. the note to \Go{\Here-s-1-151}{\S~151} of Vol. I.)---Schönemann, Grundzüge einer allgemeinen Theorie der höheren Congruenzen, deren Modulus eine reelle Primzahl ist. (Crelle's Journ. f. Mathematik, vol.~31, 1846.)---Dedekind, Abriss einer Theorie der höheren Congruenzen in Bezug auf einen reellen Primzahlmodulus. (Crelle's Journ. f. Mathematik, vol.~54, 1856.)}.

\NFolio{2}{243}To lay a foundation for this theory, we consider an integral function of a variable quantity $t$
\Weq{}{1}{f(t) = a_0 t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n,}
whose coefficients are to be integers. We also choose a prime number $p$ as modulus and assume that $a_0$ is not divisible by $p$.

Two integral functions of $t$ whose corresponding coefficients are congruent modulo $p$ are themselves to be called \emph{congruent modulo $p$}.

The function $f(t)$ is called \emph{reducible modulo $p$} if there are two integral functions $\varphi(t)$, $\psi(t)$ with integer coefficients, each having at least one term that depends on $t$ and whose coefficient is not divisible by $p$, such that
\Weq{}{2}{f(t) \equiv \varphi(t)\,\psi(t) \pmod{p}.}
In $\varphi(t)$ and $\psi(t)$ we can drop all terms whose coefficients are divisible by $p$, and the degree of $\varphi(t)\,\psi(t)$ must then agree with the degree of $f(t)$. The degrees of $\varphi(t)$ and $\psi(t)$ must therefore be less than $n$. If there are no such functions $\varphi(t)$, $\psi(t)$, then $f(t)$ is called \emph{irreducible modulo $p$}.

A function irreducible modulo $p$ is certainly always absolutely irreducible in the field of rational numbers. But the converse need not hold.

For example, the function of the $2^{\text{nd}}$ degree $t^2 - R$ is reducible modulo $p$ if $R$ is a quadratic residue modulo $p$; for if $a^2 \equiv R \pmod{p}$, then
\[t^2 - R \equiv (t-a)(t+a) \pmod{p}.\]

On the other hand, $t^2 - N$, when $N$ is a nonresidue modulo $p$, is irreducible, since otherwise $t^2 - N$ would have to be divisible by $p$ for some rational $t$.

Another example is given by the functions
\[t^2 + t + 1, \quad t^3 + t + 1,\]
which are irreducible for the modulus $2$. For if they were reducible, one of the factors would have to be linear, and there would have to be an integer that made these functions even when substituted for $t$. But this is obviously impossible, since both functions take odd values for $t = 0$ and $t = 1$.

\NFolio{2}{244}If
\Weq{}{3}{P = t^n + p_1 t^{n-1} + p_2 t^{n-2} + \cdots + p_{n-1} t + p_n}
denotes a function of the $n^{\text{th}}$ degree irreducible modulo $p$, in which for simplicity we take the coefficient of the highest power $t^n$ to be $1$, then from any other integral function $F(t)$ with integer coefficients we can derive a remainder $\Phi(t)$ of degree less than $n$ by setting, as in \Go{\Here-s-1-3}{\S~3} of Vol. I,
\Weq{}{4}{F(t) = QP + \Phi(t).}
Here $\Phi(t)$ has integer coefficients, and we describe its relation to the function $F(t)$ as a congruence modulo $P$.

Thus two functions $F(t)$, $F_1(t)$ \emph{with the same remainder $\Phi(t)$} are said to be congruent modulo $P$, as expressed by the formula
\[F(t) \equiv F_1(t) \pmod{P}.\]
This is equivalent to saying that $F(t) - F_1(t)$ is divisible by $P$.

If two functions $F(t)$ and $F_1(t)$ give not the same remainder but two remainders that are congruent modulo $p$, then the functions $F$, $F_1$ are called congruent modulo the double modulus $P$, $p$, and this is expressed by a formula as follows:
\Weq{}{5}{F(t) \equiv F_1(t) \pmod{P, p}.}

For this kind of congruence we have the theorem:

1. \emph{The product of two functions $F(t)$, $F_1(t)$ cannot be congruent to zero unless one of the factors is congruent to zero.}

The proof follows from the algorithm for the greatest common divisor. For if $P_1$ is an integral function of lower degree than $P$ and is not congruent to zero modulo $p$, we can find a sequence of such functions $P_2$, $P_3$, $\ldots$ of decreasing degree, and quotients $Q_1$, $Q_2$, $\ldots$ that are likewise integral functions, so that
\Weq{e-2-63-6}{6}{P \equiv Q_1 P_1 + P_2,\quad P_1 \equiv Q_2 P_2 + P_3, \ldots,\quad P_{\nu-2} \equiv Q_{\nu-1} P_{\nu-1} + P_\nu \pmod{p},}
and the sequence of these equations breaks off when $P_\nu$ has become a constant (an integer). But this constant $P_\nu$ cannot
\NFolio{2}{245}be $\equiv 0 \pmod{p}$; for otherwise we could deduce from \Go{\Here-e-2-63-6}{(6)} a congruence
\[P \equiv T P_{\nu-1} \pmod{p},\]
in which $T$ is a nonconstant function of $t$, and $P$ would not be irreducible modulo $p$.

Now if $Q$ is any integral function of $t$ satisfying the condition
\[Q P_1 \equiv 0 \pmod{P, p},\]
then on multiplying \Go{\Here-e-2-63-6}{(6)} by $Q$ we find
\[Q P_2 \equiv 0,\ Q P_3 \equiv 0,\ \ldots,\ Q P_\nu \equiv 0 \pmod{P, p},\]
hence $Q \equiv 0$. So if we take the remainders of the functions $F(t)$, $F_1(t)$ for $P_1$, $Q$, this proves theorem 1.

The remainders of all functions $F(t)$ modulo $P$ are of the form
\Weq{}{7}{X = X(t) = x_0 + x_1 t + \cdots + x_{n-1} t^{n-1},}
and if we want only those among them that are incongruent modulo $p$, it is enough to let each of the coefficients $x_0, x_1, \ldots x_{n-1}$ run through the sequence of numbers $0, 1, 2, \ldots, p-1$.

\emph{Thus there are $p^n$ functions incongruent to one another modulo $P$, $p$, and no more.}

\WSec{2}{64}{Congruence fields.}{Congruence fields.}
It is only another way of expressing the considerations of the preceding section if, with Galois, we introduce an imaginary number $\varepsilon$ satisfying the congruence
\Weq{}{1}{P(\varepsilon) \equiv 0 \pmod{p}.}
There is no rational integer of this kind when $n > 1$, since otherwise $P(t) - P(\varepsilon) = (t-\varepsilon)Q$ would be divisible by $t-\varepsilon$, giving $P(t) \equiv (t-\varepsilon)Q$, and $P(t)$ would not be irreducible. Nevertheless, just as in ordinary arithmetic we introduce the imaginary unit $i = \sqrt{-1}$, so we can use such a symbol $\varepsilon$ in our calculations. As far as addition, subtraction, and multiplication are concerned, we calculate with it by the rules of algebra, and we are free to use the equation $P(\varepsilon) = 0$. We can even take $\varepsilon$ to be a root of the equation $P(x) = 0$
\NFolio{2}{246}in the ordinary sense. All the numbers we arrive at in this way can be put in the form
\Weq{e-2-64-2}{2}{\alpha = a_0 + a_1\varepsilon + \cdots + a_{n-1}\varepsilon^{n-1}.}
Since in calculating with such numbers we always keep the modulus $p$ fixed, we shall simply call two numbers that are congruent modulo $p$ \emph{equal}. What we actually calculate with, then, is not the individual numbers themselves but the \emph{number classes} consisting of all the numbers congruent to one another. These numbers $\alpha$ are called \emph{Galois imaginaries}. For brevity we denote the system of such imaginary numbers belonging to a given $\varepsilon$ by $\mathfrak{E}$.

We then have, first, the theorem:

2. \emph{There are $p^n$ distinct numbers in $\mathfrak{E}$, and no more.}

But from theorem 1 we also get:

3. \emph{The product of two or more numbers from $\mathfrak{E}$ equals zero if and only if at least one of the factors equals zero.}

We get the complete system of numbers $\mathfrak{E}$ by letting the rational numbers $a_0, a_1, \ldots, a_{n-1}$ in \Go{\Here-e-2-64-2}{(2)} each run through a complete system of residues modulo $p$. Every system $\mathfrak{E}$ contains the residues of the natural numbers $0, 1, \ldots, p-1$, and for $n = 1$ the system $\mathfrak{E}$ is identical to this one.

If $\alpha$ is a fixed nonzero number in $\mathfrak{E}$, then $\alpha\xi$ runs through the whole system $\mathfrak{E}$ as $\xi$ does. For by 3, $\alpha\xi$ can equal $\alpha\xi'$ only if $\xi = \xi'$. It follows that:

4. \emph{If $\alpha, \beta$ are two given numbers in $\mathfrak{E}$ and $\alpha$ is nonzero, there is one and only one number $\gamma$ in $\mathfrak{E}$ for which the condition}
\[\alpha\gamma = \beta\]
\emph{holds.}

This shows that division, too, is permitted in the system $\mathfrak{E}$. We denote the number $\gamma$ whose existence is asserted in 4 by
\[\beta : \alpha \quad \text{or} \quad \frac{\beta}{\alpha}.\]

\NFolio{2}{247}We can call the system $\mathfrak{E}$ a \emph{finite field}, since it contains only finitely many numbers and these have the characteristic feature of a field: the operations of arithmetic can be carried out without restriction, except for division by zero (Vol. I, \Go{\Here-s-1-139}{\S~139})\footnote{See the author's paper: Die allgemeinen Grundlagen der Galois'schen Gleichungstheorie. Mathematische Annalen, vol.~43.}. We shall therefore call $\mathfrak{E}$ a \Example{20}\emph{congruence field}.

We shall call $n$ the \emph{degree} and $p$ the modulus of the field $\mathfrak{E}$.

If $\alpha$ is a nonzero number in $\mathfrak{E}$, then the product $\alpha\xi = \eta$ runs through the whole system of numbers $\mathfrak{E}$ as $\xi$ does. If we exclude $\xi = 0$, then $\eta = 0$ does not occur either, and the product $\Pi$ of all the $\xi$ agrees with the product of all the $\eta$ and is nonzero. Now multiplying all the equations $\alpha\xi = \eta$ gives
\[\alpha^{p^n-1}\Pi = \Pi,\]
and after canceling the common factor $\Pi$ we get

5. \emph{Fermat's theorem:}
\Weq{e-2-64-3}{3}{\alpha^{p^n-1} = 1.}

Multiplying by $\alpha$, we get this theorem in the form
\Weq{e-2-64-4}{4}{\alpha^{p^n} = \alpha,}
in which it still holds for $\alpha = 0$. If $\alpha$ is nonzero, then by \Go{\Here-e-2-64-3}{(3)} there is a \emph{least} positive exponent $e$ for which
\Weq{}{5}{\alpha^e = 1,}
and for which, consequently, the powers $1,\Br  \alpha,\Br  \alpha^2,\Br  \ldots,\Br  \alpha^{e-1}$ are distinct from one another. We then say that $\alpha$ \emph{belongs to the exponent} $e$. This exponent $e$ must be a divisor of $p^n - 1$. For if $\alpha^m = 1$ for some exponent $m$, we put $m = qe + e'$, where $q$ is an integer and $e' < e$. Then $\alpha^{e'} = 1$ as well, so we must have $e' = 0$, that is, $m$ must be divisible by $e$. Among these exponents $m$ is $p^n - 1$. If, then, we put
\[p^n - 1 = ef,\]
$\alpha^h$ always belongs to the exponent $e$ when $h$ is relatively prime to $e$. For then, and only then, is $he$ the least positive multiple of $h$ divisible by $e$.

\NFolio{2}{248}Thus if there is any number $\alpha$ at all belonging to the exponent $e$, there are as many as there are numbers relatively prime to $e$ that are positive and less than $e$. We have already denoted this count by $\varphi(e)$, and when $e$ runs through all the divisors of $p^n - 1$, it satisfies the relation
\Weq{e-2-64-6}{6}{\textstyle\sum \varphi(e) = p^n - 1}
(Vol. I, \Go{\Here-s-1-132}{\S~132}, 133).

If $\psi(e)$ is the number of numbers $\alpha$ belonging to the exponent $e$, then $\psi(e) = \varphi(e)$ or $= 0$, and since the total number of numbers $\alpha$ is $p^n - 1$ and every number $\alpha$ belongs to one and only one exponent, we also have
\Weq{e-2-64-7}{7}{\textstyle\sum \psi(e) = p^n - 1,}
and \Go{\Here-e-2-64-6}{(6)} and \Go{\Here-e-2-64-7}{(7)} show that $\psi(e)$ is \emph{always equal} to $\varphi(e)$.

Thus there are $\varphi(p^n - 1)$ numbers $\gamma$ in $\mathfrak{E}$ belonging to the exponent $p^n - 1$, and consequently having the property that the powers
\Weq{e-2-64-8}{8}{1, \gamma, \gamma^2, \ldots, \gamma^{p^n-2}}
are all distinct from one another. This sequence therefore exhausts all the nonzero numbers in $\mathfrak{E}$.

Such numbers $\gamma$ are called \emph{primitive roots of $\mathfrak{E}$}.

Among the numbers in $\mathfrak{E}$ there are some that can be expressed as the square of another number in $\mathfrak{E}$, which we call \emph{squares}, and others for which this is not the case, which we call \emph{nonsquares}.

If $p = 2$, every number in $\mathfrak{E}$ is a square, as formula \Go{\Here-e-2-64-4}{(4)} shows.

But if $p$ is odd, half of the nonzero numbers in $\mathfrak{E}$ are squares and the other half nonsquares.

For two opposite numbers such as $+\alpha$ and $-\alpha$ are distinct when $p$ is odd and yet give the same square. So if we square all the numbers of $\mathfrak{E}$, we get at most $\frac{1}{2}(p^n - 1)$ distinct squares. On the other hand, $\beta^2$ can be equal to $\alpha^2$ only if $\beta = \pm\alpha$; for $\beta^2 - \alpha^2 = (\beta - \alpha)(\beta + \alpha) = 0$ implies that $\beta - \alpha$ or $\beta + \alpha$ must vanish. Thus there really are $\frac{1}{2}(p^n - 1)$ squares and just as many nonsquares.
\NFolio{2}{249}If we count zero among the squares, we get the theorem:

6. \emph{If $p = 2$, all the numbers in $\mathfrak{E}$ are squares. If $p$ is odd, there are $\frac{1}{2}(p^n + 1)$ squares and $\frac{1}{2}(p^n - 1)$ nonsquares in $\mathfrak{E}$.}

When $p$ is odd, a primitive root must always be a nonsquare, and in the sequence \Go{\Here-e-2-64-8}{(8)} the numbers with even exponents are the squares, those with odd exponents the nonsquares.

The product and the quotient of two squares are obviously squares again.

It follows that the product of a nonsquare and a nonzero square is a nonsquare. For if the product $\alpha\beta$ is a square and one factor $\alpha$ is a square, then $\beta = \alpha\beta : \alpha$ must be a square as well.

We conclude further that the product of two nonsquares is a square. For if $\beta$ is any nonsquare, let the factor $\xi$ in the product $\beta\xi$ run through all the nonzero numbers of $\mathfrak{E}$. The product then runs through the same sequence of numbers, and since for all square $\xi$ the product $\beta\xi$ is a nonsquare, for the nonsquare $\xi$ it must be a square.

All this also follows very simply from the representation \Go{\Here-e-2-64-8}{(8)} of the numbers of $\mathfrak{E}$ by a primitive root.

We conclude these general considerations with the theorem we shall need later:

7. \emph{Every nonsquare number is the sum of two squares.}

Here $p$ must be assumed odd, since only then are there nonsquares.

First, every number $\beta$ can then be written as the difference of two squares, as the identity
\[\left(\beta + \tfrac{1}{4}\right)^2 - \left(\beta - \tfrac{1}{4}\right)^2 = \beta\]
shows. If now $-1$ is a square in $\mathfrak{E}$, we put
\[\left(\beta + \tfrac{1}{4}\right)^2 = \xi^2, \quad -\left(\beta - \tfrac{1}{4}\right)^2 = \eta^2\]
and get
\[\beta = \xi^2 + \eta^2.\]

But if $-1$, and hence also $p - 1$, is a nonsquare, we look in the sequence of natural numbers $1, 2, \ldots, p - 1$, whose
\NFolio{2}{250}first term is a square and whose last is a nonsquare, for a square term followed by a nonsquare.

If, then, $a = \xi^2$ is a square and $\xi^2 + 1$ is a nonsquare, then, when $\beta$ is a nonsquare, $\beta : \xi^2 + 1 = \eta^2$ is a square, and it follows that
\[\beta = \xi^2 \eta^2 + \eta^2,\]
as was to be proved.

\WSec{2}{65}{Congruence groups in the field $\mathfrak{E}$.}{Congruence groups in the field E.}
In every congruence field $\mathfrak{E}$ we can form a finite group of linear substitutions by letting the elements $\alpha, \beta, \gamma, \delta$ in
\Weq{e-2-65-1}{1}{A = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
run through all the numbers of $\mathfrak{E}$ for which $\alpha\delta - \beta\gamma$ is not 0\Sic{2x245}, and composing any two of these substitutions according to the rule
\Weq{e-2-65-2}{2}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = \begin{pmatrix} \alpha\alpha' + \beta\gamma', & \alpha\beta' + \beta\delta' \\ \gamma\alpha' + \delta\gamma', & \gamma\beta' + \delta\delta' \end{pmatrix}.}
The order of this group is $(p^{2n}-1)(p^{2n}-p^n)$ if $p$ is the modulus and $n$ is the degree of $\mathfrak{E}$.

But it contains a group of lower order. If we call $\alpha\delta - \beta\gamma$ the determinant of the substitution \Go{\Here-e-2-65-1}{(1)}, then \Go{\Here-e-2-65-2}{(2)} shows that the determinant of the substitution $AA'$ composed from $A$ and $A'$ equals the product of the determinants of $A$ and $A'$. Thus if we impose on the numbers $\alpha, \beta, \gamma, \delta$ the condition
\Weq{e-2-65-3}{3}{\alpha\delta - \beta\gamma = 1,}
these elements $A$ also form a group. The order of this group is the number of solutions to \Go{\Here-e-2-65-3}{(3)}. To find this number, we first note that for $\alpha, \beta$ we can take any two numbers from $\mathfrak{E}$ not both zero. For if, say, $\alpha$ is nonzero, we can put $\gamma = 0, \delta = 1 : \alpha$ and so satisfy condition \Go{\Here-e-2-65-3}{(3)}. The number of admissible pairs $\alpha, \beta$ is thus $p^{2n} - 1$. But once we have found a solution $\gamma_0, \delta_0$ of \Go{\Here-e-2-65-3}{(3)} for a pair $\alpha, \beta$, all the other solutions must satisfy the condition
\[\alpha (\delta - \delta_0) = \beta (\gamma - \gamma_0),\]
\NFolio{2}{251}so if we put $\gamma - \gamma_0 = \alpha\xi$ (assuming $\alpha$ is nonzero), it follows that $\delta - \delta_0 = \beta\xi$, and thus
\[\gamma = \gamma_0 + \alpha\xi, \quad \delta = \delta_0 + \beta\xi.\]
Conversely, every pair $\gamma, \delta$ of this form is also a solution. This evidently still holds in the case left out, $\alpha = 0$. Since we can now take $p^n$ distinct numbers for $\xi$, the order of our group is
\Weq{e-2-65-4}{4}{p^n (p^{2n} - 1).}

If $p$ is odd, we can derive a still smaller group:

For if $p = 2$, a number $\alpha$ is no different from $-\alpha$, so the elements
\Weq{e-2-65-5}{5}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}}
are also identical. But if $p$ is odd, the two elements \Go{\Here-e-2-65-5}{(5)} are distinct, and the whole system of these substitutions falls into pairs of the form \Go{\Here-e-2-65-5}{(5)}.

If we take two such pairs and compose each element of one pair with each element of the other by rule \Go{\Here-e-2-65-2}{(2)}, we get only two distinct elements, which again form such a pair. These pairs can therefore themselves be taken as elements of a new group of order
\Weq{e-2-65-6}{6}{\dfrac{p^n (p^{2n} - 1)}{2}.}
We can also put it this way: two elements $A$ whose corresponding numbers differ only in sign are not to be counted as distinct.

The group defined in this way, whose order is given by \Go{\Here-e-2-65-4}{(4)} for $p = 2$ and by \Go{\Here-e-2-65-6}{(6)} for odd $p$, we shall \emph{call the congruence group belonging to the field $\mathfrak{E}$ and denote by $E$}.

For a closer study of this group it is important to know a system of generating substitutions. If, following \Go{\Here-e-2-64-2}{\S~64, (2)}, we write the numbers of $\mathfrak{E}$ in the form
\Weq{}{7}{\xi = x_0 + x_1 \varepsilon + \cdots + x_{n-1} \varepsilon^{n-1},\Sic{2x246}}
where the $x_i$ denote rational numbers taken modulo $p$,
\NFolio{2}{252}we get a system of generating substitutions in the form
\Weq{e-2-65-8}{8}{A_0 = 
, \quad h = 0, 1, \ldots, n-1.}

To show this, we note that
\[%
;\]
and by applying this repeatedly we find that if
\[\gamma = c_0 + c_1 \varepsilon + \cdots + c_{n-1} \varepsilon^{n-1},\]
with rational integers $c$ as coefficients, is any number in $\mathfrak{E}$, then
\Weq{}{9}{%
 = B_0^{c_0} B_1^{c_1} \cdots B_{n-1}^{c_{n-1}}.}

Further, by composition with $A_0$ we get
\Weq{}{10}{\begin{gathered} %
. \end{gathered}}

It follows that from the elements \Go{\Here-e-2-65-8}{(8)} we can compose all substitutions of the form
\[%
,\]
where $\alpha, \beta, \gamma, \delta$ are arbitrary numbers in $\mathfrak{E}$. Further,
\Weq{e-2-65-11}{11}{%
.}

If we take $\beta$ nonzero, we can choose $\alpha$ and $\gamma$ so that $\alpha\beta + 1$, $-\beta\gamma - 1$ take any values we please. Thus by \Go{\Here-e-2-65-11}{(11)} we can compose from $A_0, B_h$ all substitutions $%
$ in which $\delta$ is nonzero. But we can drop the restriction that $\delta$ be nonzero, by the formula
\[%
.\]

\NFolio{2}{253}The group $E$ contains a divisor of index $p^n + 1$ consisting of all substitutions of the form
\[%
,\]
where $\beta$ is any number and $\alpha$ any nonzero number in $\mathfrak{E}$, and $\delta = \alpha^{-1}$.

Corresponding to this divisor is a permutation group isomorphic to the group $E$, on $p^n + 1$ digits, which we can form as follows:

The linear expression
\Weq{e-2-65-12}{12}{\eta = \dfrac{\alpha\xi + \beta}{\gamma\xi + \delta} \quad \text{or} \quad \xi = \dfrac{\delta\eta - \beta}{-\gamma\eta + \alpha}}
gives for every number $\xi$ in $\mathfrak{E}$ a corresponding number $\eta$, except when $\gamma\xi + \delta = 0$. Similarly, to every $\eta$ there corresponds a definite $\xi$, except when $\gamma\eta - \alpha = 0$. To remove this exception, it is enough to extend the system $\mathfrak{E}$ by adding \emph{one} element, which we call ``infinity'' and denote by $\infty$. We calculate with this symbol according to the following rules, where $\alpha$ denotes any element of the extended system $\mathfrak{E}$\Sic{2x247}:
\[\begin{array}{l@{\quad}l}
\alpha + \infty = \alpha - \infty = \infty, & \text{except for } \alpha = \infty \\
\alpha \cdot \infty = \infty & \text{\dito}\ \ \text{\dito}\ \ \alpha = 0 \\
\alpha : 0 = \infty & \text{\dito}\ \ \text{\dito}\ \ \alpha = 0 \\
\alpha : \infty = 0 & \text{\dito}\ \ \text{\dito}\ \ \alpha = \infty.
\end{array}\]

Then every calculation with the four species gives a definite number of the system $\mathfrak{E}$, and only the combinations $\infty \pm \infty,\Br  0\cdot \infty,\Br  0 : 0,\Br  \infty : \infty$ remain meaningless.

According to \Go{\Here-e-2-65-12}{(12)}, the number $\xi = -\delta : \gamma$ then corresponds to the number $\eta = \infty$, and the number $\xi = \infty$ to the number $\eta = \alpha : \gamma$, and to each substitution $A$ in $E$ there corresponds a definite permutation of the $p^n + 1$ elements of the extended system $\mathfrak{E}$. It is easy to see that only the identity substitution leaves all these elements unchanged, and hence that two distinct substitutions from $E$ always produce distinct permutations. The isomorphism is therefore simple.

\NextFolio{2}{254}\WSec{2}{66}{Simplicity of the group $E$.}{Simplicity of the group E.}
The first question in a closer study of the group $E$ is whether there is a normal divisor. It can be proved that, apart from two quite simple exceptions, there is none.

Suppose $G$ is a normal divisor of $E$ that contains at least one substitution distinct from the identity,
\Weq{}{1}{A = 
.}
By the definition of a normal divisor, if $T$ is any element in $E$, then
\Weq{e-2-66-2}{2}{TAT^{-1}}
is also in $G$. We have to show that in this way, and by composing such substitutions, we can derive all the elements of $E$, from which it will follow that $G$ must be identical to $E$. To do this, however, it is enough to show that $G$ contains the generating substitutions $A_0$, $B_h$ [\Go{\Here-e-2-65-8}{\S~65, (8)}].

We proceed step by step.

1) In $G$ there is a substitution of the form
\Weq{}{3}{%
.}
To show this, we form, by \Go{\Here-e-2-66-2}{(2)},
\Weq{e-2-66-4}{4}{%
.}

Now if $\beta$ is nonzero, we can determine $\xi$ from $\beta\xi+\delta=0$, and our aim is achieved. But if $\beta=0$, we cannot have both $\gamma=0$, $\delta-\alpha=0$, for otherwise $A$ would be the identity substitution. We can therefore choose $\xi$ so that $(\delta-\alpha)\xi-\gamma$ is nonzero. By \Go{\Here-e-2-66-4}{(4)} we have then formed a substitution $A$ in $G$ in which $\beta$ is nonzero, and we can now apply formula \Go{\Here-e-2-66-4}{(4)} to it once more to make $\alpha$ zero.

2) In $G$ there is a substitution of the form
\[%
.\]
\NFolio{2}{255}To show this, we form, by \Go{\Here-e-2-66-2}{(2)},
\Weq{}{5}{%
,}
so we need only show that $\lambda,\mu,\nu,\varrho$ can be chosen to satisfy the three equations
\Weq{e-2-66-6}{6}{\begin{aligned}
\lambda\varrho-\mu\nu &= 1\\
\mu\varrho\gamma-\lambda\nu\beta-\mu\nu\delta &= 0\\
-\mu^2\gamma+\lambda^2\beta+\lambda\mu\delta &= 1.
\end{aligned}}
From the last two equations, however, by multiplying them first by $\mu,\varrho$, then by $\lambda,\nu$, and adding each time, using the first equation, we get
\Weq{e-2-66-7}{7}{\lambda\beta+\mu\delta = \varrho, \quad \mu\gamma = \nu.}
Substituting these values of $\varrho,\nu$ in the first equation of \Go{\Here-e-2-66-6}{(6)} gives
\Weq{e-2-66-8}{8}{\lambda^2\beta+\lambda\mu\delta-\mu^2\gamma = 1.}

But this equation can always be satisfied. For since $\beta\gamma=-1$, neither of the numbers $\beta,\gamma$ can vanish. Now if $\beta$ is a square, we can put $\mu=0$ and determine $\lambda$ from $\lambda^2\beta=1$. This is \emph{always} possible when $p=2$. But when $p$ is odd and $\beta$ is a nonsquare, we get from \Go{\Here-e-2-66-8}{(8)}:
\[(2\lambda\beta+\delta\mu)^2+\mu^2(4-\delta^2) = 4\beta.\]

Now if $4-\delta^2$ is a nonsquare, we can determine $\mu$ from $\mu^2(4-\delta^2)=4\beta$ and then $\lambda$ from $2\lambda\beta+\delta\mu=0$. But if $4-\delta^2$ is a nonzero square\Sic{2x248}, we use \Go{\Here-s-2-64}{\S~64}, 7, to decompose $4\beta$ into a sum of two squares $4\beta=\sigma^2+\tau^2$ and determine $\mu$ and $\lambda$ from
\[\mu^2(4-\delta^2) = \sigma^2, \quad 2\lambda\beta+\delta\mu = \tau.\]

Once we have found $\lambda$ and $\mu$ in this way, we get $\varrho$ and $\nu$ from \Go{\Here-e-2-66-7}{(7)}, and the equations \Go{\Here-e-2-66-6}{(6)} are then indeed satisfied. This achieves our aim.

3) The group $G$ contains the substitution
\[A_0 = 
,\]
\NFolio{2}{256}with the sole exception of the case $n=1$, $p=2$. In the first place we have in $G$ the substitutions
\[%
,\]
and hence also
\[%
 \ \text{and so on},\]
\[\Tight %
,\]
for every odd integer $m$. So if $p$ is odd, we can take $m=p$ and get $A_0$. But if $p=2$, then, denoting by $\varrho$ a number in $\mathfrak{E}$ still to be determined, we have the following substitutions in $G$:
\[%
.\]

Now since here every number is a square, we can replace $\varrho^2$ by $\varrho$, and so find that the substitution
\[%
\]
must occur in $G$ for every nonzero $\varrho$, and hence that the inverse substitution
\[%
\]
must occur as well. So if $\varrho,\sigma$ denote two nonzero numbers, we also have in $G$:
\Weq{e-2-66-9}{9}{%
.}

\NFolio{2}{257}Now if $n$ is greater than 1, we can choose $\varrho$ so that it and $1+\varrho$ are both nonzero, and then put $\sigma=-1:(1+\varrho)$, which turns the substitution \Go{\Here-e-2-66-9}{(9)} into $A_0$.

But if $n=1$ and $p=2$, the \emph{first exception} arises, for in that case one of the two numbers $\varrho$ and $1+\varrho$ is always zero. This case leads to a group of the $6^{\text{th}}$ order
\[E = %
,\]
which contains a normal divisor of the $3^{\text{rd}}$ order:
\[G = %
.\]

We now leave this exception aside. We then have:

4) The group $G$ contains every substitution of the form
\Weq{e-2-66-10}{10}{%
,}
where $\xi$ is any number in $\mathfrak{E}$, except in the case $n=1$, $p=3$.

For by 3) the group $G$ contains the substitution
\[%
,\]
where $\varrho$ is any nonzero number in $\mathfrak{E}$. It follows that
\Weq{e-2-66-11}{11}{%
}
also occurs in $G$ for any $\lambda$. Now if we can choose $\varrho$ nonzero in such a way that $\varrho^4-1$ does not vanish, then for each $\xi$ we can determine $\lambda$ from $\lambda(\varrho^4-1)=\xi$, and so get from \Go{\Here-e-2-66-11}{(11)} every substitution of the form \Go{\Here-e-2-66-10}{(10)}. To see whether this is possible, we take a primitive root $\gamma$ of $\mathfrak{E}$ and put $\varrho=\gamma^h$.

If we can choose the exponent $h$ so that $4h$ is not divisible by $p^n-1$, then $\varrho$ meets our requirement. This is always possible when $p=2$, $n>1$, and when $p^n-1>4$, so the only cases still in doubt are $n=1$, $p=3$ and $n=1$, $p=5$.

\NFolio{2}{258}In the case $n=1$, $p=5$, however, we have in $G$, by \Go{\Here-e-2-66-2}{(2)} and 3), the substitution
\[
,\]
and consequently also
\Weq{}{12}{%
.}
Thus, since $\xi$ and hence $-2\xi$ are arbitrary, we again have the substitutions \Go{\Here-e-2-66-10}{(10)}, and with them all the generators of the group $E$. So in all these cases $G$ is identical to $E$, and consequently \emph{the group $E$ is simple}.

But the case $n=1$, $p=3$ presents the second genuine exception. In this case the group $E$ is of the $12^{\text{th}}$ order and has the normal divisor of the $4^{\text{th}}$ order
\[G =
%
.\]

To see this, we need only compare the two cosets
\[\begin{aligned}
%
$.

This proves in general that, apart from the two cases $n=1$, $p=2$ and $n=1$, $p=3$, the group $E$ is simple. For the first few cases, the orders $g$ of these simple groups are:
\[\begin{array}{lll@{\qquad}lll}
n=1, & p=\ 5, & g=\ \ 60 & n=2, & p=2, & g=\ \ 60 \\
     & p=\ 7, & g=\ 168  &      & p=3, & g=\ 360 \\
     & p=11,  & g=\ 660  &      & p=5, & g=7800 \\
     & p=13,  & g=1092   & n=3, & p=2, & g=\ 504 \\
     &        &          &      & p=3, & g=9828 \\
     &        &          & n=4, & p=2, & g=4080\footnotemark{}.
\end{array}\]
\footnotetext{See Bulletin of the New York math. Society. October 1893. In the report on the mathematical congress in Chicago there are two notes on these groups by Cole and Moore.}

\NextFolio{2}{259}\WSec{2}{67}{Congruence fields of the second degree.}{Congruence fields of the second degree.}
Every congruence field $\mathfrak{E}_{n,p}$ of the $n^{\text{th}}$ degree for the modulus $p$ contains, as a divisor, the congruence field of the first degree $\mathfrak{E}_{1,p}$, which consists of rational numbers taken modulo $p$. Hence the group of linear substitutions $E_{n,p}$ also contains as a divisor a group consisting of all substitutions of the form
\Weq{}{1}{A = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \quad ad-bc=1,
\Sic{2x249}}
where $a, b, c, d$ are rational integers taken modulo $p$.

This group, which appears as the group of the modular equations in the theory of elliptic functions\footnote{Cf. the author's book: ``Elliptische Functionen und algebraische Zahlen''. Braunschweig, 1891.}, is the real object of our study. But for studying this group, and especially for finding its divisors, it is a great advantage to consider it not on its own but as a divisor of a group $E_{2,p}$. For if $N$ denotes any fixed quadratic nonresidue modulo $p$, then, as already noted, $t^2-N$ is irreducible modulo $p$, and we get a congruence field of the $2^{\text{nd}}$ degree by introducing a Galois imaginary number by the equation
\Weq{e-2-67-2}{2}{\varepsilon^2 = N.}

For clarity in what follows, we shall use lowercase Latin letters for rational integers (taken modulo $p$), which we shall also call \emph{real numbers} here, and Greek letters for numbers of the field $\mathfrak{E}_{2,p}$.

This field $\mathfrak{E}_{2,p}$ has the property, very important to us, that \emph{all real numbers are squares in it}.

For if $a$ is a quadratic residue modulo $p$, we can put $a=x^2$, and if $b$ is a quadratic nonresidue, we can satisfy $x^2=bN$, so $b=(x\varepsilon^{-1})^2$.

\NFolio{2}{260}A number of the form $a\varepsilon$ is to be called a \emph{purely imaginary number}, and two numbers of the form $a+b\varepsilon$, $a-b\varepsilon$ \emph{conjugate imaginary numbers}. We are justified in carrying these names over from the theory of ordinary complex numbers to the numbers of the field $\mathfrak{E}_{2,p}$ because the rules of calculation agree, and there can be no misunderstanding, since ordinary complex numbers do not enter into these considerations.

Since whenever $N$ is a quadratic nonresidue we have $N^{\frac{1}{2}(p-1)}=-1$, it follows from \Go{\Here-e-2-67-2}{(2)} that
\Weq{e-2-67-3}{3}{\varepsilon^p = -\varepsilon.}

If we apply the binomial theorem to the $p^{\text{th}}$ power of the binomial $\alpha=a+b\varepsilon$, and remember that all the binomial coefficients except the first and last are divisible by $p$ and so are here $=0$, and further that by Fermat's theorem we have $a^p=a$, $b^p=b$, we get from \Go{\Here-e-2-67-3}{(3)}
\Weq{e-2-67-4}{4}{\alpha = a+b\varepsilon, \quad \alpha^p = a-b\varepsilon,}
and hence, by multiplying,
\Weq{e-2-67-5}{5}{\alpha^{p+1} = a^2 - Nb^2,}
which shows that $\alpha^{p+1}$ is always a real number.

\emph{If $\gamma$ is a primitive root of the field $\mathfrak{E}_{2,p}$ [\Go{\Here-e-2-64-8}{\S~64, (8)}], then $\gamma^r$ is real if and only if $r$ is divisible by $p+1$, and $\gamma^{p+1}$ is a primitive root modulo the prime $p$ in the ordinary sense.}

\emph{The necessary and sufficient condition for a number $\alpha$ in $\mathfrak{E}_{2,p}$ to be real is the equation $\alpha^p=\alpha$.}

\emph{Every real number can be expressed as the $(p+1)^{\text{th}}$ power of a number in $\mathfrak{E}_{2,p}$.}

For \Go{\Here-e-2-67-5}{(5)} shows that $\gamma^r$ is real if $r$ is divisible by $p+1$. That it cannot be real otherwise follows from the fact that by Fermat's theorem every nonzero real number satisfies the condition $a^{p-1}=1$, so that if $\gamma^r$ is real, we must have $\gamma^{r(p-1)}=1$. Hence $r(p-1)$ must be divisible by $p^2-1$, and $r$ consequently by $p+1$. Further, since $\gamma^{r(p+1)}$ is $=1$ only if $r$ is divisible by $p-1$, $\gamma^{p+1}$ is a primitive root modulo $p$.

\emph{We can also extend the notion of roots of unity to the numbers of the field $\mathfrak{E}_{2,p}$.}

\NFolio{2}{261}If $m$ is a divisor of $p^2-1$ and
\[\varrho = \gamma^{\frac{p^2-1}{m}},\]
then $\varrho^m=1$, and no power of $\varrho$ lower than the $m^{\text{th}}$ equals 1. We therefore call $\varrho$ a primitive $m^{\text{th}}$ root of unity (in $\mathfrak{E}_{2,p}$). All the other $m^{\text{th}}$ roots of unity are then powers $\varrho^s$ of $\varrho$, and among these the primitive ones are precisely those for which $s$ is relatively prime to $m$.

This follows because every nonzero number $\xi$ can be expressed in the form $\xi=\gamma^r$, and because $\xi^m=\gamma^{rm}$ is $=1$ if and only if $rm$ is divisible by $p^2-1$.

Every nonzero number in $\mathfrak{E}_{2,p}$ is a root of unity of degree $p^2-1$.

\WSec{2}{68}{The real linear congruence group $L_p$.}{The real linear congruence group Lp.}
Equipped with these tools, we now turn to the study of the real congruence group $L_p$, which consists of all substitutions of the form
\[A = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix},\]
where $a, b, c, d$ are real rational integers taken modulo $p$ that satisfy the condition $ad-bc\equiv 1$. In our earlier notation the group $L_p$ is denoted by $E_{1,p}$, and its order, if we exclude the case $p=2$, is
\[\frac{p(p^2-1)}{2}.\]

If $A, U$ are any two elements of a group, we have already called
\[U^{-1}AU = A'\]
the element obtained from $A$ by transformation with $U$. $A'^2, A'^3, \ldots$ are obtained by transformation from $A^2, A^3, \ldots$, so all elements obtained from one another by transformation have the same order. If we take the elements $A$ from any group $G$, the transformed elements form a group isomorphic to $G$,
\[U^{-1}GU = G',\]
which we call the transformed group of $G$.

\NFolio{2}{262}Now let $A$ be any element of the group $L_p$, and $U = \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ an element of $E_{2,p}$. We want to derive a certain normal form from $A$ by transformation with $U$.

We shall first try to transform $A$ into the normal form
\Weq{e-2-68-1}{1}{S = \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}.}
From the equation
\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix} = \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix} \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}\]
we get
\Weq{e-2-68-2}{2}{\begin{aligned}
&(a-\sigma)\,\lambda + b\,\nu = 0, \quad (a-\sigma^{-1})\,\mu + b\,\varrho = 0,\\
&c\,\lambda + (d-\sigma)\,\nu = 0, \quad\ \ c\,\mu + (d-\sigma^{-1})\,\varrho = 0,
\end{aligned}}
from which it follows that $\sigma$ and $\sigma^{-1}$ must be the roots of the quadratic equation
\[(a-\sigma)\,(d-\sigma) - b\,c = 0,\]
or
\Weq{e-2-68-3}{3}{\sigma^2 - \sigma\,(a+d) + 1 = 0.}
Once we have determined $\sigma$ and $\sigma^{-1}$ from this equation, we find the ratios $\lambda : \nu$ and $\mu : \varrho$ from \Go{\Here-e-2-68-2}{(2)}. The quantities $\lambda, \mu, \nu, \varrho$ themselves must then still be chosen so that $\lambda\varrho - \mu\nu = 1$. This is always possible if the values determined from \Go{\Here-e-2-68-2}{(2)} do not satisfy the equation $\lambda\varrho = \mu\nu$. If $b$ and $c$ are both $= 0$, then $A$ already has form \Go{\Here-e-2-68-1}{(1)}. But if one of the two numbers $b, c$, say $b$, is nonzero, then \Go{\Here-e-2-68-2}{(2)} gives
\Weq{e-2-68-4}{4}{\frac{\nu}{\lambda} = -\frac{(a-\sigma)}{b}, \quad \frac{\varrho}{\mu} = -\frac{(a-\sigma^{-1})}{b},}
and we can have $\lambda\varrho = \mu\nu$ or $\nu : \lambda = \varrho : \mu$ only when $\sigma = \sigma^{-1}$, and hence $\sigma = \pm 1$, that is, by \Go{\Here-e-2-68-3}{(3)}, when $a + d = \pm 2$.

But equation \Go{\Here-e-2-68-3}{(3)} is always solvable in the field $\mathfrak{E}_{2,p}$, because every \emph{real} number in this field is a square, and it gives
\Weq{e-2-68-5}{5}{\begin{aligned}
\sigma &= \frac{a+d}{2} + \sqrt{\left(\frac{a+d}{2}\right)^2 - 1}\\
\sigma^{-1} &= \frac{a+d}{2} - \sqrt{\left(\frac{a+d}{2}\right)^2 - 1}.
\end{aligned}}

\NFolio{2}{263}We come, then, to our first result:

1. \emph{A substitution $A$ can always be transformed into the normal form $S$ unless $a+d$ is $=\pm 2$. $\sigma$ is real or imaginary according as $(a+d)^2 - 4$ is a quadratic residue or nonresidue modulo $p$.}

In the remaining case, where $a+d = \pm 2$, we cannot get the normal form $S$; but in this case we can bring $A$ to another normal form, namely
\Weq{}{6}{T = \begin{pmatrix} 1, & t \\ 0, & 1 \end{pmatrix},}
in which $t$ is real.

To prove this, we may first assume
\Weq{e-2-68-7}{7}{a + d = +2,}
since the other case $a+d = -2$ is reduced to this one by changing all the signs of $a, b, c, d$.

But from \Go{\Here-e-2-68-7}{(7)} we also get
\Weq{e-2-68-8}{8}{a - 1 = -(d-1), \quad (a-1)(d-1) = b\,c.}

Now if, first, $b$ or $c$ is $= 0$, then $a = d = 1$, and we have either
\[A = \begin{pmatrix} 1, & b \\ 0, & 1 \end{pmatrix},\]
which already has the normal form $T$, or
\[A = \begin{pmatrix} 1, & 0 \\ c, & 1 \end{pmatrix} = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 1, & -c \\ 0, & 1 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix},\]
so that $\begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix} A \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}$ has the normal form $T$. But if $b$ and $c$ are nonzero, we get from \Go{\Here-e-2-68-8}{(8)} the transformation
\[\begin{pmatrix} (d-1)\,b^{-1}, & 0, \\ -1, & (a-1)\,c^{-1} \end{pmatrix} \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \begin{pmatrix} (a-1)\,c^{-1}, & 0, \\ 1, & (d-1)\,b^{-1} \end{pmatrix} = \begin{pmatrix} 1, & -c \\ 0, & 1 \end{pmatrix},\]
which gives the form $T$. Thus we have proved:

2. \emph{A substitution $A$ in which $a+d = \pm 2$ can always be brought by transformation to the normal form $T$.}

\NFolio{2}{264}From this it is easy to determine the orders of the elements of our group. We have to distinguish three cases.

I. $a + d = \pm 2$. Every substitution of this kind can be transformed into the normal form $T$. But for every exponent $r$ we have
\[T^r = \begin{pmatrix} 1, & r\,t \\ 0, & 1 \end{pmatrix},\]
and consequently the order of this substitution is $p$, except when $t = 0$, that is, when $T$ is the identity substitution.

The number of elements of this kind is easy to determine. If we first take $c = 0$, we can choose $b$ arbitrarily, and for $a, d$ we get from $a + d = \pm 2$, $a\,d = 1$ the two choices $a = d = \pm 1$. This gives $2p$ forms, including the identity substitution. If we then take $a$ and $c$ arbitrarily, but with $c$ nonzero, which gives $p\,(p-1)$ possibilities, it follows from $a\,d - b\,c = 1$ that
\[b = -c^{-1} + a\,d\,c^{-1},\]
and for each $a$ there are two choices for $d$. The total $2\,p^2$ we get in this way must still be halved, since here the substitutions whose signs are all opposite appear as two distinct substitutions; and thus we get $p^2$ substitutions of this kind (including the identity).

II. $(a+d)^2 - 4$ is a quadratic residue modulo $p$. A substitution of this kind can be transformed into the normal form $S$ with real $\sigma$.

If by $\gamma$ we mean a primitive root of the field $\mathfrak{E}_{2,p}$, then
\[\gamma^{\frac{p^2-1}{2}} = -1,\]
and we can choose $r$ so that
\[\sigma = \gamma^{r(p+1)}, \quad \sigma^{\frac{p-1}{2}} = (-1)^r\]
(\Go{\Here-s-2-67}{\S~67}). From \Go{\Here-e-2-68-5}{(5)} we then get
\Weq{e-2-68-9}{9}{a + d = \gamma^{r(p+1)} + \gamma^{-r(p+1)},}
and since by \Go{\Here-e-2-68-5}{(5)} the two values $\sigma, \sigma^{-1}$ are determined by $a+d$ apart from their order, two values of expression \Go{\Here-e-2-68-9}{(9)} are equal or opposite only when the corresponding values of $r$, taken with positive or
\NFolio{2}{265}negative sign, are congruent modulo $\frac{1}{2}(p-1)$. We therefore get all the values of this expression distinct from one another and from $\pm 2$ by putting
\Weq{e-2-68-10}{10}{r = 1, 2, \cdots \frac{p-3}{2}.}
Since here for every exponent $k$ we have
\[S^k = \begin{pmatrix} \sigma^k, & 0 \\ 0, & \sigma^{-k} \end{pmatrix},\]
the order of $S$, and thus of every substitution of the II$^{\text{nd}}$ kind, is either $\frac{1}{2}(p-1)$ or a divisor of it, according as $r$ is relatively prime to $\frac{1}{2}(p-1)$ or not.

To determine the number of these substitutions, we proceed as above. If first $c = 0$, then
\[a = \gamma^{\pm r(p+1)}, \quad d = \gamma^{\mp r(p+1)},\]
and $b$ can take $p$ values. The number $r$ has the values \Go{\Here-e-2-68-10}{(10)}, so this gives $p\,(p-3)$ substitutions. If next $c$ is nonzero, there are $p\,(p-1)$ different choices for $a, c$. Once $a$ is chosen, we can determine $d$ from \Go{\Here-e-2-68-9}{(9)} and put
\[b = -c^{-1} + a\,d\,c^{-1},\]
which gives us $\frac{1}{2}\,p\,(p-1)(p-3)$ choices, or $\frac{1}{2}\,p\,(p-3)(p+1)$ together with those counted for $c = 0$. This number must still be halved, so that we get
\[\frac{1}{4}\,p\,(p-3)(p+1)\]
substitutions of the II$^{\text{nd}}$ kind.

III. $(a+d)^2 - 4$ is a quadratic nonresidue modulo $p$. In this case $\sigma$ is not real, but is conjugate to its reciprocal. So by \Go{\Here-e-2-67-4}{\S~67, (4)}, $\sigma^p = \sigma^{-1}$, and consequently
\[\sigma^{\frac{p+1}{2}} = \pm 1.\]

It follows that the order of such a substitution is $\frac{1}{2}(p+1)$ or a divisor of this number.

In this third case we put
\Weq{e-2-68-11}{11}{\begin{aligned}
&\sigma = \gamma^{r(p-1)}, \quad a+d = \gamma^{r(p-1)} + \gamma^{-r(p-1)}\\
&r = 1, 2, \ldots, \tfrac{1}{2}(p-1).
\end{aligned}}

Here the case $c = 0$ or $b = 0$ cannot occur, since from $a\,d = 1$ it would follow that $a = \sigma^{\pm 1}$, $d = \sigma^{\mp 1}$,
\NFolio{2}{266}and $a$ and $d$ would not be real. So for $a$ and $c$ we take, as above, the $p\,(p-1)$ distinct pairs of values, and from \Go{\Here-e-2-68-11}{(11)} we get $\tfrac{1}{2}(p-1)$ choices of $b$ and $d$ for each of them. This number too must be halved, and we get
\[\tfrac{1}{4}p\,(p-1)\,(p-1)\]
substitutions of the III\textsuperscript{rd} kind. Thus the total number of substitutions in the group $L_p$ is, as it must be,
\[p^2 + \tfrac{1}{4}p\,(p-3)\,(p+1) + \tfrac{1}{4}p\,(p-1)^2 = \tfrac{1}{2}p\,(p^2-1).\]

\WSec{2}{69}{Imaginary form of the group $L_p$.}{Imaginary form of the group Lp.}
The substitutions of the first two kinds in the group $L_p$ have the property that their corresponding normal form $T$ or $S$ is also contained in $L_p$, and that they can be transformed into these normal forms by \emph{real} substitutions, that is, by substitutions that themselves occur in $L_p$. Neither is true of substitutions of the third kind.

But, as we shall now prove, we can transform the whole group $L_p$ into another group $\Lambda_p$ so that $\Lambda_p$ is \emph{isomorphic} to $L_p$ and a \emph{divisor of the group} $E_{2,p}$, so that the normal forms of the transformations of the third kind are contained in $\Lambda_p$, and so that every substitution of the third kind in $\Lambda_p$ can be transformed into the normal form by substitutions from $\Lambda_p$ itself.

To find such a transformation of $L_p$, we consider the substitution
\Weq{e-2-69-1}{1}{S = 
}
on the assumption that $\sigma$ and $\sigma^{-1}$ are conjugate imaginary numbers, and try to determine the substitution
\Weq{e-2-69-2}{2}{R = %
}
so that
\Weq{e-2-69-3}{3}{R\,S\,R^{-1}}
\NFolio{2}{267}is real. Now by \Go{\Here-e-2-69-1}{(1)} and \Go{\Here-e-2-69-2}{(2)} we get
\[R\,S\,R^{-1} = %
,\]
and this is real if $\lambda\mu$ and $\varrho\nu$ are purely imaginary and $\lambda\varrho$ and $-\mu\nu$ are conjugate imaginary numbers. We can satisfy these conditions in several ways: perhaps the simplest, which also makes the determinant of $R = 1$, is to put
\Weq{e-2-69-4}{4}{R = %
.}
If, on the other hand,
\[A = %
\]
is any real substitution from $L_p$, then by \Go{\Here-e-2-69-4}{(4)}, since $\varepsilon^2 = N$, we get
\[R^{-1}\,A\,R =\]
\Weq{e-2-69-5}{5}{\Tight %
.}
We can also write this as
\Weq{e-2-69-6}{6}{\mathrm{A} = %
, \quad \alpha\alpha'+N\beta\beta' = 1,}
where $\alpha,\alpha'$ and $\beta,\beta'$ are two conjugate imaginary pairs, so that by \Go{\Here-e-2-67-4}{\S~67, (4)}\Sic{2x250}, we can put $\alpha' = \alpha^p$, $\beta' = \beta^p$.

Conversely, if we take any substitution $\mathrm{A}$ of the form \Go{\Here-e-2-69-6}{(6)}, we get
\[A = R\,\mathrm{A}\,R^{-1} =\]
\Weq{e-2-69-7}{7}{\Tight %
}
as a \emph{real} substitution from $L_p$.

\emph{It follows that, as $A$ runs through the whole group $L_p$, the substitution $\mathrm{A}$ determined by \Go{\Here-e-2-69-5}{(5)} and \Go{\Here-e-2-69-6}{(6)} runs through a group isomorphic to $L_p$, which we denote by $\Lambda_p$.}

\NFolio{2}{268}The group $\Lambda_p$ contains the normal form $S$ for substitutions of the third kind.

Now take a substitution $\mathrm{A}$ of the third kind in the group $\Lambda_p$. As we shall now show, we can transform it into the normal form by a substitution $U$ that itself belongs to the group $\Lambda_p$. For if we put
\Weq{}{8}{\mathrm{A} = \begin{pmatrix} \alpha, & \beta \\ -N\beta', & \alpha' \end{pmatrix}, \quad U = \begin{pmatrix} \lambda, & \mu \\ -N\mu', & \lambda' \end{pmatrix},}
\Weq{}{9}{\Tight \alpha\alpha'+N\beta\beta' = 1, \qquad \lambda\lambda'+N\mu\mu' = 1,}
where $\lambda,\lambda'$ and $\mu,\mu'$ are conjugate pairs, then equations \Go{\Here-e-2-68-3}{(3)}, \Go{\Here-e-2-68-4}{(4) of \S~68} take the form
\Weq{e-2-69-10}{10}{(\sigma-\alpha)(\sigma-\alpha')+N\beta\beta' = \sigma^2-\sigma(\alpha+\alpha')+1 = 0,}
\Weq{e-2-69-11}{11}{\Tight N\,\dfrac{\mu'}{\lambda} = \dfrac{\alpha-\sigma}{\beta}, \qquad \dfrac{\lambda'}{\mu} = -\dfrac{\alpha-\sigma^{-1}}{\beta},}
and since $\mathrm{A}$ is to be of the third kind, equation \Go{\Here-e-2-69-10}{(10)} must have two conjugate imaginary roots that are reciprocal to one another.

But if we pass to the conjugate imaginary numbers in the second equation of \Go{\Here-e-2-69-11}{(11)}, we get
\[\dfrac{\lambda}{\mu'} = -\dfrac{\alpha'-\sigma}{\beta'},\]
which, by \Go{\Here-e-2-69-10}{(10)}, follows from the first equation of \Go{\Here-e-2-69-11}{(11)}. Thus if we put
\[N\mu' = \varkappa\,(\alpha-\sigma), \qquad N\mu = \varkappa'\,(\alpha'-\sigma^{-1}),\]
\[\Tight \lambda = \varkappa\beta, \qquad \lambda' = \varkappa'\beta',\]
where $\varkappa,\varkappa'$ are two conjugate imaginary numbers, equations \Go{\Here-e-2-69-11}{(11)} are satisfied, and we can then still choose $\varkappa\varkappa'$ so that $\lambda\lambda'+N\mu\mu' = 1$.

This gives us another important result. If we denote by $\gamma$ a primitive root of the field $\mathfrak{E}_{2,p}$, we can take the following expressions for the substitutions in normal form for the second and third kinds (\Go{\Here-s-2-68}{\S~68}):
\[S_2^r = \begin{pmatrix} \gamma^{(p+1)r}, & 0 \\ 0, & \gamma^{-(p+1)r} \end{pmatrix}, \qquad S_3^r = \begin{pmatrix} \gamma^{(p-1)r}, & 0 \\ 0, & \gamma^{-(p-1)r} \end{pmatrix}.\]

If now $A$ is a substitution of the second kind from $L_p$ and $\mathrm{A}$ a
\NFolio{2}{269}substitution of the third kind from $\Lambda_p$, we can choose the substitutions $U$, $V$ from $L_p$ and $\Lambda_p$, respectively, so that
\[A = U\,S_2^r\,U^{-1}, \qquad \mathrm{A} = V\,S_3^r\,V^{-1}.\]
Thus if, corresponding to the value $r=1$, we put
\[A_1 = U\,S_2\,U^{-1}, \qquad \mathrm{A}_1 = V\,S_3\,V^{-1},\]
we find that
\[A = A_1^r, \qquad \mathrm{A} = \mathrm{A}_1^r,\]
and $A_1$ occurs in $L_p$ and $\mathrm{A}_1$ in $\Lambda_p$.

Further, if $B$ is a substitution of the first kind from $L_p$, we can again, on putting
\[T_1 = \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\]
choose $U$ from $L_p$ so that
\[B = U\,T_1^r\,U^{-1} = B_1^r.\]
This gives the theorem:

\emph{In the group $L_p$ (or $\Lambda_p$), we can arrange the substitutions of the first, second, and third kinds, with the identity included, in cycles of $p$, $\dfrac{p-1}{2}$, $\dfrac{p+1}{2}$ terms.}

Two such cycles can have no term in common apart from the identity.

This is evident, first, for substitutions of the first kind, whose order equals $p$: for these, the whole cycle can be derived by taking powers of any element other than the identity.

But if two cycles of the second or third kind have an element in common, the group can be transformed so that the two cycles take the form
\Weq{e-2-69-12}{12}{\begin{aligned} &1, \quad U\,S\,U^{-1}, \quad U\,S^2\,U^{-1}, \ \ldots \\ &1, \quad S, \quad S^2, \ \ldots, \end{aligned}}
where $S = \begin{pmatrix} \sigma, & 0 \\ 0, & \sigma^{-1} \end{pmatrix}$ has the normal form.

Now if for any two nonzero exponents $r,t$ we have
\[S^r = U\,S^t\,U^{-1},\]
\NFolio{2}{270}then on putting $U = \begin{pmatrix}\lambda, & \mu\\ \nu, & \varrho\end{pmatrix}$ we get the condition
\[\begin{aligned}
\sigma^r\lambda &= \pm\sigma^t\lambda, & \sigma^r\mu &= \pm\sigma^{-t}\mu\\
\sigma^{-r}\nu &= \pm\sigma^t\nu, & \sigma^{-r}\varrho &= \pm\sigma^{-t}\varrho,
\end{aligned}\]
where the same sign must be taken throughout. It follows that either
\[\sigma^r = \pm\sigma^t, \quad \nu = 0, \quad \mu = 0, \quad \lambda\varrho = 1\]
or
\[\sigma^r = \pm\sigma^{-t}, \quad \lambda = 0, \quad \varrho = 0, \quad \mu\nu = -1\]
must hold, and then we get
\[USU^{-1} = S \quad \text{or} \quad = S^{-1}.\]
Thus in both cases the two cycles \Go{\Here-e-2-69-12}{(12)} agree throughout.

The numbers at the end of \Go{\Here-s-2-68}{\S~68} thus give the following counts for the cycles of the first, second, and third kinds:
\[p+1, \quad \frac{p(p+1)}{2}, \quad \frac{p(p-1)}{2}.\]

It is convenient to consider, alongside the groups $L_p$ and $\Lambda_p$, a third group in $E_{2,p}$ isomorphic to them, even though it cannot be reduced to them by transformation.

Since $N$ is real, by \Go{\Here-s-2-67}{\S~67} we can choose a number $\nu$ in $\mathfrak{E}_{2,p}$ so that $N = \nu^{p+1}$. To the substitution
\[\mathrm{A} = \begin{pmatrix}\alpha, & \beta\\ -N\beta^p, & \alpha^p\end{pmatrix}\]
from $\Lambda_p$ we assign a substitution $B$ formed as follows:
\Weq{e-2-69-13}{13}{B = \begin{pmatrix}\alpha, & \nu\beta\\ -\nu^p\beta^p, & \alpha^p\end{pmatrix}, \quad \alpha^{p+1} + N\beta^{p+1} = 1.}

If we compose two substitutions $B$, $B_1$ of the form \Go{\Here-e-2-69-13}{(13)}, we get
\[\begin{aligned}
BB_1 &= \begin{pmatrix}\alpha, & \nu\beta\\ -\nu^p\beta^p, & \alpha^p\end{pmatrix}\begin{pmatrix}\alpha_1, & \nu\beta_1\\ -\nu^p\beta_1^p, & \alpha_1^p\end{pmatrix}\\
&= \begin{pmatrix}\alpha\alpha_1 - N\beta\beta_1^p, & \nu(\alpha\beta_1+\beta\alpha_1^p)\\ -\nu^p(\beta^p\alpha_1+\alpha^p\beta_1^p), & \alpha^p\alpha_1^p - N\beta^p\beta_1\end{pmatrix};
\end{aligned}\]
in this product,
\[\alpha\alpha_1 - N\beta\beta_1^p, \quad \alpha^p\alpha_1^p - N\beta^p\beta_1 \quad \text{and} \quad \alpha\beta_1+\beta\alpha_1^p, \quad \beta^p\alpha_1+\alpha^p\beta_1^p\]
\NFolio{2}{271}are two conjugate pairs, and therefore $BB_1$ also has the form \Go{\Here-e-2-69-13}{(13)} and stands in the same relation to $\mathrm{A}\mathrm{A}_1$ as $B$ to $\mathrm{A}$ and $B_1$ to $\mathrm{A}_1$.

\emph{It follows that all the substitutions $B$ together form a group isomorphic to $\Lambda_p$, and we shall denote this group by $\Gamma_p$.}

If we put $\beta$ in place of $\nu\beta$ and denote by $\alpha', \beta'$ the quantities conjugate to $\alpha, \beta$, we can also take the substitutions of the group $\Gamma_p$ in the simpler form
\Weq{e-2-69-14}{14}{B = \begin{pmatrix}\alpha, & \beta\\ -\beta', & \alpha'\end{pmatrix}, \quad \alpha\alpha' + \beta\beta' = 1.}

To pass from one of these substitutions $B$ to the corresponding real substitution $A$, we first derive from \Go{\Here-e-2-69-14}{(14)} the corresponding substitution $\mathrm{A}$:
\Weq{}{15}{\mathrm{A} = \begin{pmatrix}\alpha, & \nu^{-1}\beta\\ -\nu\beta', & \alpha'\end{pmatrix},}
and from this, by \Go{\Here-e-2-69-3}{(3)} and \Go{\Here-e-2-69-7}{(7)}, we form
\Weq{}{16}{A = R\mathrm{A}R^{-1}.}

Despite the isomorphism, the group $\Gamma_p$ cannot be transformed into $L_p$ or $\Lambda_p$, at least not by substitutions whose numbers belong to the field $\mathfrak{E}_{2,p}$. To carry out the transformation, we would have to pass to a field of higher degree in which \emph{all} numbers of $\mathfrak{E}_{2,p}$ are squares.

\WSec{2}{70}{Divisors of the group $L_p$ whose order is divisible by $p$.}{Divisors of the group Lp whose order is divisible by p.}
It is a problem of the greatest interest to determine all the divisors of the group $L_p$. The solution of this problem determines how we can represent the group $L_p$ by permutations of digits, and hence in which algebraic equations these groups can occur (\Go{\Here-s-2-28}{\S~28}, 2).

We have already considered the cyclic groups contained in $L_p$ in the preceding sections. We saw that the order of a cyclic group is either equal to $p$ or a divisor of $\tfrac{1}{2}(p-1)$ or of $\tfrac{1}{2}(p+1)$,
\NFolio{2}{272}and every divisor of these numbers also occurs among the orders of the cyclic groups. The index of a cyclic divisor can never be smaller than the corresponding one of $\tfrac{1}{2}(p^2-1)$, $p(p+1)$, $p(p-1)$.

If the order of a divisor $G$ of $L_p$ is divisible by $p$, it contains a cyclic group of order $p$, and by \Go{\Here-s-2-68}{\S~68} we can transform the group $G$ so that this cyclic group consists of the substitutions
\[T = \begin{pmatrix}1, & t\\ 0, & 1\end{pmatrix}, \quad t = 0, 1, 2, \ldots, p-1.\]
Now if $G$ also contains a substitution
\[A = \begin{pmatrix}a, & b\\ c, & d\end{pmatrix}\]
in which $c$ is nonzero, then it also contains
\Weq{e-2-70-1}{1}{\begin{pmatrix}1, & -ac^{-1}\\ 0, & 1\end{pmatrix}\begin{pmatrix}a, & b\\ c, & d\end{pmatrix}\begin{pmatrix}1, & -dc^{-1}\\ 0, & 1\end{pmatrix} = \begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix}.}
It follows further that it contains
\[\begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix}\begin{pmatrix}1, & t\\ 0, & 1\end{pmatrix}\begin{pmatrix}0, & -c^{-1}\\ c, & 0\end{pmatrix} = \begin{pmatrix}1, & 0\\ -c^2 t, & 1\end{pmatrix},\]
and thus every substitution
\[U = \begin{pmatrix}1, & 0\\ u, & 1\end{pmatrix}, \quad u = 0, 1, 2, \ldots, p-1.\]
Putting $U$ for $u = -1$ in place of $A$ in formula \Go{\Here-e-2-70-1}{(1)} shows that $G$ also contains the substitution $\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}$, which together with $U$ gives a system of generating elements of $L_p$ (\Go{\Here-s-2-65}{\S~65}), so that $G$ is identical to $L_p$. It follows that, if $G$ is not to be identical to $L_p$, it can contain only substitutions of the form
\[A = \begin{pmatrix}a, & b\\ 0, & a^{-1}\end{pmatrix}.\]
Conversely, all these substitutions form a group of order $\tfrac{1}{2}p(p-1)$, and hence a divisor of index $p+1$.

This group contains certain divisors of larger index, which we get by taking for $a$ not all values but all values of the form $a^s$, where $s$ is a divisor of $\tfrac{1}{2}(p-1)$. The order of such a group is $\tfrac{1}{2}p(p-1) : s$.

\NFolio{2}{273}If we think of the group $L_p$ as the group of linear substitutions
\[\eta = \frac{a\xi+b}{c\xi+d},\]
and let $\xi, \eta$ run, according to \Go{\Here-s-2-65}{\S~65}, through the numbers $\infty, 0, 1, \ldots, p-1$, then $G$ gives us the group of integral linear substitutions
\[\eta = a^2\xi + ab.\]

These are the substitutions that leave the digit $\infty$ unchanged and therefore give a permutation group on only $p$ digits. These are the same special metacyclic groups we considered in the seventeenth chapter of Vol. I.

The various groups obtained from $G$ by transformation leave one or another of the remaining $p$ indices\Sic{2x251} unchanged, and the total number of these groups is $p+1$.

\WSec{2}{71}{Divisors of the group $L_p$ whose order is not divisible by $p$.}{Divisors of the group Lp whose order is not divisible by p.}
To find the remaining divisors of $L_p$ whose order is not divisible by $p$, we can follow step by step the same path that led us to the polyhedral groups in the seventh and eighth chapters. Here we need only point out the main steps of the derivation and refer back there for the proofs, since exactly the same arguments were needed there.

For this we must view the group $L_p$, as explained in \Go{\Here-s-2-65}{\S~65}, as a group of linear fractional substitutions
\Weq{}{1}{\Theta(\xi) = \frac{a\xi+b}{c\xi+d}}
and let the variable $\xi$ take all $p^2+1$ numerical values of the congruence field $\mathfrak{E}_{2,p}$, including $\infty$. The advantage is that the equation
\Weq{e-2-71-2}{2}{\xi = \frac{a\xi+b}{c\xi+d}}
\NFolio{2}{274}always has two roots. These two roots are distinct if we exclude substitutions of the $p^{\text{th}}$ order, which of course cannot occur in a group whose order is not divisible by $p$ and which, by \Go{\Here-s-2-68}{\S~68}, 1, are the only ones for which the two roots of \Go{\Here-e-2-71-2}{(2)} coincide.

We call these two roots the poles of $\Theta$.

We consider a group $G$ whose order $n$ is not divisible by $p$ and which is to be a divisor of $L_p$. If $G$ contains the substitutions
\[\Theta_1,\ \Theta_2,\ \ldots,\ \Theta_{\nu-1}\]
but no others with the same pole $\alpha$, we call $\alpha$ \emph{a $\nu$-fold pole} (\Go{\Here-s-2-52}{\S~52}).

Now let $S$ be any substitution of the group $E_{2,p}$\Sic{2x252}. If we transform $L_p$ by $S^{-1}$, we get a group isomorphic to $L_p$, namely $S L_p S^{-1}$, and the same transformation takes $G$ to an isomorphic group $S G S^{-1}$.

Although the substitutions of this latter group do not have real coefficients, each still has two poles, which we find by applying the substitution $S$ to the poles of $\Theta$. For if $\alpha$ is a pole of $\Theta$, then
\[S\,\Theta\,S^{-1}\,S(\alpha) = S\,\Theta(\alpha) = S(\alpha).\]
So, as in \Go{\Here-s-2-51}{\S~51}, 2, we have:

1. \emph{The group $G$ can be transformed so that any chosen substitution of the group has 0 and $\infty$ as its poles, and thus becomes multiplicative.}

We now list the theorems of \Go{\Here-s-2-52}{\S~52} in order, so far as they apply here, and will fill in details only where the changed assumptions require it:

2. \emph{If $\alpha$ is a $\nu$-fold pole, then the substitutions 1, $\Theta_1$, $\Theta_2$, $\ldots$, $\Theta_{\nu-1}$ form a cyclic group. All its substitutions can be put by a transformation into the form:}
\Weq{}{3}{\Theta(\xi) = \gamma^{h\frac{p^2-1}{\nu}}\,\xi, \quad h = 0, 1, \ldots, \nu-1 \quad (\S\,52, 3.).}

\NFolio{2}{275}Here $\gamma$ denotes a primitive root, so that $\gamma^{\frac{p^2-1}{\nu}}$ is a primitive $\nu^{\text{th}}$ root of unity of the congruence field $\mathfrak{E}_{2,p}$ (\Go{\Here-s-2-67}{\S~67}).

3. \emph{The two poles of a substitution $\Theta$ have the same multiplicity} (\Go{\Here-s-2-52}{\S~52}, 4).

If $Q$ is the cyclic group of the $\nu^{\text{th}}$ order consisting of the powers of $\Theta$, and $n = \nu\mu$, we get
\[G = Q + \psi_1 Q + \cdots + \psi_{\mu-1} Q,\]
where $\psi_1, \ldots, \psi_{\mu-1}$ are substitutions of $G$, and

4. \emph{the numbers}
\Weq{}{4}{\alpha,\ \psi_1(\alpha) = \alpha_1,\ \psi_2(\alpha) = \alpha_2,\ \ldots,\ \psi_{\mu-1}(\alpha) = \alpha_{\mu-1}}
\emph{form a system of conjugate poles of the group $G$, all of the same multiplicity.}

Thus all the poles of the group $G$ can be grouped into systems of conjugate poles, giving us the indeterminate equation
\Weq{e-2-71-5}{5}{\begin{aligned}
2n - 2 &= \mu(\nu-1) + \mu'(\nu'-1) + \mu''(\nu''-1) \ldots \\
&= nh - \mu - \mu' - \mu'' \ldots,
\end{aligned}}
where $h$ is the number of systems of conjugate poles; and we saw in \Go{\Here-s-2-52}{\S~52} that this equation admits only a limited number of solutions.

To find the divisors of the congruence groups corresponding to these solutions, we can simply take the formulas for the polyhedral groups set up in the eighth chapter and replace the roots of unity in them by the roots of unity of the field $\mathfrak{E}_{2,p}$ defined in \Go{\Here-s-2-67}{\S~67}, since the same rules apply when we calculate with them. Of course, only roots of unity whose order is a divisor of $p^2 - 1$ can occur.

Finally, for each such group we must still check whether its substitutions are contained in $L_p$ or in a group isomorphic to it. We then have the following cases of solutions of equation \Go{\Here-e-2-71-5}{(5)}, with $\gamma$ always denoting a primitive root of the field $\mathfrak{E}_{2,p}$ (\Go{\Here-s-2-55}{\S~55}).

I. \emph{Cyclic groups of order $n$,}\quad $\begin{aligned} h &= 2,\ \nu = \nu' = n \\ \mu &= \mu' = 1 \end{aligned}$
\[C_n = \begin{pmatrix} \gamma^{\frac{p^2-1}{2n}\lambda}, & 0 \\[2pt] 0, & \gamma^{-\frac{(p^2-1)}{2n}\lambda} \end{pmatrix},
\quad \lambda = 0, 1, \ldots, n-1.\]

\NFolio{2}{276}This group is real if $n$ is a divisor of $\tfrac{1}{2}(p-1)$, for then and only then are the exponents of $\gamma$ divisible by $p+1$. The group is contained in $\Gamma_p$ and at the same time in $\Lambda_p$ (\Go{\Here-s-2-69}{\S~69}) if $\gamma^{\frac{p^2-1}{2n}}$, $\gamma^{-\frac{p^2-1}{2n}}$ are conjugate, that is, if
\[\gamma^{-\frac{p^2-1}{2n}} = \gamma^{p\frac{p^2-1}{2n}}
\quad \text{or} \quad
\gamma^{(p+1)\frac{p^2-1}{2n}} = 1,\]
or in other words if $n$ is a divisor of $\tfrac{1}{2}(p+1)$. This agrees with \Go{\Here-s-2-68}{\S~68}, which shows that there are no cyclic groups except those whose order is $p$ or a divisor of $\tfrac{1}{2}(p-1)$ or $\tfrac{1}{2}(p+1)$. In the other polyhedral groups $h = 3$, and we have:

II. \emph{Dihedral groups} of order $2m$,\quad $\begin{aligned} \nu &= \nu' = 2,\ \nu'' = m \\ \mu &= \mu' = m,\ \mu'' = 2 \end{aligned}$
\[D_m = \begin{pmatrix} \gamma^{\frac{p^2-1}{2m}\lambda}, & 0 \\[2pt] 0, & \gamma^{-\frac{p^2-1}{2m}\lambda} \end{pmatrix},
\begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{2m}\lambda} \\[2pt] -\gamma^{-\frac{p^2-1}{2m}\lambda}, & 0 \end{pmatrix},
\quad \lambda = 0, 1, \ldots, m-1.\]

This group is contained in $L_p$ if $p \equiv 1 \pmod{2m}$, and in $\Gamma_p$ if $p \equiv -1 \pmod{2m}$, as in case I.

We have chosen the second representation of the dihedral group given in \Go{\Here-s-2-55}{\S~55}, since it makes the cases a little easier to distinguish than the first does.

III. \emph{Tetrahedral group,}\quad $\begin{aligned} \nu &= 2,\ \nu' = 3,\ \nu'' = 3,\ n = 12 \\ \mu &= 6,\ \mu' = 4,\ \mu'' = 4. \end{aligned}$

To represent this group, note that the field $\mathfrak{E}_{2,p}$ always contains an $8^{\text{th}}$ root of unity $\gamma^{\frac{p^2-1}{8}}$. Thus, by \Go{\Here-s-2-56}{\S~56}, we get the three generating substitutions
\[\Theta = \begin{pmatrix} \gamma^{\frac{p^2-1}{4}}, & 0 \\[2pt] 0, & \gamma^{-\frac{p^2-1}{4}} \end{pmatrix},
\quad
\psi = \begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{4}} \\[2pt] -\gamma^{-\frac{p^2-1}{4}}, & 0 \end{pmatrix},
\quad
\psi_1 = \psi\,\Theta = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
\[\Tight \chi = \begin{pmatrix} \dfrac{1}{\sqrt{-2}}\,\gamma^{\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{-2}}\,\gamma^{\frac{p^2-1}{8}} \\[8pt] \dfrac{1}{\sqrt{-2}}\,\gamma^{-\frac{p^2-1}{8}}, & -\dfrac{1}{\sqrt{-2}}\,\gamma^{-\frac{p^2-1}{8}} \end{pmatrix}.\]

1) If $p \equiv 1 \pmod{4}$, then $\gamma^{\frac{p^2-1}{4}}$ is real, and $\gamma^{\frac{p^2-1}{8}}$ is real or purely imaginary according as $p \equiv 1$ or $\equiv 5 \pmod{8}$.
\NFolio{2}{277}In agreement with this, $\sqrt{-2}$ is also real or purely imaginary (Vol.~I, \Go{\Here-s-1-138}{\S~138}, 4, 6), so in these cases $\Theta$, $\psi$, $\chi$, and hence the whole tetrahedral group, are real.

2) But if $p \equiv 3 \pmod{4}$, then $\gamma^{\frac{p^2-1}{4}}$, $\gamma^{-\frac{p^2-1}{4}}$ are conjugate imaginaries, since $\gamma^{(p+1)\frac{p^2-1}{4}} = 1$.

If $p \equiv 3 \pmod{8}$, then $\sqrt{-2}$ is real and $\gamma^{\frac{p^2-1}{8}(p+1)} = -1$, so $\gamma^{\frac{p^2-1}{8}}$ and $-\gamma^{-\frac{p^2-1}{8}}$\Sic{2x253} are conjugate imaginaries; and if $p \equiv 7 \pmod{8}$, then $\sqrt{-2}$ is purely imaginary and $\gamma^{\frac{p^2-1}{8}}$ and $\gamma^{-\frac{p^2-1}{8}}$ are conjugate imaginaries. Consequently, in these cases $\Theta$, $\psi_1$, $\chi$ belong to the group $\Gamma_p$. Thus \emph{in every case the group} $L_p$ contains a tetrahedral group.

For $p = 5$, for example, since $-2$ is a quadratic nonresidue modulo 5, we can set $\varepsilon = \sqrt{-2}$, and since $\pm 2$ are the two primitive roots modulo 5, we can take, say,
\[\gamma^6 = -2, \quad \gamma^3 = \sqrt{-2}, \quad \gamma = 1 + \sqrt{-2}.\]
Then
\Weq{e-2-71-6}{6}{\begin{aligned}
&\Theta = \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix},\quad
\psi = \begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},\quad
\psi_1 = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \\
&\chi = \begin{pmatrix} 1, & 1 \\ 2, & -2 \end{pmatrix},\quad
\chi^2 = \begin{pmatrix} 2, & 1 \\ 2, & -1 \end{pmatrix},
\end{aligned}}
and from this we get the required tetrahedral group for $p = 5$ [\Go{\Here-e-2-56-3}{\S~56, (3)}]:
\Weq{}{7}{\begin{aligned}
&\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},
\begin{pmatrix} 2, & 0 \\ 0, & -2 \end{pmatrix},
\begin{pmatrix} 0, & 2 \\ 2, & 0 \end{pmatrix},
\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \\
&\begin{pmatrix} 1, & 1 \\ 2, & -2 \end{pmatrix},
\begin{pmatrix} 2, & 2 \\ 1, & -1 \end{pmatrix},
\begin{pmatrix} -1, & 1 \\ 2, & 2 \end{pmatrix},
\begin{pmatrix} -2, & 2 \\ 1, & 1 \end{pmatrix} \\
&\begin{pmatrix} 2, & 1 \\ 2, & -1 \end{pmatrix},
\begin{pmatrix} -1, & 2 \\ 1, & 2 \end{pmatrix},
\begin{pmatrix} 1, & 2 \\ 1, & -2 \end{pmatrix},
\begin{pmatrix} -2, & 1 \\ 2, & 1 \end{pmatrix}.
\end{aligned}}
This group is a divisor of $L_5$ of index 5.

IV. \emph{Octahedral group.}

The octahedral group contains a cyclic group of order 4, so the octahedral group can exist only if $\tfrac{1}{2}(p-1)$ or $\tfrac{1}{2}(p+1)$ is divisible by 4, that is, if $p \equiv \pm 1 \pmod{8}$.

\NFolio{2}{278}Under this assumption, the formulas in \Go{\Here-s-2-57}{\S~57} give us an octahedral group.

The generating substitutions are:
\[\Theta = \begin{pmatrix} \gamma^{\frac{p^2-1}{8}}, & 0 \\ 0, & \gamma^{-\frac{p^2-1}{8}} \end{pmatrix}, \quad
\psi = \begin{pmatrix} 0, & \gamma^{\frac{p^2-1}{4}} \\ \gamma^{\frac{p^2-1}{4}}, & 0 \end{pmatrix}\]
\Weq{}{8}{\Tight \chi = \begin{pmatrix} \dfrac{1}{\sqrt{2}}\,\gamma^{-\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{2}}\,\gamma^{-\frac{p^2-1}{8}} \\[2mm] \dfrac{-1}{\sqrt{2}}\,\gamma^{\frac{p^2-1}{8}}, & \dfrac{1}{\sqrt{2}}\,\gamma^{\frac{p^2-1}{8}} \end{pmatrix}.}

This group is real if $p\equiv 1 \pmod{8}$, and imaginary but contained in $\Gamma_p$ if $p\equiv -1 \pmod{8}$.

The first example is $p=7$. Here $-1$ is a quadratic nonresidue, so we can set $\varepsilon=\sqrt{-1}=i$. If we take $\gamma=2+i$, $\gamma^7=2-i$, $\gamma^6=2\,(1+i)$, $\gamma^8=5$, then $\gamma$ is a primitive root, since $\gamma,\gamma^2,\dots,\gamma^7$ are all distinct and $5$ is a real primitive root modulo 7, so that every nonzero number in the field $\mathfrak{E}_{2,7}$ can be written in the form
\[5^{\mu}\gamma^{\nu} = \gamma^{8\mu+\nu}\]
when we take
\[\begin{gathered}
\mu = 0,\ 1,\ 2,\ 3,\ 4,\ 5,\\
\nu = 0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7.
\end{gathered}\]

Also, $\sqrt{2}=3$, and so the substitutions $\Theta,\psi,\chi$ are:
\Weq{e-2-71-9}{9}{\begin{pmatrix} 2\,(1+i), & 0 \\ 0, & 2\,(1-i) \end{pmatrix}, \
\begin{pmatrix} 0, & i \\ i, & 0 \end{pmatrix}, \
\begin{pmatrix} 4\,(1-i), & 4\,(1-i) \\ -4\,(1+i), & 4\,(1+i) \end{pmatrix}.}

To pass to the real form, we must proceed as in \Go{\Here-s-2-69}{\S~69}. We pass from the substitutions $B$ to the substitutions $\mathrm{A}$ by setting $\nu=\gamma^3=2-3i$, and from \Go{\Here-e-2-71-9}{(9)} we get, for $\Theta,\psi,\chi$ in the group $\Lambda_p$:
\Weq{}{10}{\begin{pmatrix} 2+2i, & 0 \\ 0, & 2-2i \end{pmatrix}, \
\begin{pmatrix} 0, & 3-2i \\ 3+2i, & 0 \end{pmatrix}, \
\begin{pmatrix} 4-4i, & 1-4i \\ 1+4i, & 4+4i \end{pmatrix}.}

Here we must also set
\[R = \begin{pmatrix} 4, & 4i \\ i, & 1 \end{pmatrix},\]
\NFolio{2}{279}and then by forming $R\,\mathrm{A}\,R^{-1}$ we get the generating substitutions of the octahedral group in real form:
\[\Theta = \begin{pmatrix} 2, & 1 \\ 3, & 2 \end{pmatrix}, \
\psi = \begin{pmatrix} 2, & 2 \\ 1, & -2 \end{pmatrix}, \
\omega = \psi\,\Theta = \begin{pmatrix} 3, & -1 \\ 3, & -3 \end{pmatrix}\]
\Weq{e-2-71-11}{11}{\Tight \chi = \begin{pmatrix} 0, & 2 \\ 3, & 1 \end{pmatrix}, \
\chi^2 = \begin{pmatrix} -1, & 2 \\ 3, & 0 \end{pmatrix}.}

It is now easy to form the complete group as in \Go{\Here-s-2-57}{\S~57}, and there is no need to carry this out any further.

\emph{The octahedral group for $p=7$ is a divisor of $L_7$ of index 7.}

V. \emph{Icosahedral group}.

When $p=5$, $L_p$ itself is an icosahedral group. For other values of $p$, an icosahedral group can be contained in $L_p$ only if $p^2-1$ is divisible by 5, that is, if $p\equiv\pm 1 \pmod{5}$. We then get the generating substitutions of such a group from \Go{\Here-s-2-58}{\S~58}.

If, for short, we set
\[\gamma^{\frac{p^2-1}{10}} = \varrho,\]
we must substitute $\varrho^2$ for $\varepsilon$ in the formulas of \Go{\Here-s-2-58}{\S~58}, and we get
\Weq{}{12}{\Theta = \begin{pmatrix} \varrho, & 0 \\ 0, & \varrho^{-1} \end{pmatrix}, \
\psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad
\chi = \begin{pmatrix} \dfrac{1}{\varrho^2-\varrho^{-2}}, & \dfrac{1}{\varrho-\varrho^{-1}} \\[2mm] \dfrac{1}{\varrho-\varrho^{-1}}, & \dfrac{-1}{\varrho^2-\varrho^{-2}} \end{pmatrix}\ [\S\,58,\,(26)].
\Sic{2x254}}

If $p\equiv 1 \pmod{5}$, then $\varrho$, and with it the whole group, is real. But if $p\equiv -1 \pmod{5}$, then $\varrho$ and $\varrho^{-1}$ are conjugate, so the group we have found is contained in $\Gamma_p$, and to get the icosahedral group in $L_p$ we must first transform it as in \Go{\Here-s-2-69}{\S~69}.

For $p=11$ we get a real icosahedral group of index 11 at once.

\NFolio{2}{280}For $\varrho=\gamma^{12}$ we can choose any primitive root modulo 11, for example 8. Then $\varrho^{-1}=7$ and
\[\varrho-\varrho^{-1}=1,\quad \varrho^2-\varrho^{-2}=4,\]
so
\Weq{e-2-71-13}{13}{\Theta = \begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix}, \
\psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \
\chi = \begin{pmatrix} -3, & 1 \\ 1, & 3 \end{pmatrix}.}

This settles what types of divisors can occur in the group $L_p$, and also shows that all these divisors really are present. We have left aside the question of how to get all possible divisors of each type. On that point we will make just the following remarks.

If we take a group $G$ we have found and transform it by any substitution of the group $L_p$, we get a conjugate divisor. But if we transform it by an imaginary substitution of the group $E_p$, the transformed group may turn out to be real all the same, and not conjugate to $G$ within $L_p$ (although both are conjugate divisors of $E_p$). Thus, in general, from the octahedral and the icosahedral group we get a second, nonconjugate group by transforming with $
$. For the tetrahedral group this gives a new group only if $p\equiv\pm 1 \pmod{8}$. The second group is given by the formula:
\Weq{e-2-71-14}{14}{%
\quad (N=\varepsilon^2).}

To show how this works in the examples $p=5,7,11$, it is convenient to transform the group \Go{\Here-e-2-71-11}{(11)}\Sic{2x255} found above for $p=7$ so that the substitution $\chi$, which is of order three, takes the normal form $S$. This transformation is easy to find, and in this case it gives:
\[%
= \psi',\]
\NFolio{2}{281}from which we get by composition
\Weq{}{16}{\psi' \Theta' \chi' = %
.}
In the three cases, then, we can take the following generating substitutions of the tetrahedral, octahedral, and icosahedral groups [\Go{\Here-e-2-71-6}{(6)}, \Go{\Here-e-2-71-13}{(13)}, \Go{\Here-e-2-71-15}{(15)}]:
\[p = 5. \quad %
.\]

By repeated composition, which can be arranged in many different ways, we readily get the complete groups from these substitutions:
\[\begin{gathered}
p = 5.\\[2pt]
%
\\[2pt]
x = 1, 2, 3; \quad z = 1, 2, 4\\
(z \text{ quadratic residue of } 7).
\end{gathered}\]
\[\Tight \begin{gathered}
p = 11.\\[2pt]
%
\\[2pt]
x = 1, 2, 3, 4, 5; \quad z = 1, 3, 4, 5, 9\\
(z \text{ quadratic residue of } 11).
\end{gathered}\]

Applying transformation \Go{\Here-e-2-71-14}{(14)} gives no new group for $p = 5$; for $p = 7, 11$ we get a different group in each case, by taking for $z$ the series of quadratic nonresidues instead of the residues\footnote{The fact that the congruence groups are simple was already known to Galois. He also knew the divisors of index $p$ for $p = 5, 7, 11$. These groups were studied in more detail by Serret (Cours d'algèbre supérieure) and by C. Jordan (Traité des Substitutions). Cf. Weber, Elliptische Functionen etc., \S~84 and the following section. The complete list of all divisors is due to Gierster (Math. Ann., vol.~XVIII). For a detailed treatment of the congruence groups, see ``Klein-Fricke, Vorlesungen über die Theorie der elliptischen Modulfunctionen'', vol.~I, Leipzig 1890.}.

\NextFolio{2}{282}\WSec{2}{72}{Constitution of the group $L_7$ of order 168.}{Constitution of the group L₇ of order 168.}
Among the simple groups found here, the next after the icosahedral group, which reappears here as $L_5$, is the group $L_7$ of order 168, which, as we have seen, contains an octahedral group as a divisor. We will meet this remarkable group several more times, so let us look a little more closely at how it is built.

In \Go{\Here-s-2-57}{\S~57} the octahedral group is represented by three elements $\chi, \omega, \Theta$ in the form:
\Weq{e-2-72-1}{1}{\chi^\lambda \omega^\mu \Theta^\nu, \quad \lambda = 0, 1, 2; \ \mu = 0, 1; \ \nu = 0, 1, 2, 3.}

These elements satisfy the relations
\Weq{e-2-72-2}{2}{\omega\chi = \chi^2\omega, \quad \Theta\omega = \omega\Theta^3, \quad \Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3,}
and we have shown that these conditions, together with the orders 3, 2, 4 of the elements $\chi, \omega, \Theta$, are sufficient to characterize the system \Go{\Here-e-2-72-1}{(1)} as an octahedral group.

From \Go{\Here-e-2-72-2}{(2)} we deduced in \Go{\Here-s-2-57}{\S~57} the formulas
\Weq{e-2-72-3}{3}{\begin{gathered}
\omega\chi = \chi^2\omega, \quad \omega\chi^2 = \chi\omega, \quad \Theta^2\chi^2 = \chi^2\omega\Theta,\\
\Theta\chi = \chi^2\omega\Theta^2, \quad \Theta^2\chi = \chi\omega\Theta^3, \quad \Theta^3\chi = \chi^2\Theta,\\
\Theta\omega = \omega\Theta^3, \quad \Theta^2\omega = \omega\Theta^2, \quad \Theta^3\omega = \omega\Theta, \quad \Theta\chi^2 = \chi\Theta^3,
\end{gathered}}
which we will use several times later.

In \Go{\Here-s-2-71}{\S~71} we also represented the octahedral group as a congruence group modulo 7, and there in formulas \Go{\Here-e-2-71-11}{(11)} we found
\Weq{e-2-72-4}{4}{\chi = 
.}
For what follows, however, it is convenient to transform the group once more to make the calculations simpler.
\NFolio{2}{283}We have already seen that the group $L_7$ contains divisors of order 21 and index $= 8$, which are particularly important for our purpose. Of the conjugate divisors of index 8, the simplest and most convenient for calculation is the one consisting of all substitutions
\Weq{e-2-72-5}{5}{%
 \pmod{7},}
so we want to arrange the transformation so that $\chi$ appears in this form. We do this by transforming the substitutions \Go{\Here-e-2-72-4}{(4)} by $%
$, which gives from \Go{\Here-e-2-72-4}{(4)}
\Weq{e-2-72-6}{6}{\chi = %
.}

For a clearer view, let us now put the whole octahedral group in a table whose six rows contain the elements $\Theta^\lambda,\Br  \omega\Theta^\lambda,\Br  \chi\Theta^\lambda,\Br  \chi\omega\Theta^\lambda,\Br  \chi^2\Theta^\lambda,\Br  \chi^2\omega\Theta^\lambda$ for $\lambda = 0, 1, 2, 3$:
\Weq{e-2-72-7}{7}{\begin{gathered}
%
.
\end{gathered}}

To get the whole group $L_7$, we must add one more element of the $7^{\text{th}}$ order, for which we choose
\Weq{}{8}{\tau = %
.}

\NFolio{2}{284}The whole group $L_7$ is then represented as follows:
\Weq{e-2-72-9}{9}{\tau^\varrho \chi^\lambda \omega^\mu \Theta^\nu, \quad \begin{aligned} \varrho &= 0, 1, 2, 3, 4, 5, 6\\ \lambda &= 0, 1, 2; \ \mu = 0, 1\\ \nu &= 0, 1, 2, 3. \end{aligned}}

That all these elements \Go{\Here-e-2-72-9}{(9)} are distinct follows simply from the fact that no power of $\tau$ whose exponent is not divisible by 7 can lie in the octahedral group, since the octahedral group has no element of the $7^{\text{th}}$ order.

The group \Go{\Here-e-2-72-5}{(5)} of the $21^{\text{st}}$ order contained in the group $L_7$ is then represented in the form $\tau^\varrho \chi^\lambda$.

To characterize how the elements \Go{\Here-e-2-72-9}{(9)} compose, it clearly suffices to express the elements
\Weq{e-2-72-10}{10}{\Theta\tau^\varrho, \ \omega\tau^\varrho, \ \chi\tau^\varrho}
in the form \Go{\Here-e-2-72-9}{(9)} for each $\varrho$, since this, together with the compositions in the octahedral group, lets us put the symbolic product of any two elements of the form \Go{\Here-e-2-72-9}{(9)} back into that form.

Now since
\Weq{}{11}{\tau^\varrho = \begin{pmatrix} 1, & \varrho \\ 0, & 1 \end{pmatrix},}
we get at once from \Go{\Here-e-2-72-6}{(6)}
\Weq{e-2-72-12}{12}{\chi\tau^\varrho = \tau^{4\varrho}\chi,}
and from this
\Weq{e-2-72-13}{13}{\chi^2\tau^\varrho = \tau^{2\varrho}\chi^2,}
and it is easy to see that these six relations follow from the single relation:
\Weq{}{14}{\chi\tau = \tau^4\chi.}

But the remaining compositions \Go{\Here-e-2-72-10}{(10)} can be found only by actually working them out case by case, and table \Go{\Here-e-2-72-7}{(7)} serves us well here. We use it by forming the elements
\[\tau^{\varrho'} \omega \tau^\varrho, \quad \tau^{\varrho'} \Theta \tau^\varrho\]
for each value of $\varrho$ and determining $\varrho'$ so that they appear in the table, which can always be done in just one way.

\NFolio{2}{285}A straightforward, if somewhat laborious, calculation gives
\Weq{e-2-72-15}{15}{\begin{array}{rl@{\qquad}rl}
\omega\tau &{}= \tau^2\chi^2\omega\Theta^2, & \Theta\tau &{}= \tau^3\omega\Theta\\
\omega\tau^2 &{}= \tau\chi^2\Theta^3, & \Theta\tau^2 &{}= \tau\chi\omega\Theta^3\\
\omega\tau^3 &{}= \tau^5\chi\Theta^2, & \Theta\tau^3 &{}= \tau^5\chi\omega\\
\omega\tau^4 &{}= \tau^4\chi^2\Theta, & \Theta\tau^4 &{}= \tau^6\omega\Theta^2\\
\omega\tau^5 &{}= \tau^3\chi^2\omega\Theta, & \Theta\tau^5 &{}= \tau^2\Theta^3\\
\omega\tau^6 &{}= \tau^6\omega\Theta^3, & \Theta\tau^6 &{}= \tau^4\chi^2\Theta^2.
\end{array}}

All twelve relations, however, can be deduced from four of them, which can be chosen in many different ways. For example, we can choose the following four fundamental relations:
\Weq{}{16}{\begin{array}{c}
\omega\tau = \tau^2\chi^2\omega\Theta^2, \quad \omega\tau^3 = \tau^5\chi\Theta^2, \quad \omega\tau^4 = \tau^4\chi^2\Theta,\\
\Theta\tau = \tau^3\omega\Theta.
\end{array}}
The others all follow easily from these with the help of formulas \Go{\Here-e-2-72-3}{(3)}, \Go{\Here-e-2-72-12}{(12)}, \Go{\Here-e-2-72-13}{(13)}, for example:
\[\omega\tau^5 = \tau^4\chi^2\Theta\tau = \tau^4\chi^2\tau^3\omega\Theta = \tau^3\chi^2\omega\Theta,\]
and likewise for the rest.

Just as we saw before that we can take $\chi$ and $\Theta$ as generators of the octahedral group, we can now take the two elements $\omega, \tau$ as generators of the group $L_7$, for it follows from \Go{\Here-e-2-72-15}{(15)} that
\Weq{e-2-72-17}{17}{\Theta^3 = \omega\tau\omega\tau^6, \quad \chi = \tau^2\Theta\tau^3\omega.}

In summary, we have the following result:

I. \emph{If four elements $\tau, \chi, \omega, \Theta$ of orders 7, 3, 2, 4 are given and satisfy the relations}
\[\begin{array}{ccc}
\omega\chi = \chi^2\omega, & \Theta\omega = \omega\Theta^3, & \Theta\chi = \chi^2\omega\Theta^2,\\
\Theta^2\chi = \chi\omega\Theta^3, & \omega\tau = \tau^2\chi^2\omega\Theta^2, & \omega\tau^3 = \tau^5\chi\Theta^2,\\
\omega\tau^4 = \tau^4\chi^2\Theta, & \Theta\tau = \tau^3\omega\Theta, & \chi\tau = \tau^4\chi,
\end{array}\]
\emph{then the 168 elements}
\[\sigma = \tau^\varrho \chi^\lambda \omega^\mu \Theta^\nu,\]
\emph{as $\varrho, \lambda, \mu, \nu$ run through complete systems of residues modulo 7, 3, 2, 4, form a simple group of the $168^{\text{th}}$ order, and $\omega$ and $\tau$ can be taken as generators of this group.}

\NFolio{2}{286}Among the divisors of this group, we single out the octahedral group
\[\chi^\lambda \omega^\mu \Theta^\nu\]
of index 7, then the elements
\[\tau^\varrho \chi^\lambda,\]
which by relations \Go{\Here-e-2-72-12}{(12)} and \Go{\Here-e-2-72-13}{(13)} form a group of the $21^{\text{st}}$ order and thus a divisor of the whole group of index 8, and finally the group of the $8^{\text{th}}$ order $\omega^\mu \Theta^\nu$. The whole group can also be represented in a different order as follows:
\[\chi^\lambda \omega^\mu \Theta^\nu \tau^\varrho, \quad \omega^\mu \Theta^\nu \chi^\lambda \tau^\varrho, \quad \tau^\varrho \omega^\mu \Theta^\nu \chi^\lambda.\]

\UnitStart{c-2-10}{2}{Chapter 10. General theory of metacyclic equations.}{Volume II, Chapter 10}
\NextFolio{2}{287}\BookHead{Third Book.}{Applications of group theory.}
\NextFolio{2}{289}\ChapterHead{Tenth Chapter.}{General theory of metacyclic equations.}
\WSec{2}{73}{The resolvents of the composition series.}{The resolvents of the composition series.}
The theorems of general group theory treated in the first book of this volume have important algebraic consequences when we apply them to the Galois group of an equation.

We now take an arbitrary field $\Omega$ as our domain of rationality. Let $f(x) = 0$ be an equation in this field with no multiple roots, and let $P$ be its Galois group. Let this group $P$ have a normal divisor $Q$. We denote the order of $P$ by $n$ and the index of the divisor $Q$ by $j$, so that $n : j$ is the order of $Q$.

In Vol. I (\Go{\Here-s-1-156}{\S~156}) we saw that the group of $f(x)$ is reduced to $Q$ by adjoining a root of an irreducible normal equation of the $j^{\text{th}}$ degree, and we called this auxiliary equation of the $j^{\text{th}}$ degree a \emph{partial resolvent}.

We found the Galois group of this partial resolvent as follows. Let $\psi$ be a function of the roots of $f(x)$ belonging to the group $Q$, and let $P$ be decomposed into the cosets
\[P = Q + Qa + Qb + Qc + \cdots,\]
where $a, b, c, \ldots$ are certain permutations in $P$. Then the whole coset $Qa$ takes $\psi$ to one and the same function $\psi_a$, and the Galois group of the resolvent consists of the substitutions
\[(\psi, \psi), (\psi, \psi_a), (\psi, \psi_b), (\psi, \psi_c), \ldots.\]

\NFolio{2}{290}In composing two of these substitutions, we must bear in mind that
\[(\psi, \psi_b) = (\psi_a, \psi_{ab}),\]
so that
\[(\psi, \psi_a)(\psi, \psi_b) = (\psi, \psi_{ab}).\]
Thus these substitutions compose in just the same way as the cosets do according to \Go{\Here-s-2-4}{\S~4} of this volume, and it follows that:

1. \emph{The Galois group of the partial resolvent belonging to $Q$ is isomorphic to the group complementary to $Q$, namely $P/Q$.}

Now take any composition series of $P$ with its corresponding index series (\Go{\Here-s-2-6}{\S~6}):
\Weq{e-2-73-1}{1}{\begin{gathered}
P,\ P_1,\ P_2,\ \ldots,\ P_{\mu-1},\ 1 \\
j_1,\ j_2,\ \ldots,\ j_{\mu-1},\ j_\mu.
\end{gathered}}
By what we have just said, the group of the equation $f = 0$ is reduced from $P$ to $P_1$ by adjoining \emph{one} root of a normal equation of degree $j_1$. It is then reduced to $P_2$ by a root of a normal equation of degree $j_2$, and so on, until finally the equation is solved completely by a root of a normal equation of degree $j_\mu$.

The theorem on the invariance of the index series (\Go{\Here-s-2-6}{\S~6}, I) now sheds new light on this way of solving the equation.

2. \emph{To solve the equation $f = 0$, we must adjoin in succession one root apiece of normal equations of degrees $j_1, j_2, \ldots, j_\mu$. The order of the degrees of these resolvents can change, but not the collection as a whole.}

The numbers $j_1, j_2, \ldots, j_\mu$ thus go much deeper into the nature of an equation, or more generally of the fields defined by the equation, than, say, the degree of the equation. For while the degree can be changed in any number of ways by transformation, if we introduce functions of the roots as new unknowns, the numbers $j_1, j_2, \ldots, j_\mu$ are always preserved and are true \emph{invariants} of the normal field defined by the equation.
\NFolio{2}{291}The order $n$ of the group $P$ itself is also among these invariants and is determined by the $j$ as follows:
\Weq{e-2-73-2}{2}{n = j_1 j_2 \cdots j_{\mu-1} j_\mu.}

For by the meaning of the indices, $n : j_1$ is the order of $P_1$, $n : j_1 j_2$ is the order of $P_2$, and so on, and since the last of the orders is $1$, formula \Go{\Here-e-2-73-2}{(2)} follows.

In general, each term of a composition series of $P$ is a normal divisor only of the term just before it. But individual terms can also occur that are normal divisors of terms farther back in the series. Terms that are normal divisors of $P$ itself, and hence of all the terms before them in the composition series, are especially important. Let us see what algebraic consequences can be drawn from this.

Let $P_\nu$ be a term of series \Go{\Here-e-2-73-1}{(1)} that is also a normal divisor of $P$. The index of $P_\nu$ in $P$ is $j_1 j_2 \ldots j_\nu$, and this product is the degree of the partial resolvent that reduces the group $P$ to $P_\nu$, which we will denote by $\chi(y) = 0$. By theorem 1, the group of this resolvent, which is a normal equation, is $P/P_\nu$.

We can now easily find a composition series for this group together with its corresponding index series, namely:
\Weq{e-2-73-3}{3}{\begin{gathered}
P/P_\nu,\ P_1/P_\nu,\ P_2/P_\nu,\ \ldots,\ P_{\nu-1}/P_\nu,\ 1 \\
j_1,\quad j_2,\quad \ldots,\quad j_{\nu-1},\quad j_\nu.
\end{gathered}}

For by theorem 1 of \Go{\Here-s-2-6}{\S~6}, $P_1/P_\nu$ is a normal divisor of $P/P_\nu$ of index $j_1$, and it is a maximal normal divisor, since by \Go{\Here-s-2-6}{\S~6}, 2, no normal divisor of $P/P_\nu$ can lie above $P_1/P_\nu$ if no normal divisor of $P$ lies above $P_1$. The same argument applies to the following terms of \Go{\Here-e-2-73-3}{(3)}.

From this we draw one more important consequence. We have already shown in \Go{\Here-s-2-7}{\S~7} that, if $Q$ is any normal divisor of $P$, we can find a composition series of $P$ in which $Q$ occurs. If $R$ is another normal divisor of $P$ and at the same time a divisor of $Q$, we can arrange the composition series of $P$ so that $Q$ and $R$ both occur in it.

Let us fix such a composition series:
\Weq{}{4}{P,\ Q',\ Q'',\ \ldots,\ Q,\ \ldots,\ R.}

\NFolio{2}{292}By \Go{\Here-e-2-73-3}{(3)} we can derive from it the composition series of the two groups $P/Q$ and $P/R$, which we indicate as follows:
\Weq{}{5}{P/Q,\ Q'/Q,\ Q''/Q,\ \ldots,\ 1}
\Weq{}{6}{\Tight P/R,\ Q'/R,\ Q''/R,\ \ldots,\ Q/R \ldots.}

Now the index of the divisor $Q'/Q$ of $P/Q$ is equal to the index of the divisor $Q'$ of $P$, and so also to the index of $Q'/R$ in $P/R$ (\Go{\Here-s-2-6}{\S~6}, 1); and the same holds for the following terms. We therefore state the theorem:

3. \emph{If $Q$ and $R$ are normal divisors of $P$, and if $R$ is a divisor of $Q$, then the index series of $P/Q$ is part of the index series of $P/R$.}

If the indices $j_1, j_2, \ldots, j_\nu$ are all primes, then solving the resolvent $\chi(y) = 0$ reduces to solving a chain of cyclic equations of degrees $j_1, j_2, \ldots, j_\nu$. So this resolvent is metacyclic in the sense we fixed in the seventeenth chapter of Vol. I, according to which metacyclic equations are the same as those otherwise called algebraically solvable.

An irreducible equation $f(x) = 0$ is metacyclic if the index series of its group consists entirely of primes. In the passage cited we examined the conditions for metacyclic equations of prime degree, and now we must carry these considerations through in the general case, where the degree of the equation may be composite in any way.

\WSec{2}{74}{Metacyclic equations.}{Metacyclic equations.}
If $f(x) = 0$ is an irreducible equation of the $m^{\text{th}}$ degree and $P$ is its Galois group, then $P$ is transitive. Let a composition series and its index series for $P$ be
\Weq{e-2-74-1}{1}{\begin{gathered}
P,\ P_1,\ P_2,\ \ldots,\ P_{\mu-1},\ 1 \\
j_1,\ j_2,\ \ldots,\ j_{\mu-1},\ j_\mu.
\end{gathered}}

Since the last group $1$ is intransitive, an intransitive group must occur at some point in the composition series. Let $P_\lambda$, then, be the first intransitive group in series \Go{\Here-e-2-74-1}{(1)}. Then
\NFolio{2}{293}all the following groups $P_{\lambda+1},\Br  P_{\lambda+2},\Br  \ldots$, which are all divisors of $P_\lambda$, are intransitive too.

We should now recall theorems 1, 2, 3 of \Go{\Here-s-1-158}{\S~158} in Vol. I. Since $P_\lambda$ is a normal divisor of $P_{\lambda-1}$, it follows from those theorems that $P_{\lambda-1}$ is imprimitive; and once the group of $f(x) = 0$ has been reduced to $P_{\lambda-1}$ by the necessary adjunctions, adjoining a further root, of a normal equation of degree $j_\lambda$, splits the function $f(x)$ into several irreducible factors
\Weq{}{2}{f(x) = f_1(x)\, f_2(x) \ldots f_h(x),}
all of the same degree, whose number $h$ is a divisor of $j_\lambda$.

If we denote the degree of $f(x)$ by $m$ and the degree of $f_1(x)$ by $m_1$, then
\Weq{e-2-74-3}{3}{m = h\, m_1.}

By theorem 1 of \Go{\Here-s-1-158}{\S~158}, Vol.~I, cited above, the equations $f_1 = 0, f_2 = 0, \ldots, f_h = 0$ all have the same group, which we will denote by $Q$. If $\alpha,\Br  \alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_{m_1-1}$ are the roots of $f_1 = 0$, we get the group $Q$ by collecting the permutations of the $\alpha$ induced by $P_\lambda$. The first question is how the orders $p_\lambda$ and $q$ of the two groups $P_\lambda$ and $Q$ are related.

Several distinct permutations in $P_\lambda$ may produce the same element in $Q$, and so induce the same permutation of the $\alpha$. If $\pi_1, \pi_2$ are two different permutations in $P_\lambda$ that induce the same permutation among the $\alpha$, then $\pi_2 \pi_1^{-1} = \pi_0$ is a permutation that leaves the $\alpha$ fixed, and so $\pi_2 = \pi_0 \pi_1$. Conversely, if $\pi_0$ is any permutation in $P_\lambda$ that does not permute the roots $\alpha$, then the permutation $\pi_2 = \pi_0 \pi_1$ brings about the same change among the $\alpha$ as $\pi_1$.

It follows that every permutation of the $\alpha$ is induced equally often by the permutations of $P_\lambda$, namely as often as permutations of $P_\lambda$ leave the $\alpha$ unchanged. Calling this number $p_0$, we have
\Weq{e-2-74-4}{4}{p_\lambda = p_0\, q,}
\emph{or the order $p_\lambda$ of the group $P_\lambda$ is a multiple of the order $q$ of $Q$.}

\NFolio{2}{294}Now in \Go{\Here-s-1-154}{\S~154}, 7 of Vol. I we proved the theorem that the order of a transitive permutation group is always divisible by the number of digits permuted. But here $f_1(x)$ is irreducible, and so the group $Q$ is transitive. Thus $q$ is divisible by the degree of $f_1(x)$, that is, by $m_1$, and consequently, by \Go{\Here-e-2-74-4}{(4)}, $p_\lambda$ is also divisible by $m_1$.

The meaning of the index $j_\lambda$ gives the order $p_{\lambda-1}$ of $P_{\lambda-1}$ in the form:
\Weq{}{5}{p_{\lambda-1} = j_\lambda\, p_\lambda.}

Now $p_\lambda$ is a multiple of $m_1$, $j_\lambda$ is a multiple of $h$, and $h\, m_1 = m$ is the degree of $f(x)$. So
\Weq{}{6}{p_{\lambda-1} = k\, m}
is a multiple of $m$.

But by the meaning of the $j$ we have [\Go{\Here-e-2-73-2}{\S~73, (2)}] $p_{\lambda-1} = j_\lambda j_{\lambda+1} \ldots\Br  j_\mu$\Sic{2x256}, and hence the relation
\Weq{e-2-74-7}{7}{j_\lambda j_{\lambda+1} j_{\lambda+2} \ldots j_\mu = k\, m,}
from which we can draw a very remarkable conclusion.

Suppose the irreducible function $f(x)$ becomes reducible by successively adjoining roots of cyclic equations. Then by \Go{\Here-s-1-176}{\S~176}, Vol.~I, we may assume that the composition series \Go{\Here-e-2-74-1}{(1)} is arranged so that the indices $j_1, j_2, \ldots, j_\lambda$ are primes. So, since $h$ is a divisor of $j_\lambda$, we have $j_\lambda = h$, and by \Go{\Here-e-2-74-3}{(3)} $j_\lambda$ is a prime that divides $m$.

If, besides $j_\lambda$, a second prime $p$ divides $m$, then by \Go{\Here-e-2-74-7}{(7)} one of the factors $j_\lambda,\Br  j_{\lambda+1},\Br  j_{\lambda+2},\Br  \ldots,\Br  j_\mu$ must be divisible by $p$, so they certainly cannot all be equal to $j_\lambda$.

But by theorem III, \Go{\Here-s-2-7}{\S~7}, it follows that we can find a composition series of $P_\lambda$:
\Weq{e-2-74-8}{8}{P_\lambda,\ P_{\lambda+1},\ \ldots,\ P_{\mu-1},\ 1,}
in which one of the groups $P_\lambda,\Br  P_{\lambda+1},\Br  \ldots,\Br  P_{\mu-1}$, say $P_\nu$, is a \emph{normal divisor of} $P$.

Now as a divisor of the intransitive group $P_\lambda$, this $P_\nu$ is itself intransitive, so $P$ itself must be \emph{imprimitive} (Vol.~I, \Go{\Here-s-1-158}{\S~158}, 2).

We state this as a theorem in the following form:

1. \emph{If the degree of an irreducible equation is divisible by several distinct primes, then}
\NFolio{2}{295}\emph{the equation can become reducible by successively adjoining roots of cyclic equations only if it is imprimitive.}

Assuming the reduction is possible, we can say a little more about how it takes place. If $P_\nu$ is the first group of series \Go{\Here-e-2-74-8}{(8)} that is a normal divisor of $P$, then according to theorem III, \Go{\Here-s-2-7}{\S~7}, just cited, a suitable arrangement of the composition series gives:
\Weq{}{9}{j_\lambda = j_{\lambda+1} \cdots = j_\nu.\Sic{2x257}}
Thus all are equal to the same prime, and the resolvent $\chi = 0$ which reduces the group $P$ to $P_\nu$ therefore has a metacyclic group.

Let $A, B, \ldots, S$ be the systems of intransitivity of the group $P_\nu$, with $s$ of them, and set
\Weq{}{10}{m = r\, s.}
Then adjoining a root of $\chi = 0$ splits the function $f(x)$ into $s$ factors of the $r^{\text{th}}$ degree.

The $A, B, \ldots, S$ are systems of imprimitivity of $P$ (Vol.~I, \Go{\Here-s-1-158}{\S~158}, 2).

Let $Q$ denote the set of all permutations of $P$ that leave the individual systems $A, B, \ldots, S$ in place and only interchange elements within each system. Then, as we saw in \Go{\Here-s-1-158}{\S~158} of Vol. I, $Q$ is a normal divisor of $P$, and by adjoining the roots of an auxiliary equation of the $s^{\text{th}}$ degree, $\varphi(y) = 0$, we split $f(x)$ into $s$ factors of the $r^{\text{th}}$ degree whose roots are the elements of the respective systems $A, B, \ldots, S$:
\[f(x) = f(x, y_\alpha)\, f(x, y_\beta)\, f(x, y_\gamma) \ldots.\]

Since the auxiliary equation $\varphi(y) = 0$ reduces the group $P$ to $Q$, the group of $\varphi(y) = 0$ is isomorphic to $P/Q$. On the other hand, the intransitive group $P_\nu$ is also a divisor of $Q$, since $P_\nu$ does not move the systems $A, B, \ldots, S$, so we can apply theorem 3 of \Go{\Here-s-2-73}{\S~73} to the three groups $P, Q, P_\nu$. Since the index series of $P/P_\nu$ consists entirely of primes by assumption, the same theorem shows that this holds for $P/Q$ as well. This group is metacyclic, and so is the auxiliary equation $\varphi(y) = 0$. We thus have the theorem:

\NFolio{2}{296}\emph{2. If an irreducible equation whose degree is divisible by more than one prime splits into factors by successive adjunction of radicals, then adjoining the roots of a metacyclic equation of the $s^{\text{th}}$ degree\Sic{2x258} brings about a splitting into $s$ factors of the $r^{\text{th}}$ degree.}

This theorem includes as a special case the theorem due to Abel that an irreducible equation whose degree $m$ is not a power of a prime can be solved by radicals only if it splits into factors upon adjoining the roots of a solvable equation of lower degree whose degree is a divisor of $m$\footnote{Abel states the theorem without proof in his paper ``Sur la rés. algébr. des équations''. Oeuvres complètes 1881, vol.~II, p.~217. Cf. also the paper by Galois in Liouville's Journal, vol.~11.}. This simplifies enormously the question of solving an equation by radicals, or even just reducing an equation by radicals. In fact, we can restrict the rest of the investigation to equations whose degree is a prime or a power of a prime, since repeated application of theorem 2 reduces all other cases to these.

For example, the question of finding all irreducible equations of the $6^{\text{th}}$ degree that can be solved by radicals admits a downright trivial answer:

\emph{To get all metacyclic equations of the $6^{\text{th}}$ degree in any field $\Omega$, adjoin a square root to the field $\Omega$ and form all cubic equations in the enlarged field, or adjoin a root of a cubic equation and form all quadratic equations in the enlarged field.}

As an example of such an equation, take the one treated by Hesse, on which the circular sections of a surface of the $2^{\text{nd}}$ degree not referred to its principal axes depend. This problem is solved by square roots once the principal axes have first been determined by solving a cubic equation\footnote{Hesse, ``Ueber die Auflösung derjenigen Gleichungen $6^{\text{ten}}$ Grades etc.'' Crelle's Journal, vol.~41 (1851).}.

\NextFolio{2}{297}\WSec{2}{75}{Metacyclic equations whose degree is a power of a prime.}{Metacyclic equations whose degree is a power of a prime.}
After the last theorems, the main interest in further investigations of metacyclic equations lies in the case where the degree of the equation is a power $p^k$ of a prime $p$. We assume the equation to be irreducible and restrict ourselves to \emph{primitive equations}; for solving imprimitive equations reduces to solving two (or more) primitive equations in succession, whose degrees are likewise powers of $p$ and which, if the original equation is metacyclic, must also be metacyclic.

Let us now assume, then, that $P$ is the group of an irreducible primitive metacyclic equation $f(x) = 0$ of degree $p^k$. By Vol.~I, \Go{\Here-s-1-158}{\S~158}, 2, not only $P$ itself but all its normal divisors (except the identity group) must still be \emph{transitive}. We now apply theorem IV, proved in general in \Go{\Here-s-2-8}{\S~8}, according to which $P$ has a normal divisor $Q$ all of whose elements commute. If there are several such divisors, we take $Q$ to be one whose order is as small as possible but still greater than 1. This group $Q$, then, is likewise still transitive. But $Q$ can have no proper divisor other than the identity that is also a normal divisor of $P$, for otherwise that divisor would take the place of $Q$.

When the group of our equation has been reduced from $P$ to $Q$ by the requisite adjunctions, $f(x) = 0$ has become an \emph{Abelian equation} in the enlarged domain of rationality. And since it has remained irreducible, by Vol.~I, \Go{\Here-s-1-162}{\S~162} the degree of the equation equals the order of the group; that is, $Q$ is an Abelian group of order $p^k$. So the orders of all the elements of $Q$ are powers of $p$. We want to show that, apart from the identity element, $Q$ \emph{contains only elements of order $p$ itself}.

Suppose $p^\lambda$ is the highest order that occurs among the elements of $Q$, and suppose $\lambda > 1$. Then all the elements of $Q$ whose order is a divisor of $p^{\lambda-1}$ form a
\NFolio{2}{298}divisor $Q'$ of $Q$ distinct both from $Q$ itself and from the identity group. But this divisor $Q'$ must be a normal divisor of $P$: for if $\pi$ lies in $Q$ and $\gamma$ in $P$, then $\gamma^{-1}\pi\gamma$, which has the same order as $\pi$, must likewise lie in $Q$, and so belongs to $Q'$ if $\pi$ does. Now since, as we noted above, $Q$ cannot have any proper divisor that is larger than the identity group and is at the same time a normal divisor of $P$, we must have $\lambda = 1$.

\WSec{2}{76}{Representation of the Abelian group $Q$.}{Representation of the Abelian group Q.}
The arguments of the preceding section have shown that in a metacyclic group $P$ that can occur as the Galois group of an irreducible primitive equation $f(x) = 0$ of degree $n = p^k$, there must be an \emph{Abelian group} $Q$ as a normal divisor, of order $p^k$, which apart from the identity element contains only elements of order $p$.

By \Go{\Here-s-2-9}{\S~9} this group $Q$ can be represented by a basis made up of $k$ elements $A_1, A_2, \ldots, A_k$ of order $p$, so that every element of $Q$ takes the form
\Weq{e-2-76-1}{1}{A_1^{z_1} A_2^{z_2} \ldots A_k^{z_k},}
with $z_1, z_2, \ldots, z_k$ each running through a complete system of residues modulo $p$ independently of the others. Now, to find the corresponding permutation group, we start from an arbitrary root $x$ of $f(x)$, denote the root to which the permutation \Go{\Here-e-2-76-1}{(1)} takes $x$ by
\Weq{e-2-76-2}{2}{[z_1, z_2, \ldots, z_k],}
and agree that this symbol does not change its meaning when the numbers $z_1, z_2, \ldots, z_k$ are changed arbitrarily by multiples of $p$. The root $x$ we started from then has the symbol $[0, 0, \ldots, 0]$, and the symbol \Go{\Here-e-2-76-2}{(2)} represents each root of $f(x)$ once and only once.

If a permutation $A'$ takes $x$ to $x'$ and $A''$ takes $x'$ to $x''$, then the permutation $A' A''$ takes $x$ to $x''$. It follows that $[z_1, z_2, \ldots, z_k]$ is taken by the permutation
\Weq{}{3}{A = A_1^{\alpha_1} A_2^{\alpha_2} \ldots A_k^{\alpha_k}}
\NFolio{2}{299}to $[z_1+\alpha_1, z_2+\alpha_2, \ldots, z_k+\alpha_k]$. Thus we can also denote the permutation $A$ by
\Weq{}{4}{\begin{pmatrix} z_1, & z_2, & \ldots, & z_k \\ z_1+\alpha_1, & z_2+\alpha_2, & \ldots, & z_k+\alpha_k \end{pmatrix},}
and we get the whole group $Q$ by letting $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_k$ each run through a complete system of residues modulo $p$.

The group $Q$, which we now know how to form, must be a normal divisor of $P$, and from this we can derive a general form that covers all the permutations of $P$.

For this we need a lemma on the analytic representation of permutations, which we derive first.

\WSec{2}{77}{Analytic representation of the permutations.}{Analytic representation of the permutations.}
\emph{Lemma. If in any permutation of the quantities \Go{\Here-e-2-76-2}{(2), \S~76}, $z_1$ goes to $z_1'$, $z_2$ to $z_2'$, $\ldots$, $z_k$ to $z_k'$, we can always set}
\Weq{e-2-77-1}{1}{\begin{aligned}
z_1' &\equiv \varphi_1(z_1, z_2, \ldots, z_k)\\
z_2' &\equiv \varphi_2(z_1, z_2, \ldots, z_k)\\
&\;\cdots\cdots\cdots\cdots\\
z_k' &\equiv \varphi_k(z_1, z_2, \ldots, z_k)
\end{aligned} \pmod{p},}
where $\varphi_1,\Br  \varphi_2,\Br  \ldots,\Br  \varphi_k$ are integral rational functions of the variables $z_1, z_2, \ldots, z_k$ with integer coefficients, whose degree in any one of the variables is at most $p - 1$.

The theorem generalizes the corresponding theorem in \Go{\Here-s-1-180}{\S~180} of Vol. I. There it is proved for $k = 1$. We preface the general proof, which rests on complete induction, with the following considerations.

Since in \Go{\Here-e-2-77-1}{(1)} we must put in for the arguments $z_i$ all combinations of $k$ systems of residues modulo $p$, we get $p^k$ such systems. Each of the functions $\varphi$ has $p^k$ undetermined coefficients, so, when the $z_k'$ are given, we have $kp^k$ linear congruences in as many unknown numbers, namely the coefficients of the $\varphi_k$. It remains to show
\NFolio{2}{300}that these congruences are independent of one another. We can consider each of the functions $\varphi$ separately. So let
\Weq{}{2}{z' \equiv \varphi(z_1, z_2, \ldots, z_k) \pmod{p}.}
Then, if we know the corresponding value of $z'$ for every combination of the $z_i$, we have $p^k$ linear congruences to determine the coefficients of $\varphi$. We must show that these congruences can always be solved, and we may assume that this has already been shown possible for functions of fewer variables.

Now if we arrange $\varphi$ by powers of the variable $z_1$, we get
\Weq{e-2-77-3}{3}{z' \equiv \chi_0 z_1^{p-1} + \chi_1 z_1^{p-2} + \cdots + \chi_{p-1} \pmod{p},}
with the coefficients $\chi_0, \chi_1, \ldots, \chi_{p-1}$ functions of the same kind as $\varphi$ except that they depend on one fewer variable.

Fix any one of the combinations of $z_2, \ldots, z_k$ and set $z_1 = 0, 1, \ldots, p - 1$. Then \Go{\Here-e-2-77-3}{(3)} gives a system of $p$ linear congruences whose determinant is not divisible by $p$, and from it we can determine, as in \Go{\Here-s-1-180}{\S~180} of Vol. I, the values of $\chi_0, \chi_1, \ldots, \chi_{p-1}$ for this combination of the $z_2, \ldots, z_k$. Thus the values of the functions $\chi_i$ for every combination of the variables are known (modulo $p$). By assumption, though, we can use them to determine the coefficients of the functions $\chi_i$, since these depend on only $k - 1$ variables, and this proves the lemma.

We can therefore represent any permutation of the roots $[z_1, \ldots, z_k]$ as follows:
\Weq{e-2-77-4}{4}{\begin{pmatrix} z_1, & z_2, & \ldots \\ \varphi_1(z_1, z_2, \ldots), & \varphi_2(z_1, z_2, \ldots), & \ldots \end{pmatrix},}
or, in still shorter notation:
\Weq{e-2-77-5}{5}{\begin{pmatrix} z \\ \varphi(z) \end{pmatrix}.}

In symbol \Go{\Here-e-2-77-4}{(4)} we can replace $z_1, z_2, \ldots$ by any other combination $z_1', z_2', \ldots$ without changing its meaning. So if, by the lemma,
\[z_i' = \psi_i(z_1, z_2, \ldots),\]
\NFolio{2}{301}then we can also represent \Go{\Here-e-2-77-4}{(4)} or \Go{\Here-e-2-77-5}{(5)} as follows:
\Weq{}{6}{\begin{pmatrix} \psi_1(z_1, z_2, \dots), & \psi_2(z_1, z_2, \dots), \dots \\ \varphi_1(\psi_1, \psi_2, \dots), & \varphi_2(\psi_1, \psi_2, \dots), \dots \end{pmatrix} = \begin{pmatrix} \psi(z) \\ \varphi[\psi(z)] \end{pmatrix}.}

This gives the composition of permutations:
\Weq{e-2-77-7}{7}{\begin{pmatrix} z \\ \psi(z) \end{pmatrix}\begin{pmatrix} z \\ \varphi(z) \end{pmatrix} = \begin{pmatrix} z \\ \varphi[\psi(z)] \end{pmatrix}.}

\WSec{2}{78}{Representation of the metacyclic group $P$.}{Representation of the metacyclic group P.}
Now the group $Q$ is to be a normal divisor of the group $P$. That is, if $A$ is a permutation in $Q$ and $B$ a permutation in $P$, it must be possible to find a second permutation $A'$ in $Q$ such that
\Weq{}{1}{AB = BA'.}
If we set, in the abbreviated notation of the preceding section,
\[A = \begin{pmatrix} z \\ z+\alpha \end{pmatrix}, \quad A' = \begin{pmatrix} z \\ z+\alpha' \end{pmatrix}, \quad B = \begin{pmatrix} z \\ \varphi(z) \end{pmatrix},\]
then
\[AB = \begin{pmatrix} z \\ \varphi(z+\alpha) \end{pmatrix}, \quad BA' = \begin{pmatrix} z \\ \varphi(z)+\alpha' \end{pmatrix},\]
or
\[\varphi(z+\alpha) \equiv \varphi(z) + \alpha'.\]

But this congruence is only an abbreviated symbol for the system of congruences modulo $p$:
\Weq{e-2-78-2}{2}{\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_1' \\
\varphi_2(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \varphi_2(z_1, z_2, \dots) + \alpha_2' \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots.
\end{aligned}}

Here the system of numbers $\alpha_1, \alpha_2, \dots$ can be given arbitrarily modulo $p$; these numbers determine $\alpha_1', \alpha_2', \dots$.

In the first of formulas \Go{\Here-e-2-78-2}{(2)}, set each of the numbers $\alpha_1, \alpha_2, \dots$ in turn equal to 1, and the others equal to 0. Suppose we get:
\Weq{}{3}{\begin{aligned}
\varphi_1(z_1+1, z_2 \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_{1,1} \\
\varphi_1(z_1, z_2+1, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_{1,2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots.
\end{aligned}}

\NFolio{2}{302}If we apply the first of these formulas $\alpha_1$ times in succession, the second $\alpha_2$ times, and so on, we get
\[\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_1\alpha_{1,1} \\
\varphi_1(z_1, z_2+\alpha_2, \dots) &\equiv \varphi_1(z_1, z_2, \dots) + \alpha_2\alpha_{1,2} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{aligned}\]
and if in the first we replace $z_2$ by $z_2+\alpha_2$, apply the second, and carry on in the same way, we finally get:
\Weq{e-2-78-4}{4}{\begin{aligned}
\varphi_1(z_1+\alpha_1, z_2+\alpha_2, \dots) &\equiv \\
\varphi_1(z_1, z_2, \dots) + \alpha_1\alpha_{1,1} + \alpha_2\alpha_{1,2} + \cdots.
\end{aligned}}

Now set $z_1, z_2, \cdots = 0$ in this formula and then write $z_1, z_2, \dots$ again in place of $\alpha_1, \alpha_2, \dots$. Denote $\varphi_1(0, 0, \dots)$ by $\alpha_1$, and from \Go{\Here-e-2-78-4}{(4)} we get
\Weq{}{5}{\varphi_1(z_1, z_2, \dots) \equiv \alpha_1 + z_1\alpha_{1,1} + z_2\alpha_{1,2} + \cdots;}
that is, $\varphi_1$ must be a \emph{linear function}.

We proceed in exactly the same way with all the congruences \Go{\Here-e-2-78-2}{(2)} and arrive at the following final result:

I. \emph{All permutations of the Galois group $P$ of a primitive irreducible metacyclic equation of degree $p^k$}
\[\begin{pmatrix} z_1, z_2, \dots, z_k \\ z_1', z_2', \dots, z_k' \end{pmatrix}\]
\emph{are of the form}
\Weq{e-2-78-6}{6}{\begin{aligned}
z_1' &\equiv \alpha_{1,1}z_1 + \alpha_{1,2}z_2 + \cdots + \alpha_{1,k}z_k + \alpha_1 \\
z_2' &\equiv \alpha_{2,1}z_1 + \alpha_{2,2}z_2 + \cdots + \alpha_{2,k}z_k + \alpha_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
z_k' &\equiv \alpha_{k,1}z_1 + \alpha_{k,2}z_2 + \cdots + \alpha_{k,k}z_k + \alpha_k
\end{aligned} \pmod{p}.}

The system of congruences \Go{\Here-e-2-78-6}{(6)} represents a permutation if and only if the determinant
\[\sum \pm \alpha_{1,1}\alpha_{2,2}\cdots\alpha_{k,k}\]
is not divisible by $p$, because then, and only then, in the reverse direction each system of the $z'$ has a definite system of the $z$ corresponding to it (modulo $p$).

The set of all permutations \Go{\Here-e-2-78-6}{(6)} is indeed a group, called the \emph{general linear congruence group}, and the metacyclic groups $P$ must be contained
\NFolio{2}{303}in it. But conversely, not all linear congruence groups are metacyclic, and picking out those that are is a further problem which so far has been solved only in particular cases\footnote{C. Jordan, Liouville's Journ. de Mathém. Sér. \Go{\Here-e-2-78-2}{(2)}, vol.~XIII.}.

But to put the problem at least in more precise terms, we add the following considerations.

We denote the full linear congruence group \Go{\Here-e-2-78-6}{(6)} by $R$ and pick out from it the group of homogeneous linear substitutions
\Weq{e-2-78-7}{7}{\begin{aligned}
z_1' &\equiv \alpha_{1,1}z_1 + \alpha_{1,2}z_2 + \cdots + \alpha_{1,k}z_k \\
z_2' &\equiv \alpha_{2,1}z_1 + \alpha_{2,2}z_2 + \cdots + \alpha_{2,k}z_k \pmod{p} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
z_k' &\equiv \alpha_{k,1}z_1 + \alpha_{k,2}z_2 + \cdots + \alpha_{k,k}z_k
\end{aligned}}
with nonvanishing determinant, called the \emph{homogeneous linear congruence group}, which we will denote by $S$. Also contained in \Go{\Here-e-2-78-6}{(6)} is the $k$-fold cyclic group $Q$, which consists of the substitutions
\Weq{e-2-78-8}{8}{z_1' = z_1 + \alpha_1, \quad z_2' = z_2 + \alpha_2, \dots, \quad z_k' = z_k + \alpha_k.}

Now let $\sigma$ be an element of $S$ and $\gamma$ an element of $Q$. Then the rule of composition in \Go{\Here-e-2-77-7}{\S~77, (7)} readily shows that every substitution $\pi$ in the group $R$ can be written \emph{in one} and \emph{only one} way in each of the two forms
\Weq{e-2-78-9}{9}{\pi = \sigma\gamma = \gamma'\sigma,}
where, if $\sigma, \gamma$ are defined by \Go{\Here-e-2-78-7}{(7)}, \Go{\Here-e-2-78-8}{(8)}, $\gamma'$ denotes the substitution
\Weq{}{10}{z_1' = z_1 + \alpha_1', \quad z_2' = z_2 + \alpha_2', \dots, \quad z_k' = z_k + \alpha_k'}
when the $\alpha_i$ are derived from the $\alpha_i'$\Sic{2x259} by the substitution $\sigma$.

$Q$ is a normal divisor of $R$. For if $\gamma_1$ is any element of $Q$, applying \Go{\Here-e-2-78-9}{(9)} several times gives
\[\sigma\gamma\gamma_1 = \gamma'\gamma_1'\sigma = \gamma'\gamma_1'\sigma\gamma^{-1}\gamma = \gamma'\gamma_1'\gamma'^{-1}\sigma\gamma.\]
Thus if we set
\[\sigma\gamma = \pi, \quad \gamma'\gamma_1'\gamma'^{-1} = \gamma_1'',\]
then
\[\pi\gamma_1 = \gamma_1''\pi,\]
\NFolio{2}{304}and consequently
\Weq{e-2-78-11}{11}{\pi^{-1}Q\pi = Q.}

Now if $\pi$ runs through any divisor $R_1$ of $R$ which itself contains the group $Q$, then $Q$ is a normal divisor of $R_1$, and the substitution $\sigma$ in \Go{\Here-e-2-78-9}{(9)} must run through a divisor $S_1$ of $S$. We can write
\[R_1 = S_1 Q = Q S_1,\]
and since the substitutions in the form \Go{\Here-e-2-78-9}{(9)} are all distinct, the order of $R_1$ equals the product of the orders of $S_1$ and $Q$. If $R_2$ is a normal divisor of $R_1$ that still contains $Q$ (as a normal divisor), then similarly
\[R_2 = S_2 Q,\]
and $S_2$ is a normal divisor of $S_1$.

For by assumption, for every element $\pi_1$ of $R_1$,
\[\pi_1^{-1}S_2 Q \pi_1 = S_2 Q,\]
and so, by \Go{\Here-e-2-78-11}{(11)},
\[\pi_1^{-1}S_2 Q \pi_1 = \pi_1^{-1}S_2\pi_1 Q = S_2 Q,\]
and consequently
\[\pi_1^{-1}S_2\pi_1 = S_2.\]
Since this also holds for $\pi_1 = \sigma_1$, with $\sigma_1$ contained in $S_1$, it follows that $S_2$ is a normal divisor of $S_1$. Conversely, if $S_2$ is a normal divisor of $S_1$, then $S_2 Q$ is a normal divisor of $S_1 Q$. For if $S_2\sigma_1 = \sigma_1 S_2$, it follows that
\[\sigma_1 S_2 Q = S_2\sigma_1 Q = S_2 Q\sigma_1,\]
and from this that
\[\gamma\sigma_1 S_2 Q = \gamma S_2 Q\sigma_1 = S_2\gamma' Q\sigma_1 = S_2 Q\sigma_1 = S_2 Q\gamma^{-1}\gamma\sigma_1 = S_2 Q\gamma\sigma_1\]
(since $\gamma' Q = Q\gamma^{-1} = Q$); that is,
\[\pi_1 S_2 Q = S_2 Q\pi_1,\]
as was to be proved. From this we get the following:

II. \emph{If $P$ is the Galois group of a primitive irreducible metacyclic equation of degree $p^k$, then $P$ can be represented in the form:}
\[P = TQ,\]
\emph{where $T$ is a metacyclic group contained in the congruence group $S$.}

\NFolio{2}{305}Thus the problem of finding all these metacyclic equations comes down to finding all the metacyclic divisors of the homogeneous congruence group $S$.

Let us take the case $p = 3$, $k = 2$ as an example and ask for the metacyclic equations of the $9^{\text{th}}$ degree. By this theorem we then have to consider the group $S$ of linear substitutions modulo 3,
\Weq{}{12}{\sigma = \begin{pmatrix} a, & b \\ c, & d \end{pmatrix},}
which we examined from a somewhat different point of view in \Go{\Here-s-2-66}{\S~66}.

There we first considered a divisor $E$ of $S$ consisting of all substitutions $\sigma$ satisfying the condition $a\,d - b\,c$ $\equiv 1 \pmod{3}$, and in addition we took two substitutions
\Weq{e-2-78-13}{13}{\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \quad \begin{pmatrix} -a, & -b \\ -c, & -d \end{pmatrix}}
together as a single element. The group specified in this way was of order 12 and had a normal divisor of index 3:
\[G = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 1, & -1 \end{pmatrix},\]
out of which $E$ was put together as follows:
\[E = G + \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} G + \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} G.\]

But in the group $S$ the two substitutions \Go{\Here-e-2-78-13}{(13)} count as distinct, and we must also include the substitutions $\sigma$ for which the determinant satisfies $a\,d - b\,c \equiv -1 \pmod{3}$, bringing the order of the group to 48. By changing the signs of all the elements, $G$ is enlarged to a group of the $8^{\text{th}}$ order and $E$ to a group of the $24^{\text{th}}$ order, of which the enlarged $G$ is a normal divisor. Here the whole group $S$ is now \emph{metacyclic}, as we see from the following composition, in which the enlarged group $G$ is denoted by $S_2$ and the enlarged group $E$ by $S_1$:
\[S_4 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\]
\[\Folio{2}{306}\begin{aligned}
S_3 &= S_4 + \begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix} S_4 \\
S_2 &= S_3 + \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} S_3 \\
S_1 &= S_2 + \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} S_2 + \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} S_2 \\
S &= S_1 + \begin{pmatrix} -1, & 0 \\ 0, & 1 \end{pmatrix} S_1.
\end{aligned}\]

We thus have the composition and index series of $S$
\[\begin{gathered}
S,\ S_1,\ S_2,\ S_3,\ S_4, \\
2 \quad 3 \quad 2 \quad 2,
\end{gathered}\]
and so we reach the conclusion here \emph{that all equations of the $9^{\text{th}}$ degree with a linear congruence group are metacyclic}.

\WSec{2}{79}{Ternary linear congruence group for the modulus 2.}{Ternary linear congruence group for the modulus 2.}
A variety of interesting relations appear when we consider the ternary linear congruence group $R$ modulo 2, which can be viewed as a transitive permutation group on eight elements and which must contain the group of metacyclic equations of the $8^{\text{th}}$ degree. By what we proved above, the first thing to do is consider the homogeneous congruence group $S$, consisting of the elements
\Weq{}{1}{\sigma = \begin{pmatrix} a, & b, & c \\ a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \end{pmatrix}.}
The digits $a, b, c, \ldots$ in these elements are taken modulo 2, hence are $= 0$ or $= 1$, and the elements are composed according to the rule given in \Go{\Here-s-2-37}{\S~37}. We consider only systems of the numbers $a, b, c, \ldots$ whose determinant is $= 1$, that is, odd.

To find the order of the group $S$, note that the first row of $\sigma$ can take seven different forms:
\[(1,0,0),\ (0,1,0),\ (0,0,1),\ (0,1,1),\ (1,0,1),\ (1,1,0),\ (1,1,1).\]

\NFolio{2}{307}With the first choice $(a, b, c) = (1, 0, 0)$, the determinant of $\sigma$ is $b_1 c_2 - c_1 b_2$, which can be $= 1$ in six different ways, namely:
\[\begin{pmatrix} b_1, & c_1 \\ b_2, & c_2 \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ 1, & 0 \end{pmatrix}, \begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 1, & 0 \end{pmatrix}, \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}.\]

There are still four ways to choose $a_1, a_2$. So when the first row is $(1, 0, 0)$, there are 24 different forms of $\sigma$. We get the same number when we take the first row in the forms $(0, 1, 0), (0, 0, 1)$. We get the same result for the other choices of the first row too. For if it is, for example, $(0, 1, 1)$, then we must have
\[a_1 (b_2 - c_2) - a_2 (b_1 - c_1) \equiv 1 \pmod{2},\]
giving six possibilities again for $a_1, b_1 - c_1, a_2, b_2 - c_2$, and since there are four ways to choose $c_1, c_2$, we get 24 possibilities again. Finally, if the first row is $(1, 1, 1)$, then we must have
\[(a_1 - c_1)(b_2 - c_2) - (a_2 - c_2)(b_1 - c_1) \equiv 1 \pmod{2},\]
which leads to the same number.

The total number of distinct substitutions $\sigma$, that is, the order of $S$, is thus 168. We have already met 168 as the order of a group, namely the group $L_7$ (\Go{\Here-s-2-66}{\S~66}, 72), and this naturally suggests that the groups $S$ and $L_7$ might be isomorphic. If the conjecture is confirmed, studying the group $S$ will be much easier, since we already know the divisors of the group $L_7$.

Theorem I in \Go{\Here-s-2-72}{\S~72} serves to test this conjecture.

For this we try to choose generators $\chi, \omega, \Theta, \tau$ of the group $S$ in such a way that they satisfy the characteristic conditions of theorem I, \Go{\Here-s-2-72}{\S~72}. This can be done in several ways. There is, to be sure, no general procedure for doing it, but it is easy to do with a few trials.

First choose any element of the $7^{\text{th}}$ order and form its period, for example
\Weq{}{2}{\Folio{2}{308}\begin{aligned}
\tau &= \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}, &
\tau^2 &= \begin{pmatrix} 1, & 1, & 1 \\ 1, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix}, &
\tau^3 &= \begin{pmatrix} 0, & 1, & 1 \\ 1, & 1, & 1 \\ 1, & 0, & 1 \end{pmatrix}. \\
\tau^4 &= \begin{pmatrix} 1, & 1, & 0 \\ 0, & 1, & 1 \\ 1, & 1, & 1 \end{pmatrix}, &
\tau^5 &= \begin{pmatrix} 0, & 0, & 1 \\ 1, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}, &
\tau^6 &= \begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 1, & 0 \end{pmatrix}.
\end{aligned}}

Next we look among the 21 elements of the $2^{\text{nd}}$ order for a suitable $\omega$; this one will do, for example:
\Weq{}{3}{\omega = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}.}
Then the elements $\Theta$ and $\chi$ are determined by formulas \Go{\Here-e-2-72-17}{\S~72, (17)}:
\Weq{}{4}{\Theta = \begin{pmatrix} 1, & 1, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}, \quad \Theta^2 = \begin{pmatrix} 1, & 1, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad \Theta^3 = \begin{pmatrix} 1, & 0, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}}
\Weq{}{5}{\Tight \chi = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 1 \end{pmatrix}, \quad \chi^2 = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 1 \\ 0, & 1, & 0 \end{pmatrix}.}

It is then a matter of simple calculation to verify the formulas of theorem I, \Go{\Here-s-2-72}{\S~72}, which establishes that the groups $S$ and $L_7$ are isomorphic.

It follows that the group $S$, like $L_7$, is \emph{simple}.

\WSec{2}{80}{Resolvents of the equation of degree 8.}{Resolvents of the equation of degree 8.}
To apply this to the theory of equations of the $8^{\text{th}}$ degree, let $Q$ again denote the cyclic group of the $8^{\text{th}}$ order:
\[\begin{pmatrix} z_1, & z_2, & z_3 \\ z_1 + h_1, & z_2 + h_2, & z_3 + h_3 \end{pmatrix} \pmod{2},\]
or more briefly,
\[(z_i,\ z_i + h_i),\]
and let $S$ denote the ternary congruence group considered in \Go{\Here-s-2-79}{\S~79}. We set
\[R = S\,Q,\]
\NFolio{2}{309}so that $R$ is the full ternary linear congruence group modulo 2.

We consider a system of eight independent variables $X_{z_1,z_2,z_3}$, with the indices $z_1, z_2, z_3$ taken modulo 2.

From these we form the seven functions (resolvents of Lagrange, Vol.~I, \Go{\Here-s-1-164}{\S~164})
\Weq{e-2-80-1}{1}{\sum\limits^{z} (-1)^{\Sigma z\xi} X_{z_1,z_2,z_3} = \Psi_{\xi_1,\xi_2,\xi_3},}
where for short we have set
\[\sum z\xi = z_1\xi_1 + z_2\xi_2 + z_3\xi_3,\]
and $\xi_1, \xi_2, \xi_3$ each run through a complete system of residues modulo 2, but with the combination $0, 0, 0$ excluded.

If we apply the substitutions of the group $Q$ to the indices $z_i$ of the quantities $X$, the $X$ undergo the permutations of a group which we likewise denote by $Q$. The changes in the $\Psi$ corresponding to these permutations follow from \Go{\Here-e-2-80-1}{(1)} when we apply the substitution $(z_i, z_i+h)$ to the indices of the $X$:
\Weq{e-2-80-2}{2}{\sum (-1)^{\Sigma z\xi} X_{z_1+h_1, z_2+h_2, z_3+h_3} = \sum\limits^{z} (-1)^{\Sigma(z+h)\xi} X_{z_1,z_2,z_3} = (-1)^{\Sigma h\xi} \Psi_{\xi_1,\xi_2,\xi_3}.}

1. \emph{Thus the functions $\Psi$ change only in sign under the permutations of $Q$, and the squares of the $\Psi$ are left unchanged by $Q$.}

Next we must determine what effect a substitution $\sigma$ from $S$ has on the functions $\Psi$.

For this, let $\varrho$ denote the \emph{transposed substitution} of $\sigma$ and set
\Weq{}{3}{z' = \sigma(z), \quad \xi = \varrho(\xi'), \quad \xi' = \varrho^{-1}(\xi).}
Then (\Go{\Here-s-2-37}{\S~37}, 9)
\Weq{}{4}{\sum \xi z = \sum \xi' z'.}

If we make the substitutions $\sigma$ of the group $S$ in the indices of $X$, we get a permutation group of the $X$ which we also denote by $S$, and from \Go{\Here-e-2-80-1}{(1)} we get
\[\sum\limits^{z} (-1)^{\Sigma z\xi} X_{z_1', z_2', z_3'} = \sum\limits^{z} (-1)^{\Sigma \xi' z'} X_{z_1', z_2', z_3'}.\]
\NFolio{2}{310}Since the system of the $z_i'$ runs through the same range of values as the system of the $z_i$, this sum equals $\Psi_{\xi_1',\xi_2',\xi_3'}$, and we have:

2. \emph{Applying the permutation $\sigma$ to the $X$ in the functions $\Psi$ is equivalent to applying $\varrho^{-1}$ to the indices $\xi_1, \xi_2, \xi_3$.}

\WSec{2}{81}{The triple systems of the resolvents.}{The triple systems of the resolvents.}
We now denote the resolvent $\Psi_{\xi_1,\xi_2,\xi_3}$ more briefly by $\Psi_\xi$\Sic{2x260}, and note that by formula \Go{\Here-e-2-80-2}{(2), \S~80}, besides the squares of these functions, certain products also admit the permutations of the group $Q$. Among them is first the product of all the quantities $\Psi$, which we will denote by $A$:
\Weq{e-2-81-1}{1}{A = \prod\limits^{\xi} \Psi_\xi,}
and then the products of three, $\Psi_\xi \Psi_\eta \Psi_\zeta$, and hence also their reciprocals
\Weq{}{2}{v = \frac{1}{\Psi_\xi \Psi_\eta \Psi_\zeta},}
when the indices satisfy the conditions:
\Weq{e-2-81-3}{3}{\begin{aligned}
\xi_1 + \eta_1 + \zeta_1 &\equiv 0\\
\xi_2 + \eta_2 + \zeta_2 &\equiv 0 \pmod{2}.\\
\xi_3 + \eta_3 + \zeta_3 &\equiv 0.
\end{aligned}}

We call such a system of three functions $\Psi$ a \emph{triple}. We likewise call three systems of indices $(\xi), (\eta), (\zeta)$ satisfying conditions \Go{\Here-e-2-81-3}{(3)} a triple.

There are seven such triples in all, and no more; for no two of the three systems $(\xi), (\eta), (\zeta)$ can be equal, and any two determine the third uniquely. Thus for $(\xi), (\eta)$ we can take any pair from the seven possible systems $(\xi)$, but then each triple is counted six times. So the total number is $7\cdot 6 : 6 = 7$.

To characterize the individual triple systems, we introduce three numbers $\alpha_1, \alpha_2, \alpha_3$, to be taken modulo 2 and not all zero, and note that the congruence
\Weq{}{4}{\alpha_1 \xi_1 + \alpha_2 \xi_2 + \alpha_3 \xi_3 \equiv 0 \pmod{2}}
\NFolio{2}{311}is satisfied by three and only three systems of the unknowns $\xi_1, \xi_2, \xi_3$, and that these three form a triple. Thus the triple is determined by the three congruences
\Weq{e-2-81-5}{5}{\sum \alpha\xi \equiv 0, \quad \sum \alpha\eta \equiv 0, \quad \sum \alpha\zeta \equiv 0 \pmod{2}.}
We can see this without any lengthy general considerations by looking separately at the cases in which just one $\alpha$ is $\equiv 1 \pmod{2}$, or two, or all three.

Since there are seven different systems of numbers $\alpha_1, \alpha_2, \alpha_3$, relations \Go{\Here-e-2-81-5}{(5)} completely determine a triple from each such system of the $\alpha$. We can thus denote the function $v$ unambiguously by $v_{\alpha_1,\alpha_2,\alpha_3}$ or, more briefly, by $v_\alpha$:
\Weq{e-2-81-6}{6}{v_\alpha = \frac{1}{\Psi_\xi \Psi_\eta \Psi_\zeta}.}

3. \emph{The functions $v_\alpha$, considered as functions of the $X$, admit the permutations of the group $Q$.}

If we apply a substitution $\sigma$ from $S$ to the $z$, then by 2 (\Go{\Here-s-2-80}{\S~80}) the $\xi, \eta, \zeta$ all undergo the substitution $\varrho^{-1}$ at once. But from \Go{\Here-e-2-81-5}{(5)} this means that the $\alpha$ undergo the substitution $\sigma$, and so we have:

4. \emph{Applying the substitution $\sigma$ from $S$ to the indices $z$ of $X$ has the effect of applying the same substitution to the indices $\alpha$ of $v_\alpha$.}

If, in the sums \Go{\Here-e-2-81-5}{(5)}, where $(\xi), (\eta), (\zeta)$ is the triple belonging to $(\alpha)$, we replace $(\alpha)$ by a different system $(\beta)$, then by \Go{\Here-e-2-81-3}{(3)}
\[\sum \beta\xi + \sum \beta\eta + \sum \beta\zeta \equiv 0.\]

Now if $\beta$ differs from $\alpha$, the three sums cannot all be congruent to 0, for otherwise two different systems $(\alpha), (\beta)$ would lead to the same triple. Consequently \emph{two of these sums must be odd and one even}. So we have the theorem:

5. \emph{If $(\xi)$ runs through the triple belonging to $(\alpha)$ and $(\beta)$ is a system different from $(\alpha)$, then of the sums $\sum \beta\xi$ two are odd and one even.}

\NFolio{2}{312}If in the sum $\sum \alpha\xi$ we let the system $(\xi)$ take all seven possible values, then we get the value 0 three times, and hence the value 1 four times.

The congruence
\Weq{e-2-81-7}{7}{\sum \alpha\xi \equiv 1 \pmod{2}}
therefore has four and only four distinct solutions for $\xi$. We call the set of these four solutions a \emph{quadruple}. Each triple determines a unique quadruple and conversely, so there are also seven distinct quadruples, completely determined by the system of numbers $(\alpha)$ according to \Go{\Here-e-2-81-7}{(7)}. We prove the theorem:

6. \emph{If $(\xi)$ runs through the quadruple belonging to $(\alpha)$ and $(\beta)$ is a system different from $(\alpha)$, then of the four sums $\sum \beta\xi$ two are even and two odd.}

For when $(\xi)$ runs through all seven systems, the sums $\sum \beta\xi$ include three even and four odd values. Of these, the triple belonging to $(\alpha)$ gives two odd values and one even; that leaves two even and two odd for the quadruple.

We now change the notation for the quadruples and use a different symbol $(h_1, h_2, h_3) = (h)$ for the system $(\alpha)$. We denote the quadruple belonging to $(h)$ by $(\alpha),\Br  (\beta),\Br  (\gamma),\Br  (\delta)$, so that the following four congruences hold:
\Weq{}{8}{\sum h\alpha \equiv 1, \quad \sum h\beta \equiv 1, \quad \sum h\gamma \equiv 1, \quad \sum h\delta \equiv 1 \pmod{2}.}

By \Go{\Here-e-2-81-6}{(6)}, there are in all 12 factors $\Psi_\xi$ in the denominator of the product of the four functions
\[v_\alpha, \quad v_\beta, \quad v_\gamma, \quad v_\delta,\]
and each factor $\Psi_\xi$ occurs as many times in it as there are even numbers among the sums
\[\sum \xi\alpha, \quad \sum \xi\beta, \quad \sum \xi\gamma, \quad \sum \xi\delta;\]
that is, $\Psi_h$ does not occur at all, while every other $\Psi_\xi$ occurs twice (by 6).

If we now also use relation \Go{\Here-e-2-81-1}{(1)}, we get:
\Weq{e-2-81-9}{9}{\Psi_h^2 = A^2 v_\alpha v_\beta v_\gamma v_\delta.}

\NFolio{2}{313}For use in the application, we list the seven triples, from which the quadruples can be read off as the complements in the full system. The first column gives the symbol ($\alpha$) to which the triple belongs:
\[\begin{array}{c||ccc|}
1\,0\,0 & 0\,1\,0 & 0\,0\,1 & 0\,1\,1 \\
0\,1\,0 & 1\,0\,0 & 0\,0\,1 & 1\,0\,1 \\
0\,0\,1 & 1\,0\,0 & 0\,1\,0 & 1\,1\,0 \\
0\,1\,1 & 1\,0\,0 & 0\,1\,1 & 1\,1\,1 \\
1\,0\,1 & 0\,1\,0 & 1\,0\,1 & 1\,1\,1 \\
1\,1\,0 & 0\,0\,1 & 1\,1\,0 & 1\,1\,1 \\
1\,1\,1 & 0\,1\,1 & 1\,0\,1 & 1\,1\,0. \\
\end{array}\]

If we denote the symbols ($\alpha$), in the order in which they stand in the first column of this table, by $1, 2, 3, 4, 5, 6, 7$, we can give the table of triples and quadruples in the simpler form:
\[\begin{array}{c|ccc|cccc}
1 & 2 & 3 & 4 & 1 & 5 & 6 & 7 \\
2 & 1 & 3 & 5 & 2 & 4 & 6 & 7 \\
3 & 1 & 2 & 6 & 3 & 4 & 5 & 7 \\
4 & 1 & 4 & 7 & 2 & 3 & 5 & 6 \\
5 & 2 & 5 & 7 & 1 & 3 & 4 & 6 \\
6 & 3 & 6 & 7 & 1 & 2 & 4 & 5 \\
7 & 4 & 5 & 6 & 1 & 2 & 3 & 7. \\
\end{array}\]

\WSec{2}{82}{Application to equations of degree $8$.}{Application to equations of degree 8.}
In the formulas we have derived, we now put for the variables $X_{z_1,z_2,z_3}$ the roots of an equation of the $8^{\text{th}}$ degree. We assume that its Galois group $P = TQ$ in the fixed domain of rationality $\Omega$ is contained in the linear congruence group $R = SQ$, so that $T$ is a divisor of $S$. All functions that admit the permutations of this group are rational.

These include, first, the sum of the $X$:
\Weq{e-2-82-1}{1}{\sum\limits^{z} X_{z_1, z_2, z_3} = B,}
\NFolio{2}{314}then the quantity $A$ defined by \Go{\Here-e-2-81-1}{(1) of the preceding section}, then the symmetric functions of the seven quantities $\Psi^2$, and, if for simplicity we now add the assumption, to which we will return, that none of the quantities $\Psi$ vanishes, the symmetric functions of the quantities $v$. But not just the symmetric functions of the $v$: all functions of the $v$ that admit the permutations of the group $T$ are rational.

The seven quantities
\Weq{e-2-82-2}{2}{\begin{aligned}
v_{1,0,0} &= v_1, & v_{0,1,0} &= v_2, & v_{0,0,1} &= v_3, \\
v_{0,1,1} &= v_4, & v_{1,0,1} &= v_5, & v_{1,1,0} &= v_6, & v_{1,1,1} &= v_7
\end{aligned}}
are then the roots of a rational equation of the $7^{\text{th}}$ degree with group $T$, and by adding equation \Go{\Here-e-2-82-1}{(1)} and the equations [\Go{\Here-e-2-80-1}{\S~80, (1)}]:
\[\sum (-1)^{\Sigma z\xi} X_{z_1, z_2, z_3} = \Psi_{\xi_1, \xi_2, \xi_3},\]
we get, using \Go{\Here-e-2-81-9}{(9) of the preceding section}:
\Weq{e-2-82-3}{3}{8\,X_{0,0,0} = A\Bigl\{\begin{aligned}[t]
&\sqrt{v_1}\sqrt{v_5}\sqrt{v_6}\sqrt{v_7} + \sqrt{v_2}\sqrt{v_4}\sqrt{v_6}\sqrt{v_7} \\
&+ \sqrt{v_3}\sqrt{v_4}\sqrt{v_5}\sqrt{v_7} + \sqrt{v_2}\sqrt{v_3}\sqrt{v_5}\sqrt{v_6} \\
&+ \sqrt{v_1}\sqrt{v_3}\sqrt{v_4}\sqrt{v_6} + \sqrt{v_1}\sqrt{v_2}\sqrt{v_4}\sqrt{v_5} \\
&+ \sqrt{v_1}\sqrt{v_2}\sqrt{v_3}\sqrt{v_7}
\end{aligned}\Bigr\} + B.}

There are 15 changes of sign of the seven square roots $\sqrt{v}$ that leave this expression unchanged: when all seven signs are changed at once, or when the signs of a triple or a quadruple are changed. \emph{Thus the expression \Go{\Here-e-2-82-3}{(3)} takes only eight different values, however we choose the seven square roots that occur in it.}

\WSec{2}{83}{Metacyclic equations of degree $8$.}{Metacyclic equations of degree 8.}
With these preparations in place, to find the primitive metacyclic equations of the $8^{\text{th}}$ degree we must first determine the metacyclic divisors of the group $S$. The group $S$ itself, as we have already mentioned, is not metacyclic. We have already considered its
\NFolio{2}{315}divisors (\Go{\Here-s-2-70}{\S\S~70} to 72), and all proper divisors of $S$ are metacyclic. Among them are divisors of the $21^{\text{st}}$ and $7^{\text{th}}$ order, which we shall denote by $T_{21}$, $T_7$, as well as divisors of the $24^{\text{th}}$ order and others whose orders divide 24; we shall collect these last two kinds under the symbol $T_{24}$.

These groups $T_{24}$ cannot act transitively on the seven quantities $(\xi) = (\xi_1, \xi_2, \xi_3)$, because the order of a transitive permutation group on seven elements must be divisible by 7 (Vol. I, \Go{\Here-s-1-154}{\S~154}, 7). We shall show that the permutation groups of the $X$ corresponding to the groups $T_{24}\,Q$ are imprimitive, and that these groups therefore fall outside our inquiry\footnote{From the literature on equations of the $8^{\text{th}}$ degree we should mention: Noether, Mathem. Annalen, vol. XV. Wilshaus, Ueber die algebraische Auflösbarkeit der Gleichungen $8^{\text{ten}}$ Grades. Dissertation. Marburg 1888.}.

Since every permutation $\sigma$ that leaves two of the seven elements $(\xi)$ unchanged or merely interchanges them leaves a third element unchanged, namely the one that completes the triple, there are two possibilities:

1) the group $T_{24}$ leaves an element fixed, or

2) the seven elements split into two parts of three and four elements, with the elements of each part permuted only among themselves.

In the latter case we can take the three elements to belong to a triple and hence the four elements to belong to a quadruple. For if three elements that do not belong to a triple are permuted among themselves, the three elements that complete each pair to a triple are also permuted among themselves, and the one element left over stays unchanged. So we are back in case 1).

To the seven systems $(\xi)$ we now add the eighth, $(0,0,0) = (0)$, and denote the eight quantities $X_{\xi_1, \xi_2, \xi_3}$ by
\Weq{e-2-83-1}{1}{0, 1, 2, 3, 4, 5, 6, 7.}

In case 1), then, two of these eight elements, say 0, 1, remain unchanged under the substitutions of $T_{24}$. There is also one and only one substitution $\gamma_0$ in $Q$ that interchanges 0 and 1.

\NFolio{2}{316}The two substitutions $1, \gamma_0$ form a group $Q_0$. Any substitution $\gamma_1$ of $Q$ that does not belong to $Q_0$ takes 0, 1 to two elements distinct from them, say 2, 3, and the two substitutions $Q_0\gamma_1$ take 0, 1 to 2, 3 or to 3, 2. Further, if $\gamma_2$ takes the pair 0, 1 to a third pair 4, 5, then 4, 5 is distinct both from 0, 1 and from 2, 3, and so we can decompose $Q$ into the cosets:
\[Q = Q_0 + Q_0\gamma_1 + Q_0\gamma_2 + Q_0\gamma_3.\]
This partitions the eight elements \Go{\Here-e-2-83-1}{(1)} into four pairs
\Weq{e-2-83-2}{2}{0, 1;\quad 2, 3;\quad 4, 5;\quad 6, 7,}
so that the two substitutions of any one of the cosets $Q_0\gamma_i$ take the pair 0, 1 to one of these four pairs.

Now if $k$ is any substitution of the group
\[P = T_{24}\,Q,\]
we can choose the elements $\tau_0, \tau_1, \tau_2, \tau_3$ of $T_{24}$ and $\gamma_0',\Br  \gamma_1',\Br  \gamma_2',\Br  \gamma_3'$ of $Q$ so that
\[k = \tau_0\gamma_0', \quad \gamma_1 k = \tau_1\gamma_1', \quad \gamma_2 k = \tau_2\gamma_2', \quad \gamma_3 k = \tau_3\gamma_3',\]
or
\[k = \tau_0\gamma_0' = \gamma_1^{-1}\tau_1\gamma_1' = \gamma_2^{-1}\tau_2\gamma_2' = \gamma_3^{-1}\tau_3\gamma_3',\]
and this representation shows that $k$ takes any one of the pairs \Go{\Here-e-2-83-2}{(2)} to a pair of the same system. For example, $\gamma_1^{-1}$ takes 2, 3 to 0, 1; $\tau_1$ leaves 0, 1 unchanged; and $\gamma_1'$, which belongs to $Q$, takes 0, 1 to one of the pairs \Go{\Here-e-2-83-2}{(2)}.

The group $T_{24}\,Q$ is therefore imprimitive, with four blocks of imprimitivity. The roots 0, 1 satisfy a quadratic equation whose coefficients depend on the roots of a biquadratic equation.

We now turn to case 2), in which $T_{24}$ acts transitively on the elements of a triple 1, 2, 3 and separately on the elements of a quadruple 4, 5, 6, 7. The eight quantities \Go{\Here-e-2-83-1}{(1)} here split into two quadruples:
\Weq{e-2-83-3}{3}{0, 1, 2, 3;\quad 4, 5, 6, 7,}
and the substitutions of $Q$ either permute the quantities of one of these quadruples among themselves or take them to the quantities of the other quadruple.

\NFolio{2}{317}To see this, we denote 1, 2, 3 in our earlier notation by $(\xi)$, $(\eta)$, $(\zeta)$. Since these three quantities form a triple, there is [by \Go{\Here-e-2-81-5}{\S~81, (5)}] a system $(\alpha)$ such that
\Weq{e-2-83-4}{4}{\sum\alpha\xi \equiv 0, \quad \sum\alpha\eta \equiv 0, \quad \sum\alpha\zeta \equiv 0 \pmod{2}.}
Now if we apply a substitution from $Q$:
\[\begin{pmatrix} \xi_1, & \xi_2, & \xi_3 \\ \xi_1', & \xi_2', & \xi_3' \end{pmatrix},\]
where, say, $\xi_i' = \xi_i + h_i$, it follows from \Go{\Here-e-2-83-4}{(4)} that
\[\sum\alpha\xi' \equiv \sum\alpha\eta' \equiv \sum\alpha\zeta' \equiv \sum\alpha h,\]
that is, $(h)$, $(\xi')$, $(\eta')$, $(\zeta')$ together form $(0)$ and the triple belonging to $(\alpha)$\Sic{2x262} if $(h)$ itself belongs to this triple; otherwise $(h)$, $(\xi')$, $(\eta')$, $(\zeta')$ form the quadruple belonging to $(\alpha)$.

Now let $k$ again denote any substitution in $P$, and let $\gamma$ be a substitution in $Q$ that takes the quadruple 0, 1, 2, 3 to 4, 5, 6, 7. Then we can choose the elements $\tau'$, $\tau''$ of $T_{24}$ and $\gamma'$, $\gamma''$ of $Q$ so that
\[k = \tau'\gamma' = \gamma^{-1}\tau''\gamma'',\]
which proves, as before, that $k$ permutes the two sets \Go{\Here-e-2-83-3}{(3)} as blocks of imprimitivity.

After adjoining a square root to the domain of rationality, the quantities 0, 1, 2, 3 are then the roots of a biquadratic equation.

These considerations also rule out, for primitive equations of the $8^{\text{th}}$ degree, the possibility that one of the seven quantities $\Psi_{\xi_1,\xi_2,\xi_3}$ [\Go{\Here-e-2-80-1}{\S~80, (1)}] vanishes. These functions are rational functions of the roots $X$, so if one of them vanishes, any permutation of the group of the equation can be applied to the rational equation $\Psi = 0$. It follows from theorem 2 of \Go{\Here-s-2-80}{\S~80} that either all seven functions $\Psi$ must vanish, in which case the roots would be rational, or the substitutions $\varrho^{-1}$, when applied to the $(\xi)$, must form an intransitive group. The order of the group could not then be divisible by 7. Now the group of the $\varrho^{-1}$ is isomorphic to the group $T$ of the $\sigma$ (\Go{\Here-s-2-37}{\S~37}, 8), so the order of $T$ is not divisible by 7 either, and consequently
\NFolio{2}{318}$T$ too is intransitive. As we showed above, it follows that $TQ$ is imprimitive.

Thus only the two types
\[T_7 Q, \quad T_{21} Q\]
remain as groups for primitive metacyclic equations of the $8^{\text{th}}$ degree. In the first case the quantities $v$ in formula [\Go{\Here-e-2-82-3}{\S~82, (3)}] are the roots of a cyclic equation of the $7^{\text{th}}$ degree with group $(z, z+b)$, and in the second they are the roots of a metacyclic equation with group $(z, az+b)$ (Vol. I, \Go{\Here-s-1-180}{\S~180}), where $z, a, b$ are taken modulo 7 and $a$ runs through the values 1, 2, 4.

To find the correspondence between the $v_i$ as they appear in formula \Go{\Here-e-2-82-3}{(3), \S~82}, and the $v_z$, where $z$ is the index that occurs in the groups $(z, z+b)$ or $(z, az+b)$, we can start with any substitution of order seven, say
\[\tau = \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}
\quad [\S\,79, (2)].\]

If we then take $v_{1,0,0}$ as $v_0$, repeated application of $\tau$ to $1, 0, 0$ gives the following arrangement:
\[(1,0,0)=0, \quad (1,1,0)=1, \quad (1,1,1)=2, \quad (0,1,1)=3, \quad (1,0,1)=4,\]
\[\Tight (0,1,0)=5, \quad (0,0,1)=6,\]
and so by \Go{\Here-e-2-82-2}{\S~82, (2)}, we must replace
\[v_1, v_2, v_3, v_4, v_5, v_6, v_7\]
by
\[v_0, v_5, v_6, v_3, v_4, v_1, v_2.\]
This gives, from \Go{\Here-e-2-82-3}{\S~82, (3)}:
\[8X = A \sum\limits_{0,\,6}^{z} \sqrt{v_z}\,\sqrt{v_{z+1}}\,\sqrt{v_{z+2}}\,\sqrt{v_{z+4}} + B,\]
where $A, B$ are rational quantities and $v_z$ are the roots of a cyclic or metacyclic equation of degree 7 with group $(z, az+b)$.

Conversely, it is not hard to show that the eight quantities derived from this expression by changing the signs are always the roots of a primitive metacyclic equation

\NFolio{2}{319}of the $8^{\text{th}}$ degree, a point we shall not go into further here (cf. Vol. I, \Go{\Here-s-1-185}{\S~185}).

\WSec{2}{84}{Biquadratic equations.}{Biquadratic equations.}
We have confined ourselves to primitive metacyclic equations of the $8^{\text{th}}$ degree because the imprimitive ones reduce to equations of the $4^{\text{th}}$ degree. So to represent the roots of the latter as we did in the preceding section, we still have to look for an analogous representation of the roots of biquadratic equations. The same considerations apply here as in \Go{\Here-s-2-82}{\S~82}, only in a substantially simpler form.

We denote the roots of the biquadratic equation by
\Weq{}{1}{X_{0,0}, X_{1,0}, X_{0,1}, X_{1,1},}
and can then represent the whole permutation group of the $24^{\text{th}}$ order as a binary linear congruence group for modulus 2:
\Weq{}{2}{P = SQ.}

The homogeneous group $S$ contained in it is of the $6^{\text{th}}$ order and consists of the substitutions
\Weq{}{3}{\sigma = \begin{pmatrix}1, & 0\\0, & 1\end{pmatrix},
\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix},
\begin{pmatrix}0, & 1\\1, & 0\end{pmatrix},
\begin{pmatrix}0, & 1\\1, & 1\end{pmatrix},
\begin{pmatrix}1, & 1\\1, & 0\end{pmatrix},
\begin{pmatrix}1, & 1\\0, & 1\end{pmatrix},}
and we can take
\Weq{e-2-84-4}{4}{\sigma_1 = \begin{pmatrix}0, & 1\\1, & 0\end{pmatrix}, \quad
\sigma_2 = \begin{pmatrix}1, & 1\\0, & 1\end{pmatrix}}
as the generating substitutions of the group $S$.

We now define, as in \Go{\Here-s-2-80}{\S~80}, the three quantities:
\Weq{e-2-84-5}{5}{\begin{aligned}
\Psi_{1,0} &= X_{0,0} - X_{1,0} + X_{0,1} - X_{1,1}\\
\Psi_{0,1} &= X_{0,0} + X_{1,0} - X_{0,1} - X_{1,1}\\
\Psi_{1,1} &= X_{0,0} - X_{1,0} - X_{0,1} + X_{1,1},
\end{aligned}}
so that $\Psi^2_{1,0},\Br  \Psi^2_{0,1},\Br  \Psi^2_{1,1}$, and also the product $\Psi_{1,0}\Psi_{0,1}\Psi_{1,1}$, remain unchanged under the substitutions of the cyclic group $Q$.

\NFolio{2}{320}If we apply the substitution $\sigma$ to the indices $\xi, \eta$ of the $X$, the indices of the $\Psi$ (as in \Go{\Here-s-2-80}{\S~80}, 2)\Sic{2x264} undergo the substitution $\varrho^{-1}$, where $\varrho$ is the transpose of the substitution $\sigma$.

Now corresponding to the substitutions \Go{\Here-e-2-84-4}{(4)} we have:
\Weq{e-2-84-6}{6}{\varrho_1^{-1} = \begin{pmatrix}0, & 1\\1, & 0\end{pmatrix}, \quad
\varrho_2^{-1} = \begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}.}

Assuming now, for simplicity, that the three quantities \Go{\Here-e-2-84-5}{(5)} are nonzero, we set:
\Weq{e-2-84-7}{7}{\begin{aligned}
v_{1,0} &= \frac{\Psi_{0,1}\Psi_{1,1}}{\Psi_{1,0}}
= \frac{\Psi_{0,1}\Psi_{1,0}\Psi_{1,1}}{\Psi_{1,0}^2};\\
v_{0,1} &= \frac{\Psi_{1,0}\Psi_{1,1}}{\Psi_{0,1}}
= \frac{\Psi_{0,1}\Psi_{1,0}\Psi_{1,1}}{\Psi_{0,1}^2};\\
v_{1,1} &= \frac{\Psi_{1,0}\Psi_{0,1}}{\Psi_{1,1}}
= \frac{\Psi_{1,0}\Psi_{0,1}\Psi_{1,1}}{\Psi_{1,1}^2}.
\end{aligned}}

The quantities $v_{\xi,\eta}$ remain unchanged under the substitutions of $Q$, and under $\sigma_1, \sigma_2$ they undergo the permutations determined by \Go{\Here-e-2-84-6}{(6)}:
\[\begin{array}{l l l l}
 & v_{1,0}, & v_{0,1}, & v_{1,1}\\
\sigma_1 & v_{0,1}, & v_{1,0}, & v_{1,1}\\
\sigma_2 & v_{1,1}, & v_{0,1}, & v_{1,0}.
\end{array}\]

It follows that the symmetric functions of the three quantities $v_{1,0}, v_{0,1}, v_{1,1}$ remain unchanged under the permutations $P$ and are therefore contained in the domain of rationality of the symmetric functions of the $X$. The three quantities $v$ are thus the roots of a cubic equation, and there would be no difficulty in forming this cubic resolvent of the general biquadratic equation.

But it follows further from \Go{\Here-e-2-84-7}{(7)} that
\[v_{1,0}\,v_{0,1} = \Psi_{1,1}^2, \quad v_{1,0}\,v_{1,1} = \Psi_{0,1}^2,
\quad v_{0,1}\,v_{1,1} = \Psi_{1,0}^2,
\Sic{2x263}\]
and hence, if we also set the rational quantity
\[X_{0,0} + X_{1,0} + X_{0,1} + X_{1,1} = a,\]
we get from \Go{\Here-e-2-84-5}{(5)}:
\Weq{e-2-84-8}{8}{4X_{0,0} = a + \sqrt{v_{1,0}}\,\sqrt{v_{0,1}}
+ \sqrt{v_{1,0}}\,\sqrt{v_{1,1}} + \sqrt{v_{0,1}}\,\sqrt{v_{1,1}}.}

Expression \Go{\Here-e-2-84-8}{(8)} gives only four different values when we choose the signs of its three square roots in all possible ways, and conversely it is also
\NFolio{2}{321}easy to show that, if the $v_{1,0}, v_{0,1}, v_{1,1}$ are the roots of any cubic equation, the four quantities $X$ contained in form \Go{\Here-e-2-84-8}{(8)} satisfy a biquadratic equation with rational coefficients\footnote{This form of the solution of the biquadratic equation is analogous to Cayley's form of Cardano's formula (Vol. I, \Go{\Here-s-1-36}{\S~36}). I do not know whether this form of the solution of biquadratic equations is already known elsewhere in elementary algebra. I first found it in an English collection of problems, ``Mathematical Tripos, Part I, June 1894'', which also gives the cubic resolvent for the $v$.}.

\UnitStart{c-2-11}{2}{Chapter 11. The points of inflection of a curve of the third order.}{Volume II, Chapter 11}
\NextFolio{2}{322}\ChapterHead{Eleventh Chapter.}{The points of inflection of a curve of the third order.}
\WSec{2}{85}{Ternary forms and algebraic curves.}{Ternary forms and algebraic curves.}
To show the reader, as we go on, some of the varied and interesting applications of algebra to geometric problems without referring them to other sources, we shall briefly derive here the geometric foundations needed for these applications. We confine ourselves to plane geometry, and even there leave aside everything not directly needed for our applications\footnote{Fuller accounts can be found in textbooks on analytic geometry, among which the work by George Salmon, ``Higher plane curves'', translated into German by Fiedler, deserves special mention.}.

We use homogeneous trilinear coordinates, which are defined as follows: the position of a point $x$ is determined by its distances from the three sides of the coordinate triangle, measured in three arbitrary units (or multiplied by three arbitrary constant factors). These three quantities are called the \emph{coordinates} of the point $x$, and are usually denoted by $x_1, x_2, x_3$ or by $y_1, y_2, y_3$ and so on.

There is a linear, nonhomogeneous relation among these three coordinates of the point $x$. We get it by setting the area of the coordinate triangle $(1, 2, 3)$ equal to the sum of the areas of the three triangles $(x, 2, 3)$, $(x, 3, 1)$, $(x, 1, 2)$. A coordinate, and hence also the expression for the area of the corresponding one of these last three triangles,
\NFolio{2}{323}changes sign whenever the point $x$ crosses a side of the coordinate triangle.

With the help of this nonhomogeneous relation, unity can be expressed linearly and homogeneously in terms of $x_1, x_2, x_3$, and so any nonhomogeneous function can be turned into a homogeneous one.

Under these definitions the coordinates $x_1, x_2, x_3$ are not at first independent variables but are bound by the relation just mentioned. We now extend their meaning, however, so that we can treat them as independent variables, by stipulating that we shall use them only in homogeneous forms or equations and that the position of the point $x$ shall be determined not by $x_1, x_2, x_3$ themselves but only by the ratios $x_1 : x_2 : x_3$. We can then disregard the relation among the $x_1, x_2, x_3$ altogether and treat the $x_1, x_2, x_3$ as independent variables, excluding only the single combination of values $x_1 = 0, x_2 = 0, x_3 = 0$. The values $h x_1, h x_2, h x_3$ then determine one and the same point $x$ for every nonzero $h$. Strictly speaking, the coordinates $x_1, x_2, x_3$ of the point $x$ are then not the distances from the coordinate axes themselves, as described above, but any quantities proportional to these distances.

Any linear substitution
\Weq{e-2-85-1}{1}{\begin{aligned}
x_1 &= \alpha_1^{(1)} y_1 + \alpha_1^{(2)} y_2 + \alpha_1^{(3)} y_3 \\
x_2 &= \alpha_2^{(1)} y_1 + \alpha_2^{(2)} y_2 + \alpha_2^{(3)} y_3 \\
x_3 &= \alpha_3^{(1)} y_1 + \alpha_3^{(2)} y_2 + \alpha_3^{(3)} y_3,
\end{aligned}}
whose determinant
\Weq{}{2}{r = \sum \pm \alpha_1^{(1)} \alpha_2^{(2)} \alpha_3^{(3)}}
is nonzero can be interpreted geometrically in two ways: first as a \emph{mapping}, if we take $x_1, x_2, x_3$ and $y_1, y_2, y_3$ to be the coordinates of two points $x, y$ in the same coordinate system, so that to each point $y$ there corresponds a point $x$ and conversely; and second as a \emph{coordinate transformation}, if we take $x_1, x_2, x_3$ and $y_1, y_2, y_3$ to be the coordinates of one and the same point referred to two different coordinate systems. In what follows we shall keep to the latter interpretation.

\NFolio{2}{324}Any ternary form $f(x_1, x_2, x_3)$ of the $n^{\text{th}}$ degree, when set equal to zero, represents a curve of the $n^{\text{th}}$ order, which meets a straight line in $n$ points. We call this curve simply the curve $f$.

Under substitution \Go{\Here-e-2-85-1}{(1)}, $f$ goes over into another form of the same degree in the variables $y_1, y_2, y_3$:
\Weq{e-2-85-3}{3}{f(x_1, x_2, x_3) = \varphi(y_1, y_2, y_3),}
and $\varphi = 0$ represents the same curve as $f = 0$, referred to the coordinate system $y_1, y_2, y_3$\Sic{2x265}.

If we differentiate the identity \Go{\Here-e-2-85-3}{(3)} with respect to the variables $y_1, y_2, y_3$, then, taking \Go{\Here-e-2-85-1}{(1)} into account, we find:
\Weq{e-2-85-4}{4}{\begin{aligned}
\varphi'(y_1) &= \alpha_1^{(1)} f'(x_1) + \alpha_2^{(1)} f'(x_2) + \alpha_3^{(1)} f'(x_3) \\
\varphi'(y_2) &= \alpha_1^{(2)} f'(x_1) + \alpha_2^{(2)} f'(x_2) + \alpha_3^{(2)} f'(x_3) \\
\varphi'(y_3) &= \alpha_1^{(3)} f'(x_1) + \alpha_2^{(3)} f'(x_2) + \alpha_3^{(3)} f'(x_3).
\end{aligned}}

\WSec{2}{86}{Singular points. Points of inflection. Double tangents.}{Singular points. Points of inflection. Double tangents.}
If at a point $x$ the three equations
\Weq{e-2-86-1}{1}{f'(x_1) = 0, \quad f'(x_2) = 0, \quad f'(x_3) = 0}
are all satisfied, then by Euler's theorem
\Weq{}{2}{n f = x_1 f'(x_1) + x_2 f'(x_2) + x_3 f'(x_3)}
(Vol. I, \Go{\Here-s-1-17}{\S~17}) this point lies on the curve $f$. The equations in \Go{\Here-e-2-85-4}{\S~85, (4)} show that $\varphi'(y_1),\Br  \varphi'(y_2),\Br  \varphi'(y_3)$ must also vanish at the same point. The property of a point characterized by equations \Go{\Here-e-2-86-1}{(1)} is therefore preserved under linear transformation, or, as we also say, is one of its \emph{invariant} properties.

Not every curve of the $n^{\text{th}}$ order has points that satisfy conditions \Go{\Here-e-2-86-1}{(1)}, as the assumption $f(x_1, x_2, x_3)$ $= x_1^n + x_2^n + x_3^n$ shows, for example. Rather, if even one such point is to exist, the coefficients of $f$ must satisfy an equation that we get by eliminating $x_1, x_2, x_3$ from the three equations \Go{\Here-e-2-86-1}{(1)} (Vol. I, \Go{\Here-s-1-50}{\S~50}). This relation can be put in the form that a certain homogeneous integral rational function of all the coefficients of $f$ must equal zero, and this function
\NFolio{2}{325}is called the \emph{discriminant} of $f$. This definition determines it only up to a numerical factor, and so far it can be calculated only in the simplest cases.

The points of the curve $f$ whose coordinates satisfy conditions \Go{\Here-e-2-86-1}{(1)} are called \emph{singular points}.

We can also ask under what condition a curve can have infinitely many singular points. For this to happen, first the result of eliminating one of the unknowns, say $x_3$, from the two equations $f'(x_1) = 0$, $f'(x_2) = 0$ must vanish identically. That is, the two functions $f'(x_1)$ and $f'(x_2)$, considered as functions of $x_3$, must have a common divisor, and by Vol. I, \Go{\Here-s-1-51}{\S~51} they must therefore also have a (nonconstant) common divisor in the domain of forms in $x_1, x_2, x_3$. By the same reasoning, this divisor must in turn have a common divisor with $f$ or, what comes to the same thing, with $f'(x_3)$. So there can be infinitely many singular points only if the four forms $f, f'(x_1), f'(x_2), f'(x_3)$ have a common divisor.

Now let $u$ be such a common divisor, which we assume to be \emph{irreducible}.

We set
\[f(x_1, x_2, x_3) = uv\]
\[\Tight f'(x_1) = u\,\frac{\partial v}{\partial x_1} + v\,\frac{\partial u}{\partial x_1}\]
\[\Tight f'(x_2) = u\,\frac{\partial v}{\partial x_2} + v\,\frac{\partial u}{\partial x_2}\]
\[\Tight f'(x_3) = u\,\frac{\partial v}{\partial x_3} + v\,\frac{\partial u}{\partial x_3},\]
and these equations show that, since $u$ is irreducible and therefore
\[u, \quad \frac{\partial u}{\partial x_1}, \quad \frac{\partial u}{\partial x_2}, \quad \frac{\partial u}{\partial x_3}\]
cannot have a common divisor, $v$ must be divisible by $u$. That is, there can be infinitely many singular points only if $f(x_1, x_2, x_3)$ has a \emph{square divisor}. In this case we say that the curve $f$ contains a component counted twice.

\NFolio{2}{326}To see the geometric meaning of singular points, we imagine the function $f$ arranged in powers of one of the variables, $x_3$:
\Weq{e-2-86-2-2}{2}{f(x_1, x_2, x_3) = x_3^n f_0 + x_3^{n-1} f_1 + x_3^{n-2} f_2 + \cdots,}
where $f_0, f_1, f_2, \dots$ are binary forms in the variables $x_1, x_2$, with degree given by the subscript, so that $f_0$ is a constant, $f_1$ a linear form, $f_2$ a quadratic form, and so on.

Now if there is a singular point, the invariance of this property lets us assume that the point falls at the vertex $x_1 = 0$, $x_2 = 0$ of the coordinate triangle, which we shall denote by $\xi_3$. Then $f_0$ and $f_1$ must vanish, and if we now set $x_1 = 0$, the equation $f = 0$ acquires the factor $x_2^2$. This says that two of the points of intersection of the line $x_1 = 0$ coincide at the singular point. But the line $x_1=0$\Sic{2x266} can be any straight line through the singular point, so the singular point has the property that \emph{every} straight line through it meets the curve there in two coincident points.

For this reason singular points are also called \emph{double points}. This does not rule out the possibility that more than two points of intersection coincide, giving rise to the \emph{higher singularities}.

The form of equation \Go{\Here-e-2-86-2-2}{(2)} suggests a few further simple observations that will be important later.

If the point $\xi_3$ lies on the curve $f$ but is not a singular point, the constant $f_0$ must vanish, and $f_1 = 0$ is the equation of the \emph{tangent} to the curve at that point. If we take this tangent to be the line $x_1 = 0$, the equation of the curve, on taking a constant factor equal to 1, reads:
\Weq{e-2-86-3}{3}{f = x_3^{n-1} x_1 + x_3^{n-2} f_2 + \cdots = 0.}

If the quadratic form $f_2$ is divisible by $x_1$, equation \Go{\Here-e-2-86-3}{(3)} acquires the factor $x_2^3$ for $x_1 = 0$, and the point $\xi_3$ counts as a triple point of intersection of $x_1 = 0$ with the curve. Such a point is called a \Example{172}\emph{point of inflection} or an \emph{inflection point} of the curve $f$, and $x_1 = 0$ is called the \Example{173}\emph{inflectional tangent}. Points of inflection are not singular points.

\NFolio{2}{327}If the point $\xi_3$ is a point of inflection and $x_1 = 0$ is the inflectional tangent, $f$ has the form
\Weq{}{4}{f = x_1 \varphi + x_2^3 \psi,}
where $\varphi$ is a form of the $(n-1)^{\text{th}}$ degree and $\psi$ a form of the $(n-3)^{\text{th}}$ degree.

Conversely, if $f$ has this form, the point $\xi_3$ is a point of inflection and $x_1 = 0$ is the inflectional tangent.

A straight line tangent to the curve $f$ at two distinct points is called a \Example{32}\emph{double tangent}. If we take such a double tangent to be the line $x_3 = 0$ and the points of contact to be the vertices of the coordinate triangle on $x_3 = 0$, then substituting $x_3 = 0$ in $f = 0$ must give an equation with the square of each of $x_1$ and $x_2$ as a factor. The function $f$ must therefore have the form:
\Weq{}{4}{f = x_3 \varphi + x_1^2 x_2^2 \psi,}
where $\varphi$ is a form of the $(n-1)^{\text{th}}$ degree and $\psi$ a form of the $(n-4)^{\text{th}}$ degree.

A little more generally, we can also say: If $x_3 = 0$ is a double tangent, $f$ can be expressed as follows:
\Weq{}{5}{f = x_3 \varphi + \chi^2 \psi,}
where $\chi = 0$ is the equation of a conic. The points of contact of the double tangent are the points of intersection of $x_3 = 0$ and $\chi = 0$.

\WSec{2}{87}{Fundamental covariants of a ternary form.}{Fundamental covariants of a ternary form.}
In \Go{\Here-s-1-60}{\S~60} of the first volume we learned what the invariants and covariants of a form are. These forms also play a large part in geometry.

If the linear substitution \Go{\Here-e-2-85-1}{\S~85, (1)} takes the ternary form $f(x_1, x_2, x_3)$, which we also write briefly as $f(x)$, into $\varphi(y)$, and if we denote the coefficients of $f$ by $a$, those of $\varphi$ by $b$, and the determinant of the substitution by $r$, then a form $\Phi(x, a)$ that is homogeneous in both the $x$ and the $a$ is called a \emph{covariant} of $f(x)$ if the condition
\Weq{}{1}{\Phi(y, b) = r^\lambda \Phi(x, a)}
\NFolio{2}{328}is satisfied. If in particular the form is independent of the variables $x$ and depends only on the coefficients $a$, it becomes an \emph{invariant}. The exponent $\lambda$, called the \emph{weight} of the covariant, is an integer.

In Vol. I, \Go{\Here-s-1-59}{\S~59} we met a covariant of weight 2 that every form of degree greater than 1 has, namely the Hessian determinant:
\Weq{}{2}{H(x_1, x_2, x_3) = \begin{vmatrix} f''(x_1, x_1), & f''(x_1, x_2), & f''(x_1, x_3) \\ f''(x_2, x_1), & f''(x_2, x_2), & f''(x_2, x_3) \\ f''(x_3, x_1), & f''(x_3, x_2), & f''(x_3, x_3) \end{vmatrix}.}

Besides this covariant $H$, we shall consider two other general covariants that exist for all ternary forms of degree higher than the $2^{\text{nd}}$ and can readily be generalized to forms in any number of variables. The first of these forms, with $H$ denoting the Hessian covariant as above, is:
\Weq{e-2-87-3}{3}{C_1(x, a) = \begin{vmatrix} f''(x_1, x_1), & f''(x_1, x_2), & f''(x_1, x_3), & H'(x_1) \\ f''(x_2, x_1), & f''(x_2, x_2), & f''(x_2, x_3), & H'(x_2) \\ f''(x_3, x_1), & f''(x_3, x_2), & f''(x_3, x_3), & H'(x_3) \\ H'(x_1), & H'(x_2), & H'(x_3) & 0 \end{vmatrix}.}

To prove the invariance property for this form, we make substitution \Go{\Here-e-2-85-1}{\S~85, (1)} in it. This takes $f(x, a)$ into $\varphi(y, b)$ and $r^2 H(x, a)$ into $H(y, b)$. If we then let $H'(y_1), H'(y_2), H'(y_3)$ stand for the derivatives of $H(y, b)$, we have the formulas
\Weq{e-2-87-4}{4}{\begin{aligned}
\varphi''(y_\mu, y_\nu) &= \sum\limits^{i,k} f''(x_i, x_k)\, \alpha_i^{(\mu)} \alpha_k^{(\nu)} \\
H'(y_\nu) &= r^2 \sum\limits^{i} H'(x_i)\, \alpha_i^{(\nu)},
\end{aligned}}
in which $\mu, \nu, i, k$ run from 1 to 3.

If we now multiply the determinant $C_1(x, a)$ twice in succession by the determinant of the substitution written in the form
\[r = \begin{vmatrix} \alpha_1^{(1)}, & \alpha_1^{(2)}, & \alpha_1^{(3)}, & 0 \\ \alpha_2^{(1)}, & \alpha_2^{(2)}, & \alpha_2^{(3)}, & 0 \\ \alpha_3^{(1)}, & \alpha_3^{(2)}, & \alpha_3^{(3)}, & 0 \\ 0, & 0, & 0, & 1 \end{vmatrix},\]
multiplying the first
\NFolio{2}{329}time by rows and the second by columns, it follows from formulas \Go{\Here-e-2-87-4}{(4)} that
\Weq{}{5}{C_1\,(y,b) = r^6\,C_1\,(x,a),}
which expresses the invariance property and gives the weight $= 6$.

The third covariant $C_2$ that we consider is the functional determinant of the three forms $f$, $H$, $C_1$, that is,
\Weq{e-2-87-6}{6}{C_2\,(x, a) = \begin{vmatrix} f'\,(x_1), & H'\,(x_1), & C_1'\,(x_1) \\ f'\,(x_2), & H'\,(x_2), & C_1'\,(x_2) \\ f'\,(x_3), & H'\,(x_3), & C_1'\,(x_3) \end{vmatrix}.}
As already follows from \Go{\Here-s-1-59}{\S~59} of the first volume, it has the invariance property
\Weq{}{7}{C_2\,(y,b) = r^9\,C_2\,(x,a),}
and so has weight 9.

If we denote the weight by $\lambda$, the degree in the variables by $\nu$, and the degree in the coefficients by $\mu$, we get the following table:

\begin{center}
\begin{tabular}{lccc}
 & $\nu$, & $\mu$, & $\lambda$ \\
\hline
$f$ & $n$, & 1, & 0 \\
$H$ & $3n-6$, & 3, & 2 \\
$C_1$ & $8n-18$, & 8, & 6 \\
$C_2$ & $12n-27$, & 12, & 9.
\end{tabular}
\end{center}

\WSec{2}{88}{The Hessian curve.}{The Hessian curve.}
The first of the covariants we introduced, $H$, has a simple geometric meaning, which we shall now see. The invariance property of the form $H$ makes this inquiry considerably easier: we lose no generality if we put the coordinate system in any special position relative to the curve $f$.

If we put the vertex $\xi_3$ of the coordinate triangle at a point of the curve $f$ that is not singular, and choose the tangent at this point as the $x_1$-axis, then by \Go{\Here-e-2-86-3}{\S~86, (3)} the form $f$ takes the expression:
\Weq{}{1}{f = h\,x_3^{n-1}x_1 + x_3^{n-2}(a\,x_1^2+2\,b\,x_1x_2+c\,x_2^2)+x_3^{n-3}f_3+\cdots,}
\NFolio{2}{330}where $h$, $a$, $b$, $c$ are constants, of which $h$ is nonzero, and $f_3$ is a binary cubic form in $x_1, x_2$.

If we now calculate the function $H$ arranged in descending powers of $x_3$:
\Weq{e-2-88-2}{2}{H = x_3^{3n-6}\,H_0 + x_3^{3n-7}\,H_1 + \cdots,}
we find:
\Weq{e-2-88-3}{3}{\begin{aligned} H_0 &= -\,2\,(n-1)^2\,h^2\,c \\ H_1 &= -(n-1)^2\,h^2\,f_3''\,(x_2,x_2) + 4\,(n-1)(n-2)\,h\,(b^2-a\,c)\,x_1. \end{aligned}}

The curve represented by the equation $H=0$ is called the \emph{Hessian curve} of the curve $f$. Formulas \Go{\Here-e-2-88-2}{(2)} and \Go{\Here-e-2-88-3}{(3)} show that the Hessian curve passes through the point $\xi_3$ if and only if $H_0=0$, hence $c=0$, that is, by \Go{\Here-s-2-86}{\S~86}, if this point is a point of inflection. From the expression for $H_1$ we can further conclude that the inflectional tangent $x_1=0$ is also tangent to the curve $H=0$ if and only if $f_3''\,(x_2,x_2)$, and consequently $f_3$ itself, is divisible by $x_1$. In this case, as \Go{\Here-e-2-88-3}{(3)} shows, $x_1=0$ would be a \emph{tangent with four-point contact} at $\xi_3$. For curves of the third order this case can occur only if $f$ is divisible by $x_1$, and thus never on an irreducible curve of the third order.

Besides passing through the points of inflection, the Hessian curve also passes through the singular points of the curve $f$, which we shall not investigate further here.

If, then, we restrict our considerations to curves $f$ without a singular point, we can say that every point of intersection of the curve $f$ with its Hessian curve gives a point of inflection of $f$, and that $f$ has no other points of inflection. If there are points with tangents having four-point contact, the curves $f$ and $H$ are tangent, and we can think of such points as arising from the coincidence of two points of inflection. If we now also apply \emph{Bézout}'s theorem (Vol. I, \Go{\Here-s-1-49}{\S~49}), we get the result:

\emph{A curve of the $n^{\text{th}}$ order with no singular point has $3\,n\,(n-2)$ inflection points;}

\noindent and in particular:

\emph{A curve of the third order with no singular point has nine distinct inflection points.}

\NextFolio{2}{331}\WSec{2}{89}{Inflection points of a curve of the third order.}{Inflection points of a curve of the third order.}
Let $f=0$ now be the equation of a curve of the third order with no singular point. We place two vertices of the coordinate triangle, $\xi_1, \xi_2$, at two of the nine inflection points and take the corresponding inflectional tangents as the sides $x_2, x_1$. Then setting $x_1=0$ or $x_2=0$ must reduce $f$ to the term $h\,x_3^3$, where $h$ is a constant, and consequently every term of the cubic form with a nonzero coefficient, except $h\,x_3^3$, must be divisible by $x_1\,x_2$. The form of $f$ is therefore
\Weq{e-2-89-1}{1}{f\,(x_1,x_2,x_3) = x_1\,x_2\,(a_1\,x_1+a_2\,x_2+a_3\,x_3) + h\,x_3^3,}
where $a_1, a_2, a_3$ are constants. But it follows that the straight line
\[a_1\,x_1 + a_2\,x_2 + a_3\,x_3 = 0
\Sic{2x267}\]
is likewise an inflectional tangent to the curve $f$, and that its point of intersection with the line $x_3=0$ is a third inflection point. This point is distinct from the first two $\xi_1, \xi_2$, because we can have neither $a_1$ nor $a_2=0$ if the curve has no singular point. We shall state this important result as a theorem:

1. \emph{If we join any two inflection points of a curve of the third order with no singular point by a straight line, this line meets the curve at a third inflection point.}

Since there are nine inflection points, four straight lines issue from each of them, each containing two more inflection points. There are nine such \emph{pencils} of four lines, and since each of these lines occurs in three pencils, the number of lines is $9\cdot 4 : 3 = 12$. We can therefore supplement theorem 1 as follows:

2. \emph{The nine inflection points of a curve of the third order lie three to a line on twelve straight lines, and four of these lines pass through each inflection point.}

\NFolio{2}{332}From expression \Go{\Here-e-2-89-1}{(1)} we can derive a \emph{canonical representation} for the cubic form $f$:

We denote an imaginary cube root of unity by $\varepsilon$ and introduce two variables $z_1, z_2$, defined by the equations
\Weq{e-2-89-2}{2}{\begin{aligned} a_1\,x_1 &= \varepsilon\,z_1 + \varepsilon^2\,z_2 - \tfrac{1}{3}\,a_3\,x_3 \\ a_2\,x_2 &= \varepsilon^2\,z_1 + \varepsilon\,z_2 - \tfrac{1}{3}\,a_3\,x_3, \end{aligned}}
from which it also follows that
\Weq{e-2-89-3}{3}{-\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3) = z_1 + z_2 - \tfrac{1}{3}\,a_3\,x_3.}

Equations \Go{\Here-e-2-89-2}{(2)} determine the variables $z_1, z_2$ as linear functions of $x_1, x_2, x_3$, and the linear functions $z_1, z_2, x_3$ are linearly independent as functions of $x_1, x_2, x_3$. If we put \Go{\Here-e-2-89-2}{(2)} and \Go{\Here-e-2-89-3}{(3)} into \Go{\Here-e-2-89-1}{(1)}, we get
\[-\,a_1\,a_2\,f = z_1^3 + z_2^3 - \left(a_1\,a_2\,h + \frac{a_3^3}{27}\right)x_3^3 + a_3\,z_1\,z_2\,x_3.\]

We give this expression a more symmetric shape by introducing, in place of $z_1, z_2, x_3$, three new linear functions $y_1, y_2, y_3$ that differ from them only by constant factors:
\[f = \varphi\,(y_1,y_2,y_3) = \alpha_1\,y_1^3 + \alpha_2\,y_2^3 + \alpha_3\,y_3^3 + 6\,m\,y_1\,y_2\,y_3,\]
where $\alpha_1, \alpha_2, \alpha_3, m$ denote constants.

If there is no singular point, the coefficients $\alpha_1, \alpha_2, \alpha_3$ cannot vanish, and we can take them all equal, say $=h$, without loss of generality. We could even set them $=1$, but for the time being we had better not, so as to preserve homogeneity. We thus have the \emph{canonical form} for the ternary cubic form:
\Weq{}{4}{\varphi\,(y_1,y_2,y_3) = h\,(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1\,y_2\,y_3.}

From the way we started, the line $x_3$, or, what comes to the same thing, $y_3$, was the line joining three inflection points. But there are twelve such lines, so we can choose $y_3$ in twelve ways. If, however, we put $y_1$ or $y_2$ in place of $y_3$, we get the same representation in canonical form, so there are only four essentially different ways of making this representation (apart from the arbitrary $h$), that is, four ways to determine the lines $y_1, y_2, y_3$. We therefore have the theorem:

\NFolio{2}{333}3. \emph{A ternary cubic form $f(x_1,x_2,x_3)$ whose discriminant is nonzero can be transformed in four different ways into the canonical form}
\[\varphi(y_1,y_2,y_3) = h(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1y_2y_3.\]

Since three inflection points lie on each of the lines $y_1=0$, $y_2=0$, $y_3=0$, the problem of finding the inflection points is essentially the same as that of transforming the cubic form $f$ to canonical form, which is the problem we shall take up first\footnote{From the literature on points of inflection of curves of the third order and on the theory of ternary cubic forms, we mention, besides the older works of Newton and \emph{Maclaurin}: Hesse, ``Ueber die Elimination etc.'' and ``Ueber die Wendepunkte der Curven dritter Ordnung'', Crelle's Journal, vol. 28 (1844). Aronhold, Theorie der homogenen Functionen $3^{\text{ten}}$ Grades von drei Veränderlichen, Crelle's Journal, vol. 55 (1858). Salmon, Higher plane curves (translated into German by Fiedler).}.

\WSec{2}{90}{Transformation of the cubic form into its canonical form.}{Transformation of the cubic form into its canonical form.}
To carry out the transformation of the ternary cubic form to canonical form, that is, to reduce it to solving certain algebraic equations, we must first find the covariants for the canonical form.

Let
\[\varphi(y) = h(y_1^3+y_2^3+y_3^3) + 6\,m\,y_1y_2y_3,\]
then, for which we also write, for short:
\Weq{e-2-90-1}{1}{\varphi(y) = h\,\sum y_1^3 + 6\,m\,y_1y_2y_3,}
taking the sign $\sum$ to mean a sum of three terms formed from the first by cyclic permutation of the variables $y_1,y_2,y_3$.

To simplify the formulas, we shall multiply the Hessian covariant by a suitable numerical factor, and accordingly set
\Weq{}{2}{\Delta(x) = \frac{1}{6^3}\left|\begin{array}{ccc} f_{11}, & f_{12}, & f_{13} \\ f_{21}, & f_{22}, & f_{23} \\ f_{31}, & f_{32}, & f_{33} \end{array}\right|,}
\NFolio{2}{334}where $f_{ik}$ stands for $f''(x_i,x_k)$. For the canonical form a simple calculation then gives
\Weq{e-2-90-3}{3}{\Delta(y) = -h\,m^2\,\sum y_1^3 + (h^3+2m^3)\,y_1y_2y_3.}

From this we derive the second covariant $C_1$ (\Go{\Here-s-2-87}{\S~87}), in which we likewise introduce a numerical factor, setting
\Weq{}{4}{J(x) = \frac{1}{36}\left|\begin{array}{cccc} f_{11}, & f_{12}, & f_{13}, & \Delta_1 \\ f_{21}, & f_{22}, & f_{23}, & \Delta_2 \\ f_{31}, & f_{32}, & f_{33}, & \Delta_3 \\ \Delta_1, & \Delta_2, & \Delta_3, & 0 \end{array}\right|,}
where $\Delta_i$ stands for $\Delta'(x_i)$. We must also express this covariant in canonical form, which presents no difficulty if we form the determinant by the formula in Vol. I, \Go{\Here-e-1-23-12}{\S~23, (12)}. We find:
\Weq{e-2-90-5}{5}{\begin{aligned}
J(y) &= -h^2(h^3+8m^3)^2\,\sum y_2^3y_3^3\\
&\quad + 3m^2(5h^6+26h^3m^3-4m^6)\,y_1^2y_2^2y_3^2\\
&\quad + hm(2h^6+5h^3m^3+20m^6)\,y_1y_2y_3\,\sum y_1^3\\
&\quad + 9h^2m^6(\sum y_1^3)^2.
\end{aligned}}

This lets us express the three symmetric functions $y_1y_2y_3$, $\sum y_1^3$, $\sum y_2^3y_3^3$ in terms of the three forms $\varphi(y)$, $\Delta(y)$, $J(y)$, and thus also in terms of the corresponding forms in the original variables $x$, which we denote simply by $f,\Delta,J$, using the invariance relations
\Weq{}{6}{\varphi(y) = f,\quad \Delta(y) = r^2\Delta,\quad J(y) = r^6 J.}
First we get from \Go{\Here-e-2-90-1}{(1)} and \Go{\Here-e-2-90-3}{(3)}:
\Weq{e-2-90-7}{7}{(h^3+8m^3)\,y_1y_2y_3 = m^2 f + r^2\Delta,}
\Weq{e-2-90-8}{8}{\Tight h(h^3+8m^3)\,\sum y_1^3 = (h^3+2m^3)\,f - 6\,m\,r^2\Delta,}
and then from \Go{\Here-e-2-90-5}{(5)}:
\Weq{e-2-90-9}{9}{\begin{aligned}
h^2(h^3+8m^3)^2\,\sum y_2^3y_3^3 &= (2h^3+m^3)\,m^3 f^2 + m(2h^3-5m^3)\,r^2 f\Delta\\
&\quad + 3m^2 r^4 \Delta^2 - r^6 J.
\end{aligned}}

The calculation of the third covariant $C_2$ (\Go{\Here-s-2-87}{\S~87}) for the canonical form is now very simple.

Here too we introduce a numerical factor to simplify matters, and set
\Weq{}{10}{K = K(x) = \frac{1}{9}\left|\begin{array}{ccc} f_1, & \Delta_1, & J_1 \\ f_2, & \Delta_2, & J_2 \\ f_3, & \Delta_3, & J_3 \end{array}\right|,}
\NFolio{2}{335}where $f_k,\Delta_k,J_k$ denote the derivatives with respect to $x_k$. For the canonical form we then have
\Weq{}{11}{K(y) = r^9 K.}

To find $K(y)$ we need only form the functional determinant of the left-hand sides of formulas \Go{\Here-e-2-90-7}{(7)}, \Go{\Here-e-2-90-8}{(8)}, \Go{\Here-e-2-90-9}{(9)}. Applying a few simple theorems on determinants (Vol. I, \Go{\Here-s-1-22}{\S~22}, \Go{\Here-s-1-27}{\S~27}) gives
\[K(y) = -h^3(h^3+8m^3)^3 \left|\begin{array}{ccc} 1, & y_1^3, & y_1^6 \\ 1, & y_2^3, & y_2^6 \\ 1, & y_3^3, & y_3^6 \end{array}\right|,\]
and hence
\Weq{}{12}{r^9 K = h^3(h^3+8m^3)^3\,(y_1^3-y_2^3)(y_1^3-y_3^3)(y_2^3-y_3^3).}

There is one more point about these formulas: the factor $h^3+8m^3$ that occurs in them cannot vanish if the curve $f$ has no singular point. For a singular point is determined by the three equations:
\[h\,y_1^2 + 2m\,y_2y_3 = 0,\quad h\,y_2^2 + 2m\,y_3y_1 = 0,\quad h\,y_3^2 + 2m\,y_1y_2 = 0,\]
and these three equations are compatible if $h^3+8m^3=0$. (If, for example, $h=-2m$, they are satisfied when $y_1=y_2=y_3$.)

For a given form $f$, the coefficient $h$ can have any prescribed nonzero value, and only when this value is given is the problem determinate. For simplicity we shall now set $h=1$, and from \Go{\Here-e-2-90-7}{(7)} to \Go{\Here-e-2-90-9}{(9)} we get the result:

If we set
\Weq{e-2-90-13}{13}{\begin{aligned}
P &= \frac{(2+m^3)m^3f^2+(2-5m^3)mr^2f\Delta+3m^2r^4\Delta^2-r^6J}{(1+8m^3)^2}, \\
Q &= \frac{(1+2m^3)f-6mr^2\Delta}{1+8m^3}, \\
R &= \frac{m^2f+r^2\Delta}{1+8m^3},
\end{aligned}}
then $y_1^3,y_2^3,y_3^3$ are the roots of the cubic equation
\Weq{e-2-90-14}{14}{u^3 - Qu^2 + Pu - R^3 = 0,}
and the discriminant of this cubic equation is:
\Weq{e-2-90-15}{15}{D_1 = \frac{r^{18}K^2}{(1+8m^3)^6}.}

\NFolio{2}{336}The coefficients of the cubic equation are known as soon as $m^3, mr^2, r^6$, or alternatively $m$ and $r^2$, are known.

Once equation \Go{\Here-e-2-90-14}{(14)} has been solved, $y_1,y_2,y_3$ are determined up to cube roots of unity, but subject to the relation $y_1y_2y_3=R$, and the nature of the problem allows us to determine these quantities no further.

If the curve $f$ is real, then formulas \Go{\Here-e-2-90-13}{(13)} and \Go{\Here-e-2-90-15}{(15)} also give the theorem that \emph{if $m$ and $r$ are real, $D_1$ is positive, and consequently the roots of equation \Go{\Here-e-2-90-14}{(14)} are all three real.}

If we express the discriminant $D_1$ in terms of the coefficients $P,Q,R$ of the equation, formula \Go{\Here-e-2-90-15}{(15)} also shows that the square of the covariant $K$ can be expressed as an integral rational function of the covariants $f,\Delta,J$. The expression becomes rather complicated, and we shall not pursue it here.

But to form the biquadratic equation on which $m$ and $r$ depend, we need to look more closely at the invariants of the third order.

\WSec{2}{91}{The invariants of the curve of the third order and the biquadratic equation.}{The invariants of the curve of the third order and the biquadratic equation.}
All curves of the third order whose equations in canonical form can be expressed linearly in terms of the same quantities $\sum y_1^3$, $y_1y_2y_3$ have the same points of inflection. Examples are the curves $f=0$ and $\Delta=0$, and more generally all the curves of the family
\Weq{}{1}{F = \lambda f + 6\mu\Delta = 0,}
where $\lambda,\mu$ are arbitrary parameters. All the curves of this family meet in nine fixed points, and such a family is called a \emph{pencil of curves}. The nine fixed points, which are the points of inflection of all the curves in the pencil, are called the \emph{base points}. If we form the Hessian determinant of the form $F$, this form too is expressed linearly in terms of $\sum y_1^3$ and $y_1y_2y_3$, and so by \Go{\Here-e-2-90-7}{\S~90, (7)} and \Go{\Here-e-2-90-8}{(8)} it can also be expressed linearly in terms of $f$ and $\Delta$. That is, we get a form of the same pencil.

\NFolio{2}{337}We therefore set this determinant equal to
\Weq{e-2-91-2}{2}{\Delta_{\lambda,\mu}(x) = Lf + M\Delta,}
where $L$ and $M$ are binary forms of the $3^{\text{rd}}$ degree in $\lambda, \mu$.

If we apply an arbitrary linear transformation to the variables $x$, then, by the invariance property of the function $\Delta$, we have
\Weq{}{3}{\Delta_{\lambda,\mu}(y,b) = r^2\Delta_{\lambda,\mu\,r^2}(x,a).}
It follows that the coefficients of the individual powers and products of $\lambda, \mu$ are covariants of the original form, and that the coefficients $L, M$ of $f$ and $\Delta$ in these expressions, which depend rationally on the coefficients $a$ of the form $f$, are therefore \emph{invariants} of this form. This gives us a way to calculate these invariants in practice.

For if we denote by $a_i, A_i, B_i$ the coefficients of the individual powers and products of the variables $x$ in $f, \Delta$ and $\Delta_{\lambda,\mu}$, equation \Go{\Here-e-2-91-2}{(2)} gives a system of ten equations:
\[L a_i + M A_i = B_i,\]
from which $L$ and $M$ can be determined. If $i, k$ are two distinct indices, we get
\Weq{e-2-91-4}{4}{\begin{aligned}
L\,(a_i A_k - a_k A_i) &= B_i A_k - B_k A_i\\
M\,(a_i A_k - a_k A_i) &= -B_i a_k + B_k a_i.
\end{aligned}}

We can conclude further that $L, M$ are \emph{integral} functions of the coefficients $a_i$. For the right-hand sides in \Go{\Here-e-2-91-4}{(4)} are integral functions, so if $L$ or $M$, reduced to simplest form, still had a denominator, all the determinants $a_iA_k - a_kA_i$, which are integral functions of the $4^{\text{th}}$ degree in the $a$, would have to have a common divisor. We can show that this is impossible by taking any suitable special case, for example the form
\[f = 3x_3(\alpha x_1^2 + \beta x_2^2) + a x_1^3 + b x_2^3,\]
whose Hessian form is:
\[-\beta^2(\alpha x_3 + a x_1)x_2^2 - \alpha^2(\beta x_3 + b x_2)x_1^2.\]
Here the $a_iA_k - a_kA_i$ include, for example, the two functions $a^2\beta^2, b^2\alpha^2$, which have no common divisor.

\NFolio{2}{338}To calculate $\Delta_{\lambda,\mu}$ for the canonical form, we have to replace
\[h, \qquad m\]
in \Go{\Here-e-2-90-3}{\S~90, (3)} by
\[h(\lambda-6m^2\mu), \qquad m\lambda+(h^3+2m^3)\mu,\]
and so we find:
\[\Delta_{\lambda,\mu} = -\,h(\lambda-6m^2\mu)\,[m\lambda+(h^3+2m^3)\mu]^2\,\sum y_1^3
+ \{h^3(\lambda-6m^2\mu)^3+2[m\lambda+(h^3+2m^3)\mu]^3\}\,y_1y_2y_3,\]
from which, by \Go{\Here-e-2-90-7}{\S~90, (7)}, \Go{\Here-e-2-90-8}{(8)}, and taking \Go{\Here-e-2-91-2}{(2)} into account, a little calculation gives:
\Weq{e-2-91-5}{5}{\begin{gathered}
L = -2\lambda^2\mu(h^3-m^3)m - \lambda\mu^2(h^6-20h^3m^3-8m^6) \\
\qquad{}+ 8\mu^3m^2(h^3-m^3)^2, \\
M = \lambda^3+12\lambda\mu^2m(h^3-m^3)+2\mu^3(h^6-20h^3m^3-8m^6).
\end{gathered}}

In this way, then, we get only two invariants, of the $4^{\text{th}}$ and $6^{\text{th}}$ degree, namely, in canonical form:
\Weq{e-2-91-6}{6}{m(h^3-m^3), \quad h^6-20h^3m^3-8m^6.}

The weights of these invariants are likewise 4 and 6 [by Vol. I, \Go{\Here-e-1-60-3}{\S~60, (3)}], and so, if we denote them in the general form by $S$ and $T$ and set $h=1$, we find
\Weq{e-2-91-7}{7}{\begin{gathered}
m(1-m^3) = r^4S, \\
1-20m^3-8m^6 = r^6T.
\end{gathered}}

From \Go{\Here-e-2-91-5}{(5)} we get the following expressions for $L$ and $M$:
\Weq{}{8}{\begin{gathered}
L = -2S\lambda^2\mu - T\lambda\mu^2 + 8S^2\mu^3 \\
M = \lambda^3+12S\lambda\mu^2+2T\mu^3.
\end{gathered}}

The functions $S$ and $T$, of the $4^{\text{th}}$ and $6^{\text{th}}$ degree, were first calculated by Aronhold. We shall not set down the long expressions here, but from now on we regard these two quantities as known and given.

From \Go{\Here-e-2-91-7}{(7)} we can derive a biquadratic equation for the ratio $m^2:r^2$. For we find from it:
\Weq{}{9}{\begin{gathered}
m^5-m^8 = r^4m^4S \\
m^2-2m^5+m^8 = r^8S^2 \\
m^2-20m^5-8m^8 = r^6m^2T.
\end{gathered}}

Eliminating $m^2$ and $m^5$ from these equations, we find
\Weq{}{10}{27m^8+18Sm^4r^4+Tm^2r^6-S^2r^8=0.}

\NFolio{2}{339}This equation takes a simpler form under the substitution
\Weq{e-2-91-11}{11}{z = \frac{3m^2}{r^2}.}

It then becomes
\Weq{e-2-91-12}{12}{z^4+6Sz^2+Tz-3S^2=0.}

This biquadratic equation has the property that its first invariant is $A=0$ and that its discriminant (Vol. I, \Go{\Here-s-1-47}{\S~47}),
\Weq{e-2-91-13}{13}{D_2 = -27(T^2+64S^3)^2 = -27D^2,}
is therefore always negative. The quantity $D=T^2+64S^3$ has, for the canonical form \Go{\Here-e-2-91-6}{(6)}\Sic{2x268}, the expression
\Weq{}{14}{h^3(h^3+8m^3)^3,}
and so cannot vanish as long as the curve $f$ has no singular point. (It is in fact nothing other than the discriminant of the form $f$.)

It follows from \Go{\Here-e-2-91-13}{(13)} that, for real curves $f$, the biquadratic equation \Go{\Here-e-2-91-12}{(12)} has a negative discriminant and consequently (Vol. I, \Go{\Here-s-1-78}{\S~78}) two real and two conjugate imaginary roots. And since the product of all four roots, $-3S^2$, is negative, \emph{one of the real roots is positive}, and one negative.

From $z$ we can calculate the two quantities $m$ and $r$ with the help of \Go{\Here-e-2-91-11}{(11)} and the first equation \Go{\Here-e-2-91-7}{(7)}. We get
\Weq{}{15}{m^3 = \frac{z^2}{9S+z^2}, \quad mr^2 = \frac{3z}{9S+z^2}, \quad r^6 = \frac{27z}{(9S+z^2)^2},}
and, as we can see from \Go{\Here-e-2-91-12}{(12)} by setting $z^2=-9S$, the denominator $9S+z^2$ could vanish only if either $S$ or $D$ were zero. Thus the coefficients $P$, $Q$, $R^3$ of the cubic equation \Go{\Here-e-2-90-14}{\S~90, (14)} are uniquely determined by $z$ and known quantities, and for the positive real root $z$, both $m$ and $r$ are real, and consequently so are $y_1$, $y_2$, $y_3$.

A slight exception is the case $S=0$, in which a root of equation \Go{\Here-e-2-91-12}{(12)} vanishes and the second real root is $-\sqrt[3]{T}$. For the corresponding values of $m$ and $r^6$, we get from \Go{\Here-e-2-91-7}{(7)} and \Go{\Here-e-2-91-11}{(11)}
\[m = 0, 1; \quad r^6 = \frac{1}{T}, \ \frac{-27}{T},\]
\NFolio{2}{340}so that the first or the second value of $r$ turns out to be real according as $T$ is positive or negative, and in essentials everything remains as before.

This gives the theorem:

\emph{Every real ternary cubic form with nonzero discriminant can be brought into real canonical form by a real transformation.}

We can now easily give the coordinates of the points of inflection in the canonical coordinate system. We get them by setting $y_1$, $y_2$, $y_3=0$ in turn in the equation
\[y_1^3+y_2^3+y_3^3+6m\,y_1y_2y_3=0.\]
Since one of the nonzero coordinates can be set $=1$, we find, if $\varepsilon$ is an imaginary cube root of unity, the following values for the coordinates $(y_1, y_2, y_3)$:
\Weq{e-2-91-16}{16}{\begin{array}{ccc}
(0, 1, -1), & (0, 1, -\varepsilon), & (0, 1, -\varepsilon^2), \\
(-1, 0, 1), & (-\varepsilon, 0, 1), & (-\varepsilon^2, 0, 1), \\
(1, -1, 0), & (1, -\varepsilon, 0), & (1, -\varepsilon^2, 0),
\end{array}}
from which it follows that \emph{three of the inflection points are always real and six imaginary.}

In table \Go{\Here-e-2-91-16}{(16)} the three points in each row lie on a straight line, namely, on the lines
\[y_1=0, \quad y_2=0, \quad y_3=0.\]

It is then easy to list the other triples of points that lie on a straight line and thus determine the twelve lines. We need only group together points whose coordinates give a vanishing determinant. These twelve lines can be arranged in triples in four ways, so that every triple includes all nine inflection points. The first of these triples is formed by the rows of \Go{\Here-e-2-91-16}{(16)}. The other three are as follows:
\Weq{e-2-91-17}{17}{\begin{array}{ccc}
(0, 1, -1), & (-1, 0, 1), & (1, -1, 0), \\
(0, 1, -\varepsilon), & (-\varepsilon, 0, 1), & (1, -\varepsilon, 0), \\
(0, 1, -\varepsilon^2), & (-\varepsilon^2, 0, 1), & (1, -\varepsilon^2, 0),
\end{array}}
\Weq{e-2-91-18}{18}{\Folio{2}{341}\begin{array}{ccc}
(0, 1, -1), & (-\varepsilon, 0, 1), & (1, -\varepsilon^2, 0) \\
(-1, 0, 1), & (1, -\varepsilon, 0), & (0, 1, -\varepsilon^2) \\
(1, -1, 0), & (0, 1, -\varepsilon), & (-\varepsilon^2, 0, 1),
\end{array}}
\Weq{e-2-91-19}{19}{\Tight \begin{array}{ccc}
(0, 1, -1), & (-\varepsilon^2, 0, 1), & (1, -\varepsilon, 0) \\
(-1, 0, 1), & (1, -\varepsilon^2, 0), & (0, 1, -\varepsilon) \\
(1, -1, 0), & (0, 1, -\varepsilon^2), & (-\varepsilon, 0, 1).
\end{array}}

Of the straight lines \Go{\Here-e-2-91-16}{(16)}, each contains one real point and two conjugate imaginary points, and all three lines are real. Of the lines \Go{\Here-e-2-91-17}{(17)}, the first contains the three real points and is real, while the other two are conjugate imaginary. In \Go{\Here-e-2-91-18}{(18)} and \Go{\Here-e-2-91-19}{(19)} all three lines in each are imaginary, with the lines of \Go{\Here-e-2-91-18}{(18)} conjugate to the lines of \Go{\Here-e-2-91-19}{(19)}.

The following notation makes things clearer still. If $\xi$ and $\eta$ each run through a complete system of residues modulo 3, say $0, 1, 2$, and two numbers congruent modulo 3 are not counted as different, there are nine combinations $(\xi, \eta)$ that we can use to denote the nine points of inflection. If we stipulate that $(\xi, \eta)$ and $(\eta, \xi)$ denote conjugate imaginary points of inflection, so that $(0, 0)$, $(1, 1)$, $(2, 2)$ denote the three real ones, we get from \Go{\Here-e-2-91-16}{(16)} to \Go{\Here-e-2-91-19}{(19)} the following table, in which the points of inflection in any one row again lie on a straight line:
\Weq{e-2-91-20}{20}{\begin{array}{ccc@{\qquad}ccc}
(0,0) & (1,2) & (2,1) & (0,0) & (1,1) & (2,2) \\
(1,1) & (2,0) & (0,2) & (1,2) & (2,0) & (0,1) \\
(2,2) & (0,1) & (1,0) & (2,1) & (0,2) & (1,0) \\[4pt]
(0,0) & (2,0) & (1,0) & (0,0) & (0,2) & (0,1) \\
(1,1) & (0,1) & (2,1) & (1,1) & (1,0) & (1,2) \\
(2,2) & (1,2) & (0,2) & (2,2) & (2,1) & (2,0).
\end{array}}

We see from this that three points of inflection $(\xi_1, \eta_1)$, $(\xi_2, \eta_2)$, $(\xi_3, \eta_3)$ lie on a straight line if and only if the two congruences
\Weq{}{21}{\begin{aligned}
\xi_1+\xi_2+\xi_3 &\equiv 0 \\
\eta_1+\eta_2+\eta_3 &\equiv 0
\end{aligned} \pmod{3}}
are satisfied.

\NFolio{2}{342}We can also derive the notation for the four systems of straight lines from the single array:
\[\begin{array}{ccc}
(0,\,0) & (1,\,2) & (2,\,1)\\
(1,\,1) & (2,\,0) & (0,\,2)\\
(2,\,2) & (0,\,1) & (1,\,0),
\end{array}\]
by setting down the rows, the columns, and the three combinations corresponding to the positive terms and the three corresponding to the negative terms in forming the determinant.

\WSec{2}{92}{Triple equations.}{Triple equations.}
The system of the nine points of inflection has the property that from any two of them we can derive a definite third by rational means. This appears as a property of the equation of the $9^{\text{th}}$ degree on which finding the points of inflection depends, the equation that has, for example, the abscissas of these points as its roots. We give the following definition:

\emph{An equation without equal roots is called a triple equation if any two of its roots determine a third, so that each root of such a triple can be expressed rationally in terms of the other two, in such a way that in an equation}
\Weq{e-2-92-1}{1}{x_3 = \Theta\,(x_1, x_2),}
\emph{where $\Theta$ denotes a fixed rational function, the roots of any triple can be substituted for $x_1, x_2, x_3$ in any order}\footnote{Triple equations of the $9^{\text{th}}$ degree were first treated by Hesse in the paper ``Algebraische Auflösung derjenigen Gleichung $9^{\text{ten}}$ Grades etc.'' in Crelle's Journal, vol. 34 (1847).}.

The equation on which the points of inflection depend is a triple equation of the $9^{\text{th}}$ degree. But there are also triple equations of other degrees, for example of the $7^{\text{th}}$ degree, among them those considered in the preceding chapter\footnote{Cf. Noether, Mathem. Annalen, vol. 15 (1879): ``Ueber die Gleichungen $8^{\text{ten}}$ Grades und ihr Auftreten in der Theorie der Curven vierter Ordnung.''}.

\NFolio{2}{343}Here, then, we shall consider only triple equations of the $9^{\text{th}}$ degree, and first show how the triple property gives us the notation and arrangement of the roots that we found in the preceding section for the points of inflection.

Each of the nine roots occurs in four triples, so there are $4\cdot 9:3=12$ different triples in all. Let us take any one of these triples and denote its roots by
\[(0,\,0)\ (1,\,2)\ (2,\,1).\]

Now let $(1,\,1)$ be any fourth root. With the first three it determines, to begin with, three triples, which we denote by
\[(1,\,1)\ (0,\,0)\ (2,\,2), \quad (1,\,1)\ (1,\,2)\ (1,\,0), \quad (1,\,1)\ (2,\,1)\ (0,\,1),\]
and this leaves two roots that form the fourth triple with $(1,\,1)$. We now denote this triple by
\[(1,\,1)\ (2,\,0)\ (0,\,2).\]

We now look for the triple determined by $(0,\,0), (2,\,0)$. No root can occur in this triple that occurs with either of the two roots $(0,\,0), (2,\,0)$ in one of the triples already determined, so none of
\[(1,\,2)\ (2,\,1)\ (1,\,1)\ (2,\,2)\ (0,\,2),\]
and only $(0,\,1)$ or $(1,\,0)$ remains for the third root of this triple. These same two roots are all that remain for the triple determined by $(0,\,0)\,(0,\,2)$. But since we can still interchange $(0,\,2)$ and $(2,\,0)$, we lose no generality if we take the next two triples to be
\[(0,\,0)\ (2,\,0)\ (1,\,0), \quad (0,\,0)\ (0,\,2)\ (0,\,1).\]
We now determine the triples containing $(1,\,0)$, two of which are already known. The other two must contain the roots $(2,\,2), (0,\,1), (0,\,2), (2,\,1)$. But since $(0,\,1)\,(1,\,0)\,(0,\,2)$ and $(0,\,1)\,(1,\,0)\,(2,\,1)$ are not triples [because $(0,\,1)\,(0,\,2)$ determines the triple $(0,\,0)\,(0,\,2)\,(0,\,1)$ and $(0,\,1)\,(2,\,1)$ determines the triple $(1,\,1)\,(2,\,1)\,(0,\,1)$], we have the further triples
\[(2,\,2)\ (0,\,1)\ (1,\,0), \quad (1,\,0)\ (0,\,2)\ (2,\,1).\]

In the same way we get
\[(0,\,1)\ (2,\,0)\ (1,\,2).\]

\NFolio{2}{344}Finally we form one more triple containing $(0,\,2)$ and one containing $(2,\,0)$:
\[(0,\,2)\ (1,\,2)\ (2,\,2), \quad (2,\,0)\ (2,\,1)\ (2,\,2),\]
which determines all twelve triples and with them the arrangement in \Go{\Here-e-2-91-20}{\S~91, (20)}.

\WSec{2}{93}{The group of the triple equations.}{The group of the triple equations.}
We now have to determine the Galois group $P$ of the triple equations. It is clear to begin with that the only permutations that occur in this group are those that take every triple to a triple. For suppose that a permutation takes the roots of a triple $x_1, x_2, x_3$ to $y_1, y_2, y_3$. Since this permutation can be applied to equation \Go{\Here-e-2-92-1}{(1) (\S~92}), it follows that
\[y_1 = \Theta\,(y_2, y_3),\]
and consequently $y_1$ is the third root of the triple determined by $y_2, y_3$.

If we now turn to the notation for the roots:
\Weq{}{1}{x = (\xi, \eta),}
we see from the lists of triples in \Go{\Here-s-2-91}{\S\S~91} and 92 that three roots
\Weq{}{2}{x_1 = (\xi_1, \eta_1), \quad x_2 = (\xi_2, \eta_2), \quad x_3 = (\xi_3, \eta_3)}
form a triple if and only if
\Weq{e-2-93-3}{3}{\begin{array}{l}
\xi_1 + \xi_2 + \xi_3 \equiv 0\\
\eta_1 + \eta_2 + \eta_3 \equiv 0
\end{array} \pmod{3}.}

If we call a permutation group on the $(\xi, \eta)$ whose substitutions all belong to the full linear congruence group for modulus 3 (\Go{\Here-s-2-78}{\S~78}) a \emph{linear group}, we have the theorem:

1. \emph{The group $P$ of a triple equation is always linear.}

By \Go{\Here-s-2-77}{\S~77}, any permutation at all of the quantities $(\xi, \eta)$ can be put in the form:
\Weq{e-2-93-4}{4}{\xi' \equiv \varphi\,(\xi, \eta), \quad \eta' \equiv \psi\,(\xi, \eta) \pmod{3},}
\NFolio{2}{345}where $\varphi, \psi$ are integral functions with integer coefficients in the variables $\xi, \eta$, of degree no greater than 2 in either variable. Arranging these functions in powers of $\eta$, we can write:
\Weq{e-2-93-5}{5}{\xi' = A\eta^2 + B\eta + C, \quad \eta' = A'\eta^2 + B'\eta + C',}
where $A, B, C, A', B', C'$ are integral functions of $\xi$ of at most the $2^{\text{nd}}$ degree. In equations \Go{\Here-e-2-93-4}{(4)} we shall hold the variable $\xi$ fixed and set $\eta = 0, 1, 2$, that is, we apply \Go{\Here-e-2-93-5}{(5)} to the triple $(\xi, 0)\,(\xi, 1)\,(\xi, 2)$. The corresponding $(\xi_1', \eta_1'),\Br  (\xi_2', \eta_2'),\Br  (\xi_3', \eta_3')$ must then satisfy relations \Go{\Here-e-2-93-3}{(3)}, so we have:
\[\begin{array}{ll}
\xi_1' \equiv C, & \eta_1' \equiv C',\\
\xi_2' \equiv A + B + C, & \eta_2' \equiv A' + B' + C',\\
\xi_3' \equiv A - B + C, & \eta_3' \equiv A' - B' + C',
\end{array}\]
and it follows that $A$ and $A'$ must be congruent to zero for every $\xi$.

Similarly, we can conclude that no term with $\xi^2$ can occur in substitutions \Go{\Here-e-2-93-4}{(4)}, and that these substitutions must therefore have the form:
\[\begin{array}{l}
\xi' \equiv m\,\xi\,\eta + a\,\xi + b\,\eta + c\\
\eta' \equiv m'\,\xi\,\eta + a'\,\xi + b'\,\eta + c'
\end{array} \pmod{3}.\]
But if we apply these substitutions to the triple $(0,\,0)\,(1,\,1)\,(2,\,2)$ and set the sums of the corresponding $\xi'$ and $\eta'$ equal to zero, it follows that we must have $m = m' = 0$, and so every permutation of the group $P$ must be of the form
\Weq{e-2-93-6}{6}{\begin{array}{l}
\xi' \equiv a\,\xi + b\,\eta + c\\
\eta' \equiv a'\,\xi + b'\,\eta + c'
\end{array} \pmod{3},}
as claimed.

2. \emph{Conversely, every linear substitution of the form \Go{\Here-e-2-93-6}{(6)} takes three quantities $(\xi, \eta)$ of a triple to three $(\xi', \eta')$ that likewise form a triple.}

For \Go{\Here-e-2-93-6}{(6)} gives, for any three pairs of numbers $(\xi_1, \eta_1)$, $(\xi_2, \eta_2), (\xi_3, \eta_3)$:
\Weq{e-2-93-7}{7}{\begin{array}{l}
\xi_1' + \xi_2' + \xi_3' \equiv a\,(\xi_1 + \xi_2 + \xi_3) + b\,(\eta_1 + \eta_2 + \eta_3)\\
\eta_1' + \eta_2' + \eta_3' \equiv a'\,(\xi_1 + \xi_2 + \xi_3) + b'\,(\eta_1 + \eta_2 + \eta_3)
\end{array} \pmod{3};}
\NFolio{2}{346}so if $\xi_1 + \xi_2 + \xi_3$ and $\eta_1 + \eta_2 + \eta_3$ are congruent to zero, the same holds for the left-hand sides of \Go{\Here-e-2-93-7}{(7)}.

Now conversely, too, every linear substitution of the form \Go{\Here-e-2-93-6}{(6)} always takes three quantities ($\xi, \eta$) of a triple to a triple, and from this we can prove that any equation of the $9^{\text{th}}$ degree whose Galois group $P$ is contained in the full linear congruence group is a triple equation, provided we add the further condition that $P$ can take any two given roots to any two other arbitrarily given roots, or, what comes to the same thing, that $P$ is \emph{doubly transitive}.

For if $P$ consists entirely of linear substitutions, adjoining any two roots $x_1 = (\xi_1, \eta_1)$, $x_2 = (\xi_2, \eta_2)$ reduces $P$ to a group $P_1$ that leaves unchanged not only $x_1, x_2$, but also the third root $x_3 = (\xi_3, \eta_3)$ of the triple determined by $x_1, x_2$. Consequently $x_3$ belongs to the new domain of rationality and can thus be expressed rationally in terms of $x_1, x_2$ in the form
\Weq{e-2-93-8}{8}{x_3 = \Theta (x_1, x_2).}
Now if the group $P$ is doubly transitive, it contains a permutation that takes $x_1, x_2$ to any two other roots $y_1, y_2$ and therefore also takes $x_3$ to the third root of the triple $y_1, y_2, y_3$, and we can apply this permutation to \Go{\Here-e-2-93-8}{(8)}. So we also have
\[y_3 = \Theta (y_1, y_2).\]
We state this as a theorem:

3. \emph{Every equation of the $9^{\text{th}}$ degree whose group is linear and doubly transitive is a triple equation.}

The permutations of a doubly transitive linear group can take any triple to any other, in any order.

The assumption of double transitivity can also be expressed by saying that all the permutations in $P$ that leave one root unchanged still act transitively on the others. If we denote by $P_0$ the group contained in $P$ whose permutations leave one of the roots $x_0$ unchanged, then $P_0$ must still be transitive on the other roots. If, however, the group $P$ is only singly transitive,
\NFolio{2}{347}then $P_0$ is no longer transitive, that is, after adjoining $x_0$ the equation for the eight remaining roots splits into several factors. If the group $P$ is transitive at all, $x_0$ can be any one of the roots here. For if $\pi$ is a permutation of $P$ that takes $x_0$ to $x_1$, then $P_1 = \pi^{-1} P_0 \pi$ leaves the root $x_1$ unchanged, and if $P_0$ is intransitive on eight roots, then $P_1$ must also be intransitive on eight roots, since the permutations of $P_1$ differ from those of $P_0$ only in the notation for the roots (Vol. I, \Go{\Here-s-1-154}{\S~154}, 6).

Among linear groups, the singly transitive ones have a more special character than the group of triple equations.

In \Go{\Here-s-2-78}{\S~78} we met a decomposition of the general linear congruence group for modulus 3 that lets us see these relations clearly.

The Abelian group $Q$, made up of the substitutions
\Weq{e-2-93-9}{9}{\xi' \equiv \xi + \alpha, \quad \eta' \equiv \eta + \beta \pmod{3},}
is certainly only singly transitive. For if \Go{\Here-e-2-93-9}{(9)} is to leave one root unchanged, we must have $\alpha \equiv 0$, $\beta \equiv 0$, and all the roots are left unchanged. Each root can be expressed rationally in terms of any other.

If we now look in the group $P$ for the group $P_0$ of substitutions that leave $(0,0)$ unchanged, $P_0$ contains only homogeneous substitutions and is therefore the greatest common divisor of $P$ and the homogeneous congruence group $S$, and we have $P = P_0 Q$.

If we form the composition series for $S$ (\Go{\Here-s-2-78}{\S~78}):
\[S,\ S_1,\ S_2,\ S_3,\ S_4,\]
then $S_4 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}$, and under $S_4$ the roots $(1,1)$, $(2,2)$ are only interchanged with one another. Under $S_4 Q$ the triple $(0,0)$ $(1,1)$ $(2,2)$ can indeed undergo any arrangement of its roots. But it can go over only into the two other triples $(1,0)$ $(2,1)$ $(0,2)$; $(0,1)$ $(1,2)$ $(2,0)$. Thus $S_4 Q$ is only \emph{singly transitive} and is, moreover, \emph{imprimitive}.

Under the group $S_3$, which arises from $S_4$ by adding the substitution
\[\begin{pmatrix} -1, & 1 \\ 1, & 1 \end{pmatrix},\]
\NFolio{2}{348}$(1,1)$, $(2,2)$ can also go over into $(0,2)$, $(0,1)$, but not into $(2,0)$, $(1,0)$ or into $(1,2)$, $(2,1)$. Thus the group $S_3 Q$ is not yet doubly transitive either, though it is primitive. But if, to form $S_2$, we add the substitution
\[\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix},\]
then $(1,1)$, $(2,2)$ go over into $(0,2)$, $(0,1)$ and into $(1,2)$, $(2,1)$ and $(2,0)$, $(1,0)$. So the group $S_2 Q$ is doubly transitive, and consequently so are $S_1 Q$ and $S Q$. Thus triple equations begin only at $S_2 Q$. Equations with smaller groups are not yet triple equations proper.

We can form other linear groups contained in $S Q$. For example, if we denote by $S'$ the cyclic group of the $3^{\text{rd}}$ order:
\[S' = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix},\]
we can form the group $S' Q = Q S'$ of the $27^{\text{th}}$ order. Under the group $S'$, $(1,1)$ $(2,2)$ go over into $(1,1)$ $(2,2)$, $(1,2)$ $(2,1)$, $(1,0)$ $(2,0)$, while $(0,1)$ $(0,2)$ do not arise from them. So this too is not the group of a triple equation.

Here there would be room for further investigation of these special metacyclic equations of the $9^{\text{th}}$ degree and the representation of their roots according to Kronecker's principles (Vol. I, eighteenth chapter).

\WSec{2}{94}{Reality of the roots of triple equations.}{Reality of the roots of triple equations.}
If the domain of rationality is real, we can draw some general conclusions about the reality of the roots of a triple equation of the $9^{\text{th}}$ degree. For if in this case two real roots occur in a triple, the equation $x_3 = \Theta (x_1, x_2)$ shows that the third root must also be real. If, then, there is an imaginary root at all, there must be at least one other imaginary root in each of the four triples to which it belongs. Consequently the number of imaginary roots is at least 5, or, since the number of imaginary roots
\NFolio{2}{349}must be even, at least 6. Two real roots or two conjugate imaginary roots $x_1, x_2$ always belong to a triple whose third root is real. This follows from the equation:
\[x_3 = \Theta (x_1, x_2) = \Theta (x_2, x_1).\]

We shall therefore call a triple containing two real roots or two conjugate imaginary roots a \emph{real triple}. If any imaginary roots occur in a triple, the conjugate imaginary roots also form a triple, and we shall call two such triples \emph{conjugate imaginary} triples.

There are then three possibilities:

1. \emph{All roots real.}

2. \emph{One real and eight imaginary roots.}

In this case the four pairs of conjugate imaginary roots must determine four triples that all contain the same real root as their third member. If we denote this real root by $(0,0)$, then
\[(1,2)\ (2,1),\quad (1,1)\ (2,2),\quad (1,0)\ (2,0),\quad (0,1)\ (0,2)\]
must be the four pairs of conjugate roots.

3. \emph{Three real and six imaginary roots.}

Here the three real roots must form a triple. If we take for the real roots
\Weq{e-2-94-1}{1}{(0,0)\ (1,1)\ (2,2),}
then in the two rows
\Weq{}{2}{\begin{aligned} &(1,2)\ (2,0)\ (0,1) \\ &(2,1)\ (0,2)\ (1,0) \end{aligned}\Sic{2x270}}
conjugate imaginary roots cannot occur in the same row, since otherwise the third root of that row would be real.

We must show that the three real triples determined by the conjugate pairs together contain all three real points.

For suppose that among the three triples
\[(0,0)\ (1,2)\ (2,1),\quad (0,0)\ (2,0)\ (1,0),\quad (0,0)\ (0,1)\ (0,2)\]
two are real. Then the third must also be real, that is,
\[(1,2)\ (2,1),\quad (2,0)\ (1,0),\quad (0,1)\ (0,2)\]
\NFolio{2}{350}must be conjugate pairs. But then the three roots $(1,1)$ $(2,0)$ $(0,2)$ form a triple whose conjugates $(1,1)$ $(1,0)$ $(0,1)$ do not form a triple, which is impossible. Each of the three real roots $(0,0)$, $(1,1)$, $(2,2)$ therefore occurs, apart from \Go{\Here-e-2-94-1}{(1)}, in one and only one real triple whose other two roots are conjugate imaginary, and so the third case leads to the arrangement of the real and imaginary roots that we found for the points of inflection of the curve of the third order.

The following consideration shows, however, that cases 1 and 2 can occur as well: from a general equation of the $9^{\text{th}}$ degree we get a triple equation by adjoining a function belonging to the linear group $SQ$. One such function is, for example:
\[\begin{aligned}
v &= (0,0)(1,1)(2,2) + (0,0)(1,2)(2,1) + (0,0)(1,0)(2,0) \\
&\quad + (0,0)(0,1)(0,2) + (1,1)(1,2)(1,0) + (1,1)(2,1)(0,1) \\
&\quad + (1,1)(0,2)(2,0) + (1,2)(0,1)(2,0) + (2,2)(2,1)(2,0) \\
&\quad + (2,2)(1,2)(0,2) + (2,2)(0,1)(1,0) + (2,1)(0,2)(1,0),
\end{aligned}\]
and this function is real in cases 1, 2, 3. So the extended domain of rationality in which our equation is a triple equation is real as well.

\UnitStart{c-2-12}{2}{Chapter 12. The double tangents of a curve of the fourth order.}{Volume II, Chapter 12}
\NextFolio{2}{351}\ChapterHead{Twelfth Chapter.}{The double tangents of a curve of the fourth order.}
\WSec{2}{95}{Number of the double tangents of a curve of the fourth order.}{Number of the double tangents of a curve of the fourth order.}
A geometric problem of particular importance because of its many connections with other areas, and one that, like the problem of the points of inflection of curves of the third order, presents remarkable algebraic relations, is that of the double tangents of curves of the fourth order.

By a \emph{double tangent} to a curve we mean, as we noted in \Go{\Here-s-2-86}{\S~86}, a straight line tangent to the curve at two distinct points. Double tangents cannot occur on curves of less than the fourth order.

Apart from the points of contact, a double tangent to a curve of the fourth order has no point in common with the curve. In special cases the two points of contact can also coincide. We then have lines with four-point contact.

As an algebraic problem, finding the double tangents depends on a certain algebraic equation whose degree equals the number of double tangents. The first question, then, is the degree of this equation, that is, the number of double tangents. We restrict ourselves here to curves of the fourth order, although the path we take also applies
\NFolio{2}{352}to curves of higher order. We also assume that the curve of the fourth order is free of singular points\footnote{Jacobi, ``Ueber die Anzahl der Doppeltangenten ebener algebraischer Curven'', Crelle's Journal, vol. 40 (1850). Clebsch, ``Bemerkung zu Jacobi's Beweis für die Anzahl der Doppeltangenten'', ibid., vol. 63 (1864). From the fairly extensive literature on the theory of the double tangents of a curve of the fourth order, the following works deserve mention. First, several papers by Hesse in Crelle's Journal, vols. 41, 49, 52. Further, Steiner, Eigenschaften der Curven vierter Ordnung rücksichtlich ihrer Doppeltangenten, Crelle's Journal, vol. 49. Aronhold, Monatsber. d. Berl. Akademie 1864. Geiser, ``Ueber die Doppeltangenten einer ebenen Curve $4^{\text{ten}}$ Grades'', Math. Annalen, vol. 1 (1868). Cayley, Crelle's Journal, vol. 68 (1868). The work of Salmon cited above also deserves mention here. More recently the theory of double tangents has been developed further in connection with the theory of Abelian functions. Riemann, Gesammelte mathematische Werke (2nd ed., 1892) XXXI, from his posthumous papers. Weber, Theorie der Abel'schen Functionen vom Geschlecht 3, Berlin 1876. Frobenius, Crelle's Journal, vols. 99 and 103. The algebraic side of the question is treated in two papers: Noether, Math. Annalen, vol. 15, and Weber, ibid., vol. 23.}. Let $f(x_1, x_2, x_3)$, or more briefly $f(x)$, now be a ternary form of the $4^{\text{th}}$ degree which, when set equal to zero, represents a curve of the fourth order with no singular point, which we call the curve $f$.

If in this equation
\Weq{}{1}{f(x_1, x_2, x_3) = 0}
we replace the variables $x_1, x_2, x_3$ by expressions of the form
\[x_1+t y_1, \quad x_2+t y_2, \quad x_3+t y_3,\]
we get an equation of the $4^{\text{th}}$ degree in $t$:
\Weq{e-2-95-2}{2}{f(x+ty) = 0.}
When $(x)$ and $(y)$ are two fixed points, the roots of this equation, substituted in $x+ty$, give the coordinates of the points of intersection of the line joining $(x), (y)$, which we shall call the line $(x,y)$, with the curve $f$.

We now arrange the function $f(x+ty)$ in powers of $t$. This gives (by Vol. I, \Go{\Here-s-1-60}{\S~60}):
\Weq{e-2-95-3}{3}{f(x+yt) = P_0(x,y)+4tP_1(x,y)+6t^2P_2(x,y)+4t^3P_3(x,y)+t^4P_4(x,y),}
where the $P_\nu(x,y)$ are the polars of $f(x)$, and hence homogeneous
\NFolio{2}{353}functions of the $\nu^{\text{th}}$ order in $y$ and of the $(4-\nu)^{\text{th}}$ order in $x$. For we have:
\Weq{}{4}{\begin{aligned}
P_0(x,y) &= f(x) \\
P_1(x,y) &= \tfrac{1}{4}\sum\limits^{i} y_i f'(x_i) \\
P_2(x,y) &= \tfrac{1}{12}\sum y_i y_k f''(x_i x_k) \\
P_3(x,y) &= \tfrac{1}{4}\sum\limits^{i} x_i f'(y_i) \\
P_4(x,y) &= f(y).
\end{aligned}}

If $x$ lies on the curve $f$, then $P_0=0$ and one root of equation \Go{\Here-e-2-95-2}{(2)} vanishes. If we also take $(y)$ on the tangent at the point $(x)$, then $P_1(x,y)=0$ as well, and two roots of \Go{\Here-e-2-95-2}{(2)} vanish. By \Go{\Here-e-2-95-3}{(3)}, the two remaining roots are determined by the quadratic equation
\Weq{e-2-95-5}{5}{6P_2+4tP_3+t^2P_4=0.}
If this equation has two equal roots, the line $(x,y)$ will have a second point of contact with the curve $f$, that is, it will be a double tangent. The condition for this is that the discriminant of equation \Go{\Here-e-2-95-5}{(5)} vanish, or that
\Weq{e-2-95-6}{6}{R(x,y) = 2P_3^2 - 3P_4P_2}
equal zero. Here $R(x,y)$ is a homogeneous function in each of the two systems $(x)$ and $(y)$, of the $2^{\text{nd}}$ degree in the $x$ and of the $6^{\text{th}}$ degree in the $y$. But we must also note that the equation $R=0$ is satisfied if $(x)$ is any point on the curve and $(y)$ coincides with $(x)$, since then
\[P_2(x,x)=P_3(x,x)=P_4(x,x)=f(x)=0.\]
Otherwise, $R$ vanishes only if the line $(x,y)$ is a double tangent. We therefore state the theorem:

1. \emph{If $(x)$ is a point of the curve $f$ and $(y)$ is a point on the tangent at $(x)$ distinct from $(x)$, the equation $R(x,y)=0$ is the necessary and sufficient condition for $(x)$ to be a point of contact of a double tangent.}

We now have to derive from this condition another that contains only the $x$
\NFolio{2}{354}and is satisfied at no points other than the points of contact of the double tangents.

The variables $y$ satisfy the equation of the tangent
\Weq{e-2-95-7}{7}{y_1 f'(x_1) + y_2 f'(x_2) + y_3 f'(x_3) = 0.}

If we denote any three arbitrary constants by $b_1, b_2, b_3$ and set
\Weq{}{8}{b_x = b_1 x_1 + b_2 x_2 + b_3 x_3,}
so that $b_x = 0$ is the equation of an arbitrary straight line, we can add to \Go{\Here-e-2-95-7}{(7)} the equation
\Weq{}{9}{b_1 y_1 + b_2 y_2 + b_3 y_3 = 0,}
that is, take $(y)$ as the point of intersection of the tangent at $(x)$ with the arbitrary straight line $b_x$. We then get
\Weq{e-2-95-10}{10}{\begin{aligned}
y_1 &= b_2 f'(x_3) - b_3 f'(x_2),\\
y_2 &= b_3 f'(x_1) - b_1 f'(x_3),\\
y_3 &= b_1 f'(x_2) - b_2 f'(x_1),
\end{aligned}}
which satisfies condition \Go{\Here-e-2-95-7}{(7)} identically. Under this substitution $R(x,y)$ becomes a homogeneous function of the $20^{\text{th}}$ degree in the $x$ and of the $6^{\text{th}}$ degree in the $b$, which we shall denote by $D(x,b)$. But this function $D(x,b)$ vanishes not just at the points of contact of the double tangents but also at the four points of intersection of the straight line $b_x$ with the curve $f$. We must now recast this condition so that it is independent of the $b$.

To pass from the point $(y)$ to any other point on the tangent, we can replace $y$ by $\mu x + \lambda y$, where $\lambda, \mu$ denote two arbitrary parameters. This changes $f(x+ty)$ into
\[f[(1+\mu t)x + \lambda t y] = (1+\mu t)^4 f\left(x + \frac{\lambda t}{1+\mu t}\, y\right),\]
and expansion \Go{\Here-e-2-95-3}{(3)} gives, on setting
\[P_0(x,y),\ P_1(x,y),\ P_1(x,\mu x + \lambda y)\]
equal to zero:
\[\begin{aligned}
&6t^2(1+\mu t)^2\lambda^2 P_2(x,y) + 4t^3(1+\mu t)\lambda^3 P_3(x,y) + t^4\lambda^4 P_4(x,y)\\
&= 6t^2 P_2(x,\mu x + \lambda y) + 4t^3 P_3(x,\mu x + \lambda y) + t^4 P_4(x,\mu x + \lambda y).
\end{aligned}\]
\NFolio{2}{355}Arranging both sides in powers of $t$, we therefore have:
\[\begin{aligned}
P_2(x,\mu x + \lambda y) &= \lambda^2 P_2(x,y)\\
P_3(x,\mu x + \lambda y) &= 3\lambda^2\mu\, P_2(x,y) + \lambda^3 P_3(x,y)\\
P_4(x,\mu x + \lambda y) &= 6\lambda^2\mu^2 P_2(x,y) + 4\lambda^3\mu\, P_3(x,y) + \lambda^4 P_4(x,y),
\end{aligned}\]
and from this we get, by \Go{\Here-e-2-95-6}{(6)},
\Weq{e-2-95-11}{11}{R(x,\mu x+\lambda y) = \lambda^6 R(x,y).}

This formula does not hold identically, however, but only on the assumption that $(x)$ is a point of the curve, that is, that $f(x) = 0$.

The point $(\mu x+\lambda y)$ can be any point at all on the tangent at $(x)$, so if $a_1, a_2, a_3$ are three arbitrary quantities, we can choose $\mu, \lambda$ so that
\Weq{e-2-95-12}{12}{\begin{aligned}
\mu x_1 + \lambda y_1 &= a_2 f'(x_3) - a_3 f'(x_2)\\
\mu x_2 + \lambda y_2 &= a_3 f'(x_1) - a_1 f'(x_3)\\
\mu x_3 + \lambda y_3 &= a_1 f'(x_2) - a_2 f'(x_1).
\end{aligned}}
Then $(\mu x+\lambda y)$ is the point of intersection of the tangent with the straight line $a_x = 0$, if we set
\Weq{}{13}{a_x = a_1 x_1 + a_2 x_2 + a_3 x_3.}
This changes $R(x,\mu x+\lambda y)$ into $D(x,a)$.

To determine $\lambda$ and $\mu$, we multiply equations \Go{\Here-e-2-95-10}{(10)} and \Go{\Here-e-2-95-12}{(12)} by $a_1, a_2, a_3$, then \Go{\Here-e-2-95-12}{(12)} by $b_1, b_2, b_3$, and add each time. Taking $b_y = 0$ into account, we get
\[\begin{aligned}
a_y &= -\mu b_x = \sum \pm a_1 b_2 f'(x_3)\\
\mu a_x + \lambda a_y &= 0,
\end{aligned}\]
and from this
\[\lambda b_x = a_x.\]

We can therefore write equation \Go{\Here-e-2-95-11}{(11)} in the form:
\Weq{e-2-95-14}{14}{\frac{D(x,a)}{a_x^6} = \frac{D(x,b)}{b_x^6},}
which shows that the quotient $D(x,a) : a_x^6$ is independent of the arbitrary quantities $a$. But equation \Go{\Here-e-2-95-14}{(14)} is not an identity, and is satisfied only as long as $f(x) = 0$. We can, however, derive an identity from it if we assume that $f(x)$ is irreducible (or at least has no factor that counts more than once). For the form of the $26^{\text{th}}$ degree
\[b_x^6\, D(x,a) - a_x^6\, D(x,b)\]
\NFolio{2}{356}vanishes for all values of $(x)$ that satisfy the equation $f(x)=0$, and must therefore be divisible by $f(x)$. So if we denote by $\Phi(x,a,b)$ a form of the $22^{\text{nd}}$ degree, we can set:
\Weq{e-2-95-15}{15}{b_x^6\, D(x,a) - a_x^6\, D(x,b) = f(x)\, \Phi(x,a,b).}

Let us imagine for a moment that we have introduced a new coordinate system in \Go{\Here-e-2-95-15}{(15)} in which the lines $a_x, b_x$ are two axes that we assume do not meet on the curve $f$. Comparing the right- and left-hand sides of the identity \Go{\Here-e-2-95-15}{(15)} then shows that no term can occur in $\Phi$ that is not multiplied either by $a_x^6$ or by $b_x^6$, and consequently $\Phi(x)$ has the form
\[\Phi(x,a,b) = a_x^6\, \Phi_2(x) - b_x^6\, \Phi_1(x),\]
where $\Phi_1, \Phi_2$ are forms of the $16^{\text{th}}$ order. Thus the identity \Go{\Here-e-2-95-15}{(15)} takes the form
\[b_x^6\,[D(x,a) + f(x)\,\Phi_1(x)] = a_x^6\,[D(x,b) + f(x)\,\Phi_2(x)],\]
which shows that $D(x,a) + f(x)\,\Phi_1(x)$ is divisible by $a_x^6$. There is therefore a form $\chi(x,a,b)$ of the $14^{\text{th}}$ degree such that
\Weq{e-2-95-16}{16}{\frac{D(x,a)}{a_x^6} = \chi(x,a,b) - f(x)\,\frac{\Phi_1(x,a,b)}{a_x^6}.}

If we now give the $a$ and $b$ some particular values $c, d$, say rational ones, and denote $\chi(x,c,d)$, which now depends only on $x$ and the coefficients of the form $f(x)$, by $\chi(x)$, it follows that
\[\frac{D(x,c)}{c_x^6} = \chi(x) - f(x)\,\frac{\Phi_1(x,c,d)}{c_x^6},\]
and if we subtract this from \Go{\Here-e-2-95-16}{(16)} and use relation \Go{\Here-e-2-95-15}{(15)} for $b=c$, we get:
\Weq{}{17}{\chi(x,a,b) - \chi(x) = f(x)\,\Psi(x),}
where $\Psi(x)$ is a function that in any case can have no denominator other than a product of powers of $a_x$ and $c_x$. But since $f(x)$ is divisible by neither $a_x$ nor $c_x$, $\Psi(x)$ must be an integral function, and \Go{\Here-e-2-95-16}{(16)} gives, if we denote by $\Theta(x)$ a new form in $x$ (of degree 16):
\Weq{}{18}{\frac{D(x,a) - f(x)\,\Theta(x)}{a_x^6} = \chi(x).}

\NFolio{2}{357}This equation shows that the curve of the $14^{\text{th}}$ degree
\Weq{}{19}{\chi(x) = 0,}
which is entirely independent of the $a$, passes through the points of contact of the double tangents, but through no other point of the curve $f(x)$.

The function $\chi(x)$ depends rationally on the coefficients of the equation $f(x)$. There are infinitely many different such curves, and among them we also find covariants of $f(x)$. As Hesse has shown, these can be expressed in a simple way by determinants.

We draw the following conclusion from this:

2. \emph{A curve of the fourth order without a singular point has 28 double tangents.}

There is still one objection to meet before we can draw this conclusion. It might happen that the curve $\chi$ is tangent to the curve $f$, or that the curve $f$ passes through singular points of the curve $\chi$. The number of points of intersection, and possibly also the number of double tangents, would then be smaller, so our argument really shows only that a curve of the fourth order can have no more than 28 double tangents. The considerations that follow, however, will settle this objection by themselves, as we shall meet forms of the equation of the curve in which the existence of 28 distinct double tangents is evident.

\WSec{2}{96}{Steiner's complexes.}{Steiner’s complexes.}
If $x_1 = 0$ is the equation of any double tangent to the curve of order four $f = 0$—we shall call it simply the double tangent $x_1$—then, when we set $x_1 = 0$, $f$ must become a square. It follows that $f$ must have the form
\Weq{e-2-96-1}{1}{f = x_1 V - u^2,}
where $V$ is a cubic form and $u$ a quadratic form. But the function $f$ can be put in the form \Go{\Here-e-2-96-1}{(1)} in a threefold infinity of ways. For if $p$ is an arbitrary
\NFolio{2}{358}linear function containing three arbitrary constants, then \Go{\Here-e-2-96-1}{(1)} gives
\[f = x_1 (V + 2pu + x_1p^2) - (u + px_1)^2,\]
which again has the form \Go{\Here-e-2-96-1}{(1)}.

Now if $y_1 = 0$ is the equation of a second double tangent distinct from $x_1$, we can choose the constants in $p$ (still in infinitely many different ways) so that the conic $u + px_1 = 0$ passes through the two points of contact of $y_1$, and we may therefore assume that the function $u$ in \Go{\Here-e-2-96-1}{(1)} has already been chosen this way. Then the cubic form $V$ must also vanish at the same points.

But there is more: since the line $y_1 = 0$ is to be a double tangent, if we take $x_1, y_1$ and any third linear function $z$ independent of them as variables, we must have
\[f'(x_1) = 0, \quad f'(z) = 0\]
at the points of contact, and from \Go{\Here-e-2-96-1}{(1)} it follows that
\[V'(x_1) = 0, \quad V'(z) = 0;\]
that is, the line $y_1 = 0$ is tangent to the curve of order three $V = 0$ at its points of contact with $f$, and this is possible only if $V$ splits and has the function $y_1$ as a divisor. We thus get a new form for the function $f$:
\Weq{e-2-96-2}{2}{f = x_1 y_1 v - u^2,}
where $u, v$ are functions of degree two.

If $x_1, y_1$ are arbitrary linear forms and $u, v$ arbitrary quadratic forms in three variables, then the function $f$ defined by \Go{\Here-e-2-96-2}{(2)}, when set equal to zero, represents a curve of order four with $x_1$ and $y_1$ as two of its double tangents.

Conversely, if $x_1$ and $y_1$ are any two double tangents to a curve of order four $f = 0$, then $f$ can be put in the form \Go{\Here-e-2-96-2}{(2)}.

If we think of the coefficients of $x_1$ and $y_1$ as variable and let these quantities vary so that $x_1$ and $y_1$ meet on the curve $f$, a double point will appear.

The double tangents degenerate into two tangents issuing from the double point.

\NFolio{2}{359}If the double tangents merge into one line, two double points appear. On the other hand, the two points of contact of a double tangent can quite well coincide without giving rise to singular points, so that the double tangent becomes a tangent with four-point contact. This happens when the line $x_1$ is tangent to the conic $u$.

The form \Go{\Here-e-2-96-2}{(2)}, too, can still be obtained in infinitely many ways while keeping $x_1, y_1$ fixed.

To see this, assume that
\[f = x_1 y_1 v - u^2 = x_1 y_1 v_1 - u_1^2.\]
We then have the identity
\Weq{e-2-96-3}{3}{x_1 y_1 (v - v_1) = (u - u_1)(u + u_1).}

Now if $u - u_1$ were divisible by $x_1$ and $u + u_1$ by $y_1$, then $u$ too would vanish at the point of intersection of $x_1$ and $y_1$, and consequently so would $f$. This point of intersection would lie on the curve $f$, which is impossible as long as the curve has no singular points. So one of the two factors $u - u_1$, $u + u_1$ in \Go{\Here-e-2-96-3}{(3)} must be divisible by $x_1 y_1$. Since the sign of $u_1$ is not yet fixed, we may assume that $u - u_1$ is divisible by $x_1 y_1$ and hence is identical with it up to a constant factor. If $\lambda$ is such a factor, we then have
\[u_1 = u + \lambda x_1 y_1,\]
and the function $f$ takes the form
\Weq{e-2-96-4}{4}{f = x_1 y_1 (v + 2\lambda u + \lambda^2 x_1 y_1) - (u + \lambda x_1 y_1)^2.}

Conversely, for any $\lambda$ the formulas \Go{\Here-e-2-96-2}{(2)} and \Go{\Here-e-2-96-4}{(4)} are identical.

If we can now choose $\lambda$ so that the quadratic function $v + 2\lambda u + \lambda^2 x_1 y_1$ splits into two linear factors, then, on setting $u + \lambda x_1 y_1 = u_1$, we get from \Go{\Here-e-2-96-4}{(4)} the form
\Weq{e-2-96-5}{5}{f = x_1 y_1 x_2 y_2 - u_1^2,}
for $f$. This form shows that $x_2, y_2$ \emph{are two further double tangents} and that the eight points of contact of the double tangents $x_1, y_1, x_2, y_2$ lie on a conic $u_1 = 0$.

\NFolio{2}{360}Now the necessary and sufficient condition for a ternary quadratic form to split into two linear factors is that the determinant of the quadratic form vanish (Vol. I, \Go{\Here-s-1-56}{\S~56}).

If we express the forms $u, v$ in terms of $x_1, y_1$ and any third variable $y$, and denote the coefficients in $v$ and $u$ by $a_{ik}, b_{ik}$, so that $2a_{23}, 2b_{23}$ are the coefficients of $x_1 y_1$, then the condition that $v + 2\lambda u + \lambda^2 x_1 y_1$ split takes the form
\Weq{e-2-96-6}{6}{\begin{vmatrix} a_{11}+2\lambda b_{11}, & a_{12}+2\lambda b_{12}, & a_{13}+2\lambda b_{13} \\ a_{21}+2\lambda b_{21}, & a_{22}+2\lambda b_{22}, & a_{23}+2\lambda b_{23}+\tfrac{1}{2}\lambda^2 \\ a_{31}+2\lambda b_{31}, & a_{32}+2\lambda b_{32}+\tfrac{1}{2}\lambda^2, & a_{33}+2\lambda b_{33} \end{vmatrix} = 0,}
and this is an equation of the $5^{\text{th}}$ degree in $\lambda$, so it gives us five decompositions:
\[x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6.\]

As \Go{\Here-e-2-96-6}{(6)} shows, we can choose the coefficients in $f$ so that all the functions $x_i y_i$ determined in this way are distinct from one another, and it follows, as shown above, that they remain distinct as long as the curve $f$ has no singular points. We therefore have the following theorem:

1. \emph{For each pair of double tangents $x_1 y_1$ there are five further pairs $x_i y_i$ such that the eight points of contact of $x_1 y_1 x_i y_i$ lie on a conic.}

We shall call the six pairs of double tangents determined in this way,
\[x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\]
a \Example{147}\emph{Steiner complex}\footnote{Until now the term \emph{Steiner group} has generally been used for this. But since the word ``group'' has another quite definite meaning in algebra, we prefer to avoid that expression here.}.

If we take the pairs $x_1 y_1, x_2 y_2, x_3 y_3$ of such a complex and set
\[f = x_1 y_1 x_2 y_2 - u_1^2 = x_1 y_1 x_3 y_3 - u_2^2,\]
\NFolio{2}{361}we get the identity
\[x_1 y_1 (x_2 y_2 - x_3 y_3) = (u_1 - u_2)(u_1 + u_2)\]
and from it, as above,
\[\begin{aligned}
u_1 - u_2 &= h x_1 y_1\\
u_1 + u_2 &= \frac{x_2 y_2 - x_3 y_3}{h},
\end{aligned}\]
where $h$ is a constant, so that
\[2u_1 = h x_1 y_1 + \frac{x_2 y_2 - x_3 y_3}{h},\]
which gives
\Weq{e-2-96-7}{7}{4f = 4 x_1 y_1 x_2 y_2 - \left(h x_1 y_1 + \frac{x_2 y_2 - x_3 y_3}{h}\right)^2.}

We can write this form of the equation more elegantly if we replace
\[h x_1,\quad \frac{x_2}{h},\quad \frac{x_3}{h}\]
by
\[x_1,\quad x_2,\quad x_3.\]
Then the new $x_1, x_2, x_3$, when set equal to zero, give the same lines as the original ones, since after all they differ only by a constant factor, and from \Go{\Here-e-2-96-7}{(7)} we get
\Weq{e-2-96-8}{8}{\begin{aligned}
-4f &= (x_1 y_1 + x_2 y_2 - x_3 y_3)^2 - 4 x_1 y_1 x_2 y_2\\
&= x_1^2 y_1^2 + x_2^2 y_2^2 + x_3^2 y_3^2\\
&\quad - 2 x_2 y_2 x_3 y_3 - 2 x_1 y_1 x_2 y_2 - 2 x_1 y_1 x_3 y_3.
\end{aligned}}
The equation $f = 0$ can also be written in the elegant irrational form
\[x_1 y_1 + x_2 y_2 - x_3 y_3 = -2\sqrt{x_1 y_1 x_2 y_2}\]
or
\Weq{e-2-96-9}{9}{\sqrt{x_1 y_1} + \sqrt{x_2 y_2} + \sqrt{x_3 y_3} = 0.}
From \Go{\Here-e-2-96-9}{(9)} we can in turn recover the form \Go{\Here-e-2-96-8}{(8)}. But since \Go{\Here-e-2-96-9}{(9)} is entirely symmetric, we can interchange the three pairs and get, for example,
\[4 x_2 y_2 x_3 y_3 = (-x_1 y_1 + x_2 y_2 + x_3 y_3)^2,\]
which shows that the points of contact of $x_2 y_2 x_3 y_3$ also lie on a conic, and that the complex we get from $x_2 y_2$ contains not only the pair $x_1 y_1$ but
\NFolio{2}{362}also the pair $x_3 y_3$, and consequently all the pairs $x_i y_i$, so that this complex is no different at all from the one derived from $x_1 y_1$. We thus have the theorem:

2. \emph{The pairs of a Steiner complex have the property that the eight points of contact of any two of these pairs lie on a conic, and that we always get the same complex whichever of the six pairs we start from.}

It follows that three double tangents of a Steiner complex, such as $x_1, y_1, x_2$, two of which form a pair of the complex, have their six points of contact on a conic. On the other hand, there are also systems of three double tangents (triples) whose six points of contact do not lie on a conic.

In the terminology introduced by Frobenius, three double tangents such as $x_1, y_1, x_2$, whose points of contact lie on a conic, form a \Example{153}\emph{syzygetic triple}. Three double tangents whose six points of contact do not lie on a conic form an \emph{azygetic triple}. Accordingly, we shall say that four double tangents whose eight points of contact lie on a conic form a \emph{syzygetic quadruple}, and call any system of double tangents, any three of which are azygetic, an \emph{azygetic system}.

We now have the following important theorem:

3. \emph{Three double tangents occurring in a Steiner complex such that no two of them form a pair}, like $x_1, x_2, x_3$, \emph{are always azygetic}.

The proof of this theorem follows easily from the form \Go{\Here-e-2-96-9}{(9)} of the equation. We see from it first that the three lines $x_1, x_2, x_3$ do not meet in a single point, for such a point of intersection would lie on the curve $f$ and would therefore be a singular point. We can thus introduce $x_1, x_2, x_3$ as coordinates and accordingly
\NFolio{2}{363}set
\[\begin{gathered}
y_1 = \alpha_1 x_1 + \alpha_2 x_2 + \alpha_3 x_3\\
y_2 = \beta_1 x_1 + \beta_2 x_2 + \beta_3 x_3\\
y_3 = \gamma_1 x_1 + \gamma_2 x_2 + \gamma_3 x_3.
\end{gathered}\]
None of the three constants $\alpha_1, \beta_2, \gamma_3$ in these equations can vanish. For if, for example, $\alpha_1 = 0$, then by \Go{\Here-e-2-96-9}{(9)} the lines $x_2, x_3, y_1$ meet on the curve $f$, and this point of intersection would have to be a singular point.

Now from equation \Go{\Here-e-2-96-9}{(9)} the coordinates of the points of contact of $x_1, x_2, x_3$ are given by the following three pairs of equations, each of which gives two points of contact:
\[\begin{gathered}
x_1 = 0,\quad x_2(\beta_2 x_2 + \beta_3 x_3) - x_3(\gamma_2 x_2 + \gamma_3 x_3) = 0\\
x_2 = 0,\quad x_3(\gamma_3 x_3 + \gamma_1 x_1) - x_1(\alpha_3 x_3 + \alpha_1 x_1) = 0\\
x_3 = 0,\quad x_1(\alpha_1 x_1 + \alpha_2 x_2) - x_2(\beta_1 x_1 + \beta_2 x_2) = 0.
\end{gathered}\]

If these six points are to lie on a conic $\varphi = 0$, then, apart from a constant factor $h$, $\varphi$ must reduce for $x_1 = 0$ to the left-hand side of the second equation of the first pair, $x_2(\beta_2 x_2 + \beta_3 x_3) - x_3(\gamma_2 x_2 + \gamma_3 x_3)$. So if we denote by $a_1, a_2, a_3$ the coefficients of $x_1^2, x_2^2, x_3^2$ in $\varphi$, we must have
\Weq{e-2-96-10}{10}{\begin{gathered}
a_2 = h_1 \beta_2,\quad a_3 = -h_1 \gamma_3\\
a_3 = h_2 \gamma_3,\quad a_1 = -h_2 \alpha_1\\
a_1 = h_3 \alpha_1,\quad a_2 = -h_3 \beta_2,
\end{gathered}}
where $h_1, h_2, h_3$ are three constants.

But it follows from \Go{\Here-e-2-96-10}{(10)} that
\[h_2 = -h_3,\quad h_3 = -h_1,\quad h_1 = -h_2,\]
and this would be possible only if $h_1 = h_2 = h_3 = 0$.

But this is the case only if $a_1, a_2, a_3$ vanish, that is, if the conic $\varphi$ passes through the points of intersection of the three lines $x_1, x_2, x_3$. Yet it is to pass through the points of contact of these three double tangents, which are certainly distinct from their three points of intersection. So we have shown our assumption to be impossible and proved theorem 3.

\WSec{2}{97}{Complex pairs and complex triples.}{Complex pairs and complex triples.}
The theorems of the preceding section give us an excellent means of investigating and setting out the many geometric and algebraic relations among the double tangents.
\NFolio{2}{364}Here we restrict ourselves to what we need to reach our main goal, namely to determine the Galois group of the problem.

We start with an arbitrarily chosen Steiner complex:
\Weq{e-2-97-1}{1}{x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6.}

The form of the equation in \Go{\Here-e-2-96-5}{\S~96, (5)}, then shows that the complex determined by the pair $x_1 x_2$ must contain the pair $y_1 y_2$, and the complex determined by $x_1 y_2$ must contain the pair $x_2 y_1$.

So alongside \Go{\Here-e-2-97-1}{(1)} we consider the two further complexes:
\Weq{e-2-97-2}{2}{x_1 x_2,\quad y_1 y_2,\quad \ldots}
\Weq{e-2-97-3}{3}{\Tight x_1 y_2,\quad x_2 y_1,\quad \ldots.}

Each of the two complexes \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)} contains eight more double tangents besides those already known, and all of these must be different from the $x_i, y_i$, for if, for example, $x_3$ occurred in \Go{\Here-e-2-97-2}{(2)}, then $x_1 x_2 x_3$ would be syzygetic, contrary to theorem 3 (\Go{\Here-s-2-96}{\S~96}). Nor can the two complexes \Go{\Here-e-2-97-2}{(2)} and \Go{\Here-e-2-97-3}{(3)} have any double tangent in common apart from $x_1, x_2, y_1, y_2$. For if, say, $z$ occurred in both, then by \Go{\Here-e-2-97-2}{(2)} $x_1 x_2 z$ would be syzygetic, and by \Go{\Here-e-2-97-3}{(3)} azygetic, a contradiction. It follows:

4. \emph{Taken together, the three complexes \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)} contain all 28 double tangents.}

It follows that any double tangent that forms a syzygetic triple with any pair $x_1 y_1$ must occur in the complex $x_1 y_1$, so that every syzygetic triple is completed to a syzygetic quadruple by a definite further double tangent, and consequently a conic that passes through the points of contact of three double tangents meets the curve $f$ at the points of contact of a fourth double tangent.

Two pairs of a complex always form a syzygetic quadruple, and however we divide such a quadruple into two pairs, both pairs always belong to the same complex.

Since we can form $14\cdot 27$ pairs from 28 things, since each pair of double tangents determines a complex, and since each
\NFolio{2}{365}complex contains six pairs, the total number of complexes is $14\cdot 27 : 6 = 63$.

5. \emph{There are 63 Steiner complexes.}

If, instead of $x_1 y_1, x_2 y_2$, we pick any other pair of pairs from complex \Go{\Here-e-2-97-1}{(1)}, we can form two new complexes in each case on the pattern of \Go{\Here-e-2-97-2}{(2)} and \Go{\Here-e-2-97-3}{(3)}. Since there are 15 such pairs of pairs, we get 30 new complexes of type \Go{\Here-e-2-97-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}, all derived in the same way from complex \Go{\Here-e-2-97-1}{(1)} and all distinct from one another.

If we now take any one of the double tangents newly appearing in \Go{\Here-e-2-97-2}{(2)} and \Go{\Here-e-2-97-3}{(3)}, say $z_1$, we get two new complexes by starting from the two pairs $x_1 z_1, y_1 z_1$, and since we can choose $z_1$ in 16 different ways, this gives 32 new complexes, which exhausts the total number of complexes. But we must look more closely at how the double tangents are distributed among the complexes $x_1 z_1, y_1 z_1$.

Without loss of generality, since we can interchange $x_1$ and $y_1$ if need be, we may assume that $z_1$ occurs in complex \Go{\Here-e-2-97-2}{(2)}, and in that complex in the pair $z_1 z_2$.

We then get the two complexes:
\Weq{}{4}{x_1 z_1,\quad x_2 z_2,\quad \ldots}
\Weq{e-2-97-5}{5}{\Tight y_1 z_1,\quad y_2 z_2,\quad \ldots.}

We now consider the three complexes
\Weq{e-2-97-4-2}{4}{x_1 z_1,\quad x_2 z_2,\quad \ldots}
\Weq{e-2-97-2-2}{2}{\Tight x_1 x_2,\quad z_1 z_2,\quad \ldots}
\Weq{e-2-97-4a}{4a}{\Tight x_1 z_2,\quad x_2 z_1,\quad \ldots,}
which, by theorem 4, must contain all the double tangents and hence also $x_3, y_3$. But neither of these occurs in \Go{\Here-e-2-97-2-2}{(2)}, nor can both occur in \Go{\Here-e-2-97-4-2}{(4)} or both in \Go{\Here-e-2-97-4a}{(4a)}, for then $x_1, x_3, y_3$ would have to be azygetic, whereas they are in fact syzygetic [by \Go{\Here-e-2-97-1}{(1)}]. Since we may, if necessary, interchange $x_3$ and $y_3$ in the notation, we may assume that $x_3$ occurs in \Go{\Here-e-2-97-4-2}{(4)}, in a pair $x_3 z_3$.

Then, since $z_1 z_2 z_3$ are azygetic, $z_3$ cannot occur in complex \Go{\Here-e-2-97-2-2}{(2)} and must therefore be in \Go{\Here-e-2-97-3}{(3)}.

\NFolio{2}{366}Now we have the two complexes
\Weq{e-2-97-4-3}{4}{x_2 z_2,\ x_3 z_3,\ \dots}
\Weq{}{4\text{b}}{\Tight x_2 x_3,\ z_2 z_3,\ \dots{},}
and since $x_2 x_3 y_2 y_3$ form a syzygetic quadruple, the group (4 b) also contains the pair $y_2 y_3$, so that $y_2 y_3 z_2 z_3$ form a syzygetic quadruple as well. It follows in turn that $y_2 z_2$ and $y_3 z_3$ belong to the same complex. Since we can argue in the same way for the pairs $x_4 y_4, x_5 y_5, x_6 y_6$ as for $x_3 y_3$, we can now form complexes \Go{\Here-e-2-97-4-3}{(4)}, \Go{\Here-e-2-97-5}{(5)} in full, and they take the form:
\Weq{e-2-97-4-4}{4}{x_1 z_1,\ x_2 z_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6}
\Weq{e-2-97-5-2}{5}{\Tight y_1 z_1,\ y_2 z_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6.}

Here $z_1 z_2$ form a pair of complex \Go{\Here-e-2-97-2-2}{(2)}, and $z_3, z_4, z_5, z_6$, which form an azygetic system, all occur in complex \Go{\Here-e-2-97-3}{(3)}, in which no two of them are paired.

Since, as we have just shown, we can derive all the complexes there are from the arbitrarily chosen complex \Go{\Here-e-2-97-1}{(1)} on the pattern of \Go{\Here-e-2-97-2-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}, \Go{\Here-e-2-97-4-4}{(4)}, \Go{\Here-e-2-97-5-2}{(5)}, we have the theorem:

6. \emph{Any two complexes have in common either a syzygetic quadruple or an azygetic system of six double tangents.}

We shall call two complexes that have a syzygetic quadruple in common a \emph{syzygetic complex pair}. For every such pair there is a third complex containing the same quadruple. We call three such complexes a \emph{syzygetic complex triple} [e.g. \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-2-2}{(2)}, \Go{\Here-e-2-97-3}{(3)}].

Likewise, we call two complexes of the second kind, that is, those that have six azygetic elements in common, an \emph{azygetic complex pair}.

Every azygetic complex pair is likewise completed to a triple by a definite complex that forms an azygetic pair with each of the two complexes [as in \Go{\Here-e-2-97-1}{(1)}, \Go{\Here-e-2-97-4-4}{(4)}, \Go{\Here-e-2-97-5-2}{(5)}]. We call such a triple an \emph{azygetic complex triple}.

All 28 double tangents occur in a syzygetic triple, only 18 in an azygetic one.

\NextFolio{2}{367}\WSec{2}{98}{\Example{9}Aronhold's systems of seven.}{Aronhold’s systems of seven.}
Of particular importance are the azygetic systems of seven double tangents, which were first studied by Aronhold and are therefore called \emph{Aronhold seven-systems}. We also call them \emph{complete seven-systems} or, for short, \emph{complete systems}.

The arrangements in the preceding section show that such systems exist. For if
\Weq{e-2-98-1}{1}{\begin{aligned}
&x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6\\
&x_1 z_1,\ x_2 z_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6
\end{aligned}}
is an azygetic complex pair, then
\[x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ y_6,\ z_6\]
is a complete seven-system (because none of the $x$ occurs in the complex $y_6 z_6$). We shall see that there are no azygetic systems of more than seven elements. First we have the following theorem:

7. \emph{Any six elements of a complete system occur in one and only one complex.}

We first prove the second part of the assertion, that is, we prove that if
\Weq{}{2}{x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7}
is a complete system, then $x_1, x_2, x_3, x_4, x_5, x_6$ cannot occur in two different complexes. Suppose that they can. The two complexes must then form an azygetic pair like \Go{\Here-e-2-98-1}{(1)}. In the syzygetic triple
\[\begin{aligned}
&y_1 z_1,\ y_2 z_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6\\
&y_1 y_2,\ z_1 z_2,\ x_1 x_2\\
&y_1 z_2,\ y_2 z_1
\end{aligned}\]
the double tangents $x_3, x_4, x_5, x_6, x_7$ must occur, and since they occur in neither the first nor the second of these complexes, they must occur in the third. But since only four pairs are left in this complex, at least
\NFolio{2}{368}two of $x_3, \dots x_7$ must form a pair in it. This is impossible, for then this pair would form a syzygetic triple with one of the other $x$.

To show that the double tangents $x_1, x_2, x_3, x_4, x_5, x_6$ always occur in a complex, we pick out any two of them, $x_1 x_2$, and choose another pair $y_1 y_2$ that occurs in the complex $x_1 x_2$, which can be done in five ways. From this we form the syzygetic complex triple
\Weq{}{2}{\begin{aligned}
\alpha)\ & x_1 x_2,\ y_1 y_2\\
\beta)\ & x_1 y_1,\ x_2 y_2\\
\gamma)\ & x_1 y_2,\ x_2 y_1,
\end{aligned}}
which represents five different such triples. Now $x_3, x_4, x_5, x_6, x_7$ must occur in $\beta$) and $\gamma$), with no two of them paired. We first show that these five $x$ cannot split between the two complexes $\beta$), $\gamma$) as two and three, but only as one and four. Suppose, indeed, that the complexes $\beta$), $\gamma$) are made up as follows:
\Weq{}{2}{\begin{aligned}
\beta)\ & x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ \cdot\\
\gamma)\ & x_1 y_2,\ x_2 y_1,\ x_6 y_6,\ x_7 y_7,\ \cdot\quad\cdot.
\end{aligned}}
Then we can also consider the complex
\Weq{e-2-98-2-4}{2}{\delta)\quad x_6 x_7,\ y_6 y_7\ \cdots{},}
which together with $\beta$) forms a syzygetic pair, since neither $x_1$ nor $y_1$ occurs in $\delta$), so the pair cannot be azygetic. Thus $\beta$) and $\delta$) must have a syzygetic quadruple in common, and since at least one $x$ distinct from $x_6, x_7$ occurs in any two pairs of $\beta$), this $x$ must also occur in $\delta$), which is impossible because no $x$ is syzygetic with $x_6, x_7$. So the only possible arrangement for $\beta$), $\gamma$) is one like the following:
\Weq{e-2-98-3}{3}{\begin{aligned}
\beta)\ & x_1 y_1,\ x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6\\
\gamma)\ & x_1 y_2,\ x_2 y_1,\ x_7 y_7,\ \cdot\quad\cdot\quad\cdot.
\end{aligned}}

It is no restriction to make just this assumption rather than put the six $x$ in $\gamma$), since we can interchange $y_1$ and $y_2$ if necessary.

Now if we keep $x_1 x_2$ fixed and replace $y_1 y_2$ by the other pairs of \Go{\Here-e-2-98-2-4}{(2)} $\alpha$), we get
\NFolio{2}{369}five arrangements of complexes of type \Go{\Here-e-2-98-3}{(3)}. But two such arrangements can differ only in that, in place of $x_7$, there is a different one of the elements $x_3, x_4, x_5, x_6, x_7$ each time, and in fact all these possibilities must occur, for otherwise we would get two different complexes containing the same six elements of the complete system of the $x$, which is impossible, as we have proved. Hence we may take $x_1, x_2, x_3, x_4, x_5, x_6$, which occur in complex \Go{\Here-e-2-98-3}{(3)} $\beta$), to be \emph{any} six elements of the complete system, as we set out to prove.

\WSec{2}{99}{The Hesse-Cayley algorithm for denoting the double tangents.}{The Hesse-Cayley algorithm for denoting the double tangents.}
Theorem 7 of the preceding section leads to a notation for the double tangents that lets us set out all these relations very clearly. It was developed by Cayley (following Hesse).

We take as our starting point a complete seven-system
\[x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7,\]
whose elements we denote simply by the digits 1, 2, 3, 4, 5, 6, 7. We set aside any double tangent of this system, say $x_1$, and form the complex that contains the other six:
\Weq{e-2-99-1}{1}{x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\ x_7 y_7.}

The double tangent $y_2$ is then completely determined by the chosen $x_1$ and by $x_2$, so we can denote it by $[1\,2]$. We likewise denote $y_3$ by $[1\,3]$, and so on. The double tangents $[1\,2], [1\,3], \dots, [1\,7]$ are thus completely determined and distinct from one another. This rule also tells us what we are to understand in general by $[\mu\,\nu]$ when $\mu, \nu$ are two different digits from 1 to 7.

First we must show that $[\mu\,\nu] = [\nu\,\mu]$. It is enough to show that $[1\,2] = [2\,1]$. For this we need only form the complex that contains $x_1, x_3, x_4, x_5, x_6, x_7$
\NFolio{2}{370}and that forms an azygetic pair with \Go{\Here-e-2-99-1}{(1)}. It must therefore have the form
\Weq{e-2-99-2}{2}{x_1 y_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6,\ x_7 z_7,}
so $y_2$ is also to be denoted by $[2\,1]$, as was to be proved.

The $z$ in \Go{\Here-e-2-99-2}{(2)} are distinct from the $y$ in \Go{\Here-e-2-99-1}{(1)}, and since, for example, $z_3 = [2\,3]$, it follows that in general two $[\mu\,\nu]$ that do not agree in both digits $\mu, \nu$ are distinct. As we can form twenty-one pairs from seven digits, we get all the double tangents in this way, and each only once.

This representation also shows that no azygetic systems of more than seven double tangents exist. For if we add any further double tangent to the seven $x$, then, since the digits 1 to 7 are on an equal footing, we can take it to be, say, $y_2 = [1\,2]$, and $y_2 x_1 x_2$ is a syzygetic triple.

It is convenient to introduce an eighth digit 8 and to denote the elements of the original seven-system not by single digits but by the pairs
\[[1\,8],\ [2\,8],\ [3\,8],\ [4\,8],\ [5\,8],\ [6\,8],\ [7\,8],\]
with the understanding that $[1\,8] = [8\,1]$, and so on. Then all 28 double tangents are denoted in the same way by the pairs $[\mu\,\nu]$, where $\mu$ and $\nu$ are two distinct digits from 1 to 8.

A visual notation makes it much easier to see the arrangement at a glance\footnote{Following Cayley; cf. Salmon, ``Higher plane curves''.}. We indicate a double tangent $[\mu\,\nu]$ by a single stroke $\mid$ and imagine the two digits $\mu, \nu$ placed at its ends. Two strokes without a point in common, $\mid\mid$, thus stand for two double tangents with no digit in common in their notation $[\mu\,\nu]$, and two strokes issuing from a point, $\vee$, for two double tangents with a common digit in their symbols $[\mu\,\nu]$. From this the more complicated symbols we use later are self-explanatory. For a triple of double tangents, for example, we have the following five symbols: $\mid\mid\mid$, $\sqcap$, $\triangle$, $\weberthreeup$, $\vee\mid$.

\NFolio{2}{371}We shall now look first at how the azygetic and syzygetic triples differ in this notation.

We must bear in mind that under the definition given so far, the digit 8 has a special position, whereas the digits 1 to 7 occur on exactly the same footing and can be permuted arbitrarily.

We also complete the two complexes \Go{\Here-e-2-99-1}{(1)}, \Go{\Here-e-2-99-2}{(2)} to an azygetic complex triple, namely
\Weq{e-2-99-3}{3}{\begin{aligned}
&x_2 y_2,\ x_3 y_3,\ x_4 y_4,\ x_5 y_5,\ x_6 y_6,\ x_7 y_7,\\
&x_1 y_2,\ x_3 z_3,\ x_4 z_4,\ x_5 z_5,\ x_6 z_6,\ x_7 z_7,\\
&x_1 x_2,\ y_3 z_3,\ y_4 z_4,\ y_5 z_5,\ y_6 z_6,\ y_7 z_7,
\end{aligned}}
and then go through the symbols for triples of double tangents one by one.

We begin with the symbol $\weberthreeup$, for which we have to consider three types because of the exceptional position of the digit 8:
\Weq{}{4}{\begin{aligned}
&[1\,8]\,[2\,8]\,[3\,8] = x_1 x_2 x_3\\
&[1\,5]\,[1\,6]\,[1\,7] = y_5 y_6 y_7\\
&[1\,6]\,[1\,7]\,[1\,8] = y_6 y_7 x_1.
\end{aligned}}
A glance at the three complexes \Go{\Here-e-2-99-3}{(3)} shows (by theorem 3, \Go{\Here-s-2-96}{\S~96}) that all these triples are azygetic.

Second, we consider the symbol $\vee\mid$, for which we must take four types into account:
\Weq{}{5}{\begin{aligned}
&[8\,3]\,[8\,4]\,[1\,2] = x_3 x_4 y_2\\
&[8\,4]\,[1\,4]\,[2\,3] = x_4 y_4 z_3\\
&[1\,2]\,[1\,3]\,[4\,8] = y_2 y_3 x_4\\
&[1\,4]\,[1\,5]\,[2\,3] = y_4 y_5 z_3.
\end{aligned}}
These triples, too, are azygetic.

For the symbol $\triangle$ we have to consider:
\Weq{}{6}{\begin{aligned}
&[1\,8]\,[2\,8]\,[1\,2] = x_1 x_2 y_2\\
&[1\,2]\,[1\,3]\,[2\,3] = y_2 y_3 z_3.
\end{aligned}}
These prove to be azygetic as well, since $y_2$ does not occur in the complex in \Go{\Here-e-2-99-3}{(3)} that contains the pairs $x_1 x_2$, $y_3 z_3$.

For the symbol $\mid\mid\mid$ there are two types:
\Weq{e-2-99-7}{7}{\begin{aligned}
&[1\,3]\,[2\,4]\,[5\,8] = y_3 z_4 x_5\\
&[1\,3]\,[2\,4]\,[5\,6] = y_3 z_4 [5\,6].
\end{aligned}}

\NFolio{2}{372}If we consider the syzygetic complex triple
\Weq{e-2-99-8}{8}{\begin{aligned}
&y_3 z_4,\ y_4 z_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_3 y_4,\ z_3 z_4,\ x_3 x_4\ \cdot\ \cdot\\
&y_3 z_3,\ y_4 z_4,\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}}
in which all the double tangents must occur, we find neither $[5\,8]$ nor $[5\,6]$ in the last two complexes of \Go{\Here-e-2-99-8}{(8)}, since
\Weq{}{9}{\begin{aligned}
&y_3 z_3 [5\,8] = [1\,3]\,[2\,3]\,[5\,8],\quad y_3 y_4 [5\,8] = [1\,3]\,[1\,4]\,[5\,8]\\
&y_3 z_3 [5\,6] = [1\,3]\,[2\,3]\,[5\,6],\quad y_3 y_4 [5\,6] = [1\,3]\,[1\,4]\,[5\,6]
\end{aligned}}
have the symbol $\vee\mid$ and are therefore azygetic. Hence $[5\,8]$ and $[5\,6]$ occur in the first of the complexes \Go{\Here-e-2-99-8}{(8)}, and the two triples \Go{\Here-e-2-99-7}{(7)} are syzygetic.

Finally, we also have to consider the symbol $\sqcap$, which again gives three types:
\Weq{}{10}{\begin{aligned}
&[1\,2]\,[2\,3]\,[3\,4] = y_2 z_3 [3\,4]\\
&[1\,2]\,[2\,3]\,[3\,8] = y_2 z_3 x_3\\
&[1\,8]\,[8\,2]\,[2\,3] = x_1 x_2 z_3.
\end{aligned}}
These triples too are syzygetic, as we can see at once from complex triple \Go{\Here-e-2-99-3}{(3)} for the last two, and for the first from the syzygetic complex triple
\[\begin{aligned}
&y_2 z_3,\ x_1 x_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_2 x_1,\ z_3 x_3,\ \cdot\ \cdot\ \cdot\ \cdot\\
&y_2 x_3,\ z_3 x_1,\ \cdot\ \cdot\ \cdot\ \cdot,
\end{aligned}\]
the last two complexes of which do not contain $[3\,4]$, since $y_2 x_1 [3\,4]$ and $y_2 x_3 [3\,4]$ both have the symbol $\vee\mid$.

But here the exceptional position of the digit 8 has vanished altogether, and we arrive at the result:

\emph{Among triples of double tangents, those with the symbols}
\[\mid\mid\mid,\ \sqcap\]
\emph{are syzygetic, and those with the symbols}
\[\weberthreeup,\ \triangle,\ \vee\mid\]
\emph{are azygetic.}

From this we can very easily find the symbols for all the syzygetic and azygetic quadruples:

\NFolio{2}{373}\emph{The quadruples of double tangents with the symbols}
\[\mid\mid\mid\mid,\ \square\]
\emph{are syzygetic, and those with the symbols}
\[\weberfourup,\ \triangle\mid,\ \weberthreeup\mid,\ \vee\vee\]
\emph{are azygetic.}

All other quadruples are neither syzygetic nor azygetic.

It is now easy to form the symbols for all the complete seven-systems.

Such a symbol must consist of seven strokes that can have no more than eight vertices and that form a figure from which neither of the two figures $\mid\mid\mid$, $\sqcap$ can be picked out. It follows first that this figure can consist of no more than two separate parts, since otherwise it would contain the figure $\mid\mid\mid$, and that no part can have more than one center from which several strokes issue, unless that part is the triangle $\triangle$, since otherwise $\sqcap$ would occur.

Now if the figure consists of one part, it must be a seven-rayed star $\webersevenstar$, and since any of the eight digits can be chosen as its center, there are eight possibilities, one of which is the choice we considered above:
\[[1\,8]\,[2\,8]\,[3\,8]\,[4\,8]\,[5\,8]\,[6\,8]\,[7\,8].\]

But if the figure consists of two parts, we can first rule out the possibility that one part consists of one or two strokes or is a three-rayed star; in these cases the other part would have to be a star with six, five, or four rays. But there are not enough of the eight digits left for that. The only remaining possibility is for one part to be a triangle and the other a four-rayed star, $\triangle\,\weberfourup$, and this choice is indeed always possible. A representative of such a system is
\[[1\,2]\,[1\,3]\,[2\,3]\,[4\,5]\,[4\,6]\,[4\,7]\,[4\,8].\]

We can choose the triangle in $8\cdot 7\cdot 6 : 2\cdot 3 = 56$ different ways, and for each triangle there are five possible choices of the four-rayed star, since we can take any of the remaining five points as its center. The number
\NFolio{2}{374}of these choices is therefore 280, and we arrive at the following result:

\emph{There are 288 Aronhold systems in all, each with a symbol of one of the two forms}
\[\webersevenstar;\ \triangle\,\weberfourup.\]

But we must not infer from these symbols that the seven-systems fall into two different kinds. The difference between the two figures lies only in the notation. Indeed, we can start with any complete seven-system at all when we derive the notation.

From this it is easy to find the notation for the Steiner complexes, which are to be formed according to one of the following two types:
\[[1\,2][3\,4],\ [1\,3][2\,4],\ [1\,4][2\,3],\ [5\,6][7\,8],\ [5\,7][6\,8],\ [5\,8][6\,7],\]
\[\Tight [1\,7][1\,8],\ [2\,7][2\,8],\ [3\,7][3\,8],\ [4\,7][4\,8],\ [5\,7][5\,8],\ [6\,7][6\,8].\]

\WSec{2}{100}{Rational determination of the curve from a complete system of seven.}{Rational determination of the curve from a complete system of seven.}
The great importance of the Aronhold systems for the problem of the double tangents comes out in the following two theorems:

I. \emph{If a complete seven-system is given for a curve of order four, all the other double tangents can be determined rationally from it.}

II. \emph{If seven arbitrary straight lines in a plane are given, then in general, that is, if certain rational functions of the coefficients in the equations of these lines do not vanish, we can determine by rational means the equation of a curve of order four without a singular point for which the seven given lines form an Aronhold system.}

To prove the first theorem, since the digits 1 to 7 are on an entirely equal footing, it would be enough to
\NFolio{2}{375}determine an eighth double tangent from a given complete system. But it is better to determine three at once. So let
\Weq{e-2-100-1}{1}{x_1,\ x_2,\ x_3,\ x_4,\ x_5,\ x_6,\ x_7}
be a complete seven-system that we take as known. We imagine forming the three Steiner complexes that each contain six of the double tangents \Go{\Here-e-2-100-1}{(1)}, excluding first $x_1$, then $x_2$, and finally $x_3$.

We denote the 15 double tangents that are new to these complexes by the letter $\xi$ and get the three complexes [by \Go{\Here-e-2-99-1}{\S~99, (1)}, \Go{\Here-e-2-99-2}{(2)}] in the form
\Weq{e-2-100-2}{2}{\begin{aligned}
x_2\xi_3 &,\ x_3\xi_2,\ x_4\xi_{41},\ x_5\xi_{51},\ x_6\xi_{61},\ x_7\xi_{71}\\
x_3\xi_1 &,\ x_1\xi_3,\ x_4\xi_{42},\ x_5\xi_{52},\ x_6\xi_{62},\ x_7\xi_{72}\\
x_1\xi_2 &,\ x_2\xi_1,\ x_4\xi_{43},\ x_5\xi_{53},\ x_6\xi_{63},\ x_7\xi_{73},
\end{aligned}}
and in the notation of \Go{\Here-s-2-99}{\S~99} we have
\[\xi_1 = [2\,3],\ \xi_2 = [3\,1],\ \xi_3 = [1\,2],\ \xi_{41} = [1\,4],\ \ldots.\]

From \Go{\Here-e-2-100-2}{(2)} we get another Steiner complex, which forms a syzygetic pair with each of the complexes in \Go{\Here-e-2-100-2}{(2)}:
\Weq{}{3}{x_1\xi_1,\ x_2\xi_2,\ x_3\xi_3,\ \ldots.}
This complex contains none of the double tangents $x_4, x_5, x_6, x_7$.

By taking the functions $\xi_1, \xi_2, \xi_3$ we seek to be multiplied by suitable constant factors, we can now put the equation of the curve of order four, by \Go{\Here-e-2-96-9}{\S~96, (9)}, in the form
\Weq{e-2-100-4}{4}{\sqrt{x_1\xi_1} + \sqrt{x_2\xi_2} + \sqrt{x_3\xi_3} = 0,}
and thus take the rational function $f$, which gives the equation of the curve when set equal to zero, in any of the three identical forms
\Weq{e-2-100-5}{5}{f = 4x_2\xi_2x_3\xi_3 - u_1^2 = 4x_3\xi_3x_1\xi_1 - u_2^2 = 4x_1\xi_1x_2\xi_2 - u_3^2,}
where we have set
\Weq{e-2-100-6}{6}{\begin{aligned}
u_1 &= -x_1\xi_1 + x_2\xi_2 + x_3\xi_3\\
u_2 &= x_1\xi_1 - x_2\xi_2 + x_3\xi_3\\
u_3 &= x_1\xi_1 + x_2\xi_2 - x_3\xi_3.
\end{aligned}}
Now [by \Go{\Here-e-2-100-2}{(2)}] $x_2\xi_3\, x_4\xi_{41}$ also form a syzygetic quadruple, and we can therefore, by choosing a
\NFolio{2}{376}constant factor for $\xi_{41}$, also write $f$ in the form
\Weq{e-2-100-7}{7}{f = 4x_2\xi_3\,x_4\xi_{41} - v^2,}
where $v$ is a quadratic form. From this and the first expression in \Go{\Here-e-2-100-5}{(5)} we get the identity
\[4x_2\xi_3(x_3\xi_2 - x_4\xi_{41}) = (u_1 - v)(u_1 + v),\]
from which we conclude that one of the two factors on the right must be divisible by $x_2\xi_3$ [\Go{\Here-e-2-96-3}{\S~96, (3)}]. If we take this factor to be $u_1 - v$, which we can do by choosing the sign of $v$, it follows that there must be a nonzero constant factor $\lambda_1$\Sic{2x271} such that
\[\begin{aligned}
u_1 - v &= 2\lambda_1 x_2\xi_3,\\
u_1 + v &= \frac{2(x_3\xi_2 - x_4\xi_{41})}{\lambda_1},
\end{aligned}\]
from which we get
\[u_1 = \lambda_1 x_2\xi_3 + \frac{x_3\xi_2 - x_4\xi_{41}}{\lambda_1}.\]
Replacing $u_1$ here with its expression in \Go{\Here-e-2-100-6}{(6)}, we get
\[x_4\xi_{41} = x_3\xi_2 - \lambda_1(-x_1\xi_1 + x_2\xi_2 + x_3\xi_3) + \lambda_1^2 x_2\xi_3.\]

First we get three such equations by permuting the indices 1, 2, 3 cyclically and putting three constants $\lambda_1, \lambda_2, \lambda_3$ in place of the unknown constant $\lambda_1$:
\Weq{e-2-100-8}{8}{\begin{aligned}
x_4\xi_{41} &= x_3\xi_2 - \lambda_1(-x_1\xi_1 + x_2\xi_2 + x_3\xi_3) + \lambda_1^2 x_2\xi_3\\
x_4\xi_{42} &= x_1\xi_3 - \lambda_2(x_1\xi_1 - x_2\xi_2 + x_3\xi_3) + \lambda_2^2 x_3\xi_1\\
x_4\xi_{43} &= x_2\xi_1 - \lambda_3(x_1\xi_1 + x_2\xi_2 - x_3\xi_3) + \lambda_3^2 x_1\xi_2.
\end{aligned}}

To determine the constants $\lambda_1, \lambda_2, \lambda_3$, we divide the last two of these equations by $\lambda_2$ and $\lambda_3$ and add them. This gives the identity
\Weq{e-2-100-9}{9}{\begin{aligned}
x_4\left(\frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3}\right) &=\\
x_1\left(-2\xi_1 + \lambda_3\xi_2 + \frac{\xi_3}{\lambda_2}\right) &+ \xi_1\left(\lambda_2 x_3 + \frac{x_2}{\lambda_3}\right).
\end{aligned}}

Now since $x_4, x_1, \xi_1$ are azygetic and therefore cannot pass through a single point, the line
\[\lambda_2 x_3 + \frac{x_2}{\lambda_3} = 0\]
\NFolio{2}{377}must pass through the intersection of $x_1$ and $x_4$, and hence $x_4$ is a linear combination of $x_1$ and $\lambda_2 x_3 + \dfrac{x_2}{\lambda_3}$. But we can express $x_4$ linearly in terms of $x_1, x_2, x_3$, say in the form
\Weq{e-2-100-10}{10}{x_4 = a_1 x_1 + a_2 x_2 + a_3 x_3.}
Here $a_1, a_2, a_3$ are to be taken as known, and none of these constants can vanish. Thus $\lambda_2\lambda_3 = a_3 : a_2$, and if we introduce a new constant $h_1$, we have
\Weq{e-2-100-11}{11}{\lambda_2 = h_1 a_3,\quad \frac{1}{\lambda_3} = h_1 a_2,}
and equation \Go{\Here-e-2-100-9}{(9)} gives the identity
\[h_1 x_4\left(\frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} - h_1\xi_1\right) = x_1\left(-h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\right).\]

From this we conclude, with $k_1$ a new constant, that
\[k_1 x_4 = -h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\]
and
\Weq{e-2-100-12}{12}{\frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} = h_1\xi_1 + \frac{k_1}{h_1} x_1.}

If we now permute the digits 1, 2, 3 cyclically, we get three such systems from \Go{\Here-e-2-100-8}{(8)}, beginning with:
\Weq{e-2-100-13}{13}{\begin{aligned}
k_1 x_4 &= -h_1(2+a_1h_1)\xi_1 + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}\\
k_2 x_4 &= \frac{\xi_1}{a_1} - h_2(2+a_2h_2)\xi_2 + \frac{\xi_3}{a_3}\\
k_3 x_4 &= \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} - h_3(2+a_3h_3)\xi_3.
\end{aligned}}

Since these three expressions for $x_4$ must be identical, it follows that
\[-\frac{h_1(2+a_1h_1)}{k_1} = \frac{1}{k_2 a_1} = \frac{1}{k_3 a_1},\]
so that $k_2 = k_3$ and likewise $k_2 = k_1$. Thus $k_1, k_2, k_3$ are equal, and we write $k$ for their common value. It then follows further that
\[a_1 h_1(2+a_1h_1) + 1 = (a_1h_1+1)^2 = 0,\]
so that $h_1 a_1 = -1$, and likewise
\[h_1 = \frac{-1}{a_1},\quad h_2 = \frac{-1}{a_2},\quad h_3 = \frac{-1}{a_3}.\]

\NFolio{2}{378}Accordingly, the formulas \Go{\Here-e-2-100-13}{(13)} all give
\[k\,x_4 = \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3},\]
or
\Weq{e-2-100-14}{14}{k\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3) = \frac{\xi_1}{a_1} + \frac{\xi_2}{a_2} + \frac{\xi_3}{a_3}.}

But from \Go{\Here-e-2-100-11}{(11)} we also get
\Weq{}{15}{\lambda_1 = -\frac{a_2}{a_3}, \quad \lambda_2 = -\frac{a_3}{a_1}, \quad \lambda_3 = -\frac{a_1}{a_2}.}

From \Go{\Here-e-2-100-12}{(12)} we then get the three further relations
\[\begin{aligned}
-\frac{\xi_{42}}{\lambda_2} - \frac{\xi_{43}}{\lambda_3} &= \frac{\xi_1}{a_1} + k\,a_1\,x_1 \\
-\frac{\xi_{43}}{\lambda_3} - \frac{\xi_{41}}{\lambda_1} &= \frac{\xi_2}{a_2} + k\,a_2\,x_2 \\
-\frac{\xi_{41}}{\lambda_1} - \frac{\xi_{42}}{\lambda_2} &= \frac{\xi_3}{a_3} + k\,a_3\,x_3.
\end{aligned}\]

Adding these and taking \Go{\Here-e-2-100-14}{(14)} into account gives
\[\frac{\xi_{41}}{\lambda_1} + \frac{\xi_{42}}{\lambda_2} + \frac{\xi_{43}}{\lambda_3} = -k\,(a_1\,x_1 + a_2\,x_2 + a_3\,x_3),\]
and consequently
\Weq{e-2-100-16}{16}{\begin{aligned}
\frac{\xi_{41}}{\lambda_1} &= \frac{\xi_1}{a_1} - k\,(a_2\,x_2 + a_3\,x_3) \\
\frac{\xi_{42}}{\lambda_2} &= \frac{\xi_2}{a_2} - k\,(a_3\,x_3 + a_1\,x_1) \\
\frac{\xi_{43}}{\lambda_3} &= \frac{\xi_3}{a_3} - k\,(a_1\,x_1 + a_2\,x_2).
\end{aligned}}

The constant $k$ in these formulas is still unknown. We determine it by noticing that we can form four versions of the entire system of formulas we have considered so far by taking in place of $x_4$ each of $x_4$, $x_5$, $x_6$, $x_7$ in turn.

Following formula \Go{\Here-e-2-100-10}{(10)}, we shall express these four functions linearly in terms of $x_1$, $x_2$, $x_3$ as follows:
\Weq{e-2-100-17}{17}{\begin{aligned}
x_4 &= a_{4,1}\,x_1 + a_{4,2}\,x_2 + a_{4,3}\,x_3 \\
x_5 &= a_{5,1}\,x_1 + a_{5,2}\,x_2 + a_{5,3}\,x_3 \\
x_6 &= a_{6,1}\,x_1 + a_{6,2}\,x_2 + a_{6,3}\,x_3 \\
x_7 &= a_{7,1}\,x_1 + a_{7,2}\,x_2 + a_{7,3}\,x_3,
\end{aligned}}
\NFolio{2}{379}where the coefficients $a$ are to be taken as known. We then get four relations from \Go{\Here-e-2-100-14}{(14)} if we put in place of $k$ four different constants $k_4$, $k_5$, $k_6$, $k_7$:
\Weq{e-2-100-18}{18}{\begin{aligned}
k_4\,(a_{4,1}\,x_1+a_{4,2}\,x_2+a_{4,3}\,x_3) &= \frac{\xi_1}{a_{4,1}}+\frac{\xi_2}{a_{4,2}}+\frac{\xi_3}{a_{4,3}} \\
k_5\,(a_{5,1}\,x_1+a_{5,2}\,x_2+a_{5,3}\,x_3) &= \frac{\xi_1}{a_{5,1}}+\frac{\xi_2}{a_{5,2}}+\frac{\xi_3}{a_{5,3}} \\
k_6\,(a_{6,1}\,x_1+a_{6,2}\,x_2+a_{6,3}\,x_3) &= \frac{\xi_1}{a_{6,1}}+\frac{\xi_2}{a_{6,2}}+\frac{\xi_3}{a_{6,3}} \\
k_7\,(a_{7,1}\,x_1+a_{7,2}\,x_2+a_{7,3}\,x_3) &= \frac{\xi_1}{a_{7,1}}+\frac{\xi_2}{a_{7,2}}+\frac{\xi_3}{a_{7,3}},
\end{aligned}}
and now we must determine the constants $k$ so that one of these four equations follows from the other three. We can set up the conditions for this symmetrically by introducing four factors $l_4$, $l_5$, $l_6$, $l_7$, whose ratios we determine from the equations
\Weq{e-2-100-19}{19}{\frac{l_4}{a_{4,i}} + \frac{l_5}{a_{5,i}} + \frac{l_6}{a_{6,i}} + \frac{l_7}{a_{7,i}} = 0, \quad i = 1, 2, 3,}
and which must then also satisfy the three equations
\Weq{e-2-100-20}{20}{k_4\,l_4\,a_{4,i} + k_5\,l_5\,a_{5,i} + k_6\,l_6\,a_{6,i} + k_7\,l_7\,a_{7,i} = 0, \quad i = 1, 2, 3,}
from which the ratios of the $k$ are determined. A common factor of the four quantities $k$ is, by the nature of the problem, left undetermined and can be chosen arbitrarily. We can now determine the functions $\xi_1$, $\xi_2$, $\xi_3$ rationally from equations \Go{\Here-e-2-100-18}{(18)}, and \Go{\Here-e-2-100-16}{(16)} then determines the functions $\xi_{4i}$, $\xi_{5i}$, $\xi_{6i}$, $\xi_{7i}$ as well.

Six double tangents are still missing, and we can find them by suitable permutations of the functions of system \Go{\Here-e-2-100-1}{(1)}. This proves theorem I, which we stated at the outset.

\Strich

To see that theorem II is also correct, we need only retrace our analysis, treating the coefficients $a_{k,i}$ as independent variables. Equations \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-19}{(19)}, \Go{\Here-e-2-100-20}{(20)} then determine the functions $\xi_1$, $\xi_2$, $\xi_3$
\NFolio{2}{380}rationally in terms of these $a_{k,i}$, and from \Go{\Here-e-2-100-16}{(16)} and \Go{\Here-e-2-100-17}{(17)} we then get $\xi_{4i}$, $\xi_{5i}$, $\xi_{6i}$, $\xi_{7i}$, $x_4$, $x_5$, $x_6$, $x_7$.

Substituting $\xi_1$, $\xi_2$, $\xi_3$ into equation \Go{\Here-e-2-100-4}{(4)} gives the equation of a curve of order four whose coefficients are rational functions of the $a_{k,i}$, and the discriminant of this equation cannot vanish identically because, conversely, as we have seen, from the equation of a curve of order four without a singular point we can derive a system of equations of the form \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-19}{(19)}, \Go{\Here-e-2-100-20}{(20)}.

From equations \Go{\Here-e-2-100-18}{(18)}, \Go{\Here-e-2-100-16}{(16)} we then get formulas \Go{\Here-e-2-100-7}{(7)} as well, and those that come from interchanging 4 with 5, 6, 7. We conclude that $x_4$, $x_5$, $x_6$, $x_7$ together with $x_1$, $x_2$, $x_3$ form a complete seven-system.

\WSec{2}{101}{The Galois group of the double tangent problem.}{The Galois group of the double tangent problem.}
The theorems we have derived are enough to determine the Galois group of the algebraic equation on which the double tangents depend. We take as our \emph{domain of rationality} the field consisting of all rational functions of the 14 ratios of the coefficients of a general ternary form of the $4^{\text{th}}$ degree, taking these coefficients to be \emph{independent variables}. We can imagine forming the equation of the $28^{\text{th}}$ degree, for example, by taking as its unknown the abscissas of the points of intersection of the double tangents with an arbitrary fixed straight line $L$. The double tangents can then be expressed rationally in terms of the roots $\xi$ of this equation, which we call the \emph{double tangent equation}.

If we use a Cartesian system of coordinates $x$, $y$ whose $x$-axis is the line $L$, the equation of a double tangent takes the form
\Weq{}{1}{y = \Theta\,(x - \xi),}
and, if $F(x,y) = 0$ is the equation of the curve of order four, we can form the double tangent equation by finding the conditions for the function of $x$
\NFolio{2}{381}of the $4^{\text{th}}$ degree, $F[x, \Theta(x-\xi)]$, to be a perfect square. This gives two equations between $\xi$ and $\Theta$, from which we get the double tangent equation by eliminating $\Theta$. Since to each $\xi$ there corresponds only one value of $\Theta$ (as long as no two double tangents meet on the line $L$), we can express $\Theta$ rationally in terms of $\xi$, in a form
\Weq{e-2-101-2}{2}{\Theta = \varphi\,(\xi),}
that holds for every corresponding pair $\xi$, $\Theta$.

Like the corresponding double tangents, the roots of the double tangent equation are arranged in complexes, seven-systems, and so on. As with the double tangents in \Go{\Here-s-2-99}{\S~99}, we denote these roots by the symbol $[ik]$, where $i$, $k$ range over the pairs of digits from 1 to 8 and $[ik] = [ki]$.

If we take any two of the double tangents, $p$, $q$, as known, we can derive from them by rational means the equation $u = 0$ of a conic passing through the four points of contact of these double tangents, and so we can write the equation of \Go{\Here-e-2-96-2}{\S~96, (2)}, in rational form:
\[f = p\,q\,v - u^2.\]
Then, by \Go{\Here-e-2-96-4}{\S~96, (4)}, there are five conics in the family
\[v + 2\,\lambda\,u + \lambda^2\,p\,q = 0\]
that split into a pair of lines, and if we form the product
\[\prod\limits_{\lambda} (v + 2\,\lambda\,u + \lambda^2\,p\,q) = \Phi\]
over the five roots of the equation of the $5^{\text{th}}$ degree on which $\lambda$ depends [\Go{\Here-e-2-96-6}{\S~96, (6)}], this product too can be expressed rationally in terms of the coefficients of $f$ and of $p$, $q$. But this product is a form of the $10^{\text{th}}$ degree that splits into ten linear factors, which together with $p\,q$ form a Steiner complex.

The coefficients in $\Phi$ can now also be expressed rationally in terms of the two roots $\xi_1$, $\xi_2$ of the double tangent equation corresponding to $p$, $q$. If we then find the abscissas of the points of intersection of the line $L$ with $\Phi = 0$, we get an equation of the $10^{\text{th}}$ degree for $\xi$,
\[X(\xi_1, \xi_2, \xi) = 0,\]
\NFolio{2}{382}whose roots are the ten roots syzygetic with $\xi_1\xi_2$. If $\xi_3$ denotes one of them, then we have
\Weq{e-2-101-3}{3}{X(\xi_1,\xi_2,\xi_3) = 0,}
and from this follows the theorem:

1. \emph{There is a rational function of three variables $X(\xi_1,\xi_2,\xi_3)$ that vanishes if $\xi_1\xi_2\xi_3$ is any syzygetic triple of roots of the double tangent equation, and does not vanish if $\xi_1\xi_2\xi_3$ is an azygetic triple.}

By \Go{\Here-s-2-100}{\S~100}, all the roots can be expressed rationally in terms of a complete seven-system of these roots
\Weq{e-2-101-4}{4}{\xi_1,\ \xi_2,\ \xi_3,\ \xi_4,\ \xi_5,\ \xi_6,\ \xi_7,}
in such a way that, for example,
\Weq{e-2-101-5}{5}{\xi_{12} = \Psi(\xi_1,\xi_2 \mid \xi_3,\xi_4,\xi_5,\xi_6,\xi_7)}
is a root, where $\Psi$ denotes a rational function that does not change if we interchange $\xi_1$ and $\xi_2$, or permute $\xi_3,\xi_4,\xi_5,\xi_6,\xi_7$ arbitrarily. But if in \Go{\Here-e-2-101-5}{(5)} we keep the function $\Psi$ fixed and put another pair $\xi_i,\xi_k$ in place of $\xi_1,\xi_2$, we get another root $\xi_{ik}$. The roots \Go{\Here-e-2-101-4}{(4)} can also be denoted by $[1\,8],\dots[7\,8]$, and $\xi_{ik}$ by $[i\,k]$.

By \Go{\Here-e-2-101-5}{(5)}, every permutation of the roots \Go{\Here-e-2-101-4}{(4)}\Sic{2x272} induces a certain permutation of the whole system of roots $[i\,k]$.

But if we replace the complete seven-system \Go{\Here-e-2-101-4}{(4)} by another, formula \Go{\Here-e-2-101-5}{(5)} gives another root, uniquely determined, and the whole system of roots $[i\,k]$ undergoes a second permutation.

We can now easily prove, to begin with:

2. \emph{The permutation group $P$ of the roots of the double tangent equation, which we get by taking all complete systems, each in every possible order, in place of $\xi_1,\xi_2,\dots\xi_7$ in \Go{\Here-e-2-101-4}{(4)} and \Go{\Here-e-2-101-5}{(5)}, is the Galois group of the double tangent equation.}

To prove this, we have two things to show:

\NFolio{2}{383}\emph{a) Every permutation $\pi$ of the roots of the double tangent equation that can be applied to all rational equations between these roots belongs to $P$.}

We see this as follows. If $\pi$ can be applied to all rational equations between the roots, the same holds for the powers of $\pi$. By 1, $\pi$ can never take a syzygetic triple to an azygetic one, or vice versa. For if $\xi_1\xi_2\xi_3$ is a syzygetic triple, $\pi$ can be applied to equation \Go{\Here-e-2-101-3}{(3)}, so $\xi_1\xi_2\xi_3$ cannot go over to an azygetic triple. The converse is also impossible, for then $\pi^{-1}$ would take a syzygetic triple to an azygetic one. Thus under $\pi$ any complete seven-system again becomes such a system, in some order, and if we then apply $\pi$ to all equations of the form \Go{\Here-e-2-101-5}{(5)}, we get a permutation of the $\xi_i, \xi_{ik}$ that belongs to $P$.

b) \emph{Every rational equation between the roots of the double tangent equation admits all permutations of the group $P$.}

A rational relation between the roots has the form
\Weq{e-2-101-6}{6}{\Phi(\xi_1,\dots,\xi_7,\xi_{12},\dots,a\dots) = 0,}
where $\Phi$ is a rational function and $a\dots$ denote the ratios of the coefficients of $f$. In this equation we can use \Go{\Here-e-2-101-5}{(5)} to express $\xi_{12},\xi_{13},\dots$ rationally in terms of $\xi_1,\xi_2,\dots,\xi_7$, and, since by \Go{\Here-s-2-100}{\S~100}, II, the curve $f$ is determined rationally by a complete seven-system of its double tangents, the $a$ can then be expressed rationally (with numerical coefficients only) in terms of the seven pairs of quantities \Go{\Here-e-2-101-2}{(2)}
\[\xi_1, \Theta_1;\ \xi_2, \Theta_2;\ \dots;\ \xi_7, \Theta_7.\]
But since these can be given quite arbitrarily, equation \Go{\Here-e-2-101-6}{(6)} must become an identity under these substitutions. So equation \Go{\Here-e-2-101-6}{(6)} must also remain valid if we replace $\xi_1,\xi_2,\dots,\xi_7$ in it by another seven-system, or by the same one in a different order, and at the same time carry out among the $\xi_{12},\dots$ the permutation prescribed by formula \Go{\Here-e-2-101-5}{(5)}, that is, if we carry out a permutation of the group $P$ among the roots of the double tangent equation.

\NextFolio{2}{384}\WSec{2}{102}{Representation of the group.}{Representation of the group.}
The order of the group $P$ can be given at once. Since there are 288 complete seven-systems and the elements of such a system can be permuted in $\Pi(7)$ ways, the order of the group is
\[288\,\Pi(7) = 36\,\Pi(8) = 1\,451\,520.\]

In forming the permutations of the roots we use two notations. The first is
\Weq{}{1}{\xi_1,\ \xi_2,\ \dots,\ \xi_7,\ \xi_{ik},}
where $i,k$ run from 1 to 7, and the uniform notation is $[i\,k]$, where $i,k$ run from 1 to 8 and $\xi_1,\xi_2\dots$ are to be denoted by $[1\,8],[2\,8],\dots$.

Now if we permute two digits from the sequence $1,2,\dots,7$, for example 1 and 2, then $\xi_1$ goes to $\xi_2$, and by the definition in \Go{\Here-s-2-99}{\S~99}, $\xi_{12}$ remains unchanged, $\xi_{13}$ goes to $\xi_{23}$, and so on.

Thus if we permute the digits 1 to 7 arbitrarily in the series of roots $[i\,k]$, all the permutations we get belong to the group $P$.

Now we saw in \Go{\Here-s-2-99}{\S~99}\Sic{2x273} that in the arrangement into syzygetic and azygetic triples, and consequently into complexes and complete systems, the digit 8 stands on exactly the same footing as the other digits 1 to 7. And since, by \Go{\Here-s-2-99}{\S~99}, the assignment of the root $\xi_{ik}$ to the pair $\xi_i\xi_k$ [by the formula in \Go{\Here-e-2-101-5}{\S~101, (5)}] depends only on this arrangement, we can also permute the digits $1,2,\dots,7,8$ without leaving the group $P$. So $P$ contains a divisor isomorphic to the symmetric group of permutations of eight elements, and thus of index 36, which we shall denote by $S$.

To determine the remaining permutations of $P$, we replace the seven-system $\xi_1,\dots,\xi_7$ by a new one of type $\triangle\,\weberfourup$, say as follows:
\Weq{e-2-102-2}{2}{\begin{pmatrix} [1\,8], & [2\,8], & [3\,8], & [4\,8], & [5\,8], & [6\,8], & [7\,8] \\ {}[2\,3], & [3\,1], & [1\,2], & [4\,8], & [5\,8], & [6\,8], & [7\,8] \end{pmatrix}.}
\NFolio{2}{385}We denote the permutation determined by this choice in two ways:
\Weq{}{3}{\Pi_{1,2,3,8} = \Pi_{4,5,6,7},}
stipulating that $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ and $\Pi_{\beta_1\beta_2\beta_3\beta_4}$ are to mean the same thing if $\beta_1,\beta_2,\beta_3,\beta_4$ is any permutation of $\alpha_1,\alpha_2,\alpha_3,\alpha_4$, or if $\alpha_1,\Br \alpha_2,\Br \alpha_3,\Br \alpha_4,\Br \beta_1,\Br \beta_2,\Br \beta_3,\Br \beta_4$ together comprise all eight digits.

This symbol specifies the permutation \Go{\Here-e-2-102-2}{(2)} uniquely, and there are exactly 35 different permutations of this kind, so we can represent the whole group $P$ by its cosets as follows:
\Weq{e-2-102-4}{4}{P = S + \sum\, S\, \Pi_{\alpha_1\alpha_2\alpha_3\alpha_4},}
where $\alpha_1,\alpha_2,\alpha_3,\alpha_4$ run through all systems of four digits from the sequence $1,2,\dots,8$, with any one digit, for example $\alpha_4 = 8$, held fixed if we wish.

To see how $\Pi_{1,2,3,8}$ acts on an arbitrary root $[i\,k]$, we need only consider the three roots $[1\,2], [1\,4], [4\,5]$, since $1,2,3$ are all on the same footing, and so are $4,5,6,7$, in $\Pi_{1,2,3,8}$.

We find these interchanges simply by noting that, by \Go{\Here-s-2-99}{\S~99}, $[1\,2], [1\,4]$ are the roots in the complex
\Weq{e-2-102-5}{5}{[2\,8][1\,2],\ [3\,8][1\,3],\ [4\,8][1\,4],\ [5\,8][1\,5],\ [6\,8][1\,6],\ [7\,8][1\,7]}
paired with $[2\,8]$ and $[4\,8]$, and that $[4\,5]$ is likewise the root paired with $[5\,8]$ in the complex
\Weq{e-2-102-6}{6}{[1\,8][1\,4],\ [2\,8][2\,4],\ [3\,8][3\,4],\ [5\,8][5\,4],\ [6\,8][6\,4],\ [7\,8][7\,4].}
But under the permutation \Go{\Here-e-2-102-2}{(2)}, complexes \Go{\Here-e-2-102-5}{(5)} and \Go{\Here-e-2-102-6}{(6)} go over to the following, as we can easily see from the representation of the complexes in \Go{\Here-s-2-99}{\S~99} [complex \Go{\Here-e-2-102-5}{(5)} as a whole remains unchanged]:
\[[3\,1][3\,8],\ [2\,1][2\,8],\ [4\,8][1\,4],\ [5\,8][5\,1],\ [6\,8][6\,1],\ [7\,8][7\,1]\]
\[\Tight [2\,3][1\,4],\ [3\,1][2\,4],\ [1\,2][3\,4],\ [5\,8][6\,7],\ [6\,8][5\,7],\ [7\,8][5\,6],\]
from which we get the following interchanges effected by $\Pi_{1,2,3,8}$:
\Weq{e-2-102-7}{7}{\begin{array}{l} [1\,2],\ [1\,4],\ [4\,5] \\ {}[3\,8],\ [1\,4],\ [6\,7]. \end{array}}

From \Go{\Here-e-2-102-2}{(2)} and \Go{\Here-e-2-102-7}{(7)} we can now derive the following simple general rule.

\NFolio{2}{386}3. \emph{If $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4,\Br  \beta_1,\Br  \beta_2,\Br  \beta_3,\Br  \beta_4$ together stand for all eight digits, then to determine the effect of}
\[\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4} = \Pi_{\beta_1\beta_2\beta_3\beta_4}\]
\emph{on an arbitrary root $[\mu\,\nu]$, we must distinguish whether $\mu, \nu$ are both among the $\alpha$ or both among the $\beta$, or whether the digit $\mu$ is among the $\alpha$ and $\nu$ among the $\beta$. In the first two cases $[\mu\,\nu]$ goes to $[\mu'\,\nu']$ when $\mu, \nu, \mu', \nu'$ stand for either all the $\alpha$ or all the $\beta$; in the third case $[\mu\,\nu]$ remains unchanged.}

In every case the permutations $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ are only of the $2^{\text{nd}}$ \emph{order}, so that repeating them once brings us back to the identity.

This completely determines and represents the group $P$, and to establish the laws of composition in $P$ we need only a few more formulas, which follow easily from the rule stated above. Here we should note that we can always take two distinct permutations $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$ so that they have two or three digits in common in their indices, since if they have only one digit in common, we can replace the index of one of them by its complement.

Now let
\[\sigma = \begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\]
denote any permutation of the eight digits and $(\alpha, \beta)$ the transposition of the two digits $\alpha$ and $\beta$, hence an element of $S$. Then
\Weq{e-2-102-8}{8}{\Pi_{1,2,3,4}\,\sigma = \sigma\,\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4},}
\Weq{e-2-102-9}{9}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,3,4} = 1,}
\Weq{e-2-102-10}{10}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,3,5} = (4,5)\,\Pi_{1,2,3,4},}
\Weq{}{11}{\Tight \Pi_{1,2,3,4}\,\Pi_{1,2,5,6} = (1,2)(3,4)(5,6)(7,8)\,\Pi_{1,2,7,8}.}

These formulas are easy to prove from rule 3 by going through the individual cases, and of course there are only a very few types to consider. For example, $\Pi_{1,2,3,4}$ takes $[1\,4]$ to $[2\,3]$, $\Pi_{1,2,3,5}$ takes this to $[1\,5]$, and $[1\,5]$ is left unchanged by $\Pi_{1,2,3,4}$, so
\Weq{e-2-102-12}{12}{\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\,\Pi_{1,2,3,4}}
\NFolio{2}{387}interchanges $[1\,4]$ and $[1\,5]$, in agreement with formula \Go{\Here-e-2-102-10}{(10)}. It is just as easy to see that, for example, $[1\,2]$ is left unchanged by \Go{\Here-e-2-102-12}{(12)}.

\WSec{2}{103}{Simplicity of the group of the double tangent problem.}{Simplicity of the group of the double tangent problem.}
The representation of the group $P$ that we developed in the preceding section gives us quite a simple proof that this group has \emph{no normal divisor}, and is therefore, in the terminology we used earlier, \emph{simple}. It follows that the group cannot be reduced by the adjunction of irrationalities with a smaller group, for example by cyclic equations.

We represent $P$ in the form \Go{\Here-e-2-102-4}{(4), \S~102}:
\Weq{e-2-103-1}{1}{P = S + \sum\, S\, \Pi_{\alpha_1, \alpha_2, \alpha_3, \alpha_4},}
where $S$ is the whole group of all permutations of eight digits. The group $S$ has a normal divisor $S'$ of index 2, namely the alternating group on the eight digits, which is itself simple, and every normal divisor of $S$ that does not consist of the identity permutation alone must contain the whole group $S'$. We set
\Weq{}{2}{S = S' + S'',}
where $S'' = S'\sigma$ if $\sigma$ denotes any permutation of the second kind, for example a transposition.

Suppose now that $Q$ is a normal divisor of $P$ that does not consist of the identity substitution alone.

The greatest common divisor of $Q$ and $S$ is then a normal divisor of $S$, and so, unless it is the identity group, it must contain the whole group $S'$. It follows:

1. \emph{If $Q$ contains a nonidentity permutation of $S$, then $Q$ contains the whole group $S'$.}

We next prove that if $Q$ contains the group $S'$, then it must be identical with $P$.

Indeed, if $Q$ contains the whole group $S'$, then as a normal divisor of $P$ it also contains,
\NFolio{2}{388}if $(4,5,6)$ is a cycle of three elements in $S'$ [by \Go{\Here-e-2-102-8}{\S~102, (8)}, \Go{\Here-e-2-102-10}{(10)}]:
\[\Pi_{1,2,3,5}\,(5,4,6)\,\Pi_{1,2,3,5} = (5,4,6)\,\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\]
\[\Tight = (5,4,6)(4,5)\,\Pi_{1,2,3,4},\]
and consequently also
\[S'(4,5)\,\Pi_{1,2,3,4} = S''\,\Pi_{1,2,3,4}.\]

Now if
\[\sigma = \begin{pmatrix} 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8 \\ \alpha_1, & \alpha_2, & \alpha_3, & \alpha_4, & \alpha_5, & \alpha_6, & \alpha_7, & \alpha_8 \end{pmatrix}\]
is a permutation in $S$ in which $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \alpha_4$ are given arbitrarily, we can still arrange $\alpha_5,\Br  \alpha_6,\Br  \alpha_7,\Br  \alpha_8$ so that $\sigma$ belongs to $S'$ or to $S''$, as we please. If we choose $\sigma$ in $S'$ and note that then $S'' = S''\sigma^{-1}$, it follows that
\[S''\,\sigma^{-1}\,\Pi_{1,2,3,4}\,\sigma = S''\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\]
must also be contained in $Q$. But we also have
\[\Pi_{1,2,3,4}\,(3,5)(4,6)\,\Pi_{1,2,3,4} = (3,5)(4,6)\,\Pi_{1,2,5,6}\,\Pi_{1,2,3,4}\]
\[\Tight = (3,5)(4,6)(1,2)(3,4)(5,6)(7,8)\,\Pi_{1,2,7,8}\]
\[\Tight = (1,2)(3,6)(4,5)(7,8)\,\Pi_{1,2,7,8},\]
and since $(1,2)(3,6)(4,5)(7,8)$ belongs to $S'$, $Q$ also contains $S'\,\Pi_{1,2,7,8}$, and consequently, as above, all $S'\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}$, hence also all $S\,\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$, and therefore also
\[S\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4}\,\Pi_{\alpha_1,\alpha_2,\alpha_3,\alpha_4} = S,\]
that is, $Q$ comprises the whole group $P$. Together with 1, this gives:

2. \emph{If a normal divisor $Q$ of $P$ has any permutation besides the identity in common with $S$, then $Q$ is identical with $P$.}

We may next ask whether $Q$ can contain a permutation from one of the cosets in \Go{\Here-e-2-103-1}{(1)}, hence an element of the form $\sigma\,\Pi_{1,2,3,4}$, without being identical with $P$. If first $\sigma = 1$, so that $Q$ contains the element $\Pi_{1,2,3,4}$, then as a normal divisor of $P$ it also contains all the other $\Pi_{\alpha_1\alpha_2\alpha_3\alpha_4}$, as we can see from formula \Go{\Here-e-2-102-8}{\S~102, (8)}, and with them $\Pi_{1,2,3,4}\,\Pi_{1,2,3,5}\,\Pi_{1,2,3,4} = (4,5)$, so by 2 it is identical with $P$.

\NFolio{2}{389}But if $\sigma$ is different from 1, we can choose a pair of digits $\alpha, \beta$, both among $1,2,3,4$ or both among $5,6,7,8$, so that the transposition
\[\sigma\,(\alpha,\beta)\,\sigma^{-1} = (\alpha', \beta')\]
is different from $(\alpha, \beta)$. For if we first take for $\alpha$ a digit moved by $\sigma^{-1}$, then $\alpha'$ differs from $\alpha$ (Vol. I, \Go{\Here-s-1-154}{\S~154}, 6). If we then take for $\beta$ a digit that $\sigma^{-1}$ does not take to $\alpha$ and that lies in the same half of the eight digits as $\alpha$ (there is sure to be one, since $\sigma^{-1}$ takes only one digit to $\alpha$), then $(\alpha', \beta')$ differs from $(\alpha, \beta)$. It follows that the group $Q$ contains the element $(\alpha,\beta)\,\sigma\,\Pi_{1,2,3,4}\,(\alpha,\beta)$, and consequently also [by \Go{\Here-e-2-102-8}{\S~102, (8)}, \Go{\Here-e-2-102-9}{(9)}]
\[(\alpha,\beta)\,\sigma\,\Pi_{1,2,3,4}\,(\alpha,\beta)\,\Pi_{1,2,3,4}\,\sigma^{-1} = (\alpha,\beta)\,\sigma\,(\alpha,\beta)\,\sigma^{-1} = (\alpha,\beta)(\alpha',\beta'),\]
and this is a permutation of $S$ different from the identity. This proves:

3. \emph{The group $P$ of the double tangent equation is simple.}

As a particular application we may point out that the group $P$ can act on the 28 roots of the double tangent equation only by permutations of the first kind, and that consequently \emph{the discriminant of this equation is a square}.

For if we denote for the moment by $G$ the group of all permutations of the 28 roots, and by $A$ the alternating group contained in it as a normal divisor, then the greatest common divisor of $A$ and $P$ is a normal divisor of $P$ and must therefore be identical with $P$; that is, $P$ is contained in $A$.

If we look for the group of permutations that leave one of the roots of the double tangent equation, say $[1\,2]$, unchanged, we find a group that is still transitive on the other 27 roots\footnote{By a geometric theorem of Geiser, this group is isomorphic to the group of the equation of the $27^{\text{th}}$ degree on which the solution of the problem of the 27 lines on a surface of order three depends. (Mathem. Annalen, vol. I.)}.

\NFolio{2}{390}To prove this, it is enough to show that the permutations of this group can take any one root, say [1 3], to every other root (except [1 2]). Now permutations of the group $S$ that leave 1, 2 unchanged take [1, 3] to [1 4], \dots, [1 8]; likewise [2 3] goes to [2 4], \dots, [2 8]. So it remains only to show that we can also take [1 3] to [2 3] and to [4 5]. A glance at the following three complete seven-systems shows this:
\[\begin{aligned}
&[1\ 2]\ [1\ 3]\ [1\ 4]\ [1\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8]\\
&[1\ 2]\ [2\ 3]\ [2\ 4]\ [2\ 5]\ [2\ 6]\ [2\ 7]\ [2\ 8]\\
&[1\ 2]\ [4\ 5]\ [3\ 4]\ [3\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8].
\end{aligned}\]

The group $P$ is therefore doubly transitive. But it cannot be more than doubly transitive. For if two roots are left unchanged, a root that is syzygetic with those two cannot be taken to an azygetic one. By adjunction of two roots the double tangent equation becomes reducible. A factor of the $10^{\text{th}}$ degree splits off, whose roots together with the two given ones form a Steiner complex (the function $X$ in theorem 1, \Go{\Here-s-2-101}{\S~101}).

Among the divisors of the group $P$, the group $S$ of index 36 is particularly noteworthy. This group is still transitive, since it can take [1 2] to any root $[\varkappa\ \lambda]$. But it is now only singly transitive, since with [1 2] held fixed, [1 3] can no longer be taken to [4 5].

Thus by adjunction of \emph{one} root of an equation of the $36^{\text{th}}$ degree, the group of the double tangent equation is reduced to the group of a general equation of the $8^{\text{th}}$ degree.

If, for example, we set
\[v_1 = [1\ 2]\ [1\ 3]\ [1\ 4]\ [1\ 5]\ [1\ 6]\ [1\ 7]\ [1\ 8],\]
and define $v_2, v_3, \dots, v_8$ in the same way, then every symmetric function of these eight quantities, for example
\[u = v_1 + v_2 + v_3 + v_4 + v_5 + v_6 + v_7 + v_8,\]
is a root of an equation of the $36^{\text{th}}$ degree. If we adjoin the quantity $u$ to the problem, then $v_1, v_2, \dots, v_8$ become the roots of an equation of the $8^{\text{th}}$ degree that has no affect.

\NextFolio{2}{391}\WSec{2}{104}{Reality of the double tangents.}{Reality of the double tangents.}
We still want to consider what possibilities there are for the reality of the double tangents of a real curve of the fourth order with no singular point. We now take the coefficients of the equation of the curve of the fourth order to be real; that is, we assume a real domain of rationality.

If a double tangent $\xi$ is imaginary, then its conjugate line $\xi'$ must also be a double tangent.

If we replace every imaginary root in a rational equation among the roots of the double tangent equation by its conjugate, we get another valid equation. It follows that the conjugates of syzygetic or azygetic systems of double tangents are systems of the same character, which we get by replacing $i$ everywhere by $-i$.

Thus a Steiner complex $C$ becomes a Steiner complex $C'$ when we pass from $i$ to $-i$, and we distinguish two cases:

If $C$ is identical to $C'$, we call $C = C'$ a \emph{real complex}.

But if $C$ differs from $C'$, they form a \emph{conjugate pair of complexes}.

The pairs of a real complex either consist of two real double tangents, or are conjugate pairs $\xi, \xi'$, or contain two imaginary double tangents $\xi, \eta$ that are not conjugate. In the last case the complex must also contain the pair formed by the conjugate double tangents $\xi', \eta'$. We will call two such pairs $(\xi, \eta)$, $(\xi', \eta')$ a \emph{conjugate double pair}.

A real root $x$ is never paired with an imaginary root $\xi$ in a real complex, for otherwise the conjugate pair $(x, \xi')$ would have to occur in the same complex alongside the pair $(x, \xi)$. This is impossible, since the two pairs would have an element $x$ in common.

An Aronhold seven-system $S$, when all its elements are replaced by their conjugates, becomes another such
\NFolio{2}{392}system $S'$, and we call such a system \emph{real} if $S$ is identical to $S'$. A real seven-system therefore contains the conjugate $\xi'$ of every root $\xi$ occurring in it, and so must contain at least one real double tangent and always an odd number of them.

We now derive the main theorems in order:

1. \emph{The double tangents cannot all be imaginary.}

For let $\xi, \xi'$ be a conjugate pair and $\eta$ a third imaginary double tangent, such that the three $\xi, \xi', \eta$ are \emph{azygetic}. (This would certainly be possible if all the double tangents were imaginary.) If $\eta'$ is conjugate to $\eta$, we have the two azygetic triples:
\[\xi,\ \xi',\ \eta;\quad \xi,\ \xi',\ \eta'.\]

Since $\xi'$ does not, by this, occur in the Steiner complex determined by the pair $\xi\eta$, this complex is imaginary.

We set it alongside its conjugate complex:
\Weq{}{1}{\begin{aligned}
&1)\quad \xi\eta,\ \xi_1\eta_1,\ \xi_2\eta_2,\ \xi_3\eta_3,\ \xi_4\eta_4,\ \xi_5\eta_5\\
&2)\quad \xi'\eta',\ \xi_1'\eta_1',\ \xi_2'\eta_2',\ \xi_3'\eta_3',\ \xi_4'\eta_4',\ \xi_5'\eta_5',
\end{aligned}}
where $\xi_i', \eta_i'$ denote the elements conjugate to $\xi_i, \eta_i$, with $\xi_i = \xi_i'$ if $\xi_i$ is real, and conversely $\xi_i = \xi_i'$ implying that $\xi_i$ is real.

We must now distinguish two possibilities. If, \emph{first}, complexes 1) and 2) form a syzygetic pair (\Go{\Here-s-2-97}{\S~97}), they have four syzygetic elements in common. None of $\xi, \eta, \xi', \eta'$ can be among them, so we lose no generality by assuming that $\xi_1, \eta_1, \xi_2, \eta_2$ are the common elements. But taken together they cannot differ from $\xi_1', \eta_1', \xi_2', \eta_2'$, since we may throughout pass to the primed letters, that is, to the conjugate imaginary quantities, to turn 1) into 2).

Now the assumption $\xi_1 = \eta_1'$ is ruled out, since it would follow that $\xi_1' = \eta_1$ and that 1) did not differ from 2).

If $\xi_1 = \xi_1'$, then $\xi_1$ is \emph{real}.

But if $\xi_1 = \xi_2'$, $\xi_2 = \xi_1'$, then $\eta_1 = \eta_1'$, so $\eta_1$ is \emph{real}, and the assumption $\xi_1 = \eta_2'$, $\xi_1' = \eta_2$, $\xi_2 = \xi_2'$ does not differ essentially from this.

\NFolio{2}{393}This case therefore always leads to a real double tangent.

But if, \emph{second}, the pair of complexes 1) and 2) is \emph{azygetic}, then each pair of either complex contains one element that also occurs in the other complex and one that does not. So if, say, $\eta$ occurs in complex 2), we may assume without loss of generality that $\eta = \eta_1'$, $\eta' = \eta_1$, and we get the following pairs in 1) and 2):
\Weq{}{2}{\begin{array}{rl}
1) & \xi\eta,\ \xi_1\eta' \\
2) & \xi_1'\eta,\ \xi'\eta'.
\end{array}}

If, further, $\eta_2$ occurs in both 1) and 2), then $\eta_2$ cannot equal $\xi_2'$, for otherwise 1) would contain the pair $\xi_2\xi_2'$ and would therefore be real.

If $\eta_2 = \eta_2'$, then $\eta_2$ is \emph{real}. But if $\eta_2$ equals an element of the last three pairs of 2), we may take it without loss of generality to be $= \eta_3'$, so $\eta_2 = \eta_3'$, $\eta_3 = \eta_2'$.

But then, by theorem 3 of \Go{\Here-s-2-96}{\S~96}, both $\eta, \eta_2, \eta_2'$ and $\eta, \eta', \eta_2$ are azygetic. The two pairs $\eta\eta_2$, $\eta'\eta_2'$ determine two complexes, the second of which contains neither $\eta$ nor $\eta_2$, so the two form a \emph{syzygetic pair}. This brings us back to the first assumption and proves our theorem 1.

Thus there are always at least \emph{two real} double tangents.

2. \emph{There is always at least one system of four real syzygetic double tangents.}

To prove this theorem, we start with a real pair $x\,y$, which always exists by 1, and consider the real complex determined by this pair. Since each conjugate double pair consists of two pairs, the six pairs of this complex must either include a second real pair, in which case theorem 2 holds, or include a conjugate pair $\xi\xi'$.

In the latter case we consider the syzygetic triple of complexes determined by these two pairs, in which all 28 double tangents occur (\Go{\Here-s-2-97}{\S~97}, 4):
\[\begin{array}{rl}
1) & x\,y,\ \xi\xi' \\
2) & x\xi,\ y\xi',\ \xi_1\eta_1 \\
3) & x\xi',\ y\xi,\ \xi_1'\eta_1',
\end{array}\]
\NFolio{2}{394}the last two of which are conjugate imaginary. Since they have no element in common apart from $x, y, \xi, \xi'$, they contain only imaginary pairs beyond those shown. We have listed one of these, $\xi_1\eta_1$, along with its conjugate $\xi_1'\eta_1'$.

It is enough, then, to prove that there is one more real double tangent. For it must then occur in 1) and must belong to a real pair in this complex.

We now form two more conjugate complexes:
\[\begin{array}{rl}
4) & x\xi_1,\ \xi\eta_1 \\
5) & x\xi_1',\ \xi'\eta_1',
\end{array}\]
neither of which can contain $y$, for otherwise $x, \xi, y$ would be azygetic (\Go{\Here-s-2-96}{\S~96}, 3). For the same reason $\xi$ does not occur in 5), nor $\xi'$ in 4).

If, \emph{first}, complexes 4) and 5) are syzygetic, then $\xi_1$ must occur in 5) and $\xi_1'$ in 4); and if 4) contains the pair $p\xi_1'$, then 5) must contain the pair $p\xi_1$. Thus $p$ is identical to its conjugate element, that is, \emph{real}.

If, \emph{second}, complexes 4) and 5) are azygetic, then $\xi_1, \xi$ do not occur in 5), and $\eta_1$ must occur in 5). If $\eta_1$ is paired in 5) with an imaginary element $\xi_2'$, and if 4) contains a further imaginary pair $\xi_3\eta_3$, the two complexes continue as follows:
\[\begin{array}{rl}
4) & x\xi_1,\ \xi\eta_1,\ \xi_2\eta_1',\ \xi_3\eta_3,\ \xi_3'\eta_4 \\
5) & x\xi_1',\ \xi'\eta_1',\ \xi_2'\eta_1,\ \xi_3'\eta_3',\ \xi_3\eta_4',
\end{array}\]
where $\eta_4$ is also imaginary and the primed letters always denote the conjugates of the unprimed ones. The two complexes can then contain only one more pair each, $\xi_5\eta_5$, $\xi_5'\eta_5'$, and these pairs must have an element in common. But we cannot have $\xi_5 = \eta_5'$, since we would then also have $\xi_5' = \eta_5$, making the two pairs identical. We must therefore have $\xi_5 = \xi_5'$ (or $\eta_5 = \eta_5'$); that is, one of these two double tangents is \emph{real}, and this proves our theorem 2.

3. \emph{If there is a real double tangent besides the four real double tangents $x, y, p, q$ whose existence theorem 2 asserts, then there are eight real double tangents that form four pairs in a Steiner complex.}

\NFolio{2}{395}We form the real syzygetic triple of complexes in which all the double tangents must occur:
\[\begin{array}{rl}
1) & x\,y,\ p\,q \\
2) & x\,p,\ y\,q \\
3) & x\,q,\ y\,p.
\end{array}\]

If there is a fifth real double tangent $r$, we may assume that it occurs in complex 1). But then this complex must contain a third real pair $r\,s$, and either a fourth real pair, in which case theorem 3 already holds, or a conjugate pair $\varrho\varrho'$.

Unless complex 2) contains nothing but real double tangents, a case in which theorem 3 would likewise hold, 2) must contain an imaginary pair $\xi\eta$, and so we consider the following complexes:
\[\begin{array}{rl}
1) & x\,y,\ p\,q,\ r\,s,\ \varrho\varrho' \\
2) & x\,p,\ y\,q,\ \xi\eta \\
4) & x\,r,\ y\,s.
\end{array}\]

The two complexes 2) and 4), however, are \emph{azygetic}, since, for example, $r$ does not occur in 2) [since it occurs in 1)]. Thus 4) too can contain only one of the two $\xi, \eta$, so, since complex 4) is real, $\xi, \eta$ cannot be conjugate. This gives a conjugate double pair in each of 2) and 4), and we have:
\[\begin{array}{rl}
2) & x\,p,\ y\,q,\ \xi\eta,\ \xi'\eta' \\
4) & x\,r,\ y\,s,\ \xi\zeta,\ \xi'\zeta',
\end{array}\]
where $\zeta, \zeta'$ again form a pair of conjugate double tangents.

Now we form the real complex syzygetic with both 2) and 4),
\[5)\quad \xi\xi',\ \eta\eta',\ \zeta\zeta',\]
which cannot contain any of the elements $x, y, p, q, r, s$, and also the two conjugate imaginary complexes
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta \\
7) & x\xi',\ p\eta',\ r\zeta';
\end{array}\]
and 5), 6), and 7) form an \emph{azygetic triple}. $y, q, s$ do not occur in 6) and 7), for otherwise they would have to be azygetic with any two of the $x, p, r$, which is impossible by 2) and 4).
\NFolio{2}{396}Thus each of complexes 6) and 7) is azygetic with complex 1), so one and only one of the two double tangents $\varrho, \varrho'$ must occur in 6); if it is $\varrho$, then $\varrho'$ occurs in 7). If $\varrho\sigma$ is a pair of 6), then $\sigma$ differs from its conjugate $\sigma'$, for otherwise $\sigma\varrho'$ would occur in 7), and consequently $\varrho\varrho'$ would have to occur in 5), which it does not. Thus, if $\tau, \tau'$ are two further conjugate imaginary double tangents, we have the complexes:
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta,\ \varrho\sigma,\ \sigma'\tau \\
7) & x\xi',\ p\eta',\ r\zeta',\ \varrho'\sigma',\ \sigma\tau'.
\end{array}\]

If $t\lambda$ is the last pair of complex 6), then the pair $t'\lambda'$ occurs in 7), and the two pairs must have an element in common. But $\lambda$ cannot equal $t'$, since then the two pairs would be identical. We must therefore have $t = t'$ (or $\lambda = \lambda'$, which is not essentially different); thus $t$ is real, and we have:
\[\begin{array}{rl}
6) & x\xi,\ p\eta,\ r\zeta,\ \varrho\sigma,\ \sigma'\tau,\ t\lambda \\
7) & x\xi',\ p\eta',\ r\zeta',\ \varrho'\sigma',\ \sigma\tau',\ t\lambda'.
\end{array}\]

We now return to the syzygetic triple of complexes 1), 2), and 3). Since we conclude from 6) that $x\,p\,t$ and $x\,r\,t$ are azygetic, $t$ can occur in neither 2) nor 3), so it must occur in 1). But since 1) is a real complex, $t$ must appear in it paired with a real double tangent $u$, and complex 1) becomes
\[x\,y,\ p\,q,\ r\,s,\ t\,u,\]
which proves our theorem 3.

4. \emph{If five real pairs occur in a complex, all the double tangents are real.}

Let us start with a complex with five real pairs
\[1)\quad x_1y_1,\ x_2y_2,\ x_3y_3,\ x_4y_4,\ x_5y_5\]
and assume first that there is an imaginary double tangent $\xi$ outside the last pair of this complex. Then there is also a conjugate double tangent $\xi'$, and the real complex 2) determined by the pair $\xi\xi'$ is syzygetic with 1) [since $\xi$ and $\xi'$ do not occur in 1)]. But the four elements common to 1) and 2) must be real
\NFolio{2}{397}because 2), as a real complex, cannot contain a real double tangent paired with an imaginary one.

Suppose, then, that we have
\[2)\quad \xi\xi',\ x_1x_2,\ y_1y_2;\]
from this we derive the two complexes
\[\begin{aligned}
3)&\quad x_1\xi,\ x_2\xi'\\
4)&\quad x_1\xi',\ x_2\xi,
\end{aligned}\]
which are syzygetic with each other and therefore have no element in common apart from the four shown. But they are also conjugate, so no real double tangent apart from $x_1, x_2$ can occur in 3). Now 1) and 3) are azygetic, since $\xi$ does not occur in 1); so one element of every pair of 1) must occur in 3). Thus 3) contains real elements besides $x_1, x_2$, and we have a contradiction.

We conclude from this that the two complexes determined by the pairs $x_1x_2$, $y_1y_2$, which form a syzygetic triple of complexes with 1), contain \emph{only real elements}.

If we take one of these complexes, say $x_1x_2$, in place of 1) and then repeat our argument, we find that all the double tangents must in fact be real, including those of the last pair of 1).

5. \emph{If there are more than eight real double tangents, there are sixteen that form four real pairs in each complex of a syzygetic triple of complexes.}

If we assume that there are more than eight real double tangents, we can put together the following syzygetic triple of complexes by theorems 3 and 4:
\[\begin{aligned}
1)&\quad x_1y_1,\ x_2y_2,\ x_3y_3,\ x_4y_4\\
2)&\quad x_1x_2,\ y_1y_2,\ z_1z_2\\
3)&\quad x_1y_2,\ x_2y_1,
\end{aligned}\]
in which the $x_i, y_i, z_i$ are real.

We combine this with the complex
\[4)\quad x_1z_1,\ x_2z_2,\]
which is azygetic with 1) and therefore can contain one and only one element from each of the pairs $x_3y_3, x_4y_4$, say $x_3$ and $x_4$. But since 4) is a real complex, there must be two further
\NFolio{2}{398}real double tangents $z_3, z_4$, so that complex 4) continues as follows:
\[4)\quad x_1z_1,\ x_2z_2,\ x_3z_3,\ x_4z_4.\]
$z_3$ and $z_4$ occur in neither 2) nor 1), and so must occur in 3).

Nor can they occur as a pair in 3), since $x_1, z_3, z_4$ are azygetic. From this we infer the following composition of complex 3), with $t_3, t_4$ two further real double tangents:
\[3)\quad x_1y_2,\ x_2y_1,\ z_3t_3,\ z_4t_4.\]

If we now consider the complex
\[5)\quad x_1z_3,\ y_2t_3\]
in place of complex 4), we can infer in just the same way that there is a fourth real pair $u_1u_2$ in complex 2), and this proves 5.

To sum up, we see that only four cases are possible for the reality of the double tangents of a real curve of the fourth order:

1) \emph{Four real syzygetic double tangents.}

2) \emph{Eight real double tangents}, forming four pairs of a Steiner complex.

3) \emph{Sixteen real double tangents}, forming four real pairs in each complex of a syzygetic triple of complexes.

4) \emph{Twenty-eight real double tangents.}

\WSec{2}{105}{Proof of the existence of the four cases.}{Proof of the existence of the four cases.}
In the preceding section we proved only that there can be no cases other than 1), 2), 3), and 4). It is now easy to show that all four cases really are possible, using the theorem in \Go{\Here-s-2-100}{\S~100}. By that theorem, from seven arbitrarily given straight lines we can derive \emph{by rational means} a curve of the fourth order for which the given lines form an Aronhold system, from which all the double tangents can be derived \emph{rationally}.

There may also be imaginary lines among the seven given lines, and the condition for the curve to be real
\NFolio{2}{399}(that is, for the coefficients in its equation to be real) is that the system we get by replacing each imaginary line by its conjugate must again be an Aronhold system of the same curve. For then the coefficients do not change when $i$ is replaced by $-i$.

The curve is therefore certainly real if the conjugate of each imaginary line in the given seven-system also occurs in it; the lines then form a \emph{real seven-system}.

Now such a real system can contain:

1) one real line and three pairs of conjugate imaginary lines;

2) three real lines and two pairs of conjugate imaginary lines;

3) five real lines and one pair of conjugate imaginary lines;

4) seven real lines.

We shall see that these four assumptions lead, in the same order, to the four cases listed in the preceding section.

The proof is very simple if we use the notation for the double tangents that we explained in \Go{\Here-s-2-99}{\S~99}, which lets us form the Steiner complexes directly from the notation.

1) In the first case we denote the seven given lines by
\[0,\ 1,\ 1',\ 2,\ 2',\ 3,\ 3',\]
and assume that $0$ is real and that $1$ and $1'$, $2$ and $2'$, $3$ and $3'$ are conjugate imaginary. The other 21 double tangents are then denoted by the symbols $[01], [01'], [11'], \dots$.

Following the rule in \Go{\Here-s-2-99}{\S~99}, we get the following two Steiner complexes:
\[\EqTo{e-2-105-1}\begin{aligned}
(1)&\quad 0[01],\ 1'[11'],\ 2[12],\ 2'[12'],\ 3[13],\ 3'[13']\\
(1')&\quad 0[01'],\ 1[11'],\ 2[1'2],\ 2'[1'2'],\ 3[1'3],\ 3'[1'3'].
\end{aligned}\]

The complex conjugate to \Go{\Here-e-2-105-1}{(1)} must contain the elements $0,1,2,2',3,3'$, so by \Go{\Here-s-2-98}{\S~98}, 7 it is identical to (1'), which also contains these six elements.

It follows that $[11']$ is real and that
\[\begin{aligned}
&{}[01]\quad [01']\\
&{}[12]\quad [1'2']\\
&{}[12']\quad [1'2]
\end{aligned}\]
\NFolio{2}{400}are conjugate pairs. Since we can interchange 1 with 2 and 3 in this argument, it follows that $0, [11'], [22'], [33']$ are real and all the other double tangents imaginary.

By \Go{\Here-s-2-99}{\S~99} we can easily form a Steiner complex containing the four real double tangents:
\[0[11'],\ [22'][33'],\ 1[01'],\ 1'[01],\ [23][2'3'],\ [23'][2'3].\]
We can also see from this that the complex contains two conjugate pairs and a conjugate double pair besides the real pairs.

This, then, is case 1) of the preceding section.

2) Let the seven given lines be
\[0,\ 1,\ 2,\ 3,\ 3',\ 4,\ 4',\]
with $0, 1, 2$ real, $3$ conjugate to $3'$ and $4$ conjugate to $4'$. We form three complexes:
\[\EqTo{e-2-105-0}\EqTo{e-2-105-3}\begin{aligned}
(0)&\quad 1[01],\ 2[02],\ 3[03],\ 3'[03'],\ 4[04],\ 4'[04']\\
(3)&\quad 0[03],\ 1[13],\ 2[23],\ 3'[33'],\ 4[34],\ 4'[34']\\
(3')&\quad 0[03'],\ 1[13'],\ 2[23'],\ 3[33'],\ 4[3'4],\ 4'[3'4'].
\end{aligned}\]

The complex conjugate to \Go{\Here-e-2-105-0}{(0)} contains $1, 2, 3, 3', 4, 4'$ and is therefore identical to \Go{\Here-e-2-105-0}{(0)}; that is, complex \Go{\Here-e-2-105-0}{(0)} is real. It follows that $[01], [02]$ are real, that $[03]$ is conjugate to $[03']$ and $[04]$ to $[04']$. We see further, in the same way, that \Go{\Here-e-2-105-3}{(3)} and (3') are conjugate complexes, and hence that $[33']$ is real and that $[34]$ and $[3'4']$, $[34']$ and $[3'4]$ are conjugate imaginary. Since we may permute 0, 1, 2 arbitrarily and may likewise interchange 3 and 4, we get the following list:

\emph{Real double tangents:}
\[0,\ 1,\ 2,\ [12],\ [20],\ [01],\ [33'],\ [44'].\]

\emph{Conjugate pairs:}
\[\begin{aligned}
3\ \ 4 &\quad [03][04][13][14][23][24][34][34']\\
3'\ 4' &\quad [03'][04'][13'][14'][23'][24'][3'4'][3'4].
\end{aligned}\]

The Steiner complex that contains four real pairs is in this case
\[0[12],\ 1[20],\ 2[01],\ [33'][44'],\ [34][3'4'],\ [34'][3'4],\]
and it contains two conjugate pairs in addition. This, then, is case 2) of \Go{\Here-s-2-104}{\S~104}.

\NFolio{2}{401}3) Let the given lines be
\[0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 5',\]
with 0, 1, 2, 3, 4 real and 5 and 5' conjugate imaginary. Consider the three complexes
\[\EqTo{e-2-105-0-2}\begin{aligned}
(0)\quad & 1\,[1\,0],\ 2\,[2\,0],\ 3\,[3\,0],\ 4\,[4\,0],\ 5\,[5\,0],\ 5'\,[5'\,0] \\
(5)\quad & 0\,[0\,5],\ 1\,[1\,5],\ 2\,[2\,5],\ 3\,[3\,5],\ 4\,[4\,5],\ 5'\,[5'\,5] \\
(5')\quad & 0\,[0\,5'],\ 1\,[1\,5'],\ 2\,[2\,5'],\ 3\,[3\,5'],\ 4\,[4\,5'],\ 5\ [5\,5'],
\end{aligned}\]
the first of which is real and the other two conjugate imaginary, and those derived from \Go{\Here-e-2-105-0-2}{(0)} by permuting 0, 1, 2, 3, 4. This gives us, just as above, the following result:

\emph{Real double tangents:}
\[\begin{aligned}
&0,\quad 1,\quad 2,\quad 3,\quad 4,\quad [0\,1],\ [0\,2],\ [0\,3] \\
&[0\,4]\ [1\,2],\ [1\,3]\ [1\,4],\ [2\,3],\ [2\,4],\ [3\,4],\ [5\,5'].
\end{aligned}\]

\emph{Conjugate pairs:}
\[\begin{aligned}
&5,\ [0\,5],\ [1\,5],\ [2\,5],\ [3\,5],\ [4\,5] \\
&5',\ [0\,5'],\ [1\,5'],\ [2\,5'],\ [3\,5'],\ [4\,5'],
\end{aligned}\]
and we find a syzygetic triple of complexes:
\[\begin{aligned}
&0,\quad 1,\quad [0\,2][1\,2],\ [0\,3][1\,3],\ [0\,4][1\,4\,],\ [0\,5][1\,5\,],\ [0\,5'][1\,5'] \\
&2,\quad 3,\quad [0\,2][0\,3],\ [1\,2][1\,3],\ [4\,2][4\,3\,],\ [2\,5][3\,5\,],\ [2\,5'][3\,5'] \\
&[0\,1],\ [2\,3],\ [0\,2][1\,3],\ [0\,3][1\,2],\quad 4\ \ [5\,5'],\quad 5\ \ [4\,5'],\quad 5'\ \ [4\,5],
\end{aligned}\]
in which each complex still contains four real pairs and an imaginary double pair. We can form several more such triples, however, since we may permute 0, 1, 2, 3, 4 arbitrarily. This is the third case of \Go{\Here-s-2-104}{\S~104}.

4) Finally, if we assume that all the elements of the given seven-system are real, the fact that all the other double tangents turn out to be real as well is an immediate consequence of their rational expression (\Go{\Here-s-2-100}{\S~100}).

This shows that all four cases of the preceding section can in fact occur. Whether the construction discussed here is the only possible one, in other words, whether every real curve of the fourth order has a real Aronhold system, is a question we must leave open.

\NFolio{2}{402}We should also point out here that the reality of a double tangent by no means implies that its points of contact are real, because these points of contact in turn depend on a quadratic equation. The real double tangents thus fall in turn into two kinds, those with real and those with imaginary points of contact. We shall not go further into the question of what possible cases can be distinguished here\footnote{Cf., on the whole question of the reality of the double tangents from the geometric point of view, Zeuthen, ``Sur les différentes formes des courbes planes du quatrième ordre''. Mathem. Ann., vol.~VII (1873).}.

\UnitStart{c-2-13}{2}{Chapter 13. General theory of the equation of the fifth degree.}{Volume II, Chapter 13}
\NextFolio{2}{403}\ChapterHead{Thirteenth Chapter.}{General theory of the equation of the fifth degree.}
\WSec{2}{106}{Statement of the question.}{Statement of the question.}
We saw in \Go{\Here-s-2-44}{\S~44} that beyond the question of the Galois group of an algebraic equation there is a further problem: to find the linear substitution group with the smallest possible number of dimensions to whose form problem the given equation can be reduced. For metacyclic equations, and in particular for the general equations of the $3^{\text{rd}}$ and $4^{\text{th}}$ degrees, this number of dimensions is 1, which is just what we mean when we say that these equations are solvable by radicals. The equations next to be examined, then, are those of the $5^{\text{th}}$ degree, and we shall see that solving the general equation of the $5^{\text{th}}$ degree leads to a binary linear substitution group, namely to the icosahedral problem.

But there is another question connected with this.

The general equation of the $5^{\text{th}}$ degree contains five coefficients that can be treated as independent variables, so a root of such an equation is an algebraic function of five variables. But simple linear substitutions already let us reduce the number of these variables. By a Tschirnhausen transformation, for example to the Jerrard form, we can even make the equation depend on just one variable coefficient (a \emph{parameter}); so, using equations that do not reach the $5^{\text{th}}$ degree, we can make a root of a general equation of the $5^{\text{th}}$ degree depend on an algebraic function of one variable.

\NFolio{2}{404}The question this leads us to, then, is how to reduce the solution of an algebraic equation whose coefficients depend on a certain number of variables to an equation with as few parameters as possible, and in particular under what circumstances and by what means we can reduce it to equations with just one parameter.

We therefore ask under what assumptions a \emph{general equation of the $n^{\text{th}}$ degree has resolvents with just one parameter.}

Let $x_0, x_1, \ldots, x_{n-1}$ be a system of $n$ independent variables, let
\Weq{}{1}{u = \Phi(x_0, x_1, \ldots, x_{n-1})}
be a rational function of these variables that the permutations of the \emph{alternating group} on the $n$ letters $x$ carry into the distinct functions
\Weq{e-2-106-2}{2}{u,\ u_1, u_2, \ldots u_{\nu-1},}
where $\nu$ may be equal to or less than the order of the alternating group, and let $z$ be a function of the variables $x$ that the alternating group leaves unchanged. The question is when there is a rational equation of the $\nu^{\text{th}}$ degree in $u$,
\Weq{e-2-106-3}{3}{F(u, z) = 0,}
that is identically satisfied by the $\nu$ functions \Go{\Here-e-2-106-2}{(2)}. The coefficients in \Go{\Here-e-2-106-3}{(3)} must be independent of the $x$ and hence must be pure numbers. For now we impose no restriction on the domain of rationality as far as numbers are concerned.

If $\nu > 1$, equation \Go{\Here-e-2-106-3}{(3)} is a resolvent of the equation of the $n^{\text{th}}$ degree whose roots are the $x$, and it depends on just the \emph{one parameter} $z$. We exclude the case $\nu = 1$.

\WSec{2}{107}{Lüroth's theorem.}{Lüroth’s theorem.}
First we must prove the following lemma\footnote{Lüroth, Mathematische Annalen, vol.~IX.}:

1. \emph{If $u, u_1, u_2, \ldots, u_{\nu-1}$ is a system of rational functions of one variable $t$, then there is a rational function of $u, u_1, \ldots, u_{\nu-1}$:}
\[\vartheta = \chi(u, u_1, \ldots, u_{\nu-1})\]
\NFolio{2}{405}\emph{such that $u, u_1, \ldots, u_{\nu-1}$ can be expressed rationally in terms of $\vartheta$ alone.}

To prove it, we set
\Weq{e-2-107-1}{1}{u = \dfrac{\varphi(t)}{\psi(t)}, \quad u_1 = \dfrac{\varphi_1(t)}{\psi_1(t)}, \quad \cdots, \quad u_{\nu-1} = \dfrac{\varphi_{\nu-1}(t)}{\psi_{\nu-1}(t)},}
taking $\varphi(t)$ and $\psi(t)$ to be integral functions of $t$ with no common divisor, and likewise for $\varphi_1(t)$ and $\psi_1(t)$, and so on. We may further assume that none of the functions $u, u_1, \ldots, u_{\nu-1}$ is constant. Alongside the variable $t$ we introduce a second variable $\tau$ and set:
\Weq{e-2-107-2}{2}{v = \dfrac{\varphi(\tau)}{\psi(\tau)}, \quad v_1 = \dfrac{\varphi_1(\tau)}{\psi_1(\tau)}, \quad \cdots, \quad v_{\nu-1} = \dfrac{\varphi_{\nu-1}(\tau)}{\psi_{\nu-1}(\tau)}.}

We now form the following integral functions of the two variables $t, \tau$, none of which vanishes identically:
\Weq{e-2-107-3}{3}{\begin{aligned}
\varphi(t)\,\psi(\tau) - \varphi(\tau)\,\psi(t) &= \Phi(t,\tau) = -\Phi(\tau,t)\\
\varphi_1(t)\,\psi_1(\tau) - \varphi_1(\tau)\,\psi_1(t) &= \Phi_1(t,\tau) = -\Phi_1(\tau,t)\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
\varphi_{\nu-1}(t)\,\psi_{\nu-1}(\tau) - \varphi_{\nu-1}(\tau)\,\psi_{\nu-1}(t) &= \Phi_{\nu-1}(t,\tau) = -\Phi_{\nu-1}(\tau,t).
\end{aligned}}

If we consider them as functions of $t$, they all vanish when $t = \tau$, so they have a greatest common divisor of at least the first degree in $t$, which we take to be of the $\mu^{\text{th}}$ degree:
\Weq{}{4}{R = R(t, \tau).}

This function $R$ is also rational in $\tau$, and if we arrange it so that $\tau$ occurs neither in the denominator nor in a superfluous factor, then $R(t, \tau)$ can at most change sign when $t$ and $\tau$ are interchanged. For the functions \Go{\Here-e-2-107-3}{(3)}, considered also as functions of both variables $t, \tau$, are divisible by $R(t, \tau)$ and, since they are alternating, by $R(\tau, t)$ (Vol. I, \Go{\Here-s-1-51}{\S~51}). Thus $R(t, \tau)$ is divisible by $R(\tau, t)$ and conversely, so they differ only by a constant factor, which must be $= \pm 1$, since interchanging $t$ and $\tau$ a second time restores the original function.

We can also prove that none of the functions \Go{\Here-e-2-107-3}{(3)}, considered as a function of $t$ (with $\tau$ indeterminate), contains a factor
\NFolio{2}{406}more than once, and that consequently $R\,(t, \tau)$ is not divisible by any square. For suppose that
\[\begin{aligned}
\Phi\,(t,\tau) &= \varphi\,(t)\,\psi\,(\tau) - \varphi\,(\tau)\,\psi\,(t) \\
\Phi'(t,\tau) &= \varphi'(t)\,\psi\,(\tau) - \varphi\,(\tau)\,\psi'(t),
\end{aligned}\]
as functions of $t$, had a common divisor $P$. Then $P$ would also have to divide
\[\psi'(t)\,\Phi - \psi(t)\,\Phi' = [\varphi\,(t)\,\psi'(t) - \psi\,(t)\,\varphi'(t)]\,\psi\,(\tau).\]
Thus $P$ would be a divisor of $\varphi\,(t)\,\psi'(t) - \psi\,(t)\,\varphi'(t)$, and so could be taken to be independent of $\tau$.

Now take two values $\tau_1, \tau_2$ of $\tau$ such that $\Phi\,(\tau_2, \tau_1)$ is nonzero. Then by \Go{\Here-e-2-107-3}{(3)}
\[\Phi\,(t,\tau_1)\,\varphi\,(\tau_2) - \Phi\,(t,\tau_2)\,\varphi\,(\tau_1) = \varphi\,(t)\,\Phi\,(\tau_2,\tau_1).\]

The left side is divisible by $P$, so $\varphi\,(t)$ and consequently $\psi\,(t)$ are also divisible by $P$, contrary to the assumption that these two functions have no common divisor.

It follows in passing that we must have $R\,(t,\tau) = -R\,(\tau,t)$, since $R$ is divisible by $t - \tau$ but not by $(t-\tau)^2$.

To form the function $R\,(t,\tau)$, we can find the greatest common divisor of the functions $\varphi_h(t) - v_h\,\psi_h(t)$. This shows that, apart from a factor independent of $t$, $R\,(t,\tau)$ can be expressed rationally in terms of $v, v_1, \ldots, v_{\nu-1}$. So if $a$ and $b$ are any two fixed numerical values, then
\Weq{e-2-107-5}{5}{\frac{R\,(a,\tau)}{R\,(b,\tau)} = \vartheta = \chi\,(v, v_1, \ldots, v_{\nu-1})}
is a rational function of $v, v_1, \ldots, v_{\nu-1}$. Here, with $\xi$ denoting a new variable,
\Weq{e-2-107-6}{6}{R\,(a,\xi) - \vartheta\,R\,(b,\xi) = X}
is of the $\mu^{\text{th}}$ degree in $\xi$.

Let $\tau$ be an arbitrary value, and let the roots of the equation $R\,(t,\tau) = 0$ be
\Weq{e-2-107-7}{7}{t = \tau, \tau', \tau'', \ldots,}
so that for each index $h$ the quantities
\[\Phi_h\,(\tau, \tau), \quad \Phi_h\,(\tau', \tau), \quad \Phi_h\,(\tau'', \tau), \ldots\]
vanish.

\NFolio{2}{407}If $\tau', \tau''$ are any two of these roots, it follows from \Go{\Here-e-2-107-3}{(3)} that
\[\begin{aligned}
\varphi_h\,(\tau')\,\psi_h\,(\tau) - \varphi_h\,(\tau)\,\psi_h\,(\tau') &= 0\\
\varphi_h\,(\tau'')\,\psi_h\,(\tau) - \varphi_h\,(\tau)\,\psi_h\,(\tau'') &= 0;
\end{aligned}\]
and from this, since $\psi_h\,(\tau)$ and $\varphi_h\,(\tau)$ cannot both vanish, we get
\[\varphi_h\,(\tau')\,\psi_h\,(\tau'') - \varphi_h\,(\tau'')\,\psi_h\,(\tau') = 0,\]
that is, if $\tau', \tau''$ are any two of the quantities \Go{\Here-e-2-107-7}{(7)}, then
\[\Phi_h\,(\tau', \tau'') = 0.\]

It follows that, apart from a factor independent of $t$, the $\nu$ functions $\Phi_h\,(t,\tau')$ have the same greatest common divisor as the functions $\Phi_h\,(t,\tau)$. The same holds for the functions $\Phi_h\,(t,\tau'')$, and so on; in other words, the equations
\[R\,(t,\tau) = 0, \quad R\,(t,\tau') = 0, \quad R\,(t,\tau'') = 0, \ldots\]
all have the same roots. Hence by \Go{\Here-e-2-107-5}{(5)}
\[\vartheta = \dfrac{R\,(a,\tau)}{R\,(b,\tau)} = \dfrac{R\,(a,\tau')}{R\,(b,\tau')} = \dfrac{R\,(a,\tau'')}{R\,(b,\tau'')} = \cdots,\]
so by \Go{\Here-e-2-107-6}{(6)} the $\mu$ values
\[\xi = \tau, \tau', \tau'', \ldots\]
are the roots of the equation $X = 0$. On the other hand, from $\Phi_h\,(\tau',\tau) = 0$, $\Phi_h\,(\tau'',\tau) = 0, \ldots$ it follows that
\[v_h = \dfrac{\varphi_h\,(\tau)}{\psi_h\,(\tau)} = \dfrac{\varphi_h\,(\tau')}{\psi_h\,(\tau')} = \dfrac{\varphi_h\,(\tau'')}{\psi_h\,(\tau'')} \cdots = \dfrac{1}{\mu}\,\sum\,\dfrac{\varphi_h\,(\tau)}{\psi_h\,(\tau)},\]
so $v_h$, as a symmetric function of the roots of \Go{\Here-e-2-107-6}{(6)}, can be expressed rationally in terms of the coefficients of this equation, that is, rationally in terms of $\vartheta$. If we interchange $t$ and $\tau$ once more, we get from \Go{\Here-e-2-107-1}{(1)} and \Go{\Here-e-2-107-2}{(2)} expressions of the form
\Weq{}{10}{\begin{aligned}
u &= f\,(\vartheta), \quad u_1 = f_1\,(\vartheta), \ldots, u_{\nu-1} = f_{\nu-1}(\vartheta)\\
\vartheta &= \chi\,(u, u_1, \ldots, u_{\nu-1}),
\end{aligned}}
in which $f, f_1, \ldots, f_{\nu-1}, \chi$ denote rational functions.

\WSec{2}{108}{Resolvents with one parameter.}{Resolvents with one parameter.}
We now return to our initial assumptions (\Go{\Here-s-2-106}{\S~106}) and use $u, u_1, \ldots, u_{\nu-1}$ to denote a system
\NFolio{2}{408}of rational functions of $x_0, x_1, \ldots, x_{n-1}$ that arise from one of them by the permutations of the alternating group and are roots of the equation
\Weq{e-2-108-1}{1}{F\,(u, z) = 0,}
in which $z$ is a rational function of the $x$ that the permutations of the alternating group leave unchanged.

We prove the following second lemma:

2. \emph{If the rational function $\Psi\,(u, u_1, \ldots, u_{\nu-1})$ vanishes identically when we replace}
\[x_0, x_1, \ldots, x_{n-1}\]
\emph{by certain rational functions of one variable $t$}
\Weq{e-2-108-2}{2}{x_h = \varphi_h\,(t),}
\emph{and if this substitution does not make $z$ independent of $t$, then $\Psi$ also vanishes identically as a function of the independent variables $x_0, x_1, \ldots, x_{n-1}$\Sic{2x276}.}

The Galois group of equation \Go{\Here-e-2-108-1}{(1)} over the field of rational functions of $z$ will consist of certain permutations of the roots $u, u_1, \ldots, u_{\nu-1}$. If we apply these permutations to the function $\Psi$ and form the product
\Weq{e-2-108-3}{3}{\Pi\,\Psi\,(u, u_1, \ldots, u_{\nu-1}) = f\,(z)}
of all the functions so obtained, we get a rational function $f\,(z)$ of $z$. Now if one of the factors of product \Go{\Here-e-2-108-3}{(3)} vanishes identically after substitution \Go{\Here-e-2-108-2}{(2)}, and $z$ is not independent of $t$, then $f\,(z)$ must be identically zero. Hence one of the factors of product \Go{\Here-e-2-108-3}{(3)} must also vanish identically as a function of the $x$. But if one of these factors is identically zero, all the other factors vanish too, since we may apply all the permutations of the Galois group to any rational equation among the $u$. This proves theorem 2.

Together with theorem 1, proved \Go{\Here-s-2-107}{in the preceding section}, this theorem gives the following result:

3. \emph{If $u, u_1, \ldots, u_{\nu-1}$ are the roots of an equation \Go{\Here-e-2-108-1}{(1)} depending on one parameter $z$, and if $u, u_1, \ldots, u_{\nu-1}, z$ are rational functions of the}
\NFolio{2}{409}\emph{independent variables $x_0, x_1, \ldots, x_{n-1}$, we can set}
\Weq{e-2-108-4}{4}{u = f(\vartheta),\ u_1 = f_1(\vartheta), \ldots, u_{\nu-1} = f_{\nu-1}(\vartheta),}
\emph{where $f, f_1, \ldots, f_{\nu-1}$ are rational functions of $\vartheta$ and}
\Weq{e-2-108-5}{5}{\vartheta = \chi(u, u_1, \ldots, u_{\nu-1}) = \psi(x_0, x_1, \ldots, x_{n-1})}
\emph{is a rational function of the $u$, or of the $x$.}

For by theorem 1, if we first replace $x_0, x_1, \ldots, x_{n-1}$ by rational functions of one variable $t$ without making $z$ independent of $t$, we can express the functions $u_h$ by formulas \Go{\Here-e-2-108-4}{(4)} and \Go{\Here-e-2-108-5}{(5)}. The relations
\[u_h = f_h(\vartheta) = f_h[\chi(u, u_1, \ldots, u_{\nu-1})]\]
are then satisfied identically in $t$, so by theorem 2 they must also be identities in the variables $x$, as was to be proved.

4. \emph{If each of two variables $\vartheta, \vartheta_1$ is a rational function of the other, then they are linear functions of one another.}

To prove this, suppose that
\Weq{e-2-108-6}{6}{\vartheta = \frac{\varphi(\vartheta_1)}{\psi(\vartheta_1)},\ \vartheta_1 = \frac{\varphi_1(\vartheta)}{\psi_1(\vartheta)},}
and take $\varphi, \psi$ to be two integral functions with no common divisor, and likewise for $\varphi_1, \psi_1$. If we arrange the second of equations \Go{\Here-e-2-108-6}{(6)} in the form $\varphi_1(\vartheta) - \vartheta_1\psi_1(\vartheta) = 0$ by powers of $\vartheta$, it will take the form
\[a_0\vartheta^m + a_1\vartheta^{m-1} + \cdots + a_{m-1}\vartheta + a_m = 0,\]
in which the coefficients $a_0, a_1, \ldots, a_m$ are \emph{integral linear functions} of $\vartheta_1$. If we substitute for $\vartheta$ its value from the first of equations \Go{\Here-e-2-108-6}{(6)}, we get the following identity in $\vartheta_1$:
\[a_0\varphi^m + a_1\varphi^{m-1}\psi + \cdots + a_{m-1}\varphi\psi^{m-1} + a_m\psi^m = 0.\]

Thus $a_0\varphi^m$ must be divisible by $\psi$, and since $\varphi$ and $\psi$ are assumed to be relatively prime, $a_0$ must be divisible by $\psi$, so $\psi$ is constant or linear. Likewise we conclude that $\varphi$ must be constant or linear, and since the two
\NFolio{2}{410}functions cannot both be constant, theorem 4 follows from \Go{\Here-e-2-108-6}{(6)}.

We apply this theorem to the function $\vartheta$ in 3. If we apply any permutation of the alternating group to the variables $x$, the functions $u, u_1, \ldots, u_{\nu-1}$ are also permuted. By \Go{\Here-e-2-108-5}{(5)} this permutation carries $\vartheta$ into another function $\vartheta_1$ that can be expressed rationally in terms of $\vartheta$ by \Go{\Here-e-2-108-4}{(4)}. But $\vartheta$ can just as well be expressed rationally in terms of $\vartheta_1$, since we can replace $\vartheta$ by $\vartheta_1$ in theorem 3, and since $\vartheta$ too arises from $\vartheta_1$ by a permutation of the alternating group. Thus by 4, $\vartheta$ and $\vartheta_1$ are \emph{linear functions} of one another. This gives the following result:

5. \emph{If a general equation of the $n^{\text{th}}$ degree has a resolvent with one parameter, there is a rational function $\vartheta$ of $n$ variables $x$ that the permutations of the alternating group carry into a linear function of itself}
\Weq{}{7}{\chi(\vartheta) = \frac{a\vartheta + b}{c\vartheta + d},}
\emph{in which $a, b, c, d$ are constants, that is, numbers.}

\WSec{2}{109}{Group of the resolvents with one parameter.}{Group of the resolvents with one parameter.}
By theorem 3, the function $\vartheta$ that occurs in theorem 5 of the preceding section is itself a root of a resolvent with \emph{one parameter} $\Phi(\vartheta, z) = 0$. Since each root can be expressed rationally in terms of any other, this equation is a normal equation, and its Galois group is isomorphic to the group of linear substitutions $\chi(\vartheta)$ in theorem 5. Now we can apply all the permutations of the alternating group $A$ of the variables $x$ to the identity $\Phi(\vartheta, z) = 0$, leaving $z$ unchanged while $\vartheta$ passes into every other root of $\Phi$. Thus the group of linear substitutions $\chi(\vartheta)$, that is, the Galois group of the equation
\NFolio{2}{411}$\Phi$, is isomorphic, simply or multiply, to the alternating permutation group on $n$ digits. Let the group of linear substitutions $\chi(\vartheta)$ be denoted by $L$. Since it is finite, it must be identical to one of the polyhedral groups considered in the seventh chapter.

To simplify matters, we use the theorem proved in \Go{\Here-s-2-51}{\S~51}, 2, by which the group $L$ can be transformed so that any chosen substitution of $L$ other than the identity becomes a multiplication. But transforming the group $L$ amounts to replacing $\vartheta$ by a linear function of $\vartheta$ that has the same property as the original function $\vartheta$.

If we denote by $\vartheta_\pi$ the function of the variables $x_0, x_1, \ldots, x_{n-1}$ that comes from $\vartheta$ on applying the permutation $\pi$, we can therefore choose $\vartheta$ so that for a fixed but arbitrary permutation $\pi$ we have
\[\vartheta_\pi = \varepsilon\vartheta.\]
If we apply $\pi$ repeatedly, it follows that
\[\vartheta_{\pi^2} = \varepsilon^2\vartheta,\ \vartheta_{\pi^3} = \varepsilon^3\vartheta, \ldots,\]
so if $p$ is the order of the permutation $\pi$, then $\varepsilon$ is a $p^{\text{th}}$ root of unity.

First, if $n = 3$, the alternating group consists of the powers of the cyclic permutation $\gamma = (0, 1, 2)$. We may assume that the corresponding substitution $\chi(\vartheta)$ is multiplicative, so that $\vartheta_\gamma = \varepsilon\vartheta$, where $\varepsilon$ is a third root of unity. Hence $\vartheta^3$ is an alternating (or symmetric) function. As our resolvent with one parameter we therefore get the pure equation
\[\vartheta^3 = z,\]
where $z$ is an alternating function. We can take, for example, the Lagrange resolvent $x_0 + \varepsilon x_1 + \varepsilon^2 x_2$ for $\vartheta$, and we get the familiar reduction of the cubic equation to a pure equation (Vol. I, \Go{\Here-s-1-159}{\S~159}).

We turn to the case $n = 4$, where the alternating group $A$ contains the permutations
\[1,\ \alpha_1 = (0, 1)(2, 3),\ \alpha_2 = (0, 2)(1, 3),\ \alpha_3 = (0, 3)(1, 2),\]
which form a four-group $B$. Besides these,
\NFolio{2}{412}$A$ contains eight cyclic permutations of three digits each, $\gamma = (0, 1, 2) \ldots$, and $A$ can be represented as follows:
\[A = B + B\gamma + B\gamma^2.\]

We may take one permutation $\alpha$ and one permutation $\gamma$ as generators of the group. For if, for example,
\[\gamma = (0, 1, 2),\ \alpha_1 = (0, 1)(2, 3),\]
then
\Weq{}{1}{\alpha_1\gamma\alpha_1 = \gamma' = (0, 3, 1),}
and the whole group $A$ can be derived from $(0, 1, 2), (0, 3, 1)$ (Vol. I, \Go{\Here-s-1-153}{\S~153}, 7).

We can likewise take $\gamma$ and $\gamma'$ as generators of $A$. In particular,
\Weq{}{2}{\gamma'\gamma\gamma' = \alpha_1.}

We choose $\vartheta$ so that the permutation $\gamma$ corresponds to a multiplication $\varepsilon\vartheta$, where, since $\gamma$ is of order 3, $\varepsilon$ is a third root of unity. We set
\Weq{}{3}{\vartheta = \frac{\varphi(x_0, x_1, x_2, x_3)}{\psi(x_0, x_1, x_2, x_3)},}
taking $\varphi, \psi$ to be two integral functions of the four variables $x$ with no common divisor.

It follows from the identity
\[\frac{\varphi_\gamma}{\psi_\gamma} = \varepsilon\,\frac{\varphi}{\psi}\]
that we must have
\Weq{e-2-109-4}{4}{\varphi_\gamma = \varepsilon_1\varphi,\ \psi_\gamma = \varepsilon_2\psi,\Sic{2x277}}
where $\varepsilon_1, \varepsilon_2$ are likewise third roots of unity.

We apply one of the permutations $\alpha$ to $\vartheta$, and from $\vartheta_\alpha = \chi(\vartheta)$ we get
\Weq{e-2-109-5}{5}{\frac{\varphi_\alpha}{\psi_\alpha} = \frac{a\varphi + b\psi}{c\varphi + d\psi}.}

Now $\varphi, \psi$ have no common divisor, so the same is true of $a\varphi + b\psi$ and $c\varphi + d\psi$, and likewise of $\varphi_\alpha, \psi_\alpha$. Thus in identity \Go{\Here-e-2-109-5}{(5)} the numerator must equal the numerator and the denominator the denominator, at least up to a constant factor. We can absorb this constant factor into the constants $a, b, c, d$, giving
\Weq{}{6}{\varphi_\alpha = a\varphi + b\psi,\ \psi_\alpha = c\varphi + d\psi.}

\NFolio{2}{413}If we take $\alpha=\alpha_1$ and $\alpha=\alpha_2$ here and write $\varphi_{\alpha_1}=\varphi_1$, $\varphi_{\alpha_2}=\varphi_2$ for short, we can eliminate $\psi$ from the two equations
\[\varphi_1 = a_1\varphi + b_1\psi, \quad \varphi_2 = a_2\varphi + b_2\psi\]
and get an equation of the form:
\Weq{e-2-109-7}{7}{h\varphi + h_1\varphi_1 + h_2\varphi_2 = 0,}
where $h$, $h_1$, $h_2$ are constants, at least two of which are nonzero. We can now apply the permutations $\alpha_1$, $\alpha_2$ to identity \Go{\Here-e-2-109-7}{(7)}, and, since $\alpha_1\alpha_2 = \alpha_2\alpha_1 = \alpha_3$, $\alpha_1\alpha_1 = 1$, $\alpha_2\alpha_2 = 1$, we get
\[\begin{array}{l|l}
h\varphi + h_1\varphi_1 + h_2\varphi_2 = 0 & h,\\
h\varphi_1 + h_1\varphi + h_2\varphi_3 = 0 & h_1,\\
h\varphi_2 + h_1\varphi_3 + h_2\varphi = 0 & -h_2.
\end{array}\]
Multiplying by the factors written alongside and adding then gives:
\Weq{}{8}{(h^2 + h_1^2 - h_2^2)\varphi + 2hh_1\varphi_1 = 0.}

Thus if $h$ and $h_1$ are nonzero, $\varphi$ and $\varphi_1$ differ only by a constant factor (which must be $=\pm 1$, since $\alpha_1$ is of the $2^{\text{nd}}$ order). But if $h$ or $h_1=0$, then \Go{\Here-e-2-109-7}{(7)} gives $\varphi_1=\pm\varphi_2$ or $\varphi=\pm\varphi_2$, and applying $\alpha_1$ to the first equation gives $\varphi=\pm\varphi_3$. In any case, then, \emph{one of the relations} holds:
\Weq{}{9}{\varphi = \pm\varphi_1, \quad \varphi = \pm\varphi_2, \quad \varphi = \pm\varphi_3.}

Since we can take any of the pairs $\gamma,\alpha_1$, $\gamma,\alpha_2$, or $\gamma,\alpha_3$ as generating elements of the group $A$, this result, together with \Go{\Here-e-2-109-4}{(4)}, gives the theorem:

1. \emph{The function $\varphi$ has the property that every permutation of the alternating group changes it only by a constant factor.}

The very same argument applies to $\psi$ and therefore also to the quotient $\vartheta$ of the two functions. Thus for every permutation $\pi$ of the alternating group,
\Weq{e-2-109-10}{10}{\vartheta_\pi = \varepsilon\vartheta.}

Here, if $\pi$ is one of the cyclic permutations $\gamma$, then $\varepsilon$ is a third root of unity. But there is a further conclusion: since all the permutations $\pi$ can be composed from $\gamma$, $\gamma'$,
\NFolio{2}{414}the constant $\varepsilon$ in \Go{\Here-e-2-109-10}{(10)} is \emph{always} a third root of unity. If $\pi$ is one of the $\alpha$, then $\varepsilon$ is also a second root of unity, so it must be $=1$. We infer the theorem:

2. \emph{The function $\vartheta$ remains unchanged under the permutations of the four-group $B$\Sic{2x278}.}

The third power of $\vartheta$ admits the permutations of the alternating group, so $\vartheta$ is a root of a pure cubic equation $\vartheta^3 = z$. This, then, is the resolvent $\Phi(\vartheta,z) = 0$, which in this case is a \emph{partial resolvent} (Vol. I, \Go{\Here-s-1-161}{\S~161}).

From these considerations the following theorem, which it has been our aim throughout to prove, follows without difficulty:

3. \emph{A general equation of degree higher than the $4^{\text{th}}$ has no resolvents with one parameter.}

For if $n$ is greater than 4, we can apply theorem 2 by considering $\vartheta$ as a function of any four of the variables $x$. It follows that $\vartheta$ remains unchanged when any pair of transpositions is made among the variables. Since the entire alternating group can be composed from pairs of transpositions (Vol. I, \Go{\Here-s-1-153}{\S~153}, 8), it follows that $\vartheta$ remains unchanged by the alternating group altogether, and is therefore an alternating or a symmetric function. $\Phi(\vartheta,z) = 0$ reduces to the identity $\vartheta = z$ and is not a resolvent.

We add that if we replace the alternating group by the symmetric group, this theorem holds a fortiori.

The theorem whose proof we have worked out here was first stated by Kronecker, who did not publish a proof. The first proof was given by F. Klein and was then simplified further by Gordan\footnote{F. Klein, Vorlesungen über das Ikosaëder. Gordan's proof, which our presentation follows in its main outlines, is in vol.~29 of Mathematische Annalen (1887).}.

\NextFolio{2}{415}\WSec{2}{110}{The icosahedral equation.}{The icosahedral equation.}
The result of these considerations is, to begin with, a negative one as far as general equations of degree higher than the $4^{\text{th}}$ are concerned. We cannot reduce the general equation of the $5^{\text{th}}$ degree to an equation with \emph{one} parameter by forming rational resolvents. If we are not yet willing to give up this goal, there is nothing left but to stop treating the variables $x_0, x_1, \ldots, x_{n-1}$ as entirely independent and to allow certain equations to hold among them. To be sure, we are then no longer dealing with the general equation of the degree in question, but with a more special one whose coefficients are not independent of one another, and a second question arises: how and by what irrational functions can the general equation be reduced to this special one? If we can do this by equations of lower degree, for example by square roots, we will at least have reduced the problem.

We now assume, then, that the variables $x_0, x_1, \ldots, x_{n-1}$ are connected by an arbitrary number of relations
\Weq{e-2-110-1}{1}{A(x_0, x_1, \ldots, x_{n-1}) = 0, \quad B(x_0, x_1, \ldots, x_{n-1}) = 0, \ldots,}
in which $A, B, \ldots$ are rational functions of the $x$, such in their number and mutual dependence that the values of the $x$ are not fixed numerically but are still variable. We also take as our starting point a permutation group $\mathfrak{A}$ of the $x_0, x_1, \ldots, x_{n-1}$, and count the functions of the $x$ that admit the permutations of $\mathfrak{A}$, and only these, as rational, so that $\mathfrak{A}$ is the Galois group of the equation whose roots are the $x_0, x_1, \ldots, x_{n-1}$. \emph{The relations \Go{\Here-e-2-110-1}{(1)} must then be such that they too admit the permutations of $\mathfrak{A}$}.

Under these assumptions we ask whether it is possible to choose two rational functions $u, z$ of $x_0, x_1, \ldots, x_{n-1}$ so that an equation
\Weq{e-2-110-2}{2}{F(u, z) = 0}
\NFolio{2}{416}holds between them that is satisfied for all values of the $x$ satisfying relations \Go{\Here-e-2-110-1}{(1)}, and in which $z$, still taking relations \Go{\Here-e-2-110-1}{(1)} into account, remains unchanged when the $x$ are subjected to the permutations of the group $\mathfrak{A}$. The function $u$ is to pass under these permutations into $\nu$ distinct functions
\Weq{e-2-110-3}{3}{u, u_1, \ldots, u_{\nu-1},}
so that the quantities \Go{\Here-e-2-110-3}{(3)} are the roots of equation \Go{\Here-e-2-110-2}{(2)} and, if $\nu > 1$, \Go{\Here-e-2-110-2}{(2)} is a resolvent of the equation for the $x$.

At this level of generality we have as yet no point from which to attack the problem. We therefore add a further restrictive assumption, namely: \emph{It must be possible to substitute rational functions of one variable $t$ for the $x_h$}
\Weq{e-2-110-4}{4}{x_h = \varphi_h(t),}
\emph{so that relations \Go{\Here-e-2-110-1}{(1)} are satisfied identically and at the same time $z$ does not become independent of $t$}\footnote{If we take the $x$ and the $u$ to be the coordinates of points $X$ and $U$ in spaces of $n$ and $\nu$ dimensions, then relations \Go{\Here-e-2-110-1}{(1)} determine a manifold of fewer than $n$ dimensions for $x$. To each point $X$ there corresponds a point $U$, and to the totality of the $X$ there corresponds, by \Go{\Here-e-2-110-2}{(2)}, a manifold of the $U$ of one dimension (a curve). Our assumption is that this is what is called a rational or unicursal curve, or (in the language of function theory) a curve of genus zero.}.

To give an example at once, which we shall look at in detail later, take five variables $x_0, x_1, x_2, x_3, x_4$ satisfying the conditions
\Weq{e-2-110-5}{5}{\sum x = 0, \quad \sum x^2 = 0,}
and hence forming the roots of a \emph{principal equation} of the $5^{\text{th}}$ degree (Vol. I, \Go{\Here-s-1-54}{\S~54}). That our assumption holds in this case is shown by the expression in Vol. I, \Go{\Here-e-1-74-4}{\S~74, (4)}:
\[y = t_3 F_0 + t_2(\alpha_2 F_1 + \alpha_1 F_2 + \alpha_0 F_3),\]
which, with the choices specified there, satisfies conditions \Go{\Here-e-2-110-5}{(5)} for all values of the ratio $t = t_2 : t_3$ when substituted for the $x$.

\NFolio{2}{417}It is also shown there how the general equation of the $5^{\text{th}}$ degree can be transformed into one that meets these assumptions.

Under assumption \Go{\Here-e-2-110-4}{(4)}, the fact that relations \Go{\Here-e-2-110-1}{(1)} hold does not affect the conclusions of \Go{\Here-s-2-108}{\S~108}, and we then have the following theorems.

Let $x_0, x_1, \ldots, x_{n-1}$ be a system of variables subject to the relations $A=0$, $B=0$, \ldots{} but otherwise independent, and let $\mathfrak{A}$ be a permutation group of the $x$ whose permutations leave the functions $A, B, \ldots$ unchanged.

\emph{If the equation whose roots are the quantities $x$ is to have a resolvent}
\Weq{e-2-110-6}{6}{F(u,z) = 0}
\emph{that contains, besides numerical coefficients, only one parameter, a function of the $x$ left unchanged by the group $\mathfrak{A}$, then there must exist a function $\vartheta$ of the variables $x_0, \ldots, x_{n-1}$ that undergoes linear substitutions under the permutations $\alpha$ of $\mathfrak{A}$ (taking account of the relations $A=0$, $B=0$, \ldots)}
\Weq{e-2-110-7}{7}{\vartheta_\alpha = \dfrac{a\vartheta+b}{c\vartheta+d},}
\emph{in which $a, b, c, d$ are numerical coefficients. The roots of equation \Go{\Here-e-2-110-6}{(6)} can be expressed rationally in terms of $\vartheta$, and hence $\vartheta$ too is a root of an equation with one parameter}
\Weq{e-2-110-8}{8}{\Phi(\vartheta, z) = 0.}

If \Go{\Here-e-2-110-6}{(6)} is a total resolvent, as is always the case when the group $\mathfrak{A}$ is simple, then the $x$ too can be expressed rationally in terms of $\vartheta$ and the functions belonging to the group $\mathfrak{A}$.

So far, then, the results agree completely with those of \Go{\Here-s-2-108}{\S~108}.

But the restriction we ran into in \Go{\Here-s-2-109}{\S~109} need not apply here, since we can no longer infer from the equality of two fractional functions that their numerators and denominators agree, as we could when the variables were entirely independent.

The linear substitutions \Go{\Here-e-2-110-7}{(7)} form a group $P$ that is isomorphic, simply or multiply, to $\mathfrak{A}$ and must be identical to one of our
\NFolio{2}{418}\emph{polyhedral groups}. We will look more closely only at the most interesting case, in which $P$ is the \emph{icosahedral group}, which moreover we can take in normal form (\Go{\Here-s-2-58}{\S~58}) without loss of generality.

For this group we derived the three fundamental forms in \Go{\Here-s-2-60}{\S~60}. If we denote their variables by $y_1, y_2$, they are the three homogeneous functions of the $12^{\text{th}}$, $20^{\text{th}}$, and $30^{\text{th}}$ degrees:
\Weq{}{9}{\begin{aligned}
f(y) &= y_1 y_2 (y_1^{10} + 11 y_1^5 y_2^5 - y_2^{10}) \\
H(y) &= -y_1^{20} - y_2^{20} + 228 (y_1^{15} y_2^5 - y_2^{15} y_1^5) - 494 y_1^{10} y_2^{10} \\
T(y) &= y_1^{30} + y_2^{30} + 522 (y_1^{25} y_2^5 - y_1^5 y_2^{25}) - 10005 (y_1^{20} y_2^{10} + y_2^{20} y_1^{10}),
\end{aligned}}
between which the further relation
\Weq{e-2-110-10}{10}{T^2 + H^3 = 1728 f^5}
holds.

If, in the quotient $T^2 : f^5$, we substitute for the ratio $y_1 : y_2$ any of the 60 values $\vartheta_\alpha$ that arise from $\vartheta$ under the icosahedral substitutions, the quotient always takes the same value. Thus it can be expressed rationally in terms of the coefficients of equation \Go{\Here-e-2-110-8}{(8)}, that is, rationally in terms of $z$. We can simply set it equal to $z$, giving resolvent \Go{\Here-e-2-110-8}{(8)} the form
\Weq{e-2-110-11}{11}{T^2 - zf^5 = 0,}
which by \Go{\Here-e-2-110-10}{(10)} is equivalent to
\[H^3 - (1728 - z) f^5 = 0.\]
This equation is homogeneous in $y_1, y_2$ and of the $60^{\text{th}}$ degree, and if we set $y_2 = 1$, its 60 roots are $y_1 = \vartheta_\alpha$. It is the \emph{icosahedral equation}, which was defined in \Go{\Here-s-2-60}{\S~60} and which, written out in form \Go{\Here-e-2-110-11}{(11)}, reads:
\[(\vartheta^{30} + 522 \vartheta^{25} - 10005 \vartheta^{20} - 10005 \vartheta^{10} - 522 \vartheta^5 + 1)^2 = z \vartheta^5 (\vartheta^{10} + 11 \vartheta^5 - 1)^5.\]

The problem as we have now framed it thus comes down to this question:

\emph{Which equations can be solved by the icosahedral equation?}

\NextFolio{2}{419}\WSec{2}{111}{The resolvents of the icosahedral equation.}{The resolvents of the icosahedral equation.}
The way we framed the problem at the end of the preceding section leads us to ask about the various resolvents of the icosahedral equation. To each divisor of the icosahedral group there corresponds such a resolvent, whose degree equals the index of the divisor and so is always a divisor of 60. Now the icosahedral group contains (\Go{\Here-s-2-59}{\S~59}):

\begin{center}\begin{tabular}{@{}ll c l@{}}
1) Tetrahedral groups (\Go{\Here-s-2-56}{\S\,56}): & Resolvents & of the $5$th & degree \\
2) Dihedral groups $D_5$ (\Go{\Here-s-2-55}{\S\,55}): & \dito{} & of the $6$th & \dito{} \\
3) Dihedral groups $D_3$: & \dito{} & of the $10$th & \dito{} \\
4) Cyclic groups $C_5$: & \dito{} & of the $12$th & \dito{} \\
5) Four-groups $D_2$: & \dito{} & of the $15$th & \dito{} \\
6) Cyclic groups $C_3$: & \dito{} & of the $20$th & \dito{} \\
7) Cyclic groups $C_2$: & \dito{} & of the $30$th & \dito{} \\
\end{tabular}\end{center}

Since the icosahedral group is simple, all these equations are \emph{total resolvents} of one another; we shall limit ourselves here to the most important of them.

The resolvents of lowest degree, namely the $5^{\text{th}}$ degree, are those belonging to the tetrahedral group.

To find them, we must look for a function of $\vartheta$ that the substitutions of the tetrahedral group leave unchanged but that is five-valued in the icosahedral group.

We take the icosahedral group in the normal form set out in \Go{\Here-e-2-58-22}{\S~58, (22)}, and pick out the tetrahedral group $Q$ it contains (\Go{\Here-s-2-59}{\S~59}), which we constructed over the four-group
\Weq{}{1}{1, \psi, \chi, \psi\chi,}
where, if $\varepsilon$ is an imaginary fifth root of unity, $\psi$ and $\chi$ have the following meanings:
\Weq{}{2}{\psi(x) = \dfrac{-1}{x}, \quad \chi(x) = \dfrac{\omega x+1}{x-\omega}, \quad \omega = \varepsilon + \varepsilon^{-1}.}

If we set $\Theta(x) = \varepsilon x$, the whole icosahedral group is given by
\Weq{}{3}{P = Q + Q\Theta + Q\Theta^2 + Q\Theta^3 + Q\Theta^4,}
and
\Weq{}{4}{Q_h = \Theta^{-h} Q \Theta^h}
are the tetrahedral groups conjugate to $Q$.

\NFolio{2}{420}In \Go{\Here-s-2-56}{\S~56} we met two forms $f$ and $H$ of the $6^{\text{th}}$ and $8^{\text{th}}$ degrees that the tetrahedral substitutions leave absolutely unchanged when taken in homogeneous form and with determinant 1. Of course we cannot use these forms just as they are given there, since the tetrahedral group was assumed there to be in a different form. But we can find the first of these forms quite simply if we recall that its roots were the twofold poles of the tetrahedral group, that is, the roots of the three equations
\[x = \psi(x), \quad x = \chi(x), \quad x = \psi\chi(x),\]
or
\[x^2 + 1 = 0, \quad x^2 - 2\omega x - 1 = 0, \quad \omega x^2 + 2x - \omega = 0;\]
so by using the relation
\[\omega^2 + \omega = 1\]
we get the equation for the twofold poles:
\[(x^2+1)(x^4+2x^3-6x^2-2x+1) = 0.\]

So the tetrahedral form of the $6^{\text{th}}$ degree that we are looking for is, in the homogeneous variables $x_1, x_2$,
\Weq{}{5}{t(x_1,x_2) = x_1^6 + 2x_1^5x_2 - 5x_1^4x_2^2 - 5x_1^2x_2^4 - 2x_1x_2^5 + x_2^6.}

The second tetrahedral form we are looking for is the Hessian determinant of this one.

If we set
\[\tilde\omega(x_1,x_2) = \dfrac{1}{5^2 \cdot 4^2} \left\{ t''(x_1,x_1)\, t''(x_2,x_2) - [t''(x_1,x_2)]^2 \right\},\]
a simple calculation gives
\Weq{e-2-111-6}{6}{\tilde\omega(x_1,x_2) = -(x_1^8+x_2^8) + (x_1^7x_2 - x_1x_2^7) - 7(x_1^6x_2^2+x_1^2x_2^6) - 7(x_1^5x_2^3-x_1^3x_2^5).}

We also give the three icosahedral forms of the $12^{\text{th}}$, $20^{\text{th}}$, and $30^{\text{th}}$ degrees, which, of course, are likewise left unchanged by the tetrahedral substitutions (\Go{\Here-s-2-60}{\S~60}):
\Weq{}{7}{f(x_1,x_2) = x_1x_2(x_1^{10}+11x_1^5x_2^5-x_2^{10}),}
\Weq{e-2-111-8}{8}{\Tight H(x_1,x_2) = -(x_1^{20}+x_2^{20}) + 228(x_1^{15}x_2^5-x_1^5x_2^{15}) - 494x_1^{10}x_2^{10},}
\Weq{}{9}{\Tight T(x_1,x_2) = (x_1^{30}+x_2^{30}) + 522(x_1^{25}x_2^5-x_1^5x_2^{25}) - 10005(x_1^{20}x_2^{10}+x_2^{20}x_1^{10}).}

\NFolio{2}{421}If we form functions of $x_1:x_2$ from these invariant forms of the tetrahedron and set $\vartheta = x_1:x_2$, we get functions that the linear fractional substitutions of the tetrahedron leave unchanged and that are therefore roots of $5^{\text{th}}$-degree resolvents of the icosahedral equation. We get the icosahedral equation itself in two forms by setting
\Weq{e-2-111-10}{10}{H^3 = zf^5,\quad T^2 = z_1f^5,\quad z + z_1 = 1728,}
and the resolvents depend rationally on $z$.

If for the moment we let $\varphi(x_1, x_2)$ denote any absolutely invariant form of the tetrahedron, then any of the substitutions $Q\Theta$ carries this form into
\Weq{e-2-111-11}{11}{\varphi_\varepsilon = \varphi(\varepsilon^{-2}x_1,\ \varepsilon^2x_2),}
and this function is left unchanged by the substitutions of the group $\Theta^{-1}Q\Theta$.

\emph{It follows that any symmetric function of the five forms $\varphi_\varepsilon$ is an invariant of the icosahedral group and can therefore be expressed in terms of the fundamental forms $f, H, T$ by the theorem in \Go{\Here-s-2-61}{\S~61}.}

This theorem lets us calculate the resolvents relatively easily.

The simplest functions we can use as roots of resolvents are
\Weq{e-2-111-12}{12}{r = \frac{t^2}{f},\quad u = \frac{f^2t}{T},\quad v = \frac{f\tilde\omega}{H}.}

First note that the symmetric fundamental functions of the five functions $t_\varepsilon$ are icosahedral invariants of degrees $6,12,18,24,30$\Sic{2x279}. Since degrees $6, 18$ do not occur among these invariants, the theorems in \Go{\Here-s-2-61}{\S~61} give an equation of the form
\Weq{}{13}{t^5 + aft^3 + bf^2t + cT = 0,}
where $a, b, c$ are numerical coefficients. To determine them, we let $S(\varphi)$ denote the sum of the five functions $\varphi_\varepsilon$ in \Go{\Here-e-2-111-11}{(11)} and $\Pi(\varphi)$ their product, and get from Newton's formulas (Vol. I, \Go{\Here-s-1-42}{\S~42}):
\Weq{e-2-111-14}{14}{af = -\tfrac{1}{2}S(t^2),\quad bf^2 = \tfrac{1}{2}a^2f^2 - \tfrac{1}{4}S(t^4),\quad cT = -\Pi(t).}

In the sums $S(\varphi)$, the only terms $x_1^h x_2^k$ with nonzero coefficients are those for which $h - k$ is divisible by 5. We therefore get $a, b, c$ by equating the
\NFolio{2}{422}coefficients of $x_1^{11}x_2,\Br \ x_1^{22}x_2^2,\Br \ x_1^{30}$ on the two sides of equations \Go{\Here-e-2-111-14}{(14)}, and so find the relation
\Weq{e-2-111-15}{15}{t^5 - 10ft^3 + 45f^2t - T = 0,}
or, equivalently,
\Weq{e-2-111-16}{16}{t^2(t^4 - 10ft^2 + 45f^2)^2 - T^2 = 0.}

From \Go{\Here-e-2-111-16}{(16)} and \Go{\Here-e-2-111-15}{(15)}, then, we get by \Go{\Here-e-2-111-10}{(10)} and \Go{\Here-e-2-111-12}{(12)} the equations of the $5^{\text{th}}$ degree for $r$ and for $u$:
\Weq{}{17}{r(r^2 - 10r + 45)^2 = z_1,}
\Weq{}{18}{\Tight u^5 - \frac{10u^3}{z_1} + \frac{45u}{z_1^2} - \frac{1}{z_1^2} = 0.}

Under the substitution
\Weq{}{19}{y = -\frac{1}{3u},\quad z_1 = 27\gamma,}
the latter of these equations takes the form
\Weq{}{20}{y^5 + 15y^4 - 10\gamma y^2 + 3\gamma^2 = 0,}
which we already met in \Go{\Here-s-1-75}{\S~75} of Vol. I as a normal form of the equation of the $5^{\text{th}}$ degree.

\WSec{2}{112}{The principal resolvent of the fifth degree.}{The principal resolvent of the fifth degree.}
If we use the functions $u, v$ together, we can derive a family of resolvents that have the form of the principal equation of the $5^{\text{th}}$ degree and can be made to agree directly with any given principal equation of the $5^{\text{th}}$ degree\footnote{Kiepert, Göttinger Nachrichten 1878. Crelle's Journal, vol.~87. Klein, Ikosaëder, p.~106.}.

Since the icosahedron has no invariants of the $8^{\text{th}}$, $14^{\text{th}}$, $16^{\text{th}}$, $22^{\text{nd}}$, or $28^{\text{th}}$ degrees, the functions $S(\tilde\omega)$, $S(t\tilde\omega)$, $S(\tilde\omega^2)$, $S(t\tilde\omega^2)$, $S(t^2\tilde\omega^2)$ must vanish, and so if we set
\Weq{e-2-112-1}{1}{Y = \alpha\tilde\omega + \beta t\tilde\omega,}
the functions
\[S(Y),\quad S(Y^2)\]
also vanish for arbitrary values of the parameters $\alpha, \beta$. This gives an identity of the form
\Weq{}{2}{\Folio{2}{423}Y^5 + 5aY^2 + 5bY + c = 0,}
in which $a, b, c$ denote homogeneous functions of the $3^{\text{rd}}$, $4^{\text{th}}$, and $5^{\text{th}}$ degrees in $\alpha, \beta$ whose coefficients are icosahedral invariants.

We can easily determine the function $c$ from the formula
\[c = -\Pi(\tilde\omega)\,\Pi(\alpha + \beta t).\]

For by \Go{\Here-e-2-111-15}{(15) of the preceding section}, for an indeterminate $\lambda$ we have
\[\lambda^5 - 10f\lambda^3 + 45f^2\lambda - T = \Pi(\lambda - t),\]
so if we set $\lambda = -\alpha : \beta$, we get
\[\Pi(\alpha + \beta t) = \alpha^5 - 10f\alpha^3\beta^2 + 45f^2\alpha\beta^4 + T\beta^5.\]
Moreover, by comparing one term [\Go{\Here-e-2-111-6}{\S~111, (6)}, \Go{\Here-e-2-111-8}{(8)}], we get at once
\[\Pi(\tilde\omega) = -H^2,\]
and so
\Weq{e-2-112-3}{3}{c = H^2(\alpha^5 - 10f\alpha^3\beta^2 + 45f^2\alpha\beta^4 + T\beta^5).}

The simplest way to calculate the coefficients $a, b$ is probably to use Newton's formulas (Vol. I, \Go{\Here-s-1-42}{\S~42}):
\[\begin{aligned}
-15a &= S(\alpha\tilde\omega + \beta t\tilde\omega)^3\\
-20b &= S(\alpha\tilde\omega + \beta t\tilde\omega)^4,
\end{aligned}\]
applying the following formulas, which take only a short calculation comparing one term on each side:
\[\begin{array}{ll}
S(\tilde\omega^3) = -3\cdot 5\cdot 8f^2, & S(t\tilde\omega^3) = -5T,\\
S(t^2\tilde\omega^3) = -5\cdot 72f^3, & S(t^3\tilde\omega^3) = -3\cdot 5fT,\\
S(\tilde\omega^4) = 4\cdot 5fH, & S(t^2\tilde\omega^4) = -5\cdot 12f^2H,\\
S(t^3\tilde\omega^4) = -5HT, & S(t^4\tilde\omega^4) = -4\cdot 5\cdot 27f^3H.
\end{array}\]

This gives
\Weq{e-2-112-4}{4}{a = 8f^2\alpha^3 + T\alpha^2\beta + 72f^3\alpha\beta^2 + fT\beta^3,}
\Weq{e-2-112-5}{5}{\Tight b = -fH\alpha^4 + 18f^2H\alpha^2\beta^2 + HT\alpha\beta^3 + 27f^3H\beta^4.}

To get the resolvent of the icosahedral equation, we must replace $\tilde\omega$ and $t$ by the functions $u, v$ [\Go{\Here-e-2-111-12}{\S~111, (12)}].

If we set, with $\lambda, \mu$ denoting any two indeterminate quantities,
\Weq{}{6}{\alpha = \frac{\lambda f}{H},\quad \beta = \frac{\mu f^3}{HT},}
\NFolio{2}{424}then by \Go{\Here-e-2-112-1}{(1)} and \Go{\Here-e-2-111-12}{\S~111, (12)} we have
\Weq{}{7}{Y = \lambda v + \mu vu;}
and if, as in \Go{\Here-s-2-111}{\S~111}, we set
\Weq{e-2-112-8}{8}{\frac{H^3}{f^5} = z,\quad \frac{T^2}{f^5} = z_1,\quad z + z_1 = 1728,}
expressions \Go{\Here-e-2-112-3}{(3)}, \Go{\Here-e-2-112-4}{(4)}, \Go{\Here-e-2-112-5}{(5)} become
\Weq{e-2-112-9}{9}{\begin{aligned}
az &= 8\lambda^3 + \lambda^2\mu + \frac{72\lambda\mu^2 + \mu^3}{z_1} \\
bz &= -\lambda^4 + \frac{18\lambda^2\mu^2 + \lambda\mu^3}{z_1} + 27\frac{\mu^4}{z_1^2} \\
cz &= \lambda^5 - 10\frac{\lambda^3\mu^2}{z_1} + \frac{45\lambda\mu^4 + \mu^5}{z_1^2},
\end{aligned}}
where $Y$ is a root of the equation
\Weq{e-2-112-10}{10}{Y^5 + 5aY^2 + 5bY + c = 0.}
This equation has the form of a principal equation of the $5^{\text{th}}$ degree, and it can represent any principal equation if we can choose $a, b, c$ arbitrarily. So, with $a, b, c$ given arbitrarily, we have to determine the three quantities $\lambda, \mu, z_1$ (and $z = 1728 - z_1$) from \Go{\Here-e-2-112-9}{(9)}. A very remarkable feature of this system of equations is that these unknowns can be expressed \emph{rationally} in terms of the given quantities $a, b, c$ and the discriminant of equation \Go{\Here-e-2-112-10}{(10)}.

To prove this, we first derive simpler equations from \Go{\Here-e-2-112-9}{(9)}.

If we multiply the second of them by $\lambda$ and add it to the third, it follows that
\Weq{e-2-112-11}{11}{z_1(\lambda b + c) = \mu^2a;}
and if we multiply the third by $\lambda$ and the second by $\mu^2 : z_1$ and subtract, we get
\Weq{e-2-112-12}{12}{z\left(\lambda c - \frac{\mu^2}{z_1}b\right) = \left(\lambda^2 - 3\frac{\mu^2}{z_1}\right)^3.}

Likewise the first and second equations give
\[z\,\frac{a\lambda + 8b}{\mu} = \lambda^3 + \frac{216\lambda^2\mu}{z_1} + 9\frac{\lambda\mu^2}{z_1} + \frac{216\mu^3}{z_1^2}.\]

\NFolio{2}{425}Squaring both sides of this equation gives:
\[\begin{aligned}
z_1 z^2\left(\frac{a\lambda+8b}{\mu}\right)^2 &= \lambda^6 z_1 + 2\cdot 216\,\lambda^5\mu + \left(18+\frac{216^2}{z_1}\right)\lambda^4\mu^2 \\
&\quad + \frac{2\cdot 2160}{z_1}\,\lambda^3\mu^3 + \left(\frac{81}{z_1}+\frac{2\cdot 216^2}{z_1^2}\right)\lambda^2\mu^4 \\
&\quad + \frac{18\cdot 216}{z_1^2}\,\lambda\,\mu^5 + \frac{216^2\mu^6}{z_1^3};
\end{aligned}\]
and if we subtract this from the formula derived from the first of equations \Go{\Here-e-2-112-9}{(9)}:
\[\begin{aligned}
27a^2z^2 &= 1728\,\lambda^6 + 2\cdot 216\,\lambda^5\mu + 27\left(1+\frac{16\cdot 72}{z_1}\right)\lambda^4\mu^2 \\
&\quad + \frac{2\cdot 2160}{z_1}\,\lambda^3\mu^3 + 27\left(\frac{2}{z_1}+\frac{72^2}{z_1^2}\right)\lambda^2\mu^4 \\
&\quad + \frac{18\cdot 216}{z_1^2}\,\lambda\,\mu^5 + \frac{27\mu^6}{z_1^2},
\end{aligned}\]
then, taking \Go{\Here-e-2-112-8}{(8)} into account, we get:
\Weq{}{13}{z\left[27a^2 - z_1\left(\frac{a\lambda+8b}{\mu}\right)^2\right] = \left(\lambda^2-\frac{3\mu^2}{z_1}\right)^3.}

Comparing this with \Go{\Here-e-2-112-12}{(12)} then gives
\Weq{}{14}{27a^2 - \frac{z_1}{\mu^2}(a\lambda+8b)^2 = \lambda c - \frac{\mu^2}{z_1}b,}
and if we use \Go{\Here-e-2-112-11}{(11)} to eliminate the ratio $\mu^2:z_1$ from this, we get the quadratic equation for $\lambda$:
\Weq{e-2-112-15}{15}{\begin{aligned} \lambda^2(a^4+abc-b^3) - \lambda(11a^3b-ac^2+2b^2c) \\ - 27a^3c + 64a^2b^2 - bc^2 = 0. \end{aligned}}

The discriminant of this quadratic equation is
\[\begin{aligned}
\Delta &= (11a^3b - ac^2 + 2b^2c)^2 \\
&\quad + 4(a^4+abc-b^3)(27a^3c - 64a^2b^2 + bc^2) \\
&= a^2(108a^5c - 135a^4b^2 + 90a^2bc^2 \\
&\quad - 320ab^3c + 256b^5 + c^4).
\end{aligned}\]

The discriminant $D$ of the principal equation of the $5^{\text{th}}$ degree was derived in \Go{\Here-s-1-74}{\S~74} of Vol. I. Substituting
\[a_0=1,\quad a_3=5a,\quad a_4=5b,\quad a_5=c\]
in formula \Go{\Here-e-1-74-3}{(3)} found there gives
\NFolio{2}{426}\[D = 5^5(108a^5c-135a^4b^2+90a^2bc^2 - 320ab^3c+256b^5+c^4),\]
so that
\Weq{}{16}{5^5\Delta = a^2D,}
and from \Go{\Here-e-2-112-15}{(15)} we get for $\lambda$ the expression
\[\lambda = \frac{11a^3b - ac^2 + 2b^2c + \frac{1}{25}a\sqrt{\frac{1}{5}D}}{2(a^4+abc-b^3)},\]
in which the square root can have either sign.

We see that besides the square root of the discriminant, which can be expressed rationally in terms of the roots, $\sqrt5$ also occurs in the expression.

Once we have calculated $\lambda$, we get the ratio $z_1:\mu^2$ from \Go{\Here-e-2-112-11}{(11)}, and from \Go{\Here-e-2-112-12}{(12)} we can express the last unknown $z$ \emph{rationally} in terms of $\lambda$.

\WSec{2}{113}{Resolvents of the sixth degree.}{Resolvents of the sixth degree.}
To find the resolvents of the $6^{\text{th}}$ degree of the icosahedral equation, we start with one of the dihedral groups $D_5$ contained in the icosahedral group (\Go{\Here-s-2-111}{\S~111}, 2). The representation of the icosahedral group [\Go{\Here-e-2-58-20}{\S~58, (20)}] gives us the decomposition into cosets at once; if
\Weq{}{1}{Q = \Theta^r,\ \Theta^r\psi,\ r=0,1,2,3,4}
is the dihedral group we start from, the full icosahedral group is
\Weq{e-2-113-2}{2}{P = Q + Q\chi + Q\chi\Theta + Q\chi\Theta^2 + Q\chi\Theta^3 + Q\chi\Theta^4.}

If $U_\infty$ is then a function left unchanged by the substitutions of $Q$ and carried by
\[\chi,\ \chi\Theta,\ \chi\Theta^2,\ \chi\Theta^3,\ \chi\Theta^4\]
into
\[U_0,\ U_1,\ U_2,\ U_3,\ U_4,\]
the $U_\infty, U_0, U_1, U_2, U_3, U_4$ are the roots of a resolvent of the $6^{\text{th}}$ degree. (For the notation $U_\infty$, cf. \Go{\Here-s-2-65}{\S~65}.)

\NFolio{2}{427}To find the Galois group of this equation of the $6^{\text{th}}$ degree, we must examine how applying the icosahedral substitutions affects the system of cosets \Go{\Here-e-2-113-2}{(2)}. It is enough to consider the substitutions $\Theta$, $\psi$, $\chi$. Now, keeping track of the order of the cosets in \Go{\Here-e-2-113-2}{(2)}, we have by \Go{\Here-e-2-58-23}{\S~58, (23)}, \Go{\Here-e-2-58-25}{(25)}:
\[\begin{aligned}
P\Theta &= Q + Q\chi\Theta + Q\chi\Theta^2 + Q\chi\Theta^3 + Q\chi\Theta^4 + Q\chi \\
P\psi &= Q + Q\chi + Q\chi\Theta^4 + Q\chi\Theta^3 + Q\chi\Theta^2 + Q\chi\Theta \\
P\chi &= Q\chi + Q + Q\chi\Theta + Q\chi\Theta^3 + Q\chi\Theta^2 + Q\chi\Theta^4,
\end{aligned}\]
and it follows that the indices of $U$ are permuted as follows:
\[\begin{array}{c@{\quad}cccccc}
 & \infty, & 0, & 1, & 2, & 3, & 4 \\
\cline{2-7}
\Theta) & \infty & 1 & 2 & 3 & 4 & 0 \\
\psi) & \infty & 0 & 4 & 3 & 2 & 1 \\
\chi) & 0 & \infty & 1 & 3 & 2 & 4.
\end{array}\]

If we denote the index in general by $\xi$ and take $\xi$ modulo 5, as in the seventh chapter, so that two numbers congruent modulo 5 are not taken to be distinct, then we can represent these permutations as follows:
\[\Theta = (\xi,\ \xi+1),\quad \psi = (\xi,\ -\xi),\quad \chi = \left(\xi,\ \frac{1}{\xi}\right)\!.\]

\emph{It follows that the group of our equation of the} $6^{\text{th}}$ \emph{degree is the same as the congruence group} $L_5$ (\Go{\Here-s-2-68}{\S~68})\emph{.}

To form resolvents of the $6^{\text{th}}$ degree, we must proceed in much the same way as for resolvents of the $5^{\text{th}}$ degree.

We already met the fundamental forms of the dihedral groups in \Go{\Here-s-2-55}{\S~55}. We now write them in the form:
\[\varphi_1 = x_1x_2,\quad \varphi_2 = x_1^5+ix_2^5,\quad \varphi_3 = x_1^5-ix_2^5.\]

If we take $\Theta$ and $\psi$ with determinant 1, that is,
\[\Theta = \begin{pmatrix} e^{\frac{\pi i}{5}}, & 0 \\ 0, & e^{-\frac{\pi i}{5}} \end{pmatrix},\quad \psi = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix},\]
then the fundamental forms $\varphi_1, \varphi_2, \varphi_3$ change as follows:
\[\begin{array}{c@{\quad}ccc}
 & \varphi_1 & \varphi_2 & \varphi_3 \\
\cline{2-4}
\Theta) & \varphi_1 & -\varphi_2 & -\varphi_3 \\
\psi) & -\varphi_1 & -i\varphi_2 & i\varphi_3.
\end{array}\]

\NFolio{2}{428}Thus $\varphi_1^2,\Br  \varphi_2^4,\Br  \varphi_3^4,\Br  \varphi_2\varphi_3$ are absolutely invariant, and so if, as in \Go{\Here-s-2-111}{\S~111}, we let $f, H, T$ be the icosahedral invariants, we can introduce the following functions as roots of resolvents of the $6^{\text{th}}$ degree:
\[\frac{\varphi_1^2H}{f^2},\quad \frac{\varphi_2^4}{H},\quad \frac{\varphi_3^4}{H},\quad \frac{\varphi_2\varphi_3H}{T}.\]

To get the expressions for the other roots, we must examine the effect of the substitutions $\Theta^r\chi$, taken with determinant 1, on the functions $\varphi_1, \varphi_2, \varphi_3$. We shall do this only for the function $\varphi_1$, which leads to the simplest resolvent of the $6^{\text{th}}$ degree.

If we apply the substitution $\chi$ to $\varphi_1$ in the form given in \Go{\Here-e-2-58-26}{\S~58, (26)}, that is, replace $x_1, x_2$ by
\[\frac{x_1}{\varepsilon-\varepsilon^{-1}}+\frac{x_2}{\varepsilon^2-\varepsilon^{-2}},\quad \frac{x_1}{\varepsilon^2-\varepsilon^{-2}}-\frac{x_2}{\varepsilon-\varepsilon^{-1}},\]
then $\varphi_1$ becomes
\[\frac{-x_1^2-x_1x_2+x_2^2}{\sqrt5}.
\Sic{2x281}\]
We therefore set
\Weq{e-2-113-3}{3}{w_\infty = 5\varphi_1^2 = 5x_1^2x_2^2,}
and by applying the substitutions $\chi\Theta^r$ we get from it the five further forms
\Weq{e-2-113-4}{4}{w_r = (\varepsilon^rx_1^2+x_1x_2-\varepsilon^{-r}x_2^2)^2.}

Now the symmetric functions of the six forms $w$ are invariant forms of the icosahedron, so we can easily form the coefficients of the equation whose roots are the $w$.

By comparing degrees and one coefficient in each case, we get the power sums of the $w$
\[S(w)=0,\ S(w^2)=0,\ S(w^3)=30f,\ S(w^4)=0,\ S(w^5)=-5H,\]
and likewise the product of all six $w$
\[\Pi(w)=5f^2.\]
Thus Newton's formulas (Vol. I, \Go{\Here-s-1-42}{\S~42}) give the equation for $w$:
\Weq{}{5}{w^6-10fw^3+Hw+5f^2=0.}

So if we set
\Weq{}{6}{U=\frac{wH}{f^2},\ z=\frac{H^3}{f^5},\Sic{2x280}}
\NFolio{2}{429}the equation of the $6^{\text{th}}$ degree for $U$,
\Weq{}{7}{U^6 - 10\,z\,U^3 + z^2\,U + 5\,z^2 = 0,}
follows as a \emph{resolvent of the $6^{\text{th}}$ degree} of the icosahedral equation.

If, by \Go{\Here-e-2-113-3}{(3)} and \Go{\Here-e-2-113-4}{(4)}, we set
\Weq{}{8}{\begin{aligned}
\sqrt{w_\infty} &= \sqrt{5}\,x_1\,x_2 \\
\sqrt{w_r} &= \varepsilon^r x_1^2 + x_1 x_2 - \varepsilon^{-r} x_2^2,
\end{aligned}}
we get the following relations:
\Weq{e-2-113-9}{9}{\begin{aligned}
\sqrt{5\,w_\infty} &= \sqrt{w_0} + \sqrt{w_1} + \sqrt{w_2} + \sqrt{w_3} + \sqrt{w_4} \\
0 &= \sqrt{w_0} + \varepsilon^2\sqrt{w_1} + \varepsilon^4\sqrt{w_2} + \varepsilon\sqrt{w_3} + \varepsilon^3\sqrt{w_4} \\
0 &= \sqrt{w_0} + \varepsilon^3\sqrt{w_1} + \varepsilon\sqrt{w_2} + \varepsilon^4\sqrt{w_3} + \varepsilon^2\sqrt{w_4},
\end{aligned}}
\Weq{e-2-113-10}{10}{\Tight \frac{x_1\sqrt{5}}{x_2} = \frac{\sqrt{w_0} + \varepsilon^4\sqrt{w_1} + \varepsilon^3\sqrt{w_2} + \varepsilon^2\sqrt{w_3} + \varepsilon\sqrt{w_4}}{\sqrt{w_\infty}},}
and in equations \Go{\Here-e-2-113-9}{(9)} and \Go{\Here-e-2-113-10}{(10)}, since they are homogeneous, the $U$ can be substituted for the $w$.

Jacobi was the first to point out equations of the $6^{\text{th}}$ degree whose roots satisfy relations \Go{\Here-e-2-113-9}{(9)}; they are therefore called Jacobi equations of the $6^{\text{th}}$ degree\footnote{Suite des notices sur les fonctions elliptiques. Crelle's Journal, vol.~III (1828); Werke, vol.~I, p.~261.}.

\WSec{2}{114}{On the solution of the icosahedral equation by transcendental functions.}{On the solution of the icosahedral equation by transcendental functions.}
Here, without going into proofs or further details, we want to point out briefly the connections between the investigations we have carried out and the theory of certain transcendental functions, especially the theory of elliptic functions and the theory of hypergeometric series. These connections yield a solution of the icosahedral equation, and with it of all its resolvents, by transcendental functions. This takes us outside algebra, but bears about the same relation to it as using logarithms to calculate root quantities or using angle division for cubic equations.

\NFolio{2}{430}Here we must confine ourselves to a brief statement of the results, and we shall not apply them later. These discussions, which can be fully understood only by a reader somewhat familiar with the theory of transcendental functions, may therefore be skipped without losing the thread.

Let $\omega$ denote a variable whose imaginary part is positive, so that
\Weq{}{1}{q = e^{\pi i \omega}}
is a quantity whose absolute value is less than one. We shall consider the following three functions of this variable $\omega$:
\Weq{e-2-114-2}{2}{\eta(\omega) = q^{1/12}\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu}) = q^{1/12}\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu q^{3\nu^2+\nu} = \sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu q^{\frac{(6\nu+1)^2}{12}},}
\Weq{}{3}{\Tight f(\omega) = q^{-\frac{1}{24}}\prod(1 + q^{2\nu-1}),}
\Weq{}{4}{\Tight \gamma_2(\omega) = \frac{f(\omega)^{24} - 16}{f(\omega)^8}\footnotemark{}.}
\footnotetext{Cf. Weber, ``Elliptische Functionen und algebraische Zahlen''. Braunschweig 1891. pp.~63, 86, 149.}

In the theory of transformations of elliptic functions\footnote{Ibid., pp.~263, 316.}, an equation of the $6^{\text{th}}$ degree is derived whose roots are the six quantities
\Weq{e-2-114-5}{5}{v_\infty = 5\left(\frac{\eta(5\omega)}{\eta(\omega)}\right)^2, \qquad v_\xi = \left(\frac{\eta\left(\dfrac{-24\xi+\omega}{5}\right)}{\eta(\omega)}\right)^2,}
where $\xi$ runs through a complete system of residues modulo 5. The equation is
\Weq{e-2-114-6}{6}{v^6 + 10v^3 - \gamma_2(\omega)v + 5 = 0,}
and, as we see, it closely resembles the resolvent of the $6^{\text{th}}$ degree considered in the preceding section:
\Weq{e-2-114-7}{7}{U^6 - 10zU^3 + z^2U + 5z^2 = 0.}

These two equations turn directly into one another when
\Weq{e-2-114-8}{8}{z = \gamma_2(\omega)^3}
and
\Weq{e-2-114-9}{9}{U = -\gamma_2(\omega)v}
\NFolio{2}{431}are substituted. Equation \Go{\Here-e-2-114-6}{(6)} has the same Galois group as \Go{\Here-e-2-114-7}{(7)}. We can now choose any of the roots of \Go{\Here-e-2-114-7}{(7)} as $U_\infty$, so we can match $U_\infty$ with $v_\infty$ in \Go{\Here-e-2-114-9}{(9)}. We can then take any of the other roots of \Go{\Here-e-2-114-7}{(7)} as $U_0$, since we can replace $x_1, x_2$ in \Go{\Here-e-2-113-4}{\S~113, (4)} by $\varepsilon^r x_1$, $\varepsilon^{-r} x_2$. So we match $U_0$ with $v_0$. Finally, we can still choose the imaginary fifth root of unity $\varepsilon$ so that $U_1$ and $v_1$ correspond, and then it follows from the agreement of the groups that $U_\xi$ and $v_\xi$ correspond for every index, that is, that
\Weq{e-2-114-10}{10}{U_\xi = -\gamma_2(\omega)v_\xi, \qquad \xi = \infty, 0, 1, 2, 3, 4.}
\emph{So if for a given $z$ we determine $\omega$ from the transcendental equation \Go{\Here-e-2-114-8}{(8)}, then \Go{\Here-e-2-114-10}{(10)} and \Go{\Here-e-2-114-5}{(5)} give us the complete solution of the icosahedral resolvent of the $6^{\text{th}}$ degree.}

From \Go{\Here-e-2-114-2}{(2)} and \Go{\Here-e-2-114-5}{(5)}, we get for $\xi = 0, 1, 2, 3, 4$
\Weq{e-2-114-11}{11}{\eta(\omega)\sqrt{v_\xi} = \sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{\pi i}{60}(\omega - 24\xi)(6\nu+1)^2}.}

Modulo 5, the exponent $(6\nu+1)^2$ can have only the residues $0, 1, -1$. If we therefore let $\nu_1, \nu_2$ run through all the numbers satisfying the conditions
\[\nu_1 \equiv 1, 2, \qquad \nu_2 \equiv 0, 3 \pmod{5},\]
we can split expression \Go{\Here-e-2-114-11}{(11)} as follows:
\Weq{}{12}{\eta(\omega)\sqrt{v_\xi} = -\eta(5\omega) + \varepsilon^\xi \sum\limits^{\nu_1}(-1)^{\nu_1} e^{\frac{\pi i}{60}\omega(6\nu_1+1)^2} + \varepsilon^{-\xi}\sum\limits^{\nu_2}(-1)^{\nu_2} e^{\frac{\pi i}{60}\omega(6\nu_2+1)^2},\Sic{2x282}}
with $\varepsilon = e^{\frac{2\pi i}{5}}$. We see from this that the quantities $\sqrt{v_\xi}$ satisfy relations \Go{\Here-e-2-113-9}{(9) of the preceding section}, and formula \Go{\Here-e-2-113-10}{(10), \S~113}, gives the following expression for the root $x = x_1 : x_2$ of the icosahedral equation:
\Weq{}{13}{-\eta(5\omega)x = \sum\limits^{\nu_1}(-1)^{\nu_1} e^{\frac{\pi i}{60}\omega(6\nu_1+1)^2}.\Sic{2x283}}

We get the other roots by applying the icosahedral substitutions to $x$. But they can also be
\NFolio{2}{432}formed by replacing the variable $\omega$ by an equivalent value (Vol. I, \Go{\Here-s-1-120}{\S~120}).

\Strich

Finally, we also want to mention briefly here how the icosahedral equation can be solved by hypergeometric series. Following Gauss, we use
\[F(\alpha, \beta, \gamma, \xi)\]
to mean the infinite series
\[1 + \frac{\alpha\beta}{1\cdot\gamma}\xi + \frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\,\gamma(\gamma+1)}\xi^2 + \frac{\alpha(\alpha+1)(\alpha+2)\beta(\beta+1)(\beta+2)}{1\cdot 2\cdot 3\,\gamma(\gamma+1)(\gamma+2)}\xi^3 + \cdots.
\Sic{2x284}\]

If we set
\[z = 1728\,\xi\]
in it, the root of the icosahedral equation
\[H^3 - zf^5 = 0\]
has the expression
\[x = \xi^{\frac{1}{3}}\,\frac{F\left(\dfrac{31}{60}, \dfrac{19}{60}, \dfrac{4}{3}, \xi\right)}{F\left(\dfrac{11}{60}, \dfrac{-1}{60}, \dfrac{2}{3}, \xi\right)}.
\Sic{2x285}\]

These series converge only as long as the absolute value of $\xi$ is less than one, but for other values of $\xi$ they can be replaced by similar series.\footnote{H. A. Schwarz, ``Ueber diejenigen Fälle, in denen die Gauss'sche Reihe $F(\alpha,\beta,\gamma,x)$ eine algebraische Function ihres vierten Elementes ist''. Crelle's Journal, vol.~75, 1872 (gesammelte mathematische Werke, vol.~II). F. Klein, Vorlesungen über das Ikosaëder, part I, chap.~III.}

\UnitStart{c-2-14}{2}{Chapter 14. Groups of linear ternary substitutions.}{Volume II, Chapter 14}
\NextFolio{2}{433}\ChapterHead{Fourteenth Chapter.}{Groups of linear ternary substitutions.}
\WSec{2}{115}{Ternary linear substitution group of order 168.}{Ternary linear substitution group of order 168.}
The problem of finding all possible finite groups of linear substitutions in several dimensions, especially in three and four, was taken up by C. Jordan, who, much as had been done for binary substitutions, set out a finite number of types of such groups\footnote{C. Jordan, Mémoire sur les équations différentielles linéaires à intégrale algébrique. Crelle's Journal für Mathematik, vol.~84 (1878). Sur la détermination des groupes d'ordre fini etc. Atti della R. Accademia di Napoli, vol.~VIII (1879). Valentiner, Kjøb.\Sic{2x286} Skrift (6) V (1889).}. We cannot pursue these general investigations here; we will content ourselves with looking more closely at one example of a ternary group.

In the chapter on congruence groups (\Go{\Here-s-2-66}{\S~66}) we met a series of \emph{simple} groups, the first of which, of order 60, turned out to be isomorphic to the icosahedral group. We will now consider the next of these simple groups, of order 168, which we denoted by $L_7$, and try to construct a ternary linear substitution group isomorphic to it.

Theorem I of \Go{\Here-s-2-72}{\S~72} gives us a way to do this if we can find four elements $\tau, \chi, \omega, \Theta$ that satisfy the conditions of the theorem under composition.

Let us first take a substitution $\tau$ in normal form
\Weq{}{1}{\tau = \begin{pmatrix} \varepsilon_1, & 0, & 0 \\ 0, & \varepsilon_2, & 0 \\ 0, & 0, & \varepsilon_3 \end{pmatrix}.}
\NFolio{2}{434}Since $\tau$ is to be of the $7^{\text{th}}$ order, the $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3$ must be seventh roots of unity satisfying the condition
\Weq{e-2-115-2}{2}{\varepsilon_1 \varepsilon_2 \varepsilon_3 = 1.}

Now let us try to determine the substitution $\chi$ so that the condition $\chi \tau = \tau^4 \chi$, or
\Weq{e-2-115-3}{3}{\tau \chi = \chi \tau^2,}
is satisfied. If we take $\chi$ in the form
\[\chi = \begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{pmatrix},\]
condition \Go{\Here-e-2-115-3}{(3)} gives
\[\begin{pmatrix} \alpha_1 \varepsilon_1, & \alpha_2 \varepsilon_1, & \alpha_3 \varepsilon_1 \\ \beta_1 \varepsilon_2, & \beta_2 \varepsilon_2, & \beta_3 \varepsilon_2 \\ \gamma_1 \varepsilon_3, & \gamma_2 \varepsilon_3, & \gamma_3 \varepsilon_3 \end{pmatrix}
=
\begin{pmatrix} \alpha_1 \varepsilon_1^2, & \alpha_2 \varepsilon_2^2, & \alpha_3 \varepsilon_3^2 \\ \beta_1 \varepsilon_1^2, & \beta_2 \varepsilon_2^2, & \beta_3 \varepsilon_3^2 \\ \gamma_1 \varepsilon_1^2, & \gamma_2 \varepsilon_2^2, & \gamma_3 \varepsilon_3^2 \end{pmatrix}.\]

Now $\alpha_1, \beta_1, \gamma_1$ cannot all vanish, so $\varepsilon_1^2$ must coincide with one of the three quantities $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3$. If we had $\varepsilon_1 = \varepsilon_1^2$, and so $\varepsilon_1 = 1$ and consequently $\varepsilon_3 = \varepsilon_2^{-1}$, neither $\varepsilon_2$ nor $\varepsilon_3$ could equal 1, for otherwise $\tau$ would be the identity substitution. We would therefore have to have $\beta_1 = \gamma_1 = \alpha_2 = \alpha_3 = 0$ and $\varepsilon_2^2 = \varepsilon_3$, $\varepsilon_2^3 = 1$, which is impossible. By \Go{\Here-e-2-115-2}{(2)}, then, only two possible assumptions remain:
\[\varepsilon_1 = \varepsilon, \quad \varepsilon_2 = \varepsilon^2, \quad \varepsilon_3 = \varepsilon^4,\]
\[\Tight \varepsilon_1 = \varepsilon, \quad \varepsilon_2 = \varepsilon^4, \quad \varepsilon_3 = \varepsilon^2,\]
where $\varepsilon$ is an imaginary seventh root of unity. These two assumptions lead to two \emph{different} groups, which are built in exactly the same way and are, moreover, isomorphic. We pursue the first assumption here and so set
\Weq{e-2-115-4}{4}{\tau = \begin{pmatrix} \varepsilon, & 0, & 0 \\ 0, & \varepsilon^2, & 0 \\ 0, & 0, & \varepsilon^4 \end{pmatrix}, \quad \chi = \begin{pmatrix} 0, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix}, \quad \chi^2 = \begin{pmatrix} 0, & 1, & 0 \\ 0, & 0, & 1 \\ 1, & 0, & 0 \end{pmatrix}, \quad \chi^3 = 1.}

Setting the nonvanishing quantities $\alpha_3, \beta_1, \gamma_2$ equal to 1 is no restriction, since we can reduce any other assumption to this one by a transformation of the whole group.

In this form $\chi$ acts as a cyclic permutation of the variables. The substitutions $\tau, \chi$ together generate a group $\tau^\varrho \chi^\lambda$ of the $21^{\text{st}}$ order.

\NFolio{2}{435}To find $\omega$ we now use the relation
\[\omega \chi = \chi^2 \omega.\]
On setting
\[\omega = \begin{pmatrix} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{pmatrix},\]
we get
\[\begin{pmatrix} \alpha_2, & \alpha_3, & \alpha_1 \\ \beta_2, & \beta_3, & \beta_1 \\ \gamma_2, & \gamma_3, & \gamma_1 \end{pmatrix}
=
\begin{pmatrix} \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \\ \alpha_1, & \alpha_2, & \alpha_3 \end{pmatrix},\]
and hence
\[\begin{aligned}
\alpha_1 &= \beta_3 = \gamma_2 = \alpha, \\
\alpha_2 &= \beta_1 = \gamma_3 = \beta, \\
\alpha_3 &= \beta_2 = \gamma_1 = \gamma,
\end{aligned}\]
so $\omega$ takes the form
\Weq{e-2-115-5}{5}{\omega = \begin{pmatrix} \alpha, & \beta, & \gamma \\ \beta, & \gamma, & \alpha \\ \gamma, & \alpha, & \beta \end{pmatrix}.}

Expressing the condition that $\omega$ is to be of the $2^{\text{nd}}$ order gives the relations
\Weq{e-2-115-6}{6}{\begin{aligned} \alpha^2 + \beta^2 + \gamma^2 &= 1 \\ \beta\gamma + \gamma\alpha + \alpha\beta &= 0. \end{aligned}}

From \Go{\Here-e-2-115-6}{(6)} we get $(\alpha + \beta + \gamma)^2 = 1$, and if we set the determinant of $\omega$ equal to 1, then using \Go{\Here-e-2-115-6}{(6)} we find $(\alpha + \beta + \gamma)^3 = -1$, and hence
\Weq{e-2-115-7}{7}{\alpha + \beta + \gamma = -1.}

From \Go{\Here-e-2-115-6}{(6)} and \Go{\Here-e-2-115-7}{(7)} we infer the further relations
\Weq{e-2-115-8}{8}{\alpha = \beta\gamma - \alpha^2, \quad \beta = \gamma\alpha - \beta^2, \quad \gamma = \alpha\beta - \gamma^2,}
\Weq{e-2-115-9}{9}{\Tight \alpha^3 + \beta^3 + \gamma^3 - 3\alpha\beta\gamma = -1,}
the latter of which follows from
\[(\alpha + \beta + \gamma)^3 - 3(\beta\gamma + \gamma\alpha + \alpha\beta)(\alpha + \beta + \gamma) = -1\]
and gives the negative of the determinant of $\omega$.

Finally, using the relations [\Go{\Here-e-2-72-15}{\S~72, (15)}]
\[\Theta = \chi \tau^3 \omega \tau^4, \quad \Theta^3 = \chi \tau^6 \omega \tau^2 ,\]
we also form
\Weq{e-2-115-10}{10}{\Theta = \begin{pmatrix} \gamma \varepsilon^2, & \alpha \varepsilon^6, & \beta \\ \alpha, & \beta \varepsilon^4, & \gamma \varepsilon^5 \\ \beta \varepsilon^3, & \gamma, & \alpha \varepsilon \end{pmatrix}, \quad \Theta^{-1} = \begin{pmatrix} \gamma \varepsilon^5, & \alpha, & \beta \varepsilon^4 \\ \alpha \varepsilon, & \beta \varepsilon^3, & \gamma \\ \beta, & \gamma \varepsilon^2, & \alpha \varepsilon^6 \end{pmatrix}.}

\NFolio{2}{436}To find the condition for $\Theta^4 = 1$, we have to set $\Theta^2 = \Theta^{-2}$. Let us then form $\Theta^2$ and $\Theta^{-2}$ from \Go{\Here-e-2-115-10}{(10)}. We can first try to make them agree by setting one of the three numbers $\alpha, \beta, \gamma$, say $\gamma = 0$; but then by \Go{\Here-e-2-115-6}{(6)} and \Go{\Here-e-2-115-7}{(7)} a second, say $\beta = 0$, must also vanish, and the third must be $\alpha = -1$. In that case, however, $\Theta^2$ will not agree with $\Theta^{-2}$. So all three quantities $\alpha, \beta, \gamma$ are nonzero. Now if we equate the second and third entries of the first row in the substitutions $\Theta^2$ and $\Theta^{-2}$ derived from \Go{\Here-e-2-115-10}{(10)}, and cancel the factors $\gamma$ and $\alpha$, we get
\[\alpha(\varepsilon - \varepsilon^{-2}) = \beta(\varepsilon^{-1} - 1), \quad \gamma(\varepsilon^4 - 1) = \beta(\varepsilon^3 - \varepsilon),\]
or
\[\alpha(\varepsilon^2 - \varepsilon^{-2}) = \beta(\varepsilon^4 - \varepsilon^{-4}), \quad \gamma(\varepsilon^2 - \varepsilon^{-2}) = \beta(\varepsilon - \varepsilon^{-1}),\]
and from this, with $h$ denoting an undetermined factor,
\Weq{e-2-115-11}{11}{\begin{aligned} \alpha &= h(\varepsilon^4 - \varepsilon^{-4}) \\ \beta &= h(\varepsilon^2 - \varepsilon^{-2}) \\ \gamma &= h(\varepsilon - \varepsilon^{-1}). \end{aligned}}

By \Go{\Here-e-2-115-7}{(7)}, the factor $h$ is determined by the equation
\Weq{e-2-115-12}{12}{-1 = h(\varepsilon + \varepsilon^2 + \varepsilon^4 - \varepsilon^{-1} - \varepsilon^{-2} - \varepsilon^{-4}),}
and by Vol.~I, \Go{\Here-s-1-171}{\S~171}, we get
\Weq{e-2-115-13}{13}{h = \frac{i}{\sqrt{7}} = \frac{-1}{\sqrt{-7}}.}

The sign of $\sqrt{7}$ depends on the choice of $\varepsilon$ and is positive if, for example, we take
\[\varepsilon = e^{\frac{2\pi i}{7}}.\]
We then get for $\alpha, \beta, \gamma$
\[\alpha = \frac{-2\sin\dfrac{8\pi}{7}}{\sqrt{7}}, \quad \beta = \frac{-2\sin\dfrac{4\pi}{7}}{\sqrt{7}}, \quad \gamma = \frac{-2\sin\dfrac{2\pi}{7}}{\sqrt{7}}.\]

From \Go{\Here-e-2-115-11}{(11)} and \Go{\Here-e-2-115-12}{(12)} we also get the formulas
\Weq{e-2-115-14}{14}{\begin{aligned}
\alpha\varepsilon + \beta\varepsilon^4 + \gamma\varepsilon^2 &= 1 \\
\alpha\varepsilon^{-1} + \beta\varepsilon^{-4} + \gamma\varepsilon^{-2} &= 1, \\
\alpha + \beta\varepsilon^{-1} + \gamma\varepsilon^2 &= 0 \\
\alpha + \beta\varepsilon + \gamma\varepsilon^{-2} &= 0; \\
\alpha\beta\gamma &= \tfrac{1}{7},
\end{aligned}}
\NFolio{2}{437}and $\alpha$, $\beta$, $\gamma$ are the roots of the cubic equation
\[\alpha^3 + \alpha^2 - \frac{1}{7} = 0.\]

We can now set, by \Go{\Here-e-2-72-15}{\S~72, (15)}, \Go{\Here-e-2-72-12}{(12)}, \Go{\Here-e-2-72-13}{(13)},
\Weq{e-2-115-15}{15}{\Theta^2 = \tau^4\,\omega\,\tau^5\,\chi,}
and from this we easily get, using \Go{\Here-e-2-115-4}{(4)} and \Go{\Here-e-2-115-5}{(5)},
\Weq{e-2-115-16}{16}{\Theta^2 = \begin{pmatrix} \beta, & \gamma\varepsilon^3, & \alpha\varepsilon^2 \\ \gamma\varepsilon^{-3}, & \alpha, & \beta\varepsilon^{-1} \\ \alpha\varepsilon^{-2}, & \beta\varepsilon, & \gamma \end{pmatrix}.}

Comparing this with the result of forming $\Theta^2$ directly from \Go{\Here-e-2-115-10}{(10)} gives
\Weq{e-2-115-17}{17}{\begin{aligned}
\alpha &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon + \gamma^2\varepsilon^{-2}, & \alpha &= \beta\gamma + \gamma\alpha\varepsilon^2 + \alpha\beta\varepsilon^{-1} \\
\beta &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon^3 + \gamma^2\varepsilon^{-3}, & \beta &= \beta\gamma\varepsilon^3 + \gamma\alpha + \alpha\beta\varepsilon \\
\gamma &= \alpha^2\varepsilon^2 + \beta^2\varepsilon^3 + \gamma^2\varepsilon^{-2}, & \gamma &= \beta\gamma\varepsilon^{-3} + \gamma\alpha\varepsilon^{-2} + \alpha\beta.
\end{aligned}}
Comparison with $\Theta^{-2}$ formed from \Go{\Here-e-2-115-10}{(10)} gives a very similar system of formulas, which follows from \Go{\Here-e-2-115-17}{(17)} by interchanging $\varepsilon$ and $\varepsilon^{-1}$, namely
\[\begin{aligned}
\alpha &= \alpha^2\varepsilon + \beta^2\varepsilon^{-1} + \gamma^2\varepsilon^2, & \alpha &= \beta\gamma + \gamma\alpha\varepsilon^{-2} + \alpha\beta\varepsilon \\
\beta &= \alpha^2\varepsilon + \beta^2\varepsilon^{-3} + \gamma^2\varepsilon^3, & \beta &= \beta\gamma\varepsilon^{-3} + \gamma\alpha + \alpha\beta\varepsilon^{-1} \\
\gamma &= \alpha^2\varepsilon^{-2} + \beta^2\varepsilon^{-3} + \gamma^2\varepsilon^2, & \gamma &= \beta\gamma\varepsilon^3 + \gamma\alpha\varepsilon^2 + \alpha\beta.
\end{aligned}\]

But to avoid circular reasoning here, we have to show that relations \Go{\Here-e-2-115-17}{(17)} really do hold as a consequence of \Go{\Here-e-2-115-11}{(11)}, \Go{\Here-e-2-115-12}{(12)}, for only then have we established that relation \Go{\Here-e-2-115-15}{(15)} holds and that $\Theta^2$ equals $\Theta^{-2}$. For this it is enough to derive two of the relations, say
\[\begin{aligned}
\alpha &= \alpha^2\varepsilon^{-1} + \beta^2\varepsilon + \gamma^2\varepsilon^{-2} \\
\alpha &= \beta\gamma + \gamma\alpha\varepsilon^2 + \alpha\beta\varepsilon^{-1}.
\end{aligned}\]
For once we have proved these, we can replace $\varepsilon$ by $\varepsilon^{-1}$ without changing $\alpha$, $\beta$, $\gamma$, and then replace $\varepsilon$ by $\varepsilon^2$ and $\varepsilon^4$, which turn $\alpha$, $\beta$, $\gamma$ into $\gamma$, $\alpha$, $\beta$ and $\beta$, $\gamma$, $\alpha$; in this way we get the whole system of formulas \Go{\Here-e-2-115-17}{(17)}.

These two relations, in the following form, follow from \Go{\Here-e-2-115-11}{(11)}, \Go{\Here-e-2-115-12}{(12)} by a simple calculation:
\[\begin{aligned}
&-(\varepsilon + \varepsilon^2 + \varepsilon^4 - \varepsilon^{-1} - \varepsilon^{-2} - \varepsilon^{-4})(\varepsilon^4 - \varepsilon^{-4}) \\
&= \varepsilon^{-1}(\varepsilon^4 - \varepsilon^{-4})^2 + \varepsilon(\varepsilon^2 - \varepsilon^{-2})^2 + \varepsilon^{-2}(\varepsilon - \varepsilon^{-1})^2 \\
&= (\varepsilon - \varepsilon^{-1})(\varepsilon^2 - \varepsilon^{-2}) + \varepsilon^2(\varepsilon - \varepsilon^{-1})(\varepsilon^4 - \varepsilon^{-4}) \\
&\phantom{=} + \varepsilon^{-1}(\varepsilon^2 - \varepsilon^{-2})(\varepsilon^4 - \varepsilon^{-4}).
\end{aligned}\]

\NFolio{2}{438}From these formulas, using \Go{\Here-e-2-115-5}{(5)}, \Go{\Here-e-2-115-8}{(8)}, \Go{\Here-e-2-115-14}{(14)}, we easily find:
\Weq{e-2-115-18}{18}{\begin{aligned}
\omega\Theta &= \begin{pmatrix} \gamma, & \alpha\varepsilon^{-2}, & \beta\varepsilon \\ \alpha\varepsilon^2, & \beta, & \gamma\varepsilon^3 \\ \beta\varepsilon^{-1}, & \gamma\varepsilon^{-3}, & \alpha \end{pmatrix}, \quad
\omega\Theta^2 = \begin{pmatrix} \gamma, & \alpha\varepsilon, & \beta\varepsilon^3 \\ \alpha\varepsilon^{-1}, & \beta, & \gamma\varepsilon^2 \\ \beta\varepsilon^{-3}, & \gamma\varepsilon^{-2}, & \alpha \end{pmatrix}, \\
\Theta\omega &= \omega\Theta^3 = \begin{pmatrix} \alpha, & \beta\varepsilon^{-1}, & \gamma\varepsilon^{-3} \\ \beta\varepsilon, & \gamma, & \alpha\varepsilon^{-2} \\ \gamma\varepsilon^3, & \alpha\varepsilon^2, & \beta \end{pmatrix}.
\end{aligned}}

It is now very easy to verify the characteristic relations of Theorem I, \Go{\Here-s-2-72}{\S~72}, for our group by actually carrying out the calculation. This completes the construction of the ternary group of the $168^{\text{th}}$ order\footnote{Cf. F. Klein, ``Ueber die Transformation siebenter Ordnung der elliptischen Functionen''. ``Ueber die Auflösung gewisser Gleichungen vom $7^{\text{ten}}$ und $8^{\text{ten}}$ Grade''. Mathem. Annalen, vols.~14 and 15. Klein-Fricke, Vorlesungen über Modul-Functionen, vol.~I, part III, chap.~VII. Gordan, ``Ueber Gleichungen $7^{\text{ten}}$ Grades mit einer Gruppe von 168 Substitutionen''. Mathem. Annalen, vols.~20, 25.}.

\WSec{2}{116}{Poles and axes of ternary groups.}{Poles and axes of ternary groups.}
For brevity we will now use geometric language, taking the variables $x_1, x_2, x_3$ to be the triangular coordinates of a point $x$ in a plane, though imaginary values of $x_1, x_2, x_3$ are to be allowed as well.

Let $A$ denote a ternary linear substitution with determinant 1, and let
\Weq{e-2-116-1}{1}{(y) = A(x).}
Then $y_1, y_2, y_3$ are the coordinates, in the same coordinate system, of a second point $(y)$, derived from $(x)$ by the substitution $A$.

If $x$ runs along a straight line, so does $y$, and if the equations of these two lines are
\Weq{e-2-116-2}{2}{u_1x_1 + u_2x_2 + u_3x_3 = 0, \quad v_1y_1 + v_2y_2 + v_3y_3 = 0,}
then, substituting \Go{\Here-e-2-116-1}{(1)} into \Go{\Here-e-2-116-2}{(2)}, we find that $u_1, u_2, u_3$ are related to $v_1, v_2, v_3$ by the \emph{transposed substitution} of $A$:
\[(u) = A_1(v)\]
\NFolio{2}{439}(\Go{\Here-s-2-37}{\S~37}, 9). Thus $A$ takes not only each point to a point but also each straight line to a straight line.

The relation of the points $y$ to the points $x$ expressed by \Go{\Here-e-2-116-1}{(1)} can be called a \emph{mapping of the plane onto itself}, in which to each point there corresponds a definite other point, and to each straight line a straight line. In geometry such a mapping is also called a collineation. The point $y$ is called the \emph{image} of the point $x$, and the straight line $v$ the \emph{image} of the straight line $u$. If we have the images of two points, the line joining these images is the image of the line joining the two original points.

Let $S$ denote a second ternary linear substitution and
\[A' = S^{-1}AS\]
the substitution obtained by transforming $A$ by $S$. Then
\[(y') = A'(x')\]
is equivalent to
\[(y) = A(x)\]
if we set
\[(y) = S(y'), \quad (x) = S(x').\]
Now instead of using $S$ to define a mapping, we can understand it as a \emph{change of coordinates}, taking $x_1', x_2', x_3'$ to be the coordinates of the point $(x)$ in a new coordinate system determined by $S$. The connection between the two points $x$, $y$ is then expressed by $A$ and just as well by the transformed substitution $A'$, so transforming the substitutions amounts to changing the coordinate system. As we have already seen, the transformed substitutions compose in the same way as the original ones, so a transformation of any group gives an isomorphic group.

It is now of great importance to examine the points that are left unchanged under the mapping by a substitution $A$.

If we take $A$ in the form
\[A = \begin{pmatrix} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{pmatrix},\]
\NFolio{2}{440}then, since a point is uniquely determined by the \emph{ratios} of its coordinates, the condition for the point $y$ to coincide with the point $x$ is that for a suitably chosen coefficient $\lambda$ we have
\Weq{e-2-116-3}{3}{\begin{aligned}
\lambda x_1 &= \alpha\,x_1 + \beta\,x_2 + \gamma\,x_3 \\
\lambda x_2 &= \alpha'x_1 + \beta'x_2 + \gamma'x_3 \\
\lambda x_3 &= \alpha''x_1 + \beta''x_2 + \gamma''x_3.
\end{aligned}}
Eliminating $x_1, x_2, x_3$ then gives the \emph{cubic} equation for $\lambda$:
\Weq{e-2-116-4}{4}{\Lambda = \begin{vmatrix} \alpha - \lambda, & \beta, & \gamma \\ \alpha', & \beta' - \lambda, & \gamma' \\ \alpha'', & \beta'', & \gamma'' - \lambda \end{vmatrix} = 0.}

Thus in general there are \emph{three points} that are their own images, and we will call them (as with binary substitutions) the \emph{poles of the substitution $A$}. The three lines joining these poles are then also their own images, but on each of these three lines only two points are mapped to themselves. The images of the other points are shifted along the line. We will call these lines the \emph{axes of the substitution $A$}.

But there are special cases to single out. Two or even all three poles may coincide at one point, as the example
\[\begin{pmatrix} \alpha & 0 & 0 \\ \alpha' & \alpha & 0 \\ \alpha'' & \beta'' & \alpha^{-2} \end{pmatrix}\]
shows. Here, if $\alpha'$, $\alpha''$, $\beta''$ are nonzero, two poles coincide at one point, or all three if $\alpha = 1$.

A still more important special case is that infinitely many points are their own images. If we set aside the case where all points are their own images, which occurs only for multiplication, then, when there are infinitely many points that are their own images, they must lie on a straight line; for this can happen only if, for a root of \Go{\Here-e-2-116-4}{(4)}, all three equations \Go{\Here-e-2-116-3}{(3)} follow from one of them, or, what amounts to the same thing, if along with $\Lambda$ all the first subdeterminants
\NFolio{2}{441}vanish. We will call such a straight line a \emph{principal axis of the substitution} $A$. But only certain special substitutions have principal axes. A substitution with a principal axis has, besides this axis, \emph{one pole}, which in special cases may also lie on the principal axis.

To see these relations clearly, let us put the principal axis on the line $x_1=0$. Then if $x_1=0$, we must have $y_1=0$, $y_2:y_3=x_2:x_3$. This gives
\[\begin{aligned}
y_1 &= \alpha\, x_1\\
y_2 &= \alpha'\, x_1 + \beta\, x_2\\
y_3 &= \alpha''\, x_1 + \beta\, x_3.
\end{aligned}\]

To find the pole besides the principal axis, we set $y_1=\alpha\,x_1$, $y_2=\alpha\,x_2$, $y_3=\alpha\,x_3$. This gives
\[(\beta-\alpha)\,x_2+\alpha'\,x_1=0,\quad (\beta-\alpha)\,x_3+\alpha''\,x_1=0,\]
and this point will lie on the line $x_1=0$ if and only if $\beta=\alpha$. This case cannot occur in finite groups (except for multiplication).

If there is a pole distinct from the principal axis, we can put it at the vertex $x_2=0$, $x_3=0$, and the substitution takes the form
\[y_1=\alpha\,x_1,\quad y_2=\beta\,x_2,\quad y_3=\beta\,x_3,\]
where $\alpha$ is different from $\beta$.

A straight line $u_1x_1+u_2x_2+u_3x_3=0$ is its own image if and only if either $u_2=u_3=0$ or $u_1=0$.

\emph{Thus if a substitution has a pole and a principal axis, then besides that axis all the straight lines through the pole, and only those, remain unchanged.}

Note also that if there are three distinct poles, they cannot lie on a straight line without that line becoming a principal axis. For if a straight line is its own image but does not correspond to itself point for point, there can be only two points on it that are their own images.

Summing all this up, we find the following kinds of ternary linear substitutions, where coinciding poles are counted only once:
\begin{center}\NFolio{2}{442}\begin{tabular}{@{}l l l l@{}}
1. & Substitutions with three poles, & & \\
2. & \dito{} & \dito{} & two poles,\\
3. & \dito{} & \dito{} & one pole,\\
4. & \dito{} & \dito{} & one principal axis and one pole,\\
5. & \dito{} & \dito{} & one principal axis.\\
\end{tabular}\end{center}

The last case to list would be multiplication, in which every point whatsoever is its own image.

The kind of substitution is preserved under every transformation.

If a point is left unchanged by a substitution $A$, it is also left unchanged by every repetition of $A$, that is, by $A^2, A^3,\dots$. So the poles of $A$ are always among the points that are their own images under the mapping by $A^2$. It may happen, though, that $A$, for example, has three poles while a power, $A^k$, has a principal axis. Two of the poles of $A$ must then lie on the principal axis of $A^k$, and the third pole of $A$ is the single pole of $A^k$. For if $A$ is a substitution with three poles, we can put the poles at the vertices of the coordinate triangle and bring the substitution into the normal form
\[A=\begin{pmatrix}\alpha, & 0, & 0\\ 0, & \beta, & 0\\ 0, & 0, & \gamma\end{pmatrix},\]
where $\alpha,\beta,\gamma$ are distinct. Now if $\beta^k=\gamma^k$, so that $\beta$ differs from $\gamma$ by a $k^{\text{th}}$ root of unity as a factor, then $A^k$ has the line $x_1=0$ as its axis and the opposite vertex of the coordinate triangle as its pole.

If $A$ is of finite order $\mu$, then $\alpha,\beta,\gamma$ are $\mu^{\text{th}}$ roots of unity. If $A^k$ is the lowest power of $A$ that has a principal axis, then $\beta:\gamma$ must be a primitive $k^{\text{th}}$ root of unity and at the same time a $\mu^{\text{th}}$ root of unity, so $k$ must be a proper divisor of $\mu$. If $k$ is relatively prime to $\mu$, then $A^k$ has the same three poles as $A$.

\WSec{2}{117}{Application to the group $G_{168}$. Sevenfold poles.}{Application to the group G₁₆₈. Sevenfold poles.}
We will now find the poles and axes of the substitutions of our group $G_{168}$.

\NFolio{2}{443}This work is made considerably easier by the fact that we already know the orders and cycles of the group from our study of the congruence group $L_7$ (\Go{\Here-s-2-68}{\S~68}). Thus in $G_{168}$ there are $p^2-1=48$ elements $A_7$ of the $7^{\text{th}}$ order, $\frac14 p(p-3)(p+1)=56$ elements $A_3$ of the $3^{\text{rd}}$ order, and $\frac14 p(p-1)^2=63$ elements $A_4, A_2$ of the $4^{\text{th}}$ or $2^{\text{nd}}$ order.

The elements $A_7$ fall (including the identity substitution) into eight cycles of seven members, the $A_3$ into 28 cycles of three elements, and the $A_4$ and $A_2$ into 21 cycles of four members. Each of these last cycles contains one element $A_2$ and two elements $A_4$, so to sum up, we have:
\[\begin{aligned}
&48 \text{ elements of the } 7 \text{th order}\\
&56 \text{ \dito} \quad 3 \text{rd \dito}\\
&42 \text{ \dito} \quad 4 \text{th \dito}\\
&21 \text{ \dito} \quad 2 \text{nd \dito}.
\end{aligned}\]

If a point is left unchanged by $\nu$ substitutions of the group (including the identity), we will call it a \emph{$\nu$-fold pole} (\Go{\Here-s-2-52}{\S~52}).

To find the poles and axes it is enough to consider one cycle of each kind, since the others can be derived from it by transformation (\Go{\Here-s-2-69}{\S~69}).

Taking the substitution $\tau$ of the $7^{\text{th}}$ order [\Go{\Here-e-2-115-4}{\S~115, (4)}], we find the vertices of the coordinate triangle as three distinct poles. All powers of $\tau$ whose exponents are not divisible by 7 have the same three poles.

If we apply the substitutions $\chi,\chi^2$ to the coordinates of these three poles, they pass cyclically into one another. But if we apply the substitutions $\Theta,\Br \Theta^2,\Br \Theta^3,\Br \omega,\Br \omega\Theta,\Br \omega\Theta^2,\Br \omega\Theta^3$, given in full in \Go{\Here-e-2-115-5}{\S~115, (5)}, \Go{\Here-e-2-115-10}{(10)}, \Go{\Here-e-2-115-16}{(16)}, \Go{\Here-e-2-115-18}{(18)}, the whole coordinate triangle passes into an entirely different one (for example, under $\omega$ into the triangle with vertex coordinates $\alpha,\beta,\gamma$; $\beta,\gamma,\alpha$; $\gamma,\alpha,\beta$). From this we conclude that these poles are no more than sevenfold. There are eight triples of such sevenfold poles, all distinct from one another, and any one of these poles can be transformed into any other by a substitution of the group $G_{168}$.

We thus have the theorem:

\NFolio{2}{444}\emph{1. There are 24 sevenfold poles, which fall into eight triples corresponding to the eight cycles of seven members. Each of these 24 points can be transformed into any other by substitutions of the group $G_{168}$.}

\WSec{2}{118}{The principal axes.}{The principal axes.}
We turn to the substitutions of the $4^{\text{th}}$ and $2^{\text{nd}}$ orders, taking $\Theta$ and $\Theta^2$ as their representatives. By \Go{\Here-e-2-115-10}{\S~115, (10)}, and \Go{\Here-s-2-116}{\S~116}, for $\Theta$ we have to solve the cubic equation
\Weq{}{1}{\begin{vmatrix}
\gamma\varepsilon^2-\lambda, & \alpha\varepsilon^6, & \beta\\
\alpha, & \beta\varepsilon^4-\lambda, & \gamma\varepsilon^5\\
\beta\varepsilon^3, & \gamma, & \alpha\varepsilon-\lambda
\end{vmatrix} = 0,}
which on expansion reads
\Weq{}{2}{\begin{aligned}
&\lambda^3-\lambda^2(\alpha\varepsilon+\beta\varepsilon^4+\gamma\varepsilon^2)\\
&\quad -\lambda\left[\varepsilon^6(\alpha^2-\beta\gamma)+\varepsilon^3(\beta^2-\gamma\alpha)+\varepsilon^5(\gamma^2-\alpha\beta)\right]\\
&\quad +\alpha^3+\beta^3+\gamma^3-3\alpha\beta\gamma=0.
\end{aligned}}

But using relations \Go{\Here-e-2-115-8}{(8)}, \Go{\Here-e-2-115-9}{(9)}, \Go{\Here-e-2-115-14}{(14) of \S~115}, this equation reduces to
\Weq{}{3}{\lambda^3-\lambda^2+\lambda-1=0,}
and has the roots
\[\lambda=1,\quad \lambda=\pm i.\]
From these we can calculate the coordinates of the three poles, which come out as rational functions of $\varepsilon$ and $i$.

For the poles of $\Theta^2$ we first get, by \Go{\Here-e-2-115-16}{\S~115, (16)}, the cubic equation
\[\begin{vmatrix}
\beta-\lambda, & \gamma\varepsilon^3, & \alpha\varepsilon^2\\
\gamma\varepsilon^{-3}, & \alpha-\lambda, & \beta\varepsilon^{-1}\\
\alpha\varepsilon^{-2}, & \beta\varepsilon, & \gamma-\lambda
\end{vmatrix} = 0,\]
which the relations between $\alpha,\beta,\gamma$ easily put into the form
\Weq{e-2-118-4}{4}{(\lambda+1)^2(\lambda-1)=0,}
and which therefore has a double root $\lambda=-1$ and a simple root $\lambda=1$. If we substitute the value $\lambda=-1$
\NFolio{2}{445}into the equations that determine the unchanged point [\Go{\Here-e-2-116-3}{\S~116, (3)}], we get:
\[\begin{array}{l}
(\beta+1)\,x_1 + \gamma\,\varepsilon^3 x_2 + \alpha\,\varepsilon^2 x_3 = 0,\\
\gamma\,\varepsilon^{-3} x_1 + (\alpha+1)\,x_2 + \beta\,\varepsilon^{-1} x_3 = 0,\\
\alpha\,\varepsilon^{-2} x_1 + \beta\,\varepsilon\, x_2 + (\gamma+1)\,x_3 = 0.
\end{array}\]

These three equations all reduce to one, which we can derive, for example, from the first by multiplying by $\beta$ and using \Go{\Here-e-2-115-8}{\S~115, (8)}:
\Weq{e-2-118-5}{5}{\alpha\,\gamma\,x_1 + \beta\,\gamma\,\varepsilon^3 x_2 + \alpha\,\beta\,\varepsilon^2 x_3 = 0.}
It represents a straight line. This line is therefore a \emph{principal axis}.

We get 21 such principal axes, since we have 21 substitutions of the $2^{\text{nd}}$ order.

We can easily form from \Go{\Here-e-2-118-5}{(5)} the functions that represent the 21 principal axes when set equal to zero, by transforming the function
\Weq{e-2-118-6}{6}{A = \alpha\,\gamma\,x_1 + \beta\,\gamma\,\varepsilon^3 x_2 + \alpha\,\beta\,\varepsilon^2 x_3}
by the substitutions $\tau^r$, $\tau^r\chi$, $\tau^r\chi^2$ ($r = 0, 1, 2, 3, 4, 5, 6$). This gives the 21 functions
\Weq{e-2-118-7}{7}{\begin{array}{l}
A_{1,r} = \alpha\,\gamma\,\varepsilon^r x_1 + \gamma\,\beta\,\varepsilon^{2r+3} x_2 + \alpha\,\beta\,\varepsilon^{4r+2} x_3\\
A_{2,r} = \beta\,\gamma\,\varepsilon^{r+3} x_1 + \alpha\,\beta\,\varepsilon^{2r+2} x_2 + \alpha\,\gamma\,\varepsilon^{4r} x_3\\
A_{3,r} = \alpha\,\beta\,\varepsilon^{r+2} x_1 + \alpha\,\gamma\,\varepsilon^{2r} x_2 + \beta\,\gamma\,\varepsilon^{4r+3} x_3,
\end{array}}
from which it is easy to see that the 21 principal axes really are all distinct.

We sum this up as follows:

2. \emph{There are 21 distinct principal axes belonging to the group $G_{168}$, each of which can be transformed into any other by substitutions of the group.}

Since there are only 21 principal axes, each must be left unchanged by eight substitutions, and these eight substitutions form a group. To find this group, we apply the substitution $\omega$ [\Go{\Here-e-2-115-5}{\S~115, (5)}] to the expression $A$ given in \Go{\Here-e-2-118-6}{(6)}, which takes it to
\Weq{e-2-118-8}{8}{\begin{array}{l}
\gamma\,(\alpha^2 + \beta^2\varepsilon^3 + \alpha\,\beta\,\varepsilon^2)\,x_1 + \beta\,(\alpha\,\gamma + \gamma^2\varepsilon^3 + \alpha^2\varepsilon^2)\,x_2\\
{}+ \alpha\,(\gamma^2 + \beta\,\gamma\,\varepsilon^3 + \beta^2\varepsilon^2)\,x_3.
\end{array}}

\NFolio{2}{446}But by \Go{\Here-e-2-115-14}{\S~115, (14)} and \Go{\Here-e-2-115-8}{(8)},
\[\alpha^2 + \beta^2\varepsilon^3 + \alpha\,\beta\,\varepsilon^2 = \alpha^2 + \beta\,(\alpha\,\varepsilon^2 + \beta\,\varepsilon^3) = \alpha^2 - \beta\,\gamma = -\,\alpha,\]
and if we rewrite the three coefficients of expression \Go{\Here-e-2-118-8}{(8)} in this way, we get
\[-\,\alpha\,\gamma\,x_1 - \beta\,\gamma\,\varepsilon^3 x_2 - \alpha\,\beta\,\varepsilon^2 x_3.\]
That is, $A$ changes sign when we apply the substitution $\omega$, so the principal axis $A$ is left unchanged by the substitution $\omega$.

Since $A$ is also left unchanged by the substitution $\Theta$, because two poles of $\Theta$ lie on $A$, we have the whole group of the $8^{\text{th}}$ order that leaves $A$ unchanged, which we will call the \emph{group of} $A$ and denote by $G_a$, in the form
\Weq{}{9}{\omega^\mu\,\Theta^\nu.}

Of these eight substitutions only two, namely the identity and $\Theta^2$, leave every point of the line $A$ unchanged. With the others, only two points each stay at rest. For if we follow the method used here to calculate from \Go{\Here-e-2-115-5}{\S~115, (5)}, \Go{\Here-e-2-115-18}{(18)}\Sic{2x288} the principal axes of $\omega$, $\omega\Theta$, $\omega\Theta^2$, $\omega\Theta^3$, we get, in the notation \Go{\Here-e-2-118-7}{(7)},
\[A_{2,1},\ A_{3,0},\ A_{3,3},\ A_{2,0},\]
all distinct from the principal axis $A_{1,0}$ of $\Theta^2$.

Besides the principal axis $A$, the substitution $\Theta^2$ has an isolated pole, which we get by choosing the root $\lambda = 1$ of the cubic equation \Go{\Here-e-2-118-4}{(4)}. The equations for the coordinates of this pole are then
\[\begin{array}{l}
(\beta-1)\,x_1 + \gamma\,\varepsilon^3 x_2 + \alpha\,\varepsilon^2 x_3 = 0,\\
\gamma\,\varepsilon^{-3}x_1 + (\alpha-1)\,x_2 + \beta\,\varepsilon^{-1} x_3 = 0,\\
\alpha\,\varepsilon^{-2} x_1 + \beta\,\varepsilon\, x_2 + (\gamma-1)\,x_3 = 0,
\end{array}
\Sic{2x287}\]
and from them we get
\Weq{e-2-118-10}{10}{x_1 : x_2 : x_3 = \alpha\,\gamma\,\varepsilon^4 : \beta\,\gamma\,\varepsilon : \alpha\,\beta\,\varepsilon^2.}

There are 21 such points. For the moment let us denote the point \Go{\Here-e-2-118-10}{(10)} by $a$. Now the point $a$ is left unchanged not only by $\Theta$, but also, as a calculation using the formulas \Go{\Here-e-2-115-17}{\S~115, (17)}, \Go{\Here-e-2-115-14}{(14)} shows, by $\omega$, and therefore by the whole group $G_a$, so it is at least an eightfold pole. But 21 substitutions can take it to 21 different positions, so it is no
\NFolio{2}{447}\emph{more} than eightfold either. Since it is left unchanged by the substitutions of the $2^{\text{nd}}$ order $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$, and since the poles of these substitutions lie on $A$ (because they leave $A$ unchanged), while $a$ does not lie on $A$, the principal axes of these four substitutions $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$ must pass through the point $a$.

The poles of the four substitutions $\omega$, $\Theta\omega$, $\Theta^2\omega$, $\Theta^3\omega$, which we will call $a_1$, $a_2$, $a_3$, $a_4$, are images of the point $a$ and hence are also eightfold poles. Like $a$, they must be poles of substitutions of the fourth order, all of which must in any case be distinct from $\Theta$ and $\Theta^3$, because otherwise $\Theta^2$ would have to coincide with one of those four substitutions, which it does not. Among the points of the axis $A$, only two, namely the poles of $\omega$ and of $\Theta^2\omega$, are left unchanged by $\omega$.

Let us now consider the two other poles $c_1$, $c_2$ of the substitution $\Theta$. These points also lie on the principal axis $A$, but are distinct from the points $a_1$, $a_2$, $a_3$, $a_4$, since these, as we have already noted, are not among the poles of $\Theta$. Now $\omega\Theta\omega = \Theta^3$\Sic{2x289}, so
\[\omega\,\Theta(x) = \Theta^3\,\omega(x),\]
and if $(x) = \Theta(x)$, then also
\[\omega(x) = \Theta^3\,\omega(x).\]
That is, if $(x)$ gives the coordinates of a pole of $\Theta$, the $\omega(x)$ have the same meaning. Thus the transformation $\omega$ merely permutes the poles of $\Theta$. The pole $a$ is left unchanged by $\omega$; $c_1$ and $c_2$, on the other hand, cannot remain unchanged, because they are not among the poles of $\omega$, and must therefore go over into each other.

This gives us the following overview:

\begin{center}
\begin{tabular}{@{}lllllll@{}}
Unchanged under & $\omega$ and $\Theta^2\omega$ & on & $A$ & only the points & $a_1, a_3$ & \\
\dito\ \dito{} & $\Theta\omega$\ \dito\ $\Theta^3\omega$ & \dito{} & $A$ & \dito\ \dito\ \dito{} & $a_2, a_4$ & \\
\dito\ \dito{} & $\Theta$\ \dito\ $\Theta^3$ & \dito{} & $A$ & \dito\ \dito\ \dito{} & $c_1, c_2.$ &
\end{tabular}
\end{center}

A point $x$ on $A$ different from these six is taken to itself only by the substitutions 1 and $\Theta^2$, and so can be called a \emph{twofold pole}. We then have the theorem:

3. \emph{A twofold pole is taken to four different positions by the group of the $8^{\text{th}}$ order derived from $\omega$ and $\Theta$.}

\NFolio{2}{448}For let $x$ be a twofold pole, and suppose $\omega$ takes $x$ to $x'$ and $\Theta$ takes it to $x''$. Then not only do $x'$ and $x''$ differ from $x$, but they also differ from each other, since if they were identical, $\omega\Theta^3$ would leave $x$ unchanged. The substitution $\omega\Theta$ then takes $x$ to a fourth position $x'''$, and $x'''$ differs from both $x'$ and $x''$, since otherwise $x$ would be left unchanged by $\omega\Theta\omega = \Theta^3$\Sic{2x290} or by $\omega\Theta\Theta^{-1} = \omega$. Since $x$ is left unchanged by $\Theta^2$, $\Theta^3$ takes $x$ to $x''$, $\Theta^2\omega = \omega\Theta^2$ takes it to $x'$, and $\omega\Theta^3$ takes it to $x'''$.

Since we have two points $c_1$, $c_2$ on each principal axis, there are 42 in all, and every one of them can be taken to any other by substitutions of the group. It follows that these poles are no more than fourfold. Hence the theorem:

4. \emph{There are 21 eightfold and 42 fourfold poles. On each principal axis lie four eightfold and two fourfold poles. Four principal axes pass through each eightfold pole. Each eightfold pole can be taken to any other eightfold pole, and each fourfold pole to any other fourfold pole.}

\WSec{2}{119}{The three- and sixfold poles.}{The three- and sixfold poles.}
We turn now to the substitutions of the third order and their poles, and choose as a representative the substitution
\[\chi = \begin{pmatrix} 0 & 0 & 1\\ 1 & 0 & 0\\ 0 & 1 & 0 \end{pmatrix},\]
whose poles we get from
\[\lambda\,x_1 = x_3, \quad \lambda\,x_2 = x_1, \quad \lambda\,x_3 = x_2.\]
It follows that $\lambda^3 = 1$, so $\lambda$ is a third root of unity. Thus if $\varrho$ denotes an imaginary third root of unity, the three poles are
\Weq{e-2-119-1}{1}{\begin{array}{l}
x_1 = x_2 = x_3\\
x_1 = \varrho\,x_2 = \varrho^2 x_3\\
x_1 = \varrho^2 x_2 = \varrho\,x_3.
\end{array}}

\NFolio{2}{449}But there is an essential difference between these three poles. For if we apply the substitution $\omega$ to them, the first of them remains unchanged. So it is at least sixfold and belongs to the substitutions
\[1, \chi, \chi^2, \omega, \omega\chi, \omega\chi^2.\]

The other two poles, namely
\Weq{e-2-119-2}{2}{x_1 = \varrho x_2 = \varrho^2 x_3, \quad x_1 = \varrho^2 x_2 = \varrho x_3,}
are interchanged by the substitution $\omega$, and we have to show that they are changed by every other substitution of the group except $\chi, \chi^2$, and so are only threefold. Let us for the moment denote the two points \Go{\Here-e-2-119-2}{(2)} by $\pi$ and $\pi'$. We can say to begin with that all the substitutions from $G_{168}$ that leave $\pi$ unchanged must form a group $G_\pi$, a divisor of $G_{168}$. The group $G_\pi$ in turn contains the cyclic group 1, $\chi$, $\chi^2$.

If $\sigma$ is any substitution of $G_\pi$, then $\pi$ is among the poles of $\sigma$. It follows that $\sigma$ can be of neither the $7^{\text{th}}$ nor the $4^{\text{th}}$ order. For the coordinates of the poles of these two orders are rational functions of $\varepsilon, i$, whereas the coordinates of $\pi$ contain the irrational quantity $\varrho$, independent of them (Vol.~I, \Go{\Here-s-1-134}{\S~134}, cf. the addendum at the end of this volume). We see that $\sigma$ cannot be of the $2^{\text{nd}}$ order either from the fact that $\pi$ lies on none of the principal axes. For if it lay on a principal axis, then, since $\varrho$ cannot be expressed rationally in terms of $\varepsilon$, we could deduce from \Go{\Here-e-2-119-2}{(2)}, using the equation
\[1 + \varrho + \varrho^2 = 0,\]
that by \Go{\Here-e-2-118-7}{\S~118, (7)} one of the 21 relations
\[\begin{aligned}
\alpha &= \beta\varepsilon^{r+3} &&= \gamma\varepsilon^{-2r+1}, \\
\alpha &= \beta\varepsilon^{-3r+3} &&= \gamma\varepsilon^{-r+1}, \\
\alpha &= \beta\varepsilon^{2r+3} &&= \gamma\varepsilon^{3r+1}
\end{aligned}\]
would have to hold. Clearly none of them can hold. So apart from the identity the group $G_\pi$ contains only substitutions of the $3^{\text{rd}}$ order, and the order of $G_\pi$ must be a power of 3. But 168 is not divisible by 9, so the order of $G_\pi$ must be 3. It follows:

5. \emph{There are 56 threefold poles, which belong two at a time to the same substitution, and they accordingly fall into 28 pairs. Each of these poles}
\NFolio{2}{450}\emph{can be transformed into any other by substitutions of the group $G_{168}$.}

Let us set
\Weq{}{3}{T = x_1 + x_2 + x_3.}
Then $T = 0$ is the equation of the line joining the points $\pi, \pi'$. The function $T$ is unchanged by $\chi$ and changes sign under $\omega$. But under the 28 substitutions $\Theta^s\tau^r$ it goes over into 28 \emph{different} functions $T_{s,r}$, which the formulas of \Go{\Here-e-2-115-11}{\S~115, (11)}, \Go{\Here-e-2-115-14}{(14)} let us write easily in the form
\Weq{e-2-119-4}{4}{\begin{aligned}
T_{0,r} &= \varepsilon^r x_1 + \varepsilon^{2r} x_2 + \varepsilon^{4r} x_3 \\
h\,T_{1,r} &= \beta^2\varepsilon^{1+r} x_1 + \alpha^2\varepsilon^{2+2r} x_2 + \gamma^2\varepsilon^{4+4r} x_3 \\
-h\,T_{2,r} &= \alpha^2\varepsilon^{2+r} x_1 + \gamma^2\varepsilon^{4+2r} x_2 + \beta^2\varepsilon^{1+4r} x_3 \\
h\,T_{3,r} &= \gamma^2\varepsilon^{4+r} x_1 + \beta^2\varepsilon^{1+2r} x_2 + \alpha^2\varepsilon^{2+4r} x_3,
\end{aligned}}
and these, when set equal to zero, represent 28 distinct straight lines, all of which can be derived from any one of them by substitutions of the group.

On the line $T$ lie the three points with coordinates
\[\begin{aligned}
\alpha\gamma &: \beta\gamma : \beta\alpha \\
\beta\alpha &: \alpha\gamma : \beta\gamma \\
\beta\gamma &: \beta\alpha : \alpha\gamma,
\end{aligned}\]
which are derived from \Go{\Here-e-2-118-10}{(10), \S~118}, by the substitutions $\tau^{-4},\Br  \tau^{-4}\chi,\Br  \tau^{-4}\chi^2$ and therefore belong to the eightfold poles.

6. \emph{On each line $T$ lie three eightfold and two threefold poles.}

We still have to examine the third pole $\pi_0$ of the substitution $\chi$, with coordinates
\[x_1 = x_2 = x_3.\]
We have already shown that it is left unchanged by the six substitutions
\Weq{e-2-119-5}{5}{1, \chi, \chi^2; \omega, \omega\chi, \omega\chi^2.}
The question now is whether this pole might not be more than sixfold.

If there are substitutions besides \Go{\Here-e-2-119-5}{(5)} that leave the pole $\pi_0$ unchanged, they must necessarily be of the $2^{\text{nd}}$ order, since $\pi_0$ is neither a fourfold nor a sevenfold pole, and since, moreover, the order of the group belonging to $\pi_0$ cannot be divisible by 9.

\NFolio{2}{451}Now the point $\pi_0$ lies on the three principal axes of the substitutions $\omega, \omega\chi, \omega\chi^2$ of the $2^{\text{nd}}$ order. If there is another substitution of the $2^{\text{nd}}$ order that leaves $\pi_0$ unchanged, then $\pi_0$ must lie on the principal axis of that substitution.

But if we set $x_1 = x_2 = x_3$ in the equations of the principal axes [\Go{\Here-e-2-118-7}{\S~118, (7)}], each of the three equations is satisfied for only one value of $r$. Thus $\pi_0$ cannot lie on more than three of the principal axes, and $\pi_0$ is sixfold.

Hence the theorem:

7. \emph{There are 28\Sic{2x291} sixfold poles, all of which can be derived from any one of them by substitutions of the group. Three principal axes of the group pass through each of these poles.}

The pole $\pi_0$ lies on none of the lines $T_{s,r}$. This is easy to show by setting $x_1 = x_2 = x_3$ in the expressions \Go{\Here-e-2-119-4}{(4)} and then replacing $\alpha^2, \beta^2, \gamma^2$ by their expressions in terms of $\varepsilon$. It is then easy to see (using the irreducibility of the cyclotomic equation) that none of these expressions vanishes.

\WSec{2}{120}{The configuration of the group $G_{168}$.}{The configuration of the group G₁₆₈.}
We will call the set of all the straight lines and points we have considered in the preceding sections the \emph{configuration of the group} $G_{168}$. The word has the same meaning here as in more recent usage in geometry\footnote{The expression was introduced by Reye: ``Geometrie der Lage.'' vol.~I, 2nd ed. (1876).}.

We describe this configuration a little more closely below, without adding anything new, simply to make the theorems of the last few sections easier to picture and to see as a whole.

In this configuration we have:
\[\begin{aligned}
&\text{21 lines } A \text{ (the principal axes)}, \\
&\text{21 points } a \text{ (the eightfold poles)}, \\
&\text{28 lines } T, \\
&\text{28 points } t \text{ (the sixfold poles)}.
\end{aligned}\]

\NFolio{2}{452}The whole system is carried into itself by the 168 substitutions of the group.
\[\begin{aligned}
&\text{On every line } A \text{ lie four points } a. \\
&\text{Through every point } a \text{ pass four lines } A. \\
&\text{On every line } T \text{ lie three points } a. \\
&\text{Through every point } t \text{ pass three lines } A.
\end{aligned}\]

\emph{The points} $a$ and $t$ \emph{together form the complete system of all the points of intersection of the lines} $A$.

For 21 straight lines intersect in 210 points, and three or six of these coincide when three or four of the lines pass through one point. But we have
\[210 = 21\cdot 6 + 28\cdot 3.\]

\emph{On each line} $A$ \emph{lie four points} $t$.

For three lines $A$ pass through each point $t$, and each line $A$ must contain the same number of points $t$ (because each line $A$ can be transformed into any other). So if $x$ is the number of these points, we have $x\cdot 21 : 3 = 28$, hence $x = 4$. We conclude in the same way:

\emph{Through each point} $a$ \emph{pass four lines} $T$.

None of the points $t$ lies on a line $T$.

If we denote the $\nu$-fold poles by $P_\nu$, we have the following systems of poles:
\[\begin{aligned}
&21 \text{ eightfold poles } P_8, \\
&28 \text{ sixfold} \;\text{\dito}\; P_6, \\
&42 \text{ fourfold} \;\text{\dito}\; P_4, \\
&56 \text{ threefold} \;\text{\dito}\; P_3, \\
&24 \text{ sevenfold} \;\text{\dito}\; P_7, \\
&\text{infinitely many twofold poles } P_2.
\end{aligned}\]

The $P_2$ are all the points of the principal axes other than $P_4, P_6, P_8$; the points $P_4$ lie two to a line $A$; the points $P_3$ lie two to a line $T$; the points $P_7$ do not lie on the lines $A$ (we will see later that they do not lie on $T$ either).

The system of axes corresponds exactly to the system of poles. Every straight line through an eightfold pole is an axis (these include the principal axes, four lines $T$, and two lines joining the $P_8$ to $P_4$). We might therefore
\NFolio{2}{453}aptly call the $P_8$ the \emph{principal poles} and denote the axes through them by $A_8, A_6, A_4, A_2$.

We should also single out the 28 pairs of lines joining a $P_6$ to its two corresponding $P_3$, which we can denote by $A_3$, and finally the 24 lines joining pairs of $P_7$ that belong together, with the sides of the coordinate triangle as their representatives; we can denote these by $A_7$.

\WSec{2}{121}{Invariant curves of the group $G_{168}$.}{Invariant curves of the group G₁₆₈.}
A form of the $\mu^{\text{th}}$ degree, $\varphi\,(x_1, x_2, x_3)$, will in general go over into 168 different forms under the substitutions of the group. For particular forms of $\varphi$, however, this number may be smaller, and then the substitutions that leave $\varphi$ unchanged form a group $G'$ contained in $G_{168}$ whose order must be a divisor of 168. The number of forms into which $\varphi$ goes over is the index of the divisor $G'$, and each of these different forms of $\varphi$ is left unchanged by a group conjugate to $G'$. The form $\varphi$ is an absolute invariant of the group $G'$.

The equation $\varphi = 0$ represents a curve referred to the coordinate triangle $x_1, x_2, x_3$, and the substitutions of $G_{168}$ accordingly map this curve onto other curves. If the 168 image curves are not all distinct, the curve $\varphi$ remains unchanged under the substitutions of a group $G'$, or changes only by a constant factor, and is therefore a relative invariant of $G'$. A straight line is left unchanged by a substitution other than the identity only if it belongs to the axes described in the preceding section.

All properties and relations among points, lines, and curves that cannot be destroyed by linear transformations (the so-called projective properties of geometry) are preserved in the images. If, for example, a straight line is a tangent, an inflectional tangent, or a double tangent to a curve, all the images of the straight line stand in the same relation to the images of the curve. So too if a point
\NFolio{2}{454}is a double point, a point of inflection, a cusp, a point of contact of a double tangent, and so on.

Among the forms $\varphi$, what chiefly matters to us now are those left unchanged by the whole group: the invariants, of which there are only absolute ones here, since the group is simple (\Go{\Here-s-2-40}{\S~40}). If $\Phi\,(x_1, x_2, x_3)$ is such a form, we will call the curve represented by the equation $\Phi = 0$ an invariant curve of the group. There are 168 mappings of the plane onto itself under which every point of the curve goes to a point of the same curve. If any point lies on this curve, then so do all its images.

In general the number of points of the curve connected in this way is 168, and in any case it is no larger. If it is smaller, the points must be \emph{poles}, and the number of image points is a divisor of 168 (namely 24 for the $P_7$, 21 for the $P_8$, 28 for the $P_6$, 42 for the $P_4$, 56 for the $P_3$, and 84 for a system of corresponding $P_2$). If a pole of one of these kinds lies on the curve, then all poles of the same kind lie on it.

\WSec{2}{122}{The first invariant of the group $G_{168}$ and the fundamental curve.}{The first invariant of the group G₁₆₈ and the fundamental curve.}
To form the invariants of our group, then, we look for forms in the three variables $x_1, x_2, x_3$ that are unchanged by the three substitutions $\chi, \tau, \omega$ (\Go{\Here-s-2-115}{\S~115}). This is enough, since the whole group can be composed from these three substitutions (\Go{\Here-s-2-72}{\S~72}). Now $\chi$ is a cyclic interchange of the three variables $x_1, x_2, x_3$, and $\tau$ denotes the substitution
\[\begin{pmatrix} x_1, & x_2, & x_3 \\ \varepsilon x_1, & \varepsilon^2 x_2, & \varepsilon^4 x_3 \end{pmatrix}.\]

If, then, an invariant contains a term $x_1^{h_1} x_2^{h_2} x_3^{h_3}$, where $h_1, h_2, h_3$ are nonnegative integers, invariance under $\tau$ requires that
\Weq{e-2-122-1}{1}{h_1 + 2h_2 + 4h_3 \equiv 0 \pmod{7},}
\NFolio{2}{455}and invariance under $\chi$ requires that along with this one term the two corresponding terms
\[x_2^{h_1} x_3^{h_2} x_1^{h_3}, \quad x_3^{h_1} x_1^{h_2} x_2^{h_3}\]
appear in the function, unless $h_1 = h_2 = h_3$. Then there is the condition of invariance under $\omega$. We will now see how to meet these requirements, and to begin with, how to make the degree $m$ of the invariant, that is, the sum $h_1 + h_2 + h_3$, as small as possible.

Clearly condition \Go{\Here-e-2-122-1}{(1)} cannot be satisfied when $m < 3$. If the sum is $= 3$, we must have $h_1 = h_2 = h_3 = 1$; but the product $x_1 x_2 x_3$ is clearly not unchanged by $\omega$. The smallest value to consider is therefore $m = 4$, and so we must find all the nonnegative solutions of
\[\begin{aligned}
h_1 + h_2 + h_3 &= 4 \\
h_1 + 2h_2 + 4h_3 &\equiv 0 \pmod{7}.
\end{aligned}\]
Eliminating $h_1$ gives
\[h_2 + 3h_3 \equiv 3 \pmod{7},\]
from which we get the only possible solutions,
\[\begin{aligned}
h_3 &= 0, & h_2 &= 3, & h_1 &= 1 \\
h_3 &= 1, & h_2 &= 0, & h_1 &= 3 \\
h_3 &= 3, & h_2 &= 1, & h_1 &= 0,
\end{aligned}\]
and thus the \emph{only} form of the $4^{\text{th}}$ degree that is unchanged by $\chi$ and $\tau$:
\Weq{}{2}{f\,(x_1, x_2, x_3) = x_1^3 x_3 + x_2^3 x_1 + x_3^3 x_2.}

To test the effect of the substitution $\omega$ on the function $f$, we set
\Weq{e-2-122-3}{3}{\begin{aligned}
x_1 &= \alpha y_1 + \beta y_2 + \gamma y_3 \\
x_2 &= \beta y_1 + \gamma y_2 + \alpha y_3 \\
x_3 &= \gamma y_1 + \alpha y_2 + \beta y_3,
\end{aligned}}
where the coefficients $\alpha, \beta, \gamma$ have the meaning assigned in \Go{\Here-s-2-115}{\S~115}, and assume that \Go{\Here-e-2-122-3}{(3)} carries out the transformation
\Weq{}{4}{F\,(y_1, y_2, y_3) = f\,(x_1, x_2, x_3).}
We form the second derivatives of $F$ with respect to $y_1, y_2, y_3$, using \Go{\Here-e-2-122-3}{(3)} and the formulas
\[\begin{aligned}
&\tfrac{1}{6} f''(x_1, x_1) = x_1 x_3, \quad \tfrac{1}{6} f''(x_2, x_2) = x_2 x_1, \quad \tfrac{1}{6} f''(x_3, x_3) = x_3 x_2 \\
&\tfrac{1}{3} f''(x_2, x_3) = x_3^2, \quad \tfrac{1}{3} f''(x_3, x_1) = x_1^2, \quad \tfrac{1}{3} f''(x_1, x_2) = x_2^2.
\end{aligned}\]

\NFolio{2}{456}This gives:
\[\begin{aligned}
\tfrac{1}{6} F''(y_1, y_1) &= x_1 x_3 \alpha^2 + x_2 x_1 \beta^2 + x_3 x_2 \gamma^2 \\
&\quad + x_3^2 \beta\gamma + x_1^2 \alpha\gamma + x_2^2 \alpha\beta, \\
\tfrac{1}{3} F''(y_2, y_3) &= 2x_1 x_3 \beta\gamma + 2x_2 x_1 \alpha\gamma + 2x_3 x_2 \alpha\beta \\
&\quad + x_3^2 (\beta\gamma + \alpha^2) + x_1^2 (\alpha\gamma + \beta^2) + x_2^2 (\alpha\beta + \gamma^2).
\end{aligned}\]

Now the solutions of the system \Go{\Here-e-2-122-3}{(3)} are of the same form ($y_1 = \alpha x_1 + \beta x_2 + \gamma x_3,\Br  \dots$), so from this we get:
\[\begin{aligned}
\tfrac{1}{6} F''(y_1, y_1) - y_1 y_3 &= \\
x_1 x_3 (\alpha^2 - \alpha\beta - \gamma^2) + x_2 x_1 (\beta^2 - \beta\gamma - \alpha^2) &+ x_2 x_3 (\gamma^2 - \beta^2 - \alpha\gamma), \\
\tfrac{1}{3} F''(y_2, y_3) - y_3^2 &= \\
x_1^2 (\beta^2 + \alpha\gamma - \gamma^2) + x_2^2 (\gamma^2 + \alpha\beta - \alpha^2) &+ x_3^2 (\alpha^2 + \beta\gamma - \beta^2).
\end{aligned}\]

The coefficients on the right-hand side of these equations $(\alpha^2 - \alpha\beta - \gamma^2) \dots$ vanish, as the values of $\alpha, \beta, \gamma$ [\Go{\Here-e-2-115-11}{\S~115, (11)}] show. So if we also apply a cyclic interchange of the $x$, which brings about a cyclic interchange of the $y$, we get:
\[\begin{aligned}
&\tfrac{1}{6} F''(y_1, y_1) = y_1 y_3, \quad \tfrac{1}{6} F''(y_2, y_2) = y_2 y_1, \quad \tfrac{1}{6} F''(y_3, y_3) = y_3 y_2, \\
&\tfrac{1}{3} F''(y_2, y_3) = y_3^2, \quad \tfrac{1}{3} F''(y_3, y_1) = y_1^2, \quad \tfrac{1}{3} F''(y_1, y_2) = y_2^2.
\end{aligned}\]

Hence by Euler's theorem [Vol.~I, \Go{\Here-e-1-17-6}{\S~17, (6)}] we get
\[F\,(y_1, y_2, y_3) = y_1^3 y_3 + y_2^3 y_1 + y_3^3 y_2,\]
which proves that the function $f\,(x_1, x_2, x_3)$ is indeed an invariant of our group $G_{168}$. Apart from an arbitrary constant factor, it is the only invariant of the $4^{\text{th}}$ degree.

If $x_1, x_2, x_3$ are coordinates in the plane, the equation
\Weq{}{5}{f\,(x_1, x_2, x_3) = 0}
represents a \emph{curve of the fourth order}, which we will call the \emph{fundamental curve} of the group, or the curve $f$, and there are 168 mappings of the plane onto itself under which to each point of this curve there corresponds a point of the curve. If a point lies on the fundamental curve, all its images lie on it too. The number of distinct images of a point can drop to a number smaller than 168, and always to a divisor of 168, only if the point is a pole.

\NFolio{2}{457}The straight line $x_1 = 0$ intersects the curve in three points that coincide at $x_3 = 0$ and in a fourth point, separate from them, at $x_2 = 0$. So the vertices of the coordinate triangle are \emph{points of inflection} of the curve, and the sides are the inflectional tangents. If we label the sides of the coordinate triangle 1, 2, 3 and give the opposite vertices the same numbers, side 1 is the inflectional tangent at point 2, side 2 at point 3, and side 3 at point 1.

We now examine the positions of the poles and axes in relation to the fundamental curve. Since the vertices of the coordinate triangle are sevenfold poles, we conclude first of all \emph{that all the sevenfold poles $P_7$ lie on the fundamental curve.}

Like the vertices themselves, they are all points of inflection of the curve, and they are arranged in eight inflection triangles.

\emph{The threefold poles} $P_3$ \emph{also lie on the fundamental curve; for if we set}
\[x_2 = \varrho\,x_1, \quad x_3 = \varrho^2 x_1\]
or
\[x_2 = \varrho^2 x_1, \quad x_3 = \varrho\,x_1,\]
where $\varrho$ is a cubic root of unity, then $f(x_1, x_2, x_3)$ reduces to
\[1 + \varrho + \varrho^2 = 0.\]

To find the points of intersection of the line joining them,
\[T = x_1 + x_2 + x_3 = 0,\]
with the fundamental curve, we set $x_3 = -x_1 - x_2$, which turns $f(x_1, x_2, x_3) = 0$ into
\[x_1^3(x_1+x_2) - x_2^3 x_1 + (x_1+x_2)^3 x_2 = (x_1^2+x_1x_2+x_2^2)^2 = 0.\]
Since the left-hand side is a square, the four points of intersection coincide in pairs, and it follows that the line $T$ is a double tangent to the fundamental curve.

\emph{The 28 lines $T$ are double tangents to the fundamental curve; their points of contact are the 56 poles $P_3$.}

Incidentally, it follows that the points $P_7$ do not lie on the lines $T$, since a double tangent cannot have any other point of intersection with the curve besides its points of contact.

\emph{The sixfold and eightfold poles do not lie on the fundamental curve.}

\NFolio{2}{458}For the points $P_6$ this is immediate: setting [by \Go{\Here-e-2-119-1}{\S~119, (1)}] $x_1 = x_2 = x_3 = 1$ makes $f(x_1, x_2, x_3) = 3$, so it does not vanish. To show the same thing for the $P_8$, we set, by \Go{\Here-e-2-118-10}{\S~118, (10)},
\[x_1 = \alpha\gamma\varepsilon^4, \quad x_2 = \beta\gamma\varepsilon,
\quad x_3 = \alpha\beta\varepsilon^2,\]
which, since $\alpha\beta\gamma = \frac{1}{7}$ [\Go{\Here-e-2-115-14}{\S~115, (14)}], gives
\[f(x_1, x_2, x_3) = \frac{1}{7}(\alpha^3\gamma^2 + \beta^3\alpha^2 + \gamma^3\beta^2).\]
If in this expression we set [by \Go{\Here-e-2-115-8}{\S~115, (8)}]
\[\alpha^3 = \alpha\beta\gamma - \alpha^2, \quad \beta^3 = \alpha\beta\gamma - \beta^2,
\quad \gamma^3 = \alpha\beta\gamma - \gamma^2,\]
we get
\Weq{}{6}{f(x_1, x_2, x_3) = \tfrac{1}{7}\alpha\beta\gamma(\alpha^2+\beta^2+\gamma^2) - \tfrac{1}{7}(\alpha^2\gamma^2+\beta^2\alpha^2+\gamma^2\beta^2).}

But from \Go{\Here-e-2-115-6}{\S~115, (6)}, \Go{\Here-e-2-115-7}{(7)} it follows that
\[\alpha^2 + \beta^2 + \gamma^2 = 1,\]
\[\Tight \alpha^2\gamma^2 + \beta^2\alpha^2 + \gamma^2\beta^2 = -2\alpha\beta\gamma(\alpha+\beta+\gamma) = \frac{2}{7},
\Sic{2x292}\]
so
\[f(x_1, x_2, x_3) = -\frac{1}{49}
\Sic{2x293}\]
is nonzero.

All the points where the 21 principal axes intersect one another are the poles $P_6$ and $P_8$, so no two principal axes intersect on the fundamental curve. Thus the points of intersection of the principal axes with the fundamental curve can only be fourfold or twofold poles. To decide between these, consider the following. If there is a $P_2$ among the points of intersection of the principal axis $A$ with the fundamental curve, then all four points of intersection are distinct and all are twofold poles. But if a $P_4$ lies on $A$ and $f$, then the second $P_4$ lying on $A$ also lies on $f$, and there can be no other point of intersection of $A$ and $f$, since such a point would be a $P_2$ and would entail four more $P_2$. Thus the four points of intersection of $A$ and $f$ must coincide in pairs, and $A$ is a double tangent. But we have seen that the 28 lines $T$ are double tangents, and a curve of the fourth order cannot have more than 28 double tangents. So the assumption is untenable, and it follows that the points of intersection of the fundamental curve with the principal axes are twofold poles.

Thus, denoting the particular twofold poles on the curve $f$ by $\bar P_2$, we have the following distinguished systems of points:
\NFolio{2}{459}\[24\,P_7,\ 56\,P_3,\ 84\,\bar P_2 \ \text{ on the curve } f;\]
\[\Tight 21\,P_8,\ 42\,P_4,\ 28\,P_6 \ \text{ not on the curve } f.\]

All other points of the curve $f$ go over into 168 distinct points under the substitutions of the group.

It follows at once that the curve $f$ cannot have a double point, let alone break up into curves of lower degrees. For suppose it had a double point. Then all its images would have to be double points too, and since a curve of the fourth order, even if it breaks up, cannot have more than six double points unless it has infinitely many double points, that is, components counted twice, $f$ would have to be the square of a quadratic form. The square root of $f$ would then also have to be an invariant, yet there are no quadratic invariants.

We can also easily show directly that the fundamental curve has no double point; for the conditions for a double point are
\[f'(x_1) = 3x_1^2x_3 + x_2^3 = 0,\]
\[\Tight f'(x_2) = 3x_2^2x_1 + x_3^3 = 0,\]
\[\Tight f'(x_3) = 3x_3^2x_2 + x_1^3 = 0,\]
and these equations can be satisfied only if $x_1, x_2, x_3$ vanish (\Go{\Here-s-2-86}{\S~86}).

For brevity we will call a system of points, any one of which can be transformed into any other by substitutions of the group, a \emph{system of connected points}.

\WSec{2}{123}{The higher invariants.}{The higher invariants.}
By theorem 4, \Go{\Here-s-2-40}{\S~40}, we can derive further invariants of our group by forming covariants of the form $f$. We will consider the covariants discussed in general in \Go{\Here-s-2-87}{\S~87}, and first form the Hessian covariant
\Weq{}{1}{\Delta = \frac{1}{54}
\begin{vmatrix}
f''(x_1,x_1), & f''(x_1,x_2), & f''(x_1,x_3) \\
f''(x_2,x_1), & f''(x_2,x_2), & f''(x_2,x_3) \\
f''(x_3,x_1), & f''(x_3,x_2), & f''(x_3,x_3)
\end{vmatrix},}
\NFolio{2}{460}which on expansion takes the form
\Weq{}{2}{\Delta = 5x_1^2x_2^2x_3^2 - x_1x_3^5 - x_2x_1^5 - x_3x_2^5.}

So the vertices of the coordinate triangle lie on the curve $\Delta$, and consequently all the sevenfold poles $P_7$ lie on $\Delta$ and form the complete system of points of intersection of $f$ and $\Delta$.

From \Go{\Here-e-2-87-3}{\S~87, (3)}, we get a further covariant, of the $14^{\text{th}}$ degree, namely the determinant
\Weq{e-2-123-3}{3}{C = \frac{1}{9}
\begin{vmatrix}
f''(x_1,x_1), & f''(x_1,x_2), & f''(x_1,x_3), & \Delta'(x_1) \\
f''(x_2,x_1), & f''(x_2,x_2), & f''(x_2,x_3), & \Delta'(x_2) \\
f''(x_3,x_1), & f''(x_3,x_2), & f''(x_3,x_3), & \Delta'(x_3) \\
\Delta'(x_1), & \Delta'(x_2), & \Delta'(x_3), & 0
\end{vmatrix}.}

The determinant $C$ can be calculated from \Go{\Here-e-2-123-3}{(3)}, though the calculation is rather long. It gives the expression
\Weq{}{4}{\begin{aligned}C ={}& \sum x_1^{14} - 34x_1x_2x_3\,\sum x_1^{10}x_3 - 250x_1x_2x_3\,\sum x_1^8x_2^3\\ &+ 375x_1^2x_2^2x_3^2\,\sum x_1^6x_3^2 + 18\,\sum x_1^7x_2^7 - 126x_1^3x_2^3x_3^3\,\sum x_1^3x_2^2,\end{aligned}\Sic{2x294}}
where the sign $\sum$ means that we are to take the sum of the three terms obtained from the first by cyclically interchanging $x_1, x_2, x_3$. Calculating just the first term $x_1^{14}$ is enough to show that the curve $C = 0$ does \emph{not} pass through the vertices of the coordinate triangle.

By \Go{\Here-e-2-87-6}{\S~87, (6)}, we get a fourth invariant, of the $21^{\text{st}}$ degree, by forming the functional determinant of the three forms $f$, $\Delta$, $C$:
\Weq{}{5}{K = \frac{1}{14}
\begin{vmatrix}
f'(x_1), & \Delta'(x_1), & C'(x_1) \\
f'(x_2), & \Delta'(x_2), & C'(x_2) \\
f'(x_3), & \Delta'(x_3), & C'(x_3)
\end{vmatrix},}
which can likewise be calculated from this. We give here only the first three terms, which show that this curve, too, does not pass through the vertices of the coordinate triangle:
\Weq{}{6}{K = x_1^{21} + x_2^{21} + x_3^{21} + \cdots\footnotemark{}.}
\footnotetext{The expressions worked out in full can be found in Gordan's paper ``Ueber die typische Darstellung der ternären biquadratischen Form $f = x_1^3x_2 + x_2^3x_3 + x_3^3x_1$'' [Mathem. Annalen, vol.~XVII, p.~366 (1880)]. Also in Klein-Fricke, Modulfunctionen, vol.~I, p.~734.}

\NextFolio{2}{461}\WSec{2}{124}{The full system of invariants.}{The full system of invariants.}
We can now prove that the forms $f, \Delta, C, K$ constitute a full system of invariants of the group, that is, every invariant of the group can be expressed as an integral rational function of these four. We rely on \emph{Bézout}'s theorem (Vol.~I, \Go{\Here-s-1-49}{\S~49}), that two curves of the $m^{\text{th}}$ and $n^{\text{th}}$ orders with more than $mn$ points in common must have a common component. Points of contact are to be counted twice or with higher multiplicity. All the points of intersection of two invariant curves either form a single connected system or fall into systems of connected points, and all the points in such a system must be counted the same number of times.

Let $\Phi$ be an invariant of the $m^{\text{th}}$ order that does not contain the function $f$ as a factor, and suppose that among the points of intersection of the curve $\Phi$ and $f$ the poles $P_7$ occur $h_1$ times, the poles $P_3$ occur $h_2$ times, and the poles $\overline{P}_2$ occur $h_3$ times. Suppose there are also $h_4$ systems of 168 connected points each, of which several may coincide (in the case of tangency) in a system counted more than once. Then the total number of points of intersection of the two curves is
\[4m = 24h_1 + 56h_2 + 84h_3 + 168h_4,\]
and therefore
\Weq{e-2-124-1}{1}{m = 6h_1 + 14h_2 + 21h_3 + 42h_4,}
where $h_1, h_2, h_3, h_4$ are nonnegative integers and cannot all vanish. Hence the smallest value $m$ can have is 6, and an invariant curve of the $6^{\text{th}}$ order must pass through the 24 points $P_7$, as we have already shown for $\Delta$. If $\Delta'$ is a second invariant of the $6^{\text{th}}$ order, which must therefore also pass through the points $P_7$, we can choose the constant $a$ in $\Delta' - a\Delta$ so that the invariant curve $\Delta' - a\Delta = 0$ passes through any $25^{\text{th}}$ point of $f$. But then, if $\Delta' - a\Delta$ does not vanish identically, by \emph{Bézout}'s theorem $\Delta' - a\Delta$ must be divisible by $f$. The quotient would be an invariant of the second order, which does not exist; so $\Delta' - a\Delta$ must be identically zero.

\NFolio{2}{462}If $h_1 = 2$, $h_2 = h_3 = h_4 = 0$, then $m = 12$. An invariant curve $\Phi$ of the $12^{\text{th}}$ order must touch the curve $f$ at the 24 points $P_7$, and if we choose the constant $a$ in $\Phi - a\Delta^2$ suitably, this function must be divisible by $f$. The quotient, as an invariant of the $8^{\text{th}}$ order, can only be of the form $bf^2$, so $\Phi$ is of the form $a\Delta^2 + bf^3$. In the same way we can conclude that an invariant of the $18^{\text{th}}$ order must have the form $a\Delta^3 + b\Delta f^3$.

\emph{All invariants of the $6^{\text{th}}$, $12^{\text{th}}$, and $18^{\text{th}}$ orders are therefore rational functions of $\Delta$ and $f$.}

The next value $m$ can have by \Go{\Here-e-2-124-1}{(1)} is $m = 14$. In this case $h_2 = 1$, while $h_1, h_3, h_4$ are all zero. Thus all invariants of the $14^{\text{th}}$ order pass through the 56 points $P_3$, which form the complete system of points of intersection of such an invariant curve with the fundamental curve. This holds for the invariant $C$ as well. If we have a second invariant $C'$ of the $14^{\text{th}}$ order, we can again choose the constant $a$, as above, so that $C' - aC$ is divisible by $f$. The quotient is an invariant of the $10^{\text{th}}$ order, and since there is no invariant of the $10^{\text{th}}$ order besides $f\Delta$, it follows:

\emph{Every invariant of the $14^{\text{th}}$ order can be written in the form}
\[aC + bf^2\Delta,\]
\emph{where $a, b$ are constants. Conversely, every expression of this form is an invariant of the $14^{\text{th}}$ order.}

By \Go{\Here-e-2-124-1}{(1)}, $m$ can next have the value 20, namely for $h_1 = h_2 = 1$. An invariant of the $20^{\text{th}}$ order must therefore pass through the points $P_7$ and $P_3$, that is, through the 80 points of intersection of $f$ with $\Delta C$. From this we can conclude, just as before, that an invariant of the $20^{\text{th}}$ degree can be written in the form
\[f^2(a\Delta^2 + bf^3) + cC\Delta,
\Sic{2x295}\]
where $a, b, c$ are arbitrary constants. There is no independent invariant of the $20^{\text{th}}$ order.

Suppose now that $K'$ and $K$ are two invariants of the $21^{\text{st}}$ order. By \Go{\Here-e-2-124-1}{(1)}, both must pass through the 84 points $\overline{P}_2$, so we can choose $a$ to make $K' - aK$ divisible by $f$. The quotient would be an invariant
\NFolio{2}{463}of the $17^{\text{th}}$ degree, which does not exist, and so $K'$ is identical to $aK$.

\emph{Thus apart from a constant factor there is only one invariant of the $21^{\text{st}}$ degree.}

Now the system of the 21 principal axes is itself an invariant of the $21^{\text{st}}$ degree, from which we conclude:

\emph{The invariant $K$ splits into 21 linear factors which, when set equal to zero, represent the principal axes of the group.}

We can then form an invariant of the $42^{\text{nd}}$ degree, namely
\Weq{e-2-124-2}{2}{\Delta^7 - kC^3 = Q,}
where $k$ is an arbitrary constant. We can choose this constant so that the curve $Q$ passes through an arbitrarily given point on $f$, and it must then also pass through all the points connected with it. Thus we can choose $k$ in $Q$ so that the curve $Q$ cuts out any given system of connected points on the curve $f$.

Let $\Phi$ now be any invariant not divisible by $f$ that passes $h_1, h_2, h_3$ times through the poles $P_7, P_3, \overline{P}_2$ and also through arbitrary systems $S_1, S_2, \ldots$ of connected points on $f$, some of which may coincide. We first form, by \Go{\Here-e-2-124-2}{(2)}, the forms $Q_1, Q_2, \ldots$ that vanish at the systems $S_1, S_2, \ldots$, and then the form
\[\Psi = \Phi - a\Delta^{h_1} C^{h_2} K^{h_3} Q_1 Q_2 \ldots.\]

For every value of the constant $a$, the curve $\Psi$ passes through all the points of intersection of $\Phi$ and $f$. So if we choose $a$ to make $\Psi$ pass through some point of $f$ distinct from those, $\Psi$ is divisible by $f$, and hence
\[\Phi = a\Delta^{h_1} C^{h_2} K^{h_3} Q_1 Q_2 \cdots + f\Phi_1.\]

Here $\Phi_1$ is again an invariant, but of lower degree than $\Phi$, and this proves by complete induction the theorem:

\emph{Every invariant of the group can be expressed as an integral rational function of the four fundamental invariants $f, \Delta, C, K$.}

If we choose the constant $k$ in \Go{\Here-e-2-124-2}{(2)} so that the curve $Q$ passes through one of the poles $\overline{P}_2$, then it cannot pass through any point of the curve $f$ not
\NFolio{2}{464}connected with $\overline{P}_2$. For it cannot pass through the points $P_7, P_3$, since at these either $\Delta$ or $C$ vanishes. Nor can it pass through a point of the fundamental curve that is not a pole, for then it would have to pass through the 168 connected points and could not pass through the pole $\overline{P}_2$. But then we can choose the constant $h$ to make $K^2 - hQ$ divisible by $f$.

The quotient is an invariant of degree lower than the $42^{\text{nd}}$, but in any case of even degree, so if we express it in terms of the fundamental invariants, $K$ cannot occur in it. It follows:

\emph{The invariant $K^2$ can be expressed rationally in terms of $f, \Delta, C$.}

If, in accordance with this theorem, we write $K^2$ in the form
\Weq{e-2-124-3}{3}{K^2 = \sum\, af^{\nu}\Delta^{\nu_1}C^{\nu_2},}
where the $a$ are numerical coefficients, then the only terms that can occur in this sum are those in which
\[2\nu + 3\nu_1 + 7\nu_2 = 21.\]
Listing the possible values of $\nu, \nu_1, \nu_2$ shows that there is a linear relation with numerical coefficients among the forms
\[\begin{gathered}
K^2,\quad \Delta^7,\quad C^3,\quad f\Delta^4 C,\quad f^2\Delta C^2,\quad f^3\Delta^5,\\
f^4\Delta^2 C,\quad f^6\Delta^3,\quad f^7 C,\quad f^9\Delta.
\end{gathered}\]

Writing this relation in the form
\Weq{}{4}{K^2 = \Phi\Delta + \Psi C,}
where $\Phi, \Psi$ are invariants as well, lets us draw one more geometric conclusion.

The curves $\Delta$ and $C$ certainly do not intersect on the curve $f$, since all the points of intersection of $\Delta$ with $f$ are the $P_7$, and those of $C$ with $f$ are the $P_3$. But when $\Delta$ and $C = 0$, we also have $K = 0$, so \emph{all the points of intersection of $\Delta$ and $C$ lie on the 21 principal axes of the group}\footnote{Gordan worked out relation \Go{\Here-e-2-124-3}{(3)} in full by the methods of invariant theory (Mathem. Annalen, vol.~XVII, p.~371).

We give the formula from that paper here in the notation we have been using:
\[K^2 = C^3 - 88f^2\Delta C^2 + 16\cdot 63f\Delta^4 C + 17\cdot 64f^4\Delta^2 C
- 256f^7 C + 27\cdot 64\Delta^7 - 128\cdot 469f^3\Delta^5 + 43\cdot 512f^6\Delta^3
- 2048f^9\Delta.\]}.

\NFolio{2}{465}Relation \Go{\Here-e-2-124-3}{(3)} can be used to eliminate from an expression in the invariants all powers of $K$ except the first. This also gives:

\emph{An invariant of even degree can be expressed rationally in terms of $f, \Delta, C$, and an invariant of odd degree can be expressed as the product of $K$ with an invariant of even degree.}

\UnitStart{c-2-15}{2}{Chapter 15. The form problem of the group G₁₆₈ and the theory of equations of the seventh degree.}{Volume II, Chapter 15}
\NextFolio{2}{466}\ChapterHead{Fifteenth Chapter.}{The form problem of the group $G_{168}$ and the theory of equations of the seventh degree.}
\WSec{2}{125}{The resolvents of the form problem.}{The resolvents of the form problem.}
By the general theory, the form problem for the group $G_{168}$ (\Go{\Here-s-2-43}{\S~43}) first gives an equation of the $168^{\text{th}}$ degree whose coefficients are invariants. But each divisor of the group leads to a resolvent of lower degree, namely of degree equal to the index of the divisor.

Here we will consider only the two most interesting cases of such divisors, namely the octahedral group
\Weq{}{1}{G_{24} = \chi^\lambda \omega^\mu \Theta^\nu,}
and the group of the $21^{\text{st}}$ order
\Weq{}{2}{G_{21} = \tau^\varrho \chi^\lambda \ (\S\,72),}
which lead us to resolvents of the $7^{\text{th}}$ and $8^{\text{th}}$ degrees.

As for the resolvents of the $7^{\text{th}}$ degree, we can start from the principal axes of the group in forming them. For a principal axis is left unchanged by the group $\omega^\mu \Theta^\nu$, and the whole group $G_{24}$ takes it into three different lines. So there must be seven triples of principal axes determined by an equation of the $7^{\text{th}}$ degree.

Let us set, as in \Go{\Here-e-2-118-7}{\S~118, (7)},
\Weq{e-2-125-3}{3}{\begin{aligned}
A_1 &= \alpha\gamma x_1 + \gamma\beta\varepsilon^3 x_2 + \alpha\beta\varepsilon^2 x_3 \\
A_2 &= \beta\gamma\varepsilon^3 x_1 + \alpha\beta\varepsilon^2 x_2 + \alpha\gamma x_3 \\
A_3 &= \alpha\beta\varepsilon^2 x_1 + \alpha\gamma x_2 + \beta\gamma\varepsilon^3 x_3.
\end{aligned}}
\NFolio{2}{467}Then $A_1=0$, $A_2=0$, $A_3=0$ are the equations of three of these axes. The substitution $\chi$ cyclically permutes $A_1, A_2, A_3$. Under the substitution $\Theta$ the functions $A_1, A_2, A_3$ undergo the following permutation:
\[\begin{pmatrix} A_1, & A_2, & A_3 \\ A_1, & -A_3, & A_2 \end{pmatrix},\]
as a simple calculation shows if we actually carry out the substitution $\Theta$ and use the formulas of \Go{\Here-s-2-115}{\S~115}.

To give at least an idea of how the calculation goes, note that $A_1$ becomes, under the substitution $\Theta$ [\Go{\Here-e-2-115-10}{\S~115, (10)}],
\[\alpha(\gamma^2\varepsilon^2 + \beta\gamma\varepsilon^3 + \beta^2\varepsilon^5)x_1 + \gamma(\alpha^2\varepsilon^6 + \beta^2 + \alpha\beta\varepsilon^2)x_2 + \beta(\alpha\gamma + \gamma^2\varepsilon + \alpha^2\varepsilon^3)x_3.\]
But by \Go{\Here-e-2-115-8}{\S~115, (8)}, \Go{\Here-e-2-115-17}{(17)}, \Go{\Here-e-2-115-11}{(11)}, we have
\[\begin{aligned}
\gamma^2\varepsilon^2 + \beta\gamma\varepsilon^3 + \beta^2\varepsilon^5 &= \gamma^2\varepsilon^2 + \alpha^2\varepsilon^3 + \beta^2\varepsilon^5 + \alpha\varepsilon^3 \\
&= \alpha(\varepsilon^4+\varepsilon^{-4}) = h(\varepsilon-\varepsilon^{-1}) = \gamma,
\end{aligned}\]
so the coefficient of $x_1$ is $\alpha\gamma$, as in $A_1$. The other expressions can be rewritten in the same way. Now since $\omega$ can be composed from $\Theta$ and $\chi$ (\Go{\Here-s-2-72}{\S~72}), it follows that the quantities $A_1^2, A_2^2, A_3^2$ are merely permuted by the group $G_{24}$, and hence their symmetric functions are roots of resolvents of the $7^{\text{th}}$ degree.

The simplest symmetric function of these quantities is the sum
\Weq{e-2-125-4}{4}{A_1^2 + A_2^2 + A_3^2,}
and we will introduce it, multiplied by a suitable numerical factor, as the unknown of the resolvent.

If we arrange sum \Go{\Here-e-2-125-4}{(4)} in terms of $x_1, x_2, x_3$, we get an expression for it of the form
\[\lambda(x_1^2+x_2^2+x_3^2) + \mu(x_2x_3+x_3x_1+x_1x_2),\]
where, by \Go{\Here-e-2-125-3}{(3)},
\[\begin{aligned}
\lambda &= (\alpha^2\gamma^2\varepsilon^{-1} + \beta^2\gamma^2\varepsilon^{-2} + \alpha^2\beta^2\varepsilon^3)\varepsilon \\
\mu &= 2\alpha\beta\gamma(\alpha\varepsilon+\beta\varepsilon^{-3}+\gamma\varepsilon^2)\varepsilon.
\end{aligned}\]

Here we have taken the factor $\varepsilon$ out of the parentheses so that the other factor is unchanged when $\varepsilon$ and $\varepsilon^2$ are interchanged and can therefore be expressed rationally in terms of $\sqrt{-7}$ (Vol.~I, \Go{\Here-s-1-171}{\S~171}).

\NFolio{2}{468}The formulas \Go{\Here-e-2-115-14}{\S~115, (14)} first give, quite simply,
\[\mu = \frac{2\varepsilon}{7},\]
and for $\lambda$, on substituting the values of $\alpha, \beta, \gamma$ from \Go{\Here-e-2-115-11}{\S~115, (11)} and using the formulas \Go{\Here-e-2-115-12}{\S~115, (12)}, \Go{\Here-e-2-115-13}{(13)}, we get
\Weq{}{5}{\begin{aligned}
\lambda &= -\varepsilon\,\frac{1+\sqrt{-7}}{14} \\
\frac{\mu}{\lambda} &= -\frac{1-\sqrt{-7}}{2}.
\end{aligned}}

If, then, we set
\[A_1^2+A_2^2+A_3^2 = \lambda z,\]
we get
\Weq{}{6}{z = x_1^2+x_2^2+x_3^2 - \frac{1-\sqrt{-7}}{2}(x_2x_3+x_3x_1+x_1x_2),}
and we will introduce this function as a root of the resolvent of the $7^{\text{th}}$ degree. The other roots are obtained from it by the substitutions $\tau^r$, so they are all included in the common form
\Weq{e-2-125-7}{7}{\begin{aligned}
z_r &= \varepsilon^{2r}x_1^2 + \varepsilon^{4r}x_2^2 + \varepsilon^{r}x_3^2 \\
&\quad - \frac{1-\sqrt{-7}}{2}(\varepsilon^{-r}x_2x_3+\varepsilon^{-2r}x_3x_1+\varepsilon^{-4r}x_1x_2) \\
&\qquad r=0, 1, 2, 3, 4, 5, 6.
\end{aligned}}

The coefficients of the equation of the $7^{\text{th}}$ degree whose roots are the seven quantities $z_r$ are invariants of our group, and their degrees are easy to give.

For if $a_\nu$ is the coefficient of $z^{7-\nu}$ in this equation, after the coefficient of the seventh power has been made 1, then $a_\nu$ is an invariant of the $2\nu^{\text{th}}$ degree. So to begin with we must have $a_1=0$, because there is no quadratic invariant. The remaining coefficients are expressed linearly and homogeneously in terms of the following combinations of invariants:
\Weq{e-2-125-8}{8}{\begin{aligned}
a_2 &\text{ by } f, \\
a_3 &\text{ \dito} \ \Delta, \\
a_4 &\text{ \dito} \ f^2, \\
a_5 &\text{ \dito} \ \Delta f, \\
a_6 &\text{ \dito} \ \Delta^2, f^3, \\
a_7 &\text{ \dito} \ C, \Delta f^2.
\end{aligned}}
\NFolio{2}{469}We therefore have eight numerical coefficients to calculate. They can be found by comparing a few terms in the expressions for the $a_\nu$ in terms of the roots on the one hand and the invariants (\Go{\Here-s-2-123}{\S~123}) on the other, and they can contain only $\sqrt{-7}$ besides rational numbers.

We will first calculate these coefficients only under the assumption that $f=0$\footnote{What makes this case particularly interesting is that, like the icosahedral equation, it leads to the transformation equations of the theory of elliptic functions.}.

We need only calculate the first terms (those with $x_1^5x_2$, $x_1^{10}x_2^2$) in the power sums $\sum z_r^3$ and $\sum z_r^6$ and apply Newton's formulas. The last coefficient follows from the single term $x_1^{14}$ in the product of the $z_r$. We first find
\[\sum z_r^3 = -3\cdot7\cdot\frac{1-\sqrt{-7}}{2}\,x_1^5x_2\dots,\]
\[\Tight \sum z_r^6 = \left[6\cdot7 + 15\cdot7\left(\frac{1-\sqrt{-7}}{2}\right)^2\right]x_1^{10}x_2^2\dots,\]
and from these the resolvent we want:
\Weq{e-2-125-9}{9}{z^7 - 7\cdot\frac{1-\sqrt{-7}}{2}\,\Delta z^4 - 7\cdot\frac{5+\sqrt{-7}}{2}\,\Delta^2 z - C = 0.}

If we want to reduce this equation to another that depends only on the ratios of the $x_1, x_2, x_3$, we set
\Weq{}{10}{z = \frac{Cu}{\Delta^2}, \quad g = \frac{\Delta^7}{C^3},}
which turns \Go{\Here-e-2-125-9}{(9)} into an equation containing only the one parameter $g$, namely
\Weq{}{11}{u^7 - 7\,\frac{1-\sqrt{-7}}{2}\,g\,u^4 - 7\,\frac{5+\sqrt{-7}}{2}\,g^2\,u - g^2 = 0.}

If we make the same substitution in the general resolvent, without setting $f$ $=0$, then we have one more parameter
\Weq{}{12}{h = \frac{f\Delta^4}{C^2}}
to introduce. The coefficients of the resolvent, apart from
\NFolio{2}{470}numerical factors, are, as we can easily see from \Go{\Here-e-2-125-8}{(8)}, in order
\[h,\ g,\ h^2,\ hg,\ (g^2,h^3),\ (g^2,h^2g),\]
where $(g^2,h^3)$, $(g^2,h^2g)$ denote homogeneous linear expressions with numerical coefficients.

The calculation can be done just as in the special case above. To simplify it, we can set $x_3=0$ and still have enough equations to find all the coefficients. We find the coefficients in order:
\[7\,\frac{1-\sqrt{-7}}{2}\,h,\]
\[\Tight -7\,\frac{1-\sqrt{-7}}{2}\,g,\]
\[\Tight -7\,(4+\sqrt{-7})\,h^2,\]
\[\Tight 14\,(2+\sqrt{-7})\,hg,\]
\[\Tight -7\,\frac{5+\sqrt{-7}}{2}\,g^2 - 7\cdot\frac{7-3\sqrt{-7}}{2}\,h^3,
\Sic{2x297}\]
\[\Tight -g^2 + \frac{131-7\sqrt{-7}}{2}\,gh^2.
\Sic{2x298}\]

The functions $g, h$ are fractional invariants that depend only on the ratios $x_1:x_2:x_3$, and we can express any other invariant with this property \emph{rationally} in terms of $g, h$. For if we write such an invariant as the quotient of two forms of the same degree with no common divisor, the numerator and denominator must be integral invariants of the same degree, because two fractional functions of the variables $x$ in lowest terms can be equal only if their numerators and denominators separately agree up to constant factors. Here the numerator and denominator cannot be of odd degree, since otherwise they would have the common factor $K$ (\Go{\Here-s-2-124}{\S~124})\Sic{2x299}. So the numerator and denominator can be expressed rationally in terms of $f, C, \Delta$, and if
\Weq{e-2-125-13}{13}{f^a\,\Delta^b\,C^c,}
is a term occurring in the numerator or denominator and $m$ is the degree of the numerator and denominator, then
\Weq{e-2-125-14}{14}{4a + 6b + 14c = m.}

\NFolio{2}{471}Substituting
\[\Delta = (g\,C^3)^{\frac{1}{7}}, \quad f = h\,C^2\,(g\,C^3)^{-\frac{4}{7}}\]
into \Go{\Here-e-2-125-13}{(13)} and using \Go{\Here-e-2-125-14}{(14)} gives, for the expression \Go{\Here-e-2-125-13}{(13)},
\[g^{b+2c}\,h^a\,C^{\frac{m}{14}}\,g^{-\frac{m}{7}}.\]
The factor $C^{\frac{m}{14}} g^{-\frac{m}{7}}$ can be canceled from the numerator and denominator, so everything is expressed rationally in terms of $g$ and $h$.

Like $g, h$, the function $u$ depends only on the ratio of the variables $x_1 : x_2 : x_3$, and it follows easily that every other function with the same property that, like $u$, admits the substitutions of the group $G_{24}$ can be expressed rationally in terms of $u, g, h$. For by the general theorems of \Go{\Here-s-2-43}{\S~43}, such a function can first be expressed as a rational function of $u$ and the invariants, and in only one way as an integral function of $u$ of no higher than the $6^{\text{th}}$ degree (Vol.~I, \Go{\Here-s-1-142}{\S~142}). The coefficients in this expression are invariants, and since $u$ depends only on the ratios, the coefficients too can depend only on the ratios, and so can be expressed rationally in terms of $g, h$.

\WSec{2}{126}{Reduction of the general resolvent of the seventh degree to the special one.}{Reduction of the general resolvent of the seventh degree to the special one.}
In the preceding section we saw two forms of the resolvent of the $7^{\text{th}}$ degree for the form problem: the special one applies when $f = 0$, that is, when the point sought lies on the fundamental curve, and the general one when the point is in an arbitrary position.

When the quantities $u, g, h$ refer to the point $(x)$, we will denote them by
\Weq{}{1}{u_x = \dfrac{\Delta^2 z}{C}, \quad g_x = \dfrac{\Delta^7}{C^3}, \quad h_x = \dfrac{f\Delta^4}{C^2}.}
The general resolvent will then be denoted by
\Weq{}{2}{R(u_x, g_x, h_x) = R_x = 0,}
and the special one follows from it by
\NFolio{2}{472}setting $h_x = 0$. The quantities $u_x, g_x, h_x$ depend only on the variables $x_1, x_2, x_3$.

Now, as Klein noted in the work cited\footnote{Mathematische Annalen, vol.~XV, p.~280.}, the solution of the general resolvent can be reduced to that of the special one by adjoining a root of a \emph{biquadratic equation}.

To prove this, we introduce a second point $(y)$ in addition to the point $(x)$ and form the polar of $f$:
\Weq{e-2-126-3}{3}{f_1(x,y) = y_1f'(x_1) + y_2f'(x_2) + y_3f'(x_3).}

If we then subject $(x)$ and $(y)$ simultaneously to the same substitution of the group $G_{168}$, the function $f_1(x,y)$ remains unchanged (Vol. I, \Go{\Here-s-1-60}{\S~60}). We now choose the point $(x)$ arbitrarily, but require the point $(y)$ to lie both on the fundamental curve and on the polar of the point $(x)$, so that both equations
\Weq{}{4}{f(y_1,y_2,y_3) = 0, \quad f_1(x,y) = 0}
must hold at once. Then each point $x$ has four corresponding points $y$, and if we replace $(x)$ by a point connected with it, each of these four points $(y)$ likewise goes over into a connected point. The function $h_y$ is now $=0$, and $g_y$ is a four-valued function of the point $(x)$. Symmetric functions of these four values remain unchanged under the substitutions of $G_{168}$, and consequently $g_y$ is \emph{a root of a biquadratic equation whose coefficients depend rationally on $g_x, h_x$}. The root of this biquadratic equation must be adjoined.

The function $u_y$ is a root of the special resolvent
\Weq{}{5}{R(u_y, g_y, 0) = R_y = 0.}

We now denote the four points $y$ belonging to the same $x$ by $y, y', y'', y'''$ and form the symmetric function of these four points
\Weq{e-2-126-6}{6}{(t-u_y)(t-u_{y'})(t-u_{y''})(t-u_{y'''}) = \Phi(t)}
for an indeterminate $t$. This function remains unchanged under all substitutions of the group $G_{24}$ and can therefore be expressed rationally in terms of $u_x, g_x, h_x$.

\NFolio{2}{473}Since equation \Go{\Here-e-2-126-3}{(3)} can represent any straight line we please if we leave the choice of $x$ open, we can choose $x$ so that no two of the four points $y, y', y'', y'''$ are connected. If we then put $u_y$ in place of the indeterminate quantity $t$ in \Go{\Here-e-2-126-6}{(6)}, we get a rational equation
\Weq{e-2-126-7}{7}{\Psi (u_y, u_x, g, h) = 0,}
and this equation is no longer satisfied if we apply to $(x)$ and $(y)$ a substitution from $G_{168}$ that changes $u_x$ and consequently takes $u_y$ to a value different from $u_y, u_{y'}, u_{y''}, u_{y'''}$.

Thus, as an equation for $u_x$, \Go{\Here-e-2-126-7}{(7)} has only one root in common with the general resolvent $R_x$. By finding the greatest common divisor of $R$ and $\Psi$, we therefore get $u_x$ expressed rationally in terms of $u_y, g, h$. This reduces the general resolvent to the special one.

\Strich

The group $G_{168}$ also contains a divisor $G_{21}$ of the $21^{\text{st}}$ order, generated by the substitutions $\chi, \tau$, which gives rise to a resolvent of the $8^{\text{th}}$ degree. We can simply take the product $x_1 x_2 x_3$ as a root of this resolvent. Its coefficients are invariants that go up to the $24^{\text{th}}$ degree. We will not go into this resolvent any further here.

\WSec{2}{127}{Permutation group of order 168 on seven digits.}{Permutation group of order 168 on seven digits.}
As we have seen, the form problem of the ternary substitution group of the $168^{\text{th}}$ order has a resolvent of the $7^{\text{th}}$ degree, and the Galois resolvent of this equation of the $7^{\text{th}}$ degree is consequently of degree 168. It follows that the general permutation group on seven digits, whose order is $1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7 = 5040 = 168\cdot 30$, must contain a divisor of order 168. The existence of this divisor was first recognized by
\NFolio{2}{474}Kronecker\footnote{Kronecker, ``Ueber Gleichungen $7^{\text{ten}}$ Grades''. Monatsberichte der Berliner Akademie 1858.}, and a closer study of it is of great importance for the general theory of equations of the $7^{\text{th}}$ degree.

We can find this permutation group by determining the permutations that the substitutions of the group $G_{168}$ induce on the quantities $z_0, z_1, z_2, z_3, z_4, z_5, z_6$ (\Go{\Here-s-2-125}{\S~125}). In composing them we must bear in mind that if the two linear substitutions $\xi_1, \xi_2$ produce the permutations $\pi_1, \pi_2$, the composite permutation $\pi_1 \pi_2$ is produced by $\xi_2 \xi_1$. For by definition we get $\xi_2 \xi_1 (x)$ by first applying the substitution $\xi_1$ to the variables $(x)$ and then applying the substitution $\xi_2$ to the result. Likewise, $\pi_1 \pi_2$ denotes the permutation we get by applying first $\pi_1$ and then $\pi_2$ to the seven digits. We thus get, corresponding to the group $G_{168}$, a permutation group of the $168^{\text{th}}$ order, which we denote by $P_{168}$, and the two groups are isomorphic.

Since we identified $\tau$ and $\omega$ as generating elements of the group $G_{168}$ (\Go{\Here-s-2-72}{\S~72}, I), we need only determine the permutations corresponding to these two substitutions to derive the whole group $P_{168}$ from them.

Now the substitution $\tau$ gives the cyclic permutation of the seven digits
\[(\tau) \qquad (0, 1, 2, 3, 4, 5, 6),\]
and the effect of $\omega$ follows from the observation that $z_0$ is left unchanged by the substitutions $\chi^\lambda \omega^\mu \Theta^\nu$ of the octahedral group. To find how $\omega$ changes $z_r$, then, we need only find the effect of $\omega \tau^r$ on $z_0$. This effect follows immediately from the formulas in \Go{\Here-e-2-72-15}{\S~72, (15)}, which give, for example, $\omega \tau = \tau^2 \chi^2 \omega \Theta^2$, so that $z_1$ goes over into $z_2$, and so on. Thus the substitution $\omega$ corresponds to the permutation
\[(\omega) \qquad \begin{pmatrix} 0, & 1, & 2, & 3, & 4, & 5, & 6 \\ 0, & 2, & 1, & 5, & 4, & 3, & 6 \end{pmatrix} = (1, 2)\,(3, 5).\]

The group $P_{168}$ can be represented by the congruence group of ternary
\NFolio{2}{475}linear substitutions modulo 2, which we studied in \Go{\Here-s-2-79}{\S~79}\footnote{According to an oral communication, this is how Kronecker constructed it.}.

To do so, we label the seven quantities by three indices $(x_1, x_2, x_3)$ taken modulo 2, with the combination $(0, 0, 0)$ excluded. This gives the seven quantities
\Weq{e-2-127-1}{1}{(1,0,0),\ (0,1,0),\ (0,0,1);\ (0,1,1),\ (1,0,1),\ (1,1,0),\ (1,1,1),}
and if we replace $x_1, x_2, x_3$ by the linear combinations
\Weq{}{2}{a x_1 + b x_2 + c x_3,\ a_1 x_1 + b_1 x_2 + c_1 x_3,\ a_2 x_1 + b_2 x_2 + c_2 x_3,}
with the substitution
\Weq{}{3}{\begin{pmatrix} a, & b, & c \\ a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \end{pmatrix}}
taken modulo 2, we get the permutation group $P_{168}$.

If, as in \Go{\Here-s-2-79}{\S~79}, we choose for $\tau$ the substitution of the congruence group
\Weq{}{4}{\tau = \begin{pmatrix} 1, & 0, & 1 \\ 1, & 0, & 0 \\ 0, & 1, & 0 \end{pmatrix},}
we can label the quantities $z$ so that applying $\tau$ and repeating it carries them cyclically into one another. We may choose any of the quantities \Go{\Here-e-2-127-1}{(1)} for $z_0$, for example as follows:
\Weq{}{5}{z_0 = (1,0,0),\ z_1 = (1,1,0),\ z_2 = (1,1,1),\ z_3 = (0,1,1),\ z_4 = (1,0,1),\ z_5 = (0,1,0),\ z_6 = (0,0,1).}

We must then choose $\omega$ so that it leaves $z_0, z_4, z_6$ unchanged and interchanges $z_1$ with $z_2$ and $z_3$ with $z_5$. This gives
\Weq{}{6}{\omega = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix},}
from which, by \Go{\Here-e-2-72-17}{\S~72, (17)}, we get
\Weq{e-2-127-7}{7}{\chi = \begin{pmatrix} 1, & 0, & 0 \\ 0, & 0, & 1 \\ 0, & 1, & 1 \end{pmatrix}, \quad \Theta = \begin{pmatrix} 1, & 1, & 1 \\ 0, & 1, & 0 \\ 0, & 1, & 1 \end{pmatrix}.}

\NFolio{2}{476}The two generating permutations $\tau, \omega$ are of the first kind (Vol. I, \Go{\Here-s-1-153}{\S~153}), and so $P_{168}$ is a divisor of the \emph{alternating permutation group} on seven digits.

\WSec{2}{128}{Equations of the seventh degree with a group of order 168.}{Equations of the seventh degree with a group of order 168.}
We now turn to the general theory of the special class of equations of the $7^{\text{th}}$ degree whose Galois group reduces to $P_{168}$.

First let $\lambda_0,\Br  \lambda_1,\Br  \lambda_2,\Br  \lambda_3,\Br  \lambda_4,\Br  \lambda_5,\Br  \lambda_6$ be arbitrary quantities, and let
\Weq{}{1}{\tau = (\lambda_0, \lambda_1, \lambda_2, \lambda_3, \lambda_4, \lambda_5, \lambda_6)}
be a cyclic permutation of the $7^{\text{th}}$ order. If we now introduce the pair of transpositions
\Weq{}{2}{\omega = (\lambda_1, \lambda_2)\,(\lambda_3, \lambda_5),}
these two permutations generate the whole group $P_{168}$ by composition and repetition.

If we form $\chi$ and $\Theta$ from them by composition according to \Go{\Here-e-2-72-17}{\S~72, (17)}, we get (since, as we noted above, the permutations must be composed in the reverse order from the substitutions) the following permutations of the seven indices:
\[\begin{aligned}
\Theta^3 &= \tau^6 \omega \tau \omega = (1, 2, 5, 3)\,(4, 6),
\qquad \Theta = (1, 3, 5, 2)\,(4, 6) \\
\chi &= \omega \tau^3 \Theta \tau^2 = (1, 4, 2)\,(3, 5, 6).
\end{aligned}\]
These expressions are also very easily derived from \Go{\Here-e-2-127-7}{\S~127, (7)}. We see that $\lambda_0$ is left unchanged by $\omega, \Theta, \chi$ and hence by the whole octahedral group $P_{24}$ contained in $P_{168}$. It is easy to form a function of the seven quantities $\lambda$ that belongs to the group $P_{168}$.

Take, for example, the product $\lambda_0 \lambda_4 \lambda_6$ of the $\lambda$ left untouched by $\omega$, and form the sum of the products that result from applying the cyclic permutation $\tau$ and its repetitions:
\Weq{}{3}{v = \lambda_0 \lambda_4 \lambda_6 + \lambda_1 \lambda_5 \lambda_0 + \lambda_2 \lambda_6 \lambda_1 + \lambda_3 \lambda_0 \lambda_2 + \lambda_4 \lambda_1 \lambda_3 + \lambda_5 \lambda_2 \lambda_4 + \lambda_6 \lambda_3 \lambda_5.}

\NFolio{2}{477}If we apply the substitutions $\omega$ and $\tau$ to it, we see that $v$ remains unchanged and hence admits all permutations of the group $P_{168}$.

Now $P_{168}$ is a divisor of index 30 in the symmetric permutation group on seven elements, and a divisor of index 15 in the alternating group. Consequently $v$ is a root of an equation of the $30^{\text{th}}$ degree whose coefficients are symmetric functions of the $\lambda$, and a root of an equation of the $15^{\text{th}}$ degree whose coefficients also contain the product of the differences of the $\lambda$. If the $\lambda$ are the roots of an equation of the $7^{\text{th}}$ degree without affect, then $v$ is a root of a resolvent of the $30^{\text{th}}$ degree that splits into two factors of the $15^{\text{th}}$ degree when the square root of the discriminant is adjoined.

If, in addition to the symmetric functions of the $\lambda$, the quantity $v$ belongs to the domain of rationality, whether it is rational from the outset or the domain of rationality is extended by adjoining $v$, then the $\lambda$ are the roots of a special equation of the $7^{\text{th}}$ degree whose Galois group is of the $168^{\text{th}}$ order. What we still have to prove is that this special kind of equation of the $7^{\text{th}}$ degree can be reduced to the form problem of the group $G_{168}$.

To do this, we must look for three rational functions $X_1$, $X_2$, $X_3$ of the roots $\lambda$ that undergo the corresponding linear substitutions of the group $G_{168}$ when the permutations of the group $P_{168}$ are carried out. That is, if $\pi$ is a permutation in $P_{168}$ and $A$ the corresponding substitution in $G_{168}$, applying the permutation $\pi$ must take the functions into $A(X_1, X_2, X_3)$.

If we substitute these functions $X_1, X_2, X_3$ for the variables in the invariants of the group $G_{168}$, the invariants become functions of the $\lambda_i$\Sic{2x300} that remain unchanged under the permutations of the group $P_{168}$ and hence belong to the domain of rationality. To compute the values of the functions $X_1, X_2, X_3$ from these values of the invariants is then the form problem for $G_{168}$. Any function of $X_1, X_2, X_3$ that is changed by the substitutions of $G_{168}$ is a root of a resolvent of the given equation of the $7^{\text{th}}$ degree, and indeed, since the groups $G_{168}$ and $P_{168}$ are simple, of a total resolvent.

\NFolio{2}{478}Once we have any system of nonvanishing functions $X_1, X_2, X_3$, we can therefore always form such resolvents. The form problem of the group $G_{168}$ thus solves at the same time the equation of the $7^{\text{th}}$ degree with the group $P_{168}$.

To reduce the solution of these equations of the $7^{\text{th}}$ degree to the special form problem as it occurs in elliptic functions (with $f = 0$), we still have to solve an accessory equation of the $4^{\text{th}}$ degree, just as we needed an accessory square root to reduce the general equation of the $5^{\text{th}}$ degree to the icosahedral equation.

Everything now depends, then, on finding the functions $X_1, X_2, X_3$ of the roots $\lambda$ so that they meet these requirements. To do so, we need a few simple theorems from general invariant theory, which we will derive in the next section to the extent that they bear on our problem.

\WSec{2}{129}{Contragredient groups.}{Contragredient groups.}
We explained the notion of contragredient transformation in \Go{\Here-s-2-37}{\S~37}. If
\Weq{}{1}{A = \begin{pmatrix} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{pmatrix}, \quad A_1 = \begin{pmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{pmatrix}}
are two substitutions that are transposes of one another, and $x_1, x_2, x_3$ and $\xi_1, \xi_2, \xi_3$ are two sets of variables transformed by the substitutions
\Weq{}{2}{(y) = A(x), \quad \xi = A_1(\eta)}
into two new sets of variables $y_1, y_2, y_3$ and $\eta_1, \eta_2, \eta_3$, then we have called these two sets of variables, and likewise their transformations, \emph{contragredient}.

The substitution $y = A(x)$ transforms any function $\Phi(x_1, x_2, x_3)$ of the variables $(x)$ into a function of the variables $(y)$, and taking derivatives gives
\Weq{e-2-129-3}{3}{\frac{\partial \Phi}{\partial x_1} = a_1 \frac{\partial \Phi}{\partial y_1} + a_2 \frac{\partial \Phi}{\partial y_2} + a_3 \frac{\partial \Phi}{\partial y_3}, \cdots,}
\NFolio{2}{479}or, in our abbreviated notation,
\[\left(\frac{\partial \Phi}{\partial x_1}, \frac{\partial \Phi}{\partial x_2}, \frac{\partial \Phi}{\partial x_3}\right) = A_1 \left(\frac{\partial \Phi}{\partial y_1}, \frac{\partial \Phi}{\partial y_2}, \frac{\partial \Phi}{\partial y_3}\right).\]

This proves the theorem:

1. \emph{The sets of variables}
\[(x_1, x_2, x_3) \quad \text{and} \quad \left(\frac{\partial \Phi}{\partial x_1}, \frac{\partial \Phi}{\partial x_2}, \frac{\partial \Phi}{\partial x_3}\right)\]
\emph{are contragredient.}

By applying this theorem repeatedly, we can also form the higher differential quotients with respect to the $x$ from those with respect to the $y$, which gives the following rule:

2. \emph{To express the $m^{\text{th}}$ derivatives}
\[\frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma}, \quad \alpha + \beta + \gamma = m\]
\emph{in terms of the derivatives with respect to $y$, in the expanded expression}
\Weq{e-2-129-4}{4}{\xi_1^\alpha \xi_2^\beta \xi_3^\gamma = \sum\limits^{\varkappa, \lambda, \mu} C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} \eta_1^\varkappa \eta_2^\lambda \eta_3^\mu, \quad \varkappa + \lambda + \mu = m,}
\emph{replace the products as follows:}
\[\begin{aligned}
&\xi_1^\alpha \xi_2^\beta \xi_3^\gamma \quad \text{by} \quad \frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} \\
&\eta_1^\varkappa \eta_2^\lambda \eta_3^\mu \quad \text{by} \quad \frac{\partial^m \Phi}{\partial y_1^\varkappa \partial y_2^\lambda \partial y_3^\mu};
\end{aligned}\]
\emph{thus}
\Weq{e-2-129-5}{5}{\frac{\partial^m \Phi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} = \sum C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} \frac{\partial^m \Phi}{\partial y_1^\varkappa \partial y_2^\lambda \partial y_3^\mu},}
\emph{where the sum runs over all nonnegative values of $\varkappa, \lambda, \mu$ satisfying the condition $\varkappa + \lambda + \mu = m$.}

The coefficients $C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu}$ are integral rational functions of the substitution coefficients $a_1, a_2, \ldots$

To prove this rule in general, we need only take formula \Go{\Here-e-2-129-5}{(5)} as proved for $m - 1$ in place of $m$, use formula \Go{\Here-e-2-129-3}{(3)} to take the derivative with respect to one of the variables $x$, and make use of the relation that follows from definition \Go{\Here-e-2-129-4}{(4)}:
\[C^{\alpha, \beta, \gamma}_{\varkappa, \lambda, \mu} = C^{\alpha - 1, \beta, \gamma}_{\varkappa - 1, \lambda, \mu}\, a_1 + C^{\alpha - 1, \beta, \gamma}_{\varkappa, \lambda - 1, \mu}\, a_2 + C^{\alpha - 1, \beta, \gamma}_{\varkappa, \lambda, \mu - 1}\, a_3.\]
\NFolio{2}{480}We can now generalize this theorem as follows:

3. \emph{If the substitution $y = A(x)$ takes an arbitrary form $\varphi(x)$ into $\Phi(y)$, and if the transposed substitution $\xi = A_1(\eta)$ takes a second arbitrary form $\psi(\xi)$ into $\Psi(\eta)$, we get a new transformation by $A$ if we make the following interchanges in $\psi(\xi)$ and $\Psi(\eta)$:}
\[\begin{aligned}
&\xi_1^\alpha \xi_2^\beta \xi_3^\gamma \quad \text{with} \quad \frac{\partial^{\alpha + \beta + \gamma} \varphi}{\partial x_1^\alpha \partial x_2^\beta \partial x_3^\gamma} \\
&\eta_1^\alpha \eta_2^\beta \eta_3^\gamma \quad \text{with} \quad \frac{\partial^{\alpha + \beta + \gamma} \Phi}{\partial y_1^\alpha \partial y_2^\beta \partial y_3^\gamma},
\end{aligned}\]
\emph{that is, as we can also put it, if in $\psi$ and $\Psi$ we replace the powers and products of the variables $\xi, \eta$ by the corresponding derivatives of $\varphi, \Phi$ with respect to the variables $x, y$.}

The rule for composing linear substitutions now gives the following theorem at once:

4. \emph{As $A$ runs through a group $G$, the transposed substitution $A_1$ runs through a group $G_1$. If $A, B$ are two elements of $G$ and $A_1, B_1$ the corresponding elements of $G_1$, then $AB$ and $B_1 A_1$ are corresponding elements. The groups $G$ and $G_1$ are called contragredient to one another.}

But the correspondence between the two groups $G$ and $G_1$ is an isomorphism only if we make $A_1$ correspond not to the element $A$ but to the element $A^{-1}$, for then $A_1 B_1$ corresponds to the element $A^{-1} B^{-1} = (BA)^{-1}$.

The invariants of the group $G_1$ are called \emph{contravariants} of the group $G$. Thus the invariants of $G$ are also the contravariants of $G_1$.

Theorem 3 then gives the following theorem:

5. \emph{If we replace the powers and products of the variables in a contravariant of $G$ by the corresponding derivatives of an invariant, we get another invariant of $G$.}

\NFolio{2}{481}And likewise:

6. \emph{If we replace the powers and products of the variables in an invariant of $G$ by the corresponding derivatives of a contravariant, we get another contravariant.}

\WSec{2}{130}{Solution of the equation of the seventh degree with the group $P_{168}$ by the form problem of the group $G_{168}$.}{Solution of the equation of the seventh degree with the group P₁₆₈ by the form problem of the group G₁₆₈.}
The group of linear substitutions $G_{168}$ has the remarkable property of being contragredient to itself. For the generating substitutions $\tau$, $\omega$ of $G_{168}$ (\Go{\Here-s-2-115}{\S~115}) are unchanged by transposition, so if we transpose any substitution in the group, we get a substitution that also belongs to it.

The contravariants of $G_{168}$ are therefore identical with its invariants (apart from the notation for the variables).

But the octahedral group $G_{24}$ contained in the group $G_{168}$, which consists of the substitutions $\chi^\lambda\omega^\mu\Theta^\nu$, differs from its contragredient group. For example, by \Go{\Here-e-2-72-17}{\S~72, (17)},
\[\Theta^3 = \omega\tau\omega\tau^6,\]
and the transposed substitution
\[\Theta_1^3 = \tau^6\omega\tau\omega\]
can be put in the form $\tau\chi^2\Theta^2$ by \Go{\Here-e-2-72-15}{\S~72, (15)}, and so does not belong to $G_{24}$.

Now let $\eta_0$ be any function of the quantities $\lambda_0,\Br  \lambda_1,\Br  \ldots,\Br  \lambda_6$ (\Go{\Here-s-2-128}{\S~128}) that belongs to the group $P_{24}$, for example the root $\lambda_0$ itself. Let the cyclic permutations $\tau^\nu$ take $\eta_0$ into $\eta_0, \eta_1, \ldots, \eta_6$. The resolvents
\Weq{}{1}{\tilde\omega_r = \sum\limits_{0,\,6}^{\nu} \varepsilon^{\nu r}\eta_\nu \qquad r = 1, 2, \ldots, 6}
then give a system of functions that are transformed linearly, but not by ternary substitutions, under the permutations of $P_{168}$, since the $\eta_\nu$ themselves can be expressed linearly in terms of the $\tilde\omega_r$.

\NFolio{2}{482}We can form a system of three functions that undergo ternary substitutions as follows\footnote{F. Klein, ``Ueber die Auflösung gewisser Gleichungen vom $7^{\text{ten}}$ und $8^{\text{ten}}$ Grade''. Mathem. Annalen, vol.~XV (1879).}.

We first introduce a system of auxiliary variables $x_1, x_2, x_3$, which we subject to the substitutions of the group $G_{168}$, and from them form the function $z_0$ belonging to the group $G_{24}$, together with its conjugates $z_r$ [\Go{\Here-e-2-125-7}{\S~125, (7)}]:
\Weq{}{2}{z_r = \varepsilon^{2r}x_1^2 + \varepsilon^{4r}x_2^2 + \varepsilon^r x_3^2 - \frac{1-\sqrt{-7}}{2}(\varepsilon^{-r}x_2x_3 + \varepsilon^{-2r}x_3x_1 + \varepsilon^{-4r}x_1x_2).}

We now take in addition a function $\eta_0$ of the roots $\lambda_r$ of our equation of the $7^{\text{th}}$ degree that belongs to the group $P_{24}$, for example a rational function of $\lambda_0$, together with its conjugate values $\eta_0, \eta_1, \ldots, \eta_6$, and form the sum
\Weq{e-2-130-3}{3}{\psi = \eta_0 z_0 + \eta_1 z_1 + \eta_2 z_2 + \eta_3 z_3 + \eta_4 z_4 + \eta_5 z_5 + \eta_6 z_6,}
which is a quadratic function of the $x$ whose coefficients depend on the roots $\lambda_r$.

\emph{This function $\psi$ does not change when the variables $(x)$ are subjected to a substitution of the group $G_{168}$ and the roots $\lambda_r$ at the same time to the corresponding permutation in $P_{168}$.} For this simultaneous operation merely permutes the terms of the sum \Go{\Here-e-2-130-3}{(3)}\Sic{2x301}, leaving the sum itself unchanged.

We can therefore call $\psi$ a \emph{simultaneous invariant} of the groups $G_{168}$ and $P_{168}$.

If we collect the terms of the function $\psi$ in the variables $x_1, x_2, x_3$, we get
\Weq{e-2-130-4}{4}{\psi = p_1x_1^2 + p_2x_2^2 + p_3x_3^2 + 2q_1x_2x_3 + 2q_2x_3x_1 + 2q_3x_1x_2,}
where for brevity we have put
\Weq{e-2-130-5}{5}{\begin{aligned}
p_1 &= \sum\limits^{r} \varepsilon^{2r}\eta_r, & q_1 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-r}\eta_r\\
p_2 &= \sum\limits^{r} \varepsilon^{4r}\eta_r, & q_2 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-2r}\eta_r\\
p_3 &= \sum\limits^{r} \varepsilon^{r}\eta_r, & q_3 &= -\frac{1-\sqrt{-7}}{4}\sum\limits^{r} \varepsilon^{-4r}\eta_r,
\end{aligned}}
\NFolio{2}{483}so that the $p, q$ are functions of the roots $\lambda_r$.

We now choose three different functions $\eta_0$ satisfying the conditions stated so far, and denote them by $\eta_0, \eta_0', \eta_0''$.

Let the forms $\psi$ derived from these three functions be $\psi, \psi', \psi''$, and let their coefficients \Go{\Here-e-2-130-5}{(5)} be $p_i, q_i$; $p_i', q_i'$; $p_i'', q_i''$. Then not only is each of the three functions $\psi, \psi', \psi''$ a simultaneous invariant of the groups $P_{168}, G_{168}$, but so is their functional determinant (Vol. I, \Go{\Here-s-1-59}{\S~59}):
\Weq{e-2-130-6}{6}{\Psi = \frac{1}{8}\begin{vmatrix} \dfrac{\partial\psi}{\partial x_1}, & \dfrac{\partial\psi}{\partial x_2}, & \dfrac{\partial\psi}{\partial x_3}\\[2mm] \dfrac{\partial\psi'}{\partial x_1}, & \dfrac{\partial\psi'}{\partial x_2}, & \dfrac{\partial\psi'}{\partial x_3}\\[2mm] \dfrac{\partial\psi''}{\partial x_1}, & \dfrac{\partial\psi''}{\partial x_2}, & \dfrac{\partial\psi''}{\partial x_3} \end{vmatrix}.}

The determinant $\Psi$ is a form of the $3^{\text{rd}}$ degree in the variables $x$, which we may write in the notation of Vol. I, \Go{\Here-e-1-15-4}{\S~15, (4)} as
\Weq{e-2-130-7}{7}{\Psi = \sum A_{h,i,k}\, x_h x_i x_k.}

The coefficients $A_{h,i,k}$ are then functions of the roots $\lambda_r$ that depend linearly and homogeneously on each of the three systems $\eta_r, \eta_r', \eta_r''$. Such functions are called \emph{trilinear}.

Now let $\xi_1, \xi_2, \xi_3$ denote a system of variables contragredient to $(x)$, so that the biquadratic form
\Weq{e-2-130-8}{8}{f(\xi_1, \xi_2, \xi_3) = \xi_1^3\xi_3 + \xi_2^3\xi_1 + \xi_3^3\xi_2}
is a contravariant of $G_{168}$. If in \Go{\Here-e-2-130-7}{(7)} we now replace
\[x_h x_i x_k \quad \text{by} \quad \frac{1}{6}\frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k},\]
we get a linear form
\Weq{e-2-130-9}{9}{L = \frac{1}{6}\sum A_{h,i,k}\,\frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k} = X_1\xi_1 + X_2\xi_2 + X_3\xi_3,}
in which $X_1, X_2, X_3$ are functions of $\lambda_r$. By theorem 3 of \Go{\Here-s-2-129}{\S~129}, $L$ remains unchanged when the roots $\lambda_r$ are permuted by any permutation $\pi$ of the group $P_{168}$ and at the same time the variables $(\xi)$ are transformed contragrediently to the variables $(x)$ under the corresponding substitution.

\NFolio{2}{484}Indeed, if $\pi$ takes the coefficient $A_{h,i,k}$ into $A_{h,i,k}'$, the transformation $(y) = A(x)$ gives
\[\sum A_{h,i,k}' \, y_h y_i y_k = \sum A_{h,i,k} \, x_h x_i x_k,\]
and under the substitution $\xi = A_1(\eta)$ we have the identity $f(\xi_1, \xi_2, \xi_3) = f(\eta_1, \eta_2, \eta_3)$. Hence theorem 3 of \Go{\Here-s-2-129}{\S~129} gives
\[\sum A_{h,i,k}' \, \frac{\partial^3 f}{\partial\eta_h\partial\eta_i\partial\eta_k} = \sum A_{h,i,k} \, \frac{\partial^3 f}{\partial\xi_h\partial\xi_i\partial\xi_k}.\]

So if $\pi$ denotes any permutation of the group $P_{168}$ under which $X_1, X_2, X_3$ go over into $Y_1, Y_2, Y_3$, and
\[A = \begin{pmatrix} a_1, & b_1, & c_1\\ a_2, & b_2, & c_2\\ a_3, & b_3, & c_3 \end{pmatrix}\]
is the corresponding substitution from the group $G_{168}$, we must set
\[\begin{aligned}
\xi_1 &= a_1\eta_1 + a_2\eta_2 + a_3\eta_3\\
\xi_2 &= b_1\eta_1 + b_2\eta_2 + b_3\eta_3\\
\xi_3 &= c_1\eta_1 + c_2\eta_2 + c_3\eta_3,
\end{aligned}\]
and the invariance of $L$ gives the relation
\Weq{}{10}{Y_1\eta_1 + Y_2\eta_2 + Y_3\eta_3 = X_1\xi_1 + X_2\xi_2 + X_3\xi_3,}
or, on expanding,
\Weq{}{11}{\begin{aligned} Y_1 &= a_1X_1 + b_1X_2 + c_1X_3\\ Y_2 &= a_2X_1 + b_2X_2 + c_2X_3\\ Y_3 &= a_3X_1 + b_3X_2 + c_3X_3. \end{aligned}}
That is, applying the permutation $\pi$ to the functions $X_1, X_2, X_3$ has the same effect as the linear substitution $A(X_1, X_2, X_3)$, and so $X_1, X_2, X_3$ are functions of the kind our problem requires (end of \Go{\Here-s-2-128}{\S~128}).

\WSec{2}{131}{Possibility of determining the functions $X_1, X_2, X_3$.}{Possibility of determining the functions X₁, X₂, X₃.}
To put the reduction of the equation of the $7^{\text{th}}$ degree with the group $P_{168}$ to the form problem of the group $G_{168}$ on a completely firm footing, one thing remains:

\NFolio{2}{485}We still have to show that $\eta_0, \eta_0', \eta_0''$ (\Go{\Here-s-2-130}{\S~130}) can be chosen so that the functions $X_1, X_2, X_3$ do not vanish identically. To do this, we must look a little more closely at how the quantities $X$ are formed.

If in \Go{\Here-e-2-130-9}{(9)} we substitute the values given by \Go{\Here-e-2-130-8}{(8) (\S~130}),
\[\frac{\partial^3 f}{\partial \xi_1^3} = 6\,\xi_3, \quad \frac{\partial^3 f}{\partial \xi_1^2 \partial \xi_2} = 0, \quad \frac{\partial^3 f}{\partial \xi_1^2 \partial \xi_3} = 6\,\xi_1, \quad \frac{\partial^3 f}{\partial \xi_1 \partial \xi_2 \partial \xi_3} = 0, \dots,
\Sic{2x304}\]
we get
\Weq{e-2-131-1}{1}{\begin{aligned}
X_1 &= A_{2,2,2} + 3\,A_{1,1,3}, \quad X_2 = A_{3,3,3} + 3\,A_{2,2,1}, \\
X_3 &= A_{1,1,1} + 3\,A_{3,3,2}.
\end{aligned}}

Now, by \Go{\Here-e-2-130-4}{(4)} and \Go{\Here-e-2-130-6}{(6) (\S~130}), we also have
\Weq{}{2}{\Psi =
\begin{vmatrix}
p_1 x_1 + q_3 x_2 + q_2 x_3, & q_3 x_1 + p_2 x_2 + q_1 x_3, & q_2 x_1 + q_1 x_2 + p_3 x_3 \\
p_1' x_1 + q_3' x_2 + q_2' x_3, & q_3' x_1 + p_2' x_2 + q_1' x_3, & q_2' x_1 + q_1' x_2 + p_3' x_3 \\
p_1'' x_1 + q_3'' x_2 + q_2'' x_3, & q_3'' x_1 + p_2'' x_2 + q_1'' x_3, & q_2'' x_1 + q_1'' x_2 + p_3'' x_3
\end{vmatrix}.}

It is easy to collect the terms by powers and products of the $x$, so that, if we use the notation
\[(p_1, q_3, q_2) =
\begin{vmatrix}
p_1, & q_3, & q_2 \\
p_1', & q_3', & q_2' \\
p_1'', & q_3'', & q_2''
\end{vmatrix} \cdots,\]
we get
\[\begin{aligned}
A_{1,1,1} &= (p_1, q_3, q_2), & 3\,A_{3,3,2} &= (q_3, q_1, p_3) + (q_2, p_2, p_3) \\
A_{2,2,2} &= (q_3, p_2, q_1), & 3\,A_{1,1,3} &= (p_1, q_1, q_2) + (p_1, q_3, p_3) \\
A_{3,3,3} &= (q_2, q_1, p_3), & 3\,A_{2,2,1} &= (q_3, p_2, q_2) + (p_1, p_2, q_1),
\end{aligned}\]
and from this, by \Go{\Here-e-2-131-1}{(1)},
\Weq{e-2-131-3}{3}{\begin{aligned}
X_1 &= (q_3, p_2, q_1) + (p_1, q_1, q_2) + (p_1, q_3, p_3) \\
X_2 &= (q_2, q_1, p_3) + (q_3, p_2, q_2) + (p_1, p_2, q_1) \\
X_3 &= (p_1, q_3, q_2) + (q_3, q_1, p_3) + (q_2, p_2, p_3).
\end{aligned}}

As follows from what we said above [\Go{\Here-e-2-130-5}{\S~130, (5)}], these functions $X_1, X_2, X_3$ are trilinear forms in the three sets of variables $\eta_r, \eta_r', \eta_r''$, whose coefficients can be expressed rationally in terms of the seventh root of unity $\varepsilon$. But the coefficients of these forms are certainly not all zero. For by \Go{\Here-e-2-131-3}{(3)} we can choose the quantities $p, q$ so that $X_1, X_2, X_3$ are nonzero, and we can determine the 21 quantities $\eta_r, \eta_r', \eta_r''$ from \Go{\Here-e-2-130-5}{\S~130, (5)} so that the 18 quantities $p, q$ (and also the three sums $\sum \eta_r$)
\NFolio{2}{486}take whatever values we prescribe. If we then make for the seven variables $\eta_r$ the substitution
\Weq{}{4}{\eta_r = a_0 + a_1 \lambda_r + a_2 \lambda_r^2 + a_3 \lambda_r^3 + a_4 \lambda_r^4 + a_5 \lambda_r^5 + a_6 \lambda_r^6,}
whose determinant, being the product of all the differences $\lambda_i - \lambda_k$, is nonzero, and make the corresponding substitutions
\Weq{e-2-131-5}{5}{\eta_r = \sum\limits_{0,\,6}^{s} a_s \lambda_r^s, \quad \eta_r' = \sum\limits_{0,\,6}^{s} a_s' \lambda_r^s, \quad \eta_r'' = \sum\limits_{0,\,6}^{s} a_s'' \lambda_r^s,}
then $X_1$ becomes a trilinear form in the three sets of variables $a_s, a_s', a_s''$ that cannot vanish identically, since conversely the $a_s, a_s', a_s''$ can also be expressed linearly in terms of the $\eta_r, \eta_r', \eta_r''$. We can now assign rational numerical values to the variables $a_s, a_s', a_s''$ (Vol. I, \Go{\Here-s-1-143}{\S~143}) so that the functions $X_1, X_2, X_3$ take nonzero values, and then \Go{\Here-e-2-131-5}{(5)} gives a suitable choice of the functions $\eta_r, \eta_r', \eta_r''$\footnote{On the question just settled, cf. Burckhardt, ``Ueber einen fundamentalen Satz der Lehre von den endlichen Gruppen linearer Substitutionen''. Mathem. Annalen, vol.~42 (1892).}.

\UnitStart{c-2-16}{2}{Chapter 16. Numbers and functionals of an algebraic field.}{Volume II, Chapter 16}
\NextFolio{2}{487}\BookHead{Fourth Book.}{Algebraic numbers.}
\NextFolio{2}{489}\ChapterHead{Sixteenth Chapter.}{Numbers and functionals of an algebraic field.}
\WSec{2}{132}{Definition of the algebraic numbers.}{Definition of the algebraic numbers.}
For brevity, we call an algebraic equation
\[F(x) = x^n + a_1 x^{n-1} + \cdots + a_{n-1} x + a_n = 0\]
whose coefficients $a_1, a_2, \ldots, a_n$ are rational numbers a rational equation. As we proved in earlier chapters, it always has $n$ or fewer roots, but always at least one. How to approximate each of these roots as closely as we please by rational numbers, say by decimal fractions or continued fractions, bringing in the imaginary unit $i = \sqrt{-1}$ if necessary, that is, how to compute approximate values of the roots, was shown in the second book of Vol. I.

In what follows, we will be concerned not with these numerical values but with the arithmetic laws that govern these numbers, laws that can be derived from the definition itself and not from the numerical values. So we now begin with the following definition:

\emph{A number $\Theta$ that satisfies a rational equation}
\Weq{}{1}{F(\Theta) = 0}
\emph{is called an algebraic number.}

Every algebraic equation with rational coefficients gives us such algebraic numbers, so we can give as many of them as we please. The question whether there are also numbers that are not algebraic will concern us later.

\NFolio{2}{490}An algebraic number satisfies not just one rational equation but infinitely many. For if we multiply any two functions of the form $F(x)$ together, we get a function of the same form that vanishes for $x = \Theta$ if one of its factors has that property.

Among all the rational equations that an algebraic number satisfies, there is one of lowest possible degree, $f(\Theta) = 0$, with $f(x)$ of the form
\Weq{e-2-132-2}{2}{f(x) = x^n + a_1 x^{n-1} + a_2 x^{n-2} + \cdots + a_n,}
and there can be only one such equation if, as always up to now, we take the coefficient of the highest power of $x$ to be 1.

For if $f(x), f_1(x)$ are two functions of the form \Go{\Here-e-2-132-2}{(2)} of the same degree $n$, then $f(x) - f_1(x)$ is of lower degree than the $n^{\text{th}}$. If both $f(\Theta)$ and $f_1(\Theta)$ vanish, then $f(\Theta) - f_1(\Theta)$ vanishes too; so if this difference does not vanish identically, $\Theta$ satisfies an equation of lower degree than the $n^{\text{th}}$, contrary to the assumption.

\emph{The function $f(x)$ is irreducible in the field of rational numbers.}

For if $f(x)$ splits into two rational factors $f_1(x)$ and $f_2(x)$, each of lower degree than $f(x)$, then $\Theta$ satisfies one of the two equations $f_1(\Theta) = 0$, $f_2(\Theta) = 0$, contrary to our assumption.

\emph{If $n$ is the degree of the rational equation of lowest degree that the number $\Theta$ satisfies, we call $\Theta$ an algebraic number of the $n^{\text{th}}$ degree.}

\WSec{2}{133}{Integral algebraic numbers.}{Integral algebraic numbers.}
\emph{An algebraic number $\Theta$ is called an \Example{50}integral algebraic number if it satisfies a rational equation}
\Weq{e-2-133-1}{1}{\Theta^m + A_1 \Theta^{m-1} + \cdots + A_{m-1} \Theta + A_m = 0}
\NFolio{2}{491}\emph{whose coefficients $A_1, A_2, \ldots, A_m$ are integers.}

We note that by this definition, to characterize an algebraic number $\Theta$ as integral, it is enough that among the infinitely many equations of the form \Go{\Here-e-2-133-1}{(1)} that $\Theta$ satisfies there be \emph{one} whose coefficients are integers.

The integral algebraic numbers include the ordinary integers as a special case; to distinguish them we call these \emph{rational integers}. Following a widespread usage, we also call the positive rational integers \emph{natural numbers}.

By integers without qualification we then mean integral algebraic numbers, both rational and irrational.

1. \emph{An integral algebraic number that is also rational is necessarily a rational integer.}

Suppose, then, that $\Theta = P:Q$ is a rational fraction and that $P, Q$ are rational integers with no common divisor, say with $Q$ positive. From \Go{\Here-e-2-133-1}{(1)} we get
\[P^m + A_1 P^{m-1} Q + A_2 P^{m-2} Q^2 + \cdots + A_m Q^m = 0,\]
and we can see that every prime divisor of $Q$ would have to divide $P$. So $Q = 1$, and $\Theta = P$ is a rational integer.

2. \emph{The sum, difference, and product of two integers are again integers.}

To prove this main theorem, we assume that $\alpha, \beta$ are two integers satisfying the equations
\Weq{e-2-133-2}{2}{\begin{array}{l}
\alpha^\mu + a_1 \alpha^{\mu-1} + \cdots + a_{\mu-1} \alpha + a_\mu = 0 \\
\beta^\nu + b_1 \beta^{\nu-1} + \cdots + b_{\nu-1} \beta + b_\nu = 0,
\end{array}}
and make one of the three assumptions
\[\omega = \alpha + \beta, \ \alpha - \beta, \ \alpha \beta.\]

We then set $\mu \nu = m$ and denote the $m$ quantities
\[\alpha^r \beta^s \quad \begin{array}{l} r = 0, 1, \ldots, \mu - 1 \\ s = 0, 1, \ldots, \nu - 1 \end{array}\]
in any order by $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$.

\NFolio{2}{492}Then the equations \Go{\Here-e-2-133-2}{(2)} let us put the products $\omega \omega_1,\Br  \omega \omega_2,\Br  \ldots,\Br  \omega \omega_m$ in the form
\[\omega \omega_r = c_{r,1} \omega_1 + c_{r,2} \omega_2 + \cdots + c_{r,m} \omega_m \quad r = 1, 2, \ldots, m,\]
where the coefficients $c_{s,r}$ are rational integers. But if we eliminate $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ from these equations, it follows that
\[\begin{vmatrix}
c_{1,1} - \omega, & c_{1,2}, & \ldots, & c_{1,m} \\
c_{2,1}, & c_{2,2} - \omega, & \ldots, & c_{2,m} \\
\cdots & \cdots & \cdots & \cdots \\
c_{m,1}, & c_{m,2}, & \ldots, & c_{m,m} - \omega
\end{vmatrix}
= 0,\]
which on expansion takes the form
\[\omega^m + C_1 \omega^{m-1} + \cdots + C_m = 0,\]
where $C_1, C_2, \ldots, C_m$ are likewise rational integers. This shows that $\omega$ is an integer, as we wanted to prove.

3. \emph{If $f(x)$ is a function irreducible in the field of rational numbers, and if a root $\Theta$ of $f(x) = 0$ is an integer, then all the roots of $f(x)$ are integers.}

For if a rational function $F(x)$ vanishes for $x = \alpha$, then $F(x)$ is divisible by $f(x)$, and all the roots of $f(x)$ are also roots of $F(x)$ (Vol. I, \Go{\Here-s-1-141}{\S~141}). Now if $\alpha$ is an integer, there is a function
\[F(x) = x^m + A_1 x^{m-1} + \cdots + A_m\]
with integer coefficients $A_1, \ldots, A_m$ that vanishes for $x = \alpha$. So $F(x)$ vanishes for all the other roots of $f(x)$ as well, which are therefore all integers.

If
\[f(x) = x^n + a_1 x^{n-1} + \cdots + a_n,\]
then $a_1, a_2, \ldots, a_n$ are formed from the roots of $f(x)$ by multiplication and addition, so by theorem 2 they are rational integers. Hence:

4. \emph{If $\Theta$ is an integral algebraic number, the equation of lowest degree $f(\Theta) = 0$ [\Go{\Here-e-2-132-2}{\S~132, (2)}] has integer coefficients.}

\NFolio{2}{493}We prove one more theorem:

5. \emph{Every algebraic number $\Theta$ can be made into an integral algebraic number by multiplying it by a natural number.}

For if
\[\Theta^m + A_1 \Theta^{m-1} + \cdots + A_m = 0,\]
and $A_1, \ldots, A_m$ are rational numbers with common denominator $a$, multiplying by $a^m$ gives
\[(a\Theta)^m + A_1 a (a\Theta)^{m-1} + A_2 a^2 (a\Theta)^{m-2} + \cdots + A_m a^m = 0,\]
which shows that $a\Theta$ is an \emph{integer}.

\WSec{2}{134}{Algebraic fields.}{Algebraic fields.}
In the thirteenth chapter of Vol. I we saw how to derive an algebraic field $\Omega(\Theta)$ over $\Omega$ from each root $\Theta$ of an equation $f(\Theta) = 0$ of the $n^{\text{th}}$ degree irreducible in some field $\Omega$. We called the $n$ fields derived from the $n$ roots of this equation \emph{conjugate fields}; some or all of them may be identical.

If we denote the field of rational numbers by $R$, then by our definition every algebraic number $\Theta$ of the $n^{\text{th}}$ degree gives rise to an algebraic field $R(\Theta)$ over $R$, which from now on we will call simply an algebraic number field of the $n^{\text{th}}$ degree. We have also already shown (Vol. I, \Go{\Here-s-1-143}{\S~143}) that \emph{we can always find an algebraic number field containing any finite number of given algebraic numbers.}

We emphasize this theorem here to point out that an argument concerning any finite number of algebraic numbers loses none of its generality if we assume that they all lie in \emph{one} algebraic number field.

Every number $\omega$ of such a field can be represented as an integral function $\varphi(\Theta)$ of $\Theta$ with rational coefficients, and each number $\omega$ has a definite corresponding number in each of the $n$ conjugate fields. Some of these \emph{conjugate numbers} may be equal to one another, and on that basis we distinguished primitive and
\NFolio{2}{494}imprimitive numbers of the field. A symmetric function of the conjugate numbers is a rational number. Two of these symmetric functions are especially important: the sum and the product, the first called the \emph{trace} of $\omega$, the second its \emph{norm}. We denote these two numbers by $S(\omega)$ and $N(\omega)$.

In forming the sum or the product, if the same numbers occur more than once among the conjugate numbers, each is included as many times as it occurs.

Since in every such number field we can carry out the four fundamental operations of arithmetic just as in the field of rational numbers, we can also ask how far the basic laws of arithmetic known from the theory of rational numbers hold in an arbitrary algebraic number field. What concerns us first is the decomposition of integers into their \emph{prime factors}.

Since this decomposition in general \emph{does not} succeed with the numbers of the algebraic field alone, we have to extend the material we calculate with if we are to restore the simple laws, and there is more than one way to do this. But it must be possible to reduce these different extensions to one another or, more precisely, to put them into an unambiguous correspondence with one another.

Kummer was the first to solve the great problem for the algebraic numbers formed from roots of unity (the cyclotomic numbers) by creating \emph{ideal numbers}\footnote{Kummer, Theorie der idealen Primfactoren der complexen Zahlen etc. Crelle's Journal, vol.~35, 1846, vol.~40, 1850. Abhandlungen der Berliner Akademie 1856. Sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers. Liouville's Journal, vol.~16, 1851.}. Another solution to the problem, a completely general one that admits no exceptions, was found by Dedekind, who takes what he calls \Example{69}\emph{ideals}\footnote{Dedekind, in the last supplement to the 2nd, 3rd, and 4th editions of Dirichlet's Vorlesungen über Zahlentheorie (Braunschweig 1871, 1879, 1894). See also: Sur la théorie des nombres entiers algébriques in the Bulletin of Darboux and Hoüel (1\textsuperscript{re} sér. XI, 1877). Ueber den Zusammenhang zwischen der Theorie der Ideale und der höheren Congruenzen (Abhandlungen der Ges. der Wissensch. in Göttingen, vol.~23, 1878). Ueber die Discriminanten endlicher Körper (ibid., vol.~29, 1882). Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers (Braunschweig 1877). Festschrift zur Säcularfeier des Geburtstages von Gauss. ``Zur Theorie der Ideale'' and ``Ueber die Begründung der Idealtheorie''. Nachrichten d. Ges. d. Wissensch. in Göttingen 1894, 1895. The following papers also belong here: Hilbert, ``Ueber die Zerlegung der Ideale etc.'', Mathem. Annalen, vol.~44, 1893. ``Grundzüge einer Theorie der Galois'schen Zahlkörper'', Göttinger Nachrichten 1894. Hurwitz, ``Zur Theorie der Ideale''. ``Ueber einen Fundamentalsatz etc.'', Göttinger Nachrichten 1894, 1895.}
\NFolio{2}{495}as the simplest elements of arithmetic. Kronecker took a different path\footnote{Kronecker, Grundzüge einer arithmetischen Theorie der algebraischen Grössen. Festschrift zu Kummer's 50jährigem Doctor-Jubiläum. Berlin 1882. (Also in vol.~92 of Crelle's Journal.) The papers by Hensel in volumes 101, 103, 105, 111, and 113 of Crelle's Journal should also be mentioned here.}.

Dedekind's theory is presented by its founder, comprehensively and with ever greater simplicity and perfection, in the last supplement to the three most recent editions of Dirichlet's Vorlesungen über Zahlentheorie.

Kronecker's theory became known to the wider circle of mathematicians only in 1882, through the Festschrift for Kummer's jubilee, and even now it is not altogether easy to approach\footnote{Cf. the preface to the 4th edition of Dirichlet-Dedekind's Vorlesungen über Zahlentheorie.}.

For Dedekind's theory, then, we can refer the reader who wishes to go deeper into this interesting subject to the works just named. Here, on the other hand, we will try to establish the connection between the different theories and, using Kronecker's assumptions and tools, develop as much as is needed for the algebraic applications that follow.

\WSec{2}{135}{Integral functions in an algebraic field.}{Integral functions in an algebraic field.}
In Vol. I we already had several occasions to introduce integral functions of any number of independent variables, and we also discussed (in \Go{\Here-s-2-141}{\S~141} f.)
\NFolio{2}{496}the case in which the coefficients belong to a particular field $\Omega$. We now assume that this field $\Omega$ is an \emph{algebraic number field}, and so consider expressions $\varphi(x, y, z, \ldots)$ written as a sum of terms of the form
\[\alpha x^r y^s z^t \ldots,\]
where the exponents $r, s, t, \ldots$ are positive or at least nonnegative integers, while the coefficients $\alpha$ denote numbers in $\Omega$. We call such an expression
\Weq{e-2-135-1}{1}{\varphi(x, y, z, \ldots) = \sum \alpha x^r y^s z^t \ldots}
an \emph{integral function in $\Omega$}. We always take the expression to be arranged and collected so that the same combination of exponents $r, s, t, \ldots$ does not occur twice, and we call two such expressions equal only when they contain the same products $x^r y^s z^t \ldots$ with the same coefficients attached. \emph{An integral function is set equal to zero if and only if all its coefficients are zero.}

Adding, subtracting, and multiplying integral functions always gives integral functions again. By Vol. I, \Go{\Here-s-1-143}{\S~143}, I, we can assign rational numerical values to the variables $x, y, z, \ldots$ so that one or any number of given nonzero integral functions in $\Omega$ take nonzero numerical values (in $\Omega$). It follows \emph{that a product of several integral functions vanishes only when one of its factors vanishes.}

The sum $r + s + t + \cdots$ of the exponents in a term of the expression \Go{\Here-e-2-135-1}{(1)} is called the \emph{degree of this term}, and the highest degree of a term with nonzero coefficient in $\varphi$ is called the \emph{degree of the function $\varphi$}.

The degree of a product of two or more integral functions is equal to the sum of the degrees of the individual factors.

For if, in each factor, we collect the terms of highest degree into a homogeneous function, we get the terms of highest degree of the product by multiplying all these homogeneous functions together.
\NFolio{2}{497}By what we proved above, the product of these homogeneous functions cannot vanish if none of the factors vanishes, and its degree is equal to the sum of the degrees of the individual factors.

The \emph{numbers} of the field $\Omega$ are included among the functions. We get them by letting either the degree or the number of variables drop to zero.

In Vol. I we derived several important theorems on the integral functions in $\Omega$. Of these we single out the theorem in \Go{\Here-s-2-141}{\S~141}, IV:

1. \emph{Among the integral functions in $\Omega$ we must distinguish the reducible from the irreducible. The former can be written as a product of several integral functions in $\Omega$, the latter cannot. Reducible functions $\varphi$ can be decomposed into a finite number of irreducible factors, themselves integral functions in $\Omega$. Apart from constant factors, that is, numbers in $\Omega$, the irreducible factors of $\varphi$ are uniquely determined by $\varphi$ itself.}

The integral functions in $\Omega$ also include, as special cases, the \emph{integral functions in the field of rational numbers} $R$:
\Weq{e-2-135-2}{2}{\Phi(x,y,z,\ldots) = \sum a\,x^r y^s z^t \ldots,}
where the coefficients $a$ are rational numbers.

If these coefficients are \emph{integers with no common divisor}, the function is called \emph{original} or \emph{primitive}. For such functions we proved in Vol. I, \Go{\Here-s-1-2}{\S~2} the theorem:

2. \emph{The product of two primitive functions is again a primitive function.}

If the coefficients of the function \Go{\Here-e-2-135-2}{(2)}, which for the moment we will denote by
\[a_0, a_1, a_2, \ldots,\]
are integers with greatest common divisor $m$, then, if $m>1$, $\Phi$ is an imprimitive integral \emph{function of divisor} $m$ with integer coefficients, and the \emph{divisor of a primitive function} is $= 1$.

\NFolio{2}{498}If we set
\Weq{}{3}{a_0 = m\,e_0,\quad a_1 = m\,e_1,\quad a_2 = m\,e_2 \ldots,}
then the $e_0, e_1, e_2, \ldots$ are integers with no common divisor,
\Weq{}{4}{E(x,y,z,\ldots) = \sum e\,x^r y^s z^t \ldots}
is a primitive function, and we get
\[\Phi = m\,E.\]

We considered these functions $\Phi$ in \Go{\Here-s-1-2}{\S~2} of Vol. I, and proved the following theorem about them there:

3. \emph{The divisor of a product of two or more integral functions $\Phi$ is equal to the product of the divisors of the individual factors.}

Besides the variables, the integral functions in $\Omega$ depend on an algebraic number $\Theta$, but otherwise contain only rational numerical coefficients. If we denote such a function by $\varphi(\Theta, x, y, z, \ldots)$, we get the \emph{conjugate functions} $\varphi,\Br  \varphi_1,\Br  \varphi_2,\Br  \ldots$ or
\Weq{}{5}{\varphi(\Theta,x,y,z,\ldots),\quad \varphi(\Theta_1,x,y,z,\ldots),\quad \varphi(\Theta_2,x,y,z,\ldots),\ \ldots,}
by substituting for $\Theta$ all the roots of the irreducible equation $f(x)=0$ [\Go{\Here-e-2-132-2}{\S~132, (2)}]. Some of these conjugate functions may also be equal to one another.

They are all equal if $\varphi$ is a function in $R$, and conversely, if the conjugate functions are all equal, $\varphi$ is a function in $R$. For if we denote by $S(\varphi)$ the sum of the conjugate functions (the trace), we then have
\[n\varphi = S(\varphi),\]
and $S(\varphi)$ is an integral function whose coefficients are symmetric functions of the $n$ roots $\Theta$, that is, rational numbers.

The \emph{norm of} $\varphi$, that is, the product
\Weq{}{6}{N(\varphi) = \varphi\,\varphi_1\,\varphi_2 \ldots,}
also belongs to the integral functions in $R$, since all the coefficients of this function are symmetric functions of the $\Theta$. This function is divisible by $\varphi$, and if we set
\[N(\varphi) = \varphi\,\varphi',\]
then both $\varphi$ and $\varphi'$ are integral functions in $\Omega$. For $\varphi'$, as the product $\varphi_1\varphi_2\ldots$, is an integral function, and the coefficients
\NFolio{2}{499}of $\varphi'$ are symmetric functions of the roots of the equation
\[\frac{f(x)}{x - \Theta} = 0\]
and as such belong to $\Omega$.

It follows from the definition that the norm of a product is equal to the product of the norms of its factors; that is, if $\varphi, \psi$ are functions in $\Omega$, then
\Weq{}{7}{N(\varphi\psi) = N(\varphi)\,N(\psi).}

\WSec{2}{136}{The functionals of an algebraic field $\Omega$ and the extended field $\overline{\Omega}$.}{The functionals of an algebraic field Ω and the extended field Ω.}
The variables used in the theory of algebraic numbers are not symbols for sequences of varying numerical values, as we are accustomed to in function theory. They are merely symbols for calculation with no meaning of their own. In functions of these variables, all that really matters is the systems of coefficients, and we use the variables only to apply the familiar and customary rules of algebra with letters to these systems. This, of course, does not rule out occasionally considering the numbers we get by replacing the variables by particular numbers, for example by rational numbers.

\emph{Accordingly, we introduce into our discussion both integral and fractional functions of any number of variables, whose coefficients are numbers in an algebraic field $\Omega$, and we stipulate that calculations with these functions follow the rules of algebra with letters.}

Every such function $\omega$ can be represented as the quotient of two integral functions in $\Omega$,
\Weq{}{1}{\omega = \frac{\varphi}{\psi},}
where $\psi$ must always be assumed nonzero. Two such functions are equal
\[\frac{\varphi}{\psi} = \frac{\varphi_1}{\psi_1}\]
\NFolio{2}{500}only if $\varphi\psi_1 = \varphi_1\psi$. If the two functions $\varphi, \psi$ have no common divisor, $\varphi:\psi$ is called an \emph{irreducible fraction}. Among the various representations of a function $\omega$, there is \emph{one} by an irreducible fraction, and we call it the \emph{simplest representation}. In it, the numerator and denominator are completely determined by $\omega$ itself up to a common factor, which can be an arbitrary number in $\Omega$ (Vol. I, \Go{\Here-s-1-141}{\S~141}).

We will call such a function $\omega$ a \Example{46}\emph{functional of the field} $\Omega$. Integral functions and the numbers themselves are included as special cases. For the numbers, \emph{every} representation as a quotient of two numbers in $\Omega$ counts as a simplest representation.

The four fundamental operations apply to functionals to the same extent as to numbers. The totality of all functionals of the field $\Omega$ is therefore itself a field, which we denote by $\overline{\Omega}$ and will call the \emph{field of functionals of} $\Omega$.\footnote{It would be natural to call the functionals of the field $\Omega$, which we calculate with just as with the numbers in $\Omega$, quite simply the \emph{ideal numbers} of the field $\Omega$. On the one hand, this terminology would tie in with the ideal factors of Kummer, and on the other with the ideals introduced by Dedekind, which are very closely related to the functionals, as we will discuss later. Tempting though such a terminology would be in many ways, it proves unsuitable in others, because it would seem to give the functionals, which after all are only a means to an end, not an object of interest in their own right, more importance than they really have. In introducing the word ``functional'', we follow a suggestion by Dedekind.}

The field of functionals $\overline{\Omega}$ contains the number field $\Omega$ as a divisor.

A functional whose coefficients are rational numbers is called a \emph{rational functional}. The totality of all rational functionals is the field of functionals $\overline{R}$ of the field $R$ of rational numbers, and the field $\overline{R}$ is contained in every algebraic field of functionals $\overline{\Omega}$.

Every rational functional $A$ can be represented as a quotient of two integral functions in $R$. We can also give them integer coefficients by multiplying numerator and denominator by the least common denominator of all the coefficients.
\NFolio{2}{501}If the numerator and denominator in this representation are imprimitive, we can factor out the divisor and get a representation of the form
\Weq{e-2-136-2}{2}{A = a\,\frac{E_1(x,y,z,\ldots)}{E_2(x,y,z,\ldots)} = a\,\frac{E_1}{E_2} = aE,}
in which $a$ is a \emph{positive} rational number, integral or fractional, while $E_1, E_2$ are primitive functions in $R$. Hence:

1. \emph{Every rational functional can be made into an integral function in $R$ by multiplying it by a primitive function in $R$, and several rational functionals can be represented as fractions with a common denominator that is a primitive function.}

The positive number $a$ and the quotient $E_1:E_2$ are completely determined by $A$. For if we write $a$ in the form of a rational fraction $q_1:q_2$ and assume that
\[\frac{q_1}{q_2}\,\frac{E_1}{E_2} = \frac{q_1'}{q_2'}\,\frac{E_1'}{E_2'},\]
it follows that
\[q_1 q_2' E_1 E_2' = q_2 q_1' E_2 E_1'.\]

Here, then, we have two equal integral functions in $R$\Sic{2x306} with integer coefficients. Since $E_1 E_2'$ and $E_2 E_1'$ are primitive functions, the divisor is $q_1 q_2'$ for one and $q_2 q_1'$ for the other. Consequently $q_1 q_2' = q_2 q_1'$, and so also
\[\frac{q_1}{q_2} = \frac{q_1'}{q_2'}, \quad \frac{E_1}{E_2} = \frac{E_1'}{E_2'}.\]

2. \emph{We call the positive rational number $a$ the absolute value of the functional $A$.}

When $A$ is itself a number, $a$ is the absolute value of $A$ in the usual sense of the word, and we set $E$ $= +1$ or $= -1$ according as $A$ is positive or negative. So $E$ is nothing more than the sign of $A$. It is the far-reaching generalization of these elementary notions that makes our definition look strange at first. But it will prove entirely appropriate and useful in what follows.

From theorem 3 of \Go{\Here-s-2-135}{\S~135} we get the following theorem:

\NFolio{2}{502}3. \emph{The absolute value of a product of two or more rational functionals is equal to the product of the absolute values of the factors.}

If $\omega$ is a functional of the field $\Omega$, then $N(\omega)$ is a rational functional, and the \emph{norm of a product or quotient of two functionals is equal to the product or quotient of the norms of its constituents.}

4. \emph{We call the absolute value of the rational functional $N(\omega)$ \Example{2}the absolute norm $N_a(\omega)$ of $\omega$ and set}
\Weq{}{3}{N(\omega) = N_a(\omega)\,E(\omega).}

$N_a(\omega)$ is always a positive rational number, and $E(\omega)$ is the quotient of two primitive integral functions. If $\alpha, \beta$ are two functionals in $\Omega$, theorem 3 gives the formula
\Weq{}{4}{N_a(\alpha\beta) = N_a(\alpha)\,N_a(\beta),}
or the theorem:

5. \emph{The absolute norm of a product of functionals in $\Omega$ is equal to the product of the absolute norms of the factors.}

If we replace every coefficient of a functional in $\Omega$ by the corresponding number in a field $\Omega_1$ conjugate to $\Omega$, we get a \emph{conjugate functional}. The whole field of functionals $\overline{\Omega}$ thus goes over into a \emph{conjugate field of functionals} $\overline{\Omega}_1$. Since every equation between functionals of the field $\Omega$ is at bottom only a collection of equations between numbers of the field $\Omega$, we have the theorem (Vol. I, \Go{\Here-s-1-141}{\S~141}):

6. \emph{Every equation between functionals of the field $\overline{\Omega}$ remains true if we replace all the functionals by the corresponding elements of a conjugate field $\overline{\Omega}_1$}.

If $t$ denotes a variable that does not occur in $\omega$, the function $N(t-\omega)$ has the form
\Weq{}{5}{\Phi(t) = t^n + A_1 t^{n-1} + A_2 t^{n-2} + \cdots + A_n,}
where the coefficients $A_i$ are rational functionals, and this function $\Phi(t)$ vanishes when $\omega$ is substituted for $t$. But there is not just one such function $\Phi(t)$ that vanishes for $t = \omega$;
\NFolio{2}{503}there are as many as we please, since we can multiply any $\Phi(t)$ by an arbitrary function of the same form. It may also happen that a product of fewer than $n$ factors of $N(t-\omega)$ already has rational coefficients. This gives functions $\Phi(t)$ of lower degree than the $n^{\text{th}}$ that vanish for $t = \omega$. Hence:

7. \emph{For every functional $\omega$ of the field $\Omega$ there are infinitely many functions $\Phi(t)$ that vanish for $t = \omega$, in which the highest power of $t$ has coefficient 1 and the other coefficients belong to $\overline{R}$.}

We then say that $\omega$ is a root of the equation
\[\Phi(t) = 0.\]

Among the various functions $\Phi(t)$ whose existence is asserted in theorem 7, there is one and only one $F(t)$ of lowest possible degree. For if there are two such functions $F(t)$ and $F_1(t)$ of the same degree $m$, the difference $F(t) - F_1(t)$ has degree at most $m - 1$ in $t$ and vanishes for $t = \omega$. If we divide by the coefficient of the highest power of $t$, we get a function $\Phi(t)$ of lower degree than $F(t)$, which by our assumption on $F(t)$ does not exist.

The function $F(t)$ cannot be decomposed over the field $\overline{R}$ into factors that are integral functions of $t$. For if it split into several factors $F_1(t)$, $F_2(t)$ of the same form, one of these factors, all of which are of lower degree than $F(t)$ itself, would have to vanish for $t = \omega$, contrary to our assumption.

Every function $\Phi(t)$ of theorem 7 is then divisible by this irreducible function $F(t)$, so that the quotient $\Phi(t):F(t)$ is an integral function of $t$ in $\overline{R}$ in which the highest power of $t$ has coefficient 1 (cf. Vol. I, \Go{\Here-s-1-141}{\S~141}, I).

Among the functions $\Phi(t)$, as already noted, is the norm $N(t-\omega)$, and so $N(t-\omega)$ is divisible by $F(t)$. If both functions have the same degree, then $N(t-\omega) = F(t)$. But if the degree of $F(t)$ is less than $n$, the quotient $N(t-\omega):F(t)$ still vanishes for at least one of the functionals conjugate to $\omega$, and hence for all of them. So it vanishes for $t = \omega$ too, and therefore this quotient
\NFolio{2}{504}is again divisible by $F(t)$, that is, $N(t-\omega)$ is divisible by $F(t)^2$. Continuing this argument, we see that $N(t-\omega)$ must be a power of $F(t)$, and consequently that the degree of $F(t)$ is a divisor of $n$ (Vol. I, \Go{\Here-s-1-144}{\S~144}).

We sum this up in the following theorem:

8. \emph{Every functional in $\Omega$ is a root of one and only one irreducible equation $F(t) = 0$ in $\overline{R}$, and $N(t-\omega)$ is a power of $F(t)$.}

\WSec{2}{137}{Integral functionals.}{Integral functionals.}
1. \textbf{\emph{Definition}:} \emph{A rational functional is called integral if its absolute value is an integer}.

The first consequence of this definition is that the sum, difference, and product of two integral rational functionals, and hence of any number of them, are again integral. For the product this follows directly from theorem 3 of \Go{\Here-s-2-136}{\S~136}. To prove it for the sum and difference, though, we represent two integral rational functionals $A_1, A_2$ by fractional functions in such a way that they have a primitive form as a common denominator:
\[A_1 = a_1\,\frac{E_1}{E}, \quad A_2 = a_2\,\frac{E_2}{E}.\]
Then
\[A_1 \pm A_2 = \frac{a_1 E_1 \pm a_2 E_2}{E};\]
since $a_1, a_2$ are integers, the divisor of the integral function $a_1 E_1 \pm a_2 E_2$ is the absolute value of $A_1 \pm A_2$. It is an integer, so $A_1 \pm A_2$ is an integral functional.

For constant rational functionals, that is, for rational numbers, definition 1 gives the \emph{rational integers}.

Next, just as we did for numbers in \Go{\Here-s-2-133}{\S~133}, we lay down the following definition of integral functionals of the field $\Omega$.

2. \textbf{\emph{Definition}:} \emph{A functional $\omega$ from $\Omega$ is called integral if it is a root of an equation}
\[\Phi(t) = t^m + A_1 t^{m-1} + A_2 t^{m-2} + \cdots + A_m = 0\]
\NFolio{2}{505}\emph{in which the coefficients $A_1, A_2, \ldots, A_m$ are integral rational functionals.}

For brevity we will sometimes also call functionals that are not integral fractional functionals.

To justify this definition, we first prove the theorem:

3. \emph{If $\omega$ is an integral functional by definition 2 and is also rational, it is an integral rational functional (by definition 1).}

Suppose $\omega$ is a fractional rational functional and therefore has as its absolute value a rational fraction $p:q$, where $p$ and $q$ are rational integers with no common divisor. Then $q\omega$ is an integral rational functional whose absolute value is $=p$ and hence relatively prime to $q$. But if, on the other hand, $\omega$ is also integral in the sense of definition 2, we can set
\[\omega^m = -(A_1\omega^{m-1} + A_2\omega^{m-2} \ldots),\]
from which
\[(q\omega)^m = -q[A_1(q\omega)^{m-1} + A_2\,q(q\omega)^{m-2} + \cdots]\]
follows.

But this means that the absolute value $p^m$ of $(q\omega)^m$ must be divisible by $q$, which is possible only if $q=1$. Definition 1 is therefore included in definition 2 as a special case.

If
\[\Phi(t) = t^m + A_1t^{m-1} + A_2t^{m-2} + \cdots + A_m\]
is a function of $t$ whose coefficients $A_1, A_2, \ldots, A_m$ are fractional rational functionals in the variables $x, y, \ldots$, but free of the variable $t$, then we can find a function $aE(x,y,\ldots)$ in which $a$ denotes the least common denominator of the absolute values of $A_1, A_2, \ldots$ and $E(x,y,\ldots)$ denotes a primitive integral function, such that
\Weq{e-2-137-1}{1}{aE(x, y,\ldots)\,\Phi(t) = P(t,x,y,\ldots)}
is itself a primitive integral function (\Go{\Here-s-2-136}{\S~136}, 1)\Sic{2x307}.

If $\Phi(t)$ splits into two factors $\Phi_1(t)$, $\Phi_2(t)$ in $\overline{R}$\Sic{2x308}, that is, if
\[\Phi(t) = \Phi_1(t)\,\Phi_2(t),\]
then we find, as above, factors $a_1E_1, a_2E_2$ for the two functions $\Phi_1, \Phi_2$ so that
\NFolio{2}{506}\[a_1E_1\Phi_1 = P_1, \quad a_2E_2\Phi_2 = P_2\]
are primitive functions, and then
\Weq{e-2-137-2}{2}{a_1a_2E_1E_2\Phi = P_1P_2}
is also a primitive function. From \Go{\Here-e-2-137-1}{(1)} and \Go{\Here-e-2-137-2}{(2)} we get
\Weq{}{3}{a_1a_2E_1E_2P = aEP_1P_2,}
and hence
\Weq{}{4}{a = a_1a_2.}
Thus if $a=1$, the natural numbers $a_1, a_2$ must also be $=1$, and we have the theorem:

4. \emph{If $\omega$ is an integral functional in $\Omega$ and $\Phi(t)$ a function of $t$ with integral coefficients in $\overline{R}$ that vanishes for $t=\omega$, then every rational divisor of $\Phi(t)$ also has integral coefficients in $\overline{R}$; in particular, the irreducible function $F(t)$ of which $\omega$ is a root by theorem 8 of \Go{\Here-s-2-136}{\S~136} has integral rational functionals as its coefficients.}

This theorem is important as a matter of principle because it shows that a functional $\omega$ that is fractional in the field $\Omega$ cannot turn out to be integral in some higher field.

If a functional $\omega$ is not integral, it satisfies an equation
\[\Phi(\omega) = \omega^m + A_1\omega^{m-1} + A_2\omega^{m-2} + \cdots + A_m = 0\]
in which the coefficients $A_1, A_2, \ldots, A_m$ are rational functionals but are not all integral. If $a$ is the least common denominator of the absolute values of $A_1, A_2, \ldots, A_m$, then $aA_1, aA_2, \ldots, aA_m$ are integral functionals. Now
\[a^m\Phi(\omega) = (a\omega)^m + aA_1(a\omega)^{m-1} + a^2A_2(a\omega)^{m-2} + \cdots
+ a^mA_m = 0,\]
so $a\omega$ is an integral functional. Hence:

5. \emph{Every functional $\omega$ of the field $\Omega$ can be made into an integral functional by multiplying it by a rational integer, and so every functional $\omega$ can be represented as a quotient of two integral functionals. This representation is possible in infinitely many different ways, including one in which the denominator is a natural number.}

\NFolio{2}{507}6. \emph{If $\omega$ is a functional in $\Omega$ and there are $m$ quantities $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$, not all zero, such that the $m$ products $\omega\omega_i$ for $i=1,2,\ldots,m$ can be put in the form}
\Weq{e-2-137-5}{5}{\omega\,\omega_i = A_{1,i}\omega_1 + A_{2,i}\omega_2 + \cdots + A_{m,i}\omega_m,}
\emph{where the $m^2$ symbols $A_{k,i}$ are integral rational functionals, then $\omega$ is an integral functional.}

Here $m$ is any natural integer. In applications the $\omega_i$ are always numbers or functionals in $\Omega$, but all that is essential for the theorem to hold is that the multiplication indicated in \Go{\Here-e-2-137-5}{(5)} can be carried out.

The theorem is a simple consequence of the definition of integral functionals. For since the $\omega_i$ do not all vanish, by the determinant theorem (Vol. I, \Go{\Here-s-1-24}{\S~24}, II) we must have
\Weq{}{6}{\begin{vmatrix}
A_{1,1}-\omega, & A_{2,1}, & \ldots, & A_{m,1} \\
A_{1,2}, & A_{2,2}-\omega, & \ldots, & A_{m,2} \\
\hdotsfor{4} \\
A_{1,m}, & A_{2,m}, & \ldots, & A_{m,m}-\omega
\end{vmatrix} = 0.}
Collecting by powers of $\omega$ gives an equation
\Weq{e-2-137-7}{7}{\omega^m + A_1\omega^{m-1} + \cdots + A_m = 0,}
where the coefficients $A_1, A_2, \ldots$ are formed from the $A_{i,k}$ by addition and multiplication and hence, by 1, are integral rational functionals. So $\omega$ is also an integral functional.

For the last coefficient $A_m$ in equation \Go{\Here-e-2-137-7}{(7)} we get the expression
\Weq{e-2-137-8}{8}{(-1)^mA_m = \sum \pm A_{1,1}A_{2,2}\ldots A_{m,m},}
which is thus equal to the product of all the roots of equation \Go{\Here-e-2-137-7}{(7)}.

Theorem 6\Sic{2x309} is important as a criterion for integral functionals. Here we use it to prove the following theorem:

7. \emph{If $\Psi(x,y,\ldots)$ is an integral function whose coefficients are rational integers or integral rational functionals, but are free of the variables $x,y,\ldots$, and if $\alpha,\beta,\ldots$ are integral functionals in $\Omega$, then}
\Weq{}{9}{\omega = \Psi(\alpha,\beta,\ldots)}
\emph{is also an integral functional.}

\NFolio{2}{508}To see this, let $\mu, \nu, \ldots$ be the degrees of the equations with integral coefficients that the functionals $\alpha, \beta, \ldots$ satisfy (by definition 2), and let $m=\mu\nu\ldots$. By $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ we mean the $m$ quantities
\[\alpha^r\beta^s\ldots \qquad r=0,1,\ldots,\mu-1, \quad s=0,1,\ldots,\nu-1, \ldots.\]

Then, using the equations of the $\mu^{\text{th}},\Br  \nu^{\text{th}},\Br  \ldots$ degrees that the numbers $\alpha, \beta, \ldots$ satisfy, we can express every product $\alpha^r\beta^s\ldots$ in which one of the exponents $r, s, \ldots$ exceeds the corresponding one of $\mu-1, \nu-1, \ldots$ as a linear combination of $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_m$ in the form \Go{\Here-e-2-137-5}{(5)}. The same therefore holds for every functional $\omega$, and hence also for the products $\omega\omega_1,\Br  \omega\omega_2,\Br  \ldots,\Br  \omega\omega_m$. It follows from theorem 6 that $\omega$ is integral, as we wanted to prove.

We single out the following as a special case of theorem 7, one from which, incidentally, the general theorem can easily be recovered:

8. \emph{Adding, subtracting, and multiplying integral functionals always gives integral functionals again.}

We noted earlier (\Go{\Here-s-2-134}{\S~134}) that we can always find an algebraic field containing any given algebraic numbers. It follows that in theorem 7 the $\alpha, \beta, \ldots$ may be arbitrary integral algebraic numbers or functionals, and the same holds for theorem 8.

From definition 2, using theorem 8 of \Go{\Here-s-2-136}{\S~136}, we also get:

9. \emph{If $\omega$ is an integral functional of the field $\Omega$, then all functionals conjugate to $\omega$ are integral as well.}

As a special consequence of this theorem, let us also mention the following:

10. \emph{The absolute norm of an integral functional is a natural integer.}

Finally, we prove one more theorem:

11. \emph{If a functional $\omega$ satisfies an equation of the form}
\Weq{}{10}{\omega^m + \alpha_1\omega^{m-1} + \cdots + \alpha_m = 0}
\emph{in which $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ are integral functionals in $\Omega$, then $\omega$ is also an integral functional.}

\NFolio{2}{509}To prove it, let $t$ denote a variable that occurs neither in the $\alpha$ nor in $\omega$, and set
\Weq{}{11}{\varphi(t) = t^m + \alpha_1 t^{m-1} + \cdots + \alpha_m.}

Then, if $n$ is the degree of the field $\Omega$,
\[\Phi(t) = N[\varphi(t)]\]
is an integral function of the $mn^{\text{th}}$ degree in $t$ whose coefficients are integral rational functionals. At the same time $\Phi(\omega) = 0$, and consequently $\omega$ is an integral functional\Sic{2x311}.

\emph{It also follows that theorem 6 remains true if the coefficients $A_{k,i}$ are taken to be integral functionals in $\Omega$ instead of in $R$.}

If an integral functional $\omega$ is also a number, then it is an integer, because in this case $N(t-\omega)$ has rational integers as coefficients. The integers we considered in \Go{\Here-s-2-133}{\S~133} are thus included among the integral functionals as special cases.

\WSec{2}{138}{Divisibility. Associated functionals. Units.}{Divisibility. Associated functionals. Units.}
Integral functionals obey laws of divisibility like those of the rational integers. To see what these laws are, we begin with the following definition:

1. \emph{An integral functional $\alpha$ is said to be divisible by another, nonzero integral functional $\beta$ if the quotient $\alpha:\beta=\gamma$ is an integral functional.}

We then have $\alpha=\beta\gamma$, and $\beta$ and $\gamma$ are called \emph{divisors} of $\alpha$; we also say that \emph{$\beta$ and $\gamma$ divide $\alpha$}. The number 0 is divisible by \emph{every integral} functional.

The following fundamental theorems on divisibility follow easily from this definition:

2. \emph{If $\alpha$ and $\alpha_1$ are divisible by $\beta$, then $\alpha\pm\alpha_1$ is also divisible by $\beta$.}

For if $\alpha=\beta\gamma$, $\alpha_1=\beta\gamma_1$, then $\alpha\pm\alpha_1=\beta(\gamma\pm\gamma_1)$, and if $\gamma$ and $\gamma_1$ are integral, then $\gamma\pm\gamma_1$ is integral too.

\NFolio{2}{510}3. \emph{If $\alpha$ is divisible by $\beta$, and $\beta$ is divisible by $\gamma$, then $\alpha$ is also divisible by $\gamma$.}

For by assumption there are two integral functionals $\varkappa$, $\lambda$ satisfying the conditions $\alpha = \varkappa\beta$, $\beta = \lambda\gamma$. Hence $\alpha = \varkappa\lambda\gamma$, and since $\varkappa\lambda$ is integral, $\alpha$ is divisible by $\gamma$.

A product $\beta\gamma$ of two integral functionals is divisible by both $\beta$ and $\gamma$. Consequently, if $\beta$ is divisible by $\alpha$, then $\beta\gamma$ is also divisible by $\alpha$. From these theorems it follows:

4. \emph{If $\alpha$, $\beta$, $\ldots$ are divisible by $\delta$, and $\xi$, $\eta$, $\ldots$ are arbitrary integral functionals, then $\xi\alpha + \eta\beta + \ldots$ is divisible by $\delta$.}

Of course, these definitions and theorems also extend to the case where numbers take the place of functionals, and so we arrive at divisibility for integers.

5. \emph{Two integral functionals $\alpha$, $\beta$ that are each divisible by the other are called associated.}

6. \emph{An integral functional $\varepsilon$ associated with the natural number 1, that is, any divisor of the number 1, \Example{35}is called a unit.}

Depending on whether $\varepsilon$ is a functional or a number, $\varepsilon$ is a \emph{functional} or a \emph{numerical} unit.

In the field $R$ of rational numbers, we take the primitive integral functions and the quotients of any two of them as the functional units. There are only two numerical units in $R$, namely $+\,1$ and $-\,1$.

We now derive a series of theorems about the notions just introduced, which are closely related to one another.

7. \emph{If $\alpha$, $\beta$ are associated functionals, then the quotients $\beta : \alpha$ and $\alpha : \beta$ are units.}

For if we put $\beta = \alpha\varepsilon$, then $\varepsilon$ is an integral functional, and $1 : \varepsilon = \alpha : \beta$ is integral too. So $\varepsilon$ is a divisor of the number 1, that is, $\varepsilon$ is a unit.

8. \emph{If $\alpha$ is an integral functional and $\varepsilon$ is a unit, then $\alpha$ and $\alpha\varepsilon$ are associated.}

This follows at once from the definition, for $\alpha : \alpha\varepsilon = 1 : \varepsilon$ and $\alpha\varepsilon : \alpha = \varepsilon$ are both integral functionals.

\NFolio{2}{511}A unit is an integral functional whose reciprocal is integral too, and this reciprocal functional is itself a unit. Every integral functional is divisible by any unit. More generally, we have the theorem:

9. \emph{The product and the quotient of two units are again units.}

For if $\varepsilon_1, \varepsilon_2$ are two units, then $\varepsilon_1\varepsilon_2$ and $1:\varepsilon_1\varepsilon_2$ are integral functionals, so $\varepsilon_1\varepsilon_2$ is a unit; and likewise $\varepsilon_1:\varepsilon_2$ and $\varepsilon_2:\varepsilon_1$ are integral.

10. \emph{If an integral functional $\mu$ is divisible by another, $\alpha$, then every functional $\mu'$ associated with $\mu$ is also divisible by every functional $\alpha'$ associated with $\alpha$.}

For if $\mu:\alpha$ is integral and $\varepsilon, \varepsilon_1$ are units, then $\mu\varepsilon:\alpha\varepsilon_1$ is integral too.

11. \emph{If $\alpha$ is associated with $\beta$ and with $\gamma$, then $\beta$ and $\gamma$ are also associated with each other.}

For if $\beta=\alpha\varepsilon$, $\gamma=\alpha\varepsilon_1$, then $\beta=\gamma\varepsilon:\varepsilon_1$, and by 9\Sic{2x312}, $\varepsilon:\varepsilon_1$ is a unit.

If $\alpha$ is divisible by $\beta$, then the absolute norm of $\alpha$ is divisible by the absolute norm of $\beta$, for from $\alpha=\beta\gamma$ it follows by \Go{\Here-s-2-136}{\S~136}, 5, that
\Weq{e-2-138-1}{1}{N_a(\alpha) = N_a(\beta)\, N_a(\gamma).}

It follows further that the absolute norm of a unit must be $=1$. But the converse holds as well:

12. \emph{An integral functional whose absolute norm is $=1$ is a unit.}

For if $\varepsilon$ is an integral functional with absolute norm 1, then $N(\varepsilon)$ is an integral rational functional with absolute value 1, so $1:N(\varepsilon)$ is also an integral functional. If we then put
\[N(\varepsilon) = \varepsilon\varepsilon',\]
the factor $\varepsilon'$ is itself integral, being a product of integral functionals (the conjugates of $\varepsilon$), and consequently
\[\frac{1}{\varepsilon} = \frac{\varepsilon'}{N(\varepsilon)}\]
is an integral functional, so $\varepsilon$ is a unit.

\NFolio{2}{512}From this and formula \Go{\Here-e-2-138-1}{(1)} we further conclude that \emph{associated functionals have the same absolute norm}.

An integral rational functional is therefore always associated with its absolute value. So if $\alpha$ is any integral functional of the field $\overline{\Omega}$, then $N(\alpha)$ and $N_a(\alpha)$ are associated too. Now in $N(\alpha)=\alpha\alpha'$ the factor $\alpha'$ is itself integral, being a product of integral functionals, so $N(\alpha)$, and consequently the natural number $N_a(\alpha)$, is divisible by $\alpha$. We therefore state one more theorem:

13. \emph{There are natural integers (infinitely many of them), including the absolute norm of $\alpha$, that are divisible by any given integral functional $\alpha$. If $a$ is the least natural number divisible by $\alpha$, then every rational integer divisible by $\alpha$ is divisible by $a$.}

For if $m$ is a rational integer divisible by $\alpha$, then the remainder on dividing $m$ by $a$ is also a rational integer divisible by $\alpha$. Since it is less than $a$, it must be $=0$.

\WSec{2}{139}{Greatest common divisor.}{Greatest common divisor.}
Let $\alpha, \beta, \ldots$ be any finite number of nonzero integral functionals in $\Omega$, and let $x, y, \ldots$ be variables that do not occur in $\alpha, \beta, \ldots$. Then
\Weq{}{1}{\delta = \alpha x + \beta y + \cdots}
is also an integral functional in $\Omega$. The norm of $\delta$ is an integral homogeneous function of the $n^{\text{th}}$ degree in the variables $x, y, \ldots$, whose coefficients are integral rational functionals. If we denote the absolute norm of $\delta$ by $D$, then
\Weq{e-2-139-2}{2}{N(\delta) = D\,E(x, y, \ldots) = D\,E,}
where $E(x, y, \ldots) = E$ is an integral rational function of the variables $x, y, \ldots$ and in general a fractional function of the variables occurring in $\alpha, \beta, \ldots$, but in any case a \emph{rational unit} [\Go{\Here-e-2-136-2}{\S~136, (2)}].

\NFolio{2}{513}Now let $x_0, y_0, \dots$ be arbitrary rational integers. Then
\[\delta_0 = \alpha x_0 + \beta y_0 + \cdots\]
is also an integral functional, and we shall prove \emph{that $\delta_0$ is divisible by $\delta$}.

For this we need only consider the integral functional
\[\delta t - \delta_0 = \alpha (x t - x_0) + \beta (y t - y_0) \dots,\]
where $t$ is a new variable. Then we have [by \Go{\Here-e-2-139-2}{(2)}]
\Weq{}{3}{N (\delta t - \delta_0) = D E (x t - x_0, y t - y_0, \dots),}
or, collecting terms in descending powers of $t$,
\Weq{e-2-139-4}{4}{N (\delta t - \delta_0) = D (t^n E + t^{n-1} E_1 + t^{n-2} E_2 + \cdots),}
where $E_1, E_2, \dots$ are integral rational functionals by \Go{\Here-s-2-137}{\S~137}, 7 and 8. Now if we put
\[C_1 = \frac{E_1}{E}, \quad C_2 = \frac{E_2}{E}, \cdots,\]
then, since $E$ is a unit, $C_1, C_2, \dots$ are also integral rational functionals, and if we further put
\[\frac{\delta_0}{\delta} = \eta,\]
it follows from \Go{\Here-e-2-139-4}{(4)} that
\[N (\delta) N (t - \eta) = D E (t^n + C_1 t^{n-1} + C_2 t^{n-2} + \cdots),\]
or, by \Go{\Here-e-2-139-2}{(2)},
\Weq{}{5}{N (t - \eta) = t^n + C_1 t^{n-1} + C_2 t^{n-2} + \cdots.}

Since this function vanishes when we set $t = \eta$, it follows that $\eta$ is an integral functional (\Go{\Here-s-2-137}{\S~137}, 2), and this proves that $\delta_0$ is divisible by $\delta$.

Since $x_0, y_0, \dots$ can be arbitrary rational integers, we conclude that the functionals $\alpha, \beta, \dots$ themselves are divisible by $\delta$, so that $\delta$ is a common divisor of the functionals $\alpha, \beta, \dots$.

On the other hand, $\delta$ is also divisible (by \Go{\Here-s-2-138}{\S~138}, 4) by every common divisor of $\alpha, \beta, \dots$, and so $\delta$ has the characteristic properties of the \emph{greatest common divisor} of $\alpha, \beta, \dots$ The same properties, however, belong by \Go{\Here-s-2-138}{\S~138}, 10\Sic{2x313} to every functional associated with $\delta$, and likewise any two functionals $\delta, \delta'$ with this twofold property
\NFolio{2}{514}are divisible by each other and hence associated. We therefore give the following definition:

1. \emph{The functional $\delta = \alpha x + \beta y + \cdots$ and every functional associated with it are each called a greatest common divisor of $\alpha, \beta, \dots$}

If $\delta$ is a unit, we also say that $\alpha, \beta, \dots$ have no common divisor, for then there is no integral functional other than the units that divides all of $\alpha, \beta, \dots$.

2. \emph{Two functionals $\alpha, \beta$ that have no common divisor, so that $\alpha x + \beta y$ is a unit, are called relatively \Example{125}prime functionals, or coprime.}

The following theorems are very easy to derive from these definitions:

3. \emph{If there are integral functionals $\xi, \eta, \dots$ in $\Omega$ such that}
\[\alpha \xi + \beta \eta + \cdots = \varepsilon\]
\emph{is a unit, then the integral functionals $\alpha, \beta, \dots$ have no common divisor}.

For if $\alpha, \beta, \dots$ have a common divisor $\delta$, then (by \Go{\Here-s-2-138}{\S~138}) $\delta$ is also a divisor of $\alpha \xi + \beta \eta + \cdots$, and so $\delta$ must itself be a unit.

4. \emph{If $\alpha, \beta, \gamma$ are three integral functionals and $\alpha$ is relatively prime to $\beta$ and to $\gamma$, then $\alpha$ is also relatively prime to $\beta \gamma$.}

For by assumption, if $x, y, u, v$ are four variables,
\[\varepsilon = \alpha x + \beta y, \quad \varepsilon_1 = \alpha u + \gamma v\]
are units. Hence
\[\alpha (\alpha u x + \gamma v x + \beta u y) + \beta \gamma v y = \varepsilon \varepsilon_1\]
is also a unit. But since $\alpha u x + \gamma v x + \beta u y$ and $v y$ are integral, theorem 3 tells us that $\alpha$ and $\beta \gamma$ are relatively prime.

This leads to the proof of the following very important theorem:

5. \emph{If $\alpha, \beta, \mu$ are integral functionals, $\alpha$ is relatively prime to $\beta$, and $\alpha \mu$ is divisible by $\beta$, then $\mu$ is divisible by $\beta$.}

\NFolio{2}{515}For by the assumption about $\alpha, \beta$,
\[\alpha x + \beta y = \varepsilon\]
is a unit. Multiplying by $\mu$ gives
\[\alpha \mu x + \beta \mu y = \varepsilon \mu,\]
and since $\alpha \mu$ and $\beta \mu$ are divisible by $\beta$ by assumption, $\varepsilon \mu$, and consequently $\mu$, which is associated with $\varepsilon \mu$, is divisible by $\beta$.

\WSec{2}{140}{Prime functionals in the field $\Omega$.}{Prime functionals in the field Ω.}
The theorems of the preceding section have given us the means to derive the laws of divisibility of integral functionals in the field $\Omega$ by exactly the same route as that used for the natural integers in elementary arithmetic. We make the following definition:

1. \emph{An integral functional $\pi$ of the field $\Omega$ that is not a unit is called a prime functional if, apart from units, it is divisible only by functionals associated with itself. Every integral functional in $\Omega$ that has other divisors besides these is called composite.}

The notion of a prime functional thus depends essentially on the field $\Omega$. Prime functionals of one field may very well be composite in another, extended field.

If $\omega$ is any integral functional and $\pi$ is a prime functional of the field $\Omega$, there are only two possibilities: either $\omega$ is relatively prime to $\pi$ or $\omega$ is divisible by $\pi$. For a common divisor of $\omega$ and $\pi$ can only be a unit or be associated with $\pi$, and in the latter case $\omega$ is divisible by $\pi$. This gives the theorem:

2. \emph{If the product $\alpha \beta$ of two integral functionals $\alpha, \beta$ in $\Omega$ is divisible by a prime functional $\pi$, then one of the two factors must be divisible by $\pi$.}

\NFolio{2}{516}For if neither $\alpha$ nor $\beta$ is divisible by $\pi$, so that both are relatively prime to $\pi$, then by \Go{\Here-s-2-139}{\S~139}, 4, $\alpha \beta$ is also relatively prime to $\pi$.

Applying this repeatedly, we see that if a product of \emph{several} factors is divisible by $\pi$, then at least one of the factors must be divisible by $\pi$.

3. \emph{The least natural integer $p$ divisible by a prime functional $\pi$ in $\Omega$ is a \Example{102}natural prime number, and the absolute norm of $\pi$ is a power of $p$. Every rational integer divisible by $\pi$ is also divisible by $p$.}

By \Go{\Here-s-2-138}{\S~138}, 13, there are natural numbers divisible by $\pi$. The least of them, $p$, cannot be decomposed into two natural factors greater than 1; for if $p = p_1 p_2$, then either $p_1$ or $p_2$ must be divisible by $\pi$ (by 2). But if neither of the factors $p_1, p_2$ is $=1$, then both are less than $p$, contrary to our assumption about $p$. Hence $p$ is a natural prime number. We have already proved in \Go{\Here-s-2-138}{\S~138}, 13, that every natural number $m$ divisible by $\pi$ is divisible by $p$.

Now if we put
\Weq{}{1}{p = \pi \omega,}
then $\omega$ is an integral functional, and if we take absolute norms on both sides, it follows, since the absolute norm of a natural number is the $n^{\text{th}}$ power of that number, that
\Weq{}{2}{p^n = N_a (\pi) N_a (\omega).}

This gives the second part of our theorem: the natural integer $N_a (\pi)$ is a power of $p$.

If we accordingly put
\Weq{e-2-140-3}{3}{N_a (\pi) = p^f,}
then $f$ is a number that can take only one of the values $1, 2, 3, \dots, n$, if $n$ denotes the degree of the field $\Omega$.

The number $f$ is called the \emph{degree} of the prime functional $\pi$.

\WSec{2}{141}{Decomposition of the integral and fractional functionals into prime factors.}{Decomposition of the integral and fractional functionals into prime factors.}
1. \emph{Every nonzero integral functional $\omega$ of the field $\Omega$ that is not a unit is divisible by a prime functional.}

\NFolio{2}{517}If $\omega$ is prime, the theorem is obvious, since $\omega$ is divisible by itself. But if $\omega$ is not prime, it is divisible by an integral functional $\omega_1$ that is neither a unit nor associated with $\omega$. If, then,
\Weq{e-2-141-1}{1}{\omega = \omega_1 \alpha,}
neither $\omega_1$ nor $\alpha$ is a unit. But \Go{\Here-e-2-141-1}{(1)} gives
\[N_a(\omega) = N_a(\omega_1)\, N_a(\alpha),
\Sic{2x314}\]
and since $N_a(\alpha)$ is greater than 1, we have
\Weq{}{2}{N_a(\omega_1) < N_a(\omega).}

If $\omega_1$ is not yet prime, we can apply the same reasoning to $\omega_1$ and find a divisor $\omega_2$ of $\omega_1$ such that
\Weq{}{3}{N_a(\omega_2) < N_a(\omega_1) < N_a(\omega).}
But since there are only finitely many natural numbers less than $N_a(\omega)$, the sequence of functionals $\omega, \omega_1, \omega_2, \ldots$ must come to an end, and it can do so only if its last member is a prime functional. This proves theorem 1.

2. \emph{Every integral functional $\omega$ in the field $\Omega$ other than zero and the units can be decomposed into a finite number of prime factors}.

For if $\pi_1$ is a prime factor of $\omega$ and
\Weq{}{4}{\omega = \pi_1 \omega_1,}
then, since $N_a(\pi_1) > 1$, we have
\[N_a(\omega) > N_a(\omega_1).\]

If $\omega_1$ is not a unit, it is divisible by a prime functional $\pi_2$, and from
\[\omega_1 = \pi_2 \omega_2\]
it follows that
\[N_a(\omega_1) > N_a(\omega_2).\]

Continuing in this way, we get a sequence of integral functionals $\omega_1, \omega_2, \ldots$ whose absolute norms keep decreasing, so this sequence ends with a unit. If $\pi_\nu$ is the last member of the sequence that is not a unit, then $\pi_\nu$ itself is a prime functional, and we have
\Weq{}{5}{\omega = \pi_1 \pi_2 \ldots \pi_\nu,}
as was to be proved.

\NFolio{2}{518}3. \emph{An integral functional $\omega$ in the field $\Omega$ can be decomposed into prime factors in only one way, if associated prime factors are not counted as different. Associated functionals contain the same prime factors.}

Suppose, then, that the two products of prime factors
\Weq{}{6}{\pi_1 \pi_2 \ldots \pi_\nu, \qquad \varkappa_1 \varkappa_2 \ldots \varkappa_\mu}
are associated with each other. Then the product $\pi_1 \pi_2 \ldots \pi_\nu$ is divisible by the prime factor $\varkappa_1$, so by \Go{\Here-s-2-140}{\S~140}, 2, one of the factors, say $\pi_1$, must be divisible by $\varkappa_1$ and hence associated with $\varkappa_1$. The products
\[\pi_2 \ldots \pi_\nu, \qquad \varkappa_2 \ldots \varkappa_\mu\]
are then also associated, and consequently one of the factors of the first product, say $\pi_2$, is divisible by $\varkappa_2$ and hence associated with $\varkappa_2$. Continuing this reasoning, we find not only that the $\varkappa$ must be equal in number to the $\pi$, but also that the $\varkappa$ are associated one by one with the $\pi$.

The same prime factor may occur more than once among the prime factors of an integral functional $\omega$, and these equal (or associated) factors can be combined into a power. If $\omega$ is divisible by $\pi^h$, we say that \emph{the prime functional $\pi$ divides $\omega$ $h$ times.}

It now has a quite definite meaning to speak of \emph{the prime factors} of an integral functional. From what we have proved we further conclude:

4. \emph{An integral functional $\alpha$ is divisible by another, $\beta$, if and only if all the prime factors of $\beta$ occur among the prime factors of $\alpha$, and each of them divides $\alpha$ at least as many times as it divides $\beta$.}

For if $\alpha$ is divisible by $\beta$ and $\beta$ is divisible by $\pi^h$, then $\alpha$ is divisible by $\pi^h$ as well.

If $\alpha, \beta, \ldots$ are integral functionals, $\pi_1, \pi_2, \ldots$ distinct prime functionals, and $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ units, we can choose exponents $a_1, a_2, \ldots, b_1, b_2, \ldots$ so that
\Weq{}{7}{\begin{aligned}
\varepsilon_1 \alpha &= \pi_1^{a_1} \pi_2^{a_2} \ldots \\
\varepsilon_2 \beta &= \pi_1^{b_1} \pi_2^{b_2} \ldots \\
&\ldots\ldots\ldots\ldots
\end{aligned}}
\NFolio{2}{519}holds, provided we set the exponent equal to zero whenever one of the prime factors does not divide the functional in question. A common divisor of the numbers $\alpha, \beta, \ldots$ cannot contain any prime factors other than $\pi_1, \pi_2, \ldots$, and every common divisor of $\alpha, \beta, \ldots$ has the form
\Weq{e-2-141-8}{8}{\varepsilon \delta = \pi_1^a \pi_2^b \ldots,}
where $a$ cannot be greater than the least of the numbers $a_1, b_1, \ldots$, $b$ cannot be greater than the least of the numbers $a_2, b_2, \ldots$, and so on.

If $a$ is the least of the numbers $a_1, b_1, \ldots$ and $b$ the least of the numbers $a_2, b_2, \ldots$, then the number $\delta$ given in \Go{\Here-e-2-141-8}{(8)} is the greatest common divisor of the numbers $\alpha, \beta, \ldots$ In words:

We find the greatest common divisor of several integral functionals $\alpha, \beta, \ldots$ by forming a product of prime factors in which we include each prime factor as many times as it divides every one of the numbers $\alpha, \beta, \ldots$.

Two numbers are relatively prime if they contain no common prime factor.

Correspondingly, we define the \emph{least common multiple} $\mu$ of the functionals $\alpha, \beta, \ldots$ as a product of prime factors in which we include a factor $\pi$ so many times that it divides none of the functionals $\alpha, \beta, \ldots$ more often than it divides $\mu$. This functional $\mu$, as well as every functional associated with $\mu$, then has the twofold property, which, we may add, characterizes it: it is divisible by each of the functionals $\alpha, \beta, \ldots$, and every other functional divisible by $\alpha, \beta, \ldots$ is also divisible by $\mu$.

The least common multiple of two relatively prime functionals is their product.

We can use these theorems to write fractional functionals in \emph{simplest form}, or as \emph{reduced fractions}, by decomposing numerator and denominator into their prime factors and canceling the greatest common divisor. The fraction itself completely determines the numerator and denominator of a reduced fraction, apart from a common unit factor, which remains undetermined.

Likewise, we can bring any number of given fractions to a common denominator, the least common denominator, by choosing the least common multiple of all the given denominators\Sic{2x315} as their common denominator.

\NFolio{2}{520}If the given functionals are genuine fractions, that is, if they do not all reduce to integral functionals, then the common denominator must contain at least one prime factor that does not occur in all the numerators.

All this agrees completely with the rules of elementary arithmetic, and the methods of proof we have used here are essentially the same as those used there. At the heart of the deduction lie, on the one hand, the far-reaching generalization of the notion of a unit and, on the other, the definition of the greatest common divisor in \Go{\Here-s-2-139}{\S~139}, which rests on that generalization.

\WSec{2}{142}{Integral functions in the field $\overline{\Omega}$.}{Integral functions in the field Ω.}
The means now at our disposal allow us to apply to functionals the reasoning we used in \Go{\Here-s-1-2}{\S~2} of Vol. I to prove Gauss's theorem.

Indeed, we have now proved for the prime functionals just introduced the very theorem on which that proof essentially rests: a product of two integers is divisible by a prime number only if that prime number divides one of its factors.

We can therefore follow that proof step by step and take the following theorem as proved:

1. \emph{If two integral functions of one variable $t$, of degrees $h$ and $k$,}
\[\varphi = \alpha_0 t^h + \alpha_1 t^{h-1} + \cdots + \alpha_h\]
and
\[\psi = \beta_0 t^k + \beta_1 t^{k-1} + \cdots + \beta_k,\]
\emph{whose coefficients are integral functionals not containing the variable $t$, have a product}
\[\chi = \gamma_0 t^{h+k} + \gamma_1 t^{h+k-1} + \cdots + \gamma_{h+k}\]
\emph{in which the coefficients $\gamma_0,\Br  \gamma_1,\Br  \ldots,\Br  \gamma_{h+k}$ have a common prime divisor $\pi$, then $\pi$ must divide either all the coefficients of $\varphi$ or all those of $\psi$.}

\NFolio{2}{521}From this theorem we draw an important consequence:

The functions
\Weq{}{1}{\varphi = \varphi_0 t^h + \varphi_1 t^{h-1} + \cdots + \varphi_h,}
in which the coefficients $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ are integral or fractional functionals in $\Omega$ but are assumed not to contain the variable $t$, are themselves among the functionals in the field $\Omega$. For them we have the following theorem:

2. \emph{A functional $\varphi$ is integral only if the coefficients $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ are integral functionals.}

To prove this, suppose that $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ are not all integral. Let us find their least common denominator $\mu$ and put
\[\mu\varphi_0 = \alpha_0, \quad \mu\varphi_1 = \alpha_1, \quad \ldots, \quad \mu\varphi_h = \alpha_h.\]
Then $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ are integral functionals, and $\mu$ contains at least one prime factor $\pi$ that does not divide all the numerators $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ at once (cf. the end of the preceding section).

Then the function
\Weq{}{2}{\chi = \mu\varphi = \alpha_0 t^h + \alpha_1 t^{h-1} + \cdots + \alpha_h,}
whose coefficients are now integral, is certainly an integral functional.

Now suppose that $\varphi$ itself is integral. Then $\mu\varphi$ is divisible by $\pi$, though not all the coefficients $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_h$ are divisible by $\pi$. Now if $\varphi$ is an integral functional, it satisfies an equation of the form
\Weq{e-2-142-3}{3}{\varphi^m = C_1 \varphi^{m-1} + C_2 \varphi^{m-2} + \cdots + C_m,}
in which the coefficients $C_1, C_2, \ldots, C_m$ are integral rational functionals.

By \Go{\Here-e-2-136-2}{\S~136, (2)} we put these functionals in the form
\[C_1 = \frac{a_1 E_1}{E}, \quad C_2 = \frac{a_2 E_2}{E}, \quad \ldots, \quad C_m = \frac{a_m E_m}{E},\]
where $a_1, a_2, \ldots, a_m$ are the absolute values of $C_1, C_2, \ldots, C_m$, and hence natural integers (or zero), and $E, E_1, \ldots, E_m$ are primitive integral functions, and hence units.

Then equation \Go{\Here-e-2-142-3}{(3)} gives
\[E\varphi^m = a_1 E_1 \varphi^{m-1} + a_2 E_2 \varphi^{m-2} + \cdots + a_m E_m,\]
and multiplying by $\mu^m$ gives
\Weq{e-2-142-4}{4}{E\chi^m = \mu\left(a_1 E_1 \chi^{m-1} + a_2 E_2 \mu \chi^{m-2} + \cdots + a_m E_m \mu^{m-1}\right).}

\NFolio{2}{522}We now have integral functions of $t$ with integral functionals as coefficients on both the right and the left. On the right, all these coefficients have the factor $\mu$, and hence the factor $\pi$, whereas by assumption not all the coefficients of $\chi$ have that factor. Since $E$ is a unit, the coefficients of $E$ do not contain the factor $\pi$ either, so by theorem 1 the coefficients of $E\chi^m$ cannot all be divisible by $\pi$, as equation \Go{\Here-e-2-142-4}{(4)} would require. Thus our assumption that $\varphi$ is integral but $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_h$ are not all integral is inadmissible, and theorem 2 is proved.

If we now suppose that in $\varphi$ the coefficients $\varphi_0, \varphi_1, \ldots$ are themselves integral functions of a variable, and apply theorem 2 to them repeatedly, we reach the following conclusion:

3. \emph{An integral rational function of arbitrarily many variables, whose coefficients are numbers or functionals with other variables, is an integral functional only if its coefficients are integral.}

We can write every functional $\omega$ as the quotient of two integral functions in such a way that the denominator is a primitive function in the field $R$.

For if $\varphi, \psi$ are integral functions in $\Omega$, and if
\[\omega = \frac{\varphi}{\psi}, \quad N(\psi) = \psi\psi',\]
then we can multiply the numerator and denominator of $\omega$ by $\psi'$ to get an integral function with rational coefficients in the denominator. We can then transfer the divisor of this function to the numerator of $\omega$, and if $E$ denotes a primitive function and $\chi$ an integral function in $\Omega$, we have
\[E\omega = \chi,\]
that is, by multiplying by a primitive function $E$ we can turn any functional $\omega$ in $\Omega$ into an integral function of the variables whose coefficients are numbers in $\Omega$.

Taking theorem 3 into account, we conclude:

4. \emph{Every integral functional $\omega$ in the field $\Omega$ is associated with an integral function $\chi$ whose coefficients}
\NFolio{2}{523}\emph{are integers in $\Omega$, and becomes $\chi$ on multiplication by a rational functional that is a unit.}

\WSec{2}{143}{The prime factors of the numbers of the field $\Omega$.}{The prime factors of the numbers of the field Ω.}
Since the functionals of the field $\Omega$ include the numbers, the results of \Go{\Here-s-2-141}{\S~141} show that the integers of the field $\Omega$ can likewise be decomposed into prime factors, but into prime factors that in general are not numbers but functionals. It is not out of the question, though, that in particular cases numbers may also occur among the prime functionals; they are then called \emph{prime numbers} of the field $\Omega$.

In the last analysis, all equations between functionals are identities between integral rational functions and resolve into a series of equations between numbers. So they remain true when the variables are replaced by other symbols.

It follows that an integral functional, a unit, or a prime functional does not cease to be an integral functional, a unit, or a prime functional when the variables are replaced by other symbols.

So if we decompose a number into its prime factors, then, if functionals occur among these prime factors, the variables in the equation giving the decomposition can be replaced by any other variables. This gives the generalization:

1. \emph{The prime factors of an integral functional $\omega$ can be written so that they do not contain the variables on which $\omega$ depends.}

For every integral functional $\omega$ is a divisor of numbers, even of rational numbers, for example its absolute norm. The prime factors of $\omega$ are therefore to be found among the prime factors of one of these numbers, and so can be written using variables different from those occurring in $\omega$.

\NFolio{2}{524}By \Go{\Here-s-2-142}{\S~142}, 4, for a given integral functional $\omega$ we can write, with $E$ a unit and $\varphi$ an integral function in $\Omega$,
\Weq{}{1}{E\omega = \varphi(x, y, \ldots).}

On the other hand, if we decompose $\omega$ into its prime factors, by 1 we can take these prime factors to be free of the variables $x, y, \ldots$, and if we multiply the prime factors back together, we get a functional $\omega_1$ associated with $\omega$\Sic{2x317} and free of the variables $x, y, \mathinner{.\,.}$.

If we arrange the quotient $\varphi : \omega_1$, which is an integral functional (in fact a unit)\Sic{2x318}, in powers of the variables $x, y, \ldots$, we conclude from \Go{\Here-s-2-142}{\S~142}, 3 that all the coefficients of the function $\varphi$ are divisible by $\omega_1$, and hence also by $\omega$ and $\varphi$.

On the other hand, if all the coefficients of $\varphi$ are divisible by some factor $\delta$ in $\Omega$, then $\varphi$ is divisible by $\delta$ as well, and so we have:

2. \emph{An integral function $\varphi$ with integers as coefficients is the greatest common divisor of all its coefficients.}

Thus by \Go{\Here-s-2-139}{\S~139} the integral functional $\varphi$ becomes an associated functional\Sic{2x319} if we replace each power and product of the variables by a separate variable. We also have the corollary that every functional $\omega$ becomes an associated functional if the variables are renamed in any way.

We now have to prove the following important theorem:

3. \emph{Given any integral functional $\omega$ and any functional $\mu$, we can choose a number $\alpha$ divisible by $\omega$ so that the quotient $\alpha : \omega$ is relatively prime to $\mu$.}

First we prove that there is an integer $\alpha$ divisible by $\omega$ but not by $\omega\pi$, where $\pi$ is any prime functional.

For if we form an integral function $\varphi$ associated with $\omega$ as in \Go{\Here-s-2-142}{\S~142}, 4, the coefficients of this function are indeed all divisible by $\omega$, but not all are divisible by $\omega\pi$: otherwise $\varphi$, and hence $\omega$ itself, would also be divisible by $\omega\pi$, which is impossible. So at least one of the coefficients of $\varphi$ has the required property.

\NFolio{2}{525}Now let $\pi_1, \pi_2, \pi_3, \ldots$ be any number of distinct given prime functionals. We put
\[\omega_1 = \omega\pi_2\pi_3\ldots, \quad \omega_2 = \omega\pi_1\pi_3\ldots, \quad \omega_3 = \omega\pi_1\pi_2\ldots\]
and, using what we have just proved, choose the integers $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \ldots$ in $\Omega$ so that
\[\begin{array}{l}
\alpha_1 \text{ becomes divisible by } \omega_1 \text{, but not by } \omega_1\pi_1\\
\alpha_2 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_2 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_2\pi_2\\
\alpha_3 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_3 \quad \text{\dito} \quad \text{\dito} \quad \text{\dito} \quad \omega_3\pi_3\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,
\end{array}\]
and from them form the integer
\[\alpha = \alpha_1 + \alpha_2 + \alpha_3 + \cdots.\]
This number is plainly divisible by $\omega$, since all the summands $\alpha_1,\Br  \alpha_2,\Br  \alpha_3,\Br  \ldots$ are divisible by $\omega$. But it is not divisible by $\omega\pi_1$, for $\alpha_2, \alpha_3, \ldots$ are divisible by $\omega\pi_1$ and $\alpha_1$ is not; and likewise it is not divisible by $\omega\pi_2, \omega\pi_3, \ldots$. Thus if we put
\[\alpha = \omega\eta,\]
then $\eta$ is an integral functional not divisible by any of $\pi_1, \pi_2, \pi_3, \ldots$, and is therefore relatively prime to $\mu$ if $\pi_1, \pi_2, \pi_3, \ldots$ are the distinct prime factors of $\mu$.

Now choose any integer $\beta$ in $\Omega$ divisible by $\omega$ and put $\beta = \omega\mu$. We can then choose $\alpha = \omega\eta$ so that $\eta$ is relatively prime to $\mu$, and then $\omega$ is the greatest common divisor of $\alpha$ and $\beta$. It follows that:

4. \emph{Every integral functional $\omega$ of the field $\Omega$ is the greatest common divisor of two integers, and so $\omega$ is associated with a binary linear form $\alpha x + \beta y$ in which $\alpha$ and $\beta$ are integers.}

\Strich

A general remark that takes us into another subject may find a place here.

The chief result of this chapter is that the integral algebraic numbers in a given field can be decomposed into prime factors in a unique way, just as we know the rational integers can; but only, to be sure, by enlarging the contents of the field
\NFolio{2}{526}(by adjunction of variables). We thus get an extended field in which the laws of decomposition hold in their pure form.

The field $R$ of rational numbers was the starting point for the definitions, and if we ask ourselves which properties of the field $R$ make this extension possible, we find that the only ones used in the whole deduction were, on the one hand, the existence of the integers in $R$ and, on the other, the unique decomposition of those integers into prime factors. So if in place of the field $R$ we put any other field with these two properties, we can draw the same conclusions. If we take another algebraic number field for $R$, we get nothing new, of course, but we do if, for example, we put in place of the field $R$ the field of rational functions of one variable, which after all has both fundamental properties as well. This gives us a starting point for the theory of algebraic functions of one variable\footnote{Cf. Dedekind-Weber, Theorie der algebraischen Functionen einer Veränderlichen. Crelle's Journal, vol.~92.}.

\UnitStart{c-2-17}{2}{Chapter 17. Theory of algebraic fields.}{Volume II, Chapter 17}
\NextFolio{2}{527}\ChapterHead{Seventeenth Chapter.}{Theory of algebraic fields.}
\WSec{2}{144}{Basis of an algebraic number field. Discriminants.}{Basis of an algebraic number field. Discriminants.}
Let
\Weq{e-2-144-1}{1}{f(\Theta) = \Theta^n + a_1\Theta^{n-1} + \cdots + a_n = 0}
be the irreducible equation of the $n^{\text{th}}$ degree with rational coefficients $a_1, a_2, \ldots, a_n$ that defines an algebraic field $\Omega = R(\Theta)$ for us. The field $\Omega$ is then the set of all numbers of the form
\Weq{e-2-144-2}{2}{\omega = h_1 + h_2\Theta + h_3\Theta^2 + \cdots + h_n\Theta^{n-1},}
where $h_1, h_2, \ldots, h_n$ are \emph{rational numbers}. But if we take rational functionals for $h_1, h_2, \ldots, h_n$, \Go{\Here-e-2-144-2}{(2)} gives us all the \emph{functionals} of the field $\Omega$.

Consider any system of $n$ \emph{numbers}
\Weq{e-2-144-3}{3}{\omega_r = h_{1,r} + h_{2,r}\Theta + \ldots + h_{n,r}\Theta^{n-1}, \quad r = 1,2,\ldots,n,}
under the assumption that the determinant
\Weq{}{4}{H = \sum \pm h_{1,1}h_{2,2}\ldots h_{n,n}}
is nonzero. Then, by the irreducibility of $f$, an equation of the form
\Weq{e-2-144-5}{5}{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n = 0,}
in which $k_1, k_2, \ldots, k_n$ are rational numbers, can hold only if all these coefficients are zero, and this remains true even if \emph{rational functionals} are allowed as coefficients in equation \Go{\Here-e-2-144-5}{(5)}.

\NFolio{2}{528}But if we eliminate the powers of $\Theta$ from equations \Go{\Here-e-2-144-2}{(2)} and \Go{\Here-e-2-144-3}{(3)}, we find a relation of the form
\Weq{e-2-144-6}{6}{\omega = k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n.}

Thus we can express every number and every functional of the field $\Omega$ in the form \Go{\Here-e-2-144-6}{(6)} by taking rational numbers or functionals for $k_1, k_2, \ldots, k_n$. For a given $\omega$ this representation is possible in only one way [by \Go{\Here-e-2-144-5}{(5)}], and $\omega$ is a number if the $k_1, k_2, \ldots, k_n$ are numbers, but a functional if there are functionals among the $k$.

We call such a system of numbers as
\[\omega_1, \omega_2, \ldots, \omega_n\]
a \emph{basis of the field $\Omega$}. The powers of $\Theta$ also form such a basis:
\[1, \Theta, \Theta^2, \ldots, \Theta^{n-1}.\]

If we denote the numbers conjugate to $\omega_r$ by $\omega_{r,1},\Br  \omega_{r,2},\Br  \ldots,\Br  \omega_{r,n}$, then the squared determinant
\Weq{e-2-144-7}{7}{\Delta(\omega_1, \omega_2, \ldots, \omega_n) = (\sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n})^2}
is a symmetric function of the conjugate values $\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_n$, and hence is a \emph{rational number}.

This number is called the \emph{discriminant} of the system $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$. In particular,
\Weq{}{8}{\Delta(1, \Theta, \Theta^2, \ldots, \Theta^{n-1}) = \begin{vmatrix} 1, & \Theta_1, & \ldots, & \Theta_1^{\,n-1}\\ 1, & \Theta_2, & \ldots, & \Theta_2^{\,n-1}\\ \multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots}\\ 1, & \Theta_n, & \ldots, & \Theta_n^{\,n-1} \end{vmatrix}^2}
is the discriminant of equation \Go{\Here-e-2-144-1}{(1)} (Vol. I, \Go{\Here-s-1-46}{\S~46}), which we can also write, if $N$ is the symbol for the norm, as
\Weq{}{9}{(-1)^{\frac{n(n-1)}{2}} N f'(\Theta).}
This number is therefore certainly nonzero. By the theorem on multiplication of determinants (Vol. I, \Go{\Here-s-1-27}{\S~27}), \Go{\Here-e-2-144-3}{(3)} and \Go{\Here-e-2-144-7}{(7)} give
\Weq{e-2-144-10}{10}{\Delta(\omega_1, \omega_2, \ldots, \omega_n) = H^2\Delta(1, \Theta, \Theta^2, \ldots, \Theta^{n-1}),}
from which we conclude that the discriminant of a basis of $\Omega$ is always nonzero. Since $H$ is a rational number, it follows that the ratio of the discriminants of different bases is the square of a rational number, and that the
\NFolio{2}{529}discriminants of all bases of $\Omega$ have the same sign. Formula \Go{\Here-e-2-144-10}{(10)} also shows that any system of $n$ numbers $\omega_r$ of the field $\Omega$ is a basis of $\Omega$ whenever the squared determinant \Go{\Here-e-2-144-7}{(7)} does not vanish.

If $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a basis of $\Omega$ and the $c_{r,s}$ are rational numbers, then the $n$ numbers
\[\omega_r' = c_{r,1}\omega_1 + c_{r,2}\omega_2 + \cdots + c_{r,n}\omega_n \qquad r = 1, 2, \ldots, n\]
also form a basis of $\Omega$ if the determinant
\[C = \sum \pm c_{1,1}c_{2,2} \ldots c_{n,n}\]
does not vanish, and we have
\Weq{e-2-144-11}{11}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = C^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

If, for example, we multiply the elements $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ of a basis by rational coefficients $c_1, c_2, \ldots, c_n$, none of which vanishes, we get a new basis
\[c_1\omega_1, c_2\omega_2, \ldots, c_n\omega_n.\]

\WSec{2}{145}{The minimal basis and the field discriminant.}{The minimal basis and the field discriminant.}
The last remark shows that a basis of $\Omega$ does not cease to be a basis when we multiply each of its numbers by a nonzero rational number. Now by \Go{\Here-s-2-133}{\S~133}, 5 we can turn any number into an integer by multiplying it by a rational integer, and we conclude \emph{that there are bases of $\Omega$ whose elements are all integers. The discriminant of such a basis is a rational integer.} This rational integer is nonzero. It changes when we choose another basis of integers, but its sign remains the same for a given field.

Among all these integers that can occur as discriminants of a basis of integers, and whose ratios to one another are all squares, one must now be the \emph{least} in absolute value. We denote this least discriminant by $\Delta$ and call it the \Example{59}\emph{fundamental number} or the \emph{discriminant of the field} $\Omega$.

\NFolio{2}{530}This $\Delta$ is a rational integer completely determined by $\Omega$, positive or negative but never zero, and there is always a basis of $\Omega$ consisting of integers $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ whose discriminant is $\Delta$.

We shall call such a basis simply a \Example{96}\emph{minimal basis of} $\Omega$.

Let $k_1, k_2, \ldots, k_n$ stand for arbitrary rational integers. Then every number of the form
\Weq{e-2-145-1}{1}{\omega = k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}
is an integral algebraic number, and we now prove the fundamental theorem:

1. \emph{If $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a minimal basis, then all the integers of the field $\Omega$ are of the form \Go{\Here-e-2-145-1}{(1)}.}

Since $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a basis, every number in $\Omega$ can, to begin with, be written in the form \Go{\Here-e-2-145-1}{(1)} if rational fractions are allowed for $k_1, k_2, \ldots, k_n$. So suppose an integer $\omega$ can be written in the form
\Weq{e-2-145-2}{2}{\omega = \frac{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}{k},}
where $k_1, k_2, \ldots, k_n, k$ are rational integers such that there is no divisor common to all of $k_1, k_2, \ldots, k_n$ and $k$. If $p$ is any natural prime number dividing $k$ and $k = pk'$, at least one of the coefficients $k_1, k_2, \ldots, k_n$ must be indivisible by $p$. Say $k_1$ is not divisible by $p$. Then we can choose the rational integer $l$ so that $l k_1 \equiv 1 \pmod{p}$, or so that $(l k_1 - 1)$ is divisible by $p$. It then follows from \Go{\Here-e-2-145-2}{(2)} that
\Weq{}{3}{l k' \omega - \frac{l k_1 - 1}{p}\omega_1 = \frac{\omega_1 + l k_2\omega_2 + \cdots + l k_n\omega_n}{p} = \omega_1',}
and $\omega_1'$ is an integral algebraic number as well. If we put
\Weq{}{4}{\omega_2' = \omega_2, \ldots, \omega_n' = \omega_n,}
the numbers $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ form a \emph{basis of integers} of $\Omega$, because the numbers $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, and hence all numbers $\omega$, can be expressed linearly in terms of $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$, and formula \Go{\Here-e-2-144-11}{(11) of the preceding section} gives
\Weq{}{5}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = \frac{1}{p^2}\Delta(\omega_1, \omega_2, \ldots, \omega_n).}

\NFolio{2}{531}The discriminant $\Delta(\omega_1', \omega_2', \ldots, \omega_n')$ is therefore less than $\Delta(\omega_1, \omega_2, \ldots, \omega_n)$, which contradicts the assumption that $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a minimal basis. This proves our theorem.

If we denote the set of all \emph{integers} of the field $\Omega$ by $\mathfrak{o}$, we get every number in $\mathfrak{o}$, and each only once, if in
\Weq{}{6}{k_1\omega_1 + k_2\omega_2 + \cdots + k_n\omega_n}
we let the coefficients $k_1, k_2, \ldots, k_n$ run through all the rational integers.

For this reason a minimal basis of $\Omega$ is also called a \emph{basis of $\mathfrak{o}$}.

\emph{The discriminant of a basis of $\mathfrak{o}$ equals the fundamental number of the field $\Omega$.}

By formula \Go{\Here-e-2-144-11}{(11) of the preceding section}, we can derive any number of other bases from a basis of $\mathfrak{o}$ by linear substitution:
\Weq{}{7}{(\omega_1', \omega_2', \ldots, \omega_n') = C(\omega_1, \omega_2, \ldots, \omega_n),}
if $C$ (in the notation of \Go{\Here-s-2-37}{\S~37}) denotes a linear substitution with rational integer coefficients and determinant $\pm 1$.

By the meaning of a basis of $\mathfrak{o}$, all integers in $\Omega$, and so the elements $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ of a second basis of $\mathfrak{o}$ as well, can be expressed linearly with rational integer coefficients in terms of $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$. So conversely, by such linear substitutions of determinant $\pm 1$, we can derive all the others from a basis of $\mathfrak{o}$.

For if
\[(\omega_1, \omega_2, \ldots, \omega_n) = C'(\omega_1', \omega_2', \ldots, \omega_n'),\]
the composite substitution $CC'$ must be the identity, so the product of the two determinants is 1, and each of them is therefore $= \pm 1$.

Since the number 1 is always among the numbers in $\mathfrak{o}$, if $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a basis of $\mathfrak{o}$, we can choose the \emph{rational integers} $c_1, c_2, \ldots, c_n$ so as to satisfy the relation
\Weq{e-2-145-8}{8}{c_1\omega_1 + c_2\omega_2 + \cdots + c_n\omega_n = 1.}

\NFolio{2}{532}But for \emph{functionals} we also have the theorem:

2. \emph{If $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a basis of $\mathfrak{o}$, then the form}
\Weq{e-2-145-9}{9}{\omega = u_1\omega_1 + u_2\omega_2 + \cdots + u_n\omega_n,}
\emph{in which $u_1, u_2, \ldots, u_n$ are integral rational functionals, includes all the integral functionals in $\Omega$.}

For we have already shown that form \Go{\Here-e-2-145-9}{(9)} includes all functionals if the coefficients $u_1, u_2, \ldots, u_n$ are integral or fractional rational functionals. But we can always choose a primitive integral function $e$ so that
\[e u_1 = y_1, \; e u_2 = y_2, \; \ldots, \; e u_n = y_n\]
are integral functions of the variables. We then have
\Weq{e-2-145-10}{10}{e\omega = y_1\omega_1 + y_2\omega_2 + \cdots + y_n\omega_n,}
and since $e$ is a unit, $e\omega$ is integral just when $\omega$ is. Now by \Go{\Here-s-2-142}{\S~142}, 3, the coefficients of the powers and products of the variables in function \Go{\Here-e-2-145-10}{(10)} must be integers, so it follows by 1 that the coefficients in the functions $y_1, y_2, \ldots, y_n$ must be rational integers, and consequently $u_1, u_2, \ldots, u_n$ are integral rational functionals.

\WSec{2}{146}{The bases of the functionals.}{The bases of the functionals.}
\emph{If $\mu$ is an integral functional of the field $\Omega$, what we mean by a basis of $\mu$ is a system of $n$ integers in} $\Omega$:
\Weq{}{1}{\alpha_1, \alpha_2, \ldots, \alpha_n,}
\emph{which forms a basis of the field $\Omega$ and has the property that the form}
\Weq{e-2-146-2}{2}{\alpha = x_1\alpha_1 + x_2\alpha_2 + \cdots + x_n\alpha_n}
\emph{includes all the integers of the field $\Omega$ divisible by $\mu$, and no others, when we take $x_1, x_2, \ldots, x_n$ to be rational integers}.

We now have to prove that every integral functional has a basis.

\NFolio{2}{533}To begin with, it is clear that a basis of a functional $\mu$ is also a basis of all functionals associated with $\mu$, that every element $\alpha_1, \alpha_2, \ldots$ of such a basis must be divisible by $\mu$, and finally that from one basis of $\mu$ we can derive all the others by applying a linear substitution with rational integer coefficients and determinant $\pm 1$.

To construct a basis of $\mu$, we start from a minimal basis (basis of $\mathfrak{o}$), which we denote as above by
\[\omega_1, \omega_2, \ldots, \omega_n.\]

Since there are positive rational integers divisible by $\mu$, there are also rational integers $a$ for which the product $a\,\omega_1$ is divisible by $\mu$. We denote the \emph{least} positive one by $a_{1,1}$ and put
\[\alpha_1 = a_{1,1}\,\omega_1.\]
Next, we denote by $a_{2,2}$ the \emph{least positive} rational integer for which a rational integer $a_{1,2}$ can be chosen so that
\[\alpha_2 = a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2\]
is divisible by $\mu$, and we continue this way. Thus we form the system
\Weq{e-2-146-3}{3}{\begin{aligned}
\alpha_1 &= a_{1,1}\,\omega_1 \\
\alpha_2 &= a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\alpha_n &= a_{1,n}\,\omega_1 + a_{2,n}\,\omega_2 + \cdots + a_{n,n}\,\omega_n,
\end{aligned}}
\emph{in which $a_{1,1}, a_{2,2}, \ldots, a_{n,n}$ are the least positive rational integers that allow us to choose the rational integers $a_{1,2}, \ldots, a_{n-1,n}$ so that the integers $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ are divisible by $\mu$.}

Thus each number $a_{r,r}$ is defined independently of the others as the least natural number for which the corresponding rational integers $a_{1,r}, a_{2,r}, \ldots, a_{r-1,r}$ can be chosen so that
\Weq{}{4}{\alpha_r = a_{1,r}\,\omega_1 + a_{2,r}\,\omega_2 + \cdots +
a_{r-1,r}\,\omega_{r-1} + a_{r,r}\,\omega_r}
is divisible by $\mu$. In the particular case where $\omega_r$ itself is divisible by $\mu$, we must therefore put $a_{r,r} = 1$, and
\NFolio{2}{534}the $a_{1,r}, a_{2,r}, \ldots, a_{r-1,r}$ can all be taken as zero.

If we denote the fundamental number of the field $\Omega$ by $\Delta$, the discriminant of the system $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ defined by \Go{\Here-e-2-146-3}{(3)} is given by formula \Go{\Here-e-2-144-11}{(11) of \S~144}:
\Weq{}{5}{\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n) = a_{1,1}^2\, a_{2,2}^2
\ldots a_{n,n}^2\, \Delta.}

This is a nonzero rational integer, and consequently the quantities $\alpha$ form a basis of $\Omega$.

To show, then, that the system $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ so defined is a basis of $\mu$, we still have to show that every integer $\alpha$ divisible by $\mu$ can be written in the form \Go{\Here-e-2-146-2}{(2)}. To prove this, let us take an arbitrary index $r \leqq n$ and look for the condition under which an integer of the form
\Weq{e-2-146-6}{6}{\gamma_r = h_1\,\omega_1 + h_2\,\omega_2 + \cdots + h_r\,\omega_r}
is divisible by $\mu$, where $h_1, h_2, \ldots, h_r$ are rational integers.

First, it follows that $h_r$ must be divisible by $a_{r,r}$. For if we let $q_r$ be the remainder on dividing $h_r$ by $a_{r,r}$ and put
\[h_r = l_r\,a_{r,r} + q_r, \qquad 0 \leqq q_r < a_{r,r},\]
then \Go{\Here-e-2-146-6}{(6)} gives
\[\gamma_r - l_r\,\alpha_r = (h_1 - l_r\,a_{1,r})\,\omega_1 +
(h_2 - l_r\,a_{2,r})\,\omega_2 + \cdots + q_r\,\omega_r,\]
and this number would also have to be divisible by $\mu$. By the definition of $a_{r,r}$, however, this is possible only if $q_r = 0$. But then $\gamma_r - l_r\,\alpha_r$ takes the form
\Weq{e-2-146-7}{7}{\gamma_r - l_r\,\alpha_r = h_1'\,\omega_1 + h_2'\,\omega_2 + \cdots +
h_{r-1}'\,\omega_{r-1},
\Sic{2x321}}
which is of the same form as \Go{\Here-e-2-146-6}{(6)}, only with $r - 1$ in place of $r$, and the same reasoning is to be repeated in \Go{\Here-e-2-146-7}{(7)}. Hence by complete induction we have the theorem:

\emph{An integer of the field $\Omega$ that can be written in the form $h_1\,\omega_1 + h_2\,\omega_2 + \cdots + h_r\,\omega_r$ is divisible by $\mu$ if and only if it can be written in the form}
\[l_1\,\alpha_1 + l_2\,\alpha_2 + \cdots + l_r\,\alpha_r,\]
\emph{in which the coefficients $l_1, l_2, \ldots, l_r$ are rational integers.}

Putting $r = n$ in this theorem proves that the system of numbers \Go{\Here-e-2-146-3}{(3)} is a basis of $\mu$.

\NFolio{2}{535}We have already seen how to derive all the other bases of $\mu$ from one basis.

Now let $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ be any basis of $\mu$, and write the functional $\mu$ as in \Go{\Here-s-2-142}{\S~142}, 4 as the quotient of two integral functions with a rational unit as denominator. The coefficients of the numerator are then integers divisible by $\mu$ (\Go{\Here-s-2-143}{\S~143}, 2), so they can be written in the form \Go{\Here-e-2-146-2}{(2)}.

Collecting the terms in this representation, we get an expression for $\mu$:
\Weq{e-2-146-8}{8}{\mu = \alpha_1 u_1 + \alpha_2 u_2 + \cdots + \alpha_n u_n,}
where $u_1, u_2, \ldots, u_n$ are \emph{integral rational functionals}.

We shall compare this with the linear form
\Weq{}{9}{\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n,}
where $t_1, t_2, \ldots, t_n$ are variables. This linear form is (by \Go{\Here-s-2-139}{\S~139}) the greatest common divisor of the numbers $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ and is divisible by $\mu$, because the numbers $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ are divisible by $\mu$. On the other hand, as representation \Go{\Here-e-2-146-8}{(8)} shows, $\mu$ is also divisible by $\lambda$, and so the two functionals $\mu$ and $\lambda$ are associated with each other.

\emph{We shall call the functional $\lambda$ a basis form of the functional $\mu$}; then $\lambda$ is also a basis form of all functionals associated with $\mu$.

A basis form $\lambda$ of $\mu$ has the property that it gives us all the integers in $\Omega$ divisible by $\mu$ (or by $\lambda$) when we substitute rational integers for the variables.

The basis $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ stands in much the same relation to the functional $\mu$ as the basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ of the system $\mathfrak{o}$ of all integers in $\Omega$ stands to the units. Indeed, the linear form
\Weq{}{10}{\tau = \omega_1 t_1 + \omega_2 t_2 + \cdots + \omega_n t_n}
is a unit: it is the greatest common divisor of $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ and so, as formula \Go{\Here-e-2-145-8}{(8) of \S~145} shows, must be a divisor of 1, and hence a unit.

\emph{We shall therefore call the functional $\tau$ a basis form of $\mathfrak{o}$.}

\NFolio{2}{536}From such a basis form we get all the integers of the field $\Omega$ by substituting rational integers for the variables.

The basis form $\tau$\Sic{2x322} is the root of an irreducible equation of the $n^{\text{th}}$ degree
\[F(t) = N(t - \tau) = 0,\]
in which the coefficients of the powers of $t$ are integral rational (and homogeneous) functions of the variables $t_1, t_2, \ldots, t_n$.

\WSec{2}{147}{The absolute norms of the functionals.}{The absolute norms of the functionals.}
The elements $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ of a basis of the functional $\mu$, being integers in $\Omega$, can be expressed linearly with integer coefficients in terms of a basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ of $\mathfrak{o}$ in the form
\Weq{e-2-147-1}{1}{(\alpha_1, \alpha_2, \ldots, \alpha_n) = A(\omega_1, \omega_2, \ldots,
\omega_n),}
where $A$ denotes a linear substitution with rational integer coefficients. The formulas \Go{\Here-e-2-146-3}{(3) of the preceding section} give a special case.

We shall write a basis form $\lambda$ of $\mu$ as follows:
\Weq{e-2-147-2}{2}{\lambda = \sum\limits^{\nu} \alpha_\nu t_\nu,}
and write out the substitution \Go{\Here-e-2-147-1}{(1)} in full:
\Weq{e-2-147-3}{3}{\alpha_s = \sum\limits^{\nu} a_{s,\nu}\,\omega_\nu,}
with $t_\nu$ the variables and $a_{s,\nu}$ the coefficients of the substitution, and with the summation index $\nu$ running from 1 to $n$.

Since the products $\alpha_s\,\omega_r$ are all divisible by $\mu$, by the definition of the basis we can write them in the form
\Weq{}{4}{\alpha_\nu\,\omega_r = \sum\limits^{s} g^{(s)}_{\nu,r}\,\alpha_s,}
where the $g^{(s)}_{\nu,r}$ are rational integers. From this, using \Go{\Here-e-2-147-2}{(2)}, we get
\Weq{e-2-147-5}{5}{\lambda\,\omega_r = \sum\limits^{s} \alpha_s\,t_{s,r},}
where
\Weq{}{6}{t_{s,r} = \sum\limits^{\nu} g^{(s)}_{\nu,r}\,t_\nu}
are integral rational linear forms.

Substituting the expressions \Go{\Here-e-2-147-3}{(3)} back into \Go{\Here-e-2-147-5}{(5)} gives
\Weq{}{7}{\lambda\,\omega_r = \sum\limits^{\nu} \omega_\nu \sum\limits^{s} a_{s,\nu}\,t_{s,r}.}

\NFolio{2}{537}If we eliminate the $\omega_\nu$ from these linear equations, we can write the equation of the $n^{\text{th}}$ degree for $\lambda$ in determinant form. The product of the roots of this equation, that is, the norm of $\lambda$, is then the determinant formed from the $n^2$ quantities
\[\sum\limits^{s} a_{s,\nu}\,t_{s,r}\]
[\Go{\Here-e-2-137-8}{\S~137, (8)}]\Sic{2x323}. But by the theorem on multiplication of determinants (see Vol. I, \Go{\Here-s-1-27}{\S~27}) this determinant can be decomposed. If we put
\[A = \sum \pm a_{1,1}a_{2,2}\ldots a_{n,n}, \quad T = \sum \pm t_{1,1}t_{2,2}\ldots t_{n,n},\]
it gives
\Weq{}{8}{N(\lambda) = A\,T.}

Here $T$ is an integral function of the variables $t_\nu$ with rational integer coefficients, and we shall now show that it is primitive.

Suppose some natural prime number $p$ divides the divisor of $T$. Then we can choose $n$ integral rational forms $y_1, y_2, \ldots, y_n$ in the variables $t$ so that the $n$ sums
\Weq{}{9}{u_s = t_{s,1}y_1 + t_{s,2}y_2 + \cdots + t_{s,n}y_n}
are all divisible by $p$, without all of $y_1, y_2, \ldots, y_n$ being divisible by $p$.

The truth of this assertion follows from elementary theorems on determinants (Vol. I, second chapter).

For if the $t_{s,r}$ are all divisible by $p$, we can choose the $y_r$ arbitrarily, for example equal to 1.

Otherwise, suppose that in addition to the determinant $T$ all the subdeterminants of order $m$ are divisible by $p$ $(m \leqq n)$, and that among the subdeterminants of order $(m-1)$ there is at least one not divisible by $p$. If, say, one of the determinants of order $(m-1)$ of the matrix
\[\begin{array}{cccc}
t_{1,1}, & t_{1,2}, & \ldots, & t_{1,m} \\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots} \\
t_{m-1,1}, & t_{m-1,2}, & \ldots, & t_{m-1,m}
\end{array}\]
is not divisible by $p$, we take these very determinants of order $(m-1)$ for $y_1, y_2, \ldots, y_m$ and set $y_{m+1}, \ldots, y_n$ $= 0$. These $y$ then meet the requirement.

\NFolio{2}{538}Once the $y$ have been chosen, we put
\Weq{}{10}{\omega = \omega_1 y_1 + \omega_2 y_2 + \cdots + \omega_n y_n,}
and deduce from \Go{\Here-e-2-147-5}{(5)} the equation
\Weq{}{11}{\lambda\,\omega = \sum\limits^{s} \alpha_s u_s.}

Now since the $\alpha_s$ are divisible by $\lambda$ and the $u_s$ by $p$, it follows that $\omega$ is divisible by $p$. Hence, by \Go{\Here-s-2-145}{\S~145}, 2, $y_1, y_2, \ldots, y_n$ must be divisible by $p$, contrary to our assumption.

This proves that $T$ is a primitive function, \emph{and hence that the absolute value of the determinant $A$ equals the absolute norm of $\lambda$ and consequently that of $\mu$} (\Go{\Here-s-2-138}{\S~138}).

Applying the result to the particular basis \Go{\Here-e-2-146-3}{(3) of \S~146} gives the formula:
\Weq{e-2-147-12}{12}{N_a(\mu) = a_{1,1}\,a_{2,2}\ldots a_{n,n}.}

We add the following remarks. If we take a basis form of a functional $\mu$,
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n,\]
and apply to the variables $t_1, t_2, \ldots, t_n$ a linear substitution with integer coefficients and determinant $\pm 1$, we get a new basis form of $\mu$. For to every set of rational integer values of the variables $t_1, t_2, \ldots, t_n$ there corresponds a set of rational integer values of the new variables, and conversely.

But applying a linear substitution to the variables $t$ is equivalent to applying the transposed substitution to the coefficients $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ (\Go{\Here-s-2-37}{\S~37}), that is, to passing to a new basis of $\mu$:
\Weq{e-2-147-13}{13}{(\beta_1, \beta_2, \ldots, \beta_n) = (B)\,(\alpha_1, \alpha_2, \ldots, \alpha_n),}
which, on composition with \Go{\Here-e-2-147-1}{(1)}, gives
\Weq{}{14}{(\beta_1, \beta_2, \ldots, \beta_n) = (B)\,(A)\,(\omega_1, \omega_2, \ldots, \omega_n).}

If the discriminant (\Go{\Here-s-2-144}{\S~144}) of the numbers $\beta$ defined by a substitution \Go{\Here-e-2-147-13}{(13)} agrees with the discriminant of the $\alpha$, then we must have $B = \pm 1$ for the determinant of the substitution; and so we come to the theorems:

1. \emph{The discriminant of a basis of $\mu$ equals the square of the absolute norm of $\mu$ multiplied by the fundamental number of the field;}
\NFolio{2}{539}and conversely:

2. \emph{If $\beta_1, \beta_2, \ldots, \beta_n$ is a system of integers divisible by $\mu$ whose discriminant equals the square of the absolute norm of $\mu$ multiplied by the fundamental number of the field, then $\beta_1, \beta_2, \ldots, \beta_n$ is a basis of $\mu$.}

\WSec{2}{148}{Complete system of residues for a modulus.}{Complete system of residues for a modulus.}
1. \textbf{\emph{Definition}:} \emph{Two integral algebraic numbers $\xi, \eta$ whose difference $\xi - \eta$ is divisible by a nonzero integral functional $\mu$ are said to be congruent to each other with respect to the modulus} $\mu$.

The notion of congruence can also be extended to functionals, but for now we shall not do that. It is essential, on the other hand, to include not only numbers but also functionals as moduli of congruence. Every congruence still holds if the modulus is replaced by an associated functional. Any unit factors may be added to or removed from the modulus.

We use Gauss's notation for congruence (Vol. I, \Go{\Here-s-1-115}{\S~115}):
\Weq{}{1}{\xi \equiv \eta \pmod{\mu}.}

Such a congruence is equivalent to the equation
\Weq{}{2}{\xi = \eta + \omega\mu,}
where $\omega$ can be any integral functional.

This representation shows at once that, just as for congruences between rational numbers, if in an expression built up from integers by \emph{addition}, \emph{subtraction}, and \emph{multiplication} we replace each number by a number congruent to it modulo $\mu$, the result is a number congruent to the original one with respect to the same modulus. In symbols:

If $\xi_1,\Br  \eta_1,\Br  \xi_2,\Br  \eta_2,\Br  \ldots$ are integers satisfying the congruences
\[\xi_1 \equiv \eta_1, \ \xi_2 \equiv \eta_2, \ldots \pmod{\mu}\]
\NFolio{2}{540}and if $\psi(x_1, x_2, \ldots)$ is an integral function with rational integer coefficients, then we also have
\Weq{}{3}{\psi(\xi_1, \xi_2, \ldots) \equiv \psi(\eta_1, \eta_2, \ldots) \pmod{\mu}.}

2. \emph{If $m$ is the least positive rational integer divisible by $\mu$, then two rational integers congruent modulo $\mu$ are also congruent modulo $m$} (\Go{\Here-s-2-138}{\S~138}, 13).

A main theorem on congruences, whose proof we now turn to, is the following:

3. \emph{The number of mutually incongruent integers of a field $\Omega$ with respect to a modulus $\mu$ is finite, and equals the absolute norm of $\mu$.}

To prove it, we take a basis of the functional $\mu$, choosing just the particular basis specified in \Go{\Here-e-2-146-3}{\S~146, (3)}:
\Weq{e-2-148-4}{4}{\begin{array}{l}
\alpha_1 = a_{1,1}\,\omega_1 \\
\alpha_2 = a_{1,2}\,\omega_1 + a_{2,2}\,\omega_2 \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\alpha_n = a_{1,n}\,\omega_1 + a_{2,n}\,\omega_2 + \cdots + a_{n,n}\,\omega_n,
\end{array}}
where $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ is a basis of $\mathfrak{o}$.

Every integer $\eta$ in $\Omega$ can then be written in the form
\Weq{e-2-148-5}{5}{\eta = y_1\omega_1 + y_2\omega_2 + \cdots + y_n\omega_n,}
if $y_1, y_2, \ldots, y_n$ are rational integers. Alongside this we take the system of numbers
\Weq{e-2-148-6}{6}{\xi = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n,}
where we let $x_1$ run through a complete system of residues modulo $a_{1,1}$, $x_2$ through one modulo $a_{2,2} \ldots$, and $x_n$ through one modulo $a_{n,n}$. The number of values of $\xi$ formed this way is $a_{1,1}a_{2,2}\ldots a_{n,n}$, which by \Go{\Here-e-2-147-12}{\S~147, (12)} equals the absolute norm of $\mu$.

We shall show that every number $\eta$ is congruent to one and only one of these numbers $\xi$ modulo $\mu$.

If $\eta - \xi$ is to be divisible by $\mu$, then by the definition of the basis this difference must be expressible in the form
\Weq{}{7}{\eta - \xi = h_1\alpha_1 + h_2\alpha_2 + \cdots + h_n\alpha_n,}
\NFolio{2}{541}where $h_1, h_2, \ldots, h_n$ are rational integers; and conversely, if this condition is met, then $\eta$ is also congruent to $\xi$ modulo $\mu$. If we use \Go{\Here-e-2-148-4}{(4)} to collect the terms on the right in $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, we find from \Go{\Here-e-2-148-5}{(5)} and \Go{\Here-e-2-148-6}{(6)} that
\Weq{}{8}{\begin{array}{rclllll}
y_1 &=& x_1 &+ h_1a_{1,1} &+ h_2a_{1,2} &+ \cdots &+ h_na_{1,n} \\
y_2 &=& x_2 & &+ h_2a_{2,2} &+ \cdots &+ h_na_{2,n} \\
\multicolumn{7}{c}{.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.} \\
y_n &=& x_n & & & &+ h_na_{n,n}.
\end{array}}

But that is just what proves our assertion. For if $y_1, y_2, \ldots, y_n$ are any given rational integers, first
\[y_n = x_n + h_na_{n,n}\]
completely determines $x_n$ and $h_n$. From the next-to-last equation we then get
\[y_{n-1} - h_na_{n-1,n} = x_{n-1} + h_{n-1}a_{n-1,n-1},\]
which completely determines $x_{n-1}$ and $h_{n-1}$. The preceding equation gives
\[y_{n-2} - h_na_{n-2,n} - h_{n-1}a_{n-2,n-1} = x_{n-2} + h_{n-2}a_{n-2,n-2},\]
which completely determines $x_{n-2}$ and $h_{n-2}$, and we continue in this way until all the $x_i$ and $h_i$ have been determined.

We may therefore conveniently call the set of all the numbers $\xi$, or any system of numbers congruent to them, a \emph{complete system of residues with respect to the modulus $\mu$.}

The number of members of a complete system of residues for the modulus $\mu$ equals the absolute norm of $\mu$.

\WSec{2}{149}{Congruences.}{Congruences.}
The existence of a complete system of residues with respect to a modulus $\mu$, which we proved in the preceding section, gives us a series of theorems analogous to familiar elementary theorems of rational number theory.

Let $\alpha$ be any integer in $\Omega$, and let $\mu$ be an integral functional serving as modulus. If $\alpha$ is relatively prime to $\mu$, two numbers $\alpha\xi$ and $\alpha\xi'$ can be congruent with respect to
\NFolio{2}{542}the modulus $\mu$ only if the integers $\xi, \xi'$ are congruent. It follows that if $\xi$ runs through a complete system of residues, so does the product $\alpha\xi$. This proves the theorem:

1. \emph{If $\alpha$ is an integer in $\Omega$ relatively prime to the modulus $\mu$ and $\gamma$ is any integer in $\Omega$, then the congruence}
\Weq{}{1}{\alpha\xi \equiv \gamma \pmod{\mu}}
\emph{can always be solved by an integer $\xi$, and by only one if $\xi$ is required to belong to a prescribed complete system of residues.}

If here $\mu$ itself is a number, which we denote by $\beta$, then the quotient
\[\frac{\alpha\xi - \gamma}{\beta} = -\eta\]
is also an integer, and the preceding theorem takes the form:

2. \emph{If $\alpha, \beta, \gamma$ are three integers in $\Omega$ and $\alpha, \beta$ are relatively prime, we can choose two other integers $\xi, \eta$ in $\Omega$ so that}
\Weq{}{2}{\alpha\xi + \beta\eta = \gamma}
\emph{holds. In particular, then, for any two relatively prime numbers $\alpha, \beta$ we can satisfy the equation}
\Weq{}{3}{\alpha\xi + \beta\eta = 1}
\emph{with integers $\xi, \eta$.}

This theorem can be extended to a system of several numbers.

If the numbers $\alpha, \beta, \gamma, \ldots$ in $\mathfrak{o}$ have no common divisor, we can first choose numbers $\eta_1, \zeta_1, \ldots$ in $\mathfrak{o}$ so that
\[\beta_1 = \beta\eta_1 + \gamma\zeta_1 + \cdots\]
is relatively prime to $\alpha$. For if $\pi_1, \pi_2, \ldots$ are the distinct prime factors of $\alpha$, none of which can divide all of $\beta, \gamma, \ldots$, and if, say, $\beta$ is not divisible by $\pi_1$, we require $\eta_1$ not to be divisible by $\pi_1$ and the remaining numbers $\zeta_1, \ldots$ to be divisible by $\pi_1$, and so on. This gives, for each of the numbers $\eta_1, \zeta_1, \ldots$, the condition that it be divisible by some of the prime factors
\NFolio{2}{543}$\pi_i$ and not by the others, and by \Go{\Here-s-2-143}{\S~143}, 3 we can always meet this requirement. Then, by 2, we can choose the integer $\tau$ so that
\[\alpha\xi + \beta_1\tau = 1\]
holds, and if we put $\tau\eta_1 = \eta$, $\tau\zeta_1 = \zeta, \ldots$, we get the theorem:

3. \emph{If $\alpha, \beta, \gamma, \ldots$ are numbers in $\mathfrak{o}$ with no common divisor, we can choose other numbers $\xi, \eta, \zeta, \ldots$ in $\mathfrak{o}$ so that}
\Weq{}{4}{\alpha\xi + \beta\eta + \gamma\zeta + \cdots = 1}
\emph{holds.}

From this we can further infer the following theorem:

4. \emph{If $\alpha, \beta, \gamma, \ldots$ are arbitrary numbers in $\mathfrak{o}$ and $\mu$ is a number in $\mathfrak{o}$ divisible by the greatest common divisor of all these numbers, we can choose the numbers $\xi, \eta, \zeta, \ldots$ in $\mathfrak{o}$ so that}
\Weq{e-2-149-5}{5}{\mu = \alpha\xi + \beta\eta + \gamma\zeta + \cdots}
\emph{holds.}

For if by \Go{\Here-s-2-139}{\S~139} we take the greatest common divisor of the numbers $\alpha, \beta, \gamma, \ldots$ in the form
\[\delta = \alpha u + \beta v + \gamma w \ldots,\]
where $u, v, w, \ldots$ are variables, then by assumption there is an integral functional $\omega$ such that $\mu = \delta \omega$. We write the functional $\omega$ as a quotient $\varphi : \varepsilon$ of two integral functions, of which $\varepsilon$ is a unit, so that $\varphi$ is a function with integer coefficients. This gives
\Weq{}{6}{\varepsilon\mu = (\alpha u + \beta v + \gamma w + \cdots)\varphi.}

If we collect the terms on both sides of this equation according to the variables that occur, then, with $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ denoting the coefficients in $\varepsilon$, we get a system of equations of the following form:
\Weq{e-2-149-7}{7}{\begin{aligned}
\varepsilon_1\mu &= \alpha\xi_1 + \beta\eta_1 + \gamma\zeta_1 + \cdots \\
\varepsilon_2\mu &= \alpha\xi_2 + \beta\eta_2 + \gamma\zeta_2 + \cdots \\
& \text{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.},
\end{aligned}}
where $\xi_i, \eta_i, \zeta_i, \ldots$ are numbers in $\mathfrak{o}$. But the numbers $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$, as coefficients of a unit, have no common
\NFolio{2}{544}divisor, so by 3 we can choose the numbers $\tau_1, \tau_2, \ldots$ in $\mathfrak{o}$ so that
\Weq{e-2-149-8}{8}{\varepsilon_1\tau_1 + \varepsilon_2\tau_2 + \cdots = 1}
holds. Now if we multiply the equations \Go{\Here-e-2-149-7}{(7)} by $\tau_1, \tau_2, \ldots$ and add, and then put
\[\xi = \tau_1\xi_1 + \tau_2\xi_2 + \cdots, \quad
\eta = \tau_1\eta_1 + \tau_2\eta_2 + \cdots,\]
we get from \Go{\Here-e-2-149-8}{(8)} the equation \Go{\Here-e-2-149-5}{(5)} that was to be proved.

\WSec{2}{150}{Fermat's theorem.}{Fermat’s theorem.}
From the theory of congruences we can draw consequences that correspond exactly to the theorems of rational number theory derived from Fermat's theorem. We must discuss the most important of them here, for use later.

Let $\pi$ stand for a prime functional of the $f^{\text{th}}$ degree, so that, if $p$ is the natural prime divisible by $\pi$, we put
\Weq{}{1}{N_a(\pi) = p^f}
(\Go{\Here-s-2-140}{\S~140}). If $\alpha$ is any number in $\mathfrak{o}$ not divisible by $\pi$, then, as we saw in the preceding section, the product $\alpha\xi$ runs through a complete system of residues modulo $\pi$ as $\xi$ does. If we leave out the number divisible by $\pi$, there are $N_a(\pi) - 1$ numbers left, and on forming the product we find
\Weq{e-2-150-2}{2}{\alpha^{p^f-1}\Pi(\xi) \equiv \Pi(\xi) \pmod{\pi},}
where $\Pi(\xi)$ denotes the product of all the numbers in a complete system of residues (excluding zero) and is therefore not divisible by $\pi$. It follows from \Go{\Here-e-2-150-2}{(2)} that
\Weq{e-2-150-3}{3}{\alpha^{p^f-1} \equiv 1 \pmod{\pi},}
or, if we multiply by $\alpha$,
\Weq{e-2-150-4}{4}{\alpha^{p^f} \equiv \alpha \pmod{\pi};}
and in this last form the theorem holds even when $\alpha$ is divisible by $\pi$.

Formulas \Go{\Here-e-2-150-3}{(3)} and \Go{\Here-e-2-150-4}{(4)}, which correspond exactly to Fermat's theorem (Vol. I, \Go{\Here-s-1-136}{\S~136}), will also be called Fermat's theorem here.

\NFolio{2}{545}We state it as follows:

1. \emph{If $\pi$ is a prime divisor of the natural prime $p$, then for every integer $\omega$ in the field $\Omega$ we have}
\[\omega^{N_a(\pi)} \equiv \omega \pmod{\pi}.\]
Some important consequences follow.

2. \emph{If $f(t)$ denotes an integral function of the $m^{\text{th}}$ degree whose coefficients are integers in $\Omega$, and $\pi$ is a prime functional, then the congruence}
\Weq{e-2-150-5}{5}{f(t) \equiv 0 \pmod{\pi}}
\emph{has at most $m$ roots, that is, there are at most $m$ incongruent integers in $\Omega$ that satisfy the congruence when substituted for $t$.}

For if $\alpha$ denotes any number in $\mathfrak{o}$, we can write
\Weq{}{6}{f(t) = (t-\alpha)\,f_1(t) + f(\alpha),}
where $f_1(t)$ is an integral function of the same kind as $f(t)$, but only of the $(m-1)^{\text{th}}$ degree. But if $f(\alpha) \equiv 0 \pmod{\pi}$, then every root of \Go{\Here-e-2-150-5}{(5)} must satisfy the congruence
\[(t-\alpha)\,f_1(t) \equiv 0 \pmod{\pi}.\]
It must therefore either be congruent to $\alpha$ or be a root of the congruence of the $(m-1)^{\text{th}}$ degree
\[f_1(t) \equiv 0 \pmod{\pi}.\]
If we take our theorem as proved for congruences of the $(m-1)^{\text{th}}$ degree, it thus holds for congruences of the $m^{\text{th}}$ degree as well; and since it holds for congruences of the first degree, it holds in general.

As we have seen, every number in $\mathfrak{o}$ not divisible by $\pi$ satisfies the congruence
\Weq{}{7}{\omega^{p^f-1} \equiv 1 \pmod{\pi}.}

Now if $a$ is the smallest natural number for which the congruence
\Weq{e-2-150-8}{8}{\omega^a \equiv 1 \pmod{\pi}}
is satisfied, the argument we have so often used shows that every other exponent $l$ for which $\omega^l \equiv 1$ must be a multiple of $a$. For if $l$ were not divisible by $a$, then, with $a'$ the remainder on dividing $l$ by $a$\Sic{2x324}, we would also have $\omega^{a'} \equiv 1$, which is impossible by our assumption about $a$. Thus $a$ is a divisor of $p^f-1$, and we call $\omega$ a \emph{number belonging to the exponent $a$}.

\NFolio{2}{546}If $\omega$ belongs to the exponent $a$, the powers
\Weq{e-2-150-9}{9}{1, \omega, \omega^2, \ldots, \omega^{a-1}}
are all incongruent, so, since they all satisfy congruence \Go{\Here-e-2-150-8}{(8)}, they make up, by 2, the entire set of roots of that congruence. Among the numbers \Go{\Here-e-2-150-9}{(9)}, then, we must look for all the other numbers $\omega$ belonging to the exponent $a$. But $\omega^l$ belongs to the exponent $a$ only if $l$ is relatively prime to $a$, and it follows:

If there are any numbers $\omega$ belonging to the exponent $a$, there are as many of them as there are numbers relatively prime to $a$ in the sequence $0, 1, 2, \ldots, a-1$. As before (Vol. I, \Go{\Here-s-1-132}{\S~132}), we denote this number by $\varphi(a)$. But that there is always at least one number $\omega$, and hence that there are $\varphi(a)$ numbers, belonging to each divisor $a$ of $p^f-1$ can be proved just as the corresponding theorem of rational number theory was proved in \Go{\Here-s-1-136}{\S~136} of the first volume.

The numbers $\omega$ belonging to the exponent $p^f-1$, of which there are therefore always $\varphi(p^f-1)$, are called \emph{primitive roots} of $\pi$. If $\gamma$ is such a primitive root, the powers
\[1, \gamma, \gamma^2, \ldots, \gamma^{p^f-2}\]
form a complete system of residues modulo $\pi$, apart from the number divisible by $\pi$.

By Fermat's theorem for rational numbers, $t^{p-1}-1$ is divisible by $p$, and hence also by $\pi$, for $t = 1, 2, \ldots, p-1$. The congruence
\Weq{e-2-150-10}{10}{t^{p-1} \equiv 1 \pmod{\pi}}
therefore has the roots
\[1, 2, \ldots, p-1,\]
and these are pairwise incongruent, since by \Go{\Here-s-2-140}{\S~140}, 3 a rational number is divisible by $\pi$ only if it is divisible by $p$. By theorem 2, then, congruence \Go{\Here-e-2-150-10}{(10)} has no other roots.

If we now multiply congruence \Go{\Here-e-2-150-10}{(10)} by $t$, it follows that the congruence of the $p^{\text{th}}$ degree
\[t^p - t \equiv 0 \pmod{\pi}\]
has the $p$ roots
\[0, 1, 2, \ldots, p-1\]
\NFolio{2}{547}and no others. This proves the following theorem:

3. \emph{A number $\omega$ in $\mathfrak{o}$ is congruent to a rational number modulo $\pi$ if and only if it satisfies the condition}
\[\omega^p \equiv \omega \pmod{\pi}.\]

If we also bear in mind that the multinomial coefficients in the $p^{\text{th}}$ power of a polynomial are all divisible by $p$, except for those attached to the $p^{\text{th}}$ powers of the individual terms of the polynomial, we get the following theorem, which concerns integral functions in $\Omega$ of arbitrary variables $x, y, \ldots$:

4. \emph{If $\psi(x,y,\ldots)$ is an integral function of the variables $x, y, \ldots$ with integer coefficients from $\Omega$, then the congruence}
\[[\psi(x,y,\ldots)]^p \equiv \psi(x^p, y^p, \ldots) \pmod{\pi}\]
\emph{holds if and only if all the coefficients of $\psi$ are congruent to rational integers modulo $\pi$.}

\WSec{2}{151}{Dedekind's ideals.}{Dedekind’s ideals.}
In the works already mentioned above, Dedekind bases the theory of algebraic numbers on the notion of an \emph{ideal}.

We now want to show that the theory of ideals agrees in essence with the theory of functionals, by showing how to pass from one to the other.

As above, let $\mathfrak{o}$ denote the system of all integers of an algebraic number field $\Omega$\footnote{Cf. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, \S~167 of the third edition, \S~177 of the fourth.}. A system of numbers $\mathfrak{a}$ contained in $\mathfrak{o}$ is called an \emph{ideal} if it meets both of the following requirements:

\NFolio{2}{548}I. \emph{The sum and difference of any two numbers in $\mathfrak{a}$ are again numbers in $\mathfrak{a}$.}

II. \emph{The product of any number in $\mathfrak{a}$ and any number in $\mathfrak{o}$ belongs to the system $\mathfrak{a}$.}

The system consisting of the single number zero would meet this requirement, but for simplicity it is not called an ideal.

The system $\mathfrak{o}$, on the other hand, is an ideal in the proper sense. So too is the system of all numbers divisible by a given number $\mu$ in $\mathfrak{o}$, namely $\mathfrak{o}\mu$, and such an ideal is called a \Example{64}\emph{principal ideal}.

By the product $\mathfrak{a}\mathfrak{b}$ of two ideals $\mathfrak{a}$ and $\mathfrak{b}$ we mean the set of all numbers we get by multiplying any number $\alpha$ from $\mathfrak{a}$ by a number $\beta$ from $\mathfrak{b}$ and adding any number of such products, that is, the set of all numbers of the form $\sum \alpha\beta$. It is immediately clear that this product $\mathfrak{a}\mathfrak{b}$ is again an ideal. By this definition, for example, $\mathfrak{o}\mathfrak{a} = \mathfrak{a}$, and the ideal $\mathfrak{o}$ plays the role of the identity in this multiplication.

We can now relate ideals and functionals to one another so that the following laws hold:

1. \emph{To each integral functional there corresponds a definite ideal, and to associated functionals there corresponds the same ideal.}

2. \emph{To each ideal there correspond infinitely many integral functionals, but they are all associated.}

3. \emph{To the product of two or more integral functionals there corresponds the product of the ideals that correspond to the factors.}

4. \emph{To an integer there corresponds a principal ideal.}

5. \emph{To the units there corresponds the ideal $\mathfrak{o}$.}

To define this correspondence, we first assign the ideal $\mathfrak{o}$ to the system of all units. If, further, $\varphi$ is any integral functional that is not a unit, then by \Go{\Here-s-2-138}{\S~138} the set of all integers $\alpha$ of the field $\Omega$ divisible by $\varphi$ meets requirements I and II, and is therefore an ideal, which we denote by $\mathfrak{a}$\footnote{Following Dedekind, we use lowercase \emph{German letters} to denote ideals.} and assign to the functional $\varphi$.
\NFolio{2}{549}The same ideal $\mathfrak{a}$ is then assigned to all functionals associated with $\varphi$. This correspondence has properties 1, 4, and 5.

If $\varphi$ and $\varphi_1$ are two functionals that are not associated, one of them, say $\varphi$, is certainly not divisible by the other, $\varphi_1$, and consequently (by \Go{\Here-s-2-143}{\S~143}, 3) there are integers divisible by $\varphi$ but not by $\varphi_1$. Thus to functionals that are not associated we always assign \emph{different} ideals $\mathfrak{a}$, $\mathfrak{a}_1$.

But we now also have to show that we get \emph{all} the ideals of the field $\Omega$ in this way; in other words, that every ideal $\mathfrak{a}$ other than $\mathfrak{o}$ consists of all the numbers divisible by a certain functional factor.

So we now start with any ideal $\mathfrak{a}$ and choose an arbitrary finite set of numbers from it, $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_r$, whose greatest common divisor we denote by $\delta_r$. This functional $\delta_r$ has finitely many prime factors.

If there is a number $\alpha_{r+1}$ in $\mathfrak{a}$ that is not divisible by $\delta_r$, then the greatest common divisor $\delta_{r+1}$ of $\delta_r$ and $\alpha_{r+1}$ has fewer prime factors than $\delta_r$. If we continue in this way, we find that we can choose finitely many numbers $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ from $\mathfrak{a}$ whose greatest common divisor $\delta$ divides \emph{every number in $\mathfrak{a}$}.

On the other hand, every number in $\mathfrak{o}$ divisible by $\delta$ belongs to $\mathfrak{a}$. For by \Go{\Here-s-2-149}{\S~149}, 4, every number $\alpha$ divisible by $\delta$ can be put in the form
\[\alpha = \alpha_1 \xi_1 + \alpha_2 \xi_2 + \cdots + \alpha_m \xi_m,\]
where $\xi_1, \xi_2, \ldots, \xi_m$ are numbers in $\mathfrak{o}$, so by I and II, $\alpha$ belongs to the ideal $\mathfrak{a}$.

It follows that if $\delta$ is a unit, the ideal $\mathfrak{a}$ is identical with $\mathfrak{o}$. Thus every ideal $\mathfrak{a}$ is characterized by the fact that all its numbers have a certain greatest common divisor.

It remains to show that if the functionals $\varphi, \psi$ correspond to the two ideals $\mathfrak{a}, \mathfrak{b}$, then the product $\varphi\psi$ corresponds to the ideal $\mathfrak{a}\mathfrak{b}$.

\NFolio{2}{550}Since all the numbers in $\mathfrak{a}\mathfrak{b}$ are of the form $\sum\alpha\beta$, it is clear to begin with that they are all divisible by $\varphi\psi$.

But if, by \Go{\Here-s-2-143}{\S~143}, 4, we represent the functional $\varphi$ as the greatest common divisor of two numbers $\alpha_1, \alpha_2$, then these numbers, being divisible by $\varphi$, belong to the ideal $\mathfrak{a}$, and, since a unit factor in $\varphi$ does not matter, we can write
\[\varphi = \alpha_1 x_1 + \alpha_2 x_2,\]
where $x_1, x_2$ are variables. Likewise, if $\beta_1, \beta_2$ are two numbers from $\mathfrak{b}$ and $y_1, y_2$ are variables, we can write
\[\psi = \beta_1 y_1 + \beta_2 y_2,\]
and from this we get
\[\varphi\psi = \alpha_1 \beta_1 x_1 y_1 + \alpha_1 \beta_2 x_1 y_2 + \alpha_2 \beta_1 x_2 y_1 + \alpha_2 \beta_2 x_2 y_2.\]

Thus, by \Go{\Here-s-2-143}{\S~143}, 2, $\varphi\psi$ is the greatest common divisor of the four numbers $\alpha_1\beta_1,\Br  \alpha_1\beta_2,\Br  \alpha_2\beta_1,\Br  \alpha_2\beta_2$, which belong to the ideal $\mathfrak{a}\mathfrak{b}$, and consequently $\varphi\psi$ is the \emph{greatest common divisor} of all the numbers of the ideal $\mathfrak{a}\mathfrak{b}$.

This establishes the correspondence between functionals and ideals in accordance with requirements 1 through 5.

In this correspondence \Example{126}\emph{prime ideals} correspond to \emph{prime functionals}, and the decomposition of ideals into prime factors, and more generally the laws of divisibility for ideals, agree completely with the corresponding theorems in the theory of functionals.

With this complete agreement, no difficulty can arise if we gather the whole system of functionals associated with one another under a single notion and use the name \emph{ideal} for it.

The system of all functionals associated with an integer is then a \emph{principal ideal}.

If a number or a functional is divisible by the functionals of an ideal, we call it \emph{divisible by the ideal}, and if a functional $\varphi$ is decomposed into factors to which the ideals $\mathfrak{a}, \mathfrak{b}, \ldots$ correspond, we also write, leaving the unit factors out of the notation,
\Weq{}{1}{\varphi = \mathfrak{a}\mathfrak{b} \ldots.}

A basis of the functional is also a basis of the ideal, and the absolute norm of the functional that represents it agrees
\NFolio{2}{551}with the number that Dedekind calls the \emph{norm of the ideal}. We will call it that here too, and accordingly, if the functional $\varphi$ belongs to the ideal $\mathfrak{a}$, we put
\Weq{}{2}{N_a(\varphi) = N(\mathfrak{a}).}

The norm of an ideal is therefore always a natural number.

If $\mathfrak{p}$ is a prime ideal and $p$ is the natural prime divisible by $\mathfrak{p}$, then
\Weq{e-2-151-3}{3}{N(\mathfrak{p}) = p^f,}
and $f$ is called the \emph{degree} of the prime ideal $\mathfrak{p}$.

With these conventions, in congruences (\Go{\Here-s-2-149}{\S~149}, 150) we can use the corresponding ideals as moduli in place of the functionals.

Finally, let us add a word about Kummer's creation of ideal numbers\footnote{Cf. Dirichlet-Dedekind, Zahlentheorie, \S~176.}.

If $\alpha, \beta$ are any two numbers from $\mathfrak{o}$ with greatest common divisor $\chi$, and if $\beta = \chi\varphi$, then the congruence
\Weq{e-2-151-4}{4}{\alpha\omega \equiv 0 \pmod{\beta}}
will be satisfied only by numbers $\omega$ from $\mathfrak{o}$ that are divisible by $\varphi$. In general, however, the functional $\varphi$ will not be associated with any number. Now instead of using functionals, we can create a new system of notions by taking all the numbers of $\mathfrak{o}$ in pairs $(\alpha, \beta)$ and calling these pairs ``\emph{ideal numbers}'' in $\mathfrak{o}$, in exactly the same way as fractions were formed by pairing rational integers, or complex numbers by pairing real numbers.

We then call the number $\omega$ divisible by the ideal number $(\alpha, \beta)$ if it satisfies congruence \Go{\Here-e-2-151-4}{(4)}\Sic{2x325}. This is the standpoint of Kummer's theory. But for this definition of divisibility to bear fruit, we still have to specify under what conditions two ideal numbers with different elements, $(\alpha, \beta), (\alpha', \beta')$, are to be taken as equal, how the actual numbers in $\mathfrak{o}$ fit among the ideal numbers, and finally what we mean by the product of two ideal numbers, so that a number divisible by an ideal number
\NFolio{2}{552}can be written as a product of ideal numbers. All these questions are answered through the theory of functionals (or the theory of ideals), by assigning the functional $\varphi$ to the ideal number $(\alpha, \beta)$, and could hardly be settled more simply. Introducing the system of ideal numbers then offers no substantial advantages, and we can just as well take the functionals themselves, or the ideals, as elements of the manifold we are introducing.

\WSec{2}{152}{Equivalence.}{Equivalence.}
We now call two functionals that differ only by a unit factor \emph{associated}, even when they are fractional, and make the following definition:

1. \emph{Two integral or fractional functionals $\varphi, \psi$ in the field $\Omega$ are called equivalent if their quotient $\varphi : \psi$ is associated with a number.}

Thus the two functionals $\varphi$ and $\psi$ are called equivalent if there are a unit $\varepsilon$ and a number $\alpha$ in $\Omega$ such that
\Weq{e-2-152-1}{1}{\frac{\varphi}{\psi} = \alpha\varepsilon.}
If $\varphi$ is equivalent to $\psi$ and to $\psi_1$, then by \Go{\Here-e-2-152-1}{(1)}
\[\frac{\varphi}{\psi} = \alpha\varepsilon, \qquad \frac{\varphi}{\psi_1} = \alpha_1\varepsilon_1,\]
and consequently
\[\frac{\psi}{\psi_1} = \frac{\alpha_1}{\alpha} \frac{\varepsilon_1}{\varepsilon};\]
and since $\alpha_1 : \alpha$ is a number and $\varepsilon_1 : \varepsilon$ is a unit, we have the first theorem:

2. \emph{Two functionals equivalent to a third are also equivalent to one another.}

If we accordingly divide all the functionals of the field $\Omega$ into \emph{classes}, putting two functionals in the same class or in different classes according as they are equivalent or not, we find that any two of these classes with a single
\NFolio{2}{553}element in common must be completely identical, so the division into classes is entirely unambiguous. Each class is completely determined by any functional it contains, a \emph{representative}.

3. \emph{Two functionals associated with one another are also equivalent and therefore occur in the same class.}

For if $\varphi$ and $\psi$ are associated, their quotient $\varphi:\psi$ is a unit, so $\varphi$ and $\psi$ are also equivalent.

But a class contains not only the individual functionals $\varphi$, but all the \emph{ideals} determined by these functionals. So when we need a more precise name for these classes, we call them \emph{functional classes} or, more often, in keeping with common usage, \Example{70}\emph{ideal classes}.

4. \emph{All the integral and fractional numbers of the field $\Omega$, together with all the units and the products of numbers by units, make up a class of their own, called the principal class.}

As a representative of the principal class we can take, for example, the number 1. As an ideal class, the principal class contains the ideal $\mathfrak{o}$, so from now on we shall denote it by the letter $O$.

5. \emph{Every ideal class contains integral functionals.}

For by definition, if $\varphi$ is any functional and $\alpha$ is a number, then $\varphi$ is equivalent to $\alpha\varphi$. But by \Go{\Here-s-2-137}{\S~137}, 5, we can choose the number $\alpha$, even a rational one, so that $\alpha\varphi$ is an integral functional.

6. \emph{Given any integral functional $\omega$, we can choose from every ideal class $C$ a representative $\varphi$ that is not only an integral functional itself but also relatively prime to $\omega$.}

To prove this theorem, we first take, by 5, any integral representative $\varphi$ of the class $C$ and an integer $\alpha$ divisible by $\varphi$. Then
\Weq{}{2}{\varphi\chi = \alpha,}
\NFolio{2}{554}and $\chi$ is an integral functional. We now choose (by \Go{\Here-s-2-143}{\S~143}, 3) a number $\beta$ divisible by $\chi$ so that $\beta:\chi$ is relatively prime to $\omega$, and put
\Weq{}{3}{\psi\chi = \beta.}

Since $\varphi:\psi$ is now a number, $\psi$ is equivalent to $\varphi$, and $\psi$ is a representative of the class $C$ coprime to $\omega$\footnote{Let us point out in passing an analogy for the equivalence of ideals. The whole theory of algebraic numbers can be carried over, with the necessary modifications, to the theory of algebraic functions, which in turn finds its geometric expression in the theory of algebraic curves. Ideals then correspond to systems of points on a fixed base curve, and principal ideals to complete systems of points of intersection of the base curve with another algebraic curve. When two systems of points together make up a complete system of points of intersection, as the formula $\varphi\chi = \alpha$ above would express, each of the two systems of points $\varphi$, $\chi$ is called the \emph{residual} of the other. In geometry, two systems of points that have the same residual, as $\varphi$, $\psi$ do, are called coresidual. This notion thus corresponds to equivalence. (Cf. Brill and Noether, Mathem. Annalen, vol. 7. Salmon, ``higher plane Curves'', translated into German by Fiedler.)}.

\WSec{2}{153}{The class number of the field $\Omega$.}{The class number of the field Ω.}
We now come to the proof of the important theorem:

1. \emph{The number of ideal classes of a field $\Omega$ is finite.}

This theorem is equivalent to the following:

2. \emph{In every class there are integral functionals whose absolute norm does not exceed a certain finite number that depends only on the nature of the field $\Omega$.}

For since every integral functional is a factor of its absolute norm, and every integer has only finitely many nonassociated factors, there are, apart from associates, only finitely many integral functionals with a given number as their absolute norm. If we can now prove that every class contains an integral functional whose absolute norm lies below a finite number
\NFolio{2}{555}, the finiteness of the number of classes is proved.

Let $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ again denote a minimal basis of $\Omega$. We get all the integers of the field from
\Weq{e-2-153-1}{1}{\omega = \omega_1 x_1 + \omega_2 x_2 + \cdots + \omega_n x_n}
by giving $x_1, x_2, \ldots, x_n$ rational integer values. If we take a positive integer $k$ and require that none of the numbers $x_i$ lie outside the interval $\pm k$, then the \emph{absolute value} of $\omega$ will not exceed the bound
\[(|\omega_1| + |\omega_2| + \cdots + |\omega_n|) k = rk,\]
where $|\omega_1|, |\omega_2|, \ldots$ are the absolute values (Introduction, Vol. I, \Go{\Here-f-1-18}{p. 18}) of the (real or complex) quantities $\omega_i$, and $r$ is the sum $|\omega_1| + |\omega_2| + \cdots$. If we form expression \Go{\Here-e-2-153-1}{(1)} for the $n$ conjugate fields and take the product, we get, on letting $R$ denote a positive real number greater than the product of the $n$ values of $r$,
\Weq{e-2-153-2}{2}{N_a(\omega) < R k^n.}

This number $R$ depends only on the nature of the field $\Omega$, not on $k$.

Now let $\mu$ be any integral functional in $\Omega$, and $N_a(\mu)$ its absolute norm. If we choose the integer $k$ so that
\Weq{e-2-153-3}{3}{k^n \leqq N_a(\mu) < (k+1)^n,}
and if in \Go{\Here-e-2-153-1}{(1)} we give the numbers $x_i$ the values $0, 1, 2, \ldots, k$, then the number of distinct values given by \Go{\Here-e-2-153-1}{(1)} is $(k+1)^n$, which is greater than $N_a(\mu)$. But by \Go{\Here-s-2-148}{\S~148}, 3, the number of incongruent numbers modulo $\mu$ is equal to $N_a(\mu)$, so among the numbers $\omega$ found in this way there must be at least two distinct numbers that are congruent modulo $\mu$. Thus if $\omega' \equiv \omega'' \pmod{\mu}$, the difference
\Weq{}{4}{\alpha = \omega' - \omega'' = (x_1' - x_1'') \omega_1 + \cdots + (x_n' - x_n'') \omega_n}
is divisible by $\mu$, and at the same time the integers
\[x_1' - x_1'' = a_1, \ldots, x_n' - x_n'' = a_n\]
\NFolio{2}{556}are no greater in absolute value than $k$. So there is a nonzero number divisible by $\mu$,
\Weq{}{5}{\alpha = a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n,}
in which the integer coefficients $a_1, a_2 \ldots a_n$ do not go beyond the bounds $\pm k$, and consequently, by \Go{\Here-e-2-153-2}{(2)} and \Go{\Here-e-2-153-3}{(3)},
\Weq{e-2-153-6}{6}{N_a(\alpha) \leqq R k^n \leqq R N_a(\mu).\Sic{2x326}}

Since $\alpha$ is divisible by $\mu$, we put
\Weq{e-2-153-7}{7}{\alpha = \mu\varphi,\ N_a(\alpha) = N_a(\mu) N_a(\varphi),}
and from \Go{\Here-e-2-153-6}{(6)} we get
\Weq{e-2-153-8}{8}{N_a(\varphi) \leqq R.}

Now if $\psi$ is a representative of any given class $C$, we choose $\mu$ so that
\[\beta = \mu\psi\]
is a number; then if by \Go{\Here-e-2-153-7}{(7)}
\[\alpha = \mu\varphi,\]
we have
\[\frac{\varphi}{\psi} = \frac{\alpha}{\beta},\]
so $\varphi$ and $\psi$ are equivalent. Thus $\varphi$ is also a representative of the class $C$, and it satisfies condition \Go{\Here-e-2-153-8}{(8)}. So, as we wished to prove, every class contains a functional whose absolute norm is less than $R$.

The number of ideal classes, which we shall denote by $h$, is thus a natural number peculiar to the field $\Omega$, called the \Example{17}\emph{class number}.

In the simplest case, when the class number is 1, every functional is associated with a number; that is, every functional (integral or fractional) can be turned into a unit by taking out a factor that is a number. In this case every integer of the field $\Omega$ can be decomposed into \emph{prime numbers as factors}, and these fields have a theory that agrees in essence with rational number theory. There is no need to introduce functionals and ideals for such fields.

Besides the field of rational numbers, these include, among others, the field of Gaussian imaginary numbers and the field of numbers formed from cube roots of unity (Vol. I, \Go{\Here-s-1-173}{\S~173}, 174).

\NextFolio{2}{557}\WSec{2}{154}{The group of the ideal classes.}{The group of the ideal classes.}
Ideal classes can be composed on the basis of the following theorem:

1. \emph{If $\varphi$, $\psi$, $\varphi_1$, $\psi_1$ are functionals and $\varphi$ is equivalent to $\varphi_1$ and $\psi$ to $\psi_1$, then $\varphi\psi$ is equivalent to $\varphi_1 \psi_1$ as well.}

This follows directly from the definition. For if $\varphi:\varphi_1$ and $\psi:\psi_1$ are associated with numbers, then $\varphi\psi:\varphi_1\psi_1$ is also associated with a number.

The converse theorem follows just as directly:

2. \emph{If $\varphi$ is equivalent to $\varphi_1$ and $\varphi\psi$ is equivalent to $\varphi_1\psi_1$, then $\psi$ is equivalent to $\psi_1$ as well.}

Thus if we consider two ideal classes $A$, $B$, which may also be identical, and form the product $\varphi\psi$ of any functional $\varphi$ from $A$ and any functional $\psi$ from $B$, then the class $C$ that contains the product $\varphi\psi$ is independent of the choice of $\varphi$ and $\psi$ and is completely determined by the two classes $A$, $B$. We call $C$ the class \emph{composed from $A$ and $B$} and write symbolically
\Weq{}{1}{C = AB = BA.}

The class $C$ contains all products of an element of $A$ with an element of $B$, but it may also contain other functionals.

Since this composition comes from actual multiplication, the laws of multiplication hold for it as well, namely the commutative and associative laws.

Furthermore, theorem 2 shows that if $AB = AB_1$, then $B = B_1$ as well. Hence under this composition the ideal classes form a \emph{finite Abelian group of order $h$}, to which we can apply all the theorems we learned about such groups in the second chapter of this volume.

The identity of this group is the principal class $O$ already defined in \Go{\Here-s-2-152}{\S~152}, which, as we have seen, has the representative
\NFolio{2}{558}1. To define inverse classes, we take a representative $\varphi$ of a class $A$ and a number $\alpha$ divisible by $\varphi$. If $\alpha = \varphi\chi$, then $\chi$ is a representative of the class $A^{-1}$, and $AA^{-1} = O$.

If $A$ is any class and $h$ is the class number, we always have
\[A^h = O,\]
and if $k$ is the smallest positive number that satisfies the condition
\[A^k = O,\]
then $k$ is a divisor of $h$. From this we get the theorem:

3. \emph{Every functional $\varphi$ in $\Omega$ belongs to a definite exponent $k$, which is a divisor of the class number $h$, so that $\varphi^k$ is associated with a number in $\Omega$.}

\UnitStart{c-2-18}{2}{Chapter 18. Discriminants.}{Volume II, Chapter 18}
\NextFolio{2}{559}\ChapterHead{Eighteenth Chapter.}{Discriminants.}
\WSec{2}{155}{Minimum of a quadratic form.}{Minimum of a quadratic form.}
Minkowski proved the finiteness of the number of classes by an entirely new path\footnote{Ueber die positiven quadratischen Formen etc. Crelle, vol. 107, 1891. In still greater detail in Minkowski's book ``Geometrie der Zahlen'', Leipzig 1896.}. He starts from some distinctive considerations that admit many applications, and so arrives at the proof, long sought in vain, of a theorem about the field discriminant. We will briefly give the main points of these investigations here.

Minkowski starts by considering a quadratic form in $n$ variables
\Weq{e-2-155-1}{1}{f(x_1, x_2, \ldots, x_n) = \sum\limits^{i,k} a_{i,k}\, x_i x_k,}
with real coefficients $a_{i,k}$, which is assumed to admit a decomposition into $n$ and no fewer positive squares of linear functions (a positive form, Vol. I, \Go{\Here-s-1-81}{\S~81} to 83).

Let one such representation be
\Weq{e-2-155-2}{2}{f(x_1, x_2, \ldots, x_n) = \xi_1^2 + \xi_2^2 + \cdots + \xi_n^2,}
where
\Weq{e-2-155-3}{3}{\xi_i = \alpha_{1,i} x_1 + \alpha_{2,i} x_2 + \cdots + \alpha_{n,i} x_n}
is a system of linear functions of the $x_i$ with nonvanishing determinant. If we put
\Weq{e-2-155-4}{4}{A = \sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n},}
\NFolio{2}{560}then the determinant $D$ of the quadratic form \Go{\Here-e-2-155-1}{(1)} (Vol. I, \Go{\Here-s-1-59}{\S~59}) is
\Weq{e-2-155-5}{5}{D = \sum \pm a_{1,1}a_{2,2}\ldots a_{n,n} = A^2.}

The $\alpha_{i,k}$ are then real numbers as well, and they can be chosen in infinitely many ways. We take any one transformation \Go{\Here-e-2-155-2}{(2)}, \Go{\Here-e-2-155-3}{(3)}, and keep it fixed from now on.

Suppose that solving the system of equations \Go{\Here-e-2-155-3}{(3)} for the $x$ gives
\Weq{e-2-155-6}{6}{x_i = \beta_{1,i}\xi_1 + \cdots + \beta_{n,i}\xi_n.}

We now allow the variables $x_i$ to take only rational integer values. It is then clear that the function $f$ can vanish only if all the $x_i$ vanish, and that, if we exclude this case, its value cannot fall below a certain finite bound $M$, which we call the \emph{minimum of the form} $f$. For if the value of $f$ falls below a value $\alpha^2$, then by \Go{\Here-e-2-155-2}{(2)} all the $\xi_i$ must fall below $\alpha$ in absolute value, and by \Go{\Here-e-2-155-6}{(6)}, for sufficiently small $\alpha$, all the $x_i$ would be forced below 1 and, being integers, would all have to be zero.

What matters above all is not so much to determine the minimum exactly as to find as small an upper bound as possible beyond which it cannot go.

We now follow Minkowski in borrowing a way of speaking from the geometry of a space of $n$ dimensions, which leads to the desired result with extraordinary simplicity. In the cases $n=2$, $n=3$, the expressions we use can all be pictured directly and are of the very simplest kind. We recommend that the reader work through the steps that follow in these two special cases until they can see them clearly. For larger values of $n$, of course, direct visualization is lost. We must then take these expressions as shorthand for certain analytic relations, though the analogy with ordinary space still makes them easier to grasp. There is not the slightest difficulty in replacing all these expressions with purely analytic formulas, but both brevity of expression and ease of understanding would suffer greatly.

So we now call the variables $\xi_1, \ldots, \xi_n$ the coordinates
\NFolio{2}{561}of a point $\xi$ in a space of $n$ dimensions $R_\xi$, and call the expression
\Weq{e-2-155-7}{7}{\varrho = \sqrt{(\xi_1' - \xi_1'')^2 + (\xi_2' - \xi_2'')^2 + \cdots + (\xi_n' - \xi_n'')^2},}
the \emph{distance} between the two points $\xi'$, $\xi''$.

If in \Go{\Here-e-2-155-3}{(3)} we let the variables $x_i$ run through all integer values, the corresponding values of the $\xi_i$ give us a system of points in the space $R_\xi$. The point corresponding to the values $x_i = 0$ is the origin of coordinates, or the \emph{zero point}. The set of all these points is unchanged if we replace $x_i$ by $x_i + x_i^{(0)}$, where $x_1^{(0)},\Br  x_2^{(0)},\Br  \ldots,\Br  x_n^{(0)}$ denotes a fixed system of integers. We can also express this fact by saying that the system of points given by the $\xi_i$ coincides with itself under a translation that carries the zero point to the position of any given other point of the system. Or again: the points of the system are arranged about any one of its points in the same way as about any other.

We will call this system a \Example{130}\emph{point lattice} and its individual points \emph{lattice points}.

By \Go{\Here-e-2-155-2}{(2)} and \Go{\Here-e-2-155-7}{(7)}, the value of $f$ is the square of the distance from the point $\xi$ to the zero point, so $\sqrt{M}$ is the \emph{least distance between two lattice points} anywhere in the system.

Besides distances in the space $R_\xi$\Sic{2x327}, we also have to consider volumes, that is, the values of the $n$-fold integral
\Weq{e-2-155-8}{8}{V_\xi = \int\!\!\int \ldots \int d\xi_1\, d\xi_2 \ldots d\xi_n,}
in which the variables $\xi_1, \xi_2, \ldots, \xi_n$ fill some bounded region $G_\xi$, specified, for example, by one or more inequalities. Thus the region bounded by the condition
\Weq{}{9}{\xi_1^2 + \xi_2^2 + \cdots + \xi_n^2 \leqq 1 \text{ or also } \sum(\xi_i - \xi_i^0)^2 \leqq 1,}
for arbitrary values $\xi_i^0$, is an \emph{$n$-dimensional ball} of radius 1, whose volume we shall denote by $K_n$. From any region $G_\xi$ we can derive a \emph{similar region} $G_\xi^{(t)}$ by enlarging all the coordinates in the ratio $t^{\frac{1}{n}} : 1$. If $V^{(t)}$ is the volume of the new region, then by \Go{\Here-e-2-155-8}{(8)}
\Weq{e-2-155-10}{10}{V^{(t)} = t\,V.}

\NFolio{2}{562}If, besides the space $R_\xi$, we consider a second space $R_x$ in which the variables $x$ determined by \Go{\Here-e-2-155-3}{(3)} or \Go{\Here-e-2-155-6}{(6)} are the coordinates, then each point of one space corresponds to one and only one point of the other. To a bounded region $G_\xi$ there corresponds a bounded region $G_x$.

To find the relation between the volumes $V_\xi$ and $V_x$, we must treat integral \Go{\Here-e-2-155-8}{(8)} by the rules for transforming multiple integrals, for which the general formula is
\Weq{}{11}{\int\!\int\!\ldots\!\int d\xi_1\, d\xi_2 \ldots d\xi_n
= \int\!\int\!\cdots\!\int
\sqrt{\left(\sum\pm\frac{d\xi_1}{dx_1}\frac{d\xi_2}{dx_2}\cdots\frac{d\xi_n}{dx_n}\right)^{2}}\,
dx_1\, dx_2 \cdots dx_n\footnotemark{}.}
\footnotetext{The general formulation of this transformation is due to Jacobi (De determinantibus functionalibus; Crelle, vol. 22, 1841\Sic{2x329}, gesammelte Werke, vol. 3). The derivation can be found in most of the more comprehensive textbooks on integral calculus, for example Serret-Harnack, vol. 2; Lipschitz, Lehrbuch der Analysis, vol. 2; also Baltzer, Determinanten.}

If we substitute the value \Go{\Here-e-2-155-4}{(4)} or \Go{\Here-e-2-155-5}{(5)} for the functional determinant, we get
\Weq{}{12}{V_\xi = \sqrt{D}\ V_x,}
where the integral
\Weq{}{13}{V_x = \int\!\int\!\cdots\!\int d x_1\, d x_2 \cdots d x_n}
now ranges over the region $G_x$.

We can regard the integral $V_x$ as the limit of a sum of elements $\Delta x_1 \Delta x_2 \ldots \Delta x_n$, and if we give every increment $\Delta x_i$ the size $1 : t^{\frac1n}$, each of these elements will have the value $1 : t$. If $Z_t$ denotes the number of these elements, then $V_x$ is the limit that the ratio $Z_t : t$ approaches as $t$ grows without bound, so
\Weq{e-2-155-14}{14}{V_x = \Lim\limits_{t\,=\,\infty} \frac{Z_t}{t}.}

Now the number of elements $Z_t$ is equal to the number of points in the interior of $G_x$ whose coordinates are of the form
\[x_1 = h_1 t^{-\frac1n},\ x_2 = h_2 t^{-\frac1n},\ \ldots,\ x_n = h_n t^{-\frac1n},\]
with integers $h_1, h_2, \ldots, h_n$, or, equivalently, to the number
\NFolio{2}{563}of points with integer coordinates in a region $G_x^{(t)}$ enlarged in the ratio $t^{\frac1n} : 1$; and this number is equal to the number of lattice points in the region $G_\xi^{(t)}$. We therefore have the following theorem:

\emph{Let $G_\xi$ be any bounded region in the space $R_\xi$, and $G_\xi^{(t)}$ the region derived from $G_\xi$ by enlarging it in the linear ratio $t^{\frac1n} : 1$. If $Z_t$ is the number of lattice points in the interior of $G_\xi^{(t)}$, then the volume of $G_\xi$ is}
\Weq{e-2-155-15}{15}{V_\xi = \sqrt{D}\ \Lim\limits_{t\,=\,\infty} \frac{Z_t}{t}.}

We now place an $n$-dimensional ball of radius $\frac12\sqrt{M}$ with its center at each lattice point. Since $\sqrt{M}$ is the least distance between any two lattice points, no two of these balls can have a region in common; at most they can touch at a point, and none contains a lattice point other than its center. By \Go{\Here-e-2-155-10}{(10)}, one such ball has volume
\[K_n \left(\frac{\sqrt{M}}{2}\right)^{n},\]
and the total volume of all the balls whose centers lie in the interior of $G_\xi^{(t)}$ is
\[V_1^{(t)} = Z_t\, K_n \left(\frac{\sqrt{M}}{2}\right)^{n}.\]

But this volume $V_1^{(t)}$ is obviously less than $V^{(t)}$, since the region it occupies fills only part of $G^{(t)}$, at least if we leave out the balls that project partly beyond the region $G^{(t)}$. The total volume of those balls, divided by $t$, tends to zero as $t$ grows without bound. Consequently $V$ is also greater than the limit of $V_1^{(t)} : t$, that is,
\[V > \Lim \frac{Z_t\, K_n}{t} \left(\frac{\sqrt{M}}{2}\right)^{n},\]
and from this, by \Go{\Here-e-2-155-15}{(15)},
\Weq{e-2-155-16}{16}{\sqrt{D} > K_n \left(\frac{\sqrt{M}}{2}\right)^{n}.}

Since it is now easy to determine the volume $K_n$, this solves the problem and gives us an upper bound for $M$.

\NFolio{2}{564}We will not substitute the exact value of $K_n$ here, but a smaller value that is simpler to express, so that inequality \Go{\Here-e-2-155-16}{(16)}\Sic{2x330} holds all the more readily.

By definition,
\Weq{e-2-155-17}{17}{K_n = \int\!\int\!\cdots\!\int d\xi_1\, d\xi_2 \ldots d\xi_n,}
taken over the region
\Weq{e-2-155-18}{18}{\xi_1^2 + \xi_2^2 + \cdots + \xi_n^2 \leqq 1.}

Condition \Go{\Here-e-2-155-18}{(18)} is certainly satisfied if we restrict the $\xi_i$ to the intervals
\Weq{}{19}{-\frac{1}{\sqrt{n}} < \xi_i < \frac{1}{\sqrt{n}},}
which geometrically means that we replace the ball by the inscribed cube. Thus
\[K_n > \int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
\int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
\cdots
\int\limits_{-\frac{1}{\sqrt n}}^{\frac{1}{\sqrt n}}
d\xi_1\, d\xi_2 \cdots d\xi_n,\]
and on evaluating this integral,
\Weq{e-2-155-20}{20}{K_n > \left(\frac{2}{\sqrt{n}}\right)^{n}.}

The lower bound\Sic{2x331} thus found is never attained by $K_n$, apart from the case $n = 1$.

Comparing \Go{\Here-e-2-155-20}{(20)} with \Go{\Here-e-2-155-16}{(16)} gives a very simple expression for the upper bound on $M$, namely
\Weq{}{21}{M < n \sqrt[n]{D};}
and $M$ really is less than, and not equal to, the value $n \sqrt[n]{D}$, apart from the case $n = 1$.

This comes out clearly if we look for a slightly tighter bound on $M$.

Condition \Go{\Here-e-2-155-18}{(18)} is certainly satisfied if we put
\Weq{}{22}{-\alpha < \xi_n < \alpha,\qquad \xi_1^2 + \xi_2^2 + \cdots + \xi_{n-1}^2 < 1 - \alpha^2,}
where $\alpha$ can be any positive proper fraction. (Geometrically, this means replacing the ball by an inscribed cylinder of height $2\alpha$.) Thus
\[\begin{gathered}
K_n > 2\alpha \int\!\int\!\cdots\!\int d\xi_1\, d\xi_2 \ldots d\xi_{n-1}\\
\xi_1^2 + \xi_2^2 + \cdots + \xi_{n-1}^2 < 1 - \alpha^2.
\end{gathered}\]

\NFolio{2}{565}If we replace $\xi_i$ by $\sqrt{1-\alpha^2}\,\xi_i$ in the $(n-1)$-fold integral, we find the value $\sqrt{(1-\alpha^2)}^{\,n-1} K_{n-1}$ for it, and so we have the inequality
\[K_n > 2\alpha \sqrt{(1-\alpha^2)}^{\,n-1} K_{n-1}.\]

Now let us choose $\alpha$ so that $2\alpha \sqrt{(1-\alpha^2)}^{\,n-1}$ is as large as possible. Setting the differential quotient equal to zero in the usual way gives
\[\alpha = \frac{1}{\sqrt{n}}.\]

From this we get
\[K_n > 2\, \frac{\sqrt{(n-1)}^{\,n-1}}{\sqrt{n}^{\,n}}\, K_{n-1}\]
and
\[\left(\frac{\sqrt{n}}{2}\right)^{n} K_n > \left(\frac{\sqrt{n-1}}{2}\right)^{n-1} K_{n-1}.\]

So if we put
\[K_n = \left(\frac{2}{\sqrt{\Theta_n\, n}}\right)^{n},\]
then
\Weq{e-2-155-23}{23}{\Theta_n^n < \Theta_{n-1}^{n-1},}
and thus $\Theta_n^n$ is a number that decreases as $n$ increases. At the same time, \Go{\Here-e-2-155-16}{(16)} gives
\Weq{e-2-155-24}{24}{M < \Theta_n\, n\, \sqrt[n]{D}.}

For $n = 2$, $K_n$ is the area of the circle of radius 1, that is, the Ludolphian number $\pi$, and from this we get
\[\Theta_2 = \frac{2}{\pi} < 0{.}637,\qquad \Theta_2^2 < 0{.}406.
\Sic{2x333}\]
So by \Go{\Here-e-2-155-23}{(23)} and \Go{\Here-e-2-155-24}{(24)}\Sic{2x332} we have the following bound, valid for all values of $n$ greater than 1:
\Weq{e-2-155-25}{25}{M < n \sqrt[n]{0{.}406\, D}\footnotemark{}.}
\footnotetext{For particular applications it is useful to know the bound as accurately as possible. For this we can calculate the integral $K_n$ exactly from its definition \Go{\Here-e-2-155-17}{(17)}, \Go{\Here-e-2-155-18}{(18)}, which is easily done by various methods of integral calculus, for example by using Dirichlet's discontinuous factor:
\[K_n = \frac{\Gamma\left(\frac12\right)^{n}}{\Gamma\left(1+\frac{n}{2}\right)},\]
where $\Gamma(x)$ denotes the gamma function, for which the equations
\[\Gamma(x) = (x-1)\,\Gamma(x-1), \quad \Gamma\left(\frac{1}{2}\right) = \sqrt{\pi}\]
hold, so that $K_n$ is expressed in terms of rational numbers and $\sqrt{\pi}$.

(Cf., for example, Vorlesungen über die Theorie der bestimmten Integrale after Lejeune-Dirichlet, edited by G. F. Meyer, \S~175. Leipzig 1871).

From this we get
\[\Theta_n = \frac{4}{n\pi}\,\Gamma\left(1 + \frac{n}{2}\right)^{\frac{2}{n}},\]
which, by the approximation formulas for the $\Gamma$ function, is close, for large values of $n$, to
\[\frac{2}{\pi e} = 0{.}234\ldots.\]
(Minkowski, Crelle, vol.~107, p.~292).}

\NextFolio{2}{566}\WSec{2}{156}{Application to algebraic fields.}{Application to algebraic fields.}
From the minimum of a positive quadratic form we can deduce a minimum for linear forms by taking a positive quadratic form as a sum of squares of linear forms. This is the basis of the following applications to the theory of algebraic fields, which we preface with a lemma:

1. \emph{If $a_1, a_2, \ldots, a_n$ are positive real numbers, then}
\Weq{e-2-156-1}{1}{a_1 + a_2 + \cdots + a_n \geqq n \sqrt[n]{a_1 a_2 \ldots a_n}.}

This theorem is obviously true for $n=2$, since $a_1 + a_2 - 2\sqrt{a_1 a_2} = (\sqrt{a_1} - \sqrt{a_2})^2$ and so is never negative. We therefore apply complete induction, taking formula \Go{\Here-e-2-156-1}{(1)} for $n-1$ terms as already proved. If we then assume that $a_n$ is no smaller than any of the other $a$, we have
\[a_n \geqq \sqrt[n-1]{a_1 a_2 \ldots a_{n-1}} = b\]
and
\[a_1 + a_2 + \cdots + a_{n-1} \geqq (n-1)\,b.\]
So
\[a_1 + a_2 + \cdots + a_n \geqq a_n + (n-1)\,b,\]
and hence
\[\frac{a_1 + a_2 + \cdots + a_n}{n} \geqq b + \frac{a_n - b}{n};\]
\NFolio{2}{567}and by the binomial theorem, since $a_n - b$ is not negative,
\[\left(\frac{a_1 + a_2 + \cdots + a_n}{n}\right)^n \geqq b^n + b^{n-1}(a_n - b) = a_n b^{n-1}.\]
But this is precisely the inequality \Go{\Here-e-2-156-1}{(1)} we had to prove.

Now let $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ be a minimal basis of an algebraic field $\Omega$. Further, let $\varphi$ be any integral functional.

We take a basis of $\varphi$ (\Go{\Here-s-2-146}{\S~146}):
\Weq{}{2}{(\beta_1, \beta_2, \ldots, \beta_n) = \begin{pmatrix} b_{1,1} & \ldots & b_{1,n} \\ \cdot & \cdots & \cdot \\ b_{n,1} & \ldots & b_{n,n} \end{pmatrix} (\omega_1, \omega_2, \ldots, \omega_n),}
so that
\Weq{}{3}{N_a(\varphi) = \pm \sum \pm b_{1,1} \ldots b_{n,n}.}
From the linear form associated with $\varphi$,
\Weq{e-2-156-4}{4}{\eta = \beta_1 x_1 + \beta_2 x_2 + \cdots + \beta_n x_n,}
we get all the integers of the field $\Omega$ divisible by $\varphi$ by substituting all possible combinations of integers for $x_1, x_2, \ldots, x_n$.

From \Go{\Here-e-2-156-4}{(4)} we get $n$ distinct forms $\eta_1, \eta_2, \ldots, \eta_n$ when we pass to the $n$ conjugate fields, $\Omega_1,\Br  \Omega_2,\Br  \ldots,\Br  \Omega_n$. By \Go{\Here-s-2-147}{\S~147}, the square of the determinant of this system of $n$ forms is equal to the discriminant
\Weq{e-2-156-5}{5}{\Delta(\beta_1, \beta_2, \ldots, \beta_n) = N_a(\varphi)^2 \Delta,\Sic{2x334}}
where $\Delta$ denotes the fundamental number of the field.

Some of the conjugate fields $\Omega_1, \Omega_2 \ldots$ may be real, and the rest may be imaginary in conjugate pairs. As we have done several times before, we denote the \emph{absolute value} of a real or complex quantity by $|\omega|$, and, taking $x_1, x_2, \ldots, x_n$ as real variables, we consider the quadratic form
\Weq{}{6}{f(x_1, x_2, \ldots, x_n) = |\eta_1|^2 + |\eta_2|^2 + \cdots + |\eta_n|^2 = S\,|\eta|^2.}

If $\Omega$ is real, then
\Weq{e-2-156-7}{7}{|\eta|^2 = \eta^2,}
the square of a real linear form. But if $\Omega, \Omega'$ are two conjugate imaginary fields among the conjugate fields, then the corresponding linear forms $\eta, \eta'$ are also conjugate imaginary, and
\Weq{e-2-156-8}{8}{|\eta|^2 = |\eta'|^2 = \eta \eta'}
\NFolio{2}{568}is the sum of two squares of real linear forms. The product $\eta \eta'$ then occurs with the factor 2 in the function $f$. Thus $f$ is a positive form in all cases.

But by \Go{\Here-e-2-156-7}{(7)} and \Go{\Here-e-2-156-8}{(8)} we can also take $f$ as a quadratic form in the variables $\eta_1, \eta_2, \ldots, \eta_n$,
\Weq{}{9}{f = F(\eta_1, \eta_2, \ldots, \eta_n) = \sum\limits^{i,k} a_{i,k}\,\eta_i \eta_k.}
Here, if $\eta_i$ is real, $a_{i,i} = 1$, and if $\eta_i, \eta_k$ are a conjugate imaginary pair, $a_{i,k} = 1$. All the other coefficients are $= 0$. The determinant of $F$ is therefore $= \pm 1$, since in each row and each column there is only one nonzero entry, of value 1. By Vol. I, \Go{\Here-s-1-56}{\S~56}, the determinant of the form $f$ is the product of the determinant of $F$ and the square of the determinant of the linear forms $\eta$, so by \Go{\Here-e-2-156-5}{(5)} it is
\Weq{}{10}{= \pm [N_a(\varphi)]^2 \Delta,}
where the sign is chosen to make the value positive.

By \Go{\Here-e-2-155-24}{\S~155, (24)}, we can now substitute rational integers for the $x_i$ so that
\Weq{}{11}{f(x_1, x_2, \ldots, x_n) < \Theta_n\, n \sqrt[n]{\pm \Delta N_a(\varphi)^2},}
where $\Theta_n$, when $n$ is greater than 1, is a proper fraction and is always less than $\sqrt[n]{0{.}406}$\Sic{2x335}. Substituting these values of $x_i$ in \Go{\Here-e-2-156-4}{(4)} turns $\eta$ into an integer $\beta$ divisible by $\varphi$, and so we have the theorem:

2. \emph{If $\varphi$ is any integral functional in $\Omega$, then there is an integer $\beta$ in $\Omega$ divisible by $\varphi$ for which}
\Weq{e-2-156-12}{12}{S\,|\beta|^2 < \Theta_n\, n \sqrt[n]{\pm \Delta [N_a(\varphi)]^2},\Sic{2x336}}
\emph{where $\Delta$ is the fundamental number of the field and $\pm \Delta$ is positive.}

The product of the conjugate values $\eta$ is the norm of $\eta$, so by lemma 1 [taking \Go{\Here-e-2-156-7}{(7)} and \Go{\Here-e-2-156-8}{(8)} into account] we have
\Weq{}{13}{n \sqrt[n]{[N(\eta)]^2} \leqq S\,|\eta|^2,}
and thus \Go{\Here-e-2-156-12}{(12)} gives the inequality for the absolute values:
\Weq{e-2-156-14}{14}{N(\eta)^2 < \Theta_n^n\, [N_a(\varphi)]^2\, \Delta.}

Since $\eta$ is divisible by $\varphi$, we can now write
\[\varepsilon \eta = \varphi \psi, \quad \pm N(\eta) = N_a(\varphi)\, N_a(\psi),\]
\NFolio{2}{569}where $\psi$ is an integral functional and $\varepsilon$ is a unit, and from \Go{\Here-e-2-156-14}{(14)} we get
\Weq{e-2-156-15}{15}{N_a(\psi) < \sqrt{\pm 0{.}406\, \Delta}.\Sic{2x339}}

Since we can take any integral functional for $\varphi$, $\psi$ can be a representative of an ideal of any class, and so we have proved the important theorem:

3. \emph{In every ideal class we can find a representative whose norm is less than the square root of the absolute value of the fundamental number of the field.}

This gives a much sharper upper bound than the one used in \Go{\Here-s-2-153}{\S~153} for the norm of an ideal in a class to prove the finiteness of the class number.

But inequality \Go{\Here-e-2-156-15}{(15)} allows one more very remarkable conclusion. For since $N_a(\psi)$ is a positive integer, and hence at least 1, \Go{\Here-e-2-156-15}{(15)} shows that, apart from the case $n=1$, the absolute value of $\Delta$ must be greater than 1, \emph{so there is no field other than the field of rational numbers whose fundamental number is $\pm 1$.} This is the proof of this important theorem, long sought in vain and first given by Minkowski\footnote{In a letter to Hermite (Comptes rendus d. Pariser Akademie, January 26, 1891) and also in the book mentioned above, Minkowski finds a much tighter bound by considering the minimum not just of quadratic forms but also of other functions, such as $\eta_1^p + \eta_2^p + \cdots + \eta_n^p$, where $p$ is any positive number and need not even be an integer. For $p=1$, if $n-\nu$ is the number of conjugate imaginary pairs, we get
\[N_a(\psi) < \left(\frac{4}{\pi}\right)^{n-\nu} \frac{1\cdot 2\cdot 3\ldots n}{n^n}\, \sqrt{\pm \Delta}. \Sic{2x337}\]

From this we can draw further conclusions, such as these: the fundamental number of a quadratic field must be greater than 4 or less than $-2$; the fundamental number of a cubic field must be greater than 20 or less than $-12$, etc.}.

\WSec{2}{157}{Prime factors of the natural primes.}{Prime factors of the natural primes.}
A closer look at the basis form $\tau$ of $\mathfrak{o}$ of the field $\Omega$, defined in \Go{\Here-s-2-146}{\S~146}, will now enable us
\NFolio{2}{570}to carry out the decomposition of any given natural prime $p$ into its prime factors, and so to exhibit explicitly all the prime ideals of the field $\Omega$, or at least representatives of all of them\footnote{We follow here a paper by Hensel: ``Untersuchung der Fundamentalgleichung einer Gattung für eine reelle Primzahl als Modul und Bestimmung der Theiler der Discriminante'' (Crelle's Journ., vol. 113). We should also mention the other papers by Hensel, ibid., vol. 101, 104, 105, 113.}.

Let $\mathfrak p$ be any prime ideal of degree $f$, so that
\Weq{}{1}{N(\mathfrak p) = p^f,}
where $p$ is a natural prime divisible by the prime factor $\mathfrak p$. Here $f$ is a positive exponent $\leqq n$. The smallest rational integer divisible by $\mathfrak p$ is $p$, and every other rational integer divisible by $\mathfrak p$ is therefore also divisible by $p$ (\Go{\Here-s-2-138}{\S~138}).

We must now also consider congruences modulo $\mathfrak p$ between integral functions in arbitrary variables with coefficients in $\mathfrak o$, and we note that by \Go{\Here-s-2-143}{\S~143}, 2, two such functions \emph{are congruent if and only if the corresponding coefficients are congruent.}

We denote the field of rational numbers by $R$ and accordingly also call a function with rational coefficients a \emph{function in} $R$.

The basis form of $\mathfrak o$
\Weq{}{2}{\tau = \omega_1 t_1 + \omega_2 t_2 + \cdots + \omega_n t_n}
satisfies, as we saw in \Go{\Here-s-2-146}{\S~146}, an equation of the $n^{\text{th}}$ degree, $F(\tau) = 0$, whose coefficients are integral rational functions of $t_1, t_2, \ldots, t_n$. So $F(\tau)$ is certainly divisible by $\mathfrak p$, and it follows that there are integral functions $\Phi(t)$ in $R$ that may contain any variables besides $t$ and that, on the substitution $t = \tau$, become functionals in $\mathfrak o$ divisible by $\mathfrak p$, and therefore satisfy the congruence
\Weq{e-2-157-3}{3}{\Phi(\tau) \equiv 0 \pmod{\mathfrak p}.}
We shall accordingly say that $\tau$ \emph{is a root of the congruence}
\Weq{e-2-157-4}{4}{\Phi(t) \equiv 0 \pmod{\mathfrak p}.}

The function $\Phi$ will of course have to contain the variables $t_1, t_2, \ldots, t_n$; but it may also contain other variables.
\NFolio{2}{571}So if we denote the variables of $\Phi$ by $t, u_1, u_2, \ldots$, we shall also write
\Weq{}{5}{\Phi(t) = \Phi(t, u_1, u_2, \ldots),}
or more briefly $\Phi(t, u)$, and this function has rational integer coefficients. If we raise the function $\Phi(t)$ to the $p^{\text{th}}$ power and apply the formula in \Go{\Here-s-2-150}{\S~150}, 4, a new congruence follows from \Go{\Here-e-2-157-3}{(3)}:
\Weq{e-2-157-6}{6}{\Phi(\tau^p, u_1^p, u_2^p, \ldots) \equiv 0 \pmod{\mathfrak p}.}

In the same way, we also have
\Weq{}{7}{\tau^p \equiv \omega_1^p t_1^p + \omega_2^p t_2^p + \cdots + \omega_n^p t_n^p.}

Substituting this in congruence \Go{\Here-e-2-157-6}{(6)} gives a function divisible by $\mathfrak p$ in which the variables $u_1, u_2, \ldots$, which include $t_1, t_2, \ldots, t_n$, occur only to the $p^{\text{th}}$ power. The congruence must therefore remain true if we replace $u_1^p, u_2^p, \ldots$, and hence also $t_1^p, t_2^p, \ldots, t_n^p$, by independent variables $u_1,\Br  u_2,\Br  \ldots\Br  t_1,\Br  t_2,\Br  \ldots,\Br  t_n$ (\Go{\Here-s-2-143}{\S~143}).

Accordingly, if we put
\Weq{}{8}{\tau_1 = \omega_1^p t_1 + \omega_2^p t_2 + \cdots + \omega_n^p t_n,}
it follows from \Go{\Here-e-2-157-6}{(6)} that
\[\Phi(\tau_1, u_1, u_2, \ldots) \equiv 0 \pmod{\mathfrak p},\]
and so $\tau_1$ is also a root of congruence \Go{\Here-e-2-157-4}{(4)}.

We can repeat this very same procedure and find that
\[\tau_2 = \omega_1^{p^2} t_1 + \omega_2^{p^2} t_2 + \cdots + \omega_n^{p^2} t_n
\Sic{2x340}\]
is also a root of congruence \Go{\Here-e-2-157-4}{(4)}, and so on.

So if we define a system of forms $\tau_r$ by
\Weq{e-2-157-9}{9}{\tau_r = \omega_1^{p^r} t_1 + \omega_2^{p^r} t_2 + \cdots + \omega_n^{p^r} t_n}
for arbitrary positive exponents $r$, all these quantities $\tau_r$ are roots of congruence \Go{\Here-e-2-157-4}{(4)} at once. It remains to answer how many of these forms $\tau_r$ are distinct from one another.

By \Go{\Here-e-2-150-4}{\S~150, (4)}, we certainly have
\[\tau_r \equiv \tau_{r'} \pmod{\mathfrak p}\]
if
\[r \equiv r' \pmod{f},\]
so among the $\tau_r$ there are certainly no more than $f$ distinct modulo $\mathfrak p$:
\Weq{e-2-157-10}{10}{\tau, \tau_1, \tau_2, \ldots, \tau_{f-1}.}

\NFolio{2}{572}But we can see that these forms really are distinct, for (by \Go{\Here-s-2-145}{\S~145}, 150) we can substitute rational integers for $t_1, t_2, \ldots, t_n$ so that $\tau$ becomes a primitive root $\gamma$ of the prime ideal $\mathfrak p$. The same substitution makes the quantities \Go{\Here-e-2-157-10}{(10)}
\Weq{e-2-157-11}{11}{\equiv \gamma, \gamma^p, \gamma^{p^2}, \ldots, \gamma^{p^{f-1}} \pmod{\mathfrak p},}
which are all distinct modulo $\mathfrak p$. So no two of the forms \Go{\Here-e-2-157-10}{(10)} can be congruent modulo $\mathfrak p$ either, for then the corresponding two numbers \Go{\Here-e-2-157-11}{(11)} would be congruent as well.

We sum this up in the following theorem:

1. \emph{Every congruence \Go{\Here-e-2-157-4}{(4)} that has $t = \tau$ as a root has the following $f$ distinct roots:}
\[\tau, \tau_1, \tau_2, \ldots, \tau_{f-1}.\]

We can therefore divide $\Phi(t)$ algebraically by $t - \tau$ and write
\[\Phi(t) \equiv (t - \tau)\, \Phi_1(t) \pmod{\mathfrak p},\]
and $\tau_1, \tau_2, \ldots, \tau_{f-1}$ are roots of $\Phi_1(t) \equiv 0$, although $\Phi_1(t)$ now has coefficients in $\mathfrak o$ rather than rational coefficients. If we divide $\Phi_1(t)$ in turn by $t - \tau_1$ and continue in this way, then, on defining the function of the $f^{\text{th}}$ degree
\Weq{e-2-157-12}{12}{\Pi(t) = (t - \tau)(t - \tau_1) \ldots (t - \tau_{f-1}),}
we finally get
\Weq{e-2-157-13}{13}{\Phi(t) \equiv \Pi(t)\, \Phi_0(t) \pmod{\mathfrak p},}
where $\Phi_0(t)$ is an integral function with coefficients in $\mathfrak o$.

The function $\Pi(t)$ depends on the variables $t, t_1, \ldots, t_n$, and to make this explicit we write
\[\Pi(t) = \Pi(t, t_1, \ldots, t_n).\]

The coefficients of this form are numbers in $\mathfrak o$, and we can go on to show that they are congruent to rational integers modulo $\mathfrak p$. We prove this by raising to the $p^{\text{th}}$ power:
\[[\Pi(t)]^p \equiv (t^p - \tau^p)(t^p - \tau_1^p) \ldots (t^p - \tau_{f-1}^p).\]
But by \Go{\Here-e-2-157-9}{(9)}
\[\tau_r^p \equiv \omega_1^{p^{r+1}} t_1^p + \omega_2^{p^{r+1}} t_2^p + \cdots + \omega_n^{p^{r+1}} t_n^p \pmod{\mathfrak p},\]
so we get $\tau_r^p$ from $\tau_{r+1}$ by replacing $t_i$ by $t_i^p$,
\NFolio{2}{573}and $\tau_f$ is congruent to $\tau$. Thus we get the congruence
\[[\Pi(t, t_1, t_2, \ldots, t_n)]^p \equiv \Pi(t^p, t_1^p, t_2^p, \ldots, t_n^p) \pmod{\mathfrak p}.\]
By \Go{\Here-s-2-150}{\S~150}, 4, this proves the theorem:

2. \emph{The form}
\[\Pi(t) = (t - \tau)(t - \tau_1) \ldots (t - \tau_{f-1})\]
\emph{is congruent modulo $\mathfrak p$ to an integral and homogeneous form of the $f^{\text{th}}$ degree in $R$ in the variables $t, t_1, t_2, \ldots, t_n$.}

We shall denote this integral rational form, whose coefficients are completely determined up to multiples of the prime $p$, by $P(t)$.

It then follows from \Go{\Here-e-2-157-13}{(13)} that
\Weq{e-2-157-14}{14}{\Phi(t) \equiv P(t)\, \Phi_0(t) \pmod{\mathfrak p},}
and since $\Phi(t)$ is an integral function in $R$, raising to the power $p$ gives
\[\begin{aligned}
\Phi(t^p, u^p) &\equiv P(t^p, u^p)\ \Phi_0(t^p, u^p) \\
[\Phi(t, u)]^p &\equiv [P(t, u)]^p\ [\Phi_0(t, u)]^p
\end{aligned} \pmod{\mathfrak p}.\]
But since the left-hand sides are congruent modulo $\mathfrak p$, we have
\[[P(t)]^p\ [\Phi_0(t, u)^p - \Phi_0(t^p, u^p)] \equiv 0 \pmod{\mathfrak p},\]
and from this, since $P(t)$ is not divisible by $\mathfrak p$ (because the coefficient of $t^f$ has the value 1), we get
\Weq{}{15}{[\Phi_0(t, u)]^p \equiv \Phi_0(t^p, u^p),}
which shows by \Go{\Here-s-2-150}{\S~150}, 4, that $\Phi_0(t)$ too is congruent to an integral rational form modulo $\mathfrak p$.

We can therefore take $\Phi_0(t)$ in \Go{\Here-e-2-157-14}{(14)} to be an integral form in $R$ as well, and then by \Go{\Here-s-2-140}{\S~140}, 3, congruence \Go{\Here-e-2-157-14}{(14)} must hold not only for the modulus $\mathfrak p$ but also for the modulus $p$. From this we get the theorem:

3. \emph{Of the forms $\Phi(t)$ that become functionals divisible by $\mathfrak p$ when $t = \tau$, $P(t)$, which has degree $f$ in $t$, is the form of lowest degree; and if $\Phi(t)$ is any one of them, we can find an integral function $\Phi_0(t)$ in $R$ such that}
\Weq{}{15}{\Phi(t) \equiv P(t)\, \Phi_0(t) \pmod{p}}
\emph{holds.}

\NFolio{2}{574}If we omit from $\Phi(t)$ and $\Phi_0(t)$ the terms whose coefficients are divisible by $p$, the degree of $\Phi(t)$ in $t$ exceeds the degree of $\Phi_0(t)$ by $f$.

$P(t)$ is an integral function in $R$ of the variables $t, t_1, t_2, \ldots, t_n$ that, on the substitution $t=\tau$, becomes a functional divisible by $\mathfrak p$, and of course no longer lies in $R$.

The meaning of this form $P(t)$ becomes still clearer when we prove the theorem:

4. \emph{The prime factor $\mathfrak p$ is the greatest common divisor of $p$ and $P(\tau)$.}

For this we need only show that if $p$ is divisible by $\mathfrak p \mathfrak p_1$, where $\mathfrak p, \mathfrak p_1$ are two prime factors, equal or distinct, then $P(\tau)$ is divisible by $\mathfrak p$ but not by $\mathfrak p \mathfrak p_1$.

By \Go{\Here-s-2-143}{\S~143}, 3, there is always a \emph{number} $\xi$ in $\mathfrak{o}$ that is divisible by $\mathfrak p$ but not by $\mathfrak p \mathfrak p_1$. This number will have the form
\Weq{}{16}{\xi = a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n,}
where $a_1, a_2, \ldots, a_n$ are rational integers, and so comes from the form $\tau$ by the substitution
\Weq{}{17}{(t_1, t_2, \ldots, t_n) = (a_1, a_2, \ldots, a_n).}

If we make the same substitution in the forms $\tau_r$ defined in \Go{\Here-e-2-157-9}{(9)}, then $\tau_r$ becomes a number $\xi_r$ that, by Fermat's theorem, satisfies the congruence
\[\xi^{p^r} \equiv \xi_r \pmod{\mathfrak p}\]
and is therefore certainly divisible by $\mathfrak p$ too.

If, then, in the form
\[\Pi(t) = (t-\tau)(t-\tau_1) \cdots (t - \tau_{f-1})\]
we put $\tau_r + \xi_r$ in place of $\tau_r$, the form remains congruent to itself modulo $\mathfrak p$. But this amounts to substituting $t_1+a_1, t_2+a_2, \ldots, t_n+a_n$ for $t_1, t_2, \ldots, t_n$, and so we get
\[\Pi(t, t_1+a_1, \ldots, t_n+a_n) \equiv \Pi(t, t_1, \ldots, t_n) \pmod{\mathfrak p},\]
and on replacing $\Pi$ by the congruent form $P$,
\[P(t, t_1+a_1, \ldots, t_n+a_n) \equiv P(t, t_1, \ldots, t_n) \pmod{\mathfrak p}.\]
\NFolio{2}{575}But since the form $P$ has only \emph{rational} coefficients, the latter congruence must also hold modulo $p$, that is,
\Weq{e-2-157-18}{18}{P(t, t_1+a_1, \ldots, t_n+a_n) \equiv P(t, t_1, \ldots, t_n) \pmod{p}.}
This congruence holds for variable $t, t_1, \ldots, t_n$.

Now suppose, contrary to the theorem we are to prove, that $P(\tau)$ is divisible by $\mathfrak p \mathfrak p_1$. Then the congruence
\Weq{e-2-157-19}{19}{P(\tau, t_1, \ldots, t_n) \equiv 0 \pmod{\mathfrak p \mathfrak p_1},}
holds, and it remains true when we make the substitution $t_1+a_1, t_2+a_2, \ldots, t_n+a_n$ for the independent variables $t_1, t_2, \ldots, t_n$. Since this turns $\tau$ into $\tau+\xi$, it follows that
\Weq{}{20}{P(\tau+\xi, t_1+a_1, \ldots, t_n+a_n) \equiv 0 \pmod{\mathfrak p \mathfrak p_1}.}

If, on the other hand, we make the substitution $t=\tau+\xi$ in congruence \Go{\Here-e-2-157-18}{(18)}, it follows that
\Weq{e-2-157-21}{21}{P(\tau+\xi, t_1, \ldots, t_n) = P(\tau+\xi) \equiv 0 \pmod{\mathfrak p \mathfrak p_1}.}

Suppose first that $\mathfrak p_1$ is different from $\mathfrak p$. We can then argue as follows.

In \Go{\Here-e-2-157-21}{(21)} we set $t_1=t_2=\cdots=t_n=0$, so that $\tau=0$ as well. This turns $P(t)$ into $t^f$ (apart from multiples of $p$), and \Go{\Here-e-2-157-21}{(21)} gives
\[\xi^f \equiv 0 \pmod{\mathfrak p \mathfrak p_1},\]
which contradicts the assumption that $\xi$ is not divisible by $\mathfrak p_1$.

But if $\mathfrak p_1 = \mathfrak p$, we arrange \Go{\Here-e-2-157-21}{(21)} in powers of $\xi$ and get
\Weq{e-2-157-22}{22}{P(\tau+\xi) = P(\tau) + \xi P'(\tau) + \frac{\xi^2}{2} P''(\tau) \ldots,}
where $P'(t), P''(t), \ldots$ are the derivatives of $P(t)$; note that the forms
\[\frac{1}{2} P''(t), \ \frac{1}{2\cdot 3} P'''(t) \ldots \Sic{2x342}\]
are integral forms in $R$ despite the apparent denominators. Now by \Go{\Here-e-2-157-19}{(19)} and \Go{\Here-e-2-157-21}{(21)} both $P(\tau+\xi)$ and $P(\tau)$ are divisible by $\mathfrak p^2$, and by assumption so are $\xi^2, \xi^3, \ldots$, whereas $\xi$ is not divisible by $\mathfrak p^2$. So \Go{\Here-e-2-157-22}{(22)} gives
\[P'(\tau) \equiv 0 \pmod{\mathfrak p},\]
from which, since
\[P(t) \equiv \Pi(t) \pmod{\mathfrak p},\]
\NFolio{2}{576}it follows by the definition \Go{\Here-e-2-157-12}{(12)} of $\Pi(t)$ that
\[\Pi'(\tau) \equiv (\tau-\tau_1)(\tau-\tau_2) \cdots (\tau-\tau_{f-1}) \equiv 0 \pmod{\mathfrak p}.\]

But this is impossible, since, as we have seen, $\tau, \tau_1, \ldots \tau_{f-1}$ are incongruent modulo $\mathfrak p$. This completes the proof of our theorem 4. We can now form a functional $\pi$ for the ideal $\mathfrak p$, with $x, y$ as two new variables:
\Weq{}{23}{\pi = x p + y P(\tau).}

We now consider integral forms $\Phi(t)$ in $R$ that on the substitution $t=\tau$ become divisible not only by $\mathfrak p$ but by the natural prime $p$, and therefore satisfy the congruence
\Weq{e-2-157-24}{24}{\Phi(\tau) \equiv 0 \pmod{p}.}
Suppose the prime $p$ is decomposed into its prime factors in $\Omega$ as follows:
\Weq{e-2-157-25}{25}{p = \mathfrak p \mathfrak p_1 \mathfrak p_2 \cdots,}
where
\[\mathfrak p, \mathfrak p_1, \mathfrak p_2, \ldots\]
are equal or distinct prime ideals of degrees
\[f, f_1, f_2, \ldots.\]
To these prime factors there corresponds (by theorem 3) a series of integral rational forms
\[P(t), P_1(t), P_2(t), \ldots\]
of degrees $f, f_1, f_2, \ldots$, and if, for instance, $\mathfrak p$ is identical with $\mathfrak p_1$, then $P(t)$ is identical with $P_1(t)$ as well. Taking norms on both sides of \Go{\Here-e-2-157-25}{(25)} and using the formula $N(\mathfrak p) = p^f$ [\Go{\Here-e-2-140-3}{\S~140, (3)}, \Go{\Here-e-2-151-3}{\S~151, (3)}], we find
\Weq{}{26}{n = f + f_1 + f_2 + \cdots.}

Now if $\Phi(t)$ is an integral rational form satisfying condition \Go{\Here-e-2-157-24}{(24)}, it follows from theorem 3 that
\Weq{}{27}{\Phi(t) \equiv P(t) \Phi_1(t) \pmod{p},}
where $\Phi_1(t)$ is an integral function in $R$ satisfying the condition
\[P(\tau) \Phi_1(\tau) \equiv 0 \pmod{\mathfrak p \mathfrak p_1 \mathfrak p_2 \ldots}.\]
By theorem 4 it follows that
\Weq{}{28}{\Phi_1(\tau) \equiv 0 \pmod{\mathfrak p_1 \mathfrak p_2 \ldots},}
\NFolio{2}{577}and from this, again by theorem 3 (applied to $\mathfrak p_1$), we infer
\[\Phi_1(t) \equiv P_1(t) \Phi_2(t) \pmod{p}.\]

We can repeat the same reasoning here to get the congruence
\[\Phi_2(\tau) \equiv 0 \pmod{\mathfrak p_2 \ldots}, \Sic{2x343}\]
from which we again infer, by 3, that
\[\Phi_2(t) \equiv P_2(t) \Phi_3(t) \pmod{p}.\]
If we continue until all the prime factors of $p$ have been accounted for, we get the following theorem:

5. \emph{If $\Phi(t)$ is an integral function in $R$ that becomes divisible by $p$ on making the substitution $t=\tau$, then we can find another integral function $\Phi_0(t)$ in $R$ such that}
\Weq{}{29}{\Phi(t) \equiv \Phi_0(t) P(t) P_1(t) P_2(t) \ldots \pmod{p}}
\emph{holds.}

\emph{The product $P(t) P_1(t) P_2(t) \ldots$ has degree $n = f+f_1+f_2+\cdots$ and is the integral rational form of lowest degree that becomes divisible by $p$ on the substitution $t=\tau$.}

Among the functions $\Phi(t)$ of theorem 5 is the integral function of the $n^{\text{th}}$ degree
\[F(t) = N(t-\tau),\]
which vanishes for $t=\tau$. For this function, $\Phi_0(t)$ is independent of $t$, and since in $F(t)$ as well as in $P(t), P_1(t), P_2(t) \ldots$ the highest power of $t$ has coefficient 1, we have $\Phi_0(t) = 1$. Thus the congruence
\Weq{e-2-157-30}{30}{N(t-\tau) \equiv P(t) P_1(t) P_2(t) \ldots \pmod{p}.}
holds.

If we combine the equal prime factors in the decomposition \Go{\Here-e-2-157-25}{(25)} of the prime $p$ into powers, then, if $\mathfrak p_1,\Br  \mathfrak p_2,\Br  \ldots$ are distinct prime ideals of degrees $f_1, f_2, \ldots$, we can take the positive exponents $e_1, e_2, \ldots$ so that
\Weq{}{31}{p = \mathfrak p_1^{e_1} \mathfrak p_2^{e_2} \ldots,}
and
\Weq{}{32}{n = e_1 f_1 + e_2 f_2 + \cdots.}
Formula \Go{\Here-e-2-157-30}{(30)} then takes the form
\Weq{}{33}{N(t-\tau) \equiv [P_1(t)]^{e_1} [P_2(t)]^{e_2} \ldots \pmod{p}.}

\NextFolio{2}{578}\WSec{2}{158}{Dedekind's theorem on the field discriminant.}{Dedekind’s theorem on the field discriminant.}
The natural primes that divide the discriminant $\Delta$ of the field $\Omega$ behave in a special way when decomposed into prime factors. A theorem of Dedekind gives the most concise account of this, and we now turn to its derivation\footnote{Dedekind, ``Ueber die Discriminanten endlicher Körper'' in vol. XXIX of the Abhandlungen der Gesellschaft der Wissenschaften in Göttingen (1882).}.

Following \Go{\Here-s-2-145}{\S~145}, 2, we form the powers of the basis form
\[\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_n\omega_n\]
and get the expressions
\Weq{e-2-158-1}{1}{\tau^k = u_{1,k}\,\omega_1 + u_{2,k}\,\omega_2 + \cdots + u_{n,k}\,\omega_n,}
where the $u_{i,k}$ are integral rational functions of the variables $t_1, t_2, \ldots, t_n$. As above, we put
\Weq{}{2}{F(t) = N(t-\tau),}
so that $F(\tau)=0$. Now, by \Go{\Here-s-2-144}{\S~144}, we form the discriminant
\Weq{e-2-158-3}{3}{\Delta(1,\tau,\tau^2,\ldots,\tau^{n-1}) = (-1)^{\frac{n(n-1)}{2}}\, N F'(\tau),}
for which \Go{\Here-e-2-158-1}{(1)} gives the value $\Delta U^2$, where $\Delta$ is the field discriminant and
\Weq{}{4}{U = \left|\begin{array}{cccc} u_{1,0}, & u_{2,0}, & \cdots, & u_{n,0} \\ u_{1,1}, & u_{2,1}, & \cdots, & u_{n,1} \\ \cdots & \cdots & \cdots & \cdots \\ u_{1,n-1}, & u_{2,n-1}, & \cdots, & u_{n,n-1} \end{array}\right|,}
which is thus an integral function in $R$.

We must show that the form $U$ is a unit. Suppose some prime $p$ divides $U$. Then, as was already proved in \Go{\Here-s-2-147}{\S~147}, we can choose a system of integral functions $y_0, y_1, \ldots, y_{n-1}$ \emph{in $R$ that are not all divisible by $p$}, so that for $i=1,2,\ldots,n$ we have
\[y_0\, u_{i,0} + y_1\, u_{i,1} + \cdots + y_{n-1}\, u_{i,n-1} \equiv 0 \pmod{p}.\]
But then it follows from \Go{\Here-e-2-158-1}{(1)} that
\[y_0 + y_1\tau + \cdots + y_{n-1}\tau^{n-1} \equiv 0 \pmod{p}.\]

\NFolio{2}{579}This contradicts theorem 5 \Go{\Here-s-2-157}{of the preceding section}, by which $\tau$ can satisfy no congruence, modulo a prime $p$, of degree lower than the $n^{\text{th}}$.

Consequently \Go{\Here-e-2-158-3}{(3)} shows that the \emph{fundamental number $\Delta$ of the field, apart from its sign, is the absolute norm of the function $F'(\tau)$}, so that we are to write
\Weq{}{5}{\pm \Delta = N_a[F'(\tau)].}

If instead of the $\omega_i$ we start with another basis $\omega_i'$ of $\mathfrak{o}$, then a different form takes the place of $\tau$:
\Weq{e-2-158-6}{6}{\tau' = \omega_1' t_1 + \omega_2' t_2 + \cdots + \omega_n' t_n.}
We can also write it as
\Weq{e-2-158-7}{7}{\tau' = \omega_1 t_1' + \omega_2 t_2' + \cdots + \omega_n t_n',}
and here the $\omega_i'$ and the $\omega_i$ are related by a linear substitution with determinant $\pm 1$ (\Go{\Here-s-2-145}{\S~145}):
\Weq{}{8}{(\omega_1', \omega_2', \ldots, \omega_n') = C(\omega_1, \omega_2, \ldots, \omega_n).}

If we carry out this substitution in \Go{\Here-e-2-158-6}{(6)} and collect terms in $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, we get
\Weq{e-2-158-9}{9}{(t_1', t_2', \ldots, t_n') = C_1(t_1, t_2, \ldots, t_n),}
where $C_1$ is the transpose of the substitution $C$ (\Go{\Here-s-2-37}{\S~37}). When we now form the function $F(t)$ for the function $\tau'$, let the result be $F_1(t)$; let its derivative at $t=\tau'$ be $F_1'(\tau')$. If we now put
\[F'(\tau) = \Psi(t_1, t_2, \ldots, t_n),\]
then $\Psi$ is an integral function in $\Omega$\Sic{2x345}, and by \Go{\Here-e-2-158-7}{(7)} we get
\[F_1'(\tau') = \Psi(t_1', t_2', \ldots, t_n').\]

Since substitution \Go{\Here-e-2-158-9}{(9)} is reversible, it follows that the two functionals $F'(\tau)$\Sic{2x344} and $F_1'(\tau')$ are divisible by one another (\Go{\Here-s-2-143}{\S~143}) and hence are associated.

We therefore call the function $F'(\tau)$, whose absolute norm is equal to the absolute value of the fundamental number, the \emph{fundamental functional}, and the ideal represented by $F'(\tau)$ the \Example{58}\emph{fundamental ideal} of the field $\Omega$. Now let $\mathfrak{p}^e$ be the highest power of the prime ideal $\mathfrak{p}$ that divides $p$, and let $e \geqq 1$. Then, by 5 of the preceding section, we can write
\Weq{e-2-158-10}{10}{F(t) \equiv P(t)^e\, \Phi(t) \pmod{p},}
where $\Phi(t)$ is an integral function in $R$ such that $\Phi(\tau)$ is not divisible by $\mathfrak{p}$. But from \Go{\Here-e-2-158-10}{(10)}
\NFolio{2}{580}we get, on taking the derivative with respect to $t$, as we may obviously do,
\[F'(t) \equiv e\,[P(t)]^{e-1}\,P'(t)\,\Phi(t) + [P(t)]^e\,\Phi'(t) \pmod{p}.\]

If we put $t=\tau$ here, then $P'(t)$ becomes a form $P'(\tau)$ not divisible by $\mathfrak{p}$ (as we already showed and used in the proof of \Go{\Here-s-2-157}{\S~157}, 4), and we get
\Weq{e-2-158-11}{11}{F'(\tau) \equiv e\, P(\tau)^{e-1}\, P'(\tau)\, \Phi(\tau) \pmod{\mathfrak{p}^e}.\Sic{2x346}}

Now (by \Go{\Here-s-2-157}{\S~157}, 4) $P(\tau)$ is divisible by $\mathfrak{p}$ but not by $\mathfrak{p}^2$, while $P'(\tau)$ and $\Phi(\tau)$ are not divisible by $\mathfrak{p}$, so formula \Go{\Here-e-2-158-11}{(11)} gives us the proof of the following theorem:

1. \emph{If $\mathfrak{p}$ is any prime ideal, $p$ is the natural prime divisible by $\mathfrak{p}$, and $\mathfrak{p}^e$ is the highest power of $\mathfrak{p}$ that divides $p$, then the fundamental functional $F'(\tau)$\Sic{2x347} is always divisible by $\mathfrak{p}^{e-1}$. Further, if the exponent $e$ is not divisible by $p$, then $F'(\tau)$ is not divisible by $\mathfrak{p}^e$; but if $e$ is divisible by $p$, then $F'(\tau)$ is divisible by $\mathfrak{p}^e$ and perhaps by still higher powers of $\mathfrak{p}$.}

If $e$ is greater than 1, then $F'(\tau)$ is therefore divisible by $\mathfrak{p}$, and consequently $N_a[F'(\tau)]$, and hence the fundamental number $\Delta$, is divisible by $p$.

If, however, all the prime ideals $\mathfrak{p}$ divide $p$ only to the first power, $F'(\tau)$ is relatively prime to $p$. So if we decompose $F'(\tau)$ into its prime factors, none occurs whose norm is a power of $p$. Consequently neither $N_a[F'(\tau)]$ nor $\Delta$ is divisible by $p$. This gives the theorem:

2. \emph{A natural prime $p$ is divisible in the field $\Omega$ by the square of a prime factor if and only if $p$ divides the fundamental number of $\Omega$.}

We can draw some further important conclusions from these considerations.

If we solve the system of linear equations \Go{\Here-e-2-158-1}{(1)} for $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$, we get expressions with denominator $U$, which, as we have seen, is a unit. Substituting these expressions in
\Weq{}{12}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n,}
\NFolio{2}{581}where the $x_1, x_2, \ldots, x_n$ are rational integers or integral rational functionals, gives an expression of the form
\Weq{}{13}{\omega = A_0 + A_1\tau + A_2\tau^2 + \cdots + A_{n-1}\tau^{n-1},}
where $A_0, A_1, \ldots, A_{n-1}$ are likewise \emph{integral rational functionals}. But by \Go{\Here-s-2-145}{\S~145}, 2, every integer and every integral functional of the field $\Omega$ is represented in this form, so we can state the theorem:

3. \emph{The powers}
\[1, \tau, \tau^2, \ldots, \tau^{n-1}\]
\emph{form a basis of the integral functionals of the field $\Omega$.}

Instead of the powers of $\tau$ we can also take as elements of the basis the functions
\[F_0, F_1, F_2, \ldots, F_{n-1},\]
which are defined by the equation
\Weq{e-2-158-14}{14}{\frac{F(t)}{t-\tau} = t^{n-1}F_0(\tau) + t^{n-2}F_1(\tau) + \cdots + F_{n-1}(\tau).}
As was already shown in \Go{\Here-s-1-4}{\S~4} of the first volume, if
\[F(t) = t^n + a_1t^{n-1} + \cdots + a_n,\]
then they have the expressions
\Weq{e-2-158-15}{15}{\begin{aligned}
F_0(t) &= 1 \\
F_1(t) &= t + a_1 \\
F_2(t) &= t^2 + a_1 t + a_2 \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
F_{n-1}(t) &= t^{n-1} + a_1 t^{n-2} + a_2 t^{n-3} + \cdots + a_{n-1},
\end{aligned}}
so that the powers $1, t, t^2, \ldots, t^{n-1}$ can be expressed without denominators in terms of $F_0, F_1, \ldots, F_{n-1}$, and every integer or integral functional $\omega$ can also be written as
\Weq{e-2-158-16}{16}{\omega = B_0 F_0(\tau) + B_1 F_1(\tau) + \cdots + B_{n-1} F_{n-1}(\tau),}
whose coefficients $B_0, B_1, \ldots, B_{n-1}$ are \emph{integral rational functionals}.

Now consider the integral function of $t$ given by
\[S\,\frac{F(t)}{(t-\tau)\,F'(\tau)},\]
where $S$ is the sign for the trace explained in \Go{\Here-s-2-134}{\S~134}. We find that it takes the value 1 for $t=\tau_1,\tau_2,\ldots,\tau_n$
\NFolio{2}{582}, and so, since it goes only up to the $(n-1)^{\text{th}}$ degree, it must be identically $=1$. It follows from \Go{\Here-e-2-158-14}{(14)} that
\[1 = t^{n-1} S\,\frac{F_0(\tau)}{F'(\tau)} + t^{n-2} S\,\frac{F_1(\tau)}{F'(\tau)} + \cdots + S\,\frac{F_{n-1}(\tau)}{F'(\tau)},\]
or
\Weq{}{17}{\begin{aligned} S\,\frac{F_\nu(\tau)}{F'(\tau)} &= 0, \quad S\,\frac{F_{n-1}(\tau)}{F'(\tau)} = 1,\\ \nu &= 0, 1, \ldots, n-2. \end{aligned}}

Using \Go{\Here-e-2-158-16}{(16)}, we get from this
\Weq{}{18}{S\,\frac{\omega}{F'(\tau)} = B_{n-1},}
or the theorem:

4. \emph{If $\omega$ is an integer or an integral functional of the field $\Omega$, then the trace of $\dfrac{\omega}{F'(\tau)}$ is an integral rational functional.}

\UnitStart{c-2-19}{2}{Chapter 19. Relations of a field to its divisors.}{Volume II, Chapter 19}
\NextFolio{2}{583}\ChapterHead{Nineteenth Chapter.}{Relations of a field to its divisors.}
\WSec{2}{159}{Relative norms.}{Relative norms.}
In this chapter we want to consider how the definitions and theorems of the theory of algebraic numbers change when an arbitrary algebraic number field takes the place of the \emph{absolute domain of rationality}, that is, the field of rational numbers. This will also give us some important additions to the general theory of prime factors, expressed in a series of theorems established by Dedekind and Hilbert\footnote{Dedekind, ``Ueber die Discriminanten endlicher Körper'', Abhandlungen der Göttinger Gesellschaft der Wissenschaften (1882). ``Zur Theorie der Ideale'', Nachrichten der Gesellschaft der Wissenschaften zu Göttingen, 1894, no.~4. Hilbert, ``Grundzüge einer Theorie des Galois'schen Zahlkörpers''. Ibid. 1894, no.~3.}.

Let $R$, then, be an algebraic number field of the $m^{\text{th}}$ degree, and let
\Weq{e-2-159-1}{1}{f(\Theta) = \Theta^n + \alpha_1\Theta^{n-1} + \cdots + \alpha_n = 0}
be an equation of the $n^{\text{th}}$ degree, rational and irreducible in $R$. The field $\Omega = R(\Theta)$ is an algebraic field \emph{over} $R$, of the $n^{\text{th}}$ degree with respect to $R$ (Vol. I, \Go{\Here-s-1-142}{\S~142}). In the absolute domain of rationality, $\Omega$ has degree $mn$, and if $\varrho$ is a primitive number of the field $R$, then
\Weq{e-2-159-2}{2}{\Theta^s \varrho^t, \qquad \begin{aligned} s &= 0, 1, \ldots, n-1\\ t &= 0, 1, \ldots, m-1 \end{aligned}}
is a basis of the field $\Omega$; for by the irreducibility of
\NFolio{2}{584}equation \Go{\Here-e-2-159-1}{(1)} there can be no linear relation with rational numerical coefficients among the $mn$ numbers \Go{\Here-e-2-159-2}{(2)}.

Every number $\omega$ of the field $\Omega$ can be expressed as an integral function of $\Theta$ of the $(n-1)^{\text{th}}$ degree with coefficients in $R$, and every such number $\omega$ satisfies an equation irreducible in $R$ of at most the $n^{\text{th}}$ degree. The number $\omega$ is an integer if and only if this equation, after the coefficient of the highest power has been made 1, has integers in $R$ as its coefficients.

As before, we denote the set of all integers in $\Omega$ by $\mathfrak{o}$.

If, without changing the numbers of the field $R$, we take for $\Theta$ all the roots $\Theta_1,\Br  \Theta_2,\Br  \ldots,\Br  \Theta_n$ of equation \Go{\Here-e-2-159-1}{(1)}, we get $n$ fields
\Weq{e-2-159-3}{3}{\Omega_1 = R(\Theta_1), \ \Omega_2 = R(\Theta_2), \ \ldots, \ \Omega_n = R(\Theta_n),}
that are conjugate \emph{with respect to the field} $R$.

If $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ are corresponding numbers of these fields, then the product
\Weq{}{4}{\mathfrak{N}_R(\omega) = \omega_1 \omega_2 \ldots \omega_n}
is called the \emph{partial norm (\Example{137}relative norm) taken with respect to $R$} of the number $\omega$.

A number $\eta$ of the field $R$ has an ordinary norm $N_R(\eta)$ taken in this field, which is a rational number. Now the relative norm $\mathfrak{N}_R(\omega)$ is such a number $\eta$, and if we take its norm in the field $R$, we get the \emph{total norm} of the number $\omega$ in the field of rational numbers:
\Weq{e-2-159-5}{5}{N_\Omega(\omega) = N_R\,\mathfrak{N}_R(\omega).}

We see this by expressing $\omega$ in terms of the powers \Go{\Here-e-2-159-2}{(2)} of $\Theta$ and $\varrho$, then substituting for $\varrho$ its $m$ conjugate values and, for each of these $\varrho$, substituting the values of $\Theta$ conjugate with respect to $R$.

In the same sense, the \emph{functionals} of the field $\Omega$ and the \emph{ideals they represent have their partial norms}. The partial norm of a functional in $\Omega$ is a functional in $R$, and so the partial norm of an ideal in $\Omega$ is an ideal in $R$.

Two or more of the conjugate ideals can be equal, and this can happen even when the conjugate functionals that represent them are not identical but merely associated. If we
\NFolio{2}{585}therefore take the product of only the distinct conjugate ideals, that product need not be an ideal in $R$ at all.

What we have said here about norms also holds for the other symmetric functions, in particular for traces. We call the sum
\Weq{}{6}{\mathfrak{S}_R(\omega) = \omega_1 + \omega_2 + \cdots + \omega_n}
\emph{the partial trace (or relative trace) of $\omega$ with respect to} $R$. It is a number or a functional in $R$, and for the total trace we get
\Weq{e-2-159-7}{7}{S_\Omega(\omega) = S_R\,\mathfrak{S}_R(\omega),}
where the meaning of the notation is clear at once.

But a particularly important relation comes to light when we consider the fundamental ideals.

Let $\tau$ be a basis form of $\Omega$ (thus a linear form in $mn$ variables, \Go{\Here-s-2-146}{\S~146}), and let
\[F(t) = N_\Omega(t - \tau)\]
be the irreducible function of the $mn^{\text{th}}$ degree (in the absolute domain of rationality) of which $\tau$ is a root. Then the ideal defined by the functional $F'(\tau)$ is what we called in \Go{\Here-s-2-158}{\S~158} the \emph{fundamental ideal} of the field $\Omega$.

Now if $\sigma$ is a basis form of $R$ and
\[\psi(t) = N_R(t - \sigma),\]
then $\psi'(\sigma)$ defines the fundamental ideal of the field $R$.

But from the function $F(t)$ we can split off, in the field $R$, an irreducible factor of the $n^{\text{th}}$ degree,
\[f(t) = \mathfrak{N}_R(t - \tau),\]
which vanishes at $t = \tau$. We use $f'(\tau)$ to define the \emph{partial fundamental ideal of $\Omega$ with respect to} $R$, and now prove the theorem
\Weq{e-2-159-8}{8}{F'(\tau) = \varepsilon\, f'(\tau)\, \psi'(\sigma),}
where $\varepsilon$ is a unit.

To prove it, we use the notation of \Go{\Here-s-2-158}{\S~158} and set
\Weq{e-2-159-9}{9}{\frac{F(t)}{t - \tau} = t^{mn-1}F_0(\tau) + t^{mn-2}F_1(\tau) + \cdots + F_{mn-1}(\tau),}
\Weq{}{10}{\Tight \frac{f(t)}{t - \tau} = t^{n-1}f_0(\tau) + t^{n-2}f_1(\tau) + \cdots + f_{n-1}(\tau),}
\Weq{}{11}{\Tight \frac{\psi(t)}{t - \sigma} = t^{m-1}\psi_0(\sigma) + t^{m-2}\psi_1(\sigma) + \cdots + \psi_{m-1}(\sigma).}

\NFolio{2}{586}Here $F_\nu$, $\psi_\nu$ are integral functionals of the absolute domain of rationality, while $f_\nu$ are integral functionals in $R$. The expressions for $F_\nu, f_\nu, \psi_\nu$ follow from the formulas in \Go{\Here-e-2-158-15}{\S~158, (15)}. We can apply to these functionals the same reasoning that led to theorem 4 of \Go{\Here-s-2-158}{\S~158}, and we find:
\Weq{e-2-159-12}{12}{\begin{aligned}
\mathfrak{S}_R \frac{f_\nu(\tau)}{f'(\tau)} &= 0, & \nu &= 0, 1, \ldots, n-2.\\
\mathfrak{S}_R \frac{f_{n-1}(\tau)}{f'(\tau)} &= 1.
\end{aligned}}

If we divide the functions $F_\nu(t)$, when their degree is higher than the $(n-1)^{\text{th}}$, by $f(t)$ and take the remainder, and then express the powers of $t$ in this remainder [by \Go{\Here-e-2-158-15}{\S~158, (15)}, applied to $f_\nu$] in terms of the functions $f_\nu(t)$, we get the representation
\Weq{}{13}{F_\nu(\tau) = \alpha_0 f_0 + \alpha_1 f_1 + \cdots + \alpha_{n-1} f_{n-1},}
where $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_{n-1}$ are \emph{integral functionals} in $R$. This representation holds for every root $\tau$ of $f(t) = 0$, that is, for $\tau = \tau_1,\Br  \tau_2,\Br  \ldots,\Br  \tau_n$. Hence by \Go{\Here-e-2-159-12}{(12)} we get:
\[\mathfrak{S}_R \left( \frac{F_\nu(\tau)}{f'(\tau)} \right) = \alpha_{n-1}.\]

If we divide through here by $\psi'(\sigma)$ and take the trace $S_R$, then by \Go{\Here-e-2-159-7}{(7)} and theorem 4 of \Go{\Here-s-2-158}{\S~158} we get
\Weq{e-2-159-14}{14}{S_\Omega \left( \frac{F_\nu(\tau)}{f'(\tau)\,\psi'(\sigma)} \right) = a_\nu,}
where $a_\nu$ denotes an integral rational functional.

Now by \Go{\Here-e-2-159-9}{(9)} we have, for every root $\tau_i$ of $F(t) = 0$ except $\tau_i = \tau$,
\[\tau^{n\,m-1} F_0(\tau_i) + \tau^{n\,m-2} F_1(\tau_i) + \cdots + F_{n\,m-1}(\tau_i) = 0,\]
and we have
\[\tau^{n\,m-1} F_0(\tau) + \tau^{n\,m-2} F_1(\tau) + \cdots + F_{n\,m-1}(\tau) = F'(\tau),\]
so that multiplying \Go{\Here-e-2-159-14}{(14)} by $\tau^{n\,m-\nu-1}$ and summing over $\nu$ gives
\Weq{}{15}{\frac{F'(\tau)}{f'(\tau)\,\psi'(\sigma)} = a_0 \tau^{n\,m-1} + a_1 \tau^{n\,m-2} + \cdots.}
\emph{Thus $F'(\tau)$ is divisible by $f'(\tau)\,\psi'(\sigma)$.}

\NFolio{2}{587}On the other hand, $f_\nu(\tau)\,\psi_\mu(\sigma)$ is an integral functional of the field $\Omega$, and consequently, by the theorem we just used, \Go{\Here-s-2-158}{\S~158}, 4,
\Weq{}{16}{\begin{aligned}
S_\Omega \left( \frac{f_\nu(\tau)\,\psi_\mu(\sigma)}{F'(\tau)} \right) &= b_{\mu,\nu} &
\mu &= 0, 1, \ldots, m-1\\
& & \nu &= 0, 1, \ldots, n-1
\end{aligned}}
is an integral rational functional. Multiply this equation by $\tau^{n-\nu-1}\sigma^{m-\mu-1}$ and sum over all $\mu$ and $\nu$. Since for two roots $\sigma_k, \tau_i$ of $\psi=0, f=0$ different from $\sigma, \tau$ we have
\[\begin{aligned}
\sigma^{m-1}\psi_0(\sigma_k) + \sigma^{m-2}\psi_1(\sigma_k) + \cdots + \psi_{m-1}(\sigma_k) &= 0,\\
\tau^{n-1} f_0(\tau_i) + \tau^{n-2} f_1(\tau_i) + \cdots + f_{n-1}(\tau_i) &= 0,
\end{aligned}\]
and since we also have
\[\begin{aligned}
\sigma^{m-1}\psi_0(\sigma) + \sigma^{m-2}\psi_1(\sigma) + \cdots + \psi_{m-1}(\sigma) &= \psi'(\sigma),\\
\tau^{n-1} f_0(\tau) + \tau^{n-2} f_1(\tau) + \cdots + f_{n-1}(\tau) &= f'(\tau),
\end{aligned}\]
we get, as before, the equation
\Weq{}{17}{\frac{f'(\tau)\,\psi'(\sigma)}{F'(\tau)} = \sum\limits^{\mu,\nu} b_{\mu,\nu}\, \tau^{n-\nu-1}\sigma^{m-\mu-1}.}

So $f'(\tau)\,\psi'(\sigma)$ is also divisible by $F'(\tau)$, and our theorem \Go{\Here-e-2-159-8}{(8)} is proved.

If we denote by $G_\Omega, G_R$ the fundamental ideals of the fields $\Omega, R$, and by $\mathfrak{G}_R$ the relative fundamental ideal of $\Omega$ with respect to $R$, we can also put the theorem we have proved in the form
\Weq{}{18}{G_\Omega = \mathfrak{G}_R\, G_R.}

It is clear how to generalize this theorem. Let
\[\Omega_1, \Omega_2, \Omega_3, \ldots\]
be a sequence of fields each of which contains the ones that follow it as divisors. If $\mathfrak{G}_{i,k}$ is the fundamental ideal of $\Omega_i$ with respect to $\Omega_k$ ($k > i$), then
\Weq{}{19}{\mathfrak{G}_{i,k} = \mathfrak{G}_{i,i+1}\,\mathfrak{G}_{i+1,i+2} \cdots \mathfrak{G}_{k-1,k}.}

The deeper meaning of these fundamental ideals will become clearer still in one of the next few sections.

But we want to draw attention now to a curious phenomenon: $f'(\tau)$ can be a unit, which by Minkowski's theorem is impossible if $R$ is the field of rational numbers. In these cases, of which the theory of complex
\NFolio{2}{588}multiplication of elliptic functions gives examples, the partial fundamental ideal $\mathfrak{G}_R$ is to be set equal to 1.

If the $n$ fields \Go{\Here-e-2-159-3}{(3)} are identical, then $\Omega$ is called a \emph{normal field with respect to} $R$ (relatively normal if $R$ is not the absolute domain of rationality). The $n$ substitutions $(\Theta, \Theta_n)$ that take the numbers of the field $\Omega$ to their conjugates together form a group of order $n$, as we saw in \Go{\Here-s-1-147}{\S~147} of Vol. I. This is nothing other than the Galois group of equation \Go{\Here-e-2-159-1}{(1)} in the domain of rationality $R$; here we call it \emph{the group of the field $\Omega$ (with respect to} $R$).

If in particular this group is commutative, then $\Omega$ is an \emph{Abelian field with respect to} $R$ (a relatively Abelian field). In this case \Go{\Here-e-2-159-1}{(1)} is an Abelian equation in the domain of rationality $R$.

\WSec{2}{160}{Prime ideals in the relatively normal field.}{Prime ideals in the relatively normal field.}
We now assume that the field $\Omega$ is normal with respect to the arbitrary field $R$, and on this assumption we investigate the prime ideals of the field $\Omega$.

Let the group of $\Omega$ with respect to $R$ be $\Phi$, and let the substitutions of $\Phi$ be denoted by $\varphi, \varphi_1, \ldots$. We also denote by
\Weq{}{1}{\omega \mid \varphi}
\emph{the number that results from applying the substitution $\varphi$ to $\omega$}, so that $\omega$ and $\omega \mid \varphi$ are both in $\Omega$.

Like the numbers $\omega$, all the functionals and with them all the ideals $\mathfrak{a}$ of the field $\Omega$ are carried by a substitution $\varphi$ into definite functionals and ideals $\mathfrak{a} \mid \varphi$, and if $\omega$ is an integer divisible by $\mathfrak{a}$, then $\omega \mid \varphi$ is divisible by $\mathfrak{a} \mid \varphi$.

If $\mathfrak{a}$ is any ideal in $\Omega$, there are certain substitutions $\psi$ in $\Phi$ that satisfy the condition
\Weq{}{2}{\mathfrak{a} \mid \psi = \mathfrak{a},}
always including the identity substitution, and these substitutions $\psi$ form a group $\Psi$ that is a divisor of $\Phi$
\NFolio{2}{589}. We call $\Psi$ \emph{the group belonging to the ideal $\mathfrak{a}$}, and we also say that $\mathfrak{a}$ \emph{belongs to the group} $\Psi$.

In any equation between numbers and functionals in $\Omega$ we may carry out all the substitutions of the group $\Phi$, leaving the quantities of the field $R$ unchanged, without the equation ceasing to hold. It follows that units, integral functionals, associated functionals, and functionals divisible by one another retain these properties when any of the substitutions of $\Phi$ is applied. We single out the following theorem:

1. \emph{If $\mathfrak{p}$ is a prime ideal, then all the ideals $\mathfrak{p} \mid \varphi$ conjugate to $\mathfrak{p}$ with respect to $R$ are also prime ideals. If $\mathfrak{a}$ is divisible by any power of $\mathfrak{p}$, then $\mathfrak{a} \mid \varphi$ is divisible by the same power of $\mathfrak{p} \mid \varphi$.}

If $\mathfrak{p}$ is a prime ideal in $\Omega$, there is one and only one natural prime number $p$ divisible by $\mathfrak{p}$.

If we decompose this number into its prime factors in $R$, one of these prime factors, which we denote by $\mathfrak{P}$, must be divisible by $\mathfrak{p}$.

Now if $\mathfrak{A}$ is any ideal in $R$ that is also divisible by $\mathfrak{p}$, the greatest common divisor of $\mathfrak{P}$ and $\mathfrak{A}$, which by \Go{\Here-s-2-139}{\S~139} is also in $R$, is divisible by $\mathfrak{p}$ and so is certainly not a unit. Thus $\mathfrak{P}$ and $\mathfrak{A}$ are not relatively prime, and consequently $\mathfrak{A}$ is divisible by the prime ideal $\mathfrak{P}$. If $\mathfrak{A}$ is also a prime ideal, then $\mathfrak{A}$ and $\mathfrak{P}$ must be identical. Taking theorem 1 into account, we have thus proved:

2. \emph{If $\mathfrak{p}$ is a prime ideal in $\Omega$, there is one and only one prime ideal $\mathfrak{P}$ in $R$ divisible by $\mathfrak{p}$, and every ideal in $R$ divisible by $\mathfrak{p}$ is also divisible by $\mathfrak{P}$. The prime ideal $\mathfrak{P}$ is also divisible by all the prime ideals $\mathfrak{p} \mid \varphi$ conjugate to $\mathfrak{p}$.}

The partial norm $\mathfrak{N}_R(\mathfrak{p})$ is divisible by $\mathfrak{p}$ and hence, as an ideal in $R$, by $\mathfrak{P}$. But by theorem 1 it cannot be divisible by any prime ideal in $R$ different from $\mathfrak{P}$\Sic{2x348}. For if $\mathfrak{P}'$ is any prime divisor of $\mathfrak{N}_R(\mathfrak{p})$, then $\mathfrak{P}'$ is divisible by at least one of the prime factors $\mathfrak{p} \mid \varphi$ and hence is equal to $\mathfrak{P}$. Consequently
\NFolio{2}{590}the partial norm of $\mathfrak{p}$ is a power of $\mathfrak{P}$. We set
\Weq{e-2-160-3}{3}{\mathfrak{N}_R(\mathfrak{p}) = \mathfrak{P}^f,}
and call $f$ the \emph{degree of $\mathfrak{p}$ with respect to the field} $R$.

The norm of $\mathfrak{P}$ in the field $R$ is likewise a power of $p$, which we will denote by $P$, so
\Weq{e-2-160-4}{4}{N_R(\mathfrak{P}) = P.}

Then by \Go{\Here-e-2-159-5}{\S~159, (5)}, the total norm of $\mathfrak{p}$\Sic{2x349} in the field $\Omega$ is
\Weq{e-2-160-5}{5}{N_\Omega(\mathfrak{p}) = P^f.}

If $\mathfrak{p}^g$ is the highest power of $\mathfrak{p}$ dividing $\mathfrak{P}$, then by theorem 1, $\mathfrak{P}$ is also divisible by the $g^{\text{th}}$ power of all the prime factors conjugate to $\mathfrak{p}$ and by no higher power. Now if $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \ldots,\Br  \mathfrak{p}_e$ are the \emph{distinct} prime ideals conjugate to $\mathfrak{p}$, then
\Weq{e-2-160-6}{6}{\mathfrak{P} = (\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^g.}
If we take the partial norm on both sides and, as before, denote the degree of the field $\Omega$ with respect to $R$ by $n$, so that the partial norm of $\mathfrak{P}$ is $\mathfrak{P}^n$, then by \Go{\Here-e-2-160-3}{(3)} we get
\Weq{e-2-160-7}{7}{n = efg.}
Thus the natural numbers $e, f, g$ are divisors of $n$.

If $\mathfrak{p}$ is carried by $\varphi_1$ to $\mathfrak{p}_1$, that is, if
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \varphi_1,\]
then $\mathfrak{p} = \mathfrak{p}_1 \,|\, \varphi_1^{-1}$, and if $\Psi$ is the group belonging to $\mathfrak{p}$, then for every substitution $\psi$ in $\Psi$ we also have
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \psi \varphi_1, \quad \mathfrak{p}_1 = \mathfrak{p}_1 \,|\, \varphi_1^{-1} \psi \varphi_1.\]

Conversely, if $\mathfrak{p}_1 \,|\, \varphi = \mathfrak{p}_1$, it follows that $\mathfrak{p} \,|\, \varphi_1 \varphi \varphi_1^{-1} = \mathfrak{p}$, that is, $\varphi_1 \varphi \varphi_1^{-1} = \psi$ or $\varphi = \varphi_1^{-1} \psi \varphi_1$.

Thus $\mathfrak{p}_1$ belongs to the group $\varphi_1^{-1} \Psi \varphi_1$, and if
\[\mathfrak{p}_1 = \mathfrak{p} \,|\, \varphi_1, \quad \mathfrak{p}_2 = \mathfrak{p} \,|\, \varphi_2, \ldots, \mathfrak{p}_e = \mathfrak{p} \,|\, \varphi_e,\]
then
\Weq{}{8}{\Phi = \Psi\varphi_1 + \Psi\varphi_2 + \cdots + \Psi\varphi_e.}
So $\Psi$ is a divisor of $\Phi$ of index $e$ and order $gf$.

\NextFolio{2}{591}\WSec{2}{161}{Primitive roots of the prime ideals.}{Primitive roots of the prime ideals.}
From formulas \Go{\Here-e-2-160-4}{(4)} and \Go{\Here-e-2-160-5}{(5) of the preceding section}, taking \Go{\Here-s-2-150}{\S~150} into account, we get, for every integer $\eta$ of the field $R$,
\[\eta^P \equiv \eta \pmod{\mathfrak{P}},\]
hence also
\Weq{e-2-161-1}{1}{\eta^P \equiv \eta \pmod{\mathfrak{p}},}
and for every number $\omega$ in $\mathfrak{o}$,
\Weq{}{2}{\omega^{P^f} \equiv \omega \pmod{\mathfrak{p}}.}

The number of incongruent integers modulo $\mathfrak{P}$ in $R$ is $P$, and the number of incongruent numbers modulo $\mathfrak{p}$ in $\Omega$ is $P^f$.

We showed earlier (\Go{\Here-s-2-150}{\S~150}) that for every prime ideal $\mathfrak{p}$ there are \emph{primitive roots} $\gamma$, that is, numbers in $\Omega$ that satisfy the congruence
\Weq{}{3}{\gamma^{P^f-1} \equiv 1 \pmod{\mathfrak{p}}}
and also have the property that no lower power with a positive exponent is congruent to unity. Then every integer in $\Omega$ not divisible by $\mathfrak{p}$ is congruent modulo $\mathfrak{p}$ to one and only one of the powers of $\gamma$:
\Weq{e-2-161-4}{4}{1, \gamma, \gamma^2, \ldots, \gamma^{P^f-2}.}

Every integer $\Theta$ in $\Omega$ satisfies an equation of at most the $n^{\text{th}}$ degree whose coefficients are integers in $R$.

This equation is also a congruence modulo $\mathfrak{p}$, and among all such congruences there will be one of the \emph{lowest possible degree},
\[F(\Theta) \equiv 0 \pmod{\mathfrak{p}},\]
in which we can also take the coefficient of the highest power of $\Theta$ to be 1. For if the leading coefficient (which is not divisible by $\mathfrak{p}$ and hence not by $\mathfrak{P}$) is $\eta_0$, we can always satisfy the congruence
\[\eta_0 \eta \equiv 1 \pmod{\mathfrak{P}}\]
with an integer $\eta$ in $R$, and then need only multiply the function $F$ by this $\eta$. We can
\NFolio{2}{592}thus, if $t$ is a variable, take the function $F$ in the form
\[F(t) = t^\nu + \alpha_1 t^{\nu-1} + \alpha_2 t^{\nu-2} + \cdots + \alpha_\nu,\]
whose coefficients $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_\nu$ are integers in $R$. We can then use division to determine, for any other integral function $F_1(t)$, the quotient $Q(t)$ and the remainder $\varphi(t)$ so that
\Weq{e-2-161-5}{5}{F_1(t) = Q(t) F(t) + \varphi(t),}
where
\Weq{e-2-161-6}{6}{\varphi(t) = \varrho_0 + \varrho_1 t + \cdots + \varrho_{\nu-1} t^{\nu-1}}
is a function of the $(\nu-1)^{\text{th}}$ degree with integral coefficients $\varrho$, uniquely determined by $F_1(t)$.

If we take the primitive root $\gamma$ for $\Theta$ and a power of $t$ for $F_1(t)$, it follows from \Go{\Here-e-2-161-4}{(4)}, \Go{\Here-e-2-161-5}{(5)}, and \Go{\Here-e-2-161-6}{(6)} that every number $\omega$ not divisible by $\mathfrak{p}$ satisfies a congruence
\Weq{e-2-161-7}{7}{\omega \equiv \varrho_0 + \varrho_1 \gamma + \cdots + \varrho_{\nu-1} \gamma^{\nu-1} \pmod{\mathfrak{p}}.}
And since the $\varrho$ can also be $= 0$, this holds for an $\omega$ divisible by $\mathfrak{p}$ as well.

The coefficients $\varrho$ in expression \Go{\Here-e-2-161-7}{(7)} are completely determined modulo $\mathfrak{P}$ by $\omega$ itself, since by our assumption $\gamma$ satisfies no congruence in $R$ of degree lower than the $\nu^{\text{th}}$ whose coefficients are not all divisible by $\mathfrak{P}$. Consequently, since each coefficient in \Go{\Here-e-2-161-7}{(7)} can take only $P$ incongruent values, there are $P^\nu$ incongruent numbers $\omega$ and no more, and it follows that $\nu = f$.

Now by repeatedly raising a congruence $F(\gamma) \equiv 0 \pmod{\mathfrak{p}}$ to powers, taking \Go{\Here-e-2-161-1}{(1)} into account, we get
\[F(\gamma^P) \equiv 0, \ F(\gamma^{P^2}) \equiv 0, \ldots \pmod{\mathfrak{p}},\]
and so we have proved the theorem (\Go{\Here-s-2-150}{\S~150}, 2):

\emph{A primitive root $\gamma$ of $\mathfrak{p}$ satisfies a congruence modulo $\mathfrak{p}$ in $R$ of the $f^{\text{th}}$ degree, and}
\[\gamma, \gamma^P, \gamma^{P^2}, \ldots, \gamma^{P^{f-1}}
\Sic{2x350}\]
\emph{are all its roots.}

We can also state this theorem as follows:

\emph{The product}
\Weq{}{8}{(t-\gamma)(t-\gamma^P) \ldots (t-\gamma^{P^{f-1}})}
\emph{is congruent modulo $\mathfrak{p}$ to an integral function $F(t)$ in $R$.}

\NextFolio{2}{593}\WSec{2}{162}{The partial fundamental ideal.}{The partial fundamental ideal.}
Let
\Weq{}{1}{\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_{mn}\omega_{mn}}
now be a basis form of $\mathfrak{o}$. There will then be certain substitutions $\chi$ in $\Phi$, always including the identity, that satisfy the congruence
\Weq{e-2-162-2}{2}{\tau \,|\, \chi \equiv \tau \pmod{\mathfrak{p}}.}
All these substitutions form a group $X$ contained in $\Phi$, which is also a divisor of the group $\Psi$ to which $\mathfrak{p}$ belongs. For we get from $\tau$ (by \Go{\Here-s-2-146}{\S~146}) a basis form of $\mathfrak{p}$ by replacing the variables $t$ by certain linear functions of new variables with rational integer coefficients. So if $\pi$ is such a basis form of $\mathfrak{p}$, it follows from \Go{\Here-e-2-162-2}{(2)} that $\pi \,|\, \chi$ is divisible by $\pi$ and hence that $\mathfrak{p} \,|\, \chi = \mathfrak{p}$ as well.

Now $\tau$ satisfies an equation of the $n^{\text{th}}$ degree, $f(t) = 0$, whose coefficients are integral functions in $R$ with variables $t_1, t_2 \ldots$, and if $t$ denotes a new variable and $\tau_1, \tau_2, \ldots, \tau_n$ are the forms conjugate to $\tau$ with respect to $R$, then
\Weq{}{3}{f(t, t_1, t_2, \ldots) = f(t) = (t-\tau_1)(t-\tau_2) \ldots (t-\tau_n).}

If we now raise repeatedly to the power $p$ and apply formula \Go{\Here-e-2-161-1}{(1) of \S~161} to the numerical coefficients of $f$, this gives
\Weq{e-2-162-4}{4}{f(t^P, t_1^P, t_2^P, \ldots) \equiv [f(t)]^P \equiv (t^P-\tau_1')(t^P-\tau_2') \ldots (t^P-\tau_n') \pmod{\mathfrak{p}},}
where $\tau_1', \tau_2', \ldots, \tau_n'$ are derived from $\tau_1, \tau_2, \ldots, \tau_n$ by replacing the variables $t_1, t_2, \ldots$ by $t_1^P, t_2^P, \ldots$.

If we now set $t = \tau$ in \Go{\Here-e-2-162-4}{(4)}, then $f(t)$ vanishes, and it follows that one of the factors of the last product must be divisible by $\mathfrak{p}$. We can express this by saying that there is a substitution $\psi_0$ in $\Phi$ that satisfies the condition
\Weq{e-2-162-5}{5}{\tau^P \equiv \tau' \,|\, \psi_0 \pmod{\mathfrak{p}}.}

We get all the integers in $\Omega$ from $\tau$ by substituting rational integers for the variables. If we then
\NFolio{2}{594}also apply Fermat's theorem for rational numbers, we see that congruences \Go{\Here-e-2-162-2}{(2)} and \Go{\Here-e-2-162-5}{(5)} are \emph{equivalent} to the following formulas, valid for \emph{every number} $\omega$ in $\mathfrak{o}$:
\Weq{e-2-162-6}{6}{\omega\mkern1mu|\mkern1mu\chi \equiv \omega,\quad \omega^P \equiv \omega\mkern1mu|\mkern1mu\psi_0 \pmod{\mathfrak{p}}.}

It follows from the second congruence \Go{\Here-e-2-162-6}{(6)} that whenever $\omega$ is divisible by $\mathfrak{p}$, $\omega\mkern1mu|\mkern1mu\psi_0$ must also be divisible by $\mathfrak{p}$. Consequently $\mathfrak{p}$ is divisible by $\mathfrak{p}\mkern1mu|\mkern1mu\psi_0$ and, as a prime ideal, is $= \mathfrak{p}\mkern1mu|\mkern1mu\psi_0$. It follows that $\psi_0$ is in the group $\Psi$.

Let $\gamma$ now denote a primitive root of $\mathfrak{p}$, and let us use the formula proved at the end of \Go{\Here-s-2-161}{\S~161},
\Weq{e-2-162-7}{7}{(t-\gamma)(t-\gamma^P)\ldots(t-\gamma^{P^{f-1}}) \equiv F(t) \pmod{\mathfrak{p}},\Sic{2x351}}
in which $F(t)$ is an integral function of $t$ in $R$.

It follows that
\[F(\gamma) \equiv 0 \pmod{\mathfrak{p}},\]
and if $\psi$ is any substitution from $\Psi$, then
\[F(\gamma\mkern1mu|\mkern1mu\psi) \equiv 0 \pmod{\mathfrak{p}}.\]

But this means that $\gamma\mkern1mu|\mkern1mu\psi$ must be congruent modulo $\mathfrak{p}$ to one of the powers of $\gamma$ in \Go{\Here-e-2-162-7}{(7)}, say
\Weq{e-2-162-8}{8}{\gamma^{P^\nu} \equiv \gamma\mkern1mu|\mkern1mu\psi \pmod{\mathfrak{p}}.}

Now every number $\omega$ in $\mathfrak{o}$ not divisible by $\mathfrak{p}$ is congruent to a power of $\gamma$, so raising \Go{\Here-e-2-162-8}{(8)} to that power gives
\Weq{}{9}{\omega^{P^\nu} \equiv \omega\mkern1mu|\mkern1mu\psi \pmod{\mathfrak{p}}.}
And this congruence plainly holds even when $\omega$ is divisible by $\mathfrak{p}$, and thus for \emph{all numbers} in $\mathfrak{o}$.

If we now apply the second congruence \Go{\Here-e-2-162-6}{(6)} $\nu$ times in succession, we get
\Weq{e-2-162-10}{10}{\omega^{P^\nu} \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu \pmod{\mathfrak{p}},}
hence
\Weq{e-2-162-11}{11}{\omega\mkern1mu|\mkern1mu\psi \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu \pmod{\mathfrak{p}},}
and if we replace $\omega$ by $\omega\mkern1mu|\mkern1mu\psi^{-1}$ or apply the substitution $\psi^{-1}$ to \Go{\Here-e-2-162-11}{(11)}, we get
\Weq{e-2-162-12}{12}{\omega \equiv \omega\mkern1mu|\mkern1mu\psi^{-1}\psi_0^\nu \equiv \omega\mkern1mu|\mkern1mu\psi_0^\nu\psi^{-1} \pmod{\mathfrak{p}}.}
Thus both $\psi^{-1}\psi_0^\nu$ and $\psi_0^\nu\psi^{-1}$ are in $X$,
\NFolio{2}{595}and it follows that every substitution $\psi$ from $\Psi$ \emph{lies in} \emph{one of the sets} (cosets)
\[X,\ X\psi_0,\ X\psi_0^2,\ \ldots.\]

If $\mathfrak{p}$ is of degree $f$ (with respect to $R$), then
\[\omega^{P^f} \equiv \omega \pmod{\mathfrak{p}},\]
and $P^f$ is the lowest power of $P$ with positive exponent for which this congruence holds for all $\omega$.

Thus if we set $\nu = f$ in \Go{\Here-e-2-162-10}{(10)}, it follows that $\psi_0^f$ is in $X$, but that no power of $\psi_0$ with a lower positive exponent has this property. The cosets
\[X,\ X\psi_0,\ X\psi_0^2,\ \ldots,\ X\psi_0^{f-1}\]
are therefore all distinct, and we get:
\Weq{e-2-162-13}{13}{\Psi = X + X\psi_0 + X\psi_0^2 + \cdots + X\psi_0^{f-1}.}

But by \Go{\Here-e-2-162-12}{(12)} the set of substitutions $\psi_0^\nu X$ is identical to $X\psi_0^\nu$ (for every $\nu$), so
\Weq{}{14}{\psi_0^\nu X = X\psi_0^\nu,}
from which it follows \emph{that $X$ is a normal divisor of $\Psi$}.

\emph{Since, as we saw above, $\Psi$ is of order $gf$, $X$ is of order $g$.}

Now in the group $X$ there are substitutions $\chi_1$, always including the identity, for which the congruence
\Weq{e-2-162-15}{15}{\tau\mkern1mu|\mkern1mu\chi_1 \equiv \tau \pmod{\mathfrak{p}^2}}
holds, and they form a group $X^{(1)}$ whose order we may denote by $g_1$.

\emph{We have to prove that $g_1$ is a power of $p$.} For if we denote by $\pi$ a prime functional divisible by $\mathfrak{p}$ and by $\alpha$ an integral functional, then \Go{\Here-e-2-162-15}{(15)} gives
\Weq{e-2-162-16}{16}{\tau\mkern1mu|\mkern1mu\chi_1 = \tau + \pi^2\alpha.}
And since by \Go{\Here-e-2-162-15}{(15)} we also have
\[\alpha\mkern1mu|\mkern1mu\chi_1 \equiv \alpha \pmod{\mathfrak{p}^2},\quad (\pi\mkern1mu|\mkern1mu\chi_1)^2 \equiv \pi^2 \pmod{\mathfrak{p}^3},\]
it follows from \Go{\Here-e-2-162-16}{(16)} that
\[\tau\mkern1mu|\mkern1mu\chi_1^2 \equiv \tau + 2\pi^2\alpha \pmod{\mathfrak{p}^3},\]
and in general, for every positive exponent $h$,
\[\tau\mkern1mu|\mkern1mu\chi_1^h \equiv \tau + h\pi^2\alpha \pmod{\mathfrak{p}^3}.\]

\NFolio{2}{596}Setting $h = p$ gives
\[\tau\mkern1mu|\mkern1mu\chi_1^p \equiv \tau \pmod{\mathfrak{p}^3},\]
and by the same reasoning we get from this, for every exponent $\nu$,
\Weq{e-2-162-17}{17}{\tau\mkern1mu|\mkern1mu\chi_1^{p^\nu} \equiv \tau \pmod{\mathfrak{p}^{\nu+2}}.}

To prove this formula in general, we use complete induction. We take \Go{\Here-e-2-162-17}{(17)} as proved and set
\[\tau\mkern1mu|\mkern1mu\chi_1^{p^\nu} = \tau + \pi^{\nu+2}\alpha;\]
then by repeated application we get
\[\begin{aligned}
\tau\mkern1mu|\mkern1mu\chi_1^{2p^\nu} &\equiv \tau + 2\pi^{\nu+2}\alpha \\
\tau\mkern1mu|\mkern1mu\chi_1^{3p^\nu} &\equiv \tau + 3\pi^{\nu+2}\alpha \pmod{\mathfrak{p}^{\nu+3}} \\
&\cdots\cdots\cdots\cdots \\
\tau\mkern1mu|\mkern1mu\chi_1^{p^{\nu+1}} &\equiv \tau + p\pi^{\nu+2}\alpha,
\end{aligned}\]
and thus formula \Go{\Here-e-2-162-17}{(17)} for $\nu + 1$.

Now we can always take $\nu$ so large that none of the differences
\[\tau - \tau_1,\ \tau - \tau_2,\ \tau - \tau_3,\ \ldots,\]
when $\tau$ is distinct from $\tau_1, \tau_2, \tau_3, \ldots$, is divisible by $\mathfrak{p}^{\nu+2}$\Sic{2x352}, and it then follows from \Go{\Here-e-2-162-17}{(17)} that $\chi_1^{p^\nu}$ must be the identity substitution. \emph{Thus the order of each element $\chi_1$ is a power of $p$, and consequently by the Cauchy–Sylow theorem (\Go{\Here-s-2-29}{\S~29}, I) no prime number other than $p$ can divide the order of $X^{(1)}$, as we wanted to prove.}

So if $g$ is not divisible by $p$, then $X^{(1)}$ is certainly the identity group.

We can go on in this way and form a group $X^{(2)}$ of order $g_2$ from the congruence
\[\tau\mkern1mu|\mkern1mu\chi_2 \equiv \tau \pmod{\mathfrak{p}^3}.\]
$X^{(2)}$ is a divisor of $X^{(1)}$, so $g_2$ is likewise a power of $p$, and we must eventually reach the identity group. It can also happen that several of the successive groups $X^{(1)}, X^{(2)}, \ldots$ are equal\footnote{Hilbert calls $\Psi$ the decomposition group, $X$ the inertia group, and $X^{(1)}$ the ramification group of the ideal $\mathfrak{p}$. The paper mentioned above also proves that $g_1$ is the highest power of $p$ dividing $g$, that $X^{(1)}$ is a normal divisor of $X$, and that the whole group $\Psi$ is metacyclic.}.

\NFolio{2}{597}We can now give the highest power of the prime ideal $\mathfrak{p}$ dividing the partial fundamental ideal $\mathfrak{G}_R$. For by \Go{\Here-s-2-159}{\S~159} this ideal is defined by the product
\[f'(\tau) = (\tau - \tau_1)(\tau - \tau_2)\ldots(\tau - \tau_{n-1}),\]
where $\tau_1, \tau_2, \ldots, \tau_{n-1}$ are the functionals other than $\tau$ among those conjugate to $\tau$. A factor of this product, $\tau - \tau\mkern1mu|\mkern1mu\varphi$, is divisible by $\mathfrak{p}$ if and only if $\varphi$ belongs to $X$. Since the identity substitution is excluded, it follows that $\mathfrak{G}$ contains the factor $\mathfrak{p}$ at least $g-1$ times.

But $\tau - \tau\mkern1mu|\mkern1mu\chi$ is divisible by $\mathfrak{p}^2$ if and only if $\chi$ belongs to $X^{(1)}$, so $\mathfrak{G}$ is divisible by $\mathfrak{p}^{g-1+g_1-1}$. We can go on in this way and find the exact power of $\mathfrak{p}$ contained in $\mathfrak{G}$. Its exponent is
\[(g-1) + (g_1-1) + (g_2-1) + \cdots.\]

Each of the numbers $g, g_1, g_2, \ldots$ is a divisor of the one before it, and $g_1, g_2, \ldots$ are powers of $p$, and the sequence continues until one of these numbers has become equal to 1. Thus the composition of the fundamental ideal $\mathfrak{G}$ is determined completely by the decomposition of the group $X$.

Moreover, the numbers $g, g_1, g_2, \ldots$ are the same for all the conjugate prime ideals $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \ldots,\Br  \mathfrak{p}_e$, and it follows that
\[\mathfrak{G} = \prod(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{g-1+g_1-1+g_2-1\cdots}, \Sic{2x353}\]
where the product sign ranges over the prime factors, taken in the field $\Omega$, of all prime numbers $p$. But of course we need only take into account the finitely many prime numbers $p$ for which $g > 1$.

The partial norm of the ideal $\mathfrak{G}$,
\[\mathfrak{D} = \mathfrak{N}_R(\mathfrak{G}) = \prod\, \mathfrak{P}^{ef(g-1+g_1-1+g_2-1+\cdots)},\]
is called the partial discriminant of the field $\Omega$ with respect to the field $R$. It is an ideal in the field $R$ which, when $R$ is the field of rational numbers, reduces to the fundamental number of the field $\Omega$, apart from a unit factor (\Go{\Here-s-2-158}{\S~158}).

\WSec{2}{163}{The ideals in the divisors of the field $\Omega$.}{The ideals in the divisors of the field Ω.}
If the group $\Phi$ of the field $\Omega$ has a divisor $\Phi'$, then a field $\Omega'$ \emph{belongs} to $\Phi'$; it is a divisor of $\Omega$ and
\NFolio{2}{598}in turn contains $R$ as a divisor. The numbers of $\Omega'$ are left unchanged by the substitutions $\Phi'$, and $\Phi'$ is the group of the field $\Omega$ with respect to $\Omega'$ (cf. Vol. I, \Go{\Here-s-1-155}{\S~155}). We denote the order of $\Phi'$, which is a divisor of $n$, by $n'$ and set
\Weq{e-2-163-1}{1}{n = m'\,n'.}

Then $n'$ is the degree of $\Omega$ with respect to $\Omega'$, and $m'$ is the degree of $\Omega'$ with respect to $R$.

Here we must bear in mind that although $\Omega$ is a normal field with respect to $\Omega'$ as well, $\Omega'$ will in general not be a normal field with respect to $R$.

We can now derive the prime ideals in the field $\Omega'$ entirely from those of $\Omega$.

If $\mathfrak{p}$ is any prime ideal in $\Omega$, there is \emph{one} and \emph{only one} prime ideal $\mathfrak{p}'$ in $\Omega'$\Sic{2x355} divisible by $\mathfrak{p}$, and as a divisor of $\mathfrak{P}$, $\mathfrak{p}'$ can be divisible only by ideals conjugate to $\mathfrak{p}$. As $\varphi'$ runs through the substitutions of $\Phi'$, $\mathfrak{p}'$, being left unchanged by $\varphi'$, is also divisible by $\mathfrak{p}\,|\,\varphi'$.

Thus if $\mathfrak{p}_1'$ is divisible by $\mathfrak{p}\,|\,\varphi_1$, it is also divisible by $\mathfrak{p}\,|\,\psi\,\varphi_1\,\varphi'$, where $\psi$ is any element of the group $\boldsymbol{\Psi}$ (\Go{\Here-s-2-162}{\S~162}).

So if $\varphi$ is any element of the set
\[\Phi_1 = \boldsymbol{\Psi}\,\varphi_1\,\Phi',\]
then $\mathfrak{p}_1'$ is divisible by $\mathfrak{p}\,|\,\varphi$. Thus the decomposition of the group that we set out in \Go{\Here-s-2-28}{\S~28} of this volume now comes into play.

If $\varphi_2$ is an element of $\Phi$ not in $\Phi_1$, then the set
\[\Phi_2 = \boldsymbol{\Psi}\,\varphi_2\,\Phi'\]
has no element at all in common with $\Phi_1$. If there is still an element $\varphi_3$ that occurs neither in $\Phi_1$ nor in $\Phi_2$, we likewise form
\[\Phi_3 = \boldsymbol{\Psi}\,\varphi_3\,\Phi'\]
and continue until the whole group $\Phi$ is exhausted. We get the decomposition
\Weq{}{2}{\Phi = \Phi_1 + \Phi_2 + \Phi_3 + \cdots + \Phi_{e'}.}

We can determine the order of one of these sets $\Phi_r$ by \Go{\Here-s-2-28}{\S~28}. It is the product of the order of $\Psi$\Sic{2x354} and the index in $\Phi'$ of the intersection $\Psi_r'$ of $\Phi'$ with $\Psi_r = \varphi_r^{-1}\boldsymbol{\Psi}\varphi_r$, or, what comes to the same thing, the product of the orders of $\boldsymbol{\Psi}$ and $\Phi'$, divided by the
\NFolio{2}{599}order $h_r$ of the intersection of $\Phi'$ and $\Psi_r$. Thus the order of $\Phi_r$ is $f g n' : h_r$.

If we now use $\varphi_r$ for all the elements of $\Phi_r$, then all the prime ideals $\mathfrak{p}\,|\,\varphi_r$ in $\Omega$ lead to the same prime ideal $\mathfrak{p}_r'$ in $\Omega'$. But we still have to show that two different sets $\Phi_1, \Phi_2$ lead to \emph{different} prime ideals $\mathfrak{p}_1', \mathfrak{p}_2'$.

First, it is clear that all the $\mathfrak{p}\,|\,\varphi_2$ are distinct from the $\mathfrak{p}\,|\,\varphi_1$. For if $\mathfrak{p}\,|\,\varphi_1 = \mathfrak{p}\,|\,\varphi_2$, then $\mathfrak{p} = \mathfrak{p}\,|\,\varphi_2\,\varphi_1^{-1}$ as well, so that $\varphi_2\,\varphi_1^{-1}$ lies in $\boldsymbol{\Psi}$ and hence $\varphi_2$ lies in $\boldsymbol{\Psi}\varphi_1$, that is, in $\Phi_1$, contrary to our assumption. We can therefore take an integer $\alpha$ in $\Omega$ that is divisible by $\mathfrak{p}\,|\,\varphi_1$ but by none of the ideals $\mathfrak{p}\,|\,\varphi_2$. Then none of the numbers $\alpha\,|\,\varphi'$ is divisible by $\mathfrak{p}\,|\,\varphi_2$ either, since otherwise $\mathfrak{p}\,|\,\varphi_1\,\varphi' = \mathfrak{p}\,|\,\varphi_2$, so that, contrary to our assumption, $\varphi_2$ would be in $\Phi_1$. The product $\alpha'$ of all the distinct $\alpha\,|\,\varphi'$, which is a number in $\Omega'$, is divisible by $\mathfrak{p}_1'$ but not by $\mathfrak{p}_2'$. Hence $\mathfrak{p}_1'$ is different from $\mathfrak{p}_2'$, and it follows that $e'$ \emph{distinct} prime ideals $\mathfrak{p}'$ divide $\mathfrak{P}$, and no more. We therefore set
\Weq{e-2-163-3}{3}{\mathfrak{P} = \mathfrak{p}_1'^{\,a_1}\,\mathfrak{p}_2'^{\,a_2}\cdots\mathfrak{p}_{e'}'^{\,a_{e'}},}
where the exponents $a_1, a_2, \ldots, a_{e'}$ are natural numbers still to be determined more precisely.

To decompose the prime ideals $\mathfrak{p}_r'$ in the field $\Omega$, we can now use the results of \Go{\Here-s-2-160}{\S~160}, 162, simply putting $\Omega'$ in place of $R$. If $X_r'$ denotes the intersection of $\Phi'$ with $X_r = \varphi_r^{-1}\,X\,\varphi_r$, then $X_r'$\Sic{2x356} is the set of all the substitutions of the group $\Phi'$\Sic{2x357} that satisfy the condition
\[\tau\,|\,\chi_r' \equiv \tau \pmod{\mathfrak{p}_r}.\]
So if we denote the order of $X_r'$ by $g_r$, then $\mathfrak{p}_r'$ is divisible by $\mathfrak{p}_r^{g_r}$ but by no higher power of $\mathfrak{p}_r$.

The intersection $\Psi_r'$ of $\Psi_r$ with $\Phi'$, whose order we have already denoted by $h_r$, is the set of all substitutions $\psi_r'$ in $\Phi'$ that satisfy the condition
\[\mathfrak{p}_r\,|\,\psi_r' = \mathfrak{p}_r,\]
and so if we decompose $\Phi'$ into the cosets
\Weq{}{4}{\Phi' = \Psi_r'\varphi_{r,1}' + \Psi_r'\varphi_{r,2}' + \cdots + \Psi_r'\varphi_{r,e_r}',\Sic{2x358}}
then
\Weq{}{5}{n' = e_r\,h_r.}

\NFolio{2}{600}Now if we set
\[\mathfrak{p}_{r,s} = \mathfrak{p}_r\,|\,\varphi_{r,s}',
\Sic{2x359}\]
then by \Go{\Here-e-2-160-6}{\S~160, (6)}, we have
\Weq{e-2-163-6}{6}{\mathfrak{p}_r' = (\mathfrak{p}_{r,1}\,\mathfrak{p}_{r,2}\cdots\mathfrak{p}_{r,e_r})^{g_r},}
and substituting \Go{\Here-e-2-163-6}{(6)} into \Go{\Here-e-2-163-3}{(3)} and comparing with \Go{\Here-e-2-160-6}{\S~160, (6)}, gives
\Weq{}{7}{g = a_r\,g_r, \quad e_1 + e_2 + \cdots + e_{e'} = e,}
which defines the exponents $a_r$.

The partial norm of $\mathfrak{p}_{r,s}$ taken with respect to the field $\Omega'$ is, by \Go{\Here-e-2-160-3}{\S~160, (3)}, \Go{\Here-e-2-160-7}{(7)},
\Weq{}{8}{\mathfrak{N}_{\Omega'}(\mathfrak{p}_{r,s}) = \mathfrak{p}_r'^{\,f_r},}
where $f_r$ is defined by the equation
\Weq{e-2-163-9}{9}{n' = e_r\,f_r\,g_r, \quad (h_r = f_r\,g_r).}

We will now decompose the group $\Phi$ into cosets of $\Phi'$ and set, for suitably chosen substitutions $\vartheta_1,\Br  \vartheta_2,\Br  \ldots,\Br  \vartheta_{m'}$ from $\Phi$,
\Weq{}{10}{\Phi = \Phi'\vartheta_1 + \Phi'\vartheta_2 + \cdots + \Phi'\vartheta_{m'},}
so that under the substitutions $\vartheta_1,\Br  \vartheta_2,\Br  \ldots,\Br  \vartheta_{m'}$ the field $\Omega'$ goes over into $m'$ conjugate fields (equal or distinct)
\[\Omega_1', \ \Omega_2', \ \ldots, \ \Omega_{m'}'.\]
The field $\Omega_t'$ then belongs to the group $\vartheta_t^{-1}\Phi'\vartheta_t$.

If under $\vartheta_t$ the ideals $\mathfrak{p}_r'$ and $\mathfrak{p}_{r,s}$ go over into $\mathfrak{p}_{r,t}'$ and $\mathfrak{p}_{r,s,t}$, then by \Go{\Here-e-2-160-6}{\S~160, (6)}, we have
\Weq{e-2-163-11}{11}{\mathfrak{p}_{r,t}' = (\mathfrak{p}_{r,1,t}\,\mathfrak{p}_{r,2,t}\cdots\mathfrak{p}_{r,e_r,t})^{g_r},}
and the product of all these ideals for $t = 1, 2, \ldots, m'$ is the partial norm, taken in the field $\Omega'$, of $\mathfrak{p}_r'$ with respect to the field $R$, which we denote by $\mathfrak{N}_R'(\mathfrak{p}_r')$. It must be a power of $\mathfrak{P}$, and we set
\Weq{e-2-163-12}{12}{\mathfrak{N}_R'(\mathfrak{p}_r') = \mathfrak{P}^{\,f_r'}.}

To find $f_r'$, we need only decompose $\mathfrak{P}$ in \Go{\Here-e-2-163-12}{(12)} into its prime factors $\mathfrak{p}$ by \Go{\Here-e-2-160-6}{\S~160, (6)}. This gives $e\,g\,f_r'$ prime factors $\mathfrak{p}$ in $\mathfrak{P}^{\,f_r'}$. If, on the other hand, we form the product of the $m'$ factors \Go{\Here-e-2-163-11}{(11)}, we get $g_r\,e_r\,m'$ such prime factors. Thus we have
\[e\,g\,f_r' = m'\,g_r\,e_r,\]
and hence by \Go{\Here-e-2-163-1}{(1)}, \Go{\Here-e-2-163-9}{(9)}, and \Go{\Here-e-2-160-7}{\S~160, (7)},
\Weq{}{13}{f = f_r\,f_r'.}

\UnitStart{c-2-20}{2}{Chapter 20. Quadratic fields.}{Volume II, Chapter 20}
\NextFolio{2}{601}\ChapterHead{Twentieth Chapter.}{Quadratic fields.}
\WSec{2}{164}{Basis of a quadratic field.}{Basis of a quadratic field.}
We will apply the results of the general theory of algebraic numbers to the special case of fields of the $2^{\text{nd}}$ degree, which are also called quadratic fields. A quadratic field $\Omega$ arises from an integral quadratic equation and is therefore derived from the field of rational numbers by adjunction of a square root $\sqrt{d}$. Here $d$ may be taken to be a positive or negative integer with no square divisor, and the single value $d = 1$ must be excluded. According as $d$ is positive or negative, we get a real or imaginary quadratic field.

We get the conjugate field by changing $\sqrt{d}$ to $-\sqrt{d}$ in all the numbers in $\Omega$. But this gives us no new field. Thus a quadratic field is an (absolute) normal field (\Go{\Here-s-2-160}{\S~160}).

The numbers of the field $\Omega$ are nothing other than the quadratic irrational numbers defined in \Go{\Here-s-1-122}{\S~122} of Vol. I; they are all contained in the form $x + y\sqrt{d}$, where $x$ and $y$ denote rational numbers, integral or fractional. Every irrational number $\omega$ of this field satisfies a quadratic equation
\Weq{e-2-164-1}{1}{c\,\omega^2 = a + b\,\omega,}
in which $a, b, c$ are rational integers with no common divisor, of which $c$ can be taken positive. We have called the combination
\Weq{}{2}{D = b^2 + 4\,a\,c}
\NFolio{2}{602}the discriminant of the number $\omega$. The ratio $D:d$ is the square of a rational integer. The two roots of \Go{\Here-e-2-164-1}{(1)} have the expression
\Weq{}{3}{\omega = \frac{b+\sqrt{D}}{2c}, \quad \omega' = \frac{b-\sqrt{D}}{2c}.}

If we set
\Weq{e-2-164-4}{4}{D = e^2 d,}
then
\Weq{}{5}{\omega = \frac{b+e\sqrt{d}}{2c}, \quad \omega' = \frac{b-e\sqrt{d}}{2c},}
and by \Go{\Here-e-2-164-1}{(1)} these are integers if and only if $c=1$.

Now $D\equiv 0$ or $\equiv 1 \pmod{4}$, so if $D$ is even it is divisible by 4; in this case $b$ is even, and since $d$ cannot be divisible by 4, $e$ must be even too.

But if $D$ is odd, then $b$ and $e$ are both odd. As \Go{\Here-e-2-164-4}{(4)} shows, however, this can happen only if $d\equiv 1 \pmod{4}$.

This gives us the following result:

1. \emph{If $d\equiv 2$ or $\equiv 3 \pmod{4}$, then the number}
\[\omega = x + y\sqrt{d}\]
\emph{is an integer if and only if the rational numbers $x, y$ are integers.} (Quadratic irrational numbers of the first kind, in Dirichlet's terminology.)

2. \emph{If $d\equiv 1 \pmod{4}$, then}
\[\omega = \frac{x+y\sqrt{d}}{2}\]
\emph{is an integer if and only if the rational numbers $x,y$ are either two even integers or two odd integers.} (Quadratic irrational numbers of the first or second kind, according as $e$ is even or odd.)

We can also put the latter result as follows:

3. \emph{If $d\equiv 1 \pmod{4}$, then}
\[\omega = x + y\,\frac{1+\sqrt{d}}{2}\]
\emph{is an integer if and only if the rational numbers $x$ and $y$ are integers.}

\NFolio{2}{603}This gives a basis of $\mathfrak{o}$:
\[\begin{aligned}
&\text{a)}\quad 1,\ \sqrt{d}, & d&\equiv 2 \text{ or } \equiv 3 \pmod{4},\\
&\text{b)}\quad 1,\ \frac{1+\sqrt{d}}{2}, & d&\equiv 1 \pmod{4}.
\end{aligned}\]

Thus if we set
\Weq{e-2-164-6}{6}{\begin{aligned}
\text{a)}\quad \Theta &= \sqrt{d}, & d &\equiv 2, 3 \pmod{4}\\
\text{b)}\quad \Theta &= \frac{1+\sqrt{d}}{2}, & d &\equiv 1 \pmod{4},
\end{aligned}}
then $1, \Theta$ is a basis of $\mathfrak{o}$.

So for the fundamental number, if $\Theta'$ is conjugate to $\Theta$, we get
\[\Delta = \left|\begin{array}{cc} 1, & \Theta \\ 1, & \Theta' \end{array}\right|^2 = (\Theta'-\Theta)^2,\]
and hence
\Weq{}{7}{\begin{aligned}
\text{a)}\quad \Delta &= 4d, & d &\equiv 2, 3 \pmod{4}\\
\text{b)}\quad \Delta &= d, & d &\equiv 1 \pmod{4},
\end{aligned}}
and
\Weq{e-2-164-8}{8}{\Theta - \Theta' = \sqrt{\Delta}.}

Thus the fundamental number is $\equiv 0$ or $\equiv 1 \pmod{4}$, and if it is divisible by 4 it must be $\equiv 8, 12 \pmod{16}$\footnote{A rational integer $\Delta$ congruent to 0 or to 1 modulo 4 was called a number of discriminant form by Kronecker. If $\Delta$ has the property that no square factor can be taken out leaving a number of discriminant form, then $\Delta$ is called a \emph{fundamental discriminant}. The fundamental number of a quadratic field is therefore always a \emph{fundamental discriminant}, and conversely every fundamental discriminant is the fundamental number of a quadratic field. Cf. H. Weber, Zahlentheoretische Untersuchungen aus dem Gebiete der elliptischen Functionen. I, II, III. Nachrichten der Gesellschaft der Wissenschaften zu Göttingen. 1893.}. It can therefore (in agreement with Minkowski's theorem) be neither $=\pm 1$ nor $=\pm 2$. The fundamental number of smallest absolute value is $\Delta = -3.$

\WSec{2}{165}{The prime ideals in $\Omega$.}{The prime ideals in Ω.}
Let $\varphi$ now denote any integral functional in $\Omega$. Following \Go{\Here-s-2-146}{\S~146} we will find a basis $\alpha_1, \alpha_2$ for $\varphi$, and with it the
\NFolio{2}{604}corresponding basis form $\alpha_1 t_1 + \alpha_2 t_2$, which is associated with $\varphi$. By \Go{\Here-e-2-146-3}{\S~146, (3)}, if $\omega_1, \omega_2$ is a basis of $\mathfrak{o}$, we have to find the integers $a_{1,1}, a_{1,2}, a_{2,2}$ so that $a_{1,1}, a_{2,2}$ are positive and as small as possible, and so that
\[\alpha_1 = a_{1,1}\omega_1, \quad \alpha_2 = a_{1,2}\omega_1 + a_{2,2}\omega_2\]
are divisible by $\varphi$. Thus setting $(\omega_1, \omega_2) = (1, \Theta)$ gives
\Weq{e-2-165-1}{1}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2} + a_{2,2}\Theta.}
So $a_{1,1}$ is the least positive rational number divisible by $\varphi$, and $a_{2,2}$ is the least positive number for which $a_{2,2}\Theta$ is congruent to a rational number modulo $\varphi$.

Let us apply this to the case in which $\varphi$ is a prime functional $\pi$. Here such a functional can only be of the first or second degree, according as its absolute norm is equal to $p$ or $=p^2$. Thus we distinguish the two cases:
\[\text{1)}\quad N_a(\pi) = p\]
or
\[\text{2)}\quad N_a(\pi) = p^2.\]

Since here $N(p) = p^2$, in the first case $p$ can be decomposed into two prime factors, while in the second case $p$ contains only one prime factor, that is, we can still treat $p$ as a prime number in the field $\Omega$ itself.

If we now find the basis \Go{\Here-e-2-165-1}{(1)} for $\varphi = \pi$, we get first $a_{1,1} = p$, and $a_{2,2}$ is the least positive rational integer for which the product $a_{2,2}\Theta$ is congruent modulo $\pi$ to a rational number. Now by \Go{\Here-s-2-150}{\S~150}, 3, the necessary and sufficient condition for this is
\[(a_{2,2}\Theta)^p \equiv a_{2,2}\Theta \pmod{\pi},\]
or, since by Fermat's theorem $a_{2,2}^p \equiv a_{2,2}$,
\Weq{}{2}{a_{2,2}(\Theta^p - \Theta) \equiv 0 \pmod{\pi}.}

So either $\Theta^p - \Theta \equiv 0$, in which case $a_{2,2} = 1$, or $\Theta^p - \Theta$ is not $\equiv 0$, in which case $a_{2,2} = p$.

In the first case $\Theta$, and thus every number $\omega$, is congruent to a rational number. So there are no more than $p$ incongruent numbers modulo $\pi$, and consequently (\Go{\Here-s-2-148}{\S~148}, 3) $p^f = p$, $f = 1$, that is, $p$ can be decomposed into two prime factors of the first degree.

\NFolio{2}{605}Conversely, in this case 1) the $p$ rational numbers $0, 1, 2, \ldots, p-1$ form a complete system of residues modulo $\pi$, so every number in $\mathfrak{o}$, and hence $\Theta$ too, is congruent to a rational number. Thus we have
\[\begin{aligned}
&\text{1)} & N_a(\pi) &= p, & a_{2,2} &= 1\\
&\text{2)} & N_a(\pi) &= p^2, & a_{2,2} &= p.
\end{aligned}\]

In the first case $a_{1,2}$ has to be determined from the condition
\Weq{}{3}{a_{1,2} + \Theta \equiv 0 \pmod{\pi};}
in the second we can take $a_{1,2} = 0$. The basis form of $\pi$, then, when $u, v$ are the variables, is
\[\begin{aligned}
&\text{1)} & \pi &= pu + (a_{1,2}+\Theta)v\\
&\text{2)} & \pi &= p(u+\Theta v),
\end{aligned}\]
from which we see that in case 2), as we expected, $\pi$ is a \emph{principal functional}.

To find the number $a_{1,2}$ in case 1), we form the norm of $a_{1,2}+\Theta$, which must be divisible by $p$. If $\Theta$ goes over into $\Theta'$ when the sign of $\sqrt{d}$ is changed, then by \Go{\Here-e-2-164-8}{\S~164, (8)}, $\Theta - \Theta' = \sqrt{\Delta}$, and for the norm of $a_{1,2}+\Theta$ we get, by \Go{\Here-e-2-164-6}{\S~164, (6)}, a), b):
\Weq{}{4}{N(a_{1,2}+\Theta) = (a_{1,2}+\Theta)(a_{1,2}+\Theta')}
\[\Tight {} = a_{1,2}^2 - d, \quad d\equiv 2, 3 \pmod{4}\]
\[\Tight {} = a_{1,2}^2 + a_{1,2} + \frac{1-d}{4}, \quad d\equiv 1 \pmod{4}.\]

If this number is divisible by $p$, then one of the two factors $a_{1,2}+\Theta$, $a_{1,2}+\Theta'$ is divisible by $\pi$. But since $\Theta' = -\Theta$ or $=1-\Theta$, so that
\[\begin{aligned}
&\text{a)} & a_{1,2} + \Theta' &= -(-a_{1,2}+\Theta)\\
&\text{b)} & a_{1,2} + \Theta' &= -(-a_{1,2}-1+\Theta),
\end{aligned}\]
we can always choose $a_{1,2}$ so that it is $a_{1,2}+\Theta$ that is divisible by $\pi$, and then $\Theta$ really is congruent to a rational number. Thus the necessary and sufficient condition for $p$ to contain two prime factors is that $a_{1,2}^2 - d$ or $a_{1,2}^2 + a_{1,2} + \frac14(1-d)$ can be made divisible by $p$ by choosing $a_{1,2}$ suitably. Multiplying by 4 turns these two conditions into
\[4a_{1,2}^2 - 4d \equiv 0, \quad (2a_{1,2}+1)^2 - d \equiv 0 \pmod{4p},\]
\NFolio{2}{606}and if we recall that the fundamental number $\Delta$ is equal to $4d$ in case a) and to $d$ in case b), then, setting
\Weq{}{5}{x = 2a_{1,2} \text{ or } {}= 2a_{1,2}+1,}
we get the following result:

1. \emph{The necessary and sufficient condition for $p$ to contain two prime factors is that the congruence}
\Weq{}{6}{x^2 \equiv \Delta \pmod{4p}}
\emph{can be satisfied by a rational integer $x$, or that the fundamental number $\Delta$ is a quadratic residue modulo $4p$.}

If we denote by $\pi, \pi'$ the two conjugate forms
\Weq{e-2-165-7}{7}{\pi = pu + (a_{1,2}+\Theta)v,\quad \pi' = pu + (a_{1,2}+\Theta')v,}
then multiplying gives
\Weq{}{8}{\pi\pi' = p\left(pu^2 + xuv + \frac{x^2-\Delta}{4p}v^2\right).}

Now here
\[pu^2 + xuv + \frac{x^2-\Delta}{4p}v^2\]
is a unit, because if $p$ does not divide $\Delta$, then $x$ is not divisible by $p$, and if $p$ divides $\Delta$, then $x$ is divisible by $p$ but $(x^2-\Delta):4p$\Sic{2x360} is not. For if $p$ is odd, then $p^2$ cannot divide $\Delta$; and if $p=2$ and $\Delta$ is divisible by 2, then $\Delta = 4d$, $d \equiv 2, 3 \pmod{4}$. But if we had
\[x^2 - \Delta \equiv 0 \pmod{16},\]
it would follow that
\[d \equiv \left(\frac{x}{2}\right)^2 \pmod{4},\]
whereas $\left(\dfrac{x}{2}\right)^2$, being a square, cannot be congruent to 2 or 3. Thus $p$ is decomposed into the two prime factors $\pi$ and $\pi'$.

The two factors $\pi$ and $\pi'$ of $p$ can also be associated with one another. This happens only if $\pi'$ and hence also $\pi - \pi'$ are divisible by $\pi$. But by \Go{\Here-e-2-165-7}{(7)} we have
\[\pi - \pi' = (\Theta - \Theta')v,\]
so
\[(\Theta - \Theta')^2 = \Delta\]
\NFolio{2}{607}must be divisible by $p$, and this condition is also sufficient.

2. \emph{Thus $p$ is associated with the square of a prime functional only if $p$ divides the fundamental number $\Delta$, in agreement with the general theorem (\Go{\Here-s-2-158}{\S~158}).}

\WSec{2}{166}{Functionals in the quadratic field and quadratic irrational numbers.}{Functionals in the quadratic field and quadratic irrational numbers.}
Now in our quadratic field we take any integral functional and construct its basis form
\[\varphi = \alpha_1 t_1 + \alpha_2 t_2,\]
finding $\alpha_1, \alpha_2$ as in \Go{\Here-s-2-165}{\S~165}:
\Weq{e-2-166-1}{1}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2} + a_{2,2}\Theta.}

Then by \Go{\Here-s-2-146}{\S~146} we have
\Weq{e-2-166-2}{2}{N_a(\varphi) = a_{1,1}a_{2,2}.}

If we write the form $\varphi$ as
\Weq{}{3}{\varphi = a_{1,1}t_1 + (a_{1,2}+a_{2,2}\Theta)t_2,}
and take its norm, we get
\Weq{}{4}{N(\varphi) = a_{1,1}^2 t_1^2 + [2a_{1,1}a_{1,2} + a_{1,1}a_{2,2}(\Theta+\Theta')]t_1 t_2 + t_2^2 N(\alpha_2),}
so by \Go{\Here-e-2-166-2}{(2)} the divisor of this form is $a_{1,1}a_{2,2}$.

So if we set
\Weq{e-2-166-5}{5}{\begin{aligned}
a_{1,1}^2 &= c\,a_{1,1}a_{2,2}\\
2a_{1,1}a_{1,2}+a_{1,1}a_{2,2}(\Theta+\Theta') &= b\,a_{1,1}a_{2,2}\\
N(\alpha_2) &= -a\,a_{1,1}a_{2,2},
\end{aligned}}
then $a, b, c$ are rational integers with no common divisor, and the quotient
\Weq{e-2-166-6}{6}{\frac{\alpha_2}{\alpha_1} = \omega}
is a root of the quadratic equation
\Weq{e-2-166-7}{7}{c\omega^2 = a + b\omega.}
Substituting for $a_{1,1}$ and $a_{1,2}$\Sic{2x361} in expressions \Go{\Here-e-2-166-1}{(1)} their values from \Go{\Here-e-2-166-5}{(5)}, we get
\Weq{e-2-166-8}{8}{\begin{aligned}
2\alpha_2 &= a_{2,2}(b+\Theta-\Theta')\\
\alpha_1 &= c\,a_{2,2}.
\end{aligned}}

\NFolio{2}{608}Now by \Go{\Here-e-2-164-8}{\S~164, (8)}, the difference $\Theta - \Theta'$ is equal to the square root of the fundamental number of $\Omega$, so from \Go{\Here-e-2-166-6}{(6)} and \Go{\Here-e-2-166-8}{(8)} we get
\Weq{}{9}{\omega = \frac{b+\sqrt{\Delta}}{2c}, \quad \Delta = b^2 + 4ac,}
where the sign of $\sqrt{\Delta}$ is determined by the assumption made in \Go{\Here-e-2-164-6}{\S~164, (6)}, about the sign of $\sqrt{d}$.

Thus $\omega$ is a \emph{quadratic irrational number} belonging to the discriminant $\Delta$, of the kind we considered in \Go{\Here-s-1-122}{\S~122} of Vol. I, and the form $\varphi$ can be expressed, on setting $a_{2,2}=e$, as follows:
\Weq{e-2-166-10}{10}{\varphi = ec(t_1+\omega t_2).}

Here $c$ is the least positive rational integer for which the product $c\omega$ is an integer, and every other rational integer $k$ for which the product $k\omega$ is an integer must be divisible by $c$.

The simplest way to see this is to put $\omega$, following \Go{\Here-s-2-164}{\S~164} and according as $b$ is even or odd, into one of the two forms
\Weq{e-2-166-11}{11}{\omega = \frac{1}{c}\left(\frac{b}{2}+\Theta\right), \quad \frac{1}{c}\left(\frac{b-1}{2}+\Theta\right).}
Since $1, \Theta$ is a basis of $\mathfrak{o}$, what we said follows.

On this we now base the proof of the converse: if $\omega$ denotes any quadratic irrational number belonging to the discriminant $\Delta$, $c$ is the least positive rational integer that makes $c\omega$ an integer, and $e$ is any positive rational integer, then
\Weq{e-2-166-12}{12}{\varphi = ec(t_1+\omega t_2)}
always represents a basis form.

For this we need only show that
\[\alpha_1 = ec, \quad \alpha_2 = ec\omega\]
is a basis of the functional $\varphi$ defined by \Go{\Here-e-2-166-12}{(12)}.

To do so, we first form the norm of $\varphi$ and get, by \Go{\Here-e-2-166-7}{(7)},
\Weq{}{13}{N(\varphi) = e^2 c(ct_1^2 + bt_1t_2 - at_2^2),}
and hence the absolute norm
\Weq{e-2-166-14}{14}{N_a(\varphi) = e^2 c.}

\NFolio{2}{609}Now if
\Weq{e-2-166-15}{15}{\alpha_1 = a_{1,1}, \quad \alpha_2 = a_{1,2}+a_{2,2}\Theta}
is a basis of $\varphi$, then on the other hand (by \Go{\Here-s-2-146}{\S~146})
\Weq{e-2-166-16}{16}{N_a(\varphi) = a_{1,1}a_{2,2},}
and $a_{1,1}$ is the least positive rational integer divisible by $\varphi$.

Now we can also show that this number is $= ec$, so $ec = a_{1,1}$ and, by \Go{\Here-e-2-166-14}{(14)} and \Go{\Here-e-2-166-16}{(16)}, $e = a_{2,2}$.

For if a rational integer $m$ is to be divisible by $\varphi$, then, with $\omega'$ conjugate to $\omega$, since
\[ct_1^2 + bt_1t_2 - at_2^2\]
is a unit functional,
\[\frac{m(ct_1^2+bt_1t_2-at_2^2)}{\varphi} = \frac{m}{e}(t_1+\omega' t_2)\]
must be an integral functional. Consequently
\[\frac{m}{e} \quad \text{and} \quad \frac{m}{e}\omega'\]
must be integers, so $m : e$ is a rational integer divisible by $c$, and $m$ therefore a rational integer divisible by $ec$. Since on the other hand $ec$ is divisible by $\varphi$, it follows that $ec$ is the least number that meets these requirements. It also follows that the integer $ec\omega$ is divisible by $\varphi$. For in \Go{\Here-e-2-166-12}{(12)}, $ec\omega$ is a coefficient of the integral function $\varphi$ and hence is divisible by $\varphi$ (\Go{\Here-s-2-142}{\S~142}).

If we express $\Theta$ in \Go{\Here-e-2-166-15}{(15)} in terms of $\omega$, then by \Go{\Here-e-2-166-11}{(11)} we get
\[\begin{aligned}
\alpha_2 &= a_{1,2} - \frac{eb}{2} + ec\omega, \quad b \text{ even}\\
&= a_{1,2} - \frac{e(b-1)}{2} + ec\omega, \quad b \text{ odd},
\end{aligned}\]
and so
\[a_{1,2} \equiv \frac{eb}{2} \quad \text{or} \quad \equiv \frac{e(b-1)}{2}\]
modulo $\varphi$, and hence, since both sides are rational, also modulo $a_{1,1}=ec$. Thus $a_{1,2}$ can be set equal to $\frac{1}{2}eb$ or $\frac{1}{2}e(b-1)$, and we get $\alpha_2 = ec\omega$, which is what we had to prove.

To sum up clearly what we have just proved, we can state the following theorems:

\NFolio{2}{610}1. \emph{If $\Omega$ is a quadratic field with fundamental number $\Delta$, and $\varphi$ is an integral functional in this field, then we can choose a quadratic irrational number belonging to the discriminant $\Delta$,}
\Weq{}{17}{\omega = \frac{b + \sqrt{\Delta}}{2c},}
\emph{and a positive rational integer $e$ so that}
\Weq{e-2-166-18}{18}{ec(t_1 + \omega t_2)}
\emph{is a basis form of $\varphi$. Conversely, if $\omega$ is any quadratic irrational number belonging to the discriminant $\Delta$, then the form \Go{\Here-e-2-166-18}{(18)} is always a basis form of a functional $\varphi$.}

\WSec{2}{167}{Equivalent functionals and equivalent numbers.}{Equivalent functionals and equivalent numbers.}
Now if $\omega, \omega_1$ are any two quadratic irrational numbers belonging to the discriminant $\Delta$, we get two basis forms
\Weq{}{1}{\begin{aligned} \varphi &= ec(t_1+\omega t_2)\\ \varphi_1 &= e_1c_1(t_1+\omega_1 t_2). \end{aligned}}

If the two numbers $\omega, \omega_1$ are equivalent in the sense in which we defined this notion in \Go{\Here-s-1-120}{\S~120} of Vol. I, then
\Weq{e-2-167-2}{2}{\omega_1 = \frac{p\omega+q}{r\omega+s},}
where $p,q,r,s$ are rational integers that satisfy the condition
\Weq{}{3}{ps - qr = \pm 1.}
If we then make substitution \Go{\Here-e-2-167-2}{(2)} in $\varphi_1$, it follows that
\[(r\omega+s)\varphi_1 = e_1c_1[st_1+qt_2+\omega(rt_1+pt_2)],\]
or, if we set
\Weq{e-2-167-4}{4}{u_1 = st_1+qt_2,\quad u_2 = rt_1+pt_2,}
that
\[(r\omega+s)\varphi_1 = e_1c_1(u_1+\omega u_2).\]

Now $ec(u_1+\omega u_2)$ is associated with $\varphi$ because \Go{\Here-e-2-167-4}{(4)} is an integral
\NFolio{2}{611}linear substitution with determinant $\pm 1$ (\Go{\Here-s-2-147}{\S~147}). Consequently the two forms
\[(r\omega+s)\,ec\,\varphi_1,\quad e_1c_1\varphi\]
are associated with one another, and this implies that the two forms $\varphi,\varphi_1$ are equivalent in the sense defined in \Go{\Here-s-2-152}{\S~152}. We have thus proved:

2. \emph{If the quadratic irrational numbers $\omega,\omega_1$ are equivalent, then the corresponding functionals $\varphi,\varphi_1$ are equivalent too.}

But we can also prove the converse:

3. \emph{If the functionals $\varphi,\varphi_1$ are equivalent, then the quadratic irrational numbers $\omega$ and $\omega_1$ are equivalent too.}

To prove this, we denote by $\psi$ a functional of the class reciprocal to the class of $\varphi$, so that $\varphi\psi$ is equivalent to a number. We can then set
\Weq{e-2-167-5}{5}{\varphi\psi = \varepsilon\xi,}
where $\varepsilon$ is a unit and $\xi$ is a \emph{number} in $\mathfrak{o}$. Here we can take $\varphi$ and $\psi$ both to be basis forms, and accordingly set
\Weq{e-2-167-6}{6}{\varphi = ec(t_1+t_2\omega),\quad \psi = e'c'(t_1+t_2\eta),}
where $e', c', \eta$ have the same meaning for $\psi$ as $e,c,\omega$ have for $\varphi$. As an abbreviation we set [\Go{\Here-e-2-166-14}{\S~166, (14)}]\Sic{2x362}:
\Weq{e-2-167-7}{7}{N_a(\varphi) = e^2c = P,\quad N_a(\psi) = e'^2c' = Q.}

If we write $\psi'$ for the form conjugate to $\psi$ and for the moment write the unit form as
\[c't_1^2 + b't_1t_2 - a't_2^2 = \varepsilon_1,\]
then multiplying \Go{\Here-e-2-167-5}{(5)} by $\psi'$ gives
\[Q\varepsilon_1\varphi = \varepsilon\xi\psi',\]
and hence
\Weq{}{8}{\frac{Q\varphi}{\xi} = \frac{\varepsilon}{\varepsilon_1}\psi' = \chi,}
where $\chi$ and $\psi'$ are associated. If we set
\Weq{e-2-167-9}{9}{\frac{Qec}{\xi} = \beta_1,\quad \frac{Qec\omega}{\xi} = \beta_2,}
\NFolio{2}{612}then
\[\chi = \frac{Q\varphi}{\xi} = \beta_1t_1+\beta_2t_2,\]
so $\beta_1,\beta_2$ are integers divisible by $\psi'$.

If we form the discriminant $\Delta(\beta_1,\beta_2)$ from \Go{\Here-e-2-167-9}{(9)}, we get
\Weq{}{10}{\Delta(\beta_1,\beta_2) = \begin{vmatrix}\beta_1, & \beta_2\\ \beta_1', & \beta_2'\end{vmatrix}^2 = \frac{e^4c^4Q^4}{(\xi\xi')^2}(\omega-\omega')^2.}

But \Go{\Here-e-2-167-5}{(5)} and \Go{\Here-e-2-167-7}{(7)} give
\[\xi\xi' = N(\xi) = PQ = e^2cQ,\]
and if we also set $\omega-\omega' = \dfrac{\sqrt{\Delta}}{c}$, we find
\Weq{}{11}{\Delta(\beta_1,\beta_2) = Q^2\Delta.}

By theorem 2 of \Go{\Here-s-2-147}{\S~147} it follows that $\beta_1,\beta_2$ form a basis of $\psi'$.

On the other hand, by \Go{\Here-e-2-167-6}{(6)} $e'c', e'c'\eta'$ is also a basis of $\psi'$, so we can choose rational integers $p,q,r,s$ so that
\Weq{e-2-167-12}{12}{\begin{aligned}
\beta_1 &= \frac{Qec}{\xi} = e'c'(r\eta'+s)\\
\beta_2 &= \frac{Qec}{\xi}\,\omega = e'c'(p\eta'+q),
\end{aligned}}
and at the same time
\Weq{}{13}{ps-qr = \pm 1.}

But division in \Go{\Here-e-2-167-12}{(12)} gives
\Weq{}{14}{\omega = \frac{p\eta'+q}{r\eta'+s},}
that is, $\omega$ is equivalent to $\eta'$.

If we now replace $\varphi$ by the equivalent form $\varphi_1$, an equation like \Go{\Here-e-2-167-5}{(5)} holds:
\[\varphi_1\psi = \varepsilon_1\xi_1,\]
where $\psi$ has not changed. Consequently $\omega_1$ is also equivalent to $\eta'$\Sic{2x363}, and so $\omega$ and $\omega_1$ are equivalent to one another. But this is the claim made in our theorem 3, which is thus proved.

Thus to every ideal class of the field $\Omega$ there corresponds a class of equivalent numbers $\omega$, and conversely, so we can add the theorem:

\NFolio{2}{613}4. \emph{The number of inequivalent irrational numbers of discriminant $\Delta$ is equal to the number of classes of forms in the field $\Omega$}\footnote{As noted at the end of \Go{\Here-s-1-128}{\S~128} of Vol. I about Gauss's theory of quadratic forms, the class number of quadratic forms by Gauss's definition does not always agree with the number of ideal classes of the field $\Omega$. To make them agree, in some cases one must divide each ideal class further into two classes. In our theory of equivalence of the numbers $\omega$, where proper and improper equivalence are not distinguished, this further division is unnecessary. Cf. Dirichlet-Dedekind, Zahlentheorie. 4th edition, pp.~578, 584.}\emph{.}

\WSec{2}{168}{Composition of the quadratic irrational numbers.}{Composition of the quadratic irrational numbers.}
In \Go{\Here-s-2-166}{\S~166} we saw that for every integral functional $\varphi$ in the field $\Omega$ we can find a certain quadratic irrational number $\omega$ of discriminant $\Delta$.

But now we still have to examine to what extent this number $\omega$ is determined by the field $\Omega$ and by the functional $\varphi$.

By \Go{\Here-e-2-166-1}{\S~166, (1)}, the basis of $\varphi$,
\Weq{e-2-168-1}{1}{\alpha_1 = a_{1,1},\quad \alpha_2 = a_{1,2}+a_{2,2}\Theta,}
is defined by taking $a_{1,1}$ to be the least positive rational integer divisible by $\varphi$. Then $a_{2,2}$ is determined by
\Weq{}{2}{N_a(\varphi) = a_{1,1}a_{2,2},}
so both numbers $a_{1,1},a_{2,2}$ are uniquely determined by $\varphi$. The question remains how far $a_{1,2}$, too, is determined. Now the number $a_{1,2}$ is given modulo $\varphi$ by the congruence $a_{1,2}+a_{2,2}\Theta\equiv 0$, and since $a_{1,2}$ must also be a rational integer, it is determined up to a multiple of $a_{1,1}$. But this multiple of $a_{1,1}$ is indeed arbitrary, since if $\alpha_1,\alpha_2$ is a basis of $\varphi$, then so is $\alpha_1,\alpha_2+k\alpha_1$ for every rational integer $k$.

Now since $\alpha_2:\alpha_1=\omega$ is the quadratic irrational number we are looking for, we have the theorem:

\NFolio{2}{614}5. \emph{To every integral functional of the field $\Omega$ there corresponds one and only one sequence of quadratic irrational numbers of discriminant $\Delta$. The numbers of this sequence differ by arbitrary rational integers and are therefore equivalent to one another. Associated forms lead to the same sequence.}

If $\varphi_1$, $\varphi_2$ denote two integral functionals in $\Omega$ and we set
\[\varphi_1 \varphi_2 = \varphi_3,\]
then for each of these three forms we can determine a quadratic irrational number, giving $\omega_1$, $\omega_2$, $\omega_3$, and $\omega_3$ is determined by $\omega_1$, $\omega_2$ up to an additive rational integer. We then say that $\omega_3$ is \emph{composed} or compounded from $\omega_1$ and $\omega_2$, and write symbolically
\Weq{}{3}{\omega_1 \omega_2 = \omega_3.}

If $\psi_1$ is equivalent to $\varphi_1$ and $\psi_2$ to $\varphi_2$, then by \Go{\Here-s-2-152}{\S~152} $\psi_1 \psi_2 = \psi_3$ is also equivalent to $\varphi_3$.

Now if $\eta_1$, $\eta_2$, $\eta_3$ are the irrational numbers belonging by theorem 5 to the forms $\psi_1$, $\psi_2$, $\psi_3$, then by theorem 3 of \Go{\Here-s-2-167}{\S~167} the numbers $\eta_1$, $\omega_1$; $\eta_2$, $\omega_2$; $\eta_3$, $\omega_3$ form three pairs of equivalent numbers, so we can state the following theorem:

6. \emph{If each element in a composition of quadratic irrational numbers is replaced by an equivalent number, the composed number changes into an equivalent one as well.}

This makes the classes of quadratic irrational numbers of a discriminant $\Delta$ into an Abelian group isomorphic to the group of ideal classes.

To actually find the number composed from two given numbers, we proceed as follows.

Let us denote the bases of the forms $\varphi_1$, $\varphi_2$, $\varphi_3$ constructed by \Go{\Here-e-2-168-1}{(1)} as follows:
\[\begin{array}{lll}
\varphi_1) & \alpha_1 = a_{1,1} & \alpha_2 = a_{1,2} + a_{2,2}\,\Theta \\
\varphi_2) & \beta_1 = b_{1,1} & \beta_2 = b_{1,2} + b_{2,2}\,\Theta \\
\varphi_3) & \gamma_1 = c_{1,1} & \gamma_2 = c_{1,2} + c_{2,2}\,\Theta,
\end{array}\]
so that
\[\omega_1 = \frac{\alpha_2}{\alpha_1}, \quad \omega_2 = \frac{\beta_2}{\beta_1}, \quad \omega_3 = \frac{\gamma_2}{\gamma_1}\]
\NFolio{2}{615}. Then $c_{1,1}$ is the least positive rational integer divisible by $\varphi_1 \varphi_2$, and it must in any event be a divisor of $a_{1,1} b_{1,1}$. If
\[a_{1,1} b_{1,1} = k\, c_{1,1},\]
where $k$ is a positive rational integer, then, because $N_a(\varphi_1)\, N_a(\varphi_2) = N_a(\varphi_3)$ must hold, we have
\[k\, a_{2,2} b_{2,2} = c_{2,2}.\]

We then find the last number $c_{1,2}$ from the congruence
\Weq{e-2-168-4}{4}{c_{1,2} + c_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1 \varphi_2}.}

If all we want is to find a representative of the composed class, the simplest way is as follows.

If $\varphi_1$ is given arbitrarily, we can (by \Go{\Here-s-2-152}{\S~152}, 6) choose $\varphi_2$ in its class so that it is relatively prime to $a_{1,1}$. Then $\varphi_1$ is also relatively prime to $\varphi_2$, and $b_{1,1}$ is relatively prime to $a_{1,1}$.

For if $a_{1,1}$ and $b_{1,1}$ have a greatest common divisor $d$, then it too is relatively prime to $\varphi_2$, and so $b_{1,1} : d$ is divisible by $\varphi_2$; but this contradicts, if $d > 1$, the definition of $b_{1,1}$. Conversely, it likewise follows that if $a_{1,1}$ and $b_{1,1}$ are relatively prime, then $\varphi_2$ is relatively prime to $a_{1,1}$. For if none of the rational prime factors of $b_{1,1}$ divides $a_{1,1}$, then none of the prime factors dividing $\varphi_2$ can divide $a_{1,1}$.

In this case, then, we have:
\Weq{}{5}{a_{1,1} b_{1,1} = c_{1,1}, \quad a_{2,2} b_{2,2} = c_{2,2}.}

Congruence \Go{\Here-e-2-168-4}{(4)} then becomes
\Weq{e-2-168-6}{6}{c_{1,2} + a_{2,2} b_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1 \varphi_2},}
and since
\[a_{1,2} + a_{2,2}\,\Theta \equiv 0 \pmod{\varphi_1}, \quad b_{1,2} + b_{2,2}\,\Theta \equiv 0 \pmod{\varphi_2},\]
\Go{\Here-e-2-168-6}{(6)} splits into the two congruences:
\[\begin{aligned}
c_{1,2} &\equiv b_{2,2} a_{1,2} \pmod{\varphi_1} \\
&\equiv a_{2,2} b_{1,2} \pmod{\varphi_2}.
\end{aligned}\]

But by \Go{\Here-s-2-138}{\S~138}, 13, these congruences are equivalent to the ordinary numerical congruences
\Weq{}{7}{\begin{aligned}
c_{1,2} &\equiv b_{2,2} a_{1,2} \pmod{a_{1,1}} \\
&\equiv a_{2,2} b_{1,2} \pmod{b_{1,1}},
\end{aligned}}
which determine $c_{1,2}$ modulo $c_{1,1}$.

\NFolio{2}{616}All that remains is to show how to choose $\varphi_2$ so that it meets the condition set here. Since two forms that differ from one another only by a numerical factor are equivalent, $\varphi_2$ is equivalent to
\[c_2\, (t_1 + \omega_2 t_2),\]
[\Go{\Here-e-2-166-10}{\S~166, (10)}], and if we take this form for $\varphi_2$, then $b_{1,1} = c_2$. But we can always choose $\omega_2$ from among the numbers equivalent to it so that $c_2$ is relatively prime to $a_{1,1}$, and then $a_{1,1}$ is relatively prime to $\varphi_2$ too.

For if we replace $\omega_2$ by
\[\frac{p\, \omega_2 + q}{r\, \omega_2 + s}, \quad p s - q r = \pm 1,\]
then by Vol. I, \Go{\Here-e-1-122-13}{\S~122, (13)}, $c_2$ goes over into
\[c_2' = -a_2 r^2 + b_2 r s + c_2 s^2,\]
and now we can choose the rational integers $r, s$ so that they are coprime and so that $c_2'$ is not divisible by any of the given prime numbers.

For let $n$ be such a prime number. If $n$ divides $a_2$ and $c_2$, and hence does not divide $b_2$, take $r$ and $s$ both not divisible by $n$; if $n$ does not divide $a_2$, take $s$ divisible by $n$ and $r$ not divisible by $n$; and if $n$ does not divide $c_2$, take $r$ divisible by $n$ and $s$ not divisible by $n$. (If neither $a_2$ nor $c_2$ is divisible by $n$, we can choose between the last two assumptions.) These requirements are compatible for any given distinct prime numbers $n$, and then we can determine $p, q$ from the condition $p s - q r = \pm 1$.

We have derived these laws of composition of quadratic irrational numbers here only on the assumption that the discriminant is also the fundamental number of a quadratic field, that is, that $\Delta$ is a fundamental discriminant. But with slight modifications the same laws hold in general as well\footnote{Gauss, Disquisitiones arithm., Art.~234 ff. Dirichlet-Dedekind, Zahlentheorie. 4th edition, \S~187.}.

\UnitStart{c-2-21}{2}{Chapter 21. Cyclotomic fields.}{Volume II, Chapter 21}
\NextFolio{2}{617}\ChapterHead{Twenty-first Chapter.}{Cyclotomic fields.}
\WSec{2}{169}{Decomposition of the prime $q$ into prime factors in the cyclotomic field $\Omega_{q^{\varkappa}}$.}{Decomposition of the prime q into prime factors in the cyclotomic field Ωqκ.}
We make a second application of the general theory of algebraic numbers to cyclotomic fields, and thus gain the means to bring the theory of Abelian number fields as a whole to a satisfying conclusion.

The considerations we must take up first apply, with small changes, to any full cyclotomic field (\Go{\Here-s-2-18}{\S~18}). For simplicity, however, we restrict ourselves here to the case in which the order of the root of unity is a prime power, which is enough for the intended application.

Let $q$ be a natural prime number (2 included), and let
\Weq{}{1}{m = q^{\varkappa}}
be a power of $q$ whose positive exponent $\varkappa$ is assumed to be greater than 1 for $q=2$.

Let $r$ further be a primitive $m^{\text{th}}$ root of unity and $\Omega_m$ the full cyclotomic field for the exponent $m$, whose degree is
\Weq{}{2}{\mu = \varphi(m) = q^{\varkappa-1}(q-1)}
(Vol. I, \Go{\Here-s-1-134}{\S~134}).

Throughout we write $n$ for the $\mu$ numbers in a complete system of residues modulo $m$, excluding the numbers divisible by $q$. Then the $\mu$ numbers $r^n$ are the roots of the irreducible equation of the $\mu^{\text{th}}$ degree $f(x)=0$, where we set
\Weq{e-2-169-3}{3}{f(x) = \dfrac{x^m-1}{x^{\frac{m}{q}}-1} = x^{q^{\varkappa-1}(q-1)} + x^{q^{\varkappa-1}(q-2)} + \cdots + 1.}
\NFolio{2}{618}Thus $r$ is an \emph{integer} in $\Omega_m$, and its norm is $=+1$; consequently $r$ is a unit.

$\Omega_m$ is a normal field that is carried into itself by the $\mu$ substitutions
\[s_n = (r, r^n).\]

These $\mu$ substitutions $s_n$ form an Abelian group $\mathfrak{N}$, which is the Galois group of the field $\Omega_m$. It is isomorphic to the group, also to be denoted by $\mathfrak{N}$, of the number classes $n$ taken modulo $m$ (\Go{\Here-s-2-16}{\S~16}).

The function $f(x)$ can be decomposed into the $\mu$ factors $x - r^n$, so we set
\Weq{}{4}{f(x) = \prod\limits^{n} (x - r^n).}

Setting $x=1$ in this formula and noting that [by \Go{\Here-e-2-169-3}{(3)}] $f(1) = q$, we find
\Weq{e-2-169-5}{5}{q = \prod\limits^{n} (1 - r^n).}

But the numbers
\Weq{e-2-169-6}{6}{\sigma_n = 1 - r^n, \quad \sigma = 1 - r}
are integers in the field $\Omega_m$, and formula \Go{\Here-e-2-169-5}{(5)} shows to begin with \emph{that $q$ can be decomposed in the field $\Omega_m$ into $\mu$ factors $\sigma_n$}.

We first prove that the $\mu$ numbers $\sigma_n$ are associated with one another. If $n, n'$ are two numbers not divisible by $q$, we can choose a natural number $a$ so that
\[n' \equiv a n \pmod{m}.\]
But then
\[\frac{\sigma_{n'}}{\sigma_n} = \frac{1 - r^{an}}{1 - r^n} = 1 + r^n + r^{2n} + \cdots + r^{(a-1)n}\]
is an integer, so $\sigma_{n'}$ is divisible by $\sigma_n$. Since we can interchange $n$ and $n'$ here, $\sigma_n$ is also divisible by $\sigma_{n'}$, and the two numbers are therefore associated (\Go{\Here-s-2-138}{\S~138}). Hence if $\varepsilon$ denotes a unit, then by \Go{\Here-e-2-169-5}{(5)}
\Weq{e-2-169-7}{7}{q = \varepsilon \sigma^{\mu}, \quad N(\sigma) = q.}

The natural prime number $q$ is therefore associated with the $\mu^{\text{th}}$ power of an integer $\sigma$ in the field $\Omega_m$. But this number $\sigma$ is still a prime number in the field $\Omega_m$ itself, and one of the first degree. For if $\sigma$ has any divisor $\sigma'$, the norm of $\sigma'$ must be a divisor of the norm of $\sigma$, so if $\sigma'$ is not a
\NFolio{2}{619}unit, then $N(\sigma') = q$. Consequently the norm of $\sigma : \sigma'$ is equal to 1, that is, $\sigma : \sigma'$ is a unit and $\sigma$ is associated with $\sigma'$. We therefore have the first theorem:

I. \emph{The natural prime number $q$ is associated in the full cyclotomic field $\Omega_m$ with the $\mu^{\text{th}}$ power of a prime factor of the first degree.}

If we denote by $m_1$ a divisor of $m$ less than $m$ and greater than 1, and set
\Weq{}{8}{m = m_1 m_2,}
so that $m_1$ and $m_2$ are themselves powers of $q$, we get the decomposition
\[(-1)^{m_1-1}(x^{m_1}-1) = (x-1)(xr^{m_2}-1)(xr^{2m_2}-1)\ldots(xr^{(m_1-1)m_2}-1).
\Sic{2x364}\]
Setting $x = r$ in it gives, by \Go{\Here-e-2-169-6}{(6)},
\Weq{e-2-169-9}{9}{r^{m_1} - 1 = -1\prod\limits_{0,\,m_1-1}^{s}\sigma_{1+sm_2},\Sic{2x365}}
and hence, since $\mu$ is always even,
\Weq{e-2-169-10}{10}{N(r^{m_1}-1) = q^{m_1}.}

From this it is easy to form the discriminant $\Delta$ of equation \Go{\Here-e-2-169-3}{(3)}, which by Vol. I, \Go{\Here-s-1-47}{\S~47}, has the expression
\[\Delta = (-1)^{\frac{\mu(\mu-1)}{2}} N f'(r).\]

For by \Go{\Here-e-2-169-3}{(3)} we have
\[f'(r) = \dfrac{m\,r^{m-1}}{r^{\frac{m}{q}} - 1},\]
so, since the norm of $r$ is 1,
\[N f'(r) = \dfrac{m^{\mu}}{q^{\frac{m}{q}}},\]
and therefore (since $\mu$ is always even)
\Weq{}{11}{\Delta = (-1)^{\frac{\mu}{2}} q^{q^{\varkappa-1}[\varkappa(q-1)-1]}.}

Thus the discriminant $\Delta$ is a power of $q$, apart from its sign.

\NextFolio{2}{620}\WSec{2}{170}{Minimal basis of the field $\Omega_m$.}{Minimal basis of the field Ωm.}
The theorems proved in the preceding section lead us to the following theorem:

II. \emph{The numbers}
\Weq{e-2-170-1}{1}{1, r, r^2, \ldots, r^{\mu-1}}
\emph{form a basis of the system $\mathfrak{o}$ of integers in $\Omega_m$.}

To show this, by \Go{\Here-s-2-145}{\S~145} it suffices to prove that the integer in $\Omega_m$
\Weq{e-2-170-2}{2}{\omega = x_0 + x_1 r + x_2 r^2 + \cdots + x_{\mu-1} r^{\mu-1},}
where $x_0, x_1, \ldots, x_{\mu-1}$ are rational integers, can be divisible by a rational prime number $p$ only if the numbers $x_0, x_1, \ldots, x_{\mu-1}$ are all divisible by $p$.

So suppose $\omega$ is divisible by $p$. Then all the numbers $\omega_n$ that result from $\omega$ by one of the $\mu$ substitutions $(r, r^n)$ are divisible by $p$ as well, and thus we get from \Go{\Here-e-2-170-2}{(2)} a system of $\mu$ equations that are linear in the $x_i$:
\Weq{e-2-170-3}{3}{\omega_n = x_0 + x_1 r^n + x_2 r^{2n} + \cdots + x_{\mu-1} r^{(\mu-1)n}.}

But by Vol. I, \Go{\Here-s-1-46}{\S~46}, the determinant of this system, that is, the determinant formed from the $\mu$ rows
\[1, r^n, r^{2n}, \ldots, r^{(\mu-1)n},\]
is equal to the square root $\sqrt{\Delta}$. So when we solve the system of equations \Go{\Here-e-2-170-3}{(3)}, we find that all the rational numbers $\Delta x_i$ must be divisible by $p$.

Now if $p$ is not $=q$, then $\Delta$ is not divisible by $p$, and all the $x_i$ must be divisible by $p$.

But if $p = q$, we set
\[f(t) = x_0 + x_1 t + x_2 t^2 + \cdots + x_{\mu-1} t^{\mu-1},\]
so that $\omega_n = f(r^n)$, and substitute $r = 1 - \sigma$ there [\Go{\Here-e-2-169-6}{\S~169, (6)}]. By the Taylor expansion we then have
\Weq{e-2-170-4}{4}{\begin{aligned}
\omega &= f(1-\sigma) = f(1) - \sigma f'(1) + \dfrac{\sigma^2}{1\cdot 2} f''(1) - \cdots\\
&\qquad - \dfrac{\sigma^{\mu-1}}{\Pi(\mu-1)} f^{(\mu-1)}(1).
\end{aligned}}
\NFolio{2}{621}The coefficients here,
\[f(1), f'(1), \tfrac12 f''(1), \cdots, \dfrac{1}{\Pi(\mu-1)} f^{(\mu-1)}(1),\]
are rational integers, namely
\Weq{e-2-170-5}{5}{\begin{aligned}
\dfrac{1}{\Pi(\mu-1)} f^{(\mu-1)}(1) &= x_{\mu-1} \\[6pt]
\dfrac{1}{\Pi(\mu-2)} f^{(\mu-2)}(1) &= x_{\mu-2}+(\mu-1)x_{\mu-1} \\[6pt]
\dfrac{1}{\Pi(\mu-3)} f^{(\mu-3)}(1) &= x_{\mu-3}+(\mu-2)x_{\mu-2}+\dfrac{(\mu-1)(\mu-2)}{1\cdot 2}x_{\mu-1}\\[6pt]
\cdots\cdots\cdots &\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\[6pt]
f(1) &= x_0+x_1+\cdots\cdots\cdots\cdots+x_{\mu-1}.
\end{aligned}}

Now since $\omega$ is divisible by $q$ and hence by $\sigma^\mu$, it follows from \Go{\Here-e-2-170-4}{(4)} that $f(1)$ must be divisible by $q$. But since $\mu>1$ and hence $q:\sigma$ is still divisible by $\sigma$, it follows that
\[f'(1) - \dfrac{\sigma}{1\cdot 2} f''(1) \ldots\]
is also divisible by $\sigma$, and consequently that $f'(1)$ is divisible by $q$. Continuing this argument, we find that all the rational numbers \Go{\Here-e-2-170-5}{(5)} are divisible by $q$, and consequently the $x_{\mu-1}, x_{\mu-2}, \ldots, x_0$ are divisible by $q$ as well. That completes the proof of theorem II.

Instead of the sequence \Go{\Here-e-2-170-1}{(1)}, we can also take as a basis of $\mathfrak{o}$ any sequence of $\mu$ consecutive powers of $r$,
\Weq{}{6}{r^a, r^{a+1}, r^{a+2}, \ldots, r^{a+\mu-1},}
which we get by multiplying all the terms of \Go{\Here-e-2-170-1}{(1)} by $r^a$.

This follows because $r^{\pm a}$ are integers, so $\omega$ and $r^a\omega$ are always both integers or both fractional numbers.

For example, the numbers
\Weq{e-2-170-7}{7}{r^{-\frac12\mu+1}, r^{-\frac12\mu+2}, \ldots, r^{-1}, 1, r, r^2, \ldots, r^{\frac12\mu}}
form a basis of $\mathfrak{o}$.

This also determines the fundamental number $\Delta$ of the field $\Omega_m$. By the general definition (\Go{\Here-s-2-145}{\S~145}) it is equal to the discriminant
\[\Delta(1, r, r^2, \ldots, r^{\mu-1}),\]
that is, to the discriminant of the cyclotomic equation found in \Go{\Here-s-2-169}{\S~169}.

\NextFolio{2}{622}\WSec{2}{171}{The prime ideals in the field $\Omega_m$.}{The prime ideals in the field Ωm.}
We saw in \Go{\Here-s-2-169}{\S~169}\Sic{2x367} that the natural prime $q$ is the $\mu^{\text{th}}$ power of a prime $\sigma$ in the field $\Omega_m$.

So to find all the prime ideals in the field $\Omega_m$, we still have to factor every natural prime $p$ different from $q$ into prime factors and pick out those that are not associated with one another.

The basis for this investigation is provided by the theorems of \Go{\Here-s-2-162}{\S~162}, with the field denoted there by $R$ replaced by the field of rational numbers.

Each number $\omega$ of the field $\Omega_m$ is taken by one of the $\mu$ substitutions
\[s_n = (r, r^n)\]
to a definite other number $\omega_n$, which is likewise in $\Omega_m$. If
\Weq{}{1}{\omega = \omega_1 = a_0 + a_1 r + a_2 r^2 + \cdots + a_{\mu-1} r^{\mu-1},}
then
\Weq{e-2-171-2}{2}{\omega_n = a_0 + a_1 r^n + a_2 r^{2n} + \cdots + a_{\mu-1} r^{(\mu-1)n}.}

If one of these numbers $\omega_n$ is an integer, as we will now assume, then so are all the others, and this happens if and only if the rational numbers $a_0, a_1, \ldots, a_{\mu-1}$ are integers.

If $h, k$ are any two exponents, then
\[r^h - r^k = r^k(r^{h-k} - 1),\]
and by \Go{\Here-e-2-169-9}{\S~169, (9)} this is associated with a power of $\sigma$. Thus, if $\mathfrak{p}$ denotes a prime ideal dividing $p$, it is not divisible by $\mathfrak{p}$ unless $h \equiv k \pmod{m}$. It follows that two numbers $\omega_h, \omega_k$ can be congruent modulo $\mathfrak{p}$ only when $h \equiv k \pmod{m}$, and hence that the group $X$ of \Go{\Here-s-2-162}{\S~162}, which satisfies the condition
\[\omega\,|\,\chi \equiv \omega \pmod{\mathfrak{p}},\]
contains only the \emph{identity substitution}. But then $g = 1$, that is, \emph{$p$ is not divisible by the square of any prime ideal}.

\NFolio{2}{623}If we form the $p^{\text{th}}$ power of $\omega$ from \Go{\Here-e-2-171-2}{(2)} and use Fermat's theorem for rational numbers $[a_0^p \equiv a_0 \pmod{p}]$, we get
\[\omega^p \equiv a_0 + a_1 r^p + a_2 r^{2p} + \cdots + a_{\mu-1} r^{(\mu-1)p} \pmod{p},\]
or, by \Go{\Here-e-2-171-2}{(2)},
\Weq{e-2-171-3}{3}{\omega^p \equiv \omega_p \pmod{p}.}

This determines the group $\Psi$ to which the ideal $\mathfrak{p}$ belongs. For by \Go{\Here-e-2-171-3}{(3)} we also have
\[\omega^p \equiv \omega_p \pmod{\mathfrak{p}},\]
so $\psi_0 = (r, r^p)$, and by \Go{\Here-e-2-162-13}{\S~162, (13)} the group $\Psi$ consists of the powers of this substitution, so far as they are distinct.

So if $f$ is the least positive exponent for which
\Weq{}{4}{p^f \equiv 1 \pmod{m},}
that is, if $p$ belongs to the exponent $f$ modulo $m$, then
\Weq{}{5}{\Psi = (r,r), (r,r^p), (r,r^{p^2}), \ldots (r,r^{p^{f-1}})}
and the group is of the $f^{\text{th}}$ order. Accordingly, $\mathfrak{p}$ too is a prime ideal of the $f^{\text{th}}$ degree, and
\Weq{}{6}{N(\mathfrak{p}) = p^f.}

The number $e$ of distinct conjugate prime factors of $p$\Sic{2x368} is $\mu : f$, so we have the theorem:

III. \emph{If $p$ is a prime different from $q$ that belongs to the exponent $f$ modulo $m$, and if $\mu = \varphi(m) = ef$, then $p$ splits in $\Omega_m$ into $e$ distinct conjugate prime factors of the $f^{\text{th}}$ degree.}

\WSec{2}{172}{The conjugate prime ideals.}{The conjugate prime ideals.}
We still have to look a little more closely at how to form the conjugate prime factors $\mathfrak{p}_n$ of a prime $p$ different from $q$. By the theorem just proved, $p$ splits in $\Omega_m$ into $e$ distinct prime factors when
\Weq{e-2-172-1}{1}{\varphi(m) = ef}
and $f$ is the least positive exponent for which
\Weq{e-2-172-2}{2}{p^f \equiv 1 \pmod{m}.}

\NFolio{2}{624}The group $\Psi$ is isomorphic to a group of rational integers taken modulo $m$ and contained in $\mathfrak{N}$ (\Go{\Here-s-2-169}{\S~169}). We denote it by $\mathfrak{A}$. It consists of all numbers $a$ satisfying a congruence
\Weq{}{3}{a \equiv p^h \pmod{m},}
so we can represent it symbolically by
\Weq{}{4}{\mathfrak{A} \equiv p^h \pmod{m},}
where $h$ denotes an arbitrary integer exponent (cf. \Go{\Here-s-2-18}{\S~18}).

By choosing the numbers $\xi_1, \xi_2, \ldots, \xi_e$ suitably from $\mathfrak{N}$, we can therefore write
\Weq{e-2-172-5}{5}{\mathfrak{N} = \mathfrak{A}\xi_1 + \mathfrak{A}\xi_2 + \mathfrak{A}\xi_3 + \cdots + \mathfrak{A}\xi_e;\Sic{2x369}}
to each of these cosets there corresponds one of the conjugate functionals $\mathfrak{p}_{\xi_1},\Br  \mathfrak{p}_{\xi_2},\Br  \ldots,\Br  \mathfrak{p}_{\xi_e}$, which are all distinct and whose product is associated with $p$.

So we set
\Weq{}{6}{p = \mathfrak{p}_{\xi_1} \mathfrak{p}_{\xi_2} \ldots \mathfrak{p}_{\xi_e}.}

But to describe more precisely the system of numbers
\Weq{}{7}{\xi_1, \xi_2, \ldots, \xi_e,}
that chiefly concerns us, we note that we can take any system of $e$ numbers from the group $\mathfrak{N}$, provided no two of them, $\xi, \xi'$, satisfy a congruence
\[\xi'\xi^{-1} \equiv p^h \pmod{m}.\]

To find such a system of numbers, it helps to treat the case of odd $m$ separately from the one in which $m$ is a power of 2.

1. If, to begin with, $m = q^{\varkappa}$ is odd, we take a primitive root $g$ of $m$ (\Go{\Here-s-2-14}{\S~14}) and set
\Weq{e-2-172-8}{8}{p \equiv g^{\gamma} \pmod{m}.}

Now $f$ is [by \Go{\Here-e-2-172-1}{(1)}, \Go{\Here-e-2-172-2}{(2)}] the least positive number that satisfies the condition
\[\gamma f \equiv 0 \pmod{\mu}.\]
Consequently $e$ is the greatest common divisor of $\mu$ and $\gamma$, and a number $n \equiv g^{\lambda}$ is congruent to
\NFolio{2}{625}a power of $p$ only if $\lambda$ is divisible by $e$. For only then can the congruence
\[\lambda \equiv \gamma x \pmod{\mu}\]
be satisfied. If we set
\[\gamma = e \nu,\]
then $\nu$ is relatively prime to $f$. It follows that we can take the sequence of numbers
\Weq{e-2-172-9}{9}{1, g, g^2, \ldots, g^{e-1}}
for the $\xi$. For if $h, h'$ are two distinct numbers in the sequence $0, 1, 2, \ldots, e-1$, then $h'-h$ is never divisible by $e$, and consequently
\[\xi' \xi^{-1} = g^{h'-h}\]
is never congruent to a power of $p$.

We will further distinguish the two cases in which $p-1$ is or is not divisible by $q$.

a) If $p \equiv 1 \pmod{q}$, then $\gamma \equiv 0 \pmod{q-1}$, and consequently $e$ is divisible by $q-1$. We can therefore set
\[e = \varphi(q^{\varkappa_1}) = q^{\varkappa_1 - 1}(q-1),\]
where $0 < \varkappa_1 \leqq \varkappa$.

If $\varkappa_1 = \varkappa$, so that $e = \varphi(m)$, $f=1$, and hence $p-1$ is divisible by $m$, then $\xi$ runs through the whole group $\mathfrak{N}$, and all the prime functionals $\mathfrak{p}_n$ are distinct.

If $\varkappa_1 < \varkappa$, then $\nu$ is not divisible by $q$, for otherwise $e$ would not be the greatest common divisor of $\mu$ and $\gamma$, and
\[p - 1 \equiv g^{\nu\varphi(q^{\varkappa_1})} - 1 \pmod{m}\]
is divisible by $q^{\varkappa_1}$ but by no higher power of $q$. So if we set $q^{\varkappa_1} = m_1$ and
\Weq{}{10}{m = m_1 m_2,}
then $m_1$ is the \emph{greatest common divisor of $p-1$ and $m$}. The prime $p$ splits in the field $\Omega_m$ into $\varphi(m_1)$ distinct prime factors. But $p$ splits into just as many prime factors in the field $\Omega_{m_1}$, which is a divisor of $\Omega_m$ and consists of all rational functions of the $m_1{}^{\text{th}}$ root of unity $r_1 = r^{m_2}$. It follows that the prime factors of $p$ in $\Omega_{m_1}$ cannot be factored any further in the field $\Omega_m$ either, so we can represent the prime factors of $p$ in $\Omega_m$ as functionals of the field $\Omega_{m_1}$.

Here $\xi$ runs through a complete system of residues modulo $m_1$ not divisible by $q$, and the $\mathfrak{p}_\xi$ are ideals in $\Omega_{m_1}$.

\NFolio{2}{626}b) Conversely, if $\gamma$ is divisible by $q-1$, then it follows from \Go{\Here-e-2-172-8}{(8)} that $p-1$ is divisible by $q$. So if we assume that $p-1$ is not divisible by $q$, then $e$ is not divisible by $q-1$ either, and $\xi$ runs through the sequence of numbers \Go{\Here-e-2-172-9}{(9)}.

If we add these numbers $\xi$, we get
\[(g-1) \sum \xi \equiv g^e - 1 \pmod{m},\]
and this number is divisible by $q$ or not according as $e$ is divisible by $q-1$ or not. Since, moreover, $g-1$ is not divisible by $q$, $\sum\xi$ is divisible by $q$ or not according as $p-1$ is divisible by $q$ or not.

2. We turn to the case in which $m = 2^\varkappa$ is a power of 2, and here again we have to distinguish whether $p-1$ is divisible by 4 or only by 2.

a) If $p-1$ is divisible by 4, then (\Go{\Here-s-2-15}{\S~15})
\[p \equiv 5^\beta \pmod{m},\]
and $f$ is the least positive number that satisfies the condition
\[\beta f \equiv 0 \, [\mathrm{mod}\ \tfrac{1}{2}\varphi(m)].\]
If $f=1$, so that $\beta$ is divisible by $\tfrac{1}{2}\varphi(m) = 2^{\varkappa-2}$, then $e = \varphi(m)$, and $\xi$ runs through the whole group $\mathfrak{N}$, that is, all the odd numbers between 0 and $m$. This is the case in which $p-1$ is divisible by $m$.

If $2^{\varkappa_1-2}$ is the highest power of 2 that divides $\beta$, and $2 \leqq \varkappa_1 < \varkappa$, then, setting $m_1 = 2^{\varkappa_1}$ and $m = m_1 m_2$, we have
\[f = 2^{\varkappa - \varkappa_1}, \quad e = 2^{\varkappa_1 - 1} = \varphi(m_1),\]
and, with $s$ an odd number,
\[p - 1 \equiv 5^{s\tfrac{1}{2}\varphi(m_1)} - 1 \pmod{m}.\]

By \Go{\Here-s-2-15}{\S~15}, $5^{\tfrac{1}{2}\varphi(m_1)} - 1$ is divisible by $m_1$ but by no higher power of 2. Since the same theorems also give
\[5^{s\tfrac{1}{2}\varphi(m_1)} \equiv 5^{\tfrac{1}{2}\varphi(m_1)} \pmod{2m_1},\]
it follows that $m_1$ is the greatest common divisor of $p-1$ and $m$.

If we now bring in the field $\Omega_{m_1}$, as above, we find that when $m_1 \geqq 4$ is the greatest common divisor of $p-1$ and $m$, $\xi$ runs through a complete system of odd residues modulo $m_1$, and the $\mathfrak{p}_\xi$ are also the prime factors of $p$ in the field $\Omega_{m_1}$.

\NFolio{2}{627}b) If $p-1$ is not divisible by 4, so that
\Weq{e-2-172-11}{11}{p \equiv -5^\beta \pmod{m},}
then $f$ is the least positive number that satisfies the congruences
\[f \equiv 0 \pmod{2}, \quad 2\beta f \equiv 0 \, [\mathrm{mod}\ \varphi(m)].\]
Consequently $e$ is the greatest common divisor of $\varphi(m)$ and $2\beta$, or, if $2\beta$ is divisible by $\varphi(m)$, it is equal to $\tfrac{1}{2}\varphi(m)$. (An exception here is the case $m=4$, in which $e=1$. We will therefore leave this case aside, since it has, of course, already been dealt with completely in earlier chapters.)

It then follows from \Go{\Here-e-2-172-11}{(11)} that a number of the form $5^\lambda$ can be congruent to a power of $p$ only if $\lambda$ is a multiple of $2\beta$, hence a multiple of $e$.

We can now find in each coset $\mathfrak{A}\xi$ a number that is $\equiv 1 \pmod{4}$, since $p \equiv -1 \pmod{4}$ is a number in $\mathfrak{A}$. We thus get a complete system of the $\xi$ in the form
\[1, 5, 5^2, \ldots, 5^{e-1},\]
where $e$ is at most $= \tfrac{1}{2}\varphi(m) = 2^{\varkappa-2}$.

We sum up what we have proved in the following theorem:

III. \emph{If we factor a prime $p$ different from $q$ into its prime factors in the field $\Omega_m$:}
\[p = \mathfrak{p}_{\xi_1} \mathfrak{p}_{\xi_2} \cdots \mathfrak{p}_{\xi_e},\]
\emph{then, when $p-1$ is divisible by $q$ or, in the case of even $m$, by 4, we may let the $\xi$ run through a complete system of residues modulo $m_1$ not divisible by $q$, and take the $\mathfrak{p}_\xi$ to be prime functionals in the field $\Omega_{m_1}$, where $m_1$ is the greatest common divisor of $p-1$ and $m$.}

\emph{But if $p-1$ is not divisible by $q$ or, for even $m$, is not divisible by 4, and if $g$ denotes a primitive root of $m$ in the first case and the number 5 in the second, then $\xi$ runs through the sequence of numbers}
\[1, g, g^2, \ldots, g^{e-1},\]
\emph{and $e$ is not divisible by $q-1$ for odd $m$, while for even $m$ it is at least $=2$ and at most $=\tfrac{1}{2}\varphi(m)$. The case $m=4$ is excluded here.}

\NextFolio{2}{628}\WSec{2}{173}{Representation of the prime factors of $p$.}{Representation of the prime factors of p.}
To represent the prime functionals of the field $\Omega_m$, we can use a procedure we saw in \Go{\Here-s-2-157}{\S~157}. It is considerably simpler here because
\[1, r, r^2, \ldots, r^{\mu-1}\]
is a basis of $\mathfrak{o}$.

The natural prime $q$, as we have already seen, is the $\mu^{\text{th}}$\Sic{2x371} power of a prime $\sigma$ in the field $\Omega_m$. We need not deal with it any further, so here we consider only primes $p$ different from $q$. Let $\mathfrak{p}$ be a prime factor of $p$, and let $\mathfrak{A}$ have the same meaning as above. If $p$ belongs to the exponent $f$ and
\[ef = \varphi(m) = \mu,\]
then the group $\mathfrak{A}$ consists of the numbers
\[1, p, p^2, \ldots, p^{f-1}.\]

Now if
\[f(t) = N(t-r) = \prod\limits^{n} (t - r^n)\]
denotes the polynomial in $t$ of degree $\mu$ whose roots are the $\mu$ quantities $r^n$, we can split it into factors so that each factor corresponds to one of the cosets of $\mathfrak{A}$. For if we set
\Weq{e-2-173-1}{1}{F_1(t) = \prod\limits_{0,\,f-1}^{h} (t - r^{p^h}),}
and, in general, for every $n$ not divisible by $q$,
\Weq{}{2}{F_n(t) = \prod\limits_{0,\,f-1}^{h} (t - r^{np^h}),}
then $F_n(t)$ is identical to $F_{n'}(t)$ when $n$ and $n'$ belong to the same coset $\mathfrak{A}\xi_i$. So if by $\xi_1, \xi_2, \ldots, \xi_e$ we mean the system of numbers used in \Go{\Here-e-2-172-5}{\S~172, (5)}, then
\Weq{e-2-173-3}{3}{f(t) = F_{\xi_1}(t)\, F_{\xi_2}(t) \ldots F_{\xi_e}(t).}

Now by the binomial theorem we have
\[(t - r^{p^h})^p \equiv (t^p - r^{p^{h+1}}) \pmod{p};\]
\NFolio{2}{629}and if we apply this to each factor of $F_n(t)$ and note that $p^{h+1}$ runs through the same sequence of numbers modulo $m$ as $p^h$, it follows that
\[[F_n(t)]^p \equiv F_n(t^p) \pmod{p}.\]
This congruence then holds, of course, modulo $\mathfrak p$ as well.

But this is the criterion for $F_n(t)$ to be congruent modulo $\mathfrak p$ to a polynomial $P_n(t)$ with rational integer coefficients (\Go{\Here-s-2-150}{\S~150}, 4), so
\Weq{e-2-173-4}{4}{F_n(t) \equiv P_n(t) \pmod{\mathfrak p}.}

Substituting this in \Go{\Here-e-2-173-3}{(3)}, we first get a congruence modulo $\mathfrak p$; but since it is a congruence between \emph{rational} functions, it must also hold modulo $p$. Thus
\Weq{}{5}{f(t) \equiv P_{\xi_1}(t)\ P_{\xi_2}(t)\ \ldots\ P_{\xi_e}(t) \pmod{p}.}

By the definition \Go{\Here-e-2-173-1}{(1)}, \Go{\Here-e-2-173-4}{(4)},
\Weq{}{6}{P_1(r) \equiv 0 \pmod{\mathfrak p},}
and all the roots of this congruence are
\Weq{}{7}{r,\ r^p,\ \ldots,\ r^{p^{f-1}}.}

Likewise the congruence
\[P_n(t) \equiv 0 \pmod{\mathfrak p}\]
has the roots
\[r^n,\ r^{np},\ \ldots,\ r^{np^{f-1}},\]
and as we let $n$ run through the system of numbers $\xi_1, \xi_2, \ldots, \xi_e$, these roots are all incongruent modulo $\mathfrak p$.

If we make the substitution $(r, r^n)$ in the congruence
\[F_1(t) \equiv P_1(t) \pmod{\mathfrak p},\]
then $F_1(t)$ becomes $F_n(t)$, $\mathfrak p$ becomes the conjugate ideal $\mathfrak p_n$, and $P_1(t)$, being a rational form, remains unchanged. So we have
\Weq{}{8}{F_n(t) \equiv P_1(t) \pmod{\mathfrak p_n},}
and if we set $t=r$ in this, we get
\Weq{e-2-173-9}{9}{F_n(r) \equiv P_1(r) \pmod{\mathfrak p_n}.}
But if $n$ is not in $\mathfrak A$, then $F_n(r)$ is relatively prime to $p$ and hence not divisible by $\mathfrak p_n$.

Thus, by \Go{\Here-e-2-173-9}{(9)}, $P_1(r)$ is divisible by $\mathfrak p_1$, but by none of the
\NFolio{2}{630}prime factors conjugate to $\mathfrak p_1$; and since $p$ is not divisible by $\mathfrak p^2$, it follows that:

1. \emph{The prime factor $\mathfrak p_1$ is the greatest common divisor of $p$ and $P_1(r)$. In the same way we find that $\mathfrak p_n$ is the greatest common divisor of $p$ and $P_1(r^n)$, or equally the greatest common divisor of $p$ and $P_{n'}(r)$, if $n n' \equiv 1 \pmod{m}$.}

The latter follows from the congruence we get by making the substitution $(r, r^{n'})$ in \Go{\Here-e-2-173-4}{(4)}:
\[F_1(t) \equiv P_n(t) \pmod{\mathfrak p_{n'}}.\]

We can therefore get all the prime factors of $p$ by finding the greatest common divisors of $p$ with each of the rational functions
\Weq{}{10}{P_{\xi_1}(r),\ P_{\xi_2}(r),\ \ldots,\ P_{\xi_e}(r);}
specifically, $\mathfrak p_{\xi_i}$ is the greatest common divisor of $p$ and $P_{\xi_i^{-1}}(r)$\Sic{2x372}.

Let us look a little more closely at the case where $f=1$, so that
\Weq{}{11}{p \equiv 1 \pmod{m}.}

In this case $e = \varphi(m)$, the group $\mathfrak A$ reduces to the identity, and all the $\mu$ conjugate factors $\mathfrak p$ of $p$ are distinct. The forms
\[P_{\xi_1}(t),\ P_{\xi_2}(t),\ \ldots,\ P_{\xi_e}(t)\]
are all linear; that is, $r$ is congruent to a rational number modulo each of the $\mathfrak p_i$.

This also follows from the fact that here the number of incongruent numbers modulo $\mathfrak p$ is $N(\mathfrak p) = p$, so that $0, 1, 2, \ldots, p-1$ is a complete system of residues.

So if, say, $r \equiv c \pmod{\mathfrak p}$, then, since $r^m = 1$, we must have $c^m \equiv 1 \pmod{\mathfrak p}$ and hence also $ \pmod{p}$. So if $g$ is a primitive root of the prime $p$, we must have
\Weq{e-2-173-12}{12}{c \equiv g^{-n\frac{p-1}{m}} \pmod{p},}
where $n$ is relatively prime to $m$. As we let $\mathfrak p$ run through the system of conjugate ideals, $n$ in \Go{\Here-e-2-173-12}{(12)} must run through the group $\mathfrak N$. It is therefore only a matter of notation if we stipulate that
\Weq{}{13}{r \equiv g^{-\frac{p-1}{m}} \pmod{\mathfrak p}.}

\NFolio{2}{631}Making the substitution $(r, r^n)$ in this gives
\Weq{}{14}{r^n \equiv g^{-\frac{p-1}{m}} \pmod{\mathfrak p_n},}
or, if we define $n'$ by the congruence
\Weq{}{15}{n n' \equiv 1 \pmod{m},}
\Weq{}{16}{\Tight r \equiv g^{-n'\frac{p-1}{m}} \pmod{\mathfrak p_n}.}

In this case, then, in agreement with the general rule, $\mathfrak p_n$ is the greatest common divisor of
\[p \ \text{and} \ \left(r - g^{-n'\frac{p-1}{m}}\right).\]

This characterizes each of the prime forms $\mathfrak p_n$ exactly. We thus have the theorem:

2. \emph{A prime $p$ congruent to 1 modulo $m$ splits in the field $\Omega_m$ into $\varphi(m)$ distinct prime factors $\mathfrak p_n$ of the first degree. We get them as the greatest common divisors of $p$ with the various numbers $r - g^{-n'\frac{p-1}{m}}$, where $g$ is a primitive root of $p$ and $n'$ is determined by the congruence $n n' \equiv 1 \pmod{m}$.}

By \Go{\Here-s-2-141}{\S~141} we can factor every integer or fractional number $\omega$ and every functional of the field $\Omega_m$ into prime factors so that numerator and denominator have no common prime factor, and this decomposition is completely determined apart from unit factors. Thus, if $\mathfrak p$ is a prime ideal, there is a uniquely determined positive or negative exponent $k$ such that the functional $\omega \mathfrak p^{-k}$ contains the prime factor $\mathfrak{p}$\Sic{2x373} in neither numerator nor denominator. For short, we say that $\mathfrak p^k$ is \emph{the power of $\mathfrak p$ contained in $\omega$}.

If $k=0$, we say that $\mathfrak p$ \emph{is not contained in $\omega$}.

We will call two numbers (or functionals) $\omega, \omega'$ of a field in which one and the same prime functional $\mathfrak p$ is contained \emph{related by a divisor, or simply related}. If, on the other hand, no prime functional is contained in both $\omega$ and $\omega'$, then $\omega$ and $\omega'$ are called \emph{coprime or unrelated}. This expression will be particularly useful to us later when
\NFolio{2}{632}the natural prime $p$ divisible by $\mathfrak p$ takes the place of $\omega'$, and we then speak of \emph{primes related to a number $\omega$ or unrelated to it}.

\emph{A number $\omega$ that has no related primes at all is a unit.}

In the field $\Omega_m$ (as in any normal field), all the conjugate numbers $\omega_n$ are related to the same primes.

\WSec{2}{174}{Kummer's theorem.}{Kummer’s theorem.}
We have already seen in the theory of cyclotomy (Vol.~I, \Go{\Here-s-1-169}{\S~169}) certain decompositions of natural primes into factors made up of roots of unity, and it is now important to see how these factors are related to the prime factors in the field $\Omega_m$.

We consider a prime $p$ that belongs to the exponent 1, so that $m$ is a divisor of $p-1$, and set
\[p - 1 = m m'.\]

From the $p^{\text{th}}$ roots of unity $\varrho$ we can form, as in Vol.~I, \Go{\Here-s-1-167}{\S~167}, periods of $m'$ terms each. If $g$ is a primitive root of $p$ (not of $m$, as above), they have the expression:
\Weq{}{1}{\begin{aligned}
\eta &= \varrho \phantom{^g} + \varrho^{g^m} + \varrho^{g^{2m}} + \cdots + \varrho^{g^{(m'-1)m}} \\
\eta_1 &= \varrho^g + \varrho^{g^{m+1}} + \varrho^{g^{2m+1}} + \cdots + \varrho^{g^{(m'-1)m+1}} \\
&\ \, \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{m-1} &= \varrho^{g^{m-1}} + \varrho^{g^{2m-1}} + \varrho^{g^{3m-1}} + \cdots + \varrho^{g^{p-2}}.
\end{aligned}}

If, as in \Go{\Here-s-1-169}{\S~169} of the first volume, we denote a primitive $(p-1)^{\text{th}}$ root of unity by $\varepsilon$, so that
\Weq{}{2}{\varepsilon^{m'} = r,}
is, as before, a primitive $m^{\text{th}}$ root of unity, then the resolvents are
\Weq{}{3}{(\varepsilon^\lambda, \varrho) = \varrho + \varepsilon^\lambda \varrho^g + \varepsilon^{2\lambda}\varrho^{g^2} + \cdots + \varepsilon^{(p-2)\lambda}\varrho^{g^{p-2}},}
where $\lambda$ can be any rational integer, and in particular for $\lambda = m'$ we have
\Weq{e-2-174-4}{4}{(r, \eta) = \eta + r\eta_1 + r^2\eta_2 + \cdots + r^{m-1}\eta_{m-1}.}

\NFolio{2}{633}These resolvents are integral algebraic numbers in certain cyclotomic fields, and if $\varepsilon^\lambda$ is not $=1$, we have
\[(\varepsilon^\lambda,\varrho)\,(\varepsilon^{-\lambda},\varrho) = (-1)^\lambda p,\]
and for $\lambda = m'n$ we have
\Weq{e-2-174-5}{5}{(r^n,\eta)\,(r^{-n},\eta) = \pm\, p.}

Thus all these resolvents are divisors of the natural prime $p$.

Besides these resolvents, in the place cited we also derived other integers of cyclotomic fields, namely
\Weq{e-2-174-6}{6}{\psi_{\lambda,\mu}(\varepsilon) = \sum\limits_{1,\,p-2}^{t} \varepsilon^{\mu\,\ind t - (\lambda+\mu)\,\ind (t+1)},}
(where the indices are taken to the base $g$). In general they belong to the field $\Omega_{p-1}$, but in the special case in which $\lambda$ and $\mu$ are divisible by $m'$, they belong to the field $\Omega_m$. Of particular importance among them are the numbers of the field $\Omega_m$:
\Weq{e-2-174-7}{7}{\psi_{sm',\,m'}(\varepsilon) = \psi_s(r) = \sum\limits_{1,\,p-2}^{t} r^{\ind t - (s+1)\,\ind (t+1)}.}

When none of the numbers $\lambda$, $\mu$, $\lambda+\mu$ is divisible by $p-1$, these numbers $\psi_{\lambda,\mu}(\varepsilon)$ are also divisors of $p$, by the formula
\[\psi_{\lambda,\mu}(\varepsilon)\,\psi_{\lambda,\mu}(\varepsilon^{-1}) = p,\]
from which, again by \Go{\Here-e-2-174-7}{(7)}, we get
\Weq{}{8}{\psi_s(r)\,\psi_s(r^{-1}) = p,}
provided neither $s$ nor $s+1$ is divisible by $m$. We expressed certain combinations of the resolvents \Go{\Here-e-2-174-4}{(4)}, including the $m^{\text{th}}$ power, in terms of the functions $\psi$ [Vol.~I, \Go{\Here-e-1-169-14}{\S~169, (14)}, \Go{\Here-e-1-169-15}{(15)}]:
\Weq{e-2-174-9}{9}{(r,\eta)^n\,(r^n,\eta)^{-1} = \psi_1(r)\,\psi_2(r)\cdots\psi_{n-1}(r),}
as long as $n<m$, and
\Weq{}{10}{(r,\eta)\,(r^{-1},\eta) = \pm\,p,}
\Weq{e-2-174-11}{11}{\Tight (r,\eta)^m = (-1)^{\frac{p-1}{m}}\, p\, \psi_1(r)\,\psi_2(r)\cdots\psi_{m-2}(r),}
which shows that these $m^{\text{th}}$ powers belong to the field $\Omega_m$.

As before, we now denote by $\mathfrak{p}_n$ the distinct prime divisors of $p$ in the field $\Omega_m$. The numbers $\psi_s(r)$, which also belong to this field and are factors of $p$, must
\NFolio{2}{634}therefore be divisible by some of these prime factors, and can no more be divisible by the square of a $\mathfrak{p}_n$ than $p$ itself can. We must determine which prime divisors $\mathfrak{p}_n$ divide each of these numbers $\psi_s(r)$.

To do this we have, on the one hand, the congruences \Go{\Here-s-2-173}{of the preceding section}:
\Weq{e-2-174-12}{12}{r \equiv g^{-n\frac{p-1}{m}} \pmod{\mathfrak{p}_{n'}}, \qquad n n' \equiv 1 \pmod{m};}
on the other hand, the congruences \Go{\Here-e-1-170-17}{(17)} derived in \Go{\Here-s-1-170}{\S~170} of the first volume:
\Weq{e-2-174-13}{13}{\begin{aligned}
&\psi_{\lambda,\mu}(g) \equiv 0, && \lambda+\mu<p-1\\[4pt]
&\psi_{\lambda,\mu}(g) \equiv -\dfrac{\Pi(2p-\lambda-\mu-2)}{\Pi(p-\lambda-1)\,\Pi(p-\mu-1)}, && \pmod{p}\\
&&& p-1<\lambda+\mu<2p-2,
\end{aligned}}
where $\lambda$ and $\mu$ are taken between $0$ and $p-1$, so that the binomial coefficient
\[\frac{\Pi(2p-\lambda-\mu-2)}{\Pi(p-\lambda-1)\,\Pi(p-\mu-1)}\]
is an integer not divisible by $p$.

By congruence \Go{\Here-e-2-174-12}{(12)} we have
\[\psi_s(r) \equiv \psi_s(g^{-nm'}) \equiv \sum\limits^{t} g^{-nm'\,[\ind t - (s+1)\,\ind (t+1)]},\]
or, by \Go{\Here-e-2-174-6}{(6)},
\[\psi_s(r) \equiv \psi_{\lambda,\mu}(g) \pmod{\mathfrak{p}_{n'}},\]
if
\Weq{e-2-174-14}{14}{\begin{aligned}
\lambda &\ \text{denotes the least positive residue of } {-}nm's\\
\mu &\ \text{\dito\ \dito\ \dito\ \dito\ \dito}\ {-}nm'
\end{aligned} \pmod{p-1};}
and congruences \Go{\Here-e-2-174-13}{(13)} then show that $\psi_s(r)$ is divisible by $\mathfrak{p}_{n'}$ when $\lambda+\mu<p-1$, and is not divisible when $\lambda+\mu>p-1$.

Since the number $n$, which is coprime to $m$, is determined only modulo $m$, we now take it to be \emph{positive and less than $m$}. Then
\[\mu = m'(m-n).\]

The number $\lambda$ determined by \Go{\Here-e-2-174-14}{(14)} is a multiple of $m'$, and if we set $\lambda = m'\varkappa$, then
\Weq{e-2-174-15}{15}{\varkappa \ \text{is the least positive residue of } {-}ns \pmod{m}.}

So $\psi_s(r)$ will be divisible by $\mathfrak{p}_{n'}$\Sic{2x375} if
\[m'(\varkappa+m-n) < m m',\]
or equivalently if $\varkappa < n$, and will not be divisible if $\varkappa > n$.

\NFolio{2}{635}Now that we can determine the prime factors of $\psi_s(r)$ for each $s$, we go on to factor the number $(r,\eta)^m$ into its prime factors using formula \Go{\Here-e-2-174-11}{(11)}.

For this purpose, following \Go{\Here-e-2-174-15}{(15)}, we form the least positive residues $\varkappa$ of the numbers $-n, -2n, \cdots -(m-2)n$ modulo $m$ and find, apart from their order, the numbers
\[\varkappa = 1, 2, \ldots, n-1, n+1, \ldots, m-1.\]
The residues $0$ and $n$ do not occur among them, because $s$ takes no value for which $s$ or $s+1$ is divisible by $m$. Exactly $n-1$ of these numbers are less than $n$, so that is how often the factor $\mathfrak{p}_{n'}$ occurs in the product $\psi_1\psi_2\ldots\psi_{m-2}$. Then $p$ contains this factor once more, so by \Go{\Here-e-2-174-11}{(11)} it occurs in $(r,\eta)^m$ exactly $n$ times. Since no prime factors other than the $\mathfrak{p}_{n'}$ can divide $(r,\eta)^m$, this completes the decomposition:
\Weq{e-2-174-16}{16}{(r,\eta)^m = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n};}
here $n$ runs through the positive numbers less than $m$ and relatively prime to $m$, and $n'$ is to be determined each time from the congruence
\Weq{}{17}{n n' \equiv 1 \pmod{m}}
\footnote{This theorem is due to Kummer. Cf. Theorie der idealen Primfactoren der complexen Zahlen etc. Abhandlungen der Berliner Akademie, 1856.}.

Formula \Go{\Here-e-2-174-16}{(16)} holds for even as well as odd $m$, and still holds in the case $m=2$, where it gives a result we already know, since $(r,\eta) = (-1,\eta)$ then coincides with a Gauss sum (Vol.~I, \Go{\Here-s-1-171}{\S~171}).

But we will now leave out the case $m=2$ and give formula \Go{\Here-e-2-174-16}{(16)} a somewhat more general form.

Let $m=q^{\varkappa}$ be an arbitrary prime power, provided only that it is greater than $2$, and let $p$ be a prime different from $q$ with the property that $p-1$ is divisible by $q$ or, when $q=2$, by $4$.

Let $m_1$ further be the greatest common divisor of $p-1$ and $m$, and let
\[m = m_1 m_2.\]
\NFolio{2}{636}Then, by \Go{\Here-s-2-172}{\S~172}, III, the decomposition of $p$ into prime factors in the field $\Omega_m$ is the same as in the field $\Omega_{m_1}$, and
\[\mathfrak{p}_n = \mathfrak{p}_{n+sm_1}\]
for any integer $s$. We now set
\Weq{e-2-174-18}{18}{t = n + s m_1}
and let $n$ run through the positive integers $<m_1$ that are not divisible by $q$, and $s$ through the sequence $0,1,2,\ldots,m_2-1$. Then $t$ runs through a complete system of residues modulo $m$ not divisible by $q$, namely the particular system whose elements are all $<m$. Then by \Go{\Here-s-2-172}{\S~172} we have
\Weq{e-2-174-19}{19}{p = \prod\limits^{n} \mathfrak{p}_n.}

If, further, $t'$ is a number satisfying the congruence
\Weq{}{20}{t\,t' \equiv 1 \pmod{m},}
then, with $n'$ determined by the condition $n n' \equiv 1 \pmod{m_1}$, we have
\Weq{e-2-174-21}{21}{t' \equiv n' \pmod{m_1}.}

We can now determine the product
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t}\]
by formula \Go{\Here-e-2-174-16}{(16)}, which, when applied to the field $\Omega_{m_1}$ consisting of all rational functions of the $m_1^{\text{th}}$ root of unity $r_1 = r^{m_2}$, gives the formula
\Weq{}{22}{(r_1,\eta)^{m_1} = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n}.}

But by \Go{\Here-e-2-174-18}{(18)} and \Go{\Here-e-2-174-21}{(21)} we have
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t} = \prod\limits^{n} \mathfrak{p}_{n'}^{\,n m_2} \prod\limits^{n'}\prod\limits^{s} \mathfrak{p}_{n'}^{\,s m_1},\]
and since $n'$ runs through the same sequence of numbers modulo $m_1$ as $n$, we have by \Go{\Here-e-2-174-19}{(19)}
\[\prod\limits^{s}\prod\limits^{n'} \mathfrak{p}_{n'}^{\,s m_1} = p^{m_1 \Sigma s} = p^{\frac{1}{2}m(m_2-1)},\]
and so
\[\prod\limits^{t} \mathfrak{p}_{t'}^{\,t} = \left[p^{\frac{1}{2}(m_2-1)}\,(r^{m_2},\eta)\right]^m.\]

If we set
\Weq{}{23}{\varrho = p^{\frac{1}{2}(m_2-1)}\,(r_1,\eta), \qquad \varrho_n = p^{\frac{1}{2}(m_2-1)}\,(r_1^{\,n},\eta),}
then $\varrho$ is a \emph{cyclotomic number}, since, after all, $\sqrt{p}$ too, as the value
\NFolio{2}{637}of a Gauss sum, is a cyclotomic number; and we have
\Weq{e-2-174-24}{24}{\varrho^m = \prod\limits^{t}\, \mathfrak{p}^t_{t'}.}

But by \Go{\Here-e-2-174-9}{(9)} and \Go{\Here-e-2-174-11}{(11)}, with $m$ replaced by $m_1$, we have
\Weq{e-2-174-25}{25}{\varrho_n^{m_1} = \pm\, p^{\frac{1}{2}\,m_1(m_2-1)+1}\, \psi_1(r_1^n)\,\dots\,\psi_{m_1-2}(r_1^n),}
\Weq{e-2-174-26}{26}{\Tight \varrho^n \varrho_n^{-1} = p^{\frac{1}{2}(n-1)(m_2-1)}\, \psi_1(r_1)\,\psi_2(r_1)\,\dots\,\psi_{n-1}(r_1);}
so $\varrho^n \varrho_n^{-1}$, $\varrho_n^{m_1}$, and hence $\varrho_n^m$ are numbers of the field $\Omega_m$, and by \Go{\Here-e-2-174-25}{(25)} the combination $\varrho^n \varrho_n^{-1}$ in \Go{\Here-e-2-174-26}{(26)} remains in $\Omega_m$ when $n$ is increased by a multiple of $m_1$. Hence $\varrho^n \varrho_n^{-1}$ is still a number in $\Omega_m$ when $n$ no longer has the restricted meaning it had so far, but denotes any number not divisible by $q$.

The purpose of this argument is to make Kummer's theorem \Go{\Here-e-2-174-16}{(16)} applicable simultaneously to several different primes corresponding to different values of $m_1$. The result is expressed in the following theorem:

3. \emph{Let $\varphi_n$ be a system of conjugate functionals of the field $\Omega_m$, related to no natural primes other than those congruent to 1 modulo $q$ (or, when $q = 2$, modulo 4). Let $t$ further run through the numbers in the sequence $1, 2, \dots, m - 1$ that are not divisible by $q$, and let $t'$ be determined from the congruence $t\,t' \equiv 1 \pmod{m}$.}

\emph{Then the functional of the field $\Omega_m$}
\[\text{a)}\qquad \Phi_n = \prod\limits^{t}\, \varphi^t_{nt'} = \varepsilon\,\vartheta_n^m\]
\emph{is associated with the $m^{\text{th}}$ power of a cyclotomic number $\vartheta_n$, which, though itself contained in a higher field, has its $m^{\text{th}}$ power in the field $\Omega_m$, and}
\[\text{b)}\qquad \vartheta_n^{-1}\vartheta_1^n = \alpha\]
\emph{is a number of the field $\Omega_m$.}

The proof is contained in the preceding arguments and follows from formulas \Go{\Here-e-2-174-25}{(25)}, \Go{\Here-e-2-174-26}{(26)} if we
\NFolio{2}{638}take $\vartheta$ to mean a product of powers of the numbers $\varrho$ derived, by formulas \Go{\Here-e-2-174-24}{(24)}, from the prime factors $\mathfrak{p}$ contained in $\varphi$.

\WSec{2}{175}{The roots of unity in the field $\Omega_m$.}{The roots of unity in the field Ωm.}
For the applications to follow we need a more exact knowledge of the units of the field $\Omega_m$, a knowledge that is, of course, of great interest in its own right. Here we are concerned not with functional units but only with numerical units, by which, as we recall, we mean \emph{integers of the field $\Omega_m$ whose norm is $\pm 1$, or an integer whose reciprocal is also an integer.}

The units certainly include all the roots of unity contained in $\Omega_m$; but we can easily prove that these roots of unity can only be powers of $r$, taken with either sign.

For let $\varrho$ be a root of unity contained in $\Omega_m$, and let
\Weq{e-2-175-1}{1}{\varrho = \varphi(r).}

If $q^h$ is the highest power of $q$ dividing the order of $\varrho$, then $\varrho^{q^h}$ is a root of unity whose order is not divisible by $q$, and
\Weq{e-2-175-2}{2}{\varrho^{q^h} = [\varphi(r)]^{q^h}.}

By the irreducibility of the cyclotomic equation in the wider sense\footnote{Cf. Vol.~I, \Go{\Here-s-1-134}{\S~134} and the addendum to this volume.}, we can therefore make all the substitutions $(r, r^n)$ in \Go{\Here-e-2-175-2}{(2)} without changing the left-hand side. Hence $\varrho^{q^h}$ is a rational number, and since it is a unit, it must be $= \pm 1$. Thus $\varrho$, apart from its sign, is equal to a root of unity of order $q^h$ or, if $q = 2$, of order $q^{h+1}$. We must show that $q^h$ or $q^{h+1}$ cannot be greater than $m$. But this follows from \Go{\Here-e-2-175-1}{(1)}. For if $\varrho$ were a root of unity of order higher than $m$, then $r$ would be a power of $\varrho$, and $\varrho$ would have to satisfy an irreducible equation of higher degree than $r$ and thus of higher degree than $\varphi(r)$ as well, which by \Go{\Here-e-2-175-1}{(1)} is a contradiction. So we have the theorem:

\NFolio{2}{639}1. \emph{The only roots of unity contained in $\Omega_m$ are the powers of $r$ taken with either sign.}

This brings us to a quite general theorem about roots of unity, that is, one that holds in every algebraic number field. We will now prove it.

The theorem is as follows:

2. \emph{If $\alpha$ is an integer of an algebraic number field of the $n^{\text{th}}$ degree, and all the numbers $\alpha_1, \alpha_2, \dots, \alpha_n$ conjugate to $\alpha$ have absolute value 1, then $\alpha$ is a root of unity}\footnote{Kronecker, ``Zwei Sätze über Gleichungen mit ganzzahligen Coëfficienten''. Crelle's Journal, vol.~53 (1857). Minkowski, ``Geometrie der Zahlen'', Art.~43.}.

To prove this, first note that the absolute value of the norm of an integer $\omega$ is equal to the product of the absolute values of its conjugates $\omega_1, \omega_2, \dots, \omega_n$ and, being a rational integer, is in any case greater than or equal to 1. So it is impossible for all these absolute values to be less than 1. But if they are all equal to 1, as with the number $\alpha$ assumed in our theorem, then the norm must be $= \pm 1$, and $\alpha$ is a unit. If $\beta$ is a second unit that, together with its conjugates, has absolute value 1, then the quotient $\alpha : \beta$ has the same property. So if even one of the numbers conjugate to this quotient is real, we must have
\[\frac{\alpha}{\beta} = \pm 1\]
or $\alpha = \pm \beta$, and this still holds when $\alpha, \beta$ are replaced by the corresponding numbers of a conjugate field.

So if $\alpha$ and $\beta$ are neither equal nor opposite, their ratio is not real, and their absolute values satisfy the inequality
\[|\alpha \pm \beta| < |\alpha| + |\beta|.\]
(Cf. the introduction to the first volume, \Go{\Here-f-1-19}{p.~19}.)

Thus
\[|\alpha \pm \beta| < 2,\]
\NFolio{2}{640}so $\frac{1}{2}(\alpha \pm \beta)$ cannot be an integer, because the absolute value of its norm is less than 1. Now if $\omega_1, \omega_2, \dots, \omega_n$ is a basis of $\mathfrak{o}$, and
\[\begin{aligned}
\alpha &= a_1\omega_1 + a_2\omega_2 + \dots + a_n\omega_n \\
\beta &= b_1\omega_1 + b_2\omega_2 + \dots + b_n\omega_n,
\end{aligned}\]
then the rational integers $a, b$ cannot satisfy the congruences
\[a_1 \equiv b_1,\ a_2 \equiv b_2,\ \dots,\ a_n \equiv b_n \pmod{2},\]
since otherwise $\frac{1}{2}(\alpha - \beta)$ would be an integer.

So if we sort all the numbers $\alpha$ into $2^n$ boxes, throwing into the same box all numbers for which $a_1, a_2, \dots, a_n$ leave the same residues (0 or 1) modulo 2, then each box can hold at most 2 numbers, namely $\alpha$ and $-\alpha$. And if we also exclude $\alpha = 0$, there is even one box, the one in which the $a_1, a_2, \dots, a_n$ are all even, that contains no number $\alpha$ at all. The number of all possible numbers $\alpha$ is therefore finite and at most $= 2^{n+1} - 2$.

Now if the absolute value of $\alpha$ is $= 1$, the same holds for all powers of $\alpha$. Consequently, in the unending sequence
\[1,\ \alpha,\ \alpha^2,\ \alpha^3,\ \dots\]
the same number must occur a second time, so $\alpha^h = \alpha^k$ with $k > h$. But then
\[\alpha^{k-h} = 1,\]
that is, $\alpha$ is a root of unity, as we wanted to prove.

We add that if a number $\alpha$ of a field $\Omega$ is a root of unity of order $m$, then all numbers conjugate to $\alpha$ are roots of unity of the same order. For in the rational equation $\alpha^m - 1 = 0$, any of the conjugate values can replace $\alpha$.

The number of roots of unity contained in a field $\Omega$ can only ever be finite, since every number in $\Omega$ satisfies a rational equation whose degree is at most the degree of the field. The order of the roots of unity in $\Omega$ therefore cannot exceed a finite value.

\NextFolio{2}{641}\WSec{2}{176}{The real field $H_m$ contained in $\Omega_m$.}{The real field Hm contained in Ωm.}
The substitution $(r, r^{-1})$ takes every number in the field $\Omega_m$ to its complex conjugate, which we also get by the interchange $(i, -i)$. The product of two such complex conjugates is the \emph{square of the absolute value} of either of them.

A number in $\Omega_m$ is real if it is left unchanged by the interchange $(r, r^{-1})$, and only then. Every such number can be expressed rationally in terms of the \emph{two-term period} $r + r^{-1}$ and hence belongs to a real field of degree $\frac12\varphi(m)$, which is a divisor of $\Omega_m$. We will call this the \emph{real field contained} in $\Omega_m$ and denote it by $H_m$ (although there are other real fields, namely all the divisors of $H_m$, contained in $\Omega_m$ as well).

The $\frac12\varphi(m) = \frac12\mu$ numbers
\Weq{e-2-176-1}{1}{1,\ r+r^{-1},\ r^2+r^{-2},\ \dots,\ r^{\frac12\mu-1}+r^{-\frac12\mu+1}}
form a basis of the integers of the field $H_m$. For by \Go{\Here-e-2-170-7}{\S~170, (7)},
\Weq{}{2}{\omega = x_0+x_1r+x_2r^2+\cdots+x_{\frac12\mu-1}r^{\frac12\mu-1}+x_{\frac12\mu}r^{\frac12\mu} +x_{-1}r^{-1}+x_{-2}r^{-2}+\cdots+x_{-\frac12\mu+1}r^{-\frac12\mu+1}}
is an integer of the field $\Omega_m$ if and only if the coefficients $x_0, x_1, \dots$ are rational integers.

To find the condition for this number to belong to the field $H_m$, we make the substitution $(r, r^{-1})$ and set the difference $=0$. Dividing further by $r-r^{-1}$ then gives
\[(x_1-x_{-1})+(x_2-x_{-2})(r+r^{-1})+\cdots
+(x_{\frac12\mu-1}-x_{-\frac12\mu+1})\frac{r^{\frac12\mu-1}-r^{-\frac12\mu+1}}{r-r^{-1}}
+x_{\frac12\mu}\frac{r^{\frac12\mu}-r^{-\frac12\mu}}{r-r^{-1}}=0.\]

We can carry out the divisions here, and if we then multiply by $r^{\frac12\mu-1}$, we get a rational equation for $r$ of lower than the $\mu^{\text{th}}$ degree, which can be satisfied
\NFolio{2}{642}only if all its coefficients vanish. This leads to the equations
\[x_{\frac12\mu}=0,\ x_{\frac12\mu-1}=x_{-\frac12\mu+1},\ \dots,\ x_1=x_{-1},\]
so every integer $\omega$ of the field $H_m$ is of the form
\[\omega = x_0+x_1(r+r^{-1})+x_2(r^2+r^{-2})+\cdots
+x_{\frac12\mu-1}(r^{\frac12\mu-1}+r^{-\frac12\mu+1}).\]

Instead of basis \Go{\Here-e-2-176-1}{(1)}, if we set
\[\varrho = r+r^{-1},\]
we can also choose the powers of $\varrho$,
\Weq{e-2-176-3}{3}{1,\ \varrho,\ \varrho^2,\ \dots,\ \varrho^{\frac12\mu-1},}
as a basis of the integers of $H_m$. For the quantities \Go{\Here-e-2-176-3}{(3)} can be expressed in terms of \Go{\Here-e-2-176-1}{(1)} with integer coefficients, and conversely.

The number $\varrho$ is a root of an irreducible equation of degree $\frac12\mu$, which we will denote by $\psi(\varrho)=0$. If $f(r)=0$ is the equation for $r$ (\Go{\Here-s-2-169}{\S~169}), then the identity
\Weq{}{4}{f(x) = x^{\frac12\mu}\,\psi\Bigl(x+\frac1x\Bigr),}
holds, and on differentiating we get
\Weq{e-2-176-5}{5}{f'(r) = r^{\frac12\mu}\,\psi'(\varrho)\,(1-r^{-2}).}

From this we can form the fundamental number $\Delta_1$ of the field $H_m$, which must be positive since $H_m$ contains only real numbers. If we denote the norm with respect to $H_m$ by $N_1$, this fundamental number is
\[\Delta_1 = \pm\,N_1\,\psi'(\varrho).\]

But if $N$ is the norm taken with respect to $\Omega_m$, then
\[N\,\psi'(\varrho) = [N_1\,\psi'(\varrho)]^2 = \Delta_1^2,\]
and accordingly formula \Go{\Here-e-2-176-5}{(5)}, together with \Go{\Here-s-2-169}{\S~169}, gives
\[\Delta = N(1-r^{-2})\,\Delta_1^2.\]

By \Go{\Here-e-2-169-7}{\S~169, (7)} and \Go{\Here-e-2-169-10}{(10)}, we have
\Weq{}{6}{\begin{array}{rll}
N(1-r^{-2}) &{}=q & \text{for odd } q\\
&{}=4 & \text{for } q=2,\\[4pt]
\pm\,\Delta &{}=q\,\Delta_1^2 & \text{for odd } q\\
&{}=4\,\Delta_1^2 & \text{for } q=2.
\end{array}}

\NFolio{2}{643}Substituting
\[\Delta = \pm\,q^{\,q^{\varkappa-1}[\varkappa(q-1)-1]}\]
in this gives
\Weq{e-2-176-7}{7}{\begin{array}{rl}
\Delta_1 = q^{\varkappa\, q^{\varkappa-1}\frac{q-1}{2} - \frac{q^{\varkappa-1}+1}{2}} & \text{for odd } q\\
= 2^{(\varkappa-1)2^{\varkappa-2}-1} & \text{for } q=2,
\end{array}}
so $\Delta_1$ is always a power of $q$.

\WSec{2}{177}{The prime ideals in the field $H_m$.}{The prime ideals in the field Hm.}
We must now see how the prime ideals of the field $H_m$ are related to those of $\Omega_m$.

If $\mathfrak{P}$ denotes any prime ideal in $H_m$ of degree $f_1$, then $\mathfrak{P}$ must be a divisor of a natural prime $p$, and so (by \Go{\Here-s-2-171}{\S~171}) $\mathfrak{P}$ can be divisible by the second or a higher power of a prime factor $\mathfrak{p}$ in $\Omega_m$ only if $p=q$.

But if $\mathfrak{P}$ is a divisor of $q$, then it must be a power of $\sigma=1-r$. Let us set, say,
\[\mathfrak{P}=\sigma^\lambda.\]

Taking the norm with respect to $\Omega_m$, which is the square of the norm with respect to $H_m$, we get (by \Go{\Here-s-2-169}{\S~169})
\[q^{2f_1}=q^\lambda,\]
so $f_1=\frac12\lambda$. Since $f_1$ is an integer, $\lambda$ must be at least $=2$. But $\lambda$ cannot be greater than $2$ either, since $\sigma^2$ is associated with the integer $(1-r)(1-r^{-1})$ contained in $H_m$, and so $\sigma^2$ must be divisible by $\mathfrak{P}$. Thus $f_1=1$, and we have the theorem:

1. \emph{The prime $q$ is the $\frac12\mu^{\text{th}}$ power of a prime of the first degree in $H_m$.}

Now let $p$ be different from $q$, and let $\mathfrak{p}$ be a prime factor of $\mathfrak{P}$ in the field $\Omega_m$ of degree $f$ that goes over into $\mathfrak{p}'$ under the substitution $(r,r^{-1})$. Then $\mathfrak{P}$ is divisible by both $\mathfrak{p}$ and $\mathfrak{p}'$, while on the other hand $\mathfrak{p}\mathfrak{p}'$ is contained in $H_m$ and hence is divisible by $\mathfrak{P}$. We must distinguish whether $\mathfrak{p}, \mathfrak{p}'$ are distinct or not.

If $\mathfrak{p}$ is different from $\mathfrak{p}'$, then $\mathfrak{P}$ is divisible by $\mathfrak{p}\mathfrak{p}'$, so $\mathfrak{P}=\mathfrak{p}\mathfrak{p}'$, and taking norms gives $f_1=f$.

\NFolio{2}{644}But if $\mathfrak{p}=\mathfrak{p}'$, then $\mathfrak{P}=\mathfrak{p}$, and taking norms gives $2f_1=f$.

Which of these two cases occurs thus depends on whether or not the prime ideal $\mathfrak{p}$ admits the substitution $(r,r^{-1})$, that is, whether or not $(r,r^{-1})$ is contained in the group to which the prime ideal belongs. By \Go{\Here-s-2-172}{\S~172} this distinction depends on whether there is some exponent $h$ for which the congruence
\[p^h \equiv -1 \pmod{m}\]
holds, or there is no such exponent.

We sum up the result as follows:

2. \emph{The natural primes $p$ different from $q$ fall into two kinds, $p_1, p_2$.}

\emph{The first kind $p_1$ is characterized by the fact that for some exponent $h$}
\[p_1^h \equiv -1 \pmod{m};\]
\emph{if these primes belong to the exponent $f$ modulo $m$ and we set $\mu=ef$, they split in the field $H_m$ into $e$ prime factors of the $\frac12 f^{\text{th}}$ degree.}

\emph{Their prime factors cannot be factored any further in $\Omega_m$ either.}

\emph{Primes of the second kind $p_2$ are characterized by the fact that none of their powers is congruent to $-1$ modulo $m$, and they split in the field $H_m$ into $\frac12 e$ prime factors of the $f^{\text{th}}$ degree. In $\Omega_m$ their prime factors can each be split further into two factors.}

For primes of the first kind $f$ must certainly be even. If $m$ is odd, then for $p$ to be a prime of the first kind it is also enough that it belong to an even exponent; for then
\[(p^{\frac12 f}-1)(p^{\frac12 f}+1)\equiv 0 \pmod{m}.\]

But the first of these factors, $p^{\frac12 f}-1$, is not divisible by $m$, since otherwise $p$ would belong to the exponent $\frac12 f$. So $p^{\frac12 f}+1$ must be divisible by $q$. But the two factors $p^{\frac12 f}-1$ and $p^{\frac12 f}+1$ cannot both be divisible by $q$, since then their difference, which is $=2$, would also be divisible by $q$. Hence $p^{\frac12 f}+1$ is divisible by $m$.

\NFolio{2}{645}But if $m$ is a power of 2, the congruence
\[p^h \equiv -1 \pmod{m}\]
is possible only if $p \equiv -1 \pmod{m}$. For every even power of an odd number is $\equiv + 1 \pmod{8}$ and hence cannot be $\equiv -1 \pmod{m}$. But if $h$ is odd, then
\[\frac{p^h + 1}{p + 1} = p^{h-1} - p^{h-2} + \cdots + 1\]
is itself odd, so $p^h + 1$ is divisible by no higher power of 2 than $p + 1$. We can therefore add the following more precise statement to theorem 2:

3. \emph{If $m$ is odd, then the primes $p_1$ belong to an even exponent, the primes $p_2$ to an odd exponent.}

\emph{If $m$ is even, then the primes of the form $km - 1$ belong to the first kind, and all other odd primes to the second.}

\WSec{2}{178}{The units of the field $H_m$.}{The units of the field Hm.}
The units belonging to the field $H_m$ are of particular importance for applications. The units of the field $\Omega_m$ can also be reduced to these, by the following theorem:

1. \emph{Every unit of the field $\Omega_m$ is the product of a root of unity and a real unit of the field $\Omega_m$.}

If we denote any unit of the field $\Omega_m$ by $\mathcal{E}(r)$, then $\mathcal{E}(r^{-1})$ is its complex conjugate, which is likewise a unit, and the quotient $\mathcal{E}(r) : \mathcal{E}(r^{-1})$ is again a unit whose absolute value
\Weq{}{1}{\sqrt{\dfrac{\mathcal{E}(r)}{\mathcal{E}(r^{-1})}\ \dfrac{\mathcal{E}(r^{-1})}{\mathcal{E}(r)}}}
is equal to 1. Hence this quotient is a root of unity and therefore $= \pm r^h$, where $h$ is some integer exponent (\Go{\Here-s-2-175}{\S~175}, theorems 1 and 2). So we have
\Weq{e-2-178-2}{2}{\mathcal{E}(r) = \pm r^h \mathcal{E}(r^{-1}).}

\NFolio{2}{646}In the rest of the proof we now have to make a small distinction according as $m$ is odd or even.

Suppose first that $m$ is \emph{odd}. We can take the exponent $h$ in \Go{\Here-e-2-178-2}{(2)} to be even, since we can replace it by $h + m$ if necessary. Moreover, in formula \Go{\Here-e-2-178-2}{(2)} only the upper sign is admissible. For with the lower sign it would follow that
\[\mathcal{E}(r) \equiv \mathcal{E}(1) \equiv -\mathcal{E}(1), \quad 2\,\mathcal{E}(1) \equiv 0\ [\mathrm{mod}\ (1 - r)].\]

But by \Go{\Here-s-2-169}{\S~169}, $1 - r$ is a divisor of $q$ and is therefore relatively prime to 2, so $\mathcal{E}(1)$, and hence $\mathcal{E}(r)$ as well, is divisible by $(1 - r)$. But this contradicts the assumption that $\mathcal{E}(r)$ is a unit.

Thus \Go{\Here-e-2-178-2}{(2)} gives
\[r^{-\frac{1}{2}h}\, \mathcal{E}(r) = r^{\frac{1}{2}h}\, \mathcal{E}(r^{-1}),\]
from which it follows that $r^{-\frac{1}{2}h}\, \mathcal{E}(r)$ is a real unit. If we denote it by $e(r)$, then
\Weq{}{3}{\mathcal{E}(r) = r^{\frac{1}{2}h}\, e(r),}
which proves theorem 1 for this case.

But if, secondly, $m$ is \emph{a power of 2}, then $\mu = \tfrac{1}{2} m$ and $r^\mu = -1$, and both $r$ and $-r$ are $m^{\text{th}}$ roots of unity. By replacing $h$ by $h + \tfrac{1}{2} m$ if necessary, we can take the upper sign in \Go{\Here-e-2-178-2}{(2)} and set
\Weq{e-2-178-4}{4}{\mathcal{E}(r) = r^h\, \mathcal{E}(r^{-1}).}

We must now show that $h$ is even.

Expressing $\mathcal{E}(r)$ in terms of the basis $1, r, r^2, \ldots r^{\mu-1}$ gives
\Weq{e-2-178-5}{5}{\mathcal{E}(r) = \sum\limits_{0,\,\mu-1}^{s} x_s\, r^s,}
where the $x_s$ are rational integers. But then by \Go{\Here-e-2-178-4}{(4)} we have
\[\sum\limits_{0,\,\mu-1}^{s} x_s\, r^s = \sum\limits_{0,\,\mu-1}^{s} x_s\, r^{h-s},
\Sic{2x376}\]
from which it follows that $x_s = \pm x_{s'}$ whenever $s + s' \equiv h \pmod{\mu}$. Now if $h$ is \emph{odd}, then of two numbers paired in this way one is even and the other odd (since $\mu$ is a power of 2). So expression \Go{\Here-e-2-178-5}{(5)} gives $\mathcal{E}(r)$ as a sum of terms of the form
\[x_s\,(r^s \pm r^{s'}).\]

\NFolio{2}{647}But $r^s \pm r^{s'} = r^s (1 \pm r^{h-2s}) = r^s (1 \mp r^{\mu+h-2s})$ is always divisible by $1 - r$, so it would follow that $\mathcal{E}(r)$ is divisible by $1 - r$, which is not a unit. This contradicts what it means to be a unit. So the assumption that the exponent $h$ in formula \Go{\Here-e-2-178-4}{(4)} is odd is inadmissible, and as above we can set
\[\mathcal{E}(r) = r^{\tfrac12 h}\, e(r),\]
where $e(r)$ is a real unit. This proves theorem 1.

We want to single out a system of real units. By \Go{\Here-s-2-169}{\S~169} the $\mu$ quantities $1 - r^n$ are all associated with one another. Hence the quotient
\[\frac{1 - r^n}{1 - r^{n'}},\]
where $n, n'$ are two numbers relatively prime to $m$, is a unit. From it, by setting
\[r = e^{\frac{2\pi i}{m}},\]
we derive the real unit
\Weq{}{6}{\dfrac{\sin \dfrac{n\pi}{m}}{\sin \dfrac{n'\pi}{m}} = \dfrac{r^{\frac{n}{2}} - r^{-\frac{n}{2}}}{r^{\frac{n'}{2}} - r^{-\frac{n'}{2}}} = r^{\frac{n'-n}{2}}\, \dfrac{1 - r^n}{1 - r^{n'}}.}
If $m$ is even, we can set $n' = n + \dfrac{m}{2}$ and get in this case the real units
\Weq{}{7}{\tau_n = \tang \dfrac{n\pi}{m},}
where $n$ can be any odd number.

Replacing $n$ by $\tfrac{1}{2} m - n$ takes $\tau_n$ to its reciprocal. If we let $n$ run through the sequence of numbers
\[1,\ 3,\ 5,\ \cdots,\ \frac{m}{4} - 1,\]
then all the values of $\tau_n$ are positive and less than one.

\UnitStart{c-2-22}{2}{Chapter 22. Abelian fields and cyclotomic fields.}{Volume II, Chapter 22}
\NextFolio{2}{648}\ChapterHead{Twenty-second Chapter.}{Abelian fields and cyclotomic fields.}
\WSec{2}{179}{Simple Abelian fields.}{Simple Abelian fields.}
We turn now to one of the most interesting applications of the theory of algebraic numbers.

The task is to prove the general theorem\footnote{Kronecker was the first to state this theorem, but did not publish a complete proof of it. The author of the present work published the first proof in vol.~8 of Acta Mathematica (1886). Quite recently, Hilbert published a second proof, which rests on the theorems developed in the nineteenth chapter (Nachrichten d. Gesellschaft d. Wissenschaften zu Göttingen, 1896, no. 1).}:

I. \emph{All Abelian number fields in the absolute domain of rationality are cyclotomic fields.}

Once we have proved this theorem, the investigations of the third chapter into cyclotomic fields take on added interest, because we will have shown that the procedure given there finds not only all cyclotomic fields but all Abelian fields without exception.

Let $\Omega = R(x)$ be an Abelian field of the $m^{\text{th}}$ degree, that is, a field consisting of all rational functions of a root $x$ of an irreducible Abelian equation of the $m^{\text{th}}$ degree, when we take the field $R$ of rational numbers as the domain of rationality. The Galois group $\mathfrak{G}$ of this equation, which is therefore an Abelian group and has as its order the degree $m$ of the field $\Omega$, is also the group of the field $\Omega$.

If $x_1$ is a nonprimitive number from $\Omega$, then $\Omega_1 = R(x_1)$ is likewise an Abelian field. We call it a proper divisor of $\Omega$, and its degree is a proper divisor of the degree of $\Omega$. For if $\mathfrak{A}$ is the group to which the number $x_1$ \emph{belongs},
\NFolio{2}{649}then $\mathfrak{G}\,|\,\mathfrak{A}$ (\Go{\Here-s-2-4}{\S~4} of this volume) is the group of the field $\Omega_1$, and it, like $\mathfrak{G}$, is an Abelian group. A divisor of $\Omega$ of the same degree as $\Omega$ is identical with $\Omega$ (cf. Vol.~I, \Go{\Here-s-1-144}{\S~144}, 149, 156).

Now if there are two nonprimitive numbers $x_1, x_2$ in $\Omega$ such that we can set
\[\Omega = R(x_1, x_2),\]
then the fields $\Omega_1 = R(x_1)$, $\Omega_2 = R(x_2)$ are proper divisors of $\Omega$, and $\Omega$ is said to be \emph{composed} of the two fields $\Omega_1, \Omega_2$.

If the field $\Omega$ admits no such representation, it is called \emph{simple}.

So if we assume it has been proved that $\Omega_1, \Omega_2$ are cyclotomic fields, that is, that all their numbers can be expressed rationally in terms of roots of unity, then the same follows for $\Omega$.

If either of the fields $\Omega_1, \Omega_2$ is decomposable, we can repeat the decomposition, and since the degrees are decreasing positive integers, we must eventually reach simple fields.

\emph{So Theorem I need only be proved for simple Abelian fields}.

But we must remember that the mere existence of a divisor by no means makes a field $\Omega$ decomposable, and that for a decomposable field the decomposition into simple fields can be carried out in quite different ways, so that the laws of divisibility that hold among numbers do not hold for fields.

We can derive a criterion for the simplicity of a field from its group.

If the group $\mathfrak{G}$ has two proper divisors $\mathfrak{A}$ and $\mathfrak{B}$ such that each element can be composed in one and only one way from an element of $\mathfrak{A}$ and an element of $\mathfrak{B}$, we call the group $\mathfrak{G}$ decomposable into the two components $\mathfrak{A}, \mathfrak{B}$. Thus $\mathfrak{G}$ is decomposable if in the product formed by composition of the parts (\Go{\Here-s-2-4}{\S~4}),
\Weq{e-2-179-1}{1}{\mathfrak{G} = \mathfrak{A}\mathfrak{B},}
each element of $\mathfrak{G}$ appears once and only once. The order of $\mathfrak{G}$ is then equal to the product of the orders of $\mathfrak{A}$ and $\mathfrak{B}$.

If there are no such divisors, the group $\mathfrak{G}$ is called indecomposable.

\NFolio{2}{650}We can then prove the theorem:

1. \emph{If the group of an Abelian field is decomposable, the field is composite as well.}

To prove this, assume that the group $\mathfrak{G}$ of the field $\Omega$ is decomposable according to formula \Go{\Here-e-2-179-1}{(1)}, and let $m, a, b$ be the orders of $\mathfrak{G},\Br  \mathfrak{A},\Br  \mathfrak{B}$. We take a number $\xi$ of the field $\Omega$ that \emph{belongs} to the group $\mathfrak{B}$, so that the substitutions of $\mathfrak{G}$ take it to $a$ distinct conjugate values, and likewise a $b$-valued number $\eta$ belonging to $\mathfrak{A}$. We can then form a number
\[x = \alpha \xi + \beta \eta\]
with \emph{rational} coefficients $\alpha, \beta$ that has $m$ distinct conjugate values, and then $\Omega = R(x)$. So $\Omega$ is composed of $R(\xi)$ and $R(\eta)$ (Vol.~I, \Go{\Here-s-1-143}{\S~143}).

If we now recall the representation of an Abelian group by a basis, derived in \Go{\Here-s-2-9}{\S~9}, 10 of this volume, then by repeatedly applying what we have just proved, we get:

2. \emph{Every Abelian field $\Omega$ can be composed of fields whose degrees are prime powers and whose groups are cyclic. The degrees of the component fields are the invariants of the group of $\Omega$.}

These theorems are complemented by the following:

3. \emph{An Abelian field of prime-power degree with a cyclic group is simple.}

If the group $\mathfrak{G}$ is cyclic, then we can represent its elements by powers $G^\gamma$ of a basis, with $\gamma$ running through a complete system of residues modulo $m$. We get all divisors $\mathfrak{A}$ of $\mathfrak{G}$ in the form
\[\mathfrak{A} = G^{b\gamma}\]
when $b$ is a divisor of $m$ and $\gamma$ runs through a complete system of residues modulo $a = m : b$.

If
\[\mathfrak{A}' = G^{b'\gamma}\]
is a second divisor of $\mathfrak{G}$ of order $a'$ and
\[b' \leqq b, \quad a' \geqq a,\]
then, if we now assume that $m$ and hence $a, b, a', b'$ are powers of a prime $q$, $b'$ is a divisor of $b$, and consequently $\mathfrak{A}$ is a divisor of $\mathfrak{A}'$.

\NFolio{2}{651}So if $\xi$ is a number of the field $\Omega$ that belongs to the group $\mathfrak{A}$, then $\xi$ is a primitive number of the field $R(\xi)$ of the $b^{\text{th}}$ degree, and this field also contains every number $\xi'$ that admits the substitutions of the group $\mathfrak{A}'$. If, then, $\mathfrak{A}$ and $\mathfrak{A}'$\Sic{2x377} are proper divisors of $\mathfrak{G}$, then $R(\xi)$ is different from $\Omega$, and $R(\xi)$ is not enlarged by adjoining $\xi'$. So $\Omega$ cannot be composed of $R(\xi)$ and $R(\xi')$ either, which proves 3.

\WSec{2}{180}{The resolvents.}{The resolvents.}
By what we have now proved, in the arguments that follow, aimed at proving Theorem I, we can restrict ourselves to Abelian fields whose degrees are prime powers and whose groups are cyclic. This is also why, for the intended application, it was enough in the preceding chapter to restrict our study to the cyclotomic fields $\Omega_m$ in which $m$ was a prime power. We keep as much as possible of the notation used there and set
\Weq{}{1}{m = q^{\varkappa},}
where $q$ is a prime and $\varkappa$ is a positive exponent, and in the case $q = 2$ we take $\varkappa > 1$. We denote by $n$ any number not divisible by $q$. Here $r$ is a primitive $m^{\text{th}}$ root of unity and $\Omega_m$ is the field of rational functions of $r$.

Now let $\Omega = R(x)$ be a simple Abelian field of the $m^{\text{th}}$ degree, so that $x$ is a root of a rational irreducible cyclic equation of the $m^{\text{th}}$ degree. If we denote the roots of this equation in a suitable order by
\Weq{e-2-180-2}{2}{x_0, x_1, x_2, \ldots, x_{m-1},}
and take $x_m = x_0$, $x_{m+1} = x_1, \ldots$, then
\[x_1 = \Phi(x_0), \quad x_2 = \Phi(x_1), \quad \ldots, \quad x_0 = \Phi(x_{m-1}),\]
where $\Phi$ denotes an integral function with rational coefficients, and the group of the field $\Omega$ consists of the powers of the substitution $(x_0, x_1)$, or of the cyclic permutations
\NFolio{2}{652}of the roots \Go{\Here-e-2-180-2}{(2)}. Every cyclic function of these quantities is a rational number. What we have to prove is that the $x$ can be expressed rationally in terms of roots of unity. If we now adjoin the $m^{\text{th}}$ root of unity $r$ to the field $\Omega$, we get a field $R(x, r)$ that contains both fields $\Omega = R(x)$ and $R(r) = \Omega_m$ as divisors.

\emph{If a number} $\omega = \Phi(x, r)$ of the field $R(x, r)$ admits all the substitutions $(x_0, x_1),\Br  (x_0, x_2),\Br  \ldots,\Br  (x_0, x_{m-1})$, then it is contained in the field $\Omega_m$; for then
\[m\,\omega = \Phi(x_0, r) + \Phi(x_1, r) + \cdots + \Phi(x_{m-1}, r),\]
and the coefficients of the powers of $r$ in this expression are not only cyclic but even symmetric functions of the roots \Go{\Here-e-2-180-2}{(2)}, hence rational numbers. This still holds even if the equation for $x$ is made reducible by adjoining $r$.

We apply this to the \emph{resolvents}
\Weq{}{3}{(r, x_0) = x_0 + r x_1 + r^2 x_2 + \cdots + r^{m-1} x_{m-1},}
and more generally, if $s$ denotes an arbitrary integer exponent,
\Weq{}{4}{(r^s, x_0) = x_0 + r^s x_1 + r^{2s} x_2 + \cdots + r^{(m-1)s} x_{m-1}.}

Conversely, we can express $x_0$ itself rationally in terms of these resolvents, namely:
\Weq{}{5}{m x_0 = \sum\limits_{0,\,m-1}^{s} (r^s, x_0).}
So if we can show that all these resolvents $(r^s, x_0)$ are cyclotomic numbers, we have reached our goal. If we set
\Weq{}{6}{(r^s, x_{\varkappa}) = x_{\varkappa} + r^s x_{\varkappa+1} + r^{2s} x_{\varkappa+2} + \cdots + r^{(m-1)s} x_{\varkappa+m-1},}
then $(r^s, x_{\varkappa})$ comes from $(r^s, x_0)$ by the substitution $(x_0, x_{\varkappa})$, and the fundamental relation
\Weq{e-2-180-7}{7}{r^{\varkappa s} (r^s, x_{\varkappa}) = (r^s, x_0).}
holds.

All these resolvents are numbers of the field $R(x, r)$; we give particular attention to the following two combinations:
\Weq{}{8}{(r^s, x_0)^m = \omega_s,}
\Weq{e-2-180-9}{9}{\Tight (r^s, x_0)^{-1} (r, x_0)^s = \alpha.}

\NFolio{2}{653}As we see at once from \Go{\Here-e-2-180-7}{(7)}, these two numbers admit the substitutions $(x_0, x_\varkappa)$ and hence are numbers of the field $\Omega_m$.

If $n$ is not divisible by $q$, then by the irreducibility of the cyclotomic equation none of the resolvents $(r^n, x_0)$ can vanish unless they all vanish; for the equation
\[(r, x_0)^m = 0\]
would be an equation for $r$ with rational coefficients that admits all the substitutions $(r, r^n)$.

Likewise, none of the resolvents $(r^s, x_0)$ can vanish unless the whole family in which $s$ has a given greatest common divisor with $m$ vanishes.

If all the $(r, x_0)$ vanish, formula \Go{\Here-e-2-180-9}{(9)} cannot be applied. But then we can look directly at the resolvents $(r^q, x_0)$, which belong to a field of degree $m q^{-1}$ arising from
\[y_0 = x_0 + x_{mq^{-1}} + x_{2mq^{-1}} + \cdots + x_{m-mq^{-1}},
\Sic{2x378}\]
and if these quantities also vanish, we go on to the resolvents $(r^{q^2}, x_0)$, and so on.

But if $(r, x_0)$ does not vanish, then by formula \Go{\Here-e-2-180-9}{(9)} we can express all the $(r^s, x_0)$ rationally in terms of $(r, x_0)$ and cyclotomic numbers.

For our purpose, then, it is enough to prove that the \emph{nonvanishing resolvents} $(r, x_0)$ \emph{are cyclotomic numbers}.

If we let $n$ run through a complete system of incongruent numbers not divisible by $q$, then
\[\sum n \equiv 0 \pmod{m},\]
since the numbers $n$ fall into pairs that add to $m$. It follows from \Go{\Here-e-2-180-7}{(7)} that the product
\Weq{e-2-180-10}{10}{\prod\limits^{n} (r^n, x_0) = a}
is a number in $\Omega_m$. But since this number, moreover, remains unchanged when any of the substitutions $(r, r^n)$ is made in it, $a$ is a \emph{rational number}.

\NextFolio{2}{654}\WSec{2}{181}{Preparation for the proof.}{Preparation for the proof.}
By the arguments of the preceding section, all that is still needed to prove the great Theorem I is to show that the number
\[\omega = (r, x_0)^m\]
contained in $\Omega_m$ is the $m^{\text{th}}$ power of a cyclotomic number.

1. \emph{The essential property of the numbers $\omega_n$ conjugate to $\omega$ on which the proof rests is that}
\Weq{e-2-181-1}{1}{\omega_n^{-1} \omega_1^n = \alpha^m}
\emph{is the $m^{\text{th}}$ power of a number in $\Omega_m$.}

Here $n$ can be any number not divisible by $q$. If we take the norms of the right- and left-hand sides of \Go{\Here-e-2-181-1}{(1)} in the field $\Omega_m$ and denote the norm of the number $\alpha$ by $a$, which is a rational number, then, since every $\omega_n$ has the same norm as $\omega$, we get
\[N(\omega)^{n-1} = a^m.\]

Now if $m$ is odd, we can take $n = 2$ here and get, as a \emph{consequence of 1}:

2. \emph{The norm of $\omega$ is the $m^{\text{th}}$ power of a rational number}:
\Weq{}{2}{N(\omega) = a^m.}

If $m$ is a power of 2, this inference is no longer valid. All that follows from 1 is that $N(\omega)^2$ is the $m^{\text{th}}$ power of a rational number. Even so, as we see from \Go{\Here-e-2-180-10}{(10) of the preceding section}, the numbers $\omega$ must still satisfy condition 2 in this case as well. It no longer follows of itself from 1, but is an additional property.

\emph{What we have to prove is that from 1 and 2 it follows that $\omega$ itself is the $m^{\text{th}}$ power of a cyclotomic number, though that number may lie in a higher field.}

To do this, however, we must examine how the numbers $\omega$ decompose into their prime factors in the field $\Omega_m$.

As we proved in \Go{\Here-s-2-169}{\S~169}, the prime $q$ and the $\varphi(m)^{\text{th}}$ power of a prime $\sigma = 1 - r$ in $\Omega_m$
\NFolio{2}{655}are associated. So if $\sigma^k$ is the power of $\sigma$ contained in $\omega$, we set
\[\omega = \sigma^k \omega',\]
where $\omega'$ is coprime to the prime $q$. Taking the norm gives, by 2,
\[a^m = q^k b,\]
where $b$ is a rational number that in lowest terms has the prime $q$ in neither numerator nor denominator. But this shows that $k$ must be divisible by $m$, giving us our first result:

3. \emph{The exponent of the prime $\sigma$ contained in $\omega$ is always divisible by $m$.}

Let $p$ now be a prime different from $q$ and $\mathfrak{p}_\xi$ a prime factor of $p$ in the field $\Omega_m$. We let $\xi$ run through the sequence of numbers $\xi_1, \xi_2, \ldots, \xi_e$ specified more precisely for the different cases in \Go{\Here-s-2-172}{\S~172}, so that
\Weq{e-2-181-3}{3}{p = \mathfrak{p}_{\xi_1}\mathfrak{p}_{\xi_2}\ldots\mathfrak{p}_{\xi_e},}
and assume that $\mathfrak{p}_\xi^{k_\xi}$ is the power of $\mathfrak{p}_\xi$ contained in $\omega$. Then the power of $\mathfrak{p}_{n\xi}$ contained in $\omega_n$ is $\mathfrak{p}_{n\xi}^{k_\xi}$, and if we determine $n'$ from the congruence
\Weq{}{4}{n n' \equiv 1 \pmod{m},}
then $\mathfrak{p}_\xi^{k_{n'\xi}}$ is the power of $\mathfrak{p}_\xi$ contained in $\omega_n$. Thus in
\Weq{}{5}{\omega_n^{-1} \omega_1^n \text{ the power } \mathfrak{p}_\xi^{n k_\xi - k_{n'\xi}}}
is contained, and by 1 the exponent of this power must be divisible by $m$.

Thus for every $n$ not divisible by $q$ we get the congruence
\Weq{}{6}{n k_\xi \equiv k_{n'\xi} \pmod{m},}
in which we can now also replace $\xi$ by $n\xi$, giving
\Weq{e-2-181-7}{7}{n k_{n\xi} \equiv k_\xi \pmod{m}.}
Taking $\xi = 1$ here and then putting $\xi, \xi'$ for $n, n'$ and $k$ for $k_1$, we get from \Go{\Here-e-2-181-7}{(7)}
\Weq{e-2-181-8}{8}{k_\xi \equiv \xi' k \pmod{m},}
where $k$ now has the same value for all $\xi$, and $\xi, \xi'$ are related by the congruence
\[\xi \xi' \equiv 1 \pmod{m}.\]

\NFolio{2}{656}If we take $n = p$, then $\mathfrak{p}_{p\xi} = \mathfrak{p}_\xi$ (\Go{\Here-s-2-172}{\S~172}), so $k_{p\xi} = k_\xi$ as well, and \Go{\Here-e-2-181-7}{(7)} and \Go{\Here-e-2-181-8}{(8)} give
\Weq{e-2-181-9}{9}{k(p-1) \equiv 0 \pmod{m}.}

Important consequences follow. First, if $p - 1$ is not divisible by $q$, then $k$ must be divisible by $m$, and so we have the theorem:

4. \emph{The prime factors of a prime $p$ that is not congruent to 1 modulo $q$ are contained in $\omega$ only in powers whose exponents are divisible by $m$.}

If, when $m$ is a power of 2, $p - 1$ is divisible by 2 but not by 4, so that $p \equiv -1 \pmod{4}$, then \Go{\Here-e-2-181-9}{(9)} shows only that $k$ is divisible by $\tfrac{1}{2} m$, not that $k$ is divisible by $m$. Apart from multiples of $m$, the exponent of the power of $\mathfrak{p}_\xi$ contained in $\omega$ is equal to $k$, and if $k$ is divisible by $m$, everything is as in case 4. But if $k$ is divisible by $\tfrac{1}{2} m$ and not by $m$, so that
\[k \equiv \tfrac{1}{2} m \pmod{m},\]
then $k - \tfrac{1}{2} m$ is divisible by $m$, and with decomposition \Go{\Here-e-2-181-3}{(3)} in mind we can state the theorem as follows:

5. \emph{If $m$ is a power of 2 and $p$ is a prime congruent to $-1$ modulo 4, the exponent $h$ can be chosen so that all prime factors of $p$ are contained in}
\[\omega \sqrt{p}^{-hm}\]
\emph{only in powers whose exponents are divisible by $m$.}

Finally, let $p - 1$ be divisible by $q$ or, if $m$ is even, by 4. If $m_1$ is the greatest common divisor of $m$ and $p - 1$, and
\[m = m_1 m_2,\]
then by \Go{\Here-e-2-181-9}{(9)} $k$ must be divisible by $m_2$, and if we set
\[k = h m_2,\]
then by \Go{\Here-e-2-181-8}{(8)} $\omega$ contains the product
\Weq{e-2-181-10}{10}{\left(\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'}\right)^{h m_2}.}
Apart from this, the prime factors $\mathfrak{p}_\xi$ occur in $\omega$ only in powers whose exponents are divisible by $m$.

\NFolio{2}{657}In this case, by \Go{\Here-s-2-172}{\S~172}, III, $\xi$ runs through a complete system of residues modulo $m_1$ not divisible by $q$, and in \Go{\Here-e-2-181-10}{(10)} we can take $\xi'$ to mean the least positive solution of the congruence
\[\xi\xi' \equiv 1 \pmod{m_1},\]
because changing the exponents $\xi'$ in \Go{\Here-e-2-181-10}{(10)} by multiples of $m_1$ introduces only $m^{\text{th}}$ powers of the prime factors $\mathfrak{p}$.

We can then apply Kummer's theorem [\Go{\Here-e-2-174-16}{\S~174, (16)}] to the product \Go{\Here-e-2-181-10}{(10)}, replacing $m$ there by $m_1$. Taking $r_1 = r^{m_2}$ to be an $m_1^{\text{th}}$ root of unity and the $\eta$ to be certain periods of the $p^{\text{th}}$ roots of unity, we get
\[\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'} = (r_1, \eta)^{m_1},\]
and consequently
\Weq{}{11}{(\prod\limits^{\xi} \mathfrak{p}_\xi^{\xi'})^{hm_2} = (r_1, \eta)^{hm}.}

So we have the theorem:

6. \emph{If $p$ is a prime and $p-1$ is divisible by $q$ or, when $q=2$, by 4, then the positive exponent $h$ can be chosen so that the number in $\Omega_m$}
\[\omega (r_1, \eta)^{-hm}\]
\emph{contains the prime factors of $p$ only in powers whose exponents are divisible by $m$.}

Nor do we any longer need to distinguish theorem 5 from theorem 6; for when $m_1 = 2$, 6 becomes 5, since $r_1 = -1$ then, and by Vol.~I, \Go{\Here-s-1-171}{\S~171},
\[(r_1, \eta)^m = (-1, \eta)^m = \sqrt{p}^{\,m}\]
\footnote{The author neglected to single out the case of theorem 5 in his paper in vol.~8 of Acta Mathematica.}.

We can put the results of theorems 3 to 6 into a single formula: if $\varepsilon$ denotes a unit functional and $\varphi$ an arbitrary functional of the field $\Omega_m$, and $p$ runs through a sequence of primes congruent to 1 modulo $q$, with the same prime $p$ possibly occurring more than once, then
\Weq{e-2-181-12}{12}{\omega = (r, x_0)^m = \varepsilon \varphi^m \prod\limits^{p} (r^{m_2}, \eta)^m.}

\NFolio{2}{658}The cyclotomic resolvents $(r^{m_2}, \eta)$ occurring in these formulas are cyclotomic numbers in a higher field. Their $m^{\text{th}}$ powers, however, are numbers contained in the field $\Omega_m$ and under the substitution $(r, r^n)$ go over into
\[(r^{n m_2}, \eta)^m.\]
Likewise the combinations
\Weq{e-2-181-13}{13}{(r^{n m_2}, \eta)^{-1} (r^{m_2}, \eta)^n}
are contained in the field $\Omega_m$ [\Go{\Here-e-2-174-9}{\S~174, (9)}, \Go{\Here-e-2-174-11}{(11)}]. These resolvents are special cases of the general resolvent $(r, x_0)$. From \Go{\Here-e-2-181-12}{(12)}, if we denote by $\varphi_n, \varepsilon_n$ the functionals conjugate to $\varphi$ and $\varepsilon$, we get
\Weq{e-2-181-14}{14}{\omega_n = \varepsilon_n \varphi_n^m \prod\limits^{p} (r^{m_2 n}, \eta)^m.}

This formula tells us the most important properties of the functionals $\varphi_n$ and $\varepsilon_n$, first:

7. \emph{The functionals $\varphi_n^m$ are associated with numbers of the field $\Omega_m$ and so belong to the principal class (\Go{\Here-s-2-152}{\S~152}).}

By 1, $\omega_n^{-1} \omega_1^n = \alpha^m$ is the $m^{\text{th}}$ power of a number in $\Omega_m$. Since the combinations \Go{\Here-e-2-181-13}{(13)} are also numbers in $\Omega_m$, we can set
\[\prod\limits^{p} (r^{m_2 n}, \eta)^{-1} (r^{m_2}, \eta)^n = \frac{\alpha}{\beta}\]
and get from \Go{\Here-e-2-181-14}{(14)}
\[\varepsilon_n^{-1} \varepsilon_1^n (\varphi_n^{-1} \varphi_1^n)^m = \beta^m,\]
where $\beta$ is a number in $\Omega_m$.

This shows that the product
\[\beta \varphi_n \varphi_1^{-n} = \varepsilon\]
is a unit functional of the field $\Omega_m$, and from this we get the following two theorems for the functionals $\varphi_n$ and the unit functionals $\varepsilon_n$:

8. \emph{The conjugate functionals $\varphi_n$ have the property that all the products}
\[\varphi_n \varphi_1^{-n}\]
\emph{belong to the principal class.}

9. \emph{The unit functionals $\varepsilon_n$ have the property that the products}
\[\varepsilon_n \varepsilon_1^{-n} = \varepsilon^m\]
\emph{are $m^{\text{th}}$ powers of unit functionals.}

\NFolio{2}{659}For the proof of the main Theorem I, everything now turns on proving the two theorems that are to be deduced from the properties of the functionals $\varphi$ and $\varepsilon$:

A. \emph{The functionals $\varphi_n$ belong to the principal class.}

If we can take this lemma for granted, then $\varphi_n$ is associated with a number $\alpha_n$, and with a slightly different meaning for $\varepsilon_n$ we can write formula \Go{\Here-e-2-181-14}{(14)} as
\Weq{e-2-181-15}{15}{\omega_n = \varepsilon_n \alpha_n^m \prod\limits^{p} (r^{m_2 n}, \eta)^m.}

But in this formula $\varepsilon_n$ is a \emph{numerical unit} of the field $\Omega_m$ that satisfies theorem 9.

So if we can prove from theorem 9 the second lemma as well:

B. \emph{A numerical unit $\varepsilon_n$ of the field $\Omega_m$ that satisfies theorem 9 is the $m^{\text{th}}$ power of a unit in $\Omega_m$, multiplied by a power of $r$;}

\noindent then we can take the $m^{\text{th}}$ root in \Go{\Here-e-2-181-15}{(15)} and get, if $\varrho$ denotes a root of unity possibly of order higher than $m$ and $\alpha$ denotes a number of the field $\Omega_m$,
\Weq{}{16}{(r, x_0) = \varrho \alpha \prod\limits^{p} (r^{m_2}, \eta),}
where we now have only cyclotomic numbers on the right, thus proving Theorem I.

\WSec{2}{182}{Proof of the first lemma for an odd $m$.}{Proof of the first lemma for an odd m.}
In the preceding section we made the proof of theorem I depend on two lemmas, which we must now set about proving.

We state the first of these lemmas as follows:

a) \emph{If $\varphi_n$ is a system of nonzero conjugate functionals of the field $\Omega_m$ for which}
\[\varphi_n^m \text{ and } \varphi_n^{-1} \varphi_1^n\]
\emph{are known to belong to the principal class, then the functionals $\varphi$ themselves belong to the principal class.}

\NFolio{2}{660}The theorem will be proved if we can show that some power $\varphi^k$ of $\varphi$ whose exponent is not divisible by $q$ belongs to the principal class. For if $\alpha, \beta$ are numbers in $\Omega_m$ and
\[\varphi^m = \varepsilon' \alpha, \quad \varphi^k = \varepsilon'' \beta,\]
we can choose the rational integers $x, y$ so that
\[mx + ky = 1,\]
and then
\[\varphi = \varphi^{mx} \varphi^{ky} = \varepsilon''' \alpha^x \beta^y.\]
Thus if $\varepsilon',\Br  \varepsilon'',\Br  \varepsilon'''$ are units, $\varphi$ itself is associated with a number.

As matters stand today, the proof for even $m$ has to take quite a different course from the proof for odd $m$, so we begin with the easier case of odd $m$\footnote{Cf., however, Hilbert's new proof, in which the distinction between even and odd $m$ is much less pronounced (\Go{\Here-f-2-648}{p.~648}).}.

If $\alpha, \beta$ again stand for arbitrary numbers of the field $\Omega_m$ and $\varepsilon$ for unit functionals, we can express the assumptions made about $\varphi_n$ in a) by the two formulas:
\Weq{e-2-182-1}{1}{\varphi_n^m = \varepsilon \beta,}
\Weq{e-2-182-2}{2}{\Tight \varphi_n = \varepsilon \alpha \varphi_1^n.}

We will now solve the problem step by step.

First, let $\sigma$, as before, be the prime factor contained in $q$ that is a number in $\Omega_m$, and let $\sigma^k$ be the power of $\sigma$ contained in $\varphi$. We set
\Weq{}{3}{\varphi = \sigma^k \psi,}
where $\psi$ is a functional relatively prime to $q$ that satisfies the same conditions \Go{\Here-e-2-182-1}{(1)}, \Go{\Here-e-2-182-2}{(2)} as $\varphi$; and if either belongs to the principal class, so does the other. So we need only prove theorem a) under the assumption that $\varphi$ is relatively prime to $q$.

Now let $p$ be a prime number other than $q$ whose decomposition into prime factors takes the form
\Weq{e-2-182-4}{4}{p = \prod\limits^{\xi} \mathfrak{p}_\xi,}
\NFolio{2}{661}where $\xi$ runs through the sequence of numbers specified more precisely in \Go{\Here-s-2-172}{\S~172}. Let $\mathfrak{p}_\xi^{k_\xi}$ be the power of $\mathfrak{p}_\xi$ contained in $\varphi$, so that if we set
\[\varphi = \chi \prod\limits^{\xi} \mathfrak{p}_\xi^{k_\xi},\]
then $\chi$ is relatively prime to $p$ and is related to no prime numbers other than those to which $\varphi$ itself is related (see the end of \Go{\Here-s-2-173}{\S~173}). This gives
\Weq{e-2-182-5}{5}{\varphi_n = \chi_n \prod\limits^{\xi} \mathfrak{p}_{n\xi}^{k_\xi},}
and here again we let $n$ run through the sequence of numbers $\xi$. If we also set
\[\psi = \prod\limits^{\xi} \chi_\xi,\]
then $\psi$ too is relatively prime to $p$ and is related to no prime numbers other than those to which $\varphi$ is related, and from \Go{\Here-e-2-182-5}{(5)}, using \Go{\Here-e-2-182-4}{(4)}, we get
\Weq{}{6}{\prod\limits^{\xi} \varphi_\xi = \psi\, p^{\Sigma k_\xi},}
which shows that the functional $\psi$ satisfies the same two conditions \Go{\Here-e-2-182-1}{(1)}, \Go{\Here-e-2-182-2}{(2)} as $\varphi$.

It also follows that if the $\varphi_\xi$ lie in the principal class, then so does $\psi$.

But if $p-1$ is not divisible by $q$, we can draw the converse conclusion as well.

For by \Go{\Here-e-2-182-2}{(2)}, $\varphi_\xi$ is equivalent to $\varphi^\xi$, and consequently
\[\begin{gathered}
\prod\limits^{\xi} \varphi_\xi \ \text{equivalent}\ \varphi^{\Sigma\xi}, \\
\text{equivalent}\ \psi.
\end{gathered}\]
So if $\psi$ is associated with a number, the same is true of $\varphi^{\Sigma\xi}$. But by the theorem of \Go{\Here-s-2-172}{\S~172}, if $p-1$ is not divisible by $q$, $\sum \xi$ is not divisible by $q$ either, and so $\varphi$ itself belongs to the principal class.

If $\psi$ is still related to other prime numbers that are not congruent to 1 modulo $q$, we can repeat this argument and arrive at the following theorem:

\emph{Theorem a) is proved in general if it can be proved under the assumption that $\varphi$ is related only to prime numbers congruent to 1 modulo $q$.}

\NFolio{2}{662}With this assumption on the functionals $\varphi_n$, we can apply Kummer's theorem in the form given in \Go{\Here-s-2-174}{\S~174}, 3.

From now on we denote by $\varepsilon$ unit functionals whose precise identity does not matter, and set
\Weq{e-2-182-7}{7}{\Phi_n = \prod\limits^{t} \varphi_{nt'}^{t} = \varepsilon\, \vartheta_n^m,}
where $t$ runs through the residues modulo $m$ that are less than $m$ and not divisible by $q$, and $t'$ is determined by $t\,t' \equiv 1 \pmod{m}$. Then $\vartheta_n$ is a cyclotomic number in a larger field, with its $m^{\text{th}}$ power in $\Omega_m$, and it satisfies the second condition that
\Weq{e-2-182-8}{8}{\vartheta_n^{-1} \vartheta_1^n = \alpha}
is a number of the field $\Omega_m$.

We now introduce a notation that is often used. By $E(x)$ we mean the greatest integer contained in the real number $x$, and by $(x)$ the remainder, which is always a proper fraction and is to be taken as zero if $x$ itself is an integer. Thus
\Weq{e-2-182-9}{9}{x = E(x) + (x).}

If $x$ is an integer, then in this notation
\[m \left(\frac{x}{m}\right)\]
is also an integer, namely the least positive remainder on dividing $x$ by $m$.

In formula \Go{\Here-e-2-182-7}{(7)} the index of the functionals $\varphi$ is determined only modulo $m$. The exponent, on the other hand, is reduced to its least residue modulo $m$. So if in \Go{\Here-e-2-182-7}{(7)} we replace the index $t'$ by $n' t'$, then $t$ must be replaced by the remainder on dividing $n t$ by $m$, that is, [by \Go{\Here-e-2-182-9}{(9)}] by
\[m \left(\frac{n t}{m}\right) = n t - m E\left(\frac{n t}{m}\right),\]
and we can write
\[\Phi_n = \prod\limits^{t} \varphi_{t'}^{\,n t - m E\left(\frac{n t}{m}\right)} = \varepsilon\, \vartheta_n^m.\]
On the other hand,
\[\Phi_1 = \prod\limits^{t} \varphi_{t'}^{t} = \varepsilon\, \vartheta_1^m,\]
\NFolio{2}{663}so by \Go{\Here-e-2-182-8}{(8)}
\Weq{}{10}{\Phi_1^n \Phi_n^{-1} = \prod\limits^{t} \varphi_{t'}^{\,m E\left(\frac{n t}{m}\right)} = \varepsilon\, \alpha^m.}
Thus the quotient
\[\left(\frac{\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)}}{\alpha}\right)^m\]
is a unit functional, and since it is also the $m^{\text{th}}$ power of a functional in $\Omega_m$, the base of this power is a unit too. That is,
\[\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)} = \varepsilon \alpha,\]
and this product belongs to the principal class. But by our assumption
\[\varphi_{t'}\ \text{equivalent to}\ \varphi^{t'},\]
and therefore
\[\prod\limits^{t} \varphi_{t'}^{\,E\left(\frac{n t}{m}\right)}\ \text{equivalent to}\ \varphi^{\sum\limits^{t} t' E\left(\frac{n t}{m}\right)},\]
and this holds for any $n$ not divisible by $q$.

So if we can show that $n$ can be chosen so that the sum
\[S_n = \sum\limits^{t} t' E\left(\frac{n t}{m}\right)\]
is not divisible by $q$ either, we have proved theorem a).

We will first recast the sum $S_n$, reducing the question to the much simpler case in which $m$ is a prime number.

If $m$ is a power of $q$ higher than the first, we set
\[m = q m', \quad t = t_1 + q t_2, \quad
\begin{aligned}
t_1 &= 1, 2, \dots, q-1 \\
t_2 &= 0, 1, \dots, m'-1.
\end{aligned}\]

Here $m'$ is still a power of $q$, the summation index $t_1$ runs through the sequence of numbers $1, 2, \dots, q-1$, and $t_2$ runs through the sequence $0, 1, 2, \dots, m'-1$. We determine $t_1'$ from the congruence
\[t_1 t_1' \equiv 1 \pmod{q}\]
and find
\[t' \equiv t_1' \pmod{q}.\]

\NFolio{2}{664}We then have
\Weq{}{11}{S_n = \sum\limits^{t} t' E\left(\frac{t n}{m}\right) \equiv \sum\limits^{t_1} t_1' \sum\limits^{t_2} E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right) \pmod{q}.}

Now we assume $n < q$, and hence $n t_1 < m$ as well, so that $n t_1 : m$ is a proper fraction. Then
\[\begin{aligned}
\text{a)} \quad E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right)
  &\quad \text{is either}\quad = E\left(\frac{n t_2}{m'}\right) \\
\text{b)} \quad
  &\quad \text{or}\quad = E\left(\frac{n t_2}{m'}\right) + 1,
\end{aligned}\]
and case b) occurs only if an integer lies between
\[\frac{n t_2}{m'}\ \text{and}\ \frac{n t_2}{m'} + \frac{n t_1}{m}.\]
But this is so only if the difference between $n t_2 : m'$ and the next larger integer is less than $n t_1 : m$, that is, if
\Weq{e-2-182-12}{12}{E\left(\frac{n t_2}{m'}\right) + 1 - \frac{n t_2}{m'} < \frac{n t_1}{m}.}

If we let $t_2$ run through all its values in the expression on the left of \Go{\Here-e-2-182-12}{(12)},
\Weq{e-2-182-13}{13}{E\left(\frac{n t_2}{m'}\right) + 1 - \frac{n t_2}{m'},}
we get positive rational fractions with denominator $m'$, none greater than one and no two equal. For if two of the values obtained from \Go{\Here-e-2-182-13}{(13)} by substituting $t_2', t_2''$ for $t_2$ were equal, then $\dfrac{n(t_2' - t_2'')}{m'}$ would have to be an integer. This is impossible, since $n$ is relatively prime to $m'$ and $t_2' - t_2''$ is less than $m'$. The expressions \Go{\Here-e-2-182-13}{(13)} therefore run through the values
\Weq{e-2-182-14}{14}{\frac{1}{m'}, \frac{2}{m'}, \dots, \frac{m'-1}{m'}, 1,}
in some order, and if $a$ is any positive fraction, then $E(m' a)$ is the number of terms in \Go{\Here-e-2-182-14}{(14)} no greater than $a$. So by \Go{\Here-e-2-182-12}{(12)} the number of values of $t_2$ for which case b) occurs is $E\left(\dfrac{n t_1}{q}\right)$, and we have
\[\sum\limits^{t_2} E\left(\frac{n t_2}{m'} + \frac{n t_1}{m}\right) = \sum\limits^{t_2} E\left(\frac{n t_2}{m'}\right) + E\left(\frac{n t_1}{q}\right).
\Sic{2x380}\]

\NFolio{2}{665}To form $S_n$ we multiply this equation by $t_1'$ and sum. This gives
\[S_n \equiv \sum\limits^{t_1'} t_1' \sum\limits^{t_2} E\left(\frac{n t_2}{m'}\right)
+ \sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right) \pmod{q}.
\Sic{2x381}\]

Now $\sum t_1' = \sum t_1 \equiv 0 \pmod{q}$, since the $t_1$ can be paired off to give sums of $q$, and it follows that
\Weq{e-2-182-15}{15}{S_n \equiv \sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right) \pmod{q}.}

The sum on the right is formed in just the same way as $S_n$ itself when $m$ is a prime number. But in this case we have
\[\frac{n t_1}{q} = E\left(\frac{n t_1}{q}\right) + \left(\frac{n t_1}{q}\right)\]
\[\Tight \frac{(q-n) t_1}{q} = E\left(\frac{(q-n) t_1}{q}\right) + \left(\frac{(q-n) t_1}{q}\right),\]
and adding gives
\[t_1 = E\left(\frac{n t_1}{q}\right) + E\left(\frac{(q-n) t_1}{q}\right)
+ \left(\frac{n t_1}{q}\right) + \left(\frac{(q-n) t_1}{q}\right).\]
The sum of the two positive proper fractions has to be an integer, so its only possible value is 1. It follows that
\[E\left(\frac{n t_1}{q}\right) + E\left(\frac{(q-n) t_1}{q}\right) = t_1 - 1,\]
and multiplying by $t_1'$ and summing over all values of $t_1$ from 1 to $q - 1$ gives
\[\sum\limits^{t_1} t_1' E\left(\frac{n t_1}{q}\right)
+ \sum\limits^{t_1} t_1' E\left(\frac{(q-n) t_1}{q}\right) \equiv -1 \pmod{q}.\]

So the two sums on the left certainly cannot both be divisible by $q$. Expression \Go{\Here-e-2-182-15}{(15)} then shows that of the two sums $S_n$ and $S_{q-n}$ at least one is certainly not divisible by $q$.

And that is what we had to prove.

\NextFolio{2}{666}\WSec{2}{183}{Proof of the second lemma for an odd $m$.}{Proof of the second lemma for an odd m.}
The second lemma still to be proved, according to \Go{\Here-s-2-181}{\S~181}, is the following:

2. \emph{If $\varepsilon_n$ is a system of conjugate numerical units of the field $\Omega_m$ satisfying the condition that}
\Weq{e-2-183-1}{1}{\varepsilon_n \varepsilon_1^{-n} = \mathcal{E}^m}
\emph{is the $m^{\text{th}}$ power of a unit in $\Omega_m$, then the $\varepsilon_n$ themselves are $m^{\text{th}}$ powers of units in $\Omega_m$ multiplied by a root of unity of the form $r^{nk}$.}

This proof too is quite elementary when $m$ is odd. So here as well we consider this case first.

By \Go{\Here-s-2-178}{\S~178}, 1, we can write every unit of the field $\Omega_m$ in the form
\Weq{e-2-183-2}{2}{\varepsilon = \pm r^k \mathcal{E}(r), \quad \varepsilon_n = \pm r^{nk} \mathcal{E}(r^n),}
where $\mathcal{E}(r)$ is a \emph{real unit of the field} $\Omega_m$. Thus $\mathcal{E}(r)$ satisfies the condition
\Weq{}{3}{\mathcal{E}(r) = \mathcal{E}(r^{-1}),}
from which, by \Go{\Here-e-2-183-2}{(2)}, we get
\Weq{e-2-183-4}{4}{\varepsilon_1 \varepsilon_{-1} = \mathcal{E}(r)^2;}
but from \Go{\Here-e-2-183-1}{(1)}, on setting $n = -1$, we find
\[\varepsilon_1 \varepsilon_{-1} = \mathcal{E}^m.\]
That is, the left side of \Go{\Here-e-2-183-4}{(4)} is the $m^{\text{th}}$ power of a unit in $\Omega_m$, and so
\Weq{e-2-183-5}{5}{\mathcal{E}(r)^2 = \mathcal{E}^m}
too is the $m^{\text{th}}$ power of such a unit.

Since $m$ is odd, we can choose the rational integer $x$ so that
\Weq{e-2-183-6}{6}{2 x + m = 1,}
and it follows that
\[\mathcal{E}(r) = \mathcal{E}(r)^{2x} \mathcal{E}(r)^m.\]
\NFolio{2}{667}So if, using \Go{\Here-e-2-183-5}{(5)}, we set
\[\mathcal{E}^x \mathcal{E}(r) = e(r),\]
it follows that
\Weq{e-2-183-7}{7}{\mathcal{E}(r) = e(r)^m.}

But \Go{\Here-e-2-183-7}{(7)} proves theorem 2, and thus, for \emph{odd $m$}, the whole of theorem I as well.

This last step fails for even $m$ as well, because equation \Go{\Here-e-2-183-6}{(6)} can then no longer be solved.

\WSec{2}{184}{Preliminaries concerning the case of an even $m$.}{Preliminaries concerning the case of an even m.}
When $m$ is a power of 2, we take quite a different path, on which we may begin with a few preliminary remarks.

We saw in \Go{\Here-s-2-182}{\S~182} that the first lemma is proved if we can show that some power of $\varphi$ whose exponent is not divisible by $q$ belongs to the principal class. Of the two properties of the functional $\varphi$, this uses only the first, namely that the $m^{\text{th}}$ power of $\varphi$ belongs to the principal class.

Now by the general theorems in \Go{\Here-s-2-154}{\S~154}, in any field we know an exponent $h$, namely the number of ideal classes, for which $\varphi^h$ belongs to the principal class when $\varphi$ is any functional in that field.

So if we can prove that the \emph{class number $h$ in the field $\Omega_m$ is an odd number when $m$ is a power of 2,} then lemma 1 is proved without anything further.

That will be the aim of our investigations in the next chapters.

The situation with the second lemma is similar. From the assumptions in \Go{\Here-s-2-183}{\S~183}, 2, we can derive formula \Go{\Here-e-2-183-5}{\S~183, (5)} just as before, but all we can conclude from it is that $\mathcal{E}(r)$ is the $\frac{1}{2} m^{\text{th}}$ power of a real unit $e(r)$.

So if we take the first lemma as proved, formula \Go{\Here-e-2-181-14}{\S~181, (14)} gives
\Weq{e-2-184-1}{1}{(r^n, x_0) = \varrho_n \sqrt{e(r^n)}\ \alpha_n\ \prod(r^{m_2 n}, \eta),}
\NFolio{2}{668}where $\varrho_n$ is a root of unity of degree $m^2$, and $\alpha_n$ is a number in $\Omega_m$. It remains to prove that $e(r^n)$ is the \emph{square of a unit} in $\Omega_m$.

Since $e(r)$ is a real unit,
\Weq{}{2}{e(r^n) = e(r^{-n}),}
and we also stipulate that the sign of the root is to be chosen (as we can always do by choosing $\varrho_n$ suitably) so that
\Weq{}{3}{\sqrt{e(r^n)} = \sqrt{e(r^{-n})}.}

By assumption the product $(r^n, x_0)\,(r^{-n}, x_0)$ is a number of the field $\Omega_m$ that is unchanged by the substitution $(r, r^{-1})$, that is, a real number. Further, by \Go{\Here-e-2-174-5}{\S~174, (5)},
\[(r^{m_2 n}, \eta)\,(r^{-m_2 n}, \eta) = \pm p,\]
so this too is real. Likewise $\alpha_n \alpha_{-n}$ is real, and from \Go{\Here-e-2-184-1}{(1)} it follows that
\[\varrho_n \varrho_{-n} = \frac{(r^n, x_0)\,(r^{-n}, x_0)}
{e(r^n)\ \alpha_n \alpha_{-n}\ \prod(r^{m_2 n}, \eta)\,(r^{-m_2 n}, \eta)}\]
is a real number, which, being a root of unity, can only be $= \pm 1$.

Now we can make any substitution $(r, r^n)$ in the equation that follows from this for $n = 1$,
\[(r, x_0)\,(r^{-1}, x_0) = \pm\ e(r)\ \alpha_1 \alpha_{-1}\ \prod(\pm p).\]
This shows that the sign of $\varrho_n \varrho_{-n}$ is independent of $n$, so that
\Weq{e-2-184-4}{4}{\varrho_n \varrho_{-n} = \varrho_1 \varrho_{-1} = \pm 1.}
Next we derive from \Go{\Here-e-2-184-1}{(1)} that
\Weq{e-2-184-5}{5}{\varrho_n \varrho_1^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n}
= \frac{(r^n, x_0)\,(r, x_0)^{-n}}
{\alpha_n \alpha_1^{-1}\ \prod(r^{m_2 n}, \eta)\,(r^{m_2}, \eta)^{-n}},}
and the right side is a number of the field $\Omega_m$. But the left side shows that it is a unit, so if $\mathcal{E}(r)$ denotes a real unit we can write
\Weq{e-2-184-6}{6}{\varrho_n \varrho_1^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n} = r^k \mathcal{E}(r).}
Substituting this value into formula \Go{\Here-e-2-184-5}{(5)} and making the substitution $(r, r^{-1})$ gives
\Weq{e-2-184-7}{7}{\varrho_{-n} \varrho_{-1}^{-1} \sqrt{e(r^n)}\ \sqrt{e(r)}^{-n} = r^{-k} \mathcal{E}(r),}
\NFolio{2}{669}and multiplying \Go{\Here-e-2-184-6}{(6)} and \Go{\Here-e-2-184-7}{(7)}, with \Go{\Here-e-2-184-4}{(4)} taken into account, gives
\Weq{e-2-184-8}{8}{e(r^n)\, e(r)^{-n} = \mathcal{E}(r)^2.}

In our investigations of the class number we will also arrive at the theorem:

\emph{A unit $e(r)$ of the real field $H_m$ that is positive along with all its conjugates is the square of a unit in the field $H_m$.}

But formula \Go{\Here-e-2-184-8}{(8)} shows that the unit $\pm e(r)$ has this property, and hence that $e(r)$ (since $-1 = i^2$ too is the square of a unit) is the square of a unit of the field $\Omega_m$.

This reduces the question to proving the two theorems just mentioned. Their proof comes as the capstone of a chain of arguments that is long but exceedingly rich in interesting connections, and that will occupy the next chapters.

\UnitStart{c-2-23}{2}{Chapter 23. Class number.}{Volume II, Chapter 23}
\NextFolio{2}{670}\ChapterHead{Twenty-third Chapter.}{Class number.}
\WSec{2}{185}{Dirichlet's theorem on the units.}{Dirichlet’s theorem on the units.}
The investigations into the number of ideal classes in an algebraic field, which are now to supply what the proofs of the preceding chapter still need, use the methods that Dirichlet introduced into number theory\footnote{Dirichlet, Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres. Crelle's Journal, vols.~19, 21. Dirichlet's Werke, vol.~I (1839, 1840). (The posthumous papers of Gauss, ``De nexu inter multitudinem classium etc.'' Gauss Werke, vol.~II, also belong here.) The first to apply these principles to cyclotomic numbers was Kummer [Crelle's Journal, vols.~35, 40 (1847, 1850); Liouville's Journal, vol.~16 (1851)]. The general theory of units was also founded by Dirichlet [Dirichlet's Werke, vol.~I, pp.~622, 633, 639 (1840, 1842, 1846)]. It was Dedekind who gave the general theory of units and showed how to determine the class numbers: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4th ed., \S~183 f. Minkowski, Geometrie der Zahlen.}.

These investigations are no longer purely algebraic, since they involve transcendental functions and numbers, such as the natural logarithm and the number $\pi$. They also make use of passages to the limit, as in integral calculus, and we have already drawn a fine result from these in \Go{\Here-s-2-156}{\S~156}.

The investigations we will deal with first are quite general, that is, they apply to every algebraic number field, and there is no gain in simplicity from restricting them to particular fields, such as cyclotomic fields.

\NFolio{2}{671}So let $\Omega$ be a field of the $n^{\text{th}}$ degree, and let
\Weq{e-2-185-1}{1}{\Omega_1,\ \Omega_2,\ \ldots,\ \Omega_n}
be the conjugate fields. The irreducible equation of the $n^{\text{th}}$ degree whose roots determine these conjugate fields for us will in general have both real and imaginary roots. The latter, however, always occur in pairs, so that for each imaginary field $\Omega^{(i)}$ there is another whose numbers are complex conjugates of those of $\Omega^{(i)}$, and which therefore comes from $\Omega^{(i)}$ by the substitution $(i, -i)$.

We count each such imaginary pair as one and denote the \emph{number of real fields and pairs of imaginary fields in the sequence \Go{\Here-e-2-185-1}{(1)} by} $\nu$. If all the conjugate fields are real, then $n = \nu$; if they are all imaginary, then $n = 2\nu$.

Apart from the rational field, $\nu$ is $= 1$ only in the case of an imaginary quadratic field. Otherwise $\nu$ is always greater than 1.

The number of imaginary pairs is $n - \nu$, and the number of real fields is $2\nu - n$.

In the determinant that defines the square root of the fundamental number, $\sqrt{\Delta}$, in \Go{\Here-s-2-145}{\S~145}, the substitution $(i, -i)$ interchanges the rows in each complex-conjugate pair, so $\sqrt{\Delta}$ changes sign if the number of such pairs is odd, and not otherwise. In the first case $\sqrt{\Delta}$ is imaginary, in the second real. It follows that \emph{the fundamental number $\Delta$ of the field $\Omega$ is positive or negative according as $n - \nu$ is even or odd.}

If we keep just one field out of each complex-conjugate pair, we get the sequence of conjugate fields
\[\Omega_1,\ \Omega_2,\ \ldots,\ \Omega_\nu,\]
to which we assign a system of symbols
\[\delta_1,\ \delta_2,\ \ldots,\ \delta_\nu,\]
with $\delta_s = 1$ if $\Omega_s$ is real and $= 2$ if $\Omega_s$ is imaginary, so that $\sum \delta_s = n$.

Let $\eta$ denote a nonzero number of the field $\Omega$, and let
\[\eta_1,\ \eta_2,\ \ldots,\ \eta_n\]
be its conjugates. To this system of numbers we assign another,
\[\lambda_1,\ \lambda_2,\ \ldots,\ \lambda_n,\]
\NFolio{2}{672}which we define by the equation
\Weq{}{2}{\lambda_s = \delta_s \log|\eta_s|,}
where $|\eta_s|$ denotes the absolute value of $\eta_s$ and $\log|\eta_s|$ the real natural logarithm of the positive number $|\eta_s|$. If $\Omega_s$ is real and the sign $\pm$ is chosen so that $\pm \eta_s$ is positive, then
\[\lambda_s = \log(\pm \eta_s).\]

But if $\eta_s, \eta_s'$ form an imaginary pair, then
\[\lambda_s = \log \eta_s \eta_s',\]
and the same $\lambda_s$ goes with both $\eta_s$ and $\eta_s'$, so that the number of different $\lambda_s$ is $\nu$. This definition also gives
\Weq{e-2-185-3}{3}{\lambda_1 + \lambda_2 + \cdots + \lambda_\nu = \log N_a(\eta),}
where $N_a$, as before, denotes the absolute norm.

We will call the numbers $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_\nu$ the \emph{conjugate logarithms} of the number $\eta$.

If $\eta$ is an \emph{integer} of the field $\Omega$, its absolute norm is a \emph{natural} number that is $= 1$ only if $\eta$ is a unit, and from \Go{\Here-e-2-185-3}{(3)} it follows that:

1. \emph{The sum of the conjugate logarithms of an integer $\eta$ is positive, and is zero only if $\eta$ is a unit.}

Let $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ denote a basis for the integers in $\Omega$ (a minimal basis of $\Omega$, \Go{\Here-s-2-145}{\S~145}), and let $\omega_{1,s},\Br  \omega_{2,s},\Br  \ldots,\Br  \omega_{n,s}$ for $s = 1, 2, \ldots, n$ be the conjugate numbers. Then all integers of the field $\Omega_s$ can be written in the form
\Weq{e-2-185-4}{4}{\eta_s = x_1 \omega_{1,s} + x_2 \omega_{2,s} + \cdots + x_n \omega_{n,s},}
with rational integer coefficients $x_1, x_2, \ldots, x_n$. The determinant of this system,
\[\sum \pm \omega_{1,1} \omega_{2,2} \ldots \omega_{n,n} = \sqrt{\Delta},\]
is the square root of the discriminant $\Delta$ of the field, and so is never zero. We can therefore solve system \Go{\Here-e-2-185-4}{(4)} for the unknowns $x_1, x_2, \ldots, x_n$, and if we now require that the absolute values of the numbers $\eta_s$ not exceed a certain bound, these solutions give bounds for the rational integers $x_i$.

\NFolio{2}{673}This simple observation gives us the following important theorem:

2. \emph{In an algebraic field $\Omega$ there are only finitely many integers $\eta$ whose conjugates $\eta_s$ all have absolute values below a given bound.}

We now use the general theorem \Go{\Here-e-2-155-25}{\S~155, (25)}, which says that given any \emph{positive quadratic form} $f(x_1,x_2,\dots,x_n)$ in $n$ variables with determinant $D$, we can choose the variables $x_i$ to be rational integers, not all zero, so that
\[f(x_1,x_2,\dots,x_n) < n\sqrt[n]{0{.}406\,D},
\Sic{2x382}\]
that is, so that the form is less than a number that depends on the determinant $D$ alone.

As in \Go{\Here-s-2-156}{\S~156}, we apply this theorem to the form
\[f(x_1,x_2,\dots,x_n) = \frac{|\eta_1|^2}{c_1^2} + \frac{|\eta_2|^2}{c_2^2} + \cdots + \frac{|\eta_n|^2}{c_n^2},\]
where the $\eta_s$ are the linear forms \Go{\Here-e-2-185-4}{(4)}, and for a real $\eta_s$ we have
\[|\eta_s|^2 = (\eta_s)^2,\]
while for an imaginary pair $\eta_s, \eta_s'$ we have
\[|\eta_s|^2 = |\eta_s'|^2 = \eta_s\eta_s'.\]

In the latter case $\eta_s\eta_s'$ is the sum of two real squares, so if we take the $c_s$ to be real, $f$ is a positive form. We now put a restriction on the real quantities $c_s$, which have been arbitrary up to this point: if $\eta_s, \eta_s'$ form a complex-conjugate pair, then
\Weq{e-2-185-5}{5}{c_s = c_s'.}
We also impose on the $c_s$ the condition
\Weq{e-2-185-6}{6}{c_1 c_2 \dots c_n = 1.}

As in \Go{\Here-s-2-156}{\S~156}, we compute the determinant of the function $f$ by first treating it as a form in the variables $\eta_1, \eta_2, \dots, \eta_n$. By \Go{\Here-e-2-185-6}{(6)} the determinant of this form is $\pm 1$. Thus the determinant of $f$ in the variables $x_i$ is (Vol. I, \Go{\Here-s-1-56}{\S~56}), apart from its sign, the
\NFolio{2}{674}square of the determinant of the linear forms $\eta_s$, that is, the fundamental number of the field $\Omega$.

It follows that we can find a number $A$, independent of the $c_s$ and determined by the field $\Omega$ alone, such that whatever the $c_s$ may be, $f(x_1,x_2,\dots,x_n)$ falls below $A$ for some integers $x$, not all zero. Since $f$ is the sum of positive terms, the same is true of each of these terms, and this proves the following theorem:

3. \emph{Let $c_s$ be any system of positive real numbers satisfying conditions \Go{\Here-e-2-185-5}{(5)} and \Go{\Here-e-2-185-6}{(6)}. Then there is a real number $A$ determined by the field $\Omega$ alone, such that we can always find an integer $\eta$ of the field $\Omega$ that, together with its conjugates $\eta_s$, satisfies the conditions}
\Weq{e-2-185-7}{7}{|\eta_s| < c_s A.}

Incidentally, it follows that in any algebraic field $\Omega$, apart from the rational field and the imaginary quadratic fields, we can find nonzero integers whose absolute value falls below any given bound.

Let us put theorem 3 in a slightly different form by introducing the conjugate logarithms of $\eta$. We set $\log A = k$, so that $k$ is a real number determined by $\Omega$, and also set
\Weq{e-2-185-8}{8}{c_s = e^{\frac{\gamma_s u}{\delta_s}},}
where $u$ can be any real quantity and, by \Go{\Here-e-2-185-5}{(5)} and \Go{\Here-e-2-185-6}{(6)}, the numbers $\gamma_s$ satisfy the condition
\Weq{e-2-185-9}{9}{\gamma_1 + \gamma_2 + \cdots + \gamma_\nu = \sum\limits_{1,\,\nu}^{i} \gamma_i = 0.}

Since we also have
\[|\eta_s| = e^{\frac{\lambda_s}{\delta_s}},\]
it follows from \Go{\Here-e-2-185-7}{(7)} and \Go{\Here-e-2-185-8}{(8)} that
\Weq{e-2-185-10}{10}{\lambda_s - \gamma_s u < k\delta_s.}

By \Go{\Here-e-2-185-9}{(9)}, the sum of the $\nu$ expressions on the left of this inequality is $\sum\lambda_s$, so it is nonnegative by theorem 1, and we find
\[0 \leqq \sum\limits^{s} (\lambda_s - \gamma_s u) < k n.\]

\NFolio{2}{675}In view of \Go{\Here-e-2-185-10}{(10)}, it follows that a term $\lambda_s - \gamma_s u$ of this sum cannot be less than $-(n - \delta_s) k$, since otherwise the whole sum would be negative. And if, for simplicity, we take the lower bound a little smaller still, we have
\Weq{e-2-185-11}{11}{-n k \delta_s < \lambda_s - \gamma_s u < k \delta_s.}

This proves that for every given system of numbers $u, \gamma_s$, provided only that condition \Go{\Here-e-2-185-9}{(9)} is satisfied, there is an integer $\eta$ of the field $\Omega$ that, together with its conjugates, satisfies the bounds \Go{\Here-e-2-185-11}{(11)}.

Now let $g_s$ be a system of real quantities of which we require only that
\[\gamma_1 g_1 + \gamma_2 g_2 + \cdots + \gamma_\nu g_\nu = \alpha\]
be nonzero. This [by \Go{\Here-e-2-185-9}{(9)}] rules out the possibility that the $g_s$ are all equal; but if they are not, for any given system of $g_s$ there will be infinitely many systems $\gamma_s$ satisfying requirement \Go{\Here-e-2-185-9}{(9)}.

If we set $k \sum \delta_s g_s = g$, then multiplying \Go{\Here-e-2-185-11}{(11)} by $g_s$ and summing gives
\Weq{e-2-185-12}{12}{-n g + \alpha u < \sum g_s \lambda_s < g + \alpha u.}

With $g_s$ and $\alpha$ fixed, we now use this bound to choose a sequence of integers
\Weq{e-2-185-13}{13}{\eta, \eta', \eta'', \eta''', \dots,}
by giving $u$ a sequence of values
\[u, u', u'', u''', \dots\]
specified more precisely as follows:

First we choose $u$ so that
\[-n g + \alpha u = a, \quad g + \alpha u = a'\]
are positive. We then set
\[\delta = \frac{a' - a}{\alpha} = \frac{(n+1)g}{\alpha},\]
and put
\[\begin{gathered}
u' = u + \delta, \quad u'' = u' + \delta, \quad u''' = u'' + \delta, \dots,\\
a + \alpha\delta = a', \quad a' + \alpha\delta = a'', \quad a'' + \alpha\delta = a''', \dots,
\end{gathered}\]
\NFolio{2}{676}and so from \Go{\Here-e-2-185-12}{(12)}, if $\lambda_s', \lambda_s'', \dots$ are the conjugate logarithms of $\eta', \eta'', \dots$, we get
\Weq{e-2-185-14}{14}{\begin{aligned}
a &< \sum g_s \lambda_s < a'\\
a' &< \sum g_s \lambda_s' < a''\\
a'' &< \sum g_s \lambda_s'' < a'''\\
&\cdots\cdots\cdots\cdots.
\end{aligned}}
This sequence of inequalities can be continued without limit.

By \Go{\Here-e-2-185-6}{(6)} and \Go{\Here-e-2-185-7}{(7)}, all these numbers $\eta, \eta', \eta'', \dots$ also have the property that their absolute norms $N, N', N'', \dots$ stay below a fixed finite bound $e^{nk}$.

There are therefore only finitely many possible values of $N, N', N'', \dots$, certainly no more than the greatest integer contained in $e^{nk}$. Likewise, there are only finitely many possible residues of the numbers $x_1, x_2, \dots, x_n$ [in \Go{\Here-e-2-185-4}{(4)}] modulo all the moduli $N, N', N'', \dots$. So if we carry the sequence of numbers \Go{\Here-e-2-185-13}{(13)} far enough, \emph{two distinct numbers $\eta^{(h)}, \eta^{(k)}$ must occur in the sequence for which $N^{(h)} = N^{(k)}$ and the residues of $x_1, x_2, \dots, x_n$ modulo $N^{(h)}$ are exactly the same.}

But from \Go{\Here-e-2-185-14}{(14)}, assuming $h > k$, we get
\Weq{e-2-185-15}{15}{\sum g_s (\lambda_s^{(h)} - \lambda_s^{(k)}) > 0.}

If $N$ is the absolute norm of these two numbers $\eta^{(h)}, \eta^{(k)}$, then the difference $\eta^{(h)} - \eta^{(k)}$ is divisible by $N$ because the residues of the $x$ agree. On the other hand, by \Go{\Here-s-2-138}{\S~138} (13), the number $N$ is divisible by $\eta^{(h)}$, so $\eta^{(h)} - \eta^{(k)}$ is divisible by $\eta^{(h)}$ as well. It follows that $\eta^{(k)}$ too is divisible by $\eta^{(h)}$, and likewise $\eta^{(h)}$ by $\eta^{(k)}$. The two numbers are therefore associated, and if we set
\[\frac{\eta^{(h)}}{\eta^{(k)}} = \varepsilon,\]
then $\varepsilon$ is a \emph{unit} of the field $\Omega$.

If we further denote the absolute value of $\varepsilon_s$ by $|\varepsilon_s|$ and set
\Weq{}{16}{\delta_s \log|\varepsilon_s| = l_s,}
then \Go{\Here-e-2-185-15}{(15)} gives
\Weq{}{17}{g_1 l_1 + g_2 l_2 + \cdots + g_\nu l_\nu > 0.}

\NFolio{2}{677}We have now proved the theorem:

4. \emph{If $g_1, g_2, \ldots, g_\nu$ is any system of real numbers that are not all equal, then in every algebraic field $\Omega$ we can choose a unit $\varepsilon$ such that the sum}
\[g_1 l_1 + g_2 l_2 + \cdots + g_\nu l_\nu\]
\emph{is nonzero, where $l_s$ is the system of conjugate logarithms of $\varepsilon$.}

This important theorem, which is the foundation for what follows, goes back to Dirichlet, though in a somewhat different form. The formulation here is due to Minkowski.

\WSec{2}{186}{Systems of independent units and systems of exponents of the units.}{Systems of independent units and systems of exponents of the units.}
If in the theorem just proved we set $g_1 = 1, g_2 = 0, \ldots, g_\nu = 0$, as we may if we assume $\nu > 1$ from now on, then it follows that there is a unit $\varepsilon$ in $\Omega$ for which one of the conjugate logarithms, $l_1$, is nonzero. Since every power of $\varepsilon$ has the same property, there are infinitely many such units as well.

This theorem admits a very important generalization:

5. \emph{If $s \leqq \nu - 1$, we can choose a system of units in the field $\Omega$ with their conjugate logarithms}
\Weq{}{1}{\begin{array}{l}
\varepsilon_1 : l_{1,1}, l_{1,2}, \ldots, l_{1,\nu} \\
\varepsilon_2 : l_{2,1}, l_{2,2}, \ldots, l_{2,\nu} \\
\cdots\cdots\cdots\cdots\cdots\cdots \\
\varepsilon_s : l_{s,1}, l_{s,2}, \ldots, l_{s,\nu}
\end{array}}
\emph{in such a way that any given determinant of order $s$ in the matrix of the $l_{h,k}$, say}
\[L_s = \sum \pm l_{1,1} l_{2,2} \ldots l_{s,s},\]
\emph{is nonzero.}

For $s = 1$ the theorem just stated is true by the observation at the beginning. So we assume it has been proved for $s - 1$ and
\NFolio{2}{678}prove it in general by complete induction. For this purpose we expand the determinant $L_s$ along the last row and write it as follows:
\Weq{}{2}{L_s = g_1 l_{s,1} + g_2 l_{s,2} + \cdots + g_s l_{s,s},}
where $g_s = L_{s-1}$ and so, by our assumption, can be taken to be nonzero. If we substitute these values of $g$ into the formula of theorem 4, \Go{\Here-s-2-185}{\S~185}, taking $g_{s+1} = 0, \ldots, g_\nu = 0$ while $g_s$ is not $= 0$, then as long as $s < \nu$, the numbers $g_1, g_2, \ldots, g_\nu$ are certainly not all equal, and it follows that we can choose $\varepsilon_s$ so that $L_s$ is nonzero, as required.

This argument cannot be extended to $s = \nu$, and in fact the determinant $L_\nu$ must always be zero, since for every unit $\sum\limits_{1,\,\nu}^{s} l_s$ vanishes.

Now, for the case $s = \nu - 1$, let us denote the determinant $L_s$ by
\Weq{}{3}{L_{\nu-1} = L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),}
and call a system of units $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ for which this determinant is nonzero a \Example{152}\emph{system of independent units}.

The absolute value $L$ of the determinant $L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$ is called the \Example{135}\emph{regulator} of the system $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$\footnote{Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4th ed., \S~183.}.

If in the determinant
\Weq{e-2-186-4}{4}{\begin{vmatrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,\nu} \\
\cdots & \cdots & \cdots & \cdots \\
l_{\nu-1,1}, & l_{\nu-1,2}, & \ldots, & l_{\nu-1,\nu} \\
x_1, & x_2, & \ldots, & x_\nu
\end{vmatrix},}
in which $x_1, x_2, \ldots, x_\nu$ are arbitrary quantities, we sum all the columns into the last, then, using the relations $\sum\limits^{i} l_{s,i} = 0$, we find that its value is
\[\pm (x_1 + x_2 + \cdots + x_\nu) L.\]

So if we take every $x$ except any one of them
\NFolio{2}{679}to be $= 0$, and that one to be $= 1$, then from \Go{\Here-e-2-186-4}{(4)}\Sic{2x383} we get any one of the determinants of order $(\nu-1)$ in the matrix
\[\begin{matrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,\nu} \\
\cdots & \cdots & \cdots & \cdots \\
l_{\nu-1,1}, & l_{\nu-1,2}, & \ldots, & l_{\nu-1,\nu}
\end{matrix},\]
and all these determinants therefore have the same value (apart from sign). It makes no difference, then, which of the $\nu$ conjugate values is left out in forming the regulator $L$.

If $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ is a system of independent units and $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_\nu$ are the conjugate logarithms of any unit $\varepsilon$ in $\Omega$, then we can always choose the numbers $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ in one and only one way so that
\Weq{e-2-186-5}{5}{\begin{array}{l}
\xi_1 l_{1,1} + \xi_2 l_{2,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} = \lambda_1, \\
\xi_1 l_{1,2} + \xi_2 l_{2,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} = \lambda_2, \\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\xi_1 l_{1,\nu} + \xi_2 l_{2,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} = \lambda_\nu.
\end{array}}
For the first $\nu - 1$ equations form a system of linear equations with nonzero determinant, and the $\nu^{\text{th}}$ equation follows from the others, since the sum of the conjugate logarithms of every unit is zero.

We call the system of numbers $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ the \Example{43}\emph{system of exponents} of the unit $\varepsilon$ relative to the system $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$, and we now have to prove:

6. \emph{That the exponents of every unit $\varepsilon$ are rational numbers whose denominators do not exceed a certain finite bound, so that we can take them all to have a common denominator depending only on the system $\varepsilon_i$.}

To see this, consider the following:

1) If we treat the quantities $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ as variables and let each run from 0 to 1 independently of the others, the left sides of \Go{\Here-e-2-186-5}{(5)} stay within finite bounds depending only on the units $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$. So the conjugate logarithms $\lambda$ of the unit $\varepsilon$ must stay within these bounds too, as long as
\NFolio{2}{680}the exponents $\xi_i$ are restricted to nonnegative proper fractions, and the definition of the conjugate logarithms then gives an upper bound for $\varepsilon$ and its conjugates.

But by theorem 2, \Go{\Here-s-2-185}{\S~185}, there are only finitely many integers in $\Omega$, and so certainly only finitely many units, whose absolute values, along with those of all their conjugates, lie below a finite bound.

If we call a unit whose exponents lie between 0 and 1, with the lower bound included and the upper bound excluded, a \emph{reduced unit relative to the system $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$}, then we have the theorem:

\emph{There are only finitely many units in $\Omega$ that are reduced relative to a system of independent units $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$.}

2) Units reproduce themselves by multiplication and division. If
\[\begin{array}{l}
\xi_1', \xi_2', \ldots, \xi_{\nu-1}' \\
\xi_1'', \xi_2'', \ldots, \xi_{\nu-1}''
\end{array}\]
are the exponents of two units $\varepsilon', \varepsilon''$, then the sums and differences
\[\xi_1' \pm \xi_1'', \xi_2' \pm \xi_2'', \ldots, \xi_{\nu-1}' \pm \xi_{\nu-1}''\]
are the exponents of the units $\varepsilon' \varepsilon''$ and $\varepsilon' : \varepsilon''$.

This follows immediately from the theorem that the logarithm of a product or quotient is equal to the sum or difference of the logarithms of its two components.

3) The units $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$ themselves have the exponents $1,\Br  0,\Br  \ldots,\Br  0; 0,\Br  1,\Br  \ldots,\Br  0; \ldots$, and it follows from 2) that any system of integers, when substituted for $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$, gives the system of exponents of a unit that can be formed by multiplying powers of $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots$.

4) It follows from 2) and 3) that a system of exponents $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ of a unit remains a system of exponents if all its entries are multiplied by one and the same integer. It also retains this character if its entries $\xi_i$ are increased or decreased by arbitrary integers. So if we use the symbol $(x)$ as in \Go{\Here-s-2-182}{\S~182} to mean the excess
\NFolio{2}{681}of the number $x$ over the greatest integer contained in $x$, we have the following:

If $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ is the system of exponents of a unit and $m$ is an integer, then
\Weq{e-2-186-6}{6}{(m\,\xi_1), (m\,\xi_2), \ldots, (m\,\xi_{\nu-1})}
is also the system of exponents of a unit.

Now the quantities $(m\,\xi_i)$, when they are not zero, are positive proper fractions, so by 1), if we carry the sequence of integers far enough, the sequence \Go{\Here-e-2-186-6}{(6)} must be the same for two distinct values $m'$, $m''$ of $m$. Since $m'\xi_i$, $m''\xi_i$ thus have the same excess over an integer, $(m' - m'')\,\xi_i$ is itself an integer. So there is a rational integer $m$, at most equal to the number of systems of exponents of reduced units, with the property that
\[m\,\xi_1, m\,\xi_2, \ldots, m\,\xi_{\nu-1}\]
are rational integers.

This number $m$ can change when we change the unit $\varepsilon$. But since all possible values of this number lie below a finite bound, there is a finite number that is a multiple of all these values of $m$ and can itself be taken for $m$. So there is some positive integer $m$ that can be taken as the denominator of all the rational numbers that can occur as exponents of units. This proves theorem 6.

\WSec{2}{187}{Fundamental systems of units.}{Fundamental systems of units.}
In place of the system of independent units $\varepsilon_i$ we now choose another, whose conjugate logarithms we denote by
\Weq{}{1}{\lambda_{i,1}, \lambda_{i,2}, \ldots, \lambda_{i,\nu} \qquad i = 1, 2, \ldots, \nu-1.}
By \Go{\Here-e-2-186-5}{\S~186, (5)}, we have
\Weq{}{2}{\begin{aligned}
&\lambda_{i,k} = \xi_{1,i}\, l_{1,k} + \xi_{2,i}\, l_{2,k} + \cdots + \xi_{\nu-1,i}\, l_{\nu-1,k} \\
&i = 1, 2, \ldots, \nu-1; \quad k = 1, 2, \ldots, \nu,
\end{aligned}}
where $\xi_{1,i},\Br  \xi_{2,i},\Br  \ldots,\Br  \xi_{\nu-1,i}$ are the exponents of one of the new units relative to the system $\varepsilon_i$. We can take them to be rational numbers with the common denominator $m$.

\NFolio{2}{682}Now by the theorem on multiplying determinants,
\Weq{e-2-187-3}{3}{\begin{vmatrix} \lambda_{1,1}, & \cdots, & \lambda_{\nu-1,1} \\ \cdot & \cdot & \cdot \\ \lambda_{1,\nu-1}, & \cdots, & \lambda_{\nu-1,\nu-1} \end{vmatrix}
=
\begin{vmatrix} \xi_{1,1}, & \cdots, & \xi_{1,\nu-1} \\ \cdot & \cdot & \cdot \\ \xi_{\nu-1,1}, & \cdots, & \xi_{\nu-1,\nu-1} \end{vmatrix}
\begin{vmatrix} l_{1,1}, & \cdots, & l_{\nu-1,1} \\ \cdot & \cdot & \cdot \\ l_{1,\nu-1}, & \cdots, & l_{\nu-1,\nu-1} \end{vmatrix};}
or if we set
\[\Lambda_{\nu-1} = \sum \pm \lambda_{1,1}\lambda_{2,2} \cdots \lambda_{\nu-1,\nu-1}\]
and note that the determinant
\[\sum \pm \xi_{1,1}\xi_{2,2} \cdots \xi_{\nu-1,\nu-1}\]
is a rational number with denominator $m^{\nu-1}$, then
\Weq{e-2-187-4}{4}{\Lambda_{\nu-1} = \frac{a}{m^{\nu-1}} \, L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),}
where $a$ is a rational integer.

It follows that the new units form an independent system if and only if the determinant of the $\xi_{i,k}$, that is, the number $a$, is nonzero.

Now in any finite or infinite collection of nonzero rational fractions with the same denominator, there is always one with least absolute value. So by \Go{\Here-e-2-187-4}{(4)} we can choose the new system of independent units so that its regulator $\pm \Lambda_{\nu-1}$ is \emph{as small as possible}. We call such a system a \emph{fundamental system of units}, and we call the minimum value of the regulator itself, that is, the regulator of a fundamental system, the \emph{regulator of the field}. We now assume that our system $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ is itself a fundamental system.

On this assumption we can prove that all exponents of units must be \emph{integers}.

For if we assume that there is a unit $\varepsilon$ whose exponents, as determined by formulas \Go{\Here-e-2-186-5}{\S~186, (5)}, are not all integers, then by \Go{\Here-s-2-186}{\S~186}, 4) there is also a unit $\varepsilon_0$ whose exponents are proper fractions and are not all zero.

If in formulas \Go{\Here-e-2-186-5}{(5), \S~186}, we take $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_{\nu-1}$ to be the system of conjugate logarithms of $\varepsilon_0$, we get
\[L(\varepsilon_0, \varepsilon_2, \ldots, \varepsilon_{\nu-1}) = \xi_1\, L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}),\]
\NFolio{2}{683}and if we assume, as we clearly may without loss of generality, that $\xi_1$ is a nonzero proper fraction, then this formula contradicts the assumption that
\[\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}\]
is a fundamental system, since replacing $\varepsilon_1$ by $\varepsilon_0$ would make the determinant $L_{\nu-1}$ smaller.

Once we have a fundamental system, we can take any system of rational integers $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ as a system of exponents and form a unit $\varepsilon$ with these exponents:
\[\varepsilon = \varepsilon_1^{\xi_1} \varepsilon_2^{\xi_2} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1}}.\]

So the only question left is how far a unit is determined by its system of exponents.

Suppose $\varepsilon', \varepsilon''$ are two units with the same system of exponents. Then the system of exponents of the unit $\varepsilon' : \varepsilon'' = \varrho$ consists entirely of zeros, so all the conjugate logarithms of $\varrho$ are zero. Thus $\varrho$ is an integer all of whose conjugates have absolute value 1, and hence, as was proved in \Go{\Here-s-2-175}{\S~175}, 2, it is a \emph{root of unity}. This proves the following theorem:

I. \emph{In the field $\Omega$ there is a system of $\nu - 1$ fundamental units}
\Weq{}{5}{\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1},}
\emph{with the property that the form}
\Weq{e-2-187-6}{6}{\varepsilon = \varrho\, \varepsilon_1^{\xi_1} \varepsilon_2^{\xi_2} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1}}}
\emph{contains all the units of the field, each exactly once, when $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ range over all rational integers and $\varrho$ ranges over all the roots of unity in $\Omega$.}

It is now easy to derive all the other fundamental systems from one by substituting for the exponents in \Go{\Here-e-2-187-6}{(6)} $\nu - 1$ different systems of integers $\xi_{i,k}$ with determinant $= \pm 1$. For if we set
\[\varepsilon_i' = \varrho_i\, \varepsilon_1^{\xi_{1,i}} \varepsilon_2^{\xi_{2,i}} \ldots \varepsilon_{\nu-1}^{\xi_{\nu-1,i}},\]
then \Go{\Here-e-2-187-3}{(3)} gives
\[L(\varepsilon_1', \varepsilon_2', \ldots, \varepsilon_{\nu-1}') = \pm L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}).\]

\NFolio{2}{684}Both determinants therefore have the minimum value, and both systems are fundamental systems.

The case $\nu = 1$, which we excluded above, occurs in the \emph{imaginary quadratic field}, as well as in the rational field, where there are only the two units $\pm 1$. In this case, in the twentieth chapter we wrote the integers of the field in the form
\[\frac{x + y\sqrt{-m}}{2},\]
where $-m$ is a fundamental discriminant, so that $m \equiv 0$ or $\equiv 3 \pmod{4}$, and for $m \equiv 3$ the numbers $x, y$ are either both even or both odd, while for $m \equiv 0$ only $x$ has to be even\Sic{2x384}. We find the units by solving the equation
\[x^2 + m y^2 = 4\]
in rational integers in all possible ways. But when $m > 4$, this equation has only the two solutions $x = \pm 2$, $y = 0$, so in these cases, as in the field of rational numbers, the only units are $\pm 1$. If $m = 4$, we find the four units $\pm 1, \pm i$, and finally, if $m = 3$, the six units
\[\pm 1, \; \pm \frac{-1 + i\sqrt{3}}{2}, \; \pm \frac{-1 - i\sqrt{3}}{2}.\]

In the next simplest case, $n = 2$, $\nu = 2$, that is, in a real quadratic field, the theory of units coincides with the theory of the Pell equation treated in \Go{\Here-s-1-127}{\S~127} of Vol. I.

\WSec{2}{188}{Reduced numbers.}{Reduced numbers.}
Let $\alpha$ be any nonzero integer or fractional number of the field $\Omega$. As with units, we consider the system of \emph{conjugate logarithms} of $\alpha$, by which we mean, as in \Go{\Here-s-2-185}{\S~185}, the \emph{real} numbers
\Weq{}{1}{\lambda_1 = \delta_1 \log|\alpha_1|, \; \lambda_2 = \delta_2 \log|\alpha_2|, \; \ldots, \; \lambda_\nu = \delta_\nu \log|\alpha_\nu|,}
which we also denote by $\lambda_s(\alpha)$. If we now use the fundamental system $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_{\nu-1}$ of units, we can
\NFolio{2}{685}form the linear equations, just as in \Go{\Here-e-2-186-5}{\S~186, (5)},
\Weq{e-2-188-2}{2}{\begin{aligned}
\xi_1 l_{1,1} + \xi_2 l_{2,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} + \delta_1 \xi_\nu &= \lambda_1, \\
\xi_1 l_{1,2} + \xi_2 l_{2,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} + \delta_2 \xi_\nu &= \lambda_2, \\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot & \\
\xi_1 l_{1,\nu} + \xi_2 l_{2,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} + \delta_\nu \xi_\nu &= \lambda_\nu,
\end{aligned}}
whose determinant [\Go{\Here-e-2-186-4}{\S~186, (4)}] has the nonzero value
\Weq{e-2-188-3}{3}{\left|
\begin{array}{ccccc}
l_{1,1}, & l_{2,1}, & \ldots, & l_{\nu-1,1}, & \delta_1\\
l_{1,2}, & l_{2,2}, & \ldots, & l_{\nu-1,2}, & \delta_2\\
\cdot & \cdot & \cdot & \cdot & \cdot\\
l_{1,\nu}, & l_{2,\nu}, & \ldots, & l_{\nu-1,\nu}, & \delta_\nu
\end{array}
\right| = n\,L\,(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}).}

Thus the unknowns $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_{\nu-1},\Br  \xi_\nu$ are \emph{uniquely} determined by \Go{\Here-e-2-188-2}{(2)}.

First, adding equations \Go{\Here-e-2-188-2}{(2)} gives very simply
\Weq{}{4}{n\,\xi_\nu = \log N_a(\alpha),}
so $\xi_\nu$ is the same for all \emph{numbers $\alpha$ that are associated with one another.}

The numbers $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ are called the exponents of the number $\alpha$ [relative to the fundamental system $(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$].

It follows at once from this definition that the exponents of a product or quotient are the sums or differences of the corresponding exponents of its components. The exponents of a unit are rational integers, and every system of rational integers $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ is also the system of exponents of a unit.

The exponents of associated numbers therefore differ by integers, and for every number $\alpha$ we can find an associated number $\alpha_0$ whose exponents lie between 0 and 1. Such numbers are called \emph{reduced numbers} (relative to the fundamental system $\varepsilon_1,\Br  \ldots,\Br  \varepsilon_{\nu-1}$). The reduced units are all and only the \emph{roots of unity in $\Omega$, whose number we denote by $w$.} Since the two roots of unity $\pm 1$ are in every field, $w$ is at least $= 2$ and is always an even number.

When two associated numbers have the same system of exponents, they differ only by a factor that
\NFolio{2}{686}is a root of unity. The system of exponents of the reduced number $\alpha_0$ derived from $\alpha$ is completely determined by $\alpha$ itself. This proves the theorem:

II. \emph{For each (nonzero) number $\alpha$ of the field $\Omega$, there are $w$, and no more, reduced numbers $\varrho\,\alpha_0$.}

If we use a different fundamental system in place of $(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1})$, the exponents $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ undergo an integral linear substitution with determinant $\pm 1$. A reduced number can then cease to be reduced for the new fundamental system. So the notion of a reduced number depends on the choice of fundamental system. But the number of reduced numbers derived from a given number is always the same.

This theorem achieves our aim of singling out a definite finite set of representatives from the whole infinite system of numbers associated with one another.

\WSec{2}{189}{Bounds for the number of integers of the field $\Omega$ divisible by an ideal.}{Bounds for the number of integers of the field Ω divisible by an ideal.}
Our earlier investigations showed that every integer of a field $\Omega$ has only finitely many ideals as divisors. Since every integral ideal divides its norm, there are also only finitely many nonassociated integers in $\Omega$\Sic{2x386} whose absolute norm does not exceed a given bound.

We now pick out some of these numbers again, and ask for the number $T$ of all \emph{integers} of the field $\Omega$ whose absolute norm does not exceed a positive quantity $t$ and that are divisible by a given ideal $\mathfrak{a}$.

As a preliminary example, take the rational field. There $T$ is the number of natural numbers that are less than $t$ and divisible by a given integer $m$, so in our earlier notation (\Go{\Here-s-2-182}{\S~182}) $T = E\left(\frac{t}{m}\right)$.

\NFolio{2}{687}The number $T$ is a function of $t$ that in general cannot be determined more precisely. It grows without bound as $t$ does, but since it takes only integer values, it changes only in steps, and so discontinuously. What matters here is the \emph{limit that the ratio $T:t$ approaches as $t$ grows without bound} (which in the example above is $1:m$).

We can find this limit by arguments like those we used in \Go{\Here-s-2-155}{\S~155}.

First we form a basis form of the given ideal $\mathfrak{a}$:
\Weq{e-2-189-1}{1}{\alpha = \alpha_1 x_1 + \alpha_2 x_2 + \cdots + \alpha_n x_n,}
that is, a linear function of the $n$ variables $x_i$ with the property that if we substitute all rational integers for the $x_i$ in $\alpha$, we get all the integers of the field $\Omega$ divisible by $\mathfrak{a}$ (\Go{\Here-s-2-146}{\S~146}). We denote the conjugates of $\alpha_i$ by $\alpha_{i,1},\Br  \alpha_{i,2},\Br  \ldots,\Br  \alpha_{i,n}$ and form the linear substitution for $x_i$:
\Weq{e-2-189-2}{2}{\begin{aligned}
y_1 &= \alpha_{1,1} x_1 + \alpha_{2,1} x_2 + \cdots + \alpha_{n,1} x_n\\
y_2 &= \alpha_{1,2} x_1 + \alpha_{2,2} x_2 + \cdots + \alpha_{n,2} x_n\\
&\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
y_n &= \alpha_{1,n} x_1 + \alpha_{2,n} x_2 + \cdots + \alpha_{n,n} x_n.
\end{aligned}}

If $A$ is the determinant of this system of equations,
\[A = \sum \pm \alpha_{1,1} \alpha_{2,2} \ldots \alpha_{n,n},\]
then $A^2$ is the discriminant of the system of functions $(\alpha_1, \alpha_2, \ldots, \alpha_n)$, so by \Go{\Here-s-2-147}{\S~147} it is the product of the square of the absolute norm of $\alpha$ and the discriminant $\Delta$ of the field. Since the absolute norm of $\alpha$ is also the norm of the ideal $\mathfrak{a}$ (\Go{\Here-s-2-151}{\S~151}), we write
\Weq{e-2-189-3}{3}{A^2 = N(\mathfrak{a})^2 \, \Delta.}

Now, as in \Go{\Here-s-2-155}{\S~155}, we can think of $x_1, x_2, \ldots, x_n$ as the coordinates of a point $(x)$ in a space of $n$ dimensions, and assign to each point $(x)$ a point $(x')$ whose coordinates are given by
\Weq{}{4}{x_1' = t^{\frac{1}{n}} x_1, \quad x_2' = t^{\frac{1}{n}} x_2, \quad \ldots, \quad x_n' = t^{\frac{1}{n}} x_n,}
where $t$ is any positive quantity. To every region $S$ of points $(x)$ there corresponds a region $S'$ of points $(x')$. All figures in $S$ are similar to the corresponding figures in $S'$, and the linear dimensions in $S$ and $S'$ are in the ratio $1 : t^{\frac{1}{n}}$.

\NFolio{2}{688}Let us take the region $S$ as given. The corresponding region $S'$ will then depend on $t$ and grow with it. As before, we call the points with \emph{integer} coordinates $x_i$ \emph{lattice points}. The number of lattice points in a finite region $S'$ is always finite, but it grows with $t$, and we denote it by $Z_t$. Then by the theorems of \Go{\Here-e-2-155-14}{\S~155, (14)}, the volume of the region $S$, that is, the $n$-fold integral
\[V = \int\!\!\int \ldots \int dx_1\, dx_2 \ldots dx_n\]
taken over all points of $S$, is the limit of the ratio $Z_t : t$ as $t$ grows without bound:
\Weq{e-2-189-5}{5}{V = \Lim\limits_{t=\infty} \frac{Z_t}{t}.}

This also makes precise what we must require of the region $S$ if our argument is to apply. The region $S$ must be such that the $n$-fold integral $V$ has a definite meaning. Now by \Go{\Here-e-2-189-1}{(1)}, every lattice point is the image of an integer of the field $\Omega$ divisible by $\mathfrak{a}$, so we can also say that $Z_t$ is the number of integers in $\Omega$ divisible by $\mathfrak{a}$ whose images lie in the region $S'$.

To mark out the region $S'$ suitably, we choose a system of fundamental units of the field $\Omega$,
\[\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1},\]
with the system of conjugate logarithms
\[l_{i,1}, l_{i,2}, \ldots, l_{i,\nu}\]
and the regulator
\Weq{}{6}{\pm L(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_{\nu-1}) = \pm \sum \pm l_{1,1} l_{2,2} \ldots l_{\nu-1,\nu-1},}
which we denote by $L$.

We now define a system of functions $\xi_1, \xi_2, \ldots, \xi_\nu$ of the variables $x_i$ by the following conditions:

With the $y_i$ as in \Go{\Here-e-2-189-2}{(2)}, let
\Weq{e-2-189-7}{7}{z_i = \delta_i \log |y_i|,}
so that if we substitute a system of rational integers for the $x_i$, then by \Go{\Here-s-2-185}{\S~185} the $z_i$ become the system of conjugate logarithms of the number $\alpha$.

Then if $y_k$ belongs to a real field,
\Weq{e-2-189-8}{8}{z_k = \tfrac{1}{2} \log y_k^2,}
\NFolio{2}{689}and if $y_k, y_k'$ belong to an imaginary pair,
\Weq{e-2-189-9}{9}{z_k = \log y_k y_k',}
so the definition is entirely unambiguous.

We now determine the variables $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_{\nu-1},\Br  \xi_\nu$ from the linear equations
\Weq{e-2-189-10}{10}{\begin{array}{l}
\xi_1 l_{1,1} + \cdots + \xi_{\nu-1} l_{\nu-1,1} + \delta_1 \xi_\nu = z_1\\
\xi_1 l_{1,2} + \cdots + \xi_{\nu-1} l_{\nu-1,2} + \delta_2 \xi_\nu = z_2\\
. \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; . \; .\\
\xi_1 l_{1,\nu} + \cdots + \xi_{\nu-1} l_{\nu-1,\nu} + \delta_\nu \xi_\nu = z_\nu,
\end{array}}
whose determinant does not vanish.

If we give the variables $x_i$ integer values, then by \Go{\Here-e-2-188-2}{\S~188, (2)}, \Go{\Here-e-2-188-3}{(3)}, the $\xi_1, \xi_2, \ldots, \xi_{\nu-1}$ become the system of exponents of the number $\alpha$, and adding equations \Go{\Here-e-2-189-10}{(10)} gives [\Go{\Here-e-2-185-3}{\S~185, (3)}]:
\Weq{}{11}{\xi_\nu = \frac{1}{n} \log N_a(\alpha).}

We now pass from the point $(x)$ to the point $(x')$ by setting $x_i' = t^{\frac{1}{n}} x_i$. This takes $y_i$ to
\[y_i' = t^{\frac{1}{n}} y_i\]
and $z_i$ to
\[z_i' = z_i + \frac{1}{n} \delta_i \log t.\]

So if we put $z_i'$ in place of $z_i$ and denote the values of $\xi_1, \xi_2, \ldots, \xi_\nu$ that then follow from \Go{\Here-e-2-189-10}{(10)} by $\xi_1', \xi_2', \ldots, \xi_\nu'$, we have
\Weq{e-2-189-12}{12}{\xi_1' = \xi_1, \xi_2' = \xi_2, \ldots, \xi_{\nu-1}' = \xi_{\nu-1}, \xi_\nu' = \xi_\nu + \frac{1}{n} \log t.}

We now bound the region $S'$ by requiring that
\Weq{e-2-189-13}{13}{\begin{array}{c}
0 \leqq \xi_1' < 1, \ldots, 0 \leqq \xi_{\nu-1}' < 1, \\
\xi_\nu' < \frac{1}{n} \log t.
\end{array}}
This ensures that the lattice points $(x')$ lying in the region $S'$ represent only reduced integers $\alpha$, and all and only those whose absolute norm is less than $t$.

The reduced numbers always come in groups of $w$ associated with one another, where $w$ denotes the number of
\NFolio{2}{690}roots of unity in $\Omega$. If we gather these $w$ associated numbers into a collection, then the number of these collections equals the number $T$ of all nonassociated integers in $\Omega$ that are divisible by $\mathfrak{a}$ and whose absolute norm is less than $t$. Thus the number of lattice points in $S'$ is
\Weq{}{14}{Z_t = w T.}

From \Go{\Here-e-2-189-12}{(12)} and \Go{\Here-e-2-189-13}{(13)} we get the following bounds for the region $S$:
\Weq{e-2-189-15}{15}{0 \leqq \xi_1 < 1, \ldots, 0 \leqq \xi_{\nu-1} < 1, \xi_\nu < 0,}
and from \Go{\Here-e-2-189-5}{(5)} we have
\Weq{e-2-189-16}{16}{\Lim \frac{T}{t} = \frac{1}{w} \int\!\int \ldots \int dx_1\, dx_2 \ldots dx_n = \frac{1}{w} V,}
where the $n$-fold integral is to be taken over the region $S$ defined by \Go{\Here-e-2-189-15}{(15)}.

\WSec{2}{190}{Determination of the volume.}{Determination of the volume.}
We can find the volume $V$ using the transformation formula for multiple integrals already cited in \Go{\Here-s-2-155}{\S~155}. It says that if $x_1, x_2, \ldots, x_n$ are functions of the variables $u_1, u_2, \ldots, u_n$, then
\Weq{e-2-190-1}{1}{\begin{aligned}
V &= \int\!\int \ldots \int dx_1\, dx_2 \ldots dx_n\\
&= \int\!\int \ldots \int \left( \sum \pm \frac{\partial x_1}{\partial u_1} \frac{\partial x_2}{\partial u_2} \cdots \frac{\partial x_n}{\partial u_n} \right) du_1\, du_2 \ldots du_n,
\end{aligned}}
where in the integral in the variables $u$ we take the absolute value of the functional determinant.

This functional determinant is also the reciprocal of the determinant
\[\sum \pm \frac{\partial u_1}{\partial x_1} \frac{\partial u_2}{\partial x_2} \cdots \frac{\partial u_n}{\partial x_n}.\]

We first introduce the variables $u$ by a linear substitution. Recall that, by our assumption, among the fields conjugate to $\Omega$ there are $n - \nu$ complex-conjugate pairs
\NFolio{2}{691}and $2\nu - n$ real fields. So of the $n$ functions $y$ [\Go{\Here-e-2-189-2}{\S~189, (2)}],
\Weq{}{2}{y_k = \alpha_{1,k}x_1 + \alpha_{2,k}x_2 + \cdots + \alpha_{n,k}x_n,}
$2\nu - n$ are real and $2n-2\nu$ are conjugate in pairs. By the $n$ variables $u$ we mean real linear combinations of the $x$, namely the $2\nu-n$ real $y$ and the $2n-2\nu$ components of the complex-conjugate pairs of $y$. Thus if $y, y'$ form an imaginary pair, we set
\[2u_1 = y+y', \quad 2iu_2 = y-y'\]
or
\Weq{e-2-190-3}{3}{y = u_1+iu_2, \quad y' = u_1-iu_2.}
If in the functional determinant of the $y$ we apply the elementary theorem on adding rows (Vol. I, \Go{\Here-s-1-22}{\S~22}) twice to each pair of complex-conjugate rows, we find
\[\begin{aligned}
\sum \pm \frac{\partial u_1}{\partial x_1}\frac{\partial u_2}{\partial x_2}\cdots\frac{\partial u_n}{\partial x_n}
&= \frac{1}{(-2i)^{n-\nu}}\sum\pm\frac{\partial y_1}{\partial x_1}\frac{\partial y_2}{\partial x_2}\cdots\frac{\partial y_n}{\partial x_n} \\
&= \frac{A}{(-2i)^{n-\nu}},
\end{aligned}\]
where $A$ has the meaning assigned to it in \Go{\Here-e-2-189-3}{\S~189, (3)}.

The discriminant of the field is positive or negative according as the number of complex-conjugate pairs, that is, $n-\nu$, is even or odd. Thus if $\pm\Delta$ denotes the absolute value of the discriminant of the field, we get from \Go{\Here-e-2-189-3}{\S~189, (3)}, \Go{\Here-e-2-189-16}{(16)}\Sic{2x387}:
\Weq{e-2-190-4}{4}{\Lim \frac{T}{t} = \frac{2^{n-\nu}}{w\,N(\mathfrak{a})\sqrt{\pm\Delta}}\int\int\cdots\int du_1\,du_2\ldots du_n.}

So we still have to deal with the integral
\[U = \int\int\cdots\int du_1\,du_2\ldots du_n.\]

From equations \Go{\Here-e-2-189-10}{\S~189, (10)}, for every system of values of the variables $\xi_1, \xi_2, \ldots, \xi_\nu$ satisfying conditions \Go{\Here-e-2-189-15}{(15)} we get a definite finite system of values for $z_1, z_2, \ldots, z_\nu$, and from that, by \Go{\Here-e-2-189-7}{\S~189, (7)}, a nonzero absolute value for each $y$. If in the case of an imaginary pair \Go{\Here-e-2-190-3}{(3)} we set
\Weq{e-2-190-5}{5}{u_1 = e^{\frac{1}{2}z}\cos\vartheta, \quad u_2 = e^{\frac{1}{2}z}\sin\vartheta,}
\Weq{e-2-190-6}{6}{\Tight y_1y_1' = u_1^2+u_2^2 = e^z,}
\NFolio{2}{692}then, taking $\vartheta$ within the bounds
\[0 \leqq \vartheta < 2\pi,\]
for fixed $z$ we get a corresponding pair of values $u_1, u_2$ for each value of $\vartheta$. There is one such angle $\vartheta$ for each imaginary pair.

Then to each point of the region $S$ there corresponds one and only one system of values of the variables $\xi_1,\Br  \xi_2,\Br  \ldots,\Br  \xi_\nu,\Br  \vartheta \ldots$ within the bounds
\Weq{e-2-190-7}{7}{\begin{aligned}
&0 \leqq \xi_1 < 1, \ldots, 0 \leqq \xi_{\nu-1} < 1 \\
&\xi_\nu < 0, \qquad 0 \leqq \vartheta < 2\pi, \ldots.
\end{aligned}}

Conversely, if any system of values of the variables $\xi, \vartheta$ within the bounds \Go{\Here-e-2-190-7}{(7)} is given, then it determines the corresponding components $u_1, u_2$ of an imaginary $y$ uniquely, but it gives only the absolute values of the real $y$, so either sign can still be given to each real $y$. The number of possible choices is $2^{2\nu-n}$. Once one of these choices is made, the variables $x$ are uniquely determined and are finite for every finite system of values of $\xi, \vartheta$. As $\xi_\nu$ decreases toward $-\infty$, some of the values of $y$ converge to zero.

The region $S$ thus splits into $2^{2\nu-n}$ subregions $S_1, S_2, \ldots$, each characterized by a particular combination of signs of the real $y_1, y_2, \ldots$, and so the integral $U$ splits into just as many partial integrals $U_1, U_2, \ldots$:
\[U = U_1+U_2+\cdots.\]

In evaluating one of these parts, all of which turn out to have the same value, we start by integrating over an imaginary pair, if there is one.

If we think of $u_1, u_2$ as rectangular coordinates in a plane, we can treat $e^{\frac{1}{2}z}, \vartheta$ as polar coordinates by \Go{\Here-e-2-190-5}{(5)}, and get
\[\int\int du_1\,du_2 = \frac12\int\int e^z\,dz\,d\vartheta,\]
where we can carry out the integration in $\vartheta$, which runs from $0$ to $2\pi$. This gives
\[\int\int du_1\,du_2 = \pi\int e^z\,dz.\]

\NFolio{2}{693}We now change the order of integration to put a second imaginary pair first, if there is one, and treat it in the same way.

The different parts $U_1, U_2, \ldots$ are distinguished by the signs of the $u$ corresponding to the real $y$. If we choose the sign so that $\pm u$ is positive and set
\Weq{e-2-190-8}{8}{z = \log(\pm u), \quad \pm du = e^z\,dz,}
then for the different $U_1, U_2, \ldots$ we get the same expression in the form of a $\nu$-fold integral
\Weq{e-2-190-9}{9}{U_1 = \pi^{n-\nu}\int\int\cdots\int e^{z_1+z_2+\cdots+z_\nu}\,dz_1\,dz_2\ldots dz_\nu,}
taking $dz_1, dz_2, \ldots, dz_\nu$ to be positive.

But by \Go{\Here-e-2-190-6}{(6)} and \Go{\Here-e-2-190-8}{(8)} the variables $z_k$ here are just those in \Go{\Here-e-2-189-8}{\S~189, (8)}, \Go{\Here-e-2-189-9}{(9)}, \Go{\Here-e-2-189-10}{(10)}, so that
\[z_1+z_2+\cdots+z_\nu = n\xi_\nu.\]

If we apply the transformation formula \Go{\Here-e-2-190-1}{(1)} to the $\nu$-fold integral \Go{\Here-e-2-190-9}{(9)} to introduce the variables $\xi_1, \xi_2, \ldots, \xi_\nu$, we have to form the determinant
\[\sum\pm\frac{\partial z_1}{\partial\xi_1}\frac{\partial z_2}{\partial\xi_2}\cdots\frac{\partial z_\nu}{\partial\xi_\nu}.\]
By \Go{\Here-e-2-188-3}{\S~188, (3)} its absolute value agrees with $nL$, that is, with $n$ times the \emph{regulator $L$ of the field}, and so
\[U_1 = \pi^{n-\nu}nL\int\limits_0^1 d\xi_1\ldots\int\limits_0^1 d\xi_{\nu-1}\int\limits_{-\infty}^0 e^{n\xi_\nu}\,d\xi_\nu = \pi^{n-\nu}L\]
and
\[U = 2^{2\nu-n}\pi^{n-\nu}L.\]
Thus by \Go{\Here-e-2-190-4}{(4)} we finally arrive at the theorem:

1. \emph{If $T$ is the number of nonassociated integers divisible by $\mathfrak{a}$ whose absolute norm is less than $t$, then}
\Weq{}{10}{\Lim\limits_{t=\infty}\frac{T}{t} = \frac{2^\nu\pi^{n-\nu}L}{w\,N(\mathfrak{a})\sqrt{\pm\Delta}} = \frac{g}{N(\mathfrak{a})},}
\emph{where $g$ is a positive number determined entirely by the nature of the field $\Omega$, namely:}
\Weq{e-2-190-11}{11}{g = \frac{2^\nu\pi^{n-\nu}L}{w\sqrt{\pm\Delta}}.}

\NextFolio{2}{694}\WSec{2}{191}{Theorems from the theory of series.}{Theorems from the theory of series.}
To apply our results further we need a few theorems from the theory of infinite series, which we will derive here first.

1. \emph{Let $a_1, a_2, a_3, \ldots, a_n\ldots$ be an infinite system of real quantities (positive, negative, or even zero), and assume that the sum}
\Weq{e-2-191-1}{1}{\sigma_n = a_1+a_2+\cdots+a_n}
\emph{stays below a finite bound $C$ in absolute value for any $n$. Then the series}
\Weq{}{2}{S = \frac{a_1}{1^s}+\frac{a_2}{2^s}+\frac{a_3}{3^s}+\cdots}
\emph{not only converges for every positive $s$, but is also a continuous function of $s$.}

To prove this theorem, we split $S$ up as follows:
\[S = S_m+R_m,\]
where
\[S_m = \frac{a_1}{1^s}+\frac{a_2}{2^s}+\cdots+\frac{a_{m-1}}{(m-1)^s},\]
\[\Tight R_m = \frac{a_m}{m^s}+\frac{a_{m+1}}{(m+1)^s}+\frac{a_{m+2}}{(m+2)^s}+\cdots.\]

Now \Go{\Here-e-2-191-1}{(1)} gives
\[a_m = \sigma_m-\sigma_{m-1}, \quad a_{m+1}=\sigma_{m+1}-\sigma_m, \quad a_{m+2}=\sigma_{m+2}-\sigma_{m+1}, \ldots,\]
and hence
\[\begin{aligned}
R_m+\frac{\sigma_{m-1}}{m^s}
&= \sigma_m\left(\frac{1}{m^s}-\frac{1}{(m+1)^s}\right) \\
&\quad +\sigma_{m+1}\left(\frac{1}{(m+1)^s}-\frac{1}{(m+2)^s}\right)+\cdots.
\end{aligned}\]

By assumption $\sigma_{m-1},\Br  \sigma_m,\Br  \sigma_{m+1},\Br  \ldots$ are confined between the finite bounds $\pm C$. So it follows that $R_m+\frac{\sigma_{m-1}}{m^s}$ lies between the two bounds
\[\pm C\left(\frac{1}{m^s}-\frac{1}{(m+1)^s}+\frac{1}{(m+1)^s}-\frac{1}{(m+2)^s}+\cdots\right) = \pm\frac{C}{m^s},\]
\NFolio{2}{695}and in absolute value
\[R_m < \frac{2\,C}{m^s},\]
or if $s > c$,
\[R_m < \frac{2\,C}{m^c}.\]

But this upper bound for $R_m$, \emph{which is independent of $s$}, can be brought below any value, however small, provided $c$ is positive, by taking $m$ large enough.

This gives not only convergence but also continuity of $S$. For if we take $m$ large enough, not only $R_m$ but also its fluctuations as $s$ varies become arbitrarily small, and for any fixed $m$, $S_m$ is a continuous function of $s$. So $S$ is continuous too.

Notice also that the assumption on $\sigma_m$ by no means presupposes that the infinite series $\sum a_k$ converges. The $a_k$ need not even be real: if they are imaginary, we only have to apply the theorem to the real and imaginary parts. Finally, there is no need to assume that $a_1, a_2, a_3, \dots$ are constants. Everything still holds if they are \emph{continuous functions} of $s$.

2. \emph{Let $\mu_1, \mu_2, \dots, \mu_n, \dots$ denote an infinite set of positive numbers for which two finite numbers $\alpha, \beta$ can be given so that for every $n$, however large,}
\Weq{e-2-191-3}{3}{\alpha < \dfrac{n}{\mu_n} < \beta.}
\emph{Then the infinite series}
\[S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \frac{1}{\mu_3^s} + \cdots\]
\emph{converges as long as the exponent $s$ is greater than 1, and when $s$ comes sufficiently close to 1, the product $(s-1)\,S$ likewise stays between the bounds $\alpha$ and $\beta$, or at least comes arbitrarily close to one of these values.}

\NFolio{2}{696}The proof is very simple once we reduce it to an integral. For plainly
\[\frac{1}{(n+1)^s} < \int\limits_n^{n+1} \frac{dx}{x^s} < \frac{1}{n^s},\]
since the first or the second value, $(n+1)^{-s}$ or $n^{-s}$, results when we replace $x^{-s}$ under the integral sign by the value $(n+1)^{-s}$, which is too small, or $n^{-s}$, which is too large.

So from \Go{\Here-e-2-191-3}{(3)}, for every positive $s$, we get
\[\alpha^s \int\limits_n^{n+1} \frac{dx}{x^s} < \frac{1}{\mu_n^s} < \beta^s \int\limits_{n-1}^n \frac{dx}{x^s}.\]

If we set
\[R_m = \frac{1}{\mu_{m+1}^s} + \frac{1}{\mu_{m+2}^s} + \frac{1}{\mu_{m+3}^s} + \cdots,\]
this gives
\[\alpha^s \int\limits_{m+1}^{\infty} \frac{dx}{x^s} < R_m < \beta^s \int\limits_m^{\infty} \frac{dx}{x^s},\]
or
\Weq{e-2-191-4}{4}{\dfrac{\alpha^s}{(s-1)(m+1)^{s-1}} < R_m < \dfrac{\beta^s}{(s-1)\,m^{s-1}}.}

So $R_m$ stays finite when $s > 1$, no matter how many terms we add, and for a series with positive terms this is enough for convergence.

If we also put \Go{\Here-e-2-191-4}{(4)} in the form
\[\frac{\alpha^s}{(m+1)^{s-1}} < (s-1)\,R_m < \frac{\beta^s}{m^{s-1}},\]
we see that both bounds can be brought arbitrarily close to $\alpha, \beta$ by taking $s-1$ small enough. It follows that once $s-1$ is small enough, $(s-1)\,R_m$ can no longer lie outside the bounds $\alpha, \beta$ unless it approaches one of these values arbitrarily closely as $s-1$ decreases. Now $R_m$ differs from $S$ only by a part that is finite for every positive $s$, and this proves the theorem.

The theorem still holds if inequality \Go{\Here-e-2-191-3}{(3)} does not hold for every $n$, but only once $n$ has passed an arbitrarily given bound $m$. With
\NFolio{2}{697}this observation in mind, if $n : \mu_n$ approaches a finite limit $\gamma$, we can take $\alpha$ and $\beta$ arbitrarily close to this limit and get a slightly more precise form of the theorem:

3. \emph{If the positive numbers $\mu_1, \mu_2, \mu_3, \dots$ are such that}
\[\Lim\limits_{n=\infty} \frac{n}{\mu_n} = \gamma\]
\emph{is a finite limit, then the infinite series}
\[S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \frac{1}{\mu_3^s} + \cdots\]
\emph{converges for every $s$ greater than 1, and}
\[\Lim\limits_{s=1} (s-1)\,S = \gamma.\]

Now let there be given any system $M$ of \emph{infinitely many} positive numbers $\mu_n$. We order them as follows:
\Weq{e-2-191-5}{5}{\mu_1 \leqq \mu_2 \leqq \mu_3 \leqq \dots \qquad (M),}
so that in the sequence \Go{\Here-e-2-191-5}{(5)} a smaller term never follows a larger one, and let $T$ denote the number of terms of $M$ no greater than any given positive quantity $t$. Then the following theorem holds:

4. \emph{If either of the two limits}
\Weq{}{6}{\Lim\limits_{n=\infty} \frac{n}{\mu_n}, \quad \Lim\limits_{t=\infty} \frac{T}{t}}
\emph{is finite, the other has the same finite value.}

First let
\Weq{e-2-191-7}{7}{\Lim\limits_{n=\infty} \frac{n}{\mu_n} = \gamma}
be a finite limit. Then the $\mu_n$ must grow without bound as $n$ grows without bound, and for every positive $t$ there is a value $m$ such that
\Weq{e-2-191-8}{8}{\mu_m \leqq t < \mu_{m+1}.}
As $t$ grows without bound, so does $m$, and $T = m$ [by \Go{\Here-e-2-191-5}{(5)}]. Thus by \Go{\Here-e-2-191-8}{(8)}
\Weq{e-2-191-9}{9}{\frac{m}{\mu_m} \geqq \frac{T}{t} > \frac{m}{\mu_{m+1}}.}

\NFolio{2}{698}If $\gamma = 0$, it follows on letting $t$ and $m$ grow without bound that $T : t$ also has limit 0. But if $\gamma$ is not zero, then by \Go{\Here-e-2-191-7}{(7)}
\[\Lim \frac{\mu_m}{\mu_{m+1}} = \Lim \frac{m}{m+1} = 1,\]
so the two bounding values in \Go{\Here-e-2-191-9}{(9)} approach the value $\gamma$, and it follows that
\Weq{e-2-191-10}{10}{\Lim\limits_{t=\infty} \frac{T}{t} = \gamma.}

Now suppose conversely that the limit equation \Go{\Here-e-2-191-10}{(10)} holds. Then here too $\mu_n$ must grow without bound with $n$. Otherwise, since there are infinitely many $\mu$ in all, $T$ would already be infinite for a finite $t$, and $\gamma$ could not be finite.

Take a value $\mu_n$ occurring in the sequence of equal terms
\[\mu_{m+1}, \; \mu_{m+2}, \; \dots, \; \mu_{m+l},\]
so that
\[m + 1 \leqq n \leqq m + l.\]
Then as $t$ passes through the value $\mu_n$, $T$ jumps by $l$ units, and the ratio $T : t$ increases by $l : \mu_n$. But since $T : t$ is to have a finite limit, we must have
\Weq{e-2-191-11}{11}{\Lim \frac{l}{\mu_n} = 0.}
Now when $t = \mu_n$, we have $T = m + l$, and so
\Weq{e-2-191-12}{12}{\frac{T}{t} = \frac{m+l}{\mu_n}, \quad \Lim \frac{m+l}{\mu_n} = \gamma.}

Further,
\[\frac{m}{\mu_n} < \frac{n}{\mu_n} \leqq \frac{m+l}{\mu_n},\]
so by \Go{\Here-e-2-191-11}{(11)} and \Go{\Here-e-2-191-12}{(12)}
\[\Lim \frac{n}{\mu_n} = \Lim \frac{m}{\mu_n} = \gamma.\]
Thus equation \Go{\Here-e-2-191-7}{(7)} has been deduced from equation \Go{\Here-e-2-191-10}{(10)}\footnote{This theorem is proved in essentially the same way in Dirichlet-Dedekind, Supplement II. Cf. also Riemann's mathematische Werke, 2nd ed., no.~XXX.}.

Using theorem 4, we can now also give theorem 3 the form:

\NFolio{2}{699}5. \emph{If $T$ is the number of quantities $\mu_n$ no greater than $t$, then}
\Weq{}{13}{\Lim\limits_{s=1}\sum\limits_{1,\,\infty}^{n}\frac{s-1}{\mu_n^s} = \Lim\limits_{t=\infty}\frac{T}{t},\Sic{2x389}}
\emph{provided the limit of $T:t$ is finite.}

Suppose that the quantities $\mu_1, \mu_2, \mu_3, \ldots$ satisfy not only the conditions of theorem 3 but also the further condition that, if we set
\Weq{e-2-191-14}{14}{\mu_n = \frac{n+c_n}{\gamma},}
the $c_n$ do not become infinite as $n$ grows without bound (that is, they stay between finite bounds for every $n$, however large). We can then replace theorem 3 by the still sharper one:

6. \emph{If the numbers $\mu_n$ are such that a finite $\gamma$ can be chosen so that}
\Weq{}{15}{\gamma \mu_n - n = c_n}
\emph{stays bounded as $n$ grows without bound, then the function of $s$ defined for every $s>1$ by}
\Weq{e-2-191-16}{16}{S = \frac{1}{\mu_1^s} + \frac{1}{\mu_2^s} + \cdots}
\emph{has the property that the difference}
\Weq{}{17}{S - \frac{\gamma}{s-1} = C_s}
\emph{approaches a finite limit as $s-1$ decreases to zero.}

To prove this, we write, by \Go{\Here-e-2-191-14}{(14)} and \Go{\Here-e-2-191-16}{(16)}:
\Weq{e-2-191-18}{18}{\sum\limits^{n} \frac{\gamma^s}{n^s} - S = \gamma^s \sum\limits^{n} \frac{1}{n^s}\left[1-\left(1+\frac{c_n}{n}\right)^{-s}\right].}

Now if $\varepsilon$ is a positive proper fraction and we set
\[a_n = \frac{1}{n^\varepsilon}\left[1-\left(1+\frac{c_n}{n}\right)^{-s}\right],\]
then $a_n n^{1+\varepsilon}$ remains bounded as $n$ grows without bound. By a familiar elementary theorem on series it follows that $a_1 + a_2 + \cdots$ is an absolutely convergent series.

\NFolio{2}{700}If we now set
\[s = s_1 + \varepsilon,\]
then \Go{\Here-e-2-191-18}{(18)} gives
\[\sum \frac{\gamma^s}{n^s} - S = \gamma^s \sum \frac{a_n}{n^{s_1}},
\Sic{2x390}\]
and by theorem 1 this is a finite and continuous function of $s_1$ for positive $s_1$. But $s_1 = 1-\varepsilon$ gives $s=1$, so
\Weq{e-2-191-19}{19}{\sum \frac{\gamma^s}{n^s} - S = D_s}
is finite at $s=1$, namely, it equals
\[D_1 = \sum \frac{\gamma c_n}{n(n+c_n)}.\]

Using simple theorems from the theory of $\Gamma$ functions, we can express the sum $\sum \dfrac{1}{n^s}$ by a definite integral. We have
\[\frac{1}{n^s} = \frac{1}{\Gamma(s)}\int_0^{\infty} e^{-nx} x^{s-1}\, dx,\]
and hence
\[\sum \frac{1}{n^s} = \frac{1}{\Gamma(s)}\int_0^{\infty} \frac{x^{s-1}e^{-x}\,dx}{1-e^{-x}}.\]

Further [by the theorem $(s-1)\Gamma(s-1) = \Gamma(s)$], we have
\[\frac{1}{s-1} = \frac{1}{\Gamma(s)}\int_0^{\infty} e^{-x} x^{s-2}\, dx,\]
and from this
\[\sum \frac{1}{n^s} - \frac{1}{s-1} = \frac{1}{\Gamma(s)}\int_0^{\infty} x^{s-1}e^{-x}\left(\frac{1}{1-e^{-x}} - \frac{1}{x}\right)dx.\]

Here the right side is a continuous function for all positive values of $s$, which at $s=1$ becomes Euler's constant
\[\int_0^{\infty} e^{-x}\left(\frac{1}{1-e^{-x}} - \frac{1}{x}\right)dx = -\Gamma'(1) = 0{.}57721566\ldots.\]
Now by \Go{\Here-e-2-191-19}{(19)},
\[D_s = \gamma^s\left(\sum \frac{1}{n^s} - \frac{1}{s-1}\right) - \left(S - \frac{\gamma^s}{s-1}\right),
\Sic{2x391}\]
\NFolio{2}{701}and hence
\Weq{e-2-191-20}{20}{\Lim\limits_{s=1}\left(S - \frac{\gamma^s}{s-1}\right) = -\gamma\,\Gamma'(1) -D_1=C_1-\gamma\log\gamma,\Sic{2x393}\Sic{2x392}}
which, as we had to show, is finite\footnote{The theorems on $\Gamma$ functions used here can be found in the more detailed textbooks on integral calculus, for example Serret-Harnack, Lehrbuch der Differential- und Integralrechnung, vol.~II, p.~170 f. (Leipzig 1885).}.

\WSec{2}{192}{Application to the determination of the class number.}{Application to the determination of the class number.}
We now apply these theorems to the theory of the field $\Omega$. By the numbers $\mu_n$ in Theorem 5 we mean the norms of all the ideals of the field $\Omega$, and thus by $T$ the number of ideals in $\Omega$ whose norm is no greater than a given positive quantity $t$. We get
\Weq{e-2-192-1}{1}{\Lim\limits_{s=1}\sum \frac{s-1}{N(\mathfrak{a})^s} = \Lim\limits_{t=\infty}\frac{T}{t},}
where the sum on the left extends over \emph{all} ideals $\mathfrak{a}$ of the field. Now by \Go{\Here-s-2-153}{\S~153} the ideals fall into a finite number of classes
\[A_1, A_2, \ldots, A_h,\]
and the great aim is to determine this number $h$, the \emph{class number}.

The ideals $\mathfrak{a}_1$ of one of these classes $A_1$ are characterized by the fact that their products with one and the same integral functional $\varphi_1$, belonging to the class $A_1^{-1}$, are \emph{principal ideals}, so that
\[\varphi_1 \mathfrak{a}_1 = \alpha\]
is an integer of the field $\Omega$.

If the norm of $\mathfrak{a}_1$ is no greater than $t$, then
\[N_a(\alpha) \leqq N_a(\varphi_1)\, t = t_1.\]

If $T_1$ is the number of ideals of the class $A_1$ whose norms are no greater than $t$, then $T_1$ is also the number of integers divisible by $\varphi_1$, no two of them
\NFolio{2}{702}associated, whose norms are no greater than $t_1$, and by the theorem in \Go{\Here-s-2-190}{\S~190}, 1, we have
\Weq{e-2-192-2}{2}{\Lim\limits_{t_1=\infty}\frac{T_1}{t_1} = \frac{g}{N_a(\varphi_1)},}
where $g$ has the meaning given there and is thus a \emph{nonzero} number determined by the nature of the field $\Omega$.

If $T_2, t_2, \ldots, T_h, t_h$ now have the same meaning for the classes $A_2, \ldots, A_h$ as $T_1, t_1$ for $A_1$, then
\[T = T_1 + T_2 + \cdots + T_h,\]
\[\Tight \frac{T}{t} = \frac{T_1}{t_1}\, N_a(\varphi_1) + \frac{T_2}{t_2}\, N_a(\varphi_2) + \cdots + \frac{T_h}{t_h}\, N_a(\varphi_h),\]
and from \Go{\Here-e-2-192-1}{(1)} and \Go{\Here-e-2-192-2}{(2)} we get the fundamental formula:
\Weq{e-2-192-3}{3}{\Lim\limits_{s=1}\sum \frac{s-1}{N(\mathfrak{a})^s} = gh.}

By \Go{\Here-e-2-190-11}{\S~190, (11)}\Sic{2x394} we can take the number $g$ as known, even though actually calculating it still depends on the assumption that a fundamental system of units is known, and even though finding such a system in fields of higher degree has always been considered one of the greatest difficulties. Calculating the class number then still depends on finding the limit on the left of \Go{\Here-e-2-192-3}{(3)}, which of course can itself be done only in special cases, but often allows us to draw important conclusions about the nature of the class number. As a step toward the calculation, let us work out how to turn the sum
\Weq{e-2-192-4}{4}{\sum \frac{1}{N(\mathfrak{a})^s} = \Phi(s)}
into an infinite product.

Let $\mathfrak{p}$ be any prime ideal of the $f^{\text{th}}$ degree in the field $\Omega$, so that
\[N(\mathfrak{p}) = p^f.\]
Then the infinite geometric series is
\[1 + \frac{1}{N(\mathfrak{p})^s} + \frac{1}{N(\mathfrak{p})^{2s}} + \cdots = \frac{1}{1-p^{-sf}};\]
if we multiply these series together for all the distinct prime ideals $\mathfrak{p}$, then by the familiar theorems
\NFolio{2}{703}on infinite series we get a sum of terms of the form
\[\left(\frac{1}{N(\mathfrak{p})^k}\,\frac{1}{N(\mathfrak{p}')^{k'}}\,\frac{1}{N(\mathfrak{p}'')^{k''}}\cdots\right)^s = \left(\frac{1}{N(\mathfrak{p}^k\mathfrak{p}'^{k'}\mathfrak{p}''^{k''}\dots)}\right)^s,\]
all of which are of the form $N(\mathfrak{a})^{-s}$, and each such term occurs once and only once. Thus
\Weq{}{5}{\Phi(s) = \prod \frac{1}{1-N(\mathfrak{p})^{-s}}.}

If $\mathfrak{p}_1,\Br  \mathfrak{p}_2,\Br  \dots,\Br  \mathfrak{p}_e$ are the distinct prime factors of $p$, and $f_1, f_2, \dots, f_e$ their degrees (\Go{\Here-s-2-143}{\S~143}), we get
\Weq{e-2-192-6}{6}{\Phi(s) = \prod\limits^{p} \frac{1}{(1-p^{-sf_1})(1-p^{-sf_2})\dots(1-p^{-sf_e})},}
where the infinite product $\prod$ is taken over all natural primes $p$, and by \Go{\Here-e-2-192-3}{(3)} and \Go{\Here-e-2-192-4}{(4)},
\Weq{e-2-192-7}{7}{gh = \Lim\limits_{s=1} (s-1)\Phi(s).}

From this we can draw a conclusion important in many applications:

If from the expansion
\[1 + \frac{1}{p^s} + \frac{1}{p^{2s}} + \cdots = \frac{1}{1-p^{-s}}\]
we form the product over all primes $p$, we get
\Weq{e-2-192-8}{8}{\prod\limits^{p}\frac{1}{1-p^{-s}} = \sum\limits^{n}\frac{1}{n^s},}
where the sum on the right extends over all natural numbers $n$. So this product has a finite value for all values of $s$ greater than 1. Its reciprocal, namely the product
\Weq{}{9}{P = \prod\limits^{p}(1-p^{-s}),}
all of whose factors are less than 1, therefore has a nonzero value as long as $s>1$. This property is retained if, in forming the product $P$, we take only part of the set of all primes $p$, because leaving out any factors only increases the product, without ever taking it above 1.

\NFolio{2}{704}It follows that in the product \Go{\Here-e-2-192-6}{(6)} the partial products
\[\prod \frac{1}{1-p^{-sf}},\]
taken over all primes $p$ for which $f>1$, remain finite even at $s=1$. On the other hand, $g, h$ have definite nonzero values, so \Go{\Here-e-2-192-7}{(7)} gives the important theorem:

I. \emph{As $\mathfrak{p}$ runs through all prime ideals of the first degree of an algebraic field $\Omega$, the product}
\Weq{e-2-192-10}{10}{(s-1)\prod\frac{1}{1-N(\mathfrak{p})^{-s}}}
\emph{has a finite, nonzero limit at $s=1$}.

This property still holds if an arbitrary \emph{finite} number of prime ideals of the first degree is left out in forming the product.

The norms $N(\mathfrak{p})$ in formula \Go{\Here-e-2-192-10}{(10)} are natural primes $p$. Now a prime $p$ occurs in it as many times as it has prime factors of the first degree in $\Omega$, hence at most $n$ times. If $\Omega$ is a \emph{normal field}, then every prime $p$ that does not divide the fundamental number\Sic{2x395} and can be decomposed into prime factors of the first degree does in fact occur exactly $n$ times, and for the product \Go{\Here-e-2-192-10}{(10)} we can also write
\[(s-1)\prod\frac{1}{(1-p^{-s})^n},\]
where $p$ in the product $\prod$ runs over all \emph{primes that can be decomposed into prime factors of the first degree} (\Go{\Here-s-2-160}{\S~160}).

An immediate consequence of Theorem I is this:

\emph{In every algebraic field there are infinitely many prime ideals of the first degree}.

\UnitStart{c-2-24}{2}{Chapter 24. Class number of the cyclotomic fields.}{Volume II, Chapter 24}
\NextFolio{2}{705}\ChapterHead{Twenty-fourth Chapter.}{Class number of the cyclotomic fields.}
\WSec{2}{193}{Representation of the class number in the cyclotomic field $\Omega_m$.}{Representation of the class number in the cyclotomic field Ωm.}
We are now to apply the general results on the class number $h$ to the full cyclotomic field $\Omega_m$, retaining the assumption that $m$ is a power of a prime $q$, so that we have set
\Weq{}{1}{m = q^{\varkappa}, \quad \varphi(m) = q^{\varkappa-1}(q-1) = \mu.}

In the twenty-first chapter (\Go{\Here-s-2-169}{\S~169}, 171) we saw that only one prime ideal of the $1^{\text{st}}$ degree divides $q$, and that a prime $p$ other than $q$ \emph{belonging} to the exponent $f$ splits into $e$ distinct prime ideals of the $f^{\text{th}}$ degree. Here $f$ denotes the least positive exponent for which
\Weq{}{2}{p^f \equiv 1 \pmod{m},}
and $e$ is determined by the equation
\Weq{}{3}{\mu = ef.}

The function $\Phi(s)$ defined by formula \Go{\Here-e-2-192-6}{(6)} at the end \Go{\Here-s-2-192}{of the preceding section} therefore takes the form
\Weq{e-2-193-4}{4}{\Phi(s) = \frac{1}{1-q^{-s}}\prod\frac{1}{(1-p^{-sf})^e},}
where the product sign $\prod$ extends over all primes $p$ other than $q$. Here $s$ is a variable that is always greater than 1 and is ultimately to approach the limit 1.

\NFolio{2}{706}Now to put this expression for the function $\Phi$ into a form suited to calculation, we must use the theorems on Abelian groups and group characters that we met in sections 14 through 16 of this volume.

Taken modulo $m$, all the numbers $n$ not divisible by $q$ form an Abelian group $\mathfrak{N}$ of order $\mu$, whose characters $\chi(n)$ were determined in \Go{\Here-s-2-16}{\S~16}. There was a slight difference according as $q$ is odd or $q=2$.

1) If $q$ is odd, there is a primitive root $c$ modulo $m$, and for every number $n$ there is an index $\gamma$ such that
\Weq{}{5}{n \equiv c^{\gamma} \pmod{m}.}
If $\Theta$ is then a $\mu^{\text{th}}$ root of unity,
\Weq{e-2-193-6}{6}{\chi(n) = \Theta^{\gamma},}
and we get all $\mu$ characters by taking the different $\mu^{\text{th}}$ roots of unity for $\Theta$.

If $n$ belongs to the exponent $f$, then $e$ is the greatest common divisor of $\gamma$ and $\mu$, and $\chi(n)$ is an $f^{\text{th}}$ root of unity.

2) For $q=2$, $m>4$ (we leave out the case $m=4$ here), every odd number $n$ has two indices $\alpha, \beta$, determined modulo $2, \frac{1}{2}\mu$, for which
\Weq{}{7}{n \equiv (-1)^{\alpha}\,5^{\beta} \pmod{m}.}
We get the characters by setting $\varepsilon = \pm 1$ and taking $\Theta$ to be a $\frac{1}{2}\mu^{\text{th}}$ root of unity:
\Weq{e-2-193-8}{8}{\chi(n) = \varepsilon^{\alpha}\Theta^{\beta};}
$f$ is the least positive solution of the two congruences
\[\alpha f \equiv 0 \pmod{2}, \quad \beta f \equiv 0 \pmod{\tfrac{1}{2}\mu},\]
and here too $\chi(n)$ is an $f^{\text{th}}$ root of unity.

But in both cases the following observation holds:

3) If $n$ belongs to the exponent $f$, then as $\chi$ runs through the whole group of $\mu$ characters, $\chi(n)$ takes each $f^{\text{th}}$ root of unity $e$ times.

For since the $\chi$ form an Abelian group, each $f^{\text{th}}$ root of unity that occurs at all occurs equally often, namely as often as the value 1, because if $\chi_1(n)=\chi_2(n)$, then $\chi_1\chi_2^{-1}(n) = \chi_0(n) = 1$. But on the other hand we do get
\NFolio{2}{707}every $f^{\text{th}}$ root of unity. For if in case 1) we take for $\Theta$ a primitive $\mu^{\text{th}}$ root of unity, and in case 2) a primitive $\frac{1}{2}\mu^{\text{th}}$ root of unity, with a suitable $\varepsilon = \pm 1$\Sic{2x396} as well in the latter case, then $\chi(n)$ is a primitive $f^{\text{th}}$ root of unity, and we can get all the $f^{\text{th}}$ roots of unity from its powers.

Now let $x$ be a variable. If $n$ belongs to the exponent $f$, the product over all the characters $\chi$ is
\Weq{e-2-193-9}{9}{\prod\limits^{\chi} [1 - \chi(n)\,x] = (1-x^f)^e,}
and if we put $x = p^{-s}$, we get from \Go{\Here-e-2-193-4}{(4)}
\Weq{}{10}{\Phi(s) = \frac{1}{1-q^{-s}} \prod\limits^{\chi} \prod\limits^{p} \frac{1}{1-\chi(p)\,p^{-s}},}
with the first product sign extending over all characters $\chi$ and the second over all primes $p$. Thus $\Phi(s)$ is a product of a finite number, $\mu$, of factors, each of which is an infinite product.

We will now expand each factor of these infinite products in ascending powers of $p^{-s}$. This gives
\[\frac{1}{1-\chi(p)\,p^{-s}} = 1 + \chi(p)\,p^{-s} + \chi(p^2)\,p^{-2s} + \chi(p^3)\,p^{-3s} + \cdots.\]

The product of all the factors we get in this way, holding $\chi$ fixed while $p$ runs through all primes other than $q$, is a sum made up of terms of the form
\[\chi(p^k)\,\chi(p'^{k'})\,\chi(p''^{k''}) \cdots p^{-sk}\,p'^{-sk'}\,p''^{-sk''} \cdots = \chi(n)\,n^{-s},\]
and each term of this form occurs in the product once and only once [cf. \Go{\Here-e-2-192-8}{\S~192, (8)}]. This transforms $\Phi(s)$ into a finite product of infinite series:
\Weq{e-2-193-11}{11}{\Phi(s) = \frac{1}{1-q^{-s}} \prod\limits^{\chi} \sum\limits^{n} \frac{\chi(n)}{n^s},}
where the sum extends over all numbers $n$ not divisible by $q$, and the product over all $\mu$ characters $\chi$.

This expression is suited to finding the limit of $(s-1)\,\Phi(s)$ at $s=1$.

Let us first consider the sum corresponding to the principal character $\chi = 1$:
\[\sum\limits^{n} \frac{1}{n^s}.\]

\NFolio{2}{708}We get the numbers $n$ by removing from all the natural numbers $k$ the multiples of $q$, that is, all the numbers $qk$. Thus
\[\sum \frac{1}{n^s} = \sum \frac{1}{k^s} - \sum \frac{1}{q^s k^s} = (1-q^{-s}) \sum \frac{1}{k^s}.\]

But if in Theorem 3, \Go{\Here-s-2-191}{\S~191}, we take the sequence of natural numbers $k$ for the $\mu_n$, it follows that
\[\Lim\limits_{s=1} (s-1) \sum \frac{1}{k^s} = 1,\]
and we therefore have
\Weq{}{12}{\Lim\limits_{s=1} \frac{s-1}{1-q^{-s}} \sum \frac{1}{n^s} = 1.}

The other factors of the product $\Phi(s)$, however, are continuous functions of $s$ by Theorem 1, \Go{\Here-s-2-191}{\S~191}, when the infinite series are arranged in increasing order of $n$.

For the sum
\Weq{e-2-193-13}{13}{\sum \chi(n),}
taken in increasing order of $n$, does not converge, to be sure, but it never exceeds a finite bound in absolute value. For every time $n$ runs through a complete system of residues modulo $m$, the sum \Go{\Here-e-2-193-13}{(13)} receives a contribution that by \Go{\Here-s-2-11}{\S~11}, 6 has value 0. Hence if $\chi$ is not the principal character,
\Weq{}{14}{\Lim\limits_{s=1} \sum\limits^{n} \frac{\chi(n)}{n^s} = \sum\limits^{n} \frac{\chi(n)}{n},}
and so for the class number $h$ in the cyclotomic field $\Omega_m$ we now have the expression
\Weq{e-2-193-15}{15}{g\,h = \prod\limits^{\chi} \sum\limits^{n} \frac{\chi(n)}{n},}
where the product sign extends only over the characters $\chi$ \emph{other than the principal character}.

\WSec{2}{194}{Determination of the sums $X$.}{Determination of the sums X.}
The infinite series
\Weq{}{1}{X = \sum\limits^{n} \frac{\chi(n)}{n},}
\NFolio{2}{709}on which finding the class number thus still depends, can be written as finite expressions. Indeed,
\[\frac{1}{n} = \int_0^1 x^{n-1}\,dx,\]
so
\[X = \int_0^1 \sum \chi(n)\,x^{n-1}\,dx.\]

Now $\chi(n)$ stays the same when $n$ is increased by a multiple of $m$. If we let $t$ denote the least positive residue of $n$ and put
\[n = t + ml,\]
then $\chi(n) = \chi(t)$, and it follows that
\[X = \int_0^1 \sum\limits^{t} \chi(t)\,x^{t-1} \sum\limits_{0,\,\infty}^{l} x^{ml}\,dx.\]

If we now put
\Weq{e-2-194-2}{2}{f(x) = \sum\limits^{t} \chi(t)\,x^t,}
then $f(x)$ is an integral function of $x$ of degree $m-1$, and by the relation $\sum \chi(t) = 0$ we also have
\Weq{e-2-194-3}{3}{f(0) = 0,\quad f(1) = 0,}
so $f(x)$ is divisible by $x(1-x)$. Summing the geometric series $\sum x^{ml}$ then gives for $X$ the expression
\Weq{e-2-194-4}{4}{X = \int_0^1 \frac{f(x)\,dx}{x(1-x^m)}.}

To find such an integral, integral calculus directs us to decompose the rational fraction under the integral sign into partial fractions. Now by \Go{\Here-e-2-194-3}{(3)}, if we put
\[r = e^{\frac{2\pi i}{m}},\]
this partial fraction decomposition gives
\[\frac{f(x)}{x(1-x^m)} = -\frac{1}{m} \sum\limits_{1,\,m-1}^{s} \frac{f(r^s)}{x-r^s}\]
[Vol. I, \Go{\Here-e-1-29-11}{\S~29, (11)}], and then, by familiar
\NFolio{2}{710}elementary theorems of integral calculus, \emph{if $\alpha$ denotes any angle between 0 and $2\pi$}, we have
\[\int_0^1 \frac{dx}{x-e^{i\alpha}} = \tfrac{1}{2}\log\left(4\sin^2\frac{\alpha}{2}\right) + i\,\frac{\pi-\alpha}{2}.\]
From this and \Go{\Here-e-2-194-4}{(4)} we get
\Weq{e-2-194-5}{5}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^s)\left[\tfrac{1}{2}\log 4\left(\sin\frac{s\pi}{m}\right)^2 +\frac{i\pi(m-2s)}{2m}\right].\Sic{2x397}}

Here by \Go{\Here-e-2-194-2}{(2)} we have
\Weq{e-2-194-6}{6}{f(r^s) = \sum\limits^{t}\chi(t)\,r^{ts},}
from which it follows [by \Go{\Here-e-2-194-3}{(3)}] that
\Weq{e-2-194-7}{7}{\sum\limits_{1,\,m-1}^{s} f(r^s) = \sum\limits_{0,\,m-1}^{s} f(r^s) = 0,}
since
\[\sum\limits_{0,\,m-1}^{s} r^{st} = 0.\]
Formula \Go{\Here-e-2-194-5}{(5)} thus simplifies a little further and gives
\Weq{e-2-194-8}{8}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^s)\left[\tfrac{1}{2}\log\left(\sin\frac{s\pi}{m}\right)^2 - \frac{i\pi s}{m}\right],\Sic{2x398}}
or, replacing $s$ by $m-s$ and using \Go{\Here-e-2-194-7}{(7)} again, we can also write
\Weq{e-2-194-9}{9}{X = -\frac{1}{m}\sum\limits_{1,\,m-1}^{s} f(r^{-s})\left[\tfrac{1}{2}\log\left(\sin\frac{s\pi}{m}\right)^2 + \frac{i\pi s}{m}\right].\Sic{2x399}}

But from \Go{\Here-e-2-194-6}{(6)} it follows that
\[f(r^{-s}) = \sum\limits^{t}\chi(t)\,r^{-ts},\]
and the sum over $t$ does not change when $t$ is replaced by $m-t$. It follows that
\[f(r^{-s}) = \chi(-1)\,f(r^s).\]

The factor $\chi(-1)$ has the value $+1$ or $-1$, since its square $=+1$. We therefore distinguish two kinds of characters, $\chi_1(n)$, $\chi_2(n)$, for which
\Weq{}{10}{\chi_1(-1) = 1,\quad \chi_2(-1) = -1}
\NFolio{2}{711}holds, and we distinguish the functions $f$ accordingly as $f_1$ and $f_2$, so that
\Weq{e-2-194-11}{11}{f_1(r^{-s}) = f_1(r^s), \quad f_2(r^{-s}) = -\,f_2(r^s).}
We likewise distinguish the expressions \Go{\Here-e-2-194-8}{(8)}, \Go{\Here-e-2-194-9}{(9)} as $X_1$ and $X_2$, and adding the two expressions gives, by \Go{\Here-e-2-194-11}{(11)},
\Weq{e-2-194-12}{12}{\begin{aligned}
X_1 &= -\frac{1}{2m}\sum\limits_{1,\,m-1}^{s} f_1(r^s)\,\log\left(\sin\frac{s\pi}{m}\right)^{2}, \\
X_2 &= \frac{i\pi}{m^2}\sum\limits_{1,\,m-1}^{s} s\,f_2(r^s).
\end{aligned}\Sic{2x400}}

\WSec{2}{195}{On the class number in the real field contained in $\Omega_m$.}{On the class number in the real field contained in Ωm.}
We can also apply our general principles to determine the class numbers in the divisors of the field $\Omega_m$.

In particular, formulas \Go{\Here-e-2-192-6}{(6)}, \Go{\Here-e-2-192-7}{(7), \S~192}, apply if we know the degrees of the prime ideals in such a divisor. The question of the ratio of the class numbers in the divisors of a field $\Omega_m$ to the class number in $\Omega_m$ itself is of great interest, and we will treat it here for the case of the real field $H_m$ contained in $\Omega_m$, which we have already studied in \Go{\Here-s-2-176}{\S~176} and the following section\footnote{Cf. Kummer, ``Bestimmung der Anzahl u. s. f.''. Crelle's Journ., vol.~40 (1849).}. We found there that in the field $H_m$ the prime $q$ is the $\tfrac12\mu^{\text{th}}$ power of a prime of the first degree, that the other primes $p$ split into $e_1$ prime factors of the $f_1^{\text{th}}$ degree, so that
\Weq{}{1}{f_1 e_1 = \tfrac{1}{2}\mu,}
and that there are two kinds of primes $p_1$, $p_2$ to distinguish, with $f_1 = \tfrac12 f$, $e_1 = e$ for primes of the first kind, and $f_1 = f$, $e_1 = \tfrac12 e$ for those of the second.

For the field $H_m$, then, \Go{\Here-e-2-192-6}{\S~192, (6)}, \Go{\Here-e-2-192-7}{(7)} give us the class number $h_1$ by the formula
\Weq{}{2}{\Folio{2}{712}g_1 h_1 = \Lim\limits_{s=1} (s-1)\,\Phi_1(s),}
\Weq{}{3}{\Tight \Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{p_1}\frac{1}{(1-p_1^{-\frac{1}{2}sf})^{e}}\;\prod\limits^{p_2}\frac{1}{(1-p_2^{-sf})^{\frac{1}{2}e}},}
where the two product signs extend over all primes $p_1$ and $p_2$. Using the notation $f_1$, $e_1$ explained above, we can also write this as
\Weq{}{4}{\Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{p}\frac{1}{(1-p^{-sf_1})^{e_1}},}
and take the product sign over \emph{all} primes $p$.

The meaning of $g_1$ is given by \Go{\Here-e-2-190-11}{\S~190, (11)}.

Now from the group $C$ of characters $\chi$ we will single out a divisor $C_1$, to consist of all the characters $\chi_1$ for which
\Weq{e-2-195-5}{5}{\chi_1(-1) = +1.}
To begin with, it is clear that these characters $\chi_1$ form a group $C_1$. But this group is not identical with $C$, for there is certainly a character $\chi_0$ for which $\chi_0(-1) = -1$. To get one we need only take a primitive $\mu^{\text{th}}$ root of unity for $\Theta$ in \Go{\Here-e-2-193-6}{\S~193, (6)}, or set $\varepsilon = -1$ in \Go{\Here-e-2-193-8}{\S~193, (8)}. The set of characters $\chi_0\chi_1$, none of which belong to $C_1$, then forms a coset $C_2$, whose elements we may denote by $\chi_2$. So every character $\chi$ is either in $C_1$ or in $C_2$, for if $\chi$ does not occur in $C_1$, then $\chi_0^{-1}\chi$ does occur in it and consequently $\chi$ occurs in $C_2$. Thus $C_1$ is a divisor of $C$ of index 2.

We can form the characters $\chi_1$ as follows:

1) If $m$ is odd, we put, as in \Go{\Here-s-2-193}{\S~193},
\[n \equiv c^{\gamma} \pmod{m},\]
and in
\Weq{e-2-195-6}{6}{\chi_1(n) = \Theta^{\gamma}}
let $\Theta$ run through all the $\tfrac12\mu^{\text{th}}$ roots of unity.

2) If $m$ is even, we put
\[n \equiv (-1)^{\alpha}5^{\beta}\]
and get
\Weq{e-2-195-7}{7}{\chi_1(n) = \Theta^{\beta},}
where $\Theta$ again runs through all the $\tfrac12\mu^{\text{th}}$ roots of unity.

\NFolio{2}{713}Both follow readily from the fact that for $n = -1$ we have $\gamma = \tfrac12\mu$ in the first case and $\alpha=1$, $\beta=0$ in the second, so that $\chi_1(-1)=1$ in both cases, and from the fact that each of formulas \Go{\Here-e-2-195-6}{(6)} and \Go{\Here-e-2-195-7}{(7)} represents exactly $\tfrac12\mu$ different characters.

What matters now is the following:

\emph{If $p$ is any prime other than $q$, then as $\chi_1$ runs through the group $C_1$, every $f_1^{\text{th}}$ root of unity occurs in the form $\chi_1(p)$, and all occur equally often, that is, $e_1$ times}.

It is clear that all the $\chi_1(p)$ are roots of unity of degree $f_1$, for we always have (cf. \Go{\Here-s-2-177}{\S~177}) $p^{f_1}\equiv\pm1\pmod{m}$, and hence
\[[\chi_1(p)]^{f_1} = \chi_1(\pm1) = 1.\]

But if a primitive $f_1^{\text{th}}$ root of unity occurs among the $\chi_1(p)$, all the other $f_1^{\text{th}}$ roots of unity occur among them too, and equally often, namely as often as the root of unity 1.

This follows directly from the fact that the $\chi_1$ form a group. So all that remains to be shown is that \emph{a primitive} $f_1^{\text{th}}$ root of unity occurs among the $\chi_1(p)$.

The way $\chi_1$ is determined makes it very easy to see that this is possible. First, when $m$ is \emph{odd}, if $\Theta$ in \Go{\Here-e-2-195-6}{(6)} is a \emph{primitive} root of unity of order $\tfrac12\mu$ and $\gamma$ is the index of $p$, then for a power of $\Theta^{\gamma}$ we have $\Theta^{\gamma\lambda}$ $=1$ if and only if
\[2\gamma\lambda \equiv 0 \pmod{\mu}.\]

Now $\mu=ef$ and $e$ is the greatest common divisor of $\gamma$ and $\mu$, so this condition becomes $2\lambda\equiv0\pmod{f}$. But by \Go{\Here-s-2-177}{\S~177}, 3, $f_1=f$ or $=\tfrac12 f$ according as $f$ is odd or even, and consequently we must have $\lambda\equiv0\pmod{f_1}$. Thus $\Theta^{\gamma}$ is a primitive $f_1^{\text{th}}$ root of unity.

If, on the other hand, $m$ is \emph{even}, we again take for $\Theta$ in \Go{\Here-e-2-195-7}{(7)} a primitive $\tfrac12\mu^{\text{th}}$ root of unity and put
\[p \equiv (-1)^{\alpha}5^{\beta} \pmod{m},\]
so that $f$ is the least positive number satisfying the congruences
\[\alpha f \equiv 0 \pmod{2}, \quad \beta f \equiv 0 \pmod{\tfrac12\mu}.\]
Now we have $\Theta^{\beta\lambda}$ $=1$ only if $\beta\lambda\equiv0\pmod{\tfrac12\mu}$. Unless $\lambda=1$ is possible, in which case $\beta=0$, the least value $\lambda$ can have is even, and so this least value of $\lambda$ is $f$.

\NFolio{2}{714}If, however, $\lambda=1$, then $\beta=0$, and two cases are still possible:
\[\begin{aligned}
&\text{either}\quad f=1,\ \alpha=0,\ p\equiv\phantom{-}1\pmod{m},\ \lambda=f\\
&\text{or}\qquad\quad\, f=2,\ \alpha=1,\ p\equiv -1\pmod{m},\ \lambda=\tfrac12 f.
\end{aligned}\]

Only in this last case does $p$ belong to the first kind, so here too $\Theta^{\beta}$ is a primitive $f_1^{\text{th}}$ root of unity in all cases. This proves the theorem.

This theorem lets us apply the formula in \Go{\Here-e-2-193-9}{\S~193, (9)}, which here gives
\Weq{}{8}{(1-p^{-sf_1})^{e_1} = \prod\limits^{\chi_1}\bigl[1-\chi_1(p)p^{-s}\bigr],}
where the product is taken over all the characters $\chi_1$ of the group $C_1$. We can now work out the function $\Phi_1(s)$ further, just as we did $\Phi(s)$ in \Go{\Here-s-2-193}{\S~193}. Following the same path as there, we arrive at formula \Go{\Here-e-2-193-11}{(11)}:
\Weq{}{9}{\Phi_1(s) = \frac{1}{1-q^{-s}}\;\prod\limits^{\chi_1}\sum\limits^{n}\frac{\chi_1(n)}{n^s},}
and on passing to the limit $s=1$,
\Weq{e-2-195-10}{10}{g_1 h_1 = \prod\limits^{\chi_1}\sum\limits^{n}\frac{\chi_1(n)}{n},}
where the product is now to be taken over all characters of the group $C_1$ \emph{with the exception of the principal character}. So this product is part of the product that expresses the number $gh$ in \Go{\Here-s-2-193}{\S~193}.

The numbers $g$, $g_1$ are given by the general expression in \Go{\Here-e-2-190-11}{\S~190, (11)}:
\Weq{e-2-195-11}{11}{\frac{2^{\nu}\pi^{n-\nu}L}{w\sqrt{\pm\Delta}}.}

Since, as was proved in \Go{\Here-s-2-178}{\S~178}, the units in $\Omega_m$ and $H_m$ are the same apart from roots of unity, a fundamental system of units in $H_m$ is at the same time a fundamental system in $\Omega_m$.

If, then, $\varepsilon_1,\Br \varepsilon_2,\Br \dots,\Br \varepsilon_{\nu-1}$ is a fundamental system of real units, and $\varepsilon_{i,1},\Br \varepsilon_{i,2},\Br \dots,\Br \varepsilon_{i,\nu}$ are the conjugate units of $\varepsilon_i$, the conjugate logarithms in the field $H_m$ are
\[\log|\varepsilon_{i,1}|,\ \log|\varepsilon_{i,2}|,\ \dots,\ \log|\varepsilon_{i,\nu}|,\]
whereas in the field $\Omega_m$, where there are only complex-conjugate pairs (\Go{\Here-s-2-185}{\S~185}), they are
\[2\log|\varepsilon_{i,1}|,\ 2\log|\varepsilon_{i,2}|,\ \dots,\ 2\log|\varepsilon_{i,\nu}|.\]

\NFolio{2}{715}If, therefore, we denote the regulator of the field $H_m$ (\Go{\Here-s-2-187}{\S~187}) by
\Weq{e-2-195-12}{12}{E = \pm \begin{vmatrix} \log|\varepsilon_{1,1}|, & \log|\varepsilon_{1,2}|, & \ldots, & \log|\varepsilon_{1,\nu-1}| \\ \log|\varepsilon_{2,1}|, & \log|\varepsilon_{2,2}|, & \ldots, & \log|\varepsilon_{2,\nu-1}| \\ \cdots & \cdots & \cdots & \cdots \\ \log|\varepsilon_{\nu-1,1}|, & \log|\varepsilon_{\nu-1,2}|, & \ldots, & \log|\varepsilon_{\nu-1,\nu-1}| \end{vmatrix},}
then when we apply expression \Go{\Here-e-2-195-11}{(11)} in the field $\Omega_m$ we must put
\[L = 2^{\nu-1} E,\]
and in the field $H_m$ we must put
\[L = E.\]
Furthermore,
\[\begin{aligned}
\text{in } \Omega_m: & \quad n = \mu, \quad \nu = \tfrac{1}{2}\mu, \\
\text{in } H_m: & \quad n = \tfrac{1}{2}\mu, \quad \nu = \tfrac{1}{2}\mu.
\end{aligned}\]

The field $H_m$ contains only the two roots of unity $\pm 1$. The field $\Omega_m$ contains the powers of $r$ taken with both positive and negative signs, and no other roots of unity (\Go{\Here-s-2-175}{\S~175}). In counting them we must also bear in mind that when $m$ is even, $-1$ is among the powers of $r$, but not when $m$ is odd. So we have
\[\begin{aligned}
\text{in } \Omega_m: & \quad w = 2m, \quad m \text{ odd} \\
& \quad = m, \quad m \text{ even,} \\
\text{in } H_m: & \quad w = 2.
\end{aligned}\]

Finally, if $\Delta$, $\Delta_1$ are the fundamental numbers of the fields $\Omega_m$, $H_m$ (\Go{\Here-s-2-176}{\S~176}), we have
\[\begin{aligned}
\pm \Delta & = q\Delta_1^2 \quad m \text{ odd} \\
& = 4\Delta_1^2 \quad m \text{ even},
\end{aligned}\]
and it follows, if for simplicity we write $\nu$ for $\tfrac{1}{2}\mu$, that
\[\begin{aligned}
g & = \frac{2^{2(\nu-1)}\pi^\nu E}{m\sqrt{q}\,\Delta_1} \quad m \text{ odd} \\
g & = \frac{2^{2(\nu-1)}\pi^\nu E}{m\Delta_1} \quad m \text{ even},
\end{aligned}\]
\Weq{e-2-195-13}{13}{\Tight g_1 = \frac{2^{\nu-1}E}{\sqrt{\Delta_1}},}
which give
\Weq{e-2-195-14}{14}{\begin{aligned}
g & = \frac{2^{\nu-1}\pi^\nu g_1}{m\sqrt{q\Delta_1}} \quad m \text{ odd} \\
& = \frac{2^{\nu-1}\pi^\nu g_1}{m\sqrt{\Delta_1}} \quad m \text{ even}.
\end{aligned}}

\NFolio{2}{716}Combining formula \Go{\Here-e-2-195-10}{(10)} with formula \Go{\Here-e-2-193-15}{(15) in \S~193} and using the notation introduced in \Go{\Here-s-2-194}{\S~194},
\[X_1 = \sum\limits^{n} \frac{\chi_1(n)}{n}, \quad X_2 = \sum\limits^{n} \frac{\chi_2(n)}{n},\]
we get
\[g\,h = g_1 h_1 \prod X_2.\]

Replacing $g$ by its value \Go{\Here-e-2-195-14}{(14)} gives for the class number
\Weq{e-2-195-15}{15}{h = k h_1,}
where
\Weq{e-2-195-16}{16}{\begin{aligned}
k & = \frac{m\sqrt{q\Delta_1}}{2^{\nu-1}\pi^\nu} \prod X_2 \quad \text{for odd } m \\
& = \frac{m\sqrt{\Delta_1}}{2^{\nu-1}\pi^\nu} \prod X_2 \quad \text{for even } m,
\end{aligned}}
and where [by \Go{\Here-e-2-195-10}{(10)}, \Go{\Here-e-2-195-13}{(13)}]
\Weq{e-2-195-17}{17}{h_1 = \frac{\sqrt{\Delta_1}}{2^{\nu-1}E} \prod X_1}
is the class number of the field $H_m$. In the latter expression the product extends over all characters $\chi_1$ of the group $C_1$ \emph{with the exception of the principal character}.

We will soon see that $k$ is an integer and that $h$ is therefore a multiple of $h_1$. The numbers $k$ and $h_1$ are called the \emph{first and second factors of the class number}.

In the case where
\[m = 2^\varkappa\]
is a power of 2, we have by \Go{\Here-e-2-176-7}{\S~176, (7)},
\[\Delta_1 = 2^{(\varkappa-1)2^{\varkappa-2}-1},\]
and if we substitute this value, we can write the formulas above in this case as follows:
\Weq{e-2-195-18}{18}{\begin{aligned}
k & = \frac{\sqrt{2}\,2^{2^{\varkappa-3}(\varkappa-3)}\,2^\varkappa}{\pi^\nu} \prod X_2 \\
h_1 & = \frac{\sqrt{2}\,2^{2^{\varkappa-3}(\varkappa-3)}}{E} \prod X_1.
\end{aligned}}

\NextFolio{2}{717}\WSec{2}{196}{Class number in the field of the eighth roots of unity.}{Class number in the field of the eighth roots of unity.}
To illustrate the results so far, and also to give us a starting point for the complete induction we will use later, we will first treat the case $m = 8$, $\mu = 4$, $\nu = 2$.

Here we have only three characters besides the principal character: if
\[n \equiv (-1)^\alpha 5^\beta \pmod{8},\]
they are
\[\begin{aligned}
\chi_1(n) & = (-1)^\beta \\
\chi_2(n) & = (-1)^\alpha \\
\chi_3(n) & = (-1)^{\alpha+\beta}.
\end{aligned}\]

For $n = -1$ we have $\alpha = 1$, $\beta = 0$, and consequently $\chi_1$ belongs to the first kind, $\chi_2$, $\chi_3$ to the second [\Go{\Here-e-2-195-5}{\S~195, (5)}]. For the four numbers $n = 1, 3, 5, 7$, the values of these characters are as follows:
\[\begin{aligned}
\chi_1: & \quad +1, \; -1, \; -1, \; +1 \\
\chi_2: & \quad +1, \; -1, \; +1, \; -1 \\
\chi_3: & \quad +1, \; +1, \; -1, \; -1.
\end{aligned}\]

From these we get the three functions $f_1, f_2, f_3$ [\Go{\Here-e-2-194-2}{\S~194, (2)}]:
\[\begin{aligned}
f_1(x) & = x - x^3 - x^5 + x^7 = x(1-x^2)(1-x^4) \\
f_2(x) & = x - x^3 + x^5 - x^7 = x(1-x^2)(1+x^4) \\
f_3(x) & = x + x^3 - x^5 - x^7 = x(1+x^2)(1-x^4).
\end{aligned}\]

For $r$ we can take
\[r = \frac{1+i}{\sqrt{2}}, \quad r^2 = i, \quad r^3 = -\frac{1-i}{\sqrt{2}}, \quad r^4 = -1,\]
which gives
\[\begin{aligned}
f_1(r) & = 2\sqrt{2}, & f_2(r) & = 0, & f_3(r) & = 2\sqrt{2}\,i, \\
f_1(r^2) & = 0, & f_2(r^2) & = 4i, & f_3(r^2) & = 0, \\
f_1(r^3) & = -2\sqrt{2}, & f_2(r^3) & = 0, & f_3(r^3) & = 2\sqrt{2}\,i.
\end{aligned}\]

For $x = r^4$ all three functions $f(x)$ vanish, and for $x = r^5, r^6, r^7$, $f_1(x)$ takes the same values as for $x = r^3, r^2, r$, while $f_2(x)$ and $f_3(x)$ take the opposite values.

\NFolio{2}{718}Thus \Go{\Here-e-2-194-12}{\S~194, (12)}, together with the trigonometric formula
\[\sin\frac{3\pi}{8} = \cos\frac{\pi}{8},\]
gives
\[X_1 = -\frac{1}{\sqrt{2}} \log \tg\frac{\pi}{8}, \quad X_2 = \frac{\pi}{4}, \quad X_3 = \frac{\pi}{2\sqrt{2}}.
\Sic{2x401}\]

Now
\[\tau = \frac{r-1}{r^2(r+1)} = \tg\frac{\pi}{8} = \sqrt{2} - 1\]
is a unit of the field $H_8$, which here is nothing but the quadratic field arising from $\sqrt{2}$. So we get the units in it from the solutions of the Pell equation
\[u^2 - 2v^2 = \pm 1\]
in the form $u + v\sqrt{2}$.

But the least positive solution of this Pell equation is $u = 1$, $v = 1$, and so, by Vol. I, \Go{\Here-s-1-128}{\S~128}, all the units in $H_8$ have the form $\pm(1+\sqrt{2})^a$, where $a$ is a positive or negative integer exponent. We get $\tau$ from this with $a = -1$, so all the units are also included in the form
\[\pm \tau^a.\]
Thus $\tau$ is a \emph{fundamental unit}, and the determinant $E$ in the formulas of the preceding section [\Go{\Here-e-2-195-12}{\S~195, (12)}] becomes here (since $\tau$ is a proper fraction)
\[E = -\log \tau.\]

Thus from \Go{\Here-e-2-195-15}{\S~195, (15)}, \Go{\Here-e-2-195-18}{(18)} we get
\[h_1 = 1, \quad k = 1, \quad h = 1.\]

The field $\Omega_8$ is therefore a \emph{one-class field}, that is, one in which integers can be decomposed into prime factors according to the same laws as in the field of rational numbers.

We have also found that all the units in the field $H_8$ can be written in the form $\pm \tau^a$. But the conjugate values of the unit $\tau$ are
\[\tau_1 = \tg\frac{\pi}{8}, \quad \tau_3 = -\tg\frac{3\pi}{8} = -\tau_1^{-1},\]
and so have different signs. From this we infer in this case the following theorem:

\NFolio{2}{719}\emph{A unit in $H_8$ that has the same sign as its conjugates is, apart from its sign, the square of a unit}.

\WSec{2}{197}{Recurrent calculation of the class number in the field $\Omega_m$ when $m$ is a power of 2.}{Recurrent calculation of the class number in the field Ωm when m is a power of 2.}
To determine the class number in the field $\Omega_m$ in general, on the assumption that $m$ is any power of 2 greater than 8, we use a recurrent procedure. Let us then put
\Weq{}{1}{m = 2^\varkappa, \quad \mu = 2^{\varkappa-1}, \quad
\nu = 2^{\varkappa-2}, \quad \nu' = 2^{\varkappa-3}.}

Alongside the field $\Omega_m$ we consider the field $\Omega_\mu$, which is a divisor of $\Omega_m$ and which we will also denote here by $\Omega_m'$. Let $h'$ be the class number in the field $\Omega_m'$, that is, the number we get from $h$ by replacing $\varkappa$ with $\varkappa - 1$, and let us put
\Weq{}{2}{h = h' H.}

If we take $h'$ as already known, all that remains is to calculate $H$, which, as we will see, is an integer. Decomposing $h$ and $h'$ as in \Go{\Here-s-2-195}{\S~195}, we put
\Weq{}{3}{h = k\,h_1, \qquad h' = k'\,h_1',}
\Weq{e-2-197-4}{4}{\Tight k = k'A, \qquad h_1 = h_1'B, \qquad H = AB,}
where $k'$ comes from $k$ and $h_1'$ from $h_1$ by replacing $\varkappa$ with $\varkappa - 1$. From now on, in general, we will use primes on the letters to indicate that $\varkappa - 1$ is to be used in place of $\varkappa$.

By \Go{\Here-e-2-176-7}{\S~176, (7)}, we then have
\[\begin{aligned}
\Delta_1 &= 2^{(\varkappa-1)2^{\varkappa-2}-1}, \\
\Delta_1' &= 2^{(\varkappa-2)2^{\varkappa-3}-1},
\end{aligned}\]
and consequently
\Weq{}{5}{\Delta_1 = 2^{\varkappa\,2^{\varkappa-3}} \Delta_1'.}

Let $E$ have the meaning given in \Go{\Here-e-2-195-12}{\S~195, (12)}, and let $E'$ come from $E$ by replacing $\varkappa$ with $\varkappa - 1$. We put in addition
\Weq{e-2-197-6}{6}{E = E'D,}
\NFolio{2}{720}which defines $D$ as a nonzero positive number. As for the sums
\[X = \sum\, \frac{\chi(n)}{n},\]
recall that $\chi(n)$ is defined [by \Go{\Here-e-2-193-8}{\S~193, (8)}] by
\Weq{e-2-197-7}{7}{n \equiv (-1)^\alpha 5^\beta \pmod{m}, \qquad
\chi(n) = (\pm 1)^\alpha \Theta^\beta,}
where $\Theta$ denotes a $\nu^{\text{th}}$ root of unity.

Now the $\nu^{\text{th}}$ roots of unity include the $\nu'^{\text{th}}$ roots of unity, and the characters $\chi$ include the characters for the field $\Omega_m'$. Accordingly we distinguish \emph{primitive} and \emph{imprimitive} characters of the field $\Omega_m$, calling \emph{the characters $\chi$ peculiar to the field $\Omega_m$}, that is, those in which $\Theta$ is a \emph{primitive} $\nu^{\text{th}}$ root of unity, primitive.

The sums $X$ include all the sums belonging to the field $\Omega_m'$:
\[X' = \sum\, \frac{\chi'(n)}{n}.\]

Now if in \Go{\Here-e-2-197-4}{(4)} we substitute for $k, k'$ and $h_1, h_1'$ the expressions formed in \Go{\Here-e-2-195-16}{\S~195, (16)}, \Go{\Here-e-2-195-17}{(17)}, and then cancel the sums $X'$, we get
\Weq{e-2-197-8}{8}{\begin{aligned}
\pi^{\nu'} A &= 2 \cdot 2^{2^{\varkappa-4}(\varkappa-2)} \prod X_2 \\
D B &= 2^{2^{\varkappa-4}(\varkappa-2)} \prod X_1,
\end{aligned}}
\emph{where, however, the products $\prod$ now extend only over the sums $X_1, X_2$ formed with the primitive characters $\chi_1, \chi_2$}.

The expressions for the sums $X$ given in \Go{\Here-e-2-194-12}{\S~194, (12)},
\Weq{e-2-197-9}{9}{\begin{aligned}
X_1 &= -\frac{1}{2m} \sum\limits_{1,\,m-1}^{s} f_1(r^s)
\log\left(\sin \frac{s\pi}{m}\right)^2 \\
X_2 &= \frac{i\pi}{m^2} \sum\limits_{1,\,m-1}^{s} s\, f_2(r^s),
\end{aligned}\Sic{2x402}}
simplify considerably under the assumption that $m$ is a power of 2 and that $\chi_1, \chi_2$ are primitive characters.

\NFolio{2}{721}The number $1 + \mu$ has indices $\alpha = 0$, $\beta = \nu'$, so by \Go{\Here-e-2-197-7}{(7)},
\[\chi(1+\mu) = \Theta^{\nu'} = -1\]
if $\chi$ is a primitive character.

Further, for an odd $n$ we have
\[n(1+\mu) \equiv n + \mu \pmod{m},\]
and consequently
\[\chi(n+\mu) = -\chi(n).\]

Now if we consider the function
\Weq{e-2-197-10}{10}{f(r^s) = \sum\limits^{n} \chi(n)\, r^{sn},}
where $n$ runs through the odd numbers of a complete system of residues modulo $m$, then, since we can replace $n$ by $n+\mu$ under the summation sign in \Go{\Here-e-2-197-10}{(10)}, we get
\[f(r^s) = -r^{\mu s} \sum \chi(n)\, r^{sn},\]
and since $r^\mu = -1$,
\[f(r^s) = -(-1)^s f(r^s).\]

Thus
\Weq{}{11}{f(r^s) = 0, \quad \text{if $s$ is even},}
so in formulas \Go{\Here-e-2-197-9}{(9)} \emph{we can restrict the summation index $s$ to the odd numbers less than $m$}.

But by \Go{\Here-e-2-197-10}{(10)} we have
\[f(r^s) = \chi(s)^{-1} \sum\limits^{n} \chi(ns)\, r^{sn},\]
and if we replace $sn$ by $n$, which is allowed when $s$ is odd,
\Weq{e-2-197-12}{12}{f(r^s) = \chi(s)^{-1} f(r), \quad \text{if $s$ is odd}.}

If $\alpha, \beta$ are the indices of $n$, the function $f(r)$ has the expression
\Weq{e-2-197-13}{13}{f(r) = \sum\limits^{n} (\pm 1)^\alpha \Theta^\beta r^n,}
and so is the same as the cyclotomic resolvent
\[(\pm 1, \Theta, r)\]
considered in \Go{\Here-s-2-17}{\S~17} of this volume, for which the relation
\Weq{e-2-197-14}{14}{(\pm 1, \Theta, r)(\pm 1, \Theta^{-1}, r) = \pm m.}
was established in \Go{\Here-e-2-17-17}{\S~17, (17)}.

Here the upper signs apply throughout to the sums $X_1$ and the lower to the sums $X_2$ [\Go{\Here-e-2-195-7}{\S~195, (7)}].

We now divide the sequence of numbers $s$ occurring in \Go{\Here-e-2-197-9}{(9)} into four parts. Let $t$ be a symbol that runs through
\NFolio{2}{722}the sequence of positive odd numbers from 1 to $\nu - 1$; then the odd values of $s$ run through the four sequences
\[t, \quad t+\mu, \quad m-t, \quad m-t-\mu,\]
and we have
\[\begin{aligned}
\chi(t+\mu) &= -\chi(t), \\
\chi_1(m-t) &= \chi_1(t), \qquad \chi_1(m-\mu-t) = -\chi_1(t), \\
\chi_2(m-t) &= -\chi_2(t), \qquad \chi_2(m-\mu-t) = \chi_2(t).
\end{aligned}\]

By \Go{\Here-e-2-197-12}{(12)} this gives
\[\begin{aligned}
f(r^{t+\mu}) &= -f(r^t), \\
f_1(r^{m-t}) &= f_1(r^t), \qquad f_1(r^{m-\mu-t}) = -f_1(r^t), \\
f_2(r^{m-t}) &= -f_2(r^t), \qquad f_2(r^{m-\mu-t}) = f_2(r^t).
\end{aligned}\]

Accordingly, if we divide each of the sums \Go{\Here-e-2-197-9}{(9)} into four parts and also use the trigonometric equation
\[\sin \frac{(t+\mu)\pi}{m} = \cos \frac{t\pi}{m},\]
we get
\[\begin{aligned}
X_1 &= \frac{-1}{m} \sum\limits^{t} f_1(r^t)
\log\left(\tg \frac{t\pi}{m}\right)^2, \\
X_2 &= -\frac{i\pi}{m} \sum\limits^{t} f_2(r^t).
\end{aligned}
\Sic{2x403}\]

In this sum
\[\frac{t\pi}{m} < \frac{\pi}{4}, \qquad
\tg \frac{t\pi}{m} > 0,\]
and so, using \Go{\Here-e-2-197-12}{(12)}, \Go{\Here-e-2-197-13}{(13)}, if we put $\Theta^{-1}$ in place of $\Theta$, which turns $\chi(t)^{-1}$ into $\chi(t)$, we get
\Weq{e-2-197-15}{15}{X_1 = -\frac{2}{m} (+1, \Theta^{-1}, r) \sum\limits^{t} \chi_1(t)
\log\left(\tg \frac{t\pi}{m}\right),}
\Weq{e-2-197-16}{16}{\Tight X_2 = -\frac{i\pi}{m} (-1, \Theta^{-1}, r) \sum\limits^{t} \chi_2(t),
\qquad 1 \leqq t \leqq \nu - 1.\Sic{2x404}}

\WSec{2}{198}{The class number factor $A$.}{The class number factor A.}
To calculate $A$ first, we must substitute the expression \Go{\Here-e-2-197-16}{(16)} for $X_2$ in the first formula in \Go{\Here-e-2-197-8}{(8) of the preceding section}. We can also write that formula as
\Weq{}{1}{\pi^{\nu'} A = 2\, m^{\frac{1}{4}\nu} 2^{-\nu'} \prod X_2.}

\NFolio{2}{723}If we denote the indices of $t$ by $\alpha$, $\beta$, then $\chi_2(t) = (-1)^\alpha\Theta^\beta;$
\Weq{e-2-198-2}{2}{\sum\limits^{t}\,\chi_2(t) = \sum\,(-1)^\alpha\Theta^\beta = \varphi(\Theta)}
is an \emph{integer of the field} $\Omega_\nu$, and we have
\[X_2 = -\frac{i\pi}{m}\,(-1,\Theta^{-1},r)\,\varphi(\Theta).
\Sic{2x406}\]

We must now take for $\Theta$ all the roots of the equation
\Weq{e-2-198-3}{3}{\Theta^{\nu'} + 1 = 0,}
and using \Go{\Here-e-2-197-14}{\S~197, (14)} we get for $A$ the expression
\Weq{e-2-198-4}{4}{A = 2^{1-\nu'}\prod\limits^{\Theta}\,\varphi(\Theta).}

The sum that defines the number $\varphi(\Theta)$ in \Go{\Here-e-2-198-2}{(2)} contains $\nu'$ terms of the form $(-1)^\alpha\Theta^\beta$, where $\alpha$, $\beta$ are to be determined so that
\Weq{e-2-198-5}{5}{(-1)^\alpha\,5^\beta \equiv t \pmod{m}}
and $t$ lies between 0 and $\nu$. Now it is clear to begin with that no two of the exponents $\beta$ that occur can be congruent modulo $\nu'$. For if $\beta \equiv \beta' \pmod{\nu'}$, then $5^\beta \equiv 5^{\beta'} \pmod{\mu}$, and from
\[(-1)^\alpha\,5^\beta \equiv t, \quad (-1)^{\alpha'}\,5^{\beta'} \equiv t' \pmod{m}\]
it follows that
\[(-1)^\alpha\,t - (-1)^{\alpha'}\,t' \equiv 0 \pmod{\mu}.\]

But since the absolute values of $t$ and $t'$ are less than $\nu = \tfrac{1}{2}\mu$, this is possible only if $t = t'$, $\alpha = \alpha'$. Thus $\beta$ runs through a complete system of residues modulo $\nu'$ in \Go{\Here-e-2-198-2}{(2)}.

But since $\beta$ is taken modulo $\nu$, some of the $\beta$ determined by \Go{\Here-e-2-198-5}{(5)} will turn out to be smaller than $\nu'$ and some larger. So if we let $\beta_1$ run through the numbers $0, 1, \dots, \nu' - 1$, we get two kinds of terms in \Go{\Here-e-2-198-2}{(2)}:
\Weq{e-2-198-6}{6}{\begin{aligned}
1.\ &(-1)^\alpha\Theta^\beta = (-1)^\alpha\Theta^{\beta_1}, & \beta = \beta_1 < \nu', \\
2.\ &(-1)^\alpha\Theta^\beta = -(-1)^\alpha\Theta^{\beta_1}, & \beta = \beta_1 + \nu' \geqq \nu'.
\end{aligned}\Sic{2x405}}

Now by \Go{\Here-e-2-198-5}{(5)} the least absolute residue of $(-1)^\alpha\,5^\beta$ modulo $m$ is positive. So if we choose a number $c_\beta = \pm 1$ so that the least absolute residue of $c_\beta\,5^\beta$ is positive, in case \Go{\Here-e-2-198-6}{(6)}, 1, we have
\[c_{\beta_1} = (-1)^\alpha.\]

\NFolio{2}{724}Furthermore, $5^{\nu'} \equiv 1 \pmod{\mu}$, and since $5^{\nu'}$ is not also congruent to 1 modulo $m$, it follows that
\Weq{e-2-198-7}{7}{5^{\nu'} \equiv 1 + \mu \pmod{m}.}

Thus in case \Go{\Here-e-2-198-6}{(6)}, 2,
\[(-1)^\alpha\,5^\beta = (-1)^\alpha\,5^{\beta_1}\,5^{\nu'} \equiv (-1)^\alpha\,5^{\beta_1} + \mu \pmod{m},\]
and consequently the least absolute residue of $(-1)^\alpha\,5^{\beta_1}$ modulo $m$ is negative here. So in case \Go{\Here-e-2-198-6}{(6)}, 2, we must put
\[c_{\beta_1} = -(-1)^\alpha.\]

From \Go{\Here-e-2-198-2}{(2)} it follows (writing $\beta$ again for $\beta_1$) that
\Weq{}{8}{\varphi(\Theta) = \sum\limits_{0,\,\nu'-1}^{\beta} c_\beta\,\Theta^\beta = c_0 + c_1\Theta + c_2\Theta^2 + \cdots + c_{\nu'-1}\Theta^{\nu'-1},}
with
\Weq{}{9}{c_\beta = +1 \ \text{or} \ = -1,}
according as the least absolute residue of $5^\beta$ is positive or negative. Thus $\varphi(\Theta)$ is an \emph{integer of the field} $\Omega_\nu$.

We still have to see how this number behaves with respect to the number 2, or rather to the prime factor $(1 - \Theta)$ of 2 contained in $\Omega_\nu$. If for this purpose we form
\Weq{e-2-198-10}{10}{(1 - \Theta)\,\varphi(\Theta) = 2\,\psi(\Theta),}
we get
\Weq{}{11}{\psi(\Theta) = \frac{c_0 + c_{\nu'-1}}{2} + \frac{c_1 - c_0}{2}\,\Theta + \frac{c_2 - c_1}{2}\,\Theta^2 + \cdots + \frac{c_{\nu'-1} - c_{\nu'-2}}{2}\,\Theta^{\nu'-1}.}

The coefficients in this expression are all $= 0$ or $=\pm1$\Sic{2x407}, so $\psi(\Theta)$ too is an integer of the field $\Omega_\nu$. But if we set $\Theta \equiv 1$, we get for this number
\Weq{e-2-198-12}{12}{\psi(\Theta) \equiv c_{\nu'-1} \equiv \pm 1\ [\mathrm{mod}\ (1-\Theta)],}
and consequently $\psi(\Theta)$ is relatively prime to 2.

The product in \Go{\Here-e-2-198-4}{(4)} is nothing but the norm of the number $\varphi(\Theta)$ in the field $\Omega_\nu$. If we denote this norm by $N$, then by \Go{\Here-s-2-169}{\S~169} we have
\[N(1-\Theta) = 2,\]
\NFolio{2}{725}and consequently by \Go{\Here-e-2-198-10}{(10)},
\[N\varphi(\Theta) = 2^{\nu'-1}\,N\psi(\Theta).\]

It follows that
\Weq{}{13}{A = N\psi(\Theta),}
and by \Go{\Here-e-2-198-12}{(12)} this shows that $A$ is an \emph{odd integer}.

If we denote the number $A$ belonging to $m = 2^\varkappa$ by $A_\varkappa$, then from \Go{\Here-e-2-197-4}{\S~197, (4)}, complete induction gives the expression for the first factor of the class number:
\Weq{}{14}{k = A_4\,A_5\,\dots\,A_\varkappa,}
and from it the theorem:

1. \emph{The first factor of the class number is an odd integer}.

By formula \Go{\Here-e-2-198-10}{(10)}, the number $A_\varkappa$ is not hard to calculate for the first values of $\varkappa$.

For $m = 16$ we find $\nu' = 2$, $\beta = 0, 1$, $c_0 = c_1 = 1$, and consequently
\[\psi(\Theta) = 1, \quad A_4 = 1.\]

For $m = 32$ we have $\nu' = 4$, $\beta = 0, 1, 2, 3$. Hence
\[c_0 = 1, \quad c_1 = 1, \quad c_2 = -1, \quad c_3 = -1\]
and
\[\psi(\Theta) = -\Theta^2,\]
so here too $A_5 = 1$.

For $m = 64$, $\nu' = 8$, $\beta = 0, 1, 2, 3, 4, 5, 6, 7$, the least absolute residues of $5^\beta$ are
\[1,\ 5,\ 25,\ -3,\ -15,\ -11,\ 9,\ -19,\]
so the $c_\beta$ are
\[+1, +1, +1, -1, -1, -1, +1, -1,\]
and
\[\psi(\Theta) = -\Theta^3 + \Theta^6 - \Theta^7, \quad \psi(\Theta)\,\psi(-\Theta) = \Theta^6(\Theta^6 - 2i),\]
from which it follows readily that
\[A_6 = 17.\]

A slightly longer calculation also gives
\[A_7 = 21121.\]

\NextFolio{2}{726}\WSec{2}{199}{The class number factor $B$.}{The class number factor B.}
The class number factor $B$ must be calculated in quite a different way. Here, if $\Theta$ is again a primitive root of the equation in \Go{\Here-e-2-198-3}{\S~198, (3)} ($\Theta^{\nu'} + 1 = 0$), and
\Weq{e-2-199-1}{1}{t \equiv (-1)^\alpha\,5^\beta \pmod{m},}
we must put
\Weq{}{2}{\chi_1(t) = \Theta^\beta,}
and formula \Go{\Here-e-2-197-15}{\S~197, (15)} gives
\Weq{e-2-199-3}{3}{X_1 = -\frac{2}{m}\,(1, \Theta^{-1}, r)\,\sum\limits^{t}\,\Theta^\beta\,\log \tg \frac{t\pi}{m}.}

Now for every odd $t$, if we put [using \Go{\Here-e-2-199-1}{(1)}]
\[r = e^{\frac{2\pi i}{m}}, \quad r^\nu = i, \quad r^{\nu t} = (-1)^\alpha i,\]
we have
\Weq{}{4}{\tg \frac{t\pi}{m} = (-1)^\alpha\,r^{t\nu}\,\frac{1 - r^t}{1 + r^t},}
and this, as we have already seen in \Go{\Here-s-2-178}{\S~178}, is a unit of the real field $H_m$. We get the conjugate values of this unit in this field by setting $t \equiv 5^\beta \pmod{m}$ and letting $\beta$ run through a complete system of residues modulo $\nu$\Sic{2x408}. We therefore put
\Weq{e-2-199-5}{5}{\tau_\beta = \tg \frac{5^\beta\pi}{m}.}

By \Go{\Here-e-2-198-7}{\S~198, (7)}, $5^{\beta+\nu'} \equiv 5^\beta + \mu \pmod{m}$, and from this a familiar trigonometric formula gives
\Weq{e-2-199-6}{6}{\tau_{\beta+\nu'} = \frac{-1}{\tau_\beta}.}

If we now put
\Weq{}{7}{\lambda_\beta = \tfrac{1}{2}\,\log \tau_\beta^2,}
then by \Go{\Here-e-2-199-6}{(6)},
\Weq{}{8}{\lambda_{\beta+\nu'} = -\lambda_\beta,}
and accordingly
\Weq{e-2-199-9}{9}{\Theta^{\beta+\nu'}\,\lambda_{\beta+\nu'} = \Theta^\beta\,\lambda_\beta.}
Among the values of $\beta$ in the sum \Go{\Here-e-2-199-3}{(3)}, no two, as we saw \Go{\Here-s-2-198}{in the preceding section}, are congruent modulo $\nu'$. So if by
\NFolio{2}{727}formula \Go{\Here-e-2-199-9}{(9)} we reduce all the values of $\beta$ to the interval from $0$ to $\nu' - 1$, we get \emph{all the numbers} in this interval.

We can therefore write formula \Go{\Here-e-2-199-3}{(3)} as follows:
\Weq{}{10}{X_1 = -\frac{2}{m}\,(1,\,\Theta^{-1},\,r)\sum\limits_{0,\,\nu'-1}^{\beta}\Theta^\beta\lambda_\beta.}

We must substitute this in the expression given in \Go{\Here-e-2-197-8}{\S~197, (8)},
\[D B = 2^{2^{\varkappa-4}(\varkappa-2)}\prod X_1 = m^{\nu''}2^{-\nu'}\prod X_1,\]
and then, if we put
\Weq{}{11}{U_\Theta = \sum\limits_{0,\,\nu'-1}^{\beta}\Theta^\beta\lambda_\beta,}
we get, using \Go{\Here-e-2-197-14}{\S~197, (14)},
\Weq{e-2-199-12}{12}{D B = \prod\limits^{\Theta} U_\Theta.}

This product can now be written in the following way as a determinant containing only the conjugate logarithms of the units $\tau$.

Dropping the subscript $\Theta$ on $U$, we can set up the system of equations
\[\begin{array}{l}
U \;=\; \lambda_0 \;+\; \lambda_1\Theta \;+\; \lambda_2\Theta^2 \;+\; \cdots \;+\; \lambda_{\nu'-1}\Theta^{\nu'-1} \\[4pt]
\Theta U \;=\; -\lambda_{\nu'-1} \;+\; \lambda_0\Theta \;+\; \lambda_1\Theta^2 \;+\; \cdots \;+\; \lambda_{\nu'-2}\Theta^{\nu'-1} \\[4pt]
\text{\normalfont .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.} \\[4pt]
\Theta^{\nu'-1} U \;=\; -\lambda_1 \;-\; \lambda_2\Theta \;-\; \lambda_3\Theta^2 \;+\; \cdots \;+\; \lambda_0\Theta^{\nu'-1},
\end{array}\]
from which we get, by eliminating the powers of $\Theta$,
\Weq{e-2-199-13}{13}{\begin{vmatrix}
\lambda_0 - U, & \lambda_1, & \lambda_2, & \ldots, & \lambda_{\nu'-1} \\
-\lambda_{\nu'-1}, & \lambda_0 - U, & \lambda_1, & \ldots, & \lambda_{\nu'-2} \\
\multicolumn{5}{c}{\text{\normalfont .\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.\;.}} \\
-\lambda_1, & -\lambda_2, & -\lambda_3, & \ldots, & \lambda_0 - U
\end{vmatrix} = 0.}

This is an equation in $U$ of the $\nu'^{\text{th}}$ degree, whose roots are the quantities $U_\Theta$. If we arrange it in powers of $U$, then, since $\nu'$ is even, the highest power $U^{\nu'}$ of $U$ has coefficient $1$. Thus we find the product of the roots in \Go{\Here-e-2-199-12}{(12)} from determinant \Go{\Here-e-2-199-13}{(13)} by setting $U = 0$.

We will arrange the determinant just found a little differently, leaving the first row in place but writing
\NFolio{2}{728}the remaining rows in reverse order and with their signs changed. This requires $\frac{1}{2}\nu'$ changes of sign, so for the product \Go{\Here-e-2-199-12}{(12)} we get the determinant defined by the following equation, whose absolute value we denote by $T$:
\Weq{e-2-199-14}{14}{(-1)^{\frac{1}{2}\nu'}
\begin{vmatrix}
\lambda_0, & \lambda_1, & \ldots, & \lambda_{\nu'-2}, & \lambda_{\nu'-1}\\
\lambda_1, & \lambda_2, & \ldots, & \lambda_{\nu'-1}, & -\lambda_0\\
\lambda_2, & \lambda_3, & \ldots, & -\lambda_0, & -\lambda_1\\
\cdots & \cdots & \cdots & \cdots & \cdots\\
\lambda_{\nu'-1}, & -\lambda_0, & \ldots, & -\lambda_{\nu'-3}, & -\lambda_{\nu'-2}
\end{vmatrix} = \pm T,}
where the negative signs stand to the right of the diagonal running from bottom left to top right.

The determinant $T$ is arranged here so that each row comes from the preceding one by the substitution $(r, r^5)$\Sic{2x409}. Thus each column contains a system of conjugate logarithms.

By \Go{\Here-e-2-199-12}{(12)} we now have
\Weq{e-2-199-15}{15}{B = \frac{T}{D}.}

To see clearly what this result means, we need to look a little more closely at the number $D$ defined by \Go{\Here-e-2-195-12}{\S~195, (12)}, \Go{\Here-e-2-197-6}{\S~197, (6)}, and this requires us to go into the theory of units in the field $H_m$.

\WSec{2}{200}{Normal units in $H_m$.}{Normal units in Hm.}
We now introduce a simpler notation by putting
\Weq{}{1}{r^{5^\beta} = r_\beta,}
and let $\beta$ run through a complete system of residues modulo $\nu$. It follows from this that
\Weq{}{2}{r_{\beta+\nu'} = -r_\beta.}
The substitutions of the group of the field $\Omega_m$ are not all included in the form $(r, r_\beta)$, for the substitutions $(r, r_\beta^{-1})$ still have to be added; but $(r, r_\beta)$ does give us all the substitutions of the group of $H_m$.

We now denote by $\mathcal{E}(r)$ a unit of the field $H_m$. These units include the units of the field $H_\mu$ (as
\NFolio{2}{729}imprimitive numbers), which are characterized by the equation $\mathcal{E}(r) = \mathcal{E}(-r)$.

By a \emph{normal unit} of the field $H_m$ we will now mean a unit that is not $= \pm 1$ but satisfies the equation
\Weq{e-2-200-3}{3}{\mathcal{E}(r)\mathcal{E}(-r) = \pm 1.}

It is clear that a unit of the field $H_\mu$ cannot in any event satisfy this condition. But not every unit in $H_m$ that does not belong to the field $H_\mu$ will be a normal unit\footnote{In the paper mentioned above (Acta mathematica, vol.~8), the author called the normal units ``primitive units''. This name has been dropped here because it might lead to the mistaken idea that every unit of the field $H_m$ not also in the field $H_\mu$ is to be counted among them.}.

The units $\tau_\beta$ [\Go{\Here-e-2-199-5}{\S~199, (5)}], however, are normal units. For
\Weq{}{4}{\tau_\beta = \tg \frac{5^\beta\pi}{m} = \frac{1-r_\beta}{1+r_\beta}r_\beta^{\nu},}
and when we make the substitution $(r,-r) = (r_\beta, r_{\beta+\nu'})$ in this expression, $\tau_\beta$ becomes
\Weq{}{5}{\tau_{\beta+\nu'} = -\frac{1}{\tau_\beta},}
which agrees with relation \Go{\Here-e-2-200-3}{(3)}.

A system of $\nu'$ normal units
\[\mathcal{E}_0(r), \mathcal{E}_1(r), \ldots, \mathcal{E}_{\nu'-1}(r)\]
is to be called an \emph{independent system} if the determinant
\Weq{}{6}{\pm\sum\pm\log|\mathcal{E}_0(r_0)|\log|\mathcal{E}_1(r_1)|\ldots\log|\mathcal{E}_{\nu'-1}(r_{\nu'-1})|
= L(\mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1})}
has a nonzero value.

Here too we call the absolute value $L$ of this determinant the \emph{regulator} of the system $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$.

The units $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ form an independent system of normal units, for their regulator
\[L(\tau_0, \tau_1, \ldots, \tau_{\nu'-1})\]
is precisely the determinant $T$ defined \Go{\Here-s-2-199}{in the preceding section} [\Go{\Here-e-2-199-14}{\S~199, (14)}, \Go{\Here-e-2-199-15}{(15)}]. That this cannot be zero follows at once from the fact that it occurs as a factor in the expression for the
\NFolio{2}{730}class number. But the class number is nonzero, since there is certainly always at least one class, the principal class, and so $T$ cannot be zero either. We therefore have the theorem:

1. \emph{The numbers $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ are an independent system of normal units of the field $H_m$}.

If $\mathcal{E}(r)$ is a normal unit, then, putting
\Weq{}{7}{L_\beta = \log|\mathcal{E}(r_\beta)|,}
we have by \Go{\Here-e-2-200-3}{(3)}
\Weq{e-2-200-8}{8}{L_\beta = -L_{\beta+\nu'}.}

Now let $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ be any system of independent normal units. We put
\Weq{e-2-200-9}{9}{L_{i,k} = \log|\mathcal{E}_i(r_k)|, \quad L_{i,k+\nu'} = -L_{i,k},}
so that the regulator of the system of the $\mathcal{E}_i$ takes the form
\Weq{}{10}{\pm\sum\pm L_{0,0}L_{1,1}\cdots L_{\nu'-1,\nu'-1} = L(\mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1}),}
and is a nonzero number, which we denote by $T_0$.

If $\mathcal{E}(r)$ denotes any other normal unit, we can determine the unknowns $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ from the $\nu'$ linear equations we get by letting the index $\beta$ run from 0 to $\nu'-1$ in
\Weq{e-2-200-11}{11}{L_\beta = \xi_0 L_{0,\beta} + \xi_1 L_{1,\beta} + \cdots + \xi_{\nu'-1}L_{\nu'-1,\beta}.}
By \Go{\Here-e-2-200-8}{(8)} and \Go{\Here-e-2-200-9}{(9)} this equation is also true for the remaining values of $\beta$, so from it we can derive the formula, valid for all $r$,
\Weq{e-2-200-12}{12}{\mathcal{E}(r) = \pm\mathcal{E}_0(r)^{\xi_0}\mathcal{E}_1(r)^{\xi_1}\cdots\mathcal{E}_{\nu'-1}(r)^{\xi_{\nu'-1}}.}

On the other hand, if $m_0, m_1, \ldots, m_{\nu'-1}$ are any rational integers, all the numbers of the form
\[\pm\mathcal{E}_0(r)^{m_0}\mathcal{E}_1(r)^{m_1}\cdots\mathcal{E}_{\nu'-1}(r)^{m_{\nu'-1}}\]
are normal units of the field $H_m$. We can therefore apply to the system of equations \Go{\Here-e-2-200-11}{(11)}\Sic{2x410} the arguments we gave in detail in \Go{\Here-s-2-186}{\S~186}, from which it follows:

2. \emph{The exponents $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ determined from \Go{\Here-e-2-200-11}{(11)} or \Go{\Here-e-2-200-12}{(12)}\Sic{2x411} are rational numbers}.

\NFolio{2}{731}From this we can conclude, as in \Go{\Here-s-2-187}{\S~187}, that there are systems of $\nu'$ independent normal units whose regulator $T_0$ is \emph{as small as possible}, and such systems are called \emph{fundamental systems of normal units}.

If $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ is such a fundamental system, the exponents $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ in \Go{\Here-e-2-200-11}{(11)} and \Go{\Here-e-2-200-12}{(12)}\Sic{2x412} turn out to be \emph{rational integers}. This too can be proved as in \Go{\Here-s-2-187}{\S~187}.

On this assumption about the $\mathcal{E}_i$, if we set up equations \Go{\Here-e-2-200-11}{(11)} for any other system of independent units $\mathcal{E}_0^{(1)},\Br  \mathcal{E}_1^{(1)},\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}^{(1)}$, we get expressions of the form
\[L_{i,k}^{(1)} = \xi_{i,0} L_{0,k} + \xi_{i,1} L_{1,k} + \cdots + \xi_{i,\nu'-1} L_{\nu'-1,k}.\]

Thus if $T_1$ is the regulator of the system of the $\mathcal{E}_i^{(1)}$, the theorem on multiplication of determinants gives, with $C$ denoting the absolute value of the determinant of the integer exponents $\xi_{i,k}$ and thus a \emph{positive rational integer},
\Weq{e-2-200-13}{13}{T_1 = C\,T_0.}

It cannot be proved, and for higher values of $m$ is probably not true either, that $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ form a fundamental system\footnote{Here, as in all questions about units, it is very difficult to arrive at definite numerical results. According to the results contained in Reuschle's rich work, ``Tafeln complexer Primzahlen, welche aus Wurzeln der Einheit gebildet sind''\Sic{2x413} (Berlin 1875), the $\tau$ still form a fundamental system for $m=16$. For here the fundamental number of the field $H_m$ is $2^{11}$ and the degree of the field is 4, so by the note to \Go{\Here-s-2-156}{\S~156} every ideal class contains an ideal whose norm is less than 6. But according to Reuschle's tables, every natural prime under 100 can be decomposed in the field $H_m$ into prime factors that actually exist. It follows that certainly only principal ideals divide the numbers under 6, and so there is only the one class here, the principal class. Since, as we have seen, the first factor of the class number is also $=1$, the cyclotomic field $\Omega_{16}$ is a one-class field. The same laws of prime numbers hold in it as in the field of rational numbers. This is doubtful for the field $\Omega_{32}$ and certainly no longer true of the field $\Omega_{64}$, in which the class number is a multiple of 17.}.

For our purpose, though, it is important that, as far as a denominator of 2 in the exponents is concerned, these units behave
\NFolio{2}{732}to a certain extent like a fundamental system, as the following theorem puts more precisely:

2. \emph{If a normal unit of the field $H_m$ of the form}
\[\mathcal{E}(r) = \tau_0^{e_0}\tau_1^{e_1}\ldots\tau_{\nu'-1}^{e_{\nu'-1}},\]
\emph{in which the exponents $e_0, e_1, \ldots, e_{\nu'-1}$ are rational integers, has the same sign as all its conjugate values, then all the $e_0, e_1, \ldots, e_{\nu'-1}$ must be even, and $\mathcal{E}(r)$ is the square of a normal unit}.

We can again prove this by complete induction, but first we will put the expression for $\tau_\beta$ in a slightly different form.

We get the conjugate values of the unit $\mathcal{E}(r)$ in the form
\[\mathcal{E}(r_\beta) = \tau_\beta^{e_0}\tau_{\beta+1}^{e_1}\ldots\tau_{\beta+\nu'-1}^{e_{\nu'-1}},\]
so these expressions are to have the same sign for all values of $\beta$.

By \Go{\Here-e-2-199-5}{\S~199, (5)}, we have
\[\tau_\beta = \tg \frac{5^\beta\pi}{m} = \frac{1}{2}\frac{\sin\left(\dfrac{2\pi}{m}5^\beta\right)}{\left[\cos\left(\dfrac{5^\beta\pi}{m}\right)\right]^2}.\]

Here we put, for short,
\Weq{}{14}{\sigma_\beta = \sin\left(\frac{2\pi}{m}5^\beta\right),}
so that $\sigma_\beta$ always has the same sign as $\tau_\beta$.

From this we form the product
\Weq{e-2-200-15}{15}{S_\beta = \sigma_\beta^{e_0}\sigma_{\beta+1}^{e_1}\ldots\sigma_{\beta+\nu'-1}^{e_{\nu'-1}},}
and our assumption, then, is that $S_\beta$ has the same sign for all values of $\beta$.

We have to show that the integers $e_0, e_1, \ldots, e_{\nu'-1}$ must all be even.

The theorem is true for $m=8$, for in this case
\[\sigma_0 = \sin\frac{2\pi}{8}, \sigma_1 = \sin\frac{10\pi}{8} = -\sin\frac{6\pi}{8},\]
\NFolio{2}{733}so $\sigma_0$ is positive and $\sigma_1$ negative. Now here $S_\beta = \sigma_\beta^{e_0}$, and so $S_0$ and $S_1$ can have the same sign only if $e_0$ is even.

We now proceed by complete induction. For simplicity we put $\nu' = 2\nu''$, recall the notation
\Weq{}{16}{m = 2^{\varkappa}, \quad \mu = \tfrac{1}{2}m, \quad \nu = \tfrac{1}{2}\mu, \quad \nu' = \tfrac{1}{2}\nu, \quad \nu'' = \tfrac{1}{2}\nu',}
and assume that our theorem has been proved when $\mu$ takes the place of $m$.

We then have
\[\begin{gathered}
5^{\nu} \equiv 1 \pmod{m}, \quad 5^{\nu'} \equiv 1+\mu \pmod{m}, \quad 5^{\nu''} \equiv 1+\nu \pmod{\mu} \\
5^{\nu''} \equiv 1+\nu+\mu \pmod{m} \quad \text{for } m > 16,
\end{gathered}
\Sic{2x415}\]
and from this we get
\[\sigma_{\beta+\nu'} = -\sigma_\beta,\]
\[\Tight \sigma_{\beta+\nu''} = -\cos\left(\frac{2\pi}{m}5^\beta\right),\]
\Weq{e-2-200-17}{17}{\Tight \sigma_\beta \sigma_{\beta+\nu''} = -\tfrac{1}{2}\sin\left(\frac{2\pi}{\mu}5^\beta\right) = -\tfrac{1}{2}\sigma'_\beta,}
\Weq{e-2-200-18}{18}{\Tight \sigma'_{\beta+\nu''} = -\sigma'_\beta,}
where the $\sigma'_\beta$ come from the $\sigma_\beta$ by passing from $\varkappa$ to $\varkappa - 1$. Now we form the product $S_\beta S_{\beta+\nu''}$ using \Go{\Here-e-2-200-17}{(17)}, \Go{\Here-e-2-200-18}{(18)}, and if for brevity we also put
\[e' = e_0 + e_1 + \cdots + e_{\nu'-1}, \quad e'' = e_0 + e_1 + \cdots + e_{\nu''-1},\]
we get
\[S_\beta S_{\beta+\nu''} = (-1)^{e''}\left(\tfrac{1}{2}\right)^{e'}\sigma_\beta'^{\,e_0+e_{\nu''}}\sigma_{\beta+1}'^{\,e_1+e_{\nu''+1}}\cdots\sigma_{\beta+\nu''-1}'^{\,e_{\nu''-1}+e_{\nu'-1}}.\]

But this is a product of the same form as $S_\beta$, with $\mu$ in place of $m$, and it too has the same sign as all its conjugates. Thus by our assumption
\Weq{e-2-200-19}{19}{e_0\equiv e_{\nu''}, \; e_1 \equiv e_{\nu''+1}, \; \ldots, \; e_{\nu''-1} \equiv e_{\nu'-1} \pmod{2}.\Sic{2x414}}

So if we put
\[S'_\beta = \sigma_\beta'^{\,e_0}\sigma_{\beta+1}'^{\,e_1}\cdots\sigma_{\beta+\nu''-1}'^{\,e_{\nu''-1}},\]
\[\Tight R_\beta = \sigma_{\beta+\nu''}^{\frac{1}{2}(e_0-e_{\nu''})}\sigma_{\beta+\nu''+1}^{\frac{1}{2}(e_1-e_{\nu''+1})}\cdots\sigma_{\beta+\nu'-1}^{\frac{1}{2}(e_{\nu''-1}-e_{\nu'-1})},\]
it follows from \Go{\Here-e-2-200-15}{(15)} and \Go{\Here-e-2-200-17}{(17)} that
\[S_\beta R_\beta^2 = \left(-\tfrac{1}{2}\right)^{e''}S'_\beta,\]
\NFolio{2}{734}which shows that $S'_\beta$, like $S_\beta$, has the same sign as all its conjugate values. But $S'_\beta$ comes from $S_\beta$ by putting $\mu$ in place of $m$, and by our assumption we therefore have
\[e_0 \equiv 0,\ e_1 \equiv 0,\ \ldots,\ e_{\nu''-1} \equiv 0 \pmod{2},\]
and, with the help of \Go{\Here-e-2-200-19}{(19)},
\[e_{\nu''} \equiv 0,\ e_{\nu''+1} \equiv 0,\ \ldots,\ e_{\nu'-1} \equiv 0 \pmod{2}.\]
This proves Theorem 2.

If in formula \Go{\Here-e-2-200-12}{(12)} we now choose for $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ the system $\tau_0,\Br  \tau_1,\Br  \ldots,\Br  \tau_{\nu'-1}$ and put the exponents $\xi$ in the form
\[\xi_0 = \frac{e_0}{e},\ \xi_1 = \frac{e_1}{e},\ \cdots,\ \xi_{\nu'-1} = \frac{e_{\nu'-1}}{e},\]
where $e, e_0, e_1, \ldots, e_{\nu'-1}$ are rational integers with no common divisor, we get
\[\mathcal{E}(r)^e = \pm\, \tau_0^{e_0}\tau_1^{e_1} \cdots \tau_{\nu'-1}^{e_{\nu'-1}}.\]
It follows from our theorem that $e$ must be \emph{odd}: if it were even, $\mathcal{E}(r)^e$ would be the square of a real quantity, and consequently $\pm\, \mathcal{E}(r)^e$ would have the same sign as its conjugates. But then by our theorem all of $e_0, e_1, \ldots, e_{\nu'-1}$ would have to be divisible by 2, which again contradicts the assumption that the exponents $e, e_0, \ldots, e_{\nu'-1}$ have no common divisor. We therefore have the theorem:

3. \emph{If $\mathcal{E}(r)$ is any normal unit of the field $H_m$, then the odd number $e$ and the integers $e_0, e_1, \ldots, e_{\nu'-1}$ can be determined so that}
\Weq{e-2-200-20}{20}{\mathcal{E}(r_\beta)^e = \pm\, \tau_\beta^{e_0}\tau_{\beta+1}^{e_1} \cdots \tau_{\beta+\nu'-1}^{e_{\nu'-1}}}
\emph{holds.}

This result leads to some important consequences:

4. \emph{If $T$ is the regulator of the system of the $\tau_\beta$, and $T_0$ the regulator of a fundamental system of normal units in $H_m$, that is, the least value the regulator of any system of independent normal units can take, then}
\Weq{e-2-200-21}{21}{T = C\,T_0, \quad C \equiv 1 \pmod{2},}
\emph{where $C$ denotes an odd natural number}.

\NFolio{2}{735}That $T:T_0 = C$ is an integer follows, indeed, from formula \Go{\Here-e-2-200-13}{(13)}.

But if we apply Theorem 3 to all the elements of the fundamental system $\mathcal{E}_i(r)$, we get a system of integers $e_{i,k}$ and an odd number $e$, such that
\[\mathcal{E}_i(r)^e = \pm\, \tau_0^{e_{i,0}}\tau_1^{e_{i,1}} \cdots \tau_{\nu'-1}^{e_{i,\nu'-1}}.\]

If we take logarithms of this and then form the regulator $T_0$, we get
\[e^{\nu'} T_0 = \pm\, \sum \pm e_{0,0}\, e_{1,1} \cdots e_{\nu'-1,\nu'-1}\, T,\]
and consequently
\[e^{\nu'} = \pm\, C\, \sum \pm e_{0,0}\, e_{1,1} \cdots e_{\nu'-1,\nu'-1}.\]
Since the left side here is odd, $C$ cannot be even, which is what we had to prove.

If all the conjugate values of the normal unit $\mathcal{E}(r_\beta)$ have the same sign, the same holds for $\mathcal{E}(r_\beta)^e$, and consequently the exponents $e_0, e_1, \ldots, e_{\nu'-1}$ in formula \Go{\Here-e-2-200-20}{(20)} must be even by Theorem 2. If we then write formula \Go{\Here-e-2-200-20}{(20)} as
\[\mathcal{E}(r) = \pm\, \tau_0^{e_0}\tau_1^{e_1} \cdots \tau_{\nu'-1}^{e_{\nu'-1}}\, \mathcal{E}(r)^{1-e},\]
we get the following theorem:

5. \emph{A normal unit of the field $H_m$ that has the same sign as its conjugates is, apart from its sign, the square of a normal unit}.

\WSec{2}{201}{Fundamental system of units of the field $H_m$.}{Fundamental system of units of the field Hm.}
We still have to determine the denominator $D$ in the formula for $B$ [\Go{\Here-e-2-197-6}{\S~197, (6)}], defined by the equation
\[E = E'\, D,\]
where $E$ and $E'$ denote the regulators of the fields $H_m, H_\mu$.

So here we are no longer dealing with the normal units, but with the units of the field $H_m$ in general.

\NFolio{2}{736}Let us assume a fundamental system of units in the field $H_m$:
\Weq{e-2-201-1}{1}{\varepsilon_1(r_i),\ \varepsilon_2(r_i),\ \ldots,\ \varepsilon_{\nu-1}(r_i),}
and let the conjugate logarithms of this system be
\Weq{}{2}{l_{1,k},\ l_{2,k},\ \ldots,\ l_{\nu-1,k} \quad k=0,1,2,\ldots,\nu-1.}

Alongside this we consider a fundamental system in the field $H_\mu$,
\Weq{e-2-201-3}{3}{\varepsilon_1',\ \varepsilon_2',\ \ldots,\ \varepsilon_{\nu'-1}',}
with the conjugate logarithms
\Weq{}{4}{l_{1,k}',\ l_{2,k}',\ \ldots,\ l_{\nu'-1,k}' \quad k=0,1,2,\ldots,\nu'-1.}

In forming the regulators we omit one of the conjugate values, say $k=0$ (cf. \Go{\Here-s-2-186}{\S~186}), so we get
\Weq{}{5}{\begin{aligned} E &= \pm\, \sum \pm l_{1,1} l_{2,2} \ldots l_{\nu-1,\nu-1} \\ E' &= \pm\, \sum \pm l_{1,1}' l_{2,2}' \ldots l_{\nu'-1,\nu'-1}'. \end{aligned}}

Now we add to system \Go{\Here-e-2-201-3}{(3)} a fundamental system of normal units of the field $H_m$,
\Weq{e-2-201-6}{6}{\mathcal{E}_0,\ \mathcal{E}_1,\ \ldots,\ \mathcal{E}_{\nu'-1},}
and claim that the system
\Weq{e-2-201-7}{7}{\varepsilon_1',\ \varepsilon_2',\ \ldots,\ \varepsilon_{\nu'-1}',\ \mathcal{E}_0,\ \mathcal{E}_1,\ \ldots,\ \mathcal{E}_{\nu'-1}}
is a system of independent units of the field $H_m$ (though not a fundamental system).

If we denote the conjugate logarithms of system \Go{\Here-e-2-201-6}{(6)} by
\Weq{}{8}{L_{0,k},\ L_{1,k},\ \ldots,\ L_{\nu'-1,k} \quad k=0,1,\ldots,\nu'-1,}
then by the preceding section
\Weq{}{9}{\pm\, \sum \pm L_{0,0} L_{1,1} \ldots L_{\nu'-1,\nu'-1} = T_0}
is the regulator of this system, and from the definition of normal units [\Go{\Here-e-2-200-9}{\S~200, (9)}] we have
\Weq{e-2-201-10}{10}{L_{i,k+\nu'} = -L_{i,k},}
and, since the $\varepsilon_i'$ are numbers of the field $H_\mu$ and are left unchanged by the substitution $(r,-r)$,
\Weq{e-2-201-11}{11}{l_{i,k+\nu'}' = l_{i,k}'.}

\NFolio{2}{737}The regulator $R$ of system \Go{\Here-e-2-201-7}{(7)} is thus given by the determinant
\[\left|
\begin{array}{cccccccc}
l'_{1,1}, & l'_{2,1}, & \ldots, & l'_{\nu'-1,1}, & L_{0,1}, & L_{1,1}, & \ldots, & L_{\nu'-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots \\
l'_{1,\nu'-1}, & l'_{2,\nu'-1}, & \ldots, & l'_{\nu'-1,\nu'-1}, & L_{0,\nu'-1}, & L_{1,\nu'-1}, & \ldots, & L_{\nu'-1,\nu'-1} \\
l'_{1,0}, & l'_{2,0}, & \ldots, & l'_{\nu'-1,0}, & -L_{0,0}, & -L_{1,0}, & \ldots, & -L_{\nu'-1,0} \\
l'_{1,1}, & l'_{2,1}, & \ldots, & l'_{\nu'-1,1}, & -L_{0,1}, & -L_{1,1}, & \ldots, & -L_{\nu'-1,1} \\
\cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots & \cdots \\
l'_{1,\nu'-1}, & l'_{2,\nu'-1}, & \ldots, & l'_{\nu'-1,\nu'-1}, & -L_{0,\nu'-1}, & -L_{1,\nu'-1}, & \ldots, & -L_{\nu'-1,\nu'-1}
\end{array}
\right|.\]

This determinant has $\nu-1$ rows. We add the first to the $(\nu'+1)^{\text{th}}$, the second to the $(\nu'+2)^{\text{th}}$, and so on, the $(\nu'-1)^{\text{th}}$ to the last. The $L$ entries thus cancel in the last $(\nu'-1)$ rows and the $l$ entries gain a factor of 2 [by \Go{\Here-e-2-201-10}{(10)}, \Go{\Here-e-2-201-11}{(11)}], so by a theorem on determinants (Vol. I, \Go{\Here-s-1-23}{\S~23}, V) we have
\Weq{e-2-201-12}{12}{R = 2^{\nu'-1} E' T_0.}

Since it follows that $R$ does not vanish and that \Go{\Here-e-2-201-7}{(7)} therefore gives us a system of $\nu-1$ independent units of the field $H_m$, we can [by \Go{\Here-e-2-186-5}{\S~186, (5)}] determine the rational (integral or fractional) numbers $m_{i,k}$, $M_{i,k}$ from the equations
\Weq{e-2-201-13}{13}{\begin{aligned}
2\, l_{i,k} & = m_{1,i}\, l'_{1,k} + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1,k} \\
& \quad + M_{0,i}\, L_{0,k} + M_{1,i}\, L_{1,k} + \cdots + M_{\nu'-1,i}\, L_{\nu'-1,k}.
\end{aligned}}
But it is easy to see from relations \Go{\Here-e-2-201-10}{(10)}, \Go{\Here-e-2-201-11}{(11)} that the numbers $m_{i,k}$, $M_{i,k}$ here must be \emph{integers}. For
\[\begin{aligned}
l_{i,k} + l_{i,k+\nu'} & = \log \lvert \varepsilon_i(r_k)\, \varepsilon_i(-r_k) \rvert = \\
& \quad m_{1,i}\, l'_{1,k} + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1,k} \\
l_{i,k} - l_{i,k+\nu'} & = \log \lvert \varepsilon_i(r_k)\, \varepsilon_i(-r_k)^{-1} \rvert = \\
& \quad M_{0,i}\, L_{0,k} + M_{1,i}\, L_{1,k} + \cdots + M_{\nu'-1,i}\, L_{\nu'-1,k}.
\end{aligned}\]

But the units $\varepsilon_i(r)\, \varepsilon_i(-r)$ belong to the field $H_\mu$, and since the $\varepsilon'_i$ are by assumption a fundamental system of that field, the $m_{i,k}$ must be rational integers by \Go{\Here-s-2-187}{\S~187}.

The units $\varepsilon_i(r)\, \varepsilon_i(-r)^{-1}$ are normal units of the field $H_m$, and since the $\mathcal{E}_i$ were to form a fundamental system of normal units, the $M_{i,k}$ are integers by \Go{\Here-s-2-200}{\S~200}.

\NFolio{2}{738}For a clearer view, we write equations \Go{\Here-e-2-201-13}{(13)} here once more, without the index $k$ that distinguishes the conjugate values from one another:
\Weq{e-2-201-14}{14}{\begin{aligned}
2\, l_i & = m_{1,i}\, l'_1 + m_{2,i}\, l'_2 + \cdots + m_{\nu'-1,i}\, l'_{\nu'-1} \\
& \quad + M_{0,i}\, L_0 + M_{1,i}\, L_1 + M_{2,i}\, L_2 + \cdots + M_{\nu'-1,i}\, L_{\nu'-1}.
\end{aligned}}

Now if we form the regulator $E$ from \Go{\Here-e-2-201-13}{(13)} and denote by $M$ the absolute value of the determinant of the $\nu-1$ rows of numbers $m_{k,i}$, $M_{k,i}$,
\[M = \pm \sum \pm m_{1,1} \ldots m_{\nu'-1,\nu'-1}\, M_{0,0}\, M_{1,1} \ldots M_{\nu'-1,\nu'-1},\]
it follows that
\Weq{e-2-201-15}{15}{2^{\nu-1} E = M R,}
and hence, by \Go{\Here-e-2-201-12}{(12)},
\Weq{e-2-201-16}{16}{E = 2^{-\nu'} M E' T_0.}

We can now show further that $M$ is a power of 2 and is divisible by $2^{\nu'}$.

For since system \Go{\Here-e-2-201-1}{(1)} was assumed to be a fundamental system in $H_m$, there are \emph{rational integers} $n_{k,i}$, $N_{k,i}$ satisfying the equations
\Weq{}{17}{\begin{aligned}
l'_i & = n_{1,i}\, l_1 + n_{2,i}\, l_2 + \cdots + n_{\nu-1,i}\, l_{\nu-1}, \quad i = 1, 2, \ldots, \nu'-1 \\
L_i & = N_{1,i}\, l_1 + N_{2,i}\, l_2 + \cdots + N_{\nu-1,i}\, l_{\nu-1}, \quad i = 0, 1, 2, \ldots, \nu'-1.
\end{aligned}}

If we form the determinant $R$ from these and denote by $N$ the absolute value of the determinant of the $n_{k,i}$, $N_{k,i}$, it follows that
\[R = N E,\]
and hence by \Go{\Here-e-2-201-15}{(15)}
\[M N = 2^{\nu-1}.\]
It follows that each of the integers $M$, $N$ must be a power of 2.

To decide what power of 2 divides the determinant $M$, we first determine a system of rational integers $a_i$ with no common divisor that satisfies the linear equations
\Weq{e-2-201-18}{18}{\sum\limits_{1,\,\nu-1}^{i} a_i\, m_{k,i} = 0 \quad (k = 1, 2, \ldots, \nu'-1).}
If we then set
\[\sum\limits_{1,\,\nu-1}^{i} a_i\, M_{k,i} = \xi_k,\]
\NFolio{2}{739}we get from equations \Go{\Here-e-2-201-13}{(13)}
\[2 \sum\limits_{1,\,\nu-1}^{i} a_i\, l_{i,k} = \xi_0 L_{0,k} + \xi_1 L_{1,k} + \cdots + \xi_{\nu'-1} L_{\nu'-1,k}.\]

From this we get by \Go{\Here-e-2-201-10}{(10)}
\[\sum\limits^{i} a_i\, l_{i,k+\nu'} = -\sum a_i\, l_{i,k},\]
which means that
\[\delta = \varepsilon_1^{a_1}\, \varepsilon_2^{a_2} \ldots \varepsilon_{\nu-1}^{a_{\nu-1}}\]
is a normal unit of the field $H_m$. Since $\mathcal{E}_0,\Br  \mathcal{E}_1,\Br  \ldots,\Br  \mathcal{E}_{\nu'-1}$ is a fundamental system of normal units, it follows further that the numbers $\xi_0, \xi_1, \ldots, \xi_{\nu'-1}$ must be even. It follows that:

1. \emph{The system of equations \Go{\Here-e-2-201-18}{(18)} implies the congruences}
\Weq{}{19}{\begin{gathered}
\sum\limits_{1,\,\nu-1}^{i} a_i\, M_{k,i} \equiv 0 \pmod{2} \\
k = 0, 1, \ldots, \nu'-1.
\end{gathered}}

But the equations \Go{\Here-e-2-201-18}{(18)}, which number only $\nu'-1$, contain $\nu-1$ unknowns $a_i$. Hence there are several systems of solutions independent of one another, a fact we can make a little more precise as follows:

2. \emph{There are $\nu'$ integer solutions of system \Go{\Here-e-2-201-18}{(18)}:}
\Weq{e-2-201-20}{20}{\begin{aligned}
& a_{1,1}, a_{2,1}, \ldots, a_{\nu-1,1} \\
& a_{1,2}, a_{2,2}, \ldots, a_{\nu-1,2} \\
& \ldots\ldots\ldots\ldots \\
& a_{1,\nu'}, a_{2,\nu'}, \ldots, a_{\nu-1,\nu'},
\end{aligned}}
\emph{such that a determinant of $\nu'$ rows can be formed from matrix \Go{\Here-e-2-201-20}{(20)} whose value is an odd number}.

For to begin with there is a solution of \Go{\Here-e-2-201-18}{(18)},
\[a_{1,1}, a_{2,1}, a_{3,1}, \ldots, a_{\nu-1,1},\]
in which an odd number occurs. Let us assume, as we may since the arrangement of the indices does not matter here,
\NFolio{2}{740}that $a_{1,1}$ is this odd number. We then determine a second solution,
\[0, a_{2,2}, a_{3,2}, \ldots, a_{\nu-1,2},\]
in which an odd number again occurs, say $a_{2,2}$. Then we determine a third solution,
\[0, 0, a_{3,3}, \ldots, a_{\nu-1,3},\]
and continue setting entries to zero as long as the number of remaining unknowns still exceeds the number of equations.

So in the last system there will be $\nu'-1$ zeros, leaving $\nu'$ unknowns.

We can use these rows of numbers $a_{i,k}$\Sic{2x416} for system \Go{\Here-e-2-201-20}{(20)}, for in it the determinant
\Weq{e-2-201-21}{21}{\sum \pm a_{1,1}\, a_{2,2} \ldots a_{\nu',\nu'}}
reduces to the diagonal term $a_{1,1}\, a_{2,2} \ldots\Br  a_{\nu',\nu'}$, whose factors are all odd.

If the requirement of Theorem 2 is now met, we can complete matrix \Go{\Here-e-2-201-20}{(20)} by adding $\nu'-1$ rows to give a determinant of $\nu-1$ rows whose value is again an odd integer:
\Weq{}{22}{a = \sum \pm a_{1,1}\, a_{2,2} \ldots a_{\nu',\nu'}\, a_{\nu'+1,\nu'+1} \ldots a_{\nu-1,\nu-1}.}

Assuming determinant \Go{\Here-e-2-201-21}{(21)} to be odd, we need only set all the entries in the added rows equal to zero except those on the diagonal, $a_{\nu'+1,\nu'+1} \ldots\Br  a_{\nu-1,\nu-1}$, which can be taken equal to 1. Then $a$ has the same value as determinant \Go{\Here-e-2-201-21}{(21)}.

But now if we form the product $a M$ by the theorem on multiplication of determinants, we get a determinant in which the $\nu-1$ sums
\[\begin{aligned}
& \sum\limits_{1,\,\nu-1}^{i} a_{i,s}\, m_{k,i}, \qquad \sum\limits_{1,\,\nu-1}^{i} a_{i,s}\, M_{k,i} \\
& k = 1, 2, \ldots \nu'-1, \qquad k = 0, 1, 2 \ldots \nu'-1
\end{aligned}\]
form a row for each value $s = 1, 2, \ldots, \nu'$, and in which there are thus $\nu'$ rows whose entries are all divisible by 2.

\NFolio{2}{741}Hence $aM$, and therefore $M$ too, is divisible by $2^{\nu'}$, and if we put
\Weq{}{23}{M = 2^{\nu'+\sigma}, \quad N = 2^{\nu'-\sigma-1},}
then $\sigma$ is a nonnegative rational integer.

Substituting this in \Go{\Here-e-2-201-16}{(16)}, we get
\[E = 2^\sigma E' T_0.\]

Now in \Go{\Here-e-2-197-6}{\S~197, (6)} we put
\[E = E' D,\]
so it follows that
\[D = 2^\sigma T_0.\]

Hence for the class number factor $B$ we get, by \Go{\Here-e-2-199-15}{\S~199, (15)} and \Go{\Here-e-2-200-21}{\S~200, (21)},
\Weq{}{24}{B = 2^{-\sigma} \frac{T}{T_0} = 2^{-\sigma} C,}
where $C$ is an odd integer.

And so by \Go{\Here-e-2-197-4}{\S~197, (4)}, for the second factor of the class number, $h_1$, which, as we have seen, is an \emph{integer}, we have
\Weq{}{25}{h_1 = 2^{-\sigma} h_1' C.}

Now assume it proved that $h_1'$ is odd. Then, since $C$ too is odd, it follows that $\sigma = 0$ and that $h_1$ is odd. Both statements are thus proved by complete induction.

This simplifies the results we derived as follows:

3. \emph{We have}
\Weq{}{26}{M = 2^{\nu'}, \quad D = T_0, \quad B = \frac{T}{T_0};}
\emph{the class number factor $B$ is the ratio of the regulator $T$ of the units $\tau$ to the regulator $T_0$ of a fundamental system of normal units, and is an odd integer}.

If we denote the number $B$ belonging to $m = 2^\varkappa$ by $B_\varkappa$, then by complete induction the class number $h_1$ is
\Weq{}{27}{h_1 = B_4 B_5 \ldots B_\varkappa,}
and is therefore also odd. This, together with \Go{\Here-s-2-198}{\S~198}, 1, proves the main theorem:

A. \emph{The class number in the field $\Omega_m$ is odd when $m$ is a power of 2}.

\NextFolio{2}{742}\WSec{2}{202}{Positive units.}{Positive units.}
The results just found show that the system of independent units in \Go{\Here-e-2-201-7}{\S~201, (7)},
\[\varepsilon'_1, \varepsilon'_2, \ldots, \varepsilon'_{\nu'-1}, \; \mathcal{E}_0, \mathcal{E}_1, \ldots, \mathcal{E}_{\nu'-1},\]
is \emph{not a fundamental system} in the field $H_m$. Otherwise the numbers $m_{k,i} M_{k,i}$ in the formulas of \Go{\Here-e-2-201-13}{\S~201, (13)} would all have to be divisible by 2, and the determinant $M$, whose value we found to be $= 2^{\nu'}$, would be divisible by $2^{\nu-1}$.

Now instead of the system of equations \Go{\Here-e-2-201-18}{(18), \S~201}, we consider the following congruences:
\Weq{e-2-202-1}{1}{\begin{aligned}
\sum\limits_{1,\,\nu-1}^{i} b_i m_{1,i} &\equiv 1 \\
\sum\limits_{1,\,\nu-1}^{i} b_i m_{2,i} &\equiv 0 \pmod{2}, \\
& \cdots\cdots\cdots\cdots \\
\sum\limits_{1,\,\nu-1}^{i} b_i m_{\nu'-1,i} &\equiv 0,
\end{aligned}}
and prove that they can be satisfied by integer values of the $b_i$.

If this were not possible, from the $\nu'-2$ congruences
\[\sum\limits_{1,\,\nu-1}^{i} b_i m_{k,i} \equiv 0 \pmod{2} \quad k = 2, 3, \ldots, \nu'-1\]
the remaining one,
\[\sum\limits_{1,\,\nu-1}^{i} b_i m_{1,i} \equiv 0 \pmod{2},\]
would have to follow as a \emph{consequence}, and then, as in the preceding section, it would follow further that
\[\sum\limits_{1,\,\nu-1}^{i} b_i M_{k,i} \equiv 0 \pmod{2} \quad k = 0, 1, \ldots, \nu'-1.\]

\NFolio{2}{743}We could then replace matrix \Go{\Here-e-2-201-20}{(20), \S~201}, by a matrix of the $b_{k,i}$ with $\nu'+1$ rows and conclude, by the same route as in the preceding section, that $M$ would have to be divisible by $2^{\nu'+1}$, which it is not.

But if we apply the system of multipliers $b_i$ satisfying conditions \Go{\Here-e-2-202-1}{(1)} to equations \Go{\Here-e-2-201-14}{(14) of the preceding section}, multiplying by $b_i$ and then summing, we get, on dropping multiples of 2 and using the congruence sign for this here too (where irrational numbers, namely logarithms, occur),
\Weq{e-2-202-2}{2}{\begin{aligned}
l'_1 \equiv{} & L_0 \sum M_{0,i} b_i + L_1 \sum M_{1,i} b_i + \cdots \\
& + L_{\nu'-1} \sum M_{\nu'-1,i} b_i \pmod{2}.
\end{aligned}}

To turn the congruence into an equation, we have to add a sum of quantities
\[l_1, l_2, \ldots, l_{\nu-1}, \quad l'_1, l'_2, \ldots, l'_{\nu'-1}\]
with \emph{even integers as coefficients}.

The same argument applies to $l'_2, l'_3, \ldots, l'_{\nu'-1}$, so if we pass back from logarithms to numbers, we can put formula \Go{\Here-e-2-202-2}{(2)} into words as follows:

1. \emph{Every unit of the field $H_\mu$ can be written as the product of a normal unit of the field $H_m$ and the square of a unit in $H_m$}.

If we apply Theorem 5, \Go{\Here-s-2-200}{\S~200}\Sic{2x417}, to this, we find that every unit $\mathcal{E}(r)$ of the field $H_\mu$ that has the same sign as all its conjugates must be, apart from its sign, the square of a unit in $H_m$. But if
\[\pm\, \mathcal{E}(r) = \Delta(r)^2,\]
where $\mathcal{E}(r)$ is a unit in $H_\mu$ and $\Delta(r)$ a unit in $H_m$, then $\Delta(r)$ must also belong to $H_\mu$.

For if we put
\[\Delta(r) = \Delta_1(r^2) + r \Delta_2(r^2),\]
then its square can belong to $H_\mu$, and so be left unchanged by changing the sign of $r$, only if either $\Delta_1$ or $\Delta_2 = 0$. But we cannot have $\Delta(r) = r \Delta_2(r^2)$, for then $\Delta_2(r^2)$ would be a unit in $\Omega_\mu$ and would have to be,
\NFolio{2}{744}by \Go{\Here-s-2-178}{\S~178}, 1, the product of a real unit and a root of unity $r^{2\lambda}$. And since $\Delta(r)$ is real as well, $r^{2\lambda+1}$ would have to be real, which is not possible. Thus $\Delta(r)$ belongs to $H_\mu$.

Now since $\mu$, just like $m$, can be any power of 2, this gives us the second main theorem:

B. \emph{A unit of the field $H_m$ that is positive along with all its conjugates is the square of a unit of the same field}.

It was, however, on these two Theorems A and B that in \Go{\Here-s-2-184}{\S~184} we made the proof of the main theorem on Abelian number fields (\Go{\Here-s-2-179}{\S~179}, I) depend.

\UnitStart{c-2-25}{2}{Chapter 25. Transcendental numbers.}{Volume II, Chapter 25}
\NextFolio{2}{745}\ChapterHead{Twenty-fifth Chapter.}{Transcendental numbers.}
\WSec{2}{203}{Countable sets.}{Countable sets.}
In the introduction to our work we defined the general notion of number, and it was with this general notion of number that we worked at first, for example in proving that roots exist. As our inquiry went on, we confined ourselves to \emph{algebraic numbers}, without asking ourselves whether they exhausted the domain of numbers or whether there were nonalgebraic numbers as well. The existence of nonalgebraic numbers, which are also called transcendental numbers, was first proved by Liouville. Other proofs of this theorem are due to G. Cantor\footnote{G. Cantor, Crelle's Journal, vol.~77 (1873). Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen.}.

We take up here the notion of a \emph{set} or \emph{manifold}, already explained in the introduction, by which we mean a system of elements of any kind, so precisely delimited that for any object whatsoever it is entirely settled whether it belongs to the system or not.

We distinguish between finite and infinite sets, and give as the first and most important example of an infinite set the totality of the \emph{natural numbers} $1, 2, 3, \ldots$. We then have the following definition:

1. \textbf{\emph{Definition}.} \emph{A set is \Example{3}called countable if its elements can be put into one-to-one correspondence with the sequence of natural numbers}
\NFolio{2}{746}\emph{or with a part of it}\footnote{Cantor, l. c. The notion of countable sets coincides with the notion, defined by \emph{Dedekind without assuming the number system}, of \emph{simply infinite systems. (Dedekind}, Was sind und was sollen die Zahlen? \S~6. Braunschweig 1887. Second unchanged edition 1893.)}.

On this definition every finite set is countable, and in counting it we use the sequence of natural numbers only up to a certain highest number. In what follows we are concerned chiefly with infinite sets.

For an infinite countable set we can also put the definition this way: it is a set in which each element can be given a definite number from the sequence of natural numbers as its name, so that every number in the sequence is used as well, and hence a set in which there is a first, second, third \ldots{} hundredth \ldots{} element.

Finally, we can also say that an infinite countable set is one that can be arranged in a sequence so that there is a \emph{first} element, each element is followed by \emph{a definite other element of the set}, and each element except the first is preceded by \emph{a definite other element}. We may call such a sequence a countable ordering.

It is clear that a countable set can be counted not just in one way but in infinitely many different ways.

Besides the sequence of natural numbers itself, which is certainly countable, we can give as a second example the system of positive proper rational fractions, which can be counted, among other ways, as follows:
\[\frac{1}{2}, \frac{1}{3}, \frac{2}{3}, \frac{1}{4}, \frac{3}{4}, \frac{1}{5}, \frac{2}{5}, \frac{3}{5}, \frac{4}{5}, \frac{1}{6}, \frac{5}{6}, \ldots,\]
that is, larger denominators come after smaller ones, and fractions with the same denominator are ordered by the size of the numerator. But if we tried to order the fractions by their numerical values, we would not get a countable ordering.

2. \emph{The totality of all algebraic numbers is a countable set.}

\NFolio{2}{747}To prove this important theorem, we recall that every algebraic number $\Theta$ is a root of one and only one irreducible equation
\Weq{e-2-203-1}{1}{f(\Theta) = a_0 \Theta^n + a_1 \Theta^{n-1} + \cdots + a_n = 0,}
in which $a_0, a_1, \ldots, a_n$ are rational integers with no common divisor, and $a_0$ is nonzero and positive. The degree $n$ of equation \Go{\Here-e-2-203-1}{(1)} is a positive integer, and hence at least $=1$. Some of the numbers $a_1, \ldots, a_{n-1}$ may be zero.

We now choose the signs $\pm$ so that $\pm a_1,\Br  \pm a_2,\Br  \pm a_3,\Br  \ldots,\Br  \pm a_n$ are nonnegative, and call the sum
\Weq{e-2-203-2}{2}{N = (n-1) + a_0 \pm a_1 \pm a_2 \cdots \pm a_n}
the \emph{height} of the algebraic number $\Theta$. The height is then always a \emph{positive} integer.

It is now easy to see that for a given value of the height $N$ there can only be finitely many algebraic numbers. For, first, by \Go{\Here-e-2-203-2}{(2)} $n$ can never be greater than $N$, and for each given $N$ and $n$ the numbers $a_0, a_1, \ldots, a_n$ can be chosen in only finitely many ways. Of the functions $f(\Theta)$ thus determined, we then keep only the irreducible ones. If we now order the algebraic numbers by putting those of lower height before those of greater height, putting those with smaller real part first among numbers of the same height, and putting those with smaller imaginary part first among numbers of the same height and the same real part, we have a countable ordering of the algebraic numbers, and we have proved that the totality of all algebraic numbers is a countable set.

For example, we get
\[\begin{array}{llll}
N=1, & n=1, & a_0=1, & a_1=0\\
N=2, & n=1, & a_0=1, & a_1=\pm 1\\
N=3, & n=1, & a_0=1, & a_1=\pm 2\\
     &      & a_0=2, & a_1=\pm 1\\
     & n=2, & a_0=1, & a_1=0, \quad a_2=1,
\end{array}\]
and so the beginning of the ordered sequence of algebraic numbers is:
\[0, -1, +1, -2, -\tfrac{1}{2}, -\sqrt{-1}, \sqrt{-1}, \tfrac{1}{2}, 2, \ldots.\]

\NFolio{2}{748}Every part of the sequence of natural numbers is a countable set; after all, we need only arrange the numbers in that part by size to get a countable ordering.

From this, in turn, it follows that every subset of a countable set is itself a countable set. It follows, among other things, that the set of \emph{real algebraic} numbers is countable as well.

\WSec{2}{204}{Uncountable sets.}{Uncountable sets.}
We come now, secondly, to the proof of the theorem that among sets of numbers there are also some that are not countable, and in particular we will show:

\emph{That the totality of all real numbers, even if we restrict ourselves to a finite interval, is not countable.}

For this purpose we consider an arbitrary countable set of distinct real numbers, put them into a countable ordering $\Omega$, and denote them as follows:
\Weq{}{$\Omega$}{\omega_1, \omega_2, \omega_3, \omega_4, \ldots}
(bearing in mind that this is not a sequence in order of size).

For brevity, of two elements of the sequence $\Omega$ we call the one with the smaller index the \emph{earlier} and the one with the larger index the \emph{later}.

We now take any two real numbers $\alpha, \beta$ with $\alpha < \beta$, and show that in the interval $\delta = (\alpha, \beta)$ there is at least one number that does not occur in the sequence $\Omega$. Once we have shown that there is such a number for every interval, there are also infinitely many of them, since we can apply the same reasoning to every subinterval of $(\alpha, \beta)$.

To begin with, it is clear that our claim is true if some finite part of the interval $\delta$ contains only finitely many numbers of the sequence $\Omega$, so we can go straight to the case in which every part of the interval $\delta$, however small, contains an infinite set of numbers from the sequence $\Omega$.

\NFolio{2}{749}We denote by $\alpha_1$, $\beta_1$ the two \emph{earliest} numbers of the sequence $\Omega$ that lie in the interval $\delta$, take $\alpha_1 < \beta_1$, and put $\delta_1 = \beta_1 - \alpha_1$, so that $\delta_1 = (\alpha_1, \beta_1)$ is part of the interval $\delta$.

We now likewise denote by $\alpha_2$, $\beta_2$ the two earliest numbers of $\Omega$ that lie \emph{in the interior} of the interval $\delta_1$ (excluding its endpoints), assume $\alpha_2 < \beta_2$, and put $\delta_2 = \beta_2 - \alpha_2$.

We can continue in this way and get an unending sequence of intervals:
\[\delta,\ \delta_1,\ \delta_2,\ \delta_3,\ \dots,\]
each of which contains all those that follow it, and two sequences of numbers:
\[\begin{gathered}
\alpha,\ \alpha_1,\ \alpha_2,\ \dots \\
\beta,\ \beta_1,\ \beta_2,\ \dots,
\end{gathered}\]
all of whose terms, with the possible exception of the first ones, $\alpha$ and $\beta$, belong to the sequence $\Omega$. The numbers $\alpha, \alpha_1, \alpha_2, \dots$ form an increasing sequence, and $\beta, \beta_1, \beta_2, \dots$ a decreasing sequence, and at the same time each $\alpha$ is less than every $\beta$.

1. \emph{It follows that the numbers $\alpha_\nu$ have an upper bound $a$, the numbers $\beta_\nu$ have a lower bound $b$, and $a$ is in any case no greater than $b$.} (Cf. Vol. I, \Go{\Here-s-1-38}{\S~38}, 1.)

But it is possible that $a = b$.

The way the intervals $\delta, \delta_1, \delta_2, \dots$ are formed also shows the following:

2. \emph{If any number $\omega$ of the sequence $\Omega$ lies in the interval $\delta_\nu$, excluding its endpoints $\alpha_\nu, \beta_\nu$, then $\omega$ is later in the sequence $\Omega$ than the pair $\alpha_\nu, \beta_\nu$ belonging to that same sequence.}

For $\alpha_\nu, \beta_\nu$ were, after all, the two \emph{earliest} numbers of $\Omega$ lying in the interval $\delta_{\nu-1}$. It follows that:

3. \emph{The pairs $\alpha_\nu, \beta_\nu$ belonging to the sequence $\Omega$ are made up of terms that come later the larger the index $\nu$ is, and since we have assumed that the sequence of intervals $\delta_\nu$ does not break off, we can move $\alpha_\nu, \beta_\nu$ as far out in the sequence $\Omega$ as we please by taking $\nu$ sufficiently large.}

\NFolio{2}{750}It now follows quite simply that no number $g$ that coincides with one of the numbers $a, b$, or, if $a$ and $b$ are distinct, lies between them, can belong to the sequence $\Omega$.

For the number $g$ lies in the interior of every one of the intervals $\delta_\nu$. Suppose it occurs in $\Omega$, and by 3 take $\nu$ large enough that $\alpha_\nu, \beta_\nu$ come later than $g$ in $\Omega$. Then by 2, $g$ cannot lie in the interval $\delta_\nu$, which proves that our assumption is impossible.

\emph{It follows, then, that the totality of the numbers in an interval $\alpha, \beta$ does not form a countable set.}

\Strich

This fact can also be proved in another way, which in a certain respect is even simpler and which we will set out in a few words. We lose no generality by taking the interval from 0 to 1 as our starting point. We think of all the numbers in this interval as represented by infinite decimal fractions. These include the terminating decimal fractions if we set all the digits from a certain point on equal to zero. To make the representation by decimal fractions unique, let us also stipulate that for a terminating decimal fraction we \emph{always} choose this representation, so that, for example, we do not put 0.4999\dots{} in place of 0.5000\dots.

Let us now suppose that these decimal fractions form a countable set; they can then be arranged in a countable sequence, which we write as follows:
\Weq{}{$\Omega$}{\begin{aligned}
\omega_1 &= 0.\,\alpha_1^{(1)}\, \alpha_2^{(1)}\, \alpha_3^{(1)}\, \dots\\
\omega_2 &= 0.\,\alpha_1^{(2)}\, \alpha_2^{(2)}\, \alpha_3^{(2)}\, \dots\\
\omega_3 &= 0.\,\alpha_1^{(3)}\, \alpha_2^{(3)}\, \alpha_3^{(3)}\, \dots\\
&\quad\cdots\cdots\cdots\cdots\cdots,
\end{aligned}}
where the $\alpha_\mu^{(\nu)}$ are digits in the decimal system.

It is now very easy, however, to find a decimal fraction (or as many as we like) not in the sequence $\Omega$. We need only form
\[\eta = 0.\,\beta_1\ \beta_2\ \beta_3\ \dots,\]
where the $\beta_\nu$ are digits of the decimal system subject to the conditions\Sic{2x418} that for every $\nu$, $\beta_\nu$ differs
\NFolio{2}{751}from $\alpha_\nu^{(\nu)}$, and that the $\beta_\nu$ are not all 9 from some place on. This number $\eta$, which still belongs to the interval $(0, 1)$, cannot coincide with any number in the sequence $\Omega$.

We can make the construction of $\eta$ more general by choosing the first $\beta$ at will, as far out as we like, and only from that point on imposing the rule that $\beta_\nu$ differs from $\alpha_\nu^{(\nu)}$.

Now that it has been proved that the real algebraic numbers form a countable set, and that every interval contains numbers that do not belong to a given countable set, it follows quite directly:

\emph{There are \Example{163}transcendental numbers in every real interval.}

\WSec{2}{205}{Transcendence of the number $e$.}{Transcendence of the number e.}
A much harder task is to decide, for a particular number put before us, whether it is algebraic or transcendental. Interest here has centered chiefly on the two numbers that occur so often in analysis: $e$, that is, the base of the system of natural logarithms, and Ludolph's number $\pi$, the ratio of the circumference of a circle to its diameter.

For the number $e$, the question was settled by Hermite in a famous paper that became the basis for the later investigations of the number $\pi$\footnote{Hermite, Sur la fonction exponentielle. Comptes rendus, vol. LXXVII, 1873.}. But settling the question for the number $\pi$, which was of particular interest because of its connection with the famous old problem of squaring the circle, still presented insurmountable difficulties for a long time. Finally Lindemann showed that $\pi$ too is a transcendental number. But the proof Lindemann gave was at first still very difficult to follow; later investigations by Weierstrass, Hilbert, Hurwitz, and Gordan\footnote{Lindemann, Ueber die Zahl $\pi$. Mathem. Annalen, vol.~20, 1882. Weierstrass, Zu Lindemann's Abhandlung ``Ueber die Ludolph'sche Zahl''. Sitzungsbericht der Berliner Akademie, December 3, 1885. The papers by Hilbert, Hurwitz, and Gordan are all in vol. 43 of Mathematische Annalen (1893), and the first two are also in the Göttinger Nachrichten for 1893.}
\NFolio{2}{752}gradually removed these difficulties so completely that the proof can now be given by quite elementary means and in the simplest way.

If, as before, we use $\Pi(n)$ to denote the product
\[\Pi(n) = 1\cdot 2\cdot 3\dots n,\]
then, for an arbitrary quantity $x$,
\Weq{}{1}{\frac{x^n}{\Pi(n)}}
approaches the limit zero as $n$ increases without bound, and does so faster than the terms of a decreasing geometric series.

For if $k$ is an integer greater than the absolute value of $x$, the absolute value of $x : h$ is always a proper fraction whenever $h$ is equal to or greater than $k$. Consequently
\[\left|\frac{x^n}{\Pi(n)}\right| = \left|\frac{x^k}{\Pi(k)}\, \frac{x}{k+1}\, \frac{x}{k+2} \cdots \frac{x}{n}\right| < \left|\frac{x^k}{\Pi(k)}\right| \left|\frac{x}{k}\right|^{n-k}.\]

It follows that the infinite series
\Weq{e-2-205-2}{2}{e^x = 1 + x + \frac{x^2}{\Pi(2)} + \frac{x^3}{\Pi(3)} + \cdots}
converges for all values of $x$, and by it we define the exponential function $e^x$, whose simplest properties we take here as known from analysis. In particular, for any two values $x, y$ we have the relation
\[e^{x+y} = e^x e^y,\]
and from this it follows that for a positive integer $n$, $e^n$ is the $n^{\text{th}}$ power of the number
\Weq{}{3}{e = 2 + \frac{1}{\Pi(2)} + \frac{1}{\Pi(3)} + \frac{1}{\Pi(4)} + \cdots = 2{.}718281828459\cdots\,.}

Now if $r$ is any positive integer, we can write formula \Go{\Here-e-2-205-2}{(2)} as follows:
\Weq{e-2-205-4}{4}{\Pi(r)\, e^x = \Pi(r) + \frac{\Pi(r)}{\Pi(1)} x + \frac{\Pi(r)}{\Pi(2)} x^2 + \cdots + x^r + x^r\, U_r,}
\NFolio{2}{753}where
\Weq{}{5}{U_r = \frac{x}{r+1}+\frac{x^2}{(r+1)(r+2)}+\frac{x^3}{(r+1)(r+2)(r+3)}+\cdots;}
the formula also holds for $r=0$ if we take $\Pi(0)=1$.

If we denote the absolute value of $x$ by $\xi$, then by the theorem proved in the introduction that the absolute value of a sum is never greater than the sum of the absolute values of its terms, the absolute value of $U_r$ is certainly no greater than
\[\frac{\xi}{r+1}+\frac{\xi^2}{(r+1)(r+2)}+\frac{\xi^3}{(r+1)(r+2)(r+3)}+\cdots,\]
and hence less than
\[1+\frac{\xi}{1}+\frac{\xi^2}{1\cdot 2}+\frac{\xi^3}{1\cdot 2\cdot 3}+\cdots=e^{\xi}.\]

So if we put
\[U_r = q_r\,e^{\xi},\]
then $q_r$ is a function of $x$ about which we establish only this much: its absolute value is less than 1.

We accordingly write out formula \Go{\Here-e-2-205-4}{(4)} for $r=0,1,\ldots,n$, and lay out the terms in reverse order for clarity:
\Weq{e-2-205-6}{6}{\begin{aligned}
\Pi(n)\,e^x &= q_n\,x^n e^{\xi} + x^n + n\,x^{n-1} + n(n-1)x^{n-2}+\cdots\\
&\qquad{}+\Pi(n)\\[4pt]
\Pi(n-1)\,e^x &= q_{n-1}\,x^{n-1}e^{\xi}+x^{n-1}+(n-1)x^{n-2}\\
&\qquad{}+(n-1)(n-2)x^{n-3}+\cdots\\[4pt]
&\hphantom{\Pi(n)\,e^x{}}\;\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\[4pt]
e^x &= q_0\,e^{\xi}+1.
\end{aligned}}

We now take an arbitrary integral function of the $n^{\text{th}}$ degree in $x$:
\Weq{}{7}{f(x) = c_n x^n + c_{n-1}x^{n-1} + c_{n-2}x^{n-2}+\cdots+c_0,}
and its derivatives
\Weq{}{8}{\begin{aligned}
f'(x) &= n\,c_n x^{n-1} + (n-1)c_{n-1}x^{n-2}+\cdots\\[4pt]
f''(x) &= n(n-1)c_n x^{n-2}+(n-1)(n-2)c_{n-1}x^{n-3}+\cdots\\[4pt]
&\hphantom{f''(x){}}\;\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\[4pt]
f^{(n)}(x) &= \Pi(n)\,c_n,
\end{aligned}}
and for brevity also put
\Weq{}{9}{F(x) = f(x)+f'(x)+f''(x)+\cdots+f^{(n)}(x).}

\NFolio{2}{754}Then $F(x)$ is an integral function of $x$ of degree $n$. Finally, if we also put
\Weq{e-2-205-10}{10}{Q(x) = c_n q_n x^n + c_{n-1}q_{n-1}x^{n-1}+\cdots+c_0 q_0,}
and
\Weq{}{11}{P = c_n\Pi(n)+c_{n-1}\Pi(n-1)+\cdots+c_0,}
then $Q(x)$ depends on $x$, although it cannot be expressed rationally in terms of $x$; $P$, on the other hand, is independent of $x$.

If we now multiply the equations \Go{\Here-e-2-205-6}{(6)}, in order, by $c_n, c_{n-1},\ldots, c_0$ and add them, it follows that
\Weq{e-2-205-12}{12}{e^x P = F(x) + e^{\xi}Q(x).}

This formula is now the starting point for the rest of the argument.

If we assume that $e$ is an algebraic number, there must be an equation, say of degree $m$:
\Weq{e-2-205-13}{13}{C_0 + C_1 e + C_2 e^2 + \cdots + C_m e^m = 0,}
whose coefficients $C_0, C_1, \ldots, C_m$ are \emph{rational integers}, with $C_0$ and $C_m$ nonzero. The point is to show that this assumption is impossible.

For this purpose we put the integers $0,1,2,\ldots,m$ in turn for $x$ in equation \Go{\Here-e-2-205-12}{(12)}, so that $\xi$ is the same as $x$, multiply by $C_0, C_1, \ldots, C_m$, and add. Then by \Go{\Here-e-2-205-13}{(13)}, since $P$ is independent of $x$, we get
\Weq{e-2-205-14}{14}{0 = C_0 F(0) + C_1 F(1) + \cdots + C_m F(m) + C_0 Q(0) + C_1 e\,Q(1) + \cdots + C_m e^m Q(m),}
and we are now to show, by a suitable choice of the still arbitrary function $f(x)$, that equation \Go{\Here-e-2-205-14}{(14)} is impossible.

We choose a prime number $p$ greater than $m$ \footnote{That there is always a prime number $p$ greater than any given number $\mu$ was proved already by Euclid (Elemente, Book IX, No.~XX, vol.~2 of Heiberg's edition). The proof is simply that the integer $\Pi(\mu)+1$, which is plainly greater than $\mu$, is not divisible by any prime number no greater than $\mu$, because it leaves remainder 1 when divided by any of the numbers $2,3,\ldots,\mu$. It is therefore impossible that there should be no prime above $\mu$.} and put
\Weq{e-2-205-15}{15}{f(x) = \frac{x^{p-1}(1-x)^p(2-x)^p\ldots(m-x)^p}{\Pi(p-1)},}
\NFolio{2}{755}so that the degree $n$ of $f(x)$ is $(m+1)p-1$. We now prove two things:

1) $C_0 F(0) + C_1 F(1) + \cdots + C_m F(m)$ is a nonzero integer, and hence, apart from its sign, is at least 1,

2) $C_0 Q(0) + C_1 e\,Q(1) + \cdots + C_m e^m Q(m)$ is less than 1, both on the assumption that $p$ is chosen suitably. Once both have been proved, we see that equation \Go{\Here-e-2-205-14}{(14)} is impossible, and so is equation \Go{\Here-e-2-205-13}{(13)}, from which \Go{\Here-e-2-205-14}{(14)} was deduced.

If we arrange the numerator of $f(x)$ in powers of $x$, we get an expression of the form
\Weq{e-2-205-16}{16}{f(x) = \frac{A_{p-1}x^{p-1}+A_p x^p + A_{p+1}x^{p+1}+\cdots}{\Pi(p-1)},}
in which $A_{p-1}, A_p, A_{p+1}, \ldots$ are integers, and $A_{p-1}=[\Pi(m)]^p$, so that it is certainly not divisible by $p$. Thus if we compare \Go{\Here-e-2-205-16}{(16)} with Taylor's expansion
\[f(x) = f(0) + xf'(0) + \frac{x^2}{\Pi(2)}f''(0)+\cdots,\]
we have
\[f(0)=f'(0)=f''(0)=\cdots=f^{(p-2)}(0)=0,\]
\[\Tight f^{(p-1)}(0)=A_{p-1},\quad f^{(p)}(0)=pA_p,\quad f^{(p+1)}(0)=p(p+1)A_{p+1}\cdots,\]
and hence
\[F(0) = A_{p-1}+pA_p+p(p+1)A_{p+1}+\cdots,
\Sic{2x419}\]
an \emph{integer not divisible} by $p$. But if we arrange $f(x)$ in powers of $x-1$, it follows that
\[f(x) = \frac{B_p(x-1)^p+B_{p+1}(x-1)^{p+1}+\cdots}{\Pi(p-1)},\]
where $B_p, B_{p+1}, \ldots$ are again integers. From this, as above, by comparison with
\[f(x) = f(1) + (x-1)f'(1) + \frac{(x-1)^2}{\Pi(2)}f''(1)+\cdots,\]
we get
\[F(1) = pB_p + p(p+1)B_{p+1}+\cdots.\]
Consequently $F(1)$ is an \emph{integer divisible by $p$}, and in exactly the same way it follows that $F(2), F(3), \ldots, F(m)$ are integers divisible by $p$. Now since we can also take $p$ large enough that $C_0$ is not divisible by $p$, it follows
\NFolio{2}{756}that $C_0 F(0) + C_1 F(1) + \cdots + C_m F(m)$ is an integer not divisible by $p$, and therefore nonzero. That proves 1).

If we can now show that for every positive $x$ we can make $Q(x)$ as small as we like by increasing $p$, then for sufficiently large $p$ the expression in 2) is certainly less than 1, and our proof is complete.

But if we go back to expression \Go{\Here-e-2-205-10}{(10)} for $Q(x)$ and write $\gamma_n,\Br  \gamma_{n-1},\Br  \ldots,\Br  \gamma_0$ for the absolute values of the coefficients $c_n, c_{n-1}, \ldots, c_0$ of $f(x)$, we see, since the absolute values of $q_n, q_{n-1}, \ldots$ are less than 1, that for every positive $x$ the absolute value of $Q(x)$ is less than
\Weq{}{17}{\psi(x) = \gamma_n x^n + \gamma_{n-1}x^{n-1}+\cdots+\gamma_0.}

But the coefficients $c_n, c_{n-1}, \ldots, c_0$ of the function $f(x)$ in \Go{\Here-e-2-205-15}{(15)} differ from $\gamma_n,\Br  \gamma_{n-1},\Br  \ldots,\Br  \gamma_0$ only in sign. If we therefore replace $x$ by $-x$, thus forming the function
\[f(-x) = \frac{x^{p-1}(1+x)^p(2+x)^p\ldots(m+x)^p}{\Pi(p-1)},\]
this function has the same coefficients as $f(x)$, but all with positive signs. It is therefore none other than the function $\psi(x)$.

So if we also put
\[X = x(1+x)(2+x)\ldots(m+x),\]
then
\Weq{}{18}{\psi(x) = \frac{X}{x}\cdot\frac{X^{p-1}}{\Pi(p-1)},}
and this tends to the limit \emph{zero} as $p$ increases without bound, as was shown at the beginning of this section.

\emph{Thus $e$ is a transcendental number.}

\WSec{2}{206}{Transcendence of the number $\pi$.}{Transcendence of the number π.}
The same means now let us prove the transcendence of the number $\pi$ as well. We take as our definition of this number that it is the smallest positive number satisfying the equation
\Weq{e-2-206-1}{1}{e^{i\pi} = -1,}
when $e^x$ is defined by formula \Go{\Here-e-2-205-2}{(2) of \S~205}.

\NFolio{2}{757}Suppose, then, that $\pi$ and hence also $i\pi$ are algebraic numbers. Then $i\pi$ is one of the roots of an irreducible rational equation $\chi(x)=0$ whose coefficients are rational integers.

If we denote all the roots of this algebraic equation by $\beta_1,\beta_2,\ldots,\beta_\nu$, and the coefficient of $x^\nu$ in $\chi$ by $a$, then
\Weq{}{2}{\chi(x) = a(x-\beta_1)(x-\beta_2)\ldots(x-\beta_\nu),}
and the products $a\beta_1,a\beta_2,\ldots,a\beta_\nu$ are \emph{integral} algebraic numbers, so their integral symmetric functions are \emph{rational integers} (\Go{\Here-s-2-133}{\S~133}).

Now since the number $i\pi$ is assumed to occur among the $\beta$, by \Go{\Here-e-2-206-1}{(1)} we have
\[(1+e^{\beta_1})(1+e^{\beta_2})\ldots(1+e^{\beta_\nu}) = 0,\]
and if we carry out the multiplication we get an equation:
\[1 + \sum e^{\beta_i} + \sum e^{\beta_i+\beta_h} + \sum e^{\beta_i+\beta_h+\beta_k} + \cdots = 0.\]

Among the exponents in this sum the number zero may occur more than once. Let us suppose that it occurs $(C-1)$ times, so that $C$ is a positive integer, at least $=1$. We denote the remaining exponents $\beta_i,\Br \beta_i+\beta_h,\Br \beta_i+\beta_h+\beta_k,\Br \ldots$, some of which may also be equal to one another, by $\alpha_1,\alpha_2,\ldots,\alpha_\mu$, so that the equation
\Weq{e-2-206-3}{3}{C + e^{\alpha_1} + e^{\alpha_2} + \cdots + e^{\alpha_\mu} = 0.}
holds.

Here $\alpha_1,\alpha_2,\ldots,\alpha_\mu$ are algebraic numbers that become integral algebraic numbers when multiplied by the rational integer $a$.

But the symmetric functions of all the sums $\beta_i,\Br \beta_i+\beta_h,\Br \beta_i+\beta_h+\beta_k,\Br \ldots$ are also symmetric functions of $\beta_1,\ldots,\beta_\nu$, and hence are rational numbers. Thus these sums too are the roots of a rational equation, and since the root $0$ can be removed as often as it occurs, $\alpha_1,\alpha_2,\ldots,\alpha_\mu$ are also the roots of a rational equation; the symmetric fundamental functions of $a\alpha_1,\Br a\alpha_2,\Br \ldots,\Br a\alpha_\mu$ are \emph{rational integers}.

We now denote the absolute values of the numbers
\[\alpha_1,\alpha_2,\ldots,\alpha_\mu\]
by
\[a_1,a_2,\ldots,a_\mu.\]

\NFolio{2}{758}If we now put $x=0,\Br \alpha_1,\Br \alpha_2,\Br \ldots,\Br \alpha_\mu$ in equation \Go{\Here-e-2-205-12}{(12) of the preceding section} and use equation \Go{\Here-e-2-206-3}{(3)}, we get
\Weq{e-2-206-4}{4}{0 = CF(0) + F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu) + CQ(0) + e^{\alpha_1}Q(\alpha_1) + e^{\alpha_2}Q(\alpha_2) + \cdots + e^{\alpha_\mu}Q(\alpha_\mu),\Sic{2x420}}
and we have to show that such an equation is impossible for a suitable choice of $f(x)$.

Let $p$ again be a prime number that we will let increase without bound, and let
\Weq{}{5}{f(x) = \dfrac{a^{\mu p+p-1}x^{p-1}(x-\alpha_1)^p(x-\alpha_2)^p\ldots(x-\alpha_\mu)^p}{\Pi(p-1)},}
so that $f(x)$ is a function with rational coefficients.

As \Go{\Here-s-2-205}{in the preceding section}, we now arrange in powers of $x$ and get
\[f(x) = \dfrac{A_{p-1}x^{p-1} + A_px^p + A_{p+1}x^{p+1}\ldots}{\Pi(p-1)},\]
where $A_{p-1},A_p,\ldots$ are rational integers, and
\[A_{p-1} = (-1)^\mu a^{\mu p+p-1}\alpha_1^p\alpha_2^p\ldots\alpha_\mu^p.\]

So if we take $p$ to be greater than each of the integers
\[a, a^\mu\alpha_1\alpha_2\ldots\alpha_\mu,\]
then $A_{p-1}$ is not divisible by $p$, and we get
\[F(0) = A_{p-1} + pA_p + p(p+1)A_{p+1} + \cdots,\]
that is, a rational integer not divisible by $p$. Likewise, if $p$ is taken large enough, $C$ is not divisible by $p$.

On the other hand, we arrange the numerator of $f(x)$ in powers of $a(x-\alpha_1)$ and get
\[f(x) = \dfrac{B_pa^p(x-\alpha_1)^p + B_{p+1}a^{p+1}(x-\alpha_1)^{p+1} + \cdots}{\Pi(p-1)},\]
in which $B_p,B_{p+1},\ldots$ are no longer rational numbers, but are \emph{integral algebraic numbers}, since the numerator of $f(x)$ is a function with integer coefficients in $ax,a\alpha_1,\ldots,a\alpha_\mu$.

From this it follows, as in the preceding section, that
\[F(\alpha_1) = pB_pa^p + p(p+1)B_{p+1}a^{p+1} + \cdots.\]

If we form $F(\alpha_2),\ldots,F(\alpha_\mu)$ in the same way and note that the sum $B_p(\alpha_1)+B_p(\alpha_2)+\cdots+B_p(\alpha_\mu)$ is a rational integer, it follows that
\[F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu)\]
\NFolio{2}{759}is a rational integer divisible by $p$. Finally it follows that
\[CF(0) + F(\alpha_1) + F(\alpha_2) + \cdots + F(\alpha_\mu)\]
is a rational integer not divisible by $p$, and therefore nonzero, so that, apart from its sign, it is at least $=1$.

If, finally, we can prove that with this choice of $f$ too the function $Q(x)$ can be made arbitrarily small for every finite $x$ by taking $p$ large enough, then the impossibility of equation \Go{\Here-e-2-206-4}{(4)} follows exactly as above.

This can be seen as follows. Instead of the function
\Weq{}{6}{f(x) = c_nx^n + c_{n-1}x^{n-1} + \cdots + c_0}
we consider the function
\[\begin{aligned}
\psi(x) &= \dfrac{a^{\mu p+p-1}x^{p-1}(x+a_1)^p(x+a_2)^p\ldots(x+a_\mu)^p}{\Pi(p-1)} \\
&= \gamma_nx^n + \gamma_{n-1}x^{n-1} + \cdots + \gamma_0,
\end{aligned}\]
which now has all its coefficients positive (though not necessarily rational). The coefficients $c_n,c_{n-1}\ldots$ are formed from the numbers $a,\Br -\alpha_1,\Br -\alpha_2,\Br \ldots,\Br -\alpha_\mu$ by multiplication and addition, and we get the corresponding coefficients $\gamma_n,\gamma_{n-1}\ldots$ by replacing $-\alpha_1,\Br -\alpha_2,\Br \ldots,\Br -\alpha_\mu$ by their absolute values $a_1,a_2,\ldots,a_\mu$. From this it follows, by the theorem from the introduction already mentioned above, that the coefficients $\gamma_n,\gamma_{n-1},\ldots$ are certainly no smaller than the absolute values of the corresponding $c_n,c_{n-1}\ldots$.

Now for every finite $x$, with absolute value $\xi$, the absolute value of $Q(x)$ is, by \Go{\Here-e-2-205-10}{\S~205, (10)}, less than, or at least no greater than,
\[\gamma_n\xi^n + \gamma_{n-1}\xi^{n-1} + \cdots + \gamma_0 = \psi(\xi),\]
and that $\psi(\xi)$ falls below any bound when $p$ is large enough follows from the expression
\[\psi(x) = \dfrac{X}{ax}\dfrac{X^{p-1}}{\Pi(p-1)},\]
if we put
\[X = a^{\mu+1}x(x+a_1)(x+a_2)\ldots(x+a_\mu).\]

\NFolio{2}{760}This proves:

\emph{The number $\pi$ is a transcendental number. The ``squaring of the circle'' cannot be carried out by a geometric construction that uses only algebraic curves and surfaces.}

\WSec{2}{207}{Lindemann's general theorem on the exponential function.}{Lindemann’s general theorem on the exponential function.}
The transcendence of the numbers $e$ and $\pi$, which we have thus proved, is contained as a special case in a very general theorem about the exponential function, which Lindemann announced in the paper mentioned above and for which a full proof appears in the cited paper by Weierstrass. In conclusion we will prove this theorem here as well, using the same means as we used for the two special cases. The theorem reads as follows:

I. \emph{There is no equation of the form}
\Weq{e-2-207-1}{1}{C_1e^{z_1} + C_2e^{z_2} + \cdots + C_me^{z_m} = 0,}
\emph{in which the coefficients $C_1,C_2,\ldots,C_m$ are algebraic numbers and the exponents $z_1,z_2,\ldots,z_m$ are distinct algebraic numbers, unless all the coefficients $C_1,C_2,\ldots,C_m$ are equal to zero.}

To prove it, we first derive a lemma:

Let
\[\alpha_1,\alpha_2,\ldots,\alpha_r\]
be arbitrary real or imaginary quantities, but \emph{distinct from one another}, and let
\[A_1,A_2,\ldots,A_r\]
also be arbitrary quantities, \emph{not all zero}.

The same is to hold for the two sequences of quantities
\[\begin{gathered}
\beta_1,\beta_2,\ldots,\beta_s \\
B_1,B_2,\ldots,B_s.
\end{gathered}\]
We denote by
\[\gamma_1,\gamma_2,\ldots,\gamma_t\]
\NFolio{2}{761}the \emph{distinct} ones among the $rs$ sums $\alpha_i+\beta_k$, and put
\Weq{e-2-207-2}{2}{\begin{aligned} A &= A_1e^{\alpha_1}+A_2e^{\alpha_2}+\cdots+A_re^{\alpha_r}\\ B &= B_1e^{\beta_1}+B_2e^{\beta_2}+\cdots+B_se^{\beta_s}, \end{aligned}}
and
\Weq{}{3}{AB = C_1e^{\gamma_1}+C_2e^{\gamma_2}+\cdots+C_te^{\gamma_t}.\Sic{2x421}}

The lemma to be proved then reads:

1. \emph{The coefficients $C_1, C_2, \ldots, C_t$ cannot all be zero.}

In proving this theorem we can evidently assume that \emph{none} of the coefficients $A_1,\Br  A_2,\Br  \ldots,\Br  A_r,\Br  B_1,\Br  B_2,\Br  \ldots,\Br  B_s$ is zero (since we can simply leave out any that are).

For brevity we will say, for the moment, of two distinct complex numbers $a, b$ that the first is smaller than the second, $(a<b)$, if the real part of $a$ is smaller than the real part of $b$, or if their real parts are equal and the imaginary part of $a$ is smaller than the imaginary part of $b$.

If, then, $a<b$ and $b<c$ in this sense, we also have $a<c$, and if $a<b$ and $c<d$, then $a+c<b+d$.

Every finite sequence of distinct complex numbers then has a definite least member, and so if $\alpha_1$ is the least of the numbers $\alpha$ and $\beta_1$ is the least of the numbers $\beta$, then $\alpha_1+\beta_1$ is the least of the numbers $\gamma$, and this sum is not equal to any of the other sums $\alpha_i+\beta_k$. Thus $C_1=A_1B_1$ and $C_1$ is nonzero, as was to be proved.

This theorem can be generalized at once by complete induction.

2. \emph{If}
\[\begin{aligned}
A' &= A_1'e^{\alpha_1'}+A_2'e^{\alpha_2'}+\cdots\\
A'' &= A_1''e^{\alpha_1''}+A_2''e^{\alpha_2''}+\cdots\\
A''' &= A_1'''e^{\alpha_1'''}+A_2'''e^{\alpha_2'''}+\cdots\\
&\ \cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}\]
\emph{are any number of sums of the form \Go{\Here-e-2-207-2}{(2)}, and $\gamma_1,\gamma_2,\ldots$ are the distinct ones among the sums $\alpha_h'+\alpha_i''+\alpha_k'''+\cdots$, then in the product}
\Weq{}{4}{A'A''A'''\cdots = C_1e^{\gamma_1}+C_2e^{\gamma_2}+\cdots}
\emph{the coefficients $C_1, C_2, \ldots$ are not all equal to zero.}

\NFolio{2}{762}This lemma first allows us, in proving theorem I\Sic{2x422}, to make the simplifying assumption that the coefficients $C_1, C_2, \ldots, C_m$ are rational integers.

For suppose there is an equation
\Weq{e-2-207-5}{5}{X_1e^{x_1}+X_2e^{x_2}+\cdots = 0}
with algebraic coefficients $X_1, X_2, \ldots$ and distinct exponents $x_1, x_2, \ldots$. We can always assume that $X_1, X_2, \ldots$ belong to one and the same algebraic field $\Omega$.

We let $u_1, u_2, \ldots$ denote variables and form the norm of the linear form $X_1u_1+X_2u_2+\cdots$
\Weq{e-2-207-6}{6}{N(X_1u_1+X_2u_2+\cdots) = \Phi(u_1,u_2,\ldots),}
which is a homogeneous integral function of the variables $u$ \emph{with rational coefficients}, of degree equal to the degree of the field $\Omega$. If we put
\[u_1 = e^{x_1},\ u_2 = e^{x_2},\ \ldots\]
in \Go{\Here-e-2-207-6}{(6)}, every product of variables $u$ becomes a quantity of the form $e^z$, in which $z$ is a sum of numbers $x$, and $\Phi(u_1,u_2,\ldots)$ becomes an expression of the form $C_1e^{z_1}+C_2e^{z_2}+\cdots$, whose coefficients are rational numbers. If $X_1, X_2, \ldots$ are not all zero, then by 2 the coefficients cannot all be zero even when like terms of the function $\Phi(e^{x_1},e^{x_2},\ldots)$ are combined, each group into a single term $Ce^z$. But if equation \Go{\Here-e-2-207-5}{(5)} holds, then $\Phi(e^{x_1},e^{x_2},\ldots)=0$ as well, and hence
\[C_1e^{z_1}+C_2e^{z_2}+\cdots = 0.\]

If some of $C_1, C_2, \ldots$ are fractions, we can turn them into integers by multiplying the whole equation by the least common denominator.

3. \emph{It remains, then, only to prove that equation \Go{\Here-e-2-207-1}{(1)} cannot hold for any system of rational integers $C_1, C_2, \ldots, C_m$ that are not all zero.}

Accordingly, we now suppose that there is an equation
\Weq{e-2-207-7}{7}{A_1e^{x_1}+A_2e^{x_2}+\cdots = 0,}
whose coefficients $A_1, A_2, \ldots$ are \emph{rational integers}
\NFolio{2}{763}that are not all $=0$, and in which the exponents $x_1, x_2, \ldots$ are distinct algebraic numbers. We denote by $\Omega$ a \emph{normal field} to which all these numbers $x_1, x_2, \ldots$ belong, by $\Theta$ a primitive number of this field, and by
\[\sigma' = (\Theta,\Theta'),\ \sigma'' = (\Theta,\Theta''),\ \ldots\]
the substitutions of the field $\Omega$. If one of these substitutions, $\sigma'$, takes the numbers $x_1, x_2, \ldots$ to $x_1', x_2', \ldots$, the latter must also be distinct from one another.

Now let $u$ be a variable and put
\Weq{}{8}{U = A_1e^{ux_1}+A_2e^{ux_2}+\cdots.}

We make all the substitutions $\sigma', \sigma'', \ldots$ in this expression and denote the resulting functions by $U', U'', \ldots$. We may call the product of all these functions the \emph{norm} of $U$, although we are not dealing only with algebraic numbers. This product has the form
\Weq{e-2-207-9}{9}{N(U) = C_1e^{uz_1}+C_2e^{uz_2}+\cdots,}
in which $C_1, C_2, \ldots$ are again rational integers. The $z_1, z_2, \ldots$ are numbers of the field $\Omega$ that we may assume are \emph{distinct from one another} once we combine terms with equal exponents into a single term. At the same time, \Go{\Here-e-2-207-7}{(7)} gives
\Weq{}{10}{C_1e^{z_1}+C_2e^{z_2}+\cdots = 0.}

The expression on the right of \Go{\Here-e-2-207-9}{(9)} has the further property, as its origin as a norm shows, of remaining unchanged when any of the substitutions $\sigma', \sigma'', \ldots$ is made. Now if we expand \Go{\Here-e-2-207-9}{(9)} in powers of $u$, every term of this series expansion must be invariant too, and hence, if $h$ is any positive integer exponent, so must
\[C_1z_1^h+C_2z_2^h+\cdots;\]
but this sum is a number of the field $\Omega$, and so it is a \emph{rational number}. We can sum this up as follows:

If $g(z)$ is any integral function of $z$ with rational coefficients, then
\[C_1g(z_1)+C_2g(z_2)+\cdots\]
is a \emph{rational number}.

\NFolio{2}{764}4. \emph{The proof of Theorem I is thus reduced to proving the following special case: If there is an equation}
\Weq{e-2-207-11}{11}{C_1e^{z_1}+C_2e^{z_2}+\cdots+C_me^{z_m} = 0,}
\emph{in which $z_1, z_2, \ldots, z_m$ are distinct algebraic numbers and $C_1, C_2, \ldots, C_m$ and the combinations}
\Weq{e-2-207-12}{12}{C_1g(z_1)+C_2g(z_2)+\cdots+C_mg(z_m)}
\emph{are rational numbers whenever $g(z)$ is an integral function with rational coefficients, then $C_1, C_2, \ldots, C_m$ must all be zero.}

To prove this theorem, we first choose a positive rational integer $c$ such that
\Weq{e-2-207-13}{13}{x_1 = cz_1,\ x_2 = cz_2,\ \ldots,\ x_m = cz_m}
become integral algebraic numbers (\Go{\Here-s-2-133}{\S~133}, 5). We take the coefficients $C_1, C_2, \ldots, C_m$ to be rational \emph{integers}, and form an integral function
\Weq{}{14}{\varphi(x) = ax^r+a_1x^{r-1}+\cdots+a_r}
with rational integer coefficients and the following properties:

1) The numbers $x_1, x_2, \ldots, x_m$ occur among the roots of $\varphi(x)=0$.

2) The sum
\[C_1\varphi'(x_1)+C_2\varphi'(x_2)+\cdots+C_m\varphi'(x_m) = k,\]
which by assumptions \Go{\Here-e-2-207-12}{(12)}, \Go{\Here-e-2-207-13}{(13)} is a rational integer, is nonzero.

To see that such a function $\varphi(x)$ always exists, first take a function $\chi(x)$ satisfying only condition 1) and the further condition that none of the numbers $x_1, x_2, \ldots, x_m$ is a double root of $\chi(x)$. Such a function plainly exists [for example, to form a function $\chi$, we can remove from the norm of the product $(x-x_1)(x-x_2)\cdots(x-x_m)$ the divisors it has in common with its derivatives]. If we then put
\[\varphi(x) = x^h\chi(x),\ \varphi'(x_1) = x_1^h\chi'(x_1),\ \varphi'(x_2) = x_2^h\chi'(x_2)\ldots,\]
\NFolio{2}{765}the sum
\[C_1\,\varphi'(x_1)+\cdots+C_m\,\varphi'(x_m) = C_1\,\chi'(x_1)\,x_1^h+\cdots+C_m\,\chi'(x_m)\,x_m^h\]
certainly cannot vanish for every exponent $h$, since otherwise, contrary to our assumption, $C_1\,\chi'(x_1)\ldots\Br  C_m\,\chi'(x_m)$ would all have to be zero.

Having thus established the existence of a function $\varphi(x)$ of the kind required, we apply formula \Go{\Here-e-2-205-12}{(12) of \S~205}:
\[e^x\,P = F(x) + e^{\xi}\,Q(x).
\Sic{2x423}\]

We put $x=z_1, z_2, \ldots, z_m$ in it, and denote the absolute values of $z_1, z_2, \ldots, z_m$ by $\xi_1, \xi_2, \ldots, \xi_m$.

Then by \Go{\Here-e-2-207-11}{(11)} we get
\Weq{e-2-207-15}{15}{0 = C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)+C_1\,e^{\xi_1}\,Q(z_1)+C_2\,e^{\xi_2}\,Q(z_2)+\cdots+C_m\,e^{\xi_m}\,Q(z_m),}
and if $f(x)$ is an arbitrary integral function of the $n^{\text{th}}$ degree, we have
\Weq{}{16}{F(z) = f(z)+f'(z)+\cdots+f^{(n)}(z).}

Denoting by $p$ a natural prime number that can be taken arbitrarily large, we put $x=cz$ [by \Go{\Here-e-2-207-13}{(13)}] and
\Weq{e-2-207-17}{17}{f(z) = \dfrac{\varphi(x)^{p-1}\,\varphi'(x)}{\Pi(p-1)},}
where $\varphi(x)$ is the function satisfying conditions 1), 2).

Let the arrangement in powers of $(x-x_1)$ give
\[\varphi(x)^{p-1}\,\varphi'(x) = \varphi'(x_1)^p\,(x-x_1)^{p-1}+A_p(x_1)\,(x-x_1)^p+A_{p+1}(x_1)\,(x-x_1)^{p+1}+\cdots,\]
and here $A_p(x_1), A_{p+1}(x_1), \ldots$ are integral algebraic numbers, and indeed rational functions of $x_1$. On the other hand, by Taylor's theorem,
\[f(z) = f(z_1)+(z-z_1)\,f'(z_1)+\dfrac{(z-z_1)^2}{1\cdot 2}\,f''(z_1)+\cdots,\]
and $c(z-z_1)=x-x_1$. Comparing gives
\[f(z_1)=0,\ f'(z_1)=0,\ \ldots,\ f^{(p-2)}(z_1)=0,\ f^{(p-1)}(z_1)=c^{p-1}\,\varphi'(x_1)^p,\]
\[\Tight f^{(p)}(z_1)=p\,c^p\,A_p(x_1),\ f^{(p+1)}(z_1)=p(p+1)\,c^{p+1}\,A_{p+1}(x_1),\ \ldots,\]
and hence
\[F(z_1) = c^{p-1}\,\varphi'(x_1)^p+p\,c^p\,A_p(x_1)+p(p+1)\,c^{p+1}\,A_{p+1}(x_1)+\cdots;\]
here $x_1, z_1$ can be replaced by $x_2, z_2$ or by $x_3, z_3$ and so on.

\NFolio{2}{766}Accordingly the rational integer
\[C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)\]
is congruent modulo $p$ to
\[c^{p-1}\left[C_1\,\varphi'(x_1)^p+C_2\,\varphi'(x_2)^p+\cdots+C_m\,\varphi'(x_m)^p\right].\]
Now since $C_1, C_2, \ldots, C_m$\Sic{2x424} are rational integers, we have $C_1^p\equiv C_1,\Br  C_2^p\equiv C_2,\Br  \ldots \pmod{p}$, and by the multinomial theorem we get
\[\begin{aligned}
C_1\,\varphi'(x_1)^p+C_2\,\varphi'(x_2)^p+\cdots+C_m\,\varphi'(x_m)^p &\equiv \\
\left[C_1\,\varphi'(x_1)+C_2\,\varphi'(x_2)+\cdots+C_m\,\varphi'(x_m)\right]^p &\equiv k^p \pmod{p}.
\end{aligned}\]

We therefore have the congruence
\Weq{}{18}{C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m) \equiv c^{p-1}\,k^p \pmod{p}.}

Now the numbers $c, k$ are independent of $p$, so we can take $p$ large enough that it divides neither $c$ nor $k$.

5. \emph{Then the sum $C_1\,F(z_1)+C_2\,F(z_2)+\cdots+C_m\,F(z_m)$ is a nonzero rational integer, and hence is at least 1 in absolute value.}

Now let $\varphi_1(x)$ denote the integral function obtained from $\varphi(x)$ by replacing the negative coefficients among $a, a_1, a_2, \ldots$ by their positive values. The function
\[f_1(z) = \dfrac{\varphi_1(x)^{p-1}\,\varphi_1'(x)}{\Pi(p-1)}\]
that we get from \Go{\Here-e-2-207-17}{(17)} then has only positive coefficients, and in absolute value these coefficients are \emph{certainly no smaller than the corresponding coefficients of} $f(z)$, because the coefficients of $f_1(z)$ are formed by adding the very numbers of which some are added and others subtracted to form the coefficients of $f(z)$.

From this, however, formula \Go{\Here-e-2-205-10}{(10) of \S~205} gives us, with $\xi$ denoting the absolute value of $x$, the following bound on the absolute value of $Q(z)$:
\[|Q(z)| \leqq \dfrac{\varphi_1(\xi)^{p-1}\,\varphi_1'(\xi)}{\Pi(p-1)},\]

6. \emph{and so $Q(z)$ can be made arbitrarily small for every finite $z$ by increasing $p$ sufficiently}.

\NFolio{2}{767}But 5 and 6 show that, if $p$ is large enough, equation \Go{\Here-e-2-207-15}{(15)} cannot hold. This proves 4, and with it the whole of Theorem I.

This theorem has many applications. To begin with, it gives us the transcendence of $e$ if we take $C_1, C_2, \ldots, z_1, z_2, \ldots$ to be rational integers. It also gives us the transcendence of $\pi$. For from the equation $1+e^{i\pi}=0$ it follows by I that $i\pi$ and hence $\pi$ cannot be algebraic.

It also gives the following:

\emph{For every algebraic number $x$ other than $x=0$, $X=e^x$ is a transcendental number.}

\emph{For every algebraic $X$ except $X=1$, every natural logarithm $x=\log X$ is a transcendental number.}

\emph{For every arc whose ratio $x$ to the radius can be expressed algebraically, except for $x=0$, $X=\sin x$ is a transcendental number.}

This follows by I from $2i\,X=e^{ix}-e^{-ix}$.

The same holds for the other trigonometric lines, $\cos x$, $\tg x$, and for the chord $2\sin\dfrac{x}{2}$\Sic{2x425}. To give one more example: the transcendental equation $\tg x=\alpha x$, for an algebraic $\alpha$, has only transcendental numbers as roots apart from 0.

\UnitStart{u-2-sup1}{2}{Supplement I. Irreducibility of the cyclotomic equation}{Volume II, Supplements I}
\NextFolio{2}{768}\PlainHead{Supplements.}
\SupHead{I.}{Irreducibility of the cyclotomic equation.}
The last part of \Go{\Here-s-1-134}{\S~134} of Vol. I, which deals with the irreducibility of the cyclotomic equation in the general case where the order of the root of unity is a number made up of several different primes, needs a correction. We supply it here and ask the reader to supplement the passage in question with what follows.

If we put $n=ab$, with $a$ and $b$ relatively prime, and $\varrho, \alpha, \beta$ are primitive $n^{\text{th}},\Br  a^{\text{th}},\Br  b^{\text{th}}$ roots of unity, then $\varrho=\alpha\beta$, and it was proved in the passage cited that if $\varrho$ is a root of a rational equation $\Phi(x)=0$, every primitive $a^{\text{th}}$ root of unity $\alpha$ and every primitive $b^{\text{th}}$ root of unity $\beta$ must occur in the expressions $\varrho=\alpha\beta$ for the roots of this equation. But it does not follow, as was mistakenly assumed there, that \emph{all} the primitive $n^{\text{th}}$ roots of unity occur among them, because it has not been shown that every $\alpha$ occurs in combination with every $\beta$.

To fill this gap, let us first give an entirely elementary proof.\footnote{Arndt, Crelle's Journ., vol.~56, p.~178 (1859). Lebesgue, Liouville's Journ., 2nd ser., vol.~4, p.~105 (1859).}

If $p$ is a prime number, then all the binomial coefficients for the $p^{\text{th}}$ power
\[B_h^{(p)} = \dfrac{p(p-1)\ldots(p-h+1)}{1\cdot 2\ldots h},\]
except for $B_0^{(p)}$ and $B_p^{(p)}$, are integers divisible by $p$,
\NFolio{2}{769}and consequently, if $u$, $v$ are indeterminate quantities and the \emph{congruence is taken to apply only to the coefficients}, we have
\[(u+v)^p \equiv u^p+v^p \pmod{p}.\]

If we replace $v$ in this by a sum $v+w+\cdots$, we get by complete induction (or from the multinomial theorem as well)
\[(u+v+w+\cdots)^p \equiv u^p+v^p+w^p+\cdots \pmod{p},\]
and if we apply this formula repeatedly and let $k$ stand for any positive exponent, we get
\Weq{e-2-sup1-1}{1}{(u+v+w+\cdots)^{p^k} \equiv u^{p^k}+v^{p^k}+w^{p^k}+\cdots \pmod{p}.}

Let $x$ be a variable, $a_1, a_2, \dots, a_\nu$ rational integers, and
\[f(x) = x^\nu + a_1 x^{\nu-1} + a_2 x^{\nu-2} + \cdots + a_\nu\]
an integral function of $x$ whose roots we take to be $\alpha, \beta, \gamma, \dots$, so that for the symmetric fundamental functions of $\alpha, \beta, \gamma, \dots$ we have
\[-a_1 = \sum\alpha, \quad a_2 = \sum\alpha\beta, \quad -a_3 = \sum\alpha\beta\gamma \dots.\]

We form the function
\[F(x) = x^\nu + A_1 x^{\nu-1} + A_2 x^{\nu-2} + \cdots + A_\nu,\]
whose roots are the $p^{k\,\text{th}}$ powers of the roots of $f$, that is,
\[\alpha^{p^k}, \ \beta^{p^k}, \ \gamma^{p^k}, \dots.\]
The coefficients of $F$,
\[A_1 = -\sum\alpha^{p^k}, \quad A_2 = \sum\alpha^{p^k}\beta^{p^k}, \quad A_3 = -\sum\alpha^{p^k}\beta^{p^k}\gamma^{p^k} \dots,\]
are integral symmetric functions of $\alpha, \beta, \gamma, \dots$, so they can be expressed rationally and integrally in terms of $a_1, a_2, \dots$ and are therefore integers. But the quotients
\[\frac{A_1 - a_1^{p^k}}{p}, \quad \frac{A_2 - a_2^{p^k}}{p}, \quad \frac{A_3 - a_3^{p^k}}{p}, \dots\]
are also integers by formula \Go{\Here-e-2-sup1-1}{(1)}, so Fermat's theorem gives
\Weq{e-2-sup1-2}{2}{F(x) \equiv f(x) \pmod{p}.}

We now apply these theorems to the function $f_n(x)$ whose roots are all the \emph{primitive} $n^{\text{th}}$ roots of unity $\alpha, \beta, \gamma, \dots$, and which, as was proved in \Go{\Here-s-1-133}{\S~133} of Vol. I, has integer coefficients $a_1, a_2, \dots$.

\NFolio{2}{770}If $p$ is a prime number that divides $n$, then
\Weq{e-2-sup1-3}{3}{\frac{x^n-1}{x^{\frac{n}{p}}-1} = x^{\frac{n}{p}(p-1)} + x^{\frac{n}{p}(p-2)} + \cdots + x^{\frac{n}{p}} + 1,}
and this function vanishes for $x=\alpha, \beta, \gamma, \dots$, and hence is divisible by $f_n(x)$. Let us write it $= f_n(x)\, g(x)$, where $g(x)$ is then (by Vol. I, \Go{\Here-s-1-2}{\S~2}) an integral function of $x$ with integer coefficients.

Now if
\[n = p^k n',\]
with $n'$ no longer divisible by $p$, and if $\alpha'$ is a primitive $n'^{\text{th}}$ root of unity, then
\[\alpha'^{\frac{n}{p}} = 1,\]
and consequently, on putting $x = \alpha'$ [by \Go{\Here-e-2-sup1-3}{(3)}], we get
\Weq{e-2-sup1-4}{4}{f_n(\alpha')\, g(\alpha') = p.}

From this we first derive a proof of the irreducibility of $f_n(x)$ on the assumption that $n$ is a \emph{prime power}, even though the proof given in Vol. I, \Go{\Here-s-1-134}{\S~134} is sound in this case.

Suppose $f_n(x)$ splits into two rational factors:
\Weq{e-2-sup1-5}{5}{f_n(x) = \varphi(x)\, \psi(x).}

Then all the roots of both $\varphi(x)$ and $\psi(x)$ are $n^{\text{th}}$ roots of unity, and their $n^{\text{th}}$ powers are therefore equal to 1. Now if $n = p^k$, we can derive from $\varphi(x)$ and $\psi(x)$ two integral functions $\Phi(x)$, $\Psi(x)$, whose roots are the $n^{\text{th}}$ powers of the roots of $\varphi(x)$ and $\psi(x)$ and are therefore all equal to 1. By \Go{\Here-e-2-sup1-2}{(2)} it follows that
\[\varphi(x) \equiv \Phi(x), \quad \psi(x) \equiv \Psi(x) \pmod{p},\]
from which we get, at $x = 1$,
\[\varphi(1) \equiv 0, \quad \psi(1) \equiv 0 \pmod{p}.\]
Then by \Go{\Here-e-2-sup1-5}{(5)} we have
\Weq{e-2-sup1-6}{6}{f_n(1) \equiv 0 \pmod{p^2}.}

But in this case $f_n(1) = p$ (Vol. I, \Go{\Here-s-1-133}{\S~133}, V), which contradicts formula \Go{\Here-e-2-sup1-6}{(6)}. So our assumption cannot hold, and $f_n(x)$ is irreducible.

\NFolio{2}{771}To prove irreducibility for any composite $n$, we use complete induction. We put
\[n = p^k n',\]
take $p$ to be a prime number that divides $n$ but not $n'$, and \emph{assume that the irreducibility of} $f_{n'}(x)$ \emph{has already been proved}. Now if $f_n(x)$ can be decomposed into two rational factors $\varphi(x)$, $\psi(x)$, neither of which is constant,
\Weq{e-2-sup1-7}{7}{f_n(x) = \varphi(x)\, \psi(x),}
we derive from $\varphi(x)$ the function $\Phi(x)$ whose roots are the $p^{k\,\text{th}}$ powers of the roots of $\varphi(x)$ and which satisfies the condition
\[\varphi(x) \equiv \Phi(x) \pmod{p},\]
or equivalently, if $\chi(x)$ denotes a second function with integer coefficients,
\[\varphi(x) = \Phi(x) + p\, \chi(x).\]

But the roots of $\Phi(x)$ are primitive roots of unity of order $n'$, so there must be at least one among them, $\alpha'$, for which $\Phi(\alpha')$ vanishes, and thus
\[\varphi(\alpha') = p\, \chi(\alpha')\]
holds. But because we have assumed the irreducibility of $f_{n'}(x)$, this equation must hold for \emph{all} roots of unity $\alpha'$, and for the same reason, with $\vartheta(x)$ a function with integer coefficients, we have for all $\alpha'$:
\[\psi(\alpha') = p\, \vartheta(\alpha').\]

From \Go{\Here-e-2-sup1-7}{(7)} it then follows that
\[f_n(\alpha') = p^2\, \chi(\alpha')\, \vartheta(\alpha'),\]
and from \Go{\Here-e-2-sup1-4}{(4)} that
\[1 = p\, \chi(\alpha')\, \vartheta(\alpha')\, g(\alpha').\]

But the product $\chi(x)\, \vartheta(x)\, g(x)$ is an integral function of $x$ with integer coefficients, and on division by $f_{n'}(x)$ its remainder likewise has integer coefficients and may be denoted by $\Theta(x)$. This remainder is of lower degree than $f_{n'}(x)$, and the function
\[p\, \Theta(x) - 1\]
vanishes for \emph{all the roots} of $f_{n'}(x)$. So the equation
\[p\, \Theta(x) = 1\]
must be an identity, which is plainly impossible since for an
\NFolio{2}{772}integer $x$, $\Theta(x)$ becomes an integer that, when multiplied by $p$, cannot be $= 1$.

This proves the irreducibility of $f_n(x)$ in general.

\Strich

Now that the irreducibility of the cyclotomic equation $f_n(x) = 0$ has been proved in general in this way, it follows, as in \Go{\Here-s-1-134}{\S~134} of Vol. I, that it remains irreducible even when an arbitrary root of unity of order relatively prime to $n$ is adjoined.

Kronecker takes, in a sense, the reverse route\footnote{Mém. sur les facteurs irréd. de l'expression $(x^n-1)$. Liouville's Journal, vol.~19 (1854). Dedekind gave a simple proof of the irreducibility of the general cyclotomic equation based on the theory of higher congruences [Crelle's Journal für Mathematik, vol.~58 (1859)].}.

He first proves, on the assumption that $n$ is a power of a prime number $p$, the irreducibility of $f_n(x)$ after adjoining a root of unity whose order is not divisible by $p$, and from this derives the general proof of irreducibility, as we will now briefly show.

\Strich

Let
\[n = p^k\]
now be a power of a prime number $p$, and let
\Weq{e-2-sup1-8}{8}{f_n(x) = x^{p^{k-1}(p-1)} + x^{p^{k-1}(p-2)} + \cdots + x^{p^{k-1}} + 1}
be the function whose roots are the primitive $n^{\text{th}}$ roots of unity. Let $\alpha$ also be any root of unity whose order $m$ is not divisible by $p$, and $\nu$ the degree of the field $R(\alpha)$. We are to prove \emph{that $f_n(x)$ is irreducible in the field $R(\alpha)$}.

Each number of the field $R(\alpha)$ can be written in one and only one way in the form
\Weq{e-2-sup1-9}{9}{\varphi(\alpha) = m_0 + m_1 \alpha + \cdots + m_{\nu-1} \alpha^{\nu-1},}
where $m_0, m_1, \dots, m_{\nu-1}$ are rational numerical coefficients.

If $\chi(x) = 0$ is the rational equation of lowest degree having $\alpha$ as a root, and
\Weq{}{10}{\chi(x) = x^\nu + c_1 x^{\nu-1} + \cdots + c_{\nu-1} x + c_\nu,}
\NFolio{2}{773}then $c_1, c_2, \ldots$ are \emph{integers}, since $\chi(x)$ must be a divisor of $x^m - 1$ (by Gauss's theorem, Vol. I, \Go{\Here-s-1-2}{\S~2}).

It follows that, when $\varphi(x)$ denotes an integral function of $x$ with rational integer coefficients, even if the degree of $\varphi(x)$ is originally greater than $\nu$, the coefficients $m_0, m_1, \ldots, m_{\nu-1}$ in \Go{\Here-e-2-sup1-9}{(9)} are integers; for we find these coefficients by taking the remainder on division of $\varphi(x)$ by $\chi(x)$.

Suppose now that $f_n(x)$ can be decomposed in the field $R(\alpha)$ and that, accordingly,
\Weq{e-2-sup1-11}{11}{f_n(x) = \varphi(x,\alpha)\ \psi(x,\alpha),}
where $\varphi(x,\alpha)$ and $\psi(x,\alpha)$ are two integral functions of $x$, neither constant, whose coefficients lie in $R(\alpha)$. Putting $x=1$, we get from \Go{\Here-e-2-sup1-8}{(8)} and \Go{\Here-e-2-sup1-11}{(11)}
\Weq{e-2-sup1-12}{12}{p = \varphi(1,\alpha)\ \psi(1,\alpha),}
where $\varphi(1,\alpha)$, $\psi(1,\alpha)$, as numbers of the field $R(\alpha)$, can be written in the form \Go{\Here-e-2-sup1-9}{(9)}. If we denote the least common denominators of these two representations by $a$ and $b$, we get
\Weq{e-2-sup1-13}{13}{\begin{aligned}
a\,\varphi(1,\alpha) &= a_0 + a_1\alpha + a_2\alpha^2 + \cdots + a_{\nu-1}\alpha^{\nu-1} = A(\alpha)\\
b\,\psi(1,\alpha) &= b_0 + b_1\alpha + b_2\alpha^2 + \cdots + b_{\nu-1}\alpha^{\nu-1} = B(\alpha),
\end{aligned}}
where $a, a_0, a_1, \ldots, a_{\nu-1}$ are integers with no common divisor and $A$ is a function symbol. The same holds for $b, b_0, b_1, \ldots, b_{\nu-1}$ and $B$.

The roots of the equation $\varphi(x,\alpha) = 0$ are among the primitive $n^{\text{th}}$ roots of unity, and all of these are powers of one of them, $r$. Accordingly, there are certain powers $r^h, r^{h'}, r^{h''}, \ldots$ such that
\[\varphi(x,\alpha) = (x - r^h)(x - r^{h'})(x - r^{h''}) \ldots,\]
and hence by \Go{\Here-e-2-sup1-13}{(13)},
\[A(\alpha) = a(1 - r^h)(1 - r^{h'})(1 - r^{h''}) \ldots.\]

If we take its $n^{\text{th}}$ power, it follows from \Go{\Here-e-2-sup1-1}{(1)}, using the equation $r^n = 1$, that
\[[A(\alpha)]^n = p\,\chi(r),\]
where $\chi(x)$ denotes an integral function of the variable $x$ with integer coefficients.

\NFolio{2}{774}Now with $t$ a variable we put
\[\begin{aligned}
{}[t - \chi(1)][t - \chi(r)] \ldots [t - \chi(r^{n-1})] &= \\
t^n + A_1t^{n-1} + A_2t^{n-2} + \cdots + A_n, &
\end{aligned}\]
where the coefficients $A_1, A_2, \ldots, A_n$, being integral symmetric functions of the $n$ quantities $\chi(1),\Br  \chi(r),\Br  \ldots,\Br  \chi(r^{n-1})$, are rational integers. But if we put
\[t = \chi(r) = \dfrac{[A(\alpha)]^n}{p}\]
in this, the left-hand side vanishes, and multiplying by $p^n$ gives
\Weq{e-2-sup1-14}{14}{[A(\alpha)]^{n^2} = p\,C(\alpha),}
where $C(\alpha)$ denotes a number of the form \Go{\Here-e-2-sup1-9}{(9)} with \emph{integer coefficients}.

If we raise formula \Go{\Here-e-2-sup1-14}{(14)} repeatedly to the $p^{\text{th}}$ power and apply theorem \Go{\Here-e-2-sup1-1}{(1)}, it follows for every power not less than $n^2$ that
\Weq{e-2-sup1-15}{15}{A(\alpha^{p^\lambda}) = p\,\xi(\alpha),}
where the integral function $\xi(\alpha)$ likewise has integer coefficients.

Here we can take $\lambda$ to be divisible by $\varphi(m)$, and then, since $m$ is not divisible by $p$, by Fermat's generalized theorem (Vol. II, \Go{\Here-s-2-14}{\S~14}) we have
\[p^\lambda \equiv 1 \pmod{m}, \quad \alpha^{p^\lambda} = \alpha,\]
so that from \Go{\Here-e-2-sup1-15}{(15)}\Sic{2x426} it follows that
\Weq{}{16}{A(\alpha) = p\,\xi(\alpha).}

So in \Go{\Here-e-2-sup1-13}{(13)} the coefficients $a_0, a_1, \ldots, a_{\nu-1}$ are all divisible by $p$, and $a$ is consequently not divisible by $p$. In the same way we show that $b_0, b_1, \ldots, b_{\nu-1}$ are divisible by $p$, while $b$ is not divisible by $p$.

Accordingly, putting $A(\alpha)B(\alpha) = p^2\Theta(\alpha)$, we get from \Go{\Here-e-2-sup1-12}{(12)}
\Weq{e-2-sup1-17}{17}{ab = p\,\Theta(\alpha),}
where $\Theta(\alpha)$ is a function of $\alpha$ of the form \Go{\Here-e-2-sup1-9}{(9)} with integer coefficients. But equation \Go{\Here-e-2-sup1-17}{(17)}, since it is of at most the $(\nu-1)^{\text{th}}$ degree, would have to be an identity in $\alpha$, and $ab$ would have to be divisible by $p$, which is impossible.

\NFolio{2}{775}It follows that our assumption that $f_n(x)$ can be decomposed into two factors in the field $R(\alpha)$ as in formula \Go{\Here-e-2-sup1-11}{(11)} cannot hold.

\Strich

This gives us another general proof that the equation whose roots are all the primitive $m^{\text{th}}$ roots of unity, and whose degree is $\varphi(m)$, is irreducible, even when $m$ is an arbitrary composite number. This is equivalent to the following theorem:

\emph{If an integral function $\varphi(x)$ with rational coefficients vanishes when a primitive $m^{\text{th}}$ root of unity is substituted for $x$, it also vanishes when any other primitive $m^{\text{th}}$ root of unity is substituted for $x$}.

If $m$ is a prime power, the theorem has already been proved above. We therefore use complete induction, taking it as proved for $m^{\text{th}}$ roots of unity and deriving it for $mn^{\text{th}}$ roots of unity, where $n = p^k$ and $p$ is a prime number not dividing $m$.

Every $mn^{\text{th}}$ root of unity $\beta$ can be written in the form
\[\beta = \alpha r,\]
where $\alpha$ is an $m^{\text{th}}$ and $r$ an $n^{\text{th}}$ root of unity. What we have to prove can be stated as follows: if $\beta$ is a root of a rational equation $\Phi(x)=0$\Sic{2x427}, then all the other primitive roots of unity of order $mn$ must also be roots of this equation.

If, as above, $f_n(x) = 0$ is the equation whose roots are the quantities $r$, then, as we have proved, $f_n(x)$ cannot be decomposed into rational factors, not even into factors that depend rationally on $\alpha$. So the function $f_n(\alpha^{-1}x)$, which vanishes at $x = \beta$, cannot be decomposed into rational factors either, because a decomposition of the form
\[f_n(\alpha^{-1}x) = \varphi(x,\alpha)\ \psi(x,\alpha)\]
would imply
\[f_n(x) = \varphi(\alpha x,\alpha)\ \psi(\alpha x,\alpha),\]
which cannot hold. Since, then, $f_n(\alpha^{-1}x)$ has a root
\NFolio{2}{776}in common with $\Phi(x)$, $\Phi(x)$ must be divisible by $f_n(\alpha^{-1}x)$, and we can therefore put, for an indeterminate $x$,
\Weq{e-2-sup1-18}{18}{\Phi(x) = f_n(\alpha^{-1}x)\ \Psi(x,\alpha),}
where $\Psi(x,\alpha)$ is an integral rational function of $x$.

If $\alpha, \alpha_1, \alpha_2, \ldots$ are all the primitive $m^{\text{th}}$ roots of unity, which, as we have assumed, are roots of an \emph{irreducible} rational equation
\[F_m(x) = 0,\]
then under this assumption we can replace $\alpha$ in identity \Go{\Here-e-2-sup1-18}{(18)} by any of the others $\alpha_1, \alpha_2, \ldots$, and it follows that $\Phi(x)$ is divisible by each of the factors
\[f_n(\alpha^{-1}x),\ f_n(\alpha_1^{-1}x),\ f_n(\alpha_2^{-1}x) \ldots.\]
But no two of these factors can have a common divisor. For if, say,
\[f_n(\alpha^{-1}x) = 0,\ f_n(\alpha_1^{-1}x) = 0\]
had a common root $x$, there would have to be two primitive $n^{\text{th}}$ roots of unity $r, r_1$ such that
\[x = \alpha r = \alpha_1 r_1;\]
so we would have $\alpha^n = \alpha_1^n$, and hence, since $n$ is relatively prime to $m$, $\alpha = \alpha_1$.

Accordingly $\Phi(x)$ is divisible by the product
\[F_{mn}(x) = f_n(\alpha^{-1}x)\ f_n(\alpha_1^{-1}x)\ f_n(\alpha_2^{-1}x) \ldots,\]
whose roots are all the $\beta$, and so this function too is irreducible, as we were to prove.

\UnitStart{u-2-sup2}{2}{Supplement II. The irreducibility of the cyclotomic equation and the theorem on the primes contained in a linear form}{Volume II, Supplements II}
\NextFolio{2}{777}\SupHead{II.}{The irreducibility of the cyclotomic equation and the theorem on the primes contained in a linear form.}
In the first supplement, which is meant as an addition to Vol. I, we deliberately made no use of the theory of integral algebraic numbers. To conclude, we give another proof of the irreducibility of the cyclotomic equation on different foundations, namely the theorems on the class number (\Go{\Here-s-2-192}{\S~192}), a proof remarkable for the generalizations it allows.

Let $m$ be any natural number, and let $n$ run through the system of positive numbers coprime to $m$; among them there are
\Weq{}{1}{\varphi(m) = \mu,}
that are less than $m$, and we denote these by $a$.

If we collect all numbers $n$ congruent to one $a$ modulo $m$ in a class $A$, we get $\mu$ number classes:
\Weq{e-2-sup2-2}{2}{A_1, A_2, \ldots, A_\mu,}
which under composition by multiplication form an Abelian group of the $\mu^{\text{th}}$ order, $\mathfrak{N}$. This group was already considered in \Go{\Here-s-2-16}{\S~16} of this volume.

We denote the $\mu$ characters of this group by
\Weq{}{3}{\chi_1, \chi_2, \ldots, \chi_\mu,}
and, with $\chi$ any one of these characters and $n$ a number of the class $A$, put
\Weq{}{4}{\chi(A) = \chi(n).}

These characters, which are specified more precisely in \Go{\Here-s-2-16}{\S~16}, are all $\mu^{\text{th}}$ roots of unity.

\NFolio{2}{778}But we do not need to use the particular expressions for these characters here. Instead, we rely on the following theorem, which holds for all Abelian groups:

1. \emph{If $A$ is an element of the $f^{\text{th}}$ order in an Abelian group of the $\mu^{\text{th}}$ order, and if $\mu = ef$, then all $\chi_i(A)$ are $f^{\text{th}}$ roots of unity, and among them each $f^{\text{th}}$ root of unity occurs exactly $e$ times.}

The theorem is implicit in theorem 7 of \Go{\Here-s-2-12}{\S~12} of this volume. For if we apply that theorem to the group
\[T = 1, A, A^2, \ldots, A^{f-1},\]
whose index in $\mathfrak{N}$ is $e$, it follows that there is a group $\Xi$ of $e$ characters $\xi$ that satisfy the conditions
\[\xi(A) = 1.\]

If, then, we decompose the group $X$ of the characters $\chi$ into the cosets
\[\Xi_1, \Xi_2, \ldots, \Xi_f,\]
then $\chi_1(A)$ and $\chi_2(A)$ are equal or distinct according as $\chi_1$ and $\chi_2$ occur in the same or in different cosets. Moreover, since $\chi(A)^f = \chi(A^f) = 1$, all the $\chi(A)$ are roots of unity of degree $f$, and there are only $f$ distinct such roots; this proves our theorem.

If $n$ belongs to the class $A$, then the order $f$ of $A$ is the exponent to which $n$ \emph{belongs} modulo $m$, that is, the least positive exponent for which
\Weq{}{5}{n^f \equiv 1 \pmod{m}}
holds. So if $n$ belongs to the exponent $f$, all the $\chi_i(n)$ are $f^{\text{th}}$ roots of unity, and each $f^{\text{th}}$ root of unity occurs among them $e$ times.

If $a$ denotes any of the $\varphi(m)$ residues of the numbers $n$, then the form
\Weq{}{6}{\mu_x = mx + a - m}
contains every number of the number class \Go{\Here-e-2-sup2-2}{(2)} represented by $a$. If by $a$ we mean the least positive residue, we get the totality of the numbers in this class by letting $x$ run through all positive integer values.

\NFolio{2}{779}Now
\[\frac{\mu_x}{m} - x = \frac{a-m}{m},\]
and so we can apply to the quantities $\mu_x$ theorem 6 of \Go{\Here-s-2-191}{\S~191}, in which we put $n = x$, $\gamma = 1:m$, $c_n = (a-m):m$. Thus
\Weq{}{7}{A(s) = \sum\limits_{0,\,\infty}^{x} \frac{1}{(mx+a)^s}
= \sum\limits_{1,\,\infty}^{x} \frac{1}{(mx+a-m)^s},}
as long as $s > 1$, is a continuous function of $s$, and
\Weq{e-2-sup2-8}{8}{A(s) = \frac{1}{m(s-1)} + C(s),}
where $C(s)$ remains finite at $s=1$\footnote{Using known theorems about $\Gamma$ functions, we find by \Go{\Here-e-2-191-20}{\S~191, (20)}:
\[C(1) = -\frac{1}{m} \left[\frac{\Gamma'\left(\frac{a}{m}\right)}{\Gamma\left(\frac{a}{m}\right)} + \log m\right].
\Sic{2x428}\]}.

We now let $A$ run through all the classes \Go{\Here-e-2-sup2-2}{(2)}, let $\chi$ denote any one of the characters of the group $\mathfrak{N}$, and put
\Weq{}{9}{Q(s) = \sum\limits^{A} \chi(A)\, A(s),}
or, what amounts to the same thing,
\Weq{}{10}{Q(s) = \sum\limits^{n} \frac{\chi(n)}{n^s},}
where the sum extends over all the numbers $n$. There are as many of these sums $Q$ as there are characters, that is, $= \varphi(m)$. When we need to distinguish them, we denote them by
\[Q_1, Q_2, \ldots, Q_\mu.\]

One of them, $Q_1$, corresponds to the principal character and has the expression
\[Q_1(s) = \sum\limits^{n} \frac{1}{n^s}.\]

Now we have [\Go{\Here-e-2-11-21}{\S~11, (21)}]
\[\sum\limits^{A} \chi(A) = \mu \ \text{or} = 0,\]
according as $\chi$ is the principal character or not. From \Go{\Here-e-2-sup2-8}{(8)} we also get
\NFolio{2}{780}\[Q(s) = \frac{1}{m(s-1)} \sum\limits^{A} \chi(A) + \sum\limits^{A} \chi(A)\, C(s),\]
and from it the following theorem:

2. \emph{The sums $Q_2, \ldots, Q_\mu$ take finite values at $s=1$;} $Q_1$ \emph{becomes infinite, and in fact we have}
\[\Lim\limits_{s=1} (s-1)\, Q_1(s) = \frac{\mu}{m}.\]

To rewrite the sums $Q(s)$, we let $p$ denote each prime number not dividing $m$ and multiply together all the infinite series of the form
\[1 + \frac{\chi(p)}{p^s} + \frac{\chi(p^2)}{p^{2s}} + \cdots
= \frac{1}{1 - \chi(p)\, p^{-s}}.\]
This gives us [cf. \Go{\Here-e-2-192-8}{\S~192, (8)}]:
\Weq{e-2-sup2-11}{11}{Q(s) = \prod\limits^{p} \frac{1}{1 - \chi(p)\, p^{-s}}.}

Now if $p$ belongs to the exponent $f$, that is, if $f$ is the least positive number satisfying the congruence
\Weq{}{12}{p^f \equiv 1 \pmod{m},}
and $\mu = ef$, then each $f^{\text{th}}$ root of unity occurs exactly $e$ times among the $\chi(p)$, and so (for a variable $x$)
\[\prod\limits^{\chi} [1 - \chi(p)\, x] = (1 - x^f)^e.\]
Thus \Go{\Here-e-2-sup2-11}{(11)} gives
\Weq{e-2-sup2-13}{13}{Q_1 Q_2 \ldots Q_\mu = \prod\limits^{p} \frac{1}{(1-p^{-fs})^e}.}

Without assuming the irreducibility of the cyclotomic equation, we now introduce the cyclotomic field $\Omega_m$, whose as yet unknown degree we denote by $\nu$. But since the primitive $m^{\text{th}}$ root of unity $r$ satisfies a rational equation of the $\mu^{\text{th}}$ degree, we have
\Weq{e-2-sup2-14}{14}{\nu \leqq \mu.}

The numbers $\omega$ of the field $\Omega_m$ can all be written in the form
\Weq{e-2-sup2-15}{15}{a\omega = a_0 + a_1 r + \cdots + a_{\nu-1} r^{\nu-1}}
with rational integer coefficients $a, a_0, a_1, \ldots, a_{\nu-1}$\Sic{2x429}, and if $\omega$ is an \emph{integer} of the field, we can take $a$ to be a fixed integer whose precise value we need not
\NFolio{2}{781}know. Its value is the square root of the quotient of the discriminants
\[\Delta (1, r, r^2, \ldots, r^{\nu-1}) : \Delta (\omega_1, \omega_2, \ldots, \omega_\nu),\]
where $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_\nu$ form a minimal basis (\Go{\Here-s-2-144}{\S~144}, 145).

We exclude from the system of primes $p$ all primes dividing the discriminant of the cyclotomic equation and all primes dividing $m$ or $a$, of which there are certainly only finitely many, and denote by $\mathfrak{p}$ a prime ideal dividing $p$. Then the congruence
\[r^p \equiv r \pmod{\mathfrak{p}}\]
holds if and only if
\Weq{}{16}{p \equiv 1 \pmod{m}}
holds, that is, when $p$ belongs to the exponent 1, and so when $r^p = r$; and under the same condition we therefore also have, by \Go{\Here-e-2-sup2-15}{(15)}, for every integer $\omega$ in $\Omega_m$,
\[\omega^p \equiv \omega \pmod{\mathfrak{p}}.\]

But by \Go{\Here-s-2-162}{\S~162} this is the necessary and sufficient condition for the prime number $p$, which does not divide the discriminant of $\Omega_m$, to split wholly into prime ideals of the first degree.

If, then, we denote by
\[P_f(s) = \prod (1 - p^{-sf})\]
the product taken over all prime numbers $p$ that belong to the exponent $f$, it follows from \Go{\Here-s-2-192}{\S~192} that, if $f>1$, $P_f(1)$ is finite and nonzero, and that
\Weq{e-2-sup2-17}{17}{\dfrac{s-1}{P_1(s)^{\nu}},}
\emph{at} $s=1$, \emph{is finite and nonzero.}

Now by \Go{\Here-e-2-sup2-13}{(13)}, if $S$ denotes the \emph{finite} product $\prod(1-p^{-sf})^{-e}$ taken over the \emph{excluded} prime numbers $p$, we have
\[Q_1 Q_2 \ldots Q_\mu = S \prod\limits^{f} \frac{1}{P_f(s)^{e}};\]
and since $e = \mu$ for $f = 1$, it follows from \Go{\Here-e-2-sup2-17}{(17)} that
\Weq{e-2-sup2-18}{18}{(s-1)^{\frac{\mu}{\nu}} Q_1 Q_2 \ldots Q_\mu,}
\emph{at} $s = 1$, \emph{is finite and nonzero.}

\NFolio{2}{782}On the other hand, by 2,
\Weq{e-2-sup2-19}{19}{(s-1) Q_1 Q_2 \ldots Q_\mu}
is finite at $s = 1$. So if we divide \Go{\Here-e-2-sup2-19}{(19)} by \Go{\Here-e-2-sup2-18}{(18)}, we get
\[(s-1)^{1-\frac{\mu}{\nu}} \text{ finite for } s = 1 ,\]
that is,
\Weq{}{20}{\nu \geqq \mu.}

Together with \Go{\Here-e-2-sup2-14}{(14)}, this gives $\nu = \mu$, which proves the following theorem:

3. \emph{The degree of the cyclotomic field $\Omega_m$ is equal to $\varphi(m)$, so the cyclotomic equation of the $\varphi(m)^{\text{th}}$ degree, whose roots are the primitive $m^{\text{th}}$ roots of unity, is irreducible.}

But this argument does us another important service: it gives us the proof of the famous theorem \emph{that every arithmetic progression whose common difference and first term are natural numbers with no common divisor contains infinitely many primes}\footnote{The first complete and general proof was given by Dirichlet (Abhandlungen der Berl. Akademie for 1837. Gesammelte Werke No.~XXI). Dedekind pointed out how much this proof can be simplified by using Kummer's formulas for the class number in cyclotomic fields (Vorlesungen über Zahlentheorie, 3rd ed., p.~596).}.

It now follows from \Go{\Here-e-2-sup2-18}{(18)} that the product
\[(s-1) Q_1 Q_2 \ldots Q_\mu\]
has a finite and nonzero value at $s = 1$, and since by 2 none of the factors is infinite, it follows that:

4. \emph{The sums}
\[(s-1) Q_1(s), Q_2(s), \ldots, Q_\mu(s)\]
\emph{have finite and nonzero values at $s = 1$.}

If we apply the formula
\[-\log \left[1 - \chi(p) p^{-s}\right] = \frac{\chi(p)}{p^s} + \frac{1}{2} \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3} \frac{\chi(p^3)}{p^{3s}} + \cdots
\Sic{2x430}\]
\NFolio{2}{783}(in which the imaginary part of the logarithm is to be taken between $\pm \pi i$) to all the factors of \Go{\Here-e-2-sup2-11}{(11)}, then, if the imaginary part of $\log Q(s)$ is chosen suitably, it follows that
\Weq{e-2-sup2-21}{21}{\log Q(s) = \sum \frac{\chi(p)}{p^s} + \frac{1}{2}\sum \frac{\chi(p^2)}{p^{2s}} + \frac{1}{3}\sum \frac{\chi(p^3)}{p^{3s}} + \cdots.}

Now if $A$ is any of the classes \Go{\Here-e-2-sup2-2}{(2)} and $a$ denotes a number from $A$, we have, by \Go{\Here-e-2-11-6}{\S~11, (6)} of this volume,
\Weq{}{22}{\sum\limits^{\chi} \chi(A) \chi(n) = \sum \chi(an) = \mu \text{ or } = 0,}
according as $an \equiv 1$ or not $\equiv 1$ modulo $m$, that is, according as $n$ is or is not in the class $A^{-1}$. So if we multiply formula \Go{\Here-e-2-sup2-21}{(21)} by $\chi(A)$ and sum over $\chi$, it follows that
\Weq{e-2-sup2-23}{23}{\frac{1}{\mu} \sum\limits^{\chi} \chi(A) \log Q(s) = \sum \frac{1}{p^s} + \frac{1}{2}\sum \frac{1}{p^{2s}} + \frac{1}{3}\sum \frac{1}{p^{3s}} + \cdots,}
where on the right the first, second, third, \ldots{} sums are taken over all prime numbers $p$ whose first, second, third, \ldots{} powers belong to $A^{-1}$.

The second part of this sum
\[R(s) = \frac{1}{2}\sum \frac{1}{p^{2s}} + \frac{1}{3}\sum \frac{1}{p^{3s}} + \cdots\]
is increased if we extend each of its component sums to \emph{all} prime numbers $p$, and therefore
\[R(s) < \frac{1}{2}\sum \left(\frac{1}{p^{2s}} + \frac{1}{p^{3s}} + \cdots\right) = \frac{1}{2}\sum \frac{1}{p^s (p^s - 1)},\]
and so certainly
\[R(s) < \frac{1}{2} \sum\limits_{2,\,\infty}^{n} \frac{1}{n^{2s} (1 - n^{-s})},\]
or, since $1 - n^{-s} > \frac{1}{2}$,
\[R(s) < \sum\limits_{2,\,\infty}^{n} \frac{1}{n^{2s}}.\]
From this we conclude that $R$ remains finite at $s = 1$ (\Go{\Here-s-2-191}{\S~191}, 2).

If we now take formula \Go{\Here-e-2-sup2-23}{(23)},
\[\frac{1}{\mu} \sum\limits^{\chi} \chi(A) \log Q(s) = \sum \frac{1}{p^s} + R(s),\]
\NFolio{2}{784}and let $s$ tend to 1, then by 4, $\log Q_1(s)$ becomes infinite, while the other terms on the left, $\log Q_2(s), \ldots \log Q_\mu(s)$, remain finite. Since $R(s)$ also remains finite, the sum $\sum p^{-s}$ must become infinite, and this is surely possible only if the sum has infinitely many terms. This proves:

5. \emph{There are infinitely many prime numbers in each of the number classes $A$ (modulo $m$).}

We can also put it this way: the linear form $mx + a$, in which $m$ and $a$ are integers with no common divisor, represents a prime number for infinitely many integer values of $x$.

\UnitStart{u-2-index}{2}{Index}{Volume II, Index}
\PlainHead{Index.}
\IndexNote{(The Roman numerals denote the volume, the Arabic numerals the page.)}
\IndexPages{\FolioSpan{2}{785}{794}\FolioTarget{2}{785}\FolioTarget{2}{786}\FolioTarget{2}{787}\FolioTarget{2}{788}\FolioTarget{2}{789}\FolioTarget{2}{790}\FolioTarget{2}{791}\FolioTarget{2}{792}\FolioTarget{2}{793}\FolioTarget{2}{794}The entries are arranged by the English words. In the print they stand in the order of the German.}
\begin{IndexColumns}
\IndexLetter{A}
\IndexLine{0}{Abelian equations I, \Go{\Here-f-1-533}{533}.}
\IndexLine{2}{---~--- cubic II, \Go{\Here-f-2-107}{107}.}
\IndexLine{2}{---~--- biquadratic II, \Go{\Here-f-2-110}{110}.}
\IndexLine{1}{--- groups I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-536}{536}; II, \Go{\Here-f-2-6}{6}, \Go{\Here-f-2-32}{32}.}
\IndexLine{1}{--- fields II, \Go{\Here-f-2-588}{588}, \Go{\Here-f-2-648}{648}.}
\IndexLine{0}{Absolute norm II, \Go{\Here-f-2-502}{502}, \Go{\Here-f-2-536}{536}.}
\IndexLine{0}{Absolute value of an imaginary number I, \Go{\Here-f-1-18}{18}.}
\IndexLine{2}{---~--- of a functional II, \Go{\Here-f-2-501}{501}.}
\IndexLine{0}{Addition I, \Go{\Here-f-1-14}{14}.}
\IndexLine{0}{Adjunction I, \Go{\Here-f-1-451}{451}.}
\IndexLine{0}{Affect I, \Go{\Here-f-1-480}{480}.}
\IndexLine{0}{Algebraic functions II, \Go{\Here-f-2-526}{526}.}
\IndexLine{1}{--- fields I, \Go{\Here-f-1-455}{455}; II, \Go{\Here-f-2-527}{527}.}
\IndexLine{1}{--- numbers II, \Go{\Here-f-2-489}{489}.}
\IndexLine{0}{Algorithm of the greatest common divisor for numbers I, \Go{\Here-f-1-2}{2}.}
\IndexLine{1}{--- for integral functions I, \Go{\Here-f-1-34}{34}.}
\IndexLine{0}{Alternating group I, \Go{\Here-f-1-496}{496}, \Go{\Here-f-1-600}{600}.}
\IndexLine{2}{---~--- of five digits II, \Go{\Here-f-2-138}{138}, \Go{\Here-f-2-230}{230}.}
\IndexLine{1}{--- function I, \Go{\Here-f-1-496}{496}.}
\IndexLine{0}{Arithmetic sequences I, \Go{\Here-f-1-47}{47}.}
\IndexLine{0}{Aronhold systems of double tangents II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Associated functionals II, \Go{\Here-f-2-510}{510}.}
\IndexLine{0}{Associated numbers I, \Go{\Here-f-1-586}{586}.}
\IndexLine{0}{Axes of a ternary substitution group II, \Go{\Here-f-2-438}{438}.}
\IndexLetter{B}
\IndexLine{0}{Base of the natural system of logarithms II, \Go{\Here-f-2-752}{752}.}
\IndexLine{0}{Bases of the functionals II, \Go{\Here-f-2-532}{532}, \Go{\Here-f-2-581}{581}.}
\IndexLine{1}{--- of the ideals II, \Go{\Here-f-2-550}{550}.}
\IndexLine{0}{Basis form of a functional II, \Go{\Here-f-2-535}{535}.}
\IndexLine{3}{---~---~--- of $\mathfrak{o}$ II, \Go{\Here-f-2-535}{535}.}
\IndexLine{3}{---~---~--- in the quadratic field II, \Go{\Here-f-2-604}{604}, \Go{\Here-f-2-608}{608}.}
\IndexLine{0}{Basis of an Abelian group II, \Go{\Here-f-2-33}{33}.}
\IndexLine{1}{--- of an algebraic field II, \Go{\Here-f-2-528}{528}.}
\IndexLine{0}{Bernoulli's method of approximation for solving equations I, \Go{\Here-f-1-341}{341}.}
\IndexLine{0}{Bertrand's theorem on the bounds for the index of permutation groups II, \Go{\Here-f-2-143}{143}.}
\IndexLine{0}{Bezoutiant I, \Go{\Here-f-1-225}{225}, \Go{\Here-f-1-265}{265}.}
\IndexLine{1}{--- and the reality of the roots I, \Go{\Here-f-1-252}{252}.}
\IndexLine{0}{\emph{Bézout}'s theorem I, \Go{\Here-f-1-161}{161}.}
\IndexLine{0}{Binary forms I, \Go{\Here-f-1-189}{189}.}
\IndexLine{1}{--- linear substitution II, \Go{\Here-f-2-191}{191}.}
\IndexLine{0}{Binomial coefficients I, \Go{\Here-f-1-42}{42}.}
\IndexLine{0}{Binomial theorem I, \Go{\Here-f-1-42}{42}.}
\IndexLine{0}{Biquadratic Abelian equations II, \Go{\Here-f-2-110}{110}.}
\IndexLine{0}{Biquadratic forms I, \Go{\Here-f-1-199}{199}.}
\IndexLine{1}{--- equations I, \Go{\Here-f-1-119}{119}, \Go{\Here-f-1-201}{201}, \Go{\Here-f-1-528}{528}; II, \Go{\Here-f-2-319}{319}.}
\IndexLine{1}{--- cyclotomic fields II, \Go{\Here-f-2-101}{101}.}
\IndexLine{0}{Bounds I, \Go{\Here-f-1-121}{121}.}
\IndexLine{0}{Bring-Jerrard form of the equation of the fifth degree I, \Go{\Here-f-1-176}{176}, \Go{\Here-f-1-233}{233}.}
\IndexLine{0}{Brioschi normal form of the equation of the fifth degree I, \Go{\Here-f-1-236}{236}.}
\IndexLine{0}{Budan-Fourier theorem I, \Go{\Here-f-1-299}{299}.}
\IndexLetter{C}
\IndexLine{0}{Calculation with integral functions I, \Go{\Here-f-1-24}{24}.}
\IndexLine{1}{--- with numbers I, \Go{\Here-f-1-14}{14}.}
\IndexLine{0}{Canonical form of the ternary cubic form II, \Go{\Here-f-2-332}{332}.}
\IndexLine{0}{Cardano formula I, \Go{\Here-f-1-116}{116}.}
\IndexLine{0}{Casus irreducibilis of the cubic equations I, \Go{\Here-f-1-608}{608}.}
\IndexLine{0}{Cayley expression of the Cardano formula I, \Go{\Here-f-1-118}{118}.}
\IndexLine{0}{Chains of principal subdeterminants I, \Go{\Here-f-1-257}{257}.}
\IndexLine{1}{--- Sturm I, \Go{\Here-f-1-272}{272}.}
\IndexLine{0}{Change of sign and succession of signs I, \Go{\Here-f-1-262}{262}.}
\IndexLine{0}{Change of sign of integral functions I, \Go{\Here-f-1-107}{107}.}
\IndexLine{0}{Characteristic of a system of functions I, \Go{\Here-f-1-285}{285}.}
\IndexLine{0}{Characters of an Abelian group II, \Go{\Here-f-2-44}{44}.}
\IndexLine{0}{Class number factor $A$ II, \Go{\Here-f-2-722}{722}.}
\IndexLine{1}{--- $B$ II, \Go{\Here-f-2-726}{726}.}
\IndexLine{0}{Class number factors II, \Go{\Here-f-2-716}{716}.}
\IndexLine{0}{Class number formula II, \Go{\Here-f-2-702}{702}.}
\IndexLine{1}{--- in the cyclotomic field II, \Go{\Here-f-2-705}{705}.}
\IndexLine{1}{--- in the real cyclotomic field II, \Go{\Here-f-2-711}{711}.}
\IndexLine{1}{--- in the field of the $2^{\varkappa}$th roots of unity II, \Go{\Here-f-2-719}{719}.}
\IndexLine{0}{Class number of an algebraic field II, \Go{\Here-f-2-554}{554}.}
\IndexLine{1}{--- in the field of the eighth roots of unity II, \Go{\Here-f-2-717}{717}.}
\IndexLine{0}{Classes of functionals II, \Go{\Here-f-2-553}{553}.}
\IndexLine{2}{---~--- ideals II, \Go{\Here-f-2-553}{553}.}
\IndexLine{2}{---~--- quadratic forms I, \Go{\Here-f-1-400}{400}.}
\IndexLine{2}{---~--- quadratic irrational numbers I, \Go{\Here-f-1-383}{383}.}
\IndexLine{0}{Commutative groups I, \Go{\Here-f-1-476}{476}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{0}{Commutative normal divisors of a metacyclic group II, \Go{\Here-f-2-27}{27}.}
\IndexLine{0}{Complete quotients of a continued fraction I, \Go{\Here-f-1-361}{361}.}
\IndexLine{0}{Complete system of residues I, \Go{\Here-f-1-359}{359}; II, \Go{\Here-f-2-541}{541}.}
\IndexLine{0}{Complete systems of double tangents II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Complex pairs, complex triples II, \Go{\Here-f-2-363}{363}.}
\IndexLine{0}{Complex roots (enclosing them) I, \Go{\Here-f-1-292}{292}.}
\IndexLine{1}{--- numbers I, \Go{\Here-f-1-18}{18}.}
\IndexLine{2}{---~--- of Gauss I, \Go{\Here-f-1-585}{585}.}
\IndexLine{0}{Complexes of double tangents II, \Go{\Here-f-2-357}{357}.}
\IndexLine{0}{Composite Abelian fields II, \Go{\Here-f-2-649}{649}.}
\IndexLine{0}{Composition in a group II, \Go{\Here-f-2-3}{3}.}
\IndexLine{1}{--- of the parts II, \Go{\Here-f-2-12}{12}.}
\IndexLine{1}{--- of quadratic irrational numbers II, \Go{\Here-f-2-613}{613}.}
\IndexLine{1}{--- of permutations I, \Go{\Here-f-1-474}{474}.}
\IndexLine{1}{--- of substitutions I, \Go{\Here-f-1-470}{470}.}
\IndexLine{1}{--- of linear substitutions II, \Go{\Here-f-2-153}{153}.}
\IndexLine{0}{Composition of linear substitutions I, \Go{\Here-f-1-372}{372}; II, \Go{\Here-f-2-153}{153}.}
\IndexLine{1}{--- of substitutions of a normal field I, \Go{\Here-f-1-470}{470}.}
\IndexLine{1}{--- of permutations I, \Go{\Here-f-1-473}{473}.}
\IndexLine{0}{Composition series of a group II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Configuration of the ternary substitution group of order 168 II, \Go{\Here-f-2-451}{451}.}
\IndexLine{0}{Congruence field II, \Go{\Here-f-2-245}{245}.}
\IndexLine{1}{--- of the second degree II, \Go{\Here-f-2-259}{259}.}
\IndexLine{0}{Congruence group II, \Go{\Here-f-2-250}{250}.}
\IndexLine{0}{Congruence of numbers I, \Go{\Here-f-1-358}{358}, \Go{\Here-f-1-368}{368}; II, \Go{\Here-f-2-539}{539}.}
\IndexLine{0}{Congruence roots I, \Go{\Here-f-1-426}{426}.}
\IndexLine{0}{Congruences of the first degree I, \Go{\Here-f-1-368}{368}.}
\IndexLine{3}{---~---~--- in algebraic fields II, \Go{\Here-f-2-542}{542}.}
\IndexLine{0}{Conjugate functions I, \Go{\Here-f-1-505}{505}.}
\IndexLine{1}{--- groups I, \Go{\Here-f-1-506}{506}; II, \Go{\Here-f-2-10}{10}.}
\IndexLine{1}{--- fields I, \Go{\Here-f-1-460}{460}; II, \Go{\Here-f-2-493}{493}.}
\IndexLine{1}{--- logarithms II, \Go{\Here-f-2-672}{672}.}
\IndexLine{1}{--- poles of a linear substitution group II, \Go{\Here-f-2-201}{201}.}
\IndexLine{0}{Constancy of the index series II, \Go{\Here-f-2-18}{18}.}
\IndexLine{0}{Continued fractions I, \Go{\Here-f-1-358}{358}.}
\IndexLine{1}{--- for equivalent numbers I, \Go{\Here-f-1-374}{374}.}
\IndexLine{0}{Continuity I, \Go{\Here-f-1-5}{5}.}
\IndexLine{1}{--- of integral functions I, \Go{\Here-f-1-105}{105}.}
\IndexLine{1}{--- of the roots I, \Go{\Here-f-1-132}{132}.}
\IndexLine{0}{Contragredient groups II, \Go{\Here-f-2-480}{480}.}
\IndexLine{1}{--- transformations II, \Go{\Here-f-2-157}{157}, \Go{\Here-f-2-478}{478}.}
\IndexLine{0}{Contravariants II, \Go{\Here-f-2-480}{480}.}
\IndexLine{0}{Convergents of a continued fraction I, \Go{\Here-f-1-362}{362}.}
\IndexLine{0}{Coprime numbers I, \Go{\Here-f-1-2}{2}, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- functions I, \Go{\Here-f-1-35}{35}.}
\IndexLine{1}{--- functionals II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Cosets I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{0}{Countable sets II, \Go{\Here-f-2-745}{745}.}
\IndexLine{0}{Covariants I, \Go{\Here-f-1-187}{187}.}
\IndexLine{1}{--- of the ternary forms II, \Go{\Here-f-2-327}{327}.}
\IndexLine{1}{--- of the ternary cubic forms II, \Go{\Here-f-2-333}{333}.}
\IndexLine{0}{Crystallographic groups II, \Go{\Here-f-2-241}{241}.}
\IndexLine{0}{Cubic Abelian equations I, \Go{\Here-f-1-107}{107}.}
\IndexLine{1}{--- forms, binary I, \Go{\Here-f-1-192}{192}.}
\IndexLine{2}{---~--- ternary II, \Go{\Here-f-2-331}{331}.}
\IndexLine{1}{--- equations I, \Go{\Here-f-1-116}{116}, \Go{\Here-f-1-522}{522}.}
\IndexLine{2}{---~--- trigonometric solution I, \Go{\Here-f-1-349}{349}.}
\IndexLine{1}{--- cyclotomic fields II, \Go{\Here-f-2-93}{93}.}
\IndexLine{0}{Curves, algebraic II, \Go{\Here-f-2-324}{324}.}
\IndexLine{0}{Cut I, \Go{\Here-f-1-5}{5}.}
\IndexLine{0}{Cyclic functions I, \Go{\Here-f-1-531}{531}, \Go{\Here-f-1-538}{538}.}
\IndexLine{1}{--- equations I, \Go{\Here-f-1-538}{538}.}
\IndexLine{1}{--- groups I, \Go{\Here-f-1-476}{476}.}
\IndexLine{2}{---~--- of linear substitutions II, \Go{\Here-f-2-209}{209}.}
\IndexLine{0}{Cyclic groups in the congruence field II, \Go{\Here-f-2-269}{269}, \Go{\Here-f-2-275}{275}.}
\IndexLine{1}{--- permutations I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-493}{493}.}
\IndexLine{0}{Cyclotomic equation I, \Go{\Here-f-1-422}{422}, \Go{\Here-f-1-554}{554}.}
\IndexLine{0}{Cyclotomic field II, \Go{\Here-f-2-67}{67}.}
\IndexLine{1}{--- of given group II, \Go{\Here-f-2-79}{79}.}
\IndexLine{1}{--- of prime power degree II, \Go{\Here-f-2-617}{617}.}
\IndexLetter{D}
\IndexLine{0}{Decomposable and indecomposable functions of several variables I, \Go{\Here-f-1-164}{164}.}
\IndexLine{0}{Decomposition of integral functions into linear factors I, \Go{\Here-f-1-102}{102}.}
\IndexLine{1}{--- of groups into cosets I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{3}{---~---~--- with respect to two divisors II, \Go{\Here-f-2-120}{120}.}
\IndexLine{0}{Dedekind ideals II, \Go{\Here-f-2-547}{547}.}
\IndexLine{0}{Dedekind's theorem on the field discriminant II, \Go{\Here-f-2-578}{578}.}
\IndexLine{0}{Degree of a prime ideal and prime functional II, \Go{\Here-f-2-516}{516}.}
\IndexLine{0}{Dense sets I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Derivative functions I, \Go{\Here-f-1-51}{51}.}
\IndexLine{0}{Derivative of a product I, \Go{\Here-f-1-54}{54}.}
\IndexLine{1}{--- of functions of several variables I, \Go{\Here-f-1-59}{59}.}
\IndexLine{0}{Derived functions I, \Go{\Here-f-1-52}{52}.}
\IndexLine{0}{Descartes's (Harriot's) theorem on the number of real roots I, \Go{\Here-f-1-308}{308}.}
\IndexLine{0}{Determinant of a system of linear equations I, \Go{\Here-f-1-84}{84}.}
\IndexLine{1}{--- of a quadratic form I, \Go{\Here-f-1-180}{180}.}
\IndexLine{0}{Determinants I, \Go{\Here-f-1-68}{68}.}
\IndexLine{1}{--- bordered I, \Go{\Here-f-1-81}{81}.}
\IndexLine{1}{--- from subdeterminants I, \Go{\Here-f-1-97}{97}.}
\IndexLine{0}{Difference product of the $m$th roots of unity I, \Go{\Here-f-1-423}{423}.}
\IndexLine{0}{Differences I, \Go{\Here-f-1-46}{46}.}
\IndexLine{0}{Differential quotients I, \Go{\Here-f-1-54}{54}, \Go{\Here-f-1-60}{60}.}
\IndexLine{0}{Dihedral group II, \Go{\Here-f-2-210}{210}.}
\IndexLine{1}{--- in the congruence field II, \Go{\Here-f-2-276}{276}.}
\IndexLine{0}{Dirichlet's theorem on the units II, \Go{\Here-f-2-670}{670}.}
\IndexLine{0}{Discrete sets I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Discriminant I, \Go{\Here-f-1-150}{150}.}
\IndexLine{1}{--- of the cubic form I, \Go{\Here-f-1-37}{37}, \Go{\Here-f-1-153}{153}, \Go{\Here-f-1-193}{193}.}
\IndexLine{1}{--- of the biquadratic form I, \Go{\Here-f-1-155}{155}, \Go{\Here-f-1-200}{200}.}
\IndexLine{1}{--- of the quadratic irrational numbers I, \Go{\Here-f-1-378}{378}; II, \Go{\Here-f-2-602}{602}.}
\IndexLine{1}{--- of the cyclotomic equation for a prime degree I, \Go{\Here-f-1-421}{421}.}
\IndexLine{1}{--- of an algebraic curve II, \Go{\Here-f-2-325}{325}.}
\IndexLine{1}{--- of an algebraic field II, \Go{\Here-f-2-529}{529}.}
\IndexLine{1}{--- of the cyclotomic field II, \Go{\Here-f-2-619}{619}, \Go{\Here-f-2-643}{643}.}
\IndexLine{0}{Discriminant surface I, \Go{\Here-f-1-249}{249}.}
\IndexLine{0}{Discriminants in an algebraic field II, \Go{\Here-f-2-528}{528}.}
\IndexLine{0}{Divisibility of integral functions I, \Go{\Here-f-1-32}{32}.}
\IndexLine{1}{--- of integral functionals II, \Go{\Here-f-2-509}{509}.}
\IndexLine{1}{--- of integers II, \Go{\Here-f-2-510}{510}.}
\IndexLine{0}{Division of numbers I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- of integral functions I, \Go{\Here-f-1-28}{28}.}
\IndexLine{0}{Division of the angle I, \Go{\Here-f-1-435}{435}.}
\IndexLine{0}{Division of the angle I, \Go{\Here-f-1-551}{551}, \Go{\Here-f-1-609}{609}.}
\IndexLine{0}{Divisors of an Abelian group II, \Go{\Here-f-2-48}{48}.}
\IndexLine{1}{--- of a group I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-501}{501}; II, \Go{\Here-f-2-7}{7}.}
\IndexLine{0}{Divisors of integers I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- of integers, greatest common I, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- of integral functions I, \Go{\Here-f-1-27}{27}; II, \Go{\Here-f-2-497}{497}.}
\IndexLine{1}{--- of integral functions, greatest common I, \Go{\Here-f-1-34}{34}.}
\IndexLine{1}{--- of a group I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-501}{501}; II, \Go{\Here-f-2-7}{7}.}
\IndexLine{1}{--- of the icosahedral group II, \Go{\Here-f-2-227}{227}.}
\IndexLine{1}{--- of a field I, \Go{\Here-f-1-450}{450}.}
\IndexLine{1}{--- of the linear congruence group II, \Go{\Here-f-2-271}{271}.}
\IndexLine{0}{Domain of rationality I, \Go{\Here-f-1-452}{452}.}
\IndexLine{0}{Double points of a curve II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Double tangents II, \Go{\Here-f-2-327}{327}.}
\IndexLine{1}{--- of a curve of the fourth order II, \Go{\Here-f-2-351}{351}.}
\IndexLine{0}{Duplication of the cube I, \Go{\Here-f-1-609}{609}.}
\IndexLetter{E}
\IndexLine{0}{Elimination from linear equations I, \Go{\Here-f-1-87}{87}.}
\IndexLine{1}{--- from higher equations I, \Go{\Here-f-1-157}{157}, \Go{\Here-f-1-159}{159}.}
\IndexLine{1}{--- from several equations I, \Go{\Here-f-1-161}{161}.}
\IndexLine{0}{Equations I, \Go{\Here-f-1-101}{101}.}
\IndexLine{1}{--- linear homogeneous I, \Go{\Here-f-1-81}{81}.}
\IndexLine{2}{---~--- inhomogeneous I, \Go{\Here-f-1-89}{89}.}
\IndexLine{1}{--- of the third degree I, \Go{\Here-f-1-116}{116}, \Go{\Here-f-1-118}{118}, \Go{\Here-f-1-522}{522}.}
\IndexLine{1}{--- of the fourth degree I, \Go{\Here-f-1-119}{119}, \Go{\Here-f-1-201}{201}, \Go{\Here-f-1-528}{528}.}
\IndexLine{1}{--- of the fifth degree I, \Go{\Here-f-1-233}{233}, \Go{\Here-f-1-621}{621}; II, \Go{\Here-f-2-404}{404}.}
\IndexLine{1}{--- of the seventh degree II, \Go{\Here-f-2-476}{476}, \Go{\Here-f-2-481}{481}.}
\IndexLine{0}{Equivalent functionals II, \Go{\Here-f-2-552}{552}.}
\IndexLine{1}{--- numbers I, \Go{\Here-f-1-371}{371}.}
\IndexLine{2}{---~--- and functionals in the quadratic field II, \Go{\Here-f-2-610}{610}.}
\IndexLine{0}{Euler's theorem on homogeneous functions I, \Go{\Here-f-1-62}{62}.}
\IndexLine{0}{Exponential functions II, \Go{\Here-f-2-752}{752}.}
\IndexLetter{F}
\IndexLine{0}{Factors of integral functions I, \Go{\Here-f-1-39}{39}, \Go{\Here-f-1-103}{103}.}
\IndexLine{1}{--- of the natural primes in algebraic fields II, \Go{\Here-f-2-576}{576}.}
\IndexLine{0}{Fermat's theorem I, \Go{\Here-f-1-427}{427}; II, \Go{\Here-f-2-55}{55}.}
\IndexLine{2}{---~--- in the congruence field II, \Go{\Here-f-2-247}{247}.}
\IndexLine{2}{---~--- in algebraic fields II, \Go{\Here-f-2-544}{544}.}
\IndexLine{0}{Field I, \Go{\Here-f-1-449}{449}; II, \Go{\Here-f-2-493}{493}.}
\IndexLine{0}{Final equation I, \Go{\Here-f-1-157}{157}.}
\IndexLine{0}{Finite groups II, \Go{\Here-f-2-4}{4}.}
\IndexLine{2}{---~--- of linear substitutions II, \Go{\Here-f-2-195}{195}.}
\IndexLine{0}{Finiteness of the system of invariants of a linear group II, \Go{\Here-f-2-169}{169}.}
\IndexLine{0}{Form problem of the linear substitution group II, \Go{\Here-f-2-175}{175}.}
\IndexLine{0}{Forms I, \Go{\Here-f-1-58}{58}.}
\IndexLine{0}{Fractional functions I, \Go{\Here-f-1-32}{32}.}
\IndexLine{0}{Fractions I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Frobenius's theorems on groups II, \Go{\Here-f-2-129}{129}, \Go{\Here-f-2-134}{134}.}
\IndexLine{0}{Function congruences II, \Go{\Here-f-2-243}{243}.}
\IndexLine{0}{Functional classes II, \Go{\Here-f-2-552}{552}.}
\IndexLine{0}{Functional determinants I, \Go{\Here-f-1-185}{185}.}
\IndexLine{0}{Functionals II, \Go{\Here-f-2-499}{499}.}
\IndexLine{0}{Functions, integral I, \Go{\Here-f-1-23}{23}.}
\IndexLine{2}{---~--- decomposition into linear factors I, \Go{\Here-f-1-103}{103}.}
\IndexLine{2}{---~--- decomposition into prime functions I, \Go{\Here-f-1-164}{164}, \Go{\Here-f-1-452}{452}; II, \Go{\Here-f-2-495}{495}.}
\IndexLine{1}{--- homogeneous I, \Go{\Here-f-1-56}{56}.}
\IndexLine{1}{--- in a field I, \Go{\Here-f-1-452}{452}; II, \Go{\Here-f-2-520}{520}.}
\IndexLine{0}{Fundamental curve of the group $G_{168}$ II, \Go{\Here-f-2-456}{456}.}
\IndexLine{0}{Fundamental forms of the polyhedral groups II, \Go{\Here-f-2-205}{205}.}
\IndexLine{2}{---~--- cyclic groups II, \Go{\Here-f-2-210}{210}.}
\IndexLine{2}{---~--- dihedral groups II, \Go{\Here-f-2-210}{210}.}
\IndexLine{2}{---~--- tetrahedral group II, \Go{\Here-f-2-214}{214}.}
\IndexLine{2}{---~--- octahedral group II, \Go{\Here-f-2-216}{216}, \Go{\Here-f-2-218}{218}.}
\IndexLine{2}{---~--- icosahedral group II, \Go{\Here-f-2-221}{221}, \Go{\Here-f-2-230}{230}.}
\IndexLine{0}{Fundamental ideal II, \Go{\Here-f-2-579}{579}, \Go{\Here-f-2-593}{593}.}
\IndexLine{0}{Fundamental number of a field II, \Go{\Here-f-2-529}{529}.}
\IndexLine{0}{Fundamental systems of units II, \Go{\Here-f-2-681}{681}.}
\IndexLine{1}{--- of normal units II, \Go{\Here-f-2-731}{731}.}
\IndexLine{0}{Fundamental theorem of algebra I, \Go{\Here-f-1-121}{121}, \Go{\Here-f-1-127}{127}, \Go{\Here-f-1-296}{296}.}
\IndexLetter{G}
\IndexLine{0}{Galois group I, \Go{\Here-f-1-477}{477}, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- resolvents I, \Go{\Here-f-1-467}{467}.}
\IndexLine{1}{--- field I, \Go{\Here-f-1-465}{465}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Gauss sums I, \Go{\Here-f-1-575}{575}.}
\IndexLine{0}{Gräffe's method of approximation for solving equations I, \Go{\Here-f-1-344}{344}.}
\IndexLine{0}{Greatest common divisor of numbers I, \Go{\Here-f-1-2}{2}.}
\IndexLine{3}{---~---~--- of integral functions I, \Go{\Here-f-1-34}{34}.}
\IndexLine{3}{---~---~--- of groups I, \Go{\Here-f-1-510}{510}.}
\IndexLine{3}{---~---~--- of functionals II, \Go{\Here-f-2-512}{512}, \Go{\Here-f-2-519}{519}.}
\IndexLine{0}{Greatest normal divisor of a group II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Group characters II, \Go{\Here-f-2-44}{44}.}
\IndexLine{0}{Group (in general) II, \Go{\Here-f-2-3}{3}.}
\IndexLine{1}{--- of the double tangent equation II, \Go{\Here-f-2-380}{380}.}
\IndexLine{1}{--- of the triple equations II, \Go{\Here-f-2-344}{344}.}
\IndexLine{1}{--- of the tetrahedron II, \Go{\Here-f-2-212}{212}.}
\IndexLine{1}{--- of the octahedron II, \Go{\Here-f-2-216}{216}.}
\IndexLine{1}{--- of the icosahedron II, \Go{\Here-f-2-220}{220}.}
\IndexLine{1}{--- of an equation I, \Go{\Here-f-1-477}{477}.}
\IndexLine{1}{--- of a normal field II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- of the cyclotomic fields II, \Go{\Here-f-2-68}{68}.}
\IndexLine{1}{--- of an ideal in the normal field II, \Go{\Here-f-2-589}{589}.}
\IndexLine{1}{--- of the ideal classes II, \Go{\Here-f-2-557}{557}.}
\IndexLine{1}{--- of order 168 II, \Go{\Here-f-2-282}{282}, \Go{\Here-f-2-433}{433}.}
\IndexLine{0}{Group table II, \Go{\Here-f-2-115}{115}.}
\IndexLine{0}{Groups, Abelian I, \Go{\Here-f-1-476}{476}, \Go{\Here-f-1-536}{536}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{1}{--- finite II, \Go{\Here-f-2-4}{4}.}
\IndexLine{1}{--- of permutations I, \Go{\Here-f-1-475}{475}.}
\IndexLine{1}{--- of substitutions I, \Go{\Here-f-1-472}{472}.}
\IndexLine{1}{--- of order $p^{\alpha}$ II, \Go{\Here-f-2-127}{127}.}
\IndexLine{1}{--- of order $p\,q$ II, \Go{\Here-f-2-141}{141}.}
\IndexLine{1}{--- of linear substitutions II, \Go{\Here-f-2-152}{152}.}
\IndexLine{1}{--- of orthogonal substitutions II, \Go{\Here-f-2-184}{184}.}
\IndexLine{1}{--- of linear fractional substitutions II, \Go{\Here-f-2-189}{189}, \Go{\Here-f-2-195}{195}.}
\IndexLetter{H}
\IndexLine{0}{Hermite's solution of Sturm's problem I, \Go{\Here-f-1-280}{280}.}
\IndexLine{0}{Hesse-Cayley notation for the double tangents II, \Go{\Here-f-2-369}{369}.}
\IndexLine{0}{Hessian curve II, \Go{\Here-f-2-330}{330}.}
\IndexLine{1}{--- determinant I, \Go{\Here-f-1-186}{186}.}
\IndexLine{0}{Hilbert's theorem II, \Go{\Here-f-2-165}{165}.}
\IndexLine{0}{Homogeneous functions I, \Go{\Here-f-1-56}{56}.}
\IndexLetter{I}
\IndexLine{0}{Icosahedral equation II, \Go{\Here-f-2-232}{232}, \Go{\Here-f-2-418}{418}.}
\IndexLine{0}{Icosahedral group II, \Go{\Here-f-2-220}{220}, \Go{\Here-f-2-279}{279}.}
\IndexLine{0}{Icosahedral invariants II, \Go{\Here-f-2-232}{232}.}
\IndexLine{0}{Icosahedral resolvents II, \Go{\Here-f-2-422}{422}, \Go{\Here-f-2-426}{426}.}
\IndexLine{0}{Ideal numbers after Kummer II, \Go{\Here-f-2-551}{551}.}
\IndexLine{0}{Ideals II, \Go{\Here-f-2-547}{547}.}
\IndexLine{0}{Identical group I, \Go{\Here-f-1-496}{496}.}
\IndexLine{1}{--- substitution II, \Go{\Here-f-2-152}{152}.}
\IndexLine{0}{Identity of a group II, \Go{\Here-f-2-5}{5}.}
\IndexLine{0}{Imaginary congruence field of the second degree II, \Go{\Here-f-2-259}{259}.}
\IndexLine{0}{Imaginary form of the linear congruence group II, \Go{\Here-f-2-266}{266}.}
\IndexLine{0}{Imaginary numbers I, \Go{\Here-f-1-17}{17}.}
\IndexLine{0}{Imaginary quadratic irrational numbers I, \Go{\Here-f-1-379}{379}.}
\IndexLine{0}{Imprimitive groups I, \Go{\Here-f-1-483}{483}, \Go{\Here-f-1-516}{516}.}
\IndexLine{1}{--- fields I, \Go{\Here-f-1-460}{460}, \Go{\Here-f-1-483}{483}.}
\IndexLine{0}{Indeterminate equations I, \Go{\Here-f-1-365}{365}.}
\IndexLine{0}{Index moduli II, \Go{\Here-f-2-61}{61}.}
\IndexLine{0}{Index of an invariant II, \Go{\Here-f-2-163}{163}.}
\IndexLine{1}{--- of a divisor of a group I, \Go{\Here-f-1-502}{502}; II, \Go{\Here-f-2-8}{8}.}
\IndexLine{0}{Index series of a group II, \Go{\Here-f-2-17}{17}.}
\IndexLine{0}{Indices I, \Go{\Here-f-1-431}{431}.}
\IndexLine{1}{--- of the elements of a group II, \Go{\Here-f-2-44}{44}.}
\IndexLine{1}{--- with respect to an odd prime power II, \Go{\Here-f-2-54}{54}.}
\IndexLine{1}{--- with respect to a power of 2 II, \Go{\Here-f-2-58}{58}.}
\IndexLine{1}{--- with respect to a composite modulus II, \Go{\Here-f-2-60}{60}.}
\IndexLine{0}{Infinite roots of an equation I, \Go{\Here-f-1-136}{136}.}
\IndexLine{0}{Infinity of integral rational functions I, \Go{\Here-f-1-104}{104}.}
\IndexLine{0}{Inflection points II, \Go{\Here-f-2-326}{326}.}
\IndexLine{1}{--- of a curve of the third order II, \Go{\Here-f-2-331}{331}.}
\IndexLine{0}{Inflectional tangents II, \Go{\Here-f-2-326}{326}.}
\IndexLine{1}{--- of a curve of the third order II, \Go{\Here-f-2-331}{331}.}
\IndexLine{0}{Integral functions of one variable I, \Go{\Here-f-1-23}{23}.}
\IndexLine{2}{---~--- of several variables I, \Go{\Here-f-1-24}{24}.}
\IndexLine{2}{---~--- in a field II, \Go{\Here-f-2-520}{520}.}
\IndexLine{1}{--- algebraic numbers, II, \Go{\Here-f-2-491}{491}.}
\IndexLine{1}{--- functionals II, \Go{\Here-f-2-504}{504}.}
\IndexLine{0}{Interpolation I, \Go{\Here-f-1-44}{44}, \Go{\Here-f-1-98}{98}, \Go{\Here-f-1-331}{331}.}
\IndexLine{0}{Intersection of groups I, \Go{\Here-f-1-510}{510}; II, \Go{\Here-f-2-9}{9}.}
\IndexLine{0}{Intransitive groups I, \Go{\Here-f-1-482}{482}.}
\IndexLine{1}{--- normal divisors I, \Go{\Here-f-1-520}{520}.}
\IndexLine{0}{Invariant curves II, \Go{\Here-f-2-454}{454}.}
\IndexLine{0}{Invariants I, \Go{\Here-f-1-186}{186}.}
\IndexLine{1}{--- of the binary cubic form I, \Go{\Here-f-1-193}{193}.}
\IndexLine{3}{---~---~--- biquadratic form I, \Go{\Here-f-1-200}{200}, \Go{\Here-f-1-206}{206}.}
\IndexLine{1}{--- of an Abelian group II, \Go{\Here-f-2-42}{42}.}
\IndexLine{1}{--- of finite groups of linear substitutions II, \Go{\Here-f-2-161}{161}.}
\IndexLine{1}{--- absolute and relative II, \Go{\Here-f-2-162}{162}, \Go{\Here-f-2-177}{177}.}
\IndexLine{1}{--- in the wider sense II, \Go{\Here-f-2-179}{179}.}
\IndexLine{1}{--- of the ternary forms II, \Go{\Here-f-2-328}{328}.}
\IndexLine{1}{--- of the curves of the third order II, \Go{\Here-f-2-337}{337}.}
\IndexLine{1}{--- of the group $G_{168}$ II, \Go{\Here-f-2-453}{453}, \Go{\Here-f-2-461}{461}.}
\IndexLine{0}{Inverse elements of a group II, \Go{\Here-f-2-5}{5}.}
\IndexLine{0}{Inverse substitution II, \Go{\Here-f-2-155}{155}.}
\IndexLine{0}{Irrational ratios I, \Go{\Here-f-1-10}{10}.}
\IndexLine{1}{--- numbers I, \Go{\Here-f-1-12}{12}, \Go{\Here-f-1-370}{370}.}
\IndexLine{0}{Irreducibility I, \Go{\Here-f-1-453}{453}.}
\IndexLine{1}{--- of pure equations I, \Go{\Here-f-1-607}{607}.}
\IndexLine{1}{--- of the cyclotomic equation I, \Go{\Here-f-1-417}{417}; II, \Go{\Here-f-2-768}{768}.}
\IndexLine{0}{Isomorphic groups I, \Go{\Here-f-1-477}{477}; II, \Go{\Here-f-2-6}{6}.}
\IndexLine{0}{Isomorphism (multiple) II, \Go{\Here-f-2-15}{15}.}
\IndexLetter{J}
\IndexLine{0}{Jacobi's estimation of the number of roots between two limits I, \Go{\Here-f-1-311}{311}.}
\IndexLine{0}{Jordan's theorem on composite groups II, \Go{\Here-f-2-18}{18}.}
\IndexLetter{K}
\IndexLine{0}{Kummer's theorem on the resolvents II, \Go{\Here-f-2-632}{632}.}
\IndexLetter{L}
\IndexLine{0}{Lagrange's theorem on functions that admit the permutations of a group I, \Go{\Here-f-1-508}{508}.}
\IndexLine{0}{Laguerre's theorems on equations with only real roots I, \Go{\Here-f-1-322}{322}.}
\IndexLine{0}{Lattice II, \Go{\Here-f-2-561}{561}.}
\IndexLine{0}{Law of inertia of quadratic forms I, \Go{\Here-f-1-183}{183}, \Go{\Here-f-1-255}{255}.}
\IndexLine{0}{Law of reciprocity of the quadratic residues I, \Go{\Here-f-1-443}{443}.}
\IndexLine{0}{Least common multiple of numbers I, \Go{\Here-f-1-3}{3}.}
\IndexLine{3}{---~---~--- of functionals II, \Go{\Here-f-2-519}{519}.}
\IndexLine{3}{---~---~--- of groups II, \Go{\Here-f-2-29}{29}.}
\IndexLine{0}{Legendre symbol I, \Go{\Here-f-1-441}{441}.}
\IndexLine{0}{Linear congruence groups I, \Go{\Here-f-1-611}{611}; II, \Go{\Here-f-2-250}{250}, \Go{\Here-f-2-302}{302}.}
\IndexLine{2}{---~--- homogeneous II, \Go{\Here-f-2-303}{303}.}
\IndexLine{2}{---~--- real II, \Go{\Here-f-2-261}{261}.}
\IndexLine{2}{---~--- imaginary form II, \Go{\Here-f-2-266}{266}.}
\IndexLine{2}{---~--- of order 168 II, \Go{\Here-f-2-282}{282}.}
\IndexLine{2}{---~--- binary for the modulus 3 II, \Go{\Here-f-2-305}{305}.}
\IndexLine{2}{---~--- ternary for the modulus 2 II, \Go{\Here-f-2-306}{306}.}
\IndexLine{1}{--- fractional substitutions II, \Go{\Here-f-2-189}{189}.}
\IndexLine{1}{--- functions I, \Go{\Here-f-1-30}{30}.}
\IndexLine{1}{--- equations I, \Go{\Here-f-1-81}{81}.}
\IndexLine{1}{--- transformation I, \Go{\Here-f-1-178}{178}.}
\IndexLine{1}{--- substitutions I, \Go{\Here-f-1-178}{178}, \Go{\Here-f-1-371}{371}; II, \Go{\Here-f-2-151}{151}.}
\IndexLine{0}{Literal calculation I, \Go{\Here-f-1-20}{20}.}
\IndexLine{0}{Lüroth's theorem II, \Go{\Here-f-2-404}{404}.}
\IndexLetter{M}
\IndexLine{0}{Manifold I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Matrix I, \Go{\Here-f-1-82}{82}.}
\IndexLine{0}{Measurable set I, \Go{\Here-f-1-8}{8}.}
\IndexLine{0}{Metacyclic equations I, \Go{\Here-f-1-597}{597}; II, \Go{\Here-f-2-292}{292}.}
\IndexLine{2}{---~--- of prime degree I, \Go{\Here-f-1-609}{609}.}
\IndexLine{2}{---~--- of the fifth degree I, \Go{\Here-f-1-621}{621}, \Go{\Here-f-1-648}{648}.}
\IndexLine{2}{---~--- of the sixth degree II, \Go{\Here-f-2-296}{296}.}
\IndexLine{2}{---~--- of the eighth degree II, \Go{\Here-f-2-314}{314}.}
\IndexLine{2}{---~--- of the ninth degree II, \Go{\Here-f-2-305}{305}.}
\IndexLine{0}{Metacyclic groups I, \Go{\Here-f-1-598}{598}; II, \Go{\Here-f-2-27}{27}.}
\IndexLine{1}{--- functions I, \Go{\Here-f-1-617}{617}, \Go{\Here-f-1-635}{635}.}
\IndexLine{0}{Method of approximation for the calculation of roots of equations by the regula falsi I, \Go{\Here-f-1-331}{331}.}
\IndexLine{1}{--- for the calculation of roots of equations by Daniel Bernoulli I, \Go{\Here-f-1-341}{341}.}
\IndexLine{1}{--- Gräffe I, \Go{\Here-f-1-344}{344}.}
\IndexLine{1}{--- Newton I, \Go{\Here-f-1-335}{335}.}
\IndexLine{1}{--- by continued fractions I, \Go{\Here-f-1-401}{401}.}
\IndexLine{0}{Method of approximation for the solution of trinomial equations I, \Go{\Here-f-1-352}{352}.}
\IndexLine{0}{Minimal basis of a field II, \Go{\Here-f-2-529}{529}.}
\IndexLine{1}{--- of the cyclotomic field II, \Go{\Here-f-2-620}{620}.}
\IndexLine{1}{--- of a quadratic field II, \Go{\Here-f-2-603}{603}.}
\IndexLine{0}{Minimum I, \Go{\Here-f-1-122}{122}.}
\IndexLine{1}{--- of a quadratic form II, \Go{\Here-f-2-559}{559}.}
\IndexLine{1}{--- of the fundamental number of a field II, \Go{\Here-f-2-569}{569}.}
\IndexLine{0}{Modulus I, \Go{\Here-f-1-358}{358}.}
\IndexLine{0}{Multinomial coefficients I, \Go{\Here-f-1-51}{51}.}
\IndexLine{0}{Multinomial theorem I, \Go{\Here-f-1-50}{50}.}
\IndexLine{0}{Multiplication of numbers I, \Go{\Here-f-1-14}{14}.}
\IndexLine{1}{--- of determinants I, \Go{\Here-f-1-92}{92}.}
\IndexLine{1}{--- of trigonometric functions I, \Go{\Here-f-1-433}{433}.}
\IndexLine{0}{Multiplicative substitutions II, \Go{\Here-f-2-152}{152}.}
\IndexLetter{N}
\IndexLine{0}{Natural irrationalities I, \Go{\Here-f-1-516}{516}.}
\IndexLine{0}{Negative numbers I, \Go{\Here-f-1-16}{16}.}
\IndexLine{0}{Newton's formulas for the power sums I, \Go{\Here-f-1-142}{142}.}
\IndexLine{0}{Newton's rule for estimating the roots I, \Go{\Here-f-1-305}{305}.}
\IndexLine{0}{Ninth roots of unity I, \Go{\Here-f-1-582}{582}.}
\IndexLine{0}{Non-metacyclic equations I, \Go{\Here-f-1-603}{603}.}
\IndexLine{0}{Norm I, \Go{\Here-f-1-461}{461}; II, \Go{\Here-f-2-494}{494}, \Go{\Here-f-2-498}{498}.}
\IndexLine{1}{--- absolute II, \Go{\Here-f-2-502}{502}, \Go{\Here-f-2-538}{538}.}
\IndexLine{1}{--- of the Gauss complex numbers I, \Go{\Here-f-1-586}{586}.}
\IndexLine{1}{--- of an ideal II, \Go{\Here-f-2-551}{551}.}
\IndexLine{1}{--- of a field I, \Go{\Here-f-1-465}{465}.}
\IndexLine{1}{--- of a quadratic irrational number I, \Go{\Here-f-1-377}{377}.}
\IndexLine{0}{Normal divisor of a group I, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-11}{11}.}
\IndexLine{0}{Normal equation I, \Go{\Here-f-1-465}{465}.}
\IndexLine{0}{Normal field I, \Go{\Here-f-1-464}{464}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Normal forms of the linear substitution groups II, \Go{\Here-f-2-181}{181}.}
\IndexLine{0}{Normal units in the cyclotomic field II, \Go{\Here-f-2-729}{729}.}
\IndexLine{0}{Number classes with respect to a composite modulus II, \Go{\Here-f-2-60}{60}.}
\IndexLine{0}{Number field I, \Go{\Here-f-1-449}{449}; II, \Go{\Here-f-2-527}{527}.}
\IndexLine{0}{Number I, \Go{\Here-f-1-1}{1}, \Go{\Here-f-1-12}{12}.}
\IndexLine{1}{--- of the terms of a homogeneous function I, \Go{\Here-f-1-58}{58}.}
\IndexLine{1}{--- of the permutations I, \Go{\Here-f-1-64}{64}.}
\IndexLetter{O}
\IndexLine{0}{Octahedral group II, \Go{\Here-f-2-216}{216}.}
\IndexLine{1}{--- in the congruence field II, \Go{\Here-f-2-277}{277}.}
\IndexLine{0}{Operations of arithmetic I, \Go{\Here-f-1-1}{1}.}
\IndexLine{0}{Order of a group I, \Go{\Here-f-1-472}{472}, \Go{\Here-f-1-475}{475}; II, \Go{\Here-f-2-4}{4}.}
\IndexLine{1}{--- of an element of a group II, \Go{\Here-f-2-10}{10}.}
\IndexLine{1}{--- of a permutation I, \Go{\Here-f-1-500}{500}.}
\IndexLine{0}{Ordered sets I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Original functions I, \Go{\Here-f-1-25}{25}.}
\IndexLine{0}{Orthogonal substitution II, \Go{\Here-f-2-184}{184}.}
\IndexLetter{P}
\IndexLine{0}{Partial denominator of a continued fraction I, \Go{\Here-f-1-361}{361}.}
\IndexLine{0}{Partial discriminant II, \Go{\Here-f-2-597}{597}.}
\IndexLine{0}{Partial fundamental ideal II, \Go{\Here-f-2-585}{585}, \Go{\Here-f-2-597}{597}.}
\IndexLine{0}{Partial norm II, \Go{\Here-f-2-584}{584}.}
\IndexLine{0}{Partial resolvents I, \Go{\Here-f-1-512}{512}.}
\IndexLine{0}{Partial trace II, \Go{\Here-f-2-585}{585}.}
\IndexLine{0}{Pell equation I, \Go{\Here-f-1-395}{395}.}
\IndexLine{0}{Period of a permutation I, \Go{\Here-f-1-500}{500}.}
\IndexLine{0}{Periodic continued fractions I, \Go{\Here-f-1-387}{387}.}
\IndexLine{0}{Periods of cyclotomy I, \Go{\Here-f-1-557}{557}, \Go{\Here-f-1-579}{579}; II, \Go{\Here-f-2-74}{74}.}
\IndexLine{1}{--- of the roots of a cyclic equation I, \Go{\Here-f-1-545}{545}.}
\IndexLine{1}{--- of the reduced numbers I, \Go{\Here-f-1-388}{388}.}
\IndexLine{0}{Permutation groups I, \Go{\Here-f-1-475}{475}, \Go{\Here-f-1-489}{489}; II, \Go{\Here-f-2-117}{117}.}
\IndexLine{1}{--- of order $168$ on seven digits II, \Go{\Here-f-2-473}{473}.}
\IndexLine{0}{Permutations I, \Go{\Here-f-1-64}{64}, \Go{\Here-f-1-473}{473}, \Go{\Here-f-1-500}{500}.}
\IndexLine{1}{--- their analytic representation I, \Go{\Here-f-1-613}{613}; II, \Go{\Here-f-2-299}{299}.}
\IndexLine{1}{--- of the first and second kind I, \Go{\Here-f-1-65}{65}, \Go{\Here-f-1-496}{496}.}
\IndexLine{0}{Points of inflection II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Polars I, \Go{\Here-f-1-188}{188}.}
\IndexLine{0}{Poles of linear fractional substitutions II, \Go{\Here-f-2-196}{196}.}
\IndexLine{1}{--- of a group II, \Go{\Here-f-2-198}{198}.}
\IndexLine{3}{---~---~--- in the congruence field II, \Go{\Here-f-2-274}{274}.}
\IndexLine{1}{--- of a ternary group II, \Go{\Here-f-2-438}{438}.}
\IndexLine{0}{Polyhedral groups II, \Go{\Here-f-2-202}{202}.}
\IndexLine{1}{--- of the second kind II, \Go{\Here-f-2-234}{234}.}
\IndexLine{1}{--- in the congruence field II, \Go{\Here-f-2-273}{273}.}
\IndexLine{0}{Positive units in the cyclotomic field II, \Go{\Here-f-2-742}{742}.}
\IndexLine{0}{Power residues I, \Go{\Here-f-1-430}{430}.}
\IndexLine{0}{Power sums I, \Go{\Here-f-1-140}{140}.}
\IndexLine{0}{Primary divisors of a cyclotomic field II, \Go{\Here-f-2-71}{71}.}
\IndexLine{2}{---~--- of an Abelian group II, \Go{\Here-f-2-72}{72}.}
\IndexLine{0}{Prime factors of the numbers of an algebraic field II, \Go{\Here-f-2-523}{523}.}
\IndexLine{1}{--- of the natural primes II, \Go{\Here-f-2-576}{576}.}
\IndexLine{1}{--- of the cyclotomic resolvents II, \Go{\Here-f-2-635}{635}.}
\IndexLine{0}{Prime functionals II, \Go{\Here-f-2-515}{515}, \Go{\Here-f-2-576}{576}.}
\IndexLine{1}{--- relative II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Prime ideals II, \Go{\Here-f-2-550}{550}.}
\IndexLine{1}{--- in the quadratic field II, \Go{\Here-f-2-604}{604}.}
\IndexLine{1}{--- in the relatively normal field II, \Go{\Here-f-2-588}{588}.}
\IndexLine{1}{--- in the divisors of a normal field II, \Go{\Here-f-2-599}{599}.}
\IndexLine{1}{--- in the cyclotomic fields II, \Go{\Here-f-2-619}{619}, \Go{\Here-f-2-622}{622}.}
\IndexLine{1}{--- in the real cyclotomic field II, \Go{\Here-f-2-643}{643}.}
\IndexLine{0}{Primes I, \Go{\Here-f-1-1}{1}.}
\IndexLine{1}{--- relative I, \Go{\Here-f-1-359}{359}.}
\IndexLine{1}{--- in the field $R(i)$ I, \Go{\Here-f-1-587}{587}.}
\IndexLine{1}{--- in the field of the third roots of unity I, \Go{\Here-f-1-593}{593}.}
\IndexLine{0}{Primitive congruence roots I, \Go{\Here-f-1-428}{428}; II, \Go{\Here-f-2-546}{546}.}
\IndexLine{1}{--- roots of unity I, \Go{\Here-f-1-410}{410}.}
\IndexLine{1}{--- functions I, \Go{\Here-f-1-25}{25}; II, \Go{\Here-f-2-497}{497}.}
\IndexLine{1}{--- roots of primes I, \Go{\Here-f-1-429}{429}.}
\IndexLine{2}{---~--- of squares of primes II, \Go{\Here-f-2-57}{57}.}
\IndexLine{2}{---~--- of prime functionals II, \Go{\Here-f-2-546}{546}.}
\IndexLine{2}{---~--- of prime ideals II, \Go{\Here-f-2-591}{591}.}
\IndexLine{2}{---~--- of a congruence field II, \Go{\Here-f-2-248}{248}.}
\IndexLine{1}{--- and imprimitive characters in cyclotomic fields II, \Go{\Here-f-2-720}{720}.}
\IndexLine{3}{---~---~--- groups I, \Go{\Here-f-1-484}{484}.}
\IndexLine{3}{---~---~--- fields I, \Go{\Here-f-1-463}{463}.}
\IndexLine{3}{---~---~--- form problems II, \Go{\Here-f-2-180}{180}.}
\IndexLine{0}{Principal axes of a ternary linear substitution II, \Go{\Here-f-2-441}{441}.}
\IndexLine{1}{--- of the group $G_{168}$ II, \Go{\Here-f-2-444}{444}.}
\IndexLine{0}{Principal equation of the fifth degree I, \Go{\Here-f-1-175}{175}, \Go{\Here-f-1-230}{230}.}
\IndexLine{0}{Principal series II, \Go{\Here-f-2-24}{24}.}
\IndexLine{0}{Principal subdeterminants I, \Go{\Here-f-1-256}{256}.}
\IndexLine{0}{Proper and improper equivalence I, \Go{\Here-f-1-371}{371}.}
\IndexLine{0}{Proper and improper orthogonal substitutions II, \Go{\Here-f-2-195}{195}.}
\IndexLine{0}{Pure equations I, \Go{\Here-f-1-109}{109}.}
\IndexLetter{Q}
\IndexLine{0}{Quadratic forms I, \Go{\Here-f-1-179}{179}.}
\IndexLine{1}{--- equations I, \Go{\Here-f-1-116}{116}.}
\IndexLine{1}{--- irrational numbers I, \Go{\Here-f-1-377}{377}.}
\IndexLine{1}{--- residues I, \Go{\Here-f-1-444}{444}.}
\IndexLine{1}{--- fields II, \Go{\Here-f-2-601}{601}.}
\IndexLine{0}{Quadrature of the circle II, \Go{\Here-f-2-760}{760}.}
\IndexLetter{R}
\IndexLine{0}{Rational numbers I, \Go{\Here-f-1-12}{12}.}
\IndexLine{0}{Rational ratio I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Rational roots of an equation I, \Go{\Here-f-1-403}{403}.}
\IndexLine{0}{Ratios I, \Go{\Here-f-1-10}{10}.}
\IndexLine{0}{Real cyclotomic fields II, \Go{\Here-f-2-641}{641}.}
\IndexLine{1}{--- radicals I, \Go{\Here-f-1-606}{606}.}
\IndexLine{0}{Reality conditions of the orthogonal group II, \Go{\Here-f-2-193}{193}.}
\IndexLine{0}{Reality of the roots I, \Go{\Here-f-1-241}{241}.}
\IndexLine{3}{---~---~--- for quadratic and cubic equations I, \Go{\Here-f-1-243}{243}.}
\IndexLine{3}{---~---~--- for biquadratic equations I, \Go{\Here-f-1-246}{246}.}
\IndexLine{3}{---~---~--- for cyclic equations I, \Go{\Here-f-1-551}{551}.}
\IndexLine{3}{---~---~--- for metacyclic equations I, \Go{\Here-f-1-647}{647}.}
\IndexLine{3}{---~---~--- of the double tangents of a curve of the fourth order II, \Go{\Here-f-2-391}{391}.}
\IndexLine{0}{Reality relations of the points of inflection of a curve of the third order II, \Go{\Here-f-2-340}{340}.}
\IndexLine{1}{--- for triple equations II, \Go{\Here-f-2-348}{348}.}
\IndexLine{0}{Reduced numbers I, \Go{\Here-f-1-380}{380}, \Go{\Here-f-1-384}{384}.}
\IndexLine{1}{--- units II, \Go{\Here-f-2-680}{680}.}
\IndexLine{0}{Reducible and irreducible functions I, \Go{\Here-f-1-453}{453}.}
\IndexLine{3}{---~---~--- with respect to a prime number modulus II, \Go{\Here-f-2-243}{243}.}
\IndexLine{3}{---~---~--- equations I, \Go{\Here-f-1-404}{404}, \Go{\Here-f-1-482}{482}.}
\IndexLine{0}{Regula falsi I, \Go{\Here-f-1-334}{334}.}
\IndexLine{0}{Regular solids II, \Go{\Here-f-2-188}{188}.}
\IndexLine{0}{Regulator of a system of units II, \Go{\Here-f-2-678}{678}, \Go{\Here-f-2-729}{729}.}
\IndexLine{1}{--- of the field II, \Go{\Here-f-2-682}{682}.}
\IndexLine{0}{Related numbers and functionals II, \Go{\Here-f-2-631}{631}.}
\IndexLine{0}{Relative norm II, \Go{\Here-f-2-584}{584}.}
\IndexLine{0}{Relative trace II, \Go{\Here-f-2-585}{585}.}
\IndexLine{0}{Relatively prime numbers I, \Go{\Here-f-1-2}{2}.}
\IndexLine{1}{--- prime functionals II, \Go{\Here-f-2-514}{514}.}
\IndexLine{0}{Remainder of the division of integral functions I, \Go{\Here-f-1-28}{28}.}
\IndexLine{0}{Removal of the second term from an equation I, \Go{\Here-f-1-114}{114}.}
\IndexLine{0}{Resolvents I, \Go{\Here-f-1-511}{511}.}
\IndexLine{1}{--- of the biquadratic equation I, \Go{\Here-f-1-120}{120}.}
\IndexLine{0}{Resolvents of the composition series II, \Go{\Here-f-2-289}{289}.}
\IndexLine{1}{--- of equations of the seventh degree II, \Go{\Here-f-2-476}{476}.}
\IndexLine{1}{--- of equations of the eighth degree II, \Go{\Here-f-2-308}{308}.}
\IndexLine{1}{--- of the group $G_{168}$ II, \Go{\Here-f-2-466}{466}, \Go{\Here-f-2-473}{473}.}
\IndexLine{1}{--- of the icosahedral equation II, \Go{\Here-f-2-419}{419}.}
\IndexLine{1}{--- in cyclotomy I, \Go{\Here-f-1-564}{564}; II, \Go{\Here-f-2-63}{63}, \Go{\Here-f-2-651}{651}.}
\IndexLine{1}{--- of Lagrange I, \Go{\Here-f-1-542}{542}.}
\IndexLine{2}{---~--- for metacyclic equations I, \Go{\Here-f-1-631}{631}.}
\IndexLine{1}{--- with one parameter II, \Go{\Here-f-2-404}{404}.}
\IndexLine{0}{Resultant of two quadratic functions I, \Go{\Here-f-1-36}{36}, \Go{\Here-f-1-158}{158}.}
\IndexLine{0}{Resultants I, \Go{\Here-f-1-156}{156}.}
\IndexLine{0}{Reversible periods I, \Go{\Here-f-1-391}{391}.}
\IndexLine{0}{Rolle's theorem on the number of real roots I, \Go{\Here-f-1-319}{319}.}
\IndexLine{0}{Roots of equations I, \Go{\Here-f-1-101}{101}.}
\IndexLine{1}{--- of equations of odd degree I, \Go{\Here-f-1-109}{109}.}
\IndexLine{1}{--- of pure equations I, \Go{\Here-f-1-109}{109}.}
\IndexLine{1}{--- of metacyclic equations I, \Go{\Here-f-1-638}{638}.}
\IndexLine{1}{--- rational I, \Go{\Here-f-1-403}{403}.}
\IndexLine{0}{Roots of unity I, \Go{\Here-f-1-114}{114}, \Go{\Here-f-1-408}{408}.}
\IndexLine{1}{--- third I, \Go{\Here-f-1-118}{118}.}
\IndexLine{1}{--- primitive I, \Go{\Here-f-1-411}{411}.}
\IndexLine{1}{--- in the cyclotomic fields II, \Go{\Here-f-2-638}{638}.}
\IndexLine{1}{--- in the congruence field II, \Go{\Here-f-2-260}{260}.}
\IndexLine{0}{Rotation group II, \Go{\Here-f-2-189}{189}.}
\IndexLine{0}{Rotations II, \Go{\Here-f-2-186}{186}.}
\IndexLetter{S}
\IndexLine{0}{Secular equation I, \Go{\Here-f-1-276}{276}.}
\IndexLine{0}{Semi-metacyclic groups I, \Go{\Here-f-1-616}{616}.}
\IndexLine{0}{Sequences of numbers I, \Go{\Here-f-1-15}{15}.}
\IndexLine{0}{Series II, \Go{\Here-f-2-694}{694}.}
\IndexLine{0}{Set I, \Go{\Here-f-1-4}{4}.}
\IndexLine{0}{Seven-systems of double tangents II, \Go{\Here-f-2-367}{367}.}
\IndexLine{0}{Seventeen-gon I, \Go{\Here-f-1-568}{568}.}
\IndexLine{0}{Similar substitutions II, \Go{\Here-f-2-154}{154}.}
\IndexLine{0}{Simple groups I, \Go{\Here-f-1-511}{511}; II, \Go{\Here-f-2-136}{136}.}
\IndexLine{2}{---~--- of order 60 II, \Go{\Here-f-2-138}{138}.}
\IndexLine{1}{--- Abelian fields II, \Go{\Here-f-2-649}{649}.}
\IndexLine{0}{Simplicity of the alternating group I, \Go{\Here-f-1-600}{600}.}
\IndexLine{2}{---~--- congruence groups II, \Go{\Here-f-2-254}{254}.}
\IndexLine{0}{Singular points of a curve II, \Go{\Here-f-2-325}{325}.}
\IndexLine{0}{Solution of equations by radicals I, \Go{\Here-f-1-595}{595}.}
\IndexLine{0}{Space of $n$ dimensions II, \Go{\Here-f-2-560}{560}.}
\IndexLine{0}{Spherical harmonics I, \Go{\Here-f-1-273}{273}.}
\IndexLine{0}{Squares in the congruence field II, \Go{\Here-f-2-248}{248}.}
\IndexLine{0}{Steiner complexes of double tangents II, \Go{\Here-f-2-357}{357}.}
\IndexLine{0}{Sturm functions I, \Go{\Here-f-1-279}{279}.}
\IndexLine{1}{--- chains I, \Go{\Here-f-1-271}{271}.}
\IndexLine{0}{Sturm's problem I, \Go{\Here-f-1-270}{270}.}
\IndexLine{0}{Subdeterminants I, \Go{\Here-f-1-72}{72}.}
\IndexLine{1}{--- higher I, \Go{\Here-f-1-77}{77}.}
\IndexLine{1}{--- complementary I, \Go{\Here-f-1-79}{79}.}
\IndexLine{0}{Substitution determinant I, \Go{\Here-f-1-92}{92}, \Go{\Here-f-1-178}{178}.}
\IndexLine{0}{Substitution, linear I, \Go{\Here-f-1-92}{92}, \Go{\Here-f-1-372}{372}; II, \Go{\Here-f-2-151}{151}.}
\IndexLine{1}{--- of the ratios II, \Go{\Here-f-2-158}{158}.}
\IndexLine{0}{Substitutions of a normal field I, \Go{\Here-f-1-468}{468}; II, \Go{\Here-f-2-588}{588}.}
\IndexLine{0}{Sylow's theorems II, \Go{\Here-f-2-121}{121}, \Go{\Here-f-2-125}{125}.}
\IndexLine{0}{Symmetric determinants I, \Go{\Here-f-1-69}{69}.}
\IndexLine{1}{--- functions I, \Go{\Here-f-1-138}{138}, \Go{\Here-f-1-144}{144}, \Go{\Here-f-1-147}{147}.}
\IndexLine{1}{--- fundamental functions I, \Go{\Here-f-1-139}{139}.}
\IndexLine{1}{--- group I, \Go{\Here-f-1-492}{492}.}
\IndexLine{0}{Symmetric group, its normal divisors I, \Go{\Here-f-1-602}{602}.}
\IndexLine{0}{System of exponents of numbers II, \Go{\Here-f-2-685}{685}.}
\IndexLine{0}{System of exponents of units II, \Go{\Here-f-2-679}{679}.}
\IndexLine{0}{System of forms of the cubic form I, \Go{\Here-f-1-196}{196}.}
\IndexLine{1}{--- of the biquadratic form I, \Go{\Here-f-1-203}{203}, \Go{\Here-f-1-206}{206}.}
\IndexLine{0}{System of residues I, \Go{\Here-f-1-359}{359}; II, \Go{\Here-f-2-541}{541}.}
\IndexLine{0}{Syzygetic and azygetic systems of double tangents II, \Go{\Here-f-2-362}{362}.}
\IndexLine{3}{---~---~--- complexes of double tangents II, \Go{\Here-f-2-366}{366}.}
\IndexLetter{T}
\IndexLine{0}{Tangents of a curve II, \Go{\Here-f-2-326}{326}.}
\IndexLine{0}{Taylor's expansion I, \Go{\Here-f-1-59}{59}.}
\IndexLine{0}{Ternary forms II, \Go{\Here-f-2-322}{322}.}
\IndexLine{1}{--- linear groups of order 168 II, \Go{\Here-f-2-433}{433}.}
\IndexLine{2}{---~--- congruence group of order 168 II, \Go{\Here-f-2-475}{475}.}
\IndexLine{0}{Tetrahedral group II, \Go{\Here-f-2-212}{212}.}
\IndexLine{1}{--- in the congruence field II, \Go{\Here-f-2-276}{276}.}
\IndexLine{0}{Theory of cyclotomy I, \Go{\Here-f-1-408}{408}, \Go{\Here-f-1-554}{554}.}
\IndexLine{0}{Total resolvents I, \Go{\Here-f-1-512}{512}.}
\IndexLine{0}{Trace I, \Go{\Here-f-1-461}{461}; II, \Go{\Here-f-2-494}{494}.}
\IndexLine{0}{Transcendence of the number $e$ II, \Go{\Here-f-2-751}{751}.}
\IndexLine{1}{--- of the number $\pi$ II, \Go{\Here-f-2-756}{756}.}
\IndexLine{0}{Transcendental functions for the solution of the icosahedral equation II, \Go{\Here-f-2-429}{429}.}
\IndexLine{1}{--- numbers II, \Go{\Here-f-2-745}{745}.}
\IndexLine{0}{Transformation of a group I, \Go{\Here-f-1-506}{506}.}
\IndexLine{1}{--- of the quadratic form into a sum of squares I, \Go{\Here-f-1-181}{181}.}
\IndexLine{1}{--- of forms of degree $n$ I, \Go{\Here-f-1-185}{185}.}
\IndexLine{1}{--- of the cubic equation I, \Go{\Here-f-1-219}{219}.}
\IndexLine{0}{Transformation of the equation of the fifth degree I, \Go{\Here-f-1-230}{230}.}
\IndexLine{0}{Transformed substitutions II, \Go{\Here-f-2-156}{156}.}
\IndexLine{0}{Transitive and intransitive groups I, \Go{\Here-f-1-482}{482}, \Go{\Here-f-1-506}{506}.}
\IndexLine{1}{--- permutation group of index 6 of six digits I, \Go{\Here-f-1-628}{628}.}
\IndexLine{0}{Transposed substitutions II, \Go{\Here-f-2-156}{156}.}
\IndexLine{0}{Transpositions I, \Go{\Here-f-1-65}{65}, \Go{\Here-f-1-492}{492}.}
\IndexLine{0}{Triangular coordinates II, \Go{\Here-f-2-322}{322}.}
\IndexLine{0}{Trigonometric solution of pure equations I, \Go{\Here-f-1-111}{111}.}
\IndexLine{2}{---~--- of cubic equations I, \Go{\Here-f-1-349}{349}.}
\IndexLine{0}{Trinomial equations I, \Go{\Here-f-1-352}{352}.}
\IndexLine{0}{Triple equations II, \Go{\Here-f-2-342}{342}.}
\IndexLine{0}{Triple systems II, \Go{\Here-f-2-310}{310}.}
\IndexLine{0}{Tschirnhausen transformation I, \Go{\Here-f-1-170}{170}, \Go{\Here-f-1-210}{210}.}
\IndexLine{2}{---~--- of the cubic equation I, \Go{\Here-f-1-219}{219}.}
\IndexLine{0}{Two-sided numbers I, \Go{\Here-f-1-390}{390}.}
\IndexLetter{U}
\IndexLine{0}{Uncountable sets II, \Go{\Here-f-2-748}{748}.}
\IndexLine{0}{Unicursal curves II, \Go{\Here-f-2-416}{416}.}
\IndexLine{0}{Units I, \Go{\Here-f-1-399}{399}.}
\IndexLine{1}{--- in the field $R(i)$ I, \Go{\Here-f-1-586}{586}.}
\IndexLine{1}{--- in algebraic fields II, \Go{\Here-f-2-510}{510}.}
\IndexLine{1}{--- in the real cyclotomic field II, \Go{\Here-f-2-645}{645}.}
\IndexLine{1}{--- in the field of the eighth roots of unity II, \Go{\Here-f-2-718}{718}.}
\IndexLine{1}{--- independent II, \Go{\Here-f-2-677}{677}.}
\IndexLine{1}{--- fundamental system II, \Go{\Here-f-2-682}{682}.}
\IndexLine{0}{Unknowns I, \Go{\Here-f-1-20}{20}.}
\IndexLine{0}{Upper bound for the roots I, \Go{\Here-f-1-316}{316}.}
\IndexLetter{V}
\IndexLine{0}{Variables in field theory II, \Go{\Here-f-2-499}{499}.}
\IndexLine{0}{Volume II, \Go{\Here-f-2-561}{561}, \Go{\Here-f-2-690}{690}.}
\IndexLetter{W}
\IndexLine{0}{Weight of an invariant I, \Go{\Here-f-1-187}{187}.}
\IndexLine{0}{Wilson's theorem I, \Go{\Here-f-1-428}{428}.}
\IndexLetter{Z}
\IndexLine{0}{Zero I, \Go{\Here-f-1-16}{16}.}
\end{IndexColumns}

\UnitStart{u-2-corr}{2}{Corrections}{Volume II, Corrections}
\begingroup\Corrections
\NextFolio{2}{795}
\CorrHead{Corrections to the first volume.}

\Errat{Page \Go{\Here-f-1-93}{93}, line 6 from the bottom, read $B_h^{(i)}$ instead of $B^{(i)}$.}
\Errat{Page \Go{\Here-f-1-117}{117}, formula (10), read $\sqrt[3]{\dfrac{-b}{2}+\sqrt{R}}$ instead of $\sqrt{\dfrac{-b}{2}+\sqrt{R}}$.}
\Errat{Page \Go{\Here-f-1-158}{158}, formulas (14), interchange $m$ and $n$ on the right.}
\Errat{Page \Go{\Here-f-1-172}{172}, formula (14), read $n-1$ instead of $n+1$.}
\Errat{Page \Go{\Here-f-1-185}{185}, line 9 from the top, read $\Phi'$ instead of $\Phi$.}
\Errat{Page \Go{\Here-f-1-190}{190}, line 11 from the bottom, read $a_1'$ instead of $(n-1)a_1'$.}
\Errat{Page \Go{\Here-f-1-194}{194}, line 7 from the bottom, read $+9$ instead of $-9$.}
\Errat{Page \Go{\Here-f-1-200}{200}, line 7 from the bottom, read \S\,61 instead of \S\,67.}
\Errat{Page \Go{\Here-f-1-202}{202}, line 3 from the bottom, read $u$ instead of $v_1$ (in both formulas).}
\Errat{Page \Go{\Here-f-1-213}{213}, line 6 from the bottom, read $\Phi(\tau,\xi)$ instead of $\Phi(\tau,k)$.}
\Errat{Page \Go{\Here-f-1-221}{221}, line 12 from the bottom, read $\dfrac{2}{9}$ instead of $\dfrac{2}{3}$.}
\Errat{Page \Go{\Here-f-1-222}{222}, lines 4, 5 from the bottom, read $+q_0, -q_0$ instead of $-q_0, +q_0$.}
\Errat{Page \Go{\Here-f-1-233}{233}, lines 4, 7 from the top, read $\tfrac{1}{5}D$ instead of $5D$.}
\Errat{Page \Go{\Here-f-1-236}{236}, line 12 from the top, read $5c^2$ instead of $-5c^2$.}
\Errat{Page \Go{\Here-f-1-251}{251}, line 10 from the top, read $-\psi_3$ instead of $\psi_3$.}
\Errat{Page \Go{\Here-f-1-268}{268}, line 5 from the bottom, read $\tfrac{1}{5}D$ instead of $D$.}
\Errat{Page \Go{\Here-f-1-282}{282}, formula (2), read $f_s$ instead of $f^s$.}
\Errat{Page \Go{\Here-f-1-318}{318}, line 2 from the bottom, read $F(z)$ instead of $F(x)$.}
\Errat{Page \Go{\Here-f-1-332}{332}, formula (5), read $f(\beta)-$ instead of $f(\beta)+$.}
\Errat{Page \Go{\Here-f-1-334}{334}, line 6 from the bottom, read $0{.}00164$ instead of $0{.}0164$.}
\Errat{Page \Go{\Here-f-1-344}{344}, line 6 from the bottom, formula, read $\alpha_n\varphi(\alpha_n)$ and $\varphi(\alpha_n)$ instead of $\alpha_m\varphi(\alpha_m)$ and $\varphi(\alpha_m)$\Sic{2x437}.}
\Errat{Page \Go{\Here-f-1-357}{357}, line 3 from the bottom, read 6 instead of 5.}
\Errat{Pages 378, 379, formulas (13), (14), replace $a_1, b_1, c_1$ by $\pm a_1, \pm b_1, \pm c_1$, and choose the sign so that $c_1$ is positive.}
\Errat{Page \Go{\Here-f-1-402}{402}, lines 6, 7 from the bottom, interchange $a_4=1$ and $a_3=2$.}
\Errat{Page \Go{\Here-f-1-402}{402}, line 4 from the bottom, read 9083 instead of 9183.}
\Errat{Page \Go{\Here-f-1-419}{419}, on this see Supplement I to the second volume.}
\Errat{Page \Go{\Here-f-1-423}{423}, line 15 from the top, read $\dfrac{(n-1)(n-2)}{2}$ instead of $\dfrac{n\cdot n-1}{2}$.}
\Errat{Page \Go{\Here-f-1-423}{423}, line 24 from the top, read $\dfrac{1}{2}\left(\dfrac{(n-1)(n-2)}{2}-\dfrac{n-1}{2}\right) =\dfrac{(n-1)(n-3)}{4}\equiv 0 \pmod{2}$.}

\NFolio{2}{796}\Errat{Page \Go{\Here-f-1-423}{423}, line 3 from the bottom, read $(-1)^{\frac{(n-1)(n-3)}{4}}=+1$ instead of $(-1)^{\frac{n-1}{2}}$.}
\Errat{Page \Go{\Here-f-1-424}{424}, formula (14), read $P=i^{\frac{n-1}{2}}n^{\frac{n-3}{2}}\sqrt{n}$.}
\Errat{Page \Go{\Here-f-1-436}{436}, lines 3, 22 from the top, read $\dfrac{\pi}{n}$ instead of $\pi$.}
\Errat{Page \Go{\Here-f-1-482}{482}, line 8 from the bottom, interchange transitive and intransitive.}
\Errat{Page \Go{\Here-f-1-502}{502}, line 18 from the top, read $\pi_1$ instead of $\pi$.}
\Errat{Page \Go{\Here-f-1-504}{504}, line 9 from the bottom, read $k_{q-1}$ instead of $k_{\nu-1}$.}
\Errat{Page \Go{\Here-f-1-514}{514}, line 5 from the bottom, read $\Theta_1$ instead of $\Theta_i$.}
\Errat{Page \Go{\Here-f-1-531}{531}, line 11 from the top, read $y_1^2$ instead of $y^2$.}
\Errat{Page \Go{\Here-f-1-540}{540}, formula (10), read $\gamma_{e-1}$ instead of $\gamma_{c-1}$.}
\Errat{Page \Go{\Here-f-1-544}{544}, line 15 from the top, read $mB_k=\sum\limits^{\varepsilon}\varepsilon^{-k}(\varepsilon,\alpha)^\nu (\varepsilon^{\lambda_1},\alpha)^{\nu_1}(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\ldots$}
\Errat{Page \Go{\Here-f-1-544}{544}, line 23 from the top, read $\varepsilon^{\lambda_2}$ instead of $\varepsilon^2$.}
\Errat{Page \Go{\Here-f-1-551}{551}, line 15 from the top, read $\alpha_k$ instead of $\alpha^k$.}
\Errat{Page \Go{\Here-f-1-592}{592}, line 8 from the bottom, read: which holds only for $b=0$, $a=\pm 1$ or $a=0$, $b=\pm 1$ or $a=b=\pm 1$.}
\Errat{Page \Go{\Here-f-1-612}{612}, line 12 from the top, read $1-a$ instead of $a-b$.}
\Errat{Page \Go{\Here-f-1-618}{618}, line 1 from the bottom, read $c_1^h$ instead of $c_1$.}
\Errat{Page \Go{\Here-f-1-623}{623}, line 6 from the bottom, read $a_6$ instead of $\alpha_6$.}
\Errat{Page \Go{\Here-f-1-636}{636}, lines 18, 21 from the top, read $-g^{n-1}+1$ instead of $g^{n-1}-1$.}
\Errat{Page \Go{\Here-f-1-639}{639}, lines 10, 27 from the top, read $n-2$, $n-3$ instead of $n-1$, $n-2$.}
\Errat{Page \Go{\Here-f-1-641}{641}, line 1 from the top, read (6) instead of (5).}
\Errat{Page \Go{\Here-f-1-646}{646}, line 11 from the top, read rational in $\mathfrak{K}(\mathfrak{f}_0)$ instead of rational.}
\Errat{Page \Go{\Here-f-1-646}{646}, lines 14, 19, 22, 26 from the top, read $\mathfrak{K}(\mathfrak{f}_0)$ instead of $\mathfrak{K}$.}
\Errat{Page \Go{\Here-f-1-646}{646}, lines 17, 18 from the top, delete from ``All quantities'' onward.}
\Errat{Page \Go{\Here-f-1-646}{646}, lines 1, 2 from the bottom, delete from ``the others'' onward.}
\Errat{Page \Go{\Here-f-1-653}{653}, line 4 from the top, read $-A_4 r\varrho$ instead of $+A_4 r\varrho$.}
\Errat{Page \Go{\Here-f-1-653}{653}, line 5 from the top, read $+A_2\varrho'$ instead of $-A_2\varrho'$.}
\CorrHead{Corrections to the second volume.}

\Errat{Page \Go{\Here-f-2-15}{15}, line 19 from the top, read $N$ instead of $P$.}
\Errat{Page \Go{\Here-f-2-16}{16}, lines 12, 13 from the top, interchange $P$ and $Q$.}
\Errat{Page \Go{\Here-f-2-21}{21}, line 19 from the top, read (17) instead of (13).}
\Errat{Page \Go{\Here-f-2-26}{26}, line 17 from the top, read \S\,6, 4 instead of \S\,6, 2.}
\Errat{Page \Go{\Here-f-2-569}{569}, line 5 from the bottom, in the exponent read $n-\nu$ instead of $\mu-\nu$.}
\Errat{Page \Go{\Here-f-2-592}{592}, lines 6, 3 from the bottom, read $\gamma^{P^{f-1}}$ instead of $\gamma^{P^f-1}$.}
\par\endgroup

\bookmark[dest=en-u-3-front,level=1]{Volume III (1908)}%
\UnitStart{u-3-front}{3}{Title page and preface}{Volume III, Title and preface}
\TitleLeaf{page}{\begin{center}\NFolio{3}{II}{\Huge LEHRBUCH}\\[9pt]
{\small \Wide{DER}}\\[9pt]
{\Huge \Wide{ALGEBRA}}\\[3pt]
{\large [TEXTBOOK OF ALGEBRA]}\\[15pt]
{\small \Wide{BY}}\\[9pt]
{\LARGE HEINRICH WEBER}\\[1pt]
{\small PROFESSOR OF MATHEMATICS AT THE UNIVERSITY OF STRASSBURG}\\[12pt]
\rule{2cm}{0.4pt}\\[18pt]
{\Large \textbf{\Wide{SECOND EDITION}}}\\[18pt]
\rule{2cm}{0.4pt}\\[18pt]
{\Large \Wide{THIRD VOLUME}}\\[6pt]
\rule{1.5cm}{0.4pt}\\[6pt]
{\small \Wide{WITH TWO FIGURES IN THE TEXT}}\\[30pt]
\rule{.62\linewidth}{.6pt}\\[12pt]
{\large \Wide{BRAUNSCHWEIG}}\\[3pt]
{\small \Wide{PRINTED AND PUBLISHED BY FRIEDRICH VIEWEG AND SON}}\\[3pt]
{\large \Wide{1908}}
\end{center}}
\TitleLeaf{page}{\begin{center}\NFolio{3}{III}{\Large ELLIPTIC}\\[21pt]
{\Large \Wide{FUNCTIONS}}\\[14pt]
{\small \Wide{AND}}\\[12pt]
{\Large ALGEBRAIC NUMBERS}\\[35pt]
{\small \Wide{BY}}\\[14pt]
{\Large HEINRICH WEBER}\\[4pt]
{\small PROFESSOR OF MATHEMATICS AT THE UNIVERSITY OF STRASSBURG}\\[35pt]
{\large SECOND EDITION}\\[21pt]
{\small \Wide{WITH TWO FIGURES IN THE TEXT}}\\[39pt]
{\large \Wide{BRAUNSCHWEIG}}\\[4pt]
\Wide{PRINTED AND PUBLISHED BY FRIEDRICH VIEWEG AND SON}\\[4pt]
{\large \Wide{1908}}
\end{center}}
\TitleLeaf{small}{\begin{center}\NFolio{3}{IV}\rule{.62\linewidth}{.6pt}

\vskip 7pt All rights,\\
in particular that of translation into foreign languages, reserved.

\vskip 7pt \rule{3cm}{0.4pt}

\vskip 7pt Published May 24, 1908.\\
Privilege of Copyright in the United States reserved under the Act\\
approved March 3, 1905 by \Wide{Friedr. Vieweg \& Sohn}, Braunschweig,\\
Germany.

\vskip 7pt \rule{.62\linewidth}{.6pt}
\end{center}}
\PrefaceHead{PREFACE.}
\NFolio{3}{VII}After many delays, I have the good fortune at last to carry out the plan to continue my Lehrbuch der Algebra that I announced twelve years ago in the preface to the first edition of the second volume. Thanks to the cooperation of the publishers, this third volume of the Algebra also appears as the second edition of ``Elliptische Functionen und algebraische Zahlen'', first printed in 1891.

It is concerned chiefly with extending the many applications of algebra, and particularly of the theory of quadratic fields, to the problems that arose out of elliptic functions. These problems give us the first example beyond cyclotomy of algebraic numbers whose laws are known to some extent. As a basis for this, I treat quadratic fields with negative discriminant in greater detail. Here too, of course, I have not achieved everything I had set myself as my ultimate goal. Thus I have had to set aside the development of the theory of relatively cyclic fields---only for the time being, I hope.

On the other hand, in response to a request made of me more than once, I have added an outline of the theory of algebraic functions on an arithmetical basis. It
\NFolio{3}{VIII}follows in essentials the paper by Dedekind and me in vol. 92 of Crelle's Journal, but by using the theory of functionals on which I based the theory of algebraic numbers in the second volume, it achieves, I think, a simplification.

\smallskip
Strassburg, May 1908.

\Signed{H. Weber.}

\UnitStart{u-3-toc}{3}{Weber’s table of contents}{Volume III, Contents}
\TocHead{\NFolio{3}{IX}Table of contents.}
\TocBook{First Book.}{Analytic part.}
\TocChap{First Chapter.}{The elliptic integrals.}{c-3-1}
\TocSec{3}{1}{Definition of the elliptic integrals}{3}
\TocSec{3}{2}{Cross ratios}{5}
\TocSec{3}{3}{Linear transformation of the elliptic differential}{8}
\TocSec{3}{4}{Legendre's normal form}{11}
\TocSec{3}{5}{Weierstrass's normal form}{13}
\TocSec{3}{6}{Elliptic curves}{18}
\TocSec{3}{7}{Elliptic space curves of the fourth order}{23}
\TocSec{3}{8}{Jacobi's principle of transformation}{30}
\TocSec{3}{9}{The transformation of the second degree}{32}
\TocSec{3}{10}{The transformation of the third degree}{35}
\TocSec{3}{11}{The three kinds of elliptic integrals}{38}
\TocSec{3}{12}{Representation of the elliptic integrals by the simplest fundamental integrals}{40}
\TocSec{3}{13}{The addition theorem}{43}
\TocSec{3}{14}{Origin of the elliptic functions}{49}
\TocChap{Second Chapter.}{Theta functions.}{c-3-2}
\TocSec{3}{15}{What is assumed from the theory of functions}{53}
\TocSec{3}{16}{Periodicity}{56}
\TocSec{3}{17}{The functions $T$}{60}
\TocSec{3}{18}{Relations between related $T$-functions}{65}
\TocSec{3}{19}{$T$-functions of the first order}{67}
\TocSec{3}{20}{The $\vartheta$-function}{69}
\TocSec{3}{21}{The theta functions of different characteristics. Principal characteristics}{71}
\TocSec{3}{22}{The addition theorem}{76}
\TocSec{3}{23}{The derivatives of the $\vartheta$-functions}{81}
\TocSec{3}{24}{Representation of the $\vartheta$-functions by infinite products}{83}
\TocSec{3}{25}{\NFolio{3}{X}Representation of the $\vartheta$-functions by infinite series}{86}
\TocSec{3}{26}{Expansion of $\vartheta$-quotients}{88}
\TocChap{Third Chapter.}{Transformation of the theta functions.}{c-3-3}
\TocSec{3}{27}{The principle of transformation}{93}
\TocSec{3}{28}{Composition of the transformations}{96}
\TocSec{3}{29}{Composition of the transformations from simpler ones}{99}
\TocSec{3}{30}{The linear fundamental transformations}{101}
\TocSec{3}{31}{The linear fundamental transformations of the $\vartheta$-functions}{103}
\TocSec{3}{32}{The principal transformations of the second order of the $\vartheta$-functions}{105}
\TocSec{3}{33}{The principal transformations of odd order}{110}
\TocSec{3}{34}{The functions $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$}{112}
\TocSec{3}{35}{Weierstrass's $\sigma$-function}{116}
\TocSec{3}{36}{The functions $\sigma_{00}, \sigma_{01}, \sigma_{10}$}{119}
\TocSec{3}{37}{Representation of the $\sigma$-functions by $\vartheta$-functions}{122}
\TocSec{3}{38}{Linear transformations of the function $\eta(\omega)$}{124}
\TocSec{3}{39}{Linear transformation of the $\vartheta$-functions}{130}
\TocSec{3}{40}{Linear transformation of the functions $f(\omega), f_1(\omega), f_2(\omega)$}{132}
\TocChap{Fourth Chapter.}{The elliptic functions.}{c-3-4}
\TocSec{3}{41}{Connection of the $\vartheta$-functions with the elliptic integrals}{135}
\TocSec{3}{42}{Jacobi's elliptic functions}{137}
\TocSec{3}{43}{Jacobi's functions $\Theta(v)$, $H(v)$}{141}
\TocSec{3}{44}{Addition theorem of the elliptic functions}{142}
\TocSec{3}{45}{The linear transformation of the elliptic functions}{147}
\TocSec{3}{46}{Weierstrass's $\wp$-function}{150}
\TocSec{3}{47}{The elliptic transcendents of the second kind}{153}
\TocSec{3}{48}{The elliptic transcendents of the third kind}{156}
\TocSec{3}{49}{Weierstrass's transcendents of the second and third kind}{160}
\TocSec{3}{50}{Expansions of the elliptic functions}{162}
\TocChap{Fifth Chapter.}{The modular functions.}{c-3-5}
\TocSec{3}{51}{The elliptic differential equations}{166}
\TocSec{3}{52}{The independent variable $\varkappa^2$. Linear differential equation for $K$}{167}
\TocSec{3}{53}{The solutions of the equation $j(\omega) = j(\omega')$}{174}
\TocSec{3}{54}{The modular functions}{176}
\TocSec{3}{55}{Representation of the elliptic functions by $v$ and $\varkappa^2$}{181}
\TocSec{3}{56}{Power series for Weierstrass's functions $\wp(u), \sigma(u)$}{185}
\TocChap{Sixth Chapter.}{Multiplication and division of the elliptic functions.}{c-3-6}
\TocSec{3}{57}{Multiplication of the elliptic functions}{190}
\TocSec{3}{58}{Multiplication of the function $\wp(u)$}{196}
\TocSec{3}{59}{\NFolio{3}{XI}Division by 2}{200}
\TocSec{3}{60}{Division by an odd number}{202}
\TocSec{3}{61}{The division of the periods}{204}
\TocSec{3}{62}{The Abelian relations}{205}
\TocSec{3}{63}{The Galois group of the division equation}{208}
\TocSec{3}{64}{The irreducible factors of the division equation}{216}
\TocSec{3}{65}{Reduction of the division equation to transformation equations}{217}
\TocChap{Seventh Chapter.}{Theory of the transformation equations.}{c-3-7}
\TocSec{3}{66}{Formation of transformation equations}{225}
\TocSec{3}{67}{Special transformation equations}{228}
\TocSec{3}{68}{Second representation of the roots of the transformation equations}{231}
\TocSec{3}{69}{The invariant equation}{237}
\TocSec{3}{70}{Transformation equations of the first level}{245}
\TocSec{3}{71}{The transformation equations for $\gamma_2$ and $\gamma_3$}{247}
\TocSec{3}{72}{Multiplier equations of the first level}{248}
\TocSec{3}{73}{Schlaefli's modular equations}{256}
\TocSec{3}{74}{The form of Schlaefli's modular equations}{265}
\TocSec{3}{75}{The irrational forms of the modular equations}{269}
\TocSec{3}{76}{Composite degrees of transformation}{274}
\TocSec{3}{77}{Geometric interpretation of the irrational modular equations as correspondences}{280}
\TocChap{Eighth Chapter.}{The group of the transformation equations and the equation of degree 5.}{c-3-8}
\TocSec{3}{78}{The Galois group of the transformation equations for a prime degree}{284}
\TocSec{3}{79}{Investigation of the group $\mathfrak{L}_0$}{290}
\TocSec{3}{80}{Normal divisors of the group $\mathfrak{L}_0$}{294}
\TocSec{3}{81}{Non-normal divisors of $\mathfrak{L}_0$}{299}
\TocSec{3}{82}{Divisors of $\mathfrak{L}_0$ of index $p$ for $p = 5, 7, 11$}{305}
\TocSec{3}{83}{Various resolvents of degree 5 for the 5th degree of transformation}{309}
\TocBook{Second Book.}{Quadratic fields.}
\TocChap{Ninth Chapter.}{Discriminant.}{c-3-9}
\TocSec{3}{84}{Definition of the discriminants}{321}
\TocSec{3}{85}{The extended Legendre-Jacobi symbol}{322}
\TocSec{3}{86}{The Gauss sums}{328}
\TocChap{\NFolio{3}{XII}Tenth Chapter.}{Algebraic numbers and forms.}{c-3-10}
\TocSec{3}{87}{Ideals and forms in algebraic fields}{330}
\TocSec{3}{88}{Ideal classes and classes of forms}{333}
\TocSec{3}{89}{Composition of forms and multiplication of ideals}{335}
\TocChap{Eleventh Chapter.}{Ideals in quadratic fields.}{c-3-11}
\TocSec{3}{90}{Discriminant of the quadratic field}{338}
\TocSec{3}{91}{Ideals and forms in quadratic fields}{340}
\TocSec{3}{92}{Prime ideals in the quadratic field}{342}
\TocSec{3}{93}{Representation of numbers as ideal norms}{344}
\TocSec{3}{94}{The law of quadratic reciprocity}{345}
\TocSec{3}{95}{Equivalent forms and ideals in the quadratic field}{347}
\TocChap{Twelfth Chapter.}{Orders in the quadratic field.}{c-3-12}
\TocSec{3}{96}{Discriminants of the orders}{351}
\TocSec{3}{97}{Orders and ideals}{353}
\TocChap{Thirteenth Chapter.}{Equivalence with respect to number groups.}{c-3-13}
\TocSec{3}{98}{Number groups in the orders}{358}
\TocSec{3}{99}{Equivalence in the orders}{361}
\TocSec{3}{100}{Ideal classes with respect to the orders}{362}
\TocChap{Fourteenth Chapter.}{Composition of forms and ideals.}{c-3-14}
\TocSec{3}{101}{Composition in the orders}{368}
\TocSec{3}{102}{Composition of the orders}{373}
\TocChap{Fifteenth Chapter.}{Genera of the quadratic forms.}{c-3-15}
\TocSec{3}{103}{Representation of numbers by quadratic forms}{376}
\TocSec{3}{104}{Characters and genera of quadratic forms}{380}
\TocSec{3}{105}{Application of the Legendre symbol}{385}
\TocSec{3}{106}{The genera of the ideal classes}{388}
\TocSec{3}{107}{Composition of the norm residue groups}{389}
\TocSec{3}{108}{Norm residues of prime powers}{390}
\TocSec{3}{109}{The genera of ideals}{395}
\TocChap{\NFolio{3}{XIII}Sixteenth Chapter.}{Class number in quadratic fields.}{c-3-16}
\TocSec{3}{110}{Fundamental units in the orders}{398}
\TocSec{3}{111}{Dirichlet's limit formula}{402}
\TocSec{3}{112}{Class number}{405}
\TocSec{3}{113}{The number of genera}{409}
\TocBook{Third Book.}{Complex multiplication.}
\TocChap{Seventeenth Chapter.}{Elliptic functions and quadratic forms.}{c-3-17}
\TocSec{3}{114}{Singular periods of the doubly periodic functions}{413}
\TocSec{3}{115}{The singular values of the invariant $j(\omega)$}{418}
\TocSec{3}{116}{Class number relations}{423}
\TocSec{3}{117}{Arithmetic nature of the class function $H_m(u)$}{426}
\TocSec{3}{118}{Composition of the quadratic forms}{428}
\TocSec{3}{119}{The discriminant of the invariant equation}{431}
\TocChap{Eighteenth Chapter.}{Galois group of the class equation.}{c-3-18}
\TocSec{3}{120}{Relations between the class invariants of the same discriminant}{435}
\TocSec{3}{121}{Separation of the opposite classes}{437}
\TocSec{3}{122}{Irreducibility}{442}
\TocSec{3}{123}{Relations between the class invariants in the different orders}{450}
\TocSec{3}{124}{Class fields and order fields}{455}
\TocChap{Nineteenth Chapter.}{Calculation of the class invariants.}{c-3-19}
\TocSec{3}{125}{The class invariant $\gamma_2$}{457}
\TocSec{3}{126}{The class invariants $f(\omega)^{24}$}{462}
\TocSec{3}{127}{The powers of $f(\omega)$ as class invariants}{467}
\TocSec{3}{128}{The first cases of the calculation of $f(\sqrt{-m})$}{474}
\TocSec{3}{129}{Application of the transformation of the second order to the calculation of class invariants}{476}
\TocSec{3}{130}{Calculation of class invariants from Schlaefli's modular equations}{477}
\TocSec{3}{131}{Calculation of class invariants from the irrational forms of the modular equations}{485}
\TocSec{3}{132}{\NFolio{3}{XIV}Schlaefli's modular equation for the 23rd degree of transformation}{489}
\TocSec{3}{133}{The resolvents of degrees 7 and 11 for the 7th and 11th degree of transformation}{491}
\TocChap{Twentieth Chapter.}{The multiplier equation in complex multiplication.}{c-3-20}
\TocSec{3}{134}{The class invariant $\gamma_3(\omega)$}{500}
\TocSec{3}{135}{The class invariants $\varkappa^2$ and $\varkappa$}{505}
\TocSec{3}{136}{Square degrees of transformation}{507}
\TocSec{3}{137}{Reduction of odd discriminants to even ones}{512}
\TocSec{3}{138}{Splitting the class equation by genera}{513}
\TocSec{3}{139}{Examples}{521}
\TocChap{Twenty-first Chapter.}{The norms of the class invariants $f(\omega)$.}{c-3-21}
\TocSec{3}{140}{Convergence of an infinite series}{525}
\TocSec{3}{141}{Kronecker's limit formula}{526}
\TocSec{3}{142}{The norms of the class invariants $f(\omega)$}{533}
\TocSec{3}{143}{Partial norms of $f(\omega)$}{541}
\TocSec{3}{144}{Calculation of some further class invariants}{545}
\TocChap{Twenty-second Chapter.}{Cayley's expansion of the modular functions.}{c-3-22}
\TocSec{3}{145}{Limiting values for $s = 1$}{548}
\TocSec{3}{146}{A theorem on the convergence of series}{551}
\TocSec{3}{147}{Expansion of $f, f_1, f_2$}{553}
\TocSec{3}{148}{Elementary derivation of the expansions}{557}
\TocSec{3}{149}{Expansions for the function $\log\eta(\omega)$}{559}
\TocBook{Fourth Book.}{Class fields.}
\TocChap{Twenty-third Chapter.}{The division field.}{c-3-23}
\TocSec{3}{150}{The homogeneous Weierstrass functions}{563}
\TocSec{3}{151}{The complex multiplication of the function $\wp(u)$}{566}
\TocSec{3}{152}{The poles of the function $\wp(\mu u)$}{568}
\TocSec{3}{153}{The function $\tau(u)$}{571}
\TocSec{3}{154}{The division field}{573}
\TocSec{3}{155}{Multiplication of the elliptic functions for an odd multiplier}{576}
\TocSec{3}{156}{Transition to the singular moduli}{581}
\TocSec{3}{157}{\NFolio{3}{XV}Complex multipliers}{583}
\TocSec{3}{158}{Decomposition of the function $A(x)$}{590}
\TocSec{3}{159}{Prime ideals}{592}
\TocSec{3}{160}{Prime ideals of the first degree in $\mathfrak{T}_{\mathfrak{m}}$}{594}
\TocSec{3}{161}{Number groups and ideal groups}{596}
\TocSec{3}{162}{The ideals of the principal classes divisible by an ideal}{599}
\TocSec{3}{163}{The Dirichlet sums}{602}
\TocSec{3}{164}{The class field}{607}
\TocSec{3}{165}{Prime ideals in the classes}{611}
\TocSec{3}{166}{Prime ideals in the ideal classes}{612}
\TocSec{3}{167}{Primes in linear forms}{613}
\TocSec{3}{168}{Reduction of the class equation in the cyclotomic fields}{616}
\TocSec{3}{169}{Relation of the division fields to the class field}{619}
\TocBook{Fifth Book.}{Algebraic functions.}
\TocChap{Twenty-fourth Chapter.}{Algebraic functions of one variable.}{c-3-24}
\TocSec{3}{170}{Introductory remarks}{623}
\TocSec{3}{171}{Definition of algebraic functions}{624}
\TocSec{3}{172}{Norms and traces}{627}
\TocSec{3}{173}{Discriminants}{631}
\TocSec{3}{174}{The power sums}{632}
\TocSec{3}{175}{Integral functions of $z$}{635}
\TocSec{3}{176}{Minimal basis and field discriminant}{637}
\TocChap{Twenty-fifth Chapter.}{Functionals.}{c-3-25}
\TocSec{3}{177}{Rational functionals}{640}
\TocSec{3}{178}{Functionals of the field $\overline{\Omega}$}{642}
\TocSec{3}{179}{Integral functionals of the field $\overline{\Omega}$}{643}
\TocSec{3}{180}{Divisibility of functionals. Units}{644}
\TocSec{3}{181}{Greatest common divisor}{645}
\TocSec{3}{182}{Prime functionals in $\overline{\Omega}$}{646}
\TocSec{3}{183}{Bases and basis forms of the functionals}{651}
\TocSec{3}{184}{Basis form and branch functional}{654}
\TocSec{3}{185}{The fractional functions in $\Omega$ and Taylor's expansion}{658}
\TocSec{3}{186}{Birational transformation}{660}
\TocChap{Twenty-sixth Chapter.}{Numerical values of the algebraic functions.}{c-3-26}
\TocSec{3}{187}{The point}{663}
\TocSec{3}{188}{Order numbers}{666}
\TocSec{3}{189}{\NFolio{3}{XVI}Polygons}{667}
\TocSec{3}{190}{Branch points and branch numbers}{669}
\TocSec{3}{191}{Polygon quotients and polygon classes}{670}
\TocSec{3}{192}{Families of polygons}{672}
\TocSec{3}{193}{Normal bases}{676}
\TocSec{3}{194}{Differential quotients}{679}
\TocSec{3}{195}{Representation of the differential quotients by polygon quotients}{682}
\TocSec{3}{196}{Genus of the field $\Omega$}{685}
\TocChap{Twenty-seventh Chapter.}{Algebraic and Abelian differentials.}{c-3-27}
\TocSec{3}{197}{Differentials in $\Omega$}{688}
\TocSec{3}{198}{The family of polygons of the first kind}{690}
\TocSec{3}{199}{The Riemann-Roch theorem}{695}
\TocSec{3}{200}{Differentials of the second and third kind}{699}
\TocSec{3}{201}{The residues}{702}
\TocBook{}{Tables.}
\TocLine{3}{I. Developments of the sixteen $\vartheta$-quotients (\Go{\Here-f-3-88}{p.~88})}{711}
\TocLine{3}{II. Second form of the development of the sixteen $\vartheta$-quotients (\Go{\Here-f-3-91}{p.~91})}{713}
\TocLine{3}{III. Development of the $\vartheta$-quotients in trigonometric series (\Go{\Here-f-3-92}{p.~92})}{716}
\TocLine{3}{IV. Developments of the elliptic functions (\Go{\Here-f-3-163}{p.~163})}{718}
\TocLine{3}{V. Development of the transcendents of the second kind (\Go{\Here-f-3-164}{p.~164})}{720}
\TocLine{3}{VI. List of class invariants (for the nineteenth chapter)}{721}
\TocLine{3}{Alphabetical index}{727}

\UnitStart{c-3-1}{3}{Chapter 1. The elliptic integrals.}{Volume III, Chapter 1}
\NextFolio{3}{1}\BookHead{First Book.}{Analytic part.}
\NextFolio{3}{3}\ChapterHead{First Chapter.}{The elliptic integrals.}
\WSec{3}{1}{Definition of the elliptic integrals.}{Definition of the elliptic integrals.}
When a systematic treatment of the integral calculus reaches the point where algebraic integrals involving the square root of a function of the first or second degree are reduced to integrals of rational functions, the learner comes up against a barrier they cannot get past with the tools they have had at their disposal up to that point. The effort to extend those tools so as to bring the next class of integrals within reach of investigation was historically what prompted a closer study of elliptic integrals and the introduction of elliptic functions; it is also the most natural and intelligible starting point for anyone being introduced to the theory of these functions. Our first task, then, will be to get to know the elliptic integrals and their most important properties.

We shall start from the following definition of an elliptic integral. Let $f(x)$ be an integral rational function of the third or fourth degree with four distinct roots,
\Weq{}{1}{f(x) = a_0 x^4 + 4 a_1 x^3 + 6 a_2 x^2 + 4 a_3 x + a_4,}
where $a_0$ and $a_1$ do not both vanish; further, let $\Phi(x, y)$ be an arbitrary integral or fractional rational function of the two arguments $x, y$. Then
\[\int \Phi(x, \sqrt{f(x)})\, dx\]
is the general \emph{elliptic integral}, and
\[\Phi(x, \sqrt{f(x)})\, dx\]
\NFolio{3}{4}is the general \emph{elliptic differential}. This general integral and differential can, however, be reduced to substantially simpler ones. First, $\Phi$ can be written in the form
\[\frac{A + B\sqrt{f(x)}}{C + D\sqrt{f(x)}},\]
where $A$, $B$, $C$, $D$ are integral rational functions of $x$, and then, by multiplying numerator and denominator by $C - D\sqrt{f(x)}$, in the form
\[\Psi(x) + \frac{\Phi(x)}{\sqrt{f(x)}},\]
where $\Psi(x)$ and $\Phi(x)$ are integral or fractional rational functions of $x$, namely
\[\Psi(x) = \frac{AC - BDf(x)}{C^2 - D^2f(x)},\]
\[\Tight \Phi(x) = \frac{(BC - AD)f(x)}{C^2 - D^2f(x)}.\]

We now set aside the rational integral
\[\int \Psi(x)\, dx,\]
which leads to logarithms and algebraic functions, and concern ourselves only with the elliptic integral
\Weq{}{2}{\int \frac{\Phi(x)\, dx}{\sqrt{f(x)}}}
or the corresponding elliptic differential
\Weq{e-3-1-3}{3}{\Phi(x) \frac{dx}{\sqrt{f(x)}}.}

It is sometimes useful to consider this differential in homogeneous form. To do so, we replace $x$ by the ratio of two variables $x:y$, and hence $dx$ by
\[\frac{y\, dx - x\, dy}{y^2}.\]
If then
\[f(x, y) = a_0 x^4 + 4 a_1 x^3 y + 6 a_2 x^2 y^2 + 4 a_3 x y^3 + a_4 y^4\]
and $\Phi(x, y)$ is a homogeneous function of order zero, our elliptic differential takes the form
\Weq{e-3-1-4}{4}{\Phi(x, y) \frac{y\, dx - x\, dy}{\sqrt{f(x, y)}}.}

\NFolio{3}{5}The task before us now is twofold. By introducing new variables we are to transform the differential
\Weq{e-3-1-5}{5}{\frac{dx}{\sqrt{f(x)}} \quad \text{or} \quad \frac{y\,dx-x\,dy}{\sqrt{f(x,y)}}}
into another of the same form, but with the function under the square root sign simplified as far as possible and, in particular, made to depend on as few parameters as possible (\Go{\Here-s-3-3}{\S~3}, 4, 5). Our second task is to decompose the general differential \Go{\Here-e-3-1-3}{(3)} or \Go{\Here-e-3-1-4}{(4)} into other similar differentials in which the function $\Phi(x)$ or $\Phi(x,y)$ is as simple as possible (\Go{\Here-s-3-12}{\S~12}).

The function $f(x)$ can be decomposed into linear factors (Vol. I, \Go{\Here-s-1-30}{\S~33}). We therefore also write
\[f(x) = a_0(x-x_1)(x-x_2)(x-x_3)(x-x_4).\]

Imagine the quantities $x, x_1, x_2, \ldots$ plotted as abscissas of points on a straight line from an arbitrary origin, positive ones on one side and negative ones on the other (for example, positive to the right and negative to the left). The differences $x-x_1, x-x_2, x-x_3, x-x_4$ then represent the distances of the point $x$ from $x_1, x_2, x_3, x_4$, counted as positive when $x$ lies on the positive side of $x_1, x_2, \ldots$. In the same sense $x_2-x_1$ is the distance of the point $x_2$ from $x_1$, and so on.

We also write the differences more briefly as $(xx_1),\Br  (xx_2),\Br  \ldots\Br  (x_2x_1),\Br  \ldots$. We use this notation, however, only to make things easier to follow, and we do not rule out imaginary points on the line.

\WSec{3}{2}{Cross ratios.}{Cross ratios.}
The simplest means of simplifying the elliptic differential rests on the linear transformation of the function $f(x)$ (Vol. I, \Go{\Here-s-1-61}{\S~67}). Let $\alpha, \beta, \gamma, \delta$ be four arbitrary constants whose determinant
\Weq{}{1}{\alpha\delta - \beta\gamma = r}
is nonzero. We put
\Weq{e-3-2-2}{2}{x = \frac{\alpha x' + \beta}{\gamma x' + \delta},}
\NFolio{3}{6}and call this a \emph{linear substitution}. If, as in \Go{\Here-s-3-1}{\S~1}, we interpret $x$ and $x'$ as points on two straight lines $L$ and $L'$, then \Go{\Here-e-3-2-2}{(2)} establishes a \emph{one-to-one correspondence} between the points of $L$ and $L'$, a \emph{mapping}. The values $x=\infty$ and $x'=\infty$ correspond to the infinitely distant parts of the lines, which we also regard as definite points. The point $x'=\infty$ then corresponds to the point $x=\alpha:\gamma$, and the point $x=\infty$ to the point $x'=-\delta:\gamma$; only when $\gamma=0$, so that substitution \Go{\Here-e-3-2-2}{(2)} is \emph{integral}, do the points at infinity on $L$ and $L'$ correspond to each other.

Substitution \Go{\Here-e-3-2-2}{(2)} does not change if all four transformation coefficients are multiplied by the same factor. The determinant $r$ is multiplied by the square of this factor, so the factor can be chosen to give the determinant any prescribed value, for example 1.

If we apply substitution \Go{\Here-e-3-2-2}{(2)} to any two points $x_1, x_2$ and the corresponding $x_1', x_2'$, we get
\[(x_1x_2) = \frac{r\,(x_1'x_2')}{(\gamma x_1'+\delta)(\gamma x_2'+\delta)},\]
and if we include a second pair of points $x_3, x_4$ and the corresponding $x_3', x_4'$, we get
\[(x_1x_2)(x_3x_4) = \frac{r^2(x_1'x_2')(x_3'x_4')}{(\gamma x_1'+\delta)(\gamma x_2'+\delta)(\gamma x_3'+\delta)(\gamma x_4'+\delta)}.\]

If we interchange $x_2$ and $x_3$ here and form the quotient, we find
\Weq{e-3-2-3}{3}{\frac{(x_1x_2)(x_3x_4)}{(x_1x_3)(x_2x_4)} = \frac{(x_1'x_2')(x_3'x_4')}{(x_1'x_3')(x_2'x_4')}.}

The expression on the left is called the \emph{cross ratio} of the pair of points $x_1x_4$ to the pair $x_2x_3$. Thus this formula contains the theorem:

\emph{The cross ratio of two pairs of points is invariant under a simultaneous linear transformation of the four points.}

Four points can be split into two pairs in six ways. Now if we put
\[\begin{aligned}
a &= (x_2x_3)(x_1x_4) \\
b &= (x_3x_1)(x_2x_4), \\
c &= (x_1x_2)(x_3x_4),
\end{aligned}\]
\NFolio{3}{7}we have the identity
\Weq{e-3-2-4}{4}{a+b+c=0,}
and we get the six cross ratios
\Weq{}{5}{\begin{aligned}
&-\frac{c}{b},\quad -\frac{a}{c},\quad -\frac{b}{a},\\
&-\frac{b}{c},\quad -\frac{c}{a},\quad -\frac{a}{b};
\end{aligned}}
if for the first of these we put $-c:b=\varkappa^2$, then from \Go{\Here-e-3-2-4}{(4)} we get the six:
\Weq{e-3-2-6}{6}{\varkappa^2,\quad 1-\frac{1}{\varkappa^2},\quad \frac{1}{1-\varkappa^2},\quad \frac{1}{\varkappa^2},\quad \frac{\varkappa^2}{\varkappa^2-1},\quad 1-\varkappa^2.}

Thus the six cross ratios of the four points are expressed \emph{linearly} in terms of any one of them.

When $x_1, x_2, x_3, x_4$ are permuted, $a, b, c$ are permuted and change their signs, but in such a way that either all three signs change at once or all remain unchanged. For example, we get the following for the transpositions:
\[\begin{aligned}
(14)\ \text{and}\ (23) & \begin{pmatrix} a & b & c \\ -a & -c & -b \end{pmatrix} \\
(24)\ \text{and}\ (31) & \begin{pmatrix} a & b & c \\ -c & -b & -a \end{pmatrix} \\
(34)\ \text{and}\ (12) & \begin{pmatrix} a & b & c \\ -b & -a & -c \end{pmatrix}.
\end{aligned}\]

If $x_1, x_2, x_3, x_4$ are real, then $\varkappa^2$ is a positive proper fraction if and only if $\varkappa^2$ and $1-\varkappa^2$ are positive, that is, if either $a$ and $c$ are positive and $b$ is negative, or $a$ and $c$ are negative and $b$ is positive. This happens when $x_1, x_2, x_3, x_4$ follow one another in that order in increasing value, and in all arrangements obtained from this one by permutations that leave $b$ unchanged. These are the following eight:
\[\begin{array}{cccc}
1 & 2 & 3 & 4 \\
2 & 3 & 4 & 1 \\
3 & 4 & 1 & 2 \\
4 & 1 & 2 & 3 \\
1 & 4 & 3 & 2 \\
4 & 3 & 2 & 1 \\
3 & 2 & 1 & 4 \\
2 & 1 & 4 & 3.
\end{array}\]

\NFolio{3}{8}If we imagine $x_1, x_2, x_3, x_4$ placed in that order on the circumference of a circle, then we always get a positive proper fraction for $\varkappa^2$ when the $x_i$ follow one another in order of value as we start with any one of them as the least and go on counting around the circle either to the right or to the left. We put it this way:

\emph{For $\varkappa^2$ to be a positive proper fraction, the quantities $x_1, x_2, x_3, x_4$ must follow one another cyclically in order of value.}

\WSec{3}{3}{Linear transformation of the elliptic differential.}{Linear transformation of the elliptic differential.}
As the two points $x_3$ and $x_4$ approach one and the same point $x$, $x_3'$ and $x_4'$ approach the corresponding point $x'$. We then put $(x_3x_4):(x_3'x_4') = dx:dx'$ and get from \Go{\Here-e-3-2-3}{(3), \S~2}, the relation between the differentials $dx, dx'$:
\Weq{e-3-3-1}{1}{\frac{(x_1x_2)\,dx}{(x_1x)(x_2x)} = \frac{(x_1'x_2')\,dx'}{(x_1'x')(x_2'x')}.}

Similarly, if we replace $x_1, x_2$ by two other points $x_3, x_4$, we get
\Weq{}{2}{\frac{(x_3x_4)\,dx}{(x_3x)(x_4x)} = \frac{(x_3'x_4')\,dx'}{(x_3'x')(x_4'x')},}
and on multiplying and taking the square root,
\Weq{e-3-3-3}{3}{\frac{\sqrt{(x_1x_2)(x_3x_4)}\,dx}{\sqrt{(x_1x)(x_2x)(x_3x)(x_4x)}} = \frac{\sqrt{(x_1'x_2')(x_3'x_4')}\,dx'}{\sqrt{(x_1'x')(x_2'x')(x_3'x')(x_4'x')}},}
\emph{thus a transformation of the elliptic differential by a linear substitution:}
\[x = \frac{\alpha x' + \beta}{\gamma x' + \delta}.\]

This substitution is completely determined when the corresponding values $x_1', x_2', x_3'$ for three arbitrary points $x_1, x_2, x_3$ are given arbitrarily. We find it by solving the equality of cross ratios
\Weq{}{4}{\frac{(x_1x_2)(x_3x)}{(x_1x_3)(x_2x)} = \frac{(x_1'x_2')(x_3'x')}{(x_1'x_3')(x_2'x')},}
for $x$, and we find the fourth value $x_4'$ corresponding to $x_4$ from
\Weq{}{5}{\Folio{3}{9}\dfrac{(x_1x_2)(x_3x_4)}{(x_1x_3)(x_2x_4)} = \dfrac{(x_1'x_2')(x_3'x_4')}{(x_1'x_3')(x_2'x_4')}.}

When the function $f(x)$ in the elliptic differential
\[du = \dfrac{dx}{\sqrt{f(x)}}\]
is given, so are $x_1$, $x_2$, $x_3$, $x_4$, and the linear transformation \Go{\Here-e-3-3-3}{(3)} brings the differential into another form in which three of the quantities $x_1'$, $x_2'$, $x_3'$, $x_4'$ can have any prescribed values. We get the \Example{105}\emph{normal form} by taking
\[x' = z, \quad x_1' = 0, \quad x_2' = 1, \quad x_3' = \dfrac{1}{\varkappa^2}, \quad x_4' = \infty.\]
Legendre calls the quantity $\varkappa$ the modulus of the elliptic differential and $\sqrt{1-\varkappa^2} = \varkappa'$ the \Example{97}\emph{complement of the modulus}. If, then, we match the points as in
\[\begin{array}{ccccc}
z, & 0, & 1, & \dfrac{1}{\varkappa^2}, & \infty, \\[6pt]
x, & x_1, & x_2, & x_3, & x_4,
\end{array}\]
the equality of the cross ratios readily gives the relations
\Weq{e-3-3-6}{6}{\begin{gathered}
z = \dfrac{(xx_1)(x_2x_4)}{(xx_4)(x_2x_1)}, \\
1 - z = \dfrac{(xx_2)(x_1x_4)}{(xx_4)(x_1x_2)}, \\
1 - \varkappa^2 z = \dfrac{(xx_3)(x_1x_4)}{(xx_4)(x_1x_3)},
\end{gathered}}
\Weq{}{7}{\Tight dz = \dfrac{(x_4x_1)(x_4x_2)}{(x_2x_1)}\,\dfrac{dx}{(xx_4)^2},}
\Weq{e-3-3-8}{8}{\Tight \varkappa^2 = \dfrac{(x_3x_4)(x_1x_2)}{(x_1x_3)(x_2x_4)}, \quad \varkappa'^2 = \dfrac{(x_2x_3)(x_1x_4)}{(x_2x_4)(x_1x_3)},}
and \Go{\Here-e-3-3-3}{(3)} gives
\Weq{e-3-3-9}{9}{\dfrac{\sqrt{(x_3x_1)(x_4x_2)}\,dx}{\sqrt{-(x_1x)(x_2x)(x_3x)(x_4x)}} = \dfrac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}}.}

By \Go{\Here-s-3-2}{\S~2}, $\varkappa^2$ is a positive proper fraction if $x_1$, $x_2$, $x_3$, $x_4$ are real and follow one another cyclically in order of value. This gives eight different transformations of this kind,
\NFolio{3}{10}and for any given one of the intervals $(x_1x_2)$, $(x_2x_3)$, $(x_3x_4)$, $(x_4x_1)$ we can choose two of them in which that interval corresponds to the interval from $z = 0$ to $z = 1$; in one transformation increasing $z$ corresponds to increasing $x$, in the other to decreasing $x$ (with passage from $+\infty$ to $-\infty$). In the first case the square roots on the two sides of \Go{\Here-e-3-3-9}{(9)} have the same sign; in the second, opposite signs.

If we do not insist that $\varkappa^2$ be a positive proper fraction, we can permute the points $x_1$, $x_2$, $x_3$, $x_4$ in all possible ways and get 24 different linear transformations into the normal form, four at a time giving the same $\varkappa^2$; in all we get six different moduli, each derived from the others by \Go{\Here-e-3-2-6}{\S~2, (6)}.

The easiest way to see all these transformations together is to suppose that the integral to be transformed is already in normal form:
\[\dfrac{dx}{\sqrt{x(1-x)(1-\lambda^2x)}}.\]
We then have to replace $x_1$, $x_2$, $x_3$, $x_4$ in formulas \Go{\Here-e-3-3-6}{(6)} to \Go{\Here-e-3-3-9}{(9)} by $0$, $1$, $1:\lambda^2$, $\infty$ in all possible orders. As examples we take the following correspondences:
\[\begin{array}{ccccc}
 & x_1, & x_2, & x_3, & x_4, \\\hline
1) & 0, & \infty, & \dfrac{1}{\lambda^2}, & 1, \\[10pt]
2) & 0, & \dfrac{1}{\lambda^2}, & 1, & \infty, \\[10pt]
3) & 1, & 0, & \infty, & \dfrac{1}{\lambda^2}.
\end{array}\]

From \Go{\Here-e-3-3-6}{(6)} and \Go{\Here-e-3-3-8}{(8)} we then get
\[\begin{array}{c@{\quad}ll}
1) & z = \dfrac{-x}{1-x}, & \varkappa^2 = 1-\lambda^2 = \lambda'^2, \\[10pt]
2) & z = \lambda^2x, & \varkappa^2 = \dfrac{1}{\lambda^2}, \\[10pt]
3) & z = \dfrac{1-x}{1-\lambda^2x}, & \varkappa^2 = \lambda^2,
\end{array}\]
and for the differential
\[\dfrac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}}\]
\NFolio{3}{11}we get in the three cases:
\[\begin{array}{ll}
1) & \dfrac{dx}{\sqrt{-x(1-x)(1-\lambda^2x)}}, \\[10pt]
2) & \dfrac{\lambda\,dx}{\sqrt{x(1-x)(1-\lambda^2x)}}, \\[10pt]
3) & \dfrac{dx}{\sqrt{x(1-x)(1-\lambda^2x)}}.
\end{array}\]

\WSec{3}{4}{Legendre's normal form.}{Legendre’s normal form.}
If the function $f(x)$ under the square root sign in the elliptic differential has real coefficients, three cases are possible:

1. $f(x)$ has four real roots $x_1$, $x_2$, $x_3$, $x_4$;

2. $f(x)$ has two real roots $x_1$, $x_2$ and a pair of conjugate imaginary roots $x_3$, $x_4$;

3. $f(x)$ has two pairs of conjugate imaginary roots $x_1$, $x_2$ and $x_3$, $x_4$.

In all three cases the elliptic differential can be brought by a real linear transformation to the form
\Weq{}{1}{\dfrac{dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}},}
where $\alpha$ and $\beta$ are real (positive or negative) constants.

We determine the linear relation between the variables $x$ and $z$ by requiring the following values to correspond:
\Weq{}{2}{\begin{array}{ccccc}
x, & x_1, & x_2, & x_3, & x_4, \\
z, & \sqrt{\alpha}, & -\sqrt{\alpha}, & \sqrt{\beta}, & -\sqrt{\beta}.
\end{array}}
This gives a substitution of the form
\Weq{e-3-4-3}{3}{h\,\dfrac{x-x_1}{x-x_2} = \dfrac{z-\sqrt{\alpha}}{z+\sqrt{\alpha}}.}

To determine $h$, we put $x = x_3$, $x = x_4$ and correspondingly $z = \sqrt{\beta}$, $z = -\sqrt{\beta}$, and get
\[h\,\dfrac{(x_3x_1)}{(x_3x_2)} = \dfrac{\sqrt{\beta}-\sqrt{\alpha}}{\sqrt{\beta}+\sqrt{\alpha}}, \quad h\,\dfrac{(x_4x_1)}{(x_4x_2)} = \dfrac{\sqrt{\beta}+\sqrt{\alpha}}{\sqrt{\beta}-\sqrt{\alpha}}.\]
By multiplication and division we get from this
\Weq{e-3-4-4}{4}{h = \sqrt{\dfrac{(x_3x_2)(x_4x_2)}{(x_3x_1)(x_4x_1)}}, \quad \dfrac{\sqrt{\alpha}-\sqrt{\beta}}{\sqrt{\alpha}+\sqrt{\beta}} = \sqrt{\dfrac{(x_3x_1)(x_4x_2)}{(x_3x_2)(x_4x_1)}}.}

\NFolio{3}{12}If we put, as in \Go{\Here-s-3-2}{\S~2},
\Weq{e-3-4-5}{5}{\begin{gathered}
a = (x_2x_3)(x_1x_4), \\
b = (x_3x_1)(x_2x_4), \\
c = (x_1x_2)(x_3x_4), \\
a + b + c = 0,
\end{gathered}}
then, since only the ratio of $\alpha$ to $\beta$ matters, we can satisfy the last of equations \Go{\Here-e-3-4-4}{(4)} by setting
\Weq{e-3-4-6}{6}{\sqrt{\alpha} = \sqrt{\pm a} + \sqrt{\mp b}, \quad \sqrt{\beta} = \sqrt{\pm a} - \sqrt{\mp b},}
and \Go{\Here-e-3-4-3}{(3)} gives the expression for $z$:
\Weq{e-3-4-7}{7}{z = \sqrt{\alpha}\,\dfrac{(xx_2)\sqrt{(x_3x_1)(x_4x_1)} + (xx_1)\sqrt{(x_3x_2)(x_4x_2)}}{(xx_2)\sqrt{(x_3x_1)(x_4x_1)} - (xx_1)\sqrt{(x_3x_2)(x_4x_2)}}.}

If we write the equation that follows from \Go{\Here-e-3-4-3}{(3)} alongside it,
\[h'\,\dfrac{x-x_3}{x-x_4} = \dfrac{z-\sqrt{\beta}}{z+\sqrt{\beta}},\]
logarithmic differentiation gives
\[\dfrac{(x_1x_2)\,dx}{(xx_1)(xx_2)} = \dfrac{2\sqrt{\alpha}\,dz}{z^2-\alpha}, \quad \dfrac{(x_3x_4)\,dx}{(xx_3)(xx_4)} = \dfrac{2\sqrt{\beta}\,dz}{z^2-\beta},\]
and from this, by multiplying and using \Go{\Here-e-3-4-5}{(5)} and \Go{\Here-e-3-4-6}{(6)}, we get
\Weq{}{8}{\dfrac{dx}{\sqrt{\mp(xx_1)(xx_2)(xx_3)(xx_4)}} = \dfrac{2\,dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}}.\Sic{3x440}}

If all four roots of $f(x)$ are real, there are, as we saw in \Go{\Here-s-3-2}{\S~2}, eight ways of assigning the roots to the symbols $x_1$, $x_2$, $x_3$, $x_4$ so that $a$ and $b$ have opposite signs. If, then, $\pm a$, $\mp b$ are positive, $\sqrt{\alpha}$, $\sqrt{\beta}$ are real, hence $\alpha$, $\beta$ are positive, and \Go{\Here-e-3-4-7}{(7)} then makes $z$ real as well.

If, secondly, $x_1$, $x_2$ are real and $x_3$, $x_4$ are conjugate imaginary, then $a$ and $-b$ are conjugate imaginary. Thus, if the signs of the square roots $\sqrt{\pm a}$, $\sqrt{\mp b}$ are chosen suitably, $\sqrt{\alpha}$ is real and $\sqrt{\beta}$ purely imaginary, so $\alpha$ is positive, $\beta$ negative, and $z$ real [since $(x_3x_1)(x_4x_1)$ and $(x_3x_2)(x_4x_2)$ are positive as products of conjugate imaginary quantities].

If, finally, $x_1$, $x_2$ and $x_3$, $x_4$ are two conjugate imaginary pairs, then $a$ and $-b$ are both positive. So if we take the lower signs in \Go{\Here-e-3-4-6}{(6)}, $\sqrt{\alpha}$, $\sqrt{\beta}$ are purely imaginary, hence $\alpha$ and $\beta$ are negative, and \Go{\Here-e-3-4-7}{(7)} gives a real expression for $z$.

\NFolio{3}{13}If we then put
\Weq{e-3-4-9}{9}{z^2 = y,}
we get
\Weq{}{10}{\frac{2\,dz}{\sqrt{(z^2-\alpha)(z^2-\beta)}} = \frac{dy}{\sqrt{y(y-\alpha)(y-\beta)}},}
so the \emph{quadratic substitution} \Go{\Here-e-3-4-9}{(9)} has given us an elliptic differential with a function of the third degree with real roots under the square root sign. By \Go{\Here-s-3-3}{\S~3} we can bring it by a linear substitution to the normal form
\[\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},\]
\emph{and here $\zeta$ and $\varkappa$ may be taken to be positive proper fractions}.

The Legendre normal form follows if we put
\[\zeta = \sin^2\varphi, \qquad d\zeta = 2\sin\varphi\cos\varphi\,d\varphi:\]
\Weq{}{11}{\Tight \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{2\,d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}}.}

\WSec{3}{5}{Weierstrass's normal form.}{Weierstrass’s normal form.}
Another normal form of the elliptic differential, the one Weierstrass took as the basis for his investigations, is
\Weq{}{1}{du = \frac{dz}{\sqrt{4z^3 - g_2 z - g_3}},}
in which $g_2$, $g_3$ are constants called the \emph{first and second invariants} of the differential. The general elliptic differential
\Weq{}{2}{\frac{dx}{\sqrt{f(x)}},}
with
\Weq{}{3}{f(x) = a_0 x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4,}
can be brought to the Weierstrass normal form by a \emph{linear} transformation if the roots $x_1$, $x_2$, $x_3$, $x_4$ of $f(x)$ are known. The simplest way to do this is as follows.

\NFolio{3}{14}Let $e_1$, $e_2$, $e_3$ denote the roots of the cubic function
\[\varphi(z) = 4z^3 - g_2 z - g_3.
\Sic{3x441}\]
Then
\[\varphi(z) = 4(z-e_1)(z-e_2)(z-e_3)\]
and $e_1 + e_2 + e_3 = 0$.

We match the values of $x$ and $z$ as follows:
\[\begin{array}{ccccc}
x, & x_1, & x_2, & x_3, & x_4, \\
z, & \infty, & e_1, & e_2, & e_3.
\end{array}\]
Then, with $m$ denoting a constant factor that can be chosen arbitrarily, we get
\Weq{e-3-5-4}{4}{\begin{aligned}
z - e_1 &= \frac{m(xx_2)}{(x_1x_2)(xx_1)} = m\left(\frac{1}{(x_1x_2)} - \frac{1}{(x_1x)}\right)\\
z - e_2 &= \frac{m(xx_3)}{(x_1x_3)(xx_1)} = m\left(\frac{1}{(x_1x_3)} - \frac{1}{(x_1x)}\right).\\
z - e_3 &= \frac{m(xx_4)}{(x_1x_4)(xx_1)} = m\left(\frac{1}{(x_1x_4)} - \frac{1}{(x_1x)}\right).
\end{aligned}}

The factor $m$ must be the same in all three equations if the differences $(z-e_3)-(z-e_2)=e_2-e_3$ and so on are to be independent of $x$.

If we form these differences and put, as in the Algebra, Vol. I, \Go{\Here-s-1-64}{\S~70},
\[\begin{aligned}
(x_1x_2)(x_3x_4) &= U,\\
(x_1x_3)(x_4x_2) &= V,\\
(x_1x_4)(x_2x_3) &= W,
\end{aligned}\]
we find
\[e_2 - e_3 = \frac{-mU}{(x_1x_2)(x_1x_3)(x_1x_4)}.\]

If we introduce a new arbitrary factor $\mu$ by putting
\Weq{e-3-5-5}{5}{m = 3\mu a_0 (x_1x_2)(x_1x_3)(x_1x_4),}
we find
\[e_2 - e_3 = -3\mu a_0 U, \quad e_3 - e_1 = -3\mu a_0 V, \quad e_1 - e_2 = -3\mu a_0 W,\]
and from this, since $e_1+e_2+e_3=0$,
\[\begin{aligned}
e_1 &= \mu a_0 (V-W),\\
e_2 &= \mu a_0 (W-U),\\
e_3 &= \mu a_0 (U-V).
\end{aligned}\]

\NFolio{3}{15}The quantities $y_1$, $y_2$, $y_3$ introduced in the Algebra, Vol. I, \Go{\Here-s-1-64}{\S~70}, are therefore equal to $e_1{:}\mu$, $e_2{:}\mu$, $e_3{:}\mu$, and formula (11) there gives the cubic equation for $e_1$, $e_2$, $e_3$:
\[z^3 - 3A\mu^2 z + \mu^3 B = 0.\]
Thus, if $\varphi(z) = 4z^3 - g_2 z - g_3$\Sic{3x442} is to satisfy
\[\varphi(z) = 4(z-e_1)(z-e_2)(z-e_3) = 4z^3 - g_2 z - g_3,\]
we have
\Weq{}{6}{g_2 = 12\mu^2 A, \qquad g_3 = -4\mu^3 B.}

Here
\Weq{e-3-5-7}{7}{\begin{aligned}
A &= a_2^2 - 3a_1a_3 + 12a_0a_4\\
B &= 27a_1^2a_4 + 27a_0a_3^2 + 2a_2^3 - 72a_0a_2a_4 - 9a_1a_2a_3
\end{aligned}}
are the first and second invariants of the biquadratic form $f(x)$.

Logarithmically differentiating the first two equations in \Go{\Here-e-3-5-4}{(4)} gives
\[\frac{dz^2}{(z-e_1)(z-e_2)} = \frac{dx^2(x_1x_2)(x_1x_3)}{(xx_1)^2(xx_2)(xx_3)},\]
and using the last equation in \Go{\Here-e-3-5-4}{(4)} together with \Go{\Here-e-3-5-5}{(5)} gives
\Weq{e-3-5-8}{8}{\frac{dz}{\sqrt{4z^3-g_2z-g_3}} = \frac{dx}{\sqrt{12\mu f(x)}}.}

If we want to apply these results to the case in which $f(x)$ has the normal form
\[f(x) = x(1-x)(1-\varkappa^2x) = x - x^2(1+\varkappa^2) + \varkappa^2x^3\]
and the point $z=\infty$ corresponds to the point $x=0$, we let $a_0$ tend to zero and $x_4$ to infinity, while the product $a_0x_4$ tends to a finite value, which we must take to be $=-\varkappa^2$\Sic{3x444}.

We then have
\[\begin{gathered}
a_0x_4 = -\varkappa^2, \qquad a_0 = 0, \qquad a_1 = \varkappa^2,\\
a_2 = -(1+\varkappa^2), \qquad a_3 = 1, \qquad a_4 = 0,
\end{gathered}\]
and consequently
\[\begin{aligned}
A &= (1+\varkappa^2)^2 - 3\varkappa^2 = 1-\varkappa^2+\varkappa^4 = 1 - \varkappa^2\varkappa'^2
\\
B &= -(1+\varkappa^2)[2(1+\varkappa^2)^2 - 9\varkappa^2]\\
&= -(1+\varkappa^2)(2-\varkappa^2)(1-2\varkappa^2)\\
&= (1+\varkappa^2)(1+\varkappa'^2)(\varkappa^2-\varkappa'^2)\\
&= (2+\varkappa^2\varkappa'^2)(\varkappa^2-\varkappa'^2),
\end{aligned}
\Sic{3x443}\]
if we put $\varkappa'^2 = 1 - \varkappa^2$.

\NFolio{3}{16}Thus, adding the discriminant
\[\Delta = 16\cdot 27\,\mu^6(4A^3 - B^2),\]
we have
\Weq{}{9}{\begin{aligned}
g_2 &= 12\mu^2(1-\varkappa^2\varkappa'^2),\\
g_3 &= -4\mu^3(2+\varkappa^2\varkappa'^2)(\varkappa^2-\varkappa'^2),\\
\Delta &= g_2^3 - 27g_3^2 = 27^2\cdot 16\,\mu^6\varkappa^4\varkappa'^4,
\end{aligned}}
and \Go{\Here-e-3-5-8}{(8)}\Sic{3x445} gives the transformation
\Weq{}{10}{\frac{dz}{\sqrt{4z^3-g_2z-g_3}} = \frac{dx}{\sqrt{12\mu\,x(1-x)(1-\varkappa^2x)}};}
to find the substitution, we put $x_1=0$, $x_2=1$, $x_3=1{:}\varkappa^2$, $x_4=\infty$, $a_0x_4=-\varkappa^2$\Sic{3x446} and get
\[a_0U = -\varkappa^2, \qquad a_0V = 1, \qquad a_0W = -\varkappa'^2,
\Sic{3x448}\]
hence
\[e_1 = \mu(2-\varkappa^2), \qquad e_2 = \mu(2\varkappa^2-1), \qquad e_3 = -\mu(1+\varkappa^2),
\Sic{3x449}\]
\Weq{}{11}{\Tight z = 3\mu\left(\frac{1}{x} - \frac{\varkappa^2+1}{3}\right).\Sic{3x450}}

\Strich

This transformation of the elliptic differential into the Weierstrass normal form assumes that the function $f(x)$ has been decomposed into its linear factors, that is, that the biquadratic equation $f(x)=0$ has been solved. Hermite gave another transformation, not linear to be sure, which does the same thing without this assumption (Crelle's Journal, vol. 52). To present it, we use the homogeneous form of the elliptic differential
\Weq{}{12}{\frac{y\,dx - x\,dy}{\sqrt{f(x,y)}},}
where
\Weq{}{13}{f(x,y) = a_0x^4 + a_1x^3y + a_2x^2y^2 + a_3xy^3 + a_4y^4.\Sic{3x447}}

Besides the two invariants $A$, $B$, this biquadratic form has two covariants:
\Weq{e-3-5-14}{14}{\begin{aligned}
H &= \frac{1}{3}\left[\frac{\partial^2 f}{\partial x^2}\frac{\partial^2 f}{\partial y^2} - \left(\frac{\partial^2 f}{\partial x\partial y}\right)^2\right]\\
T &= \frac{1}{12}\left(\frac{\partial f}{\partial x}\frac{\partial H}{\partial y} - \frac{\partial f}{\partial y}\frac{\partial H}{\partial x}\right),
\end{aligned}}
\NFolio{3}{17}where $H$ and $T$ are forms of the fourth and sixth degrees whose coefficients are formed rationally, with integer numerical coefficients, from the coefficients of $f$. The following relation also holds between these forms:
\Weq{e-3-5-15}{15}{H^3 - 48\,AHf^2 - 64\,Bf^3 = -27\,T^2}
(Vol. I, \Go{\Here-s-1-64}{\S~70}, 72).

Now by Euler's theorem on homogeneous functions we have
\[\begin{aligned}
4f&=\frac{\partial f}{\partial x}x+\frac{\partial f}{\partial y}y,
&df&=\frac{\partial f}{\partial x}dx+\frac{\partial f}{\partial y}dy,\\
4H&=\frac{\partial H}{\partial x}x+\frac{\partial H}{\partial y}y,
&dH&=\frac{\partial H}{\partial x}dx+\frac{\partial H}{\partial y}dy,
\end{aligned}\]
from which we get
\[f\,dH-H\,df=-3\,T(y\,dx-x\,dy),\]
and if we accordingly put, by \Go{\Here-e-3-5-15}{(15)},
\Weq{e-3-5-16}{16}{3\sqrt{3}\,T = \sqrt{-H^3+48\,Af^2H+64\,Bf^3},}
we get
\[\frac{y\,dx-x\,dy}{\sqrt{f}} = \frac{-\sqrt{3}\,(f\,dH-H\,df)}{\sqrt{-(H^3-48\,Af^2H-64\,Bf^3)f}}.\]

If we now make the substitution
\Weq{e-3-5-17}{17}{z = -\frac{\mu H}{4f}}
with an undetermined factor $\mu$, we get
\Weq{e-3-5-18}{18}{\frac{y\,dx-x\,dy}{\sqrt{3\mu f}} = \frac{dz}{\sqrt{4z^3-g_2z-g_3}},}
with
\Weq{e-3-5-19}{19}{g_2 = 12\,\mu^2A,\qquad g_3=-4\,\mu^3B.}
as before.

We can apply this transformation to a differential that is already in normal form. If we put
\[f(x,y) = 4x^3y - g_2xy^3 - g_3y^4,\]
we have to replace
\[a_0\quad a_1\quad a_2\quad a_3\quad a_4\]
by
\[0\quad 4\quad 0\quad -g_2\quad -g_3,\]
and from \Go{\Here-e-3-5-7}{(7)} we get
\[A = 12\,g_2, \qquad B = -27\cdot 16\,g_3.\]

\NFolio{3}{18}If we therefore put $\mu = \frac{1}{12}$, equations \Go{\Here-e-3-5-19}{(19)} become the identities $g_2=g_2$, $g_3=g_3$.

If we then put $y=1$, we get the transformation \Go{\Here-e-3-5-18}{(18)} in the form
\Weq{e-3-5-20}{20}{\dfrac{2\,dx}{\sqrt{4\,x^3-g_2\,x-g_3}} = \dfrac{dz}{\sqrt{4\,z^3-g_2\,z-g_3}}\,.}

By \Go{\Here-e-3-5-17}{(17)}\Sic{3x451}, this transformation is effected by
\[z = \dfrac{-H}{48\,f}.\]
But \Go{\Here-e-3-5-14}{(14)} gives
\[H = -48\left[(x^2+\tfrac{1}{4}g_2)^2 + 2\,g_3\,x\right],\]
so we get
\Weq{e-3-5-21}{21}{z = \dfrac{(x^2+\tfrac{1}{4}g_2)^2+2\,g_3\,x}{4\,x^3-g_2\,x-g_3}\,.}

Further, \Go{\Here-e-3-5-14}{(14)} gives
\[T = 64\,x^6 - 80\,g_2\,x^4 - 320\,g_3\,x^3 - 20\,g_2^2\,x^2 - 16\,g_2\,g_3\,x + g_2^3 - 32\,g_3^2,\]
and then \Go{\Here-e-3-5-16}{(16)} gives
\Weq{e-3-5-22}{22}{32\sqrt{4\,x^3-g_2\,x-g_3}^{\,3}\ \sqrt{4\,z^3-g_2\,z-g_3} = T\,.\Sic{3x452}}

Formulas \Go{\Here-e-3-5-20}{(20)}, \Go{\Here-e-3-5-21}{(21)}, \Go{\Here-e-3-5-22}{(22)} accomplish \emph{the multiplication of the elliptic differential by} 2. They give not only $z$ as a single-valued (rational) function of $x$, but also one square root uniquely in terms of the other; that is, to a \emph{point} $x$ there corresponds a unique \emph{point} $z$.

\WSec{3}{6}{Elliptic curves.}{Elliptic curves.}
Every algebraic dependence between two variables $x$, $y$ is expressed by an equation of the form
\Weq{e-3-6-1}{1}{F(x,y) = 0\,,}
where $F(x,y)$ denotes an integral function of the two variables $x$, $y$. If we take $x$ and $y$ to be the Cartesian coordinates of a point in the plane, \Go{\Here-e-3-6-1}{(1)} is the equation of a curve of the $n$th degree if $F$ is of the $n$th dimension in $x$ and $y$ taken together. The curve is then the geometric picture of the algebraic dependence, though imaginary points must also be taken into account.

\NFolio{3}{19}If then $\Phi(x,y)$ is an integral or fractional rational function of $x$ and $y$, and $y$ depends on $x$ through equation \Go{\Here-e-3-6-1}{(1)}, then
\Weq{}{2}{\Phi(x,y)\,dx, \qquad \int \Phi(x,y)\,dx}
are the \emph{algebraic differentials and integrals} belonging to the curve $F$.

For example, if $f(x)$ is a function of the third or fourth degree in $x$, then
\[y^2 - f(x) = 0\]
is the equation of a curve of the third or fourth degree, to which belong the \emph{elliptic differentials and integrals} involving the irrationality $\sqrt{f(x)}$.

Here we shall call all curves whose differentials and integrals can be reduced to elliptic ones \emph{elliptic curves}. As the example shows, these include curves of the third and fourth degrees.

Conics do not belong to the elliptic curves: if $x$ and $y$ are related by an equation of the second degree, they can be represented as rational functions of a parameter $t$, which reduces the algebraic differential to a rational differential in $t$. Such curves are called \emph{rational curves}.

We shall see that all curves of the third degree without a double point or cusp are elliptic. Curves of higher degree can be elliptic only if they have a certain number of singular points. This is a fundamental chapter in the general theory of algebraic functions, which falls outside the plan of this work\footnote{The most important works on this subject are:

Riemann, Theorie der Abelschen Funktionen [Crelle's Journal, vol. 54 (1857)]. Mathematische Werke, 2nd ed., pp. 88, 487. Nachträge, edited by Noether and Wirtinger (1902).

Aronhold, Monatsberichte der Berliner Akademie of April 25, 1861.

Clebsch, Über die Anwendung der Abelschen Funktionen in der Geometrie (Crelle's Journal, vol. 63).

Clebsch, Über diejenigen ebenen Kurven, deren Koordinaten rationale Funktionen eines Parameters sind (ibid., vol. 64).

Clebsch, Über diejenigen Kurven, deren Koordinaten sich als elliptische Funktionen eines Parameters darstellen lassen (ibid., vol. 64).

Brill, Über diejenigen Kurven, deren Koordinaten sich als hyperelliptische Funktionen eines Parameters darstellen lassen (ibid., vol. 65).

Clebsch and Gordan, Theorie der Abelschen Funktionen (Teubner, Leipzig 1866).}.

\NFolio{3}{20}To study algebraic differentials from this point of view, it is useful to introduce \emph{homogeneous variables}. We put $x = x_1{:}x_3$, $y = x_2{:}x_3$, $x_3^n F(x,y) = f(x_1,x_2,x_3)$; then $f(x_1,x_2,x_3)$ is a \emph{homogeneous function} of the $n^{\text{th}}$ order in the three variables $x_1, x_2, x_3$, and
\Weq{}{3}{f(x_1,x_2,x_3) = 0}
is the equation of a curve of the $n^{\text{th}}$ order in homogeneous coordinates. This gives
\[dx = \frac{x_3\,dx_1 - x_1\,dx_3}{x_3^2}\]
and
\Weq{e-3-6-4}{4}{d\Omega = \Phi(x,y)\,dx = \frac{1}{x_3^2}\,\Phi\!\left(\frac{x_1}{x_3},\frac{x_2}{x_3}\right)(x_3\,dx_1 - x_1\,dx_3).}

Now by Euler's theorem on homogeneous functions, if we denote the partial derivatives of $f$ with respect to $x_1, x_2, x_3$ by $f_1, f_2, f_3$, we have
\[\begin{aligned}
f_1x_1 + f_2x_2 + f_3x_3 &= 0,\\
f_1\,dx_1 + f_2\,dx_2 + f_3\,dx_3 &= 0.
\end{aligned}\]
Hence, with $\varrho$ denoting a factor of proportionality, we get
\[\begin{aligned}
f_1 &= \varrho(x_2\,dx_3 - x_3\,dx_2),\\
f_2 &= \varrho(x_3\,dx_1 - x_1\,dx_3),\\
f_3 &= \varrho(x_1\,dx_2 - x_2\,dx_1),
\end{aligned}\]
and if $c_1, c_2, c_3$ denote entirely arbitrary quantities, for example constants, we have
\[c_1f_1 + c_2f_2 + c_3f_3 = \varrho\,\sum \pm c_1x_2\,dx_3,\]
where $\sum \pm c_1x_2\,dx_3$ denotes, as usual, the determinant
\[\begin{vmatrix} c_1 & c_2 & c_3 \\ x_1 & x_2 & x_3 \\ dx_1 & dx_2 & dx_3 \end{vmatrix}.\]
Thus
\[x_3\,dx_1 - x_1\,dx_3 = \frac{f_2\,\sum \pm c_1x_2\,dx_3}{c_1f_1 + c_2f_2 + c_3f_3},\]
and if we put
\[\frac{f_2}{x_3^2}\,\Phi\!\left(\frac{x_1}{x_3}, \frac{x_2}{x_3}\right) = \Psi,
\Sic{3x453}\]
\NFolio{3}{21}then \Go{\Here-e-3-6-4}{(4)} gives the expression for the most general algebraic differential belonging to the curve $f$:
\Weq{e-3-6-5}{5}{d\Omega = \frac{\Psi\sum \pm c_1x_2dx_3}{c_1f_1+c_2f_2+c_3f_3},}
where $\Psi$ is an integral or fractional homogeneous function of the $(n-3)$th order. This expression only seems to depend on the arbitrary quantities $c_1$, $c_2$, $c_3$. In fact it is quite independent of them.

We return to the case $n=3$. The simplest case is then that in which $\Psi$ is a constant, and \Go{\Here-e-3-6-5}{(5)} becomes the elliptic differential \Example{40}of the first kind:
\Weq{}{6}{du = \frac{\sum \pm c_1x_2dx_3}{c_1f_1+c_2f_2+c_3f_3}.}

\emph{This} is what we shall now transform into the Weierstrass form with the help of the covariants of the ternary form of the third degree.

In Vol. II, \Go{\Here-s-2-90}{\S~107}, we met the fundamental covariants of the cubic form. Besides $f$ itself, these were
\[\Delta = \frac{1}{6^3}\begin{vmatrix} f_{11}, & f_{12}, & f_{13} \\ f_{21}, & f_{22}, & f_{23} \\ f_{31}, & f_{32}, & f_{33} \end{vmatrix}, \quad
J = \frac{1}{36}\begin{vmatrix} f_{11}, & f_{12}, & f_{13}, & \Delta_1 \\ f_{21}, & f_{22}, & f_{23}, & \Delta_2 \\ f_{31}, & f_{32}, & f_{33}, & \Delta_3 \\ \Delta_1, & \Delta_2, & \Delta_3, & 0 \end{vmatrix},\]
\[\Tight K = \frac{1}{9}\begin{vmatrix} f_1, & \Delta_1, & J_1 \\ f_2, & \Delta_2, & J_2 \\ f_3, & \Delta_3, & J_3 \end{vmatrix},\]
where the indices 1, 2, 3 denote differentiation with respect to the variables $x_1$, $x_2$, $x_3$.

The theorem on multiplying determinants gives, since $f$ and $df=0$,
\[\begin{vmatrix} c_1, & c_2, & c_3 \\ x_1, & x_2, & x_3 \\ dx_1, & dx_2, & dx_3 \end{vmatrix}
\begin{vmatrix} f_1, & f_2, & f_3 \\ \Delta_1, & \Delta_2, & \Delta_3 \\ J_1, & J_2, & J_3 \end{vmatrix}
=
\begin{vmatrix} \sum x_i\Delta_i, & d\Delta \\ \sum x_iJ_i, & dJ \end{vmatrix}
\sum c_if_i\]
\[\Tight = 3\sum c_if_i(\Delta dJ - 2Jd\Delta),\]
and hence
\Weq{e-3-6-7}{7}{du = \frac{1}{3}\,\frac{\Delta dJ-2Jd\Delta}{K}.\Sic{3x454}}

\NFolio{3}{22}With the help of the covariants we reduced the form $f(x)$ to the \emph{canonical form}
\[\varphi(y) = y_1^3+y_2^3+y_3^3+6my_1y_2y_3.\]

With $r$ denoting the determinant of the substitution, we put
\[\begin{aligned}
P &= \frac{(2+m^3)m^3f^2+(2-5m^3)mr^2f\Delta+3m^2r^4\Delta^2-r^6J}{(1+8m^3)^2},
\\
Q &= \frac{(1+2m^3)f-6mr^2\Delta}{1+8m^3}, \\
R &= \frac{m^2f+r^2\Delta}{1+8m^3}
\end{aligned}
\Sic{3x455}\]
and found $y_1^3$, $y_2^3$, $y_3^3$ as the roots of the cubic equation
\[u^3-Qu^2+Pu-R^3=0,\]
and the discriminant of this cubic equation is
\[D_1 = \frac{r^{18}K^2}{(1+8m^3)^6}.\]

If we express this discriminant in terms of $P$, $Q$, $R$, we get $K^2$ as a rational expression in $f$, $\Delta$, $J$. In the passage cited from the Algebra we did not give this expression explicitly. Now, however, we must work it out, though only under the assumption $f=0$, that is, only for the points of the curve. We have, in fact, [by Vol. I, \Go{\Here-s-1-46}{\S~50}, (10)]
\[D_1 = P^2Q^2+18PQR^3-4P^3-4Q^3R^3-27R^6.\]

Here we must put
\[P = \frac{3m^2r^4\Delta^2-r^6J}{(1+8m^3)^2}, \quad Q = \frac{-6mr^2\Delta}{1+8m^3}, \quad R = \frac{r^2\Delta}{1+8m^3},\]
and if we denote the two \emph{invariants} of the curve of the third order by $S$ and $T$ (Vol. II, \Go{\Here-s-2-91}{\S~108}), a calculation that is not difficult gives
\[(1+8m^3)^6D_1 = r^{18}(4J^3+108SJ\Delta^4-27T\Delta^6),\]
and hence
\Weq{e-3-6-8}{8}{K^2 = 4J^3+108SJ\Delta^4-27T\Delta^6.}

But this equation is not an identity; it is satisfied only under the assumption $f=0$. The full expression for $K^2$ in terms of $J$, $\Delta$, $f$ is much more complicated.

\NFolio{3}{23}If we put
\Weq{}{9}{\frac{J}{\Delta^2} = 3z, \quad dz = \frac{1}{3}\frac{\Delta dJ-2Jd\Delta}{\Delta^3},}
\Go{\Here-e-3-6-8}{(8)} gives
\[K^2 = 27\Delta^6(4z^3+12Sz-T)\]
and \Go{\Here-e-3-6-7}{(7)} gives
\Weq{}{10}{du = \frac{1}{3\sqrt3}\frac{dz}{\sqrt{4z^3+12Sz-T}},\Sic{3x456}}
and this is the Weierstrass normal form for $g_2=-12S$, $g_3=T$.

\WSec{3}{7}{Elliptic space curves of the fourth order.}{Elliptic space curves of the fourth order.}
Algebraic functions of one variable can also be represented by equations in several variables if we increase the number of equations accordingly. For example, if we take three variables $x$, $y$, $z$ and require them to satisfy two equations
\Weq{e-3-7-1}{1}{\varphi(x,y,z) = 0, \qquad \psi(x,y,z) = 0,}
we can eliminate, say, $x$ from the two equations to get an equation between $y$ and $z$ that defines $y$ as an algebraic function of $z$. Then, if certain exceptional cases are excluded, $x$ and every rational function of $x$, $y$, $z$ can be expressed rationally in terms of $y$ and $z$. The integrals of the form
\Weq{e-3-7-2}{2}{\int F(x,y,z)\,dz,}
in which $F$ denotes a rational function, then belong to the algebraic object represented by \Go{\Here-e-3-7-1}{(1)}. If we take $x$, $y$, $z$ to be Cartesian coordinates in space, \Go{\Here-e-3-7-1}{(1)} represents a space curve as the intersection of two surfaces $\varphi=0$, $\psi=0$, and the integrals \Go{\Here-e-3-7-2}{(2)} belong to this space curve. Again, we call the curve \emph{elliptic} if these integrals are elliptic.

We shall apply these considerations to the \emph{space curves of the fourth order and first species}, that is, to the curves of the fourth order that can be represented as the complete intersection of two surfaces of the second degree.

\NFolio{3}{24}We again introduce homogeneous coordinates $x_1$, $x_2$, $x_3$, $x_4$ and take the equations of two given surfaces of the second degree to be in the form
\Weq{}{3}{\begin{aligned} \varphi(x_1,x_2,x_3,x_4) &= \sum a_{ik}x_ix_k, \\ \psi(x_1,x_2,x_3,x_4) &= \sum b_{ik}x_ix_k. \end{aligned}}

The two surfaces determine a \emph{pencil of surfaces} of the second order $\xi\varphi=\eta\psi$. All surfaces of the pencil meet in a space curve of the fourth order, which we call the \emph{base curve}. We get the same curve and the same pencil if we replace the functions $\varphi$ and $\psi$ by $\varphi'$, $\psi'$, derived from $\varphi$, $\psi$ by the linear substitution $\begin{pmatrix} m & n \\ p & q \end{pmatrix}$, that is, by
\Weq{e-3-7-4}{4}{\begin{aligned} \varphi' &= m\varphi+n\psi, \\ \psi' &= p\varphi+q\psi, \end{aligned}}
the determinant $r=mq-np$ of the substitution being nonzero. This gives the identity
\Weq{e-3-7-5}{5}{\xi\varphi+\eta\psi = \xi'\varphi'+\eta'\psi',}
where
\Weq{e-3-7-6}{6}{\begin{aligned} \xi &= m\xi'+p\eta', \\ \eta &= n\xi'+q\eta' \end{aligned}}
is a linear transformation of the variables $\xi$, $\eta$. Besides this \emph{binary substitution}, there is also a linear quaternary substitution of the variables $x_1$, $x_2$, $x_3$, $x_4$ (a coordinate transformation) to consider, whose determinant we may take to be $=1$.

Every quadratic form has an \emph{invariant} under these latter transformations, namely its Hessian determinant (Vol. I, \Go{\Here-s-1-56}{\S~62}, 63, 66), so we get as an invariant of the form \Go{\Here-e-3-7-5}{(5)}:
\Weq{}{7}{f(\xi,\eta) = \sum \pm(\xi a_{11}+\eta b_{11})(\xi a_{22}+\eta b_{22})(\xi a_{33}+\eta b_{33})(\xi a_{44}+\eta b_{44}).}

This is a binary biquadratic form in the variables $\xi$, $\eta$, which we can write out as follows:
\Weq{e-3-7-8}{8}{f(\xi,\eta) = a_0\xi^4+a_1\xi^3\eta+a_2\xi^2\eta^2+a_3\xi\eta^3+a_4\eta^4.}

The coefficients $a_0$, $a_1$, $a_2$, $a_3$, $a_4$ of this biquadratic form do not change under a coordinate transformation. They are therefore called \emph{simultaneous invariants} of the pair of forms $\varphi$, $\psi$ ($a_0$ and $a_4$ are the determinants of $\varphi$ and of $\psi$).

\NFolio{3}{25}The $a_i$ change when we subject $\xi$, $\eta$ to substitution \Go{\Here-e-3-7-6}{(6)}. But if we form the invariants of the form \Go{\Here-e-3-7-8}{(8)} (following the Algebra, Vol. I, \Go{\Here-s-1-64}{\S~70}), we get functions of the coefficients that are invariant under these substitutions as well, and so belong not to the individual forms $\varphi$, $\psi$, but to the pencil as a whole, and hence to its intersection, the base curve. We call them \emph{invariants of the base curve}. In relation to the system of forms $\varphi$, $\psi$, they are also called \emph{combinants}. Thus the base curve has two invariants:
\Weq{}{9}{\begin{aligned}
A &= a_2^2 - 3\,a_1a_3 + 12\,a_0a_4,\\
B &= 27\,a_1^2a_4 + 27\,a_0a_3^2 + 2\,a_2^3 - 72\,a_0a_2a_4 - 9\,a_1a_2a_3,
\end{aligned}}
from which we derive the \emph{discriminant} $D$ by the formula
\Weq{}{10}{27\,D = 4\,A^3 - B^2.}
In the coefficients of $\varphi$ and $\psi$, the invariants $A$, $B$, $D$ are of degrees 8, 12, 24.

The system of forms $\varphi$, $\psi$ has \emph{two simultaneous quadratic covariants}, which we form in the same way as the covariant $C$ (in the Algebra, Vol. I, \Go{\Here-s-1-59}{\S~65}). The first, if we put $\psi_1 = \dfrac{1}{2}\dfrac{\partial \psi}{\partial x_1},\Br  \dots$, is
\Weq{}{11}{\Phi = -\begin{vmatrix}
a_{11}, & a_{12}, & a_{13}, & a_{14}, & \psi_1\\
a_{21}, & a_{22}, & a_{23}, & a_{24}, & \psi_2\\
a_{31}, & a_{32}, & a_{33}, & a_{34}, & \psi_3\\
a_{41}, & a_{42}, & a_{43}, & a_{44}, & \psi_4\\
\psi_1, & \psi_2, & \psi_3, & \psi_4, & 0
\end{vmatrix},\Sic{3x457}}
and we get the second, $\Psi$, from it by interchanging $a_{ik}$ with $b_{ik}$ and $\psi$ with $\varphi$.

The equation $\Phi = 0$ represents a surface of the second degree (not belonging to the pencil), the locus of the points $x$ whose polars with respect to $\psi$ are tangent to the surface $\varphi$.

We now assume that the discriminant $D$ is nonzero. The two functions $\varphi$, $\psi$ can then be transformed simultaneously into sums of four squares:
\Weq{e-3-7-12}{12}{\begin{aligned}
\varphi &= \alpha_1y_1^2 + \alpha_2y_2^2 + \alpha_3y_3^2 + \alpha_4y_4^2,\\
\psi &= \beta_1y_1^2 + \beta_2y_2^2 + \beta_3y_3^2 + \beta_4y_4^2,
\end{aligned}}
where the $y_i$ are linear functions of the $x_i$. This is the \emph{canonical form} of the pair of functions. We then have
\Weq{e-3-7-13}{13}{f(\xi,\eta) = (\xi\alpha_1+\eta\beta_1)(\xi\alpha_2+\eta\beta_2)(\xi\alpha_3+\eta\beta_3)(\xi\alpha_4+\eta\beta_4),}
\NFolio{3}{26}and the functions $\Phi$, $\Psi$ take the canonical form
\Weq{e-3-7-14}{14}{\begin{aligned}
\Phi &= \sum\,\beta_1^2\alpha_2\alpha_3\alpha_4\,y_1^2,\\
\Psi &= \sum\,\alpha_1^2\beta_2\beta_3\beta_4\,y_1^2.
\end{aligned}}

The determinant of the system \Go{\Here-e-3-7-12}{(12)}, \Go{\Here-e-3-7-14}{(14)}, considered as linear equations for $y_1^2$, $y_2^2$, $y_3^2$, $y_4^2$, is
\Weq{e-3-7-15}{15}{\begin{vmatrix}
\alpha_1^2\beta_2\beta_3\beta_4, & \alpha_2^2\beta_1\beta_3\beta_4, & \alpha_3^2\beta_1\beta_2\beta_4, & \alpha_4^2\beta_1\beta_2\beta_3\\
\beta_1^2\alpha_2\alpha_3\alpha_4, & \beta_2^2\alpha_1\alpha_3\alpha_4, & \beta_3^2\alpha_1\alpha_2\alpha_4, & \beta_4^2\alpha_1\alpha_2\alpha_3\\
\alpha_1, & \alpha_2, & \alpha_3, & \alpha_4\\
\beta_1, & \beta_2, & \beta_3, & \beta_4
\end{vmatrix}.}

It vanishes when $\alpha_1:\alpha_2 = \beta_1:\beta_2$, because the first two columns then become proportional, and likewise when $\alpha_i:\alpha_k = \beta_i:\beta_k$. Thus \Go{\Here-e-3-7-15}{(15)}, considered as an integral function of the $\alpha$, $\beta$, is divisible by
\Weq{}{16}{\alpha_i\beta_k - \alpha_k\beta_i = (\alpha_i\beta_k),}
and hence also by the product of all these factors:
\Weq{e-3-7-17}{17}{(\alpha_1\beta_2)(\alpha_1\beta_3)(\alpha_1\beta_4)(\alpha_2\beta_3)(\alpha_2\beta_4)(\alpha_3\beta_4) = \Delta.}
Comparing degrees shows that the two functions \Go{\Here-e-3-7-15}{(15)}, \Go{\Here-e-3-7-17}{(17)} can differ only by a numerical factor, and the assumption $\beta_1 = 0$, $\alpha_2 = 0$\Sic{3x458} gives 1 for this factor. The determinant \Go{\Here-e-3-7-15}{(15)} is therefore equal to the product $\Delta$, and the square of $\Delta$ is the discriminant $D$ of the function $f(\xi,\eta)$, hence equal to the function $D$ that we assumed to be nonzero. Thus the $y_1^2$, $y_2^2$, $y_3^2$, $y_4^2$ can be expressed linearly in terms of $\varphi$, $\psi$, $\Phi$, $\Psi$.

\Strich

The covariants $\Phi$, $\Psi$ change when $\varphi$ and $\psi$ are replaced, as in \Go{\Here-e-3-7-4}{(4)}, by $\varphi'$, $\psi'$. Thus they belong not to the base curve, but to the pair of forms $\varphi$, $\psi$. Under this substitution, however, $\Phi$ and $\Psi$, as linear functions of $y_1^2$, $y_2^2$, $y_3^2$, $y_4^2$, become linear functions of $\varphi$, $\psi$, $\Phi$, $\Psi$. These expressions are fairly complicated. But here we need them only for the points of the base curve, that is, for $\varphi = 0$, $\psi = 0$, and under this assumption they become very simple. For in that case
\Weq{e-3-7-18}{18}{\begin{aligned}
\Phi' &= \sum\,(p\alpha_1+q\beta_1)^2(m\alpha_2+n\beta_2)(m\alpha_3+n\beta_3)(m\alpha_4+n\beta_4)\,y_1^2,\\
\Psi' &= \sum\,(m\alpha_1+n\beta_1)^2(p\alpha_2+q\beta_2)(p\alpha_3+q\beta_3)(p\alpha_4+q\beta_4)\,y_1^2,
\end{aligned}}
\NFolio{3}{27}and from this we can deduce, by \Go{\Here-e-3-7-12}{(12)} and \Go{\Here-e-3-7-14}{(14)},
\[\begin{aligned}
\Phi' &= M\Phi + N\Psi,\\
\Psi' &= P\Phi + Q\Psi,
\end{aligned}\]
where the coefficients $M$, $N$, $P$, $Q$ still have to be determined. We can do this by calculation. Without calculation, we can reach the result as follows:

The $M$, $N$ are integral functions of the second degree in $p$, $q$ and of the third degree in $m$, $n$. If we take $p:q = m:n$, so that $r = mq - np = 0$, then by \Go{\Here-e-3-7-18}{(18)} $\Phi'$ and $\dfrac{\partial \Phi'}{\partial p}$ become linear combinations of $\varphi$ and $\psi$, and so vanish. It follows that $M$ and $N$ are divisible by $r^2$, and the quotients are linear functions of $m$ and $n$. Now in the two cases $\begin{pmatrix} m & n\\ p & q \end{pmatrix} = \begin{pmatrix} 1 & 0\\ 0 & 1 \end{pmatrix},\ \begin{pmatrix} 0 & 1\\ 1 & 0 \end{pmatrix}$, $\Phi'$ must become $\Phi$ in the first and $\Psi$ in the second; and since we can apply the same reasoning to $\Psi'$, it follows that
\Weq{e-3-7-19}{19}{\begin{aligned}\Phi' &= r^2(m\Phi+n\Psi),\\ \Psi' &= r^2(p\Phi+q\Psi).\end{aligned}}

Thus (apart from the factor $r^2$) the functions $\Phi$, $\Psi$ transform \emph{cogrediently} with $\varphi$, $\psi$. (For a rigorous justification of these conclusions, see Vol. I, \Go{\Here-s-1-51}{\S~20}.)

With these results, still under the assumption $\varphi = 0$, $\psi = 0$, we can readily express the $y_i^2$ in terms of $\Phi$ and $\Psi$, that is, solve the linear equations \Go{\Here-e-3-7-12}{(12)}, \Go{\Here-e-3-7-14}{(14)}. If, in fact, we apply formulas \Go{\Here-e-3-7-19}{(19)} to the substitution
\[\begin{pmatrix} m, & n\\ p, & q \end{pmatrix} = \begin{pmatrix} \beta_1, & -\alpha_1\\ 0, & 1 \end{pmatrix},\]
then $r = \beta_1$, the function $\psi'$ remains unchanged $= \psi$, and $\varphi'$ is derived from $\varphi$ by replacing
\[\alpha_1,\quad \alpha_2,\quad \alpha_3,\quad \alpha_4\]
with
\[0,\quad (\alpha_2\beta_1),\quad (\alpha_3\beta_1),\quad (\alpha_4\beta_1).\]
Thus by \Go{\Here-e-3-7-14}{(14)}
\[\Phi' = \beta_1^2(\alpha_2\beta_1)(\alpha_3\beta_1)(\alpha_4\beta_1)\,y_1^2,\]
and consequently by \Go{\Here-e-3-7-19}{(19)}
\Weq{}{20}{\begin{aligned}
(\alpha_2\beta_1)(\alpha_3\beta_1)(\alpha_4\beta_1)\,y_1^2 &= \beta_1\Phi - \alpha_1\Psi,\\
(\alpha_1\beta_2)(\alpha_3\beta_2)(\alpha_4\beta_2)\,y_2^2 &= \beta_2\Phi - \alpha_2\Psi,\\
(\alpha_1\beta_3)(\alpha_2\beta_3)(\alpha_4\beta_3)\,y_3^2 &= \beta_3\Phi - \alpha_3\Psi,\\
(\alpha_1\beta_4)(\alpha_2\beta_4)(\alpha_3\beta_4)\,y_4^2 &= \beta_4\Phi - \alpha_4\Psi.
\end{aligned}\Sic{3x459}}

\NFolio{3}{28}The product of the constant factors on the left is the discriminant $D$, so by \Go{\Here-e-3-7-13}{(13)} we get
\Weq{e-3-7-21}{21}{\begin{aligned}
D\,y_1^2y_2^2y_3^2y_4^2 &= f(\Psi, -\Phi)\\ &= a_0\Psi^4 - a_1\Psi^3\Phi + a_2\Psi^2\Phi^2 - a_3\Psi\Phi^3 + a_4\Phi^4,
\end{aligned}\Sic{3x461}}
and the $y_i^2$ are therefore the linear factors of this biquadratic form.

\Strich

There is one more simultaneous covariant of the forms $\varphi$, $\psi$, namely the Jacobi functional determinant of the four functions $\varphi$, $\psi$, $\Phi$, $\Psi$. We denote it as follows:
\Weq{}{22}{K = \begin{vmatrix}
\varphi_1, & \varphi_2, & \varphi_3, & \varphi_4\\
\psi_1, & \psi_2, & \psi_3, & \psi_4\\
\Phi_1, & \Phi_2, & \Phi_3, & \Phi_4\\
\Psi_1, & \Psi_2, & \Psi_3, & \Psi_4
\end{vmatrix}.}

If we form it for the canonical form, we get from \Go{\Here-e-3-7-12}{(12)}, \Go{\Here-e-3-7-14}{(14)}, \Go{\Here-e-3-7-15}{(15)}
\[K = -\Delta\,y_1y_2y_3y_4,\]
and since $\Delta^2 = D$,
\[K^2 = D\,y_1^2y_2^2y_3^2y_4^2,\]
so by \Go{\Here-e-3-7-21}{(21)} we have
\Weq{e-3-7-23}{23}{K^2 = f(\Psi, -\Phi).\Sic{3x460}}

\Strich

The biquadratic form $f(\Psi, -\Phi)$ has two covariants, which we denote as in Vol. I, \Go{\Here-s-1-64}{\S~70}:
\Weq{}{24}{\begin{aligned}
H &= \frac{1}{3}\begin{vmatrix}
\dfrac{\partial^2 f}{\partial \Psi^2}, & -\dfrac{\partial^2 f}{\partial \Psi\,\partial \Phi}\\ -\dfrac{\partial^2 f}{\partial \Phi\,\partial \Psi}, & \dfrac{\partial^2 f}{\partial \Phi^2}
\end{vmatrix},\\
T &= \frac{1}{12}\begin{vmatrix}
f'(\Psi), & f'(-\Phi)\\ H'(\Psi), & H'(-\Phi)
\end{vmatrix}.
\end{aligned}\Sic{3x462}}

They are of the fourth and sixth degrees in $\Phi$, $\Psi$, hence of the eighth and twelfth degrees in the $x_i$. They are \emph{covariants of the base curve} (combinants of $\varphi$ and $\psi$), and the following relation holds between them:
\Weq{}{25}{H^3 - 48\,A\,H\,f^2 - 64\,B\,f^3 = -27\,T^2.}

\Strich

\NFolio{3}{29}On introducing homogeneous variables $z = x_3 : x_4$, the most general integral \Go{\Here-e-3-7-2}{(2)} belonging to the base curve takes the form
\[-\int F(x,y,z)\,\frac{x_3\,dx_4 - x_4\,dx_3}{x_4^2},
\Sic{3x464}\]
or, if we put
\[F(x,y,z) = -x_4^2\,\frac{F(x_1,x_2,x_3,x_4)}{\varphi_1\psi_2 - \varphi_2\psi_1},\]
the form
\[\int F(x_1,x_2,x_3,x_4)\,\frac{x_3\,dx_4 - x_4\,dx_3}{\varphi_1\psi_2 - \varphi_2\psi_1},\]
where $F$ is a homogeneous function of degree zero. The simplest case is $F=1$, so we consider the integral of the first kind:
\Weq{e-3-7-26}{26}{u = \int \frac{x_3\,dx_4 - x_4\,dx_3}{\varphi_1\psi_2 - \varphi_2\psi_1}\,.}

Now, using the theorem on multiplying determinants, we form the product $K(x_3\,dx_4 - x_4\,dx_3)$\Sic{3x463}, which, since $\varphi=0$, $\psi=0$, is
\[\begin{vmatrix}
\varphi_1, & \varphi_2, & \varphi_3, & \varphi_4 \\
\psi_1, & \psi_2, & \psi_3, & \psi_4 \\
\Phi_1, & \Phi_2, & \Phi_3, & \Phi_4 \\
\Psi_1, & \Psi_2, & \Psi_3, & \Psi_4
\end{vmatrix}
\begin{vmatrix}
1, & 0, & 0, & 0 \\
0, & 1, & 0, & 0 \\
x_1, & x_2, & x_3, & x_4 \\
dx_1, & dx_2, & dx_3, & dx_4
\end{vmatrix}
=
\begin{vmatrix}
\varphi_1, & \varphi_2, & 0, & 0 \\
\psi_1, & \psi_2, & 0, & 0 \\
\Phi_1, & \Phi_2, & \Phi, & d\Phi \\
\Psi_1, & \Psi_2, & \Psi, & d\Psi
\end{vmatrix}\]
\[\Tight = (\varphi_1\psi_2 - \varphi_2\psi_1)(\Phi\,d\Psi - \Psi\,d\Phi),\]
and consequently from \Go{\Here-e-3-7-26}{(26)} and \Go{\Here-e-3-7-23}{(23)} we get
\Weq{}{27}{u = \int \frac{\Phi\,d\Psi - \Psi\,d\Phi}{K} = \int \frac{\Phi\,d\Psi - \Psi\,d\Phi}{\sqrt{f(\Psi,-\Phi)}}\,.\Sic{3x465}}

If we apply the transformation of \Go{\Here-s-3-5}{\S~5} to this, replacing $x,y$ by $\Psi, -\Phi$, we get
\[u = \sqrt{3}\int \frac{f\,dH - H\,df}{\sqrt{-(H^3 - 48\,Af^2H - 64\,Bf^3)f}},\]
and if in \Go{\Here-e-3-5-17}{\S~5, (17)} we put $\mu = 3$, that is,
\[z = -\frac{3H}{4f},\]
we get
\[u = 3\int \frac{dz}{\sqrt{4z^3 - g_2 z - g_3}},\]
\[\Tight g_2 = 12\cdot 9\,A, \qquad g_3 = -4\cdot 27\,B.\]

\NextFolio{3}{30}\WSec{3}{8}{Jacobi's principle of transformation.}{Jacobi’s principle of transformation.}
The general problem of the Jacobi transformation theory is to reduce one elliptic differential to another by an algebraic substitution. To set out the foundations of this theory, we use the representation of the elliptic differential in homogeneous variables [\Go{\Here-e-3-1-4}{\S~1, (4)}]:
\Weq{e-3-8-1}{1}{\frac{x\,dy - y\,dx}{\sqrt{f(x,y)}}\,,}
and substitute for $x,y$ two coprime integral homogeneous functions of the same but arbitrary degree $n$ in two new variables $\xi,\eta$:
\Weq{}{2}{x = U(\xi,\eta), \qquad y = V(\xi,\eta).}

From the equations
\[\begin{aligned}
nU &= \xi\,\frac{\partial U}{\partial \xi} + \eta\,\frac{\partial U}{\partial \eta}, &
dU &= d\xi\,\frac{\partial U}{\partial \xi} + d\eta\,\frac{\partial U}{\partial \eta},\\
nV &= \xi\,\frac{\partial V}{\partial \xi} + \eta\,\frac{\partial V}{\partial \eta}, &
dV &= d\xi\,\frac{\partial V}{\partial \xi} + d\eta\,\frac{\partial V}{\partial \eta}
\end{aligned}
\Sic{3x466}\]
we then get
\Weq{}{3}{U\,dV - V\,dU = H(\xi\,d\eta - \eta\,d\xi),}
where $H$ denotes the functional determinant
\Weq{}{4}{H = \frac{1}{n}\left(\frac{\partial U}{\partial \xi}\frac{\partial V}{\partial \eta} - \frac{\partial V}{\partial \xi}\frac{\partial U}{\partial \eta}\right).}

The elliptic differential \Go{\Here-e-3-8-1}{(1)} thus becomes
\Weq{e-3-8-5}{5}{H\,\frac{\xi\,d\eta - \eta\,d\xi}{\sqrt{f(U,V)}}\,.}

For this differential to have the form of an elliptic differential again, we must be able to take a square factor $T^2$ of degree $4n-4$ out of the function $f(U,V)$, whose degree is $4n$. That is, with $\varphi(\xi,\eta)$ denoting a function of the fourth degree, we must have
\Weq{e-3-8-6}{6}{f(U,V) = T^2\,\varphi(\xi,\eta).}
Then, if we put
\Weq{}{7}{\frac{T}{H} = M,}
\NFolio{3}{31}differential \Go{\Here-e-3-8-5}{(5)} becomes
\Weq{e-3-8-8}{8}{\frac{1}{M}\,\frac{\xi\,d\eta - \eta\,d\xi}{\sqrt{\varphi(\xi,\eta)}}.}
It can now be shown that as soon as condition \Go{\Here-e-3-8-6}{(6)} is satisfied, $H$ is divisible by $T$, so that, since the two functions have the same degree, $M$ is a constant. This constant is called the \Example{100}\emph{multiplier} of the transformation.

Since $f(x,y)$ contains no square factor, the two functions
\[\frac{\partial f}{\partial x}, \quad \frac{\partial f}{\partial y}\]
have no common divisor. Because $U$ and $V$ are coprime, it follows that
\[\frac{\partial f}{\partial U}, \quad \frac{\partial f}{\partial V}\]
also have no common divisor (in the variables $\xi,\eta$). Thus two functions $\alpha,\beta$ of $\xi,\eta$ can be chosen so that
\[\alpha\,\frac{\partial f}{\partial U} + \beta\,\frac{\partial f}{\partial V}\]
is coprime to an arbitrarily given function $T$. For example, we can take $\alpha$ coprime to $T$ and $\beta$ divisible by those divisors of $T$ that do not divide $\partial f/\partial U$, but not divisible by the common divisors of $T$ and $\partial f/\partial U$. Now if we differentiate equation \Go{\Here-e-3-8-6}{(6)}, which we assume to be satisfied, with respect to $\xi,\eta$, we get
\[\begin{aligned}
\frac{\partial f}{\partial U}\frac{\partial U}{\partial \xi} + \frac{\partial f}{\partial V}\frac{\partial V}{\partial \xi} &= TX,\\
\frac{\partial f}{\partial U}\frac{\partial U}{\partial \eta} + \frac{\partial f}{\partial V}\frac{\partial V}{\partial \eta} &= TY,
\end{aligned}\]
and solving for $\partial f/\partial U$, $\partial f/\partial V$ gives
\[H\left(\alpha\,\frac{\partial f}{\partial U} + \beta\,\frac{\partial f}{\partial V}\right) = TZ,\]
where $X,Y,Z$ are integral homogeneous functions of $\xi,\eta$. But from this last equation we conclude that $H$ must be divisible by $T$.

\NFolio{3}{32}Thus our whole problem is contained in equation \Go{\Here-e-3-8-6}{(6)}, which says nothing more than that the function $f(U,V)$ of degree $4n$ must contain $2n-2$ square factors. To satisfy the resulting $(2n-2)$ conditions we have the $2n+2$ coefficients in $U,V$ available, so that four of them remain undetermined. This was to be expected, since in place of $\xi,\eta$ we can introduce arbitrary homogeneous linear functions of $\xi,\eta$. We can use these four spare constants to bring differential \Go{\Here-e-3-8-8}{(8)} into a normal form. But since the equations imposing the conditions on the coefficients of $U,V$ are not linear, there are several transformations for a given degree of transformation.

We shall meet this transformation problem again later from quite a different direction, and will have to go much deeper into it. We shall therefore not go further into the details of the algebraic problem here, but illustrate what we have said with two examples.

\WSec{3}{9}{The transformation of the second degree.}{The transformation of the second degree.}
To get the elliptic differentials in normal form, we put
\[\begin{aligned}
f(x,y) &= xy(x-y)(x-\lambda^2 y),\\
\varphi(\xi,\eta) &= \xi\eta(\xi-\eta)(\xi-\varkappa^2\eta),
\end{aligned}\]
and let $U, V$ be of the second degree.

Equation \Go{\Here-e-3-8-6}{(6), \S~8}, now becomes, since $T$ is of the second degree,
\Weq{}{1}{UV(U-V)(U-\lambda^2 V) = (a\xi+b\eta)^2(a'\xi+b'\eta)^2\,\xi\eta(\xi-\eta)(\xi-\varkappa^2\eta),}
and two of the four factors of the second degree on the left must be squares. To narrow down the many possibilities this leaves, we shall assume that $\eta$ and $y$ vanish together, so that $V$ is divisible by $\eta$. This gives the following three possibilities for $V$ (apart from a constant factor):
\[1.\ V = \xi\eta, \qquad 2.\ V = \eta(\xi-\eta), \qquad 3.\ V = \eta(\xi-\varkappa^2\eta).\]
Each of these three cases in turn has three subcases, since any two of the three remaining factors $U$, $U-V$, $U-\lambda^2 V$ can be taken to be squares. Of these last
\NFolio{3}{33}three cases, two are interchanged when we replace $V$, $\lambda^2$ by $\lambda^2V$, $1:\lambda^2$\Sic{3x467}.

We shall work out in full two of these transformations that are especially important for what follows.

\weberhead{1. Gauss's transformation.}
\[V = \xi\eta, \qquad U = (a\xi+b\eta)^2.\]

If $U - \lambda^2 V$ is also to be a square, we must put
\[\lambda^2 = 4ab,\]
and then
\[U - \lambda^2 V = (a\xi - b\eta)^2.\]
Since $U-V$ must then be divisible by $\xi-\eta$ and by $\xi-\varkappa^2\eta$, putting $\xi=\eta$, $\xi=\varkappa^2\eta$ in $U=V$ gives the conditions
\[a+b=\pm 1, \qquad a\varkappa^2+b=\pm\varkappa,\]
and from these, if we take the upper signs, we get
\[a=\frac{1}{1+\varkappa}, \qquad b=\frac{\varkappa}{1+\varkappa}, \qquad
\lambda=\frac{2\sqrt{\varkappa}}{1+\varkappa},\]
\[\Tight V=\xi\eta, \qquad U=\left(\frac{\xi+\varkappa\eta}{1+\varkappa}\right)^2,
\qquad U-\lambda^2V=\left(\frac{\xi-\varkappa\eta}{1+\varkappa}\right)^2,\]
\[\Tight U-V=\frac{(\xi-\eta)(\xi-\varkappa^2\eta)}{(1+\varkappa)^2},\]
\[\Tight T=\frac{\xi^2-\varkappa^2\eta^2}{(1+\varkappa)^3}, \qquad
H=\frac{\xi^2-\varkappa^2\eta^2}{(1+\varkappa)^2},\]
\[\Tight M=\frac{1}{1+\varkappa}.\]

If, then, we again put
\[\frac{y}{x}=z, \qquad \frac{\eta}{\xi}=\zeta,\]
we find that the substitution
\Weq{e-3-9-2}{2}{z=\frac{(1+\varkappa)^2\zeta}{(1+\varkappa\zeta)^2}, \qquad
\lambda^2=\frac{4\varkappa}{(1+\varkappa)^2}}
effects the transformation
\Weq{e-3-9-3}{3}{\frac{dz}{\sqrt{z(1-z)(1-\lambda^2z)}} =
\frac{(1+\varkappa)\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}.}

\NFolio{3}{34}\weberhead{2. Landen's transformation.}
\[V = a\eta(\xi-\eta), \qquad U = \xi(\xi-\varkappa^2\eta).\]

The conditions for $U-V$, $U-\lambda^2V$ to be squares are
\[4a = (\varkappa^2+a)^2, \qquad 4a\lambda^2 = (\varkappa^2+a\lambda^2)^2,\]
from which we get
\[\lambda(\varkappa^2+a) = \varkappa^2+a\lambda^2,\]
or, on dividing by $\lambda-1$,
\[a\lambda = \varkappa^2.\]
Substituting this into one of the equations above gives
\[4\lambda = \varkappa^2(1+\lambda)^2,\]
and solving this quadratic equation, with $\varkappa'=\sqrt{1-\varkappa^2}$, gives
\[\lambda = \frac{1-\varkappa'}{1+\varkappa'}, \qquad a=(1+\varkappa')^2,\]
\[\Tight \begin{aligned}
U-V &= [\xi-(1+\varkappa')\eta]^2,\\
U-\lambda^2V &= [\xi-(1-\varkappa')\eta]^2,\\
H &= (1+\varkappa')^2[\xi-(1+\varkappa')\eta][\xi-(1-\varkappa')\eta],\\
T &= (1+\varkappa')[(\xi-\eta)^2-\varkappa'^2\eta^2],\\
M &= \frac{1}{1+\varkappa'}.
\end{aligned}\]
Thus the substitution
\Weq{e-3-9-4}{4}{z=\frac{(1+\varkappa')^2\zeta(1-\zeta)}{1-\varkappa^2\zeta}, \qquad
\lambda=\frac{1-\varkappa'}{1+\varkappa'}}
gives the transformation
\Weq{e-3-9-5}{5}{\frac{dz}{\sqrt{z(1-z)(1-\lambda^2z)}} =
\frac{(1+\varkappa')\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}.}

If we apply the Gauss transformation to the left side of this equation, replacing $\zeta,\varkappa$ by $z,\lambda$ and $z$ by a variable $\eta$ in formulas \Go{\Here-e-3-9-2}{(2)}, \Go{\Here-e-3-9-3}{(3)}, we must, as follows from \Go{\Here-e-3-9-2}{(2)} and \Go{\Here-e-3-9-4}{(4)}, replace $\lambda$ in \Go{\Here-e-3-9-3}{(3)} by $\varkappa$. We then find by combining \Go{\Here-e-3-9-5}{(5)} and \Go{\Here-e-3-9-3}{(3)} that
\Weq{}{6}{\frac{d\eta}{\sqrt{\eta(1-\eta)(1-\varkappa^2\eta)}} =
\frac{2\,d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
and combining \Go{\Here-e-3-9-2}{(2)} and \Go{\Here-e-3-9-4}{(4)} gives the relation between the variables $\eta$ and $\zeta$:
\Weq{}{7}{\eta = \frac{4\zeta(1-\zeta)(1-\varkappa^2\zeta)}{(1-\varkappa^2\zeta^2)^2}.}

\NFolio{3}{35}The combination of the two transformations of the second degree thus gives multiplication by 2.

\WSec{3}{10}{The transformation of the third degree.}{The transformation of the third degree.}
As a second example, we consider the transformation of the third degree. Equation
\Weq{e-3-10-1}{1}{UV(U-V)(U-\lambda^2V) = T^2\xi\eta(\xi-\eta)(\xi-\varkappa^2\eta)}
requires that each of the four factors of the third degree $U$, $V$, $U-V$, $U-\lambda^2V$ be divisible by one of the linear factors $\xi$, $\eta$, $\xi-\eta$, $\xi-\varkappa^2\eta$, and that the quotient be a square. We therefore put
\Weq{e-3-10-2}{2}{U = \xi(a\xi+b\eta)^2, \qquad V = \eta(a'\xi+b'\eta)^2,}
and require in addition that
\Weq{e-3-10-3}{3}{\frac{U-V}{\xi-\eta}, \qquad \frac{U-\lambda^2V}{\xi-\varkappa^2\eta}}
be squares of linear functions.

Of these last two requirements, one follows from the other if we arrange $U$, $V$ so that, apart from constant factors, they are interchanged when we interchange $\xi$, $\eta$ with $\varkappa^2\eta$, $\xi$. Now this interchange takes
\[\xi(a\xi+b\eta)^2, \qquad \eta(a'\xi+b'\eta)^2\]
into
\[\varkappa^2\eta(b\xi+a\varkappa^2\eta)^2, \qquad \xi(b'\xi+a'\varkappa^2\eta)^2,\]
and our requirement is satisfied if
\Weq{e-3-10-4}{4}{\varkappa^2 = \frac{bb'}{aa'}.}
If then
\Weq{e-3-10-5}{5}{\lambda^2 = \varkappa^2\left(\frac{ab}{a'b'}\right)^2,}
this interchange gives
\Weq{}{6}{\frac{U-V}{\xi-\eta} \ \text{passes over into} \ \frac{b'^2}{a^2}\,\frac{U-\lambda^2V}{\xi-\varkappa^2\eta}.}
Once this is settled, the only condition still to be met is that the first of the two quantities \Go{\Here-e-3-10-3}{(3)} become the square of a linear function, which we denote by $(\alpha^2\xi-\beta^2\eta)$; that is,
\Weq{}{7}{U-V = (\xi-\eta)(\alpha^2\xi-\beta^2\eta)^2,}
or
\[U-\xi(\alpha^2\xi-\beta^2\eta)^2 = V-\eta(\alpha^2\xi-\beta^2\eta)^2.\]
\NFolio{3}{36}And since $U$ is divisible by $\xi$ and $V$ by $\eta$, this function must be divisible by $\xi\eta$. If we set it $=\xi\eta(m\xi+n\eta)$, we get from \Go{\Here-e-3-10-2}{(2)}
\[(a\xi+b\eta)^2=(\alpha^2\xi-\beta^2\eta)^2+\eta(m\xi+n\eta),\]
\[\Tight (a'\xi+b'\eta)^2=(\alpha^2\xi-\beta^2\eta)^2+\xi(m\xi+n\eta).\]

Comparing coefficients gives
\[a=\alpha^2, \qquad b=-\beta^2+\frac{m}{2\alpha^2}, \qquad b^2=\beta^4+n,\]
\[\Tight b'=\beta^2, \qquad a'=-\alpha^2+\frac{n}{2\beta^2}, \qquad a'^2=\alpha^4+m,\]
and from the last two equations in each row we get
\[m^2=4\alpha^2(n\alpha^2+m\beta^2),\]
\[\Tight n^2=4\beta^2(n\alpha^2+m\beta^2).\]

If, then, we put
\[m=h\alpha, \qquad n=h\beta,\]
we get
\[h=4\alpha\beta(\alpha+\beta).\]

We can now express $a,b,a',b'$ in terms of the two quantities $\alpha,\beta$ as follows:
\Weq{e-3-10-8}{8}{\begin{aligned}
a&=\alpha^2, & b&=\beta^2+2\alpha\beta,\\
a'&=\alpha^2+2\alpha\beta, & b'&=\beta^2,
\end{aligned}}
and from \Go{\Here-e-3-10-4}{(4)}, \Go{\Here-e-3-10-5}{(5)} we then get
\Weq{e-3-10-9}{9}{\varkappa^2=\frac{\beta^3}{\alpha^3}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{\lambda}{\varkappa}=\frac{\alpha}{\beta}\,\frac{\beta+2\alpha}{\alpha+2\beta},}
or, by multiplying and dividing these two equations,
\Weq{e-3-10-10}{10}{\sqrt{\lambda\varkappa}=\frac{\beta}{\alpha}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{\varkappa^3}{\lambda}=\frac{\beta^4}{\alpha^4}.}

Eliminating $\beta:\alpha$ gives an equation between $\varkappa,\lambda$ called the \Example{98}\emph{modular equation}, whose degree gives the number of different transformations of the third degree. It takes its simplest form if we put
\Weq{}{11}{\sqrt[4]{\varkappa}=u, \qquad \sqrt[4]{\lambda}=v.}

Equations \Go{\Here-e-3-10-10}{(10)} then become
\[u^2v^2=\frac{\beta}{\alpha}\,\frac{\beta+2\alpha}{\alpha+2\beta}, \qquad
\frac{u^3}{v}=\frac{\beta}{\alpha},\]
so that substituting the value of $\beta:\alpha$ in the first equation and canceling the factor $u^2$ gives
\Weq{e-3-10-12}{12}{v^4-u^4+2u^3v^3-2uv=0,}
an equation of the fourth degree.

\NFolio{3}{37}We get further [without a lengthy calculation, by comparing the coefficients of the highest power of $\xi$ in \Go{\Here-e-3-10-1}{(1)}]
\[\begin{aligned}
T &= \frac{a}{b'}(a\xi+b\eta)(a'\xi+b'\eta)(\alpha^2\xi-\beta^2\eta)(\beta^2\xi-\varkappa^2\alpha^2\eta),
\\
H &= \frac{1}{3}\left(\frac{\partial U}{\partial \xi}\frac{\partial V}{\partial \eta}-\frac{\partial V}{\partial \xi}\frac{\partial U}{\partial \eta}\right) = \frac{a'}{a}T,
\end{aligned}
\Sic{3x468}\]
from which we readily find, by \Go{\Here-e-3-10-8}{(8)},
\Weq{e-3-10-13}{13}{M = \frac{a}{a'} = \frac{\alpha}{\alpha+2\beta} = \frac{v}{v+2u^3}.}

If we substitute the resulting expression
\[v = \frac{2u^3M}{1-M}\]
in equation \Go{\Here-e-3-10-12}{(12)}, we get an equation of the fourth degree for $M$, the \emph{multiplier equation}, which can take the place of the modular equation. But there is an easier way to get this equation. By \Go{\Here-e-3-10-13}{(13)} we have
\[\frac{1}{M}-1 = 2\frac{\beta}{\alpha}, \quad \frac{1}{M}+3 = \frac{2(\beta+2\alpha)}{\alpha},\]
so by \Go{\Here-e-3-10-9}{(9)}
\[\left(\frac{1}{M}-1\right)^3\left(\frac{1}{M}+3\right) = 16\varkappa^2\frac{\alpha+2\beta}{\alpha},\]
and hence by \Go{\Here-e-3-10-13}{(13)}
\[\frac{16\varkappa^2}{M} = \left(\frac{1}{M}-1\right)^3\left(\frac{1}{M}+3\right),\]
or, on collecting terms,
\Weq{}{14}{\frac{1}{M^4} - \frac{6}{M^2} + \frac{8(1-2\varkappa^2)}{M} - 3 = 0.}
If, then, we write our formulas in terms of $u, v$, the result is as follows:

The substitution
\[z = \frac{\zeta[(v^2+2vu^3)+u^6\zeta]^2}{[v^2+(u^6+2vu^3)\zeta]^2}
\Sic{3x469}\]
effects the transformation
\[\frac{dz}{\sqrt{z(1-z)(1-v^8z)}} = \frac{v+2u^3}{v}\,\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-u^8\zeta)}},\]
provided the modular equation \Go{\Here-e-3-10-12}{(12)} holds between $u, v$.

For a given $u$, the modular equation gives four values of $v$, hence four different transformations of the third degree.

\NextFolio{3}{38}\WSec{3}{11}{The three kinds of elliptic integrals.}{The three kinds of elliptic integrals.}
Let
\Weq{}{1}{f(x) = a_0x^4 + a_1x^3 + a_2x^2 + a_3x + a_4}
now be an integral function of the third or fourth degree, and let
\Weq{e-3-11-2}{2}{\Omega(x) = \int \frac{\Phi(x)\,dx}{\sqrt{f(x)}} = \int R(x)\,dx,}
be an elliptic integral, where, for short, we put
\Weq{}{3}{R(x) = \frac{\Phi(x)}{\sqrt{f(x)}}.}
Here $x$ is a quantity free to vary without restriction (including complex values), and $\sqrt{f(x)}$ has two opposite values for each value of $x$ for which $f(x)$ does not vanish. By a point we mean not a value of $x$ alone, but a corresponding pair of values of $x$ and $\sqrt{f(x)}$, that is, a value of $x$ with a definite sign of $\sqrt{f(x)}$. Thus if $x_0$ is any value of $x$, there are two points $x_0$ when $f(x_0)$ is nonzero, but only one when $f(x_0) = 0$. For $x = \infty$ we distinguish the points by the sign of $\sqrt{f(x)}:x^2$, so we have two points $x = \infty$ if $f(x)$ is of the fourth degree, and only one if it is of the third degree.

By familiar theorems of function theory, if $f(x_0)$ is nonzero, we have, by Taylor's theorem, an expansion that converges in a certain region:
\Weq{e-3-11-4}{4}{R(x) = A_m(x-x_0)^m + A_{m+1}(x-x_0)^{m+1} + A_{m+2}(x-x_0)^{m+2} + \cdots,}
where $m$ is a positive or negative integer or zero, and $A_m, A_{m+1}, A_{m+2}, \dots$ denote constants, of which $A_m$ does not vanish. This is an expansion in ascending powers. To complete the picture, if $f(x)$ is of the fourth degree (not the third), we also have the expansion in \emph{descending} powers
\Weq{e-3-11-5}{5}{R(x) = C_m x^{-m-2} + C_{m+1}x^{-m-3} + C_{m+2}x^{-m-4} + \cdots,}
which we say holds in the neighborhood of a point at infinity.

\NFolio{3}{39}But if $f(x_0)$ vanishes, the expansion of $R(x)$ takes the form
\Weq{e-3-11-6}{6}{R(x) = A_m(x-x_0)^{m-1/2} + A_{m+1}(x-x_0)^{m-1/2+1} + A_{m+2}(x-x_0)^{m-1/2+2} + \cdots,}
and if $f(x)$ is of the third degree, the expansion
\Weq{e-3-11-7}{7}{R(x) = C_m x^{-m-3/2} + C_{m+1} x^{-m-5/2} + C_{m+2} x^{-m-7/2} + \cdots}
holds in the neighborhood of the point at infinity.

From expansions \Go{\Here-e-3-11-4}{(4)} to \Go{\Here-e-3-11-7}{(7)} we can derive the expansions of $\Omega$, leaving an additive constant undetermined.

The expansion of $\Omega$ is then likewise a power series, with an additional term $A_{-1}\log(x-x_0)$, $C_{-1}\log x$ in cases \Go{\Here-e-3-11-4}{(4)} or \Go{\Here-e-3-11-5}{(5)} if $m$ is negative.

\emph{We call $x_0$ a point of the first kind for $\Omega$} if $m$ in these expansions is not negative.

Then $\Omega$ is finite at the point $x_0$ (also when $x_0 = \infty$).

\emph{The point $x_0$ is called a point of the second kind for $\Omega$} if, in expansions \Go{\Here-e-3-11-4}{(4)}, \Go{\Here-e-3-11-5}{(5)}, $m$ is negative and $A_{-1} = 0$, $C_{-1} = 0$, and in the case of expansions \Go{\Here-e-3-11-6}{(6)}, \Go{\Here-e-3-11-7}{(7)} if $m$ is negative.

\emph{Finally, $x_0$ is called a point of the third kind} if in expansions \Go{\Here-e-3-11-4}{(4)} or \Go{\Here-e-3-11-5}{(5)} $A_{-1}$ or $C_{-1}$ is nonzero, that is, if a logarithmic term occurs in the expansion of $\Omega$.

The zeros of $f(x)$ cannot be of the third kind for integral \Go{\Here-e-3-11-2}{(2)}; but they can be of the third kind if we consider the elliptic integral in its general form $\int \Phi(x, \sqrt{f(x)})\,dx$.

The integral $\Omega$ is called an \emph{integral of the first kind} if it has only points of the first kind. Such an integral then has a finite value for all finite and infinite values of $x$.

$\Omega$ is called an \emph{integral of the second kind} if it has only points of the first and second kinds, and

$\Omega$ is called an \emph{integral of the third kind} if, alongside points of the first and second kinds, it also has points of the third kind.

\NextFolio{3}{40}\WSec{3}{12}{Representation of the elliptic integrals by the simplest fundamental integrals.}{Representation of the elliptic integrals by the simplest fundamental integrals.}
To represent the integral $\Omega(x)$ by integrals of as simple a type as possible, we decompose the rational function $\Phi(x)$ into an integral function and a sum of partial fractions; that is, we represent $\Phi(x)$ as a sum of expressions of the form
\[x^n, \quad \frac{1}{(x-\alpha)^n}\]
with constant coefficients, where $n$ is a positive integer (or zero) and $\alpha$ is a constant value at which $\Phi(x)$ becomes infinite.

If we then put, for positive and for negative or zero $n$,
\Weq{}{1}{S_n(\alpha) = \int \frac{(x-\alpha)^n\,dx}{\sqrt{f(x)}},}
$\Omega(x)$ becomes a sum of the form
\[\Omega(x) = \sum M S_n(\alpha),\]
where the sum may extend over several different values of $n$ and of $\alpha$, and the $M$ are constants.

The functions $S_n$ can be reduced to a small number with the help of algebraic functions. To do this, we form
\[d(x-\alpha)^n\sqrt{f(x)} = \frac{n(x-\alpha)^{n-1}f(x) + (x-\alpha)^n\frac{1}{2}f'(x)}{\sqrt{f(x)}},\]
and when we substitute
\[f(x) = f(\alpha) + (x-\alpha)f'(\alpha) + \frac{(x-\alpha)^2}{2}f''(\alpha) + \frac{(x-\alpha)^3}{6}f'''(\alpha) + \frac{(x-\alpha)^4}{24}f''''(\alpha),\]
\[\Tight f'(x) = f'(\alpha) + (x-\alpha)f''(\alpha) + \frac{(x-\alpha)^2}{2}f'''(\alpha) + \frac{(x-\alpha)^3}{6}f''''(\alpha)\]
into it, we get
\Weq{e-3-12-2}{2}{\begin{aligned}
(x-\alpha)^n\sqrt{f(x)}
  &= nf(\alpha)S_{n-1} + \left(n+\frac{1}{2}\right)f'(\alpha)S_n \\
  &\quad + \frac{n+1}{2}f''(\alpha)S_{n+1} + \left(\frac{n}{6}+\frac{1}{4}\right)f'''(\alpha)S_{n+2} \\
  &\quad + \left(\frac{n}{24}+\frac{1}{12}\right)f''''(\alpha)S_{n+3}.
\end{aligned}}

\NFolio{3}{41}We distinguish four cases:

1. $f''''(\alpha)$ and $f(\alpha)$ not $=0$ [that is, $f(x)$ is of the fourth degree and $\alpha$ is not a root of $f(x)$].

In this case, formula \Go{\Here-e-3-12-2}{(2)} with $n=0$ expresses $S_3$ in terms of $S_0, S_1, S_2$, and hence $S_n$ for every positive $n$ in terms of $S_0, S_1, S_2$. But if we put $n=-1,-2,\ldots$, we get $S_{-2}, S_{-3}, \ldots$ expressed in terms of $S_{-1}, S_0, S_1, S_2$. Thus in this case we are left with the four fundamental integrals
\[S_{-1}, \quad S_0, \quad S_1, \quad S_2.\]

2. $f''''(\alpha)$ not $=0$, $f(\alpha)=0$. Here we can also express $S_{-1}$ in terms of $S_0, S_1, S_2$, and we get the fundamental integrals
\[S_0, \quad S_1, \quad S_2.\]

3. $f''''(\alpha)=0$, $f(\alpha)$ not $=0$. Here the fundamental integrals are
\[S_{-1}, \quad S_0, \quad S_1.\]

4. $f''''(\alpha)=0$, $f(\alpha)=0$. Here the fundamental integrals are
\[S_0, \quad S_1.\]
The result, then, is this:

I. If $f(x)$ is of the fourth degree ($a_0=1$), all integrals $\Omega(x)$ can be expressed in terms of integrals of the form
\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_1 = \int \frac{x\,dx}{\sqrt{f(x)}}, \quad S_2 = \int \frac{x^2\,dx}{\sqrt{f(x)}},\]
\[\Tight S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}},\]
where $S_{-1}$ still depends on the parameter $\alpha$.

II. But if $f(x)$ is of the third degree, the following three integrals suffice:
\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_1 = \int \frac{x\,dx}{\sqrt{f(x)}}, \quad S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}}.\]

In both cases $S_0$ is \emph{of the first kind}. If $f(x)$ is of the third degree, $S_1$ is of the second kind and $S_{-1}$ of the third kind. If, on the other hand, $f(x)$ is of the fourth degree, $S_1$, $S_2$, and $S_{-1}$ are of the third kind. But we can form an integral of the second kind out of $S_1$ and $S_2$. For we have
\[\Folio{3}{42}\frac{1}{\sqrt{f(x)}} = (x^4 + a_1 x^3 + a_2 x^2 + a_3x + a_4)^{-1/2}
\Sic{3x470}\]
\[\Tight = x^{-2} - \frac{a_1}{2}x^{-3} + \cdots,\]
and no term in $x^{-1}$ occurs in the expansion of $\left(x^2 + \dfrac{a_1}{2}x\right):\sqrt{f(x)}$ in descending powers. Consequently $S_2 + \dfrac{a_1}{2}S_1$\Sic{3x471} is an integral \emph{of the second kind}.

But with the help of a logarithmic function we can reduce the four integrals of case I to three as well. To do this, we put $f(x)$ in the form
\[x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4 = P^2 + ax + b,\]
where $P = x^2 + px + q$ is a quadratic function and $a$ and $b$ are constants. This gives
\[p = \frac{a_1}{2}, \quad q = \frac{a_2}{2} - \frac{a_1^2}{8},\]
\[\Tight a = a_3 - \frac{a_1 a_2}{2} + \frac{a_1^3}{8}, \quad b = a_4 - \left(\frac{a_2}{2} - \frac{a_1^2}{8}\right)^2.\]

Now we have
\Weq{e-3-12-3}{3}{d\log\frac{\sqrt{f}-P}{\sqrt{f}+P} = \frac{f'(x)P - 2f(x)P'(x)}{f - P^2}\,\frac{dx}{\sqrt{f(x)}},}
\[\Tight f - P^2 = ax + b,\]
\[\Tight f'(x) = 2PP' + a,\]
so that
\[f'(x)P - 2f(x)P'(x) = a(P - 2xP') - 2bP' = Q\]
is a quadratic function of $x$, and hence \Go{\Here-e-3-12-3}{(3)} gives
\Weq{}{4}{\log\frac{\sqrt{f}-P}{\sqrt{f}+P} = \int \frac{Q}{ax+b}\,\frac{dx}{\sqrt{f(x)}}.}

But the right side is a linear function of $S_0$, $S_1$, and $S_{-1}$ (for $\alpha = -b/a$). In the special case where $a = 0$, $Q$ is of the first degree, and we can express a linear combination of $S_0$ and $S_1$\Sic{3x472} by a logarithmic function.

If we take $a_1$ and $a_3 = 0$, a case to which the general case can be reduced by a linear transformation as in \Go{\Here-s-3-4}{\S~4}, we get the fundamental integrals
\NFolio{3}{43}\[S_0 = \int \frac{dx}{\sqrt{f(x)}}, \quad S_2 = \int \frac{x^2\,dx}{\sqrt{f(x)}}, \quad S_{-1} = \int \frac{dx}{(x-\alpha)\sqrt{f(x)}},\]
while $S_1 = \displaystyle\int \frac{x\,dx}{\sqrt{f(x)}}$ is reduced by the substitution $x^2 = y$ to the nonelliptic integral
\[\frac{1}{2}\int \frac{dy}{\sqrt{y^2 + a_2 y + a_4}}.\]
Here $S_0$ is of the first kind, $S_2$ of the second, and $S_{-1}$ of the third. For the Legendre normal form we put $f(x) = (1-x^2)(1-\varkappa^2 x^2)$ and take as our normal integral of the second kind not $S_2$ itself, but $S_0 - \varkappa^2 S_2$. This gives the normal integrals of the three kinds:
\[\int \frac{dx}{\sqrt{(1-x^2)(1-\varkappa^2 x^2)}}, \quad \int \sqrt{\frac{1-\varkappa^2 x^2}{1-x^2}}\,dx, \quad \int \frac{dx}{(x-\alpha)\sqrt{(1-x^2)(1-\varkappa^2 x^2)}},\]
and if we put $x = \sin\varphi$:
\[\int \frac{d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}}, \quad \int \sqrt{1-\varkappa^2\sin^2\varphi}\,d\varphi, \quad \int \frac{d\varphi}{(\sin\varphi - \alpha)\sqrt{1-\varkappa^2\sin^2\varphi}}.\]

We get the same result if we take the elliptic differential in the normal form
\[\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}}\]
and proceed as in case II.

\WSec{3}{13}{The addition theorem.}{The addition theorem.}
The \Example{4}\emph{addition theorem} for elliptic integrals, which Euler discovered, is the assertion, fundamental to all the theory that follows, that if two of the three pairs of values
\[x_1, \sqrt{f(x_1)}; \quad x_2, \sqrt{f(x_2)}; \quad x_3, \sqrt{f(x_3)}\]
are given, we can determine the third \emph{algebraically} so as to satisfy the differential equation
\Weq{e-3-13-1}{1}{\frac{dx_1}{\sqrt{f(x_1)}} + \frac{dx_2}{\sqrt{f(x_2)}} + \frac{dx_3}{\sqrt{f(x_3)}} = 0.}
Here $f(x)$ is a given function of the third or fourth degree. This is a special case of the great
\NFolio{3}{44}\emph{theorem of Abel}, and it is from this point of view that we shall consider and derive it here\footnote{This wide-ranging theorem is proved with splendid simplicity in a paper barely two pages long in the fourth volume of Crelle's Journal, ``Démonstration d'une propriété générale d'une certaine classe de fonctions transcendentes''; Oeuvres complètes de N. H. Abel. Nouvelle édition, vol. I, p. 515. A detailed treatment and applications are given in the great posthumous memoir: ``Mémoire sur une propriété générale d'une classe très étendue de fonctions transcendentes''.}. We preface the proof with the following elementary algebraic theorem:

\emph{If $F(x)$ is an integral rational function of the $n$th degree without repeated factors, $F'(x)$ its derivative, $x_1, x_2, \ldots, x_n$ the roots of the equation $F(x) = 0$, and $\varphi(x)$ an integral function of $x$ whose degree is at most $= n-2$, then}
\Weq{e-3-13-2}{2}{\frac{\varphi(x_1)}{F'(x_1)} + \frac{\varphi(x_2)}{F'(x_2)} + \cdots \frac{\varphi(x_n)}{F'(x_n)} = 0.}

The proof of this theorem follows immediately from decomposing the rational fraction
\[\frac{x\,\varphi(x)}{F(x)}\]
into partial fractions
\[\frac{x_1\varphi(x_1)}{F'(x_1)(x-x_1)} + \frac{x_2\varphi(x_2)}{F'(x_2)(x-x_2)} + \cdots + \frac{x_n\varphi(x_n)}{F'(x_n)(x-x_n)}\]
and putting $x = 0$ in the result [Vol. I, \Go{\Here-s-1-29}{\S~15} (9)].

Now let $P$, $Q$ be integral functions of $x$ of degrees $m$ and $m-2$. We ask for the values of $x$, $\sqrt{f(x)}$ for which the function
\Weq{}{3}{P + Q\sqrt{f(x)}}
vanishes. There are $2m$ such pairs of values (points); we find the values of $x$ as the roots of the equation of the $2m$th degree
\Weq{e-3-13-4}{4}{F(x) = P^2 - Q^2 f(x) = 0,}
and the corresponding values of $\sqrt{f(x)}$ from
\Weq{e-3-13-5}{5}{P + Q\sqrt{f(x)} = 0.}

We now assume that the coefficients in the functions $P$, $Q$ vary, either as independent variables or as quantities depending in some way on other variables.
\NFolio{3}{45}Then the values $x$ and $\sqrt{f(x)}$ determined by \Go{\Here-e-3-13-4}{(4)}, \Go{\Here-e-3-13-5}{(5)} also become functions of these variables, and \Go{\Here-e-3-13-5}{(5)} can be differentiated.

We use $\delta$ for differentiation with respect to the variables in the coefficients of $P$, $Q$, with $x$ held constant, and $dx$ for the corresponding differential of $x$ when $x$ is determined as a function of these coefficients by \Go{\Here-e-3-13-4}{(4)} or \Go{\Here-e-3-13-5}{(5)}. Differentiating \Go{\Here-e-3-13-4}{(4)} then gives
\[2P\delta P - 2Q\delta Qf(x) + F'(x)\,dx = 0,\]
and using \Go{\Here-e-3-13-5}{(5)} we get
\Weq{}{6}{\dfrac{Q\,\delta P - P\,\delta Q}{F'(x)} = \dfrac{dx}{2\sqrt{f(x)}}.}
Since the numerator on the left is of degree $2m-2$ and $F(x)$ is of degree $2m$, formula \Go{\Here-e-3-13-2}{(2)} applies, and we find
\Weq{}{7}{\sum \dfrac{dx}{\sqrt{f(x)}} = 0,}
with the sum taken over all roots of equation \Go{\Here-e-3-13-5}{(5)}.

We apply this theorem to the simplest case, namely $m=2$, and get the following theorem:

\emph{If}
\Weq{}{8}{x_1, \sqrt{f(x_1)}; \quad x_2, \sqrt{f(x_2)}; \quad x_3, \sqrt{f(x_3)}; \quad x_4, \sqrt{f(x_4)}}
\emph{are four pairs of values for which some function of the form}
\Weq{e-3-13-9}{9}{a + bx + cx^2 + \sqrt{f(x)}}
\emph{vanishes, then these pairs of values are not entirely independent of one another, but satisfy the differential equation}
\Weq{e-3-13-10}{10}{\dfrac{dx_1}{\sqrt{f(x_1)}} + \dfrac{dx_2}{\sqrt{f(x_2)}} + \dfrac{dx_3}{\sqrt{f(x_3)}} + \dfrac{dx_4}{\sqrt{f(x_4)}} = 0.}

But we can also express the dependence of these four pairs of values algebraically, thus integrating differential equation \Go{\Here-e-3-13-10}{(10)}, by setting the function \Go{\Here-e-3-13-9}{(9)} equal to zero for $x = x_1, x_2, x_3, x_4$ and then eliminating $a, b, c$. This gives the determinant equation:
\Weq{e-3-13-11}{11}{\Folio{3}{46}\begin{vmatrix} 1, & x_1, & x_1^2, & \sqrt{f(x_1)} \\ 1, & x_2, & x_2^2, & \sqrt{f(x_2)} \\ 1, & x_3, & x_3^2, & \sqrt{f(x_3)} \\ 1, & x_4, & x_4^2, & \sqrt{f(x_4)} \end{vmatrix} = 0.}

From this equation we can express $x_1$ and $\sqrt{f(x_1)}$ \emph{rationally} in terms of $x_2, \sqrt{f(x_2)}$; $x_3, \sqrt{f(x_3)}$; $x_4, \sqrt{f(x_4)}$. For $x_1$ is a root of a biquadratic equation whose three other roots are $x_2, x_3, x_4$ and whose coefficients depend rationally on $x_2, \sqrt{f(x_2)}$; $x_3, \sqrt{f(x_3)}$; $x_4, \sqrt{f(x_4)}$, and $\sqrt{f(x_1)}$ can be expressed rationally in terms of $x_1$ by \Go{\Here-e-3-13-11}{(11)}. If we set $x_4$ equal to an arbitrary constant, differential equation \Go{\Here-e-3-13-10}{(10)} becomes \Go{\Here-e-3-13-1}{(1)}, and \Go{\Here-e-3-13-11}{(11)} gives its integral.

We first apply this theorem to the normal form and put
\[f(x) = x(1-x)(1-\varkappa^2 x).\]

If in \Go{\Here-e-3-13-11}{(11)} we take $x_4 = 0$, this equation reduces, on division by $\sqrt{x_1 x_2 x_3}$, to
\Weq{}{12}{\begin{vmatrix} \sqrt{x_1}, & x_1\sqrt{x_1}, & \sqrt{(1-x_1)(1-\varkappa^2 x_1)} \\ \sqrt{x_2}, & x_2\sqrt{x_2}, & \sqrt{(1-x_2)(1-\varkappa^2 x_2)} \\ \sqrt{x_3}, & x_3\sqrt{x_3}, & \sqrt{(1-x_3)(1-\varkappa^2 x_3)} \end{vmatrix} = 0,}
or, if we expand the determinant along the first row, to
\Weq{e-3-13-13}{13}{\sqrt{x_1}\,(a + bx_1) + c\sqrt{(1-x_1)(1-\varkappa^2 x_1)} = 0,}
where for short we have put
\Weq{e-3-13-14}{14}{\begin{aligned}
a &= x_2\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2 x_3)} - x_3\sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2 x_2)}, \\
b &= -\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2 x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2 x_2)}, \\
c &= -(x_2-x_3)\sqrt{x_2}\sqrt{x_3}.
\end{aligned}}

If we clear the radicals from \Go{\Here-e-3-13-13}{(13)}, we get the cubic equation
\[x(a+bx)^2 - c^2(1-x)(1-\varkappa^2 x) = 0,\]
whose three roots are $x_1, x_2, x_3$. We therefore have the identity
\Weq{e-3-13-15}{15}{b^2(x-x_1)(x-x_2)(x-x_3) = x(a+bx)^2 - c^2(1-x)(1-\varkappa^2 x),}
\NFolio{3}{47}and by putting $x = 0, 1, 1:\varkappa^2$ in this identity, we find
\Weq{e-3-13-16}{16}{\begin{aligned}
\sqrt{x_1x_2x_3} &= -\dfrac{c}{b} \\
\sqrt{(1-x_1)(1-x_2)(1-x_3)} &= \dfrac{b+a}{b} \\
\sqrt{(1-\varkappa^2x_1)(1-\varkappa^2x_2)(1-\varkappa^2x_3)} &= \dfrac{b+\varkappa^2a}{b}.
\end{aligned}}

To determine the signs in these equations, we also get from \Go{\Here-e-3-13-13}{(13)}, by replacing $x_1$ by $x_2$ and $x_3$ and multiplying the results,
\[x_1x_2x_3(a+bx_1)(a+bx_2)(a+bx_3) = -c^3\sqrt{f(x_1)}\sqrt{f(x_2)}\sqrt{f(x_3)},\]
and \Go{\Here-e-3-13-15}{(15)} gives for $x = -a:b$
\[(a+bx_1)(a+bx_2)(a+bx_3) = \dfrac{c^2}{b}(b+a)(b+\varkappa^2a).\]

Using also the square of the first equation in \Go{\Here-e-3-13-16}{(16)}, we conclude that
\[\sqrt{f(x_1)}\sqrt{f(x_2)}\sqrt{f(x_3)} = -\dfrac{c}{b^3}(b+a)(b+\varkappa^2a).\]

But multiplying the three equations in \Go{\Here-e-3-13-16}{(16)} gives the same result, so the signs in these formulas have been chosen so that the product of the left sides gives the value of $\sqrt{f(x_1)}$ required by differential equation \Go{\Here-e-3-13-1}{(1)}. The nature of the matter allows no further determination of the signs in \Go{\Here-e-3-13-16}{(16)}, and these equations serve to define $\sqrt{x_1},\Br  \sqrt{1-x_1},\Br  \sqrt{1-\varkappa^2x_1}$ uniquely when $\sqrt{x_2},\Br  \sqrt{1-x_2},\Br  \sqrt{1-\varkappa^2x_2},\Br  \sqrt{x_3},\Br  \sqrt{1-x_3},\Br  \sqrt{1-\varkappa^2x_3}$ are assumed given.

To put equations \Go{\Here-e-3-13-16}{(16)} in their usual form, we first rationalize the numerator of $b$ in \Go{\Here-e-3-13-14}{(14)} and get
\[b = -\dfrac{(x_2-x_3)(1-\varkappa^2x_2x_3)}{\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2x_2)}};\]
further, by \Go{\Here-e-3-13-14}{(14)}, we get
\[\begin{aligned}
b+a &= -\sqrt{(1-x_2)(1-x_3)}\left\{\sqrt{x_2(1-x_2)}\sqrt{1-\varkappa^2x_3} - \sqrt{x_3(1-x_3)}\sqrt{1-\varkappa^2x_2}\right\} \\
b+\varkappa^2a &= -\sqrt{(1-\varkappa^2x_2)(1-\varkappa^2x_3)}\left\{\sqrt{x_2(1-\varkappa^2x_2)}\sqrt{1-x_3} - \sqrt{x_3(1-\varkappa^2x_3)}\sqrt{1-x_2}\right\},
\end{aligned}\]
\NFolio{3}{48}which readily puts equations \Go{\Here-e-3-13-16}{(16)} in the form
\Weq{e-3-13-17}{17}{\begin{aligned}
\sqrt{x_1} &= -\dfrac{\sqrt{x_2}\sqrt{(1-x_3)(1-\varkappa^2x_3)} + \sqrt{x_3}\sqrt{(1-x_2)(1-\varkappa^2x_2)}}{1-\varkappa^2x_2x_3}, \\
\sqrt{1-x_1} &= \dfrac{\sqrt{1-x_2}\sqrt{1-x_3} - \sqrt{x_2x_3}\sqrt{(1-\varkappa^2x_2)(1-\varkappa^2x_3)}}{1-\varkappa^2x_2x_3}, \\
\sqrt{1-\varkappa^2x_1} &= \dfrac{\sqrt{1-\varkappa^2x_2}\sqrt{1-\varkappa^2x_3} - \varkappa^2\sqrt{x_2x_3}\sqrt{(1-x_2)(1-x_3)}}{1-\varkappa^2x_2x_3}.
\end{aligned}}
Our argument shows that if $x_1$ and the roots $\sqrt{x_1},\Br  \sqrt{1-x_1},\Br  \sqrt{1-\varkappa^2x_1}$\Sic{3x473} are determined by these equations as functions of $x_2, x_3$, differential equation \Go{\Here-e-3-13-1}{(1)} is satisfied identically.

\Strich

To get the addition theorem in as simple a form as possible for the Weierstrass normal form as well, we put
\[f(x) = 4x^3 - g_2x - g_3,\]
and in equation \Go{\Here-e-3-13-11}{(11)} (after dividing by $x_4^2$) we let $x_4$ tend to infinity. The integral of differential equation \Go{\Here-e-3-13-1}{(1)}
\[\dfrac{dx_1}{\sqrt{f(x_1)}} + \dfrac{dx_2}{\sqrt{f(x_2)}} + \dfrac{dx_3}{\sqrt{f(x_3)}} = 0\]
then takes the form
\Weq{}{18}{\begin{vmatrix} 1, & x_1, & \sqrt{f(x_1)} \\ 1, & x_2, & \sqrt{f(x_2)} \\ 1, & x_3, & \sqrt{f(x_3)} \end{vmatrix} = 0,}
or
\Weq{e-3-13-19}{19}{a + bx_1 + c\sqrt{f(x_1)} = 0,}
if we put for short
\Weq{}{20}{\begin{aligned}
a &= x_2\sqrt{f(x_3)} - x_3\sqrt{f(x_2)} \\
b &= \sqrt{f(x_2)} - \sqrt{f(x_3)} \\
c &= x_3 - x_2.
\end{aligned}}

Then $x_1, x_2, x_3$ are the roots of the cubic equation
\[(a+bx)^2 - c^2f(x) = 0,\]
and by setting the coefficient of $x^2$ divided by that of $x^3$ equal to the negative sum of the roots, we get
\Weq{e-3-13-21}{21}{\Folio{3}{49}x_1 + x_2 + x_3 = \frac{1}{4}\left(\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3}\right)^2,}
and from \Go{\Here-e-3-13-19}{(19)} we get
\Weq{}{22}{\sqrt{f(x_1)} = \frac{1}{4}\left(\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3}\right)^3 - (x_2+x_3)\frac{\sqrt{f(x_2)} - \sqrt{f(x_3)}}{x_2 - x_3} - \frac{x_3\sqrt{f(x_2)} - x_2\sqrt{f(x_3)}}{x_2 - x_3}.}

\WSec{3}{14}{Origin of the elliptic functions.}{Origin of the elliptic functions.}
If, in the elliptic differential of the first kind in Legendre's normal form
\[\frac{1}{2}\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}},\]
we make the substitution
\Weq{}{1}{z = \sin^2\varphi}
and then integrate starting at $\varphi = 0$, we get the elliptic integral of the first kind
\Weq{e-3-14-2}{2}{\int_0^\varphi \frac{d\varphi}{\sqrt{1-\varkappa^2\sin^2\varphi}} = u.}

Jacobi calls the upper limit $\varphi$ of this integral its \emph{amplitude} and writes
\Weq{}{3}{\varphi = \am u.}

It is the trigonometric functions of this arc,
\Weq{}{4}{\sin\varphi,\ \cos\varphi,\ \sqrt{1-\varkappa^2\sin^2\varphi} = \Delta\varphi,}
that, when viewed as functions of $u$, are called \emph{elliptic functions} and denoted by Jacobi as
\[\sinam u,\quad \cosam u,\quad \Delta\,\am u,\]
or, following Gudermann, more briefly as
\Weq{}{5}{\sn u,\quad \cn u,\quad \dn u.}
These functions depend on the two arguments $u$ and $\varkappa^2$, and when more precise notation is needed, we also write
\[\sn (u,\varkappa^2),\quad \cn (u,\varkappa^2),\quad \dn (u,\varkappa^2).\]

\NFolio{3}{50}If in formula \Go{\Here-e-3-14-2}{(2)}\Sic{3x475} we replace $\varphi$ by $-\varphi$, then $u$ goes over into $-u$, so that $\am (-u) = -\am u$ and consequently
\[\sn (-u) = -\sn u,\quad \cn (-u) = \cn u,\quad \dn (-u) = \dn u,\]
that is, $\sn u$ is an odd function and $\cn u$, $\dn u$ are even functions.

If, then, we put
\[\frac{d\varphi_2}{\Delta\varphi_2} = du,\quad \frac{d\varphi_3}{\Delta\varphi_3} = dv,\quad \frac{d\varphi_1}{\Delta\varphi_1} = -d(u+v),\]
we can apply formulas \Go{\Here-e-3-13-17}{(17) of \S~13} and get the \emph{addition theorems}:
\Weq{e-3-14-6}{6}{\begin{gathered}
\sn (u+v) = \dfrac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\cn (u+v) = \dfrac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\dn (u+v) = \dfrac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v}.
\end{gathered}}
From them we can calculate the three elliptic functions \emph{uniquely} for arbitrary values of the argument once they have been determined in any region around the origin, no matter how small. Weierstrass takes this theorem as the starting point of the theory of elliptic functions.

If we put
\[\int_0^{\frac{\pi}{2}} \frac{d\varphi}{\Delta\varphi} = K,\]
then $\sn K = 1$, $\cn K = 0$, $\dn K = \sqrt{1-\varkappa^2} = \varkappa'$, and so formulas \Go{\Here-e-3-14-6}{(6)}, on setting $v = K$, give
\Weq{}{7}{\begin{gathered}
\sn (u+K) = \dfrac{\cn u}{\dn u},\\
\cn (u+K) = \dfrac{-\varkappa'\,\sn u}{\dn u},\\
\dn (u+K) = \dfrac{\varkappa'}{\dn u};
\end{gathered}}
applying this formula once more gives
\Weq{e-3-14-8}{8}{\begin{gathered}
\sn (u+2K) = -\sn u,\\
\cn (u+2K) = -\cn u,\\
\dn (u+2K) = \dn u;
\end{gathered}}
\NFolio{3}{51}and applying it yet again gives
\Weq{}{9}{\begin{gathered}
\sn (u+4K) = \sn u,\\
\cn(u+4K) = \cn u,
\\
\dn (u+4K) = \dn u.
\end{gathered}\Sic{3x476}}

The elliptic functions thus share the property of \emph{periodicity} with the trigonometric functions. They have the period $4K$ ($\dn u$ also has the period $2K$).

In \Go{\Here-s-3-3}{\S~3} we derived as an example the transformation given by formula \Go{\Here-e-3-3-1}{(1)}:
\Weq{e-3-14-10}{10}{\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2 z)}} = \frac{dx}{i\sqrt{x(1-x)(1-\varkappa'^2 x)}},}
when
\Weq{e-3-14-11}{11}{z = \frac{-x}{1-x}.}
If, then, we put
\[\frac{dx}{\sqrt{x(1-x)(1-\varkappa'^2x)}} = 2i\,du,
\Sic{3x478}\]
and if $x$ and $u$ vanish together, then $x = \sn^2(iu,\varkappa')$, $1-x = \cn^2(iu,\varkappa')$, and from \Go{\Here-e-3-14-10}{(10)} it follows that
\[\frac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}} = 2\,du,\]
so that
\[z = \sn^2(u,\varkappa).\]

Hence \Go{\Here-e-3-14-11}{(11)} gives
\Weq{e-3-14-12}{12}{\sn (u,\varkappa) = \frac{-i\,\sn (iu,\varkappa')}{\cn (iu,\varkappa')}}
(where the sign is to be determined from the particular value $u=0$).

If we now put
\[\int_0^{\frac{\pi}{2}} \frac{d\varphi}{\sqrt{1-\varkappa'^2\sin^2\varphi}} = K',
\Sic{3x477}\]
it follows from \Go{\Here-e-3-14-8}{(8)} that
\[\begin{aligned}
\sn (iu+2K',\varkappa') &= -\sn (iu,\varkappa'),\\
\cn (iu+2K',\varkappa') &= -\cn (iu,\varkappa'),
\end{aligned}\]
and consequently from \Go{\Here-e-3-14-12}{(12)} that
\[\sn (u-2iK',\varkappa) = \sn (u,\varkappa),\]
\NFolio{3}{52}or again, replacing $u$ by $u+2iK'$ and dropping the notation $\varkappa$ once more,
\Weq{}{13}{\sn (u+2iK') = \sn u.}

The function $\sn u$ thus has \emph{double periodicity}. One of these periods, $4K$, is real, the other, $2iK'$\Sic{3x479}, purely imaginary (at least when the modulus $\varkappa$ is positive and less than one). This double periodicity is a property found nowhere among the elementary functions, and so it showed most clearly that we are dealing here with a new kind of function. At the same time, as experience has shown, it is the consequences drawn from double periodicity that lead by far the quickest into the heart of the theory with satisfactory rigor, so it is here that we must look for the most suitable starting point for a systematic development. We shall therefore turn next to doubly periodic functions in general.

\UnitStart{c-3-2}{3}{Chapter 2. Theta functions.}{Volume III, Chapter 2}
\NextFolio{3}{53}\ChapterHead{Second Chapter.}{\Example{160}Theta functions.}
\WSec{3}{15}{What is assumed from the theory of functions.}{What is assumed from the theory of functions.}
Doubly periodic functions can be properly understood only if we view them as functions of a complex argument $u = v + iw$, where $i$ has its usual meaning of $\sqrt{-1}$. We take the variable $u$ to be a quantity that varies independently and without restriction, and, following Gauss, represent it geometrically by the points of a plane: the point whose coordinates in a rectangular system are $v, w$ represents the value $u = v + iw$ and is called simply the point $u$.

We restrict ourselves here to single-valued analytic functions $\varphi(u)$ that have no \Example{174}\emph{essentially singular} points in the finite plane. What happens at infinity we leave open. We therefore make the following assumptions about the functions we consider:

1. In every bounded region there are finitely many points at which the function $\varphi(u)$ becomes infinite; these points are called \emph{points of discontinuity}.

The total number of points of discontinuity, that is, the number in the whole infinite plane, can of course be infinite.

2. If $u_0$ is not a point of discontinuity, the function can be expanded in a series in ascending positive integer powers of $u - u_0$ that converges inside a circle centered at $u_0$ and reaching as far as the nearest point of discontinuity. We say that in the neighborhood of $u_0$ the function has the \emph{character of an integral function}.

\NFolio{3}{54}3. If $u_0$ is a point of discontinuity, there is a \emph{positive integer} $m$ such that $(u-u_0)^m\varphi(u)$ remains finite, continuous, and nonzero at $u_0$ and can therefore be expanded in positive integer powers of $u - u_0$. The point of discontinuity is then said to be \emph{of the $m$th order}. This gives an expansion of $\varphi(u)$ in ascending powers of $u - u_0$, starting with $(u-u_0)^{-m}$ and converging inside a circle centered at $u_0$ and reaching as far as the next point of discontinuity. The coefficient of $(u-u_0)^{-1}$ in this expansion is called the \Example{138}\emph{residue} of the function at the point $u_0$.

4. \emph{Cauchy's theorem.} The integral
\[\frac{1}{2\pi i}\int \varphi(u)\,du,\]
taken in the positive direction around the boundary of a bounded region with no points of discontinuity on its boundary curve, equals the sum of the residues at the points of discontinuity in the interior of the region. The positive direction of integration stands in the same relation to the interior of the region as the $v$-axis does to the $w$-axis, so that, with the usual orientation of these axes, the interior of the region stays on the left as we go around the boundary in the positive direction.

5. The function
\[\psi(u) = \frac{d\log\varphi(u)}{du} = \frac{1}{\varphi(u)}\frac{d\varphi(u)}{du}\]
has only points of discontinuity of the first order, and if at a point $u_0$ the product $(u-u_0)^{-m}\varphi(u)$ is finite and nonzero, then $m$ is the residue of $\psi(u)$ at that point. If $m$ is positive, $u_0$ is called a zero of order $m$ of $\varphi(u)$.

An immediate consequence of Cauchy's theorem is then:

6. The integral
\[\frac{1}{2\pi i}\int d\log\varphi(u),\]
taken in the positive direction around the boundary of a region, equals the number of zeros less the number of points of discontinuity in the interior of that
\NFolio{3}{55}region, with zeros and points of discontinuity of order $m$ counted as $m$ such points of the first order. It follows that the interior of a bounded region can also contain only finitely many zeros.

In the same sense we have

7. The integral
\[\frac{1}{2\pi i}\int u\,d\log\varphi(u)\]
equals the sum of the values of $u$ for which $\varphi(u)$ vanishes, less the sum of the values of $u$ for which $\varphi(u)$ becomes infinite.

8. A function that has no points of discontinuity at all in the finite plane is called an \emph{integral function}. \emph{An integral function that remains finite at infinity as well is a constant.} An integral function that has no essentially singular point at infinity either, so that there is an exponent $m$ for which $u^{-m}\varphi(u)$ does not become infinite at $u = \infty$, is a rational function.

9. An integral function whose reciprocal is likewise integral is called a \emph{unit function}. Such a function becomes neither infinite nor zero at any finite point. Its logarithm is therefore also an integral function, and it follows that every unit function can be represented in the form $e^{g(u)}$, where $g(u)$ is an integral function. Conversely, every expression of this form is a unit function.

10. By Weierstrass's fundamental investigations of single-valued analytic functions (Abhandlungen der Berliner Akademie, 1876), there is always an integral function $G(u)$ that vanishes at the points of discontinuity of a function $\varphi(u)$ and only at those points, and this function $G(u)$ is determined by the points of discontinuity of $\varphi(u)$ up to a unit function as a factor. Then $\varphi(u)G(u) = G_1(u)$ is likewise an integral function, so we can represent every function $\varphi(u)$ as the quotient of two integral functions
\[\varphi(u) = \frac{G_1(u)}{G(u)},\]
in which $G(u)$ and $G_1(u)$ have no common zeros.

\NFolio{3}{56}11. \emph{The numerator and denominator of this representation are uniquely determined by $\varphi(u)$ itself, apart from unit factors.}

The functions $G(u)$, $G_1(u)$ can be decomposed into prime factors, that is, into factors that vanish at only \emph{one} point. If we follow this path with doubly periodic functions, we arrive at the Weierstrass $\sigma$-functions. But we shall take another path, on which we shall not meet the $\sigma$-functions until later.

\WSec{3}{16}{Periodicity.}{Periodicity.}
A function $\varphi(u)$ of $u$ with the property that for a constant $\omega$ and for every value of $u$ we have
\Weq{e-3-16-1}{1}{\varphi(u+\omega) = \varphi(u)}
is called \emph{periodic}, and $\omega$ is called the \emph{period}.

We shall investigate functions $\varphi(u)$ with two periods $\omega_1, \omega_2$, of which we shall assume once and for all that their ratio $\omega_2:\omega_1$ is not real and that the imaginary part of this ratio is \emph{positive}. The latter assumption is only a convention about the \emph{notation} $\omega_1, \omega_2$. For if $\omega_2:\omega_1$ has a negative imaginary part, then that of $\omega_1:\omega_2$ is positive.

Every combination $m_1\omega_1 + m_2\omega_2$ is likewise a period if $m_1, m_2$ are integers.

We take an arbitrary point $u_0$ in the plane $u$ and mark the four points
\[u_0, \quad u_0 + \omega_1, \quad u_0 + \omega_1 + \omega_2, \quad u_0 + \omega_2;\]
if we join these four points in order by straight lines, returning from the last to the first, we get a parallelogram called the \Example{116}\emph{period parallelogram}. The straight sides of the period parallelogram can also be replaced by curved paths, provided that opposite paths can be made to coincide by translation and that the individual paths form no loops.

If $\omega_1 = \alpha_1 + \beta_1 i$, $\omega_2 = \alpha_2 + \beta_2 i$\Sic{3x480}, and $\alpha_1,\Br  \alpha_2,\Br  \beta_1,\Br  \beta_2$ are real, then by our assumption $(\alpha_1\beta_2 - \alpha_2\beta_1)$ is positive, and the geometric meaning of this quantity is (by familiar theorems
\NFolio{3}{57}of analytic geometry) the \emph{area of the period parallelogram}.

By fitting congruent period parallelograms together, we can cover the whole $u$-plane once and without gaps. Corresponding points of two different parallelograms represent values of $u$ that differ by integer multiples of the periods. These values are called \emph{congruent} modulo $(\omega_1,\omega_2)$ or, when there is no room for doubt, simply \emph{congruent}. The sign of congruence is
\[u \equiv u' \pmod{\omega_1,\ \omega_2}\,,\]
and means that $u'$ has the form $u+m_1\omega_1+m_2\omega_2$ with $m_1$, $m_2$ integers.

\FigLine{\Fig{III1}}

Thus Fig.~1 shows four adjoining period parallelograms. The points $u_1$, $u_2$, $u_3$, $u_4$ are congruent:
\[u_2 = u_1+\omega_1\,,\quad u_3 = u_1+\omega_1+\omega_2\,,\quad u_4 = u_1+\omega_2\,,\]
and $u_1$, $u_2$, $u_3$, $u_4$ likewise form the vertices of a period parallelogram.

\emph{The \Example{31}doubly periodic function $\varphi(u)$ has the same value at all congruent points}, so the whole range of values of this function is exhausted in \emph{one} period parallelogram if only \emph{one} of each pair of opposite sides is counted as part of the parallelogram.

From our general assumptions we draw the following consequence:

1. \emph{There is} (apart from a constant) \emph{no doubly periodic function that is free of points of discontinuity in the period parallelogram}; for such a function
\NFolio{3}{58}would be finite throughout the $u$-plane and so, by \Go{\Here-s-3-15}{\S~15}, 8, would have to be a constant.

If $\varphi(u)$ is a doubly periodic function with periods $\omega_1$, $\omega_2$, then for the integral taken around the boundary of the period parallelogram we have [by \Go{\Here-e-3-16-1}{(1)}]
\[\int d\log\varphi(u) = \int\limits_{u_0}^{u_0+\omega_1} [d\log\varphi(u) - d\log\varphi(u+\omega_2)]\]
\[\Tight {}-\int\limits_{u_0}^{u_0+\omega_2} [d\log\varphi(u) - d\log\varphi(u+\omega_1)] = 0\,.\]
By \Go{\Here-s-3-15}{\S~15}, 6, this gives the theorem:

2. \emph{In a period parallelogram a doubly periodic function becomes zero at as many points as it becomes infinite.} If $m$ is this number, then $m$ is called the \emph{order of the doubly periodic function}. By 1 there are no doubly periodic functions of order zero.

If in the proof we replace the function $\varphi(u)$ by $\varphi(u)-c$, it follows that a doubly periodic function of order $m$ takes each arbitrary value $c$ at the same number of points.

If we take the integral in formula 7 of \Go{\Here-s-3-15}{\S~15} around the boundary of the period parallelogram, we get
\[\int u\, d\log\varphi(u) = \int\limits_{u_0}^{u_0+\omega_1} [u\,d\log\varphi(u) - (u+\omega_2)\,d\log\varphi(u+\omega_2)]\]
\[\Tight {}-\int\limits_{u_0}^{u_0+\omega_2} [u\,d\log\varphi(u) - (u+\omega_1)\,d\log\varphi(u+\omega_1)]\]
\[\Tight {}=\omega_1\int\limits_{u_0}^{u_0+\omega_2} d\log\varphi(u) - \omega_2\int\limits_{u_0}^{u_0+\omega_1} d\log\varphi(u)\,.\]
Now, because the logarithm is multivalued,
\[\int\limits_{u_0}^{u_0+\omega_2} d\log\varphi(u) = \log\varphi(u+\omega_2) - \log\varphi(u) = 2\pi i\, m_1\]
\[\Tight \int\limits_{u_0}^{u_0+\omega_1} d\log\varphi(u) = \log\varphi(u+\omega_1) - \log\varphi(u) = -2\pi i\, m_2\,,\]
where $m_1$ and $m_2$ are undetermined integers.

Thus if the function $\varphi(u)$ becomes infinite at the points $\alpha_1$, $\alpha_2$, $\dots$, $\alpha_m$ and vanishes at the points $\beta_1$, $\beta_2$, $\dots$, $\beta_m$, then by \Go{\Here-s-3-15}{\S~15}, 7,
\[\sum\alpha_i \equiv \sum\beta_i \pmod{\omega_1,\ \omega_2}\,.\]

\NFolio{3}{59}If we replace $\varphi(u)$ by $\varphi(u)-c$, where $c$ denotes an arbitrary value, we get the important theorem:

3. \emph{The sum of the values of the argument at which a doubly periodic function takes one and the same value $c$ in the interior of a period parallelogram is independent of $c$ or, as $c$ varies continuously, changes at most by jumps of a period.}

4. \emph{It follows that there is no doubly periodic function of the first order either.}

For such a function would have to take each value $c$ at one point $u$. Thus if it equals $c'$ at a point $u'$ and $c''$ at a different point $u''$, it would follow from 3 that $u'\equiv u''$, contrary to our assumption.

Following Hermite, we mean by a \emph{doubly periodic function of the second kind} a function $\psi(u)$ that behaves with respect to the periods $\omega_1$, $\omega_2$ according to the equations
\[\psi(u+\omega_1) = a_1\,\psi(u)\,, \quad \psi(u+\omega_2) = a_2\,\psi(u)\,,\]
where $a_1$, $a_2$ are constants.

5. \emph{For a doubly periodic function of the second kind, too, the theorem holds that it becomes zero at as many points of the period parallelogram as it becomes infinite.} If the number of these points is $m$, the function is again said to be of order $m$.

The proof is the same as that of theorem 2. Here, however, the extension that $\psi(u)$ takes \emph{every} value equally often no longer holds, because $\psi(u)-c$ is no longer periodic.

6. \emph{A doubly periodic function $\psi(u)$ of the second kind and of order zero is necessarily a constant or an exponential function.} For if $\psi(u)$ does not vanish, then
\[\varphi(u) = \dfrac{\psi'(u)}{\psi(u)}\]
is a doubly periodic function of the first kind that never becomes infinite and is thus, by 1, a constant $a$. It follows that
\[\psi(u) = A\,e^{a\,u}\,,\]
where $A$ is a new constant.

\NextFolio{3}{60}\WSec{3}{17}{The functions $T$.}{The functions T.}
If doubly periodic functions $\varphi(u)$ of order $m$ exist, they must be fractional functions. Let us therefore put them in the form given in \Go{\Here-s-3-15}{\S~15}, 10,
\Weq{e-3-17-1}{1}{\varphi(u) = \frac{G_1(u)}{G(u)},}
with $G_1(u)$ and $G(u)$ integral functions having no common zero. Then
\[\frac{G_1(u+\omega_1)}{G(u+\omega_1)} = \frac{G_1(u+\omega_2)}{G(u+\omega_2)} = \frac{G_1(u)}{G(u)},\]
and here the three functions $G(u)$, $G(u+\omega_1)$, $G(u+\omega_2)$ have the same $m$ zeros, namely the points of discontinuity of $\varphi(u)$. Their quotients are thus unit functions, and so, by \Go{\Here-s-3-15}{\S~15}, 9, with $g_1(u)$, $g_2(u)$ \emph{integral functions}, we have
\Weq{e-3-17-2}{2}{\begin{aligned}
G(u+\omega_1) &= e^{g_1(u)}\,G(u),\\
G(u+\omega_2) &= e^{g_2(u)}\,G(u),
\end{aligned}}
and the function $G_1(u)$ satisfies the very same equations.

If
\Weq{}{3}{\varphi(u) = \frac{T_1(u)}{T(u)}}
is a second representation of $\varphi(u)$ of the form \Go{\Here-e-3-17-1}{(1)}, then
\Weq{e-3-17-4}{4}{T(u) = e^{g(u)}\,G(u),}
where $g(u)$ is again an integral function; so if, by \Go{\Here-e-3-17-2}{(2)}, we have
\Weq{e-3-17-5}{5}{\begin{aligned}
T(u+\omega_1) &= e^{l_1(u)}\,T(u),\\
T(u+\omega_2) &= e^{l_2(u)}\,T(u),
\end{aligned}}
then
\[\begin{aligned}
g_1(u) &= l_1(u) + g(u) - g(u+\omega_1),\\
g_2(u) &= l_2(u) + g(u) - g(u+\omega_2).
\end{aligned}\]

What matters, then, is that under some suitable assumption about the integral functions $l_1(u)$, $l_2(u)$ we should be able to construct integral functions $T(u)$ that satisfy conditions \Go{\Here-e-3-17-5}{(5)} and vanish at $m$ arbitrarily specified points of the period parallelogram. We can then represent all doubly periodic functions $\varphi(u)$ by quotients of two such functions with the same $l_1(u)$, $l_2(u)$, and by \Go{\Here-e-3-17-4}{(4)} we get the more general functions $G(u)$ that serve the same purpose by introducing an \emph{arbitrary unit factor}.

\NFolio{3}{61}If we were to take $l_1(u)$, $l_2(u)$ to be constants, then $T(u)$ would be an integral doubly periodic function of the second kind and thus, by \Go{\Here-s-3-16}{\S~16}, 6, an exponential function, from which no doubly periodic functions can be formed. The simplest assumption left to us is that $l_1(u)$, $l_2(u)$ are \emph{linear functions} of $u$, which includes as a special case the possibility that one of the two functions $l_1$, $l_2$ is constant.

We therefore give the following definition:

1. \emph{A $T$-function, $T(u)$, is an integral function of $u$ that satisfies the following two equations:}
\Weq{e-3-17-6}{6}{\begin{aligned}
T(u+\omega_1) &= e^{-\pi i [a_1(2u+\omega_1)+b_1]}\,T(u),\\
T(u+\omega_2) &= e^{-\pi i [a_2(2u+\omega_2)+b_2]}\,T(u).
\end{aligned}}

Here $a_1$, $b_1$, $a_2$, $b_2$ are constants, that is, quantities independent of $u$. Throughout, the periods $\omega_1$, $\omega_2$ are taken as constants given once and for all, whose ratio $\omega_2:\omega_1$ has a positive imaginary part.

The factors
\[\begin{aligned}
e_1 &= e_1(u) = e^{-\pi i [a_1(2u+\omega_1)+b_1]},\\
e_2 &= e_2(u) = e^{-\pi i [a_2(2u+\omega_2)+b_2]}
\end{aligned}
\Sic{3x482}\]
are called the two \emph{periodicity factors} of the function $T$.

The periodicity factors do not change if $b_1$, $b_2$ are changed by \emph{even integers}. That functions of this kind really exist will only become clear as we go on.

2. \emph{If the function $T(u)$ vanishes at any point, it also vanishes at all congruent points. If it vanishes at $m$ points of the period parallelogram, it is said to be of order $m$.}

It follows at once from this definition:

3. \emph{Multiplying two $T$-functions $T$, $T'$ of orders $m$, $m'$ gives a $T$-function of order $m+m'$. The periodicity factors of the product of $T$ and $T'$ are the products of the periodicity factors of $T$ and $T'$.}

\NFolio{3}{62}We ask first whether $T$-functions of order zero are possible. If $L(u)$ is such a function and $L'(u)$ its derivative, then differentiating \Go{\Here-e-3-17-6}{(6)} twice gives
\[\frac{d}{du}\,\frac{L'(u+\omega_1)}{L(u+\omega_1)} = \frac{d}{du}\,\frac{L'(u)}{L(u)},\]
and the second equation \Go{\Here-e-3-17-6}{(6)} gives the corresponding result. Thus $d^2\log L(u)/du^2$, being an integral doubly periodic function, is a constant, and consequently $\log L(u)$ is an integral function of the second degree in $u$. So we have:

4. \emph{A $T$-function of order zero is of the form}
\Weq{}{7}{L(u) = C\,e^{-\pi i (\lambda u^2 + \mu u)},}
\emph{where $\lambda$, $\mu$, $C$ are constants}.

We see at once that every function of this form is a $T$-function of order zero.

The product
\Weq{}{8}{T'(u) = L(u)\,T(u),}
like $T(u)$, is a $T$-function of order $m$ and vanishes at the same points.

We get the periodicity factors of $T'$ from those of $T$ by replacing the exponents $a_1$, $a_2$, $b_1$, $b_2$ as follows:
\Weq{e-3-17-9}{9}{\begin{aligned}
a_1' &= a_1 + \lambda\omega_1, & b_1' &= b_1 + \mu\omega_1\\
a_2' &= a_2 + \lambda\omega_2, & b_2' &= b_2 + \mu\omega_2.
\end{aligned}}
The $b$, $b'$ are, however, determined only up to the addition of even integers.

5. \emph{By \Go{\Here-e-3-17-9}{(9)} we can always choose $\mu$, and in only one way, so that $b_1'$, $b_2'$ become real.}

For if we set the imaginary parts of $b_1'$, $b_2'$ equal to zero, we get two linear equations for the imaginary and real parts of $\mu$. By \Go{\Here-s-3-16}{\S~16} their determinant is the area of the period parallelogram and is therefore nonzero.

The periodicity factors and zeros of a $T$-function of order $m$ depend on one another in a way we can readily find from the theorems of \Go{\Here-s-3-15}{\S~15}. First we find the order $m$ by taking the integral
\[\frac{1}{2\pi i}\int d\log T(u) = m\]
\NFolio{3}{63}around the boundary of the period parallelogram. If for simplicity we place the vertex $u_0$ (Fig.~1) at the origin, we can split this integral as follows:
\[\begin{aligned}
2\pi i m &= \int_0^{\omega_1} d\bigl[\log T(u) - \log T(u+\omega_2)\bigr]\\
&\quad - \int_0^{\omega_2} d\bigl[\log T(u) - \log T(u+\omega_1)\bigr],
\end{aligned}\]
and by \Go{\Here-e-3-17-6}{(6)} we have
\[\begin{aligned}
d\bigl[\log T(u) - \log T(u+\omega_2)\bigr] &= 2\pi i\,a_2\,du,\\
d\bigl[\log T(u) - \log T(u+\omega_1)\bigr] &= 2\pi i\,a_1\,du. \end{aligned}
\Sic{3x483}\]

It follows that
\Weq{e-3-17-10}{10}{a_2\omega_1 - a_1\omega_2 = m.}

Next, if we denote by $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_m$ the zeros of a $T$-function in the interior of a period parallelogram, we get from \Go{\Here-s-3-15}{\S~15}, 7,
\[2\pi i \sum\alpha = \int u\,d\log Tu,\]
with the integral again taken around the boundary of the parallelogram. But
\[\begin{aligned}
\int u\,d\log Tu &= \int_0^{\omega_1} \bigl[u\,d\log Tu - (u+\omega_2)\,d\log T(u+\omega_2)\bigr]\\
&\quad - \int_0^{\omega_2} \bigl[u\,d\log Tu - (u+\omega_1)\,d\log T(u+\omega_1)\bigr],
\end{aligned}\]
and the first of these two integrals is, by \Go{\Here-e-3-17-6}{(6)},
\[\begin{aligned}
&-\omega_2\int_0^{\omega_1} d\log T(u) + 2\pi i\,a_2\int_0^{\omega_1} (u+\omega_2)\,du\\
&= -\omega_2\bigl[\log T(\omega_1) - \log T(0)\bigr] + \pi i\,a_2\omega_1(\omega_1+2\omega_2)\\
&= \pi i\,\omega_2(a_1\omega_1+b_1) + \pi i\,a_2(\omega_1^2+2\omega_1\omega_2) + 2\pi i\,N_2\omega_2,
\end{aligned}\]
where $N_2$ is an integer not further specified (because the logarithm is multivalued). Likewise, for the second integral we get
\[-\pi i\,\omega_1(a_2\omega_2+b_2) - \pi i\,a_1(\omega_2^2+2\omega_1\omega_2) + 2\pi i\,N_1\omega_1,\]
and hence, written as a congruence,
\Weq{e-3-17-11}{11}{\sum\alpha \equiv \frac{1}{2}(b_1\omega_2 - b_2\omega_1) + \frac{m}{2}(\omega_1+\omega_2).}

\NFolio{3}{64}This sum, or rather the set of all numbers congruent to it modulo $(\omega_1, \omega_2)$, is called the \emph{character} of the $T$-function.

The character of the function $T$ does not change if we replace $T$ by one of the functions $LT$ (by 8). Thus by 5 we can also represent the character in the form
\Weq{e-3-17-12}{12}{\sum\alpha \equiv \frac{1}{2}(g_1\omega_2 - g_2\omega_1) + \frac{m}{2}(\omega_1+\omega_2),}
where $g_1$, $g_2$ are \emph{real}. These real numbers are determined by the character up to multiples of 2 and can take any value between 0 and 2. The symbol $(g_1, g_2)$ is called the \emph{characteristic} of the $T$-function. The characteristic determines the character of the $T$-function by \Go{\Here-e-3-17-12}{(12)}.

If $\gamma$ is the character of a function $T(u)$ of order $m$ and $\nu$ is an arbitrary constant, then $T(u+\nu)$ has the character
\[\gamma' \equiv \gamma - \nu m.\]

\emph{Accordingly, if $m > 0$, the different characters can be reduced to one another.}

\noindent With the help of equation \Go{\Here-e-3-17-10}{(10)} we can combine the two equations \Go{\Here-e-3-17-6}{(6)} into a single general equation:

If in the first equation \Go{\Here-e-3-17-6}{(6)} we repeatedly replace $u$ by $u + \omega_1$, we get the system
\[\begin{aligned}
T(u+\omega_1) &= e^{-\pi i[a_1(2u+\omega_1)+b_1]}T(u),\\
T(u+2\omega_1) &= e^{-\pi i[a_1(2u+3\omega_1)+b_1]}T(u+\omega_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
T(u+n_1\omega_1) &= e^{-\pi i[a_1(2u+(2n_1-1)\omega_1)+b_1]}T[u+(n_1-1)\omega_1],
\end{aligned}\]
and multiplying all these formulas gives
\Weq{e-3-17-13}{13}{T(u+n_1\omega_1) = e^{-\pi i[a_1(2n_1u+n_1^2\omega_1)+n_1b_1]}T(u).}

This formula was first derived for a positive integer $n_1$. But if we replace $u$ by $u - n_1\omega_1$, it follows that the formula also holds for negative $n_1$.

In the same way we get
\Weq{}{14}{T(u+n_2\omega_2) = e^{-\pi i[a_2(2n_2u+n_2^2\omega_2)+n_2b_2]}T(u),}
and if in this formula we replace $u$ by $u + n_1\omega_1$ and apply \Go{\Here-e-3-17-13}{(13)} again, we get
\Weq{}{15}{\begin{aligned}
&T(u+n_1\omega_1+n_2\omega_2)\\
&= e^{-\pi i[2(a_1n_1+a_2n_2)u+2a_2n_1n_2\omega_1+a_1n_1^2\omega_1+a_2n_2^2\omega_2+n_1b_1+n_2b_2]}T(u).
\end{aligned}}

\NFolio{3}{65}But by \Go{\Here-e-3-17-10}{(10)} we have
\[2a_2n_1n_2\omega_1 = a_1n_1n_2\omega_2 + a_2n_1n_2\omega_1 + mn_1n_2,
\Sic{3x485}\]
and so the last formula becomes
\Weq{e-3-17-16}{16}{\begin{aligned}
&T(u+n_1\omega_1+n_2\omega_2)\\
&= e^{-\pi i[(n_1a_1+n_2a_2)(2u+n_1\omega_1+n_2\omega_2)+(b_1n_1+b_2n_2+mn_1n_2)]}T(u).
\end{aligned}\Sic{3x484}}

Here $n_1$ and $n_2$ are arbitrary positive or negative integers.

If we multiply two $T$-functions of orders $m$ and $m'$ and characters $\gamma$, $\gamma'$, we get a new $T$-function of order $m+m'$ and character $\gamma+\gamma'$. If $(g_1, g_2)$ and $(g_1', g_2')$ are the characteristics of the two factors, then $(g_1+g_1', g_2+g_2')$ is the characteristic of the product.

\WSec{3}{18}{Relations between related $T$-functions.}{Relations between related T-functions.}
We shall call two $T$-functions with the same periods, the same order, and the same character \emph{related}. If $T'(u)$ is a $T$-function related to $T(u)$, and $a_1'$, $a_2'$, $b_1'$, $b_2'$ have the same meaning for $T'$ as $a_1$, $a_2$, $b_1$, $b_2$ have for $T$, then by the assumed relation [\Go{\Here-e-3-17-10}{\S~17, (10)}, \Go{\Here-e-3-17-11}{(11)}] we have
\Weq{}{1}{a_1'\omega_2 - a_2'\omega_1 = a_1\omega_2 - a_2\omega_1,}
\Weq{}{2}{\Tight b_1'\omega_2 - b_2'\omega_1 = b_1\omega_2 - b_2\omega_1 + 2n_1\omega_2 - 2n_2\omega_1,}
where $n_1$, $n_2$ are integers.

Thus by \Go{\Here-e-3-17-9}{\S~17, (9)} we can choose $\lambda$ and $\mu$ so that the periodicity factors of the function
\[e^{-\pi i(\lambda u^2+\mu u)}T(u)\]
become the same as those of the function $T'(u)$, and so we have the theorem:

1. \emph{Related $T$-functions can be given the same periodicity factors by introducing a $T$-function of order zero:}
\[L = Ce^{-\pi i(\lambda u^2+\mu u)},\]
\emph{as a factor.}

It also follows immediately from the equality of the characters:

2. \emph{If related $T$-functions of order $m$ share $m-1$ zeros in the period parallelogram, they share the $m$th as well}; and from this:

\NFolio{3}{66}3. \emph{Among at most $m+1$ related $T$-functions of order $m$, $T, T_1, \ldots, T_m$, there is an identity of the form}
\[LT + L_1T_1 + \cdots + L_mT_m = 0.\]
For if this relation does not already hold for $L=0$, then of the constants available in $L_1, L_2, \ldots, L_m$ we can first choose $\lambda_1,\Br  \lambda_2 \ldots,\Br  \lambda_m,\Br  \mu_1,\Br  \mu_2 \ldots,\Br  \mu_m$ so that all the products $L_1T_1, L_2T_2, \ldots, L_mT_m$ have the same periodicity factors, and then choose $C_1, C_2, \ldots, C_m$ so that $m-1$, and hence all, of the zeros of the function $L_1T_1+L_2T_2+\cdots+L_mT_m$ coincide with the zeros of the function $T$. It follows that the ratio of $L_1T_1+L_2T_2+\cdots+L_mT_m$ to $T$ equals a $T^0$-function $-L$, which is what we had to prove.

4. \emph{The quotients of related $T$-functions can be turned into doubly periodic functions by introducing a factor $L$.}

5. \emph{If we assume the existence of a $T$-function of the first order $t(u)$, we can derive from it every $T$-function of order $m$.}

For let $\gamma$ be the character of $t(u)$ and let $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$ be arbitrarily specified values. Then the function
\[t(u-\alpha_i+\gamma) = t_i(u), \qquad i = 1, 2 \ldots m\]
vanishes at the point $\alpha_i$ and at all points congruent to $\alpha_i$, but at no other point.

Thus the product
\[T(u) = t_1(u)t_2(u) \ldots t_m(u)\]
is a $T$-function of order $m$ with the \emph{arbitrarily specified} zeros $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$.

6. \emph{From this we can readily prove that every doubly periodic function with only finitely many points of discontinuity in a period parallelogram can be represented as the quotient of two $T$-functions.}

For let $\varphi(u)$ be a doubly periodic function with periods $\omega_1, \omega_2$ and points of discontinuity $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$, some of which may coincide to form points of discontinuity of higher order.

\NFolio{3}{67}If by 5 we determine a function $T(u)$ with zeros $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_m$, then
\[T(u)\varphi(u) = T_1(u)\]
is a $T$-function of order $m$, and
\[\varphi(u) = \frac{T_1(u)}{T(u)} \qquad \text{q.\,e.\,d.}\]

The functions $T(u)$, $T_1(u)$ are \emph{related}, since they have the same periodicity factors and thus also the same characteristic.

The zeros of $T_1(u)$ are also the zeros of $\varphi(u)$, and so the sum of these \emph{values of the argument at the zeros} is congruent to the \emph{sum of the values of the argument at the points of discontinuity}.

\WSec{3}{19}{$T$-functions of the first order.}{T-functions of the first order.}
We now turn to determining more precisely the $T$-functions of the first order, which we denote by $t(u)$ and from which, as we have seen, the other $T$-functions can be derived.

It follows from 3 of the preceding section that two $t$-functions of the same characteristic differ only by a factor of the form
\[Ce^{-\pi i(\lambda u^2+\mu u)},\]
and we now want to specify this factor more closely by extending the definition.

We shall do this, as we can by \Go{\Here-e-3-17-9}{\S~17, (9)} without loss of generality, by arranging that in the periodicity factors
\[a_1 = 0, \quad b_1 = g_1, \quad b_2 = g_2\]
when $(g_1, g_2)$ is the characteristic. Because of the relation
\[a_2\omega_1 - a_1\omega_2 = 1\]
we then have
\[a_2 = \frac{1}{\omega_1},\]
and the conditions for this $t$-function now read (\Go{\Here-s-3-17}{\S~17}, 1):
\Weq{e-3-19-1}{1}{\begin{aligned}
t(u+\omega_1) &= e^{-\pi i g_1}t(u),\\
t(u+\omega_2) &= e^{-\pi i \frac{2u+\omega_2}{\omega_1}}e^{-\pi i g_2}t(u).
\end{aligned}}
These determine the function $t(u)$ up to a factor independent of $u$. To specify this factor more
\NFolio{3}{68}closely, we also consider how the function $t$ depends on $\omega_1, \omega_2$ and denote it, taking $g_1, g_2$ to be given numbers independent of $\omega_1, \omega_2$, by $t(u, \omega_1, \omega_2)$. We then see that if $h$ is an arbitrary factor,
\[t(h\,u,\ h\,\omega_1,\ h\,\omega_2)\]
likewise satisfies conditions \Go{\Here-e-3-19-1}{(1)}, so that
\Weq{}{2}{\frac{t(hu,\ h\omega_1,\ h\omega_2)}{t(u,\ \omega_1,\ \omega_2)} = f(\omega_1,\ \omega_2)}
is independent of $u$.

But the function $f(\omega_1, \omega_2)$ can always be put in the form
\[f(\omega_1,\ \omega_2) = \frac{\varphi(h\omega_1,\ h\omega_2)}{\varphi(\omega_1,\ \omega_2)};\]
all we have to do, if $t(u)$ does not vanish for $u = 0$, is to set
\[\varphi(\omega_1,\ \omega_2) = t(0,\ \omega_1,\ \omega_2),\]
and if $t(0) = 0$, to set, for example,
\[\varphi(\omega_1,\ \omega_2) = \omega_1\, t'(0,\ \omega_1,\ \omega_2),\]
with $t'$ denoting the derivative of $t$ with respect to $u$. Thus if we now denote
\Weq{}{3}{\frac{t(u,\ \omega_1,\ \omega_2)}{\varphi(\omega_1,\ \omega_2)}}
again by $t(u, \omega_1, \omega_2)$, we can add to conditions \Go{\Here-e-3-19-1}{(1)} the requirement that for an arbitrary $h$ we have
\Weq{e-3-19-4}{4}{t(u,\ \omega_1,\ \omega_2) = t(hu,\ h\omega_1,\ h\omega_2).}

The function $t$ now depends on only two variables, namely the ratios $u : \omega_1 : \omega_2$. In \Go{\Here-e-3-19-4}{(4)} we put
\[h = \frac{1}{\omega_1},\quad \frac{u}{\omega_1} = v,\quad \frac{\omega_2}{\omega_1} = \omega\]
and get
\Weq{}{5}{t(u,\ \omega_1,\ \omega_2) = t\left(\frac{u}{\omega_1},\ 1,\ \frac{\omega_2}{\omega_1}\right) = \vartheta(v, \omega),}
where $\vartheta$ is a new function symbol.

This defines a new function $\vartheta(v)$ of just two variables $v, \omega$, of which the first varies without restriction, while $\omega$, by the assumption made in \Go{\Here-s-3-16}{\S~16}, has a \emph{positive imaginary} part. We call $v$ the argument and $\omega$ the \emph{modulus} of the $\vartheta$-function.

\NextFolio{3}{69}\WSec{3}{20}{The $\vartheta$-function.}{The ϑ-function.}
The function $\vartheta(v)$ is an \emph{integral} function of $v$ that satisfies the conditions
\Weq{e-3-20-1}{1}{\begin{aligned}
\vartheta(v + 1) &= e^{-\pi i g_1}\vartheta(v),\\
\vartheta(v + \omega) &= e^{-\pi i(2v+\omega)} e^{-\pi i g_2}\vartheta(v),
\end{aligned}}
\emph{and is determined by them up to a factor independent of $v$.} It is thus a special case of the $t$-functions, while conversely the general $t$-function can be expressed in terms of the $\vartheta$-function as follows:
\[t(u) = C\, e^{-\pi i(\lambda u^2 + \mu u)}\, \vartheta\!\left(\frac{u}{\omega_1},\ \frac{\omega_2}{\omega_1}\right),\]
where $C, \lambda, \mu$ are arbitrary quantities, either constant or dependent on $\omega_1, \omega_2$.

The function $\vartheta$ still depends on the numbers $g_1, g_2$ in the characteristic, and when we need notation for this dependence, we shall write for $\vartheta(v, \omega)$:
\[\vartheta_{g_1,\, g_2}(v, \omega).\]
Here $g_1, g_2$ can be arbitrary numbers. From what precedes, it is enough to take them real and between 0 and 2.

Corresponding to the $T$-functions of higher order, we shall also introduce $\Theta$-functions of order $m$, by which we mean an integral function of $v$ that satisfies the conditions
\Weq{}{2}{\begin{aligned}
\Theta(v + 1) &= e^{-\pi i g_1}\Theta(v)\\
\Theta(v + \omega) &= e^{-m\pi i(2v+\omega)} e^{-\pi i g_2}\Theta(v).
\end{aligned}}

Here too the characteristic $g_1, g_2$ can be included in the notation:
\[\Theta_{g_1,\, g_2}(v, \omega).\]

These functions are special cases of the $T$-functions, and we can form general $T$-functions as follows:
\Weq{e-3-20-3}{3}{C\, e^{-\pi i(\lambda u^2 + \mu u)}\, \Theta\!\left(\frac{u}{\omega_1},\ \frac{\omega_2}{\omega_1}\right).}

From \Go{\Here-s-3-18}{\S~18}, 3, we thus get the \emph{fundamental theorem} for $\Theta$-functions, which we state as follows:

\NFolio{3}{70}If we call $\Theta$-functions with the same periods, the same order, and the same characteristic \emph{related}, and further call a system of functions \emph{linearly dependent} or \emph{independent} according as there is or is not a homogeneous linear relation among them with constant coefficients (not all zero), then we have the theorem:

\emph{$m + 1$ related $\Theta$-functions of order $m$ are always linearly dependent;}

\noindent\emph{or:}

\emph{From $m$ linearly independent related $\Theta$-functions of order $m$, every other related $\Theta$-function can be formed by linear combination (with constant coefficients).}

This theorem is of the most fundamental importance for what follows. By \Go{\Here-s-3-18}{\S~18}, 3, it implies that every $T$-function of order $m$ can be formed from $m$ linearly independent $\Theta$-functions using formula \Go{\Here-e-3-20-3}{(3)}.

By \Go{\Here-e-3-17-11}{\S~17, (11)}, the sum of the $m$ values of the argument at which the function $\Theta_{g_1,\, g_2}(v)$ vanishes in the period parallelogram is congruent modulo $(1, \omega)$ to
\[m\,\frac{1+\omega}{2} + \frac{g_1\omega - g_2}{2}.\]

The definition of the function $\vartheta$ given so far leaves a factor undetermined that may be a function of $\omega$. By adding to the definition, however, we can specify this factor more closely.

If we differentiate the defining equations \Go{\Here-e-3-20-1}{(1)} twice with respect to $v$ and once with respect to $\omega$, taking $g_1, g_2$ as constant, a simple calculation shows that the function
\[\frac{\partial^2 \vartheta(v,\omega)}{\partial v^2} - 4\pi i\,\frac{\partial \vartheta(v,\omega)}{\partial \omega}\]
itself satisfies conditions \Go{\Here-e-3-20-1}{(1)} and thus has the form
\[\varphi(\omega)\,\vartheta(v,\omega),\]
where $\varphi(\omega)$ is constant with respect to $v$ and is therefore a function of $\omega$ alone. If we now set
\[e^{\frac{1}{4\pi i}\int\varphi(\omega)\,d\omega}\ \vartheta(v,\omega)
\Sic{3x486}\]
\NFolio{3}{71}equal to a new $\vartheta$, we get for it the partial differential equation
\Weq{e-3-20-4}{4}{\frac{\partial^2 \vartheta(v,\omega)}{\partial v^2} - 4\pi i\,\frac{\partial \vartheta(v,\omega)}{\partial \omega} = 0,}
\emph{and \Go{\Here-e-3-20-1}{(1)} and \Go{\Here-e-3-20-4}{(4)} now define the function $\vartheta$ up to a factor independent of $v$ and $\omega$, and hence depending only on $g_1, g_2$}.

\WSec{3}{21}{The theta functions of different characteristics. Principal characteristics.}{The theta functions of different characteristics. Principal characteristics.}
Before determining the remaining factor in the $\vartheta$-functions, which is independent of $v$ and $\omega$, we shall now reduce the different characteristics to one another, which by \Go{\Here-s-3-17}{\S~17} is always possible. If we denote by $\vartheta(v)$ the $\vartheta$-function belonging to the characteristic $(0, 0)$, then
\[\Phi(v,\omega) = e^{-\pi i g_1 v}\, \vartheta\!\left(v - \frac{g_1\omega - g_2}{2}\right)\]
is a function that satisfies conditions \Go{\Here-e-3-20-1}{(1) of \S~20}. But now, in view of the differential equation \Go{\Here-e-3-20-4}{(4)}, we have
\[\frac{\partial^2 \Phi}{\partial v^2} - 4\pi i\,\frac{\partial \Phi}{\partial \omega} = -\pi^2 g_1^2\,\Phi,\]
and so if we put
\Weq{e-3-21-1}{1}{\vartheta_{g_1,\, g_2}(v) = e^{\frac{\pi i \omega g_1^2}{4} - \pi i g_1 v + \frac{g_1 g_2 \pi i}{2}}\ \vartheta\!\left(v - \frac{g_1\omega - g_2}{2}\right),}
\emph{all these functions satisfy the differential equation \Go{\Here-e-3-20-4}{(4) of \S~20}}. The functions $\vartheta_{g_1,\, g_2}$ are thus determined up to a numerical factor common to them all.

We can derive a more general formula from \Go{\Here-e-3-21-1}{(1)} by replacing $v$ by $v - \dfrac{g_1'\omega - g_2'}{2}$. This gives
\Weq{e-3-21-2}{2}{\vartheta_{g_1,\, g_2}\!\left(v - \frac{g_1'\omega - g_2'}{2}\right)
= e^{-\frac{\pi i \omega}{4}g_1'^2 + \pi i g_1' v - \pi i g_1 g_2' - \frac{\pi i}{2}g_1'(g_2+g_2')}\ \vartheta_{g_1+g_1',\, g_2+g_2'}(v).}

\NFolio{3}{72}From \Go{\Here-e-3-21-2}{(2)}, using \Go{\Here-e-3-20-1}{(1) of \S~20}, we also get, on setting $g_1' = 2$, $g_2' = 0$, or $g_1' = 0$, $g_2' = 2$,
\Weq{e-3-21-3}{3}{\begin{aligned}
\vartheta_{g_1+2,\,g_2}(v) &= e^{2\pi i g_2}\,\vartheta_{g_1,g_2}(v),\\
\vartheta_{g_1,\,g_2+2}(v) &= e^{\pi i g_1}\,\vartheta_{g_1,g_2}(v);
\end{aligned}}
thus \Go{\Here-e-3-21-2}{(2)} also expresses the periodicity of the functions $\vartheta_{g_1,g_2}(v)$ completely. For example, if $\mu$ and $\nu$ are integers, we get
\Weq{}{4}{\vartheta_{00}\!\left(v - \frac{(2\nu-1)\,\omega + 2\mu - 1}{2}\right)
= (-1)^{\nu}\,i\, e^{\frac{-\pi i \omega}{4}(2\nu-1)^2}\, e^{\pi i (2\nu-1) v}\, \vartheta_{11}(v),
\Sic{3x487}}
\Weq{}{5}{\Tight \vartheta_{11}(v - \nu\omega - \mu) = (-1)^{\mu+\nu}\, e^{-\pi i \omega \nu^2}\, e^{2\pi i \nu v}\, \vartheta_{11}(v).}

Formula \Go{\Here-e-3-21-2}{(2)} holds for completely arbitrary values of $g_1, g_2$, even complex ones.

If in the defining formulas for the $\vartheta$-functions [\Go{\Here-e-3-20-1}{\S~20, (1)}] we replace $v$ by $-v-1$ and by $-v-\omega$, and also $g_1, g_2$ by $-g_1, -g_2$, we see that $\vartheta_{-g_1,-g_2}(-v)$ satisfies the same conditions as $\vartheta_{g_1,g_2}(v)$, so that
\[\vartheta_{g_1,g_2}(v),\quad \vartheta_{-g_1,-g_2}(-v)\]
are identical up to a constant factor. In particular, as we see from $v = 0$,
\[\vartheta_{0,0}(v) = \vartheta_{0,0}(-v),\]
and then formula \Go{\Here-e-3-21-1}{(1)}, on replacing $v, g_1, g_2$ by $-v, -g_1, -g_2$, gives
\Weq{e-3-21-6}{6}{\vartheta_{g_1,g_2}(v) = \vartheta_{-g_1,-g_2}(-v).}

If the elements $g_1, g_2$ are integers, $(g_1, g_2)$ is called a \emph{principal characteristic}. There are four essentially different ones, namely
\[(0,0),\quad (0,1),\quad (1,0),\quad (1,1),\]
and accordingly four essentially different principal $\vartheta$-functions:
\Weq{e-3-21-7}{7}{\vartheta_{00}(v),\quad \vartheta_{01}(v),\quad \vartheta_{10}(v),\quad \vartheta_{11}(v),}
the first of which is also denoted by $\vartheta(v)$.

\emph{From now on, characteristics and $\vartheta$-functions will mean only principal characteristics and principal functions.}

\NFolio{3}{73}Formula \Go{\Here-e-3-21-2}{(2)}, applied to this system of functions, gives the following frequently used table:
\Weq{e-3-21-8}{8}{\begin{aligned}
\vartheta_{00}(v) &= \vartheta_{01}\!\left(v+\tfrac{1}{2}\right) = \varepsilon\,\vartheta_{10}\!\left(v+\tfrac{\omega}{2}\right) = \varepsilon\,\vartheta_{11}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{01}(v) &= \vartheta_{00}\!\left(v+\tfrac{1}{2}\right) = -i\varepsilon\,\vartheta_{11}\!\left(v+\tfrac{\omega}{2}\right) = i\varepsilon\,\vartheta_{10}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{10}(v) &= \vartheta_{11}\!\left(v+\tfrac{1}{2}\right) = \varepsilon\,\vartheta_{00}\!\left(v+\tfrac{\omega}{2}\right) = \varepsilon\,\vartheta_{01}\!\left(v+\tfrac{1+\omega}{2}\right),\\
\vartheta_{11}(v) &= -\vartheta_{10}\!\left(v+\tfrac{1}{2}\right) = -i\varepsilon\,\vartheta_{01}\!\left(v+\tfrac{\omega}{2}\right) = -i\varepsilon\,\vartheta_{00}\!\left(v+\tfrac{1+\omega}{2}\right),
\end{aligned}
\Sic{3x488}}
where for brevity we have put
\[\varepsilon = e^{\frac{\pi i \omega}{4} + \pi i v}.\]

By \Go{\Here-e-3-21-3}{(3)}, \Go{\Here-e-3-21-6}{(6)} we have\Sic{3x489}
\Weq{}{9}{\begin{aligned}
\vartheta_{00}(-v) &= \vartheta_{00}(v), & \vartheta_{01}(-v) &= \vartheta_{01}(v),\\
\vartheta_{10}(-v) &= \vartheta_{10}(v), & \vartheta_{11}(-v) &= -\vartheta_{11}(v),
\end{aligned}}
that is, \emph{$\vartheta_{00}(v)$, $\vartheta_{01}(v)$, $\vartheta_{10}(v)$ are even functions, and $\vartheta_{11}(v)$ is an odd function.}

By \Go{\Here-e-3-17-12}{\S~17 (12)} the four functions \Go{\Here-e-3-21-7}{(7)} vanish, in order, at the following values of the argument:
\[\frac{1+\omega}{2},\quad \frac{\omega}{2},\quad \frac{1}{2},\quad 0,\]
that is, at certain half-periods. The values that all the functions \Go{\Here-e-3-21-7}{(7)} take at these arguments are important, and with the help of table \Go{\Here-e-3-21-8}{(8)} we can reduce them to the three
\[\vartheta_{00}(0) = \vartheta_{00},\quad \vartheta_{01}(0) = \vartheta_{01},\quad \vartheta_{10}(0) = \vartheta_{10}.\]
From \Go{\Here-e-3-21-8}{(8)} we thus get the following system of formulas:
\Weq{e-3-21-10}{10}{\begin{aligned}
\vartheta_{00} &= \vartheta_{01}\!\left(\tfrac{1}{2}\right) = \varepsilon_0\,\vartheta_{10}\!\left(\tfrac{\omega}{2}\right) = \varepsilon_0\,\vartheta_{11}\!\left(\tfrac{1+\omega}{2}\right),\\
\vartheta_{01} &= \vartheta_{00}\!\left(\tfrac{1}{2}\right) = -i\varepsilon_0\,\vartheta_{11}\!\left(\tfrac{\omega}{2}\right) = i\varepsilon_0\,\vartheta_{10}\!\left(\tfrac{1+\omega}{2}\right),\\
\vartheta_{10} &= \vartheta_{11}\!\left(\tfrac{1}{2}\right) = \varepsilon_0\,\vartheta_{00}\!\left(\tfrac{\omega}{2}\right) = \varepsilon_0\,\vartheta_{01}\!\left(\tfrac{1+\omega}{2}\right),
\end{aligned}}
\NFolio{3}{74}where
\[\varepsilon_0 = e^{\frac{\pi i \omega}{4}}\]
and
\Weq{e-3-21-11}{11}{\vartheta_{11}(0) = 0,\quad \vartheta_{10}\!\left(\tfrac{1}{2}\right) = 0,\quad \vartheta_{01}\!\left(\tfrac{\omega}{2}\right) = 0,\quad \vartheta_{00}\!\left(\tfrac{1+\omega}{2}\right) = 0.}

The squares of the functions \Go{\Here-e-3-21-7}{(7)},
\Weq{e-3-21-12}{12}{\vartheta_{00}^2(v),\quad \vartheta_{01}^2(v),\quad \vartheta_{10}^2(v),\quad \vartheta_{11}^2(v),}
are $\Theta_{00}$-functions of the second order, and consequently there are two linear relations among them. If we take these relations in the form
\[\begin{aligned}
\vartheta_{10}^2(v) &= A\,\vartheta_{01}^2(v) + B\,\vartheta_{11}^2(v),\\
\vartheta_{00}^2(v) &= A'\vartheta_{01}^2(v) + B'\vartheta_{11}^2(v),
\end{aligned}\]
we can readily determine the coefficients from formulas \Go{\Here-e-3-21-10}{(10)}, \Go{\Here-e-3-21-11}{(11)} by setting $v = 0$ and $v = \dfrac{\omega}{2}$. This gives
\Weq{e-3-21-13}{13}{\begin{aligned}
\vartheta_{01}^2\,\vartheta_{10}^2(v) &= \vartheta_{10}^2\,\vartheta_{01}^2(v) - \vartheta_{00}^2\,\vartheta_{11}^2(v),\\
\vartheta_{01}^2\,\vartheta_{00}^2(v) &= \vartheta_{00}^2\,\vartheta_{01}^2(v) - \vartheta_{10}^2\,\vartheta_{11}^2(v),
\end{aligned}}
and from these, on setting $v = \tfrac{1}{2}$, we also get
\Weq{e-3-21-14}{14}{\vartheta_{00}^4 = \vartheta_{01}^4 + \vartheta_{10}^4.}

Any two of the squares \Go{\Here-e-3-21-12}{(12)} suffice to represent all $\Theta_{00}$-functions of the second order linearly. But the other $\Theta$-functions of the second order can also be formed from the functions $\vartheta_{g_1,g_2}$, since for each characteristic we get two linearly independent products, one an even function and the other an odd function, namely
\Weq{e-3-21-15}{15}{\begin{aligned}
\vartheta_{00}(v)\,\vartheta_{01}(v), &\quad \vartheta_{10}(v)\,\vartheta_{11}(v) & &\text{Characteristic } (0,1)\\
\vartheta_{00}(v)\,\vartheta_{10}(v), &\quad \vartheta_{01}(v)\,\vartheta_{11}(v) & &\text{\dito}\quad (1,0)\\
\vartheta_{10}(v)\,\vartheta_{01}(v), &\quad \vartheta_{00}(v)\,\vartheta_{11}(v) & &\text{\dito}\quad (1,1).
\end{aligned}}

By the same principle we can now form all $\Theta$-functions of arbitrary order and arbitrary principal characteristic from the functions $\vartheta$. To show this, let $\Theta_0, \Theta_1$ be any two of the $\vartheta$-squares \Go{\Here-e-3-21-12}{(12)}, and let $F^{(n)}(\Theta_0,\Theta_1)$ be an integral rational homogeneous function of order $n$ in the two arguments $\Theta_0, \Theta_1$. We then get the following expressions for the $\Theta$-functions of order $m$, $\Theta^{(m)}(v)$:
\NFolio{3}{75}$m$ even \qquad even functions
\[\begin{aligned}
\Theta_{00}^{(m)}(v) &= F^{\left(\frac{m}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{10}(v)\,\vartheta_{01}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)
\end{aligned}\]
\Weq{e-3-21-16}{16}{\Tight \begin{aligned}
&\text{odd functions}\\
\Theta_{00}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,\vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-4}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m}{2}-1\right)}(\Theta_0,\Theta_1).
\end{aligned}}

$m$ odd \qquad even functions
\[\begin{aligned}
\Theta_{00}^{(m)}(v) &= \vartheta_{00}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{01}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{10}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,\vartheta_{10}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)
\end{aligned}\]
\Weq{e-3-21-17}{17}{\Tight \begin{aligned}
&\text{odd functions}\\
\Theta_{00}^{(m)}(v) &= \vartheta_{01}(v)\,\vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{01}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{10}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{10}^{(m)}(v) &= \vartheta_{00}(v)\,\vartheta_{01}(v)\,\vartheta_{11}(v)\,F^{\left(\frac{m-3}{2}\right)}(\Theta_0,\Theta_1)\\
\Theta_{11}^{(m)}(v) &= \vartheta_{11}(v)\,F^{\left(\frac{m-1}{2}\right)}(\Theta_0,\Theta_1).
\end{aligned}}

That \emph{all} $\Theta$-functions can be represented in this form follows from \Go{\Here-s-3-20}{\S~20} and the following three considerations.

1. There can be no linear dependence between even and odd functions unless a linear dependence already \emph{exists} among the even functions alone or among the odd functions alone.

\NFolio{3}{76}2. Since no two of the $\vartheta$-squares \Go{\Here-e-3-21-12}{(12)} are in a constant ratio, there can be no equation of the form $F^{(n)}(\Theta_0,\Theta_1) = 0$.

3. The total number of constants that occur, by \Go{\Here-e-3-21-16}{(16)}, \Go{\Here-e-3-21-17}{(17)}, in the even and odd functions belonging to one and the same characteristic is exactly equal to the order $m$.

\WSec{3}{22}{The addition theorem.}{The addition theorem.}
If $u$, $v$ are two variables, then the products
\[\vartheta_{g_1,g_2}(u+v)\,\vartheta_{g'_1,g'_2}(u-v)\]
are $\Theta$-functions of the second order with characteristic
\[(g_1+g'_1,\,g_2+g'_2)\]
in each of the two variables $u$, $v$. As functions of $v$ they can therefore be expressed linearly in terms of functions \Go{\Here-e-3-21-12}{(12)} and \Go{\Here-e-3-21-15}{(15) of \S~21}, so that the variable $u$ occurs in the coefficients. If the characteristic is $(0,0)$, this representation is possible in several ways, since we can choose any two of the functions \Go{\Here-e-3-21-12}{(12)}; in the other cases it is possible in only one way. We thus get 16 formulas, but 6 of them can be derived from the others simply by interchanging $v$ and $-v$, so that only 10 essentially different ones remain. These formulas are very easy to derive: we first write them with undetermined coefficients and then determine the coefficients by setting $v$ equal to particular values at each of which one of the functions $\vartheta(v)$ vanishes. For example,
\[\vartheta_{00}(u+v)\,\vartheta_{00}(u-v) = A\,\vartheta_{00}^2(v) + B\,\vartheta_{11}^2(v),\]
and if we set $v=0$ and $v=\dfrac{1+\omega}{2}$, the formulas of \Go{\Here-s-3-21}{\S~21} give
\[A\,\vartheta_{00}^2 = \vartheta_{00}^2(u), \quad B\,\vartheta_{00}^2 = \vartheta_{11}^2(u),\]
so that
\Weq{e-3-22-1}{1}{\vartheta_{00}^2\,\vartheta_{00}(u+v)\,\vartheta_{00}(u-v) = \vartheta_{00}^2(u)\,\vartheta_{00}^2(v) + \vartheta_{11}^2(u)\,\vartheta_{11}^2(v).}
If in this formula we replace $u$ by
\[u+\frac{1}{2}, \quad u+\frac{\omega}{2}, \quad u+\frac{1+\omega}{2},\]
we get three more relations, which we could also have derived directly by the same method as \Go{\Here-e-3-22-1}{(1)}:
\Weq{e-3-22-2}{2}{\Folio{3}{77}\vartheta_{01}^2\,\vartheta_{01}(u+v)\,\vartheta_{01}(u-v) = \vartheta_{01}^2(u)\,\vartheta_{01}^2(v) - \vartheta_{11}^2(u)\,\vartheta_{11}^2(v);}
\Weq{e-3-22-3}{3}{\Tight \vartheta_{10}^2\,\vartheta_{10}(u+v)\,\vartheta_{10}(u-v) = \vartheta_{10}^2(u)\,\vartheta_{10}^2(v) - \vartheta_{11}^2(u)\,\vartheta_{11}^2(v);}
\Weq{e-3-22-4}{4}{\Tight \vartheta_{01}^2\,\vartheta_{11}(u+v)\,\vartheta_{11}(u-v) = \vartheta_{11}^2(u)\,\vartheta_{01}^2(v) - \vartheta_{01}^2(u)\,\vartheta_{11}^2(v).}

As already mentioned, these four equations can be put in various other forms by applying formulas \Go{\Here-e-3-21-13}{(13) of the preceding section}. The following six formulas have only \emph{one} form. To begin again with an arbitrary example, we have
\[\vartheta_{00}(u+v)\,\vartheta_{11}(u-v) = A\,\vartheta_{01}(v)\,\vartheta_{10}(v) + B\,\vartheta_{00}(v)\,\vartheta_{11}(v),\]
and if we set $v=0$,
\[A\,\vartheta_{01}\vartheta_{10} = \vartheta_{00}(u)\,\vartheta_{11}(u).\]
From this we get $B$ by interchanging $u$ and $v$. This is how the following three formulas are derived:
\Weq{e-3-22-5}{5}{\begin{aligned}\vartheta_{01}\vartheta_{10}\,\vartheta_{00}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) - \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v);\end{aligned}}
\Weq{e-3-22-6}{6}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{01}\,\vartheta_{10}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{10}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{01}(v) - \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{10}(v)\vartheta_{11}(v);\end{aligned}}
\Weq{e-3-22-7}{7}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{10}\,\vartheta_{01}(u+v)\,\vartheta_{11}(u-v)\\ {}= \vartheta_{01}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{10}(v) - \vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{01}(v)\vartheta_{11}(v).\end{aligned}}
They can be verified directly by setting first $u$, then $v=0$. The other three follow from these on increasing $u$ by
\[\frac{1}{2}, \quad \frac{\omega}{2}, \quad \frac{1+\omega}{2}:
\Sic{3x490}\]
\Weq{e-3-22-8}{8}{\Tight \begin{aligned}\vartheta_{01}\vartheta_{10}\,\vartheta_{01}(u+v)\,\vartheta_{10}(u-v)\\ {}= \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{01}(v)\vartheta_{10}(v) + \vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{00}(v)\vartheta_{11}(v);\end{aligned}}
\Weq{e-3-22-9}{9}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{01}\,\vartheta_{00}(u+v)\,\vartheta_{01}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{00}(v)\vartheta_{01}(v) - \vartheta_{10}(u)\vartheta_{11}(u)\vartheta_{10}(v)\vartheta_{11}(v);\end{aligned}}
\Weq{e-3-22-10}{10}{\Tight \begin{aligned}\vartheta_{00}\vartheta_{10}\,\vartheta_{00}(u+v)\,\vartheta_{10}(u-v)\\ {}= \vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{10}(v) + \vartheta_{01}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{11}(v).\end{aligned}}

These formulas, which together are called the addition theorem, can be generalized in various ways, of which the following may serve as an example.

If $u$, $v$ are two variables, then the four products
\[\begin{array}{ll}
\vartheta_{00}(u)\,\vartheta_{00}(u+v), & \vartheta_{01}(u)\,\vartheta_{01}(u+v), \\
\vartheta_{10}(u)\,\vartheta_{10}(u+v), & \vartheta_{11}(u)\,\vartheta_{11}(u+v),
\end{array}\]
\NFolio{3}{78}viewed as functions of $u$, are related $T$-functions of the second order with the same periodicity factors, so any three of them are linearly dependent. Thus
\[A\,\vartheta_{00}(u)\,\vartheta_{00}(u+v) + B\,\vartheta_{10}(u)\,\vartheta_{10}(u+v) + C\,\vartheta_{11}(u)\,\vartheta_{11}(u+v) = 0,\]
which for $u=0$, $u=\dfrac{1}{2}$ gives
\[\begin{aligned}
A\,\vartheta_{00}\vartheta_{00}(v) + B\,\vartheta_{10}\vartheta_{10}(v) &= 0,\\
A\,\vartheta_{01}\vartheta_{01}(v) + C\,\vartheta_{10}\vartheta_{10}(v) &= 0,
\end{aligned}\]
and from this we get
\Weq{}{11}{\begin{aligned}\vartheta_{10}\vartheta_{10}(v)\,\vartheta_{00}(u)\,\vartheta_{00}(u+v) - \vartheta_{00}\vartheta_{00}(v)\,\vartheta_{10}(u)\,\vartheta_{10}(u+v)\\ {}- \vartheta_{01}\vartheta_{01}(v)\,\vartheta_{11}(u)\,\vartheta_{11}(u+v) = 0.\end{aligned}}

Likewise, if $w$ is a third variable, the products of the forms
\[\vartheta_{g_1,g_2}(u+v)\,\vartheta_{g_1,g_2}(u+w), \quad \vartheta_{g_1,g_2}(u)\,\vartheta_{g_1,g_2}(u+v+w),\]
viewed as functions of $u$, are related $T$-functions of the second order with the same periodicity factors, so there is a linear dependence among any three of them. We determine the coefficients as above, from particular values of $u$. This gives the system of formulas:
\Weq{e-3-22-12}{12}{\begin{aligned}\vartheta_{00}\vartheta_{00}(v+w)\,\vartheta_{00}(u+v)\,\vartheta_{00}(u+w)\\ {}= \vartheta_{00}(u)\vartheta_{00}(v)\vartheta_{00}(w)\vartheta_{00}(u+v+w)\\ {}- \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w);\end{aligned}}
\Weq{e-3-22-13}{13}{\Tight \begin{aligned}\vartheta_{01}\vartheta_{01}(v+w)\,\vartheta_{01}(u+v)\,\vartheta_{01}(u+w)\\ {}= \vartheta_{01}(u)\vartheta_{01}(v)\vartheta_{01}(w)\vartheta_{01}(u+v+w)\\ {}+ \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w);\end{aligned}}
\Weq{e-3-22-14}{14}{\Tight \begin{aligned}\vartheta_{10}\vartheta_{10}(v+w)\,\vartheta_{10}(u+v)\,\vartheta_{10}(u+w)\\ {}= \vartheta_{10}(u)\vartheta_{10}(v)\vartheta_{10}(w)\vartheta_{10}(u+v+w)\\ {}+ \vartheta_{11}(u)\vartheta_{11}(v)\vartheta_{11}(w)\vartheta_{11}(u+v+w).\end{aligned}}

All these formulas can be viewed as special cases of a general formula that Jacobi derived from the series expansions and used to lay the foundations of the theory of elliptic functions\footnote{Theorie der elliptischen Funktionen, aus den Eigenschaften der Thetareihen abgeleitet. Jacobi's gesammelte Werke, vol.~I, p.~497.}. This formula can also be drawn from the notion of theta functions as follows.

\NFolio{3}{79}The four functions
\Weq{}{15}{\vartheta_{00}(2v), \quad \vartheta_{01}(2v), \quad \vartheta_{10}(2v), \quad \vartheta_{11}(2v),}
are $\Theta_{00}$-functions of the fourth order in $v$, and since they are linearly independent, \emph{all} $\Theta_{00}$-functions of the fourth order can be expressed linearly in terms of them. The product
\Weq{}{16}{\vartheta(v+a_1)\,\vartheta(v+a_2)\,\vartheta(v+a_3)\,\vartheta(v+a_4),}
is also such a function, provided that the quantities $a$ satisfy the condition
\Weq{e-3-22-17}{17}{a_1+a_2+a_3+a_4 = 0.}
Thus, denoting by $A_1$, $A_2$, $A_3$, $A_4$ constants (with respect to $v$), we get
\[\begin{aligned}
&\vartheta(v+a_1)\,\vartheta(v+a_2)\,\vartheta(v+a_3)\,\vartheta(v+a_4) \\
&{}= A_1\,\vartheta_{00}(2v) + A_2\,\vartheta_{01}(2v) + A_3\,\vartheta_{10}(2v) + A_4\,\vartheta_{11}(2v),
\end{aligned}\]
and from this, by increasing $v$ by $\frac{1}{2}(g_1\omega+g_2)$, we get four formulas:
\[\begin{aligned}
&\vartheta_{g_1,g_2}(v+a_1)\,\vartheta_{g_1,g_2}(v+a_2)\,\vartheta_{g_1,g_2}(v+a_3)\,\vartheta_{g_1,g_2}(v+a_4) \\
&{}= A_1\,\vartheta_{00}(2v) + (-1)^{g_1}A_2\,\vartheta_{01}(2v) + (-1)^{g_2}A_3\,\vartheta_{10}(2v) \\
&\quad{}+ (-1)^{g_1+g_2}A_4\,\vartheta_{11}(2v).
\end{aligned}
\Sic{3x491}\]

If we add these four formulas, it follows that
\Weq{e-3-22-18}{18}{\begin{aligned}4A_1\,\vartheta_{00}(2v)\\ {}= \sum\limits^{g_1,g_2}\vartheta_{g_1,g_2}(v+a_1)\,\vartheta_{g_1,g_2}(v+a_2)\,\vartheta_{g_1,g_2}(v+a_3)\,\vartheta_{g_1,g_2}(v+a_4),\end{aligned}}
where in the sum we take all combinations of 0 and 1 for $g_1$ and $g_2$.

We now introduce somewhat different notation by putting
\[v+a_1 = v'_1, \quad v+a_2 = v'_2, \quad v+a_3 = v'_3, \quad v+a_4 = v'_4,\]
so that by \Go{\Here-e-3-22-17}{(17)}
\[4v = v'_1 + v'_2 + v'_3 + v'_4,\]
and we now define the four quantities $v_1$, $v_2$, $v_3$, $v_4$ by the equations
\Weq{}{19}{\begin{aligned}
v_1 &= \tfrac{1}{2}(v'_1+v'_2+v'_3+v'_4), \\
v_2 &= \tfrac{1}{2}(v'_1+v'_2-v'_3-v'_4), \\
v_3 &= \tfrac{1}{2}(v'_1-v'_2+v'_3-v'_4), \\
v_4 &= \tfrac{1}{2}(v'_1-v'_2-v'_3+v'_4).
\end{aligned}}

\NFolio{3}{80}From these, however, we get
\Weq{}{20}{\begin{aligned}
v_1' &= \tfrac{1}{2}(v_1+v_2+v_3+v_4), & a_1 &= \tfrac{1}{2}(\phantom{-}v_2+v_3+v_4),\\
v_2' &= \tfrac{1}{2}(v_1+v_2-v_3-v_4), & a_2 &= \tfrac{1}{2}(\phantom{-}v_2-v_3-v_4),\\
v_3' &= \tfrac{1}{2}(v_1-v_2+v_3-v_4), & a_3 &= \tfrac{1}{2}(-v_2+v_3-v_4),\\
v_4' &= \tfrac{1}{2}(v_1-v_2-v_3+v_4), & a_4 &= \tfrac{1}{2}(-v_2-v_3+v_4),
\end{aligned}}
and so formula \Go{\Here-e-3-22-18}{(18)} gives
\[4\,A_1\,\vartheta_{00}(v_1) = \sum \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4'),\]
where we can now take either the $v_i$ or the $v_i'$ as independent variables.

If we take the $v_i$ as independent variables, then in this formula $A_1$ is independent of $v_1$, but still depends on $v_2$, $v_3$, $v_4$. If we therefore put $4\,A_1 = c\,\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)$, we get
\[c\,\vartheta_{00}(v_1)\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)
= \sum \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4'),\]
in which $c$ is certainly independent of $v_1$. But since the right-hand side of this formula remains unchanged under arbitrary permutations of $v_1, v_2, v_3, v_4$, $c$ is independent of all the $v_i$, and we find its value by setting all $v_i = 0$:
\[c\,\vartheta_{00}^4 = \vartheta_{00}^4 + \vartheta_{01}^4 + \vartheta_{10}^4,\]
from which $c=2$ follows by \Go{\Here-e-3-21-14}{\S~21, (14)}.

We thus have the formula:
\[2\,\vartheta_{00}(v_1)\vartheta_{00}(v_2)\vartheta_{00}(v_3)\vartheta_{00}(v_4)
= \sum\limits^{g_1,g_2} \vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4').\]

If in this formula we increase each of the variables $v_1, v_2, v_3, v_4$ by a half-period $-\tfrac{1}{2}(g_1'\omega - g_2')$\Sic{3x492}, then $v_1'$ increases by a whole period $-(g_1'\omega - g_2')$, while $v_2', v_3', v_4'$ remain unchanged. With the help of \Go{\Here-e-3-21-2}{\S~21, (2)} and \Go{\Here-e-3-21-3}{(3)} we therefore get a system of four formulas:
\Weq{e-3-22-21}{21}{\begin{aligned}
&2\,\vartheta_{g_1',g_2'}(v_1)\vartheta_{g_1',g_2'}(v_2)\vartheta_{g_1',g_2'}(v_3)\vartheta_{g_1',g_2'}(v_4)\\
&=\sum\limits^{g_1,g_2} (-1)^{g_1g_2'+g_2g_1'}\,\vartheta_{g_1,g_2}(v_1')\vartheta_{g_1,g_2}(v_2')\vartheta_{g_1,g_2}(v_3')\vartheta_{g_1,g_2}(v_4').
\end{aligned}
\Sic{3x493}}
These are Jacobi's formulas.

If, for example, we put
\[\begin{aligned}
v_1 &= 0, & v_2 &= v+w, & v_3 &= u+v, & v_4 &= u+w,\\
v_1' &= u+v+w, & v_2' &= -u, & v_3' &= -w, & v_4' &= -v,
\end{aligned}\]
\NFolio{3}{81}then from \Go{\Here-e-3-22-21}{(21)} with $g_1', g_2' = 1,1$ we get
\[0 = \sum\limits^{g_1,g_2} (-1)^{g_1+g_2+g_1g_2}\,\vartheta_{g_1,g_2}(u)\vartheta_{g_1,g_2}(v)\vartheta_{g_1,g_2}(w)\vartheta_{g_1,g_2}(u+v+w),
\Sic{3x495}\]
and from this, when we substitute the three other characteristics for $g_1', g_2'$ in \Go{\Here-e-3-22-21}{(21)}, we get formulas \Go{\Here-e-3-22-12}{(12)}, \Go{\Here-e-3-22-13}{(13)}, \Go{\Here-e-3-22-14}{(14)}.

\WSec{3}{23}{The derivatives of the $\vartheta$-functions.}{The derivatives of the ϑ-functions.}
In what follows we denote by $\vartheta'_{g_1,g_2}(v)$, $\vartheta''_{g_1,g_2}(v)$\Sic{3x494} the derivatives of the function $\vartheta_{g_1,g_2}(v)$ with respect to $v$, and by $\vartheta'_{g_1,g_2}$, $\vartheta''_{g_1,g_2}$ the values of these functions at $v=0$\Sic{3x496}. Then $\vartheta'_{01}$, $\vartheta'_{10}$, $\vartheta'_{00}$ vanish, because $\vartheta_{01}(v)$, $\vartheta_{10}(v)$, $\vartheta_{00}(v)$ are \emph{even} functions of $v$, and likewise $\vartheta''_{11}$ vanishes.

The six functions
\[\vartheta_{g_1,g_2}(v)\vartheta'_{g_1',g_2'}(v) - \vartheta_{g_1',g_2'}(v)\vartheta'_{g_1,g_2}(v)\]
are, as follows from the fundamental equations \Go{\Here-e-3-20-1}{\S~20, (1)}, $\vartheta$-functions of the second order with the characteristic
\[(g_1+g_1', g_2+g_2'),\]
and each is either even or odd. By \Go{\Here-s-3-21}{\S~21} we can therefore express them in terms of $\vartheta$-functions. A particular value of $v$ ($v=0$) determines a constant factor. Thus
\Weq{e-3-23-1}{1}{\vartheta_{11}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{11}(v) = A\,\vartheta_{10}(v)\vartheta_{00}(v).}
and
\Weq{e-3-23-2}{2}{A = \frac{\vartheta_{11}'\,\vartheta_{01}}{\vartheta_{10}\,\vartheta_{00}}.}

But this expression for $A$ can be simplified further.

If we differentiate \Go{\Here-e-3-23-1}{(1)} twice with respect to $v$ and then set $v=0$, it follows that
\[\vartheta_{11}'''\vartheta_{01} - \vartheta_{01}''\vartheta_{11}' = A(\vartheta_{10}''\vartheta_{00} + \vartheta_{10}\vartheta_{00}''),\]
and if we substitute the value \Go{\Here-e-3-23-2}{(2)} for $A$, we get
\Weq{e-3-23-3}{3}{\frac{\vartheta_{11}'''}{\vartheta_{11}'} = \frac{\vartheta_{01}''}{\vartheta_{01}} + \frac{\vartheta_{10}''}{\vartheta_{10}} + \frac{\vartheta_{00}''}{\vartheta_{00}}.}

Now [by \Go{\Here-e-3-20-4}{\S~20, (4)}] the four functions $\vartheta_{11}'$, $\vartheta_{01}$, $\vartheta_{10}$, $\vartheta_{00}$ satisfy the differential equation
\Weq{e-3-23-4}{4}{\vartheta'' = 4\pi i\,\frac{\partial \vartheta}{\partial \omega},}
so we can write \Go{\Here-e-3-23-3}{(3)} as
\[\frac{d\log \vartheta_{11}'}{d\omega} = \frac{d\log \vartheta_{00}\vartheta_{10}\vartheta_{01}}{d\omega},\]
\NFolio{3}{82}or, on integrating,
\[\vartheta_{11}' = c\,\vartheta_{00}\vartheta_{10}\vartheta_{01},\]
where $c$ is independent of $\omega$. In \Go{\Here-s-3-20}{\S\S~20} and 21 the $\vartheta$-functions were determined up to a factor independent of $v$, $\omega$ and common to them all. \emph{We now choose this factor so that the constant $c$ takes the value $\pi$,} and thus the formula holds:
\Weq{e-3-23-5}{5}{\vartheta_{11}' = \pi\,\vartheta_{00}\vartheta_{10}\vartheta_{01}.}
\emph{The $\vartheta$-functions are now completely defined up to the common sign $\pm$.} Using \Go{\Here-e-3-23-5}{(5)}, we can put formula \Go{\Here-e-3-23-1}{(1)} in the form
\Weq{e-3-23-6}{6}{\vartheta_{11}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{01}^2\,\vartheta_{10}(v)\vartheta_{00}(v),}
and likewise, using \Go{\Here-e-3-21-8}{\S~21, (8)}, we get
\Weq{}{7}{\vartheta_{11}'(v)\vartheta_{00}(v) - \vartheta_{00}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{00}^2\,\vartheta_{10}(v)\vartheta_{01}(v);}
\Weq{}{8}{\Tight \vartheta_{11}'(v)\vartheta_{10}(v) - \vartheta_{10}'(v)\vartheta_{11}(v) = \pi\,\vartheta_{10}^2\,\vartheta_{01}(v)\vartheta_{00}(v);}
\Weq{e-3-23-9}{9}{\Tight \vartheta_{10}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{10}(v) = -\pi\,\vartheta_{00}^2\,\vartheta_{00}(v)\vartheta_{11}(v);}
\Weq{e-3-23-10}{10}{\Tight \vartheta_{00}'(v)\vartheta_{01}(v) - \vartheta_{01}'(v)\vartheta_{00}(v) = -\pi\,\vartheta_{10}^2\,\vartheta_{10}(v)\vartheta_{11}(v);}
\Weq{e-3-23-11}{11}{\Tight \vartheta_{00}'(v)\vartheta_{10}(v) - \vartheta_{10}'(v)\vartheta_{00}(v) = \pi\,\vartheta_{01}^2\,\vartheta_{01}(v)\vartheta_{11}(v).}

If we differentiate equations \Go{\Here-e-3-23-9}{(9)}, \Go{\Here-e-3-23-10}{(10)}, \Go{\Here-e-3-23-11}{(11)} with respect to $v$ and set $v=0$, then by \Go{\Here-e-3-23-4}{(4)} and \Go{\Here-e-3-23-5}{(5)} we get the relations
\Weq{}{12}{4\,\frac{d}{d\omega}\log\frac{\vartheta_{10}}{\vartheta_{01}} = i\pi\,\vartheta_{00}^4;}
\Weq{}{13}{\Tight 4\,\frac{d}{d\omega}\log\frac{\vartheta_{00}}{\vartheta_{01}} = i\pi\,\vartheta_{10}^4;}
\Weq{e-3-23-14}{14}{\Tight 4\,\frac{d}{d\omega}\log\frac{\vartheta_{10}}{\vartheta_{00}} = i\pi\,\vartheta_{01}^4.}

If we differentiate the fundamental formulas for the $\vartheta$-functions logarithmically twice, we see that the functions
\[\vartheta^2(v)\,\frac{d^2\log\vartheta(v)}{dv^2} = \vartheta''(v)\vartheta(v) - \vartheta'(v)\vartheta'(v)\]
are $\Theta$-functions of the second order with characteristic $(0,0)$, so we can express them linearly in terms of the functions $\vartheta^2(v)$. This gives
\Weq{e-3-23-15}{15}{\Folio{3}{83}\vartheta_{00}^2\,\vartheta_{00}^2(v)\,\frac{d^2\log\vartheta_{00}(v)}{dv^2} = \vartheta_{00}\vartheta_{00}''\vartheta_{00}^2(v) + \vartheta_{11}'^2\vartheta_{11}^2(v);}
\Weq{e-3-23-16}{16}{\Tight \vartheta_{01}^2\,\vartheta_{01}^2(v)\,\frac{d^2\log\vartheta_{01}(v)}{dv^2} = \vartheta_{01}\vartheta_{01}''\vartheta_{01}^2(v) - \vartheta_{11}'^2\vartheta_{11}^2(v);}
\Weq{e-3-23-17}{17}{\Tight \vartheta_{10}^2\,\vartheta_{10}^2(v)\,\frac{d^2\log\vartheta_{10}(v)}{dv^2} = \vartheta_{10}\vartheta_{10}''\vartheta_{10}^2(v) - \vartheta_{11}'^2\vartheta_{11}^2(v);}
\Weq{e-3-23-18}{18}{\Tight \vartheta_{00}^2\,\vartheta_{11}^2(v)\,\frac{d^2\log\vartheta_{11}(v)}{dv^2} = \vartheta_{00}\vartheta_{00}''\vartheta_{11}^2(v) - \vartheta_{11}'^2\vartheta_{00}^2(v).}

From these we can derive further relations by continuing to differentiate. We give one more of these formulas, which follows if we differentiate \Go{\Here-e-3-23-15}{(15)} twice more with respect to $v$ and then set $v=0$. If we express differentiation with respect to $v$ in terms of differentiation with respect to $\omega$ by means of the partial differential equation \Go{\Here-e-3-23-4}{(4)}, we get
\[\frac{d^2\log\vartheta_{00}}{d\omega^2} - 2\left(\frac{d\log\vartheta_{00}}{d\omega}\right)^2 = -\frac{\pi^2}{8}\,\vartheta_{10}^4\vartheta_{01}^4,\]
or
\Weq{e-3-23-19}{19}{\frac{d}{d\omega}\left(\frac{1}{\vartheta_{00}^4}\,\frac{d\vartheta_{00}^2}{d\omega}\right) = -\frac{\pi^2}{4}\,\frac{\vartheta_{10}^4\vartheta_{01}^4}{\vartheta_{00}^2}.}

\WSec{3}{24}{Representation of the $\vartheta$-functions by infinite products.}{Representation of the ϑ-functions by infinite products.}
The theory of the $\vartheta$-functions has now come far enough that their representation readily follows. This will establish the existence of these functions, and only then will our previous considerations be on firm ground. Two paths to this goal are open to us. The first starts from the zeros of the $\vartheta$-functions, which we already know, and builds infinite products out of them.

By \Go{\Here-s-3-21}{\S~21} the function $\vartheta_{00}(v)$ vanishes when
\[2v = (2\nu-1)\omega + (2\mu-1),\]
where $\nu, \mu$ are integers, or when
\[e^{\pm 2\pi i v} = -e^{\pi i \omega(2\nu-1)},\]
where we can now restrict $\nu$ to \emph{positive} numbers. If, then, for brevity we put
\[e^{\pi i \omega} = q,\]
\NFolio{3}{84}$q$ is a quantity whose absolute value is less than one. The \emph{convergent} infinite product
\[P(v) = \prod\limits_{1,\,\infty}^{\nu} (1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v})\]
thus vanishes at \emph{all and only} those points at which $\vartheta_{00}(v)$ vanishes, and moreover
\[\begin{gathered}
P(v+1) = P(v)\\
P(v+\omega) = \frac{1+q^{-1}e^{-2\pi i v}}{1+qe^{2\pi i v}}P(v) = q^{-1}e^{-2\pi i v}P(v).
\end{gathered}\]

But by \Go{\Here-e-3-20-1}{\S~20, (1)} this is the periodicity property of the function $\vartheta_{00}(v)$, so we have
\Weq{e-3-24-1}{1}{\vartheta_{00}(v) = Q\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v}),}
where $Q$ is a factor independent of $v$. From formulas \Go{\Here-e-3-21-8}{(8) of \S~21} we then get, on replacing $v$ by
\[v + \frac{1}{2}, \qquad v + \frac{\omega}{2}, \qquad v + \frac{1+\omega}{2},\]
the formulas
\Weq{e-3-24-2}{2}{\vartheta_{01}(v) = Q\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu-1}e^{2\pi i v})(1 - q^{2\nu-1}e^{-2\pi i v});}
\Weq{e-3-24-3}{3}{\Tight \vartheta_{10}(v) = Qq^{\frac{1}{4}}(e^{\pi i v} + e^{-\pi i v})\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu}e^{2\pi i v})(1 + q^{2\nu}e^{-2\pi i v});}
\Weq{e-3-24-4}{4}{\Tight \vartheta_{11}(v) = -iQq^{\frac{1}{4}}(e^{\pi i v} - e^{-\pi i v})\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu}e^{2\pi i v})(1 - q^{2\nu}e^{-2\pi i v}).}

If we set $v = 0$ in these formulas, in the last one after differentiating once, we get
\Weq{e-3-24-5}{5}{\begin{gathered}
\vartheta_{00} = Q\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu-1})^2,\\
\vartheta_{01} = Q\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu-1})^2,\\
\vartheta_{10} = 2Qq^{\frac{1}{4}}\prod\limits_{1,\,\infty}^{\nu}(1 + q^{2\nu})^2,\\
\vartheta_{11}' = 2\pi Qq^{\frac{1}{4}}\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})^2.
\end{gathered}}

From these, with the help of \Go{\Here-e-3-23-5}{(5) of \S~23},
\[\vartheta_{11}' = \pi\vartheta_{00}\vartheta_{01}\vartheta_{10},\]
\NFolio{3}{85}we can determine the factor $Q$. First we get
\[1 = Q^2\prod\limits^{\nu}\frac{(1-q^{2\nu-1})^2(1+q^{2\nu-1})^2(1+q^{2\nu})^2}{(1-q^{2\nu})^2},\]
or, choosing the still undetermined sign of $Q$ and thus the \emph{signs of the $\vartheta$-functions},
\[Q = \prod\limits_{1,\,\infty}^{\nu}\frac{(1-q^{2\nu})}{(1+q^{2\nu})(1+q^{2\nu-1})(1-q^{2\nu-1})}.\]

In the denominator we can replace $\prod(1+q^{2\nu})(1+q^{2\nu-1})$ by $\prod(1+q^{\nu})$, and the numerator $\prod(1-q^{2\nu})$ can be decomposed as
\[\prod(1-q^{\nu})(1+q^{\nu}) = \prod(1-q^{2\nu})(1-q^{2\nu-1})(1+q^{\nu}).\]
This finally gives
\Weq{e-3-24-6}{6}{Q = \prod\limits^{\nu}(1 - q^{2\nu}).}

The expressions \Go{\Here-e-3-24-1}{(1)}, \Go{\Here-e-3-24-2}{(2)}, \Go{\Here-e-3-24-3}{(3)}, \Go{\Here-e-3-24-4}{(4)} can be put in real form by multiplying out the complex conjugate factors. This gives
\Weq{e-3-24-7}{7}{\begin{gathered}
\vartheta_{00}(v) = \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + 2q^{2\nu-1}\cos 2\pi v + q^{4\nu-2}),\\
\vartheta_{01}(v) = \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 - 2q^{2\nu-1}\cos 2\pi v + q^{4\nu-2}),\\
\vartheta_{10}(v) = 2q^{\frac{1}{4}}\cos\pi v\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + 2q^{2\nu}\cos 2\pi v + q^{4\nu}),\\
\vartheta_{11}(v) = 2q^{\frac{1}{4}}\sin\pi v\prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 - 2q^{2\nu}\cos 2\pi v + q^{4\nu}).
\end{gathered}\Sic{3x498}}

If we substitute expression \Go{\Here-e-3-24-6}{(6)} into the last equation \Go{\Here-e-3-24-5}{(5)}, we get
\[\vartheta_{11}' = 2\pi q^{\frac{1}{4}}\prod(1 - q^{2\nu})^3,\]
and so if we put
\Weq{e-3-24-8}{8}{\eta(\omega) = q^{\frac{1}{12}}\prod(1 - q^{2\nu}),}
then
\Weq{e-3-24-9}{9}{\vartheta_{11}' = 2\pi\eta(\omega)^3.}

Eliminating $Q$ from \Go{\Here-e-3-24-5}{(5)} by means of the relation
\[Q = q^{-\frac{1}{12}}\eta(\omega),\]
we put
\Weq{e-3-24-10}{10}{\begin{gathered}
\vartheta_{00} = \eta(\omega)f(\omega)^2,\\
\vartheta_{01} = \eta(\omega)f_1(\omega)^2,\\
\vartheta_{10} = \eta(\omega)f_2(\omega)^2,
\end{gathered}}
\NFolio{3}{86}where the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ are defined as follows:
\Weq{e-3-24-11}{11}{\begin{aligned}
f(\omega) &= q^{-\frac{1}{24}}\prod\limits_{1,\,\infty}^{\nu}(1+q^{2\nu-1}),\\
f_1(\omega) &= q^{-\frac{1}{24}}\prod\limits_{1,\,\infty}^{\nu}(1-q^{2\nu-1}),\\
f_2(\omega) &= \sqrt{2}\,q^{\frac{1}{12}}\prod\limits_{1,\,\infty}^{\nu}(1+q^{2\nu}).
\end{aligned}}

The functions $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ will play an important role in our later work. From \Go{\Here-e-3-21-14}{\S~21, (14)}, using \Go{\Here-e-3-24-10}{(10)}, we get the relation
\Weq{}{12}{f(\omega)^8 = f_1(\omega)^8 + f_2(\omega)^8,}
and from \Go{\Here-e-3-23-5}{\S~23 (5)}, using \Go{\Here-e-3-24-9}{(9)}, we get
\Weq{}{13}{f(\omega)f_1(\omega)f_2(\omega) = \sqrt{2}.}

The last formula also follows from \Go{\Here-e-3-24-11}{(11)} by using the identity
\[\prod (1+q^\nu)(1-q^{2\nu-1}) = \prod \frac{(1+q^\nu)(1-q^\nu)}{1-q^{2\nu}} = 1.\]

\WSec{3}{25}{Representation of the $\vartheta$-functions by infinite series.}{Representation of the ϑ-functions by infinite series.}
The second way to arrive at a representation of the $\vartheta$-functions is to try to construct a convergent infinite series that satisfies the fundamental equations.

If we first note that, by the condition
\[\vartheta_{00}(v+1) = \vartheta_{00}(v),\]
the function $\vartheta_{00}(v)$ can be viewed as a single-valued function of $e^{2\pi i v}$ and accordingly put
\[\vartheta_{00}(v) = \sum\limits_{-\infty,\,\infty}^{\nu} A_\nu e^{2\pi i v \nu},\]
then the differential equation \Go{\Here-e-3-20-4}{\S~20, (4)},
\[\frac{\partial^2 \vartheta}{\partial v^2} - 4\pi i \frac{\partial \vartheta}{\partial \omega} = 0,\]
gives for $A_\nu$ the condition
\[\frac{dA_\nu}{d\omega} = \pi i \nu^2 A_\nu, \qquad A_\nu = c_\nu e^{\pi i \omega \nu^2} = c_\nu q^{\nu^2},\]
where $c_\nu$ is constant with respect to $\omega$. Thus
\[\vartheta_{00}(v) = \sum c_\nu q^{\nu^2} e^{2\pi iv\nu}, \Sic{3x499}\]
\NFolio{3}{87}and from this we get
\[\begin{aligned}
\vartheta_{00}(v+\omega) &= \sum c_\nu q^{\nu^2+2\nu} e^{2\pi i v \nu}\\
&=q^{-1}e^{-2\pi i v}\sum c_\nu q^{(\nu+1)^2}e^{2\pi i v(\nu+1)}.
\end{aligned}\]

Since $\nu$ runs from $-\infty$ to $+\infty$, we may put $\nu - 1$ in place of $\nu$ in this formula. Doing so gives
\[\vartheta_{00}(v+\omega) = q^{-1}e^{-2\pi i v}\sum c_{\nu-1} q^{\nu^2}e^{2\pi i v \nu}.\]

By the second of the fundamental equations [\Go{\Here-e-3-20-1}{\S~20, (1)}], the two series
\[\sum c_\nu q^{\nu^2}e^{2\pi i v \nu} \quad \text{and} \quad \sum c_{\nu-1} q^{\nu^2}e^{2\pi i v \nu}\]
must therefore agree, that is, we must have
\[c_{\nu-1} = c_\nu.\]
Thus all the $c_\nu$ are equal. Comparing the two expansions
\[\sum\limits_{-\infty,\,\infty}^{\nu} q^{\nu^2}e^{2\pi i v \nu}, \qquad \prod\limits_{1,\,\infty}^{\nu}(1 - q^{2\nu})(1 + q^{2\nu-1}e^{2\pi i v})(1 + q^{2\nu-1}e^{-2\pi i v})\]
at the value $q = 0$ shows that they have the value 1.

The expansion we have thus found for $\vartheta_{00}(v)$ can also be written in the two forms
\Weq{}{1}{\begin{aligned}
\vartheta_{00}(v) &= \sum q^{\nu^2} e^{2\nu \pi i v}\\
&= 1 + 2q\cos 2\pi v + 2q^4\cos 4\pi v + 2q^9\cos 6\pi v + \cdots,
\end{aligned}}
and from these, by \Go{\Here-e-3-21-8}{\S~21, (8)}, increasing $v$ by $\frac{1}{2}$, $\frac{\omega}{2}$, $\frac{1+\omega}{2}$ gives the expansions for the other three $\vartheta$-functions:
\Weq{}{2}{\begin{aligned}
\vartheta_{01}(v) &= \sum(-1)^\nu q^{\nu^2} e^{2\nu \pi i v}\\
&= 1 - 2q\cos 2\pi v + 2q^4\cos 4\pi v - 2q^9\cos 6\pi v + \cdots;
\end{aligned}}
\Weq{}{3}{\Tight \begin{aligned}
\vartheta_{10}(v) &= \sum q^{\frac{(2\nu+1)^2}{4}} e^{(2\nu+1)\pi i v}\\
&= 2q^{\frac{1}{4}}\cos\pi v + 2q^{\frac{9}{4}}\cos 3\pi v + 2q^{\frac{25}{4}}\cos 5\pi v + \cdots;
\end{aligned}}
\Weq{e-3-25-4}{4}{\Tight \begin{aligned}
\vartheta_{11}(v) &= -i\sum(-1)^\nu q^{\frac{(2\nu+1)^2}{4}} e^{(2\nu+1)\pi i v}\\
&= 2q^{\frac{1}{4}}\sin\pi v - 2q^{\frac{9}{4}}\sin 3\pi v + 2q^{\frac{25}{4}}\sin 5\pi v + \cdots.
\end{aligned}}

We draw the following conclusions from these expansions for later use:

\NFolio{3}{88}If the imaginary part of $\omega$ increases without bound, so that the absolute value of $q$ tends to zero, we get
\[\vartheta_{00}(v) = 1, \quad \vartheta_{01}(v) = 1, \quad q^{-\frac{1}{4}}\vartheta_{10}(v) = 2\cos\pi v,\]
\[\Tight q^{-\frac{1}{4}}\vartheta_{11}(v) = 2\sin\pi v.\]

If we take $\omega$ to be purely imaginary, so that $q$ is real, positive, and less than one, then for real $v$:

1. $\vartheta_{00}(v)$, $\vartheta_{01}(v)$, $\vartheta_{10}(v)$, $\vartheta_{11}(v)$ are real and, when $v$ lies between 0 and $\frac{1}{2}$, positive [by \Go{\Here-e-3-24-7}{\S~24 (7)}]; consequently $\vartheta_{00}$, $\vartheta_{01}$, $\vartheta_{10}$, $\vartheta'_{11}$ are positive as well;

2. $\vartheta_{00}(iv)$, $\vartheta_{01}(iv)$, $\vartheta_{10}(iv)$, $-i\vartheta_{11}(iv)$ are real and, as long as $v$ lies between 0 and $\dfrac{-i\omega}{2}$, positive; further, with the help of the formulas in \Go{\Here-e-3-21-8}{\S~21, (8)},

3. $\vartheta_{00}(\frac{1}{2}+iv)$, $\vartheta_{01}(\frac{1}{2}+iv)$, $i\vartheta_{10}(\frac{1}{2}+iv)$, $\vartheta_{11}(\frac{1}{2}+iv)$ are real and, as long as $v$ lies between 0 and $\dfrac{-i\omega}{2}$, positive;
\[4. \quad q^{\frac{1}{4}}e^{\pi iv}\vartheta_{00}\left(\frac{\omega}{2}+v\right), \quad -iq^{\frac{1}{4}}e^{\pi iv}\vartheta_{01}\left(\frac{\omega}{2}+v\right),\]
\[\Tight q^{\frac{1}{4}}e^{\pi iv}\vartheta_{10}\left(\frac{\omega}{2}+v\right), \quad -iq^{\frac{1}{4}}e^{\pi iv}\vartheta_{11}\left(\frac{\omega}{2}+v\right)\]
are real and, as long as $v$ lies between 0 and $\frac{1}{2}$, positive.

\WSec{3}{26}{Expansion of $\vartheta$-quotients.}{Expansion of ϑ-quotients.}
If $v$ denotes a variable and $a$ an arbitrary constant, then the quotients
\[\frac{\vartheta_{g_1,g_2}(v+a)}{\vartheta_{g'_1,g'_2}(v)}\]
are doubly periodic functions of the second kind and the first order, with periodicity factors $(-1)^{g_1+g'_1}$, $(-1)^{g_2+g'_2}e^{-2\pi ia}$. If we introduce an exponential factor $e^{\lambda v}$, we can choose $\lambda$ and $a$ so that the periodicity factors become arbitrarily specified quantities. By choosing the principal characteristics $(g_1,g_2), (g'_1,g'_2)$ in all possible ways, we get 16 such functions. We start with one of them, choosing, with a constant factor included,
\Weq{}{1}{F = \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{2i\pi\vartheta_{11}(v)\vartheta_{11}(a)}.}
\NFolio{3}{89}This is a single-valued function $F(z)$ of the variable
\[z = e^{2\pi iv},\]
and if, as before, $q = e^{\pi i\omega}$, it has the periodicity property
\Weq{e-3-26-2}{2}{F(q^2z) = e^{-2\pi ia}F(z),}
from which it follows for every integer $\nu$ that
\[F(q^{2\nu}z) = e^{-2\pi ia\nu}F(z).\]

The function $F(z)$ becomes infinite at a finite $z$ only when one of the factors $q^{2\nu}z - 1$ vanishes, and in particular
\Weq{e-3-26-3}{3}{(z-1)F(z) = 1 \quad (\text{for } z = 1).}

But by \Go{\Here-e-3-26-2}{(2)} we have
\[(q^{2\nu}z - 1)F(q^{2\nu}z) = e^{-2\pi ia\nu}F(z)(q^{2\nu}z - 1),\]
and consequently by \Go{\Here-e-3-26-3}{(3)},
\Weq{e-3-26-4}{4}{F(z)(q^{2\nu}z - 1) = e^{2\pi ia\nu} \quad (\text{for } z = q^{-2\nu}).}

If, on the assumption of convergence, which we shall examine more closely in a moment, we put
\Weq{}{5}{S(z) = \sum\limits_{-\infty,\,\infty}^{\nu} \frac{e^{2\pi ia\nu}}{q^{2\nu}z - 1},}
then by replacing $z$ with $q^2z$ and $\nu$ with $\nu - 1$ we get
\Weq{e-3-26-6}{6}{S(q^2z) = e^{-2\pi ia}S(z),}
and the difference $F(z) - S(z)$, viewed as a function of $v$, would thus, by \Go{\Here-e-3-26-3}{(3)} and \Go{\Here-e-3-26-4}{(4)}, be an integral doubly periodic function of the second kind. By \Go{\Here-s-3-16}{\S~16}, 6, such a function must be an exponential function, so that
\[F(z) = S(z) + Ce^{-2\pi imv},\]
where $m$ is an integer and $C$ a constant. But from \Go{\Here-e-3-26-2}{(2)} and \Go{\Here-e-3-26-6}{(6)} it follows, unless $C = 0$, that
\[e^{-2\pi im\omega} = e^{-2\pi ia};\]
hence $a = m\omega + n$, where $m, n$ are integers. But if $a$ is a period, $F(z)$ reduces to a constant or an exponential function. Otherwise $C = 0$ must hold, and we have the expansion:
\Weq{e-3-26-7}{7}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{2i\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \sum\limits_{-\infty,\,+\infty}^{\nu} \frac{e^{2\pi i\nu a}}{q^{2\nu}e^{2\pi iv} - 1}.}

\NFolio{3}{90}We have assumed that this series converges for all values of $v$; to judge its convergence, we note that its general term becomes
\[\begin{array}{lccl}
\text{for} & \nu = +\infty & \text{equal to} & -e^{2\pi i\nu a}\\
\text{\dito} & \nu = -\infty & \text{\dito} & e^{-2\pi iv}e^{-2\pi i\nu(\omega-a)}.
\end{array}\]
The series will therefore converge if the imaginary parts of $a$ and $\omega - a$ are positive. So if we put $\omega = \omega' + i\omega''$, $a = a' + ia''$, the condition for convergence is
\Weq{}{8}{0 < a'' < \omega''.}

If in \Go{\Here-e-3-26-7}{(7)} we replace $a$ by $a + \frac{1}{2}$, we get the expansion for a second of the 16 functions:
\Weq{e-3-26-9}{9}{\frac{\vartheta'_{11}\vartheta_{10}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{10}(a)} = \sum\limits^{\nu} \frac{(-1)^\nu e^{2\pi ia\nu}}{q^{2\nu}e^{2\pi iv} - 1},}
and if in \Go{\Here-e-3-26-7}{(7)} and \Go{\Here-e-3-26-9}{(9)} we replace $a$ by $a + \frac{1}{2}\omega$, we get
\Weq{}{10}{\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{01}(a)} = \sum\limits^{\nu} \frac{e^{2\pi ia\nu}q^\nu e^{\pi iv}}{q^{2\nu}e^{2\pi iv} - 1},}
and
\Weq{}{11}{\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{2\pi i\vartheta_{11}(v)\vartheta_{00}(a)} = \sum\limits^{\nu} \frac{(-1)^\nu e^{2\pi ia\nu}q^\nu e^{\pi iv}}{q^{2\nu}e^{2\pi iv} - 1}.}
Note, however, that in these last two formulas the condition for convergence has changed, namely to
\[-\frac{\omega''}{2} < a'' < \frac{\omega''}{2}.\]

From these four formulas we get the other twelve by replacing $v$ by $v + \frac{1}{2}$, $v + \frac{1}{2}\omega$, $v + \frac{1}{2}(1+\omega)$, with no further change in the regions of convergence. This is how the formulas in \Go{\Here-u-3-tabI}{Table I} at the end of the volume are derived.

Not all the series just found converge for real values of $a$. For example, series \Go{\Here-e-3-26-7}{(7)} does not: the part running in the direction of positive $\nu$,
\Weq{e-3-26-12}{12}{\sum\limits_{1,\,\infty}^{\nu} \frac{e^{2\pi i\nu a}}{q^{2\nu}e^{2\pi iv} - 1},}
ceases to converge when the imaginary part of $a$ becomes zero, while the other part even then
\NFolio{3}{91}remains convergent. But from \Go{\Here-e-3-26-12}{(12)} we get an expression that still converges for real $a$ if we add the sum
\Weq{}{13}{\sum\limits_{1,\,\infty}^{\nu} e^{2\pi i\nu a} = -\frac{e^{2\pi ia}}{e^{2\pi ia} - 1}.}
This turns it into
\[\sum\limits_{1,\,\infty}^{\nu} \frac{e^{2\pi i\nu a}q^{2\nu}e^{2\pi iv}}{q^{2\nu}e^{2\pi iv} - 1},\]
and this series remains convergent as long as the imaginary part $a''$ of $a$ lies between $-\omega''$ and $+\omega''$.

Thus if we separate out the term corresponding to $\nu = 0$ and replace the negative $\nu$ by $-\nu$, we get from \Go{\Here-e-3-26-7}{(7)}
\[\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \frac{2i}{e^{2\pi iv} - 1} + \frac{2ie^{2\pi ia}}{e^{2\pi ia} - 1}\]
\[\Tight + 2i\sum\limits_{1,\,\infty}^{\nu} \frac{e^{-2\pi i\nu a}}{q^{-2\nu}e^{2\pi iv} - 1} + 2i\sum\limits_{1,\,\infty}^{\nu} \frac{q^{2\nu}e^{2\pi i\nu a}e^{2\pi iv}}{q^{2\nu}e^{2\pi iv} - 1}.\]

But
\[\frac{2i}{e^{2\pi iv} - 1} = \frac{e^{-\pi iv}}{\sin\pi v} = \cotg \pi v - i,\]
\[\Tight \frac{2ie^{2\pi ia}}{e^{2\pi ia} - 1} = \frac{e^{\pi ia}}{\sin\pi a} = \cotg \pi a + i,\]
and so we can also write this expansion as
\Weq{e-3-26-14}{14}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \cotg \pi v + \cotg \pi a
-2i\sum \left(\frac{q^m e^{m\pi ia}}{e^{-2\pi iv} - q^m} - \frac{q^m e^{-m\pi ia}}{e^{2\pi iv} - q^m}\right),}
where $m$ runs through the sequence of \emph{even numbers}
\[m = 2, 4, 6, 8, \dots.\]
The range of validity of this expansion is
\[-\omega'' < a'' < \omega''.\]

These 16 expansions are collected in \Go{\Here-u-3-tabII}{Table II}.

Three others can be derived from these formulas by increasing $v$ or $a$ or both by $\frac{1}{2}$. Three others, however, which correspond to increasing $v$ and $a$ by $\frac{1}{2}\omega$, must be derived directly. They take a real form when $q$, $a$, $v$ are real.

\NFolio{3}{92}A third kind of expansion, which brings out the symmetry of the functions in the two variables $v$, $a$, comes from expanding the fractions in the preceding expansions in powers of $q$. Thus we get
\[\begin{gathered}
\frac{q^m}{e^{-2\pi i v}-q^m} = \sum\, q^{m\nu} e^{2\pi i \nu v}, \\
\frac{q^m}{e^{+2\pi i v}-q^m} = \sum\, q^{m\nu} e^{-2\pi i \nu v}, \\
\nu = 1,\, 2,\, 3,\, \ldots,
\end{gathered}\]
and these expansions hold as long as the absolute value of $q^2\, e^{\pm 2\pi i v}$\Sic{3x501} is less than one, that is, on putting $v = v' + i v''$, as long as
\[-\omega''<v''<\omega''.
\Sic{3x500}\]
From \Go{\Here-e-3-26-14}{(14)} we thus get
\[\begin{gathered}
\frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{11}(a)} = \cotg \pi v + \cotg \pi a \\
{}+ 4\sum\, q^{\frac{mm'}{2}} \sin(m a + m' v)\pi,
\end{gathered}\]
where $m$, $m'$ run independently through the \emph{even} numbers 2, 4, 6, 8, and so on. This formula holds for \emph{real} $a$ and $v$, and holds beyond that as long as the imaginary parts of both $v$ and $a$ are less in absolute value than $\omega''$.

The 16 formulas of this kind are collected in \Go{\Here-u-3-tabIII}{Table III}\footnote{Such expansions were studied by Jacobi (sur la rotation d'un corps) (ges. Werke, vol.~II), then by Hermite (Annales de l'école normale 1885) and by Kronecker (Berlin Academy 1885). Cf. also the Strasbourg dissertation by L. Vockerodt (1905).}.

\UnitStart{c-3-3}{3}{Chapter 3. Transformation of the theta functions.}{Volume III, Chapter 3}
\NextFolio{3}{93}\ChapterHead{Third Chapter.}{Transformation of the theta functions.}
\WSec{3}{27}{The principle of transformation.}{The principle of transformation.}
We return to the defining equations for $T$-functions of order $m$ given in \Go{\Here-s-3-17}{\S~17} and put primes on the letters $\omega$, $a$, $b$, $m$ for a reason that will soon be clear, so that the equations read
\Weq{e-3-27-1}{1}{\begin{gathered}
T(u+\omega'_1) = e^{-\pi i [a'_1(2u+\omega'_1)+b'_1]} T(u), \\
T(u+\omega'_2) = e^{-\pi i[a'_2(2u+\omega'_2)+b'_2]} T(u),
\end{gathered}\Sic{3x502}}
\Weq{}{2}{\Tight a'_2\omega'_1 - a'_1\omega'_2 = m'.}

If $a$, $c$ are arbitrary integers (positive or negative), then on replacing $n_1$, $n_2$ by $-c$, $a$ in \Go{\Here-e-3-17-16}{\S~17, (16)} we get
\Weq{e-3-27-3}{3}{\begin{gathered}
T(u - c\omega'_1 + a\omega'_2) \\
= e^{-\pi i(-ca'_1+aa'_2)(2u-c\omega'_1+a\omega'_2) - \pi i(-cb'_1+ab'_2-m'ac)} T(u),
\end{gathered}}
an equation that also follows from either of equations \Go{\Here-e-3-27-1}{(1)} if we replace $a'$, $b'$, $\omega'$ by
\[-ca'_1+aa'_2,\quad -cb'_1+ab'_2-m'ac,\quad -c\omega'_1+a\omega'_2.\]

This contains the principle of the transformation of $T$-functions.

Let $b$, $\partial$ be two other integers for which the determinant
\Weq{}{4}{n = a\partial - bc}
has a \emph{positive} value. We put
\Weq{e-3-27-5}{5}{\begin{gathered}
\omega_1 = +\partial\omega'_1 - b\omega'_2, \\
\omega_2 = -c\omega'_1 + a\omega'_2,
\end{gathered}}
so that
\Weq{e-3-27-6}{6}{\begin{gathered}
n\omega'_1 = a\omega_1 + b\omega_2 \\
n\omega'_2 = c\omega_1 + \partial\omega_2.
\end{gathered}}

\NFolio{3}{94}We then see from
\[\frac{\omega'_2}{\omega'_1} = \frac{c\omega_1+\partial\omega_2}{a\omega_1+b\omega_2},\]
by separating the real from the imaginary part, that the imaginary part of $\omega_2:\omega_1$ has the same sign as that of $\omega'_2:\omega'_1$ (the positive sign).

If we put
\Weq{e-3-27-7}{7}{\begin{gathered}
a_1 = \partial a'_1 - b a'_2 \\
a_2 = -c a'_1 + a a'_2,
\end{gathered}}
\Weq{e-3-27-8}{8}{\Tight \begin{gathered}
b_1 = \partial b'_1 - b b'_2 - m'b\partial \\
b_2 = -cb'_1 + ab'_2 - m'ac,
\end{gathered}}
it follows from \Go{\Here-e-3-27-3}{(3)} that the function $T(u)$ satisfies not only conditions \Go{\Here-e-3-27-1}{(1)} but also the equations that follow from \Go{\Here-e-3-27-1}{(1)} on exchanging $\omega'_1$, $\omega'_2$, $a'_1$, $a'_2$, $b'_1$, $b'_2$ with $\omega_1$, $\omega_2$, $a_1$, $a_2$, $b_1$, $b_2$, that is, the equations \Go{\Here-e-3-17-1}{(1) of \S~17}. It is thus at once a $T$-function with periods $\omega'_1$, $\omega'_2$ and a $T$-function with periods $\omega_1$, $\omega_2$, as we indicate by the following equation:
\Weq{e-3-27-9}{9}{T'(u,\,\omega'_1,\,\omega'_2) = T(u,\,\omega_1,\,\omega_2).}

But by \Go{\Here-e-3-27-5}{(5)} and \Go{\Here-e-3-27-7}{(7)} we have
\[a_2\omega_1 - a_1\omega_2 = (a'_2\omega'_1 - a'_1\omega'_2)(a\partial - bc),\]
so that, if $m$ is the order of $T$,
\Weq{e-3-27-10}{10}{m = m'n.}

By \Go{\Here-e-3-27-8}{(8)} the characteristic $(g_1, g_2)$ of $T$, if $(g'_1, g'_2)$ is that of $T'$ (\Go{\Here-s-3-17}{\S~17}), is
\Weq{e-3-27-11}{11}{(g_1, g_2) = (\partial g'_1 - b g'_2 - m'b\partial,\ -c g'_1 + a g'_2 - m'ac).}

\emph{By the transformation of $T$-functions we mean the representation of the functions $T'$ with periods $\omega'_1$, $\omega'_2$ by $T$-functions with periods $\omega_1$, $\omega_2$.}

The numbers $a$, $b$, $c$, $\partial$ are called the \emph{transformation numbers}, and $n = a\partial - bc$ the \Example{164}\emph{degree of transformation}.

To see the form of this representation more clearly, we shall look for the conditions under which $T(u, \omega_1, \omega_2)$\Sic{3x503} becomes a $\Theta$-function of order $m$, $\Theta(u,\omega)$ (\Go{\Here-s-3-20}{\S~20}). We take $b'_1$, $b'_2$, and consequently also $b_1$, $b_2$, to be integers, so that $b_1$, $b_2$, $b'_1$, $b'_2$ can be replaced by $g_1$, $g_2$, $g'_1$, $g'_2$. We must then put
\[\omega_1 = 1, \quad \omega_2 = \omega, \quad a_1 = 0, \quad a_2 = m,\]
\NFolio{3}{95}so that [by \Go{\Here-e-3-27-6}{(6)}, \Go{\Here-e-3-27-7}{(7)}, \Go{\Here-e-3-27-10}{(10)}]
\[\begin{gathered}
\omega'_1 = \frac{a+b\omega}{n}, \quad \omega'_2 = \frac{c+\partial\omega}{n}, \\
a'_1 = m'b, \quad a'_2 = m'\partial.
\end{gathered}\]

The function $T'(u, \omega'_1, \omega'_2)$ thus satisfies conditions \Go{\Here-e-3-27-1}{(1)}:
\[\begin{gathered}
T(u+\omega'_1) = (-1)^{g'_1} e^{-\pi i m'b(2u+\omega'_1)} T(u), \\
T(u+\omega'_2) = (-1)^{g'_2} e^{-\pi i m'\partial(2u+\omega'_2)} T(u),
\end{gathered}\]
and from these it follows that the product
\[e^{\frac{\pi i m'bu^2}{\omega'_1}} T'(u, \omega'_1, \omega'_2)\]
is a $\Theta$-function of order $m'$, with arguments
\[\frac{u}{\omega'_1}, \quad \frac{\omega'_2}{\omega'_1}\]
and characteristic $(g'_1, g'_2)$. We can express this in the equation
\Weq{e-3-27-12}{12}{e^{-\frac{\pi i m' n b u^2}{a+b\omega}} \Theta^{(m')}_{g'_1,g'_2}\left(\frac{nu}{a+b\omega},\ \frac{c+\partial\omega}{a+b\omega}\right) = \Theta^{(m'n)}_{g_1,g_2}(u,\omega),}
where the characteristics are determined by \Go{\Here-e-3-27-11}{(11)}. The means of representing these functions are given in \Go{\Here-s-3-21}{\S~21}.

We denote the transformation of $T$ and $T'$ by a single letter $S$ or by $(T', T)$, thus:
\[S = (T', T).\]

If $S'$ denotes a second transformation taking $T'$ to $T''$, so that
\[S' = (T'', T'),\]
then we can derive from this a new transformation $S''$ taking $T$ to $T''$. We call it the composition of $S$ and $S'$ and write it as
\[S'' = S'S\]
or
\[(T'', T) = (T'', T')(T', T).\]

This composition does not in general obey the commutative law; thus $SS'$ is different from $S'S$. But the associative law does hold, as expressed in the formula
\[(T''', T'')\big[(T'', T')(T', T)\big] = \big[(T''', T'')(T'', T')\big](T', T) = (T''', T).\]

\NextFolio{3}{96}\WSec{3}{28}{Composition of the transformations.}{Composition of the transformations.}
A transformation [\Go{\Here-e-3-27-9}{\S~27, (9)}] is completely determined by its transformation numbers $a, b, c, \partial$, and these four integers can be chosen arbitrarily, provided only that their determinant $n = a\partial - bc$ is \emph{positive}. If we reverse the signs of these four numbers, then by \Go{\Here-e-3-27-6}{\S~27, (6)}, $\omega_1', \omega_2'$ become $-\omega_1', -\omega_2'$; and if we replace $a, b, c, \partial$\Sic{3x504} by $ma, mb, mc, m\partial$, where $m$ is any natural number, then $\omega_1', \omega_2'$ become $\omega_1'/m$, $\omega_2'/m$, and $n$ becomes $m^2n$. The period ratio $\omega' = \omega_2'/\omega_1'$ stays unchanged in both cases. For the time being, however, we shall always regard two transformations as different if their transformation numbers differ. With this convention we can represent a transformation unambiguously by a matrix
\Weq{}{1}{S = \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}.}
The determinant
\Weq{}{2}{n = a\partial - bc}
is the degree of transformation.

With this notation we can also write the relations \Go{\Here-e-3-27-6}{(6) of \S~27} as follows:
\Weq{e-3-28-3}{3}{n(\omega_1', \omega_2') = \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}(\omega_1, \omega_2).}

If we set
\[S' = \begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix}, \quad a'\partial' - b'c' = n',\]
then
\Weq{e-3-28-4}{4}{n'(\omega_1'', \omega_2'') = \begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix}(\omega_1', \omega_2'),}
and if in \Go{\Here-e-3-28-4}{(4)} we express $\omega_1', \omega_2'$ in terms of $\omega_1, \omega_2$ by \Go{\Here-e-3-28-3}{(3)}, we get
\Weq{}{5}{nn'(\omega_1'', \omega_2'') = \begin{pmatrix} a'a+b'c, & a'b+b'\partial \\ c'a+\partial'c, & c'b+\partial'\partial \end{pmatrix}(\omega_1, \omega_2).}

If, then, we set
\Weq{e-3-28-6}{6}{S'' = S'S,}
we have
\[S'' = \begin{pmatrix} a'a+b'c, & a'b+b'\partial \\ c'a+\partial'c, & c'b+\partial'\partial \end{pmatrix} = \begin{pmatrix} a'', & b'' \\ c'', & \partial'' \end{pmatrix}, \quad a''\partial'' - b''c'' = n'' = nn'.\]

\NFolio{3}{97}Thus the transformations $S$ compose by the same rule as the linear substitutions and matrices we considered in the sixth chapter of Vol. II. The degree of a composite transformation is the product of the degrees of its components. Here we assume that the elements of these matrices are integers and that their determinant is positive.

These properties are preserved when we compose the transformations. Even so, the full set $\mathfrak{S}$ of the transformations $S$ is no more a group than the natural numbers are when composed by multiplication. For with $S'$, $S''$ given, we cannot always find an $S$ satisfying condition \Go{\Here-e-3-28-6}{(6)}, though this would be required of a group (by Vol.~II, \Go{\Here-s-2-1}{\S~1}, 4).

Under the special transformation of degree $m^2$,
\[M = \begin{pmatrix} \pm m, & 0 \\ 0, & \pm m \end{pmatrix},\]
the periods $\omega_1, \omega_2$ become $\omega_1' = \omega_1/m$, $\omega_2' = \omega_2/m$, and the period ratio $\omega = \omega_2/\omega_1$ stays unchanged. These transformations are called \emph{multiplications} (similarity transformations, Vol.~II, \Go{\Here-s-2-37}{\S~41}). They include the identity substitution
\[1 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\]
which leaves everything unchanged and plays the role of the identity in composition.

\emph{The multiplications commute with every transformation $S$ under composition:}
\Weq{}{7}{SM = MS.}

If we hold the transformation $S$ fixed in $SM$ or $MS$ and let $M$ run through the full set $\mathfrak{M}$ of multiplications, we get a system $\mathfrak{M}S$ which, following Vol.~II, \Go{\Here-s-2-38}{\S~46}, we would call a collineation. If $S_1$ and $S_2$ belong to a collineation $C$, and $S_1'$ and $S_2'$ to a collineation $C'$, then $S_1'S_1$ and $S_2'S_2$ also belong to one and the same collineation $C''$. We can thus compose the collineations by setting $C'' = C'C$. In this composition the collineation
\NFolio{3}{98}$\mathfrak{M}$ plays the role of the identity. If $S = 
$ is any transformation, then
\[%
\]
is a multiplication. So when composed, the two collineations
\[C = \mathfrak{M}%
\]
give $CC^{-1} = C^{-1}C = \mathfrak{M}$ and are therefore inverses of each other.

\emph{Thus the full set of collineations forms a group.}

The transformations of degree 1 are called \emph{linear transformations}. To distinguish them, we denote their transformation numbers by the Greek letters $\alpha, \beta, \gamma, \delta$, so that
\[L = %
, \quad \alpha\delta - \beta\gamma = 1\]
denotes a linear transformation. The system $\mathfrak{L}$ of linear transformations is a group contained in $\mathfrak{S}$, for if
\[L = %
\]
is again linear, and for given $L'$, $L''$ we can determine $L$ uniquely from the equations
\[\begin{aligned}
\alpha'\alpha+\beta'\gamma &= \alpha'', & \alpha'\beta+\beta'\delta &= \beta'', \\
\gamma'\alpha+\delta'\gamma &= \gamma'', & \gamma'\beta+\delta'\delta &= \delta''.
\end{aligned}\]
The identity of the group $\mathfrak{L}$ is the identity substitution $%
$, and every substitution $L$ has its inverse $L^{-1}$, as we see from the composition
\[LL^{-1} = %
.\]
The group $\mathfrak{L}$ is infinite and \emph{not commutative}.

\NFolio{3}{99}It follows from the equation
\Weq{e-3-28-8}{8}{\alpha\delta - \beta\gamma = 1}
that none of the pairs $\alpha, \beta$, $\alpha, \gamma$, $\delta, \beta$, or $\delta, \gamma$ can have a common factor. But if we choose $\alpha, \beta$ arbitrarily with no common divisor, we can still determine $\gamma, \delta$ from \Go{\Here-e-3-28-8}{(8)} in infinitely many ways. If $\gamma, \delta$ are one such choice, all the choices are given by
\Weq{}{9}{\gamma + \lambda\alpha, \quad \delta + \lambda\beta,}
where $\lambda$ is any integer (Vol.~I, \Go{\Here-s-1-118}{\S~126}).

\WSec{3}{29}{Composition of the transformations from simpler ones.}{Composition of the transformations from simpler ones.}
The system $\mathfrak{S}$ of all transformations $S$ contains a system $\mathfrak{S}_0$ consisting of all the transformations $S_0$ with second transformation number $b = 0$ and with $a$ and $\partial$ \emph{positive}:
\Weq{}{1}{S_0 = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}.}

Composing two transformations $S_0$ gives another $S_0$, but $\mathfrak{S}_0$ is still no more a group than $\mathfrak{S}$.

We can reduce any transformation
\[S = \begin{pmatrix} p, & q \\ r, & s \end{pmatrix}\]
to an $S_0$ by forming a composition $LS$. For if we want
\Weq{e-3-29-2}{2}{\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} p, & q \\ r, & s \end{pmatrix} = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix},}
then $\alpha, \beta$ must satisfy the condition
\[\alpha q + \beta s = 0.\]
So if $\partial$ is the greatest common divisor of $q$ and $s$, we set
\[\partial\alpha = s, \quad \partial\beta = -q,\]
and, having thus found relatively prime numbers $\alpha$ and $\beta$, determine $\gamma$ and $\delta$ from formula \Go{\Here-e-3-28-8}{(8) of \S~28}. Then \Go{\Here-e-3-29-2}{(2)} holds if we set
\[a\partial = n, \quad c = \gamma p + \delta r.\]
This determines $a$ and $\partial$ uniquely, but with a different choice of $\gamma$ and $\delta$ we can replace $c$ by $c+\lambda a$. We can therefore choose $\lambda$ so that $c$ lies among the numbers
\NFolio{3}{100}0, 1, 2 \dots{} $a - 1$, and this \emph{completely determines} the substitution $S_0$.

If the four transformation numbers have a common factor, we can separate it off by composing with a multiplication, using the formula
\[\begin{pmatrix}m, & 0\\0, & m\end{pmatrix}\begin{pmatrix}a, & b\\c, & \partial\end{pmatrix} = \begin{pmatrix}ma, & mb\\mc, & m\partial\end{pmatrix},\]
and we therefore assume from now on that $a, b, c, \partial$ \emph{have no common divisor}. We can then always choose the two integers $\xi, \eta$ so that
\Weq{e-3-29-3}{3}{\begin{gathered} a\eta - c\xi = \alpha\\ b\eta - \partial\xi = \beta \end{gathered}}
have no common divisor.

To see this, let us first assume that $\xi, \eta$ are relatively prime. Then every common divisor of $\alpha, \beta$ necessarily divides $n$, as we see by solving \Go{\Here-e-3-29-3}{(3)}:
\Weq{e-3-29-4}{4}{\begin{gathered} n\xi = b\alpha - a\beta\\ n\eta = \partial\alpha - c\beta. \end{gathered}}
So we choose $\xi$ \emph{not divisible} by any of the primes that divide both $a$ and $b$; for every other prime dividing $n$, we choose $\xi$ \emph{divisible} and $\eta$ \emph{not divisible} by it. If we also choose $\xi, \eta$ relatively prime, which is always possible, then $\alpha$ and $\beta$ have no common divisor. We then determine $\gamma, \delta$ so that
\[\alpha\delta - \beta\gamma = 1.\]

Then \Go{\Here-e-3-29-3}{(3)} also gives
\[(a\delta - b\gamma)\eta - (c\delta - \partial\gamma)\xi = 1,\]
and we get the following composition, as is easy to see using \Go{\Here-e-3-29-4}{(4)}:
\Weq{e-3-29-5}{5}{
.}

So if we call
\Weq{}{6}{%
}
the \Example{67}\emph{principal transformation} of degree $n$, we have proved \emph{that all transformations of degree $n$ can be formed by composing a multiplication, a principal transformation, and linear transformations.}

\NFolio{3}{101}From the composition
\Weq{}{7}{%
}
we can go further and conclude \emph{that every transformation of degree $n$ can be composed of transformations of prime degree.} If we split $n = pq$ into two factors $p$ and $q$ that are relatively prime, and determine the numbers $\beta, \delta$ from
\[p\delta - q\beta = 1,\]
we get the composition
\[%
,\]
which shows that we can use any of these transformations $%
$ instead of the principal transformation to derive all the others.

\WSec{3}{30}{The linear fundamental transformations.}{The linear fundamental transformations.}
The whole group $\mathfrak{L}$ of linear transformations can be generated by repeated use of two of them, which we call the \emph{linear fundamental transformations}.

If
\[L = %
, \quad \alpha\delta - \beta\gamma = 1\]
is any linear transformation, then
\Weq{}{1}{%
,}
and since the identity transformation is the identity element of the group $\mathfrak{L}$\Sic{3x505},
\[L^{-1} = %
\]
is the \emph{transformation inverse to $L$}.

We denote by the power $L^{\pm m}$ what we get by repeating $L$ or $L^{-1}$ $m$ times, and we shall now show that every substitution $L$ of the group $\mathfrak{L}$ can be composed from powers of the \emph{fundamental transformations}
\Weq{}{2}{A = %
.}
\NFolio{3}{102}First we have
\Weq{}{3}{A^{-1} = %
}
(for every positive or negative integer $\lambda$) and
\Weq{}{4}{B^{-1} = %
, \quad B^3 = B^{-1}.}

We also set
\Weq{}{5}{C = %
,}
so $C$ can be derived from $A$ and $B$.

Now let $L = %
$ be any linear transformation. From it we form the sequence
\[L' = LA^\lambda, \quad L'' = L'C^{\lambda'}, \quad L''' = L''A^{\lambda''}, \quad L'''' = L'''C^{\lambda'''},\]
in which the first and second matrix elements are formed as follows:
\[\begin{gathered}
\alpha' = \alpha + \lambda\beta, \quad \beta'' = \beta' - \lambda'\alpha', \quad \alpha''' = \alpha'' + \lambda''\beta'',\\
\beta'''' = \beta''' - \lambda'''\alpha''', \dots.
\end{gathered}\]
We can choose $\lambda,\Br  \lambda',\Br  \lambda'',\Br  \lambda''',\Br  \dots$ so that, in absolute value,
\[\alpha' \leqq \tfrac{1}{2}\beta, \quad \beta'' \leqq \tfrac{1}{2}\alpha', \quad \alpha''' \leqq \tfrac{1}{2}\beta'', \quad \beta'''' \leqq \tfrac{1}{2}\alpha''' \dots,\]
as long as none of these numbers vanishes. The numbers
\[\beta, \alpha', \beta'', \alpha''', \beta'''', \dots\]
thus form a sequence decreasing in absolute value, and after finitely many compositions of this kind one of the numbers in the sequence must vanish.

If $\beta^{(\nu)} = 0$, then
\[L^{(\nu)} = \begin{pmatrix}\pm 1, & 0\\\gamma^{(\nu)}, & \pm 1\end{pmatrix} = \begin{pmatrix}\pm 1, & 0\\0, & \pm 1\end{pmatrix} A^{\pm\gamma^{(\nu)}},\]
and if $\alpha^{(\nu)} = 0$, then
\[L^{(\nu)} = \begin{pmatrix}0, & \pm 1\\\mp 1, & \delta^{(\nu)}\end{pmatrix} = A^{\pm\delta^{(\nu)}} B^{\pm 1};
\Sic{3x506}\]
and since
\[\begin{gathered}
L = L'A^{-\lambda} = L''C^{-\lambda'}A^{-\lambda}\\
= L'''A^{-\lambda''}C^{-\lambda'}A^{-\lambda} = L''''C^{-\lambda'''}A^{-\lambda''}C^{-\lambda'}A^{-\lambda}, \dots,
\end{gathered}\]
the theorem is proved.

\NextFolio{3}{103}\WSec{3}{31}{The linear fundamental transformations of the $\vartheta$-functions.}{The linear fundamental transformations of the ϑ-functions.}
In applying this to the transformation of the $\Theta$-functions [\Go{\Here-e-3-27-12}{\S~27, (12)}], we first consider the transformed modulus
\[\omega' = \dfrac{c + \partial\omega}{a + b\omega}.\]
It does not change when the four transformation numbers are given a common factor $m$. The transformation is called \emph{proper} if $a, b, c, \partial$ have no common factor.

The transformed argument
\[u' = \dfrac{nu}{a + b\omega}\]
becomes $mu'$ if $a, b, c, \partial$ are replaced by $ma, mb, mc, m\partial$, and hence $n$ by $m^2n$. The multiplication $\begin{pmatrix}m, & 0\\0, & m\end{pmatrix}$ leaves the modulus $\omega$ unchanged and takes $u$ to $mu$.

By the results of the preceding two sections, the whole system of proper transformations can be derived by repeated application of the three transformations
\[\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}, \quad \begin{pmatrix}0, & 1\\-1, & 0\end{pmatrix}, \quad \begin{pmatrix}n, & 0\\0, & 1\end{pmatrix},\]
so we first consider the linear fundamental transformations of the $\vartheta$-functions.

I. $\begin{pmatrix}1, & 0\\1, & 1\end{pmatrix}$ or $(\omega, \omega + 1)$.

By \Go{\Here-e-3-27-11}{\S~27, (11)}, \Go{\Here-e-3-27-12}{(12)}, we have
\Weq{e-3-31-1}{1}{\vartheta_{11}(u, \omega + 1) = A\vartheta_{11}(u, \omega),}
where $A$ is independent of $u$. If we replace $u$ by
\[u + \tfrac{1}{2}, \quad u + \tfrac{\omega}{2}, \quad u + \tfrac{1+\omega}{2},\]
the formulas of \Go{\Here-e-3-21-8}{\S~21, (8)} give
\Weq{}{2}{\vartheta_{10}(u, \omega + 1) = A\vartheta_{10}(u, \omega),}
\Weq{e-3-31-3}{3}{\Tight e^{\frac{\pi i}{4}}\vartheta_{00}(u, \omega + 1) = A\vartheta_{01}(u, \omega),}
\Weq{e-3-31-4}{4}{\Tight e^{\frac{\pi i}{4}}\vartheta_{01}(u, \omega + 1) = A\vartheta_{00}(u, \omega).}

\NFolio{3}{104}To find the constant $A$ we use a device we shall often use later: we differentiate \Go{\Here-e-3-31-1}{(1)}, set $u = 0$, and then use formula \Go{\Here-e-3-23-5}{(5) of \S~23} on both sides,
\Weq{}{5}{\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{10}\,\vartheta_{01}.}
It follows that
\[A^2 = e^{\frac{\pi i}{2}}, \quad A = e^{\frac{\pi i}{4}}.\]
That $A$ takes the positive sign follows from either of formulas \Go{\Here-e-3-31-3}{(3)}, \Go{\Here-e-3-31-4}{(4)} and the concluding remark of \Go{\Here-s-3-25}{\S~25}, on letting $\omega$ tend to infinity.

We thus get
\Weq{e-3-31-6}{6}{\begin{aligned}
\vartheta_{11}(u, \omega+1) &= e^{\frac{\pi i}{4}}\vartheta_{11}(u) \\
\vartheta_{10}(u, \omega+1) &= e^{\frac{\pi i}{4}}\vartheta_{10}(u) \\
\vartheta_{01}(u, \omega+1) &= \vartheta_{00}(u) \\
\vartheta_{00}(u, \omega+1) &= \vartheta_{01}(u).
\end{aligned}}
II. $\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}$ or $\left(\omega, \dfrac{-1}{\omega}\right)$.

Again by \Go{\Here-e-3-27-12}{\S~27, (12)}, we have
\Weq{}{7}{e^{-\frac{\pi i u^2}{\omega}}\vartheta_{11}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = A\vartheta_{11}(u, \omega),}
and on increasing $u$ by $\dfrac{1}{2}$, $\dfrac{\omega}{2}$, $\dfrac{1+\omega}{2}$ we get
\Weq{}{8}{e^{-\frac{\pi i u^2}{\omega}}\vartheta_{01}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{10}(u, \omega),}
\Weq{}{9}{\Tight e^{-\frac{\pi i u^2}{\omega}}\vartheta_{10}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{01}(u, \omega),}
\Weq{}{10}{\Tight e^{-\frac{\pi i u^2}{\omega}}\vartheta_{00}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) = iA\vartheta_{00}(u, \omega),}
from which we find, as above,
\[A = \pm i\sqrt{-i\omega}.\]

By taking $u = 0$ and a purely imaginary $\omega$ we see that if $\sqrt{-i\omega}$ is taken so that its \emph{real part is positive}, we must take the lower sign, and we therefore get:
\Weq{e-3-31-11}{11}{\Folio{3}{105}\begin{aligned}
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{11}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= -i\sqrt{-i\omega}\,\vartheta_{11}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{01}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{10}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{10}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{01}(u), \\
e^{-\frac{\pi i u^2}{\omega}}\vartheta_{00}\left(\frac{u}{\omega}, -\frac{1}{\omega}\right) &= \sqrt{-i\omega}\,\vartheta_{00}(u).
\end{aligned}}

\WSec{3}{32}{The principal transformations of the second order of the $\vartheta$-functions.}{The principal transformations of the second order of the ϑ-functions.}
By \Go{\Here-e-3-27-11}{\S~27, (11)}, the two principal transformations of the $n$th order
\[\begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}, \quad \begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\]
take the characteristic $(g_1, g_2)$ to
\[(ng_1, g_2), \quad (g_1, ng_2);\]
that is, for odd $n$ the characteristic stays unchanged, whereas for even $n$ it becomes
\Weq{}{1}{(0, g_2) \text{ or } (g_1, 0).}

Since a transformation of even degree thus behaves quite differently from one of odd degree, we first consider the case $n = 2$. The first principal transformation of degree two is called the Landen transformation and the second the Gauss transformation.

By \Go{\Here-e-3-27-12}{\S~27, (12)},
\Weq{}{2}{\begin{aligned}
\vartheta_{g_1, g_2}\left(u, \frac{\omega}{2}\right) &= \Theta_{g_1, 0}(u, \omega) \\
\vartheta_{g_1, g_2}(2u, 2\omega) &= \Theta_{0, g_2}(u, \omega)
\end{aligned}}
are $\Theta$-functions of the second order in $u, \omega$ and can be represented as in \Go{\Here-s-3-21}{\S~21}.

First we get the following two pairs of formulas, in which $A, B$ are independent of $u$:
\Weq{}{3}{\begin{aligned}
A\vartheta_{11}\left(u, \frac{\omega}{2}\right) &= \vartheta_{01}(u, \omega)\vartheta_{11}(u, \omega), \\
A\vartheta_{10}\left(u, \frac{\omega}{2}\right) &= \vartheta_{00}(u, \omega)\vartheta_{10}(u, \omega),
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
B\vartheta_{11}(2u, 2\omega) &= \vartheta_{10}(u, \omega)\vartheta_{11}(u, \omega), \\
B\vartheta_{01}(2u, 2\omega) &= \vartheta_{00}(u, \omega)\vartheta_{01}(u, \omega),
\end{aligned}}
\NFolio{3}{106}the second formula in each pair following from the first by increasing the argument by half a period.

Setting $u = 0$ in these equations gives
\Weq{e-3-32-5}{5}{\begin{aligned}
A\vartheta'_{11}\left(0, \frac{\omega}{2}\right) &= \vartheta_{01}\vartheta'_{11}, & 2B\vartheta'_{11}(0, 2\omega) &= \vartheta_{10}\vartheta'_{11}, \\
A\vartheta_{10}\left(0, \frac{\omega}{2}\right) &= \vartheta_{00}\vartheta_{10}, & B\vartheta_{01}(0, 2\omega) &= \vartheta_{00}\vartheta_{01},
\end{aligned}}
from which, by division and using the relation
\[\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{10}\,\vartheta_{01},
\Sic{3x507}\]
we get
\Weq{e-3-32-6}{6}{\vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{01}\left(0, \frac{\omega}{2}\right) = \vartheta_{01}^2,}
\Weq{e-3-32-7}{7}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{10}(0, 2\omega) = \vartheta_{10}^2;}
and if in \Go{\Here-e-3-32-6}{(6)} we replace $\omega$ by $2\omega$, and in \Go{\Here-e-3-32-7}{(7)} by $\omega{:}2$, we get
\Weq{e-3-32-8}{8}{\vartheta_{01}(0, 2\omega)^2 = \vartheta_{00}\vartheta_{01},}
\Weq{e-3-32-9}{9}{\Tight \vartheta_{10}\left(0, \frac{\omega}{2}\right)^2 = 2\vartheta_{00}\vartheta_{10}.}

By \Go{\Here-e-3-32-8}{(8)} and \Go{\Here-e-3-32-9}{(9)}, the second equations in \Go{\Here-e-3-32-5}{(5)} give
\[2A = \vartheta_{10}\left(0, \frac{\omega}{2}\right), \quad B = \vartheta_{01}(0, 2\omega),\]
so we get for the \emph{Gauss transformation}:
\Weq{e-3-32-10}{10}{\begin{aligned}
\vartheta_{10}\left(0, \frac{\omega}{2}\right)\vartheta_{11}\left(u, \frac{\omega}{2}\right) &= 2\vartheta_{01}(u, \omega)\vartheta_{11}(u, \omega), \\
\vartheta_{10}\left(0, \frac{\omega}{2}\right)\vartheta_{10}\left(u, \frac{\omega}{2}\right) &= 2\vartheta_{00}(u, \omega)\vartheta_{10}(u, \omega),
\end{aligned}}
and for the \emph{Landen transformation}:
\Weq{e-3-32-11}{11}{\begin{aligned}
\vartheta_{01}(0, 2\omega)\vartheta_{11}(2u, 2\omega) &= \vartheta_{10}(u, \omega)\vartheta_{11}(u, \omega), \\
\vartheta_{01}(0, 2\omega)\vartheta_{01}(2u, 2\omega) &= \vartheta_{00}(u, \omega)\vartheta_{01}(u, \omega).
\end{aligned}}

For each of the two transformations there are still two $\vartheta$-functions to express. We can derive these expressions from \Go{\Here-e-3-32-10}{(10)}, \Go{\Here-e-3-32-11}{(11)} using \Go{\Here-e-3-21-13}{\S~21, (13)}, but we can also get them directly as follows. The functions
\Weq{e-3-32-12}{12}{\vartheta_{01}\left(u, \frac{\omega}{2}\right), \quad \vartheta_{10}(2u, 2\omega)}
vanish for
\[u = \frac{\omega}{4}, \quad u = \frac{1}{4}.\]

\NFolio{3}{107}On the other hand, formulas \Go{\Here-e-3-21-8}{(8) of \S~21}, on setting $v = -\dfrac{\omega}{4}$ and $= -\dfrac{1}{4}$ there, give
\[\begin{aligned}
\vartheta_{11}\left(\frac{\omega}{4}\right) &= i\vartheta_{01}\left(\frac{\omega}{4}\right) \\
\vartheta_{11}\left(\frac{1}{4}\right) &= \vartheta_{10}\left(\frac{1}{4}\right);
\end{aligned}\]
hence the two functions \Go{\Here-e-3-32-12}{(12)}, which can be expressed linearly in terms of two squares of $\vartheta$-functions, agree, apart from constant factors, with
\[\vartheta_{01}^2(u) + \vartheta_{11}^2(u), \quad \vartheta_{10}^2(u) - \vartheta_{11}^2(u).\]

The constant factors follow at once from relations \Go{\Here-e-3-32-6}{(6)}, \Go{\Here-e-3-32-7}{(7)} on setting $u = 0$:
\Weq{e-3-32-13}{13}{\vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{01}\left(u, \frac{\omega}{2}\right) = \vartheta_{01}^2(u) + \vartheta_{11}^2(u),}
\Weq{e-3-32-14}{14}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{10}(2u, 2\omega) = \vartheta_{10}^2(u) - \vartheta_{11}^2(u).}

From these we get the last two formulas by replacing $u$ by $u + \dfrac{1}{2}$ and $u + \dfrac{\omega}{2}$ [or by the same method as for \Go{\Here-e-3-32-13}{(13)}, \Go{\Here-e-3-32-14}{(14)}]:
\Weq{}{15}{\vartheta_{00}\left(0, \frac{\omega}{2}\right)\vartheta_{00}\left(u, \frac{\omega}{2}\right) = \vartheta_{00}^2(u) + \vartheta_{10}^2(u),}
\Weq{}{16}{\Tight 2\vartheta_{00}(0, 2\omega)\vartheta_{00}(2u, 2\omega) = \vartheta_{00}^2(u) + \vartheta_{01}^2(u).}

From these formulas we can derive a variety of relations among the values of the $\vartheta$-functions at zero. We give only the following three, the first two coming from \Go{\Here-e-3-32-8}{(8)}, \Go{\Here-e-3-32-9}{(9)}, and the last from the first equation in \Go{\Here-e-3-32-11}{(11)}, if we replace $\omega$ by $\omega{:}2$, set $u = 1/4$, and use the fact that $\vartheta_{11}(1/4) = \vartheta_{10}(1/4)$:
\Weq{e-3-32-17}{17}{\begin{aligned}
\sqrt{\vartheta_{00}\vartheta_{01}} &= \vartheta_{01}(0, 2\omega), \\
\sqrt{\vartheta_{00}\vartheta_{10}} &= \frac{1}{\sqrt{2}}\vartheta_{10}\left(0, \frac{\omega}{2}\right), \\
\sqrt{\vartheta_{01}\vartheta_{10}} &= \vartheta_{10}\left(\frac{1}{4}, \frac{\omega}{2}\right).
\end{aligned}}

These formulas are of interest because they express the square roots as single-valued functions of $\omega$.

\NFolio{3}{108}We make one more use of the transformation of the second order, to prove a formula needed for the transformation of odd order.

We replace $\omega$ by $2\omega$ in the second equation of \Go{\Here-e-3-32-10}{(10)}, so that
\[2\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega) = \vartheta_{10}\vartheta_{10}(u).\]

We multiply the second equation in \Go{\Here-e-3-32-11}{(11)} by this and get
\[2\vartheta_{01}(0,\,2\omega)\vartheta_{01}(2u,\,2\omega)\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega)
= \vartheta_{10}\vartheta_{10}(u)\vartheta_{00}(u)\vartheta_{01}(u).\]

We divide this by the product of the two equations \Go{\Here-e-3-32-7}{(7)}, \Go{\Here-e-3-32-8}{(8)}:
\[2\vartheta_{00}(0,\,2\omega)\vartheta_{10}(0,\,2\omega)\vartheta_{01}(0,\,2\omega)^2 = \vartheta_{10}^2\vartheta_{00}\vartheta_{01},\]
and get
\Weq{e-3-32-18}{18}{\dfrac{\vartheta_{00}(u,\,2\omega)\vartheta_{10}(u,\,2\omega)\vartheta_{01}(2u,\,2\omega)}{\vartheta_{00}(0,\,2\omega)\vartheta_{10}(0,\,2\omega)\vartheta_{01}(0,\,2\omega)} = \dfrac{\vartheta_{00}(u)\vartheta_{10}(u)\vartheta_{01}(u)}{\vartheta_{00}\vartheta_{10}\vartheta_{01}}.}

Now if $n$ is any \emph{odd} integer, the function
\[\vartheta_{01}\left(\frac{\nu}{n}\right)\]
stays unchanged when $\nu$ is increased by a multiple of $n$, and consequently the product
\[\prod\limits^{\nu}\ \vartheta_{01}\left(\frac{\nu}{n}\right),\]
taken over a complete system of residues modulo $n$, is independent of the particular choice of that system of residues. Hence, since $2\nu$ runs through such a system of residues along with $\nu$,
\Weq{e-3-32-19}{19}{\prod\limits_{1,\,n-1}^{\nu} \vartheta_{01}\left(\frac{\nu}{n}\right) = \prod\limits_{1,\,n-1}^{\nu} \vartheta_{01}\left(\frac{2\nu}{n}\right).}

So if we set $u = \nu:n$ in \Go{\Here-e-3-32-18}{(18)}, form the product, and use formula \Go{\Here-e-3-32-19}{(19)} in the last factor on the left-hand side, we find that the product
\Weq{e-3-32-20}{20}{\dfrac{\displaystyle\prod\limits_{1,\,n-1}^{\nu} \vartheta_{00}\left(\dfrac{\nu}{n}\right)\vartheta_{10}\left(\dfrac{\nu}{n}\right)\vartheta_{01}\left(\dfrac{\nu}{n}\right)}{\vartheta_{00}^{n-1}\vartheta_{10}^{n-1}\vartheta_{01}^{n-1}}}
stays unchanged when $\omega$ is replaced by $2\omega$.

\NFolio{3}{109}The values of $\nu$ occurring in \Go{\Here-e-3-32-20}{(20)} can be paired as follows:
\[\nu,\ n-\nu, \qquad \nu = 1,\ 2,\ \cdots\ \frac{n-1}{2}.\]
And since
\[\begin{aligned}
\vartheta_{00}\left(\frac{\nu}{n}\right) &= \vartheta_{00}\left(\frac{n-\nu}{n}\right), \quad \vartheta_{10}\left(\frac{\nu}{n}\right) = -\vartheta_{10}\left(\frac{n-\nu}{n}\right), \\
\vartheta_{01}\left(\frac{\nu}{n}\right) &= \vartheta_{01}\left(\frac{n-\nu}{n}\right),
\end{aligned}\]
\Go{\Here-e-3-32-20}{(20)} agrees, up to sign, with the square of
\Weq{e-3-32-21}{21}{\dfrac{\displaystyle\prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\dfrac{\nu}{n}\right)\vartheta_{10}\left(\dfrac{\nu}{n}\right)\vartheta_{01}\left(\dfrac{\nu}{n}\right)}{\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}}.}

This last quotient is a continuous, nonzero function of $\omega$ as long as the imaginary part of $\omega$ is positive. So it too stays unchanged when $\omega$ is replaced by $2\omega$, and hence by $4\omega$, $8\omega$, $\ldots$. We can find its value by letting the imaginary part of $\omega$ tend to infinity, so that $q=0$. But for $q=0$ we have (by \Go{\Here-s-3-25}{\S~25})
\[\vartheta_{00}(v) = 1, \quad \vartheta_{01}(v) = 1, \quad \frac{\vartheta_{10}(v)}{\vartheta_{10}} = \cos\pi v,\]
and hence the value of \Go{\Here-e-3-32-21}{(21)} is
\Weq{}{22}{\prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{\nu\pi}{n}.}

Since $\nu\pi/n$ is less than $\frac{1}{2}\pi$ here, this product has a \emph{positive value}. But
\[\cos\frac{\nu\pi}{n} = -\cos\frac{(n-\nu)\pi}{n},\]
and by Vol.~I, \Go{\Here-s-1-137}{\S~144},
\[2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \cos\frac{\nu\pi}{n} = 1.\]

This proves the formula
\Weq{e-3-32-23}{23}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n}\right)\vartheta_{10}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}\right) = \vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

\NFolio{3}{110}Using the formula in Vol.~I, \Go{\Here-s-1-138}{\S~145}, (3), we can give this relation the further form
\Weq{e-3-32-24}{24}{2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{2\nu}{n}\right)\vartheta_{10}\left(\frac{2\nu}{n}\right)\vartheta_{01}\left(\frac{2\nu}{n}\right) = (-1)^{\frac{n^2-1}{8}} \vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

\WSec{3}{33}{The principal transformations of odd order.}{The principal transformations of odd order.}
The formula we have just proved will help us carry out the transformation of odd order $n$. We first consider the \emph{first principal transformation}. By \Go{\Here-e-3-27-12}{\S~27, (12)},
\Weq{e-3-33-1}{1}{\vartheta_{11}(nu,\,n\omega)}
is a $\Theta_{11}$-function of the $n$th order in $u$ and $\omega$, and it is easy to construct it from its zeros, of which there are $n$ in the period parallelogram. The zeros of \Go{\Here-e-3-33-1}{(1)} are the values
\[u = \frac{\nu + \mu n\omega}{n} = \frac{\nu}{n} + \mu\omega,\]
where $\nu$ and $\mu$ are integers. We get all the incongruent ones by keeping $\mu$ fixed and letting $\nu$ run through a complete system of residues modulo $n$. We choose the system of residues
\[0,\ \pm 1,\ \pm 2,\ \ldots,\ \pm\frac{(n-1)}{2}\]
and, if $C$ denotes a factor independent of $u$, get
\Weq{e-3-33-2}{2}{C\vartheta_{11}(nu,\,n\omega) = \vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n} + u\right)\vartheta_{11}\left(\frac{\nu}{n} - u\right),}
a formula that by \Go{\Here-e-3-22-4}{\S~22, (4)} can also be expressed in terms of the functions $\vartheta_{11}(u)$, $\vartheta_{01}(u)$ as follows:
\[C\vartheta_{01}^{n-1}\vartheta_{11}(nu,\,n\omega) = \vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \left[\vartheta_{11}^2\left(\frac{\nu}{n}\right)\vartheta_{01}^2(u) - \vartheta_{01}^2\left(\frac{\nu}{n}\right)\vartheta_{11}^2(u)\right].\]

We replace $u$ by
\[u + \frac{1}{2}, \quad u + \frac{\omega}{2}, \quad u + \frac{1+\omega}{2}\]
\NFolio{3}{111}and get from \Go{\Here-e-3-21-8}{(8) (\S~21}):
\[C\vartheta_{10}(nu,\,n\omega) = \vartheta_{10}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{10}\left(\frac{\nu}{n} + u\right)\vartheta_{10}\left(\frac{\nu}{n} - u\right),\]
\Weq{e-3-33-3}{3}{\Tight C\vartheta_{01}(nu,\,n\omega) = \vartheta_{01}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{01}\left(\frac{\nu}{n} + u\right)\vartheta_{01}\left(\frac{\nu}{n} - u\right),}
\[\Tight C\vartheta_{00}(nu,\,n\omega) = \vartheta_{00}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n} + u\right)\vartheta_{00}\left(\frac{\nu}{n} - u\right).\]

Then for $u = 0$ the formula $\vartheta_{11}' = \pi\vartheta_{00}\vartheta_{01}\vartheta_{10}$ gives
\Weq{}{4}{C \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right) = \sqrt{n}\ \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}\right)\vartheta_{10}\left(\frac{\nu}{n}\right),\Sic{3x508}}
or, using \Go{\Here-e-3-32-23}{(23) of the preceding section},
\Weq{}{5}{C\,2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right) = \sqrt{n}\,\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}}.}

The sign follows from the fact, clear from one of formulas \Go{\Here-e-3-33-3}{(3)}, that $C = 1$ when $q = 0$.

With $C$ thus determined, formulas \Go{\Here-e-3-33-2}{(2)}, \Go{\Here-e-3-33-3}{(3)} can be written as follows:
\Weq{e-3-33-6}{6}{\sqrt{n}\,\vartheta_{11}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{11}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{11}\left(\frac{\nu}{n}+u\right)\vartheta_{11}\left(\frac{\nu}{n}-u\right),}
\Weq{e-3-33-7}{7}{\Tight \sqrt{n}\,\vartheta_{10}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{10}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{10}\left(\frac{\nu}{n}+u\right)\vartheta_{10}\left(\frac{\nu}{n}-u\right),\Sic{3x509}}
\Weq{e-3-33-8}{8}{\Tight \sqrt{n}\,\vartheta_{01}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{01}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{01}\left(\frac{\nu}{n}+u\right)\vartheta_{01}\left(\frac{\nu}{n}-u\right),}
\Weq{e-3-33-9}{9}{\Tight \sqrt{n}\,\vartheta_{00}(nu,\,n\omega)\vartheta_{00}^{\frac{n-1}{2}}\vartheta_{10}^{\frac{n-1}{2}}\vartheta_{01}^{\frac{n-1}{2}} = 2^{\frac{n-1}{2}}\vartheta_{00}(u) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\left(\frac{\nu}{n}\right)\vartheta_{00}\left(\frac{\nu}{n}+u\right)\vartheta_{00}\left(\frac{\nu}{n}-u\right).}

\NextFolio{3}{112}\WSec{3}{34}{The functions $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$.}{The functions η(ω), f(ω), f₁(ω), f₂(ω).}
The functions $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ were already mentioned in \Go{\Here-s-3-24}{\S~24}, where they arose almost of themselves as single-valued functions of $\omega$ in the representation of the $\vartheta$-functions by infinite products, but did not appear in the second representation, by infinite series. A remarkable fact goes with this: many of our formulas, for example \Go{\Here-e-3-32-17}{(17) of \S~32}, which belongs to the transformation of the second order, or formula \Go{\Here-e-3-32-23}{(23) of \S~32}, are easy to verify from the infinite products, but difficult or impossible to verify from the infinite series. That is why we found it of interest to derive these results from the theory of transformations without using either of these expressions. We shall now likewise draw from the same source the functions $\eta(\omega)$, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ and their fundamental properties.

Formula \Go{\Here-e-3-33-6}{(6) of the preceding section} gives, for $n=3$:
\[\sqrt{3}\,\vartheta_{11}(3u,\,3\omega)\,\vartheta_{00}\,\vartheta_{10}\,\vartheta_{01}
= 2\,\vartheta_{11}\!\left(\tfrac{1}{3}\right)\vartheta_{11}(u)\,
\vartheta_{11}\!\left(\tfrac{1}{3}+u\right)\vartheta_{11}\!\left(\tfrac{1}{3}-u\right);\]
and if we differentiate and then set $u=0$, we get by (4)
\[3\sqrt{3}\,\vartheta'_{11}(0,\,3\omega) = 2\pi\,\vartheta_{11}\!\left(\tfrac{1}{3}\right)^3,\]
or, on replacing $\omega$ by $\dfrac{\omega}{3}$,
\[3\sqrt{3}\,\vartheta'_{11} = 2\pi\left[\vartheta_{11}\!\left(\tfrac{1}{3},\,\tfrac{\omega}{3}\right)\right]^3.\]

So if we set
\Weq{e-3-34-1}{1}{\eta(\omega) = \frac{1}{\sqrt{3}}\,\vartheta_{11}\!\left(\frac{1}{3},\,\frac{\omega}{3}\right),}
then, in agreement with the notation in \Go{\Here-e-3-24-9}{\S~24 (9)},
\Weq{e-3-34-2}{2}{\vartheta'_{11} = \pi\,\vartheta_{00}\,\vartheta_{01}\,\vartheta_{10} = 2\pi\,\eta(\omega)^3,}
and from \Go{\Here-e-3-25-4}{\S~25, (4)} we get the series expansion of $\eta(\omega)$:
\Weq{e-3-34-3}{3}{\eta(\omega) = q^{\frac{1}{12}} \sum\limits_{-\infty,\,\infty}^{\nu} (-1)^{\nu}\, q^{3\nu^2+\nu}.}

The function $\eta(\omega)$ is \emph{real} for purely imaginary $\omega$ (real $q$), and for infinitely large $\omega$ (that is, for vanishing $q$) we have
\[q^{-\frac{1}{12}}\,\eta(\omega) = 1.\]

\NFolio{3}{113}Applying the formulas \Go{\Here-e-3-31-6}{\S~31, (6)}, \Go{\Here-e-3-31-11}{(11)} in \Go{\Here-e-3-34-2}{(2)}, we then find for the linear fundamental transformations of $\eta(\omega)$:
\Weq{e-3-34-4}{4}{\eta(\omega+1) = e^{\frac{\pi i}{12}}\eta(\omega),}
\Weq{e-3-34-5}{5}{\Tight \eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\,\eta(\omega).}
The first of these also follows directly from the series representation \Go{\Here-e-3-34-3}{(3)}, whereas the second is not so easy to prove by directly transforming the series.

We turn to the two principal transformations of the second order for the $\eta$-function.

By differentiating \Go{\Here-e-3-32-11}{\S~32, (11)} and setting $u$ equal to zero, we get
\[2\vartheta_{01}(0, 2\omega)\eta(2\omega)^3 = \vartheta_{10}\eta(\omega)^3.\]
So on squaring and applying \Go{\Here-e-3-32-8}{\S~32, (8)}, we have
\[4\vartheta_{00}\vartheta_{10}\vartheta_{01}\eta(2\omega)^6 = \vartheta_{10}^3\eta(\omega)^6,\]
and on using \Go{\Here-e-3-34-2}{(2)} and taking the cube root,
\Weq{e-3-34-6}{6}{2\eta(2\omega)^2 = \vartheta_{10}\eta(\omega).}

If we replace $\omega$ by $\dfrac{\omega}{2}$ in \Go{\Here-e-3-34-6}{(6)}, we get
\[2\eta(\omega)^2 = \vartheta_{10}\left(0, \frac{\omega}{2}\right)\eta\left(\frac{\omega}{2}\right),\]
and on squaring and applying formula \Go{\Here-e-3-32-9}{\S~32 (9)}, we get
\[2\eta(\omega)^4 = \eta\left(\frac{\omega}{2}\right)^2\vartheta_{00}\vartheta_{10}.\]

If we multiply both sides by $\vartheta_{01}$, \Go{\Here-e-3-34-2}{(2)} gives
\Weq{e-3-34-7}{7}{\eta\left(\frac{\omega}{2}\right)^2 = \vartheta_{01}\eta(\omega),}
and on replacing $\omega$ by $\omega+1$ [\Go{\Here-e-3-34-4}{(4)} and \Go{\Here-e-3-31-6}{\S~31, (6)}] we get
\Weq{e-3-34-8}{8}{e^{-\frac{\pi i}{12}}\eta\left(\frac{\omega+1}{2}\right)^2 = \vartheta_{00}\eta(\omega).}

\NFolio{3}{114}This leads us to introduce the three functions:
\Weq{e-3-34-9}{9}{\begin{aligned}
f(\omega) &= \frac{e^{-\frac{\pi i}{24}}\eta\left(\dfrac{\omega+1}{2}\right)}{\eta(\omega)},\\
f_1(\omega) &= \frac{\eta\left(\dfrac{\omega}{2}\right)}{\eta(\omega)},\\
f_2(\omega) &= \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)}.
\end{aligned}}

Then by \Go{\Here-e-3-34-6}{(6)}, \Go{\Here-e-3-34-7}{(7)}, \Go{\Here-e-3-34-8}{(8)} we have
\Weq{e-3-34-10}{10}{\begin{aligned}
\vartheta_{00} &= \eta(\omega)f(\omega)^2,\\
\vartheta_{01} &= \eta(\omega)f_1(\omega)^2,\\
\vartheta_{10} &= \eta(\omega)f_2(\omega)^2,
\end{aligned}}
and it follows from \Go{\Here-e-3-34-8}{(8)} and \Go{\Here-e-3-34-9}{(9)} that for purely imaginary $\omega$, the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ are real and positive. Formula \Go{\Here-e-3-34-10}{(10)} agrees with \Go{\Here-e-3-24-10}{\S~24, (10)}, and the functions $f$, $f_1$, $f_2$ introduced there are the same as these. In turn, \Go{\Here-e-3-34-10}{(10)} readily gives the relations [\Go{\Here-e-3-34-2}{(2)} and \Go{\Here-e-3-21-14}{\S~21 (14)}]:
\Weq{e-3-34-11}{11}{\begin{aligned}
f(\omega)^8 &= f_1(\omega)^8 + f_2(\omega)^8,\\
\sqrt{2} &= f(\omega)f_1(\omega)f_2(\omega).
\end{aligned}}

With these formulas we can use square roots to express any of the three functions $f(\omega)^8$, $f_1(\omega)^8$, $f_2(\omega)^8$ in terms of either of the others. The formula that does this follows from \Go{\Here-e-3-34-11}{(11)}:
\Weq{e-3-34-12}{12}{\begin{aligned}
{[f_1(\omega)^8 - f_2(\omega)^8]^2} &= f(\omega)^{16} - \frac{64}{f(\omega)^8},\\
{[f(\omega)^8+f_2(\omega)^8]^2} &= f_1(\omega)^{16} + \frac{64}{f_1(\omega)^8},\\
{[f(\omega)^8+f_1(\omega)^8]^2} &= f_2(\omega)^{16} + \frac{64}{f_2(\omega)^8}.
\end{aligned}}

For the \emph{linear fundamental transformations} of the functions $f$, we first get from \Go{\Here-e-3-34-4}{(4)} and \Go{\Here-e-3-34-9}{(9)}:
\Weq{e-3-34-13}{13}{\begin{aligned}
f(\omega+1) &= e^{-\frac{\pi i}{24}}f_1(\omega),\\
f_1(\omega+1) &= e^{-\frac{\pi i}{24}}f(\omega),\\
f_2(\omega+1) &= e^{\frac{\pi i}{12}}f_2(\omega).
\end{aligned}}

\NFolio{3}{115}Next, \Go{\Here-e-3-34-5}{(5)} and the last two equations in \Go{\Here-e-3-34-9}{(9)} give
\Weq{e-3-34-14}{14}{f_1\!\left(-\frac{1}{\omega}\right) = f_2(\omega), \qquad f_2\!\left(-\frac{1}{\omega}\right) = f_1(\omega),}
and if we use this in the second equation in \Go{\Here-e-3-34-11}{(11)}, we get
\Weq{e-3-34-15}{15}{f\!\left(-\frac{1}{\omega}\right) = f(\omega).}

For the transformation \emph{of the second order}, the last two equations in \Go{\Here-e-3-34-9}{(9)} give at once
\Weq{e-3-34-16}{16}{f_1(2\,\omega) f_2(\omega) = \sqrt{2},}
and applying \Go{\Here-e-3-34-12}{(12)} to this gives further
\Weq{e-3-34-17}{17}{f_2(\omega)^4\left[f(2\,\omega)^8 + f_2(2\,\omega)^8\right] = 2\left[f(\omega)^8 + f_1(\omega)^8\right].}

If in \Go{\Here-e-3-34-16}{(16)} we put, by \Go{\Here-e-3-34-13}{(13)}, \Go{\Here-e-3-34-14}{(14)},
\[\begin{aligned}
f_1(2\,\omega) &= e^{-\frac{\pi i}{24}} f(2\,\omega - 1),\\
f_2(\omega) &= e^{\frac{\pi i}{24}} f\!\left(1 - \frac{1}{\omega}\right),
\end{aligned}\]
we get
\[f\!\left(1 - \frac{1}{\omega}\right) f(2\,\omega - 1) = \sqrt{2},\]
and on setting $2\,\omega - 1$ equal to a new $\omega$,
\Weq{e-3-34-18}{18}{f(\omega) f\!\left(\frac{\omega - 1}{\omega + 1}\right) = \sqrt{2}.}

If we replace $\omega$ in \Go{\Here-e-3-34-16}{(16)} by $\dfrac{\omega}{2}$ and $\dfrac{\omega+1}{2}$, we get
\Weq{e-3-34-19}{19}{\begin{aligned}
f_1(\omega) f_2\!\left(\frac{\omega}{2}\right) &= \sqrt{2}, \\
f(\omega) f_2\!\left(\frac{\omega + 1}{2}\right) &= e^{\frac{\pi i}{24}} \sqrt{2}.
\end{aligned}}

Finally, for odd $n$, we set down the formulas for the principal transformation of the $n$th order for the functions $\eta$, $f$. For $\eta(n\,\omega)$ it is easy to get, by setting $u = 0$ after differentiating in formulas \Go{\Here-e-3-33-6}{(6) of \S~33} and taking the cube root:
\Weq{e-3-34-20}{20}{\sqrt{n}\,\eta(n\,\omega)\,\eta(\omega)^{\frac{n-3}{2}} = \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{11}\!\left(\frac{\nu}{n}\right).}

\NFolio{3}{116}If we then set $u = 0$ in \Go{\Here-e-3-33-7}{(7)}, \Go{\Here-e-3-33-8}{(8)}, \Go{\Here-e-3-33-9}{(9) of \S~33}, use relations \Go{\Here-e-3-34-10}{(10)} and \Go{\Here-e-3-34-20}{(20)}, and take the square root, we find
\Weq{e-3-34-21}{21}{\begin{aligned}
f(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{00}\!\left(\frac{\nu}{n}\right), \\
f_1(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f_1(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{01}\!\left(\frac{\nu}{n}\right), \\
f_2(n\,\omega)\,\eta(\omega)^{\frac{n-1}{2}} &= f_2(\omega) \prod\limits_{1,\,\frac{n-1}{2}}^{\nu} \vartheta_{10}\!\left(\frac{\nu}{n}\right).
\end{aligned}}

Here the signs follow by taking $q$ to be infinitely small.

\WSec{3}{35}{Weierstrass's $\sigma$-function.}{Weierstrass’s σ-function.}
The general linear substitution
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \alpha\delta - \beta\gamma = 1,\]
applied to the variables $\omega_1$, $\omega_2$, takes every $t$-function to another $t$-function, with a change of characteristic. If $(g_1, g_2)$ is the characteristic of the original function and $(g_1', g_2')$ that of the transformed function, then by \Go{\Here-e-3-27-11}{\S~27, (11)},
\[(g_1, g_2) = (\delta g_1' - \beta g_2' - \beta\delta,\ -\gamma g_1' + \alpha g_2' - \alpha\gamma).\]

If we solve the two linear equations it contains for $g_1'$, $g_2'$ and note that $\alpha\beta(\gamma+\delta+1)$, $\gamma\delta(\alpha+\beta+1)$ are necessarily even integers and that a characteristic does not change when its elements are changed by multiples of 2, we can also write:
\Weq{e-3-35-1}{1}{(g_1', g_2') = (\alpha g_1 + \beta g_2 + \alpha\beta,\ \gamma g_1 + \delta g_2 + \gamma\delta).}

Thus the $\vartheta$-functions, apart from exponential factors, are transformed into one another. It is important, however, to construct a function that is \emph{absolutely invariant} under the linear transformations. Such a function is the $\sigma$-function introduced into the theory by Weierstrass, and we now turn to its definition.

If we apply formula \Go{\Here-e-3-35-1}{(1)} to the four principal characteristics $(0, 0)$, $(0, 1)$, $(1, 0)$, $(1, 1)$, they become, in
\NFolio{3}{117}order, $(\alpha\beta, \gamma\delta)$, $[(\alpha+1)\beta, (\gamma+1)\delta]$, $[\alpha(\beta+1), \gamma(\delta+1)]$, $[(\alpha+1)(\beta+1)-1,\ (\gamma+1)(\delta+1)-1]=(1,1)$\Sic{3x510}. Thus only the last characteristic $(1,1)$ stays unchanged under all linear transformations, since $\alpha$ and $\beta$ cannot both be even, and neither can $\gamma$ and $\delta$. So let $t(u, \omega_1, \omega_2)$ be a $t$-function with characteristic $(1,1)$, which by \Go{\Here-e-3-17-12}{\S~17, (12)} must vanish for $u = 0$.

If
\[(\omega_1', \omega_2') = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} (\omega_1, \omega_2),\]
then by our transformation principle
\[t(u, \omega_1, \omega_2) \quad \text{and} \quad t(u, \omega_1', \omega_2')\]
are related $T$-functions of the first order, and consequently, if $C$, $\lambda$, $\mu$ are quantities independent of $u$,
\Weq{e-3-35-2}{2}{t(u,\omega_1',\omega_2') = C e^{\lambda u^2 + \mu u} t(u,\omega_1,\omega_2).}

By logarithmic differentiation this gives
\Weq{e-3-35-3}{3}{2\lambda u + \mu = \frac{d\log t(u,\omega_1',\omega_2')}{du} - \frac{d\log t(u,\omega_1,\omega_2)}{du}.}
Now if we expand in powers of $u$ by Taylor's theorem, and denote by $t'$, $t''$, $t'''$ the first, second, and third derivatives of $t$ with respect to $u$ at $u = 0$, we have
\[\frac{d\log t(u,\omega_1,\omega_2)}{du} = \frac{1}{u} + \frac{t''}{2t'} + u\left(\frac{t'''}{3t'} - \frac{t''^2}{4t'^2}\right) + \cdots.\]
Comparing this with \Go{\Here-e-3-35-3}{(3)}, we see that $\lambda$ and $\mu$ can be put in the form
\[\begin{aligned}
\lambda &= \varphi(\omega_1',\omega_2') - \varphi(\omega_1,\omega_2),\\
\mu &= \psi(\omega_1',\omega_2') - \psi(\omega_1,\omega_2),
\end{aligned}\]
where
\Weq{}{4}{\varphi(\omega_1,\omega_2) = \frac{t'''}{6t'} - \frac{t''^2}{8t'^2}, \qquad \psi(\omega_1,\omega_2) = \frac{t''}{2t'}.}

If we now also determine the factor $C$ in \Go{\Here-e-3-35-2}{(2)} from the special value $u = 0$, we find
\Weq{}{5}{C = \frac{t'(\omega_1',\omega_2')}{t'(\omega_1,\omega_2)}.}

Formula \Go{\Here-e-3-35-2}{(2)} can therefore be stated as the following theorem:

\emph{The function}
\Weq{e-3-35-6}{6}{\sigma(u,\omega_1,\omega_2) = e^{-u^2\left(\frac{t'''}{6t'} - \frac{t''^2}{8t'^2}\right) - u\,\frac{t''}{2t'}} \frac{t(u,\omega_1,\omega_2)}{t'}}
\NFolio{3}{118}\emph{stays unchanged when $\omega_1$, $\omega_2$ are replaced by $\omega_1'$, $\omega_2'$, that is, when any linear transformation is applied, or in symbols:}
\Weq{e-3-35-7}{7}{\sigma(u,\omega_1',\omega_2') = \sigma(u,\omega_1,\omega_2).}

As a simple calculation shows, the function defined by \Go{\Here-e-3-35-6}{(6)} stays unchanged if we replace $t$ by any related $t$-function.

By assumption the function $t(u)$ has characteristic $(1,1)$, so its zeros are congruent to 0. Thus $t(-u)$ has the same zeros, and hence the same character, as $t(u)$. The two functions therefore differ only by an exponential factor, and by finding a constant factor from $u = 0$ we readily get
\[t(-u) = -e^{2\pi i \mu u} t(u),\]
where $\mu$ is a constant.

If we differentiate this equation twice with respect to $u$ and then set $u = 0$, we get
\[2\pi i \mu = -\frac{t''}{t'},\]
and \Go{\Here-e-3-35-6}{(6)} then shows that the function $\sigma(u)$ satisfies the condition
\Weq{e-3-35-8}{8}{\sigma(-u) = -\sigma(u),}
so it is an \emph{odd} function of $u$.

Since $\sigma(u)$ is a $t$-function of the first order, it satisfies the two conditions
\[\begin{aligned}
\sigma(u+\omega_1) &= c_1 e^{\eta_1(2u+\omega_1)} \sigma(u),\\
\sigma(u+\omega_2) &= c_2 e^{\eta_2(2u+\omega_2)} \sigma(u),
\end{aligned}\]
where $c_1$, $c_2$, $\eta_1$, $\eta_2$ are constants. The function $\sigma(u)$ vanishes for $u = 0$ but not for $u = \frac{1}{2}\omega_1$, $u = \frac{1}{2}\omega_2$, so if we put $u = -\frac{1}{2}\omega_1$, $-\frac{1}{2}\omega_2$ in the preceding formulas, we get $c_1 = -1$, $c_2 = -1$ by \Go{\Here-e-3-35-8}{(8)}, and hence the formulas
\Weq{e-3-35-9}{9}{\begin{aligned}
\sigma(u+\omega_1) &= -e^{\eta_1(2u+\omega_1)} \sigma(u), \\
\sigma(u+\omega_2) &= -e^{\eta_2(2u+\omega_2)} \sigma(u).
\end{aligned}}
The quantities $\eta_1$, $\eta_2$ thus introduced are functions of $\omega_1$, $\omega_2$ and, by the relation \Go{\Here-e-3-17-10}{\S~17, (10)} (in which we replace $\pi i a_1$, $\pi i a_2$, $m$ by $-\eta_1$, $-\eta_2$, $1$), satisfy the equation
\Weq{e-3-35-10}{10}{\eta_1 \omega_2 - \eta_2 \omega_1 = \pi i.}

\NFolio{3}{119}By applying \Go{\Here-e-3-35-9}{(9)} repeatedly we find that, for integers $a$, $b$ [cf. \Go{\Here-e-3-17-16}{\S~17, (16)}],
\Weq{e-3-35-11}{11}{\sigma(u+a\omega_1+b\omega_2) = (-1)^{a+b+ab}\,e^{(a\eta_1+b\eta_2)(2u+a\omega_1+b\omega_2)}\,\sigma(u).}

If we expand the function $\sigma(u)$ as given by formula \Go{\Here-e-3-35-6}{(6)} in powers of $u$, we find that not only the second but also the third power of $u$ is absent from the expansion, so that
\Weq{e-3-35-12}{12}{\sigma(0)=0,\quad \sigma'(0)=1,\quad \sigma''(0)=0,\quad \sigma'''(0)=0.}

When a linear substitution
\Weq{e-3-35-13}{13}{(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2)}
is applied to $\omega_1$, $\omega_2$, the quantities $\eta_1$, $\eta_2$ undergo the corresponding substitution
\Weq{e-3-35-14}{14}{(\eta_1', \eta_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\eta_1, \eta_2),}
as follows at once from relations \Go{\Here-e-3-35-7}{(7)} and \Go{\Here-e-3-35-11}{(11)}.

Logarithmically differentiating formulas \Go{\Here-e-3-35-9}{(9)} with respect to $u$ gives
\Weq{}{15}{\begin{aligned}
\frac{\sigma'(u+\omega_1)}{\sigma(u+\omega_1)} &= \frac{\sigma'(u)}{\sigma(u)} + 2\eta_1,\\
\frac{\sigma'(u+\omega_2)}{\sigma(u+\omega_2)} &= \frac{\sigma'(u)}{\sigma(u)} + 2\eta_2.
\end{aligned}}
Then, if we set $u=-\dfrac{\omega_1}{2}$ in the first and $u=-\dfrac{\omega_2}{2}$ in the second, and note that $\sigma(u)$ is odd and consequently $\sigma'(u)$ is even, we get:
\Weq{e-3-35-16}{16}{\eta_1 = \frac{\sigma'\left(\dfrac{\omega_1}{2}\right)}{\sigma\left(\dfrac{\omega_1}{2}\right)},\quad \eta_2 = \frac{\sigma'\left(\dfrac{\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_2}{2}\right)}.}

\WSec{3}{36}{The functions $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$.}{The functions σ₀₀, σ₀₁, σ₁₀.}
It only remains for us to get the analogous results for the other characteristics. We start from the following observation. If $x_1, x_2$; $y_1, y_2$ are any two pairs of quantities transformed into $x_1', x_2'$; $y_1', y_2'$ by the same linear substitution $S$, so that
\[\Folio{3}{120}(x_1', x_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(x_1, x_2); \quad (y_1', y_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(y_1, y_2),\]
then we also have
\[x_1 y_2 - x_2 y_1 = x_1' y_2' - x_2' y_1',\]
as follows by multiplying the determinants. Thus, whatever $x_1, x_2$ may be, we have by \Go{\Here-e-3-35-7}{(7), \S~35}:
\Weq{}{1}{\sigma(u + x_2\omega_1 - x_1\omega_2,\ \omega_1, \omega_2) = \sigma(u + x_2'\omega_1' - x_1'\omega_2',\ \omega_1', \omega_2').}

By formula \Go{\Here-e-3-35-11}{(11) of the preceding section}, this function changes when $x_1, x_2$ are changed by integers. But we can avoid this change by considering instead the function
\[e^{-2(\eta_1 x_2 - \eta_2 x_1)u}\, \frac{\sigma(u + x_2\omega_1 - x_1\omega_2)}{\sigma(x_2\omega_1 - x_1\omega_2)},\]
which for the moment we shall denote by $\sigma(u, x_1, x_2, \omega_1, \omega_2)$. This function satisfies the conditions
\Weq{e-3-36-2}{2}{\sigma(u, x_1', x_2', \omega_1', \omega_2') = \sigma(u, x_1, x_2, \omega_1, \omega_2),}
\Weq{}{3}{\Tight \begin{aligned}
\sigma(u, x_1+1, x_2, \omega_1, \omega_2) &= \sigma(u, x_1, x_2, \omega_1, \omega_2),\\
\sigma(u, x_1, x_2+1, \omega_1, \omega_2) &= \sigma(u, x_1, x_2, \omega_1, \omega_2),
\end{aligned}}
\Weq{e-3-36-4}{4}{\Tight \begin{aligned}
\sigma(u+\omega_1) &= -e^{-2\pi i x_1}\,e^{\eta_1(2u+\omega_1)}\,\sigma(u),\\
\sigma(u+\omega_2) &= -e^{-2\pi i x_2}\,e^{\eta_2(2u+\omega_2)}\,\sigma(u),
\end{aligned}}
\emph{and so stays unchanged when $x_1$ and $x_2$ are changed by integers.}

Returning now to the principal characteristics, we set $(x_1, x_2) = \left(-\dfrac{1}{2}, \dfrac{1}{2}\right), \left(0, \dfrac{1}{2}\right), \left(-\dfrac{1}{2}, 0\right)$ and so get the following three functions:
\Weq{e-3-36-5}{5}{\begin{aligned}
\sigma_{00}(u) &= \sigma\left(u, -\frac{1}{2}, \frac{1}{2}, \omega_1, \omega_2\right) = e^{-(\eta_1+\eta_2)u}\,\frac{\sigma\left(u+\dfrac{\omega_1+\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_1+\omega_2}{2}\right)},\\
\sigma_{10}(u) &= \sigma\left(u, 0, \frac{1}{2}, \omega_1, \omega_2\right) = e^{-\eta_1 u}\,\frac{\sigma\left(u+\dfrac{\omega_1}{2}\right)}{\sigma\left(\dfrac{\omega_1}{2}\right)},\\
\sigma_{01}(u) &= \sigma\left(u, -\frac{1}{2}, 0, \omega_1, \omega_2\right) = e^{-\eta_2 u}\,\frac{\sigma\left(u+\dfrac{\omega_2}{2}\right)}{\sigma\left(\dfrac{\omega_2}{2}\right)},
\end{aligned}}
\NFolio{3}{121}and we may similarly denote the function $\sigma(u)$ itself by $\sigma_{11}(u)$.

For these functions \Go{\Here-e-3-36-4}{(4)} gives the characteristic period equations
\Weq{}{6}{\begin{aligned}
\sigma_{g_1,g_2}(u+\omega_1) &= (-1)^{g_1}\,e^{\eta_1(2u+\omega_1)}\,\sigma_{g_1,g_2}(u),\\
\sigma_{g_1,g_2}(u+\omega_2) &= (-1)^{g_2}\,e^{\eta_2(2u+\omega_2)}\,\sigma_{g_1,g_2}(u),\\
\sigma_{g_1,g_2}(u+a\omega_1+b\omega_2) &= (-1)^{g_1 a+g_2 b+ab}\,e^{(a\eta_1+b\eta_2)(2u+a\omega_1+b\omega_2)}\,\sigma_{g_1,g_2}(u).
\end{aligned}}

A linear transformation permutes the three functions $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ among themselves, as formula \Go{\Here-e-3-36-2}{(2)} shows [or \Go{\Here-e-3-35-1}{\S~35, (1)}]. According to this permutation the linear transformations fall into six \emph{classes}, the first of which includes all the transformations that leave the functions $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ unchanged. These are characterized by $\alpha, \delta$ being odd and $\beta, \gamma$ even, which we write briefly as
\[\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{2}.\]

The six classes of linear transformations can thus be characterized as follows:
\Weq{e-3-36-7}{7}{\begin{aligned}
&\text{I.}\quad \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{2}\quad (00, 01, 10),\\
&\text{II.}\quad \text{\dito} \equiv \begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix} \quad \text{\dito}\quad (00, 10, 01),\\
&\text{III.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 1\\ -1, & 0\end{pmatrix} \quad \text{\dito}\quad (10, 00, 01),\\
&\text{IV.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix} \quad \text{\dito}\quad (10, 01, 00),\\
&\text{V.}\quad \text{\dito} \equiv \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix} \quad \text{\dito}\quad (01, 00, 10),\\
&\text{VI.}\quad \text{\dito} \equiv \begin{pmatrix}0, & 1\\ -1, & 1\end{pmatrix} \quad \text{\dito}\quad (01, 10, 00),
\end{aligned}}
where the last column gives, in each case, the permutation of the characteristics 00, 01, 10.

The transformations of the first class form a group $\mathfrak{A}$ contained in the group of \emph{all} linear substitutions, and hence a divisor of the group $\mathfrak{L}$ (\Go{\Here-s-3-28}{\S~28}). If we set
\[\Folio{3}{122}\alpha_1 = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}, \quad \alpha_2 = \begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}, \quad \alpha_3 = \begin{pmatrix}1, & 1\\ -1, & 0\end{pmatrix},\]
\[\Tight \alpha_4 = \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix}, \quad \alpha_5 = \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix}, \quad \alpha_6 = \begin{pmatrix}0, & 1\\ -1, & 1\end{pmatrix},\]
then $\alpha_1\mathfrak{A},\Br  \alpha_2\mathfrak{A},\Br  \alpha_3\mathfrak{A},\Br  \alpha_4\mathfrak{A},\Br  \alpha_5\mathfrak{A},\Br  \alpha_6\mathfrak{A}$ are the cosets of $\mathfrak{A}$, and we have
\[\mathfrak{L} = \alpha_1\mathfrak{A} + \alpha_2\mathfrak{A} + \alpha_3\mathfrak{A} + \alpha_4\mathfrak{A} + \alpha_5\mathfrak{A} + \alpha_6\mathfrak{A};\]
thus $\mathfrak{A}$ is a divisor of $\mathfrak{L}$ of finite index 6:
\[(\mathfrak{L}, \mathfrak{A}) = 6 \quad (\text{Vol.~II}, \ \S\,2).\]

The union $\alpha_1\mathfrak{A} + \alpha_2\mathfrak{A}$ is also a group $\mathfrak{A}'$, and we have
\[\mathfrak{L} = \alpha_1\mathfrak{A}' + \alpha_3\mathfrak{A}' + \alpha_5\mathfrak{A}'
\Sic{3x512}\]
and $(\mathfrak{L}, \mathfrak{A}') = 3$.

\emph{Just as all linear transformations can be derived from the two fundamental transformations, so the transformations of the first class can be derived by repeated application of}
\[\begin{pmatrix}1, & 0\\ 2, & 1\end{pmatrix}, \quad \begin{pmatrix}1, & 2\\ 0, & 1\end{pmatrix}, \quad \begin{pmatrix}-1, & 0\\ 0, & -1\end{pmatrix},\]
\emph{as can be proved by the method of \Go{\Here-s-3-30}{\S~30}.}

\WSec{3}{37}{Representation of the $\sigma$-functions by $\vartheta$-functions.}{Representation of the σ-functions by ϑ-functions.}
To represent the function $\sigma(u)$ as a $\vartheta$-function, we can simply apply formula \Go{\Here-e-3-35-6}{(6) of \S~35} to the function
\[t(u) = \vartheta_{11}\left(\frac{u}{\omega_1}, \frac{\omega_2}{\omega_1}\right),\]
that is, set
\Weq{e-3-37-1}{1}{\sigma(u, \omega_1, \omega_2) = \omega_1\, e^{-\dfrac{u^2}{6\omega_1^2}\,\dfrac{\vartheta_{11}'''}{\vartheta_{11}'}}\; \frac{\vartheta_{11}\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{11}'}.}
But by the differential equation \Go{\Here-e-3-20-4}{\S~20, (4)},
\[\vartheta_{11}''' = 4\pi i\, \frac{d\vartheta_{11}'}{d\omega},\]
and so by the definition of the function $\eta(\omega)$ in \Go{\Here-e-3-34-2}{\S~34, (2)},
\Weq{e-3-37-2}{2}{\frac{\vartheta_{11}'''}{\vartheta_{11}'} = 4\pi i\, \frac{d\log \vartheta_{11}'}{d\omega} = 12\pi i\, \frac{d\log \eta(\omega)}{d\omega}.}

\NFolio{3}{123}Logarithmically differentiating \Go{\Here-e-3-37-1}{(1)}, we get with the help of \Go{\Here-e-3-37-2}{(2)}:
\[\frac{d\log\sigma(u)}{du} = -\frac{4\pi i u}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} + \frac{d\log\vartheta_{11}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{du}.\]
Then, if we set $u = \dfrac{\omega_1}{2},\Br  \dfrac{\omega_2}{2}$ here and apply formulas \Go{\Here-e-3-21-8}{(8) of \S~21}, we have by \Go{\Here-e-3-35-16}{\S~35, (16)}:
\Weq{e-3-37-3}{3}{\begin{aligned}
\eta_1 &= -\frac{2\pi i}{\omega_1}\,\frac{d\log\eta(\omega)}{d\omega}, \\
\eta_2 &= -\frac{2\pi i \omega_2}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i}{\omega_1}.
\end{aligned}}

We can therefore write for $\sigma$:
\Weq{e-3-37-4}{4}{\sigma(u) = \omega_1\, e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{11}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{11}'},}
and for the three functions $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$, we use \Go{\Here-e-3-36-5}{\S~36, (5)} and determine a constant factor from
\Weq{e-3-37-5}{5}{\sigma_{00}(0) = 1, \quad \sigma_{01}(0) = 1, \quad \sigma_{10}(0) = 1,}
which gives
\Weq{e-3-37-6}{6}{\begin{aligned}
\sigma_{00}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{00}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{00}}, \\
\sigma_{01}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{01}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{01}}, \\
\sigma_{10}(u) &= e^{\frac{\eta_1 u^2}{\omega_1}}\,\frac{\vartheta_{10}\left(\dfrac{u}{\omega_1},\dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{10}}.
\end{aligned}}

The functions $\sigma_{00}(u)$, $\sigma_{01}(u)$, $\sigma_{10}(u)$ are \emph{even} functions of $u$, and differentiating the logarithms in \Go{\Here-e-3-37-6}{(6)} twice also gives [by \Go{\Here-e-3-37-3}{(3)} and \Go{\Here-e-3-34-2}{\S~34, (2)}]:
\Weq{e-3-37-7}{7}{\sigma_{00}''(0) + \sigma_{01}''(0) + \sigma_{10}''(0) = 0.}

Expressions \Go{\Here-e-3-37-4}{(4)}, \Go{\Here-e-3-37-6}{(6)} show at a glance an important property of the $\sigma$-functions: $\sigma_{00},\Br  \sigma_{01},\Br  \sigma_{10}$ depend only on the \emph{ratios} $u:\omega_1:\omega_2$, and the same holds for $\sigma$ apart from the factor $\omega_1$. Thus $\sigma$, $\sigma_{00}$, $\sigma_{01}$, $\sigma_{10}$ are \emph{homogeneous functions} of the \emph{three}
\NFolio{3}{124}variables $u$, $\omega_1$, $\omega_2$, the first of the first order and the other three of order zero; or, in symbols, if $\lambda$ is an arbitrary factor:
\Weq{e-3-37-8}{8}{\begin{aligned}
\sigma(\lambda u, \lambda \omega_1, \lambda \omega_2) &= \lambda \sigma(u, \omega_1, \omega_2), \\
\sigma_{00}(\lambda u, \lambda \omega_1, \lambda \omega_2) &= \sigma_{00}(u, \omega_1, \omega_2), \\
\sigma_{01}(\lambda u, \lambda \omega_1, \lambda \omega_2) &= \sigma_{01}(u, \omega_1, \omega_2), \\
\sigma_{10}(\lambda u, \lambda \omega_1, \lambda \omega_2) &= \sigma_{10}(u, \omega_1, \omega_2).
\end{aligned}\Sic{3x513}}

\WSec{3}{38}{Linear transformations of the function $\eta(\omega)$.}{Linear transformations of the function η(ω).}
Formulas \Go{\Here-e-3-37-3}{(3) of \S~37} lead to the linear transformation of the function $\eta(\omega)$. For if we set
\Weq{}{1}{(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2),}
then $(\eta_1, \eta_2)$ becomes
\Weq{e-3-38-2}{2}{(\eta_1', \eta_2') = \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}(\eta_1, \eta_2)}
[\Go{\Here-e-3-35-14}{\S~35, (14)}] and $\omega = \omega_2 : \omega_1$ becomes
\Weq{e-3-38-3}{3}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}.}

Now \Go{\Here-e-3-38-2}{(2)}, together with \Go{\Here-e-3-37-3}{(3) of the preceding section}, gives
\[\begin{aligned}
\eta_1' &= -\frac{2\pi i}{\omega_1'}\,\frac{d\log\eta(\omega')}{d\omega'} = -\frac{2\pi i \omega_1'}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i \beta}{\omega_1}, \\
\eta_2' &= -\frac{2\pi i \omega_2'}{{\omega_1'}^2}\,\frac{d\log\eta(\omega')}{d\omega'} - \frac{\pi i}{\omega_1'} = -\frac{2\pi i \omega_2'}{\omega_1^2}\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi i \delta}{\omega_1},
\end{aligned}\]
and these two relations both give
\[\frac{d\log\eta(\omega')}{{\omega_1'}^2\,d\omega'} = \frac{d\log\eta(\omega)}{\omega_1^2\,d\omega} + \frac{\beta}{2\omega_1\omega_1'}.\]
Finally, since by \Go{\Here-e-3-38-3}{(3)}
\[d\omega' = \frac{d\omega}{(\alpha+\beta\omega)^2}, \quad {\omega_1'}^2\,d\omega' = \omega_1^2\,d\omega,\]
this can be written as
\[\frac{d\log\eta(\omega')}{d\omega} = \frac{d\log\eta(\omega)}{d\omega} + \frac{\beta}{2(\alpha+\beta\omega)}.\]

Integrating, we get
\Weq{e-3-38-4}{4}{\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varepsilon\sqrt{\alpha+\beta\omega}\ \eta(\omega),}
where $\varepsilon$ is a quantity independent of $\omega$ and so depends only on the numbers $\alpha$, $\beta$, $\gamma$, $\delta$.

\NFolio{3}{125}Finding this constant $\varepsilon$ exactly, especially as to its sign, is a well-known and important problem with difficulties of its own, but we cannot do without its solution. Solutions by different methods have been given by Hermite\footnote{Liouville's Journal, Ser. II, vol. III, 1858. Oeuvres de Charles Hermite, p.~487.} and Dedekind\footnote{Notes to No.~XXVIII of Riemanns Werke, second edition, and ``Über die elliptischen Modulfunktionen'', Crelle's Journal, vol.~83, p.~265. Cf. also the author's paper ``Zur Theorie der elliptischen Funktionen'', Acta Mathematica, vol.~6, p.~341 ff.}, and more recently by Mertens and Scheibner\footnote{Mertens, Zur linearen Transformation der $\vartheta$-Reihen, Transactions of the American mathematical society. July 1901. --- Scheibner, Zur linearen Transformation der Theta-Funktionen und elliptischen Modulfunktionen, Berichte der Sächs. Gesellschaft der Wissenschaften. October 1906.}. We shall take a route that has the advantage of great simplicity, though it gives us not a derivation but only a proof of the formula in its final form.

We have already found the constant for two special cases [\Go{\Here-e-3-34-4}{\S~34, (4)}, \Go{\Here-e-3-34-5}{(5)}], and we shall build on that result here. The formulas are
\Weq{e-3-38-5}{5}{\eta(\omega \pm 1) = e^{\pm\frac{\pi i}{12}}\,\eta(\omega)}
and
\Weq{e-3-38-6}{6}{\eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\ \eta(\omega),}
where $\sqrt{-i\omega}$ is to be taken with \emph{positive real} part.

We now set
\Weq{e-3-38-7}{7}{\frac{\eta\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)}{\eta(\omega)} = E\left(
, \omega\right),}
and must find the value of this symbol. By \Go{\Here-e-3-38-5}{(5)}, \Go{\Here-e-3-38-6}{(6)}, \Go{\Here-e-3-38-7}{(7)} we have
\Weq{e-3-38-8}{8}{E\left(%
, \omega\right) = \sqrt{-i\omega}.}

\NFolio{3}{126}We now consider two substitutions and the one composed from them, so that
\[%
, \omega\right).}
We get two special cases by setting
\[%
\]
and writing $\alpha$, $\beta$, $\gamma$, $\delta$ again in place of $\alpha'$, $\beta'$, $\gamma'$, $\delta'$, so that
\[%
, \frac{-1}{\omega}\right).}

Now \Go{\Here-s-3-30}{\S~30} showed that \emph{all} linear transformations can be composed by repeated application of the two fundamental transformations
\[%
\]
and their inverses. It follows from \Go{\Here-e-3-38-12}{(12)} that \emph{formulas \Go{\Here-e-3-38-8}{(8)} to \Go{\Here-e-3-38-14}{(14)} completely define the symbol $E$.}

So if we know an expression that satisfies these conditions, it must agree with $E$. To give such an expression, we distinguish two cases. Since $\alpha$, $\beta$ are relatively prime, one of them is certainly odd. We set:

1. $\alpha$ \emph{odd and positive}:
\Weq{e-3-38-15}{15}{\begin{aligned}
E\left(%
, \omega\right) &= \left(\frac{\beta}{\alpha}\right) i^{\frac{\alpha-1}{2}} e^{\frac{\pi i}{12}[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta]}\,\sqrt{(\alpha+\beta\omega)}.
\end{aligned}}
2. $\beta$ \emph{odd and positive}:
\[E\left(%
, \omega\right) = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{\pi i}{12}[\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma]}\,\sqrt{-i(\alpha+\beta\omega)},\]
\NFolio{3}{127}to which we add the following remarks. The roots $\sqrt{\alpha+\beta\omega}$, $\sqrt{-i(\alpha+\beta\omega)}$ are to be taken with positive real part. The assumptions that $\omega$ has positive imaginary part and that $\alpha$ or $\beta$, as the case may be, is positive rule out a purely imaginary root, since under these assumptions $\alpha+\beta\omega$ or $-i(\alpha+\beta\omega)$ cannot be real and negative. For $\left(\dfrac{\beta}{\alpha}\right)$ and $\left(\dfrac{\alpha}{\beta}\right)$ we use the Legendre-Jacobi symbol from the theory of quadratic residues, with the added convention that $\left(\dfrac{\beta}{1}\right)=\left(\dfrac{0}{1}\right)=1$. If $\alpha$ is negative in the first case, or $\beta$ in the second, all the signs of $\alpha, \beta, \gamma, \delta$ on the right must be reversed. If $\alpha$ and $\beta$ are both odd, either \Go{\Here-e-3-38-15}{(15)}, 1 or \Go{\Here-e-3-38-15}{(15)}, 2 can be used, and, as is easy to show by the law of quadratic reciprocity, they give the same result. For if $\alpha$ and $\beta$ are odd, $\alpha$ is taken positive, and the upper or lower sign is used according as $\beta$ is positive or negative, then
\[\left(\frac{\beta}{\alpha}\right)\left(\frac{\pm\alpha}{\pm\beta}\right)
= \pm\, e^{-\frac{\pi i}{4}(\alpha\mp1)(\beta-1)},\]
\[\Tight \sqrt{\mp i(\alpha+\beta\omega)} = e^{\mp\frac{\pi i}{4}}\sqrt{\alpha+\beta\omega}.\]
The agreement of \Go{\Here-e-3-38-15}{(15)}, 1 and 2 then follows from the congruences
\[\begin{gathered}
-3\alpha\beta+\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma \equiv \alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta \pmod{24}, \\
\alpha\gamma+\alpha\beta \equiv \beta\delta \pmod{8},
\end{gathered}\]
the second of which also holds modulo 24 if neither $\alpha$ nor $\beta$ is divisible by 3, so that $\alpha^2\equiv\beta^2\equiv1 \pmod{3}$.

It is immediate that \Go{\Here-e-3-38-15}{(15)} satisfies formulas \Go{\Here-e-3-38-8}{(8)} to \Go{\Here-e-3-38-11}{(11)}, and it remains to show that \Go{\Here-e-3-38-13}{(13)} and \Go{\Here-e-3-38-14}{(14)} are satisfied. We begin with \Go{\Here-e-3-38-14}{(14)}, where we may assume that $\alpha$ is odd (and positive); for if we interchange $\omega$ with $-1:\omega$ in \Go{\Here-e-3-38-14}{(14)}, $\alpha$ and $-\beta$ are interchanged, and they cannot both be even.

We have
\[\sqrt{-i\omega}\ \sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{-i(-\beta+\alpha\omega)};\]
for if we set for the moment
\[\Folio{3}{128}-i\omega = r\,e^{i\varphi}, \qquad \alpha-\frac{\beta}{\omega} = \varrho\,e^{i\psi},\]
\[\Tight -i(-\beta+\alpha\omega) = r\varrho\,e^{i(\varphi+\psi)},\]
then, since the real parts of $-i\omega$, $-i(-\beta+\alpha\omega)$ are positive,
\[-\frac{\pi}{2} < \varphi < \frac{\pi}{2}, \quad -\pi < \psi < \pi, \quad
-\frac{\pi}{2} < \varphi+\psi < \frac{\pi}{2},\]
\[\Tight \sqrt{-i\omega} = \sqrt{r}\,e^{\frac{i\varphi}{2}}, \qquad
\sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{\varrho}\,e^{\frac{i\psi}{2}},\]
and the real part of
\[\sqrt{-i\omega}\ \sqrt{\alpha-\frac{\beta}{\omega}} = \sqrt{-i(-\beta+\alpha\omega)}
= \sqrt{r\varrho}\,e^{\frac{i(\varphi+\psi)}{2}}\]
is positive. So from \Go{\Here-e-3-38-15}{(15)}, 1 we get
\[\sqrt{-i\omega}\, E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \frac{-1}{\omega}\right)
= \left(\frac{\beta}{\alpha}\right) i^{\frac{\alpha-1}{2}}
e^{\frac{\pi i}{12}\left[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}
\sqrt{-i(-\beta+\alpha\omega)}.\]

But since $\left(\dfrac{-\beta}{\alpha}\right)=i^{(\alpha-1)}\left(\dfrac{\beta}{\alpha}\right)$, \Go{\Here-e-3-38-15}{(15)}, 2 gives the same formula for
\[E\!\left(\begin{matrix}-\beta, & \alpha \\ -\delta, & \gamma\end{matrix}, \omega\right),\]
and this proves \Go{\Here-e-3-38-14}{(14)}.

Formula \Go{\Here-e-3-38-13}{(13)} remains. It is enough to consider the upper signs alone, that is, to prove the formula
\[E\!\left(\begin{matrix}\alpha+\beta, & \beta \\ \gamma+\delta, & \delta\end{matrix}, \omega\right)
= e^{\frac{\pi i}{12}} E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega+1\right),\]
since the other case reduces to this one by interchanging $\alpha, \gamma, \omega$ with $\alpha+\beta,\Br  \gamma+\delta,\Br  \omega+1$. If, first, $\beta$ is odd (and positive), \Go{\Here-e-3-38-13}{(13)} follows from \Go{\Here-e-3-38-15}{(15)}, 2 by the congruence
\[(\beta^2-1)(1-\beta\gamma-\alpha\delta-\beta\delta) \equiv -\beta(\beta^2-1)(2\gamma+\delta) \equiv 0 \pmod{24}.\]

If $\beta$ is even, then $\alpha$ is odd. Taking $\alpha$ positive, we see that $\alpha+\beta$ can be positive or negative. If we take the upper signs in the first case and the lower signs in the second, then \Go{\Here-e-3-38-15}{(15)}, 1 gives us
\Weq{e-3-38-16}{16}{e^{\frac{i\pi}{12}} E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega+1\right)
= \left(\frac{\beta}{\alpha}\right) i^{-\frac{1-\alpha}{2}}
e^{\frac{\pi i}{12}\left[1+\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}
\sqrt{\alpha+\beta+\beta\omega},}
\Weq{e-3-38-17}{17}{\Folio{3}{129}E\!\left(\begin{matrix}\alpha+\beta, & \beta \\ \gamma+\delta, & \delta\end{matrix}, \omega\right)
= \left(\frac{\pm\beta}{\pm(\alpha+\beta)}\right)
i^{-\frac{1\mp(\alpha+\beta)}{2}}
e^{\frac{\pi i}{12}\left\{(\alpha+\beta)(\gamma+\delta-\beta)-[(\alpha+\beta)^2-1]\beta\delta\right\}}
\sqrt{\pm(\alpha+\beta+\beta\omega)}.}

Now when the lower signs apply, $\beta$ is negative. So if we set
\[-(\alpha+\beta+\beta\omega) = r\,e^{i\varphi},\]
\[\Tight i(\alpha+\beta+\beta\omega) = r\,e^{i\left(\varphi-\frac{\pi}{2}\right)},\]
then $\dfrac{\varphi}{2}$ and $\dfrac{\varphi}{2}-\dfrac{\pi}{4}$ both lie between $-\dfrac{\pi}{2}$ and $+\dfrac{\pi}{2}$, and it follows that we must take
\[\sqrt{-(\alpha+\beta+\beta\omega)} = i\sqrt{\alpha+\beta+\beta\omega}.\]
Further, by the law of quadratic reciprocity,
\[\left(\frac{\beta}{\alpha+\beta}\right) = (-1)^{\frac{\beta(\alpha+1)}{4}}\left(\frac{\beta}{\alpha}\right),\]
\[\Tight \left(\frac{-\beta}{-(\alpha+\beta)}\right) = (-1)^{\frac{\alpha-1}{2}}(-1)^{\frac{\beta(\alpha-1)}{4}}\left(\frac{\beta}{\alpha}\right)\footnotemark{},\]
\footnotetext{By the law of reciprocity, if we set $\beta=\pm2^\lambda\beta'$ and take $\beta'$ odd and positive, then when $\alpha+\beta$ is positive
\[\left(\frac{\beta}{\alpha+\beta}\right) = \left(\frac{\pm2^\lambda}{\alpha+\beta}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha+\beta-1)(\beta'-1)}{4}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{\pm2^\lambda}{\alpha}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha-1)(\beta'-1)}{4}}.\]
If $\lambda\geqq2$, these two values are equal; if $\lambda=1$, they differ by the factor $(-1)^{\frac{\alpha+1}{2}}$, in agreement with the first of the formulas above. The correctness of the second formula, when $\alpha+\beta$ is negative, follows from
\[\left(\frac{-\beta}{-(\alpha+\beta)}\right) = \left(\frac{2^\lambda}{-(\alpha+\beta)}\right)\left(\frac{\alpha}{\beta'}\right)
(-1)^{\frac{(\alpha+\beta-1)(\beta'-1)}{4}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{2^\lambda}{\alpha}\right)\left(\frac{\alpha}{\beta'}\right)(-1)^{\frac{\alpha-1}{2}}
(-1)^{\frac{(\alpha-1)(\beta'-1)}{4}}.\]}, and from this we see that the two expressions \Go{\Here-e-3-38-16}{(16)}, \Go{\Here-e-3-38-17}{(17)} agree, and hence that formula \Go{\Here-e-3-38-13}{(13)} is correct, by the congruence
\[\beta(3\alpha-2\gamma+\beta-\delta+\beta^2\delta+2\alpha\beta\delta) \equiv 0 \pmod{24},\]
which follows from $\alpha\delta-\beta\gamma=1$ since $\beta$ is assumed even.

Thus formulas \Go{\Here-e-3-38-15}{(15)} have been proved correct.

\NFolio{3}{130}If we set
\Weq{e-3-38-18}{18}{E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta\end{matrix}, \omega\right) = \varepsilon\sqrt{\alpha+\beta\omega},}
then $\varepsilon$ is a 24th root of unity whose product with $\sqrt{\alpha+\beta\omega}$ is completely determined by \Go{\Here-e-3-38-15}{(15)}, and the transformation of the $\eta$-function is
\Weq{e-3-38-19}{19}{\eta\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varepsilon\sqrt{\alpha+\beta\omega}\ \eta(\omega).}

For $\varepsilon^{12}$ we find
\Weq{}{20}{\varepsilon^{12} = (-1)^{\alpha\beta+\gamma\delta+\beta\gamma}.}

\WSec{3}{39}{Linear transformation of the $\vartheta$-functions.}{Linear transformation of the ϑ-functions.}
The transformation formulas for the $\vartheta$-functions follow from the fundamental property of the $\sigma$-function, that it stays unchanged under the substitution
\[(\omega_1', \omega_2') = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}(\omega_1, \omega_2).\]
Thus by \Go{\Here-e-3-37-4}{\S~37, (4)}, if we replace $\omega_1, \omega_2, \eta_1$ by $\omega_1', \omega_2', \eta_1'$, we get
\[\frac{\omega_1\, e^{\frac{\eta_1 u^2}{\omega_1}}\, \vartheta_{11}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta'_{11}\!\left(0, \dfrac{\omega_2}{\omega_1}\right)}
=
\frac{\omega_1'\, e^{\frac{\eta_1' u^2}{\omega_1'}}\, \vartheta_{11}\!\left(\dfrac{u}{\omega_1'}, \dfrac{\omega_2'}{\omega_1'}\right)}{\vartheta'_{11}\!\left(0, \dfrac{\omega_2'}{\omega_1'}\right)}.\]
Now by \Go{\Here-e-3-35-10}{\S~35, (10)}, \Go{\Here-e-3-35-13}{(13)}, \Go{\Here-e-3-35-14}{(14)},
\Weq{}{1}{\frac{\eta_1}{\omega_1} - \frac{\eta_1'}{\omega_1'}
= \frac{\omega_1'\eta_1 - \eta_1'\omega_1}{\omega_1\omega_1'}
= \beta\,\frac{\omega_2\eta_1 - \omega_1\eta_2}{\omega_1\omega_1'}
= \frac{\pi i\beta}{\omega_1\omega_1'},}
so if we set
\Weq{e-3-39-2}{2}{\begin{aligned}
v &= \frac{u}{\omega_1}, & \omega &= \frac{\omega_2}{\omega_1},\\
v' &= \frac{u}{\omega_1'} = \frac{v}{\alpha+\beta\omega}, &
\omega' &= \frac{\omega_2'}{\omega_1'} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\end{aligned}}
the equation becomes
\[\frac{\vartheta_{11}(v', \omega')}{\vartheta'_{11}(0, \omega')}
= \frac{e^{\pi i\beta v v'}}{\alpha+\beta\omega}\ \frac{\vartheta_{11}(v, \omega)}{\vartheta'_{11}(0, \omega)}.\]

Further, we have
\[\vartheta'_{11}(0, \omega) = 2\pi\,\eta(\omega)^3, \qquad
\vartheta'_{11}(0, \omega') = 2\pi\,\eta(\omega')^3,\]
from which by \Go{\Here-e-3-38-19}{\S~38, (19)} we get
\[\vartheta'_{11}(0, \omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}^{\,3}\ \vartheta'_{11}(0, \omega),\]
\NFolio{3}{131}and from this, finally,
\Weq{e-3-39-3}{3}{e^{-\pi i \beta v v'}\vartheta_{11}(v',\omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}\,\vartheta_{11}(v,\omega).}

The transformation formulas for the other three functions $\vartheta_{00},\Br  \vartheta_{01},\Br  \vartheta_{10}$ differ in the six classes of \Go{\Here-s-3-36}{\S~36} and can be derived in the same way from formulas \Go{\Here-e-3-36-5}{(5) of \S~36}. But we can also combine the six cases in a single system of formulas, which we get from \Go{\Here-e-3-39-3}{(3)} by replacing $v$ by
\[v+\frac{\alpha+\beta\omega}{2}, \quad v+\frac{\gamma+\delta\omega}{2}, \quad v+\frac{\alpha+\gamma+(\beta+\delta)\omega}{2},\]
and hence $v'$ by
\[v'+\frac{1}{2}, \quad v'+\frac{\omega'}{2}, \quad v'+\frac{1+\omega'}{2},
\Sic{3x514}\]
and then using formulas \Go{\Here-e-3-21-2}{(2)}, \Go{\Here-e-3-21-3}{(3)}, \Go{\Here-e-3-21-8}{(8) of \S~21} on the right and left sides of \Go{\Here-e-3-39-3}{(3)}. This gives:
\Weq{e-3-39-4}{4}{\begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{10}(v',\omega') \\
&= i^{\beta} e^{-\frac{\pi i \alpha\beta}{4}} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\beta,\,1-\alpha}(v,\omega),
\end{aligned}}
\Weq{e-3-39-5}{5}{\Tight \begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{01}(v',\omega') \\
&= i^{\delta-1} e^{-\frac{\pi i \gamma\delta}{4}} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\delta,\,1-\gamma}(v,\omega),
\end{aligned}}
\Weq{e-3-39-6}{6}{\Tight \begin{aligned}
&e^{-\pi i \beta v v'}\vartheta_{00}(v',\omega') \\
&= i^{\delta+\beta-\alpha\delta} e^{-\frac{\pi i}{4}(\alpha\beta+\gamma\delta)} \varepsilon^3 \sqrt{\alpha+\beta\omega}\,\vartheta_{1+\beta+\delta,\,1-\alpha-\gamma}(v,\omega).
\end{aligned}}

The fourth powers of these functions can be expressed more simply as
\Weq{}{7}{e^{-4\pi i \beta v v'}\vartheta^4_{g_1,g_2}(v',\omega') = (-1)^{g_2\alpha\beta+g_1\gamma\delta+\beta\gamma}(\alpha+\beta\omega)^2\,\vartheta^4_{g_1',g_2'}(v),}
where the characteristics $(g_1,g_2)$ that correspond in the six classes to $(g_1',g_2')=(00),(01),(10)$\Sic{3x515} are taken from the last column of the table in \Go{\Here-s-3-36}{\S~36}.

A simpler transformation formula for the product of the three $\vartheta$-functions \Go{\Here-e-3-39-4}{(4)}, \Go{\Here-e-3-39-5}{(5)}, \Go{\Here-e-3-39-6}{(6)} comes from the $\sigma$-functions. For if we form the product of the three functions in \Go{\Here-e-3-37-6}{\S~37, (6)}, then
\[\sigma_{00}(u)\,\sigma_{01}(u)\,\sigma_{10}(u)
= e^{\frac{3\eta_1 u^2}{\omega_1}}\; \frac{\vartheta_{00}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)\vartheta_{01}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)\vartheta_{10}\!\left(\dfrac{u}{\omega_1}, \dfrac{\omega_2}{\omega_1}\right)}{\vartheta_{00}\,\vartheta_{01}\,\vartheta_{10}}\]
\NFolio{3}{132}is a function that by \Go{\Here-s-3-36}{\S~36} stays completely unchanged under a linear transformation. If we also use relation \Go{\Here-e-3-39-2}{(2)}:
\[\eta_1'\omega_1 - \eta_1\omega_1' = -\pi i \beta,\]
we find
\Weq{e-3-39-8}{8}{\frac{\vartheta_{00}(v,\omega)\vartheta_{01}(v,\omega)\vartheta_{10}(v,\omega)}{\vartheta_{00}\vartheta_{01}\vartheta_{10}}
= e^{-3\pi i \beta v v'}\, \frac{\vartheta_{00}(v',\omega')\vartheta_{01}(v',\omega')\vartheta_{10}(v',\omega')}{\vartheta_{00}(0,\omega')\vartheta_{01}(0,\omega')\vartheta_{10}(0,\omega')},}
where by \Go{\Here-e-3-38-19}{(19) of the preceding section} we can also set
\[\vartheta_{00}(0,\omega')\vartheta_{01}(0,\omega')\vartheta_{10}(0,\omega') = \varepsilon^3\sqrt{\alpha+\beta\omega}^{\,3}\,\vartheta_{00}\vartheta_{01}\vartheta_{10}.\]

But we draw a different conclusion from \Go{\Here-e-3-39-8}{(8)}. If we set
\[v' = \frac{h}{n}, \quad v = \frac{h(\alpha+\beta\omega)}{n}\]
and take the product for $h=1,2,\cdots,\dfrac{n-1}{2}$, then the familiar relation (Vol.~I, \Go{\Here-s-1-11}{\S~11})
\[\sum\limits_{1,\,\frac{n-1}{2}}^{h} h^2 = n\,\frac{n^2-1}{24},\]
together with formula \Go{\Here-e-3-32-23}{(23) of \S~32} applied to the right-hand side of \Go{\Here-e-3-39-8}{(8)}, gives
\Weq{e-3-39-9}{9}{\begin{aligned}
&2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right)\vartheta_{01}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right)\vartheta_{10}\!\left(\frac{h(\alpha+\beta\omega)}{n}\right) \\
&= e^{-\frac{\pi i}{8}\frac{n^2-1}{n}\beta(\alpha+\beta\omega)}\ \vartheta_{00}^{\frac{n-1}{2}}\,\vartheta_{01}^{\frac{n-1}{2}}\,\vartheta_{10}^{\frac{n-1}{2}}, \end{aligned}
\Sic{3x516}}
where now $\alpha, \beta$ may be any pair of relatively prime numbers.

\WSec{3}{40}{Linear transformation of the functions $f(\omega), f_1(\omega), f_2(\omega)$.}{Linear transformation of the functions f(ω), f₁(ω), f₂(ω).}
By \Go{\Here-e-3-34-9}{\S~34, (9)}, the formulas for the linear transformation of the $f$-functions are a simple consequence of the transformation of the $\eta$-function.

If in the linear transformation
\[\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\]
\NFolio{3}{133}we first assume that $\beta$ is \emph{even}, and so $\alpha, \delta$ are odd, then
\Weq{}{1}{\begin{pmatrix}1, & 0\\ 0, & 2\end{pmatrix}\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}
= \begin{pmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{pmatrix}\begin{pmatrix}1, & 0\\ 0, & 2\end{pmatrix},}
that is,
\[2\,\frac{\gamma+\delta\omega}{\alpha+\beta\omega} = \frac{2\gamma+\delta\cdot 2\omega}{\alpha+\frac{1}{2}\beta\cdot 2\omega}.\]

But by \Go{\Here-e-3-34-9}{\S~34, (9)},
\[f_2(\omega) = \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)},\]
so if we make the substitution
\[\omega,\ \frac{\gamma+\delta\omega}{\alpha+\beta\omega},\]
we get, using the notation of \Go{\Here-s-3-38}{\S~38},
\Weq{e-3-40-2}{2}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)
= \frac{E\!\left(\begin{smallmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{smallmatrix}, 2\omega\right)}{E\!\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right)}\, f_2(\omega).}

Here we determine the $E$-functions by \Go{\Here-e-3-38-15}{\S~38, (15)}, 1, which gives
\[\frac{E\!\left(\begin{smallmatrix}\alpha, & \frac{1}{2}\beta\\ 2\gamma, & \delta\end{smallmatrix}, 2\omega\right)}{E\!\left(\begin{smallmatrix}\alpha, & \beta\\ \gamma, & \delta\end{smallmatrix}, \omega\right)}
= \left(\frac{2}{\alpha}\right) e^{\frac{\pi i}{12}\left(\alpha\gamma + \frac{\alpha\beta}{2} + (\alpha^2-1)\frac{\beta\delta}{2}\right)}.\]

But $\dfrac{1}{24} = \dfrac{3}{8} - \dfrac{1}{3}$, and
\[\alpha\gamma + \frac{\alpha\beta}{2} + (\alpha^2-1)\frac{\beta\delta}{2} \equiv \frac{\alpha(2\gamma+\beta)}{2} \pmod{8}\]
\[\Tight \equiv \alpha(\gamma-\beta) - (\alpha^2-1)\beta\delta \pmod{3}.\]
So if for short we set
\Weq{e-3-40-3}{3}{\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta) - (\alpha^2-1)\beta\delta\right]},}
we get from \Go{\Here-e-3-40-2}{(2)}:
\Weq{e-3-40-4}{4}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\alpha}\right)\varrho\, e^{\frac{3\pi i}{8}\alpha(2\gamma+\beta)}\, f_2(\omega), \qquad \beta \equiv 0 \pmod{2}.}

All the other formulas of this kind can be derived in the same way, but it is easier to get them from \Go{\Here-e-3-40-4}{(4)} itself by using the fundamental transformations \Go{\Here-e-3-34-13}{\S~34, (13)}, \Go{\Here-e-3-34-14}{(14)}, \Go{\Here-e-3-34-15}{(15)}. Thus if in \Go{\Here-e-3-40-4}{(4)} we replace $\omega$ by $-1:\omega$ and then interchange $\alpha, \beta, \gamma, \delta$ with $\beta, -\alpha, \delta, -\gamma$ (which leaves $\varrho$ unchanged), we get:
\Weq{e-3-40-5}{5}{\Folio{3}{134}f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\beta}\right)\varrho\, e^{\frac{3\pi i}{8}\beta(2\delta-\alpha)}\, f_1(\omega), \qquad \alpha \equiv 0 \pmod{2};}
and if here we replace $\omega$ by $\omega+3$ and $\gamma, \alpha$ by $\gamma-3\delta, \alpha-3\beta$, we get
\Weq{e-3-40-6}{6}{f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{\frac{3\pi i}{8}\beta(2\delta-\alpha)}\, f(\omega), \qquad \alpha-\beta \equiv 0 \pmod{2}.}

If in \Go{\Here-e-3-40-4}{(4)}, \Go{\Here-e-3-40-5}{(5)}, \Go{\Here-e-3-40-6}{(6)} we put
\[f_2\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = f_1\!\left(-\frac{\alpha+\beta\omega}{\gamma+\delta\omega}\right)\]
and then interchange $\alpha, \beta, \gamma, \delta$ with $-\gamma, -\delta, \alpha, \beta$, we get
\Weq{e-3-40-7}{7}{f_1\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \left(\frac{2}{\gamma}\right)\varrho\, e^{-\frac{3\pi i}{8}\gamma(2\alpha-\delta)}\, f_2(\omega), \qquad \delta \equiv 0 \pmod{2},}
\Weq{e-3-40-8}{8}{\Tight {}= \left(\frac{2}{\delta}\right)\varrho\, e^{-\frac{3\pi i}{8}\delta(2\beta+\gamma)}\, f_1(\omega), \qquad \gamma \equiv 0 \pmod{2},}
\Weq{e-3-40-9}{9}{\Tight {}= -\varrho\, e^{-\frac{3\pi i}{8}\delta(2\beta+\gamma)}\, f(\omega), \qquad \gamma-\delta \equiv 0 \pmod{2}.}

From \Go{\Here-e-3-40-9}{(9)} and \Go{\Here-e-3-40-6}{(6)}, if we replace $\omega$ by $\dfrac{-\gamma+\alpha\omega}{\delta-\beta\omega}$ and then $\alpha, \beta, \gamma, \delta$ by $\delta, -\beta, -\gamma, \alpha$, we get
\Weq{e-3-40-10}{10}{f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{-\frac{3\pi i}{8}\alpha(2\beta+\gamma)}\, f_1(\omega), \qquad \alpha-\gamma \equiv 0 \pmod{2},}
\Weq{e-3-40-11}{11}{\Tight f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = -\varrho\, e^{\frac{3\pi i}{8}\beta(2\alpha-\delta)}\, f_2(\omega), \qquad \beta-\delta \equiv 0 \pmod{2};}
and finally, if in \Go{\Here-e-3-40-10}{(10)} we replace $\omega$ by $\omega+9$ and $\gamma, \alpha$ by $\gamma-9\delta, \alpha-9\beta$, we get
\Weq{e-3-40-12}{12}{f\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varrho\left(\frac{2}{\alpha-\beta}\right) e^{-\frac{3\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)}\, f(\omega),}
\[\Tight \alpha+\beta+\gamma-\delta \equiv 0 \pmod{2}.\]
\footnote{The functions $\varphi(\omega),\Br  \psi(\omega),\Br  \chi(\omega)$ introduced by Hermite (Sur la théorie des équations modulaires, Paris 1859) are related to the functions $f(\omega), f_1(\omega), f_2(\omega)$ by the equations
\[f(\omega) = \frac{\sqrt[6]{2}}{\chi(\omega)}, \quad f_1(\omega) = \sqrt[6]{2}\,\frac{\psi(\omega)}{\chi(\omega)}, \quad f_2(\omega) = \sqrt[6]{2}\,\frac{\varphi(\omega)}{\chi(\omega)}.\]
Using the relation $\alpha\delta-\beta\gamma=1$, we can recast the transformation formulas for the $f$-functions in a variety of ways. Thus the formulas given by Hermite in the work cited are not immediately recognizable as identical with ours. A simple calculation shows that they agree. The formulas given above have the advantage that, without losing in simplicity, they combine two of the six transformation classes at a time in a single expression.}.

\UnitStart{c-3-4}{3}{Chapter 4. The elliptic functions.}{Volume III, Chapter 4}
\NextFolio{3}{135}\ChapterHead{Fourth Chapter.}{The elliptic functions.}
\WSec{3}{41}{Connection of the $\vartheta$-functions with the elliptic integrals.}{Connection of the ϑ-functions with the elliptic integrals.}
By \Go{\Here-s-3-21}{\S~21} there are two independent linear equations among the squares of the four $\vartheta$-functions, so we can express two of the squares in terms of the other two, or all four in terms of two independent variables $\xi$, $\eta$. Taking the latter course, we denote constants by $\xi_1$, $\eta_1$; $\xi_2$, $\eta_2$; $\xi_3$, $\eta_3$; $\xi_4$, $\eta_4$ and, following the notation of Vol.~I, \Go{\Here-s-1-61}{\S~67}, set
\Weq{e-3-41-1}{1}{\begin{aligned}
\vartheta^2_{01}(u) &= \xi\eta_1 - \eta\xi_1 = (\xi\eta_1),\\
\vartheta^2_{11}(u) &= \xi\eta_2 - \eta\xi_2 = (\xi\eta_2),\\
\vartheta^2_{10}(u) &= \xi\eta_3 - \eta\xi_3 = (\xi\eta_3),\\
\vartheta^2_{00}(u) &= \xi\eta_4 - \eta\xi_4 = (\xi\eta_4).
\end{aligned}}

Between the constants $\xi_i$, $\eta_i$ and the values $\vartheta_{01}$, $\vartheta_{10}$, $\vartheta_{00}$ there are four relations that can be derived from equations \Go{\Here-e-3-21-13}{(13) of \S~21}. In the notation \Go{\Here-e-3-41-1}{(1)}, we can write these equations in the form
\Weq{e-3-41-2}{2}{\begin{aligned}
(\xi\eta_3)\vartheta^2_{01} &= (\xi\eta_1)\vartheta^2_{10} - (\xi\eta_2)\vartheta^2_{00},\\
(\xi\eta_4)\vartheta^2_{01} &= (\xi\eta_1)\vartheta^2_{00} - (\xi\eta_2)\vartheta^2_{10}.
\end{aligned}}
By setting $\xi$, $\eta = \xi_1$, $\eta_1$ and $= \xi_2$, $\eta_2$ in \Go{\Here-e-3-41-2}{(2)}, we can give these relations the form
\Weq{e-3-41-3}{3}{\begin{aligned}
(\xi_1\eta_3)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{00},\\
(\xi_2\eta_3)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{10},\\
(\xi_1\eta_4)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{10},\\
(\xi_2\eta_4)\vartheta^2_{01} &= (\xi_2\eta_1)\vartheta^2_{00},
\end{aligned}}
to which we can add, by putting $\xi$, $\eta = \xi_4$, $\eta_4$ in \Go{\Here-e-3-41-2}{(2)} and using \Go{\Here-e-3-41-3}{(3)} and \Go{\Here-e-3-21-14}{\S~21, (14)},
\Weq{e-3-41-4}{4}{(\xi_4\eta_3) = (\xi_2\eta_1).}

\NFolio{3}{136}From \Go{\Here-e-3-41-3}{(3)} and \Go{\Here-e-3-41-4}{(4)} we find for the cross-ratios:
\Weq{e-3-41-5}{5}{\frac{(\xi_2\eta_3)(\xi_1\eta_4)}{(\xi_1\eta_3)(\xi_2\eta_4)} = \frac{\vartheta^4_{10}}{\vartheta^4_{00}},}
\Weq{e-3-41-6}{6}{\Tight \frac{(\xi_1\eta_2)(\xi_3\eta_4)}{(\xi_1\eta_3)(\xi_2\eta_4)} = \frac{\vartheta^4_{01}}{\vartheta^4_{00}}.}

If we now differentiate two of equations \Go{\Here-e-3-41-1}{(1)}, say the first two, we get
\[\begin{aligned}
2\vartheta_{01}(u)\vartheta'_{01}(u)\,du &= \eta_1\,d\xi - \xi_1\,d\eta = (\eta_1\,d\xi),\\
2\vartheta_{11}(u)\vartheta'_{11}(u)\,du &= \eta_2\,d\xi - \xi_2\,d\eta = (\eta_2\,d\xi),
\end{aligned}\]
and from these, using \Go{\Here-e-3-41-1}{(1)},
\[\begin{aligned}
2\vartheta_{01}(u)\vartheta_{11}(u)\bigl[\vartheta'_{01}(u)\vartheta_{11}(u) - \vartheta'_{11}(u)\vartheta_{01}(u)\bigr]\,du \\
= (\eta_1\,d\xi)\vartheta^2_{11}(u) - (\eta_2\,d\xi)\vartheta^2_{01}(u) \\
= (\eta_1\,d\xi)(\xi\eta_2) - (\eta_2\,d\xi)(\xi\eta_1) = (\xi_2\eta_1)(\xi\,d\eta).
\end{aligned}\]

We can derive the last expression without calculation by looking at the preceding one as a linear function of $d\xi$, $d\eta$ that vanishes for $d\xi : d\eta = \xi : \eta$ and hence is divisible by $(\xi\,d\eta)$. We get the quotient $(\xi_2\eta_1)$ by setting $d\xi : d\eta = \xi_2 : \eta_2$. Then, using \Go{\Here-e-3-23-6}{\S~23, (6)}, we get
\Weq{}{7}{2\pi\vartheta^2_{01}\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{10}(u)\vartheta_{01}(u)\,du = (\xi_1\eta_2)(\xi\,d\eta).}

If we introduce here, by \Go{\Here-e-3-41-3}{(3)} (the first and last formulas),
\Weq{e-3-41-8}{8}{(\xi_1\eta_2)\vartheta^2_{00} = \sqrt{(\xi_1\eta_3)(\xi_2\eta_4)}\ \vartheta^2_{01},}
and substitute the expressions \Go{\Here-e-3-41-1}{(1)} for the $\vartheta$-functions, we finally get
\Weq{e-3-41-9}{9}{2\pi\vartheta^2_{00}\,du = \frac{\sqrt{(\xi_1\eta_3)(\xi_2\eta_4)}\,(\xi\,d\eta)}{\sqrt{(\xi\eta_1)(\xi\eta_2)(\xi\eta_3)(\xi\eta_4)}},}
which represents $du$ as an \emph{elliptic differential of the first kind} in homogeneous variables [\Go{\Here-e-3-1-5}{\S~1, (5)}].

By \Go{\Here-e-3-41-1}{(1)} the ratio $\xi : \eta$ is determined as a \emph{doubly periodic function} of $u$. But the ratios of the square roots
\Weq{}{10}{\sqrt{(\xi\eta_1)},\qquad \sqrt{(\xi\eta_2)},\qquad \sqrt{(\xi\eta_3)},\qquad \sqrt{(\xi\eta_4)}}
are likewise defined as single-valued doubly periodic functions, and this and \Go{\Here-e-3-41-8}{(8)} also determine the sign of the square roots in \Go{\Here-e-3-41-9}{(9)} unambiguously.

\NFolio{3}{137}If $\omega$ is the modulus of the $\vartheta$-functions, then, as \Go{\Here-e-3-41-1}{(1)} shows from the vanishing of the four $\vartheta$-functions, the following values go together:
\Weq{}{11}{\begin{aligned}
u &= \tfrac{1}{2}\omega, & \xi : \eta &= \xi_1 : \eta_1,\\
u &= 0, & \xi : \eta &= \xi_2 : \eta_2,\\
u &= \tfrac{1}{2}, & \xi : \eta &= \xi_3 : \eta_3,\\
u &= \frac{1+\omega}{2}, & \xi : \eta &= \xi_4 : \eta_4.
\end{aligned}}

\WSec{3}{42}{Jacobi's elliptic functions.}{Jacobi’s elliptic functions.}
Since we can replace the variables $\xi$, $\eta$ by two new variables by means of a linear substitution with four coefficients at our disposal, we can give arbitrary values to four of the quantities $\xi_i$, $\eta_i$, or to three of their ratios, without loss of generality.

We shall set
\Weq{}{1}{\xi_1 = 0,\qquad \eta_2 = 0,\qquad \xi_3 = \eta_3,}
and we also introduce $\varkappa^2$, $\varkappa'^2$, $\zeta$ by the equations
\Weq{}{2}{\xi_4 = \varkappa^2\eta_4,\qquad \varkappa'^2 = 1 - \varkappa^2,\qquad \frac{\eta}{\xi} = \zeta.}

From \Go{\Here-e-3-41-3}{\S~41, (3)}, \Go{\Here-e-3-41-5}{(5)}, \Go{\Here-e-3-41-6}{(6)} we then get
\Weq{e-3-42-3}{3}{\begin{aligned}
\frac{\xi_2}{\eta_1} &= -\frac{\vartheta^2_{10}}{\vartheta^2_{00}}, &
\frac{\eta_3}{\eta_1} &= \frac{\vartheta^2_{10}}{\vartheta^2_{01}}, &
\frac{\eta_4}{\eta_1} &= \frac{\vartheta^2_{00}}{\vartheta^2_{01}},\\
\sqrt{\varkappa} &= \frac{\vartheta_{10}}{\vartheta_{00}}, &
\sqrt{\varkappa'} &= \frac{\vartheta_{01}}{\vartheta_{00}}, & &
\end{aligned}}
and from \Go{\Here-e-3-41-1}{(1)}, \Go{\Here-e-3-41-9}{(9) of \S~41} we find
\Weq{e-3-42-4}{4}{\begin{aligned}
\frac{\vartheta_{00}}{\vartheta_{10}}\,\frac{\vartheta_{11}(u)}{\vartheta_{01}(u)} &= \sqrt{\zeta},\\
\frac{\vartheta_{01}}{\vartheta_{10}}\,\frac{\vartheta_{10}(u)}{\vartheta_{01}(u)} &= \sqrt{1-\zeta},\\
\frac{\vartheta_{01}}{\vartheta_{00}}\,\frac{\vartheta_{00}(u)}{\vartheta_{01}(u)} &= \sqrt{1-\varkappa^2\zeta},
\end{aligned}}
\Weq{e-3-42-5}{5}{\Tight 2\pi\vartheta^2_{00}u = \int_0^{\zeta} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
where the path of integration and the meaning of the root signs are determined by formulas \Go{\Here-e-3-42-4}{(4)} themselves once the passage
\NFolio{3}{138}from 0 to $u$ in the $u$-plane is given. The path of integration in \Go{\Here-e-3-42-5}{(5)} may then also be changed, provided none of the singular points $\infty$, $1$, $\dfrac{1}{\varkappa^2}$ is crossed.

Equation \Go{\Here-e-3-42-5}{(5)} can be written in the following three forms:
\Weq{e-3-42-6}{6}{\begin{aligned}
d\sqrt{\zeta} &= \pi\vartheta^2_{00}\sqrt{(1-\zeta)(1-\varkappa^2\zeta)}\,du,\\
d\sqrt{1-\zeta} &= -\pi\vartheta^2_{00}\sqrt{\zeta(1-\varkappa^2\zeta)}\,du,\\
d\sqrt{1-\varkappa^2\zeta} &= -\pi\vartheta^2_{00}\varkappa^2\sqrt{\zeta(1-\zeta)}\,du.
\end{aligned}}

If we introduce a new variable $v$ by the equation
\Weq{e-3-42-7}{7}{\pi\vartheta^2_{00}u = v,}
equations \Go{\Here-e-3-42-5}{(5)}, \Go{\Here-e-3-42-6}{(6)} become
\Weq{e-3-42-8}{8}{v = \frac{1}{2}\int_0^{\zeta} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{e-3-42-9}{9}{\Tight \begin{aligned}
d\sqrt{\zeta} &= \sqrt{(1-\zeta)(1-\varkappa^2\zeta)}\,dv,\\
d\sqrt{1-\zeta} &= -\sqrt{\zeta(1-\varkappa^2\zeta)}\,dv,\\
d\sqrt{1-\varkappa^2\zeta} &= -\varkappa^2\sqrt{\zeta(1-\zeta)}\,dv,
\end{aligned}}
and we now consider the three quantities $\sqrt{\zeta} = x$, $\sqrt{1-\zeta} = y$, $\sqrt{1-\varkappa^2\zeta} = z$ as functions of the variable $v$ defined by \Go{\Here-e-3-42-4}{(4)} and \Go{\Here-e-3-42-7}{(7)}. By \Go{\Here-e-3-42-4}{(4)} they are \emph{single-valued, doubly periodic} and, apart from isolated points where they become infinite, \emph{continuous} functions of $v$. In Jacobi's terminology they are called sinus amplitudinis, cosinus amplitudinis, $\Delta$ amplitudinis of $v$, and are denoted by $\sinam v$, $\cosam v$, $\Delta\,\am v$. We shall use the shorter notation $\sn v$, $\cn v$, $\dn v$ of Gudermann, already mentioned in \Go{\Here-s-3-14}{\S~14}, so that
\Weq{e-3-42-10}{10}{\begin{aligned}
\frac{\vartheta_{11}(u)}{\vartheta_{01}(u)} &= \sqrt{\varkappa}\,\sn v,\\
\frac{\vartheta_{10}(u)}{\vartheta_{01}(u)} &= \sqrt{\frac{\varkappa}{\varkappa'}}\,\cn v,\\
\frac{\vartheta_{00}(u)}{\vartheta_{01}(u)} &= \frac{1}{\sqrt{\varkappa'}}\,\dn v.
\end{aligned}}

\NFolio{3}{139}By \Go{\Here-e-3-42-9}{(9)} these functions satisfy the differential equations
\Weq{e-3-42-11}{11}{\begin{aligned}
\frac{dx}{dv} &= yz,\\
\frac{dy}{dv} &= -zx,\\
\frac{dz}{dv} &= -\varkappa^2xy,
\end{aligned}}
and the initial conditions
\Weq{}{12}{\sn 0 = 0, \qquad \cn 0 = 1, \qquad \dn 0 = 1.}

They satisfy the relations
\Weq{}{13}{y^2 = 1 - x^2, \qquad z^2 = 1 - \varkappa^2x^2.}

The first properties of the elliptic functions follow from the fundamental properties of the $\vartheta$-functions:
\[\sn v = -\sn(-v), \qquad \cn v = \cn(-v), \qquad \dn v = \dn(-v);\]
that is, $\sn v$ is an odd function, and $\cn v$, $\dn v$ are even functions.

If we also set
\Weq{}{14}{\pi\vartheta_{00}^2 = 2K, \qquad \pi\vartheta_{00}^2\omega = 2iK',}
and consequently
\Weq{e-3-42-15}{15}{\pi\vartheta_{01}^2 = 2\varkappa'K, \qquad \pi\vartheta_{10}^2 = 2\varkappa K, \qquad \omega = \frac{iK'}{K},}
then $v$ takes the values $K$, $iK'$, $K+iK'$ when $u = \frac{1}{2},\Br  \frac{\omega}{2},\Br  \frac{1+\omega}{2}$, and from \Go{\Here-e-3-42-4}{(4)}, using \Go{\Here-e-3-42-3}{(3)} and \Go{\Here-e-3-21-10}{\S~21, (10)}, it follows that
\Weq{e-3-42-16}{16}{\begin{aligned}
&\sn K = 1, \quad \sn(K+iK') = \frac{1}{\varkappa},\\
&\cn K = 0, \quad \cn(K+iK') = -\frac{i\varkappa'}{\varkappa},\\
&\dn K = \varkappa', \quad \dn(K+iK') = 0,\\
&\sn iK', \quad \cn iK', \quad \dn iK' = \infty.
\end{aligned}}

Now $K$, $K'$ can be expressed by definite integrals using \Go{\Here-e-3-42-8}{(8)}. If we move $v$ from one vertex of the parallelogram $0, K, K+iK', iK'$ to the next along its perimeter, and hence move $u$ along
\[0, \qquad \frac{1}{2}, \qquad \frac{1+\omega}{2}, \qquad \frac{\omega}{2},\]
\NFolio{3}{140}we get
\Weq{e-3-42-17}{17}{K = \frac{1}{2}\int_0^1 \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{18}{\Tight iK' = \frac{1}{2}\int_1^{\frac{1}{\varkappa^2}} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{19}{\Tight -K = \frac{1}{2}\int_{\frac{1}{\varkappa^2}}^{\infty} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{20}{\Tight -iK' = \frac{1}{2}\int_{\infty}^{0} \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}.}

In these integrations the values of $\sqrt{\zeta}$, $\sqrt{1-\zeta}$, $\sqrt{1-\varkappa^2\zeta}$ are determined by formulas \Go{\Here-e-3-42-4}{(4)}. But if $\omega$ is purely imaginary, and hence $\varkappa^2$ is a positive proper fraction and $K$, $K'$ are real and positive, the paths for $v$ are parallel to the real and imaginary axes. Taking account of the remarks at the end of \Go{\Here-s-3-25}{\S~25}, formulas \Go{\Here-e-3-42-4}{(4)} show the following:
\[\begin{array}{lcccl}
\text{In (17) are} & \sqrt{\zeta}, & \sqrt{1-\zeta}, & \sqrt{1-\varkappa^2\zeta} & \text{real and positive,}\\
\text{\dito{} (18) \dito} & \sqrt{\zeta}, & i\sqrt{1-\zeta}, & \sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito}\\
\text{\dito{} (19) \dito} & \sqrt{\zeta}, & i\sqrt{1-\zeta}, & i\sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito}\\
\text{\dito{} (20) \dito} & -i\sqrt{\zeta}, & \sqrt{1-\zeta}, & \sqrt{1-\varkappa^2\zeta} & \text{\dito{} \dito{} \dito},
\end{array}
\Sic{3x518}\]
and $\sqrt{\zeta}$ has neither a maximum nor a minimum on any of the paths of integration. We can therefore define $K$, $K'$ by the following four \emph{real integrals} with positive square root:
\[K = \frac{1}{2}\int_0^1 \frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{1}{2}\int_{\frac{1}{\varkappa^2}}^{\infty} \frac{d\zeta}{\sqrt{\zeta(\zeta-1)(\varkappa^2\zeta-1)}},\]
\[\Tight K' = \frac{1}{2}\int_{-\infty}^{0} \frac{d\zeta}{\sqrt{-\zeta(1-\zeta)(1-\varkappa^2\zeta)}} = \frac{1}{2}\int_1^{\frac{1}{\varkappa^2}} \frac{d\zeta}{\sqrt{\zeta(\zeta-1)(1-\varkappa^2\zeta)}}.\]

\NextFolio{3}{141}\WSec{3}{43}{Jacobi's functions $\Theta(v)$, $H(v)$.}{Jacobi’s functions Θ(v), H(v).}
If we consider the $\vartheta$-functions of the variable $u$ as functions of $v$, we get the Jacobi $\Theta$-functions. We set
\Weq{e-3-43-1}{1}{\begin{aligned}
\vartheta_{01}\left(\frac{v}{2K}, \omega\right) &= \Theta(v),\\
\vartheta_{11}\left(\frac{v}{2K}, \omega\right) &= H(v).
\end{aligned}}
Then $\Theta(v)$, $H(v)$ can be written as functions $t(v,2K,2iK')$\Sic{3x519}, and by \Go{\Here-s-3-25}{\S~25} we have
\Weq{}{2}{\begin{aligned}
\Theta(v) &= 1 - 2q\cos\frac{\pi v}{K} + 2q^4\cos\frac{2\pi v}{K} - 2q^9\cos\frac{3\pi v}{K} + \cdots\\
H(v) &= 2q^{\frac{1}{4}}\sin\frac{\pi v}{2K} - 2q^{\frac{9}{4}}\sin\frac{3\pi v}{2K} + 2q^{\frac{25}{4}}\sin\frac{5\pi v}{2K} - \cdots\\
q &= e^{-\frac{\pi K'}{K}}.
\end{aligned}}

By \Go{\Here-e-3-21-8}{\S~21 (8)},
\Weq{e-3-43-3}{3}{\begin{aligned}
H(v) &= -ie^{-\frac{\pi K'}{4K}+\frac{\pi iv}{2K}}\Theta(v+iK'),\\
\Theta(v) &= -ie^{-\frac{\pi K'}{4K}+\frac{\pi iv}{2K}}H(v+iK').
\end{aligned}}
Further,
\Weq{e-3-43-4}{4}{\begin{aligned}
\vartheta_{00}\left(\frac{v}{2K}, \omega\right) &= \Theta(v+K),\\
\vartheta_{10}\left(\frac{v}{2K}, \omega\right) &= H(v+K),
\end{aligned}}
so that, using formulas \Go{\Here-e-3-42-3}{(3)}, \Go{\Here-e-3-42-10}{(10)}, \Go{\Here-e-3-42-15}{(15) of the preceding section} and \Go{\Here-e-3-23-5}{(5) of \S~23}, we have
\[\sqrt{\varkappa} = \frac{H(K)}{\Theta(K)}, \qquad \sqrt{\varkappa'} = \frac{\Theta(0)}{\Theta(K)},\]
\Weq{}{5}{\Tight \begin{aligned}
&\Theta(K) = \sqrt{\frac{2K}{\pi}}, \quad \Theta(0) = \sqrt{\frac{2\varkappa'K}{\pi}}, \quad H(K) = \sqrt{\frac{2\varkappa K}{\pi}},\\
&H'(0) = \frac{\Theta(0)H(K)}{\Theta(K)} = \sqrt{\frac{2\varkappa\varkappa'K}{\pi}},
\end{aligned}}
and finally the representation of the elliptic functions:
\Weq{e-3-43-6}{6}{\Folio{3}{142}\begin{aligned}
\frac{H(v)}{\Theta(v)} &= \sqrt{\varkappa}\sn v,\\
\frac{H(v+K)}{\Theta(v)} &= \sqrt{\frac{\varkappa}{\varkappa'}}\cn v,\\
\frac{\Theta(v+K)}{\Theta(v)} &= \frac{1}{\sqrt{\varkappa'}}\dn v.
\end{aligned}}

As follows readily from \Go{\Here-e-3-43-3}{(3)}, the functions $\Theta$, $H$ have the periodicity expressed by the following equations:
\Weq{e-3-43-7}{7}{\begin{aligned}
\Theta(v+2nK) &= \Theta(v),\\
\Theta(v+2niK') &= (-1)^n e^{\frac{n^2\pi K'}{K}-\frac{\pi inv}{K}}\Theta(v),
\end{aligned}}
\Weq{e-3-43-8}{8}{\Tight \begin{aligned}
H(v+2nK) &= (-1)^n H(v),\\
H(v+2niK') &= (-1)^n e^{\frac{n^2\pi K'}{K}-\frac{\pi inv}{K}}H(v).
\end{aligned}}

It is sometimes useful to combine equations \Go{\Here-e-3-43-3}{(3)}, \Go{\Here-e-3-43-7}{(7)}, \Go{\Here-e-3-43-8}{(8)} as follows:
\Weq{}{9}{\Phi(v+niK') = i^n e^{\frac{n^2\pi}{4}\frac{K'}{K}-\frac{\pi inv}{2K}}\Psi(v),\Sic{3x520}}
where, if $n$ is \emph{even}, $\Phi$ and $\Psi$ are both to be taken equal to $\Theta$ or both equal to $H$, while if $n$ is odd, we are to put $\Phi=\Theta$, $\Psi=H$ or $\Phi=H$, $\Psi=\Theta$.

From \Go{\Here-e-3-22-2}{\S~22 (2)}, \Go{\Here-e-3-22-4}{(4)} we get the addition formulas
\Weq{}{10}{\begin{aligned}
\Theta^2(0)\Theta(u+v)\Theta(u-v) &= \Theta^2(u)\Theta^2(v) - H^2(u)H^2(v),\\
\Theta^2(0)H(u+v)H(u-v) &= H^2(u)\Theta^2(v) - \Theta^2(u)H^2(v),
\end{aligned}}
for which we can also write
\Weq{e-3-43-11}{11}{\begin{aligned}
\Theta^2(0)\Theta(u+v)\Theta(u-v) &= \Theta^2(u)\Theta^2(v)(1-\varkappa^2\sn^2u\sn^2v),\\
\Theta^2(0)H(u+v)H(u-v) &= \Theta^2(u)\Theta^2(v)\varkappa(\sn^2u-\sn^2v).
\end{aligned}}

We now turn to transferring the theorems about the $\vartheta$-functions to the elliptic functions, and we begin with the addition theorem.

\WSec{3}{44}{Addition theorem of the elliptic functions.}{Addition theorem of the elliptic functions.}
From the four $\vartheta$-functions we can form twelve quotients in all, which by \Go{\Here-s-3-42}{\S~42} can be expressed in terms of elliptic functions. If we form these quotients for the argument $u+v$, then by \Go{\Here-s-3-22}{\S~22} we can express them in terms of $\vartheta$-functions of $u$ and of $v$ separately, and hence also in terms of the corresponding elliptic functions, always in such a way that the denominator
\NFolio{3}{143}contains only squares of $\vartheta$ and thus is expressed rationally in terms of $\sn^2 u$, $\sn^2 v$. To work through an example, take formula \Go{\Here-e-3-22-5}{(5) of \S~22} and divide it once by \Go{\Here-e-3-22-1}{(1)} and then by \Go{\Here-e-3-22-4}{(4)}, the first time replacing $v$ by $-v$ in \Go{\Here-e-3-22-5}{(5)}. This gives
\[\begin{aligned}
\frac{\vartheta_{01}\vartheta_{10}}{\vartheta_{00}^2}\,\frac{\vartheta_{11}(u+v)}{\vartheta_{00}(u+v)} &= \frac{\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) + \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v)}{\vartheta_{00}^2(u)\vartheta_{00}^2(v) + \vartheta_{11}^2(u)\vartheta_{11}^2(v)},\\
\frac{\vartheta_{10}}{\vartheta_{01}}\,\frac{\vartheta_{00}(u+v)}{\vartheta_{11}(u+v)} &= \frac{\vartheta_{00}(u)\vartheta_{11}(u)\vartheta_{01}(v)\vartheta_{10}(v) - \vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{00}(v)\vartheta_{11}(v)}{\vartheta_{11}^2(u)\vartheta_{01}^2(v) - \vartheta_{01}^2(u)\vartheta_{11}^2(v)};
\end{aligned}\]
and if we replace $u$, $v$ by $u:2K$, $v:2K$, \Go{\Here-e-3-42-10}{\S~42 (10)} lets us express everything in terms of elliptic functions. In this way we get
\Weq{e-3-44-1}{1}{\frac{\sn(u+v)}{\dn(u+v)} = \frac{\dn u\,\sn u\,\cn v + \dn v\,\sn v\,\cn u}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-2}{2}{\Tight \frac{\dn(u+v)}{\sn(u+v)} = \frac{\dn u\,\sn u\,\cn v - \dn v\,\sn v\,\cn u}{\sn^2u - \sn^2v}.}

In the same way, formulas \Go{\Here-e-3-22-6}{(6)}, \Go{\Here-e-3-22-3}{(3)}, \Go{\Here-e-3-22-4}{(4)}; \Go{\Here-e-3-22-7}{(7)}, \Go{\Here-e-3-22-2}{(2)}, \Go{\Here-e-3-22-4}{(4)}; \Go{\Here-e-3-22-8}{(8)}, \Go{\Here-e-3-22-2}{(2)}, \Go{\Here-e-3-22-3}{(3)}; \Go{\Here-e-3-22-9}{(9)}, \Go{\Here-e-3-22-1}{(1)}, \Go{\Here-e-3-22-2}{(2)}; \Go{\Here-e-3-22-10}{(10)}, \Go{\Here-e-3-22-1}{(1)}, \Go{\Here-e-3-22-3}{(3) of \S~22} give:
\Weq{}{3}{\frac{\sn(u+v)}{\cn(u+v)} = \frac{\cn u\,\sn u\,\dn v + \cn v\,\sn v\,\dn u}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{}{4}{\Tight \frac{\cn(u+v)}{\sn(u+v)} = \frac{\cn u\,\sn u\,\dn v - \cn v\,\sn v\,\dn u}{\sn^2u - \sn^2v},}
\Weq{e-3-44-5}{5}{\Tight \sn(u+v) = \frac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{6}{\Tight \frac{1}{\sn(u+v)} = \frac{\sn u\,\cn v\,\dn v - \sn v\,\cn u\,\dn u}{\sn^2u - \sn^2v},}
\Weq{e-3-44-7}{7}{\Tight \cn(u+v) = \frac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{8}{\Tight \frac{1}{\cn(u+v)} = \frac{\cn u\,\cn v + \sn u\,\sn v\,\dn u\,\dn v}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-9}{9}{\Tight \dn(u+v) = \frac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{10}{\Folio{3}{144}\frac{1}{\dn(u+v)} = \frac{\dn u\,\dn v + \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v},}
\Weq{}{11}{\Tight \frac{\dn(u+v)}{\cn(u+v)} = \frac{\dn u\,\dn v\,\cn u\,\cn v + \varkappa'^2\sn u\,\sn v}{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v},}
\Weq{e-3-44-12}{12}{\Tight \frac{\cn(u+v)}{\dn(u+v)} = \frac{\dn u\,\dn v\,\cn u\,\cn v - \varkappa'^2\sn u\,\sn v}{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v}.}

We can derive a variety of other formulas in the same way. We give the following three, which follow by dividing \Go{\Here-e-3-22-4}{\S~22 (4)}, \Go{\Here-e-3-22-3}{(3)}, \Go{\Here-e-3-22-1}{(1)} by \Go{\Here-e-3-44-2}{(2)}:
\Weq{e-3-44-13}{13}{\sn(u+v)\,\sn(u-v) = \frac{\sn^2u - \sn^2v}{1 - \varkappa^2\sn^2u\,\sn^2v},\Sic{3x521}}
\Weq{}{14}{\Tight \cn(u+v)\,\cn(u-v) = \frac{\cn^2u\,\cn^2v - \varkappa'^2\sn^2u\,\sn^2v}{1 - \varkappa^2\sn^2u\,\sn^2v},}
\Weq{}{15}{\Tight \dn(u+v)\,\dn(u-v) = \frac{\dn^2u\,\dn^2v + \varkappa^2\varkappa'^2\sn^2u\,\sn^2v}{1 - \varkappa^2\sn^2u\,\sn^2v}.}

The most important of these formulas are \Go{\Here-e-3-44-5}{(5)}, \Go{\Here-e-3-44-7}{(7)}, \Go{\Here-e-3-44-9}{(9)}; all the others can be derived from them, though the calculations are lengthy. For ease of reference we repeat them here:
\Weq{e-3-44-16}{16}{\begin{aligned}
\sn(u+v) &= \frac{\sn u\,\cn v\,\dn v + \sn v\,\cn u\,\dn u}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\cn(u+v) &= \frac{\cn u\,\cn v - \sn u\,\sn v\,\dn u\,\dn v}{1 - \varkappa^2\sn^2u\,\sn^2v},\\
\dn(u+v) &= \frac{\dn u\,\dn v - \varkappa^2\sn u\,\sn v\,\cn u\,\cn v}{1 - \varkappa^2\sn^2u\,\sn^2v}.
\end{aligned}}

Combining two of these equations at a time gives, among others, the following forms:
\Weq{}{17}{\begin{aligned}
\cn(u+v)\,\dn u\,\dn v - \dn(u+v)\,\cn u\,\cn v &= -\varkappa'^2\sn u\,\sn v\\
\dn(u+v)\,\sn u\,\cn v - \sn(u+v)\,\dn u &= -\cn u\,\sn v,\\
\sn(u+v)\,\cn u - \cn(u+v)\,\sn u\,\dn v &= \dn u\,\sn v,\\
\cn(u+v)\,\cn u + \sn(u+v)\,\sn u\,\dn v &= \cn v.
\end{aligned}}

We first apply formulas \Go{\Here-e-3-44-16}{(16)} to establish the periodicity of the elliptic functions, which of course can also be derived from \Go{\Here-s-3-21}{\S~21}. Setting $v = \pm K$, $v = K + iK'$ in \Go{\Here-e-3-44-16}{(16)} gives, by \Go{\Here-e-3-42-16}{\S~42 (16)}:
\Weq{e-3-44-18}{18}{\Folio{3}{145}\begin{aligned}
\sn(u \pm K) &= \pm\frac{\cn u}{\dn u},\\
\cn(u \pm K) &= \mp\frac{\varkappa'\,\sn u}{\dn u},\\
\dn(u \pm K) &= \frac{\varkappa'}{\dn u},
\end{aligned}}
\Weq{e-3-44-19}{19}{\Tight \begin{aligned}
\sn(u + K + iK') &= \frac{1}{\varkappa}\,\frac{\dn u}{\cn u},\\
\cn(u + K + iK') &= -\frac{i\varkappa'}{\varkappa}\,\frac{1}{\cn u},\\
\dn(u + K + iK') &= \frac{i\varkappa'\,\sn u}{\cn u};
\end{aligned}\Sic{3x523}}
and if in \Go{\Here-e-3-44-19}{(19)} we replace $u$ by $u - K$, we get
\Weq{e-3-44-20}{20}{\begin{aligned}
\sn(u + iK') &= \frac{1}{\varkappa}\,\frac{1}{\sn u},\\
\cn(u + iK') &= -\frac{i}{\varkappa}\,\frac{\dn u}{\sn u},\\
\dn(u + iK') &= -i\,\frac{\cn u}{\sn u}.
\end{aligned}}

Formulas \Go{\Here-e-3-44-20}{(20)} show that the three functions $\sn u$, $\cn u$, $\dn u$ become infinite for $u = iK'$. Taking quotients of any two of them, we get
\Weq{e-3-44-21}{21}{\begin{aligned}
\lim \frac{\sn u}{\cn u} &= i\\
\lim \frac{\sn u}{\dn u} &= \frac{i}{\varkappa}
\end{aligned}\qquad \text{for } u = iK'.\Sic{3x522}}

With the help of relations \Go{\Here-e-3-44-18}{(18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)} we can derive three others from each addition formula by replacing $u$ by $u + K$, $u + K + iK'$, $u + iK'$, that is, by making the interchanges set out in the following table:
\[\begin{array}{ccc}
\sn u, & \cn u, & \dn u, \\ \hline
\dfrac{\cn u}{\dn u}, & \dfrac{-\varkappa'\,\sn u}{\dn u}, & \dfrac{\varkappa'}{\dn u}, \\[2ex]
\dfrac{1}{\varkappa}\dfrac{\dn u}{\cn u}, & \dfrac{-i\varkappa'}{\varkappa\,\cn u}, & \dfrac{i\varkappa'\,\sn u}{\cn u}, \\[2ex]
\dfrac{1}{\varkappa\,\sn u}, & \dfrac{-i\,\dn u}{\varkappa\,\sn u}, & \dfrac{-i\,\cn u}{\sn u},
\end{array}\]
\NFolio{3}{146}and applying the same interchanges to $\sn(u \pm v)$, $\cn(u \pm v)$, $\dn(u \pm v)$ as well. In this way, for example, the three formulas \Go{\Here-e-3-44-16}{(16)} give the twelve formulas \Go{\Here-e-3-44-1}{(1)} to \Go{\Here-e-3-44-12}{(12)}.

If we apply these interchanges to relations \Go{\Here-e-3-44-18}{(18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)} themselves, we get
\Weq{}{22}{\begin{aligned}
\sn(u+2K) &= -\sn u, & \sn(u+2iK') &= \sn u,\\
\cn(u+2K) &= -\cn u, & \cn(u+2iK') &= -\cn u,\\
\dn(u+2K) &= \dn u, & \dn(u+2iK') &= -\dn u.
\end{aligned}}

Thus the common periods of these three functions are $4K$, $4iK'$; but $\sn u$ also has period $2iK'$, $\dn u$ period $2K$, and $\cn u$ period $2K + 2iK'$.

We are only putting the theorem on $\Theta$-functions (\Go{\Here-s-3-21}{\S~21}) in another form when we state the following theorem:

\emph{Every doubly periodic function of $v$ with periods $2K$, $2iK'$ (which has the character of a rational function everywhere) is, if it is even, a rational function of $\sn^2v$, and if it is odd, the product of $\sn v\,\cn v\,\dn v$ with a rational function of $\sn^2v$.}

In this way we can turn any theorem concerning homogeneous functions of order zero in $\vartheta$-functions into a theorem on elliptic functions, and in turn get corresponding theorems on elliptic integrals. We see at once that the addition formulas \Go{\Here-e-3-44-16}{(16)} are none other than formulas \Go{\Here-e-3-13-17}{(17) of \S~13} in the first chapter. In the same way the theory of transformations of the $\vartheta$-functions gives us a solution to Jacobi's transformation problem for elliptic integrals, as we set it out in \Go{\Here-s-3-8}{\S~8}.

We shall show this for the two principal transformations of the second order that we called the Gauss and Landen transformations in \Go{\Here-s-3-32}{\S~32} as in \Go{\Here-s-3-9}{\S~9}. By \Go{\Here-s-3-32}{\S~32}, for the Gauss transformation we have
\Weq{e-3-44-23}{23}{\frac{\vartheta_{10}\left(0,\dfrac{\omega}{2}\right)\vartheta_{11}\left(u,\dfrac{\omega}{2}\right)}{\vartheta_{00}\left(0,\dfrac{\omega}{2}\right)\vartheta_{01}\left(u,\dfrac{\omega}{2}\right)} = \frac{2\,\vartheta_{01}(u)\,\vartheta_{11}(u)}{\vartheta_{01}^2(u) + \vartheta_{11}^2(u)},}
\Weq{e-3-44-24}{24}{\Tight \frac{\vartheta_{10}\left(0,\dfrac{\omega}{2}\right)^2}{\vartheta_{00}\left(0,\dfrac{\omega}{2}\right)^2} = \frac{2\,\vartheta_{10}\,\vartheta_{00}}{\vartheta_{00}^2 + \vartheta_{10}^2} = \frac{2\sqrt{\varkappa}}{1+\varkappa},}
\Weq{e-3-44-25}{25}{\Folio{3}{147}\vartheta_{00}\left(0,\frac{\omega}{2}\right)^{2}=\vartheta_{00}^{2}+\vartheta_{10}^{2}=(1+\varkappa)\,\vartheta_{00}^{2}.}

Thus by \Go{\Here-s-3-42}{\S~42} we get a relation between elliptic functions with two different moduli. If $\lambda$, $L$, $L'$ come from $\varkappa$, $K$, $K'$ by the interchange $\left(\omega,\dfrac{\omega}{2}\right)$, then by \Go{\Here-e-3-44-23}{(23)}, \Go{\Here-e-3-44-24}{(24)}, \Go{\Here-e-3-44-25}{(25)} we have
\Weq{e-3-44-26}{26}{\lambda=\frac{2\sqrt{\varkappa}}{1+\varkappa},\quad L=(1+\varkappa)\,K,\quad 2L'=(1+\varkappa)\,K',\Sic{3x524}}
\Weq{}{27}{\Tight \sn\bigl[(1+\varkappa)\,v,\ \lambda\bigr]=\frac{(1+\varkappa)\sn v}{1+\varkappa\sn^{2}v},}
with the modulus shown as a second argument of sn for clarity.

For the Landen transformation we have
\[\begin{aligned}
\frac{\vartheta_{11}(2u,\,2\omega)}{\vartheta_{01}(2u,\,2\omega)}&=\frac{\vartheta_{10}(u)\,\vartheta_{11}(u)}{\vartheta_{00}(u)\,\vartheta_{01}(u)},\\[4pt]
\frac{\vartheta_{01}(0,\,2\omega)^{2}}{\vartheta_{00}(0,\,2\omega)^{2}}&=\frac{2\,\vartheta_{00}\vartheta_{01}}{\vartheta_{00}^{2}+\vartheta_{01}^{2}}=\frac{2\sqrt{\varkappa'}}{1+\varkappa'},\\[4pt]
2\,\vartheta_{00}^{2}(0,\,2\omega)&=(1+\varkappa')\,\vartheta_{00}^{2};
\end{aligned}\]
hence, if $\lambda$, $\lambda'$, $L$, $L'$ come from $\varkappa$, $\varkappa'$, $K$, $K'$ by the interchange $(\omega,2\omega)$, we get
\Weq{e-3-44-28}{28}{\begin{aligned}
\lambda'&=\frac{2\sqrt{\varkappa'}}{1+\varkappa'}, \qquad \sqrt{\lambda}=\frac{\varkappa}{1+\varkappa'}, \qquad \lambda=\frac{1-\varkappa'}{1+\varkappa'},\\[4pt]
2L&=(1+\varkappa')\,K, \qquad\qquad\qquad L'=(1+\varkappa')\,K',
\end{aligned}}
\Weq{e-3-44-29}{29}{\Tight \sn\bigl[(1+\varkappa')\,v,\ \lambda\bigr]=\frac{(1+\varkappa')\sn v\cn v}{\dn v},}
and by \Go{\Here-s-3-42}{\S~42} we recognize in \Go{\Here-e-3-44-26}{(26)} to \Go{\Here-e-3-44-29}{(29)} formulas \Go{\Here-e-3-9-2}{(2)} and \Go{\Here-e-3-9-4}{(4) of \S~9}.

\WSec{3}{45}{The linear transformation of the elliptic functions.}{The linear transformation of the elliptic functions.}
The effect of the linear transformation on the elliptic functions is most readily seen from their representation in terms of the $\sigma$-functions. From \Go{\Here-e-3-42-4}{(4)} or \Go{\Here-e-3-42-10}{(10), \S~42}, and formulas \Go{\Here-e-3-37-4}{(4)}, \Go{\Here-e-3-37-6}{(6) of \S~37} we get:
\Weq{e-3-45-1}{1}{\Folio{3}{148}\begin{aligned}
\frac{\omega_{1}}{2K}\sn\frac{2Ku}{\omega_{1}}&=\frac{\sigma(u)}{\sigma_{01}(u)},\\
\cn\frac{2Ku}{\omega_{1}}&=\frac{\sigma_{10}(u)}{\sigma_{01}(u)},\\
\dn\frac{2Ku}{\omega_{1}}&=\frac{\sigma_{00}(u)}{\sigma_{01}(u)};
\end{aligned}}
or, using the homogeneity of the $\sigma$-function [\Go{\Here-e-3-37-8}{\S~37 (8)}]:
\Weq{e-3-45-2}{2}{\begin{aligned}
\sn v&=\frac{\sigma(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')},\\
\cn v&=\frac{\sigma_{10}(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')},\\
\dn v&=\frac{\sigma_{00}(v,\,2K,\,2iK')}{\sigma_{01}(v,\,2K,\,2iK')}.
\end{aligned}}

The $\sigma$-functions on the right of \Go{\Here-e-3-45-2}{(2)} depend only on the two variables $v$, $\omega$, and the first thing to determine is how these functions change under the fundamental transformations
\[(\omega,\ \omega+1), \qquad \left(\omega,\ -\frac{1}{\omega}\right).\]
Since
\[\pi\,\vartheta_{00}^{2}=2K, \qquad 2iK'=2\omega K,\]
\Go{\Here-e-3-31-6}{\S~31 (6)} and \Go{\Here-e-3-31-11}{(11)} give the corresponding changes:
\[\begin{aligned}
&\omega, && 2K, && 2iK', && \varkappa, && \varkappa',\\
&\omega+1, && 2\varkappa'K, && 2\varkappa'(K+iK'), && \frac{i\varkappa}{\varkappa'}, && \frac{1}{\varkappa'},\\
&-\frac{1}{\omega}, && 2K', && 2iK, && \varkappa', && \varkappa.
\end{aligned}\]

If for the moment we put
\[f(v,\omega)=\sigma(v,\,2K,\,2iK'),\]
we get:
\[\begin{aligned}
f(v,\omega+1)&=\sigma\bigl[v,\,2\varkappa'K,\,2\varkappa'(K+iK')\bigr]\\
&=\sigma(v,\,2\varkappa'K,\,2\varkappa'iK')\ \text{[by \S\,35\,(7)]}\\
&=\varkappa'\,\sigma\!\left(\frac{v}{\varkappa'},\,2K,\,2iK'\right)\ \text{[by \S\,37\,(8)]},\\
f\!\left(v,-\frac{1}{\omega}\right)&=\sigma(v,\,2K',\,2iK)\\
&=\sigma(v,\,-2iK,\,2K')\ \text{[by \S\,35\,(7)]}\\
&=-i\,\sigma(iv,\,2K,\,2iK')\ \text{[by \S\,37\,(8)]}.
\end{aligned}\]
\NFolio{3}{149}If we do the same for the other three $\sigma$-functions and take \Go{\Here-e-3-36-7}{\S~36 (7)} into account, we get the following corresponding interchanges:
\Weq{e-3-45-3}{3}{\begin{aligned}
&\omega, && \sigma(v), && \sigma_{00}(v), && \sigma_{01}(v), && \sigma_{10}(v),\\
&\omega+1, && \varkappa'\sigma\!\left(\frac{v}{\varkappa'}\right), && \sigma_{01}\!\left(\frac{v}{\varkappa'}\right), && \sigma_{00}\!\left(\frac{v}{\varkappa'}\right), && \sigma_{10}\!\left(\frac{v}{\varkappa'}\right),\\
&-\frac{1}{\omega}, && -i\,\sigma(iv), && \sigma_{00}(iv), && \sigma_{10}(iv), && \sigma_{01}(iv),
\end{aligned}}
where the periods are $2K$, $2iK'$. From these, by \Go{\Here-e-3-45-2}{(2)}, we get the first two linear transformations of the elliptic functions:
\Weq{e-3-45-4}{4}{\begin{aligned}
\sn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\varkappa'\,\frac{\sn v}{\dn v},\\
\cn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\frac{\cn v}{\dn v},\\
\dn\left(\varkappa'v,\,\frac{i\varkappa}{\varkappa'}\right)&=\frac{1}{\dn v}.
\end{aligned}}
\Weq{e-3-45-5}{5}{\Tight \begin{aligned}
\sn(iv,\varkappa')&=i\,\frac{\sn v}{\cn v},\\
\cn(iv,\varkappa')&=\frac{1}{\cn v},\\
\dn(iv,\varkappa')&=\frac{\dn v}{\cn v}.
\end{aligned}}

By \Go{\Here-e-3-44-21}{\S~44 (21)}, the first formula in \Go{\Here-e-3-45-5}{(5)} shows that $\sn(v,\varkappa')=1$ when $v=K'$. This gives, by \Go{\Here-e-3-42-17}{\S~42 (17)}, the second commonly used representation of $K'$:
\Weq{}{6}{K'=\frac{1}{2}\int\limits_{0}^{1}\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa'^{2}\zeta)}}.}

Repeated application of \Go{\Here-e-3-45-4}{(4)} and \Go{\Here-e-3-45-5}{(5)} gives the remaining cases of the linear transformation. If we put $iv$, $\varkappa'$ in place of $v$, $\varkappa$ in \Go{\Here-e-3-45-4}{(4)} and apply \Go{\Here-e-3-45-5}{(5)}, we find:
\Weq{}{7}{\begin{aligned}
\sn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=i\varkappa\,\frac{\sn v}{\dn v},\\
\cn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=\frac{1}{\dn v},\\
\dn\left(i\varkappa v,\,\frac{i\varkappa'}{\varkappa}\right)&=\frac{\cn v}{\dn v}.
\end{aligned}}

\NFolio{3}{150}If, conversely, we replace $v$, $\varkappa$, $\varkappa'$ in \Go{\Here-e-3-45-5}{(5)} by $\varkappa'v$, $\dfrac{i\varkappa}{\varkappa'}$, $\dfrac{1}{\varkappa'}$ and apply \Go{\Here-e-3-45-4}{(4)}, we get:
\Weq{}{8}{\begin{aligned}
\sn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=i\varkappa'\,\frac{\sn v}{\cn v},\\
\cn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=\frac{\dn v}{\cn v},\\
\dn\left(i\varkappa'v,\,\frac{1}{\varkappa'}\right)&=\frac{1}{\cn v}.
\end{aligned}}

If here we again replace $v$ by $iv$ and $\varkappa$, $\varkappa'$ by $\varkappa'$, $\varkappa$ and apply \Go{\Here-e-3-45-5}{(5)}, we find:
\Weq{e-3-45-9}{9}{\begin{aligned}
\sn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\varkappa\sn v,\\
\cn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\dn v,\\
\dn\left(\varkappa v,\,\frac{1}{\varkappa}\right)&=\cn v.
\end{aligned}}
This exhausts the six classes of linear transformations, since further repetition gives no new formulas.

\WSec{3}{46}{Weierstrass's $\wp$-function.}{Weierstrass’s ℘-function.}
The linear transformations of the elliptic functions suggest looking for an elliptic function that, like the $\sigma$-function itself, remains unchanged under linear transformations. To construct such a function, we first write equations \Go{\Here-e-3-45-1}{(1) of the preceding section} as follows:
\Weq{e-3-46-1}{1}{\begin{aligned}
\frac{\sigma_{10}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{\cn v}{\sn v},\\
\frac{\sigma_{00}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{\dn v}{\sn v},\\
\frac{\sigma_{01}(u)}{\sigma(u)}&=\frac{2K}{\omega_{1}}\,\frac{1}{\sn v},
\end{aligned}}
where for brevity we have put
\Weq{}{2}{v=\frac{2Ku}{\omega_{1}}.}
From this, using the relations
\[\Folio{3}{151}\cn^2v = 1-\sn^2v, \qquad \dn^2v = 1-\varkappa^2\sn^2v,\]
we infer:
\[\begin{aligned}
\frac{\sigma_{01}^2(u)}{\sigma^2(u)}-\frac{\sigma_{10}^2(u)}{\sigma^2(u)} &= \frac{4K^2}{\omega_1^2}, \\
\frac{\sigma_{01}^2(u)}{\sigma^2(u)}-\frac{\sigma_{00}^2(u)}{\sigma^2(u)} &= \frac{4K^2}{\omega_1^2}\varkappa^2.
\end{aligned}\]

We can therefore choose three quantities $e_1$, $e_2$, $e_3$ independent of $u$ (and thus depending only on $\omega_1$, $\omega_2$) so that
\Weq{e-3-46-3}{3}{\frac{\sigma_{10}^2(u)}{\sigma^2(u)}+e_1 = \frac{\sigma_{00}^2(u)}{\sigma^2(u)}+e_2 = \frac{\sigma_{01}^2(u)}{\sigma^2(u)}+e_3 = \wp(u),}
where $\wp(u)$ is a new doubly periodic function defined by \Go{\Here-e-3-46-3}{(3)}. The quantities $e_1$, $e_2$, $e_3$ can be chosen arbitrarily, provided only that they satisfy the conditions
\Weq{}{4}{e_1-e_3 = \frac{4K^2}{\omega_1^2}, \quad e_2-e_3 = \frac{4K^2}{\omega_1^2}\varkappa^2.}
We are therefore free to add the condition
\Weq{}{5}{e_1+e_2+e_3 = 0.}
to determine them completely. This gives the following expressions for $e_1$, $e_2$, $e_3$:
\Weq{}{6}{\begin{aligned}
e_1 &= \frac{4K^2}{\omega_1^2}\frac{1+\varkappa'^2}{3}, \\
e_2 &= -\frac{4K^2}{\omega_1^2}\frac{\varkappa'^2-\varkappa^2}{3}, \\
e_3 &= -\frac{4K^2}{\omega_1^2}\frac{1+\varkappa^2}{3}.
\end{aligned}}

The function $\wp(u)$, with periods $\omega_1$, $\omega_2$, is now expressed by \Go{\Here-e-3-46-1}{(1)} as:
\Weq{e-3-46-7}{7}{\wp(u) = \frac{4K^2}{\omega_1^2}\left(\frac{1}{\sn^2v}-\frac{1+\varkappa^2}{3}\right).}

The function $\wp(u)$ has the desired property of remaining unchanged under linear transformations, as we see from the expression
\Weq{e-3-46-8}{8}{\wp(u) = \frac{1}{3}\frac{\sigma_{00}^2(u)+\sigma_{01}^2(u)+\sigma_{10}^2(u)}{\sigma^2(u)}.}

By \Go{\Here-e-3-46-3}{(3)}, a linear transformation interchanges the $e_1$, $e_2$, $e_3$ in the same way as the $\sigma_{10}$, $\sigma_{00}$, $\sigma_{01}$; a symmetric function of them is therefore unchanged under a linear transformation
\NFolio{3}{152}and is called an \emph{invariant}. There are two fundamental ones, which we denote by $g_2$, $g_3$:
\Weq{e-3-46-9}{9}{\begin{aligned}
g_2 &= -4(e_2e_3+e_3e_1+e_1e_2) = 2(e_1^2+e_2^2+e_3^2) \\
&= \frac{64}{3}\frac{K^4}{\omega_1^4}(1-\varkappa^2\varkappa'^2),
\end{aligned}}
\Weq{e-3-46-10}{10}{\Tight g_3 = 4e_1e_2e_3 = \frac{2^8}{27}\frac{K^6}{\omega_1^6}(2+\varkappa^2\varkappa'^2)(\varkappa'^2-\varkappa^2);}
and we add the function known as the \emph{discriminant}:
\Weq{e-3-46-11}{11}{\begin{aligned}
G &= (e_2-e_3)^2(e_3-e_1)^2(e_1-e_2)^2 = \frac{1}{16}(g_2^3-27g_3^2) \\
&= \frac{(2K)^{12}}{\omega_1^{12}}\varkappa^4\varkappa'^4,
\end{aligned}}
for which, by \Go{\Here-e-3-42-3}{\S~42 (3)}, \Go{\Here-e-3-42-15}{(15)}\Sic{3x525} and \Go{\Here-e-3-34-2}{\S~34 (2)}, we may also write:
\Weq{e-3-46-12}{12}{G = \frac{2^8\pi^{12}\eta(\omega)^{24}}{\omega_1^{12}}.}
$\wp(u)$, $g_2$, $g_3$, $G$ are homogeneous functions, as the following relations show, with $\lambda$ an arbitrary factor:
\Weq{e-3-46-13}{13}{\begin{aligned}
\wp(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-2}\wp(u, \omega_1, \omega_2), \\
\wp'(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-3}\wp'(u, \omega_1, \omega_2), \\
g_2(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-4}g_2(\omega_1, \omega_2), \\
g_3(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-6}g_3(\omega_1, \omega_2), \\
G(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-12}G(\omega_1, \omega_2).
\end{aligned}}

If, as in \Go{\Here-e-3-45-2}{\S~45 (2)}, we put
\[\omega_1 = 2K, \qquad \omega_2 = 2iK',\]
we get:
\Weq{}{14}{\begin{aligned}
e_1 &= \frac{1+\varkappa'^2}{3}, \quad e_2 = -\frac{\varkappa'^2-\varkappa^2}{3}, \quad e_3 = -\frac{1+\varkappa^2}{3}, \\
g_2 &= \frac{4}{3}(1-\varkappa^2\varkappa'^2), \quad g_3 = \frac{4}{27}(\varkappa'^2-\varkappa^2)(2+\varkappa^2\varkappa'^2), \\
G &= \varkappa^4\varkappa'^4.
\end{aligned}}

If we eliminate $\omega_1$ from the general expressions \Go{\Here-e-3-46-9}{(9)}, \Go{\Here-e-3-46-10}{(10)}, \Go{\Here-e-3-46-11}{(11)} for $g_2$, $g_3$, $G$, we get homogeneous functions of order zero, hence functions of $\omega$ alone, which remain \emph{unchanged under linear transformations}. Such functions are $g_2^3:G$, $g_3^2:G$. From among these functions, which can all be expressed in terms of one another, we single out one that we denote by
\NFolio{3}{153}$j(\omega)$ and call simply the \emph{invariant}, defining it by:
\Weq{e-3-46-15}{15}{j(\omega) = 2^8\frac{(1-\varkappa^2\varkappa'^2)^3}{\varkappa^4\varkappa'^4}.}
From this we get:
\Weq{e-3-46-16}{16}{\begin{aligned}
\frac{4\cdot 27g_2^3}{G} &= j(\omega), \\
\frac{4\cdot 27\cdot 27g_3^2}{G} &= j(\omega)-27\cdot 64 = \frac{64\cdot (2+\varkappa^2\varkappa'^2)^2(\varkappa'^2-\varkappa^2)^2}{\varkappa^4\varkappa'^4}.
\end{aligned}}

Viewed as a function of $\varkappa^2$, the function $j(\omega)$ has the property of remaining unchanged when $\varkappa^2$ is replaced by any of the six values
\[\varkappa^2, \quad \varkappa'^2, \quad \frac{1}{\varkappa^2}, \quad \frac{1}{\varkappa'^2}, \quad -\frac{\varkappa^2}{\varkappa'^2}, \quad -\frac{\varkappa'^2}{\varkappa^2}.\]

If we form the differential quotient of the function $\wp(u)$ from \Go{\Here-e-3-46-7}{(7)}, we get
\Weq{}{17}{\wp'(u) = -\frac{16K^3}{\omega_1^3}\frac{\cn v\,\dn v}{\sn^3v} = -2\frac{\sigma_{00}(u)\sigma_{10}(u)\sigma_{01}(u)}{\sigma(u)^3},}
and from this by \Go{\Here-e-3-46-3}{(3)}:
\Weq{e-3-46-18}{18}{\begin{aligned}
\wp'(u)^2 &= 4[\wp(u)-e_1][\wp(u)-e_2][\wp(u)-e_3] \\
&= 4\wp(u)^3-g_2\wp(u)-g_3,
\end{aligned}}
or finally
\Weq{}{19}{du = \frac{d\wp}{\sqrt{4\wp^3-g_2\wp-g_3}}.}
We see from this that the function $\wp(u)$ stands in the same relation to Weierstrass's normal form of the elliptic differential as the function $\sn v$ does to Legendre's.

\WSec{3}{47}{The elliptic transcendents of the second kind.}{The elliptic transcendents of the second kind.}
Jacobi introduced the function
\Weq{}{1}{Z(v) = \frac{\Theta'(v)}{\Theta(v)} = \frac{d\log\Theta(v)}{dv}.}
as a transcendent of the second kind. The relation of this function to the elliptic integrals of the second kind follows from formula \Go{\Here-e-3-23-16}{(16) of \S~23}. We may note at once that quite similar arguments could start from formulas \Go{\Here-e-3-23-15}{(15)}, \Go{\Here-e-3-23-17}{(17)}, \Go{\Here-e-3-23-18}{(18)} there, but would lead to no essentially new results.

\NFolio{3}{154}If we put $v:2K$ in place of $v$ there, we get from \Go{\Here-s-3-42}{\S~42} and 43:
\Weq{e-3-47-2}{2}{\begin{aligned}
\frac{d^2\log\Theta(v)}{dv^2} &= \frac{1}{4K^2}\frac{\vartheta_{01}''}{\vartheta_{01}}-\varkappa^2\sn^2v \\
&= \frac{1}{4K^2}\frac{\vartheta_{01}''}{\vartheta_{01}}-1+\dn^2v.
\end{aligned}}
We put
\Weq{}{3}{1-\frac{\vartheta_{01}''}{4K^2\vartheta_{01}} = \frac{E}{K},}
and integrate \Go{\Here-e-3-47-2}{(2)} to get
\[\frac{d\log\Theta(v)}{dv} = Z(v) = -\frac{E}{K}v+\int_0^v \dn^2v\,dv,\]
or, on putting
\Weq{}{4}{E(v) = \int_0^v \dn^2v\,dv,}
we get:
\Weq{e-3-47-5}{5}{Z(v) = E(v)-\frac{E}{K}v, \qquad \frac{dZ(v)}{dv} = \dn^2v-\frac{E}{K}.}

The functions $\Theta(v)$ and $\Theta(v+K)$ are even functions, and hence $\Theta'(0) = \Theta'(K) = 0$. Thus if we set $v=K$ in \Go{\Here-e-3-47-5}{(5)}, we find:
\Weq{}{6}{E = \int_0^K \dn^2v\,dv.}

If we now replace $dv$ by the differential
\[\frac{1}{2}\frac{d\zeta}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}\]
[\Go{\Here-e-3-42-8}{\S~42 (8)}], we get for $E(v)$ an elliptic integral \emph{of the second kind} (\Go{\Here-s-3-11}{\S~11}):
\Weq{}{7}{E(v) = \frac{1}{2}\int_0^{\zeta} \frac{d\zeta(1-\varkappa^2\zeta)}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
\Weq{}{8}{\Tight E = \frac{1}{2}\int_0^1 \frac{d\zeta(1-\varkappa^2\zeta)}{\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}},}
where the last integral is to be taken in the same sense as in \Go{\Here-e-3-42-17}{\S~42 (17)}.

\NFolio{3}{155}$E(v)$ and $Z(v)$ are \emph{odd functions} of the argument.

Logarithmic differentiation of the addition theorem for the $\Theta$-function [\Go{\Here-e-3-43-11}{\S~43 (11)}] gives:
\Weq{}{9}{Z(u+v)+Z(u-v) = 2\,Z(u) - \dfrac{2\,\varkappa^2\,\sn^2v\,\sn u\,\cn u\,\dn u}{1-\varkappa^2\,\sn^2u\,\sn^2v}.}
\Weq{e-3-47-10}{10}{\Tight Z(u+v)-Z(u-v) = 2\,Z(v) - \dfrac{2\,\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}.}

In these formulas we can also replace $Z$ by $E$, and by adding them we get [\Go{\Here-e-3-44-16}{\S~44 (16)}]:
\Weq{}{11}{E(u)+E(v)-E(u+v) = \varkappa^2\,\sn u\,\sn v\,\sn(u+v).}

This gives the periodicity properties of the function $E(u)$ if we put $v=\pm K$, $K+iK'$. But we can also get them as follows.

From the first equation of \Go{\Here-e-3-43-3}{\S~43 (3)} we have:
\[\dfrac{d\log H(v)}{dv} = Z(v+iK') + \dfrac{i\pi}{2K},\]
and hence from \Go{\Here-e-3-43-6}{\S~43 (6)} and \Go{\Here-e-3-42-11}{\S~42 (11)}:
\Weq{e-3-47-12}{12}{\begin{aligned}
Z(v+iK') &= Z(v)+\dfrac{\cn v\,\dn v}{\sn v}-\dfrac{i\pi}{2K},\\
Z(v+K) &= Z(v)-\dfrac{\varkappa^2\,\sn v\,\cn v}{\dn v}.
\end{aligned}}
Setting $v=K$ in the first of these formulas gives:
\Weq{}{13}{Z(K+iK') = -\dfrac{i\pi}{2K}.}

Applying formulas \Go{\Here-e-3-47-12}{(12)} twice [taking \Go{\Here-e-3-44-18}{\S~44 (18)}, \Go{\Here-e-3-44-20}{(20)} into account] gives:
\Weq{}{14}{\begin{aligned}
Z(v+2\,iK') &= Z(v)-\dfrac{i\pi}{K},\\
Z(v+2K) &= Z(v).
\end{aligned}}

Transferring these equations to the function $E(v)$ gives:
\Weq{e-3-47-15}{15}{\begin{aligned}
E(v+iK') &= E(v)+\dfrac{\cn v\,\dn v}{\sn v}+\dfrac{i\,E\,K'}{K}-\dfrac{i\pi}{2K},\\
E(v+K) &= E(v)+E-\dfrac{\varkappa^2\,\sn v\,\cn v}{\dn v}.
\end{aligned}}
\Weq{}{16}{\Tight \begin{aligned}
E(v+2\,iK') &= E(v)+\dfrac{2\,i\,E\,K'}{K}-\dfrac{i\pi}{K},\\
E(v+2K) &= E(v)+2\,E.
\end{aligned}}

\NFolio{3}{156}If in \Go{\Here-e-3-47-15}{(15)} we put $v=K$ and define a quantity $E'$ by the equation
\Weq{}{17}{E(K+iK') = E + i(K'-E'),}
we get the formula known as \emph{Legendre's relation}:
\Weq{e-3-47-18}{18}{EK' + KE' - KK' = \frac{\pi}{2}\,.}

We see what the quantity $E'$ introduced here means if we derive Legendre's relation a second way, using one of the linear transformations.

If we put
\[u = \frac{v}{2K}, \qquad \omega = \frac{iK'}{K}, \qquad \frac{u}{\omega} = \frac{v}{2iK'}\]
in \Go{\Here-e-3-31-11}{\S~31 (11)}, we get by \Go{\Here-e-3-43-1}{\S~43 (1)}, \Go{\Here-e-3-43-4}{(4)}:
\Weq{}{19}{\sqrt{K}\, e^{-\frac{\pi v^2}{4KK'}} \,\Theta(iv,\varkappa') = \sqrt{K'}\, H(v+K),}
and hence by logarithmic differentiation
\Weq{}{20}{iZ(iv,\varkappa') = \frac{\pi v}{2KK'} + \frac{H'(v+K)}{H(v+K)},}
or by \Go{\Here-e-3-43-6}{\S~43 (6)}
\Weq{e-3-47-21}{21}{iZ(iv,\varkappa') = \frac{\pi v}{2KK'} + Z(v) + \frac{d\log \cn v}{dv}\,.}

But by \Go{\Here-e-3-47-5}{(5)} we have
\[i\,\frac{dZ(iv,\varkappa')}{dv} = -\,\dn^2(iv,\varkappa') + \frac{E'}{K'},\]
if $E'$ is now taken to mean
\Weq{}{22}{E' = \int\limits_0^{K'} \dn^2(v,\varkappa')\, dv,\Sic{3x526}}
so that it comes from $E$ by interchanging $\varkappa$ and $\varkappa'$. Now if we put $v=0$ in \Go{\Here-e-3-47-21}{(21)} after first differentiating, we get relation \Go{\Here-e-3-47-18}{(18)} again, so $E'$ is the same quantity in both cases.

\WSec{3}{48}{The elliptic transcendents of the third kind.}{The elliptic transcendents of the third kind.}
If we integrate formula \Go{\Here-e-3-47-10}{(10) of the preceding section},
\[\frac{\Theta'(u+v)}{\Theta(u+v)} - \frac{\Theta'(u-v)}{\Theta(u-v)} = 2Z(v) - \frac{2\varkappa^2\,\sn^2 u\,\sn v\,\cn v\,\dn v}{1 - \varkappa^2\,\sn^2 u\,\sn^2 v},\]
\NFolio{3}{157}with respect to $u$, we get:
\Weq{e-3-48-1}{1}{\dfrac{1}{2}\log\dfrac{\Theta(u-v)}{\Theta(u+v)}+u\,Z(v) = \int_0^u \dfrac{\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}\,du;}
and we can add the formula derived in the same way [from \Go{\Here-e-3-43-11}{\S~43 (11)}]:
\Weq{e-3-48-2}{2}{\dfrac{1}{2}\log\dfrac{H(v-u)}{H(v+u)}+u\,Z(v) = \int_0^u \dfrac{\sn v\,\cn v\,\dn v\,du}{\sn^2u-\sn^2v},}
which, incidentally, can also be derived from \Go{\Here-e-3-48-1}{(1)}. Following Jacobi, we now put
\Weq{}{3}{\Pi(u,v) = \int_0^u \dfrac{\varkappa^2\,\sn^2u\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^2u\,\sn^2v}\,du,}
and call $\Pi(u,v)$ the transcendent \emph{of the third kind} with argument $u$ and parameter $v$. If we replace $du$ by the expression
\[\dfrac{d\zeta}{2\sqrt{\zeta(1-\zeta)(1-\varkappa^2\zeta)}}\]
and $\sn^2u$ by $\zeta$, then both \Go{\Here-e-3-48-1}{(1)} and \Go{\Here-e-3-48-2}{(2)} give an elliptic integral of the third kind, of the sort we met in \Go{\Here-s-3-11}{\S~11}.

From \Go{\Here-e-3-48-1}{(1)} we first get
\Weq{e-3-48-4}{4}{\Pi(u,v)-u\,Z(v) = \Pi(v,u)-v\,Z(u),}
that is, Jacobi's theorem on the \emph{interchange of argument and parameter}.

The function $\Pi(u,v)$ vanishes when $v=K$ or $v=K+iK'$, because $\cn v$ is zero for the first value and $\dn v$ for the second. Putting these values for $u$ in \Go{\Here-e-3-48-4}{(4)}, we therefore get
\Weq{}{5}{\begin{aligned}
\Pi(K,v) &= K\,Z(v)\\
\Pi(K+iK',v) &= (K+iK')\,Z(v)+\dfrac{i\pi v}{2K}\ [\text{\S\,47, (13)}],
\end{aligned}}
which reduces the complete integrals of the third kind to those of the second kind.

We still want to derive the addition theorem for the $\Pi$-function, which Jacobi gives in the Fund. nova, art.~53--55\footnote{C. G. J. Jacobi's gesammelte Werke, Berlin 1881, vol.~I, p.~204.}, in several
\NFolio{3}{158}forms that can be reduced to one another only with difficulty. First, from definition \Go{\Here-e-3-48-1}{(1)}, if we now denote the parameter by $a$, we get:
\Weq{e-3-48-6}{6}{\begin{aligned}
&\Pi(u+v,a)-\Pi(u,a)-\Pi(v,a)\\
&\qquad = \dfrac{1}{2}\log\dfrac{\Theta(u+v-a)}{\Theta(u+v+a)}\,\dfrac{\Theta(u+a)\,\Theta(v+a)}{\Theta(u-a)\,\Theta(v-a)}.
\end{aligned}}
It remains to express what stands under the logarithm in terms of elliptic functions.

To begin with, this is easily done, as in the passage cited from the Fundamenta, by means of the formula [\Go{\Here-e-3-43-11}{\S~43, (11)}]:
\[\Theta^2(0)\,\Theta(u+v)\,\Theta(u-v) = \Theta^2(u)\,\Theta^2(v)\,[1-\varkappa^2\,\sn^2u\,\sn^2v],\]
if we put $u\pm a$, $v\pm a$, and then $\pm a$, $u+v\pm a$, in place of $u,v$. This gives:
\[\begin{aligned}
\Theta^2(0)\,\Theta(u+v\pm 2a)\,\Theta(u-v) &= \Theta^2(u\pm a)\,\Theta^2(v\pm a)\,[1-\varkappa^2\,\sn^2(u\pm a)\,\sn^2(v\pm a)],\\
\Theta^2(0)\,\Theta(u+v\pm 2a)\,\Theta(u+v) &= \Theta^2(a)\,\Theta^2(u+v\pm a)\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v\pm a)],
\end{aligned}\]
from which we get:
\Weq{e-3-48-7}{7}{\dfrac{\Theta(u+v-a)\,\Theta(u+a)\,\Theta(v+a)}{\Theta(u+v+a)\,\Theta(u-a)\,\Theta(v-a)} = \sqrt{\dfrac{[1-\varkappa^2\,\sn^2(u-a)\,\sn^2(v-a)]\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v+a)]}{[1-\varkappa^2\,\sn^2(u+a)\,\sn^2(v+a)]\,[1-\varkappa^2\,\sn^2a\,\sn^2(u+v-a)]}}.}

A second expression comes from the addition formula \Go{\Here-e-3-22-13}{(13), \S~22}, which can be written as follows:
\[\Theta(0)\,\Theta(u\pm a)\,\Theta(v\pm a)\,\Theta(u+v) = \Theta(u)\,\Theta(v)\,\Theta(a)\,\Theta(u+v\pm a)\,[1\pm\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v\pm a)].\]
Dividing gives:
\Weq{e-3-48-8}{8}{\dfrac{\Theta(u+v-a)\,\Theta(u+a)\,\Theta(v+a)}{\Theta(u+v+a)\,\Theta(u-a)\,\Theta(v-a)} = \dfrac{1+\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v+a)}{1-\varkappa^2\,\sn a\,\sn u\,\sn v\,\sn(u+v-a)}.}

Jacobi gives a third expression for the $\Theta$-quotients in \Go{\Here-e-3-48-6}{(6)}:
\Weq{e-3-48-9}{9}{\dfrac{\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u-v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}+a\right)\right\}\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u+v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}-a\right)\right\}}{\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u-v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}-a\right)\right\}\left\{1-\varkappa^2\,\sn^2\!\left(\dfrac{u+v}{2}\right)\sn^2\!\left(\dfrac{u+v}{2}+a\right)\right\}}.}

\NFolio{3}{159}The simplest way to pass directly between the three expressions \Go{\Here-e-3-48-7}{(7)}, \Go{\Here-e-3-48-8}{(8)}, \Go{\Here-e-3-48-9}{(9)} is to start from the last formula given by Jacobi:
\Weq{e-3-48-10}{10}{1 - \varkappa^2 \sn(a+u)\sn(a-u)\sn(a+v)\sn(a-v) = \dfrac{(1-\varkappa^2\sn^4 a)(1-\varkappa^2\sn^2u\sn^2v)}{(1-\varkappa^2\sn^2a\sn^2u)(1-\varkappa^2\sn^2a\sn^2v)}.}

This formula is easy to verify, because with the help of \Go{\Here-e-3-44-13}{\S~44, (13)}, we get \emph{rational functions} of $\sn^2u$, $\sn^2v$ on both sides, and their identity is immediately apparent.

If in this formula we replace
\[\begin{array}{ccc}
u, & v, & a
\end{array}\]
by
\[\begin{array}{ccc}
\dfrac{u-v}{2}, & \dfrac{u+v}{2}\pm a, & \dfrac{u+v}{2},
\end{array}\]
we get
\[\begin{gathered}
1 \pm \varkappa^2 \sn u\sn v\sn a\sn(u+v\pm a) \\
= \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\right)\right]\left[1-\varkappa^2\sn^2\left(\dfrac{u-v}{2}\right)\sn^2\left(\dfrac{u+v}{2}\pm a\right)\right]}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\right)\sn^2\dfrac{u-v}{2}\right]\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\right)\sn^2\left(\dfrac{u+v}{2}\pm a\right)\right]}.
\end{gathered}\]
Dividing one of the two formulas in this display by the other shows that \Go{\Here-e-3-48-8}{(8)} and \Go{\Here-e-3-48-9}{(9)} agree.

If we put $v=u$ in \Go{\Here-e-3-48-10}{(10)}, we get:
\Weq{}{11}{1 - \varkappa^2 \sn^2(a+u)\sn^2(a-u) = \dfrac{(1-\varkappa^2\sn^4a)(1-\varkappa^2\sn^4u)}{(1-\varkappa^2\sn^2a\sn^2u)^2}.}

If in this formula we replace
\[\begin{array}{cc}
a & u
\end{array}\]
first by
\[\begin{array}{cc}
\dfrac{u+v}{2}\pm a, & -\dfrac{u+v}{2}
\end{array}\]
and then by
\[\begin{array}{cc}
\dfrac{u+v}{2}\pm a, & \dfrac{u-v}{2},
\end{array}\]
we get four formulas:
\[1 - \varkappa^2\sn^2a\sn^2(u+v\pm a) = \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\pm a\right)\right]\left(1-\varkappa^2\sn^4\dfrac{u+v}{2}\right)}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\pm a\right)\sn^2\dfrac{u+v}{2}\right]^2};\]
\NFolio{3}{160}\[1 - \varkappa^2\sn^2(u\pm a)\sn^2(v\pm a) = \dfrac{\left[1-\varkappa^2\sn^4\left(\dfrac{u+v}{2}\pm a\right)\right]\left(1-\varkappa^2\sn^4\dfrac{u-v}{2}\right)}{\left[1-\varkappa^2\sn^2\left(\dfrac{u+v}{2}\pm a\right)\sn^2\!\left(\dfrac{u-v}{2}\right)\right]^2},\]
which show that \Go{\Here-e-3-48-9}{(9)} agrees with \Go{\Here-e-3-48-7}{(7)}.

\WSec{3}{49}{Weierstrass's transcendents of the second and third kind.}{Weierstrass’s transcendents of the second and third kind.}
We still have to give the transcendents of the second and third kinds in Weierstrass's form. We arrive at the former much as in \Go{\Here-s-3-47}{\S~47}, by differentiating $\log \sigma(u)$ twice. From
\Weq{e-3-49-1}{1}{\sigma(u) = \omega_1 e^{\frac{\eta_1 u^2}{\omega_1}} \dfrac{\vartheta_{11}\left(\dfrac{u}{\omega_1}\right)}{\vartheta_{11}'} \ [\S\,37,\,(4)],}
then, we get
\[\begin{aligned}
\frac{d^2 \log \sigma(u)}{du^2} &= \frac{2\eta_1}{\omega_1} + \frac{d^2\log \vartheta_{11}\left(\dfrac{u}{\omega_1}\right)}{du^2},\\
&= \frac{2\eta_1}{\omega_1} + \frac{1}{\omega_1^2}\frac{\vartheta_{00}''}{\vartheta_{00}} - \frac{1}{\omega_1^2}\frac{\vartheta_{11}'^2}{\vartheta_{00}^2}\frac{\vartheta_{00}^2\left(\dfrac{u}{\omega_1}\right)}{\vartheta_{11}^2\left(\dfrac{u}{\omega_1}\right)} \ [\S\,23,\,(18)],
\end{aligned}\]
and so, if we use \Go{\Here-s-3-42}{\S~42} to express the $\vartheta$-quotient in terms of elliptic functions and \Go{\Here-s-3-46}{\S~46} to express these in terms of the $\wp$-function:
\[\frac{d^2\log\sigma(u)}{du^2} = A - \wp(u),\]
where $A$ is a constant. To find this constant, however, we use \Go{\Here-e-3-46-8}{\S~46, (8)} to write the equation as follows:
\[\sigma''(u)\sigma(u) - \sigma'(u)\sigma'(u) = A\sigma^2(u) - \tfrac{1}{3}\left[\sigma_{00}^2(u) + \sigma_{01}^2(u) + \sigma_{10}^2(u)\right].\]

If we differentiate this twice and then set $u=0$, we get $A=0$ [\Go{\Here-e-3-35-12}{\S~35, (12)}, \Go{\Here-e-3-37-5}{\S~37, (5)}, \Go{\Here-e-3-37-7}{(7)}], and we have:
\Weq{}{2}{\frac{d^2\log\sigma(u)}{du^2} = -\wp(u),}
a formula that Weierstrass uses to define the $\wp$-function.

\NFolio{3}{161}Thus, if we put
\Weq{}{3}{\dfrac{\sigma'(u)}{\sigma(u)} = \zeta(u),}
$\zeta(u)$ is a single-valued function of $u$, specifically an elliptic integral of the second kind:
\Weq{}{4}{\zeta(u) = -\int \wp(u)\,du = -\int \dfrac{\wp\,d\wp}{\sqrt{4\wp^3 - g_2\wp - g_3}} \ [\S\,46,\,(19)],}
with the additive constant determined by the requirement that $\zeta(u)$ be an \emph{odd} function. The periodicity of the $\zeta$-function follows from the period equations for the $\sigma$-function [\Go{\Here-e-3-35-9}{\S~35, (9)}]:
\Weq{}{5}{\begin{aligned} \zeta(u+\omega_1) - \zeta(u) &= 2\eta_1, \\ \zeta(u+\omega_2) - \zeta(u) &= 2\eta_2. \end{aligned}}
Thus $2\eta_1$ and $2\eta_2$ are expressed as complete integrals of the second kind (analogous to $E$, $E'$):
\Weq{}{6}{2\eta_1 = -\int\limits_u^{u+\omega_1} \wp(u)\,du, \quad 2\eta_2 = -\int\limits_u^{u+\omega_2} \wp(u)\,du,}
with the equation corresponding to Legendre's relation:
\Weq{}{7}{\eta_1\omega_2 - \eta_2\omega_1 = \pi i \ [\S\,35,\,(10)].}

To form the addition theorems for the Weierstrass transcendents, we start from the $\sigma$-function. For this function, \Go{\Here-e-3-49-1}{(1)} and the addition formula for $\vartheta_{11}$, \Go{\Here-e-3-22-4}{\S~22, (4)}, give:
\Weq{}{8}{\dfrac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2} = \wp(v) - \wp(u),}
and from this, by logarithmic differentiation:
\Weq{e-3-49-9}{9}{\begin{aligned} \zeta(u+v) + \zeta(u-v) - 2\zeta(u) &= \dfrac{\wp'(u)}{\wp(u) - \wp(v)}, \\ \zeta(u+v) - \zeta(u-v) - 2\zeta(v) &= \dfrac{-\wp'(v)}{\wp(u) - \wp(v)}; \end{aligned}}
\Weq{e-3-49-10}{10}{\Tight \zeta(u+v) = \zeta(u) + \zeta(v) + \dfrac{1}{2}\dfrac{\wp'(u) - \wp'(v)}{\wp(u) - \wp(v)}.}

Differentiating once more gives the addition theorem for the $\wp$-function. Differentiating \Go{\Here-e-3-49-9}{(9)} with respect to $u$ and $v$, we get:
\[\Folio{3}{162}\wp(u+v) + \wp(u-v) - 2\wp(u) = -\dfrac{\wp''(u)}{\wp(u)-\wp(v)} + \dfrac{\wp'(u)^2}{[\wp(u)-\wp(v)]^2};\]
\[\Tight 2\wp(u+v) - 2\wp(u-v) = -\dfrac{2\wp'(u)\wp'(v)}{[\wp(u)-\wp(v)]^2};\]
\[\Tight \wp(u+v) + \wp(u-v) - 2\wp(v) = \dfrac{\wp''(v)}{\wp(u)-\wp(v)} + \dfrac{\wp'(v)^2}{[\wp(u)-\wp(v)]^2};\]
and on adding:
\[4\wp(u+v) - 2\wp(u) - 2\wp(v) = \left(\dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2 - \dfrac{\wp''(u)-\wp''(v)}{\wp(u)-\wp(v)}.\]

But we have
\[\begin{aligned}
\wp'(u)^2 &= 4\wp(u)^3 - g_2\wp(u) - g_3, \\
\wp''(u) &= 6\wp(u)^2 - \tfrac{1}{2}g_2, \\
\wp''(u) - \wp''(v) &= 6\left[\wp^2(u) - \wp^2(v)\right],
\end{aligned}\]
from which we get:
\Weq{e-3-49-11}{11}{\wp(u+v) + \wp(u) + \wp(v) = \dfrac{1}{4}\left(\dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2,}
in agreement with formula \Go{\Here-e-3-13-21}{(21), \S~13}.

Finally, integrating the second equation of \Go{\Here-e-3-49-9}{(9)} with respect to $u$ gives:
\Weq{}{12}{\dfrac{1}{2}\log\dfrac{\sigma(v-u)}{\sigma(v+u)} + u\,\zeta(v) = \dfrac{1}{2}\int\limits_0^u \dfrac{\wp'(v)\,du}{\wp(u)-\wp(v)},}
which expresses an \emph{integral of the third kind} with argument $u$ and parameter $v$ in terms of the $\sigma$-function.

We get another form of the integral of the third kind by integrating \Go{\Here-e-3-49-10}{(10)}:
\Weq{}{13}{\log\dfrac{\sigma(u+v)}{\sigma(u)\sigma(v)} - u\,\zeta(v) = \dfrac{1}{2}\int \dfrac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\,du.}

\WSec{3}{50}{Expansions of the elliptic functions.}{Expansions of the elliptic functions.}
If in the expansions of the theta quotients derived in \Go{\Here-s-3-26}{\S~26} and collected in \Go{\Here-u-3-tabII}{Table II} we put $a=0$, leaving aside for the moment the formulas that contain $\vartheta_{11}(a)$ in the denominator, we get the partial fraction expansions of twelve elliptic functions:
\[\Folio{3}{163}\begin{array}{lll}
\sn 2Ku, & \cn 2Ku, & \dn 2Ku, \\[2mm]
\dfrac{1}{\sn 2Ku}, & \dfrac{\cn 2Ku}{\sn 2Ku}, & \dfrac{\dn 2Ku}{\sn 2Ku}, \\[2mm]
\dfrac{1}{\cn 2Ku}, & \dfrac{\sn 2Ku}{\cn 2Ku}, & \dfrac{\dn 2Ku}{\cn 2Ku}, \\[2mm]
\dfrac{1}{\dn 2Ku}, & \dfrac{\sn 2Ku}{\dn 2Ku}, & \dfrac{\cn 2Ku}{\dn 2Ku}.
\end{array}\]

Thus from formula \Go{\Here-e-3-TII-2}{(2)}, \Go{\Here-u-3-tabII}{Table II}, we get:
\[\frac{\vartheta'_{11}\vartheta_{10}(u)}{\pi\vartheta_{11}(u)\vartheta_{10}} = \cotg\pi u - 2i\sum(-1)^{\frac{m}{2}}q^m\left(\frac{1}{e^{-2\pi iu}-q^m} - \frac{1}{e^{2\pi iu}-q^m}\right)\]
\[\Tight = \cotg\pi u + 4\sin 2\pi u\sum\frac{(-1)^{\frac{m}{2}}q^m}{1-2q^m\cos 2\pi u+q^{2m}},\]
where $m$ runs through the positive even integers 2, 4, 6, 8, \dots{}.

But by \Go{\Here-e-3-42-4}{\S~42, (4)}, we have
\[\frac{\vartheta_{10}(u)}{\vartheta_{11}(u)} = \frac{\vartheta_{00}}{\vartheta_{01}}\frac{\cn 2Ku}{\sn 2Ku},\]
and so we get:
\Weq{}{1}{\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u + 4\sin 2\pi u\sum\frac{(-1)^{\frac{m}{2}}q^m}{1-2q^m\cos2\pi u+q^{2m}}.\Sic{3x527}}

If we do the same thing in formula \Go{\Here-e-3-TIII-2}{(2)} of \Go{\Here-u-3-tabIII}{Table III}, we get:
\[\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u + 4\sum(-1)^{\frac{m'}{2}}q^{\frac{mm'}{2}}\sin\pi mu.\]

Here $m$ and $m'$ run independently through the positive even integers, and we can go on to carry out the summation over $m'$:
\[\sum(-1)^{\frac{m'}{2}}q^{\frac{mm'}{2}} = -\frac{q^m}{1+q^m},\]
and hence:
\Weq{}{2}{\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} = \cotg\pi u - 4\sum\frac{q^m}{1+q^m}\sin\pi mu.}

But while the first two formulas converge for all values of $u$, the convergence of the third is confined to the region where the absolute value of the imaginary part of $u$ is less than the imaginary part of $\omega$. Thus the formula certainly holds for real $u$.

\NFolio{3}{164}The expansions for the 12 functions are collected in \Go{\Here-u-3-tabIV}{Table IV}.

Among the 16 formulas of Tables II, III there are four that contain the factor $\vartheta_{11}(a)$ in the denominator, so we cannot simply put $a=0$ in them. They are formulas \Go{\Here-e-3-TII-1}{(1)}, \Go{\Here-e-3-TII-5}{(5)}, \Go{\Here-e-3-TII-9}{(9)}, \Go{\Here-e-3-TII-13}{(13)}. If we expand these formulas in ascending powers of $a$, the expansions on both sides begin with $a^{-1}$; equating the terms independent of $a$ on the two sides gives the desired expansions.

One way to proceed is to change $a$ to $-a$ in formula \Go{\Here-e-3-TII-1}{(1)} and take the arithmetic mean of the two formulas. On the right the infinite term $\cotg\pi a$\Sic{3x528} then cancels, and on the left we get:
\[\frac{\vartheta'_{11}[\vartheta_{11}(v+a)-\vartheta_{11}(v-a)]}{2\pi\vartheta_{11}(v)\vartheta_{11}(a)} = \frac{\vartheta'_{11}(v)}{\pi\vartheta_{11}(v)} \text{ for } a=0.\]
On the right-hand side of \Go{\Here-e-3-TII-1}{(1)} in \Go{\Here-u-3-tabII}{Table II} we get:
\[\cotg\pi v -2i\sum\left(\frac{q^m}{e^{-2\pi iv}-q^m} - \frac{q^m}{e^{2\pi iv}-q^m}\right)
\Sic{3x529}\]
\[\Tight = \cotg\pi v + 4\sum\frac{q^m\sin 2\pi v}{1-2q^m\cos 2\pi v+q^{2m}},\]
and on the right-hand side of formula \Go{\Here-e-3-TIII-1}{(1)} in \Go{\Here-u-3-tabIII}{Table III} we get
\[\cotg\pi v + 4\sum\frac{q^m}{1-q^m}\sin m\pi v.
\Sic{3x530}\]
Finally, if we introduce Jacobi's $H$-function and write $u$ for $v$, we get:
\Weq{e-3-50-3}{3}{\frac{2K}{\pi}\frac{d\log H(2Ku)}{d\,2Ku} = \cotg\pi u + 4\sin 2\pi u\sum\frac{q^m}{1-2q^m\cos 2\pi u+q^{2m}}
\Sic{3x531}}
\[\Tight = \cotg\pi u + 4\sum\frac{q^m}{1-q^m}\sin m\pi u.\]

On the left is a transcendent of the second kind, which by \Go{\Here-e-3-47-12}{\S~47, (12)} can be expressed in terms of the $Z$-function:
\[\frac{2K}{\pi}Z(2Ku) + \frac{2K}{\pi}\frac{\cn 2Ku\,\dn 2Ku}{\sn 2Ku},
\Sic{3x532}\]
for which we may also write:
\[\frac{2K}{\pi}Z(2Ku) + \frac{d\log\sn 2Ku}{\pi\,du}.\]

\NFolio{3}{165}The four formulas that follow in this way are collected in \Go{\Here-u-3-tabV}{Table V}. If we subtract formula \Go{\Here-e-3-50-3}{(3)} of this table from the other three, we get expansions for the logarithmic derivatives of the three fundamental elliptic functions. We give one of them:
\Weq{}{4}{\frac{d\log\sn 2Ku}{\pi\,du} = \frac{d\log\sin\pi u}{\pi\,du} + 4\sin 2\pi u\sum\limits_{h=1}^{\infty}\frac{(-1)^h q^h}{1-2q^h\cos 2\pi u+q^{2h}}}
\[\Tight = \frac{d\log\sin\pi u}{\pi\,du} - 4\sum\limits_{h=1}^{\infty}\frac{q^h\sin 2h\pi u}{1+q^h}.\]

We get expansions for the transcendents \emph{of the third kind} by integrating the formulas in the fifth table between the limits $u+v$, $u-v$. For example, formula \Go{\Here-e-3-50-3}{(3)} of this table gives:
\Weq{}{5}{\frac{1}{2}\log\frac{\Theta[2K(u-v)]}{\Theta[2K(u+v)]} = -4\sum\frac{q^{\frac{m}{2}}}{m(1-q^m)}\sin m\pi u\sin m\pi v.\Sic{3x534}}

\Strich

Putting $u=0$ in the formulas of Tables IV and V gives the following expansions:
\[\begin{aligned}
\frac{2K}{\pi} &= 1+4\sum\frac{q^{\frac{m}{2}}}{1+q^m} \phantom{,} = 1+4\sum\frac{(-1)^{\frac{n-1}{2}}q^n}{1-q^n}, \\
\frac{2\varkappa K}{\pi} &= \phantom{1+{}} 4\sum\frac{q^{\frac{n}{2}}}{1+q^n} \phantom{,} = \phantom{1+{}} 4\sum\frac{(-1)^{\frac{n-1}{2}}q^{\frac{n}{2}}}{1-q^n}, \\
\frac{2\varkappa'K}{\pi} &= 1+4\sum\frac{(-1)^{\frac{m}{2}}q^{\frac{m}{2}}}{1+q^m} = 1-4\sum\frac{(-1)^{\frac{n-1}{2}}q^n}{1+q^n}.
\end{aligned}\]

Finally, we get an expansion for the complete integral of the second kind $E$ from the formula
\[Z(v) = E(v) - \frac{E}{K}v.\]

If we differentiate this and then set $v=0$, we have:
\[Z'(0) = \frac{K-E}{K},\]
and hence, by \Go{\Here-u-3-tabV}{Table V}, formula \Go{\Here-e-3-TV-3}{(3)}:
\[K-E = \frac{2\pi^2}{K}\sum\frac{q^n}{(1-q^n)^2} = \frac{\pi^2}{K}\sum\frac{mq^{\frac{m}{2}}}{1-q^m}.\]

\UnitStart{c-3-5}{3}{Chapter 5. The modular functions.}{Volume III, Chapter 5}
\NextFolio{3}{166}\ChapterHead{Fifth Chapter.}{The modular functions.}
\WSec{3}{51}{The elliptic differential equations.}{The elliptic differential equations.}
The elliptic functions defined so far are functions of the two variables $v$, $\omega$, and the moduli $\varkappa$, $\varkappa'$, as well as $j(\omega)$, $K$, $K'$, depend on the period ratio $\omega$, which must have a positive imaginary part. Similarly, the function $\wp(u)$ is a function of the three variables $u$, $\omega_1$, $\omega_2$, and the invariants $g_2$, $g_3$ depend on $\omega_1$, $\omega_2$. But the problem of \emph{inverting the elliptic integrals}, as we formulated it in \Go{\Here-s-3-14}{\S~14}, presupposes that in the elliptic functions $\varkappa^2$ (or, for the Weierstrass normal form, $g_2, g_3$) takes arbitrarily prescribed values. To solve the problem completely, we must therefore use $\varkappa^2$ (or $g_2, g_3$) rather than $\omega$ as the second independent variable, and express $\omega$ in terms of these. That is the problem we take up next.

We start with the problem of integrating a system of differential equations that we call the system of \emph{elliptic differential equations}:
\Weq{e-3-51-1}{1}{\begin{aligned}
\frac{dx}{dv} &= yz, \\
\frac{dy}{dv} &= -zx, \\
\frac{dz}{dv} &= -\varkappa^2xy,
\end{aligned}}
subject to the auxiliary conditions:
\Weq{}{2}{\text{for } v=0 \text{ we are to have } x=0,\ y=1,\ z=1.}

\NFolio{3}{167}We saw in the preceding chapter that if
\Weq{e-3-51-3}{3}{\varkappa^2 = \dfrac{\vartheta_{10}^4}{\vartheta_{00}^4},}
the elliptic functions solve this problem, with $x$, $y$, $z$ single-valued functions of $v$ throughout the $v$-plane and continuous except where they are infinite. But if $\varkappa^2$ is given, the question arises whether for every value of $\varkappa^2$ there is a value of $\omega$ satisfying condition \Go{\Here-e-3-51-3}{(3)}, and whether there are several.

We first prove that the differential equations \Go{\Here-e-3-51-1}{(1)}, together with the auxiliary conditions, determine the functions $x$, $y$, $z$ \emph{uniquely}.

First, \Go{\Here-e-3-51-1}{(1)} shows that $x^2+y^2$, $\varkappa^2x^2+z^2$ are constant, and from the auxiliary conditions it follows that:
\Weq{}{4}{y^2 = 1-x^2, \qquad z^2 = 1-\varkappa^2x^2.}

Suppose there is a second system of functions $x_1$, $y_1$, $z_1$ satisfying the same conditions. Then first of all
\[y_1^2 = 1-x_1^2, \qquad z_1^2 = 1-\varkappa^2x_1^2,\]
and a simple differentiation shows that
\[\frac{x\,y_1z_1 - x_1\,yz}{1-\varkappa^2x^2x_1^2}\]
is constant. (The addition theorem for elliptic integrals, which gives the form of this expression, is verified directly by differentiation.) But the auxiliary conditions show that this constant vanishes, so:
\[x\,y_1z_1 = x_1\,yz.\]
Squaring both sides, we easily infer:
\[x = x_1, \qquad y=y_1, \qquad z=z_1.\]

\WSec{3}{52}{The independent variable $\varkappa^2$. Linear differential equation for $K$.}{The independent variable κ². Linear differential equation for K.}
We first show that for an arbitrarily prescribed value of $\varkappa^2$ we can find at least \emph{one} value of $\omega$ satisfying the condition
\Weq{}{1}{\varkappa^2 = \dfrac{\vartheta_{10}^4}{\vartheta_{00}^4},}
and how to find it. The most complete answer to this question comes from reducing it to a second-order linear differential equation.

\NFolio{3}{168}But the formulas of \Go{\Here-s-3-23}{\S~23} already contain such a differential equation.

It follows first from \Go{\Here-e-3-23-14}{\S~23, (14)}, that
\[d\log \varkappa^2 = i\pi\vartheta_{01}^4\,d\omega,\]
or, in view of
\Weq{}{2}{\pi\vartheta_{00}^2 = 2K, \quad \pi\vartheta_{10}^2 = 2\varkappa K, \quad \pi\vartheta_{01}^2 = 2\varkappa'K\ [\S\,42,\ (3),\ (15)],}
that
\Weq{e-3-52-3}{3}{\pi\,d(\varkappa^2) = 4i\varkappa^2\varkappa'^2K^2\,d\omega.}
And from \Go{\Here-e-3-23-19}{\S~23, (19)}, we get:
\[\frac{d}{d\omega}\frac{dK}{K^2d\omega} = -\frac{4}{\pi^2}\varkappa^2\varkappa'^2K^3.\]

If we use \Go{\Here-e-3-52-3}{(3)} to introduce the variable $\varkappa^2$ in place of $\omega$, it follows that
\Weq{e-3-52-4}{4}{\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK}{d(\varkappa^2)}\right) = \frac14 K,}
and this is the differential equation we were looking for.

If we put further
\Weq{}{5}{-i\omega = \frac{K'}{K},}
\Weq{}{6}{\Tight -iK^2d\omega = K\,dK' - K'\,dK,}
then \Go{\Here-e-3-52-3}{(3)} gives:
\Weq{}{7}{\varkappa^2\varkappa'^2\left(K\frac{dK'}{d(\varkappa^2)} - K'\frac{dK}{d(\varkappa^2)}\right) = -\frac{\pi}{4},}
so, on differentiating once more:
\[\frac1K\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK}{d(\varkappa^2)}\right) = \frac{1}{K'}\frac{d}{d(\varkappa^2)}\left(\varkappa^2\varkappa'^2\frac{dK'}{d(\varkappa^2)}\right).\]
This shows that $K'$ is the second particular integral of differential equation \Go{\Here-e-3-52-4}{(4)}.

This differential equation can be integrated by hypergeometric series (Gauss, Disq. circa seriem infinitam\Sic{3x535}, Werke, vol.~III, p.~125).

If for the moment we put $\varkappa^2 = x$, $K = y$, differential equation \Go{\Here-e-3-52-4}{(4)} becomes
\Weq{e-3-52-8}{8}{x(1-x)\frac{d^2y}{dx^2} + (1-2x)\frac{dy}{dx} - \frac14 y = 0,}
and it follows from Gauss's general differential equation
\Weq{e-3-52-9}{9}{(x-x^2)\frac{d^2y}{dx^2} + [\gamma-(\alpha+\beta+1)x]\frac{dy}{dx} - \alpha\beta y = 0}
\NFolio{3}{169}on putting $\alpha=\beta=\frac12$, $\gamma=1$. Thus one of its particular integrals is
\Weq{e-3-52-10}{10}{F(\tfrac12,\tfrac12,1,x) = 1 + \sum\limits_{\nu=1}^{\infty} \Bigl(\frac{1\cdot 3\cdot 5\ldots 2\nu-1}{2\cdot 4\ldots 2\nu}\Bigr)^2 x^\nu}
\[\Tight {}= \sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu,\]
and this series converges as long as the absolute value of $x$ is less than 1. For the second particular integral we can take
\Weq{e-3-52-11}{11}{F(\tfrac12,\tfrac12,1,1-x),}
but it has a different region of convergence. If we picture $x$ as a complex variable represented in a plane, \Go{\Here-e-3-52-10}{(10)} converges inside a circle of radius 1 about the origin and \Go{\Here-e-3-52-11}{(11)} inside an equal circle about the point 1, so that the common region of convergence is a digon containing the part of the real axis between 0 and 1. But we can also, and this is important for us, write the second particular integral in a form that converges inside the same circle as series \Go{\Here-e-3-52-10}{(10)}. Here we should keep in mind that the second particular integral becomes infinite for $x=0$.

We find this second particular integral by the following limiting process. If, following Gauss, we denote the hypergeometric series by
\[F(\alpha,\beta,\gamma,x) = 1 + \frac{\alpha\cdot\beta}{1\cdot\gamma}x + \frac{\alpha(\alpha+1)\beta(\beta+1)}{1\cdot 2\cdot\gamma(\gamma+1)}x^2 + \cdots\]
\[\Tight {}= \frac{\Pi(\gamma-1)}{\Pi(\alpha-1)\Pi(\beta-1)} \sum\limits_{\nu=0}^{\infty} \frac{\Pi(\alpha+\nu-1)\Pi(\beta+\nu-1)}{\Pi(\gamma+\nu-1)\Pi(\nu)} x^\nu,\]
then in general we get the two particular integrals of \Go{\Here-e-3-52-9}{(9)}:
\[\begin{aligned}
y_1 &= F_1(x) = F(\alpha,\beta,\gamma,x), \\
y_2 &= F_2(x) = x^{1-\gamma}(1-x)^{\gamma-\alpha-\beta} F(1-\alpha,1-\beta,2-\gamma,x).
\end{aligned}\]

But since these coincide for $\alpha=\beta=\frac12$, $\gamma=1$, we first put $\alpha=\beta=\frac12$, $\gamma=1+\varepsilon$, so that
\[\begin{aligned}
y_1 &= F(\tfrac12,\tfrac12,1+\varepsilon,x), \\
y_2 &= \Bigl(\frac{1-x}{x}\Bigr)^\varepsilon F(\tfrac12,\tfrac12,1-\varepsilon,x).
\end{aligned}\]

\NFolio{3}{170}But we have
\[F(\tfrac12,\tfrac12,1\pm\varepsilon,x) = \frac{\Pi(\pm\varepsilon)}{[\Pi(-\tfrac12)]^2} \sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu\pm\varepsilon)\Pi(\nu)} x^\nu,\]
and with a constant factor included we can also take the following as the second particular integral:
\[\frac{1}{2\varepsilon}\cdot\sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu)}\Bigl[\frac{-1}{\Pi(\nu+\varepsilon)} + \Bigl(\frac{x}{1-x}\Bigr)^{-\varepsilon}\frac{1}{\Pi(\nu-\varepsilon)}\Bigr]x^\nu.\]

If we expand this in powers of $\varepsilon$ and then set $\varepsilon=0$, we get:
\[\sum\limits_{\nu=0}^{\infty} \frac{\Pi(\nu-\tfrac12)^2}{\Pi(\nu)^2} x^\nu \Bigl[\frac{\Pi'(\nu)}{\Pi(\nu)} - \frac12 \log\frac{x}{1-x}\Bigr].\]
Using Gauss's formula
\[\frac{\Pi(\nu-\tfrac12)\Pi(\nu)}{\Pi(2\nu)} = \sqrt{\pi}\,2^{-2\nu}\]
and dropping a constant factor, we may also write:
\Weq{e-3-52-12}{12}{\sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu \Bigl[\frac{\Pi'(\nu)}{\Pi(\nu)} - \frac12 \log\frac{x}{1-x}\Bigr].}

But for a positive integer $\nu$ we have:
\[\frac{\Pi'(\nu)}{\Pi(\nu)} = \Pi'(0) + 1 + \frac12 + \frac13 + \cdots + \frac1\nu.\]
Thus if for brevity we put
\Weq{}{13}{\begin{aligned}
F(x) &= \sum\limits_{\nu=0}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(\frac{x}{16}\Bigr)^\nu, \\
G(x) &= 2\sum\limits_{\nu=1}^{\infty} \frac{\Pi(2\nu)^2}{\Pi(\nu)^4}\Bigl(1+\frac12+\frac13+\cdots\frac1\nu\Bigr)\Bigl(\frac{x}{16}\Bigr)^\nu,
\end{aligned}}
the two particular solutions of differential equation \Go{\Here-e-3-52-8}{(8)} are as follows, when we take a linear combination of \Go{\Here-e-3-52-10}{(10)} and \Go{\Here-e-3-52-12}{(12)} for the second:
\Weq{}{14}{y_1 = F(x), \qquad y_2 = \frac12 G(x) - \frac12 \log\frac{x}{16(1-x)}F(x).}

But to express the particular integrals $K$ and $K'$ in terms of these functions, we must examine the behavior of $K,K'$ at $q=0$, where $\varkappa^2=0$ as well.

Now at $q=0$, by \Go{\Here-s-3-25}{\S~25} and \Go{\Here-s-3-42}{\S~42}, we have:
\[q^{-1}\varkappa^2 = 16, \qquad 2K = \pi,\]
\NFolio{3}{171}and so:
\[\Lim\Bigl(\log\frac{\varkappa^2}{16} - i\pi\omega\Bigr) = 0.\]
On the other hand, $2iK' = \pi\vartheta_{00}^2\,\omega$ (\Go{\Here-s-3-42}{\S~42}), or:
\[2K' + \log\frac{\varkappa^2}{16} = \Bigl(\log\frac{\varkappa^2}{16} - i\pi\omega\Bigr) + i\pi\omega(1-\vartheta_{00}^2),\]
from which we get:
\Weq{e-3-52-15}{15}{\Lim\limits_{\varkappa^2=0}\Bigl(K' + \frac12\log\frac{\varkappa^2}{16}\Bigr) = 0.}

Since $K$ and $K'$ are particular integrals of \Go{\Here-e-3-52-8}{(8)} (with $x=\varkappa^2$), both have the form:
\[K = a_1 y_1 + a_2 y_2, \qquad K' = a_1' y_1 + a_2' y_2,\]
where $a_1, a_2, a_1', a_2'$ are constants. Since $K$ remains finite at $x=0$ and takes the value $\frac12\pi$, we have $a_2=0$, $a_1=\frac12\pi$; and for $K'+\frac12\log x$ to remain finite and take the value $\log 4$ [by \Go{\Here-e-3-52-15}{(15)}], we must have $a_2'=1$ and $a_1'=0$. Thus, putting $x=\varkappa^2$, $1-x=\varkappa'^2$, we get:
\Weq{}{16}{K = \frac{\pi}{2}F(\varkappa^2), \qquad K' = \frac12 G(\varkappa^2) - \frac12\log\frac{\varkappa^2}{16\varkappa'^2}F(\varkappa^2)}
and
\Weq{e-3-52-17}{17}{q = e^{-\frac{\pi K'}{K}} = \frac{\varkappa^2}{16\varkappa'^2}\,e^{-\frac{G(\varkappa^2)}{F(\varkappa^2)}},}
where, as we have already noted, the series $G(\varkappa^2)$, $F(\varkappa^2)$ converge as long as the absolute value of $\varkappa^2$ is less than one. Of course, differential equation \Go{\Here-e-3-52-4}{(4)} provides the means to continue the expressions we have found for $K,K',q$ beyond this region of convergence. It is simpler, though, to do so using Landen's \emph{transformation}.

We delimit the plane of complex values $\varkappa^2$ by making two cuts along the real axis, from 0 to $-\infty$ and from 1 to $\infty$. In the plane thus delimited, all roots of $\varkappa^2$, $\varkappa'^2$ are then uniquely determined by requiring them to be \emph{real and positive} for positive values of $\varkappa^2$ less than one. Now, if $\varkappa_1,\varkappa_1',K_1,K_1'$ denote the functions of $\omega$ that arise from $\varkappa,\varkappa',K,K'$ when $\omega$ is replaced by $2\omega$, we have by the formulas for Landen's \emph{transformation} [\Go{\Here-e-3-44-28}{\S~44, (28)}]:
\Weq{e-3-52-18}{18}{\begin{aligned}
\varkappa_1 &= \frac{1-\varkappa'}{1+\varkappa'}, \qquad \varkappa_1' = \frac{2\sqrt{\varkappa'}}{1+\varkappa'}, \\
2K_1 &= (1+\varkappa')K, \qquad K_1' = (1+\varkappa')K'.
\end{aligned}}

\NFolio{3}{172}Thus if we replace $\omega$ by $2\omega$ in \Go{\Here-e-3-52-17}{(17)} and take the square root, we get:
\Weq{}{19}{q = \frac{1}{4}\frac{\varkappa_1}{\varkappa_1'}\, e^{-\frac{1}{2}\frac{G(\varkappa_1{}^2)}{F(\varkappa_1{}^2)}}.}

Here the region of convergence extends throughout the unit disk in the plane of $\varkappa_1{}^2$, and this corresponds to the whole plane of $\varkappa^2$. For the real part of $\varkappa'$ is positive in the \emph{whole plane} of $\varkappa^2$ except on the two banks of the cut running from $+1$ to $+\infty$, on which $\varkappa'$ is purely imaginary. It follows that the absolute value of $\varkappa_1$ is less than 1 and that the circumference of the unit circle in the plane of $\varkappa_1$ corresponds to the two banks of this cut.

But we can improve the convergence of these expressions still further by applying Landen's \emph{transformation} once more. If we denote the result of doubling $\omega$ again by the subscript 2, we get:
\Weq{e-3-52-20}{20}{\begin{aligned}
\sqrt{\varkappa_2} &= \frac{1-\sqrt{\varkappa'}}{1+\sqrt{\varkappa'}}, \\
4K_2 &= (1+\sqrt{\varkappa'})^2 K, \quad K_2' = (1+\sqrt{\varkappa'})^2 K', \\
q &= \sqrt{\frac{\varkappa_2}{4\varkappa_2'}}\, e^{-\frac{1}{4}\frac{G(\varkappa_2{}^2)}{F(\varkappa_2{}^2)}},
\end{aligned}}
where the region of convergence now covers the plane of $\varkappa^2$ \emph{twice} (with branching at the point $\varkappa^2=1$).

We can continue this operation, using formula \Go{\Here-e-3-52-18}{(18)}\Sic{3x537} to derive a new quantity $\varkappa_3$ from $\varkappa_2$ by doubling $\omega$, then $\varkappa_4$ in the same way from that, and so on. We then get a succession of expressions for $q$ whose convergence keeps improving. For arbitrary $\nu$ we have:
\Weq{e-3-52-21}{21}{q = \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4\varkappa_\nu'}}\, e^{-\frac{G(\varkappa_\nu{}^2)}{2^\nu F(\varkappa_\nu{}^2)}}.}

The first equation of \Go{\Here-e-3-52-18}{(18)},
\[\varkappa_1 = \frac{\varkappa^2}{(1+\varkappa')^2},\]
shows that as long as the absolute value of $\varkappa^2$ is less than 1, and thus the absolute value of $1+\varkappa'$ is greater than 1, the absolute value of $\varkappa_1$ is less than that of $\varkappa^2$. Consequently
\NFolio{3}{173}$\varkappa_\nu$ approaches the limit zero as $\nu$ increases without bound. This gives the representation of $q$:
\Weq{}{22}{q = \Lim\limits_{\nu=\infty} \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4\varkappa_\nu'}} = \Lim \sqrt[2^{\nu-1}]{\frac{\varkappa_\nu}{4}},}
which is suitable for computation when $\varkappa$ is real.

From any of the formulas \Go{\Here-e-3-52-21}{(21)} we can derive an expansion of $q$ in ascending powers of $\varkappa_\nu$, whose convergence improves as $\nu$ increases. In particular, applying formula \Go{\Here-e-3-52-20}{(20)} gives an expansion that Weierstrass communicated in the Monatsberichte of the Berlin Academy for 1883 and whose region of convergence covers the plane of $\varkappa^2$ twice.

The coefficients of this expansion are most easily calculated from:
\Weq{e-3-52-23}{23}{\sqrt{\varkappa_2} = \frac{\vartheta_{10}(0,4\omega)}{\vartheta_{00}(0,4\omega)} = \frac{2q+2q^9+2q^{25}+\cdots}{1+2q^4+2q^{16}+\cdots}.}
The method of undetermined coefficients then gives:
\Weq{e-3-52-24}{24}{q = \frac{\sqrt{\varkappa_2}}{2} + 2\left(\frac{\sqrt{\varkappa_2}}{2}\right)^5 + 15\left(\frac{\sqrt{\varkappa_2}}{2}\right)^9 + 150\left(\frac{\sqrt{\varkappa_2}}{2}\right)^{13} + 1707\left(\frac{\sqrt{\varkappa_2}}{2}\right)^{17} + \cdots.}

Likewise, \Go{\Here-e-3-52-23}{(23)} lets us expand $\sqrt{\varkappa_2}$ in the other direction, in a series in powers of $q$:
\Weq{}{25}{\tfrac{1}{2}\sqrt{\varkappa_2} = q - 2q^5 + 5q^9 - 10q^{13} + 18q^{17}\cdots,}
which we can also get by reverting series \Go{\Here-e-3-52-24}{(24)}.

This answers in full the question posed at the beginning of this section.

As for using the formulas we have developed here to calculate $q$ numerically, let us add that when $\varkappa^2$ is closer to 1 we get a procedure that converges better by interchanging $\varkappa^2$ and $\varkappa'^2$. The calculation then gives us, to begin with, not $q$ but
\[q' = e^{-\frac{\pi i}{\omega}};\]
we can, however, find $q$ from this by the formula:
\[\log q \log q' = \pi^2.\]

\NextFolio{3}{174}\WSec{3}{53}{The solutions of the equation $j(\omega) = j(\omega')$.}{The solutions of the equation j(ω) = j(ω’).}
The results of \Go{\Here-s-3-51}{\S~51} are enough, first of all, to establish how the different values of $\omega$ that give the same value of $\varkappa^2$ are related. Suppose, then, that
\Weq{}{1}{\frac{\vartheta_{10}^4(0,\omega')}{\vartheta_{00}^4(0,\omega')} = \frac{\vartheta_{10}^4(0,\omega)}{\vartheta_{00}^4(0,\omega)} = \varkappa^2.}

If we put
\Weq{e-3-53-2}{2}{v = \pi\vartheta_{00}^2(0,\omega)\,u = \pi\vartheta_{00}^2(0,\omega')\,u',}
then (by \Go{\Here-s-3-42}{\S~42}) both the functions
\Weq{}{3}{\frac{\vartheta_{00}(0,\omega)\vartheta_{11}(u,\omega)}{\vartheta_{10}(0,\omega)\vartheta_{01}(u,\omega)}, \quad \frac{\vartheta_{01}(0,\omega)\vartheta_{10}(u,\omega)}{\vartheta_{10}(0,\omega)\vartheta_{01}(u,\omega)}, \quad \frac{\vartheta_{01}(0,\omega)\vartheta_{00}(u,\omega)}{\vartheta_{00}(0,\omega)\vartheta_{01}(u,\omega)},}
and the functions
\Weq{}{4}{\frac{\vartheta_{00}(0,\omega')\vartheta_{11}(u',\omega')}{\vartheta_{10}(0,\omega')\vartheta_{01}(u',\omega')}, \quad \frac{\vartheta_{01}(0,\omega')\vartheta_{10}(u',\omega')}{\vartheta_{10}(0,\omega')\vartheta_{01}(u',\omega')}, \quad \frac{\vartheta_{01}(0,\omega')\vartheta_{00}(u',\omega')}{\vartheta_{00}(0,\omega')\vartheta_{01}(u',\omega')},}
when taken for $x,y,z$, satisfy differential equations \Go{\Here-e-3-51-1}{(1) of \S~51}\Sic{3x538}, and so the corresponding functions are identical. Now when $u'=\frac{1}{2}$, $\vartheta_{10}(u',\omega')$ vanishes, and therefore $\vartheta_{10}(u,\omega)$ must also vanish. Hence \Go{\Here-e-3-53-2}{(2)}, in view of \Go{\Here-s-3-21}{\S~21}, gives:
\Weq{e-3-53-5}{5}{\vartheta_{00}^2(0,\omega') = \vartheta_{00}^2(0,\omega)(\alpha+\beta\omega),}
where $\alpha,\beta$ are integers satisfying the condition
\Weq{e-3-53-6}{6}{\alpha \equiv 1, \quad \beta \equiv 0 \pmod{2}.}
If $u'=\omega':2$, then $\vartheta_{01}(u',\omega')$ and $\vartheta_{01}(u,\omega)$ vanish, and so, as above, we have
\Weq{}{7}{\vartheta_{00}^2(0,\omega')\,\omega' = \vartheta_{00}^2(0,\omega)(\gamma+\delta\omega),}
where
\Weq{e-3-53-8}{8}{\gamma \equiv 0, \quad \delta \equiv 1 \pmod{2}.}

It follows that
\Weq{e-3-53-9}{9}{\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}.}

But we can argue in the same way that
\[\begin{aligned}
\vartheta_{00}^2(0,\omega) &= \vartheta_{00}^2(0,\omega')(\alpha'+\beta'\omega'),\\
\vartheta_{00}^2(0,\omega)\,\omega &= \vartheta_{00}^2(0,\omega')(\gamma'+\delta'\omega'),
\end{aligned}\]
where $\alpha',\beta',\gamma',\delta'$ are also integers. Substituting \Go{\Here-e-3-53-5}{(5)} in these equations gives:
\[\begin{aligned}
1 &= (\alpha+\beta\omega)(\alpha'+\beta'\omega'),\\
\omega &= (\alpha+\beta\omega)(\gamma'+\delta'\omega').
\end{aligned}\]

\NFolio{3}{175}Expressing $\omega'$ in terms of $\omega$ in these equations by \Go{\Here-e-3-53-9}{(9)} gives:
\[\begin{aligned}
1 &= \alpha'(\alpha+\beta\omega) + \beta'(\gamma+\delta\omega),\\
\omega &= \gamma'(\alpha+\beta\omega) + \delta'(\gamma+\delta\omega).
\end{aligned}\]
Since $\omega$ is not real, each of these equations splits into two others:
\[\begin{aligned}
\alpha\alpha' + \gamma\beta' &= 1, & \beta\alpha' + \delta\beta' &= 0,\\
\alpha\gamma' + \gamma\delta' &= 0, & \beta\gamma' + \delta\delta' &= 1.
\end{aligned}\]
Thus
\[(\alpha\delta - \beta\gamma)(\alpha'\delta' - \beta'\gamma') = 1,\]
and since $\omega,\omega'$ must both have positive imaginary parts, the determinant $\alpha\delta-\beta\gamma$ must be positive by \Go{\Here-e-3-53-9}{(9)}, so:
\[\alpha\delta - \beta\gamma = 1,\]
\[\Tight \alpha = \delta', \quad \delta = \alpha', \quad \gamma = -\gamma', \quad \beta = -\beta'.\]

1. \emph{Thus $\omega, \omega'$ are related by a linear transformation, and specifically [by \Go{\Here-e-3-53-6}{(6)}, \Go{\Here-e-3-53-8}{(8)}] by one of the first class (\Go{\Here-s-3-36}{\S~36}). We have already proved above the converse, that two such values $\omega, \omega'$ give the same value $\varkappa^2$.}

A similar theorem for the invariant $j(\omega)$ (\Go{\Here-s-3-46}{\S~46}) follows immediately from this one.

2. \emph{The equation}
\Weq{e-3-53-10}{10}{j(\omega') = j(\omega)}
\emph{is satisfied if and} \textbf{\emph{only}} \emph{if $\omega'$ is related to $\omega$ by some linear transformation}
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},\]
\emph{that is, if}
\Weq{e-3-53-11}{11}{\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}, \quad \alpha\delta-\beta\gamma = 1}
\emph{holds.}

For if we denote the values of $\varkappa^2,\varkappa'^2$ belonging to $\omega'$ by $\lambda^2,\lambda'^2$, equation \Go{\Here-e-3-53-10}{(10)} can be written:
\[\frac{(1-\lambda^2\lambda'^2)^3}{\lambda^4\lambda'^4} = \frac{(1-\varkappa^2\varkappa'^2)^3}{\varkappa^4\varkappa'^4},\]
and as an equation in $\lambda^2$ it has degree six, with roots
\[\varkappa^2, \quad \varkappa'^2, \quad \frac{1}{\varkappa^2}, \quad \frac{1}{\varkappa'^2}, \quad -\frac{\varkappa'^2}{\varkappa^2}, \quad -\frac{\varkappa^2}{\varkappa'^2}.\]
\NFolio{3}{176}Thus (taking \Go{\Here-s-3-45}{\S~45} into account) one of the following relations holds:
\[\lambda^2 = \varkappa^2(\omega), \quad \varkappa^2\!\left(-\frac{1}{\omega}\right), \quad \varkappa^2(\omega+1), \quad \varkappa^2\!\left(\frac{\omega-1}{\omega}\right),\]
\[\Tight \varkappa^2\!\left(-\frac{1}{\omega+1}\right), \quad \varkappa^2\!\left(\frac{\omega}{1-\omega}\right),\]
and the second theorem follows from the first.

The variable $\omega$ is always restricted here to have a positive imaginary part, and if we call two numbers $\omega$, $\omega'$ related by an equation of the form \Go{\Here-e-3-53-11}{(11)} \emph{equivalent}, then all numbers equivalent to $\omega$ have positive imaginary parts. We can also state our theorem 2 as follows:

3. \emph{The function $j(\omega)$ has one and the same value for all equivalent values of $\omega$ and only for these}\footnote{This theorem was first proved by Dedekind (Crelle, vol.~83). Dedekind accordingly calls the function $\mathrm{val}(\omega) = 3^{-3}2^{-6}j(\omega)$ the \emph{valence} of $\omega$.}.

To each value of $\omega$ there corresponds a definite value of $j(\omega)$, and to each value of $j(\omega)$ a value of $\omega$ and the whole set of equivalent values $\omega'$. Thus if a single-valued function $\Phi(\omega)$ of $\omega$ satisfies the condition
\[\Phi\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \Phi(\omega),\]
then $\Phi(\omega)$ is a single-valued function of $j(\omega)$. If we further assume that $\Phi(\omega)$ becomes infinite only for finitely many values of $j(\omega)$, and only to finite order, it follows that $\Phi(\omega)$ is a \emph{rational function} of $j(\omega)$.

The assumption is always satisfied, for example, if $\Phi(\omega)$ is \emph{algebraically related} to $j(\omega)$.

\WSec{3}{54}{The modular functions.}{The modular functions.}
Let $\psi(\omega)$ be a single-valued function of $\omega$. If we apply a linear transformation $S = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ to $\omega$, $\psi(\omega)$ becomes another function
\Weq{}{1}{\psi\!\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right),}
which we will denote by $\psi\,|\,S$.

\NFolio{3}{177}The function $\psi(\omega)$ may remain unchanged under certain transformations $S$ (for example, it always does under the identity transformation). All transformations that leave a function $\psi(\omega)$ unchanged form a \emph{group} $\mathfrak{G}$. For if
\[\psi\,|\,S = \psi, \qquad \psi\,|\,S_1 = \psi,\]
then also
\[\psi\,|\,SS_1 = \psi\,|\,S_1 = \psi.\]

The group $\mathfrak{G}$ is a divisor of the group $\mathfrak{L}$ of all linear transformations.

\emph{If $\mathfrak{G}$ is a divisor of $\mathfrak{L}$ of finite index $(\mathfrak{L}, \mathfrak{G})$, and if $\psi(\omega)$ is a function of $\omega$ with the property that, conversely,}
\[\psi(\omega') = \psi(\omega)\]
\emph{implies a linear relation}
\[\omega' = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}\]
{\itshape in which $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ is a transformation belonging to $\mathfrak{G}$, then $\psi(\omega)$ is \Example{99}called a modular function belonging to the group $\mathfrak{G}$.}

We confine ourselves to modular functions that are \emph{algebraically related} to the modulus $\varkappa^2$, and therefore also to $j(\omega)$.

Under this assumption we can state the following general theorem:

\emph{If $\psi(\omega)$ belongs to the group $\mathfrak{G}$ and the transformations of $\mathfrak{G}$ leave $\chi(\omega)$ unchanged, then $\chi(\omega)$ can be expressed} \textbf{rationally} \emph{in terms of $\psi(\omega)$.}

For, first, $\chi(\omega)$ is an algebraic function of $\psi(\omega)$, and $\psi(\omega)$, as an algebraic function of $j(\omega)$, can take every value. But to each value of $\psi(\omega)$ there corresponds, by \emph{assumption, only one value} of $\chi(\omega)$. Thus $\chi(\omega)$, being a \emph{single-valued algebraic} function of $\psi(\omega)$, is \emph{rational}.

The study of the groups contained in $\mathfrak{L}$ and the modular functions belonging to them is the main subject of the great work of Klein and Fricke: ``Vorlesungen über die Theorie der elliptischen Modulfunktionen'' (2 vols., Leipzig, Teubner, 1890, 1892). Here we consider only a few very special cases of these groups and functions that we have come across in the course of our investigations.

\NFolio{3}{178}A large class of divisors of $\mathfrak{L}$ of finite index is formed by the so-called \emph{congruence groups}, which, for any integer $m$, are characterized by the four congruences
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{m}.\]
The modular functions belonging to these groups are called \emph{congruence moduli} of level $m$. For $m = 2$ this is the group $\mathfrak{A}$ (\Go{\Here-s-3-36}{\S~36}). We will use the following theorems:

1. The \emph{modulus} $\varkappa^2$ is, by \Go{\Here-s-3-53}{\S~53},\Sic{3x539} a modular function \emph{belonging} to this group. Since by \Go{\Here-s-3-36}{\S~36} all these transformations can be composed from the two
\[\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix},\]
we can state the theorem as follows:

\emph{Every modular function left unchanged by the two interchanges}
\[(\omega,\ \omega+2), \qquad \left(\omega,\ \frac{\omega}{1+2\omega}\right)\]
\emph{is a rational function of $\varkappa^2$.}

2. The function $\varkappa^2\varkappa'^2$ \emph{belongs} to the group $\mathfrak{A}'$ formed by the first and second classes of \Go{\Here-s-3-36}{\S~36} taken together. This group can be generated by repeated use of the two transformations
\[\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix},\]
so we can state the theorem as follows:

\emph{Every modular function left unchanged by the two interchanges}
\[(\omega,\ \omega+2), \qquad \left(\omega,\ -\frac{1}{\omega}\right)\]
\emph{is a rational function of $\varkappa^2\varkappa'^2$.} From this it also follows:

3. \emph{Every modular function left unchanged by $(\omega,\omega+2)$ and changing sign under $\left(\omega, -\dfrac{1}{\omega}\right)$ is the product of $(\varkappa'^2 - \varkappa^2)$ and a rational function of $\varkappa^2\varkappa'^2$.}

\NFolio{3}{179}4. The invariant $j(\omega)$ belongs to the group $\mathfrak{L}$ (\Go{\Here-s-3-53}{\S~53}), hence the theorem:

\emph{Every modular function left unchanged by the two interchanges}
\[(\omega,\ \omega+1), \qquad \left(\omega,\ -\frac{1}{\omega}\right)\]
\emph{is a rational function of $j(\omega)$.}

Besides these, we introduce two more modular functions.

From the definition of the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ [\Go{\Here-e-3-34-1}{\S~34, (1)}, \Go{\Here-e-3-34-10}{(10)}], on multiplying the two equations of \Go{\Here-e-3-42-3}{\S~42, (3)}, together, we get:
\Weq{e-3-54-2}{2}{f(\omega) = \frac{\sqrt[6]{2}}{\sqrt[12]{\varkappa\varkappa'}}, \qquad f_1(\omega) = \sqrt[6]{2}\ \sqrt[12]{\frac{\varkappa'^2}{\varkappa}}, \qquad f_2(\omega) = \sqrt[6]{2}\ \sqrt[12]{\frac{\varkappa^2}{\varkappa'}},}
\Weq{e-3-54-3}{3}{\Tight \frac{f_1(\omega)}{f(\omega)} = \sqrt[4]{\varkappa'}, \qquad \frac{f_2(\omega)}{f(\omega)} = \sqrt[4]{\varkappa}.}

Using \Go{\Here-e-3-46-15}{\S~46, (15)}, \Go{\Here-e-3-46-16}{(16)}, we define two functions $\gamma_2(\omega)$, $\gamma_3(\omega)$:
\Weq{e-3-54-4}{4}{\begin{aligned}
\gamma_2(\omega) &= \sqrt[3]{j(\omega)} = \sqrt[3]{2^8}\ \frac{1 - \varkappa^2\varkappa'^2}{\sqrt[3]{\varkappa^4\varkappa'^4}},\\
\gamma_3(\omega) &= \sqrt{j(\omega) - 27\cdot 64} = \frac{8(2+\varkappa^2\varkappa'^2)(\varkappa'^2 - \varkappa^2)}{\varkappa^2\varkappa'^2}.
\end{aligned}}
By \Go{\Here-e-3-54-2}{(2)} and \Go{\Here-e-3-54-3}{(3)} we can represent these as single-valued functions of $\omega$ as follows:
\Weq{e-3-54-5}{5}{\begin{aligned}
\gamma_2(\omega) &= \frac{f(\omega)^{24} - 16}{f(\omega)^8},\\
\gamma_3(\omega) &= \frac{[f(\omega)^{24} + 8][f_1(\omega)^8 - f_2(\omega)^8]}{f(\omega)^8};
\end{aligned}}
and by the fundamental formulas for the $f$-functions [\Go{\Here-e-3-34-11}{\S~34, (11)}, \Go{\Here-e-3-34-12}{(12)}] we may equally write:
\Weq{e-3-54-6}{6}{\gamma_2(\omega) = f(\omega)^8 f_1(\omega)^8 + f(\omega)^8 f_2(\omega)^8 - f_1(\omega)^8 f_2(\omega)^8,}
\Weq{}{7}{\Tight \gamma_3(\omega) = \tfrac{1}{2}[f(\omega)^8 + f_1(\omega)^8][f(\omega)^8 + f_2(\omega)^8][f_1(\omega)^8 - f_2(\omega)^8].}

Thus $x = f^8,\ -f_1^8,\ -f_2^8$ are the roots of the cubic equation
\Weq{e-3-54-8}{8}{x^3 - \gamma_2 x - 16 = 0,}
and $4\gamma_3^2$ is the discriminant of this equation.

\NFolio{3}{180}The following differential equations are also of interest:
\Weq{}{9}{d\varkappa^2 = -d\varkappa'^2 = \pi i\,\vartheta_{00}^4\,\varkappa^2\varkappa'^2\,d\omega\ [\S\,52,\,(3)];}
\Weq{}{10}{\Tight d\varkappa^2\varkappa'^2 = -\pi i\,\vartheta_{00}^4(\varkappa^2-\varkappa'^2)\varkappa^2\varkappa'^2\,d\omega;}
\Weq{e-3-54-11}{11}{\Tight df(\omega)^8 = \dfrac{\pi i}{3}\vartheta_{00}^4[f_2(\omega)^8 - f_1(\omega)^8]\,d\omega;}
\Weq{}{12}{\Tight d\gamma_2(\omega) = -\dfrac{2\pi i}{3}\gamma_3(\omega)\eta(\omega)^4\,d\omega\ [\text{by}\ (5)\ \text{and}\ \S\,34,\,(10)];}
\Weq{}{13}{\Tight dj(\omega) = -2\pi i\,\gamma_2(\omega)^2\gamma_3(\omega)\eta(\omega)^4\,d\omega.}

Next, for the fundamental linear transformations, we get from \Go{\Here-e-3-34-13}{\S~34, (13)}, \Go{\Here-e-3-34-14}{(14)}, \Go{\Here-e-3-34-15}{(15)}:
\Weq{e-3-54-14}{14}{\begin{array}{ll}
\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), & \gamma_2\left(-\dfrac{1}{\omega}\right) = \gamma_2(\omega),\\[6pt]
\gamma_3(\omega+1) = -\gamma_3(\omega), & \gamma_3\left(-\dfrac{1}{\omega}\right) = -\gamma_3(\omega).
\end{array}}
From \Go{\Here-s-3-40}{\S~40} we find in general:
\Weq{e-3-54-15}{15}{\begin{array}{l}
\gamma_2\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \varrho\,\gamma_2(\omega),\\[6pt]
\gamma_3\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = (-1)^{\alpha\gamma+\beta\gamma+\beta\delta}\gamma_3(\omega),
\end{array}}
where $\varrho$ has the same meaning as in \Go{\Here-e-3-40-3}{\S~40, (3)}:
\[\varrho = e^{-\frac{2\pi i}{3}(\alpha\gamma+\beta\delta-\alpha\beta-\alpha^2\beta\delta)}.\]

These, then, are modular functions, and the groups to which they belong are characterized by the two congruences:
\[\begin{array}{ll}
-\alpha\beta+\alpha\gamma+\beta\delta-\alpha^2\beta\delta &\equiv 0 \pmod{3},\\
\alpha\gamma+\beta\gamma+\beta\delta &\equiv 0 \pmod{2}.
\end{array}
\Sic{3x540}\]

We accordingly supplement our theorem 4 as follows, using formulas \Go{\Here-e-3-54-14}{(14)}.

5. \emph{A modular function that changes sign under both substitutions}
\[(\omega, \omega+1), \qquad \left(\omega, -\dfrac{1}{\omega}\right)\]
\emph{is the product of $\gamma_3(\omega)$ and a rational function of $j(\omega)$.}

\NFolio{3}{181}6. \emph{A modular function that remains unchanged under the substitution $\left(\omega, -\dfrac{1}{\omega}\right)$ and acquires the factor $e^{\mp\frac{2\pi i}{3}}$ under $(\omega, \omega+1)$ is the product of $\gamma_2(\omega)^{\pm1}$\Sic{3x541} and a rational function of $j(\omega)$\Sic{3x542}.}

7. \emph{A modular function that changes sign under the substitution $\left(\omega, -\dfrac{1}{\omega}\right)$ and acquires the factor $-e^{\mp\frac{2\pi i}{3}}$ under $(\omega, \omega+1)$ is the product of $\gamma_2(\omega)^{\pm1}\gamma_3(\omega)$\Sic{3x543} and a rational function of $j(\omega)$.}

We will go into the modular functions in more detail in the second part.

\WSec{3}{55}{Representation of the elliptic functions by $v$ and $\varkappa^2$.}{Representation of the elliptic functions by v and κ².}
If, as in \Go{\Here-s-3-51}{\S~51}, we take the problem of inverting elliptic integrals to be that of integrating the \emph{elliptic differential equations}, then it calls for expressing the three functions $\sn v$, $\cn v$, $\dn v$ in terms of the two independent variables $v$, $\varkappa^2$. This problem was solved in \Go{\Here-s-3-42}{\S~42}, but only implicitly as far as the variable $\varkappa^2$ is concerned. We can, however, also find representations in which $\varkappa^2$ appears explicitly, namely through series in ascending powers of $v$, with coefficients that are \emph{rational functions of $\varkappa^2$}. To be sure, the coefficients of these series cannot be given by a general rule; they can only be calculated in succession. We owe these representations chiefly to Weierstrass\footnote{On Weierstrass's theory of elliptic functions, cf. especially the ``Formeln und Lehrsätze zum Gebrauch der elliptischen Funktionen'' edited by H. A. Schwarz. On series expansions cf. also Königsberger, ``Vorlesungen über die Theorie der elliptischen Funktionen'', 25th lecture.}.

The $\sigma$-functions, being finite and continuous for all $u$, can be expanded in absolutely convergent power series in $u$. If, then, we expand the $\sigma$-functions occurring in \Go{\Here-e-3-45-2}{\S~45, (2)} in this way, we get a solution to our problem. We therefore put
\Weq{}{1}{\Folio{3}{182}\begin{array}{l}
\sigma(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} A_\nu\,\dfrac{v^{2\nu+1}}{(2\nu+1)!},\\[8pt]
\sigma_{00}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} B_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
\sigma_{01}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} C_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
\sigma_{10}(v,\,2K,\,2iK') = \displaystyle\sum\limits_{0,\,\infty}^{\nu} D_\nu\,\dfrac{v^{2\nu}}{(2\nu)!},
\end{array}}
and the $A_\nu$, $B_\nu$, $C_\nu$, $D_\nu$ are the functions of $\varkappa^2$ or of $\omega$ that we have to determine. If we take them first as functions of $\omega$, the linear transformations [\Go{\Here-e-3-45-3}{\S~45, (3)}] give:
\Weq{e-3-55-2}{2}{\begin{array}{l}
A_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu A_\nu(\omega),\\[6pt]
B_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu B_\nu(\omega),\\[6pt]
C_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu D_\nu(\omega),\\[6pt]
D_\nu\left(-\dfrac{1}{\omega}\right) = (-1)^\nu C_\nu(\omega).
\end{array}}
\Weq{e-3-55-3}{3}{\Tight \begin{array}{l}
\varkappa'^{2\nu} A_\nu(\omega+1) = A_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} B_\nu(\omega+1) = C_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} C_\nu(\omega+1) = B_\nu(\omega),\\[4pt]
\varkappa'^{2\nu} D_\nu(\omega+1) = D_\nu(\omega).
\end{array}}
\Weq{}{4}{\Tight \begin{array}{l}
A_\nu(\omega+2) = A_\nu(\omega),\\[4pt]
B_\nu(\omega+2) = B_\nu(\omega),\\[4pt]
C_\nu(\omega+2) = C_\nu(\omega),\\[4pt]
D_\nu(\omega+2) = D_\nu(\omega).
\end{array}}

From this we can read off the characteristic properties of these coefficients as functions of $\varkappa^2$. First, it is clear from the meaning of the coefficients that for every value of $\varkappa^2$, with the possible exception of $\varkappa^2 = 0, 1, \infty$, the coefficients $A_\nu(\varkappa^2)$, $B_\nu(\varkappa^2)$, $C_\nu(\varkappa^2)$, $D_\nu(\varkappa^2)$ are finite and continuous functions of $\varkappa^2$.

But these functions remain finite even for $\varkappa^2 = 0$, and their values are easy to find by letting $q$, and hence $\varkappa^2$, go to zero in the representations in \Go{\Here-s-3-37}{\S~37}.
\NFolio{3}{183}The expansions in \Go{\Here-s-3-25}{\S~25}, together with the fact that by \Go{\Here-s-3-34}{\S~34} and \Go{\Here-s-3-42}{\S~42} we have
\[\eta(\omega) = q^{\frac{1}{12}}, \qquad 2K = \pi\]
for vanishing $q$, then give:
\Weq{e-3-55-5}{5}{\begin{array}{r@{}l@{\;}l}
e^{\frac{v^2}{6}} & \sin v & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} A_\nu(0)\,\dfrac{v^{2\nu+1}}{(2\nu+1)!},\\[8pt]
e^{\frac{v^2}{6}} & & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} B_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
e^{\frac{v^2}{6}} & & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} C_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!},\\[8pt]
e^{\frac{v^2}{6}} & \cos v & = \displaystyle\sum\limits_{0,\,\infty}^{\nu} D_\nu(0)\,\dfrac{v^{2\nu}}{(2\nu)!}.
\end{array}}

Formulas \Go{\Here-e-3-55-2}{(2)} now give:
\Weq{e-3-55-6}{6}{\begin{array}{l}
A_\nu(\varkappa'^2) = (-1)^\nu A_\nu(\varkappa^2),\\[4pt]
B_\nu(\varkappa'^2) = (-1)^\nu B_\nu(\varkappa^2),\\[4pt]
C_\nu(\varkappa'^2) = (-1)^\nu D_\nu(\varkappa^2),\\[4pt]
D_\nu(\varkappa'^2) = (-1)^\nu C_\nu(\varkappa^2),
\end{array}}
from which it follows that these functions remain finite for $\varkappa^2 = 1$ as well, with the values:
\Weq{}{7}{\begin{array}{l}
A_\nu(1) = (-1)^\nu A_\nu(0),\\[4pt]
B_\nu(1) = (-1)^\nu B_\nu(0),\\[4pt]
C_\nu(1) = (-1)^\nu D_\nu(0),\\[4pt]
D_\nu(1) = (-1)^\nu C_\nu(0).
\end{array}}

System \Go{\Here-e-3-55-3}{(3)} can also be written as follows:
\Weq{e-3-55-8}{8}{\begin{array}{l}
\varkappa'^{2\nu} A_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = A_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} B_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = C_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} C_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = B_\nu(\varkappa^2),\\[6pt]
\varkappa'^{2\nu} D_\nu\left(\dfrac{-\varkappa^2}{\varkappa'^2}\right) = D_\nu(\varkappa^2),
\end{array}}
giving, for an infinite $\varkappa^2$:
\Weq{}{9}{\begin{array}{l}
A_\nu(\varkappa^2) = \varkappa^{2\nu} A_\nu(0),\\[4pt]
B_\nu(\varkappa^2) = \varkappa^{2\nu} D_\nu(0),\\[4pt]
C_\nu(\varkappa^2) = \varkappa^{2\nu} B_\nu(0),\\[4pt]
D_\nu(\varkappa^2) = \varkappa^{2\nu} C_\nu(0).
\end{array}}
\NFolio{3}{184}We conclude from this that the coefficients $A_\nu, B_\nu, C_\nu, D_\nu$ are \emph{integral rational functions of $\varkappa^2$ of degree} $\nu$. In addition, from \Go{\Here-s-3-54}{\S~54}, 2, 3, it follows that for even $\nu$, $A_\nu, B_\nu$ can be expressed rationally in terms of $\varkappa^2\varkappa'^2$, whereas for odd $\nu$ they are the product of $(\varkappa'^2-\varkappa^2)$ and a rational function of $\varkappa^2\varkappa'^2$.

From $B_\nu$ we can find $C_\nu$ by the formula:
\Weq{}{10}{C_\nu(\varkappa^2) = \varkappa'^{2\nu}B_\nu\left(\frac{-\varkappa^2}{\varkappa'^2}\right),}
and $D_\nu$ by applying \Go{\Here-e-3-55-6}{(6)} and \Go{\Here-e-3-55-8}{(8)}:
\Weq{}{11}{D_\nu(\varkappa^2) = (-1)^\nu C_\nu(\varkappa'^2) = (-1)^\nu \varkappa^{2\nu}B_\nu\left(\frac{-\varkappa'^2}{\varkappa^2}\right).}

Since the coefficients $A_\nu(0),\Br  B_\nu(0),\Br  C_\nu(0),\Br  D_\nu(0)$ are easy to determine from \Go{\Here-e-3-55-5}{(5)}, the system of formulas we have developed here gives the coefficients $A_\nu, B_\nu, C_\nu, D_\nu$ up to and including $\nu=3$ without any further calculation.

We find:
\[\begin{aligned}
&A_0=1, \quad A_1=0, \qquad A_2=-\frac{2}{3}(1-\varkappa^2\varkappa'^2),\\
&B_0=1, \quad B_1=\frac{1}{3}(\varkappa'^2-\varkappa^2), \quad B_2=\frac{1}{3}(1+2\varkappa^2\varkappa'^2),\\
&C_0=1, \quad C_1=\frac{1}{3}(1+\varkappa^2), \quad C_2=\frac{1}{3}(\varkappa'^4-2\varkappa^2),\\
&D_0=1, \quad D_1=-\frac{1}{3}(1+\varkappa'^2), \quad D_2=\frac{1}{3}(\varkappa^4-2\varkappa'^2).\\
&A_3=-\frac{8}{9}(\varkappa'^2-\varkappa^2)(2+\varkappa^2\varkappa'^2),\\
&B_3=\frac{1}{9}(\varkappa'^2-\varkappa^2)(5-2\varkappa^2\varkappa'^2),\\
&C_3=\frac{1}{9}(1+\varkappa^2)(5\varkappa'^4+2\varkappa^2),\\
&D_3=-\frac{1}{9}(1+\varkappa'^2)(5\varkappa^4+2\varkappa'^2).
\end{aligned}\]

Further coefficients can be calculated in the same way, though the work is longer, by expanding the expressions for the $\sigma$-functions in \Go{\Here-s-3-37}{\S~37}\Sic{3x544} in powers of $q$ and using the higher powers of $q$ just as we have used the lowest here. To calculate the coefficients recursively, Weierstrass uses certain partial differential equations similar to the one we will derive for the function $\sigma$ in the next section.

\NextFolio{3}{185}\WSec{3}{56}{Power series for Weierstrass's functions $\wp(u), \sigma(u)$.}{Power series for Weierstrass’s functions ℘(u), σ(u).}
As we have already noted, the function $\sigma(u)$, considered as a function of $u$, can be expanded in a series in powers of $u$ that converges in the whole $u$-plane, and by \Go{\Here-e-3-35-8}{\S~35, (8)}, \Go{\Here-e-3-35-12}{(12)}, the expansion has the following form:
\Weq{}{1}{\sigma(u) = u + \alpha u^3 + \alpha_1 u^5 + \alpha_2 u^7 + \alpha_3 u^9 + \cdots.}

The function
\Weq{e-3-56-2}{2}{\wp(u) = -\frac{d^2\log\sigma(u)}{du^2} = \frac{\sigma'(u)^2 - \sigma\sigma''(u)}{\sigma(u)^2}}
can likewise be expanded in ascending powers of $u$, but the series no longer converges everywhere; instead, it has a circle of convergence. It has the form:
\Weq{}{3}{\wp(u) = \frac{1}{u^2} + a + a_1 u^2 + a_2 u^4 + a_3 u^6 + \cdots,}
and the coefficients $a, a_1, a_2, a_3, \ldots$ can be determined one after another as functions of $g_2, g_3$ from the differential equation [\Go{\Here-e-3-46-18}{\S~46, (18)}]:
\Weq{e-3-56-4}{4}{\wp'(u)^2 = 4\wp(u)^3 - g_2\wp(u) - g_3.}

First we have
\[\wp'(u) = -\frac{2}{u^3} + 2a_1 u + 4a_2 u^3 + 6a_3 u^5 + \cdots,\]
\[\Tight \wp'(u)^2 = \frac{4}{u^6} - \frac{8a_1}{u^2} - 16a_2 + (4a_1^2 - 24a_3)u^2 + \cdots,\]
and since $\wp'(u)^2$ contains no term in $u^{-4}$, whereas $\wp(u)^3$ contains the term $3au^{-4}$, we must have $a=0$. We then get:
\[\begin{aligned}
\wp(u)^3 &= \frac{1}{u^6} + \frac{3a_1}{u^2} + 3a_2 + 3(a_3+a_1^2)u^2 + \cdots,\\
\wp(u) &= \frac{1}{u^2} \phantom{{}+ \frac{3a_1}{u^2} + 3a_2{}} + a_1 u^2 + \cdots.
\end{aligned}\]

And substituting this in equation \Go{\Here-e-3-56-4}{(4)} gives:
\Weq{}{5}{a_1 = \frac{g_2}{20}, \quad a_2 = \frac{g_3}{28}, \quad a_3 = \frac{g_2^2}{1200}.\Sic{3x545}}

\NFolio{3}{186}Integrating \Go{\Here-e-3-56-2}{(2)} gives:
\[\sigma'(u) = \left(\frac{1}{u} - \frac{a_1 u^3}{3} - \frac{a_2 u^5}{5} - \frac{a_3 u^7}{7}\cdots\right)\sigma(u),\]
and from this equation it follows that:
\Weq{}{6}{\alpha = 0, \quad \alpha_1 = \frac{-g_2}{240}, \quad \alpha_2 = \frac{-g_3}{840}, \quad \alpha_3 = \frac{-g_2^2}{161\,280}.\Sic{3x546}}

That $\alpha=0$ follows also from $\sigma'''(0)=0$\Sic{3x547}, proved in \Go{\Here-s-3-35}{\S~35}; but the proof there took a rather roundabout route. We thus have the following beginning of the expansion of $\sigma(u)$, with the numerical denominators factored into primes for clarity:
\Weq{e-3-56-7}{7}{\sigma(u) = u - \frac{g_2}{2^4\cdot 3\cdot 5}u^5 - \frac{g_3}{2^3\cdot 3\cdot 5\cdot 7}u^7 - \frac{g_2^2}{2^9\cdot 3^2\cdot 5\cdot 7}u^9 - \cdots.}

To calculate the coefficients in the power series for $\sigma(u)$ recursively, we use a partial differential equation that can be seen as another form of the partial differential equation for the $\vartheta$-functions. We derive it as follows.

The function $\sigma(u)$ was determined by the two period equations \Go{\Here-e-3-35-9}{\S~35, (9)},
\Weq{e-3-56-8}{8}{\begin{aligned}
&\sigma(u+\omega_1) = -e^{\eta_1(2u+\omega_1)}\sigma(u),\\
&\sigma(u+\omega_2) = -e^{\eta_2(2u+\omega_2)}\sigma(u),\\
&\eta_1\omega_2 - \eta_2\omega_1 = \pi i,
\end{aligned}}
up to a factor independent of $u$. Differentiating the last equation of \Go{\Here-e-3-56-8}{(8)}, however, gives:
\[\begin{aligned}
\frac{\partial \eta_1}{\partial \omega_1}\omega_2 - \frac{\partial \eta_2}{\partial \omega_1}\omega_1 - \eta_2 &= 0,\\
\frac{\partial \eta_1}{\partial \omega_2}\omega_2 - \frac{\partial \eta_2}{\partial \omega_2}\omega_1 + \eta_1 &= 0,
\end{aligned}\]
and thus:
\[\omega_2\left(\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_2}\right) = \omega_1\left(\eta_1\frac{\partial \eta_2}{\partial \omega_1} + \eta_2\frac{\partial \eta_2}{\partial \omega_2}\right).\]
We therefore introduce a quantity $r$, which we define as follows:
\Weq{e-3-56-9}{9}{\begin{aligned}
&\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_2} = -r\omega_1, \\
&\eta_1\frac{\partial \eta_2}{\partial \omega_1} + \eta_2\frac{\partial \eta_2}{\partial \omega_2} = -r\omega_2.
\end{aligned}
\Sic{3x548}}

\NFolio{3}{187}Now, by differentiating the period equations \Go{\Here-e-3-56-8}{(8)}, we show that the function
\[S(u) = \frac{\partial^2 \sigma}{\partial u^2} + 4\eta_1\frac{\partial \sigma}{\partial \omega_1} + 4\eta_2\frac{\partial \sigma}{\partial \omega_2} + 4ru^2\sigma\]
satisfies the period equations \Go{\Here-e-3-56-8}{(8)}, and hence is equal to $C\sigma(u)$, where $C$ is independent of $u$. But the expansion of $S(u)$\Sic{3x549} in powers of $u$ begins with $u^3$, while $\sigma(u)$ begins with $u$, so we must have $C=0$.

By \Go{\Here-e-3-56-7}{(7)}, the expansions of $\partial\sigma/\partial\omega_1$ and $\partial\sigma/\partial\omega_2$ do not begin until $u^5$, and the first terms of $\partial^2\sigma/\partial u^2$ and $4ru^2\sigma$ are $-g_2u^3/12$, $4ru^3$. It follows that $4r=g_2/12$, and so the differential equation for $\sigma$ takes the form:
\Weq{e-3-56-10}{10}{\frac{\partial^2 \sigma}{\partial u^2} + 4\eta_1\frac{\partial \sigma}{\partial \omega_1} + 4\eta_2\frac{\partial \sigma}{\partial \omega_2} + \frac{g_2}{12}u^2\sigma = 0.}
As a by-product, \Go{\Here-e-3-56-9}{(9)} gives the relations:
\Weq{}{11}{\begin{aligned}
&\eta_1\frac{\partial \eta_1}{\partial \omega_1} + \eta_2\frac{\partial \eta_1}{\partial \omega_2} = -\frac{g_2}{48}\omega_1, \\
&\eta_1\frac{\partial \eta_2}{\partial \omega_1} + \eta_2\frac{\partial \eta_2}{\partial \omega_2} = -\frac{g_2}{48}\omega_2.
\end{aligned}
\Sic{3x550}}

We now want to introduce the variables $g_2, g_3$ into differential equation \Go{\Here-e-3-56-10}{(10)} in place of $\omega_1, \omega_2$. So if we put
\[\begin{aligned}
&\frac{\partial \sigma}{\partial \omega_1} = \frac{\partial \sigma}{\partial g_2}\frac{\partial g_2}{\partial \omega_1} + \frac{\partial \sigma}{\partial g_3}\frac{\partial g_3}{\partial \omega_1}, \\
&\frac{\partial \sigma}{\partial \omega_2} = \frac{\partial \sigma}{\partial g_2}\frac{\partial g_2}{\partial \omega_2} + \frac{\partial \sigma}{\partial g_3}\frac{\partial g_3}{\partial \omega_2},
\end{aligned}\]
\Go{\Here-e-3-56-10}{(10)} takes the form:
\Weq{e-3-56-12}{12}{\frac{\partial^2 \sigma}{\partial u^2} + h_2\frac{\partial \sigma}{\partial g_2} + h_3\frac{\partial \sigma}{\partial g_3} + \frac{g_2}{12}u^2\sigma = 0,}
where
\[\begin{aligned}
h_2 &= 4\left(\eta_1\frac{\partial g_2}{\partial \omega_1} + \eta_2\frac{\partial g_2}{\partial \omega_2}\right), \\
h_3 &= 4\left(\eta_1\frac{\partial g_3}{\partial \omega_1} + \eta_2\frac{\partial g_3}{\partial \omega_2}\right).
\end{aligned}\]

The quantities $h_2, h_3$, expressed in terms of $g_2, g_3$, now follow from the differential equation itself if we substitute expansion \Go{\Here-e-3-56-7}{(7)} for $\sigma$. Through the 7th power of $u$, we accordingly have:
\[\Folio{3}{188}\begin{array}{r@{}c@{}r@{}r@{}r}
\displaystyle\frac{\partial^2\sigma}{\partial u^2} &{}={}& -\dfrac{g_2}{12}u^3 &{}- 12\,g_3\dfrac{u^5}{2^4\cdot3\cdot5} &{}- \dfrac{3}{8}g_2^2\dfrac{u^7}{2^3\cdot3\cdot5\cdot7},\\[2mm]
\displaystyle\frac{\partial\sigma}{\partial g_2} &{}={}& &{}- \dfrac{u^5}{2^4\cdot3\cdot5} &\\[2mm]
\displaystyle\frac{\partial\sigma}{\partial g_3} &{}={}& & &{}- \dfrac{u^7}{2^3\cdot3\cdot5\cdot7},\\[2mm]
\displaystyle\frac{g_2}{12}u^2\sigma &{}={}& \dfrac{g_2}{12}u^3 & &{}-\dfrac{7}{24}g_2^2\dfrac{u^7}{2^3\cdot3\cdot5\cdot7}.
\end{array}\]
Substituting this in \Go{\Here-e-3-56-12}{(12)} and setting the coefficients of $u^5$ and $u^7$ equal to zero gives:
\[h_2 = -12\,g_3, \qquad h_3 = -\tfrac{2}{3}g_2^2,\]
and we get the differential equation:
\Weq{e-3-56-13}{13}{\dfrac{\partial^2\sigma}{\partial u^2} - 12\,g_3\dfrac{\partial\sigma}{\partial g_2} - \dfrac{2}{3}g_2^2\dfrac{\partial\sigma}{\partial g_3} + \dfrac{g_2}{12}u^2\sigma = 0.}

If we write the series expansion for $\sigma$ with undetermined coefficients:
\Weq{e-3-56-14}{14}{\sigma = \sum A_\nu\dfrac{u^{2\nu+1}}{(2\nu+1)!},}
then \Go{\Here-e-3-56-13}{(13)} gives the recurrence formula:
\Weq{e-3-56-15}{15}{A_\nu = 12\,g_3\dfrac{\partial A_{\nu-1}}{\partial g_2} + \dfrac{2}{3}g_2^2\dfrac{\partial A_{\nu-1}}{\partial g_3} - \dfrac{(2\nu-1)(2\nu-2)}{12}g_2A_{\nu-2}.\Sic{3x551}}
We conclude that the $A_\nu$ are \emph{integral rational functions} of $g_2$ and $g_3$ whose coefficients are rational numbers that can have only powers of 2 and of 3 in the denominator. Series \Go{\Here-e-3-56-14}{(14)} therefore consists of terms of the form
\[a_{m,n}\left(\tfrac12 g_2\right)^m(2g_3)^n\dfrac{u^{2\nu+1}}{(2\nu+1)!},\]
and from the homogeneity of the function $\sigma$ [\Go{\Here-e-3-37-8}{\S~37, (8)}, \Go{\Here-e-3-46-13}{\S~46, (13)}] it follows that:
\Weq{}{16}{2m+3n=\nu.}
Then \Go{\Here-e-3-56-15}{(15)} gives for the coefficients $a_{m,n}$:
\Weq{}{17}{\begin{aligned}
a_{m,n} &= 3(m+1)a_{m+1,\,n-1} + \dfrac{16}{3}(n+1)a_{m-2,\,n+1}\\
&\quad{}- \dfrac{1}{3}(2m+3n-1)(4m+6n-1)a_{m-1,\,n},
\end{aligned}}
where $a_{00}=1$, and the $a$ with either index negative are to be set equal to zero.

\NFolio{3}{189}This lets us find $a_{m,n}$ once the earlier $a_{m,n}$, that is, those for which $2m+3n$ is less than $\nu$, have been calculated.

We see from this that the $a_{m,n}$ have only powers of 3 in their denominators. In the ``Formeln und Lehrsätze zum Gebrauch der elliptischen Funktionen'' edited by H. A. Schwarz, based on lectures by Weierstrass (2nd edition 1893), the $a_{m,n}$ are calculated up to $\nu=17$. It turns out that these coefficients are not only integers but also have powers of 3 as factors, with the powers increasing with $\nu$. I cannot give a proof of this.

\UnitStart{c-3-6}{3}{Chapter 6. Multiplication and division of the elliptic functions.}{Volume III, Chapter 6}
\NextFolio{3}{190}\ChapterHead{Sixth Chapter.}{Multiplication and division of the elliptic functions.}
\WSec{3}{57}{Multiplication of the elliptic functions.}{Multiplication of the elliptic functions.}
By multiplication of the elliptic functions we mean expressing the functions $\sn nv$, $\cn nv$, $\dn nv$ for an integer $n$ as rational functions of $\sn v$, $\cn v$, $\dn v$. As the addition theorem shows, this is a problem we can always solve.

A look at the $\vartheta$-functions readily gives the form of the solution.

As is immediately clear from \Go{\Here-s-3-21}{\S~21}, the functions $\vartheta_{g_1,g_2}(nu)$ are $\Theta$-functions of order $n^2$ with characteristic $(0,0)$ for even $n$ and $(g_1,g_2)$ for odd $n$. Moreover, $\vartheta_{11}(nu)$ is an odd function of $u$, while $\vartheta_{00}(nu)$, $\vartheta_{10}(nu)$, $\vartheta_{01}(nu)$ are even functions of $u$. We can therefore express these functions rationally in terms of the $\vartheta$-functions, and the theorems of \Go{\Here-s-3-21}{\S~21} give the form of these expressions. If we again denote by $F^{(\nu)}(x,y)$ a homogeneous integral rational function of order $\nu$, we get:

\emph{for even $n$:}
\Weq{e-3-57-1}{1}{\begin{aligned}
\vartheta_{11}(nu) &= \vartheta_{00}(u)\vartheta_{01}(u)\vartheta_{10}(u)\vartheta_{11}(u)\,F^{\frac{n^2-4}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr],\\
\vartheta_{g_1,g_2}(nu) &= F^{\frac{n^2}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr], \quad (g_1,g_2)=(10),(01),(00);
\end{aligned}}
\emph{for odd $n$:}
\Weq{e-3-57-2}{2}{\vartheta_{g_1,g_2}(nu) = \vartheta_{g_1,g_2}(u)\,F^{\frac{n^2-1}{2}}\bigl[\vartheta_{11}^2(u),\vartheta_{01}^2(u)\bigr].}

\NFolio{3}{191}If we divide these formulas by $\vartheta_{01}(u)^{n^2}$, the right-hand sides can be expressed as integral rational functions of the elliptic functions $\sn v$, $\cn v$, $\dn v$ (\Go{\Here-s-3-42}{\S~42}). Thus, if we put
\Weq{}{3}{v = \pi\vartheta_{00}^2u, \quad \sn v=x, \quad \cn v=y, \quad \dn v=z,}
we can write formulas \Go{\Here-e-3-57-1}{(1)}, \Go{\Here-e-3-57-2}{(2)} as follows by choosing a suitable constant factor:

I. for even $n$:
\[\begin{array}{ll}
\dfrac{\vartheta_{01}^{n^2-1}\vartheta_{00}}{\vartheta_{10}}\,\dfrac{\vartheta_{11}(nu)}{\vartheta_{01}(u)^{n^2}} = xyz\,A(x^2), & A(0)=n,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{10}}\,\dfrac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}} = B(x^2), & B(0)=1,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{00}}\,\dfrac{\vartheta_{00}(nu)}{\vartheta_{01}(u)^{n^2}} = C(x^2), & C(0)=1,\\[3mm]
\vartheta_{01}^{n^2-1}\,\dfrac{\vartheta_{01}(nu)}{\vartheta_{01}(u)^{n^2}} = D(x^2), & D(0)=1.
\end{array}
\Sic{3x555}\]

II. for odd $n$:
\[\begin{array}{ll}
\dfrac{\vartheta_{00}\vartheta_{01}^{n^2-1}}{\vartheta_{10}}\,\dfrac{\vartheta_{11}(nu)}{\vartheta_{01}(u)^{n^2}} = x\,A(x^2), & A(0)=n,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{10}}\,\dfrac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}} = y\,B(x^2), & B(0)=1,\\[3mm]
\dfrac{\vartheta_{01}^{n^2}}{\vartheta_{00}}\,\dfrac{\vartheta_{00}(nu)}{\vartheta_{01}(u)^{n^2}} = z\,C(x^2), & C(0)=1,\\[3mm]
\vartheta_{01}^{n^2-1}\,\dfrac{\vartheta_{01}(nu)}{\vartheta_{01}(u)^{n^2}} = D(x^2), & D(0)=1,
\end{array}\]
where $A$, $B$, $C$, $D$ are integral rational functions of $x^2$, and formulas \Go{\Here-e-3-57-1}{(1)}, \Go{\Here-e-3-57-2}{(2)} give their degrees as follows:
\[\begin{array}{c@{\quad}cccc@{\qquad}l}
 & A(x^2), & B(x^2), & C(x^2), & D(x^2), & \\[3mm]
\text{Degree:} & \dfrac{n^2}{2}-2, & \dfrac{n^2}{2}, & \dfrac{n^2}{2}, & \dfrac{n^2}{2} & n \text{ even,}\\[3mm]
 & \dfrac{n^2-1}{2}, & \dfrac{n^2-1}{2}, & \dfrac{n^2-1}{2}, & \dfrac{n^2-1}{2} & n \text{ odd.}
\end{array}
\Sic{3x553}\]

From definitions I, II we get the values of $A(0)$, $B(0)$, $C(0)$, $D(0)$ directly, that is, the terms independent of $x$\Sic{3x554}, as given beside the formulas.

We can find a variety of further relations among these functions as follows:

\NFolio{3}{192}To work out one example here in more detail, suppose we replace $v$ by $v + K$, and hence $u$ by $u + \frac{1}{2}$. Then by \Go{\Here-e-3-44-18}{\S~44, (18)}, $x, y, z$ become $y/z$, $-\varkappa' x/z$, $\varkappa'/z$, and by \Go{\Here-e-3-21-8}{\S~21, (8)}, the first formula of II gives, for odd $n$:
\[\frac{\vartheta_{00}\,\vartheta_{01}^{\,n^2-1}}{\vartheta_{10}}\,
\frac{\vartheta_{10}(nu)}{\vartheta_{01}(u)^{n^2}}
\left(\frac{\vartheta_{01}(u)}{\vartheta_{00}(u)}\right)^{n^2}
= (-1)^{\frac{n-1}{2}}\,\frac{y}{z}\,A\!\left(\frac{y^2}{z^2}\right).\]
On the other hand, the left-hand side is equal, by the second equation of II and by \Go{\Here-s-3-42}{\S~42}, to
\[\frac{y}{z}\left(\frac{\sqrt{\varkappa'}}{z}\right)^{n^2-1} B(x^2),\]
and consequently:
\[B(x^2) = (-1)^{\frac{n-1}{2}}\left(\frac{z}{\sqrt{\varkappa'}}\right)^{n^2-1} A\!\left(\frac{y^2}{z^2}\right).\]
If we put $x = 1$, $y = 0$, $z = \varkappa'$ or $x = 0$, $y = 1$, $z = 1$ in this formula, we find:
\[B(1) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa'}^{\,n^2-1}, \qquad
A(1) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa'}^{\,n^2-1}.\]

We can derive a whole system of such formulas by making the following substitutions in I and II:
\[
\begin{array}{cccc}
u, & x, & y, & z, \\[6pt]
u+\dfrac{1}{2}, & \dfrac{y}{z}, & \dfrac{-\varkappa' x}{z}, & \dfrac{\varkappa'}{z}, \\[10pt]
u+\dfrac{\omega}{2}, & \dfrac{1}{\varkappa x}, & \dfrac{-iz}{\varkappa x}, & \dfrac{-iy}{x}, \\[10pt]
u+\dfrac{1+\omega}{2}, & \dfrac{z}{\varkappa y}, & -\dfrac{i\varkappa'}{\varkappa}\,\dfrac{1}{y}, & \dfrac{i\varkappa' x}{y}.
\end{array}
\Sic{3x556}\]
This gives:
\Weq{e-3-57-4}{4}{\begin{array}{ll}
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-4}\! A\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n}{2}-1} A(x^2), & A(1) = (-1)^{\frac{n}{2}-1}\, n\, \sqrt{\varkappa'}^{\,n^2-4}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! B\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n}{2}} B(x^2), & B(1) = (-1)^{\frac{n}{2}}\, \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! C\!\left(\dfrac{y^2}{z^2}\right) = C(x^2), & C(1) = \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2}\! D\!\left(\dfrac{y^2}{z^2}\right) = D(x^2), & D(1) = \sqrt{\varkappa'}^{\,n^2}, \\[8pt]
& n \text{ even};
\end{array}}
\Weq{e-3-57-5}{5}{\Folio{3}{193}\begin{array}{ll}
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! A\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n-1}{2}} B(x^2), & A(1) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! B\!\left(\dfrac{y^2}{z^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & B(1) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! C\!\left(\dfrac{y^2}{z^2}\right) = D(x^2), & C(1) = \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
\left(\dfrac{z}{\sqrt{\varkappa'}}\right)^{n^2-1}\! D\!\left(\dfrac{y^2}{z^2}\right) = C(x^2), & D(1) = \sqrt{\varkappa'}^{\,n^2-1}, \\[8pt]
& n \text{ odd};
\end{array}}
\Weq{e-3-57-6}{6}{\Tight \begin{array}{ll}
(\sqrt{\varkappa}\,x)^{n^2-4}\, A\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n}{2}-1} A(x^2), & A(\infty) = (-1)^{\frac{n}{2}-1}\, n\, (\sqrt{\varkappa})^{n^2-4}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, B\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = B(x^2), & B(\infty) = \sqrt{\varkappa}^{\,n^2}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, C\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = C(x^2), & C(\infty) = \sqrt{\varkappa}^{\,n^2}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2}\, D\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n}{2}} D(x^2), & D(\infty) = (-1)^{\frac{n}{2}}\, \sqrt{\varkappa}^{\,n^2}, \\[8pt]
& n \text{ even};
\end{array}}
\Weq{e-3-57-7}{7}{\Tight \begin{array}{ll}
(\sqrt{\varkappa}\,x)^{n^2-1}\, A\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n-1}{2}} D(x^2), & A(\infty) = (-1)^{\frac{n-1}{2}}\, \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, B\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = C(x^2), & B(\infty) = \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, C\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = B(x^2), & C(\infty) = \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
(\sqrt{\varkappa}\,x)^{n^2-1}\, D\!\left(\dfrac{1}{\varkappa^2 x^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & D(\infty) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\varkappa}^{\,n^2-1}, \\[8pt]
& n \text{ odd}.
\end{array}}

Here we mean by $A(\infty)$, $B(\infty)$, $C(\infty)$, $D(\infty)$, in each case, the \emph{coefficients of the highest power} of $x$ in these functions. In \Go{\Here-e-3-57-7}{(7)} the last two formulas can be derived from the first two\Sic{3x557} by interchanging $x$ and $1/\varkappa x$.

The third system of formulas can be derived either in the same way or by replacing $x$ by $1/\varkappa x$ in formulas \Go{\Here-e-3-57-4}{(4)}, \Go{\Here-e-3-57-5}{(5)} and applying \Go{\Here-e-3-57-6}{(6)}, \Go{\Here-e-3-57-7}{(7)}.
\Weq{}{8}{\Folio{3}{194}\begin{array}{ll}
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-4}\! A\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = A(x^2), & A\!\left(\dfrac{1}{\varkappa^2}\right) = n\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-4}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2}\! B\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n}{2}} B(x^2), & B\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2}\! C\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = C(x^2), & C\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2}\! D\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n}{2}} D(x^2), & D\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2}, \\[8pt]
& n \text{ even}.
\end{array}
\Sic{3x559}\Sic{3x558}}
\Weq{}{9}{\Tight \begin{array}{ll}
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! A\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n-1}{2}} C(x^2), & A\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n-1}{2}}\sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! B\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = D(x^2), & B\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! C\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = (-1)^{\frac{n-1}{2}} A(x^2), & C\!\left(\dfrac{1}{\varkappa^2}\right) = (-1)^{\frac{n-1}{2}}\, n\, \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
\left(y\sqrt{\dfrac{\varkappa}{\varkappa'}}\right)^{n^2-1}\! D\!\left(\dfrac{z^2}{\varkappa^2y^2}\right) = B(x^2), & D\!\left(\dfrac{1}{\varkappa^2}\right) = \sqrt{\dfrac{\varkappa'}{\varkappa}}^{\,n^2-1}, \\[8pt]
& n \text{ odd}.
\end{array}}

These formulas let us reduce the four polynomials $A(x^2)$, $B(x^2)$, $C(x^2)$, $D(x^2)$, for odd $n$, to one of them, say $A(x^2)$.

If in each of I and II we divide the first three formulas by the last, we get the multiplication formulas for the elliptic functions (\Go{\Here-s-3-42}{\S~42}).
\[\begin{array}{ll}
\text{III. For even $n$:} & \text{IV. For odd $n$:}\\[6pt]
\sn nv = \dfrac{xyzA(x^2)}{D(x^2)}, & \sn nv = \dfrac{xA(x^2)}{D(x^2)}, \\[10pt]
\cn nv = \dfrac{B(x^2)}{D(x^2)}, & \cn nv = \dfrac{yB(x^2)}{D(x^2)}, \\[10pt]
\dn nv = \dfrac{C(x^2)}{D(x^2)}, & \dn nv = \dfrac{zC(x^2)}{D(x^2)}.
\end{array}\]

The coefficients of $A$, $B$, $C$, $D$ still depend on $\omega$ or on $\varkappa^2$. The recurrence formulas that follow from the addition theorem for calculating
\NFolio{3}{195}$A, B, C, D$ in succession show how they depend on it. If we indicate the value of the multiplier $n$ to which these functions belong by a subscript, we first have
\Weq{e-3-57-10}{10}{A_1 = 1, \quad B_1 = 1, \quad C_1 = 1, \quad D_1 = 1,}
and then from the addition formulas [\Go{\Here-e-3-44-16}{\S~44, (16)}, with $u = v$]:
\Weq{e-3-57-11}{11}{\begin{aligned}
\sn 2v &= \dfrac{2\,\sn v\,\cn v\,\dn v}{1-\varkappa^2\,\sn^4 v}, \\
\cn 2v &= \dfrac{\cn^2 v - \sn^2 v\,\dn^2 v}{1-\varkappa^2\,\sn^4 v}, \\
\dn 2v &= \dfrac{\dn^2 v - \varkappa^2\,\sn^2 v\,\cn^2 v}{1-\varkappa^2\,\sn^4 v},
\end{aligned}}
\Weq{e-3-57-12}{12}{\Tight \begin{aligned}
A_2 &= 2, \\
B_2 &= 1 - 2x^2 + \varkappa^2x^4, \\
C_2 &= 1 - 2\varkappa^2x^2 + \varkappa^2x^4, \\
D_2 &= 1 - \varkappa^2x^4.
\end{aligned}}

If in \Go{\Here-e-3-57-11}{(11)} we replace $v$ by $nv$, we get:
\Weq{e-3-57-13}{13}{\begin{aligned}
A_{2n} &= 2A_nB_nC_nD_n, \\
B_{2n} &= B_n^2D_n^2 - x^2y^2z^2A_n^2C_n^2, & n \text{ even,} \\
&= y^2B_n^2D_n^2 - x^2z^2A_n^2C_n^2, & n \text{ odd,} \\
C_{2n} &= C_n^2D_n^2 - \varkappa^2x^2y^2z^2A_n^2B_n^2, & n \text{ even,} \\
&= z^2C_n^2D_n^2 - \varkappa^2x^2y^2A_n^2B_n^2, & n \text{ odd,} \\
D_{2n} &= D_n^4 - \varkappa^2x^4y^4z^4A_n^4, & n \text{ even,} \\
&= D_n^4 - \varkappa^2x^4A_n^4, & n \text{ odd};
\end{aligned}}
and if in the addition formulas of \Go{\Here-s-3-44}{\S~44} we put $u = nv$, $v = (n+1)v$, we get:
\Weq{e-3-57-14}{14}{\begin{aligned}
A_{2n+1} &= y^2z^2A_nD_nB_{n+1}C_{n+1} + A_{n+1}D_{n+1}C_nB_n, & n \text{ even,} \\
&= A_nD_nB_{n+1}C_{n+1} + y^2z^2A_{n+1}D_{n+1}C_nB_n, & n \text{ odd,} \\
B_{2n+1} &= B_nB_{n+1}D_nD_{n+1} - x^2z^2A_nA_{n+1}C_nC_{n+1}, \\
C_{2n+1} &= C_nC_{n+1}D_nD_{n+1} - \varkappa^2x^2y^2A_nA_{n+1}B_nB_{n+1}, \\
D_{2n+1} &= D_n^2D_{n+1}^2 - \varkappa^2x^4y^2z^2A_n^2A_{n+1}^2.
\end{aligned}}

From these formulas we conclude \emph{that the $A$, $B$, $C$, $D$ are integral rational functions of $\varkappa^2$, and that their numerical coefficients are rational integers.}

For by \Go{\Here-e-3-57-10}{(10)}, \Go{\Here-e-3-57-12}{(12)} this property holds for $n = 1, 2$, and therefore by \Go{\Here-e-3-57-13}{(13)}, \Go{\Here-e-3-57-14}{(14)} it holds in general.

\NFolio{3}{196}As for the degree in $\varkappa^2$, we can also conclude that the coefficients of $x^{2\nu}$ do not exceed degree $\nu$ in $\varkappa^2$. For if this rule holds for $n$ and $n+1$, it follows that it holds for $2n$ and $2n+1$, and it holds for $n=1$, $n=2$.

From the fundamental equations relating the three elliptic functions,
\[1 = \cn^2 v + \sn^2 v = \dn^2 v + \varkappa^2\,\sn^2v,
\Sic{3x560}\]
we get the further relations:
\Weq{}{15}{\begin{array}{l}
D^2 = B^2 + x^2y^2z^2A^2 = C^2 + \varkappa^2x^2y^2z^2A^2,\quad n\text{ even,}\\
D^2 = y^2B^2 + x^2A^2 = z^2C^2 + \varkappa^2x^2A^2,\quad n\text{ odd}.
\end{array}}
Using these and \Go{\Here-e-3-57-13}{(13)}\Sic{3x561}, we can express $B_{2n}$ and $C_{2n}$ in terms of $A_n$ and $D_n$ alone as follows:
\Weq{}{16}{\begin{array}{r@{\;}c@{\;}l@{\qquad}l}
B_{2n} &=& D_n^4 - 2x^2y^2z^2A_n^2D_n^2 + \varkappa^2x^4y^4z^4A_n^4 & \\
C_{2n} &=& D_n^4 - 2\varkappa^2x^2y^2z^2A_n^2D_n^2 + \varkappa^2x^4y^4z^4A_n^4 & \left.\right\}\ n\text{ even,}\\[2mm]
B_{2n} &=& D_n^4 - 2x^2A_n^2D_n^2 + \varkappa^2x^4A_n^4 & \\
C_{2n} &=& D_n^4 - 2\varkappa^2x^2A_n^2D_n^2 + \varkappa^2x^4A_n^4 & \left.\right\}\ n\text{ odd.}
\end{array}}

\WSec{3}{58}{Multiplication of the function $\wp(u)$.}{Multiplication of the function ℘(u).}
The theory of multiplication takes a very elegant form for the Weierstrass function $\wp(u)$ with its two periods $\omega_1, \omega_2$.

Consider the doubly periodic function
\Weq{e-3-58-1}{1}{\wp(nu) - \wp(u),}
where $n$ may be any positive integer. This function becomes infinite at $u=0$, in such a way that
\Weq{}{2}{\wp(nu) - \wp(u) + \frac{n^2-1}{n^2}\,\frac{1}{u^2}}
remains finite at $u=0$. But it also becomes infinite at all values $u^*$ of $u$ that satisfy the condition
\[n\,u^* \equiv 0 \pmod{\omega_1,\omega_2}\]
and are thus of the form
\Weq{e-3-58-3}{3}{u^* = \frac{\nu_1\omega_1 + \nu_2\omega_2}{n},}
where $\nu_1, \nu_2$ are arbitrary integers. We get all the incongruent values contained in \Go{\Here-e-3-58-3}{(3)} by letting $\nu_1$ and $\nu_2$ each run through a complete system of residues modulo $n$.

\NFolio{3}{197}Function \Go{\Here-e-3-58-1}{(1)} vanishes at all nonzero values $u^0$ of $u$ that satisfy the condition
\[\pm n\,u^0 \equiv u^0 \pmod{\omega_1,\omega_2},\]
hence at
\Weq{}{4}{u^0 = \frac{\nu_1\omega_1 + \nu_2\omega_2}{n\pm 1},}
if $\nu_1, \nu_2$ are again arbitrary integers. The zeros are of the first order, the poles of the second.

We therefore introduce a function $\psi_n(u)$, which we define as follows:
\Weq{e-3-58-5}{5}{\psi_n(u)^2 = n^2 \prod\limits^{\nu_1,\nu_2}\left[\wp(u) - \wp\left(\frac{\nu_1\omega_1+\nu_2\omega_2}{n}\right)\right],}
where $\nu_1, \nu_2$ each run through a complete system of residues modulo $n$, with only the pair of values $0,0$ excluded. We stipulate in addition that $\psi_1 = 1$.

If $n$ is odd, each linear factor occurs twice in the product \Go{\Here-e-3-58-5}{(5)}, since the two incongruent values
\[u = \pm\frac{\nu_1\omega_1 + \nu_2\omega_2}{n}\]
give the same value of $\wp(u)$. But if $n$ is even, all the linear factors in \Go{\Here-e-3-58-5}{(5)} again occur twice, except for the three
\[\wp(u) - \wp\left(\frac{\omega_1}{2}\right),\quad
\wp(u) - \wp\left(\frac{\omega_2}{2}\right),\quad
\wp(u) - \wp\left(\frac{\omega_1+\omega_2}{2}\right),\]
which occur only once. If we now observe that, by \Go{\Here-s-3-46}{\S~46},\Sic{3x562}
\[\wp'(u)^2 = 4\left[\wp(u)-\wp\left(\frac{\omega_1}{2}\right)\right]\left[\wp(u)-\wp\left(\frac{\omega_2}{2}\right)\right]\left[\wp(u)-\wp\left(\frac{\omega_1+\omega_2}{2}\right)\right],\]
we get the result
\Weq{e-3-58-6}{6}{\begin{array}{ll}
n\text{ odd:} & \psi_n = P_n,\\
n\text{ even:} & \psi_n = \wp'(u)\,P_n,
\end{array}}
where $P_n$ is an integral rational function of $\wp(u)$, of degree $\frac12(n^2-1)$ for odd $n$ and $\frac12(n^2-4)$ for even $n$, with highest term, in the two cases,
\[n\,\wp(u)^{\frac{n^2-1}{2}},\qquad -\frac{n}{2}\,\wp(u)^{\frac{n^2-4}{2}}.\]
\NFolio{3}{198}This also fixes the sign left undetermined by \Go{\Here-e-3-58-5}{(5)}. With the signs chosen in this way, the leading term in the expansion of $\psi_n(u)$ in ascending powers of $u$ is, in both cases (\Go{\Here-s-3-56}{\S~56}),
\Weq{e-3-58-7}{7}{\frac{n}{u^{n^2-1}}.}

Now the poles of function \Go{\Here-e-3-58-1}{(1)} coincide with the zeros of $\psi_n(u)$ and the zeros of \Go{\Here-e-3-58-1}{(1)} with the zeros of $\psi_{n\pm1}(u)$. Thus
\Weq{}{8}{\frac{\psi_n(u)^2\left[\wp(nu) - \wp(u)\right]}{\psi_{n+1}(u)\,\psi_{n-1}(u)}}
is a doubly periodic function finite everywhere and hence a constant, whose value at $u=0$ is found to be $-1$. It follows that
\Weq{e-3-58-9}{9}{\wp(nu) = \wp(u) - \frac{\psi_{n+1}(u)\,\psi_{n-1}(u)}{\psi_n(u)^2},}
from which we get the two formulas
\Weq{}{10}{\begin{array}{ll}
\wp(nu) = \wp(u) - \dfrac{P_{n+1}\,P_{n-1}}{\wp'(u)^2\,P_n^2}, & n\text{ even,}\\[3mm]
\phantom{\wp(nu)}{}= \wp(u) - \dfrac{\wp'(u)^2\,P_{n+1}\,P_{n-1}}{P_n^2}, & n\text{ odd}.
\end{array}}

We first determine the function $P_n$ in the first few cases $n=1, 2, 3, 4$. To do this, we use the addition theorem for the $\wp$-function [\Go{\Here-e-3-49-11}{\S~49, (11)}]:
\[4\big[\wp(u) + \wp(v) + \wp(u+v)\big] = \left(\frac{\wp'(u)-\wp'(v)}{\wp(u)-\wp(v)}\right)^2.\]
Setting $u=v$ and finding the limit on the right by differentiation, we get
\[\wp(2u) + 2\wp(u) = \frac14\left(\frac{\wp''(u)}{\wp'(u)}\right)^2
= \frac{\frac14\left(6\wp(u)^2 - \frac12 g_2\right)^2}{4\wp(u)^3 - g_2\wp(u) - g_3}\]
or
\Weq{e-3-58-11}{11}{\wp(2u) = \wp(u) - \frac{3\wp(u)^4 - \frac32 g_2\wp(u)^2 - 3g_3\wp(u) - \frac{g_2^2}{16}}{\wp'(u)^2},}
so that
\[\psi_1 = 1,\quad \psi_2 = -\wp'(u),\quad \psi_3 = P_3,\]
\Weq{}{12}{\Folio{3}{199}P_1 = 1,\quad P_2 = -1,\quad P_3 = 3\wp(u)^4 - \frac32 g_2\wp(u)^2 - 3g_3\wp(u) - \frac{g_2^2}{16}.}
We also get from the addition formula (\Go{\Here-s-3-49}{\S~49})
\[\wp(v+u) - \wp(v-u) = -\frac{\wp'(u)\,\wp'(v)}{\left[\wp(v)-\wp(u)\right]^2}\]
and, on setting $v=2u$, by \Go{\Here-e-3-58-9}{(9)},
\[\wp(3u) - \wp(u) = -\frac{\wp'(u)\,\wp'(2u)}{\left[\wp(2u)-\wp(u)\right]^2}
= -\frac{\wp'(u)^5\,\wp'(2u)}{\psi_3(u)^2} = -\frac{\psi_2(u)\,\psi_4(u)}{\psi_3(u)^2}\]
hence
\[\psi_4(u) = \wp'(u)\,P_4 = -\wp'(u)^4\,\wp'(2u)\]
and, if we use \Go{\Here-e-3-58-11}{(11)} to find $\wp'(2u)$,
\Weq{}{13}{P_4 = -2\wp(u)^6 + \frac52 g_2\wp(u)^4 + 10g_3\,\wp(u)^3
+ \frac58 g_2^2\wp(u)^2 + \frac12 g_2g_3\wp(u) + g_3^2 - \frac{g_2^3}{32}.\Sic{3x563}}

For larger values of $n$ we derive recurrence formulas. To this end we apply formula \Go{\Here-e-3-58-9}{(9)} to two different numbers $m, n$ and get
\[\wp(u) - \wp(mu) = \frac{\psi_{m+1}(u)\,\psi_{m-1}(u)}{\psi_m(u)^2},\]
\[\Tight \wp(u) - \wp(nu) = \frac{\psi_{n+1}(u)\,\psi_{n-1}(u)}{\psi_n(u)^2}.\]
We see from this that the right-hand sides become equal at those values $u^0$ of $u$ that are nonzero and satisfy the condition
\[m\,u^0 \equiv \pm n\,u^0 \pmod{\omega_1,\omega_2}\]
or
\[(m\pm n)\,u^0 \equiv 0 \pmod{\omega_1,\omega_2}.\]
But at the same values $u^0$ the functions
\[\psi_{m\pm n}(u)\]
also vanish, so that the two functions
\[\psi_{m+1}(u)\,\psi_{m-1}(u)\,\psi_n(u)^2 - \psi_{n+1}(u)\,\psi_{n-1}(u)\,\psi_m(u)^2,\]
\[\Tight \psi_{m+n}(u)\,\psi_{m-n}(u),\]
which by \Go{\Here-e-3-58-6}{(6)} are integral rational functions of $\wp(u)$, vanish at the same finite values of $\wp(u)$. They therefore differ
\NFolio{3}{200}only by a constant factor, which by \Go{\Here-e-3-58-7}{(7)} is found to be 1. Hence we have
\Weq{}{14}{\begin{aligned}
&\psi_{m+n}(u)\,\psi_{m-n}(u)\\
={}&\psi_{m+1}(u)\,\psi_{m-1}(u)\,\psi_n(u)^2 - \psi_{n+1}(u)\,\psi_{n-1}(u)\,\psi_m(u)^2.
\end{aligned}\Sic{3x564}}

We apply this formula in two special cases, substituting $n+1$, $n$ or $n+1$, $n-1$ for $m$, $n$, and so find
\[\begin{aligned}
\psi_{2n+1}(u) &= \psi_{n+2}(u)\,\psi_n(u)^3 - \psi_{n+1}(u)^3\,\psi_{n-1}(u)\\
\wp'(u)\,\psi_{2n}(u) &= -\,\psi_n(u)\,[\psi_{n+2}(u)\,\psi_{n-1}(u)^2 - \psi_{n+1}(u)^2\,\psi_{n-2}(u)].
\end{aligned}\]
From this, using \Go{\Here-e-3-58-6}{(6)}, we get the recurrence formulas for $P_n$:
\Weq{}{15}{\begin{aligned}
P_{2n+1} &= \wp'(u)^4\,P_{n+2}\,P_n^3 - P_{n+1}^3\,P_{n-1}, &&\text{$n$ even,}\\
&= P_{n+2}\,P_n^3 - \wp'(u)^4\,P_{n+1}^3\,P_{n-1}, &&\text{$n$ odd.}
\end{aligned}}
\Weq{}{16}{\Tight P_{2n} = -\,P_n\,(P_{n+2}\,P_{n-1}^2 - P_{n+1}^2\,P_{n-2}).}

Since the functions $P_n$ can all be computed in this way from $P_1$, $P_2$, $P_3$, $P_4$, it follows \emph{that the coefficients of} $P_n$ \emph{are formed rationally from} $g_2$, $g_3$ \emph{and rational numbers}.

We base our further study of division, however, on the multiplication formulas for the functions $\sn u$, $\cn u$, $\dn u$, whose advantages will not come fully into their own until the fourth part.

\WSec{3}{59}{Division by 2.}{Division by 2.}
Turning first to the simplest case, we put $v$ in place of $2v$ in equations (11)\Sic{3x565} of \Go{\Here-s-3-57}{\S~57}. Then, if we set
\Weq{}{1}{x = \sn\frac{v}{2}, \qquad y = \cn\frac{v}{2}, \qquad z = \dn\frac{v}{2},}
we have
\Weq{e-3-59-2}{2}{\begin{aligned}
\sn v &= \frac{2\,x\,y\,z}{1 - \varkappa^2\,x^4},\\
\cn v &= \frac{y^2 - x^2\,z^2}{1 - \varkappa^2\,x^4},\\
\dn v &= \frac{z^2 - \varkappa^2\,x^2\,y^2}{1 - \varkappa^2\,x^4}.
\end{aligned}}

The last two of these equations are quadratic in $x^2$, but they have only \emph{one common} root, for the roots of the second of equations \Go{\Here-e-3-59-2}{(2)} are
\[\Folio{3}{201}\sn^2\frac{v}{2}, \quad \sn^2\left(\frac{v}{2}+K+iK'\right)\]
and those of the third are
\[\sn^2\frac{v}{2}, \quad \sn^2\left(\frac{v}{2}+K\right).\]

From \Go{\Here-e-3-59-2}{(2)} we easily find
\[1+\cn v = \frac{2y^2}{1-\varkappa^2x^4}, \qquad 1+\dn v = \frac{2z^2}{1-\varkappa^2x^4},\]
\[\Tight 1-\cn v = \frac{2x^2z^2}{1-\varkappa^2x^4}, \qquad 1-\dn v = \frac{2\varkappa^2x^2y^2}{1-\varkappa^2x^4},\]
\[\Tight \dn v+\cn v = \frac{2y^2z^2}{1-\varkappa^2x^4}\]
and hence
\Weq{e-3-59-3}{3}{\begin{aligned}
x &= \sqrt{\frac{1-\cn v}{1+\dn v}} = \frac{1}{\varkappa}\sqrt{\frac{1-\dn v}{1+\cn v}},\\[4pt]
y &= \sqrt{\frac{\dn v+\cn v}{1+\dn v}}, \qquad z = \sqrt{\frac{\dn v+\cn v}{1+\cn v}};
\end{aligned}}
the first equation in \Go{\Here-e-3-59-2}{(2)} gives one more relation among the signs of these three quantities, so that we get only four different sets of values, which have the following meaning:
\[\begin{array}{ccc}
\sn\left(\frac{v}{2}\right), & \cn\left(\frac{v}{2}\right), & \dn\left(\frac{v}{2}\right),\\
\sn\left(\frac{v}{2}+2K\right), & \cn\left(\frac{v}{2}+2K\right), & \dn\left(\frac{v}{2}+2K\right),\\
\sn\left(\frac{v}{2}+2iK'\right), & \cn\left(\frac{v}{2}+2iK'\right), & \dn\left(\frac{v}{2}+2iK'\right),\\
\sn\left(\frac{v}{2}+2K+2iK'\right), & \cn\left(\frac{v}{2}+2K+2iK'\right), & \dn\left(\frac{v}{2}+2K+2iK'\right).
\end{array}\]

We also give the following special cases that follow from \Go{\Here-e-3-59-3}{(3)}:
\[\sn \frac{K}{2} = \frac{1}{\sqrt{1+\varkappa'}}, \qquad
\sn \frac{iK'}{2} = \frac{i}{\sqrt{\varkappa}}, \qquad
\sn \frac{K+iK'}{2} = \sqrt{\frac{\varkappa+i\varkappa'}{\varkappa}},\]
\[\Tight \cn \frac{K}{2} = \sqrt{\frac{\varkappa'}{1+\varkappa'}}, \qquad
\cn \frac{iK'}{2} = \sqrt{\frac{1+\varkappa}{\varkappa}}, \qquad
\cn \frac{K+iK'}{2} = \sqrt{\frac{-i\varkappa'}{\varkappa}},\]
\[\Tight \dn \frac{K}{2} = \sqrt{\varkappa'}, \qquad
\dn \frac{iK'}{2} = \sqrt{1+\varkappa}, \qquad
\dn \frac{K+iK'}{2} = \sqrt{\frac{\varkappa'}{\varkappa'+i\varkappa}}.
\Sic{3x566}\]

\NFolio{3}{202}It follows that division by 2, and hence by any power of 2, can be carried out by a chain of square roots. If, then, we take the problem of division by an odd number as solved, division by an even number is reduced to square roots. In what follows we deal exclusively with division by \emph{odd numbers}.

\WSec{3}{60}{Division by an odd number.}{Division by an odd number.}
If $n$ is odd and we put
\Weq{}{1}{x = \sn \frac{v}{n}, \qquad y = \cn \frac{v}{n}, \qquad z = \dn \frac{v}{n},}
equations II of \Go{\Here-s-3-57}{\S~57}\Sic{3x567} give
\Weq{e-3-60-2}{2}{\begin{aligned}
D(x^2)\,\sn v - x\,A(x^2) &= 0,\\
D(x^2)\,\cn v - y\,B(x^2) &= 0,\\
D(x^2)\,\dn v - z\,C(x^2) &= 0.
\end{aligned}}

The first of these equations is of degree $n^2$ in the unknown $x$; the second and third express $y$ and $z$ \emph{rationally} in terms of $x$ (and of $\cn v$, $\dn v$). Thus we get $n^2$ sets of values for the three unknowns $x, y, z$, whose meaning is as follows:
\Weq{}{3}{\begin{aligned}
x_{\mu,\mu'} &= \sn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),\\
y_{\mu,\mu'} &= \cn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),\\
z_{\mu,\mu'} &= \dn\left(\frac{v}{n} + \frac{4\mu K+4\mu' iK'}{n}\right),
\end{aligned}}
where $\mu, \mu'$ each run through a complete system of residues $ \pmod{n}$.

The first equation in \Go{\Here-e-3-60-2}{(2)},
\Weq{e-3-60-4}{4}{D(x^2)\,\sn v - x\,A(x^2) = 0,}
of degree $n^2$, is called the \Example{154}\emph{general division equation}. It is irreducible in the sense that it cannot be decomposed into factors that are rational in $\sn v$, $\cn v$, $\dn v$ and have arbitrary coefficients independent of $v$.

For, first of all, the $n^2$ values $x_{\mu,\mu'}$ are all distinct, and if any rational equation
\[F\left(\sn \frac{v}{n},\ \sn v,\ \cn v,\ \dn v\right) = 0\]
\NFolio{3}{203}holds, we can replace the variable $v$ in it by $v + 4\mu K + 4\mu' iK'$. But because $\sn v$, $\cn v$, $\dn v$ are periodic, it follows that the equation
\[F(x,\ \sn v,\ \cn v,\ \dn v) = 0\]
is satisfied by \emph{all} roots of equation \Go{\Here-e-3-60-4}{(4)}. To determine its Galois group, we first fix the \emph{domain of rationality}. It is to include the following quantities:

1. rational numbers,

2. rational functions of $\varkappa^2$,

3. the three functions $\sn v$, $\cn v$, $\dn v$,

4. the quantities $\sn\left(\dfrac{4\mu K + 4\mu' iK'}{n}\right)$\Sic{3x568}.

It then follows from \Go{\Here-e-3-60-2}{(2)} that
\[\cn\left(\frac{4\mu K + 4\mu' iK'}{n}\right), \qquad \dn\left(\frac{4\mu K + 4\mu' iK'}{n}\right)\]
also belong to the domain of rationality.

We now observe that, by the addition theorem, each of the quantities $x_{\mu,\mu'}$ can be expressed rationally in terms of any other. In particular, if
\Weq{e-3-60-5}{5}{x_{\mu,\mu'} = F_{\mu,\mu'}(x_{0,0})}
then
\Weq{e-3-60-6}{6}{x_{\mu+\nu,\mu'+\nu'} = F_{\mu,\mu'}(x_{\nu,\nu'}) = F_{\mu+\nu,\mu'+\nu'}(x_{0,0}).}

It follows that the Galois group of our equation consists of the $n^2$ permutations $S_{\nu,\nu'}$ that we get by increasing the indices $\mu, \mu'$ in all the roots $x_{\mu,\mu'}$ by the same pair of numbers $\nu, \nu'$ (each index being taken modulo $n$).

For by \Go{\Here-e-3-60-5}{(5)} every rational function of the roots $x_{\mu,\mu'}$ can be expressed rationally in terms of $x_{0,0}$ in the form
\[\Phi(x_{0,0})\]
and so by \Go{\Here-e-3-60-6}{(6)} the substitution $S_{\nu,\nu'}$ takes it into $\Phi(x_{\nu,\nu'})$; if, then, it remains unchanged under this substitution, \emph{it is rational}. Conversely, by irreducibility, every rational equation among the roots, since it can be put in the form
\[\psi(x_{0,0}) = 0\]
and thus implies
\[\psi(x_{\nu,\nu'}) = 0,\]
\NFolio{3}{204}\emph{admits the substitution $S_{\nu,\nu'}$.} Now by
\[S_{\nu,\nu'} S_{\mu,\mu'} = S_{\nu+\mu,\nu'+\mu'}\]
the group of the $S_{\nu,\nu'}$ is Abelian and, by the formula
\[S_{\nu,\nu'} = S_{1,0}^{\nu} S_{0,1}^{\nu'},\]
can be represented by the basis $S_{1,0}$, $S_{0,1}$; thus \emph{the general division equation is an Abelian equation and hence is algebraically solvable} (Vol. I, \Go{\Here-s-1-162}{\S~169} and the following section).

\WSec{3}{61}{The division of the periods.}{The division of the periods.}
The task still left is to determine by algebraic means the quantities
\Weq{e-3-61-1}{1}{x_{\mu,\mu'} = \sn\left(\frac{4\mu K + 4\mu' iK'}{n}\right).}
We get all values of this quantity by letting $\mu$, $\mu'$ each run independently through a complete system of residues modulo $n$. But these values are also all \emph{distinct}, for $\sn v$ can be $= \sn v'$ only if $v'$ is congruent to $v$ or to $2K - v$ modulo $4K$, $2iK'$, and neither can happen for two distinct arguments in \Go{\Here-e-3-61-1}{(1)}.

The $n^2$ quantities \Go{\Here-e-3-61-1}{(1)} are the roots of the equation
\Weq{}{2}{xA(x^2) = 0,}
and by the formulas
\Weq{}{3}{y = \frac{D(x^2)}{B(x^2)}, \qquad z = \frac{D(x^2)}{C(x^2)}}
the quantities
\[\begin{aligned}
y_{\mu,\mu'} &= \cn\left(\frac{4\mu K + 4\mu' iK'}{n}\right),\\
z_{\mu,\mu'} &= \dn\left(\frac{4\mu K + 4\mu' iK'}{n}\right)
\end{aligned}\]
can also be expressed rationally in terms of $x_{\mu,\mu'}$ if \emph{the domain of rationality consists of rational numbers and rational functions of $\varkappa^2$}.

By \Go{\Here-e-3-60-2}{\S~60, (2)}, and \Go{\Here-e-3-44-18}{\S~44, (18)}, \Go{\Here-e-3-44-19}{(19)}, \Go{\Here-e-3-44-20}{(20)}, the roots of $B = 0$, $C = 0$, $D = 0$ can be derived rationally from the roots $x^2$ of the equation $A = 0$; for if $x^2$ is a root of $A = 0$, then
\[\Folio{3}{205}\frac{1-x^2}{1-\varkappa^2 x^2}, \qquad \frac{1-\varkappa^2 x^2}{\varkappa^2(1-x^2)}, \qquad \frac{1}{\varkappa^2 x^2}\]
are the roots of $B = 0$, $C = 0$, $D = 0$. These latter roots, in turn, have the following meaning:
\[\sn\left(\frac{(4\mu+1)K + 4\mu' iK'}{n}\right)^2,\]
\[\Tight \sn\left(\frac{(4\mu+1)K + (4\mu'+1)iK'}{n}\right)^2,\]
\[\Tight \sn\left(\frac{4\mu K + (4\mu'+1)iK'}{n}\right)^2.\]
Hence, by solving the equation $A = 0$, all quantities of the form
\[\sn\left(\frac{\mu K + \mu' iK'}{n}\right)^2,\]
where $\mu$, $\mu'$ are arbitrary integers, \emph{are determined rationally}.

\WSec{3}{62}{The Abelian relations.}{The Abelian relations.}
For a closer study of the algebraic nature of the division equation for the periods, a system of relations among its roots is of great importance, and we now turn to deriving these relations\footnote{These relations are due to Abel (Oeuvres complètes, vol. I, p. 523; vol. II, p. 251 of the new edition). The proof of these relations given above follows Hermite (Crelle's journal, vol. 32, p. 283). We should also mention Sylow, Christiania Videnskabsselskabs Forhandlinger 1864 and 1871; Kronecker, Berichte der Berliner Akademie, July 19, 1875; Engel, Berichte der Sächsischen Gesellschaft der Wissenschaften, July 31, 1884.}.

We consider the sum
\Weq{e-3-62-1}{1}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(u + \frac{2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right)},}
taken over $\nu$ in a complete system of residues for the (odd) modulus $n$. $\nu'$ is an arbitrary integer, and the pair $g_1$, $g_2$ is one of the three even characteristics $(0,0)$, $(0,1)$, $(1,0)$. The sum is independent of the particular system of residues chosen for $\nu$.

\NFolio{3}{206}The common denominator of the fractions in \Go{\Here-e-3-62-1}{(1)},
\[\prod\limits^{\nu} \vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right) = \pm \prod\limits^{\nu} \vartheta_{g_1,g_2}\left(u + \frac{\nu}{n}\right),\]
is, by the last formulas of \Go{\Here-s-3-33}{\S~33}, equal apart from a constant factor to
\[\vartheta_{g_1,g_2}(nu, n\omega).\]
Hence if we put the sum \Go{\Here-e-3-62-1}{(1)} equal to
\Weq{e-3-62-2}{2}{\frac{\Phi(u)}{\vartheta_{g_1,g_2}(nu, n\omega)},}
then $\Phi(u)$ is an \emph{integral} transcendental function of $u$. Now
\[\frac{\vartheta_{11}\left(u + \frac{2\nu+1}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu+1}{n}\right)} = (-1)^{g_1+1} \frac{\vartheta_{11}\left(u + \frac{2\nu+n+1}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu+n+1}{n}\right)}
\Sic{3x570}\]
and $\nu$ and $\nu + \frac{1}{2}(n+1)$ at the same time each run through a complete system of residues modulo $n$. It follows from \Go{\Here-e-3-62-1}{(1)} and \Go{\Here-e-3-62-2}{(2)} that
\Weq{e-3-62-3}{3}{\Phi\left(u + \frac{1}{n}\right) = -e^{-\frac{4\nu'\pi i}{n}} \Phi(u)}
and similarly
\Weq{e-3-62-4}{4}{\Phi(u + \omega) = -e^{-n\pi i(2u+\omega)} \Phi(u).}

It follows that $\Phi(u)$ is a $t$-function with periods $1/n$, $\omega$, which is determined by conditions \Go{\Here-e-3-62-3}{(3)}, \Go{\Here-e-3-62-4}{(4)} up to a factor independent of $u$ and can be expressed by a $\vartheta$-function (\Go{\Here-s-3-19}{\S~19}). It is easy to see that conditions \Go{\Here-e-3-62-3}{(3)}, \Go{\Here-e-3-62-4}{(4)} are satisfied by the function
\[e^{-4\pi i\nu' u} \vartheta_{11}(nu - 2\nu'\omega, n\omega),
\Sic{3x571}\]
so that
\Weq{e-3-62-5}{5}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(u + \frac{2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(u + \frac{2\nu}{n}\right)} = Ce^{-4\pi i\nu' u} \frac{\vartheta_{11}(nu - 2\nu'\omega, n\omega)}{\vartheta_{g_1,g_2}(nu, n\omega)}.}

We can easily determine the constant $C$ by multiplying both sides by
\[\vartheta_{g_1,g_2}(u)\]
and then setting
\[u = \frac{(1-g_2) + (1-g_1)\omega}{2}.\]
\NFolio{3}{207}Formula \Go{\Here-e-3-21-2}{(2) of \S~21} then gives
\Weq{e-3-62-6}{6}{C = (-1)^{(g_1+1)(g_2+1)\frac{n-1}{2}} n \frac{\vartheta_{g_1,g_2}(0,\omega)}{\vartheta_{g_1,g_2}(2\nu'\omega, n\omega)} \frac{\vartheta_{11}'(0, n\omega)}{\vartheta_{11}'(0, \omega)}.}

We get the Abelian relations simply by setting $nu = 2\nu'\omega$ in \Go{\Here-e-3-62-5}{(5)}, which makes the right-hand side vanish:
\Weq{}{7}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(\frac{2\nu'\omega + 2\nu}{n}\right)}{\vartheta_{g_1,g_2}\left(\frac{2\nu'\omega + 2\nu}{n}\right)} = 0.\Sic{3x572}}

If we apply a linear transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \alpha\delta - \beta\gamma = 1\]
to the $\vartheta$-functions that occur here, then by \Go{\Here-s-3-39}{\S~39} we get the general formula
\Weq{}{8}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} \frac{\vartheta_{11}\left(\frac{2(\nu\alpha+\nu'\gamma) + 2(\nu\beta+\nu'\delta)\omega}{n}\right)}{\vartheta_{g_1,g_2}\left(\frac{2(\nu\alpha+\nu'\gamma) + 2(\nu\beta+\nu'\delta)\omega}{n}\right)} = 0.}

If we set $g_1, g_2 = 0, 1$ in these equations and introduce the notation of \Go{\Here-s-3-42}{\S~42}, they pass directly into relations among the roots $x_{\nu,\nu'}$ (\Go{\Here-s-3-61}{\S~61}):
\Weq{}{9}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu\alpha+\nu'\gamma,\ \nu\beta+\nu'\delta} = 0.}
To the two special cases
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \qquad \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\]
correspond
\Weq{}{10}{\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0,}
\Weq{}{11}{\Tight \sum\limits^{\nu'} e^{-\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0.}

By \Go{\Here-e-3-62-5}{(5)}, \Go{\Here-e-3-62-6}{(6)}, we can also determine the value of these sums when the $n^{\text{th}}$ root of unity
\[e^{\frac{8\pi i}{n}}\]
\NFolio{3}{208}is replaced by another: we replace $\nu'$ in \Go{\Here-e-3-62-5}{(5)} by a different symbol, $m$, and then set $nu = 2\nu'\omega$. If we restrict ourselves to the case $(g_1, g_2) = (0, 1)$ and also multiply \Go{\Here-e-3-62-5}{(5)} by $\vartheta_{00} : \vartheta_{10}$, it follows that
\Weq{e-3-62-12}{12}{\begin{gathered}
\sum\limits^{\nu} e^{\frac{8m\nu\pi i}{n}} x_{\nu,\nu'} = \\
n\, e^{\frac{-8\pi i m\nu'\omega}{n}} \frac{\vartheta_{00}\,\vartheta_{01}\,\vartheta'_{11}(0, n\omega)\,\vartheta_{11}[2(\nu'-m)\omega, n\omega]}{\vartheta_{10}\,\vartheta'_{11}\,\vartheta_{01}(2m\omega, n\omega)\,\vartheta_{01}(2\nu'\omega, n\omega)},
\end{gathered}\Sic{3x574}}
where the left-hand side vanishes \emph{when}, but also \emph{only when}, $m \equiv \nu' \pmod{n}$.

\WSec{3}{63}{The Galois group of the division equation.}{The Galois group of the division equation.}
In the thirteenth chapter of Vol. I it was shown how the algebraic nature of an equation finds its simplest expression in the \emph{Galois group} of the equation.

Let us briefly recall the definition of the Galois group.

Once the domain of rationality $\Omega$ has been fixed, the Galois group of an equation $F(x) = 0$, assumed only to have no repeated roots, is defined as the group $G$ of permutations of the roots of this equation with the following two properties:

a) Every rational equation over $\Omega$ that holds among the roots of $F(x)$ remains true when the roots are subjected to any permutation of this group.

b) Every rational function over $\Omega$ of the roots of $F(x)$ that admits all the permutations of the group belongs to $\Omega$.

In seeking to determine the group $G$ of the division equation, we first take as our domain of rationality the \emph{collection of all rational numbers and rational functions of} $\varkappa^2$.

By the addition and multiplication theorems (cf. \Go{\Here-s-3-57}{\S~57}, 61), if $f$ and $\varphi_m$ denote rational functions independent of $\mu, \mu', \nu, \nu'$, then
\Weq{e-3-63-1}{1}{x_{\mu+\nu,\,\mu'+\nu'} = f(x_{\mu,\mu'}, x_{\nu,\nu'}),}
\Weq{e-3-63-2}{2}{\Tight x_{m\mu,\,m\mu'} = \varphi_m(x_{\mu,\mu'}).}

\NFolio{3}{209}Now let $S$ be any substitution of the group $\mathfrak{G}$ that takes, for integers $a, b, c, \partial$ taken modulo $n$,
\[x_{1,0}, x_{0,1} \quad \text{into} \quad x_{\partial,-c}, x_{-b,a}.\]
We can apply $S$ to each of formulas \Go{\Here-e-3-63-1}{(1)}, \Go{\Here-e-3-63-2}{(2)}. Now by \Go{\Here-e-3-63-2}{(2)} we have
\[x_{\mu,0} = \varphi_\mu(x_{1,0})\]
from which we conclude that the substitution $S$ takes
\[x_{\mu,0} \quad \text{into} \quad \varphi_\mu(x_{\partial,-c}) = x_{\partial\mu,\,-c\mu}.\]
We likewise find that $S$ takes
\[x_{0,\mu'} \quad \text{into} \quad \varphi_{\mu'}(x_{-b,a}) = x_{-b\mu',\,a\mu'}.\]

Applying this to the equation that follows from \Go{\Here-e-3-63-1}{(1)},
\[x_{\mu,\mu'} = f(x_{\mu,0}, x_{0,\mu'}),\]
we find that $S$ takes
\Weq{e-3-63-3}{3}{x_{\mu,\mu'} \quad \text{into} \quad x_{\partial\mu - b\mu',\,-c\mu + a\mu'}.}

We conclude first that the numbers $a, b, c, \partial$ must be such that their determinant
\Weq{}{4}{m = a\partial - bc}
has no common divisor with $n$. For if there were such a divisor, we could choose $\mu, \mu'$ so that they are not both divisible by $n$ and yet
\[\partial\mu - b\mu' \equiv 0, \quad -c\mu + a\mu' \equiv 0 \pmod{n},\]
and $S$ would take several distinct roots $x_{\mu,\mu'}$ into one and the same root, which is impossible. For, to begin with, neither $a$ and $b$ nor $c$ and $\partial$ can have a common divisor with $n$, since otherwise, if we take $a\mu'$, $b\mu'$ or $c\mu$, $\partial\mu$ to be divisible by $n$, all the $x_{0,\mu'}$ or all the $x_{\mu,0}$\Sic{3x575} would go into $x_{0,0}$. If we then put $m\mu = n(ha + h'b)$, $m\mu' = n(hc + h'\partial)$, and choose $h$ and $h'$ so that $ha + h'b$ has no divisor in common with $n$, then, if $n$ and $m$ have a common divisor, $\mu, \mu'$ need not both be divisible by $n$, and not only $x_{0,0}$ but also $x_{\mu,\mu'}$ goes into $x_{0,0}$ by \Go{\Here-e-3-63-3}{(3)}.

If we denote the permutation \Go{\Here-e-3-63-3}{(3)} briefly by
\[(x_{\mu,\mu'}, x_{\nu,\nu'}),\]
then
\[\begin{aligned}
\nu &\equiv \partial\mu - b\mu' \\
\nu' &\equiv -c\mu + a\mu'
\end{aligned}
\pmod{n}.\]
\NFolio{3}{210}Solving these congruences and using the notation of \Go{\Here-e-3-28-4}{\S~28, (4)}, we get
\Weq{e-3-63-5}{5}{m(\mu, \mu') \equiv \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix} (\nu, \nu').}
Hence
\Weq{e-3-63-6}{6}{\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}}
is a convenient symbol for the permutation $S$, and \Go{\Here-e-3-63-5}{(5)} shows that two such permutations,
\[S = \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}, \qquad S' = \begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix},\]
compose exactly according to the rule given in \Go{\Here-s-3-28}{\S~28}:
\Weq{}{7}{S S' = S'' = \begin{pmatrix} a a' + b c', & a b' + b \partial' \\ c a' + \partial c', & c b' + \partial \partial' \end{pmatrix}}
so that the permutation $S''$ of the roots is what we get when we perform \emph{first} the permutation $S$ and \emph{then} the permutation $S'$ on the roots of the division equation. But we must always bear in mind that only the residues modulo $n$ of the numbers $a, b, c, \partial$ enter here, so that the number of permutations $S$ is always finite\footnote{If we chose the notation $S = \begin{pmatrix} \partial, & -b \\ -c, & a \end{pmatrix}$, as might seem more natural at first sight, we would have to write the composition as $S'S = S''$, that is, in the reverse of the usual order for composing permutations.}.

1. {\itshape The collection of all substitutions $\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}$ forms a group, which we denote by $\mathfrak{A}$, and, as we have proved, the group $\mathfrak{G}$ of the division equation is contained in it.}

The group $\mathfrak{A}$ contains as a divisor a group $\mathfrak{B}$ consisting of all the substitutions \Go{\Here-e-3-63-5}{(5)}
\Weq{}{8}{T = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}}
that satisfy the condition
\Weq{}{9}{\alpha\delta - \beta\gamma \equiv 1 \pmod{n}.}

\NFolio{3}{211}Every substitution $S$ can be obtained by composing
\[\begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix}\]
with a substitution $T$. To have
\[S = \begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix} T,\]
we need only determine $\alpha, \beta, \gamma, \delta$ from the congruences
\[a \equiv \alpha m, \quad b \equiv \beta m, \quad c \equiv \gamma, \quad \partial\equiv\delta \pmod{n}.
\Sic{3x577}\]

We now regard
\Weq{e-3-63-10}{10}{x_{\mu,\mu'} = \sn\left(\frac{4\mu K + 4\mu' i K'}{n}\right) = \frac{\vartheta_{00}\,\vartheta_{11}\left(\dfrac{2\mu + 2\mu'\omega}{n}\right)}{\vartheta_{10}\,\vartheta_{01}\left(\dfrac{2\mu + 2\mu'\omega}{n}\right)},}
\[\Tight \varkappa^2 = \frac{\vartheta_{10}^4}{\vartheta_{00}^4}\]
as functions of $\omega$ and apply to them a linear transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{8}\]
by replacing $\omega$ with
\Weq{}{11}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}.}
Formulas \Go{\Here-e-3-39-3}{(3)}, \Go{\Here-e-3-39-5}{(5)}, and \Go{\Here-e-3-39-6}{(6) of \S~39} then show that the transformation takes
\[x_{\mu,\mu'} \quad \text{into} \quad x_{\alpha\mu + \gamma\mu',\,\beta\mu + \delta\mu'},\]
that is, the $x_{\mu,\mu'}$ undergo a substitution that by \Go{\Here-e-3-63-3}{(3)}, \Go{\Here-e-3-63-6}{(6)} is to be denoted by
\[T = \begin{pmatrix} \delta, & -\gamma \\ -\beta, & \alpha \end{pmatrix},\]
while $\varkappa^2$ remains unchanged.

Conversely, every substitution $T$ can arise in this way; for given any substitution $T$, we can always satisfy the conditions
\[\alpha \equiv 1, \quad \delta \equiv 1, \quad \beta \equiv 0, \quad \gamma \equiv 0 \pmod{8}\]
by adding suitable multiples of the (odd) number $n$ to the numbers $\alpha, \beta, \gamma, \delta$.

\NFolio{3}{212}Any rational equation between the roots $x_{\mu,\mu'}$ and $\varkappa^2$, even if it contains arbitrary constant numerical coefficients, that is, coefficients independent of $\omega$, becomes an identity by \Go{\Here-e-3-63-10}{(10)}. We can therefore substitute
\[\frac{\gamma + \delta\omega}{\alpha + \beta\omega}\]
for $\omega$, that is, we can apply any substitution $T$ to the rational equation among the $x_{\mu,\mu'}$. It follows \emph{that the whole group $\mathfrak{B}$ is contained in $\mathfrak{G}$} (Vol. I, \S~156) \emph{and even in the group $\mathfrak{G}'$ that arises from the group $\mathfrak{G}$ of the division equation by adjunction of arbitrary numbers}.

If we extend the domain of rationality of the rational numbers by adjunction of $n$th roots of unity, the Abelian relations of the preceding section are among the rational equations. But to these relations, for example to
\[\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} = 0,\]
\emph{none} of the substitutions
\[M = \begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix}\]
with $m$ different from 1 can be applied; for if $mm' \equiv 1 \pmod{n}$, this substitution takes
\[\sum\limits^{\nu} e^{\frac{8\nu\nu'\pi i}{n}} x_{\nu,\nu'} \ \text{into} \ \sum\limits^{\nu} e^{\frac{8\nu m'\nu'\pi i}{n}} x_{\nu,\nu'},\]
and the resulting sum is nonzero by \Go{\Here-e-3-62-12}{(12) of \S~62} unless $m'$ is congruent to 1, in which case we also have $m \equiv 1 \pmod{n}$. We thus have the theorem:

2. \emph{After adjunction of the $n$th roots of unity} (and any other constants) \emph{the Galois group of the division equation is $\mathfrak{B}$. The group $\mathfrak{B}$ is also called the monodromy group of the division equation}.

3. We now prove further that, in the original domain of rationality, that is, without adjunction of the $n$th roots of unity or other irrational numbers, \emph{the group of the division equation is identical with the group $\mathfrak{A}$.}

In Vol. I, \Go{\Here-s-1-134}{\S~174}, it was shown that the primitive $n$th roots of unity $\varrho$ are roots of an irreducible equation
\Weq{e-3-63-12}{12}{\Phi(\varrho) = 0}
\NFolio{3}{213}and this equation cannot factor even if the domain of rationality of the rational numbers is extended by adjunction of the independent variable $\varkappa^2$.

The degree of this equation is $\varphi(n)$, that is, the number of mutually incongruent numbers $m$ modulo $n$ that are relatively prime to $n$.

Now let
\Weq{e-3-63-13}{13}{F(r) = 0}
be a Galois resolvent of degree $\mu$ for the division equation in the original domain of rationality (so that all roots $x_{\nu,\nu'}$ can be expressed rationally in terms of $r$, Vol. I, \Go{\Here-s-1-145}{\S~152}). This equation must \emph{factor} after adjunction of a root of \Go{\Here-e-3-63-12}{(12)}; for if it did not, every rational relation
\Weq{e-3-63-14}{14}{\psi(r,\varrho) = 0}
would be satisfied by \emph{all} the roots of \Go{\Here-e-3-63-13}{(13)}, and $\psi(t,\varrho)$ would be divisible by $F(t)$ (for a variable $t$). Thus \Go{\Here-e-3-63-14}{(14)} would still hold if $\varrho$ were replaced by another root $\varrho^m$ of \Go{\Here-e-3-63-12}{(12)}. But by \Go{\Here-e-3-62-12}{\S~62, (12)}, this is not true if we put one of the Abelian relations in place of \Go{\Here-e-3-63-14}{(14)}.

Suppose now that \emph{after adjunction of} $\varrho$ the equation
\Weq{}{15}{F(r,\varrho) = 0}
is the Galois resolvent of degree $\nu$ for the division equation, so that by 2, $\nu$ is equal to the order of the group $\mathfrak{B}$. Then $F(t)$ is algebraically divisible by $F(t,\varrho)$, and so, by the irreducibility of \Go{\Here-e-3-63-12}{(12)}, by each of the functions $F(t,\varrho^m)$ as well. Since the functions $F(t,\varrho^m)$ are irreducible, two of them can have a common divisor only if they are identical. But if
\[F(t,\varrho) = F(t,\varrho^m),\]
then from any equation of the form \Go{\Here-e-3-63-14}{(14)} it would follow that $\psi(t,\varrho)$ is divisible by $F(t,\varrho) = F(t,\varrho^m)$, and that the interchange $(\varrho,\varrho^m)$ is permitted in \Go{\Here-e-3-63-14}{(14)}, which again is not true of the Abelian relations. Hence the $\varphi(n)$ functions $F(t,\varrho^m)$ are all distinct, and $F(t)$ is divisible by their product. The degree $\mu$ of $F(t)$ is therefore at least $= \nu\varphi(n)$. But it cannot be higher than $\nu\varphi(n)$, since $\nu\varphi(n)$ is the order of the group $\mathfrak{A}$ and the
\NFolio{3}{214}group $\mathfrak{G}$ of order $\mu$ is certainly contained in $\mathfrak{A}$. From this we get
\Weq{}{16}{\mu = \nu\varphi(n)}
and at the same time the identity of $\mathfrak{G}$ and $\mathfrak{A}$.

But it also follows that $F(t)$ is equal to the product of all the factors $F(t,\varrho^m)$, that is,
\Weq{}{17}{F(t) = \prod\limits^{m} F(t, \varrho^m),}
and since $F(t) = 0$ has no repeated roots, $F(r,\varrho)$ vanishes but none of the other factors $F(r,\varrho^m)$ does. The equations
\Weq{}{18}{F(r,t) = 0, \quad \Phi(t) = 0}
therefore have \emph{just the one} root $t = \varrho$ in common, and by finding their greatest common divisor \emph{we get a rational expression for $\varrho$ in terms of $r$, that is, in terms of the roots of the division equation}.

These expressions for $\varrho$ do not change their value when a substitution of the group $\mathfrak{B}$ is applied to $r$, whereas [by \Go{\Here-e-3-63-12}{(12)}] a substitution of the group $\mathfrak{A}$ takes $\varrho$ into a power of $\varrho$.

The Abelian relations show that the substitution in $\mathfrak{A}$ given by
\Weq{e-3-63-19}{19}{\begin{pmatrix} m, & 0 \\ 0, & 1 \end{pmatrix}}
takes $\varrho$ into $\varrho^m$; for if we set
\[e^{\frac{8\pi i}{n}} = \varrho^\lambda,\]
one of the Abelian relations reads
\Weq{e-3-63-20}{20}{\sum\limits^{\nu} \varrho^{\lambda\nu\nu'} x_{\nu,\nu'} = 0.}
If we put the expression in terms of $r$ in place of $\varrho$, then \emph{all} substitutions of $\mathfrak{A}$ can be applied to this relation, including \Go{\Here-e-3-63-19}{(19)}. But by \Go{\Here-e-3-62-12}{\S~62, (12)}, the relation \Go{\Here-e-3-63-20}{(20)} remains true under this substitution \emph{only} if $\varrho$ is taken into $\varrho^m$.

Since the substitutions in $\mathfrak{B}$ leave $\varrho$ unchanged, and since the group $\mathfrak{A}$ is obtained from $\mathfrak{B}$ by composition with \Go{\Here-e-3-63-19}{(19)}, it follows that any substitution in $\mathfrak{A}$,
\[\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix},\]
\NFolio{3}{215}takes $\varrho$ into $\varrho^m$ if $m$ is congruent to the determinant $(a\partial - bc)$ modulo $n$.

4. Finally, we still have to determine the number $\nu$, that is, the order of the group $\mathfrak{B}$.

As is well known (Vol. I, \Go{\Here-s-1-132}{\S~140}), $\varphi(n)$ has the expression
\Weq{}{21}{\varphi(n) = n\prod\left(1 - \frac{1}{p}\right),}
where the product is taken over all the distinct primes $p$ that divide $n$.

The number $\nu$ is the number of sets of numbers $\alpha, \beta, \gamma, \delta$ incongruent modulo $n$ that satisfy the condition
\Weq{e-3-63-22}{22}{\alpha\delta - \beta\gamma \equiv 1 \pmod{n}.}
We first ask how many pairs $\alpha, \beta$ have no common divisor with $n$, and we denote this number by $\chi(n)$.

If $n = n'n''$ and $n'$ is relatively prime to $n''$, then from each combination of a pair of numbers $\alpha', \beta'$ belonging to $n'$ and a pair $\alpha'', \beta''$ belonging to $n''$ we can derive a pair belonging to $n$:
\[\alpha = n''\alpha' + n'\alpha'', \quad \beta = n''\beta' + n'\beta''.\]
In this way we get all the pairs $\alpha, \beta$, and each only once. It follows that
\Weq{e-3-63-23}{23}{\chi(n) = \chi(n')\chi(n'').}

It remains, then, only to determine $\chi(p^\pi)$, that is, $\chi(n)$ for a prime power $n = p^\pi$.

If we first let $\alpha, \beta$ take all distinct values modulo $p^\pi$, the number is $p^{2\pi}$. But we must leave out all the pairs in which $\alpha$ and $\beta$ are divisible by $p$, of which there are $p^{2\pi-2}$, so that
\[\chi(p^\pi) = p^{2\pi} - p^{2\pi-2}\]
and hence, by \Go{\Here-e-3-63-23}{(23)}, in general
\Weq{}{24}{\chi(n) = n^2\prod\left(1 - \frac{1}{p^2}\right)}
where $p$ runs through the primes that divide $n$.

By adding multiples of $n$ we can turn each pair $\alpha, \beta$ into one whose entries are relatively prime to one another, and then choose $\gamma, \delta$ so that
\[\alpha\delta - \beta\gamma = 1\]
\NFolio{3}{216}holds. In this equation $\gamma, \delta$ can be replaced by $\gamma + h\alpha$, $\delta + h\beta$, and by letting $h$ run through a complete system of residues modulo $n$ we see that for each pair $\alpha, \beta$ there are $n$ pairs $\gamma, \delta$ that satisfy condition \Go{\Here-e-3-63-22}{(22)}\Sic{3x580}. Thus the order of the group $\mathfrak{B}$ is
\[\nu = n^3 \prod\left(1 - \frac{1}{p^2}\right)\]
or, if we also introduce the numerical function
\Weq{}{25}{\psi(n) = n\prod\left(1 + \frac{1}{p}\right),}
\Weq{}{26}{\Tight \nu = n\varphi(n)\psi(n)}
and the order of the group $\mathfrak{A}$ is
\Weq{}{27}{\mu = n\varphi(n)^2\psi(n).}

\WSec{3}{64}{The irreducible factors of the division equation.}{The irreducible factors of the division equation.}
If
\[\begin{aligned}
\nu &= \partial\mu - b\mu'\\
\nu' &= -c\mu + a\mu'
\end{aligned}\]
and $a\partial - bc$ is relatively prime to $n$, then the greatest common divisor of $\mu, \mu', n$ is also the greatest common divisor of $\nu, \nu', n$. The roots $x_{\mu,\mu'}$ of the division equation thus fall into systems according to the greatest common divisor of $\mu, \mu', n$, and the substitutions of the group $\mathfrak{A}$ can only permute roots within each of these systems. That is, the group $\mathfrak{G}$ is \emph{intransitive}, and the systems of \emph{intransitivity}\Sic{3x581} are the systems of $x_{\mu,\mu'}$ for which $\mu, \mu', n$ have one and the same greatest common divisor. The division equation is therefore reducible (except when $n$ is a prime number), and the roots of any one of these systems of intransitivity satisfy a rational equation (Vol. I, \Go{\Here-s-1-150}{\S~157}).

By the preceding section there are $\varphi(n)\psi(n)$ pairs of numbers $\mu, \mu'$ whose greatest common divisor with $n$ is 1, and the corresponding roots $x_{\mu,\mu'}$ therefore satisfy a rational equation of degree $\varphi(n)\psi(n)$. We call this equation the \emph{proper division equation} for the divisor $n$, for only when $\mu, \mu', n$ have no common divisor is $x_{\mu,\mu'}$ not also a root of a division equation
\NFolio{3}{217}for a smaller divisor. In contrast, we call the equation whose roots are \emph{all} the $x_{\mu,\mu'}$ the \emph{general division equation} for the divisor $n$.

Under any substitution of the group $\mathfrak{A}$,
\[S = \begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix},\]
$(1,0)$, $(0,1)$ go into $(\partial, -c)$, $(-b, a)$, and so if $S$ is not the identity substitution, at least one of the two roots $x_{1,0}$, $x_{0,1}$ is certainly changed by $S$. It follows \emph{that the Galois group of the proper division equation is exactly the same as that of the general one,} only applied to the case where $\mu, \mu', n$ have no common divisor, namely $\mathfrak{B}$ or $\mathfrak{A}$ according as the $n$th roots of unity are adjoined or not.

\emph{It follows further that the proper division equation is irreducible even after adjunction of arbitrary constants}.

For if $\gamma, \delta$ are any two numbers that have no common divisor with $n$, we can choose $\alpha, \beta$ to satisfy the congruence
\[\alpha\delta - \beta\gamma \equiv 1 \pmod{n}\]
and apply the substitution
\[T = \begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}\]
in $\mathfrak{B}$ to any rational equation among the roots $x_{\mu,\mu'}$. If, then, $x_{1,0}$ satisfies a rational equation (with arbitrary constant coefficients)
\[\Phi(x_{1,0}) = 0,\]
every other root $x_{\delta,-\gamma}$ of the proper division equation satisfies the same equation, which proves the irreducibility of the proper division equation.

\WSec{3}{65}{Reduction of the division equation to transformation equations.}{Reduction of the division equation to transformation equations.}
The roots of the proper division equation can be arranged in \emph{rows} as follows. Choose any one of the roots:
\[x_{\mu_1,\mu'_1} = \sn\left(\frac{4\mu_1 K + 4\mu'_1 iK'}{n}\right) = \sn \Omega_1.\]

\NFolio{3}{218}Among the roots of the division equation are the $\varphi(n)$ quantities
\Weq{}{$R_1$}{\sn h\,\Omega_1,}
which are all distinct when $h$ runs through a complete system of mutually incongruent numbers relatively prime to $n$. We shall call the system $(R_1)$ the \emph{first row of roots}.

Now if $\sn \Omega_2$ is a root not contained in $(R_1)$, the $\varphi(n)$ quantities
\Weq{}{$R_2$}{\sn h\,\Omega_2,}
which are distinct both from one another and from the roots in $(R_1)$, form a second row; and we can go on in this way until all $\varphi(n)\psi(n)$ roots of the proper division equation have been distributed into $\psi(n)$ rows of $\varphi(n)$ terms each.

By the multiplication theorem we can express each of the other roots in the same row \emph{rationally} in terms of one root in the form
\Weq{e-3-65-1}{1}{\sn h\,\Omega = f_h(\sn \Omega),}
where $f_h$ is a rational function that depends only on the multiplier $h$, not on the choice of $\Omega$.

If the two roots $x_{\mu,\mu'}$, $x_{\nu,\nu'}$ belong to the same row, it must be possible to choose the number $h$ so that
\Weq{e-3-65-2}{2}{h\mu \equiv \nu, \quad h\mu' \equiv \nu' \pmod{n},}
and conversely, if this is possible, the two roots belong to the same row. But \Go{\Here-e-3-65-2}{(2)} implies the congruence
\Weq{e-3-65-3}{3}{\mu\nu' - \nu\mu' \equiv 0 \pmod{n},}
and conversely we can recover congruences \Go{\Here-e-3-65-2}{(2)} from this one.

For since $\mu, \mu', n$ are relatively prime, we can choose the numbers $\alpha, \beta$ so that
\[\alpha\mu - \beta\mu' \equiv 1 \pmod{n},\]
and from this, by \Go{\Here-e-3-65-3}{(3)}, it follows that
\[\nu \equiv (\alpha\nu - \beta\nu')\mu, \quad \nu' \equiv (\alpha\nu - \beta\nu')\mu' \pmod{n}.\]
Thus if we put $\alpha\nu - \beta\nu' = h$, we have congruences \Go{\Here-e-3-65-2}{(2)}.

\emph{Congruence \Go{\Here-e-3-65-3}{(3)} is thus the necessary and sufficient condition for the two roots of the proper division equation $x_{\mu,\mu'}$, $x_{\nu,\nu'}$ to belong to the same row.}

\NFolio{3}{219}It follows that the division into rows is entirely independent of the arbitrary choice of the roots $\sn \Omega_1, \sn \Omega_2 \ldots$.

But a further consequence is \emph{that the substitutions of the group $\mathfrak{A}$ do not tear the rows apart but only permute them among themselves}. The group of the division equation is thus imprimitive, and the individual rows are the systems of imprimitivity (Vol. I, \Go{\Here-s-1-151}{\S~158}).

For if we apply the substitution
\[\begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix}\]
to $(\mu,\mu')$ and $(\nu,\nu')$ at the same time, congruence \Go{\Here-e-3-65-3}{(3)} still holds.

If we pick out from the substitutions of the group $\mathfrak{A}$ those that permute the roots of a row only among themselves, we get a group, and in fact a divisor of $\mathfrak{A}$. Thus to each row there belongs such a divisor of $\mathfrak{A}$. If we denote by $R_{\mu,\mu'}$ the row in which the root $x_{\mu,\mu'}$ occurs and by $\mathfrak{A}_{\mu,\mu'}$ the divisor of $\mathfrak{A}$ that belongs to this row, then by \Go{\Here-e-3-65-3}{(3)} [cf. \Go{\Here-e-3-63-3}{\S~63, (3)}] the substitutions
\[\begin{pmatrix} a, & b\\ c, & \partial \end{pmatrix}\]
of $\mathfrak{A}_{\mu,\mu'}$ are characterized by the congruence
\Weq{e-3-65-4}{4}{(\partial\mu - b\mu')\mu' + (c\mu - a\mu')\mu \equiv 0 \pmod{n}.}

Likewise we get a group $\mathfrak{B}_{\mu,\mu'}$ by picking out the substitutions in $\mathfrak{B}$ that permute the roots of the row $R_{\mu,\mu'}$ only among themselves; its substitutions
\[\begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}\]
are characterized by the two congruences
\Weq{e-3-65-5}{5}{\begin{aligned}
(\delta\mu - \beta\mu')\mu' + (\gamma\mu - \alpha\mu')\mu &\equiv 0\\
\alpha\delta - \beta\gamma &\equiv 1
\end{aligned} \pmod{n}.}

For example, the groups $\mathfrak{A}_{1,0}$, $\mathfrak{B}_{1,0}$ consist of the substitutions
\[\begin{pmatrix} a, & b\\ 0, & \partial \end{pmatrix}, \quad
\begin{pmatrix} \alpha, & \beta\\ 0, & \delta \end{pmatrix}, \quad \alpha\delta \equiv 1 \pmod{n}.\]

\NFolio{3}{220}The groups $\mathfrak{A}_{\mu,\mu'}$ are \emph{conjugate divisors} of $\mathfrak{A}$ (Vol. II, \Go{\Here-s-2-3}{\S~3}), for if $S$ takes $x_{1,0}$ into $x_{\mu,\mu'}$ and hence $R_{1,0}$ into $R_{\mu,\mu'}$, then the group
\[S^{-1}\mathfrak{A}_{1,0}S\]
permutes the roots of $R_{\mu,\mu'}$ only among themselves, so that
\Weq{}{6}{S^{-1}\mathfrak{A}_{1,0}S = \mathfrak{A}_{\mu,\mu'}.}

Similarly, if $T$ is a substitution in $\mathfrak{B}$ that takes $x_{1,0}$ into $x_{\mu,\mu'}$, then
\Weq{}{7}{T^{-1}\mathfrak{B}_{1,0}T = \mathfrak{B}_{\mu,\mu'}.}

By \Go{\Here-e-3-65-4}{(4)}, the greatest common divisor $\mathfrak{A}_0$ of all the groups $\mathfrak{A}_{\mu,\mu'}$ is determined by
\[b \equiv 0, \quad c \equiv 0, \quad a \equiv \partial \pmod{n}\]
and hence consists of the substitutions
\[\begin{pmatrix} a, & 0 \\ 0, & a \end{pmatrix}\]
where $a$ is any number relatively prime to $n$. $\mathfrak{A}_0$ is identical with the greatest common divisor of three of the groups $\mathfrak{A}_{\mu,\mu'}$ that belong to different rows. For $\mathfrak{A}_0$ is the greatest common divisor of $\mathfrak{A}_{\mu,\mu'}$, $\mathfrak{A}_{\nu,\nu'}$, $\mathfrak{A}_{\varrho,\varrho'}$ when the three congruences
\[\begin{aligned}
c\mu^2+(\partial-a)\mu\mu'-b\mu'^2 &\equiv 0 \\
c\nu^2 + (\partial - a)\nu\nu' - b\nu'^2 &\equiv 0 \pmod{n} \\
c\varrho^2 + (\partial - a)\varrho\varrho' - b\varrho'^2 &\equiv 0
\end{aligned}
\Sic{3x583}\]
are satisfied \emph{only} under the assumption
\[\partial \equiv a, \quad b \equiv 0, \quad c \equiv 0 \pmod{n}.\]
This happens when the determinant
\[\begin{vmatrix} \mu^2, & \mu\mu', & \mu'^2 \\ \nu^2, & \nu\nu', & \nu'^2 \\ \varrho^2, & \varrho\varrho', & \varrho'^2 \end{vmatrix}
= -(\nu\varrho' - \varrho\nu')(\varrho\mu' - \mu\varrho')(\mu\nu' - \nu\mu')\]
is relatively prime to $n$.

Similarly, by \Go{\Here-e-3-65-5}{(5)} the greatest common divisor $\mathfrak{B}_0$ of all the $\mathfrak{B}_{\mu,\mu'}$ is the collection of substitutions
\Weq{}{8}{\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha \end{pmatrix}}
with the condition
\Weq{e-3-65-9}{9}{\alpha^2 \equiv 1 \pmod{n}.}

\NFolio{3}{221}If $k$ is the number of distinct primes that divide $n$, congruence \Go{\Here-e-3-65-9}{(9)} has $2^k$ incongruent solutions, and this is therefore the order of the group $\mathfrak{B}_0$\footnote{Cf. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4th ed., \S~37.}.

By \Go{\Here-e-3-65-1}{(1)}, a rational function $\xi$ of the roots of \emph{one row}, say the row $R_{1,0}$, can be expressed rationally in terms of \emph{one} of these roots. If this function has the property that it remains unchanged when this one root is replaced by another of the same row, as it does, for example, if $\xi$ is a \emph{symmetric function of the roots of a row}, then under the substitutions of $\mathfrak{A}$ (or of $\mathfrak{B}$ as well) $\xi$ can take only
\Weq{}{10}{\nu = \psi(n)}
different values
\Weq{e-3-65-11}{11}{\xi_1, \xi_2, \ldots, \xi_\nu,}
\emph{and if these values are all distinct, $\xi$ belongs to the group $\mathfrak{A}_{1,0}$ and all the other symmetric functions of the roots of $R_{1,0}$ can be expressed rationally in terms of $\xi$} (Vol. I, \Go{\Here-s-1-155}{\S~162}).

The $\nu$ quantities \Go{\Here-e-3-65-11}{(11)} are the roots of an irreducible rational equation of degree $\nu$, which we call a \emph{transformation equation}.

If only rational numerical coefficients occur in $\xi$, then the transformation equation itself has rational numerical coefficients. \emph{But it remains irreducible even when $n$th roots of unity or, indeed, any constants at all are adjoined}, as we see from the fact that substitutions of the group $\mathfrak{B}$ can take any root of the division equation into any other and thus any row into any other.

By adjoining a root $\xi$ of the transformation equation, say the one belonging to the group $\mathfrak{A}_{1,0}$, we reduce the group of the division equation to $\mathfrak{A}_{1,0}$. This group, however, is no longer transitive but permutes among themselves the $\varphi(n)$ roots $x_{h,0}$, where $h$ runs through a complete system of mutually incongruent numbers relatively prime to $n$. The division equation thus becomes reducible and has a factor of degree $\varphi(n)$,
\NFolio{3}{222}whose roots are the $x_{h,0}$. The effect of a substitution of the group $\mathfrak{A}_{1,0}$,
\[\begin{pmatrix} a, & b \\ 0, & \partial \end{pmatrix},\]
on $x_{h,0}$ is to take $x_{h,0}$ into $x_{\partial h,0}$, and so the group of this equation of degree $\varphi(n)$ consists of the permutations
\[(x_{h,0},\ x_{\partial h,0})\]
where $\partial$ can be any number relatively prime to $n$. This group is Abelian, and hence \emph{the roots $x_{h,0}$ can be determined algebraically by radicals after adjunction of $\xi$}.

But if we adjoin not just one but all the roots $\xi$ of the transformation equation, or, what comes to the same thing, the three belonging to $R_{1,0}$, $R_{0,1}$, $R_{1,1}$, the group of the division equation reduces to $\mathfrak{A}_0$, and if we also adjoin $n$th roots of unity, to $\mathfrak{B}_0$. The group $\mathfrak{B}_0$ is an Abelian group of order $2^k$ that contains only elements of order $= 2$. Consequently \emph{the division equation can be solved by square roots.}

To find the form of this solution, put
\[n = p^\pi p'^{\pi'} \ldots\]
where $p, p', \ldots$ are distinct primes and $\pi, \pi', \ldots$ are positive exponents. Determine the numbers $c, c', \ldots$ from the congruences
\[\begin{aligned}
c &\equiv -1 \pmod{p^\pi}, & c' &\equiv -1 \pmod{p'^{\pi'}} \ldots \\
c &\equiv +1 \pmod{np^{-\pi}}, & c' &\equiv +1 \pmod{np'^{-\pi'}} \ldots;
\end{aligned}\]
then we get every solution $\alpha$ of the congruence
\[\alpha^2 \equiv 1 \pmod{n},\]
and get each only once, in the form
\Weq{e-3-65-12}{12}{\alpha \equiv c^\varepsilon c'^{\varepsilon'} \ldots \pmod{n},}
when $\varepsilon, \varepsilon', \ldots$ take the values 0, 1.

Now let $\Omega$ be any one of the values
\[\frac{4\mu K + 4\mu' i K'}{n},\]
\NFolio{3}{223}so that $\sn \Omega$ is any root of the proper division equation. The sum over all $\alpha$,
\Weq{e-3-65-13}{13}{\sum(\pm 1)^\varepsilon(\pm 1)^{\varepsilon'}\ldots\, \sn \alpha\Omega = \psi(\Omega),}
in which the $k$ signs of $\pm 1$ can be chosen arbitrarily, has the property that for each $\alpha$ determined by \Go{\Here-e-3-65-12}{(12)} we have
\Weq{e-3-65-14}{14}{\psi(\alpha\Omega) = (\pm 1)^\varepsilon(\pm 1)^{\varepsilon'}\ldots \psi(\Omega).}
The square of $\psi(\Omega)$ remains unchanged under the substitutions of the group $\mathfrak{B}_0$, so it can be expressed rationally in terms of $n$th roots of unity and the roots of a transformation equation. Thus $\psi(\Omega)$ is the square root $\sqrt{A}$ of such an expression $A$. But there are $2^k$ expressions \Go{\Here-e-3-65-13}{(13)}, and adding all the equations formed in this way gives
\Weq{}{15}{2^k\,\sn \Omega = \sum\sqrt{A}.}

We should also note that half of the quantities $\psi$, and hence half of the $A$, vanish. For
\[-1 \equiv cc' \ldots \pmod{n}\]
and so if we put $\alpha \equiv -1$ in \Go{\Here-e-3-65-14}{(14)}, it follows that
\[\psi(-\Omega) = (\pm 1)(\pm 1)\ldots\psi(\Omega).\]
On the other hand,
\[\psi(-\Omega) = -\psi(\Omega)\]
and therefore $\psi(\Omega)$ always vanishes when an even number of negative units occurs among the $k$ quantities $\pm 1$ in \Go{\Here-e-3-65-14}{(14)}.

Thus the roots $x_{\mu,\mu'}$ can be expressed linearly in terms of $2^{k-1}$ square roots.

\emph{If $n$ is a prime or a power of a prime, the squares of the roots of the division equation can be expressed rationally in terms of the roots of the transformation equation}\footnote{On this theorem, cf. Kronecker, Monatsbericht der Berliner Akademie, July 19, 1875. Kronecker points out there a slip in a paper by Jacobi on this subject (Crelle, vols. 47 and 50).}.

If $n$ is composite, we can carry the arrangement of the roots $x_{\mu,\mu'}$ in rows still further. Let $p$ be a prime dividing
\NFolio{3}{224}$n$, and place two roots $x_{\mu,\mu'}$, $x_{\nu,\nu'}$ in the same or in different rows according as
\[\mu\nu' - \nu\mu' \equiv 0 \pmod{p}\]
holds or not; if under this rule $x_{\nu,\nu'}$ and $x_{\nu_1,\nu_1'}$ belong to a row with $x_{\mu,\mu'}$, then they also belong to the same row as each other. The number of rows so formed is, as is easy to show, $p + 1$, and in this way we get, as the first resolvent of the division equation, a transformation equation belonging to the divisor $p$. We shall show later by another method how the transformation equations for composite divisors can be reduced to those for prime divisors.

\UnitStart{c-3-7}{3}{Chapter 7. Theory of the transformation equations.}{Volume III, Chapter 7}
\NextFolio{3}{225}\ChapterHead{Seventh Chapter.}{Theory of the transformation equations.}
\WSec{3}{66}{Formation of transformation equations.}{Formation of transformation equations.}
Now that the division equations have been reduced to transformation equations, we turn to a closer study of the latter.

We assume $n$ odd, take $p$ to denote the primes dividing $n$, put
\Weq{}{1}{\nu = \psi(n) = n\,\prod\left(1+\frac{1}{p}\right),}
and denote the $\nu$ rows of roots of the division equation by $R_1, R_2, \ldots, R_\nu$.

From each of these rows we choose a representative of the form
\Weq{}{2}{\Omega_{\mu,\mu'} = \frac{4\mu K + 4\mu' i K'}{n},}
giving us $\Omega_1,\Br  \Omega_2,\Br  \ldots,\Br  \Omega_\nu$, and we get the $\varphi(n)$ roots of a row by letting $m$ in
\[\sn m\,\Omega\]
run through a complete system of incongruent numbers relatively prime to $n$.

The simplest expressions that can be introduced as roots of transformation equations are the products
\Weq{e-3-66-3}{3}{\prod\limits_{1,\,n-1}^{h} \Phi(\sn h\,\Omega),\Sic{3x584}}
where $\Phi$ is an arbitrary rational function and $h$ runs through the sequence of numbers $1, 2, \ldots, n-1$.

Every such function can be expressed rationally in terms of $\sn \Omega$ and obviously remains unchanged if $\Omega$ is replaced by any $m\,\Omega$;
\NFolio{3}{226}all we still have to do is make sure that the $\nu$ values of \Go{\Here-e-3-66-3}{(3)} corresponding to the $\nu$ rows are distinct \emph{to make \Go{\Here-e-3-66-3}{(3)} a root of an (irreducible) transformation equation}\footnote{Expressions like \Go{\Here-e-3-66-3}{(3)} are roots of transformation equations even if $h$ takes only values relatively prime to $n$. Little use has been made of such transformation equations so far. We shall see an example later.}.

We assume that the function $\Phi(x)$ is either an \emph{even} or an \emph{odd} function of $x$, and make the following distinction accordingly.

If $\Phi(x)$ is even, the factors of the product \Go{\Here-e-3-66-3}{(3)} are equal in pairs, namely
\Weq{e-3-66-4}{4}{\Phi(\sn h\,\Omega), \quad \Phi[\sn (n-h)\,\Omega].}
Thus if we set
\Weq{e-3-66-5}{5}{\Pi(\Omega) = \prod\limits_{1,\,\frac{n-1}{2}}^{h} \Phi(\sn h\,\Omega),}
then for any number $m$ relatively prime to $n$ we have
\Weq{e-3-66-6}{6}{\Pi(m\,\Omega) = \Pi(\Omega)}
[because no two of the $\frac{1}{2}(n-1)$ numbers $h\,m$ have a sum or difference divisible by $n$, so that apart from sign the $\sn h\,\Omega$ are the same as the $\sn h\,m\,\Omega$]. Thus $\Pi(\Omega)$ is a root of a transformation equation. We call this class of transformation equations \emph{modular equations}.

If $\Phi(x)$ is odd, the two quantities \Go{\Here-e-3-66-4}{(4)} are opposite and \Go{\Here-e-3-66-6}{(6)} no longer holds in general; instead we have
\Weq{e-3-66-7}{7}{\Pi(m\,\Omega) = \pm\,\Pi(\Omega).}

Therefore, at least in general, it is not $\Pi(\Omega)$ but only $\Pi(\Omega)^2$ that is a root of a transformation equation. We call transformation equations of this kind \emph{multiplier equations}. To find the cases in which $\Pi(\Omega)$ itself is a root of a transformation equation\Sic{3x586}, we must determine the sign in \Go{\Here-e-3-66-7}{(7)}.

We can do this with a theorem of number theory derived in Vol. I, \Go{\Here-s-1-138}{\S~145}.

The theorem reads:

\NFolio{3}{227}If $m, n$ are any two relatively prime numbers, the latter odd, and if $\mu$ is the number of those among
\[m,\ 2m,\ 3m \cdots \frac{n-1}{2}\,m\]
whose least absolute residues $ \pmod{n}$ are negative, then
\Weq{}{8}{(-1)^\mu = \left(\frac{m}{n}\right),}
where $\left(\dfrac{m}{n}\right)$ is the Legendre-Jacobi symbol from the theory of quadratic residues\footnote{Cf. Schering and Kronecker in the Monatsbericht der Berliner Akademie of June 22, 1876. Schering, Acta mathematica I.}.

This theorem leads directly to the sign in \Go{\Here-e-3-66-7}{(7)}. For if the function $\Phi(x)$ in \Go{\Here-e-3-66-5}{(5)} is odd, then in passing from $\Omega$ to $m\,\Omega$ exactly $\mu$ factors in \Go{\Here-e-3-66-5}{(5)} change sign, and we conclude that
\Weq{}{9}{\Pi(m\,\Omega) = \left(\frac{m}{n}\right) \Pi(\Omega).}

If $n$ is not a square, we can always choose $m$ so that $\left(\dfrac{m}{n}\right) = -1$. For if $n = p^\lambda n'$, with $\lambda$ odd and $n'$ not divisible by $p$, and $\beta$ is a quadratic nonresidue modulo $p$, we need only determine $m$ from the congruences
\[m \equiv \beta \pmod{p^\lambda}, \quad m \equiv 1 \pmod{n'}\]
to find such a number $m$. Then $\Pi(m\,\Omega) = -\Pi(\Omega)$, and not $\Pi(\Omega)$ but only $\Pi(\Omega)^2$ is a root of a transformation equation. But if $n$ is a square, then $\Pi(m\,\Omega) = \Pi(\Omega)$ for every $m$, and consequently $\Pi(\Omega)$ itself is a root of a transformation equation. Thus we have the theorem:

\emph{For an odd function $\Phi$, $\Pi(\Omega)^2$ is a root of a transformation equation, and only if $n$ is a square is $\Pi(\Omega)$ itself such a root}\footnote{This simplification of the multiplier equation when $n$ is a square was discovered by Joubert, but he proved it by a method quite different from ours. ``Sur les équations, qui se rencontrent dans la théorie de la transformation des fonctions elliptiques.'' Paris 1876.}.

\NextFolio{3}{228}\WSec{3}{67}{Special transformation equations.}{Special transformation equations.}
We now want to express the roots of the transformation equations in terms of $\vartheta$-functions. For this purpose we set
\Weq{}{1}{\begin{aligned}
\Omega &= \frac{4\mu K + 4\mu' i K'}{n}, \quad iK' = K\omega,\\
\varpi &= \frac{\mu+\mu'\omega}{n}, \quad \Omega = 4K\varpi
\end{aligned}}
and consider the products
\[\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{01}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{10}(2h\varpi), \quad
\prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{11}(2h\varpi).\]

The following notation is convenient:
\Weq{e-3-67-2}{2}{\begin{aligned}
P_{00}\,\vartheta_{00}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}(2h\varpi),\\
P_{10}\,\vartheta_{10}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{10}(2h\varpi),\\
P_{01}\,\vartheta_{01}^{\frac{n-1}{2}} &= e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{01}(2h\varpi).
\end{aligned}}

We now have to apply formula \Go{\Here-e-3-39-9}{(9) of \S~39}, but we put it in a somewhat different form for our present purpose.

If in \Go{\Here-e-3-39-8}{\S~39, (8)}, we put $v' = 2h/n$, $v = 2h(\alpha+\beta\omega)/n$ and again take the product over $h = 1, 2, \ldots (n-1)/2$, it follows, using \Go{\Here-e-3-32-24}{\S~32, (24)}, that
\[\begin{aligned}
&2^{\frac{n-1}{2}} \prod\limits_{1,\,\frac{n-1}{2}}^{h} \vartheta_{00}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right) \vartheta_{01}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right) \vartheta_{10}\!\left(\frac{2h(\alpha+\beta\omega)}{n}\right)\\
&= (-1)^{\frac{n^2-1}{8}} e^{-\frac{\pi i}{2}\frac{n^2-1}{n}\beta(\alpha+\beta\omega)} \vartheta_{00}^{\frac{n-1}{2}} \vartheta_{10}^{\frac{n-1}{2}} \vartheta_{01}^{\frac{n-1}{2}}\footnotemark{}.
\end{aligned}\]
\footnotetext{In \S~34, (9), of the first edition the formula in question is given directly in this form; it can also be derived, though with somewhat more work, from \Go{\Here-e-3-39-9}{\S~39, (9)}.}

Thus by multiplying the three equations \Go{\Here-e-3-67-2}{(2)} we get
\Weq{e-3-67-3}{3}{(-1)^{\frac{n^2-1}{8}} 2^{\frac{n-1}{2}} P_{00} P_{10} P_{01} = 1.}

\NFolio{3}{229}In addition, we put
\Weq{e-3-67-4}{4}{P_{11}\,\eta(\omega)^{\frac{n-1}{2}} = e^{\frac{\pi i}{6}\mu'(\mu+\mu'\omega)\frac{n^2-1}{n}}\;\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{11}(2h\varpi).}

These quantities $P$ can be expressed in terms of the roots of the division equation if, using \Go{\Here-e-3-67-3}{(3)}, we form the quotients
\[\frac{P_{00}^2}{P_{01}P_{10}},\quad \frac{P_{10}^2}{P_{01}P_{00}},\quad \frac{P_{01}^2}{P_{10}P_{00}},\quad \frac{P_{11}^3}{P_{00}P_{01}P_{10}}\]
and introduce elliptic functions by means of the formulas of \Go{\Here-s-3-42}{\S~42}.

In this way we get
\Weq{e-3-67-5}{5}{\begin{aligned}
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{00}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\dn^2h\Omega}{\cn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{10}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\cn^2h\Omega}{\dn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n-1}{2}}P_{01}^3 &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{\cn h\Omega\,\dn h\Omega},
\end{aligned}}
\Weq{}{6}{\Tight (-1)^{\frac{n^2-1}{8}}P_{11}^3 = (\varkappa\varkappa')^{\frac{n-1}{2}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn^3h\Omega}{\cn h\Omega\,\dn h\Omega}.}

These expressions show that $P_{00}^3$, $P_{10}^3$, $P_{01}^3$ are \emph{roots of transformation equations} (modular equations). $P_{11}^6$ is a root of a multiplier equation, and if $n$ is a square, then $P_{11}^3$ is also a \emph{root of a multiplier equation}.

We can combine the functions $P$ in many ways to get new transformation equations. We give the following:
\Weq{e-3-67-7}{7}{\begin{aligned}
\frac{P_{10}}{P_{00}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\cn h\Omega}{\dn h\Omega},\\
\frac{P_{01}}{P_{00}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{\dn h\Omega},
\end{aligned}}
\Weq{e-3-67-8}{8}{\Folio{3}{230}\begin{aligned}
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{00}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,\dn h\Omega}{\cn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{10}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,\cn h\Omega}{\dn h\Omega},\\
(-1)^{\frac{n^2-1}{8}}\frac{2^{\frac{n-1}{3}}P_{01}^2P_{11}}{\sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega}{\cn h\Omega\,\dn h\Omega}.
\end{aligned}\Sic{3x587}}

But there is one more important result from the multiplication theorem. If we put $u = 2h\varpi$ in the last formula II of \Go{\Here-s-3-57}{\S~57}, we find
\Weq{}{9}{e^{4\pi i\omega h^2\mu'^2}\vartheta_{01}(2h\varpi)^{n^2} = \frac{\vartheta_{01}^{n^2}}{D(\sn^2h\Omega)},}
where, as we recall, $D$ is an integral rational function whose coefficients are formed rationally from $\varkappa^2$ and integers.

If we take the product of these expressions for $h = 1, 2, \ldots, \frac{n-1}{2}$, the last equation in \Go{\Here-e-3-67-2}{(2)} gives (since, as we know, $\sum h^2 = \frac{n(n^2-1)}{24}$)
\Weq{e-3-67-10}{10}{P_{01}^{n^2} = \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{1}{D(\sn^2h\Omega)}.}

We conclude from this that $P_{01}^{n^2}$ is also a root of a transformation equation. This is nothing new if $n$ is divisible by 3, but it is if $n$ is not divisible by 3 and hence $n^2 - 1$ is divisible by 3. For then from \Go{\Here-e-3-67-10}{(10)}, using \Go{\Here-e-3-67-5}{(5)}, \Go{\Here-e-3-67-7}{(7)}, \Go{\Here-e-3-67-8}{(8)}, we get
\Weq{}{11}{\begin{aligned}
P_{01} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2-1}{3}}(\dn h\Omega)^{\frac{n^2-1}{3}}}{D(\sn^2h\Omega)},\\
P_{00} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2-1}{3}}(\dn h\Omega)^{\frac{n^2+2}{3}}}{D(\sn^2h\Omega)},\\
P_{10} &= 2^{\frac{(n-1)(n^2-1)}{6}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{(\cn h\Omega)^{\frac{n^2+2}{3}}(\dn h\Omega)^{\frac{n^2-1}{3}}}{D(\sn^2h\Omega)},
\end{aligned}}
\Weq{}{12}{\Folio{3}{231}(-1)^{\frac{n^2-1}{8}}\,2^{\frac{n^2(n-1)}{3}}P_{11} = \sqrt{\varkappa\varkappa'}^{\frac{n-1}{3}}\prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,D(\sn^2h\Omega)^2}{(\cn h\Omega)^{\frac{2n^2+1}{3}}(\dn h\Omega)^{\frac{2n^2+1}{3}}}.}

If we are to retain the domain of rationality consisting of the rational numbers and rational functions of $\varkappa^2$, it is better to write the last equation in the form [cf. \Go{\Here-e-3-54-4}{\S~54, (4)}]
\Weq{}{13}{\begin{aligned}
P_{11}\gamma_2(\omega)^{\frac{n-1}{2}} &= (-1)^{\frac{n^2-1}{8}}\,2^{-\frac{(n^2-4)(n-1)}{3}}(\varkappa\varkappa')^{-\frac{n-1}{2}}(1-\varkappa^2\varkappa'^2)^{\frac{n-1}{2}}\\
&\quad\times \prod\limits_{1,\,\frac{n-1}{2}}^{h}\frac{\sn h\Omega\,D(\sn^2h\Omega)^2}{(\cn h\Omega)^{\frac{2n^2+1}{3}}(\dn h\Omega)^{\frac{2n^2+1}{3}}},
\end{aligned}}
and from it we conclude the following theorem:

\emph{If $n$ is not divisible by 3, then $P_{00}$, $P_{01}$, $P_{10}$, $P_{11}^2\gamma_2(\omega)^{n-1}$ and, if $n$ is a square, also $P_{11}\gamma_2(\omega)^{\frac{n-1}{2}}$ are roots of transformation equations.}

\WSec{3}{68}{Second representation of the roots of the transformation equations.}{Second representation of the roots of the transformation equations.}
If we first consider one of the rows, namely the one to which the root $x_{1,0}$ belongs, and thus put $\mu = 1$, $\mu' = 0$, we can apply formulas \Go{\Here-e-3-34-20}{(20)}, \Go{\Here-e-3-34-21}{(21)}, \Go{\Here-e-3-34-10}{(10) of \S~34} to \Go{\Here-e-3-67-2}{(2)}, \Go{\Here-e-3-67-4}{(4) of the preceding section}\Sic{3x588}. If in those formulas we put $n - \nu$ in place of $\nu$ when $\nu$ is odd and use the formula
\[\vartheta_{g_1g_2}\left(\frac{n-\nu}{n}\right) = (-1)^{g_1(g_2+1)}\vartheta_{g_1g_2}\left(\frac{\nu}{n}\right),\]
then only even $\nu$ occur in them. So if we put $\nu = 2h$, we can also write formulas \Go{\Here-e-3-34-20}{(20)}, \Go{\Here-e-3-34-21}{(21)} there as follows:
\[\begin{aligned}
\sqrt{n}\,\eta(n\omega)\eta(\omega)^{\frac{n-3}{2}} &= \prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{11}\!\left(\frac{2h}{n}\right),\\
f(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= f(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{00}\!\left(\frac{2h}{n}\right),\\
f_1(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= f_1(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{01}\!\left(\frac{2h}{n}\right),\\
f_2(n\omega)\eta(\omega)^{\frac{n-1}{2}} &= \left(\frac{2}{n}\right)f_2(\omega)\prod\limits_{1,\,\frac{n-1}{2}}^{h}\vartheta_{10}\!\left(\frac{2h}{n}\right)
\end{aligned}\]
\NFolio{3}{232}where $\left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}$; and if we denote the functions $P$ corresponding to the case $\mu = 1$, $\mu' = 0$ by $P^0$, then from \Go{\Here-e-3-67-2}{\S~67, (2)} and \Go{\Here-e-3-67-4}{(4)}, taking account of \Go{\Here-e-3-34-10}{\S~34, (10)}, we get
\Weq{e-3-68-1}{1}{\begin{aligned}
P_{00}^0 &= \frac{f(n\omega)}{f(\omega)^n},\\
P_{01}^0 &= \frac{f_1(n\omega)}{f_1(\omega)^n},\\
P_{10}^0 &= \left(\frac{2}{n}\right)\frac{f_2(n\omega)}{f_2(\omega)^n},
\end{aligned}}
\Weq{e-3-68-2}{2}{\Tight P_{11}^0 = \sqrt{n}\,\frac{\eta(n\omega)}{\eta(\omega)}.}

To express all the roots of the transformation equations by formulas of this kind, we determine a linear transformation as follows:
\Weq{e-3-68-3}{3}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \equiv \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix} \pmod{16},}
\Weq{e-3-68-4}{4}{\Tight \alpha \equiv \mu, \qquad \beta \equiv \mu' \pmod{n},}
and replace $\omega$ in \Go{\Here-e-3-68-1}{(1)}, \Go{\Here-e-3-68-2}{(2)} by
\Weq{}{5}{\omega' = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}.}
Formulas \Go{\Here-e-3-39-3}{(3)} to \Go{\Here-e-3-39-6}{(6) of \S~39} and \Go{\Here-e-3-38-19}{(19) of \S~38} can then be applied to the left-hand side and give
\Weq{e-3-68-6}{6}{\begin{aligned}
P_{00} &= \frac{f(n\omega')}{f(\omega')^n},\\
P_{01} &= \frac{f_1(n\omega')}{f_1(\omega')^n},\\
P_{10} &= \left(\frac{2}{n}\right)\frac{f_2(n\omega')}{f_2(\omega')^n},\\
P_{11} &= \varepsilon^{1-n}\sqrt{n}\,\frac{\eta(n\omega')}{\eta(\omega')},
\end{aligned}}
where $\varepsilon$ is the 24th root of unity precisely defined in \Go{\Here-e-3-38-15}{\S~38, (15)}, \Go{\Here-e-3-38-18}{(18)}\Sic{3x589}.

Now two transformations
\[\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix}, \quad \begin{pmatrix}a, & 0\\ c, & \partial\end{pmatrix}, \quad a\partial = n,\]
\NFolio{3}{233}the first linear, the other of the $n$th order, can be chosen so that
\Weq{e-3-68-7}{7}{\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.}

For if we write relation \Go{\Here-e-3-68-7}{(7)} as
\[\begin{pmatrix} \delta', & -\beta' \\ -\gamma', & \alpha' \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix} = \begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix},\]
we derive from it at once
\Weq{e-3-68-8}{8}{\begin{aligned}
\delta' &= a\delta, & \gamma' &= \partial\gamma - c\delta,\\
\partial\beta' &= \beta, & n\alpha' &= \partial\alpha - c\beta, & a\alpha' &= \alpha - c\beta'.
\end{aligned}}

This first determines $\partial$ as the \emph{greatest common divisor} of $\beta$ and $n$, or [by \Go{\Here-e-3-68-4}{(4)}] of $\mu'$ and $n$. For if $\partial$ were not the greatest common divisor of $n=\partial a$ and $\beta=\partial\beta'$, then $a$ and $\beta'$ would have a common divisor, and so would $\beta$ and $\alpha=a\alpha'+c\beta'$\Sic{3x590}, which is impossible. This also determines $a=n/\partial$, and $c$ must satisfy the congruence
\Weq{}{9}{\partial\alpha - c\beta \equiv 0 \pmod{n}.}
This, however, determines $c$ not absolutely but only modulo $a$. So we can require in addition, for example, that $c$ be divisible by any power of 2, or, if $a$ is not divisible by 3, by any power of 3, as we shall sometimes do later.

The three numbers $a$, $\partial$, $c$ can have no common divisor, since any such divisor would [by \Go{\Here-e-3-68-8}{(8)}] also divide $\alpha$ and $\beta$, which is impossible. If, then, we denote the greatest common divisor of $a$ and $\partial$ by $e$, $c$ must be \emph{relatively prime to} $e$.

The numbers $a$, $\partial$, $c$, the last taken modulo $a$, are completely determined by the two numbers $\mu$, $\mu'$ by \Go{\Here-e-3-68-4}{(4)} and \Go{\Here-e-3-68-8}{(8)}, and they do not change if $\mu$, $\mu'$ are multiplied by a common factor relatively prime to $n$, that is, if they are replaced by another pair in the same \emph{row}. If we decompose $n$ in any way into two factors $a$, $\partial$, there are still
\[\frac{a}{e}\varphi(e)\]
distinct values modulo $a$, relatively prime to $e$, that we can take for $c$. Each of these choices leads to a pair of numbers $\mu$, $\mu'$ by the congruences
\Weq{e-3-68-10}{10}{\Folio{3}{234}\begin{aligned}
\mu &\equiv \alpha = a\alpha' + c\beta'\\
\mu' &\equiv \beta = \partial\beta'
\end{aligned} \pmod{n},}
where $\beta'$ is any number relatively prime to $a$ and $\alpha'$ is chosen so that $\alpha$, $\beta$ are relatively prime. It is also easy to see [by \Go{\Here-e-3-65-3}{\S~65, (3)}] that as long as $a$, $\partial$, $c$ stay the same, the pairs $\mu$, $\mu'$ determined by \Go{\Here-e-3-68-10}{(10)} belong to the same row.

We call the numbers $a$, $c$, $\partial$ (as in \Go{\Here-s-3-27}{\S~27}) the \emph{transformation numbers}, and $n$ the \emph{degree of transformation}.

\emph{Thus the system of numbers $a$, $c$, $\partial$ completely characterizes a row}, and the number of rows is equal to the number of these systems of numbers. This gives for the number $\psi(n)$ (\Go{\Here-s-3-63}{\S~63})
\Weq{e-3-68-11}{11}{\psi(n) = \sum \frac{a}{e}\varphi(e),}
where the sum is taken over all divisors $a$ of $n$.

It is of interest to prove this relation directly as well, and then we can drop the restriction that $n$ be odd. If we now use $\psi(n)$ to denote the sum \Go{\Here-e-3-68-11}{(11)}, we first get, for relatively prime $n'$, $n''$,
\[\psi(n')\psi(n'') = \psi(n'n'')\]
and so it remains only to determine the sum $\psi(n)$ when $n=p^\pi$ is a prime power. In this case $e$ is the smaller of the two divisors $a$, $\partial$, and if $a=\partial$, then $e=a$. Thus if we separate off the first and last terms of the sum $\psi(n)$, we get
\[\psi(p^\pi) = 1 + p^\pi + \sum\limits_{1<a\leqq\sqrt{n}}\varphi(a) + \sum\limits_{\sqrt{n}<a<n}\frac{a}{\partial}\varphi(\partial).\]

But
\[\varphi(a) = a\frac{p-1}{p}, \qquad \varphi(\partial) = \partial\frac{p-1}{p},\]
and therefore
\[\begin{aligned}
\psi(p^\pi) &= 1 + p^\pi + \frac{p-1}{p}\sum\limits_{1<a<n} a\\
&= 1 + p^\pi + (p-1)(1+p+p^2+\cdots p^{\pi-2}) = p^\pi\Bigl(1+\frac{1}{p}\Bigr).
\end{aligned}\]
\NFolio{3}{235}This gives for $\psi(n)$ the expression
\[\psi(n) = n\,\prod\Bigl(1+\frac{1}{p}\Bigr),\]
as in \Go{\Here-s-3-63}{\S~63}\footnote{Cf. Dedekind: Über die elliptischen Modulfunktionen. Journal f. Mathematik, vol. 83.}.

By \Go{\Here-e-3-68-7}{(7)}, we now substitute for $n\omega'$ in formulas \Go{\Here-e-3-68-6}{(6)} the expression
\[\frac{\displaystyle \gamma' + \delta'\frac{c+\partial\omega}{a}}{\displaystyle \alpha' + \beta'\frac{c+\partial\omega}{a}}\]
and can apply the linear transformations of the $f$-functions [\Go{\Here-e-3-40-4}{\S~40, (4)}, \Go{\Here-e-3-40-8}{(8)}, \Go{\Here-e-3-40-11}{(11)}]. In doing this we assume
\Weq{}{12}{c \equiv 0 \pmod{16},}
so that by \Go{\Here-e-3-68-3}{(3)} and \Go{\Here-e-3-68-8}{(8)},
\[\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} \equiv \begin{pmatrix} a^3, & 0 \\ 0, & a \end{pmatrix} \pmod{16}.\]

Let $\varrho$ denote the third root of unity
\Weq{}{13}{\varrho = e^{-\frac{2\pi i}{3}[\alpha'(\gamma'-\beta')-(\alpha'^2-1)\beta'\delta']}\, e^{\frac{2n\pi i}{3}[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta]}.}
Then we get
\Weq{}{14}{\begin{aligned}
P_{00} &= \varrho\,\frac{f\left(\dfrac{c+\partial\omega}{a}\right)}{f(\omega)^n},\\
P_{01} &= \varrho\left(\frac{2}{a}\right)\frac{f_1\!\left(\dfrac{c+\partial\omega}{a}\right)}{f_1(\omega)^n},\\
P_{10} &= \varrho\left(\frac{2}{\partial}\right)\frac{f_2\!\left(\dfrac{c+\partial\omega}{a}\right)}{f_2(\omega)^n}.
\end{aligned}}

From the quotient
\Weq{}{15}{\frac{P_{10}}{P_{00}} = \left(\frac{2}{\partial}\right)\frac{f_2\left(\dfrac{c+\partial\omega}{a}\right)}{f\left(\dfrac{c+\partial\omega}{a}\right)}\left(\frac{f\omega}{f_2\omega}\right)^n}
we get, by \Go{\Here-e-3-54-3}{\S~54, (3)}, on setting
\[u(\omega) = \sqrt[4]{k,}\]
the quantities
\Weq{}{16}{\Folio{3}{236}\left(\frac{2}{\partial}\right)\frac{u\left(\dfrac{c+\partial\omega}{a}\right)}{u(\omega)^n}}
as roots of a modular equation, and this is Jacobi's modular equation\footnote{If $M$ is Jacobi's multiplier, then
\[\frac{(kk')^{\frac{n-1}{3}}}{M} = 4^{\frac{n-1}{3}} P_{11}^2 P_{00}^4.\]}.

If $n$ is not divisible by 3, we assume
\Weq{}{17}{c \equiv 0 \pmod{3}}
which gives $\varrho$ the value 1.

In the same way, we can apply the transformation of the $\eta$-function [\Go{\Here-e-3-38-15}{\S~38, (15)}, \Go{\Here-e-3-38-18}{(18)}, \Go{\Here-e-3-38-19}{(19)}] to the last of equations \Go{\Here-e-3-68-6}{(6)}, and we get
\Weq{e-3-68-18}{18}{P_{11} = \left(\frac{\beta}{\alpha}\right)\left(\frac{\beta'}{\alpha'}\right)\varrho\, i^{\frac{a-1}{2}}\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}}
(for this it would already suffice for $c$ to be divisible by 8). If $n$ is not divisible by 3 and $c$ is divisible by 3, then here too we put $\varrho=1$.

It is of interest to us to determine the sign in \Go{\Here-e-3-68-18}{(18)} only when $n$ is a square. But [by \Go{\Here-e-3-68-8}{(8)}] we have
\[\left(\frac{\beta}{\alpha}\right)\left(\frac{\beta'}{\alpha'}\right) = \left(\frac{\partial}{\alpha}\right)\left(\frac{\beta'}{\alpha\alpha'}\right) = \left(\frac{\partial}{\alpha}\right)\left(\frac{\beta'}{a}\right) = \left(\frac{\alpha}{\partial}\right)\left(\frac{\beta'}{a}\right)\]
[the last step by the law of quadratic reciprocity, since $\alpha \equiv 1 \pmod{4}$]. Now if $n$ is a square, then $a\!:\!e$, $\partial\!:\!e$ are squares as well, and we get
\[\left(\frac{\alpha}{\partial}\right)\left(\frac{\beta'}{a}\right) = \left(\frac{\alpha\beta'}{e}\right) = \left(\frac{c}{e}\right)\]
so that in this case
\[P_{11} = \varrho\, i^{\frac{a-1}{2}}\left(\frac{c}{e}\right)\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}.\]

Formulas \Go{\Here-e-3-68-10}{(10)}, which we set up to characterize a row, are a special case of a more general system, which we get by applying a linear transformation to $\alpha'$, $\beta'$ in \Go{\Here-e-3-68-10}{(10)}. We then have the following:

\NFolio{3}{237}If $a$, $b$, $c$, $\partial$ are four integers with no common divisor satisfying the condition
\[a\partial - bc = n,\]
we get the pairs of numbers $\mu$, $\mu'$ corresponding to a row by letting $\alpha'$, $\beta'$ in
\Weq{e-3-68-19}{19}{\begin{gathered}
\mu \equiv a\alpha' + c\beta' \\
\mu' \equiv b\alpha' + \partial\beta' \pmod{n}
\end{gathered}}
run through all and only those values for which $\mu$, $\mu'$ have no common divisor with $n$.

That two pairs of values $\mu$, $\mu'$ given by congruences \Go{\Here-e-3-68-19}{(19)} really do belong to the same row follows at once from \Go{\Here-e-3-65-3}{\S~65 (3)}. It is equally clear that \emph{all} pairs of numbers of a row are included in this form, since we can replace $\alpha'$, $\beta'$ by $h\alpha'$, $h\beta'$ when $h$ is relatively prime to $n$. That we get \emph{all rows} in this way is shown by formulas \Go{\Here-e-3-68-10}{(10)}.

\WSec{3}{69}{\Example{76}The invariant equation.}{The invariant equation.}
Among the transformation equations, one deserves particular attention: the one whose roots are the $\psi(n)$ quantities
\Weq{e-3-69-1}{1}{j\left(\frac{c+\partial\omega}{a}\right)}
or, by the specification \Go{\Here-e-3-68-19}{(19) of \S~68}, the identical quantities
\Weq{}{2}{j\left(\frac{c+\partial\omega}{a+b\omega}\right)}
where $j(\omega)$ is the invariant defined in \Go{\Here-s-3-46}{\S~46}.

This equation is called the \emph{invariant equation.}

By \Go{\Here-s-3-54}{\S~54} the function $j(\omega)$ can be expressed rationally in terms of $f(\omega)^{24}$, namely
\Weq{e-3-69-3}{3}{j(\omega) = \frac{[f(\omega)^{24} - 16]^3}{f(\omega)^{24}},}
so that by the results of the preceding section the quantities \Go{\Here-e-3-69-1}{(1)} are roots of an equation whose coefficients are rational functions of $\varkappa^2$.

But if for $f(\omega)$ in \Go{\Here-e-3-69-3}{(3)} we substitute one of the expansions found earlier, for example \Go{\Here-e-3-24-11}{\S~24, (11)},
\[f(\omega) = q^{-\frac{1}{24}} \prod\limits_{1,\,}^{\nu} (1+q^{2\nu-1}),\]
\NFolio{3}{238}we see that $j(\omega)$ can be expanded in a series in successive powers of $q^2$ of the form
\Weq{e-3-69-4}{4}{j(\omega) = q^{-2} + a_1 + a_2 q^2 + a_3 q^4 + \cdots,}
in which $a_1$, $a_2$, $a_3 \ldots$ are \emph{rational integers} that can be computed successively (for example, we find $a_1 = 744$, $a_2 = 196\,884$). Thus the expansions of the quantities \Go{\Here-e-3-69-1}{(1)} begin with
\Weq{}{5}{e^{-\frac{2\pi i c}{a}} e^{-\frac{2\pi i \partial}{a}\omega}}
\emph{and are therefore all distinct. The invariant equation is thus irreducible by \Go{\Here-s-3-65}{\S~65}.}

But there is a second route to this equation, and to transformation equations generally, which we shall now see first in the case of the invariant equation. This derivation rests on the theorems of \Go{\Here-s-3-54}{\S~54} on modular functions and holds also for \emph{even} $n$. The theorem that applies here is theorem 4 of \Go{\Here-s-3-54}{\S~54}:

I. \emph{Every modular function that remains unchanged under the two transformations}
\Weq{e-3-69-6}{6}{\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},}
\Weq{e-3-69-7}{7}{\Tight \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}}
\emph{is a rational function of $j(\omega)$.}

We first show that applying substitutions \Go{\Here-e-3-69-6}{(6)}, \Go{\Here-e-3-69-7}{(7)} permutes the $\nu$ quantities \Go{\Here-e-3-69-1}{(1)}. We have the composition
\Weq{e-3-69-8}{8}{\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ \lambda, & 1 \end{pmatrix}\begin{pmatrix} a, & 0 \\ c_1, & \partial \end{pmatrix},}
if we put
\Weq{e-3-69-9}{9}{c_1 = c + \partial - \lambda a,}
and since $j(\omega)$ is unchanged by every linear transformation, the effect of transformation \Go{\Here-e-3-69-6}{(6)} is this:
\[j\left(\frac{c+\partial\omega}{a}\right) \text{ goes to } j\left(\frac{c_1+\partial\omega}{a}\right).\]

Next we determine $a_2$, $\partial_2$, $c_2$ so that
\Weq{e-3-69-10}{10}{\begin{gathered}
\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_2, & 0 \\ c_2, & \partial_2 \end{pmatrix}, \\
\alpha\delta - \beta\gamma = 1.
\end{gathered}}

\NFolio{3}{239}For this we need
\Weq{e-3-69-11}{11}{\begin{gathered}
\alpha a_2 + \beta c_2 = 0 \\
\gamma a_2 + \delta c_2 = -\partial,
\end{gathered}}
\Weq{e-3-69-12}{12}{\Tight \begin{gathered}
\beta \partial_2 = a \\
\delta \partial_2 = c.
\end{gathered}}

Thus $\partial_2$ is determined as the greatest common divisor of $a$ and $c$, and, since $a_2\partial_2 = n$, this determines $a_2$ at the same time.

From the two equations \Go{\Here-e-3-69-12}{(12)} we now know $\beta$, $\delta$ as relatively prime numbers and can determine $\alpha$, $\gamma$ from the Diophantine equation
\[\alpha\delta - \beta\gamma = 1.\]
Once this is done, the two equations \Go{\Here-e-3-69-11}{(11)} give
\Weq{e-3-69-13}{13}{\begin{gathered}
a_2 = \partial\beta, \\
c_2 = -\partial\alpha,
\end{gathered}}
which also determines $c_2$ and shows at the same time that $\partial$ is the greatest common divisor of $a_2$, $c_2$. If we replace $\alpha$, $\gamma$ by another solution $\alpha + h\beta$, $\gamma + h\delta$, then $c_2$ merely changes by a multiple of $a_2$.

Thus the effect of transformation \Go{\Here-e-3-69-7}{(7)} is this:
\[j\left(\frac{c+\partial\omega}{a}\right) \text{ is carried to } j\left(\frac{c_2+\partial_2\omega}{a_2}\right).\]

Now if we form a \emph{symmetric} function of all the quantities \Go{\Here-e-3-69-1}{(1)}, for example, for an indeterminate $x$, the product
\[\prod\left[x - j\left(\frac{c+\partial\omega}{a}\right)\right],\]
this function is unchanged by transformations \Go{\Here-e-3-69-6}{(6)}, \Go{\Here-e-3-69-7}{(7)}, and so by the theorem just mentioned it is a \emph{rational function} of $j(\omega)$. It is also an integral rational function of degree $\nu$ in $x$ with leading term $x^{\nu}$, and we denote it by $F_n[x, j(\omega)]$. The equation
\Weq{e-3-69-14}{14}{F_n[x, j(\omega)] = 0}
has the quantities $j\left(\dfrac{c+\partial\omega}{a}\right)$ as its roots and is the \emph{invariant equation}, whose most important properties we now derive.

1. The invariant equation is \emph{irreducible} if we take as our domain of rationality the collection of all rational functions of
\NFolio{3}{240}$j(\omega)$ with arbitrary numerical coefficients. For if any rational equation
\Weq{e-3-69-15}{15}{\Phi[j(n\omega),\ j(\omega)] = 0,}
holds, then any linear transformation
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\]
may be applied to it; and by \Go{\Here-e-3-29-5}{\S~29, (5)}, if
\[\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}\]
is any transformation of the $n$th order, the linear transformations
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad
\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
can always be chosen so that
\Weq{}{16}{\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix} = \begin{pmatrix} 1, & 0 \\ 0, & n \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.}

But it follows that equation \Go{\Here-e-3-69-15}{(15)}\Sic{3x591} is satisfied by \emph{every} one of the quantities
\[j\left(\frac{c+\partial\omega}{a+b\omega}\right)\]
and hence also by every one of the quantities \Go{\Here-e-3-69-1}{(1)}. Since the quantities \Go{\Here-e-3-69-1}{(1)} are distinct, this proves the irreducibility of \Go{\Here-e-3-69-14}{(14)}.

2. The function
\Weq{e-3-69-17}{17}{F_n[x, j(\omega)] = \prod\left[x - j\left(\frac{c+\partial\omega}{a}\right)\right]}
has a finite value for every finite value of $\omega$ with positive imaginary part, and hence for every \emph{finite value} of $j(\omega)$; it is therefore an \emph{integral} rational function of $j(\omega)$.

If, further, we use \Go{\Here-e-3-69-4}{(4)}\Sic{3x592} to find the leading term of the expansion of the function \Go{\Here-e-3-69-17}{(17)} in powers of $q$, we get
\[(-1)^{\nu} e^{-2\pi i \Sigma \frac{c}{a}} e^{-2\pi i \omega \Sigma \frac{\partial}{e}\varphi(e)} = C q^{-2\nu}\]
where $C$ is a finite constant. Therefore
\[j(\omega)^{-\nu} F_n[x, j(\omega)]\]
is finite when $j(\omega)$ is infinite, that is, the degree of $F_n[x, j(\omega)]$ in $j(\omega)$ is likewise $\nu$.

\NFolio{3}{241}3. We have
\[F_n[j(n\omega), j(\omega)] = 0\]
and if we replace $n\omega$ by $\omega$,
\[F_n\Bigl[j(\omega), j\Bigl(\frac{\omega}{n}\Bigr)\Bigr] = 0.\]

Now since $j\left(\dfrac{\omega}{n}\right)$ is likewise a root of the invariant equation, the two equations of degree $\nu$,
\[F_n[x, j(\omega)] = 0, \quad F_n[j(\omega), x] = 0,\]
have one root in common. Consequently, since the first is irreducible and they have the same degree, they have all their roots in common. Hence
\[F_n(x, y) = C F_n(y, x)\]
for indeterminate values of the variables $x$, $y$ and a constant $C$. So also, on interchanging $x$ with $y$,
\[F_n(y, x) = C F_n(x, y)\]
and thus $C^2 = 1$, or
\[F_n(x, y) = \pm F_n(y, x).\]

If now we put $x = y$, it follows that
\[F_n(y, y) = \pm F_n(y, y),\]
and thus, if the lower sign holds,
\[F_n(y, y) = 0.\]

But this is possible only when $n = 1$ [when $F_1(x, y) = x - y$], since otherwise $F_n(x, y)$ would have to be divisible by $x - y$, contrary to irreducibility. So as soon as $n > 1$ we always have
\Weq{}{18}{F_n(x, y) = F_n(y, x).}

4. Let
\[n = n' n'', \quad \nu' = \psi(n'), \quad \nu'' = \psi(n'')\]
with $n'$, $n''$ \emph{having no common divisor}, and let $x_1, x_2, \dots x_{\nu''}$ be the roots of the equation
\Weq{e-3-69-19}{19}{F_{n''}[x, j(\omega)] = 0.}

The product
\Weq{}{20}{F_{n'}(x, x_1)\, F_{n'}(x, x_2) \dots F_{n'}(x, x_{\nu''}),}
whose degree in $x$ is
\[\nu = \psi(n) = \psi(n') \psi(n''),\]
depends rationally on $j(\omega)$ as a symmetric function of the roots of \Go{\Here-e-3-69-19}{(19)}, and vanishes for
\[x = j\left(\frac{\omega}{n' n''}\right),\]
\NFolio{3}{242}that is, for a root of the equation $F_n[x, j(\omega)] = 0$. Thus, because the latter equation is irreducible and the degrees and the coefficients of $x^{\nu}$ are equal,
\Weq{}{21}{F_n[x, j(\omega)] = F_{n'}(x, x_1)\, F_{n'}(x, x_2) \dots F_{n'}(x, x_{\nu''}).}

5. If $n = p^{\pi}$ is a prime power, the degree of the function $F_n[x, j(\omega)]$ is $p^{\pi-1}(p+1)$, and the equation
\Weq{e-3-69-22}{22}{F_{p^{\pi-1}}[x, j(\omega)] = 0}
is of degree
\[\nu' = p^{\pi-2}(p+1).\]
We denote its roots by $x_1, x_2, \dots x_{\nu'}$.

The product
\[P = F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{\nu'})\]
is of degree $\nu'(p+1) = p^{\pi-2}(p+1)^2$ in $x$; it depends symmetrically on the roots of \Go{\Here-e-3-69-22}{(22)}, hence rationally on $j(\omega)$, and vanishes for
\[x = j\left(\frac{\omega}{p^{\pi}}\right).\]
Therefore $P$ is divisible by $F_n[x, j(\omega)]$.

But the degree of $P$ is higher than that of $F_n$. If we take
\[x_1 = j\left(\frac{p^{\pi-2}c + \omega}{p^{\pi-1}}\right),\]
where $c$ can have any of the values $0, 1, 2, \dots p-1$, then $F_p(x, x_1)$ vanishes for
\[x = j\left(\frac{\omega}{p^{\pi-2}}\right),\]
that is, $p$ of the factors of $P$ have a certain factor in common with $F_{p^{\pi-2}}[x, j(\omega)]$. It follows that $P$ is divisible by
\[\{F_{p^{\pi-2}}[x, j(\omega)]\}^p,\]
and hence, as we see by comparing degrees and leading terms,
\Weq{e-3-69-23}{23}{F_{p^{\pi}}[x, j(\omega)] = \dfrac{F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{\nu'})}{\{F_{p^{\pi-2}}[x, j(\omega)]\}^p}.}

This formula has an exception when $\pi = 2$, for in that case the degree of the function on the right is still too high. But in this case \emph{each} of the $p+1$ factors of the product $P$ has the divisor $x - j(\omega)$, precisely because each $x_i$ is a root of the equation $F_p[x, j(\omega)] = 0$\Sic{3x593}, and formula \Go{\Here-e-3-69-23}{(23)} is replaced by
\Weq{}{24}{F_{p^2}[x, j(\omega)] = \dfrac{F_p(x, x_1)\, F_p(x, x_2) \dots F_p(x, x_{p+1})}{[x - j(\omega)]^{p+1}}.}

\NFolio{3}{243}This reduces the solution of the invariant equation $F_n = 0$ to the successive solution of cases in which $n$ is a \emph{prime number}.

6. When we derive the transformation equations from the division equations, it is clear from the start that their numerical coefficients are rational numbers, whereas the second derivation at first tells us nothing about the numerical coefficients. But we can prove afterward that these coefficients are not only \emph{rational} numbers but also \emph{integers}, and at the same time arrive at an important theorem about the divisibility of these coefficients.

If we can prove that when $p$ is prime the coefficients in $F_p(x, y)$ are integers, then the same follows from 4 and 5 for every composite $n$.

By \Go{\Here-e-3-69-4}{(4)}, $j(\omega)$ can be expanded in a series of the form
\Weq{e-3-69-25}{25}{j(\omega) = q^{-2} \sum\limits_{0,\,\infty}^{h} a_h q^{2h},}
whose coefficients $a_h$ are integers, with $a_0 = 1$.

If we take the $p$th power of this expansion, with $p$ prime, and note Fermat's theorem, which holds for every integer,
\[a^p \equiv a \pmod{p},\]
it follows that
\Weq{}{26}{j(\omega)^p = q^{-2p} \sum\limits_{0,\,\infty}^{h} a_h q^{2hp} + p\, q^{-2(p-1)} \sum\limits_{0,\,\infty}^{h} b_h q^{2h},}
where the $b_h$ are also integers. On the other hand, if we replace $\omega$ by $p\omega$ in \Go{\Here-e-3-69-25}{(25)}, we have
\Weq{e-3-69-27}{27}{j(p\omega) = q^{-2p} \sum\limits_{0,\,\infty}^{h} a_h q^{2hp}}
and from this, on putting
\[j(\omega) = u, \quad j(p\omega) = v,\]
we get
\[u^p - v = p\, q^{-2(p-1)} \sum\limits_{0,\,\infty}^{h} b_h q^{2h},\]
which we can also write as
\Weq{e-3-69-28}{28}{(u^p - v)(u - v^p) = p\, q^{-2(p^2+p-1)} \sum\limits_{0,\,\infty}^{h} c_h q^{2h},}
where $c_h$ denotes a third system of integers.

Now in $F_p(x, y)$ the highest terms in $x, y$ are $x^{p+1} + y^{p+1}$, and accordingly we put
\Weq{e-3-69-29}{29}{F_p(x, y) = (x^p - y)(x - y^p) - \sum\limits_{0,\,p}^{h,k} c_{h,k} x^h y^k,}
\NFolio{3}{244}where $c_{h,k}$ are the coefficients to be determined, which by 3 satisfy the condition
\[c_{h,k} = c_{k,h}.\]
To determine them, we put in \Go{\Here-e-3-69-29}{(29)}
\[x = u, \quad y = v,\]
which makes $F_p$ vanish, and get
\Weq{e-3-69-30}{30}{(u^p - v)(u - v^p) = \sum\limits^{h,k} c_{h,k} u^h v^k.}

It follows first that we must have
\[c_{p,p} = 0,\]
since by \Go{\Here-e-3-69-28}{(28)} the power $q^{-2(p^2+p)}$ cannot occur in the expansion (of the left-hand side) in powers of $q$. We can now put \Go{\Here-e-3-69-30}{(30)}\Sic{3x594} in the form
\Weq{e-3-69-31}{31}{(u^p - v)(u - v^p) = \sum\limits_{0,\,p}^{h} \sum\limits_{0,\,h-1}^{k} c_{h,k}(u^h v^k + u^k v^h) + \sum\limits_{0,\,p-1}^{h} c_{h,h} u^h v^h.}

Here we are to substitute the expansions of
\[u^h v^k + u^k v^h, \quad u^h v^h\]
in powers of $q$, as given by \Go{\Here-e-3-69-25}{(25)} and \Go{\Here-e-3-69-27}{(27)}. Their leading terms
\[q^{-2(hp+k)}, \quad q^{-2h(p+1)}\]
have coefficient 1.

On the right-hand side of \Go{\Here-e-3-69-31}{(31)} no two terms occur whose expansions begin with the same power of $q$, for from
\[hp + k = h'p + k'\]
it follows that $k \equiv k' \pmod{p}$ and hence, since $k$ and $k'$ are $< p$, that $k = k'$, $h = h'$. If, then, we arrange the series representing the two sides of \Go{\Here-e-3-69-31}{(31)} in ascending powers of $q$, and equate the coefficients of like powers, we get a series of linear equations for the unknowns $c_{h,k}$, each successive equation containing only \emph{one} new unknown, and that with coefficient 1. The known terms in these equations supplied by the left-hand side are, by \Go{\Here-e-3-69-28}{(28)}, all \emph{integers divisible by $p$}, so that for the $c_{h,k}$ we likewise get integer values divisible by $p$. Thus we have
\Weq{e-3-69-32}{32}{F_p(x, y) = (x^p - y)(x - y^p) - p \sum\limits_{0,\,p}^{h,k} a_{h,k} x^h y^k,}
\NFolio{3}{245}where the $a_{h,k}$ are integers that satisfy the conditions
\[a_{h,k} = a_{k,h}, \quad a_{p,p} = 0.\]

\WSec{3}{70}{Transformation equations of the first level.}{Transformation equations of the first level.}
The invariant equation is of great theoretical importance, partly because it holds generally (even for even $n$), and partly because of the ease with which the linear transformations can be applied to $j(\omega)$. But actually computing this equation turns out to be so complicated, and the numerical coefficients are so large, that so far the computation has been carried out only in the simplest case, $p=2$. By using other modular functions, on the other hand, we can get much simpler transformation equations.

About the principle to be used here, we make the following observation:

Suppose we have any system of $\nu$ functions of $\omega$, corresponding to the $\nu$ systems of transformation numbers $a$, $c$, $\partial$, and that the functions, which we shall denote by
\Weq{e-3-70-1}{1}{\Phi_{a,c,\partial},}
are permuted among themselves, \emph{isomorphically} with the functions
\Weq{e-3-70-2}{2}{j\left(\frac{c+\partial\omega}{a}\right),}
by the substitutions
\Weq{e-3-70-3}{3}{\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+1).}
Then \Go{\Here-e-3-70-1}{(1)} can be expressed \emph{rationally} in terms of \Go{\Here-e-3-70-2}{(2)} and $j(\omega)$, for the function
\Weq{e-3-70-4}{4}{F_n[x,j(\omega)] \sum\limits^{a,c,\partial} \frac{\Phi_{a,c,\partial}}{x-j\left(\frac{c+\partial\omega}{a}\right)} = \Psi[x,j(\omega)]}
remains unchanged under the substitutions \Go{\Here-e-3-70-3}{(3)} and is therefore (for an indeterminate $x$) a \emph{rational function} of $j(\omega)$, and moreover an integral rational function of $x$ of degree at most $\nu-1$; $F_n[x,j(\omega)]$ has the same meaning as in \Go{\Here-e-3-69-17}{(17) of the preceding section}, and $\nu=\psi(n)$ is the degree of this function in $x$. But from \Go{\Here-e-3-70-4}{(4)}, by setting
\[x = j\left(\frac{c+\partial\omega}{a}\right),\]
we get:
\Weq{e-3-70-5}{5}{\Folio{3}{246}\Phi_{a,c,\partial} = \frac{\Psi\left[j\left(\frac{c+\partial\omega}{a}\right), j(\omega)\right]}{F'\left[j\left(\frac{c+\partial\omega}{a}\right)\right]}.}

Thus $\Phi_{a,c,\partial}$ belongs to the algebraic field consisting of the rational functions of $j\left(\frac{c+\partial\omega}{a}\right)$ and $j(\omega)$, and we can apply the theorems of Vol.~I, \Go{\Here-s-1-144}{\S~151}. It follows from them that the $\nu$ quantities $\Phi_{a,c,\partial}$ are the roots of an equation of degree $\nu$ whose coefficients depend rationally on $j(\omega)$. If the $\nu$ quantities $\Phi_{a,c,\partial}$ are distinct from one another, this equation is \emph{irreducible}. We call such an equation a first-\Example{149}level \emph{transformation equation belonging to the degree of transformation $n$}\footnote{In the first edition I called these equations ``\emph{invariant transformation equations}''. Klein objected to this term (Vorlesungen über ausgewählte Kapitel der Zahlentheorie, lithographed booklet, Göttingen 1897). I adopt Klein's suggestion in now calling these equations ``\emph{transformation equations of the first level}'', without going further here into the reasons for this term.}. Every other quantity of the field can be expressed rationally in terms of such a $\Phi_{a,c,\partial}$ and $j(\omega)$.

If the functions $\Phi_{a,c,\partial}$ have the property that they remain finite for every finite value of $\omega$ with positive imaginary part, and hence for every finite $j(\omega)$, then the function $\Psi[x,j(\omega)]$ in \Go{\Here-e-3-70-4}{(4)} is an \emph{integral function} in $j(\omega)$ as well. Formula \Go{\Here-e-3-70-5}{(5)} could therefore fail only at those \emph{special values} of $\omega$ for which two roots of the invariant equation become equal.

If the $\nu$ quantities $\Phi_{a,c,\partial}$ are not all distinct, they fall into rows of equal size, with equal quantities in each, and the equation of degree $\nu$ to be derived from \Go{\Here-e-3-70-5}{(5)} is a power of an irreducible equation that we may on occasion also call a transformation equation (Vol.~I, \Go{\Here-s-1-144}{\S~151}, 2).

If the quantities $\Phi_{a,c,\partial}$ are chosen so that they do not become infinite for any finite $\omega$ with positive imaginary part, they remain finite for every finite $j(\omega)$. It follows that the coefficients in the function of degree $\nu$
\Weq{e-3-70-6}{6}{\prod(x-\Phi_{a,c,\partial})}
are \emph{integral rational functions} of $j(\omega)$, that is, the $\Phi_{a,c,\partial}$ are \emph{integral algebraic functions} of $j(\omega)$.

\NFolio{3}{247}If we arrange the functions $\Phi_{a,c,\partial}$, say by suitably choosing constants still at our disposal in them, so that they remain finite even for infinite imaginary $\omega$, that is, for $q=0$, then these functions are finite even for infinite $j(\omega)$, and the coefficients in \Go{\Here-e-3-70-6}{(6)} are constant. But this is possible only if the $\Phi_{a,c,\partial}$ are \emph{all equal to one and the same constant $C$}. If we know $\Phi_{a,c,\partial}$ as a rational function of another quantity $\Psi_{a,c,\partial}$, then $\Phi_{a,c,\partial} = C$ is either an \emph{identity} or a \emph{transformation equation} for $\Psi_{a,c,\partial}$.

\WSec{3}{71}{The transformation equations for $\gamma_2$ and $\gamma_3$.}{The transformation equations for γ₂ and γ₃.}
We get transformation equations of the first level first by considering the functions in \Go{\Here-e-3-54-4}{\S~54, (4)}, \Go{\Here-e-3-54-5}{(5)}:
\[\gamma_2(\omega) = \sqrt[3]{j(\omega)}, \quad \gamma_3(\omega) = \sqrt{j(\omega)-1728}.\]

If $n$ is not divisible by 3, we can choose the numbers $a$, $c$, $\partial$ so that \emph{$c$ is always divisible by 3}.

Now by \Go{\Here-e-3-54-15}{\S~54, (15)}, a linear transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ acts on the function $\gamma_2(\omega)$ as follows:
\[\gamma_2\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = e^{-\frac{2\pi i}{3}(\alpha\gamma+\beta\delta-\alpha\beta-\alpha^2\beta\delta)} \gamma_2(\omega).\]

In the compositions \Go{\Here-e-3-69-8}{(8)}, \Go{\Here-e-3-69-10}{(10) of \S~69} we have
\[\lambda \equiv n, \quad \delta \equiv 0 \pmod{3},\]
and we can then still choose $\alpha$ so that $\alpha$, and hence $c_2$, is also divisible by 3.

It follows that the two substitutions
\[(\omega, \omega+1), \quad \left(\omega, -\frac{1}{\omega}\right)\]
merely permute the $\nu$ functions
\Weq{}{1}{\gamma_2\left(\frac{c+\partial\omega}{a}\right) \gamma_2(\omega)^{-n}}
among themselves, so these are the roots of a transformation equation of the first level.

Second, if $n$ is an \emph{odd} number, take $c$ to be \emph{even}.

\NFolio{3}{248}For the function $\gamma_3(\omega)$ we have [by \Go{\Here-e-3-54-15}{\S~54, (15)}]:
\[\gamma_3\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = (-1)^{\alpha\gamma+\beta\gamma+\beta\delta} \gamma_3(\omega),\]
and in the compositions \Go{\Here-e-3-69-8}{(8)}, \Go{\Here-e-3-69-10}{(10), \S~69}, we have:
\[\lambda \equiv 1, \quad \alpha \equiv \delta \equiv 0 \pmod{2}.\]

Thus the $\nu$ quantities
\Weq{}{2}{\gamma_3\left(\frac{c+\partial\omega}{a}\right) \gamma_3(\omega)}
are interchanged among themselves and so are likewise the roots of a transformation equation of the first level.

To form the first of these equations for the simplest case, $n=2$, note the relation [\Go{\Here-e-3-54-5}{\S~54, (5)}]:
\Weq{}{3}{\gamma_2(\omega) = \frac{f(\omega)^{24}-16}{f(\omega)^8} = \frac{f_1(\omega)^{24}+16}{f_1(\omega)^8} = \frac{f_2(\omega)^{24}+16}{f_2(\omega)^8},}
from which, by
\[f_1(2\omega) f_2(\omega) = \sqrt{2} \qquad [\S\,34, (16)],\]
it follows that:
\Weq{}{4}{\begin{gathered}
\gamma_2(2\omega) = \frac{2^8+f_2(\omega)^{24}}{f_2(\omega)^{16}} \\[4pt]
\gamma_2\left(\frac{\omega}{2}\right) = \frac{2^8+f_1(\omega)^{24}}{f_1(\omega)^{16}} \\[4pt]
\gamma_2\left(\frac{\omega+3}{2}\right) = \frac{2^8-f(\omega)^{24}}{f(\omega)^{16}}. \qquad [\S\,34, (13)].
\end{gathered}}

If we denote these three quantities by $x$, $x_0$, $x_1$, the relations \Go{\Here-e-3-54-6}{(6)}, \Go{\Here-e-3-54-8}{(8), \S~54}, give
\[\begin{aligned}
x + x_0 + x_1 &= \gamma_2(\omega)^2 \\
xx_0 + xx_1 + x_0x_1 &= 495\,\gamma_2(\omega) \\
xx_0x_1 &= -j(\omega) + 2^4\cdot3^3\cdot5^3,
\end{aligned}\]
so that $x$, $x_0$, $x_1$ are the roots of the equation
\Weq{e-3-71-5}{5}{x^3 - \gamma_2(\omega)^2 x^2 + 5\cdot9\cdot11\cdot\gamma_2(\omega) x + j(\omega) - 2^4\cdot3^3\cdot5^3 = 0.}

The equation whose roots are the cubes of the roots of \Go{\Here-e-3-71-5}{(5)} is the invariant equation for $n=2$ and can be computed from it without difficulty.

\WSec{3}{72}{Multiplier equations of the first level.}{Multiplier equations of the first level.}
Among the multiplier equations, we shall consider here those whose roots are the various powers of $P_{11}$ multiplied by powers of $\gamma_2(\omega)$, $\gamma_3(\omega)$, and whose coefficients
\NFolio{3}{249}depend rationally on $j(\omega)$. We call these equations \emph{multiplier equations of the first level}\footnote{These equations have been studied in particular detail by Kiepert, first in several papers in Crelle's Journal, vol.~87, 88, 95, and most fully in the papers in Mathematische Annalen, vol.~26, 33. See also F. Klein, Mathematische Annalen, vol.~14, 15, and the lithographed lectures mentioned above.}.

We consider the quantities [\Go{\Here-e-3-68-18}{\S~68, (18)}\Sic{3x595}]
\Weq{}{1}{P_{c,\partial,a} = i^{\frac{a-1}{2}}\left(\frac{c}{e}\right)\sqrt{\partial}\,\frac{\eta\left(\dfrac{c+\partial\,\omega}{a}\right)}{\eta(\omega)},}
and the effect on them of the transformations
\[\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}.\]
This effect is given by formulas \Go{\Here-e-3-69-8}{(8)} to \Go{\Here-e-3-69-13}{(13) of \S~69}, according to which [since $c_1 \equiv c \pmod{e}$]
\[P_{c,\partial,a} \text{ under } (\omega, \omega+1) \text{ is carried to } e^{\frac{\pi i(\lambda-1)}{12}} P_{c_1,\partial,a},\]
and
\Weq{e-3-72-2}{2}{\text{under } \left(\omega, -\frac{1}{\omega}\right)\text{, the image is } \sqrt{\frac{\partial}{\partial_2}}\,\frac{i^{\frac{a-a_2}{2}}}{\sqrt{-i\omega}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right) E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta, \end{matrix}\ \frac{c_2+\partial_2\,\omega}{a_2}\right) P_{c_2,\partial_2,a_2},}
where $E$ has the meaning given in \Go{\Here-e-3-38-15}{\S~38, (15)}. But we have [\Go{\Here-e-3-69-11}{\S~69, (11)}, \Go{\Here-e-3-69-12}{(12)}]
\[\sqrt{\partial}\,\sqrt{\alpha+\beta\,\frac{c_2+\partial_2\,\omega}{a_2}} = \sqrt{\partial_2\,\omega},\]
and so, if we set
\[E\!\left(\begin{matrix}\alpha, & \beta \\ \gamma, & \delta, \end{matrix}\ \frac{c_2+\partial_2\,\omega}{a_2}\right) = r\,\sqrt{-i\omega}\,\sqrt{\frac{\partial_2}{\partial}},\]
\[\Tight r = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{\pi i}{12}\left[\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma\right]}\]
is \emph{a 24th root of unity}, and under the interchange
\[\left(\omega, -\frac{1}{\omega}\right),\]
\[\Tight P_{c,\partial,a} \text{ is carried to } r\,i^{\frac{a-a_2}{2}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right) P_{c_2,\partial_2,a_2}.\]

\NFolio{3}{250}From this we conclude, as above:

1. \emph{For any $n$ the quantities}
\[P^{24}_{c,\partial,a}\]
\emph{are the roots of a transformation equation.}

If $n$ is not divisible by 3, we may assume that the $c, c_2, c_1$ are divisible by 3. Then we have
\[\lambda \equiv n, \quad \alpha \equiv 0, \quad \delta \equiv 0 \pmod{3}.\]

Thus, as follows from \Go{\Here-e-3-38-15}{\S~38, (15)}, $r$ is an \emph{eighth root of unity}. If we also note that
\[\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), \quad
\gamma_2\left(-\frac{1}{\omega}\right) = \gamma_2(\omega), \quad \text{[\S\,54, (14)]},\]
we have the theorem:

2. \emph{If $n$ is not divisible by 3 and $c$ is divisible by 3, the quantities}
\[P^{8}_{c,\partial,a}\,\gamma_2(\omega)^{n-1}\]
\emph{are roots of a transformation equation.}

To apply this to the simplest case, $n=2$, we set
\Weq{}{3}{x = 16\,\frac{\eta(2\omega)^8}{\eta(\omega)^8}, \quad
x_0 = \frac{\eta\left(\dfrac{\omega}{2}\right)^8}{\eta(\omega)^8}, \quad
x_1 = \frac{\eta\left(\dfrac{\omega+3}{2}\right)^8}{\eta(\omega)^8},}
and then $x, x_0, x_1$ are nothing other than our functions
\[f_2(\omega)^8, \quad f_1(\omega)^8, \quad -f(\omega)^8. \qquad \text{[\S\,34, (9)]}.\]
These, as we have already seen [\Go{\Here-e-3-54-8}{\S~54, (8)}], are the roots of the cubic equation
\Weq{}{4}{x^3 - x\,\gamma_2(\omega) + 16 = 0.}

The fact that $f_2^8, f_1^8, -f^8$ are themselves roots of a transformation equation for degree of transformation 2 explains why, on adjunction of these quantities, and hence also on adjunction of $\varkappa^2$, the transformation equations belonging to an even $n$ become reducible.

If $n$ is an odd number, take $c$ to be \emph{divisible by 4}. Then [\Go{\Here-e-3-69-9}{\S~69, (9)}, \Go{\Here-e-3-69-11}{(11)}, \Go{\Here-e-3-69-12}{(12)}] we have
\[\lambda \equiv n \pmod{4}\]
and
\[\alpha \equiv 0, \quad \delta \equiv 0, \quad \beta \equiv a\,\partial_2, \quad \gamma \equiv -\partial\,a_2 \pmod{4},\]
so we get
\[r^6 = (-1)^{\frac{\beta-1}{2}} = (-1)^{\frac{n-1}{2}}(-1)^{\frac{a-a_2}{2}},\]
\NFolio{3}{251}and from this, taking account of
\[\gamma_3(\omega+1) = -\gamma_3(\omega), \quad
\gamma_3\left(-\frac{1}{\omega}\right) = -\gamma_3(\omega): \qquad \text{[\S\,54, (14)]},\]
we have the following:

3. \emph{If $n$ is odd and $c$ is divisible by 4, the quantities}
\[P^{6}_{c,\partial,a}\,\gamma_3(\omega)^{\frac{n-1}{2}}\]
\emph{are roots of a multiplier equation. If $n \equiv 1 \pmod{4}$, the same holds for} $P^{6}_{c,\partial,a}$.

As an example we choose $n=3$ and set
\Weq{e-3-72-5}{5}{x = 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6, \quad
x_0 = -\left(\frac{\eta\left(\dfrac{\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad
x_1 = -\left(\frac{\eta\left(\dfrac{4+\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad
x_2 = -\left(\frac{\eta\left(\dfrac{8+\omega}{3}\right)}{\eta(\omega)}\right)^6.}

The coefficients of the equation with these quantities as roots are rational functions of $\gamma_3(\omega)$, and since none of the quantities \Go{\Here-e-3-72-5}{(5)} becomes infinite for a finite value of $\gamma_3$, they are \emph{integral} functions of $\gamma_3$. By 3, we can therefore write this equation in the form
\[x^4 + A_1\gamma_3 x^3 + A_2 x^2 + A_3 \gamma_3 x + A_4 = 0,\]
where $A_1, A_2, A_3, A_4$ are integral rational functions of $j(\omega)$. First we get $A_4$ as the product $x x_0 x_1 x_2$, which cannot vanish for any value of $j(\omega)$ and must therefore be constant. From the beginning of the expansion [\Go{\Here-s-3-24}{\S~24}]
\Weq{e-3-72-6}{6}{\begin{aligned}
x &= 27\,q\dots,\\
x_0 &= -q^{-\frac{1}{3}}\dots,\\
x_1 &= -e^{\frac{2\pi i}{3}}q^{-\frac{1}{3}}\dots,\\
x_2 &= -e^{-\frac{2\pi i}{3}}q^{-\frac{1}{3}}\dots,\\
\gamma_3 &= q^{-1}\dots,
\end{aligned}}
we thus find
\[A_4 = -27.\]

Further, we have
\[-A_1\gamma_3 = x + x_0 + x_1 + x_2.\]

Since the right-hand side, when $\gamma_3$ is infinite, that is, at $q=0$, does not even become infinite to the first order, $A_1$ must vanish.

\NFolio{3}{252}From
\[-A_3\gamma_3 = x x_0 x_1 x_2\left(\frac{1}{x}+\frac{1}{x_0}+\frac{1}{x_1}+\frac{1}{x_2}\right)\]
and \Go{\Here-e-3-72-6}{(6)} we find that $A_3$ has the constant value 1. But to determine $A_2$ we have to take the expansion one term further. In
\[x_0^4 + \gamma_3 x_0 - 27 = -A_2 x_0^2\]
we substitute for $x_0$ the expansion
\[x_0 = -q^{-\frac{1}{3}} + 6\,q^{\frac{1}{3}} + \cdots\]
and find $A_2 = 18$, so the equation we wanted is:
\Weq{e-3-72-7}{7}{x^4 + 18\,x^2 + \gamma_3\,x - 27 = 0.}

\emph{If $n$ is odd and not divisible by 3, take $c$ to be divisible by 12.}

We then have
\[\lambda \equiv n, \quad \alpha \equiv 0, \quad \delta \equiv 0, \quad
\beta \equiv a\,\partial_2, \quad \gamma \equiv -\partial\,a_2 \pmod{12},\]
and
\[r^2 = (-1)^{\frac{\beta-1}{2}} = (-1)^{\frac{n-1}{2}}(-1)^{\frac{a-a_2}{2}},
\Sic{3x596}\]
giving the theorem:

4. \emph{If $n$ is relatively prime to 6 and $c$ is divisible by 12, the quantities}
\[P^{2}_{c,\partial,a}\,\gamma_2(\omega)^{n-1}\,\gamma_3(\omega)^{\frac{n-1}{2}}\]
\emph{are roots of a multiplier equation of the first level.}

Since the functions $P^2$ do not become infinite or zero for any finite value of $j(\omega)$, we conclude that the coefficients of the equation whose roots are the $P^2$ are \emph{integral rational functions of} $\gamma_2, \gamma_3$ and \emph{that the last coefficient is a constant}.

If $n$ is a prime $p$, the roots of this equation are
\[x = p\left(\frac{\eta(p\omega)}{\eta(\omega)}\right)^2, \quad
x_h = (-1)^{\frac{p-1}{2}}\left(\frac{\eta\left(\dfrac{12h+\omega}{p}\right)}{\eta(\omega)}\right)^2
\quad h=0,1,\dots,p-1,\]
and the leading terms of the expansions are as follows:
\[x = p\,q^{\frac{p-1}{6}}\dots, \quad
x_h = (-1)^{\frac{p-1}{2}}e^{\frac{2\pi i h}{p}}q^{-\frac{p-1}{6p}}\dots,\]
which gives the value $(-1)^{\frac{p-1}{2}}p$ for the last coefficient. From the fact that the first term in the expansion of
\NFolio{3}{253}$j(\omega)$ in powers of $q$ has coefficient 1, it is easy to conclude that the numerical coefficients in these equations are \emph{rational integers}.

For $p=5$ the equation in question has the form:
\[x^6 + A_1\gamma_2^2x^5 + A_2\gamma_2x^4 + A_3x^3 + A_4\gamma_2x + 5 = 0,\]
where the $A_1$, $A_2$, $A_3$, $A_4$ are integral rational functions of $j(\omega)$ and, as is easy to see, are constant.

The leading terms give at once
\[A_1 = 0, \quad A_2 = 0, \quad A_4 = -1.\]

But to determine $A_3$, we take the expansion of $x_0$ as far as the next term:
\[x_0 = q^{-\frac{2}{15}}\Bigl(1 - 2q^{\frac{2}{5}}\dots\Bigr),
\Sic{3x597}\]
which gives $A_3 = 10$; so for $n=5$ the multiplier equation is
\Weq{e-3-72-8}{8}{x^6 + 10x^3 - \gamma_2x + 5 = 0.}

In the same way we compute the equations for $p=7$, $p=11$, using the expansions of $x_0$:
\[p=7:\ x_0 = -q^{-\frac{1}{7}}\Bigl(1 - 2q^{\frac{2}{7}} - q^{\frac{4}{7}} + 2q^{\frac{6}{7}}\dots\Bigr)\]
and
\[p=11:\ x_0 = -q^{-\frac{5}{33}}\Bigl(1 - 2q^{\frac{2}{11}} - q^{\frac{4}{11}} + 2q^{\frac{6}{11}} + q^{\frac{8}{11}} + 2q^{\frac{10}{11}} + \dots\Bigr),\]
while for $\gamma_2(\omega)$, $\gamma_3(\omega)$ we always need only the first terms. This gives
\Weq{}{9}{p=7:\quad x^8 + 7\cdot2x^6 + 7\cdot9x^4 + 7\cdot10x^2 + \gamma_3x - 7 = 0,}
and
\Weq{}{10}{p=11:\quad x^{12} - 11\cdot90x^6 + 11\cdot40\gamma_2x^4 + 11\cdot15\gamma_3x^3 + 11\cdot2\gamma_2^2x^2 + \gamma_2\gamma_3x - 11 = 0.}

If $n$ is an odd square, we take $c$ to be \emph{divisible by 8}. Then $a:e$ and $\partial:e$ are squares as well. We also have
\Weq{}{11}{\alpha \equiv \delta \equiv 0 \pmod{8}, \quad \lambda \equiv 1 \pmod{8}}
and
\Weq{e-3-72-12}{12}{\left.
\begin{aligned}
a &= \beta\partial_2, & a_2 &= \beta\partial, & a &\equiv \partial \equiv e\\
c &= \delta\partial_2, & c_2 &= -\alpha\partial, & a_2 &\equiv \partial_2 \equiv e_2
\end{aligned}
\right\} \pmod{8}.\Sic{3x598}}

The root of unity $r$ in \Go{\Here-e-3-72-2}{(2)} takes the value
\Weq{}{13}{r = \left(\frac{\alpha}{\beta}\right) i^{\frac{1-\beta}{2}} e^{\frac{2\pi i}{3}\frac{\beta(\alpha+\delta) - (\beta^2-1)\alpha\gamma}{8}}.}

\NFolio{3}{254}But by \Go{\Here-e-3-72-12}{(12)} $\beta$ is divisible by both $e$ and $e_2$, and $\beta e e_2$ is a square; thus
\[\left(\frac{\alpha}{\beta}\right) = \left(\frac{\alpha}{ee_2}\right) = \left(\frac{\alpha}{e}\right)\left(\frac{\alpha}{e_2}\right) = \left(\frac{\delta}{e}\right)\left(\frac{\alpha}{e_2}\right) \ (\text{since}\ \alpha\delta \equiv 1\ \mathrm{mod}\ e).\]
Further, by \Go{\Here-e-3-72-12}{(12)},
\[\left(\frac{\delta}{e}\right) = \left(\frac{c}{e}\right)\left(\frac{\partial_2}{e}\right), \quad \left(\frac{\alpha}{e_2}\right) = \left(\frac{c_2}{e_2}\right)\left(\frac{-\partial}{e_2}\right)\]
and
\[\left(\frac{\partial_2}{e}\right) = \left(\frac{e_2}{e}\right), \quad \left(\frac{-\partial}{e_2}\right) = \left(\frac{-e}{e_2}\right), \quad \left(\frac{e_2}{e}\right)\left(\frac{-e}{e_2}\right) = (-1)^{\frac{(e+1)(e_2-1)}{4}},\]
so
\[\left(\frac{\alpha}{\beta}\right) = (-1)^{\frac{(e+1)(e_2-1)}{4}}\left(\frac{c}{e}\right)\left(\frac{c_2}{e_2}\right)\]
and
\[i^{\frac{1-\beta}{2}} = i^{\frac{1-ee_2}{2}}; \quad i^{\frac{a-a_2}{2}} = i^{\frac{e-e_2}{2}}.\]

Thus under the interchanges \Go{\Here-e-3-72-2}{(2)},
\Weq{e-3-72-14}{14}{P_{c,\partial,a}\ \text{is carried to}\ e^{\frac{2\pi i}{3}\frac{\lambda-1}{8}}P_{c_1,\partial,a}\ \text{and to}\ e^{\frac{2\pi i}{3}\frac{\beta(\alpha+\delta)-(\beta^2-1)\alpha\gamma}{8}}P_{c_2,\partial_2,a_2}.}

If $n$ is also not divisible by 3, we take $c$ to be divisible by 3; this makes
\[\lambda \equiv 1, \quad \alpha \equiv \delta \equiv 0 \pmod{3},\]
and the third roots of unity in \Go{\Here-e-3-72-14}{(14)} take the value 1.

This gives the theorems:

5. \emph{If $n$ is an odd square and $c$ is divisible by 8, the quantities}
\[P^3_{c,\partial,a},\]
\emph{and if $n$ is an odd square not divisible by 3 and $c$ is divisible by 24, the quantities}
\[P_{c,\partial,a}\]
\emph{are roots of multiplier equations of the first level}.

The first examples are $n=9$, $n=25$.

There are several ways to form these equations. Here, [following Kiepert\footnote{Zur Transformationstheorie der elliptischen Funktionen. Crelle's Journal, vol.~87, 88, 95.}], we shall proceed by using \Go{\Here-s-3-69}{\S~69} to express the roots of a
\NFolio{3}{255}transformation equation for degree $p$ rationally in terms of those for degree $p^2$, and substituting this expression into the transformation equation for $p$.

By 3, formula \Go{\Here-e-3-72-7}{(7)}, the equation
\Weq{e-3-72-15}{15}{x^4 + 18x^2 + \gamma_3(\omega)x - 27 = 0}
is satisfied by both functions
\Weq{}{16}{-\left(\frac{\eta\left(\frac{\omega}{3}\right)}{\eta(\omega)}\right)^6, \quad 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6.}
If we denote the first of these values by $x$, the substitution $\left(\omega,\frac{\omega}{3}\right)$ takes the second to $\dfrac{-27}{x}$, so $x$ also satisfies the equation
\Weq{e-3-72-17}{17}{27^3 + 18\cdot27x^2 - \gamma_3\left(\frac{\omega}{3}\right)x^3 - x^4 = 0.}
Now if we set
\Weq{}{18}{y = \left(\frac{\eta\left(\frac{\omega}{9}\right)}{\eta(\omega)}\right)^3,}
the substitution $\left(\omega,\frac{\omega}{3}\right)$ takes $x$ to $\dfrac{y^2}{x}$, so we also get the equation
\Weq{e-3-72-19}{19}{y^8 + 18y^4x^2 + \gamma_3\left(\frac{\omega}{3}\right)y^2x^3 - 27x^4 = 0;}
and on eliminating $\gamma_3\left(\frac{\omega}{3}\right)$ from \Go{\Here-e-3-72-17}{(17)} and \Go{\Here-e-3-72-19}{(19)} and canceling the factor $y^2+27$, we get
\Weq{}{20}{x^4 - 18x^2y^2 - y^2(y^4 - 27y^2 + 27^2) = 0.}

Solving this quadratic equation for $x^2$ gives
\Weq{e-3-72-21}{21}{x^2 = y^3 + 9y^2 + 27y = (y+3)^3 - 27,}
where the sign is determined by substituting the leading terms of the expansions. Probably the simplest way, since this equation is also satisfied (by \Go{\Here-s-3-69}{\S~69}) for
\[x = 27\left(\frac{\eta(3\omega)}{\eta(\omega)}\right)^6, \quad y = 27\left(\frac{\eta(9\omega)}{\eta(\omega)}\right)^3,\]
is to set
\[x = 27q + \cdots, \quad y = 27q^2 + \cdots.\]

\NFolio{3}{256}If we isolate the first power of $x$ in \Go{\Here-e-3-72-15}{(15)} and square, then substituting \Go{\Here-e-3-72-21}{(21)} gives the multiplier equation we wanted for the 9th degree of transformation. It takes a simpler form if we set
\Weq{}{22}{(y+3)^3 = t:}
\Weq{}{23}{\Tight [j(\omega) - 27\cdot64](t-27) = (t^2 - 36t + 27\cdot8)^2,}
or
\Weq{}{24}{j(\omega)(t-27) = t(t-24)^3.}

We can proceed in much the same way for the 25th degree of transformation.

If we set
\Weq{}{25}{x = \left(\frac{\eta\left(\frac{\omega}{5}\right)}{\eta(\omega)}\right)^2, \quad y = \frac{\eta\left(\frac{\omega}{25}\right)}{\eta(\omega)},}
then first, by 4, \Go{\Here-e-3-72-8}{(8)}, we have
\Weq{e-3-72-26}{26}{x^6 + 10x^3 - \gamma_2(\omega)x + 5 = 0.}
From this, as above, we get the two equations
\[5^5 + 10\cdot5^2x^3 - \gamma_2\left(\frac{\omega}{5}\right)x^5 + x^6 = 0\]
and
\[y^{12} + 10y^6x^3 - \gamma_2\left(\frac{\omega}{5}\right)y^2x^5 + 5x^6 = 0,\]
and on eliminating $\gamma_2\left(\frac{\omega}{5}\right)$ we get
\[x^6 - 10x^3y^2(5+y^2) = y^2(y^8 + 5y^6 + 5^2y^4 + 5^3y^2 + 5^4).\]

Solving this equation for $x^3$ gives
\Weq{e-3-72-27}{27}{x^3 = y^5 + 5y^4 + 15y^3 + 25y^2 + 25y,}
and if for brevity we denote the right-hand side of this equation by $\chi(y)$, we get from \Go{\Here-e-3-72-26}{(26)}
\Weq{e-3-72-28}{28}{j(\omega)\chi(y) = [\chi(y)^2 + 10\chi(y) + 5]^3.}
This is the equation of degree 30 that we wanted for $y$.

\WSec{3}{73}{Schlaefli's modular equations.}{Schlaefli’s modular equations.}
We arrive at simpler transformation equations if we adjoin the quantity $f(\omega)^{24}$ to the domain of rationality, which up to now consisted of the rational functions of $j(\omega)$. This
\NFolio{3}{257}domain of rationality contains the functions of $\omega$ that are left unchanged by the two substitutions
\Weq{e-3-73-1}{1}{\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+2)}
(\Go{\Here-s-3-54}{\S~54}, 2). Thus if a system of $\nu$ functions $\Phi_{a,c,\partial}$ is merely permuted among itself by the substitutions \Go{\Here-e-3-73-1}{(1)}, these functions are the roots of a transformation equation whose coefficients depend rationally on $f(\omega)^{24}$. Among these functions (as we have already shown in another way) are, for an \emph{odd} $n$, which we shall now always assume, certain powers of the quantities
\[f\left(\frac{c+\partial\omega}{a}\right),\]
where, as we note once and for all, $c$ is taken to be divisible by 16, and by 48 if $n$ is not divisible by 3.

The principles of \Go{\Here-s-3-70}{\S~70}, slightly extended, let us compute these equations with comparative ease.

An extension is necessary, however, for the following reason:

In our earlier reasoning we could conclude that if a \emph{rational} function of $j(\omega)$ remains finite for every finite $\omega$ with positive imaginary part, then it is an \emph{integral} function of $j(\omega)$, because to every \emph{finite} $j(\omega)$ there also corresponds a finite, nonreal $\omega$ (\Go{\Here-s-3-52}{\S~52}). But for rational functions of $f(\omega)$, from their being finite for every finite nonreal $\omega$ we can conclude only that they are integral functions of $f(\omega)$ and $1:f(\omega)$, because it is only to finite $f(\omega)$ other than $f(\omega) = 0$ that a finite nonreal $\omega$ corresponds.

Now the substitution
\Weq{e-3-73-2}{2}{\left(\omega, \frac{\omega-1}{\omega+1}\right)}
corresponds to the interchange
\[\left(f(\omega), \frac{\sqrt{2}}{f(\omega)}\right), \qquad [\S\,34, (18)],\]
and so, if the functions $\Phi_{a,c,\partial}$ are chosen so that substitution \Go{\Here-e-3-73-2}{(2)} also merely permutes them among themselves, the coefficients of the equation with these functions as roots will depend rationally on
\NFolio{3}{258}\[f(\omega) + \frac{\sqrt{2}}{f(\omega)}.\]
They are \emph{integral} functions of these combinations if the $\Phi_{a,c,\partial}$ remain finite for every finite, nonreal $\omega$, and they are \emph{constant} if all the $\Phi_{a,c,\partial}$ also remain finite for $q = 0$, that is, for $f(\omega) = 0$ and $f(\omega) = \infty$. In this case \emph{all the $\Phi_{a,c,\partial}$ are equal to one and the same constant} (\Go{\Here-s-3-70}{\S~70}).

This gives the theorem:

\emph{If we form integral rational functions $\Phi_{a,c,\partial}$ out of}
\[f\left(\frac{c+\partial\omega}{a}\right), \quad f(\omega), \quad \frac{1}{f\left(\dfrac{c+\partial\omega}{a}\right)}, \quad \frac{1}{f(\omega)},\]
\emph{with the following properties:}

1. \emph{they are merely permuted among themselves by the substitutions}
\[\left(\omega, -\frac{1}{\omega}\right), \quad (\omega, \omega+2), \quad \left(\omega, \frac{\omega-1}{\omega+1}\right);\]

2. \emph{they do not become infinite for $q = 0$, then}
\[\Phi_{a,c,\partial} = \text{constans}\]
\emph{is a transformation equation.}

To meet these conditions we first have to examine the effect of substitutions \Go{\Here-e-3-73-1}{(1)} on the functions $f$. This follows from the compositions in \Go{\Here-e-3-69-8}{\S~69, (8)} to \Go{\Here-e-3-69-13}{(13)}, and the transformation formulas for the $f$-functions in \Go{\Here-s-3-40}{\S~40}.

For brevity we introduce the notation:
\Weq{e-3-73-3}{3}{\begin{aligned}
f(\omega) &= u, & f\left(\frac{c+\partial\omega}{a}\right) &= v, \\[4pt]
f_1(\omega) &= u_1, & \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right) &= v_1, \\[4pt]
f_2(\omega) &= u_2, & \left(\frac{2}{\partial}\right) f_2\left(\frac{c+\partial\omega}{a}\right) &= v_2.
\end{aligned}}

We then get the following corresponding changes, if in the notation we take no account of the change of the numbers $a, c, \partial$ to $a, c_1, \partial$ or $a_2, c_2, \partial_2$, as specified by the formulas just cited from \Go{\Here-s-3-69}{\S~69}:
\Weq{e-3-73-4}{4}{\Folio{3}{259}\begin{array}{cccc}
\omega, & u, & u_1, & u_2, \\
-\dfrac{1}{\omega}, & u, & u_2, & u_1, \\
\omega+1, & e^{-\frac{\pi i}{24}}u_1, & e^{-\frac{\pi i}{24}}u, & e^{\frac{\pi i}{12}}u_2, \\
\omega+2, & e^{-\frac{\pi i}{12}}u, & e^{-\frac{\pi i}{12}}u_1, & e^{\frac{\pi i}{6}}u_2, \\
\hline
\omega, & v, & v_1, & v_2, \\
-\dfrac{1}{\omega}, & \varrho v, & \varrho v_2, & \varrho v_1, \\
\omega+1, & \sigma e^{-\frac{n\pi i}{24}}v_1, & \sigma e^{-\frac{n\pi i}{24}}v, & \sigma e^{\frac{n\pi i}{12}}v_2, \\
\omega+2, & \sigma^2 e^{-\frac{n\pi i}{12}}v, & \sigma^2 e^{-\frac{n\pi i}{12}}v_1, & \sigma^2 e^{\frac{n\pi i}{6}}v_2,
\end{array}}
where
\[\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}, \qquad \sigma = \left(\frac{2}{a}\right) e^{\frac{(n-\lambda)\pi i}{24}}
\Sic{3x600}\]
are two third roots of unity that take the value 1 if $n$ is not divisible by 3.

To find, further, the effect on the functions $u$, $v$ of substitution \Go{\Here-e-3-73-2}{(2)}, which comes from the transformation of degree two
\[\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix},\]
we have to choose the transformations of the first and $n$th orders
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} a', & 0 \\ c', & \partial' \end{pmatrix}\]
so that
\Weq{e-3-73-5}{5}{\begin{pmatrix} a, & 0 \\ c, & \partial \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix}\begin{pmatrix} a', & 0 \\ c', & \partial' \end{pmatrix}.}
This leads to the equations:
\Weq{e-3-73-6}{6}{\begin{aligned}
a &= a'(\alpha-\beta)+c'(\alpha+\beta), & a &= \partial'(\alpha+\beta), \\
c-\partial &= a'(\gamma-\delta)+c'(\gamma+\delta), & c+\partial &= \partial'(\gamma+\delta).
\end{aligned}}

Since $\alpha+\beta$ and $\gamma+\delta$ are relatively prime by $\alpha\delta-\beta\gamma$ $= 1$, this first gives $\partial'$ as the greatest common divisor of $a$ and $c+\partial$, and $n = a'\partial'$ then gives $a'$. Equations \Go{\Here-e-3-73-6}{(6)} now give:
\[\alpha+\beta = \frac{a}{\partial'}, \qquad \gamma+\delta = \frac{c+\partial}{\partial'},
\Sic{3x599}\]
\NFolio{3}{260}and $\delta$ and $\beta$ can be chosen so that
\Weq{e-3-73-7}{7}{\delta(\alpha+\beta) - \beta(\gamma+\delta) = \alpha\delta - \beta\gamma = 1.}

From equations \Go{\Here-e-3-73-6}{(6)} for $a$ and $c-\partial$ we then find:
\Weq{e-3-73-8}{8}{c'+a' = a\delta - (c-\partial)\beta.}
Since $\alpha+\beta$ and $\gamma+\delta$ are both odd, $\delta$ and $\beta$ cannot both be odd, by \Go{\Here-e-3-73-7}{(7)}; hence by \Go{\Here-e-3-73-8}{(8)} $c'$ comes out even. If, as \Go{\Here-e-3-73-7}{(7)} permits, we replace $\delta$, $\beta$ by $\delta+h(\gamma+\delta)$, $\beta+h(\alpha+\beta)$ for an arbitrary $h$, then by \Go{\Here-e-3-73-6}{(6)} and \Go{\Here-e-3-73-8}{(8)} $c'$ changes by $2ha'$, and we can choose $h$ so that $c'$ is divisible by 16 or 48.

Then by \Go{\Here-e-3-73-6}{(6)} $\alpha+\beta+\gamma-\delta$ is even, so formula \Go{\Here-e-3-40-12}{(12), \S~40}, applies. In it we must now take into account that
\[\begin{aligned}
a'(\alpha-\beta) &\equiv a, & \partial(\alpha-\beta) &\equiv \partial' \\
\partial'(\alpha+\beta) &\equiv a, & a'(\gamma-\delta) &\equiv -\partial
\end{aligned} \pmod{16},\]
from which we get
\[n(\alpha-\beta)(\alpha+\beta+\gamma-\delta) \equiv a^2 - \partial'^2 \pmod{16},\]
and therefore
\[\left(\frac{2}{\alpha-\beta}\right) e^{-\frac{3\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)} = \left(\frac{2}{a}\right)\left(\frac{2}{a'}\right)\left(\frac{2}{a}\right)\left(\frac{2}{\partial'}\right) = \left(\frac{2}{n}\right)\]
and
\[\varrho = e^{-\frac{2\pi i}{3}\left[\alpha(\gamma-\beta)-(\alpha^2-1)\beta\delta\right]}.\]

If $n$ is not divisible by 3, then
\[\begin{aligned}
2\alpha &\equiv a(a'+\partial'), & 2\delta &\equiv \partial(a'+\partial'), \\
2\beta &\equiv a(\partial'-a'), & 2\gamma &\equiv \partial(\partial'-a')
\end{aligned} \pmod{3},\]
so either $\alpha$ and $\delta$ or $\beta$ and $\gamma$ are divisible by 3, and thus $\varrho = 1$.

This gives the following corresponding interchanges (the change from $a, c, \partial$ to $a', c', \partial'$ being determined by \Go{\Here-e-3-73-6}{(6)}):
\Weq{e-3-73-9}{9}{\begin{array}{ccc}
\omega, & u, & v \\[4pt]
\dfrac{\omega-1}{\omega+1}, & \dfrac{\sqrt{2}}{u}, & \varrho\left(\dfrac{2}{n}\right)\dfrac{\sqrt{2}}{v}.
\end{array}}

We apply the interchanges \Go{\Here-e-3-73-4}{(4)}, \Go{\Here-e-3-73-5}{(5)}, \Go{\Here-e-3-73-9}{(9)} to the following functions:
\Weq{e-3-73-10}{10}{\Folio{3}{261}\begin{aligned} A &= \left(\frac{u}{v}\right)^r + \left(\frac{v}{u}\right)^r \\ B &= (uv)^s + \left(\frac{2}{n}\right)^{r+s} \frac{2^s}{(uv)^s} , \end{aligned}}
where $r$, $s$ are two integers satisfying the conditions
\Weq{e-3-73-11}{11}{(n-1)r \equiv 0, \quad (n+1)s \equiv 0 \pmod{12},}
so that both are divisible by 3 if $n$ is divisible by 3, and
\[\left(\frac{2}{n}\right) = (-1)^{\frac{n^2-1}{8}}.\]

We then get the following corresponding interchanges:
\Weq{e-3-73-12}{12}{\begin{aligned}
&\omega, & & A, & & B, \\
&-\frac{1}{\omega}, & & A, & & B, \\
&\omega+2, & & (-1)^{\frac{(n-1)r}{12}} A, & & (-1)^{\frac{(n+1)s}{12}} B, \\
&\frac{\omega-1}{\omega+1}, & & \left(\frac{2}{n}\right)^r A, & & \left(\frac{2}{n}\right)^r B.
\end{aligned}}

Now if we form from $A$, $B$ an integral rational function with numerical coefficients
\Weq{e-3-73-13}{13}{\Phi_{a,c,\partial} = \sum\, M_{h,k}\, A^h B^k,}
and if, whenever sign changes occur in \Go{\Here-e-3-73-12}{(12)}, we choose the exponents $h$, $k$ so that the same sign changes take place in every term of \Go{\Here-e-3-73-13}{(13)}, then the system of functions $\Phi_{a,c,\partial}$, or at least $\Phi^2_{a,c,\partial}$, will meet the first requirement of the theorem stated above. To meet the second requirement as well, and so get a transformation equation, we have to choose the coefficients $M_{h,k}$ so that all $\nu$ values of $\Phi_{a,c,\partial}$ remain finite for $q=0$. This task becomes much simpler if $n$ has no square divisor, and simpler still if $n$ is prime.

For if $n$ has no square divisor, all the values $\Phi_{a,c,\partial}$ can be derived from $\Phi_{a,0,\partial}$ by increasing $\omega$ by certain integers; so if, as we require, the expansion of $\Phi_{a,0,\partial}$ in ascending powers of $q$ contains no negative powers, the same holds for all $\Phi_{a,c,\partial}$.

\NFolio{3}{262}If, however, $n$ is prime, it suffices to show that $\Phi_{1,0,n}$ contains no negative powers of $q$, since replacing $\omega$ by $\omega:n$ gives the same result for $\Phi_{n,0,1}$.

One term of the expansion determines the constant value that the function $\Phi_{a,c,\partial}$ takes.

In carrying out these computations we use the expansions of \Go{\Here-e-3-24-11}{\S~24, (11)}:
\Weq{e-3-73-14}{14}{\begin{aligned}
A &= q^{-\frac{n-1}{24}r} \prod\limits_{1,\,\infty}^{h} \left(\frac{1+q^{n(2h-1)}}{1+q^{2h-1}}\right)^r \\
&\quad + q^{\frac{n-1}{24}r} \prod\limits_{1,\,\infty}^{h} \left(\frac{1+q^{2h-1}}{1+q^{n(2h-1)}}\right)^r \\
B &= q^{-\frac{n+1}{24}s} \prod\limits_{1,\,\infty}^{h} (1+q^{2h-1})^s (1+q^{n(2h-1)})^s \\
&\quad + \left(\frac{2}{n}\right)^{r+s} q^{\frac{n+1}{24}s} 2^s \prod\limits_{1,\,\infty}^{h} \frac{1}{(1+q^{2h-1})^s (1+q^{n(2h-1)})^s} .
\end{aligned}}

The formulas are not always simplest when $r$, $s$ are chosen as small as possible; it turns out to be best to add the condition
\Weq{e-3-73-15}{15}{\frac{(n-1)r}{12} \equiv \frac{(n+1)s}{12} \pmod{2}.}

For the first seven odd primes we thus get the following choices of $A$ and $B$:
\[\begin{aligned}
n &= 3, & A &= \left(\frac{u}{v}\right)^6 + \left(\frac{v}{u}\right)^6, & B &= (uv)^3 - \frac{8}{(uv)^3}, \\
n &= 5, & A &= \left(\frac{u}{v}\right)^3 + \left(\frac{v}{u}\right)^3, & B &= (uv)^2 - \frac{4}{(uv)^2}, \\
n &= 7, & A &= \left(\frac{u}{v}\right)^4 + \left(\frac{v}{u}\right)^4, & B &= (uv)^3 + \frac{8}{(uv)^3}, \\
n &= 11, & A &= \left(\frac{u}{v}\right)^6 + \left(\frac{v}{u}\right)^6, & B &= uv - \frac{2}{vu}, \\
n &= 13, & A &= \frac{u}{v} + \frac{v}{u}, & B &= (uv)^6 - \frac{64}{(uv)^6}, \\
n &= 17, & A &= \left(\frac{u}{v}\right)^3 + \left(\frac{v}{u}\right)^3, & B &= (uv)^4 + \frac{16}{(uv)^4}, \\
n &= 19, & A &= \left(\frac{u}{v}\right)^2 + \left(\frac{v}{u}\right)^2, & B &= (uv)^3 - \frac{8}{(uv)^3}.
\end{aligned}\]
\NFolio{3}{263}From \Go{\Here-e-3-73-14}{(14)} we get the expansions of $A$ and $B$ in powers of $q$, as far as needed for the computation, as follows:
\[\begin{aligned}
n &= 3, & A &= q^{-\frac{1}{2}}(1 - 5q \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - 5q \dots), \\
n &= 5, & A &= q^{-\frac{1}{2}}(1 - 2q \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - 2q \dots), \\
n &= 7, & A &= q^{-1}(1 - 4q \dots), \\
& & B &= q^{-1}(1 + 3q \dots), \\
n &= 11, & A &= q^{-\frac{5}{2}}(1 - 6q + 21q^2 \dots), \\
& & B &= q^{-\frac{1}{2}}(1 - q + 2q^2 \dots), \\
n &= 13, & A &= q^{-\frac{1}{2}}(1 + 2q^2 - 2q^3 \dots), \\
& & B &= q^{-\frac{7}{2}}(1 + 6q + 15q^2 + 26q^3 \dots), \\
n &= 17, & A &= q^{-2}(1 - 3q + 6q^2 - 13q^3 + 25q^4 - 39q^5 + 76q^6 \dots), \\
& & B &= q^{-3}(1 + 4q + 6q^2 + 8q^3 + 17q^4 + 28q^5 + 54q^6 \dots), \\
n &= 19, & A &= q^{-\frac{3}{2}}(1 - 2q + 3q^2 - 5q^3 + 11q^4 - 13q^5 + 24q^6 - 28q^7 \dots), \\
& & B &= q^{-\frac{5}{2}}(1 + 3q + 3q^2 + 4q^3 + 9q^4 + 4q^5 + 39q^6 - 27q^7 \dots).
\end{aligned}\]
By eliminating the negative powers we then get the equations we wanted between $A$ and $B$:
\[\begin{array}{@{}l@{\enspace}l@{\quad}l@{\quad}l@{}}
\text{I.} & n = 3, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 5, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 7, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B + 7 = 0,} \\\noalign{\vskip 5pt}
 & n = 11, & \multicolumn{2}{@{}l@{}}{\displaystyle A - B^5 + B^3 + 2B = 0,} \\\noalign{\vskip 5pt}
 & n = 13, & \multicolumn{2}{@{}l@{}}{\displaystyle A^7 + 6A^5 + A^3 - 20A - B = 0,} \\\noalign{\vskip 5pt}
 & n = 17, & \multicolumn{2}{@{}l@{}}{\displaystyle A^3 - B^2 + 17AB - 34A^2 + 34B + 116A} \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\qquad{}\displaystyle + 440 = 0,} \\\noalign{\vskip 5pt}
 & n = 19, & \multicolumn{2}{@{}l@{}}{\displaystyle A^5 - B^3 + 19AB^2 - 95A^2B + 109A^3} \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\qquad{}\displaystyle + 128B - 128A = 0\footnotemark{}.}
\end{array}\]
\footnotetext{These equations were first given by Schlaefli (Journal für Mathematik, vol.~72).}

\NFolio{3}{264}From this system of equations we derive a second and a third for the functions $f_1$, $f_2$ by replacing $\omega$ by $\omega + 1$ and then $\omega$ by $-1:\omega$. These two systems have the same form, except that in one case we set
\[u_1 = f_1(\omega), \qquad v_1 = \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right)\]
and in the other
\[u_1 = f_2(\omega), \qquad v_1 = \left(\frac{2}{\partial}\right) f_2\left(\frac{c+\partial\omega}{a}\right).\]
Thus the interchanges \Go{\Here-e-3-73-4}{(4)} give:
\[
\begin{array}{@{}l@{\enspace}l@{\quad}l@{\quad}l@{}}
\text{II.} & n = 3, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^6 - \left(\frac{v_1}{u_1}\right)^6, & \displaystyle B_1 = (u_1v_1)^3 + \frac{8}{(u_1v_1)^3}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1 = 0,} \\\noalign{\vskip 5pt}
 & n = 5, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^3 - \left(\frac{v_1}{u_1}\right)^3, & \displaystyle B_1 = (u_1v_1)^2 + \frac{4}{(u_1v_1)^2}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1 = 0,} \\\noalign{\vskip 5pt}
 & n = 7, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^4 + \left(\frac{v_1}{u_1}\right)^4, & \displaystyle B_1 = (u_1v_1)^3 + \frac{8}{(u_1v_1)^3}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 - B_1 - 7 = 0,} \\\noalign{\vskip 5pt}
 & n = 11, & \displaystyle A_1 = \left(\frac{u_1}{v_1}\right)^6 - \left(\frac{v_1}{u_1}\right)^6, & \displaystyle B_1 = u_1v_1 + \frac{2}{u_1v_1}, \\\noalign{\vskip 5pt}
 & & \multicolumn{2}{@{}l@{}}{\displaystyle A_1 + B_1^5 + B_1^3 - 2B_1 = 0,} \\
\end{array}\]

\NextFolio{3}{265}\WSec{3}{74}{The form of Schlaefli's modular equations for a prime degree.}{The form of Schlaefli’s modular equations for a prime degree.}
The form we found in the preceding section for the relations between
\Weq{}{1}{u=f(\omega),\qquad v=f\Bigl(\frac{c+\partial\omega}{a}\Bigr)}
readily falls under a general rule, at least when the degree of transformation is a prime $p$. Since much of what follows depends on this form, we shall look at it a little more closely here.

How we choose the numbers $r, s$ according to \Go{\Here-e-3-73-11}{(11)} and \Go{\Here-e-3-73-15}{(15) of the preceding section} depends on how $p$ behaves with respect to the modulus 24, and since we can exclude the case $p=3$, we have the following cases:
\Weq{e-3-74-2}{2}{\begin{array}{lll}
p\equiv 1 \pmod{24} & r=1 & s=12\\
p\equiv 5 & r=3 & s=2\\
p\equiv 7 & r=4 & s=3\\
p\equiv 11 & r=6 & s=1\\
p\equiv 13 & r=1 & s=6\\
p\equiv 17 & r=3 & s=4\\
p\equiv 19 & r=2 & s=3\\
p\equiv 23 & r=12 & s=1,
\end{array}}
so that $r+s$ is always odd and $p+1$ is divisible by $2r$, and $p-1$ by $2s$. Accordingly,
\Weq{}{3}{\begin{aligned}
A &= \Bigl(\frac{u}{v}\Bigr)^r+\Bigl(\frac{v}{u}\Bigr)^r,\\
B &= (uv)^s+\Bigl(\frac{2}{p}\Bigr)\frac{2^s}{(uv)^s}.
\end{aligned}}

Now we know that the $p+1$ quantities $v$ are the roots of an irreducible transformation equation
\Weq{e-3-74-4}{4}{\Phi_p(v,u)=v^{p+1}+U_1v^p+\cdots U_{p+1}=0}
in which the coefficients $U_1\ldots, U_{p+1}$ are rational functions of $u$.

We conclude at once that they are \emph{integral} rational functions of $u$. For \emph{first}, when $u=\infty$ all the roots of \Go{\Here-e-3-74-4}{(4)} become infinite, as we see by letting $\omega=i\infty$, or $q=0$. Second, by \Go{\Here-e-3-74-9}{(9)} of the preceding
\NFolio{3}{266}section, the interchange $\Bigl(u,\dfrac{\sqrt2}{u}\Bigr)$ takes the set of roots $v$ to
\[\Bigl(\frac{2}{p}\Bigr)\frac{\sqrt2}{v}.\]
It follows that when $u=0$ all the roots $v$ go to zero, so none of them becomes infinite; we conclude that not only are $U_1, U_2, \ldots U_{p+1}$ \emph{integral} functions of $u$, but every one of them must also contain the factor $u$.

Now, to begin with, we conclude just as for the invariant equation (\Go{\Here-s-3-69}{\S~69}, 2, 3, and 6) that
\Weq{}{5}{\Phi_p(v,u)=\Phi_p(u,v),}
and that
\Weq{}{6}{\Phi_p(v,u)=(v^p-u)(v-u^p)+p\sum\limits_{1,\,p-1}^{h,k}c_{h,k}u^hv^k,}
where $c_{h,k}=c_{k,h}$ are \emph{integers}.

We shall write this function in the form
\Weq{e-3-74-7}{7}{\Phi_p(v,u)=v^{p+1}+u^{p+1}+\sum\limits_{1,\,p}^{h,k}a_{h,k}u^hv^k,}
where $a_{h,k}=a_{k,h}$ are thus integers as well, though we are no longer concerned with whether they are divisible by $p$, and in particular $a_{p,p}=-1$. If we replace $\omega$ by $\omega+2$ in the equation
\[\Phi_p[f(p\,\omega), f(\omega)]=0,\]
it follows from irreducibility, by the relation
\[f(\omega+2)=e^{-\frac{\pi i}{12}}f(\omega),\]
that not \emph{all} terms occur in \Go{\Here-e-3-74-7}{(7)}, but only those in which the exponents $h, k$ satisfy the congruence
\Weq{e-3-74-8}{8}{hp+k\equiv p+1 \pmod{24}.}

Now we know one more property of the functions $\Phi_p(v,u)$, which follows from the interchange \Go{\Here-e-3-73-9}{(9) of the preceding section}, already used, where we must set $\varrho=1$. If for brevity we set
\[\varepsilon=\Bigl(\frac{2}{p}\Bigr)=(-1)^{\frac{p^2-1}{8}},\]
\NFolio{3}{267}this property can be written as follows:
\Weq{e-3-74-9}{9}{\Phi_p(v,u)=\Bigl(\frac{uv}{\sqrt2}\Bigr)^{p+1}\Phi_p\Bigl(\frac{\varepsilon\sqrt2}{v},\frac{\sqrt2}{u}\Bigr).}

From this we infer the relations
\Weq{}{10}{a_{p+1-h,\,p+1-k}=\varepsilon^h2^{\frac{h+k-p-1}{2}}a_{h,k}, \qquad a_{h,k}=a_{k,h}.\Sic{3x601}}

Thus if we collect in \Go{\Here-e-3-74-7}{(7)} the terms with equal coefficients $a_{h,k}$, we can restrict ourselves to the case $h\geqq k$, $h+k\geqq p+1$, and, apart from the two terms $v^{p+1}, u^{p+1}$, $\Phi_p$ is a sum of terms of the following two forms (taking into account also that by \Go{\Here-e-3-74-8}{(8)}, $\varepsilon^h=\varepsilon^k$):
\Weq{e-3-74-11}{11}{\begin{aligned}
&v^hu^k+v^ku^h+\varepsilon^h2^{\frac{h+k-p-1}{2}}\bigl(u^{p+1-h}v^{p+1-k}+u^{p+1-k}v^{p+1-h}\bigr)=\\
&\underset{h>k}{(uv)^{\frac{p+1}{2}}}\left[\Bigl(\frac{v}{u}\Bigr)^{\frac{h-k}{2}}+\Bigl(\frac{u}{v}\Bigr)^{\frac{h-k}{2}}\right]\left[(uv)^{\frac{h+k-p-1}{2}}+\frac{\varepsilon^h2^{\frac{h+k-p-1}{2}}}{(uv)^{\frac{h+k-p-1}{2}}}\right].
\end{aligned}}
and
\Weq{e-3-74-12}{12}{\begin{aligned}
&v^hu^h+\varepsilon^h2^{h-\frac{p+1}{2}}(uv)^{p+1-h}\\
&=(uv)^{\frac{p+1}{2}}\left[(uv)^{h-\frac{p+1}{2}}+\frac{\varepsilon^h2^{h-\frac{p+1}{2}}}{(uv)^{h-\frac{p+1}{2}}}\right].
\end{aligned}}
The coefficients of these terms in $\Phi_p$ are integers.

Now \Go{\Here-e-3-74-8}{(8)} gives
\[\begin{aligned}
(h-k)&\equiv (h-1)(p+1)\\
h+k-p-1&\equiv -h(p-1)
\end{aligned} \pmod{24},\]
and so $h-k$ is divisible by $2r$, and $h+k-p-1$ (where $h$ can also be $=k$) by $2s$ [\Go{\Here-e-3-74-2}{\S~74, (2)}].

If we therefore set
\[\frac{h-k}{2}=r\alpha, \qquad \frac{h+k-p-1}{2}=s\beta,\]
then $\alpha$ and $\beta$ are positive integers lying within the bounds
\Weq{}{13}{0\leqq\alpha<\frac{p+1}{2r}, \qquad 0\leqq\beta\leqq\frac{p-1}{2s}.\Sic{3x602}}
Moreover, the congruence $-h(p-1)\equiv 2s\beta \pmod{24}$ that follows from \Go{\Here-e-3-74-8}{(8)} shows that at least in the cases where $\varepsilon=-1$ we have $h\equiv\beta \pmod{2}$ [\Go{\Here-e-3-74-2}{\S~74, (2)}], so that we always have $\varepsilon^h=\varepsilon^\beta$.

\NFolio{3}{268}Accordingly \Go{\Here-e-3-74-11}{(11)} becomes
\[(uv)^{\frac{p+1}{2}}\left[\Bigl(\frac{v}{u}\Bigr)^{r\alpha}+\Bigl(\frac{u}{v}\Bigr)^{r\alpha}\right]\left[(uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\right],\]
and \Go{\Here-e-3-74-12}{(12)} becomes
\[(uv)^{\frac{p+1}{2}}\left[(uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\right].\]

Now the familiar formulas hold when $x, \gamma$ are arbitrary quantities and we set
\[x+\frac{\gamma}{x}=y:\]
\[\Tight x^2+\frac{\gamma^2}{x^2}=y^2-2\gamma, \qquad x^3+\frac{\gamma^3}{x^3}=y^3-3\gamma y,\ \ldots\]
and
\[\Bigl(x^n+\frac{\gamma^n}{x^n}\Bigr)\Bigl(x+\frac{\gamma}{x}\Bigr)=x^{n+1}+\frac{\gamma^{n+1}}{x^{n+1}}+\gamma\Bigl(x^{n-1}+\frac{\gamma^{n-1}}{x^{n-1}}\Bigr).\]
From this, by passing from $n$ to $n+1$, we see that
\[x^n+\frac{\gamma^n}{x^n}\]
can be written for arbitrary $n$ as an integral rational function of $y$ of degree $n$, which, if $\gamma$ is an integer, has integer coefficients, the leading one $=1$.

The two quantities
\[\Bigl(\frac{v}{u}\Bigr)^{r\alpha}+\Bigl(\frac{u}{v}\Bigr)^{r\alpha} \qquad \text{and} \qquad (uv)^{s\beta}+\frac{\varepsilon^\beta2^{s\beta}}{(uv)^{s\beta}}\]
can thus be written in this way as integral rational functions, one of $A$ of degree $\alpha$ and the other of $B$ of degree $\beta$. If we now also separate off the term corresponding to the value $\beta=\dfrac{p-1}{2s}$, whose coefficient is $-1$, and denote integer coefficients by $c_{\alpha,\beta}$, we find:
\Weq{e-3-74-14}{14}{\frac{\Phi_p(u,v)}{(uv)^{\frac{p+1}{2}}}=A^{\frac{p+1}{2r}}-B^{\frac{p-1}{2s}}+\sum\limits^{\alpha,\beta}c_{\alpha,\beta}A^\alpha B^\beta,}
where $\alpha$ and $\beta$ are subject to the bounds
\[0\leqq\alpha<\frac{p+1}{2r}, \qquad 0\leqq\beta<\frac{p-1}{2s}.\]
This is the form we gave the modular equations up to $p=19$ \Go{\Here-s-3-73}{in the preceding section}.
\NFolio{3}{269}We should also mention that the reasoning in \Go{\Here-s-3-69}{\S~69}, 4, 5 for the invariant equation with composite degree of transformation applies unchanged to the Schlaefli modular equations as well, so we can conclude that all these equations have rational numerical coefficients.

\WSec{3}{75}{The irrational forms of the modular equations.}{The irrational forms of the modular equations.}
By using the same procedure, we can give the transformation equations much simpler forms. The forms of equation we are about to consider contain all three functions $f$, $f_1$, $f_2$ at once; but since by \Go{\Here-e-3-34-11}{\S~34, (11)}, \Go{\Here-e-3-34-12}{(12)} we can express two of these functions in terms of the third, we can eliminate two of them and so arrive at the equations \Go{\Here-s-3-74}{of the preceding section}. If we substitute for $f_1$, $f_2$ the expressions in terms of $f$, or for the three functions $f$, $f_1$, $f_2$ the expressions in terms of $k^2$, radical signs appear, which accounts for the name of these equations.

We set, as above,
\Weq{e-3-75-1}{1}{\begin{aligned}
u &= f(\omega), & v &= f\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u_1 &= f_1(\omega), & v_1 &= \Bigl(\frac{2}{a}\Bigr) f_1\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u_2 &= f_2(\omega), & v_2 &= \Bigl(\frac{2}{\partial}\Bigr) f_2\Bigl(\frac{c+\partial\,\omega}{a}\Bigr),\\
u\,u_1\,u_2 &= \sqrt{2}, & v\,v_1\,v_2 &= \Bigl(\frac{2}{n}\Bigr)\sqrt{2},
\end{aligned}}
and get the following corresponding interchanges:
\Weq{e-3-75-2}{2}{\begin{array}{llll}
\omega, & uv, & u_1v_1, & u_2v_2,\\
-\dfrac{1}{\omega}, & \varrho\,uv, & \varrho\,u_2v_2, & \varrho\,u_1v_1,\\
\omega+1, & e^{-\frac{(n+1)\pi i}{24}}\sigma\,u_1v_1, & e^{-\frac{(n+1)\pi i}{24}}\sigma\,uv, & e^{\frac{(n+1)\pi i}{12}}\sigma\,u_2v_2,
\end{array}}
where $\varrho$, $\sigma$ are the third roots of unity defined above [\Go{\Here-e-3-73-4}{\S~73, (4)}].

We distinguish three different cases according to how $n$ behaves with respect to the modulus 8.

1. $n+1\equiv 0$, (mod 8).

\NFolio{3}{270}We set
\Weq{e-3-75-3}{3}{\begin{aligned}
2A &= uv + (-1)^{\frac{n+1}{8}}(u_1v_1+u_2v_2),\\
B &= uvu_1v_1 + uvu_2v_2 + (-1)^{\frac{n+1}{8}}u_1v_1u_2v_2\\
&= \frac{2}{u_1v_1} + \frac{2}{u_2v_2} + (-1)^{\frac{n+1}{8}}\frac{2}{uv},
\end{aligned}}
which gives the corresponding interchanges
\Weq{}{4}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho\,A, & \varrho^2 B,\\
\omega+1, & e^{\frac{\pi i(n+1)}{12}}\sigma\,A, & e^{-\frac{\pi i(n+1)}{12}}\sigma^2 B.
\end{array}}

A product of the form $A^h B^k$ therefore acquires, under the two interchanges
\[\Bigl(\omega, -\frac{1}{\omega}\Bigr), \quad (\omega, \omega+1),\]
the factors
\[\varrho^{h-k}, \quad e^{(h-k)\frac{(n+1)\pi i}{12}}\sigma^{h-k},\]
which are $=1$ if $n+1$ is divisible by 3. We now form, with numerical coefficients $M_{h,k}$, functions of the form
\Weq{e-3-75-5}{5}{\Phi_{a,c,\partial} = \sum\,M_{h,k}A^h B^k,}
where, if $n \equiv 0$ or $\equiv 1 \pmod{3}$, $h$ and $k$ may take only such (integer) values as give differences $h-k$ with the same remainder on division by 3, whereas if $n \equiv -1 \pmod{3}$ they are not subject to this restriction. Such a function itself, or at least its cube, therefore satisfies a transformation equation of the first level. It also remains finite for all finite values of $j(\omega)$ and is consequently an \emph{integral} algebraic function of $j(\omega)$. [The transformation of second order $\begin{pmatrix} 1, & 1\\ -1, & 1 \end{pmatrix}$ is not needed here, since the set of the $\Phi_{a,c,\partial}$ is left unchanged already under the substitution $(\omega, \omega+1)$ and not only under $(\omega, \omega+2)$. Cf. the remark at the beginning of \Go{\Here-s-3-73}{\S~73}.]

If, then, we choose the constants in $\Phi_{a,c,\partial}$ so that no negative powers of $q$ occur in the expansions of these functions, all the $\Phi_{a,c,\partial}$ must be equal to one and the same constant.

\NFolio{3}{271}Here too, to reach this goal it is enough, when $n$ has no square divisor, that $\Phi_{a,0,\partial}$, and when $n$ is prime, that $\Phi_{1,0,n}$, remain finite for $q=0$.

In these computations we use the expansions:
\Weq{}{6}{\begin{aligned}
uv &= q^{-\frac{n+1}{24}}\prod(1+q^{n(2h+1)})(1+q^{2h+1}),\\
u_1v_1 &= q^{-\frac{n+1}{24}}\prod(1-q^{n(2h+1)})(1-q^{2h+1}),\\
u_2v_2 &= 2q^{\frac{n+1}{12}}\prod(1+q^{2hn})(1+q^{2h}),
\end{aligned}}
which, on expanding in powers of $q$, give:
\Weq{}{7}{\begin{aligned}
uv &= q^{-\frac{n+1}{24}}(1+q+q^3+q^4+q^5+q^6+q^7+2q^8\dots),\\
u_1v_1 &= q^{-\frac{n+1}{24}}(1-q-q^3+q^4-q^5+q^6-q^7+2q^8\dots),\\
u_2v_2 &= 2q^{\frac{n+1}{12}}(1+q^2+q^4+2q^6+2q^8+\cdots).
\end{aligned}}

The latter formulas are correct for $n>7$ (for $n=3,5,7$ the terms must be modified starting at $q^3, q^5, q^7$). For $n=7$, $n=23$ these expressions show that $A$ itself remains finite for $q=0$, so the equations in these cases are:
\Weq{e-3-75-8}{8}{\begin{aligned}
n&=7, & A&=0,\\
n&=23, & A&=1.
\end{aligned}}

A simple calculation also gives:
\Weq{e-3-75-9}{9}{\begin{aligned}
n&=31, & (A^2-B)^2-A&=0,\\
n&=47, & A^2-A-B&=2,\\
n&=71, & A^3-4A^2+2A-B&=1.
\end{aligned}}

The computation is not quite so simple for composite $n$. For $n=15$, for example, we have to check finiteness for $q=0$ not just for $\Phi_{1,0,15}$ but also for $\Phi_{3,0,5}$. These two, however, are enough. This gives:
\Weq{e-3-75-10}{10}{n=15, \quad A^3-AB+1=0.}

2. If $n \equiv 3 \pmod{8}$, we can draw the same conclusions if we set:
\Weq{}{11}{\begin{aligned}
4A &= u^2v^2 - u_1^2v_1^2 - u_2^2v_2^2,\\
B &= u^2v^2u_1^2v_1^2 + u^2v^2u_2^2v_2^2 - u_1^2v_1^2u_2^2v_2^2,
\end{aligned}}
\NFolio{3}{272}for which \Go{\Here-e-3-75-2}{(2)} gives the corresponding interchanges:
\Weq{}{12}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho^2 A, & \varrho B,\\
\omega+1, & e^{\frac{(n+1)\pi i}{6}}\sigma^2 A, & e^{-\frac{(n+1)\pi i}{6}}\sigma B,
\end{array}}
and from these we derive in the same way the equations:
\Weq{e-3-75-13}{13}{\begin{aligned}
n&=3, & A&=0,\\
n&=11, & A&=1,\\
n&=19, & A^5-7A^2-B&=0.
\end{aligned}}

3. If $n \equiv 1 \pmod{4}$, we can proceed in the same way with the functions
\Weq{}{14}{\begin{aligned}
8A &= u^4v^4 - u_1^4v_1^4 - u_2^4v_2^4,\\
B &= u^4v^4u_1^4v_1^4 + u^4v^4u_2^4v_2^4 - u_1^4v_1^4u_2^4v_2^4,
\end{aligned}}
for which we get the corresponding interchanges:
\Weq{}{15}{\begin{array}{lll}
\omega, & A, & B,\\
-\dfrac{1}{\omega}, & \varrho\,A, & \varrho^2 B,\\
\omega+1, & e^{\frac{(n+1)\pi i}{3}}\sigma\,A, & e^{-\frac{(n+1)\pi i}{3}}\sigma^2 B.
\end{array}}

Only the first case, $n=5$, leads here to a simple result:
\Weq{}{16}{n=5, \quad A=1.}

For $n=5$ we can get a still simpler form of the transformation equation.

Indeed, if we apply to the three functions
\Weq{}{17}{w = \frac{u_1^2v_2^2+u_2^2v_1^2}{uv}, \quad w_1 = \frac{u_2^2v^2-v_2^2u^2}{u_1v_1}, \quad w_2 = \frac{u_1^2v^2-v_1^2u^2}{u_2v_2}\Sic{3x604}}
the substitutions $\bigl(\omega, -\frac{1}{\omega}\bigr)$, $(\omega, \omega+1)$, then under the assumption $n \equiv 5 \pmod{8}$ we get the corresponding interchanges:
\[\begin{array}{llll}
\omega, & w, & w_1, & w_2,\\
-\dfrac{1}{\omega}, & w, & w_2, & w_1,\\
\omega+1, & e^{-\frac{\pi i}{24}(n-5)}w_1, & e^{-\frac{\pi i}{24}(n-5)}w, & e^{\frac{\pi i}{12}(n-5)}w_2.
\end{array}\]

\NFolio{3}{273}If, then, we set
\[\begin{aligned}
A &= w^2 + w_1^2 + w_2^2,\\
B &= w^2w_1^2 + w^2w_2^2 + w_1^2w_2^2,\\
C &= w\,w_1\,w_2,
\end{aligned}\]
we get
\[\begin{array}{cccc}
\omega, & A, & B, & C, \\
-\dfrac{1}{\omega}, & A, & B, & C, \\
\omega+1, & e^{-\frac{\pi i}{12}(n-5)}A, & e^{-\frac{\pi i}{6}(n-5)}B, & C,
\end{array}\]
so that two of these functions can be used just as $A$ and $B$ were above. For $n=5$, however, we find that no negative powers occur in the expansions of $w$, $w_1$, $w_2$ in powers of $q$, and so $A$, $B$, $C$ and hence $w$, $w_1$, $w_2$ themselves are constant.

The modular equation for $n=5$ can therefore be written in any of the three forms:
\Weq{e-3-75-18}{18}{\begin{aligned}
u_1^2v_2^2 + u_2^2v_1^2 &= 2uv,\\
u_2^2v^2 - v_2^2u^2 &= 2u_1v_1,\\
u_1^2v^2 - v_1^2u^2 &= 2u_2v_2.
\end{aligned}}

These equations can also be derived from the one given by Jacobi (Fund. art.~30, Gesammelte Werke, vol.~1, p.~123).

We bring these considerations to a close by deriving \emph{Jacobi's modular equations} from these irrational forms in the simplest cases.

We set [cf. \Go{\Here-e-3-54-3}{\S~54, (3)}]:
\[\begin{aligned}
\frac{u_2}{u} = x = \sqrt[4]{\varkappa}, &\qquad \frac{u_1}{u} = x' = \sqrt[4]{\varkappa'},\\[6pt]
\frac{v_2}{v} = y = \sqrt[4]{\lambda}, &\qquad \frac{v_1}{v} = y' = \sqrt[4]{\lambda'},
\end{aligned}\]
and use the relations
\Weq{e-3-75-19}{19}{\begin{aligned}
x^8 + x'^8 &= 1, & xx' &= \frac{\sqrt{2}}{u^3}\\
y^8 + y'^8 &= 1, & yy' &= \left(\frac{2}{n}\right)\frac{\sqrt{2}}{v^3}
\end{aligned}
\Sic{3x605}}
to eliminate the quantities $u$ and $v$.

\NFolio{3}{274}For $n=3$, \Go{\Here-e-3-75-13}{(13)} gives
\Weq{}{20}{x^2y^2 + x'^2y'^2 = 1,}
a form of the modular equation due to Legendre.

From this, on substituting the values from \Go{\Here-e-3-75-19}{(19)} for $x'$, $y'$, we get
\[x^8 + y^8 = 4x^2y^2 - 6x^4y^4 + 4x^6y^6,\]
or
\[(x^4 - y^4)^2 = 4(xy - x^3y^3)^2,\]
and taking the square root of this and determining the sign by $q=0$, we find:
\Weq{}{21}{x^4 - y^4 = -2xy + 2x^3y^3, \qquad (n=3).
\Sic{3x606}}
Apart from the sign of $\sqrt[4]{\lambda}$, which is not explained more precisely there, this agrees with \Go{\Here-e-3-10-12}{\S~10, (12)}.

For $n=5$ the second equation \Go{\Here-e-3-75-18}{(18)} gives:
\[(x^2 - y^2)^3 = -4xy\,x'^4y'^4,
\Sic{3x607}\]
and squaring gives
\[(x^2 - y^2)^6 = 16x^2y^2(1 - x^8 - y^8 + x^8y^8),\]
which is easily put into the form
\[(x^2 - y^2)^2\bigl[(x^2 - y^2)^2 + 8x^2y^2\bigr]^2 = 16x^2y^2(1 - x^4y^4)^2.\]

Taking the square root of this gives, as above:
\Weq{}{22}{x^6 - y^6 + 4xy(1 - x^4y^4) + 5x^2y^2(x^2 - y^2) = 0 \quad (n=5).
\Sic{3x608}}

For $n=7$ we get from \Go{\Here-e-3-75-8}{(8)}, without extracting a root:
\Weq{}{23}{xy + x'y' = 1,}
and from this:
\Weq{}{24}{\begin{aligned}
x^8 + y^8 - 8xy(1 + x^6y^6) &+ 28x^2y^2(1 + x^4y^4)\\
- 56x^3y^3(1 + x^2y^2) &+ 70x^4y^4 = 0 \qquad (n=7).
\end{aligned}}

\WSec{3}{76}{Composite degrees of transformation.}{Composite degrees of transformation.}
If the degree of transformation is composite, we can form still simpler transformation equations than we get by the method of the preceding section.

We shall pursue these considerations here only in the simplest cases.

Let the odd degree of transformation $n$ be split into two factors
\Weq{}{1}{n = n'n'',}
that are relatively prime to one another.

\NFolio{3}{275}To each transformation of degree $n$ of the form
\Weq{e-3-76-2}{2}{\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}}
we can then assign one and only one transformation of each of the degrees $n'$, $n''$:
\Weq{e-3-76-3}{3}{\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}, \quad
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix},}
determined by the following conditions:
\Weq{e-3-76-4}{4}{\begin{aligned}
a &= a'a'', & \partial &= \partial'\partial'',\\
\partial''c' &\equiv c \pmod{a'}, & \partial'c'' &\equiv c \pmod{a''};
\end{aligned}}
and conversely, each pair of transformations of the form \Go{\Here-e-3-76-3}{(3)} gives one and only one transformation \Go{\Here-e-3-76-2}{(2)} by \Go{\Here-e-3-76-4}{(4)}. In fact, \Go{\Here-e-3-76-4}{(4)} first determines $\partial'$, $\partial''$ as the greatest common divisors of $\partial$ with $n'$ and $n''$, and the last two congruences in \Go{\Here-e-3-76-4}{(4)} then determine $c'$ modulo $a'$ and $c''$ modulo $a''$.

Above all we now have to show that the congruences \Go{\Here-e-3-76-4}{(4)} are preserved when the transformations \Go{\Here-e-3-76-2}{(2)} and \Go{\Here-e-3-76-3}{(3)} are changed as in \Go{\Here-e-3-69-8}{\S~69, (8)} to \Go{\Here-e-3-69-12}{(12)}, by the two linear transformations
\[(\omega, \omega+1), \quad \left(\omega, -\frac{1}{\omega}\right).\]

By the formulas just cited, we write:
\Weq{}{5}{\begin{aligned}
\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda, & 1 \end{pmatrix}
\begin{pmatrix} a, & 0\\ c_1, & \partial \end{pmatrix}\\
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda', & 1 \end{pmatrix}
\begin{pmatrix} a', & 0\\ c_1', & \partial' \end{pmatrix}\\
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}
\begin{pmatrix} 1, & 0\\ 1, & 1 \end{pmatrix}
&=
\begin{pmatrix} 1, & 0\\ \lambda'', & 1 \end{pmatrix}
\begin{pmatrix} a'', & 0\\ c_1'', & \partial'' \end{pmatrix}.
\end{aligned}
\Sic{3x609}}
and
\Weq{e-3-76-6}{6}{\begin{aligned}
\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha, & \beta\\ \gamma, & \delta \end{pmatrix}
\begin{pmatrix} a_2, & 0\\ c_2, & \partial_2 \end{pmatrix}\\
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha', & \beta'\\ \gamma', & \delta' \end{pmatrix}
\begin{pmatrix} a_2', & 0\\ c_2', & \partial_2' \end{pmatrix}\\
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}
\begin{pmatrix} 0, & 1\\ -1, & 0 \end{pmatrix}
&=
\begin{pmatrix} \alpha'', & \beta''\\ \gamma'', & \delta'' \end{pmatrix}
\begin{pmatrix} a_2'', & 0\\ c_2'', & \partial_2'' \end{pmatrix}.
\end{aligned}}

\NFolio{3}{276}First, \Go{\Here-e-3-69-9}{\S~69, (9)} gives
\[c_1 \equiv c+\partial \pmod{a}, \quad c_1' \equiv c'+\partial' \pmod{a'}, \quad c_1'' \equiv c''+\partial'' \pmod{a''},\]
and from this, by \Go{\Here-e-3-76-4}{(4)},
\[\begin{aligned}
\partial''c_1' &\equiv \partial''c' + \partial \equiv c_1 \pmod{a'}\\
\partial'c_1'' &\equiv \partial'c'' + \partial \equiv c_1 \pmod{a''},
\end{aligned}\]
in agreement with congruences \Go{\Here-e-3-76-4}{(4)}.

For the composition \Go{\Here-e-3-76-6}{(6)} it follows from \Go{\Here-e-3-69-12}{\S~69, (12)} that $\partial_2$, $\partial_2'$, $\partial_2''$ are the greatest common divisors of $a,c$; $a',c'$; $a'',c''$. But because $\partial''$ is relatively prime to $a'$, and $\partial''c' \equiv c \pmod{a'}$, $\partial_2'$ is also the greatest common divisor of $a'$ and $c$, and for the same reasons $\partial_2''$ is the greatest common divisor of $a''$ and $c$. Since $a'$, $a''$ are relatively prime, it follows that:
\[\partial_2 = \partial_2'\partial_2'', \qquad a_2 = a_2'a_2''.\]

Further, by \Go{\Here-e-3-69-11}{\S~69, (11)}, \Go{\Here-e-3-69-12}{(12)}, \Go{\Here-e-3-69-13}{(13)}, we have
\[\begin{aligned}
\partial_2 &= \alpha c - \gamma a, & c_2 &= -\partial\alpha,\\
\partial_2' &= \alpha'c' - \gamma'a', & c_2' &= -\partial'\alpha',
\end{aligned}\]
so by \Go{\Here-e-3-76-4}{(4)},
\[\partial_2c_2' - c_2\partial_2' \equiv \alpha\alpha'(\partial c' - c\partial') \equiv 0 \pmod{n'}.\]
Hence also
\[\partial_2''c_2' - c_2 \equiv 0 \pmod{a_2'},\]
in agreement with \Go{\Here-e-3-76-4}{(4)}, and likewise
\[\partial_2'c_2'' - c_2 \equiv 0 \pmod{a_2''}.\]
This proves that the association expressed by \Go{\Here-e-3-76-4}{(4)} among the transformations
\[\begin{pmatrix} a, & 0\\ c, & \partial \end{pmatrix}, \quad
\begin{pmatrix} a', & 0\\ c', & \partial' \end{pmatrix}, \quad
\begin{pmatrix} a'', & 0\\ c'', & \partial'' \end{pmatrix}\]
is not disturbed by applying any \emph{linear} transformation to $\omega$. Since we are assuming $n$ odd here, we can always take $c$, $c'$, $c''$ to be divisible by 16; and if $n$, and hence also $n'$, $n''$, are not divisible by 3, then $c$, $c'$, $c''$ can be taken to be divisible by 3 as well. But if $n$ is divisible by 3, one of the two factors $n'$, $n''$, say $n''$, will be divisible by 3 and the other, $n'$, will not. We can still assume $c'$ to be divisible by 3 in this case, but not $c$ and $c''$. In this case we are to specify more closely how $c''$ depends on $c$, by the congruence
\Weq{e-3-76-7}{7}{\partial'c'' \equiv c \pmod{3a''}.}

\NFolio{3}{277}A solution of this congruence can always be derived from a solution of congruence \Go{\Here-e-3-76-4}{(4)}, $\partial' c'' \equiv c \pmod{a''}$, by adding to $c''$ a multiple of $a''$.

Congruence \Go{\Here-e-3-76-7}{(7)} then gives, by \Go{\Here-e-3-69-9}{\S~69, (9)} to \Go{\Here-e-3-69-13}{(13)}:
\Weq{e-3-76-8}{8}{\lambda \equiv n'\lambda'' \pmod{3},}
and
\Weq{e-3-76-9}{9}{
\begin{array}{ll}
\alpha \equiv \alpha''\partial'\partial_2', & \beta \equiv \beta''a'\partial_2' \\
\gamma \equiv \gamma''a'\partial_2', & \delta \equiv \delta''\partial'\partial_2'
\end{array} \pmod{3}.}

Let $v', v_1', v_2'; v'', v_1'', v_2''$ now have for the numbers $n', n''$ the same meaning that $v, v_1, v_2$ were given in \Go{\Here-e-3-73-3}{\S~73, (3)} for the number $n$, namely:
\[v' = f\left(\frac{c' + \partial'\omega}{a'}\right), \qquad
v'' = f\left(\frac{c'' + \partial''\omega}{a''}\right)\]
and
\Weq{}{10}{\begin{array}{ll}
v_1' = \left(\dfrac{2}{a'}\right) f_1\left(\dfrac{c' + \partial'\omega}{a'}\right), &
v_1'' = \left(\dfrac{2}{a''}\right) f_1\left(\dfrac{c'' + \partial''\omega}{a''}\right), \\[2ex]
v_2' = \left(\dfrac{2}{\partial'}\right) f_2\left(\dfrac{c' + \partial'\omega}{a'}\right), &
v_2'' = \left(\dfrac{2}{\partial''}\right) f_2\left(\dfrac{c'' + \partial''\omega}{a''}\right).
\end{array}}

We apply the table of interchanges \Go{\Here-e-3-73-4}{(4), \S~73}, to these functions. Since $n'$ is in any case not divisible by 3, we must set the cubic roots of unity $\varrho', \sigma' = 1$, whereas by congruences \Go{\Here-e-3-76-8}{(8)}, \Go{\Here-e-3-76-9}{(9)} we have:
\Weq{}{11}{\varrho'' = \varrho^{n'}, \quad \sigma'' = \sigma^{n'}.}
We then get the following corresponding interchanges:
\Weq{e-3-76-12}{12}{\begin{array}{llll}
\omega, & v', & v_1', & v_2', \\
-\dfrac{1}{\omega}, & v', & v_2', & v_1', \\
\omega+1, & e^{-\frac{n'\pi i}{24}}v_1', & e^{-\frac{n'\pi i}{24}}v', & e^{\frac{n'\pi i}{12}}v_2', \\
\hline
\omega, & v'', & v_1'', & v_2'', \\
-\dfrac{1}{\omega}, & \varrho^{n'}v'', & \varrho^{n'}v_2'', & \varrho^{n'}v_1'', \\
\omega+1, & \sigma^{n'}e^{-\frac{n''\pi i}{24}}v_1'', & \sigma^{n'}e^{-\frac{n''\pi i}{24}}v'', & \sigma^{n'}e^{\frac{n''\pi i}{12}}v_2'',
\end{array}}
which hold together with the interchanges \Go{\Here-e-3-73-4}{(4), \S~73}.

We now distinguish two cases.

1. If
\Weq{}{13}{(n'+1)(n''+1) = 8\mu \equiv 0 \pmod{8},}
\NFolio{3}{278}we set
\Weq{}{14}{U = uvv'v'', \quad U_1 = u_1v_1v_1'v_1'', \quad U_2 = u_2v_2v_2'v_2'',}
and
\Weq{}{15}{\begin{array}{rl}
2A & = U + (-1)^\mu(U_1+U_2), \\
B & = UU_1 + UU_2 + (-1)^\mu U_1U_2, \\
& = \dfrac{4}{U_1} + \dfrac{4}{U_2} + (-1)^\mu\dfrac{4}{U}.
\end{array}}

From \Go{\Here-e-3-76-12}{(12)} and \Go{\Here-e-3-73-4}{\S~73, (4)} we then get the following corresponding interchanges:
\Weq{e-3-76-16}{16}{\begin{array}{lll}
\omega, & A, & B, \\
-\dfrac{1}{\omega}, & \varrho^{n'+1}A, & \varrho^{-(n'+1)}B, \\
\omega+1, & \sigma^{n'+1}e^{\frac{2\mu\pi i}{3}}A, & \sigma^{-(n'+1)}e^{-\frac{2\mu\pi i}{3}}B.
\end{array}}

We apply our principle for deriving modular equations to these functions and note the following as well:

The third roots of unity occurring in \Go{\Here-e-3-76-16}{(16)} are $=1$ if either $n$ is not divisible by 3 and $\mu$ is divisible by 3, or $n''$ is divisible by 3 and $n'$ leaves the remainder 2. In these cases every rational function of $A$ and $B$ is a root of a transformation equation. In the other cases this property belongs to the cube of such a rational function of $A$ and $B$ if the differences of the exponents in all its terms are congruent to one another modulo 3.

If these rational functions are \emph{integral} functions, and if moreover all their values are finite for $q = 0$, they must equal a constant, and this gives us transformation equations.

If $n', n''$ are primes, then here too it is enough (cf. \Go{\Here-s-3-73}{\S~73})\Sic{3x610} for the negative powers of $q$ to drop out of the expansion of such a function in ascending powers of $q$ in the one principal case, namely when
\[
\]
are equal to
\[%
,\]
so that
\[U = f(\omega)f(n'\omega)f(n''\omega)f(n'n''\omega);\]
\NFolio{3}{279}for we can derive the expansions in the remaining cases from the expansion in this one by replacing $\omega$ by
\Weq{e-3-76-17}{17}{\dfrac{\omega}{n}, \quad \dfrac{\omega}{n'}, \quad \dfrac{\omega}{n''}}
and then increasing $\omega$ by integers, which cannot introduce any new negative powers of $q$.

To carry out the computation we use the expansions
\Weq{}{18}{\begin{array}{l}
U = q^{-\frac{(n'+1)(n''+1)}{24}} \times
\prod(1+q^{2h-1})(1+q^{(2h-1)n'})(1+q^{(2h-1)n''})(1+q^{(2h-1)n}) \\
U_1 = q^{-\frac{(n'+1)(n''+1)}{24}} \times
\prod(1-q^{2h-1})(1-q^{(2h-1)n'})(1-q^{(2h-1)n''})(1-q^{(2h-1)n}) \\
U_2 = 4q^{\frac{(n'+1)(n''+1)}{12}} \times
\prod(1+q^{2h})(1+q^{2hn'})(1+q^{2hn''})(1+q^{2hn}),
\end{array}}
which in each case give the expansions of $A$, $B$ in powers, from which the negative powers of $q$ must be eliminated. In this way we compute the following equations very easily:
\Weq{}{19}{\begin{array}{l}
n = 15, \quad A = 1, \\
n = 21, \quad (A^2-B)^2-A = 0, \\
n = 33, \quad A^2-B-A = 4, \\
n = 35, \quad A^2-B-A = 2, \\
n = 55, \quad A^3-B-4A^2-A+4 = 0.
\end{array}}

2. If
\[(n'-1)(n''-1) = 8\mu \equiv 0 \pmod{8},\]
we set
\Weq{}{20}{\begin{array}{l}
A = \dfrac{uv}{v'v''} + (-1)^\mu\left(\dfrac{u_1v_1}{v_1'v_1''} + \dfrac{u_2v_2}{v_2'v_2''}\right), \\[2ex]
B = \dfrac{v'v''}{uv} + (-1)^\mu\left(\dfrac{v_1'v_1''}{u_1v_1} + \dfrac{v_2'v_2''}{u_2v_2}\right),
\end{array}}
and by \Go{\Here-e-3-76-12}{(12)} get the corresponding interchanges:
\Weq{}{21}{\begin{array}{lll}
\omega, & A, & B, \\
-\dfrac{1}{\omega}, & \varrho^{1-n'}A, & \varrho^{n'-1}B, \\
\omega+1, & \sigma^{1-n'}e^{\frac{2\mu\pi i}{3}}A, & \sigma^{n'-1}e^{-\frac{2\mu\pi i}{3}}B.
\end{array}}
\NFolio{3}{280}We can therefore use the same procedure as above, if we add the restriction that only \emph{symmetric} functions of $A$ and $B$, that is, rational functions of $AB$, $A+B$, may be used, for \emph{only} under this assumption do all the other values of such a function follow from one of them by the interchanges \Go{\Here-e-3-76-17}{(17)}. The following examples are easy to compute:
\Weq{e-3-76-22}{22}{\begin{array}{l}
n = 15, \quad AB+1 = 0, \\
n = 35, \quad 2(A+B)-AB = 5 \\
n = 39, \quad 2(A+B)-AB = 3.
\end{array}}

Even in more complicated cases the calculation presents no insurmountable difficulties. Thus in the paper in Acta mathematica vol.~II, p.~359, I gave the following formula for the case $n = 105$:
\[\begin{array}{l}
A = \sum \dfrac{f(3\omega)f(5\omega)f(7\omega)f(105\omega)}{f(\omega)f(15\omega)f(21\omega)f(35\omega)}, \\[2ex]
B = \sum \dfrac{f(\omega)f(15\omega)f(21\omega)f(35\omega)}{f(3\omega)f(5\omega)f(7\omega)f(105\omega)}, \\[2ex]
A^2B^2-4(A+B)^3+10AB(A+B) \\
\quad{}+4(A+B)^2+10AB+14(A+B)+5 = 0,
\end{array}
\Sic{3x611}\]
where the sums $\sum$ in $A$ and $B$ are taken over the three functions $f, f_1, f_2$.

\WSec{3}{77}{Geometric interpretation of the irrational modular equations as modular correspondences.}{Geometric interpretation of the irrational modular equations as modular correspondences.}
We make the meaning of the irrational forms of the modular equations clear by a geometric interpretation. Let us first consider the case $n \equiv -1 \pmod{8}$ and set
\Weq{e-3-77-1}{1}{x = f(\omega), \quad y = f_1(\omega), \quad z = f_2(\omega).}
If we take $x, y, z$ as Cartesian coordinates of a point $P$, this represents a space curve, which we can also express by the two equations:
\Weq{e-3-77-2}{2}{\begin{array}{c}
x^8 - y^8 - z^8 = 0 \\
xyz = \sqrt{2},
\end{array}}
and which we shall call the \emph{fundamental curve}. This curve is thus of order 24. It can be mapped onto
\NFolio{3}{281}a plane curve of order 3 by setting $x^8=X$, $y^8=Y$:
\Weq{}{3}{X\,Y(X-Y)=16.}

If we set [\Go{\Here-e-3-75-1}{\S~75, (1)}]
\Weq{e-3-77-4}{4}{\xi=f\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=\left(\dfrac{2}{a}\right)f_1\left(\dfrac{c+\partial\omega}{a}\right),\ \zeta=\left(\dfrac{2}{\partial}\right)f_2\left(\dfrac{c+\partial\omega}{a}\right),}
the quantities $\xi, \eta, \zeta$ also satisfy equations \Go{\Here-e-3-77-2}{(2)}, since
\[\left(\dfrac{2}{a}\right)\left(\dfrac{2}{\partial}\right)=\left(\dfrac{2}{n}\right)=+1,\]
and the point $\Pi$ with coordinates $\xi, \eta, \zeta$ therefore also lies on the fundamental curve.

An equation
\Weq{e-3-77-5}{5}{\Phi\,(x,\,y,\,z,\,\xi,\,\eta,\,\zeta)=0}
represents, when the point $P$ is held fixed, a \emph{surface} on which $\Pi$ is to lie, and the intersection of this surface with the fundamental curve gives a certain number of points $\Pi$ corresponding to the point $P$. Likewise, a certain number of points $P$ correspond to a fixed point $\Pi$, and this association is called a \emph{correspondence on the fundamental curve.} If the point $P$ coincides with one of the points $\Pi$ corresponding to it, we get a \emph{double point or coincidence of the correspondence.}

If the equation \Go{\Here-e-3-77-5}{(5)} does not change on interchanging $P$ with $\Pi$, the correspondence is \emph{reciprocal}. Such correspondences are given by equations \Go{\Here-e-3-75-8}{(8)}, \Go{\Here-e-3-75-9}{(9)}, \Go{\Here-e-3-75-10}{(10), \S~75}.

Then by \Go{\Here-e-3-75-3}{\S~75, (3)} we are to set:
\[\begin{aligned} 2A &= x\xi+(-1)^{\frac{n+1}{8}}(y\eta+z\zeta)\\ B &= x\xi y\eta+x\xi z\zeta+(-1)^{\frac{n+1}{8}}y\eta z\zeta. \end{aligned}\]
$A$ is of the first degree, $B$ of the second, in the coordinates of each of the two points $P$ and $\Pi$.

We want to determine the degree of these correspondences, that is, the number of points $\Pi$ corresponding to a point $P$. We have to multiply the degree of the equation $\Phi=0$ in $\xi, \eta, \zeta$ by the degree of the fundamental curve, that is, by 24, and we get:
\[\Folio{3}{282}\begin{array}{ll}
\text{for } n=7, & m=24,\\
\dito\quad n=23, & m=24,\\
\dito\quad n=31, & m=96,\\
\dito\quad n=47, & m=48,\\
\dito\quad n=71, & m=72,\\
\dito\quad n=15, & m=72.
\end{array}\]

In the cases 23, 47, 71, then, the degree of the correspondence is equal to the degree of the corresponding modular equation, that is, to the number of transformations in question; in the cases $n=7, 31, 15$ the degree is \emph{three times} the degree of the modular equations.

What do these extra points mean? The explanation is that, in these cases, where $n\equiv 0, 1 \pmod{3}$, the exponents $h+2k$ in all the terms of the function $\Phi_{a,c,\partial}$ [\Go{\Here-e-3-75-5}{\S~75, (5)}], which by equation \Go{\Here-e-3-77-5}{(5)} above is equal to a constant, leave the same remainder modulo 3. So the equation $\Phi=0$ and equations \Go{\Here-e-3-77-2}{(2)} as well are still satisfied when $\xi, \eta, \zeta$ are multiplied by an arbitrary third root of unity. Thus each group of three points of the correspondence gives the same transformation.

With $x, y, z$ determined by \Go{\Here-e-3-77-1}{(1)}, we could also have set, in place of \Go{\Here-e-3-77-4}{(4)},
\Weq{}{6}{\xi=f\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=\left(\dfrac{2}{\partial}\right)f_2\left(\dfrac{c+\partial\omega}{a}\right),\ \zeta=\left(\dfrac{2}{a}\right)f_1\left(\dfrac{c+\partial\omega}{a}\right),}
and hence for $A, B$:
\Weq{}{7}{\begin{aligned} 2A &= x\xi+(-1)^{\frac{n+1}{8}}(y\zeta+z\eta),\\ B &= x\xi y\zeta+x\xi z\eta+(-1)^{\frac{n+1}{8}}y\eta z\zeta. \end{aligned}\Sic{3x613}}
The fundamental curve and the degree of the correspondence would then have stayed the same, but the coincidences would have taken on a different, and indeed simpler, meaning. In both cases the coincidences correspond to singular values of the modular functions for which $\omega$ is an imaginary quadratic irrationality, as we shall see more closely later.

In the case $n\equiv 3 \pmod{8}$ we set
\[x=f^2(\omega),\ y=f_1^2(\omega),\ z=f_2^2(\omega)\]
and
\Weq{}{8}{\xi=f^2\left(\dfrac{c+\partial\omega}{a}\right),\ \eta=f_1^2\left(\dfrac{c+\partial\omega}{a}\right),\ \zeta=f_2^2\left(\dfrac{c+\partial\omega}{a}\right),\Sic{3x614}}
\NFolio{3}{283}and get a fundamental curve
\Weq{}{9}{\begin{aligned} x^4-y^4-z^4 &= 0,\\ x\,y\,z &= 2, \end{aligned}}
of degree only 12. We then have further, by \Go{\Here-s-3-75}{\S~75}:
\Weq{}{10}{\begin{aligned} 4A &= x\xi-y\eta-z\zeta,\\ B &= x\xi y\eta+x\xi z\zeta-y\eta z\zeta, \end{aligned}\Sic{3x615}}
and by \Go{\Here-e-3-75-13}{\S~75 (13)} we get for the degree $m$ of the correspondence:
\[\begin{array}{ll}
n=3, & m=12,\\
n=11, & m=12,\\
n=19, & m=60,
\end{array}\]
so that, as in the preceding case, if $n\equiv 0, 1 \pmod{3}$ the number is too large by a factor of three.

Finally, if $n\equiv 1 \pmod{4}$, we set
\[x=f^4(\omega),\ y=f_1^4(\omega),\ z=f_2^4(\omega)\]
and get a fundamental curve of degree six.

For $n=5$ we get the right number, $m=6$.

\UnitStart{c-3-8}{3}{Chapter 8. The group of the transformation equations and the equation of degree 5.}{Volume III, Chapter 8}
\NextFolio{3}{284}\ChapterHead{Eighth Chapter.}{The group of the transformation equations and the equation of degree 5.}
\WSec{3}{78}{The Galois group of the transformation equations for a prime degree.}{The Galois group of the transformation equations for a prime degree.}
A closer algebraic study of the transformation equations requires knowledge of their Galois group. Since we derived the transformation equations from the division equations, whose group we know (\Go{\Here-s-3-63}{\S~63}), we can form the group of the transformation equations as well.

We arrived at the transformation equations (\Go{\Here-s-3-65}{\S~65}) by finding that the roots of the division equations could be divided into rows that the permutations of the group of the division equation did not tear apart but only permuted among themselves.

Each of these rows is assigned a definite root of a transformation equation, and the \emph{group of the latter therefore consists of all the permutations that the group of the division equation induces among the rows.}

If the degree of transformation $n$ is \emph{an odd prime $p$}, this group admits a very elegant representation suited to further study, and we shall keep this assumption from now on.

In \Go{\Here-e-3-65-3}{\S~65, (3)} we already found the necessary and sufficient condition for two roots of the division equation
\Weq{}{1}{x_{\mu,\mu'},\quad x_{\nu,\nu'}}
to belong to the same row $R$, namely the congruence
\Weq{e-3-78-2}{2}{\mu\,\nu'-\nu\,\mu' \equiv 0 \pmod{p}.}

\NFolio{3}{285}Now if, as is usual in number theory (Gauss, Disquisitiones arithmeticae, art.~31), we use the symbol
\[\frac{a}{b} \pmod{p}\]
for an \emph{integer} [or residue class (mod $p$)] that, when multiplied by $b$, leaves the remainder $a$ on division by $p$, then, provided $\mu'$, $\nu'$ are not divisible by $p$, we can also write the congruence \Go{\Here-e-3-78-2}{(2)} defining a row as follows:
\Weq{}{3}{\frac{\mu}{\mu'} \equiv \frac{\nu}{\nu'} \pmod{p}.}
We are thus led naturally to designate the row $R$ by the value of the ratio
\Weq{e-3-78-4}{4}{\frac{\mu}{\mu'} \equiv z \pmod{p},}
which can be congruent to any of the numbers $0, 1, \ldots, p-1$ and is unchanged throughout a row. At first this leaves one row without a designation, the one in which $\mu'$ and hence all $\nu'$ are divisible by $p$; but this row, too, fits very well into the general notation if, when $\mu' \equiv 0 \pmod{p}$, we set
\Weq{e-3-78-5}{5}{\frac{\mu}{\mu'} \equiv \infty \pmod{p},}
so that we get one more, a $(p+1)$th row $R_\infty$. The entire set of rows, of which there are $p+1$, is accordingly denoted by:
\Weq{}{6}{R_\infty, R_0, R_1, \ldots, R_{p-1}.}

The corresponding roots of a transformation equation will then be denoted by
\Weq{e-3-78-7}{7}{v_\infty, v_0, v_1, \ldots, v_{p-1}.}

If, for example, we take the invariant equation (\Go{\Here-s-3-69}{\S~69}) as our starting point, then [by the specifications in \Go{\Here-e-3-68-10}{\S~68, (10)} for the numbers $a$, $c$, $\partial$] we are to set
\Weq{}{8}{v_\infty = j(p\,\omega), \quad v_z = j\left(\frac{z+\omega}{p}\right),}
and likewise if any other transformation equation is chosen.

\NFolio{3}{286}With this notation we can derive the group of the transformation equation directly from that of the division equation.

We first take as our domain of rationality the set of rational functions of $\varkappa^2$ with \emph{rational} numerical coefficients.

By \Go{\Here-s-3-63}{\S~63}, 3, in this domain of rationality the group of the division equation consists of all substitutions that take $\mu$, $\mu'$ to
\[\begin{array}{c} \partial \mu - b \mu' \\ -c \mu + a \mu', \end{array}\]
where $a$, $b$, $c$, $\partial$ are arbitrary integers taken modulo $p$ whose determinant
\Weq{}{9}{\Delta = a\partial - bc}
is not divisible by $p$, and the total number of these substitutions is
\Weq{e-3-78-10}{10}{p(p-1)(p^2-1) \qquad [\S\,63,\,(27)].}

Thus in the notation \Go{\Here-e-3-78-4}{(4)}, \Go{\Here-e-3-78-5}{(5)} we find that \emph{the group of the transformation equation consists of all} the \emph{permutations expressed} by the symbol
\Weq{e-3-78-11}{11}{\left(z, \frac{\partial z - b}{-cz+a}\right) \pmod{p}.}

We denote a substitution $(z, z')$, when
\Weq{e-3-78-12}{12}{z \equiv \frac{c+\partial z'}{a+bz'} \pmod{p},}
much as before, by
\Weq{e-3-78-13}{13}{\begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix},}
and for the composition of two such substitutions, if
\[z' \equiv \frac{c'+\partial' z''}{a'+b'z''} \pmod{p},\]
we get the rule:
\Weq{e-3-78-14}{14}{(z,z')(z',z'') \equiv \begin{pmatrix} a, & b \\ c, & \partial \end{pmatrix}\begin{pmatrix} a', & b' \\ c', & \partial' \end{pmatrix} \equiv \begin{pmatrix} aa'+bc', & ab'+b\partial' \\ ca'+\partial c', & cb'+\partial\partial' \end{pmatrix} \pmod{p},}
\NFolio{3}{287}in agreement with the rule for composing two transformations in \Go{\Here-s-3-28}{\S~28}. The substitution \Go{\Here-e-3-78-11}{(11)} is accordingly denoted by
\[\begin{pmatrix} \partial, & c \\ b, & a \end{pmatrix}.\]

We denote by $\mathfrak{L}$ the group formed by all substitutions of this form [under \Go{\Here-e-3-78-14}{(14)}] (group of linear substitutions).

The functions \Go{\Here-e-3-78-12}{(12)} of $z'$ and thus also the substitutions \Go{\Here-e-3-78-13}{(13)} remain unchanged if the four numbers $a$, $b$, $c$, $\partial$ are multiplied by one and the same factor not divisible by $p$. From \Go{\Here-e-3-78-10}{(10)} we thus get the number of these functions, or the order of the group $\mathfrak{L}$:
\Weq{}{15}{p(p^2-1),}
which is also easy to find by direct counting.

If in one of the substitutions \Go{\Here-e-3-78-13}{(13)} the four numbers $a$, $b$, $c$, $\partial$ are multiplied by a common factor not divisible by $p$, the determinant $\Delta$ is multiplied by the \emph{square} of this factor. So this multiplication leaves unchanged not the determinant $\Delta$, but its quadratic character, that is, the value of the symbol
\[\left(\frac{\Delta}{p}\right).\]

When we compose two of the substitutions \Go{\Here-e-3-78-13}{(13)}, their determinants multiply, and it follows that \emph{all substitutions in the group $\mathfrak{L}$ in which $\Delta$ is a quadratic residue modulo $p$ form a group of their own, which we shall denote by $\mathfrak{L}_0$.}

The group $\mathfrak{L}_0$ is a (proper) divisor of the group $\mathfrak{L}$, of index 2.

Starting with the substitutions of $\mathfrak{L}_0$ and composing with any substitution $(z, \beta z) = \begin{pmatrix} 1, & 0 \\ 0, & \beta^{-1} \end{pmatrix}$, where $\beta$ and hence also $\beta^{-1}$ is a quadratic nonresidue modulo $p$, we get the whole group $\mathfrak{L}$.

If $\Delta$ is a quadratic residue modulo $p$, we can choose a common factor by which to multiply $a$, $b$, $c$, $\partial$ so that $\Delta \equiv 1 \pmod{p}$, and thus we can also represent the group $\mathfrak{L}_0$ by
\Weq{e-3-78-16}{16}{\Folio{3}{288}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \alpha\delta - \beta\gamma \equiv 1 \pmod{p}.}

In such a substitution the numbers $\alpha$, $\beta$, $\gamma$, $\delta$ are determined modulo $p$ up to their common sign. The order of the group $\mathfrak{L}_0$ is
\Weq{}{17}{\frac{1}{2}p(p^2-1).}

But we arrive at form \Go{\Here-e-3-78-16}{(16)} directly if we take as the group of the division equation not the group $\mathfrak{A}$ but the group $\mathfrak{B}$ of \Go{\Here-s-3-63}{\S~63}, that is, if we \emph{adjoin the $p$th roots of unity to the domain of rationality}, which gives the theorem:

\emph{The group $\mathfrak{L}_0$ is the group of the transformation equation when the $p$th roots of unity are adjoined to the domain of rationality.}

But to reduce the group $\mathfrak{L}$ to the group $\mathfrak{L}_0$, it is enough to adjoin a two-valued function, so adjoining the $p$th roots of unity goes too far. The theorems of \Go{\Here-s-3-63}{\S\S~63}, 65 tell us what irrationality it is \emph{necessary} to adjoin.

In \Go{\Here-s-3-63}{\S~63}, 3 we saw that the $p$th root of unity $\varrho$ can be expressed rationally in terms of the roots of the division equation, and that a substitution of the group $\mathfrak{A}$ whose determinant is congruent to $m$ takes $\varrho$ to $\varrho^m$. Further, in \Go{\Here-s-3-65}{\S~65} we proved that adjoining all the roots of a transformation equation reduces the group of the division equation to the group $\mathfrak{A}_0$, which consists of all substitutions of the form
\Weq{}{18}{\begin{pmatrix} a, & 0 \\ 0, & a \end{pmatrix},}
where $a$ is an arbitrary number not divisible by $p$. The determinants of the substitutions of $\mathfrak{A}_0$ are thus squares, and are therefore congruent modulo $p$ to one or another of the $\frac{1}{2}(p-1)$ \emph{quadratic residues} modulo $p$.

The sum
\Weq{}{19}{A = \sum\limits^{a}\varrho^a,}
in which $a$ runs through all the \emph{quadratic residues} modulo $p$, therefore remains unchanged under the substitutions
\NFolio{3}{289}of $\mathfrak{A}_0$, and so can be \emph{expressed rationally in terms of the roots of the transformation equation}. The sum $A$ remains unchanged under the substitutions of the group $\mathfrak{B}$ and \emph{hence also under} $\mathfrak{L}_0$, whereas under the substitutions of $\mathfrak{A}$, and hence also of $\mathfrak{L}$, it takes \emph{two different} values, namely, if $b$ runs through the sequence of \emph{nonresidues},
\[A = \sum\limits^{a}\varrho^a, \qquad B = \sum\limits^{b}\varrho^b.\]

$A$ is therefore a function belonging to the group $\mathfrak{L}_0$, and adjoining it reduces $\mathfrak{L}$ to $\mathfrak{L}_0$.

But the values of the sums $A$, $B$ are known (Vol.~I, \Go{\Here-s-1-171}{\S~179}):
\[A = \frac{-1 \pm \sqrt{(-1)^{\frac{p-1}{2}}\,p}}{2}, \qquad
B = \frac{-1 \mp \sqrt{(-1)^{\frac{p-1}{2}}\,p}}{2}.\]

The sign of the root depends on the choice of the root $\varrho$ and can be determined, but does not matter here. We therefore have the theorem:

\emph{The group of the transformation equation is $\mathfrak{L}_0$ if $\sqrt{(-1)^{\frac{p-1}{2}}\,p}$ is adjoined to the domain of rationality.}

The group of the invariant equation can also be derived without the \emph{division} of elliptic functions, in the following simple way, though this gives only the \emph{monodromy group}, that is, the group in the field of \emph{rational functions} of $j(\omega)$, leaving aside which constants must be adjoined. We restrict ourselves to the case of a prime degree $p$ of transformation, and set
\Weq{}{20}{v_c = j\!\left(\frac{c+\omega}{p}\right), \qquad v_\infty = j(p\omega), \qquad u = j(\omega),}
where $c$ is to be taken modulo $p$.

If we apply a linear substitution $S = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ to $\omega$, $j(\omega)$ remains unchanged and $v_c$ goes to $v_{c'}$. To find $c'$ we have to look for a second linear substitution $S' = \begin{pmatrix}\alpha', & \beta' \\ \gamma', & \delta'\end{pmatrix}$ such that
\[\begin{pmatrix}\alpha', & \beta' \\ \gamma', & \delta'\end{pmatrix}
\begin{pmatrix}p, & 0 \\ c', & 1\end{pmatrix}
=
\begin{pmatrix}p, & 0 \\ c, & 1\end{pmatrix}
\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}\]
\NFolio{3}{290}or
\[\begin{aligned}
p\alpha' + c'\beta' &= p\alpha, & \beta' &= p\beta\\
p\gamma' + c'\delta' &= c\alpha+\gamma, & \delta' &= c\beta+\delta.
\end{aligned}\]
From the third equation we get $c'\delta' \equiv c\alpha+\gamma$, and with the help of the fourth,
\[c' \equiv \frac{c\alpha+\gamma}{c\beta+\delta} \pmod{p}.\]

If $c\beta+\delta \equiv 0$, we get $c' \equiv \infty$, and if $c \equiv \infty$, it follows that $c' \equiv \alpha/\beta$.

In applying this to find $c$, $c'$, we may replace $\alpha$, $\beta$, $\gamma$, $\delta$ by congruent numbers $a$, $b$, $c$, $d$ whose determinant $ad-bc$ is a quadratic residue modulo $p$\Sic{3x617}, and it can also be shown that every substitution of the group $\mathfrak{L}_0$ can be obtained this way. Thus every function of $v_c$ that is left unchanged by the substitutions of the group $\mathfrak{L}_0$ also remains unchanged when a linear substitution is applied to $\omega$, and is consequently a rational function of $j(\omega)$. But this reasoning tells us nothing about the nature of the coefficients of that function, so we have identified $\mathfrak{L}_0$ only as the monodromy group of the invariant equation.

\WSec{3}{79}{Investigation of the group $\mathfrak{L}_0$.\footnote{On the group of linear substitutions $\mathfrak{L}_0$, see: Galois, Liouville's Journal, vol.~XI. Serret, Algèbre supérieure, Section IV, Chapitre IV. C. Jordan, Traité des Substitutions. Gierster, Gruppe der Modulargleichungen. Mathematische Annalen, vol.~18.}}{Investigation of the group L₀.}
In Chapter 10 of Vol. II we investigated the congruence group and its divisors in full generality. Here we carry out the investigation again in a more specific form, as far as it bears on the transformation problem.

The substitutions in $\mathfrak{L}_0$
\Weq{}{1}{\begin{pmatrix}a, & b \\ c, & \partial\end{pmatrix} = \left(z, \frac{-c+az}{\partial-bz}\right),}
in which
\Weq{}{2}{\Delta = a\partial - bc}
is a quadratic residue modulo $p$, can, as we noted earlier, be put in the form
\Weq{e-3-79-3}{3}{\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix} = \left(z, \frac{-\gamma+\alpha z}{\delta-\beta z}\right),}
\NFolio{3}{291}where
\Weq{e-3-79-4}{4}{\alpha\delta - \beta\gamma \equiv 1 \pmod{p};}
if by $\sqrt{\Delta} \pmod{p}$ we mean an integer whose square is congruent to $\Delta$ modulo $p$, we need only set
\[\begin{aligned}
a &\equiv \alpha\sqrt{\Delta}, & b &\equiv \beta\sqrt{\Delta}\\
c &\equiv \gamma\sqrt{\Delta}, & \partial &\equiv \delta\sqrt{\Delta}
\end{aligned} \pmod{p}.\]
In form \Go{\Here-e-3-79-3}{(3)}, the signs of $\alpha$, $\beta$, $\gamma$, $\delta$ can still all be changed together.

We ask which elements $z$ are left unchanged by a substitution of the form \Go{\Here-e-3-79-3}{(3)}. They are determined by the congruence
\[z \equiv \frac{\gamma+\delta z}{\alpha+\beta z} \pmod{p},\]
or
\Weq{e-3-79-5}{5}{\beta z^2 + (\alpha-\delta) z - \gamma \equiv 0 \pmod{p},}
a congruence that has at most two incongruent roots unless it holds identically. To find these roots, we write congruence \Go{\Here-e-3-79-5}{(5)}, assuming first that $\beta$ is not divisible by $p$, as
\[\left(\beta z + \frac{\alpha-\delta}{2}\right)^2 \equiv \left(\frac{\alpha-\delta}{2}\right)^2 + \beta\gamma \pmod{p},\]
or, with the help of \Go{\Here-e-3-79-4}{(4)}, as
\Weq{}{6}{\left(\beta z + \frac{\alpha-\delta}{2}\right)^2 \equiv \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \pmod{p}.}
We must therefore distinguish three cases:
\[\mathrm{I.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \equiv 0 \pmod{p}\]
then congruence \Go{\Here-e-3-79-5}{(5)} has one root; \emph{there is one and only one element $z$ that remains unchanged}.
\[\mathrm{II.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \ \text{a quadratic residue of $p$};\]
congruence \Go{\Here-e-3-79-5}{(5)} has two distinct roots, and there are two elements $z$ that remain unchanged.
\[\mathrm{III.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 - 1 \ \text{a quadratic nonresidue of $p$};\]
congruence \Go{\Here-e-3-79-5}{(5)} has no root at all, \emph{and every element $z$ is moved}.

\NFolio{3}{292}If $\beta \equiv 0$, then \Go{\Here-e-3-79-5}{(5)} always has the root $z = \infty$; if in addition $\delta \equiv \alpha$ and $\gamma$ is not $\equiv 0 \pmod{p}$, this is the only root. In this case, however,
\[\alpha\delta \equiv 1, \qquad \alpha \equiv \delta, \qquad \left(\frac{\alpha+\delta}{2}\right)^2 \equiv 1 \pmod{p},\]
and condition I is satisfied. But if $\gamma \equiv 0 \pmod{p}$ as well, the substitution is the \emph{identity}.

If $\beta \equiv 0$ but $\alpha-\delta$ is not $\equiv 0 \pmod{p}$, then \Go{\Here-e-3-79-5}{(5)} has a second root. Since we now have $\alpha\delta \equiv 1 \pmod{p}$, we have
\[\left(\frac{\alpha+\delta}{2}\right)^2 - 1 \equiv \left(\frac{\alpha-\delta}{2}\right)^2 \pmod{p},\]
so the quantity is a quadratic residue and condition II is satisfied. We sum up these theorems as follows:

\emph{In case I, one element or all elements remain unchanged; in case II, two elements remain unchanged; and in case III, all elements are changed.}

If we repeat one and the same substitution
\Weq{}{7}{A = \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}}
several times, we get the substitutions
\[A, \ A^2, \ A^3 \dots,\]
among which the identity substitution $\begin{pmatrix}1, & 0 \\ 0, & 1\end{pmatrix}$ must eventually occur. If $n$ is the least positive number for which
\[A^n = \begin{pmatrix}1, & 0 \\ 0, & 1\end{pmatrix},\]
then $n$ is called the order of $A$ (Vol. II, \Go{\Here-s-2-2}{\S~2}).

If for any $m$ we set
\[A^m = \begin{pmatrix}\alpha_m, & \beta_m \\ \gamma_m, & \delta_m\end{pmatrix},\]
we get the following system of recurrence formulas for calculating the numbers $\alpha_m$, $\beta_m$, $\gamma_m$, $\delta_m$:
\Weq{e-3-79-8}{8}{\begin{aligned}
\alpha_{m+1} &= \alpha\alpha_m+\beta\gamma_m, & \beta_{m+1} &= \alpha\beta_m+\beta\delta_m,\\
\gamma_{m+1} &= \gamma\alpha_m+\delta\gamma_m, & \delta_{m+1} &= \gamma\beta_m+\delta\delta_m.
\end{aligned}}

These formulas make it particularly simple to calculate the numbers $\alpha_m$, $\beta_m$, $\gamma_m$, $\delta_m$ in case I.

\NFolio{3}{293}In this case, since we may reverse the signs of $\alpha$, $\beta$, $\gamma$, $\delta$ all at once, we can assume
\[\alpha+\delta\equiv 2, \quad \alpha\delta-\beta\gamma\equiv 1 \pmod{p},\]
and so from \Go{\Here-e-3-79-8}{(8)} we get
\[\begin{aligned}
\alpha_2 &\equiv -1+2\alpha, & \beta_2 &\equiv 2\beta\\
\delta_2 &\equiv -1+2\delta, & \gamma_2 &\equiv 2\gamma\\
\alpha_3 &\equiv -2+3\alpha, & \beta_3 &\equiv 3\beta\\
\delta_3 &\equiv -2+3\delta, & \gamma_3 &\equiv 3\gamma
\end{aligned} \pmod{p},\]
from which, by passing from $m$ to $m+1$, we infer
\Weq{e-3-79-9}{9}{\begin{aligned}
\alpha_m &\equiv -(m-1)+m\alpha, & \beta_m &\equiv m\beta\\
\delta_m &\equiv -(m-1)+m\delta, & \gamma_m &\equiv m\gamma
\end{aligned} \pmod{p}.}

\emph{This shows that all the $A^m$ again belong to case I, and that $p$ is the order of} $A$.

Serret has carried out the analogous investigation for the two other cases, but it does not seem necessary for our purpose.

We do, however, want to add here the theorem \emph{that the whole group $\mathfrak{L}_0$ can be composed from the following two particular substitutions}
\Weq{e-3-79-10}{10}{A=\begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix}, \quad B=\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}.}

The proof follows from \Go{\Here-s-3-30}{\S~30} once we note that for every system of numbers $\alpha$, $\beta$, $\gamma$, $\delta$ satisfying the condition $\alpha\delta-\beta\gamma\equiv 1 \pmod{p}$, we can choose a system $\alpha'$, $\beta'$, $\gamma'$, $\delta'$ such that
\[\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix} \equiv \begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix} \pmod{p} \ \text{and}\ \alpha'\delta'-\beta'\gamma'=1.\]
Thus all substitutions of $\mathfrak{L}_0$ are among those considered in \Go{\Here-s-3-30}{\S~30}. But we can also easily show how an arbitrary substitution in $\mathfrak{L}_0$ is actually composed from $A$ and $B$, and so prove the theorem independently of \Go{\Here-s-3-30}{\S~30}.

For if we first take $c$ to be any number not divisible by $p$, direct calculation readily gives
\Weq{}{11}{A^c=\begin{pmatrix}1, & 0\\ c, & 1\end{pmatrix}, \quad C=\begin{pmatrix}c, & 0\\ 0, & c^{-1}\end{pmatrix}=A^{-c^{-1}}BA^{-c}BA^{-c^{-1}}B.}
\NFolio{3}{294}Then, if $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ is any substitution in $\mathfrak{L}_0$ and $\beta$ is different from $0$, we have
\Weq{}{12}{\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}=\begin{pmatrix}1, & 0\\ \delta\beta^{-1}, & 1\end{pmatrix}\begin{pmatrix}\beta, & 0\\ 0, & \beta^{-1}\end{pmatrix}\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\begin{pmatrix}1, & 0\\ \alpha\beta^{-1}, & 1\end{pmatrix},}
and if $\beta=0$, we have
\Weq{}{13}{\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix}=\begin{pmatrix}\alpha, & 0\\ 0, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}1, & 0\\ \gamma\alpha, & 1\end{pmatrix}.}

It follows from this theorem \emph{that a group contained in $\mathfrak{L}_0$ that contains the two substitutions $A, B$ must be identical with $\mathfrak{L}_0$}.

\WSec{3}{80}{Normal divisors of the group $\mathfrak{L}_0$.}{Normal divisors of the group L₀.}
To see what reductions of the transformation equation may be possible, we must first of all investigate the divisors of the group $\mathfrak{L}_0$. We ask first whether there is a \emph{normal divisor} $\mathfrak{K}$ of $\mathfrak{L}_0$ (Vol. II, \Go{\Here-s-2-3}{\S~3})\footnote{In Galois's terminology: ``Proper divisors''.}.

If
\Weq{}{1}{S=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}}
is any substitution in $\mathfrak{K}$ other than the identity, then, by the nature of a normal divisor, $\mathfrak{K}$ also contains every substitution
\Weq{e-3-80-2}{2}{U=TST^{-1},}
where
\Weq{}{3}{T=\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix}}
is an \emph{arbitrary} substitution in $\mathfrak{L}_0$.

We set ourselves the task of finding $T$ and $\xi$ so that
\Weq{e-3-80-4}{4}{U=\begin{pmatrix}0, & 1\\ -1, & \xi\end{pmatrix}.}
This condition can also be written
\[\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix}\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}=\begin{pmatrix}0, & 1\\ -1, & \xi\end{pmatrix}\begin{pmatrix}\alpha', & \beta'\\ \gamma', & \delta'\end{pmatrix},\]
\NFolio{3}{295}and leads to the congruences
\Weq{e-3-80-5}{5}{\begin{aligned}
1.&\quad \alpha'\alpha+\beta'\gamma \equiv \gamma'\\
2.&\quad \alpha'\beta+\beta'\delta \equiv \delta'\\
3.&\quad \gamma'\alpha+\delta'\gamma \equiv -\alpha'+\gamma'\xi\\
4.&\quad \gamma'\beta+\delta'\delta \equiv -\beta'+\delta'\xi
\end{aligned} \pmod{p};}
from 1 and 2 it follows further that
\Weq{}{6}{\begin{aligned}
5.&\quad \alpha' \equiv \gamma'\delta-\delta'\gamma\\
6.&\quad \beta' \equiv -\gamma'\beta+\delta'\alpha
\end{aligned} \pmod{p}.}

Substituting these values in congruences 3 and 4 of \Go{\Here-e-3-80-5}{(5)} gives
\[\begin{aligned}
\gamma'(\alpha+\delta-\xi) &\equiv 0\\
\delta'(\alpha+\delta-\xi) &\equiv 0
\end{aligned} \pmod{p},\]
from which, since $\gamma'$, $\delta'$ cannot both be divisible by $p$, it follows that
\Weq{}{7}{\xi \equiv \alpha+\delta \pmod{p}.}
With $\xi$ so determined, congruences 3 and 4 of \Go{\Here-e-3-80-5}{(5)} follow from 1 and 2. But if we substitute $\gamma'$, $\delta'$ from 1 and 2 into
\Weq{}{8}{\alpha'\delta'-\beta'\gamma' \equiv 1 \pmod{p},}
we get
\Weq{e-3-80-9}{9}{\alpha'^2\beta+\alpha'\beta'(\delta-\alpha)-\beta'^2\gamma \equiv 1 \pmod{p}.}

Once $\alpha'$, $\beta'$ have been determined from this, all the requirements stated in \Go{\Here-e-3-80-5}{(5)}, and thus also in \Go{\Here-e-3-80-2}{(2)}, \Go{\Here-e-3-80-4}{(4)}, are satisfied.

It remains, then, to show that congruence \Go{\Here-e-3-80-9}{(9)} is always solvable.

This is plainly possible if $\beta$ or $-\gamma$ is a quadratic residue modulo $p$, for then
\[\begin{aligned}
\alpha' &\equiv \sqrt{\beta^{-1}}, & \beta' &\equiv 0\\
\text{or}\quad \alpha' &\equiv 0, & \beta' &\equiv \sqrt{-\gamma^{-1}}
\end{aligned} \pmod{p}\]
meets the requirement.

We must now distinguish according as the substitution $S$ belongs to class I, II, or III \Go{\Here-s-3-79}{of the preceding section}.

Suppose first that
\[\text{I.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2 \equiv 1 \pmod{p}.\]
Then if we put $S^m$ in place of $S$, by \Go{\Here-e-3-79-9}{\S~79, (9)}, $\beta$ goes over into $m\beta$ and $\gamma$ into $m\gamma$, and we can always choose $m$ so that $m\beta$ or $-m\gamma$ is a quadratic residue modulo $p$.

This also covers the case in which $\beta \equiv 0$ or $\gamma \equiv 0$ and $\alpha \equiv \delta \pmod{p}$.

\NFolio{3}{296}If, on the other hand, $\beta \equiv 0$ and $\alpha-\delta$ is not divisible by $p$, we can choose $\beta'$ arbitrarily in \Go{\Here-e-3-80-9}{(9)} and then determine $\alpha'$ from a congruence of the first degree.

If $\beta$ is not divisible by $p$, put \Go{\Here-e-3-80-9}{(9)} in the form
\Weq{e-3-80-10}{10}{\left[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right)\right]^2 \equiv \beta+\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \pmod{p};}
and if now
\[\text{II.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2-1 \ \text{is a quadratic residue of}\ p\text{, then determine}\]
$\beta'$ from the congruence
\[\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \equiv \left(\frac{\beta-1}{2}\right)^2.\]
This turns \Go{\Here-e-3-80-10}{(10)} into
\[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right) \equiv \pm \frac{\beta+1}{2} \pmod{p},\]
from which $\alpha'$ can be determined whichever sign is chosen.

If
\[\text{III.} \qquad \left(\frac{\alpha+\delta}{2}\right)^2-1 \ \text{is a quadratic nonresidue of}\ p \ \text{and at the}\]
same time $\beta$ is a quadratic nonresidue, we can always choose a nonresidue $\nu$ so that $\beta+\nu$ is a quadratic residue. For if we let $\nu$ in $\beta+\nu$ run through the nonresidues, the results cannot \emph{all} be nonresidues, since $\beta$ itself would then have to be among them.

We can then choose $\beta'$ so that
\[\beta'^2\left[\left(\frac{\alpha+\delta}{2}\right)^2-1\right] \equiv \nu \pmod{p},\]
and then find $\alpha'$ from
\[\alpha'\beta+\beta'\left(\frac{\delta-\alpha}{2}\right) \equiv \pm\sqrt{\beta+\nu} \pmod{p}.\]
It follows that:

\emph{A normal divisor $\mathfrak{K}$ of the group $\mathfrak{L}_0$ must certainly contain a substitution $U$ of the form}
\Weq{e-3-80-11}{11}{
.}

\emph{Suppose first that $\xi$ is different from zero $ \pmod{p}$.}

\NFolio{3}{297}By the definition of a normal divisor, $\mathfrak{K}$ also contains the substitution
\Weq{}{12}{%
,}
and consequently also
\Weq{}{13}{%
 \equiv A^{2\xi}\ [\S\,79,\ (11)],}
hence $A$ and all its powers. Thus $\mathfrak{K}$ also contains
\Weq{}{14}{%
}
for any $\eta$, that is, substitution \Go{\Here-e-3-80-11}{(11)} for \emph{every possible} $\xi$, and so also
\[B = %
.\]

By the theorem \Go{\Here-s-3-79}{of the preceding section}, the group $\mathfrak{K}$ is therefore identical with $\mathfrak{L}_0$.

It remains to discuss the possibility that in \Go{\Here-e-3-80-11}{(11)} we have $\xi \equiv 0$.

In this case the group $\mathfrak{K}$ contains the substitution
\[B = %
,\]
and consequently, for any $\alpha$ not divisible by $p$, also
\[V = %
.\]

From this we infer that $\mathfrak{K}$ also contains
\[W = %
.\]

Now if $p$ is greater than 5, we can choose $\alpha$ so that $\alpha^4 - 1$ is not divisible by $p$; then $\mathfrak{K}$ also contains the substitution $A$ and its powers, and is therefore identical with $\mathfrak{L}_0$.

If $p = 5$, then $\alpha^4 - 1$ is always divisible by $p$, so this argument does not apply.

In this case, however, the definition of a normal divisor shows that $\mathfrak{K}$ contains:
\[\Folio{3}{298}%
,\]
that is, $A^2$ and hence all the powers of $A$. As above, we conclude that $\mathfrak{K}$ is identical with $\mathfrak{L}_0$. We thus have the theorem:

\emph{If $p > 3$, the group $\mathfrak{L}_0$ has no normal divisor.}

In the case $p = 3$, $\mathfrak{K}$ likewise contains
\[%
,\]
and therefore also
\[%
,\]
and the four substitutions
\Weq{e-3-80-15}{15}{%
}
do in fact form a normal divisor of $\mathfrak{L}_0$ of index 3.

In the case $p = 3$, the group $\mathfrak{L}_0$ is isomorphic to the alternating group of permutations of four elements. This is the group of an \emph{arbitrary} equation of degree four when the square root of the discriminant is adjoined to the domain of rationality. The divisor \Go{\Here-e-3-80-15}{(15)} of this group, of index 3, then gives the cubic resolvent of the biquadratic equation familiar from algebra.

A function \emph{belonging} to the group \Go{\Here-e-3-80-15}{(15)}, in the roots $v_\infty, v_0, v_1, v_2$ of the transformation equation for the third degree of transformation, is, for example,
\[v_\infty v_0 + v_1 v_2\]
or
\[(v_\infty - v_0)(v_1 - v_2).\]

The difference between these two functions is that the former is left unchanged by the substitution of determinant $-1$
\[\begin{pmatrix} -1, & 0 \\ 0, & 1 \end{pmatrix},\]
while the latter changes sign. The former will therefore lead to an equation of degree three with \emph{rational} coefficients, while $\sqrt{-3}$ still occurs in the cubic equation for the latter (\Go{\Here-s-3-78}{\S~78}).

\NextFolio{3}{299}\WSec{3}{81}{Non-normal divisors of $\mathfrak{L}_0$.}{Non-normal divisors of L₀.}
We now leave aside the case $p = 3$ and ask which non-normal divisors of the group $\mathfrak{L}_0$ have index less than $p+1$; on the existence of such divisors depends whether we can form resolvents of the transformation equation \emph{of degree less than $p+1$.}

First, we can show that the index of a divisor $\mathfrak{K}$ of $\mathfrak{L}_0$ can never be less than $p$.

Let
\Weq{}{1}{\mathfrak{K} = S_0,\ S_1,\ \ldots,\ S_{\nu-1}}
be any divisor of $\mathfrak{L}_0$ of order $\nu$, and let
\Weq{}{2}{T = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix},}
if possible, be a substitution of order $p$ that occurs in $\mathfrak{L}_0$ but not in $\mathfrak{K}$. Since $p$ is prime, no lower power of $T$ than the $p$th can occur in $\mathfrak{K}$ either. The cosets
\Weq{}{3}{\mathfrak{K},\ T\mathfrak{K},\ T^2\mathfrak{K},\ \ldots,\ T^{p-1}\mathfrak{K}}
consist of elements $T^i S_k$ that are \emph{all distinct from one another}, so $\nu p$ is at most equal to the order of the group $\mathfrak{L}_0$, that is:
\[\nu p \leqq p\,\frac{p^2-1}{2}.\]

Thus the index of $\mathfrak{K}$, that is, the quotient
\[p\,\frac{p^2-1}{2} : \nu,\]
is \emph{equal to $p$ or greater than $p$.}

A divisor $\mathfrak{K}$ of $\mathfrak{L}_0$ whose index is less than $p$ must therefore contain \emph{all} substitutions of order $p$, and hence also (\Go{\Here-s-3-79}{\S~79}, I) all substitutions $T$ in which
\Weq{}{4}{\alpha + \delta \equiv 2 \pmod{p}.}

Such a group $\mathfrak{K}$ therefore contains first of all the substitution
\Weq{}{5}{A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}}
\NFolio{3}{300}and its powers; it also contains the substitutions
\[\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 2, & 1 \\ -1, & 0 \end{pmatrix},\]
and consequently
\Weq{}{6}{B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} 2, & 1 \\ -1, & 0 \end{pmatrix}.}

But if $\mathfrak{K}$ contains the substitutions $A$, $B$, then by \Go{\Here-s-3-79}{\S~79} it must be identical with $\mathfrak{L}_0$. We thus have the theorem:

\emph{The index of a divisor of $\mathfrak{L}_0$ cannot be less than $p$.}

Our problem thus comes down to asking which divisors of $\mathfrak{L}_0$ have index $p$, or order $\dfrac{p^2-1}{2}$.

Let $\mathfrak{K}$ be such a divisor and $S_0, S_1, \ldots, S_{\nu-1}$ its elements, so that the number $\nu$ has the value
\Weq{}{7}{\nu = \frac{p^2-1}{2}.}

Since the order of each element of a group is always a divisor of the order of the group, and since $\nu$ is not divisible by $p$, $\mathfrak{K}$ can contain \emph{no} element of order $p$. If we therefore take for $T$ the substitution of order $p$
\Weq{}{8}{A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix},}
we can decompose the group $\mathfrak{L}_0$ into the $p$ cosets:
\Weq{e-3-81-9}{9}{\mathfrak{L}_0 = \mathfrak{K},\ A\mathfrak{K},\ A^2\mathfrak{K}\ \ldots,\ A^{p-1}\mathfrak{K}.}

All the conjugate divisors
\[T\mathfrak{K}T^{-1}\]
have the same order as $\mathfrak{K}$, and hence the same index.

Let $g$ now be a primitive root of the prime $p$, and let
\Weq{}{10}{C = \begin{pmatrix} g, & 0 \\ 0, & g^{-1} \end{pmatrix},}
be a substitution that is plainly of order $\dfrac{p-1}{2}$. Like every substitution in $\mathfrak{L}_0$, it must occur in one of the cosets in \Go{\Here-e-3-81-9}{(9)}; that is, there is a substitution $S$ in $\mathfrak{K}$ and an exponent $\lambda$ for which
\Weq{e-3-81-11}{11}{C = A^\lambda S,\quad S = A^{-\lambda} C.}

\NFolio{3}{301}But we can go on to choose $\gamma$ so that
\Weq{}{12}{A^{\gamma-\lambda}CA^{-\gamma}=C.}
This gives the condition
\[\gamma(g-g^{-1})\equiv\lambda g \pmod{p},\]
which can always be satisfied since $p>3$. Then by \Go{\Here-e-3-81-11}{(11)} we have
\[C=A^{\gamma}SA^{-\gamma}.\]

Thus $C$ occurs in the divisor $A^{\gamma}\mathfrak{K} A^{-\gamma}$ conjugate to $\mathfrak{K}$, and by taking this group in place of $\mathfrak{K}$ we may assume without loss of generality that $\mathfrak{K}$ itself contains the substitution $C$.

The substitution
\[B=\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\]
may or may not occur in $\mathfrak{K}$. In the first case $\mathfrak{K}$ also contains all the substitutions composed from $B$ and $C$. They are all of one of the two forms
\Weq{e-3-81-13}{13}{\begin{pmatrix}g^{r}, & 0\\ 0, & g^{-r}\end{pmatrix},\qquad r=0,1,\dots\frac{p-3}{2},}
or
\Weq{e-3-81-14}{14}{\begin{pmatrix}0, & g^{-r}\\ -g^{r}, & 0\end{pmatrix},}
and there are $p-1$ of them. In the first case, then, $\mathfrak{K}$ contains all substitutions of the forms \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}; in the second, it contains all substitutions of the form \Go{\Here-e-3-81-13}{(13)} and \emph{none} of the form \Go{\Here-e-3-81-14}{(14)}.

Now let
\Weq{}{15}{V=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}}
be a substitution in $\mathfrak{K}$ that is of neither form \Go{\Here-e-3-81-13}{(13)} nor form \Go{\Here-e-3-81-14}{(14)}, so that $\alpha$ and $\delta$ are not both congruent to $0$, and neither are $\beta$ and $\gamma$. Then all substitutions of the form
\Weq{e-3-81-16}{16}{C^{r}VC^{s}=\begin{pmatrix}\alpha g^{r+s}, & \beta g^{r-s}\\ \gamma g^{-r+s}, & \delta g^{-r-s}\end{pmatrix},}
as $r,s$ both run through the sequence of numbers
\[0,1,2,\dots\frac{p-3}{2},\]
belong to $\mathfrak{K}$ and are \emph{all distinct from one another}. For if two of the substitutions \Go{\Here-e-3-81-16}{(16)} are equal, then
\NFolio{3}{302}one of them must also be identical with $V$ without $r, s$ both vanishing. But this requires
\[\begin{aligned}
\alpha\equiv\pm\alpha g^{r+s}, &\qquad \beta\equiv\pm\beta g^{r-s}\\
\gamma\equiv\pm\gamma g^{-r+s}, &\qquad \delta\equiv\pm\delta g^{-r-s} \pmod{p},
\end{aligned}\]
with the upper signs or the lower signs taken throughout all four formulas; and so, since neither $\alpha$ and $\delta$ nor $\beta$ and $\gamma$ vanish together, we have
\[r+s\equiv 0,\qquad r-s\equiv 0 \pmod{p-1}\]
or
\[r+s\equiv\frac{p-1}{2},\qquad r-s\equiv\frac{p-1}{2} \pmod{p-1},\]
and thus in both cases
\[r\equiv 0,\qquad s\equiv 0\ \left(\mathrm{mod}\ \frac{p-1}{2}\right),\qquad\text{q.\,e.\,d.}\]

The form \Go{\Here-e-3-81-16}{(16)} thus contains $\left(\dfrac{p-1}{2}\right)^2$ \emph{distinct substitutions}. If this does not yet exhaust the group $\mathfrak{K}$, choose a substitution $V'$ not contained in \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)} and form in the same way the sequence
\Weq{e-3-81-17}{17}{C^{r}V'C^{s},}
whose substitutions are distinct both from one another and from those in \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)}. Go on in this way until the whole group $\mathfrak{K}$ is exhausted.

If we denote the number of sequences \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)}, $\dots$ formed in this way by $q$, then the order of the group $\mathfrak{K}$ is:

1. if $B$ does not occur in $\mathfrak{K}$:
\[=\frac{p-1}{2}+q\left(\frac{p-1}{2}\right)^2;\]

2. if $B$ occurs in $\mathfrak{K}$:
\[=p-1+q\left(\frac{p-1}{2}\right)^2,\]
and this number, as our problem requires, is to be
\[=\frac{(p-1)(p+1)}{2}.\]
But it follows that case 1 is impossible, for in that case we would have
\[q\left(\frac{p-1}{2}\right)=p,\]
\NFolio{3}{303}and hence
\[q=p,\qquad p=3,\]
which we have ruled out.

In case 2, however, it follows for any $p$ that
\[q=2.\]

The substitution $B$ must therefore occur in $\mathfrak{K}$ in any case, and \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)} exhaust the group we are looking for.

We first show that in the two substitutions $V, V'$ of the group $\mathfrak{K}$ none of the numbers $\alpha,\Br \beta,\Br \gamma,\Br \delta,\Br \alpha',\Br \beta',\Br \gamma',\Br \delta'$ can be congruent to $0$.

For, as we have already seen, $\mathfrak{K}$ does not contain
\[\begin{pmatrix}1, & 0\\ \gamma, & 1\end{pmatrix}\]
if $\gamma$ is different from $0$, and hence it does not contain
\[\begin{pmatrix}\alpha, & 0\\ 0, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}1, & 0\\ \alpha\gamma, & 1\end{pmatrix}=\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix}\]
either, whatever $\alpha$ may be. Consequently it does not contain
\[\begin{aligned}
\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix}\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix} &=\begin{pmatrix}0, & \alpha\\ -\alpha^{-1}, & \gamma\end{pmatrix}\\
\begin{pmatrix}0, & 1\\ -1, & 0\end{pmatrix}\begin{pmatrix}\alpha, & 0\\ \gamma, & \alpha^{-1}\end{pmatrix} &=\begin{pmatrix}\gamma, & \alpha^{-1}\\ -\alpha, & 0\end{pmatrix}\\
\begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix}\begin{pmatrix}0, & \alpha\\ -\alpha^{-1}, & -\gamma\end{pmatrix} &=\begin{pmatrix}\alpha^{-1}, & \gamma\\ 0, & \alpha\end{pmatrix}
\end{aligned}\]
either. These cover all substitutions $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ in which one of the four numbers $\alpha,\beta,\gamma,\delta$ is congruent to $0$.

We now denote the substitutions of system \Go{\Here-e-3-81-16}{(16)} by
\[W=\begin{pmatrix}\alpha g^{r+s}, & \beta g^{r-s}\\ \gamma g^{-r+s}, & \delta g^{-r-s}\end{pmatrix}\]
and set
\Weq{e-3-81-18}{18}{\xi\equiv\alpha g^{r+s},\qquad \varrho\equiv\alpha^{-1}\beta g^{-2s},}
\Weq{e-3-81-19}{19}{\Tight \alpha\delta\equiv m,\qquad \beta\gamma\equiv m-1 \pmod{p}.}
The value of $m$ does not change if we replace $V$ by any substitution of system \Go{\Here-e-3-81-16}{(16)}. The number $m'$ is to have the corresponding meaning for system \Go{\Here-e-3-81-17}{(17)}. In either of these two systems, $\xi$ can take any of the values
\Weq{e-3-81-20}{20}{1,2,\dots p-1,}
\NFolio{3}{304}\emph{and $\varrho$ runs through the residues or the nonresidues in a given system according as $\alpha^{-1}\beta$ is a quadratic residue or a quadratic nonresidue}. Changing the sign of $\xi$ gives no new substitution $W$. We can therefore write $W$ as follows:
\Weq{e-3-81-21}{21}{W=\begin{pmatrix}\xi, & \xi\varrho\\ \xi^{-1}\varrho^{-1}(m-1), & \xi^{-1}m\end{pmatrix}.}

Now the square of $W$,
\[W^2=\begin{pmatrix}\xi^2+m-1, & (\xi^2+m)\varrho\\ \xi^{-2}\varrho^{-1}(m-1)(\xi^2+m), & [(m-1)\xi^2+m^2]\xi^{-2}\end{pmatrix},\]
must belong to $\mathfrak{K}$ and hence be contained in one of the systems \Go{\Here-e-3-81-13}{(13)}, \Go{\Here-e-3-81-14}{(14)}, \Go{\Here-e-3-81-16}{(16)}, \Go{\Here-e-3-81-17}{(17)}. This gives the following four possibilities:
\Weq{e-3-81-22}{22}{\begin{aligned}
1.&\quad \xi^2+m\equiv 0,\\
2.&\quad \xi^2+m-1\equiv 0,\quad (m-1)\xi^2+m^2\equiv 0,\\
3.&\quad (\xi^2+m-1)[(m-1)\xi^2+m^2]\equiv m\xi^2,\\
4.&\quad (\xi^2+m-1)[(m-1)\xi^2+m^2]\equiv m'\xi^2,
\end{aligned}}
and each of the $p-1$ values \Go{\Here-e-3-81-20}{(20)}, substituted for $\xi$, must satisfy one of these four cases. If either of the congruences in \Go{\Here-e-3-81-22}{(22)}, 2 is satisfied, the other must follow, which is possible only if
\Weq{e-3-81-23}{23}{2m\equiv 1,\qquad \xi^2\equiv m \pmod{p}.}

Now a congruence with a prime modulus has \emph{at most} as many incongruent roots as its degree. Thus 1 and 2 can each be satisfied for at most two values of $\xi$, and 3 and 4 for at most four each. In all, then, there are at most twelve values of $\xi$ that satisfy \emph{one} of the four congruences \Go{\Here-e-3-81-22}{(22)}.

It follows that
\[p-1\leqq 12,\qquad p\leqq 13.\]

But if $p=13$, then \emph{each} of the congruences \Go{\Here-e-3-81-22}{(22)} must have the maximum number of roots; so 2 must also be satisfied for two values of $\xi$. By \Go{\Here-e-3-81-23}{(23)} we would then have $m\equiv 7$, $\xi^2\equiv 7 \pmod{13}$, which is impossible, since $7$ is a quadratic nonresidue modulo $13$.

\emph{Thus there is no divisor of $\mathfrak{L}_0$ of index $p$ when $p>11$.}

\NextFolio{3}{305}\WSec{3}{82}{Divisors of $\mathfrak{L}_0$ of index $p$ for $p = 5, 7, 11$.}{Divisors of L₀ of index p for p = 5, 7, 11.}
The possibility remains that there are divisors of $\mathfrak{L}_0$ of index $p$ for $p = 5, 7, 11$.

1. $p = 5$. We first investigate the case $p = 5$. Since neither $m$ nor $m - 1$ can be congruent to 0, the following possibilities remain for $m$:
\[m \equiv 2, 3, 4 \pmod{p}.\]

But if we replace the substitution $W$ of \Go{\Here-e-3-81-21}{\S~81, (21)} by
\Weq{e-3-82-1}{1}{WB = \begin{pmatrix} -\xi\varrho, & \xi \\ -\xi^{-1}m, & \xi^{-1}\varrho^{-1}(m-1) \end{pmatrix},}
so that $m$ goes over into $1 - m$, the case $m \equiv 4$ reduces to the case $m \equiv 2$.

For $m \equiv 2$, however, \Go{\Here-e-3-81-23}{(23) of \S~81} is not satisfied, and none of the congruences \Go{\Here-e-3-81-22}{(22)} is possible, since $\pm 2$ are nonresidues modulo 5 and the left-hand sides of \Go{\Here-e-3-81-22}{(22)}, 3 and 4 reduce, for $m = 2$, to $\xi^4 - 1$, which is divisible by 5 for every nonzero $\xi$. The only remaining possibility is therefore that
\Weq{}{2}{m \equiv 3, \quad m' \equiv 3 \pmod{5},}
and the two systems $W, W'$ [\Go{\Here-e-3-81-16}{\S~81, (16)}, \Go{\Here-e-3-81-17}{(17)}] can differ only in that $\alpha^{-1}\beta$, and hence $\varrho$, is a quadratic residue modulo 5 in one and a quadratic nonresidue in the other. The group we are looking for, if it exists, thus consists of the 12 substitutions contained in the three forms
\Weq{e-3-82-3}{3}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \quad \begin{pmatrix} 0, & \xi \\ -\xi^{-1}, & 0 \end{pmatrix}, \quad \begin{pmatrix} \xi, & \eta \\ 2\eta^{-1}, & 3\xi^{-1} \end{pmatrix},}
where we are to put
\[\xi \equiv 1, 2, \quad \eta \equiv \pm 1, \pm 2 \pmod{5}.\]

2. $p = 7, 11$.

Since $-1$ is among the quadratic nonresidues for $p = 7, 11$, the composite substitution $WB$, \Go{\Here-e-3-82-1}{(1)}, belongs to the $W'$ [because the quantity denoted by $\varrho$ in \Go{\Here-e-3-81-18}{(18), \S~81} has opposite quadratic character in $W$ and $WB$]. Thus by \Go{\Here-e-3-82-1}{(1)} and \Go{\Here-e-3-81-19}{\S~81, (19)}, \Go{\Here-e-3-81-21}{(21)}, we have $\beta'\gamma' \equiv -m \equiv m' - 1$, and hence:
\Weq{e-3-82-4}{4}{m + m' \equiv 1 \pmod{p}.}

\NFolio{3}{306}For $p = 7$, then, since interchanging $m$ and $m'$ gives nothing new, the following three possibilities remain: 1. $m \equiv 2$, $m' \equiv 6$. 2. $m \equiv 3$, $m' \equiv 5$. 3. $m \equiv 4$, $m' \equiv 4$.

In case 1, congruences 1 and 2 of \Go{\Here-e-3-81-22}{\S~81, (22)} are impossible. Thus for every $\xi$ one of the two congruences 3 and 4 would have to be satisfied. Here they read
\[(\xi^2 + 1)(\xi^2 + 4) \equiv 2\xi^2, 6\xi^2 \pmod{7},\]
\emph{neither of which is satisfied for $\xi \equiv 1$.}

In case 3, \Go{\Here-e-3-81-22}{(22)}, 1 cannot be satisfied, and \Go{\Here-e-3-81-22}{(22)}, 2 is satisfied for $\xi^2 \equiv 4$; so for $\xi^2 \equiv 1, 2$ congruence \Go{\Here-e-3-81-22}{(22)}, 3 or 4, namely
\[(\xi^2 + 3)(3\xi^2 + 2) \equiv 4\xi^2 \pmod{7},\]
must be satisfied, which again is not the case. For $p = 7$ the only remaining possibility is therefore:
\Weq{}{5}{m \equiv 3, \quad m' \equiv 5 \pmod{7}.}

For $p = 11$ we can rule out from the outset the possibility that the congruences \Go{\Here-e-3-81-22}{(22)}, 2 are satisfied, because in that case \Go{\Here-e-3-82-4}{(4)} and \Go{\Here-e-3-81-23}{\S~81, (23)} would give
\[m \equiv m'.\]
Then \Go{\Here-e-3-81-22}{(22)}, 3 and 4 would not be distinct, and the congruences \Go{\Here-e-3-81-22}{(22)} could have at most eight roots in all, not ten as they must.

Congruences \Go{\Here-e-3-81-22}{(22)}, 1, 3, 4 must therefore each have the maximum number of roots, and for 1 to be satisfied, $m$ must be a quadratic nonresidue modulo 11, and for the same reasons so must $m'$. The only two numbers that meet this condition and condition \Go{\Here-e-3-82-4}{(4)} at the same time are
\Weq{}{6}{m, m' \equiv 2, -1 \pmod{11}.}

In these two cases, then, the groups we are looking for, if they exist, consist of the following substitutions:

$p = 7$
\Weq{e-3-82-7}{7}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \ \begin{pmatrix}0,&\xi\\ -\xi^{-1},&0\end{pmatrix}, \ \begin{pmatrix} \xi & \xi\varrho \\ 2\xi^{-1}\varrho^{-1}, & 3\xi^{-1} \end{pmatrix}, \ \begin{pmatrix} -\xi\varrho, & \xi \\ -3\xi^{-1}, & 2\xi^{-1}\varrho^{-1} \end{pmatrix}\Sic{3x618}}
\[\Tight \xi \equiv 1, 2, 3 \pmod{7},\]

$p = 11$:
\Weq{e-3-82-8}{8}{\begin{pmatrix} \xi, & 0 \\ 0, & \xi^{-1} \end{pmatrix}, \ \begin{pmatrix} 0, & \xi \\ -\xi^{-1}, & 0 \end{pmatrix}, \ \begin{pmatrix} \xi, & \xi\varrho \\ \xi^{-1}\varrho^{-1}, & 2\xi^{-1} \end{pmatrix}, \ \begin{pmatrix} -\xi\varrho, & \xi \\ -2\xi^{-1}, & \xi^{-1}\varrho^{-1} \end{pmatrix},}
\[\Tight \xi \equiv 1, 2, 3, 4, 5 \pmod{11};\]
\NFolio{3}{307}in \Go{\Here-e-3-82-7}{(7)} and \Go{\Here-e-3-82-8}{(8)}, $\varrho$ runs through either the quadratic residues or the nonresidues, so that for $p = 7$ or 11 we get \emph{two groups of index $p$ in each case}.

We can show in several ways by direct composition that the systems of substitutions listed in \Go{\Here-e-3-82-3}{(3)}, \Go{\Here-e-3-82-7}{(7)}, \Go{\Here-e-3-82-8}{(8)} really do form groups. But a simpler way to prove this is to form functions of the $v_z$, \Go{\Here-e-3-78-7}{\S~78, (7)}, that are left unchanged by the substitutions of these systems and take only $p$ distinct values under the substitutions of $\mathfrak{L}_0$ as a whole.

As we can see from how they were formed, the systems \Go{\Here-e-3-82-3}{(3)}, \Go{\Here-e-3-82-7}{(7)}, \Go{\Here-e-3-82-8}{(8)} can be composed by repeatedly applying $B, C, U, U'$, where $U, U'$ are any two particular substitutions $W, W'$. For $p = 5$, $U^2$ belongs to the $W'$, and for $p = 7, 11$, $UB$ belongs to the $W'$, so $U'$ can be left out as well. If we choose $U$ as we please and take as the primitive root $g$ in $C$, for $p = 5, 7, 11$, the numbers $2, -2, 2$ in that order, we can compose the group \Go{\Here-e-3-82-3}{(3)} from
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & 1 \\ 2, & 3 \end{pmatrix} \quad (p = 5),\]
the group \Go{\Here-e-3-82-7}{(7)} from
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 4 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & \pm 1 \\ \pm 2, & 3 \end{pmatrix} \quad (p = 7),\]
and the group \Go{\Here-e-3-82-8}{(8)} from
\[B = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, \quad C = \begin{pmatrix} 2, & 0 \\ 0, & 6 \end{pmatrix}, \quad U = \begin{pmatrix} 1, & \pm 1 \\ \pm 1, & 2 \end{pmatrix} \quad (p = 11).\]
In the last two cases, the two choices of sign give rise to the two different groups mentioned above.

We now list the permutations of the indices $z$ that correspond to these substitutions [\Go{\Here-e-3-79-3}{\S~79, (3)}].

$p = 5$:
\[\begin{array}{ccccccl}
z = \infty, & 0, & 1, & 2, & 3, & 4 & \\
0, & \infty, & 4, & 2, & 3, & 1 & (B)\\
\infty, & 0, & 4, & 3, & 2, & 1 & (C)\\
4, & 1, & 2, & 0, & \infty, & 3 & (U).
\end{array}\]

Thus $B, C, U$ do not break up the pairs of indices
\[(\infty, 0), \quad (1, 4), \quad (2, 3),\]
\NFolio{3}{308}but only permute them among themselves. Moreover, in two of these pairs the elements are interchanged each time. If, then, we form a function such as
\Weq{e-3-82-9}{9}{V = (v_\infty - v_0)(v_1 - v_4)(v_2 - v_3),}
it remains unchanged under $B, C, U$, and hence under the whole system \Go{\Here-e-3-82-3}{(3)}, while it takes \emph{five} distinct values when we repeatedly apply the cyclic permutation $(0, 1, 2, 3, 4)$, that is, the substitution
\[A = \begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}.\]
But we can compose the whole group $\mathfrak{L}_0$ from $A$ and $B$ [\Go{\Here-e-3-79-10}{\S~79, (10)}], so $V$ takes no more than five values under the action of $\mathfrak{L}_0$.

The five values of $V$ are the roots of an equation of degree five.

For $p = 7$ we have
\[B = \left(z, -\frac{1}{z}\right), \quad C = (z, 4z), \quad U = \left(z, \frac{\mp 2 + z}{3 \mp z}\right).\]

To see this more clearly, we write $B, C, U$ as the \emph{cyclic permutations} that they induce on the eight values of $z$:
\[\begin{aligned}
B &= (0, \infty)(1, -1)(2, 3)(-2, -3), \\
C &= (1, -3, 2)(-1, 3, -2), \\
U &= (\infty, \mp 1, \pm 1, \pm 3)(0, \mp 3, \mp 2, \pm 2).
\end{aligned}\]
This gives the \emph{seven-valued function}
\Weq{e-3-82-10}{10}{V = (v_\infty - v_0)(v_{\mp 1} - v_{\mp 3})(v_{\pm 1} - v_{\mp 2})(v_{\pm 3} - v_{\pm 2}),}
in which either choice of sign can be made.

For $p = 11$ we have
\[B = \left(z, -\frac{1}{z}\right), \quad C = (z, 4z), \quad U = \left(z, \frac{\mp 1 + z}{2 \mp z}\right),\]
or, written in cycles:
\[\begin{aligned}
B &= (0, \infty)(1, -1)(2, 5)(-2, -5)(3, -4)(-3, 4), \\
C &= (1, 4, 5, -2, 3)(-1, -4, -5, 2, -3), \\
U &= (\infty, \mp 1, \pm 3, \mp 2, \pm 2)(0, \pm 5, \mp 5, \mp 4, \pm 1),
\end{aligned}\]
which gives the two 11-valued functions
\Weq{e-3-82-11}{11}{V = (v_\infty - v_0)(v_{\mp 1} - v_{\pm 5})(v_{\pm 3} - v_{\mp 5})(v_{\mp 2} - v_{\mp 4})(v_{\pm 2} - v_{\pm 1})(v_{\pm 4} - v_{\mp 3}).}

\NFolio{3}{309}A further observation is of interest here. According to \Go{\Here-s-3-78}{\S~78}, the resolvents of degree $p$ whose roots are the quantities \Go{\Here-e-3-82-9}{(9)}, \Go{\Here-e-3-82-10}{(10)}, \Go{\Here-e-3-82-11}{(11)} still contain $\sqrt{\pm p}$ in their coefficients.

But the group $\mathfrak{L}_0$ is enlarged to the group $\mathfrak{L}$ if we add \emph{one} linear substitution of the form \Go{\Here-e-3-78-13}{\S~78, (13)} in which $a\partial - bc$ is a quadratic nonresidue, for example:
\[\begin{aligned}
\text{for } p&=5 & &(z,\,2z)\\
\text{for } p&=7,\,11 & &(z,\,-z).
\end{aligned}\]

Applying this substitution, however, changes the value \Go{\Here-e-3-82-9}{(9)}
\[V = (v_\infty - v_0)(v_1 - v_4)(v_2 - v_3)\]
to its negative. It follows that if $p=5$, then $V^2$ satisfies an equation of degree 5 with \emph{rational} numerical coefficients. From this we conclude that in the equation for $V$ the coefficients of the odd powers have the factor $\sqrt5$, while the others are rational, or that we get an equation with \emph{rational coefficients} for the unknown $\sqrt5\,V$.

For $p=7,\,11$, the expressions corresponding to the two choices of sign in \Go{\Here-e-3-82-10}{(10)} or \Go{\Here-e-3-82-11}{(11)} are interchanged by $(z,-z)$. The two resolvents of degree 7, one for each expression in \Go{\Here-e-3-82-10}{(10)}, thus go over into each other when we change the sign of $\sqrt{-7}$, as do the two resolvents of degree 11, one for each expression in \Go{\Here-e-3-82-11}{(11)}, when we change the sign of $\sqrt{-11}$.

\WSec{3}{83}{Various resolvents of degree 5 for the 5th degree of transformation.}{Various resolvents of degree 5 for the 5th degree of transformation.}
In forming resolvents of degree $p$, we restrict ourselves here to the case $p=5$.

We can give these resolvents a great variety of forms. Not only can we take as the quantities $v$ in the function $V$, \Go{\Here-e-3-82-9}{(9) of the preceding section}, the roots of an \emph{arbitrary} transformation equation, but we can also replace $V$ by any of a number of other functions, for example by
\[(v_\infty + v_0)(v_1+v_4)(v_2+v_3)\]
or by
\[v_\infty v_0 + v_1 v_4 + v_2 v_3.\]

\NFolio{3}{310}Let us first use the transformation equation \Go{\Here-e-3-72-8}{\S~72, (8)}', in which we now write $v$ for $x$ to agree with the preceding section:
\Weq{e-3-83-1}{1}{v^6 + 10\,v^3 - \gamma_2 v + 5 = 0.}
Here, if
\[c \equiv 0 \pmod{12}, \quad z \equiv c \pmod{5},\]
then
\Weq{e-3-83-2}{2}{v_\infty = 5\left(\frac{\eta(5\omega)}{\eta\,\omega}\right)^2, \quad v_z = \left(\frac{\eta\left(\dfrac{\omega+c}{5}\right)}{\eta(\omega)}\right)^2.}

If we then take
\Weq{e-3-83-3}{3}{\begin{aligned}
\sqrt{5}\,w_z &= (v_\infty - v_z)(v_{z+1} - v_{z-1})(v_{z-2} - v_{z+2}) \\
&= (v_\infty - v_c)(v_{c+12} - v_{c-12})(v_{c+24} - v_{c-24}), \\
z &= 0, 1, 2, 3, 4, \quad c = 0, \pm 12, \pm 24,
\end{aligned}}
the closing observation \Go{\Here-s-3-82}{of the preceding section} shows that $w_0$, $w_1$, $w_2$, $w_3$, $w_4$ are the roots of an equation of degree 5 whose coefficients are formed rationally from $\gamma_2$ and rational numbers.

But if we note the relations [\Go{\Here-e-3-54-14}{\S~54, (14)}]
\[\gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}} \gamma_2(\omega), \quad \gamma_2\left(-\frac{1}{\omega}\right) = \gamma_2(\omega),\]
the form of \Go{\Here-e-3-83-1}{(1)} shows that under the interchange $(\omega, \omega+1)$ the roots $v$, apart from a permutation, acquire the factor $e^{\frac{2\pi i}{3}}$, while they remain unchanged under $\left(\omega, -\dfrac{1}{\omega}\right)$.

The $w_z$ therefore merely permute among themselves, so their symmetric functions remain \emph{unchanged} and depend rationally only on the invariant $j(\omega)$. Moreover, the coefficients in the equation for $w$ cannot become infinite at any finite value of $j(\omega)$ and are therefore \emph{integral functions} of $j(\omega)$.

Expanding in ascending powers of $q$ tells us more about these coefficients. By \Go{\Here-e-3-83-2}{(2)}, the expansions of the $v$ begin with
\[v_\infty = 5\,q^{\frac{2}{3}} + \cdots, \quad v_z = e^{\frac{c}{12}\frac{2\pi i}{5}} q^{-\frac{2}{15}} + \cdots,\]
and from this, using the familiar equation
\[4\sin\frac{2\pi}{5}\cdot\sin\frac{4\pi}{5} = \sqrt{5},\]
\NFolio{3}{311}we find that the expansion for $w_z$ begins with
\Weq{e-3-83-4}{4}{w_z = q^{-\frac{2}{5}} e^{\frac{c}{2}\frac{\pi i}{5}} + \cdots.}

It follows that the power sums of the $w_z$ through the fourth inclusive are constant, since they cannot contain even the first power of $j(\omega)$, and that the product of the $w_z$ must be a \emph{linear} function of $j(\omega)$\Sic{3x619} in which the coefficient of $j(\omega)$ is 1.

The equation for the $w$ therefore has the form
\Weq{e-3-83-5}{5}{w^5 + b_1 w^4 + b_2 w^3 + b_3 w^2 + b_4 w + b_5 = j(\omega),}
where the $b$ are rational numbers. We can calculate these coefficients by carrying the expansion \Go{\Here-e-3-83-4}{(4)} further. We take a different route here, which strictly speaking belongs to the complex multiplication treated in the next part, but is so simple that it can quite well find a place here nevertheless.

If we set $\omega = i = \sqrt{-1}$, then
\[\omega = -\frac{1}{\omega},\]
and consequently [\Go{\Here-e-3-34-11}{\S~34, (11)}, \Go{\Here-e-3-34-12}{(12)}, \Go{\Here-e-3-34-14}{(14)}]
\[f_1(i) = f_2(i) = \sqrt[8]{2}, \quad f(i) = \sqrt[4]{2},\]
so [\Go{\Here-e-3-54-5}{\S~54, (5)}]
\Weq{e-3-83-6}{6}{\gamma_3(i) = 0, \quad \gamma_2(i) = 12, \quad j(i) = 12^3.}

But we also find from the transformation formulas for $\eta(\omega)$ [\Go{\Here-e-3-34-4}{\S~34, (4)}, \Go{\Here-e-3-34-5}{(5)}]
\[\eta(\omega+1) = e^{\frac{\pi i}{12}} \eta(\omega), \quad \eta\left(-\frac{1}{\omega}\right) = \sqrt{-i\omega}\,\eta(\omega),\]
on taking account of the decomposition
\[5 = (2+i)(2-i),\]
that
\[\eta\left(\frac{12+i}{5}\right) = e^{\frac{\pi i}{6}} \eta\left(\frac{2+i}{5}\right) = e^{\frac{\pi i}{6}} \eta\left(\frac{1}{2-i}\right) = \sqrt{1+2i}\,\eta(i),\]
and hence
\[v_2 = 1+2i, \quad v_3 = 1-2i.\]
Now that we know two roots of equation \Go{\Here-e-3-83-1}{(1)} for $\gamma_2 = 12$, we can easily factor the left-hand side of this equation for this particular value of $\gamma_2$:
\[v^6 + 10v^3 - 12v + 5 = (v^2-2v+5)(v^2+v-1)^2. \Sic{3x620}\]
\NFolio{3}{312}From this we conclude:
\Weq{e-3-83-7}{7}{\begin{aligned} v_\infty &= v_0 = \frac{-1+\sqrt5}{2}, \\ v_1 &= v_4 = \frac{-1-\sqrt5}{2}. \end{aligned}}
($v_0$, $v_\infty$ must be positive because $q$ is real in them.)

Then \Go{\Here-e-3-83-3}{(3)} gives:
\Weq{}{8}{\begin{aligned} w_0 &= 0, \quad w_1 = w_2 = -5-2i\sqrt5, \\ w_3 &= w_4 = -5+2i\sqrt5. \end{aligned}\Sic{3x621}}

These must be the roots of \Go{\Here-e-3-83-5}{(5)} for $j=12^3$, which gives us the desired resolvent in the form
\Weq{e-3-83-9}{9}{w(w^2+10w+45)^2 = j(\omega) - 12^3 = \gamma_3^2.}

This equation can also be put in the form
\Weq{e-3-83-10}{10}{(w+3)^3(w^2+11w+64) = j(\omega) = \gamma_2^3,}
which we can reach directly as well if, instead of setting $\omega=i$, we take
\[\omega = \frac{-1+i\sqrt3}{2}.\]

The resolvent we have found simplifies further if we set [by \Go{\Here-e-3-83-9}{(9)}]
\[z = \sqrt{w} = \frac{\gamma_3}{w^2+10w+45},\]
which gives
\Weq{}{11}{z^5+10z^3+45z = \gamma_3,}
or if we set [by \Go{\Here-e-3-83-10}{(10)}]
\Weq{}{12}{w^2+11w+64 = y^3, \quad y = \frac{\gamma_2}{w+3},}
which gives
\Weq{e-3-83-13}{13}{y^5 - 40y^2 - 5\gamma_2 y - \gamma_2^2 = 0,}
an equation we also get if we take
\[2y = v_\infty v_0 + v_1 v_4 + v_2 v_3\]
from the start.

As we see, the third and fourth powers of the unknown are missing from equation \Go{\Here-e-3-83-13}{(13)}. It is easy to show that the same is true of the equation whose roots are
\Weq{}{14}{\Folio{3}{313}x = y(\lambda+\mu z) = \frac{(\lambda+\mu z)\gamma_2}{z^2+3}}
\footnote{Cf. Kiepert, Auflösung der Gleichung 5ten Grades. Crelle's Journal, vol.~87, p.~114.}, where $\lambda, \mu$ are arbitrary parameters, the same for all five values $x$.

If we put this equation in the form
\Weq{e-3-83-15}{15}{x^5 - 5ax^2 - 5b\gamma_2 x - c\gamma_2^2 = 0,\Sic{3x624}\Sic{3x623}}
then after some calculations using the special values of $x$ for $\gamma_3=0$ and $\gamma_3=\infty$, we find the following expressions for $a, b, c$:
\Weq{e-3-83-16}{16}{\begin{aligned}
a &= 8\lambda^3 - 72\lambda\mu^2 + \gamma_3(\lambda^2\mu - \mu^3),\\
b &= \lambda^4 + 18\lambda^2\mu^2 - 27\mu^4 + \gamma_3\lambda\mu^3,\\
c &= \lambda^5 + 10\lambda^3\mu^2 + 45\lambda\mu^4 + \gamma_3\mu^5.
\end{aligned}\Sic{3x622}}

\Strich

Let us form one more resolvent of degree 5, using the function $f(\omega)$.

We set
\Weq{}{17}{\begin{gathered}
u = f(\omega), \quad v_\infty = f(5\omega), \quad v_z = f\left(\frac{\omega+c}{5}\right)\\
c \equiv 0 \pmod{48}, \quad z \equiv c \pmod{5},
\end{gathered}}
and by \Go{\Here-s-3-73}{\S~73} we have the equation of degree 6 between $u$ and $v$:
\Weq{e-3-83-18}{18}{u^6 + v^6 - u^5v^5 + 4uv = 0.}

We examine the effect of the three interchanges
\[(\omega, \omega+2), \quad \left(\omega, -\frac{1}{\omega}\right), \quad
\left(\omega, \frac{\omega-1}{\omega+1}\right)\]
on the quantities $v_z$. Under these interchanges $c$ goes over into $c_1, c_2, c'$, which, by \Go{\Here-e-3-69-9}{\S~69, (9)}, \Go{\Here-e-3-69-11}{(11)} and \Go{\Here-e-3-73-6}{\S~73, (6)}, are determined by the congruences
\Weq{}{19}{c_1 \equiv c+2, \quad c_2 \equiv -\frac{1}{c}, \quad c' \equiv \frac{c-1}{c+1} \pmod{5}.}
Apart from this change of index, the $v$ go over, by \Go{\Here-e-3-73-4}{\S~73, (4)} and \Go{\Here-e-3-73-9}{(9)}, into
\Weq{}{20}{e^{-\frac{5\pi i}{12}}v, \quad v, \quad -\frac{\sqrt{2}}{v}.}

\NFolio{3}{314}Thus, writing $e^{-\frac{5\pi i}{12}} = \varepsilon$ for short, we have the following corresponding interchanges:
\Weq{e-3-83-21}{21}{\begin{array}{cccccccc}
\omega, & u, & v_\infty, & v_0, & v_1, & v_2, & v_3, & v_4,\\
\omega+2, & e^{-\frac{\pi i}{12}}u, & \varepsilon v_\infty, & \varepsilon v_2, & \varepsilon v_3, & \varepsilon v_4, & \varepsilon v_0, & \varepsilon v_1,\\
-\dfrac{1}{\omega}, & u, & v_0, & v_\infty, & v_4, & v_2, & v_3, & v_1,\\
\dfrac{\omega-1}{\omega+1}, & \dfrac{\sqrt{2}}{u}, & -\dfrac{\sqrt{2}}{v_1}, & -\dfrac{\sqrt{2}}{v_4}, & -\dfrac{\sqrt{2}}{v_0}, & -\dfrac{\sqrt{2}}{v_2}, & -\dfrac{\sqrt{2}}{v_3}, & -\dfrac{\sqrt{2}}{v_\infty}.
\end{array}}

We now introduce the five quantities $w_z$ by the equation
\Weq{e-3-83-22}{22}{w_z = \frac{(v_\infty - v_z)(v_{z+1}-v_{z-1})(v_{z+2}-v_{z-2})}{\sqrt{5}\,u^3},}
that is:
\[\begin{aligned}
w_0 &= \frac{(v_\infty - v_0)(v_1-v_4)(v_2-v_3)}{\sqrt{5}\,u^3},\\
w_1 &= \frac{(v_\infty - v_1)(v_2-v_0)(v_3-v_4)}{\sqrt{5}\,u^3},\\
w_2 &= \frac{(v_\infty - v_2)(v_3-v_1)(v_4-v_0)}{\sqrt{5}\,u^3},\\
w_3 &= \frac{(v_\infty - v_3)(v_4-v_2)(v_0-v_1)}{\sqrt{5}\,u^3},\\
w_4 &= \frac{(v_\infty - v_4)(v_0-v_3)(v_1-v_2)}{\sqrt{5}\,u^3}.
\end{aligned}\]
Thus, if in the last row we use the fact that by \Go{\Here-e-3-83-18}{(18)} the product of the six quantities $v_z$ has the value $u^6$, we get from \Go{\Here-e-3-83-21}{(21)} the following corresponding interchanges of the $w$:
\Weq{}{23}{\begin{array}{cccccc}
\omega, & w_0, & w_1, & w_2, & w_3, & w_4,\\
\omega+2, & -w_2, & -w_3, & -w_4, & -w_0, & -w_1,\\
-\dfrac{1}{\omega}, & w_0, & w_2, & w_1, & w_4, & w_3,\\
\dfrac{\omega-1}{\omega+1}, & -w_0, & -w_3, & -w_4, & -w_2, & -w_1.
\end{array}}

The functions $w$ cannot become infinite for any value of $u$ other than 0 and $\infty$. If, then, we take the equation whose roots are the five quantities $w_z$ in the form
\[w^5 + A_1w^4 + A_2w^3 + A_3w^2 + A_4w + A_5 = 0,\]
\NFolio{3}{315}then by the principles of \Go{\Here-s-3-73}{\S~73} the quantities $A_1^2, A_2, A_3^2, A_4, A_5^2$ are \emph{integral rational functions} of
\Weq{e-3-83-24}{24}{u^{24} + \frac{2^{12}}{u^{24}}.}

The expansion of \Go{\Here-e-3-83-24}{(24)} in ascending powers of $q$ begins with $q^{-1}$, while the expansion of $w_z$ begins with
\[q^{-\frac{1}{10}}e^{-\frac{c\pi i}{60}}.\]
The quantities $A_1^2, A_2, A_3^2, A_4$\Sic{3x625} therefore cannot contain even the first power of \Go{\Here-e-3-83-24}{(24)} and are constant, while $A_5^2$ has the form
\[A_5^2 = u^{24} + \frac{2^{12}}{u^{24}} + C,
\Sic{3x626}\]
where $C$ is a constant. We can determine the values of the constants if we know the values of the $w_z$ for $\omega = i$. But for $\omega = i$ we have [cf. \Go{\Here-e-3-83-6}{(6)}, \Go{\Here-e-3-83-7}{(7)} above]
\[\begin{aligned}
u &= f(i) = \sqrt[4]{2},\\
v_3 &= f\left(\frac{i+48}{5}\right) = f\left(\frac{i-2}{5}+10\right) = e^{-\frac{10\pi i}{24}}f\left(\frac{i-2}{5}\right),\\
&= e^{-\frac{10\pi i}{24}}f(i+2) = -i\sqrt[4]{2},\\
v_2 &= i\sqrt[4]{2,}
\end{aligned}\]
and hence by \Go{\Here-e-3-83-18}{(18)}:
\[\begin{aligned}
v_\infty &= v_0 = \sqrt[4]{2}\,\frac{1+\sqrt{5}}{2},\\
v_1 &= v_4 = \sqrt[4]{2}\,\frac{1-\sqrt{5}}{2}.
\end{aligned}
\Sic{3x627}\]

Consequently:
\[w_0 = 0, \quad w_1 = w_2 = i\sqrt{5}, \quad w_3 = w_4 = -i\sqrt{5}.\]

This gives first $C = -2^7$, so that
\[A_5^2 = \left(u^{12} - \frac{64}{u^{12}}\right)^2.\]
Comparing the beginnings of the expansions then gives
\[A_5 = -u^{12} + \frac{64}{u^{12}},\]
and the equation for $w$ takes the form
\Weq{}{25}{w(w^2+5)^2 = u^{12} - \frac{64}{u^{12}}.}

\NFolio{3}{316}But we can give it another, very remarkable form.

By the relations between the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ [\Go{\Here-e-3-34-11}{\S~34, (11)}, \Go{\Here-e-3-34-12}{(12)}], we have:
\[\frac{f(\omega)^{24} - 64}{f(\omega)^{12}} = \frac{[f_1(\omega)^8 - f_2(\omega)^8]^2}{f(\omega)^4}.\]

If, then, we introduce in place of $w$ the new unknown
\Weq{e-3-83-26}{26}{y = \sqrt{w} = \frac{f_1(\omega)^8 - f_2(\omega)^8}{f(\omega)^2(w^2+5)},}
we get the form:
\Weq{e-3-83-27}{27}{y^5 + 5y = \frac{f_1(\omega)^8 - f_2(\omega)^8}{f(\omega)^2}.}

These formulas are the basis of the solution of the equation of degree five by elliptic functions devised by Hermite and Kronecker, to which we referred in Chapter 14 of Vol. II.

By Vol. I, \Go{\Here-s-1-54}{\S~60}, the general equation of degree five can be reduced to the form
\Weq{e-3-83-28}{28}{z^5 + 5z = a,}
and this equation becomes identical with \Go{\Here-e-3-83-27}{(27)} if we set
\[f_1(\omega)^8 - f_2(\omega)^8 = af^2(\omega).\]

If we take with this the equations
\[f_1^8+f_2^8=f^8, \quad ff_1f_2 = \sqrt{2},
\Sic{3x628}\]
we get
\Weq{e-3-83-29}{29}{f^{24} - a^2f^{12} - 64 = 0.}

This quadratic equation determines $f^{12}$ as a function of $a$.

The roots of equation \Go{\Here-e-3-83-28}{(28)} are then given by the square roots of the expressions \Go{\Here-e-3-83-22}{(22)}. The two signs of these square roots are accounted for by the fact that two opposite values of $a$ lead to the same equation \Go{\Here-e-3-83-29}{(29)}. But we can also determine the roots unambiguously by formula \Go{\Here-e-3-83-26}{(26)}:
\Weq{}{30}{z = \frac{a}{w^2+5}.}

\NFolio{3}{317}In the paper by Kiepert mentioned above, the general equation of degree five is transformed to the form \Go{\Here-e-3-83-15}{(15)}, which requires only the solution of a quadratic equation. If we take $a, b, c$ in it as arbitrarily given, then equations \Go{\Here-e-3-83-16}{(16)} serve to determine $\lambda, \mu, \gamma_3$. This too is done with the help of a quadratic equation, though that is not apparent at first sight. (Cf. F. Klein, Vorlesungen über das Ikosaëder, p.~191 f.)

We will return later to forming resolvents for the seventh degree of transformation, when we have at our disposal the means that complex multiplication offers.

\UnitStart{c-3-9}{3}{Chapter 9. Discriminant.}{Volume III, Chapter 9}
\NextFolio{3}{319}\BookHead{Second Book.}{Quadratic fields.}
\NextFolio{3}{321}\ChapterHead{Ninth Chapter.}{Discriminant.}
\WSec{3}{84}{Definition of the discriminants.}{Definition of the discriminants.}
In the theory of quadratic fields, certain rational integers (positive or negative) occur as discriminants; if even, they are divisible by 4, and if odd, they leave remainder 1 on division by 4.

Kronecker called such numbers ``\emph{numbers of discriminant form}''. We will simply call them \emph{discriminants} here, without being put off by the fact that this word has a number of other meanings in algebra as well. So we define:

1. \emph{A positive or negative integer, different from zero, that satisfies either of the two congruences}
\Weq{}{1}{D\equiv 0,\quad D\equiv 1 \pmod{4}}
\emph{is called a discriminant.}

Every square is a discriminant by this definition. But since squares occupy a somewhat exceptional position, we will call them \emph{improper discriminants} when the distinction is needed.

2. \emph{The product of two discriminants, and hence of any number of discriminants, is again a discriminant.}

3. \emph{A discriminant that has no square divisor (other than 1) whose removal leaves a discriminant is \Example{146}called a fundamental discriminant.}

From now on, fundamental discriminants will be denoted by $\Delta$ to distinguish them from the others. If $D$ is not a fundamental discriminant, there is one and only one square $Q^2$ and one fundamental discriminant $\Delta$ such that
\Weq{}{2}{D = \Delta Q^2;}
$\Delta$ is then called the \emph{associated fundamental discriminant} of $D$.

\NFolio{3}{322}A fundamental discriminant is not divisible by any odd square. But if $\Delta$ is divisible by 4, then we must have
\Weq{}{3}{\Delta \equiv 8,\ 12 \pmod{16}.}
For if $\Delta \equiv 0, 4 \pmod{16}$, removing the factor 4 would leave a discriminant.

Thus to find the associated fundamental discriminant of a given $D$, we first remove the largest odd square and then a power of 4 high enough that $\Delta$ is either odd and $\equiv 1 \pmod{4}$, or $\equiv 8$, or $\equiv 12 \pmod{16}$.

4. \emph{A proper discriminant that cannot be decomposed into factors that are themselves discriminants is called a prime discriminant.}

If $p$ is a positive odd prime and the sign $\pm$ is chosen so that $\pm p \equiv 1 \pmod{4}$, the prime discriminants are the following:
\Weq{}{4}{\pm p,\quad -4,\quad +8,\quad -8.}

5. \emph{Every fundamental discriminant can be decomposed into prime discriminants in one and only one way.}

For if we first remove all the factors $\pm p$ from $\Delta$, all that remains is one of the numbers 1, $-4$, $+8$, $-8$.

\WSec{3}{85}{The extended Legendre-Jacobi symbol.}{The extended Legendre-Jacobi symbol.}
If $m$ is an arbitrary positive or negative number different from zero and $p$ a positive prime that does not divide $m$, the Legendre symbol $\left(\dfrac{m}{p}\right)$ has the value $+1$ when $m$ is a quadratic residue and the value $-1$ when $m$ is a quadratic nonresidue modulo $p$ (Vol. I, \Go{\Here-s-1-138}{\S~145}).

Jacobi extended the meaning of the symbol so that a composite number can also be put in place of $p$. But when $m$ is a discriminant, a still further generalization is sometimes useful, and we now need to explain it\footnote{Kronecker, Berliner Sitzungsberichte, July 30, 1885. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4th ed., \S~186. H. Weber, Göttinger Nachrichten, January 1893.}.

\NFolio{3}{323}If $D$ is a discriminant and $n$ a rational integer, we define a symbol $(D,n)$ by the following rules:
\Weq{e-3-85-1}{1}{(D,0)=0.}
\Weq{}{2}{\Tight (D,1)=1.}
\Weq{e-3-85-3}{3}{\Tight \begin{aligned} (D,-1) &= +1, & D>0.\\ &= -1, & D<0. \end{aligned}}
\Weq{}{4}{\Tight (D,p)=0,}
if $p$ is a prime divisor of $D$.
\Weq{e-3-85-5}{5}{(D,2)=(-1)^{\frac{D^2-1}{8}},\quad D\ \text{odd}.}
\Weq{e-3-85-6}{6}{\Tight (D,p)=\left(\dfrac{D}{p}\right),}
if $p$ is an odd prime that does not divide $D$.

If we decompose $\pm n$ into its prime factors
\[n = \pm p\,p'\,p''\cdots,
\Sic{3x629}\]
then
\Weq{e-3-85-7}{7}{(D,n) = (D,\pm 1)(D,p)(D,p')(D,p'')\dots.}

Clearly, \Go{\Here-e-3-85-1}{(1)} through \Go{\Here-e-3-85-7}{(7)} give a consistent definition of the symbol $(D,n)$ for all numbers $n$, and it can take only one of the values $-1$, $0$, $+1$. It is $=0$ if and only if $D$ and $n$ are not relatively prime. It further follows from \Go{\Here-e-3-85-7}{(7)} that
\Weq{e-3-85-8}{8}{(D,n)(D,n') = (D,nn'),}
and if $Q^2$ is a square that has no common divisor with $n$, then
\Weq{e-3-85-9}{9}{(Q^2D,n) = (D,n).}

The formulas for the law of reciprocity take on a special form in this notation. We first consider the \emph{prime discriminants}.

If $\pm p \equiv 1 \pmod{4}$, then by \Go{\Here-e-3-85-3}{(3)}, \Go{\Here-e-3-85-5}{(5)}, \Go{\Here-e-3-85-6}{(6)} we have:
\[(\pm p, -1) = (-1)^{\frac{p-1}{2}} = \left(\dfrac{-1}{p}\right),
\Sic{3x630}\]
\[\Tight (\pm p, 2) = (-1)^{\frac{p^2-1}{8}} = \left(\dfrac{2}{p}\right),\]
\[\Tight (\pm p, n) = \left(\dfrac{\pm p}{n}\right) = \left(\dfrac{n}{p}\right),\]
\NFolio{3}{324}if $n$ is an odd prime (by the law of reciprocity and its supplementary theorems [Vol. I, \Go{\Here-s-1-138}{\S~145}, 9]). These formulas can be summed up in
\Weq{e-3-85-10}{10}{(\pm p, n) = \left(\dfrac{n}{p}\right).}
By \Go{\Here-e-3-85-7}{(7)}, however, this formula holds for \emph{any $n$ at all} that is not divisible by $p$.

In the same way we find, for odd $n$:
\Weq{e-3-85-11}{11}{\begin{aligned} (-4,n) &= (-1)^{\frac{n-1}{2}},\\ (8,n) &= (-1)^{\frac{n^2-1}{8}},\\ (-8,n) &= (-1)^{\frac{n-1}{2}+\frac{n^2-1}{8}}. \end{aligned}}

Moreover, if $D$, $D'$ are two discriminants, then in general:
\Weq{e-3-85-12}{12}{(D,n)(D',n) = (DD',n).}

This formula holds first of all when $DD'$ and $n$ are not relatively prime, because both sides are then $=0$. It also holds for $n=-1$ [by \Go{\Here-e-3-85-3}{(3)}], for $n=2$ [by \Go{\Here-e-3-85-5}{(5)} and the congruence $\dfrac{D^2-1}{8}+\dfrac{D'^2-1}{8} \equiv \dfrac{D^2D'^2-1}{8} \pmod{2}$], and for an odd prime $n$ [by \Go{\Here-e-3-85-6}{(6)}]. Hence by \Go{\Here-e-3-85-7}{(7)} it holds in general.

We can now sum up the law of reciprocity with its supplementary theorems for discriminants as follows:
\Weq{e-3-85-13}{13}{(D,D') = \pm(D',D),}
\emph{where the upper sign applies if at least one of the two discriminants $D$, $D'$ is positive, and the lower sign if both are negative.}

To derive this formula from the ordinary form of the law of reciprocity, suppose first that the two formulas
\[(D,D') = \pm(D',D),\]
\[\Tight (D_1,D') = \pm(D',D_1)\]
hold.

Then \Go{\Here-e-3-85-8}{(8)} and \Go{\Here-e-3-85-12}{(12)} give
\[(DD_1,D') = \pm(D',DD_1),\]
where again the lower sign applies only if $D'$ and $DD_1$ are both negative. Applying this once more gives
\[(DD_1,D'D_1') = \pm(D'D_1',DD_1),\]
\NFolio{3}{325}and hence formula \Go{\Here-e-3-85-13}{(13)}\Sic{3x633} is proved once it holds for every pair of prime discriminants.

But by \Go{\Here-e-3-85-10}{(10)}, if $p$ and $p'$ are odd primes, we have:
\[(\pm p, \pm p') = \pm\left(\frac{p'}{p}\right), \quad (\pm p', \pm p) = \pm\left(\frac{p}{p'}\right),
\Sic{3x631}\]
where the negative sign on the right applies only when \emph{both} signs on the left are negative, that is, when $p$ as well as $p' \equiv 3 \pmod{4}$. In this case and only in this case, however, $\left(\dfrac{p'}{p}\right) = -\left(\dfrac{p}{p'}\right)$; otherwise $\left(\dfrac{p'}{p}\right) = \left(\dfrac{p}{p'}\right)$. Thus formula \Go{\Here-e-3-85-13}{(13)} is correct in this case.

Furthermore, by \Go{\Here-e-3-85-11}{(11)} and \Go{\Here-e-3-85-3}{(3)}, \Go{\Here-e-3-85-5}{(5)}, we have
\[(-4, \pm p) = +1, \quad (\pm p, -4) = \pm 1,\]
\[\Tight (p, \pm 8) = (p, \pm 2) = (p, 2) = (-1)^{\frac{p^2-1}{8}},\]
\[\Tight (\pm 8, p) = \left(\frac{\pm 8}{p}\right) = (-1)^{\frac{p^2-1}{8}},\]
\[\Tight [p \equiv 1 \pmod{4}];\]
\[\Tight (-p, \pm 8) = (-p, \pm 2) = \pm(-p, 2) = \mp1,
\Sic{3x632}\]
\[\Tight (\pm 8, -p) = \pm\left(\frac{\pm 8}{p}\right) = -1,\]
\[\Tight [p \equiv 3 \pmod{8}],\]
from which formula \Go{\Here-e-3-85-13}{(13)} follows in these cases and is thus proved in general.

Since every square is a positive discriminant, it further follows from \Go{\Here-e-3-85-13}{(13)}, \emph{provided $m$ is relatively prime to $D$}, that
\Weq{e-3-85-14}{14}{(D, m^2) = 1,}
and consequently by \Go{\Here-e-3-85-8}{(8)}:
\Weq{e-3-85-15}{15}{(D, m^2 n) = (D, n),}
if $m$ and $D$ have no common divisor.

We also have the theorem:
\Weq{e-3-85-16}{16}{(D, n) = (D, n'),}
if $n \equiv n' \pmod{D}$.

The theorem is true when $n$ and $D$ have a common divisor, and by \Go{\Here-e-3-85-12}{(12)} it is proved in general if it holds for every prime discriminant $D$. For these, however, it follows at once from \Go{\Here-e-3-85-10}{(10)}, \Go{\Here-e-3-85-11}{(11)}.

\NFolio{3}{326}Suppose that in \Go{\Here-e-3-85-16}{(16)} $n$, $n'$ are themselves discriminants:
\[n = D_1, \quad n' = D_2, \quad D_1 \equiv D_2 \pmod{D}.\]
Then
\[(D, D_1) = (D, D_2),\]
and it follows from \Go{\Here-e-3-85-13}{(13)} that
\[\begin{aligned}
(D, D_1) &= \pm(D_1, D) \\
(D, D_2) &= \pm(D_2, D),
\end{aligned}\]
where the upper signs apply if $D$ is positive, the lower signs if $D$, $D_1$, $D_2$ are all negative, and different signs if $D$ is negative and $D_1$, $D_2$ have opposite signs. Thus by \Go{\Here-e-3-85-16}{(16)} we have:
\Weq{e-3-85-17}{17}{(D_1, D) = \pm(D_2, D),}
where the lower sign applies only if the \emph{two numbers} $D$ and $D_1 D_2$ are both negative.

If $D_1$, $D_2$ are odd, we can put $D = 4m$, where $m$ is any integer, and from \Go{\Here-e-3-85-17}{(17)} we get
\Weq{e-3-85-18}{18}{(D_1, m) = \pm(D_2, m),}
if
\Weq{e-3-85-19}{19}{D_1 \equiv D_2 \pmod{4m},}
with \emph{the lower sign applying only if $m$ and $D_1 D_2$ are both negative.}

So far this theorem has been proved on the assumption that $D_1$ and $D_2$ are odd. But it holds in general. For congruence \Go{\Here-e-3-85-19}{(19)} first requires that $D_1$ and $D_2$ be either both even or both odd. If they are both even and $m$ is also even, then \Go{\Here-e-3-85-18}{(18)} is true because both sides vanish. But if $m$ is odd and $D_1$, $D_2$ are even, put $D = \pm m \equiv 1 \pmod{4}$ in \Go{\Here-e-3-85-17}{(17)}, where $m$ is a positive odd number. Then congruence \Go{\Here-e-3-85-19}{(19)} follows from $D_1 \equiv D_2 \pmod{D}$, and by \Go{\Here-e-3-85-17}{(17)} we have
\Weq{e-3-85-20}{20}{\begin{aligned}
(D_1, m) &= (D_2, m),\\
(D_1, -m) &= \pm(D_2, -m), \\
(D_1, -1) &= \pm(D_2, -1),
\end{aligned}}
and hence again
\[(D_1, m) = (D_2, m).\]

Thus this formula holds for every positive odd $m$, and by \Go{\Here-e-3-85-20}{(20)} this proves \Go{\Here-e-3-85-18}{(18)} for a negative $m$ as well. Formulas \Go{\Here-e-3-85-16}{(16)} and \Go{\Here-e-3-85-18}{(18)} can be used to calculate the symbol $(D, n)$
\NFolio{3}{327}by the algorithm for the greatest common divisor. For from the congruences
\[\begin{aligned}
D &\equiv D' \pmod{4n}, \\
n &\equiv n' \pmod{D'}, \\
D' &\equiv D'' \pmod{4n'}, \\
n' &\equiv n'' \pmod{D''}, \\
&\cdots\cdots\cdots\cdots
\end{aligned}\]
we can choose the sequence of numbers
\[D', \quad 2n', \quad D'', \quad 2n'', \quad \dots\]
so that each is smaller in absolute value than the one before it, as long as none of the numbers $n'$, $n''$, $n'''$, $\dots$ has become $\pm 1$.

If $D$ is not a square, we can always choose a number $\beta$ so that
\Weq{}{21}{(D, \beta) = -1.}

For if $\Delta$ is the associated fundamental discriminant of $D$ and $\beta$ is relatively prime to $D$, then (by 9)
\[(D, \beta) = (\Delta, \beta).\]

If $\Delta = \delta \Delta'$ and $\delta$ is a prime discriminant and hence relatively prime to $\Delta'$, we can choose $\beta_0$ so that
\[(\delta, \beta_0) = -1\]
holds [by \Go{\Here-e-3-85-10}{(10)} and \Go{\Here-e-3-85-11}{(11)}], and we can determine $\beta$ from the two congruences
\[\begin{aligned}
\beta &\equiv \beta_0 \pmod{\delta}, \\
&\equiv 1 \pmod{\Delta'}.
\end{aligned}\]
Then by \Go{\Here-e-3-85-12}{(12)} we get
\[(D, \beta) = (\delta, \beta_0) = -1.\]

If we let $s$ run through a complete system of residues modulo $D$ and set
\[S = \sum\limits^{s}(D, s),\]
multiplying by $(D, \beta)$ gives
\[-S = \sum\limits^{s}(D, \beta s).\]
Since $\beta s$ runs through a system of residues along with $s$, it follows that
\Weq{e-3-85-22}{22}{S = 0.}

It follows that:

\NFolio{3}{328}In a complete system of incongruent numbers $s$ relatively prime to $D$, there are as many numbers $\alpha$ for which $(D, \alpha) = +1$ as there are numbers $\beta$ for which $(D, \beta) = -1$, and we have
\[\begin{aligned}
(D,n) &= +1, \quad \text{if } n \equiv \alpha \\
&= -1, \quad \text{\dito} \quad n \equiv \beta \pmod{D}.
\end{aligned}\]

\WSec{3}{86}{The Gauss sums.}{The Gauss sums.}
In Vol. I we met the Gauss sums in the theory of cyclotomy. These expressions can be generalized and take on a simple form when we use the symbol $(D, n)$.

We had [Vol. I, \Go{\Here-s-1-171}{\S~179}, (16)], if $n$ is an odd prime, $s$ denotes a number not divisible by $n$, and $k$ runs through a system of residues modulo $n$:
\Weq{e-3-86-1}{1}{\sum \left(\frac{k}{n}\right) e^{\frac{2\pi i s k}{n}} = \left(\frac{s}{n}\right) i^{\left(\frac{n-1}{2}\right)^2} \sqrt{n}.}

If we set $\pm n = \Delta \equiv 1 \pmod{4}$, then $\Delta$ is a prime discriminant, and by \Go{\Here-e-3-85-10}{\S~85, (10)} we have
\[\left(\frac{k}{n}\right) = (\Delta, k), \quad \left(\frac{\mp s}{n}\right) = (\Delta, \mp s) = (\Delta, s)\]
[the latter equality by \Go{\Here-e-3-85-3}{\S~85, (3)}, since the upper signs apply for positive $\Delta$ and the lower signs for negative $\Delta$]. Furthermore,
\[i^{\left(\frac{n-1}{2}\right)^2} \sqrt{n} = \sqrt{\Delta},\]
if $\sqrt{\Delta}$ is positive real or positive imaginary according as $n \equiv 1$ or $\equiv 3 \pmod{4}$, and we can write \Go{\Here-e-3-86-1}{(1)} in the form
\Weq{e-3-86-2}{2}{\sum\limits^{k}(\Delta, k) e^{-\frac{2\pi i k s}{\Delta}} = (\Delta, s) \sqrt{\Delta},}
if we replace $s$ by $-s$ when $\Delta$ is positive. So far this formula has been proved only for an odd prime discriminant. But it also holds, as direct calculation shows, for
\[\Delta = -4, \quad 8, \quad -8,\]
and hence for every prime discriminant.

If we assume that formula \Go{\Here-e-3-86-2}{(2)} is correct for $\Delta = \Delta'$, $\Delta = \Delta''$, then it follows that it is correct for $\Delta = \Delta' \Delta''$ if $\Delta'$ and $\Delta''$ have no common divisor.

For we have
\Weq{e-3-86-3}{3}{\sqrt{\Delta'}\sqrt{\Delta''} = \pm\sqrt{\Delta' \Delta''},}
\NFolio{3}{329}with the upper sign applying if at least one of the two fundamental discriminants $\Delta'$, $\Delta''$ is positive, and the lower sign if both are negative.

If we set
\[k = k'\Delta'' + k''\Delta'\]
and let $k'$, $k''$ run through systems of residues modulo $\Delta'$, $\Delta''$, then $k$ runs through a system of residues modulo $\Delta = \Delta'\Delta''$.

Multiplying the two sums
\Weq{e-3-86-4}{4}{\sum\limits^{k'}(\Delta',k')\,e^{-\frac{2s\pi ik'}{\Delta'}}, \quad \sum\limits^{k''}(\Delta'',k'')\,e^{-\frac{2s\pi ik''}{\Delta''}}}
gives
\Weq{e-3-86-5}{5}{\sum\limits^{k'k''}(\Delta',k')(\Delta'',k'')\,e^{-\frac{2s\pi ik}{\Delta}}.}

But by \Go{\Here-e-3-85-16}{\S~85, (16)} we have
\[(\Delta',k) = (\Delta',\Delta'')(\Delta',k'),\]
\[\Tight (\Delta'',k) = (\Delta'',\Delta')(\Delta'',k''),\]
and consequently by \Go{\Here-e-3-85-13}{\S~85, (13)},
\[(\Delta,k) = \pm(\Delta',k')(\Delta'',k'').\]
Thus \Go{\Here-e-3-86-3}{(3)}, \Go{\Here-e-3-86-4}{(4)}, and \Go{\Here-e-3-86-5}{(5)} show that formula \Go{\Here-e-3-86-2}{(2)} holds for every fundamental discriminant $\Delta$.

\UnitStart{c-3-10}{3}{Chapter 10. Algebraic numbers and forms.}{Volume III, Chapter 10}
\NextFolio{3}{330}\ChapterHead{Tenth Chapter.}{Algebraic numbers and forms.}
\WSec{3}{87}{Ideals and forms in algebraic fields.}{Ideals and forms in algebraic fields.}
The interest the theory of elliptic functions holds for the algebraist comes from its application to the theory of quadratic irrational numbers. Elliptic functions stand in a relation to these numbers analogous to that of roots of unity to rational numbers. They give us the first and so far the only example, with laws known in some detail, of a domain of algebraic numbers that go beyond the cyclotomic numbers. To give a fuller account of the theory of these numbers, we must first set out a few theorems from the theory of forms and algebraic fields, and of quadratic forms in particular.

In Vol. II, \Go{\Here-s-2-146}{\S\S~163} and 169 we found a connection between the ideals of an algebraic field $\Omega$ of degree $n$ and certain homogeneous functions of degree $n$ in $n$ variables. Before applying this to quadratic fields, let us briefly recall the general theorems.

Let $\mathfrak{a}$ be an ideal of a field $\Omega$ and $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ a basis of this ideal. Further, let $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ be a minimal basis of $\Omega$. Then
\Weq{e-3-87-1}{1}{(\alpha_1, \alpha_2, \ldots, \alpha_n) = (A)(\omega_1, \omega_2, \ldots, \omega_n),}
where $(A)$ denotes a \emph{linear substitution} with integer coefficients. To pass to another basis $\alpha_1',\Br  \alpha_2',\Br  \ldots,\Br  \alpha_n'$ of $\mathfrak{a}$, apply a linear substitution $L$ with determinant $\pm 1$,
\Weq{e-3-87-2}{2}{(\alpha_1', \alpha_2', \ldots, \alpha_n') = (L)(\alpha_1, \alpha_2, \ldots, \alpha_n),}
from which it follows that
\Weq{e-3-87-3}{3}{(\alpha_1', \alpha_2', \ldots, \alpha_n') = (L)(A)(\omega_1, \omega_2, \ldots, \omega_n)\footnotemark{}.\Sic{3x634}}
\footnotetext{For linear substitutions and their composition, see the sixth chapter of Vol. II.}

\NFolio{3}{331}By \emph{the norm} $N(\mathfrak{a})$ of the ideal $\mathfrak{a}$ we mean the \emph{absolute value} of the determinant $A$ of the substitution $(A)$:
\[A = \sum \pm a_{1,1}\,a_{2,2}\ldots a_{n,n}.\]
By \Go{\Here-e-3-87-3}{(3)}, the norm is independent of the choice of basis.

1. \emph{We will call the basis $(\alpha_\nu)$ positive if the determinant $A$ is positive and thus equal to the norm of $\mathfrak{a}$. If $(\alpha_\nu)$ is positive, then $(\alpha'_\nu)$ is positive if and only if the substitution determinant satisfies $L = +1$.}

From any basis we can derive a positive basis by a substitution of determinant $-1$, for example by interchanging two $\alpha_\nu$, and from now on we will mostly use only positive bases.

The basis specified in Vol. II, \Go{\Here-s-2-146}{\S~163}, (3) is \emph{positive}.

Now let $t_1, t_2, \ldots, t_n$ denote a system of independent variables and let
\Weq{e-3-87-4}{4}{\lambda = \sum\limits_{\nu} \alpha_\nu t_\nu}
be a basis form with a positive basis. Then (Vol. II, \Go{\Here-s-2-147}{\S~164})
\Weq{e-3-87-5}{5}{N(\lambda) = N(\mathfrak{a})\,T,}
where
\Weq{}{6}{T = \sum \pm t_{1,1}\,t_{2,2}\ldots t_{n,n}}
is a \emph{primitive} homogeneous form of degree $n$ in the variables $t_\nu$ with integer coefficients. The $t_{r,s}$ are \emph{linear functions} of the $t_\nu$.

If we apply substitution \Go{\Here-e-3-87-2}{(2)} to \Go{\Here-e-3-87-4}{(4)}, we get
\Weq{}{7}{\lambda = \lambda' = \sum \alpha'_\nu t'_\nu,}
provided
\Weq{e-3-87-8}{8}{(t_1, t_2, \ldots, t_n) = L'(t'_1, t'_2, \ldots, t'_n),}
where $L'$ is the \emph{transposed substitution} corresponding to $L$. If $(\alpha'_\nu)$ is also a positive basis, then $L'$ has determinant $+1$, and formula \Go{\Here-e-3-87-5}{(5)} gives
\Weq{}{9}{N(\lambda) = N(\mathfrak{a})\,T',}
where $T'$ is a homogeneous function of degree $n$ in the variables $t'$ that comes from $T$ by substitution \Go{\Here-e-3-87-8}{(8)}.

Two forms that can be obtained from one another by a linear substitution with integer coefficients and determinant $+1$ are called \emph{equivalent}. Sometimes forms are also called equivalent when the substitution determinant is $-1$, but then with the qualification ``\emph{improperly}''. Formula \Go{\Here-e-3-87-8}{(8)} thus proves:

\NFolio{3}{332}2. \emph{If we call the form $T$ the form belonging to the basis $(\alpha_\nu)$ of $\mathfrak{a}$, then the forms belonging to different positive bases of the same ideal are equivalent.}

If we denote the conjugate values of $\alpha_s, \omega_s$ by
\[\alpha_{s,1},\ \alpha_{s,2},\ \dots,\ \alpha_{s,n};\quad \omega_{s,1},\ \omega_{s,2},\ \dots,\ \omega_{s,n}\]
and set
\Weq{e-3-87-10}{10}{\alpha_{s,r} = \sum\limits^{\nu}\, a_{s,\nu}\,\omega_{\nu,r},}
then
\Weq{e-3-87-11}{11}{(\sum \pm \alpha_{1,1}\,\alpha_{2,2}\,\dots\,\alpha_{n,n})^2 = N(\mathfrak{a})^2 \Delta,}
where $\Delta$ is the fundamental number of the field $\Omega$, namely the square of the determinant:
\[\Delta = (\sum \pm \omega_{1,1}\,\omega_{2,2}\,\dots\,\omega_{n,n})^2\]
(Vol. II, \Go{\Here-s-2-145}{\S~162}).

If $\lambda_1,\Br  \lambda_2,\Br  \dots,\Br  \lambda_n$ are the conjugate values of $\lambda$, then by \Go{\Here-e-3-87-4}{(4)}
\Weq{}{12}{\lambda_r = \sum\limits^{\nu}\, \alpha_{\nu,r}\, t_\nu}
is a linear substitution for the variables $t_\nu$ with substitution determinant
\Weq{e-3-87-13}{13}{r = N(\mathfrak{a})\,\sqrt{\Delta},}
and by \Go{\Here-e-3-87-5}{(5)} this substitution takes the form $T$ into the product
\Weq{e-3-87-14}{14}{T' = [N(\mathfrak{a})]^{-1}\,\lambda_1\,\lambda_2\,\dots\,\lambda_n,}
because $N(\lambda)$ is the product of the conjugate values of $\lambda$ (Vol. II, \Go{\Here-s-2-135}{\S~151}). We can apply invariant theory to this (Vol. I, \Go{\Here-s-1-59}{\S~65}), and if we form the \emph{Hessian determinant}
\Weq{}{15}{H = \sum \pm \frac{\partial^2 T}{\partial t_1 \partial t_1}\,\frac{\partial^2 T}{\partial t_2 \partial t_2}\cdots\frac{\partial^2 T}{\partial t_n \partial t_n},}
we have
\Weq{e-3-87-16}{16}{H' = r^{-2}\,H.}

But if we form $H'$ from \Go{\Here-e-3-87-14}{(14)} in the variables $\lambda_\nu$ and note that a determinant with $n$ rows, whose diagonal entries are $=0$ and whose other entries are all $=1$, has the value $(-1)^{n-1}(n-1)$\footnote{This theorem is easy to prove by extending the determinant with an $(n+1)$th row and an $(n+1)$th column, with only ones in the added row and zeros in the column except for the last entry.}, it follows that
\[\Folio{3}{333}\begin{aligned}
H' &= (-1)^{n-1}(n-1)\,N(\mathfrak{a})^{-n}(\lambda_1\lambda_2\ldots\lambda_n)^{n-2}, \\
&= (-1)^{n-1}(n-1)\,N(\mathfrak{a})^{-2}\,T^{n-2},
\end{aligned}\]
and hence by \Go{\Here-e-3-87-13}{(13)} and \Go{\Here-e-3-87-16}{(16)}
\Weq{}{17}{H = (-1)^{n-1}(n-1)\,T^{n-2}\Delta.}

\WSec{3}{88}{Ideal classes and classes of forms.}{Ideal classes and classes of forms.}
In Vol. II, \Go{\Here-s-2-152}{\S~170} we defined \emph{equivalence} of ideals and \emph{ideal classes}. Under that definition, two ideals $\mathfrak{a}$, $\mathfrak{b}$ were equivalent if there was an integral or fractional \emph{number} of the field $\Omega$ that was the quotient of $\mathfrak{b}$ by $\mathfrak{a}$, that is:
\Weq{e-3-88-1}{1}{\eta\,\mathfrak{a} = \mathfrak{b}.}
We found that this divides the ideals into classes and that the \emph{number of these classes is finite}. In some cases it is convenient to define equivalence somewhat more narrowly and to call $\mathfrak{a}$ and $\mathfrak{b}$ equivalent only if there is a number $\eta$ that satisfies condition \Go{\Here-e-3-88-1}{(1)} and has \emph{positive norm}. This distinction naturally does not come into play when the norms of all numbers are positive, as for example in an imaginary quadratic field. Nor does it come into play when there are \emph{units} of norm $-1$, because if $\varepsilon$ is such a unit, either $N(\eta)$ or $N(\varepsilon\eta)$ is positive, and $\eta$ and $\varepsilon\eta$ both satisfy condition \Go{\Here-e-3-88-1}{(1)}\Sic{3x636}.

But if there are no units whose norm is $=-1$, although there are other numbers in $\Omega$ with negative norm, then under the narrower definition of equivalence each ideal class splits again into two classes. We will keep the narrower notion of equivalence here, which comes into play, for example, in some \emph{real quadratic fields}\footnote{Namely, when the Pell equation $t^2 - D\,u^2 = -4$ has no solution.}.

In \Go{\Here-e-3-88-1}{(1)}, $\eta$ can be fractional. But if $\alpha$ is an integer divisible by $\mathfrak{a}$, then $\eta\alpha$ is an \emph{integer} divisible by $\mathfrak{b}$. It follows that if
\Weq{e-3-88-2}{2}{(\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n)}
is a basis of $\mathfrak{a}$, then
\[(\beta_1,\ \beta_2,\ \ldots,\ \beta_n) = (\alpha_1\eta,\ \alpha_2\eta,\ \ldots,\ \alpha_n\eta)\]
is a basis of $\mathfrak{b}$, and if the first basis is positive, so is the second (under the narrower notion of equivalence).

\NFolio{3}{334}For the necessary and sufficient condition for \Go{\Here-e-3-88-2}{(2)} to be a basis of $\mathfrak{a}$ is that every integer $\alpha$ divisible by $\mathfrak{a}$, and only such integers, can be expressed in the form
\Weq{e-3-88-3}{3}{\alpha = x_1\alpha_1 + x_2\alpha_2 + \cdots + x_n\alpha_n}
with integer $x_1, x_2, \ldots, x_n$. Consequently, all numbers
\Weq{e-3-88-4}{4}{\beta = x_1\alpha_1\eta + x_2\alpha_2\eta + \cdots + x_n\alpha_n\eta}
are divisible by $\mathfrak{b}$. Conversely, if $\beta$ is an integer divisible by $\mathfrak{b}$, then $\beta/\eta$ is divisible by $\mathfrak{a}$ and so can be represented in the form \Go{\Here-e-3-88-3}{(3)}. Therefore $\beta$ can be represented by \Go{\Here-e-3-88-4}{(4)}.

Furthermore, in the notation of \Go{\Here-e-3-87-10}{(10)} and \Go{\Here-e-3-87-11}{(11), \S~87}\Sic{3x637}, if $\alpha$ is a positive basis, we have
\[\begin{aligned}
\sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n} &= N(\mathfrak{a})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n}, \\
\sum \pm \beta_{1,1}\beta_{2,2}\ldots\beta_{n,n} &= N(\eta)\, \sum \pm \alpha_{1,1}\alpha_{2,2}\ldots\alpha_{n,n}, \\
&= N(\eta)N(\mathfrak{a})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n}, \\
&= \pm N(\mathfrak{b})\, \sum \pm \omega_{1,1}\omega_{2,2}\ldots\omega_{n,n},
\end{aligned}\]
and since by \Go{\Here-e-3-88-1}{(1)} we have
\Weq{}{5}{N(\mathfrak{b}) = N(\eta)N(\mathfrak{a}),}
the positive sign must be taken in $\pm N(\mathfrak{b})$.

If $\lambda$ is a basis form of $\mathfrak{a}$, then $\eta\lambda$ is a basis form of $\mathfrak{b}$, and
\Weq{}{6}{\begin{aligned} N(\lambda) &= N(\mathfrak{a})T, \\ N(\eta\lambda) &= N(\mathfrak{b})T, \end{aligned}}
so the same form $T$ belongs to the two ideals $\mathfrak{a}$, $\mathfrak{b}$. If we put equivalent forms $T$ together in a class, then by 2 we can say:

3. \emph{A definite class of forms belongs to each ideal class.}

To answer the question whether different ideal classes can belong to one and the same class of forms, let us assume that $\Omega$ is a \emph{normal field}. Suppose, then, that the equivalent forms $T$ and $T'$ belong to two ideals $\mathfrak{a}$ and $\mathfrak{a}'$. If $\lambda$ is a basis form of $\mathfrak{a}$, then
\Weq{}{7}{N(\lambda) = N(\mathfrak{a})T,}
and if we transform $T'$ into $T$ by a linear substitution and let $\lambda'$ denote a basis form of $\mathfrak{a}'$ (in the same variables $t$ as $\lambda$), then
\Weq{}{8}{N(\lambda') = N(\mathfrak{a}')T.}

\NFolio{3}{335}The linear factors of $N(\lambda)$ and $N(\lambda')$ must therefore agree with one another apart from a constant factor, because an integral function of any number of variables can be decomposed into irreducible (here linear) factors in only one way (Vol. I, \Go{\Here-s-1-51}{\S~20}, Vol. II, \Go{\Here-s-2-135}{\S~152}). And since all these factors belong to the same field $\Omega$, there is one among the factors conjugate to $\lambda'$ that satisfies the condition
\[\lambda = \eta\lambda',\]
where $\eta$ is a number in $\Omega$. The functionals $\lambda$ and $\lambda'$ are therefore equivalent, and so are the corresponding ideals.

4. \emph{If the same class of forms belongs to two ideals $\mathfrak{a}$ and $\mathfrak{a}'$ in a normal field, then among the ideals conjugate to $\mathfrak{a}'$ there is one equivalent to $\mathfrak{a}$.}

\WSec{3}{89}{Composition of forms and multiplication of ideals.}{Composition of forms and multiplication of ideals.}
Let $\mathfrak{a}$ and $\mathfrak{b}$ now be two ideals in $\Omega$ and let
\Weq{}{1}{\mathfrak{c} = \mathfrak{a}\mathfrak{b}}
be their product. Let
\Weq{}{2}{\begin{aligned}
\mathfrak{a} &= (\alpha_1,\ \alpha_2,\ \ldots,\ \alpha_n), \\
\mathfrak{b} &= (\beta_1,\ \beta_2,\ \ldots,\ \beta_n), \\
\mathfrak{c} &= (\gamma_1,\ \gamma_2,\ \ldots,\ \gamma_n)
\end{aligned}}
also be bases of these ideals. Since every number $\alpha_h\beta_k$ belongs to $\mathfrak{c}$, there is a system of rational integers $c^{(r)}_{hk}$ such that
\Weq{e-3-89-3}{3}{\alpha_h\beta_k = \sum\limits^{r}\, c^{(r)}_{h,k}\,\gamma_r.}
Conversely, since every number in $\mathfrak{c}$ is formed by multiplying a number from $\mathfrak{a}$ by one from $\mathfrak{b}$ and adding such products (Vol. II, \Go{\Here-s-2-151}{\S~169}), we also have
\Weq{e-3-89-4}{4}{\gamma_s = \sum\limits^{h,k}\, a^{(s)}_{h,k}\,\alpha_h\beta_k,}
where the $a^{(s)}_{h,k}$ are likewise rational integers.

Substituting \Go{\Here-e-3-89-3}{(3)} in \Go{\Here-e-3-89-4}{(4)} gives
\Weq{}{5}{\gamma_s = \sum\limits^{r}\,\gamma_r \sum\limits^{h,k}\, a^{(s)}_{h,k}\,c^{(r)}_{h,k},}
and from this we get
\Weq{e-3-89-6}{6}{\sum\limits^{h,k}\, a^{(s)}_{h,k}\,c^{(r)}_{h,k} = (r,s),}
where
\[(r,r) = 1, \quad (r,s) = 0, \quad r \neq s.\]

\NFolio{3}{336}If, then, we denote variables by $x_r$ and set
\Weq{e-3-89-7}{7}{\sum\limits^{r}\, x_r\, c^{(r)}_{h,k} = y_{h,k},}
it follows that
\Weq{}{8}{x_s = \sum\limits^{h,k}\, a^{(s)}_{h,k}\, y_{h,k}.}

Now let $u_r$, $v_r$, $t_r$ denote three systems of variables, let
\Weq{e-3-89-9}{9}{\begin{aligned}
\mu &= \sum\, \alpha_r\, u_r, \\
\nu &= \sum\, \beta_r\, v_r, \\
\lambda &= \sum\, \gamma_r\, t_r
\end{aligned}}
be basis forms of $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, and let $U$, $V$, $T$ be the forms belonging to $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, written in the variables $u,v,t$. Then
\Weq{e-3-89-10}{10}{\begin{aligned}
N(\mu) &= N(\mathfrak{a})\,U, \\
N(\nu) &= N(\mathfrak{b})\,V, \\
N(\lambda) &= N(\mathfrak{c})\,T.
\end{aligned}}

If we multiply \Go{\Here-e-3-89-3}{(3)} by $u_h v_k$ and sum, then by \Go{\Here-e-3-89-9}{(9)} we have
\Weq{}{11}{\mu\nu = \sum\limits^{r}\, \gamma_r \sum\limits^{h,k}\, c^{(r)}_{h,k}\, u_h v_k.}
Thus if we set
\Weq{e-3-89-12}{12}{t_r = \sum\limits^{h,k}\, c^{(r)}_{h,k}\, u_h v_k,}
we have
\Weq{}{13}{\mu\nu = \lambda,}
and since $N(\mathfrak{a})N(\mathfrak{b}) = N(\mathfrak{c})$, it follows from \Go{\Here-e-3-89-10}{(10)} that
\Weq{}{14}{T = UV.}

But here the $t_r$ are no longer independent variables; they come from $u_h$, $v_k$ by the \emph{bilinear substitution} \Go{\Here-e-3-89-12}{(12)}.

5. \emph{Under the bilinear substitution \Go{\Here-e-3-89-12}{(12)}, the form $T$ goes over into the product of the two forms $U, V$.}

But this substitution has one more essential property. We call the functions $t_r$ determined by \Go{\Here-e-3-89-12}{(12)} \emph{linearly independent modulo a prime $p$} if the congruence
\Weq{e-3-89-15}{15}{\sum\, x_r t_r \equiv 0 \pmod{p},}
in which the $x_r$ are rational integers, implies that these numbers are all divisible by $p$. If this holds for every prime $p$, we call the $t_r$ \emph{linearly independent without qualification}.

\NFolio{3}{337}By \Go{\Here-e-3-89-12}{(12)} and \Go{\Here-e-3-89-7}{(7)}, congruence \Go{\Here-e-3-89-15}{(15)} is equivalent to the $n^2$ congruences
\[y_{h,k}=\sum\limits^{r}\,x_{r}\,c_{h,k}^{(r)}\equiv 0\pmod{p},\]
and it then follows from \Go{\Here-e-3-89-6}{(6)} that
\[x_s\equiv 0\pmod{p}.\]
This says that the substitutions \Go{\Here-e-3-89-12}{(12)}\Sic{3x638} are linearly independent for every modulus $p$.

\emph{According to Gauss (Disq. aritm. art.~235), a form $T$ is said to be composed or compounded from the two forms $U, V$ if $T$ goes over into the product $UV$ under a bilinear substitution for the variables $t$ whose equations are linearly independent for every modulus}.

We thus have the theorem:

6. \emph{The form belonging to the product of two ideals $\mathfrak{a}, \mathfrak{b}$ is composed from the forms of the ideals $\mathfrak{a}$ and $\mathfrak{b}$}\footnote{The theorems that Gauss proves for binary quadratic forms at the place mentioned, by a very lengthy calculation, have been derived here in the greatest generality by simple arguments. Cf. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, \S~182. For binary quadratic forms: Dedekind, Crelle's Journal, vol.~129; H. Weber, Göttinger Nachrichten 1907.}.

\UnitStart{c-3-11}{3}{Chapter 11. Ideals in quadratic fields.}{Volume III, Chapter 11}
\NextFolio{3}{338}\ChapterHead{Eleventh Chapter.}{Ideals in quadratic fields.}
\WSec{3}{90}{Discriminant of the quadratic field.}{Discriminant of the quadratic field.}
A quadratic field arises when we \emph{adjoin} a square root $\sqrt{d}$ to the field of rational numbers; here $d$ may be taken to be an \emph{integer with no square divisor}. The field is real or imaginary according as $d$ is positive or negative. If we denote the field of rational numbers, the absolute domain of rationality, by $\mathfrak{R}$, and the field that results from adjoining $x,x',\dots$ to $\mathfrak{R}$ by $\mathfrak{R}(x,x',\dots)$, then the quadratic field $\Omega$ is denoted as follows:
\Weq{}{1}{\Omega=\mathfrak{R}(\sqrt{d}).}

Every number of the field $\Omega$ can be put in the form
\Weq{}{2}{\omega=\frac{x+y\sqrt{d}}{2},}
where $x, y$ are rational numbers, integral or fractional.

The number \emph{conjugate} to $\omega$,
\Weq{}{3}{\omega'=\frac{x-y\sqrt{d}}{2},}
is also contained in the field $\Omega$, so $\Omega$ is a \emph{normal field.}

For $\omega$ to be an \emph{integer}, it is necessary that
\[\omega+\omega'=x,\quad(\omega-\omega')^2=y^2 d\]
be rational integers, and since $d$ is to have no square divisor, $x$ and $y$ must be integers. For $\omega$ actually to be an integer, however, the norm $\frac{1}{4}(x^2-y^2 d)$ must also be a rational integer; that is, we must have
\Weq{e-3-90-4}{4}{x^2-y^2 d\equiv 0\pmod{4}.}
If $d\equiv 2$ or $\equiv 3\pmod{4}$, this condition can be satisfied only when $x$ and $y$ are even numbers. So if we replace $x, y$ by $2x, 2y$, it follows:

\NFolio{3}{339}1. \emph{If $d\equiv 2, 3\pmod{4}$, all and only the numbers of the field $\Omega$ that can be written in the form}
\[x+y\sqrt{d}\]
\emph{with rational integers $x, y$ are integers.}

But if $d\equiv 1\pmod{4}$, then \Go{\Here-e-3-90-4}{(4)}\Sic{3x640} is satisfied if $x$ and $y$ are both even or both odd, that is, if $x$ has the form $2x_1-y$. If we then replace $x_1$ in turn by $x$, it follows:

2. \emph{If $d\equiv 1\pmod{4}$, all and only the numbers in $\Omega$ that can be written in the form}
\[x+y\,\frac{-1+\sqrt{d}}{2}\]
\emph{with rational integers $x, y$ are integers.}

Thus in case 1, $(1,\sqrt{d})$, and in case 2, $\left(1,\dfrac{-1+\sqrt{d}}{2}\right)$, is a \emph{minimal basis} of the field $\Omega$. So the \emph{fundamental number} or \emph{discriminant} of the field $\Omega$ is, in case 1,
\Weq{e-3-90-5}{5}{\Delta=\begin{vmatrix}1, & \sqrt{d}\\ 1, & -\sqrt{d}\end{vmatrix}^{2}=4d,}
and in case 2,
\Weq{e-3-90-6}{6}{\Delta=\begin{vmatrix}1, & \dfrac{-1+\sqrt{d}}{2}\\[6pt] 1, & \dfrac{-1-\sqrt{d}}{2}\end{vmatrix}^{2}=d.}

In both cases, then, we can put the integer $\omega$ in the form
\Weq{}{7}{\omega=\frac{x+y\sqrt{\Delta}}{2},}
subject to the condition
\Weq{}{8}{4N(\omega)=x^2-\Delta y^2\equiv 0\pmod{4}.}

So the two forms of the minimal basis we have found, namely $(1,\sqrt{d})$ and $\left(1,\dfrac{-1+\sqrt{d}}{2}\right)$, are:
\Weq{e-3-90-9}{9}{\begin{aligned}(1,\theta)&=\left(1,\tfrac{1}{2}\sqrt{\Delta}\right), & \Delta&\equiv 0,\\ &=\left(1,\frac{-1+\sqrt{\Delta}}{2}\right), & \Delta&\equiv 1.\end{aligned} \pmod{4}.}

Here the sign of $\sqrt{\Delta}$ can be chosen arbitrarily, but it must then be kept fixed throughout the same argument. We will assume once and for all:

\NFolio{3}{340}3. \emph{If $\Delta$ is positive, $\sqrt{\Delta}$ is to be positive as well; and if $\Delta$ is negative, $-i\sqrt{\Delta}$ is to be positive, or $\sqrt{\Delta}$ positive imaginary.}

From \Go{\Here-e-3-90-5}{(5)}, \Go{\Here-e-3-90-6}{(6)} it further follows\Sic{3x642}:

4. \emph{The fundamental number of a quadratic field is always $\equiv 0$ or $\equiv 1$ modulo 4 and has no square divisor other than 4. It is therefore a discriminant, and a fundamental discriminant at that.}

\WSec{3}{91}{Ideals and forms in quadratic fields.}{Ideals and forms in quadratic fields.}
If $\mathfrak{a}$ is an ideal of the quadratic field $\Omega$, $\alpha_1, \alpha_2$ a positive basis, and
\Weq{}{1}{\lambda=\alpha_1 t_1+\alpha_2 t_2}
a basis form of $\mathfrak{a}$, then
\Weq{}{2}{N(\lambda)=(\alpha_1 t_1+\alpha_2 t_2)(\alpha_1' t_1+\alpha_2' t_2)=N(\mathfrak{a})\,T,}
and $N(\mathfrak{a})$ is the greatest common divisor of the three rational integers
\[\alpha_1\alpha_1', \quad \alpha_1\alpha_2'+\alpha_2\alpha_1', \quad \alpha_2\alpha_2'.\]

If, then, we set
\Weq{e-3-91-3}{3}{\begin{aligned}
\alpha_1\alpha_1' &= a\,N(\mathfrak{a}),\\
\alpha_1\alpha_2'+\alpha_2\alpha_1' &= b\,N(\mathfrak{a}),\\
\alpha_2\alpha_2' &= c\,N(\mathfrak{a}),
\end{aligned}}
the form belonging to the basis $\alpha_1, \alpha_2$ is
\Weq{}{4}{T=a t_1^2+b t_1 t_2+c t_2^2.}
When it does not matter what the variables are called, we denote it by
\Weq{}{5}{\varphi=(a, b, c).}

It is a primitive quadratic form whose discriminant
\Weq{}{6}{\Delta=b^2-4ac}
is equal to the fundamental number of the field $\Omega$ (\Go{\Here-s-3-87}{\S~87}). To form the basis $\alpha_1, \alpha_2$ according to Vol. II, \Go{\Here-s-2-146}{\S~163}, first find the smallest positive integer $a_{11}$ divisible by $\mathfrak{a}$, and then the smallest positive integer $a_{22}$\Sic{3x641} for which we can find a rational number $a_{12}$ satisfying the condition
\Weq{e-3-91-7}{7}{a_{12}+a_{22}\theta\equiv 0\pmod{\mathfrak{a}}.}
Since congruence \Go{\Here-e-3-91-7}{(7)} can be satisfied for $a_{22}=a_{11}$, namely by taking $a_{12}=0$,
\NFolio{3}{341}it follows that $a_{11}$ is divisible by $a_{22}$, and we set $a_{11} = a_{22}a$. We then have the basis of $\mathfrak{a}$:
\Weq{e-3-91-8}{8}{\begin{aligned} \alpha_1 &= a_{22}a,\\ \alpha_2 &= a_{12} + a_{22}\theta. \end{aligned}}

By Vol. II, \Go{\Here-s-2-147}{\S~164}, (12), we then have
\Weq{e-3-91-9}{9}{N(\mathfrak{a}) = a_{22}^2\,a,}
and if for $(1, \theta)$ we take the basis in \Go{\Here-e-3-90-9}{\S~90, (9)}, then
\[\theta + \theta' = 0 \text{ or } = -1,\]
\Weq{}{10}{\Tight \theta\theta' = -\tfrac14\Delta \text{ or } = \frac{1-\Delta}{4},}

according as $\Delta \equiv 0$ or $\equiv 1 \pmod{4}$, and
\[(\theta - \theta')^2 = \Delta.\]

Then in these two cases, if we substitute \Go{\Here-e-3-91-8}{(8)} in \Go{\Here-e-3-91-3}{(3)} and take \Go{\Here-e-3-91-9}{(9)} into account, we have
\[a_{22}b = 2a_{12} \text{ or } = 2a_{12} - a_{22},\]
and consequently in both cases
\Weq{e-3-91-11}{11}{\alpha_1 = a_{22}a, \quad \alpha_2 = a_{22}\,\frac{b+\sqrt{\Delta}}{2},}
and the form
\[T = (a,\,b,\,c)\]
has a \emph{positive first coefficient} here.

If we set
\Weq{e-3-91-12}{12}{\omega = -\frac{\alpha_2}{\alpha_1} = -\frac{b+\sqrt{\Delta}}{2a},}
then $\omega$ is a root of the quadratic equation
\Weq{}{13}{a\omega^2 + b\omega + c = 0,}
and
\Weq{}{14}{\lambda = a_{22}a(x-\omega y)}
is a functional corresponding to the ideal $\mathfrak{a}$ and at the same time a basis form of $\mathfrak{a}$. $a$ is the smallest positive integer for which $a\omega$ is an integer.

The necessary and sufficient condition for two integers $\alpha_1, \alpha_2$ of the field $\Omega$ to form the basis of an ideal is that $\alpha_1, \alpha_2$ first of all form a basis of the field $\Omega$, and that, if $\omega_1, \omega_2$ is a minimal basis of this field,
\[\alpha_1\omega_1,\quad \alpha_2\omega_1,\quad \alpha_1\omega_2,\quad \alpha_2\omega_2\]
can be represented by the linear form
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2\]
\NFolio{3}{342}with integer $t_1, t_2$ (Vol. II, \Go{\Here-s-2-146}{\S\S~163} and 164). For then, if $\alpha$ can be represented by $\lambda$, so can every product $\omega\alpha$. In our case this condition reduces to requiring that $\alpha_1\theta, \alpha_2\theta$ can be represented by $\lambda$. But if $(a, b, c)$ is any quadratic form of discriminant $\Delta$ with \emph{positive first} coefficient $a$, we can also take $\tfrac12(b+\sqrt{\Delta})$ for $\theta$, and since
\[\left(\frac{b+\sqrt{\Delta}}{2}\right)^2 = -ac + b\,\frac{b+\sqrt{\Delta}}{2},\]
\Go{\Here-e-3-91-11}{(11)} is always the basis of an ideal in $\Omega$. Here the positive number $a_{22}$ can be chosen arbitrarily. If we set $a_{22} = 1$, then
\Weq{}{15}{\lambda = a(x-\omega y)}
is the basis form of an ideal $\mathfrak{a}$ completely determined by $(a, b, c)$, whose norm is equal to $a$, and a basis of this ideal is
\Weq{e-3-91-16}{16}{(a,\ a\omega).}

\WSec{3}{92}{Prime ideals in the quadratic field.}{Prime ideals in the quadratic field.}
A prime $p$ either remains indecomposable in the quadratic field $\Omega$, in which case it is a prime ideal of the second degree, or $p$ decomposes into two prime ideals of the first degree $\mathfrak{p}, \mathfrak{p}'$. We must therefore distinguish two cases:
\[\text{a)}\quad p = \mathfrak{p} \text{ in } \Omega \text{ indecomposable:}\quad N(\mathfrak{p}) = p^2,\]
\[\Tight \text{b)}\quad p = \mathfrak{p}\mathfrak{p}' \qquad\qquad N(\mathfrak{p}) = N(\mathfrak{p}') = p.\]
In the latter case the two prime ideals $\mathfrak{p}, \mathfrak{p}'$ may be distinct or equal, so that we can distinguish a third case:
\[\text{c)}\quad p = \mathfrak{p}^2,\quad N(\mathfrak{p}) = p.\]

The question now is to find the conditions under which one or another of these cases occurs.

If $N(\mathfrak{p}) = p$, then $p$ is the number of incongruent numbers $ \pmod{\mathfrak{p}}$ in $\Omega$, and consequently in this case \emph{every number} in $\Omega$ is congruent to one of the rational numbers $r$:
\Weq{}{1}{0,\ 1,\ 2,\ \ldots,\ p-1.}

If, on the other hand, $N(\mathfrak{p}) = p^2$, there are also numbers that are not congruent to a rational number modulo $\mathfrak{p}$.

\NFolio{3}{343}But if $(1, \theta)$ is a basis of $\Omega$ and, to cover both cases of \Go{\Here-e-3-90-9}{\S~90, (9)}, we take
\Weq{}{2}{\theta = \frac{-\Delta+\sqrt{\Delta}}{2},}
then in case a)
\[\theta \text{ not congruent with a number } r,\]
and in case b) or c)
\[\theta \equiv r \pmod{\mathfrak{p}}.\]
So if we put $-x = 2r + \Delta$, it follows:

1. \emph{The necessary and sufficient condition for one of the cases b), c) to occur is that there be a rational integer $x$ of the same parity\Sic{3x644} as $\Delta$ for which}
\Weq{e-3-92-3}{3}{\frac{x+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}}.}

If $\mathfrak{p}'$ is the ideal conjugate to $\mathfrak{p}$, then
\Weq{e-3-92-4}{4}{\frac{-x+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}'},}
and from this we get
\Weq{e-3-92-5}{5}{x^2 \equiv \Delta \pmod{4p}.}

Conversely, if $x = r$ satisfies congruence \Go{\Here-e-3-92-5}{(5)}, then
\[\frac{r+\sqrt{\Delta}}{2}\cdot\frac{-r+\sqrt{\Delta}}{2} \equiv 0 \pmod{\mathfrak{p}},\]
and so either $x = r$ or $x = -r$ satisfies condition \Go{\Here-e-3-92-3}{(3)}.

The two ideals $\mathfrak{p}, \mathfrak{p}'$ will be identical when both numbers \Go{\Here-e-3-92-3}{(3)} and \Go{\Here-e-3-92-4}{(4)}, and consequently their sum $\sqrt{\Delta}$, are divisible by $\mathfrak{p}$, and hence $\Delta$ is divisible by $p$. Then $x \equiv 0$ or $x \equiv p \pmod{2p}$ is the only \emph{root} of \Go{\Here-e-3-92-5}{(5)}.

We thus have the result:

2. \emph{The prime factor $\mathfrak{p}$ of the natural prime $p$ is of the second degree if congruence \Go{\Here-e-3-92-5}{(5)} has no solution, of the first degree if \Go{\Here-e-3-92-5}{(5)} has a solution, and $p$ is the square of $\mathfrak{p}$ if \Go{\Here-e-3-92-5}{(5)} has only one solution, that is, if $p$ divides $\Delta$.}

The last statement agrees with the general theorem in Vol. II, \Go{\Here-s-2-158}{\S~174}.

\NFolio{3}{344}Using the symbol $(\Delta, p)$ that we introduced in \Go{\Here-s-3-85}{\S~85}, we can also give these theorems the following form:

3. \emph{If $(\Delta, p) = -1$, then $p$ is indecomposable in $\Omega$.}

\emph{\dito{} $(\Delta, p) = +1$, then $p$ decomposes into two distinct conjugate prime ideals.}

\emph{\dito{} $(\Delta, p) = 0$, then $p$ is the square of a prime ideal.}

\WSec{3}{93}{Representation of numbers as ideal norms.}{Representation of numbers as ideal norms.}
A prime $p$ is the norm of an ideal only if $(\Delta, p) = +1$ or $= 0$, but not if $(\Delta, p) = -1$. In the latter case it is only at $p^2$ that we get a norm, namely the norm of $p$. In general, a positive rational integer $m$ can be \emph{represented as a norm in more than one way}. For the moment we will denote the number of these representations by $\psi(m)$ and work it out.

First let us take $m$ to be a prime power $p^k$. If then $(\Delta, p) = +1$ and $p = \mathfrak{p}\mathfrak{p}'$, we can represent $p^k$ as follows:
\Weq{}{1}{p^k = N(\mathfrak{p}^k),\ N(\mathfrak{p}^{k-1}\mathfrak{p}'),\ N(\mathfrak{p}^{k-2}\mathfrak{p}'^2),\ \ldots,\ N(\mathfrak{p}'^k),}
and so
\Weq{e-3-93-2}{2}{(\Delta, p) = +1:\quad \psi(p^k) = k+1.}

But if $(\Delta, p) = -1$, then for even $k$ we have $p^k = N(p^{\frac{1}{2}k})$, while for odd $k$, $p^k$\Sic{3x645} is not representable as a norm. Thus
\Weq{e-3-93-3}{3}{(\Delta, p) = -1:\quad \psi(p^k) = 0 \text{ or } = 1,}
according as $k$ is odd or even.

If, finally, $(\Delta, p) = 0$, so that $p$ divides $\Delta$, then $p = \mathfrak{p}^2$ and $p^k = N(\mathfrak{p}^k)$; thus
\Weq{e-3-93-4}{4}{(\Delta, p) = 0:\quad \psi(p^k) = 1.}

We can combine these three cases in one formula: the number $p^k$ has the following $k+1$ divisors:
\Weq{}{5}{1,\ p,\ p^2,\ \ldots,\ p^k.}

And so formulas \Go{\Here-e-3-93-2}{(2)}, \Go{\Here-e-3-93-3}{(3)}, \Go{\Here-e-3-93-4}{(4)} give, when $m = p^k$ and $n$ runs through the divisors of $m$,
\Weq{e-3-93-6}{6}{\psi(m) = \sum\limits^{n}(\Delta, n).}

\NFolio{3}{345}But this expression holds in general. For if $m_1$ and $m_2$ are relatively prime and
\[m_1 = N(\mathfrak{m}_1), \quad m_2 = N(\mathfrak{m}_2),\]
then
\[m = m_1 m_2 = N(\mathfrak{m}_1 \mathfrak{m}_2).\]

Thus from a representation of $m_1$, $m_2$ as norms we can derive a representation of $m$ as a norm.

Conversely, if
\[m_1 m_2 = N(\mathfrak{m}) = \mathfrak{m}\,\mathfrak{m}',\]
where $\mathfrak{m}$, $\mathfrak{m}'$ are conjugate ideals, then if $m_1$ and $\mathfrak{m}$\Sic{3x646} are divisible by a prime ideal $\mathfrak{p}$, $m_1$ must also be divisible by $\mathfrak{p}\,\mathfrak{p}'$, so that $m_1 = N(\mathfrak{m}_1)$ and likewise $m_2 = N(\mathfrak{m}_2)$.

Accordingly, if $m_1$ and $m_2$ are relatively prime, we have
\Weq{}{7}{\psi(m_1)\,\psi(m_2) = \psi(m_1 m_2).}

On the other hand, if $n_1$ and $n_2$ run through the divisors of $m_1$ and $m_2$, then
\[\sum(\Delta,\, n_1)\, \sum(\Delta,\, n_2) = \sum(\Delta,\, n_1 n_2),\]
and this proves formula \Go{\Here-e-3-93-6}{(6)} in general. We state it as a theorem:

4. \emph{A natural number $m$ can be represented in the quadratic field $\Omega$ with fundamental number $\Delta$ in}
\[\sum(\Delta,\, n)\]
\emph{different ways as the norm of an ideal, if $n$ runs through all the divisors of $m$}.

\WSec{3}{94}{The law of quadratic reciprocity.}{The law of quadratic reciprocity.}
From the decomposition of primes in the quadratic field, Dedekind derives a new proof of the law of reciprocity for quadratic residues\footnote{Dirichlet-Dedekind, Zahlentheorie, 4th ed. (p. 636, note).}.

By Vol. II, \Go{\Here-s-2-150}{\S~167}, 3, the necessary and sufficient condition for the prime ideal $\mathfrak{p}$ dividing the prime $p$ (in any field $\Omega$) to be of the first degree is that for \emph{every} integer $\omega$ of the field $\Omega$ we have
\Weq{}{1}{\omega^p \equiv \omega \pmod{\mathfrak{p}},}
\NFolio{3}{346}and in our case of the quadratic field this reduces to the requirement that
\Weq{e-3-94-2}{2}{\theta^p \equiv \theta \pmod{\mathfrak{p}}.}

If we take $\Delta = -4$, then $\theta = i = \sqrt{-1}$, and congruence \Go{\Here-e-3-94-2}{(2)} becomes
\[i^{p-1} \equiv 1 \pmod{\mathfrak{p}}.\]

Now $(1+i)(1-i) = 2$, so neither 2 nor $(1 \pm i)$ can be divisible by $\mathfrak{p}$ for an odd $p$. Hence we must have $i^{p-1} = 1$, so $p - 1$ must be divisible by 4.

Thus \Go{\Here-s-3-92}{\S~92}, 2, gives:

1) \emph{The congruence}
\[x^2 \equiv -4 \pmod{4p},\]
\emph{or, what amounts to the same thing,}
\[x^2 \equiv -1 \pmod{p},\]
\emph{has solutions if and only if $p \equiv 1 \pmod{4}$.}

If we take \emph{secondly} $\Delta = 8$, then $\theta = \sqrt{2}$, or, if $r = \sqrt{i}$ is an eighth root of unity,
\[\theta = r + r^{-1},\]
and by the binomial theorem condition \Go{\Here-e-3-94-2}{(2)} can be written as
\[r^p + r^{-p} \equiv r + r^{-1} \pmod{\mathfrak{p}}.\]

This requires
\[(r^p - r)(r^p - r^{-1})\, r^{-p} \equiv 0 \pmod{\mathfrak{p}},\]
hence
\[r^p \equiv r \ \text{or} \ r^p \equiv r^{-1} \pmod{\mathfrak{p}},\]
\[\Tight r^{p \pm 1} \equiv 1, \quad i^{\frac{p \pm 1}{2}} - 1 \equiv 0 \pmod{\mathfrak{p}},\]
and from this it follows as above for an odd $p$ that
\[p \equiv \pm 1 \pmod{8}.\]

2) \emph{The congruence}
\[x^2 \equiv 2 \pmod{p}\]
\emph{is thus solvable if and only if $p \equiv 1$ or $p \equiv -1 \pmod{8}$.}

Finally, if $q$ is an odd prime, we put
\Weq{}{3}{\Delta = \pm q}
\NFolio{3}{347}and choose the sign so that $\pm q \equiv 1 \pmod{4}$. In this case
\[\theta = \frac{-1 + \sqrt{\pm q}}{2},\]
and we can express this in terms of $q$th roots of unity. Let $r$ denote an imaginary $q$th root of unity, and let $a$ run through the quadratic residues and $b$ through the nonresidues modulo $q$. As in Vol. I, \Go{\Here-s-1-171}{\S~179}, we put
\Weq{}{4}{A = \sum\limits^{a}\, r^a, \quad B = \sum\limits^{b}\, r^b}
and have, by formulas (3) there, which were derived without using the law of reciprocity:
\Weq{}{5}{\theta = A, \quad \theta' = B.}

The sign of $\sqrt{\pm q}$ depends on the choice of $r$, but does not matter here. Now by the multinomial theorem
\[A^p \equiv \sum r^{pa}, \quad B^p \equiv \sum r^{pb},\]
so
\[A^p \equiv A, \quad B^p \equiv B, \quad \text{if} \ \left(\frac{p}{q}\right) = +1\]
and
\[A^p \equiv B, \quad B^p \equiv A, \quad \text{if} \ \left(\frac{p}{q}\right) = -1.\]

Since $A$ is not congruent to $B$ when $p$ differs from $q$, we get from this and from 2 \Go{\Here-s-3-93}{of the preceding section}:

3) \emph{The congruence}
\[x^2 \equiv \pm q \pmod{p}\]
\emph{has solutions if and only if $p$ is a quadratic residue modulo $q$.}

And this is the law of reciprocity with its supplementary theorems.

\WSec{3}{95}{Equivalent forms and ideals in the quadratic field.}{Equivalent forms and ideals in the quadratic field.}
If the two ideals [\Go{\Here-e-3-91-16}{\S~91, (16)}]
\Weq{}{1}{\mathfrak{a} = (a,\, a\,\omega), \quad \mathfrak{a}' = (a',\, a'\,\omega')}
are equivalent, there is a number $\eta$ (integral or not) in $\Omega$ for which $\eta\, \mathfrak{a}' = \mathfrak{a}$, and this number $\eta$, up to a factor that is a \emph{numerical unit}
\NFolio{3}{348}, is \emph{determined} by the ideals $\mathfrak{a}$, $\mathfrak{a}'$ themselves. There must therefore be four \emph{rational integers} $\alpha$, $\beta$, $\gamma$, $\delta$ satisfying the condition
\Weq{e-3-95-2}{2}{\begin{aligned}\eta\, a' &= a\,(\alpha - \gamma\,\omega),\\ \eta\, a'\,\omega' &= a\,(-\beta + \delta\,\omega).\end{aligned}}
If for the moment we denote the conjugates of $\eta$, $\omega$, $\omega'$ by $\eta_1$, $\omega_1$, $\omega_1'$, then
\[a'^2\, \eta\, \eta_1
\begin{vmatrix} 1, & \omega' \\ 1, & \omega_1' \end{vmatrix}
= a^2
\begin{vmatrix} \alpha, & -\gamma \\ -\beta, & \delta \end{vmatrix}
\begin{vmatrix} 1, & \omega \\ 1, & \omega_1 \end{vmatrix},\]
so
\[a'^2\, \eta\, \eta_1\,(\omega' - \omega_1') = a^2\,(\alpha\delta - \beta\gamma)\,(\omega - \omega_1),\]
and since by \Go{\Here-e-3-91-12}{\S~91, (12)},
\[a\,(\omega - \omega_1) = a'\,(\omega' - \omega_1') = -\sqrt{\Delta},\]
it follows, if we put
\[\varepsilon = \alpha\delta - \beta\gamma,\]
that
\Weq{}{3}{a\,\varepsilon = a'\,\eta\,\eta_1;}
thus if, as we have already assumed, $a$ and $a'$ are positive and (under the notion of strict equivalence) $\eta\eta_1$ is positive, then $\varepsilon$ is positive as well.

But if we interchange $\mathfrak{a}$ and $\mathfrak{a}'$, $\eta$ becomes $1 : \eta$, and let $\varepsilon'$ be what $\varepsilon$ becomes. Hence we also have
\Weq{}{4}{a'\,\varepsilon' = \frac{a}{\eta\,\eta_1},}
and consequently $\varepsilon \varepsilon' = 1$. But $\varepsilon$ and $\varepsilon'$ are positive rational integers, so $\varepsilon = \varepsilon' = 1$. Thus by \Go{\Here-e-3-95-2}{(2)},
\Weq{e-3-95-5}{5}{\omega' = \frac{-\beta + \delta\,\omega}{\alpha - \gamma\,\omega}, \qquad \omega = \frac{\alpha\,\omega' + \beta}{\gamma\,\omega' + \delta},\Sic{3x647}}
\[\Tight \alpha\delta - \beta\gamma = 1.\]

Now $\omega$ and $\omega'$ are the roots of the two forms
\[(a,\, b,\, c), \quad (a',\, b',\, c') \qquad [\S\,91,\ (13)],\]
and \Go{\Here-e-3-95-5}{(5)} expresses the equivalence of these forms. Thus, in agreement with the general theory (\Go{\Here-s-3-88}{\S~88}), we have the theorem:

5. \emph{The quadratic forms belonging to equivalent ideals are equivalent.}

This shows what the notion of strict equivalence is for: if we were to allow negative values of $N(\eta)$ as well, then $\varepsilon = -1$ would also be possible and the corresponding forms could be \Example{33}\emph{improperly} equivalent.

\NFolio{3}{349}Conversely, let $\varphi = (a, b, c)$, $\varphi' = (a', b', c')$ be two equivalent forms \emph{with positive first coefficients} $a, a'$, and let
\Weq{}{6}{\omega = -\frac{b+\sqrt{\Delta}}{2a}, \quad \omega' = -\frac{b'+\sqrt{\Delta}}{2a'}\,.}
Then there is a linear substitution $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ with determinant $+1$ that takes $(a, b, c)$ into $(a', b', c')$.

Then
\Weq{}{7}{\begin{aligned}
a' &= a\alpha^2 + b\alpha\gamma + c\gamma^2,\\
b' &= 2a\alpha\beta + b(\alpha\delta + \beta\gamma) + 2c\gamma\delta,\\
c' &= a\beta^2 + b\beta\delta + c\delta^2,
\end{aligned}
\Sic{3x648}}
\Weq{e-3-95-8}{8}{\Tight \omega = \frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}, \quad \omega' = \frac{\delta\omega - \beta}{-\gamma\omega + \alpha}\,,}
and a short calculation shows that $\omega$ and $\omega'$ are corresponding roots, that is, roots with the same sign of $\sqrt{\Delta}$.

Thus for the ideals $\mathfrak{a}, \mathfrak{a}'$ belonging to $\varphi$ and $\varphi'$ we get two basis forms:
\[\begin{aligned}
\lambda &= a(x - \omega y),\\
\lambda' &= a'(x' - \omega'y'),
\end{aligned}\]
and by \Go{\Here-e-3-95-8}{(8)}
\[\lambda = \frac{a[(\delta x - \beta y) + (\gamma x - \alpha y)\omega']}{\gamma\omega' + \delta}\,.\]

So if we put
\[x' = \delta x - \beta y, \quad y' = -\gamma x + \alpha y,\]
it follows that
\[\lambda = \frac{a}{a'(\gamma\omega' + \delta)}\,\lambda'.\]
Since $a : a'(\gamma\omega' + \delta)$ is a number in $\Omega$, it follows that $\mathfrak{a}$ and $\mathfrak{a}'$ are equivalent.

We thus have, again in agreement with the general theorem of \Go{\Here-s-3-88}{\S~88}, 4, and at the same time more explicitly:

6. \emph{If $(a, b, c)$ and $(a', b', c')$ are two equivalent forms with positive first coefficients, and $\omega, \omega'$ are corresponding roots of these forms, then the ideals $(a, a\omega)$ and $(a', a'\omega')$ are equivalent.}

With negative discriminant the first coefficients of equivalent forms always have the same sign, and we consider only the forms in which this sign is positive.
\NFolio{3}{350}With positive discriminant every form class has forms with positive first coefficients, and so form classes and ideal classes are in one-to-one correspondence.

A basis of the principal ideal $\eta$ is $(\eta, \eta\theta)$, and
\[\left.\begin{aligned}
\theta &= \frac{\sqrt{\Delta}}{2}, & \theta^2 &= \frac{\Delta}{4}, & \Delta &\equiv 0\\
\theta &= \frac{-1+\sqrt{\Delta}}{2}, & \theta^2 &= \frac{\Delta-1}{4} - \theta, & \Delta &\equiv 1
\end{aligned}\right\} \pmod{4}.\]

If $x, y$ are rational integers and
\[\eta = x + y\theta,\]
then in the two cases this basis is
\[\begin{aligned}
(\alpha_1, \alpha_2) &= \left(x + y\theta,\ \frac{\Delta y}{4} + \theta x\right),\\
&= \left(x + y\theta,\ y\,\frac{\Delta-1}{4} + (x-y)\theta\right),
\end{aligned}\]
and the determinant $A$ of the substitution [\Go{\Here-e-3-87-1}{\S~87, (1)}] is
\[x^2 - \frac{\Delta}{4}y^2, \quad x^2 - xy + \frac{1-\Delta}{4}y^2 = N(\eta).\]

The basis $(\alpha_1, \alpha_2)$ is therefore positive if the norm of $\eta$ is positive (otherwise $\alpha_1$ would have to be interchanged with $\alpha_2$). From the basis form
\[\lambda = \alpha_1 t_1 + \alpha_2 t_2 = \eta(t_1 + \theta t_2)\]
we get
\[N(\lambda) = N(\eta)\,T,\]
and so $T$ is the \Example{61}\emph{principal form}
\Weq{e-3-95-9}{9}{(1,\,0,\,-\tfrac{\Delta}{4}), \quad \left(1,\,-1,\,\frac{+1-\Delta}{4}\right).
\Sic{3x649}}

If $N(\eta)$ were negative, we would have found for $T$ the forms
\[\left(-1,\,0,\,\frac{\Delta}{4}\right), \quad \left(-1,\,+1,\,\frac{-1+\Delta}{4}\right),
\Sic{3x650}\]
and these are equivalent to \Go{\Here-e-3-95-9}{(9)} only if the Pell equation $t^2 - \Delta u^2 = -4$ is solvable.

\UnitStart{c-3-12}{3}{Chapter 12. Orders in the quadratic field.}{Volume III, Chapter 12}
\NextFolio{3}{351}\ChapterHead{Twelfth Chapter.}{Orders in the quadratic field.\footnote{Dedekind introduced the term order into the general theory of algebraic numbers because in the special case of the quadratic field orders correspond to Gauss's orders of quadratic forms. Hilbert uses the term ``ring'' or ``number ring'' for this. Cf. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie (\S~172 of the third edition, \S~170 of the fourth). Dedekind: Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers, Festschrift zur Säkularfeier von Gauss' Geburtstag, Braunschweig 1877. Hilbert: Die Theorie der algebraischen Zahlen, Bericht der Deutschen Mathematischen Vereinigung for 1894/95, chap. IX.}}
\WSec{3}{96}{Discriminants of the orders.}{Discriminants of the orders.}
1. \emph{Definition. If $Q$ is a natural number, the set of all integers of the quadratic field $\Omega$ congruent to a rational number modulo $Q$ is called an order, and $Q$ is \Example{45}called the conductor of this order.}

The order with conductor $Q$ is denoted by $[Q]$. It follows from this definition:

1. \emph{All rational integers belong to every order;}

2. \emph{The sum, difference, and product of two numbers in an order belong to that same order;}

\noindent that is, within the order we can always add, subtract, and multiply, but we cannot in general divide.

The set of all \emph{integers} of the field $\Omega$ is to form an order as well (with conductor 1), the \Example{112}\emph{principal order}, which would accordingly be denoted by $[1]$.

\NFolio{3}{352}If $\Delta$ is the fundamental number of the field $\Omega$, we put, according as $\Delta$ is even or odd,
\Weq{e-3-96-1}{1}{\begin{aligned}
\theta_0 &= \tfrac{1}{2}\sqrt{\Delta}, & &\text{or}\\
\theta_0 &= \frac{-1+\sqrt{\Delta}}{2}\,.
\end{aligned}}

By \Go{\Here-s-3-90}{\S~90}, every integer of the field $\Omega$ can then be written in the form
\Weq{}{2}{\omega = x + y\theta_0,}
where $x$ and $y$ are integers, and this number is congruent to a rational number $a$ modulo $Q$ if and only if $y$ is divisible by $Q$, since
\[\frac{x - a + y\theta_0}{Q}\]
must then be an integer. Thus all the numbers of the order $[Q]$ are included in the form
\[\omega = x + yQ\theta_0,\]
or, in the two cases distinguished in \Go{\Here-e-3-96-1}{(1)}, if we put
\Weq{}{3}{D = Q^2\Delta,}
in the forms
\Weq{e-3-96-4}{4}{\begin{aligned}
&x + y\,\frac{\sqrt{D}}{2}, & &\Delta \text{ even},\\
&x - \frac{Q}{2}y + y\,\frac{\sqrt{D}}{2}, & &\Delta \text{ odd}, D \text{ even},\\
&x - \frac{Q-1}{2}y + y\,\frac{-1+\sqrt{D}}{2}, & &D \text{ odd}.
\end{aligned}
\Sic{3x652}}

So if we put
\Weq{e-3-96-5}{5}{\begin{aligned}
\theta &= \frac{\sqrt{D}}{2}, & D &\equiv 0 \pmod{4}\\
\theta &= \frac{-1+\sqrt{D}}{2}, & D &\equiv 1 \pmod{4}
\end{aligned}}
and replace the arbitrary integers
\[x - \frac{Q}{2}y, \quad x - \frac{Q-1}{2}y\]
in the last two formulas of \Go{\Here-e-3-96-4}{(4)} by $x$, we reach the following result:

\NFolio{3}{353}2. \emph{Theorem. Every number of the order $[Q]$, and only such a number, has the form}
\Weq{e-3-96-6}{6}{\omega = x + y\theta,}
\emph{where $x, y$ are arbitrary rational integers}.

We call the system
\Weq{}{7}{(1, \theta)}
a \emph{basis} of the order $[Q]$.

By substituting \Go{\Here-e-3-96-5}{(5)} we can also write the numbers \Go{\Here-e-3-96-6}{(6)} in the form
\Weq{}{8}{\omega = \dfrac{x + y\sqrt{D}}{2},}
where $x, y$ are integers satisfying the condition
\Weq{}{9}{x^2 - y^2 D \equiv 0 \pmod{4}.}

The number $D$ is a discriminant with associated fundamental discriminant $\Delta$. We call it the \emph{discriminant of the order $[Q]$}.

\WSec{3}{97}{Orders and ideals.}{Orders and ideals.}
Let $\mathfrak{a}$\Sic{3x653} be an ideal of the quadratic field $\Omega$. If all the integers divisible by $\mathfrak{a}$ are divisible by a rational number $m$, then the ideal $\mathfrak{a} = m\mathfrak{m}$ is divisible by $m$; we have
\[N(\mathfrak{a}) = m^2 N(\mathfrak{m}),\]
and the rational number $m N(\mathfrak{m})$, which is less than $N(\mathfrak{a})$, is divisible by $\mathfrak{a}$.

If $m$ is the greatest natural number by which $\mathfrak{a}$ is divisible, we call $m$ \emph{the divisor} of $\mathfrak{a}$. If the divisor is $= 1$, the ideal is called \emph{primary}, otherwise \emph{derived}. We get all the ideals derived from a primary ideal $\mathfrak{m}$ by multiplying $\mathfrak{m}$ by arbitrary natural numbers, and all the ideals derived from a primary ideal are \emph{equivalent} to one another.

3. \emph{Theorem. If $\mathfrak{a}$ is a primary ideal, then the norm of $\mathfrak{a}$ is also the least natural number divisible by $\mathfrak{a}$.}

For if we denote by $a$ the least natural number divisible by $\mathfrak{a}$, the norm of $\mathfrak{a}$ is certainly divisible by $a$. We put
\[N(\mathfrak{a}) = ma,\]
and if $\mathfrak{a}'$ is the conjugate ideal of $\mathfrak{a}$, then, since by Vol. II, \Go{\Here-s-2-147}{\S~164} the norm of an ideal equals the product of the conjugate ideals, we have
\Weq{e-3-97-1}{1}{N(\mathfrak{a}) = \mathfrak{a}\mathfrak{a}' = ma.}

\NFolio{3}{354}Since $a$ is to be divisible by $\mathfrak{a}$, we put
\[a = \mathfrak{a}\mathfrak{m}' = \mathfrak{a}'\mathfrak{m}\]
and get from \Go{\Here-e-3-97-1}{(1)}
\Weq{}{2}{\mathfrak{a} = m\mathfrak{m}.}
Thus $m$ divides the divisor of the ideal $\mathfrak{a}$, and this proves theorem 3, since if $\mathfrak{a}$ is primary its divisor must be $= 1$.

4. \emph{Theorem. If $\mathfrak{m}$ is a primary ideal of the field $\Omega$, then every integer in $\Omega$ is congruent to a rational number modulo $\mathfrak{m}$.}

For in general, by Vol. II, \Go{\Here-s-2-148}{\S~165}, $N(\mathfrak{m})$ is the number of incongruent numbers in $\Omega$ modulo $\mathfrak{m}$. Now if $N(\mathfrak{m}) = a$ is also the least natural number divisible by $\mathfrak{m}$, then the $a$ numbers
\[0, 1, 2, \ldots, a - 1\]
are all incongruent, and all the classes of numbers modulo $\mathfrak{m}$ are represented among them.

Now let $[Q]$ be an order with conductor $Q$ and discriminant $D$, and let $(1, \theta)$ be the basis of this order. Let $\mathfrak{m}$ also be a \emph{primary} ideal coprime to $Q$. Then by theorem 4, there is a rational integer $t$ satisfying the condition
\[\theta + t \equiv 0 \pmod{\mathfrak{m}}.\]
We put
\Weq{e-3-97-3}{3}{\begin{aligned}
t &= \frac{b}{2}, && \text{if } D \equiv 0 \\
t &= \frac{1+b}{2}, && \text{\dito} \quad D \equiv 1
\end{aligned} \pmod{4}}
and get by \Go{\Here-e-3-96-5}{\S~96, (5)},
\Weq{e-3-97-4}{4}{\theta + t = \frac{b + \sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}},}
where $b$ is a rational integer satisfying, by \Go{\Here-e-3-97-3}{(3)}, the condition
\[b \equiv D \pmod{2}.\]
Let also
\Weq{}{5}{N(\mathfrak{m}) = a,}
so that $a$ is the least \emph{natural} number divisible by $\mathfrak{m}$.

Congruence \Go{\Here-e-3-97-4}{(4)} determines the number $b$ only modulo $2a$. For if $b, b'$ are two numbers satisfying condition \Go{\Here-e-3-97-4}{(4)}, then $\frac{1}{2}(b' - b)$ is divisible by $a$.

Further, since
\[N\left(\frac{b + \sqrt{D}}{2}\right) = \frac{b^2 - D}{4}\]
\NFolio{3}{355}is a rational integer divisible by $\mathfrak{m}$, it must be divisible by $a$; if we set it $= ac$, then $c$ is a rational integer and
\Weq{}{6}{D = b^2 - 4ac,}
\Weq{e-3-97-7}{7}{\Tight b^2 \equiv D \pmod{4a},}
and if congruence \Go{\Here-e-3-97-7}{(7)} holds, every number $b'$ congruent to $b$ modulo $2a$ satisfies the same congruence.

From this we conclude:

5. \emph{Theorem. Every primary ideal $\mathfrak{m}$ coprime to $Q$ whose norm is $= a$ gives us, through \Go{\Here-e-3-97-4}{(4)}, one and only one root $b$ of congruence \Go{\Here-e-3-97-7}{(7)}, if by roots we mean not individual numbers but classes of numbers modulo $2a$.}

If $a$ is relatively prime to $Q$, the two numbers
\Weq{e-3-97-8}{8}{a, \quad \frac{b + \sqrt{D}}{2}}
cannot both be divisible by one and the same rational prime $p$; for otherwise
\[\frac{b + \sqrt{D}}{2} - \frac{b - \sqrt{D}}{2} = \sqrt{D}\]
would have to be divisible by $p$, so $D$ would be divisible by $p^2$ and $p$ would have to be a divisor of $Q$, contrary to the assumption.

For an odd $p$ this is evident, but for $p = 2$ we would get
\[b \equiv 0 \pmod{2}, \quad b^2 - D \equiv 0 \pmod{16},\]
and hence
\[D \equiv 0, 4 \pmod{16}.\]
Thus $D/4$ would still be a discriminant, and 2 would have to divide $Q$. This proves:

6. \emph{Theorem. If $a$ is a natural number coprime to $Q$ and $b$ is a root of \Go{\Here-e-3-97-7}{(7)}, we get a definite primary ideal $\mathfrak{m}$ as the greatest common divisor of the two numbers} \Go{\Here-e-3-97-8}{(8)}.

We now prove:

7. \emph{Theorem. Every number $\mu$ of the order $[Q]$ that is divisible by the primary ideal $\mathfrak{m}$ and coprime to $Q$ can be written in the form}
\Weq{e-3-97-9}{9}{\mu = ax + \frac{b + \sqrt{D}}{2} y}
\emph{in one and only one way, with $x, y$ rational integers. If $x, y$ are taken as variables,}
\NFolio{3}{356}\emph{then $\mu$ is called a basis form of the ideal $\mathfrak{m}$ in the order $[Q]$.}

To prove this, note that by \Go{\Here-e-3-97-4}{(4)} every number of the order $[Q]$ has the form
\Weq{e-3-97-10}{10}{\omega = z + \frac{b + \sqrt{D}}{2} y,}
when $y$ and $z$ are rational integers. Now if $\mathfrak{m}$ is primary,
\Weq{e-3-97-11}{11}{N(\mathfrak{m}) = a}
is the least natural number divisible by $\mathfrak{m}$, and so if $\omega$ is to be divisible by $\mathfrak{m}$, $z$ must be divisible by $a$. Thus setting $z = ax$ gives us form \Go{\Here-e-3-97-9}{(9)}. Conversely, it is evident that every number of this form is divisible by $\mathfrak{m}$.

That a number $\mu$ can be represented in this form in only one way follows from the irrationality of $\sqrt{D}$.

The form $\mu$ is therefore called a \emph{basis form of the ideal $\mathfrak{m}$ in the order $Q$}. From it we get a basis form of the same ideal in the field $\Omega$:
\[\lambda = ax + \frac{b' + \sqrt{\Delta}}{2} y,\]
if $b'$ is determined from the congruence
\[b'Q \equiv b \pmod{2a},\]
which is always solvable because $Q$ is relatively prime to $a$, and when $Q$ is even, $b$ is even too.

From \Go{\Here-e-3-97-9}{(9)} we get
\Weq{}{12}{N(\mu) = a(ax^2 + bxy + cy^2).}
We can decompose the number $\mu$ that we get by giving $x, y$ particular values in \Go{\Here-e-3-97-9}{(9)} into ideal factors:
\[\mu = \mathfrak{a}\mathfrak{m},\]
where
\Weq{}{13}{N(\mathfrak{a}) = ax^2 + bxy + cy^2,}
and we have the theorem:

8. \emph{Theorem. If $\mu$ is relatively prime to $Q$, and $x, y$ have no common divisor, then the ideal $\mathfrak{a}$ is primary}.

Here is the proof. Let $p$ be a rational prime dividing $\mathfrak{a}$. Then $\mu$ is divisible by $p$, and it follows first of all that $y$ must be divisible by $p$; for a number $\omega$ of form \Go{\Here-e-3-97-10}{(10)} can be divisible by a prime $p$ not dividing $Q$ only if both $y$ and $z = ax$ are divisible by $p$. Thus, since by assumption $x$ and $y$
\NFolio{3}{357}are relatively prime, $x$ cannot be divisible by $p$, and $a$ must be divisible by $p$.

Write $a = p^k a_1$, where $a_1$ is no longer divisible by $p$, and let $\mathfrak{p}$ denote a prime ideal dividing $p$. Then by \Go{\Here-e-3-97-11}{(11)} $\mathfrak{p}$ must divide $\mathfrak{m}$ or $\mathfrak{m}'$, and since $\mathfrak{m}$ was assumed primary, $\mathfrak{p}$ cannot be $= p$. Thus $N(\mathfrak{p}) = p = \mathfrak{p}\mathfrak{p}'$, and if $\mathfrak{m}$ is divisible by $\mathfrak{p}$, it cannot be divisible by $\mathfrak{p}'$ as well. Consequently $\mathfrak{m}$ is divisible by $\mathfrak{p}^k$. So by the definition of $\mathfrak{m}$ (theorem 6), $\dfrac{b+\sqrt D}{2}$ is also divisible by $\mathfrak{p}^k$, and hence $\dfrac{b+\sqrt D}{2} y$ is divisible by at least $\mathfrak{p}^{k+1}$, while $ax$ and therefore $\mu$ are divisible by exactly $\mathfrak{p}^k$. But on the other hand $\mathfrak{a}\mathfrak{m} = \mu$ is also divisible by at least $\mathfrak{p}^{k+1}$, which is a contradiction. Something similar holds if $p = \mathfrak{p}^2$, so that it divides $\Delta$ (but not $Q$). Consequently no rational prime can divide $\mathfrak{a}$, and $\mathfrak{a}$ is primary.

From what we have proved so far, we can state one more theorem:

9. \emph{Theorem. If}
\[\mu = ax + \frac{b+\sqrt D}{2} y = \mathfrak{m}\mathfrak{a}\]
and
\[\mu' = ax' + \frac{b+\sqrt D}{2} y' = \mathfrak{m}\mathfrak{a}'\]
\emph{are two numbers coprime to $Q$, if neither the pair $x$ and $y$ nor the pair $x'$ and $y'$ has a common divisor, if}
\[N(\mathfrak{a}) = N(\mathfrak{a}') = A,\]
\emph{and if for one and the same number $B$ we have}
\[\begin{aligned}
\frac{B+\sqrt D}{2}&\equiv 0 \pmod{\mathfrak{a}}\\
&\equiv 0 \pmod{\mathfrak{a}'},
\end{aligned}\]
\emph{then the two ideals $\mathfrak{a}$ and $\mathfrak{a}'$ are identical, and the numbers $\mu$, $\mu'$ differ only by a unit factor.}

For $\mathfrak{a}$ and $\mathfrak{a}'$ are both primary by 8 and are defined by 6 as the greatest common divisor of
\[A \text{ and } \frac{B+\sqrt D}{2}.\]

\UnitStart{c-3-13}{3}{Chapter 13. Equivalence with respect to number groups.}{Volume III, Chapter 13}
\NextFolio{3}{358}\ChapterHead{Thirteenth Chapter.}{Equivalence with respect to number groups.}
\WSec{3}{98}{Number groups in the orders.}{Number groups in the orders.}
To explore more closely the relations between quadratic irrational numbers and the orders of quadratic forms, we derive \emph{number groups} from the numbers of the field $\Omega$ along the following lines.

1. We take an arbitrary natural number $Q$, and from the integers in $\Omega$ we first exclude all those that are not coprime to $Q$. From those that are left we also take arbitrary quotients.

We call the integral and fractional numbers $\eta$ we get in this way \emph{prime to $Q$}. Let $O$ denote their set. They form a \emph{group} in that multiplying or dividing two of these numbers always gives a number of the same system.

2. We now do the same with the numbers of the order $[Q]$, that is, we exclude all the numbers of this order that are not relatively prime to $Q$ and also form the quotients of any two of the numbers left. We denote these numbers by $\eta'$ and their set by $O'$, and call them integral and fractional numbers of the order $[Q]$. The numbers $O'$ are all contained in $O$ and likewise form a \emph{group} under multiplication and division. We call them the \emph{group of the order $[Q]$}, or simply an \emph{order group}.

Any number $\eta$ in $O$ can be turned into an integer $\omega$ by multiplying it by a rational integer $n$ \emph{coprime to $Q$}.

If $\eta'$ is a number in $O'$, we can make the denominator rational and find that $n\eta'$ is an integer of the order $[Q]$ and consequently is congruent to a rational number modulo $Q$.

\NFolio{3}{359}Since $n$ is coprime to $Q$, we can set this number $= nr$, where $r$ is a rational number coprime to $Q$. Thus every number $\eta'$ has the property
\Weq{e-3-98-1}{1}{\eta' \equiv r \pmod{Q},}
where $r$ is a rational integer and the congruence is to be understood in the sense $n\eta' \equiv nr$.

Congruences \Go{\Here-e-3-98-1}{(1)} can be multiplied and divided if by $r^{-1}$ we mean the integer satisfying the condition $r \cdot r^{-1} \equiv 1 \pmod{Q}$.

Conversely, an integral or fractional number $\eta'$ satisfying a condition \Go{\Here-e-3-98-1}{(1)} belongs to the group $O'$. For if $n\eta' = \omega \equiv nr$ is a number in $[Q]$, then $\eta' = \omega : n$ is a quotient of two such numbers.

3. Now $O'$ in turn contains a group $O_0$ consisting of all numbers $\eta_0$ satisfying the condition
\Weq{}{2}{\eta_0 \equiv 1 \pmod{Q},}
and multiplying or dividing numbers of $O_0$ likewise gives numbers of $O_0$.

We thus have three kinds of number groups, each contained in the one before it:

1. $O$ \emph{contains all numbers in $\Omega$ that are prime to $Q$.}

2. $O'$ \emph{contains the integral and fractional numbers of the order $[Q]$ that are prime to $Q$.}

3. $O_0$ \emph{contains the classes of numbers in $O'$ that are congruent to unity modulo $Q$.}

The groups $O$, $O'$, $O_0$ are infinite Abelian groups. But if we take a complete system of residues of rational numbers $r_1, r_2, \ldots, r_\mu$ coprime to $Q$, then every number in $O'$ can be written as the product of one of these $r_i$ and a number in $O_0$, so in the terminology used in Vol. II, \Go{\Here-s-2-2}{\S~2}, we can put
\Weq{}{3}{O' = r_1 O_0 + r_2 O_0 + \cdots + r_\mu O_0,}
and $\mu$ is the \emph{index} of the divisor $O_0$ of $O'$\Sic{3x655}:
\Weq{}{4}{\mu = (O', O_0),}
hence a finite number, namely
\Weq{}{5}{\mu = \varphi(Q) = Q\, \prod\left(1 - \frac{1}{q}\right),}
where $\varphi(Q)$ is the usual notation in number theory for the number of classes modulo $Q$ containing
\NFolio{3}{360}numbers coprime to $Q$, and $q$ runs in the product $\prod$ through the distinct primes dividing $Q$.

If we denote by
\[\varrho_1, \varrho_2, \ldots, \varrho_\nu\]
a complete system of representatives of the numbers in $\Omega$ coprime to $Q$, taken modulo $Q$, then likewise
\Weq{}{6}{O = \varrho_1 O_0 +\varrho_2O_0+\cdots+\varrho_\nu O_0,\Sic{3x657}}
and
\Weq{}{7}{\nu = \psi(Q) = (O, O_0)}
is the index of the divisor $O_0$ in $O$.

We determined the number $\psi(Q)$ in Vol. II, \S~168, (3), in general, including the case where $Q$ is replaced by an ideal. Since here $N(Q) = Q^2$, we have
\Weq{e-3-98-8}{8}{\psi(Q) = Q^2\, \prod\left(1 - \frac{1}{N(\mathfrak{q})}\right),}
where $\mathfrak{q}$ runs through the distinct ideal prime divisors of $Q$.

Now (\Go{\Here-s-3-92}{\S~92}) we have
\[\begin{aligned}
&\text{1. } N(\mathfrak{q}) = q, \quad \text{when } (\Delta,q) = 0,\\
&\text{2. } N(\mathfrak{q}) = q, \quad \text{when } (\Delta,q) = +1,\\
&\text{3. } N(\mathfrak{q}) = q^2, \quad \text{when } (\Delta,q) = -1.
\end{aligned}\]

We will denote these three kinds of primes by $q_1$, $q_2$, $q_3$ and note that each prime $q_2$ is the norm of two distinct prime ideals $\mathfrak{q}$\Sic{3x656}. Thus \Go{\Here-e-3-98-8}{(8)} gives
\Weq{}{9}{\psi(Q) = Q^2\, \prod\left(1 - \frac{1}{q_1}\right) \prod\left(1 - \frac{1}{q_2}\right)^2 \prod\left(1 - \frac{1}{q_3^2}\right).}

Now by Vol. II, \Go{\Here-s-2-2}{\S~2} (4), the index of $O'$ in $O$ is
\[j = \frac{\nu}{\mu} = (O, O') = \frac{(O, O_0)}{(O', O_0)} = \frac{\psi(Q)}{\varphi(Q)},\]
and
\[\varphi(Q) = Q\, \prod\left(1 - \frac{1}{q_1}\right) \prod\left(1 - \frac{1}{q_2}\right) \prod\left(1 - \frac{1}{q_3}\right);\]
hence
\[(O, O') = Q\, \prod\left(1 - \frac{1}{q_2}\right) \prod\left(1 + \frac{1}{q_3}\right),\]
for which, by 1, 2, 3, we can also write
\Weq{e-3-98-10}{10}{j = (O, O') = Q\, \prod\left(1 - \frac{(\Delta,q)}{q}\right).}

\NFolio{3}{361}Here the product $\prod$ extends over all the primes $q$ dividing $Q$.

We can therefore choose a system of representatives
\[\sigma_1,\ \sigma_2,\ \dots,\ \sigma_j\]
in $O$ so that
\Weq{}{11}{O = \sigma_1 O' + \sigma_2 O' +\cdots+\sigma_jO'.\Sic{3x658}}

\WSec{3}{99}{Equivalence in the orders.}{Equivalence in the orders.}
10. \emph{Definition. We now call two ideals $\mathfrak{a}$, $\mathfrak{a}'$ equivalent with respect to the order $[Q]$ if}
\Weq{}{1}{\mathfrak{a}' = \eta' \mathfrak{a}}
\emph{and $\eta'$ denotes a number in $O'$. The ideals $\mathfrak{a}$ and $\mathfrak{a}'$ are always assumed coprime to $Q$.}

If we choose a number $\mu = \mathfrak{a}\mathfrak{m}$ in $[Q]$ divisible by $\mathfrak{a}$ so that $\mathfrak{m}$ is a primary ideal, and put $\mu' = \eta'\mu$, then
\Weq{e-3-99-2}{2}{\begin{aligned}\mu&=\mathfrak{m}\mathfrak{a},\\ \mu'&=\mathfrak{m}\mathfrak{a}',\end{aligned}}
and we can also define the equivalence of $\mathfrak{a}$ and $\mathfrak{a}'$ with respect to $[Q]$ by saying \emph{that multiplying $\mathfrak{a}$ and $\mathfrak{a}'$ by one and the same ideal $\mathfrak{m}$ turns them into numbers of the order $[Q]$}.

By \Go{\Here-s-3-97}{\S~97} the ideal $\mathfrak{m}$ determines a family of parallel quadratic forms $(a,b,c)$\footnote{By a family of parallel forms we mean the system
\[(a,\ b+2la,\ c+lb+l^2a)\]
as $l$ runs through all rational integers.}, in which $a$ and $b$ are determined by
\Weq{}{3}{a = N(\mathfrak{m}),\quad \frac{b+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}}.}
Thus, by \Go{\Here-e-3-99-2}{(2)}, this family of forms does not change if $\mathfrak{a}$ is replaced by an equivalent ideal $\mathfrak{a}'$.

But if in \Go{\Here-e-3-99-2}{(2)} we take a different ideal $\mathfrak{m}_1$ in place of $\mathfrak{m}$ and put
\Weq{}{4}{\mu_1 = \mathfrak{m}_1\mathfrak{a},}
then
\[\frac{\mu}{\mu_1} = \frac{\mathfrak{m}}{\mathfrak{m}_1} = \eta\]
is a number in $O'$\Sic{3x660}, so $\mathfrak{m}_1$ is equivalent to $\mathfrak{m}$.

\NFolio{3}{362}So if we put
\Weq{e-3-99-5}{5}{a_1 = N(\mathfrak{m}_1) = \mathfrak{m}_1\mathfrak{m}_1',\quad \frac{b_1+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}_1},}
we get another quadratic form $(a_1,b_1,c_1)$, which we can show is equivalent to $(a,b,c)$.

For short, we put
\[\omega = \frac{b+\sqrt{D}}{2a},\quad \omega_1 = \frac{b_1+\sqrt{D}}{2a_1}\]
and note that
\[\eta a_1 = \eta \mathfrak{m}_1\mathfrak{m}_1' = \mathfrak{m}\mathfrak{m}_1',\]
\[\Tight \eta \omega_1 a_1 = \frac{\mathfrak{m}}{\mathfrak{m}_1}\,\frac{b_1+\sqrt{D}}{2}\]
are numbers in $[Q]$ divisible by $\mathfrak{m}$ [by \Go{\Here-e-3-99-5}{(5)}]. Thus by \Go{\Here-s-3-97}{\S~97}, 7, we can choose rational integers $\alpha$, $\beta$, $\gamma$, $\delta$ so that
\Weq{}{6}{\begin{aligned}\eta a_1&=a(\alpha-\gamma\omega),\\ \eta a_1\omega_1&=a(-\beta+\delta\omega),\end{aligned}}
and we prove just as in \Go{\Here-s-3-95}{\S~95} that
\[\alpha\delta - \beta\gamma = 1\]
must hold, so the two forms
\[(a,b,c),\quad (a_1,b_1,c_1)\]
are equivalent. We thus have:

11. \emph{Theorem. Every ideal class with respect to $[Q]$ represented by an ideal $\mathfrak{a}$ corresponds to a form class $A$ represented by the form $(a,b,c)$, and conversely.}

To get the form class $A$, take a primary ideal $\mathfrak{m}$ of the class $A^{-1}$ reciprocal to $A$ and put $a = N(\mathfrak{m})$, $\frac{b+\sqrt{D}}{2} \equiv 0 \pmod{\mathfrak{m}}$. And conversely, if the form $(a,b,c)$ is given, then the greatest common divisor $\mathfrak{m}$ of
\[a,\quad \frac{b+\sqrt{D}}{2}\]
is an ideal of the class $A^{-1}$.

\WSec{3}{100}{Ideal classes with respect to the orders.}{Ideal classes with respect to the orders.}
The notion of equivalence of ideals and the theorems on class numbers are clearest if
\NFolio{3}{363}, following Vol. II, \Go{\Here-s-2-151}{\S~169}, we represent the ideals by the \emph{functionals} discussed in Vol. II, \Go{\Here-s-2-136}{\S~153} ff., since we can then use the ordinary rules of multiplication and division\footnote{Cf. also the author's paper ``Über Zahlengruppen in algebraischen Körpern'', first communication, Mathematische Annalen 48, 438.}.

\emph{Here, once and for all, we restrict ourselves in the field $\Omega$ to numbers and ideals that are coprime to an arbitrarily chosen rational integer $Q$} (the conductor of an order).

Under this assumption the integral and fractional numbers of the field $\Omega$ form the group previously denoted by $O$. We enlarge this group by adjoining the \emph{functionals} and denote the enlarged \emph{group} by $\overline{O}$. Each element of $\overline{O}$ then corresponds to an integral or fractional ideal, and elements whose quotient is a functional unit correspond to \emph{the same} ideal.

If $\eta$ is a number in $O$ and $\varepsilon$ is any functional unit, then the product $\varepsilon\eta$ corresponds to a \emph{principal ideal}. Accordingly we denote \begin{quote} \emph{by $\overline{E}$ the group of functional units,\\ \dito $E$ \dito \dito \dito numerical units}, \end{quote} and by
\Example{65}\[\overline{E}O\ \text{\emph{the principal class of the functionals}.}\]
If we take a system of representatives
\Weq{}{1}{\varphi_1,\ \varphi_2,\ \dots,\ \varphi_h}
of inequivalent integral functionals in $\Omega$, every integral or fractional functional $\Phi$ can be written in the form
\[\Phi = \varphi_i \overline{\omega},\]
where $\overline{\omega}$ is a functional from $\overline{E}O$, and the ideal classes in $\Omega$ are the cosets of $\overline{E}O$ in $\overline{O}$. Thus the class number $h$ is the index of the divisor $\overline{E}O$ of $\overline{O}$:
\Weq{e-3-100-2}{2}{h = (\overline{O},\ \overline{E}O).\Sic{3x661}}

For the stricter classification, we must restrict $O$ here to numbers of positive norm.

If we now consider the classification of ideals with respect to the order $[Q]$, we must take the group of functionals $\overline{E}O'$ as the \emph{principal class}, and the class number is
\Weq{e-3-100-3}{3}{h' = (\overline{O},\ \overline{E}O').}

\NFolio{3}{364}To derive from this the relation between $h$ and $h'$, we use the general theorems on groups in Vol. II, \Go{\Here-s-2-2}{\S~2}, which we state and supplement as follows:

12. \emph{Theorem. If $A$ is a group and $B$ a divisor of $A$ of finite index $(A,B)$, and if $C$ is a divisor of $B$ of finite index $(B,C)$, then, by} Vol. II, \Go{\Here-s-2-2}{\S~2}, (4),
\Weq{e-3-100-4}{4}{(A,C) = (A,B)(B,C).}

If $A$ is again a group with a divisor $B$ of index $\mu$, we put
\Weq{e-3-100-5}{5}{A = a_1 B + a_2 B + \cdots + a_\mu B,}
where $a_1, a_2, \dots, a_\mu$ is a complete system of representatives of $A$ modulo $B$.

Now let $C$ be a group of elements that can be composed with the elements of $A$ (for example, in our case, simply by multiplication). Then \Go{\Here-e-3-100-5}{(5)} gives
\Weq{}{6}{AC = a_1 BC + a_2 BC + \cdots + a_\mu BC.\Sic{3x662}}

Now the two cosets $a_1BC$, $a_2BC$ can have one and the same element in common only if $a_1a_2^{-1}$ is in $BC$ but not in $B$.

From this we formulate the theorem:

13. \emph{Theorem. If $A$ is a group, $B$ a divisor of $A$ of finite index $(A,B)$, and $C$ a group that can be composed with $A$ and is such that the only elements that $A$ and $BC$ have in common are those of $B$, then}
\Weq{e-3-100-7}{7}{(AC,\ BC) = (A,B).}

The assumption in this theorem can also be expressed in this way:

\emph{$B$ is the intersection of $A$ and $BC$,}

\noindent and it is satisfied, for example, if $C$ is contained in $B$, so that $B = BC$, and also if $C$ has no element in common with $A$.

14. \emph{Theorem. If $A$ is a group composed of the two groups $A'$ and $B$}
\Weq{e-3-100-8}{8}{A = A'B,}
\emph{and $B'$ is the intersection of $A'$ and $B$, then}
\Weq{e-3-100-9}{9}{(A,B) = (A',B'),}
\emph{provided these indices are finite.}

For by \Go{\Here-e-3-100-8}{(8)} each coset $aB$ of $B$ in $A$ contains an element $a'$ of $A'$, so these cosets
\NFolio{3}{365}can also be written as $a'B$, with $a'$ in $A'$. Then if $a_1'B, a_2'B$ are \emph{distinct} cosets of $B$ in $A$, $a_1'B', a_2'B'$ are \emph{distinct} cosets of $B'$ in $A'$, and conversely; for $a_1'a_2'^{-1}$ is in $B'$ if and only if it is also in $B$, and from this we get formula \Go{\Here-e-3-100-9}{(9)}.

We now apply these theorems to expressions \Go{\Here-e-3-100-2}{(2)} and \Go{\Here-e-3-100-3}{(3)} for $h$ and $h'$. By \Go{\Here-e-3-100-4}{(4)},
\Weq{}{10}{(\overline{O}, \overline{E}O') = (\overline{O}, \overline{E}O)(\overline{E}O, \overline{E}O'),}
so
\Weq{e-3-100-11}{11}{h' = h(\overline{E}O, \overline{E}O').}

As above, we now denote by $E$ the group of numerical units in $O$. Then $\overline{E}E = \overline{E}$, since the numerical units are among the functional units, and every \emph{number} in $\overline{E}O'$ is in $EO'$. Thus $EO'$ is the intersection of $O$ and $\overline{E}O'$. If we now apply \Go{\Here-e-3-100-7}{(7)}, putting $O, EO', \overline{E}$ in place of $A, B, C$, then $B$ is the intersection of $A$ and $BC$, and we get
\Weq{e-3-100-12}{12}{(\overline{E}O, \overline{E}O') = (\overline{E}O, \overline{E}EO') = (O, EO').}

Further, by \Go{\Here-e-3-100-4}{(4)},
\Weq{e-3-100-13}{13}{(O, EO')(EO', O') = (O, O'),}
and if we denote by $E'$ the group of numerical units in $O'$, that is, the intersection of $E$ and $O'$, so that $E'O' = O'$, then
\[(EO', O') = (EO', E'O') = (E, E')\]
(by 14)\Sic{3x664}, for $E'$ is the intersection of $E'O'$ and $E$.

So by \Go{\Here-e-3-100-13}{(13)} we have
\[(O, EO')(E, E') = (O, O'),\]
and by \Go{\Here-e-3-100-12}{(12)}
\[(\overline{E}O, \overline{E}O')(E, E') = (O, O'),\]
so that finally, by \Go{\Here-e-3-100-11}{(11)},
\Weq{e-3-100-14}{14}{(E, E')h' = (O, O')h.}

15. \emph{Theorem. Formula \Go{\Here-e-3-100-14}{(14)} holds unchanged if $O'$ is not necessarily the order group but any number group contained in $O$ of finite index $(O, O')$, provided we call two ideals $\mathfrak{a}, \mathfrak{a}'$ equivalent with respect to $O'$ if their quotient $\mathfrak{a}'/\mathfrak{a} = \eta'$ is a number in $O'$.}
\NFolio{3}{366}\emph{If $E'$ is the group of units contained in $O'$, and if $(E, E')$ has a finite value, then the class number $h'$ is finite and is determined by formula \Go{\Here-e-3-100-14}{(14)}\Sic{3x665}.}

If, for example, $O$ is the group of all numbers in $\Omega$ (apart from 0) and $O'$ the group of numbers of positive norm, then, if there are any numbers of negative norm at all, $(O, O') = 2$. If there are then units of negative norm, $(E, E') = 2$ as well. But if all units have positive norm, then $(E, E') = 1$, and we get $h' = h$ in the first case and $h'=2h$\Sic{3x666} in the second.

Equivalence with respect to $O$ is then \emph{ordinary equivalence}, and that with respect to $O'$ is \emph{strict}.

Let us return to the orders $[Q]$ and take $O$ to mean the numbers coprime to $Q$ (if necessary only those of positive norm). We determined $(O, O')$ \Go{\Here-s-3-99}{in the preceding section}.

If the discriminant $D$ and its associated fundamental discriminant $\Delta$ are negative, then in general both $E$ and $E'$ have only the two units $\pm 1$. In the two exceptional cases $\Delta = -3, -4$, there are six units in $E$ in the first case and four in the second, but only two in $E'$ if $Q > 1$. Thus $(E, E') = 1$ in general, $(E, E') = 3$ in the case $\Delta = -3$, and $(E, E') = 2$ in the case $\Delta = -4$. So in these cases, by \Go{\Here-e-3-98-10}{\S~98, (10)}, we have
\Weq{e-3-100-15}{15}{\lambda h' = Q\prod\left(1 - \frac{(\Delta, q)}{q}\right)h,}
where
\Weq{}{16}{\begin{aligned}
\lambda &= 2, & &\text{for } \Delta = -4 \\
\lambda &= 3, & &\text{\dito} \ \Delta = -3 \\
\lambda &= 1, & &\text{\dito} \ \Delta < -4.
\end{aligned}}

This is the relation first derived by Gauss and later confirmed by Dirichlet by a different route.

If, for example, $\Delta \equiv 1 \pmod{4}$ and $Q = 2$, then in Gauss's notation $h$ is the class number for forms of the second kind and $h'$ that for forms of the first kind. We have
\[\begin{aligned}
Q\left(1 - \frac{(\Delta, q)}{2}\right) &= 1, & \Delta &\equiv 1 \pmod{8}, \\
&= 3, & \Delta &\equiv 5 \pmod{8}.
\end{aligned}\]
Thus
\[\begin{aligned}
h' &= h, & \Delta &\equiv 1 \\
&= 3h, & \Delta &\equiv 5
\end{aligned} \pmod{8},\]
and only in the exceptional case $\Delta = -3$ do we get $h' = h$.

\NFolio{3}{367}If $D$ is positive, we still have to determine $(E, E')$.

Let
\Weq{e-3-100-17}{17}{\varepsilon = \frac{t + u\sqrt{\Delta}}{2}\Sic{3x668}}
be the fundamental unit in $O$, and let $\lambda$ be the least positive exponent for which
\[\varepsilon^{\lambda} = \frac{t + u\sqrt{D}}{2}\]
is contained in $O'$. Then $E$ consists of the powers $\pm \varepsilon^{\nu}$, and $E'$ of the powers $\pm \varepsilon^{\lambda\nu}$, and we have
\[(E, E') = \lambda,\]
and formula \Go{\Here-e-3-100-15}{(15)} gives the class number $h'$. In general we cannot determine $\lambda$ any further.

If again $\Delta \equiv 1 \pmod{4}$ and $Q = 2$, then $\lambda = 1$ or $= 3$: it is $= 1$ if $u$ in \Go{\Here-e-3-100-17}{(17)} is even, and $= 3$ if $u$ is odd. The latter can occur only if $\Delta \equiv 5 \pmod{8}$, and hence for $\Delta \equiv 1 \pmod{8}$ we always have $\lambda = 1$, while for $\Delta\equiv5 \pmod{8}$\Sic{3x667} we can have $\lambda$ either $= 1$ or $= 3$.

\UnitStart{c-3-14}{3}{Chapter 14. Composition of forms and ideals.}{Volume III, Chapter 14}
\NextFolio{3}{368}\ChapterHead{Fourteenth Chapter.}{Composition of forms and ideals.}
\WSec{3}{101}{Composition in the orders.}{Composition in the orders.}
Let $\Delta$ be the discriminant of the field, and $D = Q^2\Delta$ the discriminant of the order $[Q]$.

If $T = (a, b, c)$ is a primitive quadratic form of discriminant $D$ with $a$ positive and coprime to $Q$, we can use it to determine a basis form $\lambda$ in $O$ of an ideal $\mathfrak{a}$ coprime to $Q$, as follows:

We put
\Weq{e-3-101-1}{1}{\lambda = a t_1 + \frac{b + \sqrt{D}}{2} t_2,}
with
\Weq{e-3-101-2}{2}{N(\lambda) = a(a t_1^2 + b t_1 t_2 + c t_2^2).}

If we denote by $\mathfrak{a}$ the ideal determined by the functional $\lambda$, that is, the greatest common divisor of
\Weq{}{3}{a, \frac{b + \sqrt{D}}{2},}
then \Go{\Here-e-3-101-2}{(2)} gives
\Weq{}{4}{N(\mathfrak{a}) = a.}

Here $a$ is the least natural number divisible by $\mathfrak{a}$. For if this least number is $a_1$, then $a_1$ must be a divisor of $a$, say $a = a_1 a_2$. Now $a_1, a_2, b$ cannot have a common divisor. First, they cannot all be even, for then we would have $a = 4a'$, $b = 2b'$, $c = c'$, and
\[D = 4(b'^2 - 4a'c),\]
and 2 would have to divide $Q$\Sic{3x670}, contrary to the assumption that $a$ is coprime to $Q$. In the same way an odd common prime divisor of $a_1, b, a_2$ would divide $Q$.

\NFolio{3}{369}So if we put
\[\lambda_1 = a_1 t_1 + \frac{b+\sqrt D}{2}\,t_2,\]
then
\[N(\lambda_1) = a_1 (a_1 t_1^2 + b\,t_1 t_2 + a_2 c\,t_2^2),\]
and $(a_1,\ b,\ a_2 c)$ is primitive as well. Now since $\lambda_1$ is divisible by $\mathfrak{a}$, $a_1$ must be divisible by $N(\mathfrak{a})$, that is, by $a$, and therefore must be $=a$. Thus $\mathfrak{a}$ is primary.

If in \Go{\Here-e-3-101-1}{(1)} we fix $\sqrt D$ once and for all, for example as positive real or positive imaginary, then the linear form $\lambda$ is \emph{uniquely determined} by the quadratic form $T$. We would get the form of the conjugate ideal not by changing the sign of $\sqrt D$ but by changing the sign of $b$.

Let $\mathfrak{a}$ and $\mathfrak{b}$ be any two ideals coprime to the conductor $Q$ of the order $[Q]$, which we will now denote by $O$, and let
\Weq{}{5}{\begin{aligned}
\mu &= \alpha_1 u_1 + \alpha_2 u_2,\\
\nu &= \beta_1 v_1 + \beta_2 v_2
\end{aligned}}
be basis forms of $\mathfrak{a}$ and $\mathfrak{b}$ in $O$. From $\mathfrak{a}$ and $\mathfrak{b}$ we form the product
\[\mathfrak{a}\,\mathfrak{b} = \mathfrak{c}\]
with the basis form in $O$:
\Weq{}{6}{\lambda = \gamma_1 t_1 + \gamma_2 t_2.}

Let the quadratic forms belonging to $\mu$, $\nu$, $\lambda$ be denoted by $U$, $V$, $T$.

1. \emph{We say that $\lambda$ is formed or composed from $\mu$ and $\nu$, and $T$ from $U$ and $V$.}

We put
\Weq{}{7}{\begin{aligned}
T &= (a,\ b,\ c),\\
U &= (a_1,\ b_1,\ c_1),\\
V &= (a_2,\ b_2,\ c_2),
\end{aligned}}
and our problem is solved if $T$ can be derived from $U$ and $V$.

If
\[\begin{array}{lcl}
\mathfrak{a} & \text{equivalent to} & \mathfrak{a}', \\
\mathfrak{b} & \text{\dito}\quad\text{\dito} & \mathfrak{b}',
\end{array}\]
then also
\[\mathfrak{a}\,\mathfrak{b} \quad \text{\dito}\quad\text{\dito} \quad \mathfrak{a}'\mathfrak{b}',\]
and hence
\[\mathfrak{c} \quad \text{\dito}\quad\text{\dito} \quad \mathfrak{c}',\]
so if $U$, $V$ are replaced by equivalent forms $U'$, $V'$, then $T$ is also replaced by an equivalent form $T'$.

\NFolio{3}{370}If we denote the classes in $O$ to which $\mu$, $\nu$, $\lambda$\Sic{3x671} belong by $A$, $B$, $C$, and use the same notation for the classes of the quadratic forms $U$, $V$, $T$, then we also say that $C$ is \emph{composed} from $A$ and $B$, and write symbolically
\Weq{}{8}{C = AB.}

This \Example{85}\emph{composition of the classes} is uniquely determined when any three representatives $U$, $V$, $T$ of them are given, so it is enough to choose $U$, $V$ in their classes in any suitable way.

In every ideal class there are ideals relatively prime to an arbitrary ideal. So we first take $\mathfrak{a}$ in $A$ to be primary but otherwise arbitrary, and then take $\mathfrak{b}$ likewise primary and relatively prime not only to $\mathfrak{a}$ but also to $a_1$. Then $a_1$ and $a_2$ are relatively prime (for the greatest common divisor $d$ of $a_1$ and $a_2$ would be relatively prime to $\mathfrak{b}$, and hence $a_2 : d$ would be divisible by $\mathfrak{b}$). But this gives $d=1$, since $a_2$ was to be the least natural number divisible by $\mathfrak{b}$.

Once $a_1$, $a_2$ have been chosen this way, we can determine $b$ in accordance with the two congruences
\[\begin{aligned}
b &\equiv b_1 \pmod{2 a_1}, \\
&\equiv b_2 \pmod{2 a_2},
\end{aligned}\]
and then
\[b^2 - D = 4\,a_1 a_2 c\]
is divisible by $4 a_1 a_2$. We therefore put
\Weq{}{9}{\begin{aligned}
U &= (a_1,\ b,\ a_2 c), \\
V &= (a_2,\ b,\ a_1 c).
\end{aligned}}

The least rational integer divisible by $\mathfrak{a}\mathfrak{b}$ is $a_1 a_2$, and $\mathfrak{a}\mathfrak{b}$ is the greatest common divisor of
\[a_1 a_2, \quad \frac{b-\sqrt D}{2}.\]
Consequently
\Weq{}{10}{T = (a_1 a_2,\ b,\ c)}
is the form composed from $U$ and $V$, and the linear forms $\lambda$, $\mu$, $\nu$ corresponding to the quadratic forms $T$, $U$, $V$ are
\[\begin{aligned}
\lambda &= a_1 a_2\,t_1 + \frac{b-\sqrt D}{2}\,t_2, \\
\mu &= a_1\,u_1 + \frac{b-\sqrt D}{2}\,u_2, \\
\nu &= a_2\,v_1 + \frac{b-\sqrt D}{2}\,v_2.
\end{aligned}\]

\NFolio{3}{371}From this, taking into account
\[\left(\frac{b-\sqrt D}{2}\right)^2 = -a_1a_2c + b\,\frac{b-\sqrt D}{2},
\Sic{3x672}\]
we get
\Weq{e-3-101-11}{11}{\mu\nu = a_1 a_2 (u_1 v_1 - c\,u_2 v_2) + \frac{b-\sqrt D}{2}\,(a_1 u_1 v_2 + a_2 u_2 v_1 + b\,u_2 v_2).}

So if we make the bilinear substitution
\Weq{e-3-101-12}{12}{\begin{aligned}
t_1 &= u_1 v_1 - c\,u_2 v_2, \\
t_2 &= a_1 u_1 v_2 + a_2 u_2 v_1 + b\,u_2 v_2,
\end{aligned}}
we get
\Weq{}{13}{\lambda = \mu\nu,}
and hence
\Weq{e-3-101-14}{14}{T = UV.}

The requirement that $a_1$ and $a_2$ be relatively prime can sometimes be inconvenient, for example when we compose a form with itself.

Let us therefore drop the assumption that $\mathfrak{a}$ and $\mathfrak{b}$ are relatively prime and that $a_1$ and $a_2$ are relatively prime, but keep the assumption that
\Weq{e-3-101-15}{15}{b^2 - D = 4\,a_1 a_2 c}
is divisible by $4 a_1 a_2$. Then relation \Go{\Here-e-3-101-11}{(11)} still holds, and it follows that $\mathfrak{a}\mathfrak{b}$ is the greatest common divisor of
\[a_1 a_2, \quad a_1\,\frac{b-\sqrt D}{2}, \quad a_2\,\frac{b-\sqrt D}{2}, \quad b\,\frac{b-\sqrt D}{2}\]
(Vol. II, \Go{\Here-s-2-143}{\S~160}, 2). Now if $a_1$, $a_2$, $b$ have no common divisor, we can satisfy the equation $k_1 a_1 + k_2 a_2 + kb = 1$ with rational integers $k$, so $\mathfrak{a}\mathfrak{b}$ is also the greatest common divisor of
\Weq{}{16}{a_1 a_2, \quad \frac{b-\sqrt D}{2}.}

2. \emph{We have to prove that $a_1 a_2$ is the least natural number divisible by $\mathfrak{a}\mathfrak{b}$.}

For if we set this least number $=a$, then $a_1 a_2$ is divisible by $a$, say
\[a_1 a_2 = a\,a'.\]

\NFolio{3}{372}If we form the two forms
\[\begin{aligned}
\lambda &= a_1 a_2\,t_1 + \frac{b-\sqrt D}{2}\,t_2, \\
\lambda' &= a\,t_1 + \frac{b-\sqrt D}{2}\,t_2,
\end{aligned}\]
we get
\[\begin{aligned}
N(\lambda) &= a_1 a_2 (a_1 a_2\,t_1^2 + b\,t_1 t_2 + c\,t_2^2), \\
N(\lambda') &= a (a\,t_1^2 + b\,t_1 t_2 + a'c\,t_2^2).
\end{aligned}\]

The two forms $(a_1 a_2,\ b,\ c)$, $(a,\ b,\ a'c)$ are primitive (because by \Go{\Here-e-3-101-15}{(15)} a common prime divisor of $a_1 a_2$, $b$, $c$ would have to divide $Q$), and for the absolute norm we get
\[\begin{aligned}
N_a(\lambda) &= a_1 a_2 = N(\mathfrak{a}\mathfrak{b}), \\
N_a(\lambda') &= a.
\end{aligned}\]
But since $\lambda'$ is divisible by $\mathfrak{a}\mathfrak{b}$, $a$ must be divisible by $a_1 a_2$, so $a'=1$.

From this it follows:

3. \emph{If $a_1$, $a_2$, $b$ have no common divisor and}
\[D = b^2 - 4\,a_1 a_2 c,\]
\emph{then the form}
\[T = (a_1 a_2,\ b,\ c)\]
\emph{is composed from the two forms}
\[U = (a_1,\ b,\ c\,a_2), \quad V = (a_2,\ b,\ c\,a_1).\]

If we apply this to two opposite forms
\[U = (a,\ b,\ c), \quad V = (c,\ b,\ a),\]
we get
\[T = (ac,\ b,\ 1),\]
which is equivalent to the principal form $\left(1,\ 0,\ \dfrac{-D}{4}\right)$ or $\left(1,\ 1,\ \dfrac{1-D}{4}\right)$.

4. \emph{Composing two opposite classes gives the principal class.}

To compose a class $A$ with itself repeatedly, choose $\mathfrak{a}$ in $A$ relatively prime to $D$ and denote the corresponding form by $(a,\ b,\ c)$. Then $a$ is relatively prime to $b$. For if $d$ were a divisor of $a$ and $b$, $d$ would also be a divisor of $D$, and hence relatively prime to $\mathfrak{a}$. So $a:d$ too would be divisible by $\mathfrak{a}$, which\Sic{3x673}, if $d>1$, contradicts the definition of $a$.

\NFolio{3}{373}But $b$ can be chosen so that
\Weq{e-3-101-17}{17}{b^2 \equiv D \pmod{4a^n}}
holds for an arbitrarily large $n$. For we can change $b$ by any multiple of $2a$. Suppose then that \Go{\Here-e-3-101-17}{(17)} holds for an exponent $n$, and put accordingly
\Weq{e-3-101-18}{18}{b^2 = D + 4a^n c.}
It follows that
\[(b + 2ha^n)^2 - D \equiv 4a^n(c+hb) \pmod{4a^{n+1}},\]
so if we determine $h$ from the congruence $c + hb \equiv 0 \pmod{a}$, we get a value of $b$ satisfying congruence \Go{\Here-e-3-101-17}{(17)} for $n+1$.

Now since $b$ is relatively prime to $a$, it follows from 2 that if $n \geqq m$, then $a^m$ is the least natural number divisible by $\mathfrak{a}^m$, and from this we get the following rule of composition:

5. \emph{If the form $(a, b, a^{n-1}c) = U$\Sic{3x674} satisfies condition \Go{\Here-e-3-101-18}{(18)} and $m \leqq n$, then}
\[U^m = (a^m, b, a^{n-m}c).\]

This brings the classes of quadratic forms of discriminant $D$ together\Sic{3x675} in an \emph{Abelian group} that is \emph{isomorphic to the group of ideal classes}, and at the same time shows how, by choosing suitable representatives, we can actually carry out composition in these groups\footnote{The \emph{identity} in the group of classes is the \emph{principal class}. On the composition of quadratic forms, see Gauss, ``Disquisitiones arithmeticae'', art. 235 ff. Dirichlet, De formarum binariarum secundi gradus compositione (1851), Werke vol. II, p. 105. Dirichlet-Dedekind, Vorlesungen über Zahlentheorie, 4th ed., \S~145 ff. Dedekind, Crelles Journal, vol. 129. H. Weber, Göttinger Nachrichten, February 9, 1907.}.

\WSec{3}{102}{Composition of the orders.}{Composition of the orders.}
An order $O = [Q]$ in the field $\Omega$ is completely determined by its conductor $Q$. Let $O_1$, $O_2$ be two orders with conductors $Q_1$, $Q_2$, and let $Q$ be the greatest common divisor of $Q_1$ and $Q_2$. If $M$ is the least common multiple of $Q_1$ and $Q_2$, then
\Weq{}{1}{Q_1 Q_2 = QM.}

\NFolio{3}{374}6. \emph{We say that the order $O$ belonging to the conductor $Q$ is formed or composed from $O_1$ and $O_2$.}

We write symbolically
\Weq{}{2}{O = O_1 O_2.}

The discriminants of these three orders are
\Weq{}{3}{D = Q^2 \Delta, \quad D_1 = Q_1^2 \Delta, \quad D_2 = Q_2^2 \Delta.}

If $Q_1$ and $Q_2$ are relatively prime, the order composed from the two is the principal order $O_0$.

To carry out the composition of the orders, we can proceed just as in the preceding section. We put
\Weq{}{4}{Q_1 = Qm_1, \quad Q_2 = Qm_2,}
and then $m_1$, $m_2$ are relatively prime to one another.

Let $\mathfrak{a}$ and $\mathfrak{b}$ then denote two ideals relatively prime to $Q_1 Q_2$.

Now if
\[\begin{aligned}
\mathfrak{a}&\ \text{equivalent}\ \mathfrak{a}'&&\ \text{with respect to}\ O_1,\\
\mathfrak{b}&\ \text{\dito}\ \mathfrak{b}'&&\ \text{\dito}\ O_2,
\end{aligned}\]
then
\[\begin{aligned}
\frac{\mathfrak{a}}{\mathfrak{a}'}&=\eta_1\ \text{a number in}\ O_1,\\
\frac{\mathfrak{b}}{\mathfrak{b}'}&=\eta_2\ \text{\dito}\ \text{\dito}\ \text{\dito}\ O_2,
\end{aligned}\]
that is, $\eta_1$ is congruent to a rational number modulo $Q_1$, and $\eta_2$ modulo $Q_2$. Thus both, and hence their product, are congruent to a rational number modulo $Q$ and belong to the order $[Q]$\Sic{3x676}. Accordingly we also have
\[\mathfrak{c} = \mathfrak{a}\mathfrak{b} \ \text{equivalent to} \ \mathfrak{c}' = \mathfrak{a}'\mathfrak{b}' \ \text{with respect to} \ O.\]

Let $a_1$ be the least natural number divisible by $\mathfrak{a}$, and let $\mathfrak{b}$ be relatively prime to $a_1$ (and hence to $\mathfrak{a}$). Then if $a_2$ is the least natural number divisible by $\mathfrak{b}$\Sic{3x677}, $a_1$ and $a_2$ are also relatively prime. Whatever $b_1$, $b_2$ may be, we can then always satisfy the congruences
\[\begin{aligned}
b_1 &\equiv m_1 b \pmod{2a_1},\\
b_2 &\equiv m_2 b \pmod{2a_2}
\end{aligned}\]
and so take the basis forms of $\mathfrak{a}$ and $\mathfrak{b}$ to be of the form
\[\Folio{3}{375}\mu = a_1 u_1 + m_1 \frac{b - \sqrt{D}}{2} u_2,\]
\[\Tight \nu = a_2 v_1 + m_2 \frac{b - \sqrt{D}}{2} v_2,\]
and
\[b^2 - D = 4a_1 a_2 c\]
is divisible by $4a_1 a_2$. Then $a_1 a_2$ is the least natural number divisible by $\mathfrak{a}\mathfrak{b}$, and
\[\lambda = a_1 a_2 t_1 + \frac{b - \sqrt{D}}{2} t_2\]
is a basis form of $\mathfrak{c}$.

Thus composing the corresponding quadratic forms of discriminants $D_1$, $D_2$,
\Weq{}{5}{\begin{aligned} U &= (a_1, m_1 b, m_1^2 a_2 c), \\ V &= (a_2, m_2 b, m_2^2 a_1 c), \end{aligned}}
gives the form $T$ of discriminant $D$:
\Weq{}{6}{T = (a_1 a_2, b, c).}

\UnitStart{c-3-15}{3}{Chapter 15. Genera of the quadratic forms.}{Volume III, Chapter 15}
\NextFolio{3}{376}\ChapterHead{Fifteenth Chapter.}{Genera of the quadratic forms.}
\WSec{3}{103}{Representation of numbers by quadratic forms.}{Representation of numbers by quadratic forms.}
We say that a natural number $m$ is \emph{properly representable} by the primitive form $(a,b,c)$ of discriminant $D$ if there are two relatively prime numbers $x$, $y$ satisfying the equation
\Weq{}{1}{ax^2 + bxy + cy^2 = m,}
and we can find a form $(m,n,l)$ equivalent to $(a,b,c)$ whose discriminant is given by
\Weq{e-3-103-2}{2}{D = n^2 - 4ml.}
If $m$ is representable by the form $(a,b,c)$, it is also representable by every equivalent form, hence by every form of the class $A$ to which $(a,b,c)$ belongs. We then call $m$ representable by the \emph{class $A$}. If $A$, $A'$ are two classes and $m$, $m'$ are relatively prime numbers properly representable by these classes\Sic{3x678}, then the product $mm'$ is properly representable by the composed class $AA'$. This follows from the compositions of forms in \Go{\Here-e-3-101-12}{(12)}, \Go{\Here-e-3-101-14}{(14), \S~101}.

From \Go{\Here-e-3-103-2}{(2)} we got
\Weq{e-3-103-3}{3}{n^2 \equiv D \pmod{4m}.}

If $(m,n,l)$ is imprimitive, $D$ cannot be a fundamental discriminant. As before, we denote the associated fundamental discriminant of $D$ by $\Delta$ and put
\[D = Q^2 \Delta,\]
and the greatest common divisor of $m$, $n$, $l$ divides $Q^2$. So in what follows we assume that $m$ \emph{is relatively prime to $Q$}, and we can then be sure that the \emph{form $(m,n,l)$ determined by \Go{\Here-e-3-103-2}{(2)} is primitive}.

\NFolio{3}{377}Conversely, if congruence \Go{\Here-e-3-103-3}{(3)} holds, we can put $D = n^2 - 4\,ml$ and get a form of discriminant $D$, $(m, n, l)$, by which $m$ is properly representable.

1. \emph{The necessary and sufficient condition for a number $m$ coprime to $Q$ to be properly representable by a form of discriminant $D$ is therefore that the congruence}
\Weq{e-3-103-4}{4}{x^2 \equiv D \pmod{4m}}
\emph{be solvable.}

From a form $(a,b,c)$ we get a family of \emph{equivalent forms}:
\Weq{e-3-103-5}{5}{(a,\ b+2\lambda a,\ C),}
where $\lambda$ is an arbitrary integer and $C$ is determined by the equation
\[D = (b+2\lambda a)^2 - 4aC,\]
and comes to $a\lambda^2+b\lambda+c$. The system \Go{\Here-e-3-103-5}{(5)} is called a \emph{family of parallel forms}.

If congruence \Go{\Here-e-3-103-4}{(4)} holds, then so does
\[(x+2\lambda m)^2 \equiv D \pmod{4m},\]
and we will treat the whole family of roots of \Go{\Here-e-3-103-4}{(4)} that are congruent modulo $2m$ as \emph{one root}. The number of roots of \Go{\Here-e-3-103-4}{(4)} in this sense is certainly finite, and we denote it by $\psi(D,m)$.

2. \emph{Each root of \Go{\Here-e-3-103-4}{(4)} gives rise to a family of parallel forms by which the number $m$ is properly representable.}

The number $\psi(D,m)$ is easy to determine. First, if $m'$, $m''$ are relatively prime, then
\Weq{e-3-103-6}{6}{\psi(D,m')\,\psi(D,m'') = \psi(D,m'm'').\Sic{3x679}}

For if
\Weq{e-3-103-7}{7}{x'^2 \equiv D \pmod{4m'}, \quad x''^2 \equiv D \pmod{4m''},}
and
\Weq{e-3-103-8}{8}{\begin{aligned} x &\equiv x' \pmod{2m'}, \\ &\equiv x'' \pmod{2m''}, \end{aligned}}
then $(x^2-D):4$ is divisible by $m'$ and by $m''$, and hence by $m'm''$, so congruence
\Weq{e-3-103-9}{9}{x^2 \equiv D \pmod{4m'm''}}
holds. Conversely, each root of congruence \Go{\Here-e-3-103-9}{(9)} gives one root of each of the two congruences \Go{\Here-e-3-103-7}{(7)}. Thus we get all
\NFolio{3}{378}the roots of \Go{\Here-e-3-103-9}{(9)}, and only those, by combining the roots $x'$, $x''$ of \Go{\Here-e-3-103-7}{(7)} in pairs in \Go{\Here-e-3-103-8}{(8)}, and \Go{\Here-e-3-103-6}{(6)} follows.

By \Go{\Here-e-3-103-6}{(6)} we need only determine the function $\psi(D,m)$ when $m=q^k$ is a power of a prime $q$ not dividing $Q$. We use the symbol $(D,n)$ in the sense explained in \Go{\Here-s-3-85}{\S~85} and distinguish three cases:

1) If $q$ divides $\Delta$, then $(D,q)=0$, and congruence \Go{\Here-e-3-103-3}{(3)} has a solution only when $k=1$: namely, according as $D$ is even or odd, we have $x\equiv 0$ or $\equiv q \pmod{2q}$. It has no solution when $k>1$, and this holds also for $q=2$. For in this case $Q$ would have to be odd and $\Delta$ divisible by 4, so $x$ would be even. But the congruence
\[\left(\frac{x}{2}\right)^2 \equiv Q^2\,\frac{\Delta}{4} \pmod{2^k}\]
is solvable only for $k=1$, since $\Delta:4$ is not a discriminant.

2) If $(D,q)=-1$, then congruence \Go{\Here-e-3-103-3}{(3)} is not solvable, because $D$ is a quadratic nonresidue modulo $q$ or (for $q=2$) modulo 8.

3) If $(D,q)=+1$, then $D$ is a quadratic residue modulo $q$ (or modulo 8), and the congruence
\[x^2 \equiv D \quad \operatorname{mod}\ 4q^k\]
has \emph{two roots}, as we know from number theory.

We summarize these results as follows:
\[\begin{array}{rcll}
\text{If }1) & (D,q)=0, & \text{then} & \psi(D,q)=1,\quad\psi(D,q^k)=0\quad(k>1),\\[0.4em]
\begin{array}{r}\text{\dito\ }2)\\[0.3em]\text{\dito\ }3)\end{array}
& \begin{array}{l}(D,q)=-1,\\[0.3em](D,q)=+1,\end{array}
& \begin{array}{c}\text{\dito\ \dito}\\[0.3em]\text{\dito\ \dito}\end{array}
& \left.\begin{array}{l}\psi(D,q^k)=0\\[0.3em]\psi(D,q^k)=2\end{array}\right\}\quad(k\geqq 1),
\end{array}\]
to which we add
\[\psi(D,1)=1.\]

By \Go{\Here-e-3-103-6}{(6)}, therefore,\Sic{3x681} $\psi(D,m)$ is always zero if $m$ has a prime divisor for which $(D,q)=-1$, or if a prime factor of $D$ divides $m$ more than once.

In the other cases $\psi(D,m)$\Sic{3x680} is a power of 2 whose exponent is the number of primes dividing $m$ but not $D$.

Between the symbols $\psi(D,m)$ and $(D,m)$ there is the following general relation, still under the assumption that $m$ is relatively prime to $Q$:

\NFolio{3}{379}Let $\varepsilon$ run through all the divisors of $m$ (including 1 and $m$), and $e^2$ through all the square divisors of $m$. Then
\Weq{e-3-103-10}{10}{\sum\limits^{e^2}\ \psi\!\left(D,\frac{m}{e^2}\right) = \sum\limits^{\varepsilon}\ (D,\varepsilon).}

If this relation holds for two numbers $m'$, $m''$ with no common divisor, then it holds for $m=m'm''$. For if $e'$, $\varepsilon'$ and $e''$, $\varepsilon''$ have the same meaning for $m'$ and $m''$ as $e$, $\varepsilon$ have for $m$, then $\varepsilon=\varepsilon'\varepsilon''$ give the divisors and $e^2=e'^2e''^2$ the square divisors of $m=m'm''$. But by \Go{\Here-e-3-103-6}{(6)} and \Go{\Here-e-3-85-8}{\S~85, (8)},
\[\sum\limits^{e'^2}\ \sum\limits^{e''^2}\ \psi\!\left(D,\frac{m'}{e'^2}\right)\psi\!\left(D,\frac{m''}{e''^2}\right) = \sum\limits^{e^2}\ \psi\!\left(D,\frac{m}{e^2}\right),\]
\[\Tight \sum\limits^{\varepsilon'}\ \sum\limits^{\varepsilon''}\ (D,\varepsilon')(D,\varepsilon'') = \sum(D,\varepsilon).\]

So we need only prove relation \Go{\Here-e-3-103-10}{(10)} on the assumption that $m=q^k$ is a prime power.

But under this assumption we have
\[\begin{aligned}
\frac{m}{e^2}&=q^{k-2s}, & 0&\leqq s \leqq \frac{k}{2},\\
\varepsilon&=q^s, & s&=0,1,2,\dots,k.
\end{aligned}
\Sic{3x682}\]

Now if
\[\begin{aligned}
&1. & (D,q)&=0, & &\text{then} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= 1,\\
&2. & (D,q)&=-1, & &\text{\dito} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= 1\ (k\ \text{even}),\\
& & & & & & &= 0\ (k\ \text{odd}),\\
&3. & (D,q)&=1, & &\text{\dito} & \sum\limits^{s}\ \psi(D,q^{k-2s}) &= k+1,
\end{aligned}\]
then in the three cases the sum
\[\sum\limits_{0,\,k}^{s}\ (D,q^s)\]
has the same value. For in case 1, only the term corresponding to $s=0$ has the value 1; the others vanish. In case 2, the terms corresponding to even $s$ have the value $+1$, the others the value $-1$, and in case 3, all the $k+1$ terms have the value $+1$.

This proves relation \Go{\Here-e-3-103-10}{(10)} in general.

\NextFolio{3}{380}\WSec{3}{104}{Characters and genera of quadratic forms.}{Characters and genera of quadratic forms.}
By a fundamental divisor $\delta$ of a discriminant $D$ we mean the following (\Go{\Here-s-3-84}{\S~84}):

1. \emph{$\delta$ is a fundamental discriminant dividing $D$.}

2. \emph{The quotient $D:\delta = D_1$ is itself still a discriminant.}

An odd fundamental divisor cannot contain any prime factors other than those dividing $D$, and cannot contain any of them more than once; on the other hand, any product of distinct odd primes dividing $D$, given the sign that makes $\delta \equiv 1 \pmod{4}$, is always a fundamental divisor.

The following also occur among the fundamental divisors:
\Weq{e-3-104-1}{1}{\begin{aligned}
&-4, \text{ if } D \equiv 0,\ -4 \pmod{16}, \\
&+8, \text{ \dito{} } D \equiv 0,\ 8 \pmod{32}, \\
&-8, \text{ \dito{} } D \equiv 0,\ -8 \pmod{32}.
\end{aligned}}

Thus if we denote the odd fundamental divisors by $\delta_1$, all the fundamental divisors $\delta$ are as follows:
\[\begin{aligned}
1)\ & \delta = \delta_1, & D &\equiv\ \ \ 1 \pmod{4}, \\
& & &\equiv\ \ \ 4 \pmod{16}, \\
2)\ & \delta = \delta_1,\ -4\delta_1, & D &\equiv -4 \pmod{16}, \\
& & &\equiv\ 16 \pmod{32}, \\
3)\ & \delta = \delta_1,\ \phantom{+}8\delta_1, & D &\equiv\ \ \ 8 \pmod{32}, \\
4)\ & \delta = \delta_1,\ -8\delta_1, & D &\equiv -8 \pmod{32}, \\
5)\ & \delta = \delta_1,\ -4\delta_1, & D &\equiv\ \ \ 0 \pmod{32}. \\
& \ \ \ \ 8\delta_1,\ -8\delta_1. & &
\end{aligned}\]

The number of fundamental divisors (counting 1 as a fundamental divisor) is therefore always a power of 2.

3. \emph{If we set it equal to $2^\lambda$, then in cases 1), 2), 3), 4), $\lambda$ equals the number of distinct primes dividing $D$, in case 1) of the odd ones\Sic{3x683}, and in case 5) it is one greater.}

The fundamental divisors of $D$ can be made into an \emph{Abelian group} by means of a symbolic multiplication.

For if $\delta_1$, $\delta_2$ are two fundamental divisors of $D$, the product $\delta_1\delta_2$ is also a discriminant, but not always a fundamental discriminant. We denote the \emph{associated fundamental discriminant} of $\delta_1\delta_2$ by $\delta$ and put, symbolically,
\Weq{e-3-104-2}{2}{\delta = \delta_1\delta_2.}

\NFolio{3}{381}If $\delta_1$, $\delta_2$ have no common divisor, this symbolic multiplication is ordinary multiplication. But if they have a common divisor, we still have to discard a square factor from the actual product $\delta_1\delta_2$. If we put $\delta_1 = \delta_2$ in \Go{\Here-e-3-104-2}{(2)}, then $\delta = 1$, that is, each element of the group of the $\delta$ is its own reciprocal, and together with \Go{\Here-e-3-104-2}{(2)} we also have
\Weq{}{3}{\delta_1 = \delta\delta_2.}

The elements of this group can be written in terms of a basis as follows (Vol. II, \Go{\Here-s-2-9}{\S~11}):
\Weq{e-3-104-4}{4}{\delta = \delta_1^{\varepsilon_1}\delta_2^{\varepsilon_2}\dots\delta_\lambda^{\varepsilon_\lambda},}
where $\varepsilon_1,\Br  \varepsilon_2,\Br  \dots\Br  \varepsilon_\lambda$ take the values 0 or 1, and $\lambda$ has the meaning given above. In case 1), $\delta_1,\Br  \delta_2,\Br  \dots \delta_\lambda$ are the odd prime discriminants $\pm p$ dividing $D$; in case 2) we add $-4$, in case 3) $8$, in case 4) $-8$, and in case 5) $8$ and $-8$ (or $-4$ and $8$ or $-4$ and $-8$).

We now use the \Example{145}fundamental divisors to define the \emph{characters} of primitive quadratic forms.

In a form class $A$ we choose a representative $(a,b,c)$ with $a$ positive and relatively prime to $D$. If a number $m$ coprime to $D$ is then representable by $A$, we have
\[m = ax^2 + bxy + cy^2,\]
\Weq{e-3-104-5}{5}{\Tight 4am = (2ax + by)^2 - Dy^2.}

Now let $\delta$ be a fundamental divisor of $D$ and let $m$ be \emph{relatively prime to} $\delta$. Then, first for an odd $\delta$, we have by \Go{\Here-e-3-85-14}{\S~85, (14)}, \Go{\Here-e-3-85-16}{(16)},
\Weq{e-3-104-6}{6}{(\delta, m) = (\delta, a).}

But this relation also holds for $\delta = -4\delta_1,\Br  +8\delta_1,\Br  -8\delta_1$. For in these cases $a$ and $m$ are odd, and by \Go{\Here-e-3-104-1}{(1)} and \Go{\Here-e-3-104-5}{(5)},
\[\begin{aligned}
\delta &= -4\delta_1, & D &\equiv 0, -4 \pmod{16}, & am &\equiv 1 \pmod{4}, \\
\delta &= 8\delta_1, & D &\equiv 0, 8 \pmod{32}, & am &\equiv \pm 1 \pmod{8}, \\
\delta &= -8\delta_1, & D &\equiv 0, -8 \pmod{32}, & am &\equiv 1, 3 \pmod{8},
\end{aligned}\]
from which, by \Go{\Here-s-3-85}{\S~85}, we get equation \Go{\Here-e-3-104-6}{(6)} for these cases as well. It is thus proved in general.

4. \emph{The value of the symbol $(\delta, m)$ therefore depends not on the number $m$ but only on the form class $A$ by which $m$ is representable. It is called the character of this class belonging to the fundamental divisor $\delta$ and is denoted by $\chi(\delta, A)$.}

\NFolio{3}{382}First, for any class $A$ and arbitrary fundamental divisors $\delta, \delta_1, \delta_2$, we have
\Weq{}{7}{\chi(1, A) = 1,}
\Weq{e-3-104-8}{8}{\Tight \chi(\delta_1, A)\chi(\delta_2, A) = \chi(\delta_1\delta_2, A),}
\Weq{}{9}{\Tight \chi(\delta, A_0) = 1,}
where $\delta_1\delta_2$ is the symbolic product defined above and $A_0$ denotes the principal class, by which the number 1 is representable.

If for a class $A$ the characters $\chi(\delta_1, A)$, $\chi(\delta_2, A)$, $\dots$ $\chi(\delta_\lambda, A)$ are given, then by \Go{\Here-e-3-104-4}{(4)} and \Go{\Here-e-3-104-8}{(8)} \emph{all} the $\chi(\delta, A)$ are determined. But each of these characters can be $= +1$ or $= -1$, so we get $2^\lambda$ possible assignments of characters. These are not independent of one another, however.

For \Go{\Here-e-3-104-5}{(5)} gives
\[Dy^2 \equiv (2ax + by)^2 \pmod{4m},\]
and from this, assuming $m$ relatively prime to $a$ and hence to $y$, we get
\[(Dy^2, m) = (\Delta, m) = 1.\]
It follows that for every class $A$ we have
\Weq{e-3-104-10}{10}{\chi(\Delta, A) = +1.}

Now to each fundamental divisor $\delta$ we can assign a definite \emph{complementary} fundamental divisor $\delta'$ different from $\delta$, such that in the sense of symbolic multiplication
\Weq{}{11}{\delta\delta' = \Delta.}
The complement of $\delta'$ is again $\delta$, and any prime divisor common to $\delta$ and $\delta'$ must divide $Q$.

By \Go{\Here-e-3-104-10}{(10)} it follows that for every class $A$ we have
\Weq{e-3-104-12}{12}{\chi(\delta, A) = \chi(\delta', A),}
so the number of possible assignments of the $\chi(\delta, A)$ is now only $2^{\lambda-1}$.

We put into \Example{53}\emph{one genus (Geschlecht)} all the form classes $A$ for which all the characters $\chi(\delta, A)$ agree, and arrive at the result:

5. \emph{The number of genera that exist is at most $2^{\lambda-1}$.}

Whether the number of genera really is that large is a deeper question, to which we will return later.

\NFolio{3}{383}If the class $A$ is composed from the classes $A'$, $A''$, then symbolically
\[A = A'A''.\]

Let $m'$, $m''$ be representable by the classes $A'$, $A''$, and let us take $m'$, $m''$ relatively prime. Then $m = m'm''$ is representable by $A$ (\Go{\Here-s-3-103}{\S~103}), and from this we get the formula for the characters:
\Weq{e-3-104-13}{13}{\chi(\delta, A'A'') = \chi(\delta, A')\chi(\delta, A'').}

By 4, the symbol\Sic{3x685} $\chi(\delta, A)$ is determined by any number $m$ coprime to $\delta$ and properly representable by $A$, so we define the characters of these numbers $m$ by
\Weq{}{14}{\chi(\delta, m) = \chi(\delta, A).}

But it is convenient to dispense with the assumption that $m$ is relatively prime to $\delta$, and we can do so as follows. We will keep the assumption that $m$ is relatively prime to $Q$.

If $m$ is properly representable by the class $A$, we can find in $A$ a representative
\Weq{}{15}{\varphi = (m, B, C).}
We split $m$ into two factors
\Weq{}{16}{m = nn',}
so that $n$ and $n'$ are relatively prime to one another, $n$ is relatively prime to $\delta$, and $n'$ is relatively prime to $\delta'$.

This is always possible, usually in several ways, since by assumption $m$ is relatively prime to $Q$, and so $m$, $\delta$, $\delta'$ have no common divisor. For example, include in $n$ the primes dividing $\delta'$ to as high a power as they occur in $m$, and also the remaining prime powers relatively prime to $\delta$.

Then the form $\varphi$ is composed from the two forms
\[(n, B, Cn') \qquad (n', B, Cn),\]
whose characters, by \Go{\Here-e-3-104-12}{(12)} and 4, are determined by
\[(\delta, n), \quad (\delta',\ n'),\]
so by \Go{\Here-e-3-104-13}{(13)}
\Weq{}{17}{\chi(\delta, A) = (\delta, n)(\delta', n').}

But we can also drop the requirement that $m$ be properly representable by $A$: a common divisor of $x, y$ (relatively prime to $Q$) gives a
\NFolio{3}{384}square divisor of $m$, which we again split into two relatively prime square factors. We take one with $n$ and the other with $n'$, and this leaves $(\delta, n)$ and $(\delta', n')$ unchanged.

We can thus determine a character $\chi(\delta, n)$ of any number coprime to $Q$ as follows.

Put
\Weq{e-3-104-18}{18}{n = \varepsilon n'}
and let $\varepsilon$ mean the product of the powers occurring in $n$ of the primes that also divide $\delta$. Then $\varepsilon$ is relatively prime to $\delta'$ and $n'$ is relatively prime to $\delta$, and we put
\Weq{e-3-104-19}{19}{\chi(\delta, n) = (\delta', \varepsilon)(\delta, n'),}
which determines $\chi(\delta, n)$ uniquely and always gives a nonzero value. If $(a, b, c)$ is a representative of the class $A$, then
\Weq{}{20}{\chi(\delta, ax^2 + bxy + cy^2) = \chi(\delta, A),}
where $x, y$ are arbitrary integers, with or without a common divisor, for which $ax^2 + bxy + cy^2$ is coprime to $Q$.

There are several theorems about the symbol $\chi(\delta, n)$ as defined in this way that we still have to derive.

6. \emph{If $n_1$ and $n_2$ are any two numbers coprime to $Q$, then}
\Weq{e-3-104-21}{21}{\chi(\delta, n_1)\chi(\delta, n_2) = \chi(\delta, n_1n_2).}

For if by \Go{\Here-e-3-104-18}{(18)} we put
\[n_1 = \varepsilon_1 n_1', \quad n_2 = \varepsilon_2 n_2',\]
then
\[n_1 n_2 = \varepsilon_1 \varepsilon_2 n_1' n_2',\]
which becomes \Go{\Here-e-3-104-18}{(18)} if we put $n = n_1n_2$, $\varepsilon = \varepsilon_1\varepsilon_2$, $n' = n_1'n_2'$. Thus \Go{\Here-e-3-104-21}{(21)} follows from \Go{\Here-e-3-85-8}{\S~85 (8)}\Sic{3x686}.

7. \emph{If we let $e$ run through the divisors of $n$ and put $n = ee'$, then}
\Weq{e-3-104-22}{22}{\chi(\delta, n)\sum\limits^{e}(D, e) = \sum\limits^{e}(\delta, e)(\delta', e').}

If formula \Go{\Here-e-3-104-22}{(22)} holds for $n = n_1$ and $n = n_2$, then under the assumption that $n_1, n_2$ are relatively prime it also holds for $n = n_1n_2$ [by \Go{\Here-e-3-104-21}{(21)}]. So it need only be proved for a prime power $n = p^k$ if $p$ does not
\NFolio{3}{385}divide $Q$. But in this case $(D, p^s) = (\Delta, p^s)$ [\Go{\Here-e-3-85-9}{\S~85 (9)}], and so we have to prove
\[\chi(\delta, p^k) \sum\limits_{0,\,k}^{s} (\Delta, p^s) = \sum\limits_{0,\,k}^{s} (\delta, p^s)(\delta', p^{k-s}).\]

Now if $p$ does not divide $\delta$, then
\[\chi(\delta, p^k) = (\delta, p^k),\]
and if we multiply every term under the summation sign on the right by $(\delta, p^{k-s})^2 = 1$, we get, in agreement with the left-hand side,
\[(\delta, p^k) \sum\limits^{s} (\Delta, p^{k-s}).\]

But if $p$ divides $\delta$ and hence does not divide $\delta'$, then $\chi(\delta, p^k)$ $= (\delta', p^k)$. Thus if we multiply similarly by $(\delta', p^s)^2$, we get the same result, which proves \Go{\Here-e-3-104-22}{(22)}.

8. \emph{If $\chi(\delta, n)$ differs from $\chi(\delta', n)$, then}
\Weq{}{23}{\sum(D, e) = 0, \quad \sum(\delta, e)(\delta', e') = 0.\Sic{3x687}}

For since neither sum changes when $\delta$ and $\delta'$ are interchanged, this follows from \Go{\Here-e-3-104-22}{(22)}.

9. \emph{If $\delta_1, \delta_2$ are two fundamental divisors of $D$ and $\delta_1\delta_2$ is their symbolic product, then}
\Weq{e-3-104-24}{24}{\chi(\delta_1, n)\, \chi(\delta_2, n) = \chi(\delta_1\delta_2, n).}

By \Go{\Here-e-3-104-21}{(21)} this formula need only be proved when $n$ is a prime.

But symbolically we have
\[(\delta_1\delta_2)' = \delta_1'\delta_2 = \delta_1\delta_2',\]
so \Go{\Here-e-3-104-24}{(24)} follows readily from definition \Go{\Here-e-3-104-19}{(19)}.

\WSec{3}{105}{Application of the Legendre symbol.}{Application of the Legendre symbol.}
If we wish to use the more familiar notation of Legendre and Jacobi, things take the following form. If $l$ denotes an odd prime and $a$ is a number not divisible by $l$, then in Legendre's notation
\Weq{}{1}{\left(\frac{a}{l}\right) = +1,}
\emph{if $a$ is a quadratic residue} modulo $l$,
\[\left(\frac{a}{l}\right) = -1,\]
\NFolio{3}{386}\emph{if $a$ is a quadratic nonresidue} modulo $l$, and by the extended definition of the symbol introduced by Jacobi we have
\Weq{}{2}{\left(\frac{a}{l\,l'\,l''\dots}\right) = \left(\frac{a}{l}\right)\left(\frac{a}{l'}\right)\left(\frac{a}{l''}\right)\cdots.}

Further, if $a$ is odd, then
\Weq{}{3}{\left(\frac{-1}{a}\right) = (-1)^{\frac{a-1}{2}}, \quad \left(\frac{2}{a}\right) = (-1)^{\frac{a^2-1}{8}},\Sic{3x688}}
and from this, if $a, b, \dots$ are relatively prime to $m$,
\Weq{}{4}{\left(\frac{a}{m}\right)\left(\frac{b}{m}\right)\cdots = \left(\frac{ab\dots}{m}\right).}
If $D$ is a discriminant and $a$ is a number coprime to $2D$ that is properly representable by a form $\varphi$ of discriminant $D$, and if $l$ is an odd prime dividing $D$, then the value of the symbol $\left(\frac{a}{l}\right)$ depends not on the particular number $a$ but only on the form class $A$ to which $\varphi$ belongs. The same holds for
\Weq{}{5}{\begin{gathered}
\left(\frac{-1}{a}\right) \quad \text{for} \quad D \equiv 0,-4 \pmod{16},\\
\left.\begin{aligned}
\left(\frac{2}{a}\right)& \quad D \equiv 0,8\\
\left(\frac{-2}{a}\right)& \quad D \equiv 0,-8
\end{aligned}\right\} \pmod{32}.
\end{gathered}
\Sic{3x689}}

The characters of the form classes can be built up from these.

In a later application we will have to pay particular attention to the case where $D$ is divisible by 4. We therefore put
\Weq{}{6}{D = -4m\footnotemark{},}
\footnotetext{In Gauss's notation: forms of the first kind with \emph{determinant} $-m$.} and in this case, if $l, l', \dots$ are the distinct odd primes dividing $m$, we get the following characters:
\Weq{e-3-105-7}{7}{\Folio{3}{387}\begin{aligned}
&\left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 3 \pmod{4}, \\
&\left(\frac{-1}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 1 \pmod{4}, \\
& && m \equiv 4 \pmod{8}, \\
&\left(\frac{2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 6 \pmod{8}, \\
&\left(\frac{-2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 2 \pmod{8}, \\
&\left(\frac{-1}{a}\right),\ \left(\frac{2}{a}\right),\ \left(\frac{a}{l}\right),\ \left(\frac{a}{l'}\right), \dots && m \equiv 0 \pmod{8}.
\end{aligned}}

The number of these fundamental characters is, as we see, equal to the number $\lambda$ specified more precisely in \Go{\Here-s-3-104}{\S~104}, 3, and the number of combinations of signs is $2^\lambda$.

The dependence among these characters can be expressed as follows.

If
\[m = n^2 m', \quad D = Q^2\Delta = -4n^2m'\]
and $n^2$ is the greatest square dividing $m$, then
\Weq{}{8}{\begin{aligned}
&\Delta = -m', && \text{if } m' \equiv 3 \pmod{4}, \\
&\Delta = -4m' && \text{\dito}\quad m' \equiv 1, 2 \pmod{4}.
\end{aligned}
\Sic{3x690}}
In the first case $m'$ is odd and not equal to 1, so it equals one of the primes $l$ or a product of several of them, and from
\[\left(\frac{\Delta}{a}\right) = \left(\frac{-m'}{a}\right) = \left(\frac{a}{m'}\right) = 1,\]
where the law of reciprocity for quadratic residues is used, we get a relation among the characters.

In the second case, if $m'$ is odd, then
\[\left(\frac{-m'}{a}\right) = \left(\frac{-1}{a}\right)\left(\frac{a}{m'}\right) = 1,\]
and this again is a product of several of the characters \Go{\Here-e-3-105-7}{(7)}. If, finally, $m' = 2m''$ is even, then
\[\left(\frac{-m'}{a}\right) = \left(\frac{\mp2}{a}\right)\left(\frac{a}{m''}\right),
\Sic{3x691}\]
where the sign $\pm$ is chosen so that $\pm m'' \equiv 1 \pmod{4}$. Thus once again the number of genera is at most $= 2^{\lambda-1}$.

\NextFolio{3}{388}\WSec{3}{106}{The genera of the ideal classes.}{The genera of the ideal classes.}
In \Go{\Here-s-3-100}{\S~100} we saw how to derive partitions of the ideals into classes from a number group in the field $\Omega$, and how to determine the class number for these partitions.

We now want to consider the partition into \emph{genera} from this point of view as well.

To extend our discussion to orders from the outset, we first exclude from the domain of the \emph{natural numbers} all numbers that have a common divisor with some arbitrarily chosen number $S$. We then take a positive rational modulus $m$ and include in $S$, among others, all the primes that divide $m$.

We have thus excluded all numbers that have a common divisor with $m$.

From the remaining numbers and their quotients we can form a \emph{group of rational fractions}, which we shall denote by $Z$.

\emph{If we replace a number $a^{-1}$ (following Gauss) by the integer that, when multiplied by $a$, gives a number congruent to unity, we can extend the theory of congruences modulo $m$ directly to the fractions in $Z$.}

If $a/b$ and $a_1/b_1$ are fractions in $Z$, then $a/b \equiv a_1/b_1$ if $ab_1 \equiv a_1 b$ in the ordinary sense.

Thus if we put all mutually congruent numbers in $Z$ into one class, $Z$ falls into $\varphi(m)$ classes of numbers, each of which can be represented by a rational integer.

If $M$ is the group of numbers $a$ in $Z$ that satisfy the condition
\[a \equiv 1 \pmod{m},\]
then the classes of numbers (modulo $m$) are the cosets of $M$, and we have
\Weq{}{1}{(Z, M) = \varphi(m).}

As in \Go{\Here-s-3-98}{\S~98}, we now consider the groups $O$ of integral and fractional numbers $\omega$ of the quadratic field $\Omega$, \emph{or of an order $[Q]$ of this field, excluding all}
\NFolio{3}{389}\emph{numbers whose numerator or denominator is not relatively prime to $S$.} (For orders, the prime factors of the conductor $Q$ must be included in $S$.)

We now form from $Z$ a divisor $A$\Sic{3x692} into which we take all numbers $a$ that satisfy a congruence
\Weq{}{2}{N(\omega) \equiv a \pmod{m},}
that is, for which there is a number $\omega$ in $O$ whose norm is congruent to $a$.

1. \emph{These numbers are called \Example{109}norm residues for the modulus $m$.}

It follows from the definition of norm residues that they form a group under multiplication and division.

It follows also that \emph{every square and every quadratic residue} (modulo $m$) \emph{is also a norm residue}, and hence that \emph{every norm nonresidue is also a quadratic nonresidue}. Since $A$ is a group, we have:

\emph{The product of a norm residue and a norm residue is a norm residue.}

\emph{The product of a norm residue and a norm nonresidue is a norm nonresidue.}

The group of norm residues always has a finite index $(Z, A)$, for it takes in whole \emph{classes of numbers} modulo $m$, of which there are only finitely many.

\WSec{3}{107}{Composition of the norm residue groups.}{Composition of the norm residue groups.}
Let us consider two moduli $m_1, m_2$ that are relatively prime to one another, and denote their groups of norm residues by $A_1$ and $A_2$. If for the moment we set
\[(Z, A_1) = \mu\]
and write the decomposition
\Weq{}{1}{Z = a_1 A_1 + a_2 A_1 + \cdots + a_\mu A_1,}
then we can replace $a_1, a_2, \ldots, a_\mu$ by any numbers congruent to them modulo $m_1$. Since $m_1$ and $m_2$ are assumed to be relatively prime, we can, whatever the rational numbers $c_i$ may be, find rational $x_i$ from the congruences
\[a_i + x_i m_1 \equiv c_i \pmod{m_2},\]
and so we can choose the $a_i$ to lie in $A_2$. We can therefore express every number $z$ in $Z$ as the product
\NFolio{3}{390}of a number in $A_1$ and a number in $A_2$, which we write symbolically as
\Weq{}{2}{Z = A_1 A_2.}

The \emph{intersection} $A$ of the groups $A_1$ and $A_2$ contains all and only the numbers that are norm residues of both $m_1$ and $m_2$, and we shall prove that $A$ is the group of norm residues for $m$,
\Weq{}{3}{m = m_1 m_2.}

For if $a$ belongs to both $A_1$ and $A_2$, there are two numbers $\omega_1, \omega_2$ in $O$ that satisfy the conditions
\Weq{}{4}{\begin{aligned} N(\omega_1) &\equiv a \pmod{m_1},\\ N(\omega_2) &\equiv a \pmod{m_2}. \end{aligned}}
We can now choose two rational numbers $x_1, x_2$ so that
\[\begin{aligned}
x_1 &\equiv 1 \pmod{m_1}, & x_2 &\equiv 0 \pmod{m_1},\\
&\equiv 0 \pmod{m_2}, & &\equiv 1 \pmod{m_2},
\end{aligned}\]
and if we then set
\[\omega = x_1 \omega_1 + x_2 \omega_2,\]
we have
\Weq{}{5}{\begin{aligned} N(\omega) &\equiv N(\omega_1) \equiv a \pmod{m_1},\\ &\equiv N(\omega_2) \equiv a \pmod{m_2}. \end{aligned}}
Since $m_1$ and $m_2$ are relatively prime, we also have
\Weq{}{6}{N(\omega) \equiv a \pmod{m},}
so $a$ is a norm residue of $m$. Conversely, a norm residue of $m$ is also a norm residue of every divisor of $m$, and hence of $m_1$ and $m_2$ as well.

Using theorems 13 and 14 of \Go{\Here-s-3-100}{\S~100}, we now get from this:
\[\begin{aligned}
(Z, A_1) &= (A_1 A_2, A_1) = (A_1 A_2, A_1 A) = (A_2, A),\\
(Z, A) &= (Z, A_2)(A_2, A) = (Z, A_1)(Z, A_2).
\end{aligned}\]
Thus we have the relation:
\Weq{}{7}{(Z, A) = (Z, A_1)(Z, A_2).}

This reduces the question of norm residues to the case where the modulus is a \emph{prime power}.

\WSec{3}{108}{Norm residues of prime powers.}{Norm residues of prime powers.}
Let $O$ be an order group in the field $\Omega$ (\Go{\Here-s-3-98}{\S~98}), and let $P$ be the group of rational numbers\Sic{3x693} that are relatively prime to the discriminant
\NFolio{3}{391}$D$ of this order and are also norm residues of a prime $p$ \emph{with respect to this order}, that is, the numbers $a$ that satisfy the condition
\Weq{}{1}{N(\omega) \equiv a \pmod{p}}
for some number $\omega$ of the order $O$. We have first the theorem:

1. \emph{If $p$ does not divide $D$, every number $a$ in $Z$ is a norm residue.}

We need only prove this for the case where $a$ is a quadratic \emph{nonresidue}, since every quadratic residue is already a norm residue.

Let $\mathfrak{p}$ then be a prime ideal of the field $\Omega$ dividing $p$.

If $D$ is a quadratic residue modulo $p$, then $\mathfrak{p}$ is of the \emph{first degree} (\Go{\Here-s-3-92}{\S~92}), and every number is congruent to a rational number modulo $\mathfrak{p}$.

Since $p$ does not divide $D$, the ideal $\mathfrak{p}'$ conjugate to $\mathfrak{p}$ is distinct from $\mathfrak{p}$, and we can find a number $\omega$ in $O$ that satisfies the congruences:
\[\begin{aligned}
\omega &\equiv a \pmod{\mathfrak{p}},\\
&\equiv 1 \pmod{\mathfrak{p}'}\footnotemark{}
\end{aligned}\]
\footnotetext{If we set $\omega = a + \xi \pi Q$, where $\pi$ is a number divisible by $\mathfrak{p}$ but not by $\mathfrak{p}'$, we can determine $\xi$ from the congruence $a + \xi \pi Q \equiv 1 \pmod{\mathfrak{p}'}$, and $\omega$ belongs to the order $O$ because of the factor $Q$.} (Vol. II, \Go{\Here-s-2-149}{\S~166}). If $\omega'$ is the conjugate of $\omega$, then
\[\omega \equiv a, \quad \omega' \equiv 1 \pmod{\mathfrak{p}},\]
and consequently
\[N(\omega) \equiv a \pmod{\mathfrak{p}}.\]

But if $D$ is a quadratic nonresidue modulo $p$, then $\mathfrak{p} = p$ and $D^{\frac{p-1}{2}} \equiv -1 \pmod{p}$, so $\sqrt{D}^{\,p} \equiv -\sqrt{D}$, and for every number in $O$ we have
\Weq{e-3-108-2}{2}{\begin{aligned} \omega^p &\equiv \omega' \pmod{p},\\ N(\omega) &\equiv \omega^{p+1} \pmod{p}. \end{aligned}}

Now if $\gamma$ is a primitive root modulo $p$ in the field $\Omega$, then $c \equiv \gamma^{p+1} \pmod{p}$ is a primitive root modulo $p$ in the field of rational numbers (Vol. II, \Go{\Here-s-2-150}{\S~167}).

If we therefore set
\Weq{}{3}{a \equiv \gamma^{(p+1)x}, \quad \omega \equiv \gamma^x \pmod{p},}
then by \Go{\Here-e-3-108-2}{(2)} we have $N(\omega) \equiv a \pmod{p}$, and our theorem is proved.

\NFolio{3}{392}2. \emph{If $p$ is an odd prime that divides $D$, then $a$ is a norm residue if and only if $a$ is a quadratic residue modulo} $p$.

This follows at once from the condition for norm residues:
\Weq{}{4}{x^2 - D y^2 \equiv 4a \pmod{p},}
which in this case reduces to $x^2 \equiv 4a \pmod{p}$.

The prime 2 does not come into consideration, since $x^2 \equiv a \pmod{2}$ always has a solution, but the moduli 4 and 8 do. If $D$ is odd, then $D \equiv 1 \pmod{4}$, and the condition for a norm residue $a$ is:
\[\frac{x^2 - D y^2}{4} \equiv a \pmod{4} \text{ or } \pmod{8}.\]
This congruence can be solved for every odd $a$ (by taking $x, y$ even), so:

3. \emph{If 4 does not divide $D$, every odd number $a$ is a norm residue modulo 4 and modulo 8.}

If $D$ is divisible by 4, the condition for a norm residue $a$ is that the congruence
\Weq{}{5}{x^2 - \frac{D}{4} y^2 \equiv a \pmod{4} \text{ or } \pmod{8}.}
have a solution.

Since $a$ is odd, $x$ and $D y^2/4$ cannot both be odd.

If we go through the individual cases on this basis, we find
\[\begin{array}{l}
\dfrac{D}{4} \equiv 0 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv 1 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 1 \pmod{8}, \quad \text{no condition for } a,\\[6pt]
\dfrac{D}{4} \equiv 2 \pmod{8}, \quad a \equiv +1,\ -1 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 3 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 4 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 5 \pmod{8}, \quad \text{no condition for } a,\\[6pt]
\dfrac{D}{4} \equiv 6 \pmod{8}, \quad a \equiv +1,\ 3 \pmod{8},\\[6pt]
\dfrac{D}{4} \equiv 7 \pmod{8}, \quad a \equiv 1 \pmod{4}, \quad a \equiv +1,\ 5 \pmod{8}.
\end{array}\]

\NFolio{3}{393}This gives us:

4. \emph{If $\frac14 D \equiv 1 \pmod{4}$\Sic{3x695}, every odd number is a norm residue modulo 4 and modulo 8.}

\emph{If $\frac14 D \equiv 0 \pmod{8}$, the only norm residues modulo 4 are the numbers of the form $4n+1$, and the only norm residues modulo 8 are the numbers of the form $8n+1$.}

\emph{If $\frac14 D \equiv 2 \pmod{4}$, all odd numbers are norm residues modulo 4.}

\emph{If $\frac14 D \equiv 2$, or $\equiv 6 \pmod{8}$, then in the first case the numbers $8n+1$, $8n-1$, and in the second case the numbers $8n+1$, $8n+3$, are norm residues modulo 8.}

\emph{If $\frac14 D \equiv 3, 4, 7 \pmod{8}$, then all and only the numbers of the form $4n+1$ are norm residues modulo 4 and modulo 8.}

5. \emph{If $p$ is an odd prime and $a$ is not divisible by $p$ and is a norm residue modulo $p^k$ (for some positive exponent $k$), then $a$ is also a norm residue modulo $p^{k+1}$.}

For the proof, let
\[N(\omega) = a + p^k b,\]
\[\Tight \omega_1 = \omega\,(1 + x\,p^k),\]
with $x$ rational. Consequently
\[\begin{aligned}
N(\omega_1)&=(a+p^k b)(1+xp^k)^2,\\
&\equiv a+p^k(b+2ax) \pmod{p^{k+1}},
\end{aligned}
\Sic{3x696}\]
and if we determine $x$ from the congruence $b + 2a x \equiv 0 \pmod{p}$, it follows that
\[N(\omega_1) \equiv a \pmod{p^{k+1}}.\]

6. \emph{If $D$ is odd, the same holds for $p = 2$ as well.}

For in this case every odd $a$ is a norm residue modulo 8. So let us set
\[N(\omega) = a + 2^k b, \qquad k \geqq 3,\]
\[\Tight \omega_1 = \omega \left(1 + 2^k x\,\frac{1+\sqrt{D}}{2}\right).\]
Then
\[N(\omega_1) \equiv (a + 2^k b)(1 + 2^k x) \pmod{2^{k+1}},\]
and if we take $a x + b \equiv 0 \pmod{2}$, it follows that
\[N(\omega_1) \equiv a \pmod{2^{k+1}}.\]

7. \emph{If $D$ is even and $a$ is a norm residue modulo $2^k \geqq 8$, then $a$ is also a norm residue modulo $2^{k+1}$.}

\NFolio{3}{394}For let us set
\[\begin{aligned}
N(\omega) &= a + 2^k b,\\
\omega_1 &= \omega (1 + 2^{k-1} x),
\end{aligned}\]
with $x$ rational. Then $2k - 2 > k$, and consequently
\[\begin{aligned}
N(\omega_1) &\equiv (a + 2^k b)(1 + 2^k x) \pmod{2^{k+1}};\\
&\equiv a + 2^k (b + a x).
\end{aligned}\]
So if
\[a x + b \equiv 0 \pmod{2},\]
we have
\[N(\omega_1) \equiv a \pmod{2^{k+1}}.\]
From all this we get the following theorem:

8. \emph{If a number $r$ in $Z$ is a quadratic residue modulo every odd prime that divides $D$, and if, in addition, when $D$ is even,}
\[\begin{aligned}
& \text{a)} \left\{
\begin{array}{ll}
r \equiv 1 \pmod{8} & \text{if } \dfrac{D}{4} \equiv 0 \pmod{8},\\[4pt]
r \equiv +1, -1 \pmod{8} & \text{\dito}\quad \dfrac{D}{4} \equiv 2 \pmod{8},\\[4pt]
r \equiv 1, 3 \pmod{8} & \text{\dito}\quad \dfrac{D}{4} \equiv 6 \pmod{8},
\end{array}
\right. \\[6pt]
& \text{b)}\ r \equiv +1, +5 \pmod{8} \qquad \text{\dito}\quad \dfrac{D}{4} \equiv 3, 4, 7 \pmod{8},
\end{aligned}
\Sic{3x697}\]
\emph{then $r$ is a norm residue for any modulus $m$ relatively prime to $r$.}

These numbers $r$ form a group $R$, which we call the \emph{group of absolute norm residues}.

If $b$ is a fixed quadratic nonresidue modulo the odd prime $p$, and $z$ is a number in $Z$, then either $z$ or $b^{-1} z$ belongs to the group of norm residues. Thus if $P$ is the group of norm residues of $p^k$, we have
\[\begin{aligned}
(Z, P) &= 1, \quad \text{when } p \text{ does not divide } D,\\
(Z, P) &= 2, \quad \text{when } p \text{ divides } D;
\end{aligned}\]
further, if $L$ is the group of norm residues of $2^k$, we have:
\[\begin{aligned}
(Z, L) &= 1, & D &\equiv 1 \pmod{4},\\
& & D &\equiv 4, 20 \pmod{32},\\
(Z, L) &= 2, & D &\equiv 8, 12, 16, 24, 28 \pmod{32},\\
(Z, L) &= 4, & D &\equiv 0 \pmod{32}\footnotemark{}.
\end{aligned}\]
\footnotetext{There is no danger of confusing the symbol $(Z, P)$ for the index of a divisor of a group, explained in \S~98 and in Vol. II, \Go{\Here-s-2-2}{\S~2}\Sic{3x698}, with the similarly written extended \emph{Legendre–Jacobi} symbol of \Go{\Here-s-3-85}{\S~85}.}

\NFolio{3}{395}9. \emph{If, then, we denote by $\nu$ the number of distinct odd primes dividing $D$, we have, by theorem 12 of \Go{\Here-s-3-100}{\S~100}\Sic{3x699},}
\[\begin{aligned}
(Z, R) &= 2^{\nu}, & D &\equiv 1 \pmod{4}, \quad D \equiv 4 \pmod{16},\\
(Z, R) &= 2^{\nu+1}, & D &\equiv 8, 12, 16, 24, 28 \pmod{32},\\
(Z, R) &= 2^{\nu+2}, & D &\equiv 0 \pmod{32},
\end{aligned}\]
\emph{or, in general,}
\[(Z, R) = 2^{\lambda},\]
\emph{where $\lambda$ has the same meaning as in \Go{\Here-s-3-104}{\S~104}, 3.}

As we see, this number agrees with the number of fundamental divisors of $D$, and from 8 it follows that an absolute norm residue $r$ retains this property if $r$ is increased by a multiple of $D$.

Hence the theorem:

10. \emph{The absolute norm residues lie in a finite number of arithmetic progressions that advance by multiples of $D$.}

The odd primes dividing $D$ and, in cases a) and b) of No. 8, the number 8 or 4, are called the \emph{characteristic primes and prime powers of the order}.

\WSec{3}{109}{The genera of ideals.}{The genera of ideals.}
From what precedes, we can divide the set of all rational numbers $z$, excluding those whose numerator or denominator is not relatively prime to $D$, into $\mu$ classes (cosets), where
\Weq{}{1}{(Z, R) = \mu}
gives the value determined above. Thus:
\Weq{}{2}{Z = R + R_1 + R_2 \ldots + R_{\mu - 1}.}

If a number $z$ belongs to one of these cosets, then all numbers congruent to $z$ modulo $D$ belong to the same coset.

11. \emph{The principal class $R$ of norm residues is a group under multiplication and division.}

If $r$ belongs to the principal class $R$, then two numbers $z$ and $rz$ belong to one and the \emph{same class}.

All the integral and fractional ideals $\mathfrak{a}$ of the field $\Omega$ that are relatively prime to $D$ likewise form a group $\overline{O}$.

\NFolio{3}{396}12. \emph{We divide the ideals $\mathfrak{a}$ into genera $G, G_1, G_2, \ldots$} by \emph{putting all ideals $\mathfrak{a}_{\nu}$ whose norms $N(\mathfrak{a}_{\nu})$ lie in a class $R_{\nu}$ into a single genus $G_{\nu}$.}

13. \emph{The ideals whose norms are also norm residues $r$ belong to the \Example{62}principal genus $G$, and the principal genus is itself a group.}

To take orders into account from the outset, we must also allow equivalence with respect to the order $[Q]$ (\Go{\Here-s-3-100}{\S~100}), which of course (for $Q = 1$) includes ordinary equivalence. Then the following holds:

14. \emph{The ideals of the principal class belong to the principal genus, and equivalent ideals have the same genus.}

For if $\mathfrak{a}$ is equivalent to $\mathfrak{a}_1$, there is a number $\eta$ in $[Q]$ for which $\mathfrak{a} = \eta \mathfrak{a}_1$; consequently $N(\mathfrak{a}) = N(\eta) N(\mathfrak{a}_1)$, and $N(\eta)$ is a number in $R$. Thus by 13, $\mathfrak{a}$ and $\mathfrak{a}_1$ belong to the same genus. The genera therefore comprise not just the individual ideals but the \emph{ideal classes}.

For a number $a$ in $Z$ to be an ideal norm, a certain condition must be met. For if
\Weq{}{3}{a = N(\mathfrak{a}),}
and if to begin with $\mathfrak{a}$ is \emph{a primary integral ideal}, then by \Go{\Here-s-3-91}{\S~91} we have
\Weq{}{4}{\Delta = b^2 - 4 a c,}
with $b, c$ rational integers, and consequently
\Weq{e-3-109-5}{5}{(\Delta, a) = +1.}

If $\mathfrak{a}$ is not primary but is equal to $m \mathfrak{a}_0$ with $\mathfrak{a}_0$ primary, and if $a_0 = N(\mathfrak{a}_0)$, then $a = m^2 a_0$, so by \Go{\Here-e-3-85-15}{\S~85, (15)}, condition \Go{\Here-e-3-109-5}{(5)} must be satisfied here too. The same holds for fractions when numerator and denominator are relatively prime to $D$, if in \Go{\Here-e-3-109-5}{(5)} we take $a$ to be an integer representative of its class modulo $D$.

Now since there are numbers $a$ for which $(\Delta, a) = -1$, not every number in $Z$ can be the norm of an ideal, so the number of genera is less than $\mu$. It must be a divisor of $\mu$, that is, a power of 2, and hence we have the theorem:

15. \emph{The number $g$ of genera is at most}
\[\frac{1}{2} (Z, R),\]
\emph{that is, half the number determined in 9.}

\NFolio{3}{397}We shall prove later that this is indeed the exact number of genera. On this point we add the following observation:

The fact that for every $\Delta$ there are numbers $a$ for which $(\Delta, a) = -1$ follows from the law of quadratic reciprocity. If the existence of such numbers $a$ can be proved without assuming this law, then conversely we can use it to derive a proof of the law of reciprocity. This is how Gauss derived his second proof of this law. (Cf. Dirichlet-Dedekind, \S~152 ff.)

If $r$ is a norm residue and $\delta$ is any fundamental divisor of $D$, then
\Weq{}{6}{N(\omega) = \frac{x^2 - y^2 D}{4} \equiv r \pmod{\delta},}
and consequently, if $r$ is relatively prime to $\delta$,
\Weq{}{7}{(\delta, r) = +1.}

For odd $\delta$ this is evident; for even ones it follows easily in the various cases of \Go{\Here-s-3-108}{\S~108}. Thus in general, when $z$ is relatively prime to $D$, we set:
\Weq{}{8}{\chi(z) = (\delta, z).}

Then $(\delta, r) = 1$ for every number $r$ in the group of absolute norm residues, and in general we have
\Weq{}{9}{\chi(z) \chi(z_1) = \chi(z z_1).}

For all ideals $\mathfrak{a}$ of the \emph{principal genus} that are relatively prime to $D$, we have
\[\chi[N(\mathfrak{a})] = +1,\]
and it follows that $\chi[N(\mathfrak{a})]$ has, for all \emph{ideals $\mathfrak{a}$ of a genus, one} and the same value $\chi(G)$.

\emph{These functions are therefore the characters of the group of genera.}

\UnitStart{c-3-16}{3}{Chapter 16. Class number in quadratic fields.}{Volume III, Chapter 16}
\NextFolio{3}{398}\ChapterHead{Sixteenth Chapter.}{Class number in quadratic fields.}
\WSec{3}{110}{Fundamental units in the orders.}{Fundamental units in the orders.}
The theory of units, which we developed in general in Vol. II, \Go{\Here-s-2-186}{\S~191}, takes a simpler form for quadratic fields, but on the other hand it must be extended and worked out for \emph{orders}.

By \Go{\Here-e-3-96-6}{\S~96, (6)}, the integers of the order $O$ of discriminant $D$ are all of the form $x_1 + x_2\theta$, with
\[\begin{array}{ll}
\theta = \tfrac{1}{2}\sqrt{D}, & \text{if } D \equiv 0 \pmod{4},\\[4pt]
\theta = \dfrac{1+\sqrt{D}}{2}, & \text{\dito}\quad D \equiv 1 \pmod{4}
\end{array}\]
and with $x_1, x_2$ rational integers.

Such a number $\varepsilon$ is a unit if
\Weq{}{1}{N(\varepsilon) = (x_1+x_2\theta)(x_1+x_2\theta') = \pm 1.}
This gives the condition
\Weq{e-3-110-2}{2}{x_1^2 - x_2^2 D = \pm 4.}

If $D$ is negative, only the positive sign can occur here, and in general there are only the two solutions $x_1=\pm2$, $x_2=0$\Sic{3x700}, with four or six solutions in the two exceptional cases:
\[\begin{array}{lll}
D = -4, & x_1 = \pm 2, & x_2 = 0,\\
 & x_1 = 0, & x_2 = \pm 1.\\
D = -3, & x_1 = \pm 2, & x_2 = 0,\\
 & x_1 = \pm 1, & x_2 = \pm 1.
\end{array}\]

\NFolio{3}{399}It follows:

1. \emph{For a negative $D$ there are in general only the two units}
\[\varepsilon = +1, \qquad \varepsilon = -1,\]
\emph{and in two special cases}
\[\begin{aligned}
D=-4\colon\quad &\varepsilon=+1,-1,+i,-i,\\
D=-3\colon\quad &\varepsilon=+1,-1,\\
&-\frac{1+\sqrt{-3}}{2},-\frac{1-\sqrt{-3}}{2},+\frac{1+\sqrt{-3}}{2},+\frac{1-\sqrt{-3}}{2}.
\end{aligned}\]

The nonzero numbers of the order $O$ are then associated in twos, or in the two exceptional cases in fours or sixes.

2. \emph{If $D$ is positive, there is a solution of the Pell equation:}
\[T^2 - U^2 D = \pm 4,\]
\emph{in which $T$ and $U$ have positive values as small as possible. If then}
\[\varepsilon = \frac{T + U\sqrt{D}}{2},\]
\emph{all units are of the form $\pm \varepsilon^{\pm\nu}$, where $\nu$ runs through the sequence of numbers $0, 1, 2, \ldots$.}

If equation \Go{\Here-e-3-110-2}{(2)} has a solution with the negative sign, then $N(\varepsilon) = -1$, and $\pm \varepsilon^{\pm\nu}$ has positive norm for even $\nu$ and negative norm for odd $\nu$. But if \Go{\Here-e-3-110-2}{(2)} has a solution only with the upper sign, all units have positive norm. Among the numbers $y$ of the order $O$ that are not units, however, there are always some with negative norm.

If $N(\varepsilon) = -1$, every number $y$ in $O$ with negative norm has an associated number with positive norm. But if $N(\varepsilon) = +1$, the numbers $y$ fall into two classes, one with positive norm and the other with negative norm, and no number in either class is associated with one in the other.

Accordingly, we consider only the numbers $y$ of the order $O$ with \emph{positive norm}, among which $y$ and $\pm \varepsilon^{\pm\nu} y$ are associated only when
\[\varepsilon = \frac{T + U\sqrt{D}}{2}\]
\NFolio{3}{400}is the fundamental unit with positive norm, so that $T$, $U$ are the least positive solution of
\Weq{e-3-110-3}{3}{T^2 - U^2 D = +4.}

With positive discriminant there are infinite families of associated numbers, and the point is to single out one particular number from each of these families by a suitable rule. The general discussion in Vol. II, \Go{\Here-s-2-190}{\S~195}, gives us the means to do this, and we now apply it to our particular case.

Let, as in \Go{\Here-s-3-97}{\S~97},\Sic{3x701}
\[\lambda = a\, t_1 + \frac{b+\sqrt{D}}{2}\, t_2\]
be a basis form in the order $[Q]$ of an ideal $\mathfrak{a}$, which we assume to be \emph{primary}, and let
\Weq{e-3-110-4}{4}{\begin{aligned}
y &= a\, x_1 + \frac{b+\sqrt{D}}{2}\, x_2 \\
y' &= a\, x_1 + \frac{b-\sqrt{D}}{2}\, x_2,
\end{aligned}}
with rational integers $x_1$, $x_2$, give an integer $y$ in $[Q]$ divisible by $\mathfrak{a}$ and of positive norm, together with its conjugate $y'$. And since we have assumed that $\mathfrak{a}$ is primary, we have
\Weq{}{5}{a = N(\mathfrak{a}).}

Let also
\Weq{e-3-110-6}{6}{\begin{aligned}
\varepsilon &= \frac{T+U\sqrt{D}}{2}, \\
\varepsilon' &= \frac{T-U\sqrt{D}}{2}
\end{aligned}}
be the fundamental unit in $O$ together with its conjugate, both of which are \emph{positive} and have positive norm.

We determine the numbers $\xi_1$ and $\xi_2$ from the linear equations:
\Weq{e-3-110-7}{7}{\begin{aligned}
\xi_1 \log \varepsilon + \xi_2 &= \log |y|, \\
\xi_1 \log \varepsilon' + \xi_2 &= \log |y'|, \\
\xi_1 \log \frac{\varepsilon}{\varepsilon'} &= \log \left| \frac{y}{y'} \right|, \\
\xi_2 &= \tfrac{1}{2} \log |y y'|,
\end{aligned}}
where $|y|$ denotes the absolute value of $y$.

\NFolio{3}{401}If we replace $y$ by an associated number $\pm\varepsilon^k y$, then $\xi_1$ changes to $\xi_1 + k$, where $k$ is a positive or negative integer. Thus we can always choose $y$ from among the associated numbers in such a way that
\Weq{e-3-110-8}{8}{0 \leqq \xi_1 < 1.}
The number $y$ so determined is then the \emph{reduced number}.

If we note also that equations \Go{\Here-e-3-110-7}{(7)} do not change when $y$ is replaced by $-y$, it follows that:

3. \emph{In a family of associated numbers there are always two and only two reduced numbers, which differ only in sign.}

From \Go{\Here-e-3-110-7}{(7)}, if $\xi_1$ satisfies condition \Go{\Here-e-3-110-8}{(8)}, we have:
\Weq{}{9}{0 \leqq \log\left|\frac{y}{y'}\right| < \log\frac{\varepsilon}{\varepsilon'},}
and hence
\Weq{e-3-110-10}{10}{1 \leqq \left|\frac{y}{y'}\right| < \frac{\varepsilon}{\varepsilon'};}
conversely, from \Go{\Here-e-3-110-10}{(10)} we recover equations \Go{\Here-e-3-110-7}{(7)} with condition \Go{\Here-e-3-110-8}{(8)}.

Moreover, since we have \emph{assumed} that $y$ is to have \emph{positive} norm, $y$, $y'$ have the same sign, and this sign is positive when $x_2$ is positive. For then $y - y' = x_2\sqrt{D}$ is positive, and since $|y| > |y'|$, both $y$ and $y'$ must be positive.

In the special case $x_2 = 0$, $y$ and $y'$ are positive if we take $x_1$ to be positive. This removes the ambiguity still left in 3.

Since $y$ and $y'$ are therefore positive, it follows from \Go{\Here-e-3-110-10}{(10)} that:
\Weq{}{11}{y'\varepsilon - y\varepsilon' > 0.}

Hence by \Go{\Here-e-3-110-4}{(4)} and \Go{\Here-e-3-110-6}{(6)}:
\Weq{e-3-110-12}{12}{2aUx_1 - (T-bU)x_2 > 0, \qquad x_2 \geqq 0.}

And these conditions, which we call the \emph{isolation conditions}, already imply that $y'$ and hence $N(y)$ are positive. For by \Go{\Here-e-3-110-3}{(3)} we have
\[T > U\sqrt{D},\]
so from \Go{\Here-e-3-110-12}{(12)} it follows that:
\[U[2ax_1 + (b-\sqrt{D})x_2] > 0.\]

This proves:

\NFolio{3}{402}4. \emph{If $\mathfrak{a}$ is an ideal relatively prime to $Q$, every pair of numbers $x_1, x_2$ satisfying conditions \Go{\Here-e-3-110-12}{(12)} gives us a positive number $y$ divisible by $\mathfrak{a}$, with positive norm, in the order} $[Q]$:
\Weq{}{13}{y = a\,x_1 + \frac{b+\sqrt{D}}{2}x_2,}
\emph{and no two of these numbers are associated.}

\WSec{3}{111}{Dirichlet's limit formula.}{Dirichlet’s limit formula.}
If $t$ is a positive constant, the condition
\Weq{}{1}{N(y) = a\,(a\,x_1^2 + b\,x_1 x_2 + c\,x_2^2) \leqq t,}
together with the isolation conditions when the discriminant is positive, bounds a region $F_t$ in a plane in which $x_1, x_2$ are rectangular coordinates. For negative discriminant the region is bounded by an ellipse, and for positive discriminant by an arc of a hyperbola and straight lines. The points whose coordinates $x_1, x_2$ are rational integers are called \emph{lattice points}.

A whole system of associated numbers whose norm is positive and less than $t$ thus corresponds to one lattice point in $F_t$ for positive discriminant, and to two for negative discriminant, with four and six lattice points in the two exceptional cases.

If $Z_t$ denotes the number of lattice points in the region $F_t$ and $V$ the area of the region $F_1$\Sic{3x702}, then [Vol. II, \Go{\Here-s-2-189}{\S~194}, (6)]:
\Weq{e-3-111-2}{2}{V = Z_t\,t^{-1} + R_t\,t^{-\frac{1}{2}},}
where $R_t$ remains bounded as $t$ increases to infinity.

For negative discriminant we find $V$ from the familiar area of the ellipse:
\Weq{}{3}{V = \frac{2\pi}{a\sqrt{-D}},}
and for positive discriminant the simplest way to find it is, following \Go{\Here-e-3-110-7}{\S~110, (7)}, to replace $x_1, x_2$ by the variables of integration $\xi_1, \xi_2$, whose limits are $0, 1$ and $-\infty, 0$:
\Weq{}{4}{V = \frac{\log\varepsilon}{a\sqrt{D}}.}

\NFolio{3}{403}Hence from \Go{\Here-e-3-111-2}{(2)} we have:
\Weq{e-3-111-5}{5}{\begin{aligned}
\Lim\limits_{t=\infty}\frac{Z_t}{t} &= \frac{\log\varepsilon}{a\sqrt D}, & D&>0,\\
&= \frac{2\pi}{a\sqrt{-D}}, & D&<0.
\end{aligned}}
But by Vol. II, \Go{\Here-s-2-191}{\S~196}, 4, we have
\[\Lim\limits_{s=1}\sum\frac{s-1}{(Ny)^s} = \Lim\limits_{t=\infty}\frac{Z_t}{t},\]
so \Go{\Here-e-3-111-5}{(5)} gives:
\Weq{e-3-111-6}{6}{\begin{aligned}
\Lim\limits_{s=1}\sum\frac{s-1}{(Ny)^s} &= \frac{1}{a\sqrt D}\log\varepsilon, & D&>0,\\
&= \frac{2\pi}{a\sqrt{-D}}, & D&<0.
\end{aligned}}

Here $y$ runs through the integers of the order $[Q]$ that are divisible by a primary ideal $\mathfrak{a}$ relatively prime to $Q$, except that of each family of associated numbers only one representative is to be kept, and this can now be chosen arbitrarily (for negative $D$, two or four or six).

By associated numbers (in the order $[Q]$) we mean here numbers whose quotient is \emph{a unit of the order} $Q$.

We now want to exclude from the numbers $y$ all those that are not relatively prime to $Q$ as well. The sum \Go{\Here-e-3-111-6}{(6)} is then modified as follows. If $r$ is a prime factor of $Q$, all numbers of the order $[Q]$ that are not relatively prime to $r$ are divisible by $r$, since they are, after all, congruent to a rational number modulo $r$.

So if we set
\Weq{}{7}{y = r\,y_1,}
then $y_1$ is divisible by $\mathfrak{a}$, but need not belong to the order $[Q]$; it need only belong to the order $\left[\dfrac{Q}{r}\right] = [Q_1]$. If for positive discriminant $\varepsilon_1$ is the fundamental unit of the order $[Q_1]$, then
\Weq{}{8}{\varepsilon = \varepsilon_1^{\lambda}}
is a power of $\varepsilon_1$, and $\sqrt D = r\sqrt{D_1}$. The numbers
\Weq{e-3-111-9}{9}{y = r\,y_1\,\varepsilon_1^{t}, \quad t = 0, 1, 2, \ldots, \lambda - 1}
\NFolio{3}{404}all have the same norm; they are associated in $[Q_1]$, but not in $[Q]$. Accordingly, by \Go{\Here-e-3-111-6}{(6)} we have:
\[\Lim\limits_{s=1}\sum\frac{s-1}{(Ny_1)^s} = \frac{r}{a\sqrt D}\,\frac{\log\varepsilon}{\lambda}.\]
To pass from this to the sum for the numbers \Go{\Here-e-3-111-9}{(9)}, we must multiply by $\lambda$ and divide by $r^2$, since $N(\varepsilon_1)=1$ and $N(r)=r^2$. We thus get:
\[\Lim\sum\frac{s-1}{(Ny)^s} = \frac{1}{r\,a\sqrt D}\log\varepsilon.\]

If we subtract this from the sum \Go{\Here-e-3-111-6}{(6)} and proceed in the same way with all prime factors $r$ of $Q$, we get:
\Weq{e-3-111-10}{10}{\Lim\sum\frac{s-1}{(Ny)^s} = \prod\Bigl(1-\frac1r\Bigr)\frac{1}{a\sqrt D}\log\varepsilon, \qquad D>0,}
and for negative discriminant, still more simply:
\[= \prod\Bigl(1-\frac1r\Bigr)\frac{\pi}{a\sqrt{-D}}, \qquad D<0.\]
The sum extends only over the \emph{numbers $y$ relatively prime to $Q$}, and the product $\prod$ extends over all prime factors $r$ of $Q$\Sic{3x703}. Only in the two exceptional cases $D=-4$, $D=-3$ must the right-hand side of the last formula be divided by 2 or by 3.

If we decompose $y$ into ideal factors
\Weq{}{11}{y = \mathfrak{a}\,\mathfrak{m},}
then $\mathfrak{m}$ runs through all ideals of a certain \emph{ideal class} in the order $[Q]$ that are relatively prime to $Q$. If $\mathfrak{a}$ belongs to the class $A$, this class is
\[M = A^{-1},\]
and among the numbers
\[N(y) = a\,N(\mathfrak{m})\]
each $N(\mathfrak{m})$ occurs only once for positive discriminant, and two, four, or six times for negative discriminant.

Thus from \Go{\Here-e-3-111-10}{(10)} we find:
\Weq{e-3-111-12}{12}{\begin{aligned}
\Lim\limits_{s=1}\sum\frac{s-1}{(N\mathfrak{m})^s} &= \prod\Bigl(1-\frac1r\Bigr)\frac{1}{\sqrt D}\log\varepsilon, & D&>0\\
&= \prod\Bigl(1-\frac1r\Bigr)\frac{\pi}{\sqrt{-D}}, & D&<0,
\end{aligned}}
\NFolio{3}{405}and in the two exceptional cases $D=-4$, $D=-3$ the last expression must be divided by 2 or by 3.

\emph{Here $\mathfrak{m}$ runs through all the ideals of one class (in $[Q]$), and we see that this limit does not depend on the particular class.}

It is sometimes convenient to exclude from the sum on the left of formula \Go{\Here-e-3-111-12}{(12)} not only those ideals $\mathfrak{m}$ that have a common divisor with $Q$, but also those that are not relatively prime to $\Delta$. With this restriction, formula \Go{\Here-e-3-111-12}{(12)} still holds unchanged if the $r$ on the right are taken to be not just the prime divisors of $Q$ but all the prime divisors of $D$.

For if $\mathfrak{r}$ is a prime ideal dividing $D$ but not $Q$, then $N(\mathfrak{r}) = r_1$ is a prime among the natural numbers that divides $D$ but not $Q$, and $N(\mathfrak{r}\mathfrak{m}) = r_1\,N(\mathfrak{m})$. So if we also remove from the sum on the left of \Go{\Here-e-3-111-12}{(12)}\Sic{3x704} the terms corresponding to $\mathfrak{r}\mathfrak{m}$, a further factor $\Bigl(1 - \frac{1}{r_1}\Bigr)$ appears on the right.

5. \emph{The limit in formula \Go{\Here-e-3-111-12}{(12)} depends only on the discriminant $D$, not on the particular class $M$, and is always nonzero.}

\WSec{3}{112}{Class number.}{Class number.}
Let us now take a function $F(z)$, which, incidentally, need only be defined for integer values of $z$, and suppose that the infinite series
\Weq{}{1}{\sum\limits^{\mathfrak{a}} F(N\mathfrak{a}),}
in which $\mathfrak{a}$ runs through all the ideals of the field $\Omega$ (or only some of them), is \emph{absolutely convergent}. When dealing with orders $[Q]$, we shall \emph{exclude} all those $\mathfrak{a}$ that are not relatively prime to $Q$.

By \Go{\Here-s-3-93}{\S~93}, 4, any natural number $m$ relatively prime to $Q$ then occurs among the $N(\mathfrak{a})$
\[\sum\limits^{n} (\Delta, n)\]
times, where $n$ runs through the divisors of $m$, and we get the formula:
\Weq{e-3-112-2}{2}{\sum F(N\mathfrak{a}) = \sum\limits^{m} \sum\limits^{n} (\Delta, n)\,F(m),}
\NFolio{3}{406}where $m$ runs through all positive integers relatively prime to $Q$, and for each $m$, $n$ runs through the divisors of $m$.

If we arrange the right-hand side of \Go{\Here-e-3-112-2}{(2)} by $n$, then for a given $n$ all multiples of $n$ occur among the $m$, and we can also write:
\Weq{e-3-112-3}{3}{\sum F(N\mathfrak{a}) = \sum\limits^{m}\sum\limits^{n}(\Delta,n)\,F(mn),}
where $m$ and $n$ now run independently through all natural numbers that have no common divisor with $Q$.

If in particular $F$ is such that
\Weq{}{4}{F(mn) = F(m)\,F(n),}
then we can also put \Go{\Here-e-3-112-3}{(3)} in the form:
\Weq{e-3-112-5}{5}{\sum\limits^{\mathfrak{a}}F(N\mathfrak{a}) = \sum\limits^{m}F(m)\sum\limits^{n}(\Delta,n)\,F(n).}

The sums over $m$ and $n$ exclude numbers that have a common divisor with $Q$.

Likewise, the ideals not relatively prime to $Q$ are excluded on the left.

We can first use formula \Go{\Here-e-3-112-5}{(5)} to determine the \emph{class number} from the formulas \Go{\Here-s-3-111}{of the preceding section}. In this way we also find the ratio of the class number in the \emph{field} to the class number in the order $[Q]$. But since we have already found this ratio by another route (\Go{\Here-s-3-100}{\S~100}), we shall confine ourselves here to the \emph{class number of the field}, that is, we shall set $Q = 1$.

If we set $F(z) = z^{-s}$ in \Go{\Here-e-3-112-5}{(5)}, the assumed absolute convergence holds as long as $s > 1$. But if we multiply by $s - 1$ and let $s$ tend to $1$, we can make use of \Go{\Here-e-3-111-12}{\S~111, (12)}.

We use this formula in its first form, in which $\mathfrak{m}$ runs through the ideals of the class $M$ relatively prime to $Q$, and $r$ denotes the prime factors of $Q$. For $Q = 1$ these therefore drop out altogether, and $\mathfrak{m}$ is no longer subject to any divisibility restriction in the summation formula:
\Weq{}{6}{\begin{aligned}
\sum\frac{s-1}{(N\mathfrak{m})^s} &= \frac{1}{\sqrt{\Delta}}\log\varepsilon, & \Delta&>0\\
&= \frac{\pi}{\sqrt{-\Delta}}, & \Delta&<0.
\end{aligned}}

\NFolio{3}{407}Each part of the sum on the left of formula \Go{\Here-e-3-112-5}{(5)} that refers to one ideal class then makes the same contribution to the sum, and we get:
\Weq{e-3-112-7}{7}{\begin{aligned}
\Lim\limits_{s=1}(s-1)\sum\frac{1}{m^s}\sum\frac{(\Delta,n)}{n^s} &= h\,\frac{1}{\sqrt{\Delta}}\log\varepsilon, & \Delta&>0\\
&= h\,\frac{\pi}{\sqrt{-\Delta}}, & \Delta&<0.
\end{aligned}}

\emph{Here $h$ is the class number of the field $\Omega$, and to avoid mentioning over and over the two exceptional cases $\Delta = -4$, $\Delta = -3$, we shall agree that in these two cases, in which the class number is 1, $h$ is to mean the value $\frac{1}{2}$ or $\frac{1}{3}$.}

Each time $n$ runs through a complete system of residues modulo $\Delta$, we have $\sum(\Delta,n) = 0$ [\Go{\Here-e-3-85-22}{\S~85, (22)}]. Consequently the sum $\sum(\Delta,n)$, when the $n$ are ordered by size, stays bounded no matter how far $n$ increases. Thus we can apply the theorem of Vol. II, \Go{\Here-s-2-191}{\S~196}, 1, according to which
\[\Lim\limits_{s=1}\sum\frac{(\Delta,n)}{n^s} = \sum\frac{(\Delta,n)}{n}.\]
On the other hand
\[\Lim(s-1)\sum\frac{1}{m^s} = 1\]
(Vol. II, \Go{\Here-s-2-191}{\S~196}, p. 723), and from \Go{\Here-e-3-112-7}{(7)} we get:
\Weq{e-3-112-8}{8}{\begin{aligned}
h\log\varepsilon &= \sqrt{\Delta}\sum\limits_{1,\,\infty}^{n}\frac{(\Delta,n)}{n}, & \Delta&>0\\
h\pi &= \sqrt{-\Delta}\sum\limits_{1,\,\infty}^{n}\frac{(\Delta,n)}{n}, & \Delta&<0.
\end{aligned}}

The sum
\[\sigma = \sum\frac{(\Delta,n)}{n}\]
can be written in finite form. For by \Go{\Here-e-3-86-2}{\S~86, (2)}, we have:
\Weq{}{9}{\sqrt{\Delta}\,(\Delta,n) = \sum\limits^{k}(\Delta,k)\,e^{-\frac{2nk\pi i}{\Delta}},}
where $k$ runs through a complete system of residues modulo $\Delta$ and for negative discriminant we are to take $\sqrt{\Delta} = i\sqrt{-\Delta}$. We then find:
\[\sigma = \frac{1}{\sqrt{\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\,e^{-\frac{2nk\pi i}{\Delta}},\]
\NFolio{3}{408}and since $\sigma$ is real:
\[\begin{aligned}
\Delta>0. &\qquad \sigma = \frac{1}{\sqrt{\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\cos\frac{2nk\pi}{\Delta},\\
\Delta<0. &\qquad \sigma = \frac{1}{\sqrt{-\Delta}}\sum\limits^{k}(\Delta,k)\sum\limits^{n}\frac{1}{n}\sin\frac{2nk\pi}{-\Delta}.
\end{aligned}
\Sic{3x705}\]

The two infinite series over $n$, however, have definite values. Abel derived them from the power series expansion of $\log(1-z)$ in his paper on the binomial series, and they also follow from the theory of Fourier series. If $k$ is then taken positive and between $0$ and $\pm\Delta$, we find:
\[\begin{aligned}
\sum\frac{1}{n}\cos\frac{2nk\pi}{\Delta} &= -\log\left(2\sin\frac{k\pi}{\Delta}\right),\\
\sum\frac{1}{n}\sin\frac{2nk\pi}{-\Delta} &= \frac{\pi}{2}\left(1 - \frac{2k}{-\Delta}\right).
\end{aligned}\]
Thus from \Go{\Here-e-3-112-8}{(8)} [taking into account $\sum(\Delta,k) = 0$] we get:
\Weq{}{10}{\begin{aligned}
h\log\varepsilon &= -\sum\limits^{k}(\Delta,k)\log\sin\frac{k\pi}{\Delta}, & \Delta&>0,\\
h &= \frac{1}{\Delta}\sum\limits^{k}(\Delta,k)\,k, & \Delta&<0.
\end{aligned}}

For negative discriminant the expression for $h$ can be recast so that it takes the form of an integer.

Suppose first that $\Delta$ is odd ($\equiv 1 \bmod 4$). Then we can split up the sequence of numbers $k$ as follows:
\[\begin{aligned}
\nu, &\quad -\Delta - \nu,\\
2\nu, &\quad -\Delta - 2\nu,
\end{aligned}
\qquad 0 < \nu < -\frac{\Delta}{2},\]
and since here $(\Delta,-\nu) = -(\Delta,\nu)$ (\Go{\Here-s-3-85}{\S~85}), we get two forms for the expression for $h$:
\[\begin{aligned}
h &= \frac{2}{\Delta}\sum\limits^{\nu}(\Delta,\nu)\,\nu + \sum\limits^{\nu}(\Delta,\nu),\\
h &= \frac{4}{\Delta}\sum(\Delta,2\nu)\,\nu + \sum\limits^{\nu}(\Delta,2\nu).
\end{aligned}
\Sic{3x707}\]
Multiplying the first by 2 and the second by $(\Delta,2)$ and subtracting gives:
\Weq{}{11}{[2 - (\Delta,2)]\,h = \sum\limits^{\nu}(\Delta,\nu).}

Thus if $(\Delta,2) = -1$, the right-hand side must be divisible by 3.

\NFolio{3}{409}For an \emph{even} $\Delta$, we split $k$ into
\[\nu, \quad -\frac{\Delta}{2} + \nu, \qquad 0 < \nu < -\frac{\Delta}{2}
\Sic{3x708}\]
and use the formula:
\[\left(\Delta,\ -\frac{\Delta}{2} + \nu\right) = -(\Delta,\nu),\]
which follows easily from the theorems of \Go{\Here-s-3-85}{\S~85}.

We first find:
\[h = \frac{1}{2}\sum\limits^{\nu}(\Delta,\nu),\]
and splitting the $\nu$ once more gives:
\Weq{}{12}{\begin{aligned}
&\mu, \quad -\frac{\Delta}{2} - \mu: \qquad 0 < \mu \leqq \frac{-\Delta}{4},\\
&h = \sum(\Delta,\mu).
\end{aligned}}

The formula for positive discriminants can be transformed by means of cyclotomy, but we shall not go into that here.

\WSec{3}{113}{The number of genera.}{The number of genera.}
Formula \Go{\Here-e-3-112-5}{(5) of the preceding section} lets us determine the exact number of genera by Dirichlet's method. Let $\delta$ denote any fundamental divisor of $D$, and set:
\Weq{}{1}{\begin{aligned}
&F(z) = \frac{(\delta,z)}{z^s}, \quad \text{where } z \text{ is relatively prime to } D\text{,}\\
&F(z) = 0, \qquad \text{if } z \text{ and } D \text{ have a common divisor}.
\end{aligned}}

Then $(\delta,N\mathfrak{a})$ is one of the characters of the genus determined by $\mathfrak{a}$. If we now denote this character by $(\delta,A)$, then by \Go{\Here-e-3-112-5}{\S~112, (5)}, we have:
\Weq{e-3-113-2}{2}{\sum\limits^{A}(\delta,A)\sum\limits^{\mathfrak{a}}\frac{1}{(N\mathfrak{a})^s} = \sum\frac{(\delta,m)}{m^s}\sum\frac{(\delta',n)}{n^s}.}

Here $\delta' = \delta\Delta$, and since $n$ is relatively prime to $D$, we may also replace it by the \emph{associated fundamental discriminant} of $\delta\Delta$ (under the symbolic multiplication of \Go{\Here-s-3-104}{\S~104}). If $\delta = 1$, then $\delta' = \Delta$, and if $\delta = \Delta$, then $\delta' = 1$.

Apart, then, from the two cases $\delta = 1$, $\delta = \Delta$, the sums on the right of \Go{\Here-e-3-113-2}{(2)} retain finite values at $s = 1$ (values that, by the preceding section, can be expressed in terms of class numbers for the discriminants $\delta$, $\delta'$).

On the left of \Go{\Here-e-3-113-2}{(2)}, in the sum over $\mathfrak{a}$, the symbol $\mathfrak{a}$ runs through all the ideals of the individual \emph{classes},
\NFolio{3}{410}and the sum $\sum\limits^{\mathfrak a}\dfrac{s-1}{(N\mathfrak a)^s}$ taken over a class $A$ has at $s=1$ a definite nonzero limit, which by \Go{\Here-s-3-111}{\S~111}, 5, is the same for all classes. Thus by \Go{\Here-e-3-113-2}{(2)} we get:
\Weq{e-3-113-3}{3}{\sum\limits^{A}(\delta,A)=0,}
except when $\delta=1$ or $=\Delta$;
\Weq{e-3-113-4}{4}{\sum\limits^{A}(\delta,A)=h,}
when $\delta=1$ or $=\Delta$ [since $(\Delta,A)=1$, \Go{\Here-e-3-104-10}{\S~104, (10)}].

Furthermore, for every class $A_0$ of the principal genus, $(\delta,A_0)=1$, whereas for every class $A$ not in the principal genus there is at least one $\delta_1$ such that $(\delta_1,A)=-1$. Hence, if $2^\nu$ is the number of fundamental divisors,
\Weq{e-3-113-5}{5}{\begin{aligned}
\sum\limits^{\delta}(\delta,A_0) &= 2^{\nu},\\
(\delta_1,A)\sum\limits^{\delta}(\delta,A) &= \sum\limits^{\delta}(\delta\delta_1,A),
\end{aligned}}
and since $\delta\delta_1$ runs through all the fundamental divisors along with $\delta$ (when we reduce $\delta\delta_1$ using the symbolic multiplication of \Go{\Here-s-3-104}{\S~104}),
\[(\delta_1,A)\sum\limits^{\delta}(\delta,A) = \sum\limits^{\delta}(\delta,A).\]
Thus if $(\delta_1,A)=-1$, we have:
\Weq{e-3-113-6}{6}{\sum\limits^{\delta}(\delta,A)=0.}

We can therefore evaluate the double sum
\[\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)\]
in two ways. By \Go{\Here-e-3-113-3}{(3)}, \Go{\Here-e-3-113-4}{(4)} we find:
\Weq{}{7}{\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)=2h,}
and by \Go{\Here-e-3-113-5}{(5)}, \Go{\Here-e-3-113-6}{(6)}:
\Weq{}{8}{\sum\limits^{\delta}\,\sum\limits^{A}(\delta,A)=2^{\nu}g,}
if $g$ denotes the number of classes in the principal genus (and hence in each genus). Comparing gives:
\Weq{}{9}{h=2^{\nu-1}g,}
and thus the theorem:

6. \emph{The number of genera is exactly $2^{\nu-1}$, that is, equal to $\tfrac{1}{2}(Z,R)$, \Go{\Here-s-3-108}{\S~108}, 9.}

\UnitStart{c-3-17}{3}{Chapter 17. Elliptic functions and quadratic forms.}{Volume III, Chapter 17}
\NextFolio{3}{411}\BookHead{Third Book.}{Complex multiplication.}
\NextFolio{3}{413}\ChapterHead{Seventeenth Chapter.}{Elliptic functions and quadratic forms.}
\WSec{3}{114}{Singular periods of the doubly periodic functions.}{Singular periods of the doubly periodic functions.}
If $\varphi(u)$ denotes a doubly periodic function with periods $\omega_1$, $\omega_2$, then, when $n$ denotes an integer, $\varphi(nu)$ has the same periods, and this is the basis of the multiplication of elliptic functions that we considered in the sixth chapter. The question now arises whether there is some other way to choose a multiplier $\mu$ such that $\varphi(\mu u)$ has periods $\omega_1$, $\omega_2$, that is, whether multiplication with a nonintegral multiplier also exists. This is the case if and only if there is a system of integers $a$, $b$, $c$, $\partial$ for which the following equations hold:
\[\begin{aligned}
\mu\,\omega_1 &= a\,\omega_1 + b\,\omega_2,\\
\mu\,\omega_2 &= c\,\omega_1 + \partial\,\omega_2.
\end{aligned}\]

To see more closely what this requires, let us set
\[\omega = \dfrac{\omega_2}{\omega_1}\]
and assume that $\omega$ has positive imaginary part. It follows that:
\[\mu=a+b\omega,\]
\Weq{e-3-114-1}{1}{\Tight \omega=\dfrac{c+\partial\omega}{a+b\omega}.}

As long as $\omega$ is treated as variable, this equation is possible only when $b=c=0$, $a=\partial$, and $\mu$ is therefore an integer.

\NFolio{3}{414}If, on the other hand, equation \Go{\Here-e-3-114-1}{(1)} is not an identity, then $\omega$ is a root of a quadratic equation with integer coefficients:
\Weq{e-3-114-2}{2}{b\,\omega^2 + (a-\partial)\,\omega - c = 0.}
Thus, if we set
\[a\,\partial - b\,c = n,\]
\[\Tight m = -4\,b\,c - (a-\partial)^2 = 4\,n - (a+\partial)^2,\]
we have
\[m \equiv 0 \ \text{ or } \ \equiv -1 \pmod{4},\]
and we find:
\[\omega = \frac{-a+\partial+\sqrt{-m}}{2\,b},\]
\[\Tight \mu = \frac{a+\partial+\sqrt{-m}}{2},\]
\[\Tight n = \frac{a+\partial+\sqrt{-m}}{2}\cdot\frac{a+\partial-\sqrt{-m}}{2},\]
\[\Tight \mu^2 - (a+\partial)\,\mu + n = 0.\]

For $\omega$ to have positive imaginary part, $m$, and still more $n$, must be \emph{positive}, and $\mu$ is a complex integral algebraic number. This explains the name \Example{84}\emph{complex multiplication}.

Conversely, if $\omega$ satisfies a quadratic equation
\Weq{e-3-114-3}{3}{A\,\omega^2 + B\,\omega + C = 0,}
in which $A$, $B$, $C$ are integers and the discriminant
\Weq{e-3-114-4}{4}{D = B^2 - 4\,A\,C}
is negative, then $\omega$ is not real, and one of the two roots of \Go{\Here-e-3-114-3}{(3)} has positive imaginary part. This is the one we take for $\omega$. We then call $\omega$ a root of the quadratic form $(A, B, C)$.

Without loss of generality we can take $A$, $B$, $C$ to have no common divisor and $A$, $C$ to be positive. We can then set up infinitely many relations of the form \Go{\Here-e-3-114-1}{(1)} [or \Go{\Here-e-3-114-2}{(2)}] for $\omega$. We need only take a nonzero integer $x$ and set:
\Weq{e-3-114-5}{5}{\begin{aligned}
b &= A\,x,\\
c &= -\,C\,x,\\
a-\partial &= B\,x.
\end{aligned}}
\NFolio{3}{415}If we also set
\Weq{e-3-114-6}{6}{a+\partial = y,}
it follows that:
\Weq{e-3-114-7}{7}{\begin{aligned}
a&=\frac{y+B\,x}{2},\\
b&=A\,x,\\
c&=-C\,x,\\
\partial&=\frac{y-B\,x}{2},
\end{aligned}}
from which, on setting
\[a\,\partial - b\,c = n,\]
we get:
\Weq{e-3-114-8}{8}{4\,n = y^2 - D\,x^2.}

Thus the number $n$ is decomposed into the two integral complex factors
\[n = \frac{y+x\sqrt{D}}{2}\cdot\frac{y-x\sqrt{D}}{2}.\]
For $\omega$ and $\mu$ we also find:
\[\omega = \frac{-B+\sqrt{D}}{2\,A} = \frac{2\,C}{-B-\sqrt{D}},\]
\[\Tight \mu = a+b\,\omega = \frac{y+\sqrt{D}\,x}{2}.\]

The numbers $x$, $y$ introduced here are subject to just one condition: that $y+B\,x$ and hence also $y-B\,x$ be even, so that $a$, $\partial$ are integers by \Go{\Here-e-3-114-7}{(7)}. Thus if $B$ is even, $y$ must be even, while $x$ is arbitrary; if $B$ is odd, $x$ and $y$ must be taken both even or both odd. By \Go{\Here-e-3-114-4}{(4)} this distinction can also be expressed as follows:
\[\begin{aligned}
\text{1) If }D&\equiv0 \pmod{4}, &\text{then }y&\equiv0 \pmod{2},\\
\text{2) If }D&\equiv1 \pmod{4}, &\text{then }y&\equiv x \pmod{2}.
\end{aligned}\]

If, for given $A$, $B$, $C$, the numbers $a$, $b$, $c$, $\partial$ are to have no common divisor, there are still other conditions to be met:

From \Go{\Here-e-3-114-5}{(5)}, \Go{\Here-e-3-114-6}{(6)} it follows that every common divisor of $a$, $b$, $c$, $\partial$ also divides $x$ and $y$; conversely, every common divisor of $x$ and $y$ also divides $b$, $c$, $2\,a$, $2\,\partial$. So if $a$, $b$, $c$, $\partial$ are to have no common divisor, $x$ and $y$
\NFolio{3}{416}can have no common divisor greater than 2. If the greatest common divisor of $x$ and $y$ is 2, then $b$ and $c$ are even, and $a$, $b$, $c$, $\partial$ are relatively prime if and only if $a$ and $\partial$, and hence $n = a\,\partial - b\,c$ as well, are \emph{odd}.

Apart from the uninteresting case $n=1$, equation \Go{\Here-e-3-114-8}{(8)} has no solution satisfying these conditions in which $x=0$. But if we change the signs of $x$, $y$ together, then $a$, $b$, $c$, $\partial$ become $-a$, $-b$, $-c$, $-\partial$ by \Go{\Here-e-3-114-7}{(7)}\Sic{3x709}, and equation \Go{\Here-e-3-114-1}{(1)} does not change. Thus the transformation $
$ remains unchanged.

For brevity we now call a solution of equation \Go{\Here-e-3-114-8}{(8)} a proper solution, and $n = \frac{1}{4}(y^2-D\,x^2)$ a \emph{proper representation} of $n$, if $x$ and $y$ satisfy the following conditions:

$x$ \emph{is} positive.

\emph{The greatest common divisor of $x$ and $y$ is 1 or 2.}

\emph{If it is $=2$, then $n$ is odd.}

Now if $\omega$ satisfies a given equation \Go{\Here-e-3-114-3}{(3)}, then each system $%
$ uniquely determines a proper solution of \Go{\Here-e-3-114-8}{(8)}. For by \Go{\Here-e-3-114-5}{(5)}, $x$ is the greatest common divisor of $b$, $c$, $a-\partial$, and \Go{\Here-e-3-114-6}{(6)} determines $y$; conversely, a proper solution of \Go{\Here-e-3-114-8}{(8)} completely determines the system $a$, $b$, $c$, $\partial$ by \Go{\Here-e-3-114-7}{(7)}. But we still have to decide whether two \emph{different} proper solutions $x$, $y$ and $x'$, $y'$ can lead to equivalent systems $%
$. According to \Go{\Here-s-3-28}{\S~28}, \Go{\Here-s-3-53}{\S~53}, two systems are understood to be equivalent here if
\Weq{e-3-114-9}{9}{%
$ is a \emph{linear} transformation, so that
\Weq{}{10}{\alpha\,\delta - \beta\,\gamma = 1.}

If we compose both sides of equation \Go{\Here-e-3-114-9}{(9)} on the right with $%
,\]
or, substituting for $a$, $b$, $c$, $\partial$ the expressions \Go{\Here-e-3-114-7}{(7)} and for $a'$, $b'$, $c'$, $\partial'$ the corresponding expressions
\[a' = \frac{y'+B\,x'}{2}, \quad b' = A\,x',\]
\[\Tight c' = -\,C\,x', \qquad \partial' = \frac{y'-B\,x'}{2},\]
we get:
\[%
.\]

It follows that:
\[\begin{array}{r@{}c@{}l}
4\,n\,\alpha &{}={}& y\,y' - D\,x\,x' + B(x'y-y'x),\\
2\,n\,\beta &{}={}& A(x'y-y'x),\\
2\,n\,\gamma &{}={}& -\,C(x'y-y'x),\\
4\,n\,\delta &{}={}& y\,y' - D\,x\,x' - B(x'y-y'x),\\ \hline
2\,n(\alpha-\delta) &{}={}& B(x'y-y'x),\\
2\,n(\alpha+\delta) &{}={}& y\,y' - D\,x\,x'.
\end{array}\]

Now since $A$, $B$, $C$ have no common divisor, $x'y - y'x$ must be divisible by $2n$, and by the last equation $y\,y' - D\,x\,x'$ must also be divisible by $2n$. So we set:
\Weq{e-3-114-11}{11}{\begin{aligned}
x'y - y'x &= 2\,n\,\xi,\\
y\,y' - D\,x\,x' &= 2\,n\,\eta,
\end{aligned}}
and get:
\[\alpha = \frac{\eta+B\,\xi}{2}, \qquad \beta = A\,\xi,\]
\[\Tight \gamma = -\,C\,\xi, \qquad \delta = \frac{\eta-B\,\xi}{2},\]
from which it follows by (10) that:
\Weq{e-3-114-12}{12}{\eta^2 - D\,\xi^2 = 4.}

Solving equations \Go{\Here-e-3-114-11}{(11)} for $x'$ and $y'$ gives:
\Weq{e-3-114-13}{13}{\begin{aligned}
2\,x' &= \xi\,y + \eta\,x,\\
2\,y' &= \eta\,y + D\,\xi\,x.
\end{aligned}}

If $-D > 4$, \Go{\Here-e-3-114-12}{(12)} has only the two solutions
\Weq{e-3-114-14}{14}{\xi = 0, \qquad \eta = \pm 2,}
\NFolio{3}{418}and since $x$ and $x'$ are to be positive, we find:
\[x' = x, \quad y' = y, \quad (\eta = + 2).\]

But if $-D = 4$, \Go{\Here-e-3-114-12}{(12)} also has the solution
\[\xi = \pm 1, \quad \eta = 0,\]
and by \Go{\Here-e-3-114-13}{(13)} we have:
\[\begin{aligned}
y' &= \mp 2\,x, \\
x' &= \pm \frac{y}{2},
\end{aligned}\]
with the sign of $\xi$\Sic{3x711} chosen so that $x'$ is positive.

Finally, if $-D = 3$, besides \Go{\Here-e-3-114-14}{(14)} we have the solutions
\[\xi = \pm 1, \quad \eta = \pm 1,\]
in which, to begin with, both signs are arbitrary.

But then \Go{\Here-e-3-114-13}{(13)} gives:
\[\begin{aligned}
\pm 2\,x' &= x \pm y, \\
\pm 2\,y' &= y \mp 3\,x,
\end{aligned}\]
and there are two ways to choose the signs so that $x'$ is positive. Thus we have the theorem:

I. {\itshape For a given equation \Go{\Here-e-3-114-3}{(3)}, every proper solution of equation \Go{\Here-e-3-114-8}{(8)} leads to a transformation $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ of the $n$th order. In general, different solutions of \Go{\Here-e-3-114-8}{(8)} lead to inequivalent systems $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$. In the two exceptional cases $D = -4$ and $D = -3$, two or three different solutions of \Go{\Here-e-3-114-8}{(8)} at a time lead to equivalent systems.}

If we let $k$ denote a number that in general is \emph{equal to the number of proper solutions} of \Go{\Here-e-3-114-8}{(8)}, but for $D = -4$ and $D = -3$ is \emph{half} or a \emph{third} of the number of these solutions, we can state theorem I as follows:

II. {\itshape From an equation \Go{\Here-e-3-114-3}{(3)} we can derive $k$ inequivalent systems $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ that satisfy equation \Go{\Here-e-3-114-1}{(1)}.}

\WSec{3}{115}{The singular values of the invariant $j(\omega)$.}{The singular values of the invariant j(ω).}
The question that first interests us is that of the \emph{values of the modular functions} of $\omega$ for the
\NFolio{3}{419}special values of the argument $\omega$ that we considered in the preceding section. On these depend the moduli of the elliptic functions that admit complex multiplication. Following Kronecker, we call them \emph{singular moduli}. Accordingly, we shall also speak of the \emph{singular values of the modular functions}, and in particular of the \emph{singular invariants} $j(\omega)$, meaning the values that these functions take \emph{when $\omega$ is the root} (with positive imaginary part) of a \emph{quadratic form with negative discriminant}.

If $\omega$ satisfies equation \Go{\Here-e-3-114-3}{(3), \S~114}, and $a, b, c, \partial, n$ are determined as in the preceding section, we have, first of all:
\Weq{e-3-115-1}{1}{j(\omega) = j\left(\frac{c + \partial\,\omega}{a + b\,\omega}\right).}
Thus if
\Weq{e-3-115-2}{2}{F_n(u, v) = 0}
is the invariant equation for the degree of transformation $n$ (\Go{\Here-s-3-69}{\S~69}), then \Go{\Here-e-3-115-2}{(2)} is satisfied when $a, b, c, \partial$ have no common divisor and we set
\Weq{}{3}{u = j(\omega), \quad v = j\left(\frac{c + \partial\,\omega}{a + b\,\omega}\right) = u.}
This brings us to the first main theorem of this theory:

III. \emph{The singular value}
\[u = j(\omega)\]
\emph{is a root of the algebraic equation:}
\Weq{e-3-115-4}{4}{F_n(u, u) = 0.}

Conversely, if $u$ is a root of equation \Go{\Here-e-3-115-4}{(4)}, then when we determine $\omega$ from the equation $j(\omega) = u$, one of the values of $v$ satisfying equation \Go{\Here-e-3-115-2}{(2)} is also $= u$, and so an equation of the form \Go{\Here-e-3-115-1}{(1)} holds. By \Go{\Here-s-3-53}{\S~53} this means that $\omega$ is equivalent to $\dfrac{c + \partial\,\omega}{a + b\,\omega}$, which gives an equation of the form \Go{\Here-e-3-114-3}{\S~114, (3)}. Thus we have the complement to III:

IV. \emph{Every root of \Go{\Here-e-3-115-4}{(4)} is a singular invariant.}

\NFolio{3}{420}If $\tau$ is a variable with positive imaginary part and $v$ is also a variable, then by \Go{\Here-s-3-69}{\S~69}, $F_n[v, j(\tau)]$ splits into the linear factors
\[v - j\left(\frac{c + \partial\,\tau}{a + b\,\tau}\right),\]
where $\left(\begin{smallmatrix}a, & b\\ c, & \partial\end{smallmatrix}\right)$ runs through a complete system of representatives of inequivalent transformations of degree $n$, and consequently $F_n(u, u)$ can be decomposed into the factors
\Weq{e-3-115-5}{5}{j(\tau) - j\left(\frac{c + \partial\,\tau}{a + b\,\tau}\right)}
if we set $u = j(\tau)$.

From theorem II, \Go{\Here-s-3-114}{\S~114}, however, it follows that when we set $\tau = \omega$, $k$ of the factors \Go{\Here-e-3-115-5}{(5)} vanish. But we can also conclude that the quotient
\Weq{e-3-115-6}{6}{\dfrac{j(\tau) - j\left(\dfrac{c + \partial\,\tau}{a + b\,\tau}\right)}{j(\tau) - j(\omega)}}
remains finite and nonzero at $j(\tau) = j(\omega)$. For if we differentiate numerator and denominator with respect to $\tau$ and then set $\tau = \omega$, we get the limit:
\[1 - \frac{n}{(a + b\,\omega)^2} = \frac{2\sqrt{D}\,x}{y + \sqrt{D}\,x},\]
which is nonzero.

The invariant $j(\omega)$ does not change when $\omega$ is replaced by an equivalent number, but has a different value for every other number $\omega$. It belongs, then, not to the individual form $(A, B, C)$ but to the entire \emph{class} of equivalent forms, and is therefore called the \Example{80}\emph{class invariant}.

Moreover, the number $k$ depends not on the coefficients $A, B, C$ but only on $D$ and $n$, so it is the same for all primitive forms of discriminant $D$. We now introduce the following function of the variable $u$: let $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_h$ denote a complete system of inequivalent numbers of discriminant $D$, that is, the system of roots of a system of inequivalent forms $(A, B, C)$ of discriminant $D$. We set
\Weq{}{7}{H_m(u) = [u - j(\omega_1)]\,[u - j(\omega_2)]\,\ldots\,[u - j(\omega_h)],}
\NFolio{3}{421}where, as we shall often do from now on, we have set
\Weq{}{8}{m = -D,}
so that $m$ denotes a positive integer.

This function, which is very important for what follows, is called the \emph{class function}. The roots of the equation
\Weq{}{9}{H_m(u) = 0}
are the class invariants of discriminant $D = -m$, and the equation is therefore called the \Example{79}\emph{class equation}.

The degree $h$ of the class equation is equal to the number of primitive classes of quadratic forms of discriminant $D$. If we now consider the quotients \Go{\Here-e-3-115-6}{(6)}, we can conclude from all this:

V. \emph{The function $F_n(u, u)$ is divisible by $[H_m(u)]^k$, and the quotient is relatively prime to $H_m(u)$.}

We can therefore decompose the function $F_n(u, u)$ into factors, and if $C$ is a constant equal to the coefficient of the highest power $u^N$ of $u$, we get:
\Weq{e-3-115-10}{10}{F_n(u, u) = C\,H_m^k(u)\,H_{m'}^{k'}(u)\,H_{m''}^{k''}(u) \ \ldots,}
where the product extends over all positive integers $m, m', m'', \ldots$ for which the equation \Go{\Here-e-3-114-8}{\S~114, (8)},
\Weq{}{11}{4\,n = y^2 + m\,x^2}
admits proper solutions, and $k, k', k'', \ldots$ denote the number of these solutions in each case (with the modification given there for the two exceptional cases $D = -4$, $D = -3$).

First we must determine the degree $N$ of the equation $F_n(u, u) = 0$\Sic{3x713}.

If we choose the representatives in \Go{\Here-e-3-115-5}{(5)} as in \Go{\Here-s-3-69}{\S~69}, we get:
\Weq{e-3-115-12}{12}{F_n[j(\tau), j(\tau)] = \prod\left[j(\tau) - j\left(\frac{c + \partial\,\tau}{a}\right)\right].}

Here $a, \partial$ range over all pairs of positive integers satisfying $a\,\partial = n$, and $c$ runs through a system of residues modulo $a$, excluding values not relatively prime to the greatest common divisor $e$ of $a$ and $\partial$, so that the number of values of $c$ corresponding to a decomposition of $n$ into the two factors $a$ and $\partial$ is $a\,\varphi(e){:}e$. Now if $N$ is the degree of $F_n(u, u)$ and $C$ the coefficient of the highest power of $u$, then the expansion
\NFolio{3}{422}of $F_n[j(\tau), j(\tau)]$ in powers of $q=e^{\pi i \tau}$ begins with $Cq^{-2N}$ [\Go{\Here-e-3-69-4}{\S~69, (4)}].

So if we expand the factors on the right of \Go{\Here-e-3-115-12}{(12)} in the same way, we can determine both $C$ and $N$.

For a factor on the right of \Go{\Here-e-3-115-12}{(12)}\Sic{3x714},
\[j(\tau) - j\left(\frac{c+\partial\tau}{a}\right),\]
we have the following leading terms of the expansion:
\[\begin{array}{lll}
1. & -q^{-\frac{2\partial}{a}} e^{-\frac{2\pi i c}{a}}, & \partial > a,\\
2. & q^{-2}, & \partial < a,\\
3. & q^{-2}\left(1-e^{-\frac{2\pi i c}{a}}\right), & \partial = a.
\end{array}\]

Let us first assume that $n$ is not a square. Then case 3 does not occur, and we have
\[N = \sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e) + \sum\limits_{\partial < a} \frac{a}{e}\varphi(e),\]
or, what is the same thing,
\Weq{e-3-115-13}{13}{N = 2\sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e).}

By case 1, $C$ is in any event an $n$th root of unity, and since it is also a rational number, it must be $=\pm 1$.

If now $n$ is a square, there are $\varphi(\sqrt{n})$ factors of type 3, and we get:
\Weq{e-3-115-14}{14}{N = 2\sum\limits_{\partial > a} \frac{\partial}{e}\varphi(e) + \varphi(\sqrt{n}).}

In this case $C$ is again nonzero, but is not equal to $\pm 1$. We do not need to determine the value of $C$ more precisely in this case. (As follows from cyclotomy, it is always a divisor of $\sqrt{n}$.)

If, in particular, $n$ is a prime, then
\Weq{e-3-115-15}{15}{N = 2n.}

We can always choose $x$ and $y$ to satisfy the conditions of \Go{\Here-s-3-114}{\S~114} and make $n = \frac{1}{4}(y^2+mx^2)$ a nonsquare. To do this, take $x$ divisible by 4 and $y$ divisible by 2 but not by 4, and in addition take $y$ to have no odd common divisor with $mx^2$. If then $\frac{1}{4}(y^2+mx^2)$ is a square $M^2$,
\NFolio{3}{423}it has an odd prime-square divisor $p^2$ that does not divide $y^2$, and we have
\[(y+4\lambda p)^2 + m x^2 = 4M^2 + 8\lambda y p + 16\lambda^2 p^2.\]
If $\lambda$ is not divisible by $p$, this number is divisible by $p$ but not by $p^2$, so it cannot be a square. Moreover, we can choose $\lambda$ so that $y+4\lambda p$ has no odd common divisor with $x$, and thus the conditions of \Go{\Here-s-3-114}{\S~114} are satisfied. Accordingly, for every $m$, $j(\omega)$ satisfies an equation $F_n(u,u) = 0$\Sic{3x716} in which $C=\pm 1$, and hence by Vol. II, \Go{\Here-s-2-133}{\S~149}, we have:

VI. \emph{The class invariants are integral algebraic numbers.}

\WSec{3}{116}{Class number relations.}{Class number relations.}
If we equate the degrees found in this way for the two sides of equation \Go{\Here-e-3-115-10}{(10), \S~115}, we get the formula
\Weq{}{1}{N = hk + h'k' + h''k'' + \cdots,}
\Weq{e-3-116-2}{2}{\Tight \sum h k = 2\sum \frac{\partial}{e}\varphi(e) + \varphi(\sqrt{n}),}
where we are to take $\varphi(\sqrt{n})=0$ if $n$ is not a square, and $N$ is determined by \Go{\Here-e-3-115-13}{(13)}, \Go{\Here-e-3-115-14}{(14)}, or \Go{\Here-e-3-115-15}{(15) of the preceding section}. This is \emph{Kronecker's \Example{82}class number relation}, which we shall put into a somewhat more convenient form\footnote{The class number relations, of which the one derived here is only the simplest case, were discovered by Kronecker (Crelles Journal, vol. 57) and considerably generalized by Gierster (Mathematische Annalen, vols. 21, 22) and Hurwitz (ibid., vol. 25).}.

Along with $n$ we consider all values $n'$ that result from $n$ when a square factor is removed, form equation \Go{\Here-e-3-116-2}{(2)} for them, and add all the results. The only value to exclude, if $n$ is a square, is $n'=1$, since $F_1(u,u)=0$.

Let $\delta^2$, then, be any square factor of $n$ different from $n$ itself, and let
\[n = n'\delta^2.\]

If we decompose $n'$ into two factors $n' = a'\partial'$ and denote the greatest common divisor of $\partial'$ and $a'$ by $e'$, then
\Weq{}{3}{\Folio{3}{424}\sum N' = 2\sum\limits^{\delta}\sum\limits_{\partial' > a'}^{\partial'} \frac{\partial'}{e'}\varphi(e') + \sum\limits^{n'} \varphi(\sqrt{n'}),}
where $\delta^2$ runs through all square factors of $n$ (with the possible exception of $n$ itself).

If we now set
\[\partial'\delta = \partial, \quad a'\delta = a, \quad e'\delta = e,\]
then $a\partial = n$, and $e$ is the greatest common divisor of $a$ and $\partial$; at the same time $\partial' > a'$ implies that $\partial > a$. Conversely, from each decomposition $a\partial$ of $n$ and each divisor $e'$ of $e$, we get a decomposition $a'\partial'$ of $n'$, in which
\[\delta = \frac{e}{e'}, \quad \partial' = \frac{\partial e'}{e}, \quad a' = \frac{a e'}{e}.\]
Accordingly,
\Weq{}{4}{\sum N' = 2\sum\limits_{\partial>a} \frac{\partial}{e} \sum \varphi(e') + \sum\limits^{n'} \varphi(\sqrt{n'}).}

Here we use the number-theoretic relation $\sum \varphi(\partial) = n$, in which the sum extends over all divisors of $n$. Let us first assume that $n$ is not a square. Then none of the $n'$ is a square either, and $\varphi(\sqrt{n'})=0$. Hence, since $\sum \varphi(e') = e$, we get
\Weq{}{5}{\sum N' = 2\sum\limits_{\partial>\sqrt{n}} \partial.}

If, on the other hand, $n$ is a square, $e'$ still runs through all the divisors of $e$, while $\sqrt{n'}$ runs through all the divisors of $\sqrt{n}$ except 1. In this case we get:
\Weq{}{6}{\sum N' = 2\sum\limits_{\partial>\sqrt{n}} \partial + \sqrt{n} - 1.}

In both cases $\partial$ runs through all divisors of $n$ that are \emph{greater than} $\sqrt{n}$.

We still have to sum the expressions $\sum k h$ for the different values of $n'$ or $\delta$. But if we set $n = \delta^2 n'$, then from each proper solution of
\Weq{e-3-116-7}{7}{4n' = y'^2 + m x'^2,}
by multiplying by $\delta^2$, we get a solution of
\Weq{e-3-116-8}{8}{4n = y^2 + m x^2,}
(an improper one if $\delta > 1$), namely:
\[y = \delta y', \quad x = \delta x'.\]

\NFolio{3}{425}Conversely, if any solution $x, y$ of \Go{\Here-e-3-116-8}{(8)} is given, then $4n$ is divisible by the square of every common divisor of $x$ and $y$. We denote by $\delta$ the greatest of the common divisors of $x, y$ whose \emph{square} also divides $n$, so it is either the greatest common divisor of $x, y$ or half of it, and set
\[y = \delta y', \quad x=\delta x',
\Sic{3x717}\]
thus getting a \emph{proper solution} of \Go{\Here-e-3-116-7}{(7)}.

So if we take for $-m$ all discriminants for which equation \Go{\Here-e-3-116-8}{(8)} has solutions at all, and let $k$ be the \emph{number} of these solutions (with positive $x$), and $h(m)$ the class number of primitive forms of discriminant $-m$, we get the formula
\Weq{e-3-116-9}{9}{\sum k\, h(m) = 2\sum \partial,}
if $n$ is not a square,
\[= 2\sum \partial + \sqrt{n} - 1\]
if $n$ is a square.

Here we must still remember that in the two exceptional cases $m=3$, $m=4$, the $k$ in \Go{\Here-s-3-115}{\S~115} meant only a third or half of the number of proper solutions of \Go{\Here-e-3-116-8}{(8)}.

To account for this, we shall now take $k$ to be the total number of solutions of \Go{\Here-e-3-116-8}{(8)}, but set
\[h(3) = \tfrac{1}{3}, \quad h(4) = \tfrac{1}{2}\]
[instead of $h(3)=1$, $h(4)=1$].

We should also note that in forming the sum \Go{\Here-e-3-116-9}{(9)}, we did not count the solutions belonging to the value $n'=1$. This matters only when $n$ is a square. Then equation \Go{\Here-e-3-116-7}{(7)},
\[4 = y'^2 + m x'^2,\]
has only the following proper solutions:
\[\begin{array}{lllll}
m=3: & x'=1, & y'=\pm 1, & k=2, & h=\tfrac{1}{3},\\
m=4: & x'=1, & y'=0, & k=1, & h=\tfrac{1}{2}.
\end{array}\]
So if we wished to remove this exception, we would have to add to \Go{\Here-e-3-116-9}{(9)}:
\[\sum k h, \text{ referred to } n'=1, = \tfrac{1}{2}+\tfrac{2}{3} = \tfrac{7}{6}.\]

\NFolio{3}{426}The formula now reads:
\Weq{e-3-116-10}{10}{\sum k\, h(m) = 2\sum\partial,}
if $n$ is not a square,
\[= 2\sum\partial + \sqrt{n} + \tfrac{1}{6}\]
if $n$ is a square.

We break the sum on the left of \Go{\Here-e-3-116-10}{(10)} into its individual terms by taking each solution of equation \Go{\Here-e-3-116-8}{(8)} separately. This gives a sum of expressions $h(m)$, in which, however, the same $m$ occurs as many times as \Go{\Here-e-3-116-8}{(8)} has solutions. Now one of the solutions gives
\[m = \frac{4n-y^2}{x^2},\]
and this occurs \emph{once} when $y=0$, and twice when $y$ is nonzero (with $+y$ and $-y$). But the number of primitive classes of discriminant $-m$ is equal to the number of imprimitive classes of discriminant $-x^2m$ with divisor $x$. Thus if we now (in contrast to the preceding formula) let $h(m)$ denote the \emph{total number} of classes of discriminant $-m$ (primitive and imprimitive), we get from \Go{\Here-e-3-116-10}{(10)}:
\Weq{}{11}{\begin{aligned}
&h(4n) + 2h(4n-1) + 2h(4n-4) + 2h(4n-9) + \cdots \\
&= 2\sum\limits_{\partial>\sqrt{n}}\partial, \quad (n \text{ not a square}), \\
&= 2\sum\limits_{\partial>\sqrt{n}}\partial + \sqrt{n} + \tfrac{1}{6}, \quad (n \text{ a square}).
\end{aligned}}

On the left the sum of the $h(4n-y^2)$ is to be continued as long as $4n-y^2$ remains positive, and on the right $\partial$ runs through all divisors of $n$ that are greater than $\sqrt{n}$.

\emph{We must bear in mind, however, that the forms $(x,0,x)$ are counted with weight only $\frac{1}{2}$ each, and $(x,x,x)$ with weight $\frac{1}{3}$,} since they arise from the representations of $4n$ with discriminant $m=-4,-3$.

\WSec{3}{117}{Arithmetic nature of the class function $H_m(u)$.}{Arithmetic nature of the class function Hm(u).}
Let us now return to equation \Go{\Here-e-3-115-10}{(10), \S~115}, to infer from it the nature of the coefficients of the class equation $H_m(u)=0$. First, however, we consider the two special cases: $m=4$ and $m=3$.

\NFolio{3}{427}If we set, as in \Go{\Here-e-3-54-4}{\S~54, (4)},
\[\gamma_2(\omega) = \sqrt[3]{j(\omega)}, \quad \gamma_3(\omega) = \sqrt[2]{j(\omega)-1728},\]
then from \Go{\Here-e-3-54-14}{\S~54, (14)} we get:
\[\gamma_3(i) = -\gamma_3(i), \quad \text{hence} \quad \gamma_3(i) = 0.\]

Moreover, by the same formula, if we set
\[\varrho = \frac{-1+i\sqrt{3}}{2}, \qquad \varrho+1 = \frac{-1}{\varrho},\]
then
\[\gamma_2(\varrho+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\varrho) = \gamma_2\left(-\frac{1}{\varrho}\right) = \gamma_2(\varrho),\]
so $\gamma_2(\varrho) = 0$, and we get
\Weq{}{1}{\begin{aligned}
H_3(u) &= u, & j(\varrho) &= 0, \\
H_4(u) &= u-1728, & j(i) &= 1728.
\end{aligned}}

The two functions $H_3(u)$ and $H_4(u)$ thus have rational integer coefficients. We can now prove this property for all $H_m$ by complete induction.

First we note that once we have proved that $H_m(u)$ has \emph{rational} coefficients, it follows at once that the coefficients are \emph{rational integers} (the first $=1$). For these coefficients are integral algebraic numbers (by \Go{\Here-s-3-115}{\S~115}, VI) and consequently, if rational, are \emph{rational integers}. Now we consider the largest values of $m$ that occur in equation \Go{\Here-e-3-115-10}{(10), \S~115}. These are
\[\begin{aligned}
m &= 4n, & x &= 1, & y &= 0, & k &= 1, \\
m &= 4n-1, & x &= 1, & y &= \pm 1, & k &= 2.
\end{aligned}\]

Thus $F_n(u,u)$\Sic{3x718} contains the two factors $H_{4n}(u)$, $H_{4n-1}(u)^2$, and all its other factors are $H_m(u)$ with $m<4n-1$. If we assume that these last factors have already been proved to have rational coefficients, it follows that
\[H_{4n}(u)\, H_{4n-1}(u)^2 = \Phi(u)\]
has rational coefficients. So to find $H_{4n-1}(u)$ we have only to find the greatest common divisor of $\Phi(u)$ and $\Phi'(u)$, which can be done by rational computation. In this way $H_{4n}(u)$ too has been found by rational means, and since $H_3(u)$ and $H_4(u)$ have rational coefficients, it follows in general that:

VII. \emph{The class functions $H_m(u)$ have rational integer coefficients.}

\NextFolio{3}{428}\WSec{3}{118}{Composition of the quadratic forms.}{Composition of the quadratic forms.}
Since in the algebraic theory of the class equation we shall rely on the theory of composition of quadratic forms, we begin with the following remarks about it:

Two primitive forms $\varphi_1=(a_1,b_1,c_1)$, $\varphi_2=(a_2,b_2,c_2)$ of discriminant $-m$ are called \emph{concordant} (in agreement, concordantes) when $a_1,a_2,\tfrac{1}{2}(b_1+b_2)$ have no common divisor. Thus $\varphi_1$ and $\varphi_2$ are certainly concordant if $a_1,a_2$ already have no common divisor, and since, when only the classes $k_1,k_2$ of $\varphi_1,\varphi_2$ are given, we can always choose $\varphi_1,\varphi_2$ in their classes in this way, it follows that in any two classes (which may also be identical) we can always find two concordant forms. If this assumption is satisfied, it then follows from
\[\tfrac{1}{4}(b_1^2-b_2^2) = \tfrac{1}{2}(b_1-b_2)\cdot\tfrac{1}{2}(b_1+b_2) = a_1c_1-a_2c_2\]
that $\tfrac{1}{2}(b_1-b_2)$ is divisible by the greatest common divisor $\delta$ of $a_1,a_2$, and hence that the two congruences
\Weq{e-3-118-1}{1}{b' \equiv b_1 \pmod{2a_1}, \quad b' \equiv b_2 \pmod{2a_2}}
can always be satisfied.

For the first of them gives $b'=b_1+2\lambda a_1$, so we have to find $\lambda$ from the congruence
\[\tfrac{1}{2}(b_1-b_2) + a_1\lambda \equiv 0 \pmod{a_2},\]
which always has a solution. If $\mu$ is the least common multiple of $a_1$ and $a_2$, so that $a_1a_2=\mu\delta$, then by \Go{\Here-e-3-118-1}{(1)} we may still replace $b'$ by $b=b'+2\mu h$, with $h$ an arbitrary integer. Now since $\tfrac{1}{4}(b_1^2+m)$ is divisible by $a_1$ and $\tfrac{1}{4}(b_2^2+m)$\Sic{3x719} by $a_2$, $\tfrac{1}{4}(b'^2+m)$ is divisible by $\mu$. If we determine $h$ from the congruence
\[\frac{b'^2+m}{4\mu} + b'h \equiv 0 \pmod{\delta},\]
which always has a solution since $b'$ is by assumption relatively prime to $\delta$, then $b^2+m=4a_1a_2c$ will be divisible by $4a_1a_2$. The two classes $k_1,k_2$ are then represented by
\[\varphi_1=(a_1,b,a_2c), \quad \varphi_2=(a_2,b,a_1c),\]
and the form
\[\varphi = \varphi_1\varphi_2 = (a_1a_2,b,c)\]
\NFolio{3}{429}is composed from $\varphi_1\varphi_2$. The form $\varphi$ belongs to a class $k$ called the class \emph{composed} from $k_1,k_2$.

Let us take $\varphi=(a,b,c)$ so that $a$ is relatively prime to $m$. Then $b$ is also relatively prime to $a$ (because $m=4ac-b^2$). If $a=a_1a_2$, then $(a_1,b,ca_2)$, $(a_2,b,ca_1)$ are also \Example{38}concordant primitive forms, and we get the composition
\[(a,b,c) = (a_1,b,ca_2),\ (a_2,b,ca_1).
\Sic{3x720}\]
Repeatedly applying this theorem leads to the result:

I. \emph{The form $\varphi=(a,b,c)$, if $a$ is relatively prime to $m$, can be composed from forms whose first coefficients are primes, namely the prime factors of $a$.}

One of these components, say
\[(p,b,acp^{-1}),\]
can be replaced by an equivalent form $(p,b',c'p^g)$ whose third coefficient $c'p^g$ is divisible by an arbitrarily high power of $p$.

To prove this we use the symbol $\sim$ for equivalence and have
\[(p,b,cp^{g-1}) \sim (p,b+2\lambda p^g,c'p^g),\]
where, since the discriminants are equal, $c'$ is to be determined from
\[pc' = c+\lambda b+\lambda^2 p^g.\]
Now since $b$ is not divisible by $p$, we can find $\lambda$ from the congruence $c+\lambda b \equiv 0 \pmod{p}$, and $c'$ comes out an integer. Taking (I) into account, this proves:

II. \emph{In every class $k$ of primitive forms of discriminant $D$ we can find a representative $\varphi$ that can be composed from forms}
\[P=(p,b,p^gc),\]
\emph{where $p$ is a prime not dividing $D$, and $g$ is an arbitrary exponent.}

The form $P$ is easily composed with itself. For in the sense of composition we have, when $g>\nu$:
\[(p^\nu,b,p^{g-\nu}c)(p,b,p^gc) = (p^{\nu+1},b,p^{g-\nu-1}c),\]
and hence, by passing from $\nu-1$ to $\nu$:
\Weq{}{2}{P^\nu = (p^\nu,b,p^{g-\nu}c).}

\NFolio{3}{430}In the chain of compositions
\Weq{}{3}{P,\ P^2,\ P^3,\ \ldots}
there may occur a form belonging to the \emph{principal class}, and hence equivalent to $(1,\,0,\,\tfrac14 m)$ or $[1,\,1,\,\tfrac14(m+1)]$. If this happens at $P^{\varepsilon}$, then $p^{\varepsilon}$ can be represented by the principal form, and there is a \emph{proper} representation
\Weq{e-3-118-4}{4}{4\,p^{\varepsilon} = y^2 - D\,x^2.}
Conversely, if such a representation is possible, there is a form $(p^{\varepsilon},\,b,\,c)$ in the principal class.

\emph{If $\varepsilon$ is the least positive exponent for which equation \Go{\Here-e-3-118-4}{(4)} has a proper solution, then $\varepsilon$ is called the index of $p$, and $p$ belongs to the exponent $\varepsilon$.}

If
\Weq{e-3-118-5}{5}{P = (p,\,b,\,p^{\varepsilon-1}c),}
then
\[b^2 \equiv D \pmod{4\,p^{\varepsilon}},\]
and when this condition is met the third coefficient of the form $(p,\,b,\,c')$ of discriminant $D$ is divisible by $p^{\varepsilon-1}$. Form \Go{\Here-e-3-118-5}{(5)} is preserved if we replace $b$ by any number $b'$ congruent to it modulo $2\,p^{\varepsilon}$. Thus if $a$ is not divisible by $p$ and
\[\varphi = (a,\,B,\,C)\]
is any form of discriminant $D$ concordant with $P$, the two congruences
\[x \equiv b \pmod{2\,p^{\varepsilon}}, \quad x \equiv B \pmod{2\,a}\]
can be satisfied simultaneously, and if we then put this $x$ in place of $b$ and $B$, it follows that:

III. \emph{If $l$ is the class of $P$ and $k$ is an arbitrary class of discriminant $D$, we can choose in $l$ and $k$ the representatives:}
\Weq{}{6}{(p,\,b,\,a\,c\,p^{\varepsilon-1}),\quad (a,\,b,\,c\,p^{\varepsilon}),}
\emph{and in the composed class $lk$ we get a representative}
\Weq{}{7}{(a\,p,\,b,\,p^{\varepsilon-1}c).}
\emph{So if}
\[\omega = \frac{-b+\sqrt{-m}}{2\,a}\]
\emph{is a root of the class $k$, then $\omega\colon p$ is a root of the class} $lk$.

\NextFolio{3}{431}\WSec{3}{119}{The discriminant of the invariant equation.}{The discriminant of the invariant equation.}
We now ask when an invariant equation
\Weq{e-3-119-1}{1}{F_p(v,\,u) = 0,}
with $p$ a prime number, has two or more equal roots $v$ for $u = j(\omega)$, or when two or more of the $p+1$ quantities
\Weq{e-3-119-2}{2}{j(p\,\omega),\quad j\!\left(\frac{\omega+c}{p}\right),\quad c = 0,\,1,\,\ldots,\,p-1}
are equal. This happens if and only if two of the $p+1$ quantities
\Weq{e-3-119-3}{3}{p\,\omega,\quad \frac{\omega+c}{p}}
are equivalent. Thus $\omega$ must in any case satisfy a quadratic equation with integer coefficients and negative discriminant $D=-m$, which we take in the form
\Weq{e-3-119-4}{4}{A\,\omega^2 + B\,\omega + C = 0,\quad 4\,A\,C - B^2 = m > 0,}
where $A,\,B,\,C$ have no common divisor.

If we replace $\omega$ by an equivalent number, and so replace \Go{\Here-e-3-119-4}{(4)} by an equivalent equation, the quantities \Go{\Here-e-3-119-2}{(2)} merely change places among themselves. This does not affect the question of the \emph{number} of equal roots of \Go{\Here-e-3-119-1}{(1)}, and we may therefore assume that $A$ is not divisible by $p$. Now if, to begin with, $p\,\omega$ is equivalent to $\dfrac{\omega+c}{p}$, then:
\Weq{}{5}{\frac{\omega+c}{p} = \frac{\gamma+\delta\,p\,\omega}{\alpha+\beta\,p\,\omega},\quad \alpha\,\delta-\beta\,\gamma = 1.}

If we write this equation as
\Weq{}{6}{\beta\,p\,\omega^2 + (\alpha+\beta\,c\,p-\delta\,p^2)\,\omega + c\,\alpha-\gamma\,p = 0,}
comparison with \Go{\Here-e-3-119-4}{(4)} shows, since $A$ was assumed not to be divisible by $p$, that $\alpha$ must be divisible by $p$ and hence $=p\,\alpha'$, and that there is an integer $x$ satisfying the conditions:
\Weq{}{7}{\beta = A\,x,\quad \alpha'+\beta\,c-\delta\,p = B\,x,\quad c\,\alpha'-\gamma = C\,x.}

If we also set
\Weq{}{8}{\alpha'-\beta\,c+\delta\,p = y,}
it follows that
\Weq{}{9}{\begin{aligned}
2\,\alpha' &= B\,x+y,\\
2\,(\beta\,c-\delta\,p) &= B\,x-y,
\end{aligned}}
\NFolio{3}{432}and from
\Weq{e-3-119-10}{10}{p\,\alpha'\,\delta-\beta\,\gamma = 1}
we then get:
\Weq{e-3-119-11}{11}{y^2+m\,x^2 = 4.}

We must rule out the value $x=0$, since otherwise we would have $\beta=0$, contrary to equation \Go{\Here-e-3-119-10}{(10)}, and we can take $x$ positive without loss of generality. Moreover, since $m$ must be either $\equiv 0$ or $\equiv 3$ modulo 4, only the following two possibilities remain for satisfying \Go{\Here-e-3-119-11}{(11)}:
\[1.\quad m=3,\quad x=1,\quad y=\pm 1.\]

Since there is only one class of forms for discriminant $-3$, we can take $A=1,\,B=1,\,C=1$, that is, take $\omega$ to be the imaginary cube root of unity $e^{\frac{2\pi i}{3}}$, and by taking $y=+1$ and $=-1$ we get three equivalent quantities among \Go{\Here-e-3-119-3}{(3)}:
\Weq{e-3-119-12}{12}{p\,\omega,\quad \frac{\omega}{p},\quad \frac{\omega+1}{p}.}
We can also see this from the equations
\[\frac{\omega}{p} = \frac{-1}{p+p\,\omega}, \quad \frac{\omega+1}{p} = \frac{-1}{p\,\omega},\]
which make the equivalence of the three quantities \Go{\Here-e-3-119-12}{(12)} obvious.
\[2.\quad m=4,\quad x=1,\quad y=0.\]

Since there is only one class of forms in this case as well, we can take $B=0,\,A=C=1$, that is, $\omega=i$, and find the two equivalent values:
\[p\,\omega,\quad \frac{\omega}{p},\]
as also follows from the equation
\[p\,\omega = \frac{-p}{\omega}.\]

Suppose further that two of the values \Go{\Here-e-3-119-3}{(3)},
\[\frac{\omega+c}{p}, \quad \frac{\omega+c'}{p},\]
are equivalent, so that we have an equation:
\Weq{}{13}{\frac{\omega+c}{p} = \frac{\gamma\,p+\delta\,(\omega+c')}{\alpha\,p+\beta\,(\omega+c')}, \quad \alpha\,\delta-\beta\,\gamma = 1,}
\NFolio{3}{433}or
\Weq{}{14}{\beta\,\omega^2 + (\beta\,c'+\beta\,c+\alpha\,p-\delta\,p)\,\omega + \beta\,c\,c'+\alpha\,c\,p-\delta\,c'\,p-\gamma\,p^2 = 0.}
Comparison with \Go{\Here-e-3-119-4}{(4)} gives
\Weq{e-3-119-15}{15}{\begin{aligned}
\beta &= A\,x,\\
\beta\,c'+\beta\,c+\alpha\,p-\delta\,p &= B\,x,\\
\beta\,c\,c'+\alpha\,c\,p-\delta\,c'\,p-\gamma\,p^2 &= C\,x,
\end{aligned}}
and if we again set
\Weq{e-3-119-16}{16}{\beta\,c'-\beta\,c+\alpha\,p+\delta\,p = y,}
we get:
\Weq{e-3-119-17}{17}{\begin{aligned}
2\,(\beta\,c'+\alpha\,p) &= B\,x+y,\\
2\,(\beta\,c-\delta\,p) &= B\,x-y.
\end{aligned}}

This gives:
\Weq{e-3-119-18}{18}{y^2+m\,x^2 = 4\,p^2.}

If $x$ is divisible by $p$, then $y$ must also be divisible by $p$, and by canceling the factor $p^2$ we return to equation \Go{\Here-e-3-119-11}{(11)}, which, as we have seen, is solvable only in the cases $m=3$ and $m=4$. So from here on we assume that $x$ is not divisible by $p$.

If $m$ is divisible by $p$, then $y$ is also divisible by $p$, whereas by \Go{\Here-e-3-119-15}{(15)} $\beta$ is not divisible by $p$. But it then follows from \Go{\Here-e-3-119-16}{(16)} that $c\equiv c' \pmod{p}$, so the two correspond to the very same root of \Go{\Here-e-3-119-1}{(1)}.

Now let $p$ divide neither $x$ nor $m$. Then it does not divide $y$ either, and by \Go{\Here-e-3-119-17}{(17)} $c$ and $c'$ are determined by the congruences
\Weq{}{19}{\beta\,c' \equiv \frac{B\,x+y}{2}, \quad \beta\,c \equiv \frac{B\,x-y}{2} \pmod{p}.}
Once $c,\,c'$ are determined, \Go{\Here-e-3-119-17}{(17)} gives $\alpha$ and $\delta$ as \emph{integers}. This satisfies the first two equations \Go{\Here-e-3-119-15}{(15)}, and the last equation \Go{\Here-e-3-119-15}{(15)} gives $\gamma$ as an integer as well.

For we have:
\Weq{e-3-119-20}{20}{\gamma\,p^2 = \beta\,c\,c'+(\alpha\,c-\delta\,c')\,p-C\,x \equiv 0 \pmod{p^2}.}

Indeed, from \Go{\Here-e-3-119-17}{(17)} and \Go{\Here-e-3-119-15}{(15)} we have
\[\begin{aligned}
\beta^2\,c\,c'+\beta\,(\alpha\,c-\delta\,c')\,p-\alpha\,\delta\,p^2-A\,C\,x^2
&= \beta\,[\beta\,c\,c'+(\alpha\,c-\delta\,c')\,p-C\,x]-\alpha\,\delta\,p^2\\
&= -\frac{y^2+m\,x^2}{4} = -p^2,
\end{aligned}\]
\NFolio{3}{434}so the second member of \Go{\Here-e-3-119-20}{(20)} is divisible by $p^2$, and substituting $\gamma p^2$ for it gives:
\[\alpha\delta - \beta\gamma = 1.\]

We thus arrive at the result:

IV. \emph{The invariant equation $F_p(v,u)$ has multiple roots if and only if $u=j(\omega)$, where $\omega$ is the root of a quadratic equation whose discriminant is not divisible by $p$ but admits a solution of equation \Go{\Here-e-3-119-18}{(18)}.}

For a given $p$ there are only finitely many values of $m$ that meet this requirement, since we must have $m < 4p^2$. The values $m=3$, $m=4$ are included as special cases.

Since by \Go{\Here-e-3-119-18}{(18)} $-m$ is a quadratic residue modulo $p$, $p$ can be represented by a form of discriminant $-m$; $p^2$, however, can be represented by the \emph{principal form} of this discriminant\Sic{3x721}. Thus the class of forms that represents $p$ is either itself the principal class or gives the principal class when composed with itself, and is therefore two-sided. We can accordingly state Theorem IV as follows:

V. \emph{The roots of the discriminant of the invariant equation $F_p(v,u)$ are the singular invariants $j(\omega)$, where $\omega$ is the root of a quadratic equation of negative discriminant $D$ for which the prime number $p$ has index 1 or 2.}

\UnitStart{c-3-18}{3}{Chapter 18. Galois group of the class equation.}{Volume III, Chapter 18}
\NextFolio{3}{435}\ChapterHead{Eighteenth Chapter.}{Galois group of the class equation.}
\WSec{3}{120}{Relations between the class invariants of the same discriminant.}{Relations between the class invariants of the same discriminant.}
For what follows it is convenient to have a notation that expresses more simply how the class invariant depends on the \emph{class of forms}. Accordingly, if $k$ denotes any primitive class of discriminant $-m$, represented by $(a, b, c p^{\varepsilon})$ according to \Go{\Here-s-3-118}{\S~118}, III, we set:
\[(k) = j\left(\frac{-b + \sqrt{-m}}{2a}\right) = j(\omega).\]

When one or more of the $(k)$ appear as arguments of a function, we will also drop the parentheses, writing, for example, $f(k, k', \ldots)$ for $f[(k), (k'), \ldots]$.

Thus if
\Weq{}{1}{(k) = j(\omega),}
and $l$ is a class represented by $(p, b, a c p^{\varepsilon-1})$, then by \Go{\Here-s-3-118}{\S~118}, III,
\Weq{}{2}{(lk) = j\left(\frac{\omega}{p}\right),}
and so the two quantities
\[u = (k), \quad v = (lk)\]
satisfy the invariant equation
\Weq{e-3-120-3}{3}{F_p(v, u) = 0.}

The quantity $v = (lk)$ is also a root of the class equation
\Weq{e-3-120-4}{4}{H_m(v) = 0,}
and the first thing to establish is how many roots equations \Go{\Here-e-3-120-3}{(3)} and \Go{\Here-e-3-120-4}{(4)} have in common.

\NFolio{3}{436}Now by \Go{\Here-s-3-69}{\S~69} all the roots of \Go{\Here-e-3-120-3}{(3)} are:
\Weq{}{5}{j(p\omega), \quad j\left(\frac{\omega + \lambda}{p}\right),}
as $\lambda$ runs through a system of residues modulo $p$. The first of these is not among the roots of \Go{\Here-e-3-120-4}{(4)}, since $\omega' = p\omega$ satisfies the equation
\[a\omega'^2 + p b \omega' + p^{\varepsilon+2} c = 0,\]
which is primitive and has discriminant $-mp^2$. But if we set $p\omega' = \omega + \lambda$, we get for $\omega'$ the equation
\Weq{}{6}{a p^2 \omega'^2 + p(b - 2a\lambda)\omega' + (a\lambda^2 - b\lambda + c p^{\varepsilon}) = 0,}
and these equations also have discriminant $-mp^2$. Two of them, however, are imprimitive with divisor $p$, namely those corresponding to the values
\Weq{e-3-120-7}{7}{\lambda \equiv 0, \quad a\lambda - b \equiv 0 \pmod{p}.}
The first is the root of the form $(a p, b, c p^{\varepsilon-1})$, the second the root of the form
\[(a p, \; b - 2a\lambda, \; C),\]
and since $b - 2a\lambda \equiv b \pmod{2a}$ and [by \Go{\Here-e-3-120-7}{(7)}] $\equiv -b \pmod{2p}$, this form is composed of $(a, b, c p^{\varepsilon})$ and $(p, -b, a c p^{\varepsilon-1})$, the latter belonging to the inverse class $l^{-1}$ of $l$. This gives:

I. \emph{Equations \Go{\Here-e-3-120-3}{(3)} and \Go{\Here-e-3-120-4}{(4)} have only two roots in common, namely the class invariants $(lk)$ and $(l^{-1}k)$, and if the class $l$ is two-sided, they have only one root in common.}

Thus if we set $u = (k)$ in \Go{\Here-e-3-120-3}{(3)}, the greatest common divisor of \Go{\Here-e-3-120-3}{(3)} and \Go{\Here-e-3-120-4}{(4)} is of degree two, and if $l$ is two-sided, it is of degree one. In the first case $(lk)$ and $(l^{-1}k)$ are the roots of a quadratic equation whose coefficients depend rationally on $u$ and whose form otherwise depends only on the class $l$, not on $k$. We can express what we have just proved as follows:

II. \emph{We have}
\Weq{e-3-120-8}{8}{(lk) + (l^{-1}k) = f_l(k),}
\emph{or, if $l$ is two-sided,}
\Weq{}{9}{(lk) = f_l(k),}
\emph{where $f_l(k)$ denotes a rational function of $(k)$ whose rational coefficients depend only on the class $l$, not on the class $k$.}

\NFolio{3}{437}We now consider the sequence of class invariants
\Weq{e-3-120-10}{10}{\ldots, (l^{-2}k), (l^{-1}k), (k), (lk), (l^2k), (l^3k), \ldots,}
which can be continued as far as we please in either direction. In this sequence, if $l$ has exponent $\varepsilon$, $(l^{\nu}k)$ is identical with $(l^{\nu+\varepsilon}k)$, while all intervening terms are distinct from them and from one another. If $l$ is two-sided, the sequence \Go{\Here-e-3-120-10}{(10)} contains only two distinct terms, each of which can be expressed \emph{rationally} in terms of the other. Otherwise we conclude from \Go{\Here-e-3-120-8}{(8)} that each term of the sequence \Go{\Here-e-3-120-10}{(10)} can be expressed rationally in terms of the two preceding terms (or the two following terms as well), in the form
\Weq{}{11}{(l^{\nu+1}k) = -(l^{\nu-1}k) + f_l(l^{\nu}k).}

By applying this formula repeatedly, we arrive at the theorem \emph{that each term of the sequence \Go{\Here-e-3-120-10}{(10)} can be expressed rationally in terms of any two consecutive terms of the same sequence}.

\emph{If, however, $l$ is two-sided, all the terms of the sequence \Go{\Here-e-3-120-10}{(10)} can be expressed rationally in terms of one.}

\WSec{3}{121}{Separation of the opposite classes.}{Separation of the opposite classes.}
What remains is to separate the two roots of the quadratic equation even when $l$ is not two-sided, which can be done by adjoining $\sqrt{D}$.

If the class $l$ is not two-sided, the two class invariants $(lk)$, $(l^{-1}k)$ are distinct, and therefore (\Go{\Here-s-3-118}{\S~118}, III)
\[v = (lk) = j\left(\frac{\omega}{p}\right)\]
is a \emph{simple root} of the transformation equation
\[F_p(u, v) = 0\]
(\Go{\Here-s-3-119}{\S~119}, V). If, then, we set
\Weq{}{1}{M = \left(\frac{\eta\left(\dfrac{\omega}{p}\right)}{\eta(\omega)}\right)^{24},}
it follows from \Go{\Here-s-3-72}{\S~72} that $M$ can be expressed \emph{rationally} in terms of
\[j(\omega) \quad \text{and} \quad j\left(\frac{\omega}{p}\right),\]
\NFolio{3}{438}and hence \emph{rationally} in terms of $(k)$ and $(lk)$; and \Go{\Here-s-3-72}{\S~72} shows that $M$ is an \emph{integral algebraic number}.

We apply this theorem to each pair of consecutive terms of the sequence in \Go{\Here-e-3-120-10}{\S~120, (10)}\Sic{3x722}. If we set
\[\omega_1 = \frac{\omega}{p}, \quad \omega_2 = \frac{\omega_1}{p}, \quad \dotsc, \quad \omega_\varepsilon = \frac{\omega_{\varepsilon-1}}{p},\]
and if $\varphi$ denotes a rational function completely determined by the class $l$, we get:
\Weq{}{2}{\begin{aligned}
M &= \left(\frac{\eta(\omega_1)}{\eta(\omega)}\right)^{24} &&= \varphi(k,\, lk), \\
M_1 &= \left(\frac{\eta(\omega_2)}{\eta(\omega_1)}\right)^{24} &&= \varphi(lk,\, l^2k), \\
&\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc\dotsc \\
M_{\varepsilon-1} &= \left(\frac{\eta(\omega_\varepsilon)}{\eta(\omega_{\varepsilon-1})}\right)^{24} &&= \varphi(l^{\varepsilon-1}k,\, k).
\end{aligned}}

Multiplying all these equations gives:
\Weq{e-3-121-3}{3}{\left(\frac{\eta(\omega_\varepsilon)}{\eta(\omega)}\right)^{24} = \varphi(k,\, lk)\,\varphi(lk,\, l^2k)\,\dotsc\,\varphi(l^{\varepsilon-1}k,\, k).}

But by \Go{\Here-s-3-120}{\S~120} the right-hand side of this equation can be expressed as a rational function $\Phi(k, lk)$ of $(k)$ and $(lk)$ (with rational coefficients).

On the other hand, since $l$ has exponent $\varepsilon$, $l^\varepsilon$ is equivalent to the principal form, and hence $l^\varepsilon k$ is equivalent to $k$ and $\omega_\varepsilon$ to $\omega$. Thus we have an equation:
\Weq{e-3-121-4}{4}{\omega_\varepsilon = \frac{\gamma + \delta\,\omega}{\alpha + \beta\,\omega}, \quad \alpha\delta - \beta\gamma = 1,}
and \Go{\Here-s-3-38}{\S~38} tells us how to determine $\eta(\omega_\varepsilon) : \eta(\omega)$. If, as we have assumed, $\omega$ satisfies the equation
\Weq{e-3-121-5}{5}{a\,\omega^2 + b\,\omega + c\,p^\varepsilon = 0,}
then, since $\omega_\varepsilon = \omega/p^\varepsilon$, we get from \Go{\Here-e-3-121-4}{(4)}:
\[\beta\,\omega^2 + (\alpha - p^\varepsilon\delta)\,\omega - \gamma\,p^\varepsilon = 0.
\Sic{3x723}\]
Comparison with \Go{\Here-e-3-121-5}{(5)} gives
\[\beta = a\,x, \quad \alpha - p^\varepsilon\delta = b\,x, \quad \gamma = -c\,x,\]
and if we set $\alpha + p^\varepsilon\delta = y$, we get:
\Weq{e-3-121-6}{6}{\alpha = \frac{y + b\,x}{2}, \quad \beta = a\,x,}
\[\Tight \gamma = -c\,x, \quad p^\varepsilon\delta = \frac{y - b\,x}{2},
\Sic{3x724}\]

\NFolio{3}{439}hence
\[4 p^\varepsilon = y^2 + m x^2.\]

This determines $x$ and $y$ up to sign; we can take $x$ positive, and the sign of $y$ follows from the congruence
\Weq{e-3-121-7}{7}{y \equiv b x \pmod{p^\varepsilon}.}

If, on the other hand, we consider the composition $l^{-1} k$, we must compose the form $(a, b, c p^\varepsilon)$ with $(p, -b, a c p^{\varepsilon - 1})$. We determine $b'$ from the two congruences
\[b' \equiv b \pmod{2a}, \qquad b' \equiv -b \pmod{2 p^\varepsilon},\]
and proceed in exactly the same way, except that \Go{\Here-e-3-121-7}{(7)} is replaced by the congruence
\Weq{e-3-121-8}{8}{y \equiv -b x \pmod{p^\varepsilon},}
that is, $y$ takes the opposite sign.

But by \Go{\Here-e-3-121-5}{(5)} and \Go{\Here-e-3-121-6}{(6)} we have
\Weq{}{9}{\alpha + \beta\omega = \frac{y + (2 a \omega + b) x}{2} = \frac{y + \sqrt{-m}\, x}{2},}
where, if $a$ and $x$ and hence $\beta$ are taken positive, $\sqrt{-m}$ is to be taken with positive imaginary part.

Now by \Go{\Here-e-3-38-4}{\S~38, (4)},
\[\left( \frac{\eta(\omega_\varepsilon)}{\eta(\omega)} \right)^{24} = \left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12},\]
and so \Go{\Here-e-3-121-3}{(3)} gives:
\Weq{e-3-121-10}{10}{\Phi(k, lk) = \left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12}.}

In the same way \Go{\Here-e-3-121-8}{(8)}\Sic{3x726} gives:
\Weq{}{11}{\Phi(k, l^{-1}k) = \left( \frac{y - \sqrt{-m}\, x}{2} \right)^{12},}
and equation \Go{\Here-e-3-121-10}{(10)} is therefore \emph{not satisfied} when $(lk)$ is replaced by $(l^{-1}k)$, unless
\Weq{e-3-121-12}{12}{\left( \frac{y + \sqrt{-m}\, x}{2} \right)^{12} = \left( \frac{y - \sqrt{-m}\, x}{2} \right)^{12}.}

But this is impossible if, as we have assumed, $p$ does not divide $m$. For if we decompose $p$ in the field $\Omega = \mathfrak{R}(\sqrt{D})$ into the two distinct conjugate prime ideals $\mathfrak{p}, \mathfrak{p}'$, one divides $\frac{1}{2}(y + \sqrt{-m}\, x)$, the other
\NFolio{3}{440}divides $\frac{1}{2}(y - \sqrt{-m}\, x)$, so these two quantities must be relatively prime. Consequently equation \Go{\Here-e-3-121-12}{(12)} cannot hold.

Thus the quadratic equation with roots $(lk)$, $(l^{-1}k)$ has only \emph{one} root in common with \Go{\Here-e-3-121-10}{(10)}\Sic{3x727}, and from this we get the important theorem:

III. \emph{After adjoining $\sqrt{D}$, we can express $(lk)$ rationally in terms of $(k)$ in the form:}
\Weq{e-3-121-13}{13}{(lk) = f_l(k, \sqrt{D}),}
\emph{where $f_l$ is a rational function whose form is determined by the class $l$ alone.}

Changing the sign of $\sqrt{D}$ takes $(lk)$ to $(l^{-1}k)$, so that:
\[f_l(k, \sqrt{D}) = f_{l^{-1}}(k, -\sqrt{D}).\]

If $l$ is two-sided, the same formula holds by I, except that $\sqrt{D}$ does not occur in $f_l$ in that case.

If $l'$ is a second class with the same property as $l$, we can apply formula \Go{\Here-e-3-121-13}{(13)} to $l'k$ and get:
\[(l\, l' k) = f_l(l' k, \sqrt{D}),\]
which, using
\[(l' k) = f_{l'}(k, \sqrt{D}),\]
becomes an equation of the form:
\[(l\, l' k) = f_{l l'}(k, \sqrt{D}).\]
Since $l$ and $l'$ can be interchanged on the left-hand side, it follows that
\[f_{l l'}(k, \sqrt{D}) = f_{l' l}(k, \sqrt{D}),\]
so that $f_{l l'}$ depends only on the composed class $l l'$. In the same way we can derive
\[(l\, l'\, l'' k) = f_{l l' l''}(k, \sqrt{-m}),\]
and since by \Go{\Here-s-3-118}{\S~118}, II, any class $s$ of discriminant $D$ can be composed from such classes $l$, formula \Go{\Here-e-3-121-13}{(13)} and the consequences drawn from it no longer depend on the special assumption about $l$ that its first coefficient is a prime number.

\emph{Thus, if $s, k$ denote any two classes of discriminant $D$, we have the formulas:}
\Weq{e-3-121-14}{14}{(sk) = f_s(k, \sqrt{D}),}
\Weq{e-3-121-15}{15}{\Tight (s^{-1}k) = f_s(k, -\sqrt{D}).}

\NFolio{3}{441}If $k$ is the principal class, then
\[2\omega = \sqrt{D} \text{ or } 2\omega = -1+\sqrt{D},\]
and since $\sqrt{D}$ is purely imaginary, $(k)=j(\omega)$\Sic{3x728} is \emph{real} by \Go{\Here-e-3-69-4}{\S~69 (4)}. Hence, since $(sk)=(s)$ in this case, \Go{\Here-e-3-121-14}{(14)} and \Go{\Here-e-3-121-15}{(15)} give:

\emph{The invariants of opposite classes are complex conjugates, and the invariants of two-sided classes are real.}

Let us return to an arbitrary class $k$ and put $sk$ in place of $k$ in formula \Go{\Here-e-3-121-15}{(15)}. It follows that
\Weq{}{16}{(k) = f_s(sk, -\sqrt{D}),}
or, setting $sk=k'$ and writing $f$ for $f_s$, we have by \Go{\Here-e-3-121-14}{(14)}\Sic{3x729}:
\Weq{}{17}{\begin{aligned} (k') &= f(k, \sqrt{D}),\\ (k) &= f(k', -\sqrt{D}), \end{aligned}}
where $k, k'$ can now be any two classes of determinant $D$.

We are now in a position to determine the Galois group of the class equation, or at least, to begin with, a group of permutations in which the group of the class equation is contained as a divisor.

Let us first assume that $\sqrt{D}$ has been adjoined to the domain of rationality of the rational numbers, and if $(k), (k'), (k'')\ldots$ denote all the class invariants of discriminant $D$, let
\[R(k, k', k'', \ldots)\]
be any rational function of these quantities. By our theorem this function can be expressed rationally in terms of one of the quantities $(k)$, say:
\[R(k, k', k'', \ldots) = R'(k).\]

Further, let $(s)$ denote any class invariant of discriminant $D$. If the function $R$ remains unchanged under all $h$ permutations
\[\begin{pmatrix} k, & k', & k'', & \ldots \\ sk, & sk', & sk'', & \ldots \end{pmatrix},\]
which together we denote by $\mathfrak{S}$, then $R'(k)=R'(sk)$, and hence it can be \emph{expressed rationally}.

\emph{Thus, after the adjunction of $\sqrt{D}$, the Galois group of the class equation is contained in the system} $\mathfrak{S}$,
\NFolio{3}{442}\emph{and since $\mathfrak{S}$ is an Abelian group, the class equation is Abelian.}

Even if we assume that the function $R$ has real (rational) coefficients, its rational expression will still have the form $a+b\sqrt{D}$, where $a, b$ are rational numbers. The imaginary part vanishes if and only if $R$ is also left unchanged when all the classes $k, k', k'', \ldots$ are interchanged with their opposites. It follows that without adjoining $\sqrt{D}$, the Galois group of the class equation is contained in the system of $2h$ permutations we get by replacing each class in $\mathfrak{S}$ by its opposite. Only in the special case in which all the classes are two-sided (which occurs for only finitely many determinants) is this latter system identical with $\mathfrak{S}$, and the class equation Abelian without adjoining $\sqrt{D}$.

The algebraic field made up of the rational functions of a class invariant is therefore, apart from the exceptional case just mentioned, not a \emph{normal field} but differs from its conjugate fields. If, on the other hand, we adjoin the square root $\sqrt{D}$ to the field of the class invariants, we get a normal field. For every rational function of all the roots of the equation can be expressed rationally in terms of one of them and $\sqrt{D}$.

\WSec{3}{122}{Irreducibility.}{Irreducibility.}
We now consider the algebraic number field
\Weq{}{1}{\mathfrak{K} = \mathfrak{R}(k, \sqrt{D}),}
formed from a class invariant $(k)$ of discriminant $D$ and $\sqrt{D}$. By the preceding section this field contains \emph{all} the class invariants $(k), (k'), (k''), \ldots$ belonging to the same discriminant. We call this field the \Example{81}\emph{class field} of discriminant $D$. As before, we denote the quadratic field $\mathfrak{R}(\sqrt{D})$ by $\Omega$; if $D=Q^2\Delta$ and $\Delta$ is the associated fundamental discriminant of $D$, this field is identical with $\mathfrak{R}(\sqrt{\Delta})$. Let $h$ be the \emph{class number} of discriminant $D$.

1. Let $(k)$ be any one of the $h$ class invariants, and let
\Weq{e-3-122-2}{2}{\Phi(k) = (k)^\nu + \alpha_1(k)^{\nu-1} + \alpha_2(k)^{\nu-2}\cdots + \alpha_\nu = 0}
be the equation of lowest degree over $\Omega$ having $(k)$ as a root. Since $(k)$ is an integer, the $\alpha_i$ must also be integers
\NFolio{3}{443}of the field $\Omega$ (Vol.~II, \Go{\Here-s-2-133}{\S~149}). Then, with $t$ a variable, $\Phi(t)$ is a divisor of the class function $H_m(t)$, and consequently the discriminant of $\Phi(t)$ is also a divisor of the discriminant of $H_m(t)$.

If $\zeta$ is any integer of the field $\mathfrak{K}$, the relative trace with respect to $\Omega$ (Vol.~II, \Go{\Here-s-2-159}{\S~175}),
\[\mathfrak{S}\left(\frac{\zeta}{t-(k)}\,\Phi(t)\right) = \varphi(t),\]
is an integral function of $t$, of degree at most $\nu-1$, whose coefficients are \emph{integers} of $\Omega$. Thus if we let $t$ become $(k)$, it follows that
\Weq{e-3-122-3}{3}{\zeta = \frac{\varphi(k)}{\Phi'(k)},}
and from this:
\Weq{e-3-122-4}{4}{b\zeta = \beta_0 + \beta_1(k) + \beta_2(k)^2 + \cdots + \beta_{\nu-1}(k)^{\nu-1},}
where $\beta_0,\Br  \beta_1,\Br  \ldots,\Br  \beta_{\nu-1}$ are \emph{integers} in $\Omega$, and $b$ denotes a rational integer, for which we can take the discriminant of equation \Go{\Here-e-3-122-2}{(2)}:
\[b = N[\Phi'(k)].\]
The field discriminant then divides $b$, and \emph{none of the primes that do not divide $b$ is divisible by the square of a prime ideal in $\Omega$ or in $\mathfrak{K}$} (Vol.~II, \Go{\Here-s-2-158}{\S~174}). The number $b$ does not depend on the particular number $\zeta$.

There is only one way to represent an integer $\zeta$ in the form \Go{\Here-e-3-122-4}{(4)}, since otherwise $(k)$ would satisfy an equation of degree lower than the $\nu$th, contrary to the assumption; \emph{and it follows that $\zeta$ can be divisible by an integer $\alpha$ of the field $\Omega$ only if all the coefficients $\beta_0,\Br  \beta_1,\Br  \ldots,\Br  \beta_{\nu-1}$ are divisible by $\alpha$.} For if we represent $\zeta/\alpha$ in the form \Go{\Here-e-3-122-4}{(4)}, the coefficients in this representation must also be integers.

If we replace $(k)$ in \Go{\Here-e-3-122-3}{(3)} by another root of equation \Go{\Here-e-3-122-2}{(2)}, $\zeta$ goes over into a conjugate value, which is also an integer.

2. By Fermat's theorem, for any prime number $p$, if $a$ denotes a rational integer:
\Weq{e-3-122-5}{5}{a^p \equiv a \pmod{p}.}

\NFolio{3}{444}Further, if $p$ does not divide $2D$, then by \Go{\Here-s-3-85}{\S~85} we have
\[D^{\frac{p-1}{2}} \equiv (D, p) \pmod{p},\]
and hence:
\Weq{e-3-122-6}{6}{\sqrt{D}^p \equiv (D, p)\sqrt{D} \pmod{p}.}

Thus if $\alpha$, as above, denotes an integer of the field $\Omega$,
\[\alpha = \frac{x + y\sqrt{\Delta}}{2},\]
then, multiplying by $2Q$, writing $x$ for $Qx$, and denoting the conjugate of $\alpha$ by $\alpha'$, we have:
\[2Q\alpha = x + y\sqrt{D}, \quad 2Q\alpha' = x - y\sqrt{D}.\]
From this, by Fermat's theorem and \Go{\Here-e-3-122-6}{(6)}, it follows that:
\Weq{e-3-122-7}{7}{\begin{aligned} \alpha^p &\equiv \alpha, & (D,p) &= +1,\\ \alpha^p &\equiv \alpha', & (D,p) &= -1, \end{aligned} \pmod{p}.}

It follows, then, that if $f(k, \sqrt{-m})$ is any number of the form \Go{\Here-e-3-122-4}{(4)}, the multinomial theorem gives:
\Weq{}{8}{\begin{aligned} f(k,\sqrt{D})^p &\equiv f(k^p, \sqrt{D}), & (D,p) &= +1,\\ f(k,\sqrt{D})^p &\equiv f(k^p, -\sqrt{D}), & (D,p) &= -1, \end{aligned} \pmod{p},}
where $k^p$ stands for $(k)^p$, and thus means an actual power.

3. If $\mathfrak{P}$ is a prime ideal dividing $p$ in $\mathfrak{K}$, the norm of $\mathfrak{P}$ is a power of $p$:
\Weq{}{9}{N(\mathfrak{P}) = p^f.}

The exponent $f$ is the \emph{degree} of the prime ideal $\mathfrak{P}$. For any integer $\zeta$ of the field $\mathfrak{K}$, we have
\Weq{}{10}{\zeta^{N(\mathfrak{P})} \equiv \zeta \pmod{\mathfrak{P}},}
and conversely, if $p^f$ is the lowest power of $p$ for which the congruence
\Weq{}{11}{\zeta^{p^f} \equiv \zeta \pmod{\mathfrak{P}}}
is satisfied by \emph{every} number $\zeta$, then $f$ is the degree of the ideal $\mathfrak{P}$ (Vol.~II, \Go{\Here-s-2-150}{\S~167}).

We must now determine the degrees of the prime ideals that divide the prime number $p$.

Since $p$ does not divide the fundamental number of the field $\mathfrak{K}$, it is not divisible by the square of a prime ideal.

\NFolio{3}{445}4. If $(k), (k'), \ldots, (k^{(h-1)})$ denote all the roots of the equation
\[H_m(u) = 0,\]
then for a variable $t$ we have
\[H_m(t) = [t - (k)] [t - (k')] \ldots [t - (k^{(h-1)})],\]
and this function has rational integer coefficients. Thus by \Go{\Here-e-3-122-5}{(5)} we have:
\[[H_m(t)]^p \equiv H_m(t^p) \pmod{p},\]
and so, setting $t = (k)$, we get:
\[[(k)^p - (k)] [(k)^p - (k')] \ldots [(k)^p - (k^{(h-1)})] \equiv 0 \pmod{p}.\]

Thus if $\mathfrak P$ denotes a prime ideal dividing $p$ in $\mathfrak K$, at least one of the factors on the left-hand side must be divisible by $\mathfrak P$, and this gives a congruence
\Weq{e-3-122-12}{12}{(k)^p \equiv (k') \pmod{\mathfrak P},}
where $(k')$ is one of the class invariants, possibly $(k)$ itself.

5. Suppose first that
\[(D, p) = -1.\]
Then $\mathfrak P$ certainly cannot be of the first degree, since already
\Weq{e-3-122-13}{13}{\begin{aligned}
\sqrt{D}^p &\equiv -\sqrt{D}\\
\sqrt{D}^{p^2} &\equiv \sqrt{D}
\end{aligned} \pmod{\mathfrak P}.}
But if in \Go{\Here-e-3-122-12}{(12)} we have (by \Go{\Here-s-3-121}{\S~121})
\[(k') = f(k, \sqrt{D}), \quad (k) = f(k', -\sqrt{D}),
\Sic{3x731}\]
then it follows from \Go{\Here-e-3-122-13}{(13)} that
\[(k')^p \equiv f(k^p, -\sqrt{D}) \equiv f(k', -\sqrt{D}) \equiv k,\]
\[\Tight (k)^{p^2} \equiv k \pmod{\mathfrak P},\]
and hence for all integers $\zeta$ of the field $\mathfrak K$ we have
\Weq{}{14}{\zeta^{p^2} \equiv \zeta \pmod{\mathfrak P},}
so $\mathfrak P$ is of the \emph{second} degree.

6. Suppose instead that
\[(D, p) = +1.\]
Then, as proved in \Go{\Here-s-3-118}{\S~118}, there are two opposite classes $l, l^{-1}$ (which are identical if $l$ is two-sided) that can be represented by forms with first coefficient $p$. And if $(k)$ is any class invariant, then by \Go{\Here-s-3-120}{\S~120} the invariant equation for degree of transformation $p$,
\Weq{}{15}{F_p(u, v) = 0,}
\NFolio{3}{446}is satisfied for
\[u = (k), \quad v = (lk) \quad \text{and} \quad v = (l^{-1}k).\]

Now from what was proved at the end of \Go{\Here-s-3-69}{\S~69} [formula \Go{\Here-e-3-69-32}{(32)}], we get the congruence
\Weq{e-3-122-16}{16}{[(k)^p - (lk)] [(lk)^p - (k)] \equiv 0 \pmod{p}.}

If $\mathfrak P$ is a prime ideal dividing $p$, one of the two factors on the left-hand side of \Go{\Here-e-3-122-16}{(16)}\Sic{3x732} must be divisible by $\mathfrak P$. It makes no difference which of the two possible assumptions we pursue, since one goes over into the other if we interchange $k$ with $l^{-1}k$ and $l$ with $l^{-1}$. Let us therefore take:
\Weq{e-3-122-17}{17}{(k)^p \equiv (lk) \pmod{\mathfrak P}.}

If congruence \Go{\Here-e-3-122-17}{(17)} is satisfied for any one of the conjugate values $(k)$, it holds for every other one as well. For by \Go{\Here-s-3-121}{\S~121} we have:
\[(k') = f(k, \sqrt{D}), \quad (lk') = f(lk, \sqrt{D}),\]
and hence:
\[(k')^p \equiv f(k^p, \sqrt{D}) \equiv f(lk, \sqrt{D}) \equiv (lk') \pmod{\mathfrak P}.\]

Thus if we replace $k$ by $l^{-1}k$ in \Go{\Here-e-3-122-17}{(17)}\Sic{3x733}, it follows that
\Weq{}{18}{(l^{-1}k)^p \equiv (k) \pmod{\mathfrak P},}
that is, one or the other factor of \Go{\Here-e-3-122-16}{(16)} is divisible by $\mathfrak P$ according as we take $l$ to be one or the other of the two classes $l$ belonging to $p$.

By applying \Go{\Here-e-3-122-17}{(17)} repeatedly we find, for any positive exponent $\pi$,
\Weq{e-3-122-19}{19}{(k)^{p^\pi} \equiv (l^\pi k) \pmod{\mathfrak P}}
(the step from $\pi$ to $\pi + 1$).

Now if $l$ has exponent $\varepsilon$, or equivalently if $\varepsilon$ is the index of $p$, then by \Go{\Here-e-3-122-19}{(19)} we have:
\Weq{e-3-122-20}{20}{(k)^{p^\varepsilon} \equiv (k) \pmod{\mathfrak P},}
and $p^\varepsilon$ is the \emph{lowest power} of $p$ that satisfies this condition. For if a lower power of $p$ also satisfies congruence \Go{\Here-e-3-122-20}{(20)}\Sic{3x734}, it follows from \Go{\Here-e-3-122-20}{(20)} that two \emph{distinct} class invariants $(k)$, $(k')$ are congruent modulo $\mathfrak P$. Their difference $(k) - (k')$ would then be divisible by $\mathfrak P$, and hence the discriminant of $H_m$ by $p$, contrary to the assumption.

\NFolio{3}{447}From this we see, again by \Go{\Here-e-3-122-7}{(7)}, that the congruence
\Weq{}{21}{\zeta^{p^\varepsilon} \equiv \zeta \pmod{\mathfrak P}}
is satisfied for every integer $\zeta$ in $\mathfrak K$, and hence we have the theorem:

\emph{A prime number $p$ decomposes in the field $\mathfrak K$ into distinct prime ideals whose degree equals the index of} $p$.

We still want to prove that among the distinct prime ideals $\mathfrak P$ dividing $p$, there is always one for which, of the two congruences that follow from \Go{\Here-e-3-122-16}{(16)}, congruence \Go{\Here-e-3-122-17}{(17)} holds.

For this, we note that if we replace all the numbers of the field $\mathfrak K$ by their complex conjugates, interchanging $\sqrt{D}$ with $-\sqrt{D}$ and each class invariant $(k)$ with the opposite invariant $(k^{-1})$, all the numbers of an ideal $\mathfrak A$ go over into those of a complex conjugate ideal $\mathfrak A'$, which may also be identical with $\mathfrak A$, and the norm of the ideal $\mathfrak A$ equals the norm of the ideal $\mathfrak A'$. If $\mathfrak A$ is a prime ideal, then $\mathfrak A'$ is a prime ideal as well.

Now if congruence \Go{\Here-e-3-122-17}{(17)} is not satisfied, then by \Go{\Here-e-3-122-16}{(16)} we must have
\[(lk)^p \equiv (k) \pmod{\mathfrak P},\]
and this congruence, too, remains valid if $k$ is replaced by another class $k'$. So if we put $l^{-1}k^{-1}$ in place of $k$, it follows that:
\[(k^{-1})^p \equiv (l^{-1}k^{-1}) \pmod{\mathfrak P}.\]

Thus since $(k^{-1})^p - (l^{-1}k^{-1})$ is a number in $\mathfrak P$, $(k)^p - (lk)$ is contained in the ideal $\mathfrak P'$ conjugate to $\mathfrak P$, and we have
\[(k)^p \equiv (lk) \pmod{\mathfrak P'},\]
which follows from \Go{\Here-e-3-122-17}{(17)} by interchanging $\mathfrak P$ and $\mathfrak P'$.

7. The irreducibility of the class equation even after adjoining $\sqrt{D}$ is a simple consequence of these theorems.

If $k, k'$ are any two classes of discriminant $D$, we can compose $k'$ according to \Go{\Here-s-3-118}{\S~118} in the form
\[k' = k l l' l'' \ldots,\]
in such a way that the prime numbers $p, p', p'', \ldots$ can be represented by the classes $l, l', l'', \ldots$. By what we have just proved, we can therefore choose the prime divisors $\mathfrak P,\Br  \mathfrak P',\Br  \mathfrak P''$ of these primes so that
\Weq{e-3-122-22}{22}{\Folio{3}{448}\begin{aligned}
(k)^p &\equiv (kl) & & \pmod{\mathfrak P},\\
(kl)^{p'} &\equiv (kll') & & \pmod{\mathfrak P'},\\
(kll')^{p''} &\equiv (kll'l'') & & \pmod{\mathfrak P''}
\end{aligned}}
\[\Tight \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot.\]

Now suppose the class equation factors, so that for a variable $t$ we have:
\[H_m(t) = H_1(t) H_2(t).\]
Since $k, k'$ were arbitrary classes, we can choose $(k)$ among the roots of $H_1(t)$ and $(k')$ among those of $H_2(t)$. Thus the first term $(k)$ in the chain \Go{\Here-e-3-122-22}{(22)} belongs to the roots $(k_1)$ of $H_1(t)$, and the last term $(k')$ to the roots $(k_2)$ of $H_2(t)$. At some point in the chain \Go{\Here-e-3-122-22}{(22)} we must pass from the roots of one factor to those of the other, so there is a pair of roots $(k_1), (k_2)$ that, for some prime number $p$ and some prime ideal $\mathfrak P$ dividing it, satisfies the congruence
\[(k_1)^p \equiv (k_2) \pmod{\mathfrak P}.\]
Now since $H_1(k_1) = 0$, the argument we have used so often gives:
\[H_1(k_1)^p \equiv H_1(k_1^p) \equiv H_1(k_2) \equiv 0 \pmod{\mathfrak P}.\]

Now since
\[H_1(k_2) = \prod\limits^{k_1} [(k_2) - (k_1)],\]
one of the differences $(k_2) - (k_1)$ must be divisible by $\mathfrak P$, which is impossible, since $p$ does not divide the discriminant of $H$.

\emph{This proves the irreducibility of the class equation; the degree of the} field $\mathfrak K$ \emph{has been established as twice the class number $h$, and the group $\mathfrak S$ found \Go{\Here-s-3-121}{in the preceding section} has been identified as the true group of the class equation}.

8. Thus we can decompose all prime numbers $p$ into their prime factors in the field $\mathfrak K$, \emph{apart from finitely many exceptions} (those that divide $2D$ or the discriminant of $H$).

If $(D, p) = +1$, then $p$ decomposes in the field $\Omega$ into two conjugate prime ideals of the first degree. If $p$ has index $\varepsilon$, then every prime ideal $\mathfrak p$ dividing $p$ is of degree $\varepsilon$. Thus if
\[p = \mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_r,\]
then by point 7 we have $N(p) = p^{2h}$, and consequently
\NFolio{3}{449}\[2h = r\varepsilon.\]

Thus the number of prime factors into which $p$ decomposes in the field $\mathfrak{K}$ is $2h/\varepsilon$.

If instead $(D, p) = -1$, the prime factors of $p$ are of the second degree, and so their number is $= h$.

9. We draw one more interesting consequence from these results. Let $(D, p) = +1$, and let $\varepsilon$ be the index of $p$. Then $4p^{\varepsilon}$ can be represented by the form $x^2 - Dy^2$, and
\Weq{}{23}{p^{\varepsilon} = \mu\mu',}
if for brevity we set
\Weq{}{24}{\mu = \frac{x + y\sqrt{D}}{2}, \quad \mu' = \frac{x - y\sqrt{D}}{2}.}
We now know that $p$ decomposes into distinct prime ideals of degree $\varepsilon$. Since $p$ is odd and $x, y$ have at most 2 as a common divisor, $\mu, \mu'$ have no common prime factor in $\mathfrak{K}$. To each prime ideal $\mathfrak{P}$ dividing $\mu$ there corresponds a distinct (conjugate) prime ideal $\mathfrak{P}'$, formed from $\mathfrak{P}$ by replacing all its numbers by their complex conjugates. Thus $\mu$ is divisible not merely by $\mathfrak{P}$ but by $\mathfrak{P}^{\varepsilon}$.

By \Go{\Here-s-3-121}{\S~121} we have
\Weq{e-3-122-25}{25}{\left(\frac{\eta(\omega_1)}{\eta(\omega)}\right)^2 \left(\frac{\eta(\omega_2)}{\eta(\omega_1)}\right)^2 \cdots \left(\frac{\eta(\omega_{\varepsilon})}{\eta(\omega_{\varepsilon-1})}\right)^2 = \varrho\mu,}
and by \Go{\Here-s-3-72}{\S~72}, 4, the factors $P^2$ on the left-hand side of this expression satisfy an equation $P^2\varphi(P^2, \gamma_2, \gamma_3) = p$, where $\varphi(P^2, \gamma_2, \gamma_3)$ is an integral algebraic number.

But it follows that $P^2$ cannot be divisible by any power of $\mathfrak{P}$ higher than the first, whereas $\mu$ is divisible by $\mathfrak{P}^{\varepsilon}$. So we conclude from \Go{\Here-e-3-122-25}{(25)} that \emph{each} of the numbers $P^2$ must be divisible by the first power of $\mathfrak{P}$, and hence that all these numbers are \emph{associated}. Thus if $\varrho$ denotes an algebraic unit, we have
\[\frac{x + y\sqrt{-m}}{2} = \varrho P^{2\varepsilon},\]
so $\mu$ really is represented as the $\varepsilon$th power of a number in the field $\mathfrak{K}$, and $P^2$ itself represents a prime ideal of the field $\Omega$ by a \emph{principal ideal} in the field $\mathfrak{K}$.

\NextFolio{3}{450}\WSec{3}{123}{Relations between class invariants in the different orders.}{Relations between class invariants in the different orders.}
There are algebraic relations between the class invariants of different discriminants $D = Q^2\Delta$ with the same associated fundamental discriminant $\Delta$, and we will now look for them.

Let $p$ be any prime number (not excluding $p = 2$ either), and let
\Weq{}{1}{D' = p^2 D.}

Let $-D = m$, $-D' = m'$, so that $m' = p^2 m$, and let
\Weq{e-3-123-2}{2}{H_m(u) = 0,}
and
\Weq{e-3-123-3}{3}{H_{m'}(v) = 0}
be the class equations belonging to the discriminants $-m, -m'$. Let
\[v = j(\omega')\]
be any root of the second equation, and
\Weq{e-3-123-4}{4}{A'\omega'^2 + B'\omega' + C' = 0, \quad B'^2 - 4A'C' = D'}
the primitive quadratic equation that $\omega'$ satisfies. We may assume, as we are free to do, that $A'$ is not divisible by $p$.

We now consider the invariant equation
\Weq{e-3-123-5}{5}{F_p(u, v) = 0,}
whose roots are:
\Weq{e-3-123-6}{6}{u = j(p\omega'), \quad j\left(\frac{\omega' + c}{p}\right), \quad c = 0, 1, 2, \ldots, p - 1.}

The argument of these functions,
\[\omega = p\omega' \quad \text{or} \quad = \frac{\omega' + c}{p},\]
satisfies a quadratic equation that can be derived from \Go{\Here-e-3-123-4}{(4)}, namely:
\Weq{}{7}{\begin{gathered}
\omega = p\omega', \quad A'\omega^2 + B'p\omega + C'p^2 = 0, \\
\omega = \frac{\omega' + c}{p}, \\
A'p^2\omega^2 + (B' - 2A'c)p\omega + A'c^2 - B'c + C' = 0.
\end{gathered}}

The discriminants of these equations are $p^2D' = p^4D$, and the first equation is always primitive. The discriminant
\NFolio{3}{451}of the second equation reduces to $D$ only if it is imprimitive and the following divisibilities hold:
\Weq{e-3-123-8}{8}{\begin{gathered}
B' - 2A'c \ \text{by} \ p, \\
A'c^{2} - B'c + C' \ \text{by} \ p^2.
\end{gathered}\Sic{3x737}}
The corresponding quantity \Go{\Here-e-3-123-6}{(6)} then satisfies both equation \Go{\Here-e-3-123-5}{(5)} and equation \Go{\Here-e-3-123-2}{(2)}. As we will now show, this occurs for only one value of $c$, so the value $u$ in question can be expressed \emph{rationally} in terms of $v$.

For if $p$ is odd, the first congruence \Go{\Here-e-3-123-8}{(8)},
\[2A'c - B' \equiv 0 \pmod{p},\]
has only \emph{one} root, and for that root we have:
\[(2A'c - B')^2 - p^2D = 4A'(A'c^2 - B'c + C') \equiv 0 \pmod{p^2}.\]

If $p = 2$, then $D'$ and hence $B'$ are even, so $B' - 2A'c$ is always divisible by 2. We then have
\[\left(A'c - \frac{B'}{2}\right)^2 - D = A'(A'c^2 - B'c + C'),\]
and since $D \equiv 0$ or $\equiv 1 \pmod{4}$, the left-hand side here is divisible by 4 if we take $A'c - \frac{B'}{2} \equiv D \pmod{2}$.

If, conversely, we start from an equation
\Weq{e-3-123-9}{9}{A\omega^2 + B\omega + C = 0, \quad B^2 - 4AC = D}
of discriminant $D$, take $A$ relatively prime to $p$, and set $\omega' = p\omega$, then $\omega'$ satisfies the primitive equation
\Weq{}{10}{A\omega'^2 + Bp\omega' + Cp^2 = 0}
of discriminant $D' = p^2D$, so that if we set $v = j(\omega')$, we can express $u = j(\omega)$ rationally in terms of $v$. This gives the theorem:

1. \emph{Every class invariant for discriminant $D$ can be expressed rationally in terms of a class invariant for discriminant $p^2D$.}

But to answer the question of how many values of $v$ lead to the same value of $u = j(\omega)$, we note that the different values of $v$ that do so must be roots of equations \Go{\Here-e-3-123-5}{(5)} and \Go{\Here-e-3-123-3}{(3)}, and so must be found among the forms
\Weq{e-3-123-11}{11}{j(p\omega), \quad j\left(\frac{\omega + c}{p}\right).}
\NFolio{3}{452}Now from \Go{\Here-e-3-123-9}{(9)} we have:
\Weq{e-3-123-12}{12}{\begin{gathered}
\omega' = p\omega, \quad A\omega'^2 + Bp\omega' + Cp^2 = 0, \\
\omega' = \frac{\omega + c}{p}, \\
Ap^2\omega'^2 + (B - 2Ac)p\omega' + Ac^2 - Bc + C = 0,
\end{gathered}}
with discriminant $D'$. But of the quantities \Go{\Here-e-3-123-11}{(11)}, only those for which the corresponding equation \Go{\Here-e-3-123-12}{(12)} is primitive will satisfy equation \Go{\Here-e-3-123-3}{(3)}.

By our assumption the first of equations \Go{\Here-e-3-123-12}{(12)} is always primitive. Of the others, the only ones that are not primitive are those for which
\Weq{e-3-123-13}{13}{Ac^2 - Bc + C \equiv 0 \pmod{p},}
so as many of the quantities \Go{\Here-e-3-123-11}{(11)} are ruled out for not being solutions of \Go{\Here-e-3-123-3}{(3)} as there are solutions of congruence \Go{\Here-e-3-123-13}{(13)}. If for the moment we denote the number of these solutions by $t$, the number of values of $v$ belonging to the same value of $u$ is $(p + 1 - t)$.

If we take $p = 2$ first, then, since $A$ is odd, we have the following cases:
\[\begin{aligned}
B &\equiv 0, & & & c &\equiv C \pmod{2}, & t &= 1, \\
B &\equiv 1, & C &\equiv 0, & c &\equiv 0, 1 \pmod{2}, & t &= 2, \\
B &\equiv 1, & C &\equiv 1 & & \pmod{2}, & t &= 0
\end{aligned}\]
(because $c^2 - c$ is always even). These can be summed up as follows:
\[\begin{aligned}
D &\equiv 0 \pmod{4}, & t &= 1, \\
D &\equiv 1 \pmod{8}, & t &= 2, \\
D &\equiv 5 \pmod{8}, & t &= 0.
\end{aligned}\]

Thus, using the symbol $(D, p)$ (\Go{\Here-s-3-85}{\S~85}), we can write:
\Weq{e-3-123-14}{14}{t = (D, p) + 1.}

If $p$ is odd, congruence \Go{\Here-e-3-123-13}{(13)} is equivalent to
\[(2Ac - B)^2 \equiv D \pmod{p},\]
which has one solution ($2Ac - B \equiv 0$) if $p$ divides $D$, that is, if $(D, p) = 0$; two solutions if $D$ is a quadratic residue modulo $p$, that is, if $(D, p) = +1$; and no solution if $D$ is a quadratic nonresidue, that is, if $(D, p) = -1$. So formula \Go{\Here-e-3-123-14}{(14)} holds here too.

Thus if we assume for now (we will soon examine this more closely) that no two of the $p + 1$ quantities
\Weq{e-3-123-15}{15}{\Folio{3}{453}p\,\omega, \quad \frac{\omega+c}{p}}
are equivalent, then to each value of $u$ there correspond $[p-(D,p)]$ values of $v$, and if we denote the degrees of \Go{\Here-e-3-123-2}{(2)} and \Go{\Here-e-3-123-3}{(3)} by $h$ and $h'$, we get the following relation (in agreement with the formulas in \Go{\Here-s-3-100}{\S~100}):
\Weq{e-3-123-16}{16}{h' = [p-(D,p)]\,h.}

By \Go{\Here-s-3-122}{\S~122}, $h$ and $h'$ are the class numbers of discriminants $D, D'$.

It remains to ask whether any of the quantities \Go{\Here-e-3-123-15}{(15)} can still be equivalent once those excluded by \Go{\Here-e-3-123-13}{(13)} have been removed. If, first, $p\omega$ is equivalent to $\frac{\omega+c}{p}$, then:
\Weq{}{17}{\frac{\omega+c}{p} = \frac{\gamma+\delta p\omega}{\alpha+\beta p\omega}, \quad \alpha\delta-\beta\gamma=1,}
or:
\Weq{}{18}{\beta p\,\omega^2 + (\alpha+\beta c p - \delta p^2)\omega + c\alpha - \gamma p = 0.}

This equation must come from \Go{\Here-e-3-123-9}{(9)} by multiplication by an integer $g$, so it follows that:
\[\beta p = gA, \quad \alpha+\beta c p-\delta p^2 = gB, \quad c\alpha - \gamma p = gC.
\Sic{3x738}\]

Since $A$ was assumed not to be divisible by $p$, it follows that $g$, and hence $\alpha$, is divisible by $p$. Setting $g=px$, $\alpha=p\alpha'$, we get:
\Weq{}{19}{\beta=Ax, \quad \alpha'+\beta c-\delta p=Bx, \quad c\alpha'-\gamma=Cx.}

If we also set
\Weq{}{20}{\alpha'-\beta c+\delta p=y,}
it follows that:
\Weq{}{21}{\begin{aligned} 2\alpha' &= Bx+y,\\ 2(\beta c-\delta p) &= Bx-y, \end{aligned}}
and from
\Weq{e-3-123-22}{22}{p\alpha'\delta-\beta\gamma=1}
we then get:
\Weq{e-3-123-23}{23}{y^2-Dx^2=4.}

We must rule out the value $x=0$, since otherwise we would have $\beta=0$, contrary to equation \Go{\Here-e-3-123-22}{(22)}, and we can take $x$ positive without loss of generality. Moreover, since $D$ must be either $\equiv 0$ or $\equiv 1$ modulo 4,
\NFolio{3}{454}only the following two possibilities remain for satisfying \Go{\Here-e-3-123-23}{(23)}:

1. $D=-3, \ x=1, \ y=\pm 1.$

Since there is only one class of forms for discriminant $-3$, we can take $A=1$, $B=1$, $C=1$, that is, take $\omega$ to be the imaginary cube root of unity $e^{\frac{2\pi i}{3}}$, and by taking $y=+1$ and $=-1$ we get three equivalent quantities among \Go{\Here-e-3-123-15}{(15)}:
\Weq{e-3-123-24}{24}{p\,\omega, \quad \frac{\omega}{p}, \quad \frac{\omega+1}{p}.}
We can also see this from the equations
\[\frac{\omega}{p} = \frac{-1}{p+p\omega}, \quad \frac{\omega+1}{p} = \frac{-1}{p\omega},\]
which make the equivalence of the three quantities \Go{\Here-e-3-123-24}{(24)} obvious.

2. $D=-4, \ x=1, \ y=0.$

Likewise, we can take $B=0$, $A=C=1$, that is, $\omega=i$, and find the two equivalent values:
\Weq{}{25}{p\,\omega, \quad \frac{\omega}{p},}
as also follows from the equation
\[p\,\omega = \frac{-p}{\omega}.\]

Suppose further that two of the values \Go{\Here-e-3-123-15}{(15)}\Sic{3x739},
\[\frac{\omega+c}{p}, \quad \frac{\omega+c'}{p},\]
are equivalent, so that we have an equation:
\Weq{}{26}{\frac{\omega+c}{p} = \frac{\gamma p+\delta(\omega+c')}{\alpha p+\beta(\omega+c')}, \quad \alpha\delta-\beta\gamma=1,}
or
\Weq{}{27}{\begin{aligned} \beta\,\omega^2 + (\beta c'+\beta c+\alpha p-\delta p)\omega \; +\phantom{0}\\ \beta c c'+\alpha c p-\delta c' p-\gamma p^2 &= 0. \end{aligned}}
Comparing this with \Go{\Here-e-3-123-9}{(9)} gives
\Weq{e-3-123-28}{28}{\begin{aligned} \beta &= Ax,\\ \beta c'+\beta c+\alpha p-\delta p &= Bx,\\ \beta c c'+\alpha c p-\delta c' p-\gamma p^2 &= Cx, \end{aligned}}
\NFolio{3}{455}and if we again set
\Weq{}{29}{\beta c'-\beta c+\alpha p+\delta p=y,}
we get:
\Weq{}{30}{\begin{aligned} 2(\beta c'+\alpha p) &= Bx+y,\\ 2(\beta c-\delta p) &= Bx-y. \end{aligned}}

This gives:
\Weq{}{31}{y^2-Dx^2=4p^2.}

From \Go{\Here-e-3-123-28}{(28)} we get the congruences
\Weq{e-3-123-32}{32}{\begin{aligned} \beta c c' &\equiv Cx, \quad \beta(c+c') \equiv Bx, \quad \beta \equiv Ax\\ Dx^2 &\equiv \beta^2(c-c')^2 \pmod{p}. \end{aligned}}

If $c'$ is to differ from $c$ modulo $p$, then neither $x$ nor $D$ can be divisible by $p$, and it follows from \Go{\Here-e-3-123-32}{(32)} that
\Weq{}{33}{\begin{aligned} A(c+c') &\equiv B,\\ Acc' &\equiv C. \end{aligned}}
Eliminating $c'$ gives congruence \Go{\Here-e-3-123-13}{(13)} for $c$, hence the value of $c$ that must be excluded.

\emph{To sum up, we see that equivalent quantities occur among \Go{\Here-e-3-123-15}{(15)} only in the two exceptional cases $D=-3$, $D=-4$: three at a time are equivalent in the case $D=-3$, and two at a time in the case $D=-4$.}

In these cases, then, the right-hand side of formula \Go{\Here-e-3-123-16}{(16)} must also be divided by 3 or by 2, and the formula still holds if, as before, for $D=-3, -4$ we take $h$ to mean not 1 but $\frac{1}{3}$ and $\frac{1}{2}$.

\WSec{3}{124}{Class fields and order fields.}{Class fields and order fields.}
If $D=Q^2\Delta$ is a discriminant and $\Delta$ its associated fundamental discriminant, then by the results of the preceding section the class invariant $u$ of discriminant $\Delta$ can be expressed rationally in terms of the class invariant $v$ of discriminant $D$, and to each $u$ there correspond $r$ values of $v$, with $r$ determined by formula \Go{\Here-e-3-123-16}{(16) of \S~123}. These values of $v$ are the roots of an equation of degree $r$ whose coefficients depend rationally on $u$. Thus the quantities $v$ belong to a field $\mathfrak{K}(D)$ over $\mathfrak{K}(\Delta)$, which is none other than the class field of discriminant $D$.

Over the quadratic field $\Omega=\mathfrak{R}(\sqrt{\Delta})$, both fields are Abelian. When a finer distinction
\NFolio{3}{456}is needed, we will call the field $\mathfrak{K}(\Delta)$ the \emph{class field of $\Omega$, and $\mathfrak{K}(D)$ the class field for discriminant} $D$ or the \Example{113}\emph{order field for conductor} $Q$.

By the results of \Go{\Here-s-3-122}{\S~122}, \emph{with perhaps finitely many exceptions},

\emph{a prime ideal $\mathfrak{p}$ of the field $\Omega$ can be decomposed in the field $\mathfrak{K}(\Delta)$ into prime ideals of the first degree if and only if it is of the first degree in $\Omega$ and belongs to the principal class, and hence} \emph{is equal to a complex prime number}
\[\pi = \frac{x+y\sqrt{\Delta}}{2}.\]

\emph{If $\mathfrak{p}$ is to decompose in $\mathfrak{K}(D)$ into prime ideals $\mathfrak{P}$ of the first degree, there is the further requirement that $\pi$ belong to the order determined by $Q$, that is, that it be congruent modulo $Q$ to a rational number} (\Go{\Here-s-3-96}{\S~96}).

\UnitStart{c-3-19}{3}{Chapter 19. Calculation of the class invariants.}{Volume III, Chapter 19}
\NextFolio{3}{457}\ChapterHead{Nineteenth Chapter.}{Calculation of the class invariants.}
\WSec{3}{125}{The class invariant $\gamma_2$.}{The class invariant γ₂.}
We remarked earlier that besides the function $j(\omega)$, other modular functions are suitable for forming class invariants and often lead to simpler results. The first of these we encounter is the function $\gamma_2(\omega)$, defined by $\sqrt[3]{j(\omega)}$.

We saw in \Go{\Here-s-3-71}{\S~71} that the functions
\Weq{}{1}{u = \gamma_2(\omega), \quad v = \gamma_2\left(\frac{c+\partial\omega}{a}\right),}
satisfy a transformation equation
\Weq{}{2}{\Phi_n(u, v) = 0}
if $a\partial = n$ is not divisible by 3 and $c$ is taken to be divisible by 3. But the function $\Phi_n$ depends only on the two arguments $vu^{-n}$, $u^3$, so that if $n \equiv 1 \pmod{3}$, only $u^3$, that is, $j(\omega)$, occurs in $\Phi_n(u, u) = 0$; in this case, then, this equation cannot give any result different from that of the invariant equation. The case
\Weq{e-3-125-3}{3}{n \equiv -1 \pmod{3},}
is different, and this is the one we now assume.

If one of the values $v$ is to become $v = u$, there must be a relation
\Weq{e-3-125-4}{4}{\frac{\gamma+\delta\omega}{\alpha+\beta\omega} = \frac{c+\partial\omega}{a}, \quad \alpha\delta-\beta\gamma = 1,}
and at the same time [\Go{\Here-e-3-54-15}{\S~54, (15)}] we must have
\Weq{e-3-125-5}{5}{-\alpha\beta+\alpha\gamma+\beta\delta-\alpha^2\beta\delta \equiv 0 \pmod{3}.}
Thus $\omega$ is in any case a root of a quadratic equation:
\Weq{e-3-125-6}{6}{A\omega^2+B\omega+C = 0, \quad D = B^2-4AC.}

\NFolio{3}{458}Conversely, if there is such an equation, comparison with \Go{\Here-e-3-125-4}{(4)} in the same way as before gives, with $x, y$ integers:
\Weq{e-3-125-7}{7}{\begin{aligned}
\partial\beta &= Ax, \\
c\alpha-a\gamma &= Cx, \\
c\beta+\partial\alpha-a\delta &= Bx, \\
c\beta-\partial\alpha-a\delta &= y,
\end{aligned}}
and from this:
\Weq{}{8}{\begin{aligned}
2\partial\alpha &= Bx-y, \\
2(c\beta-a\delta) &= Bx+y, \\
4n &= y^2-Dx^2.
\end{aligned}}

If we assume $A$ relatively prime to $3n$, then we must take $\partial = 1$, $a = n$. For by \Go{\Here-e-3-125-7}{(7)}, under this assumption $x$ must be divisible by $\partial$, and hence so must $c\alpha-a\gamma$ and $c\beta-a\delta$. It would follow that $a, c$ must also be divisible by $\partial$, whereas $a, c, \partial$ have no common divisor. Thus:
\Weq{}{9}{\begin{aligned}
2\alpha &= Bx-y, & \beta &= Ax, \\
2n\gamma &= c(Bx-y)-2Cx, & 2n\delta &= 2cAx-Bx-y.
\end{aligned}}

Besides the restrictions given in \Go{\Here-s-3-114}{\S~114}, 1), 2), the numbers $x, y$ are subject here, because of \Go{\Here-e-3-125-3}{(3)}, to the further condition that $y^2-Dx^2 \equiv -1 \pmod{3}$. \emph{This rules out $D$ being divisible by 3.} The number $x$ must be nonzero, and we can take it positive without loss of generality. (Changing the signs of $x$ and $y$ at the same time merely changes the signs of $\alpha, \beta, \gamma, \delta$, which makes no difference.)

If $D \equiv -1 \pmod{3}$, neither $x$ nor $y$ can be divisible by 3; if $D \equiv 1 \pmod{3}$, $y$ is divisible by 3 and $x$ is not. Otherwise we can choose the numbers $x, y$ arbitrarily. Then $c$ is determined by the two (compatible) congruences:
\[\begin{aligned}
cAx &\equiv \frac{Bx+y}{2} \\[4pt]
c\,\frac{Bx-y}{2} &\equiv Cx
\end{aligned} \pmod{n},\]
and since $n$ is not divisible by 3, we can also impose the condition
\[c \equiv 0 \pmod{3}.\]

\NFolio{3}{459}Now by \Go{\Here-e-3-125-7}{(7)} $\beta$ is not divisible by 3, so by multiplying congruence \Go{\Here-e-3-125-5}{(5)} by $\beta$ we reduce it to:
\[\alpha+\delta \equiv 0 \pmod{3},\]
or by \Go{\Here-e-3-125-7}{(7)} and \Go{\Here-e-3-125-3}{(3)} to:
\Weq{}{10}{B \equiv 0 \pmod{3}.}

If we replace $\omega$ in \Go{\Here-e-3-125-6}{(6)} by $\omega\pm 1$, then $B$ goes over into $B\pm 2A$, and one and only one of the three numbers $B, B+2A, B-2A$ is divisible by 3. So we assume that $B$ itself is divisible by 3. It then follows that of the three values
\Weq{}{11}{\gamma_2(\omega), \quad \gamma_2(\omega+1) = e^{-\frac{2\pi i}{3}}\gamma_2(\omega), \quad \gamma_2(\omega-1) = e^{\frac{2\pi i}{3}}\gamma_2(\omega)}
\emph{only the first} satisfies the equation
\Weq{e-3-125-12}{12}{\Phi_n(u, u) = 0.}
Equation \Go{\Here-e-3-125-12}{(12)} and
\Weq{}{13}{u^3-j(\omega) = 0}
therefore have only \emph{one} root in common, and it can be expressed rationally in terms of $j(\omega)$. This proves:

1. $\gamma_2(\omega)$ \emph{is a class invariant if $\omega$ is the root of a quadratic form whose discriminant and first coefficient are not divisible by 3, while its middle coefficient is divisible by 3.}

If we apply this result to the case $n = 2$, equation \Go{\Here-e-3-71-5}{(5) of \S~71} first gives us:
\Weq{e-3-125-14}{14}{\Phi_2(u, u) = u^4-2u^3-495u^2+2^4\cdot 3^3\cdot 5^3 = 0.}

Since $D \equiv 0$ or $\equiv 1 \pmod{4}$, the equation
\[y^2-Dx^2 = 8\]
is solvable for only three negative values of $D$, namely:
\Weq{}{15}{\begin{aligned}
D &= -8, & x &= 1, & y &= 0, \\
D &= -7, & x &= 1, & y &= \pm 1, \\
D &= -4, & x &= 1, & y &= \pm 2.
\end{aligned}}

For equation \Go{\Here-e-3-125-6}{(6)} we can make the following choices, corresponding to these three values of $D$:
\[\begin{aligned}
D &= -8, & \omega^2+2 &= 0, \\
D &= -7, & \omega^2+3\omega+4 &= 0, \\
D &= -4, & \omega^2+1 &= 0,
\end{aligned}\]
or
\[\Folio{3}{460}\begin{aligned}
D &= -8, & \omega &= \sqrt{-2}, \\
D &= -7, & \omega &= \frac{-3+\sqrt{-7}}{2}, \\
D &= -4, & \omega &= i.
\end{aligned}\]

But the value of $\gamma_2(i)$ is known (by \Go{\Here-s-3-117}{\S~117}), namely $=12$, and therefore the left-hand side of \Go{\Here-e-3-125-14}{(14)} must be divisible by $u-12$. With this factor known, the others are easy to find:
\[u^4-2u^3-495u^2+2^4\cdot 3^3\cdot 5^3 = (u-12)(u-20)(u+15)^2.\]

Since $\gamma_2(\omega)$, like $j(\omega)$, has a positive value for purely imaginary $\omega$, the factor $u-20$ must correspond to the value $D = -8$, and we get:
\Weq{e-3-125-16}{16}{\gamma_2(i) = 12,}
\Weq{e-3-125-17}{17}{\Tight \gamma_2(\sqrt{-2}) = 20,}
\Weq{e-3-125-18}{18}{\Tight \gamma_2\left(\frac{-3+\sqrt{-7}}{2}\right) = -15.}

Besides $-7$, there are five more odd negative discriminants not divisible by 3,
\Weq{}{19}{-11, \quad -19, \quad -43, \quad -67, \quad -163\footnotemark{},}
\footnotetext{So far, the only grounds for concluding that no more discriminants of this kind exist are that no further numbers of this kind have been found as far as the calculation of class numbers has been carried [cf. the table of class numbers by Gauss (Werke, vol.~II, p.~450)].} for which there is only \emph{one} class of forms. Thus for these, by our theorem,
\[-\gamma_2\left(\frac{-3+\sqrt{-m}}{2}\right)\]
is a \emph{rational integer} $Z$.

To find these rational numbers, we will look for bounds between which they must lie and which differ by less than one.

By \Go{\Here-e-3-54-5}{\S~54, (5)}, \Go{\Here-e-3-54-8}{(8)}, we have:
\[\gamma_2(\omega) = f(\omega)^{16}-\frac{16}{f(\omega)^8} = f_1(\omega)^{16}+\frac{16}{f_1(\omega)^8} = f_2(\omega)^{16}+\frac{16}{f_2(\omega)^8},\]
and further, by \Go{\Here-e-3-34-19}{\S~34, (19)}:
\[f_2\left(\frac{-3+\omega}{2}\right) f(\omega) = e^{-\frac{\pi i}{8}}\sqrt{2},\]
hence
\[\Folio{3}{461}-\gamma_2\left(\frac{-3+\omega}{2}\right) = f(\omega)^8 - \frac{256}{f(\omega)^{16}}.\]

Thus if we set
\Weq{}{20}{q = e^{-\pi\sqrt{m}},}
we get [\Go{\Here-e-3-24-11}{\S~24, (11)}]:
\[Z = -\gamma_2\left(\frac{-3+i\sqrt{m}}{2}\right)\]
\[\Tight = q^{-\frac{1}{3}} \prod\limits_{1,\,\infty}^{\nu} (1+q^{2\nu-1})^8 - \frac{256\,q^{\frac{2}{3}}}{\prod\limits_{1,\,\infty}^{\nu} (1+q^{2\nu-1})^{16}}.\]

We now use the bounds valid for every positive proper fraction $x$:
\[1+x < e^x < \frac{1}{1-x}, \quad e^{-x} > 1-x,\]
and get:
\[1 < \prod(1+q^{2\nu-1}) < e^{\frac{q}{1-q^2}},\]
from which
\[q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}} < Z < q^{-\frac{1}{3}} e^{\frac{8q}{1-q^2}} - 256\,q^{\frac{2}{3}} e^{-\frac{16q}{1-q^2}}.\]
If we increase the upper bound still further, we can also write:
\[Z < q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}} + \frac{8\,q^{\frac{2}{3}}}{1-8\,q-q^2} + \frac{2^{12}\,q^{\frac{5}{3}}}{1-q^2}.\]
For $m=11$, we have $q$ approximately $=2^{-15}$, which shows that the difference between the two bounds,
\[\frac{8\,q^{\frac{2}{3}}}{1-8\,q-q^2} + \frac{2^{12}\,q^{\frac{5}{3}}}{1-q^2},\]
is already very small for $m=11$, and all the more so for larger values of $m$. Thus $Z$ is the first integer above
\[q^{-\frac{1}{3}} - 256\,q^{\frac{2}{3}},\]
and this value—or for the larger $m$ even $q^{-\frac{1}{3}}$—comes extraordinarily close to an integer. This is how we calculate these numbers\footnote{In these and many of the calculations described later, it is a good idea to remember once and for all the \emph{Briggsian} logarithm
\[\log(\pi \log e) = 0{.}134\,934\,184\,0,\]
for which, incidentally, 7 decimal places usually suffice.}:
\[\Folio{3}{462}-\gamma_2\left(\frac{-3+\sqrt{-11}}{2}\right) = 32,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-19}}{2}\right) = 96 = 32\cdot 3,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-43}}{2}\right) = 960 = 64\cdot 15,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-67}}{2}\right) = 5280 = 32\cdot 3\cdot 5\cdot 11,\]
\[\Tight -\gamma_2\left(\frac{-3+\sqrt{-163}}{2}\right) = 640320 = 64\cdot 3\cdot 5\cdot 23\cdot 29.\]

What is remarkable about these numbers is that they factor into relatively small primes.

For discriminant $-27$ too there is only one class. Since this discriminant is divisible by 3, however, it is not $\gamma_2(\omega)$\Sic{3x742} but only $j(\omega)$ that is a rational number. A similar calculation gives:
\[-j\left(\frac{-1+\sqrt{-27}}{2}\right) = 3\cdot 2^{15}\cdot 5^3.
\Sic{3x743}\]

\WSec{3}{126}{The class invariants $f(\omega)^{24}$.}{The class invariants f(ω)²⁴.}
The roots of the cubic equation
\Weq{e-3-126-1}{1}{(u-16)^3 - u\,j(\omega) = 0}
are, as we saw earlier in general (\Go{\Here-s-3-54}{\S~54}),
\[u = f(\omega)^{24}, \quad -f_1(\omega)^{24}, \quad -f_2(\omega)^{24},\]
or
\Weq{e-3-126-2}{2}{f(\omega)^{24}, \quad f(\omega+1)^{24}, \quad f\left(1-\frac{1}{\omega}\right)^{24}.}

Now let $\omega$ again be the root of the quadratic equation
\Weq{e-3-126-3}{3}{A\omega^2 + B\omega + C = 0}
with negative discriminant
\Weq{}{4}{D = B^2 - 4AC,}
where $A$, $B$, $C$ have no common divisor, and let $j(\omega)$ be the \emph{class invariant}. If we set
\[\omega' = \omega+1, \quad \omega'' = 1-\frac{1}{\omega},\]
then:
\Weq{e-3-126-5}{5}{\begin{aligned}
&A\omega'^2 + (B-2A)\omega' + (A-B+C) = 0,\\
&A+B+C-(B+2C)\omega''+C\omega''^2 = 0.
\end{aligned}}

\NFolio{3}{463}Thus the three arguments of \Go{\Here-e-3-126-2}{(2)} are the roots of equivalent quadratic forms.

We distinguish three cases:

1. $D\equiv 0 \pmod{4}$. Here $B$ is even, and $A$ and $C$ cannot both be even. Thus one of the three forms \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)} has two odd outer coefficients, and the other two have one even and one odd outer coefficient.

2. If $D\equiv 1 \pmod{8}$, then $B$ is odd, $B^2\equiv 1 \pmod{8}$, $AC\equiv 0 \pmod{2}$, so at least one of the two coefficients is even, and among the three forms \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)} there is one, and only one, with two even outer coefficients.

3. If $D\equiv 5 \pmod{8}$, then $4AC\equiv 4 \pmod{8}$, and both outer coefficients $A$ and $C$ are \emph{odd}.

If we can set up an equation with integer coefficients that only one of the three roots \Go{\Here-e-3-126-2}{(2)} satisfies, it follows that this \emph{one} root can be expressed rationally in terms of $j(\omega)$ and is thus a class invariant.

For an odd degree of transformation $n$ (\Go{\Here-s-3-73}{\S\S~73}, 74), the functions
\Weq{e-3-126-6}{6}{u = f(\omega)^{24}, \quad v = f\left(\frac{c+\partial\omega}{a}\right)^{24} \quad (c\equiv 0) \pmod{2}}
satisfy a transformation equation:
\[\Phi_n(u,v) = 0.\]
Thus by \Go{\Here-s-3-53}{\S~53} the equation
\Weq{e-3-126-7}{7}{\Phi_n(u,u) = 0}
is satisfied only if, for one of the quantities \Go{\Here-e-3-126-6}{(6)}, we have
\Weq{e-3-126-8}{8}{\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},}
with a linear transformation belonging to the first or second class (\Go{\Here-s-3-36}{\S~36}):
\Weq{e-3-126-9}{9}{\begin{aligned}
&\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \pmod{2}\\
\text{or}\quad &\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \equiv \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \pmod{2}.
\end{aligned}}

Comparing \Go{\Here-e-3-126-8}{(8)} with \Go{\Here-e-3-126-3}{(3)}, however, leads, as above, to the conditions:
\Weq{e-3-126-10}{10}{\Folio{3}{464}\begin{aligned}
&\beta\partial = Ax,\\
&\alpha c - \gamma a = Cx,\\
&\beta c - \delta a + \alpha\partial = Bx,\\
&\beta c - \delta a - \alpha\partial = y,\\
&\beta c - \delta a = \frac{Bx+y}{2}, \quad \alpha\partial = \frac{Bx-y}{2},\\
&4n = y^2 - Dx^2.
\end{aligned}}

If we take $A$ and $n$ to have no common divisor, then we must have $\partial = 1$, $a = n$. For a prime dividing $x$ and $\partial$ would also have to divide $y$ and hence $\alpha c - \gamma a$ and $\beta c - \delta a$ and, since $\alpha\delta - \beta\gamma = 1$, also $a$ and $c$, whereas $a$, $c$, $\partial$ are to have no common divisor. We determine $\alpha$, $\beta$, $\gamma$, $\delta$, $c$ from \Go{\Here-e-3-126-10}{(10)} just as \Go{\Here-s-3-125}{in the preceding section}. We first get the two congruences
\[cAx \equiv \frac{Bx+y}{2}, \quad c\,\frac{Bx-y}{2} \equiv Cx \pmod{n},\]
either of which follows from the other if $x$ is relatively prime to $n$, and the condition
\[c \equiv 0 \pmod{2}\]
is compatible with them. We also get:
\Weq{}{11}{\begin{aligned}
&\alpha = \frac{Bx-y}{2}, \quad n\gamma = -Cx + c\,\frac{Bx-y}{2},\\
&\beta = Ax, \qquad\qquad n\delta = -\frac{Bx+y}{2} + Acx.
\end{aligned}}

Now if $D$, and hence $B$, is odd, then since by \Go{\Here-e-3-126-9}{(9)} $\alpha$ and $\delta$ are either both even or both odd, $x$ and $y$ must be even. Thus $\beta$ and $\gamma$ are even, and $\alpha$ and $\delta$ must be odd. Consequently one of the two numbers $\frac{1}{2}x$, $\frac{1}{2}y$ must be even and the other odd. But that does not depend on how $A$ and $C$ behave modulo 2.

Thus if one of the three quantities \Go{\Here-e-3-126-2}{(2)} satisfies equation \Go{\Here-e-3-126-7}{(7)}, so do the other two, and we cannot separate the three from one another.

We must therefore take $B$ even, and for simplicity we set
\Weq{}{12}{D = -4m,}
where $m$ is a positive integer.

We distinguish the following cases:

\NFolio{3}{465}1. If $D\equiv 4\pmod{8}$, we set
\[n=m,\quad x=1,\quad y=0,\]
\[\Tight \alpha=\frac{B}{2},\quad \beta=A,\]
\[\Tight \gamma\equiv -C,\quad \delta\equiv\frac{B}{2}\pmod{2}.\]

Since the three coefficients $A$, $B$, $C$ cannot all be even, congruence \Go{\Here-e-3-126-9}{(9)} requires that the two outer coefficients be odd and that the middle one be divisible by 4. This occurs for only one of the three forms \Go{\Here-e-3-126-3}{(3)}, \Go{\Here-e-3-126-5}{(5)}, so one of the three functions \Go{\Here-e-3-126-2}{(2)} satisfies equation \Go{\Here-e-3-126-7}{(7)} and is therefore a class invariant.
\[\begin{aligned}
2.\quad &D\equiv 0\pmod{8},\\
&n=m+1,\quad x=1,\quad y=\pm 2,\\
&\alpha=\frac{B}{2}-1,\quad \beta=A,\\
&\gamma\equiv -C,\quad \delta\equiv\frac{B}{2}+1\pmod{2}.
\end{aligned}\]

Here too, then, the two outer coefficients must be odd and we must have $B\equiv 2\pmod{4}$, and everything proceeds as above. This proves:

1. \emph{If $\omega$ is the root of a primitive quadratic equation with negative discriminant $D$ divisible by 4 and with odd outer coefficients, then $f(\omega)^{24}$ is a class invariant for discriminant $D$.}

The assumption that $A$ is relatively prime to $n$, that is, to $m+1$ or to $m$, can now be dropped as inessential.

For if we apply a linear transformation $(S)$ to $\omega$, equation \Go{\Here-e-3-126-3}{(3)}, with $A$, $C$ odd, goes over into an equivalent equation whose outer coefficients are both odd if and only if $(S)$ belongs to the first or second class, that is, if $f(\omega)^{24}$ is left unchanged by $(S)$. We can then choose $(S)$ so that the first coefficient of the transformed equation \Go{\Here-e-3-126-3}{(3)} is relatively prime to any given number, and hence to $n$ as well.

\NFolio{3}{466}This procedure does not apply to the case $m=1$, because $\Phi_n(u,u)$ vanishes identically for $n=1$, $\omega=i$ (but only for this value). For $m=1$, however, we had already found (\Go{\Here-s-3-83}{\S~83}):
\[f(i)^{24}=64,\]
so the theorem just stated holds in this case as well.

If $m$ is odd and $A$, $C$ are odd, the middle coefficient $B$ is divisible by 4; if $m$ is even, on the other hand, under the same assumption $B$ is not divisible by 4. But by substituting $\omega+1$ for $\omega$ we can make $B$ divisible by 4 even when $m$ is even; then $C$, too, becomes even. The interchange $(\omega,\omega+1)$, however, takes $f(\omega)^{24}$ to $-f_1(\omega)^{24}$, so we can also state our theorem as follows:

2. \emph{If $\omega$ is the root of the quadratic equation}
\[A\omega^2+B\omega+C=0,\]
\emph{with $A$ odd and $B$ divisible by 4\Sic{3x744}, then $f(\omega)^{24}$ or $f_1(\omega)^{24}$ is a class invariant, according as $D\equiv 4$ or $D\equiv 0\pmod{8}$.}

Since $A$ and $C$ cannot both be even, only three cases are possible, and the interchanges
\[(\omega,\omega+1),\quad \left(\omega,-\frac{1}{\omega}\right)\]
reduce the second to the first and the third to the second. Thus in these cases we have:
\Weq{e-3-126-13}{13}{\begin{array}{lll}
A\equiv 1, & C\equiv 1 \pmod{2}, & \text{class invariant } f(\omega)^{24},\\
A\equiv 1, & C\equiv 0 & \text{\dito}\quad\text{\dito}\quad f_1(\omega)^{24},\\
A\equiv 0, & C\equiv 1 & \text{\dito}\quad\text{\dito}\quad f_2(\omega)^{24}.
\end{array}}

In particular, if we start from the principal form of discriminant $-4m$, $(1,0,m)$, then $f(\sqrt{-m})^{24}$ for odd $m$ and $f_1(\sqrt{-m})^{24}$ for even $m$ is a class invariant. These two numbers have positive real values, and they will be the ones we chiefly consider in the calculations below.

From equation \Go{\Here-e-3-126-1}{(1)} we conclude (Vol.~II, \Go{\Here-s-2-137}{\S~154}, 11) that since $j(\omega)$ is an integral algebraic number, $f(\omega)^{24}$ must also be an integral algebraic number, and the form of equation \Go{\Here-e-3-126-1}{(1)} shows that the norm of this number is a power of 2.

\NextFolio{3}{467}\WSec{3}{127}{The powers of $f(\omega)$ as class invariants.}{The powers of f(ω) as class invariants.}
By the definition of $\gamma_2(\omega)$ we have:
\Weq{e-3-127-1}{1}{f(\omega)^8=\dfrac{f(\omega)^{24}-16}{\gamma_2(\omega)}.}

If $\omega$ is the root of an equation
\Weq{e-3-127-2}{2}{A\omega^2+2B\omega+C=0,\quad AC-B^2=m,}
whose discriminant $-4m$ is not divisible by 3, we may assume, by passing to an equivalent equation if necessary, that $A$, $C$ are odd, that $A$ is not divisible by 3, and that $B$ is divisible by 3. But then by the two preceding sections $f(\omega)^{24}$ and $\gamma_2(\omega)$ are class invariants, and from \Go{\Here-e-3-127-1}{(1)} we get the theorem:

3. \emph{If $\omega$ is the root of a quadratic form whose discriminant is negative and not divisible by 3, whose two outer coefficients are odd, and whose middle coefficient is divisible by 6, then}
\[f(\omega)^8\]
\emph{is a class invariant.}

To see whether still lower powers of $f(\omega)$ can be class invariants, we use the formula
\Weq{e-3-127-3}{3}{f(\omega+2r)^6=i^{-r}f(\omega)^6,}
where $r$ is an integer. The values
\[\omega_r=\omega+2r\]
are the roots of equivalent quadratic equations
\[A\omega_r^2+2B_r\omega_r+C_r=0,\]
where
\Weq{}{4}{B_r=B-2Ar,}
and we can choose $r$ modulo 4 so that for odd $m$ we have:
\Weq{}{5}{B_r\equiv 0,2,4,6\pmod{8},}
and for even $m$:
\Weq{}{6}{B_r\equiv 1,3,5,7\pmod{8}.}

If we can find an equation with rational coefficients that is satisfied, among the four values \Go{\Here-e-3-127-3}{(3)}, either only
\NFolio{3}{468}by the one corresponding to $r=0$, or by the two corresponding to $r=0,2$, it follows that $f(\omega)^6$ or $f(\omega)^{12}$ is a class invariant.

If, in addition, $m$ is not divisible by 3, we can take all the $B_r$ to be divisible by 3. Combining this with Theorem 3\Sic{3x745}, we then find that
\[f(\omega)^8f(\omega)^{-6}=f(\omega)^2 \quad\text{or}\quad f(\omega)^{12}f(\omega)^{-8}=f(\omega)^4\]
are also among the class invariants.

With our next aim now set out, we use the result of \Go{\Here-s-3-73}{\S~73} that between
\[v=f\!\left(\frac{c+\partial\omega}{a}\right)^{3},\quad u=f(\omega)^3\]
there is a modular equation
\Weq{e-3-127-7}{7}{\Phi_n(u,v)=0}
if
\[a\partial=n,\quad c\equiv 0\pmod{16}.\]
The equation derived from it,
\Weq{}{8}{\Phi_n(u,u)=0,}
is satisfied if and only if
\Weq{e-3-127-9}{9}{\dfrac{c+\partial\omega}{a}=\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega},}
where $\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}$ is a linear transformation of the first or second class satisfying [by \Go{\Here-e-3-40-12}{\S~40, (12)}] the condition:
\[\left(\frac{2}{\alpha-\beta}\right)e^{-\frac{\pi i}{8}(\alpha-\beta)(\alpha+\beta+\gamma-\delta)}=1,\]
or the equivalent condition:
\Weq{e-3-127-10}{10}{\alpha\gamma+\beta\delta+2\alpha^2-2\alpha\beta-2\alpha\delta\equiv 0\pmod{16}.}

But if $\omega$ satisfies equation \Go{\Here-e-3-127-2}{(2)}, it follows from \Go{\Here-e-3-127-9}{(9)}, as we saw \Go{\Here-s-3-126}{in the preceding section}, that:
\Weq{}{11}{\begin{array}{ll}
n=y^2+mx^2, & \\
\alpha=Bx-y, & n\gamma=-Cx+c(Bx-y),\\
\beta=Ax, & n\delta=-Bx-y+Acx.
\end{array}}

If we first take $m$ odd, we can set $n=m$, hence $x=1$, $y=0$, and since $c$ is divisible by 16, it follows that:
\[\alpha=B,\quad \beta=A,\quad \gamma\equiv -mC,\quad \delta\equiv -mB\pmod{8}.\]
\NFolio{3}{469}Thus \Go{\Here-e-3-127-10}{(10)} gives:
\Weq{e-3-127-12}{12}{B\left(m\,\frac{A+C}{2} - (m+1)\,B + A\right) \equiv 0 \pmod{8}.}

Now if $m \equiv 3 \pmod{4}$, then $A + C \equiv 0 \pmod{4}$ and the expression in parentheses in \Go{\Here-e-3-127-12}{(12)} is odd, so \Go{\Here-e-3-127-12}{(12)} is satisfied \emph{only} under the assumption that
\[B \equiv 0 \pmod{8}.\]

To avoid repetition, in the theorems that follow we will assume once and for all that $\omega$ is the root of an equation \Go{\Here-e-3-127-2}{(2)}\Sic{3x746} of discriminant $-4m$ in which $A$ is odd and $B$ is divisible by 8. Thus the following theorem is proved:

4. \emph{If $m \equiv 3 \pmod{4}$, then $f(\omega)^6$ is a class invariant.}

If further $m \equiv 5 \pmod{8}$, congruence \Go{\Here-e-3-127-12}{(12)} reduces to:
\[B\left(\frac{5C - A}{2} + 2B\right) \equiv 0 \pmod{8},\]
and this condition is satisfied if $B$ is divisible by 4, but not if $B$ is divisible by 2 and not by 4. It follows that:

5. \emph{If $m \equiv 5 \pmod{8}$, then $f(\omega)^{12}$ is a class invariant.}

If $m \equiv 1 \pmod{8}$, nothing can be inferred from congruence \Go{\Here-e-3-127-12}{(12)}. This agrees with the fact that in this case $\Phi_m(u, u)$ depends only on $u^8$. To get similar results here too, we use the transformation of the second order. In \Go{\Here-e-3-127-7}{(7)} we take
\Weq{}{13}{n \equiv 1 \pmod{8}}
and set:
\[u\,v = \pm \sqrt{2}^{3},\]
that is:
\[f\left(\frac{c + \partial\omega}{a}\right)^{3} f(\omega)^{3} = \pm \sqrt{2}^{3},\]
or [\Go{\Here-e-3-34-18}{\S~34, (18)}]:
\Weq{e-3-127-14}{14}{f\left(\frac{c + \partial\omega}{a}\right)^{3} = \pm f\left(\frac{\omega - 1}{\omega + 1}\right)^{3}.}

Equation \Go{\Here-e-3-127-7}{(7)} thus becomes an equation:
\Weq{e-3-127-15}{15}{\Phi_n\left(u, \frac{\pm\sqrt{2}^{3}}{u}\right) = 0,}
\NFolio{3}{470}or, more precisely, two equations according to the choice of sign, containing only rational coefficients apart from the product
\[\sqrt{2}\, f(\omega)^2.\]
We see this last point from the fact that the only products $u^h v^k$ occurring in equation \Go{\Here-e-3-127-7}{(7)} are those in which $h+k$ is even (cf. the beginning of \Go{\Here-s-3-74}{\S~74}).

Relation \Go{\Here-e-3-127-14}{(14)} now requires that $\omega$ satisfy an equation
\Weq{e-3-127-16}{16}{\frac{c + \partial\omega}{a} = \frac{\gamma(\omega+1) + \delta(\omega-1)}{\alpha(\omega+1) + \beta(\omega-1)}}
in which $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ is a linear transformation belonging to the first or second class. But for one of the two equations \Go{\Here-e-3-127-14}{(14)} actually to be satisfied, we also need, by \Go{\Here-e-3-40-12}{\S~40, (12)}:
\Weq{e-3-127-17}{17}{(\alpha - \beta)(\alpha + \beta + \gamma - \delta) \equiv 0 \pmod{8}.}

Now if $\omega$ is the root of the quadratic equation \Go{\Here-e-3-127-2}{(2)}, we get from \Go{\Here-e-3-127-16}{(16)}, as above:
\Weq{e-3-127-18}{18}{\begin{aligned}
\partial(\alpha + \beta) &= Ax, \\
\partial(\alpha - \beta) &= Bx + y, \\
c(\alpha - \beta) - a(\gamma - \delta) &= Cx, \\
c(\alpha + \beta) - a(\gamma + \delta) &= Bx - y, \\
2n &= y^2 + mx^2.
\end{aligned}}

If, then, as we assumed,
\[m \equiv 1 \pmod{8},\]
we set:
\[n = \frac{m+1}{2} \quad \text{or} \quad \frac{m+9}{2},\]
according as $m \equiv 1$ or $\equiv 9 \pmod{16}$, so that $n \equiv 1 \pmod{8}$ as well. We must then take $x = 1$, $y = \pm 1$ or $= \pm 3$, and if we assume $A$ relatively prime to $n$, we have $\partial = 1$, $a = n$, and \Go{\Here-e-3-127-18}{(18)} gives:
\[\begin{aligned}
\alpha + \beta &= A, & n(\gamma - \delta) &= -C + c(B+y), \\
\alpha - \beta &= B + y, & n(\gamma + \delta) &= -B + y + cA.
\end{aligned}\]

Thus, since $B+y$ is odd and $c \equiv 0 \pmod{16}$, condition \Go{\Here-e-3-127-17}{(17)} gives:
\[A \equiv C \pmod{8},\]
\NFolio{3}{471}which is possible only if $B \equiv 0 \pmod{4}$. To decide which of the two equations \Go{\Here-e-3-127-15}{(15)} is satisfied, however, what matters by \Go{\Here-e-3-40-12}{\S~40, (12)} is whether
\[(\alpha - \beta)^2 - 1 + (\alpha - \beta)(\alpha + \beta + \gamma - \delta),\]
or, what amounts to the same thing,
\[(B+y)^2 - 1 + (B+y)(A - nC),\]
is divisible by 16 or only by 8. Now if we increase $B$ in this expression by an odd multiple of 4, it changes by an odd multiple of 8. We conclude that, according as $B \equiv 0$ or $\equiv 4 \pmod{8}$, \emph{one or the other} of the two equations \Go{\Here-e-3-127-15}{(15)} is satisfied.

This proves:

6. If $m \equiv 1 \pmod{8}$, \emph{then $\sqrt{2}\, f(\omega)^6$ is a class invariant}.

In the cases where $m \equiv 3 \pmod{4}$, we can go one step further. Besides the Schlaefli modular equations, we met in \Go{\Here-s-3-73}{\S~73} the equations
\Weq{e-3-127-19}{19}{\Phi_n(u_1, v_1) = 0}
that hold between
\Weq{}{20}{u_1 = f_1(\omega)^3, \quad v_1 = \left(\frac{2}{a}\right) f_1\left(\frac{c+\partial\omega}{a}\right)^3,}
and it follows from \Go{\Here-e-3-73-10}{\S~73, (10)}, \Go{\Here-e-3-73-15}{(15)} that if we assume $n \equiv 7 \pmod{8}$, then $\Phi_n(u_1, v_1)$ can be expressed rationally in terms of
\[u_1 v_1, \quad u_1^8 + v_1^8.\]
So if in \Go{\Here-e-3-127-19}{(19)} we set
\Weq{e-3-127-21}{21}{v_1 = f_1\left(\frac{c+\partial\omega}{a}\right)^3 = \pm f_2(\omega)^3, \quad u_1 = f_1(\omega)^3,}
then
\[u_1 v_1 = \frac{\pm \sqrt{2}^{3}}{f(\omega)^3},\]
and $u_1^8 + v_1^8$ can be expressed rationally in terms of $f(\omega)^{24}$ [\Go{\Here-e-3-34-11}{\S~34, (11)}]. That is,
\[\Phi_n(u_1, v_1) = 0\]
becomes one or, depending on the choice of sign, two rational equations for
\[\xi = \sqrt{2}\, f(\omega)^3,\]
which we will denote by
\Weq{e-3-127-22}{22}{F(\pm\xi) = 0.}

\NFolio{3}{472}Conversely, equation \Go{\Here-e-3-127-22}{(22)} gives an equation of the form \Go{\Here-e-3-127-21}{(21)}, with the signs agreeing in both, and equation \Go{\Here-e-3-127-21}{(21)} requires by \Go{\Here-e-3-40-7}{\S~40, (7)}:
\Weq{e-3-127-23}{23}{\begin{aligned}
&\frac{c + \partial\omega}{a} = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}, \quad \delta \equiv 0 \pmod{2}, \\
&\gamma^2 - 1 + \gamma(2\alpha - \delta) \equiv 0 \ \text{or} \equiv 8 \pmod{16}.
\end{aligned}}
According as one congruence or the other holds, one sign or the other applies in \Go{\Here-e-3-127-21}{(21)} and \Go{\Here-e-3-127-22}{(22)}.

If we take $m = n$, so that $m \equiv -1 \pmod{8}$, then \Go{\Here-e-3-127-2}{(2)} and \Go{\Here-e-3-127-23}{(23)} give, just as above:
\[\begin{aligned}
\beta &= A, & n\gamma &= -C + cB, \\
\alpha &= B, & n\delta &= -B + cA,
\end{aligned}\]
and hence the second congruence \Go{\Here-e-3-127-23}{(23)} gives:
\[C^2 + CB - 1 \equiv 0 \ \text{or} \equiv 8 \pmod{16}.\]
From this it follows first of all that $B$ must be divisible by 8 in any case. But if we increase $B$ by an odd multiple of 8, one of these congruences goes over into the other, and consequently one sign in \Go{\Here-e-3-127-21}{(21)} goes over into the other. Thus for a given $\omega$ only one of the two equations \Go{\Here-e-3-127-22}{(22)} holds, and it follows that:

7. \emph{If $m \equiv 7 \pmod{8}$, then $\sqrt{2}\, f(\omega)^3$ is a class invariant.}

If we may trust an induction borne out by all known examples, the following theorem holds as well:

8. \emph{If $m \equiv 3 \pmod{8}$, then $f(\omega)^3$ is a class invariant.}

But a general proof is still lacking.

If $m \equiv 2 \pmod{4}$, we use the same procedure as above in the case $m \equiv 1 \pmod{8}$.

We set
\Weq{e-3-127-24}{24}{2n = m + y^2,}
and take $y = 0$ or $= \pm 2$, so that $n \equiv 1 \pmod{4}$.

If we then set
\Weq{}{25}{v_1 = f_2\left(\frac{\omega}{2}\right)^3 = \frac{\sqrt{2}^{3}}{f_1(\omega)^3}, \quad u_1 = f_1(\omega)^3}
in equation \Go{\Here-e-3-127-19}{(19)}, we get an equation containing only $\sqrt{2}\, f_1(\omega)^6$ and rational coefficients. But \Go{\Here-e-3-127-19}{(19)} is satisfied [\Go{\Here-e-3-40-7}{\S~40, (7)}] only if
\Weq{e-3-127-26}{26}{\Folio{3}{473}\frac{c+\partial\omega}{a} = \frac{2\gamma+\delta\omega}{2\alpha+\beta\omega}, \quad \delta \equiv 0 \pmod{2}}
and, in addition,
\Weq{}{27}{\gamma^2 - 1 + \gamma(2\alpha-\delta) \equiv 0 \pmod{16}.}
From \Go{\Here-e-3-127-26}{(26)} and \Go{\Here-e-3-127-24}{(24)} it follows that:
\[\begin{aligned}
2\alpha &= B+y, & 2n\gamma &\equiv -C\\
\beta &= A, & n\delta &\equiv -(B-y)
\end{aligned} \pmod{16},
\Sic{3x747}\]
and from this we conclude, as above:

9. \emph{If $m \equiv 2 \pmod{4}$, then $\sqrt{2}\,f_1(\omega)^6$ is a class invariant.}

Once again, all the examples suggest that if $m \equiv 4 \pmod{8}$, then $\sqrt{2}\,f_1(\omega)^{12}$ \emph{is a class invariant}. But here too a proof is still lacking. If $m$ is divisible by 8, there is no reduction.

In cases 4 through 9\Sic{3x748}, a further reduction to the cube root is possible by theorem 3 if $m$ is not divisible by 3. Thus we get the following cases:
\[m \equiv \pm 1 \pmod{3},\]
\[\Tight \begin{array}{lll}
 & & \text{class invariant}\\
1) & m \equiv 3 \pmod{4} & f(\omega)^2,\\
2) & m \equiv 5 \pmod{8} & f(\omega)^4,\\
3) & m \equiv 1 \ \text{\dito} & \sqrt{2}\,f(\omega)^2,\\
4) & m \equiv 7 \ \text{\dito} & \sqrt{2}\,f(\omega),\\
5) & m \equiv 3 \ \text{\dito} & f(\omega),\\
6) & m \equiv 2 \ \text{\dito} & \sqrt{2}\,f_1(\omega)^2,\\
7) & m \equiv 4 \ \text{\dito} & \sqrt{2}\,f_1(\omega)^4,
\end{array}\]
though cases 5) and 7), to be sure, are inferred only by induction.

The class invariants $f(\omega)$ are particularly well suited to numerical calculation, since they give the simplest results of all. So we will first give a larger series of examples that follow easily from what we have developed so far and at the same time show us the methods we can use to carry calculations of this kind further.

These calculations often present the task of factoring reducible integral rational functions. Of course, once such a factorization has been found, it can be
\NFolio{3}{474}verified at once; but the factors are also easy to find, at least as far as the calculations have been carried to date, since in later cases we can often use earlier results, and besides, we know the general form of the factors. Examples will show this.

\WSec{3}{128}{The first cases of the calculation of $f(\sqrt{-m})$.}{The first cases of the calculation of f(√-m).}
If in the cubic equation
\Weq{e-3-128-1}{1}{u^3 - \gamma_2(\omega)\,u - 16 = 0,}
whose roots by \Go{\Here-s-3-54}{\S~54} are
\[f(\omega)^8, \quad -f_1(\omega)^8, \quad -f_2(\omega)^8,\]
we set $\omega = i$ and hence [\Go{\Here-e-3-125-16}{\S~125, (16)}] $\gamma_2 = 12$, we get:
\[u^3 - 12u - 16 = 0,\]
an equation whose only positive root is $u = 4$, so that in agreement with \Go{\Here-s-3-126}{\S~126} we find:
\Weq{}{2}{f(i) = \sqrt[4]{2}.}
If we set $\omega = \sqrt{-2}$ and hence $\gamma_2 = 20$ [\Go{\Here-e-3-125-17}{\S~125, (17)}], we get from \Go{\Here-e-3-128-1}{(1)} the equation
\[u^3 - 20u - 16 = 0,\]
whose only rational root is $-4$. But by the theorems of the two preceding sections $f_1(\sqrt{-2})^8$ must be rational, so:
\Weq{}{3}{f_1(\sqrt{-2}) = \sqrt[4]{2}.}

Next we set $\omega = e^{\frac{2\pi i}{3}}$, so that $\gamma_2(\omega) = 0$ (\Go{\Here-s-3-117}{\S~117}), and get from \Go{\Here-e-3-128-1}{(1)}:
\[u^3 = 16.\]

This equation is satisfied [\Go{\Here-e-3-34-19}{\S~34, (19)}] by
\[u = -f_2\left(\frac{-1+\sqrt{-3}}{2}\right)^8 = \frac{16\,e^{\frac{2\pi i}{3}}}{f(\sqrt{-3})^8},\]
which gives the positive real value:
\Weq{}{4}{f(\sqrt{-3}) = \sqrt[3]{2}.}

To use the remaining results of \Go{\Here-s-3-125}{\S~125}, we set
\[m = 7, \quad 11, \quad 19, \quad 43, \quad 67, \quad 163\]
\NFolio{3}{475}and use the formula that follows from \Go{\Here-e-3-34-19}{\S~34, (19)}:
\[f(\omega)\,f_2\left(\frac{-3+\omega}{2}\right) = e^{-\frac{\pi i}{8}}\sqrt{2}.\]

Thus if we set
\[f(\sqrt{-m}) = x,\]
then by \Go{\Here-e-3-128-1}{(1)} $x$ is the positive real root of the equation
\Weq{e-3-128-5}{5}{x^{24} + \gamma_2\left(\frac{-3+\sqrt{-m}}{2}\right) x^{16} - 2^8 = 0.}

For $m = 7$ we get, by \Go{\Here-e-3-125-18}{\S~125, (18)},
\Weq{e-3-128-6}{6}{f(\sqrt{-7}) = \sqrt{2},}
while in the other cases, after we substitute the values of $\gamma_2$, equation \Go{\Here-e-3-128-5}{(5)} splits first into two factors of degree 12, then again into two of degree 6, and finally into two of degree 3. The equations we get in this way are cubic equations for $x^8$, $x^4$, $x^2$, $x$; each time we keep only the one with a positive real root, until we have the equation that $f(\sqrt{-m})$ itself satisfies.

To find the first factorization, we write equation \Go{\Here-e-3-128-5}{(5)} in the form:
\[(x^{12} - a x^4)^2 - (b x^8 + c)^2 = 0,\]
and have to determine the \emph{integers} $a$, $b$, $c$ from the equations:
\[2a + b^2 = -\gamma_2, \quad 2bc = a^2, \quad c^2 = 2^8.\]
Thus $c = \pm 16$, and the equation of degree 12 with a positive root is:
\[x^{12} - b x^8 - a x^4 - 16 = 0.\]

The numbers $a$, $b$ are easy to determine from the equations above, and in this way we ultimately find the cubic equations we want. For example, for $m = 11$ we get in succession:
\[\begin{aligned}
x^{12} - 8x^8 + 16x^4 - 16 &= 0,\\
x^6 - 4x^2 - 4 &= 0,\\
x^3 - 2x^2 + 2x - 2 &= 0.
\end{aligned}\]

In the five cases of \Go{\Here-s-3-125}{\S~125} we find the following equations:
\Weq{}{7}{x = f(\sqrt{-11}), \quad x^3 - 2x^2 + 2x - 2 = 0,}
\Weq{e-3-128-8}{8}{\Tight x = f(\sqrt{-19}), \quad x^3 - 2x - 2 = 0,}
\Weq{}{9}{\Tight x = f(\sqrt{-43}), \quad x^3 - 2x^2 - 2 = 0,}
\Weq{}{10}{\Tight x = f(\sqrt{-67}), \quad x^3 - 2x^2 - 2x - 2 = 0,}
\Weq{}{11}{\Tight x = f(\sqrt{-163}), \quad x^3 - 6x^2 + 4x - 2 = 0.}

\NextFolio{3}{476}\WSec{3}{129}{Application of the transformation of the second order to the calculation of class invariants.}{Application of the transformation of the second order to the calculation of class invariants.}
The transformation of the second order can be applied, repeatedly if necessary, to all discriminants $-4m$ for which $y^2 + m x^2$ is a power of 2, for example to $m = 7$, $15$, $23$, $31$.

But these calculations are laborious, and we will find simpler ways to reach our goal in these cases. The transformation of the second order is more useful for finding a new class invariant from a known one when the new discriminant is four times the old one.

The following formulas serve this purpose:

By \Go{\Here-s-3-34}{\S~34} we have:
\[f_1(\omega)^8 + f_2(\omega)^8 = f(\omega)^8,\]
\[\Tight f_1(\omega)^8 f_2(\omega)^8 = \frac{16}{f(\omega)^8},\]
and from these:
\[f_1(\omega)^8 - f_2(\omega)^8 = \frac{\sqrt{f(\omega)^{24} - 64}}{f(\omega)^4}.\]

The sign of the square root changes only for $f(\omega)^{24} = 64$, that is, for $\omega = i$, and as long as $-i\omega$ is real and greater than 1 it is to be taken as positive, since the left-hand side tends to positive infinity as $q$ goes to zero. This gives:
\[2 f_2(\omega)^8 = \frac{f(\omega)^{12} - \sqrt{f(\omega)^{24} - 64}}{f(\omega)^4},\]
or
\[f_2(\omega)^8 f(\omega)^4 \left[f(\omega)^{12} + \sqrt{f(\omega)^{24} - 64}\right] = 32,\]
and in the same way:
\[f_2(\omega)^8 f_1(\omega)^4 \left[f_1(\omega)^{12} + \sqrt{f_1(\omega)^{24} + 64}\right] = 32.\]

Further, by \Go{\Here-e-3-34-16}{\S~34, (16)}, we have:
\[f_1(2\omega)\,f_2(\omega) = \sqrt{2},\]
which gives:
\Weq{}{1}{\begin{aligned}
2 f_1(2\omega)^8 &= f(\omega)^4\left[f(\omega)^{12} + \sqrt{f(\omega)^{24} - 64}\right],\\
&= f_1(\omega)^4\left[f_1(\omega)^{12} + \sqrt{f_1(\omega)^{24} + 64}\right].
\end{aligned}}

These formulas can be used to calculate $f_1(2\omega)$ when $f(\omega)$ or $f_1(\omega)$ is known, and thus to find $f_1(\sqrt{-4m})$ from $f(\sqrt{-m})$
\NFolio{3}{477}or $f_1(\sqrt{-m})$. In this way, taking $f(i)$, $f_1(\sqrt{-2})$, $f(\sqrt{-3})$, $f(\sqrt{-7})$ from the formulas \Go{\Here-s-3-128}{of the preceding section}, we can find very easily:
\Weq{}{2}{f_1(\sqrt{-4})^8 = 8,}
\Weq{}{3}{\Tight f_1(\sqrt{-16})^8 = 8\sqrt2(1+\sqrt2)^2,}
\Weq{}{4}{\Tight f_1(\sqrt{-8})^8 = 8(1+\sqrt2),}
\Weq{}{5}{\Tight f_1(\sqrt{-32})^8 = 32(1+\sqrt2)^2+8\sqrt2\sqrt{8(1+\sqrt2)^4+(1+\sqrt2)}.}

If we set:
\[f_1(\sqrt{-32})^8 = 8x,\]
then $x$ is a root of the biquadratic class equation
\Weq{}{6}{(x^2-24x-2)^2-8(8x+1)^2=0,}
which splits into two quadratic equations
\[x^2-8(1\pm\sqrt2)^2x-2(1\pm\sqrt2)=0\]
upon adjoining $\sqrt2$. In the same way, we also find:
\Weq{}{7}{f_1(\sqrt{-12})^4 = 2\sqrt[6]{2}(1+\sqrt3),}
\Weq{}{8}{\Tight f_1(\sqrt{-28})^4 = 2\sqrt2(3+\sqrt7).}

We will apply this method to other cases later.

\WSec{3}{130}{Calculation of class invariants from Schlaefli's modular equations.}{Calculation of class invariants from Schlaefli’s modular equations.}
I. If, in one of the equations between $u=f(\omega)$ and $v=f(n\omega)$ or between $u=f_1(\omega)$ and $v=f_1(n\omega)$ (\Go{\Here-s-3-73}{\S~73}), we substitute for $u$ one of the known values of $f(\sqrt{-m})$ or $f_1(\sqrt{-m})$, we get an equation satisfied by $f(\sqrt{-n^2m})$ or $f_1(\sqrt{-n^2m})$.

This equation may still contain extraneous factors, which we have to find and remove.

If $n$ is prime, \Go{\Here-s-3-123}{\S~123} tells us exactly what these superfluous factors are. If $n$ divides $m$, a linear factor belonging to determinant $-m$ must be separated off from the equation in question; if $-m$ is a quadratic nonresidue modulo $n$, there are no superfluous factors at all; if $-m$ is a quadratic residue modulo $n$, a quadratic factor belonging to discriminant
\NFolio{3}{478}$-4m$ must be separated off; and if $m=1$, the equation left after the extraneous factors have been separated off is a square.

As examples of these cases we take:
\[\begin{aligned}
&1. & m&=3, & n&=3, & &\text{separation of a linear factor.}\\
&2. & m&=2, & n&=5, & &\text{no extraneous factor.}\\
&3. & m&=2, & n&=3, & &\text{separation of a quadratic factor.}\\
&4. & m&=1, & n&=3, & &\text{square.}\\
&5. & m&=1, & n&=5, & &\text{square after separation of a quadratic factor.}\\
&6. & m&=1, & n&=7, & &\text{square.}
\end{aligned}\]

In Case 1 we have to put, in the formula of \Go{\Here-s-3-73}{\S~73} for degree of transformation $n=3$,
\[u^3=2,\quad v^3=f(\sqrt{-27})^3=2x,\]
so that
\[A=x^2+\frac{1}{x^2},\quad B=4x-\frac{2}{x},\]
and consequently
\[x^4-4x^3+2x+1=(x-1)(x^3-3x^2-3x-1)=0.\]
Thus for $m=27$ we get:
\Weq{}{1}{f(\sqrt{-27})^3=2x,\quad x^3-3x^2-3x-1=0.}

In Case 2 we put, in System II of \Go{\Here-s-3-73}{\S~73} ($n=5$),
\[u_1=f_1(\sqrt{-2})=\sqrt[4]{2},\quad v_1=f_1(\sqrt{-50})=\sqrt[4]{2}\,x,\]
\[\Tight A_1=\frac{1}{x^3}-x^3,\quad B_1=2\Bigl(x^2+\frac{1}{x^2}\Bigr),\]
and so get the equation of degree 6 (with no extraneous divisor):
\Weq{e-3-130-2}{2}{\frac{1}{x^3}-x^3+2\Bigl(x^2+\frac{1}{x^2}\Bigr)=0,\quad f_1(\sqrt{-50})=\sqrt[4]{2}\,x.}
On setting
\[y=\frac{1}{x}-x,\]
this reduces to the third degree:
\Weq{}{3}{y^3+2y^2+3y+4=0.}

\NFolio{3}{479}In Case 3 we put, in System II of \Go{\Here-s-3-73}{\S~73} ($n=3$),
\[u_1=\sqrt[4]{2},\quad v_1^3=f_1(\sqrt{-18})^3=\sqrt[4]{2}\,x,\]
\[\Tight A_1=\frac{2}{x^2}-\frac{x^2}{2},\quad B_1=2x+\frac{4}{x},\]
\[\Tight x^4-4x^3-8x-4=(x^2+2)(x^2-4x-2),\]
and hence
\Weq{e-3-130-4}{4}{x^2-4x-2=0,\quad f_1(\sqrt{-18})^3=\sqrt[4]{2}\,x.}

Solving \Go{\Here-e-3-130-4}{(4)} gives:
\Weq{}{5}{x=2+\sqrt6.}

In Case 4 we have:
\[u=f(i)=\sqrt[4]{2},\quad v^3=f(\sqrt{-9})^3=\sqrt[4]{2}\,x,\]
\[\Tight A=\frac{x^2}{2}+\frac{2}{x^2},\quad B=2x-\frac{4}{x},\]
\[\Tight x^4-4x^3+8x+4=(x^2-2x-2)^2=0,\]
and hence
\Weq{}{6}{x^2-2x-2=0,\quad f(\sqrt{-9})^3=\sqrt[4]{2}\,x,}
\Weq{}{7}{\Tight x=1+\sqrt3.}

In Case 5:
\[u=f(i)=\sqrt[4]{2},\quad v=f(\sqrt{-25})=\sqrt[4]{2}\,x,\]
\[\Tight A=x^3+\frac{1}{x^3},\quad B=2\Bigl(x^2-\frac{1}{x^2}\Bigr),\]
\[\Tight x^3+\frac{1}{x^3}-2\Bigl(x^2-\frac{1}{x^2}\Bigr)=\Bigl(x+\frac{1}{x}\Bigr)\Bigl(x-\frac{1}{x}-1\Bigr)^2=0,\]
\Weq{}{8}{\Tight x-\frac{1}{x}-1=0,\quad f(\sqrt{-25})=\sqrt[4]{2}\,x,}
\Weq{}{9}{\Tight x=\frac{1+\sqrt5}{2}.}

Finally, for $n=7$ we put
\[u=\sqrt[4]{2},\quad v=f(\sqrt{-49})=\frac{x}{\sqrt[4]{2}}\]
and find
\[\begin{aligned}
0 &= (x^8-4x^7+28x^4-32x+16)\\
  &= (x^4-2x^3-2x^2-4x+4)^2,
\end{aligned}\]
from which, by solving a quadratic equation, we readily get:
\Weq{e-3-130-10}{10}{x+\frac{2}{x}=1+\sqrt7,\quad x=\sqrt[4]{2}\,f(\sqrt{-49}).}

\NFolio{3}{480}The class invariants listed in the table at the end for
\[m=75,\quad 36,\quad 100,\quad 63,\quad 175\]
were calculated in the same way, and these calculations can be carried further still.

II. There are several other ways of using the Schlaefli modular equations to calculate class invariants.

If we put
\[\omega=-\frac{m}{\omega},\quad \omega=\sqrt{-m},\]
then
\Weq{}{11}{f(\omega)=f\Bigl(\frac{\omega}{m}\Bigr)=f(\sqrt{-m}).}
So if we put
\[u=v\]
in the modular equation for degree of transformation $m$, we get an equation with $u=f(\sqrt{-m})$ among its roots. In System I of \Go{\Here-s-3-73}{\S~73} we must then always set $A=2$, and we get the formulas:
\[m=3,\quad B=u^6-\frac{8}{u^6}=2;\]
\[\Tight m=5,\quad B=u^4-\frac{4}{u^4}=2;\]
\[\Tight m=7,\quad B=u^6+\frac{8}{u^6}=9;\]
\[\Tight m=11,\quad B=u^2-\frac{2}{u^2},\quad B^5-B^3-2B=2;\]
\[\Tight m=13,\quad B=u^{12}-\frac{64}{u^{12}}=9\cdot2^5;\]
\[\Tight m=17,\quad B=u^8+\frac{16}{u^8},\quad B^2-68B-544=0;\]
\[\Tight m=19,\quad B=u^6-\frac{8}{u^6},\quad B^3-38B^2+252B-648=0.\]

The cases $m=3,7,11,19$ give no new results, but they can be used to verify those found earlier. From $m=5,13$, by solving a quadratic equation, we get:
\Weq{}{12}{\Folio{3}{481}f(\sqrt{-5})^4 = 1 + \sqrt5,}
\Weq{}{13}{\Tight f(\sqrt{-13})^4 = 3 + \sqrt{13}.}

For $m = 17$ the class number is 4, so the equation given above, which is of degree 4 in $u^8$, is the class equation. Solving it for $B$, we get:
\[\begin{aligned}
u^8 + \frac{16}{u^8} &= 34 + 10\sqrt{17}, \\
u^4 + \frac{4}{u^4} &= 5 + \sqrt{17}, \\
\left(u^2 + \frac{2}{u^2}\right)^2 &= \frac{(1+\sqrt{17})^2}{2}.
\end{aligned}\]
Thus if we put
\[\sqrt2\,x = f(\sqrt{-17})^2,\]
we get the quadratic equation for $x$:
\Weq{}{14}{x + \frac1x = \frac{1+\sqrt{17}}{2}.}

III. For $\omega$ we take the root of the quadratic equation
\[2\omega^2 + 2r\omega + n = 0,\]
where $n$ is an odd integer and $r$ an integer whose square is less than $2n$, so that:
\Weq{e-3-130-15}{15}{2\omega + 2r = -\frac{n}{\omega},}
\Weq{e-3-130-16}{16}{\Tight \omega = \frac{-r+\sqrt{-m}}{2}, \quad m = 2n-r^2.}

Then by \Go{\Here-s-3-34}{\S~34} we have
\Weq{}{17}{f_2(\omega) f_1(2\omega+2r) = e^{-\frac{r\pi i}{12}}\sqrt2,}
and by \Go{\Here-e-3-130-15}{(15)}, \Go{\Here-e-3-130-16}{(16)},
\Weq{}{18}{f_2(\omega) f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{12}}\sqrt2,}
\Weq{}{19}{\Tight f_2(\omega) = \frac{e^{-\frac{r\pi i}{12}}\sqrt2}{f_1(r+\sqrt{-m})}.}
Thus if, according as $r$ and hence $m$ are even or odd, we put
\Weq{}{20}{x = f_1(\sqrt{-m}), \quad x = f(\sqrt{-m}),}
\NFolio{3}{482}we get
\Weq{}{21}{f_2(\omega) = \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x}, \quad f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,}
and these are the values to substitute for $u_1$, $v_1$ in System II, \Go{\Here-s-3-73}{\S~73}, to get an equation for $x$.

Putting the various admissible values in place of $r$, we get from \Go{\Here-e-3-130-16}{(16)}:
\[\begin{aligned}
n &= 3, & m &= 6,\ 5,\ 2,\\
n &= 5, & m &= 10,\ 9,\ 6,\ 1,\\
n &= 7, & m &= 14,\ 13,\ 10,\ 5,\\
n &= 11, & m &= 22,\ 21,\ 18,\ 13,\ 6,\\
n &= 13, & m &= 26,\ 25,\ 22,\ 17,\ 10,\ 1,\\
n &= 17, & m &= 34,\ 33,\ 30,\ 25,\ 18,\ 9,\\
n &= 19, & m &= 38,\ 37,\ 34,\ 29,\ 22,\ 13,\ 2.
\end{aligned}\]

As a simple example we choose $n = 7$ and get from \Go{\Here-s-3-73}{\S~73}, II:
\[\frac{x^8}{4} + \frac{4}{x^8} = 7 + 4\sqrt2 \cos\frac{r\pi}{4}.\]

This gives, for $r = 0$,
\Weq{}{22}{\frac{x^2}{\sqrt2} + \frac{\sqrt2}{x^2} = 1+\sqrt2, \quad x = f_1(\sqrt{-14});}
for $r=1$, the result we already know,
\Weq{}{23}{f(\sqrt{-13})^4 = 3+\sqrt{13};}
and for $r=2$,
\Weq{e-3-130-24}{24}{f_1(\sqrt{-10})^2 = \frac{1+\sqrt5}{\sqrt2}.}

As a second example we take $n = 13$ and get:
\Weq{e-3-130-25}{25}{A_1 = \frac{\sqrt2}{x^2} - \frac{x^2}{\sqrt2}, \quad B_1 = 16\cos\frac{r\pi}{2}.}
For $r = 0, 4$, and thus for $m = 26, 10$, this gives $B_1 = 16$, and consequently, by \Go{\Here-s-3-73}{\S~73},
\[A_1^7 - 6A_1^5 + A_1^3 + 20A_1 + 16 = 0,\]
whereas for $r=2$, and thus for $m=22$, we have to replace $A_1$ by $-A_1$ in this equation.

But it is easy to find the decomposition:
\Weq{}{26}{A_1^7 - 6A_1^5 + A_1^3 + 20A_1 + 16 = (A_1+1)^2(A_1-2)^2(A_1^3+2A_1^2+A_1+4).}

\NFolio{3}{483}If $-i\omega > \sqrt2$, then $f_1^2(\omega) > \sqrt2$ as well, for as $-i\omega$ goes from $\sqrt2$ to $\infty$, $f_1(\omega)^2$ also goes from $\sqrt2$ to $\infty$, and increases all the way\footnote{For from \Go{\Here-e-3-54-11}{\S~54, (11)}, by the substitution $(\omega, 1-\frac1{\omega})$, we get:
\[d\,f_1(\omega)^8 = -\frac{\pi i}{3}\vartheta_{01}^4\left[f(\omega)^8+f_2(\omega)^8\right]d\omega. \Sic{3x749}\]}. Consequently $A_1$ is negative for $r = 0, 2, 4$.

The first factor $A_1+1$ vanishes for $r = 4$, as follows from the result \Go{\Here-e-3-130-24}{(24)} that we already know. Hence the third factor $A_1^3+2A_1^2+A_1+4$ vanishes for $r = 0$, whereas $A_1+2$ vanishes for $r = 2$.

Thus by \Go{\Here-e-3-130-25}{(25)} we get:
\Weq{}{27}{f_1(\sqrt{-10})^2 = \sqrt2\,y, \quad y - \frac1y = 1,}
\Weq{}{28}{\Tight f_1(\sqrt{-22})^2 = \sqrt2\,y, \quad y - \frac1y = 2,}
\Weq{e-3-130-29}{29}{\Tight f_1(\sqrt{-26})^2 = \sqrt2\,y, \quad y^6-2y^5-2y^4+2y^2-2y-1=0.}

\Strich

IV. The following may serve as an example of another use of the Schlaefli modular equations, one that leads to the class invariant $f(\sqrt{-41})$, which is otherwise hard to get at.

We put:
\Weq{e-3-130-30}{30}{2n\omega^2 + 2r\omega + n = 0,}
\Weq{}{31}{\Tight \omega = \frac{-r+\sqrt{-m}}{2n}, \quad m = 2n^2-r^2.}

Here $r$ may be any number that makes $m$ positive, provided it has no divisor in common with $n$ [for otherwise \Go{\Here-e-3-130-30}{(30)} is imprimitive]. Then by \Go{\Here-s-3-34}{\S~34} we have:
\Weq{}{32}{f_2\left(\frac{\omega}{n}\right) = f_1[2(n\omega+r)] = \frac{e^{-\frac{r\pi i}{12}}\sqrt2}{f_2(n\omega)},}
\[\Tight f_1[2(n\omega+r)] = f_1(r+\sqrt{-m}) = e^{-\frac{r\pi i}{24}}x,\]
\NFolio{3}{484}and hence
\[f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,\]
\[\Tight f_2(n\omega) = \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x},\]
if, according as $r$ is even or odd, we put
\Weq{}{33}{x = f_1(\sqrt{-m}) \quad\text{or}\quad = f(\sqrt{-m}).}
So if in modular equation II, \Go{\Here-s-3-73}{\S~73}, belonging to $n$, we take
\[u_1 = f_2(\omega)\]
and
\[v_1 = \left(\frac2n\right) f_2(n\omega) = \left(\frac2n\right) \frac{e^{-\frac{r\pi i}{24}}\sqrt2}{x}\]
or
\[v_1 = f_2\left(\frac{\omega}{n}\right) = e^{-\frac{r\pi i}{24}}x,\]
we get two equations from which, by eliminating $u_1$, we derive an equation for $x$.

To carry out this calculation for $n = 5$, we put:
\Weq{e-3-130-34}{34}{\begin{aligned}
x f_2(\omega) &= \sqrt2\,e^{-\frac{5r\pi i}{24}}\xi, \\
\frac{x}{f_2(\omega)} &= e^{\frac{5r\pi i}{24}}\eta.
\end{aligned}\Sic{3x750}}
For odd $r$, the two choices of $v_1$ then give the equations:
\Weq{e-3-130-35}{35}{\begin{aligned}
\xi^3+\frac1{\xi^3}+2\left(\eta^2-\frac1{\eta^2}\right)&=0, \\
\eta^3+\frac1{\eta^3}+2\left(\xi^2-\frac1{\xi^2}\right)&=0.
\end{aligned}}

These equations hold for $r = 1, 3, 7$, which belong to the values $m = 49, 41, 1$.

If we subtract the two equations \Go{\Here-e-3-130-35}{(35)}, we can discard the factor $\xi - \eta$, which can vanish only for $m = 1$:
\[[(\xi+\eta)^2 - \xi\eta]\left(1-\frac1{\xi^3\eta^3}\right) - 2(\xi+\eta)\left(1+\frac1{\xi^2\eta^2}\right) = 0;\]
\NFolio{3}{485}and if we add the two equations \Go{\Here-e-3-130-35}{(35)}, we get:
\[\begin{aligned}
&[(\xi+\eta)^3-3\,\xi\eta(\xi+\eta)]\left(1+\frac{1}{\xi^3\eta^3}\right)\\
&+\,2[(\xi+\eta)^2-2\,\xi\eta]\left(1-\frac{1}{\xi^2\eta^2}\right)=0.
\end{aligned}\]

But by \Go{\Here-e-3-130-34}{(34)} we have:
\[\sqrt2\,\xi\eta=x^2,\]
and so we get an equation for $x^2$ by eliminating $(\xi+\eta)$. By the usual method of elimination, on putting
\[z=\frac{x^2}{\sqrt2}+\frac{\sqrt2}{x^2},\]
we find this equation in the form
\Weq{e-3-130-36}{36}{z^6-9\,z^5+20\,z^4+6\,z^3-19\,z^2-17\,z-6=0.}
But it still contains the factor relating to determinant $-49$. For this determinant [by formula \Go{\Here-e-3-130-10}{(10)}] we have:
\[z=2+\sqrt7.\]

The left side of \Go{\Here-e-3-130-36}{(36)} must therefore be divisible by
\[z^2-4\,z-3,\]
and carrying out the division gives the factor for determinant $-41$:
\Weq{e-3-130-37}{37}{\begin{aligned}
z^4-5\,z^3+3\,z^2+3\,z+2&=0, \\
z&=\dfrac{f(\sqrt{-41})^2}{\sqrt2}+\dfrac{\sqrt2}{f(\sqrt{-41})^2}.
\end{aligned}\Sic{3x751}}

\WSec{3}{131}{Calculation of class invariants from the irrational forms of the modular equations.}{Calculation of class invariants from the irrational forms of the modular equations.}
The irrational forms of the modular equations often lead to class equations in an extraordinarily simple way.

1. In \Go{\Here-s-3-75}{\S~75} we saw that, if $m\equiv -1 \pmod{8}$, the two functions
\[\begin{aligned}
2A&=f(\omega)f(m\omega)+(-1)^{\frac{m+1}{8}}[f_1(\omega)f_1(m\omega)+f_2(\omega)f_2(m\omega)],\\
B&=\frac{2}{f_1(\omega)f_1(m\omega)}+\frac{2}{f_2(\omega)f_2(m\omega)}+\frac{(-1)^{\frac{m+1}{8}}2}{f(\omega)f(m\omega)}
\end{aligned}\]
\NFolio{3}{486}satisfy an algebraic equation, and the equations for $m=7,\ 23,\ 31,\ 47,\ 71$ were set up there.

If we put in these equations
\[\omega=\frac{-1}{\sqrt{-m}},\quad m\omega=\sqrt{-m},\quad f(\sqrt{-m})=\sqrt2\,x,\]
then by \Go{\Here-s-3-34}{\S~34} we have:
\[A=x^2+\frac{(-1)^{\frac{m+1}{8}}}{x},\quad B=4\,x+\frac{(-1)^{\frac{m+1}{8}}}{x^2}.
\Sic{3x752}\]

This gives, for example, for $m=23$, where $A=1$, the equation
\Weq{e-3-131-1}{1}{f(\sqrt{-23})=\sqrt2\,x,\quad x^3-x-1=0,}
and for $m=31$:
\[x^9-4\,x^6+3\,x^3-1=0.\]

At first this is a cubic equation for $x^3$; but it is easy to split off the cubic equation for $x$ itself:
\Weq{}{2}{f(\sqrt{-31})=\sqrt2\,x,\quad x^3-x^2-1=0.}

In much the same way we get the equations:
\Weq{}{3}{f(\sqrt{-47})=\sqrt2\,x,\quad x^5-x^3-2\,x^2-2\,x-1=0,}
\Weq{}{4}{\Tight f(\sqrt{-71})=\sqrt2\,x,\quad x^7-2\,x^6-x^5+x^4+x^3+x^2-x-1=0.}

In the last case, $m=71$, the factor $(x+1)^2$, which is extraneous to the problem, has been separated off from the equation of degree 9 first obtained.

2. To get another method of calculation, we use the transformation of the second order. To begin with, we have in general [for variable $\omega$, \Go{\Here-e-3-34-17}{\S~34, (17)}]:
\[\begin{aligned}
f(2\omega)^8+f_2(2\omega)^8&=2\,\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4},\\
f(2\omega)^8-f_2(2\omega)^8&=\frac{16}{f_2(\omega)^8},
\end{aligned}\]
from which
\[\begin{aligned}
f(2\omega)^8&=\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4}+\frac{8}{f_2(\omega)^8},\\
f_2(2\omega)^8&=\frac{f(\omega)^8+f_1(\omega)^8}{f_2(\omega)^4}-\frac{8}{f_2(\omega)^8};
\end{aligned}\]
\NFolio{3}{487}from this,
\[f(\omega)^8f(2\omega)^8+f_1(\omega)^8f_2(2\omega)^8=8+\frac{[f(\omega)^8+f_1(\omega)^8]^2}{f_2(\omega)^4},\]
which by \Go{\Here-s-3-34}{\S~34} is easily brought into the form
\[[f(\omega)^4f(2\omega)^4+f_1(\omega)^4f_2(2\omega)^4]^2=16+f_2(\omega)^{12}+\frac{64}{f_2(\omega)^{12}}.\]
And here we can take the square root:
\Weq{e-3-131-5}{5}{f(\omega)^4f(2\omega)^4+f_1(\omega)^4f_2(2\omega)^4=f_2(\omega)^6+\dfrac{8}{f_2(\omega)^6}.}

Now let $\omega$ satisfy the quadratic equation
\Weq{}{6}{2\,\omega^2+2\,r\,\omega+n=0}
with $n$ odd, so that:
\Weq{}{7}{\omega=\dfrac{-r+\sqrt{-m}}{2},\quad m=2\,n-r^2.}

If we then put
\Weq{}{8}{\sqrt2\,x=f(\sqrt{-m})^2,\quad \text{or}\ =f_1(\sqrt{-m})^2,}
according as $r$ is odd or even, we get
\Weq{}{9}{f_2(\omega)^2=e^{-\frac{r\pi i}{12}}\dfrac{\sqrt2}{x}.}

Further, it follows from
\[2\,\omega=-\frac{n}{\omega}-2\,r,\]
by the formulas of \Go{\Here-s-3-34}{\S~34}, that
\[f(2\omega)=f\!\left(\frac{\omega}{n}\right)e^{\frac{r\pi i}{12}},\]
\Weq{e-3-131-10}{10}{\Tight \begin{aligned}
f_1(2\omega)&=f_2\!\left(\dfrac{\omega}{n}\right)e^{\frac{r\pi i}{12}} \\
f_2(2\omega)&=f_1\!\left(\dfrac{\omega}{n}\right)e^{-\frac{r\pi i}{6}},
\end{aligned}}
so that equation \Go{\Here-e-3-131-5}{(5)} gives:
\Weq{e-3-131-11}{11}{f(\omega)^4f\!\left(\dfrac{\omega}{n}\right)^4+(-1)^r f_1(\omega)^4f_1\!\left(\dfrac{\omega}{n}\right)^4=e^{-\frac{r\pi i}{12}}\sqrt8\left(x^3+\dfrac{e^{-\frac{r\pi i}{2}}}{x^3}\right).}

\NFolio{3}{488}From \Go{\Here-e-3-131-10}{(10)} we get, further:
\Weq{e-3-131-12}{12}{f_2(\omega)f_2\!\left(\dfrac{\omega}{n}\right)=\sqrt2\,e^{-\frac{r\pi i}{12}},}
\Weq{e-3-131-13}{13}{\Tight f(\omega)f\!\left(\dfrac{\omega}{n}\right)f_1(\omega)f_1\!\left(\dfrac{\omega}{n}\right)=\sqrt2\,e^{\frac{r\pi i}{12}}.}

If we take $n=23$ and $r=0$, then the equation in \Go{\Here-e-3-75-8}{\S~75, (8)}, together with \Go{\Here-e-3-131-12}{(12)}, gives:
\Weq{}{14}{f(\omega)f\!\left(\dfrac{\omega}{n}\right)-f_1(\omega)f_1\!\left(\dfrac{\omega}{n}\right)=2+\sqrt2.}
Squaring twice and using \Go{\Here-e-3-131-11}{(11)} and \Go{\Here-e-3-131-13}{(13)}, we get
\[x^3+\frac{1}{x^3}=36+26\,\sqrt2,\]
from which we derive the simpler equation:
\Weq{}{15}{x+\dfrac{1}{x}=3+\sqrt2,\quad \sqrt2\,x=f_1^2(\sqrt{-46}).}

3. Finally, we make one more application of the transformation equations of \Go{\Here-s-3-76}{\S~76} for a composite degree of transformation, to determinant $-39$.

If we put
\[u=f(\sqrt{-39}),\quad v=f\!\left(\sqrt{\dfrac{-13}{3}}\right),\quad \frac{u^2+v^2}{uv}=z,\]
then in equation \Go{\Here-e-3-76-22}{(22), \S~76}, for $n=39$, we have to put:
\[A=\frac{u^2}{v^2}-2\,\frac{v}{u},\quad B=\frac{v^2}{u^2}-2\,\frac{u}{v}.\]
That equation gives
\[z^3+z^2-5\,z-6=0,\]
from which, on discarding the factor $z+2$, we get:
\Weq{e-3-131-16}{16}{z^2-z-3=0,\quad z=\dfrac{1+\sqrt{13}}{2}.}

On the other hand, a transformation equation of the third order (\Go{\Here-s-3-73}{\S~73}) holds between $u$ and $v$:
\[\frac{u^6v^6-8}{u^3v^3}=\frac{u^{12}+v^{12}}{u^6v^6}=z^6-6\,z^4+9\,z^2-2,\]
which, with the help of \Go{\Here-e-3-131-16}{(16)}, can be brought into the form $z^4-2=\dfrac{27+7\sqrt{13}}{2}$.

\NFolio{3}{489}From this we get
\[\begin{aligned}
u^3v^3 &= 4\,(3+\sqrt{13}), \\
u^6+v^6 &= 4\,(17+5\sqrt{13}), \\
u^3-v^3 &= \sqrt{2}\,(3+\sqrt{13}),
\end{aligned}\]
so that, if we put $u^3 = \sqrt{8}\,x$, the quadratic equation for $x$ follows:
\Weq{}{17}{x^2 - \frac{3+\sqrt{13}}{2}\,(x+1) = 0, \quad f(\sqrt{-39})^3 = \sqrt{8}\,x.}

We shall now apply our results to two problems that belong to the general theory of transformations in the seventh chapter.

\WSec{3}{132}{Schlaefli's modular equation for the 23rd degree of transformation.}{Schlaefli’s modular equation for the 23rd degree of transformation.}
Every class equation occurs as a divisor in a great many transformation equations and can therefore, if it is known in some other way, be used to calculate transformation equations. As an example we take the 23rd degree of transformation.

By \Go{\Here-s-3-73}{\S~73}, if we put
\Weq{}{1}{u = f(\omega), \quad v = f(23\,\omega), \quad f\left(\frac{c+\omega}{23}\right), \quad c \equiv 0 \pmod{48},}
there is an equation between
\Weq{}{2}{\begin{aligned}
A &= \left(\frac{u}{v}\right)^{12} + \left(\frac{v}{u}\right)^{12} \\
B &= uv + \frac{2}{uv},
\end{aligned}}
and in \Go{\Here-e-3-74-14}{\S~74, (14)}, it was already shown that this equation has the form
\Weq{e-3-132-3}{3}{A = B^{11} + m_1 B^{10} + \cdots + m_{10} B + m_{11},}
where the coefficients $m_1, m_2 \ldots, m_{11}$ are rational numbers. Now instead of calculating these rational numerical coefficients as we did there, from the expansions of $u$ and $v$ in powers of $q$, we seek to determine the roots of equation \Go{\Here-e-3-132-3}{(3)} for $u=v$ from complex multiplication.

\NFolio{3}{490}Multiplying by $u^{12}v^{12}$ puts equation \Go{\Here-e-3-132-3}{(3)} into a form with neither $u$ nor $v$ in the denominator. For the moment we denote this form by
\Weq{}{4}{F(u, v) = 0,}
so that for indeterminate $x$ and $\omega$ we have:
\Weq{}{5}{F[f(\omega), x] = [x - f(23\,\omega)] \prod \left[x - f\left(\frac{c+\omega}{23}\right)\right].}

We now ask for which values of $\omega$ the function
\Weq{e-3-132-6}{6}{\begin{aligned}
F(u, u) &= F[f(\omega), f(\omega)] \\
&= [f(\omega) - f(23\,\omega)] \prod \left[f(\omega) - f\left(\frac{c+\omega}{23}\right)\right]
\end{aligned}}
vanishes. First of all, the factor
\[f(\omega) - f\left(\frac{\omega}{23}\right)\]
plainly vanishes for
\[u = f(\sqrt{-23}) = f\left(\frac{\sqrt{-23}}{23}\right).\]

Further, if we let $r$ stand for one of the numbers $\pm 2$ or $\pm 4$, and accordingly take
\[m = 23 - r^2\]
to be either 19 or 7, then for $\omega = \sqrt{-m}$ two factors of \Go{\Here-e-3-132-6}{(6)} vanish in each case, namely:
\[f(\omega) - f\left(\frac{24\,r + \omega}{23}\right),\]
for we have:
\[\begin{aligned}
f\left(\frac{24\,r + \sqrt{-m}}{23}\right) &= e^{-\frac{r\pi i}{24}} f\left(\frac{r + \sqrt{-m}}{23}\right) \\
&= e^{-\frac{r\pi i}{24}} f\left(\frac{1}{r - \sqrt{-m}}\right) = f(\sqrt{-m}).
\end{aligned}
\Sic{3x753}\]

We add that
\[\frac{f(\omega) - f\left(\dfrac{24\,r + \omega}{23}\right)}{f(\omega) - f(\sqrt{-m})}\]
approaches a finite limit at $\omega = \sqrt{-m}$, as we see by differentiating with respect to $\omega$ (\Go{\Here-s-3-54}{\S~54}). It follows that $F(u, u)$ is divisible by $[u - f(\sqrt{-m})]^2$.

\NFolio{3}{491}If we set $u = v$, then
\[A = 2, \quad B = u^2 + \frac{2}{u^2},\]
and if we set $u = f(\sqrt{-m})$, $m = 7, 19, 23$, then from \Go{\Here-e-3-128-6}{\S~128, (6)}, \Go{\Here-e-3-128-8}{(8)}, and \Go{\Here-e-3-131-1}{\S~131, (1)}, by eliminating $u$, we get the equations for $B$:
\[\begin{aligned}
m &= 7, & B - 3 &= 0, \\
m &= 19, & B^3 - 6B^2 + 10B - 6 &= 0, \\
m &= 23, & B^3 - 5B^2 + 4B - 1 &= 0.
\end{aligned}
\Sic{3x754}\]

The last two cubic equations are irreducible, since they have no rational root, and from this we get the required modular equation \Go{\Here-e-3-132-3}{(3)} without calculation:
\Weq{}{7}{A - 2 = (B-3)^2\,(B^3 - 6B^2 + 10B - 6)^2\,(B^3 - 5B^2 + 4B - 1).}

In the paper ``Ein Beitrag zur Transformationstheorie der elliptischen Funktionen mit einer Anwendung auf Zahlentheorie'', Math. Annalen 43, 185, I also derived the transformation equation for the 47th degree of transformation in the same way.

\WSec{3}{133}{The resolvents of degrees 7 and 11 for the 7th and 11th degree of transformation.}{The resolvents of degrees 7 and 11 for the 7th and 11th degree of transformation.}
We saw in \Go{\Here-s-3-82}{\S~82} that for the 7th and 11th degrees of transformation there are resolvents of degrees 7 and 11. The theory of complex multiplication can also be of use in forming these equations.

When $n = 7$ or $= 11$, we consider the transformation equation
\[F_n(u, v) = 0,\]
whose roots, when we put $u = f(\omega)$, are
\Weq{}{1}{v_\infty = f(n\,\omega), \quad v_c = f\left(\frac{\omega+c}{n}\right).}
As an index of $v$, $c$ can be taken modulo $n$, but under the sign $f$ it must be assumed divisible by 48.

By \Go{\Here-s-3-73}{\S~73} these equations are:
\Weq{e-3-133-2}{2}{n = 7, \quad v^8 - u^7v^7 + 7u^4v^4 - 8\,uv + u^8 = 0,}
\Weq{e-3-133-3}{3}{\Tight n = 11, \quad v^{12} - u^{11}v^{11} + 11\,u^9v^9 - 44\,u^7v^7 + 88\,u^5v^5 - 88\,u^3v^3 + 32\,uv + u^{12} = 0.}

\NFolio{3}{492}In \Go{\Here-s-3-73}{\S~73} we examined how the three interchanges
\Weq{}{4}{\begin{aligned}
(c') &= (\omega, \omega+2), \\
(c'') &= \left(\omega, \frac{-1}{\omega}\right), \\
(c''') &= \left(\omega, \frac{\omega-1}{\omega+1}\right),
\end{aligned}}
which carry $u$ into
\[e^{-\frac{\pi i}{12}}u, \quad u, \quad \frac{\sqrt{2}}{u},\]
act on the roots of equations \Go{\Here-e-3-133-2}{(2)} and \Go{\Here-e-3-133-3}{(3)}. Their action follows from the compositions:
\Weq{}{5}{\begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 1, & 0 \\ 2, & 1 \end{pmatrix} = \begin{pmatrix} n, & 0 \\ c', & 1 \end{pmatrix},}
\Weq{}{6}{\Tight c' \equiv c + 2 \pmod{n};}
\Weq{}{7}{\Tight \begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} = \begin{pmatrix} -c'', & n \\ -\dfrac{c\,c''+1}{n}, & c \end{pmatrix}\begin{pmatrix} n, & 0 \\ c'', & 1 \end{pmatrix},}
\Weq{}{8}{\Tight c\,c'' \equiv -1 \pmod{n};}
\Weq{}{9}{\Tight \begin{pmatrix} n, & 0 \\ c, & 1 \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} 1, & 1 \\ -1, & 1 \end{pmatrix}\begin{pmatrix} n, & 0 \\ c''', & 1 \end{pmatrix},}
\Weq{}{10}{\Tight c''' \equiv \frac{c-1}{c+1} \pmod{n},}
\[\Tight \begin{gathered}
\alpha - \beta = 1 - c''', \quad \gamma + \delta = c + 1, \\
\alpha + \beta = n, \quad n\,(\gamma - \delta) = (c-1) - c'''\,(c+1).
\end{gathered}\]
Thus by \Go{\Here-s-3-34}{\S~34} and \Go{\Here-e-3-40-12}{\S~40, (12)}, and taking into account that
\[2 \equiv 2\,n^2 \pmod{48},\]
the substitutions $(c')$, $(c'')$, $(c''')$ carry the root $v_c$ into
\Weq{}{11}{e^{-\frac{\pi i n}{12}} v_{c'}, \quad v_{c''}, \quad \left(\frac{2}{n}\right)\frac{\sqrt{2}}{v_{c'''}},}
and this holds for $c = \infty$ as well. The resulting permutations of the indices are:
\Weq{}{12}{\begin{aligned}
n &= 7, & c &= \infty, 0, 1, 2, 3, 4, 5, 6, \\
& & c' &= \infty, 2, 3, 4, 5, 6, 0, 1, \\
& & c'' &= 0, \infty, 6, 3, 2, 5, 4, 1, \\
& & c''' &= 1, 6, 0, 5, 4, 2, 3, \infty;
\end{aligned}}
\Weq{e-3-133-13}{13}{\Folio{3}{493}\begin{aligned}
n &= 11,\quad & c &= \infty,\ 0,\ 1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7,\ \ 8,\ 9,\ 10,\\
&& c' &= \infty,\ 2,\ \ 3,\ 4,\ 5,\ 6,\ 7,\ 8,\ 9,\ 10,\ 0,\ \ 1,\\
&& c'' &= 0,\ \infty,\ 10,\ 5,\ 7,\ 8,\ 2,\ 9,\ 3,\ \ 4,\ 6,\ \ 1,\\
&& c''' &= 1,\ 10,\ \ 0,\ 4,\ 6,\ 5,\ 8,\ 7,\ 9,\ \ \ 2,\ 3,\ \infty.
\end{aligned}}

For the roots of the resolvents of degrees 7 and 11, we may take, by \Go{\Here-s-3-82}{\S~82}, either of the following two functions in each case:
\Weq{e-3-133-14}{14}{\begin{aligned}
n &= 7,\\
w_\nu &= \frac{(v_\infty - v_\nu)(v_{\nu+1}-v_{\nu+3})(v_{\nu+2}-v_{\nu+6})(v_{\nu+4}-v_{\nu+5})}{i\sqrt{7}\,u^4},\\
w'_\nu &= \frac{(v_\infty - v_\nu)(v_{\nu+1}-v_{\nu+5})(v_{\nu+2}-v_{\nu+3})(v_{\nu+4}-v_{\nu+6})}{-i\sqrt{7}\,u^4},
\end{aligned}}
\Weq{e-3-133-15}{15}{\Tight \begin{aligned}
n &= 11,\quad w_\nu =\\
&\frac{(v_\infty-v_\nu)(v_{\nu+1}-v_{\nu+2})(v_{\nu+3}-v_{\nu+6})(v_{\nu+4}-v_{\nu+8})(v_{\nu+5}-v_{\nu+10})(v_{\nu+9}-v_{\nu+7})}{i\sqrt{11}\,u^6},\\
w'_\nu &=\\
&\frac{(v_\infty-v_\nu)(v_{\nu+1}-v_{\nu+6})(v_{\nu+3}-v_{\nu+7})(v_{\nu+4}-v_{\nu+2})(v_{\nu+5}-v_{\nu+8})(v_{\nu+9}-v_{\nu+10})}{-i\sqrt{11}\,u^6},
\end{aligned}}
where $\sqrt{7}$ and $\sqrt{11}$ are to be taken positive.

First, the following striking difference between the two cases appears.

In the case $n = 7$ the two interchanges $(c')$, $(c'')$ merely permute the $w_\nu$ among themselves, as follows:
\[\begin{aligned}
& w_0,\ w_1,\ w_2,\ w_3,\ w_4,\ w_5,\ w_6,\\
(c') \quad & w_2,\ w_3,\ w_4,\ w_5,\ w_6,\ w_0,\ w_1,\\
(c'') \quad & w_0,\ w_2,\ w_1,\ w_6,\ w_4,\ w_5,\ w_3,
\end{aligned}\]
whereas [by \Go{\Here-e-3-133-13}{(13)}] in the case $n = 11$ the interchange $(c')$ changes the signs of all the quantities $w$ at once, so that we get the following interchanges:
\[\begin{aligned}
& w_0,\ w_1,\ w_2,\ w_3,\ w_4,\ w_5,\ w_6,\ w_7,\ w_8,\ w_9,\ w_{10},\\
(c') \quad & -w_2,\ -w_3,\ -w_4,\ -w_5,\ -w_6,\ -w_7,\ -w_8,\ -w_9,\ -w_{10},\ -w_0,\ -w_1,\\
(c'') \quad & w_0,\ w_9,\ w_6,\ w_3,\ w_5,\ w_4,\ w_2,\ w_8,\ w_7,\ w_1,\ w_{10}.
\end{aligned}\]
The same holds for $w'$.

It follows (\Go{\Here-s-3-54}{\S~54}) that the $w_\nu$ are roots of an equation of degree 7 or 11:
\Weq{}{16}{w^n + A_1 w^{n-1} + A_2 w^{n-2} + \cdots + A_n = 0,}
\NFolio{3}{494}but that for $n = 7$ all the $A_i$ depend rationally on $f(\omega)^{24}$, whereas for $n = 11$ the $A_i$ with even index likewise depend rationally on $f(\omega)^{24}$, while those with odd index are the product of $f(\omega)^{12}$ and a rational function of $f(\omega)^{24}$. Besides rational numbers, the numerical coefficients contain only the irrational quantity $i\sqrt{7}$ or $i\sqrt{11}$, and accordingly we shall denote these equations by
\Weq{e-3-133-17}{17}{\begin{aligned}
\Phi\bigl[w, f(\omega)^{24},\ \ i\sqrt{7}\bigr] &= 0,\\
\Phi\bigl[w, f(\omega)^{12},\ \ i\sqrt{11}\bigr] &= 0.
\end{aligned}}

If we change the signs of $i$ and $w$ at the same time, we get, as we saw in \Go{\Here-s-3-82}{\S~82}, an equation whose roots are the quantities $w'$.

A difference between the two cases also appears when we apply the substitution $(c''')$.

Indeed, it follows from \Go{\Here-e-3-133-13}{(13)}, since by \Go{\Here-e-3-133-2}{(2)} the product of all the $v_\nu$ has the value $u^8$, that in the case $n = 7$ the substitution $(c''')$ merely permutes the $w_\nu$ among themselves, as follows:
\[\begin{pmatrix} w_0, & w_1, & w_2, & w_3, & w_4, & w_5, & w_6\\ w_5, & w_3, & w_6, & w_2, & w_4, & w_0, & w_1 \end{pmatrix}.\]
It follows that in this case \emph{the coefficients $A_\nu$ all remain unchanged under the interchange}:
\[\left(f(\omega)^{24},\ \frac{2^{12}}{f(\omega)^{24}}\right).\]

\emph{Moreover, the denominators of these coefficients contain only powers of $f(\omega)^{24}$ (\Go{\Here-s-3-73}{\S~73}), and the powers of $f(\omega)^{24}$ go up just as high as those of} $f(\omega)^{-24}$.

In the case $n = 11$, the interchange $(c''')$ carries the quantities $w_\nu$ into the quantities $w'_\nu$, in the following order:
\[\begin{pmatrix} w_0, & w_1, & w_2, & w_3, & w_4, & w_5, & w_6, & w_7, & w_8, & w_9, & w_{10}\\ w'_8, & w'_2, & w'_7, & w'_0, & w'_9, & w'_5, & w'_6, & w'_4, & w'_3, & w'_{10}, & w'_1 \end{pmatrix}.\]

By \Go{\Here-e-3-133-17}{(17)} we can express this property by the following identity in $w$:
\[-\Phi\bigl[-w, f(\omega)^{12}, -i\sqrt{11}\bigr] = \Phi\!\left(w, \frac{2^6}{f(\omega)^{12}}, i\sqrt{11}\right),\]
and from it we get the following properties of the coefficients $A_\nu$:

\NFolio{3}{495}$A_\nu$ \emph{goes over into} $(-1)^\nu A_\nu$\Sic{3x755} \emph{under the simultaneous interchanges}:
\[\left( f(\omega)^{12}, \frac{64}{f(\omega)^{12}} \right), \quad
\left( i\sqrt{11}, -i\sqrt{11} \right),\]
\emph{and contains only even powers for even $\nu$, and only odd powers for odd $\nu$, of} $f(\omega)^{12}$.

Here too only powers of $f(\omega)$ occur in the denominator, and the powers of $f(\omega)$ go up just as high as those of $f(\omega)^{-1}$.

To settle the degrees of the functions $A_\nu$, we look at the first terms of the expansions in ascending powers of $q = e^{\pi i \omega}$.

The expansion of $f(\omega)$ begins with $q^{-\frac{1}{24}}$, that of $v_\infty$ with $q^{-\frac{n}{24}}$, and that of $v_c$ with $q^{-\frac{1}{24n}} e^{-\frac{2\pi i c}{48}\, \frac{1}{n}}$. But in that last exponential, if we reduce $c$ to its least residue $ \pmod{n}$, we must also take $\frac{1}{48}$ modulo $n$, so that for $n = 7, 11$ we put:
\[\frac{1}{48} \equiv -1 \pmod{7}, \qquad
\frac{1}{48} \equiv 3 \pmod{11}.\]
If we accordingly put
\[\varrho = e^{\frac{2\pi i}{7}} \quad \text{or} \quad = e^{-\frac{6\pi i}{11}},\]
then from \Go{\Here-e-3-133-14}{(14)}, \Go{\Here-e-3-133-15}{(15)} we get, as the first terms of the expansion for $n=7$,
\[i\sqrt{7}\, w_\nu = q^{-\frac{1}{7}} \varrho^{3\nu} (\varrho - \varrho^3)(\varrho^2 - \varrho^6)(\varrho^4 - \varrho^5) + \cdots,\]
and for $n=11$,
\[i\sqrt{11}\, w_\nu = q^{-\frac{5}{22}} \varrho^{5\nu} (\varrho - \varrho^2)(\varrho^3 - \varrho^6)(\varrho^4 - \varrho^8)(\varrho^5 - \varrho^{10})(\varrho^9 - \varrho^7) + \cdots.\]

But for $n = 7$ we have:
\[(\varrho - \varrho^3)(\varrho^2 - \varrho^6)(\varrho^4 - \varrho^5) = -\varrho - \varrho^2 - \varrho^4 + \varrho^3 + \varrho^5 + \varrho^6,\]
and for $n = 11$:
\[(\varrho - \varrho^2)(\varrho^3 - \varrho^6)(\varrho^4 - \varrho^8)(\varrho^5 - \varrho^{10})(\varrho^9 - \varrho^7) =\]
\[\Tight -\varrho - \varrho^3 - \varrho^4 - \varrho^5 - \varrho^9 + \varrho^2 + \varrho^6 + \varrho^8 + \varrho^7 + \varrho^{10}.\]

\NFolio{3}{496}Since 1, 2, 4 are the quadratic residues of 7, and 1, 3, 4, 5, 9 the quadratic residues of 11, these two sums can be evaluated by Vol. I, \Go{\Here-s-1-171}{\S~179}, and in the two cases they give:
\[-i\sqrt{7} \quad \text{and} \quad i\sqrt{11},
\Sic{3x756}\]
so that
\Weq{e-3-133-18}{18}{\begin{aligned}
w_\nu &= -q^{-\frac{1}{7}} \varrho^{3\nu} + \cdots, & n &= 7, \\
w_\nu &= q^{-\frac{5}{22}} \varrho^{5\nu} + \cdots, & n &= 11.
\end{aligned}\Sic{3x757}}

From this we can derive an upper bound on how high the powers of $f(\omega)$ in $A_\nu$ can go, if we also note that the $A_\nu$ can be written as integral rational (and symmetric) functions of the $w_\nu$.

For $n=7$ this shows, since all exponents of $f(\omega)$ must be divisible by 24, that $A_1$, $A_2$, $A_3$, $A_4$, $A_5$, $A_6$ are constants, whereas $A_7$ goes only up to the first power of $f(\omega)^{24}$, and the coefficient of that power is $+1$ [by \Go{\Here-e-3-133-18}{(18)}]\Sic{3x758}.

For $n=11$, if $f(\omega)^{12\lambda}$ is the highest power occurring in $A_\nu$, we must have:
\[\lambda \leqq \frac{5\nu}{11},\]
and besides, $\lambda$ must be even or odd according as $\nu$ is even or odd. Hence $A_2$, $A_4$ are constant, $A_6$, $A_8$ contain $f(\omega)^{24}$ as their highest power, and $A_{10}$ also contains $f(\omega)^{48}$. Since the $A$ with odd index contain only odd powers of $f(\omega)^{12}$, we have $A_1 = 0$, $A_3$, $A_5$ contain $f(\omega)^{12}$, $A_7$, $A_9$ go up to $f(\omega)^{36}$, and in $A_{11}$ the powers of $f(\omega)$ go up to the 60th.

For the case $n=7$ we shall now determine the constants completely by complex multiplication, and for this it is enough to look at the values of the $w_\nu$ for $\omega = i$.

For $\omega = i$ we have
\[u = f(i) = \sqrt[4]{2},\]
and if we put this value into equation \Go{\Here-e-3-133-2}{(2)} and set
\[\sqrt[4]{2}\, v = x,\]
we get:
\Weq{}{19}{x^8 - 4x^7 + 28x^4 - 32x + 16 = 0.}

The left side of this equation is the square of the expression
\Weq{e-3-133-20}{20}{x^4 - 2x^3 - 2x^2 - 4x + 4,}
\NFolio{3}{497}so that for $\omega = i$ the values of $v$ become equal in pairs. It follows from \Go{\Here-e-3-119-15}{\S~119, (15)}, \Go{\Here-e-3-119-17}{(17)}, on putting $\omega = i$, and thus $A=1$, $C=1$, $B=0$, $m=4$, $p=x=7$, $y=0$, that for $cc' \equiv -1 \pmod{7}$ we have $v_c = v_{c'}$, so that:
\Weq{}{21}{v_\infty = v_0, \quad v_1 = v_6, \quad v_2 = v_3, \quad v_4 = v_5.}

Expression \Go{\Here-e-3-133-20}{(20)} splits into the two quadratic factors
\[x^2 - (1+\sqrt{7})\, x + 2, \qquad x^2 - (1-\sqrt{7})\, x + 2,\]
so that the eight values of $x$ are equal in pairs to the four quantities
\Weq{}{22}{\frac{1+\sqrt{7}}{2} \pm \frac{\sqrt[4]{7}}{\sqrt{2}}, \qquad \frac{1-\sqrt{7}}{2} \pm i\, \frac{\sqrt[4]{7}}{\sqrt{2}},}
and it remains to assign these four values to the individual $v_\nu$. For this, we note that $v_\infty$, $v_0$ are real for $\omega = i$, and that $v_1$, $v_6$ must be real as well, because they are both equal and complex conjugates.

We get $v_\nu$ from $v_0$ by multiplying $q$ by a certain root of unity. But since the expansion of $v_0$ in powers of $q$ contains only positive coefficients [cf. \Go{\Here-e-3-24-11}{\S~24, (11)}], it follows that $v_0$ must be greater than $v_1$, and hence:
\Weq{e-3-133-23}{23}{\begin{aligned}
\sqrt[4]{2}\, v_\infty &= \sqrt[4]{2}\, v_0 = \frac{1+\sqrt{7}}{2} + \frac{\sqrt[4]{7}}{\sqrt{2}}, \\
\sqrt[4]{2}\, v_1 &= \sqrt[4]{2}\, v_6 = \frac{1+\sqrt{7}}{2} - \frac{\sqrt[4]{7}}{\sqrt{2}}.
\end{aligned}}

For the other two pairs of roots we get:
\Weq{e-3-133-24}{24}{\begin{aligned}
\sqrt[4]{2}\, v_2 &= \sqrt[4]{2}\, v_3 = \frac{1-\sqrt{7}}{2} + i\, \frac{\sqrt[4]{7}}{\sqrt{2}}, \\
\sqrt[4]{2}\, v_4 &= \sqrt[4]{2}\, v_5 = \frac{1-\sqrt{7}}{2} - i\, \frac{\sqrt[4]{7}}{\sqrt{2}}.
\end{aligned}\Sic{3x759}}

Here is how we can see that the sign of $i$ has been chosen correctly in these expressions:

From \Go{\Here-e-3-133-23}{(23)} we can see that for $\omega = i$, and thus for $u = \sqrt[4]{2}$\Sic{3x760}, the root $w_0$ vanishes, and hence that $A_7$ must vanish for this value. By the properties proved above, this determines $A_7$ completely, namely:
\Weq{}{25}{A_7 = \left( u^{12} - \frac{64}{u^{12}} \right)^2,\Sic{3x761}}
\NFolio{3}{498}from which it follows that no two of the values $v_\nu$ become equal for any value of $u^{24}$ other than 64. So this equality occurs only for $\omega = i$ and certain values of $\omega$ equivalent to $i$, and therefore not for any other purely imaginary value of $\omega$.

Now the first terms of the expansion in ascending powers of $q$ give:
\Weq{e-3-133-26}{26}{\begin{aligned}
v_2 - v_5 &= f\left(\frac{\omega - 2\cdot 48}{7}\right) - f\left(\frac{\omega + 2\cdot 48}{7}\right)\\
&= 2\,i\,q^{-\frac{1}{7\cdot 24}} \sin\frac{4\pi}{7} + \cdots,
\end{aligned}}
so that for a sufficiently large real value of $-i\omega$ the left side of \Go{\Here-e-3-133-26}{(26)} is positive imaginary. Now as $-i\omega$ runs along the real axis from $\infty$ to 1, $v_2 - v_5$ does not pass through zero, as we saw above. So the difference $v_2 - v_5$ must still be positive imaginary for $\omega = i$, as assumed in \Go{\Here-e-3-133-24}{(24)}.

Thus, on substituting the values \Go{\Here-e-3-133-23}{(23)}, \Go{\Here-e-3-133-24}{(24)} into \Go{\Here-e-3-133-14}{(14)}, we get for $\omega = i$:
\[w_0 = 0, \quad w_5 = 0,\]
\Weq{}{27}{\Tight \begin{aligned}
w_1 = w_2 = w_3 = w_6 &= \frac{7 + i\sqrt{7}}{2},\\
w_4 &= -\frac{i\sqrt{7}\,(1+i\sqrt{7})^2}{4}.
\end{aligned}}

We can now form the resolvent completely for the case $n = 7$. It is:
\Weq{}{28}{\begin{aligned}
&w^2\left(w - \frac{7+i\sqrt7}{2}\right)^4\left(w + \frac{i\sqrt7\,(1+i\sqrt7)^2}{4}\right)\\
&= -\left(u^{12} - \frac{64}{u^{12}}\right)^2,
\end{aligned}\Sic{3x762}}
and it takes a simpler form if we set
\[w + \frac{i\sqrt7\,(1+i\sqrt7)^2}{4} = z^2:\]
\Weq{}{29}{\Tight z\left(z^2 - \frac{i\sqrt7\,(1+i\sqrt7)^2}{4}\right)\left(z^2+i\sqrt7\right)^2 = i\left(u^{12} - \frac{64}{u^{12}}\right).\Sic{3x763}}

\NFolio{3}{499}For the case $n = 11$, the corresponding calculation has not yet been carried out. It is fairly easy, by reasoning as in \Go{\Here-s-3-119}{\S~119}, to find the values of $\omega$ for which one of the quantities $w_\nu$ vanishes:
\[\omega = i, \quad \omega = \sqrt{-7}, \quad \omega = \frac{1+\sqrt{-7}}{1-\sqrt{-7}},\]
\[\Tight u = \sqrt[4]{2}, \quad u = \sqrt{2}, \quad u = 1,\]
and from these to get
\[A_{11} = -\left(u^{12} - \frac{2^6}{u^{12}}\right)^3\left(u^{12}-\frac{2^{12}}{u^{12}}\right)\left(u^{12}-\frac{1}{u^{12}}\right).
\Sic{3x764}\]

\UnitStart{c-3-20}{3}{Chapter 20. The multiplier equation in complex multiplication.}{Volume III, Chapter 20}
\NextFolio{3}{500}\ChapterHead{Twentieth Chapter.}{The multiplier equation in complex multiplication.}
\WSec{3}{134}{The class invariant $\gamma_3(\omega)$.}{The class invariant γ₃(ω).}
We now have to examine whether the function
\[\gamma_3(\omega) = \sqrt{j(\omega) - 12^3}\]
is a class invariant.

We begin with the multiplier equation of the first level (\Go{\Here-s-3-72}{\S~72}, 3) for variable $\omega$. It tells us that, when
\Weq{}{1}{n \equiv 3, \quad c \equiv 0 \pmod{4},}
the $\nu$ quantities
\Weq{}{2}{M = (-1)^{\frac{a-1}{2}} \partial^3\left(\frac{\eta\left(\frac{c+\partial\omega}{a}\right)}{\eta(\omega)}\right)^6 \gamma_3(\omega),}
are merely permuted by the linear transformations. If, then, we put
\Weq{}{3}{u = j(\omega), \quad v = j\left(\frac{c+\partial\omega}{a}\right),}
the invariant equation
\Weq{e-3-134-4}{4}{F(v,u) = 0,}
holds between $u, v$, and we have
\[F(x,u) = \prod(x-v),\]
where the product extends over the $\nu$ systems of values of $a, \partial, c$\Sic{3x766}. The sum
\Weq{e-3-134-5}{5}{F(x,u)\sum \frac{M}{x-v} = \psi(x,u),}
for indeterminate $x$, is unchanged by linear transformation and is therefore a rational function of $u$. But since the function has a finite
\NFolio{3}{501}value for every finite value of $j(\omega)$, it is an \emph{integral function} of $j(\omega)$. If in \Go{\Here-e-3-134-5}{(5)} we let $x$ tend to $v$, we get
\Weq{e-3-134-6}{6}{M = \frac{\psi(v,u)}{F'(v)},}
where $\psi(v,u)$ is an \emph{integral rational function of} $u$ and $v$, with \emph{rational numerical coefficients}.

Now let $\omega$ in \Go{\Here-e-3-134-6}{(6)} tend to the root of a quadratic equation with negative discriminant
\[D = B^2 - 4AC:\]
\Weq{}{7}{\Tight A\omega^2 + B\omega + C = 0.}
Then one or more of the values $v$ may become equal to $u$. If this happens for only one of the $\nu$ values of $v$, then $F'(v)$ does not vanish for $v = u$, and by \Go{\Here-e-3-134-6}{(6)} we can express $M$ rationally in terms of \emph{this singular} value of $u$.

But the equation $u = v$ entails the condition:
\[\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega}.\]
From this we get:
\Weq{e-3-134-8}{8}{\begin{aligned}
\partial\beta &= Ax, & \partial\alpha &= \frac{Bx-y}{2},\\
c\beta-a\delta &= \frac{Bx+y}{2}, & c\alpha-a\gamma &= Cx,
\end{aligned}}
\Weq{e-3-134-9}{9}{\Tight 4n = y^2 - Dx^2,}
where $x$ may be taken positive.

We take $A$ odd and relatively prime to $D$. If $D \equiv 1 \pmod{4}$, we put $n = -D$ and get from \Go{\Here-e-3-134-9}{(9)}:
\[y^2 + n(x^2-4) = 0.\]

Thus the value $x=1$ is admissible only if $-D$ is three times a square. If we set this case aside for now, all that remains is
\[x = 2, \quad y = 0,\]
and from \Go{\Here-e-3-134-8}{(8)} we get:
\[\begin{aligned}
\partial &= 1, & \beta &= 2A, & \alpha &= B,\\
a &= n, & \gamma &\equiv 2C, & \delta &\equiv B \pmod{4},\\
\alpha + \beta\omega &= \sqrt{D}. &&&&
\end{aligned}\]
The last two equations in \Go{\Here-e-3-134-8}{(8)} determine $c$ modulo $n$.

\NFolio{3}{502}Thus by \Go{\Here-e-3-38-15}{\S~38 (15)} we have
\Weq{e-3-134-10}{10}{M = (-1)^{A + C + \frac{B+1}{2}} \sqrt{D}^3\, \gamma_3(\omega),}
and here $v = u$ for only one of the values, so that $M$, and hence also $\sqrt{D}\,\gamma_3(\omega)$, can be expressed rationally in terms of $j(\omega)$.

To deal with the exceptional case as well, we put
\[n = -D = 3\,m^2.\]

Then \Go{\Here-e-3-134-9}{(9)} becomes
\[y^2 + 3\,m^2(x^2 - 4) = 0,\]
and this has the three solutions:
\[\begin{aligned}
x &= 2, & y &= 0, \\
x &= 1, & y &= \mp 3\,m.
\end{aligned}\]

For $x = 2$ equations \Go{\Here-e-3-134-8}{(8)} give formula \Go{\Here-e-3-134-10}{(10)} again:
\[M_1 = (-1)^{A + C + \frac{B+1}{2}} \sqrt{D}^3\, \gamma_3(\omega),\]
and the other two cases give
\[\begin{aligned}
\partial &= 1, & a &= n, \\
\alpha &= \frac{B \pm 3\,m}{2}, & \beta &= A, \\
\gamma &\equiv C, & \alpha + \delta &\equiv B \pmod{4}, \\
\alpha + \beta\omega &= \frac{\sqrt{D} \pm 3\,m}{2}. &&
\end{aligned}\]

From this, by \Go{\Here-e-3-38-15}{\S~38 (15)}, we get for $M_2$, $M_3$ the values
\[M_2 = (-1)^{\frac{B-1}{2}} \left(\frac{3\,m + \sqrt{D}}{2}\right)^3 \gamma_3(\omega),\]
\[\Tight M_3 = (-1)^{\frac{B-1}{2}} \left(\frac{-3\,m + \sqrt{D}}{2}\right)^3 \gamma_3(\omega).\]

Now it is not the quantities $M_1$, $M_2$, $M_3$ individually that can be expressed rationally in terms of $j(\omega)$, but, as we shall show in a moment, their symmetric functions, for example their sum. It follows that $\sqrt{D}\,\gamma_3(\omega)$ is a class invariant in this case as well.

We can now dispense with the assumption we made that $A$ is relatively prime to $2\,D$, since $\gamma_3(\omega)$ at most changes sign under any linear transformation. We then have the theorem:

1. \emph{If $D \equiv 1 \pmod{4}$, then $\sqrt{D}\,\gamma_3(\omega)$ is a class invariant of discriminant $D$.}

\NFolio{3}{503}To establish the theorem completely, we still have to prove that in the exceptional case just considered, the symmetric functions of $M_1$, $M_2$, $M_3$ are rational functions of $j(\omega)$. This requires us to examine what becomes of \Go{\Here-e-3-134-6}{(6)} when, for a singular value $u$ of $v$, the denominator $F'(v)$ vanishes, and, since $M$ remains finite, the numerator vanishes as well. We first let $\omega$ vary again and denote the roots of \Go{\Here-e-3-134-4}{(4)} by
\Weq{e-3-134-11}{11}{v_1,\, v_2,\, v_3,\, \ldots,\, v_\nu.\Sic{3x768}}

Now let
\Weq{e-3-134-12}{12}{v_1,\, v_2,\, \ldots,\, v_\lambda}
become equal to one another for the particular value of $\omega$ under consideration, while the remaining $v_{\lambda+1}, \ldots, v_\nu$ stay distinct from them. We take any symmetric function of the quantities \Go{\Here-e-3-134-12}{(12)}, for example, for indeterminate $t$:
\Weq{}{13}{\sigma = (t-v_1)(t-v_2)\cdots,\, (t - v_\lambda).\Sic{3x771}}
If we carry out all permutations of the quantities \Go{\Here-e-3-134-11}{(11)} in $\sigma$, we get $r$ values
\Weq{e-3-134-14}{14}{\sigma_1,\, \sigma_2,\, \ldots,\, \sigma_r,}
where
\[r = \frac{\nu!}{\lambda!\,(\nu - \lambda)!}\]
is the number of combinations of $\nu$ quantities taken $\lambda$ at a time (without repetition). We can choose $t$ so that even for the singular value of $\omega$ \emph{only one} of the quantities \Go{\Here-e-3-134-14}{(14)} equals the first $\sigma$. The $\sigma$ are the roots of an equation
\[\Phi(x, u) = 0\]
of degree $r$, and for the singular value $x = \sigma$, $\Phi'(\sigma)$ remains nonzero.

Now if we consider a symmetric function $S$ of the quantities
\[M_1,\, M_2,\, \ldots,\, M_\lambda\]
corresponding to \Go{\Here-e-3-134-12}{(12)}, then through the $\nu$ combinations of the numbers $a$, $\partial$, $c$ that lead to the values \Go{\Here-e-3-134-11}{(11)}, it likewise takes $r$ values $S_1, S_2, \ldots, S_r$, and the sum
\[\Phi(x, u) \sum \frac{S}{x - \sigma} = \Theta(x, u)\]
is an integral rational function of $x$ and $u$. It follows, on letting $x$ tend to $\sigma$, that
\[S = \frac{\Theta(\sigma, u)}{\Phi'(\sigma)}.
\Sic{3x772}\]

\NFolio{3}{504}For the singular value, all the quantities \Go{\Here-e-3-134-12}{(12)} now become equal to one another and to $u$, so that $\sigma$ is a rational function of $u$, and this gives the proof we wanted.

As noteworthy examples we choose the cases of \Go{\Here-s-3-125}{\S~125}:
\[\begin{aligned}
\gamma_3\left(\frac{-1+\sqrt{-3}}{2}\right) &= 24\sqrt{-3}, \\
\gamma_3\left(\frac{-1+\sqrt{-7}}{2}\right) &= 27\sqrt{-7}, \\
\gamma_3\left(\frac{-1+\sqrt{-11}}{2}\right) &= 7\cdot 8\sqrt{-11}, \\
\gamma_3\left(\frac{-1+\sqrt{-19}}{2}\right) &= 8\cdot 27\sqrt{-19}, \\
\gamma_3\left(\frac{-1+\sqrt{-27}}{2}\right) &= 8\cdot 11\cdot 23\sqrt{-3}, \\
\gamma_3\left(\frac{-1+\sqrt{-43}}{2}\right) &= 8\cdot 7\cdot 81\sqrt{-43}, \\
\gamma_3\left(\frac{-1+\sqrt{-67}}{2}\right) &= 7\cdot 8\cdot 27\cdot 31\sqrt{-67}, \\
\gamma_3\left(\frac{-1+\sqrt{-163}}{2}\right) &= 8\cdot 27\cdot 7\cdot 11\cdot 19\cdot 127\sqrt{-163}.
\end{aligned}
\Sic{3x773}\]

Here again, it is striking how the rational factors break up into relatively small primes. We give a few more examples here in which it is not $\sqrt{D}$ but $\sqrt{-D}$ that occurs.

In \Go{\Here-s-3-128}{\S~128} we found:
\[f_1(\sqrt{-2})^4 = 2, \quad f(\sqrt{-3})^3 = 2, \quad f(\sqrt{-7})^2 = 2.\]

To these we apply the formulas (\Go{\Here-s-3-129}{\S~129}):
\[f_1^8 - f_2^8 = \frac{\sqrt{f^{24} - 64}}{f^4},\]
\[\Tight f^8 + f_2^8 = \frac{\sqrt{f_1^{24} + 64}}{f_1^4},\]
and find
\[\begin{aligned}
f(\sqrt{-2})^8 + f_2(\sqrt{-2})^8 &= 4\sqrt{2}, \\
f_1(\sqrt{-3})^8 - f_2(\sqrt{-3})^8 &= \frac{4\sqrt{3}}{\sqrt[3]{2}}, \\
f_1(\sqrt{-7})^8 - f_2(\sqrt{-7})^8 &= 6\sqrt{7}.
\end{aligned}\]

\NFolio{3}{505}From this we get $\varkappa^2$ and $\varkappa'^2$ by the formulas [\Go{\Here-e-3-54-3}{\S~54, (3)}]
\[\varkappa^2 = \frac{f_2(\omega)^8}{f(\omega)^8}, \quad \varkappa'^2 = \frac{f_1(\omega)^8}{f(\omega)^8},\]
and hence
\[\begin{aligned}
\omega &= \sqrt{-2}\colon & \varkappa^2 &= (\sqrt{2} - 1)^2, \\
\omega &= \sqrt{-3}\colon & \varkappa^2 &= \frac{2 - \sqrt{3}}{4} = \frac{(1 - \sqrt{3})^2}{8}, \\
\omega &= \sqrt{-7}\colon & \varkappa^2 &= \frac{8 - 3\sqrt{7}}{16} = \frac{(3 - \sqrt{7})^2}{32}.
\end{aligned}\]

\WSec{3}{135}{The class invariants $\varkappa^2$ and $\varkappa$.}{The class invariants κ² and κ.}
It was shown in \Go{\Here-s-3-126}{\S~126} that if the discriminant $D$ is divisible by $4$ and the outer coefficients of the quadratic equation of which $\omega$ is a root are odd, then $f(\omega)^{24}$ is a class invariant for discriminant $D$.

But by \Go{\Here-s-3-54}{\S~54} and \Go{\Here-s-3-34}{\S~34} we have
\Weq{}{1}{\varkappa^2 \varkappa'^2 = \frac{16}{f(\omega)^{24}}, \quad \varkappa^2 = \frac{f_2(\omega)^8}{f(\omega)^8} = \frac{16}{f(\omega)^8\, f_1(2\omega)^8}.}

Now if $\omega$ satisfies the equation
\Weq{e-3-135-2}{2}{A\,\omega^2 + B\,\omega + C = 0}
with discriminant
\[D = B^2 - 4\,A\,C,\]
then $\omega' = 2\,\omega$ satisfies the equation
\[A\,\omega'^2 + 2\,B\,\omega' + 4\,C = 0\]
with discriminant $4\,D$, and so by \Go{\Here-e-3-126-13}{\S~126, (13)}, $f_1(2\omega)^{24}$ is a class invariant for this discriminant. Thus $\varkappa^2 \varkappa'^2$ and $\varkappa^6$ can be expressed rationally in terms of class invariants of discriminants $D$ and $4\,D$.

The identity
\Weq{}{3}{\frac{\varkappa^2 \varkappa'^2 + \varkappa^4 \varkappa'^4 + 2\,\varkappa^6}{1 + \varkappa^6} = \varkappa^2}
shows that the same holds for the modulus $\varkappa^2$.

Since every linear substitution carries $\varkappa^2$ into a rational (linear fractional) function of $\varkappa^2$, we can now drop the assumption that the coefficients $A$, $C$ are to be odd, and we have the theorem:

2. \emph{If the discriminant $D \equiv 0 \pmod{4}$, then $\varkappa^2(\omega)$ is a class invariant of discriminant $4\,D$.}
\NFolio{3}{506}Further, it was shown in \Go{\Here-s-3-134}{\S~134} that for $D\equiv 1 \pmod{4}$, $\sqrt{D}\,\gamma_3(\omega)$ is a class invariant. But (\Go{\Here-s-3-54}{\S~54}) we have
\Weq{e-3-135-4}{4}{\gamma_3(\omega) = \dfrac{8(2+\varkappa^2\varkappa'^2)(\varkappa'^2-\varkappa^2)}{\varkappa^2\varkappa'^2}.}

If $\omega$ satisfies equation \Go{\Here-e-3-135-2}{(2)} and we put
\Weq{}{5}{\omega = \dfrac{\omega'-1}{\omega'+1},}
we get for $\omega'$ the equation:
\Weq{e-3-135-6}{6}{(A+B+C)\omega'^2 - 2(A-C)\omega' + (A-B+C) = 0.}

If $D\equiv 5 \pmod{8}$, then $A$, $B$, $C$ are odd, and if $D\equiv 1 \pmod{8}$, then we can take $A$ and $C$ even. Consequently, in both cases \Go{\Here-e-3-135-6}{(6)} is a primitive equation for $\omega'$ with discriminant $4D$. Thus by \Go{\Here-s-3-126}{\S~126}, 1, $f(\omega')^{24}$ is a class invariant for this discriminant, and since by \Go{\Here-e-3-34-18}{\S~34 (18)} we have
\[f(\omega)f(\omega') = \sqrt{2},\]
the same holds for $f(\omega)^{24}$. It follows that $\varkappa^2\varkappa'^2$ is a class invariant for $4D$, and since by \Go{\Here-e-3-135-4}{(4)} we can express $\varkappa^2$ rationally in terms of $\gamma_3$ and $\varkappa^2\varkappa'^2$, we get:

3. \emph{If the discriminant $D\equiv 1 \pmod{4}$, then $\varkappa^2$ can be expressed rationally in terms of $\sqrt{D}$ and a class invariant of discriminant $4D$.}

If $j(\omega)$ is a class invariant of discriminant $D$, then $j(2\omega)$, $j(\frac{1}{2}\omega)$ are class invariants for $4D$, and we have:
\Weq{}{7}{\begin{aligned}
j(2\omega) &= \dfrac{(f_1(2\omega)^{24}+16)^3}{f_1(2\omega)^{24}} = \dfrac{[256+f_2(\omega)^{24}]^3}{f_2(\omega)^{48}} \\
&= \dfrac{16(16\varkappa'^2+\varkappa^4)^3}{\varkappa^8\varkappa'^2}, \\
j\left(\dfrac{\omega}{2}\right) &= \dfrac{\left[f_2\!\left(\dfrac{\omega}{2}\right)^{24}+16\right]^3}{f_2\!\left(\dfrac{\omega}{2}\right)^{24}} = \dfrac{[256+f_1(\omega)^{24}]^3}{f_1(\omega)^{48}} \\
&= \dfrac{16(16\varkappa^2+\varkappa'^4)^3}{\varkappa^2\varkappa'^8}.
\end{aligned}}

It follows that, conversely, the class invariants of discriminant $4D$ can also be expressed rationally in terms of $\varkappa^2$.

\NFolio{3}{507}To treat $\varkappa(\omega)$ itself as a class invariant as well, we use the Gauss transformation (\Go{\Here-s-3-9}{\S~9}, \Go{\Here-s-3-32}{\S~32}). It gives:
\[\varkappa^2\left(\dfrac{\omega}{2}\right) = \dfrac{4\varkappa(\omega)}{[1+\varkappa(\omega)]^2},\]
from which
\[\varkappa(\omega) = \dfrac{\varkappa^2\left(\dfrac{\omega}{2}\right)[1+\varkappa^2(\omega)]}{4-2\varkappa^2\left(\dfrac{\omega}{2}\right)}.\]

Thus $\varkappa(\omega)$ is expressed rationally in terms of $\varkappa^2(\omega)$ and $\varkappa^2\left(\dfrac{\omega}{2}\right)$, and $\omega' = \dfrac{\omega}{2}$ satisfies the equation
\Weq{e-3-135-8}{8}{4A\omega'^2 + 2B\omega' + C = 0.}

If $C$ is even, as we can assume when $D\equiv 0 \pmod{4}$ or $\equiv 1 \pmod{8}$, then we can cancel the factor 2 in \Go{\Here-e-3-135-8}{(8)}, and the discriminant of \Go{\Here-e-3-135-8}{(8)} is $D$. But if $C$ is odd, as it must be when $D\equiv 5 \pmod{8}$, then the discriminant of \Go{\Here-e-3-135-8}{(8)} is $4D$. From 2 and 3 we conclude:

4. a) If $D\equiv 0 \pmod{4}$, \emph{then $\varkappa(\omega)$ can be expressed rationally in terms of the class invariants of discriminant} $4D$.

b) If $D\equiv 1 \pmod{8}$, \emph{then $\varkappa(\omega)$ can be expressed in terms of $\sqrt{D}$ and the class invariants of discriminant} $4D$.

c) If $D\equiv 5 \pmod{8}$, \emph{then $\varkappa(\omega)$ can be expressed rationally in terms of $\sqrt{D}$ and the class invariants of discriminant} $16D$.

\WSec{3}{136}{Square degrees of transformation.}{Square degrees of transformation.}
If the degree of transformation $n$ is an \emph{odd square}, then by \Go{\Here-s-3-72}{\S~72}, 5, for variable $\omega$ the quantity
\Weq{}{1}{M = i^{3\frac{a-1}{2}}\left(\frac{c}{e}\right)\sqrt{\partial}^{\,3}\left(\dfrac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)}\right)^3,\Sic{3x774}}
\NFolio{3}{508}with $a\partial = n$ and $c$ divisible by 8, is an integral algebraic function of the field $\mathfrak{R}(v,u)$, where
\Weq{e-3-136-2}{2}{v = j\left(\frac{c+\partial\omega}{a}\right), \qquad u = j(\omega).\Sic{3x775}}

Now let $\omega$ in this formula be a root of the primitive quadratic equation
\Weq{e-3-136-3}{3}{A\omega^2 + B\omega + C = 0,}
with negative discriminant
\Weq{}{4}{D = B^2 - 4AC,}
and let us assume once and for all that $A$ is positive and relatively prime to $2Dn$, which is no restriction. The necessary and sufficient condition for $v = u$ is then:
\Weq{e-3-136-5}{5}{\frac{c+\partial\omega}{a} = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},}
\Weq{e-3-136-6}{6}{\Tight \alpha\delta - \beta\gamma = 1.}

Comparing \Go{\Here-e-3-136-5}{(5)} with \Go{\Here-e-3-136-3}{(3)}, we find (\Go{\Here-s-3-114}{\S~114}) that there must be two positive integers $x, y$, the first of which may be taken positive, satisfying the conditions:
\Weq{e-3-136-7}{7}{\begin{aligned}
\partial\beta &= Ax, & c\beta+\partial\alpha-a\delta &= Bx,\\
c\alpha-a\gamma &= Cx, & -c\beta+\partial\alpha+a\delta &= y,\\
2\partial\alpha &= Bx+y, & & \\
2(c\beta-a\delta) &= Bx-y, & &
\end{aligned}}
and from this, by \Go{\Here-e-3-136-6}{(6)},
\Weq{e-3-136-8}{8}{4n = y^2 - Dx^2.}

A prime divisor of $\partial$ would have to divide $x$ and $y$, since $A$ is assumed relatively prime to $n$. But then it would also divide
\[c\alpha - a\gamma \quad\text{and}\quad c\beta - a\delta,\]
and consequently $a, \partial, c$. Since these three numbers have no common divisor, we must have $\partial = 1$, and from \Go{\Here-e-3-136-7}{(7)} we get:
\Weq{e-3-136-9}{9}{\begin{aligned}
\alpha &= \frac{Bx+y}{2}, & \beta &= Ax,\\
c\alpha - n\gamma &= Cx, & c\beta - n\delta &= \frac{Bx-y}{2}.
\end{aligned}}
It follows that $x$ and $y$ have no common odd divisor, and that if $x$ and $y$ are even, $\frac{1}{2}(Bx+y)$ must be odd. Since we may also take $x$ positive,
\NFolio{3}{509}only \emph{proper solutions} of \Go{\Here-e-3-136-8}{(8)} come into consideration (\Go{\Here-s-3-114}{\S~114}). But each proper solution leads, by \Go{\Here-e-3-136-9}{(9)}, to a system of values $\alpha, \beta$, and through the congruences
\Weq{}{10}{c\alpha \equiv Cx, \qquad c\beta \equiv \dfrac{Bx-y}{2} \pmod{n}}
to a definite value of $c \pmod{n}$, which can also be taken divisible by 8. Conversely, if $x, y$ satisfy these conditions, then $\alpha$ and $\beta$ have no common divisor, as follows from
\[\alpha\,\dfrac{Bx-y}{2} - \beta Cx = -n.\]
For by this equation an odd divisor of $\alpha$ and $\beta$ would have to divide $n$, and so, since $A$ was assumed relatively prime to $n$, it would have to divide $x$ and consequently $y$.

It follows further, if we set aside the two exceptional cases $D=-3$, $D=-4$, which do not concern us here at all since $j(\omega)$ is rational for them, that \emph{different} solutions of \Go{\Here-e-3-136-8}{(8)} also lead to different values of $c$. For if we suppose that one and the same value of $c$ could lead to two different systems $(\alpha, \beta, \gamma, \delta)$, then \Go{\Here-e-3-136-5}{(5)} would imply a relation of the form
\[\omega = \dfrac{\gamma+\delta\omega}{\alpha+\beta\omega},\]
and unless this substitution is the identity, it is possible only in the two exceptional cases just mentioned.

Accordingly, \emph{the number of values of $v$ in \Go{\Here-e-3-136-2}{(2)} that become equal to $u$ under \Go{\Here-e-3-136-3}{(3)} is equal to the number of proper solutions of equation} \Go{\Here-e-3-136-8}{(8)}.

If equation \Go{\Here-e-3-136-8}{(8)} has only \emph{one} such solution, the corresponding value of $M$ can be expressed rationally in terms of $u$. But if it has several solutions, the corresponding values of $M$ are the roots of a rational equation
\Weq{e-3-136-11}{11}{\Phi(M,u) = 0,}
whose degree in $M$ equals the number of these solutions (\Go{\Here-s-3-134}{\S~134}).

Further, $u$ satisfies the class equation
\[H_{-D}(u) = 0.\]

\NFolio{3}{510}We can write $\Phi(M,u)$ as an \emph{integral function of} $u$ and then replace this function by its greatest common divisor with $H_{-D}(u)$.

We can take $\alpha$ and $\beta$ positive. For $\beta$ this follows from the assumptions already made. For $\alpha$ we can always arrange it by increasing $B$ by a multiple of $2A$, which takes us to an equivalent (parallel) form. This lets us make $Bx+y$ positive.

If, then, we determine the quotient
\[\frac{\eta\left(\dfrac{\gamma+\delta\omega}{\alpha+\beta\omega}\right)}{\eta(\omega)} = E\binom{\alpha,\ \beta}{\gamma,\ \delta}\]
by \Go{\Here-e-3-38-15}{\S~38, (15)}, we get the following, since $\beta$ is even or odd according as $x$ is even or odd:
\Weq{e-3-136-12}{12}{\begin{aligned}
x\equiv 0 \pmod{2}:&\quad M=\left(\frac{\beta}{\alpha}\right)i^{3\frac{\alpha-1}{2}}e^{\frac{\pi i}{4}\alpha(\gamma-\beta)}\sqrt{\alpha+\beta\omega}^{\,3},\\
x\equiv 1 \pmod{2}:&\quad M=\left(\frac{\alpha}{\beta}\right)i^{3\frac{1-\beta}{2}}e^{\frac{\pi i}{4}\beta(\alpha+\delta)}\sqrt{-i(\alpha+\beta\omega)}^{\,3}.
\end{aligned}}

The square roots
\Weq{e-3-136-13}{13}{\begin{aligned}
\sqrt{\alpha+\beta\omega}&=\sqrt{\dfrac{y+x\sqrt D}{2}},\\
\sqrt{-i(\alpha+\beta\omega)}&=\sqrt{-i\dfrac{y+x\sqrt D}{2}}
\end{aligned}}
have positive real part. These values of $M$ therefore satisfy equation \Go{\Here-e-3-136-11}{(11)}. If some of them coincide, we can lower the degree of equation \Go{\Here-e-3-136-11}{(11)} by separating off multiple roots by rational means.

Since equation \Go{\Here-e-3-136-11}{(11)} is to be used to decompose the class equation according to the signs of $M$, it is important to decide whether among the values of $M$ in \Go{\Here-e-3-136-12}{(12)} belonging to the same $\omega$ there are any that differ only in sign.

We examine when two different values from \Go{\Here-e-3-136-12}{(12)}, say $M$, $M'$, have the same eighth power. If
\Weq{}{14}{M^8=M'^8,}
then, with $\varrho$ a twelfth root of unity and $x,y;\ x',y'$ two different solutions of equation \Go{\Here-e-3-136-8}{(8)}, we must have:
\Weq{e-3-136-15}{15}{y'+x'\sqrt D=\varrho(y+x\sqrt D).}

\NFolio{3}{511}It follows that $\varrho$ must satisfy a \emph{quadratic equation}, so that we must have
\Weq{}{16}{\varrho=\pm i\quad\text{or}\quad \varrho=\dfrac{\pm 1\pm\sqrt{-3}}{2},}
since these are the only nonreal twelfth roots of unity that satisfy a quadratic equation, and $\varrho=\pm1$ would lead to $x=x'$, $y=y'$. Thus $\sqrt D$ must belong to a field determined by one of these irrational quantities $\varrho$, that is, we must have
\Weq{e-3-136-17}{17}{D=-4m^2\quad\text{or}\quad D=-3m^2.}
In the \emph{first case} it follows from \Go{\Here-e-3-136-15}{(15)} that
\Weq{e-3-136-18}{18}{\begin{aligned}
y'&=\pm 2mx,\\
2mx'&=\mp y,
\end{aligned}}
hence by \Go{\Here-e-3-136-8}{(8)}:
\[n=m^2(x^2+x'^2).\]
And since $n$ was assumed odd, $m$ must be odd too. By \Go{\Here-e-3-136-18}{(18)}, $y,y'$ are even, and by \Go{\Here-e-3-136-8}{(8)}, so are $x,x'$. Then, since $\gamma$ and $\beta$ are even, it follows from \Go{\Here-e-3-136-12}{(12)} that
\[M^4=(\alpha+\beta\omega)^6=\left(\dfrac{y+2ixm}{2}\right)^6,
\Sic{3x777}\]
and from \Go{\Here-e-3-136-18}{(18)} that
\[M'^4=(\alpha'+\beta'\omega)^6=\left(\dfrac{y'+2ix'm}{2}\right)^6=-\left(\dfrac{y+2ixm}{2}\right)^6,\]
\Weq{}{19}{\Tight M'^4=-M^4.}

Thus the fourth powers of $M$ and $M'$ are not equal but opposite.

In the second of the exceptional cases \Go{\Here-e-3-136-17}{(17)}, it follows in the same way from \Go{\Here-e-3-136-15}{(15)} that
\Weq{}{20}{\begin{aligned}
\pm 2y'&=y-3mx,\\
\pm 2mx'&=y+mx.
\end{aligned}}

Taking the upper signs, we get from this:
\Weq{e-3-136-21}{21}{m(x'y-y'x)=2n,}
and we conclude that $m$ must be odd. For if $m$ were even, then $y$ and $y'$ would have to be even, and by \Go{\Here-e-3-136-21}{(21)}, $2n$ would be divisible by 4, so $n$ would be divisible by 2. We therefore need not consider this case any further if we assume $D$ even.

This proves the following theorem:

1. \emph{Let $D\equiv 0\pmod{4}$ be a negative discriminant, and let $x,y$ be two numbers with no common odd}
\NFolio{3}{512}\emph{divisor, such that if $x$ is even then $y\equiv 2\pmod{4}$, and further such that}
\[n=\tfrac14(y^2-Dx^2)\]
\emph{is an odd square. Let $M$ further be determined by formula \Go{\Here-e-3-136-12}{(12)}. Then the function $H_{-D}(u)$ has a divisor}
\Weq{}{22}{\Phi(M,u),}
\emph{that has no root in common with any of the functions}
\Weq{}{23}{\Phi(-M,u),\quad \Phi(iM,u),\quad \Phi(-iM,u).\Sic{3x778}}

\WSec{3}{137}{Reduction of odd discriminants to even ones.}{Reduction of odd discriminants to even ones.}
According to a theorem stated by Kronecker, by adjoining square roots we can decompose the class equation into as many factors as there are genera of form classes for that class equation, in such a way that each factor is satisfied only by the class invariants whose corresponding quadratic forms $(A,B,C)$ belong to one and the same genus. We get this decomposition from Theorem 1 proved in the preceding section.

The fact that this theorem, in the form in which we stated it, applies only to even discriminants $D$ is no restriction for the proof of Kronecker's theorem.

For if $D\equiv 1 \pmod{8}$, then by \Go{\Here-s-3-123}{\S~123} the class field $\mathfrak{K}(D)$ is identical with the class field $\mathfrak{K}(4D)$. But if $D\equiv 5\pmod{8}$, then the degree of $\mathfrak{K}(4D)$ is three times that of $\mathfrak{K}(D)$, but the latter is contained in the former, and the number of genera is the same for $\mathfrak{K}(D)$ and $\mathfrak{K}(4D)$ (\Go{\Here-s-3-104}{\S~104}).

If $u=j(\omega)$ is a class invariant for $D\equiv 5\pmod{8}$\Sic{3x781}, then
\Weq{e-3-137-1}{1}{v=j(\omega')=j(2\omega),\quad j\left(\dfrac{\omega}{2}\right),\quad j\left(\dfrac{\omega+1}{2}\right)}
are class invariants of $4D$, and $u$ is a rational function of $v$:
\Weq{e-3-137-2}{2}{u=\varphi(v),}
which remains unchanged whichever of the three quantities \Go{\Here-e-3-137-1}{(1)}\Sic{3x780} we substitute for $v$. The characters of the forms whose roots are $\omega$ and $\omega'$ all have the same values for the two forms.

\NFolio{3}{513}If in \Go{\Here-e-3-137-2}{(2)} we replace $v$ by another class invariant of the same discriminant $4D$ and of the same genus, then $u$ also changes into another class invariant of discriminant $D$, but likewise stays in the same genus.

Thus if in \Go{\Here-e-3-137-2}{(2)} we let $v$ run through the class invariants \emph{of one genus of discriminant} $4D$, then $u$ runs through the invariants of the corresponding genus of discriminant $D$ [taking each of these values three times, but only once for $D\equiv 1\pmod{8}$], and the symmetric functions of these $u$ are contained in the same domain of rationality as the quantities $v$. So if the class function $H_{-4D}(v)$ can be decomposed into factors according to the genera, the same holds for $H_{-D}(u)$\footnote{We could, of course, carry out the corresponding considerations for odd $D$ as well, but this would call for many distinctions and a good deal of detail. This is one point where Gauss's notation and distinction between forms of the first and second kinds, which I still used in the first edition, would make the expression somewhat simpler. This has to do with the exceptional position that the number 2 occupies throughout the theory of elliptic functions, a position that recedes somewhat in Weierstrass's theory but does not disappear altogether. On the other hand, this special standing of the number 2 is also the source of great simplifications, especially in the numerical results.}.

\WSec{3}{138}{Splitting the class equation by genera.}{Splitting the class equation by genera.}
To apply Theorem 1, \Go{\Here-s-3-136}{\S~136}, put
\Weq{}{1}{D=B^2-4AC=-4m,}
and split $m$ into two factors
\Weq{}{2}{m=m'm'',}
\emph{where we assume that $m''$ is odd and has no square divisor.}

Now in Theorem 1, \Go{\Here-s-3-136}{\S~136}, we make the assumption:
\Weq{}{3}{\begin{aligned}
x&=4,\quad y=2(4m'-m''),\\
n&=(4m'+m'')^2,
\end{aligned}}
\Weq{e-3-138-4}{4}{\Tight \begin{aligned}
\alpha&=2B+4m'-m'',\\
\alpha m''&=4AC-(B-m'')^2,\\
\beta&=4A,
\end{aligned}}
\Weq{}{5}{\Tight \begin{aligned}
\alpha+\beta\omega&=4i\sqrt{m'm''}+4m'-m'',\\
&=(2\sqrt{m'}+i\sqrt{m''})^2,
\end{aligned}\Sic{3x782}}
\NFolio{3}{514}where the square roots are to be taken positive. Next, since $B$ is even, we have
\[\alpha m'' \equiv -1 \pmod{4}, \quad \left(\frac{\beta}{\alpha}\right)=\left(\frac{A}{\alpha}\right),\]
and consequently, by the law of reciprocity and by \Go{\Here-e-3-138-4}{(4)},
\[\left(\frac{\alpha m''}{A}\right) = \left(\frac{-1}{A}\right) = \left(\frac{-1}{A}\right)\left(\frac{A}{\alpha m''}\right),\]
hence:
\[\left(\frac{A}{\alpha m''}\right) = 1,\]
\Weq{}{6}{\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{A}{m''}\right),}
\Weq{}{7}{\Tight \beta \equiv 4, \quad \gamma \equiv 4\,C \pmod{8}, \quad \alpha \equiv 1 \pmod{2} \quad [\S\,136, (7)],}
and so:
\[e^{\frac{\pi i \alpha}{4}(\gamma-\beta)} = (-1)^{C-1}.\]
Further,
\[B + 2m' \equiv 2C \pmod{4},\]
and hence:
\[\frac{\alpha-1}{2} \equiv -\frac{m''+1}{2} + 2C \pmod{4},\]
\[\Tight i^{3\frac{\alpha-1}{2}} = (-1)^C i^{-3\frac{m''+1}{2}}.\]
And so at last, by \Go{\Here-e-3-136-12}{\S~136, (12)}, \Go{\Here-e-3-136-13}{(13)}, we have:
\[M = -\left(\frac{A}{m''}\right) i^{-3\frac{m''+1}{2}} \left(2\sqrt{m'} + i\sqrt{m''}\right)^3,\]
for which we can also write:
\Weq{e-3-138-8}{8}{M = -\left(\frac{A}{m''}\right)\left(2\, i^{-\frac{m''+1}{2}}\sqrt{m'} + i^{-\frac{m''-1}{2}}\sqrt{m''}\right)^3.}

By Theorem 1 (\Go{\Here-s-3-136}{\S~136}), $H_{-D}(u)$ is then divisible by a function
\[\Phi(M,u)\]
relatively prime to $\Phi(-M,u)$. If we put
\Weq{e-3-138-9}{9}{\mu = -\left(2\, i^{-\frac{m''+1}{2}}\sqrt{m'} + i^{-\frac{m''-1}{2}}\sqrt{m''}\right)^3,
\Sic{3x783}}
then every class invariant of $D$ satisfies one of the two equations
\Weq{}{10}{\Phi(\mu,u)=0, \quad \Phi(-\mu,u)=0,}
\NFolio{3}{515}the first or the second according as
\Weq{e-3-138-11}{11}{\left(\frac{A}{m''}\right) = +1 \quad \text{or} \quad \left(\frac{A}{m''}\right) = -1.}

2. \emph{It follows that the sign $\left(\dfrac{A}{m''}\right)=\pm 1$ does not depend on the particular form $(A,B,C)$, but only on the class represented by that form, and so is a character of the form class.}

Now the invariant of a two-sided class is real, and the invariants of opposite classes are \emph{complex conjugates}. But for two opposite forms $(A,B,C)$, $(A,-B,C)$ the sign \Go{\Here-e-3-138-11}{(11)} is the same. It follows that the roots of $\Phi(\mu,u)$ are either real or occur in complex conjugate pairs, and hence that the function has \emph{real coefficients}; it therefore does not change when $\mu$ is replaced by its complex conjugate $\mu'$. We must now distinguish the two cases $m''\equiv 1$, $m''\equiv 3 \pmod{4}$, because this determines which term in \Go{\Here-e-3-138-9}{(9)} is imaginary. In the one case $i$ occurs only in the combination $i\sqrt{m'}$, in the other only in $i\sqrt{m''}$, and accordingly:
\Weq{e-3-138-12}{12}{\begin{aligned}
\Phi(\mu,u) = \tfrac{1}{2}\bigl[\Phi(\mu,u)+\Phi(\mu',u)\bigr] &= \Psi(\sqrt{m''},u): m''\equiv 1 \\
&= \Psi(\sqrt{m'},u): m''\equiv 3
\end{aligned} \pmod{4}.}

The function $\Psi$, and consequently $\Phi$ as well, has real coefficients and contains only one of the two square roots $\sqrt{m''}, \sqrt{m'}$. By our assumption $\sqrt{m''}$ is always \emph{irrational}, while $\sqrt{m'}$ is rational only if $m'$ is a square. Since $H(u)$ has rational coefficients, it must be divisible, if $m''\equiv 1$, by $\Psi(\sqrt{m''},u)$\Sic{3x784} and $\Psi(-\sqrt{m''},u)$, and if $m''\equiv 3$ and $m'$ is not a square, by $\Psi(\sqrt{m'},u)$ and $\Psi(-\sqrt{m'},u)$.

Now $M$ changes sign under the simultaneous changes of sign:
\Weq{}{13}{\begin{aligned}
(i,-i), (\sqrt{m''},-\sqrt{m''}): & m''\equiv 1 \\
(i,-i), (\sqrt{m'},-\sqrt{m'}): & m''\equiv 3
\end{aligned} \pmod{4},}
and consequently, unless $m''\equiv 3$ and $m'$ is also a square, we have in both cases:
\Weq{}{14}{H(u) = \Phi(M,u)\,\Phi(-M,u).}
This decomposition is impossible only when $m''\equiv3 \pmod{4}$\Sic{3x785} and at the same time $m'$ is a square or $m'=1$.

\NFolio{3}{516}3. \emph{Each of the two signs \Go{\Here-e-3-138-11}{(11)} occurs in equally many classes of discriminant $D=-4m'm''$, and the class function, on adjunction of}
\[\begin{array}{ll}
\sqrt{m''}, & \text{if } m''\equiv 1 \\
\sqrt{m'}, & \text{\dito}\quad m''\equiv 3
\end{array} \pmod{4},
\Sic{3x786}\]
\emph{can be decomposed into two factors of degree $\tfrac12 h$, except when $m''\equiv 3$ and $m'$ is a square.}

In this exceptional case, if we put $Q^2=4m'$, then $-m''=\Delta$ is the associated fundamental discriminant of
\[D = Q^2\Delta,\]
and for every number $A$ representable by a form of discriminant $D$ and coprime to $D$ we have:
\[(D,A) = \left(\frac{A}{m''}\right) = +1,\]
and $H(u)$ is identical with $\Phi(M,u)$.

If we split $m$ in a second way into two factors
\Weq{}{15}{m = m_1' m_1'',}
where $m_1''$ satisfies the same conditions as $m''$, we get in the same way a decomposition
\Weq{}{16}{H(u) = \Phi(M_1,u)\,\Phi(-M_1,u).}
By finding the greatest common divisor of $\Phi(M,u)$ and $\Phi(M_1,u)$, we get a decomposition of $H(u)$ into four factors:
\[H(u) = \Phi_1(u)\,\Phi_2(u)\,\Phi_3(u)\,\Phi_4(u),\]
provided the square root of some prime occurs in $\Phi(M,u)$ but not in $\Phi(M_1,u)$. We continue in this way and gradually split $H(u)$ into a number of factors that is a power of $2$.

Let us look a little more closely at how this applies in the individual cases.

1) If $m\equiv 3 \pmod{4}$, all the characters are included in the form
\[\left(\frac{A}{m''}\right),\]
and formula \Go{\Here-e-3-138-8}{(8)} suffices to separate \emph{all} the genera from one another. If here $m''\equiv 3$, then $m'\equiv 1 \pmod{4}$, and from \Go{\Here-e-3-138-12}{(12)} we see that only square roots of numbers of the form $4n+1$
\NFolio{3}{517}occur in the factor equations. So if we denote the prime factors of $m$ of the form $4n+1$ by $p, p', p'', \ldots$, and those of the form $4n+3$ by $q, q', q'', \ldots$, then the following square roots occur in the factor equations:
\[\sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \quad \sqrt{qq'}, \sqrt{qq''}, \ldots.\]
Thus if $m$ contains only one $q$, then $\sqrt{q}$ does not occur in the factor equations. Since at least one $q$ must divide $m$ in this case, the number of square roots needed for the decomposition is one less than the number of primes dividing $m$, hence equal to the number of independent characters in this case.

2) If
\[m\equiv 1 \pmod{4}, \quad m\equiv 6, 2 \pmod{8}, \quad m\equiv 4 \pmod{16},\]
then by \Go{\Here-s-3-105}{\S~105} the respective characters
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right), \ \left(\frac{-2}{A}\right), \ \left(\frac{-1}{A}\right)\]
can be expressed in terms of characters of the form
\[\left(\frac{A}{m''}\right),\]
and so formula \Go{\Here-e-3-138-8}{(8)} suffices in these cases too to separate all the genera from one another.

Formulas \Go{\Here-e-3-138-9}{(9)}, \Go{\Here-e-3-138-12}{(12)} show that in these cases the following adjunctions are needed to separate the genera completely:
\Weq{e-3-138-17}{17}{\begin{aligned}
m&\equiv 1 \pmod{4}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots \\
m&\equiv 6 \pmod{8}, & \sqrt{2}, \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{qq'}, \sqrt{qq''}, \ldots \\
m&\equiv 2 \pmod{8}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{2q}, \sqrt{2q'}, \sqrt{2q''}, \ldots \\
m&\equiv 4 \pmod{16}, & \sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \ & \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots.
\end{aligned}}

For in the case $m\equiv 1 \pmod{4}$ the number of $q$ is certainly even. So if we put $m = q r^2 m''$, $m' = q r^2$, and take $r^2$ to be the largest square dividing $r^2 m''$, then $m''\equiv 3 \pmod{4}$ and formula \Go{\Here-e-3-138-12}{(12)} gives us the adjunction of $\sqrt{q}$. Thus in this case, to separate the genera completely, we must adjoin
\[\sqrt{p}, \sqrt{p'}, \sqrt{p''}, \ldots, \quad \sqrt{q}, \sqrt{q'}, \sqrt{q''}, \ldots,\]
and the number of square roots equals the number of primes dividing $m$, again in agreement
\NFolio{3}{518}with the number of independent characters. The other cases of \Go{\Here-e-3-138-17}{(17)}\Sic{3x787} follow in much the same way.

In the remaining cases, namely $m \equiv 12 \pmod{16}$ and $m \equiv 0 \pmod{8}$, the preceding decomposition can still be used, to be sure, but the factor equations it gives still have two or four genera combined in each, corresponding to the characters
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right).\]

We therefore derive a second transformation formula like \Go{\Here-e-3-138-8}{(8)}, by satisfying equation
\[4n = y^2 - Dx^2,\]
\Go{\Here-e-3-136-8}{(8) of \S~136}, as follows:
\[m = m'm'' \equiv 0 \pmod{4},\]
\[\Tight x = 2, \quad y = 2(m' - m''), \quad n = (m'+m'')^2,\]
where we again take $m''$ odd and not divisible by any square, but it may also be $= 1$. From \Go{\Here-e-3-136-9}{\S~136, (9)}, we get
\[\alpha = B + m' - m'', \quad \beta = 2A, \quad \gamma \equiv -2C \pmod{8},\]
\[\Tight \alpha m'' = AC - \left(\tfrac12 B - m''\right)^2,\]
\[\Tight \sqrt{\alpha + \beta\omega} = \sqrt{m'} + i\sqrt{m''}.\]

If for simplicity we take $B \equiv 0 \pmod{8}$, which can be arranged, if necessary, by passing to a parallel form, we get $m' \equiv C \pmod{8}$, $\alpha \equiv C - m'' \pmod{8}$, and consequently
\[i^{3\frac{\alpha-1}{2}} e^{\frac{\pi i}{4}\alpha(\gamma-\beta)} = (-1)^{\frac14 C} (-1)^{\frac{A+1}{2}} i^{3\frac{m''-1}{2}},\]
\[\Tight \left(\frac{\beta}{\alpha}\right) = \left(\frac{2}{m''}\right)\left(\frac{A}{m''}\right)\left(\frac{2}{\alpha m''}\right)\left(\frac{A}{\alpha m''}\right),\]
\[\Tight \left(\frac{A}{\alpha m''}\right) = 1, \quad \left(\frac{2}{\alpha m''}\right) = (-1)^{\frac14 C}.\]
From this, by \Go{\Here-e-3-136-12}{\S~136, (12)}, \Go{\Here-e-3-136-13}{(13)}, we get:
\Weq{e-3-138-18}{18}{M = -\left(\frac{2}{m''}\right)\left(\frac{A}{m''}\right)\left(\frac{-1}{A}\right) \left(i^{\frac{m''-1}{2}}\sqrt{m'} + i^{\frac{m''+1}{2}}\sqrt{m''}\right)^3.}

This formula supplements the preceding one for the case $m \equiv 12 \pmod{16}$, and shows that in this case too the class equation splits completely when we adjoin
\[\sqrt{p}, \ \sqrt{p'}, \ \sqrt{p''}, \ \ldots, \ \sqrt{q}, \ \sqrt{q'}, \ \sqrt{q''}, \ \ldots.\]

\NFolio{3}{519}Now if $m$ is divisible by a power of 2 higher than the second, and the exponent of 2 is odd, then by \Go{\Here-e-3-105-7}{\S~105, (7)}, we can reduce all the characters to ones of the form
\[\left(\frac{A}{m''}\right), \ \left(\frac{-1}{A}\right)\left(\frac{A}{m''}\right).\]
Put
\[m = 2r^2 m'',\]
again taking $r^2$ to be the largest square dividing $\tfrac12 m$, and apply formula \Go{\Here-e-3-138-8}{(8)} or \Go{\Here-e-3-138-18}{(18)} according as $m'' \equiv 1$ or $\equiv 3 \pmod{4}$. We then get the complete splitting of the class equation by adjoining the square roots of all primes dividing $m$, including $\sqrt2$\Sic{3x788}.

But if the exponent of the highest power of 2 dividing $m$ is even, then \Go{\Here-e-3-138-18}{(18)} is still not enough to decompose the class equation completely. Here again, by formulas \Go{\Here-e-3-138-8}{(8)}, \Go{\Here-e-3-138-18}{(18)}, we can split the function $H$ by adjoining all the $\sqrt p$ and $\sqrt q$, but this does not bring in $\sqrt2$, and so each factor equation of this kind still contains two genera. To separate these as well, we derive a third formula under the assumption that $m$ is divisible by 8.

We put
\[m = m'm'',\]
\[\Tight x = 1, \quad y = \tfrac12 m' - 2m'', \quad n = \left(\tfrac14 m' + m''\right)^2,\]
\[\Tight \sqrt{-i(\alpha+\beta\omega)} = e^{-\frac{\pi i}{4}}\left(\tfrac12\sqrt{m'} + i\sqrt{m''}\right),\]
where $m''$ is again odd and not divisible by any square. Here it follows from \Go{\Here-s-3-136}{\S~136} that:
\Weq{e-3-138-19}{19}{M = (-1)^{\frac{m}{8}} e^{\frac{\pi i}{4} A m''} \left(\frac{A}{m''}\right) \left(i^{-\frac{m''+1}{2}} \tfrac12\sqrt{m'} + i^{-\frac{m''-1}{2}}\sqrt{m''}\right)^3.}

Once the decomposition according to the characters $\left(\dfrac{A}{m''}\right)$ has been dealt with by formulas \Go{\Here-e-3-138-8}{(8)} and \Go{\Here-e-3-138-18}{(18)}, all that remains is to decompose according to the characters
\[\left(\frac{-1}{A}\right), \ \left(\frac{2}{A}\right),\]
that is, according to the behavior of $A$ modulo 8. It is therefore enough to put $m'' = 1$ in formula \Go{\Here-e-3-138-19}{(19)}, which gives the following four values of $M$:
\Weq{e-3-138-20}{20}{\Folio{3}{520}\begin{aligned}
M &= (-1)^{\frac{m}{8}} \frac{1+i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3, & A &\equiv 1 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{-1+i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M', & A &\equiv 3 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{-1-i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M'', & A &\equiv 5 \pmod{8}, \\
M &= (-1)^{\frac{m}{8}} \frac{1-i}{\sqrt2} \left(1 - i\tfrac12\sqrt{m}\right)^3 = M''', & A &\equiv 7 \pmod{8}.
\end{aligned}}

We get the four values of $M$ from the first by the interchanges:
\Weq{}{21}{\begin{aligned}
M, &\quad \sqrt2, \quad i, \quad \sqrt{m}, \\
M', &\quad -\sqrt2, \quad -i, \quad -\sqrt{m}, \\
M'', &\quad -\sqrt2, \quad i, \quad \sqrt{m}, \\
M''', &\quad \sqrt2, \quad -i, \quad -\sqrt{m}.
\end{aligned}}

Now if $\Phi(M,u) = 0$ is the equation between $u$ and $M$ in the same sense as above, then the four functions
\[\Phi(M,u), \quad \Phi(-M,u), \quad \Phi(iM,u), \quad \Phi(-iM,u)\]
have no common divisor, and if $\Phi(M,u)$ is contained in $H(u)$, then the three other functions $\Phi(-M,u)$, $\Phi(iM,u)$, $\Phi(-iM,u)$ are also contained in $H(u)$, since the signs of the irrational quantities \Go{\Here-e-3-138-20}{(20)} can be changed at will. We therefore have
\[H(u) = \Phi(M,u)\,\Phi(-M,u)\,\Phi(iM,u)\,\Phi(-iM,u),\]
and so each of the four cases
\[A \equiv 1, \quad A \equiv 3, \quad A \equiv 5, \quad A \equiv 7 \pmod{8}\]
occurs in equally many form classes of discriminant $-4m$.

An exception occurs only if $m$ is a square or twice a square, because in the first case $\sqrt m$ is rational and so only the interchange $(M, M'')$ is allowed, while in the second case $\sqrt2$ and $\sqrt m$ change sign together, so only the interchange $(M, M')$ is allowed.

But these interchanges alone are enough to split the factor equation further by adjoining $\sqrt2$.

\NFolio{3}{521}In the first case, by \Go{\Here-s-3-105}{\S~105}, only the two congruences
\[A \equiv 1, \quad A \equiv 5 \pmod{8}\]
occur, and in the second case only the two congruences
\[A \equiv 1, \quad A \equiv 3 \pmod{8},\]
again in equally many form classes. When $m$ is divisible by 8, the complete decomposition of the class equation according to the genera always requires adjoining the square roots of \emph{all} primes dividing $m$, including 2.

Notice that these considerations contain a new proof of the theorems proved by Gauss and Dirichlet on the existence of genera, though only for negative discriminants.

\WSec{3}{139}{Examples.}{Examples.}
When it comes to actually computing the splitting of the class equation, the formulas of the preceding section are of only limited use because the transformation equations are of too high a degree. We shall later apply, in one case, a method that is at least closely related. If the class equation is known, it is usually easier to find the decomposition directly by starting with an expression of known form with undetermined coefficients. Thus from the formulas in \Go{\Here-e-3-130-2}{\S~130, (2)}, \Go{\Here-e-3-130-29}{(29)}, \Go{\Here-e-3-130-37}{(37)}, we find the following factor equations, in which the positive sign of the square root corresponds to the principal genus:
\[m = 50, \quad f_1\!\left(\sqrt{-50}\right) = \sqrt[4]{2}\, x,\]
\[\Tight x^3 - x^2 = \frac{1+\sqrt5}{2}(x+1);\]
\[\Tight m = 26, \quad f_1\!\left(\sqrt{-26}\right)^2 = \sqrt2\, x,\]
\[\Tight x^3 - x^2 = \frac{3+\sqrt{13}}{2}(x+1);\]
\[\Tight m = 41, \quad z = \frac{f\!\left(\sqrt{-41}\right)^2}{\sqrt2} + \frac{\sqrt2}{f\!\left(\sqrt{-41}\right)^2},\]
\[\Tight z^2 - \frac{5+\sqrt{41}}{2} z + \frac{7+\sqrt{41}}{2} = 0.\]

\NFolio{3}{522}But to give an application of our general method, we assume $m \equiv 3 \pmod{8}$ and put $D = -m$. We satisfy the equation
\[4n = y^2 + mx^2\]
by putting
\[m = m'm'',\]
\[\Tight x = 1, \quad y = \frac{m'-m''}{2}, \quad 4n = \left(\frac{m'+m''}{2}\right)^2,\]
in which case $y$ and consequently $n$ come out odd. Further, by \Go{\Here-e-3-136-13}{\S~136, (13)}, we have
\[\alpha + \beta\omega = \left(\frac{\sqrt{m'} + i\sqrt{m''}}{2}\right)^2.\]

If, on the assumption that $n$ is not divisible by 3, we put
\Weq{}{1}{M = \left(\frac{c}{e}\right) i^{\frac{a-1}{2}} \sqrt{\partial}\, \frac{\eta\left(\dfrac{c+\partial\omega}{a}\right)}{\eta(\omega)},}
then we can determine $M$ by using \Go{\Here-e-3-38-15}{\S~38, (15)}, and we find, if $m''$ denotes whichever of the two factors $m'$, $m''$ is congruent to 1 modulo 4:
\Weq{e-3-139-2}{2}{M = -\left(\frac{A}{m''}\right)(-1)^{\frac{m'-m''-2}{8}} e^{-\frac{\pi i}{3}A(m'-m'')}\, \frac{\sqrt{m''} - i\sqrt{m'}}{2}.}

To apply this, we put $n = 25$, so that
\[20 = m' + m'',\]
and consequently
\[\begin{aligned}
m'' &= 1,  & m' &= 19, & m &= 19,\\
m'' &= 17, & m' &= 3,  & m &= 51,\\
m'' &= 13, & m' &= 7,  & m &= 91,\\
m'' &= 9,  & m' &= 11, & m &= 99.
\end{aligned}\]

If we start from the form
\[\left(1, \ \frac{m'-m''}{2}, \ n\right),\]
we have to put $A = 1$, and \Go{\Here-e-3-139-2}{(2)} gives:
\Weq{}{3}{\begin{array}{ll}
m = 19, & M = -\dfrac{1-i\sqrt{19}}{2},\\[6pt]
m = 51, & M = e^{-\frac{\pi i}{3}}\dfrac{\sqrt{17} - i\sqrt{3}}{2},\\[6pt]
m = 91, & M = \dfrac{\sqrt{13} - i\sqrt{7}}{2},\\[6pt]
m = 99, & M = e^{\frac{\pi i}{3}}\dfrac{3 - i\sqrt{11}}{2}.
\end{array}}

\NFolio{3}{523}Now by \Go{\Here-e-3-72-27}{\S~72, (27)}, \Go{\Here-e-3-72-28}{(28)}, $M$ satisfies a transformation equation which, if we put
\[\begin{aligned}
\chi &= M^5 + 5M^4 + 15M^3 + 25M^2 + 25M\\
&= M^3\left[\left(M + \frac{5}{M}\right)^2 + 5\left(M + \frac{5}{M}\right) + 5\right],
\end{aligned}\]
takes the form:
\Weq{}{4}{j(\omega) = \gamma_2(\omega)^3 = \frac{(\chi^2 + 10\chi + 5)^3}{\chi}.}

For $m = 19$ this gives the value already found above (\Go{\Here-s-3-125}{\S~125}):
\[\gamma_2\left(\frac{-3+\sqrt{-19}}{2}\right) = -96,\]
and for the other three values of $m$ we get:
\Weq{e-3-139-5}{5}{\begin{array}{l}
j\left(\dfrac{-7+\sqrt{-51}}{2}\right) = -2^{14}\cdot 27\left(6263 + 1519\sqrt{17}\right),\\[6pt]
\gamma_2\left(\dfrac{-3+\sqrt{-91}}{2}\right) = -48\left(227 + 63\sqrt{13}\right),\\[6pt]
j\left(\dfrac{-1+\sqrt{-99}}{2}\right) = -2^{12}\left(4\,591\,804\,316 + 799\,330\,532\sqrt{33}\right).
\end{array}}

From this we can get cubic equations for
\[f\left(\sqrt{-51}\right)^{24}, \quad f\left(\sqrt{-91}\right)^{8}, \quad f\left(\sqrt{-99}\right)^{24}\]
by using the formulas (\Go{\Here-s-3-34}{\S~34}, \Go{\Here-s-3-54}{\S~54}):
\[f_2\left(\frac{-r+\sqrt{-m}}{2}\right) = \frac{\sqrt{2}\, e^{-\frac{r\pi i}{24}}}{f(\sqrt{-m})},\]
\[\Tight \gamma_2\left(\frac{-r+\sqrt{-m}}{2}\right) e^{-\frac{r\pi i}{3}} = \frac{f(\sqrt{-m})^{24} - 16^2}{f(\sqrt{-m})^{16}},\]
where we are to put $r = 7, 3, 1$; $m = 51, 91, 99$. Thus if for $r = 3$ we put
\[f(\sqrt{-m}) = x,\]
we get:
\Weq{}{6}{x^{24} + \gamma_2(\omega) x^{16} - 16^2 = 0,}
and for $r = 7, 1$, we put
\[f(\sqrt{-m})^3 = 2x\]
and get, for these two cases:
\Weq{}{7}{x^{24} - \left[3 - 2^{-8} j(\omega)\right] x^{16} + 3x^8 - 1 = 0,}
\NFolio{3}{524}where the values \Go{\Here-e-3-139-5}{(5)} are to be substituted for $\gamma_2(\omega)$ and $j(\omega)$. These equations can be decomposed further, and we get much simpler equations for $x$ itself:
\Weq{}{8}{\begin{array}{ll}
f(\sqrt{-51})^3 = 2x, & x^3 - 4x^2 - x - 1 = \sqrt{17}\,x^2,\\
f(\sqrt{-91}) = x, & x^3 - 2x^2 - x - 2 = \sqrt{13}\,x,\\
f(\sqrt{-99})^3 = 2x, & x^3 - 13x^2 - 4x - 1 = \sqrt{33}\left(2x^2 + x\right).
\end{array}}

We can always express the class invariants $j(\omega)$ by a single square root when there are two genera and one class in each genus. These values of $m$ are found in Gauss's table of class numbers (Werke, vol.~II, p.~450 ff.) under the heading II, 3, from which we select those that are $\equiv 3 \pmod{8}$. In all probability their number is finite, as the table just mentioned indicates; they are the numbers:
\[m = 35, \quad 51, \quad 75, \quad 91, \quad 99, \quad 115, \quad 123,\]
\[\Tight 147, \quad 187, \quad 235, \quad 267, \quad 403, \quad 427.\]

If the form classes split into an arbitrary number of genera, but each genus contains only one class, then by the theorem proved in \Go{\Here-s-3-138}{\S~138} all the class invariants can be expressed by \emph{square roots}. Euler and Gauss concluded by induction that there are only finitely many such discriminants, namely 65\footnote{Euler, Nouv. Mém. de Berlin 1776, p.~338. Gauss, Disq. art.~303. Euler arrived at these numbers by another route, starting from the problem of finding large primes (cf. the Strasbourg dissertation of Peter Meyer: Beweis eines von Euler entdeckten Satzes, betreffend die Bestimmung von Primzahlen, Straßburg 1906). These numbers are:

1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 13, 15, 16, 18, 21, 22, 24, 25, 28, 30, 33, 37, 40, 42, 45, 48, 57, 58, 60, 70, 72, 78, 85, 88, 93, 102, 105, 112, 120, 130, 133, 165, 168, 177, 190, 210, 232, 240, 253, 273, 280, 312, 330, 345, 357, 385, 408, 462, 520, 760, 840, 1320, 1365, 1848.}. In the paper ``Zur komplexen Multiplikation elliptischer Funktionen'' (Mathematische Annalen, vol.~33) I calculated all these numbers. They are also included in the table of class invariants appended to this book.

\UnitStart{c-3-21}{3}{Chapter 21. The norms of the class invariants f(ω).}{Volume III, Chapter 21}
\NextFolio{3}{525}\ChapterHead{Twenty-first Chapter.}{The norms of the class invariants $f(\omega)$.}
\WSec{3}{140}{Convergence of an infinite series.}{Convergence of an infinite series.}
We consider an arbitrary quadratic form
\Weq{}{1}{\psi(x,y) = Ax^2 + 2Bxy + Cy^2\Sic{3x789}}
with negative discriminant
\Weq{}{2}{-m = B^2 - AC,}
whose coefficients $A$, $B$, $C$ need not for now be taken as integers; they need only be real. If we take $x$, $y$ to be rectangular coordinates in a plane, the integer values of $x$, $y$ correspond to the \emph{lattice points}. For constant $t$ the equation
\[\psi(x,y) = t\]
represents an ellipse, and the number $Z(t)$ of values of $\psi$ for \emph{integer} $x$, $y$ that are less than $t$ equals the number of lattice points inside this ellipse. By Vol. II, \Go{\Here-s-2-189}{\S~194}, (5), as $t$ grows without bound, the ratio $Z(t):t$ tends to the area of the ellipse $\psi = 1$, namely $\pi:\sqrt{m}$. Thus we have:
\Weq{}{3}{\Lim \frac{Z(t)}{t} = \frac{\pi}{\sqrt{m}}.}

Thus if in the infinite series
\Weq{}{4}{S = \sum\limits^{x,\,y} \frac{1}{\psi(x,y)^s}}
we let $x$, $y$ run through all integer values except the combination $x=0$, $y=0$, then by Vol. II, \Go{\Here-s-2-191}{\S~196}, 4, $S$ converges for $s>1$, and we have:
\Weq{e-3-140-5}{5}{\Lim\limits_{s=1} (s-1)S = \frac{\pi}{\sqrt{m}}.}

\NFolio{3}{526}In what follows, we shall transform the sum $S$ directly to show that
\[S - \frac{\pi}{(s-1)\sqrt{m}}\]
has a finite limit at $s=1$, and we shall determine that limit.

\WSec{3}{141}{Kronecker's limit formula.}{Kronecker’s limit formula.}
First we arrange the terms of the series
\[S = \sum\limits^{x,y}\frac{1}{\psi(x,y)^s}\]
by separating off the terms for which $y$ vanishes and pairing the remaining terms that correspond to opposite values of $x$ and $y$.

This gives:
\Weq{}{1}{S = M_s + N_s,}
if for brevity we put
\Weq{}{2}{M_s = 2\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(Ax^2+2Bxy+Cy^2)^s},}
and
\Weq{}{3}{N_s = 2\sum\limits_{1,\,\infty}^{x}\frac{1}{(Ax^2)^s}.}
We can determine directly the value $N$ that $N_s$ takes at $s=1$, since the series remains absolutely convergent at $s=1$. It comes to:
\Weq{e-3-141-4}{4}{N = \frac{2}{A}\sum\limits_{1,\,\infty}^{x}\frac{1}{x^2} = \frac{\pi^2}{3A}.}

To find how $M_s$ behaves at $s=1$, we split the function $\psi(x,y) = Ax^2 + 2Bxy + Cy^2$ into two complex conjugate linear factors:
\[Ax^2 + 2Bxy + Cy^2 = A(x+\omega_1y)(x-\omega_2y),\]
if we define
\Weq{}{5}{\omega_1 = \frac{B+i\sqrt{m}}{A}, \quad \omega_2 = \frac{-B+i\sqrt{m}}{A}}
by taking $\sqrt{m}$ positive.

This gives:
\Weq{e-3-141-6}{6}{M_s = \frac{2}{A^s}\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(x+\omega_1y)^s(x-\omega_2y)^s}.\Sic{3x790}}

\NFolio{3}{527}Now by a familiar theorem from the theory of the $\Gamma$ functions, if $k$ is any quantity with positive imaginary part, we have:
\[\frac{1}{(-ik)^s} = \frac{(2\pi)^s}{\Gamma(s)}\int_0^\infty e^{2\pi ik\xi}\,\xi^{s-1}\,d\xi.\]
Here the power $(-ik)^s$ is defined unambiguously as follows: if we put $-ik = \varrho e^{i\Theta}$, taking $\varrho$ positive and the angle $\Theta$ between $-\frac{\pi}{2}$ and $+\frac{\pi}{2}$, then we set $(-ik)^s = \varrho^s e^{i\Theta s}$.

If we replace $ik$ here by its complex conjugate $-ik'$, at the same time choosing a new letter $\eta$ for the variable of integration, and multiply the two equations, it follows that:
\Weq{e-3-141-7}{7}{\frac{1}{(kk')^s} = \frac{(2\pi)^{2s}}{\Gamma(s)\Gamma(s)}\int_0^\infty\int_0^\infty e^{2\pi i(k\xi-k'\eta)}(\xi\eta)^{s-1}\,d\xi\,d\eta.}

Here we substitute for $k, k'$ the two conjugate factors $x+\omega_1y$, $x-\omega_2y$ of $\psi$ and put the integral expression \Go{\Here-e-3-141-7}{(7)} into \Go{\Here-e-3-141-6}{(6)}.

This gives us:
\Weq{e-3-141-8}{8}{M_s = \frac{(2\pi)^{2s}}{A^s\Gamma(s)\Gamma(s)}\sum\limits^{x,y}2\int_0^\infty\int_0^\infty e^{2\pi i[x(\xi-\eta)+y(\omega_1\xi+\omega_2\eta)]}(\xi\eta)^{s-1}\,d\xi\,d\eta.\Sic{3x791}}

We now regard the product of the two integrals on the right of this expression, which for brevity we denote by
\Weq{}{9}{W = 2\int_0^\infty\int_0^\infty e^{2\pi i[x(\xi-\eta)+y(\omega_1\xi+\omega_2\eta)]}(\xi\eta)^{s-1}\,d\xi\,d\eta,}
as a double integral extending over the positive quadrant of the coordinate system, if $\xi, \eta$ are taken as rectangular coordinates in the plane.

\FigLine{\Fig{III2}}

To transform the double integral, we divide the region of integration along the bisector into two parts I, II (see Fig.~2), and in the first part
\NFolio{3}{528}we substitute
\[\xi - \eta = u, \qquad \xi + \eta = v,\]
in the second part:
\[\xi - \eta = -u, \qquad \xi + \eta = v.\]

If we then integrate first with respect to $v$ at constant $u$, as the figure suggests, we get:
\[W = \int_0^\infty e^{2\pi ixu}\,du\int_u^\infty e^{\pi iy[u(\omega_1-\omega_2)+v(\omega_1+\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv,\]
\[\Tight {}+\int_0^\infty e^{-2\pi ixu}\,du\int_u^\infty e^{\pi iy[-u(\omega_1-\omega_2)+v(\omega_1+\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv,\]
or, if for brevity we put
\Weq{e-3-141-10}{10}{\varphi_{\pm}(u) = \int_u^\infty e^{\pi iy[v(\omega_1+\omega_2)\pm u(\omega_1-\omega_2)]}\left(\frac{v^2-u^2}{4}\right)^{s-1}dv,}
then
\Weq{e-3-141-11}{11}{W = \int_0^\infty e^{2\pi ixu}\varphi_+(u)\,du + \int_0^\infty e^{-2\pi ixu}\varphi_-(u)\,du.}

We break these integrals in $u$ into pieces whose endpoints are successive integers. Thus, since $x$ is an integer, we put:
\Weq{e-3-141-12}{12}{\begin{aligned}
\int_0^\infty e^{\pm2\pi ixu}\varphi_{\pm}(u)\,du &= \sum\limits_{0,\,\infty}^{\nu}\int_\nu^{\nu+1}e^{\pm2\pi ixu}\varphi_{\pm}(u)\,du,\\
&= \sum\limits_{0,\,\infty}^{\nu}\int_0^1 e^{\pm2\pi ixu}\varphi_{\pm}(u+\nu)\,du,\\
&= \int_0^1 e^{\pm2\pi ixu}f(u)\,du,
\end{aligned}}
where we again put
\Weq{}{13}{f(u) = \sum\limits_{0,\,\infty}^{\nu}\varphi_{\pm}(u+\nu).}

If we now sum first with respect to $x$, we can use the fundamental formula from the theory of Fourier series:
\Weq{e-3-141-14}{14}{\begin{aligned}
\sum\limits_{-\infty,\,\infty}^{x}\int_0^1 e^{\pm2\pi ixu}f(u)\,du &= \tfrac{1}{2}[f(0)+f(1)]\\
&= \tfrac{1}{2}\varphi_{\pm}(0) + \sum\limits_{1,\,\infty}^{\nu}\varphi_{\pm}(\nu),
\end{aligned}}
\NFolio{3}{529}and since by \Go{\Here-e-3-141-10}{(10)} we have
\Weq{e-3-141-15}{15}{\varphi_+(0) = \varphi_-(0) = \varphi(0) = \int_0^\infty e^{\pi iyv(\omega_1+\omega_2)}\left(\frac{v}{2}\right)^{2s-2}dv,}
we get from \Go{\Here-e-3-141-11}{(11)}, \Go{\Here-e-3-141-12}{(12)}, and \Go{\Here-e-3-141-14}{(14)}:
\Weq{}{16}{\sum\limits_{-\infty,\,\infty}^{x}W = \varphi(0) + \sum\limits_{1,\,\infty}^{\nu}[\varphi_+(\nu)+\varphi_-(\nu)].}

Substituting this into \Go{\Here-e-3-141-8}{(8)}, we split $M_s$ into two parts:
\Weq{}{17}{M_s = P_s + Q_s,}
where we put
\Weq{}{18}{P_s = \frac{(2\pi)^{2s}}{A^s\Gamma(s)\Gamma(s)}\sum\limits_{1,\,\infty}^{y}\varphi(0),}
and
\Weq{e-3-141-19}{19}{Q_s = \frac{(2\pi)^{2s}}{A^s\Gamma(s)\Gamma(s)}\sum\limits_{1,\,\infty}^{y}\sum\limits_{1,\,\infty}^{\nu}[\varphi_+(\nu)+\varphi_-(\nu)].}

By \Go{\Here-e-3-141-15}{(15)}, if we introduce a new variable of integration $t$ in place of $v$ by the equation
\[\pi iv(\omega_1+\omega_2) = -\frac{2\pi v\sqrt{m}}{A} = -t\]
and sum over $y$, we have:
\[\sum\limits_{1,\,\infty}^{y}\varphi(0) = \frac{2A^{2s-1}}{(4\pi\sqrt{m})^{2s-1}}\int_0^\infty\frac{t^{2s-2}\,dt}{e^t-1},\]
and hence:
\Weq{e-3-141-20}{20}{P_s = \frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt{m})^{2s-1}\Gamma(s)^2}\,2\int_0^\infty\frac{t^{2s-2}\,dt}{e^t-1}.}

From this it is easy to find the limit $P$. For the integral
\Weq{e-3-141-21}{21}{\int_0^\infty t^{2s-2}e^{-t}\left(\frac{1}{1-e^{-t}}-\frac{1}{t}\right)dt,}
is continuous down to $s=1$, since the expression in parentheses stays finite at $t=0$ and $t=\infty$, and therefore has the limit:
\[\int_0^\infty e^{-t}\left(\frac{1}{1-e^{-t}}-\frac{1}{t}\right)dt = -\Gamma'(1) = 0{.}5772\ldots.\]

\NFolio{3}{530}Thus if we split the integral \Go{\Here-e-3-141-21}{(21)} into its two parts and put
\[\int_0^\infty t^{2s-3}e^{-t}\,dt = \Gamma(2s-2) = \frac{\Gamma(2s-1)}{2(s-1)},\]
it follows that:
\[\Lim\limits_{s=1}\left(\int_0^\infty \frac{t^{2s-2}\,dt}{e^t-1} - \frac{\Gamma(2s-1)}{2(s-1)}\right) = -\Gamma'(1).\]
Then, substituting the expansion in powers of $s-1$,
\[\Gamma(2s-1) = 1 + 2\Gamma'(1)(s-1) + \cdots,\]
we get:
\Weq{}{22}{\Lim\limits_{s=1}\left\{2\int_0^\infty \frac{t^{2s-2}\,dt}{e^t-1} - \frac{1}{s-1}\right\} = 0.}

Further, by expanding in powers of $s-1$, we get:
\Weq{}{23}{\begin{aligned}
\frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt m)^{2s-1}\Gamma(s)^2}
&= \frac{\pi}{\sqrt m}\left[1+(s-1)\left(\log\frac{A}{4m}-2\Gamma'(1)\right)+\cdots\right],
\end{aligned}}
so that by \Go{\Here-e-3-141-20}{(20)}:
\Weq{}{24}{\begin{aligned}
P_s &= \frac{(2\pi)^{2s}A^{s-1}}{(4\pi\sqrt m)^{2s-1}\Gamma(s)^2}\left(2\int_0^\infty \frac{t^{2s-2}\,dt}{e^t-1} - \frac{1}{s-1}\right)\\
&\quad + \frac{\pi}{\sqrt m(s-1)} + \frac{\pi}{\sqrt m}\left(\log\frac{A}{4m}-2\Gamma'(1)\right)+\cdots,
\end{aligned}\Sic{3x792}}
where the terms that follow vanish with $s-1$. It follows that:
\Weq{e-3-141-25}{25}{\Lim\left(P_s - \frac{\pi}{\sqrt m(s-1)}\right) = \frac{\pi}{\sqrt m}\left(\log\frac{A}{4m}-2\Gamma'(1)\right).}

It remains to examine the part $Q_s$, which has a finite limit $Q$ at $s=1$; we can find this at once by substituting $s=1$.

Indeed, in \Go{\Here-e-3-141-10}{(10)}, as long as $u$ and $y$ are greater than zero, we can set $s=1$ and carry out the
\NFolio{3}{531}integration. Using the value $2i\sqrt m$ of $A(\omega_1+\omega_2)$, this gives:
\[\varphi_\pm(\nu) = \frac{A}{2\pi\sqrt m\,y}\,e^{2\pi i y\nu\omega},\]
where we are to put $\omega=\omega_1$ or $=\omega_2$, according as the upper or lower sign is taken in $\varphi_\pm(\nu)$. Summing over $y$ gives:
\[\sum\limits_{1,\,\infty}^{\nu}\sum\limits_{1,\,\infty}^{y}\varphi_\pm(\nu) = -\frac{A}{2\pi\sqrt m}\sum\limits_{1,\,\infty}^{\nu}\log\left(1-e^{2\pi i\nu\omega}\right),\]
and the sum over $\nu$ can be reduced to the function $\eta(\omega)$, since by \Go{\Here-e-3-24-8}{\S~24, (8)}, we have:
\[\eta(\omega) = e^{\frac{\pi i \omega}{12}}\prod\limits_{1,\,\infty}^{\nu}\left(1-e^{2\pi i\nu\omega}\right).\]
Thus, still for $s=1$, we get:
\[\sum\limits_{1,\,\infty}^{\nu}\sum\limits_{1,\,\infty}^{y}\varphi_\pm(\nu) = -\frac{A}{2\pi\sqrt m}\left(\log\eta(\omega) - \frac{\pi i \omega}{12}\right).\]

Putting this result into \Go{\Here-e-3-141-19}{(19)}, after setting $s=1$ there, we get the limit of $Q_s$:
\Weq{e-3-141-26}{26}{Q = -\frac{2\pi}{\sqrt m}\log\eta(\omega_1)\eta(\omega_2) - \frac{\pi^2}{3A}.}

From \Go{\Here-e-3-141-4}{(4)}, \Go{\Here-e-3-141-25}{(25)}, \Go{\Here-e-3-141-26}{(26)} we thus get the following limit formula, which was the aim of this investigation:
\Weq{e-3-141-27}{27}{\begin{aligned}
\Lim\limits_{s=1}\sum\limits^{x,y}\frac{1}{(Ax^2+2Bxy+Cy^2)^s} - \frac{\pi}{(s-1)\sqrt m}\\
= -\frac{2\pi\Gamma'(1)}{\sqrt m} + \frac{\pi}{\sqrt m}\log\frac{A}{4m} - \frac{2\pi}{\sqrt m}\log\eta(\omega_1)\eta(\omega_2).
\end{aligned}}

In agreement with \Go{\Here-e-3-140-5}{\S~140, (5)}, (27) gives:
\[\Lim (s-1)\sum\limits^{x,y}\frac{1}{\psi^s} = \frac{\pi}{\sqrt m},\]
which thus depends only on $m$, not on the particular form $\psi$. If we now take $A, 2B, C$ to be integers and let $\psi$ run through a complete system of representatives of the form classes belonging to discriminant $-4m$, it follows that
\Weq{e-3-141-28}{28}{\Lim\limits_{s=1}(s-1)\sum\limits^{\psi}\sum\limits^{x,y}\frac{1}{\psi^s} = \frac{\pi h}{\sqrt m},}
where $h$ is the class number for discriminant $-4m$.

\NFolio{3}{532}From \Go{\Here-e-3-141-27}{(27)} we derive a simpler formula for the function
\[f(\omega) = e^{-\frac{\pi i}{24}}\,\frac{\eta\!\left(\frac{\omega+1}{2}\right)}{\eta(\omega)} = e^{\frac{\pi i}{24}}\,\frac{\eta\!\left(\frac{\omega-1}{2}\right)}{\eta(\omega)}.\]

For if we replace
\[\begin{aligned}
A &\ \text{by}\ 2A,\\
B &\ \text{\dito}\ \ A+B,\\
C &\ \text{\dito}\ \ \tfrac12(A+2B+C),
\end{aligned}\]
then $m=AC-B^2$ remains unchanged and $\omega_1,\omega_2$ become
\[\omega_1' = \frac{\omega_1+1}{2},\quad \omega_2' = \frac{\omega_2-1}{2}.\]

If, then, we set
\Weq{e-3-141-29}{29}{\begin{aligned}
\psi &= (A,\,2B,\,C),\\
\psi' &= [2A,\,2(A+B),\,\tfrac12(A+2B+C)],
\end{aligned}}
it follows from \Go{\Here-e-3-141-27}{(27)} that
\Weq{e-3-141-30}{30}{\Lim\limits_{s=1}\left(\sum\limits^{x,y}\frac{1}{\psi^s} - \sum\limits^{x,y}\frac{1}{\psi'^s}\right) = \frac{2\pi}{\sqrt m}\log\frac{f(\omega_1)f(\omega_2)}{\sqrt 2}.}

We now take not just $A, 2B, C$, but $A, B, C$ as well, to be integers with no common divisor, and take $A$ odd. Then $\psi$ is a primitive form of discriminant $-4m$, and we first consider the two cases
\[m\equiv 1,\quad m\equiv 2 \pmod{4}.\]

If we assume, which is no further restriction, that $B\equiv m+1 \pmod{2}$, that is, that $B$ is even or odd according as $m$ is odd or even, it follows from
\[m = AC-B^2\text{:}\]
that
\[\begin{aligned}
A-C&\equiv 0 \pmod{4} \quad m\ \text{odd},\\
A+C&\equiv 0\ \text{\dito} \qquad\ \ m\ \text{even},
\end{aligned}\]
and the form $\psi'$ is primitive of discriminant $-4m$. By composition of quadratic forms we have:
\[\psi' = \psi_0\psi,\]
if
\[\begin{aligned}
\psi_0 &= \left(2,\,2,\,\tfrac{m+1}{2}\right) & (m\ \text{odd}),\\
&= \left(2,\,0,\,\tfrac{m}{2}\right) & (m\ \text{even}),
\end{aligned}\]
\NFolio{3}{533}and consequently $\psi'$ runs through a system of representatives of discriminant $-4m$ at the same time as $\psi$. But $\omega_1$ runs through the same sequence of values as $\omega_2$, though in a different order, and so, on summing \Go{\Here-e-3-141-30}{(30)}, we get:
\Weq{e-3-141-31}{31}{\prod\,\frac{f(\omega)}{\sqrt[4]2} = 1,}
where the product $\prod$ extends over the roots with positive imaginary part of a complete system of forms of discriminant $-4m$.

\emph{For brevity, we shall henceforth call this sequence of values of $\omega$ a complete system of roots of discriminant $-4m$.}

\WSec{3}{142}{The norms of the class invariants $f(\omega)$.}{The norms of the class invariants f(ω).}
We let $\omega$ run through a complete system of roots of discriminant $-4m$ and assume that in the form $(A, 2B, C)$ of which $\omega$ is a root, $A, C$ are odd and $A$ is relatively prime to $m$, which is no further restriction. Then, by \Go{\Here-s-3-126}{\S~126}, the 24th powers of $f(\omega)$ are class invariants, and their norm is a power of 2.

In a two-sided class there is always a representative of one of the two forms
\[(A,\,0,\,C),\quad (A,\,2B,\,A),\]
where $A$ may be assumed odd. In the first case $\omega$ is purely imaginary, and consequently [\Go{\Here-e-3-24-11}{\S~24, (11)}]
\[f(\omega),\quad f_1(\omega),\quad f_2(\omega)\]
are real and positive. In the second case $\omega$ and $1:\omega$ are nonreal conjugates, so
\[f(\omega) = f\!\left(-\frac{1}{\omega}\right)\]
is real and
\[f_1(\omega) = f_2\!\left(-\frac{1}{\omega}\right),\quad f_2(\omega) = f_1\!\left(-\frac{1}{\omega}\right)\]
are nonreal conjugates, and by the formula $f(\omega)f_1(\omega)f_2(\omega)=\sqrt 2$, here too $f(\omega)$ is positive.

We can therefore always choose the representative $(A, 2B, C)$ so that $A$ and $C$ are odd and, for a two-sided class, $f(\omega)$ is real and positive. If, further, we represent
\NFolio{3}{534}two opposite classes by $(A, \pm 2B, C)$, the corresponding values of $f(\omega)$ are nonreal conjugates, so their product is positive. It follows from these choices that the product
\[\prod f(\omega)\]
has a positive real value that is a power of 2. Denoting the class number by $h$, we put this power $= 2^{h\tau}$, so that
\Weq{e-3-142-1}{1}{\prod\,\frac{f(\omega)}{2^\tau} = 1.}

Our task will be to find this exponent $\tau$. But first we make the following remark, which lends the task added interest.

It follows from the equation [\Go{\Here-e-3-54-8}{\S~54, (8)}]
\Weq{e-3-142-2}{2}{f(\omega)^{24} - \gamma_2(\omega) f(\omega)^8 - 16 = 0}
that if $\omega$ is the root of a form of discriminant $-4m$ belonging to the class $k$, then $f(\omega)$ is an \emph{integral algebraic number}; and since $f(\omega)^8$ in \Go{\Here-e-3-142-2}{(2)} can also be replaced by $-f_1(\omega)^8$, $-f_2(\omega)^8$, the numbers $f_1(\omega)$, $f_2(\omega)$ are integral algebraic numbers as well. Therefore so is
\[\frac{\sqrt{2}}{f(\omega)} = f_1(\omega) f_2(\omega).\]

If $p$ is an odd prime for which $-m$ is a quadratic residue and $p$ is representable by the forms of the class $l$ (of discriminant $-4m$), then, with a suitable choice of $c$ as in \Go{\Here-s-3-118}{\S~118},
\[\frac{c+\omega}{p}\]
is the root of a form belonging to the composed class $lk$, and $c$ may be taken divisible by 48 (unless $p=3$). If, then, we put
\[u = f(\omega), \quad v = f\left(\frac{c+\omega}{p}\right),\]
both $uv$ and $2:uv$ are \emph{integral algebraic numbers}.

If, then, following \Go{\Here-s-3-74}{\S~74}, we put
\[\begin{aligned}
B &= (uv)^s + \left(\frac{2}{p}\right)\frac{2^s}{(uv)^s},\\
A &= \left(\frac{u}{v}\right)^r + \left(\frac{v}{u}\right)^r
\end{aligned}\]
\NFolio{3}{535}(where $A$, $B$ are of course not to be confused with the coefficients of the quadratic form), then $B$ is an integral algebraic number, and by \Go{\Here-e-3-74-14}{\S~74, (14)}, $A$ is a root of an algebraic equation whose coefficients are integral algebraic numbers. Hence $A$ too is an integral algebraic number.

But since the two quotients $u^r:v^r$ and $v^r:u^r$ are the roots of the quadratic equation
\[x^2 - Ax + 1 = 0,\]
it follows that
\[\frac{u}{v} \quad \text{and} \quad \frac{v}{u}\]
are integers and, since they are reciprocals of one another, \emph{are units.}

Thus $u$ and $v$ are \emph{associated numbers}.

Now, by \Go{\Here-s-3-118}{\S~118}, we can pass from any class $k$ to any other class $k'$ of the same discriminant by repeated composition with classes $l$ (which represent primes), and since two numbers associated with a third are associated with one another, we have the theorem:

\emph{If we take for $\omega$ the $h$ roots of the forms in a system of representatives of discriminant $-4m$, then the $h$ numbers $f(\omega)$ are associated with one another}; and from this, by \Go{\Here-e-3-142-1}{(1)}, we immediately have the remarkable theorem, readily verified in all the examples:

\emph{$f(\omega):2^\tau$ is an integer, and indeed a unit.}

1. The exponents $\tau$ can be found by elementary means when $m \equiv 1$ or $\equiv 2 \pmod{4}$ or $m \equiv 3 \pmod{8}$.

If in the equation with odd outer coefficients
\Weq{e-3-142-3}{3}{A\omega^2 + 2B\omega + C = 0,}
of discriminant $4(B^2 - AC) = -4m$, we make the substitution
\Weq{e-3-142-4}{4}{\omega = \frac{\omega'-1}{\omega'+1}, \quad \omega' = -\frac{\omega+1}{\omega-1},}
we get the equation
\Weq{e-3-142-5}{5}{\frac{A+2B+C}{2}\,\omega'^2 - (A-C)\,\omega' + \frac{A-2B+C}{2} = 0,}
\NFolio{3}{536}which likewise has discriminant $-4m$ and in which, if $m \equiv 1$ or $\equiv 2 \pmod{4}$, both outer coefficients are odd, because
\[\begin{aligned}
&\text{for } m \equiv 1 \pmod{4}, \quad B \equiv 0 \pmod{2}, \quad A+C \equiv 2 \pmod{4},\\
&\text{for } m \equiv 2 \pmod{4}, \quad B \equiv 1 \pmod{2}, \quad A+C \equiv 0 \pmod{4}.
\end{aligned}\]

It follows that
\[f(\omega) \quad\text{and}\quad f\left(\dfrac{\omega-1}{\omega+1}\right)\]
run through the same list of values, apart from 24th roots of unity. For if we replace $\omega'$ by an equivalent number, then, if the outer coefficients are to remain odd, the substitution must belong to the first or second class (\Go{\Here-s-3-36}{\S~36}), and it follows from \Go{\Here-e-3-142-4}{(4)} that $\omega$ too passes into an equivalent number. But if two forms \Go{\Here-e-3-142-5}{(5)} are equivalent, so are the corresponding forms \Go{\Here-e-3-142-3}{(3)}, and conversely.

Accordingly,
\[\prod\, f(\omega)\, f\!\left(\frac{\omega-1}{\omega+1}\right) = 2^{2h\tau};\]
on the other hand, by [\Go{\Here-e-3-34-18}{\S~34, (18)}],
\[f(\omega)\, f\!\left(\frac{\omega-1}{\omega+1}\right) = \sqrt{2},\]
which gives
\Weq{}{6}{\tau = \frac{1}{4}, \quad m \equiv 1,\, 2 \pmod{4},}
in agreement with the result \Go{\Here-s-3-141}{of the preceding section} [\Go{\Here-e-3-141-31}{\S~141, (31)}].

2. Next, if $m \equiv 3 \pmod{8}$, to each root $\omega'$ of a form of discriminant $-m$ there correspond three roots of forms of discriminant $-4m$:
\[2\omega', \quad \frac{\omega'}{2}, \quad \frac{\omega'+1}{2},\]
and the 24th powers of the quantities
\[\begin{aligned}
f_1(2\omega') &= \frac{\sqrt{2}}{f_2(\omega')},\\
f_2\!\left(\frac{\omega'}{2}\right) &= \frac{\sqrt{2}}{f_1(\omega')},\\
f_2\!\left(\frac{\omega'+1}{2}\right) &= \frac{\sqrt{2}}{f(\omega')},
\end{aligned}\]
\NFolio{3}{537}with product $= 2$, are class invariants of discriminant $-4m$\Sic{3x793}. Thus
\[\prod f(\omega) = 2^{\frac{1}{3}h},\]
and so
\Weq{}{7}{\tau = \frac{1}{3}, \quad m \equiv 3 \pmod{8}.}

3. When $m \equiv 7 \pmod{8}$, we cannot find the value of $\tau$ in this simple way. For this we need the limit formula derived \Go{\Here-s-3-141}{in the preceding section}. We first treat the two cases $m \equiv 3 \pmod{4}$ together and put
\[\varphi = ax^2 + bxy + cy^2 = (a,b,c),\]
\Weq{}{8}{\Tight b^2 - 4ac = -m,}
\Weq{}{9}{\Tight S' = \sum\limits^{x,y}\frac{1}{\varphi(x,y)^s},}
where $x, y$ run through all integer values except the combination $0, 0$.

We split the sum $S'$\Sic{3x794} into four partial sums
\[S_{00}', \quad S_{01}', \quad S_{10}', \quad S_{11}',\]
so that in $S_{00}'$ both $x, y$ run through even values only, and in $S_{11}'$ through odd values only. In $S_{10}'$, $x$ runs through the odd numbers and $y$ through the even numbers, and the other way round in $S_{01}'$. Then
\Weq{e-3-142-10}{10}{S' + 2S_{00}' = (S_{01}'+S_{00}') + (S_{10}'+S_{00}') + (S_{11}'+S_{00}').}

If we make the replacements
\[\begin{array}{l@{\quad}l@{\quad}l@{\quad}c@{\quad}l}
\text{in} & S_{00}' & x,y & \text{by} & 2x,\ 2y,\\
\text{\dito} & S_{01}'+S_{00}' & x,y & \text{\dito} & 2x,\ y,\\
\text{\dito} & S_{10}'+S_{00}' & x,y & \text{\dito} & x,\ 2y,\\
\text{\dito} & S_{00}'+S_{11}' & x,y & \text{\dito} & x-y,\ x+y,
\end{array}\]
the new $x, y$ are subject to no further restriction than that they must not both vanish. If, then, we put
\Weq{}{11}{\begin{aligned}
\varphi &= (a,b,c),\\
\varphi_1 &= (4a, 2b, c),\\
\varphi_2 &= (a, 2b, 4c),\\
\varphi_3 &= (a+b+c,\ 2(c-a),\ a-b+c),
\end{aligned}}
we have
\Weq{}{12}{\begin{aligned}
4^s S_{00}' &= S',\\
S_{01}' + S_{00}' &= \sum\limits^{x,y} \varphi_1^{-s},\\
S_{10}' + S_{00}' &= \sum\limits^{x,y} \varphi_2^{-s},\\
S_{00}' + S_{11}' &= \sum\limits^{x,y} \varphi_3^{-s}.
\end{aligned}}

\NFolio{3}{538}We assume that $a$ is odd and let $\varphi$ run through a complete system of representatives of discriminant $-m$. If then $m \equiv 3 \pmod{8}$, $c$ is odd, and $\varphi_1$, $\varphi_2$, $\varphi_3$ together run through a system of representatives of discriminant $-4m$. For, by \Go{\Here-s-3-123}{\S~123}, no two of the $3h$ roots of these forms
\[\frac{\omega}{2}, \quad 2\,\omega, \quad 1 - \frac{2}{\omega+1}\]
are equivalent.

If, on the other hand, $m \equiv 7 \pmod{8}$, then $c$ is even, $\frac{1}{2}\varphi_1$, $\frac{1}{2}\varphi_3$ each run through a system of representatives of discriminant $-m$, and $\varphi_2$ runs through a system of representatives of discriminant $-4m$.

So if $\psi$ runs through a system of representatives of discriminant $-4m$ and we put
\Weq{}{13}{S = \sum\limits^{x,y}\, \frac{1}{\psi^s},}
\Go{\Here-e-3-142-10}{(10)} gives
\Weq{e-3-142-14}{14}{\begin{aligned}
\Bigl(1 + \frac{2}{4^s}\Bigr) \sum\limits^{\varphi} S' &= \sum\limits^{\psi} S, & m &\equiv 3 \\
\Bigl(1 + \frac{2}{4^s} - \frac{2}{2^s}\Bigr) \sum\limits^{\varphi} S' &= \sum\limits^{\psi} S, & m &\equiv 7
\end{aligned} \pmod{8}.}

If in formulas \Go{\Here-e-3-141-29}{(29)}, \Go{\Here-e-3-141-30}{(30) of the preceding section} we put
\[\psi' = 2\,\varphi, \quad \psi = (A, 2B, C),\]
so that
\[\begin{aligned}
A &= a, \\
B &= b - a, \\
C &= 4c - 2b + a,
\end{aligned}\]
we get
\[S - \frac{1}{2^s} S' = \frac{2\pi}{\sqrt{m}} \log \frac{f(\omega_1)f(\omega_2)}{\sqrt{2}};\]
and when $\psi$ runs through a system of representatives of discriminant $-4m$, $\varphi$ runs through a system of representatives of discriminant $-m$ three times or only once, according as $m \equiv 3$ or $\equiv 7 \pmod{8}$. So, if $\varepsilon$ is 3 or 1 in these two cases, we get
\Weq{}{15}{\Lim\limits_{s=1} \Bigl(\sum\limits^{\psi} S - \frac{\varepsilon}{2^s} \sum\limits^{\varphi} S'\Bigr) = \frac{4\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}},}
where $\omega$ runs through the roots of the forms $\psi$. And from this, by \Go{\Here-e-3-142-14}{(14)}, we get:
\Weq{}{16}{\Folio{3}{539}\begin{aligned}
\Lim\limits_{s=1} (4^s + 2 - 3\cdot 2^s) \sum\limits^{\psi} S &= \frac{24\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}}, & m &\equiv 3 \pmod{8}, \\
\Lim\limits_{s=1} (4^s + 2 - 3\cdot 2^s) \sum\limits^{\psi} S &= \frac{8\pi}{\sqrt{m}} \log \prod \frac{f(\omega)}{\sqrt[4]{2}}, & m &\equiv 7 \pmod{8}.
\end{aligned}}

But we have [\Go{\Here-e-3-141-28}{\S~141, (28)}]
\[\Lim (s-1) \sum\limits^{\psi} S = \frac{\pi h}{\sqrt{m}}, \quad \Lim \frac{4^s + 2 - 3\cdot 2^s}{s-1} = 2 \log 2,\]
and so
\Weq{}{17}{\begin{aligned}
\log \prod \frac{f(\omega)}{\sqrt[3]{2}} &= 0, & m &\equiv 3 \pmod{8}, \\
\log \prod \frac{f(\omega)}{\sqrt{2}} &= 0, & m &\equiv 7 \pmod{8}.
\end{aligned}}

The first of these formulas gives the result already derived in another way; the second gives the new result:
\Weq{}{18}{\tau = \tfrac{1}{2}, \quad m \equiv 7 \pmod{8}.}

4. It remains to find $\tau$ when $m$ is divisible by a higher power of 2. To do this as well, let
\Weq{}{19}{m = 4m',}
\Weq{}{20}{\Tight \omega' = \frac{-B + i\sqrt{m'}}{A}, \quad m' = AC - B^2,\Sic{3x795}}
so that $\omega'$ is the root of the quadratic form $(A, 2B, C)$ of discriminant $-m$, in which $A$ and $C$ may be assumed to be \emph{odd}. Then
\Weq{}{21}{\omega_1 = 2\,\omega', \quad \omega_2 = \frac{\omega'}{2}}
are roots of the forms
\Weq{}{22}{(A, 4B, 4C), \quad (4A, 4B, C),}
and by \Go{\Here-e-3-126-13}{\S~126, (13)}, the 24th powers of
\[f_1(\omega_1) = \frac{\sqrt{2}}{f_2(\omega')}, \quad f_2(\omega_2) = \frac{\sqrt{2}}{f_1(\omega')}\]
are class invariants of discriminant $-4m$.

If $\omega'$ runs through a complete system of roots of discriminant $-m$, then $\omega_1$ and $\omega_2$ together run through a complete system of roots of discriminant $-4m$ (\Go{\Here-s-3-123}{\S~123}). If $\omega$ runs through a complete system of roots of forms with odd outer coefficients, we get,
\NFolio{3}{540}using the formula
\[f_1(\omega')f_2(\omega')f(\omega') = \sqrt{2}\]
and writing $h'$ for the class number belonging to discriminant $-m$\Sic{3x796},
\Weq{e-3-142-23}{23}{\prod f(\omega) = \prod f_1(\omega_1)f_2(\omega_2) = \frac{2^{h'}}{\prod f_1(\omega')f_2(\omega')} = \sqrt{2}^{\,h'} \prod f(\omega'),\Sic{3x797}}
where $h$, $h'$ are the class numbers for the discriminants $-4m$, $-m$. Then, by \Go{\Here-s-3-123}{\S~123},
\[h = 2h'.\]

So if $\tau$, $\tau'$ are chosen as above to make
\[\frac{f(\omega)}{2^\tau}, \quad \frac{f(\omega')}{2^{\tau'}}\]
units, then
\[\prod f(\omega) = 2^{h\tau}, \quad \prod f(\omega') = 2^{h'\tau'},\]
and from this, by \Go{\Here-e-3-142-23}{(23)},
\Weq{}{24}{\tau = \frac{\tau'}{2} + \frac{1}{4},}
a formula that still holds for $m' = 1$, when $h' = h$ and the two values $2\,\omega'$ and $\omega' : 2$ are equivalent.

By applying this formula repeatedly we find that if
\[m = 4^\lambda m',\]
then for any positive $\lambda$ we have
\[\tau = \frac{\tau'}{2^\lambda} + \frac{1}{2} - \frac{1}{2^{\lambda+1}}.\]

To sum up what we have proved, we can say that the following quantities are \emph{algebraic units}:
\[\begin{aligned}
\frac{f(\omega)}{\sqrt[4]{2}}, & \quad m \equiv 1, 2 \pmod{4}, \\
\frac{f(\omega)}{\sqrt[3]{2}}, & \quad m \equiv 3 \pmod{8}, \\
\frac{f(\omega)}{\sqrt{2}}, & \quad m \equiv 7 \pmod{8},
\end{aligned}\]
\[\Folio{3}{541}\begin{aligned}
\frac{f(\omega)}{2^{\frac{1}{2} - \frac{1}{2^{\lambda+2}}}}, & \quad m = 4^\lambda m', \quad m' \equiv 1, 2 \pmod{4}, \\
\frac{f(\omega)}{2^{\frac{1}{2} - \frac{1}{3\cdot 2^{\lambda+1}}}}, & \quad m = 4^\lambda m', \quad m'\equiv3 \pmod{8}, \\
\frac{f(\omega)}{\sqrt{2}}, & \quad m = 4^\lambda m', \quad m' \equiv 7 \pmod{8}.
\end{aligned}
\Sic{3x798}\]

\WSec{3}{143}{Partial norms of $f(\omega)$.}{Partial norms of f(ω).}
We make one more use of the limit formula \Go{\Here-e-3-141-30}{(30) of \S~141}, to find the product
\Weq{e-3-143-1}{1}{\prod f(\omega),}
in which the product sign $\prod$ extends not over a complete system of roots but only over the roots $\omega$ of the classes of forms in one genus. We restrict ourselves, however, to the case in which
\Weq{}{2}{\Delta = -4m}
is a \emph{fundamental discriminant}, so that $m$ has no square divisor and is either $\equiv 1$ or $\equiv 2 \pmod{4}$, or, what amounts to the same thing,
\Weq{}{3}{\Delta \equiv -4 \ \text{or} \ \equiv 8 \pmod{16}.}

Let $\delta$ be a \emph{fundamental divisor} of $\Delta$ other than $\Delta$ and 1, and let $\chi(\delta, k)$ be the character of the class $k$ corresponding to this fundamental divisor.

If $\delta'$ is the fundamental divisor of $\Delta$ complementary to $\delta$, then in this case
\[\begin{aligned}
\delta\,\delta' &= \Delta, \\
\chi(\delta, k) &= \chi(\delta', k),
\end{aligned}\]
and so we get all the genera by taking for $\delta$ the \emph{odd fundamental divisors}, as we shall do here. Now, as in \Go{\Here-e-3-141-29}{\S~141, (29)}, \Go{\Here-e-3-141-30}{(30)}, let
\Weq{}{4}{\begin{aligned}
\psi_0 &= \Bigl(2, 2, \frac{m+1}{2}\Bigr), \ \Bigl(2, 0, \frac{m}{2}\Bigr), \\
\psi &= (A, 2B, C), \\
\psi' &= \psi_0\,\psi.
\end{aligned}}

\NFolio{3}{542}If $k$, $k_0$, $k'$ are the classes to which $\psi$, $\psi_0$, $\psi'$ belong, then
\[\chi(\delta, k') = \chi(\delta, k_0)\,\chi(\delta, k),\]
and thus
\Weq{e-3-143-5}{5}{\begin{aligned}
\chi(\delta, k) &= (\delta, A), \\
\chi(\delta, k') &= (\delta, 2)(\delta, A).
\end{aligned}}

If $\omega_1$ is a root of class $k$, then $\omega_2$ is a root of the opposite class $k^{-1}$; but the characters $\chi(\delta, k)$ and $\chi(\delta, k^{-1})$ are the same in these two classes. So if we multiply formula \Go{\Here-e-3-141-30}{(30) of \S~141} by $\chi(\delta, k)$ and sum over all the classes $k$, we get
\Weq{}{6}{\sum\limits^{k}\,\chi(\delta,k)\Bigl(\sum\limits^{x,y}\frac{1}{\psi^s} - \sum\limits^{x,y}\frac{1}{\psi'^s}\Bigr) = \frac{4\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}},}
and by \Go{\Here-e-3-143-5}{(5)} the left-hand side can be written as
\[[1-(\delta,2)]\sum\limits^{k}\frac{\chi(\delta,k)}{1}\sum\limits^{x,y}\frac{1}{\psi^s}.\]

Accordingly we have
\Weq{e-3-143-7}{7}{\begin{aligned}
(\delta,2) = +1\colon &\quad \frac{2\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} = 0, \\
(\delta,2) = -1\colon &\quad \frac{2\pi}{\sqrt{m}}\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} = \sum\limits^{k}\,\chi(\delta,k)\sum\limits^{x,y}\frac{1}{\psi^s},
\end{aligned}}
with the limiting value at $s=1$ to be taken on the right.

In \Go{\Here-s-3-113}{\S~113} we proved the formula
\Weq{e-3-143-8}{8}{\sum\limits^{k}\,\chi(\delta,k)\sum\limits^{x,y}\frac{1}{\psi^s} = \sum\frac{(\delta,n)}{n^s}\sum\frac{(\delta',n)}{n^s}.}

If we denote by $K(\delta)$ the class number for discriminant $\delta$, then, as was proved in \Go{\Here-e-3-112-8}{\S~112, (8)},
\Weq{}{9}{\begin{aligned}
\sum\limits^{n} \frac{(\delta,n)}{n} &= \frac{\pi}{\sqrt{-\delta}}\,K(\delta) \qquad \delta<0, \\
\sum\limits^{n} \frac{(\delta,n)}{n} &= \frac{\log\varepsilon}{\sqrt{\delta}}\,K(\delta) \qquad \delta>0,
\end{aligned}}
where the square roots are to be taken positive and
\[\varepsilon = \frac{T+U\sqrt{\delta}}{2}\]
is the fundamental positive unit of the quadratic field with fundamental number $\delta$. For the two exceptional cases $\delta=-3$, $\delta=-4$ these formulas hold if we take $K$ to mean, not the
\NFolio{3}{543}class number itself, but one third or one half of it.

Now $\delta'$ is always even and has the opposite sign to $\delta$, and $4m=-\delta\delta'$; thus \Go{\Here-e-3-143-7}{(7)} gives the formulas
\Weq{e-3-143-10}{10}{\begin{aligned}
2\sum\limits^{k}\,\chi(\delta,k)\log\frac{f(\omega)}{\sqrt[4]{2}} &= 0, & \delta&\equiv 1 \pmod{8}, \\
&= K(\delta)K(\delta')\log\varepsilon, & \delta&\equiv 5 \pmod{8},
\end{aligned}}
where we are to put
\Weq{e-3-143-11}{11}{\begin{aligned}
\varepsilon &= \frac{T+U\sqrt{\delta}}{2}, & \delta&>0, \\
&= \frac{T+U\sqrt{\delta'}}{2}, & \delta&<0.
\end{aligned}\Sic{3x800}}
The first of formulas \Go{\Here-e-3-143-10}{(10)} holds even for $\delta=1$.

Since for all classes in a genus and for each $\delta$ the character $\chi(\delta,k)$ has the same value, \Go{\Here-e-3-143-10}{(10)} and \Go{\Here-e-3-143-11}{(11)} determine the products \Go{\Here-e-3-143-1}{(1)}. For by \Go{\Here-s-3-113}{\S~113} we have
\[\sum\limits^{\delta}\,\chi(\delta,k) = 0,\]
except when $k$ is a class of the principal genus, in which case the sum equals the number $g$ of genera. For example, for the roots $\omega$ of the \emph{principal genus} we get
\[\left(\prod\,\frac{f(\omega)}{\sqrt[4]{2}}\right)^{2g} = \prod\,\varepsilon^{K(\delta)K(\delta')},\]
where $g$ denotes the number of genera, and the product on the left is to extend over all roots $\omega$ of the principal genus, the product on the right over all fundamental divisors $\delta$ of $\Delta$ that are $\equiv 5 \pmod{8}$.

To form the product of the class invariants for a genus other than the principal genus, we must multiply formula \Go{\Here-e-3-143-8}{(8)} by $\chi(\delta,k^{-1})$ before summing, with $k$ a class of the genus in question.

To apply formula \Go{\Here-e-3-143-10}{(10)} we need to know the class numbers of positive and negative discriminants and the numbers $T$, $U$. Gauss computed the class numbers over a wide range, and they were published from his papers in the second volume of his Werke, pp.~450 to 476. For the solutions $T$, $U$ of the Pell equation, Legendre's ``Theorie des nombres'' or Degen's ``Canon Pellianus'' gives a table.

\NFolio{3}{544}There are 63 negative discriminants with the property that each genus contains only one class; that there are no more, or even that the number is finite, can of course so far only be inferred by induction, not proved. Most of these discriminants, already listed in \Go{\Here-s-3-139}{\S~139}, are $\equiv 1, 2 \pmod{4}$ and have no square divisor, or are $\equiv 8 \pmod{16}$.

For the former, the \emph{class invariants} can be computed completely by formula \Go{\Here-e-3-143-10}{(10)}, and a similar formula, which we shall not derive here, also takes us to the goal for the discriminants divisible by 8.

For the few discriminants of this kind that do not fit here, the class invariants $f(\omega)$ can be computed by one of the other methods.\footnote{Cf. the author's paper ``Zur komplexen Multiplikation elliptischer Funktionen''. Mathematische Annalen, vol.~33\Sic{3x803}. I call attention here to an error in Gauss's table that I found in the course of these calculations: in Gauss's Werke, vol.~II, p.~475, the positive determinant 136 should have the designation IV, 2, not IV, 1.}

To carry out the calculation in a simple example that is easy to follow, we choose $m=105=3\cdot 5\cdot 7$. If we leave out the values of $\delta$ that are $\equiv 1 \pmod{8}$, since they make no contribution when formulas \Go{\Here-e-3-143-10}{(10)} are summed, we have to put
\[\begin{aligned}
\delta &= -3, & 5, & & 21, & & -35, \\
\delta' &= 140, & -84, & & -20, & & 12
\end{aligned}\]
and, since $g=8$, we get
\[\begin{aligned}
16\log\frac{f(\sqrt{-105})}{\sqrt[4]{2}} &= K(-3)\,K(140)\log\frac{T+U\sqrt{140}}{2}, \\
&\quad + K(5)\,K(-84)\log\frac{T+U\sqrt{5}}{2}, \\
&\quad + K(21)\,K(-20)\log\frac{T+U\sqrt{21}}{2}, \\
&\quad + K(-35)\,K(12)\log\frac{T+U\sqrt{12}}{2}.
\end{aligned}
\Sic{3x802}\]

\NFolio{3}{545}But
\[\begin{aligned}
K(-3) &= \tfrac{1}{3}, & K(-84) &= 4, & K(-20) &= 2, & K(-35) &= 2, \\
K(+140) &= 4, & K(5) &= 1, & K(21) &= 2, & K(12) &= 2\footnotemark{},
\end{aligned}\]
\footnotetext{In Gauss's notation, the class numbers of the second kind are to be used.} as can be found from Gauss's tables, or here just as easily by counting directly.

Further, from Legendre's or Degen's tables we have
\[\begin{aligned}
\log\left(\frac{T+\sqrt{140}\,U}{2}\right) &= \log(6+\sqrt{35}) = \log\frac{(\sqrt{5}+\sqrt{7})^2}{2}, \\
\log\left(\frac{T+\sqrt{5}\,U}{2}\right) &= \log\left(\frac{1+\sqrt{5}}{2}\right)^2 = \tfrac{2}{3}\log(2+\sqrt{5}), \\
\log\frac{T+\sqrt{21}\,U}{2} &= \log\frac{5+\sqrt{21}}{2} = \tfrac{1}{3}\log(55+12\sqrt{21}) \\
&= \log\left(\frac{\sqrt{3}+\sqrt{7}}{2}\right)^2, \\
\log\left(\frac{T+\sqrt{12}\,U}{2}\right) &= \log(2+\sqrt{3}),
\end{aligned}\]
and from this we get
\[\left(\frac{f(\sqrt{-105})}{\sqrt[4]{2}}\right)^{12} = (2+\sqrt{5})^2(55+12\sqrt{21})(6+\sqrt{35})(2+\sqrt{3})^3,\]
or, what amounts to the same thing,
\[\sqrt{2}^{13}f(\sqrt{-105})^6 = (1+\sqrt{5})^3(\sqrt{3}+\sqrt{7})^3(\sqrt{5}+\sqrt{7})(1+\sqrt{3})^3.\]

\WSec{3}{144}{Calculation of some further class invariants.}{Calculation of some further class invariants.}
After the discriminants for which each genus contains only \emph{one} class of forms, which we considered in the preceding section, the simplest results come from those for which each genus contains two classes of forms, and among these, in turn, from those for which there are only two genera. The class invariants for these discriminants $-4m$ are roots of quadratic equations whose coefficients contain just one square root. We again assume fundamental discriminants, and from Gauss's table we get the following values of $m$:
\[\Folio{3}{546}\begin{aligned}
m &= 14,\ 34,\ 46,\ 82,\ 142 \equiv \pm2 \pmod{16},\\
m &= 17,\ 49,\ 73,\ 97,\ 193 \equiv 1 \pmod{8}.
\end{aligned}\]

In these cases the classes of forms of the \emph{principal genus} can be represented, for even $m$, by
\Weq{e-3-144-1}{1}{(1, 0, m), \quad \left(2, 0, \dfrac{m}{2}\right),}
and for odd $m$ by
\Weq{}{2}{(1, 0, m), \quad \left(2, 1, \dfrac{m+1}{2}\right),}
the latter of which is equivalent to
\Weq{}{3}{\left(\dfrac{m+1}{2},\ \dfrac{m-1}{2},\ \dfrac{m+1}{2}\right).}

For the forms \Go{\Here-e-3-144-1}{(1)}, the class invariants are, by \Go{\Here-s-3-127}{\S~127}, 6,
\[\frac{f_1(\sqrt{-m})^2}{\sqrt2} \quad \text{and} \quad \frac{1}{\sqrt2} f_2\left(\frac{\sqrt{-m}}{2}\right)^2 = \frac{\sqrt2}{f_1(\sqrt{-m})^2} \qquad (\S\,34),\]
and for the forms \Go{\Here-e-3-127-2}{(2)}, \Go{\Here-e-3-127-3}{(3) (\S~127}, 3), they are
\[\frac{f(\sqrt{-m})^2}{\sqrt2} \quad \text{and} \quad \frac{1}{\sqrt2} f\left(\frac{1+\sqrt{-m}}{1-\sqrt{-m}}\right)^2 = \frac{\sqrt2}{f(\sqrt{-m})^2};\]
and by \Go{\Here-s-3-142}{\S~142} these are integral algebraic numbers.

So if we put, for the two cases in order,
\Weq{e-3-144-4}{4}{\sqrt2\, x = f_1(\sqrt{-m})^2, \quad f(\sqrt{-m})^2,}
then
\[x + \frac{1}{x}\]
is an integral algebraic number containing only one square root, and \Go{\Here-s-3-138}{\S~138} tells us which square root occurs in it.

It is $\sqrt2$ if $m \equiv 6 \pmod{8}$, that is, for $m = 14, 46, 142$; it is $\sqrt{\dfrac{m}{2}}$ if $m \equiv 2 \pmod{8}$, that is, for $m = 34, 82$; and it is $\sqrt m$ when $m$ is odd (except for $m = 49$, when $\sqrt7$ takes its place).

So let us put
\Weq{e-3-144-5}{5}{x + \frac{1}{x} = a + b\sqrt p.}
Then $a, b$ are rational numbers whose denominators are at most 2. But $a$ and $b$ must also be positive. For if we change the sign of $\sqrt p$ in \Go{\Here-e-3-144-5}{(5)}, we get another quadratic
\NFolio{3}{547}equation whose roots are the class invariants belonging to the second genus and are therefore nonreal conjugates, whereas the roots of \Go{\Here-e-3-144-5}{(5)} are real. This gives the inequalities
\[(a+b\sqrt p)^2 > 4 > (a-b\sqrt p)^2;\]
so $a$ and $b$ must have the same sign. But $x$ is positive by \Go{\Here-e-3-144-4}{(4)}, so $a$ and $b$ must both be positive.

To find $a$ and $b$ themselves, we need only compute the expression on the left of \Go{\Here-e-3-144-5}{(5)}, using \Go{\Here-e-3-144-4}{(4)}, to a few decimal places. It is more than enough to put
\[f(\sqrt{-m}) = f_1(\sqrt{-m}) = e^{\frac{\pi\sqrt m}{24}}\]
and compare the decimals so found with those of $\sqrt p$, to get $b$ at once and then $a$. The calculation is exceedingly simple and gives the following results:
\[\begin{aligned}
m &= 14, & x + \frac1x &= 1 + \sqrt2,\\
m &= 17, & x + \frac1x &= \frac{1+\sqrt{17}}{2},\\
m &= 34, & x + \frac1x &= \frac{3+\sqrt{17}}{2},\\
m &= 46, & x + \frac1x &= 3 + \sqrt2,\\
m &= 49, & x + \frac1x &= 2 + \sqrt7,\\
m &= 73, & x + \frac1x &= \frac{5+\sqrt{73}}{2},\\
m &= 82, & x + \frac1x &= \frac{9+\sqrt{41}}{2},\\
m &= 97, & x + \frac1x &= \frac{9+\sqrt{97}}{2},\\
m &= 142, & x + \frac1x &= 9 + 5\sqrt2,\\
m &= 193, & x + \frac1x &= 13 + \sqrt{193}.
\end{aligned}
\Sic{3x804}\]

\UnitStart{c-3-22}{3}{Chapter 22. Cayley’s expansion of the modular functions.}{Volume III, Chapter 22}
\NextFolio{3}{548}\ChapterHead{Twenty-second Chapter.}{Cayley's expansion of the modular functions.}
\WSec{3}{145}{Limiting values for $s = 1$.}{Limiting values for s = 1.}
In this chapter we shall give an application of the limit formula to the theory of functions. Here, then, $\omega$ does not denote a quadratic irrational number but a variable with positive imaginary part. The modular functions belong to the functions with \emph{natural boundaries}; that is, as we approach the boundary of convergence, the singular points on that boundary, here the real axis of $\omega$, are everywhere dense, so that these functions cannot be continued analytically beyond it. In his last investigations Cayley gave expansions of the modular functions that are remarkable for showing at a glance how the functions behave as they approach the boundary. The key to these expansions is the limit formula \Go{\Here-e-3-141-27}{(27) of \S~141}\footnote{The first paper by Cayley is in the Comptes Rendus of the Paris Academy for 1893, vol.~116. More can be found in an exchange of letters with the author of this book, published in volume 47 of the Mathematische Annalen.}.

If in this formula
\Weq{}{1}{\begin{aligned}
&\Lim\limits_{s=1} \sum\limits^{x,y} \frac{1}{(Ax^2+2Bxy+Cy^2)^s} - \frac{\pi}{(s-1)\sqrt m}\\
&= -\frac{2\pi\Gamma'(1)}{\sqrt m} + \frac{\pi}{\sqrt m}\log\frac{A}{4m} - \frac{2\pi}{\sqrt m}\log \eta(\omega_1)\,\eta(\omega_2),
\end{aligned}\Sic{3x806}}
with
\[\omega_1 = \frac{B+i\sqrt m}{A}, \quad \omega_2 = \frac{-B+i\sqrt m}{A},\]
we put
\Weq{}{2}{\omega_1 = \alpha+\beta i, \quad \omega_2 = -\alpha+\beta i, \quad \beta > 0,}
\NFolio{3}{549}we get
\[A = 1, \quad B = \alpha, \quad C = \alpha^2+\beta^2, \quad m = \beta^2,\]
and formula 1 gives
\Weq{e-3-145-3}{3}{\begin{aligned}
\sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s} &= \sum\limits^{x,y} \frac{1}{(x+\omega_1 y)^s (x-\omega_2 y)^s}\\
&= \frac{\pi}{(s-1)\beta} - \frac{2\pi\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2 - \frac{2\pi}{\beta}\log \eta(\omega_1)\eta(\omega_2).
\end{aligned}}

For brevity the sign Lim has been left out here.

We put
\Weq{}{4}{S = \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s},}
where $x, y$ run through all integer values except the combination $0,0$. $S$ is an absolutely convergent series as long as $s > 1$.

Now we divide the terms of $S$ into three kinds according as $x, y$ are even or odd, and put
\Weq{}{5}{\begin{aligned}
S_0 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & x &\equiv y \pmod{2},\\
S_1 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & x &\equiv 0 \pmod{2},\\
S_2 &= \sum\limits^{x,y} \frac{1}{[(x-\alpha y)^2+\beta^2 y^2]^s}, & y &\equiv 0 \pmod{2}.
\end{aligned}}

Thus in $S_0$ the numbers $x, y$ are either both even or both odd; in $S_1$, $x$ runs through the even numbers and $y$ through all the integers; in $S_2$, $y$ is even and $x$ is arbitrary. In the sum $S_0+S_1+S_2$ every term of $S$ occurs, and the terms in which $x$ and $y$ are both even occur three times. If we take out the factor $4^{-s}$ from the sum of these terms, what remains is $S$ itself, so that
\Weq{}{6}{S_0+S_1+S_2 = \left(1+\frac{2}{4^s}\right) S.}

On passing to the limit $s = 1$ we must put
\Weq{e-3-145-7}{7}{\frac{1}{4^s} = \frac14 - \frac{s-1}{2}\log2 \ldots,}
and \Go{\Here-e-3-145-3}{(3)} gives the formula valid for $s = 1$:
\Weq{e-3-145-8}{8}{S_0+S_1+S_2 = \frac32 S - \frac{\pi}{\beta}\log2.}

\NFolio{3}{550}Replacing $\alpha$ and $\beta$ in $S$ by $2\alpha$ and $2\beta$ has the same effect as replacing $y$ by $2y$: $S$ becomes $S_2$. Thus \Go{\Here-e-3-145-3}{(3)} gives
\Weq{e-3-145-9}{9}{\begin{aligned}
2\,S_2 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log 2\,\eta(2\omega_1)\,\eta(2\omega_2).
\end{aligned}}

Replacing $\alpha$, $\beta$ by $\frac12\alpha$, $\frac12\beta$ and multiplying by $4^{-s}$ has the same effect as replacing $x$ by $2x$, and gives $S_1$. So from \Go{\Here-e-3-145-3}{(3)}, taking \Go{\Here-e-3-145-7}{(7)} into account, we have
\Weq{e-3-145-10}{10}{\begin{aligned}
2\,S_1 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log \eta\left(\frac{\omega_1}{2}\right)\eta\left(\frac{\omega_2}{2}\right).
\end{aligned}}

Finally, if we replace $\alpha$, $\beta$ by $\frac12(\alpha+1)$, $\frac12\beta$, and then $2x-y$ by $x$, we find in the same way
\Weq{e-3-145-11}{11}{\begin{aligned}
2\,S_0 &= \frac{\pi}{(s-1)\beta} - \frac{2\pi\,\Gamma'(1)}{\beta} - \frac{\pi}{\beta}\log 4\beta^2\\
&\quad - \frac{2\pi}{\beta}\log \eta\left(\frac{1+\omega_1}{2}\right)\eta\left(\frac{-1+\omega_2}{2}\right),
\end{aligned}}
and hence, using the formulas [\Go{\Here-e-3-34-9}{\S~34, (9)}]
\[f(\omega) = e^{-\frac{\pi i}{24}}\frac{\eta\left(\frac{\omega+1}{2}\right)}{\eta(\omega)}
= e^{\frac{\pi i}{24}}\frac{\eta\left(\frac{\omega-1}{2}\right)}{\eta(\omega)},\]
\[\Tight f_1(\omega) = \frac{\eta\left(\frac{\omega}{2}\right)}{\eta(\omega)}, \qquad
f_2(\omega) = \sqrt{2}\,\frac{\eta(2\omega)}{\eta(\omega)},\]
and subtracting formulas \Go{\Here-e-3-145-9}{(9)}, \Go{\Here-e-3-145-10}{(10)}, \Go{\Here-e-3-145-11}{(11)} from \Go{\Here-e-3-145-3}{(3)}, we get
\[\begin{aligned}
S - 2\,S_0 &= \frac{2\pi}{\beta}\log f(\omega_1)\ f(\omega_2), \\
S - 2\,S_1 &= \frac{2\pi}{\beta}\log f_1(\omega_1)\ f_1(\omega_2), \\
S - 2\,S_2 &= \frac{2\pi}{\beta}\log f_2(\omega_1)\ f_2(\omega_2).
\end{aligned}\]
Adding these and using \Go{\Here-e-3-34-11}{\S~34, (11)}, we get relation \Go{\Here-e-3-145-8}{(8)} again.

\NFolio{3}{551}In the difference $2S_0 - S$ we now have exactly the same terms as in $S$, except that those in which $x+y$ is odd get the negative sign. We can thus also write
\Weq{e-3-145-12}{12}{\begin{aligned}
\frac{-2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{x+y}}{[(x-\alpha y)^2+\beta^2y^2]^s},\\
\frac{-2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{x}}{[(x-\alpha y)^2+\beta^2y^2]^s},\\
\frac{-2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \Lim\limits_{s=1} \sum \frac{(-1)^{y}}{[(x-\alpha y)^2+\beta^2y^2]^s},
\end{aligned}}
where $x, y$ take on \emph{all} pairs of integer values except $0,0$. By \Go{\Here-e-3-34-13}{\S~34, (13)}, \Go{\Here-e-3-34-14}{(14)}, these three formulas can be derived from one of them, for example by making the following replacements in the second:
\Weq{}{13}{\begin{array}{rcll}
\omega_1,\ \omega_2 & \text{by} & \omega_1+1, & \omega_2-1,\\
& \text{and by} & \dfrac{-1}{\omega_1}, & \dfrac{-1}{\omega_2},\\
\text{that is} &&&\\
\alpha,\ \beta & \text{by} & \alpha+1, & \beta,\\
& \text{and by} & \dfrac{-\alpha}{\alpha^2+\beta^2}, & \dfrac{\beta}{\alpha^2+\beta^2}\text{.}
\end{array}}

\WSec{3}{146}{A theorem on the convergence of series.}{A theorem on the convergence of series.}
If we were to interchange the signs Lim and $\sum$ in the expressions \Go{\Here-e-3-145-12}{(12), \S~145}, simply putting $s=1$ under the summation sign, the series would not be absolutely convergent. We must therefore see in what sense these formulas still hold.

To do so we shall first derive a general theorem on series that sharpens the theorem in Vol. II, \Go{\Here-s-2-191}{\S~196}, 3. Let
\Weq{}{1}{\mu_1 \leqq \mu_2 \leqq \mu_3 \leqq \mu_4 \ldots}
be a sequence of \emph{infinitely many} positive numbers, and let $Z(t)$ denote the number of them that are no greater than $t$. We require $Z(t)$ to have a finite value for every $t$, so that the $\mu_n$ grow without bound as $n$ increases. But we shall assume further that
\Weq{e-3-146-2}{2}{\frac{Z(t)}{t} = a + \frac{\theta}{\sqrt{t}},}
\NFolio{3}{552}where $a$ is a constant (independent of $t$) and $\theta$ is a function of $t$ that stays within finite bounds.

Let us assume first that the $\mu_n$ are all distinct. Then $Z(\mu_n) = n$, and \Go{\Here-e-3-146-2}{(2)} gives
\Weq{e-3-146-3}{3}{\frac{n}{\mu_n} = a + \frac{\theta}{\sqrt{\mu_n}};}
it follows that $n:\mu_n$ stays bounded, so, with a change in the meaning of $\theta$,
\[\frac{n}{\mu_n} = a + \frac{\theta}{\sqrt{n}},\]
or, by the binomial theorem, for any positive $s$,
\Weq{e-3-146-4}{4}{\frac{n^s}{\mu_n^s} = a^s\left(1 + \frac{\theta}{\sqrt{n}}\right),}
where all the quantities denoted by $\theta$ have finite values.

But these formulas still hold if some of the $\mu_n$ are equal. For suppose, for example (as in Vol. II, \Go{\Here-s-2-191}{\S~196}, 3), that
\[\mu_{m+1}, \mu_{m+2}, \ldots, \mu_{m+l} = \mu_n\]
are equal and that
\[m < n \leqq m+l.\]
Then
\[Z(\mu_n-0) = m, \qquad Z(\mu_n) = m+l,\]
\[\Tight \frac{Z(\mu_n-0)}{\mu_n} < \frac{n}{\mu_n} \leqq \frac{Z(\mu_n)}{\mu_n},\]
\[\Tight a + \frac{\theta'}{\sqrt{\mu_n}} < \frac{n}{\mu_n} < a + \frac{\theta}{\sqrt{\mu_n}},\]
from which \Go{\Here-e-3-146-3}{(3)} follows and \Go{\Here-e-3-146-4}{(4)} can be derived as above.

The theorem we want to prove is this:

\emph{Let $\varepsilon_1,\Br  \varepsilon_2,\Br  \varepsilon_3,\Br  \ldots$ be an infinite sequence of positive or negative, but finite, quantities, and let}
\Weq{e-3-146-5}{5}{\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_n = \gamma_n\sqrt{n},}
\emph{with the absolute value of $\gamma_n$ staying below a finite constant.}

\emph{Then}
\Weq{}{6}{\sigma = \frac{\varepsilon_1}{\mu_1^s} + \frac{\varepsilon_2}{\mu_2^s} + \frac{\varepsilon_3}{\mu_3^s} + \cdots}
\emph{converges and is a continuous function of $s$ as long as}
\[s > \tfrac{1}{2}\]
\emph{holds.}

\NFolio{3}{553}By \Go{\Here-e-3-146-4}{(4)} we need prove the theorem only for $\mu_n = n$, because the series $\sum\, \varepsilon_n\theta/n^{s+\frac{1}{2}}$ converges absolutely, and so, by familiar elementary theorems, has this property.

So let us put
\Weq{}{7}{\sigma = \frac{\varepsilon_1}{1^s} + \frac{\varepsilon_2}{2^s} + \frac{\varepsilon_3}{3^s} + \cdots,\Sic{3x807}}
and by \Go{\Here-e-3-146-5}{(5)} $\varepsilon_n = \gamma_n\sqrt{n} - \gamma_{n-1}\sqrt{n-1}$. Then
\Weq{e-3-146-8}{8}{\sigma = \varepsilon_1\left(\frac{1}{1^s} - \frac{1}{2^s}\right) + \gamma_2\sqrt{2}\left(\frac{1}{2^s} - \frac{1}{3^s}\right) + \gamma_3\sqrt{3}\left(\frac{1}{3^s} - \frac{1}{4^s}\right) + \cdots\Sic{3x808}}

Now since for an infinitely large $n$ we have
\[\sqrt{n}\left(\frac{1}{n^s} - \frac{1}{(n+1)^s}\right) = \frac{s}{n^{s+\frac{1}{2}}},\]
the series \Go{\Here-e-3-146-8}{(8)} converges absolutely as long as $s > \frac{1}{2}$, and by the same elementary theorems our assertion follows for this series too.

\WSec{3}{147}{Expansion of $f, f_1, f_2$.}{Expansion of f, f₁, f₂.}
The series \Go{\Here-e-3-145-12}{(12), \S~145}, now fall under this theorem. Consider, for example, the second, from which, as we have seen, the others can be derived, and take for $\mu_1, \mu_2, \mu_3, \ldots$ the values, arranged in order of magnitude, of the function
\Weq{e-3-147-1}{1}{(x-\alpha y)^2 + \beta^2y^2 = n.}

We take $xy$ as rectangular coordinates in the plane and lay two \emph{lattices} over the plane, taking the even integers for $x$ in one lattice and the odd integers in the other.

For the two kinds we write $Z^0(n), Z^1(n)$ for the numbers of lattice points that lie inside ellipse \Go{\Here-e-3-147-1}{(1)} or on its boundary, and for which, therefore, $\mu_n \leqq n$.

If we put
\[x = \xi\sqrt{n}, \qquad y = \eta\sqrt{n},\]
\Go{\Here-e-3-147-1}{(1)} becomes
\Weq{}{2}{(\xi-\alpha\eta)^2 + \beta^2\eta^2 = 1.}
The area of this ellipse is $\pi/\beta$, and by Vol. II, \Go{\Here-s-2-189}{\S~194}, 1, we have:
\Weq{e-3-147-3}{3}{\Folio{3}{554}\begin{aligned}
\frac{Z^0(t)}{t} &= \frac{\pi}{2\,\beta} + \frac{\gamma^0}{\sqrt{t}}, \\
\frac{Z^1(t)}{t} &= \frac{\pi}{2\,\beta} + \frac{\gamma^1}{\sqrt{t}},
\end{aligned}}
where $\gamma^0$ and $\gamma^1$ stay finite for $t=\infty$. The factor $\frac{1}{2}$ in $\pi/2\,\beta$ comes from the fact that the lattice cells here are rectangles of area 2. This is in agreement, then, with formula \Go{\Here-e-3-146-2}{(2) of \S~146}.

From \Go{\Here-e-3-147-3}{(3)} it follows that
\Weq{}{4}{Z^0(t) - Z^1(t) = \gamma\sqrt{t},}
where $\gamma$ likewise stays finite.

We can now write the sum in formula \Go{\Here-e-3-145-12}{(12), \S~145},
\[\sigma = \sum \frac{(-1)^x}{[(x-\alpha y)^2 + \beta^2 y^2]^s}\]
as
\[\sigma = \frac{\varepsilon_1}{\mu_1^s} + \frac{\varepsilon_2}{\mu_2^s} + \frac{\varepsilon_3}{\mu_3^s} + \cdots,\]
where $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, \dots{} take only the values $\pm 1$ and
\Weq{}{5}{\begin{aligned}
\varepsilon_1 + \varepsilon_2 + \varepsilon_3 + \cdots + \varepsilon_n &= Z^0(n) - Z^1(n), \\
&= \gamma \sqrt{n}.
\end{aligned}}
This meets the assumptions of our theorem in \Go{\Here-s-3-146}{\S~146}.

So $\sigma$ is a continuous function of $s$ for $s > \frac{1}{2}$, and in particular at $s=1$, and from \Go{\Here-e-3-145-12}{\S~145, (12)}, we get
\Weq{}{6}{\begin{aligned}
-\frac{2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \sum \frac{(-1)^{x+y}}{(x-\alpha y)^2 + \beta^2 y^2}, \\
-\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \sum \frac{(-1)^{x}}{(x-\alpha y)^2 + \beta^2 y^2}, \\
-\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \sum \frac{(-1)^{y}}{(x-\alpha y)^2 + \beta^2 y^2}.
\end{aligned}}

These formulas can also be written in another form. We introduce the notation
\Weq{e-3-147-7}{7}{\begin{aligned}
\sum \frac{1}{(x-\alpha y)^2 + \beta^2 y^2} &= S_{00} : x \text{ even}, \ y \text{ even}, \\
&= S_{01} : x \text{ even}, \ y \text{ odd}, \\
&= S_{10} : x \text{ odd}, \ y \text{ even}, \\
&= S_{11} : x \text{ odd}, \ y \text{ odd}.
\end{aligned}}
\NFolio{3}{555}Then
\Weq{}{8}{\begin{aligned}
\frac{2\pi}{\beta}\log f(\omega_1) f(\omega_2) &= -S_{00} + S_{10} + S_{01} - S_{11}, \\
\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= -S_{00} + S_{10} - S_{01} + S_{11}, \\
\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= -S_{00} - S_{10} + S_{01} + S_{11}.
\end{aligned}}
Adding gives
\[\frac{2\pi}{\beta}\log 2 = -3\,S_{00} + S_{10} + S_{01} + S_{11},\]
and if we use this to eliminate $S_{00}$, we get
\Weq{e-3-147-9}{9}{\begin{aligned}
\frac{2\pi}{\beta}\log f(\omega_1)\,f(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 + \tfrac{2}{3}S_{10} + \tfrac{2}{3}S_{01} - \tfrac{4}{3}S_{11}, \\
\frac{2\pi}{\beta}\log f_1(\omega_1)\,f_1(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 + \tfrac{2}{3}S_{10} - \tfrac{4}{3}S_{01} + \tfrac{2}{3}S_{11}, \\
\frac{2\pi}{\beta}\log f_2(\omega_1)\,f_2(\omega_2) &= \frac{2\pi}{3\,\beta}\log 2 - \tfrac{4}{3}S_{10} + \tfrac{2}{3}S_{01} + \tfrac{2}{3}S_{11}.
\end{aligned}}

These sums, however, are to be understood with the restriction
\[(x-\alpha y)^2 + \beta^2 y^2 < n\]
in all of them at once, and with $n$ then tending to infinity. Each sum $S$ on its own becomes infinite, but the combinations in these formulas have finite limits.

We also write $S'_{01}$, $S'_{10}$, $S'_{11}$ for the sums given by the same expressions as $S_{01}$, $S_{10}$, $S_{11}$ in \Go{\Here-e-3-147-7}{(7)}\Sic{3x809}, with the sole difference \emph{that $x$ and $y$ must have no common divisor.}

If we put
\[\begin{gathered}
S_{10} + S_{01} - 2\,S_{11} = T_n,\\
(x-\alpha y)^2 + \beta^2 y^2 < n,\\
\Lim\limits_{n=\infty} T_n = T
\end{gathered}\]
and denote by $T_n^{(p)}$ the sum formed from $T_n$ by removing all terms in which $x$ and $y$ are both divisible by the odd prime $p$, then
\[T_n^{(p)} = T_n - \frac{1}{p^2}\,T_{np^{-2}}\]
and, on passing to the limit $n=\infty$,
\[T^{(p)} = T\left(1 - \frac{1}{p^2}\right).\]

\NFolio{3}{556}If we do the same for all primes and put
\[S'_{10} + S'_{01} - 2\,S'_{11} = T',\]
it follows that
\[T' = T\,\prod\left(1 - \frac{1}{p^2}\right),\]
where the product $\prod$ extends over \emph{all odd primes} $p$. Now expanding in ascending powers of $p^{-2}$ gives
\[\begin{aligned}
\frac{1}{\prod(1-p^{-2})} &= 1 + \frac{1}{3^2} + \frac{1}{5^2} + \frac{1}{7^2} + \frac{1}{9^2} + \cdots,\\
&= \frac{\pi^2}{8},
\end{aligned}\]
and hence
\[T = \frac{\pi^2}{8}\,T'.\]
Treating the other two sums in the same way, we then get from \Go{\Here-e-3-147-9}{(9)}
\Weq{e-3-147-10}{10}{\begin{aligned}
\log f(\omega_1)\,f(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(S'_{10} + S'_{01} - 2\,S'_{11}\right), \\
\log f_1(\omega_1)\,f_1(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(S'_{10} - 2\,S'_{01} + S'_{11}\right), \\
\log f_2(\omega_1)\,f_2(\omega_2) &= \tfrac{1}{3}\log 2 + \frac{\beta\pi}{24}\left(-2\,S'_{10} + S'_{01} + S'_{11}\right).
\end{aligned}}

These formulas simplify considerably if we put $\alpha = 0$, and so
\[\omega_1 = \omega_2 = \omega = i\,\beta,\]
that is, if we take $\omega$ to be \emph{purely imaginary}. Then
\[S'_{10} = \sum \frac{1}{x^2 - \omega^2 y^2} \qquad \begin{array}{l}x \text{ odd}, \ y \text{ even},\\xy \text{ relatively prime}.\end{array}\]

If we set apart the term $x = \pm 1$, $y = 0$ and group the remaining terms four at a time, we get
\[S'_{10} = 2 + 4\sum \frac{1}{x^2 - \omega^2 y^2},\]
where $x$, $y$ run through \emph{positive values} only.

We do the same for the other sums. If we then put
\Weq{e-3-147-11}{11}{\Folio{3}{557}\begin{aligned}
\sum \frac{\omega}{y^2\omega^2 - x^2} &= S_1 \qquad x, y \text{ odd}, \\
&= S_2 \qquad x \text{ odd}, \ y \text{ even}, \\
&= S_3 \qquad x \text{ even}, \ y \text{ odd},
\end{aligned}}
with $n$, $y$ positive and relatively prime, it follows that
\[\begin{aligned}
\beta\,S'_{10} &= -2\,i\,\omega + 4\,i\,S_2,\\
\beta\,S'_{01} &= +\frac{2\,i}{\omega} + 4\,i\,S_3,\\
\beta\,S'_{11} &= 4\,i\,S_1,
\end{aligned}\]
so that from \Go{\Here-e-3-147-10}{(10)}, for purely imaginary $\omega$, we get
\Weq{e-3-147-12}{12}{\begin{aligned}
\log f(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(-\omega + \frac{1}{\omega} - 4\,S_1 + 2\,S_2 + 2\,S_3\right), \\
\log f_1(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(-\omega - \frac{2}{\omega} + 2\,S_1 + 2\,S_2 - 4\,S_3\right), \\
\log f_2(\omega) &= \tfrac{1}{3}\log\sqrt{2} + \frac{\pi i}{24}\left(2\,\omega + \frac{1}{\omega} + 2\,S_1 - 4\,S_2 + 2\,S_3\right).
\end{aligned}}

\WSec{3}{148}{Elementary derivation of the expansions.}{Elementary derivation of the expansions.}
We can also arrive at the preceding expansions in the following way. By a familiar formula of analysis we have
\Weq{}{1}{\sum\limits_{1,\,\infty}^{x} \frac{\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} + \frac{\pi i}{2\,y}\,\frac{q^{2y}+1}{q^{2y}-1},}
if $q = e^{\pi i \omega}$\footnote{From the expansion:
\[\cotg z = \frac{1}{z} + \frac{2\,z}{z^2-\pi^2} + \frac{2\,z}{z^2-4\pi^2} + \frac{2\,z}{z^2-9\pi^2} + \cdots\]}. Now expanding in powers of $q$ gives
\Weq{e-3-148-2}{2}{\sum\limits_{1,\,\infty}^{x} \frac{\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} - \frac{\pi i}{y}\left(\frac{1}{2} + \sum\limits_{1,\,\infty}^{n} q^{2ny}\right).}
If we replace $y$ here by $\tfrac{1}{2}y$, we get
\Weq{e-3-148-3}{3}{\sum\limits_{1,\,\infty}^{x} \frac{2\,\omega}{\omega^2 y^2 - 4x^2} = -\frac{1}{\omega y^2} - \frac{\pi i}{y}\left(\frac{1}{2} + \sum\limits_{1,\,\infty} q^{ny}\right),}
and subtracting \Go{\Here-e-3-148-2}{(2)} from \Go{\Here-e-3-148-3}{(3)} gives
\Weq{}{4}{\sum \frac{(-1)^x\,\omega}{\omega^2 y^2 - x^2} = -\frac{1}{2\,\omega y^2} - \frac{\pi i}{y}\sum\limits_{1,\,\infty}^{x} q^{(2n-1)y}.\Sic{3x810}}

\NFolio{3}{558}If we sum these formulas again, this time over $y$ from $1$ to $\infty$, and use the formulas, some already known and some following from \Go{\Here-e-3-24-11}{\S~24, (11)},
\[\sum\limits^{y}\frac{1}{y^2}=\frac{\pi^2}{6},\quad
\sum\limits^{y}\frac{(-1)^y}{y^2}=-\frac{\pi^2}{12},\quad
\sum\frac{(-1)^y}{y}=-\log 2,\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{q^{(2n-1)y}}{y}
=-\log\prod(1-q^{2n-1})=-\log f_1(\omega)-\frac{\pi i\omega}{24},\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{(-1)^y q^{2ny}}{y}
=-\log\prod(1+q^{2n})=-\log f_2(\omega)+\frac{\pi i\omega}{12}+\tfrac{1}{2}\log 2,
\Sic{3x812}\]
\[\Tight \sum\limits^{n}\sum\limits^{y}\frac{(-1)^y q^{(2n-1)y}}{y}
=-\log\prod(1+q^{2n-1})=-\log f(\omega)-\frac{\pi i\omega}{24},\]
we get
\Weq{e-3-148-5}{5}{\begin{aligned}
\sum\limits_{1,\,\infty}^{y}\sum\limits_{1,\,\infty}^{x}\frac{(-1)^{x+y}\omega}{\omega^2y^2-x^2}
&=\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}+\pi i\log f(\omega),\\[4pt]
\sum\limits^{y}\sum\limits^{x}\frac{(-1)^x\omega}{\omega^2y^2-x^2}
&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}+\pi i\log f_1(\omega),\\[4pt]
\sum\limits^{y}\sum\limits^{x}\frac{(-1)^y\omega}{\omega^2y^2-x^2}
&=\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}+\pi i\log f_2(\omega)\,.
\end{aligned}}

The double sums on the left of these formulas are to be understood as summing first over $x$ and then over $y$. But we can also sum by taking
\Weq{e-3-148-6}{6}{0<x<m,\quad 0<y<n,\quad n=\infty\,,\quad \frac{m}{n}=\infty}
and then letting $m$ and $n$ tend to infinity so that $m:n$ tends to infinity. There are several ways to show that the two give the same result, for example by comparing the sums with integrals.

So if we put, as in \Go{\Here-e-3-147-11}{\S~147, (11)}, with $x$, $y$ subject to condition \Go{\Here-e-3-148-6}{(6)},
\[\begin{aligned}
\sum\limits^{x,y}\frac{\omega}{\omega^2y^2-x^2}&=S_0 & x,\,y&\ \text{even,}\\
&=S_1 & x,\,y&\ \text{odd,}\\
&=S_2 & x\ \text{odd,}\ y&\ \text{even,}\\
&=S_3 & x\ \text{even,}\ y&\ \text{odd},
\end{aligned}\]
then \Go{\Here-e-3-148-5}{(5)} gives:
\[\Folio{3}{559}\begin{aligned}
S_0+S_1-S_2-S_3&=\phantom{-}\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}+\pi i\log f(\omega),\\[4pt]
S_0-S_1-S_2+S_3&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}+\pi i\log f_1(\omega),\\[4pt]
S_0-S_1+S_2-S_3&=\phantom{-}\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}+\pi i\log f_2(\omega).
\end{aligned}\]
Adding gives
\[3S_0-S_1-S_2-S_3=\pi i\log\sqrt{2},\]
and if we use this to eliminate $S_0$, we get
\[\begin{aligned}
\tfrac{4}{3}S_1-\tfrac{2}{3}S_2-\tfrac{2}{3}S_3&=\phantom{-}\frac{\pi^2}{24\omega}-\frac{\pi^2\omega}{24}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f(\omega),\\[4pt]
-\tfrac{2}{3}S_1-\tfrac{2}{3}S_2+\tfrac{4}{3}S_3&=-\frac{\pi^2}{12\omega}-\frac{\pi^2\omega}{24}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f_1(\omega),\\[4pt]
-\tfrac{2}{3}S_1+\tfrac{4}{3}S_2-\tfrac{2}{3}S_3&=\phantom{-}\frac{\pi^2}{24\omega}+\frac{\pi^2\omega}{12}-\frac{\pi i}{3}\log\sqrt{2}+\pi i\log f_2(\omega).
\end{aligned}\]

We can now pass from the sums $S$ to the $S'$ in which $x$, $y$ are relatively prime, just as we did before, and find
\Weq{}{7}{\begin{aligned}
\log f(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(-\omega+\frac{1}{\omega}-4S_1'+2S_2'+2S_3'\Bigr),\\
\log f_1(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(-\omega-\frac{2}{\omega}+2S_1'+2S_2'-4S_3'\Bigr),\\
\log f_2(\omega)&=\tfrac{1}{3}\log\sqrt{2}+\frac{\pi i}{24}\Bigl(2\omega+\frac1\omega+2S_1'-4S_2'+2S_3'\Bigr).
\end{aligned}\Sic{3x813}}

These formulas agree in form with \Go{\Here-e-3-147-12}{\S~147, (12)}, which is striking, since the limit is taken differently in the two cases.

\WSec{3}{149}{Expansions for the function $\log\eta(\omega)$.}{Expansions for the function log η(ω).}
Consider the sum
\Weq{e-3-149-1}{1}{U=\sum\limits^{x,y}\frac{1}{(x+\omega y)^{2s}},}
taken over all $x$, $y$ except the combination $0$, $0$.

Separating out the terms with $y=0$, we can write it as
\Weq{e-3-149-2}{2}{U=2\sum\limits_{1,\,\infty}^{x}\frac{1}{x^{2s}}+2\sum\limits_{1,\,\infty}^{y}\sum\limits_{-\infty,\,\infty}^{x}\frac{1}{(x+\omega y)^{2s}}.}
Next we have
\[\Folio{3}{560}\begin{aligned}
\frac{\Gamma(2s)}{[-2\pi i(x+\omega y)]^{2s}} &= \int_0^\infty e^{2\pi i(x+y\omega)\xi}\xi^{2s-1}\,d\xi,\\
&= \int_0^1 e^{2\pi i x\xi}\sum\limits_{0,\,\infty}^{n} e^{2\pi i y\omega(\xi+n)}(\xi+n)^{2s-1}\,d\xi.
\end{aligned}\]

Now summing over $x$ and applying the Fourier series
\[\sum\limits^{x} \int_0^1 e^{2\pi i x\xi} f(\xi)\,d\xi = \tfrac{1}{2}[f(0)+f(1)]\]
gives
\[\frac{\Gamma(2s)}{(-2\pi i)^{2s}} \sum\limits_{-\infty,\,\infty}^{x} \frac{1}{(x+\omega y)^{2s}} = \sum\limits_{1,\,\infty}^{n} e^{2\pi i y\omega n}\,n^{2s-1},\]
and summing over $y$ gives
\[\begin{aligned}
\frac{\Gamma(2s)}{(-2\pi i)^{2s}} \sum\limits_{1,\,\infty}^{y} \sum\limits_{-\infty,\,\infty}^{x} \frac{1}{(x+\omega y)^{2s}} &= \sum\limits_{1,\,\infty}^{n} \frac{e^{2\pi i\omega n}}{1-e^{2\pi i\omega n}}\,n^{2s-1}\\
&= -\frac{1}{2\pi i}\sum\limits_{1,\,\infty}^{n} \frac{d\log(1-e^{2\pi i\omega n})}{d\omega}\,n^{2s-2}.
\end{aligned}\]

Taking the limit and using the definition of the function $\eta(\omega)$ [\Go{\Here-e-3-24-8}{\S~24, (8)}], we get
\[\Lim\limits_{s=1}\sum\limits_{1,\,\infty}^{y} \sum\limits^{x} \frac{1}{(x+\omega y)^{2s}} = -2\pi i\,\frac{d\log\eta(\omega)}{d\omega} - \frac{\pi^2}{6}.\]

Further,
\[\Lim\sum \frac{1}{x^{2s}} = \frac{\pi^2}{6},\]
so that \Go{\Here-e-3-149-1}{(1)} and \Go{\Here-e-3-149-2}{(2)} give
\Weq{}{3}{\Lim\limits_{s=1}\sum\limits^{x,y} \frac{1}{(x+\omega y)^{2s}} = -4\pi i\,\frac{d\log\eta(\omega)}{d\omega}}
[to be summed as indicated for \Go{\Here-e-3-149-1}{(1)}]. If we were to take the limit here under the summation sign, we would get
\Weq{e-3-149-4}{4}{-4\pi i\,\frac{d\log\eta(\omega)}{d\omega} = \sum\limits^{x,y} \frac{1}{(x+\omega y)^2};}
but then the sum would be only conditionally convergent, and we would have to specify exactly how the limit was to be taken. We would have to choose a closed curve in the $xy$-plane enclosing the points $x, y$, and then move that curve out to infinity. The value of the sum will depend on the shape of the curve. Perhaps the ellipse $|x+\omega y| = n$ is the one to use. On its own, formula \Go{\Here-e-3-149-4}{(4)} has no meaning.

\UnitStart{c-3-23}{3}{Chapter 23. The division field.}{Volume III, Chapter 23}
\NextFolio{3}{561}\BookHead{Fourth Book.}{Class fields.}
\NextFolio{3}{563}\ChapterHead{Twenty-third Chapter.}{The division field.}
\WSec{3}{150}{The homogeneous Weierstrass functions.}{The homogeneous Weierstrass functions.}
In \Go{\Here-s-3-114}{\S~114} we began with the question of when a doubly periodic function $\varphi(u)$ with periods $\omega_1, \omega_2$ admits a multiplication $\varphi(\mu u)$, that is, under what conditions $\mu\omega_1, \mu\omega_2$ can be expressed linearly with integer coefficients in terms of $\omega_1, \omega_2$. We found that with variable $\omega_1, \omega_2$ this is possible only when $\mu$ is a rational integer, and that only when
\Weq{e-3-150-1}{1}{\omega = \frac{\omega_2}{\omega_1}}
is an imaginary quadratic irrational number can $\mu$ also be a complex number in the same field as $\omega$. The task now is to look a little more closely at the formulas of complex multiplication that follow from this assumption.

We shall first investigate complex multiplication of the Weierstrass elliptic function $\wp(u)$, since it is simpler in form, but we shall then have to consider complex multiplication of the Jacobi elliptic functions as well.

In \Go{\Here-e-3-37-8}{\S~37, (8)}, and \Go{\Here-e-3-46-13}{\S~46, (13)}, we derived the homogeneity formulas for the functions $\sigma(u)$, $\wp(u)$ and the invariants $g_2, g_3, 16\,G = g_2^3 - 27\,g_3^2$, which we collect here once again:
\Weq{}{2}{\begin{aligned}
\sigma(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda\ \sigma(u, \omega_1, \omega_2), \\
\wp(\lambda u, \lambda\omega_1, \lambda\omega_2) &= \lambda^{-2}\, \wp(u, \omega_1, \omega_2), \\
g_2(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-4}\, g_2(\omega_1, \omega_2), \\
g_3(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-6}\, g_3(\omega_1, \omega_2), \\
G(\lambda\omega_1, \lambda\omega_2) &= \lambda^{-12}\, G(\omega_1, \omega_2).
\end{aligned}}
\NFolio{3}{564}The functions in \Go{\Here-e-3-46-12}{\S~46, (12)}, \Go{\Here-e-3-46-15}{(15)}, \Go{\Here-e-3-46-16}{(16)},
\Weq{e-3-150-3}{3}{\begin{aligned}
\frac{4\cdot 27\,g_2^3}{G} &= j(\omega), \\
\frac{4\cdot 27\cdot 27\,g_3^2}{G} &= j(\omega) - 27\cdot 64, \\
\omega_1^{12}\,G &= 2^8\,\pi^{12}\,\eta(\omega)^{24},
\end{aligned}}
depend on the ratio \Go{\Here-e-3-150-1}{(1)}.

In \Go{\Here-e-3-54-4}{\S~54, (4)}, \Go{\Here-e-3-54-5}{(5)}, we also defined the single-valued functions of $\omega$:
\Weq{}{4}{\begin{aligned}
\gamma_2(\omega) &= \sqrt[3]{j(\omega)} = \frac{f(\omega)^{24} - 16}{f(\omega)^8}, \\
\gamma_3(\omega) &= \sqrt{j(\omega) - 27\cdot 64} = \frac{[f(\omega)^{24} + 8]\,[f_1(\omega)^8 - f_2(\omega)^8]}{f(\omega)^8}
\end{aligned}}

We see from the last equation in \Go{\Here-e-3-150-3}{(3)} [for example, from the expansion of $\eta(\omega)$, \Go{\Here-e-3-24-8}{\S~24, (8)}] that $G$ cannot vanish as long as $\omega$ has positive imaginary part, and so $g_2, g_3$ cannot both vanish at once.

From the series expansions of \Go{\Here-s-3-56}{\S~56} we have
\Weq{e-3-150-5}{5}{\begin{aligned}
\sigma(u) &= \sum\limits^{m,n} a_{m,n}\left(\tfrac{1}{2}g_2\right)^m (2g_3)^n \frac{u^{2\nu+1}}{(2\nu+1)!}, \\
\nu &= 2m + 3n,
\end{aligned}}
in which the rational coefficients $a_{m,n}$ can have only powers of 3 in their denominators (according to Schwarz-Weierstrass they are integers, but that does not matter here).

Likewise,
\Weq{e-3-150-6}{6}{\wp(u) = \sum b_{m,n}\left(\tfrac{1}{2}g_2\right)^m (2g_3)^n \frac{u^{2\nu-2}}{(2\nu+1)!},}
with rational coefficients $b_{m,n}$. To get functions of two variables, we make the following substitution:

If neither of the two invariants $g_2, g_3$ vanishes, we put
\Weq{e-3-150-7}{7}{u = \sqrt{\frac{g_2 g_3}{G}}\, w,}
so that
\[g_2^m g_3^n u^{2\nu+1} = \left(\frac{g_2^3}{G}\right)^{m+n} \left(\frac{g_3^2}{G}\right)^{m+2n} \sqrt{\frac{g_2 g_3}{G}}\, w^{2\nu+1},
\Sic{3x816}\]
and \Go{\Here-e-3-150-5}{(5)} then gives
\Weq{e-3-150-8}{8}{\sqrt{\frac{G}{g_2 g_3}}\, \sigma(u) = \sum A_{m,n}\, j^{m+n} (j - 27\cdot 64)^{m+2n} \frac{w^{2\nu+1}}{(2\nu+1)!},}
\NFolio{3}{565}where the $A_{m,n}$ are rational numbers that can have only powers of 2 and of 3 in their denominators.

In the same way the series expansion \Go{\Here-e-3-150-6}{(6)} gives for the $\wp$-function
\Weq{e-3-150-9}{9}{\frac{g_2 g_3}{G}\, \wp(u) = \sum\limits^{m,n} B_{m,n}\, j^{m+n} (j - 27\cdot 64)^{m+2n} \frac{w^{2\nu-2}}{(2\nu+1)!},}
where the $B_{m,n}$ are rational numerical coefficients. The first few cases make it likely that they too have only powers of 2 and 3 in their denominators, but that does not concern us now.

If $g_2$ or $g_3$ is zero, substitution \Go{\Here-e-3-150-7}{(7)} cannot be used. If first
\[g_3 = 0,\]
the terms in which $n$ is positive drop out of the series for $\sigma(u)$ and $\wp(u)$. Then
\[\sigma(u) = \sum a_{m,0}\, g_2^m\, \frac{u^{4m+1}}{(4m+1)!},\]
\[\Tight \wp(u) = \sum b_{m,0}\, g_2^m\, \frac{u^{4m-2}}{(4m+1)!}.
\Sic{3x817}\]

We then put
\Weq{e-3-150-10}{10}{u = g_2^{-\frac{1}{4}}\, w}
and get
\Weq{e-3-150-11}{11}{\begin{aligned}
g_2^{\frac{1}{4}}\, \sigma(u) &= \sum\limits^{m} A_m\, \frac{w^{4m+1}}{(4m+1)!}, \\
g_2^{-\frac{1}{2}}\, \wp(u) &= \sum\limits^{m} B_m\, \frac{w^{4m-2}}{(4m+1)!},
\end{aligned}}
where $A_m, B_m$ are again rational numbers.

Finally, if
\[g_2 = 0,\]
we put
\Weq{e-3-150-12}{12}{u = g_3^{-\frac{1}{6}}\, w,}
and get
\Weq{e-3-150-13}{13}{\begin{aligned}
g_3^{\frac{1}{6}}\, \sigma(u) &= \sum\limits^{n} A_n\, \frac{w^{6n+1}}{(6n+1)!}, \\
g_3^{-\frac{1}{3}}\, \wp(u) &= \sum\limits^{n} B_n\, \frac{w^{6n-2}}{(6n+1)!}.
\end{aligned}}

In the expansions \Go{\Here-e-3-150-8}{(8)}, \Go{\Here-e-3-150-9}{(9)}, \Go{\Here-e-3-150-11}{(11)}, \Go{\Here-e-3-150-13}{(13)} we have
\Weq{}{14}{A_{00} = 1, \quad B_{00} = 1, \quad A_0 = 1, \quad B_0 = 1.}

\NextFolio{3}{566}\WSec{3}{151}{The complex multiplication of the function $\wp(u)$.}{The complex multiplication of the function ℘(u).}
We now assume that the periods $\omega_1$, $\omega_2$ of the function $\wp(u)$ satisfy a quadratic equation
\Weq{e-3-151-1}{1}{A\omega_2^2 + B\omega_2\omega_1 + C\omega_1^2 = 0,}
in which $A$, $B$, $C$ are rational integers with no common divisor. Let $A$ be positive, and let the discriminant of the quadratic form $(A, B, C)$,
\Weq{}{2}{B^2 - 4AC = \Delta,}
be a \emph{negative fundamental discriminant}, that is, let $\Delta$ contain no square factor that can be removed to leave a discriminant (\Go{\Here-s-3-84}{\S~84}).

If we put
\Weq{}{3}{\omega = \dfrac{\omega_2}{\omega_1},}
then \Go{\Here-e-3-151-1}{(1)} gives
\Weq{e-3-151-4}{4}{2A\omega = -B + \sqrt{\Delta},}
and if we choose $\sqrt{\Delta}$ with positive imaginary part, $\omega$ has positive imaginary part and can serve as the modulus of a $\vartheta$-function. $\Delta$ is the fundamental number of an imaginary quadratic field, which we denote by $\Omega$\footnote{The assumption that $\Delta$ is a fundamental discriminant is made here for simplicity. I did not make it in my paper ``Über Zahlgruppen in algebraischen Körpern'' (Mathematische Annalen, vol. L). Without it we get more general fields, belonging to the orders, as in \Go{\Here-s-3-124}{\S~124}.}.

The singular invariant $j(\omega)$ determines the class field $\mathfrak{K}(\Delta)$, whose relative degree over $\Omega$ equals the class number of discriminant $\Delta$. The integers of the quadratic field $\Omega = \mathfrak{R}(\sqrt{\Delta})$ have the form
\Weq{e-3-151-5}{5}{\mu = \dfrac{x + y\sqrt{\Delta}}{2},}
where $x$ and $y$ are rational integers satisfying the condition
\[x \equiv By \pmod{2}.\]
For the number $\mu$ defined by \Go{\Here-e-3-151-5}{(5)} we determine four rational integers $a$, $b$, $c$, $\partial$:
\Weq{e-3-151-6}{6}{\begin{aligned} a &= \dfrac{x+By}{2}, & b &= Ay, \\ c &= -Cy, & \partial &= \dfrac{x-By}{2}, \end{aligned}}
\NFolio{3}{567}so that
\Weq{}{7}{a\partial - bc = \dfrac{x^2 - \Delta y^2}{4} = \mu\mu' = m,}
where
\Weq{}{8}{\mu' = \dfrac{x - y\sqrt{\Delta}}{2}}
is the conjugate of $\mu$ in the field $\Omega$.

Taking $y$ to be nonzero, we get from \Go{\Here-e-3-151-1}{(1)}, by multiplying by $y$,
\[b\omega_2^2 + (a-\partial)\omega_2\omega_1 - c\omega_1^2 = 0,\]
which can also be written as
\[(a\omega_1 + b\omega_2)\omega_2 = (c\omega_1 + \partial\omega_2)\omega_1\]
or
\Weq{}{9}{\omega = \dfrac{c + \partial\omega}{a + b\omega}.}

By \Go{\Here-e-3-151-4}{(4)} and \Go{\Here-e-3-151-5}{(5)}, \Go{\Here-e-3-151-6}{(6)} gives
\Weq{}{10}{\begin{aligned} a + b\omega &= \dfrac{x + (2A\omega+B)y}{2} = \mu, \\ c + \partial\omega &= \mu\omega, \end{aligned}}
or in homogeneous form
\Weq{e-3-151-11}{11}{\begin{aligned} \mu\omega_1 &= a\omega_1 + b\omega_2, \\ \mu\omega_2 &= c\omega_1 + \partial\omega_2, \end{aligned}}
and solving these linear equations gives
\Weq{}{12}{\begin{aligned} \mu'\omega_1 &= \phantom{-}\partial\omega_1 - b\omega_2, \\ \mu'\omega_2 &= -c\omega_1 + a\omega_2. \end{aligned}}

It follows that $\wp(\mu u)$ is a doubly periodic function with periods $\omega_1$, $\omega_2$, and since it is also an even function of $u$, it can be expressed rationally in terms of $\wp(u)$ (\Go{\Here-s-3-21}{\S~21}). So if $R$ and $P$ denote integral rational functions of $\wp(u)$ with no common divisor, then
\Weq{}{13}{\wp(\mu u) = \dfrac{R}{P}.}

Since the quotient $\wp(\mu u):\wp(u)$ stays finite at $u=0$, that is, at $\wp(u)=\infty$, the degree of $R$ is one greater than the degree of the denominator.

\NextFolio{3}{568}\WSec{3}{152}{The poles of the function $\wp(\mu u)$.}{The poles of the function ℘(μ u).}
To find the degrees of the functions $R$ and $P$, we must count the zeros of $P$, that is, the poles of $\wp(\mu u)$ that are not also poles of $\wp(u)$. Now $\wp(\mu u):\wp(u)$ becomes infinite if and only if
\Weq{}{1}{u = \dfrac{h_1\omega_1 + h_2\omega_2}{\mu},}
with $h_1$, $h_2$ integers and $h_1\omega_1 + h_2\omega_2$, but not $(h_1\omega_1+h_2\omega_2):\mu$, a period. So if we put
\Weq{}{2}{\wp(\mu u) = \dfrac{R_\mu[\wp(u)]}{P_\mu[\wp(u)]},}
and denote the roots of $P_\mu(x)$ by $g$, then
\Weq{e-3-152-3}{3}{g = \wp\left(\dfrac{h_1\omega_1+h_2\omega_2}{\mu}\right).}

The number $g$ does not change if $h_1$ and $h_2$ are changed by multiples of $m=\mu\mu'$, because by \Go{\Here-e-3-151-11}{(11), \S~151}, this changes the argument of the $\wp$-functions by a period.

Since the functions $\wp(u)$ and $\wp(\mu u)$ do not change when we subject the periods $\omega_1$, $\omega_2$ to a linear transformation of determinant 1, there is no loss of generality in assuming that $A$ is relatively prime to $m$. By the periodicity of $\wp(u)$ we can therefore also write
\[g = \wp\left(\dfrac{h_1\omega_1+h_2 A\omega_2}{\mu}\right).\]

By the homogeneity of $\wp(u)$ we can now put $\omega_1=1$, $\omega_2=\omega$, and by \Go{\Here-e-3-151-4}{\S~151, (4)}, we get
\[A\omega = \dfrac{-B+\sqrt{\Delta}}{2},\]
so that
\Weq{e-3-152-4}{4}{h_1\omega_1 + h_2 A\omega_2 = h_1 + h_2\left(\dfrac{-B+\sqrt{\Delta}}{2}\right).}
If, then, we put
\[h_1 + h_2\dfrac{-B+\sqrt{\Delta}}{2} = \nu,\]
\Go{\Here-e-3-152-3}{(3)} gives
\Weq{}{5}{g = \wp\left(\dfrac{\nu}{\mu}\right),}
\NFolio{3}{569}where $\nu$, like $\mu$, is an integer of the field $\Omega$ \emph{not divisible by $\mu$}.

If this condition is met, $g$ is a root of $P_\mu(x)$. But since $\wp(\mu u)$ has a pole of order two in the $u$-plane at $u\equiv 0\ (\mathrm{modd}.\ \omega_1,\omega_2)$, $P_\mu(x)$ is divisible by $(x-g)^2$ unless
\[\wp(u) - g\]
itself vanishes to order two at $u=\nu:\mu$. By \Go{\Here-e-3-46-18}{\S~46, (18)}, this occurs when
\[\wp'\left(\dfrac{\nu}{\mu}\right) = 0,\]
that is, when $\nu:\mu$ is a half-period, and hence when
\Weq{e-3-152-6}{6}{g = e_1, e_2, e_3.}

1. \emph{By \Go{\Here-e-3-152-4}{(4)}, when we put $\omega_1=1$, $\omega_2=\omega$, every integer of the field $\Omega$ is a period of $\wp(u)$. The converse does not hold; but since $A\omega$ is an integer in $\Omega$, multiplying any period by $A$ must turn it into an integer.}

It follows that two values
\[g = \wp\left(\dfrac{\nu}{\mu}\right), \qquad g' = \wp\left(\dfrac{\nu'}{\mu}\right)\]
are equal if and only if
\[\nu \equiv \pm \nu' \pmod{\mu}.\]
For if $g=g'$, then one of
\[\dfrac{\nu+\nu'}{\mu} \quad \text{or} \quad \dfrac{\nu-\nu'}{\mu}\]
must become an integer on multiplication by $A$. But $A$ is relatively prime to $\mu$, so one of these two numbers must itself be an integer. Now the number of incongruent values of $\nu$ is equal to $N(\mu) = m$ (Vol. II, \Go{\Here-s-2-148}{\S~165}).

So if $\nu$ runs through a complete system of residues modulo $\mu$, excluding zero, we get each value of $g$ twice except when
\Weq{e-3-152-7}{7}{2\nu \equiv 0 \pmod{\mu},}
in which case $\wp\left(\dfrac{\nu}{\mu}\right)$ is one of the values $e$. It follows that:
\Weq{}{8}{\Folio{3}{570}P_\mu(x) = \prod\left[x - \wp\left(\frac{\nu}{\mu}\right)\right],}
and $P_\mu(x)$ has degree $m - 1$.

In the product $P_\mu(x)$ each factor $x - g$ occurs twice, except when $g$ equals one of the $e$, that is, when congruence \Go{\Here-e-3-152-7}{(7)} can be satisfied by a nonzero $\nu$.

1) If $\mu$ is relatively prime to 2, that is, if $m$ is \emph{odd}, congruence \Go{\Here-e-3-152-7}{(7)} has only the root $\nu = 0$. Then $P_\mu(x)$ is a square, and if $S(x)$ is a function of degree $\frac{1}{2}(m - 1)$,
\Weq{e-3-152-9}{9}{P_\mu(x) = S^2, \quad m \equiv 1 \pmod{2}.}
If $\mu$ has a divisor in common with 2, we must distinguish three cases.

2) If $\mu$ is divisible by 2, then to satisfy congruence \Go{\Here-e-3-152-7}{(7)} $\nu$ must be a multiple of $\frac{1}{2}\mu$. Since there are three nonzero numbers in $\Omega$ incongruent modulo 2, \Go{\Here-e-3-152-7}{(7)} has three roots. Thus the three values $e_1, e_2, e_3$ occur among the $g$, and we have
\Weq{}{10}{P_\mu(x) = \wp'(u)^2 S^2, \quad m \equiv 0 \pmod{2},}
where $S$ is an integral function of degree $\frac{1}{2}m - 2$.

3) If 2 factors in the field $\Omega$ into two prime ideals (equal or distinct), that is, if $\Delta \equiv 0 \pmod{4}$ or $\equiv 1 \pmod{8}$, then $\mu$ can be divisible by one of these prime factors without being divisible by 2. Then congruence \Go{\Here-e-3-152-7}{(7)} has only one nonzero root, and of the three numbers \Go{\Here-e-3-152-6}{(6)} only one, say $e$, occurs among the numbers $g$. In this case
\Weq{e-3-152-11}{11}{P_\mu(x) = [\wp(u) - e]\, S^2,\Sic{3x818}}
where $S$ is a function of degree $\frac{1}{2}m - 1$.

For the two special cases $g_3 = 0$ and $g_2 = 0$ we should add the following.

4) If $g_3 = 0$, then $\Delta = -4$, $j(\omega) = 27\cdot64$\Sic{3x819}, and from the differential equation \Go{\Here-e-3-46-18}{\S~46, (18)}, we get
\[\wp'(u)^2 = 4\wp(u)^3 - g_2 \wp(u).\]
This equation, with the initial term of the expansion, uniquely determines the $\wp$-function.

\NFolio{3}{571}If we then replace $u$ by $iu$, we get
\[-[\wp'(iu)]^2 = 4\wp^3(iu) - g_2 \wp(iu)\]
and hence
\Weq{}{12}{\wp(iu) = -\wp(u).}

The quantities $g$ thus come in opposite pairs; one of the three quantities $e_1, e_2, e_3$ is zero and the other two are likewise opposites. It follows that in formulas \Go{\Here-e-3-152-9}{(9)} to \Go{\Here-e-3-152-11}{(11)} \emph{the function $S$ in this case can contain only even powers of $\wp(u)$.}

5) If $g_2 = 0$, then $\Delta = -3$, $j(\omega) = 0$\Sic{3x820}, and if $\varrho$ denotes an imaginary cube root of unity, we have
\Weq{e-3-152-13}{13}{\wp(u) = \varrho\, \wp(\varrho^2 u) = \varrho^2\, \wp(\varrho u),}
and the roots $g$ of $S$ fall into triples as follows:
\Weq{}{14}{g, \quad \varrho g, \quad \varrho^2 g.}

Of these three values two are equal only if all three vanish. But \Go{\Here-e-3-152-13}{(13)} shows that this happens when $u$ is congruent to one of the values $\pm 1 : \sqrt{-3}$. For when $\Delta = -3$, $1, \varrho, \varrho^2$ are periods of $\wp(u)$, and since
\[\frac{\varrho - \varrho^2}{\sqrt{-3}} = 1,\]
by \Go{\Here-e-3-152-13}{(13)} we have
\[\wp\left(\frac{\varrho}{\sqrt{-3}}\right) = \wp\left(\frac{\varrho^2}{\sqrt{-3}}\right) = 0.\]
Thus the value zero occurs among the $g$ if and only if $m$ is divisible by 3.

It follows that:

If $\Delta = -3$ and $m \equiv 0 \pmod{3}$, then $S : \wp(u)$ is a rational function of $\wp(u)^3$.

If $\Delta = -3$ and $m \equiv 1 \pmod{3}$, then $S$ itself is a rational function of $\wp(u)^3$.

[Since $m$ must have the form $\frac{1}{4}(x^2 + 3y^2)$, $m$ cannot be $\equiv -1 \pmod{3}$ here.]

\WSec{3}{153}{The function $\tau(u)$.}{The function τ(u).}
Following \Go{\Here-e-3-150-6}{\S~150, (6)}, \Go{\Here-e-3-150-8}{(8)}, \Go{\Here-e-3-150-9}{(9)}, \Go{\Here-e-3-150-10}{(10)}, \Go{\Here-e-3-150-12}{(12)}, \Go{\Here-e-3-150-13}{(13)}, we now introduce a function $\tau = \tau(u)$ that depends on just two arguments $w, \omega$, by putting:
\Weq{e-3-153-1}{1}{\Folio{3}{572}\begin{aligned}
&\text{a)} \quad \tau(u) = \frac{g_2 g_3}{G} \wp(u), \quad \text{in general,} \\
&\text{b)} \quad \phantom{\tau(u)} = \frac{\wp(u)^2}{g_2}, \quad \text{if } g_3 = 0, \\
&\text{c)} \quad \phantom{\tau(u)} = \frac{\wp(u)^3}{g_3}, \quad \text{if } g_2 = 0.
\end{aligned}}

And if $\mu$ is an integer of the field $\Omega$ as above, we can put in all three cases
\Weq{e-3-153-2}{2}{\tau(\mu u) = \frac{\Psi(\tau)}{\Phi(\tau)},}
where $\Psi, \Phi$ are integral functions\Sic{3x821} of $\tau$ which, apart from constant factors, in case \Go{\Here-e-3-153-1}{(1)} a) agree with $R, P$ \Go{\Here-s-3-152}{of the preceding section}, and in cases \Go{\Here-e-3-153-1}{(1)} b) and \Go{\Here-e-3-153-1}{(1)} c) are formed from them by squaring or cubing [\Go{\Here-s-3-152}{\S~152}, 4), 5)].

We arrange the fraction \Go{\Here-e-3-153-2}{(2)} so that the highest power of $\tau$ in the denominator $\Phi$ has coefficient 1. The remaining coefficients of $\Phi$ are then rational expressions in quantities of the form
\[\tau\left(\frac{\nu}{\mu}\right) = \tau\left(\frac{\nu \mu'}{m}\right),\]
and since $\nu\mu'$ is a period of $\tau$, these quantities are among the roots of the division equation for the periods. So, because the modulus of the corresponding elliptic functions is an algebraic number, they themselves are algebraic numbers (\Go{\Here-s-3-58}{\S~58}, \Go{\Here-s-3-61}{\S~61}).

It follows that:

2. \emph{The coefficients in $\Phi(\tau)$ are algebraic numbers.}

Multiplying the numerator and denominator of the fraction $\Psi : \Phi$ by the product of the conjugate values $\Phi', \Phi'', \Phi''', \ldots$ puts it in the form
\Weq{}{3}{\tau(\mu u) = \frac{Z}{N},}
where $Z$ and $N$ are integral functions of $\tau$ that may have a common divisor, though $N$ has rational numerical coefficients.

\NFolio{3}{573}By \Go{\Here-e-3-150-8}{\S~150, (8)}, \Go{\Here-e-3-150-10}{(10)}, \Go{\Here-e-3-150-13}{(13)}, the expansion of $\tau(u)$ in ascending powers of $u$ begins with a negative power of $u$. In the equation
\Weq{}{4}{\tau(\mu u)\, N = Z}
we arrange the function $Z$ in descending powers of $\tau$, expand both sides in ascending powers of $u$, and compare coefficients of like powers of $u$. To find the coefficients of $Z$ we then have a series of linear equations, each successive equation containing only one new coefficient, so that the coefficients can be computed rationally one after another. If we look at the form of the expansions in \Go{\Here-s-3-150}{\S~150}, we see that the coefficients of $Z$ are rational functions of $j(\omega)$ and $\sqrt{\Delta}$.

If we remove the common factors from $N$ and $Z$ by the Euclidean algorithm, we come back to the functions $\Psi, \Phi$. And if we take the \emph{class field} to be the totality of the rational functions of $\sqrt{\Delta}$ and $j(\omega)$, we get:

3. \emph{The coefficients of the functions $\Phi(\tau)$, $\Psi(\tau)$ in \Go{\Here-e-3-153-2}{(2)} belong to the class field.}

\WSec{3}{154}{The division field.}{The division field.}
If we remove (by rational calculation) the repeated factors from the function $\Phi(x)$, there remains an integral function $T_\mu(x)$ of $x$ whose coefficients belong to the class field and whose roots are all the distinct quantities among
\Weq{}{1}{\tau\left(\frac{\nu}{\mu}\right).}

Two of these quantities
\[\tau\left(\frac{\nu}{\mu}\right), \quad \tau\left(\frac{\nu'}{\mu}\right)\]
are equal
\[\begin{array}{rl}
\text{in case (1) a), when } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu}, \\
\text{(1) b), when } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu}, \quad \pm i\dfrac{\nu'}{\mu}, \\
\text{(1) c), when } & \dfrac{\nu}{\mu} \equiv \pm\dfrac{\nu'}{\mu}, \quad \pm\varrho\dfrac{\nu'}{\mu}, \quad \pm\varrho^2\dfrac{\nu'}{\mu},
\end{array}
\Sic{3x822}\]
\NFolio{3}{574}where the congruences are taken with respect to the periods, that is (\Go{\Here-s-3-152}{\S~152}, 1),
\Weq{e-3-154-2}{2}{\begin{array}{rll}
\text{in case a),} & \text{when } \nu \equiv \pm\nu', & \\
\text{b),} & \text{when } \nu \equiv \pm\nu', \ \pm i\nu' & \pmod{\mu}, \\
\text{c),} & \text{when } \nu \equiv \pm\nu', \ \pm\varrho\nu', \ \pm\varrho^2\nu'. &
\end{array}}

Now let
\Weq{e-3-154-3}{3}{\mu = \mathfrak{a}\,\mathfrak{m}, \quad \mu_1 = \mathfrak{a}_1\,\mathfrak{m}}
be two integers with greatest common ideal divisor $\mathfrak{m}$ in the field $\Omega$. Then $T_\mu$ and $T_{\mu_1}$ have a common linear divisor when
\Weq{}{4}{\tau\left(\frac{\nu}{\mu}\right) = \tau\left(\frac{\nu_1}{\mu_1}\right),}
and by \Go{\Here-e-3-154-2}{(2)} this occurs if and only if
\Weq{e-3-154-5}{5}{\mu\nu_1 \equiv \varepsilon\mu_1\nu \pmod{\mu\mu_1},}
where $\varepsilon$ is a \emph{unit of the field} $\Omega$, that is, $\varepsilon = \pm 1$ in general, $\varepsilon = \pm 1, \pm i$ when $\Delta = -4$, and $\varepsilon = \pm 1,\Br  \pm\varrho,\Br  \pm\varrho^2$ when $\Delta = -3$. But \Go{\Here-e-3-154-5}{(5)} implies that $\nu$ must be divisible by $\mathfrak{a}$ and $\nu_1$ by $\mathfrak{a}_1$.

Suppose $\nu$ is given and $\nu_1$ is to be found. Congruence \Go{\Here-e-3-154-5}{(5)} is then possible only if $\mu_1\nu$ is divisible by $\mu$, and since $\mathfrak{a}$ and $\mathfrak{a}_1$ are relatively prime, $\nu$ must be divisible by $\mathfrak{a}$. If $\alpha$ is an integer in $\Omega$ divisible by $\mathfrak{a}$, chosen so that $\alpha : \mathfrak{a}$ is relatively prime to $\mathfrak{m}$, we can therefore put
\Weq{}{6}{\nu \equiv \alpha\xi \pmod{\mu}}
(Vol. II, \Go{\Here-s-2-149}{\S~166}, 7) and get all the distinct values of $\tau\left(\dfrac{\nu}{\mu}\right)$, each two, four, or six times, by letting $\xi$ run through a complete system of residues modulo $\mathfrak{m}$ (excluding zero). We then get all the common roots of $T_\mu$ and $T_{\mu_1}$ in the form
\Weq{e-3-154-7}{7}{\tau_\xi = \tau\left(\frac{\alpha\xi}{\mu}\right).}

The greatest common divisor $D_{\mathfrak m}$ of $T_\mu$ and $T_{\mu_1}$ thus has all the quantities \Go{\Here-e-3-154-7}{(7)} as roots. From $D_{\mathfrak m}$ we can further separate out, by rational means, a divisor $T_{\mathfrak m}$ whose only roots are those quantities \Go{\Here-e-3-154-7}{(7)} for which $\xi$ is relatively prime to $\mathfrak{m}$: we strip $D_{\mathfrak m}$ of all factors that it has in common with a $D_{\mathfrak m'}$ when $\mathfrak{m}'$ is a divisor of $\mathfrak{m}$. Since in this
\NFolio{3}{575}argument $\mathfrak{m}$ in \Go{\Here-e-3-154-3}{(3)} can stand for any ideal in $\Omega$, we come to the following \emph{main theorem}:

4. \emph{If $\mathfrak{m}$ is any ideal of the field $\Omega$, there exists a function $T_{\mathfrak m}$ in $\mathfrak{K}(\Delta)$\Sic{3x823} whose roots are the distinct numbers among the $\tau_\xi$ as $\xi$ runs through a system of incongruent numbers relatively prime to $\mathfrak{m}$.}

To find the degree of the function $T_{\mathfrak m}$, we note that two quantities $\tau_\xi, \tau_{\xi'}$ are equal only when
\Weq{}{8}{\xi \equiv \varepsilon\xi' \pmod{\mathfrak{m}}.}
Thus as many of the $\tau_\xi$ are equal to one another as there are units incongruent modulo $\mathfrak{m}$; in general that is two, for $\Delta = -4$ it is four, and for $\Delta = -3$ it is six. But these numbers are in turn reduced if different units $\varepsilon$ are congruent modulo $\mathfrak{m}$, that is, if $1 - \varepsilon$ is divisible by $\mathfrak{m}$. This can occur only when $\mathfrak{m}$ is a divisor of 2 or of 3. Thus:

5. \emph{The degree of the function $T_{\mathfrak m}$ is the number $\psi(\mathfrak{m})$} (Vol. II, \S~168) \emph{of numbers in $\Omega$ that are incongruent modulo $\mathfrak{m}$ and relatively prime to $\mathfrak{m}$, divided by the number of units in $\Omega$ that are incongruent modulo $\mathfrak{m}$.}

The roots of the function $T_{\mathfrak m}$ determine an algebraic field $\mathfrak{T}_{\mathfrak m}$ over the class field whose relative degree is at most the degree of $T_{\mathfrak m}$, and the two degrees are equal if $T_{\mathfrak m}$ is irreducible.

6. \emph{We shall call this field $\mathfrak{T}_{\mathfrak m}$ the \Example{155}division field for the modulus $\mathfrak{m}$.}

These division fields play a role for the field $\Omega$ like that played by cyclotomic fields for the field of rational numbers, except that the class field comes in between. There is no counterpart to it in the field of rational numbers, just as there is none in any field of class number one.

By the multiplication theorem (\Go{\Here-s-3-151}{\S~151}),
\Weq{}{9}{\tau(\xi u) = \theta_\xi[\tau(u)]}
can be expressed rationally in terms of $\tau(u)$. If we put $u = \xi'\dfrac{\alpha}{\mu}$, we get
\Weq{}{10}{\tau_{\xi\xi'} = \tau\left(\frac{\xi\xi'\alpha}{\mu}\right) = \theta_\xi(\tau_{\xi'}),}
\NFolio{3}{576}and hence, by interchanging $\xi$ and $\xi'$,
\Weq{}{11}{\theta_\xi(\tau_{\xi'}) = \theta_{\xi'}(\tau_\xi),}
and so by Vol. I, \Go{\Here-s-1-162}{\S~169}:

7. \emph{The division field is relatively Abelian over the class field.}

The numbers $\xi$, taken modulo $\mathfrak{m}$, form a group under multiplication, and the relative group of the division field is isomorphic to this group (or at least to a divisor of it. The irreducibility of $T_{\mathfrak m}$ will be proved later, which will then settle the group of $\mathfrak{T}_{\mathfrak m}$ itself).

\WSec{3}{155}{Multiplication of the elliptic functions for an odd multiplier.}{Multiplication of the elliptic functions for an odd multiplier.}
To prove the existence of the division field, the Weierstrass function and the $\tau$-function derived from it are very convenient, and it would be most convenient if we could base the further study of this field on them as well. But the arithmetic nature of the multiplication formulas is not yet well enough understood for that, and for the present we still have to consider complex multiplication and division of the Jacobi elliptic functions as well.

For this purpose we shall give the multiplication formulas we derived in \Go{\Here-s-3-57}{\S~57} a slightly different form.

To begin with, we take the multiplier $m$ to be an \emph{odd} number throughout. If
\Weq{}{1}{\varkappa = \frac{\vartheta_{10}}{\vartheta_{00}}}
denotes the modulus of the elliptic functions, we put, following Kronecker\footnote{Zur Theorie der elliptischen Funktionen. Sitzungsbericht der Berliner Akademie for July 29, 1886.},
\Weq{e-3-155-2}{2}{\lambda = 4\left(\varkappa + \frac{1}{\varkappa}\right) = 4\,\frac{f(\omega)^4}{f_2(\omega)^4} + 4\,\frac{f_2(\omega)^4}{f(\omega)^4} \quad [\S\,54, (3)],}
and expand this expression in ascending powers of
\[q = e^{\pi i \omega}.\]

\NFolio{3}{577}We can derive the form of this expansion from the product formulas [\Go{\Here-e-3-24-11}{\S~24, (11)}]
\[\lambda = q^{-\frac{1}{2}} \prod\left(\frac{1+q^{2\nu-1}}{1+q^{2\nu}}\right)^4 + 16\,q^{\frac{1}{2}}\ \prod\left(\frac{1+q^{2\nu}}{1+q^{2\nu-1}}\right)^4,\]
and find
\Weq{e-3-155-3}{3}{\lambda = q^{-\frac{1}{2}}(1 + \lambda_1 q + \lambda_2 q^2 + \lambda_3 q^3 + \cdots),}
where the constants $\lambda_1,\Br  \lambda_2,\Br  \lambda_3,\Br  \ldots$ are \emph{rational integers}.

If we put further
\Weq{e-3-155-4}{4}{x = \sqrt{\varkappa}\ \sn\left(\frac{w}{\sqrt{\varkappa}},\varkappa\right),}
then by \Go{\Here-e-3-45-9}{\S~45, (9)}, \Go{\Here-e-3-155-4}{(4)} is unchanged when $\varkappa$ is interchanged with $1:\varkappa$. The differential equation for $x$ is
\Weq{e-3-155-5}{5}{\left(\frac{dx}{dw}\right)^2 = 1 - \tfrac{1}{4}\lambda x^2 + x^4.}

So if by Taylor's theorem we expand $x$ in a series of ascending powers of $w$,
\Weq{e-3-155-6}{6}{x = w + X_1 w^3 + X_2 w^5 \ldots,}
\emph{the coefficients $X_1, X_2, \ldots$ are integral rational functions of $\lambda$ with rational numerical coefficients}, as follows from \Go{\Here-e-3-155-5}{(5)} by the method of undetermined coefficients.

With the notation of \Go{\Here-s-3-42}{\S~42},
\Weq{e-3-155-7}{7}{x = \sqrt{\varkappa}\ \sn v = \frac{\vartheta_{11}(u)}{\vartheta_{01}(u)},}
and by \Go{\Here-s-3-57}{\S~57}, IV, with a slightly modified meaning for $A, B, C, D$,
\Weq{e-3-155-8}{8}{\begin{aligned}
\sqrt{\varkappa}\ \sn mv &= \frac{xA(x)}{D(x)}, \\
\cn mv &= \sqrt{1-\frac{x^2}{\varkappa}}\ \frac{B(x)}{D(x)}, \\
\dn mv &= \sqrt{1-\varkappa x^2}\ \frac{C(x)}{D(x)}.
\end{aligned}}
Here $A(x), B(x), C(x), D(x)$ are integral rational functions of $x$ of degree $m^2-1$\Sic{3x824}, and the recurrence formulas in \Go{\Here-e-3-57-13}{\S~57, (13)}, \Go{\Here-e-3-57-14}{(14)}, show that the functions $A, D$ and the product $BC$ are integral rational functions of $\lambda$ whose
\NFolio{3}{578}numerical coefficients are rational. It is not apparent that they are integers, because the denominator 2 comes in at first.

To look more closely at this, we consider the roots of the function $A(x)$. If we put
\[\Omega_{h,h'} = \frac{2hK+2h'iK'}{m},\]
they are
\Weq{}{9}{x_{h,h'} = \sqrt{\varkappa}\,\sn \Omega_{h,h'} = \frac{\vartheta_{11}\left(\frac{h+h'\omega}{m},\omega\right)}{\vartheta_{01}\left(\frac{h+h'\omega}{m},\omega\right)},}
where $h,h'$ can be any integers, except that they cannot both be zero. We get \emph{all} the roots of $A(x)$ by letting $h,h'$ each run through a complete system of residues modulo $m$, leaving out the combination 0,0. Then
\Weq{e-3-155-10}{10}{x_{h,h'} = \frac{-i\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{\pi i h}{m}(2\nu+1)} q^{\left(\frac{2\nu+1}{2}+\frac{h'}{m}\right)^2}}{\sum\limits_{-\infty,\,\infty}^{\nu}(-1)^\nu e^{\frac{2\pi i \nu h}{m}} q^{\left(\nu+\frac{h'}{m}\right)^2}}.\Sic{3x825}}

To expand this expression in ascending powers of $q$, we must first find the lowest power of $q$ in the denominator, that is, the term in which $\nu+\frac{h'}{m}$ is as small as possible. This occurs when $\nu$ is the integer nearest to $-h'/m$. Since $m$ is odd, there is \emph{only one} such integer $\nu$, and formula \Go{\Here-e-3-155-10}{(10)} takes the form
\Weq{}{11}{x_{h,h'} = \frac{Q_1}{1+Q_2} = Q_1 - Q_1 Q_2 + Q_1 Q_2^2 - \dots,}
where $Q_1$ and $Q_2$ are series arranged in ascending powers of $q$ whose coefficients are \emph{integral algebraic numbers} (cyclotomic numbers).

\emph{Thus $x_{h,h'}$ can be expanded in ascending powers of $q$, and the coefficients of the expansion are integral algebraic numbers.}

If $S$ is a symmetric function of the $x_{h,h'}$ with rational integer coefficients, it too can be expanded in powers of $q$ in the same way. On the other hand, by the fundamental theorem of symmetric functions, $S$ can be expressed rationally in terms of
\NFolio{3}{579}the coefficients of $A(x)$, so it is an integral rational function of $\lambda$ with rational numerical coefficients, of the form
\Weq{e-3-155-12}{12}{S = S_0\lambda^s + S_1\lambda^{s-1} + S_2\lambda^{s-2} + \cdots + S_s,}
where $S_0, S_1, S_2, \ldots$ are rational numbers. Showing that they are \emph{integers} is just what we have to do. This follows quite simply if we substitute expansion \Go{\Here-e-3-155-3}{(3)} for $\lambda$ in \Go{\Here-e-3-155-12}{(12)} and then compare coefficients of like powers of $q$ on both sides. To find $S_0, S_1, S_2, \ldots$, we thus have a series of linear equations, each of which introduces only one new $S_i$, with coefficient 1, while on the other side of the equations stand integral algebraic numbers. So $S_0, S_1, S_2, \ldots$ are integral algebraic numbers, and since they are rational they are also \emph{rational integers}.

Since, besides this, we know $A(0)$ and $A(\infty)$ from \Go{\Here-s-3-57}{\S~57}, II and \Go{\Here-e-3-155-7}{(7)}, we get for $A(x)$ the expression
\Weq{e-3-155-13}{13}{A(x) = \pm x^{m^2-1} + a_1 x^{m^2-3} + a_2 x^{m^2-5} + \cdots + m,}
\emph{where $a_1, a_2, \ldots$ are integral functions of $\lambda$ with integer coefficients.}

Further, by \Go{\Here-e-3-57-7}{\S~57, (7)},
\[D(x) = \pm x^{m^2-1} A\left(\frac{1}{x}\right),\]
and consequently
\Weq{}{14}{\pm D(x) = \pm 1 + a_1 x^2 + a_2 x^4 + \cdots + m x^{m^2-1}.\Sic{3x826}}
\[\Tight \text{[The sign } \pm \text{ in (13) and (14) is determined according to \S\,57 by}
(-1)^{\frac{m-1}{2}}\text{].}\]

For the functions $B$ and $C$ we have the relation
\Weq{}{15}{B(x) = x^{m^2-1} C\left(\frac{1}{x}\right),}
so their roots are reciprocals of one another. The first and last coefficients in both $B$ and $C$ are equal to unity.

The roots of $B$ are
\[y_{h,h'} = \sqrt{\varkappa}\,\sn(\Omega_{h,h'}+K) = \sqrt{\varkappa}\,\frac{\cn \Omega_{h,h'}}{\dn \Omega_{h,h'}}\]
\Weq{}{16}{\Tight = \frac{\vartheta_{10}\left(\frac{h+h'\omega}{m},\omega\right)}{\vartheta_{00}\left(\frac{h+h'\omega}{m},\omega\right)}}
\NFolio{3}{580}and can be expanded as follows:
\Weq{e-3-155-17}{17}{\frac{\sum\limits^{\nu} q^{\left(\nu+\frac12+\frac{h'}{m}\right)^2} e^{\frac{(2\nu+1)\pi i}{m}h}}{\sum\limits^{\nu} q^{\left(\nu+\frac{h'}{m}\right)^2} e^{\frac{2\nu\pi i}{m}h}}.}

In the denominator of this expression only one term has the lowest power of $q$; we get it by taking for $\nu$ the integer nearest to the fraction $-h'/m$.

In the numerator too there is in general only one lowest term, with a unit as its coefficient. But in the special case where $h'/m$ is an integer there are two terms with the same lowest power in the numerator, namely (for $h'=0$) $\nu=0,-1$. Together they give
\[q^{\frac14}\,2\cos\frac{h\pi}{m},\]
and $2\cos\dfrac{h\pi}{m}$ is an algebraic unit. [This follows from Vol. I, \Go{\Here-s-1-137}{\S~144}, (19).]

Thus both expression \Go{\Here-e-3-155-17}{(17)} \emph{and its reciprocal} can be expanded in ascending powers of $q$ so that the coefficient of the first term has value 1 and all the remaining coefficients are integral algebraic numbers. We conclude, just as for $A(x)$, that $B(x)\,C(x)$ can be written in the form
\Weq{e-3-155-18}{18}{B(x)\,C(x) = x^{2m^2-2} + b_1 x^{2m^2-4} + \cdots + 1,}
where $b_1, b_2 \ldots$ are integral rational functions of $\lambda$ with rational integer coefficients. Moreover, the coefficients $b$ equally far from the beginning and the end are equal.

Consider also the equation that follows from \Go{\Here-e-3-155-8}{(8)}:
\Weq{}{19}{x A(x) - \sqrt{\varkappa}\,\sn mv\,D(x) = 0,}
which has degree $m^2$ in $x$. Its roots are the quantities
\[\sqrt{\varkappa}\,\sn v, \quad \sqrt{\varkappa}\,\sn(v+\Omega_{h,h'}).\]

Apart from sign, the product of these roots is equal to the constant term in this equation, that is, to
\[\pm \sqrt{\varkappa}\,\sn mv,\]
and hence
\Weq{e-3-155-20}{20}{\pm\frac{\sqrt{\varkappa}\,\sn mv}{\sqrt{\varkappa}\,\sn v} = \prod\limits^{h,h'} \sqrt{\varkappa}\,\sn(v+\Omega_{h,h'}).}

\NextFolio{3}{581}\WSec{3}{156}{Transition to the singular moduli.}{Transition to the singular moduli.}
We now assume that $\omega$ is a root of the quadratic equation
\Weq{}{1}{a\omega^2 + b\omega + c = 0}
with \emph{negative fundamental discriminant}
\Weq{}{2}{\Delta = b^2 - 4ac.}

If $j(\omega)$ is the invariant, then the quantity $\lambda$ [\Go{\Here-e-3-155-2}{\S~155, (2)}] satisfies the equation of degree 6
\Weq{}{3}{\lambda^6 - 9\cdot16\lambda^4 - [j(\omega)-27\cdot2^8]\lambda^2 + 64[j(\omega)-27\cdot64] = 0,}
whose coefficients are integral algebraic numbers. Consequently $\lambda$ is itself an \emph{integral algebraic number} (Vol. II, \Go{\Here-s-2-137}{\S~154}, 11)\footnote{This is what particularly recommends introducing $\lambda$ in place of $\varkappa$, since in general it is not $\varkappa$ that is an integer, but only $4\varkappa$.}, and we saw in \Go{\Here-s-3-135}{\S~135} that $\lambda$ is a class invariant of discriminant $4\Delta$ or $16\Delta$.

We therefore adjoin the number $\lambda$ to the class field $\mathfrak{K}(\Delta)$ and get a class field:
\Weq{}{4}{\begin{array}{l}
\mathfrak{L} = \mathfrak{K}(4\Delta), \text{ if } \Delta \equiv 0 \pmod{4}, \text{ or } \equiv 1 \pmod{8}.\\
\mathfrak{L} = \mathfrak{K}(16\Delta), \qquad \Delta \equiv 5 \pmod{8}.
\end{array}}

If $h$ is the class number of $\Delta$, hence the relative degree of $\mathfrak{K}(\Delta)$ over the quadratic field $\Omega = \mathfrak{R}(\sqrt{\Delta})$, and $h'$ is the relative degree of $\mathfrak{L}$ over $\Omega$, then (\Go{\Here-s-3-100}{\S~100}, \Go{\Here-s-3-123}{\S~123})
\Weq{}{5}{\begin{array}{ll}
h' = h, & \text{if } \Delta \equiv 1 \pmod{8},\\
h' = 2h, & \text{\dito}\quad \Delta \equiv 0 \pmod{4},\\
h' = 6h, & \text{\dito}\quad \Delta \equiv 5 \pmod{8}.
\end{array}}

In the first of these three cases, then, $\mathfrak{L}$ is identical with $\mathfrak{K}(\Delta)$.

On substituting the singular modulus $\omega$, the coefficients $a_1, a_2 \ldots, b_1, b_2, \ldots$ in \Go{\Here-e-3-155-13}{\S~155, (13)}, \Go{\Here-e-3-155-18}{(18)} become integral algebraic numbers. It follows, by Vol. II, \Go{\Here-s-2-137}{\S~154}, 11, that the roots of $A(x)$, namely
\Weq{e-3-156-6}{6}{\sqrt{\varkappa}\,\sn \Omega_{h,h'}, \quad \text{\emph{are integers}},}
and that the roots of $B(x)$,
\Weq{e-3-156-7}{7}{\sqrt{\varkappa}\,\frac{\cn \Omega_{h,h'}}{\dn \Omega_{h,h'}}, \quad \text{\emph{are units}}.}

\NFolio{3}{582}Now, for variable $\varkappa$ and $v$, we have [\Go{\Here-e-3-45-5}{\S~45, (5)}]
\Weq{e-3-156-8}{8}{\dn (v,\varkappa) = \dfrac{\dn (iv,\varkappa')}{\cn (iv,\varkappa')}.}

If we put here
\[v = \Omega_{h,h'} = \dfrac{2hK + 2h'iK'}{m},\]
\[\Tight iv = \dfrac{-2h'K' + 2hiK}{m} = \Omega'_{-h',h},\]
then the $\Omega'$ have the same meaning for $\varkappa'$ as the $\Omega$ have for $\varkappa$, that is, they correspond to interchanging $(\omega, -1/\omega)$. From \Go{\Here-e-3-156-7}{(7)} and \Go{\Here-e-3-156-8}{(8)} it follows that
\[\dfrac{\dn \Omega_{h,h'}}{\sqrt{\varkappa'}} \text{ is a unit.}\]

Thus likewise
\Weq{}{9}{\begin{aligned}
\dfrac{1}{\sqrt{\varkappa'}}\,\dn \Omega_{h,h'}
&= \dfrac{\vartheta_{00}\left(\dfrac{h+h'\omega}{m}\right)}{\vartheta_{01}\left(\dfrac{h+h'\omega}{m}\right)}, \\
\sqrt{\dfrac{\varkappa}{\varkappa'}}\,\cn \Omega_{h,h'}
&= \dfrac{\vartheta_{10}\left(\dfrac{h+h'\omega}{m}\right)}{\vartheta_{01}\left(\dfrac{h+h'\omega}{m}\right)}\ \text{are algebraic units.}
\end{aligned}}

For $v=0$, formula \Go{\Here-e-3-155-20}{(20) of \S~155} gives
\Weq{}{10}{\pm m = \prod\limits^{h,h'}\ \sqrt{\varkappa}\ \sn \Omega_{h,h'} = \prod\, x_{h,h'}.}

1. \emph{The integers $x_{h,h'}$\Sic{3x827} are therefore divisors of the number $m$.}

Now, for two odd numbers $m$ and $n$, we put
\[\Omega_{h,h'} = \dfrac{2hK + 2h'iK'}{m},\]
\[\Tight H_{l,l'} = \dfrac{2lK + 2l'iK'}{n},\]
and in formula \Go{\Here-e-3-155-20}{(20) of \S~155} we substitute
\[v = H_{l,l'}.\]
This gives
\Weq{e-3-156-11}{11}{\dfrac{\sqrt{\varkappa}\,\sn m\,H_{l,l'}}{\sqrt{\varkappa}\,\sn H_{l,l'}} = \prod\limits^{h,h'}\ \sqrt{\varkappa}\ \sn (H_{l,l'} + \Omega_{h,h'}),}
\NFolio{3}{583}where
\[H_{l,l'} + \Omega_{h,h'} = \dfrac{2(lm+hn)K + 2(l'm+h'n)iK'}{mn},
\Sic{3x828}\]
and consequently the factors of the product \Go{\Here-e-3-156-11}{(11)},
\[\sqrt{\varkappa}\ \sn (H_{l,l'} + \Omega_{h,h'}),\]
are integers [by \Go{\Here-e-3-156-6}{(6)}]. If we then interchange $m$ and $n$ in \Go{\Here-e-3-156-11}{(11)}, it follows that
\Weq{e-3-156-12}{12}{\dfrac{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}}{\sqrt{\varkappa}\ \sn \Omega_{h,h'}} \text{ is an integer.}}
This holds for arbitrary odd $n$, so, when $n$ is relatively prime to $m$, it also holds for $n^{-1} \pmod{m}$, and hence
\[\dfrac{\sqrt{\varkappa}\ \sn n^{-1}\,\Omega_{h,h'}}{\sqrt{\varkappa}\ \sn \Omega_{h,h'}} \text{ is an integer.}\]

If we replace $h,h'$ here by $nh, nh'$, it follows that
\[\dfrac{\sqrt{\varkappa}\ \sn \Omega_{h,h'}}{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}} \text{ is an integer,}\]
and so quotient \Go{\Here-e-3-156-12}{(12)} is a \emph{unit}, or in other words:

2. \emph{As $n$ runs through a sequence of odd numbers relatively prime to $m$, the integers}
\Weq{}{13}{\sqrt{\varkappa}\ \sn n\,\Omega_{h,h'}}
\emph{are associated with one another.}

\WSec{3}{157}{Complex multipliers.}{Complex multipliers.}
As in the preceding section, let $\omega$ satisfy the quadratic equation
\Weq{e-3-157-1}{1}{a\omega^2 + b\omega + c = 0}
with negative fundamental discriminant
\[\Delta = b^2 - 4ac,\]
so that
\Weq{e-3-157-2}{2}{\omega = \dfrac{-b + \sqrt{\Delta}}{2a}.}

As in the preceding section, we base our discussion on the function
\Weq{}{3}{\sqrt{\varkappa}\ \sn v = \dfrac{\vartheta_{11}(u)}{\vartheta_{01}(u)} = \boldsymbol{s}(u),}
\NFolio{3}{584}which we denote by $\boldsymbol{s}(u)$ when we regard it as a function of $u = v/2K$. This function then has the double periodicity expressed by
\Weq{e-3-157-4}{4}{\begin{aligned}
\boldsymbol{s}(u+1) &= -\boldsymbol{s}(u), \\
\boldsymbol{s}(u+\omega) &= \boldsymbol{s}(u).
\end{aligned}}
All the periods of $\boldsymbol{s}(u)$ are of the form $2m + n\omega$, where $m, n$ are rational integers, and so become integers when multiplied by $a$.

Two numbers $u, u'$ that differ only by a period are called congruent modulo $2, \omega$:
\[u' \equiv u \pmod{2, \omega}.\]

\emph{Since the function $\sn v$ takes a given value only twice in the period parallelogram},
\[\boldsymbol{s}(u) = \boldsymbol{s}(u'),\]
\emph{holds only if either}
\Weq{e-3-157-5}{5}{\begin{aligned}
u &\equiv u' \\
&\text{or} \\
u &\equiv 1 - u'
\end{aligned} \pmod{2, \omega}}
\emph{holds, and $\boldsymbol{s}(u)$ vanishes only if}
\[u \equiv 0, 1 \pmod{2, \omega}.\]

Since every fractional number in $\Omega$ can be made an integer by multiplying it by a rational integer, \Go{\Here-e-3-156-6}{\S~156, (6)} gives us the following theorem:

1. \emph{If $\eta$ is any fractional number of the field $\Omega$, then $\boldsymbol{s}(\eta)$ is an algebraic number; if, in particular, $\eta$ can be written with a denominator relatively prime to 2, then $\boldsymbol{s}(\eta)$ is an integral algebraic number.}

Now let
\Weq{e-3-157-6}{6}{\mu = y + x\sqrt{\Delta}}
be an integer in $\Omega$, with $x, y$ rational integers\footnote{If $\Delta$ is even, $\mu$ can accordingly be any integer in $\Omega$. If $\Delta$ is odd, $\mu$ is a number of the order [2].}, and let
\[\mu' = y - x\sqrt{\Delta}\]
be the conjugate of $\mu$. Further, let
\Weq{}{7}{m = \mu\mu' = y^2 - \Delta x^2}
be the norm of $\mu$, which we assume to be \emph{odd}.

\NFolio{3}{585}Then by \Go{\Here-e-3-157-2}{(2)} we have
\Weq{e-3-157-8}{8}{\begin{aligned}
\mu &= y + bx + 2a\omega x, \\
\mu\omega &= -2cx + (y-bx)\omega, \\
m &= (y+bx)(y-bx) + 4acx^2,
\end{aligned}}
from which it follows that
\[y + bx \text{ and } y - bx\]
are odd.

Hence by \Go{\Here-e-3-157-4}{(4)} we have
\Weq{}{9}{\begin{aligned}
\boldsymbol{s}[\mu(u+1)] &= -\boldsymbol{s}(\mu u), \\
\boldsymbol{s}[\mu(u+\omega)] &= \boldsymbol{s}(\mu u).
\end{aligned}}

Thus the function $\boldsymbol{s}(\mu u)$ has the same periods as $\boldsymbol{s}(u)$, and since $\boldsymbol{s}(\mu u)$ is an odd function of $u$, it can be expressed rationally in terms of $\boldsymbol{s}(u)$. We write $A(\boldsymbol{s})$, $D(\boldsymbol{s})$ for integral rational functions of $\boldsymbol{s} = \boldsymbol{s}(u)$, which, moreover, contain only even powers of $\boldsymbol{s}$, and put
\Weq{e-3-157-10}{10}{\boldsymbol{s}(\mu u) = \mu\,\boldsymbol{s}(u)\,\dfrac{A(\boldsymbol{s})}{D(\boldsymbol{s})}.}

The values of $\boldsymbol{s}(u)$ for which $\boldsymbol{s}(\mu u)$ is zero or infinite are algebraic numbers by 1\Sic{3x829}, and since the coefficients of $A$ and $D$ can be formed from these values, they too are algebraic numbers. To determine their nature more closely, let us first put the fraction \Go{\Here-e-3-157-10}{(10)} over a denominator $D$ with rational coefficients. We do this by multiplying numerator and denominator by the product of all the factors conjugate to the denominator. We can therefore put $A(\boldsymbol{s})$ and $D(\boldsymbol{s})$ in the form
\Weq{}{11}{\begin{aligned}
A(\boldsymbol{s}) &= A_1 + A_3\boldsymbol{s}^2 + A_5\boldsymbol{s}^4 + \cdots, \\
D(\boldsymbol{s}) &= D_1 + D_3\boldsymbol{s}^2 + D_5\boldsymbol{s}^4 + \cdots,
\end{aligned}}
where by our assumption $D_1, D_3, \dots$, are rational numbers, while $A_1, A_3, \dots$, remain to be determined. If, as in \Go{\Here-e-3-155-4}{\S~155, (4)}, \Go{\Here-e-3-155-6}{(6)}, we put
\[w = \sqrt{\varkappa}\,v = 2\sqrt{\varkappa}\,Ku,\]
then $\boldsymbol{s}(u)$ becomes $\sqrt{\varkappa}\ \sn\left(\dfrac{w}{\sqrt{\varkappa}}\right)$, and equation \Go{\Here-e-3-157-10}{(10)} gives
\Weq{}{12}{\dfrac{D\left[\sqrt{\varkappa}\ \sn\left(\dfrac{w}{\sqrt{\varkappa}}\right)\right]\ \sqrt{\varkappa}\ \sn\left(\dfrac{\mu w}{\sqrt{\varkappa}}\right)}{\mu\ \sqrt{\varkappa}\ \sn\left(\dfrac{w}{\sqrt{\varkappa}}\right)} = A_1 + A_3\boldsymbol{s}^2 + A_5\boldsymbol{s}^4 + \cdots.\Sic{3x831}\Sic{3x830}}

\NFolio{3}{586}If we expand the left-hand side in powers of $w$, its coefficients can be expressed rationally in terms of $\lambda$ and $\sqrt{\Delta}$ and so belong to the field
\[\mathfrak{L} = \mathfrak{R}(\lambda, \sqrt{\Delta}).\]
If we expand the right-hand side in the same way and arrange it in powers of $w$, then $A_\nu$ first appears in the coefficient of $w^{\nu-1}$, with the factor 1. We can thus determine $A_\nu$ once the earlier coefficients have been determined, and it follows that all these coefficients belong to the field $\mathfrak{L}$.

Since we can then remove any common factors from the numerator and denominator of the fraction $A/D$ by rational operations, we have the following theorem:

2. \emph{If in the expression \Go{\Here-e-3-157-10}{(10)}\Sic{3x832} the numerator and denominator $A(\boldsymbol{s})$, $D(\boldsymbol{s})$ have been freed of common factors, then these functions belong to the field $\mathfrak{L}$}.

To represent the function $A(x)$, we take the coefficient of the highest power of $x$ to be 1 and ask for which values of $u$ the function $\boldsymbol{s}(\mu u)$ vanishes. We denote a value $u$ for which $\boldsymbol{s}(\mu u)$ vanishes by $2\varrho/\mu$. By \Go{\Here-e-3-157-5}{(5)} the condition for vanishing is then that one of the two congruences
\[2\varrho \equiv 0, 1 \pmod{2, \omega}\]
holds.

Thus $\varrho$ is a number of the field $\Omega$ that may be fractional but can have no denominator other than a divisor of $2a$. On the other hand, we can change $\varrho$ by a multiple of $\mu$ without changing the value of $\boldsymbol{s}(2\varrho/\mu)$. Since this value is all that matters, and we can satisfy the congruence
\[\varrho \equiv \frac{\xi}{2a} \pmod{\mu},\]
with $\xi$ an integer in $\Omega$, by an integer $\varrho$, we may take $\varrho$ to be an \emph{integer} if we assume \emph{that the first coefficient $a$ in \Go{\Here-e-3-157-1}{(1)} is odd and relatively prime to $\mu$}. We keep this assumption from now on.

If, then, we let $\varrho$ run through a complete system of residues modulo $\mu$, excluding zero, we get all the values of $\boldsymbol{s}$ for which $A(\boldsymbol{s})$ vanishes in the form
\Weq{e-3-157-13}{13}{\boldsymbol{s}\left(\frac{2\varrho}{\mu}\right).}

\NFolio{3}{587}We still have to show that no two of the numbers \Go{\Here-e-3-157-13}{(13)} are equal. If
\[\boldsymbol{s}\left(\frac{2\varrho}{\mu}\right) = \boldsymbol{s}\left(\frac{2\varrho'}{\mu}\right)\]
without $\varrho \equiv \varrho' \pmod{\mu}$, then by \Go{\Here-e-3-157-5}{(5)} we would have to have
\[\frac{2(\varrho + \varrho')}{\mu} \equiv 1 \pmod{2, \omega}.\]
Thus $a(1+\omega)$ would have to be divisible by 2, and so would $a(1+\omega')$ if $\omega$ is conjugate to $\omega'$, and consequently
\[a(\omega - \omega') = \sqrt{\Delta} \equiv 0 \pmod{2}.\]

Thus $\Delta$ would be divisible by 4, and $\frac{1}{4}\Delta = \frac{1}{4}a^2(\omega - \omega')^2$ would itself still be a discriminant, contrary to the assumption that $\Delta$ is a fundamental discriminant\footnote{It would follow that $b$ is even and $a-b+c$ divisible by 4, and $\frac{1}{4}\Delta = \left(\frac{b}{2}-a\right)^2 - a(a-b+c)$ would be a discriminant. For an arbitrary discriminant $D$, we could achieve the same end by putting a power of 2 as a factor in the numerator of the expressions \Go{\Here-e-3-157-13}{(13)}.}. Hence the quantities \Go{\Here-e-3-157-13}{(13)}, of which there are $m-1$ (Vol.~II, \Go{\Here-s-2-148}{\S~165}), are all distinct, and we have
\Weq{}{14}{A(x) = \prod\limits^{\varrho}\left[x - \boldsymbol{s}\left(\frac{2\varrho}{\mu}\right)\right].}

By \Go{\Here-e-3-44-20}{\S~44, (20)}, the function $\boldsymbol{s}(u)$ satisfies the equation
\[\boldsymbol{s}\left(u + \frac{\omega}{2}\right) = \frac{1}{\boldsymbol{s}(u)},\]
and by \Go{\Here-e-3-157-8}{(8)} and \Go{\Here-e-3-157-4}{(4)},
\[\boldsymbol{s}\left[\mu\left(u + \frac{\omega}{2}\right)\right] = \frac{(-1)^{cx}}{\boldsymbol{s}(\mu u)}.\]
Accordingly, if we replace $u$ by $u + \dfrac{\omega}{2}$ in \Go{\Here-e-3-157-10}{(10)}, we get
\Weq{}{15}{\frac{(-1)^{cx}}{\boldsymbol{s}(\mu u)} = \frac{1}{\boldsymbol{s}(u)}\,\frac{A\left(\dfrac{1}{\boldsymbol{s}}\right)}{D\left(\dfrac{1}{\boldsymbol{s}}\right)} = \frac{(-1)^{cx} D(\boldsymbol{s})}{\boldsymbol{s}(u) A(\boldsymbol{s})};}
\Weq{e-3-157-16}{16}{\Tight A(\boldsymbol{s}) A\left(\frac{1}{\boldsymbol{s}}\right) = (-1)^{cx} D(\boldsymbol{s}) D\left(\frac{1}{\boldsymbol{s}}\right).}

\NFolio{3}{588}Since $A$ and $D$ have no common divisors, for a variable $x$ and a constant $h$ we have
\[h\,x^{m-1} A\!\left(\frac{1}{x}\right) = D(x),\]
and on replacing $x$ by $1/x$,
\[h\,A(x) = x^{m-1} D\!\left(\frac{1}{x}\right),\]
and by \Go{\Here-e-3-157-16}{(16)},
\[h^2 = (-1)^{cx}.\]

Thus
\Weq{e-3-157-17}{17}{D(x) = \varepsilon\,x^{m-1} A\!\left(\frac{1}{x}\right),}
where $\varepsilon = \pm 1$ or $= \pm i$. By \Go{\Here-e-3-157-16}{(16)}, this depends on whether $cx$ is even or odd\footnote{It follows from \Go{\Here-s-3-138}{\S~138} that $i$ is contained in the field $\mathfrak{L}$; \Go{\Here-e-3-157-17}{(17)} therefore does not contradict theorem 2.}.

If, then, we return to the notation \Go{\Here-e-3-157-10}{(10)}, but now assume that $A$ and $D$ have no common divisors, we get
\Weq{e-3-157-18}{18}{\varepsilon\,\boldsymbol{s}(\mu u) = \frac{A_1\boldsymbol{s} + A_3\boldsymbol{s}^3 + \cdots A_{m-2}\boldsymbol{s}^{m-2} + \boldsymbol{s}^m}{1 + A_{m-2}\boldsymbol{s}^2 + \cdots A_3\boldsymbol{s}^{m-3} + A_1\boldsymbol{s}^{m-1}},}
and $A_1, A_3, \ldots, A_{m-2}$\Sic{3x833} are \emph{integers of the field} $\mathfrak{L}$, for they are the symmetric fundamental functions of the integers \Go{\Here-e-3-157-13}{(13)}.

In particular, on setting $u=0$, we get
\Weq{e-3-157-19}{19}{A_1 = \varepsilon\mu,}
and from this,
\Weq{}{20}{\varepsilon\mu = \prod\limits^{\varrho} \boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right).}
The $\boldsymbol{s}\!\left(\dfrac{2\varrho}{\mu}\right)$ are thus divisors of $\mu$.

From \Go{\Here-e-3-157-10}{(10)} it follows that
\Weq{}{21}{\boldsymbol{s}A(\boldsymbol{s}) - \boldsymbol{s}(\mu u)D(\boldsymbol{s}) = 0,}
and if we regard $\boldsymbol{s}(\mu u)$ as given, this is an equation of degree $m$ for $\boldsymbol{s}(u)$, with roots
\[\boldsymbol{s}(u),\ \boldsymbol{s}\!\left(u+\frac{2\varrho}{\mu}\right).\]

\NFolio{3}{589}Since $\boldsymbol{s}^m$ has coefficient 1, the product of these roots is therefore the negative of the constant term; that is,
\Weq{e-3-157-22}{22}{\varepsilon\,\frac{\boldsymbol{s}(\mu u)}{\boldsymbol{s}(u)} = \prod\limits^{\varrho} \boldsymbol{s}\left(u + \frac{2\varrho}{\mu}\right),}
and hence for $u = 0$, as above,
\Weq{e-3-157-23}{23}{\varepsilon\mu = \prod\limits^{\varrho} \boldsymbol{s}\left(\frac{2\varrho}{\mu}\right).}

Now let $\eta$ be a fractional number in $\Omega$ with odd ideal denominator $\mathfrak{a}$; then it follows from \Go{\Here-e-3-157-22}{(22)} that $\boldsymbol{s}(\mu\eta)/\boldsymbol{s}(\eta)$ is an integer whenever $\mu$ is any number \Go{\Here-e-3-157-6}{(6)} in $\Omega$. If we take $\mu$ relatively prime to $\mathfrak{a}$ and put $\mu'\mu \equiv 1 \pmod{\mathfrak{a}}$, we can replace $\eta$ by $\mu'\eta$ and find that $\boldsymbol{s}(\eta)/\boldsymbol{s}(\mu'\eta)$ is also an integer, where $\mu'$ is as arbitrary as $\mu$. Consequently $\boldsymbol{s}(\eta)/\boldsymbol{s}(\mu\eta)$ too is an integer, and hence a \emph{unit}.

We thus have the theorem:

3. \emph{If $\eta$ is a number in $\Omega$ with odd ideal denominator, and $\mu$ runs through a sequence of numbers relatively prime to $\mathfrak{a}$, then the numbers}
\[\boldsymbol{s}(\mu\eta)\]
\emph{are associated with one another.}

We get a further consequence by putting $u = 2\varrho_1/\mu_1$ in \Go{\Here-e-3-157-22}{(22)}:
\Weq{}{24}{\frac{\boldsymbol{s}\left(\dfrac{2\mu\varrho_1}{\mu_1}\right)}{\boldsymbol{s}\left(\dfrac{2\varrho_1}{\mu_1}\right)} = \prod\limits^{\varrho} \boldsymbol{s}\left(\frac{2\varrho_1}{\mu_1} + \frac{2\varrho}{\mu}\right).}

If $\mu$ and $\varrho_1$ are relatively prime to $\mu_1$, then by 3, the left-hand side is a unit, and consequently all the factors on the right-hand side,
\Weq{e-3-157-25}{25}{\boldsymbol{s}\left(\frac{2\varrho_1}{\mu_1} + \frac{2\varrho}{\mu}\right),\Sic{3x834}}
which are indeed integers, must also be units.

But every $\boldsymbol{s}(\eta)$ can be put in this form when
\[\eta = \frac{\nu}{\mu}\]
is a fractional number in $\Omega$ whose denominator is divisible by two distinct prime ideals, provided this denominator is odd. For in this case we can decompose the denominator $\mu$ of $\eta$ into two ideals $\mathfrak{a}_1\mathfrak{a}_2$
\NFolio{3}{590}that are relatively prime to one another, and we can then find two odd integers $\alpha_1, \alpha_2$ in $\Omega$ that are relatively prime to one another, one divisible by $\mathfrak{a}_1$ and the other by $\mathfrak{a}_2$. Then $\eta\alpha_1\alpha_2$ is an integer in $\Omega$, and by Vol.~II, \Go{\Here-s-2-149}{\S~166}, (4), we can choose two integers $\varrho_1, \varrho_2$ so that
\[\frac{\nu\,\alpha_1\alpha_2}{\mu} = \varrho_1\alpha_2 + \varrho_2\alpha_1\]
and hence
\[\boldsymbol{s}\!\left(\frac{2\nu}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\varrho_1}{\alpha_1} + \frac{2\varrho_2}{\alpha_2}\right).\]
But this is of the form \Go{\Here-e-3-157-25}{(25)}. We get the theorem:

4. \emph{If a fractional number $\eta$ in $\Omega$ with odd denominator has two or more distinct prime factors in its denominator, then $\boldsymbol{s}(\eta)$ is a unit.}

\WSec{3}{158}{Decomposition of the function $A(x)$.}{Decomposition of the function A(x).}
Now let
\Weq{}{1}{\begin{aligned} \mu &= y + x\sqrt{\Delta}, \\ \mu_1 &= y_1 + x_1\sqrt{\Delta} \end{aligned}}
be two odd integers in $\Omega$ of the form \Go{\Here-e-3-157-6}{\S~157, (6)}. Let $\mathfrak{m}$ be the greatest common ideal divisor of $\mu$ and $\mu_1$. Thus if we put
\Weq{e-3-158-2}{2}{\begin{aligned} \mu &= \mathfrak{m}\mathfrak{a}, \\ \mu_1 &= \mathfrak{m}\mathfrak{a}_1, \end{aligned}}
then $\mathfrak{a}$ and $\mathfrak{a}_1$ are two \emph{equivalent ideals} with no common divisor.

We denote the functions $\boldsymbol{A}(x)$ corresponding to the two numbers $\mu, \mu_1$ by
\[\boldsymbol{A}_\mu(x), \ \boldsymbol{A}_{\mu_1}(x)\]
and ask which roots these functions have in common, that is, when the equation
\Weq{e-3-158-3}{3}{\boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\varrho_1}{\mu_1}\right)}
can hold if $\varrho$ is taken modulo $\mu$ and $\varrho_1$ modulo $\mu_1$.

\NFolio{3}{591}Since the congruence
\[\frac{2\varrho}{\mu} + \frac{2\varrho_1}{\mu_1} \equiv 1 \pmod{2,\,\omega}\]
is impossible, as we can show just as above (p.~587)\Sic{3x835}, the necessary and sufficient condition for equation \Go{\Here-e-3-158-3}{(3)} is
\Weq{}{4}{\frac{2(\mu_1\varrho - \mu\varrho_1)}{\mu\mu_1} \equiv 0 \pmod{2,\,\omega}.}
It follows that
\Weq{e-3-158-5}{5}{\mu\varrho_1 \equiv \mu_1\varrho \pmod{\mu\mu_1},}
and this is possible only if
\Weq{e-3-158-6}{6}{\varrho \equiv 0 \pmod{\mathfrak{a}}, \quad \varrho_1 \equiv 0 \pmod{\mathfrak{a}_1}.}

Conversely, if conditions \Go{\Here-e-3-158-5}{(5)} and \Go{\Here-e-3-158-6}{(6)} hold, then
\[\frac{2\varrho}{\mu} - \frac{2\varrho_1}{\mu_1}\]
is an integer and equation \Go{\Here-e-3-158-3}{(3)} is satisfied.

Now take an integer in $\Omega$ divisible by $\mathfrak{a}$,
\Weq{}{7}{\alpha = \mathfrak{a}\mathfrak{c},}
where $\mathfrak{c}$ is relatively prime to $\mu$ and $\mu_1$. Then, if $\varrho$ is divisible by $\mathfrak{a}$, we can determine an integer $\xi$ modulo $\mathfrak{m}$ from the congruence
\[\varrho \equiv \alpha\xi \pmod{\mu}\]
(Vol.~II, \Go{\Here-s-2-149}{\S~166}, 7); then
\Weq{}{8}{\alpha_1 = \frac{\alpha\mu_1}{\mu} = \mathfrak{a}_1\mathfrak{c}}
is an integer divisible by $\mathfrak{a}_1\mathfrak{c}$ and by no other ideal, and from \Go{\Here-e-3-158-5}{(5)} we get
\[\varrho_1 \equiv \alpha_1\xi \pmod{\mu_1}.\]

5. \emph{Thus we get the common roots of $\boldsymbol{A}_\mu(x),\Br  \boldsymbol{A}_{\mu_1}(x)$ in the form}:
\Weq{e-3-158-9}{9}{\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right) = \boldsymbol{s}\!\left(\frac{2\alpha_1\xi}{\mu_1}\right),}
\emph{where $\xi$ runs through a complete system of residues modulo $\mathfrak{m}$}.

\emph{Here $\mathfrak{m}$ can be any odd ideal in $\Omega$.}

For given any such ideal, we can choose two numbers $\mu, \mu_1$ of the form \Go{\Here-e-3-158-2}{(2)} and then choose $\omega$ among the equivalent numbers so that $a$ is odd and relatively prime to $\mu\mu_1$.

\NFolio{3}{592}If we find the greatest common divisor of $\boldsymbol{A}_\mu$ and $\boldsymbol{A}_{\mu_1}$, we get an integral function $\boldsymbol{A}_{\mathfrak{m}}$ whose coefficients are integers in $\mathfrak{L}$ and whose roots are the quantities \Go{\Here-e-3-158-9}{(9)}. Finally, if we remove from $\boldsymbol{A}_{\mathfrak{m}}$ the factors it has in common with any $\boldsymbol{A}_{\mathfrak{m}'}$ for which $\mathfrak{m}'$ is a proper divisor of $\mathfrak{m}$, we get an integral function
\Weq{e-3-158-10}{10}{T_{\mathfrak{m}}(x) = x^{\nu} - \tau_{\nu-1}x^{\nu-1} + \tau_{\nu-2}x^{\nu-2} - \cdots \pm \tau_0,}
whose only roots are those among the quantities \Go{\Here-e-3-158-9}{(9)}\Sic{3x838} for which $\xi$ is relatively prime to $\mathfrak{m}$.

The degree $\nu$ of this function can be determined by Vol.~II, \S~168. We shall call it the \emph{ideal division function}. Its coefficients are \emph{integers} of the field $\mathfrak{L}$, and in particular
\Weq{e-3-158-11}{11}{\tau_0 = \prod\limits^{\xi}\,\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right),}
where $\xi$ runs through a complete system of incongruent numbers coprime to $\mathfrak{m}$.

The roots of $T_{\mathfrak{m}}(x)$ occur in equal and opposite pairs, and we get an equation of degree $\tfrac{1}{2}\nu$ for the quantity
\[\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right)^{2}.\]

Adjoining these quantities to the field $\mathfrak{L}$ gives a field $\mathfrak{T}_{\mathfrak{m}}$, which we also call a division field. It is obtained from the division field of \Go{\Here-s-3-154}{\S~154} by adjoining $\varkappa$. The group of this field is contained in the group of numbers $\xi \pmod{\mathfrak{m}}$, as follows easily from the multiplication formulas.

We note also that by applying the addition theorem we can reduce the general division field $\mathfrak{T}_{\mathfrak{m}}$ to the case in which $\mathfrak{m}$ is a power of a prime ideal in $\Omega$.

\WSec{3}{159}{Prime ideals.}{Prime ideals.}
6. \emph{If $\eta$ is a fractional number of the field $\Omega$ with odd ideal denominator $\mathfrak{a}$ in reduced form, and if $\mathfrak{m}$ is an ideal relatively prime to $\mathfrak{a}$, then the integer $\boldsymbol{s}(\eta)$ is relatively prime to $\mathfrak{m}$.}

For take an integer $\mu$ in $\Omega$ divisible by $\mathfrak{a}$ and coprime to $2\mathfrak{m}$. Then $\mu\eta$ is an integer. In the product \Go{\Here-e-3-157-23}{\S~157, (23)},
\Weq{e-3-159-1}{1}{\Folio{3}{593}\mu = \prod\limits^{\varrho}\,\boldsymbol{s}\!\left(\frac{2\varrho}{\mu}\right),}
there is a number $2\varrho$ congruent to $\mu\eta$ modulo $\mu$. Consequently $\boldsymbol{s}(\eta)$ is a divisor of $\mu$ and is therefore relatively prime to $\mathfrak{m}$, as we wanted to prove.

Let us now suppose that in formula \Go{\Here-e-3-158-11}{(11), \S~158},
\Weq{e-3-159-2}{2}{\tau_0 = \prod\limits^{\xi}\,\boldsymbol{s}\!\left(\frac{2\alpha\xi}{\mu}\right),}
$\mathfrak{m}$ is a \emph{prime ideal of the field} $\Omega$, and accordingly put $\mathfrak{m} = \mathfrak{p}$, so that $\xi$ runs through a complete system of residues modulo $\mathfrak{p}$, excluding zero.

If we then take $\mu$ to be divisible only by the first power of $\mathfrak{p}$ and not by an arbitrarily chosen other prime ideal $\mathfrak{p}'$, then by theorem 6 $\tau_0$ cannot be divisible by $\mathfrak{p}'$. Now $\tau_0$ depends only on the ideal $\mathfrak{p}$ and not on how the number $\mu$ is otherwise chosen. Consequently, by theorem 6, $\tau_0$ is divisible by no prime ideal other than $\mathfrak{p}$. But neither can a higher power than the first of $\mathfrak{p}$ divide $\tau_0$, for the factors of the product \Go{\Here-e-3-159-2}{(2)} all occur among the factors of the product \Go{\Here-e-3-159-1}{(1)}\Sic{3x840}, and consequently $\mu$ is divisible by $\tau_0$. We can therefore simply put
\Weq{}{3}{\tau_0 = \mathfrak{p},}
and since $\tau_0$ is a number in the field $\mathfrak{L}$, \emph{it follows}:

7. \emph{Every odd prime ideal of the field $\Omega$ is a principal ideal in the field $\mathfrak{L}$.}

Nor does the assumption that $\mu$ had to be relatively prime to $a$ restrict this theorem. For given $\mathfrak{p}$, we can choose one of the equivalent forms $(a, b, c)$ for which this requirement is met, without changing $\lambda$.

This does not yet prove, however, that $\mathfrak{p}$ is a principal ideal in the class field $\mathfrak{K}(\Delta)$ itself. At any rate, this follows only in the case $\Delta \equiv 1 \pmod{8}$, where $\mathfrak{K}$ is identical with $\mathfrak{L}$\footnote{Cf. \Go{\Here-s-3-122}{\S~122}, where the case of the prime 2 is also settled.}.

By theorem 3, \Go{\Here-s-3-157}{\S~157}, the factors of the product \Go{\Here-e-3-159-2}{(2)} are all associated with one another. There are $N(\mathfrak{p}) - 1$ of them, so we can also put
\Weq{}{4}{\mathfrak{p} = \Bigl[\boldsymbol{s}\!\left(\frac{2\alpha}{\mu}\right)\Bigr]^{N(\mathfrak{p})-1}.}

\NextFolio{3}{594}\WSec{3}{160}{Prime ideals of the first degree in $\mathfrak{T}_{\mathfrak{m}}$.}{Prime ideals of the first degree in T m.}
The first thing, then, is to find the prime numbers $p$ that split in the field $\mathfrak{L}$ into prime ideals of the first degree. By \Go{\Here-s-3-122}{\S~122} and \Go{\Here-s-3-156}{\S~156}, these are the prime numbers $p$ that can be represented by the principal form of discriminant $D = 4\Delta$ or $16\Delta$. They are of the form
\[\begin{aligned}
1) \quad & p = y^2 - \Delta x^2, \qquad \Delta \equiv 0 \pmod{4} \text{ or } \equiv 1 \pmod{8},\\
2) \quad & p = y^2 - 4\Delta x^2, \qquad \Delta \equiv 5 \pmod{8}.
\end{aligned}\]

If $\Delta \equiv 1 \pmod{8}$, the third coefficient of the form $(a, b, c)$ must be even. If $\Delta \equiv 0 \pmod{4}$, we can take $c$ to be even, passing if necessary to the parallel form $(a, b+2a, a+b+c)$. Thus if $p$ splits into the two prime factors $\pi, \pi'$, then
\Weq{e-3-160-1}{1}{\begin{aligned}
1) \quad & \pi = y + x\sqrt{\Delta},\\
2) \quad & \pi = y + 2x\sqrt{\Delta},
\end{aligned}}
and to apply the multiplication formula \Go{\Here-e-3-157-10}{\S~157, (10)}, \Go{\Here-e-3-157-17}{(17)} to $\mu = \pi$, we must in the latter case replace $x$ by $2x$. Thus in every case we can take $cx$ to be even and hence $\varepsilon = \pm 1$.

The conditions modulo 2 implicit in the representations \Go{\Here-e-3-160-1}{(1)}, 1), 2) can be combined into the single condition
\[\pi \equiv 1 \pmod{2}.\]

If $N(\pi) = p$, let us put, for the moment and for brevity,
\Weq{}{2}{\begin{aligned}
\varphi(x) &= A_1x + A_3x^3 + \cdots + A_{p-2}x^{p-2} + x^p,\\
\psi(x) &= 1 + A_{p-2}x^2 + \cdots + A_3x^{p-3} + A_1x^{p-1}.
\end{aligned}}
Then by \Go{\Here-e-3-157-18}{\S~157, (18)}, \Go{\Here-e-3-157-19}{(19)},
\Weq{}{3}{A_1 = \pm\pi,}
and
\Weq{e-3-160-4}{4}{\pm \boldsymbol{s}(\pi u) = \frac{\varphi(\boldsymbol{s})}{\psi(\boldsymbol{s})},}
and differentiation with respect to $u$ gives
\Weq{e-3-160-5}{5}{\pm \frac{\pi \boldsymbol{s}'(\pi u)}{\boldsymbol{s}'(u)} = \frac{\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi(\boldsymbol{s})\psi'(\boldsymbol{s})}{\psi(\boldsymbol{s})^2}.}

But by \Go{\Here-e-3-155-5}{\S~155, (5)},
\[\boldsymbol{s}'(u)^2 = 1 - \tfrac{1}{4}\lambda \boldsymbol{s}^2 + \boldsymbol{s}^4,\]
\NFolio{3}{595}and by squaring \Go{\Here-e-3-160-5}{(5)} and using \Go{\Here-e-3-160-4}{(4)} we get
\[\pi^2 \frac{4\varphi(\boldsymbol{s})^4 - \lambda\varphi(\boldsymbol{s})^2\psi(\boldsymbol{s})^2 + 4\psi(\boldsymbol{s})^4}{4 - \lambda \boldsymbol{s}^2 + 4\boldsymbol{s}^4} = [\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi(\boldsymbol{s})\psi'(\boldsymbol{s})]^2.
\Sic{3x842}\Sic{3x841}\]

Since the right-hand side is an integral function of $\boldsymbol{s}$, the numerator on the left must be divisible by the denominator (which we can also see by considering the zeros), and it follows that
\[\pi^2 \Phi = [\varphi'(\boldsymbol{s})\psi(\boldsymbol{s}) - \varphi(\boldsymbol{s})\psi'(\boldsymbol{s})]^2,\]
where $\Phi$ is an integral function of $\boldsymbol{s}$ whose coefficients are integers in $\mathfrak{L}$. Thus $\Phi$ must be the square of an integral function whose coefficients are likewise integral algebraic numbers (Vol.~I, \Go{\Here-s-1-2}{\S~2}; Vol.~II, \Go{\Here-s-2-142}{\S~159}), and for a variable $x$ this gives
\Weq{e-3-160-6}{6}{\varphi'(x)\psi(x) - \psi'(x)\varphi(x) \equiv 0 \pmod{\pi}.}

We can now prove that the coefficients $A_1, A_3, A_5, \ldots, A_{p-2}$ are all divisible by $\pi$.

We already know this for $A_1$. Suppose, then, that it has been proved for
\[A_1, A_3, \ldots, A_{2\nu-1} \quad (2\nu+1 < p).\]
It follows that
\[\begin{aligned}
\varphi(x) &\equiv A_{2\nu+1}x^{2\nu+1} + \cdots\\
\varphi'(x) &\equiv (2\nu+1)A_{2\nu+1}x^{2\nu} + \cdots \pmod{\pi}\\
\psi(x) &\equiv 1 + A_{p-2}x^2 + \cdots\\
\psi'(x) &\equiv 2A_{p-2}x + \cdots.
\end{aligned}\]

If, then, we look for the coefficient of $x^{2\nu}$ in \Go{\Here-e-3-160-6}{(6)}, we get
\[(2\nu+1)A_{2\nu+1} \equiv 0 \pmod{\pi}.\]

Since $2\nu+1 < p$ and $p$ is a prime number, $2\nu+1$ is relatively prime to $\pi$, and hence
\Weq{}{7}{A_{2\nu+1} \equiv 0 \pmod{\pi}.}

If in \Go{\Here-e-3-160-4}{(4)} we substitute one of the values $2\alpha\xi/\mu$, \Go{\Here-e-3-158-9}{\S~158, (9)}, for $u$, then $\boldsymbol{s}(u)$ becomes a root of the ideal division equation \Go{\Here-e-3-158-10}{\S~158, (10)}, and it follows that
\[\pm \boldsymbol{s}(\pi u) \equiv [\boldsymbol{s}(u)]^p \pmod{\pi},\]
or, on squaring,
\Weq{}{8}{\boldsymbol{s}(\pi u)^2 \equiv [\boldsymbol{s}(u)]^{2p} \pmod{\pi}.}

In particular, then,
\Weq{}{9}{\boldsymbol{s}(u)^2 \equiv \boldsymbol{s}(u)^{2p} \pmod{\pi},}
if
\Weq{e-3-160-10}{10}{\pi \equiv \pm 1 \pmod{\mathfrak{m}}}
\NFolio{3}{596}holds. The number $\boldsymbol{s}(u)^2$ generates the field $\mathfrak{T}_{\mathfrak{m}}$. Moreover, by \Go{\Here-s-3-122}{\S~122}, for every number $\varrho$ in $\mathfrak{L}$ we have
\Weq{}{11}{\varrho \equiv \varrho^{p} \pmod{\mathfrak{P}},}
if $\mathfrak{P}$ is a prime ideal in $\mathfrak{L}$ dividing $\pi$, and consequently for every integer $\tau$ in $\mathfrak{T}_{\mathfrak{m}}$, if $\mathfrak{P}'$ is a prime ideal in $\mathfrak{T}_{\mathfrak{m}}$, we have
\Weq{}{12}{\tau^{p} \equiv \tau \pmod{\mathfrak{P}'},}
provided conditions \Go{\Here-e-3-160-10}{(10)} and \Go{\Here-e-3-160-1}{(1)} hold.

This gives:

8. \emph{In order that a prime number $\pi$ existing in $\Omega$ split into prime ideals of the first degree in the field $\mathfrak{T}_{\mathfrak{m}}$, it is necessary and sufficient that}
\[\begin{aligned}
\pi &\equiv 1 \pmod{2}, \\
\pi &\equiv \pm 1 \pmod{\mathfrak{m}}.
\end{aligned}\]

We leave aside a certain finite number of prime numbers (those that divide the discriminants of the equations that occur).

\WSec{3}{161}{Number groups and ideal groups.}{Number groups and ideal groups.}
As in \Go{\Here-s-3-98}{\S~98} and \Go{\Here-s-3-106}{\S~106}, I denote by $O$ the totality of the integers and fractional numbers of the quadratic field $\Omega$, excluding all numbers that are not coprime to an arbitrarily chosen $S$. $S$ can be a rational number, a number in $\Omega$, or an ideal. I shall call it the \Example{42}\emph{excludent}. In the three papers ``über Zahlgruppen in algebraischen Körpern''\footnote{Mathematische Annalen vol.~48, 49, 50.} I used the name \Example{175}\emph{number groups} for certain systems of numbers from $O$, defined by requiring that the \emph{product} and the \emph{quotient} of any two numbers in such a group belong to that same group. Such a number group can never contain zero, but it certainly contains 1\footnote{Fueter calls these groups ``\emph{number rays}''. Cf. Fueter, Die Theorie der Zahlstrahlen I, II; Crelle, vol.~130, 132.}.

In the same sense we can also speak of \emph{ideal groups}, which can have an excludent of their own. Of course fractional ideals occur here too, and the representation by \emph{functionals} is not without its uses (Vol.~II, \Go{\Here-s-2-151}{\S~169}).

\NFolio{3}{597}The totality of the integers and fractional numbers of the field $\Omega$, to which we assign an arbitrary excludent $S$, forms the number group $O$, and in the same sense the totality $\overline{O}$ of the ideals forms an \emph{ideal group}.

Likewise, the totality of the \emph{numerical units} forms a number group $E$, and the totality of the \emph{functional units} an ideal group $\overline{E}$.

We multiply two groups $A$ and $B$ to form their product $AB$ by multiplying each element of $A$ by each element of $B$. If $A$ is a number group, then $\overline{E}A$ is an ideal group. But it contains only principal ideals and so can be called a \emph{principal ideal group}.

If the whole group $O$ decomposes into a \emph{finite number of cosets} of $A$,
\Weq{}{1}{O = A\alpha_1 + A\alpha_2 + \cdots + A\alpha_j,}
then the number $j$ is called the index of $A$ and is denoted by
\Weq{}{2}{j = (O, A)}
(as in \Go{\Here-s-3-100}{\S~100}).

We state the first theorem:

1. \emph{If $A$ is a number group of finite index $j$, and $\eta$ is any number in $O$, then $\eta^j$ belongs to $A$.}

For among the infinite sequence of powers $1, \eta, \eta^2, \eta^3, \dots$, there must be two distinct terms in the same coset $A\alpha_i$, and their quotient, which is itself a power of $\eta$, belongs to $A$. The least exponent $r$ for which $\eta^r$ belongs to $A$ is found in the usual way to be a divisor of $j$.

2. \emph{If $A$ is a number group of finite index, then the ideal group $\overline{O}$ can also be decomposed into a finite number of cosets of $\overline{E}A$}:
\Weq{e-3-161-3}{3}{\begin{aligned}
\overline{O} &= \overline{A}_1 + \overline{A}_2 + \cdots + \overline{A}_h,\\
&= A\mathfrak{a}_1 + A\mathfrak{a}_2 + \cdots + A\mathfrak{a}_h,
\end{aligned}}
and here we can choose $\mathfrak{a}_1,\Br  \mathfrak{a}_2,\Br  \dots,\Br  \mathfrak{a}_h$ to be \emph{integral ideals} in $\overline{O}$, since by 1, we can turn any fractional ideal in $\overline{O}$ into an integral ideal by multiplying it by a number in $A$. We need only choose for $\eta$ a number divisible by the denominator of the ideal and multiply by a sufficiently high power of $\eta$.

\NFolio{3}{598}The number
\Weq{}{4}{h = (\overline{O},\, \overline{E}A)}
is called the \emph{class number of the field $\Omega$ with respect to $A$}, and the system $A\mathfrak{a}_1,\Br  A\mathfrak{a}_2,\Br  \ldots,\Br  A\mathfrak{a}_h$ the \emph{ideal classes with respect to $A$}. We can prove theorem 2 by the general theorems on groups in \Go{\Here-s-3-100}{\S~100}, 12. They give
\[\begin{aligned}
(\overline{O},\, \overline{E}A) &= (\overline{O},\, \overline{E}O)\,(\overline{E}O,\, \overline{E}A), \\
(\overline{E}O,\, \overline{E}A) &= (\overline{E}O,\, \overline{E}EA) = (O,\, EA), \\
(O,\, EA)\,(EA,\, A) &= (O,\, A), \\
(EA,\, A) &= (E,\, E'),
\end{aligned}\]
where $E'$ denotes the group of numerical units contained in $A$. Consequently
\Weq{}{5}{(\overline{O},\, \overline{E}A) = (\overline{O},\, \overline{E}O)\,\dfrac{(O,\, A)}{(E,\, E')},}
and $(\overline{O},\, \overline{E}O)$ is the number of absolute ideal classes in $\Omega$, hence a finite number. The number $(E,\, E')$ in a quadratic field of negative discriminant is 1 if $-1$ occurs in $A$ and 2 if $-1$ does not occur in $A$; only in the two exceptional cases $\Delta = -4$, $\Delta = -3$ can it rise to 4 or 6.

If $\mathfrak{a}_1, \mathfrak{a}_1'$ belong to a class $\overline{A_1}$ and $\mathfrak{a}_2, \mathfrak{a}_2'$ to a class $\overline{A_2}$, then the products $\mathfrak{a}_1 \mathfrak{a}_2$ and $\mathfrak{a}_1' \mathfrak{a}_2'$ belong to \emph{the same class}, which we call the class $\overline{A_1}\,\overline{A_2}$. Thus the classes can be composed and form a finite Abelian group in which the principal class $\overline{E}A$ is the identity.

A number group $A$ is to be called a \emph{congruence group} if it consists not merely of individual numbers but of whole \emph{number classes} for a modulus $M$, that is, if $\alpha$ belongs to $A$, then all numbers congruent to $\alpha$ modulo $M$ must also belong to $A$; $M$ is to be called the \emph{modulus of the congruence group}. A congruence group always has finite index, since there are only finitely many number classes modulo $M$ to begin with. Instead of $M$ we can also choose any multiple of $M$ as modulus. Thus we gain no more general a notion by taking an ideal for $M$. We can even take $M$ to be a natural number.

If an ideal $\mathfrak{m}$ is relatively prime to $M$, then in every number class represented by $\alpha$ we can determine a number $\alpha_0$ from the congruence
\Weq{e-3-161-6}{6}{\Folio{3}{599}\alpha_0 = \alpha + M\vartheta \equiv 0 \pmod{\mathfrak{m}},}
where $\vartheta$ is an integer in $\Omega$.

It follows that every prime ideal $\mathfrak{e}$ dividing the excludent must divide $M$, since otherwise $\alpha_0$ for $\mathfrak{m} = \mathfrak{e}$ would be divisible by $\mathfrak{e}$.

If $\alpha$ and $M$ have a common divisor, then all numbers of the form $\alpha + M\xi$, where $\xi$ is an arbitrary number, have the same common divisor with $M$. But there are also numbers in $A$ that are relatively prime to $M$, for example the number 1. The following theorem holds:

3. \emph{If $\mathfrak{m}$ is relatively prime to $M$, we can find in $A$ an integer $\alpha_0 = \mathfrak{m}\mathfrak{n}$ divisible by $\mathfrak{m}$, such that $\mathfrak{n}$ is relatively prime to $M$ and to an arbitrarily given ideal $\mathfrak{c}$.}

For if by \Go{\Here-e-3-161-6}{(6)} we have found a number
\[\alpha_0 = \mathfrak{m}\mathfrak{n}\]
divisible by $\mathfrak{m}$ and coprime to $M$, we get other such numbers
\[\alpha_0' = \alpha_0 + M\xi = \mathfrak{m}\mathfrak{n}'\]
whenever
\[\xi = \mathfrak{m}\mathfrak{x}\]
is any integer divisible by $\mathfrak{m}$. If $\mathfrak{q}$ is a prime ideal dividing $\mathfrak{c}$ but not $\alpha_0$, take $\mathfrak{x}$ to be divisible by $\mathfrak{q}$; then $\mathfrak{n}'$ is not divisible by $\mathfrak{q}$. But if $\mathfrak{q}$ divides both $\mathfrak{c}$ and $\alpha_0$, take $\mathfrak{x}$ not divisible by $\mathfrak{q}$; then $\mathfrak{n}'$ is not divisible by $\mathfrak{q}$ either.

From this it follows:

4. \emph{If $\mathfrak{m}$ is any ideal coprime to $M$, then in every ideal class $\overline{A_\nu}$ there are ideals relatively prime to $\mathfrak{m}$.}

To prove this, take an ideal $\mathfrak{b}$ in the class $(\overline{A_\nu})^{-1}$ and by 3, choose a number
\[\alpha = \mathfrak{a}\mathfrak{b}\]
so that $\mathfrak{a}$ is relatively prime to $\mathfrak{m}$; then $\mathfrak{a}$ belongs to the class $\overline{A_\nu}$ and meets the requirement of theorem 4.

\WSec{3}{162}{The ideals of the principal class divisible by an ideal.}{The ideals of the principal class divisible by an ideal.}
\emph{Now let $\Omega$ stand for the quadratic field with negative fundamental number $\Delta$.}

\NFolio{3}{600}In this field let $A$ be a congruence group with modulus $M$ and excludent $S$. As we have seen, the group $A$ contains infinitely many \emph{integers}. We ask for the number $T(t)$ of integers in $A$ that are divisible by any given integral ideal $\mathfrak{m}$ coprime to $M$ and whose norm is no greater than the positive number $t$.

Let $(\alpha_1, \alpha_2)$ be a basis of $\mathfrak{m}$, so that by \Go{\Here-e-3-91-11}{\S~91, (11)},
\Weq{}{1}{\alpha_1 = a_{22}\,a, \quad \alpha_2 = a_{22}\,\dfrac{b + \sqrt{\Delta}}{2}.}
Here $a_{22}$ is the greatest rational integer dividing $\mathfrak{m}$, and $a_{22}\,a$ the least rational integer divisible by $\mathfrak{m}$; $b$ is a root of the congruence
\[b^2 \equiv \Delta \pmod{4a},\]
and
\Weq{}{2}{\Delta = b^2 - 4ac;}
\Weq{e-3-162-3}{3}{\Tight N(\mathfrak{m}) = a_{22}^2\,a.}
Since $\mathfrak{m}$ is assumed to be relatively prime to $M$, we can by \Go{\Here-e-3-161-6}{\S~161, (6)} determine in each number class modulo $M$ occurring in $A$ a number $\alpha_0$ divisible by $\mathfrak{m}$. This number has the form
\[\alpha_0 = x_0\alpha_1 + y_0\alpha_2,\]
and if we put
\Weq{}{4}{\begin{aligned} \alpha &= \alpha_0 + M(x\alpha_1 + y\alpha_2) \\ &= (x_0 + Mx)\alpha_1 + (y_0 + My)\alpha_2 \end{aligned}}
and let $x, y$ run through all positive and negative rational integers, then $\alpha$ runs through all integers of the group $A$ divisible by $\mathfrak{m}$ and congruent to $\alpha_0$ modulo $M$.

To get all the integers in $A$ divisible by $\mathfrak{m}$, we have to find a complete system of residues modulo $M$ in $\Omega$ and select from it the numbers $\alpha_0$ belonging to $A$ and divisible by $\mathfrak{m}$.

If the norm of this number $\alpha$ is not to exceed $t$, then, denoting the quadratic form
\[a x^2 + b x y + c y^2\]
by $\varphi(x, y)$, we get the condition
\[\varphi(x_0 + Mx, \; y_0 + My) \leqq \dfrac{t}{a_{22}^2\,a}, \qquad [\S\,91, (2), (4)].\]

\NFolio{3}{601}Take a rectangular coordinate system $X, Y$ in a plane and call the points with coordinates
\[X = (x_0 + Mx)\, a_{22}\, \sqrt{\dfrac{a}{t}},\]
\[\Tight Y = (y_0 + My)\, a_{22}\, \sqrt{\dfrac{a}{t}},\]
\emph{lattice points}, where $x_0, y_0$ are held fixed and $x, y$ run through all rational integers. This lattice divides the plane into squares of area
\[\delta^2 = M^2\, \dfrac{a_{22}^2\, a}{t},\]
and if $T_0$ is the number of lattice points inside the ellipse
\[\varphi(X, Y) = 1\]
or on its boundary, then the limit of $T_0\,\delta^2$ as $t$ increases without bound is the area of this ellipse, and thus equals $\dfrac{2\pi}{\sqrt{-\Delta}}$\Sic{3x845}.

If we also take into account the elements of area $\delta^2$ cut by the boundary of the ellipse, which give us a measure of the error in finding its area, we have
\Weq{e-3-162-5}{5}{T_0 = \dfrac{2\pi t}{M^2\, a_{22}^2\, a\, \sqrt{-\Delta}} + R_0\sqrt{t},}
where $R_0$ is a quantity that remains finite as $t$ increases without bound [Vol.~II, \Go{\Here-s-2-189}{\S~194}, (6)].

We get such an expression for each $\alpha_0$, and adding all these expressions and using \Go{\Here-e-3-162-3}{(3)} gives the theorem:

\emph{Let $A$ be a congruence group with modulus $M$ and $\mathfrak{m}$ an ideal in $\Omega$ coprime to $M$, and let $T$ be the number of integers in $A$ that are divisible by $\mathfrak{m}$\Sic{3x846} and whose norm does not exceed $t$. Then}
\Weq{e-3-162-6}{6}{T = \dfrac{g t}{N(\mathfrak{m})} + R\sqrt{t},}
\emph{where $g$ is a nonzero number independent of $\mathfrak{m}$ and $t$, and $R$, which remains finite as $t$ increases\Sic{3x844} without bound, is a} \emph{function of $t$.}

\NFolio{3}{602}By \Go{\Here-e-3-162-5}{(5)} the constant $g$ is given more precisely by
\Weq{}{7}{g = \frac{2\gamma\,\pi}{M^2\sqrt{-\Delta}},}
where $\gamma$ is the number of number classes modulo $M$ contained in $A$.

If instead we want $T$ to mean the number of integral ideals of the principal class $\overline{E}A$ whose norm does not exceed $t$, \Go{\Here-e-3-162-6}{(6)} still holds, except that if $-1$ occurs in $A$, we must halve $g$, and in the two exceptional cases $\Delta = -4$, $\Delta = -3$, we may even have to divide it by 4 or by 6.

\WSec{3}{163}{The Dirichlet sums.}{The Dirichlet sums.}
Now let $\overline{O}$ denote the ideal group of all ideals in $\Omega$ (subject to the excludent $S$); let $A$ be a congruence group and
\Weq{}{1}{\overline{A} = \overline{E}A,}
the group of the corresponding principal ideals. Following \Go{\Here-e-3-161-3}{\S~161, (3)}, we decompose $\overline{O}$ into \emph{classes} with respect to $A$,
\Weq{}{2}{\overline{O} = \overline{A}_1 + \overline{A}_2 + \cdots + \overline{A}_h,}
and consider the sums
\Weq{e-3-163-3}{3}{S_i = \sum\limits^{\mathfrak{a}_i}\frac{1}{(N\mathfrak{a}_i)^s},}
where $s$ is a positive variable $> 1$ and $\mathfrak{a}_i$ runs through all the integral ideals of a class $\overline{A}_i$.

We transform the sums $S_i$ as follows:

Since $N(\mathfrak{a}_i)$ must be one of the numbers 1, 2, 3, \dots, we denote by $a_\nu$ the number of ideals in the class $\overline{A}_i$ with norm $= \nu$, and get
\Weq{}{4}{S_i = a_1 + \frac{a_2}{2^s} + \frac{a_3}{3^s} + \frac{a_4}{4^s} + \cdots;}
if a number $\nu$ does not occur among the $N(\mathfrak{a}_i)$, we are to put $a_\nu = 0$. If $Z(\nu)$ denotes the number of ideals in the class $\overline{A}_i$ whose norm does not exceed $\nu$, then formula \Go{\Here-e-3-162-6}{(6) of the preceding section} gives us a limiting value for $Z(\nu)$:
\NFolio{3}{603}By \Go{\Here-s-3-161}{\S~161}, 4, we take an ideal $\mathfrak{m}$ coprime to $M$ in the class $(A_i)^{-1}$, and in
\Weq{}{5}{\mathfrak{m}\,\mathfrak{a}_i = \overline{\alpha}}
we let $\mathfrak{a}_i$ run through the ideals in the class $\overline{A}_i$, and consequently $\overline{\alpha}$ through the ideals of the principal class divisible by $\mathfrak{m}$; if then
\[N(\mathfrak{a}_i) \leqq \nu,\]
we have
\[N(\mathfrak{m})\,N(\mathfrak{a}_i) = N(\alpha) \leqq \nu\,N(\mathfrak{m}).\]
If, as before, $T$ denotes the number of ideals of the principal class divisible by $\mathfrak{m}$ whose norm does not exceed $t$, then, putting $t = \nu N(\mathfrak{m})$, we have
\[Z(\nu) = T,\]
and from \Go{\Here-e-3-162-6}{\S~162, (6)} we get
\Weq{e-3-163-6}{6}{Z(\nu) = g\nu + R_\nu\sqrt{\nu},}
where $g$ is a number that is the same for all classes $\overline{A}_i$, and $R_\nu$ denotes a function of $\nu$ that does not become infinite as $\nu$ increases without bound.

By the definition of $a_\nu$, we have
\Weq{}{7}{a_\nu = Z(\nu) - Z(\nu - 1), \quad Z(0) = 0,}
and consequently
\Weq{}{8}{S_i = \sum\limits_{1,\,\infty}^{\nu}\frac{Z(\nu) - Z(\nu - 1)}{\nu^s}.\Sic{3x848}}

Substituting the expression \Go{\Here-e-3-163-6}{(6)} for $Z(\nu)$, we get
\Weq{e-3-163-9}{9}{S_i = g\sum\frac{1}{\nu^s} + \sum R_\nu\sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right).}

The second term of this sum,
\[\sum R_\nu\sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right),\]
is absolutely convergent so long as $s > \frac{1}{2}$ and is therefore a continuous function of $s$ that at $s = 1$ becomes
\[\sum\limits_{1,\,\infty}\frac{R_\nu}{\sqrt{\nu}\,(\nu+1)};\]
for
\[\Lim\limits_{\nu=\infty} \nu^{s+\frac{1}{2}} R_\nu \sqrt{\nu}\left(\frac{1}{\nu^s} - \frac{1}{(\nu+1)^s}\right) = s\Lim R_\nu\]
\NFolio{3}{604}is finite. The first sum in \Go{\Here-e-3-163-9}{(9)} is
\Weq{}{10}{\sum\frac{1}{\nu^s} = \frac{1}{s-1} + C_s,}
where $C_s$ remains finite at $s = 1$, taking the value of Euler's constant $0{.}5772\dots$ (Vol.~II, p.~723).

Taking this into account, we get from \Go{\Here-e-3-163-9}{(9)} the result:

5. \emph{If $S_i$ has the meaning given in \Go{\Here-e-3-163-3}{(3)}, then}
\Weq{e-3-163-11}{11}{S_i = \frac{g}{s-1} + C_i,}
\emph{where $g$ is a nonzero constant independent of the particular class $\overline{A}_i$, and $C_i$ is a function of $s$ depending on $\overline{A}_i$ that remains finite at $s = 1$.}

The group of order $h$ of the ideal classes $\overline{A}_i$\Sic{3x849} is Abelian, and there are therefore $h$ characters $\chi_\varkappa(\overline{A}_i)$, all of them $h$th roots of unity, including the \emph{principal character} $\chi_1$, with value $= 1$ for every class. Likewise every character has the value $+1$ for the principal class $\overline{A}_1$. For these characters the following theorems hold:
\Weq{e-3-163-12}{12}{\begin{aligned}
&\sum\limits^{i}\chi_\varkappa(\overline{A}_i) = 0, \quad \sum\limits^{\varkappa}\chi_\varkappa(\overline{A}_i) = 0, \\
&\varkappa = 2,3,\dots,h, \quad i = 2,3,\dots,h, \\
&\sum\limits^{i}\chi_1(\overline{A}_i) = h, \quad \sum\limits^{\varkappa}\chi_\varkappa(\overline{A}_1) = h
\end{aligned}}
(Vol.~II, \Go{\Here-s-2-11}{\S~13}). If the \emph{integral ideal} $\mathfrak{a}$ in $\overline{O}$ belongs to the class $\overline{A}$, we put, for each $\chi$,
\Weq{e-3-163-13}{13}{\chi(\mathfrak{a}) = \chi(\overline{A}),}
and have thus defined the \emph{characters with respect to the group} $A$ for each ideal in $\overline{O}$. For any two ideals $\mathfrak{a}$ and $\mathfrak{b}$ in $\overline{O}$ we have the relation
\Weq{e-3-163-14}{14}{\chi(\mathfrak{a})\,\chi(\mathfrak{b}) = \chi(\mathfrak{ab}).}

Now from the $S_i$ we form the $h$ sums
\Weq{}{15}{Q_\varkappa = \sum\limits^{i}\chi_\varkappa(\overline{A}_i)\,S_i,}
which by \Go{\Here-e-3-163-3}{(3)} and \Go{\Here-e-3-163-13}{(13)} we can also write as
\Weq{e-3-163-16}{16}{Q = \sum\limits^{\mathfrak{a}}\frac{\chi(\mathfrak{a})}{(N\mathfrak{a})^s}.}

\NFolio{3}{605}Here $\chi$ can be any of the characters $\chi_\varkappa$, and the sum extends over all ideals $\mathfrak{a}$ of $\overline{O}$. By \Go{\Here-e-3-163-11}{(11)}, if we put
\[G_\varkappa = \sum\limits^{i}\chi_\varkappa(\overline{A}_i)\,C_i,\]
we have
\Weq{e-3-163-17}{17}{\begin{aligned}
Q_1 &= \frac{hg}{s-1} + G_1, \\
Q_\varkappa &= G_\varkappa, \quad \varkappa > 1,
\end{aligned}\Sic{3x851}}
where $G_1, G_2, \dots, G_h$ are \emph{functions of $s$ that retain a finite value at $s = 1$.}

We can transform the sums $Q$ in the same way as we learned in \Go{\Here-s-2-192}{\S~197} of Vol. II.

Thus if $\mathfrak{p}$ denotes any prime ideal in $\overline{O}$,
\[\begin{aligned}
\frac{1}{1 - \chi(\mathfrak{p})N(\mathfrak{p})^{-s}} &= 1 + \chi(\mathfrak{p})N(\mathfrak{p})^{-s} + \chi(\mathfrak{p})^2 N(\mathfrak{p})^{-2s} + \cdots \\
&= 1 + \frac{\chi(\mathfrak{p})}{N(\mathfrak{p})^s} + \frac{\chi(\mathfrak{p}^2)}{N(\mathfrak{p}^2)^s} + \frac{\chi(\mathfrak{p}^3)}{N(\mathfrak{p}^3)^s} + \cdots,
\end{aligned}\]
and since all the ideals $\mathfrak{a}$ can be expressed as products of such ideals $\mathfrak{p}$, it follows that
\Weq{e-3-163-18}{18}{Q = \prod\,\frac{1}{1 - \chi(\mathfrak{p})N(\mathfrak{p})^{-s}},}
where the infinite product $\prod$ extends over all prime ideals $\mathfrak{p}$ in $\overline{O}$.

To each ideal $\mathfrak{a}$ in $\overline{O}$ there \emph{belongs} a certain exponent $\varphi$; that is, there is a certain least positive exponent $\varphi$ for which $\mathfrak{a}^\varphi$ is in the principal class $\overline{A}_1$. The number $\varphi$ is always a divisor of the class number $h$. We put
\Weq{}{19}{h = \varepsilon\varphi.}

If, in this sense, $\mathfrak{a}$ belongs to the exponent $\varphi$, then all the characters $\chi_k(\mathfrak{a})$ are $\varphi$th roots of unity, and every $\varphi$th root of unity occurs among them $\varepsilon$ times (Vol.~II, \Go{\Here-u-2-sup2}{\S~198}, 1).

Thus if $\mathfrak{p}$ belongs to the exponent $\varphi$, then
\[\begin{aligned}
&[1 - \chi_1(\mathfrak{p})N(\mathfrak{p})^{-s}][1 - \chi_2(\mathfrak{p})N(\mathfrak{p})^{-s}]\cdots[1 - \chi_h(\mathfrak{p})N(\mathfrak{p})^{-s}] \\
&\qquad = [1 - N(\mathfrak{p})^{-\varphi s}]^\varepsilon,
\end{aligned}\]
and from \Go{\Here-e-3-163-18}{(18)} we get
\Weq{e-3-163-20}{20}{Q_1 Q_2 \cdots Q_h = \prod\,\frac{1}{[1 - N(\mathfrak{p})^{-\varphi s}]^\varepsilon}.}
\NFolio{3}{606}The question now is what limit these expressions approach as we pass to $s=1$.

As for the left-hand side, it follows from \Go{\Here-e-3-163-17}{(17)} that
\Weq{e-3-163-21}{21}{\left\{\begin{aligned}
&\Lim (s-1)\,Q_1 = hg \text{ is finite and different from zero,}\\
&\Lim Q_2\,Q_3\ldots Q_h \text{ is finite (perhaps zero).}
\end{aligned}\right.}
To judge the right-hand side, we note that the prime ideals $\mathfrak{p}$ are of the first or second degree, so that $N(\mathfrak{p})$ is a natural prime number or the square of a natural prime number. We also rely on the familiar theorem of analysis that an infinite product
\[(1-q_1)\,(1-q_2)\,(1-q_3)\ldots\]
converges absolutely and has a nonzero limit if
\[q_1+q_2+q_3+\cdots\]
is an absolutely convergent series and $q_i=1$ holds for none of the factors.

We accordingly divide the prime ideals $\mathfrak{p}$ into two kinds, $\mathfrak{p}_1, \mathfrak{p}_2$; the $\mathfrak{p}_1$ are to be of the first degree and to belong to the exponent $\varphi=1$ (thus $\varepsilon=h$). The $\mathfrak{p}_2$ are to be either of the second degree or to belong to a higher exponent $\varphi$. \emph{The $\mathfrak{p}_1$, then, are the prime ideals of the first degree belonging to the principal class $\overline{A}_1$.}

Then
\[N(\mathfrak{p}_1)^{\varphi} = N(\mathfrak{p}_1) = p_1\]
is a natural prime number and
\[N(\mathfrak{p}_2)^{\varphi} = p_2^{k}\]
is at least the second (and at most the $2h$th) power of a prime number. By the theorem of analysis just mentioned, the product
\[\prod\bigl[1-N(\mathfrak{p}_2)^{-s\varphi}\bigr]^{\varepsilon}\]
is finite and nonzero at $s=1$, and \Go{\Here-e-3-163-20}{(20)} and \Go{\Here-e-3-163-21}{(21)} give the theorem:

6. \emph{The limit}
\[\Lim\limits_{s=1} \dfrac{s-1}{\prod\bigl[1-N(\mathfrak{p}_1)^{-s}\bigr]^{h}}
\Sic{3x852}\]
\emph{is finite when $\mathfrak{p}_1$ runs through the prime ideals of the first degree of the principal class $\overline{A}_1$.}

The question whether this limit can vanish is of particular interest.

\NextFolio{3}{607}\WSec{3}{164}{The class field.}{The class field.}
Suppose there is an algebraic field over $\Omega$ for the number group $A$ in the quadratic field $\Omega$. Let us denote it by $\mathfrak{K}$ or $\mathfrak{K}(A)$ and make only the following assumption about it:

7. \emph{Definition of the class field.}

\emph{The prime ideals $\mathfrak{p}_1$ of the first degree in the principal class $\overline{A}_1$, and only these, are to split again into prime ideals of the first degree in the field $\mathfrak{K}(A)$.}

Thus the only prime ideals in $\Omega$ that split into prime ideals of the first degree in $\mathfrak{K}$ are those we denoted above by $\mathfrak{p}_1$.

Any finite number of prime numbers may be excepted. They are then included in the excludent.

If $n$ is the relative degree of the field $\mathfrak{K}$ over $\Omega$ and $p$ is a natural prime number divisible by the ideals $\mathfrak{p}_1$ and $\mathfrak{P}$ in $\Omega$ and $\mathfrak{K}$, and if $N_\Omega, N_\mathfrak{K}$ denote the absolute norms in the fields $\Omega$ and $\mathfrak{K}$, then
\[N_\mathfrak{K}(\mathfrak{P}) = N_\Omega(\mathfrak{p}_1) = p, \quad N_\mathfrak{K}(\mathfrak{p}_1) = p^n,\]
and consequently $\mathfrak{p}_1$ must split in the field $\mathfrak{K}$ into $n$ prime ideals $\mathfrak{P}$:
\Weq{}{1}{\mathfrak{p}_1 = \mathfrak{P}_1 \mathfrak{P}_2 \ldots \mathfrak{P}_n.}
The prime ideals dividing the fundamental numbers of the fields $\Omega$ or $\mathfrak{K}$ are always to be excluded. Then $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$ are distinct from one another.

Whether such a field $\mathfrak{K}$ exists remains undecided for now. We want to see what can be inferred from the definition.

Since $n$ ideals $\mathfrak{P}$ divide each ideal $\mathfrak{p}_1$, we have
\Weq{e-3-164-2}{2}{\prod \left[1 - N_\Omega(\mathfrak{p}_1)^{-s}\right]^n = \prod \left[1 - N_\mathfrak{K}(\mathfrak{P})^{-s}\right],\Sic{3x853}}
where the first product extends over all ideals $\mathfrak{p}_1$ of the field $\Omega$ and the second over all prime ideals $\mathfrak{P}$ of the first degree of the field $\mathfrak{K}$. By theorem I, \Go{\Here-s-2-192}{\S~197} of Vol. II, which holds for any field,
\Weq{e-3-164-3}{3}{(s-1)\prod \frac{1}{\left[1-N_\mathfrak{K}(\mathfrak{P})^{-s}\right]}}
has a finite nonzero limit at $s=1$, which is expressed there in terms of the class number in the field $\mathfrak{K}$. For brevity, put
\Weq{}{4}{\Folio{3}{608}P = \prod \frac{1}{\left[1-N(\mathfrak{p}_1)^{-s}\right]}.}
Then by \Go{\Here-e-3-164-2}{(2)} and \Go{\Here-e-3-164-3}{(3)}, at $s=1$ we have
\Weq{e-3-164-5}{5}{(s-1)\,P^n \text{ finite and different from zero},}
and by \Go{\Here-s-3-163}{\S~163}, 6,
\Weq{}{6}{(s-1)\,P^h \text{ finite}.}
Eliminating $P$ from these, we get
\[(s-1)^{n-h} \text{ finite.}\]
Thus
\Weq{}{7}{n \geqq h.}

This gives the theorem:

8. \emph{The relative degree $n$ of the class field cannot be less than the class number $h$ of the group. If $n=h$, then $(s-1)P^h$ is not zero at $s=1$, and the sums $Q_2, Q_3, \ldots, Q_h$ are likewise nonzero.}

If we can form an equation in $\Omega$ of degree $h$ from which we can derive a field that has the characteristic properties of the class field, and if the degree of this field is no greater than $h$, then it follows that it cannot be less either, and so must be $= h$. This proves the \emph{irreducibility} of the equation in question.

This is the basis of the proof of the \emph{irreducibility of the cyclotomic equation} that we gave in \Go{\Here-u-2-sup2}{\S~198} of Vol. II. There the field of rational numbers took the place of $\Omega$. In the next chapter we shall make further applications of this.

We leave open the question whether there are groups for which the degree of the class field is greater than the class number. I think it unlikely.

We shall also prove that there can be at most \emph{one} class field. Every such field is generated by adjoining an algebraic number $\xi$ to $\Omega$.

Let $\xi$ be an \emph{integer} generating the class field $\mathfrak{K} = \Omega(\xi)$, and hence satisfying an equation
\Weq{}{8}{f(\xi) = \xi^n + \alpha_1 \xi^{n-1} + \alpha_2 \xi^{n-2} + \cdots + \alpha_n = 0}
irreducible in $\Omega$, in which $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ are integers in $\Omega$.

\NFolio{3}{609}Every integer $\eta$ of the field $\mathfrak{K}$ can be written (Vol.~I, \Go{\Here-s-1-144}{\S~151}) in the form
\[\eta = \frac{\varphi(\xi)}{f'(\xi)},\]
where $\varphi(\xi)$ has integral coefficients in $\Omega$. We can put this in the form
\Weq{e-3-164-9}{9}{\gamma\eta = \gamma_0 + \gamma_1\xi + \gamma_2\xi^2 + \cdots + \gamma_{n-1}\xi^{n-1},}
where $\gamma,\Br  \gamma_0,\Br  \gamma_1,\Br  \ldots,\Br  \gamma_{n-1}$ are integers in $\Omega$, with the first, $\gamma$, a divisor of the discriminant of $f$. We exclude the prime factors of $\gamma$ by means of the excludent.

Let

$\mathfrak{P}$ be a prime ideal of the first degree in $\mathfrak{K}$,

$\mathfrak{p}_1$ the prime ideal of the first degree in $\Omega$ divisible by $\mathfrak{P}$,

$p$ the norm of $\mathfrak{p}_1$ and of $\mathfrak{P}$;

\noindent then for every integer $\alpha$ in $\Omega$ we have
\[\alpha^p \equiv \alpha \pmod{\mathfrak{p}_1}\]
and
\Weq{e-3-164-10}{10}{\xi^p \equiv \xi \pmod{\mathfrak{P}},}
and hence by \Go{\Here-e-3-164-9}{(9)}, for every integer $\eta$ in $\mathfrak{K}$,
\[\eta^p \equiv \eta \pmod{\mathfrak{P}}.\]

9. \emph{The necessary and sufficient condition for $\Omega(\xi)$ to be a class field\Sic{3x854}, then, is that congruence \Go{\Here-e-3-164-10}{(10)} hold for every prime ideal $\mathfrak{P}$ dividing a $\mathfrak{p}_1$, and only for such an ideal.}

Now let
\[\mathfrak{K} = \Omega(\xi), \quad \mathfrak{K}' = \Omega(\xi')\]
be two class fields of the same group $A$. To begin with, it is easy to see that they must be \emph{of the same degree}. For condition \Go{\Here-e-3-164-5}{(5)} must hold for both. So if $n$ and $n'$ are their degrees, then $(s-1)^{n'-n}$ must be finite and nonzero at $s=1$, which is possible only if $n=n'$.

By composing $\mathfrak{K}$ and $\mathfrak{K}'$ we get a third field,
\[\mathfrak{K}'' = \Omega(\xi, \xi'),\]
which we shall show is also a class field.

\NFolio{3}{610}We can generate the field $\mathfrak{K}''$ by a number
\Weq{e-3-164-11}{11}{\xi'' = \alpha\xi + \alpha'\xi',}
in which $\alpha, \alpha'$ are integers in $\Omega$.

Let $\mathfrak{P}''$ be a prime ideal in $\mathfrak{K}''$ that divides a $\mathfrak{p}_1$, let $\mathfrak{P}, \mathfrak{P}'$ be the prime ideals in $\mathfrak{K}, \mathfrak{K}'$ divisible by $\mathfrak{P}''$, and let $N(\mathfrak{p}_1) = p$. Then by 9, we have
\Weq{e-3-164-12}{12}{\xi^p \equiv \xi \pmod{\mathfrak{P}}, \quad \xi'^p \equiv \xi' \pmod{\mathfrak{P}'},}
and consequently by \Go{\Here-e-3-164-11}{(11)},
\Weq{e-3-164-13}{13}{\xi''^p \equiv \alpha^p \xi^p + \alpha'^p \xi'^p \equiv \xi'' \pmod{\mathfrak{P}''}.}
Conversely, if congruence \Go{\Here-e-3-164-13}{(13)} is satisfied, congruences \Go{\Here-e-3-164-12}{(12)} follow again, since we can express $\xi$ and $\xi'$ rationally [in the form \Go{\Here-e-3-164-9}{(9)}] in terms of $\xi''$.

Thus $\mathfrak{K}''$ is also a class field, and its degree is the same as that of $\mathfrak{K}$ and $\mathfrak{K}'$. Thus $\xi$ and $\xi'$ are primitive numbers of $\mathfrak{K}''$, and consequently all these fields are identical (Vol.~I, \Go{\Here-s-1-144}{\S~151}, 3). If $\mathfrak{K}$ is a class field, then the fields conjugate to $\mathfrak{K}$ are also class fields and hence are identical with $\mathfrak{K}$.

This proves the theorem:

10. \emph{There is only one class field for a given number group, and it is a normal field.}

We shall now look more closely at the chief properties and applications of the class field in the cases arising from complex multiplication.

Suppose that the number group $A$ contains another group $A'$ as a divisor of finite index $(A, A')$, and that both groups have class fields:
\Weq{}{14}{\begin{aligned} \mathfrak{K} &= \mathfrak{K}(A) = \Omega(\xi), \\ \mathfrak{K}' &= \mathfrak{K}(A') = \Omega(\xi'). \end{aligned}}
Then we can prove that the field $\mathfrak{K}$ is contained in $\mathfrak{K}'$. For if $\mathfrak{p}_1, \mathfrak{p}_1'$ are the prime ideals in $\Omega$ of the first degree belonging to the principal classes $\overline{A}_1, \overline{A}_1'$, then the $\mathfrak{p}_1'$ are among the $\mathfrak{p}_1$. If, then, $p$ is the prime number divisible by $\mathfrak{p}_1$ and $\mathfrak{p}_1'$, by 9, we have
\Weq{e-3-164-15}{15}{\begin{aligned} \xi^p &\equiv \xi \pmod{\mathfrak{P}} \text{ for all } \mathfrak{p}_1 \text{ and consequently for all } \mathfrak{p}_1', \\ \xi'^p &\equiv \xi' \pmod{\mathfrak{P}'} \text{ for all } \mathfrak{p}_1', \end{aligned}}
where $\mathfrak{P}$ and $\mathfrak{P}'$ are prime ideals of the first degree in $\mathfrak{K}$ and $\mathfrak{K}'$.

\NFolio{3}{611}We now form the field
\Weq{}{16}{\mathfrak{K}'' = \Omega(\xi, \xi') = \Omega(\xi''),}
by putting
\Weq{e-3-164-17}{17}{\xi'' = \alpha\xi + \alpha'\xi',}
and denote a prime ideal of the first degree of this field that divides a $\mathfrak{p}_1'$ by $\mathfrak{P}''$.

Let $\mathfrak{P}, \mathfrak{P}'$, as above, be the prime ideals in $\mathfrak{K}, \mathfrak{K}'$ divisible by $\mathfrak{P}''$. Then by \Go{\Here-e-3-164-15}{(15)} and \Go{\Here-e-3-164-17}{(17)},
\[\xi''^{p} \equiv \xi'' \pmod{\mathfrak{P}''},\]
and consequently $\mathfrak{K}''$ is a class field of $A'$.

Thus $\mathfrak{K}''$ is identical with $\mathfrak{K}'$; $\xi'$ is a primitive number of $\mathfrak{K}''$, and consequently every number in $\mathfrak{K}''$, including $\xi$, can be expressed rationally in terms of $\xi'$.

It follows that:

11. \emph{If a number group $A$ contains another number group $A'$ as a divisor of finite index, and the class fields $\mathfrak{K}(A)$, $\mathfrak{K}(A')$ exist, then $\mathfrak{K}(A)$ is contained in $\mathfrak{K}(A')$.}

\WSec{3}{165}{Prime ideals in the classes.}{Prime ideals in the classes.}
We now return to the functions $Q$, which we represented in \Go{\Here-e-3-163-16}{\S~163, (16)} by infinite series, and in \Go{\Here-e-3-163-18}{\S~163, (18)} by infinite products:
\Weq{}{1}{Q_{\varkappa} = \prod\, \frac{1}{1 - \chi_{\varkappa}(\mathfrak{p})\,N(\mathfrak{p})^{-s}},}
where $\chi_{\varkappa}$ denotes one of the characters of the group and $\mathfrak{p}$ runs through all prime ideals in $\overline{O}$. We expand the logarithm of this product as follows:
\Weq{e-3-165-2}{2}{\log Q_{\varkappa} = \sum \frac{\chi_{\varkappa}(\mathfrak{p})}{N(\mathfrak{p})^{s}} + \frac{1}{2}\sum \frac{\chi_{\varkappa}(\mathfrak{p}^2)}{N(\mathfrak{p})^{2s}} + \frac{1}{3}\sum \frac{\chi_{\varkappa}(\mathfrak{p}^3)}{N(\mathfrak{p})^{3s}} + \cdots.}

We do not need to know the multiple of $2\pi i$ left undetermined in $\log Q$, since it could change with $s$ only discontinuously; and since the two sides are continuous functions of $s$ so long as $s > 1$, this multiple does not change with $s$ at all.

Let $\overline{A}_i$ be one of the classes of the ideal group $\overline{A}$ and $\overline{A}_i'$ the inverse class. Then by \Go{\Here-e-3-163-12}{(12)}, \Go{\Here-e-3-163-13}{(13)}, \Go{\Here-e-3-163-14}{(14), \S~163},
\[\sum\limits^{\varkappa} \chi_{\varkappa}(\overline{A}_i')\,\chi_{\varkappa}(\mathfrak{a}) = h \ \text{or} = 0,
\Sic{3x855}\]
\NFolio{3}{612}according as the ideal $\mathfrak a$ is in the class $A_i$ or in another class. Thus, multiplying formula \Go{\Here-e-3-165-2}{(2)} by $\chi_\varkappa(\overline{A_i'})$ and summing over $\varkappa$, we get
\Weq{e-3-165-3}{3}{\frac{1}{h}\sum\limits^{\varkappa}\chi_\varkappa(\overline{A_i'}) \log Q_\varkappa
= \sum\limits^{(1)}\frac{1}{N(\mathfrak p)^s} + \frac{1}{2}\sum\limits^{(2)}\frac{1}{N(\mathfrak p)^{2s}} + \frac{1}{3}\sum\limits^{(3)}\frac{1}{N(\mathfrak p)^{3s}} + \cdots,
\Sic{3x857}\Sic{3x856}}
where the sums $\sum\limits^{(1)},\Br  \sum\limits^{(2)},\Br  \sum\limits^{(3)},\Br  \ldots$ extend over all prime ideals $\mathfrak p$ whose first, second, third, $\ldots$ power belongs to the class $\overline{A_i}$.

We pass to the limit $s = 1$ in \Go{\Here-e-3-165-3}{(3)}; the sums $\sum\limits^{(2)},\Br  \sum\limits^{(3)},\Br  \ldots$ retain a finite value, since their absolute convergence does not cease at $s = 1$. The same is true of the part of the sum $\sum\limits^{(1)}$ that concerns prime ideals of degree higher than the first. So the only question left is whether the sum
\[\sum \frac{1}{N(\mathfrak p)^s},\]
taken over all prime ideals of the first degree of the class $\overline{A_i}$, remains finite or becomes infinite. The former would be the case if $\overline{A_i}$ contained no prime ideals of the first degree at all, or only finitely many.

But if we assume the existence of a class field of degree $h$, then by \Go{\Here-s-3-164}{\S~164}, 8 and \Go{\Here-e-3-163-21}{\S~163, (21)},
\[\log Q_2,\ \log Q_3,\ \ldots,\ \log Q_h\]
retain finite limits, while $\log Q_1$ becomes infinite. The left-hand side of \Go{\Here-e-3-165-3}{(3)} therefore becomes infinite, and the right-hand side cannot remain finite.

This proves:

12. \emph{If a class field exists whose degree is no greater than the class number, then every class contains infinitely many prime ideals of the first degree.}

\WSec{3}{166}{Prime ideals in the ideal classes.}{Prime ideals in the ideal classes.}
If for our group we first take the totality $O$ of numbers of the field $\Omega$, excluding zero, then the classes are the ideal classes of the field $\Omega$. As we have seen, these can be put into one-to-one correspondence
\NFolio{3}{613}with the classes of quadratic forms of discriminant $\Delta$. If for our group we take the order $O' = [Q]$ with conductor $Q$, defined by the congruence condition that every number in $O'$ must be congruent modulo $Q$ to a rational number, then we have a congruence group with excludent and modulus $= Q$. The classes correspond to the classes of forms of discriminant $D = Q^2\Delta$. The second case includes the first (for $Q = 1$). The class field here is the class field $\mathfrak{K}(D)$, which, to distinguish it from more general ones, we shall call an \emph{order field}.

For if $(k)$ is a class invariant, then (\Go{\Here-s-3-122}{\S~122})
\[(k)^p \equiv (k) \pmod{\mathfrak{P}}\]
holds only if $p$ can be represented by the principal class of discriminant $D$. Then $p$ splits in $\Omega$ into two conjugate prime ideals $\mathfrak{p}$, $\mathfrak{p}'$ that can be represented by \emph{numbers} in $O$ or in $O'$, so that they are principal ideals.

The field $\mathfrak{K}(\Delta)$ is the \emph{class field of $\Omega$ in the narrower sense}, corresponding to the ideal classes of this field, and may also be called the \emph{principal class field} $\mathfrak{K}(\Omega)$.

Thus in every ideal class, with respect to $O$ as well as with respect to $O'$, there are infinitely many prime ideals of the first degree. In other words, if $\mathfrak{a}$ is an arbitrary ideal (coprime to $Q$), then there are infinitely many prime ideals $\mathfrak{p}$ equivalent to $\mathfrak{a}$ with respect to $O'$. Then by \Go{\Here-s-3-95}{\S~95} the forms corresponding to the ideals $\mathfrak{a}$ and $\mathfrak{p}$ are also equivalent, and $p$ can be \emph{represented} by the form corresponding to $\mathfrak{a}$. This proves the theorem:

1. \emph{Every primitive form of discriminant $D$ represents infinitely many prime numbers}\footnote{This theorem, for negative as well as for positive discriminants, was first proved by Dirichlet, but he published the proof only in a special case (Bericht der Berliner Akademie 1840, Werke vol.~I, p.~497). The full proof was given by H. Weber (Mathematische Annalen XX, 1882). A. Meyer proved a generalization, likewise due to Dirichlet, to which we return in the next section (Crelles Journ., vol.~103). The proof given here rests on a different foundation, but for now, of course (as long as the class field for positive discriminants is not known), it applies only to negative discriminants.}.

\WSec{3}{167}{Primes in linear forms.}{Primes in linear forms.}
We now define a number group $A$ in $\Omega$ as follows:

\NFolio{3}{614}Let $\mathfrak{m}$ be an integral ideal in $\Omega$, and let $A$ consist of all integers and fractional numbers $\alpha$ in $\Omega$ that are relatively prime to $\mathfrak{m}$ and satisfy the condition
\Weq{}{1}{\alpha \equiv 1 \pmod{\mathfrak{m}}.}

If we include the prime divisors of $\mathfrak{m}$ in the excludent and denote the group of numbers in $\Omega$ by $O$, then $O$ decomposes modulo $\mathfrak{m}$ into $\psi(\mathfrak{m})$ number classes, where $\psi(\mathfrak{m})$ has the same meaning as in Vol.~II, \S~168: namely, if $\mathfrak{p}$ runs through the prime divisors of $\mathfrak{m}$,
\Weq{}{2}{\psi(\mathfrak{m}) = N(\mathfrak{m})\ \prod\Bigl(1 - \frac{1}{N(\mathfrak{p})}\Bigr).}

It is not just individual numbers that belong to the group $A$, but number classes modulo $\mathfrak{m}$. Hence
\Weq{}{3}{(O, A) = \psi(\mathfrak{m}).}

To determine the class number for our group, we apply the theorems of \Go{\Here-s-3-161}{\S~161}. Then if $\overline{E}$ denotes the group of functional units and $E$ the group of numerical units, we have
\[(\overline{O}, \overline{E}A) = (\overline{O}, \overline{E}O)\,(\overline{E}O, \overline{E}A);\]
\[\Tight (\overline{E}O, \overline{E}A) = (\overline{E}O, \overline{E}EA) = (O, EA).\]

Moreover,
\[(O, EA)\,(EA, A) = (O, A) = \psi(\mathfrak{m}).\]
Here $(EA, A) = e$ is the number of units incongruent modulo $\mathfrak{m}$,
\[(\overline{O}, \overline{E}O) = H\]
is the class number of the field $\Omega$, and
\[(\overline{O}, \overline{E}A) = h\]
the class number with respect to $A$. This gives
\Weq{e-3-167-4}{4}{h = \frac{H\,\psi(\mathfrak{m})}{e}.}

In general the number $e$ equals the number of units in $\Omega$, hence $= 2$, and in the two exceptional cases $\Delta = -4$, $\Delta = -3$ we have $e = 4$ and $e = 6$. The number $e$ is smaller if distinct units are congruent (modulo $\mathfrak{m}$), which is possible only if $\mathfrak{m}$ is a divisor of 2 or 3.

\NFolio{3}{615}\emph{If $E$ denotes the group of units, or a group contained in it, then we get the same value for the class number and the same class field when we put $EA$ in place of $A$.}

This applies not only to this particular group, but in general. Thus, for example, we could also have defined the numbers $\alpha$ of the group $A$ by
\[\alpha \equiv \pm 1 \pmod{\mathfrak{m}},\]
since $E = +1, -1$ is a group even in the exceptional cases $\Delta = -4$, $\Delta = -3$.

We can now show that the division field $\mathfrak{T}_{\mathfrak{m}}$ is the class field of $A$. If we first also exclude all prime factors that divide the discriminant of the division field and denote any number of the division field by $\tau$, then by \Go{\Here-s-3-160}{\S~160}
\Weq{}{5}{\tau^p \equiv \tau \pmod{\mathfrak{p}}}
is satisfied only if $\mathfrak{p}$ is a \emph{prime ideal of the first degree} in $\Omega$ belonging to the principal class. But that is the defining property of the class field. By \Go{\Here-s-3-154}{\S~154}, however, the degree of the division field is at most the expression $h$ given in \Go{\Here-e-3-167-4}{(4)}; consequently it is exactly $h$ and the division equation is irreducible. Moreover, this proves that each of the ideal classes $\overline{A}_\nu$ with respect to $A$ contains infinitely many prime ideals of the first degree.

This theorem can be expressed as follows:

If $\beta$ is any number in $O$ and $\mathfrak{a}$ any ideal in $\overline{O}$, then
\Weq{e-3-167-6}{6}{\overline{A}_\nu = \mathfrak{a}\beta A}
defines a class with respect to $A$ (\Go{\Here-s-3-161}{\S~161}), and this class contains infinitely many prime ideals of the first degree. By \Go{\Here-e-3-167-6}{(6)} such a prime ideal can be represented in the form
\Weq{}{7}{\mathfrak{p} = \mathfrak{a}\beta\alpha,}
where $\alpha \equiv 1 \pmod{\mathfrak{m}}$. Thus if we put
\[\alpha\beta = \pi,\]
we have
\[\pi \equiv \beta \pmod{\mathfrak{m}}.\]
It follows that:

2. \emph{If $\beta$ is a number in $O$ and $\mathfrak{a}$ an ideal in $\overline{O}$, then there are infinitely many numbers $\pi$ in $O$, fractional in general, that satisfy the condition}
\Weq{}{8}{\Folio{3}{616}\pi \equiv \beta \pmod{\mathfrak{m}}}
\emph{and for which}
\Weq{}{9}{\mathfrak{p} = \mathfrak{a}\pi}
\emph{is a prime ideal.}

If we take $\mathfrak{a} = 1$, then $\pi$ is an integer and hence a prime number existing in $\Omega$. In this special case the theorem reads:

3. \emph{In the field $\Omega$ there are infinitely many existing prime numbers $\pi$ whose norm is a natural prime number and which are congruent, modulo any prescribed modulus $\mathfrak{m}$, to any prescribed number $\beta$ coprime to $\mathfrak{m}$.}

If we take an integer $\mu$ in $\Omega$ as the modulus $\mathfrak{m}$, we get the following theorem:

4. \emph{If $\mu$ is an integer in $\Omega$, then the linear form}
\[\mu\xi + \beta,\]
\emph{in which $\xi$ runs through the integers of $\Omega$ and $\beta$ is relatively prime to $\mu$, contains infinitely many prime numbers.}

Here we have a beautiful generalization of the theorem on primes in arithmetic progressions (Vol.~II, \Go{\Here-u-2-sup2}{\S~198})\footnote{For the case $\Delta = -4$ this proof is given by H. Weber, Crelles Journ., vol.~129 (Dirichlet volume), and for $\Delta = -3$ in a Strasbourg dissertation by H. Bresslau (Strasbourg 1907).}.

\WSec{3}{168}{Reduction of the class equation in the cyclotomic fields.}{Reduction of the class equation in the cyclotomic fields.}
We define another group $A$ as follows:

Let $Q$, $m$ be two rational integers whose prime factors we include in the excludent $S$. Let $O$, as in \Go{\Here-s-3-98}{\S~98}, be the group of numbers in $\Omega$, and $O'$ the group of numbers of the order $[Q]$, and let $A$ consist of all integers and fractional numbers $\alpha$ in $O'$ that satisfy the congruence condition
\Weq{}{1}{N(\alpha) \equiv 1 \pmod{m}.}
First we have to determine the class number
\Weq{}{2}{h = (\overline{O}, \overline{E}A) = (\overline{O}, \overline{E}O')\,(\overline{E}O', \overline{E}A).}
\NFolio{3}{617}The first factor is the class number of the quadratic forms of the order $O'$ [\Go{\Here-e-3-100-3}{\S~100, (3)}], which we denote by $H'$. Thus
\Weq{}{3}{h = H' (\bar{E} O', \bar{E} A) = H' (O', A)}
(by \Go{\Here-s-3-100}{\S~100}, 13).

It remains to determine $(O', A)$.

If $\varrho_1,\Br  \varrho_2,\Br  \dots,\Br  \varrho_\mu$ form a complete system of representatives of $O'$ with respect to $A$, then the numbers
\Weq{e-3-168-4}{4}{N(\varrho_1),\ N(\varrho_2)\dots,\ N(\varrho_\mu)}
must all be distinct modulo $m$, and every norm of a number in $O'$\Sic{3x858} is congruent modulo $m$ to one of these numbers. Thus if $Z$ is the group of rational numbers, $M$ the group of numbers $z$ in $Z$ satisfying the condition
\[z \equiv 1 \pmod{m},\]
and $R_m$ the group of norm residues modulo $m$, then \Go{\Here-e-3-168-4}{(4)} is a complete system of representatives of $R_m$ with respect to $M$, and consequently
\[\mu = (O', A) = (R_m, M).\]

We can also write this (\Go{\Here-s-3-100}{\S~100}, 12) as
\Weq{}{5}{(O', A) = \frac{(Z, M)}{(Z, R_m)}.}

Now
\Weq{}{6}{(Z, M) = \varphi(m) = m \prod\Bigl(1 - \frac{1}{r}\Bigr),}
where $r$ runs through the prime factors of $m$, and consequently
\Weq{e-3-168-7}{7}{h = \frac{H'\varphi(m)}{(Z, R_m)}.}

We get the class field $\mathfrak{K}(A)$ of our group by adjoining a primitive $m$th root of unity to the class field $\mathfrak{K}(D)$:
\Weq{}{8}{\mathfrak{K}(A) = \mathfrak{K}(D, \varrho).}
For if a prime number $p$ is divisible by a prime ideal $\mathfrak{P}$ of the field $\mathfrak{K}(D,\varrho)$, the condition for that ideal to be of the first degree is, with $(k)$ denoting a class invariant of discriminant $D$,
\Weq{e-3-168-9}{9}{(k)^p \equiv (k), \quad \varrho^p \equiv \varrho \pmod{\mathfrak{P}},}
provided all primes that would interfere, for example those dividing the discriminants of the equations defining the numbers $(k)$ and $(\varrho)$, are included in the excludent $S$.

\NFolio{3}{618}The first of conditions \Go{\Here-e-3-168-9}{(9)} requires that $p$ be properly representable by the principal form of discriminant $D$ (\Go{\Here-s-3-122}{\S~122}), and the second that
\Weq{}{10}{p \equiv 1 \pmod{m}}
hold.

For a prime ideal $\mathfrak{p}$ of the first degree in $\Omega$ that does not divide $S$ to belong to $\bar{E}A$, it is necessary and sufficient that

1. $\mathfrak{p}$ be a principal ideal, that is, an existing number $\pi$, and that this number $\pi$ belong to $A$, that is, that

2. $N(\pi) = p \equiv 1 \pmod{m}$

\noindent hold. These conditions agree exactly with conditions \Go{\Here-e-3-168-9}{(9)}, and consequently $\mathfrak{K}(D, \varrho)$ is \emph{the class field of the group $A$.}

The degree of the field $\mathfrak{K}(A)$ is therefore not just at most but exactly $h$.

The number $(Z, R_m)$ is $=1$ if none of the characteristic prime numbers of \Go{\Here-s-3-108}{\S~108} divides $m$, and the degree of the field $\mathfrak{K}(A)$ is then $H'\varphi(m)$. Conversely, if we include all characteristic prime numbers and prime powers in $m$, then $R_m = R$ is the group of \emph{absolute norm residues}, and
\[(Z, R) = 2g,\]
where $g$ is the number of genera of discriminant $D$ (\Go{\Here-s-3-113}{\S~113}, 7). So if $H'_g$ denotes the number of classes of a genus, then $H' = g H'_g$, and formula \Go{\Here-e-3-168-7}{(7)} gives
\Weq{e-3-168-11}{11}{h = \tfrac{1}{2} H'_g \varphi(m).}

By \Go{\Here-s-3-138}{\S~138}, on adjoining square roots the class function $H_{-D}(u)$ splits into as many factors as there are genera of classes of forms, and each of these factors has degree $H'_g$.

Now if adjoining any roots of unity could decompose the class equation further than the decomposition by genera, we could choose $m$ so that these roots of unity, and also $\sqrt{\Delta}$, would belong to the field $\mathfrak{R}(\varrho)$.

If $h''$ is then the least degree to which the class equation can be reduced by adjoining roots of unity, the absolute degree of the field $\mathfrak{K}(D, \varrho)$ is at most $h''\varphi(m)$
\NFolio{3}{619}and its relative degree with respect to $\Omega$ at most $\tfrac{1}{2} h''\varphi(m)$, and by \Go{\Here-e-3-168-11}{(11)} it follows that $h''$ cannot be less than $H'_g$. This proves:

5. \emph{In the field containing all roots of unity, the class equation $H_{-D}(u)$ can be decomposed no further than into the factors corresponding to the genera.}

\WSec{3}{169}{Relation of the division fields to the class field.}{Relation of the division fields to the class field.}
In the last two sections we considered two kinds of groups, the first of which led to the division fields of elliptic functions, the second to order fields together with roots of unity. There is a relation between them:

The first group $A$ consisted of the numbers $\alpha$ in $O$ satisfying the condition
\Weq{}{1}{\alpha \equiv \pm 1 \pmod{\mathfrak{m}},}
where $\mathfrak{m}$ is any ideal in $\Omega$, and the second group $A'$ consisted of the numbers $\alpha'$ of the order $[Q]$ satisfying the condition
\Weq{e-3-169-2}{2}{N(\alpha') \equiv 1 \pmod{m},}
where $m$ and $Q$ denote natural numbers.

Suppose $\mathfrak{m}$ is a prime ideal or a power of a prime ideal. Then we can choose $Q$ and $m$ so that the group $A'$ is contained in the group $A$.

For with $r$ a rational number, since $\alpha'$ belongs to the order $[Q]$, we have
\Weq{e-3-169-3}{3}{\alpha' \equiv r \pmod{Q}, \quad N(\alpha') \equiv r^2 \pmod{Q},}
and if $Q$ is divisible by $m$,
\Weq{e-3-169-4}{4}{\alpha' \equiv r \pmod{m},}
hence by \Go{\Here-e-3-169-2}{(2)} and \Go{\Here-e-3-169-3}{(3)},
\[r^2 \equiv 1 \pmod{m};\]
\Weq{e-3-169-5}{5}{\Tight (r - 1)(r + 1) \equiv 0 \pmod{m}.}
We therefore take $Q$ to be divisible by $m$ and $m$ by $\mathfrak{m}$. Then by \Go{\Here-e-3-169-5}{(5)}, if $\mathfrak{m}$ is, as we assumed, a prime ideal or a power of one, we have either
\Weq{}{6}{r \equiv 1 \text{ or } r \equiv -1 \pmod{\mathfrak{m}},}
\NFolio{3}{620}and from \Go{\Here-e-3-169-4}{(4)} it follows that
\Weq{}{7}{\alpha' \equiv \pm 1 \pmod{\mathfrak{m}}.}
Consequently $A'$ is contained in $A$, and thus by \Go{\Here-s-3-164}{\S~164}, 11, $\mathfrak{K}(A)$ is contained in $\mathfrak{K}(A')$. Now since by \Go{\Here-s-3-158}{\S~158} every division field can be composed from fields whose divisor is a prime ideal or a power of a prime ideal, it follows:

6. \emph{The division field of elliptic functions can be reduced to order fields and cyclotomic fields}\footnote{Part of this theorem was proved by a different method in Daniel Bauer's Strasbourg dissertation, ``Über den Teilungskörper der elliptischen Funktionen mit singulärem Modul''. Strasbourg 1903.}.

\UnitStart{c-3-24}{3}{Chapter 24. Algebraic functions of one variable.}{Volume III, Chapter 24}
\NextFolio{3}{621}\BookHead{Fifth Book.}{Algebraic functions.}
\NextFolio{3}{623}\ChapterHead{Twenty-fourth Chapter.}{Algebraic functions of one variable.}
\WSec{3}{170}{Introductory remarks.}{Introductory remarks.}
The theory of algebraic functions of one variable is the starting point of Abel's general investigations of the new transcendents that have since been called ``\emph{Abelian functions}'' and are the highest generalization of elliptic functions. The work of Riemann, Weierstrass, Clebsch, Brill, and Noether brought the main problems of this theory to a certain degree of resolution. In particular, Riemann gave the study of these functions an extraordinarily effective aid in his conception of many-sheeted (Riemann) surfaces, which lend themselves so well to visualization.

All these investigations, however, based as they are on function theory on the one hand and, on the other, as in the work of Clebsch, Brill, Noether, on the methods of rational algebra (the theory of forms and invariants, or of algebraic curves), always have to make certain restrictions. They have to exclude certain ``exceptional cases'' and content themselves with treating the so-called general cases. The theory of algebraic functions that Dedekind and I developed by analogy with number theory is not subject to this restriction; an outline of it is to be given here\footnote{We mention here the following works on algebraic and Abelian functions: Abel, Mém. sur une propriété générale d'une classe très-étendue de fonctions transcendantes\Sic{3x859} (submitted in 1826 to the Paris Academy, Werke, new edition by Sylow and Lie, vol.~I, p.~145). Riemann, Theorie der Abelschen Funktionen, Crelles Journ., vol.~54, 1857, Werke, 2nd ed., p.~88\Sic{3x860}. Weierstrass, Vorlesungen 1875/76, Werke, vol.~IV. Clebsch, Über die Anwendung der Abelschen Funktionen in der Geometrie, Crelles Journ., vol.~63, 1864. Clebsch and Gordan, Theorie der Abelschen Funktionen, Leipzig 1866. Brill and Noether, Über die algebraischen Funktionen und ihre Anwendung in der Geometrie, Mathematische Annalen VII, 1874. Brill and Noether, Die Entwickelung der Theorie der algebraischen Funktionen, Bericht der Deutschen Mathematiker-Vereinigung 1894. Appell et Goursat, Théorie des fonctions algébriques, Paris 1895. On the number-theoretic methods: Kronecker, Über die Diskriminante algebraischer Funktionen, Crelles Journ., vol.~91, 1881, and: Festschrift zu Kummers Doktor-Jubiläum, Crelles Journ., vol.~92, 1882. Dedekind and Weber, Theorie der algebraischen Funktionen einer Veränderlichen, Crelles Journ., vol.~92, 1882\Sic{3x861}. Hensel and Landsberg, Theorie der algebraischen Funktionen einer Variablen, Leipzig 1902. The form of the theory presented below rests on the notion of functionals introduced in Vol.~II, \Go{\Here-s-2-136}{\S~153}. Functionals in this form were already used to treat a special problem of function theory in a Strasbourg dissertation by Rehfeld (1906), undertaken at the suggestion of Wellstein.}.

\NextFolio{3}{624}\WSec{3}{171}{Definition of algebraic functions.}{Definition of algebraic functions.}
A variable $\theta$ is called an algebraic function of an independent variable $z$ if the two variables are connected by an algebraic equation
\Weq{e-3-171-1}{1}{F(\theta,z)=0.}
Here $F$ denotes an expression of the form
\Weq{e-3-171-2}{2}{F(\theta,z)=a_0\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n,}
whose coefficients $a_0, a_1, \ldots, a_n$ are integral rational functions of $z$ with no common divisor. We make no further assumption about the constant coefficients in these expressions than that they are real or complex numbers\footnote{No gap would be left anywhere if we chose to restrict ourselves here to \emph{algebraic numbers}. If we take $\theta, z$ as Cartesian coordinates in the plane, equation \Go{\Here-e-3-171-1}{(1)} represents an algebraic curve, and we can apply the theory of these curves, as Clebsch and Gordan and Brill and Noether did. Of course, only the real values of these variables have a meaning that we can actually visualize.}.

We assume here that the function $F(\theta,z)$ is irreducible in the sense that it is not to split into factors that are themselves rational functions of $\theta$ and $z$.

By Vol.~I, \Go{\Here-s-1-51}{\S~20}, every integral function $G(\theta,z)$ can be decomposed into irreducible factors in only one way (apart from constant factors). We say that the function $G(\theta,z)$
\NFolio{3}{625}vanishes if and only if the function $F(\theta,z)$ occurs among its irreducible factors. This is the definition of vanishing, by which, to be quite correct, every equation $G(\theta,z) = 0$ would have to be read as a congruence modulo $F$. But to keep things brief, we shall not use this form of expression here.

If we divide equation \Go{\Here-e-3-171-1}{(1)} by $a_0$, it takes the form
\Weq{e-3-171-3}{3}{f(\theta,z) = \theta^n + b_1\theta^{n-1} + b_2\theta^{n-2} + \cdots + b_{n-1}\theta + b_n,}
where $b_1, b_2, \ldots, b_n$ are integral or fractional rational functions of $z$.

The system of all integral and fractional rational functions $\Phi(\theta,z)$ of $\theta$ and $z$ whose denominator is not divisible by $F$, and hence does not vanish, is closed under addition, subtraction, multiplication, and division (except by 0), and so forms a \Example{87}\emph{field of algebraic functions} (Vol.~I, \Go{\Here-s-1-139}{\S~146}), which I shall denote by $\Omega$.

The degree $n$ of the irreducible equation \Go{\Here-e-3-171-2}{(2)} or \Go{\Here-e-3-171-3}{(3)}, that is, of the equation of least degree satisfied by $\theta$, is called the \emph{degree of the algebraic field with respect to} $z$\Sic{3x862}, or also the \emph{degree of} $\theta$.

If $\varphi(\theta)$ is an integral function of $\theta$ whose coefficients are integral or fractional rational functions of $z$, then by division we can form an equation
\[\varphi(\theta) = f(\theta)q(\theta) + r(\theta),\]
where $q(\theta)$ and $r(\theta)$ are functions of the same kind as $\varphi$, but $r(\theta)$ is \emph{of degree at most $n-1$}. By \Go{\Here-e-3-171-3}{(3)} we then have
\Weq{e-3-171-4}{4}{\varphi(\theta) = r(\theta).}

If $\varphi(\theta)$ is not divisible by $f(\theta)$, then the two functions have no rational divisor in common, and we can find two functions $f_1(\theta), \varphi_1(\theta)$ of the field such that
\[f(\theta)f_1(\theta) + \varphi(\theta)\varphi_1(\theta) = 1\]
(Vol.~I, \Go{\Here-s-1-6}{\S~6}). Now since $f(\theta) = 0$, it follows that
\Weq{e-3-171-5}{5}{\varphi_1(\theta) = \frac{1}{\varphi(\theta)}.}

\NFolio{3}{626}Thus we can replace every fractional function of $\theta$ by an integral function of $\theta$ and get the theorem:

1. \emph{Every function $\zeta$ of the field $\Omega$ can be written in one and only one way in the form}
\Weq{e-3-171-6}{6}{\zeta = x_0 + x_1\theta + x_2\theta^2 + \cdots + x_{n-1}\theta^{n-1},}
\emph{whose coefficients $x_0, x_1, x_2, \ldots, x_{n-1}$ are rational functions of $z$.}

That it is possible at all follows from \Go{\Here-e-3-171-4}{(4)} and \Go{\Here-e-3-171-5}{(5)}; that it is possible in only one way follows from the irreducibility of $f(\theta)$. For if we had two different representations of one and the same quantity $\zeta$ in the form \Go{\Here-e-3-171-6}{(6)}, their difference would give an equation for $\theta$ of lower than the $n$th degree.

If we choose any $n$ functions of the field $\Omega$,
\Weq{e-3-171-7}{7}{\begin{aligned}
\eta_1 &= x_0^{(1)} + x_1^{(1)}\theta + \cdots + x_{n-1}^{(1)}\theta^{n-1}, \\
\eta_2 &= x_0^{(2)} + x_1^{(2)}\theta + \cdots + x_{n-1}^{(2)}\theta^{n-1}, \\
&\qquad\qquad\qquad\cdots\cdots\cdots\cdots \\
\eta_n &= x_0^{(n)} + x_1^{(n)}\theta + \cdots + x_{n-1}^{(n)}\theta^{n-1},
\end{aligned}
\Sic{3x863}}
with the sole restriction that the determinant
\[\sum \pm x_0^{(1)} x_1^{(2)} \cdots x_{n-1}^{(n)}\]
is not identically zero, then by eliminating the powers of $\theta$ from \Go{\Here-e-3-171-6}{(6)} and \Go{\Here-e-3-171-7}{(7)} we can put every function $\zeta$ in $\Omega$ in the form
\Weq{}{8}{\zeta = y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n,}
whose coefficients $y_i$ are rational functions of $z$.

Such a system of functions $\eta_1, \eta_2, \ldots, \eta_n$ is called a \emph{basis of the field} $\Omega$.

For a system of functions $\eta_1, \eta_2, \ldots, \eta_n$ to form a basis of $\Omega$, it is necessary and sufficient that there be no equation of the form
\[y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n = 0\]
in which the coefficients $y_1, y_2, \ldots, y_n$ do not all vanish identically.

Thus the functions
\[1, \theta, \theta^2, \ldots, \theta^{n-1}\]
form a basis of $\Omega$.

\NFolio{3}{627}We pass from a basis $\eta_1, \eta_2, \ldots, \eta_n$ to another $\eta_1', \eta_2', \ldots, \eta_n'$ by a linear substitution:
\Weq{e-3-171-9}{9}{(\eta_1', \eta_2', \ldots, \eta_n') = L(\eta_1, \eta_2, \ldots, \eta_n),}
or more briefly,
\Weq{e-3-171-10}{10}{(\eta_i') = L(\eta_i),}
where $L$ stands for
\Weq{}{11}{L = \begin{pmatrix}
l_{1,1}, & l_{1,2}, & \ldots, & l_{1,n} \\
l_{2,1}, & l_{2,2}, & \ldots, & l_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
l_{n,1}, & l_{n,2}, & \ldots, & l_{n,n}
\end{pmatrix} \quad \text{(Vol.~II, \S\,41)}.}

The elements $l_{i,k}$ of this substitution are rational functions of $z$.

\emph{The system $(\eta')$ is again a basis if and only if the determinant $|L|$ of this substitution does not vanish.}

\WSec{3}{172}{Norms and traces.}{Norms and traces.}
If we choose an arbitrary basis $\eta_1, \eta_2, \ldots, \eta_n$ to represent the functions in $\Omega$, then for any function $\zeta$ of the field we can write, since the products $\zeta\eta_i$ lie in the field:
\Weq{e-3-172-1}{1}{\begin{aligned}
\zeta\eta_1 &= y_{1,1}\eta_1 + y_{1,2}\eta_2 + \cdots + y_{1,n}\eta_n, \\
\zeta\eta_2 &= y_{2,1}\eta_1 + y_{2,2}\eta_2 + \cdots + y_{2,n}\eta_n, \\
&\qquad\qquad\qquad\cdots\cdots\cdots\cdots \\
\zeta\eta_n &= y_{n,1}\eta_1 + y_{n,2}\eta_2 + \cdots + y_{n,n}\eta_n.
\end{aligned}}
Eliminating the $\eta$ then gives
\Weq{e-3-172-2}{2}{\begin{vmatrix}
y_{1,1} - \zeta, & y_{1,2}, & \ldots, & y_{1,n} \\
y_{2,1}, & y_{2,2} - \zeta, & \ldots, & y_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
y_{n,1}, & y_{n,2}, & \ldots, & y_{n,n} - \zeta
\end{vmatrix} = 0,}
an equation that, when arranged in powers of $\zeta$, takes the form
\Weq{e-3-172-3}{3}{\varphi(\zeta) = \zeta^n + b_1\zeta^{n-1} + \cdots + b_{n-1}\zeta + b_n = 0,}
in which $b_1, b_2, \ldots, b_n$ are rational functions of $z$. These coefficients are independent of the choice of basis $\eta_i$. For equations \Go{\Here-e-3-172-1}{(1)}, which take us from the basis $\eta_i$
\NFolio{3}{628}to the basis $\zeta\eta_i$, can be written in the notation of \Go{\Here-e-3-171-9}{(9)}, \Go{\Here-e-3-171-10}{(10) of the previous section} as
\Weq{e-3-172-4}{4}{(\zeta\eta_i) = Y(\eta_i),}
and so a change to the basis $\eta_i'$ gives
\[(\zeta\eta_i') = LYL^{-1}(\eta_i').\]

The functions $b_1, b_2, \ldots, b_n$ are thus completely determined by the function $\zeta$.

The function
\Weq{e-3-172-5}{5}{(-1)^n b_n =
\begin{vmatrix}
y_{1,1}, & y_{1,2}, & \ldots, & y_{1,n} \\
y_{2,1}, & y_{2,2}, & \ldots, & y_{2,n} \\
\cdot & \cdot & \cdot & \cdot \\
y_{n,1}, & y_{n,2}, & \ldots, & y_{n,n}
\end{vmatrix}}
is called the \emph{norm of the function} $\zeta$ and is denoted by $N(\zeta)$. The following theorems hold for it:

1. \emph{If $\zeta$ is not identically zero, then $N(\zeta)$ is nonzero.}

For if the determinant of system \Go{\Here-e-3-172-1}{(1)} vanishes, rational functions $y_1, y_2, \ldots, y_n$, not all zero, can be chosen so that
\[\zeta(y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n) = 0,\]
and since $\eta_1, \eta_2, \ldots, \eta_n$ is a basis, this forces $\zeta = 0$.

2. \emph{If $\zeta$ is a rational function of $z$, then its norm is the $n$th power of that function.}

For if $\zeta$ is rational, equations \Go{\Here-e-3-172-1}{(1)} reduce to the identities $\zeta\eta_i = \zeta\eta_i$. Thus all the entries in determinant \Go{\Here-e-3-172-5}{(5)} vanish except those on the diagonal, and these are all equal to $\zeta$. We express this theorem by the formula
\[N(a) = a^n.\]

3. \emph{If $\zeta, \zeta'$ are two functions in $\Omega$, the following theorem holds:}
\Weq{e-3-172-6}{6}{N(\zeta\zeta') = N(\zeta)N(\zeta').}

For if, by \Go{\Here-e-3-172-4}{(4)},
\[(\zeta\eta_i) = Y(\eta_i), \quad (\zeta'\eta_i) = Y'(\eta_i),\]
then
\[(\zeta\zeta'\eta_i) = YY'(\eta_i),\]
and formula \Go{\Here-e-3-172-6}{(6)} follows because the determinant of a composite linear substitution, here $YY'$, is the product of the determinants of its components.

\NFolio{3}{629}\emph{4. From 2 and 3 it follows, if $\zeta$ is nonzero, that}
\[N(\zeta)\,N\left(\frac{1}{\zeta}\right) = 1,\]
\emph{and from this, for any two $\zeta, \zeta'$, that}
\Weq{}{7}{N\left(\frac{\zeta'}{\zeta}\right) = \frac{N(\zeta')}{N(\zeta)}.}

5. \emph{If $t$ is an indeterminate or variable quantity, and $\varphi(t)$ is the function that vanishes for $t = \zeta$ by \Go{\Here-e-3-172-3}{(3)}, then}
\Weq{e-3-172-8}{8}{\varphi(t) = N(t - \zeta).}

This follows from \Go{\Here-e-3-172-1}{(1)} and \Go{\Here-e-3-172-2}{(2)}. For replacing $\zeta$ by $\zeta - t$ in \Go{\Here-e-3-172-1}{(1)} amounts to replacing $y_{i,i}$ by $y_{i,i} - t$ and leaving the other $y_{i,k}$ unchanged.

If we decompose the function $\varphi(t)$, which is a rational function of $t$ and $z$, into a product of irreducible factors $\varphi_1(t), \varphi_2(t), \dots$, then one of these factors must vanish for $t = \zeta$. Let this be $\varphi_1(t)$, and let
\Weq{}{9}{\varphi_1(t) = t^e + b_1' t^{e-1} + \cdots + b_{e-1}' t + b_e'}
be of degree $e$. Then $\varphi_1(\zeta) = 0$ is the equation of lowest degree that $\zeta$ satisfies, and from $\zeta$ we derive a field $\Omega_1$ contained in $\Omega$ and of degree $e$. Every function $\eta$ of the field $\Omega_1$\Sic{3x866} can be represented, and in just one way, in the form
\Weq{}{10}{\eta = x_0 + x_1 \zeta + \cdots + x_{e-1} \zeta^{e-1}.}

Let
\Weq{}{11}{\theta^f + \eta_1 \theta^{f-1} + \cdots + \eta_{f-1}\theta + \eta_f = 0\Sic{3x865}}
be the equation of lowest degree with coefficients in $\Omega_1$ that $\theta$ satisfies, so that $f$ is the relative degree of $\Omega$ over $\Omega_1$.

Every function of the field can be expressed linearly in terms of the $ef$ functions
\Weq{e-3-172-12}{12}{\zeta^h \theta^k \qquad \begin{array}{l} h = 0, 1, \dots, e-1 \\ k = 0, 1, \dots, f-1, \end{array}}
and there is no linear equation between them with coefficients that depend rationally on $z$. For otherwise $\theta$ or $\zeta$ would come from an equation of lower degree than $f$ or $e$. Thus
\NFolio{3}{630}functions \Go{\Here-e-3-172-12}{(12)} form a basis of the field $\Omega$, and it follows that
\Weq{}{13}{ef = n.}
So $e$ and $f$ are divisors of $n$.

If
\Weq{}{14}{\zeta_1, \zeta_2, \dots, \zeta_e}
denotes a basis of the field $\Omega_1$, then the $n$ quantities
\Weq{e-3-172-15}{15}{\zeta_1 \theta^k, \zeta_2 \theta^k, \dots, \zeta_e \theta^k, \qquad k = 0, 1, 2, \dots, f-1}
form a basis of $\Omega$. If we form the substitution of the $e$ quantities
\Weq{}{16}{(\zeta \zeta_i) = Y_1(\zeta_i),}
then
\Weq{}{17}{(-1)^e b_e' = |Y_1| = N_1(\zeta)}
is the norm of $\zeta$ in the field $\Omega_1$, and if we form the substitution for $(\zeta \zeta_i \theta^k)$\Sic{3x867} in the field $\Omega$ with basis \Go{\Here-e-3-172-15}{(15)}, we get
\[(\zeta \zeta_i \theta^k) = Y_1(\zeta_i)\, Y_1(\zeta_i \theta) \dots Y_1(\zeta_i \theta^{f-1}),
\Sic{3x868}\]
from which
\Weq{e-3-172-18}{18}{N(\zeta) = |Y_1|^f.}
From the determinant of the substitution $|Y_1|$ we derive the function $\varphi_1(t)$ by formula \Go{\Here-e-3-172-2}{(2)}, and so by \Go{\Here-e-3-172-18}{(18)} it follows that
\Weq{e-3-172-19}{19}{N(t - \zeta) = [\varphi_1(t)]^f,}
and from this:

6. \emph{The function $\varphi(t) = N(t - \zeta)$ is either irreducible or a power of an irreducible function.}

If the exponent $f$ of this power is greater than 1, then the field $\Omega$ is imprimitive, $\Omega_1$ is a subfield, and $\Omega$ is a field of degree $f$ over $\Omega_1$ (Vol. I, \Go{\Here-s-1-144}{\S~151}).

If $f = 1$, $e = n$, then $\zeta$ is called a \emph{primitive function of the field} $\Omega$, and $\Omega_1$ is identical with $\Omega$.

We return to equation \Go{\Here-e-3-172-2}{(2)} or \Go{\Here-e-3-172-3}{(3)}, which, as we have seen, is independent of the choice of basis, and define the coefficient
\Weq{e-3-172-20}{20}{-b_1 = y_{1,1} + y_{2,2} + \cdots + y_{n,n} = S(\zeta)}
as the \emph{trace of the function} $\zeta$. From the definition of the trace we get the following fundamental theorems, in which $\zeta, \zeta'$ are any two functions in $\Omega$, and $x$ denotes a rational function:
\Weq{e-3-172-21}{21}{\Folio{3}{631}\begin{aligned}
S(0) &= 0, \\
S(1) &= n, \\
S(x\zeta) &= x\,S(\zeta), \\
S(\zeta + \zeta') &= S(\zeta) + S(\zeta').
\end{aligned}\Sic{3x869}}

All traces are rational functions of $z$.

\WSec{3}{173}{Discriminants.}{Discriminants.}
If $(\eta_1, \eta_2, \dots, \eta_n) = (\eta_i)$ is a system of $n$ functions in the field $\Omega$, then the $n^2$ traces $S(\eta_i \eta_k)$ are rational functions of $z$. We define the \emph{discriminant of the system} $(\eta_i)$ as the determinant
\Weq{e-3-173-1}{1}{\Delta(\eta_1, \eta_2, \dots, \eta_n) =
\begin{vmatrix}
S(\eta_1\eta_1), & S(\eta_1\eta_2), & \dots, & S(\eta_1\eta_n) \\
S(\eta_2\eta_1), & S(\eta_2\eta_2), & \dots, & S(\eta_2\eta_n) \\
\cdots & \cdots & \cdots & \cdots \\
S(\eta_n\eta_1), & S(\eta_n\eta_2), & \dots, & S(\eta_n\eta_n)
\end{vmatrix},}
for which we also write $\Delta(\eta_i)$ for short.

We prove the theorem:

7. \emph{The discriminant $\Delta(\eta_i)$ is nonzero if and only if $(\eta_i)$ is a basis of the field $\Omega$.}

To prove it, let us first assume that $\Delta(\eta_i) = 0$. Then by an elementary theorem on determinants we can choose rational functions $y_1, y_2, \dots, y_n$, not all zero, so that
\Weq{e-3-173-2}{2}{y_1 S(\eta_1\eta_k) + y_2 S(\eta_2\eta_k) + \cdots + y_n S(\eta_n\eta_k) = S[\eta_k(y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n)] = 0 \qquad (k = 1, 2, \dots, n).}
If $x_1, x_2, \dots, x_n$ denotes an arbitrary system of rational functions, and we set
\Weq{}{3}{\begin{aligned}
y_1\eta_1 + y_2\eta_2 + \cdots + y_n\eta_n &= \eta, \\
x_1\eta_1 + x_2\eta_2 + \cdots + x_n\eta_n &= \xi,
\end{aligned}}
then multiplying \Go{\Here-e-3-173-2}{(2)} by $x_k$ and summing gives
\Weq{e-3-173-4}{4}{S(\xi\eta) = 0.}

Now if $(\eta_i)$ is a basis, then $\xi$ can be any function in $\Omega$, and so it can also be $1/\eta$. Formula \Go{\Here-e-3-173-4}{(4)} then gives the contradictory result $S(1) = 0$; the discriminant of a basis $(\eta_i)$ therefore cannot vanish.

\NFolio{3}{632}To prove the converse as well, suppose that $(\eta_i)$ is a basis and that
\Weq{e-3-173-5}{5}{(\eta_i') = X(\eta_i)}
is a linear substitution. The system $(\eta_i')$ is then also a basis if and only if the determinant $|X|$ of this substitution is nonzero (\Go{\Here-s-3-171}{\S~171}). If we put, as in \Go{\Here-e-3-173-5}{(5)},
\[\eta_h' = x_{h,1}\eta_1 + x_{h,2}\eta_2 + \cdots + x_{h,n}\eta_n,\]
then
\[S(\eta_h'\eta_k') = \sum\limits^{i\,i'} x_{h,i} x_{k,i'} S(\eta_i \eta_{i'}),\]
and taking the determinant gives
\Weq{e-3-173-6}{6}{\Delta(\eta_1', \eta_2', \dots, \eta_n') = |X|^2 \Delta(\eta_1, \eta_2, \dots, \eta_n).}

So if $\Delta(\eta_i')$ is nonzero, $|X|$ cannot vanish and $(\eta_i')$ is a basis. This proves 7.

By the definition of the norm in \Go{\Here-s-3-172}{\S~172}, we also get from \Go{\Here-e-3-173-6}{(6)}, on putting $\eta_i' = \zeta\eta_i$, where $\zeta$ is any function in $\Omega$:
\Weq{}{7}{\Delta(\zeta\eta_i) = N(\zeta)^2 \Delta(\eta_i).}

\WSec{3}{174}{The power sums.}{The power sums.}
The traces of the powers of $\theta$,
\Weq{e-3-174-1}{1}{s_k = S(\theta^k),}
are nothing other than the \emph{power sums}, which can be calculated by Newton's formulas. But since we cannot speak here of the ``roots'' of the equation $f(\theta) = 0$, which we do not yet have, we must derive these formulas directly from the definition of the trace.

If $f(\theta) = 0$ is the equation defining the field $\Omega$, we put
\Weq{}{2}{f(t) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n}
and form the quotient
\Weq{}{3}{\frac{f(t)}{t - \theta} = \eta_0 + \eta_1 t + \eta_2 t^2 + \cdots + \eta_{n-1} t^{n-1},}
where
\Weq{e-3-174-4}{4}{\begin{aligned}
\eta_0 &= a_{n-1} + a_{n-2}\theta + \cdots + a_1\theta^{n-2} + \theta^{n-1}, \\
\eta_1 &= a_{n-2} + a_{n-3}\theta + \cdots + \theta^{n-2}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\eta_{n-2} &= a_1 + \theta, \\
\eta_{n-1} &= 1.
\end{aligned}}

\NFolio{3}{633}These functions satisfy the relations
\Weq{e-3-174-5}{5}{\begin{aligned}
\theta\,\eta_0 &= -a_n\eta_{n-1}, \\
\theta\,\eta_1 &= \eta_0 - a_{n-1}\eta_{n-1}, \\
\theta\,\eta_2 &= \eta_1 - a_{n-2}\eta_{n-1}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots \\
\theta\,\eta_{n-1} &= \eta_{n-2} - a_1\eta_{n-1},
\end{aligned}}
and the $\eta_0, \eta_1, \ldots, \eta_{n-1}$ form a basis of $\Omega$, since \Go{\Here-e-3-174-4}{(4)} lets us express the powers of $\theta$ linearly in terms of the $\eta_i$.

So if $\zeta$ is any function in $\Omega$, we can put
\Weq{e-3-174-6}{6}{\zeta = y_0\eta_0 + y_1\eta_1 + \cdots + y_{n-1}\eta_{n-1}.}

Starting from $y_0, y_1, \ldots, y_{n-1}$, we continue the sequence of these rational functions with $y_n, y_{n+1}, y_{n+2}, \ldots$ by setting
\Weq{e-3-174-7}{7}{a_n y_r + a_{n-1}y_{r+1} + \cdots + a_1 y_{r+n-1} + y_{r+n} = 0
\qquad (r = 0, 1, 2, \ldots).}

Then \Go{\Here-e-3-174-5}{(5)} and \Go{\Here-e-3-174-6}{(6)} give
\[\begin{aligned}
\zeta\theta &= \eta_0 y_1 + \eta_1 y_2 + \cdots + \eta_{n-2}y_{n-1}, \\
&\quad - \eta_{n-1}(a_n y_0 + a_{n-1}y_1 + \cdots + a_1 y_{n-1}), \\
&= y_1\eta_0 + y_2\eta_1 + \cdots + y_n\eta_{n-1},
\end{aligned}\]
and in general for a positive $r$ we have
\Weq{}{8}{\zeta\theta^r = y_r\eta_0 + y_{r+1}\eta_1 + \cdots + y_{r+n-1}\eta_{n-1},}
as we can easily check from \Go{\Here-e-3-174-5}{(5)} and \Go{\Here-e-3-174-7}{(7)} by passing from $r$ to $r+1$. Arranging this sum in powers of $\theta$ gives an expression of the form
\Weq{}{9}{\zeta\theta^r = x_{0,r} + x_{1,r}\theta + x_{2,r}\theta^2 + \cdots + x_{n-1,r}\theta^{n-1},}
where
\Weq{}{10}{\begin{aligned}
x_{0,r} &= y_r a_{n-1} + y_{r+1}a_{n-2} + \cdots + y_{r+n-2}a_1 + y_{r+n-1}, \\
x_{1,r} &= y_r a_{n-2} + y_{r+1}a_{n-3} + \cdots + y_{r+n-2}, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
x_{n-2,r} &= y_r a_1 + y_{r+1}, \\
x_{n-1,r} &= y_r.
\end{aligned}
\Sic{3x870}}

But by the definition of the trace [\Go{\Here-e-3-172-20}{\S~172, (20)}] we have
\Weq{}{11}{\begin{aligned}
S(\zeta) &= x_{0,0} + x_{1,1} + \cdots + x_{n-1,n-1}, \\
&= y_0 a_{n-1} + 2y_1 a_{n-2} + 3y_2 a_{n-3} + \cdots + n y_{n-1}.
\end{aligned}}

To apply this expression to $\zeta = \eta_r$, we have to set $y_r = 1$ and the other $y = 0$, and we get
\[S(\eta_r) = (r+1)a_{n-r-1}, \quad S(\eta_{n-1-r}) = (n-r)a_r.\]
\NFolio{3}{634}Consequently, as long as $r \leqq n$, \Go{\Here-e-3-174-4}{(4)} gives, in the notation of \Go{\Here-e-3-174-1}{(1)},
\Weq{e-3-174-12}{12}{(n-r)a_r = a_r s_0 + a_{r-1}s_1 + \cdots + a_1 s_{r-1} + s_r,}
and taking the trace of $\theta^r f(\theta) = 0$ gives
\Weq{e-3-174-13}{13}{0 = a_n s_r + a_{n-1}s_{r+1} + \cdots + a_1 s_{r+n-1} + s_{r+n}.}
These are Newton's formulas (Vol. I, \Go{\Here-s-1-42}{\S~46}).

If we denote by
\[f'(t) = n t^{n-1} + (n-1)a_1 t^{n-2} + \cdots + 2a_{n-2}t + a_{n-1}\]
the derivative of $f(t)$, multiply equation \Go{\Here-e-3-174-12}{(12)} by $\theta^{n-r-1}$, and sum from $r=0$ to $r=n-1$, it follows that
\Weq{}{14}{f'(\theta) = \eta_0 s_0 + \eta_1 s_1 + \cdots + \eta_{n-1}s_{n-1}.}
And if, for any positive $k$, we multiply equations \Go{\Here-e-3-174-12}{(12)} by $\theta^{n-r+k-1}$ and bring in as many more of equations \Go{\Here-e-3-174-13}{(13)} as needed until $n-r+k-1$ starts to become negative, we get
\Weq{e-3-174-15}{15}{\theta^k f'(\theta) = \eta_0 s_k + \eta_1 s_{k+1} + \cdots + \eta_{n-1}s_{k+n-1}.}

To form the norm of $f'(\theta)$, we would first have to express the basis $\eta_0, \eta_1, \ldots, \eta_{n-1}$ in these equations in terms of $(1, \theta, \theta^2, \ldots, \theta^{n-1})$ by substitution \Go{\Here-e-3-174-4}{(4)}\Sic{3x872}, then write out equation \Go{\Here-e-3-174-15}{(15)} for $k = 0, 1, \ldots, n-1$ and take the determinant of this system. Instead, we can take the determinant in terms of the $\eta$ and then multiply it by the determinant of the substitution:
\[\begin{vmatrix}
a_{n-1}, & a_{n-2}, & \ldots, & a_1, & 1 \\
a_{n-2}, & a_{n-3}, & \ldots, & 1, & 0 \\
\cdots & \cdots & \cdots & \cdots & \cdots \\
1, & 0, & \ldots, & 0, & 0
\end{vmatrix}
= (-1)^{\frac{1}{2}n(n-1)}.
\Sic{3x871}\]
This gives us
\Weq{}{16}{N[f'(\theta)] = (-1)^{\frac{1}{2}n(n-1)}
\begin{vmatrix}
s_0, & s_1, & \ldots, & s_{n-1} \\
s_1, & s_2, & \ldots, & s_n \\
\cdots & \cdots & \cdots & \cdots \\
s_{n-1}, & s_n, & \ldots, & s_{2n-2}
\end{vmatrix}.}

But by the definition of the discriminant (\Go{\Here-s-3-173}{\S~173}), this determinant is
\[\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1}),\]
and so we have
\Weq{e-3-174-17}{17}{Nf'(\theta) = (-1)^{\frac{1}{2}n(n-1)}\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1}).}

\NFolio{3}{635}In the discussion in this chapter, in keeping with the main aim of our investigation, we have treated the coefficients $a_1, a_2, \ldots, a_n$ \emph{as rational functions of} $z$. But nothing changes at all if we specify any \emph{domain of rationality} for these quantities.

\WSec{3}{175}{Integral functions of $z$.}{Integral functions of z.}
As we have seen, every function $\omega$ of the field $\Omega$ satisfies an equation of lowest degree:
\Weq{e-3-175-1}{1}{\omega^e + b_1\omega^{e-1} + b_2\omega^{e-2} + \cdots + b_e = 0,}
whose coefficients $b_1, b_2, \ldots, b_e$ are rational functions of $z$.

1. \emph{If these coefficients are integral rational functions of $z$, then $\omega$ is called an integral algebraic function, or simply an integral function, of $z$.}

The same theorems hold for integral algebraic functions as for integers (Vol. II, \Go{\Here-s-2-133}{\S~149}).

If we put
\Weq{}{2}{\varphi(t) = t^e + b_1 t^{e-1} + b_2 t^{e-2} + \cdots + b_e,}
then, as we saw in \Go{\Here-s-3-172}{\S~172},
\Weq{}{3}{N(t - \omega) = \varphi(t)^f \quad (ef = n)}
is an integral power of $\varphi(t)$. So if we arrange $N(t-\omega)$ in powers of $t$, its coefficients will all again be integral rational functions, and in particular:

2. \emph{The norm and trace of an integral function $\omega$ are integral rational functions of $z$.}

3. \emph{A rational function of $z$ is an integral algebraic function only if it is an integral rational function.}

For if $\omega = -b$ is rational, then $e = 1$ and $\omega + b = 0$ is the equation of lowest degree for $\omega$, so $\omega$ is integral only if $b$ is integral and rational.

4. \emph{Every function $\eta$ in $\Omega$ can be made into an integral algebraic function by multiplying it by a nonzero rational function of $z$.}

For every function $\eta$ satisfies an equation of lowest degree:
\Weq{}{4}{b_0\eta^e + b_1\eta^{e-1} + \cdots + b_{e-1}\eta + b_e = 0,}
\NFolio{3}{636}and if we multiply by $b_0^{e-1}$ and put $b_0\eta = \omega$, we get an equation of form \Go{\Here-e-3-175-1}{(1)}.

5. \emph{A function $\omega$ of the field $\Omega$ is an integral function if it satisfies any equation}
\Weq{e-3-175-5}{5}{\psi(\omega) = \omega^m + c_1\omega^{m-1} + \cdots + c_{m-1}\omega + c_m = 0}
\emph{in which $c_1, c_2, \ldots, c_m$ are integral rational functions, even if it is not the equation of lowest degree.}

For if $\varphi(\omega) = 0$ is the equation of lowest degree for $\omega$, then for a variable $t$, $\psi(t)$ must be divisible by $\varphi(t)$. That is simply what equation \Go{\Here-e-3-175-5}{(5)} says. Thus
\[\psi(t) = \chi(t)\varphi(t),\]
where $\chi(t)$\Sic{3x873} is likewise an integral function of $t$. Now if, as assumed, $\psi(t)$ has integral coefficients, then by a theorem of Gauss the coefficients of $\varphi(t)$ and of $\chi(t)$ must also be integral functions. Cf. Vol. I, \Go{\Here-s-1-2}{\S~2}, \Go{\Here-s-1-51}{\S~20}, \Go{\Here-s-3-148}{\S~148}\footnote{This proof does not require us to assume that integral rational functions can be decomposed into linear factors, only that they can be decomposed into irreducible factors. We can thus still specify an arbitrary domain of rationality for the numerical coefficients. Later on, though, we will have to assume that an integral rational function of $z$ can be decomposed into linear factors, that is, the fundamental theorem of algebra.}.

From this follows the main theorem:

6. \emph{The sum, difference, and product of two integral functions in $\Omega$ are again integral functions}.

For if $\omega'$, $\omega''$ are two integral functions in $\Omega$ satisfying the equations
\Weq{e-3-175-6}{6}{\begin{aligned}
\omega'^{\,n'} + b_1'\omega'^{\,n'-1} + \cdots + b_{n'-1}'\omega' + b_{n'}' &= 0, \\
\omega''^{\,n''} + b_1''\omega''^{\,n''-1} + \cdots + b_{n''-1}''\omega'' + b_{n''}'' &= 0,
\end{aligned}}
let
\[\omega_1, \omega_2, \ldots, \omega_m\]
denote the products
\[\omega'^{\,\nu'}\omega''^{\,\nu''}; \quad \nu' = 0, 1, \ldots, n'-1, \quad
\nu'' = 0, 1, \ldots, n''-1,\]
and let $\omega$ be one of the three functions $\omega' \pm \omega''$, $\omega'\omega''$. Then with the help of equations \Go{\Here-e-3-175-6}{(6)} we can write
\Weq{e-3-175-7}{7}{\begin{aligned}
\omega\omega_1 &= x_{1,1}\omega_1 + \cdots + x_{1,m}\omega_m, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\omega\omega_m &= x_{m,1}\omega_1 + \cdots + x_{m,m}\omega_m,
\end{aligned}}
\NFolio{3}{637}where $m = n'n''$ and the $x_{\nu,\nu'}$ are integral rational functions of $z$. Eliminating the $\omega_i$ from \Go{\Here-e-3-175-7}{(7)} gives
\[\begin{vmatrix}
x_{1,1} - \omega, & x_{1,2}, & \ldots, & x_{1,m} \\
x_{2,1}, & x_{2,2} - \omega, & \ldots, & x_{2,m} \\
\hdotsfor{4} \\
x_{m,1}, & x_{m,2}, & \ldots, & x_{m,m} - \omega
\end{vmatrix} = 0,\]
and this is an equation for $\omega$ of form \Go{\Here-e-3-175-5}{(5)}.

By applying this theorem repeatedly, we see that every \emph{integral rational function of integral functions is again an integral function.}

7. \emph{An integral function $\omega$ is said to be divisible by an integral function $\omega'$ if there is a third integral function $\omega''$ for which}
\Weq{}{8}{\omega = \omega'\omega''}
\emph{holds.}

From this definition it follows at once:

\emph{If $\omega$ is divisible by $\omega'$ and $\omega'$ is divisible by $\omega''$, then $\omega$ is also divisible by $\omega''$.}

\emph{If $\omega'$ and $\omega''$ are divisible by $\omega$, then $\omega' \pm \omega''$ is also divisible by $\omega$.}

\emph{If $\omega_1,\Br  \omega_2,\Br  \omega_3,\Br  \ldots$ are divisible by $\omega$ and $\omega_1',\Br  \omega_2',\Br  \omega_3',\Br  \ldots$ are arbitrary integral functions, then}
\[\omega_1 \omega_1' + \omega_2 \omega_2' + \omega_3 \omega_3' + \cdots\]
\emph{is also divisible by $\omega$.}

\WSec{3}{176}{Minimal basis and field discriminant.}{Minimal basis and field discriminant.}
Since any function of the field $\Omega$ can be made into an integral algebraic function of $z$ by multiplying it by an integral rational function, there are also bases of the field consisting of \emph{integral functions} (for example, in the notation of \Go{\Here-e-3-171-2}{\S~171, (2)}, the powers of $a_0 \theta$).

Now if
\Weq{e-3-176-1}{1}{\omega_1, \ \omega_2, \ \ldots, \ \omega_n}
is such a basis consisting of integral functions, then every function of the form
\Weq{e-3-176-2}{2}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\NFolio{3}{638}is an integral function in $\Omega$ if the $x_1, x_2, \ldots, x_n$ are integral rational functions. But the converse need not hold: not all integral functions in $\Omega$ need be included in form \Go{\Here-e-3-176-2}{(2)} with \emph{integral} coefficients $x_i$.

So if there are integral functions of form \Go{\Here-e-3-176-2}{(2)} in which the $x_i$ are not all integral rational functions, we can find an integral function
\[\frac{x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}{z - c}\]
in which the $x_i$ are integral and not all divisible by $z - c$. If we reduce the $x_i$ to their constant residues (modulo $z - c$), we get an integral function $\omega$ of the form
\Weq{}{3}{\omega = \frac{c_1 \omega_1 + c_2 \omega_2 + \cdots + c_n \omega_n}{z - c},}
in which the constants $c_1, c_2, \ldots, c_n$ are certainly not all zero. If, say, $c_1$ is nonzero, we can express $\omega_1$ in terms of $\omega, \omega_2, \ldots, \omega_n$ and get a new integral basis of $\Omega$:
\Weq{e-3-176-4}{4}{\omega, \omega_2, \ldots, \omega_n.}

But for the discriminant, \Go{\Here-e-3-173-6}{\S~173, (6)} gives the relation
\Weq{}{5}{\Delta(\omega, \omega_2, \ldots, \omega_n) = \frac{c_1^2}{(z-c)^2} \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

Both discriminants are integral rational functions of $z$, but the discriminant of basis \Go{\Here-e-3-176-4}{(4)} is \emph{of lower degree than the discriminant of basis} \Go{\Here-e-3-176-1}{(1)}.

If we continue lowering the degree of the discriminant in this way, we must finally arrive at a basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ consisting of integral functions, with the property that form \Go{\Here-e-3-176-2}{(2)}, with integral rational $x_i$, expresses all and only the integral functions in $\Omega$.

8. \emph{Definition: An integral basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ of the field $\Omega$ is called a minimal basis if all the integral functions of the field $\Omega$ can be represented in the form}
\Weq{}{6}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\emph{with integral rational $x_1, x_2, \ldots, x_n$.}

Thus a minimal basis always exists.

\NFolio{3}{639}\emph{9. A system of integral functions derived from a minimal basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$,}
\Weq{e-3-176-7}{7}{\omega_\nu' = x_{\nu,1} \omega_1 + x_{\nu,2} \omega_2 + \cdots + x_{\nu,n} \omega_n,}
\[\Tight \nu = 1, 2, \ldots, n,\]
\emph{is a minimal basis if and only if the determinant}
\Weq{}{8}{X = \sum \pm x_{1,1} x_{2,2} \ldots x_{n,n}}
\emph{is a nonzero constant.}

For if this determinant, which is a rational function of $z$, has a linear factor $z - c$, we can choose constants $c_1, c_2, \ldots, c_n$ so that the $n$ integral rational functions
\[c_1 x_{1,\nu} + c_2 x_{2,\nu} + \cdots + c_n x_{n,\nu}\]
are divisible by $z - c$, without all the $c_i$ being zero. But then
\[\frac{c_1 \omega_1' + c_2 \omega_2' + \cdots + c_n \omega_n'}{z - c}\]
is an integral function, and $\omega_1',\Br  \omega_2',\Br  \ldots,\Br  \omega_n'$ is not a minimal basis.

For the discriminant we get from \Go{\Here-e-3-176-7}{(7)}, by \Go{\Here-e-3-173-6}{\S~173, (6)},
\Weq{e-3-176-9}{9}{\Delta(\omega_1', \omega_2', \ldots, \omega_n') = X^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n).}

From this it follows:

10. \emph{Apart from a constant factor, the discriminant of a minimal basis is independent of the particular choice of basis.}

Among all discriminants of bases formed from integral functions, the discriminant of a minimal basis has the \emph{lowest degree} (hence the name minimal basis). It is an integral rational function of $z$ uniquely determined by the field itself, apart from a constant factor. It is therefore also called the \emph{discriminant of the field} $\Omega$ and is denoted by $\Delta(\Omega)$.

\UnitStart{c-3-25}{3}{Chapter 25. Functionals.}{Volume III, Chapter 25}
\NextFolio{3}{640}\ChapterHead{Twenty-fifth Chapter.}{Functionals.}
\WSec{3}{177}{Rational functionals.}{Rational functionals.}
We now transfer to algebraic functions the notion of a functional, which served us in Chapter 17 of Vol. II as a foundation for the theory of algebraic numbers.

So we adjoin arbitrary variables to the field $\Omega$ and calculate with them by the rules of calculation with letters. This gives an extended field $\overline{\Omega}$ whose elements are called \emph{functionals}. The field $\overline{\Omega}$ itself is called the \emph{field of functionals}. The variables here are to be understood not as signs for varying numbers in the sense of analysis, but as mere symbols for calculation, and they should be clearly distinguished from the variables $z, \theta$ of the field $\Omega$. We will call these auxiliary variables the \emph{functional variables}.

By adjoining the variables to the field $Z$ of rational functions of $z$, we get the \emph{field $\overline{Z}$ of rational functionals}.

An integral rational function
\[\Phi(u, v, w, \ldots)\]
of the variables, with integral rational functions of $z$ as coefficients, is called an integral function in $Z$. The greatest common divisor of the coefficients of $\Phi$ is called the \emph{divisor of the function}, and the function is called \emph{primitive} if the coefficients have no common divisor. The primitive rational functions and their quotients are also called \emph{units in the field} $\overline{Z}$.

\NFolio{3}{641}The quotients of integral functions in $Z$ are the functionals in $\overline{Z}$. Every functional $\overline{A}$ in $\overline{Z}$ can be put in the form
\Weq{e-3-177-1}{1}{\overline{A} = \frac{\Phi_1}{\Phi_2} = a\frac{E_1}{E_2} = aE,}
where $\Phi_1$, $\Phi_2$, $E_1$, $E_2$ are integral functions in $Z$, including the units $E_1$, $E_2$, and $E$ is a unit in $\overline{Z}$ that takes the form of a fractional function. Here $a$ is the quotient of the divisors of $\Phi_1$ and $\Phi_2$, and so is an integral or fractional rational function of $z$.

The functions $a$ and $E$ in formula \Go{\Here-e-3-177-1}{(1)} are completely determined by $\overline{A}$, apart from \emph{constant} factors, which here play the role of \emph{numerical units}. We will call $a$ the ``\emph{absolute}'' of $\overline{A}$. We then have the theorem:

1. \emph{The absolute of a product is equal to the product of the absolutes of its factors,} and we define:

2. \emph{A rational functional is called integral if its absolute is an integral function of $z$.}

It follows from 1 that the product of two integral functionals in $\overline{Z}$ is again an integral functional. The same holds for the sum and difference of two integral functionals $\overline{A}_1$, $\overline{A}_2$ in $\overline{Z}$. For if we put
\[\overline{A}_1 = a_1\frac{E_1}{E}, \quad \overline{A}_2 = \frac{a_2E_2}{E},\]
so that
\[\overline{A}_1 \pm \overline{A}_2 = \frac{a_1E_1 \pm a_2E_2}{E},\]
where $a_1$, $a_2$ are integral rational functions of $z$ and $E_1$, $E_2$, $E$ are integral units, then the absolute of $\overline{A}_1 \pm \overline{A}_2$ is the divisor of the integral function $a_1E_1 \pm a_2E_2$, and hence is also an integral function of $z$. Thus we have the theorem:

3. \emph{The sum, difference, and product of two integral functionals in $\overline{Z}$ are again integral rational functionals.}

By definition, all units and their reciprocals are to be called \emph{integral}. If the absolute of an integral rational functional $\overline{A}$ is linear ($= z - c$), then $\overline{A}$ is called a \emph{rational prime functional} or a \emph{prime functional in} $\overline{Z}$.

\NFolio{3}{642}4. \emph{Every integral rational functional can be decomposed into prime factors, and, apart from unit factors, in only one way.}

\emph{If a product of integral functionals in $\overline{Z}$ is divisible by a prime functional, then at least one of its factors is divisible by that prime functional.}

\WSec{3}{178}{Functionals of the field $\overline{\Omega}$.}{Functionals of the field Ω.}
A functional of the field $\overline{\Omega}$ is an expression of the form
\Weq{e-3-178-1}{1}{\overline{\omega} = \overline{x}_0 + \overline{x}_1\theta + \cdots + \overline{x}_{n-1}\theta^{n-1},}
where $\theta$ is the algebraic function that generates the field $\Omega$, and $\overline{x}_0,\Br  \overline{x}_1,\Br  \ldots,\Br  \overline{x}_{n-1}$ are \emph{rational functionals}. The functional $\overline{\omega}$ is $= 0$ only if all the coefficients $\overline{x}_0,\Br  \overline{x}_1,\Br  \ldots,\Br  \overline{x}_{n-1}$ vanish.

Every functional of degree higher than the $(n-1)$th in $\theta$ can be replaced by its remainder on division by $f(\theta)$, and so reduced to the $(n-1)$th degree. The quotient of two expressions \Go{\Here-e-3-178-1}{(1)}, with denominator not $=0$, can be brought to form \Go{\Here-e-3-178-1}{(1)} as in \Go{\Here-s-3-171}{\S~171}, 1.

If we take any basis
\[\omega_1, \omega_2, \ldots, \omega_n\]
of the field $\Omega$, then $\overline{\omega}$ can also be put in the form
\Weq{}{2}{\overline{\omega} = \overline{x}_1\omega_1 + \overline{x}_2\omega_2 + \cdots + \overline{x}_n\omega_n.}
Applying this to the products $\overline{\omega}\omega_i$ and putting
\Weq{}{3}{\overline{\omega}\omega_i = \overline{x}_{i,1}\omega_1 + \overline{x}_{i,2}\omega_2 + \cdots + \overline{x}_{i,n}\omega_n,}
where the $\overline{x}_{i,k}$ are\Sic{3x877} rational functionals, we get an equation for $\overline{\omega}$:
\Weq{}{4}{\left|\begin{array}{lll}
\overline{x}_{1,1} - \overline{\omega}, & \overline{x}_{1,2}, & \ldots, \overline{x}_{1,n} \\
\overline{x}_{2,1}, & \overline{x}_{2,2} - \overline{\omega}, & \ldots, \overline{x}_{2,n} \\
\cdot & \cdot & \cdots \\
\overline{x}_{n,1}, & \overline{x}_{n,2}, & \ldots, \overline{x}_{n,n} - \overline{\omega}
\end{array}\right| = 0,}
and so:

5. \emph{Every functional in $\overline{\Omega}$ satisfies an equation}
\Weq{}{5}{\varphi(\overline{\omega}) = 0,}
\emph{where}
\Weq{e-3-178-6}{6}{\varphi(t) = t^n + \overline{A}_1 t^{n-1} + \overline{A}_2 t^{n-2}+\cdots+ \overline{A}_n\Sic{3x876}\Sic{3x875}}
\NFolio{3}{643}\emph{is a rational function of the $n$th degree in $t$ whose coefficients $\overline{A}_1,\Br \allowbreak \overline{A}_2,\Br \allowbreak \ldots,\Br \allowbreak \overline{A}_n$ are functionals of the field $\overline{Z}$.}

We define the norm and trace of the functional as in \Go{\Here-s-3-172}{\S~172}:
\Weq{}{7}{N(\overline{\omega}) = \left|\begin{array}{llll}
\overline{x}_{1,1}, & \overline{x}_{1,2}, & \ldots, & \overline{x}_{1,n} \\
\overline{x}_{2,1}, & \overline{x}_{2,2}, & \ldots, & \overline{x}_{2,n} \\
\cdot & \cdot & \cdots & \cdot \\
\overline{x}_{n,1}, & \overline{x}_{n,2}, & \ldots, & \overline{x}_{n,n}
\end{array}\right|,\Sic{3x878}}
\Weq{}{8}{\Tight S(\overline{\omega}) = \overline{x}_{1,1} + \overline{x}_{2,2} + \cdots + \overline{x}_{n,n},}
and the theorems of \Go{\Here-e-3-172-6}{\S~172, (6)} and \Go{\Here-e-3-172-21}{(21)}, also hold unchanged for the norms and traces of functionals.

Then, as in \Go{\Here-e-3-172-8}{\S~172, (8)}, we have
\Weq{}{9}{\varphi(t) = N(t - \overline{\omega}).}
The \emph{discriminant of a system of functionals} is defined as in \Go{\Here-e-3-173-1}{\S~173, (1)}, and if the functional $\overline{\omega}$ lies in a field $\overline{\Omega}_1$ of the $e$th degree contained in $\overline{\Omega}$, then $\overline{\omega}$ satisfies an equation of the $e$th degree $\varphi_1(t) = 0$. As in \Go{\Here-e-3-172-19}{\S~172, (19)}, we prove that
\[\varphi(t) = [\varphi_1(t)]^f \quad (n = ef)\]
is a power of $\varphi_1(t)$.

\WSec{3}{179}{Integral functionals of the field $\overline{\Omega}$.}{Integral functionals of the field Ω.}
6. \emph{Definition. A functional $\overline{\omega}$ in $\overline{\Omega}$ is called integral if it satisfies an equation}
\Weq{}{1}{F(\overline{\omega}) = \overline{\omega}^m + \overline{A}_1\overline{\omega}^{m-1} + \cdots + \overline{A}_{m-1}\overline{\omega} + \overline{A}_m = 0}
\emph{whose coefficients $\overline{A}_1,\Br  \ldots,\Br  \overline{A}_m$ are integral rational functionals.}

Since we know the prime factors in $\overline{Z}$ from \Go{\Here-s-3-177}{\S~177}, it follows from Gauss's theorem (Vol. I, \Go{\Here-s-1-2}{\S~2}) that if $F(t)$ is reducible in $\overline{Z}$, then every function dividing $F(t)$ also has integral coefficients. In particular, this holds for the equation of lowest degree $\varphi(\overline{\omega}) = 0$ that $\overline{\omega}$ satisfies.

The necessary and sufficient condition for a functional $\overline{\omega}$ to be integral is thus that
\[N(t - \overline{\omega}),\]
when arranged in powers of $t$, have integral rational functionals as coefficients.
\NFolio{3}{644}As in \Go{\Here-s-3-175}{\S~175}, we prove the theorems:

7. \emph{The sum, difference, and product of integral functionals in $\overline{\Omega}$ are again integral functionals.}

8. \emph{If $\overline{\omega}$ is an integral functional in $\overline{\Omega}$ by definition 6 and is also rational, then it is an integral functional in $\overline{Z}$ (by definition 2).}

9. \emph{If $\overline{\omega}$ is an integral functional in $\overline{\Omega}$, then $N(\overline{\omega})$ is an integral functional in $\overline{Z}$, and the absolute of $N(\overline{\omega})$ is called the ``absolute norm of $\overline{\omega}$''.}

The absolute norm of $\overline{\omega}$ is thus a function in $Z$.

If we denote the absolute norm by $N_a(\overline{\omega})$, we have the theorem:
\Weq{}{2}{N_a(\overline{\omega}\,\overline{\omega}') = N_a(\overline{\omega})\,N_a(\overline{\omega}').}

\WSec{3}{180}{Divisibility of functionals. Units.}{Divisibility of functionals. Units.}
We now have to repeat the theorems of Vol. II, \Go{\Here-s-2-138}{\S~155}, with very slight modifications, which we point out as we go. To simplify our wording, let lowercase Greek letters here stand for integral functionals in $\overline{\Omega}$ and lowercase Latin letters for integral functionals in $\overline{Z}$. We then have:

1. \emph{Definition: If $\beta$ is nonzero, then $\alpha$ is said to be divisible by $\beta$ if $\alpha/\beta = \gamma$ is an integral functional in $\overline{\Omega}$.}

2. \emph{If $\xi, \eta, \ldots$ are arbitrary integral functionals in $\overline{\Omega}$ and $\alpha, \beta, \ldots$ are divisible by $\delta$, then}
\[\xi\alpha + \eta\beta + \cdots\]
\emph{is also divisible by $\delta$.}

3. \emph{Definition: An integral functional $\varepsilon$ whose reciprocal $1/\varepsilon$ is integral, that is, which is a divisor of the number 1, is called a unit in $\overline{\Omega}$. A unit is a divisor of every integral functional. The product and quotient of two units are again units.}

4. \emph{Two integral functionals $\alpha$, $\beta$ that are divisible by each other are called associated. Their quotient $\alpha/\beta = \varepsilon$ is a unit. Two functionals $\alpha$ and $\alpha\varepsilon$ are associated.}

5. \emph{If $\alpha$ is divisible by $\beta$, then every functional associated with $\alpha$ is divisible by every functional associated with $\beta$.}

\NFolio{3}{645}6. \emph{If two integral functionals are associated with a third, they are also associated with one another.}

7. \emph{The norm $N(\alpha)$ is divisible by $\alpha$.}

This follows from equation \Go{\Here-e-3-178-6}{(6), \S~178}: $\varphi(\alpha)=0$, whose last coefficient $\overline{A}_n=\pm N(\alpha)$ is the norm up to sign. For that equation gives
\[\pm N(\alpha) = \alpha(\alpha^{n-1}+\overline{A}_1\alpha^{n-2}+\cdots+\overline{A}_{n-1}).\]

8. \emph{An integral functional whose absolute norm is a constant is a unit, and conversely the absolute norm of a unit $\varepsilon$ is a nonzero constant.}

For if $\varepsilon$ is a unit, then
\[N(\varepsilon) \text{ and } N\left(\frac{1}{\varepsilon}\right) = \frac{1}{N(\varepsilon)}\]
are integral functionals in $\overline{Z}$; consequently $N(\varepsilon)$ is a unit in $\overline{Z}$. Conversely, $N(\varepsilon)$ is divisible by $\varepsilon$, so if $N(\varepsilon)$ is a unit in $\overline{Z}$, then $\varepsilon$ is a divisor of 1, that is, a unit.

9. \emph{There are integral rational functions of $z$, for example the absolute norm of $\alpha$, that are divisible by $\alpha$. If $a$ is an integral rational function of $z$ of the lowest possible degree divisible by $\alpha$, then every other integral rational function of $z$ divisible by $\alpha$ is divisible by $a$.}

\WSec{3}{181}{Greatest common divisor.}{Greatest common divisor.}
If $\alpha, \beta, \ldots$ are integral functionals in $\overline{\Omega}$ and $x, y, \ldots$ are variables that do not occur in $\alpha, \beta, \ldots$, then by \Go{\Here-s-3-180}{\S~180}, 2,
\Weq{}{1}{\delta = \alpha x + \beta y + \cdots}
is also an integral functional, and in fact $\delta$ \emph{is divisible by every common divisor of $\alpha, \beta, \ldots$}. If $x_0, y_0, \ldots$ are arbitrary integral functions or functionals in $\overline{Z}$, then, as we will now prove,
\Weq{}{2}{\delta_0 = \alpha x_0 + \beta y_0 + \cdots}
is divisible by $\delta$. For if we denote the absolute norm of $\delta$ by $D$, we have
\Weq{}{3}{N(\delta) = D E(x, y, \ldots) = D E,}
and $E(x, y, \ldots)$ is a unit in $\overline{Z}$ and at the same time an integral homogeneous function of the variables $x, y, \ldots$.

\NFolio{3}{646}If $t$ denotes a new variable, then
\[N(\delta t - \delta_0) = D E(x t - x_0,\ y t - y_0, \ldots),\]
so that, on arranging in descending powers of $t$ and canceling the factor $N(\delta) = D E$ on both sides, we get
\Weq{}{4}{N\left(t - \frac{\delta_0}{\delta}\right) = t^n + \overline{C}_1 t^{n-1} + \overline{C}_2 t^{n-2} + \cdots,}
where $\overline{C}_1,\Br  \overline{C}_2 \ldots$ have no denominator other than $E$ and are consequently integral functionals in $\overline{Z}$. Thus by the definition in \Go{\Here-s-3-179}{\S~179}, 6, $\delta_0 : \delta$ is also an integral functional, as we had to prove.

We thus arrive at the following definitions:

1. \emph{The functional $\delta = \alpha x + \beta y + \cdots$, and every functional associated with $\delta$, is the greatest common divisor of $\alpha, \beta, \ldots$}

2. \emph{If $\alpha x + \beta y$ is a unit, then $\alpha$ and $\beta$ are called coprime or relatively prime. If there are functionals $\xi, \eta$ for which $\alpha \xi + \beta \eta$ is a unit, then $\alpha, \beta$ are relatively prime.}

3. \emph{If $\alpha$ is relatively prime to $\beta$ and to $\gamma$, then it is also relatively prime to $\beta\gamma$.}

For by assumption
\[\varepsilon = \alpha x + \beta y,\quad \varepsilon_1 = \alpha u + \gamma v
\Sic{3x879}\]
are units ($x, y, u, v$ are new variables). Hence
\[\alpha(\alpha u x + \gamma v x + \beta u y) + \beta \gamma v y = \varepsilon \varepsilon_1,\]
so by 2, $\alpha$ and $\beta\gamma$\Sic{3x880} are relatively prime.

4. \emph{If $\alpha$ is relatively prime to $\beta$ and $\alpha\mu$ is divisible by $\beta$, then $\mu$ is divisible by $\beta$.}

For the assumption gives
\[\alpha \mu x + \beta \mu y = \varepsilon \mu,\]
from which, since $\varepsilon$ is a unit, the proof follows.

\WSec{3}{182}{Prime functionals in $\overline{\Omega}$.}{Prime functionals in Ω.}
1. \emph{Definition. An integral functional $\pi$ in $\overline{\Omega}$ is called a prime functional if it is not a unit and is divisible only by units and by the functionals associated with it.}

\NFolio{3}{647}From this it follows:

2. \emph{If a product $\alpha\beta$ is divisible by $\pi$, then at least one of the two factors, $\alpha$ or $\beta$, is divisible by $\pi$.}

For if neither $\alpha$ nor $\beta$ is divisible by $\pi$, then both are relatively prime to $\pi$, and by \Go{\Here-s-3-181}{\S~181}, 3, $\pi$ is also relatively prime to $\alpha\beta$.

3. \emph{Every nonzero integral functional $\overline{\omega}$ is divisible by a prime functional.}

For if $\overline{\omega}$ is not itself a prime functional, it is divisible by a functional $\alpha$ different from $\overline{\omega}$\Sic{3x881}. If
\[\overline{\omega} = \alpha \overline{\omega}',\]
then $\overline{\omega}'$ is not a unit and
\[N_a(\overline{\omega}) = N_a(\alpha)\, N_a(\overline{\omega}').\]

The absolute norms that occur here are integral functions of $z$, and the degree of $N_a(\overline{\omega}')$ is lower than that of $N_a(\overline{\omega})$\Sic{3x882}. If $\overline{\omega}'$ is not yet a prime functional, we can go on in this way and must eventually come to a prime factor $\pi$ of $\overline{\omega}$.

The argument continues in the same way as in Vol. II, \Go{\Here-s-2-141}{\S~158}, except that the \emph{size} of the rational integers used there is replaced here by the \emph{degree} of integral rational functions of the variable $z$. This gives us the following theorems as well:

4. \emph{Every integral functional $\overline{\omega}$ in $\overline{\Omega}$ that is not a unit can be decomposed into a finite number of prime factors, and in only one way if associated functionals are not counted as distinct.}

In what follows we must use the theorem that an integral rational function of $z$ with numerical coefficients can be decomposed into linear factors; in other words, we must assume the fundamental theorem of algebra on the existence of roots. The first consequence is:

5. \emph{The integral rational function of $z$ of lowest degree divisible by a prime functional $\pi$ is a linear function $z - c$.}

By \Go{\Here-s-3-180}{\S~180}, 9, there are integral rational functions of $z$ divisible by $\pi$ in the first place. If we decompose such a function
\NFolio{3}{648}into linear factors, then by 2 one of these linear factors must be divisible by $\pi$. Two distinct linear functions $z - c$ and $z - c'$ cannot be divisible by the same $\pi$, for then the nonzero constant $c - c'$ would be divisible by $\pi$.

6. \emph{Every integral function $\omega$ in $\Omega$ is congruent to a constant $b$ modulo $\pi$, that is, the constant $b$ can be chosen so that $\omega - b$ is divisible by $\pi$.}

For by \Go{\Here-s-3-175}{\S~175} the function $\omega$ satisfies an equation
\[\omega^n + a_1 \omega^{n-1} + \cdots + a_{n-1}\omega + a_n = 0,\]
in which $a_1, \ldots, a_n$ are integral rational functions of $z$. If $a_1^0, \ldots, a_n^0$ are the remainders of these functions on division by $z - c$, and thus constants, it follows that
\[\omega^n + a_1^0 \omega^{n-1} + \cdots + a_{n-1}^0 \omega + a_n^0 \equiv 0 \pmod{\pi},\]
and decomposing the function on the left into linear factors gives
\Weq{}{1}{(\omega - b)(\omega - b')(\omega - b'') \cdots \equiv 0 \pmod{\pi}.}
So at least one of these linear factors must be divisible by $\pi$, as we had to prove.

There are far-reaching consequences of the unique factorization of functionals into prime factors that we have proved. We will give the most important ones here.

If, in a functional $\varphi$ of the field $\overline{\Omega}$\Sic{3x885}, a certain number of auxiliary variables, $x, y, \ldots$, occur only in the numerator, let us call
\[\varphi = \varphi(x, y, \ldots)\]
a \emph{holomorphic function} of $x, y, \ldots$. For these functions we have the theorem:

7. \emph{A holomorphic function is an integral functional in $\overline{\Omega}$ only if the coefficients of the function $\varphi$, when arranged in powers, are integral functionals.}

It is plainly enough to prove the theorem for holomorphic functions of one variable
\Weq{e-3-182-2}{2}{\varphi = x^m \varphi_0 + x^{m-1}\varphi_1 + \cdots + x \varphi_{m-1} + \varphi_m,}
since it can then be proved in general by complete induction.

Now this proof follows from Gauss's theorem:

\NFolio{3}{649}If two holomorphic functions
\[\begin{aligned}
\alpha &= \alpha_0 x^h + \alpha_1 x^{h-1} + \cdots + \alpha_h, \\
\beta &= \beta_0 x^k + \beta_1 x^{k-1} + \cdots + \beta_k
\end{aligned}\]
have a product
\[\gamma = \gamma_0 x^{h+k} + \gamma_1 x^{h+k-1} + \cdots + \gamma_{h+k}\]
whose coefficients are integral functionals, then $\gamma_0$, $\gamma_1$, $\ldots$, $\gamma_{h+k}$ can all be divisible by a prime functional $\pi$ only if either all of $\alpha_0$, $\alpha_1$, $\ldots$, $\alpha_h$ or all of $\beta_0$, $\beta_1$, $\ldots$, $\beta_k$ are divisible by $\pi$. This is proved just as in Vol. I, \Go{\Here-s-1-2}{\S~2}.

Now if \Go{\Here-e-3-182-2}{(2)} is an integral functional without $\varphi_0,\Br  \varphi_1,\Br  \ldots,\Br  \varphi_m$ all being integral, we can choose an integral functional $\mu$ and a prime factor $\pi$ of it so that
\Weq{}{3}{\chi = \mu\varphi = \alpha_0 x^m + \alpha_1 x^{m-1} + \cdots + \alpha_m,}
is divisible by $\pi$, but $\alpha_0,\Br  \alpha_1,\Br  \ldots,\Br  \alpha_m$\Sic{3x886} are not all divisible by $\pi$.

Now if $\varphi$ is integral, it satisfies an equation
\Weq{e-3-182-4}{4}{E\varphi^m = a_1 E_1 \varphi^{m-1} + a_2 E_2 \varphi^{m-2} + \cdots + a_m E_m,}
and hence, on multiplying by $\mu^m$,
\Weq{e-3-182-5}{5}{E\chi^m = \mu(a_1 E_1 \chi^{m-1} + a_2 E_2 \mu \chi^{m-2} +\cdots+a_m\mu^{m-1}E_m),\Sic{3x887}}
where $a_1, a_2, \ldots$ are integral functions in $Z$, and $E, E_1, \ldots, E_m$ are units in $\bar{Z}$. The units $E, E_1, \ldots, E_m$ may still contain $x$, but we can assume that they are holomorphic. If we arrange the right and left sides of \Go{\Here-e-3-182-5}{(5)} in powers of $x$, the coefficients of $E$ are not all divisible by $\pi$. Likewise, by the theorem just cited, the coefficients of $\chi^m$ are not all divisible by $\pi$, while on the right all the coefficients have the factor $\mu$, and hence also the factor $\pi$. This is impossible, and our theorem is proved (Vol. II, \Go{\Here-s-2-142}{\S~159}).

8. \emph{A holomorphic integral functional $\varphi$ is the greatest common divisor of all its coefficients.}

If $\alpha, \beta, \ldots$ are the coefficients of $\varphi$, then $\varphi$ is certainly divisible by the greatest common divisor of $\alpha, \beta, \ldots$. If we decompose a linear function $z - c$ into its functional prime factors, we can name the variables in these prime functionals $\pi$ as we please, and since every prime functional must divide some $z - c$, we can take its variables to be different from the variables $x, y, \ldots$ in $\varphi$. Thus
\NFolio{3}{650}we can find a functional $\psi = \varepsilon\varphi$, free of the $x, y, \ldots$, that is associated with $\varphi$. Since $\varphi/\psi$ is then integral, by 7 the coefficients of $\varphi$ must all be divisible by $\psi$, and consequently they are all divisible by $\varphi$ as well. This is what we had to prove.

This also proves:

9. \emph{A holomorphic integral functional goes over into an associated functional when its variables are renamed.}

10. \emph{Every functional $\bar\omega$ in $\bar\Omega$ goes over into a holomorphic functional when multiplied by a unit in $\bar Z$.}

For we can first represent $\bar\omega$ as the quotient of two integral holomorphic functionals
\[\overline{\omega} = \frac{\psi}{\varphi}.
\Sic{3x888}\]
If we put $N(\varphi) = \varphi\varphi'$, then, as formula \Go{\Here-e-3-182-4}{(4)}, in which $a_m E_m = \pm N(\varphi)$, shows, $\varphi'$ is associated with a holomorphic functional, and it follows that
\Weq{}{6}{E_m \bar\omega = \frac{\psi \varphi'}{a_m}.}

11. \emph{Given an integral functional $\bar\omega$, we can choose a second one $\mu$ so that $\mu$ is not divisible by any of the arbitrarily given prime functionals $\pi_1, \pi_2, \ldots$ and so that}
\Weq{}{7}{\bar\omega \mu = \alpha}
\emph{is a function in $\Omega$.}

Represent $\bar\omega$ by a holomorphic functional $\varphi$ as in 10. By 8 its coefficients are all divisible by $\bar\omega$, but not all by $\bar\omega \pi_1$. So there is a function $\alpha_1$ that is divisible by $\bar\omega$, but not by $\bar\omega \pi_1$.

Now put
\[\bar\omega_1 = \bar\omega \pi_2 \pi_3 \ldots, \quad \bar\omega_2 = \bar\omega \pi_1 \pi_3 \ldots, \quad \bar\omega_3 = \bar\omega \pi_1 \pi_2 \ldots
\Sic{3x889}\]
and choose:
\[\begin{aligned}
&\alpha_1 \text{ divisible by } \bar\omega_1, \text{ not divisible by } \bar\omega_1 \pi_1, \\
&\alpha_2 \text{ \dito} \text{ \dito} \bar\omega_2, \text{ \dito} \text{ \dito} \text{ \dito} \bar\omega_2 \pi_2, \\
&\alpha_3 \text{ \dito} \text{ \dito} \bar\omega_3, \text{ \dito} \text{ \dito} \text{ \dito} \bar\omega_3 \pi_3.
\end{aligned}\]
\[\Tight \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots.\]

Then
\[\alpha = \alpha_1 + \alpha_2 + \alpha_3 + \cdots\]
meets the requirements of theorem 11.

\NFolio{3}{651}12. \emph{Every integral functional $\bar\omega$ is the greatest common divisor of two functions $\alpha, \beta$ in $\Omega$.}

To prove this, take $\alpha = \bar\omega \mu$, divisible by $\bar\omega$, and then take $\beta$ divisible by $\bar\omega$ and $\beta : \bar\omega$ relatively prime to $\mu$. Then
\[\bar\omega = \alpha x + \beta y\]
is the greatest common divisor of $\alpha$ and $\beta$.

\WSec{3}{183}{Bases and basis forms of the functionals.}{Bases and basis forms of the functionals.}
Let
\Weq{}{1}{\omega_1, \omega_2, \ldots, \omega_n}
now be a minimal basis of the field $\Omega$ (\Go{\Here-s-3-176}{\S~176}), and
\Weq{}{2}{\alpha_1, \alpha_2, \ldots, \alpha_n}
another basis of $\Omega$. Let the linear substitution relating the $\alpha$ to the $\omega$ be
\Weq{e-3-183-3}{3}{\alpha_s = \sum\limits^{i} a_{s,i} \omega_i,}
where the $a_{s,i}$ are integral functions in $Z$ whose determinant
\Weq{e-3-183-4}{4}{A = \sum \pm a_{1,1} a_{2,2} \ldots a_{n,n}}
does not vanish identically. If $t_1, t_2, \ldots, t_n$ are variables, then
\Weq{e-3-183-5}{5}{\lambda = \alpha_1 t_1 + \alpha_2 t_2 + \cdots + \alpha_n t_n}
is the greatest common divisor of $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$.

If we substitute integral functions in $Z$ for $t_1, t_2, \ldots, t_n$, we get from $\lambda$ integral functions in $\Omega$, all divisible by $\lambda$.

1. \emph{We call $\lambda$ a basis form and $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ a basis of the functional $\lambda$ if all the functions in $\Omega$ divisible by $\lambda$\Sic{3x891} are obtained by substituting integral functions in $Z$ for the $t_i$.}

If the $\alpha_i$ form such a basis, we can choose integral functions $g_{r,s}^{(i)}$ in $Z$ so that
\Weq{}{6}{\alpha_r \omega_s = \sum\limits^{i} g_{r,s}^{(i)} \alpha_i.}

It follows that
\Weq{e-3-183-7}{7}{\lambda \omega_s = \sum\limits^{i} \alpha_i t_{i,s},}
if we set
\Weq{}{8}{t_{i,s} = \sum\limits^{r} g_{r,s}^{(i)} t_r,}
\NFolio{3}{652}and substituting the expressions \Go{\Here-e-3-183-3}{(3)} for $\alpha_i$ in \Go{\Here-e-3-183-7}{(7)} gives
\Weq{}{9}{\lambda \omega_r = \sum\limits^{i} \omega_i \sum\limits^{s} a_{s,i} t_{s,r}.}

By the definition of the norm (\Go{\Here-s-3-172}{\S~172}), $N(\lambda)$ is thus the determinant of the coefficients
\[\sum\limits^{s} a_{s,i} t_{s,r},\]
and by the multiplication theorem for determinants we can decompose it as
\Weq{e-3-183-10}{10}{N(\lambda) = A T,}
where $A$ has the meaning given in \Go{\Here-e-3-183-4}{(4)}, and $T$ is the determinant
\Weq{}{11}{T = \sum \pm t_{1,1} t_{2,2} \ldots t_{n,n}.}

Here $T$ is a homogeneous function of the $n$th degree in the $t_i$, whose coefficients are integral functions in $Z$. $A$ is itself an integral function of $z$. Now, as in Vol. II, \Go{\Here-s-2-147}{\S~164}, we prove that $T$ is a unit. For if it were not, $T$ would have some linear factor $z - c$, and by an elementary theorem on determinants we could choose integral holomorphic functionals $y_i$ in $z$, not all divisible by $z - c$, so that
\[u_s = y_1 t_{s1} + \cdots + y_n t_{sn}\]
is divisible by $z - c$ (we can even give the $y_i$ constant coefficients, since we can reduce them to their remainders modulo $z - c$).

If we now put
\[\omega = \omega_1 y_1 + \omega_2 y_2 + \cdots + \omega_n y_n,\]
it follows from \Go{\Here-e-3-183-7}{(7)} that
\[\lambda \omega = \alpha_1 u_1 + \alpha_2 u_2 + \cdots + \alpha_n u_n,\]
and from this, since the $\alpha_i$ are divisible by $\lambda$ and the $u_i$ by $z - c$, it follows that $\omega$ is divisible by $z - c$, which contradicts the definition of a minimal basis. So \Go{\Here-e-3-183-10}{(10)} shows that $A$ is the absolute norm of the functional $\lambda$:
\Weq{}{12}{N_a(\lambda) = \sum \pm a_{11} a_{22} \ldots a_{nn}.}

It is easy to find a basis for a prime functional $\pi$. Not all the elements $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ of a minimal basis can be divisible by $\pi$, since the linear form
\Weq{e-3-183-13}{13}{\omega = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n}
\NFolio{3}{653}must, after all, represent the function ``1'' as well. Suppose $\omega_1$ is not divisible by $\pi$. By \Go{\Here-s-3-182}{\S~182}, 6, there are constants $c_1, c_2, \ldots, c_n$, with the first taken $= 1$ without loss of generality, that satisfy the conditions
\[\omega_1 \equiv 1, \ \omega_2 \equiv c_2, \ \ldots, \ \omega_n\equiv c_n \pmod{\pi}.
\Sic{3x893}\]
We put
\Weq{e-3-183-14}{14}{\begin{aligned}
\alpha_1 &= (z - c)\,\omega_1,\\
\alpha_2 &= \omega_2 - c_2\,\omega_1,\\
&\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
\alpha_n &= \omega_n - c_n\,\omega_1.
\end{aligned}}

That this is a basis of $\pi$ is clear as soon as we write function \Go{\Here-e-3-183-13}{(13)} in the form
\Weq{}{15}{\omega = x_2\alpha_2 + \cdots + x_n\alpha_n + (x_1 + c_2x_2 + \cdots + c_nx_n)\,\omega_1\,;}
since $\alpha_2, \ldots, \alpha_n$ are divisible by $\pi$, $\omega$ can be divisible by $\pi$ only if the integral function in $Z$
\[x_1 + c_2x_2 + \cdots + c_nx_n\]
is divisible by $(z - c)$ and consequently $\omega$ can be represented by formula \Go{\Here-e-3-183-5}{(5)}. Formulas \Go{\Here-e-3-183-10}{(10)} and \Go{\Here-e-3-183-14}{(14)} then give
\Weq{}{16}{N_a(\pi) = z - c\,,}
and so we have the theorem:

2. \emph{The absolute norm of a prime functional is a linear function of $z$.}

This theorem marks an essential difference between the theories of numbers and of functions. In number theory there are prime ideals of different degrees, whose norms are powers of a prime number. In the theory of functions we have only prime functionals of the first degree. This is because, by the fundamental theorem of algebra, we can decompose every integral function of one variable into linear factors modulo $\pi$.

Thus the number of prime factors into which $(z - c)$ splits is $n$, since $N(z-c) = (z-c)^n$.

If we collect equal prime factors into powers, we have
\Weq{e-3-183-17}{17}{z - c = \varepsilon\,\pi_1^{e_1}\pi_2^{e_2}\pi_3^{e_3}\ldots\,,}
with
\Weq{}{18}{n = e_1 + e_2 + e_3 + \cdots\,,}
where $\varepsilon$ is a unit.

\NextFolio{3}{654}\WSec{3}{184}{Basis form and branch functional.}{Basis form and branch functional.}
By the basis form of the field $\Omega$ we mean the linear form
\Weq{}{1}{\tau = \omega_1t_1 + \omega_2t_2 + \cdots + \omega_nt_n\,,}
in which $t_1, t_2, \ldots, t_n$ are the functional variables and the coefficients $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ form a minimal basis of $\Omega$. This form is the greatest common divisor of $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ and hence a \emph{unit.} From $\tau$ we can derive all integral functions in $\Omega$ by substituting integral functions in $Z$ for the variables $t_1, t_2, \ldots, t_n$.

If we put
\Weq{}{2}{F(t) = N(t - \tau) = t^n + A_1t^{n-1} + \cdots + A_{n-1}t + A_n\,,}
then the $A_1, A_2, \ldots, A_n$ are holomorphic integral functionals in $\overline{Z}$, and $\tau$ satisfies the equation of the $n$th degree
\Weq{}{3}{F(\tau) = 0.}

If $\pi$ is a prime functional and
\[N_a(\pi) = z - c\,,\]
then by \Go{\Here-s-3-182}{\S~182}, 6, we can determine the \emph{constants} $c_1, c_2, \ldots, c_n$ from the congruences
\Weq{}{4}{\omega_1 \equiv c_1, \ \omega_2 \equiv c_2, \ \ldots, \ \omega_n \equiv c_n \pmod{\pi},}
and if we put
\Weq{}{5}{\tau_0 = c_1t_1 + c_2t_2 + \cdots + c_nt_n,}
then $\tau_0$ is a \emph{constant functional}, and $\tau - \tau_0$ is divisible by $\pi$. We now have to prove:

3. \emph{The prime functional $\pi$ is the greatest common divisor of $\tau - \tau_0$ and $z - c$:}
\Weq{}{6}{\pi = u(\tau - \tau_0) + v(z - c)\,,}
\emph{and so if $(z - c)$ is divisible by a power of $\pi$ higher than the first, then $\tau - \tau_0$ is divisible only by the first power of $\pi$.}

First, by the definition in \Go{\Here-s-3-181}{\S~181},
\Weq{}{7}{\tau - \tau_0 = t_1(\omega_1 - c_1) + t_2(\omega_2 - c_2) + \cdots + t_n(\omega_n - c_n)}
is the greatest common divisor of $(\omega_1 - c_1),\Br  (\omega_2 - c_2),\Br  \ldots,\Br  (\omega_n - c_n)$. Now if
\Weq{e-3-184-8}{8}{\omega = x_1\omega_1 + x_2\omega_2 +\cdots+x_n\omega_n \equiv 0 \pmod{\pi}\,,
\Sic{3x894}}
\NFolio{3}{655}then $x_1c_1 + x_2c_2 + \cdots + x_nc_n$ is divisible by $\pi$, and since it is a function in $Z$, it is divisible by $(z - c)$. We put
\[x_1c_1 + x_2c_2 + \cdots + x_nc_n = (z - c)y\]
and get from \Go{\Here-e-3-184-8}{(8)}
\Weq{e-3-184-9}{9}{\begin{aligned}
\omega &= x_1(\omega_1 - c_1) + x_2(\omega_2 - c_2) + \cdots + x_n(\omega_n - c_n) + (z - c)y\\
&= (\tau - \tau_0) + (z - c)y.
\end{aligned}}

Now if $(\tau - \tau_0)$ and $(z - c)$ had a common divisor $\pi\delta$, we could use \Go{\Here-s-3-182}{\S~182}, 11, to find a function $\omega$ in $\Omega$ divisible by $\pi$ and relatively prime to $\delta$. But this contradicts equation \Go{\Here-e-3-184-9}{(9)}, and our theorem is proved.

Let
\Weq{}{10}{\Phi(t) = B_0t^m + B_1t^{m-1} + \cdots + B_{m-1}t + B_m}
be a function of the $m$th degree in $t$, let $B_0, B_1, \ldots, B_m$ be integral holomorphic functionals in $\overline{Z}$ with the functional variables $t_1, t_2, \ldots, t_n$, and suppose the function satisfies the congruence condition
\Weq{e-3-184-11}{11}{\Phi(\tau) \equiv 0 \pmod{z - c}}
[as, for example, the function $F(t) = N(t - \tau)$ does]. Then
\[\Phi(\tau_0) \equiv 0 \pmod{\pi}\,,\]
and if we divide $\Phi(t)$ by $t-\tau_0$\Sic{3x895}, we get
\Weq{e-3-184-12}{12}{\Phi(t) \equiv (t - \tau_0)\Phi_1(t) \pmod{\pi}\,,}
where $\Phi_1(t)$ is a holomorphic integral functional in $\overline{Z}$ (since $\tau_0$, as a \emph{constant} functional, belongs to $\overline{Z}$). Now since only rational functions of $z$ occur in \Go{\Here-e-3-184-12}{(12)} apart from the functional variables, this congruence must also hold for the modulus $z - c$:
\Weq{}{13}{\Phi(t) \equiv (t - \tau_0)\Phi_1(t) \pmod{z - c}.}

If $\pi'$ is a second prime functional, which may also be identical with $\pi$, and $z - c$ is divisible by $\pi\pi'$, and $\tau \equiv \tau_0' \pmod{\pi'}$, then $(\tau - \tau_0)\!: \pi$ is relatively prime to $\pi'$ (by 3), and by \Go{\Here-e-3-184-11}{(11)} we have $\Phi_1(\tau_0') \equiv 0 \pmod{\pi'}$. From this we infer
\[\Phi_1(t) \equiv (t - \tau_0')\Phi_2(t),\]
first modulo $\pi'$, but then also, since the functionals lie in $\overline{Z}$, modulo $(z - c)$. So we have
\Weq{}{14}{\Phi(t) \equiv (t - \tau_0)(t - \tau_0')\Phi_2(t) \pmod{z - c}.}

From this we infer the following important theorem:

4. \emph{Let, as in \Go{\Here-e-3-183-17}{\S~183, (17)},}
\Weq{}{15}{z - c = \pi_1\pi_2\ldots\pi_n}

\NFolio{3}{656}\emph{be the decomposition into $n$ prime factors (equal or distinct), and let}
\Weq{}{16}{\tau_1, \tau_2, \ldots, \tau_n}
\emph{be the constant functionals to which $\tau$ is congruent modulo}
\Weq{}{17}{\pi_1, \pi_2, \ldots, \pi_n.}

\emph{Let $\Phi(t)$ be an integral holomorphic functional in $z$ of degree $m$ in $t$ that satisfies the condition}
\Weq{e-3-184-18}{18}{\Phi(\tau) \equiv 0 \pmod{z - c}.}
\emph{Then}
\Weq{}{19}{\Phi(t) \equiv (t - \tau_1)(t - \tau_2)\ldots(t - \tau_n)\,\Psi(t) \pmod{z - c}\,,}
\emph{where $\Psi$ is a functional of the same kind of degree $m - n$.}

It follows that:

5. \emph{A functional $\Phi$ that satisfies condition \Go{\Here-e-3-184-18}{(18)} cannot be of lower than the $n$th degree.}

And when we apply this to the function $F(t)$, we get the formula
\Weq{e-3-184-20}{20}{F(t) = N(t - \tau) \equiv (t - \tau_1)(t - \tau_2)\ldots(t - \tau_n) \pmod{z - c}.}

We can replace congruence \Go{\Here-e-3-184-20}{(20)} by an equation in the following way:

As in \Go{\Here-e-3-183-17}{(17) of the previous section}, we collect equal factors in the decomposition of $z - c$ into prime factors, and put
\Weq{}{21}{\begin{aligned}
z - c &= \pi_1^{e_1}\pi_2^{e_2}\ldots\pi_m^{e_m}\\
e_1 + e_2 + \cdots + e_m &= n\,.
\end{aligned}}
Then by \Go{\Here-e-3-184-20}{(20)} we have
\Weq{e-3-184-22}{22}{F(t) = (t - \tau_1)^{e_1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m} + (z - c)R(t)\,,}
where $R(t)$ is in the first instance an integral functional in $\Omega$. But formula \Go{\Here-e-3-184-22}{(22)} itself tells us that $R(t)$ belongs to $\overline{Z}$ and is an integral function of the functional variables $t, t_1, t_2, \ldots, t_n$.

So we can also differentiate equation \Go{\Here-e-3-184-22}{(22)}\Sic{3x896} with respect to $t$, which gives
\Weq{}{23}{\begin{aligned}
F'(t) = {}& e_1(t - \tau_1)^{e_1-1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m}\\
+ {}& e_2(t - \tau_1)^{e_1}(t - \tau_2)^{e_2-1}\ldots(t - \tau_m)^{e_m}\\
& \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
+ {}& e_m(t-\tau_1)^{e_1}(t - \tau_2)^{e_2}\ldots(t - \tau_m)^{e_m-1} + (z - c)R'(t).
\end{aligned}
\Sic{3x897}}
\NFolio{3}{657}This contains the proof of the following main theorem, which we get by putting $t = \tau_1$.

6. \emph{If $e_1 = 1$, then $F'(\tau)$ is not divisible by $\pi_1$. Otherwise $F'(\tau)$ is divisible by $\pi_1^{e_1-1}$ but not by $\pi_1^{e_1}$. The same holds for the other prime factors of $(z-c)$, so $F'(\tau)$ is relatively prime to all prime factors $z-c$ in $Z$ that are not divisible by the square of a prime factor in $\Omega$.}

Thus there are only finitely many prime factors $(z-c)$ divisible by a power of a prime factor in $\Omega$ higher than the first, and $F'(\tau)$, decomposed into prime factors, is the product of all factors $\pi^{e-1}$, where $\pi^e$ is the highest power of $\pi$ dividing $N(\pi) = z - c$.

The functional $F'(\tau)$ is called the \emph{branch functional} of the field $\Omega$.

For the absolute norm of the branch functional we get
\Weq{e-3-184-24}{24}{N_a F'(\tau) = \prod (z-c)^{e_1-1+e_2-1+\cdots},}
where the product $\prod$ extends over all linear factors $(z-c)$ that are divisible by a power of a prime factor higher than the first.

We can go on to show that this absolute norm is nothing other than the \emph{field discriminant} $D$.

To prove this, we put
\Weq{e-3-184-25}{25}{\tau^k = u_{1,k}\omega_1 + u_{2,k}\omega_2 + \cdots + u_{n,k}\omega_n,\Sic{3x898}}
where the $u_{1,k},u_{2,k},\ldots,u_{n,k}$ are homogeneous functions of the $k$th degree in $t_1, t_2, \ldots, t_n$, and the determinant
\Weq{}{26}{U =
\begin{vmatrix}
u_{1,0}, & u_{2,0}, & \ldots, & u_{n,0} \\
u_{1,1}, & u_{2,1}, & \ldots, & u_{n,1} \\
\cdot & \cdot & \cdot & \cdot \\
u_{1,n-1}, & u_{2,n-1}, & \ldots, & u_{n,n-1}
\end{vmatrix}}
is a unit.

For if $U$ were not a unit, it would have at least one linear factor $z-c$, and we could choose integral rational holomorphic functionals $y_0, y_1, \ldots, y_{n-1}$ so that
\[u_{r,0}y_0 + u_{r,1}y_1 + \cdots + u_{r,n-1}y_{n-1} \equiv 0 \pmod{z-c}\]
held without all the $y_s$ being divisible by $z-c$.

\NFolio{3}{658}Then \Go{\Here-e-3-184-25}{(25)} would give\Sic{3x900} a congruence
\[y_0 + y_1\tau + y_2\tau^2 + \cdots + y_{n-1}\tau^{n-1} \equiv 0 \pmod{z-c},\]
which theorem 5 rules out.

By \Go{\Here-e-3-174-17}{\S~174, (17)} and \Go{\Here-e-3-176-9}{\S~176, (9)}, we have
\Weq{}{27}{\begin{aligned}
N F'(\tau) &= \pm \Delta(1, \tau, \tau^2, \ldots, \tau^{n-1}) \\
&= \pm U^2 \Delta(\omega_1, \omega_2, \ldots, \omega_n) \\
&= \pm U^2 \Delta,
\end{aligned}}
so
\Weq{e-3-184-28}{28}{N_a F'(\tau) = \Delta}
is \emph{the field discriminant, which \Go{\Here-e-3-184-24}{(24)} thus decomposes into linear factors.}

We use these results to prove the following theorem as well:

7. \emph{If an integral function in $\Omega$}
\Weq{}{29}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n}
\emph{is divisible by every prime functional dividing $z-c$, then $S(\omega)$ is divisible by $z-c$.}

The $x_1, x_2, \ldots, x_n$ here are integral functions in $Z$. The function $\omega$ comes from $\tau$ by the substitution
\Weq{e-3-184-30}{30}{t_1 = x_1,\ t_2 = x_2,\ \ldots,\ t_n = x_n.}
So if $\omega$ is divisible by $\pi$, and $\omega_1 \equiv c_1,\Br  \ldots,\Br  \omega_n \equiv c_n \pmod{\pi}$, then
\[x_1c_1 + x_2c_2 + \cdots + x_nc_n \equiv 0 \pmod{\pi},\]
and consequently, since it is a function in $Z$, it is also divisible by $z-c$. Now if $\tau_1, \tau_2, \ldots, \tau_m$ are the constant functionals to which $\tau$ is congruent modulo the prime factors $\pi_1, \pi_2, \ldots, \pi_m$ of $(z-c)$, and if substitution \Go{\Here-e-3-184-30}{(30)} takes them into $\tau_1^0,\Br  \tau_2^0,\Br  \ldots,\Br  \tau_m^0$, then all these functions are divisible by $(z-c)$ [since by assumption they are divisible by a prime divisor of $(z-c)$]. Now by \Go{\Here-e-3-184-22}{(22)} we have
\Weq{}{31}{S(\tau) \equiv e_1\tau_1 + e_2\tau_2 + \cdots + e_m\tau_m,\Sic{3x899}}
and hence
\[S(\omega) \equiv e_1\tau_1^0 + e_2\tau_2^0 + \cdots + e_m\tau_m^0 \equiv 0 \pmod{z-c},\]
as we had to prove.

\WSec{3}{185}{The fractional functions in $\Omega$ and Taylor's expansion.}{The fractional functions in Ω and Taylor’s expansion.}
A fractional function $\eta$ in the field $\Omega$ can be made into an integral function $\mu$ in infinitely many ways by multiplying it by an integral function $\nu$. We then have
\Weq{}{1}{\Folio{3}{659}\eta = \frac{\mu}{\nu},}
and $\mu$ is called the numerator and $\nu$ the denominator of $\eta$. These two functions are not completely determined by $\eta$, but the functionals left after all common functional factors in the numerator and denominator have been canceled are determined. For if
\Weq{e-3-185-2}{2}{\frac{\mu}{\nu} = \frac{\mu'}{\nu'}; \quad \mu\nu' = \nu\mu',}
then every prime functional that divides $\nu$ but does not divide $\mu$ must divide $\nu'$. We call the functionals $\bar\alpha$ and $\bar\beta$ determined in this way by $\eta$ its numerator functional and denominator functional. To represent $\eta$ by functions, first take a function $\nu$ divisible by $\bar\beta$ but otherwise arbitrary, and put $\nu = \bar\beta\bar\gamma$; here $\bar\gamma$ can be taken relatively prime to any given functional. Then $\eta\nu$ is an integral function divisible by $\bar\gamma$, and we put
\[\eta\nu = \mu = \bar\alpha\bar\gamma.\]
But, as we will prove later, once $\bar\beta$ is given the functional $\bar\alpha$ can no longer be arbitrary.

We will also call the functionals $\bar\alpha, \bar\beta$, for short, \emph{the numerator and the denominator} of $\eta$.

If $\pi$ is a prime functional, there are \emph{numbers} (constants) $a, b, a', b'$ satisfying the congruences
\[\mu \equiv a,\ \ \nu \equiv b,\ \ \mu' \equiv a',\ \ \nu' \equiv b' \pmod{\pi},\]
and from \Go{\Here-e-3-185-2}{(2)} it follows that
\[ab' = ba', \quad \frac{a}{b} = \frac{a'}{b'} = c,\]
provided that $\nu$ and $\nu'$ are not divisible by $\pi$. Then $\eta - c$ is a function in $\Omega$ whose numerator, but not its denominator, is divisible by $\pi$. If $\varrho$ is an integral or fractional function whose numerator is divisible by $\pi$, but not by $\pi^2$, and whose denominator is not divisible by $\pi$ either, then $(\eta - c) : \varrho$ is a function whose denominator is not divisible by $\pi$ and whose numerator has one fewer factor $\pi$ than $(\eta - c)$ does. We put
\[\eta - c = \varrho\eta_1.\]

We apply the same argument to $\eta_1$ and so get a sequence of equations that can be continued as far as we please:
\Weq{}{3}{\Folio{3}{660}\begin{aligned}
\eta &= c + \varrho\eta_1, \\
\eta_1 &= c_1 + \varrho\eta_2, \\
&\;\cdots \\
\eta_{r-1} &= c_{r-1} + \varrho\eta_r,
\end{aligned}}
from which it follows that
\Weq{e-3-185-4}{4}{\eta = c + c_1\varrho + c_2\varrho^2 + \cdots + c_{r-1}\varrho^{r-1} + \eta_r\varrho^r.}

The sequence of constants $c, c_1, c_2, \ldots, c_{r-1}$ is completely determined by $\eta$, and $\eta_1, \eta_2, \ldots, \eta_r$ is a sequence of functions in $\Omega$ whose denominators are not divisible by $\pi$.

We might call this expression the \emph{Taylor expansion} of the function $\eta$ in powers of $\varrho$. A similar expansion can also be given for a function $\eta$ whose denominator is divisible by $\pi$, only now negative powers occur as well. For we can choose a power $\varrho^s$ so that the denominator of $\varrho^s\eta$ is no longer divisible by $\pi$, and applying expansion \Go{\Here-e-3-185-4}{(4)} to this product gives
\Weq{e-3-185-5}{5}{\eta = c\varrho^{-s} + c_1\varrho^{-s+1} + \cdots + c_{r-1}\varrho^{r-s-1} + \eta_r\varrho^{r-s}.}

\WSec{3}{186}{Birational transformation.}{Birational transformation.}
We come now to a subject that above all distinguishes the domain of algebraic functions from that of algebraic numbers, and accounts for the fact that the theory of integral functions and functionals has by no means the same character of invariance for functions as it has for numbers. It is birational transformation.

If $z_1$ is any nonconstant function of the field $\Omega$ and $N(t - z_1)$ is the $f$th power of an irreducible function of the $e$th degree (\Go{\Here-s-3-172}{\S~172}, 6), then there is an equation between $z$ and $z_1$ that is of the $e$th degree in $z_1$ and whose degree in $z$, once denominators and superfluous factors have been cleared away, we denote by $e_1$. Let this equation be
\Weq{e-3-186-1}{1}{G\bigl(\overset{e}{z_1},\, \overset{e_1}{z}\bigr) = 0.}

Of the various equations of this form there is only one irreducible one, and it is of the lowest possible degree both in $z$ and in $z_1$ (Vol. I, \Go{\Here-s-1-51}{\S~20}).

If $\theta$ is a primitive function of the field $\Omega$, then by \Go{\Here-e-3-172-12}{\S~172, (12)},
\Weq{}{2}{z_1^h\theta^k \qquad
\begin{aligned}
h &= 0, 1, \ldots, e-1 \\
k &= 0, 1, \ldots, f-1
\end{aligned}}
\NFolio{3}{661}is a basis of the field $\Omega$, and consequently every function $\omega$ in $\Omega$ can be represented in the form
\Weq{}{3}{\omega = \xi_0 + \xi_1\theta + \cdots + \xi_{f-1}\theta^{f-1},}
where $\xi_0, \xi_1, \ldots, \xi_{f-1}$ are rational functions of $z$ and $z_1$, and hence functions of the field determined by \Go{\Here-e-3-186-1}{(1)}\Sic{3x902}. If we put
\Weq{}{4}{n = ef, \quad n_1 = e_1 f,}
the functions $\xi_i$ can be represented in either of the two forms
\Weq{}{5}{\begin{aligned}
\xi &= x_0 + x_1 z_1 + x_2 z_1^2 + \cdots + x_{e-1} z_1^{e-1}, \\
&= y_0 + y_1 z + y_2 z^2 + \cdots + y_{e_1-1} z^{e_1-1},
\end{aligned}\Sic{3x901}}
where the $x$ are rational functions of $z$, and the $y$ are rational functions of $z_1$.

1. \emph{It follows that every function $\omega$ can be expressed linearly with rational coefficients in $z_1$ in terms of the $n_1$ functions}
\Weq{}{6}{z^r\theta^s \quad \begin{aligned} r &= 0, 1, \ldots, e_1-1 \\ s &= 0, 1, \ldots, f-1 \end{aligned},}
\emph{which we denote in some order by}
\Weq{}{7}{\eta_1, \eta_2, \ldots, \eta_{n_1},}
\emph{and these functions are linearly independent, that is, there is no linear relation between them with rational coefficients in $z_1$:}
\[x_1\eta_1 + x_2\eta_2 + \cdots + x_{n_1}\eta_{n_1} = 0,\]
\emph{unless the $x_1, x_2, \ldots, x_{n_1}$ all vanish.}

For $f$ is the lowest degree of an equation for $\theta$ with rational coefficients in $z$ and $z_1$ (\Go{\Here-s-3-172}{\S~172}).

If we now consider the functional
\Weq{}{8}{\tau_1 = t_1\eta_1 + t_2\eta_2 + \cdots + t_{n_1}\eta_{n_1}}
with the functional variables $t_1, t_2, \ldots, t_{n_1}$, we get a system of equations
\Weq{e-3-186-9}{9}{\tau_1^r = x_{1,r}\eta_1 + x_{2,r}\eta_2 + \cdots + x_{n_1,r}\eta_{n_1},}
where $r$ can be any natural number, including 0, and the $x_{i,r}$ are rational holomorphic functionals in $z_1$. Eliminating the $\eta$ gives an equation
\Weq{e-3-186-10}{10}{\Phi(\tau_1) = \tau_1^m + A_1\tau_1^{m-1} + \cdots + A_{m-1}\tau_1 + A_m = 0}
of degree at most $n_1$, with rational functionals in $z_1$ as coefficients.

\NFolio{3}{662}We have to prove that this degree \emph{cannot be less than} $n_1$, or, what amounts to the same thing, that $\eta_1, \eta_2, \ldots, \eta_{n_1}$ can be expressed rationally in terms of $\tau_1$. This follows if we take the partial derivative of \Go{\Here-e-3-186-10}{(10)} with respect to one of the $t_\nu$:
\[\Phi'(\tau_1)\,\eta_\nu + \frac{\partial A_1}{\partial t_\nu}\tau_1^{m-1}
+ \cdots + \frac{\partial A_{m-1}}{\partial t_\nu}\tau_1
+ \frac{\partial A_m}{\partial t_\nu} = 0.
\Sic{3x903}\]

Now since $\Phi'(\tau_1)$ does not vanish when $m$ is the lowest possible degree of equation \Go{\Here-e-3-186-10}{(10)}, this immediately gives the required expression for $\eta_\nu$. Thus $m = n_1$. This proves:

2. \emph{The functional $\tau_1$ satisfies an irreducible equation of the $n_1$th degree with coefficients in $z_1$.}

So if in \Go{\Here-e-3-186-9}{(9)} we set $r = 0, 1, 2, \ldots, n_1-1$, we get a system of linear equations for $\eta_1, \eta_2, \ldots, \eta_{n_1}$ whose determinant is a nonvanishing functional in $z_1$, and we can therefore give the variables $t_i$ constant values for which the determinant still does not vanish. If this substitution takes $\tau_1$ into $\theta_1$, then from system \Go{\Here-e-3-186-9}{(9)} we can express $\eta_1, \eta_2, \ldots, \eta_{n_1}$ rationally in terms of $z_1$ and $\theta_1$.

This, then, proves:

3. \emph{If $z_1$ is any nonconstant function in $\Omega$, and $\theta_1$ is a second function of the same field that satisfies no equation of lower than the $n_1$th degree with coefficients in $z_1$, then all the functions of the field $\Omega$, including $z$ and $\theta$, can be expressed rationally in terms of $z_1$ and $\theta_1$.}

There is always an equation with constant coefficients between any two functions $\alpha, \beta$ of the field $\Omega$:
\Weq{}{11}{F(\alpha, \beta) = 0,}
and among all possible equations of this form there is one of the lowest possible degree both in $\alpha$ and in $\beta$.

\UnitStart{c-3-26}{3}{Chapter 26. Numerical values of the algebraic functions.}{Volume III, Chapter 26}
\NextFolio{3}{663}\ChapterHead{Twenty-sixth Chapter.}{Numerical values of the algebraic functions.}
\WSec{3}{187}{The point.}{The point.}
We now come to the question of how to give algebraic functions a meaning in the domain of \emph{numbers}. We take as given the domain of real and imaginary rational and irrational numbers, and the four operations in that domain. We extend this domain by adding a numerical sign ``Infinity'': $\infty$, and calculate with this sign too in the familiar way, so that
\Weq{}{1}{\frac{1}{\infty} = 0, \quad \frac{1}{0} = \infty, \quad \infty \cdot \infty = \infty,}
while the symbols
\[\infty \pm \infty, \quad 0 \cdot \infty, \quad \frac{0}{0}, \quad \frac{\infty}{\infty}\]
\emph{have no meaning} (or else in each particular case they are given an arbitrary numerical value as needed).

The field $\Omega$ now consists of all possible algebraic functions $\alpha, \beta, \gamma, \dots$ that, by \Go{\Here-s-3-186}{\S~186}, can be represented as rational functions of two of them with numerical coefficients. For now it does not matter how they are represented.

We now give the following definition:

1. \emph{If all the individuals $\alpha, \beta, \gamma, \dots$ of the field $\Omega$ are replaced by definite numerical values $\alpha_0, \beta_0, \gamma_0, \dots$ in such a way that}
\[\begin{aligned}
&1. & \alpha &= \alpha_0,\ \text{if $\alpha$ is constant,}\\
&2. & (\alpha + \beta)_0 &= \alpha_0 + \beta_0,\\
&3. & (\alpha - \beta)_0 &= \alpha_0 - \beta_0,\\
&4. & (\alpha\beta)_0 &= \alpha_0\beta_0,\\
&5. & \left(\frac{\alpha}{\beta}\right)_0 &= \frac{\alpha_0}{\beta_0},
\end{aligned}\]
\NFolio{3}{664}\emph{then we assign a point $\mathfrak{P}$ to such a combination of values.} We say that $\alpha = \alpha_0$, or that $\alpha$ has the value $\alpha_0$ at the point $\mathfrak{P}$. Two points $\mathfrak{P}$ and $\mathfrak{P}'$ are called distinct if and only if there is at least one function in $\Omega$ that has different values at $\mathfrak{P}$ and $\mathfrak{P}'$.

Rules 2 to 5 fail in the exceptional cases, namely 2 and 3 when $\alpha_0$ and $\beta_0 = \infty$; 4 when $\alpha_0 = 0$, $\beta_0 = \infty$ or $\alpha_0 = \infty$, $\beta_0 = 0$; and 5 when $\alpha_0$ and $\beta_0$ are both $= 0$ or both $= \infty$.

Nevertheless the functions $(\alpha \pm \beta)_0$, $(\alpha\beta)_0$, and $(\alpha : \beta)_0$ must have definite values in these cases too. These are determined not directly by rules 2 to 5, but indirectly.

\emph{The point, then, is an invariant notion belonging to the field $\Omega$}, and has nothing to do with the accident of which of the functions of $\Omega$ we take as the independent variable.

To find all the points, proceed as follows: If $\mathfrak{P}$ is a point, there are functions that have a finite value there, for if a function $\alpha$ is infinite at $\mathfrak{P}$, then $1 : \alpha$ is finite. Take such a function as the independent variable $z$ and denote its value at the point $\mathfrak{P}$ by $c$. All integral functions of $z$ are then finite at $\mathfrak{P}$ as well, for if $\omega$ is an integral function satisfying the equation
\[\omega^{n} + a_1\omega^{n-1} + \cdots + a_n = 0,\]
then
\[1 + \frac{a_1}{\omega} + \frac{a_2}{\omega^2} + \cdots + \frac{a_n}{\omega^n} = 0\]
must be satisfied at $\mathfrak{P}$, and since the $a_1, a_2, \dots, a_n$, as integral rational functions of $z$, are finite at $\mathfrak{P}$, $\omega$ cannot be $= \infty$.

Every congruence modulo $z - c$ must therefore become a true equation at the point $\mathfrak{P}$, even when the congruence is between holomorphic integral functionals. So if $\tau$ is the basis form of $\Omega$ in $Z$, then by \Go{\Here-e-3-184-20}{\S~184, (20)}, the equation
\[(\tau - \tau_1)(\tau - \tau_2)\dots(\tau - \tau_n) = 0\]
must hold.

One of the factors on the left must therefore vanish at $\mathfrak{P}$. If it is $\tau - \tau_1$, then this factor corresponds to a prime factor $\pi$ of $z - c$. So at $\mathfrak{P}$ we have
\Weq{}{2}{\omega_1 = c_1, \quad \omega_2 = c_2, \dots, \omega_n = c_n,}
\NFolio{3}{665}where $c_1, c_2, \ldots, c_n$ are the numerical values determined by the congruences
\Weq{}{3}{\omega_1 \equiv c_1,\ \omega_2 \equiv c_2,\ \ldots,\ \omega_n \equiv c_n \pmod{\pi}.}
This determines the values of all integral functions of $z$ at the point $\mathfrak{P}$. Every integral function $\omega$ is congruent modulo $z - c$ to an expression
\[a_1\omega_1 + a_2\omega_2 + \cdots + a_n\omega_n\]
with constant coefficients $a$, and is divisible by $\pi$ if and only if
\[a_1c_1 + a_2c_2 + \cdots + a_nc_n = 0.\]
It follows, then:

2. \emph{Of the integral functions of $z$, only those divisible by $\pi$ have the value 0 at $\mathfrak{P}$.}

Since every fractional function in $\Omega$ can be represented so that its numerator and denominator are not both divisible by $\pi$, this determines the value of every function at $\mathfrak{P}$.

3. \emph{The prime factor $\pi$ is said to be generated by the point $\mathfrak{P}$. It cannot be generated by a point distinct from $\mathfrak{P}$.}

Conversely, one can also generate a point from every prime factor $\pi$ in $z$.

If $z - c$ is the linear function divisible by $\pi$, give the function $z$ the value $c$. Then take a function $\varrho$ divisible by $\pi$ but not by $\pi^2$, and put, by \Go{\Here-e-3-185-5}{\S~185, (5)}, for every function $\eta$:
\Weq{}{4}{\eta = a\varrho^m + \eta_1\varrho^{m+1},}
where $m$ is a rational integer and $\eta_1$ is a function whose denominator is not divisible by $\pi$. Give the function $\varrho$ the value 0 and the function $\eta$ the value
\[\begin{aligned}
\eta_0 &= \infty, \text{ if } m < 0,\\
\eta_0 &= a, \text{ if } m = 0,\\
\eta_0 &= 0, \text{ if } m > 0.
\end{aligned}\]

4. \emph{The values of all the functions $\eta$ determined in this way satisfy conditions 1 to 5 and thus constitute a point, which is said to be generated by the prime functional $\pi$.}

So from a single function $z$ and the prime factors of the linear forms $z - c$ we can derive all the points at which
\NFolio{3}{666}$z$ has a finite value. To determine the others as well, we must use a second function, say $z_1 = 1 : z$, which has the finite value 0 at the \Example{129}points still missing, of which there are only finitely many.

\emph{The totality of the points forms the absolute Riemann surface}\footnote{According to Riemann's theory of algebraic functions, each point of the closed multisheeted surface corresponds to a point in our sense. If $z$ is the independent variable, the Riemann surface is spread out over the $z$-plane in $n$ sheets. We may take as the absolute Riemann surface any surface with which all those multisheeted surfaces can be put in single-valued and continuous correspondence.}.

\WSec{3}{188}{Order numbers.}{Order numbers.}
1. \emph{If $\mathfrak{P}$ is a point, we assign order 0 at $\mathfrak{P}$ to every function $\eta$ that takes a finite, nonzero value at that point.}

2. \emph{If $\omega$ runs through all the functions vanishing at $\mathfrak{P}$, and $\varrho$ is one of these functions for which all the quotients}
\[\frac{\omega}{\varrho}\]
\emph{have finite values, then $\varrho$ has order 1.}

We also say that $\varrho$ becomes infinitely small to first order at $\mathfrak{P}$.

If $\dfrac{\varrho'}{\varrho}$ is neither zero nor infinite, then $\varrho'$ likewise has order 1 by this definition. Conversely, if $\varrho$ and $\varrho'$ both have order number 1, then $\varrho : \varrho'$ and $\varrho' : \varrho$ are neither zero nor infinite.

3. \emph{If $\varrho$ is of the first order and $\omega$ is any function in $\Omega$, then $\omega$ has order number $n$ if $\varrho^{-n}\omega$ becomes neither zero nor infinite at $\mathfrak{P}$.}

This determination of the order $n$ does not depend on which function of the first order we have taken. If $n$ is positive, then $\omega$ becomes zero; if $n$ is negative, then $\omega$ becomes infinite; and if $n = 0$, then $\omega$ has a finite, nonzero value at $\mathfrak{P}$.

\NFolio{3}{667}The definition of the \Example{114}order number is thus tied to the point $\mathfrak{P}$. It is invariant for the field $\Omega$.

That every function at every point $\mathfrak{P}$ is assigned a definite \emph{integer} $n$ as its order number now follows from \Go{\Here-e-3-185-5}{\S~185, (5)}.

Take a function $z$ that remains finite at $\mathfrak{P}$ as the independent variable, determine the prime functional $\pi$ belonging to $\mathfrak{P}$, and choose a function $\varrho$ whose numerator is divisible by $\pi$ but not by $\pi^2$. This function is of the first order.

We can then put any function $\omega$ in the form
\Weq{e-3-188-1}{1}{\omega = a\varrho^n + \eta_1\varrho^{n+1},}
where $a$ is a nonzero constant, and $n$ is \emph{the order number} of $\omega$.

If $\varrho$ has order 1, then $\varrho^n$ has order $n$.

The following theorems hold for order numbers, and all follow easily from \Go{\Here-e-3-188-1}{(1)}:

4. \emph{The order of a product of two functions is the sum of the orders of the factors. The order of a quotient is the difference between the orders of the numerator and denominator.}

\emph{The order of a sum is the lowest of the orders of the summands. If several summands have the same lowest order number, the order of the sum can be higher, but not lower.}

\emph{A function that vanishes at $\mathfrak{P}$ to the $n$th order is also said to vanish to first order at $n$ coincident points.}

\WSec{3}{189}{\Example{120}Polygons.}{Polygons.}
1. \emph{Definition. Collections of points that may contain the same point more than once are called polygons or many-sided figures} (of the field $\Omega$).

The number of points of a polygon is called its \emph{order}, and a polygon of the $m$th order is also called an $m$-gon for short.

We shall denote polygons by the capital letters of the German alphabet $\mathfrak{A},\Br  \mathfrak{B},\Br  \mathfrak{C},\Br  \ldots$.

\NFolio{3}{668}2. \emph{By the product $\mathfrak{A}\mathfrak{B}$ of two polygons we mean the polygon that contains the points of both $\mathfrak{A}$ and $\mathfrak{B}$ together; a point $\mathfrak{P}$ that occurs $r$ times in $\mathfrak{A}$ and $s$ times in $\mathfrak{B}$ occurs $r+s$ times in the product. The order of a product is the sum of the orders of the factors.}

Thus, if we denote distinct points by $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots$, we can put every polygon $\mathfrak{A}$ in the form
\Weq{}{1}{\mathfrak{A} = \mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\cdots}
in one way. The points are thus the \emph{prime elements} in the arithmetic of polygons. To have a representative for the unit as well, we must include the ``null polygon'' $\mathfrak{O}$, which contains no points at all.

The \emph{greatest common divisor} of two polygons $\mathfrak{A}, \mathfrak{B}$ contains every point that occurs in both $\mathfrak{A}$ and $\mathfrak{B}$, with as many occurrences as the two have in common.

The \emph{least common multiple} contains every point of $\mathfrak{A}$ and $\mathfrak{B}$, with the higher of the orders with which it occurs in $\mathfrak{A}$ and $\mathfrak{B}$.

3. \emph{If $z$ is a variable of the field $\Omega$ and $n$ is the degree of the field with respect to $z$, then $z$ takes each value $c$ at $n$ points.}

For if we decompose $z - c$ into its prime factors [\Go{\Here-e-3-183-17}{\S~183, (17)}]:
\[z - c = \pi_1^{e_1}\pi_2^{e_2}\cdots, \quad e_1 + e_2 + \cdots = n,\]
then each of these prime factors gives rise to a point; for example, $\pi_1$ gives rise to the point $\mathfrak{P}_1$ where the function $z - c$ vanishes to the $e_1$th order. If we count this point $e_1$ times, we get a polygon $\mathfrak{P}_1^{e_1}\mathfrak{P}_2^{e_2}\cdots$ of order $n$, at whose points the function $z - c$ vanishes.

But the same theorem also holds for the value $c = \infty$, since the degree of the field $\Omega$ with respect to $1 : z$ is the same as with respect to $z$.

4. \emph{The $n$ points at which $z$ takes a value $c$ are called conjugate with respect to $z$, and the values $\eta_1, \eta_2, \ldots, \eta_n$ that a function $\eta$ in $\Omega$ takes at $n$ conjugate points are likewise called conjugate with respect to $z$, and $z$ is said to be of order $n$. The constants, and only the constants, have order 0.}

\NextFolio{3}{669}\WSec{3}{190}{Branch points and branch numbers.}{Branch points and branch numbers.}
By \Go{\Here-s-3-184}{\S~184} there are only finitely many points at which $z-c$ vanishes to an order higher than the first. These are called the branch points of $\Omega$ in $z$.

We construct a polygon $\mathfrak{Z}_z$ that contains $(e-1)$ copies of each point $\mathfrak{P}$ at which $z-c$ or $1:z$ vanishes to the $e$th order. This polygon is called the \Example{170}\emph{branch polygon of $\Omega$ with respect to $z$}, and its order
\Weq{}{2}{w_z = \sum(e-1)}
is called the \emph{branch number} with respect to $z$\footnote{If we spread out the Riemann surface over the $z$-plane, then $n$ is the number of sheets lying one above another, and $w_z$ is the number of branch points of this surface.}.

In \Go{\Here-e-3-184-20}{\S~184, (20)} we found the formula
\Weq{e-3-190-3}{3}{N(t-\tau) \equiv (t-\tau_1)(t-\tau_2)\ldots(t-\tau_n) \pmod{z-c},}
where $\tau$ denotes the basis form of the field $\Omega$ with respect to $z$, and $\tau_1, \tau_2, \ldots, \tau_n$ are the constant functionals, equal or distinct, to which $\tau$ is congruent modulo the prime factors of $z-c$, that is, the values that $\tau$ takes at the points $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$ conjugate with respect to $z$. At each of these points \Go{\Here-e-3-190-3}{(3)} must become a true equality, and from this we get, for example,
\Weq{}{4}{N(\tau) = \tau_1 \tau_2 \ldots \tau_n \,,}
\Weq{e-3-190-5}{5}{\Tight S(\tau) = \tau_1 + \tau_2 + \cdots + \tau_n,}
as the values of the rational functionals $N(\tau)$ and $S(\tau)$ at $z=c$. If we substitute rational functions of $z$ for the functional variables, corresponding formulas hold for the functions in $\Omega$, provided neither of the exceptional cases $0\cdot \infty$, $\infty+\infty$ occurs.

If, then, $\eta_1, \eta_2, \ldots, \eta_n$ is a basis of $\Omega$, and $\eta_{i,1},\Br  \eta_{i,2},\Br  \ldots,\Br  \eta_{i,n}$ are conjugate values of $\eta_i$ with respect to $z$, then by \Go{\Here-e-3-190-5}{(5)} and the definition of the discriminant in \Go{\Here-s-3-173}{\S~173},
\Weq{}{6}{\Delta(\eta_1, \eta_2, \ldots, \eta_n) = (\sum \pm \eta_{1,1}\eta_{2,2}\ldots\eta_{n,n})^2.}
If two functions $z$ and $z'$ in $\Omega$ stand in a linear relation
\Weq{}{7}{z' = \dfrac{az+b}{cz+\partial},}
\NFolio{3}{670}where $a, b, c, \partial$ are constants whose determinant $a\partial - bc$ is nonzero, then the branch polygons $\mathfrak{Z}_z$ and $\mathfrak{Z}_{z'}$ are identical, and consequently $w_z = w_{z'}$ as well. For if at a point $z-z_0$ or $1:z$ vanishes to the $e$th order, then at the same point
\[z' - z_0' = \dfrac{(a\partial-bc)(z-z_0)}{(cz+\partial)(cz_0+\partial)},\]
or, if $z_0$ is infinite and hence $z_0' = a:c$,
\[z' - z_0' = \dfrac{-(a\partial-bc)}{c(cz+\partial)},\]
and if $z_0' = \infty$ and hence $cz_0+\partial = 0$,
\[\dfrac{1}{z'} = \dfrac{cz+\partial}{az+b},\]
likewise becomes infinitely small to the $e$th order.

If we apply this to $z' = 1:z$, we get the branch points at which $z$ has a finite value from the field discriminant $D_z$ by \Go{\Here-e-3-184-24}{\S~184, (24)}, \Go{\Here-e-3-184-28}{(28)}. The branch points at which $z=\infty$ and thus $z'=0$ are still missing, and we get these in the same way from the roots equal to zero of the field discriminant $D_{z'}$. We therefore have the theorem:

5. \emph{The branch number $w_z$ is equal to the degree of the field discriminant $D_z$, plus the number of roots of $D_{z'}$ that are equal to zero.} ($z' = 1:z$).

\WSec{3}{191}{Polygon quotients and polygon classes.}{Polygon quotients and polygon classes.}
A function $\eta$ in $\Omega$ has a nonzero order number at only finitely many points. The sum of the positive order numbers is as large as the sum of the negative ones, namely, equal to the order of the function $\eta$ (\Go{\Here-s-3-189}{\S~189}, 4). If the order numbers of $\eta$ are known at every point $\mathfrak{P}$, then they determine the function $\eta$ up to a constant factor. For if a second function $\eta'$ has the same order numbers everywhere, then $\eta:\eta'$ has order number $0$ everywhere and is therefore constant (\Go{\Here-s-3-189}{\S~189}, 4).

We form a polygon $\mathfrak{A}$ by including each point at which $\eta$ has a positive order number as many times as this order number indicates, and a second polygon $\mathfrak{B}$ by including, in
\NFolio{3}{671}the same way, the points at which $\eta$ has a negative order number. The polygons $\mathfrak{A}$ and $\mathfrak{B}$ then have the same order, namely, the order of the function $\eta$, and these polygons determine the function $\eta$ up to a constant factor.

We can therefore introduce the symbolic notation
\Weq{e-3-191-1}{1}{\eta = \dfrac{\mathfrak{A}}{\mathfrak{B}}\,,}
and call $\mathfrak{A}$ the \emph{numerator} or \Example{111}\emph{upper polygon}, and $\mathfrak{B}$ the \emph{denominator} or \emph{lower polygon} of $\eta$. Under this definition, $\mathfrak{A}$ and $\mathfrak{B}$ are at first relatively prime. But we will extend this notation by setting, for an arbitrary polygon $\mathfrak{M}$,
\Weq{e-3-191-2}{2}{\dfrac{\mathfrak{M}\mathfrak{A}}{\mathfrak{M}\mathfrak{B}} = \dfrac{\mathfrak{A}}{\mathfrak{B}}.}
The notation \Go{\Here-e-3-191-1}{(1)} is then free of the restriction that $\mathfrak{A}$ and $\mathfrak{B}$ must be relatively prime. The two polygons still have the same order, but it can be greater than the order of $\eta$.

With this representation of the functions $\eta$, the same rules hold for multiplication and division as in arithmetic with fractions of natural numbers.

In \Go{\Here-e-3-191-1}{(1)}, $\mathfrak{A}, \mathfrak{B}$ cannot be arbitrary $m$-gons, and finding the relation between them is the great question that \emph{Abel's theorem} answers in another way.

We give the following definition:

1. \emph{If two $n$-gons $\mathfrak{A}, \mathfrak{A}'$ can be the upper and lower polygons of a function $\eta$ in $\Omega$, then $\mathfrak{A}$ and $\mathfrak{A}'$ are called equivalent.}

In symbols: if there is a function $\eta$ for which the notation
\[\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\]
applies, then
\Weq{}{3}{\mathfrak{A} \sim \mathfrak{A}'.}

From the formula
\[\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\,, \quad \eta' = \dfrac{\mathfrak{A}}{\mathfrak{A}''}\,, \quad \dfrac{\eta'}{\eta} = \dfrac{\mathfrak{A}'}{\mathfrak{A}''}\]
we get the theorem:

\NFolio{3}{672}2. \emph{If two $n$-gons are equivalent to a third, then they are also equivalent to one another. We accordingly collect equivalent polygons $\mathfrak{A}, \mathfrak{A}', \ldots$ into a \Example{121}polygon class $A$. Each polygon belongs to one and only one class.}

There are also polygons that are equivalent to no other polygon and therefore each form a class of their own. These are called \emph{isolated polygons}.

3. \emph{If $\mathfrak{A} \sim \mathfrak{A}'$, $\mathfrak{B} \sim \mathfrak{B}'$, then $\mathfrak{A}\mathfrak{B} \sim \mathfrak{A}'\mathfrak{B}'$.}

This follows from
\Weq{}{4}{\eta = \dfrac{\mathfrak{A}}{\mathfrak{A}'}\,, \quad \eta_1 = \dfrac{\mathfrak{B}}{\mathfrak{B}'}\,, \quad \eta\eta_1 = \dfrac{\mathfrak{A}\mathfrak{B}}{\mathfrak{A}'\mathfrak{B}'}.}

The class $C$ to which the product $\mathfrak{A}\mathfrak{B}$ of polygons from the classes $A, B$ belongs therefore contains all products of a polygon of class $A$ with a polygon of class $B$ (and in some circumstances others as well), and so is completely determined by the classes $A$ and $B$. This is the basis for the multiplication (composition) of classes, which is expressed by the formula
\Weq{}{5}{C = AB = BA.}

Thus from an equation between three classes $A, B, M$,
\[MA = MB,\]
it follows that $A = B$. For if $\mathfrak{M}\mathfrak{A} \sim \mathfrak{M}\mathfrak{B}$, then \Go{\Here-e-3-191-2}{(2)} gives $\mathfrak{A} \sim \mathfrak{B}$. If $\mathfrak{A} \sim \mathfrak{A}'$ and
\[\mathfrak{A}\mathfrak{B} = \mathfrak{C} \quad \text{and} \quad \mathfrak{A}'\mathfrak{B} = \mathfrak{C}'\,,\]
then $\mathfrak{C} \sim \mathfrak{C}'$ as well. Thus, if $\mathfrak{A}$ is contained in $\mathfrak{C}$, then every polygon equivalent to $\mathfrak{A}$ is contained in a polygon $\mathfrak{C}'$ equivalent to $\mathfrak{C}$.

4. \emph{We call a class $C$ divisible by a class $A$ if a polygon of $A$ is contained in a polygon of $C$, and put}
\Weq{}{6}{AB = C.}

\emph{The class $B$ is completely determined by $A$ and $C$.}

\WSec{3}{192}{Families of polygons.}{Families of polygons.}
If $\mathfrak{A},\Br  \mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ are polygons of a class $A$, then there are $s$ functions in $\Omega$:
\Weq{e-3-192-1}{1}{\eta_1 = \dfrac{\mathfrak{A}_1}{\mathfrak{A}}\,, \quad \eta_2 = \dfrac{\mathfrak{A}_2}{\mathfrak{A}}\,, \quad \cdots, \quad \eta_s = \dfrac{\mathfrak{A}_s}{\mathfrak{A}}\,.}

\NFolio{3}{673}If $\mathfrak{P}$ is any point and $\varrho$ is a function that has order 1 at that point, we put, by \Go{\Here-s-3-185}{\S~185},
\Weq{e-3-192-2}{2}{\begin{aligned}
\eta_1 &= e_1\varrho^m + \sigma_1\varrho^{m+1},\\
\eta_2 &= e_2\varrho^m + \sigma_2\varrho^{m+1},\\
&\text{\quad$\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot$}\\
\eta_s &= e_s\varrho^m + \sigma_s\varrho^{m+1},
\end{aligned}}
where $e_1, e_2, \ldots, e_s$ are constants that do not all vanish, and $\sigma_1,\Br  \sigma_2,\Br  \ldots,\Br  \sigma_s$ are functions that are finite at $\mathfrak{P}$; $m$ is the lowest order number at $\mathfrak{P}$ among the functions $\eta_i$.

The collection of functions
\Weq{}{3}{\eta = c_1\eta_1 + c_2\eta_2 + \cdots + c_s\eta_s}
with constant coefficients $c_1, c_2, \ldots, c_s$ is called a \emph{family}. We denote it by
\Weq{}{4}{(\eta_1, \eta_2, \ldots, \eta_s),}
and call $\eta_1, \eta_2, \ldots, \eta_s$ a \emph{basis of the family}. The order of $\eta$ at $\mathfrak{P}$ is not less than $m$ (it is greater if $e_1c_1 + e_2c_2 + \cdots + e_sc_s = 0$). But $\eta$ cannot become infinite at any point $\mathfrak{P}$ not contained in $\mathfrak{A}$, or to an order higher than the number of times the point $\mathfrak{P}$ occurs in $\mathfrak{A}$.

We can therefore write
\Weq{}{5}{\eta = \frac{\mathfrak{A}'}{\mathfrak{A}},}
where $\mathfrak{A}'$ likewise belongs to class $A$.

If we take another polygon $\mathfrak{B}$ of class $A$ instead of $\mathfrak{A}$ and put
\Weq{}{6}{\zeta = \frac{\mathfrak{A}}{\mathfrak{B}},}
then it follows from \Go{\Here-e-3-192-1}{(1)}\Sic{3x907} that
\Weq{e-3-192-7}{7}{\begin{aligned}
\zeta\eta_1 &= \eta_1' = \frac{\mathfrak{A}_1}{\mathfrak{B}},\\
\zeta\eta_2 &= \eta_2' = \frac{\mathfrak{A}_2}{\mathfrak{B}},\\
&\text{\quad$\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot$}\\
\zeta\eta_s &= \eta_s' = \frac{\mathfrak{A}_s}{\mathfrak{B}}
\end{aligned}}
and
\Weq{}{8}{\zeta\eta = \eta' = c_1\eta_1' + c_2\eta_2' + \cdots + c_s\eta_s' = \frac{\mathfrak{A}'}{\mathfrak{B}}.}

Every polygon $\mathfrak{A}'$ generated by the denominator $\mathfrak{A}$ and a system of constants $c_1, c_2, \ldots, c_s$ is thus also generated by any denominator equivalent to
\NFolio{3}{674}$\mathfrak{A}$ and the same system of constants, and so this polygon $\mathfrak{A}'$ depends only on the constants and on the polygons $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$. The collection of these polygons is called a \emph{family of polygons} with \emph{basis} $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$, and is denoted by
\Weq{}{9}{(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s).}

If the polygons $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ have greatest common divisor $\mathfrak{M}$, then this divisor is contained in all the polygons of the family and is called the \emph{divisor of the family}. But we can choose a polygon $\mathfrak{A}' = \mathfrak{M}\mathfrak{B}$ in the family so that $\mathfrak{B}$ contains none of the points we care to specify.

For if a point $\mathfrak{P}$ occurs $\mu$ times in $\mathfrak{M}$ and $\nu$ times in $\mathfrak{A}$, and $\varrho$ is a function that vanishes to first order at $\mathfrak{P}$, then in the expansions \Go{\Here-e-3-192-2}{(2)} we have
\[m = \mu - \nu,\]
and the expansion of $\eta = \mathfrak{A}' : \mathfrak{A} = \mathfrak{M}\mathfrak{B} : \mathfrak{A}$ is
\[\eta = e\varrho^m + \sigma\varrho^{m+1},\]
where
\[e = e_1c_1 + e_2c_2 + \cdots + e_sc_s.\]

Thus, if we choose the $c_i$ so that $e$ does not vanish, then $\mathfrak{P}$ is not contained in $\mathfrak{B}$.

A family that has a divisor $\mathfrak{M}$ is called an \emph{improper family}.

If the functions $\eta_1, \eta_2, \ldots, \eta_s$ satisfy a relation of the form
\Weq{}{10}{c_1\eta_1 + c_2\eta_2 + \cdots + c_s\eta_s = 0,}
in which the constants $c_1, c_2, \ldots, c_s$ are not all $= 0$, then the functions \Go{\Here-e-3-192-7}{(7)} satisfy the same relation
\Weq{}{11}{c_1\eta_1' + c_2\eta_2' + \cdots + c_s\eta_s' = 0.\Sic{3x908}}
We then call these functions \emph{linearly dependent}. Accordingly, the polygons $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ of the family are also called linearly dependent. We can then express one of the functions, say $\eta_s$, linearly in terms of the others, and the family $(\eta_1, \eta_2, \ldots, \eta_s)$ is identical to $(\eta_1, \eta_2, \ldots, \eta_{s-1})$. The same holds for the families of polygons $(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s)$ and $(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_{s-1})$. By repeating this reduction we can represent every family by a \emph{linearly independent} or \emph{irreducible basis}. Two irreducible bases of a
\NFolio{3}{675}family have the same number of elements, and this number is called the \Example{142}\emph{dimension of the family}, and the \emph{family is called $s$-fold}. If $\mathfrak{A}_1,\Br  \mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{A}_s$ are linearly dependent or independent, then the same is true of $\mathfrak{M}\mathfrak{A}_1,\Br  \mathfrak{M}\mathfrak{A}_2,\Br  \ldots,\Br  \mathfrak{M}\mathfrak{A}_s$.

In a family of dimension $s > 1$,
\Weq{}{12}{S = (\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s),}
we can find a polygon that contains any given point $\mathfrak{P}$ at least once more than the divisor $\mathfrak{M}$ of the family does.

To do this, write down the expansion \Go{\Here-e-3-192-2}{(2)} for this point and then determine one of the constants $c_1, c_2, \ldots, c_s$ from the equation
\Weq{}{13}{c_1e_1 + c_2e_2 + \cdots + c_se_s = 0.}
These polygons then form a family of dimension $(s-1)$ whose divisor is divisible by $\mathfrak{M}\mathfrak{P}$.

This theorem can be extended as follows:

5. \emph{The polygons of an $s$-fold family that are divisible by an $r$-gon $\mathfrak{R}$ form a family that is at least $(s-r)$-fold.}

If this theorem has already been proved for an $r$-gon, then it follows for an $(r+1)$-gon $\mathfrak{R}\mathfrak{P}$ from what precedes. For when the point $\mathfrak{P}$ is added, either the dimension remains unchanged, if $\mathfrak{P}$ divides the divisor of the family reduced by $\mathfrak{R}$, or it drops by 1.

We can choose the polygon $\mathfrak{R}$ so that the dimension of $S$ is reduced to exactly $(s-r)$. To do this, choose the points of $\mathfrak{R}$ in succession so that each new point is not contained in the divisor of the family reduced by the preceding points. It follows that:

6. \emph{In an $s$-fold family there is at least one polygon divisible by a given $(s-1)$-gon.}

If the class $A$ to which all polygons of the family $S$ belong is of the $m$th order, then the dimension $s$ of the family cannot exceed $m+1$. For otherwise, by 6, we could find in $S$ a polygon divisible by an $(m+1)$-gon, which is impossible, since $S$ contains only $m$-gons. The dimension $s$ of the family therefore has a \emph{maximum} for a given class $A$. Once this maximum is reached, all polygons of class $A$ are contained
\NFolio{3}{676}in $S$. For if there is a polygon $\mathfrak{A}_{s+1}$ in $A$ not contained in $S$, then
\[(\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_s, \mathfrak{A}_{s+1})\]
is a family of dimension $s+1$. This proves:

7. \emph{The polygons of a class form a family of finite dimension $s$. This number is to be called the dimension of the class.}

If a class $C$ contains polygons divisible by a polygon $\mathfrak{A}$ of a class $A$, then $C$ is divisible by $A$. If
\[C = AB,\]
we find the dimension of $B$ by picking out from $C$ the family divisible by any one polygon $\mathfrak{A}$ in $A$. This dimension thus depends only on the two classes $A$ and $C$, and is to be denoted by $(A, C)$. The notation for the dimension of a class $A$ is accordingly $(O, A)$, where $O$ is the class of the null polygon. We then have
\Weq{e-3-192-14}{14}{(A, C) = (A, AB) = (O, B),}
and if $a$ is the order of the class $A$, then by 5,
\Weq{e-3-192-15}{15}{(A, C) \geqq (O, C) - a.}

If we denote by $A$ the proper class we get by canceling $\mathfrak{M}$ throughout, then the improper class with divisor $\mathfrak{M}$ is to be denoted by $\mathfrak{M}A$.

8. \emph{The divisor of an improper class is an isolated polygon.}

For if $\mathfrak{M}A$ is an improper class, we can find a polygon $\mathfrak{A}$ in $A$ that is relatively prime to $\mathfrak{M}$. If $\mathfrak{M}'$ is equivalent to $\mathfrak{M}$, then $\mathfrak{M}'\mathfrak{A}$ is contained in $\mathfrak{M}A$ and is therefore divisible by $\mathfrak{M}$. So $\mathfrak{M}'$ too is divisible by $\mathfrak{M}$ and hence identical to $\mathfrak{M}$. The class of $\mathfrak{M}$ thus contains only the single polygon $\mathfrak{M}$.

\WSec{3}{193}{Normal bases.}{Normal bases.}
From what precedes, we can represent a function $z$ of the $n$th order in the field $\Omega$ in the form
\Weq{e-3-193-1}{1}{z = \frac{\mathfrak{U}'}{\mathfrak{U}},}
\NFolio{3}{677}where $\mathfrak{U}$ and $\mathfrak{U}'$ are equivalent $n$-gons with no common divisor. An integral function $\omega$ of $z$ is characterized by the fact that it does not become infinite at any point not contained in $\mathfrak{U}$. Consequently, such a function $\omega$ can be represented as
\Weq{e-3-193-2}{2}{\omega = \dfrac{\mathfrak{A}}{\mathfrak{U}^r},}
where $r$ is a positive exponent. In \Go{\Here-e-3-193-2}{(2)}, the numerator and denominator may have common divisors. But we can assume that $\mathfrak{A}$ is not divisible by $\mathfrak{U}$. Then the exponent $r$ in \Go{\Here-e-3-193-2}{(2)} has the smallest possible value. \emph{This number $r$ is to be called the exponent of $\omega$ in $z$.}

1. If we put $z' = 1:z$, then by \Go{\Here-e-3-193-1}{(1)}, \Go{\Here-e-3-193-2}{(2)} we have
\[z' = \frac{\mathfrak{U}}{\mathfrak{U}'}, \quad \omega' = \omega z'^r = \frac{\mathfrak{A}}{\mathfrak{U}'^r},\]
and if $\mathfrak{A}$ is not divisible by $\mathfrak{U}'$, then $r$ is the exponent of $\omega'$ with respect to $z'$. The assumption that $\mathfrak{A}$ is not divisible by $\mathfrak{U}'$ means that $\omega$ is not divisible by $z$, and from this it follows that $\omega'$ is not divisible by $z'$ either.

2. The exponent of an integral rational function of $z$ of degree $m$,
\[x = a_0 + a_1 z + \cdots + a_m z^m,\]
is $m$. For this function becomes infinite to the $m$th order at every point contained in $\mathfrak{U}$. The exponent of the product $x\omega$ is $r + m$.

3. The exponent of a sum
\[\omega = c_1\omega_1 + c_2\omega_2 + \cdots + c_s\omega_s\]
is at most the greatest of the exponents of $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_s$.

4. We determine a sequence of integral functions of $z$,
\[\lambda_1, \lambda_2, \lambda_3, \ldots,\]
by the following recursion:

1) $\lambda_1$ constant (exponent $r_1 = 0$),

2) $\lambda_2$ a nonrational integral function of $z$ with the smallest possible exponent $r_2$,

3) $\lambda_s$ an integral function not contained in the form
\Weq{e-3-193-3}{3}{x_1\lambda_1 + x_2\lambda_2 + \cdots + x_{s-1}\lambda_{s-1},}
with the smallest possible exponent $r_s$,
\NFolio{3}{678}and we continue this sequence as long as we can still find functions $\lambda_s$ not contained in the form \Go{\Here-e-3-193-3}{(3)}.

By 4, 3), the functions $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_s$ are linearly independent in the sense that they satisfy no linear equation with coefficients rational in $z$. Since there are no more than $n$ linearly independent functions, $s$ cannot exceed $n$. On the other hand, as long as $s \leqq n$, there are still integral functions that are not linearly dependent on $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_{s-1}$, and among them there are also some with the smallest exponent. We thus get $n$ functions
\Weq{}{4}{L = (\lambda_1, \lambda_2, \ldots, \lambda_n),}
which form a basis of the field $\Omega$ with respect to $z$. They form a minimal basis; for if they did not, then for some $s \leqq n$ a function $x_1\lambda_1 + x_2\lambda_2 + \cdots + x_s\lambda_s$ would have to be divisible by a linear function $z - c$ without $x_s$ being divisible by $z - c$. Reducing $x_1, x_2, \ldots, x_s$ to their remainders modulo $z - c$ gives an equation
\[c_1\lambda_1 + c_2\lambda_2 + \cdots + c_s\lambda_s = (z - c)\mu,\]
where $c_1, c_2, \ldots, c_s$ are constant, $c_s$ is nonzero, and $\mu$ is an integral function. The function $\mu$ is not contained in the form \Go{\Here-e-3-193-3}{(3)}, and by 2 and 3 its exponent is less than the exponent of $\lambda_s$, which contradicts the rule 4, 3). Thus:

5. \emph{The functions $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_n$ form a minimal basis of $\Omega$ with respect to $z$. It is \Example{104}called a normal basis.}

The exponents $r_1, r_2, r_3, \ldots, r_n$ of these functions satisfy the condition
\Weq{e-3-193-5}{5}{r_1 = 0, \quad 1 \leqq r_2 \leqq r_3 \ldots \leqq r_n.}
For if $r_s < r_{s-1}$, then by 4, 3) we would\Sic{3x910} have had to take $\lambda_s$ in place of $\lambda_{s-1}$.

None of the functions $\lambda_i$ is divisible by $z$; for if $\lambda_s = z\mu$, then $\mu$ would have a smaller exponent than $\lambda_s$ and would not be contained in the form \Go{\Here-e-3-193-3}{(3)}. So $\mu$ would have to take the place of $\lambda_s$.

6. Accordingly (by 1),
\[r_1, r_2, \ldots, r_n\]
are the exponents of
\Weq{e-3-193-6}{6}{\lambda_1' = z'^{r_1}\lambda_1, \quad \lambda_2' = z'^{r_2}\lambda_2, \ldots, \lambda_n' = z'^{r_n}\lambda_n}
with respect to $z' = 1:z$, and these functions are the elements of a normal basis of $\Omega$ with respect to $z'$.

\NFolio{3}{679}For if we denote by $x_i'$ integral rational functions of $z'$ of degree at most $m$, then
\Weq{e-3-193-7}{7}{x_i = z^m x_i'}
is an integral rational function of $z$. Now if
\[\lambda_s' = \sum\limits_{1,\,s-1}^{i} x_i'\lambda_i',
\Sic{3x911}\]
it would follow from \Go{\Here-e-3-193-6}{(6)} and \Go{\Here-e-3-193-7}{(7)} that
\[z^m\lambda_s = \sum\limits_{1,\,s-1}^{i} x_i z^{r_s-r_i}\lambda_i,\]
and this is impossible, because the $\lambda_i$ are linearly independent; nor can there be a function $\lambda_s'$ of exponent lower than $r_s$, because from it we could derive a function $\lambda_s$ of lower exponent.

The field discriminants $D_z, D_{z'}$ with respect to the variables $z$ and $z'$ are
\[\begin{aligned}
D_z &= \Delta(\lambda_1, \lambda_2, \ldots, \lambda_n), \\
D_{z'} &= \Delta(\lambda_1', \lambda_2', \ldots, \lambda_n'),
\end{aligned}\]
and from this it follows by \Go{\Here-e-3-193-6}{(6)} that
\Weq{}{8}{D_{z'} = z'^{2(r_1+r_2+\cdots+r_n)}D_z.}

Thus, if $\delta$ is the degree of $D_z$, then
\[2(r_1+r_2+\cdots+r_n) - \delta\]
is the number of roots of $D_{z'}$ equal to zero, and by \Go{\Here-s-3-190}{\S~190}, 5, we get
\Weq{e-3-193-9}{9}{w_z = 2(r_1+r_2+\cdots+r_n).}

7. \emph{The branch number $w_z$ is therefore always an even number.}

\WSec{3}{194}{Differential quotients.}{Differential quotients.}
Where we make no use of \emph{continuity}, we cannot introduce differential quotients in the usual way. We take two functions $\alpha, \beta$ from $\Omega$ between which the irreducible equation
\Weq{e-3-194-1}{1}{F(\alpha, \beta) = 0}
holds, denote the derivative functions by $F'(\alpha), F'(\beta)$, and \emph{define} the differential quotient as a function of the field $\Omega$ by the formula
\Weq{}{2}{\left(\frac{d\alpha}{d\beta}\right) = -\frac{F'(\beta)}{F'(\alpha)}.}

\NFolio{3}{680}Let $\alpha_0, \beta_0$ be the finite values of the functions $\alpha, \beta$ at a point $\mathfrak{P}$. Then $F(\alpha_0, \beta_0) = 0$, and we can write equation \Go{\Here-e-3-194-1}{(1)} in the form
\Weq{e-3-194-3}{3}{\begin{aligned}
0 = {} & (\alpha - \alpha_0)F'(\alpha_0) + (\beta - \beta_0)F'(\beta_0) \\
& + \tfrac{1}{2}\left[(\alpha-\alpha_0)^2 F''(\alpha_0,\alpha_0) + 2(\alpha-\alpha_0)(\beta-\beta_0)F''(\alpha_0,\beta_0) \right. \\
& \left. \quad + (\beta-\beta_0)^2 F''(\beta_0,\beta_0)\right] + \cdots.
\end{aligned}}
The two reciprocal functions
\[\frac{\alpha - \alpha_0}{\beta - \beta_0}, \quad \frac{\beta - \beta_0}{\alpha - \alpha_0}\]
cannot both be infinite at the point $\mathfrak{P}$. So let
\[\left(\frac{\alpha - \alpha_0}{\beta - \beta_0}\right)_0\]
be the finite value of the first of these quotients. Then, if $F'(\alpha_0)$ is nonzero, it follows from \Go{\Here-e-3-194-3}{(3)} that
\Weq{e-3-194-4}{4}{\left(\frac{\alpha - \alpha_0}{\beta - \beta_0}\right)_0 = -\frac{F'(\beta_0)}{F'(\alpha_0)} = -\left(\frac{F'(\beta)}{F'(\alpha)}\right)_0 = \left(\frac{d\alpha}{d\beta}\right)_0.}
This equation holds at all points $\mathfrak{P}$, with at most finitely many exceptions\footnote{The points to be excepted certainly include those at which $\alpha_0$ or $\beta_0$ becomes infinite. For at these points the functions $\alpha - \alpha_0$, $\beta - \beta_0$ are not even defined.}.

1. \emph{A function $\eta$ in $\Omega$ that satisfies the condition}
\Weq{e-3-194-5}{5}{\eta_0 = \left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0}
\emph{at all but finitely many points is identical to $\left(\dfrac{d\alpha}{d\beta}\right)$.}

For it follows from \Go{\Here-e-3-194-4}{(4)} and \Go{\Here-e-3-194-5}{(5)} that the function
\[\left(\frac{d\alpha}{d\beta}\right) - \eta\]
has infinitely many zeros and must therefore vanish identically.

Formula \Go{\Here-e-3-194-5}{(5)} can thus also serve as the definition of the differential quotient.

The main theorems on differential quotients follow easily from this:

\NFolio{3}{681}2. \emph{Let $\alpha, \beta, \gamma$ be three functions in $\Omega$; then}
\Weq{}{6}{\left(\frac{d\alpha}{d\beta}\right)\left(\frac{d\beta}{d\gamma}\right) = \left(\frac{d\alpha}{d\gamma}\right).}

For at infinitely many points we have
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0 \left(\frac{\beta-\beta_0}{\gamma-\gamma_0}\right)_0 = \left(\frac{\alpha-\alpha_0}{\gamma-\gamma_0}\right)_0,\]
and theorem 2 follows from this in the same way as 1.

We can therefore assign to each function $\alpha$ in $\Omega$ a function $d\alpha$ so that for any two of these functions,
\Weq{}{7}{\left(\frac{d\alpha}{d\beta}\right) = \frac{d\alpha}{d\beta}}
becomes an actual quotient of two functions $d\alpha, d\beta$. We call these functions the \emph{differentials} of $\alpha, \beta$. The differentials of the constants, and only those, are zero. The other differentials are all completely determined as soon as one of them is chosen arbitrarily (for example, as a constant).

3. \emph{If $\alpha, \beta, \gamma, \ldots$ are arbitrary functions in $\Omega$ satisfying an equation}
\Weq{}{8}{F(\alpha, \beta, \gamma, \ldots) = 0,}
\emph{then}
\Weq{e-3-194-9}{9}{F'(\alpha)\,d\alpha + F'(\beta)\,d\beta + F'(\gamma)\,d\gamma + \cdots = 0.}

To prove this theorem, take a point $\mathfrak{P}$ at which none of the functions $\alpha, \beta, \gamma \ldots$ or $d\alpha, d\beta, d\gamma, \ldots$ becomes infinite or zero, and at which the derivatives $F'(\alpha), F'(\beta), F'(\gamma)$ do not vanish either, and arrange the function $F$, as in \Go{\Here-e-3-194-3}{(3)}, in powers and products of $\alpha - \alpha_0,\Br  \beta - \beta_0,\Br  \gamma - \gamma_0,\Br  \ldots$. It then follows that equation \Go{\Here-e-3-194-9}{(9)} holds at infinitely many points and hence identically. As special cases of \Go{\Here-e-3-194-9}{(9)} we get:
\Weq{e-3-194-10}{10}{\begin{aligned}
d(\alpha+\beta) &= d\alpha + d\beta,\\
d(\alpha\beta) &= \beta\,d\alpha + \alpha\,d\beta,\\
d\left(\frac{\alpha}{\beta}\right) &= \frac{\beta\,d\alpha - \alpha\,d\beta}{\beta^2}.
\end{aligned}}

The notion of the differential extends directly to \emph{holomorphic functionals} if we treat the functional variables as constants. Theorem 3 and the formulas \Go{\Here-e-3-194-10}{(10)} that follow from it still hold when $\alpha, \beta, \gamma, \ldots$ are holomorphic functionals and $F(\alpha, \beta, \gamma, \ldots)$ is an integral rational function of $\alpha, \beta, \gamma, \ldots$.

\NFolio{3}{682}If $\alpha$ is an integral rational function of $z$, then $d\alpha/dz$ is also an integral rational function, namely, the derivative of $\alpha$ with respect to $z$.

\WSec{3}{195}{Representation of the differential quotients by polygon quotients.}{Representation of the differential quotients by polygon quotients.}
We take any function $z$ of the $n$th order in $\Omega$ and a minimal basis $\omega_1,\Br  \omega_2,\Br  \ldots,\Br  \omega_n$ with respect to $z$. All integral functions of $z$ in the field $\Omega$ can then be written in the form
\Weq{e-3-195-1}{1}{\omega = x_1\omega_1 + x_2\omega_2 + \cdots + x_n\omega_n}
and are obtained from the basis functional
\Weq{e-3-195-2}{2}{\tau = t_1\omega_1 + t_2\omega_2 + \cdots + t_n\omega_n}
by substituting integral rational functions $x_1, x_2, \ldots, x_n$ of $z$ for the functional variables $t_1, t_2, \ldots, t_n$.

If, as in \Go{\Here-s-3-184}{\S~184}, we put
\[N(t - \tau) = F(t, z),\]
then $\tau$ satisfies the irreducible rational equation
\[F(\tau, z) = 0,\]
and by \Go{\Here-s-3-194}{\S~194}, 3, we get
\Weq{e-3-195-3}{3}{F'(\tau)\,d\tau + F'(z)\,dz = 0,}
where $F'(\tau)$ is the \emph{branch functional} (\Go{\Here-s-3-184}{\S~184}).

By \Go{\Here-e-3-195-1}{(1)} and \Go{\Here-e-3-195-2}{(2)},
\Weq{e-3-195-4}{4}{d\omega = d\tau + \omega_1\,dx_1 + \omega_2\,dx_2 + \cdots + \omega_n\,dx_n,}
where the $t_i$ in $d\tau$ are to be replaced by the $x_i$, and so \Go{\Here-e-3-195-3}{(3)} gives the theorem:

4. \emph{If $\omega$ is an integral function of $z$, then}
\Weq{}{5}{F'(\tau)\frac{d\omega}{dz} = -F'(z) + F'(\tau)\left(\omega_1\frac{dx_1}{dz}+\cdots+\omega_n\frac{dx_n}{dz}\right)\Sic{3x913}}
\emph{is an integral functional.}

On the other hand, by \Go{\Here-s-3-182}{\S~182}, 8, $F'(\omega)$ is divisible by $F'(\tau)$. If we therefore put
\Weq{}{6}{F'(\omega) = \varrho\,F'(\tau),}
then $\varrho$ is an integral functional, and from \Go{\Here-e-3-195-4}{(4)}, on replacing the $t_i$ by the $x_i$, we get:
\Weq{}{7}{\Folio{3}{683}\begin{aligned}
-F'(z) &= F'(\omega)\left(\frac{d\omega}{dz} - \omega_1\frac{dx_1}{dz} - \cdots - \omega_n\frac{dx_n}{dz}\right)\\
&= \varrho\,F'(\tau)\left(\frac{d\omega}{dz} - \omega_1\frac{dx_1}{dz} - \cdots - \omega_n\frac{dx_n}{dz}\right).
\end{aligned}}
It follows that $F'(z)$ (after the $t_i$ have been replaced by the $x_i$) is also divisible by $\varrho$.

In view of the geometric analogy, we therefore call $\varrho$ the \emph{functional of the double points} in $\omega, z$.

If $\mathfrak{P}$ is a point at which $z$ is finite and $F'(\tau)$ is nonzero, and which is therefore not a branch point in $z$, then by 4, an integral function $\omega$ of $z$ has a finite differential quotient at $\mathfrak{P}$. A fractional function $\eta$ of $z$ that is finite at $\mathfrak{P}$ can be written as the quotient $\omega' : \omega$ of two integral functions whose denominator $\omega$ does not vanish at $\mathfrak{P}$.

It follows that
\[\frac{d\eta}{dz} = \frac{1}{\omega^2}\left(\omega\frac{d\omega'}{dz}-\omega'\frac{d\omega}{dz}\right),
\Sic{3x914}\]
and consequently $d\eta : dz$ is also finite at the point $\mathfrak{P}$.

To see how an arbitrary differential quotient $d\alpha : d\beta$ behaves at any point $\mathfrak{P}$, take a function $z$ that vanishes to first order at $\mathfrak{P}$, and denote the order numbers of $\alpha - \alpha_0, \beta - \beta_0$ at $\mathfrak{P}$ by $r, s$. If $\alpha$ becomes infinite at $\mathfrak{P}$, put $\alpha_0 = 0$ and we get a negative order number $r$. The corresponding rule applies if $\beta$ becomes infinite.

Then by \Go{\Here-s-3-185}{\S~185} we have
\Weq{}{8}{\begin{aligned}
\alpha - \alpha_0 &= z^r\alpha',\\
\beta - \beta_0 &= z^s\beta',
\end{aligned}}
where $\alpha'$ and $\beta'$ are functions in $\Omega$ that become neither zero nor infinite at $\mathfrak{P}$.

From this we get, by \Go{\Here-s-3-194}{\S~194},
\[\begin{aligned}
\frac{d\alpha}{dz} &= r z^{r-1}\alpha' + z^r\frac{d\alpha'}{dz},\\
\frac{d\beta}{dz} &= s z^{s-1}\beta' + z^s\frac{d\beta'}{dz},
\end{aligned}\]
\Weq{}{9}{\Tight \frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta} = \frac{r + z\dfrac{d\alpha'}{\alpha'\,dz}}{s + z\dfrac{d\beta'}{\beta'\,dz}},}
\NFolio{3}{684}and on going to the point $\mathfrak{P}$,
\Weq{e-3-195-10}{10}{\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}\right)_0 = \frac{r}{s},}
which is a finite, nonzero value.

It follows that:

5. \emph{The order number of the \Example{29}differential quotient $d\alpha : d\beta$ at any point $\mathfrak{P}$ is the difference between the order numbers of $\alpha - \alpha_0$ and $\beta - \beta_0$.}

If $r > s$ or $r < s$, then
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0 = 0 \text{ or} = \infty,\]
and consequently, by \Go{\Here-e-3-195-10}{(10)}, also
\[\left(\frac{d\alpha}{d\beta}\right)_0 = 0 \text{ or} = \infty.\]

If $r = s$, then it follows from \Go{\Here-e-3-195-10}{(10)} that
\Weq{}{11}{\left(\frac{d\alpha}{d\beta}\right)_0 = \left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0.}

\emph{Here every trace of the variable $z$ has disappeared, and this formula holds at every point $\mathfrak{P}$ without exception.}

We can thus determine exactly the zeros and poles of the differential quotients and so represent these functions as \emph{polygon quotients}.

If $a$ is the order number of $\alpha - \alpha_0$ at a point $\mathfrak{P}$ according to \Go{\Here-s-3-188}{\S~188}, then the branch polygon $\mathfrak{Z}_\alpha$ contains the point $\mathfrak{P}$ $a - 1$ times or $-a-1$ times, according as $a$ is positive or negative. If $a$ is negative, then the denominator polygon $\mathfrak{A}$ of $\alpha$ contains the point $\mathfrak{P}$ $(-a)$ times, and consequently in both cases the point $\mathfrak{P}$ occurs $(a-1)$ times in $\mathfrak{Z}_\alpha : \mathfrak{A}^2$. If $\mathfrak{Z}_\beta, \mathfrak{B}, b$ have the corresponding meanings for $\beta$, then the quotient
\[\frac{\mathfrak{Z}_\alpha \mathfrak{B}^2}{\mathfrak{Z}_\beta \mathfrak{A}^2}\]
contains the point $\mathfrak{P}$ $(a-b)$ times.

But by 5, the order number of $d\alpha : d\beta$ at $\mathfrak{P}$ is the same, and this gives the representation
\Weq{e-3-195-12}{12}{\frac{d\alpha}{d\beta} = \frac{\mathfrak{Z}_\alpha \mathfrak{B}^2}{\mathfrak{Z}_\beta \mathfrak{A}^2},}
where, to say it once more, $\mathfrak{Z}_\alpha,\Br  \mathfrak{Z}_\beta$ are the branch polygons, and $\mathfrak{A}, \mathfrak{B}$ the denominators of $\alpha, \beta$.

\NextFolio{3}{685}\WSec{3}{196}{Genus of the field $\Omega$.}{Genus of the field Ω.}
Since the numerator and denominator in a polygon quotient have the same order, it follows from the last formula [\Go{\Here-e-3-195-12}{\S~195, (12)}] that
\Weq{}{1}{w_\alpha - 2a = w_\beta - 2b.}

Thus, if we denote by $n$ the order and by $w$ the branch number for an arbitrary variable, the latter being even, as we saw in \Go{\Here-s-3-193}{\S~193}, then the integer
\Weq{e-3-196-2}{2}{p = \tfrac{1}{2}w - n + 1,}
is an invariant integer belonging to the field $\Omega$, called the \Example{54}\emph{genus of the field}. That this number cannot be negative follows from \Go{\Here-e-3-193-5}{\S~193, (5)} and \Go{\Here-e-3-193-9}{(9)}, by which
\Weq{}{3}{p = (r_2-1)+(r_3-1)+\cdots+(r_n-1),}
so that it is a sum in which not one summand is negative.

We call two functions $\alpha$, $\beta$ a \emph{primitive pair} of the field $\Omega$ if all functions in $\Omega$ can be expressed rationally in terms of $\alpha$ and $\beta$. If $\alpha$ is of the $m$th order and $\beta$ of the $n$th order, then by \Go{\Here-s-3-171}{\S~171} the necessary and sufficient condition for a primitive pair is that the irreducible equation between $\alpha$ and $\beta$,
\Weq{}{4}{F(\overset{n}{\alpha},\overset{m}{\beta}) = 0,}
be of degree $n$ in $\alpha$ and degree $m$ in $\beta$.

We are to represent the functions $F'(\alpha)$, $F'(\beta)$ by polygon quotients. We put
\Weq{e-3-196-5}{5}{\alpha = \dfrac{\mathfrak{M}}{\mathfrak{A}}, \quad \beta = \dfrac{\mathfrak{N}}{\mathfrak{B}},}
where $\mathfrak{A}$, $\mathfrak{M}$ are of the $m$th order and $\mathfrak{B}$, $\mathfrak{N}$ of the $n$th order. Then $\mathfrak{A}$ has no point in common with $\mathfrak{M}$, and $\mathfrak{B}$ none with $\mathfrak{N}$. We put:
\Weq{}{6}{\begin{aligned}
F(\alpha,\beta) &= a_0\alpha^n + a_1\alpha^{n-1} + \cdots + a_n,\\
F'(\alpha) &= na_0\alpha^{n-1} + (n-1)a_1\alpha^{n-2} + \cdots + a_{n-1},\\
\alpha F'(\alpha) &= -a_1\alpha^{n-1} - 2a_2\alpha^{n-2} - \cdots - na_n.
\end{aligned}}

From the second of these equations we see that no points occur in the denominator of $F'(\alpha)$ that are not contained in $\mathfrak{A}$ or $\mathfrak{B}$, and from the third it follows that this denominator can at most be $= \mathfrak{A}^{n-2}\mathfrak{B}^m$. We therefore put
\Weq{e-3-196-7}{7}{F'(\alpha) = \dfrac{\mathfrak{L}}{\mathfrak{A}^{n-2}\mathfrak{B}^m}.}

\NFolio{3}{686}We must now prove that $\mathfrak{L}$ is divisible by the branch polygon $\mathfrak{Z}_\beta$.

Let us first assume that $\mathfrak{A}$ and $\mathfrak{B}$ are relatively prime to $\mathfrak{Z}_\beta$; then there is an integral rational function $x$ of $\beta$ that vanishes at no point of $\mathfrak{Z}_\beta$ and for which $\omega = x\alpha$ becomes an integral function of $\beta$. If we put
\[f(\omega) = x^n F(\alpha,\beta),\]
then
\[f'(\omega) = x^{n-1}F'(\alpha).\]

If $\tau$ is the basis form of $\Omega$ with respect to $\beta$, then by \Go{\Here-s-3-182}{\S~182}, $f'(\omega)$ is divisible by $f'(\tau)$, and since by assumption $\beta$ becomes infinite at no branch point, $f'(\tau)$, and consequently $F'(\alpha)$ as well, is divisible by the branch polygon $\mathfrak{Z}_\beta$, and our claim is proved. We put:
\[\mathfrak{L} = \mathfrak{R}\mathfrak{Z}_\beta,\]
\Weq{e-3-196-8}{8}{\Tight F'(\alpha) = \dfrac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}^{n-2}\mathfrak{B}^m}.}

We have proved this formula only on the assumption that neither $\alpha$ nor $\beta$ becomes infinite at any of the branch points.

But if we make the linear substitution
\Weq{e-3-196-9}{9}{\begin{aligned}
\alpha(\alpha_1+1) &= a\alpha_1,\\
\beta(\beta_1+1) &= b\beta_1,
\end{aligned}}
then by \Go{\Here-s-3-190}{\S~190},
\[\mathfrak{Z}_\beta = \mathfrak{Z}_{\beta_1},\]
and we can choose the constants $a$, $b$ so that $\alpha_1$ and $\beta_1$ become infinite at no point of $\mathfrak{Z}_\beta$. We need only take for $a$ and $b$ any constant values that $\alpha$ and $\beta$ do not take at any point of $\mathfrak{Z}_\beta$.

If $F_1(\alpha_1,\beta_1)=0$ is the rational equation between $\alpha_1$, $\beta_1$, then
\[F_1(\alpha_1,\beta_1) = (\alpha_1+1)^n(\beta_1+1)^m F(\alpha,\beta),\]
or, by \Go{\Here-e-3-196-9}{(9)},
\[\alpha^n\beta^m F_1(\alpha_1,\beta_1) = a^n b^m \alpha_1^n \beta_1^m F(\alpha,\beta).\]
Moreover, $d\alpha : d\alpha_1 = \alpha^2 : a\alpha_1^2$, and consequently, taking $F=0$, $F_1=0$ into account,
\Weq{e-3-196-10}{10}{\alpha^{n-2}\beta^m F_1'(\alpha_1) = a^{n-1}b^m \alpha_1^{n-2}\beta_1^m F'(\alpha).}

\NFolio{3}{687}By \Go{\Here-e-3-196-9}{(9)}, $\alpha_1$, $\beta_1$ vanish at the same points and with the same order numbers as $\alpha$, $\beta$, and this gives the polygon representations corresponding to \Go{\Here-e-3-196-5}{(5)}\Sic{3x917}:
\Weq{}{11}{\alpha_1 = \dfrac{\mathfrak{M}}{\mathfrak{A}_1}, \quad \beta_1 = \dfrac{\mathfrak{N}}{\mathfrak{B}_1},}
and from \Go{\Here-e-3-196-5}{(5)}, \Go{\Here-e-3-196-7}{(7)} and \Go{\Here-e-3-196-10}{(10)},
\Weq{}{12}{F_1'(\alpha_1) = \dfrac{\mathfrak{L}}{\mathfrak{A}_1^{n-2}\mathfrak{B}_1^m}.}

This proves formula \Go{\Here-e-3-196-8}{(8)} \emph{in general}.

If we put, by \Go{\Here-e-3-194-9}{\S~194, (9)},
\[F'(\alpha)\,d\alpha + F'(\beta)\,d\beta = 0,\]
then from \Go{\Here-e-3-196-8}{(8)} and \Go{\Here-e-3-195-12}{\S~195, (12)} it follows that
\Weq{}{13}{F'(\beta) = \dfrac{\mathfrak{R}\mathfrak{Z}_\alpha}{\mathfrak{A}^n\mathfrak{B}^{m-2}}.}

The two derivatives $F'(\alpha)$, $F'(\beta)$ thus vanish at the points of $\mathfrak{R}$, and $\mathfrak{R}$ is called the polygon of the double points in $(\alpha,\beta)$.

The order of $\mathfrak{A}^n\mathfrak{B}^{m-2}$ is $2n(m-1)$, and this gives an even number for the order $2r$ of $\mathfrak{R}$, namely,
\[2r = 2n(m-1) - w_\alpha = 2m(n-1) - w_\beta,\]
and for the genus $p$ we get, by \Go{\Here-e-3-196-2}{(2)},
\Weq{}{14}{p = (n-1)(m-1) - r.}

\UnitStart{c-3-27}{3}{Chapter 27. Algebraic and Abelian differentials.}{Volume III, Chapter 27}
\NextFolio{3}{688}\ChapterHead{Twenty-seventh Chapter.}{Algebraic and Abelian differentials.}
\WSec{3}{197}{Differentials in $\Omega$.}{Differentials in Ω.}
If $z$ and $z_1$ are two variables in $\Omega$ of orders $n$, $n_1$, with lower polygons $\mathfrak{U}$, $\mathfrak{U}_1$, branch polygons $\mathfrak{Z}$, $\mathfrak{Z}_1$, and branch numbers $w$, $w_1$, then by \Go{\Here-e-3-195-12}{\S~195, (12)},
\[\dfrac{dz}{dz_1} = \dfrac{\mathfrak{Z}\mathfrak{U}_1^2}{\mathfrak{Z}_1\mathfrak{U}^2}.\]

If we put
\Weq{e-3-197-1}{1}{\omega = \dfrac{\mathfrak{A}\mathfrak{U}^2}{\mathfrak{B}\mathfrak{Z}}, \quad \omega_1 = \dfrac{\mathfrak{A}\mathfrak{U}_1^2}{\mathfrak{B}\mathfrak{Z}_1},}
then it follows that
\Weq{}{2}{\omega\,dz = \omega_1\,dz_1.}

If $\mathfrak{A}\mathfrak{U}^2$ is equivalent to $\mathfrak{B}\mathfrak{Z}$, then $\omega$ is a function in $\Omega$, and $\omega_1$ is likewise a function in $\Omega$. If $a$, $b$ are the orders of $\mathfrak{A}$ and $\mathfrak{B}$, then [\Go{\Here-e-3-196-2}{\S~196, (2)}]
\Weq{}{3}{\begin{aligned}
b+w &= a+2n,\\
a &= b+2p-2,
\end{aligned}}
where $p$ is the genus of the field $\Omega$.

We now put, in a new symbolic notation,
\Weq{}{4}{dz = \dfrac{\mathfrak{Z}}{\mathfrak{U}^2},}
\Weq{e-3-197-5}{5}{\Tight \omega\,dz = dJ = \dfrac{\mathfrak{A}}{\mathfrak{B}},}
and call these expressions the \emph{differentials} belonging to the field $\Omega$.

Common factors can be added to or removed from the numerator and denominator $\mathfrak{A}$, $\mathfrak{B}$ of a differential. If $\mathfrak{A}$ and $\mathfrak{B}$ have no common divisor, then $\mathfrak{A}$ is called the \emph{upper polygon}, and $\mathfrak{B}$ the \emph{lower polygon} of the differential $dJ$.

\NFolio{3}{689}The notation \Go{\Here-e-3-197-5}{(5)} for a differential differs from the similar notation for \emph{functions} in $\Omega$ in that the degree of the numerator exceeds that of the denominator by $(2p - 2)$.

The differentials $d\alpha$ of functions in $\Omega$ defined in \Go{\Here-s-3-194}{\S~194} are special cases of the general differentials \Go{\Here-e-3-197-5}{(5)}. For not all these $dJ$ are differentials of functions in $\Omega$. We distinguish \emph{proper differentials} $d\alpha$, that is, those which are differentials of functions in $\Omega$, from \emph{improper or Abelian differentials} $dJ$, which are not. For the latter, $J$ itself has no meaning and acquires one only in integral calculus, which is not accessible to the purely arithmetical method.

If $z$ is an arbitrary variable in $\Omega$ and $dJ$ is a differential, then $dJ:dz$ is a function in $\Omega$\Sic{3x919}, and $dJ:dz$ is a \emph{differential quotient}. Here too we distinguish \emph{proper and improper differential quotients}. The quotient of two differentials $dJ:dJ'$ is likewise always a function in $\Omega$ and can also be called a differential quotient.

For a polygon quotient $\mathfrak{A}:\mathfrak{B}$ to be the symbol for a differential, the difference $(a - b)$ between the orders of $\mathfrak{A}$ and $\mathfrak{B}$ must equal $(2p - 2)$. But this condition is not sufficient; there must also be a variable $z$ in $\Omega$ for which
\Weq{e-3-197-6}{6}{\mathfrak{U}^2\mathfrak{A} \sim \mathfrak{Z}\mathfrak{B}}
holds. If this requirement is met, it will still be met when $z$ is replaced by any other variable in $\Omega$ and $\mathfrak{A}$ and $\mathfrak{B}$ are replaced by equivalent polygons. If, then, $\mathfrak{A}'$, $\mathfrak{A}''$, … are polygons of the class $A$ determined by $\mathfrak{A}$, then $\mathfrak{A}':\mathfrak{B}$, $\mathfrak{A}'':\mathfrak{B}$, … are likewise differentials.

If
\[A = (\mathfrak{A}_1,\ \mathfrak{A}_2,\ \mathfrak{A}_3,\ \dots)\]
and $\mathfrak{A}_1$, $\mathfrak{A}_2$, $\mathfrak{A}_3$, … are a basis of $A$, then the corresponding differential quotients
\[\frac{dJ_1}{dz},\ \frac{dJ_2}{dz},\ \frac{dJ_3}{dz},\ \dots\]
are the basis of a family of functions of finite dimension, and we can call
\[(dJ_1,\ dJ_2,\ dJ_3,\ \dots)\]
the basis of a family of differentials of the same dimension.

\NFolio{3}{690}Every differential $dJ$ whose lower polygon is $\mathfrak{B}$ or a divisor of $\mathfrak{B}$ can then be written in the form
\Weq{}{7}{dJ = c_1dJ_1 + c_2dJ_2 + c_3dJ_3 + \cdots}
with constant coefficients.

The simplest differentials are those whose lower polygon is the null polygon, and whose upper polygons $\mathfrak{W}$ are therefore of order $(2p - 2)$. These are called \Example{28}\emph{differentials of the first kind} and are denoted by $dW$. They are characterized by the fact that for every variable $z$ the polygons $\mathfrak{U}^2\mathfrak{W}$ and $\mathfrak{Z}$ must be equivalent, so the $\mathfrak{W}$, assuming they exist, form a polygon class $W$ whose dimension we must determine.

The polygon $\mathfrak{W}$ is called the fundamental polygon of the differential $dW$ and is called a \emph{complete polygon of the first kind}. If $\mathfrak{W} = \mathfrak{A}\mathfrak{B}$, then $\mathfrak{A}$ and $\mathfrak{B}$ are also called polygons of the first kind, and more precisely they are called \emph{complementary polygons} of one another.

Every polygon that is not a divisor of a complete polygon of the first kind is called a polygon \emph{of the second kind}.

If $\mathfrak{A}$ is a polygon of the first kind, then every polygon $\mathfrak{A}'$ equivalent to $\mathfrak{A}$ is also of the first kind, and we call the class $A$ of $\mathfrak{A}$ a \emph{class of the first kind}. For if $\mathfrak{A}\mathfrak{B} = \mathfrak{W}$, then $AB = W$, where $B$ is the class of $\mathfrak{B}$, and $\mathfrak{A}'\mathfrak{B} = \mathfrak{W}'$ is equivalent to $\mathfrak{W}$ and thus of the first kind.

If, then, $q$ is the number of linearly independent polygons of the first kind that are divisible by a polygon of class $A$, then by \Go{\Here-e-3-192-14}{\S~192, (14)},
\Weq{}{8}{q = (A,\ W) = (O,\ B),}
so it is equal to the dimension of the complementary class.

If $A$ is a class of the second kind, then there is no polygon of the first kind divisible by $\mathfrak{A}$, and
\[(A,\ W) = 0.\]

\WSec{3}{198}{The family of polygons of the first kind.}{The family of polygons of the first kind.}
To determine the dimension $(O, W)$ of the family of polygons of the first kind and at the same time prove that they exist, we take an arbitrary variable $z$ in $\Omega$ with branch polygon $\mathfrak{Z}$ and lower polygon $\mathfrak{U}$. If $dW$ is a differential of the first kind, then
\Weq{}{1}{w = \frac{dW}{dz} = \frac{\mathfrak{W}\mathfrak{U}^2}{\mathfrak{Z}}}
\NFolio{3}{691}is a function in $\Omega$ that we call a \emph{differential quotient} of the first kind.

If $\mathfrak{P}$ is a point at which $(z - z_0)$ becomes infinitely small to order $e$, then this point occurs $(e - 1)$ times in $\mathfrak{Z}$, and consequently $[w(z - z_0)]_0 = 0$. If at another point $\mathfrak{P}$ the function $z$ becomes infinite to the $e$th order, then this point occurs $e$ times in $\mathfrak{U}$ and $(e - 1)$ times in $\mathfrak{Z}$, hence once in the numerator of $wz$, and consequently $(wz)_0 = 0$ at this point as well. These two requirements, then:

a) At every point where $z$ has a finite value $z_0$, we have $[w(z - z_0)]_0 = 0$;

b) At a point where $z$ becomes infinite, we have $(wz)_0 = 0$, are also sufficient to define a differential quotient $w$ of the first kind.

To satisfy the first condition we take a minimal basis with respect to $z$:
\Weq{e-3-198-2}{2}{\omega_1,\ \omega_2,\ \dots,\ \omega_n,}
put
\Weq{e-3-198-3}{3}{a_{r,\,s} = S(\omega_r\omega_s),}
so that
\Weq{}{4}{\Delta = \sum \pm a_{1,1}a_{2,2}\dots a_{n,n}}
is the field discriminant (with respect to $z$), and determine a basis
\Weq{e-3-198-5}{5}{\varepsilon_1,\ \varepsilon_2,\ \dots,\ \varepsilon_n}
from the equations
\Weq{e-3-198-6}{6}{\omega_r = \sum a_{r,\,i}\varepsilon_i.}

If $(r, s)$ is a symbol that is $= 0$ when $r$ and $s$ are distinct and $= 1$ when $r = s$, then we can determine the rational functions $a'_{r,\,s}$ of $z$ so that
\Weq{e-3-198-7}{7}{\sum\limits^{i} a_{i,\,r}a'_{i,\,s} = (r,\ s)}
holds, and we get from \Go{\Here-e-3-198-6}{(6)}:
\Weq{}{8}{\varepsilon_r = \sum\limits^{i} a'_{i,\,r}\omega_i,}
and the quantities $a'_{r,\,s}$ have no denominator other than $\Delta$. It follows from \Go{\Here-e-3-198-3}{(3)} and \Go{\Here-e-3-198-7}{(7)} that
\Weq{e-3-198-9}{9}{\begin{aligned}
S(\varepsilon_r\omega_s) &= (r,\ s), \\
a'_{r,\,s} &= S(\varepsilon_r\varepsilon_s).
\end{aligned}}

\NFolio{3}{692}Conversely, if a system of functions $\eta_1$, $\eta_2$, …, $\eta_n$ satisfies the condition
\Weq{e-3-198-10}{10}{S(\eta_r\omega_s) = (r,\ s),}
then $\eta_r = \varepsilon_r$; for if we put
\[\eta_r = \sum\limits^{i} x_{i,\,r}\varepsilon_i,\]
it follows from \Go{\Here-e-3-198-9}{(9)} and \Go{\Here-e-3-198-10}{(10)} that $x_{r,\,s} = (r,\ s)$. The conditions \Go{\Here-e-3-198-9}{(9)} and \Go{\Here-e-3-198-6}{(6)} are therefore completely equivalent.

The quantities $\varepsilon_i$ form a basis of $\Omega$, but they are not integral functions. The bases \Go{\Here-e-3-198-5}{(5)} and \Go{\Here-e-3-198-2}{(2)} are called \emph{complementary to one another}.

The quantities
\Weq{e-3-198-11}{11}{\Delta\varepsilon_1,\ \Delta\varepsilon_2,\ \dots,\ \Delta\varepsilon_n}
are integral functions, and if $t_1$, $t_2$, …, $t_n$ are functional variables, then
\Weq{}{12}{\Delta(\varepsilon_1t_1 + \varepsilon_2t_2 + \cdots + \varepsilon_nt_n) = \Delta\varepsilon}
is the greatest common divisor of the functions \Go{\Here-e-3-198-11}{(11)}.

If
\Weq{}{13}{r = (z - c_1)(z - c_2)(z - c_3)\dots}
is the product of all the distinct linear factors of $\Delta$, and
\Weq{}{14}{\varkappa = \pi_1\pi_2\pi_3\dots}
is the product of the distinct prime functionals dividing $\Delta$, then we can put every integral function $\varrho$ of $z$ in $\Omega$ that is divisible by $r$ in the form
\[\varrho = r(x_1\varepsilon_1 + x_2\varepsilon_2 + \cdots + x_n\varepsilon_n),\]
where $x_1$, $x_2$, …, $x_n$ are rational functions of $z$. Then by \Go{\Here-e-3-198-9}{(9)} we get
\[rx_i = S(\varrho\omega_i),\]
and since $\varrho\omega_i$ is divisible by every prime factor of $r$, it follows by the theorem in \Go{\Here-s-3-184}{\S~184}, 7 that $S(\varrho\omega_i)$ is an integral function in $Z$ divisible by $r$, and consequently $x_i$ is an integral rational function.

It follows that
\[\Delta\varrho = r(x_1\Delta\varepsilon_1 + x_2\Delta\varepsilon_2 + \cdots + x_n\Delta\varepsilon_n)\]
is divisible by $r\varepsilon\Delta$, and hence $r\varepsilon$ is an integral functional that divides $\varrho$.

If $\pi$ were a prime factor of $r\varepsilon$ not contained in $\varkappa$, then we could choose $\varrho$ so that it was not divisible by $\pi$,
\NFolio{3}{693}and $\varrho$ could not be divisible by $r\varepsilon$. In the same way we conclude that each of the prime factors $\pi_1, \pi_2, \ldots$ divides $r\varepsilon$, but that none divides it more than once; thus, apart from unit factors,
\Weq{}{15}{r\varepsilon = \varkappa.}

Thus each of the functions $\varepsilon_1,\Br  \varepsilon_2,\Br  \ldots,\Br  \varepsilon_n$ satisfies condition a). Conversely, every function $w$ satisfying this condition is contained in the form
\Weq{e-3-198-16}{16}{w = x_1\varepsilon_1 + x_2\varepsilon_2 + \cdots + x_n\varepsilon_n,}
where $x_1$, $x_2$, …, $x_n$ are integral rational functions of $z$.

For $rw$ is an integral function divisible by $\varkappa$, and consequently by \Go{\Here-e-3-198-9}{(9)}, \Go{\Here-e-3-198-16}{(16)} and \Go{\Here-s-3-184}{\S~184}, 7,
\[S(rw\omega_i) = rx_i\]
is an integral function of $z$ divisible by $r$, and hence
\Weq{e-3-198-17}{17}{x_i = S(w\omega_i).}

To get the differential quotients of the first kind, then, we must pick out from the functions \Go{\Here-e-3-198-16}{(16)} those that satisfy condition b).

For this purpose we take for \Go{\Here-e-3-198-2}{(2)} the normal basis considered in \Go{\Here-s-3-193}{\S~193},
\[\lambda_1, \lambda_2, \ldots, \lambda_n,\]
and denote its \Example{83}complementary basis by
\[\mu_1, \mu_2, \ldots, \mu_n,\]
which is defined by
\Weq{}{18}{S(\lambda_r\mu_s) = (r, s).}

If we then put
\Weq{e-3-198-19}{19}{w = y_1\mu_1 + y_2\mu_2 + \cdots + y_n\mu_n,}
and if $r_i$ is the exponent of $\lambda_i$, then by \Go{\Here-e-3-198-17}{(17)},
\[\frac{y_i}{z^{r_i-1}} = S\!\left(wz\frac{\lambda_i}{z^{r_i}}\right)\!.\]

By the definition of $r_i$, $\lambda_i:z^{r_i}$ is finite at $z=\infty$, and $wz$ vanishes by b). Consequently $y_i:z^{r_i-1}$ must vanish at $z=\infty$, that is, $y_i$ can have degree at most $(r_i-2)$ and therefore contains at most $r_i-1$ constant coefficients.

Since $\lambda_1=1$\Sic{3x920}, $r_1=0$, and the degree of $y_1$ cannot be negative, $y_1$ must be identically zero, and it follows that
\[S(w) = 0.\]

\NFolio{3}{694}This is \emph{Abel's theorem for differential quotients of the first kind}.

To show that this requirement on the $y_i$ also suffices to satisfy b), we consider the functions in $\Omega$ as functions of $z' = 1:z$. For these,
\[\lambda_1' = z'^{r_1}\lambda_1,\quad \lambda_2' = z'^{r_2}\lambda_2,\quad \ldots,\quad \lambda_n' = z'^{r_n}\lambda_n\]
forms a minimal basis by \Go{\Here-s-3-193}{\S~193}, 6, and by \Go{\Here-e-3-198-10}{(10)},
\[\mu_1' = z^{r_1}\mu_1,\quad \mu_2' = z^{r_2}\mu_2,\quad \ldots,\quad \mu_n' = z^{r_n}\mu_n\]
is its complementary basis. Consequently $z'\mu' = 0$ at $z' = 0$ [by a), applied to $z'$], so that
\[z^{r_i-1}\mu_i = 0,\]
\[\Tight zy_i\mu_i = \frac{y_i}{z^{r_i-2}}z^{r_i-1}\mu_i = 0 \text{ for } z = \infty,
\Sic{3x921}\]
if the degree of $y_i$ is no higher than $(r_i-2)$\Sic{3x922}.

This proves that all functions of the form \Go{\Here-e-3-198-19}{(19)} in which the $y_i$ are integral rational functions of $z$ of degree at most $r_i-2$ are differential quotients of the first kind, and conversely that all differential quotients of the first kind can be written in this form. The main theorem follows:

1. \emph{The class of differentials of the first kind has dimension}
\[(O,W) = (r_2-1)+(r_3-1)+\cdots+(r_n-1) = p.\]

We also get the following from this: if $A$ is an arbitrary polygon class of order $a$ and $W$ is the principal class of the first kind, then by \Go{\Here-e-3-192-14}{\S~192, (14)},
\[(A, W) \geqq (O, W) - a = p - a,\]
so if $a \leqq p - 1$, then
\[(A, W) \geqq 1.\]

Thus, when $a$ is less than $p$, there are always polygons of the first kind that are divisible by $\mathfrak{A}$, and it follows that:

2. \emph{Every polygon of order $(p-1)$ or lower is of the first kind.}

By \Go{\Here-s-3-192}{\S~192}, 5, if $m$ is no greater than $p$, we can choose an $m$-gon $\mathfrak{M}$ so that, if $M$ is the class determined by $\mathfrak{M}$, we have
\[(M, W) = p - m,\]
\NFolio{3}{695}and if we put $m=p$ here, it follows that there are classes of order $p$ of the second kind.

\WSec{3}{199}{The \Example{141}Riemann-Roch theorem.}{The Riemann-Roch theorem.}
The theorem known as the \emph{Riemann-Roch theorem} serves to determine the dimensions of polygon classes.

We first consider a \emph{proper polygon class} $A$ of order $n$, take two coprime polygons $\mathfrak{A}$, $\mathfrak{A}'$ in it, and put:
\[z = \frac{\mathfrak{A}'}{\mathfrak{A}}.\]

If $\mathfrak{A}''$ is another polygon of the same class, we put:
\[\omega = \frac{\mathfrak{A}''}{\mathfrak{A}},\quad \frac{\omega}{z} = \frac{\mathfrak{A}''}{\mathfrak{A}'}.\]

Thus $\omega$ is an integral function of $z$, and $\omega:z$ is an integral function of $1:z$. If, then, $\omega$ is not constant, its exponent $r$ is 1. Conversely, every integral function $\omega$ of $z$ of exponent 0 or 1 can also be written in the form $\mathfrak{A}'':\mathfrak{A}$.

We thus get the whole class $A$ from the collection of integral functions of $z$ whose exponent is $\leqq 1$. But we can find these easily from the normal basis $(\lambda_1, \lambda_2, \ldots, \lambda_n)$ in $z$, with its sequence of exponents $r_1, r_2, \ldots, r_n$ (\Go{\Here-s-3-193}{\S~193}). If $\lambda_s$ is the last of these functions whose exponent is 1 or 0, then every integral function whose exponent is $\leqq 1$ can be written in the form
\Weq{e-3-199-1}{1}{\omega = c_0 z + c_1\lambda_1 + c_2\lambda_2 + \cdots + c_s\lambda_s}
($c_0$ must be constant, because by the definition of the normal basis it must be an integral function, and if its exponent were positive, the exponent of $\omega$ would be greater than one). Accordingly,
\Weq{e-3-199-2}{2}{(O, A) = s + 1,}
and so this number is always $\leqq n + 1$.

The upper bound $n+1$ is reached only if all $r_2, r_3, \ldots, r_n = 1$ and consequently $p = 0$.

Since a proper class contains at least two polygons, and hence $(O, A) \geqq 2$ must hold, $n = 1$ can occur only when $p = 0$.

\NFolio{3}{696}A function $z$ that becomes 0 at just one point and $\infty$ at just one point, and thus has order 1, therefore exists only when $p = 0$. Every function in $\Omega$ \emph{can be expressed rationally} \emph{in terms of} such a $z$\footnote{This function field leads to what geometers call ``\emph{unicursal curves}''.}.

If $r_i > 2$, then by \Go{\Here-s-3-198}{\S~198}, $\mu_i$ and $z\mu_i$ are differential quotients of the first kind. So by \Go{\Here-e-3-199-1}{(1)} there are polygons $\mathfrak{W}$, $\mathfrak{W}'$ of the first kind satisfying the condition
\[\mu_i = \frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad \mu_i z = \frac{\mathfrak{A}^2\mathfrak{W}'}{\mathfrak{Z}},\quad z = \frac{\mathfrak{W}'}{\mathfrak{W}} = \frac{\mathfrak{A}'}{\mathfrak{A}},\]
and since $\mathfrak{A}$, $\mathfrak{A}'$ are coprime, $\mathfrak{A}$ must divide $\mathfrak{W}$ and $\mathfrak{A}'$ must divide $\mathfrak{W}'$. Thus $A$ is a class of the first kind.

If $A$ is a class of the second kind, then all the exponents $r_1, r_2, \ldots, r_n$ are equal to or less than 2, and in particular $r_{s+1}=2, r_{s+2}=2, \ldots, r_n=2$. Consequently
\[p = (r_2-1)+(r_3-1)+\cdots+(r_n-1) = n-s,\]
and by \Go{\Here-e-3-199-2}{(2)} we have the theorem:

3. \emph{The dimension of a proper class $A$ of the second kind is}
\Weq{e-3-199-3}{3}{(O,A) = n - p + 1.}

If, further, $A$ is a proper class of the first kind and
\Weq{}{4}{AB = W}
is the complete class of the first kind, take a polygon $\mathfrak{B}$ in $B$ and form the differential quotients of the first kind:
\[w = \frac{\mathfrak{A}^3\mathfrak{B}}{\mathfrak{Z}},\quad zw = \frac{\mathfrak{A}^2\mathfrak{A}'\mathfrak{B}}{\mathfrak{Z}}.\]
This form remains unchanged if $\mathfrak{B}$ is replaced by an equivalent polygon $\mathfrak{B}'$. The dimension $(O, B)$ is therefore equal to the dimension of the family of differential quotients $w$ of the first kind with the property that $zw$ is still of the first kind. For this to hold, the degrees of the functions $y_1, y_2, \ldots, y_n$ in the expression
\[w = y_1\mu_1 + y_2\mu_2 + \cdots + y_n\mu_n\]
can go only as high as $r_1-3, r_2-3, \ldots, r_n-3$\Sic{3x923}, and it follows that:
\Weq{}{5}{\Folio{3}{697}\begin{aligned}
(O, B) &= (r_{s+1} - 2) + (r_{s+2} - 2) + \cdots + (r_n - 2), \\
p &= (r_{s+1} - 1) + (r_{s+2} - 1) + \cdots + (r_n - 1), \\
(O, B) &= p - n + s,
\end{aligned}}
and by \Go{\Here-e-3-199-2}{(2)}:
\[(O, A) - (O, B) = n - p + 1.\]

Now by \Go{\Here-e-3-192-14}{\S~192, (14)}, $(O, B) = (A, W)$, and we have the \emph{Riemann-Roch theorem} for classes of the first kind:

4. \emph{The dimension of a proper class $A$ of the first kind is}
\Weq{e-3-199-6}{6}{(O, A) = n - p + 1 + (A, W).}

This formula includes \Go{\Here-e-3-199-3}{(3)}, because for polygons of the second kind $(A, W) = 0$.

Since the dimension of a proper class is at least 2, it follows for a class of the second kind that
\[n \geqq p + 1,\]
and this contains the proof of a theorem of Riemann:

5. \emph{A function whose order is less than $(p + 1)$ is of the first kind.}

It follows further that the class $W$ of polygons of the first kind is proper. For suppose $W$ had divisor $\mathfrak{M}$ and $W = \mathfrak{M} A$; then $(O, W) = (O, A)$ $= p$. If we take $\mathfrak{A}$ in $A$ relatively prime to $\mathfrak{M}$, then there is only one polygon in $W$ divisible by $\mathfrak{A}$, namely, $\mathfrak{A}\mathfrak{M}$, and consequently $(A, W) = 1$. Formula \Go{\Here-e-3-199-6}{(6)} therefore gives
\[n = 2p - 2,\]
which is the order of $W$. Thus the order of $A$ is as great as that of $W$, and consequently $\mathfrak{M} = \mathfrak{O}$.

Theorem 4 also holds unchanged for improper classes. To prove this, let $A$ first be of the first kind and have divisor $\mathfrak{M}$:
\Weq{e-3-199-7}{7}{\begin{aligned}
A &= \mathfrak{M} A', \\
AB &= W, \\
A'B' &= W, \\
B' &= \mathfrak{M} B, \quad (\S\,192,\,8.) \\
(A', W) &= (O, B').
\end{aligned}}

Let the orders of $\mathfrak{M}, A, B$ be $m, a, b$, so that $a + b$ is the order of $W$, that is,
\Weq{e-3-199-8}{8}{a + b = 2(p - 1).}

\NFolio{3}{698}By \Go{\Here-e-3-199-7}{(7)} and \Go{\Here-s-3-192}{\S~192},
\Weq{}{9}{(O, B) \geqq (O, B') - m,}
and by \Go{\Here-e-3-199-6}{(6)} applied to $A'$,
\[(O, A) = (O, A') = a - m - p + 1 + (O, B'),\]
so by \Go{\Here-e-3-199-8}{(8)},
\[(O, A) - \tfrac{1}{2} a \leqq (O, B) - \tfrac{1}{2} b.\]

But since we can interchange $A$ and $B$, it follows that
\[(O, A) - \tfrac{1}{2} a = (O, B) - \tfrac{1}{2} b,\]
and on putting
\[(O, B) = (A, W),\]
\[\Tight \tfrac{1}{2}(a - b) = a - p + 1,\]
we get
\[(O, A) = a - p + 1 + (A, W),\]
in exact agreement with \Go{\Here-e-3-199-6}{(6)}.

To derive the corresponding theorem for improper classes of the second kind as well, let
\Weq{}{10}{A = \mathfrak{M} A'}
be an improper class of the second kind with divisor $\mathfrak{M}$.

In a proper class $C$ of the second kind whose dimension exceeds the order $a$ of $A$, there are always, by \Go{\Here-s-3-192}{\S~192}, 5, polygons divisible by a polygon of class $A$, and so $C$ is also divisible by $A$.

From \Go{\Here-e-3-192-15}{\S~192, (15)} it follows that
\[(O, A) \geqq (O, C) - c + a,\]
and from \Go{\Here-e-3-199-3}{(3)} that
\[(O, C) = c - p + 1,\]
hence
\Weq{e-3-199-11}{11}{(O, A) \geqq a - p + 1.}

Now $A'$ is a proper class of the same dimension as $A$, so if $m$ is the order of $\mathfrak{M}$, then by \Go{\Here-e-3-199-6}{(6)},
\Weq{}{12}{(O, A) = (O, A') = a - m - p + 1 + (A', W),}
and hence by \Go{\Here-e-3-199-11}{(11)},
\Weq{e-3-199-13}{13}{(A', W) \geqq m.}

\emph{It follows that $A'$ must be of the first kind.}

If $W = A'B'$, then it follows from \Go{\Here-e-3-199-13}{(13)} that
\Weq{}{14}{(A', W) = (O, B') \geqq m.}

\NFolio{3}{699}Now if $(O, B') > m$, then we could find a polygon $\mathfrak{M}\mathfrak{B}$ in $B'$ divisible by $\mathfrak{M}$ (\Go{\Here-s-3-192}{\S~192}, 5), and
\[\mathfrak{A}' \mathfrak{M} \mathfrak{B} = \mathfrak{A} \mathfrak{B} = \mathfrak{W}\]
would be a complete polygon of the first kind, so $\mathfrak{A}$ itself would be of the first kind, contrary to the assumption. Thus $(O, B') = (A', W) = m$, and
\Weq{e-3-199-15}{15}{(O, A) = a - p + 1.}

So here too the Riemann-Roch theorem holds in form 3.

If $A$ consists of an isolated polygon $\mathfrak{M}$, then $(O, A) = 1$, and hence $a = p$, and it follows that:

6. \emph{An isolated polygon of the second kind must be a $p$-gon, and conversely every $p$-gon of the second kind is an isolated polygon.}

7. \emph{If a point $\mathfrak{P}$ divides the divisor of an improper class $A$ of the second kind, and if $A = \mathfrak{P} A'$, then $A'$ must be of the first kind.}

For by the theorem, \Go{\Here-e-3-199-6}{(6)} and \Go{\Here-e-3-199-15}{(15)}, we have
\[\begin{aligned}
(O, A) &= a - p + 1, \\
(O, A') &= a - p + (A', W), \\
(O, A) &= (O, A'),
\end{aligned}\]
so $(A', W) = 1$.

\WSec{3}{200}{Differentials of the second and third kind.}{Differentials of the second and third kind.}
We can now give an invariant form to the condition for a differential
\Weq{e-3-200-1}{1}{dJ = \frac{\mathfrak{A}}{\mathfrak{B}},}
which we expressed in \Go{\Here-e-3-197-6}{\S~197, (6)} in terms of a variable $z$ in the form
\[\mathfrak{U}^2 \mathfrak{A} \sim \mathfrak{Z} \mathfrak{B},\]
by using the complete polygons of the first kind, for which
\[\mathfrak{U}^2 \mathfrak{W} \sim \mathfrak{Z}\]
holds:
\[\mathfrak{A} \sim \mathfrak{W} \mathfrak{B};\]
or, if we introduce the classes:

\NFolio{3}{700}1. \emph{The polygon quotient \Go{\Here-e-3-200-1}{(1)} is a differential if the classes $A$, $B$ of $\mathfrak{A}$ and $\mathfrak{B}$ are relatively prime and satisfy the condition:}
\Weq{}{2}{A = WB.}

If $a$ and $b$ are the order numbers of $A$ and $B$, then
\Weq{e-3-200-3}{3}{a - b = 2p - 2,}
and since $A$ is in any case of the second kind, it follows by \Go{\Here-e-3-199-15}{\S~199, (15)} that
\Weq{e-3-200-4}{4}{(O, A) = b + p - 1.}

If $B$ consists of a single point $\mathfrak{P}$, then $(O, A) = p$, and the dimension of $A$ is the same as that of $W$; so if
\[(\mathfrak{W}_1, \mathfrak{W}_2, \ldots, \mathfrak{W}_p)\]
is a basis of $W$, then
\[(\mathfrak{P} \mathfrak{W}_1, \mathfrak{P} \mathfrak{W}_2, \ldots, \mathfrak{P} \mathfrak{W}_p)\]
is a basis of $A$. Thus $A$ is an improper class with divisor $\mathfrak{P}$, and it follows that:

2. \emph{A single point $\mathfrak{P}$ cannot be the lower polygon of a differential.}

If the class $A$ has a divisor $\mathfrak{M}$ of degree $m$, then $\mathfrak{M}$ must be contained in the divisor of $B$; for $\mathfrak{M}$ must divide every polygon $\mathfrak{W}\mathfrak{B}$, and consequently, since $W$ is a proper class, it must divide every $\mathfrak{B}$. If
\[\mathfrak{M} A' = A, \quad \mathfrak{M} B' = B,\]
then we must have
\Weq{}{5}{(O, A) = (O, A').}
But by \Go{\Here-e-3-200-3}{(3)} and \Go{\Here-e-3-200-4}{(4)}, applied to $A$ and $A'$, if $A'$ is of the second kind, then
\[(O, A) = (O, A') + m,\]
so $(O, A) > (O, A')$; consequently $m = 0$ must hold.

But $A'$ can only be of the first kind if $B$ is an isolated polygon and $B = \mathfrak{M}$. Then
\[A' = W, \quad (O, A') = p,\]
so we must have $(O, A) = p$, $b = 1$, and we come back to the case of theorem 2. Consequently:

3. \emph{Every polygon of more than one point can be the lower polygon of a differential.}

By a \emph{differential of the second kind} we mean one whose lower polygon is a power of a single point $\mathfrak{P}$.
\NFolio{3}{701}A differential whose lower polygon consists of just two simple points is called a differential of the third kind. We prove the theorem:

4. \emph{Every differential $dJ$ can be expressed as a linear combination, with constant coefficients, of differentials of the first, second, and third kinds.}

By \Go{\Here-e-3-200-4}{(4)}, this theorem can also be stated by saying that the class $A$ has a basis
\Weq{}{6}{\mathfrak{A}_1, \mathfrak{A}_2, \ldots, \mathfrak{A}_{b+p-1}}
such that the quotients
\Weq{}{7}{dJ_r = \frac{\mathfrak{A}_r}{\mathfrak{B}}}
are differentials of one of the three kinds.

To prove it by complete induction, we assume that such a basis has been found for some $\mathfrak{B}$ and look for one of the same kind for the lower polygon $\mathfrak{P}\mathfrak{B}$, where $\mathfrak{P}$ is an arbitrary point. We can take such a basis in the form
\Weq{}{8}{\mathfrak{P}\mathfrak{A}_1, \mathfrak{P}\mathfrak{A}_2, \ldots, \mathfrak{P}\mathfrak{A}_{b+p-1}, \mathfrak{A}_{b+p},}
where $\mathfrak{A}_{b+p}$ must be a polygon equivalent to $\mathfrak{W}\mathfrak{B}\mathfrak{P}$ that does not contain the point $\mathfrak{P}$.

If the point $\mathfrak{P}$ divides $\mathfrak{B}$, we put
\[\mathfrak{B} = \mathfrak{M}\mathfrak{P}^m\]
so that $\mathfrak{P}$ no longer divides $\mathfrak{M}$. The polygon $\mathfrak{W}\mathfrak{P}^{m+1}$ then belongs to a proper class, so there is a polygon $\mathfrak{N}$ in it not divisible by $\mathfrak{P}$.

We then put
\[\mathfrak{A}_{b+p} = \mathfrak{M}\mathfrak{N}\]
and get from it a differential of the second kind:
\Weq{}{9}{dJ_{b+p} = \frac{\mathfrak{A}_{b+p}}{\mathfrak{B}\mathfrak{P}} = \frac{\mathfrak{N}}{\mathfrak{P}^{m+1}}.}

If $\mathfrak{P}$ does not divide $\mathfrak{B}$, take a point $\mathfrak{P}_0$ that divides $\mathfrak{B}$. Then $\mathfrak{W}\mathfrak{P}_0\mathfrak{P}$ belongs to a proper class containing a polygon $\mathfrak{N}$ not divisible by $\mathfrak{P}$. If, then,
\[\mathfrak{B} = \mathfrak{P}_0\mathfrak{M}, \quad \mathfrak{A}_{b+p} = \mathfrak{M}\mathfrak{N},\]
then
\Weq{}{10}{dJ_{b+p} = \frac{\mathfrak{A}_{b+p}}{\mathfrak{B}\mathfrak{P}} = \frac{\mathfrak{N}}{\mathfrak{P}_0\mathfrak{P}}}
\NFolio{3}{702}is a differential of the third kind. This proves theorem 4, and in fact proves the stronger statement that the differentials of the third kind occurring in it contain an arbitrary fixed point $\mathfrak{P}_0$ in their lower polygons.

\WSec{3}{201}{The residues.}{The residues.}
If $\mathfrak{P}$ is a point occurring $m$ times in the lower polygon $\mathfrak{B}$ of a differential $dJ$ ($m \geqq 0$), take a function $z$ in $\Omega$ that becomes infinite to first order at $\mathfrak{P}$. Then by \Go{\Here-e-3-197-1}{\S~197, (1)} and \Go{\Here-e-3-185-5}{\S~185, (5)} we can put
\Weq{e-3-201-1}{1}{\frac{dJ}{dz} = a_{m-2}z^{m-2} + a_{m-3}z^{m-3} + \cdots + a_0 + a_{-1}z^{-1} + \eta z^{-2},}
where the $a$ are constants and $\eta$ is a function in $\Omega$ finite at $\mathfrak{P}$.

\emph{The coefficient $-a_{-1}$ of $-z^{-1}$ is called the residue of the differential $dJ$ at the point $\mathfrak{P}$.}

The residue of $dJ$ at the point $\mathfrak{P}$ can be nonzero only if $m>0$, that is, if the point $\mathfrak{P}$ occurs in the lower polygon of $dJ$. Such points are to be called poles of $dJ$.

1. \emph{The residue of a proper differential is zero. For differentiating a power of $z$ can never give rise to $z^{-1}$.}

If we take for $z$ a function $z_1$ that likewise becomes infinite to first order at $\mathfrak{P}$, we can put
\[z = cz_1 + \eta_1, \quad z^{-1} = c^{-1}z_1^{-1} + \eta_2,\]
\Weq{e-3-201-2}{2}{\Tight \frac{dz}{dz_1} = c + z_1^{-2}\eta_3,}
where the $c$ are constants and $\eta_1, \eta_2, \eta_3$ are finite at $\mathfrak{P}$.

If we put
\[\frac{a_{m-2}z^{m-1}}{m-1} + \frac{a_{m-3}z^{m-2}}{m-2} + \cdots + a_0z = \omega,
\Sic{3x924}\]
it follows from \Go{\Here-e-3-201-1}{(1)} that
\[\frac{dJ}{dz_1} = \frac{d\omega}{dz_1} + a_{-1}z^{-1}\frac{dz}{dz_1} + z^{-2}\eta',\]
where $\eta'$ remains finite at $\mathfrak{P}$, and by 1, the only part that contributes to the term in $z_1^{-1}$ is
\[a_{-1}z^{-1}\frac{dz}{dz_1},\]
\NFolio{3}{703}which by \Go{\Here-e-3-201-2}{(2)} has coefficient $a_{-1}$. It follows that:

2. \emph{The residue of $dJ$ is independent of the choice of the function $z$.}

The following theorem also holds:

3. \emph{The sum of all the residues of a differential is zero.}

We enlarge the expression $\mathfrak{A}/\mathfrak{B}$ for the differential $dJ$, if necessary, by adding points to the numerator and denominator, so that the distinct points of the lower polygon,
\Weq{}{3}{\mathfrak{P}_1 \mathfrak{P}_2 \ldots \mathfrak{P}_n,}
form a polygon of a proper class. The poles of $dJ$ are then among these $\mathfrak{P}$, and there may also be other points at which the residue of $dJ$ is zero.

We can then take as the denominator of $dJ$
\Weq{}{4}{\mathfrak{B} = \mathfrak{P}_1^{m_1} \mathfrak{P}_2^{m_2} \ldots \mathfrak{P}_n^{m_n},}
provided we also add to the numerator the points we have taken in excess.

We take a function $z$ in $\Omega$ of the $n$th order that becomes infinite at each of the points $\mathfrak{P}_i$, and only to first order at each, and form the expansion for the point $\mathfrak{P}_i$:
\Weq{e-3-201-5}{5}{\frac{dJ}{dz} = a_{m-2}^{(i)}z^{m-2} + \cdots + a_0^{(i)} + a_{-1}^{(i)}z^{-1} + \eta^{(i)}z^{-2}.}

If we allow the coefficient $a_r^{(i)}$ to be 0, we can start with the same power $z^{m-2}$ at all the points $\mathfrak{P}_i$. The sum of the residues of $dJ$ is
\[-\sum\limits^{i} a_{-1}^{(i)}.\]

By \Go{\Here-s-3-182}{\S~182}, 11, we can choose a system of functions $\alpha_1,\Br  \alpha_2,\Br  \ldots,\Br  \alpha_n$ so that $\alpha_r$ becomes infinitely small to first order at the point $\mathfrak{P}_r$ and remains finite and nonzero at the other points $\mathfrak{P}_i$.

If we then put
\[\alpha_1^m \alpha_2^m \ldots \alpha_n^m = \alpha_i^m \varrho_i,\]
we get
\Weq{}{6}{\begin{aligned}
\varrho_1 &= 0^m \text{ in } \mathfrak{P}_2, \mathfrak{P}_3, \ldots, \mathfrak{P}_n, & \text{finite and not} &= 0 \text{ in } \mathfrak{P}_1, \\
\varrho_2 &= 0^m \text{\dito} \mathfrak{P}_1, \mathfrak{P}_3, \ldots, \mathfrak{P}_n, & \text{\dito\ \dito\ \dito} &= 0 \text{\dito} \mathfrak{P}_2, \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
\varrho_n &= 0^m \text{\dito} \mathfrak{P}_1, \mathfrak{P}_2, \ldots, \mathfrak{P}_{n-1} & \text{\dito\ \dito\ \dito} &= 0 \text{ in } \mathfrak{P}_n.
\end{aligned}}

\NFolio{3}{704}Now let $x_1, x_2, \ldots, x_n$ be rational functions of $z$ that are not all identically $=0$, and put
\Weq{}{7}{\eta = x_1\varrho_1 + x_2\varrho_2 + \cdots + x_n\varrho_n.}
Then $\eta$ can be finite at $z=\infty$, that is, at the points $\mathfrak{P}_1,\Br  \mathfrak{P}_2,\Br  \ldots,\Br  \mathfrak{P}_n$, only if the $x_i$ remain finite at $z=\infty$, and thus are fractions whose numerators are of no higher degree than their denominators.

For if $x_1, x_2, \ldots, x_n$ are not all finite at $z=\infty$, then there is a positive exponent $r$ such that the products $x_1z^{-r},\Br  x_2z^{-r},\Br  \ldots,\Br  x_nz^{-r}$ are finite at $z=\infty$, and at least one of these products, say $x_1z^{-r}$, is nonzero there. Then
\[z^{-r}\eta = x_1z^{-r}\varrho_1 + x_2z^{-r}\varrho_2 + \cdots + x_nz^{-r}\varrho_n\]
is finite and nonzero at the point $\mathfrak{P}_1$, and so $\eta$ cannot be finite at $\mathfrak{P}_1$. In the same way we see that no relation of the form
\[x_1\varrho_1 + x_2\varrho_2 + \cdots + x_n\varrho_n = 0\]
can hold, that is, $\varrho_1,\Br  \varrho_2,\Br  \ldots,\Br  \varrho_n$ form a basis with respect to $z$.

If we therefore put
\Weq{e-3-201-8}{8}{\varrho_i \frac{dJ}{dz} = x_{i,1}\varrho_1 + x_{i,2}\varrho_2 + \cdots + x_{i,n}\varrho_n,}
then
\Weq{e-3-201-9}{9}{S\left(\frac{dJ}{dz}\right) = x_{1,1} + x_{2,2} + \cdots + x_{n,n}.}

By \Go{\Here-e-3-201-5}{(5)},
\[z^{-m+2}\frac{dJ}{dz}\varrho_i\]
is finite at $z=\infty$, and consequently so are
\Weq{}{10}{z^{-m+2}x_{i,1}, \quad z^{-m+2}x_{i,2}, \quad \ldots, \quad z^{-m+2}x_{i,n}.\Sic{3x925}}

Thus the functions $zx_{r,s}$ contain each of the points $\mathfrak{P}$ at most $m-1$ times in their denominators, and
\[z\frac{dJ}{dz}\varrho_1\]
contains each of the points $\mathfrak{P}_2,\Br  \mathfrak{P}_3,\Br  \ldots$ in its numerator. (In general, not $\mathfrak{P}_1$.)

Now by \Go{\Here-e-3-201-8}{(8)},
\[z\frac{dJ}{dz}\varrho_1 = zx_{1,1}\varrho_1 + zx_{1,2}\varrho_2 + \cdots + zx_{1,n}\varrho_n.\]

\NFolio{3}{705}This function must therefore vanish at $\mathfrak P_2,\Br  \mathfrak P_3,\Br  \ldots$. But at the point $\mathfrak P_2$, $z\,x_{1,1}\varrho_1,\Br  z\,x_{1,3}\varrho_3,\Br  \ldots,\Br  z\,x_{1,n}\varrho_n$ vanish, whereas $\varrho_2$ does not vanish. Consequently $z\,x_{1,2}$ must vanish at $\mathfrak P_2$, that is, at $z=\infty$, and $z^2 x_{1,2}$ must remain finite. We therefore have:

\emph{If $r$ is not equal to $s$, then $z^2 x_{r,s}$ is finite at $z=\infty$.}

We now define the rational function $u^{(i)}$ by
\Weq{e-3-201-11}{11}{x_{i,i} = a^{(i)}_{m-2} z^{m-2} + a^{(i)}_{m-3} z^{m-3} + \cdots + a^{(i)}_{-1} z^{-1} + u^{(i)} z^{-2},}
where the constant $a^{(i)}_\nu$ is to be the same as in \Go{\Here-e-3-201-5}{(5)}, and we get
\Weq{}{12}{\frac{dJ}{dz} - x_{i,i} = z^{-2}\bigl[\eta^{(i)} - u^{(i)}\bigr],}
and by \Go{\Here-e-3-201-8}{(8)},
\[\bigl[\eta^{(i)} - u^{(i)}\bigr]\varrho_i = z^2 x_{i,1}\varrho_1 + \cdots + z^2 x_{i,i-1}\varrho_{i-1} + z^2 x_{i,i+1}\varrho_{i+1} + \cdots + z^2 x_{i,n}\varrho_n.\]

At the point $\mathfrak P_i$, $\eta^{(i)}$ is finite and $\varrho_i$ is nonzero, while everything on the right-hand side vanishes at $\mathfrak P_i$. Consequently $u^{(i)}$ too must be finite at $\mathfrak P_i$, and, since it is rational, at $z=\infty$, and from \Go{\Here-e-3-201-9}{(9)} and \Go{\Here-e-3-201-11}{(11)} it follows that
\Weq{e-3-201-13}{13}{S\left(\frac{dJ}{dz}\right) = \sum\limits^{i} a^{(i)}_{m-2} z^{m-2} + \cdots + \sum\limits^{i} a^{(i)}_{-1} z^{-1} + \sum\limits^{i} u^{(i)} z^{-2}.}

By our assumption about $z$, the lower polygon $\mathfrak B$ of $dJ$ contains no point at which $z$ has a finite value.

If $\mathfrak P$ is a point at which $z$ has the finite value $z_0$, then
\Weq{}{14}{(z - z_0) = \frac{\mathfrak N}{\mathfrak U}, \quad \frac{dJ}{dz} = \frac{\mathfrak A \mathfrak U^2}{\mathfrak Z\mathfrak B}, \quad (z-z_0)\frac{dJ}{dz} = \frac{\mathfrak U \mathfrak N \mathfrak A}{\mathfrak Z\mathfrak B},}
and the point $\mathfrak P$ occurs once more in $\mathfrak N$ than in $\mathfrak Z$, so that
\Weq{}{15}{\left[(z-z_0)\frac{dJ}{dz}\right]_0 = 0 \quad \text{(in $\mathfrak P$)}.}
This is requirement a) in \Go{\Here-s-3-198}{\S~198}.

Thus if $\lambda_1,\Br  \lambda_2,\Br  \ldots,\Br  \lambda_n$ is the normal basis in $z$, and $\mu_1, \mu_2, \ldots, \mu_n$ is the complementary basis, then
\Weq{}{16}{\frac{dJ}{dz} = y_1 \mu_1 + y_2 \mu_2 + \cdots + y_n \mu_n,}
where the $y_i$ are integral rational functions of $z$, from which it follows that
\Weq{}{17}{S\left(\frac{dJ}{dz}\right) = y_1 \quad [\S\,198, (18)]}
\emph{is an integral rational function of $z$.}

\NFolio{3}{706}Since this function can therefore contain no negative powers of $z$, \Go{\Here-e-3-201-13}{(13)} gives the theorem we had to prove:
\[\sum\limits^{i} a^{(i)}_{-1} = 0,\]
which no longer has anything to do with the special assumption about the variable $z$.

As a special application, it follows that a differential of the second kind has no residue, and that the two residues of a differential of the third kind are equal and opposite.

\emph{A proper differential} $d\sigma$, as we have already seen, \emph{has no residue}, and the residues of the ``\emph{logarithmic differential}'' $d\sigma:\sigma$ are integers, namely, the order numbers of $\sigma$\Sic{3x928}.

We will close these considerations by proving the following theorem:

4. \emph{If we call differentials of the second kind linearly dependent when a linear combination of them and differentials of the first kind, with constant coefficients, is equal to a proper differential, then any $p+1$ differentials of the second kind are always linearly dependent.}

To prove this, take a $p$-gon of the second kind
\Weq{}{18}{\mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_p}
with $p$ distinct points. If $\mathfrak P$ is then a given point, we put
\Weq{}{19}{\mathfrak U = \mathfrak P \mathfrak P_1 \mathfrak P_2 \ldots \mathfrak P_p\Sic{3x926}}
and get a class $B$ whose divisor is certainly not divisible by $\mathfrak P$, since otherwise $\mathfrak P_1 \mathfrak P_2 \ldots\Br  \mathfrak P_p$\Sic{3x927} would have to be of the first kind by $\S\,199$, 7. We can therefore find a function in $\Omega$:
\Weq{}{20}{z = \frac{\mathfrak A}{\mathfrak U},}
whose lower polygon certainly contains the point $\mathfrak P$. We now form the proper differential
\Weq{}{21}{dz = \frac{\mathfrak Z}{\mathfrak U^2},}
in whose numerator $\mathfrak Z$ (the branch polygon with respect to $z$) the point $\mathfrak P$ does not occur, since it occurs only once in $\mathfrak U$. And if we express $dz$ by $\S\,200$, 4 in terms of differentials of the first, second, and third
\NFolio{3}{707}kinds, the third kind cannot occur in this expression, since otherwise the residues could not be $=0$. This expression thus gives a linear dependence among the differentials of the second kind whose lower polygons are $\mathfrak P^2,\Br  \mathfrak P_1^2,\Br  \mathfrak P_2^2,\Br  \ldots,\Br  \mathfrak P_p^2$.

If, for any positive exponent $m$, we take
\[\mathfrak U = \mathfrak P^{m-1}\mathfrak P_1\mathfrak P_2\ldots\mathfrak P_p\]
and put
\[z = \frac{\mathfrak A}{\mathfrak U}, \quad dz = \frac{\mathfrak Z}{\mathfrak U^2},\]
then $\mathfrak Z$ is divisible by $\mathfrak P^{m-2}$ and $\mathfrak U^2$ by $\mathfrak P^{2m-2}$, so the lower polygon of $dz$ is divisible by $\mathfrak P^m$. We then get a linear dependence among the differentials with lower polygons
\[\mathfrak P^m, \mathfrak P^{m-1}, \ldots, \mathfrak P^2, \mathfrak P_1^2, \mathfrak P_2^2, \ldots, \mathfrak P_p^2,\]
and this proves theorem 4 in general.

\UnitStart{u-3-tab}{3}{Tables I to VI}{Volume III, Tables}
\NextFolio{3}{709}\PlainHead{Tables.}
\NextFolio{3}{711}\TableHead{I}{Table I.}{Expansions of the sixteen $\vartheta$-quotients (\Go{\Here-f-3-88}{p.~88}).}
$\nu$ runs through all integers from $-\infty$ to $+\infty$.
\Weq{}{1}{\frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{11}(a)} = 2i\sum\frac{e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{2}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{10}(a)} = 2i\sum\frac{(-1)^{\nu}e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{3}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{01}(a)} = 2i\sum\frac{q^{\nu}\,e^{\pi i v}\,e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{4}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{11}(v)\,\vartheta_{00}(a)} = 2i\sum\frac{(-1)^{\nu}q^{\nu}\,e^{\pi i v}\,e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}-1}.}
\Weq{}{5}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{11}(a)} = -2i\sum\frac{e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{6}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{10}(a)} = 2i\sum\frac{(-1)^{\nu}e^{2\pi i a \nu}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{7}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{01}(a)} = 2\sum\frac{e^{2\pi i a \nu}\,q^{\nu}\,e^{\pi i v}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{00}(a)} = 2\sum(-1)^{\nu}\frac{e^{2\pi i a \nu}\,q^{\nu}\,e^{\pi i v}}{q^{2\nu}e^{2\pi i v}+1}.}
\Weq{}{9}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} = 2i\sum\frac{e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} = -2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 2i\sum\frac{e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}-1}.\Sic{3x929}}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = -2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}-1}.}
\Weq{}{13}{\Folio{3}{712}\frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{11}(a)} = -2i\sum\frac{e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{14}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{10}(a)} = 2\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{01}(a)} = 2\sum\frac{e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}+1}.}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{00}(a)} = -2i\sum\frac{(-1)^{\nu}e^{(2\nu+1)\pi i a}\,q^{\frac{2\nu+1}{2}}\,e^{\pi i v}}{q^{2\nu+1}e^{2\pi i v}+1}.\Sic{3x930}}

\NextFolio{3}{713}\TableHead{II}{Table II.}{Second form of the expansion of the sixteen $\vartheta$-quotients (\Go{\Here-f-3-91}{p.~91}).}
In Tables II, III, IV, V, $m$ runs through the positive even integers and $n$ through the positive odd integers, that is:
\[\begin{aligned}
m &= 2, 4, 6, 8, 10, \ldots, \\
n &= 1, 3, 5, 7, 9, \ldots
\end{aligned}\]

In the same way $m'$ is to run through the even integers, $n'$ through the odd integers.
\Weq{e-3-TII-1}{1}{\begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)} &= \cotg \pi v + \cotg \pi a \\
&\quad {} - 2i\sum\left[\frac{q^m e^{m\pi i a}}{e^{-2\pi i v}-q^m}-\frac{q^m e^{-m\pi i a}}{e^{2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{e-3-TII-2}{2}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{10}(a)} &= \cotg \pi v - \tg \pi a \\
&\quad {} - 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^m e^{m\pi i a}}{e^{-2\pi i v}-q^m}-\frac{q^m e^{-m\pi i a}}{e^{2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{}{3}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{01}(a)} &= \frac{1}{\sin \pi v} \\
&\quad {} + 2i\sum\left[\frac{q^{\frac{m}{2}} e^{-m\pi i a} e^{\pi i v}}{e^{2\pi i v}-q^m}-\frac{q^{\frac{m}{2}} e^{m\pi i a} e^{-\pi i v}}{e^{-2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{00}(a)} &= \frac{1}{\sin \pi v} \\
&\quad {} + 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^{\frac{m}{2}} e^{-m\pi i a} e^{\pi i v}}{e^{2\pi i v}-q^m}-\frac{q^{\frac{m}{2}} e^{m\pi i a} e^{-\pi i v}}{e^{-2\pi i v}-q^m}\right].
\end{aligned}}
\Weq{e-3-TII-5}{5}{\Folio{3}{714}\frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{11}(a)} = -\,\tg \pi\,v + \cotg \pi\,a - 2i\sum\left[\frac{q^m\,e^{-m\pi i a}}{e^{2\pi i v}+q^m} - \frac{q^m\,e^{m\pi i a}}{e^{-2\pi i v}+q^m}\right].}
\Weq{}{6}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{10}(a)} = \tg \pi\,v + \tg \pi\,a + 2i\sum(-1)^{\frac{m}{2}}\left[\frac{q^m\,e^{-m\pi i a}}{e^{2\pi i v}+q^m} - \frac{q^m\,e^{m\pi i a}}{e^{-2\pi i v}+q^m}\right].\Sic{3x931}}
\Weq{}{7}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{01}(a)} = \frac{1}{\cos\pi\,v} + 2\sum\left[\frac{q^{\frac{m}{2}}\,e^{m\pi i a}\,e^{\pi i v}}{q^m\,e^{2\pi i v}+1} + \frac{q^{\frac{m}{2}}\,e^{-m\pi i a}\,e^{-\pi i v}}{q^m\,e^{-2\pi i v}+1}\right].}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{10}(v)\,\vartheta_{00}(a)} = \frac{1}{\cos\pi\,v} + 2\sum(-1)^{\frac{m}{2}}\left[\frac{q^{\frac{m}{2}}\,e^{m\pi i a}\,e^{\pi i v}}{q^m\,e^{2\pi i v}+1} + \frac{q^{\frac{m}{2}}\,e^{-m\pi i a}\,e^{-\pi i v}}{q^m\,e^{-2\pi i v}+1}\right].\Sic{3x932}}
\Weq{e-3-TII-9}{9}{\Tight \frac{\vartheta'_{11}\,\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} = \frac{1}{\sin\pi\,a} + 2i\sum\left[\frac{q^n\,e^{-n\pi i a}}{e^{2\pi i v}-q^n} - \frac{q^n\,e^{n\pi i a}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\,\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} = \frac{1}{\cos\pi\,a} + 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^n\,e^{-n\pi i a}}{e^{2\pi i v}-q^n} + \frac{q^n\,e^{n\pi i a}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\,\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 2i\sum\left[\frac{q^{\frac{n}{2}}\,e^{-n\pi i a}\,e^{\pi i v}}{e^{2\pi i v}-q^n} - \frac{q^{\frac{n}{2}}\,e^{n\pi i a}\,e^{-\pi i v}}{e^{-2\pi i v}-q^n}\right].}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\,\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^{\frac{n}{2}}\,e^{-n\pi i a}\,e^{\pi i v}}{e^{2\pi i v}-q^n} + \frac{q^{\frac{n}{2}}\,e^{n\pi i a}\,e^{-\pi i v}}{e^{-2\pi i v}-q^n}\right].\Sic{3x933}}
\Weq{e-3-TII-13}{13}{\Folio{3}{715}\begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{11}(a)} &= \frac{1}{\sin \pi a} \\
&\quad {} + 2i\sum\left[\frac{q^n e^{n\pi i a}}{e^{-2\pi i v}+q^n}-\frac{q^n e^{-n\pi i a}}{e^{2\pi i v}+q^n}\right].
\end{aligned}}
\Weq{}{14}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{10}(a)} &= \frac{1}{\cos \pi a} \\
&\quad {} - 2\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^n e^{n\pi i a}}{e^{-2\pi i v}+q^n}+\frac{q^n e^{-n\pi i a}}{e^{2\pi i v}+q^n}\right].
\end{aligned}}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{01}(a)}
= 2\sum\left[\frac{q^{\frac{n}{2}} e^{n\pi i a} e^{-\pi i v}}{e^{-2\pi i v}+q^n}+\frac{q^{\frac{n}{2}} e^{-n\pi i a} e^{\pi i v}}{e^{2\pi i v}+q^n}\right].}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{00}(v)\vartheta_{00}(a)}
= -2i\sum(-1)^{\frac{n-1}{2}}\left[\frac{q^{\frac{n}{2}} e^{n\pi i a} e^{-\pi i v}}{e^{-2\pi i v}+q^n}-\frac{q^{\frac{n}{2}} e^{-n\pi i a} e^{\pi i v}}{e^{2\pi i v}+q^n}\right].}

\NextFolio{3}{716}\TableHead{III}{Table III.}{Expansion of the $\vartheta$-quotients in trigonometric series (\Go{\Here-f-3-92}{p.~92}).}
\Weq{e-3-TIII-1}{1}{\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{11}(a)}
= \cotg \pi v + \cotg \pi a + 4\sum q^{\frac{mm'}{2}}\sin \pi (m a + m' v).}
\Weq{e-3-TIII-2}{2}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{10}(a)}
= \cotg \pi v - \tg \pi a + 4\sum(-1)^{\frac{m}{2}} q^{\frac{mm'}{2}}\sin \pi (m a + m' v).}
\Weq{}{3}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{01}(a)}
= \frac{1}{\sin \pi v} + 4\sum q^{\frac{mn}{2}}\sin \pi (m a + n v).}
\Weq{}{4}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{11}(v)\vartheta_{00}(a)}
= \frac{1}{\sin \pi v} + 4\sum(-1)^{\frac{m}{2}} q^{\frac{mn}{2}}\sin \pi (m a + n v).}
\Weq{}{5}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{11}(a)}
\qquad \text{Interchange of } a \text{ and } v \text{ in (2).}}
\Weq{}{6}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{10}(a)} &= \tg \pi v + \tg \pi a \\
&\quad {} - 4\sum(-1)^{\frac{m+m'}{2}} q^{\frac{mm'}{2}}\sin \pi (m a + m'v).
\end{aligned}
\Sic{3x934}}
\Weq{}{7}{\Tight \begin{aligned}[t]
\frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{01}(a)} &= \frac{1}{\cos \pi v} \\
&\quad {} + 4\sum(-1)^{\frac{n-1}{2}} q^{\frac{mn}{2}}\cos \pi (m a + n v).
\end{aligned}
\Sic{3x935}}
\Weq{}{8}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\vartheta_{10}(v)\vartheta_{00}(a)}
= \frac{1}{\cos \pi v} + 4\sum(-1)^{\frac{m+n-1}{2}} q^{\frac{mn}{2}}\cos \pi (m a + n v).}
\Weq{}{9}{\Folio{3}{717}\frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{11}(a)} \quad \text{Interchange of } a \text{ and } v \text{ in (3).}}
\Weq{}{10}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{10}(a)} \quad \text{Interchange of } a \text{ and } v \text{ in (7).}}
\Weq{}{11}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{01}(a)} = 4\sum q^{\frac{nn'}{2}} \sin \pi (na+n'v).}
\Weq{}{12}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\,\vartheta_{01}(v)\,\vartheta_{00}(a)} = 4\sum (-1)^{\frac{n-1}{2}} q^{\frac{nn'}{2}} \cos \pi (na+n'v).}
\Weq{}{13}{\Tight \frac{\vartheta'_{11}\vartheta_{00}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{11}(a)} \quad \text{Interchange of } a \text{ and } v \text{ in (4).}}
\Weq{}{14}{\Tight \frac{\vartheta'_{11}\vartheta_{01}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{10}(a)} \quad \text{Interchange of } a \text{ and } v \text{ in (8).}}
\Weq{}{15}{\Tight \frac{\vartheta'_{11}\vartheta_{10}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{01}(a)} \quad \text{Interchange of } a \text{ and } v \text{ in (12).}}
\Weq{}{16}{\Tight \frac{\vartheta'_{11}\vartheta_{11}(v+a)}{\pi\,\vartheta_{00}(v)\,\vartheta_{00}(a)} = -4\sum (-1)^{\frac{n+n'}{2}} q^{\frac{nn'}{2}} \sin \pi (na+n'v).}

\NextFolio{3}{718}\TableHead{IV}{Table IV.}{Expansions of the elliptic functions (\Go{\Here-f-3-163}{p.~163}).}
\Weq{}{1}{\begin{aligned}
\frac{2\varkappa K}{\pi}\sn 2Ku &= 4\sin\pi u \sum \frac{(1+q^n)q^{\frac{n}{2}}}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1-q^n}\sin n\pi u.
\end{aligned}\Sic{3x936}}
\Weq{}{2}{\Tight \begin{aligned}
\frac{2\varkappa K}{\pi}\cn 2Ku &= 4\cos\pi u \sum (-1)^{\frac{n-1}{2}} \frac{(1-q^n)q^{\frac{n}{2}}}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum \frac{q^{\frac{n}{2}}}{1+q^n}\cos n\pi u.
\end{aligned}\Sic{3x937}}
\Weq{}{3}{\Tight \begin{aligned}
\frac{2K}{\pi}\dn 2Ku &= 1+4\sum \frac{(-1)^{\frac{n-1}{2}} q^n(\cos2\pi u-q^n)}{1-2q^n\cos2\pi u+q^{2n}} \\
&= 1+4\sum \frac{q^{\frac{m}{2}}}{1+q^m}\cos m\pi u.
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{1}{\sn 2Ku} &= \frac{1}{\sin\pi u} + 4\sin\pi u \sum \frac{q^{\frac{m}{2}}(1+q^m)}{1-2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\sin\pi u} + 4\sum \frac{q^n}{1-q^n}\sin\pi n u.
\end{aligned}\Sic{3x939}\Sic{3x938}}
\Weq{}{5}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\cn 2Ku}{\sn 2Ku} &= \cotg\pi u + 4\sin2\pi u \sum \frac{(-1)^{\frac{m}{2}} q^m}{1-2q^m\cos2\pi u+q^{2m}} \\
&= \cotg\pi u - 4\sum \frac{q^m}{1+q^m}\sin\pi m u.
\end{aligned}\Sic{3x940}}
\Weq{}{6}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\dn 2Ku}{\sn 2Ku} &= \frac{1}{\sin\pi u} + 4\sin\pi u \sum \frac{(-1)^{\frac{m}{2}} q^{\frac{m}{2}}(1+q^m)}{1-2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\sin\pi u} - 4\sum \frac{q^n}{1+q^n}\sin n\pi u.
\end{aligned}\Sic{3x941}}
\Weq{}{7}{\Folio{3}{719}\begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{1}{\cn 2Ku} &= \frac{1}{\cos\pi u} +4\cos\pi u \sum \frac{(-1)^{\frac{m}{2}} q^{\frac{m}{2}}(1+q^m)}{1+2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\cos\pi u} - 4\sum (-1)^{\frac{n-1}{2}} \frac{q^n}{1+q^n}\cos n\pi u.
\end{aligned}\Sic{3x943}\Sic{3x942}}
\Weq{}{8}{\Tight \begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{\sn 2Ku}{\cn 2Ku} &= \tg\pi u + 4\sin2\pi u \sum \frac{(-1)^{\frac{m}{2}} q^m}{1+2q^m\cos2\pi u+q^{2m}} \\
&= \tg\pi u + 4\sum (-1)^{\frac{m}{2}} \frac{q^m}{1+q^m}\sin m\pi u.
\end{aligned}\Sic{3x945}\Sic{3x944}}
\Weq{}{9}{\Tight \begin{aligned}
\frac{2K}{\pi}\frac{\dn 2Ku}{\cn 2Ku} &= \frac{1}{\cos\pi u} + 4\cos\pi u \sum \frac{q^{\frac{m}{2}}(1+q^m)}{1+2q^m\cos2\pi u+q^{2m}} \\
&= \frac{1}{\cos\pi u} + 4\sum (-1)^{\frac{n-1}{2}} \frac{q^n}{1-q^n}\cos n\pi u.
\end{aligned}}
\Weq{}{10}{\Tight \begin{aligned}
\frac{2\varkappa' K}{\pi}\frac{1}{\dn 2Ku} &= 1-4\sum (-1)^{\frac{n-1}{2}} \frac{q^n(q^n+\cos2\pi u)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 1+4\sum (-1)^{\frac{m}{2}} \frac{q^{\frac{m}{2}}}{1+q^m}\cos m\pi u.
\end{aligned}}
\Weq{}{11}{\Tight \begin{aligned}
\frac{2\varkappa\varkappa' K}{\pi}\frac{\sn 2Ku}{\dn 2Ku} &= 4\sin\pi u \sum \frac{(-1)^{\frac{n-1}{2}} q^{\frac{n}{2}}(1-q^n)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum (-1)^{\frac{n-1}{2}} \frac{q^{\frac{n}{2}}}{1+q^n}\sin n\pi u.
\end{aligned}\Sic{3x946}}
\Weq{}{12}{\Tight \begin{aligned}
\frac{2\varkappa K}{\pi}\frac{\cn 2Ku}{\dn 2Ku} &= 4\cos\pi u \sum \frac{q^{\frac{n}{2}}(1+q^n)}{1+2q^n\cos2\pi u+q^{2n}} \\
&= 4\sum (-1)^{\frac{n-1}{2}} \frac{q^{\frac{n}{2}}}{1-q^n}\cos n\pi u.
\end{aligned}\Sic{3x948}\Sic{3x947}}

\NextFolio{3}{720}\TableHead{V}{Table V.}{Expansion of the transcendents of the second kind (\Go{\Here-f-3-164}{p.~164}).}
\Weq{}{1}{\begin{aligned}
\frac{d\log H(2Ku)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \sn 2Ku}{\pi\,du} \\
&= \cotg\pi u + 4\sin2\pi u \sum \frac{q^m}{1-2q^m\cos2\pi u+q^{2m}}, \\
&= \cotg\pi u + 4\sum \frac{q^m}{1-q^m}\sin m\pi u.
\end{aligned}}
\Weq{}{2}{\Tight \begin{aligned}
\frac{d\log H(2Ku+K)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \cn 2Ku}{\pi\,du}, \\
&= -\tg\pi u - 4\sin2\pi u \sum \frac{q^m}{1+2q^m\cos2\pi u+q^{2m}}, \\
&= -\tg\pi u + 4\sum \frac{(-1)^{\frac{m}{2}} q^m}{1-q^m}\sin m\pi u.
\end{aligned}\Sic{3x949}}
\Weq{e-3-TV-3}{3}{\Tight \begin{aligned}
\frac{d\log \Theta(2Ku)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku), \\
&= 4\sin2\pi u \sum \frac{q^n}{1-2q^n\cos2\pi u+q^{2n}}, \\
&= 4\sum \frac{q^{\frac{m}{2}}\sin\pi m u}{1-q^m}.
\end{aligned}}
\Weq{}{4}{\Tight \begin{aligned}
\frac{d\log \Theta(2Ku+K)}{\pi\,du} &= \frac{2K}{\pi} Z(2Ku) + \frac{d\log \dn 2Ku}{\pi\,du}, \\
&= -4\sin2\pi u \sum \frac{q^n}{1+2q^n\cos2\pi u+q^{2n}}, \\
&= 4\sum (-1)^{\frac{m}{2}} \frac{q^{\frac{m}{2}}}{1-q^m}\sin m\pi u.
\end{aligned}}

\NextFolio{3}{721}\TableHead{VI}{Table VI.}{List of class invariants.}
(For the nineteenth chapter.)
\InvRow{}{f(\sqrt{-1})}{\sqrt[4]{2},}{m = 1}
\InvRow{}{f_1(\sqrt{-2})}{\sqrt[4]{2},}{m = 2}
\InvRow{}{f(\sqrt{-3})}{\sqrt[3]{2},}{m = 3}
\InvRow{}{f_1(\sqrt{-4})}{\sqrt[8]{8},}{m = 4 \Sic{3x950}}
\InvRow{}{f(\sqrt{-5})^4}{1 + \sqrt5,}{m = 5}
\InvRow{}{f_1(\sqrt{-6})^6}{4 + 2\sqrt2,}{m = 6}
\InvRow{}{f(\sqrt{-7})}{\sqrt2,}{m = 7}
\InvRow{}{f_1(\sqrt{-8})^8}{8 + 8\sqrt2,}{m = 8}
\InvRow{}{f(\sqrt{-9})^3}{\sqrt[4]{2}\,(1+\sqrt3),}{m = 9}
\InvRow{}{\sqrt2\,f_1(\sqrt{-10})^2}{1 + \sqrt5,}{m = 10}
\InvRow{}{f(\sqrt{-11})}{x, \quad x^3 - 2x^2 + 2x - 2 = 0,}{m = 11}
\InvRow{}{f_1(\sqrt{-12})^4}{2\,\sqrt[6]{2}\,(1+\sqrt3),}{m = 12}
\InvRow{}{f(\sqrt{-13})^4}{3 + \sqrt{13},}{m = 13}
\InvRow{}{f_1(\sqrt{-14})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 1 + \sqrt2,}{m = 14}
\InvRow{}{f(\sqrt{-15})^3}{\sqrt2\,(1+\sqrt5),}{m = 15}
\InvRow{}{f_1(\sqrt{-16})^4}{2\,\sqrt[4]{8}\,(1+\sqrt2),}{m = 16}
\InvRow{}{f(\sqrt{-17})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{1+\sqrt{17}}{2},}{m = 17}
\InvRow{}{f_1(\sqrt{-18})^3}{\sqrt[4]{2}\,(2+\sqrt6),}{m = 18 \Sic{3x951}}
\InvRow{}{f(\sqrt{-19})}{x, \quad x^3 - 2x - 2 = 0,}{m = 19}\InvRow{\NFolio{3}{722}}{f_1(\sqrt{-20})^4}{\sqrt8\,x, \quad x^2 = \frac{1+\sqrt5}{2}\,(2x+1),}{m = 20}
\InvRow{}{2f(\sqrt{-21})^{12}}{(\sqrt3+\sqrt7)^3(3+\sqrt7)^2,}{m = 21}
\InvRow{}{f_1(\sqrt{-22})^2}{\sqrt2\,(1+\sqrt2),}{m = 22}
\InvRow{}{f(\sqrt{-23})}{\sqrt2\,x, \quad x^3 - x - 1 = 0,}{m = 23}
\InvRow{}{f_1(\sqrt{-24})^{24}}{2^9(1+\sqrt2)^2(2+\sqrt3)^3(\sqrt2+\sqrt3)^3,}{m = 24}
\InvRow{}{\sqrt[4]{8}\,f(\sqrt{-25})}{1 + \sqrt5,}{m = 25}
\InvRow{}{f_1(\sqrt{-26})^2}{\sqrt2\,x, \quad x^3 - x^2 = \frac{3+\sqrt{13}}{2}\,(x+1),}{m = 26}
\InvRow{}{f(\sqrt{-27})^3}{2x, \quad x^3 - 3x^2 - 3x - 1 = 0,}{m = 27}
\InvRow{}{f_1(\sqrt{-28})^4}{2\sqrt2\,(3+\sqrt7),}{m = 28}
\InvRow{}{f(\sqrt{-29})^4}{2x,}{m = 29}
\InvCont{}{2x^3 - 9x^2 - 8x - 5 = \sqrt{29}\,(x+1)^2,}{}
\InvRow{}{f_1(\sqrt{-30})^6}{2\sqrt2\,(3+\sqrt{10})(2+\sqrt5),}{m = 30}
\InvRow{}{f(\sqrt{-31})}{\sqrt2\,x, \quad x^3 - x^2 - 1 = 0,}{m = 31}
\InvRow{}{f_1(\sqrt{-32})^8}{8x,}{m = 32}
\InvCont{}{x^2 - 8(1+\sqrt2)^2 x - 2(1+\sqrt2) = 0,}{}
\InvRow{}{\sqrt2\,f(\sqrt{-33})^6}{(3+\sqrt{11})(1+\sqrt3)^3,}{m = 33}
\InvRow{}{f_1(\sqrt{-34})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{3+\sqrt{17}}{2},}{m = 34}
\InvRow{}{f(\sqrt{-35})}{x, \quad x^3 - 2 = (1+\sqrt5)(x^2-x),}{m = 35}
\InvRow{}{f_1(\sqrt{-36})^3}{\sqrt[8]{8}\,x, \quad x^2 - 4x - 2 = 2\sqrt3\,(x+1),}{m = 36}
\InvRow{}{f(\sqrt{-37})^4}{2(6+\sqrt{37}),}{m = 37}
\InvRow{}{f_1(\sqrt{-38})^2}{\sqrt2\,x,}{m = 38}
\InvCont{}{x^3 - 2x^2 - (2x+1)(1+\sqrt2) = 0,}{}
\InvRow{}{f(\sqrt{-39})^3}{\sqrt8\,x, \quad x^2 = \frac{3+\sqrt{13}}{2}\,(x+1),}{m = 39}
\InvRow{}{f_1(\sqrt{-40})^8}{2(1+\sqrt5)^2(1+\sqrt2)^2(3+\sqrt{10}),}{m = 40}
\InvRow{}{f(\sqrt{-41})^2}{\sqrt2\,x,}{m = 41 \Sic{3x952}}
\InvCont{}{\left(x+\frac{1}{x}\right)^2 - \frac{5+\sqrt{41}}{2}\left(x+\frac{1}{x}\right) + \frac{7+\sqrt{41}}{2} = 0,}{}
\InvRow{\NFolio{3}{723}}{\sqrt8\,f_1(\sqrt{-42})^6}{(2\sqrt2+\sqrt7)(\sqrt3+\sqrt7)^3,}{m = 42 \Sic{3x953}}
\InvRow{}{f(\sqrt{-43})}{x, \quad x^3 - 2x^2 - 2 = 0,}{m = 43}
\InvRow{}{f_1(\sqrt{-44})^4}{\sqrt8\,x,}{m = 44}
\InvCont{}{(x^3 - 6x^2 + 8x - 3) - \sqrt{11}\,(2x^2-2x+1) = 0,}{}
\InvRow{}{f(\sqrt{-45})^{12}}{2(2+\sqrt5)^3(\sqrt3+\sqrt5)^4,}{m = 45}
\InvRow{}{f_1(\sqrt{-46})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 3 + \sqrt2,}{m = 46}
\InvRow{}{f(\sqrt{-47})}{\sqrt2\,x,}{m = 47}
\InvCont{}{x^5 - x^3 - 2x^2 - 2x - 1 = 0,}{}
\InvRow{}{f_1(\sqrt{-48})^8}{}{m = 48}
\InvCont{}{8\,\sqrt[6]{2}\,(1+\sqrt3)(\sqrt2+\sqrt3)^2(1+\sqrt2)^2,}{}
\InvRow{}{f(\sqrt{-49})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 2 + \sqrt7,}{m = 49}
\InvRow{}{f_1(\sqrt{-50})}{\sqrt[4]{2}\,x, \quad x^3 - x^2 = \frac{1+\sqrt5}{2}\,(x+1),}{m = 50}
\InvRow{}{f(\sqrt{-51})^3}{2x, \quad x^3 - 4x^2 - x - 1 = \sqrt{17}\,x^2,}{m = 51}
\InvRow{}{f_1(\sqrt{-52})^4}{\sqrt8\,x,}{m = 52}
\InvCont{}{x^2 - 2(4+\sqrt{13})x - \frac{3+\sqrt{13}}{2} = 0,}{}

\Strich
\InvRow{}{f(\sqrt{-55})}{\sqrt2\,x, \quad x^2 - x = \frac{1+\sqrt5}{2},}{m = 55}
\InvRow{}{\sqrt2\,f(\sqrt{-57})^6}{(1+\sqrt3)^3(13+3\sqrt{19}),}{m = 57}
\InvRow{}{\sqrt2\,f_1(\sqrt{-58})^2}{5 + \sqrt{29},}{m = 58}
\InvRow{}{f_1(\sqrt{-60})^{12}}{}{m = 60}
\InvCont{}{\sqrt2^5(1+\sqrt5)^2(2+\sqrt3)^3(\sqrt3+\sqrt5)^3,}{}
\InvRow{}{f(\sqrt{-63})^3}{\sqrt8\,x,}{m = 63}
\InvCont{}{\sqrt7\,(x^2-x+1) = \sqrt3\,(x^2+3x-1),}{}
\InvRow{}{f(\sqrt{-67})}{x, \quad x^3 - 2x^2 - 2x - 2 = 0,}{m = 67}
\InvRow{}{\sqrt8\,f_1(\sqrt{-70})^2}{(1+\sqrt5)^2(1+\sqrt2),}{m = 70}
\InvRow{}{f(\sqrt{-71})}{\sqrt2\,x,}{m = 71}
\InvCont{}{x^7 - 2x^6 - x^5 + x^4 + x^3 + x^2 - x - 1 = 0,}{}\InvRow{\NFolio{3}{724}}{f_1(\sqrt{-72})^{24}}{2^7(2+\sqrt6)^4(1+\sqrt2)^9(2+\sqrt3)^6,}{m = 72 \Sic{3x954}}
\InvRow{}{f(\sqrt{-73})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{5+\sqrt{73}}{2},}{m = 73}
\InvRow{}{\sqrt[3]{2}\,f(\sqrt{-75})}{x, \quad x^3 - 2x^2 - 2x - 4 = 2\sqrt5\,x,}{m = 75}
\InvRow{}{\sqrt8\,f_1(\sqrt{-78})^6}{(3+\sqrt{13})^3(5+\sqrt{26}),}{m = 78}
\InvRow{}{f_1(\sqrt{-82})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{9+\sqrt{41}}{2}}{m = 82 \Sic{3x955}}
\InvRow{}{16f(\sqrt{-85})^4}{(1+\sqrt5)^4(9+\sqrt{85}),}{m = 85}
\InvRow{}{f_1(\sqrt{-88})^8}{4(1+\sqrt2)^2(3+\sqrt{11})^2(7\sqrt2+3\sqrt{11}),}{m = 88}
\InvRow{}{f(\sqrt{-91})}{x, \quad x^3 - 2x^2 - x - 2 = \sqrt{13}\,x,}{m = 91}
\InvRow{}{2f(\sqrt{-93})^{12}}{(3\sqrt3+\sqrt{31})^3(39+7\sqrt{31})^2,}{m = 93}
\InvRow{}{f(\sqrt{-97})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = \frac{9+\sqrt{97}}{2},}{m = 97}
\InvRow{}{f(\sqrt{-99})^3}{2x,}{m = 99}
\InvCont{}{x^3 - 13x^2 - 4x - 1 = \sqrt{33}\,(2x^2+x),}{}
\InvRow{}{\sqrt[8]{2}\,f_1(\sqrt{-100})}{x,}{m = 100}
\InvCont{}{x^2 - x - 1 = \sqrt5\,(x+1),}{}
\InvRow{}{f_1(\sqrt{-102})^6}{\sqrt2^3(1+\sqrt2)^3(3\sqrt2+\sqrt{17})^2,}{m = 102}
\InvRow{}{\sqrt2^{13}\,f(\sqrt{-105})^6}{}{}
\InvCont{}{(1+\sqrt5)^3(1+\sqrt3)^3(\sqrt3+\sqrt7)^3(\sqrt5+\sqrt7),}{m = 105}
\InvRow{}{f_1(\sqrt{-112})^8}{}{m = 112}
\InvCont{}{\sqrt2^7(1+\sqrt2)^4(2\sqrt2+\sqrt7)^2(3+\sqrt7),}{}
\InvRow{}{8f_1(\sqrt{-120})^{24}}{(1+\sqrt3)^6(1+\sqrt5)^6(\sqrt2+\sqrt3)^6}{m = 120}
\InvCont{}{(\sqrt3+\sqrt5)^6(\sqrt5+\sqrt6)^3(3+\sqrt{10})^2,}{}
\InvRow{}{\sqrt2^7\,f_1(\sqrt{-130})^2}{(1+\sqrt5)^3(3+\sqrt{13}),}{m = 130}
\InvRow{}{2f(\sqrt{-133})^4}{(3+\sqrt7)^2(5\sqrt7+3\sqrt{19}),}{m = 133}
\InvRow{}{f_1(\sqrt{-142})^2}{\sqrt2\,x, \quad x + \frac{1}{x} = 9 + 5\sqrt2,}{m = 142}\InvRow{\NFolio{3}{725}}{f(\sqrt{-163})}{x,\quad x^3 - 6x^2 + 4x - 2 = 0,}{m = 163}
\InvRow{}{2^9 f(\sqrt{-165})^{12}}{(1+\sqrt5)^6(\sqrt3+\sqrt5)^6}{m = 165}
\InvCont{}{(3\sqrt5+2\sqrt{11})^2(\sqrt{11}+\sqrt{15})^3}{}
\InvRow{}{2^6 f_1(\sqrt{-168})^{24}}{(1+\sqrt3)^{12}(1+\sqrt2)^6,}{m = 168}
\InvCont{}{(3+\sqrt7)^6(\sqrt3+\sqrt7)^6(\sqrt6+\sqrt7)^3(\sqrt7+\sqrt8)^2,}{}
\InvRow{}{f(\sqrt{-175})}{\sqrt2\,x,}{m = 175}
\InvCont{}{2x^3 - 4x^2 + x - 3 = \sqrt5(2x^2 - x + 1),}{}
\InvRow{}{\sqrt2^{7} f(\sqrt{-177})^6}{(23+3\sqrt{59})(1+\sqrt3)^9,}{m = 177}
\InvRow{}{\sqrt2^{5} f_1(\sqrt{-190})^2}{(1+\sqrt5)^3(3+\sqrt{10}),}{m = 190}
\InvRow{}{f(\sqrt{-193})^2}{\sqrt2\,x, \qquad x + \frac1x = 13 + \sqrt{193},}{m = 193}
\InvRow{}{\sqrt2^{9} f_1(\sqrt{-210})^6}{}{m = 210}
\InvCont{}{(1+\sqrt5)^3(\sqrt2+\sqrt3)^3(\sqrt3+\sqrt7)^3(5\sqrt5+3\sqrt{14}),
\Sic{3x956}}{}
\InvRow{}{f_1(\sqrt{-232})^8}{}{m = 232}
\InvCont{}{2(1+\sqrt2)^6(5+\sqrt{29})^2(99+13\sqrt{58}),}{}
\InvRow{}{f_1(\sqrt{-240})^{24}}{\sqrt2^{17}(1+\sqrt5)^2(2+\sqrt3)^3(\sqrt3+\sqrt5)^3}{m = 240}
\InvCont{}{(1+\sqrt2)^6(3+\sqrt{10})^6(\sqrt2+\sqrt3)^6(\sqrt5+\sqrt6)^6,}{}
\InvRow{}{2 f(\sqrt{-253})^4}{(5+\sqrt{23})^2(13\sqrt{11}+9\sqrt{23}),}{m = 253}
\InvRow{}{\sqrt2^{13} f(\sqrt{-273})^6}{}{m = 273}
\InvCont{}{(3+\sqrt{13})^3(1+\sqrt3)^3(\sqrt3+\sqrt7)^3(11\sqrt{13}+15\sqrt7),}{}
\InvRow{}{8 f_1(\sqrt{-280})^8}{(1+\sqrt5)^4(1+\sqrt2)^2(3+\sqrt7)^2}{m = 280}
\InvCont{}{(\sqrt5+\sqrt7)^2(\sqrt7+\sqrt8)^2(5\sqrt5+3\sqrt{14}),}{}
\InvRow{}{2^6 f_1(\sqrt{-312})^{24}}{(1+\sqrt3)^{18}(3+\sqrt{13})^6(\sqrt2+\sqrt3)^6}{m = 312}
\InvCont{}{(2\sqrt3+\sqrt{13})^6(3\sqrt3+\sqrt{26})^3(5+\sqrt{26})^2,}{}
\InvRow{}{\sqrt2^{15} f_1(\sqrt{-330})^6}{(1+\sqrt5)^6}{m = 330}
\InvCont{}{(\sqrt5+\sqrt6)^3(\sqrt{11}+\sqrt{15})^3(\sqrt{10}+\sqrt{11}),}{}
\InvRow{}{\sqrt2^{19} f(\sqrt{-345})^6}{(1+\sqrt5)^6}{m = 345}
\InvCont{}{(1+\sqrt3)^3(3\sqrt3+\sqrt{23})^3(15\sqrt5+7\sqrt{23}),}{}
\InvRow{}{2^{16} f(\sqrt{-357})^{12}}{}{m = 357
\Sic{3x957}}
\InvCont{}{(\sqrt3+\sqrt7)^{12}(3+\sqrt7)^6(\sqrt{17}+\sqrt{21})^3(11+\sqrt{119})^2,}{}
\InvRow{}{\sqrt2^{7} f(\sqrt{-385})^2}{}{m = 385}
\InvCont{}{(1+\sqrt5)^2(3+\sqrt{11})(\sqrt5+\sqrt7)(\sqrt7+\sqrt{11}),}{}\InvRow{\NFolio{3}{726}}{f_1(\sqrt{-408})^{24}}{(1+\sqrt3)^{12}(\sqrt2+\sqrt3)^{12}(1+\sqrt2)^6}{m = 408}
\InvCont{}{(7+\sqrt{51})^6(3\sqrt2+\sqrt{17})^4(5\sqrt2+\sqrt{51})^3,}{}
\InvRow{}{\sqrt2^{9} f_1(\sqrt{-462})^6}{(\sqrt3+\sqrt7)^3}{m = 462}
\InvCont{}{(\sqrt6+\sqrt7)^3(\sqrt7+\sqrt{11})^3(22\sqrt{22}+39\sqrt7),}{}
\InvRow{}{2^5 f_1(\sqrt{-520})^8}{(1+\sqrt5)^6(1+\sqrt2)^4(3+\sqrt{13})^2}{m = 520}
\InvCont{}{(3+\sqrt{10})^2(5+\sqrt{26})^2(57+5\sqrt{130}),
\Sic{3x958}}{}
\InvRow{}{2^4 f_1(\sqrt{-760})^8}{(1+\sqrt5)^6(3+\sqrt{10})^2(13+3\sqrt{19})^2}{m = 760
\Sic{3x959}}
\InvCont{}{(3\sqrt2+\sqrt{19})^2(2\sqrt5+\sqrt{19})^2(51\sqrt{10}+37\sqrt{19}),}{}
\InvRow{}{2^{12} f_1(\sqrt{-840})^{24}}{(\sqrt3+\sqrt5)^{12}(1+\sqrt2)^6}{m = 840}
\InvCont{}{(1+\sqrt3)^6(1+\sqrt5)^6(3+\sqrt7)^6(3+\sqrt{10})^6}{}
\InvCont{}{(\sqrt2+\sqrt3)^6(\sqrt5+\sqrt7)^6(\sqrt6+\sqrt7)^6}{}
\InvCont{}{(\sqrt{14}+\sqrt{15})^3(3\sqrt3+2\sqrt7)^2(5\sqrt5+3\sqrt{14})^2,}{}
\InvRow{}{2^{24} f_1(\sqrt{-1320})^{24}}{(1+\sqrt3)^{18}(1+\sqrt5)^{12}(1+\sqrt2)^6}{m = 1320}
\InvCont{}{(3+\sqrt{10})^6(3+\sqrt{11})^6(\sqrt3+\sqrt5)^6(\sqrt5+\sqrt6)^6}{}
\InvCont{}{(\sqrt{11}+\sqrt{15})^6(3\sqrt5+2\sqrt{11})^6(4\sqrt2+\sqrt{33})^6}{}
\InvCont{}{(3\sqrt6+\sqrt{55})^3(\sqrt{10}+\sqrt{11})^2,}{}
\InvRow{}{2^{31} f(\sqrt{-1365})^{12}}{(\sqrt3+\sqrt7)^{12}(1+\sqrt5)^6(3+\sqrt7)^6}{m = 1365}
\InvCont{}{(3+\sqrt{13})^6(\sqrt3+\sqrt5)^6(2\sqrt3+\sqrt{13})^6}{}
\InvCont{}{(\sqrt{35}+\sqrt{39})^3(3\sqrt7+\sqrt{65})^2,}{}
\InvRow{}{2^{21} f_1(\sqrt{-1848})^{24}}{(1+\sqrt3)^{12}(\sqrt2+\sqrt3)^{12}}{m = 1848}
\InvCont{}{(3+\sqrt7)^{12}(3+\sqrt{11})^6(\sqrt3+\sqrt7)^6(\sqrt6+\sqrt7)^6}{}
\InvCont{}{(\sqrt7+\sqrt{11})^6(2\sqrt2+\sqrt7)^6(7\sqrt2+3\sqrt{11})^6}{}
\InvCont{}{(5\sqrt3+\sqrt{77})^6(\sqrt{21}+\sqrt{22})^3(22\sqrt{22}+39\sqrt7)^2.}{}

\UnitStart{u-3-index}{3}{Index}{Volume III, Index}
\PlainHead{Index.}
\IndexNote{(The numbers indicate the pages. The definitions of the constants and functions that occur are given under the headwords Constant, Function, Modular function.)}
\IndexPages{\FolioSpan{3}{727}{731}\FolioTarget{3}{727}\FolioTarget{3}{728}\FolioTarget{3}{729}\FolioTarget{3}{730}\FolioTarget{3}{731}The entries are arranged by the English words. In the print they stand in the order of the German.}
\begin{IndexColumns}
\IndexLetter{A}
\IndexLine{0}{Abelian differentials \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{--- relations \Go{\Here-f-3-205}{205}\,ff.}
\IndexLine{0}{Abel's theorem \Go{\Here-f-3-44}{44}, \Go{\Here-f-3-671}{671}, \Go{\Here-f-3-694}{694}.}
\IndexLine{0}{Absolute norm residues \Go{\Here-f-3-394}{394}.}
\IndexLine{1}{--- norm of a functional \Go{\Here-f-3-644}{644}.}
\IndexLine{3}{---~---~--- prime functional \Go{\Here-f-3-653}{653}.}
\IndexLine{0}{Absolute of a rational functional \Go{\Here-f-3-641}{641}.}
\IndexLine{0}{Addition theorem of the elliptic integrals \Go{\Here-f-3-43}{43}\,ff.}
\IndexLine{1}{--- of $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-50}{50}, \Go{\Here-f-3-142}{142}\,ff.}
\IndexLine{1}{--- of the $\wp$-function \Go{\Here-f-3-162}{162}.}
\IndexLine{1}{--- of the $\vartheta$-functions \Go{\Here-f-3-76}{76}\,ff.}
\IndexLine{1}{--- of $\theta(v)$, $H(v)$ \Go{\Here-f-3-142}{142}.}
\IndexLine{0}{Algebraic representation of $\vartheta$ \Go{\Here-f-3-135}{135}\,ff.}
\IndexLine{2}{---~--- of the theta functions at zero \Go{\Here-f-3-135}{135}\,ff.}
\IndexLine{1}{--- functions \Go{\Here-f-3-624}{624}.}
\IndexLine{0}{Amplitude \Go{\Here-f-3-49}{49}.}
\IndexLine{0}{Argument of $\vartheta$ \Go{\Here-f-3-68}{68}.}
\IndexLine{0}{Arithmetic nature of the class function \Go{\Here-f-3-426}{426}\,ff.}
\IndexLine{0}{Associated functionals \Go{\Here-f-3-641}{641}.}
\IndexLetter{B}
\IndexLine{0}{Basis form \Go{\Here-f-3-356}{356}, \Go{\Here-f-3-651}{651}.}
\IndexLine{1}{--- of a prime functional \Go{\Here-f-3-653}{653}.}
\IndexLine{0}{Basis of a functional \Go{\Here-f-3-651}{651}.}
\IndexLine{1}{--- of a function field \Go{\Here-f-3-626}{626}.}
\IndexLine{1}{--- of an order \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Belonging, to a group \Go{\Here-f-3-178}{178}.}
\IndexLine{0}{Birational transformation \Go{\Here-f-3-660}{660}.}
\IndexLine{0}{Bisection of the elliptic functions \Go{\Here-f-3-200}{200}.}
\IndexLine{0}{Branch number \Go{\Here-f-3-669}{669}.}
\IndexLine{0}{Branch point \Go{\Here-f-3-669}{669}.}
\IndexLine{0}{Branch polygon \Go{\Here-f-3-669}{669}.}
\IndexLetter{C}
\IndexLine{0}{Cauchy \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Cayley's expansion of the modular functions \Go{\Here-f-3-548}{548}.}
\IndexLine{0}{Character of the $T$-function \Go{\Here-f-3-64}{64}.}
\IndexLine{1}{--- of an integral function \Go{\Here-f-3-53}{53}.}
\IndexLine{1}{--- of a quadratic form \Go{\Here-f-3-381}{381}.}
\IndexLine{0}{Characteristic of the $T$-function \Go{\Here-f-3-64}{64}.}
\IndexLine{0}{Class equation \Go{\Here-f-3-421}{421}.}
\IndexLine{0}{Class field \Go{\Here-f-3-422}{422}, \Go{\Here-f-3-607}{607}, \Go{\Here-f-3-620}{620}.}
\IndexLine{1}{--- and order field \Go{\Here-f-3-455}{455}.}
\IndexLine{0}{Class function \Go{\Here-f-3-421}{421}.}
\IndexLine{0}{Class invariants 420, Table VI.}
\IndexLine{1}{---, calculation \Go{\Here-f-3-457}{457} ff.}
\IndexLine{1}{--- of the same discriminant \Go{\Here-f-3-435}{435}.}
\IndexLine{0}{Class number \Go{\Here-f-3-405}{405} ff.}
\IndexLine{0}{Class number relations \Go{\Here-f-3-423}{423}.}
\IndexLine{0}{Classes of forms \Go{\Here-f-3-333}{333}.}
\IndexLine{0}{Collineations \Go{\Here-f-3-97}{97}.}
\IndexLine{0}{Complement of the modulus \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Complementary fundamental divisors \Go{\Here-f-3-382}{382}.}
\IndexLine{0}{Complementary modulus \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Complex multiplication \Go{\Here-f-3-414}{414} ff.}
\IndexLine{2}{---~--- of the Jacobi elliptic functions \Go{\Here-f-3-583}{583}.}
\IndexLine{2}{---~--- of $\wp(u)$ \Go{\Here-f-3-566}{566}.}
\IndexLine{0}{Composition of the forms \Go{\Here-f-3-335}{335}.}
\IndexLine{3}{---~---~--- in the orders \Go{\Here-f-3-369}{369} ff.}
\IndexLine{2}{---~--- classes \Go{\Here-f-3-370}{370}.}
\IndexLine{2}{---~--- orders \Go{\Here-f-3-373}{373} ff.}
\IndexLine{2}{---~--- quadratic forms \Go{\Here-f-3-428}{428} ff.}
\IndexLine{0}{Composition of the transformations \Go{\Here-f-3-95}{95} ff.}
\IndexLine{0}{Concordant forms \Go{\Here-f-3-428}{428}.}
\IndexLine{0}{Congruence group \Go{\Here-f-3-178}{178}, \Go{\Here-f-3-598}{598}.}
\IndexLine{0}{Congruence moduli \Go{\Here-f-3-178}{178}.}
\IndexLine{0}{Congruence (with respect to $\omega_1$, $\omega_2$) \Go{\Here-f-3-57}{57}.}
\IndexLine{0}{Constant $e_1$, $e_2$, $e_3$ \Go{\Here-f-3-151}{151}.}
\IndexLine{1}{--- $\eta_1$, $\eta_2$ \Go{\Here-f-3-118}{118}, \Go{\Here-f-3-161}{161}.}
\IndexLine{1}{--- $\varkappa$ \Go{\Here-f-3-9}{9}, \Go{\Here-f-3-137}{137}.}
\IndexLine{1}{--- $K$, $K'$ \Go{\Here-f-3-139}{139} ff., \Go{\Here-f-3-168}{168} ff.}
\IndexLine{1}{--- $q$ \Go{\Here-f-3-83}{83}.}
\IndexLine{0}{Coprime numbers \Go{\Here-f-3-358}{358}.}
\IndexLine{0}{Covariants of $f_4(x)$ \Go{\Here-f-3-16}{16}.}
\IndexLine{0}{Cross ratio \Go{\Here-f-3-6}{6}.}
\IndexLine{0}{Curves, elliptic \Go{\Here-f-3-19}{19}.}
\IndexLine{1}{---, rational \Go{\Here-f-3-19}{19}.}
\IndexLetter{D}
\IndexLine{0}{Decomposition of substitutions \Go{\Here-f-3-99}{99}\,ff.}
\IndexLine{0}{Degree of an algebraic function field \Go{\Here-f-3-625}{625}.}
\IndexLine{0}{Derivatives of $\vartheta$ \Go{\Here-f-3-81}{81}\,ff.}
\IndexLine{0}{Derived ideals \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Differential equation for $K$ \Go{\Here-f-3-168}{168}.}
\IndexLine{0}{Differential quotients \Go{\Here-f-3-679}{679}.}
\IndexLine{1}{--- of the first kind \Go{\Here-f-3-691}{691}.}
\IndexLine{1}{---, representation by polygon quotients \Go{\Here-f-3-683}{683}.}
\IndexLine{0}{Differentials \Go{\Here-f-3-681}{681}, \Go{\Here-f-3-688}{688}.}
\IndexLine{1}{---, Abelian \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{---, proper \Go{\Here-f-3-689}{689}.}
\IndexLine{1}{---, elliptic \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- of the first kind \Go{\Here-f-3-690}{690}.}
\IndexLine{1}{--- of the second and third kind \Go{\Here-f-3-690}{690}, \Go{\Here-f-3-699}{699}.}
\IndexLine{0}{Dimensions of a family of polygons \Go{\Here-f-3-675}{675}.}
\IndexLine{0}{Dirichlet limit formula \Go{\Here-f-3-404}{404}.}
\IndexLine{1}{--- sums \Go{\Here-f-3-602}{602}.}
\IndexLine{0}{Discriminant \Go{\Here-f-3-321}{321}\,ff.}
\IndexLine{1}{--- of the invariant equation \Go{\Here-f-3-431}{431}\,ff.}
\IndexLine{1}{--- of the quadratic field \Go{\Here-f-3-339}{339}.}
\IndexLine{1}{--- of an order \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Discriminant form, numbers of \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Discriminant in the algebraic function field \Go{\Here-f-3-631}{631}.}
\IndexLine{0}{Divisibility of the functionals \Go{\Here-f-3-644}{644}.}
\IndexLine{0}{Division equation \Go{\Here-f-3-202}{202}.}
\IndexLine{1}{---, general, proper \Go{\Here-f-3-216}{216}.}
\IndexLine{1}{---, reduced to transformation equations \Go{\Here-f-3-217}{217} ff.}
\IndexLine{1}{---, its group \Go{\Here-f-3-208}{208} ff.}
\IndexLine{0}{Division field \Go{\Here-f-3-573}{573}, \Go{\Here-f-3-592}{592}, \Go{\Here-f-3-620}{620}.}
\IndexLine{1}{--- and class field \Go{\Here-f-3-620}{620}.}
\IndexLine{0}{Division of the elliptic functions \Go{\Here-f-3-200}{200}.}
\IndexLine{4}{---~---~---~--- with singular modulus \Go{\Here-f-3-588}{588}.}
\IndexLine{2}{---~--- periods \Go{\Here-f-3-204}{204}.}
\IndexLine{0}{Divisor of an improper polygon class \Go{\Here-f-3-674}{674}.}
\IndexLine{1}{--- of an ideal \Go{\Here-f-3-353}{353}.}
\IndexLine{1}{---, greatest common, of functionals \Go{\Here-f-3-645}{645}.}
\IndexLine{0}{Double points \Go{\Here-f-3-687}{687}.}
\IndexLine{0}{Doubly periodic functions \Go{\Here-f-3-57}{57}.}
\IndexLine{3}{---~---~--- of the second kind \Go{\Here-f-3-59}{59}.}
\IndexLetter{E}
\IndexLine{0}{Elliptic differentials \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- differential equations \Go{\Here-f-3-139}{139}, \Go{\Here-f-3-166}{166}.}
\IndexLine{1}{--- functions of Jacobi \Go{\Here-f-3-137}{137}\,ff.}
\IndexLine{1}{--- integrals \Go{\Here-f-3-3}{3}.}
\IndexLine{1}{--- curves \Go{\Here-f-3-19}{19}, \Go{\Here-f-3-23}{23}.}
\IndexLine{0}{Equivalence, ordinary, strict \Go{\Here-f-3-366}{366}.}
\IndexLine{1}{--- in orders \Go{\Here-f-3-361}{361}\,ff.}
\IndexLine{1}{--- of forms \Go{\Here-f-3-331}{331}.}
\IndexLine{3}{---~---~--- in the quadratic field \Go{\Here-f-3-347}{347}\,ff.}
\IndexLine{0}{Euler \Go{\Here-f-3-17}{17}.}
\IndexLine{0}{Expansion of $\log \eta(\omega)$ \Go{\Here-f-3-559}{559}.}
\IndexLine{0}{Exponent of an integral function \Go{\Here-f-3-677}{677}.}
\IndexLetter{F}
\IndexLine{0}{Families of polygons \Go{\Here-f-3-672}{672}.}
\IndexLine{0}{Family of polygons of the first kind \Go{\Here-f-3-672}{672}.}
\IndexLine{0}{Field discriminant \Go{\Here-f-3-637}{637}.}
\IndexLine{0}{Field of algebraic functions \Go{\Here-f-3-625}{625}.}
\IndexLine{0}{Forms for an ideal basis \Go{\Here-f-3-332}{332}.}
\IndexLine{0}{Forms in agreement \Go{\Here-f-3-428}{428}.}
\IndexLine{0}{Fractional functions \Go{\Here-f-3-658}{658}.}
\IndexLine{0}{Function $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-49}{49}.}
\IndexLine{1}{--- $E(v)$ \Go{\Here-f-3-154}{154}\,ff.}
\IndexLine{1}{--- $H(u)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- $\wp(u)$ \Go{\Here-f-3-150}{150}.}
\IndexLine{1}{--- $\Pi(u,v)$ \Go{\Here-f-3-157}{157}.}
\IndexLine{1}{--- $\sigma(u)$ \Go{\Here-f-3-116}{116}.}
\IndexLine{1}{--- $T$ \Go{\Here-f-3-61}{61}.}
\IndexLine{1}{--- $\theta(u)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- $Z(v)$ \Go{\Here-f-3-154}{154}\,ff.}
\IndexLine{1}{--- $\zeta(u)$ \Go{\Here-f-3-161}{161}.}
\IndexLine{0}{Functionals \Go{\Here-f-3-363}{363}.}
\IndexLine{1}{--- in the field $\overline{\Omega}$ \Go{\Here-f-3-642}{642}.}
\IndexLine{1}{---, rational \Go{\Here-f-3-639}{639}.}
\IndexLine{0}{Fundamental discriminant \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Fundamental discriminant associated with a discriminant \Go{\Here-f-3-321}{321}.}
\IndexLine{0}{Fundamental divisor of a discriminant \Go{\Here-f-3-380}{380}.}
\IndexLine{0}{Fundamental number \Go{\Here-f-3-339}{339}.}
\IndexLine{0}{Fundamental theorem for $\theta$-functions \Go{\Here-f-3-69}{69}.}
\IndexLine{0}{Fundamental units \Go{\Here-f-3-398}{398}\,ff.}
\IndexLetter{G}
\IndexLine{0}{Galois group of the division equation \Go{\Here-f-3-208}{208}.}
\IndexLine{3}{---~---~--- transformation equation \Go{\Here-f-3-284}{284}\,ff., \Go{\Here-f-3-305}{305}\,ff.}
\IndexLine{0}{Gauss sums \Go{\Here-f-3-328}{328}.}
\IndexLine{1}{--- transformation \Go{\Here-f-3-105}{105}\,ff., \Go{\Here-f-3-146}{146}.}
\IndexLine{0}{Genera of classes of forms \Go{\Here-f-3-382}{382}.}
\IndexLine{1}{--- of ideal classes \Go{\Here-f-3-388}{388}, \Go{\Here-f-3-395}{395}\,ff.}
\IndexLine{0}{General division equation \Go{\Here-f-3-216}{216}.}
\IndexLine{0}{Genus of the field \Go{\Here-f-3-685}{685}.}
\IndexLine{0}{Group of the ideal classes \Go{\Here-f-3-598}{598}.}
\IndexLine{1}{--- of collineations \Go{\Here-f-3-98}{98}.}
\IndexLine{1}{--- of the division equation \Go{\Here-f-3-208}{208}\,ff.}
\IndexLine{1}{--- of the division field \Go{\Here-f-3-576}{576}.}
\IndexLine{1}{--- of the transformation equations \Go{\Here-f-3-284}{284}\,ff., \Go{\Here-f-3-305}{305}\,ff.}
\IndexLine{0}{Gudermann notation for the elliptic functions \Go{\Here-f-3-49}{49}.}
\IndexLetter{H}
\IndexLine{0}{Hermite \Go{\Here-f-3-16}{16}.}
\IndexLine{0}{Hermite's transformation \Go{\Here-f-3-17}{17}.}
\IndexLine{0}{Holomorphic functions \Go{\Here-f-3-648}{648}.}
\IndexLine{0}{Homogeneous variables \Go{\Here-f-3-4}{4}.}
\IndexLine{1}{--- Weierstrass functions \Go{\Here-f-3-564}{564}.}
\IndexLetter{I}
\IndexLine{0}{Ideal classes \Go{\Here-f-3-333}{333}.}
\IndexLine{1}{--- according to the orders \Go{\Here-f-3-362}{362}\,ff.}
\IndexLine{0}{Ideal division function \Go{\Here-f-3-592}{592}.}
\IndexLine{0}{Ideal groups \Go{\Here-f-3-596}{596}.}
\IndexLine{0}{Improper equivalence \Go{\Here-f-3-331}{331}.}
\IndexLine{1}{--- discriminants \Go{\Here-f-3-321}{321}.}
\IndexLine{1}{--- polygon classes \Go{\Here-f-3-674}{674}.}
\IndexLine{0}{Index \Go{\Here-f-3-430}{430}.}
\IndexLine{1}{--- of a group divisor \Go{\Here-f-3-597}{597}.}
\IndexLine{0}{Integral functionals in $\overline{\Omega}$ \Go{\Here-f-3-643}{643}.}
\IndexLine{1}{--- functions \Go{\Here-f-3-55}{55}, \Go{\Here-f-3-635}{635}.}
\IndexLine{1}{--- rational functionals \Go{\Here-f-3-641}{641}.}
\IndexLine{0}{Integrals of the first, second, third kind \Go{\Here-f-3-39}{39}, \Go{\Here-f-3-43}{43}, \Go{\Here-f-3-154}{154}, \Go{\Here-f-3-690}{690}, \Go{\Here-f-3-699}{699}.}
\IndexLine{1}{---, elliptic \Go{\Here-f-3-3}{3}.}
\IndexLine{0}{Interchange of argument and parameter \Go{\Here-f-3-157}{157}.}
\IndexLine{0}{Invariant equation \Go{\Here-f-3-237}{237}\,ff.}
\IndexLine{0}{Invariants, of the elliptic functions \Go{\Here-f-3-13}{13}, \Go{\Here-f-3-15}{15}.}
\IndexLine{1}{--- of the $f_4(x)$ \Go{\Here-f-3-15}{15}, \Go{\Here-f-3-152}{152}.}
\IndexLine{0}{Inverse substitution \Go{\Here-f-3-98}{98}.}
\IndexLine{0}{Irreducibility of the class equation \Go{\Here-f-3-442}{442}, \Go{\Here-f-3-619}{619}.}
\IndexLine{1}{--- of the class field \Go{\Here-f-3-608}{608}.}
\IndexLine{0}{Isolated polygons \Go{\Here-f-3-672}{672}.}
\IndexLine{0}{Isolation conditions \Go{\Here-f-3-401}{401}.}
\IndexLetter{J}
\IndexLine{0}{Jacobi notation of the elliptic functions \Go{\Here-f-3-49}{49}.}
\IndexLine{1}{--- functions $\theta(v)$, $H(v)$ \Go{\Here-f-3-141}{141}.}
\IndexLine{1}{--- modular equations \Go{\Here-f-3-273}{273} ff.}
\IndexLine{1}{--- $\vartheta$-formulas \Go{\Here-f-3-80}{80}.}
\IndexLine{1}{--- transformation \Go{\Here-f-3-30}{30}.}
\IndexLine{1}{--- transcendents \Go{\Here-f-3-153}{153}, \Go{\Here-f-3-157}{157}.}
\IndexLetter{K}
\IndexLine{0}{Kind of the integrals \Go{\Here-f-3-39}{39}.}
\IndexLine{1}{--- of points \Go{\Here-f-3-39}{39}.}
\IndexLine{0}{Kronecker limit formula \Go{\Here-f-3-526}{526} f.}
\IndexLine{1}{--- class number relation \Go{\Here-f-3-423}{423}.}
\IndexLetter{L}
\IndexLine{0}{Landen transformation \Go{\Here-f-3-105}{105} ff., \Go{\Here-f-3-146}{146}.}
\IndexLine{0}{Lattice points \Go{\Here-f-3-402}{402}.}
\IndexLine{0}{Law of reciprocity of quadratic residues \Go{\Here-f-3-345}{345}.}
\IndexLine{0}{Legendre \Go{\Here-f-3-9}{9}.}
\IndexLine{0}{Legendre relation 156 (161, 118).}
\IndexLine{0}{Legendre symbol \Go{\Here-f-3-322}{322}, \Go{\Here-f-3-385}{385} ff.}
\IndexLine{2}{---~---, extended \Go{\Here-f-3-323}{323}.}
\IndexLine{0}{Linear dependence \Go{\Here-f-3-70}{70}.}
\IndexLine{0}{Linear dependence of the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-114}{114}.}
\IndexLine{2}{---~--- of the $\vartheta$-functions \Go{\Here-f-3-103}{103}.}
\IndexLine{1}{--- fundamental transformations \Go{\Here-f-3-101}{101}.}
\IndexLine{1}{--- substitution \Go{\Here-f-3-6}{6}, \Go{\Here-f-3-8}{8}.}
\IndexLine{1}{--- transformation \Go{\Here-f-3-5}{5}, \Go{\Here-f-3-8}{8}, \Go{\Here-f-3-98}{98}.}
\IndexLine{2}{---~--- of $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-147}{147} ff.}
\IndexLine{3}{---~---~--- $\eta(\omega)$ \Go{\Here-f-3-124}{124}.}
\IndexLine{2}{---~--- of the functions $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-114}{114}, \Go{\Here-f-3-132}{132}.}
\IndexLine{2}{---~--- of $\sigma$ \Go{\Here-f-3-118}{118}.}
\IndexLine{2}{---~--- of the $\vartheta$-functions \Go{\Here-f-3-103}{103} ff., \Go{\Here-f-3-130}{130}.}
\IndexLine{0}{Linear forms, primes in the \Go{\Here-f-3-613}{613}.}
\IndexLetter{M}
\IndexLine{0}{Mapping, one-to-one \Go{\Here-f-3-6}{6}.}
\IndexLine{0}{Minimal basis in the function field \Go{\Here-f-3-637}{637}.}
\IndexLine{0}{Modular correspondences \Go{\Here-f-3-280}{280} ff.}
\IndexLine{0}{Modular equation \Go{\Here-f-3-36}{36}, \Go{\Here-f-3-226}{226}.}
\IndexLine{1}{--- in irrational form \Go{\Here-f-3-269}{269} ff.}
\IndexLine{1}{---, Jacobi \Go{\Here-f-3-273}{273} ff.}
\IndexLine{0}{Modular functions \Go{\Here-f-3-177}{177}.}
\IndexLine{1}{---, $\eta(\omega)$ \Go{\Here-f-3-85}{85}, \Go{\Here-f-3-112}{112} ff.}
\IndexLine{1}{---, $f(\omega)$, $f_1(\omega)$, $f_2(\omega)$ \Go{\Here-f-3-85}{85} f., \Go{\Here-f-3-112}{112} ff.}
\IndexLine{1}{---, $\gamma_2(\omega)$, $\gamma_3(\omega)$ \Go{\Here-f-3-179}{179}.}
\IndexLine{1}{---, $j(\omega)$ \Go{\Here-f-3-153}{153}, \Go{\Here-f-3-174}{174} ff.}
\IndexLine{0}{Modulus of the elliptic integrals \Go{\Here-f-3-9}{9}.}
\IndexLine{4}{---~---~---~--- represented by theta functions at zero \Go{\Here-f-3-137}{137}.}
\IndexLine{2}{---~--- congruence group \Go{\Here-f-3-598}{598}.}
\IndexLine{2}{---~--- $\vartheta$-function \Go{\Here-f-3-68}{68}.}
\IndexLine{0}{Monodromy group of the division equation \Go{\Here-f-3-212}{212} ff.}
\IndexLine{0}{Multiplication of the elliptic functions \Go{\Here-f-3-190}{190} ff., \Go{\Here-f-3-576}{576}.}
\IndexLine{1}{--- of the elliptic differential by 2: \Go{\Here-f-3-18}{18}.}
\IndexLine{1}{--- of $\wp(u)$ \Go{\Here-f-3-196}{196} ff.}
\IndexLine{1}{--- in transformations \Go{\Here-f-3-97}{97}.}
\IndexLine{0}{Multiplier equation \Go{\Here-f-3-37}{37}, \Go{\Here-f-3-226}{226}.}
\IndexLine{1}{--- of the first level \Go{\Here-f-3-249}{249} ff.}
\IndexLine{0}{Multiplier of a transformation \Go{\Here-f-3-31}{31}.}
\IndexLetter{N}
\IndexLine{0}{Norm residue groups \Go{\Here-f-3-389}{389} ff.}
\IndexLine{0}{Norm residues \Go{\Here-f-3-389}{389}.}
\IndexLine{1}{--- of the prime powers \Go{\Here-f-3-390}{390} ff.}
\IndexLine{0}{Normal bases \Go{\Here-f-3-676}{676}.}
\IndexLine{0}{Normal form of the elliptic differential \Go{\Here-f-3-9}{9}.}
\IndexLine{1}{---, Legendre \Go{\Here-f-3-13}{13}.}
\IndexLine{1}{---, Weierstrass \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Normal integrals of the three kinds \Go{\Here-f-3-43}{43}.}
\IndexLine{0}{Norms in the algebraic function field \Go{\Here-f-3-627}{627}.}
\IndexLine{0}{Number groups \Go{\Here-f-3-358}{358}, \Go{\Here-f-3-596}{596}.}
\IndexLine{0}{Number of the genera \Go{\Here-f-3-409}{409}.}
\IndexLine{0}{Number rings \Go{\Here-f-3-351}{351}.}
\IndexLetter{O}
\IndexLine{0}{Opposite forms \Go{\Here-f-3-372}{372}.}
\IndexLine{0}{Order field \Go{\Here-f-3-455}{455}.}
\IndexLine{0}{Order group \Go{\Here-f-3-358}{358}.}
\IndexLine{0}{Order numbers \Go{\Here-f-3-666}{666}.}
\IndexLine{0}{Order of the doubly periodic functions \Go{\Here-f-3-58}{58}.}
\IndexLine{2}{---~--- zero points \Go{\Here-f-3-54}{54}.}
\IndexLine{2}{---~--- $T$-function \Go{\Here-f-3-61}{61}, \Go{\Here-f-3-67}{67}.}
\IndexLine{2}{---~--- points of discontinuity \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Orders in the quadratic field \Go{\Here-f-3-351}{351}.}
\IndexLetter{P}
\IndexLine{0}{Parallel forms \Go{\Here-f-3-361}{361}, \Go{\Here-f-3-377}{377}.}
\IndexLine{0}{Partial differential equation for $\vartheta$ \Go{\Here-f-3-71}{71}.}
\IndexLine{0}{Period division \Go{\Here-f-3-204}{204}.}
\IndexLine{0}{Period parallelogram \Go{\Here-f-3-56}{56}.}
\IndexLine{0}{Periodicity factor \Go{\Here-f-3-61}{61}.}
\IndexLine{0}{Periodicity, general \Go{\Here-f-3-56}{56}.}
\IndexLine{1}{--- of $\cn$, $\dn$, $\sn$ \Go{\Here-f-3-51}{51}.}
\IndexLine{0}{Point in the algebraic field \Go{\Here-f-3-661}{661}.}
\IndexLine{0}{Points of discontinuity \Go{\Here-f-3-53}{53}.}
\IndexLine{0}{Points of the 1st, 2nd, 3rd kind \Go{\Here-f-3-39}{39}.}
\IndexLine{0}{Poles of $\wp(\mu,u)$ \Go{\Here-f-3-568}{568}.}
\IndexLine{0}{Polygon class \Go{\Here-f-3-671}{671}.}
\IndexLine{0}{Polygon quotients \Go{\Here-f-3-671}{671}.}
\IndexLine{0}{Polygons in algebraic fields \Go{\Here-f-3-667}{667}.}
\IndexLine{0}{Positive ideal bases \Go{\Here-f-3-331}{331}.}
\IndexLine{0}{Power sums \Go{\Here-f-3-632}{632}.}
\IndexLine{0}{Primary ideals \Go{\Here-f-3-353}{353}.}
\IndexLine{0}{Prime discriminants \Go{\Here-f-3-322}{322}.}
\IndexLine{0}{Prime functionals \Go{\Here-f-3-646}{646}.}
\IndexLine{0}{Prime ideals of the first degree in the division field \Go{\Here-f-3-594}{594}.}
\IndexLine{1}{--- in the classes \Go{\Here-f-3-611}{611}.}
\IndexLine{0}{Principal characteristics \Go{\Here-f-3-72}{72}.}
\IndexLine{0}{Principal order \Go{\Here-f-3-351}{351}.}
\IndexLine{0}{Principal transformations \Go{\Here-f-3-100}{100}.}
\IndexLine{1}{--- of the 2nd order \Go{\Here-f-3-105}{105}.}
\IndexLine{1}{--- of odd order \Go{\Here-f-3-110}{110}\,ff.}
\IndexLine{0}{Principal $\vartheta$-functions \Go{\Here-f-3-72}{72}.}
\IndexLine{0}{Product representation of the $\vartheta$-functions \Go{\Here-f-3-83}{83} ff.}
\IndexLine{0}{Proper representability \Go{\Here-f-3-366}{366}.}
\IndexLine{1}{--- division equation \Go{\Here-f-3-216}{216}.}
\IndexLine{1}{--- transformation \Go{\Here-f-3-103}{103}.}
\IndexLetter{Q}
\IndexLine{0}{Quadratic class equations \Go{\Here-f-3-546}{546}.}
\IndexLine{1}{--- fields \Go{\Here-f-3-338}{338} ff.}
\IndexLine{1}{--- substitutions \Go{\Here-f-3-13}{13}.}
\IndexLetter{R}
\IndexLine{0}{Rational integrals \Go{\Here-f-3-4}{4}.}
\IndexLine{0}{Related $T$-functions \Go{\Here-f-3-65}{65}.}
\IndexLine{1}{--- $\theta$-functions \Go{\Here-f-3-70}{70}.}
\IndexLine{0}{Representation of numbers by quadratic forms \Go{\Here-f-3-376}{376}\,ff.}
\IndexLine{0}{Residue sum \Go{\Here-f-3-703}{703}.}
\IndexLine{0}{Residues \Go{\Here-f-3-54}{54}, \Go{\Here-f-3-702}{702} ff.}
\IndexLine{0}{Resolvents for the 5th degree of transformation \Go{\Here-f-3-309}{309} ff.}
\IndexLine{0}{Riemann-Roch theorem \Go{\Here-f-3-695}{695}.}
\IndexLine{0}{Riemann surface \Go{\Here-f-3-666}{666}.}
\IndexLine{0}{Roots of the transformation equation \Go{\Here-f-3-231}{231}.}
\IndexLetter{S}
\IndexLine{0}{Schlaefli modular equations \Go{\Here-f-3-256}{256} ff.}
\IndexLine{2}{---~--- for prime degree \Go{\Here-f-3-265}{265} ff.}
\IndexLine{2}{---~--- for composite degree \Go{\Here-f-3-274}{274} ff.}
\IndexLine{0}{Series convergence \Go{\Here-f-3-553}{553}.}
\IndexLine{0}{Series expansion of the elliptic functions, Table IV, \Go{\Here-f-3-162}{162} ff.}
\IndexLine{2}{---~--- transcendents of the 2nd kind, Table V.}
\IndexLine{2}{---~--- $\wp$-function \Go{\Here-f-3-185}{185} ff.}
\IndexLine{2}{---~--- $\sigma$-functions \Go{\Here-f-3-182}{182} ff., \Go{\Here-f-3-186}{186}.}
\IndexLine{2}{---~--- $\vartheta$-quotients, Table I, II, III.}
\IndexLine{0}{Series representation of the $\vartheta$-functions \Go{\Here-f-3-86}{86} ff.}
\IndexLine{0}{Sigma-functions \Go{\Here-f-3-116}{116}.}
\IndexLine{2}{---~--- represented by $\vartheta$ \Go{\Here-f-3-122}{122} ff.}
\IndexLine{0}{Sigma functions at zero \Go{\Here-f-3-119}{119} ff.}
\IndexLine{0}{Singular moduli \Go{\Here-f-3-419}{419}.}
\IndexLine{1}{--- periods \Go{\Here-f-3-413}{413} ff.}
\IndexLine{1}{--- values of the modular functions \Go{\Here-f-3-419}{419}.}
\IndexLine{2}{---~--- of $j(\omega)$ \Go{\Here-f-3-418}{418}.}
\IndexLine{0}{Space curve of the fourth order \Go{\Here-f-3-23}{23}.}
\IndexLine{0}{Splitting of the class equation \Go{\Here-f-3-616}{616}.}
\IndexLine{0}{Substitutions, integral \Go{\Here-f-3-6}{6}.}
\IndexLine{1}{---, Hermite \Go{\Here-f-3-17}{17}.}
\IndexLine{1}{---, linear \Go{\Here-f-3-6}{6}, \Go{\Here-f-3-8}{8}.}
\IndexLine{1}{---, quadratic \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Symbol of Legendre \Go{\Here-f-3-322}{322}.}
\IndexLine{3}{---~---~---, extended \Go{\Here-f-3-323}{323}.}
\IndexLine{0}{Symbolic multiplication of fundamental divisors \Go{\Here-f-3-380}{380} ff.}
\IndexLine{0}{System of roots, complete \Go{\Here-f-3-533}{533}.}
\IndexLetter{T}
\IndexLine{0}{Taylor's expansion \Go{\Here-f-3-660}{660}.}
\IndexLine{0}{Theorem of Cauchy \Go{\Here-f-3-54}{54}.}
\IndexLine{0}{Theta function \Go{\Here-f-3-68}{68} ff.}
\IndexLine{0}{Theta functions at zero \Go{\Here-f-3-85}{85}.}
\IndexLine{0}{Theta quotients \Go{\Here-f-3-88}{88} ff.}
\IndexLine{0}{Traces in the algebraic function field \Go{\Here-f-3-627}{627}.}
\IndexLine{0}{Transformation degree \Go{\Here-f-3-94}{94}, \Go{\Here-f-3-234}{234}.}
\IndexLine{0}{Transformation equation \Go{\Here-f-3-221}{221}.}
\IndexLine{1}{---, formation of \Go{\Here-f-3-225}{225} ff.}
\IndexLine{1}{--- of the first level \Go{\Here-f-3-246}{246}.}
\IndexLine{1}{--- for $\gamma_2$ and $\gamma_3$ \Go{\Here-f-3-247}{247} ff.}
\IndexLine{0}{Transformation number \Go{\Here-f-3-94}{94}, \Go{\Here-f-3-234}{234}.}
\IndexLine{0}{Transformation of differentials \Go{\Here-f-3-5}{5}.}
\IndexLine{1}{---, Gauss \Go{\Here-f-3-33}{33}.}
\IndexLine{1}{---, Hermite \Go{\Here-f-3-17}{17}.}
\IndexLine{1}{---, Jacobi \Go{\Here-f-3-32}{32}.}
\IndexLine{1}{---, Landen \Go{\Here-f-3-34}{34}.}
\IndexLine{1}{--- of the 2nd degree \Go{\Here-f-3-32}{32}.}
\IndexLine{1}{--- of the 3rd degree \Go{\Here-f-3-35}{35}.}
\IndexLine{1}{--- of the $T$-functions \Go{\Here-f-3-94}{94}.}
\IndexLetter{U}
\IndexLine{0}{Unit functions \Go{\Here-f-3-55}{55}.}
\IndexLine{0}{Units in the division field \Go{\Here-f-3-589}{589}.}
\IndexLine{1}{---, functional \Go{\Here-f-3-644}{644}.}
\IndexLetter{W}
\IndexLine{0}{Weierstrass \Go{\Here-f-3-13}{13}.}
\IndexLine{0}{Weierstrass prime factors \Go{\Here-f-3-56}{56}.}
\IndexLine{1}{--- $\wp$-function \Go{\Here-f-3-150}{150}.}
\IndexLine{1}{--- $\sigma$-functions \Go{\Here-f-3-116}{116}.}
\IndexLine{1}{--- transcendents of the 2nd and 3rd kind \Go{\Here-f-3-160}{160} ff.}
\end{IndexColumns}

\UnitStart{u-3-corr}{3}{Corrections}{Volume III, Corrections}
\begingroup\Corrections
\NextFolio{3}{732}
\CorrHead{Corrections to the first volume.}

\noindent (Smaller slips that readers will easily correct for themselves are not listed here.)

\Strich

\Errat{Page 185, line 4 from the top, read $(m-s)(n-s)+s$ instead of $(m-s)(n-s)$, after a few changes in the last lines of page 184 that are easy to see.}
\Errat{Page 186, formula (4), read $n\mu + m\nu$ instead of $n\nu + m\mu$.}
\Errat{Page 195, line 7 from the top, read two instead of three.}
\Errat{Page 198, line 13 from the top, read $U_1^2$ instead of $U_1$.}
\Errat{Page 215, line 7 from the bottom, read $\lambda : r^2$ instead of $\lambda r^2$.}
\Errat{Page 221, formulas (13) and (14), read $r^{-1}$ instead of $r$.}
\Errat{Page 246, line 6 from the bottom, delete $O_1$.}
\Errat{Page 320, formula 7, replace the second $\Phi(z)\theta(z)^2$ by $\Phi(x)\theta(x)^2$.}
\Errat{Page 339, line 4 from the bottom, read real instead of imaginary.}
\Errat{Page 445, line 19 from the top, read unsolvable instead of solvable.}
\Errat{Page 487, line 13 from the top, read $(\operatorname{mod}p)$ instead of $(\operatorname{mod}m)$.}
\Errat{Page 541, line 9 from the top, read $\mu$ instead of $m$.}
\Errat{Page 552, line 11 from the top, read $\psi'/\pi$ instead of $\psi/\pi$.}
\Errat{Page 657, line 7 from the bottom, after ``normal equation'' insert: with real roots.}
\CorrHead{Corrections to the second volume.}

\Errat{Pages 231, 232. When theorem 4 is applied here, it was overlooked that the invariants themselves belong to the domain of rationality, so that representing $J$ as a rational function of $\theta$ gives a mere identity ($J = J$). The passage from ``From this theorem'' at the foot of page 231 to ``is possible'' at the top of page 232 is therefore to be deleted.}
\Errat{Page 640, line 14 from the top, read $F'(\tau)$ instead of $F'(\tau')$.}
\Errat{Page 697, line 13 from the bottom: The argument that follows here must be changed in this way:}

\noindent Multiplying (13) by $g_s$ and summing gives:\Sic{3x961}
\[-n\varkappa \sum \delta_s g_s + \alpha u < \sum g_s \lambda_s < \varkappa \sum \delta_s g_s + \alpha u.\]

\NFolio{3}{733}If we set
\[n\varkappa\sum\delta_s|g_s| = g,\]
then all the more, since the sum of the absolute values is not smaller than the absolute value of the sum:
\Weq{}{14}{-g + \alpha u < \sum g_s\lambda_s < g + \alpha u.}
Now put
\[-g + \alpha u = a, \qquad g + \alpha u = a'\]
\[\Tight \alpha\delta = a' - a = 2g\]
and we get:
\Weq{}{15}{a < \sum g_s\lambda_s < a'.}
If we replace $u$ by $u' = u + \delta$, then $a$ becomes $a'$ (with the wording of the text it would not), and if we set $a'' = a' + \alpha\delta = g + \alpha u'$, and if $\lambda_s'$ depends on $u'$ just as $\lambda_s$ depends on $u$, then
\[a' < \sum g_s\lambda_s' < a''.\]
By going on in this way we determine a sequence of integers
\[\eta, \eta', \eta'', \eta''', \ldots\]
that satisfies the conditions that follow.

From here we can go on as in the text at the top of page 698. The text on p.~697 becomes right if the following four corrections are made:

\Errat{Page 697, line 13 from the bottom, read $nk\sum\delta_s|g_s|$ instead of $k\sum\delta_s\gamma_s$.}
\Errat{Page 697, line 11 from the bottom, read $-g$ instead of $-ng$.}
\Errat{Page 697, line 3 from the bottom, read $-g$ instead of $-ng$.}
\Errat{Page 697, line 1 from the bottom, read $2g$ instead of $(n+1)g$.}
\CorrHead{Corrections to the third volume.}

\Errat{Page \Go{\Here-f-3-28}{28}, formula (23), read $K^2$ instead of $K_2$.}
\Errat{Page \Go{\Here-f-3-124}{124}, system of formulas (8), read $u$ instead of $u_1$.}
\Errat{Page \Go{\Here-f-3-180}{180}, line 9 from the bottom, read $\alpha^2\beta\delta$ instead of $\alpha^2\beta\gamma$.}
\Errat{Page \Go{\Here-f-3-185}{185}, last line and page \Go{\Here-f-3-186}{186}, formula (6), (7), read $g_2^2$ instead of $g_3^2$.}
\Errat{Page \Go{\Here-f-3-333}{333}, line 8 from the top, read ``equivalent, if'' instead of ``equivalent. If''.}
\Errat{Page \Go{\Here-f-3-340}{340}, line 4 from the bottom, read $a_{22}$ instead of $a_{12}$.}
\Errat{Page \Go{\Here-f-3-394}{394}, line 18 from the top, b), delete $-5$.}
\Errat{Page \Go{\Here-f-3-525}{525}, formula (1), read $Ax^2$ instead of $Ax$.}
\par\endgroup

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Weber calls the number of elements of a group its \emph{Grad}, and uses the same word for an element and a permutation. In English this is the \emph{order}; \emph{degree} stands for equations, functions, forms and fields.\par\smallskip
\noindent Each entry links to an example in both texts, on the page of the print that is given below the term. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term or explains the concept. Where that work uses another word, it stands in parentheses. \emph{Today} marks the word now in use. In a few places the English word is not the one of our editions of other authors, because Weber uses two words side by side: \emph{Doppeltangente} is double tangent here and bitangent in Gordan, \emph{Wendepunkt} point of inflection here and inflexion there, \emph{Functionaldeterminante} functional determinant here and Jacobian there. \emph{Ganze algebraische Zahl} is integral algebraic number, as \emph{ganze Function} is integral function.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent #4\enspace\textcolor{Hairline}{/}\enspace #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{Abel'sche Gleichung}{Abelian equation}{Vol.~I, p.~534}{\Go{ref-20}{[20] Dickson, Introduction}, p.~73}
\TermRow{2}{absolute Norm}{absolute norm}{Vol.~II, p.~502}{\Go{ref-21}{[21] Milne, Numbers}, p.~69 (numerical norm)}
\TermRow{3}{abzählbare Menge}{countable set}{Vol.~II, p.~745}{\Go{ref-5}{[5] Milne, Fields}, p.~20 (countable)}
\TermRow{4}{Additionstheorem}{addition theorem}{Vol.~III, p.~43}{\Go{ref-30}{[30] Whittaker and Watson}, p.~440}
\TermRow{5}{Adjunction, adjungiren}{adjunction, adjoin}{Vol.~I, p.~451}{\Go{ref-12}{[12] Cajori}, p.~135}
\TermRow{6}{Affect}{affect}{Vol.~I, p.~480}{\Go{ref-14}{[14] Pierpont}, p.~211 (affectless equation); its degree is the index of the Galois group in the symmetric group}
\TermRow{7}{alternirende Function}{alternating function}{Vol.~I, p.~496}{\Go{ref-9}{[9] Netto, trans. Cole}, p.~13}
\TermRow{8}{äquivalente Zahlen}{equivalent numbers}{Vol.~I, p.~371}{\Go{ref-16}{[16] Mathews, Numbers}, p.~62 (equivalent forms)}
\TermRow{9}{Aronhold'sches Siebener-System}{Aronhold seven-system}{Vol.~II, p.~367}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~361 (Aronhold set)}
\TermRow{10}{associirte Zahlen}{associated numbers}{Vol.~I, p.~586}{\Go{ref-6}{[6] Reid}, p.~9 (associates)}
\TermRow{11}{Basis einer Abel'schen Gruppe}{basis of an Abelian group}{Vol.~II, p.~39}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~89 (base)}
\TermRow{12}{Bezoutiante}{Bezoutiant}{Vol.~I, p.~227}{\Go{ref-7}{[7] Salmon, Algebra}, p.~343}
\TermRow{13}{binäre, ternäre Form}{binary, ternary form}{Vol.~I, p.~58}{\Go{ref-8}{[8] Grace and Young}, p.~7}
\TermRow{14}{biquadratische Gleichung}{biquadratic equation}{Vol.~I, p.~119}{\Go{ref-11}{[11] Burnside and Panton}, p.~4; \emph{today} quartic equation}
\TermRow{15}{Cardanische Formel}{Cardano's formula}{Vol.~I, p.~118}{\Go{ref-12}{[12] Cajori}, p.~69 (Cardan's formula)}
\TermRow{16}{Charakteristik}{characteristic}{Vol.~I, p.~288}{\Go{ref-14}{[14] Pierpont}, pp.~206, 207; of a system of functions, after Kronecker}
\TermRow{17}{Classenzahl}{class number}{Vol.~II, p.~556}{\Go{ref-21}{[21] Milne, Numbers}, p.~10}
\TermRow{18}{Compositionsreihe}{composition series}{Vol.~II, p.~17}{\Go{ref-24}{[24] Burnside}, \S~89}
\TermRow{19}{Congruenzgruppe}{congruence group}{Vol.~II, p.~242}{\Go{ref-14}{[14] Pierpont}, p.~219}
\TermRow{20}{Congruenzkörper, endlicher Körper}{congruence field, finite field}{Vol.~II, p.~247}{\Go{ref-19}{[19] Dickson, Linear Groups}, p.~7 (Galois field); \emph{today} finite field}
\TermRow{21}{conjugirte Körper}{conjugate fields}{Vol.~I, p.~461}{\Go{ref-12}{[12] Cajori}, p.~143 (conjugate domains)}
\TermRow{22}{conjugirte Theiler}{conjugate divisors}{Vol.~I, p.~506}{\Go{ref-24}{[24] Burnside}, \S~24 (conjugate sub-groups); \emph{today} conjugate subgroups}
\TermRow{23}{Covariante}{covariant}{Vol.~I, p.~187}{\Go{ref-8}{[8] Grace and Young}, p.~8}
\TermRow{24}{cubische Resolvente}{cubic resolvent}{Vol.~I, p.~120}{\Go{ref-4}{[4] Dickson, Equations}, p.~38 (resolvent cubic)}
\TermRow{25}{cyklische Gleichung}{cyclic equation}{Vol.~I, p.~538}{\Go{ref-12}{[12] Cajori}, p.~187}
\TermRow{26}{Cyklus, cyklische Gruppe}{cycle, cyclic group}{Vol.~I, p.~476}{\Go{ref-12}{[12] Cajori}, p.~116}
\TermRow{27}{dichte Menge}{dense set}{Vol.~I, p.~4}{\Go{ref-2}{[2] Hobson}, p.~74 (everywhere dense)}
\TermRow{28}{Differential erster Gattung}{differential of the first kind}{Vol.~III, p.~690}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~26, p.~123}
\TermRow{29}{Differentialquotient}{differential quotient}{Vol.~III, p.~684}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~23, p.~113}
\TermRow{30}{Discriminante}{discriminant}{Vol.~I, p.~37}{\Go{ref-7}{[7] Salmon, Algebra}, p.~99}
\TermRow{31}{doppelt periodische Funktion}{doubly periodic function}{Vol.~III, p.~57}{\Go{ref-30}{[30] Whittaker and Watson}, p.~429}
\TermRow{32}{Doppeltangente}{double tangent}{Vol.~II, p.~327}{\Go{ref-25}{[25] Salmon, Curves}, p.~220 (bitangent); \emph{today} bitangent}
\TermRow{33}{eigentlich, uneigentlich äquivalent}{properly, improperly equivalent}{Vol.~III, p.~348}{\Go{ref-16}{[16] Mathews, Numbers}, p.~62}
\TermRow{34}{einfache Gruppe}{simple group}{Vol.~I, p.~511}{\Go{ref-12}{[12] Cajori}, p.~122}
\TermRow{35}{Einheit}{unit}{Vol.~II, p.~510}{\Go{ref-14}{[14] Pierpont}, p.~227}
\TermRow{36}{Einheit der Gruppe, Einheitsgruppe}{identity, identity group}{Vol.~II, p.~5}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~11 (identity); literally “unit”}
\TermRow{37}{Einheitswurzel}{root of unity}{Vol.~I, p.~114}{\Go{ref-4}{[4] Dickson, Equations}, p.~28}
\TermRow{38}{einhellige Formen}{concordant forms}{Vol.~III, p.~429}{\Go{ref-18}{[18] Dickson, History}, p.~69}
\TermRow{39}{einstufig isomorph}{simply isomorphic}{Vol.~II, p.~16}{\Go{ref-20}{[20] Dickson, Introduction}, p.~66; \emph{today} isomorphic}
\TermRow{40}{elliptisches Differential erster Gattung}{elliptic differential of the first kind}{Vol.~III, p.~21}{\Go{ref-28}{[28] Hancock}, p.~158 (integral of the first kind)}
\TermRow{41}{Endgleichung}{final equation}{Vol.~I, p.~157}{\Go{ref-7}{[7] Salmon, Algebra}, p.~67 (eliminant)}
\TermRow{42}{Exkludent}{excludent}{Vol.~III, p.~596}{\Go{ref-27}{[27] Conrad, History}, p.~9 (modulus); numbers and ideals not prime to it are left out}
\TermRow{43}{Exponentensystem}{system of exponents}{Vol.~II, p.~679}{\Go{ref-21}{[21] Milne, Numbers}, p.~85 (fundamental system of units); the exponents that express a unit through independent units}
\TermRow{44}{Formenproblem}{form problem}{Vol.~II, p.~175}{\Go{ref-13}{[13] Klein, trans. Morrice}, p.~69}
\TermRow{45}{Führer}{conductor}{Vol.~III, p.~351}{\Go{ref-33}{[33] Schertz}, p.~325}
\TermRow{46}{Functional}{functional}{Vol.~II, p.~500}{\Go{ref-14}{[14] Pierpont}, p.~227 (Functionale or form); a rational function of variables with coefficients in the field; it takes the place of the ideal}
\TermRow{47}{Functionaldeterminante}{functional determinant}{Vol.~I, p.~185}{\Go{ref-8}{[8] Grace and Young}, p.~77 (Jacobian); \emph{today} Jacobian}
\TermRow{48}{Galois'sche Gruppe}{Galois group}{Vol.~I, p.~477}{\Go{ref-12}{[12] Cajori}, p.~164}
\TermRow{49}{Galois'sche Resolvente}{Galois resolvent}{Vol.~I, p.~467}{\Go{ref-12}{[12] Cajori}, p.~155}
\TermRow{50}{ganze algebraische Zahl}{integral algebraic number}{Vol.~II, p.~490}{\Go{ref-21}{[21] Milne, Numbers}, p.~7 (algebraic integer); \emph{today} algebraic integer}
\TermRow{51}{ganze Function}{integral function}{Vol.~I, p.~23}{\Go{ref-4}{[4] Dickson, Equations}, p.~3 (rational integral function); \emph{today} polynomial}
\TermRow{52}{Gauss'sche Summen}{Gauss sums}{Vol.~I, p.~575}{\Go{ref-16}{[16] Mathews, Numbers}, p.~203 (Gauss's summations)}
\TermRow{53}{Geschlecht der Formen}{genus of the forms}{Vol.~III, p.~382}{\Go{ref-18}{[18] Dickson, History}, p.~87}
\TermRow{54}{Geschlecht des Körpers}{genus of the field}{Vol.~III, p.~685}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~24, p.~118}
\TermRow{55}{Grad einer Gruppe}{order of a group}{Vol.~II, p.~4}{\Go{ref-24}{[24] Burnside}, \S~15 (order); literally “degree”}
\TermRow{56}{Grad eines Elementes}{order of an element}{Vol.~II, p.~10}{\Go{ref-24}{[24] Burnside}, \S~15 (order of the operation); literally “degree”}
\TermRow{57}{Grundform}{fundamental form}{Vol.~II, p.~207}{\Go{ref-14}{[14] Pierpont}, p.~218}
\TermRow{58}{Grundideal}{fundamental ideal}{Vol.~II, p.~579}{\Go{ref-26}{[26] Conrad, Different}, p.~1 (different); \emph{today} different}
\TermRow{59}{Grundzahl}{fundamental number}{Vol.~II, p.~529}{\Go{ref-6}{[6] Reid}, p.~287 (discriminant of the realm); \emph{today} discriminant of the field}
\TermRow{60}{Gruppencharakter}{group character}{Vol.~II, p.~44}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, pp.~257, 258 (group characteristic)}
\TermRow{61}{Hauptform}{principal form}{Vol.~III, p.~350}{\Go{ref-16}{[16] Mathews, Numbers}, p.~60}
\TermRow{62}{Hauptgeschlecht}{principal genus}{Vol.~III, p.~396}{\Go{ref-18}{[18] Dickson, History}, p.~87}
\TermRow{63}{Hauptgleichung}{principal equation}{Vol.~I, p.~175}{\Go{ref-13}{[13] Klein, trans. Morrice}, p.~201}
\TermRow{64}{Hauptideal}{principal ideal}{Vol.~II, p.~548}{\Go{ref-6}{[6] Reid}, p.~260}
\TermRow{65}{Hauptklasse}{principal class}{Vol.~III, p.~363}{\Go{ref-16}{[16] Mathews, Numbers}, p.~138}
\TermRow{66}{Hauptreihe}{principal series}{Vol.~II, p.~24}{\Go{ref-24}{[24] Burnside}, \S~92 (chief-series); \emph{today} chief series}
\TermRow{67}{Haupttransformation}{principal transformation}{Vol.~III, p.~100}{\Go{ref-22}{[22] Milne, Modular Functions}, p.~72 (matrices with determinant \(n\)); it replaces \(\omega\) by \(n\omega\) or \(\omega:n\); every transformation of degree \(n\) comes from it}
\TermRow{68}{Hesse'sche Determinante}{Hessian determinant}{Vol.~I, p.~186}{\Go{ref-8}{[8] Grace and Young}, p.~3 (Hessian)}
\TermRow{69}{Ideal}{ideal}{Vol.~II, p.~494}{\Go{ref-6}{[6] Reid}, p.~257}
\TermRow{70}{Idealclasse}{ideal class}{Vol.~II, p.~553}{\Go{ref-6}{[6] Reid}, p.~432}
\TermRow{71}{imprimitiv}{imprimitive}{Vol.~I, p.~484}{\Go{ref-24}{[24] Burnside}, \S~121}
\TermRow{72}{Index einer Zahl}{index of a number}{Vol.~I, p.~431}{\Go{ref-16}{[16] Mathews, Numbers}, p.~21}
\TermRow{73}{Index eines Theilers}{index of a divisor}{Vol.~I, p.~502}{\Go{ref-12}{[12] Cajori}, p.~122}
\TermRow{74}{Interpolationsformel}{interpolation formula}{Vol.~I, p.~100}{\Go{ref-9}{[9] Netto, trans. Cole}, p.~160}
\TermRow{75}{Invarianten der Gruppe}{invariants of the group}{Vol.~II, p.~42}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~88}
\TermRow{76}{Invariantengleichung}{invariant equation}{Vol.~III, p.~237}{\Go{ref-18}{[18] Dickson, History}, p.~126 (transformation equation); \emph{today} modular equation for j}
\TermRow{77}{isomorph, mehrstufig isomorph}{isomorphic, multiply isomorphic}{Vol.~II, p.~16}{\Go{ref-20}{[20] Dickson, Introduction}, p.~66}
\TermRow{78}{Kettenbruch}{continued fraction}{Vol.~I, p.~360}{\Go{ref-15}{[15] Chrystal}, p.~423}
\TermRow{79}{Klassengleichung}{class equation}{Vol.~III, p.~421}{\Go{ref-18}{[18] Dickson, History}, p.~148; \emph{today} class polynomial}
\TermRow{80}{Klasseninvariante}{class invariant}{Vol.~III, p.~420}{\Go{ref-33}{[33] Schertz}, p.~329, after Weber}
\TermRow{81}{Klassenkörper}{class field}{Vol.~III, p.~442}{\Go{ref-27}{[27] Conrad, History}, p.~4, on Weber; for the discriminant D of an order; today: ring class field}
\TermRow{82}{Klassenzahlrelation}{class number relation}{Vol.~III, p.~423}{\Go{ref-18}{[18] Dickson, History}, p.~92}
\TermRow{83}{komplementäre Basis}{complementary basis}{Vol.~III, p.~693}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~10, p.~75; \emph{today} dual basis for the trace}
\TermRow{84}{komplexe Multiplikation}{complex multiplication}{Vol.~III, p.~414}{\Go{ref-31}{[31] Cohen and Stevenhagen}, p.~19}
\TermRow{85}{Komposition der Klassen}{composition of the classes}{Vol.~III, p.~370}{\Go{ref-16}{[16] Mathews, Numbers}, p.~143}
\TermRow{86}{Körper}{field}{Vol.~I, p.~450}{\Go{ref-19}{[19] Dickson, Linear Groups}, \S~5, p.~5}
\TermRow{87}{Körper algebraischer Funktionen}{field of algebraic functions}{Vol.~III, p.~625}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~1, p.~45}
\TermRow{88}{Kreistheilungsgleichung}{cyclotomic equation}{Vol.~I, p.~422}{\Go{ref-12}{[12] Cajori}, p.~198}
\TermRow{89}{Kreistheilungskörper}{cyclotomic field}{Vol.~II, p.~68}{\Go{ref-21}{[21] Milne, Numbers}, p.~95 (cyclotomic extension)}
\TermRow{90}{Kreistheilungsperiode}{cyclotomic period}{Vol.~I, p.~558}{\Go{ref-12}{[12] Cajori}, p.~200 (period)}
\TermRow{91}{Kugelfunctionen}{spherical harmonics}{Vol.~I, p.~274}{\Go{ref-30}{[30] Whittaker and Watson}, p.~302 (Legendre polynomials); here the Legendre polynomials \(P_n\)}
\TermRow{92}{lineare Substitution}{linear substitution}{Vol.~II, p.~151}{\Go{ref-19}{[19] Dickson, Linear Groups}, p.~76}
\TermRow{93}{Mannigfaltigkeit, Menge}{manifold, set}{Vol.~I, p.~4}{\Go{ref-1}{[1] Cantor, trans. Jourdain}, p.~85 (aggregate)}
\TermRow{94}{messbar}{measurable}{Vol.~I, p.~8}{\Go{ref-2}{[2] Hobson}, p.~41 (Archimedean system); ordered, with an addition and the property of Archimedes}
\TermRow{95}{metacyklische Gleichung}{metacyclic equation}{Vol.~I, p.~598}{\Go{ref-12}{[12] Cajori}, p.~223; \emph{today} equation solvable by radicals}
\TermRow{96}{Minimalbasis}{minimal basis}{Vol.~II, p.~530}{\Go{ref-6}{[6] Reid}, p.~159, with reference to Weber; \emph{today} integral basis}
\TermRow{97}{Modul, Komplement des Moduls}{modulus, complement of the modulus}{Vol.~III, p.~9}{\Go{ref-28}{[28] Hancock}, p.~213 (complementary modulus)}
\TermRow{98}{Modulargleichung}{modular equation}{Vol.~III, p.~36}{\Go{ref-29}{[29] Greenhill}, p.~305}
\TermRow{99}{Modulfunktion}{modular function}{Vol.~III, p.~177}{\Go{ref-22}{[22] Milne, Modular Functions}, p.~7}
\TermRow{100}{Multiplikator}{multiplier}{Vol.~III, p.~31}{\Go{ref-29}{[29] Greenhill}, p.~305}
\TermRow{101}{Näherungsbruch}{convergent}{Vol.~I, p.~363}{\Go{ref-15}{[15] Chrystal}, p.~432}
\TermRow{102}{natürliche Primzahl}{natural prime}{Vol.~II, p.~516}{\Go{ref-14}{[14] Pierpont}, p.~230; \emph{today} rational prime}
\TermRow{103}{Nebengruppe}{coset}{Vol.~I, p.~502}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~24 (co-set); literally “subsidiary group”}
\TermRow{104}{Normalbasis}{normal basis}{Vol.~III, p.~678}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~22, p.~110; not the normal basis of Galois theory}
\TermRow{105}{Normalform}{normal form}{Vol.~III, p.~9}{\Go{ref-28}{[28] Hancock}, p.~191}
\TermRow{106}{Normalgleichung}{normal equation}{Vol.~I, p.~465}{\Go{ref-17}{[17] Mathews, Equations}, p.~6}
\TermRow{107}{Normalkörper}{normal field}{Vol.~I, p.~464}{\Go{ref-12}{[12] Cajori}, p.~143 (normal domain)}
\TermRow{108}{Normaltheiler}{normal divisor}{Vol.~I, p.~511}{\Go{ref-12}{[12] Cajori}, p.~122 (normal sub-group); \emph{today} normal subgroup}
\TermRow{109}{Normenrest}{norm residue}{Vol.~III, p.~389}{\Go{ref-34}{[34] Lemmermeyer}, p.~12, on Weber}
\TermRow{110}{obere Grenze}{upper bound}{Vol.~I, p.~136}{\Go{ref-5}{[5] Milne, Fields}, p.~57}
\TermRow{111}{Obereck, Untereck}{upper polygon, lower polygon}{Vol.~III, p.~671}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~17, p.~103 (polygon quotient); \emph{today} divisor of zeros, divisor of poles}
\TermRow{112}{Ordnung, Hauptordnung}{order, principal order}{Vol.~III, p.~351}{\Go{ref-32}{[32] Enge and Morain}, p.~1 (order, principal order); the principal order, of conductor 1, is today the maximal order}
\TermRow{113}{Ordnungskörper}{order field}{Vol.~III, p.~456}{\Go{ref-33}{[33] Schertz}, p.~325 (ring class field); \emph{today} ring class field}
\TermRow{114}{Ordnungszahl}{order number}{Vol.~III, p.~667}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~15, p.~96}
\TermRow{115}{Pell'sche Gleichung}{Pell equation}{Vol.~I, p.~395}{\Go{ref-16}{[16] Mathews, Numbers}, p.~90 (Pellian equation)}
\TermRow{116}{Periodenparallelogramm}{period parallelogram}{Vol.~III, p.~56}{\Go{ref-30}{[30] Whittaker and Watson}, p.~430}
\TermRow{117}{Permutationsgruppe}{permutation group}{Vol.~I, p.~475}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~2 (substitution group)}
\TermRow{118}{Pol}{pole}{Vol.~II, p.~196}{\Go{ref-13}{[13] Klein, trans. Morrice}, p.~9}
\TermRow{119}{Polyëdergruppe}{polyhedral group}{Vol.~II, p.~203}{\Go{ref-14}{[14] Pierpont}, p.~217}
\TermRow{120}{Polygon}{polygon}{Vol.~III, p.~667}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~17, p.~103; \emph{today} effective divisor}
\TermRow{121}{Polygonklasse}{polygon class}{Vol.~III, p.~672}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~18, p.~104; \emph{today} divisor class}
\TermRow{122}{polynomischer Lehrsatz}{multinomial theorem}{Vol.~I, p.~543}{\Go{ref-15}{[15] Chrystal}, p.~15; I, § 12}
\TermRow{123}{Potenzsumme}{power sum}{Vol.~I, p.~140}{\Go{ref-4}{[4] Dickson, Equations}, p.~69 (sum of like powers)}
\TermRow{124}{primäre Zahl}{primary number}{Vol.~I, p.~591}{\Go{ref-6}{[6] Reid}, p.~193 (primary integer)}
\TermRow{125}{Primfunctional}{prime functional}{Vol.~II, p.~514}{\Go{ref-14}{[14] Pierpont}, p.~227; it takes the place of the prime ideal}
\TermRow{126}{Primideal}{prime ideal}{Vol.~II, p.~550}{\Go{ref-6}{[6] Reid}, p.~263}
\TermRow{127}{primitive Grösse}{primitive quantity}{Vol.~I, p.~462}{\Go{ref-12}{[12] Cajori}, p.~144 (primitive number); \emph{today} primitive element}
\TermRow{128}{primitive Wurzel}{primitive root}{Vol.~I, p.~428}{\Go{ref-16}{[16] Mathews, Numbers}, p.~19}
\TermRow{129}{Punkt}{point}{Vol.~III, p.~666}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~14, p.~93; \emph{today} place}
\TermRow{130}{Punktgitter}{point lattice}{Vol.~II, p.~561}{\Go{ref-21}{[21] Milne, Numbers}, p.~73 (lattice); \emph{today} lattice}
\TermRow{131}{quadratischer Rest}{quadratic residue}{Vol.~I, p.~445}{\Go{ref-16}{[16] Mathews, Numbers}, p.~32}
\TermRow{132}{Rationalitätsbereich}{domain of rationality}{Vol.~I, p.~452}{\Go{ref-12}{[12] Cajori}, p.~134; \emph{today} base field}
\TermRow{133}{reducirte Zahl}{reduced number}{Vol.~I, p.~380}{\Go{ref-16}{[16] Mathews, Numbers}, p.~69 (reduced form)}
\TermRow{134}{Regula falsi}{regula falsi}{Vol.~I, p.~331}{\Go{ref-4}{[4] Dickson, Equations}, p.~111}
\TermRow{135}{Regulator}{regulator}{Vol.~II, p.~678}{\Go{ref-21}{[21] Milne, Numbers}, p.~94}
\TermRow{136}{reine Gleichung}{pure equation}{Vol.~I, p.~109}{\Go{ref-11}{[11] Burnside and Panton}, p.~43 (binomial equation)}
\TermRow{137}{Relativnorm, Partialnorm}{relative norm, partial norm}{Vol.~II, p.~584}{\Go{ref-21}{[21] Milne, Numbers}, p.~31 (norm in the extension)}
\TermRow{138}{Residuum}{residue}{Vol.~III, p.~54}{\Go{ref-30}{[30] Whittaker and Watson}, p.~111}
\TermRow{139}{Resolventen von Lagrange}{resolvents of Lagrange}{Vol.~I, p.~542}{\Go{ref-12}{[12] Cajori}, p.~129}
\TermRow{140}{Resultante}{resultant}{Vol.~I, p.~36}{\Go{ref-4}{[4] Dickson, Equations}, p.~150}
\TermRow{141}{Riemann-Rochscher Satz}{Riemann-Roch theorem}{Vol.~III, p.~695}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~28, p.~127}
\TermRow{142}{Schar, Dimension der Schar}{family, dimension of the family}{Vol.~III, p.~675}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~19, p.~106 (vector space of polygons); \emph{today} linear system}
\TermRow{143}{Schnitt}{cut}{Vol.~I, p.~5}{\Go{ref-3}{[3] Dedekind, trans. Beman}, p.~15}
\TermRow{144}{Spur, Norm}{trace, norm}{Vol.~I, p.~461}{\Go{ref-21}{[21] Milne, Numbers}, p.~31}
\TermRow{145}{Stamm, Stammteiler einer Diskriminante}{associated fundamental discriminant, fundamental divisor of a discriminant}{Vol.~III, p.~381}{\Go{ref-34}{[34] Lemmermeyer}, p.~12 (discriminant divisor); \(\delta\) is a fundamental divisor of \(D\) when \(\delta\) is a fundamental discriminant and \(D:\delta\) a discriminant}
\TermRow{146}{Stammdiskriminante}{fundamental discriminant}{Vol.~III, p.~321}{\Go{ref-18}{[18] Dickson, History}, p.~158}
\TermRow{147}{Steiner'scher Complex}{Steiner complex}{Vol.~II, p.~360}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~355 (Steiner set)}
\TermRow{148}{stetig}{continuous}{Vol.~I, p.~5}{\Go{ref-3}{[3] Dedekind, trans. Beman}, p.~11}
\TermRow{149}{Stufe}{level}{Vol.~III, p.~246}{\Go{ref-31}{[31] Cohen and Stevenhagen}, p.~26}
\TermRow{150}{Sturm'sche Kette}{Sturm chain}{Vol.~I, p.~272}{\Go{ref-4}{[4] Dickson, Equations}, p.~175 (Sturm's functions)}
\TermRow{151}{symmetrische Grundfunctionen}{symmetric fundamental functions}{Vol.~I, p.~139}{\Go{ref-10}{[10] Bôcher}, p.~242 (elementary symmetric functions); \emph{today} elementary symmetric functions}
\TermRow{152}{System unabhängiger Einheiten}{system of independent units}{Vol.~II, p.~678}{\Go{ref-21}{[21] Milne, Numbers}, p.~94}
\TermRow{153}{syzygetisch, azygetisch}{syzygetic, azygetic}{Vol.~II, p.~362}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~356 (asyzygetic)}
\TermRow{154}{Teilungsgleichung}{division equation}{Vol.~III, p.~202}{\Go{ref-31}{[31] Cohen and Stevenhagen}, p.~22 (division polynomial)}
\TermRow{155}{Teilungskörper}{division field}{Vol.~III, p.~575}{\Go{ref-31}{[31] Cohen and Stevenhagen}, p.~21 (ray class field); \emph{today} ray class field}
\TermRow{156}{Theiler, Divisor einer Gruppe}{divisor of a group}{Vol.~II, p.~7}{\Go{ref-24}{[24] Burnside}, \S~22 (sub-group); \emph{today} subgroup}
\TermRow{157}{Theiler eines Körpers}{divisor of a field}{Vol.~I, p.~463}{\Go{ref-5}{[5] Milne, Fields}, p.~16 (subfield); \emph{today} subfield}
\TermRow{158}{theilerfremd, relativ prim}{coprime, relatively prime}{Vol.~I, p.~35}{\Go{ref-6}{[6] Reid}, p.~9 (prime to each other)}
\TermRow{159}{Theilnenner}{partial denominator}{Vol.~I, p.~361}{\Go{ref-15}{[15] Chrystal}, p.~424 (partial quotient)}
\TermRow{160}{Theta-Funktion}{theta function}{Vol.~III, p.~53}{\Go{ref-30}{[30] Whittaker and Watson}, p.~462}
\TermRow{161}{Totalresolvente, Partialresolvente}{total resolvent, partial resolvent}{Vol.~I, p.~512}{\Go{ref-20}{[20] Dickson, Introduction}, p.~69 (resolvent equation); the total one solves the equation, the partial one only reduces its group to a normal divisor}
\TermRow{162}{Trägheitsgesetz}{law of inertia}{Vol.~I, p.~183}{\Go{ref-10}{[10] Bôcher}, p.~144}
\TermRow{163}{transcendente Zahl}{transcendental number}{Vol.~II, p.~751}{\Go{ref-5}{[5] Milne, Fields}, p.~20}
\TermRow{164}{Transformationsgrad}{degree of transformation}{Vol.~III, p.~94}{\Go{ref-29}{[29] Greenhill}, p.~307 (order of the transformation)}
\TermRow{165}{transitiv}{transitive}{Vol.~I, p.~482}{\Go{ref-24}{[24] Burnside}, \S~104}
\TermRow{166}{Transposition}{transposition}{Vol.~I, p.~65}{\Go{ref-9}{[9] Netto, trans. Cole}, p.~13}
\TermRow{167}{Tschirnhausen-Transformation}{Tschirnhausen transformation}{Vol.~I, p.~170}{\Go{ref-12}{[12] Cajori}, p.~102}
\TermRow{168}{Unterdeterminante}{subdeterminant}{Vol.~I, p.~73}{\Go{ref-10}{[10] Bôcher}, p.~23 (minor, cofactor); \emph{today} cofactor, minor}
\TermRow{169}{ursprüngliche, primitive Function}{primitive function}{Vol.~I, p.~25}{\Go{ref-5}{[5] Milne, Fields}, p.~118 (primitive polynomial); \emph{today} primitive polynomial}
\TermRow{170}{Verzweigungspolygon, Verzweigungszahl}{branch polygon, branch number}{Vol.~III, p.~669}{\Go{ref-35}{[35] Dedekind and Weber, trans. Stillwell}, \S~11, p.~81 (ramification ideal); \emph{today} ramification divisor and its degree}
\TermRow{171}{Vierergruppe}{four-group}{Vol.~II, p.~212}{\Go{ref-23}{[23] Miller, Blichfeldt and Dickson}, p.~65}
\TermRow{172}{Wendepunkt}{point of inflection}{Vol.~II, p.~326}{\Go{ref-25}{[25] Salmon, Curves}, p.~33 (point of inflexion)}
\TermRow{173}{Wendetangente}{inflectional tangent}{Vol.~II, p.~326}{\Go{ref-25}{[25] Salmon, Curves}, p.~33 (stationary tangent)}
\TermRow{174}{wesentlich singuläre Stelle}{essentially singular point}{Vol.~III, p.~53}{\Go{ref-30}{[30] Whittaker and Watson}, p.~102 (essential singularity)}
\TermRow{175}{Zahlgruppe, Idealgruppe}{number group, ideal group}{Vol.~III, p.~596}{\Go{ref-27}{[27] Conrad, History}, p.~5 (ideal group)}
\TermRow{176}{Zeichenfolge}{succession of signs}{Vol.~I, p.~262}{\Go{ref-12}{[12] Cajori}, p.~7 (permanence of sign)}
\TermRow{177}{Zeichenwechsel}{change of sign}{Vol.~I, p.~245}{\Go{ref-11}{[11] Burnside and Panton}, p.~28}
\TermRow{178}{Ziffer}{digit}{Vol.~I, p.~65}{\Go{ref-24}{[24] Burnside}, p.~9; one of the numbers 1, 2, …, \(n\) that are permuted}
\TermRow{179}{zweiseitige Zahl}{two-sided number}{Vol.~I, p.~390}{\Go{ref-18}{[18] Dickson, History}, p.~13 (ambiguous form); the word proposed by Dedekind for “ambig”}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Weber's notation is kept in both languages. The entries below explain signs that recur, that change between the volumes, or that are now written in another way. The two links on the right open the printed page on which the sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent Words that the print stresses by spaced letters stand in italics. Names of persons, which are often spaced as well, stand in ordinary type. Volumes I and II, of 1895 and 1896, have the older German spelling (\emph{giebt}, \emph{Theiler}, \emph{Classe}, \emph{Function}). Volume III, of 1908, has the newer one (\emph{gibt}, \emph{Teiler}, \emph{Klasse}, \emph{Funktion}). Both are kept. Greek capitals are slanted, and the signs \(\leqq\) and \(\geqq\) have the form of the print. The low point that the print sets between numbers for multiplication appears as a raised one, as in \(4\cdot27\cdot27\). The first pages of chapters bear no number in the print; here they are counted. A small circle marks a \Go{misprints}{misprint of the original}.\par\smallskip
\noindent The Fraktur letters are \(\mathfrak A\,\mathfrak a\)~(A), \(\mathfrak B\,\mathfrak b\)~(B), \(\mathfrak C\,\mathfrak c\)~(C), \(\mathfrak D\)~(D), \(\mathfrak E\,\mathfrak e\)~(E), \(\mathfrak f\)~(f), \(\mathfrak G\)~(G), \(\mathfrak J\)~(J), \(\mathfrak K\)~(K), \(\mathfrak L\)~(L), \(\mathfrak M\,\mathfrak m\)~(M), \(\mathfrak N\,\mathfrak n\)~(N), \(\mathfrak O\,\mathfrak o\)~(O), \(\mathfrak P\,\mathfrak p\)~(P), \(\mathfrak q\)~(q), \(\mathfrak R\,\mathfrak r\)~(R), \(\mathfrak S\)~(S), \(\mathfrak T\)~(T), \(\mathfrak U\)~(U), \(\mathfrak W\)~(W), \(\mathfrak x\)~(x), \(\mathfrak Z\,\mathfrak z\)~(Z).\par
\Subhead{Calculation, forms and equations}
\UseSymbol{1}{85}{\(\displaystyle\sum\limits_{1,\,\nu}^{i}a_i,\qquad\prod\limits^{i}\)}{The letter of summation stands above the sign and the range below it. The first sum is \(a_1+a_2+\cdots+a_\nu\). Often only the letter is given, and the text states the range. Products are written in the same way. The form \(\sum\limits_{\nu=0}^{\infty}\) occurs in Volume III (\pg{3}{165}, \pg{3}{169}).}
\UseSymbol{1}{41}{\(\Pi(m),\quad B_\nu^{(n)}\)}{\(\Pi(m)=1\cdot2\cdot3\cdots m\) is the factorial \(m!\), and \(B_\nu^{(n)}\) the binomial coefficient \(\tbinom n\nu\). In \Pg{3}{170} the argument of \(\Pi\) need not be an integer. There \(\Pi(x)=\Gamma(x+1)\).}
\UseSymbol{1}{53}{\(f(x)=a_0x^n+na_1x^{n-1}+\tfrac{n(n-1)}{1\cdot2}a_2x^{n-2}+\cdots\)}{A function \emph{written with the binomial coefficients}. In the theory of numbers Weber avoids this form (\pg{1}{54}). There \((a,b,c)\) stands for \(ax^2+bxy+cy^2\), with discriminant \(b^2-4ac\) (\Pg{3}{340}). Gauss's form with these coefficients is \(ax^2+2bxy+cy^2\), with determinant \(b^2-ac\).}
\UseSymbol{1}{61}{\(\Phi'(x_1),\quad \Phi''(x_1,x_2),\quad D_{\alpha_1,\alpha_2,\ldots}\Phi\)}{Partial derivatives. The variable in the parentheses is the one with respect to which the function is differentiated. In the last sign the lower indices give the order with respect to each variable (\pg{1}{60}).}
\UseSymbol{1}{69}{\(\sum\pm a_1^{(1)}a_2^{(2)}\cdots a_n^{(n)},\quad |a_i^{(k)}|\)}{Two short signs for a determinant, after Jacobi and after Kronecker. In determinants and substitutions that are written out, commas separate the elements of a row. The derivative \(\partial A/\partial a_i^{(k)}=A_i^{(k)}\) is the subdeterminant that belongs to \(a_i^{(k)}\), taken with its sign (\pg{1}{76}).}
\UseSymbol{1}{98}{\([\alpha_1,\alpha_2,\ldots,\alpha_n]\)}{The product of all differences \(\alpha_i-\alpha_k\) with \(i<k\).}
\UseSymbol{1}{190}{\((x\beta_1),\quad(x_1y_2),\quad(0,1),\quad(1,2)\)}{\((x\beta_1)=x\beta_1-y\alpha_1\) and \((x_1y_2)=x_1y_2-x_2y_1\). For a function of one variable with the roots \(\alpha_1,\ldots,\alpha_n\) one has \((0,k)=x-\alpha_k\) and \((i,k)=\alpha_i-\alpha_k\).}
\UseSymbol{1}{211}{\(S\)}{Before a function of the roots of an equation, \(S\) denotes the sum over all roots.}
\UseSymbol{1}{287}{\(A(\varphi,\psi),\quad E(\varphi,\psi),\quad[\varphi,\psi]\)}{\(A\) (\emph{Austritt}) denotes a point at which the curve \(\varphi\) leaves the interior of the curve \(\psi\), \(E\) (\emph{Eintritt}) a point at which it enters it. The same signs denote the number of such points (\pg{1}{288}). \([\varphi,\psi]\) is the functional determinant. The translation keeps the letters.}
\UseSymbol{1}{305}{\(PP,\quad VV,\quad PV,\quad VP\)}{In two successive series of signs, \(P\) stands for a succession (\emph{Permanenz}) and \(V\) for a change of sign (\emph{Variation}).}
\UseSymbol{1}{362}{\((a_0,a_1,a_2,\ldots),\quad[\alpha_0,\alpha_1,\ldots,\alpha_{\nu-1}],\quad\{a,b,c\}\)}{The first sign is the continued fraction \(a_0+\frac1{a_1+}\,\frac1{a_2+\cdots}\). Square brackets denote the purely periodic continued fraction with the given period (\pg{1}{388}). The third sign is the number \((\sqrt D+b):2c\) (\pg{1}{387}).}
\Subhead{Groups, permutations and substitutions}
\UseSymbol{1}{474}{\(\pi_a\pi_b\)}{The permutation that arises when \(\pi_a\) is carried out first and \(\pi_b\) afterwards. The left factor acts first.}
\UseSymbol{1}{372}{\(S=\begin{pmatrix}\alpha,&\beta\\\gamma,&\delta\end{pmatrix},\quad y=S(x),\quad SS'\)}{The substitution \(y=(\alpha x+\beta):(\gamma x+\delta)\). From \(y=S(x)\) and \(x=S'(z)\) follows \(y=SS'(z)\). Products are formed like products of matrices, the rows of the first factor with the columns of the second. Here the right factor acts first on the variable. In \Pg{2}{152} the same signs are used for \(n\) variables. There \(|A|\) is the determinant of \(A\) and \(J\) the identity substitution.}
\UseSymbol{1}{492}{\((0,1),\quad(\varrho,\varrho')\)}{\((0,1)\) is the transposition of \(0\) and \(1\), and a longer series of figures in parentheses is a cycle (\pg{1}{494}). \((\varrho,\varrho')\) is the permutation that changes the function \(\varrho\) into \(\varrho'\). In the same way \((r,r^n)\) denotes the substitution of the cyclotomic field that replaces \(r\) by \(r^n\) (\Pg{2}{618}), and \((\omega,\omega+1)\) the replacement of \(\omega\) by \(\omega+1\) (\Pg{3}{103}).}
\UseSymbol{1}{502}{\(P=Q+Q\pi_1+Q\pi_2+\cdots+Q\pi_{j-1},\quad p=jq\)}{The group \(P\) is divided into its subgroup \(Q\) and the \emph{cosets} \(Q\pi_i\), in German \emph{Nebengruppen}. The sign \(+\) collects the elements. \(p\) and \(q\) are the orders of the groups, that is, the numbers of their elements, and \(j\) is the index of \(Q\).}
\UseSymbol{1}{505}{\(\pi^{-1}Q\pi\)}{The group formed from \(Q\) by transformation with \(\pi\), a group conjugate to \(Q\).}
\UseSymbol{2}{12}{\(AB\)}{For parts \(A\) and \(B\) of a group this is the set of all products \(ab\).}
\UseSymbol{2}{15}{\(P/N\)}{The complementary group of the normal divisor \(N\), now called the quotient group. The sign is Hölder's.}
\UseSymbol{3}{122}{\((\mathfrak L,\mathfrak A)\)}{The index of the subgroup \(\mathfrak A\) in \(\mathfrak L\). The sign is much used in Volume III. A footnote on \pg{3}{394} warns that it must not be confused with the symbol \((D,n)\) explained below.}
\UseSymbol{2}{44}{\(\chi(A)\)}{A character of an Abelian group, with \(\chi(AA')=\chi(A)\chi(A')\).}
\UseSymbol{2}{588}{\(\omega\mid\varphi\)}{The number into which \(\omega\) is changed by the substitution \(\varphi\). Here \(\omega\mid\psi\varphi\) means that \(\psi\) is applied first. In \Pg{3}{177} the sign \(\psi\mid S\) denotes the function that arises from \(\psi(\omega)\) by the transformation \(S\).}
\UseSymbol{2}{246}{\(\varepsilon,\quad\mathfrak E_{n,p},\quad E_{n,p},\quad L_p\)}{\(\varepsilon\) is a root of an irreducible congruence of degree \(n\) modulo \(p\), a \emph{Galois imaginary}. \(\mathfrak E_{n,p}\) consists of the \(p^n\) numbers formed with it. It is the finite field with \(p^n\) elements (\pg{2}{259}). \(E_{n,p}\) is the group of the fractional linear substitutions of determinant \(1\) with coefficients in this field, now written \(\mathrm{PSL}_2(p^n)\) (\pg{2}{251}). For \(n=1\) it is called \(L_p\) (\pg{2}{261}).}
\UseSymbol{2}{300}{\([z_1,z_2,\ldots,z_k],\quad\begin{pmatrix}z\\\varphi(z)\end{pmatrix}\)}{The roots of an equation are numbered by systems of \(k\) numbers modulo \(p\) (\pg{2}{298}). The second sign is the permutation that replaces the root \([z_1,\ldots,z_k]\) by \([\varphi_1(z),\ldots,\varphi_k(z)]\).}
\UseSymbol{2}{370}{\([\mu\,\nu],\quad\mid\mid,\quad\vee,\quad\triangle\)}{The \(28\) double tangents of a curve of the fourth order are denoted by the pairs of the figures \(1\) to \(8\). A stroke stands for a pair whose figures are written at its ends. Strokes that meet have a figure in common.}
\UseSymbol{2}{442}{\(G_{168}\)}{The lower index is the order of the group, that is, the number of its elements (\emph{Grad}). \(G_{168}\) consists of ternary linear substitutions.}
\Subhead{Congruences and cyclotomic fields}
\UseSymbol{1}{412}{\(\varphi(n)\)}{Euler's function, introduced here as the number of primitive \(n\)th roots of unity.}
\UseSymbol{1}{431}{\(\operatorname{ind}a\)}{The exponent \(\alpha\) with \(g^{\alpha}\equiv a\) modulo the prime number \(n\), where \(g\) is a primitive root. It is determined modulo \(n-1\).}
\UseSymbol{1}{441}{\(\left(\dfrac mn\right)\)}{The \emph{Legendre symbol}. Weber defines it for every odd \(n\) by the sign of a product of sines. For composite \(n\) it is now called the Jacobi symbol. Volume III extends it further (\Pg{3}{127} and \pg{3}{323}).}
\UseSymbol{1}{542}{\((\varepsilon,\alpha)\)}{The Lagrange resolvent \(\alpha+\varepsilon\alpha_1+\varepsilon^2\alpha_2+\cdots\), formed with a root of unity \(\varepsilon\) and the roots \(\alpha,\alpha_1,\alpha_2,\ldots\) of an equation. In \Pg{2}{97} \((\varrho,\eta)\) denotes the resolvents of the cyclotomic periods.}
\UseSymbol{2}{55}{\(\mathfrak N,\quad\mathfrak A\equiv1\pmod{m_1}\)}{\(\mathfrak N\) is the group of the classes of numbers prime to \(m\), taken modulo \(m\), now written \((\mathbf Z/m\mathbf Z)^{\times}\). It is also the Galois group of the cyclotomic field (\pg{2}{618}). A congruence for a letter that denotes a group says which numbers belong to the group (\pg{2}{70}).}
\UseSymbol{2}{68}{\(\Omega_m,\quad H_m\)}{\(\Omega_m\) is the field of the \(m\)th roots of unity and \(H_m\) the real field contained in it (\pg{2}{641}).}
\UseSymbol{2}{645}{\(\mathcal E(r)\)}{A unit of the field \(\Omega_m\), written as a function of the root of unity \(r\).}
\UseSymbol{2}{662}{\(E(x),\quad(x)\)}{\(E(x)\) is the greatest integer contained in \(x\), now written \(\lfloor x\rfloor\), and \((x)\) the remainder \(x-E(x)\).}
\Subhead{Fields and algebraic numbers}
\UseSymbol{1}{450}{\(\Omega,\quad\Omega(\alpha)\)}{\(\Omega\) denotes a field, in Volume~I mostly the field of the quantities that are regarded as known. \(\Omega(\alpha)\) arises from it by adjunction of \(\alpha\) (\pg{1}{455}). In the last book of Volume~II \(\Omega\) is an algebraic number field. In Volume~III it is a quadratic field and in the last book a field of algebraic functions.}
\UseSymbol{1}{451}{\(\mathfrak R,\quad R,\quad R(i)\)}{The field of rational numbers. It is called \(\mathfrak R\) here and in \Pg{3}{338}, but \(R\) from \Pg{1}{554} on and in Volume~II. The field \(R(i)\) is called \(\mathfrak J\) in \Pg{1}{452}. In \Pg{2}{584} \(R\) is any field contained in \(\Omega\).}
\UseSymbol{1}{461}{\(S(\Theta),\quad N(\Theta)\)}{Trace and norm. A lower index names the field from which they are taken. \(\mathfrak S_R(\omega)\) and \(\mathfrak N_R(\omega)\) are the trace and the norm relative to the field \(R\) (\Pg{2}{584}).}
\UseSymbol{2}{500}{\(\overline\Omega\)}{The field of the \emph{functionals} of \(\Omega\), that is, of the quotients of polynomials in auxiliary variables with coefficients in \(\Omega\). An integral functional determines an ideal, and two functionals whose quotient is a unit determine the same ideal. In this way the functionals do the work of ideal divisors. The variables have no meaning of their own.}
\UseSymbol{2}{502}{\(N_a(\omega)\)}{The \emph{absolute norm} of a functional. For a number it is the absolute value of the norm. The norm \(N(\mathfrak a)\) of an ideal is the absolute norm of a functional that belongs to it (\pg{2}{551}).}
\UseSymbol{2}{529}{\(\Delta\)}{The \emph{fundamental number} of the field \(\Omega\), now called its discriminant. \(\Delta(\beta_1,\ldots,\beta_n)\) is the discriminant of a system of \(n\) numbers or forms.}
\UseSymbol{2}{548}{\(\mathfrak a,\quad\mathfrak o,\quad\mathfrak o\mu\)}{Small Fraktur letters denote ideals, as in Dedekind's work. \(\mathfrak o\) is the system of all integers of the field, and \(\mathfrak o\mu\) the principal ideal of the multiples of \(\mu\). A number is \emph{divisible} by an ideal if it belongs to it. An equation such as \(\varphi=\mathfrak a\mathfrak b\) between a functional and ideals leaves out the factors that are units (\pg{2}{550}).}
\UseSymbol{2}{556}{\(h,\quad C=AB\)}{\(h\) is the class number. Capitals denote ideal classes, and \(AB\) is the class composed of \(A\) and \(B\) (\pg{2}{557}).}
\UseSymbol{2}{563}{\(G_\xi,\quad V_\xi,\quad\operatorname{Lim}\)}{A region in the space of the variables \(\xi\) and its volume. \(\operatorname{Lim}\) is the limit.}
\UseSymbol{2}{702}{\(\Phi(s),\quad X\)}{\(\Phi(s)=\sum N(\mathfrak a)^{-s}\) is now called the Dedekind zeta function of the field. The sums \(X=\sum\chi(n):n\) (\pg{2}{708}) are the values now written \(L(1,\chi)\).}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Elliptic functions}
\UseSymbol{3}{9}{\(\varkappa,\quad\varkappa',\quad K,\quad K'\)}{\(\varkappa\) is the modulus and \(\varkappa'=\sqrt{1-\varkappa^2}\) its complement. \(K\) is the complete integral of the first kind (\pg{3}{50}) and \(K'\) the same integral for the modulus \(\varkappa'\) (\pg{3}{51}).}
\UseSymbol{3}{49}{\(\operatorname{am}u,\quad\operatorname{sn}u,\quad\operatorname{cn}u,\quad\operatorname{dn}u\)}{Jacobi's amplitude and the three elliptic functions in Gudermann's short form. Jacobi writes \(\sin\operatorname{am}u\), \(\cos\operatorname{am}u\) and \(\Delta\operatorname{am}u\).}
\UseSymbol{3}{56}{\(\omega_1,\quad\omega_2,\quad\omega\)}{\(\omega_1\) and \(\omega_2\) are a pair of full periods, where other authors write \(2\omega_1\) and \(2\omega_2\). Their ratio \(\omega=\omega_2:\omega_1\), whose imaginary part is positive, is now usually called \(\tau\) (\pg{3}{68}). Two arguments that differ by a period are \emph{congruent} modulo \((\omega_1,\omega_2)\) (\pg{3}{57}).}
\UseSymbol{3}{61}{\(T(u),\quad t(u),\quad(g_1,g_2)\)}{A \(T\)-function is an entire function that takes an exponential factor when a period is added to the argument, the exponent being linear in \(u\). \(t(u)\) is such a function of the first order (\pg{3}{67}). The pair \((g_1,g_2)\) is its characteristic (\pg{3}{64}).}
\UseSymbol{3}{69}{\(\vartheta_{00},\quad\vartheta_{01},\quad\vartheta_{10},\quad\vartheta_{11}\)}{The four theta functions of \(v\) and \(\omega\), numbered by their characteristic. In the numbering of Jacobi that is now usual they are \(\vartheta_3,\vartheta_4,\vartheta_2,\vartheta_1\), taken for the argument \(\pi v\). Without an argument the sign denotes the value for \(v=0\), and \(\vartheta'_{11}\) the value of the derivative there (\pg{3}{84}).}
\UseSymbol{3}{83}{\(q=e^{\pi i\omega}\)}{In the theory of modular functions \(q\) now often denotes \(e^{2\pi i\tau}\), which is Weber's \(q^2\).}
\UseSymbol{3}{85}{\(\eta(\omega)\)}{\(\eta(\omega)=q^{\frac1{12}}\prod(1-q^{2\nu})\) is now called Dedekind's eta function.}
\UseSymbol{3}{117}{\(\sigma(u),\quad\wp(u),\quad e_1,e_2,e_3,\quad g_2,g_3,\quad G\)}{The functions and invariants of Weierstrass (\pg{3}{151}). \(G=\frac1{16}(g_2^3-27g_3^2)\) is the discriminant (\pg{3}{152}). The letter \(\Delta\) now usually stands for \(g_2^3-27g_3^2\).}
\UseSymbol{3}{141}{\(\Theta(v),\quad H(v),\quad Z(v),\quad E(v),\quad\Pi(u,v)\)}{Jacobi's functions. \(\Theta(v)\) and \(H(v)\) are \(\vartheta_{01}\) and \(\vartheta_{11}\) for the argument \(v:2K\). \(Z(v)\) and \(E(v)\) belong to the integral of the second kind (\pg{3}{153}, \pg{3}{154}), \(\Pi(u,v)\) to that of the third kind (\pg{3}{157}).}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Transformation and modular functions}
\UseSymbol{3}{96}{\(\begin{pmatrix}a,&b\\c,&\partial\end{pmatrix},\quad n=a\partial-bc\)}{A transformation of the periods. The sign \(\partial\) is here a letter, not a derivative. The number \(n\) is the degree of the transformation. The ratio of the periods passes into \((c+\partial\omega):(a+b\omega)\) (\pg{3}{103}). In linear transformations, those with \(n=1\), the letters are \(\alpha,\beta,\gamma,\delta\) (\pg{3}{98}), and the ratio passes into \((\gamma+\delta\omega):(\alpha+\beta\omega)\) (\pg{3}{124}). It is now usual to write \((a\tau+b)/(c\tau+d)\).}
\UseSymbol{3}{98}{\(\mathfrak L,\quad\mathfrak L_0\)}{\(\mathfrak L\) is the group of the linear transformations. From \pg{3}{287} on \(\mathfrak L\) and \(\mathfrak L_0\) are groups of substitutions modulo a prime number \(p\). \(\mathfrak L_0\) contains those whose determinant is a quadratic residue.}
\UseSymbol{3}{86}{\(f(\omega),\quad f_1(\omega),\quad f_2(\omega)\)}{Three functions connected by \(f^8=f_1^8+f_2^8\) and \(ff_1f_2=\sqrt2\). They are now called the Weber functions. In the modular equations \(u,u_1,u_2\) and \(v,v_1,v_2\) stand for their values for \(\omega\) and for the transformed argument (\pg{3}{258}).}
\UseSymbol{3}{153}{\(j(\omega),\quad\gamma_2(\omega),\quad\gamma_3(\omega)\)}{\(j(\omega)\) is the invariant, with \(j(i)=1728=27\cdot64\) as now. \(\gamma_2(\omega)=\sqrt[3]{j(\omega)}\) and \(\gamma_3(\omega)=\sqrt{j(\omega)-27\cdot64}\) (\pg{3}{179}).}
\UseSymbol{3}{125}{\(E\left(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix},\omega\right)\)}{The factor that \(\eta(\omega)\) takes under a linear transformation.}
\UseSymbol{3}{228}{\(\Omega,\quad\varpi\)}{In the theory of division and transformation \(\varpi=(\mu+\mu'\omega):n\) and \(\Omega=4K\varpi\) are parts of the periods. Here \(\Omega\) does not denote a field.}
\UseSymbol{3}{234}{\(\psi(n),\quad F_n\)}{\(\psi(n)\) is the degree of the transformation equations for the degree \(n\), now called Dedekind's psi function. \(F_n(x,j(\omega))=0\) is the \emph{invariant equation} (\pg{3}{241}), and \(F_n\) is now called the classical modular polynomial.}
\UseSymbol{3}{285}{\(\dfrac ab\pmod p,\quad v_\infty,v_0,v_1,\ldots,v_{p-1}\)}{A fraction modulo \(p\) denotes the class of the integers that give \(a\) when multiplied by \(b\). The roots of the transformation equation for the prime degree \(p\) are numbered by such fractions, with \(\infty\) if the denominator is divisible by \(p\).}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Quadratic fields and complex multiplication}
\UseSymbol{3}{323}{\((D,n)\)}{The extended symbol for a discriminant \(D\) and any integer \(n\). It is now called the Kronecker symbol.}
\UseSymbol{3}{351}{\([Q],\quad D=Q^2\Delta\)}{\([Q]\) is the order with the conductor \(Q\) in a quadratic field, and \([1]\) the principal order. \(D\) is the discriminant of the order. \(\Delta\), the \emph{fundamental discriminant} associated with \(D\), is the discriminant of the field (\pg{3}{352}).}
\UseSymbol{3}{363}{\(O,\ \overline O,\quad E,\ \overline E,\quad h=(\overline O,\overline EO)\)}{\(O\) is the multiplicative group of the numbers of the field that are prime to a given number \(Q\), and \(\overline O\) the corresponding group of functionals. \(E\) and \(\overline E\) are the units in both groups. \(\overline EO\) is the group of the principal ideals and its index the class number. From \pg{3}{596} on the numbers are taken prime to an \emph{excludent} \(S\).}
\UseSymbol{3}{382}{\(\chi(\delta,A),\quad\chi(\delta,n)\)}{The characters that determine the genus of a class of forms. \(\delta\) runs through the \emph{fundamental divisors} of the discriminant.}
\UseSymbol{3}{421}{\(H_m(u)\)}{The \emph{class function}, a polynomial whose roots are the class invariants \(j(\omega)\) of the discriminant \(D=-m\). For the discriminant of a field it is now called the Hilbert class polynomial.}
\UseSymbol{3}{435}{\((k),\quad(lk)\)}{The class invariant \(j(\omega)\) that belongs to the class \(k\) of quadratic forms, and that of the class composed of \(l\) and \(k\). Under the sign of a function the parentheses are left out.}
\UseSymbol{3}{442}{\(\mathfrak K,\quad\mathfrak K(A)\)}{The class field. At first it is the field generated by \(\sqrt D\) and the class invariants of the discriminant \(D\). In \Pg{3}{607} \(\mathfrak K(A)\) is the class field that belongs to a group \(A\) of numbers.}
\UseSymbol{3}{572}{\(\tau(u),\quad T_{\mathfrak m},\quad\mathfrak T_{\mathfrak m}\)}{\(\tau(u)\) is a multiple of \(\wp(u)\), \(\wp(u)^2\) or \(\wp(u)^3\) that depends only on the ratio of the periods and does not change when \(u\) is multiplied by a unit of the field. It is now also called the Weber function. The roots of the polynomial \(T_{\mathfrak m}\) are the values of \(\tau(u)\) at the parts of the periods that belong to the ideal \(\mathfrak m\) (\pg{3}{574}). They generate the \emph{division field} \(\mathfrak T_{\mathfrak m}\) (\pg{3}{575}).}
\UseSymbol{3}{584}{\(\boldsymbol s(u)\)}{\(\boldsymbol s(u)=\sqrt{\varkappa}\,\operatorname{sn}v\) with \(v=2Ku\).}
\UseSymbol{3}{611}{\(\chi_\varkappa(\overline A_i),\quad Q_\varkappa\)}{\(\chi_\varkappa\) runs through the characters of the group of ideal classes (\pg{3}{604}). \(Q_\varkappa=\prod\bigl(1-\chi_\varkappa(\mathfrak p)N(\mathfrak p)^{-s}\bigr)^{-1}\) is the series now written \(L(s,\chi)\).}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Algebraic functions}
\UseSymbol{3}{640}{\(\overline\Omega,\quad Z,\quad\overline Z\)}{\(\Omega\) is here a field of algebraic functions of \(z\) and \(Z\) the field of the rational functions of \(z\). The bar denotes the fields of functionals, as in Volume~II.}
\UseSymbol{3}{667}{\(\mathfrak P,\quad\mathfrak A,\quad\mathfrak O\)}{\(\mathfrak P\) denotes a point. A \emph{polygon} \(\mathfrak A\) is a system of points in which a point may occur several times, now called an effective divisor. \(\mathfrak{AB}\) contains the points of \(\mathfrak A\) and those of \(\mathfrak B\). \(\mathfrak O\) contains no point (\pg{3}{668}).}
\UseSymbol{3}{671}{\(\eta=\dfrac{\mathfrak A}{\mathfrak B}\)}{\(\mathfrak A\) contains the zeros and \(\mathfrak B\) the poles of the function \(\eta\). The equation determines \(\eta\) up to a constant factor. In \Pg{3}{688} differentials are written in the same way.}
\UseSymbol{3}{669}{\(\mathfrak Z_z,\quad w_z\)}{The branch polygon and the branch number with respect to \(z\). An \(e\)-fold point is counted \(e-1\) times.}
\UseSymbol{3}{676}{\((A,C),\quad(O,A)\)}{\((A,C)\) is the number of linearly independent polygons of the class \(C\) that are divisible by a given polygon of the class \(A\). \((O,A)\) is the dimension of the class \(A\).}
\UseSymbol{3}{688}{\(p,\quad dz=\dfrac{\mathfrak Z}{\mathfrak U^2}\)}{\(p\) is the genus. \(\mathfrak U\) contains the poles of \(z\).}
\UseSymbol{3}{691}{\((r,s)\)}{\(1\) if \(r=s\), otherwise \(0\). The sign is now written \(\delta_{rs}\).}

\clearpage\Drop{editions}{0}{Sections of the second editions}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Sections of the second editions cited in Volume III}
\noindent Volume III appeared in 1908 and cites Volumes I and II by the sections of their second editions (1898 and 1899). The table gives, for every section that is cited, the corresponding section of the first editions, which are contained here.\par\medskip
\newcommand{\EdRow}[3]{\par\noindent\hbox to\linewidth{\small\makebox[.13\linewidth][l]{\sffamily #1}\makebox[.22\linewidth][l]{\sffamily #2}\parbox[t]{.63\linewidth}{\raggedright\strut#3\strut}\hfil}\vskip 1pt}
\newcommand{\EdHead}[1]{\par\addvspace{10pt}\needspace{10\baselineskip}{\large\bfseries\color{Ink}\noindent #1\par}\nobreak\smallskip\noindent{\footnotesize\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Second ed.}\makebox[.22\linewidth][l]{First ed.}Title\par}\nobreak\vskip 4pt\Rule\nobreak\vskip 3pt}
\EdHead{Volume I}
\EdRow{\S~2}{\Go{en-s-1-2}{\S~2}}{A theorem of Gauss.}
\EdRow{\S~6}{\Go{en-s-1-6}{\S~6}}{Greatest common divisor.}
\EdRow{\S~11}{\Go{en-s-1-11}{\S~11}}{Arithmetic sequences of higher order.}
\EdRow{\S~15}{\Go{en-s-1-29}{\S~29}}{Interpolation.}
\EdRow{\S~20}{\Go{en-s-1-51}{\S~51}}{Decomposable and indecomposable functions.}
\EdRow{\S~33}{\Go{en-s-1-30}{\S~30}}{The concept of a root. Multiple roots.}
\EdRow{\S~46}{\Go{en-s-1-42}{\S~42}}{The power sums.}
\EdRow{\S~50}{\Go{en-s-1-46}{\S~46}}{Discriminants.}
\EdRow{\S~60}{\Go{en-s-1-54}{\S~54}}{The Tschirnhausen transformation of the equation of the fifth degree.}
\EdRow{\S~62}{\Go{en-s-1-56}{\S~56}}{Quadratic forms.}
\EdRow{\S~65}{\Go{en-s-1-59}{\S~59}}{Transformation of forms of degree $n$.}
\EdRow{\S~67}{\Go{en-s-1-61}{\S~61}}{Linear transformation of binary forms.}
\EdRow{\S~70}{\Go{en-s-1-64}{\S~64}}{Biquadratic forms.}
\EdRow{\S~72}{\Go{en-s-1-66}{\S~66}}{The covariants.}
\EdRow{\S~126}{\Go{en-s-1-118}{\S~118}}{Solution of indeterminate equations with two unknowns.}
\EdRow{\S~140}{\Go{en-s-1-132}{\S~132}}{Primitive roots of unity.}
\EdRow{\S~144}{\Go{en-s-1-137}{\S~137}}{Multiplication and division of the trigonometric functions.}
\EdRow{\S~145}{\Go{en-s-1-138}{\S~138}}{Determination of signs. Quadratic residues.}
\EdRow{\S~146}{\Go{en-s-1-139}{\S~139}}{The concept of a field.}
\EdRow{\S~148}{\Go{en-s-1-141}{\S~141}}{Functions in a field.}
\EdRow{\S~151}{\Go{en-s-1-144}{\S~144}}{Primitive and imprimitive fields.}
\EdRow{\S~152}{\Go{en-s-1-145}{\S~145}}{Normal fields. Galois resolvent.}
\EdRow{\S~157}{\Go{en-s-1-150}{\S~150}}{Transitive and intransitive groups.}
\EdRow{\S~158}{\Go{en-s-1-151}{\S~151}}{Primitive and imprimitive groups.}
\EdRow{\S~162}{\Go{en-s-1-155}{\S~155}}{Reduction of the Galois resolvent by adjunction. Normal divisors of a group.}
\EdRow{\S~169}{\Go{en-s-1-162}{\S~162}}{Abelian equations.}
\EdRow{\S~174}{\Go{en-s-1-134}{\S~134}}{Irreducibility.}
\EdRow{\S~179}{\Go{en-s-1-171}{\S~171}}{Gauss sums.}
\EdHead{Volume II}
\EdRow{\S~1}{\Go{en-s-2-1}{\S~1}}{Definition of groups.}
\EdRow{\S~2}{\Go{en-s-2-2}{\S~2}}{The divisors of finite groups.}
\EdRow{\S~3}{\Go{en-s-2-3}{\S~3}}{Normal divisors of a group.}
\EdRow{\S~11}{\Go{en-s-2-9}{\S~9}}{Representation of Abelian groups by a basis.}
\EdRow{\S~13}{\Go{en-s-2-11}{\S~11}}{Group characters.}
\EdRow{\S~21}{\Go{en-s-2-19}{\S~19}}{Primary and nonprimary divisors of the group $\mathfrak{N}$.}
\EdRow{\S~41}{\Go{en-s-2-37}{\S~37}}{Linear substitutions and their composition.}
\EdRow{\S~46}{\Go{en-s-2-38}{\S~38}}{Substitution of the ratios.}
\EdRow{\S~107}{\Go{en-s-2-90}{\S~90}}{Transformation of the cubic form into its canonical form.}
\EdRow{\S~108}{\Go{en-s-2-91}{\S~91}}{The invariants of the curve of the third order and the biquadratic equation.}
\EdRow{\S~149}{\Go{en-s-2-133}{\S~133}}{Integral algebraic numbers.}
\EdRow{\S~151}{\Go{en-s-2-135}{\S~135}}{Integral functions in an algebraic field.}
\EdRow{\S~152}{\Go{en-s-2-135}{\S~135}}{Integral functions in an algebraic field.}
\EdRow{\S~153}{\Go{en-s-2-136}{\S~136}}{The functionals of an algebraic field $\Omega$ and the extended field $\overline{\Omega}$.}
\EdRow{\S~154}{\Go{en-s-2-137}{\S~137}}{Integral functionals.}
\EdRow{\S~155}{\Go{en-s-2-138}{\S~138}}{Divisibility. Associated functionals. Units.}
\EdRow{\S~158}{\Go{en-s-2-141}{\S~141}}{Decomposition of the integral and fractional functionals into prime factors.}
\EdRow{\S~159}{\Go{en-s-2-142}{\S~142}}{Integral functions in the field $\overline{\Omega}$.}
\EdRow{\S~160}{\Go{en-s-2-143}{\S~143}}{The prime factors of the numbers of the field $\Omega$.}
\EdRow{\S~162}{\Go{en-s-2-145}{\S~145}}{The minimal basis and the field discriminant.}
\EdRow{\S~163}{\Go{en-s-2-146}{\S~146}}{The bases of the functionals.}
\EdRow{\S~164}{\Go{en-s-2-147}{\S~147}}{The absolute norms of the functionals.}
\EdRow{\S~165}{\Go{en-s-2-148}{\S~148}}{Complete system of residues for a modulus.}
\EdRow{\S~166}{\Go{en-s-2-149}{\S~149}}{Congruences.}
\EdRow{\S~167}{\Go{en-s-2-150}{\S~150}}{Fermat's theorem.}
\EdRow{\S~168}{not in the first edition}{number of the residue classes prime to a modulus, a new section of the second edition}
\EdRow{\S~169}{\Go{en-s-2-151}{\S~151}}{Dedekind's ideals.}
\EdRow{\S~170}{\Go{en-s-2-152}{\S~152}}{Equivalence.}
\EdRow{\S~174}{\Go{en-s-2-158}{\S~158}}{Dedekind's theorem on the field discriminant.}
\EdRow{\S~175}{\Go{en-s-2-159}{\S~159}}{Relative norms.}
\EdRow{\S~191}{\Go{en-s-2-186}{\S~186}}{Systems of independent units and systems of exponents of the units.}
\EdRow{\S~194}{\Go{en-s-2-189}{\S~189}}{Bounds for the number of integers of the field $\Omega$ divisible by an ideal.}
\EdRow{\S~195}{\Go{en-s-2-190}{\S~190}}{Determination of the volume.}
\EdRow{\S~196}{\Go{en-s-2-191}{\S~191}}{Theorems from the theory of series.}
\EdRow{\S~197}{\Go{en-s-2-192}{\S~192}}{Application to the determination of the class number.}
\EdRow{\S~198}{\Go{en-u-2-sup2}{Supplement II}}{the second supplement at the end of Volume II}
\clearpage\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}
\GRef{1}{Georg Cantor, Contributions to the Founding of the Theory of Transfinite Numbers, translated by Philip E. B. Jourdain, Open Court, Chicago and London 1915.\enspace\href{https://archive.org/details/contributionstof00cant}{\sffamily\footnotesize [Online]}}{\Go{g-93}{93}}
\GRef{2}{Ernest William Hobson, The Theory of Functions of a Real Variable and the Theory of Fourier's Series, second edition, volume I, Cambridge University Press 1921.\enspace\href{https://archive.org/details/theoryoffunction01hobsuoft}{\sffamily\footnotesize [Online]}}{\Go{g-27}{27}, \Go{g-94}{94}}
\GRef{3}{Richard Dedekind, Essays on the Theory of Numbers, translated by Wooster Woodruff Beman, Open Court, Chicago 1901.\enspace\href{https://archive.org/details/essaysontheoryof00dedeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-143}{143}, \Go{g-148}{148}}
\GRef{4}{Leonard Eugene Dickson, Elementary Theory of Equations, John Wiley and Sons, New York 1914.\enspace\href{https://archive.org/details/elementarytheory00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-24}{24}, \Go{g-37}{37}, \Go{g-51}{51}, \Go{g-123}{123}, \Go{g-134}{134}, \Go{g-140}{140}, \Go{g-150}{150}}
\GRef{5}{James S. Milne, Fields and Galois Theory, version 5.10, September 2022.\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-110}{110}, \Go{g-157}{157}, \Go{g-163}{163}, \Go{g-169}{169}}
\GRef{6}{Legh Wilber Reid, The Elements of the Theory of Algebraic Numbers, with an introduction by David Hilbert, Macmillan, New York 1910.}{\Go{g-10}{10}, \Go{g-59}{59}, \Go{g-64}{64}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-96}{96}, \Go{g-124}{124}, \Go{g-126}{126}, \Go{g-158}{158}}
\GRef{7}{George Salmon, Lessons Introductory to the Modern Higher Algebra, fourth edition, Hodges, Figgis and Co., Dublin 1885.\enspace\href{https://archive.org/details/salmonalgebra00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}, \Go{g-30}{30}, \Go{g-41}{41}}
\GRef{8}{John Hilton Grace and Alfred Young, The Algebra of Invariants, Cambridge University Press 1903.}{\Go{g-13}{13}, \Go{g-23}{23}, \Go{g-47}{47}, \Go{g-68}{68}}
\GRef{9}{Eugen Netto, The Theory of Substitutions and its Applications to Algebra, revised by the author and translated by F. N. Cole, Ann Arbor 1892.\enspace\href{https://archive.org/details/theoryofsubstitu00nett}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}, \Go{g-74}{74}, \Go{g-166}{166}}
\GRef{10}{Maxime Bôcher, Introduction to Higher Algebra, prepared with the co-operation of E. P. R. Duval, Macmillan, New York 1907 (page numbers of the printing of 1915).\enspace\href{https://archive.org/details/introductiontohi00bc}{\sffamily\footnotesize [Online]}}{\Go{g-151}{151}, \Go{g-162}{162}, \Go{g-168}{168}}
\GRef{11}{William Snow Burnside and Arthur William Panton, The Theory of Equations, with an Introduction to the Theory of Binary Algebraic Forms, second edition, Dublin University Press Series, 1886.\enspace\href{https://archive.org/details/theoryofequat2ed00burnuoft}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-136}{136}, \Go{g-177}{177}}
\GRef{12}{Florian Cajori, An Introduction to the Modern Theory of Equations, Macmillan, New York 1904 (printing of 1921).\enspace\href{https://archive.org/details/introductiontomo00cajoiala}{\sffamily\footnotesize [Online]}}{\Go{g-5}{5}, \Go{g-15}{15}, \Go{g-21}{21}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-34}{34}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-73}{73}, \Go{g-88}{88}, \Go{g-90}{90}, \Go{g-95}{95}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-127}{127}, \Go{g-132}{132}, \Go{g-139}{139}, \Go{g-167}{167}, \Go{g-176}{176}}
\GRef{13}{Felix Klein, Lectures on the Ikosahedron and the Solution of Equations of the Fifth Degree, translated by George Gavin Morrice, Trübner and Co., London 1888.}{\Go{g-44}{44}, \Go{g-63}{63}, \Go{g-118}{118}}
\GRef{14}{James Pierpont, Weber's Algebra (review of volumes I and II), Bulletin of the American Mathematical Society 4 (1898), 200–234.\enspace\href{https://www.ams.org/journals/bull/1898-04-05/S0002-9904-1898-00483-4/home.html}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-35}{35}, \Go{g-46}{46}, \Go{g-57}{57}, \Go{g-102}{102}, \Go{g-119}{119}, \Go{g-125}{125}}
\GRef{15}{George Chrystal, Algebra, an Elementary Text-Book for the Higher Classes of Secondary Schools and for Colleges, part II, second edition, Adam and Charles Black, London 1906.\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-78}{78}, \Go{g-101}{101}, \Go{g-122}{122}, \Go{g-159}{159}}
\GRef{16}{George Ballard Mathews, Theory of Numbers, part I, Deighton, Bell and Co., Cambridge 1892.\enspace\href{https://archive.org/details/theoryofnumbersp01math}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-33}{33}, \Go{g-52}{52}, \Go{g-61}{61}, \Go{g-65}{65}, \Go{g-72}{72}, \Go{g-85}{85}, \Go{g-115}{115}, \Go{g-128}{128}, \Go{g-131}{131}, \Go{g-133}{133}}
\GRef{17}{George Ballard Mathews, Algebraic Equations, Cambridge Tracts in Mathematics and Mathematical Physics 6, Cambridge University Press 1907.\enspace\href{https://archive.org/details/algebraicequatio00mathuoft}{\sffamily\footnotesize [Online]}}{\Go{g-106}{106}}
\GRef{18}{Leonard Eugene Dickson, History of the Theory of Numbers, volume III, Quadratic and Higher Forms, with a chapter on the class number by G. H. Cresse, Carnegie Institution of Washington 1923.}{\Go{g-38}{38}, \Go{g-53}{53}, \Go{g-62}{62}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-82}{82}, \Go{g-146}{146}, \Go{g-179}{179}}
\GRef{19}{Leonard Eugene Dickson, Linear Groups with an Exposition of the Galois Field Theory, B. G. Teubner, Leipzig 1901.\enspace\href{https://archive.org/details/lineargroupswith00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-86}{86}, \Go{g-92}{92}}
\GRef{20}{Leonard Eugene Dickson, Introduction to the Theory of Algebraic Equations, John Wiley and Sons, New York 1903.\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-39}{39}, \Go{g-77}{77}, \Go{g-161}{161}}
\GRef{21}{James S. Milne, Algebraic Number Theory, version 3.08, July 2020.\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-17}{17}, \Go{g-43}{43}, \Go{g-50}{50}, \Go{g-89}{89}, \Go{g-130}{130}, \Go{g-135}{135}, \Go{g-137}{137}, \Go{g-144}{144}, \Go{g-152}{152}}
\GRef{22}{James S. Milne, Modular Functions and Modular Forms, version 1.31, March 2017.\enspace\href{https://www.jmilne.org/math/CourseNotes/MF.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-67}{67}, \Go{g-99}{99}}
\GRef{23}{George Abram Miller, Hans Frederik Blichfeldt and Leonard Eugene Dickson, Theory and Applications of Finite Groups, John Wiley and Sons, New York 1916.\enspace\href{https://archive.org/details/theoryapplicatio00milluoft}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9}, \Go{g-11}{11}, \Go{g-36}{36}, \Go{g-60}{60}, \Go{g-75}{75}, \Go{g-103}{103}, \Go{g-117}{117}, \Go{g-147}{147}, \Go{g-153}{153}, \Go{g-171}{171}}
\GRef{24}{William Burnside, Theory of Groups of Finite Order, Cambridge University Press 1897, Project Gutenberg eBook 40395.\enspace\href{https://www.gutenberg.org/ebooks/40395}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18}, \Go{g-22}{22}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-66}{66}, \Go{g-71}{71}, \Go{g-156}{156}, \Go{g-165}{165}, \Go{g-178}{178}}
\GRef{25}{George Salmon, A Treatise on the Higher Plane Curves, third edition, Hodges, Foster and Figgis, Dublin 1879.\enspace\href{https://archive.org/details/3edtreatiseonhighesalmuoft}{\sffamily\footnotesize [Online]}}{\Go{g-32}{32}, \Go{g-172}{172}, \Go{g-173}{173}}
\GRef{26}{Keith Conrad, The Different Ideal, expository paper, University of Connecticut.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-58}{58}}
\GRef{27}{Keith Conrad, History of Class Field Theory, expository paper, University of Connecticut.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/cfthistory.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-42}{42}, \Go{g-81}{81}, \Go{g-175}{175}}
\GRef{28}{Harris Hancock, Lectures on the Theory of Elliptic Functions, volume I, Analysis, John Wiley and Sons, New York 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-40}{40}, \Go{g-97}{97}, \Go{g-105}{105}}
\GRef{29}{Alfred George Greenhill, The Applications of Elliptic Functions, Macmillan, London and New York 1892.\enspace\href{https://archive.org/details/applicationsofel00greeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-98}{98}, \Go{g-100}{100}, \Go{g-164}{164}}
\GRef{30}{Edmund Taylor Whittaker and George Neville Watson, A Course of Modern Analysis, third edition, Cambridge University Press 1920.}{\Go{g-4}{4}, \Go{g-31}{31}, \Go{g-91}{91}, \Go{g-116}{116}, \Go{g-138}{138}, \Go{g-160}{160}, \Go{g-174}{174}}
\GRef{31}{Henri Cohen and Peter Stevenhagen, Computational Class Field Theory, arXiv:0802.3843v2, 2008.\enspace\href{https://arxiv.org/abs/0802.3843v2}{\sffamily\footnotesize [Online]}}{\Go{g-84}{84}, \Go{g-149}{149}, \Go{g-154}{154}, \Go{g-155}{155}}
\GRef{32}{Andreas Enge and François Morain, Generalised Weber Functions, arXiv:0905.3250v2, 2013.\enspace\href{https://arxiv.org/abs/0905.3250v2}{\sffamily\footnotesize [Online]}}{\Go{g-112}{112}}
\GRef{33}{Reinhard Schertz, Weber's Class Invariants Revisited, Journal de Théorie des Nombres de Bordeaux 14 (2002), 325–343.\enspace\href{http://www.numdam.org/item/JTNB_2002__14_1_325_0/}{\sffamily\footnotesize [Online]}}{\Go{g-45}{45}, \Go{g-80}{80}, \Go{g-113}{113}}
\GRef{34}{Franz Lemmermeyer, The Development of the Principal Genus Theorem, arXiv:math/0207306, 2002.\enspace\href{https://arxiv.org/abs/math/0207306}{\sffamily\footnotesize [Online]}}{\Go{g-109}{109}, \Go{g-145}{145}}
\GRef{35}{Richard Dedekind and Heinrich Weber, Theory of Algebraic Functions of One Variable, translated and introduced by John Stillwell, History of Mathematics 39, American Mathematical Society and London Mathematical Society 2012. The references are to the headings of its sections.\enspace\href{https://bookstore.ams.org/HMATH/39}{\sffamily\footnotesize [Online]}}{\Go{g-28}{28}, \Go{g-29}{29}, \Go{g-54}{54}, \Go{g-83}{83}, \Go{g-87}{87}, \Go{g-104}{104}, \Go{g-111}{111}, \Go{g-114}{114}, \Go{g-120}{120}, \Go{g-121}{121}, \Go{g-129}{129}, \Go{g-141}{141}, \Go{g-142}{142}, \Go{g-170}{170}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Misprints of the print}
\noindent The German keeps what is printed, and the English has what is meant. A small circle in the text leads to this list, which gives the page of the print, its reading and the reading that is meant. For places marked \emph{German} the slip concerns only the German wording, and the English has no circle. Weber corrected 68 of these places himself, in the lists at the end of the volumes. Mistakes of the mathematics that go beyond a misprint stand under \Go{remarks}{Remarks on single passages}.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.295\linewidth][l]{Print}\makebox[.29\linewidth][l]{Read}\hfill\makebox[.31\linewidth][l]{Note}}\par\smallskip\Rule
\Mis{1x1}{1}{9}{$a+h\mu$ in $\mathfrak{B}$}{$a+h\mu$ in $B$}{the class $B$ of the cut $(A,B)$}
\Mis{1x2}{1}{15}{zwischen $\alpha-\varepsilon$ und $\alpha$}{zwischen $\alpha-\varepsilon$ und $\alpha+\varepsilon$}{for $x_n=\alpha+\dfrac1n$ no term lies between $\alpha-\varepsilon$ and $\alpha$\vrule width0pt depth7.5pt\relax }
\Mis{1x3}{1}{20}{gestellt werden}{gestellt wird}{German}
\Mis{1x4}{1}{42}{dass es die}{dass die}{German}
\Mis{1x5}{1}{45}{Binominalcoëfficienten}{Binomialcoëfficienten}{German}
\Mis{1x6}{1}{46}{$F(x)$}{$f(x)$}{the function sought is $f(x)$ in (1) and (4)}
\Mis{1x7}{1}{46}{$\nu$ ersten Gleichungen}{$\nu+1$ ersten Gleichungen}{there are $\nu+1$ multipliers, $B_0^{(\nu)}$ to $B_\nu^{(\nu)}$}
\Mis{1x8}{1}{63}{(4)}{(3)}{the special case is that of (3)}
\Mis{1x9}{1}{63}{$\Phi_\nu(\xi,x)$}{$\Phi_\nu(x,\xi)$}{in (7), which is of degree $\nu$ in $\xi$; compare (8) and (10)}
\Mis{1x10}{1}{73}{$\nu-1$ Zeilenvertauschungen, die $\nu$te Zeile; $\mu-1$ Vertauschungen der Colonnen, die $\mu$te Colonne}{$\mu-1$ Zeilenvertauschungen, die $\mu$te Zeile; $\nu-1$ Vertauschungen der Colonnen, die $\nu$te Colonne}{in $a_\nu^{(\mu)}$ the upper index numbers the row (\S~21); the result is the same}
\Mis{1x11}{1}{79}{$a_{\alpha_1}^{(\beta_1)},a_{\alpha_2}^{(\beta_2)}$}{$a_{\alpha_1}^{(\beta_1)}a_{\alpha_2}^{(\beta_2)}$}{a comma within the product}
\Mis{1x12}{1}{93}{$A_k^{(i)}B^{(i)}$}{$A_k^{(i)}B_h^{(i)}$}{corrected by Weber, II, p.~795}
\Mis{1x13}{1}{99}{$[\alpha_1,\alpha_2\ldots\alpha_n]$}{$[\alpha_1,\alpha_2,\alpha_4\ldots\alpha_n]$}{in the third line of (6)}
\Mis{1x14}{1}{100}{$\alpha_n^{n-1},\alpha_n^{n-1}$}{$\alpha_n^{n-1},\alpha_n^{n-2}$}{third column, last row}
\Mis{1x15}{1}{100}{$x_1=\alpha_1$}{$x=\alpha_1$}{}
\Mis{1x16}{1}{104}{$\dfrac{a_2}{x}$\vrule width0pt depth7.5pt\relax }{$\dfrac{a_2}{x^2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{1x17}{1}{110}{$b^2+c^2>b^2$}{$b^2+c^2\geqq b^2$}{for $c=0$ one of the two quantities is $0$; it is enough that neither is negative}
\Mis{1x18}{1}{110}{$\sqrt{b^2+c^2}>\sqrt{b^2}$}{$\sqrt{b^2+c^2}\geqq\sqrt{b^2}$}{for the same reason}
\Mis{1x19}{1}{117}{$3\sqrt{\frac{-b}{2}+\sqrt R}$}{$3\sqrt[3]{\frac{-b}{2}+\sqrt R}$}{corrected by Weber, II, p.~795}
\Mis{1x20}{1}{118}{(6)}{(1)}{the cubic equation is (1)}
\Mis{1x21}{1}{119}{Collectet}{Collected}{}
\Mis{1x22}{1}{125}{kan}{kann}{German}
\Mis{1x23}{1}{126}{$\Bigl|f(\alpha)\Bigr|\dfrac{hf^{(m+1)}(\alpha)}{\ldots}+\cdots\Bigr|$\vrule width0pt depth7.5pt\relax }{$|f(\alpha)|\,\Bigl|\dfrac{hf^{(m+1)}(\alpha)}{\ldots}+\cdots\Bigr|$\vrule width0pt depth7.5pt\relax }{in (17), a product of two absolute values}
\Mis{1x24}{1}{134}{$|f(x)|<|f_1(x)|+|\varphi(x)|$}{$|f(x)|\leqq|f_1(x)|+|\varphi(x)|$}{the inequalities that follow remain strict}
\Mis{1x25}{1}{135}{$2^a$}{$2^{a_1+a_2+\cdots}$}{in (18); it follows from (17)}
\Mis{1x26}{1}{135}{grösser}{kleiner}{by (18), $\varrho$ cannot become arbitrarily small when $a<a_1+a_2+\cdots$}
\Mis{1x27}{1}{135}{$\leqq$}{$\geqq$}{in (19) and in all of (20); since the sums on both sides are $n$, equality follows as in the print}
\Mis{1x28}{1}{135}{(20), (21)}{(19), (20)}{}
\Mis{1x29}{1}{140}{$x$}{$n$}{the sign depends on the parity of the degree}
\Mis{1x30}{1}{155}{$a_0, a_1, a_2, a_3$}{$a_0, a_1, a_2, a_3, a_4$}{(14) contains $a_4$ as well}
\Mis{1x31}{1}{158}{$\nu_0+\cdots+\nu_n=n$, $\mu_0+\cdots+\mu_m=m$}{$\nu_0+\cdots+\nu_n=m$, $\mu_0+\cdots+\mu_m=n$}{$R$ is of degree $m$ in the $a$ and of degree $n$ in the $b$ (p.~156); corrected by Weber, II, p.~795}
\Mis{1x32}{1}{159}{$n\nu+m\mu$}{$m\nu+n\mu$}{$R$ is of degree $m$ in the $a$ and of degree $n$ in the $b$ (p.~156)}
\Mis{1x33}{1}{161}{$m$ und $n$}{$n$ und $m$}{see p.~156}
\Mis{1x34}{1}{162}{eine Endgleichung für $x$}{eine Endgleichung für $z$}{$x$ and $y$ are eliminated; $z$ enters in the next sentence}
\Mis{1x35}{1}{172}{$\nu_1+2\nu_2\cdots+(n-1)\nu_{n-1}$}{$\nu_1+2\nu_2+\cdots+(n-1)\nu_{n-1}$}{}
\Mis{1x36}{1}{172}{$(n+1)\nu_{n-1}$}{$(n-1)\nu_{n-1}$}{corrected by Weber, II, p.~795}
\Mis{1x37}{1}{182}{$\psi(x_1, x_2, \ldots x_n)$}{$\psi(x_1, x_2, \ldots x_m)$}{there are $m$ variables; corrected by Weber, p.~654}
\Mis{1x38}{1}{182}{$y_1$}{$Y_1$}{}
\Mis{1x39}{1}{185}{$\Phi(x_i')$}{$\Phi'(x_i')$}{corrected by Weber, II, p.~795}
\Mis{1x40}{1}{185}{$F''(x_ix_k)$}{$F''(x_i,x_k)$}{in (3), a comma is missing}
\Mis{1x41}{1}{190}{$(n-1)a'_1$}{$a'_1$}{the form (2) has no binomial coefficients; corrected by Weber, II, p.~795}
\Mis{1x42}{1}{190}{$(x'\beta'_k)=r(x\beta_k)$}{$(x\beta_k)=r(x'\beta'_k)$}{(13) by (9); (18) has it right}
\Mis{1x43}{1}{191}{$a_2\dfrac{1}{x^2}\cdots$\vrule width0pt depth7.5pt\relax }{$a_2\dfrac{1}{x^2}+\cdots$\vrule width0pt depth7.5pt\relax }{}
\Mis{1x44}{1}{191}{$(\alpha'_h\beta'_k)=r(\alpha_h\beta_k)$}{$(\alpha_h\beta_k)=r(\alpha'_h\beta'_k)$}{in (14), likewise}
\Mis{1x45}{1}{192}{$C(x', y' a')$}{$C(x', y', a')$}{}
\Mis{1x46}{1}{194}{$-9:\sqrt{-3D}$}{$+9:\sqrt{-3D}$}{corrected by Weber, II, p.~795}
\Mis{1x47}{1}{195}{$A_2\,y$}{$A_1\,y$}{in the second factor, as $A_1^2-4A_0A_2=-3D$}
\Mis{1x48}{1}{197}{positiver}{nicht negativer}{$\alpha$ and $\beta$ can be $0$}
\Mis{1x49}{1}{197}{$\sigma$}{$\gamma$}{}
\Mis{1x50}{1}{200}{\S.\,67}{\S.\,61}{the formula is (23) on p.~192; corrected by Weber, II, p.~795}
\Mis{1x51}{1}{202}{$v_1$}{$u$}{in both formulas; corrected by Weber, II, p.~795}
\Mis{1x52}{1}{213}{$\Phi(\tau,k)$}{$\Phi(\tau,\xi)$}{corrected by Weber, II, p.~795}
\Mis{1x53}{1}{214}{$+\cdots$}{$-\cdots$}{as in (14)}
\Mis{1x54}{1}{216}{$0,$ $-\dfrac{n-1}{n}a_1\ldots,$ $-\dfrac1na_{n-1}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{n-1}{n}a_1,$ $-\dfrac{n-2}{n}a_2\ldots,$ $-\dfrac1na_{n-1}$\vrule width0pt depth7.5pt\relax }{the functions $F_0,\ldots,F_{n-2}$ are $n-1$ in number}
\Mis{1x55}{1}{221}{$\dfrac{2}{3}t_0H$\vrule width0pt depth7.5pt\relax }{$\dfrac{2}{9}t_0H$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~795}
\Mis{1x56}{1}{222}{$-q_0$, $+q_0$}{$+q_0$, $-q_0$}{corrected by Weber, II, p.~795}
\Mis{1x57}{1}{222}{$-hA_0\sqrt[3]{3\varrho}-\dfrac{1}{h\sqrt[3]{3\varrho}}$\vrule width0pt depth7.5pt\relax }{$-hA_0\sqrt[3]{3\varrho}+\dfrac{1}{h\sqrt[3]{3\varrho}}$\vrule width0pt depth7.5pt\relax }{as (16) has it}
\Mis{1x58}{1}{233}{$5D$, $\sqrt{5D}$}{$\dfrac{1}{5}D$, $\sqrt{\frac{1}{5}D}$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~795}
\Mis{1x59}{1}{236}{$c_4=-5c^2$}{$c_4=5c^2$}{corrected by Weber, II, p.~795}
\Mis{1x60}{1}{249}{$[0]$, $[4]$}{$[4]$, $[2]$}{the boundary surface $[4,2]$ is meant}
\Mis{1x61}{1}{251}{$\psi_2$, $\psi_3$ conjugirt imaginär}{$\psi_2$, $-\psi_3$ conjugirt imaginär}{corrected by Weber, II, p.~795}
\Mis{1x62}{1}{256}{$\sum\pm a_{1,1},a_{2,2}\ldots a_{m,m}$}{$\sum\pm a_{1,1}a_{2,2}\ldots a_{m,m}$}{in (3), a comma within the product}
\Mis{1x63}{1}{267}{$D$}{$\dfrac14D$\vrule width0pt depth7.5pt\relax }{in (3); the determinant is a quarter of the discriminant, and the signs are the same}
\Mis{1x64}{1}{268}{$D$}{$\dfrac{1}{5}D$\vrule width0pt depth7.5pt\relax }{first term of (8); corrected by Weber, II, p.~795}
\Mis{1x65}{1}{282}{$x y f^s$}{$x y f_s$}{corrected by Weber, II, p.~795}
\Mis{1x66}{1}{297}{$\cos[(n-1)\vartheta+q_1)]$}{$\cos[(n-1)\vartheta+q_1]$}{}
\Mis{1x67}{1}{297}{$\dfrac{d\varphi}{d\vartheta}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{d\varphi}{d\vartheta}$\vrule width0pt depth7.5pt\relax }{its leading term is $-nR^n\sin n\vartheta$}
\Mis{1x68}{1}{298}{$(4n-3)\omega$}{$(8n-3)\omega$}{there are $2n$ such points}
\Mis{1x69}{1}{301}{$(\mu+1)$fache}{$\mu$-fache}{only $f$, $f'$, $\ldots$, $f^{(\mu-1)}$ vanish at $\xi$}
\Mis{1x70}{1}{301}{$f^{\nu+\mu}(x)$}{$f^{(\nu+\mu)}(x)$}{}
\Mis{1x71}{1}{317}{$f'(x)f''(x)\ldots$}{$f'(x),f''(x),\ldots$}{commas are missing}
\Mis{1x72}{1}{318}{$F(x)$}{$F(z)$}{corrected by Weber, II, p.~795}
\Mis{1x73}{1}{319}{Charakteristikensatzes II, \S~96}{Charakteristikensatzes in \S~96}{the theorem of \S~96 has no number; II is in \S~100}
\Mis{1x74}{1}{328}{$+(\xi y-\eta x)\sqrt{(1-n)H}$}{$-(\xi y-\eta x)\sqrt{(1-n)H}$}{in (18), if the root has the same sign as in (17). As printed, (18) and (20) belong to the other of the two points $X$, for which the root in (17) has the opposite sign. No root of the equation lies between these two points, and so (21) and what follows are right when (19) and (20) are taken with the same sign}
\Mis{1x75}{1}{329}{0,94967}{0,94968}{recalculated: 0.949684}
\Mis{1x76}{1}{332}{$f(\beta)+\dfrac{\Delta_\beta}{\delta}(x-\beta)$\vrule width0pt depth7.5pt\relax }{$f(\beta)-\dfrac{\Delta_\beta}{\delta}(x-\beta)$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~795}
\Mis{1x77}{1}{334}{0,0164}{0,00164}{corrected by Weber, II, p.~795}
\Mis{1x78}{1}{341}{$2,35931\ldots$, $2,359298\ldots$}{$2,359304\ldots$, $2,359299\ldots$}{recalculated}
\Mis{1x79}{1}{344}{$\alpha_m\varphi(\alpha_m)$, $\varphi(\alpha_m)$}{$\alpha_n\varphi(\alpha_n)$, $\varphi(\alpha_n)$}{in the last terms of the numerator and of the denominator; corrected by Weber, II, p.~795}
\Mis{1x80}{1}{347}{$(2x^2-1)^2$}{$(2x^2+1)^2$}{corrected by Weber, p.~654}
\Mis{1x81}{1}{355}{odre}{oder}{German}
\Mis{1x82}{1}{356}{$0,026$, $-0,013$}{$0,025$, $-0,012$}{recalculated; the interpolation then gives $33^0\,41'$}
\Mis{1x83}{1}{357}{$30^0\,40'$}{$33^0\,40'$}{}
\Mis{1x84}{1}{357}{9,7440458}{9,7440468}{corrected by Weber, II, p.~795}
\Mis{1x85}{1}{378}{$-\gamma\omega_1+\alpha_1$}{$-\gamma\omega_1+\alpha$}{}
\Mis{1x86}{1}{378}{$a_1$, $b_1$, $c_1$}{$\pm a_1$, $\pm b_1$, $\pm c_1$}{in (13) and (14), with the sign that makes $c_1$ positive; corrected by Weber, II, p.~795}
\Mis{1x87}{1}{378}{(3)}{(5)}{$b^2+4ac$ is the discriminant of (5); that of (3) is $4y^2d$}
\Mis{1x88}{1}{385}{$\omega'-\omega=2y\sqrt{d}$}{$\omega'-\omega=-2y\sqrt{d}$}{by (1) and (2) of \S.\,122; only that it is not $0$ is used}
\Mis{1x89}{1}{389}{$b+b_1:2c$}{$(b+b_1):2c$}{}
\Mis{1x90}{1}{401}{und die zweite Wurzel von $(-a,\dfrac12b,c)$ oder $(-2a,b,2c)$\vrule width0pt depth7.5pt\relax }{und $-\omega$ die erste Wurzel von $(-a,\dfrac12b,c)$ oder $(-2a,b,2c)$\vrule width0pt depth7.5pt\relax }{$\omega$ itself is the second root of $(-a,-\dfrac12b,c)$; the two forms meant are $(A,B,C)$ and $(-A,B,-C)$\vrule width0pt depth7.5pt\relax }
\Mis{1x91}{1}{402}{$a_4=1$, $a_3=2$}{$a_3=2$, $a_4=1$}{the two entries have changed places; corrected by Weber, II, p.~795}
\Mis{1x92}{1}{402}{9183}{9083}{corrected by Weber, II, p.~795}
\Mis{1x93}{1}{422}{$(-1)^{\frac{n(n-1)}{2}}$}{$(-1)^{\frac{(n-1)(n-2)}{2}}$}{$X_n$ is of degree $n-1$; the value is the same}
\Mis{1x94}{1}{423}{$\dfrac{n(n-1)}{2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{(n-1)(n-2)}{2}$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~795}
\Mis{1x95}{1}{423}{$\dfrac12\left(\dfrac{n(n-1)}{2}-\dfrac{n-1}{2}\right)=\left(\dfrac{n-1}{2}\right)^2$\vrule width0pt depth7.5pt\relax }{$\dfrac12\left(\dfrac{(n-1)\allowbreak(n-2)}{2}-\dfrac{n-1}{2}\right)=\dfrac{(n-1)\allowbreak(n-3)}{4}\equiv0\ (\mathrm{mod}\,2)$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~795}
\Mis{1x96}{1}{423}{$(-1)^{\frac{n-1}{2}}$}{$(-1)^{\frac{(n-1)(n-3)}{4}}=+1$}{the sign of the product of all $R$; corrected by Weber, II, p.~796}
\Mis{1x97}{1}{424}{$P=(-i)^{\frac{n-1}{2}}n^{\frac{n-2}{2}}\sqrt n$}{$P=i^{\frac{n-1}{2}}n^{\frac{n-3}{2}}\sqrt n$}{corrected by Weber, II, p.~796}
\Mis{1x98}{1}{426}{$(\mathrm{mod}\ m)$}{$(\mathrm{mod}\ n)$}{}
\Mis{1x99}{1}{436}{$\pi$}{$\dfrac{\pi}{n}$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~796}
\Mis{1x100}{1}{436}{$\pi$}{$\dfrac{\pi}{n}$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~796}
\Mis{1x101}{1}{437}{im vorigen Paragraphen}{im \S~135}{there it is (16)}
\Mis{1x102}{1}{450}{ein- für allemal}{ein für allemal}{German}
\Mis{1x103}{1}{464}{$\Omega(\alpha_{m-1})$}{$\Omega(\alpha_{n-1})$}{the conjugate fields belong to the $n$ roots of the irreducible equation (p.~460)}
\Mis{1x104}{1}{469}{in die gleiche}{in die gleiche übergehen}{the verb is missing; German}
\Mis{1x105}{1}{482}{reducibel oder irreducibel}{irreducibel oder reducibel}{an irreducible equation has a transitive group, as just proved; Weber (II, p.~796) exchanges \glqq transitiv\grqq{} and \glqq intransitiv\grqq{} instead}
\Mis{1x106}{1}{483}{$s<n$}{$s>1$}{otherwise $\Theta$ would be in $\Omega$; $s<n$ says the same as $r>1$}
\Mis{1x107}{1}{494}{$a_1\ a_2$}{$a_1,\ a_2$}{}
\Mis{1x108}{1}{499}{$0,1,2,\ldots n-1$}{$0,1,2,\ldots m-1$}{the group has $m$ digits (p.~498); also twice in what follows, where $n$ stands for $m$}
\Mis{1x109}{1}{499}{von je $m$ Ziffern}{von je $\mu$ Ziffern}{the system $M$ has $\mu$ digits}
\Mis{1x110}{1}{502}{$\pi_2=\varkappa\pi$}{$\pi_2=\varkappa\pi_1$}{corrected by Weber, II, p.~796}
\Mis{1x111}{1}{502}{$\nu$}{$q$}{$Q$ has $q$ elements}
\Mis{1x112}{1}{504}{$\varkappa_{\nu-1}\pi_1$}{$\varkappa_{q-1}\pi_1$}{corrected by Weber, II, p.~796}
\Mis{1x113}{1}{509}{$\varrho_{0,i}\ \varrho_{1,i}$}{$\varrho_{0,i},\ \varrho_{1,i}$}{}
\Mis{1x114}{1}{514}{$\Theta_i(\varrho_2)$}{$\Theta_1(\varrho_2)$}{corrected by Weber, II, p.~796}
\Mis{1x115}{1}{521}{Imprimivität}{Imprimitivität}{German}
\Mis{1x116}{1}{523}{$\varepsilon^2=\dfrac{-1-\sqrt{-3}}{3}$\vrule width0pt depth7.5pt\relax }{$\varepsilon^2=\dfrac{-1-\sqrt{-3}}{2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{1x117}{1}{531}{$y^2$}{$y_1^2$}{corrected by Weber, II, p.~796}
\Mis{1x118}{1}{531}{$z$}{$z_1$}{$z_1=a_2-3(\alpha\alpha_2+\alpha_1\alpha_3)$ admits $(0,2)$ and $(1,3)$}
\Mis{1x119}{1}{532}{$-bx$}{$+bx$}{in (23); the factors (25) give $+bx$}
\Mis{1x120}{1}{533}{$Q\pi_1$}{$Q_0\pi_1$}{}
\Mis{1x121}{1}{536}{$\Theta_k\Theta_h(x)$}{$\Theta_k\Theta_h(\alpha)$}{}
\Mis{1x122}{1}{540}{$\gamma_{c-1}$}{$\gamma_{e-1}$}{corrected by Weber, II, p.~796}
\Mis{1x123}{1}{540}{$e<m$}{$e>1$}{$C_1=C$ is transitive}
\Mis{1x124}{1}{540}{\S~155, (2)}{\S~155, 2.}{theorem 2, not formula (2)}
\Mis{1x125}{1}{544}{$B_k=\sum^{\varepsilon}\varepsilon^{-k}\allowbreak(\varepsilon,\alpha)^{\nu}\allowbreak(\varepsilon,\alpha^{\lambda_1})^{\nu_1}\allowbreak(\varepsilon,\alpha^{\lambda_2})^{\nu_2}\dots$}{$mB_k=\sum^{\varepsilon}\varepsilon^{-k}\allowbreak(\varepsilon,\alpha)^{\nu}\allowbreak(\varepsilon^{\lambda_1},\alpha)^{\nu_1}\allowbreak(\varepsilon^{\lambda_2},\alpha)^{\nu_2}\dots$}{from (7); corrected by Weber, II, p.~796}
\Mis{1x126}{1}{544}{$(\varepsilon^{2},\alpha)^{\nu_2}$}{$(\varepsilon^{\lambda_2},\alpha)^{\nu_2}$}{in (8); corrected by Weber, II, p.~796}
\Mis{1x127}{1}{547}{$(\varepsilon^{\lambda},\alpha)^{u}$}{$(\varepsilon^{\lambda},\alpha)^{\mu}$}{}
\Mis{1x128}{1}{548}{$(\varepsilon^{\lambda_2},\alpha)$}{$(\varepsilon^{\lambda_2},\alpha)^{m_2}$}{in (7)}
\Mis{1x129}{1}{551}{$\Theta^{\nu}(\alpha^k)$}{$\Theta^{\nu}(\alpha_k)$}{corrected by Weber, II, p.~796}
\Mis{1x130}{1}{555}{$0, 1, 2, \dots n-1$}{$1, 2, \dots n-1$}{the remainder $0$ does not occur}
\Mis{1x131}{1}{559}{$a_{0,e-1}$}{$a_{0,e-1}\eta$}{last line of the system}
\Mis{1x132}{1}{559}{$r$}{$x$}{$x$ is the indeterminate}
\Mis{1x133}{1}{569}{$(\alpha^{-1},\eta)$, $(\alpha^{-3},\eta)$}{$(\alpha^{-1},\eta)$, $(\alpha^3,\eta)$, $(\alpha^{-3},\eta)$}{(22) gives $(\alpha^3,\eta)$}
\Mis{1x134}{1}{582}{$\dfrac{3}{4}(a-b)^3$\vrule width0pt depth7.5pt\relax }{$\dfrac{3}{4}(a-b)^2$\vrule width0pt depth7.5pt\relax }{}
\Mis{1x135}{1}{582}{Einheitswuzel}{Einheitswurzel}{German}
\Mis{1x136}{1}{583}{$(\varrho,r)$, $(\varrho^{-1},r)$}{$(\varrho,\eta)$, $(\varrho^{-1},\eta)$}{five times, here and in (25) and (26); see (24)}
\Mis{1x137}{1}{590}{des Körper}{des Körpers}{German}
\Mis{1x138}{1}{590}{$N(\pi)N(\alpha)$}{$N(\pi)$, $N(\alpha)$}{the two norms are meant}
\Mis{1x139}{1}{592}{$b=\pm 1$, $a=\pm 1$}{$b=\pm 1$, $a=0$ oder $a=b$}{these are the six units that follow; corrected by Weber, II, p.~796}
\Mis{1x140}{1}{597}{$x_{m-1}$}{$x_{n-1}$}{}
\Mis{1x141}{1}{601}{zusammmensetzen}{zusammensetzen}{German}
\Mis{1x142}{1}{607}{relle}{reelle}{German}
\Mis{1x143}{1}{607}{Vorraussetzung}{Voraussetzung}{German}
\Mis{1x144}{1}{612}{$\dfrac{b}{a-b}$\vrule width0pt depth7.5pt\relax }{$\dfrac{b}{1-a}$\vrule width0pt depth7.5pt\relax }{corrected by Weber, II, p.~796}
\Mis{1x145}{1}{612}{$a^{\alpha_0}=a_0$}{$g^{\alpha_0}=a_0$}{}
\Mis{1x146}{1}{613}{$\dfrac{b_0}{a_0-1}$\vrule width0pt depth7.5pt\relax }{$\dfrac{b_0}{1-a_0}$\vrule width0pt depth7.5pt\relax }{the element that stays is $\dfrac{b_0}{1-a_0}$ (p.~612)\vrule width0pt depth7.5pt\relax }
\Mis{1x147}{1}{618}{$\pi^h=c_1\ldots$}{$\pi^h=c_1^h\ldots$}{corrected by Weber, II, p.~796}
\Mis{1x148}{1}{623}{$\alpha_6$}{$a_6$}{corrected by Weber, II, p.~796}
\Mis{1x149}{1}{625}{$v^2+6\alpha v+25\alpha^2$}{$v^2-6\alpha v+25\alpha^2$}{here and in (22): $(v+5\alpha)^2-16\alpha v$; (21) also has no other term in $v^5$ than $-10\alpha v^5$}
\Mis{1x150}{1}{626}{$\lambda^2+6\lambda+25$}{$\lambda^2-6\lambda+25$}{in (23), a consequence of the wrong sign in (22)}
\Mis{1x151}{1}{627}{$64\alpha=-5^4$, $64\beta=-5^4$}{$512\alpha=-5^5$, $512\beta=-5^5$}{in (23) with the right sign}
\Mis{1x152}{1}{627}{$\xi^5+5\xi^4-5\cdot64=0$}{$\xi^5+5\xi^4-512=0$}{The printed equation is irreducible, but its group is the alternating group, and it cannot be solved by radicals. The right one is solvable; it has no factor modulo 3 and is therefore irreducible}
\Mis{1x153}{1}{627}{nach dem vorhin erwähnten Satze \emph{irreducibel}}{\emph{irreducibel}}{theorem 3 of \S~178 holds for the printed equation, not for the right one}
\Mis{1x154}{1}{628}{$F(z)$}{$F(v)$}{}
\Mis{1x155}{1}{632}{ganze Functionen von $\varepsilon$; in Bezug auf $\varepsilon$}{ganze Functionen von $\xi$; in Bezug auf $\xi$}{$X$ is a function of the variable $\xi$ by (2)}
\Mis{1x156}{1}{633}{nach 2.}{nach 1.}{that the normal form is unique is theorem 1}
\Mis{1x157}{1}{634}{$\sum_{1,\,n}^{h}$}{$\sum_{1,\,n-1}^{h}$}{in (3)}
\Mis{1x158}{1}{635}{$f_{n-1}$}{$f_{n-2}$}{}
\Mis{1x159}{1}{636}{$\dfrac{g^{n-1}-1}{n}\equiv1$\vrule width0pt depth7.5pt\relax }{$\dfrac{-g^{n-1}+1}{n}\equiv1$\vrule width0pt depth7.5pt\relax }{here and in (10); corrected by Weber, II, p.~796}
\Mis{1x160}{1}{637}{$f_{\nu+n-3}$}{$f_{\nu+n-3}^{q_1}$}{in (17)}
\Mis{1x161}{1}{639}{$f_{n-1}$}{$f_{n-2}$}{corrected by Weber, II, p.~796}
\Mis{1x162}{1}{639}{$k_{n-1}=\Theta(k_{n-2})$, $k_0=\Theta(k_{n-1})$}{$k_{n-2}=\Theta(k_{n-3})$, $k_0=\Theta(k_{n-2})$}{there are $n-1$ quantities $k$; corrected by Weber, II, p.~796}
\Mis{1x163}{1}{640}{$(1,x)$}{$(1,\xi)$}{the roots $\xi$ stand for the $x$}
\Mis{1x164}{1}{641}{(5)}{(6)}{corrected by Weber, II, p.~796}
\Mis{1x165}{1}{646}{$S(\xi_0, \xi_1 \ldots \xi_{n-2})$}{$S(\xi_0, \xi_1 \ldots \xi_{n-1})$}{}
\Mis{1x166}{1}{646}{rational}{rational in $\mathfrak{K}(k_0)$}{corrected by Weber, II, p.~796, where a Fraktur $\mathfrak{f}_0$ stands for $k_0$; so also $\mathfrak{K}(k_0)$ for $\mathfrak{K}$ four times in what follows}
\Mis{1x167}{1}{646}{Alle Grössen $\xi$ sind in dem Körper $\mathfrak{K}(\varepsilon)$ enthalten, dessen Grad höchstens gleich $n-1$ ist.}{(nothing)}{\glqq All the quantities $\xi$ are contained in the field $\mathfrak{K}(\varepsilon)$, whose degree is at most $n-1$.\grqq{} Struck out by Weber, II, p.~796}
\Mis{1x168}{1}{646}{die anderen in $\mathfrak{K}(\varepsilon)$ enthalten}{(nothing)}{\glqq and the others lie in $\mathfrak{K}(\varepsilon)$\grqq{}. Struck out by Weber, II, p.~796}
\Mis{1x169}{1}{647}{$k_{n-1}$, $\tau_{n-1}$}{$k_{n-2}$, $\tau_{n-2}$}{twice $k_{n-1}$, once $\tau_{n-1}$}
\Mis{1x170}{1}{653}{$-A_2\varrho'-A_4r\varrho'$}{$-A_3\varrho'+A_4r\varrho'$}{in $K_3$, which arises from $K_1$ as $K_2$ does from $K_0$; Weber's own correction (II, p.~796), $+A_2\varrho'$ for $-A_2\varrho'$, does not give this}
\Mis{1x171}{1}{653}{$+A_4r\varrho$}{$-A_4r\varrho$}{in $K_2$; corrected by Weber, II, p.~796}
\Mis{2x172}{2}{15}{$P$}{$N$}{corrected by Weber, p.~796}
\Mis{2x173}{2}{16}{der Elemente von $Q$ einem und nur einem der Elemente von $P$}{der Elemente von $P$ einem und nur einem der Elemente von $Q$}{corrected by Weber, p.~796}
\Mis{2x174}{2}{20}{$Q'$ von $Q$ verschieden}{$Q'$ nicht in $Q$ enthalten}{otherwise $QQ'=Q$}
\Mis{2x175}{2}{21}{(13)}{(17)}{corrected by Weber, p.~796}
\Mis{2x176}{2}{24}{jedes vorangehenden}{des vorangehenden}{by the definition; for the others see what follows}
\Mis{2x177}{2}{26}{\S.\,6, 2.}{\S.\,6, 4.}{corrected by Weber, p.~796}
\Mis{2x178}{2}{50}{keine Gruppen sind}{keine Gruppe bilden}{German}
\Mis{2x179}{2}{60}{$q_1^\varkappa$, $q_2^\varkappa$}{$q_1^{\varkappa_1}$, $q_2^{\varkappa_2}$}{}
\Mis{2x180}{2}{61}{$\lambda>1$}{$\lambda>2$}{}
\Mis{2x181}{2}{66}{eine Potenz}{eine höhere als die erste Potenz}{of the prime $q$, as this section assumes; for $r$ of the order $q$ itself the resolvent does not vanish}
\Mis{2x182}{2}{68}{im vorigen Paragraphen}{in den vorigen Paragraphen}{for any $m$ the group $\mathfrak{N}$ stands in \S\S~14 and 16}
\Mis{2x183}{2}{71}{$\xi\mu=x_1m_1+x_2m_2$}{$\xi\mu\equiv x_1m_1+x_2m_2+x_1x_2m_1m_2\pmod m$}{possible: let $a_1\equiv1\pmod{m_1}$ and $a_1\equiv\alpha\pmod{m_2}$, with $a_1$ prime to $m$, and $a_2\equiv\alpha a_1^{-1}\pmod m$}
\Mis{2x184}{2}{71}{zu der Gruppe}{zu den Gruppen}{German}
\Mis{2x185}{2}{75}{\S~12, 8.}{\S~12, 9.}{}
\Mis{2x186}{2}{77}{\S~12, 8.}{\S~12, 9.}{likewise}
\Mis{2x187}{2}{79}{$1,a',a''\ldots$}{$1,a_1,a_2\ldots$}{$a'$ runs through these numbers}
\Mis{2x188}{2}{84}{$q$}{$q_h$}{in 4., in „wenn $q=2$“ and „durch $q-1$“}
\Mis{2x189}{2}{86}{$e_{h,k}$}{$e_{k,h}$}{twice}
\Mis{2x190}{2}{88}{6.}{5.}{the determinants concern 5.}
\Mis{2x191}{2}{89}{$p^{\pi+1}$}{$p^{\pi+1}$, for $p=2$, $\pi>1$ however $2^{\pi+2}$}{for the modulus $2^{\pi+1}$ there is then no element of order $2^\pi$}
\Mis{2x192}{2}{90}{$2^{\varkappa-1}$}{$2^{\varkappa-2}$}{for $p=2$; see 4., p.~84}
\Mis{2x193}{2}{91}{$c_{k,h}$}{$e_{k,h}$}{the $c_{k,h}$ are given by (11), p.~84}
\Mis{2x194}{2}{93}{$i_\mu$}{$i_\nu$}{in the last row}
\Mis{2x195}{2}{95}{$\dfrac13\,c_1$\vrule width0pt depth7.5pt\relax }{$\dfrac13\,c_h$\vrule width0pt depth7.5pt\relax }{}
\Mis{2x196}{2}{96}{$\alpha_m$}{$\alpha_\mu$}{}
\Mis{2x197}{2}{97}{$r_\mu^{\varepsilon_\mu\nu_\mu}$}{$\varrho^{\varepsilon_\mu\nu_\mu}$}{}
\Mis{2x198}{2}{97}{$\sum^{n_1}\varrho^{\nu_h}r^{n_h}$}{$\sum^{n_h}\varrho^{\nu_h}r_h^{n_h}$}{in (10)}
\Mis{2x199}{2}{97}{$r_1r_2,\ldots r_\mu$}{$r_1r_2\ldots r_\mu$}{a comma within the product}
\Mis{2x200}{2}{100}{für $x$ die beiden Werthe von $\eta$}{die beiden Werthe von $\eta$}{}
\Mis{2x201}{2}{100}{$+91\,.\,8$, $+91\,.\,17$}{$-91\,.\,8$, $-91\,.\,17$}{by calculation; $A$ in (24) is here $24$ and $51$}
\Mis{2x202}{2}{100}{die Potenzen von 2 und von 11}{die mit beiden Vorzeichen genommenen Potenzen von 2 und von 11}{modulo 63 each of the two numbers has only six different powers, and the groups have twelve elements}
\Mis{2x203}{2}{103}{$e_{h,k}$}{$e_{k,h}$}{}
\Mis{2x204}{2}{103}{$\alpha_1=0$}{$\alpha_1=1$}{because of the first of equations (3), in which $e_{1,1}=1$, $e_{1,2}=1$}
\Mis{2x205}{2}{104}{$e_{h,k}$}{$e_{k,h}$}{}
\Mis{2x206}{2}{105}{$e_{1,2}$}{$e_{2,1}$}{}
\Mis{2x207}{2}{106}{29, 33, 37}{29, 35, 37}{for $33=3\cdot11$ no index modulus is divisible by 4, for $35=5\cdot7$ one is}
\Mis{2x208}{2}{107}{$\mathfrak{A}_1=1,17,31,47$}{$\mathfrak{A}_1=1,23,31,41$}{calculated from the values of $e_{1,h}$}
\Mis{2x209}{2}{109}{$n$}{$\mu$}{$n=3\mu$}
\Mis{2x210}{2}{110}{Kreistheilungzahlen}{Kreistheilungszahlen}{German}
\Mis{2x211}{2}{110}{$c$}{$d$}{in (3): a rational number, not the $c$ of (2)}
\Mis{2x212}{2}{112}{$(i,\eta)(-i,\eta)=p$}{$(i,\eta)(-i,\eta)=(-1)^Np$}{in (11), where $p=4N+1$; for $p=5$ the product is $-5$. What follows is not affected}
\Mis{2x213}{2}{120}{$a_2^{-1}Ra_1$}{$a_2^{-1}Ra_2$}{}
\Mis{2x214}{2}{121}{$P_1$}{$P_i$}{}
\Mis{2x215}{2}{123}{$g_{\varepsilon'-1}^{-1}c'g_{\varepsilon'-1}$}{$g_{\varepsilon'-1}'^{-1}c'g_{\varepsilon'-1}'$}{}
\Mis{2x216}{2}{125}{ein Element aus $R$}{ein nicht in $Q$ enthaltenes Element aus $R$}{otherwise $s=1$}
\Mis{2x217}{2}{127}{$Q$}{$Q_1$}{}
\Mis{2x218}{2}{133}{$pr$}{$p\nu$}{see p.~130}
\Mis{2x219}{2}{135}{$h_1, h_2, \ldots$}{$h_2, h_3, \ldots$}{$h_1=1$}
\Mis{2x220}{2}{135}{$\gamma$}{$p^\gamma$}{}
\Mis{2x221}{2}{140}{\S~28, 3.}{\S~28, 2.}{}
\Mis{2x222}{2}{143}{ist immer}{ist, ausser für $n=4$, immer}{for $n=4$ the three groups of order 8 have the index 3}
\Mis{2x223}{2}{144}{unter allen Umständen}{ausser für $r=s=2$}{where the index is 3}
\Mis{2x224}{2}{147}{Da $Q_{0,1}$, \dots, ein transitiver Theiler von $Q_0$ ist}{Da $Q_0$, \dots, transitiv ist}{$Q_{0,1}$ leaves the digit 1 unchanged as well}
\Mis{2x225}{2}{163}{$\varepsilon$}{$e$}{}
\Mis{2x226}{2}{164}{Da die Gruppe $P$}{Da für jedes $n$ ausser $4$ die Gruppe $P$}{for $n=4$ there is also the four-group; the quotient of $P$ by it is not cyclic, and so the result stands}
\Mis{2x227}{2}{170}{bebestimmen}{bestimmen}{German}
\Mis{2x228}{2}{173}{$c_nx_n$}{$c_n'x_n$}{in (2)}
\Mis{2x229}{2}{180}{$\dfrac{\Phi(t)\,r_1}{t-\varrho}$\vrule width0pt depth7.5pt\relax }{$\dfrac{\Phi(t)\,r_1}{t-\varrho_1}$\vrule width0pt depth7.5pt\relax }{}
\Mis{2x230}{2}{180}{Gruppe $T$}{Gruppe $\Sigma$}{the coefficients of the form problem for $\Sigma$ must be known; they are, being invariants of $S$}
\Mis{2x231}{2}{181}{\S~43, (8)}{\S~43, (6)}{}
\Mis{2x232}{2}{200}{(1)}{(2)}{twice; $Q$ is the group (2)}
\Mis{2x233}{2}{210}{nach dem vorigen Paragraphen}{nach \S~52, II.}{}
\Mis{2x234}{2}{210}{$-\beta:\gamma$}{$\beta:\gamma$}{as in (5) and (6)}
\Mis{2x235}{2}{214}{(5)}{(4)}{}
\Mis{2x236}{2}{216}{$ix_2$}{$\sqrt i\,x_2$}{$x_1^4-x_2^4$ goes over into $x_1^4+x_2^4$}
\Mis{2x237}{2}{224}{linke Seite}{rechte Seite}{the left side $\omega^2$ is real}
\Mis{2x238}{2}{227}{$r=0,1,2,3,4,5$}{$r=0,1,2,3,4$}{$\Theta^5=1$}
\Mis{2x239}{2}{229}{Tetraëdergruppe}{Ikosaëdergruppe}{}
\Mis{2x240}{2}{235}{der Bedingung $\varphi^{-1}P\varphi=P$}{den Bedingungen $\varphi^{-1}P\varphi=P$ und $\varphi^2$ in $P$}{otherwise $P+P\varphi$ is not a group}
\Mis{2x241}{2}{240}{IV.}{VI.}{before $J'$}
\Mis{2x242}{2}{241}{$C_3'''$}{$C_2'''$}{in the row of $C_2$}
\Mis{2x243}{2}{241}{$C_4,C_4',C_4''$; $C_6,C_6',C_6''$; $D_4,D_4'$; $D_6,D_6'$}{$C_4,C_4'',C_4'''$; $C_6,C_6'',C_6'''$; $D_4,D_4''$; $D_6,D_6''$}{$C_4'$ and $D_4'$ contain a rotatory reflection of order 8, $C_6'$ and $D_6'$ one of order 12, which no crystal admits; the number 32 stands}
\Mis{2x244}{2}{242}{lassen sich}{lässt sich}{German}
\Mis{2x245}{2}{250}{alle Zahlen von $\mathfrak{E}$; $p^{4n}$}{alle Zahlen von $\mathfrak{E}$, für die $\alpha\delta-\beta\gamma$ nicht $0$ ist; $(p^{2n}-1)(p^{2n}-p^n)$}{the substitutions with the determinant 0 have no inverse}
\Mis{2x246}{2}{251}{$\varepsilon_1$}{$\varepsilon$}{in (7)}
\Mis{2x247}{2}{253}{$E$}{$\mathfrak{E}$}{here and in „Zahl des Systems $E$“; $E$ is the congruence group}
\Mis{2x248}{2}{255}{Quadrat}{ein von Null verschiedenes Quadrat}{see the remark}
\Mis{2x249}{2}{259}{$ab-cd$}{$ad-bc$}{}
\Mis{2x250}{2}{267}{\S~65, (4)}{\S~67, (4)}{}
\Mis{2x251}{2}{273}{$p+1$ Indices}{$p$ Indices}{$G$ itself leaves one of the $p+1$ indices unchanged}
\Mis{2x252}{2}{274}{$\mathfrak{E}_{2,p}$}{$E_{2,p}$}{$\mathfrak{E}_{2,p}$ is the field}
\Mis{2x253}{2}{277}{$-\gamma^{\frac{p^2-1}{8}}$}{$-\gamma^{-\frac{p^2-1}{8}}$}{the $(p+1)$th power of $\gamma^{\frac{p^2-1}{8}}$ is $-1$}
\Mis{2x254}{2}{279}{$\dfrac{-1}{\varrho^2-\varrho^{-2}}$, $\dfrac{1}{\varrho^2-\varrho^{-2}}$\vrule width0pt depth7.5pt\relax }{$\dfrac{1}{\varrho^2-\varrho^{-2}}$, $\dfrac{-1}{\varrho^2-\varrho^{-2}}$\vrule width0pt depth7.5pt\relax }{in the diagonal of $\chi$ in (12); see \S~58, (26)}
\Mis{2x255}{2}{280}{(6)}{(11)}{(6) belongs to $p=5$}
\Mis{2x256}{2}{294}{$j_{\lambda-1}$}{$j_{\lambda+1}$}{see (7)}
\Mis{2x257}{2}{295}{$j_{\nu+1}$}{$j_\nu$}{in (9); by \S~7, III.}
\Mis{2x258}{2}{296}{$r^{\text{ten}}$ Grades}{$s^{\text{ten}}$ Grades}{of the metacyclic equation; see (10)}
\Mis{2x259}{2}{303}{die $\alpha_i'$ aus den $\alpha_i$}{die $\alpha_i$ aus den $\alpha_i'$}{by \S~77, (7)}
\Mis{2x260}{2}{310}{$\Psi^\xi$}{$\Psi_\xi$}{as in what follows}
\Mis{2x261}{2}{311}{befriedigt werden}{befriedigt wird}{German}
\Mis{2x262}{2}{317}{die $(\xi')$, $(\eta')$, $(\zeta')$ bilden das zu $(\alpha)$ gehörige Tripel}{$(h)$, $(\xi')$, $(\eta')$, $(\zeta')$ bilden zusammen $(0)$ und das zu $(\alpha)$ gehörige Tripel}{one of $(\xi')$, $(\eta')$, $(\zeta')$ is then $(0)$}
\Mis{2x263}{2}{320}{$\psi_{1,1}$, $\psi_{0,1}$, $\psi_{1,0}$}{$\Psi_{1,1}$, $\Psi_{0,1}$, $\Psi_{1,0}$}{}
\Mis{2x264}{2}{320}{\S~80, (2)}{\S~80, 2.}{}
\Mis{2x265}{2}{324}{$y_1, y_2, y_2$}{$y_1, y_2, y_3$}{}
\Mis{2x266}{2}{326}{$x_2=0$}{$x_1=0$}{}
\Mis{2x267}{2}{331}{$a_1x_2$}{$a_2x_2$}{}
\Mis{2x268}{2}{339}{(5)}{(6)}{}
\Mis{2x269}{2}{343}{in einer der schon bestimmten Tripel}{in einem der schon bestimmten Tripel}{German}
\Mis{2x270}{2}{349}{$(1,2)\,(0,2)\,(1,0)$; $(2,1)\,(2,0)\,(0,1)$}{$(1,2)\,(2,0)\,(0,1)$; $(2,1)\,(0,2)\,(1,0)$}{in (2); the rows must be triples}
\Mis{2x271}{2}{376}{$\lambda$}{$\lambda_1$}{}
\Mis{2x272}{2}{382}{(1), (2)}{(4), (5)}{}
\Mis{2x273}{2}{384}{\S~100}{\S~99}{}
\Mis{2x274}{2}{391}{vom Doppeltangenten}{von Doppeltangenten}{German}
\Mis{2x275}{2}{405}{betrachet}{betrachtet}{German}
\Mis{2x276}{2}{408}{$x_{\nu-1}$}{$x_{n-1}$}{}
\Mis{2x277}{2}{412}{$\varepsilon_2\varphi$}{$\varepsilon_2\psi$}{in (4)}
\Mis{2x278}{2}{414}{$A$}{$B$}{$A$ is the alternating group}
\Mis{2x279}{2}{421}{$6,12,18,30$}{$6,12,18,24,30$}{}
\Mis{2x280}{2}{428}{$\dfrac{H^3}{f^2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{H^3}{f^5}$\vrule width0pt depth7.5pt\relax }{in (6)}
\Mis{2x281}{2}{428}{$-x_1^2+x_1x_2+x_2^2$}{$-x_1^2-x_1x_2+x_2^2$}{recalculated; it agrees with (4)}
\Mis{2x282}{2}{431}{$\eta(5\omega)+\varepsilon^\xi$}{$-\eta(5\omega)+\varepsilon^\xi$}{in (12); the terms with $\nu\equiv-1\pmod5$ give $-\eta(5\omega)$}
\Mis{2x283}{2}{431}{$\eta(5\omega)x$}{$-\eta(5\omega)x$}{in (13), likewise}
\Mis{2x284}{2}{432}{$\xi^2$}{$\xi^3$}{in the last term written out}
\Mis{2x285}{2}{432}{$F\left(\dfrac{11}{60},\dfrac{19}{60},\dfrac43\right)$, $F\left(\dfrac{11}{60},\dfrac{-1}{60},\dfrac13\right)$\vrule width0pt depth7.5pt\relax }{$F\left(\dfrac{31}{60},\dfrac{19}{60},\dfrac43\right)$, $F\left(\dfrac{11}{60},\dfrac{-1}{60},\dfrac23\right)$\vrule width0pt depth7.5pt\relax }{the exponents at $\xi=0,1,\infty$ must differ by $\dfrac13,\dfrac12,\dfrac15$. The quotient is not the root $x$ itself but, up to a constant factor, the linear function of $x$ that is $0$ and $\infty$ at two opposite threefold poles\vrule width0pt depth7.5pt\relax }
\Mis{2x286}{2}{433}{Kjób.}{Kjøb.}{Kjøbenhavn}
\Mis{2x287}{2}{446}{$\gamma\,\varepsilon^{-3}x_2$}{$\gamma\,\varepsilon^{-3}x_1$}{}
\Mis{2x288}{2}{446}{\S~115, (5), (16)}{\S~115, (5), (18)}{}
\Mis{2x289}{2}{447}{$\Theta$}{$\Theta^3$}{by \S.~115, (18); so also on the right in the two formulas that follow}
\Mis{2x290}{2}{448}{$\Theta$}{$\Theta^3$}{by \S.~115, (18)}
\Mis{2x291}{2}{451}{42}{28}{$168:6=28$; see \S.~120}
\Mis{2x292}{2}{458}{$-\alpha\beta\gamma(\alpha+\beta+\gamma)=\dfrac17$\vrule width0pt depth7.5pt\relax }{$-2\alpha\beta\gamma(\alpha+\beta+\gamma)=\dfrac27$\vrule width0pt depth7.5pt\relax }{from the square of $\alpha\beta+\beta\gamma+\gamma\alpha=0$}
\Mis{2x293}{2}{458}{$\dfrac1{42}$\vrule width0pt depth7.5pt\relax }{$-\dfrac1{49}$\vrule width0pt depth7.5pt\relax }{from (6) with these values}
\Mis{2x294}{2}{460}{$x_1^6x_2^2$}{$x_1^6x_3^2$}{in (4); by calculation from (3)}
\Mis{2x295}{2}{462}{$f(a\Delta^2+bf^3)$}{$f^2(a\Delta^2+bf^3)$}{the degree is 20}
\Mis{2x296}{2}{469}{dem einem Gliede}{dem einen Gliede}{German}
\Mis{2x297}{2}{470}{$7+3\sqrt{-7}$}{$7-3\sqrt{-7}$}{in the coefficient of $h^3$; recalculated}
\Mis{2x298}{2}{470}{$167-7\sqrt{-7}$}{$131-7\sqrt{-7}$}{in the coefficient of $gh^2$; recalculated}
\Mis{2x299}{2}{470}{\S~126}{\S~124}{}
\Mis{2x300}{2}{477}{$\lambda_5$}{$\lambda_i$}{}
\Mis{2x301}{2}{482}{(2)}{(3)}{}
\Mis{2x302}{2}{483}{irgend einer Permutation}{irgend eine Permutation}{German}
\Mis{2x303}{2}{484}{übergeht}{übergehen}{German}
\Mis{2x304}{2}{485}{$\partial\xi_1^2\,\xi_2$}{$\partial\xi_1^2\,\partial\xi_2$}{}
\Mis{2x305}{2}{492}{enthält}{erhält}{German}
\Mis{2x306}{2}{501}{Functionen $R$}{Functionen in $R$}{}
\Mis{2x307}{2}{505}{\S~136, 2.}{\S~136, 1.}{}
\Mis{2x308}{2}{505}{$R$}{$\overline{R}$}{$\Phi_1$ and $\Phi_2$ have rational functionals as coefficients}
\Mis{2x309}{2}{507}{4.}{6.}{}
\Mis{2x310}{2}{509}{nnd}{und}{German}
\Mis{2x311}{2}{509}{eine ganze Zahl}{ein ganzes Functional}{}
\Mis{2x312}{2}{511}{8.}{9.}{}
\Mis{2x313}{2}{513}{\S~138, 7.}{\S~138, 10.}{}
\Mis{2x314}{2}{517}{$N_a(\beta)$}{$N_a(\alpha)$}{twice}
\Mis{2x315}{2}{519}{ein gemeinsames Multiplum}{das kleinste gemeinsame Multiplum}{with any other common multiple the statement that follows is not true}
\Mis{2x316}{2}{521}{von den Variablen $t$}{von der Variablen $t$}{German}
\Mis{2x317}{2}{524}{eine mit $\omega$ associirte Zahl $\omega_1$}{ein mit $\omega$ associirtes Functional $\omega_1$}{$\omega_1$ need not be a number; Weber often says ``Zahl'' for a functional, but here the difference matters}
\Mis{2x318}{2}{524}{eine ganze Zahl}{ein ganzes Functional}{likewise}
\Mis{2x319}{2}{524}{Die ganze Zahl $\varphi$; associirte Zahl}{Das ganze Functional $\varphi$; associirtes Functional}{likewise}
\Mis{2x320}{2}{531}{Coefficienten}{Coëfficienten}{German}
\Mis{2x321}{2}{534}{$h_1'\,\omega_2$}{$h_2'\,\omega_2$}{in (7)}
\Mis{2x322}{2}{536}{Die Grundform $\tau$}{Die Basisform $\tau$}{as before}
\Mis{2x323}{2}{537}{\S~137, 8.}{\S~137, (8)}{}
\Mis{2x324}{2}{545}{von $a$ durch $l$}{von $l$ durch $a$}{}
\Mis{2x325}{2}{551}{(1)}{(4)}{}
\Mis{2x326}{2}{556}{$N_a(\alpha)<Rk^n<RN_a(\mu)$}{$N_a(\alpha)\leqq Rk^n\leqq RN_a(\mu)$}{in (6), and accordingly $N_a(\varphi)\leqq R$ in (8); in the field of rational numbers, with $\mu=k$, equality holds}
\Mis{2x327}{2}{561}{$R_n$}{$R_\xi$}{}
\Mis{2x328}{2}{562}{endliche Gebiete}{endlichen Gebiete}{German}
\Mis{2x329}{2}{562}{1891}{1841}{}
\Mis{2x330}{2}{564}{(11)}{(16)}{}
\Mis{2x331}{2}{564}{obere Grenze}{untere Grenze}{of $K_n$}
\Mis{2x332}{2}{565}{(22) und (23)}{(23) und (24)}{}
\Mis{2x333}{2}{565}{0,636; 0,404}{0,637; 0,406}{$\dfrac2\pi=0{,}6366\ldots$; so also in (25)\vrule width0pt depth7.5pt\relax }
\Mis{2x334}{2}{567}{$\pm N_a(\varphi)^2\Delta$}{$N_a(\varphi)^2\Delta$}{in (5); the square of the determinant has the sign of $\Delta$}
\Mis{2x335}{2}{568}{$0{,}404$}{$0{,}406$}{as in \S~155, (25); $\dfrac4{\pi^2}=0{,}40528\ldots$\vrule width0pt depth7.5pt\relax }
\Mis{2x336}{2}{568}{$S\,|\eta|^2$}{$S\,|\beta|^2$}{in (12); in what follows $\eta$ stands for this number $\beta$}
\Mis{2x337}{2}{569}{$\mu-\nu$}{$n-\nu$}{in the exponent; corrected by Weber, p.~796}
\Mis{2x338}{2}{569}{keiner}{kleiner}{German}
\Mis{2x339}{2}{569}{$0{,}404$}{$0{,}406$}{in (15), likewise}
\Mis{2x340}{2}{571}{$\omega_p^{p^2}$}{$\omega_n^{p^2}$}{}
\Mis{2x341}{2}{574}{nnd}{und}{German}
\Mis{2x342}{2}{575}{$P'''(\tau)$}{$P'''(t)$}{}
\Mis{2x343}{2}{577}{$\Phi_2(t)$}{$\Phi_2(\tau)$}{see (28)}
\Mis{2x344}{2}{579}{$F'(\tau')$}{$F'(\tau)$}{}
\Mis{2x345}{2}{579}{Function in $R$}{Function in $\Omega$}{the coefficients of $F'(\tau)$ contain the $\omega_i$}
\Mis{2x346}{2}{580}{$F_1(\tau)$}{$\Phi(\tau)$}{in (11)}
\Mis{2x347}{2}{580}{die Grundform $F'(\tau)$}{das Grundfunctional $F'(\tau)$}{as before}
\Mis{2x348}{2}{589}{Ideal}{Primideal}{}
\Mis{2x349}{2}{590}{$\mathfrak{P}$}{$\mathfrak{p}$}{}
\Mis{2x350}{2}{592}{$\gamma^{P^f-1}$}{$\gamma^{P^{f-1}}$}{twice; corrected by Weber, p.~796}
\Mis{2x351}{2}{594}{$\gamma^{P^f-1}$}{$\gamma^{P^{f-1}}$}{in (7)}
\Mis{2x352}{2}{596}{$\mathfrak{p}^{\nu-2}$}{$\mathfrak{p}^{\nu+2}$}{the exponent of (17)}
\Mis{2x353}{2}{597}{$g_2-2$}{$g_2-1$}{in the exponent}
\Mis{2x354}{2}{598}{$\Phi$}{$\Psi$}{}
\Mis{2x355}{2}{598}{Ideal $\mathfrak{p}'$}{Primideal $\mathfrak{p}'$}{}
\Mis{2x356}{2}{599}{$X_r$}{$X_r'$}{}
\Mis{2x357}{2}{599}{Körpers}{der Gruppe}{}
\Mis{2x358}{2}{599}{$\varphi_{r,e_r}$}{$\varphi_{r,e_r}'$}{in (4)}
\Mis{2x359}{2}{600}{$\varphi_{r,s}$}{$\varphi_{r,s}'$}{see (4)}
\Mis{2x360}{2}{606}{$(x^2-\Delta:4p)$}{$(x^2-\Delta):4p$}{}
\Mis{2x361}{2}{607}{$a_{1,}$}{$a_{1,2}$}{}
\Mis{2x362}{2}{611}{\S~166, (13)}{\S~166, (14)}{}
\Mis{2x363}{2}{612}{$\eta$}{$\eta'$}{}
\Mis{2x364}{2}{619}{$x^{m_1}-1$}{$(-1)^{m_1-1}(x^{m_1}-1)$}{this is needed for $q=2$: the numbers $r^{sm_2}$ on the right-hand side have the product $(-1)^{m_1-1}$}
\Mis{2x365}{2}{619}{$(-1)^{m_1}$}{$-1$}{in (9), for every $q$, since $\prod_s(1-r^{1+sm_2})=1-r^{m_1}$; (10) is not affected, $\mu$ being even}
\Mis{2x366}{2}{621}{Discirminante}{Discriminante}{German}
\Mis{2x367}{2}{622}{\S.\,164}{\S.\,169}{}
\Mis{2x368}{2}{623}{$f$}{$p$}{}
\Mis{2x369}{2}{624}{$\mathfrak{A}\xi$}{$\mathfrak{A}\xi_e$}{at the end of (5)}
\Mis{2x370}{2}{625}{Primfactoren $p$}{Primfactoren von $p$}{German}
\Mis{2x371}{2}{628}{$m$}{$\mu$}{see p.~622}
\Mis{2x372}{2}{630}{$P_{\xi_i^{-1}}$}{$P_{\xi_i^{-1}}(r)$}{}
\Mis{2x373}{2}{631}{$k$}{$\mathfrak{p}$}{}
\Mis{2x374}{2}{634}{Binominalcoëfficient}{Binomialcoëfficient}{German}
\Mis{2x375}{2}{634}{$\mathfrak{p}_{\varkappa'}$}{$\mathfrak{p}_{n'}$}{}
\Mis{2x376}{2}{646}{$\sum_{1,\,\mu-1}^{s}$}{$\sum_{0,\,\mu-1}^{s}$}{on the right-hand side}
\Mis{2x377}{2}{651}{$\mathfrak{A},\mathfrak{B}$ und $\mathfrak{A}',\mathfrak{B}'$}{$\mathfrak{A}$ und $\mathfrak{A}'$}{$\mathfrak{B}$ and $\mathfrak{B}'$ do not occur in this proof}
\Mis{2x378}{2}{653}{$x_0+x_q+x_{2q}+\cdots+x_{m-q}$}{$x_0+x_{m'}+x_{2m'}+\cdots+x_{m-m'}$, where $m'=mq^{-1}$}{$y_0$ has $mq^{-1}$ conjugate values; for $m=q^2$ the two sums agree}
\Mis{2x379}{2}{658}{Zahl $\Omega_m$}{Zahl in $\Omega_m$}{German}
\Mis{2x380}{2}{664}{$E\left(\dfrac{n t_2}{m}\right)$\vrule width0pt depth7.5pt\relax }{$E\left(\dfrac{n t_2}{m'}\right)$\vrule width0pt depth7.5pt\relax }{on the right of the last formula}
\Mis{2x381}{2}{665}{$E\left(\dfrac{nt_2}{m}\right)$\vrule width0pt depth7.5pt\relax }{$E\left(\dfrac{nt_2}{m'}\right)$\vrule width0pt depth7.5pt\relax }{as on the page before}
\Mis{2x382}{2}{673}{$0{,}404$}{$0{,}406$}{as in \S~155, (25)}
\Mis{2x383}{2}{679}{(3)}{(4)}{}
\Mis{2x384}{2}{684}{$x,y$ beide gerade oder beide ungerade}{für $m\equiv3$ $x,y$ beide gerade oder beide ungerade, für $m\equiv0$ aber $x$ gerade}{for $m=4$ the units $\pm i$ belong to $x=0$, $y=\pm1$}
\Mis{2x385}{2}{685}{verhandenen}{vorhandenen}{German}
\Mis{2x386}{2}{686}{von ganzen Zahlen}{nicht associirter ganzer Zahlen}{there may be infinitely many units; so also in what follows only one of the associated numbers counts (see \S~190)}
\Mis{2x387}{2}{691}{\S~189, (4), (16)}{\S~189, (3), (16)}{}
\Mis{2x388}{2}{695}{Schwankung}{Schwankungen}{German}
\Mis{2x389}{2}{699}{$\mu_n^{s-1}$}{$\mu_n^s$}{in (13); see 3.~and \S.~192, (1)}
\Mis{2x390}{2}{700}{$a_s$}{$a_n$}{}
\Mis{2x391}{2}{700}{$\gamma_s$}{$\gamma^s$}{}
\Mis{2x392}{2}{701}{$\gamma_s$}{$\gamma^s$}{in (20)}
\Mis{2x393}{2}{701}{$+D_1=C_1$}{$-D_1=C_1-\gamma\log\gamma$}{in (20), by (19); $C_1$ is the limit of $S-\dfrac{\gamma}{s-1}$, and $\dfrac{\gamma^s-\gamma}{s-1}$ has the limit $\gamma\log\gamma$\vrule width0pt depth7.5pt\relax }
\Mis{2x394}{2}{702}{\S.\,185, (11)}{\S.\,190, (11)}{}
\Mis{2x395}{2}{704}{jede Primzahl $p$}{jede nicht in der Grundzahl aufgehende Primzahl $p$}{in the field $R(i)$ the number 2 occurs only once; as has just been said, a finite number of prime ideals does not matter}
\Mis{2x396}{2}{707}{$\varepsilon=-1$}{$\varepsilon=\pm1$ passend}{if $\alpha$ is odd and $\Theta^\beta=-1$, one must take $\varepsilon=+1$; for example, for $m=8$, $n=3$}
\Mis{2x397}{2}{710}{$-\dfrac{i\pi(m-2s)}{2m}$\vrule width0pt depth7.5pt\relax }{$+\dfrac{i\pi(m-2s)}{2m}$\vrule width0pt depth7.5pt\relax }{in (5); see the remark}
\Mis{2x398}{2}{710}{$+\dfrac{i\pi s}{m}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{i\pi s}{m}$\vrule width0pt depth7.5pt\relax }{in (8); see the remark}
\Mis{2x399}{2}{710}{$-\dfrac{i\pi s}{m}$\vrule width0pt depth7.5pt\relax }{$+\dfrac{i\pi s}{m}$\vrule width0pt depth7.5pt\relax }{in (9); see the remark}
\Mis{2x400}{2}{711}{$X_2=-\dfrac{i\pi}{m^2}\sum$\vrule width0pt depth7.5pt\relax }{$X_2=\dfrac{i\pi}{m^2}\sum$\vrule width0pt depth7.5pt\relax }{in (12); see the remark}
\Mis{2x401}{2}{718}{$X_2=\dfrac{-\pi}{4}$, $X_3=\dfrac{-\pi}{2\sqrt2}$\vrule width0pt depth7.5pt\relax }{$X_2=\dfrac{\pi}{4}$, $X_3=\dfrac{\pi}{2\sqrt2}$\vrule width0pt depth7.5pt\relax }{for example $1-\dfrac13+\dfrac15-\cdots=\dfrac\pi4$\vrule width0pt depth7.5pt\relax }
\Mis{2x402}{2}{720}{$X_2=-\dfrac{i\pi}{m^2}\sum$\vrule width0pt depth7.5pt\relax }{$X_2=\dfrac{i\pi}{m^2}\sum$\vrule width0pt depth7.5pt\relax }{in (9), as in \S~194, (12)}
\Mis{2x403}{2}{722}{$X_2=\dfrac{i\pi}{m}\sum$\vrule width0pt depth7.5pt\relax }{$X_2=-\dfrac{i\pi}{m}\sum$\vrule width0pt depth7.5pt\relax }{by (9) with the right sign}
\Mis{2x404}{2}{722}{$X_2=\dfrac{i\pi}{m}$\vrule width0pt depth7.5pt\relax }{$X_2=-\dfrac{i\pi}{m}$\vrule width0pt depth7.5pt\relax }{in (16), likewise}
\Mis{2x405}{2}{723}{$(-1)^\nu$}{$(-1)^\alpha$}{in (6), 2.}
\Mis{2x406}{2}{723}{$X_2=\dfrac{i\pi}{m}$\vrule width0pt depth7.5pt\relax }{$X_2=-\dfrac{i\pi}{m}$\vrule width0pt depth7.5pt\relax }{likewise; (4) stands, because the number $\nu'$ of the factors is even}
\Mis{2x407}{2}{724}{$=1$}{$=\pm1$}{}
\Mis{2x408}{2}{726}{$\mu$}{$\nu$}{as in \S.~200}
\Mis{2x409}{2}{728}{$(r,r^{5^\beta})$}{$(r,r^5)$}{the substitution $(r,r^{5^\beta})$ leads from the first row to the one with $\lambda_\beta$ at its head}
\Mis{2x410}{2}{730}{(10)}{(11)}{(10) is the regulator}
\Mis{2x411}{2}{730}{(10) oder (11)}{(11) oder (12)}{likewise}
\Mis{2x412}{2}{731}{(10) und (11)}{(11) und (12)}{likewise}
\Mis{2x413}{2}{731}{Wurzeln der Einheiten}{Wurzeln der Einheit}{in the title of Reuschle's book}
\Mis{2x414}{2}{733}{$e_0\equiv e_{\nu''+1}$}{$e_0\equiv e_{\nu''}$}{in (19)}
\Mis{2x415}{2}{733}{$5^{\nu''}\equiv1+\nu+\mu\pmod m$}{$5^{\nu''}\equiv1+\nu+\mu\pmod m$ für $m>16$}{for $m=16$ it is $5\equiv1+\nu$; the sign in (17) then changes for every $\beta$, and the proof stands}
\Mis{2x416}{2}{740}{$a_{\nu,k}$}{$a_{i,k}$}{$\nu$ is a fixed number}
\Mis{2x417}{2}{743}{Satz 2.}{Satz 5.}{}
\Mis{2x418}{2}{750}{$\beta_\nu$ von $\alpha_\nu^{(\nu)}$ verschieden}{$\beta_\nu$ von $\alpha_\nu^{(\nu)}$ verschieden und nicht von einer Stelle an immer gleich 9}{otherwise $\eta$ might be the second form of a finite decimal fraction that occurs in $\Omega$}
\Mis{2x419}{2}{755}{$pA_{p+1}$}{$pA_p$}{}
\Mis{2x420}{2}{758}{$e^{a_1},\ e^{a_2},\ \ldots,\ e^{a_\mu}$}{$e^{\alpha_1},\ e^{\alpha_2},\ \ldots,\ e^{\alpha_\mu}$}{in (4)}
\Mis{2x421}{2}{761}{$\gamma_r$}{$\gamma_t$}{in (3)}
\Mis{2x422}{2}{762}{(1)}{I.}{}
\Mis{2x423}{2}{765}{$P(x)$}{$P$}{in \S.~205, (12), $P$ does not depend on $x$}
\Mis{2x424}{2}{766}{$C_p$}{$C_m$}{}
\Mis{2x425}{2}{767}{$\dfrac12\sin\dfrac x2$\vrule width0pt depth7.5pt\relax }{$2\sin\dfrac x2$\vrule width0pt depth7.5pt\relax }{}
\Mis{2x426}{2}{774}{(14)}{(15)}{}
\Mis{2x427}{2}{775}{$\Phi(x)=1$}{$\Phi(x)=0$}{}
\Mis{2x428}{2}{779}{$\dfrac1m\dfrac{\Gamma'}{\Gamma}\left(\dfrac am\right)$\vrule width0pt depth7.5pt\relax }{$-\dfrac1m\left[\dfrac{\Gamma'}{\Gamma}\left(\dfrac am\right)+\log m\right]$\vrule width0pt depth7.5pt\relax }{in the note; by \S.~191, (20)}
\Mis{2x429}{2}{780}{$u_{\nu-1}$}{$a_{\nu-1}$}{}
\Mis{2x430}{2}{782}{$\log$}{$-\log$}{before the first series}
\Mis{2x431}{2}{786}{I, 107}{II, 107}{}
\Mis{2x432}{2}{790}{Daniell}{Daniel}{German}
\Mis{2x433}{2}{790}{1, 3}{I, 3}{page~3 of Volume~I}
\Mis{2x434}{2}{793}{1, 482, 506}{I, 482, 506}{pages of Volume~I}
\Mis{2x435}{2}{794}{Gleichnngen}{Gleichungen}{German}
\Mis{2x436}{2}{794}{Functioaen}{Functionen}{German}
\Mis{2x437}{2}{795}{in $\varphi(\alpha_m)$}{und $\varphi(\alpha_m)$}{in the note on Volume~I, p.~344}
\Mis{3x438}{3}{9}{drei der Größe}{drei der Größen}{German}
\Mis{3x439}{3}{12}{könnnen}{können}{German}
\Mis{3x440}{3}{12}{$\sqrt{\pm(xx_1)(xx_2)(xx_3)(xx_4)}$}{$\sqrt{\mp(xx_1)(xx_2)(xx_3)(xx_4)}$}{in (8); by (6), $\sqrt\alpha\sqrt\beta=\mp c$}
\Mis{3x441}{3}{14}{$y_3$}{$g_3$}{}
\Mis{3x442}{3}{15}{$z^3-g_2z-g_3$}{$4z^3-g_2z-g_3$}{}
\Mis{3x443}{3}{15}{$1-\varkappa^2-\varkappa^4$}{$1-\varkappa^2+\varkappa^4$}{}
\Mis{3x444}{3}{15}{$=1$ annehmen können}{$=-\varkappa^2$ annehmen müssen}{so also in the display that follows; see the remark}
\Mis{3x445}{3}{16}{(6)}{(8)}{}
\Mis{3x446}{3}{16}{$a_0z_4$}{$a_0x_4$}{}
\Mis{3x447}{3}{16}{$f(xy)$}{$f(x,y)$}{in (13)}
\Mis{3x448}{3}{16}{$1$, $\dfrac{-1}{\varkappa^2}$, $\dfrac{\varkappa'^2}{\varkappa^2}$\vrule width0pt depth7.5pt\relax }{$-\varkappa^2$, $1$, $-\varkappa'^2$}{the values of $a_0U$, $a_0V$, $a_0W$; in the line before, $a_0x_4=-\varkappa^2$}
\Mis{3x449}{3}{16}{$\mu\dfrac{\varkappa^2-2}{\varkappa^2}$, $\mu\dfrac{1-2\varkappa^2}{\varkappa^2}$, $\mu\dfrac{1+\varkappa^2}{\varkappa^2}$\vrule width0pt depth7.5pt\relax }{$\mu(2-\varkappa^2)$, $\mu(2\varkappa^2-1)$, $-\mu(1+\varkappa^2)$}{the values of $e_1$, $e_2$, $e_3$; only so is $4e_1e_2e_3=g_3$, as in (9)}
\Mis{3x450}{3}{16}{$\dfrac{3\mu}{\varkappa^2}\left(\dfrac{\varkappa^2+1}{3}-\dfrac1x\right)$\vrule width0pt depth7.5pt\relax }{$3\mu\left(\dfrac1x-\dfrac{\varkappa^2+1}{3}\right)$\vrule width0pt depth7.5pt\relax }{in (11)}
\Mis{3x451}{3}{18}{(16)}{(17)}{}
\Mis{3x452}{3}{18}{$4\sqrt{4x^3-g_2x-g_3}^{\,3}$}{$32\sqrt{4x^3-g_2x-g_3}^{\,3}$}{in (22); for large $x$, $z$ is nearly $\dfrac14x$, and $T$ begins with $64x^6$\vrule width0pt depth7.5pt\relax }
\Mis{3x453}{3}{20}{$\dfrac{x_1}{x_4}$\vrule width0pt depth7.5pt\relax }{$\dfrac{x_1}{x_3}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x454}{3}{21}{$3\,\dfrac{\Delta\,dJ-2J\,d\Delta}{K}$\vrule width0pt depth7.5pt\relax }{$\dfrac13\,\dfrac{\Delta\,dJ-2J\,d\Delta}{K}$\vrule width0pt depth7.5pt\relax }{in (7), because of the factor $\dfrac19$ in $K$\vrule width0pt depth7.5pt\relax }
\Mis{3x455}{3}{22}{$3m^2r^4\Delta^4$}{$3m^2r^4\Delta^2$}{}
\Mis{3x456}{3}{23}{$\dfrac{1}{\sqrt3}$\vrule width0pt depth7.5pt\relax }{$\dfrac{1}{3\sqrt3}$\vrule width0pt depth7.5pt\relax }{in (10), from (7) with $\dfrac13$, (8) and (9)\vrule width0pt depth7.5pt\relax }
\Mis{3x457}{3}{25}{$\Phi=|\ \cdots\ |$}{$\Phi=-|\ \cdots\ |$}{in (11), and so for $\Psi$ also; for the canonical form the determinant has the opposite sign to (14)}
\Mis{3x458}{3}{26}{$\beta_1=0$, $\alpha_2=0$, $\alpha_4=0$}{$\beta_1=0$, $\alpha_2=0$}{with $\alpha_4=0$ both functions vanish}
\Mis{3x459}{3}{27}{$\alpha_1\Phi-\beta_1\Psi$}{$\beta_1\Phi-\alpha_1\Psi$}{in (20), and so in all four lines; by (19) with $m=\beta_1$, $n=-\alpha_1$}
\Mis{3x460}{3}{28}{$K_2$}{$K^2$}{corrected by Weber, p.~733; in (23)}
\Mis{3x461}{3}{28}{$f(\Phi,-\Psi)$}{$f(\Psi,-\Phi)$}{in (21), (23) and before (24), by (20); in (21) then $a_0\Psi^4-a_1\Psi^3\Phi+a_2\Psi^2\Phi^2-a_3\Psi\Phi^3+a_4\Phi^4$}
\Mis{3x462}{3}{28}{$\dfrac{\partial^2f}{\partial\Phi^2}$, $-\dfrac{\partial^2f}{\partial\Phi\,\partial\Psi}$; $\dfrac{\partial^2f}{\partial\Psi\,\partial\Phi}$, $-\dfrac{\partial^2f}{\partial\Psi^2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{\partial^2f}{\partial\Psi^2}$, $-\dfrac{\partial^2f}{\partial\Psi\,\partial\Phi}$; $-\dfrac{\partial^2f}{\partial\Phi\,\partial\Psi}$, $\dfrac{\partial^2f}{\partial\Phi^2}$\vrule width0pt depth7.5pt\relax }{the two rows of $H$ in (24); those of $T$ are $f'(\Psi)$, $f'(-\Phi)$ and $H'(\Psi)$, $H'(-\Phi)$}
\Mis{3x463}{3}{29}{$x_2\,dx_4$}{$x_4\,dx_3$}{}
\Mis{3x464}{3}{29}{$\int F(x,y,z)$, $x_4^2\,\dfrac{F(x_1,x_2,x_3,x_4)}{\varphi_1\psi_2-\varphi_2\psi_1}$\vrule width0pt depth7.5pt\relax }{$-\int F(x,y,z)$, $-x_4^2\,\dfrac{F(x_1,x_2,x_3,x_4)}{\varphi_1\psi_2-\varphi_2\psi_1}$\vrule width0pt depth7.5pt\relax }{$dz=\dfrac{x_4\,dx_3-x_3\,dx_4}{x_4^2}$; the integral that follows stands as printed\vrule width0pt depth7.5pt\relax }
\Mis{3x465}{3}{29}{$\sqrt{f(\Phi,-\Psi)}$}{$\sqrt{f(\Psi,-\Phi)}$}{in (27), by (23); in the next sentence $x,y$ are then to be replaced by $\Psi,-\Phi$, and the root in the last formula has the opposite sign to that of \S~5, (18)}
\Mis{3x466}{3}{30}{$d\xi$}{$d\eta$}{the second time, in $dV$}
\Mis{3x467}{3}{33}{$V:\lambda^2$}{$\lambda^2V$}{}
\Mis{3x468}{3}{37}{$b'\xi$}{$b'\eta$}{}
\Mis{3x469}{3}{37}{$z=-\dfrac{\zeta[(v^2+2vu^3)+u^6\zeta]^2}{[v^2+(u^6+2vu^3)\zeta]^2}$\vrule width0pt depth7.5pt\relax }{$z=\dfrac{\zeta[(v^2+2vu^3)+u^6\zeta]^2}{[v^2+(u^6+2vu^3)\zeta]^2}$\vrule width0pt depth7.5pt\relax }{by (2) and (8)}
\Mis{3x470}{3}{42}{$a_3x^2$}{$a_3x$}{}
\Mis{3x471}{3}{42}{$\dfrac{a_2}{2}S_1$\vrule width0pt depth7.5pt\relax }{$\dfrac{a_1}{2}S_1$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x472}{3}{42}{$S_0$ und $S_{-1}$}{$S_0$ und $S_1$}{for $a=0$ the function $Q$ is linear in $x$}
\Mis{3x473}{3}{48}{$\sqrt{1-x_2}$}{$\sqrt{1-x_1}$}{}
\Mis{3x474}{3}{50}{sin}{sind}{German}
\Mis{3x475}{3}{50}{(1)}{(2)}{$u$ stands only in the integral (2)}
\Mis{3x476}{3}{51}{$\cn(n+4K)$}{$\cn(u+4K)$}{}
\Mis{3x477}{3}{51}{$\sn^2\varphi$}{$\sin^2\varphi$}{in the integral for $K'$}
\Mis{3x478}{3}{51}{$i\,du$, $du$}{$2i\,du$, $2\,du$}{by (1) and (2), $u=\dfrac12\int\dfrac{dz}{\sqrt{z(1-z)(1-\varkappa^2z)}}$\vrule width0pt depth7.5pt\relax }
\Mis{3x479}{3}{52}{$2iK$}{$2iK'$}{}
\Mis{3x480}{3}{56}{$\beta_3$}{$\beta_2$}{twice}
\Mis{3x481}{3}{59}{périodisch}{periodisch}{German}
\Mis{3x482}{3}{61}{$2a$}{$2u$}{in $e_2$}
\Mis{3x483}{3}{63}{$2\pi i\,a_2$, $2\pi i\,a_1$}{$2\pi i\,a_2\,du$, $2\pi i\,a_1\,du$}{}
\Mis{3x484}{3}{65}{$+\pi i(b_1n_1+\cdots)$}{$+(b_1n_1+\cdots)$}{in (16)}
\Mis{3x485}{3}{65}{$a_1n_1n_2\omega_1+a_2n_1n_2\omega_2$}{$a_1n_1n_2\omega_2+a_2n_1n_2\omega_1$}{by (10)}
\Mis{3x486}{3}{70}{$e^{-\frac{1}{4\pi i}\int\varphi(\omega)\,d\omega}$}{$e^{\frac{1}{4\pi i}\int\varphi(\omega)\,d\omega}$}{so that \S\,20, (4) holds}
\Mis{3x487}{3}{72}{$(-1)^{\nu+1}\,i$}{$(-1)^{\nu}\,i$}{in (4), by (1) with $\nu=1$, $\mu=0$}
\Mis{3x488}{3}{73}{$\vartheta_{11}$}{$\vartheta_{00}$}{in (8), last function of the fourth row}
\Mis{3x489}{3}{73}{(3), (4)}{(3), (6)}{(4) says nothing about $-v$}
\Mis{3x490}{3}{77}{$\dfrac12$\vrule width0pt depth7.5pt\relax }{$\dfrac{1+\omega}{2}$\vrule width0pt depth7.5pt\relax }{the third value}
\Mis{3x491}{3}{79}{$(-1)^{g_2}A_2$, $(-1)^{g_1}A_3$}{$(-1)^{g_1}A_2$, $(-1)^{g_2}A_3$}{by \S~20: $\vartheta_{01}$ changes its sign with the period $\omega$, $\vartheta_{10}$ with the period 1}
\Mis{3x492}{3}{80}{$\omega_1$}{$\omega$}{twice}
\Mis{3x493}{3}{80}{$(-1)^{g_1g_2'+g_2g_1'+g_1'g_2'}$}{$(-1)^{g_1g_2'+g_2g_1'}$}{by \S~21, (2), (3); only so does $v_1=v_2=v_3=v_4=\dfrac12$ with $g_1'=g_2'=1$ lead to $\vartheta_{00}^4=\vartheta_{01}^4+\vartheta_{10}^4$\vrule width0pt depth7.5pt\relax }
\Mis{3x494}{3}{81}{$\vartheta''_{g_1,g_1}$}{$\vartheta''_{g_1,g_2}$}{}
\Mis{3x495}{3}{81}{$(-1)^{g_1+g_2}$}{$(-1)^{g_1+g_2+g_1g_2}$}{$\vartheta_{11}$ is an odd function}
\Mis{3x496}{3}{81}{dieser Funktion}{dieser Funktionen}{}
\Mis{3x497}{3}{82}{Fundamentformeln}{Fundamentalformeln}{German}
\Mis{3x498}{3}{85}{$q^{4\nu-1}$}{$q^{4\nu-2}$}{in (7)}
\Mis{3x499}{3}{86}{$c^{2\pi iv\nu}$}{$e^{2\pi iv\nu}$}{}
\Mis{3x500}{3}{92}{$-\omega''<v<\omega''$}{$-\omega''<v''<\omega''$}{}
\Mis{3x501}{3}{92}{$q\,e^{2\pi iv}$}{$q^2\,e^{\pm2\pi iv}$}{the smallest $m$ is 2; this gives the limits that follow}
\Mis{3x502}{3}{93}{$e^{-\pi ia'_2(2u+\omega'_2)+b'_2}$}{$e^{-\pi i[a'_2(2u+\omega'_2)+b'_2]}$}{in (1)}
\Mis{3x503}{3}{94}{$T'(u,\omega_1,\omega_2)$}{$T(u,\omega_1,\omega_2)$}{see (9)}
\Mis{3x504}{3}{96}{$a, b, c, d$}{$a, b, c, \partial$}{}
\Mis{3x505}{3}{101}{$L$}{$\mathfrak{L}$}{the group}
\Mis{3x506}{3}{102}{$A^{\pm\delta^\nu}$}{$A^{\pm\delta^{(\nu)}}$}{}
\Mis{3x507}{3}{106}{$\vartheta_{11}$}{$\vartheta_{10}$}{in the product on the right}
\Mis{3x508}{3}{111}{$\vartheta_{01}$}{$\vartheta_{10}$}{in (4), third factor}
\Mis{3x509}{3}{111}{$\vartheta_{01}\left(\dfrac{\nu}{n}\pm u\right)$\vrule width0pt depth7.5pt\relax }{$\vartheta_{10}\left(\dfrac{\nu}{n}\pm u\right)$\vrule width0pt depth7.5pt\relax }{in (7)}
\Mis{3x510}{3}{117}{$-1)=(1,1)]$}{$-1]=(1,1)$}{}
\Mis{3x511}{3}{119}{$\sigma\bigl(\dfrac{\omega_1}2\bigr).$\vrule width0pt depth7.5pt\relax }{$\sigma\bigl(\dfrac{\omega_1}2\bigr),$\vrule width0pt depth7.5pt\relax }{in (16), a full stop for a comma; German}
\Mis{3x512}{3}{122}{$\alpha_4\mathfrak{A}'$}{$\alpha_5\mathfrak{A}'$}{$\alpha_3\mathfrak{A}'=\alpha_4\mathfrak{A}'$}
\Mis{3x513}{3}{124}{$\lambda u_1$}{$\lambda u$}{corrected by Weber, p.~733; in (8), four times}
\Mis{3x514}{3}{131}{$v'=\dfrac{1+\omega'}{2}$\vrule width0pt depth7.5pt\relax }{$v'+\dfrac{1+\omega'}{2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x515}{3}{131}{$(g_1,g_2)=(00),(01),(10)$ gehörigen Charakteristiken $(g_1',g_2')$}{$(g_1',g_2')=(00),(01),(10)$ gehörigen Charakteristiken $(g_1,g_2)$}{the table of \S~36 is to be read in this sense; it makes a difference for the classes III and VI}
\Mis{3x516}{3}{132}{$\vartheta_{01}^{\frac{n-1}{2}}$}{$\vartheta_{10}^{\frac{n-1}{2}}$}{in (9), the last factor}
\Mis{3x517}{3}{137}{von der Größe}{von den Größen}{German}
\Mis{3x518}{3}{140}{$\sqrt{1-\xi}$}{$\sqrt{1-\zeta}$}{in the line of (20)}
\Mis{3x519}{3}{141}{$t(v,2K,2K')$}{$t(v,2K,2iK')$}{}
\Mis{3x520}{3}{142}{$e^{\frac{n^2\pi i}{4}\frac{K'}{K}-\cdots}$}{$e^{\frac{n^2\pi}{4}\frac{K'}{K}-\cdots}$}{in (9), by (3) with $n=1$}
\Mis{3x521}{3}{144}{$\operatorname{ns}^2u$}{$\sn^2u$}{in (13)}
\Mis{3x522}{3}{145}{$i$}{$\dfrac{i}{\varkappa}$\vrule width0pt depth7.5pt\relax }{in (21), the limit of $\sn u:\dn u$}
\Mis{3x523}{3}{145}{$\dfrac{i\varkappa'}{\varkappa}\dfrac{1}{\cn u}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{i\varkappa'}{\varkappa}\dfrac{1}{\cn u}$\vrule width0pt depth7.5pt\relax }{in (19) and in the table, by (18) applied to $u+K$}
\Mis{3x524}{3}{147}{$L'=(1+\varkappa)K'$}{$2L'=(1+\varkappa)K'$}{in (26)}
\Mis{3x525}{3}{152}{\S\,43 (3), (15)}{\S\,42 (3), (15)}{\S.~43 has only (1) to (11)}
\Mis{3x526}{3}{156}{$v$}{$0$}{in (22), the lower limit}
\Mis{3x527}{3}{163}{$\cos\pi u$}{$\cos2\pi u$}{in (1)}
\Mis{3x528}{3}{164}{$1:\cotg\pi a$}{$\cotg\pi a$}{the term of (1) that becomes infinite for $a=0$}
\Mis{3x529}{3}{164}{$-4i\sum$}{$-2i\sum$}{the following line has the right value}
\Mis{3x530}{3}{164}{$q^{\frac m2}$}{$q^m$}{the series after (3) has it right}
\Mis{3x531}{3}{164}{$q^m$}{$q^{2m}$}{in (3), the last term of the denominator}
\Mis{3x532}{3}{164}{$\sin 2Ku$}{$\sn 2Ku$}{twice}
\Mis{3x533}{3}{164}{arithmetrische}{arithmetische}{German}
\Mis{3x534}{3}{165}{$\theta$}{$\Theta$}{in (5), twice}
\Mis{3x535}{3}{168}{infinitum}{infinitam}{in the title of the paper of Gauss}
\Mis{3x536}{3}{171}{über dies}{über diesen}{German}
\Mis{3x537}{3}{172}{(17)}{(18)}{(18) gives the new modulus}
\Mis{3x538}{3}{174}{des vorigen Paragraphen}{des \S~51}{}
\Mis{3x539}{3}{178}{\S~52}{\S~53}{theorem 1.}
\Mis{3x540}{3}{180}{$\alpha^2\beta\gamma$}{$\alpha^2\beta\delta$}{corrected by Weber, p.~733}
\Mis{3x541}{3}{181}{$\gamma_3(\omega)^{\pm1}$}{$\gamma_2(\omega)^{\pm1}$}{in 6.}
\Mis{3x542}{3}{181}{$j(\omega)$}{von $j(\omega)$}{in 6.}
\Mis{3x543}{3}{181}{$\gamma_2(\omega)\gamma_3(\omega)^{\pm1}$}{$\gamma_2(\omega)^{\pm1}\gamma_3(\omega)$}{in 7., by (14)}
\Mis{3x544}{3}{184}{\S~32}{\S~37}{}
\Mis{3x545}{3}{185}{$g_3^2$}{$g_2^2$}{corrected by Weber, p.~733; in (5)}
\Mis{3x546}{3}{186}{$g_3^2$}{$g_2^2$}{corrected by Weber, p.~733; in (6) and (7)}
\Mis{3x547}{3}{186}{$\sigma'''(u)=0$}{$\sigma'''(0)=0$}{}
\Mis{3x548}{3}{186}{$\eta_2\dfrac{\partial\eta_1}{\partial\omega_1}$, $\eta_1\dfrac{\partial\eta_1}{\partial\omega_2}$\vrule width0pt depth7.5pt\relax }{$\eta_2\dfrac{\partial\eta_1}{\partial\omega_2}$, $\eta_1\dfrac{\partial\eta_2}{\partial\omega_1}$\vrule width0pt depth7.5pt\relax }{in (9)}
\Mis{3x549}{3}{187}{$\sigma(u)$}{$S(u)$}{}
\Mis{3x550}{3}{187}{$\eta_2\dfrac{\partial\eta_1}{\partial\omega_1}$, $\eta_1\dfrac{\partial\eta_1}{\partial\omega_2}$\vrule width0pt depth7.5pt\relax }{$\eta_2\dfrac{\partial\eta_1}{\partial\omega_2}$, $\eta_1\dfrac{\partial\eta_2}{\partial\omega_1}$\vrule width0pt depth7.5pt\relax }{in (11), as in (9)}
\Mis{3x551}{3}{188}{$g_2^2$}{$g_2$}{in the last term of (15)}
\Mis{3x552}{3}{189}{die in dem}{die, in denen}{German}
\Mis{3x553}{3}{191}{$\dfrac{n^2-2}{2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{n^2-1}{2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x554}{3}{191}{$n$}{$x$}{}
\Mis{3x555}{3}{191}{$\vartheta_{01}^{n^2}\vartheta_{00}$}{$\vartheta_{01}^{n^2-1}\vartheta_{00}$}{in I.; otherwise $A(0)$ is not $n$}
\Mis{3x556}{3}{192}{$\dfrac{i\varkappa'}{\varkappa}\dfrac1y$\vrule width0pt depth7.5pt\relax }{$-\dfrac{i\varkappa'}{\varkappa}\dfrac1y$\vrule width0pt depth7.5pt\relax }{in the table, by \S\,44, (19)}
\Mis{3x557}{3}{193}{aus der ersten}{aus den beiden ersten}{the third from the second, the fourth from the first}
\Mis{3x558}{3}{194}{$\left(y\sqrt{\frac{\varkappa}{\varkappa'}}\right)^2$}{$\left(y\sqrt{\frac{\varkappa}{\varkappa'}}\right)^{n^2}$}{in (8), row of $D$}
\Mis{3x559}{3}{194}{$\sqrt{\frac{\varkappa'}{\varkappa}}^{\,n^2-4}$}{$\sqrt{\frac{\varkappa'}{\varkappa}}^{\,n^2}$}{in (8), rows of $B$, $C$, $D$; from the first column with $x=0$}
\Mis{3x560}{3}{196}{$\sn^2x$}{$\sn^2v$}{}
\Mis{3x561}{3}{196}{(14)}{(13)}{}
\Mis{3x562}{3}{197}{\S~41}{\S~46}{formula (18)}
\Mis{3x563}{3}{199}{$p(u)^3$}{$\wp(u)^3$}{in (13)}
\Mis{3x564}{3}{200}{$\psi_{m+n}(u)$}{$\psi_{m-n}(u)$}{in (14), the second factor}
\Mis{3x565}{3}{200}{(5)}{(11)}{}
\Mis{3x566}{3}{201}{$\sqrt{\frac{\varkappa}{\varkappa+i\varkappa'}}$}{$\sqrt{\frac{\varkappa'}{\varkappa'+i\varkappa}}$}{by $\dn^2=1-\varkappa^2\sn^2$}
\Mis{3x567}{3}{202}{IV, \S~57}{II, \S~57}{\S~57 has only I, for even, and II, for odd $n$}
\Mis{3x568}{3}{203}{$4\mu K'$}{$4\mu K$}{in 4.}
\Mis{3x569}{3}{205}{dieser letzteren Wurzel}{dieser letzteren Wurzeln}{German}
\Mis{3x570}{3}{206}{$\dfrac{2\nu+1}{u}$\vrule width0pt depth7.5pt\relax }{$\dfrac{2\nu+1}{n}$\vrule width0pt depth7.5pt\relax }{twice}
\Mis{3x571}{3}{206}{$4\nu'\omega$}{$2\nu'\omega$}{}
\Mis{3x572}{3}{207}{$\dfrac{2\nu\nu'\pi i}{n}$\vrule width0pt depth7.5pt\relax }{$\dfrac{8\nu\nu'\pi i}{n}$\vrule width0pt depth7.5pt\relax }{in (7), as in (8)}
\Mis{3x573}{3}{208}{multipliziert}{multiplizieren}{German}
\Mis{3x574}{3}{208}{$(-1)^{\frac{n-1}{2}}\,n\,e^{\frac{-4\pi im\nu'\omega}{n}}$}{$n\,e^{\frac{-8\pi im\nu'\omega}{n}}$}{in (12), by (5) and (6)}
\Mis{3x575}{3}{209}{$x_{\mu',0}$, $x_{0,\mu}$}{$x_{0,\mu'}$, $x_{\mu,0}$}{by (3)}
\Mis{3x576}{3}{210}{Permentationen}{Permutationen}{German}
\Mis{3x577}{3}{211}{$d\equiv\delta$}{$\partial\equiv\delta$}{}
\Mis{3x578}{3}{212}{von 1 verschwindet}{von 1 verschieden ist}{German}
\Mis{3x579}{3}{213}{wenn der unabhängigen Veränderlichen $\varkappa^2$ durch Adjunktion der Rationalitätsbereich}{wenn durch Adjunktion der unabhängigen Veränderlichen $\varkappa^2$ der Rationalitätsbereich}{German}
\Mis{3x580}{3}{216}{(23)}{(22)}{}
\Mis{3x581}{3}{216}{Imprimitivität}{Intransitivität}{}
\Mis{3x582}{3}{217}{sämtichen}{sämtlichen}{German}
\Mis{3x583}{3}{220}{$c\mu^2-(\partial-a)\mu\mu'-b\mu'^2$}{$c\mu^2+(\partial-a)\mu\mu'-b\mu'^2$}{by (4); so also in the two other congruences}
\Mis{3x584}{3}{225}{$n$}{$h$}{in (3), above the product sign}
\Mis{3x585}{3}{226}{Solche Transformationsgleichung}{Solche Transformationsgleichungen}{German}
\Mis{3x586}{3}{226}{Wurzel einer Transformation}{Wurzel einer Transformationsgleichung}{}
\Mis{3x587}{3}{230}{$\dn k\Omega$}{$\dn h\Omega$}{in (8)}
\Mis{3x588}{3}{231}{(2), (3)}{(2), (4)}{these two define the functions $P$}
\Mis{3x589}{3}{232}{\S\,33, (15), (18)}{\S\,38, (15), (18)}{\S.~33 has only (1) to (9)}
\Mis{3x590}{3}{233}{$\alpha=\alpha a'+c\beta$}{$\alpha=a\alpha'+c\beta'$}{}
\Mis{3x591}{3}{240}{(9)}{(15)}{}
\Mis{3x592}{3}{240}{(3)}{(4)}{(4) is the expansion in powers of $q$}
\Mis{3x593}{3}{242}{$F_p[x,j(\omega)]$}{$F_p[x,j(\omega)]=0$}{}
\Mis{3x594}{3}{244}{(29)}{(30)}{}
\Mis{3x595}{3}{249}{(16)}{(18)}{}
\Mis{3x596}{3}{252}{$a'$}{$a_2$}{}
\Mis{3x597}{3}{253}{$q^{-\frac{7}{15}}$}{$q^{-\frac{2}{15}}$}{}
\Mis{3x598}{3}{253}{$a\equiv\partial\equiv e\equiv1$, $a_2\equiv\partial_2\equiv e_2\equiv1$}{$a\equiv\partial\equiv e$, $a_2\equiv\partial_2\equiv e_2$}{in (12); only $a:e$ and $\partial:e$ are squares; for $n=9$ there is the case $a=\partial=e=3$}
\Mis{3x599}{3}{259}{$\beta'$}{$\partial'$}{}
\Mis{3x600}{3}{259}{$+(\alpha^2-1)\beta\delta$}{$-(\alpha^2-1)\beta\delta$}{in $\varrho$, as on p.~260}
\Mis{3x601}{3}{267}{$\varepsilon^h2^{\frac{h+k-p-1}2}a_{p+1-h,\,p+1-k}=a_{h,k}$}{$a_{p+1-h,\,p+1-k}=\varepsilon^h2^{\frac{h+k-p-1}2}a_{h,k}$}{in (10), by (9); (11) has the coefficients in this form}
\Mis{3x602}{3}{267}{$\beta\leqq\dfrac{p+1}{2s}$\vrule width0pt depth7.5pt\relax }{$\beta\leqq\dfrac{p-1}{2s}$\vrule width0pt depth7.5pt\relax }{in (13), because $h$ and $k$ are at most $p$}
\Mis{3x603}{3}{271}{nach Potenzen $q$}{nach Potenzen von $q$}{German}
\Mis{3x604}{3}{272}{$v_1^2u$}{$v_1^2u^2$}{in (17)}
\Mis{3x605}{3}{273}{$\dfrac{\sqrt2}{v^3}$\vrule width0pt depth7.5pt\relax }{$\left(\dfrac2n\right)\dfrac{\sqrt2}{v^3}$\vrule width0pt depth7.5pt\relax }{in (19), by \S\,75, (1)}
\Mis{3x606}{3}{274}{$2xy-2x^3y^3$}{$-2xy+2x^3y^3$}{in (21); it then agrees with \S~10, (12) in the sign as well}
\Mis{3x607}{3}{274}{$(x^2-y^2)^3=4xy\,x'^4y'^4$}{$(x^2-y^2)^3=-4xy\,x'^4y'^4$}{for $n=5$, (1) and (19) give $xx'yy'=-\dfrac{2}{(uv)^3}$\vrule width0pt depth7.5pt\relax }
\Mis{3x608}{3}{274}{$-4xy(1-x^4y^4)$}{$+4xy(1-x^4y^4)$}{in (22), by the sign in the line before}
\Mis{3x609}{3}{275}{$c_2''$}{$c_1''$}{in (5)}
\Mis{3x610}{3}{278}{\S~72}{\S~73}{p.~262}
\Mis{3x611}{3}{280}{$A^2+B^2$}{$A^2B^2$}{in the equation for $n=105$; found by calculation}
\Mis{3x612}{3}{281}{genüge die Größe}{genügen die Größen}{German}
\Mis{3x613}{3}{282}{$z\xi$}{$z\eta$}{in (7)}
\Mis{3x614}{3}{282}{$\varrho$}{$\zeta$}{in (8)}
\Mis{3x615}{3}{283}{$\varrho$}{$\zeta$}{in (10), three times}
\Mis{3x616}{3}{286}{$(z'z'')$}{$(z',z'')$}{in (14), a comma is missing; German}
\Mis{3x617}{3}{290}{$c$}{$p$}{}
\Mis{3x618}{3}{306}{$\begin{pmatrix}0,\&\xi\\ \xi^{-1},\&0\end{pmatrix}$}{$\begin{pmatrix}0,\&\xi\\ -\xi^{-1},\&0\end{pmatrix}$}{in (7); the determinant is $1$}
\Mis{3x619}{3}{311}{$j(w)$}{$j(\omega)$}{}
\Mis{3x620}{3}{311}{$v^2+2v+5$}{$v^2-2v+5$}{}
\Mis{3x621}{3}{312}{$w_1=w_3$, $w_2=w_4$}{$w_1=w_2$, $w_3=w_4$}{in (8), by (3)}
\Mis{3x622}{3}{313}{$45\lambda\mu^3$}{$45\lambda\mu^4$}{in (16)}
\Mis{3x623}{3}{313}{$5ax^3$}{$5ax^2$}{in (15); see (13)}
\Mis{3x624}{3}{313}{$bc\gamma_2^2$}{$c\gamma_2^2$}{in (15); see (13)}
\Mis{3x625}{3}{315}{$A_3^3$}{$A_3^2$}{}
\Mis{3x626}{3}{315}{$u_{24}$}{$u^{24}$}{}
\Mis{3x627}{3}{315}{$\dfrac{1+\sqrt5}{2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{1-\sqrt5}{2}$\vrule width0pt depth7.5pt\relax }{in the value of $v_1$ and $v_4$}
\Mis{3x628}{3}{316}{$f_1^8=f_2^8=f^8$}{$f_1^8+f_2^8=f^8$}{}
\Mis{3x629}{3}{323}{$\pm p,\ p',\ p'',\ \dots$}{$\pm p\,p'\,p''\cdots$}{}
\Mis{3x630}{3}{323}{$(-1)^{\frac{p-1}{4}}$}{$(-1)^{\frac{p-1}{2}}$}{}
\Mis{3x631}{3}{325}{$\left(\dfrac{p'}{p}\right)$\vrule width0pt depth7.5pt\relax }{$\left(\dfrac{p}{p'}\right)$\vrule width0pt depth7.5pt\relax }{the second time}
\Mis{3x632}{3}{325}{$-1$}{$\mp1$}{the value of $(-p,\pm8)$, by (3) and (5)}
\Mis{3x633}{3}{325}{(12)}{(13)}{(12) is already proved and is used here}
\Mis{3x634}{3}{330}{$\omega$}{$\omega_2$}{in (3)}
\Mis{3x635}{3}{333}{äquivalent. Wenn}{äquivalent, wenn}{corrected by Weber, p.~733}
\Mis{3x636}{3}{333}{$\varepsilon$ und $\varepsilon\eta$}{$\eta$ und $\varepsilon\eta$}{}
\Mis{3x637}{3}{334}{(9) und (10)}{(10) und (11)}{}
\Mis{3x638}{3}{337}{(17)}{(12)}{}
\Mis{3x639}{3}{339}{mit ganzem rationalen}{mit ganzen rationalen}{German}
\Mis{3x640}{3}{339}{(3)}{(4)}{}
\Mis{3x641}{3}{340}{$a_{12}$}{$a_{22}$}{corrected by Weber, p.~733}
\Mis{3x642}{3}{340}{(1), (2)}{(5), (6)}{there the two values of $\Delta$ stand}
\Mis{3x643}{3}{342}{der Diskriminanten}{der Diskriminante}{German}
\Mis{3x644}{3}{343}{eine rationale ganze Zahl}{eine rationale ganze Zahl $x$}{the $x$ of (3)}
\Mis{3x645}{3}{344}{$p$}{$p^k$}{}
\Mis{3x646}{3}{345}{$m$}{$\mathfrak{m}$}{}
\Mis{3x647}{3}{348}{$-\beta-\delta\omega$}{$-\beta+\delta\omega$}{in (5), by (2)}
\Mis{3x648}{3}{349}{$c\gamma\delta$}{$2c\gamma\delta$}{in (7)}
\Mis{3x649}{3}{350}{$\dfrac{\Delta}{4}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{\Delta}{4}$\vrule width0pt depth7.5pt\relax }{in (9)}
\Mis{3x650}{3}{350}{$\dfrac{-\Delta}{4}$, $\dfrac{-1-\Delta}{4}$\vrule width0pt depth7.5pt\relax }{$\dfrac{\Delta}{4}$, $\dfrac{-1+\Delta}{4}$\vrule width0pt depth7.5pt\relax }{$T$ multiplied by $-1$}
\Mis{3x651}{3}{352}{die willkürlich ganzen}{die willkürlichen ganzen}{German}
\Mis{3x652}{3}{352}{$x-y\dfrac{\sqrt D}{2}$\vrule width0pt depth7.5pt\relax }{$x+y\dfrac{\sqrt D}{2}$\vrule width0pt depth7.5pt\relax }{in (4), as $\omega=x+yQ\theta_0$}
\Mis{3x653}{3}{353}{$\mathfrak{m}$}{$\mathfrak{a}$}{}
\Mis{3x654}{3}{358}{in}{mit}{German}
\Mis{3x655}{3}{359}{$O$}{$O'$}{}
\Mis{3x656}{3}{360}{$q$}{$\mathfrak{q}$}{}
\Mis{3x657}{3}{360}{$+\varrho_2O_0\cdots+\varrho_\nu O_0$}{$+\varrho_2O_0+\cdots+\varrho_\nu O_0$}{in (6)}
\Mis{3x658}{3}{361}{$+\cdots\sigma_jO'$}{$+\cdots+\sigma_jO'$}{in (11)}
\Mis{3x659}{3}{361}{bestimmt wird}{bestimmt werden}{German}
\Mis{3x660}{3}{361}{$[O']$}{$O'$}{}
\Mis{3x661}{3}{363}{$EO$}{$\overline{E}O$}{in (2)}
\Mis{3x662}{3}{364}{$a_uBC$}{$a_\mu BC$}{in (6)}
\Mis{3x663}{3}{365}{der numerischen Einheit in}{der numerischen Einheiten in}{German}
\Mis{3x664}{3}{365}{2}{14.}{}
\Mis{3x665}{3}{366}{(12)}{(14)}{}
\Mis{3x666}{3}{366}{$2h'=h$}{$h'=2h$}{by (14)}
\Mis{3x667}{3}{367}{$\Delta\equiv1$}{$\Delta\equiv5$}{the second time}
\Mis{3x668}{3}{367}{$\sqrt D$}{$\sqrt\Delta$}{in $\varepsilon$; $\sqrt D$ belongs to $\varepsilon^\lambda$}
\Mis{3x669}{3}{368}{der Diskriminanten}{der Diskriminante}{German}
\Mis{3x670}{3}{368}{4}{2}{$\dfrac14D$ is a discriminant; 4 then divides $Q^2$\vrule width0pt depth7.5pt\relax }
\Mis{3x671}{3}{370}{$\lambda$, $\mu$, $\nu$}{$\mu$, $\nu$, $\lambda$}{as $\lambda=\mu\nu$, $C=AB$}
\Mis{3x672}{3}{371}{$a_1a_2c$}{$-a_1a_2c$}{}
\Mis{3x673}{3}{372}{durch $a$}{durch $\mathfrak{a}$}{}
\Mis{3x674}{3}{373}{$a^nc$}{$a^{n-1}c$}{in 5., by (18)}
\Mis{3x675}{3}{373}{Diskriminante $\Delta$}{Diskriminante $D$}{$\Delta$ is the discriminant of the field}
\Mis{3x676}{3}{374}{$Q$}{$[Q]$}{}
\Mis{3x677}{3}{374}{$b$}{$\mathfrak{b}$}{}
\Mis{3x678}{3}{376}{diese Klasse}{diese Klassen}{}
\Mis{3x679}{3}{377}{$\psi(D,m'),\ \psi(D,m'')$}{$\psi(D,m')\,\psi(D,m'')$}{in (6)}
\Mis{3x680}{3}{378}{$\psi(D,q)$}{$\psi(D,m)$}{}
\Mis{3x681}{3}{378}{(5)}{(6)}{}
\Mis{3x682}{3}{379}{$\dfrac{n}{e^2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{m}{e^2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x683}{3}{380}{der in $D$ aufgehenden verschiedenen Primzahlen}{der in $D$ aufgehenden verschiedenen Primzahlen, im Falle 1) der ungeraden,}{for $D=20$ the only fundamental divisors are 1 and 5}
\Mis{3x684}{3}{382}{relaliv}{relativ}{German}
\Mis{3x685}{3}{383}{1.}{4.}{4.\ says that the character depends only on the class}
\Mis{3x686}{3}{384}{\S~103 (8)}{\S~85 (8)}{the rule for products}
\Mis{3x687}{3}{385}{$\bar e$}{$e$}{in (23); see (22)}
\Mis{3x688}{3}{386}{$\left(\dfrac{-2}{a}\right)$\vrule width0pt depth7.5pt\relax }{$\left(\dfrac{2}{a}\right)$\vrule width0pt depth7.5pt\relax }{in (3)}
\Mis{3x689}{3}{386}{mod $D$}{für $D$}{in (5), in the first line}
\Mis{3x690}{3}{387}{$\Delta\equiv-m'$, $\Delta\equiv-4m'$}{$\Delta=-m'$, $\Delta=-4m'$}{in (8)}
\Mis{3x691}{3}{387}{$\dfrac{\pm2}{a}$\vrule width0pt depth7.5pt\relax }{$\dfrac{\mp2}{a}$\vrule width0pt depth7.5pt\relax }{as $\pm m''\equiv1\pmod4$}
\Mis{3x692}{3}{389}{aus $M$}{aus $Z$}{$A$ contains $M$}
\Mis{3x693}{3}{390}{$P$, die Gruppen}{$P$ die Gruppe}{}
\Mis{3x694}{3}{391}{jeder quadratischer}{jeder quadratische}{German}
\Mis{3x695}{3}{393}{$\equiv1\pmod8$}{$\equiv1\pmod4$}{the case $\dfrac14D\equiv5\pmod8$ would be missing\vrule width0pt depth7.5pt\relax }
\Mis{3x696}{3}{393}{$b+ax$}{$b+2ax$}{here and in the following congruence}
\Mis{3x697}{3}{394}{$+1,-5\pmod4$}{$+1,+5\pmod8$}{in b); corrected by Weber, p.~733, where the $-5$ is struck out}
\Mis{3x698}{3}{394}{\S~99, Bd.~II, \S~21}{\S~98, Bd.~II, \S~2}{in the note}
\Mis{3x699}{3}{395}{\S~98, 12.}{\S~100, 12.}{}
\Mis{3x700}{3}{398}{$x=\pm2$, $y=0$}{$x_1=\pm2$, $x_2=0$}{}
\Mis{3x701}{3}{400}{\S~98}{\S~97}{formula (9)}
\Mis{3x702}{3}{402}{des Gebietes $F_t$}{des Gebietes $F_1$}{the area of $F_t$ is $tV$}
\Mis{3x703}{3}{404}{von $r$}{$r$ von $Q$}{}
\Mis{3x704}{3}{405}{$y$}{(12)}{}
\Mis{3x705}{3}{408}{$\sin\dfrac{mk\pi}{-\Delta}$\vrule width0pt depth7.5pt\relax }{$\sin\dfrac{2nk\pi}{-\Delta}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x706}{3}{408}{Potenzwickelung}{Potenzentwickelung}{German}
\Mis{3x707}{3}{408}{$(\Delta,\nu)$}{$(\Delta,2\nu)$}{in the last sum of the second formula for $h$}
\Mis{3x708}{3}{409}{$\dfrac{\Delta}{2}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{\Delta}{2}$\vrule width0pt depth7.5pt\relax }{$\Delta$ is negative}
\Mis{3x709}{3}{416}{(10)}{(7)}{}
\Mis{3x710}{3}{416}{genügt}{genügen}{German}
\Mis{3x711}{3}{418}{$\eta$}{$\xi$}{}
\Mis{3x712}{3}{421}{bedeutete}{bedeuten}{German}
\Mis{3x713}{3}{421}{$F_n(u,u)$}{$F_n(u,u)=0$}{}
\Mis{3x714}{3}{422}{(1)}{(12)}{}
\Mis{3x715}{3}{423}{Klassenvarianten}{Klasseninvarianten}{German}
\Mis{3x716}{3}{423}{$F_n(u,u)$}{$F_n(u,u)=0$}{}
\Mis{3x717}{3}{425}{$n=\delta x'$}{$x=\delta x'$}{}
\Mis{3x718}{3}{427}{$F_k(u,u)$}{$F_n(u,u)$}{}
\Mis{3x719}{3}{428}{$\dfrac12(b_2^2+m)$\vrule width0pt depth7.5pt\relax }{$\dfrac14(b_2^2+m)$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x720}{3}{429}{$(a_2,b,ca)$}{$(a_2,b,ca_1)$}{}
\Mis{3x721}{3}{434}{einer Diskriminante}{dieser Diskriminante}{namely of $-m$, by (18)}
\Mis{3x722}{3}{438}{(7)}{\S\,120, (10)}{}
\Mis{3x723}{3}{438}{$+\gamma p^\varepsilon$}{$-\gamma p^\varepsilon$}{by (4)}
\Mis{3x724}{3}{438}{$p^\varepsilon\gamma=-cx$}{$\gamma=-cx$}{in (6), by comparison with (5)}
\Mis{3x725}{3}{439}{der Kongruenz}{die Kongruenz}{German}
\Mis{3x726}{3}{439}{(16)}{(8)}{here and twice below the numbers of \S\,121 are cited as if they were higher by 8}
\Mis{3x727}{3}{440}{(18)}{(10)}{}
\Mis{3x728}{3}{441}{$k$}{$(k)$}{}
\Mis{3x729}{3}{441}{(21)}{(14)}{}
\Mis{3x730}{3}{442}{Klassenvarianten}{Klasseninvarianten}{German}
\Mis{3x731}{3}{445}{$k$}{$(k)$}{here and twice below}
\Mis{3x732}{3}{446}{(17)}{(16)}{at the first place: the product of two factors stands in (16)}
\Mis{3x733}{3}{446}{(14)}{(17)}{}
\Mis{3x734}{3}{446}{(19), (20)}{(20), (19)}{}
\Mis{3x735}{3}{448}{und Körper}{im Körper}{German}
\Mis{3x736}{3}{449}{5.}{7.}{only 7.\ shows that the field is of degree $2h$}
\Mis{3x737}{3}{451}{$A'^2c$}{$A'c^2$}{in (8)}
\Mis{3x738}{3}{453}{$gp$}{$\gamma p$}{}
\Mis{3x739}{3}{454}{(3)}{(15)}{}
\Mis{3x740}{3}{455}{so sind nach den Resultaten}{so ist nach den Resultaten}{German}
\Mis{3x741}{3}{461}{kommen einer}{kommt einer}{German}
\Mis{3x742}{3}{462}{$\gamma_3(\omega)$}{$\gamma_2(\omega)$}{see \S\,125}
\Mis{3x743}{3}{462}{$\dfrac{-1+\sqrt{-27}}{3}$\vrule width0pt depth7.5pt\relax }{$\dfrac{-1+\sqrt{-27}}{2}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x744}{3}{466}{$B$ gerade}{$B$ durch 4 teilbar}{as before; for $\omega=-1+\sqrt{-2}$, where $B=2$, the theorem fails}
\Mis{3x745}{3}{468}{1.}{3.}{the theorem on $f(\omega)^8$}
\Mis{3x746}{3}{469}{(3)}{(2)}{$A\omega^2+2B\omega+C=0$}
\Mis{3x747}{3}{473}{$2n\delta$}{$n\delta$}{by (26) with (2); then $\alpha\delta-\beta\gamma=1$ gives (24)}
\Mis{3x748}{3}{473}{4. bis 8.}{4. bis 9.}{case 6) of the table rests on 9.}
\Mis{3x749}{3}{483}{$\vartheta_{10}^4[f(\omega)^8+f_1(\omega)^8]$}{$\vartheta_{01}^4[f(\omega)^8+f_2(\omega)^8]$}{in the note; $f_1(\omega)^8$ begins with $q^{-\frac13}$}
\Mis{3x750}{3}{484}{$e^{-\frac{5r\pi i}{24}}\eta$}{$e^{\frac{5r\pi i}{24}}\eta$}{in the second of equations (34); only so do $\sqrt2\,\xi\eta=x^2$ and (35) hold}
\Mis{3x751}{3}{485}{$f(\sqrt{-41})$}{$f(\sqrt{-41})^2$}{twice, in (37); by calculation}
\Mis{3x752}{3}{486}{$\dfrac{(-1)^{\frac{m+1}{8}}}{x}$\vrule width0pt depth7.5pt\relax }{$\dfrac{(-1)^{\frac{m+1}{8}}}{x^2}$\vrule width0pt depth7.5pt\relax }{in $B$; by calculation}
\Mis{3x753}{3}{490}{$e^{\frac{r\pi i}{24}}$}{$e^{-\frac{r\pi i}{24}}$}{in both lines; $f(\omega+2)=e^{-\frac{\pi i}{12}}f(\omega)$}
\Mis{3x754}{3}{491}{$B^2$}{$B^3$}{the first term for $m=19$}
\Mis{3x755}{3}{495}{bleibt ungeändert}{geht über in $(-1)^\nu A_\nu$}{by the identity on p.~494}
\Mis{3x756}{3}{496}{$i\sqrt7$, $-i\sqrt{11}$}{$-i\sqrt7$, $i\sqrt{11}$}{the quadratic residues have the minus sign in the sums}
\Mis{3x757}{3}{496}{$q^{-\frac17}\varrho^{3\nu}$, $-q^{-\frac5{22}}\varrho^{5\nu}$}{$-q^{-\frac17}\varrho^{3\nu}$, $q^{-\frac5{22}}\varrho^{5\nu}$}{in (18)}
\Mis{3x758}{3}{496}{$-1$}{$+1$}{by (18) with the right signs}
\Mis{3x759}{3}{497}{$\sqrt2\,v_3$, $\sqrt2\,v_5$}{$\sqrt[4]2\,v_3$, $\sqrt[4]2\,v_5$}{in (24)}
\Mis{3x760}{3}{497}{$u=\sqrt2$}{$u=\sqrt[4]2$}{}
\Mis{3x761}{3}{497}{$A_7=-\bigl(u^{12}-\dfrac{64}{u^{12}}\bigr)^2$\vrule width0pt depth7.5pt\relax }{$A_7=\bigl(u^{12}-\dfrac{64}{u^{12}}\bigr)^2$\vrule width0pt depth7.5pt\relax }{in (25)}
\Mis{3x762}{3}{498}{$=\bigl(u^{12}-\dfrac{64}{u^{12}}\bigr)^2$\vrule width0pt depth7.5pt\relax }{$=-\bigl(u^{12}-\dfrac{64}{u^{12}}\bigr)^2$\vrule width0pt depth7.5pt\relax }{in (28), whose left side is $-A_7$}
\Mis{3x763}{3}{498}{$u^{12}-\dfrac{64}{u^{12}}$\vrule width0pt depth7.5pt\relax }{$i\bigl(u^{12}-\dfrac{64}{u^{12}}\bigr)$\vrule width0pt depth7.5pt\relax }{in (29), by (28); the sign of $z$ is free}
\Mis{3x764}{3}{499}{$A_{11}=\bigl(u^{12}-\dfrac{2^6}{u^{12}}\bigr)^3\cdots$\vrule width0pt depth7.5pt\relax }{$A_{11}=-\bigl(u^{12}-\dfrac{2^6}{u^{12}}\bigr)^3\cdots$\vrule width0pt depth7.5pt\relax }{$-A_{11}$ is the product of the $w_\nu$, which by (18) begins with $+q^{-\frac52}$}
\Mis{3x765}{3}{500}{Größe}{Größen}{German}
\Mis{3x766}{3}{500}{$a, b, c$}{$a, \partial, c$}{}
\Mis{3x767}{3}{502}{Transformatoren}{Transformationen}{German}
\Mis{3x768}{3}{503}{$v_2$}{$v_3$}{in (11), the second time}
\Mis{3x769}{3}{503}{der Größe}{der Größen}{German}
\Mis{3x770}{3}{503}{entsprechenden Größe}{entsprechenden Größen}{German}
\Mis{3x771}{3}{503}{$(t-v_1),\,(t-v_2),\,\ldots$}{$(t-v_1)(t-v_2)\cdots$}{in (13)}
\Mis{3x772}{3}{503}{$\Phi'(u)$}{$\Phi'(\sigma)$}{}
\Mis{3x773}{3}{504}{$9$}{$27$}{in the value for $\sqrt{-67}$}
\Mis{3x774}{3}{507}{$(-1)^{\frac{a-1}{2}}\partial^3(\ldots)^6$}{$i^{3\frac{a-1}{2}}\left(\dfrac{c}{e}\right)\sqrt{\partial}^{\,3}\allowbreak(\ldots)^3$\vrule width0pt depth7.5pt\relax }{in (1); the cube of $P$ in \S.~72, (1), by \S.~72, 5.; so $M$ is used in (12)}
\Mis{3x775}{3}{508}{$2$}{$a$}{in (2), the denominator}
\Mis{3x776}{3}{509}{habe}{haben}{German}
\Mis{3x777}{3}{511}{$ixm$, $ix'm$}{$2ixm$, $2ix'm$}{three times; $\sqrt D=2im$}
\Mis{3x778}{3}{512}{$\Phi(-i,Mu)$}{$\Phi(-iM,u)$}{in (23)}
\Mis{3x779}{3}{512}{aus den}{aus dem}{German}
\Mis{3x780}{3}{512}{(2)}{(1)}{}
\Mis{3x781}{3}{512}{$D\equiv1\pmod8$}{$D\equiv5\pmod8$}{}
\Mis{3x782}{3}{513}{$2i\sqrt{m'm''}$}{$4i\sqrt{m'm''}$}{in (5)}
\Mis{3x783}{3}{514}{$\dfrac{m''+1}{2}$, $\dfrac{m''-1}{2}$\vrule width0pt depth7.5pt\relax }{$-\dfrac{m''+1}{2}$, $-\dfrac{m''-1}{2}$\vrule width0pt depth7.5pt\relax }{in (9), as in (8)}
\Mis{3x784}{3}{515}{$n$}{$u$}{four times, in $\Psi(\pm\sqrt{m'},n)$ and the like}
\Mis{3x785}{3}{515}{$m''\equiv1$}{$m''\equiv3$}{}
\Mis{3x786}{3}{516}{$\sqrt{m''}$}{$\sqrt{m'}$}{the second time}
\Mis{3x787}{3}{518}{(16)}{(17)}{}
\Mis{3x788}{3}{519}{ausschließlich}{einschließlich}{the number of the genera requires $\sqrt2$}
\Mis{3x789}{3}{525}{$Ax$}{$Ax^2$}{in (1); corrected by Weber, p.~733}
\Mis{3x790}{3}{526}{$M$}{$M_s$}{in (6)}
\Mis{3x791}{3}{527}{$A_s$}{$A^s$}{in (8)}
\Mis{3x792}{3}{530}{$e_t$}{$e^t$}{in (24)}
\Mis{3x793}{3}{537}{$-4D$}{$-4m$}{}
\Mis{3x794}{3}{537}{$S$}{$S'$}{}
\Mis{3x795}{3}{539}{$\sqrt m$}{$\sqrt{m'}$}{in (20)}
\Mis{3x796}{3}{540}{$-m'$}{$-m$}{}
\Mis{3x797}{3}{540}{$2^h$}{$2^{h'}$}{in (23)}
\Mis{3x798}{3}{541}{$m'\equiv4$}{$m'\equiv3$}{}
\Mis{3x799}{3}{541}{zu $\delta$}{von $\Delta$}{}
\Mis{3x800}{3}{543}{$\delta>0\equiv1$, $\delta<0\equiv5$}{$\delta>0$, $\delta<0$}{only the sign counts}
\Mis{3x801}{3}{543}{die Hauptklasse}{eine Klasse des Hauptgeschlechts}{}
\Mis{3x802}{3}{544}{$\sqrt{84}$, $\sqrt{20}$}{$\sqrt5$, $\sqrt{21}$}{}
\Mis{3x803}{3}{544}{23}{33}{}
\Mis{3x804}{3}{547}{$\dfrac{15+\sqrt{41}}{2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{9+\sqrt{41}}{2}$\vrule width0pt depth7.5pt\relax }{for $m=82$; by calculation}
\Mis{3x805}{3}{548}{Bd. 161}{Bd. 116}{}
\Mis{3x806}{3}{548}{$\eta(\omega_1),\ \eta(\omega_2)$}{$\eta(\omega_1)\,\eta(\omega_2)$}{in (1)}
\Mis{3x807}{3}{553}{$2^s$}{$3^s$}{in (7), the third denominator}
\Mis{3x808}{3}{553}{$\dfrac12$\vrule width0pt depth7.5pt\relax }{$\dfrac{1}{2^s}$\vrule width0pt depth7.5pt\relax }{in (8), whose first term also lacks the factor $1-2^{-s}$}
\Mis{3x809}{3}{555}{(6)}{(7)}{}
\Mis{3x810}{3}{557}{$x$}{$n$}{in (4), above the last sum}
\Mis{3x811}{3}{558}{\S\,147, (10)}{\S\,147, (11)}{}
\Mis{3x812}{3}{558}{$-\dfrac12\log2$\vrule width0pt depth7.5pt\relax }{$+\dfrac12\log2$\vrule width0pt depth7.5pt\relax }{as $f_2(\omega)=\sqrt2\,q^{\frac1{12}}\prod(1+q^{2n})$}
\Mis{3x813}{3}{559}{$-\omega-\dfrac{1}{\omega}$\vrule width0pt depth7.5pt\relax }{$2\omega+\dfrac1\omega$\vrule width0pt depth7.5pt\relax }{in (7), in $\log f_2$}
\Mis{3x814}{3}{559}{\S\,147, (11)}{\S\,147, (12)}{}
\Mis{3x815}{3}{560}{folgt (1) und (2)}{folgt aus (1) und (2)}{German}
\Mis{3x816}{3}{564}{$\dfrac{g_2^2}{G}$\vrule width0pt depth7.5pt\relax }{$\dfrac{g_3^2}{G}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x817}{3}{565}{$(2m+1)!$}{$(4m+1)!$}{in the series for $\wp(u)$; the factors $2^{-m}$ of (5) and (6) are missing in both series}
\Mis{3x818}{3}{570}{$P_u(x)$}{$P_\mu(x)$}{in (11)}
\Mis{3x819}{3}{570}{$0$}{$27\cdot64$}{see 5.}
\Mis{3x820}{3}{571}{$64\cdot27$}{$0$}{see 4.}
\Mis{3x821}{3}{572}{$\Phi,\Psi$}{$\Psi,\Phi$}{$\Psi$, the numerator, belongs to $R$, $\Phi$ to $P$}
\Mis{3x822}{3}{573}{$\equiv\pm i\dfrac{\nu'}{\mu}$\vrule width0pt depth7.5pt\relax }{$,\ \pm i\dfrac{\nu'}{\mu}$\vrule width0pt depth7.5pt\relax }{in the case (1) b)}
\Mis{3x823}{3}{575}{in $\Omega$}{in $\mathfrak{K}(\Delta)$}{by 3.\ and by the sentence after 5.\ the coefficients lie in the class field}
\Mis{3x824}{3}{577}{$\dfrac12(m^2-1)$\vrule width0pt depth7.5pt\relax }{$m^2-1$}{of degree $\dfrac12(m^2-1)$ in $x^2$\vrule width0pt depth7.5pt\relax }
\Mis{3x825}{3}{578}{$\dfrac{2h+1}2$\vrule width0pt depth7.5pt\relax }{$\dfrac{2\nu+1}2$\vrule width0pt depth7.5pt\relax }{in the exponent of $q$}
\Mis{3x826}{3}{579}{$m^2-2$}{$m^2-1$}{in (14), by (13)}
\Mis{3x827}{3}{582}{$\varkappa_{\mu,\mu'}$}{$x_{h,h'}$}{the factors in (10)}
\Mis{3x828}{3}{583}{$2(lm+h'n)\,iK'$}{$2(l'm+h'n)\,iK'$}{}
\Mis{3x829}{3}{585}{3.}{1.}{see p.~584}
\Mis{3x830}{3}{585}{$\sn\dfrac{\omega}{\sqrt\varkappa}$\vrule width0pt depth7.5pt\relax }{$\sn\dfrac{w}{\sqrt\varkappa}$\vrule width0pt depth7.5pt\relax }{in (12)}
\Mis{3x831}{3}{585}{$\mu\,\sn\dfrac{w}{\sqrt\varkappa}$\vrule width0pt depth7.5pt\relax }{$\mu\sqrt\varkappa\,\sn\dfrac{w}{\sqrt\varkappa}$\vrule width0pt depth7.5pt\relax }{in (12), in the denominator; by (10)}
\Mis{3x832}{3}{586}{(8)}{(10)}{}
\Mis{3x833}{3}{588}{$A_{m-1}$}{$A_{m-2}$}{$m$ and the indices are odd}
\Mis{3x834}{3}{589}{$\dfrac{2\varrho}{\mu_2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{2\varrho}{\mu}$\vrule width0pt depth7.5pt\relax }{in (25)}
\Mis{3x835}{3}{591}{S.~589}{S.~587}{}
\Mis{3x836}{3}{592}{deren Koeffizient ganze Zahlen}{deren Koeffizienten ganze Zahlen}{German}
\Mis{3x837}{3}{592}{von Graden}{vom Grade}{German}
\Mis{3x838}{3}{592}{(8)}{(9)}{(8) defines $\alpha_1$}
\Mis{3x839}{3}{593}{ist ein Körper $\mathfrak{L}$, ein Hauptideal}{ist im Körper $\mathfrak{L}$ ein Hauptideal}{German}
\Mis{3x840}{3}{593}{des Produktes (1), des Produktes (2)}{des Produktes (2), des Produktes (1)}{$\tau_0$, the product (2), divides $\mu$, the product (1)}
\Mis{3x841}{3}{595}{$4\psi(\boldsymbol{s})^4$}{$4\varphi(\boldsymbol{s})^4$}{one of the two}
\Mis{3x842}{3}{595}{$\varphi'(\boldsymbol{s})\psi(\boldsymbol{s})$}{$\varphi(\boldsymbol{s})\psi'(\boldsymbol{s})$}{the second time}
\Mis{3x843}{3}{595}{ein Quadrat erheben}{ins Quadrat erheben}{German}
\Mis{3x844}{3}{601}{$A$}{$t$}{}
\Mis{3x845}{3}{601}{$\pi$}{$2\pi$}{the area is $\dfrac{2\pi}{\sqrt{-\Delta}}$; so also in (5) and (7)\vrule width0pt depth7.5pt\relax }
\Mis{3x846}{3}{601}{in $\overline{E}A$ enthaltenen ganzen Hauptideale}{durch $\mathfrak{m}$ teilbaren ganzen Zahlen in $A$}{the ideals follow only in the remark after (7)}
\Mis{3x847}{3}{602}{unter der}{unter den}{German}
\Mis{3x848}{3}{603}{$0,\infty$}{$1,\infty$}{in (8)}
\Mis{3x849}{3}{604}{der Idealklasse}{der Idealklassen}{}
\Mis{3x850}{3}{604}{$h$ Summe}{$h$ Summen}{German}
\Mis{3x851}{3}{605}{$hG$}{$hg$}{in (17); by (11) and (21)}
\Mis{3x852}{3}{606}{$\prod\,\dfrac{s-1}{\prod}$\vrule width0pt depth7.5pt\relax }{$\dfrac{s-1}{\prod}$\vrule width0pt depth7.5pt\relax }{the first sign of a product is to be struck out}
\Mis{3x853}{3}{607}{$N_{\mathfrak{K}}(\mathfrak{p}_1)$}{$N_\Omega(\mathfrak{p}_1)$}{in (2); $N_{\mathfrak{K}}(\mathfrak{p}_1)=p^n$}
\Mis{3x854}{3}{609}{$\mathfrak{K}(\xi)$}{$\Omega(\xi)$}{}
\Mis{3x855}{3}{611}{$k$}{$\varkappa$}{above the sum}
\Mis{3x856}{3}{612}{$Q_k$}{$Q_\varkappa$}{}
\Mis{3x857}{3}{612}{$\chi_\varkappa(A_i')$}{$\chi_\varkappa(\overline{A_i'})$}{in (3)}
\Mis{3x858}{3}{617}{$O$}{$O'$}{}
\Mis{3x859}{3}{623}{transcendentes}{transcendantes}{}
\Mis{3x860}{3}{623}{Nr.~88}{S.~88}{}
\Mis{3x861}{3}{623}{Bd.~92, 1881; Bd.~92, 1879}{Bd.~92, 1882}{vol.~92 appeared in 1882; Kummer's jubilee was in 1881}
\Mis{3x862}{3}{625}{in bezug auf $\theta$}{in bezug auf $z$}{so on p.~668}
\Mis{3x863}{3}{626}{$x_2^{(2)}\theta$}{$x_1^{(2)}\theta$}{in (7)}
\Mis{3x864}{3}{628}{der Determinante}{der Determinanten}{German}
\Mis{3x865}{3}{629}{$\eta_{f-1}\theta^{f-1}$}{$\eta_{f-1}\theta$}{in (11)}
\Mis{3x866}{3}{629}{Zahl}{Funktion}{}
\Mis{3x867}{3}{630}{$\theta_k$}{$\theta^k$}{}
\Mis{3x868}{3}{630}{$\theta^{e-1}$}{$\theta^{f-1}$}{$k$ runs to $f-1$ in (15)}
\Mis{3x869}{3}{631}{$S(x\xi)$}{$S(x\zeta)$}{in (21)}
\Mis{3x870}{3}{633}{$y_{r+n-1}$}{$y_{r+n-2}$}{in (10), the last term of $x_{1,r}$}
\Mis{3x871}{3}{634}{$(-1)^{\frac12n(n+1)}$}{$(-1)^{\frac12n(n-1)}$}{here and in (16) and (17)}
\Mis{3x872}{3}{634}{(2)}{(4)}{}
\Mis{3x873}{3}{636}{$\psi(t)$}{$\chi(t)$}{}
\Mis{3x874}{3}{642}{in der der Nenner}{in dem der Nenner}{German}
\Mis{3x875}{3}{642}{$t_2^{n-1}$}{$t^{n-1}$}{in (6)}
\Mis{3x876}{3}{642}{$t^{n-2},\cdots+$}{$t^{n-2}+\cdots+$}{in (6)}
\Mis{3x877}{3}{642}{$\overline{x}_{i,n}$}{$\overline{x}_{i,k}$}{}
\Mis{3x878}{3}{643}{$x_{2,2}$}{$\overline{x}_{2,2}$}{in (7)}
\Mis{3x879}{3}{646}{$\beta v$}{$\gamma v$}{in $\varepsilon_1$}
\Mis{3x880}{3}{646}{3.}{2.}{}
\Mis{3x881}{3}{647}{$\omega$}{$\overline{\omega}$}{}
\Mis{3x882}{3}{647}{$N_a(\omega)$}{$N_a(\overline{\omega})$}{}
\Mis{3x883}{3}{647}{ganz rationale Funktionen}{ganze rationale Funktionen}{German}
\Mis{3x884}{3}{648}{das}{daß}{German}
\Mis{3x885}{3}{648}{$\Omega$}{$\overline{\Omega}$}{}
\Mis{3x886}{3}{649}{$\alpha_n$}{$\alpha_m$}{}
\Mis{3x887}{3}{649}{$+a_mE_m$}{$+\cdots+a_m\mu^{m-1}E_m$}{in (5)}
\Mis{3x888}{3}{650}{$\omega$}{$\overline{\omega}$}{}
\Mis{3x889}{3}{650}{$\omega\pi_2\pi_3\ldots$}{$\overline{\omega}\pi_1\pi_2\ldots$}{in $\overline{\omega}_3$}
\Mis{3x890}{3}{651}{mit dem $\omega$}{mit den $\omega$}{German}
\Mis{3x891}{3}{651}{Zahlen}{Funktionen}{}
\Mis{3x892}{3}{652}{konstanten Koeffizienten}{konstante Koeffizienten}{German}
\Mis{3x893}{3}{653}{$\omega_n=c_n$}{$\omega_n\equiv c_n$}{}
\Mis{3x894}{3}{654}{$+\cdots x_n\omega_n$}{$+\cdots+x_n\omega_n$}{in (8)}
\Mis{3x895}{3}{655}{$\tau-\tau_0$}{$t-\tau_0$}{}
\Mis{3x896}{3}{656}{(12)}{(22)}{}
\Mis{3x897}{3}{656}{$(t-\tau_2)^{e_1}$}{$(t-\tau_1)^{e_1}$}{in (23), the last row}
\Mis{3x898}{3}{657}{$u_{k,1},u_{k,2},\ldots,u_{k,n}$}{$u_{1,k},u_{2,k},\ldots,u_{n,k}$}{in (25) and after it; see (26)}
\Mis{3x899}{3}{658}{$-S(\tau)$, $-S(\omega)$}{$S(\tau)$, $S(\omega)$}{in (31) and after it, by \S\,172, (20)}
\Mis{3x900}{3}{658}{(20)}{(25)}{}
\Mis{3x901}{3}{661}{$z^2$}{$z_1^2$}{in (5), first line}
\Mis{3x902}{3}{661}{Zahlen}{Funktionen}{}
\Mis{3x903}{3}{662}{$\Phi'(r_1)$}{$\Phi'(\tau_1)$}{in the derivative of (10)}
\Mis{3x904}{3}{665}{mit konstantem Koeffizienten}{mit konstanten Koeffizienten}{German}
\Mis{3x905}{3}{666}{bilden}{bildet}{German}
\Mis{3x906}{3}{673}{in höhere Ordnung}{in höherer Ordnung}{German}
\Mis{3x907}{3}{673}{1.}{(1)}{formula (1), not theorem 1.}
\Mis{3x908}{3}{674}{$c_2\eta_1'$}{$c_2\eta_2'$}{in (11)}
\Mis{3x909}{3}{675}{die vorangehende}{die vorangehenden}{German}
\Mis{3x910}{3}{678}{3. 3)}{4. 3)}{}
\Mis{3x911}{3}{679}{$0,s-1$}{$1,s-1$}{twice; the series begins with $\lambda_1$}
\Mis{3x912}{3}{681}{ordnen}{ordne}{German}
\Mis{3x913}{3}{682}{$\omega_1\dfrac{dx_1}{dz}+\cdots+\omega_n\dfrac{dx_n}{dz}$\vrule width0pt depth7.5pt\relax }{$F'(\tau)\left(\omega_1\dfrac{dx_1}{dz}+\cdots+\omega_n\dfrac{dx_n}{dz}\right)$\vrule width0pt depth7.5pt\relax }{in (5), by (3) and (4)}
\Mis{3x914}{3}{683}{$\omega'\dfrac{d\omega}{dz}-\omega\dfrac{d\omega'}{dz}$\vrule width0pt depth7.5pt\relax }{$\omega\dfrac{d\omega'}{dz}-\omega'\dfrac{d\omega}{dz}$\vrule width0pt depth7.5pt\relax }{}
\Mis{3x915}{3}{683}{in Punkt}{im Punkt}{German}
\Mis{3x916}{3}{685}{aus dem dritten}{aus der dritten}{German}
\Mis{3x917}{3}{687}{den Darstellungen (2) und (4)}{der Darstellung (5)}{}
\Mis{3x918}{3}{689}{definierte}{definierten}{German}
\Mis{3x919}{3}{689}{$\alpha$}{$\Omega$}{}
\Mis{3x920}{3}{693}{$\mu_1$}{$\lambda_1$}{}
\Mis{3x921}{3}{694}{$z^{i-2}$}{$z^{r_i-2}$}{}
\Mis{3x922}{3}{694}{$r_i-1$}{$r_i-2$}{}
\Mis{3x923}{3}{696}{$r_1-2, r_2-2, \ldots, r_n-2$}{$r_1-3, r_2-3, \ldots, r_n-3$}{for $z\omega$, too, is to be of the first kind; see p.~697}
\Mis{3x924}{3}{702}{$a_0$}{$a_0z$}{}
\Mis{3x925}{3}{704}{$x^{-m+2}$}{$z^{-m+2}$}{in (10)}
\Mis{3x926}{3}{706}{$\mathfrak{P}_r$}{$\mathfrak{P}_p$}{in (19)}
\Mis{3x927}{3}{706}{$\mathfrak{P}_n$}{$\mathfrak{P}_p$}{}
\Mis{3x928}{3}{706}{in $z$}{von $\sigma$}{}
\Mis{3x929}{3}{711}{$\vartheta_{11}$}{$\vartheta'_{11}$}{in (11), the first factor}
\Mis{3x930}{3}{712}{$2i$}{$-2i$}{in (16)}
\Mis{3x931}{3}{714}{$-\tg\pi v$}{$\tg\pi v$}{in (6)}
\Mis{3x932}{3}{714}{$q^\pi$}{$q^m$}{in (8)}
\Mis{3x933}{3}{714}{$q$}{$q^n$}{in (12), the first denominator}
\Mis{3x934}{3}{716}{$n'v$}{$m'v$}{in (6)}
\Mis{3x935}{3}{716}{$\dfrac{n-2}{2}$\vrule width0pt depth7.5pt\relax }{$\dfrac{n-1}{2}$\vrule width0pt depth7.5pt\relax }{in (7)}
\Mis{3x936}{3}{718}{$\sin\pi v$}{$\sin\pi u$}{in (1)}
\Mis{3x937}{3}{718}{$\cos\pi v$}{$\cos\pi u$}{in (2)}
\Mis{3x938}{3}{718}{$\sin\pi n$}{$\sin\pi u$}{in (4)}
\Mis{3x939}{3}{718}{$1-q^m\cos2\pi u+q^{2m}$}{$1-2q^m\cos2\pi u+q^{2m}$}{in (4) and (6)}
\Mis{3x940}{3}{718}{$\dfrac{q^{\frac m2}}{1-q^m\cos2\pi u+q^m}$\vrule width0pt depth7.5pt\relax }{$\dfrac{(-1)^{\frac m2}q^m}{1-2q^m\cos2\pi u+q^{2m}}$\vrule width0pt depth7.5pt\relax }{in (5)}
\Mis{3x941}{3}{718}{$1-q^m$}{$1+q^m$}{in (6), in the numerator}
\Mis{3x942}{3}{719}{$-4\cos\pi u$}{$+4\cos\pi u$}{in (7), first line}
\Mis{3x943}{3}{719}{$q^{\frac n2}$}{$q^{\frac m2}$}{in (7), first line}
\Mis{3x944}{3}{719}{$\sn Ku$}{$\sn 2Ku$}{in (8)}
\Mis{3x945}{3}{719}{$1-q^m\cos2\pi u+q^{2m}$}{$1+2q^m\cos2\pi u+q^{2m}$}{in (8)}
\Mis{3x946}{3}{719}{$4\sum\dfrac{q^{\frac n2}}{1-q^n}\sin n\pi u$\vrule width0pt depth7.5pt\relax }{$4\sum(-1)^{\frac{n-1}{2}}\dfrac{q^{\frac n2}}{1+q^n}\sin n\pi u$\vrule width0pt depth7.5pt\relax }{in (11), second line}
\Mis{3x947}{3}{719}{$(-1)^{\frac{n-1}{2}}q^{\frac n2}(1+q^n)$}{$q^{\frac n2}(1+q^n)$}{in (12), first line}
\Mis{3x948}{3}{719}{$4\sum\dfrac{q^{\frac n2}}{1+q^n}\cos n\pi u$\vrule width0pt depth7.5pt\relax }{$4\sum(-1)^{\frac{n-1}{2}}\dfrac{q^{\frac n2}}{1-q^n}\cos n\pi u$\vrule width0pt depth7.5pt\relax }{in (12), second line}
\Mis{3x949}{3}{720}{$q^m$}{$q^{2m}$}{in (2), the last term of the denominator}
\Mis{3x950}{3}{721}{$\sqrt[3]{8}$}{$\sqrt[8]{8}$}{for $m=4$}
\Mis{3x951}{3}{721}{$\sqrt2$}{$\sqrt[4]{2}$}{for $m=18$}
\Mis{3x952}{3}{722}{$f(\sqrt{-41})$}{$f(\sqrt{-41})^2$}{}
\Mis{3x953}{3}{723}{$(3+\sqrt7)^3$}{$(\sqrt3+\sqrt7)^3$}{for $m=42$}
\Mis{3x954}{3}{724}{$2^6$}{$2^7$}{for $m=72$}
\Mis{3x955}{3}{724}{$15+\sqrt{41}$}{$9+\sqrt{41}$}{for $m=82$}
\Mis{3x956}{3}{725}{$5\sqrt5+\sqrt{14}$}{$5\sqrt5+3\sqrt{14}$}{for $m=210$}
\Mis{3x957}{3}{725}{$f(\sqrt{-357})^6$}{$f(\sqrt{-357})^{12}$}{}
\Mis{3x958}{3}{726}{$5+\sqrt{26}$}{$(5+\sqrt{26})^2$}{for $m=520$}
\Mis{3x959}{3}{726}{$2$}{$2^4$}{for $m=760$}
\Mis{3x960}{3}{728}{366}{376}{proper representability is defined on p.~376}
\Mis{3x961}{3}{732}{$<\sum\delta_sg_s+\alpha u$}{$<\varkappa\sum\delta_sg_s+\alpha u$}{in the correction to Volume~II, p.~697}
\Subhead{Numbers, punctuation, tables of contents}
{\small\par\smallskip\noindent Volume~I, numbers of the formulas as printed: § 17: (9) stands twice; § 31 begins with (2); § 46: (4) is skipped; § 49: (4) is skipped; § 93: (3) is skipped; § 96 begins again with (1) on p. 293; § 109: (3) stands twice; § 130: (4) follows the numbers 1. to 5.; § 135: (9) is printed 9); § 138: (7) stands twice; § 151: (4) stands twice; § 152 begins again with (1) on p. 491; § 163: (7) and (11) stand twice; § 181: (12) stands twice.\par\smallskip\noindent Volume~I, punctuation as printed: no comma after “die” (p.~\Go{de-f-1-34}{34}); no comma after the second argument of F (p.~\Go{de-f-1-57}{57}); no comma after $a''$ in the second determinant of (5) (p.~\Go{de-f-1-73}{73}); a full stop within the sentence (p.~\Go{de-f-1-78}{78}); a comma at the end of the sentence (pp.~\Go{de-f-1-155}{155}, \Go{de-f-1-156}{156}, \Go{de-f-1-248}{248}, \Go{de-f-1-281}{281}, \Go{de-f-1-439}{439}); a full stop for a comma (p.~\Go{de-f-1-163}{163}); no full stop after F(x) (p.~\Go{de-f-1-187}{187}); no full stop (pp.~\Go{de-f-1-377}{377}, \Go{de-f-1-570}{570}).\par\smallskip\noindent Volume~II, numbers of the formulas as printed: § 10 begins again with (1) on p. 40; § 25: (8) stands twice; § 26: (15) stands twice; § 30: (10) follows (2); § 40: (4) and (5) stand twice; § 86: (2) and (4) stand twice; § 107: (8) and (9) are skipped; § 157: (15) stands twice.\par\smallskip\noindent Volume~II, punctuation as printed: a full stop for a comma (pp.~\Go{de-f-2-27}{27}, \Go{de-f-2-83}{83}, \Go{de-f-2-222}{222}, \Go{de-f-2-229}{229}, \Go{de-f-2-315}{315}, \Go{de-f-2-384}{384}, \Go{de-f-2-786}{786}, \Go{de-f-2-787}{787}, \Go{de-f-2-791}{791}); a comma at the end of the sentence (p.~\Go{de-f-2-69}{69}); a full stop within the sentence, after the matrix (p.~\Go{de-f-2-284}{284}); two full stops (p.~\Go{de-f-2-292}{292}); a full stop within the sentence (p.~\Go{de-f-2-299}{299}); a semicolon for a comma (p.~\Go{de-f-2-401}{401}); only one bracket at the number (6) (p.~\Go{de-f-2-412}{412}); no full stop (p.~\Go{de-f-2-480}{480}); a round bracket closes a square one; no comma after $x$ in (1) (p.~\Go{de-f-2-505}{505}); two commas after $\alpha_0$ (p.~\Go{de-f-2-521}{521}); a comma after “so” (p.~\Go{de-f-2-581}{581}); the comma after “theilbar” stands after $\mathfrak{p}\,|\,\varphi$ (p.~\Go{de-f-2-589}{589}); three dots after $-1$ (p.~\Go{de-f-2-626}{626}); a full stop after “Potenz von 2” (p.~\Go{de-f-2-654}{654}); no comma after $\eta'$ (p.~\Go{de-f-2-676}{676}); no comma after $m_{k,i}$ (p.~\Go{de-f-2-742}{742}).\par\smallskip\noindent Volume~III, numbers of the formulas as printed: \S.~100: (3), cited on p.~365, is missing; it belongs to the formula for $h'$ on p.~363; \S.~77: (5) stands at the display after $\Phi(x,y,z,\xi,\eta,\zeta)=0$, the equation that is cited as (5); \S.~100: (17), cited at the end, is missing; it belongs to the formula for $\varepsilon$; \S.~190 begins with (2).\par\smallskip\noindent Volume~III, punctuation as printed: a comma too many (pp.~\Go{de-f-3-7}{7}, \Go{de-f-3-237}{237}, \Go{de-f-3-696}{696}); a comma missing (pp.~\Go{de-f-3-52}{52}, \Go{de-f-3-68}{68}, \Go{de-f-3-94}{94}, \Go{de-f-3-208}{208}, \Go{de-f-3-350}{350}, \Go{de-f-3-365}{365}, \Go{de-f-3-383}{383}, \Go{de-f-3-617}{617}, \Go{de-f-3-724}{724}); a full stop missing; a full stop after “Hauptcharakteristiken”, within the sentence (p.~\Go{de-f-3-116}{116}); a full stop for a comma (pp.~\Go{de-f-3-117}{117}, \Go{de-f-3-261}{261}); a semicolon for a comma (p.~\Go{de-f-3-232}{232}); a full stop too many (pp.~\Go{de-f-3-416}{416}, \Go{de-f-3-495}{495}, \Go{de-f-3-508}{508}); a full stop after a comma (p.~\Go{de-f-3-558}{558}).\par\smallskip\noindent Volume~I, \Go{de-u-1-toc}{table of contents} as printed: “Tansformation” in the title of \S~55, “Transposition” for “Transpositionen” in that of \S~153.\par\smallskip\noindent Volume~II, \Go{de-u-2-toc}{table of contents} as printed: “eiu” for “ein” in the title of \S~183, “Körpar” for “Körper” in that of \S~197.\par\smallskip\noindent Volume~III, \Go{de-u-3-toc}{table of contents} as printed: “Dreiundzwanzigser” for “Dreiundzwanzigster Abschnitt”.\par}
\Dest{remarks}\Subhead{Remarks on single passages}
{\small\par\smallskip\noindent\Go{de-f-2-174}{II, p.~174.} Weber withdraws this second proof in Volume~III, p.~732. The invariants themselves belong to the domain of rationality $\Omega$, and so writing $J$ as a rational function of $\Theta$ gives only the identity $J=J$.\par\smallskip\noindent\Go{de-f-2-222}{II, p.~222.} The poles $\chi(a)$, $\chi(a')$ belong to $\chi\Theta\chi^{-1}$ (\S.~53, 2.), not to $\chi^{-1}\Theta\chi$. For $\chi\Theta\chi^{-1}$ the quadratic equation is $\gamma\delta x^2-(\alpha\delta+\beta\gamma)x+\alpha\beta=0$; it follows from (8) and does not give $\alpha+\delta=0$. This and (9) hold, however, for one of the five substitutions $\chi\Theta^r$, which all satisfy (8). For of the $15$ substitutions of order $2$ in the group, $5$ interchange $\infty$ and $0$; the other $10$ carry $\infty$ to ten different poles $b$, because $\sigma(\infty)=\tau(\infty)=b$ makes $\infty$ and $b$ poles of $\sigma\tau$, which is only possible for $\sigma\tau=1$. So one of them carries $\infty$ to $\omega$.\par\smallskip\noindent\Go{de-f-2-255}{II, p.~255.} The case $\delta^2=4$ is left out, and in it (8) need not have a solution: for $p=5$, $n=1$, $\beta=\gamma=\delta=2$ one has $\beta\gamma=-1$, and (8) becomes $(2\lambda+\mu)^2=2$, but $2$ is not a square in the field of five elements. The theorem is true in this case as well. For a substitution other than the identity in which $\alpha+\delta=\pm2$ can be transformed within $E$ into one of the form $\left(\begin{smallmatrix}1,&0\\c,&1\end{smallmatrix}\right)$, where $c$ is not $0$. With it $G$ contains, by (2), every $\left(\begin{smallmatrix}1,&0\\c\sigma^2,&1\end{smallmatrix}\right)$, hence by \S~64, 7.\ every $\left(\begin{smallmatrix}1,&0\\\xi,&1\end{smallmatrix}\right)$, and, if these are transformed by $A_0$, also every $\left(\begin{smallmatrix}1,&\xi\\0,&1\end{smallmatrix}\right)$; and of substitutions of these two kinds the whole of $E$ can be composed.\par\smallskip\noindent\Go{de-f-2-304}{II, p.~304.} For a $\pi_1$ of $Q$ the equation $\pi_1^{-1}S_2\pi_1=S_2$ is in general not true. Only the case $\pi_1=\sigma_1$ is needed, and in it the equation holds: $\sigma_1^{-1}S_2\sigma_1$ is contained both in $S$ and in $S_2Q$, and these two groups have only the elements of $S_2$ in common.\par\smallskip\noindent\Go{de-f-2-308}{II, p.~308.} The ``cyclic group'' $Q$ is here, as on p.~319, the $k$-fold cyclic group of p.~303, with $k=3$; it is not cyclic.\par\smallskip\noindent\Go{de-f-2-396}{II, p.~396.} That $x\,r\,t$ is azygetic shows only that $t$ does not occur in 4). That it occurs in 1) can be seen as follows. The complexes 1) and 6) are azygetic, and so exactly one double tangent of each pair of 6) occurs in 1). From the pairs $\varrho\varrho'$, $\varrho\sigma$, $\sigma'\tau$, $\varrho'\sigma'$, $\sigma\tau'$ it follows that $\tau\tau'$ is a pair of 1). If now $\lambda$ occurred in 1), and not $t$, then $\lambda'$ would occur as well, because 1) is real, and $\lambda\lambda'$ would be the sixth pair of 1). But $\lambda\lambda'$ is by 6) and 7) a pair of 5), and two different complexes have no pair in common.\par\smallskip\noindent\Go{de-f-2-474}{II, p.~474.} With the $z_r$ of \S~125, (7), the substitution $\omega$ produces the permutation $(2,4)\,(5,6)$. The permutation $(1,2)\,(3,5)$ belongs to it if the root $z_{-r}$ is denoted by $z_r$; the cycle $(0,1,2,3,4,5,6)$ then belongs to $\tau^{-1}$. The group $P_{168}$ of this section is not affected; but in \S~128 the roots $z_r$ are to be taken in this order.\par\smallskip\noindent\Go{de-f-2-675}{II, p.~675.} The multiplication of (11) by $g_s$ assumes that the numbers $g_s$ are positive. This is no restriction. For if one and the same number is added to all the $g_s$, then $\alpha$ does not change, by (9), nor does the sum in (17), because the sum of the conjugate logarithms $l_s$ of a unit is $0$. Weber changes the argument in Volume~III, pp.~732 and 733, where the absolute values of the $g_s$ are used.\par\smallskip\noindent\Go{de-f-2-710}{II, p.~710.} By the integral that stands before it, (5) must have $+\frac{i\pi(m-2s)}{2m}$. By (7) the signs before $\frac{i\pi s}{m}$ in (8) and (9) are then to be interchanged, and (12) becomes $X_2=+\frac{i\pi}{m^2}\sum s\,f_2(r^s)$. For $m=4$ this gives $1-\frac13+\frac15-\cdots=\frac\pi4$. The sign of $X_2$ then changes also in \S~196, in \S~197, (9) and (16), and at the beginning of \S~198. The class number is not affected, because the number of the factors $X_2$ is even.\par\smallskip\noindent\Go{de-f-3-15}{III, p.~15.} As $a_1=\varkappa^2$, and $a_1=-a_0x_4$ in the limit, the product $a_0x_4$ cannot be chosen: it is $-\varkappa^2$, not $1$. The values of $a_0U$, $a_0V$, $a_0W$, $e_1$, $e_2$, $e_3$ on p.~16 and formula (11) change accordingly, as the list gives them. They then agree with (9) and (10).\par\smallskip\noindent\Go{de-f-3-253}{III, p.~253.} By theorem 4 the equation for $p=5$ could also contain a term $C\gamma_2^2x^2$. That $C=0$ follows, as for $A_1$ and $A_2$, from the leading terms of the expansions.\par\smallskip\noindent\Go{de-f-3-325}{III, p.~325.} The case $p\equiv7\pmod8$ is left out. In it $(-p,\pm8)=\pm1$ and $(\pm8,-p)=+1$, so that (13) holds here as well.\par\smallskip\noindent\Go{de-f-3-370}{III, p.~370.} From here to the end of \S~102 $\sqrt D$ stands with the minus sign, in (1) and (3) with the plus sign. With the other sign of the root the linear forms belong to the conjugate ideals. The calculations are correct with either sign, if it is the same throughout.\par\smallskip\noindent\Go{de-f-3-398}{III, p.~398.} In (2) $x_1$ and $x_2$ have a new meaning: $x_1$ stands for $2x_1$ or $2x_1+x_2$ in (1), according as $D\equiv0$ or $\equiv1\pmod4$. From here on $\varepsilon=\frac12(x_1+x_2\sqrt D)$.\par\smallskip\noindent\Go{de-f-3-404}{III, p.~404.} The formula for $D<0$ after (10) counts of every two, four or six associated numbers only one, whereas (6) counts them all. In this count each $N(\mathfrak{m})$ occurs only once for a negative discriminant too, and (12) follows as printed.\par\smallskip\noindent\Go{de-f-3-508}{III, p.~508.} In \S\S~136, 143, 144, 147 and 152 eleven further places were questioned when the new translation was read. They have not yet been worked out, and text and translation keep Weber's reading there.\par\smallskip\noindent\Go{de-f-3-511}{III, p.~511.} As $n=m^2(x^2+x'^2)$ and $m$ are odd, one of the numbers $x$, $x'$ is even and the other odd; they are not both even. Let $x$ be even and $x'$ odd. Then $M'$ is given by the second formula (12), in which $\beta'=Ax'$ is odd and, by (9), $\alpha'+\delta'\equiv Bx'\equiv0\pmod2$, because $c'$ is divisible by 8 and $B$ is even. Hence $M'^4=(-i)^6(\alpha'+\beta'\omega)^6=-\varrho^6(\alpha+\beta\omega)^6=M^4$, and (19) does not follow. Theorem~1 (p.~511) is therefore not true for every $D=-4m^2$. An example is $D=-196$, $\omega=7i$, $n=35^2$: the solutions $x=3$, $y=-56$ and $x'=4$, $y'=42$ of (8) belong to $c=8176$ and $c'=3976$, and the cube of $\eta\left(\frac{c'+\omega}{n}\right):\eta\left(\frac{c+\omega}{n}\right)$ is $-i$; so $\Phi(M,u)$ and $\Phi(-iM,u)$ have the root $u=j(7i)$ in common. The proof stands for every other $D\equiv0\pmod4$. In \S~138, where $x=4$, $y=2(4m'-m'')$, the case occurs only for $m'=m''$, since $x'=\pm\frac{4m'-m''}{\sqrt{m'm''}}$ must be an integer.\par}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This edition contains Heinrich Weber's \emph{Lehrbuch der Algebra} in three volumes, published by Friedrich Vieweg und Sohn in Braunschweig. Volumes I (1895) and II (1896) are given in their first editions. Volume III (1908) has two title pages. One calls it the third volume of the second edition of the work, the other the second edition of Weber's \emph{Elliptische Funktionen und algebraische Zahlen}, a book first published in 1891. Title pages, prefaces, tables of contents, introduction, supplements, tables, indexes and the author's lists of corrections are included. The half-titles are left out.

\Subhead{Reading the text}
\noindent The contents in front give the page of each chapter in both languages. Weber's own tables of contents (\Go{de-u-1-toc}{German}, \Go{en-u-1-toc}{English}) lead to every section. The letters at the head of a page open the same section in the other language. The numbers in the outer margin are the page numbers of the print; each opens the corresponding page in the other language. The numbers of sections and formulas to which the text refers, and the page numbers in the indexes, are links. Where a formula number in the German has no link, the print names a formula that does not exist under this number.\par\smallskip
\noindent Volume III cites Volumes I and II by the sections of their second editions (1898 and 1899). The links lead to the sections of the first editions given here, and the numbers in the text stay as they are printed. \Go{editions}{A table} compares the two numberings. The corrections on pp.~732 and 733 of Volume III to Volumes I and II give the pages of the second editions as well. Two of them concern passages that the first edition has too; the \Go{remarks}{remarks} on II, pp.~174 and 675, say so.\par

\Subhead{The German text}
\noindent The spelling, the punctuation and the numbers of the formulas are those of the print, \Go{misprints}{misprints} included. The formulas are numbered on the right; in the print the numbers stand on the left. The figures are redrawn from the print and were laid over it for comparison. Pages between two chapters that are blank in the print are not marked. The footnotes are counted through each chapter; the print begins anew on every page. In the lists of corrections the ditto marks of the print are written out in words.\par\smallskip
\noindent The words of the German text were compared by program with two separate machine readings of the scans, and the letters of its formulas (about 186,000) by their shape with the printed ones. The spaced type, the numbers of the formulas and the joins of the pages were taken from the scans as well. Pages 1--153 of Volume~I were read whole against the print. Of the other pages, sixty drawn at random were read beside the scans, sign by sign. Thirty-three errors had been hidden in these copies as a test; the readers found all of them, and of our own only one comma too many. The translator and the readers of the new English went through the whole of the German as well, and brought two more errors of ours to light, both in formulas. The formulas of Tables~I to V of Volume~III and the 105 class invariants of Table~VI were recomputed. Programs compared this reader with the page files. None of this certifies the mathematics, and some mistakes will remain. Look at the print where the exact wording or a formula matters.\par

\Subhead{The English}
\noindent The English is new. The first version, of August 2026, was accurate but often stiff. For this edition the whole text was translated again from the German, so that Weber himself can be heard in it. \Go{translation}{The next part} of this appendix tells how that was done.\par\smallskip
\noindent Where the print is wrong, the German keeps what is printed and the English has what is meant. A small circle leads to the \Go{misprints}{list}. What Weber later struck out himself is left out of the English, and the list gives the words. Some questions about the print are still open in \S\S~123, 136 and 143 to 152 of Volume~III; there the English follows the German at the doubtful places. Titles of books and papers stay in their own language. The indexes are in English alphabetical order.\par

\Subhead{Who did what}
\begingroup\small
\noindent OpenAI GPT-5.6 Sol, working in Codex at reasoning effort ultra, and Anthropic Claude Fable 5 at effort max transcribed the German text in August 2026 and made the first English version. Claude Opus 5.5 at effort max added Volume~III from p.~609 on and the front matter in October 2026. The English of this edition was made by OpenAI GPT-6.2 Sol at reasoning effort max on 24~December 2026. Twenty-two readers, each Claude Opus 5.6 at effort high, compared all of it with the German, and four read the sixty pages beside the scans. Claude Opus 5.6 at effort max compared the German with the machine readings, compiled the list of misprints, corrected both texts, drew the figures, compiled the glossary, the notation guide and the table of the second editions, and set the reader. Claude Opus 5.6 at effort extra high read the first part of Volume~I against the print.\par\smallskip
\noindent Maxim Leyenson contributed tables of contents of Volume III, against which the transcribed contents were checked. The scans are those of the Internet Archive: \href{https://archive.org/details/lehrbuchderalgeb01weberich}{Volume I}, \href{https://archive.org/details/lehrbuchderalgeb02weberich}{Volume II} and \href{https://archive.org/details/lehrbuchderalgeb03webe_0}{Volume III}. Four pages that the scan of Volume II lacks were taken from the \href{https://archive.org/details/lehrbuchderalge00unkngoog}{Harvard copy}. Editable sources and earlier versions are in the \href{https://github.com/KokunoYumeto/weber-lehrbuch-der-algebra}{repository of the edition}. Heinrich Weber died in 1913. The work is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\clearpage\Drop{translation}{0}{How the English was made}\Banner{EDITORIAL APPENDIX \quad / \quad 7}{How the English was made}
\Subhead{Why a new translation}
\noindent We know of no other English translation of the \emph{Lehrbuch}. (A French one of the first volume, by J.~Griess, appeared in 1898.) The first English of this edition, made by AI in August 2026, was accurate, but often stiff. People read a book like this for its author as well as for its theorems, and little of him was left. So the whole text was translated again from the German on 24~December 2026, by OpenAI's GPT-6.2 Sol at reasoning effort max. For the three volumes, some 370,000 words, that cost 15 dollars. We say here how it was done, so that others can do the same with a book they care about, in any language.\par

\Subhead{What the translator was told}
\noindent The readers are mathematicians who do not read German, and they will rely on every sentence as if it were the author's. So every sentence is translated in full, and nothing is added, no explanation and no modern name. A mistake of the original is translated as it stands, and reported; the right reading was put in afterwards. Technical words follow a glossary. The displayed formulas were taken out by a program and put back afterwards; it also compared the formulas inside the sentences with the German.\par\smallskip
\noindent About the voice the instructions say, among other things:\par\smallskip
\begingroup\leftskip=.05\linewidth\rightskip=.05\linewidth plus 1fil\itshape\color{Ink}
\noindent Imagine that he is speaking today. He is the same person, with the same temper, the same pace and the same jokes, and he uses the English that people use now: a reader of today takes in every sentence at first reading.\par\smallskip
\noindent Keep the original imagery. Be exactly as formal as the author intended to sound: if the English sounds more formal than the author would have sounded to their audience then, it is too formal; if it sounds less formal, it is not formal enough.\par\smallskip
\noindent In proofs his voice is the pace: how he begins, how fast he moves, what he calls trivial, how he stops.\par\smallskip
\noindent You are not playing him, and you are not removing him. Dry stays dry, proud stays proud, angry stays angry, a commandment stays a commandment, and what he felt while he wrote a sentence can be felt in yours.\par\endgroup

\Subhead{What was tried}
\noindent Two versions of the instructions were first tried on the prefaces and on passages of all three volumes. One came with a page about the way Weber writes, made from his own German. The other had no such page, but the two sentences on imagery and formality quoted above. Both gave good English. The first was slightly stiffer, the second easier to read, and the book was made with the second.\par

\Subhead{Some sentences before and after}
\newcommand{\Three}[4]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}\footnotesize{\sffamily\color{Ochre}#1}\par\vskip 3pt
\noindent\parbox[t]{.315\linewidth}{\raggedright\foreignlanguage{ngerman}{#2}\strut}\hfill\parbox[t]{.315\linewidth}{\raggedright #3\strut}\hfill\parbox[t]{.315\linewidth}{\raggedright #4\strut}\par\vskip 4pt\Rule\end{minipage}\par}
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.3425\linewidth][l]{German}\makebox[.3425\linewidth][l]{August 2026}This edition}\par\smallskip\Rule
\Three{I, preface}{Erst nachdem ich in Universitätsvorlesungen mehrmals das Gebiet im Ganzen durchwandert und einzelne Theile specieller behandelt hatte, entschloss ich mich, an die Ausführung des Werkes zu gehen, von dem jetzt der erste Band vollendet vorliegt.}{Only after I had several times traversed the field as a whole in university lectures, and had treated individual parts in greater detail, did I resolve to set about the execution of the work, of which the first volume now lies before the reader in completed form.}{Only after I had covered the whole ground several times in university lectures and treated some parts in more detail did I decide to set about the work, of which the first volume is now complete.}
\Three{I, p.~449}{Er ist für die Algebra von der grössten Bedeutung, und es ist nicht gleichgültig, dafür einen bezeichnenden und ausdrucksvollen Namen zu haben.}{It is of the greatest importance for algebra, and it is not a matter of indifference to have a distinctive and expressive name for it.}{It is of the greatest importance for algebra, and it matters that it should have a distinctive and expressive name.}
\Three{II, p.~114}{In der Definition der Gruppe ist mehr enthalten, als es auf den ersten Blick den Anschein hat, und die Zahl der möglichen Gruppen, die aus einer gegebenen Anzahl von Elementen zusammengesetzt werden können, ist eine sehr beschränkte. Die allgemeinen Gesetze, die hier herrschen, sind erst zum kleinsten Theile erkannt, so dass jede neue specielle Gruppe, namentlich bei kleinerer Gliederzahl, ein neues Interesse bietet und zu eingehendem Studium auffordert.}{More is contained in the definition of the group than appears at first sight, and the number of possible groups that can be composed from a given number of elements is a very limited one. The general laws which prevail here have as yet been recognised only to the smallest part, so that every new special group, especially one of smaller number of terms, offers a new interest and invites detailed study.}{There is more in the definition of a group than meets the eye, and the number of possible groups that can be composed of a given number of elements is very limited. We have learned only a very small part of the general laws at work here, so that every new special group, particularly one with fewer elements, holds a fresh interest and calls for close study.}
\Three{III, preface}{Es ist mir vergönnt, den Plan einer Weiterführung meines Lehrbuches der Algebra, den ich vor zwölf Jahren in der Vorrede zur ersten Auflage des zweiten Bandes angekündigt habe, nach mannigfaltigen Abhaltungen noch auszuführen.}{It has been granted to me, after manifold hindrances, to carry out after all the plan for a continuation of my Textbook of Algebra that I announced twelve years ago in the preface to the first edition of the second volume.}{After many delays, I have the good fortune at last to carry out the plan to continue my Lehrbuch der Algebra that I announced twelve years ago in the preface to the first edition of the second volume.}

\Subhead{How it was checked}
\noindent Twenty-two readers, each Claude Opus 5.6 at effort high, compared all of the new English with the German, paragraph by paragraph. To test them, 154 changes of meaning had been hidden in the text; they found 148. In about a dozen places the English really said something else than the German, and in some two hundred others a term or a sentence was unclear or not uniform. All of these are corrected.\par\smallskip
\noindent The translator and the readers were also asked to note whatever looked wrong in the print. This added 276 entries to the lists of misprints of the three volumes, which have 961 now. Each was worked out by Claude Opus 5.6 at effort max, by calculation or from the context, with the scan beside it. The most striking one is Weber's example of a solvable equation of the fifth degree (I, \S~181): its group is the alternating group, because of a wrong sign in the formulas from which he took it.\par

\Subhead{For another language}
\noindent Start from the files \texttt{german-1.tex}, \texttt{german-2.tex} and \texttt{german-3.tex}. Build a glossary from works in your language, with the one here as a guide, and settle first the words that have two meanings (\emph{Grad}, \emph{Reihe}, \emph{Zahl}). Translate the running text in large parts, here about 7,000 words each, with headings and notes. Keep the formulas, the page marks and the marks of the misprints as they are, and have the result read beside the original. The instructions in full, with the costs and with what did not work, are in the file \texttt{how\_it\_was\_made.yaml} that comes with this edition and stands in the \href{https://github.com/KokunoYumeto/weber-lehrbuch-der-algebra}{repository}. An \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/METHOD.md}{account of the method} says how to go about another book.\par

\end{document}